\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}
\usepackage{textcomp}
\usepackage[german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{multicol}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Felix Klein and Robert Fricke, Lectures on the Theory of Elliptic Modular Functions, Volumes I and II (1890, 1892). German text with an AI translation into English},
pdfsubject={The two volumes of the Vorlesungen über die Theorie der elliptischen Modulfunctionen, whole, in German and in English, with all figures drawn anew. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Felix Klein; Robert Fricke},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=KF-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\HereName}{German}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{de,en}
\csdef{L@de@code}{GERMAN}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Klein, Fricke}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Klein, Fricke}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{German}\makebox[\PageCol][r]{English}}\par\vskip 6pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[5]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\input{kf}
\UnitName{de}{R1}{Band I\enspace Titel, Vorrede und Inhalt}
\UnitName{de}{1-1-0}{I\enspace Einführung}
\UnitName{de}{1-1-1}{I, 1\enspace Invarianten der biquadratischen Form}
\UnitName{de}{1-1-2}{I, 2\enspace Perioden des elliptischen Integrals}
\UnitName{de}{1-1-3}{I, 3\enspace Abbildungen und Dreiecksfunctionen}
\UnitName{de}{1-1-4}{I, 4\enspace Begriffsbestimmungen und Grundprobleme}
\UnitName{de}{1-1-5}{I, 5\enspace Analytische Darstellungen}
\UnitName{de}{1-2-1}{II, 1\enspace Lineare Substitutionen einer Variabelen}
\UnitName{de}{1-2-2}{II, 2\enspace Die Modulgruppe und ihre Teilung}
\UnitName{de}{1-2-3}{II, 3\enspace Ganzzahlige binäre quadratische Formen}
\UnitName{de}{1-2-4}{II, 4\enspace Eine besondere Untergruppe}
\UnitName{de}{1-2-5}{II, 5\enspace Ansatz für die Untergruppen}
\UnitName{de}{1-2-6}{II, 6\enspace Untergruppen und Flächen \(F_\mu\)}
\UnitName{de}{1-2-7}{II, 7\enspace Congruenzgruppen der \(n^{\text{ten}}\) Stufe}
\UnitName{de}{1-2-8}{II, 8\enspace Cyclische Untergruppen}
\UnitName{de}{1-2-9}{II, 9\enspace Nicht-cyclische Untergruppen}
\UnitName{de}{1-3-1}{III, 1\enspace Grundlegung von Riemann's Theorie}
\UnitName{de}{1-3-2}{III, 2\enspace Weiterführung von Riemann's Theorie}
\UnitName{de}{1-3-3}{III, 3\enspace Auflösung des Grundproblems}
\UnitName{de}{1-3-4}{III, 4\enspace Untergruppen des Geschlechtes \(p=0\)}
\UnitName{de}{1-3-5}{III, 5\enspace Aus den Galois'schen Hauptmoduln}
\UnitName{de}{1-3-6}{III, 6\enspace Die Modulsysteme siebenter Stufe}
\UnitName{de}{1-3-7}{III, 7\enspace Das Galois'sche Problem 168. Grades}
\UnitName{de}{R2}{Band II\enspace Titel, Vorrede und Inhalt}
\UnitName{de}{2-4-1}{IV, 1\enspace Teilwerte und Teilungsgleichungen}
\UnitName{de}{2-4-2}{IV, 2\enspace Transformation erster Stufe}
\UnitName{de}{2-4-3}{IV, 3\enspace Transformation höherer Stufe}
\UnitName{de}{2-4-4}{IV, 4\enspace Modulargleichungen höherer Stufe}
\UnitName{de}{2-4-5}{IV, 5\enspace Erste Stufe und quadratische Formen}
\UnitName{de}{2-4-6}{IV, 6\enspace Fünfte Stufe und quadratische Formen}
\UnitName{de}{2-5-1}{V, 1\enspace Elliptische Normalcurven}
\UnitName{de}{2-5-2}{V, 2\enspace Die Grössen \(X_\alpha\)}
\UnitName{de}{2-5-3}{V, 3\enspace Bilineare Verbindungen der \(X_\alpha\)}
\UnitName{de}{2-5-4}{V, 4\enspace Die niedersten Stufenzahlen}
\UnitName{de}{2-5-5}{V, 5\enspace Die Modulsysteme elfter Stufe}
\UnitName{de}{2-5-6}{V, 6\enspace Die Modulargleichungen bei \(n>11\)}
\UnitName{de}{2-6-1}{VI, 1\enspace Neues zu Riemann's Theorie}
\UnitName{de}{2-6-2}{VI, 2\enspace Algebraische Correspondenzen}
\UnitName{de}{2-6-3}{VI, 3\enspace Integrale erster Gattung}
\UnitName{de}{2-6-4}{VI, 4\enspace Modularcorrespondenzen \(n^{\text{ter}}\) Ordnung}
\UnitName{de}{2-6-5}{VI, 5\enspace Classenzahlrelationen}
\UnitName{de}{2-6-6}{VI, 6\enspace Algebraische Darstellung}
\UnitName{de}{Z}{Register\enspace Sachregister und Verbesserungen}
\UnitName{en}{R1}{Volume I\enspace Title, preface and contents}
\UnitName{en}{1-1-0}{I\enspace Introduction}
\UnitName{en}{1-1-1}{I, 1\enspace Invariants of the biquadratic form}
\UnitName{en}{1-1-2}{I, 2\enspace Periods of the elliptic integral}
\UnitName{en}{1-1-3}{I, 3\enspace Conformal maps, triangle functions}
\UnitName{en}{1-1-4}{I, 4\enspace Definitions and fundamental problems}
\UnitName{en}{1-1-5}{I, 5\enspace Analytic representations}
\UnitName{en}{1-2-1}{II, 1\enspace Linear substitutions of one variable}
\UnitName{en}{1-2-2}{II, 2\enspace The modular group and its tessellation}
\UnitName{en}{1-2-3}{II, 3\enspace Integral binary quadratic forms}
\UnitName{en}{1-2-4}{II, 4\enspace A particular subgroup}
\UnitName{en}{1-2-5}{II, 5\enspace General approach to the subgroups}
\UnitName{en}{1-2-6}{II, 6\enspace Subgroups and surfaces \(F_\mu\)}
\UnitName{en}{1-2-7}{II, 7\enspace Congruence groups of level \(n\)}
\UnitName{en}{1-2-8}{II, 8\enspace Cyclic subgroups}
\UnitName{en}{1-2-9}{II, 9\enspace Non-cyclic subgroups}
\UnitName{en}{1-3-1}{III, 1\enspace Foundations of Riemann's theory}
\UnitName{en}{1-3-2}{III, 2\enspace Riemann's theory continued}
\UnitName{en}{1-3-3}{III, 3\enspace Solution of the fundamental problem}
\UnitName{en}{1-3-4}{III, 4\enspace Subgroups of genus \(p=0\)}
\UnitName{en}{1-3-5}{III, 5\enspace From the Galois Hauptmoduln}
\UnitName{en}{1-3-6}{III, 6\enspace Systems of moduli of level seven}
\UnitName{en}{1-3-7}{III, 7\enspace The Galois problem of degree 168}
\UnitName{en}{R2}{Volume II\enspace Title, preface and contents}
\UnitName{en}{2-4-1}{IV, 1\enspace Division values, division equations}
\UnitName{en}{2-4-2}{IV, 2\enspace Transformation at level one}
\UnitName{en}{2-4-3}{IV, 3\enspace Transformation at higher level}
\UnitName{en}{2-4-4}{IV, 4\enspace Modular equations of higher level}
\UnitName{en}{2-4-5}{IV, 5\enspace Level one and quadratic forms}
\UnitName{en}{2-4-6}{IV, 6\enspace Level five and quadratic forms}
\UnitName{en}{2-5-1}{V, 1\enspace Elliptic normal curves}
\UnitName{en}{2-5-2}{V, 2\enspace The quantities \(X_\alpha\)}
\UnitName{en}{2-5-3}{V, 3\enspace Bilinear combinations of the \(X_\alpha\)}
\UnitName{en}{2-5-4}{V, 4\enspace The lowest levels}
\UnitName{en}{2-5-5}{V, 5\enspace Systems of moduli of level eleven}
\UnitName{en}{2-5-6}{V, 6\enspace The modular equations for \(n>11\)}
\UnitName{en}{2-6-1}{VI, 1\enspace Further to Riemann's theory}
\UnitName{en}{2-6-2}{VI, 2\enspace Algebraic correspondences}
\UnitName{en}{2-6-3}{VI, 3\enspace Integrals of the first kind}
\UnitName{en}{2-6-4}{VI, 4\enspace Modular correspondences of order \(n\)}
\UnitName{en}{2-6-5}{VI, 5\enspace Class number relations}
\UnitName{en}{2-6-6}{VI, 6\enspace Algebraic representation}
\UnitName{en}{Z}{Register\enspace Index and corrections}

\begin{document}
\shorthandoff{"}
\Drop{cover}{0}{Klein and Fricke, Modular Functions}
\noindent\Series{READING EDITION, GERMAN AND ENGLISH}\hfill{\sffamily\small\color{Sea}1890, 1892}\par
\vspace*{6mm}
\noindent{\LARGE\color{Ink}Felix Klein\enspace and\enspace Robert Fricke}\par
\vskip 5mm
\noindent{\fontsize{23}{28}\selectfont\color{Ink}\raggedright Vorlesungen über die Theorie der elliptischen Modulfunctionen\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Lectures on the Theory of Elliptic Modular Functions\par}
\vskip 4mm
\noindent{\large\color{Ink}Both volumes in one: Foundations of the theory; Development and application of the theory\par}
\vskip 4mm\Rule\vskip 4mm
\noindent\begin{minipage}[c]{.60\linewidth}\raggedright
{\large A half-plane is covered with circular triangles, each the mirror image of its neighbours. The functions that take the same value at corresponding points of all the triangles are the subject of this book. It tells how their groups are found from the tessellation, how each subgroup becomes a closed surface, and what the functions on these surfaces give for the transformation and division of elliptic functions, for equations of the fifth and seventh degree, for the class numbers of quadratic forms and for algebraic curves. The ideas are Klein's. Robert Fricke worked them out and wrote the book.\par}
\end{minipage}\hfill\begin{minipage}[c]{.36\linewidth}\raggedleft\Go{en-fig-1-035}{\includegraphics[width=.98\linewidth,page=38]{klein-fricke-figures}}\end{minipage}\par
\vskip 4mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 6pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{18}{22}\selectfont #2}\kern 4pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 6pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 5pt\Rule
\ReadingChoice{de-1}{German text, AI-transcribed}{After the printing of 1890 and 1892}
\ReadingChoice{en-1}{English translation}{AI translation of both volumes}
\endgroup
\vskip 5mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 6pt
\large\raggedright
\Go{list-1}{Contents: parts and chapters}\par\smallskip
\Go{en-f-II-III}{Which chapters to read first (1892)}\par\smallskip
\Go{en-1-2-2}{The modular group and its tessellation (II, 2)}\par\smallskip
\Go{en-1-3-6}{Level seven, the group of 168 (III, 6)}\par\smallskip
\Go{en-2-4-5}{Quadratic forms and class numbers (IV, 5)}\par\smallskip
\Go{en-2-6-2}{Algebraic correspondences (VI, 2)}\par\smallskip
\Go{en-Z}{The authors' own index}\par
\end{minipage}\hfill
\begin{minipage}[t]{.46\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 6pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{cited}{The works they cite}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 3mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The parts and chapters of the two volumes}
\THead
\VRow{VOLUME I}{Grundlegung der Theorie, 1890}
\CRow{R1}{}{Titel, Vorrede und Inhalt}{Title, preface and contents}
\PRow{1-1-0}{I}{Einführung in das Studium der elliptischen Modulfunctionen}{Introduction to the study of elliptic modular functions}
\CRow{1-1-1}{I, 1}{Von den Invarianten der biquadratischen binären Form}{On the invariants of the biquadratic binary form}
\CRow{1-1-2}{I, 2}{Von den Perioden des elliptischen Integrals erster Gattung}{On the periods of the elliptic integral of the first kind}
\CRow{1-1-3}{I, 3}{Über gewisse conforme Abbildungen und die aus ihnen entspringenden Dreiecksfunctionen}{On certain conformal maps and the triangle functions that arise from them}
\CRow{1-1-4}{I, 4}{Entwicklung der Begriffsbestimmungen und Grundprobleme einer Theorie der elliptischen Modulfunctionen}{Developing the definitions and fundamental problems of a theory of elliptic modular functions}
\CRow{1-1-5}{I, 5}{Analytische Darstellungen für doppeltperiodische Functionen und Modulformen}{Analytic representations of doubly periodic functions and modular forms}
\PRow{1-2-0}{II}{Behandlung des gruppentheoretischen Grundproblems}{Treatment of the fundamental problem in group theory}
\CRow{1-2-1}{II, 1}{Von den linearen Substitutionen einer Variabelen und ihrer geometrischen Deutung}{On linear substitutions of one variable and their geometric interpretation}
\CRow{1-2-2}{II, 2}{Von der Modulgruppe und der ihr entsprechenden Teilung der \(\omega\)-Halbebene}{On the modular group and the corresponding tessellation of the \(\omega\) half-plane}
\CRow{1-2-3}{II, 3}{Von den ganzzahligen binären quadratischen Formen und der Gleichberechtigung der Modulsubstitutionen}{On integral binary quadratic forms and the conjugacy of modular substitutions}
\CRow{1-2-4}{II, 4}{Besprechung einer besonderen in der Modulgruppe enthaltenen Untergruppe}{A discussion of a particular subgroup of the modular group}
\CRow{1-2-5}{II, 5}{Allgemeiner Ansatz für die Behandlung der Untergruppen der Modulgruppe}{General approach to treating the subgroups of the modular group}
\CRow{1-2-6}{II, 6}{Definition sämtlicher Untergruppen der Modulgruppe durch die Flächen \(F_\mu\)}{Defining all subgroups of the modular group by means of the surfaces \(F_\mu\)}
\CRow{1-2-7}{II, 7}{Von den in der Modulgruppe enthaltenen Congruenzgruppen der \(n^{\text{ten}}\) Stufe}{On the congruence groups of level \(n\) contained in the modular group}
\CRow{1-2-8}{II, 8}{Die cyclischen Untergruppen in den zur Primzahlstufe \(q\) gehörenden Gruppen \(G_{\frac{q(q^2-1)}{2}}\), \(G_{q(q^2-1)}\) und \(\overline{G}_{q(q^2-1)}\)}{The cyclic subgroups of the groups \(G_{\frac{q(q^2-1)}{2}}\), \(G_{q(q^2-1)}\) and \(\overline{G}_{q(q^2-1)}\) belonging to prime level \(q\)}
\CRow{1-2-9}{II, 9}{Aufzählung aller nicht-cyclischen Untergruppen der zur Primzahlstufe \(q\) gehörenden Gruppe \(G_{\frac{q(q^2-1)}{2}}\)}{Enumeration of all non-cyclic subgroups of the group \(G_{\frac{q(q^2-1)}{2}}\) belonging to prime level \(q\)}
\PRow{1-3-0}{III}{Behandlung des functionentheoretischen Grundproblems}{Treatment of the fundamental problem in function theory}
\CRow{1-3-1}{III, 1}{Grundlegung von Riemann's Theorie der algebraischen Functionen und ihrer Integrale}{Foundations of Riemann's theory of algebraic functions and their integrals}
\CRow{1-3-2}{III, 2}{Weiterführung von Riemann's Theorie der algebraischen Functionen}{Continuation of Riemann's theory of algebraic functions}
\CRow{1-3-3}{III, 3}{Allgemeine Auflösung des functionentheoretischen Grundproblems}{General solution of the fundamental problem in function theory}
\CRow{1-3-4}{III, 4}{Die zu den ausgezeichneten Untergruppen des Geschlechtes \(p=0\) gehörenden Modulfunctionen}{The modular functions belonging to the normal subgroups of genus \(p=0\)}
\CRow{1-3-5}{III, 5}{Über Modulfunctionen, die sich aus den Galois'schen Hauptmoduln herstellen lassen}{On modular functions that can be constructed from the Galois Hauptmoduln}
\CRow{1-3-6}{III, 6}{Die Modulsysteme \(z_\alpha\) und \(\mathsf{A}_\gamma\) der siebenten Stufe}{The systems of moduli \(z_\alpha\) and \(\mathsf{A}_\gamma\) of level seven}
\CRow{1-3-7}{III, 7}{Das Galois'sche Problem 168\textsuperscript{ten} Grades und seine Resolventen 8\textsuperscript{ten} und 7\textsuperscript{ten} Grades. --- Schlussbemerkungen}{The Galois problem of degree 168 and its resolvents of degrees 8 and 7. --- Closing remarks}
\VRow{VOLUME II}{Fortbildung und Anwendung der Theorie, 1892}
\CRow{R2}{}{Titel, Vorrede und Inhalt}{Title, preface and contents}
\PRow{2-4-0}{IV}{Einführung von Teilungs- und Transformationsgrössen und deren algebraischen Relationen}{Introduction of division and transformation quantities and their algebraic relations}
\CRow{2-4-1}{IV, 1}{Die Teilwerte doppeltperiodischer Functionen und die speciellen Teilungsgleichungen}{The division values of doubly periodic functions and the special division equations}
\CRow{2-4-2}{IV, 2}{Die Transformation \(n^{\text{ter}}\) Ordnung erster Stufe und die Transformationsgleichungen erster Stufe}{The transformation of order \(n\) at level one and the transformation equations at level one}
\CRow{2-4-3}{IV, 3}{Allgemeine Grundlagen für die Transformation \(n^{\text{ter}}\) Ordnung beliebiger Modulfunctionen}{General foundations for the transformation of order \(n\) of arbitrary modular functions}
\CRow{2-4-4}{IV, 4}{Von der Aufstellung der Modulargleichungen höherer Stufe unter besonderer Berücksichtigung von \(m=5\) und 16}{On constructing modular equations of higher level, with special attention to \(m=5\) and 16}
\CRow{2-4-5}{IV, 5}{Anwendung der Modulargleichungen erster Stufe auf die Theorie der ganzzahligen binären quadratischen Formen}{Application of modular equations of level one to the theory of integral binary quadratic forms}
\CRow{2-4-6}{IV, 6}{Anwendung der Ikosaedermodulargleichungen auf die Theorie der ganzzahligen binären quadratischen Formen}{Application of the icosahedral modular equations to the theory of integral binary quadratic forms}
\PRow{2-5-0}{V}{Analytische Behandlung des functionentheoretischen Grundproblems für die Congruenzgruppen}{Analytic treatment of the fundamental problem of function theory for the congruence groups}
\CRow{2-5-1}{V, 1}{Einführung in die Theorie der elliptischen Normalcurven \(n^{\text{ter}}\) Ordnung \(C_n\)}{Introduction to the theory of elliptic normal curves \(C_n\) of order \(n\)}
\CRow{2-5-2}{V, 2}{Die Grössen \(X_\alpha\) betrachtet als Functionen der Perioden \(\omega_1\), \(\omega_2\)}{The quantities \(X_\alpha\) considered as functions of the periods \(\omega_1\), \(\omega_2\)}
\CRow{2-5-3}{V, 3}{Bildung neuer Functionen \(n^{\text{ter}}\) Stufe durch bilineare Verbindungen der \(X_\alpha\)}{Formation of new functions of level \(n\) by bilinear combinations of the \(X_\alpha\)}
\CRow{2-5-4}{V, 4}{Formentheoretisch-analytische Ausführungen im Gebiete der niedersten Stufenzahlen}{Form-theoretic and analytic investigations at the lowest levels}
\CRow{2-5-5}{V, 5}{Die Modulsysteme elfter Stufe und die zugehörigen Resolventen elften und zwölften Grades}{The systems of moduli of level eleven and the corresponding resolvents of degrees eleven and twelve}
\CRow{2-5-6}{V, 6}{Von den durch die Modulargleichungen erster Stufe definierten algebraischen Gebilden bei \(n>11\)}{On the algebraic configurations defined by the modular equations of level one for \(n>11\)}
\PRow{2-6-0}{VI}{Theorie der Modularcorrespondenzen und der aus ihnen hervorgehenden Classenzahlrelationen}{Theory of modular correspondences and the class number relations that arise from them}
\CRow{2-6-1}{VI, 1}{Neue Ausführungen zu Riemann's Theorie der algebraischen Functionen}{Further work on Riemann’s theory of algebraic functions}
\CRow{2-6-2}{VI, 2}{Allgemeine Theorie der algebraischen Correspondenzen und des Correspondenzprincips}{General theory of algebraic correspondences and the correspondence principle}
\CRow{2-6-3}{VI, 3}{Theorie der Integrale erster Gattung bei den Congruenzgruppen von Primzahlstufe}{Theory of integrals of the first kind for congruence groups of prime level}
\CRow{2-6-4}{VI, 4}{Specielle Theorie der Modularcorrespondenzen \(n^{\text{ter}}\) Ordnung einer beliebigen Stufe}{Special theory of modular correspondences of order \(n\) at an arbitrary level}
\CRow{2-6-5}{VI, 5}{Die Classenzahlrelationen einer beliebigen Primzahlstufe, mit besonderen Ausführungen für \(q = 7\) und 11}{Class number relations for an arbitrary prime level, with the cases \(q = 7\) and 11 worked out in detail}
\CRow{2-6-6}{VI, 6}{Von der algebraischen Darstellung der Modularcorrespondenzen}{On the algebraic representation of modular correspondences}
\CRow{Z}{}{Sachregister und Verbesserungen}{Index and corrections}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{de}{en}{German}{English}
\bookmark[dest=KF-de-1,level=0]{AI-transcribed German text}
% Felix Klein, Vorlesungen ueber die Theorie der elliptischen Modulfunctionen, ausgearbeitet und vervollstaendigt von Robert Fricke. Leipzig: Teubner, I 1890, II 1892.
% AI transcription from the page photographs: read by Claude Opus 5.6 at effort low and, independently, from a second copy by Claude Sonnet 5.6 at effort low; every difference
% decided on the photographs; assembled and checked by Claude Opus 5.6 at effort max, 23 December 2026. CC0 1.0.
\selectlanguage{german}\frenchspacing
\clearpage
\AtKey{\Here-1}
\Drop{\Here-vol1}{1}{Band I}
\UnitStart{R1}{2}{Band I. Titel, Vorrede und Inhalt}{4}
\NFolio{I}{I}\Center{FELIX KLEIN,}
\Center{VORLESUNGEN}
\Center{ÜBER DIE}
\Center{THEORIE DER ELLIPTISCHEN MODULFUNCTIONEN}
\Center{AUSGEARBEITET UND VERVOLLSTÄNDIGT}
\Center{VON}
\Center{\textbf{\textsc{Dr.} ROBERT FRICKE.}}
\ShortRule
\Center{ERSTER BAND.}
\Center{GRUNDLEGUNG DER THEORIE.}
\ShortRule
\Center{MIT ZAHLREICHEN IN DEN TEXT GEDRUCKTEN FIGUREN.}
\Center{LEIPZIG,}
\Center{DRUCK UND VERLAG VON B. G. TEUBNER.}
\Center{1890.}
\clearpage\NFolio{I}{III}\ChapTitle{\SecMark{R1-h1}{Vorrede}Vorrede.}
Das Werk, dessen ersten Band ich dem mathematischen Publicum hiermit vorlege, will eine geordnete Darstellung derjenigen Theorie der elliptischen Modulfunctionen geben, wie sie seit nunmehr 13 Jahren in erster Linie durch die wissenschaftlichen Schöpfungen meines hochverehrten Lehrers, des Herrn Professor \Name{Felix Klein}, sodann aber auch durch dessen Unterrichtsthätigkeit an der technischen Hochschule in München, sowie an den Universitäten zu Leipzig und Göttingen entstanden ist. Betreffs der Stellung, welche das vorliegende Werk zu früheren Publicationen von Hrn. Klein einnimmt, darf ich mich auf die Vorrede zu dessen „Vorlesungen über das Ikosaeder“ beziehen, die vor sechs Jahren im gleichen Verlage erschienen sind. Daselbst ist nächst der Theorie des Ikosaeders als zweites Glied in der Reihe der in Aussicht genommenen grösseren Veröffentlichungen die Lehre von den elliptischen Modulfunctionen gekennzeichnet, und dieser würde sich, wofern der ganze Plan gelingt, künftig eine Darstellung der allgemeinen Untersuchungen über eindeutige Functionen mit linearen Transformationen in sich anzuschliessen haben, welche die Modulfunctionen, wie auch die Theorie der regulären Körper als besondere Fälle umfassen.

Was die Stellung der Modulfunctionen innerhalb der Gesamtentwicklung der modernen Mathematik angeht, so betrachtete man dieselben lange Zeit nur als ein Nebenerzeugnis der elliptischen Functionen, wo ihre Berücksichtigung insbesondere zum Behufe der Transformationstheorie von Belang war. Heutzutage hat sich demgegenüber die Lehre von den elliptischen Modulfunctionen, wie wir sehen werden, dank der epochemachenden Schöpfungen \Name{Riemann}'s und \Name{Galois}', abgelöst von den doppeltperiodischen Functionen, zu einer selbständigen Theorie entwickelt, die nun ihrerseits als der natürlichste Eingang in die Transformationstheorie der elliptischen Functionen erscheint. Inzwischen ist es diese Beziehung zur Transformationstheorie der elliptischen Functionen keineswegs allein, um deren willen die Modulfunctionen gegenwärtig im Vordergrunde des functionentheoretischen \NFolio{I}{IV}Interesses stehen. Vielmehr ist die hohe Bedeutung, die wir der hier zu gebenden Theorie der elliptischen Modulfunctionen beilegen, wesentlich auch darin begründet, dass uns dieselbe mit den ersten ins einzelne zugänglichen Beispielen von transcendenten eindeutigen Functionen mit linearen Transformationen in sich versieht, Beispiele, bei denen bereits alle diejenigen Methoden und Gesichtspunkte zur Geltung kommen, die für die allgemeinere Theorie dieser letzteren Functionen von Wichtigkeit scheinen. Die weitere Erforschung dieser Functionen, deren Theorie durch die bezüglichen Arbeiten von Poincaré und Klein nur erst begonnen ist, dürfte eine der wichtigsten Aufgaben für die nächste Entwicklung der mathematischen Wissenschaft sein; dabei wird dann die durchgebildete Theorie der Modulfunctionen als Prototyp zu gelten haben.

Für sich selbst betrachtet, haben wir in der Theorie der Modulfunctionen eine mathematische Disciplin, die sich in hohem Masse durch Reichtum an Beziehungen zu anderen Zweigen der Mathematik auszeichnet, zur Zahlentheorie, zur Algebra, ja selbst zur synthetischen Geometrie; doch muss ich hierbei in Anbetracht alles Näheren auf die nachfolgende Darstellung selbst verweisen. Auch ist jedenfalls ausgeschlossen, dass ich bereits bei Gelegenheit dieser einleitenden Worte aller derjenigen Autoren gedenke, deren Untersuchungen mittelbar oder unmittelbar auf die Entwicklung der Theorie der Modulfunctionen von Einfluss gewesen sind. Ich muss auch in dieser Beziehung auf die spätere Darstellung verweisen, wo ich allenthalben bemüht gewesen bin, die Bezugnahme nicht nur auf die Klein'schen, sondern überhaupt auf die gerade in Betracht kommenden Originalarbeiten möglichst ausführlich zu gestalten. Ich begnüge mich hier vielmehr damit, die Entstehungsgeschichte des hier im ersten Bande vorliegenden Werkes zu kennzeichnen, wobei ich denn nur diejenigen Arbeiten namhaft zu machen habe, welche die historische Entwicklung in unmittelbare Beziehung zu demselben gesetzt hat.

Die Vorlesungen von Hrn. Klein hatten zum ersten Male in den Jahren 1877--79 die elliptischen Modulfunctionen zum Gegenstande während seiner Lehrthätigkeit in München. Die Resultate der damaligen Untersuchungen sind in erster Linie in den unter \Go{de-f-I-142}{p. 142} des Textes genannten Abhandlungen Klein's aus dem Jahre 1878 veröffentlicht worden, sodann aber auch namentlich in der \Go{de-f-I-186}{p. 186} ausführlich citierten Note „\emph{Zur Theorie der elliptischen Modulfunctionen}“ (1879). Im letzteren Aufsatze kommen bereits in gedrängter Kürze alle wichtigen Gesichtspunkte zur Skizzierung, welche das Fundament des vorliegenden ersten Bandes geworden sind.

\NFolio{I}{V}In der angegebenen Zeit wurde Hr. Klein bei der Durchführung seiner Untersuchungen sehr wesentlich durch seine damaligen Schüler, die Herren \Name{Dyck}, \Name{Gierster} und \Name{Hurwitz}, unterstützt, deren bezügliche Arbeiten ich weiter unten (zum Teil erst im zweiten Bande) anzugeben habe. Unter denselben wandte sich Hr. Dyck in erster Linie den gruppentheoretischen Problemen zu, die er mit den Hülfsmitteln geometrischer Anschauungen und Massnahmen der Untersuchung unterwarf. Hrn. Gierster's erste grössere Arbeiten bezogen sich demgegenüber auf die arithmetische Seite dieser gruppentheoretischen Probleme, während sich derselbe weiterhin den schwierigen, die Classenzahlrelationen betreffenden zahlentheoretischen Untersuchungen zuwandte, auf welche ich im zweiten Bande hoffe zurückkommen zu können. Die Untersuchungen des Hrn. Hurwitz nahmen gleich zu Anfang einen umfassenderen Standpunkt ein, insofern sie gleichmässig die gruppentheoretischen wie functionentheoretischen Gesichtspunkte in Betracht zogen. Im weiteren aber erstreckten sich die Arbeiten von Hrn. Hurwitz auf diejenigen zahlentheoretischen Anwendungen der Modulfunctionen, denen sich bereits Hr. Gierster mit grossem Erfolge gewidmet hatte. Es ist zu betonen, dass gerade in diesem Gebiete für Hrn. Hurwitz die in den Vorlesungen des Hrn. Klein und im persönlichen Verkehr mit ihm gewonnenen Anregungen die Quelle zu einer glänzenden Reihe von Veröffentlichungen durchaus originalen Gepräges geworden sind.

Unter den Leipziger Vorlesungen Klein's nahm diejenige über elliptische Functionen im Wintersemester 1883/84, sowie in dem darauf folgenden Sommersemester in ausgiebiger Weise auf die Theorie der Modulfunctionen Bezug. Es wurden dabei aber nicht so sehr die im vorliegenden Bande zur Darstellung kommenden Grundlagen der Theorie der Modulfunctionen berücksichtigt, als vielmehr die Anwendungen, welche die Modulfunctionen auf die Transformationstheorie der elliptischen Functionen gestattet\Sic{k001}. Solches gelangt denn auch in der jener Periode entstammenden (\Go{de-f-I-568}{p. 568} ausführlich citierten) Arbeit Klein's über die elliptischen Normalcurven zum Ausdruck; und ebenfalls beherrscht diese Tendenz die zahlreichen (im zweiten Bande zu nennenden) Arbeiten der damaligen Schüler Klein's, denen auch der Unterzeichnete angehörte.

Alsbald nach Abschluss dieser Leipziger Periode glaubte Hr. Klein an die Ausführung seines Planes gehen zu können, den „Vorlesungen über das Ikosaeder“ die bereits in der Vorrede zu demselben in Aussicht gestellten „Vorlesungen über die Theorie der Modulfunctionen“ folgen zu lassen; und in diesem Sinne zog derselbe auch gelegentlich \NFolio{I}{VI}seiner ersten Göttinger Vorlesungen in den Jahren 1886, 87 wiederholt die Modulfunctionen in Betracht. Aber der in Fülle daliegende Stoff erwies sich einstweilen noch viel zu wenig durchgebildet und gesichtet, die Umwandlung desselben zu einem geordneten Ganzen verlangte viel zu sehr einseitige Concentration, als dass Hr. Klein bei seiner ausgedehnten Lehrthätigkeit und bei seinen rastlos vorwärts strebenden Forschungen hierzu die Zeit hätte erübrigen können.

So wandte sich Hr. Klein im Herbst 1887 an den Unterzeichneten mit der Aufforderung, das Geplante zur Wirklichkeit zu gestalten. Ich hatte mich bereits im Sommer 1887 wiederholt mit der Absicht getragen, bei Hrn. Klein einen hierauf bezüglichen Vorschlag zu machen, und kam jetzt der geschehenen Aufforderung um so unbedenklicher nach, als ich ja der kräftigsten Unterstützung meines hochverehrten Lehrers sicher sein durfte. Wenn ich übrigens auch bei der nun folgenden Entwicklungsphase des vorliegenden Werkes mit Ausführlichkeit verweile, so fühle ich mich dazu um so mehr berechtigt, als es für mich eine nahezu dreijährige ununterbrochene Arbeit gekostet hat, um aus den mir zur Verfügung stehenden Hülfsmitteln diesen ersten Band zu gestalten.

Es galt für mich zuvörderst, eine geordnete Disposition des gesamten Stoffes zu gewinnen; ich muss in diesem Betracht wieder auf die Darstellung selbst verweisen und füge sogleich hinzu, dass ich mich über die Disposition für den zweiten Band, welcher die „Weiterführung und Anwendung der Theorie“ bringen soll, in dem vorletzten Paragraphen des gegenwärtigen Bandes ausgesprochen habe. --- Etwas gründlicher muss ich mich über die Methode aussprechen, die ich bei der Gedankenentwicklung innerhalb der einzelnen Kapitel befolgte. Ich wiederhole vorab, dass mir alle principiellen Gesichtspunkte und Methoden durch die Vorlesungen und Abhandlungen Klein's gegeben waren; aber zur directen Darstellung schienen dieselben nur in sehr ungleichem Grade geeignet und gaben mir vielfach mehr nur die Directive, nach welcher ich meine Darstellung einzurichten hatte. Um hier deutlich zu werden, sei es gestattet ein Beispiel herauszugreifen. Ich gedenke vielleicht des zweiten Kapitels im ersten Abschnitt, welches von den Perioden des elliptischen Integrals erster Gattung handelt, ein Gegenstand, der eine ganze Reihe verschiedenartiger Darstellungen auch in der älteren Litteratur gefunden hat. Dass ich hier durchaus mit Riemann'schen Methoden zu operieren hatte, war ja von vornherein gegeben. Aber auch so boten sich mir noch mehrere mögliche Wege: Erstlich konnte ich das ganze Kapitel auf rein anschauliche Betrachtungen der zweiblättrigen Riemann'schen \NFolio{I}{VII}Fläche mit vier Verzweigungspunkten basieren und die Veränderungen der Invariante \(J\) durch Lagenänderungen der Verzweigungspunkte bewirken. Aber eine solche Darstellung des Kapitels, die ich anfangs versuchte, genügte mir späterhin nicht mehr; sie wäre auch, wofern sie das Wesentliche hätte treffen wollen, zu umfänglich geworden. Ich konnte andrerseits an die Differentialgleichung zweiter Ordnung anknüpfen und durch ausschliessliches Operieren mit der Riemann'schen \(P\)-Function vorwärts kommen. Aber dieser Weg erschien mir alsbald zu einseitig analytisch und eben darum zu wenig anschaulich; und so glaubte ich schliesslich einen Mittelweg einschlagen zu sollen, wobei mir übrigens das dritte Kapitel im ersten Abschnitt der Vorlesungen über das Ikosaeder durchaus zum Vorbild diente. Ich würde ermüden, wollte ich hier noch weitere derartige Einzelausführungen anfügen. Genug, dass ich allenthalben bestrebt war, mir die Resultate der verschiedenen, jedesmal in Betracht kommenden Abhandlungen zu einem Gesamtbilde zu verschmelzen, um alsdann das letztere in einer Art darzustellen, die mir gerade gut schien; nur auf diesem Wege glaubte ich erreichen zu können, dass meine Arbeit ein einheitliches Ganze vorstellt. --- Dass ich übrigens im Verlaufe der Darstellung zahlreiche Lücken durch selbständige Untersuchungen ausfüllen musste, dass ich endlich für die rein redactionelle Thätigkeit die alleinige Verantwortung tragen muss, brauche ich nur nebenher zu bemerken. Im ersteren Betracht habe ich übrigens von mir herrührende Untersuchungen als solche stets durch ausdrückliche Citate gekennzeichnet.

Für die Einzeldarstellung habe ich allenthalben die auch in den Vorlesungen über das Ikosaeder massgeblich gewesene Tendenz aufrecht zu erhalten gesucht, beim Leser keinerlei specifische Vorkenntnisse als bekannt vorauszusetzen. Das hatte ja freilich mancherlei Inconvenienzen im Gefolge: ich musste vielfach weiter ausholen, unter Zurückdrängung des eigentlichen Zieles der Untersuchung; wiederholt musste Verzicht darauf geleistet werden, das einfachste Bild eines Gegenstandes zu geben, wenn ein anderes elementarer schien u. s. w. Auch die grosse Ausführlichkeit der Darstellung und der inductive Gang der Entwicklung vom Speciellen zum Allgemeinen wurde fast überall um der leichteren Verständlichkeit willen innegehalten.

Bei meinen gesamten Arbeiten hat mich Hr. Professor Klein in der thatkräftigsten Weise unterstützt; er hat meine Pläne und Ausarbeitungen durchweg der eingehendsten Durchsicht unterzogen, dieselben mit mir besprochen und mich auf mangelhafte Stellen aufmerksam gemacht; er hat endlich die gesamten Correcturen der Druckbogen im Verein mit mir erledigt. Hätte ich schon ohne eine solche \NFolio{I}{VIII}Unterstützung z. B. die Anfangskapitel des dritten Abschnitts überhaupt nicht abfassen können, so sind mir meine wiederholten Reisen nach Göttingen in rein ideeller Beziehung noch ungleich wertvoller geworden: stets habe ich mir in der That aus der geistvollen Unterhaltung und Vortragsweise meines hochverehrten Lehrers neue Kraft und neue Begeisterung zum Vorwärtsarbeiten heimgebracht. --- Habe ich mich solcherweise der vollen Teilnahme des Hrn. Klein zu erfreuen gehabt, so darf ich nun auch auf der anderen Seite in seinem Namen hier anführen, dass er das vorliegende Werk als die gelungene Ausführung des lange gehegten Planes anerkennt.

Dem Herrn Verleger bin ich in besonderer Weise zu Danke verpflichtet sowohl wegen der Bereitwilligkeit, mit der er während der Drucklegung auf alle darauf bezüglichen Wünsche einging, als auch der würdigen Ausstattung halber, die er dem Buche gegeben. --- Was endlich den zweiten Band anlangt, so hoffe ich denselben in \(1^1/_2\) bis 2 Jahren nachfolgen lassen zu können.

\Sp{Braunschweig}, den 12\textsuperscript{ten} August 1890.

\Right{\textbf{Robert Fricke.}}
\clearpage\NFolio{I}{IX}\ChapTitle{\SecMark{R1-h2}{Inhalts-Verzeichnis}Inhalts-Verzeichnis.}
\TocPart{Erster Abschnitt.}{Einführung in das Studium der elliptischen Modulfunctionen.}{1-1-0}
\TocChap{Erstes Kapitel.}{Von den Invarianten der biquadratischen binären Form.}{1-1-1}
\TocSec{§ 1.}{Die Form \(f(z_1, z_2)\) und ihre irrationalen Invarianten}{3}{1-1-1-s1}
\TocSec{§ 2.}{Die irrationalen Invarianten \(A\), \(B\), \(C\)}{4}{1-1-1-s2}
\TocSec{§ 3.}{Verhalten der \(A\), \(B\), \(C\) bei Änderung der Factorenfolge von \(f\)}{6}{1-1-1-s3}
\TocSec{§ 4.}{Äquivalenz zweier Formen bei ungeänderter Factorenfolge. Erste kanonische Form von \(f\)}{7}{1-1-1-s4}
\TocSec{§ 5.}{Von der Äquivalenz einer Form \(f\) mit sich selbst}{9}{1-1-1-s5}
\TocSec{§ 6.}{Von der Äquivalenz zweier Formen bei beliebiger Factorenfolge}{11}{1-1-1-s6}
\TocSec{§ 7.}{Die rationalen Invarianten der Form \(f\)}{12}{1-1-1-s7}
\TocSec{§ 8.}{Die rationalen Invarianten in expliciter Form}{13}{1-1-1-s8}
\TocSec{§ 9.}{Die Invarianten \(g_2\), \(g_3\) und die absolute Invariante \(J\)}{15}{1-1-1-s9}
\TocSec{§ 10.}{Die zweite kanonische Form von \(f\)}{16}{1-1-1-s10}
\TocSec{§ 11.}{Geometrisches über die zweite kanonische Form}{17}{1-1-1-s11}
\TocSec{§ 12.}{Die dritte kanonische Form von \(f\)}{18}{1-1-1-s12}
\TocSec{§ 13.}{Weiteres über die dritte kanonische Form. Anschluss an die Theorie der regulären Körper}{20}{1-1-1-s13}
\TocSec{§ 14.}{Normalformen des elliptischen Integrals erster Gattung}{22}{1-1-1-s14}
\TocSec{§ 15.}{Benennung der Normalformen. Geschichtliches}{24}{1-1-1-s15}
\TocChap{Zweites Kapitel.}{Von den Perioden des elliptischen Integrals erster Gattung.}{1-1-2}
\TocSec{§ 1.}{Paare primitiver Perioden des Integrals erster Gattung}{27}{1-1-2-s1}
\TocSec{§ 2.}{Die Perioden als Invarianten. Abhängigkeit von den rationalen Invarianten. Normierung der Perioden}{30}{1-1-2-s2}
\TocSec{§ 3.}{Aufstellung der Differentialgleichung für die normierten Perioden}{33}{1-1-2-s3}
\TocSec{§ 4.}{Fundamentalsätze über die Abhängigkeit der normierten Perioden von \(J\)}{35}{1-1-2-s4}
\TocSec{§ 5.}{Auswahl eines besonderen primitiven Periodenpaares}{37}{1-1-2-s5}
\TocSec{§ 6.}{Zerschneidung der \(J\)-Ebene. Bedeutung der Festsetzungen des vorigen Paragraphen}{39}{1-1-2-s6}
\NFolio{I}{X}\TocSec{§ 7.}{Ansatz für die Umgebung eines singulären Punktes}{41}{1-1-2-s7}
\TocSec{§ 8.}{Vorläufige Bestimmung der Zahlen \(k_1\), \(k_2\)}{43}{1-1-2-s8}
\TocSec{§ 9.}{Durchführung der Untersuchung für den singulären Punkt \(J=0\)}{45}{1-1-2-s9}
\TocSec{§ 10.}{Durchführung der Untersuchung für den singulären Punkt \(J=1\)}{48}{1-1-2-s10}
\TocSec{§ 11.}{Bestimmungen für die Umgebung von \(J=\infty\) und zugehörige Berechnung von \(\Omega_2\)}{50}{1-1-2-s11}
\TocSec{§ 12.}{Berechnung des Grenzwertes von \(\Omega_1\) für \(J=\infty\)}{51}{1-1-2-s12}
\TocSec{§ 13.}{Erledigung des singulären Punktes \(J=\infty\). Historische Bemerkungen}{55}{1-1-2-s13}
\TocSec{§ 14.}{Verzweigung der Perioden \(\omega_1\), \(\omega_2\) über der \(J\)-Ebene}{57}{1-1-2-s14}
\TocSec{§ 15.}{Der Periodenquotient \(\omega\) als Function von \(J\)}{59}{1-1-2-s15}
\TocSec{§ 16.}{Differentialgleichung dritter Ordnung für \(\omega(J)\). Die \(s\)-Functionen}{62}{1-1-2-s16}
\TocChap{Drittes Kapitel.}{Über gewisse conforme Abbildungen und die aus ihnen entspringenden Dreiecksfunctionen.}{1-1-3}
\TocSec{§ 1.}{Ersatz vorkommender Riemann'scher Flächen durch einfachere Figuren}{65}{1-1-3-s1}
\TocSec{§ 2.}{Figur zur Darstellung des Zusammenhanges zwischen \(\lambda\) und \(J\)}{69}{1-1-3-s2}
\TocSec{§ 3.}{Übertragung der \(\lambda\)-Ebene auf die Kugeloberfläche}{71}{1-1-3-s3}
\TocSec{§ 4.}{Rückbeziehung auf das zweite Kapitel}{73}{1-1-3-s4}
\TocSec{§ 5.}{Figuren zur Erläuterung des Zusammenhanges zwischen \(\mu\) und \(J\)}{74}{1-1-3-s5}
\TocSec{§ 6.}{Von der Beziehung eines Kreisbogendreiecks auf die Halbebene von \(J\)}{76}{1-1-3-s6}
\TocSec{§ 7.}{Beziehung von \(\lambda\) zu \(\mu\) durch Figuren erläutert}{80}{1-1-3-s7}
\TocSec{§ 8.}{Die Kreisverwandtschaft. Sätze über Kreisbogendreiecke}{82}{1-1-3-s8}
\TocSec{§ 9.}{Von der Symmetrie bezüglich eines Kreises}{85}{1-1-3-s9}
\TocSec{§ 10.}{Das Symmetriegesetz. Directe und indirecte Kreisverwandtschaft}{88}{1-1-3-s10}
\TocSec{§ 11.}{Bedeutung des Symmetriegesetzes für die Function \(\mu(J)\)}{90}{1-1-3-s11}
\TocSec{§ 12.}{Allgemeine Erörterung der functionentheoretischen Bedeutung des Symmetriegesetzes}{92}{1-1-3-s12}
\TocSec{§ 13.}{Begriffsbestimmung und Fundamentaleigenschaften der Dreiecks- oder \(s\)-Functionen}{93}{1-1-3-s13}
\TocSec{§ 14.}{Reihenentwicklungen für einen Zweig der \(s\)-Function}{94}{1-1-3-s14}
\TocSec{§ 15.}{Differentialgleichung dritter Ordnung für die \(s\)-Function}{96}{1-1-3-s15}
\TocSec{§ 16.}{Zusammenstellung früher bereits vorgekommener \(s\)-Functionen}{98}{1-1-3-s16}
\TocSec{§ 17.}{Arteinteilung der Dreiecksfunctionen}{102}{1-1-3-s17}
\TocSec{§ 18.}{Die \(s\)-Functionen erster Art}{103}{1-1-3-s18}
\TocSec{§ 19.}{Die \(s\)-Functionen zweiter Art}{106}{1-1-3-s19}
\TocSec{§ 20.}{Die \(s\)-Functionen dritter Art}{108}{1-1-3-s20}
\TocSec{§ 21.}{Die zu \(\omega(\lambda)\) und \(\omega(J)\) gehörigen Dreiecksfiguren}{110}{1-1-3-s21}
\TocChap{Viertes Kapitel.}{Entwicklung der Begriffsbestimmungen und Grundprobleme einer Theorie der elliptischen Modulfunctionen.}{1-1-4}
\TocSec{§ 1.}{Die Legendre'sche Relation}{116}{1-1-4-s1}
\TocSec{§ 2.}{Die rationalen Invarianten \(g_2\), \(g_3\), \(\Delta\) als Functionen der Perioden \(\omega_1\), \(\omega_2\)}{117}{1-1-4-s2}
\TocSec{§ 3.}{Functionaldeterminanten der Formen \(g_2\), \(g_3\), \(\Delta\)}{118}{1-1-4-s3}
\TocSec{§ 4.}{Die Perioden des Integrals zweiter Gattung als Functionen von \(\omega_1\), \(\omega_2\)}{121}{1-1-4-s4}
\TocSec{§ 5.}{Berechnung der Hesse'schen Determinante \(H(\log \Delta)\)}{122}{1-1-4-s5}
\NFolio{I}{XI}\TocSec{§ 6.}{Abbildungen, durch \(\omega(J)\) und \(\zeta(J)\) vermittelt. Ikosaeder- und Modulgleichung}{124}{1-1-4-s6}
\TocSec{§ 7.}{Formentheoretischer Vergleich der Ikosaeder- und der Modulgleichung}{125}{1-1-4-s7}
\TocSec{§ 8.}{Weiterer Vergleich der Ikosaeder- und Modulformen}{127}{1-1-4-s8}
\TocSec{§ 9.}{Analogie in der functionentheoretischen Behandlung der beiderseitigen Formenprobleme}{130}{1-1-4-s9}
\TocSec{§ 10.}{Über algebraische Gleichungen mit einem variabelen Parameter}{131}{1-1-4-s10}
\TocSec{§ 11.}{Übertragung algebraischer Begriffe auf transcendente Gleichungen}{133}{1-1-4-s11}
\TocSec{§ 12.}{Gruppentheoretischer Vergleich der Ikosaeder- und Modulgleichung}{135}{1-1-4-s12}
\TocSec{§ 13.}{Formulierung der allgemeinen Fundamentalaufgabe}{137}{1-1-4-s13}
\TocSec{§ 14.}{Das gruppentheoretische Grundproblem}{139}{1-1-4-s14}
\TocSec{§ 15.}{Das functionentheoretische Grundproblem}{141}{1-1-4-s15}
\TocSec{§ 16.}{Die elliptischen Modulformen}{143}{1-1-4-s16}
\TocChap{Fünftes Kapitel.}{Analytische Darstellungen für doppeltperiodische Functionen und Modulformen.}{1-1-5}
\TocSec{§ 1.}{Abweichungen in der Bezeichnungsweise}{145}{1-1-5-s1}
\TocSec{§ 2.}{Die Functionen \(\wp(u)\) und \(\wp'(u)\). Doppeltperiodische Functionen}{147}{1-1-5-s2}
\TocSec{§ 3.}{Analytische Darstellungen für die Functionen \(\wp(u)\), \(\wp'(u)\)}{149}{1-1-5-s3}
\TocSec{§ 4.}{Doppelt unendliche Reihen für \(g_2\) und \(g_3\)}{151}{1-1-5-s4}
\TocSec{§ 5.}{Einfach unendliche Reihen für \(g_2\), \(g_3\) und die Perioden \(\eta_1\), \(\eta_2\)}{152}{1-1-5-s5}
\TocSec{§ 6.}{Productdarstellung der Discriminante \(\Delta\). Die Modulgleichung in expliciter Form}{153}{1-1-5-s6}
\TocSec{§ 7.}{Die Function \(\sigma(u\,|\,\omega_1, \omega_2)\)}{155}{1-1-5-s7}
\TocSec{§ 8.}{Productdarstellung der \(\sigma\)-Function}{156}{1-1-5-s8}
\TocSec{§ 9.}{Darstellung doppeltperiodischer Functionen durch \(\sigma(u)\)}{157}{1-1-5-s9}
\TocSec{§ 10.}{Die Functionen \(\sigma_{\lambda, \mu}(u\,|\,\omega_1, \omega_2)\)}{158}{1-1-5-s10}
\TocSec{§ 11.}{Übergang zu den \(\vartheta\)-Functionen}{159}{1-1-5-s11}

\TocPart{Zweiter Abschnitt.}{Behandlung des gruppentheoretischen Grundproblems.}{1-2-0}
\TocChap{Erstes Kapitel.}{Von den linearen Substitutionen einer Variabelen und ihrer geometrischen Deutung.}{1-2-1}
\TocSec{§ 1.}{Arteinteilung der linearen Substitutionen einer Veränderlichen}{163}{1-2-1-s1}
\TocSec{§ 2.}{Geometrische Deutung der Substitutionen mit getrennt liegenden Fixpunkten für besondere Lage der letzteren}{165}{1-2-1-s2}
\TocSec{§ 3.}{Projection der erhaltenen Figuren auf die Kugeloberfläche}{169}{1-2-1-s3}
\TocSec{§ 4.}{Bahncurven und Niveaulinien bei allgemeiner Lage der Fixpunkte}{170}{1-2-1-s4}
\NFolio{I}{XII}\TocSec{§ 5.}{Erledigung der parabolischen Substitutionen}{172}{1-2-1-s5}
\TocSec{§ 6.}{Über die bei den \(s\)-Functionen erster und zweiter Art auftretenden Substitutionen}{175}{1-2-1-s6}
\TocSec{§ 7.}{Die Substitutionen der \(s\)-Function \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{7}; J\right)\)}{177}{1-2-1-s7}
\TocSec{§ 8.}{Die Arten der Modulsubstitutionen, aus der Modulteilung entnommen}{179}{1-2-1-s8}
\TocSec{§ 9.}{Eine vorläufige arithmetische Betrachtung der Modulsubstitutionen}{181}{1-2-1-s9}
\TocSec{§ 10.}{Die Begriffe der Äquivalenz und des Fundamentalbereichs für eine Gruppe linearer Substitutionen}{183}{1-2-1-s10}
\TocSec{§ 11.}{Gestalt des Fundamentalbereiches einer cyclischen Gruppe im hyperbolischen und parabolischen Falle}{186}{1-2-1-s11}
\TocSec{§ 12.}{Fortsetzung: Fall einer elliptischen Substitution \(V\). Willkür der Gestalt des Fundamentalbereiches einer cyclischen Gruppe}{189}{1-2-1-s12}
\TocSec{§ 13.}{Besondere Ausführungen für die elliptischen Modulsubstitutionen}{192}{1-2-1-s13}
\TocSec{§ 14.}{Festsetzungen für die parabolischen und hyperbolischen Modulsubstitutionen}{194}{1-2-1-s14}
\TocSec{§ 15.}{Von den Substitutionen einer Veränderlichen \(z\), welche indirecte Kreisverwandtschaften bedeuten}{196}{1-2-1-s15}
\TocSec{§ 16.}{Erweiterung einer cyclischen Gruppe nicht-loxodromischer Substitutionen erster Art durch zugehörige Spiegelungen}{200}{1-2-1-s16}
\TocSec{§ 17.}{Fundamentalbereiche für die zuletzt betrachteten erweiterten Gruppen}{203}{1-2-1-s17}
\TocChap{Zweites Kapitel.}{Von der Modulgruppe und der ihr entsprechenden Teilung der \(\omega\)-Halbebene.}{1-2-2}
\TocSec{§ 1.}{Vorläufige Angaben über den Fundamentalbereich der Modulgruppe}{208}{1-2-2-s1}
\TocSec{§ 2.}{Näheres über den Fundamentalbereich. Negativer Teil des Nachweises}{211}{1-2-2-s2}
\TocSec{§ 3.}{Fortsetzung: Positiver Teil des Nachweises}{212}{1-2-2-s3}
\TocSec{§ 4.}{Einfach und mehrfach äquivalente Punkte}{216}{1-2-2-s4}
\TocSec{§ 5.}{Die Substitutionen \(S\) und \(T\) als Erzeugende der Modulgruppe}{218}{1-2-2-s5}
\TocSec{§ 6.}{Überdeckung der \(\omega\)-Halbebene mit äquivalenten Kreisbogendreiecken der Winkel \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), 0}{220}{1-2-2-s6}
\TocSec{§ 7.}{Erweiterung der Modulgruppe durch Spiegelungen}{223}{1-2-2-s7}
\TocSec{§ 8.}{Der Fundamentalbereich der erweiterten Modulgruppe}{227}{1-2-2-s8}
\TocSec{§ 9.}{Vergleich der Fundamentalbereiche der ursprünglichen und erweiterten Modulgruppe}{230}{1-2-2-s9}
\TocSec{§ 10.}{Die erzeugenden Operationen der erweiterten Modulgruppe}{232}{1-2-2-s10}
\TocSec{§ 11.}{Transformation der Modulteilung in sich. Die rationalen reellen Punkte}{234}{1-2-2-s11}
\TocSec{§ 12.}{Projection der Modulteilung in eine geradlinige Dreiecksfigur}{239}{1-2-2-s12}
\NFolio{I}{XIII}\TocChap{Drittes Kapitel.}{Von den ganzzahligen binären quadratischen Formen und der Gleichberechtigung der Modulsubstitutionen.}{1-2-3}
\TocSec{§ 1.}{Benennung der quadratischen Formen}{243}{1-2-3-s1}
\TocSec{§ 2.}{Von der Äquivalenz der quadratischen Formen}{244}{1-2-3-s2}
\TocSec{§ 3.}{Repräsentation und Reduction der Formen negativer Determinante}{246}{1-2-3-s3}
\TocSec{§ 4.}{Zahl der Substitutionen, welche die Äquivalenz zweier Formen negativer Determinante vermitteln}{247}{1-2-3-s4}
\TocSec{§ 5.}{Kennzeichen reducierter Formen. Endlichkeit der Classenanzahl}{248}{1-2-3-s5}
\TocSec{§ 6.}{Repräsentation der Formen positiver Determinante}{250}{1-2-3-s6}
\TocSec{§ 7.}{Ansatz zur Transformation einer Form positiver Determinante in sich}{252}{1-2-3-s7}
\TocSec{§ 8.}{Bericht über die Pell'sche Gleichung}{253}{1-2-3-s8}
\TocSec{§ 9.}{Herstellung aller Substitutionen, die eine Form positiver Determinante in sich transformieren}{255}{1-2-3-s9}
\TocSec{§ 10.}{Lage des eine Form positiver Determinante repräsentierenden Halbkreises in der \(\omega\)-Halbebene}{256}{1-2-3-s10}
\TocSec{§ 11.}{Von den reducierten Formen und ihren Perioden. Erledigung des Äquivalenzproblems}{258}{1-2-3-s11}
\TocSec{§ 12.}{Kennzeichen reducierter Formen. Endlichkeit der Classenanzahl}{259}{1-2-3-s12}
\TocSec{§ 13.}{Existenzbeweis für die kleinste positive Lösung der Pell'schen Gleichung}{260}{1-2-3-s13}
\TocSec{§ 14.}{Transformation der Modulsubstitutionen}{261}{1-2-3-s14}
\TocSec{§ 15.}{Gleichberechtigung im elliptischen und parabolischen Falle}{263}{1-2-3-s15}
\TocSec{§ 16.}{Gleichberechtigung hyperbolischer Substitutionen}{265}{1-2-3-s16}
\TocSec{§ 17.}{Gleichberechtigung der cyclischen Untergruppen der Modulgruppe}{268}{1-2-3-s17}
\TocChap{Viertes Kapitel.}{Besprechung einer besonderen in der Modulgruppe enthaltenen Untergruppe.}{1-2-4}
\TocSec{§ 1.}{Definition der Untergruppen \(\Gamma'\) und \(\overline{\Gamma}'\)}{270}{1-2-4-s1}
\TocSec{§ 2.}{Der Fundamentalbereich für \(\overline{\Gamma}'\)}{272}{1-2-4-s2}
\TocSec{§ 3.}{Die Erzeugenden von \(\overline{\Gamma}'\) und \(\Gamma'\)}{275}{1-2-4-s3}
\TocSec{§ 4.}{Der einfachste Fundamentalbereich für \(\Gamma'\)}{276}{1-2-4-s4}
\TocSec{§ 5.}{Ansatz zur Rückbeziehung der Untergruppe \(\Gamma'\) auf die Gesamtgruppe \(\Gamma\)}{278}{1-2-4-s5}
\TocSec{§ 6.}{Repräsentantensystem und Index für die Untergruppe \(\Gamma'\). Bezeichnung \(\Gamma_6\) statt \(\Gamma'\)}{282}{1-2-4-s6}
\TocSec{§ 7.}{Die \(\Gamma_6\) als ausgezeichnete Untergruppe}{284}{1-2-4-s7}
\TocSec{§ 8.}{Endliche Gruppe \(G_6\), der \(\Gamma_6\) entsprechend. Die \(\Gamma_2\) und die drei gleichberechtigten \(\Gamma_3\)}{285}{1-2-4-s8}
\TocSec{§ 9.}{Die Fundamentalbereiche \(F_3\) der gleichberechtigten \(\Gamma_3\)}{289}{1-2-4-s9}
\TocSec{§ 10.}{Erneute Betrachtung des Fundamentalbereichs \(F_6\) der Untergruppe \(\Gamma_6\)}{292}{1-2-4-s10}
\TocSec{§ 11.}{Zusammenlegung des Fundamentalbereichs \(F_6\) zur diedrisch geteilten Kugel. Beziehung der Diederteilung auf die Modulteilung}{294}{1-2-4-s11}
\TocSec{§ 12.}{Deutung der Gruppe \(G_6\) an der diedrisch geteilten Kugel. Regularität des Fundamentalbereichs \(F_6\)}{297}{1-2-4-s12}
\NFolio{I}{XIV}\TocSec{§ 13.}{Zusammenbiegung der Fundamentalbereiche \(F_3\) zu einfach bedeckten Ebenen. Irregularität der \(F_3\)}{299}{1-2-4-s13}
\TocSec{§ 14.}{Die Symmetrie der Bereiche \(F_3\). Der regulär-symmetrische Bereich \(F_6\)}{303}{1-2-4-s14}
\TocSec{§ 15.}{Vorläufige Bemerkungen über die functionentheoretische Bedeutung der Untergruppe \(\Gamma_6\)}{305}{1-2-4-s15}
\TocChap{Fünftes Kapitel.}{Allgemeiner Ansatz für die Behandlung der Untergruppen der Modulgruppe.}{1-2-5}
\TocSec{§ 1.}{Index und Repräsentantensystem einer gegebenen Untergruppe \(\Gamma_\mu\)}{308}{1-2-5-s1}
\TocSec{§ 2.}{Fundamentalbereich \(F_\mu\) für die vorliegende Untergruppe \(\Gamma_\mu\)}{310}{1-2-5-s2}
\TocSec{§ 3.}{Überdeckung der \(\omega\)-Halbebene mit Polygonen, die der Untergruppe \(\Gamma_\mu\) entsprechen. Erzeugung der \(\Gamma_\mu\)}{314}{1-2-5-s3}
\TocSec{§ 4.}{Transformation von Untergruppen. Gleichberechtigte und ausgezeichnete Untergruppen}{315}{1-2-5-s4}
\TocSec{§ 5.}{Von den Fundamentalpolygonen gleichberechtigter und ausgezeichneter Untergruppen}{318}{1-2-5-s5}
\TocSec{§ 6.}{Von den endlichen Gruppen \(G_\mu\) und \(G_{2\mu}\), welche einer ausgezeichneten Untergruppe \(\Gamma_\mu\) entsprechen}{320}{1-2-5-s6}
\TocSec{§ 7.}{Allgemeine Gesichtspunkte für die Zerlegung der Gruppen \(G_\mu\) in ihre Untergruppen}{322}{1-2-5-s7}
\TocSec{§ 8.}{Bedeutung des vorigen Paragraphen für das gruppentheoretische Grundproblem. Planmässige Erledigung des letzteren}{325}{1-2-5-s8}
\TocSec{§ 9.}{Zusammenbiegung des Fundamentalbereichs einer Untergruppe \(\Gamma_\mu\) zur geschlossenen Fläche. Geschlecht \(p\) einer Untergruppe \(\Gamma_\mu\)}{328}{1-2-5-s9}
\TocSec{§ 10.}{Besondere Ausführungen für die ausgezeichneten Untergruppen \(\Gamma_\mu\). Regularität und Symmetrie der zugehörigen Flächen \(F_\mu\)}{333}{1-2-5-s10}
\TocSec{§ 11.}{Teilweise Regularität oder Symmetrie der Flächen \(F_\mu\) bei relativ ausgezeichneten Untergruppen \(\Gamma_\mu\)}{337}{1-2-5-s11}
\TocSec{§ 12.}{Berechnung des Geschlechts \(p\) einer Untergruppe. Diophantische Gleichung für ausgezeichnete Untergruppen}{339}{1-2-5-s12}
\TocChap{Sechstes Kapitel.}{Definition sämtlicher Untergruppen der Modulgruppe durch die Flächen \(F_\mu\).}{1-2-6}
\TocSec{§ 1.}{Methode, durch Flächen \(F_\mu\) Untergruppen zu definieren: Der Verzweigungssatz}{344}{1-2-6-s1}
\TocSec{§ 2.}{Beziehung der geteilten Fläche \(F_\mu\) auf die \(\omega\)-Halbebene}{346}{1-2-6-s2}
\TocSec{§ 3.}{Ausbreitung der Fläche \(F_\mu\) in die \(\omega\)-Halbebene. Beweis des Verzweigungssatzes}{349}{1-2-6-s3}
\TocSec{§ 4.}{Die Kugelnetze der regulären Körper und die ausgezeichneten Untergruppen \(\Gamma_\mu\) vom Geschlechte \(p=0\)}{353}{1-2-6-s4}
\NFolio{I}{XV}\TocSec{§ 5.}{Die den Functionen \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right)\) entsprechenden Untergruppen \(\Gamma_{\{n\}}\)}{356}{1-2-6-s5}
\TocSec{§ 6.}{Bedeutung der \(\Gamma_{\{n\}}\). Classeneinteilung der Untergruppen}{360}{1-2-6-s6}
\TocSec{§ 7.}{Besprechung einer ausgezeichneten \(\Gamma_{72}\) der sechsten Classe}{364}{1-2-6-s7}
\TocSec{§ 8.}{Definition einer ausgezeichneten \(\Gamma_{168}\) der siebenten Classe}{369}{1-2-6-s8}
\TocSec{§ 9.}{Die endliche Gruppe \(G_{168}\). Untergruppen \(G_7\) und \(G_{21}\) der \(G_{168}\)}{374}{1-2-6-s9}
\TocSec{§ 10.}{Die 28 Symmetrielinien der \(F_{168}\). Untergruppen \(G_3\) und \(G_6\) der \(G_{168}\)}{376}{1-2-6-s10}
\TocSec{§ 11.}{Die 21 kürzesten Linien der \(F_{168}\). Untergruppen \(G_8\), \(G_4\), \(G_2\) der \(G_{168}\)}{379}{1-2-6-s11}
\TocSec{§ 12.}{Die Vierergruppen \(G_4\) und die Oktaedergruppen \(G_{24}\) in der \(G_{168}\)}{382}{1-2-6-s12}
\TocChap{Siebentes Kapitel.}{Von den in der Modulgruppe enthaltenen Congruenzgruppen der \(n^{\text{ten}}\) Stufe.}{1-2-7}
\TocSec{§ 1.}{Die Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe}{387}{1-2-7-s1}
\TocSec{§ 2.}{Die Modulsubstitutionen mod. \(n\) betrachtet. Die zur \(\Gamma_{\mu(n)}\) gehörende Gruppe \(G_{\mu(n)}\)}{389}{1-2-7-s2}
\TocSec{§ 3.}{Die homogenen Substitutionen und ihre Gruppen}{392}{1-2-7-s3}
\TocSec{§ 4.}{Berechnung des Index \(\mu(n)\) der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe}{395}{1-2-7-s4}
\TocSec{§ 5.}{Die Hauptcongruenzgruppen des vorigen Kapitels}{397}{1-2-7-s5}
\TocSec{§ 6.}{Allgemeines über Congruenzgruppen \(n^{\text{ter}}\) Stufe}{399}{1-2-7-s6}
\TocSec{§ 7.}{Über ein wichtiges Princip der Gruppentheorie}{402}{1-2-7-s7}
\TocSec{§ 8.}{Erläuterung dieses Princips durch die \(G_{72}\) der 6\textsuperscript{ten} Stufe}{406}{1-2-7-s8}
\TocSec{§ 9.}{Reduction des Problems der Zerlegung der Gruppen \(G_{\mu(n)}\). Historisches}{409}{1-2-7-s9}
\TocSec{§ 10.}{Das Verzweigungsschema ausgezeichneter Congruenzgruppen}{412}{1-2-7-s10}
\TocSec{§ 11.}{Congruenzcharakter der Untergruppen \(n^{\text{ter}}\) Classe. Tragweite der Congruenzgruppen}{416}{1-2-7-s11}
\TocChap{Achtes Kapitel.}{Die cyclischen Untergruppen in den zur Primzahlstufe \(q\) gehörenden Gruppen \(G_{\frac{q(q^2-1)}{2}}\), \(G_{q(q^2-1)}\) und \(\overline{G}_{q(q^2-1)}\).}{1-2-8}
\TocSec{§ 1.}{Die Galois'schen imaginären Zahlen}{420}{1-2-8-s1}
\TocSec{§ 2.}{Imaginäre Gestalt der Gruppe \(G_{\frac{q(q^2-1)}{2}}\)}{424}{1-2-8-s2}
\TocSec{§ 3.}{Die cyclischen Untergruppen \(G_q\) der Ordnung \(q\)}{427}{1-2-8-s3}
\TocSec{§ 4.}{Die cyclischen Untergruppen \(G_{\frac{q-1}{2}}\) der Ordnung \(\frac{q-1}{2}\)}{428}{1-2-8-s4}
\TocSec{§ 5.}{Die cyclischen Untergruppen \(G_{\frac{q+1}{2}}\) der Ordnung \(\frac{q+1}{2}\)}{432}{1-2-8-s5}
\TocSec{§ 6.}{Gesamtheit der cyclischen Untergruppen. Bezugnahme auf die Fläche \(F_{\frac{q(q^2-1)}{2}}\)}{434}{1-2-8-s6}
\TocSec{§ 7.}{Die cyclischen Untergruppen der homogenen \(G_{q(q^2-1)}\)}{438}{1-2-8-s7}
\TocSec{§ 8.}{Cyclische Untergruppen der \(\overline{G}_{q(q^2-1)}\) für den Fall \(q=4h+1\)}{440}{1-2-8-s8}
\NFolio{I}{XVI}\TocSec{§ 9.}{Cyclische Untergruppen der \(\overline{G}_{q(q^2-1)}\) für den Fall \(q=4h-1\)}{445}{1-2-8-s9}
\TocSec{§ 10.}{Die symmetrischen Umformungen der Fläche \(F_{\frac{q(q^2-1)}{2}}\) in sich}{446}{1-2-8-s10}
\TocChap{Neuntes Kapitel.}{Aufzählung aller nicht-cyclischen Untergruppen der zur Primzahlstufe \(q\) gehörenden Gruppe \(G_{\frac{q(q^2-1)}{2}}\).}{1-2-9}
\TocSec{§ 1.}{Von den erzeugenden Substitutionen der zu einer beliebigen Zahl \(n\) gehörenden Gruppe \(G_{\{n\}}\)}{452}{1-2-9-s1}
\TocSec{§ 2.}{Der Dyck'sche Satz über die Erzeugung der mit \(G_{\{n\}}\) holoedrisch isomorphen Gruppen}{455}{1-2-9-s2}
\TocSec{§ 3.}{Untergruppen, an denen sich eine cyclische \(G_q\) beteiligt}{457}{1-2-9-s3}
\TocSec{§ 4.}{Die halbmetacyclischen Untergruppen bei beliebiger Stufenzahl \(n\)}{460}{1-2-9-s4}
\TocSec{§ 5.}{Zerlegung der Fläche \(F_{\frac{q(q^2-1)}{2}}\) in \(\frac{q-1}{2}\) Polygonkränze}{462}{1-2-9-s5}
\TocSec{§ 6.}{Die Untergruppen vom Diedertypus}{465}{1-2-9-s6}
\TocSec{§ 7.}{Zusammensetzung der Polygonkränze zur Fläche}{468}{1-2-9-s7}
\TocSec{§ 8.}{Die Untergruppen vom Vierertypus}{471}{1-2-9-s8}
\TocSec{§ 9.}{Die Untergruppen vom Tetraeder- und Oktaedertypus}{476}{1-2-9-s9}
\TocSec{§ 10.}{Aufstellung und Abzählung der Untergruppen vom Ikosaedertypus}{479}{1-2-9-s10}
\TocSec{§ 11.}{Bedingungsgleichungen für die Ordnung einer Untergruppe von \(G_{\frac{q(q^2-1)}{2}}\)}{483}{1-2-9-s11}
\TocSec{§ 12.}{Beweis für die Vollständigkeit der gegebenen Zerlegung von \(G_{\frac{q(q^2-1)}{2}}\)}{485}{1-2-9-s12}
\TocSec{§ 13.}{Einfachheit der \(G_{\frac{q(q^2-1)}{2}}\). Der Galois'sche Satz. Schlussbemerkungen}{488}{1-2-9-s13}

\TocPart{Dritter Abschnitt.}{Behandlung des functionentheoretischen Grundproblems.}{1-3-0}
\TocChap{Erstes Kapitel.}{Grundlegung von Riemann's Theorie der algebraischen Functionen und ihrer Integrale.}{1-3-1}
\TocSec{§ 1.}{Die mehrblättrige Riemann'sche Fläche \(F_n\) über einer Ebene}{493}{1-3-1-s1}
\TocSec{§ 2.}{Die algebraischen Functionen der betrachteten Fläche \(F_n\)}{496}{1-3-1-s2}
\TocSec{§ 3.}{Die Integrale der Fläche \(F_n\)}{500}{1-3-1-s3}
\TocSec{§ 4.}{Die Potentiale der Fläche \(F_n\)}{504}{1-3-1-s4}
\TocSec{§ 5.}{Formulierung des Existenztheorems bei beliebig gegebener Fläche \(F_n\). Plan des Beweises}{508}{1-3-1-s5}
\TocSec{§ 6.}{Lösung der Randwertaufgabe für kreisförmige Bereiche}{512}{1-3-1-s6}
\TocSec{§ 7.}{Beschreibung der Combinationsmethode in einem speciellen Falle}{514}{1-3-1-s7}
\TocSec{§ 8.}{Herstellung der Potentiale dritter und erster Gattung}{518}{1-3-1-s8}
\NFolio{I}{XVII}\TocSec{§ 9.}{Hülfssätze über Potentiale und Integrale erster Gattung}{523}{1-3-1-s9}
\TocSec{§ 10.}{Die \(2p\) Potentiale und die \(p\) Integrale erster Gattung der \(F_n\)}{525}{1-3-1-s10}
\TocSec{§ 11.}{Die \(p\) Normalintegrale erster Gattung der \(F_n\)}{528}{1-3-1-s11}
\TocSec{§ 12.}{Die Integrale, insbesondere Normalintegrale 2\textsuperscript{ter} Gattung der \(F_n\)}{530}{1-3-1-s12}
\TocChap{Zweites Kapitel.}{Weiterführung von Riemann's Theorie der algebraischen Functionen.}{1-3-2}
\TocSec{§ 1.}{Die algebraischen Functionen auf einer \(F_n\) des Geschlechtes \(p=0\)}{533}{1-3-2-s1}
\TocSec{§ 2.}{Die algebraischen Functionen auf einer \(F_n\) des Geschlechtes \(p=1\)}{536}{1-3-2-s2}
\TocSec{§ 3.}{Die algebraischen Functionen auf einer \(F_n\) beliebigen Geschlechtes}{540}{1-3-2-s3}
\TocSec{§ 4.}{Die Functionen \(\varphi\) auf einer \(F_n\) von höherem Geschlechte}{543}{1-3-2-s4}
\TocSec{§ 5.}{Der Riemann-Roch'sche Satz}{546}{1-3-2-s5}
\TocSec{§ 6.}{Ausdehnung des Riemann-Roch'schen Satzes auf \(p=0\) und \(p=1\). Eine besondere Anwendung desselben bei \(p>1\)}{549}{1-3-2-s6}
\TocSec{§ 7.}{Der Brill-Nöther'sche Reciprocitätssatz. Die Specialfunctionen}{551}{1-3-2-s7}
\TocSec{§ 8.}{Einführung der Sprechweise der analytischen Geometrie}{556}{1-3-2-s8}
\TocSec{§ 9.}{Die Curven des Raumes \(R_\nu\) von \(\nu\) Dimensionen}{558}{1-3-2-s9}
\TocSec{§ 10.}{Die äquivalenten Punktsysteme. Homogene Coordinaten. Die projective Auffassung}{561}{1-3-2-s10}
\TocSec{§ 11.}{Von den Normalcurven \(C_m\)}{564}{1-3-2-s11}
\TocSec{§ 12.}{Die rationalen und die elliptischen Normalcurven insbesondere}{566}{1-3-2-s12}
\TocSec{§ 13.}{Die Fälle \(p>1\): Die Normalcurve der \(\varphi\)}{569}{1-3-2-s13}
\TocSec{§ 14.}{Die Fälle \(p>1\): Der hyperelliptische Fall}{571}{1-3-2-s14}
\TocChap{Drittes Kapitel.}{Allgemeine Auflösung des functionentheoretischen Grundproblems.}{1-3-3}
\TocSec{§ 1.}{Umwandlung der Polygone bez. der geschlossenen Flächen \(F_\mu\) in Riemann'sche Flächen}{574}{1-3-3-s1}
\TocSec{§ 2.}{Die Functionen \(\omega(J)\) und \(s(J)\) auf der Riemann'schen Fläche \(F_\mu\)}{577}{1-3-3-s2}
\TocSec{§ 3.}{Die Functionen der \(F_\mu^{(J)}\) in Abhängigkeit von \(\omega\) betrachtet}{582}{1-3-3-s3}
\TocSec{§ 4.}{Charakter der \(z(\omega)\), \(j(\omega)\) als der für die \(\Gamma_\mu\) gesuchten Modulfunctionen}{585}{1-3-3-s4}
\TocSec{§ 5.}{Die vollen Modulsysteme der \(\Gamma_\mu\) und die zugehörigen Resolventen der Modulgleichung}{589}{1-3-3-s5}
\TocSec{§ 6.}{Allgemeine Erörterung über die symmetrischen Untergruppen}{593}{1-3-3-s6}
\TocSec{§ 7.}{Hauptmoduln und Modulsysteme symmetrischer Untergruppen}{595}{1-3-3-s7}
\TocSec{§ 8.}{Die Moduln gleichberechtigter und ausgezeichneter Untergruppen}{599}{1-3-3-s8}
\TocSec{§ 9.}{Besondere Ausführungen über die ausgezeichneten Untergruppen}{602}{1-3-3-s9}
\TocSec{§ 10.}{Die Galois'schen Probleme und ihre Resolventen}{607}{1-3-3-s10}
\TocChap{Viertes Kapitel.}{Die zu den ausgezeichneten Untergruppen des Geschlechtes \(p=0\) gehörenden Modulfunctionen.}{1-3-4}
\TocSec{§ 1.}{Erledigung der Stufen 1--5. Fixierung der Galois'schen Hauptmoduln}{612}{1-3-4-s1}
\TocSec{§ 2.}{Einführung der zu den Galois'schen Hauptmoduln gehörenden Modulformen}{615}{1-3-4-s2}
\NFolio{I}{XVIII}\TocSec{§ 3.}{Endgültige Fixierung der Modulformen \(\lambda_1\), \(\lambda_2\) u. s. w.}{618}{1-3-4-s3}
\TocSec{§ 4.}{Beziehungen von \(g_2\), \(g_3\) zu den \(\lambda_1\), \(\lambda_2\) etc. Die Formenprobleme}{620}{1-3-4-s4}
\TocSec{§ 5.}{Die eindeutigen Modulformen \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\) und \(\sqrt[12]{\Delta}\)}{623}{1-3-4-s5}
\TocSec{§ 6.}{Die zu den \(\lambda_1\), \(\lambda_2\) etc. gehörenden homogenen Gruppen}{628}{1-3-4-s6}
\TocSec{§ 7.}{Die sechs Gruppen \(\Gamma_6\) der fünften Stufe und die zugehörige \(F_6\)}{634}{1-3-4-s7}
\TocSec{§ 8.}{Aufstellung der Resolvente sechsten Grades}{636}{1-3-4-s8}
\TocSec{§ 9.}{Näheres über die Resolvente sechsten Grades}{641}{1-3-4-s9}
\TocSec{§ 10.}{Das Modulsystem der \(\mathsf{A}_\gamma\). Affect der Resolvente sechsten Grades}{643}{1-3-4-s10}
\TocSec{§ 11.}{Die fünf Gruppen \(\Gamma_5\) der fünften Stufe und die zugehörige \(F_5\)}{646}{1-3-4-s11}
\TocSec{§ 12.}{Aufstellung der Resolvente fünften Grades}{648}{1-3-4-s12}
\TocChap{Fünftes Kapitel.}{Über Modulfunctionen, die sich aus den Galois'schen Hauptmoduln herstellen lassen.}{1-3-5}
\TocSec{§ 1.}{Die hyperelliptischen Fälle \(\Gamma_{48}\) und \(\Gamma_{120}\)}{651}{1-3-5-s1}
\TocSec{§ 2.}{Die eindeutigen Modulfunctionen \(\sqrt[n]{\lambda}\), \(\sqrt[n]{1-\lambda}\) etc.}{656}{1-3-5-s2}
\TocSec{§ 3.}{Die unter den Grössen \(\sqrt[n]{\lambda}\) etc. enthaltenen Congruenzmoduln}{659}{1-3-5-s3}
\TocSec{§ 4.}{Besondere Untersuchung der Congruenzmoduln \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1-\lambda}\)}{663}{1-3-5-s4}
\TocSec{§ 5.}{Verhalten von \(\varphi\), \(\psi\), \(\chi\) gegenüber beliebigen Modulsubstitutionen}{667}{1-3-5-s5}
\TocSec{§ 6.}{Zusammenstellung weiterer Congruenzmoduln}{670}{1-3-5-s6}
\TocSec{§ 7.}{Galois'sche Systeme der Stufen 6, 8, 9, 16}{676}{1-3-5-s7}
\TocSec{§ 8.}{Aufstellung einiger Congruenzgruppen sechster Stufe}{679}{1-3-5-s8}
\TocSec{§ 9.}{Die Congruenzmoduln sechster Stufe \(x(\omega)\) und \(y(\omega)\)}{682}{1-3-5-s9}
\TocSec{§ 10.}{Die 72 Transformationen der \(C_3\) in sich. Geometrische Sätze}{686}{1-3-5-s10}
\TocSec{§ 11.}{Die Moduln \(\sqrt[3]{\lambda(\lambda-1)}\), \(\sqrt{\xi^3-1}\). Die ausgezeichnete \(\Gamma_6\)}{688}{1-3-5-s11}
\TocChap{Sechstes Kapitel.}{Die Modulsysteme \(z_\alpha\) und \(\mathsf{A}_\gamma\) der siebenten Stufe.}{1-3-6}
\TocSec{§ 1.}{Einführung der Modulformen \(z_\alpha\) und der Curve \(C_4\)}{692}{1-3-6-s1}
\TocSec{§ 2.}{Geometrische Bedeutung der Punkte \(a\), \(b\), \(c\) auf der \(C_4\)}{695}{1-3-6-s2}
\TocSec{§ 3.}{Die acht Wendedreiecke und die acht \(G_{21}\). Auswahl besonderer \(z_\alpha\)}{697}{1-3-6-s3}
\TocSec{§ 4.}{Aufstellung der Gleichung der \(C_4\). Der reelle Curvenzug}{701}{1-3-6-s4}
\TocSec{§ 5.}{Die 168 ternären Substitutionen. Zusätzliche Bemerkungen}{703}{1-3-6-s5}
\TocSec{§ 6.}{Die Collineationen der Perioden 2 und 3 in der \(G_{168}\)}{706}{1-3-6-s6}
\TocSec{§ 7.}{Die Collineationsgruppen \(G_6\), \(G_4\) und \(G_{24}\) in der \(G_{168}\)}{710}{1-3-6-s7}
\TocSec{§ 8.}{Die drei Arten von Kegelschnitten durch acht Punkte \(b\)}{713}{1-3-6-s8}
\TocSec{§ 9.}{Die Berührungs-\(C_3\) der \(C_4\) und deren ausgezeichnetes System}{716}{1-3-6-s9}
\TocSec{§ 10.}{Einführung des Modulsystems der \(\mathsf{A}_\gamma\)}{719}{1-3-6-s10}
\TocSec{§ 11.}{Beziehungen zwischen \(\sqrt{\delta_\nu}\) und \(\mathsf{A}_\gamma\). Das Substitutionssystem der \(\mathsf{A}_\gamma\)}{722}{1-3-6-s11}
\TocSec{§ 12.}{Die Raumcurve sechster Ordnung der \(\mathsf{A}_\gamma\)}{726}{1-3-6-s12}
\TocSec{§ 13.}{Die \(C_6\) der \(\mathsf{A}_\gamma\) als Kegelspitzencurve eines Bündels von Flächen zweiter Ordnung}{728}{1-3-6-s13}
\NFolio{I}{XIX}\TocChap{Siebentes Kapitel.}{Das Galois'sche Problem 168\textsuperscript{ten} Grades und seine Resolventen 8\textsuperscript{ten} und 7\textsuperscript{ten} Grades. --- Schlussbemerkungen.}{1-3-7}
\TocSec{§ 1.}{Die drei Covarianten der ternären biquadratischen Form \(f(z_\alpha)\)}{732}{1-3-7-s1}
\TocSec{§ 2.}{Die \(\Phi\), \(\Psi\), \(\mathsf{X}\) als Modulformen erster Stufe. Das Problem 168\textsuperscript{ten} Grades}{735}{1-3-7-s2}
\TocSec{§ 3.}{Das Problem der \(\mathsf{A}_\gamma\). Erwähnung der erweiterten Probleme}{737}{1-3-7-s3}
\TocSec{§ 4.}{Functionentheoretische Aufstellung der Resolventen achten Grades}{741}{1-3-7-s4}
\TocSec{§ 5.}{Die formentheoretischen Resolventen achten Grades}{746}{1-3-7-s5}
\TocSec{§ 6.}{Die beiden functionentheoretischen Resolventen siebenten Grades}{749}{1-3-7-s6}
\TocSec{§ 7.}{Darstellung der zu den \(\Gamma_7\) gehörenden Moduln \(\tau\) durch die \(z_\alpha\)}{754}{1-3-7-s7}
\TocSec{§ 8.}{Die formentheoretischen Resolventen siebenten Grades}{756}{1-3-7-s8}
\TocSec{§ 9.}{Vergleich der Stufen 5 und 7. Plan der ferneren Entwicklung}{759}{1-3-7-s9}
\TocSec{§ 10.}{Bedeutung der Modulfunctionen für die Theorie der allgemeinen linear-automorphen Functionen}{762}{1-3-7-s10}

\clearpage
\UnitStart{1-1-0}{2}{I. Einführung in das Studium der elliptischen Modulfunctionen}{4}
\NFolio{I}{1}\PartHead{Erster Abschnitt.}{Einführung in das Studium der elliptischen Modulfunctionen.}
Die nachfolgende Darstellung der Eigenschaften der elliptischen Modulfunctionen ist eine erweiterte Fortsetzung der Theorie des Ikosaeders. Unter dieser Bezeichnung mögen hier im engeren Sinne diejenigen Entwicklungen zusammengefasst sein, welche den ersten Abschnitt der „Vorlesungen über das Ikosaeder“ bilden\Fn{F. \Name{Klein}, \emph{Vorlesungen über das Ikosaeder und die Auflösung der Gleichungen vom fünften Grade} (Leipzig 1884). Wir citieren dieses Buch kurz als „Ikos.“.}. Für den Zweck dieser einleitenden Worte brauchen wir nicht schon näher auf die Art dieser Fortsetzung Bezug zu nehmen; nur dass sie eine \emph{erweiterte} Fortsetzung ist, wollen wir hier ausdrücklich betonen. Bereits der Name der „elliptischen“ Modulfunctionen wird andeuten, dass unsere künftigen Entwicklungen zu den elliptischen Functionen überhaupt in engster Beziehung stehen. Mit Rücksicht hierauf ist es sehr wünschenswert, beim Leser die Kenntnis dieser Functionen in ihren Grundeigenschaften voraussetzen zu dürfen\Fn{Da es sich hier wesentlich um die Gestalt handelt, welche \Name{Weierstrass} für die Theorie der elliptischen Functionen geschaffen hat, so können wir als Hilfsmittel für das Studium derselben nur nennen: \Name{Schwarz}, \emph{Formeln und Lehrsätze zum Gebrauche der elliptischen Functionen} (Göttingen, seit 1885); \Name{Halphen}, \emph{Traité des fonctions elliptiques et de leurs applications} Bd. I, II (Paris, 1886, 1888).}. Gleichwohl erfordern es verschiedene Rücksichtnahmen, dass wir hier dennoch im ersten, zweiten und fünften nachfolgenden Kapitel auf einzelne Teile der Theorie der elliptischen Functionen ausführlicher eingehen. Teils schien dies zur bequemen Rückbeziehung in den späteren Abschnitten dieses Buches erforderlich; teils aber auch bieten uns die vorliegenden Lehrbücher über elliptische Functionen die Darstellung einiger wichtigen Entwicklungen nicht in der Gestalt, wie wir sie hier wünschen müssen. Dies gilt vornehmlich von den invariantentheoretischen Gesichtspunkten, welche \NFolio{I}{2}das Kapitel 1 zur Darstellung bringt\Fn{Die Invariantentheorie hat in neuerer Zeit namentlich auch noch durch Hereinnahme der \emph{Covarianten} im Gebiete der elliptischen Functionen bedeutend an Raum gewonnen; man vgl. \Name{Klein}: \emph{Über hyperelliptische Sigmafunctionen} (Math. Ann. Bd. 27, 1886) sowie \Name{Pick}: \emph{Zur Theorie der elliptischen Functionen} (Bd. 28 der Annalen, 1886), auf welche Arbeiten dann auch \Name{Halphen} im zweiten Bande seines gen. Werkes Bezug nimmt. Diese die Covarianten betreffenden Entwicklungen bleiben im Texte ausser Betracht.}. Viel eher schon hätten wir uns für das zweite Kapitel, das von den Perioden des elliptischen Integrals erster Gattung handelt, auf die bezügliche Darstellung in Halphen's Werke berufen können. Indessen erschien die Aufnahme dieses Kapitels schon um des gleichmässigen Zusammenhanges unserer Entwicklung willen notwendig. Sollen wir diesen kurzen Überblick über den ersten Abschnitt noch weiter fortsetzen, so bringt Kapitel 3 durch Aufnahme einer gewissen Gattung conformer Abbildungen eine zusammenfassende und zugleich vorläufig abschliessende Auffassung der bis dahin überhaupt durchlaufenen Entwicklung zu Wege. Auf dieser Grundlage können wir in Kapitel 4 die beiden Hauptprobleme entwickeln, um welche es sich für uns bei den elliptischen Modulfunctionen überhaupt handeln soll. Kap. 5 ist im wesentlichen eine Zusammenstellung von Formeln über doppeltperiodische Functionen.

\clearpage
\UnitStart{1-1-1}{3}{I, 1. Von den Invarianten der biquadratischen binären Form}{4}
\NFolio{I}{3}\ChapNo{Erstes Kapitel.}\ChapTitle{Von den Invarianten der biquadratischen binären Form.}
\SecHead{\SecMark{1-1-1-s1}{§ 1. Die Form f(z₁, z₂) und ihre irrationalen Invarianten}}{§ 1.}{Die Form \(f(z_1, z_2)\) und ihre irrationalen Invarianten.}
Für die biquadratische binäre Form wird im folgenden die übliche Bezeichnungsweise:
\[f(z_1, z_2) = az_1^4 + 4bz_1^3z_2 + 6cz_1^2z_2^2 + 4dz_1z_2^3 + ez_2^4 \tag{1}\]
gebraucht, die wir, wo es wünschenswert ist, durch die Substitution \(z_1 = z\), \(z_2 = 1\) in nichthomogene Gestalt umsetzen. Als Invarianten dieser Form definiert man gemeinhin nur diejenigen Ausdrücke, welche \emph{rational} aus den Coefficienten zusammengesetzt sind und die Invarianteneigenschaft haben. Aber wir werden sehr bald Beispiele dafür kennen lernen, dass auch \emph{algebraische} Functionen der Coefficienten den Charakter von Invarianten besitzen können. Diese werden wir als \emph{irrationale Invarianten} bezeichnen und den rationalen gegenüber stellen. Es ist im folgenden Paragraphen geradezu unsere Absicht, von den einfachsten irrationalen Grössen dieser Art den Ausgang zu nehmen, um dann von hieraus späterhin z. B. auch zum Studium der rationalen Invarianten fortzuschreiten.

Der folgende Gedankengang führt zu einigen und insonderheit zu den einfachsten irrationalen Invarianten. Rationale Functionen der Wurzeln der Gleichung \(f = 0\) sind nur dann auch rational in den Coefficienten \(a\), \(b \ldots\), wenn sie die Wurzeln symmetrisch enthalten. Können wir demnach \emph{rationale, aber unsymmetrische Verbindungen der Wurzeln} herstellen, welche Invarianteneigenschaft besitzen, so werden dieselben sicher Grössen der gekennzeichneten Art darstellen.

Wir spalten, um dieses näher zu untersuchen, \(f(z_1, z_2)\) unter Gebrauch einer homogenen Schreibweise in seine Linearfactoren:
\[\begin{gathered} f(z_1, z_2) \\ = (z_2^{(1)}z_1 - z_1^{(1)}z_2)(z_2^{(2)}z_1 - z_1^{(2)}z_2)(z_2^{(3)}z_1 - z_1^{(3)}z_2)(z_2^{(4)}z_1 - z_1^{(4)}z_2). \end{gathered} \tag{2}\]
Aus den acht Grössen \(z_k^{(i)}\) setzen sich die fünf Coefficienten \(a\), \(b \ldots\) in leicht erkennbarer Weise zusammen. Die \(z_k^{(i)}\) bleiben übrigens \NFolio{I}{4}insoweit willkürlich, als man \(z_1^{(i)}\), \(z_2^{(i)}\) noch mit dem gemeinsamen Factor \(\nu_i\) behaften darf, wo dann die vier \(\nu_i\) nur der einen Bedingung zu genügen haben, ein der Einheit gleiches Product zu ergeben.

Ohne schon sogleich nach den Invarianten zu fragen, untersuchen wir vielmehr vorab, wann überhaupt eine rationale Function der \(z_k^{(i)}\), welche in den Grössen \(z_1^{(i)}\), \(z_2^{(i)}\) der einzelnen Reihe homogen ist, \emph{nur} von den fünf Coefficienten \(a\), \(b \ldots\) der Form \(f\) abhängt. Bei der Willkürlichkeit der Factoren \(\nu_i\), von denen wir soeben handelten, muss unsere Function der \(z_k^{(i)}\) in jedem der folgenden Grössensysteme \(z_1^{(i)}\), \(z_2^{(i)}\) die gleiche Ordnung aufweisen als im ersten \(z_1^{(1)}\), \(z_2^{(1)}\), weil sonst mit anderer Wahl der \(\nu_i\) eine Wertänderung der Function eintreten würde. Ist die Ordnung in der einzelnen Grössenreihe \(z_1^{(i)}\), \(z_2^{(i)}\) die \(m^{\text{te}}\), so lehrt die Beziehung der \(z_k^{(i)}\) zu den Coefficienten, dass die in Rede stehende Function der \(z_k^{(i)}\) \emph{als Function der Coefficienten allein gedeutet werden kann und in ihnen homogen von der \(m^{\text{ten}}\) Dimension ist.}

Als Specialfälle nennen wir erstlich solche rationale Functionen, in denen die vier Reihen \(z_1^{(i)}\), \(z_2^{(i)}\) symmetrisch enthalten sind. Diese liefern uns die rationalen Functionen der Coefficienten. Daneben sind besonders wichtig die \emph{ganzen} rationalen Functionen der \(z_k^{(i)}\). Sie ergeben solche algebraische Functionen der Coefficienten, die für endliche Werte derselben stets auch endlich sind und die demnach als \emph{ganze algebraische Functionen der fünf Coefficienten \(a\), \(b\), \(c\), \(d\), \(e\) zu bezeichnen sind.}

\SecHead{\SecMark{1-1-1-s2}{§ 2. Die irrationalen Invarianten A, B, C der Form f}}{§ 2.}{Die irrationalen Invarianten \(A\), \(B\), \(C\) der Form \(f\).}
Wir suchen nun zu Invarianten der Form \(f\) dadurch zu gelangen, dass wir simultane Invarianten ihrer Linearfactoren aufstellen. Als solche kennen wir von vornherein die Determinanten:
\[(i, k) = z_1^{(i)}z_2^{(k)} - z_2^{(i)}z_1^{(k)}. \tag{1}\]

Sie ändern sich bei linearer Substitution von \(z_1\), \(z_2\) um die Substitutionsdeterminante \(r\) als Factor. Ist also die für die transformierte Form entsprechend gebildete Determinante \((i, k)'\), so hat man
\[(i, k)' = r \cdot (i, k)\]
d. h. \((i, k)\) ist vom Gewichte 1. Determinanten der bezeichneten Art können wir im ganzen sechs angeben, wofern wir den Zeichenwechsel einer einzelnen Determinante als keine wesentliche Änderung ansehen.

Wir wählen die sechs Ausdrücke:
\[(1, 2), \quad (1, 3), \quad (1, 4), \quad (3, 4), \quad (4, 2), \quad (2, 3),\]
und haben dann zwischen ihnen die Identität zu nennen:
\[(1, 2)(3, 4) + (1, 3)(4, 2) + (1, 4)(2, 3) = 0. \tag{2}\]

\NFolio{I}{5}Nach den Sätzen des vorigen Paragraphen ist die einzelne dieser Determinanten noch keine irrationale Invariante von \(f\), denn sie weist nur zwei von den vier Reihen \(z_1^{(i)}\), \(z_2^{(i)}\) auf. Aber es ist sofort deutlich, dass es nur der Multiplication von zwei Determinanten bedarf, die keinen ihrer oberen Indices gemein haben, um auf gewünschte Functionen der \(a\), \(b\), \(c\), \(d\), \(e\) zu kommen. So erhalten wir im ganzen als Invarianten von \(f\) die drei Producte, welche gerade als Glieder der obigen Identität (2) auftreten. Wir bezeichnen dieselben abkürzend durch \(A\), \(B\) und \(C\):
\[A = (1, 2)(3, 4), \quad B = (1, 3)(4, 2), \quad C = (1, 4)(2, 3). \tag{3}\]
\emph{Diese drei Invarianten sind dann durch die Relation verknüpft:}
\[A + B + C = 0 \tag{4}\]
\emph{und geben übrigens bei Ausübung linearer Substitution auf \(z_1\), \(z_2\) zu den Gleichungen Anlass:}
\[A' = r^2A, \quad B' = r^2B, \quad C' = r^2C, \tag{5}\]
unter \(r\) wieder die Substitutionsdeterminante verstanden.

Die Quotienten der \(A\), \(B\), \(C\) sind die einfachsten \emph{absoluten Invarianten} von \(f\). Versehen wir sie mit dem negativen Zeichen, so erhalten wir diejenigen Grössen, welche man in der Geometrie als \emph{Doppelverhältnisse} der vier durch \(f = 0\) dargestellten Punkte einer Geraden zu bezeichnen pflegt. Schreibt man etwa
\[-\frac{A}{B} = \lambda,\]
so finden sich aus (4) für die sechs möglichen Quotienten der \(A\), \(B\), \(C\) die Ausdrücke:
\[\begin{array}{lll} -\frac{A}{B} = \lambda, & -\frac{B}{A} = \frac{1}{\lambda}, & -\frac{C}{A} = \frac{\lambda - 1}{\lambda}, \\ -\frac{A}{C} = \frac{\lambda}{\lambda - 1}, & -\frac{B}{C} = \frac{1}{1 - \lambda}, & -\frac{C}{B} = 1 - \lambda, \end{array} \tag{6}\]
worin wir in bekannter Weise die sechs zusammengehörigen Werte des Doppelverhältnisses von vier Punkten vor uns haben\Fn{Man vgl. die Lehrbücher der neueren Geometrie oder auch der Invariantentheorie wie z. B. \Name{Clebsch}, \emph{Theorie der binären Formen} \Go{de-f-I-169}{pag. 169} f.}.

Beachten wir noch den Fall, dass irgend zwei der vier Linearfactoren von \(f\) einander gleich werden. Die Folge ist offenbar, dass eine der Invarianten \(A\), \(B\), \(C\) verschwindet, während die beiden anderen entgegengesetzt gleich werden. Von den sechs Werten des Doppelverhältnisses werden zwei gleich 0, zwei gleich 1 und zwei gleich \(\infty\).

\NFolio{I}{6}\SecHead{\SecMark{1-1-1-s3}{§ 3. Verhalten der A, B, C bei Änderung der Factorenfolge von f}}{§ 3.}{Verhalten der \(A\), \(B\), \(C\) bei Änderung der Factorenfolge von \(f\).}
Es soll hier vor allen Dingen untersucht werden, in welcher Weise sich die \(A\), \(B\), \(C\) modificieren, falls man eine Änderung in der Reihenfolge der Linearfactoren von \(f\) eintreten lässt. Diese vier Factoren, die wir im Anschluss an die Bezeichnungsweise der Determinanten durch 1, 2, 3, 4 benennen, gestatten 24 verschiedene Permutationen, welche eine \emph{Gruppe} bilden\Fn{Hier kommen nun sogleich die Entwicklungen aus „Ikos.“ I Kap. 1 zur Geltung, insbesondere \Go{de-1-1-1-s5}{§§ 5}, 7.}. Es ist dieselbe in bekannter Weise holoedrisch isomorph mit der Gruppe der Oktaederdrehungen und besitzt wie diese eine ausgezeichnete Untergruppe vierter Ordnung, die Vierergruppe. Es sind einfach die folgenden vier geraden Permutationen
\[\begin{array}{llll} 1, & 2, & 3, & 4 \\ 2, & 1, & 4, & 3 \\ 3, & 4, & 1, & 2 \\ 4, & 3, & 2, & 1, \end{array}\]
die identische Permutation als solche mitgerechnet, welche diese Vierergruppe bilden. \emph{Bei den vier Permutationen dieser Vierergruppe bleiben unsere drei Invarianten \(A\), \(B\), \(C\) völlig ungeändert}, wie man aus ihrer Definition (3) \Go{de-1-1-1-s2}{§ 2} sofort entnimmt.

Die Substitutionen der Vierergruppe vermögen einen einzelnen Linearfactor z. B. 1 durch jeden andern zu ersetzen, und zwar ist es eine bestimmte Substitution aus der Zahl der vier, welche den Ersatz von 1 durch einen bestimmt vorgeschriebenen anderen Factor leistet. Es folgt, dass wir alle Änderungen der \(A\), \(B\), \(C\) kennen lernen werden, wenn wir den Index 1 an seiner Stelle lassen und auf die drei übrigen die sechs dann noch möglichen Vertauschungen ausüben. Wir stellen das Resultat hier sofort in Form einer Tabelle zusammen, deren Einrichtung wohl keiner weiteren Erläuterung bedarf:
\[\begin{array}{r|llll|rrr} \hline\hline \text{I} & 1, & 2, & 3, & 4 & A, & B, & C \\ \text{II} & 1, & 3, & 4, & 2 & B, & C, & A \\ \text{III} & 1, & 4, & 2, & 3 & C, & A, & B \\ \text{IV} & 1, & 2, & 4, & 3 & -A, & -C, & -B \\ \text{V} & 1, & 4, & 3, & 2 & -C, & -B, & -A \\ \text{VI} & 1, & 3, & 2, & 4 & -B, & -A, & -C \end{array} \tag{1}\]

\NFolio{I}{7}Die \(A\), \(B\), \(C\) erfahren somit bei den sechs Permutationen der letzten drei Linearfactoren ihrerseits selbst Umstellungen, welche sogar jenen völlig analog gebaut sein würden, falls nicht in den drei letzten Reihen das negative Zeichen aufträte. Aber es ist gar nicht schwierig, auch diese kleine Unannehmlichkeit dadurch zu überwinden, dass wir als drei neue Invarianten \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) die \emph{Differenzen} der \(A\), \(B\), \(C\) in folgender Weise einführen:
\[\mathsf{A} = B - C, \quad \mathsf{B} = C - A, \quad \Gamma = A - B. \tag{2}\]
Dieselben sind dann durch die selbstverständliche Relation:
\[\mathsf{A} + \mathsf{B} + \Gamma = 0 \tag{3}\]
verknüpft und drücken die \(A\), \(B\), \(C\) in der Form aus:
\[3A = -\mathsf{B} + \Gamma, \quad 3B = -\Gamma + \mathsf{A}, \quad 3C = -\mathsf{A} + \mathsf{B}.\]
In der That setzt sich nun unsere obige Tabelle in diese um:
\[\begin{array}{r|llll|lll} \hline\hline \text{I} & 1, & 2, & 3, & 4 & \mathsf{A}, & \mathsf{B}, & \Gamma \\ \text{II} & 1, & 3, & 4, & 2 & \mathsf{B}, & \Gamma, & \mathsf{A} \\ \text{III} & 1, & 4, & 2, & 3 & \Gamma, & \mathsf{A}, & \mathsf{B} \\ \text{IV} & 1, & 2, & 4, & 3 & \mathsf{A}, & \Gamma, & \mathsf{B} \\ \text{V} & 1, & 4, & 3, & 2 & \Gamma, & \mathsf{B}, & \mathsf{A} \\ \text{VI} & 1, & 3, & 2, & 4 & \mathsf{B}, & \mathsf{A}, & \Gamma \end{array} \tag{4}\]
\emph{Die Invarianten \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) erfahren also bei den Vertauschungen der Linearfactoren, welche \(1\) (oder auch irgend einen andern Factor) fest lassen, gerade sämtliche überhaupt mögliche Vertauschungen.}

\SecHead{\SecMark{1-1-1-s4}{§ 4. Äquivalenz zweier Formen bei ungeänderter Factorenfolge. Erste kanonische Form von f}}{§ 4.}{Äquivalenz zweier Formen bei ungeänderter Factorenfolge. Erste kanonische Form von \(f\).}
Die Bedeutung der Invarianten \(A\), \(B\), \(C\) können wir hier zweckmässig durch Besprechung eines Problems erläutern, das einen der Hauptzielpunkte aller Invariantentheorie abgiebt. Nennen wir zwei Formen dann äquivalent, wenn sie aus einander durch lineare Transformation der Variabelen hervorgehen, so ist das gemeinte Problem zu entscheiden, ob zwei vorliegende Formen \(f\) und \(f'\) äquivalent sind, und, wofern dieses zutrifft, alle linearen Substitutionen anzugeben, die \(f\) in \(f'\) überführen. Die letztere Aufgabe kommt dann auf die andere zurück, die linearen Substitutionen der Variabelen zu bestimmen, die \(f\) in sich überführen.

Sei nun wieder \(f\) unsere biquadratische binäre Form und sei dieselbe nach (2) \Go{de-1-1-1-s1}{§ 1} in Linearfactoren zerfällt. Die soeben aufgeworfenen \NFolio{I}{8}Fragen werden alsdann gerade durch die Invarianten \(A\), \(B\), \(C\) beantwortet, \emph{falls wir die Reihenfolge der Linearfactoren als unveränderlich gegeben erachten.} Es hat dies, wie wir sogleich sehen werden, seinen Grund darin, dass wir im Stande sind, \(f\) vermöge einer linearen Substitution der Determinante 1 in eine kanonische Form umzusetzen, in welcher die Invarianten \(A\), \(B\), \(C\) oder auch zwei unter ihnen, was zufolge (4) \Go{de-1-1-1-s2}{§ 2} auf dasselbe hinauskommt, in einfachster Weise die Coefficienten bilden.

Wir schicken hier die selbstverständliche Bemerkung voraus, dass jede biquadratische binäre Form bei ungeänderter Factorenfolge in sich übergeht bei Anwendung von einer der vier Substitutionen
\[z_1' = i^\alpha z_1, \quad z_2' = i^\alpha z_2 \quad (\alpha = 0, 1, 2, 3).\]
Die Determinante dieser Substitution ist \((-1)^\alpha\), also \(+1\) oder \(-1\), je nachdem \(\alpha\) gerade oder ungerade ist. Haben wir nun irgend eine Substitution der Determinante \(r\), welche \(f\) in eine kanonische Form überführt, so können wir aus dieser einen Substitution, indem wir die rechten Seiten ihrer Formeln um \(i^\alpha\) als Factor modificieren, im ganzen vier verschiedene Substitutionen ableiten, die \(f\) in die fragliche kanonische Form überführen. Dabei haben offenbar zwei dieser Substitutionen die Determinante \(+r\), die beiden anderen \(-r\). Wir wollen vier solche Substitutionen in der Folge immer zusammenfassend als „\emph{vier Substitutionen der Determinante \(\pm r\)}“ bezeichnen.

Nun betrachten wir die vier speciellen Substitutionen der Determinante \(\pm 1\)
\[\begin{aligned} y_1 &= \frac{i^\alpha\sqrt{(4, 2)}}{\sqrt{(1, 4)}\sqrt{(1, 2)}}(z_2^{(1)}z_1 - z_1^{(1)}z_2), \\ y_2 &= \frac{i^\alpha\sqrt{(1, 2)}}{\sqrt{(1, 4)}\sqrt{(4, 2)}}(z_2^{(4)}z_1 - z_1^{(4)}z_2). \end{aligned} \tag{1}\]
Es soll darin \((i, k)\) wieder die zweigliedrige Determinante des \Go{de-1-1-1-s2}{§ 2} sein, während wir das Vorzeichen der Wurzel \(\sqrt{(i, k)}\) für jede der drei in (1) eingehenden Determinanten nach Willkür wählen können. Eine kurze Rechnung ergiebt dann für die in ihre Factoren zerlegte Form \(f\) die transformierte Gestalt:
\[f = y_1(y_2 - y_1)(Ay_1 + By_2)y_2. \tag{2}\]
Hiermit sind wir zu derjenigen Gestalt gekommen, die wir künftighin als \emph{erste kanonische Form von \(f\)} bezeichnen wollen.

An (2) knüpfen wir nun folgende Lösung des Äquivalenzproblems von \(f\) mit einer zweiten Form \(f'\) bei Aufrechterhaltung der Factorenfolge. Wir denken uns \(f'\) durch eine (1) völlig analoge Substitution auf die Form gebracht:
\NFolio{I}{9}\[f' = y_1'(y_2' - y_1')(A'y_1' + B'y_2')y_2'\]
und unterwerfen \(f\) und \(f'\) in dieser ersten kanonischen Form der Discussion. Soll es eine lineare Substitution der \(y_1\), \(y_2\) von der Determinante \(r\) geben, welche \(f\) derart in \(f'\) transformiert, dass dabei der erste Factor von \(f\) in den ersten von \(f'\) u. s. w. übergeht, so müssen zuvörderst infolge der Invariantennatur der \(A\), \(B\), \(C\) die Bedingungen bestehen:
\[A' = r^2A, \quad B' = r^2B, \quad C' = r^2C,\]
von denen übrigens jede die Folge der beiden anderen ist. \emph{Treffen diese Bedingungen zu, so ist auch jedesmal \(f\) mit \(f'\) unter Aufrechterhaltung der Factorenfolge äquivalent}, indem nämlich die eine Form in die andere übergeht durch die vier Substitutionen der Determinante \(\pm r\):
\[y_1' = i^\alpha\sqrt{r}y_1, \quad y_2' = i^\alpha\sqrt{r}y_2.\]

Für den vorliegenden Zweck sind die Invarianten \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) ebenso brauchbar wie \(A\), \(B\), \(C\). Wir können demnach unser Resultat auch dahin aussprechen, \emph{dass zwei gegebene Formen factorenweise mit einander äquivalent sind, wenn ihre bezüglichen Invarianten \(\mathsf{A}'\), \(\mathsf{B}'\), \(\Gamma'\) resp. \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) mit einander proportional sind:}
\[\mathsf{A}' = r^2\mathsf{A}, \quad \mathsf{B}' = r^2\mathsf{B}, \quad \Gamma' = r^2\Gamma. \tag{3}\]

Ist diese Bedingung erfüllt, so giebt es vier Substitutionen der Determinante \(\pm r\), welche \(f\) in \(f'\) in verlangter Weise überführen.

\SecHead{\SecMark{1-1-1-s5}{§ 5. Von der Äquivalenz einer Form f mit sich selbst}}{§ 5.}{Von der Äquivalenz einer Form \(f\) mit sich selbst.}
Ausgerüstet mit den Resultaten des vorigen Paragraphen können wir nun weiter die Frage nach der Äquivalenz einer Form mit sich selbst leicht zur Entscheidung bringen. Die Anzahl der Substitutionen, welche eine Form bei unveränderter Factorenfolge in sich überführen, war vier; sie wächst aber bedeutend, falls wir nicht mehr auf die Reihenfolge der Linearfactoren achtgeben. Indem wir diese Factoren einer beliebigen der 24 Permutationen unterziehen, kommen wir zu einer neuen Gestalt der Form \(f\), die wir zum Unterschiede von der ursprünglichen mit \(f'\) bezeichnen. Es gilt dann, die Äquivalenz von \(f\) und \(f'\) im Sinne des vorigen Paragraphen zu entscheiden.

Aber die Invarianten von \(f'\), die wir durch \(\mathsf{A}'\), \(\mathsf{B}'\), \(\Gamma'\) bezeichnen, stellen doch nach (4) \Go{de-1-1-1-s3}{§ 3} nichts anderes als eine Permutation der \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) selbst dar. Gehörte nun jene Vertauschung der Linearfactoren der oben genannten Vierergruppe an, so ist direct:
\[\mathsf{A}' = \mathsf{A}, \quad \mathsf{B}' = \mathsf{B}, \quad \Gamma' = \Gamma.\]
Indem hierdurch die Forderung (3) \Go{de-1-1-1-s4}{§ 4} erfüllt ist, können wir für \NFolio{I}{10}jede binäre biquadratische Form, ohne auf die Reihenfolge der Linearfactoren noch weiter Gewicht zu legen, \emph{sechzehn Substitutionen der Determinante \(\pm 1\) angeben, welche alle die Transformation der Form in sich leisten.}

Deuten wir \(f\) geometrisch durch die vier \(f = 0\) entsprechenden Punkte einer Geraden, so lassen die vier Substitutionen
\[z_1' = i^\alpha z_1, \quad z_2' = i^\alpha z_2\]
dieses Punktquadrupel völlig unverändert. Es werden demnach die sechzehn Transformationen der Form in sich auf nur \emph{vier} geometrisch verschiedene zurückkommen. Das stimmt denn mit dem bekannten Satze der Geometrie überein, \emph{dass vier Punkte einer Geraden sich selbst immer auf vier Weisen projectiv sind.}

Im allgemeinen giebt es keine weiteren als jene sechzehn Substitutionen, die \(f\) in sich überführen. Sollte nämlich auch eine der Vierergruppe nicht angehörige Permutation der Linearfactoren von \(f\) auf ein \(f'\) führen, das mit \(f\) die specielle Äquivalenz des vorigen Paragraphen zeigt, so müssten nach (4) \Go{de-1-1-1-s3}{§ 3} die \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) auch mit einer von der Identität verschiedenen Permutation ihrerselbst proportional sein. Wir setzen hierbei voraus, dass keine zwei der vier Linearfactoren von \(f\) mit einander identisch werden. Die Invarianten \(A\), \(B\), \(C\) sind dann alle drei von Null verschieden oder, was dasselbe besagt, keine zwei der Invarianten \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) werden mit einander identisch.

Unter dieser Voraussetzung versuchen wir die Invarianten \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) in der Anordnung II in (4) \Go{de-1-1-1-s3}{§ 3} der ursprünglichen Anordnung proportional zu setzen:
\[\mathsf{B} : \Gamma : \mathsf{A} = \mathsf{A} : \mathsf{B} : \Gamma.\]
Man sieht ohne weiteres, dass dann auch der Anordnung III entsprechend
\[\Gamma : \mathsf{A} : \mathsf{B} = \mathsf{A} : \mathsf{B} : \Gamma\]
erfüllt ist. Die Invarianten haben alsdann solche besonderen Werte, dass
\[\mathsf{A} : \mathsf{B} : \Gamma = 1 : \varrho : \varrho^2\]
wird, unter \(\varrho\) eine complexe dritte Einheitswurzel verstanden. Der Fall dieser speciellen Werte der Invarianten heisst der \emph{äquianharmonische. Neben die \(16\) Substitutionen der Determinante \(\pm 1\), welche auch im allgemeinen Falle die Form \(f\) in sich selbst transformieren, treten hier den Anordnungen II und III entsprechend noch weitere \(2 \cdot 16\) Substitutionen der Determinante \(\pm\varrho\) bez. \(\pm\varrho^2\), welche gleichfalls \(f\) in sich überführen.}

Fallen die \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) in ursprünglicher Anordnung endlich mit einer der Anordnungen IV, V, VI proportional aus, so ergiebt sich, dass eine der Invarianten verschwindet, während die beiden anderen entgegengesetzt \NFolio{I}{11}gleich werden. Man spricht alsdann vom \emph{harmonischen Falle} und hat z. B. für die Anordnung IV
\[\mathsf{A} = -\mathsf{A}, \quad \mathsf{B} = -\Gamma, \quad \Gamma = -\mathsf{B}.\]
Es folgt leicht: \emph{Im harmonischen Falle hat man ausser den \(16\) Substitutionen der Determinante \(\pm 1\) des allgemeinen Falles noch weitere \(16\) Substitutionen der Determinante \(\pm i\), welche die Form \(f\) in sich transformieren.}

\SecHead{\SecMark{1-1-1-s6}{§ 6. Von der Äquivalenz zweier Formen bei beliebiger Factorenfolge}}{§ 6.}{Von der Äquivalenz zweier Formen bei beliebiger Factorenfolge.}
Indem wir nun das am Eingang des vierten Paragraphen aufgeworfene Problem in allgemeiner Fassung besprechen wollen, werden wir sogleich sehen, dass uns diese Absicht über den gegenwärtigen Stand unserer invariantentheoretischen Betrachtung hinausführt. Soll nämlich eine Form \(f\) mit den Invarianten \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) einer zweiten Form \(f'\) mit den Invarianten \(\mathsf{A}'\), \(\mathsf{B}'\), \(\Gamma'\) äquivalent sein, ohne dass dabei insbesondere der erste Factor von \(f\) dem ersten von \(f'\) u. s. w. entspricht, so werden wir zuvor eine Abänderung der Factorenfolge von \(f\) derart treffen können, dass eben diese besondere Äquivalenz beider Formen wieder zutrifft. Unsere Invarianten \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) werden bei dieser Umsetzung von \(f\) in irgend einer der sechs möglichen Arten permutiert. Durch Heranziehen oben gewonnener Resultate kommen wir somit zu dem Satze: Die Formen \(f\) und \(f'\) sind stets dann mit einander äquivalent, wenn sich ein Proportionalitätsfactor \(r^2\) finden lässt, welcher die drei Grössen \(\mathsf{A}'\), \(\mathsf{B}'\), \(\Gamma'\) mit den drei anderen \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\), letztere in irgend einer Reihenfolge genommen, proportional erscheinen lässt. Die eine Form geht alsdann durch 16 Substitutionen der Determinante \(\pm r\) in die andere über.

Wollten wir diesem Resultate durch Formeln Ausdruck verleihen, so müssten wir offenbar zunächst sechs neben einander stehende Proportionen zwischen den \(\mathsf{A}'\), \(\mathsf{B}'\) u. s. w. hinschreiben, von denen im Einzelfall dann jedesmal eine zutreffen würde. Diese Unbequemlichkeit legt uns nahe, zu ihrer Vermeidung die symmetrischen Verbindungen der \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) in die Betrachtung einzuführen. Wir werden solcher Weise zu den \emph{rationalen Invarianten} der biquadratischen binären Form \(f\) geführt und können dann mit ihrer Hilfe dem hier in Rede stehenden allgemeinen Äquivalenzproblem die einfachste Auflösung verleihen.

\NFolio{I}{12}\SecHead{\SecMark{1-1-1-s7}{§ 7. Die rationalen Invarianten der Form f}}{§ 7.}{Die rationalen Invarianten der Form \(f\).}
Wenn wir die \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) als Wurzeln einer cubischen Gleichung ansehen, so erscheinen dieselben durch ihre symmetrischen Verbindungen:
\[\begin{aligned} G_1 &= \mathsf{A} + \mathsf{B} + \Gamma, \\ G_2 &= \mathsf{B}\Gamma + \Gamma\mathsf{A} + \mathsf{A}\mathsf{B}, \\ G_3 &= \mathsf{A}\mathsf{B}\Gamma \end{aligned} \tag{1}\]
völlig bestimmt. Von diesen verschwindet die erste nach (3) \Go{de-1-1-1-s3}{§ 3} identisch, während wir für \(G_2\) und \(G_3\) bei Einwirkung linearer Substitutionen auf \(f\) die Gleichungen:
\[G_2' = r^4G_2, \quad G_3' = r^6G_3 \tag{2}\]
berechnen.

Erinnern wir uns hierüber hinaus an die Darstellung der irrationalen Invarianten durch die Grössen \(z_1^{(i)}\), \(z_2^{(i)}\) in (3) \Go{de-1-1-1-s2}{§ 2}, so folgt, dass \(G_2\) die einzelne Reihe \(z_1^{(i)}\), \(z_2^{(i)}\) homogen in zweiter, \(G_3\) aber in dritter Dimension enthält. Da wir es zugleich beide Male mit ganzen rationalen Verbindungen der \(z_k^{(i)}\) zu thun haben, so folgt nach den Erörterungen des Paragraph 1: \emph{\(G_2\) und \(G_3\) sind ganze rationale Functionen der Coefficienten von \(f\) und zwar enthalten sie dieselben homogen im zweiten bez. dritten Grade.} Indem wir ihre explicite Darstellung in den Coefficienten bis auf den nächsten Paragraphen verschieben, fassen wir das erhaltene Resultat vorerst noch in den Satz zusammen: \emph{Jede binäre biquadratische Form hat zwei rationale Invarianten \(G_2\), \(G_3\) vom Gewichte vier resp. sechs und homogen und ganz vom zweiten bez. dritten Grade in den Coefficienten.}

Da \(G_2\) und \(G_3\) die drei Invarianten \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) bis auf die Reihenfolge völlig bestimmen, so ergänzen wir die Lücke des letzten Paragraphen durch den Satz: Zwei Formen \(f\) und \(f'\) sind stets und nur dann einander äquivalent, wenn ihre bezüglichen Invarianten \(G_2\), \(G_3\) und \(G_2'\), \(G_3'\) eine Grösse \(r\) zu finden gestatten, die den Bedingungen genügt:
\[G_2' = r^4G_2, \quad G_3' = r^6G_3.\]
Es kommt dies ersichtlich darauf hinaus, \emph{dass für äquivalente Formen die \Sp{absolute Invariante}}
\[\frac{G_2^3}{G_3^2}\]
\emph{übereinstimmen muss.}

Wir kommen hier noch einmal auf die Specialfälle des \Go{de-1-1-1-s5}{§ 5} zurück, weil sich dieselben mit Hilfe der rationalen Invarianten in einfachster \NFolio{I}{13}Weise kennzeichnen lassen. Auf Grund von (1) berechnet man sofort: \emph{Die Bedingung des äquianharmonischen Falles ist}
\[G_2 = 0,\]
\emph{die des harmonischen}
\[G_3 = 0.\]

Hat \(f = 0\) eine Doppelwurzel, so verschwindet das Product \(A \cdot B \cdot C\), welches von einem numerischen Factor abgesehen sich in das andere umsetzt:
\[(\mathsf{B} - \Gamma)(\Gamma - \mathsf{A})(\mathsf{A} - \mathsf{B}).\]
Aber das Quadrat dieser Grösse ist eine ganze symmetrische Function von \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) und daher mit Rücksicht auf \(G_1 = 0\) eine ganze rationale Function von \(G_2\) und \(G_3\). Wir setzen dieselbe gleich \(4 \cdot 36^3 \cdot \Delta\) und bezeichnen \(\Delta\) als \emph{Discriminante der binären biquadratischen Form \(f\).} Eine leichte Rechnung ergiebt:
\[-4 \cdot 36^3 \cdot \Delta = 4G_2^3 + 27G_3^2. \tag{3}\]

\SecHead{\SecMark{1-1-1-s8}{§ 8. Die rationalen Invarianten in expliciter Form}}{§ 8.}{Die rationalen Invarianten in expliciter Form.}
Mit den Grössen \(G_2\), \(G_3\) haben wir zwei weiterhin sehr wichtige Invarianten gefunden, deren Darstellung in den Coefficienten der Form \(f\) nunmehr angegeben werden soll. Hier würde es eine sehr umfängliche Rechnung werden, wollten wir etwa dem Gange der bisherigen Entwickelung getreu die \(G_2\), \(G_3\) zunächst als symmetrische Functionen der \(z_1^{(i)}\), \(z_2^{(i)}\) wirklich hinschreiben und von da aus ihre Ausdrücke in den Coefficienten der binären Form ableiten. Vielmehr wollen wir ein indirectes Verfahren einschlagen, indem wir ausser der Invariantennatur von \(G_2\), \(G_3\) das schon bekannte Resultat verwerten, dass diese Grössen homogen und ganz vom zweiten resp. dritten Grade in den Coefficienten von \(f\) sind. Diese Methode ist deshalb gerechtfertigt, weil die Existenz der Invarianten \(G_2\), \(G_3\) nicht erst noch bewiesen werden muss. Wir zerlegen unsere Entwicklung in drei Schritte.

Es war ausführlich geschrieben
\[f(z_1, z_2) = az_1^4 + 4bz_1^3z_2 + 6cz_1^2z_2^2 + 4dz_1z_2^3 + ez_2^4.\]
Man bilde nun erstlich die lineare Substitution der Determinante 1:
\[z_1 = \sigma y_1, \quad z_2 = \frac{1}{\sigma} \cdot y_2\]
unter \(\sigma\) eine beliebige Constante verstanden. Die Coefficienten der transformierten Form werden ersichtlich
\[\sigma^4a, \quad \sigma^2b, \quad c, \quad \frac{1}{\sigma^2}d, \quad \frac{1}{\sigma^4}e,\]
während \(G_2\) und \(G_3\) durchaus unverändert bleiben müssen. Nun sind \NFolio{I}{14}diese letztere homogene ganze Combinationen der Coefficienten vom zweiten bez. dritten Grade. Daher folgt, \emph{dass \(G_2\) eine lineare Verbindung der folgenden Ausdrücke sein muss:}
\[ae, \quad bd, \quad c^2,\]
\emph{\(G_3\) aber eine gleiche Verbindung der Grössen:}
\[ace, \quad bcd, \quad ad^2, \quad b^2e, \quad c^3.\]

Wir denken uns zweitens \(G_2\) und \(G_3\) in den eben genannten Grössen linear und homogen mit unbestimmten Coefficienten aufgeschrieben und suchen die letzteren durch eine zweite lineare Transformation von der Determinante 1, bei der \(G_2\), \(G_3\) wieder unverändert bleiben müssen, zu bestimmen. Hierzu empfiehlt sich folgende Substitution
\[z_1 = y_1, \quad z_2 = y_1 + y_2.\]
Die Coefficienten der neuen Form sind der Reihe nach:
\[a + 4b + 6c + 4d + e, \quad b + 3c + 3d + e, \quad c + 2d + e, \quad d + e, \quad e.\]
Indem wir die neuen Coefficienten in die für \(G_2\) und \(G_3\) angeschriebenen Ausdrücke eintragen und mit den ursprünglichen Werten von \(G_2\), \(G_3\) die solchergestalt entspringenden neuen Werte bez. identificieren, finden wir, \emph{dass diese Grössen als Functionen der Coefficienten folgendermassen definiert sein müssen:}
\[\begin{aligned} G_2 &= k(ae - 4bd + 3c^2), \\ G_3 &= k'(ace + 2bcd - ad^2 - eb^2 - c^3). \end{aligned} \tag{1}\]

Dabei bedeuten \(k\) und \(k'\) numerische Factoren, die wir nun drittens noch zu bestimmen haben. Wir gehen zu dem Ende auf die kanonische Form zurück:
\[f = y_1(y_2 - y_1)(Ay_1 + By_2)y_2\]
und berechnen für sie die in den beiden Gleichungen (1) rechter Hand stehenden Ausdrücke. Man findet:
\[\begin{aligned} G_2 &= k \cdot \frac{A^2 + AB + B^2}{12}, \\ G_3 &= -k' \cdot \frac{(A - B)(2A^2 + 2B^2 + 5AB)}{432}. \end{aligned} \tag{2}\]
Der Vergleich mit der ursprünglichen Definition von \(G_2\) und \(G_3\) (1) \Go{de-1-1-1-s7}{§ 7} und die Beziehung der \(A\), \(B\), \(C\) zu den \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) liefern dann leicht \emph{die nachfolgenden Zahlwerte für \(k\), \(k'\):}
\[k = -36, \quad k' = 432. \tag{3}\]
Damit ist die explicite Darstellung von \(G_2\), \(G_3\) geleistet.

\NFolio{I}{15}\SecHead{\SecMark{1-1-1-s9}{§ 9. Die Invarianten g₂, g₃ und die absolute Invariante J}}{§ 9.}{Die Invarianten \(g_2\), \(g_3\) und die absolute Invariante \(J\).}
Das Wesentliche an den Invarianten \(G_2\), \(G_3\) sind ersichtlich nicht die Factoren \(k\), \(k'\), sondern die mit ihnen multiplicierten ganzen Functionen der Coefficienten \(a\), \(b \ldots\). Darum wollen wir statt \(G_2\), \(G_3\) fortan \emph{diese ganzen Functionen selbst, die wir dann \(g_2\), \(g_3\) nennen, als Invarianten von \(f\) einführen}\Fn{Die weiterhin oft zu brauchenden Invarianten \(g_2\), \(g_3\) finden sich historisch unter den ersten Beispielen für den von \Name{Cayley} concipierten allgemeinen Begriff der Invarianten. Man sehe \Name{Cayley}'s erste Arbeit im „Cambridge Mathem. Journal“ Bd. 4 p. 193 (1845), wo thatsächlich diejenige Invariante auftritt, die wir hier \(g_2\) nennen. Unmittelbaren Anteil an diesen ersten Untersuchungen hatte übrigens auch \Name{Boole}; ihm dankt man die Entdeckung der Invariante \(g_3\), sowie den Ausdruck der Discriminante in \(g_2\), \(g_3\). Man sehe \Go{de-f-I-209}{pag. 209} des eben citierten Bandes. \Name{Cayley}'s hier in Betracht kommende Arbeit ist wieder abgedruckt in dessen \emph{Collected Mathematical Papers} Bd. I \Go{de-f-I-80}{p. 80}--94 (Cambridge 1888).}. Wir setzen also:
\[\begin{aligned} g_2 &= ae - 4bd + 3c^2, \\ g_3 &= ace + 2bcd - ad^2 - b^2e - c^3. \end{aligned} \tag{1}\]

Die \emph{Discriminante} \(\Delta\), welche durch (3) \Go{de-1-1-1-s7}{§ 7} definiert ist, nimmt jetzt folgende Gestalt an:
\[\Delta = g_2^3 - 27g_3^2. \tag{2}\]

Vorübergehend haben wir auch bereits vorhin eine \emph{absolute Invariante} aus \(G_2\) und \(G_3\) zusammengesetzt. Als solche wollen wir fortan \emph{den Quotienten \(g_2^3 : \Delta\) wählen und bezeichnen ihn durch \(J\).} Wir haben dann:
\[J = \frac{g_2^3}{\Delta}, \quad J - 1 = \frac{27g_3^2}{\Delta}, \tag{3}\]
zwei Gleichungen, die wir gemeinsam schreiben in der einen fortlaufenden Proportion:
\[J : J - 1 : 1 = g_2^3 : 27g_3^2 : \Delta. \tag{4}\]

Die Beziehung dieser rationalen absoluten Invariante \(J\) zu der früher bereits erhaltenen irrationalen absoluten Invariante \(\lambda = -\frac{A}{B}\) lesen wir ohne Mühe aus den Formeln (2) des vorigen Paragraphen ab. Wir schreiben die entspringende Gleichung wieder als Proportion:
\[J : J - 1 : 1 = 4(\lambda^2 - \lambda + 1)^3 : (2\lambda^3 - 3\lambda^2 - 3\lambda + 2)^2 : 27\lambda^2(1 - \lambda)^2. \tag{5}\]

Es ist dies eine in der Theorie der regulären Körper sehr bekannte Gleichung. Man sehe „Ikos.“ pag. 44, wo die sechs Formen des Doppelverhältnisses
\[\lambda, \quad \frac{1}{\lambda}, \quad 1 - \lambda, \quad \frac{1}{1 - \lambda}, \quad \frac{\lambda}{\lambda - 1}, \quad \frac{\lambda - 1}{\lambda}\] \NFolio{I}{16}zugleich auch in ihrer Eigenschaft als die \emph{sechs Substitutionen einer Diedergruppe} auftreten. In der That geht denn auch Gleichung (5) durch die Substitutionen:
\[Z = \frac{1}{J}, \quad z_1 : z_2 = \frac{2\lambda - 1 - i\sqrt{3}}{2\lambda - 1 + i\sqrt{3}}\]
in die Gestalt über:
\[Z : Z - 1 : 1 = \left(\frac{z_1^3 - z_2^3}{2}\right)^2 : \left(\frac{z_1^3 + z_2^3}{2}\right)^2 : -(z_1z_2)^3,\]
in der man nun die gewohntere Form der \emph{Diedergleichung} für \(n = 3\) erkennt („Ikos.“ p. 60).

\SecHead{\SecMark{1-1-1-s10}{§ 10. Die zweite kanonische Form von f}}{§ 10.}{Die zweite kanonische Form von \(f\).}
Wir können die Bedeutung der Invarianten \(g_2\) und \(g_3\) für die Frage nach der Äquivalenz zweier Formen geradezu zur Anschauung bringen, indem wir hier eine zweite kanonische Gestalt für biquadratische binäre Formen besprechen, deren Coefficienten durch \(g_2\) und \(g_3\) in einfachster Weise ausgedrückt sind. Bei der Formulierung des folgenden Satzes wollen wir der Kürze halber die Specialfälle, dass eine dieser Invarianten verschwindet, ausschliessen. Wir können dann beweisen: \emph{Eine biquadratische binäre Form \(f\) mit den Invarianten \(g_2\) und \(g_3\) lässt sich auf \(16\) Weisen mittels linearer Substitutionen der Determinante \(1\)\Sic{k342} in die kanonische Gestalt bringen, die wir hier als zweite bezeichnen:}
\[f = y_2(4y_1^3 - g_2y_1y_2^2 - g_3y_2^3). \tag{1}\]
In derselben ist \(y_2\) einfacher Linearfactor; es werden sich also nur solche Formen \(f\) in die Gestalt (1) setzen lassen, die wenigstens \emph{einen einfachen} Linearfactor besitzen.

Es ist auch hier nicht unsere Absicht, durch ausführliche Rechnungen die wirkliche Form der Substitution\Sic{k002} anzugeben, welche eine allgemeine Form in diese specielle Gestalt überzuführen vermögen. Vielmehr wollen wir uns durch eine kurze indirecte Schlussweise von der Richtigkeit des gerade ausgesprochenen Satzes überzeugen.

Wir setzen den Fall, dass eine allgemeine Form \(f\) mit den Invarianten \(g_2\) und \(g_3\) mit einer speciellen \(f'\) äquivalent sei, von deren fünf Coefficienten die ersten drei diesen Forderungen entsprechen sollen: \(a' = 0\), \(b' = 1\), \(c' = 0\). Zudem möge die Äquivalenz durch 16 Substitutionen der Determinante \(\pm 1\) vermittelt sein.

Nach den gewonnenen Sätzen ist die einzige Bedingung, damit solches zutreffend ist, die, dass \(g_2\) und \(g_3\) auch die Invarianten von \(f'\) sind; denn Formen mit denselben Invarianten \(g_2\), \(g_3\) gehen in einander \NFolio{I}{17}über durch 16 lineare Substitutionen der Determinante \(\pm 1\). Setzen wir aber in die dergestalt zu fordernden Gleichungen:
\[\begin{aligned} g_2 &= a'e' - 4b'd' + 3c'^2, \\ g_3 &= a'c'e' + 2b'c'd' - a'd'^2 - b'^2e' - c'^3 \end{aligned}\]
die speciellen Werte der ersten drei Coefficienten ein, so folgt:
\[g_2 = -4d', \quad g_3 = -e',\]
und somit sind wir für die zu \(f\) äquivalente Form \(f'\) genau auf die rechte Seite von (1) geführt\Fn{Der harmonische, sowie der äquianharmonische Fall verhält sich wie der allgemeine, nur dass die Überführung in die kanonische Form (1) dann durch \(2 \cdot 16\), bez. \(3 \cdot 16\) Substitutionen vermittelt wird.}.

Wir zerlegen noch, der Bezeichnung von \Name{Weierstrass} folgend, den cubischen Factor von \(f\) in (1) in seine Linearfactoren\Fn{Man vgl. \Name{Schwarz}, \emph{Formeln und Lehrsätze zum Gebrauche der elliptischen Functionen} \Go{de-f-I-12}{pag. 12}.}:
\[y_2(4y_1^3 - g_2y_1y_2^2 - g_3y_2^3) = 4y_2(y_1 - e_1y_2)(y_1 - e_2y_2)(y_1 - e_3y_2). \tag{2}\]
Berechnen wir hier nach den Angaben von \Go{de-1-1-1-s2}{§ 2} die Invarianten \(A\), \(B\), \(C\), so kommt:
\[A = -4(e_2 - e_3), \quad B = -4(e_3 - e_1), \quad C = -4(e_1 - e_2), \tag{3}\]
sowie durch Übergang zu den \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\):
\[\mathsf{A} = 12e_1, \quad \mathsf{B} = 12e_2, \quad \Gamma = 12e_3. \tag{4}\]
Die Einführung der \(e_1\), \(e_2\), \(e_3\) deckt sich also im wesentlichen mit derjenigen der \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\), was für später festzuhalten ist.

\SecHead{\SecMark{1-1-1-s11}{§ 11. Geometrisches über die zweite kanonische Form}}{§ 11.}{Geometrisches über die zweite kanonische Form.}
Wir verweilen noch einen Augenblick bei der geometrischen Bedeutung unserer neuen kanonischen Form. Von den vier Wurzeln von \(f = 0\) hat eine im neuen Coordinatensystem der \(y_1 : y_2\) eine ganz specielle Lage, indem sie nach dem Unendlichkeitspunkte desselben (\(y_2 = 0\)) geworfen ist. Gleichzeitig sind die drei anderen Wurzeln gegeben durch:
\[4y_1^3 - g_2y_1y_2^2 - g_3y_2^3 = 0 \tag{1}\]
d. i. durch eine cubische Gleichung für \(y_1 : y_2\), in welcher das zweite Glied fehlt\Fn{Indem hier der Coefficient von \(y_1^3\) numerisch ist, bleibt ausgeschlossen (was bei Anwendung der kanonischen Form in Betracht kommt), dass einer der drei (1) befriedigenden Werte von \(y_1 : y_2\) unendlich wird.}. Letzterem Umstande zufolge verschwindet der nach \(y_2\) genommene Differentialquotient der linken Seite von (1) für \(y_2 = 0\), \NFolio{I}{18}\emph{so dass die lineare Polare des Punktes \(y_2 = 0\) in Bezug auf das Tripel der durch \((1)\) gegebenen Punkte mit \(y_1 = 0\) zusammenfällt.} Damit ist auch für den Nullpunkt unseres Coordinatensystems die geometrische Deutung gewonnen.

Indem wir in bezeichneter Weise eine Wurzel von \(f = 0\) vor den drei übrigen bei der Legung des Coordinatensystems der \(y\) auszeichnen, können wir dasselbe in vier verschiedenen Arten wählen. Es ist also wesentlich irrational. Dabei mag es befremden, dass sich die Irrationalität nicht schon in den Coefficienten unserer Normalform ausspricht, die doch rationale Functionen der \(a\), \(b\), \(c\), \(d\), \(e\) sind. Indessen beachte man doch, dass jegliche Form durch 16 Substitutionen der Determinante \(\pm 1\) in sich übergeführt wird, von denen aber nur vier geometrisch einen verschiedenen Effect nach sich ziehen, während sich die übrigen, die sich analytisch von jenen nur durch die Factoren \(i^\alpha\) der Substitutionscoefficienten unterscheiden, geometrisch mit der Wirkung jener decken. Bei unseren 16 Substitutionen, welche die kanonische Form (1) unverändert wieder erzeugen, nimmt nun das Coordinatensystem gerade die vierfach verschiedene Lage an, von der wir oben sprachen.

Ähnliche Bemerkungen hätten wir bereits bei Gelegenheit der ersten kanonischen Form zur Sprache bringen können. In der That wurde bei der zu derselben führenden Substitution jedem der vier Linearfactoren von \(f\) eine besondere Rolle zugewiesen, was mit der in dem Factor \(i^\alpha\) liegenden Vieldeutigkeit zusammen im ganzen 96 Transformationen einer gegebenen Form \(f\) in die betreffende Normalform ergiebt. Trotzdem hängen die Coefficienten der ersten kanonischen Form von denen der ursprünglichen nur sechswertig ab. Der gleiche Erklärungsgrund wie oben führt uns überhaupt zu dem allgemeinen Satze, welche Normalform von \(f\) wir auch zu Grunde legen wollen: \emph{Die Anzahl der Transformationen, welche \(f\) in eine Normalform überführen, ist immer \(16\)-mal grösser als die Vieldeutigkeit der dabei entspringenden Coefficienten.}

\SecHead{\SecMark{1-1-1-s12}{§ 12. Dritte kanonische Form von f}}{§ 12.}{Dritte kanonische Form von \(f\).}
Es soll noch eine dritte kanonische Form von \(f\) besprochen werden, die wir hier unter Benutzung einiger geometrischer Sätze sowie der Eigenschaften der Vierergruppe einführen. Wir knüpfen an den bekannten Satz, dass zwei auf einer Geraden gegebene Punktepaare eindeutig zwei andere Punkte bestimmen, welche die Eigenschaft haben, die Punkte jedes der gegebenen Paare harmonisch zu trennen. Aber das \(f(z_1, z_2) = 0\) entsprechende Punktquadrupel kann man auf \emph{drei} \NFolio{I}{19}Weisen in zwei Punktepaare spalten, und jeder dieser Spaltungen wird in eben bezeichneter Weise ein neues Punktepaar der Geraden zugeordnet sein.

Bei den vier geometrisch verschiedenen Transformationen des Punktquadrupels \(f = 0\) in sich erleiden die vier Punkte desselben die oben genannten Permutationen der Vierergruppe, und es ist sofort ersichtlich, dass eine einmal gewählte unter den drei Spaltungen des Quadrupels in zwei Punktepaare bei diesen vier Transformationen durchaus stets wieder in sich übergehen muss (cf. \Go{de-1-1-1-s3}{§ 3}). Damit aber bleibt auch das jeder Spaltung entsprechende harmonisch trennende Punktepaar, vielleicht abgesehen von einer Vertauschung der beiden Punkte des einzelnen Paares, bei den vier in Rede stehenden Transformationen fest. \emph{Solcher festbleibender Punktepaare finden wir also auf der Geraden insgesamt drei.}

Nun bilden andrerseits jene vier linearen Substitutionen des Quotienten \(z_1 : z_2\) eine Vierergruppe linearer Substitutionen einer Veränderlichen, auf deren bekannte Eigenschaften wir jetzt zurückgehen. Dabei wollen wir, da doch auch die complexen Werte des Quotienten \(z_1 : z_2\) hier zuzulassen sind, nicht mehr von einer Geraden mit dem binären Coordinatensystem der \(z_1\), \(z_2\), sondern für den Augenblick unter engem Anschluss der Bezeichnungsweise an die vorliegenden Verhältnisse von der complexen Ebene \(z_1 : z_2\) sprechen. Dann ist es von „Ikos.“ p. 12, 13 her bekannt, dass es in der complexen Ebene von \(z_1 : z_2\) gerade nur \emph{ein} Tripel von Punktepaaren giebt, das gegenüber den vier Substitutionen der Vierergruppe in solcher Weise fest bleibt, wie wir das soeben an jenen drei Paaren harmonisch trennender Punkte erkannten.

Damit ist die gegenseitige Lage unserer drei Punktepaare erkannt, und nun ist es das Einfachste, wenn wir das Coordinatensystem der \(z_1\), \(z_2\) derart wählen, dass nach üblicher Projection der Ebene \(z_1 : z_2\) auf die Kugelfläche gerade die Figur zu Tage kommt, welche den Erörterungen in „Ikos.“ p. 12, 13 zu Grunde liegt. \emph{Unsere drei Punktepaare werden dann die Endpunkte der drei Axen eines der Kugel concentrischen regulären Oktaeders und bekommen somit unter günstigster Lagerung der Werte von \(z = z_1 : z_2\) die Argumente}
\[z = 0, \quad \infty; \quad 1, \quad -1; \quad i, \quad -i.\]

Auf das solchergestalt gewonnene Coordinatensystem \(z_1\), \(z_2\) gründen wir nun unsere neue Normalform für \(f\). Stellen wir vorab die 16 Substitutionen auf, welche dieselbe in sich überführen werden, so berechnen sich diese von „Ikos.“ p. 37 Formel (21) aus ohne Mühe als
\NFolio{I}{20}\[\begin{aligned} z_1' &= \pm i^\alpha z_1, & z_2' &= i^\alpha z_2, \\ z_1' &= \pm i^\alpha z_2, & z_2' &= i^\alpha z_1. \end{aligned} \tag{1}\]
Dementsprechend werden in unserer dritten kanonischen Form von \(f\) alle ungeraden Potenzen der Variabelen ausfallen, und überdies müssen die Coefficienten von \(z_1^4\) und \(z_2^4\) einander gleich werden. \emph{Man hat also:}
\[f = M(z_1^4 + z_2^4) + 6Nz_1^2z_2^2, \tag{2}\]
\emph{eine Form, die man offenbar folgendermassen in zwei Factoren spalten kann:}
\[f = (\mu_2^2z_1^2 - \mu_1^2z_2^2)(\mu_1^2z_1^2 - \mu_2^2z_2^2). \tag{3}\]
\emph{Dieses ist die kanonische Gestalt von \(f\), um die es uns zu thun war.}

\SecHead{\SecMark{1-1-1-s13}{§ 13. Weiteres über die dritte kanonische Form. Anschluss an die Theorie der regulären Körper}}{§ 13.}{Weiteres über die dritte kanonische Form. Anschluss an die Theorie der regulären Körper.}
Die in der dritten kanonischen Form auftretenden Coefficienten \(M\), \(N\) oder auch \(\mu_1\), \(\mu_2\) können wir leicht mit den rationalen Invarianten \(g_2\), \(g_3\) in Verbindung setzen. Anwendung der Formeln (1) \Go{de-1-1-1-s9}{§ 9} ergiebt:
\[g_2 = M^2 + 3N^2, \quad g_3 = (M^2 - N^2)N, \tag{1}\]
und hieraus folgt:
\[\begin{aligned} 12g_2 &= \mu_1^8 + 14\mu_1^4\mu_2^4 + \mu_2^8, \\ 216g_3 &= \mu_1^{12} - 33\mu_1^8\mu_2^4 - 33\mu_1^4\mu_2^8 + \mu_2^{12}. \end{aligned} \tag{2}\]
Für die Discriminante findet man weiter:
\[16\Delta = \mu_1^4\mu_2^4(\mu_1^4 - \mu_2^4)^4. \tag{3}\]

Als eine \emph{neue absolute irrationale Invariante} reihen wir dem \(\lambda\) den Quotienten von \(\mu_1\) und \(\mu_2\) an:
\[\mu = \frac{\mu_1}{\mu_2}.\]

Dieses \(\mu\) erweist sich dann auf Grund von (2) und (3), sowie (4) \Go{de-1-1-1-s9}{§ 9} mit \(J\) durch die Gleichung verknüpft:
\[\begin{aligned} J : J - 1 : 1 = (\mu^8 + 14\mu^4 + 1)^3 &: (\mu^{12} - 33\mu^8 - 33\mu^4 + 1)^2 \\ &: 108\mu^4(\mu^4 - 1)^4. \end{aligned} \tag{4}\]
Das ist aber die \emph{Oktaedergleichung}\Fn{Cf. „Ikos.“ p. 60 Formel (62\textsuperscript{a}).}, und somit ist \(\mu\) als algebraische Function 24\textsuperscript{sten} Grades von \(J\) die Oktaederirrationalität.

Den Zusammenhang zwischen \(\mu\) und \(\lambda\) gewinnt man durch Zerspaltung von (3) \Go{de-1-1-1-s12}{§ 12} in seine Linearfactoren:
\[f = (\mu_1z_1 - \mu_2z_2)(\mu_2z_1 - \mu_1z_2)(\mu_1z_1 + \mu_2z_2)(\mu_2z_1 + \mu_1z_2). \tag{5}\] \NFolio{I}{21}Unter Einhaltung dieser Factorenfolge kommt für die Invarianten \(A\), \(B\), \(C\):
\[A = -(\mu_1^2 - \mu_2^2)^2, \quad B = -4\mu_1^2\mu_2^2, \quad C = (\mu_1^2 + \mu_2^2)^2\]
und demnach als Beziehung zwischen \(\lambda\) und \(\mu\):
\[\lambda : \lambda - 1 : 1 = \left(\frac{\mu^2 - 1}{2}\right)^2 : \left(\frac{\mu^2 + 1}{2}\right)^2 : -\mu^2. \tag{6}\]
\emph{Damit ist aufs neue eine Diedergleichung}\Fn{„Ikos.“ p. 60 Formel (60).} \emph{gefunden und zwar diesmal die für \(n = 2\).} Überhaupt subsumieren sich demgemäss die zwischen den drei absoluten Invarianten \(J\), \(\lambda\), \(\mu\) aufgefundenen Beziehungen \emph{ohne Ausnahme unter die Gleichungen der regulären Körper.}

Handeln wir endlich noch von der Vieldeutigkeit des der dritten kanonischen Form zu Grunde liegenden Coordinatensystems. Jeder der drei Oktaederdiagonalen wurde bei Legung desselben eine besondere Rolle zugewiesen, \emph{so dass wir das der Form \((2)\) § \(12\) zu Grunde liegende Coordinatensystem \(z_1\), \(z_2\) auf sechs Weisen wählen können}, den sechs Permutationen von drei Dingen entsprechend. Das entspricht dem Umstande, dass mit gegebener Form und also gegebenen \(g_2\), \(g_3\) die Gleichungen (1) nach \(M\), \(N\) aufgelöst sechs Lösungssysteme geben. Infolge des Schlusssatzes in \Go{de-1-1-1-s11}{§ 11} folgt somit, \emph{dass sich jede Form \(f\) durch \(96\) lineare Substitutionen der Determinante \(\pm 1\) in die dritte kanonische Form setzen lässt.}

Solches können wir noch weiter verfolgen an der vollends in Linearfactoren gespaltenen Form (5). Es muss 96 lineare Substitutionen der Determinante \(\pm 1\) für \(z_1\), \(z_2\) geben, welche (5) wieder in eine Form derselben Gestalt überführen. Wir können die 96 Transformationen der Formen (5) in einander dadurch zum Ausdruck bringen, dass wir bei unveränderten \(z_1\), \(z_2\) die 96 parallel gehenden linearen Substitutionen der Determinante \(\pm 1\) für \(\mu_1\), \(\mu_2\) aufschreiben. Man bestätigt leicht, dass sie von der folgenden Gestalt sind:
\[\begin{gathered} \mu_1' = e^{\frac{\pi i\alpha}{4}}\mu_k, \quad \mu_2' = \pm e^{-\frac{\pi i\alpha}{4}}\mu_l, \\ \sqrt{2}\mu_1' = e^{\frac{\pi i\alpha}{4}}(\mu_1 + i^\beta\mu_2), \quad \sqrt{2}\mu_2' = \pm e^{-\frac{\pi i\alpha}{4}}(i^{-\beta}\mu_1 - \mu_2), \\ (\alpha = 1, 2, 3, \cdots, 8; \quad \beta = 1, 2, 3, 4; \quad k, l = 1, 2). \end{gathered} \tag{7}\]
Immer vier dieser Substitutionen unterscheiden sich nur durch die Potenz von \(i\), die den Substitutionscoefficienten gemeinsam ist. Beim Fortgang zum Quotienten \(\mu\) ziehen sich daher die 96 Substitutionen auf nur 24 verschiedene zusammen. \emph{Dabei kommen denn die \(24\) Oktaedersubstitutionen}\Fn{„Ikos.“ p. 43 Formel (31\textsuperscript{a}).} \emph{zu Tage:}
\[\mu' = i^\alpha\mu, \quad \frac{i^\alpha}{\mu}, \quad i^\alpha \cdot \frac{\mu + 1}{\mu - 1}, \quad i^\alpha \cdot \frac{\mu - 1}{\mu + 1}, \quad i^\alpha \cdot \frac{\mu + i}{\mu - i}, \quad i^\alpha \cdot \frac{\mu - i}{\mu + i}. \tag{8}\]

\NFolio{I}{22}Es würde natürlich möglich sein, auf dem begonnenen Wege weiter zu gehen und noch neue irrationale Invarianten von \(f\) herbeizuschaffen. Inzwischen begnügen wir uns mit den nun gegebenen Entwicklungen und gehen zu deren Anwendung auf das elliptische Integral erster Gattung.

\SecHead{\SecMark{1-1-1-s14}{§ 14. Normalformen des elliptischen Integrals erster Gattung}}{§ 14.}{Normalformen des elliptischen Integrals erster Gattung.}
Statt mit dem elliptischen Integral erster Gattung operieren wir hier zweckmässiger mit dessen Differential, welches wir in der Form anschreiben:
\[du = \frac{dz}{\sqrt{az^4 + 4bz^3 + 6cz^2 + 4dz + e}}.\]
Der Übergang zum Integral erfordert nicht mehr als die Festlegung des Integrationsweges auf der zweiblättrigen Riemann'schen Fläche, welche man der Quadratwurzel im Nenner des Differentials entsprechend zu construieren hat. Da es sich indessen vorab nur um das Bildungsgesetz des Differentials handelt, so lassen wir den Integrationsweg, der zum Integral \(u\) führen würde, ganz ausser Acht und bleiben also kurzweg bei \(du\).

Anschliessend an die voraufgehenden Erörterungen werden wir übrigens auch hier die homogene Schreibweise \(z_1\), \(z_2\) statt \(z = \frac{z_1}{z_2}\) beibehalten, so dass wir zu setzen haben:
\[dz = \frac{z_2dz_1 - z_1dz_2}{z_2^2},\]
während der Radicand im Nenner des Differentials direct in unsere binäre biquadratische Form \(f(z_1, z_2)\) übergeht:
\[du = \frac{z_2dz_1 - z_1dz_2}{\sqrt{f(z_1, z_2)}}. \tag{1}\]

Diese Schreibweise giebt uns zuvörderst das Mittel, das Verhalten von \(du\) gegenüber linearen Transformationen von \(z\) in Erfahrung zu bringen. Komme die Substitution der Determinante \(r\):
\[z_1 = az_1' + bz_2', \quad z_2 = cz_1' + dz_2'\]
zur Ausübung, so ist erstlich:
\[z_2dz_1 - z_1dz_2 = r(z_2'dz_1' - z_1'dz_2'),\]
während \(f\) übergehen möge in:
\[f'(z_1', z_2') = f(z_1, z_2).\]
Demgemäss findet sich für das Differential:
\[\frac{z_2'dz_1' - z_1'dz_2'}{\sqrt{f'(z_1', z_2')}} = r^{-1} \cdot \frac{z_2dz_1 - z_1dz_2}{\sqrt{f(z_1, z_2)}}. \tag{2}\] \NFolio{I}{23}\emph{Das elliptische Differential erster Gattung verhält sich demnach gegenüber linearer Transformation wie eine Covariante der Grundform \(f\) und zwar wie eine solche vom Gewichte \(-1\)} (vgl. Math. Ann. Bd. XIV (1878) p. 112).

Jede kanonische Form von \(f\) liefert uns jetzt eine Normalform für das Differential \(du\), und da wir die kanonischen Gestalten jederzeit durch Substitutionen der Determinante 1 aus der allgemeinsten Form \(f\) herstellten, so geht \(du\), ohne noch einen Factor anzunehmen, direct in die bezügliche Normalform über. Stellen wir nun die Normalformen zusammen, wie sie der ersten, zweiten und dritten kanonischen Form von \(f\) entsprechen werden:
\[\begin{aligned} \text{I.}\quad du &= \frac{z_2dz_1 - z_1dz_2}{\sqrt{z_1(z_2 - z_1)(Az_1 + Bz_2)z_2}}, \\ \text{II.}\quad du &= \frac{z_2dz_1 - z_1dz_2}{\sqrt{z_2(4z_1^3 - g_2z_1z_2^2 - g_3z_2^3)}}, \\ \text{III.}\quad du &= \frac{z_2dz_1 - z_1dz_2}{\sqrt{(\mu_2^2z_1^2 - \mu_1^2z_2^2)(\mu_1^2z_1^2 - \mu_2^2z_2^2)}}. \end{aligned}\]
Hier ist aber sehr zu betonen, dass die Variabeln \(z_1\), \(z_2\) jeder einzelnen dieser Formeln besondere Bedeutung haben, indem sie immer durch eine besondere Substitution der Determinante 1 aus den Variabeln \(z_1\), \(z_2\) von (1) hervorgehen.

Sollen wir uns jetzt der sonst üblichen Schreibweise anschliessen, so ist zuvörderst wiederum zurückzukehren zur nichthomogenen Schreibweise \(z\). Solches genügt aber für die Formen I und III noch nicht. I und III nämlich führen zu denjenigen Normalintegralen, welche auch bereits die ältere Theorie kennt. Dabei fällt es denn ins Gewicht, dass man früher nur solche Grössen bei den Normalformen benutzte, welche mit unseren \emph{absoluten} Invarianten übereinkommen. Wir werden demgemäss die rechten Seiten von I und III noch so umzugestalten haben, dass in denselben nur noch das Doppelverhältnis \(\lambda\) bez. die Oktaederirrationalität \(\mu\) auftritt. So gewinnen wir die Formen:
\[\begin{aligned} \text{I\textsuperscript{a}.}\quad \sqrt{B} \cdot du &= \frac{dz}{\sqrt{z(1 - z)(1 - \lambda z)}}, \\ \text{II\textsuperscript{a}.}\quad du &= \frac{dz}{\sqrt{4z^3 - g_2z - g_3}}, \\ \text{III\textsuperscript{a}.}\quad \mu_2^2 \cdot du &= \frac{dz}{\sqrt{(\mu^2 - z^2)(1 - \mu^2z^2)}}. \end{aligned}\]
In der letzten Formel führen wir überdies noch die Substitution
\[z = \mu y\]
aus, wodurch letzten Endes erhalten wird:
\[\text{III\textsuperscript{b}.}\quad \mu_2^2du = \frac{dy}{\sqrt{(1 - y^2)(1 - \mu^4y^2)}}.\]

\NFolio{I}{24}\SecHead{\SecMark{1-1-1-s15}{§ 15. Benennung der Normalformen. Geschichtliches}}{§ 15.}{Benennung der Normalformen. Geschichtliches.}
Wie die Theorie der elliptischen Functionen jetzt vorliegt, sind die Formen I\textsuperscript{a}, II\textsuperscript{a} und III\textsuperscript{b} des Differentials erster Gattung die wichtigsten. Die ihnen entsprechenden Integrale führen besondere Benennungen, von denen wir hier noch handeln wollen. Aus II\textsuperscript{a} entspringt durch Integration eine Normalform des Integrals erster Gattung, die wir, dem allgemeinen Gebrauche folgend, als die \Name{Weierstrass}'sche benennen. In der That ist Hr. \Name{Weierstrass} der Erste gewesen, der von dieser Integralform beginnend die Theorie der elliptischen Functionen consequent entwickelt hat\Fn{In seinen Berliner Vorlesungen.}.

Es schliesst das nicht aus, dass die nämliche Integralform von anderen schon vorher bemerkt wurde. So finden sich in einer grossen Abhandlung von \Name{Eisenstein}\Fn{\emph{Genaue Untersuchung der unendlichen Doppelproducte, aus welchen die elliptischen Functionen als Quotienten zusammengesetzt sind}, Crelle's Journal Bd. 35 (1847) oder Eisenstein's Mathem. Abhandl. (Berlin, 1847) p. 213.} Formeln, welche sich auf die hier in Rede stehende Normalform des Integrals beziehen, nur dass die Invariantennatur der hier mit \(g_2\) und \(g_3\) bezeichneten Grössen Eisenstein selbstverständlich unbekannt war. Eisenstein's Abhandlung ist vielmehr auf der doppelten Periodicität basiert, ein Princip, das dann hernach auch für Herrn Weierstrass bei der Gewinnung der fundamentalen Function \(\sigma(u)\) wesentlich zu Grunde lag. Auf diese interessanten Beziehungen zwischen Eisenstein's Abhandlung und Weierstrass' Theorie kommen wir später nochmals zurück.

Andrerseits ist Hr. \Name{Hermite} seit lange von der Invariantentheorie aus zur Normalform II\textsuperscript{a} gelangt, nachdem ja bereits 1845 durch Cayley und Boole die Entdeckung der Invarianten \(g_2\) und \(g_3\) geschehen war. Hermite teilte Hrn. Cayley seine auf die Transformation des Integrals bezüglichen Entwicklungen mit, welcher letztere sie dann bei Gelegenheit zweier Abhandlungen\Fn{Man sehe Cr. J. Bd. 50 (1855) p. 287, sodann namentlich „\emph{sur quelques formules pour la transformation des intégrales elliptiques}“, Cr. J. Bd. 55 (1858) p. 23 u. f.} weiteren Kreisen zugänglich machte. Die Transformation auf die Normalform geschieht dortselbst übrigens nicht vermittelst linearer Substitutionen, sondern vielmehr durch Anwendung einer merkwürdigen Transformation vierten Grades, über welche man das Nähere in der zweiten der eben genannten Cayley'schen Arbeiten findet.

Die Form I\textsuperscript{a} des Differentials \(du\) führt auf das \Name{Riemann}'sche \emph{Normalintegral:}
\NFolio{I}{25}\[\int\frac{dz}{\sqrt{z(1 - z)(1 - \lambda z)}}, \tag{1}\]
eine Benennung, die darin ihren Grund hat, weil man die bei Jacobi und anderen vorkommenden Entwicklungen immer auf I\textsuperscript{a} als Normalform beziehen muss, wenn man den allgemeinen von Riemann in der Theorie der Abel'schen Functionen gegebenen Definitionen gerecht werden will. Übrigens ist diese Integralform (1) auch Jacobi keineswegs fremd. Nur hat derselbe den Sachverhalt dadurch unkenntlich gemacht, dass er wiederholt, wenn er zu einem Integrale (1) kommt, um Anschluss an die ältere Bezeichnung von Legendre zu erreichen, die sogleich unter (3) genannte quadratische Transformation in Anwendung bringt. Übrigens ist (1) diejenige Normalform des Integrals, welche der Auffassungsweise der neueren synthetischen Geometrie am nächsten steht, insofern ja \(\lambda\) das Doppelverhältnis der vier Verschwindungspunkte von \(f\) vorstellt.

Die Form III\textsuperscript{b} endlich ergiebt das \Name{Legendre}'sche \emph{Normalintegral:}
\[\int\frac{dz}{\sqrt{(1 - z^2)(1 - \mu^4z^2)}}. \tag{2}\]
Dass man dasselbe durch \emph{lineare} Transformation von \(z\) erreichen kann, und dass dabei die verschiedenen Werte der Constanten, die wir hier \(\mu\) nennen, sehr einfach linear mit einander zusammenhängen, hat \Name{Abel}\Fn{Man vgl. z. B. die neue Ausgabe der Abel'schen Werke von Sylow und Lie, p. 459 Formel (9).} wiederholt hervorgehoben. Aber es ist dann wieder Hr. \Name{Cayley} gewesen, der von der Invariantentheorie aus dieser Normalform (2) gerecht wurde, indem er die Beziehung derselben zu den rationalen Invarianten aufwies\Fn{Abschnitt III der schon gen. Arbeit in Cr. J. Bd. 55 p. 21 u. f., woselbst sich die Elemente finden, aus denen man die Oktaedergleichung aufbauen könnte.}.

Die Übereinstimmung mit der gewöhnlichen Schreibweise würde übrigens erst dadurch erzielt werden, dass wir in (1) und (2) \(k^2\) statt \(\lambda\) bez. \(\mu^4\) schreiben. Die Bedeutung der Grösse \(k\), so wie sie in der Litteratur auftritt, erscheint hiernach als eine doppelte. Das eine Mal ist \(k\) die Quadratwurzel aus dem Doppelverhältnis \(\lambda\), das andere Mal das Quadrat der Oktaederirrationalität \(\mu\). Dass man für beide Grössen dieselbe Bezeichnung wählen konnte, hat seinen Grund in dem Umstande, dass das Integral, welches wir hier das \Name{Riemann}'sche nennen, durch die einfache Substitution:
\[z = y^2 \tag{3}\]
in ein mit 2 multipliciertes \Name{Legendre}'sches Integral übergeht:
\[\int\frac{dz}{\sqrt{z(1 - z)(1 - \lambda z)}} = 2\int\frac{dy}{\sqrt{(1 - y^2)(1 - \lambda y^2)}}. \tag{4}\]

\NFolio{I}{26}Da wir indessen durchgängig nur \emph{lineare Substitutionen} für die Transformation des Integrals zugelassen haben, so können wir der so gewonnenen \Name{Legendre}'schen Normalform, in deren Nenner das Doppelverhältnis \(\lambda\) auftritt, wenigstens an dieser Stelle nicht Rechnung tragen. Wir werden also, um Missverständnissen zu entgehen, überhaupt die Bezeichnung \(k\), wo es angeht, meiden und weiterhin zwischen dem Doppelverhältnis \(\lambda\) und der Oktaederirrationalität \(\mu\) unterscheiden. Die Bezeichnung „\emph{Modul}“ aber, die man gewöhnlich dem \(k\) ausschliesslich beilegt, \emph{übertragen wir gleichförmig auf die absoluten Invarianten \(J\), \(\lambda\), \(\mu\)}, sowie auf eine grosse Reihe weiterer Grössen, die wir späterhin kennen lernen werden.

\clearpage
\UnitStart{1-1-2}{3}{I, 2. Von den Perioden des elliptischen Integrals erster Gattung}{4}
\NFolio{I}{27}\ChapNo{Zweites Kapitel.}\ChapTitle{Von den Perioden des elliptischen Integrals erster Gattung.}
Im vorigen Kapitel sind mehrere Invarianten der biquadratischen binären Form eingeführt und in ihren gegenseitigen Beziehungen untersucht worden. Wie wir schon oben sagten, würde es nicht schwer halten, die Zahl dieser Invarianten auf algebraischem Wege durch neu hinzukommende noch weiter zu mehren; doch würden wir dadurch nur unseren späteren Arbeitsstoff teilweise anticipieren. Es soll demnach die weitere Untersuchung algebraischer Invarianten hier unterbrochen werden, wir untersuchen vielmehr sie überspringend gewisse andere Grössen, die den Namen \emph{transcendenter Invarianten der biquadratischen binären Form} verdienen. Es sind dies keine anderen, als die Perioden desjenigen elliptischen Integrals erster Gattung, in dessen Integrand die eben gemeinte Form unter dem Quadratwurzelzeichen eingeht.

\SecHead{\SecMark{1-1-2-s1}{§ 1. Paare primitiver Perioden des Integrals erster Gattung}}{§ 1.}{Paare primitiver Perioden des Integrals erster Gattung.}
Zum Zwecke der nächsten Überlegungen schreiben wir das elliptische Integral erster Gattung in der nichthomogenen Form:
\[u = \int\frac{dz}{y}, \quad y = \sqrt{az^4 + 4bz^3 + 6cz^2 + 4dz + e}. \tag{1}\]
Zur rechts stehenden Irrationalität \(y\) gehört eine Riemann'sche Fläche, welche die \(z\)-Ebene doppelt überdeckt. Die vier Verzweigungspunkte, in denen die beiden Blätter dieser Fläche zusammenhängen, sind die vier Punkte \(z\), in denen \(y^2\) verschwindet. Wir denken diese vier Punkte in beliebiger Ordnung durch Nummern 1, 2, 3, 4 unterschieden und nehmen etwa an, dass sich beide Blätter zwischen 1 und 2 und dann auch zwischen 3 und 4 in Verzweigungsschnitten durchsetzen. (Vgl. die sogleich folgende Figur.)

\emph{Jeder geschlossene Weg auf der Riemann'schen Fläche liefert alsdann für das Integral \(u\), wofern wir es von einem Punkte dieses Weges beginnend über dessen ganze Ausdehnung hinführen, einen Wert, den wir} \NFolio{I}{28}\emph{als eine Periode des Integrals \(u\) bezeichnen.} Lässt sich der in Rede stehende geschlossene Weg ohne Zerreissen auf einen Punkt zusammenziehen, so wird freilich der zugehörige Integralwert verschwinden. Solche Wege schliessen wir daher von der Benennung der Periodenwege aus.

Insbesondere ziehen wir uns jetzt auf der Fläche einen solchen Periodenweg, der nur der einen Bedingung genügen soll, \emph{sich selbst nicht zu überkreuzen.} Ein Beispiel ist der in \Go{de-fig-1-001}{Fig. 1} mit Kreuzen versehene, längs seines Verlaufs im unteren Blatte punktierte Weg, über welchen das Integral \(u\) in der Pfeilrichtung geführt die Periode \(\omega_1\) geben möge.

\Figure{1-001}{Fig.~1.}
Man sehe jetzt den beschriebenen Periodenweg als einen \emph{Querschnitt} der Fläche an. Immer ist es dann noch möglich, vom einen Ufer des gezogenen Querschnitts auf geschlossener Bahn zum gegenüberliegenden Ufer zu gelangen, ohne jenen Querschnitt zu überspringen\Fn{Zur näheren Erläuterung ziehe man neben \Name{Riemann}'s Originalschriften namentlich heran C. \Name{Neumann}, \emph{Vorlesungen über Riemann's Theorie der Abelschen Integrale} (zweite Auflage, 1884). Doch sind die sogleich zu nennenden primitiven Periodenpaare dort nicht in Riemann's ursprünglicher Allgemeinheit eingeführt, an der wir doch im Texte festgehalten haben.}. Diese neue geschlossene Bahn können wir dann ersichtlich auch derart annehmen, dass sie sich selbst nirgends überkreuzt. So z. B. leistet in obiger Figur der zweite, zur Unterscheidung vom ersten mit Kreisen versehene Weg das Verlangte. Möge das Integral, in der Pfeilrichtung über ihn geführt, die Periode \(\omega_2\) liefern.

Führen wir den neuen auf \(\omega_2\) führenden Weg gleichfalls als Querschnitt der \Name{Riemann}'schen Fläche ein, so ist dieselbe nun derart \NFolio{I}{29}zerschnitten, dass jeder dritte noch hinzukommende irgendwie gezogene Querschnitt sie in getrennte Stücke zerfällt. Durch jene beiden Querschnitte ist unsere Fläche somit in eine \emph{einfach zusammenhängende} zerlegt.

In dieser einfach zusammenhängenden Fläche ist aber das Integral \(u\) eine \emph{eindeutige} Function seiner oberen Grenze. Es finden dabei in sehr bekannter Weise für diese eindeutige Function in gegenüberliegenden Uferpunkten jedes der beiden Querschnitte Wertdifferenzen statt, die längs des ganzen Querschnitts constant sind. Für den Fall der \Go{de-fig-1-001}{Figur 1} wird diese Differenz längs des ersten Querschnitts \(\omega_2\), längs des anderen \(\omega_1\) sein.

Führen wir jetzt das Integral von festgewählter unterer Grenze zu einer vorgeschriebenen oberen, so sei der zwischen beiden Grenzen verlaufende Integrationsweg einmal ein völlig beliebiger auf der unzerschnittenen Fläche, das andere Mal auf die zerschnittene Fläche eingeschränkt. Während wir dort \(u'\) als Integralwert erhalten, möge im zweiten Falle \(u\) kommen. Dann ist es eine bekannte Folgerung aus den beschriebenen Verhältnissen, \emph{dass}
\[u' = u + m_1\omega_1 + m_2\omega_2 \tag{2}\]
\emph{ist, mit ganzen Zahlen \(m_1\), \(m_2\).} Zudem ist die Vieldeutigkeit des zu der unzerschnittenen Fläche gehörigen \(u'\) eine derartige, \emph{dass in \((2)\) jede gewünschte Combination positiver oder negativer ganzer Zahlen \(m_1\), \(m_2\) durch geeignete Integrationswege und zwar noch in der mannigfaltigsten Weise erreicht werden kann.}

Nach dem eben gewonnenen Satze lässt sich jede Periode des Integrals \(u\) aus \(\omega_1\), \(\omega_2\) in der Form \(m_1\omega_1 + m_2\omega_2\) darstellen, und wir haben, wofern \(m_1\), \(m_2\) alle Combinationen ganzer Zahlen durchlaufen, geradezu die Gesamtheit der Perioden von \(u\) erhalten. In diesem Sinne heissen \(\omega_1\), \(\omega_2\) \emph{ein Paar primitiver Perioden.} Unsere beiden obbeschriebenen Periodenwege, wie sie z. B. in \Go{de-fig-1-001}{Fig. 1} auf die besonderen Perioden \(\omega_1\), \(\omega_2\) führten, können nun, wie man leicht erkennt, noch in der mannigfaltigsten Art gewählt werden, so dass man denn auch primitive Periodenpaare in mannigfaltigster Weise erhalten kann. Wir wollen eine Beziehung zwischen diesen primitiven Paaren aufstellen. Sei \(\omega_1'\), \(\omega_2'\) ein neues Paar primitiver Perioden, so wird sich die Gesamtheit der Perioden von \(u\) nunmehr durch \((m_1'\omega_1' + m_2'\omega_2')\) darstellen, wo \(m_1'\), \(m_2'\) alle Combinationen ganzer Zahlen durchlaufen. Der Wertcomplex \((m_1'\omega_1' + m_2'\omega_2')\) wird daher in seiner Gesamtheit mit dem anderen \((m_1\omega_1 + m_2\omega_2)\) geradezu coincidieren. Insbesondere muss sowohl \(\omega_1'\), wie \(\omega_2'\) eine ganzzahlige Combination von \(\omega_1\), \(\omega_2\) sein:
\[\omega_1' = \alpha\omega_1 + \beta\omega_2, \quad \omega_2' = \gamma\omega_1 + \delta\omega_2. \tag{3}\] \NFolio{I}{30}Aber auch umgekehrt müssen \(\omega_1\), \(\omega_2\) ganzzahlig in \(\omega_1'\), \(\omega_2'\) darstellbar sein. Die Gleichungen (3) sind demnach ganzzahlig umkehrbar, und wir haben den Satz: \emph{Bilden neben \(\omega_1\), \(\omega_2\) auch \(\omega_1'\), \(\omega_2'\) ein Paar primitiver Perioden, so sind in den zwischen ihnen bestehenden Gleichungen \((3)\) \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) ganze Zahlen der Determinante \(\pm 1\):}
\[\alpha\delta - \beta\gamma = \pm 1. \tag{4}\]

\SecHead{\SecMark{1-1-2-s2}{§ 2. Die Perioden als Invarianten. Abhängigkeit von den rationalen Invarianten. Normierung der Perioden}}{§ 2.}{Die Perioden als Invarianten. Abhängigkeit von den rationalen Invarianten. Normierung der Perioden.}
Wir haben bereits in \Go{de-1-1-1-s14}{§ 14} des voraufgehenden Kapitels ausführlich erörtert, in welchem Sinne das Differential des Integrals \(u\) eine \emph{Covariante der Grundform \(f(z_1, z_2)\)} heissen sollte. Es war das eine Deutung der Gleichung:
\[\frac{z_2'dz_1' - z_1'dz_2'}{\sqrt{f'(z_1', z_2')}} = r^{-1}\frac{z_2dz_1 - z_1dz_2}{\sqrt{f(z_1, z_2)}}. \tag{1}\]
Wir integrieren jetzt diese Gleichung über einen beliebigen Periodenweg, den wir einerseits auf der über der \(z\)-Ebene construierten Riemann'schen Fläche, sodann entsprechend auf der Fläche für \(\sqrt{f(z_1', z_2')}\)\Sic{k003} ziehen. Möge dabei
\[\omega = \int\frac{z_2dz_1 - z_1dz_2}{\sqrt{f(z_1, z_2)}}\]
und entsprechend für die transformierte Fläche \(\omega'\) erhalten werden. Dann ist nach Gleichung (1)
\[\omega' = r^{-1}\omega. \tag{2}\]
\emph{Jede Periode des Integrals erster Gattung geht somit bei Ausführung der hier in Betracht gezogenen linearen Transformation in sich selbst multipliciert mit der \((-1)^{\text{ten}}\) Potenz der Substitutionsdeterminante über.} Wir können sie demnach eine \emph{transcendente Invariante der Grundform \(f\)} vom Gewichte \((-1)\) nennen. Dabei ist sie vermöge ihrer Definition homogen von der \(\left(-\frac{1}{2}\right)^{\text{ten}}\) Dimension in den Coefficienten der Grundform.

Als Invariante ist \(\omega\) von den fünf Coefficienten von \(f\) nur insoweit abhängig, dass sie auch als Function von \(g_2\) und \(g_3\) allein betrachtet werden kann. In der That konnten wir ja durch lineare Transformation der Determinante 1, bei welcher jede Periode \(\omega\), wie wir sahen, völlig ungeändert bleibt, die \Name{Weierstrass}'sche Normalform für das Integral erhalten. Alsdann ist aber
\[\omega = \int\frac{dy}{\sqrt{4y^3 - g_2y - g_3}}; \tag{3}\]
es hängt also \(\omega\) in der That nur von \(g_2\) und \(g_3\) ab. Jetzt ist das \NFolio{I}{31}Problem, mit dem wir uns in der Folge beschäftigen, \emph{die Abhängigkeit der Perioden von den rationalen Invarianten \(g_2\), \(g_3\) des näheren zu untersuchen.}

Eine erste Erleichterung bei diesem Unternehmen schaffen wir uns durch die Substitution:
\[y = \frac{g_3}{g_2}z,\]
wodurch Gleichung (3) die neue Form erhält:
\[\omega\sqrt{\frac{g_3}{g_2}} = \int\frac{dz}{\sqrt{4z^3 - \frac{27J}{J - 1}(z + 1)}}. \tag{4}\]
Wenn wir hiernach die Perioden als Functionen der beiden unabhängigen Variabelen:
\[X = \frac{g_2}{g_3}, \quad J \tag{5}\]
auffassen, statt sie auf \(g_2\), \(g_3\) zu beziehen, so ist der Erfolg der, dass die Abhängigkeit von \(X\) so überaus einfach ist, dass wir kein Wort mehr darüber zu verlieren brauchen und somit nur noch die Abhängigkeit von \(J\) der Betrachtung unterwerfen müssen.

Es kommt dies ersichtlich darauf hinaus, dass wir jede Periode \(\omega\) durch den Zusatzfactor \(\sqrt{\frac{g_3}{g_2}}\) „normieren“, wodurch sie zur \emph{absoluten Invariante:}
\[\Omega = \omega\sqrt{\frac{g_3}{g_2}} \tag{6}\]
wird. Als solche ist die normierte Periode \(\Omega\) nur noch von der \emph{einen} unabhängigen Variabelen \(J\) allein abhängig, und est\Sic{k004} ist die Art dieser Abhängigkeit, die wir nun zu untersuchen haben. Wir könnten uns dabei direct der Integralformen der Perioden und der ihnen zu Grunde liegenden geschlossenen Wege bedienen; inzwischen würden wir zur strengen Durchbildung dieser Methode noch gewisse andere Hilfsmittel der Untersuchung nötig haben, deren Entwicklung erst dem folgenden Kapitel vorbehalten bleibt.

Wir ziehen hier vielmehr mit Vorteil die Thatsache heran, \emph{dass die Perioden als Functionen von \(J\) einer linearen Differentialgleichung zweiter Ordnung genügen.} Hierauf weist schon der Umstand hin, dass sich jede Periode \(\Omega\) linear und ganzzahlig in zwei primitiven \(\Omega_1\), \(\Omega_2\) darstellt:
\[\Omega = m_1\Omega_1 + m_2\Omega_2.\] \NFolio{I}{32}Man findet hieraus nämlich durch Differentiation:
\[\begin{aligned} \frac{d\Omega}{dJ} &= m_1\frac{d\Omega_1}{dJ} + m_2\frac{d\Omega_2}{dJ}, \\ \frac{d^2\Omega}{dJ^2} &= m_1\frac{d^2\Omega_1}{dJ^2} + m_2\frac{d^2\Omega_2}{dJ^2}, \end{aligned}\]
und sodann durch Elimination von \(m_1\), \(m_2\):
\[\begin{gathered} \frac{d^2\Omega}{dJ^2} + \frac{d\Omega}{dJ} \cdot \left\{\frac{\Omega_1\frac{d^2\Omega_2}{dJ^2} - \Omega_2\frac{d^2\Omega_1}{dJ^2}}{\Omega_2\frac{d\Omega_1}{dJ} - \Omega_1\frac{d\Omega_2}{dJ}}\right\} \\ + \Omega \cdot \left\{\frac{\frac{d^2\Omega_1}{dJ^2} \cdot \frac{d\Omega_2}{dJ} - \frac{d^2\Omega_2}{dJ^2} \cdot \frac{d\Omega_1}{dJ}}{\Omega_2\frac{d\Omega_1}{dJ} - \Omega_1\frac{d\Omega_2}{dJ}}\right\} = 0. \end{gathered}\]
Nun sieht man: die beiden hier auftretenden Coefficienten hängen zufolge der Determinantenform ihrer Nenner und Zähler nicht mehr von der besonderen Auswahl der Perioden \(\Omega_1\), \(\Omega_2\) ab, sondern bleiben die nämlichen, wenn wir irgend ein anderes Paar \(\Omega_1'\), \(\Omega_2'\) zur Darstellung der übrigen zu Grunde legen. Sie müssen also von \(J\) \emph{eindeutig} abhängen. In der That werden wir sogleich nachweisen, dass die in Rede stehenden Coefficienten \emph{rationale} Functionen von \(J\) sind.

Indem sich so zeigt, dass jede beliebige Periode \(\Omega\) der Differentialgleichung:
\[\frac{d^2\Omega}{dJ^2} + \frac{d\Omega}{dJ} \cdot r_1(J) + \Omega \cdot r_2(J) = 0\]
genügt, haben wir den Anschluss gewonnen an die ausgebildete Theorie dieser Gleichungen, die wir demnach für die Lösung unserer Frage heranziehen werden. Somit ist unsere nächste Aufgabe, die wirkliche Form dieser beiden rationalen Coefficienten \(r_1\), \(r_2\) festzustellen\Fn{Statt die Perioden \(\omega\), wie es im Texte geschah, durch den Zusatzfactor \(\sqrt{\frac{g_3}{g_2}}\) zu absoluten Invarianten zu machen, kann man auch andere ähnlich gebildete Factoren in Anwendung bringen, die die Coefficienten der Grundform \(f\) in der Dimension \(\frac{1}{2}\) enthalten. In einer weiterhin noch zu nennenden Arbeit von \Name{Bruns}, \emph{Über die Perioden der elliptischen Integrale erster und zweiter Gattung} (Dorpat 1875, abgedruckt Math. Ann. XXVII), ist zu solchem Zwecke z. B. der Factor \(\frac{\sqrt[6]{g_3^5}}{g_2}\) angewandt. Von der Dimension \(\frac{1}{2}\) in den Coefficienten von \(f\) ist auch \(\sqrt[12]{\Delta}\), so dass man auch \(\sqrt[12]{\Delta} \cdot \omega\) als normierte Perioden ansetzen könnte. Solches thut \Name{Klein} in seiner Arbeit: \emph{Über die Transformation der elliptischen Functionen und die Auflösung der Gleichungen \(5^{\text{ten}}\) Grades}, Math. Ann. Bd. XIV p. 111 (1878). Die Normierung des Textes liegt übrigens auch der Dissertation von \Name{Nimsch} zu Grunde: \emph{Über die Perioden der elliptischen Integrale \(1^{\text{ster}}\) und \(2^{\text{ter}}\) Gattung}, Leipzig (1886). Endlich finden wir noch in Kap. X des \Name{Halphen}'schen Buches die normierten Perioden \(\sqrt[12]{\Delta} \cdot \omega\), wie auch die anderen \(\sqrt[6]{g_3} \cdot \omega\) und \(\sqrt[4]{g_2} \cdot \omega\).}.

\NFolio{I}{33}\SecHead{\SecMark{1-1-2-s3}{§ 3. Aufstellung der Differentialgleichung für die normierten Perioden}}{§ 3.}{Aufstellung der Differentialgleichung für die normierten Perioden.}
Wir müssen hier vorübergehend auch das Integral zweiter Gattung brauchen, das wir gleichfalls in \Name{Weierstrass}' Normalform hinschreiben:
\[\int\frac{ydy}{\sqrt{4y^3 - g_2y - g_3}}.\]
Hier führen wir dann gleichfalls die Substitution \(y = \frac{g_3}{g_2}z\) aus, und es mögen nun die beiden Integrale der ersten und zweiten Gattung über den nämlichen übrigens beliebigen Periodenweg geführt die Werte liefern:
\[\Omega = \int\frac{dz}{\sqrt{4z^3 + g(z + 1)}}, \quad -\mathsf{H} = \int\frac{zdz}{\sqrt{4z^3 + g(z + 1)}}. \tag{1}\]
Zur Abkürzung ist dabei
\[\frac{27J}{1 - J} = g \tag{2}\]
gesetzt.

Die Quadratwurzel im Nenner der beiden Integranden nennen wir kurz \(R\) und gewinnen dann durch Differentiation nach \(g\):
\[\begin{aligned} \frac{d\Omega}{dg} &= -\int\frac{dz}{2R^3} - \int\frac{zdz}{2R^3}, \\ \frac{d\mathsf{H}}{dg} &= \int\frac{zdz}{2R^3} + \int\frac{z^2dz}{2R^3}. \end{aligned} \tag{3}\]
Zur Auswertung der drei hierbei auftretenden Integrale:
\[\int\frac{dz}{2R^3}, \quad \int\frac{zdz}{2R^3}, \quad \int\frac{z^2dz}{2R^3}\]
beachten wir, dass der Quotient \(\frac{z^\alpha}{R}\) für alle drei Werte \(\alpha = 0, 1, 2\) auf der \Name{Riemann}'schen Fläche eindeutig ist, so dass das Integral
\[\int d\left(\frac{z^\alpha}{R}\right) = 0\]
sein wird, wenn wir es wieder über die der Integration hier überhaupt zu Grunde liegende Periodenbahn hinführen. Entwickelt man inzwischen erst das unter dem letzten Integralzeichen stehende Differential und integriert hernach, so gewinnt man der Reihe nach für \(\alpha = 0, 1, 2\) die Relationen:
\NFolio{I}{34}\[\begin{aligned} 12\int\frac{z^2dz}{2R^3} + g\int\frac{dz}{2R^3} &= 0, \\ 2g\int\frac{zdz}{2R^3} + 3g\int\frac{dz}{2R^3} &= \frac{1}{2}\Omega, \\ 2g\int\frac{z^2dz}{2R^3} + 3g\int\frac{zdz}{2R^3} &= \frac{1}{2}\mathsf{H}. \end{aligned}\]
Die Auflösung dieser Gleichungen nach den drei fraglichen Integralen ergiebt für dieselben:
\[\begin{gathered} \int\frac{z^2dz}{2R^3} = \frac{2\mathsf{H} - 3\Omega}{8(g + 27)}, \quad \int\frac{zdz}{2R^3} = \frac{g\Omega + 18\mathsf{H}}{4g(g + 27)}, \\ \int\frac{dz}{2R^3} = \frac{9\Omega - 6\mathsf{H}}{2g(g + 27)}. \end{gathered}\]

Vermöge dieser Darstellungen gehen die Gleichungen (3) in die beiden folgenden über:
\[\begin{gathered} 4g(g + 27)\frac{d\Omega}{dg} + (18 + g)\Omega + 6\mathsf{H} = 0, \\ 4g(g + 27)\frac{d\mathsf{H}}{dg} + \frac{1}{2}g\Omega - (g + 18)\mathsf{H} = 0. \end{gathered}\]
Hier führen wir jetzt wieder auf Grund der Formeln:
\[g = \frac{27J}{1 - J}, \quad \frac{dg}{dJ} = \frac{27}{(1 - J)^2}\]
\(J\) selbst als unabhängige Variabele ein, wobei sich die beiden zuletzt erhaltenen Gleichungen ohne Mühe in die Gestalt umrechnen:
\[\begin{aligned} 36 \cdot J(J - 1)\frac{d\Omega}{dJ} &= 3(J + 2)\Omega - 2(J - 1)\mathsf{H}, \\ 24 \cdot J(J - 1)\frac{d\mathsf{H}}{dJ} &= 3J\Omega - 2(J + 2)\mathsf{H}. \end{aligned} \tag{4}\]
Nochmalige Differentiation der ersten dieser beiden Gleichungen ergiebt:
\[36J(J - 1)\frac{d^2\Omega}{dJ^2} + (69J - 42)\frac{d\Omega}{dJ} + 2(J - 1)\frac{d\mathsf{H}}{dJ} - 3\Omega + 2\mathsf{H} = 0,\]
eine Gleichung, die wir mit den beiden voraufgehenden zur Elimination von \(\mathsf{H}\) und \(\frac{d\mathsf{H}}{dJ}\) verbinden. \emph{Dadurch erhalten wir endlich die in Aussicht genommene Differentialgleichung}\Fn{Wählt man eine andere Normierung für die Perioden, so fallen übrigens die Coefficienten der Differentialgleichung entsprechend anders aus. So z. B. kommen in den soeben genannten Abhandlungen von \Name{Bruns} und \Name{Klein} an entsprechender Stelle hypergeometrische Differentialgleichungen zu Tage. Diese Gleichungen subsumieren sich übrigens alle als Specialfälle unter die Differentialgleichung \emph{der Riemann'schen \(P\)-Function.} Inzwischen wird dieser Umstand, um die Entwicklung nicht zu abstract zu gestalten, weiterhin nicht benutzt. Wir verweisen vielmehr in diesem Betracht auf „Ikos.“ p. 80 u. f., wo es sich in der That um Fragestellungen handelt, zu denen die hier vorliegenden in engster Beziehung stehen, wie später noch deutlich werden wird. --- Die Kenntnis einer Differentialgleichung zweiter Ordnung für die Perioden als Functionen vom Modul \(k^2\) besass bereits \Name{Legendre}. Die Aufstellung der Differentialgleichung unter Zugrundelegung der rationalen Invarianten geht auf Hrn. \Name{Bruns} zurück.} \emph{in der Form:}
\[\frac{d^2\Omega}{dJ^2} + \frac{1}{J} \cdot \frac{d\Omega}{dJ} + \frac{\frac{31}{144}J - \frac{1}{36}}{J^2(J - 1)^2} \cdot \Omega = 0. \tag{5}\]

\NFolio{I}{35}\SecHead{\SecMark{1-1-2-s4}{§ 4. Fundamentalsätze über die Abhängigkeit der normierten Perioden von J}}{§ 4.}{Fundamentalsätze über die Abhängigkeit der normierten Perioden von \(J\).}
Zur zweckmässigen Verwertung der Differentialgleichung (5) ziehen wir jetzt Herrn \Name{Fuchs}' Abhandlung\Fn{\Name{Crelle}'s Journ. Bd. 66 p. 121 (1866).} „Zur Theorie der linearen Differentialgleichungen“ heran, deren Grundzüge wir als dem Leser bekannt voraussetzen. Das kurze Referat über einige zunächst zu gebrauchende Sätze beziehen wir sogleich auf die Differentialgleichung \emph{zweiter} Ordnung
\[\frac{d^2y}{dx^2} + r_1(x)\frac{dy}{dx} + r_2(x)y = 0. \tag{1}\]

Es liegt alsdann die Aufgabe vor, die Integrale \(y\) in ihrem Verlauf in der complexen \(x\)-Ebene zu verfolgen. Dabei gelten als \emph{singuläre Punkte} dieser Ebene diejenigen, in denen eine der rationalen Functionen \(r\) unstetig wird, und es ist ihnen unter Umständen auch noch der Punkt \(x = \infty\) als singulär zuzuordnen, was man nach der Substitution \(x' = \frac{1}{x}\) durch Untersuchung für die Umgebung von \(x' = 0\) zu entscheiden hat. Das Verhalten der Integrale \(y\) von (1) in einem dieser singulären Punkte verlangt besondere Betrachtung, die wir hinausschieben.

Sei daher vorab \(x_0\) ein gewöhnlicher Punkt der \(x\)-Ebene, so gilt vor allen der Hauptsatz: In der Umgebung von \(x_0\) lässt sich das allgemeine Integral \(y\) in eine nach positiven ganzen Potenzen von \((x - x_0)\) fortschreitende Reihe\Fn{Wir geben hier ein für allemal die Erklärung, dass bei Gelegenheit solcher Reihenentwicklungen, im Falle \(x_0 = \infty\) ist, \((x - x_0)\) nichts anderes als \(\left(\frac{1}{x}\right)\) bedeuten soll.} entwickeln, welche convergent ist in einem den Punkt \(x_0\) umgebenden Kreise, der bis zum nächsten singulären Punkte gerade heranreicht. Die Allgemeinheit des so entwickelten Integrals ist dann dadurch gewahrt, dass sein eigener Wert und der seiner ersten Ableitung nach \(x\) im Punkte \(x_0\) völlig willkürlich wählbar ist. Elementare Überlegungen führen diese Willkürlichkeit auf die andere Form über, \NFolio{I}{36}dass das allgemeine Integral \(y\) von (1) mit Hilfe zweier willkürlichen Constanten \(c_1\), \(c_2\) aus zwei particulären Integralen \(y_1\), \(y_2\) in der Form
\[y = c_1y_1 + c_2y_2\]
darstellbar ist. Wenigstens eines dieser beiden Integrale besitzt eine Reihenentwicklung, in der das constante Glied nicht fehlt; fehlt dasselbe in der Reihenentwicklung des anderen, so tritt in derselben sicher das Glied erster Dimension auf. In solchen zwei particulären Integralen haben wir dann den wichtigen Begriff des \emph{Fundamentalsystems} gewonnen.

Wir schicken uns an, aus diesem kurzen Berichte besondere Sätze über die Abhängigkeit der Perioden \(\Omega\) von \(J\) zu entnehmen.

In dieser Hinsicht haben wir erstlich zu constatieren: \emph{Als singuläre Punkte der \(J\)-Ebene sind \(J = 0\) und \(J = 1\) zu nennen, und wir müssen ihnen als dritten auch noch \(J = \infty\) hinzugesellen}, wie man denn leicht nach der Substitution \(J' = \frac{1}{J}\) die singuläre Natur des Punktes \(J' = 0\) einsieht. Irgend eine beliebig herausgegriffene normierte Periode \(\Omega(J)\) ist daher, als Integral der Differentialgleichung (5) \Go{de-1-1-2-s3}{§ 3}, eine \emph{analytische Function} ihres Argumentes \(J\) und zwar ist sie \emph{in der Umgebung jedes Punktes \(J\) eindeutig und stetig, ausgenommen die singulären Stellen \(J = 0, 1, \infty\).}

Wir grenzen uns ferner, der bestimmten Ausdrucksweise wegen, in der complexen \(J\)-Ebene einen einfach zusammenhängenden Bereich ab, der keinen der singulären Punkte enthält, und denken \(J\) auf diesen Bereich beschränkt. Wir werden hier dann sogleich wieder die primitiven Periodenpaare aus \Go{de-1-1-2-s2}{§ 2} hereinziehen und ein besonderes Paar \(\Omega_1\), \(\Omega_2\) auswählen. In diesen beiden Grössen werden wir dann gerade ein Fundamentalsystem für den eingegrenzten Bereich gewonnen haben. Das allgemeinste Integral unserer Differentialgleichung ist alsdann für diesen Bereich dargestellt durch
\[c_1\Omega_1 + c_2\Omega_2\]
\emph{mit willkürlichen Constanten \(c_1\), \(c_2\).} Als ein Ausschnitt aus der Gesamtheit dieser Integrale erscheinen die „Perioden“ \(\Omega\) selbst
\[\Omega = m_1\Omega_1 + m_2\Omega_2, \tag{2}\]
wo jetzt \(m_1\), \(m_2\) \emph{ganze positive oder negative Zahlen} sind.

Was uns nach Aufstellung dieser Sätze übrig bleibt, ist, dass wir nachsehen, \emph{wie sich eine Periode \(\Omega(J)\) ändert, wenn wir das Argument \(J\) einen geschlossenen Weg um einen der singulären Punkte zurücklegen lassen.} Es soll sich also um die Frage handeln, ob \(\Omega(J)\) eine vieldeutige \NFolio{I}{37}Function ist, und wenn dies der Fall ist, von welcher Art die Vieldeutigkeit ist. Wir werden hierbei im Grunde jede Periode erledigt haben, wenn wir die gerade angezeigte Untersuchung für das primitive Paar \(\Omega_1\), \(\Omega_2\) im besonderen durchgeführt haben; denn jedes \(\Omega\) stellt sich in \(\Omega_1\), \(\Omega_2\) in der Form (2) dar. Diese beiden besonderen Perioden \(\Omega_1\), \(\Omega_2\) müssen wir dann aber immer neben einander stehend betrachten.

\SecHead{\SecMark{1-1-2-s5}{§ 5. Auswahl eines besonderen primitiven Periodenpaares}}{§ 5.}{Auswahl eines besonderen primitiven Periodenpaares.}
Die sogleich zu unternehmende Erörterung über die Vieldeutigkeit der Perioden setzt voraus, dass wir das primitive Paar \(\Omega_1\), \(\Omega_2\) unter den unendlich vielen möglichen Fällen in durchaus bestimmter Weise auswählen. Zu dem Ende gehen wir auf die folgende Integralform der Perioden zurück:
\[\omega = \int\frac{dy}{2\sqrt{(y - e_1)(y - e_2)(y - e_3)}}.\]
Drei Verzweigungspunkte der doppelt überdeckten \(y\)-Ebene liegen dann im Endlichen bei \(e_1\), \(e_2\), \(e_3\) und umgeben nach Massgabe der vom vorigen Kapitel her bekannten Relation
\[e_1 + e_2 + e_3 = 0\]
den Nullpunkt \(y = 0\). Der vierte Verzweigungspunkt ist nach \(y = \infty\) geworfen, und wir denken uns entgegen der Auffassung der \Go{de-fig-1-001}{Fig. 1} diesen vierten Verzweigungspunkt mit den drei eben genannten durch je einen Verzweigungsschnitt verbunden. Die entstehende Figur sehe man weiter unten, wo dann bereits die Periodenwege eingetragen sind.

Wir setzen nun zuvörderst das von \(e_1\), \(e_2\), \(e_3\) gebildete Dreieck als ungleichseitig voraus. Dann verteilen wir die drei Benennungen \(e_1\), \(e_2\), \(e_3\) auf die Verzweigungspunkte derart, \emph{dass \(e_3\) der grössten, \(e_2\) der kleinsten Seite dieses Dreiecks gegenüber liegt.}

Demnächst unterscheiden wir zwei Fälle, je nachdem die Folge \(e_1\), \(e_2\), \(e_3\) den Punkt \(y = 0\) im positiven oder negativen Drehsinn\Fn{Die positive Umlaufung von \(y = 0\) ist dabei in üblicher Weise als diejenige gedacht, bei der man den Punkt \(y = 0\) zur Linken hat.} umgiebt. Die letztere Lage wollen wir kurz als Fall I bezeichnen und uns für denselben der durch \Go{de-fig-1-002}{Figur 2} (folg. Seite) angezeigten Festlegung der Perioden bedienen. Im anderen Falle, den wir als II citieren, empfiehlt sich die in \Go{de-fig-1-003}{Fig. 3} angegebene Auswahl der Periodenwege.

Es würde nunmehr abgesehen von einigen gleich zu erörternden Grenzlagen des Dreiecks der \(e\) alles bestimmt sein, hätten wir zugleich noch festgesetzt, welches Vorzeichen der Wurzel \(\sqrt{4y^3 - g_2y - g_3}\) \NFolio{I}{38}etwa in einem Punkte des oberen Blattes zutreffen soll. Man sieht, dass ein Wechsel der Festsetzung in dieser Beziehung einen simultanen Zeichenwechsel für \(\omega_1\), \(\omega_2\) nach sich zieht. Wir behalten uns vor, hierüber gelegentlich zweckmässig zu verfügen.

\Figure{1-002}{Fig.~2.}
Eine besondere Lage für die drei Punkte \(e\) haben wir nun erstlich, im Falle dieselben \emph{einer} Geraden angehören. Dabei wird \(e_3\) zwischen \(e_1\) und \(e_2\) gelegen sein und zwar entweder in der Mitte zwischen beiden Punkten oder näher an \(e_1\). Man sieht, \emph{dass unter diesen Umständen die Fälle I und II einen Unterschied nicht mehr darbieten.}

\Figure{1-003}{Fig.~3.}
Überdies kann es eintreten, dass das Dreieck der Punkte \(e\) entweder gleichschenklig oder gar gleichseitig wird. Dann kann man durch zweckmässige Verteilung der Bezeichnungen \(e_i\) immer sowohl die Anordnung I wie auch die des Falles II erzielen. Aber man überzeugt sich leicht, \emph{dass die im Falle I gewonnenen Perioden andere sind, wie diejenigen des zweiten Falles.} Um also doch stets ein ganz bestimmtes Periodenpaar \(\omega_1\), \(\omega_2\) zu fixieren, entschliessen wir uns, \emph{im Falle eines gleichschenkligen (bez. gleichseitigen) Dreiecks stets der Anordnung I den Vorzug zu geben.}

\NFolio{I}{39}\SecHead{\SecMark{1-1-2-s6}{§ 6. Zerschneidung der J-Ebene. Bedeutung der Festsetzungen des vorigen Paragraphen}}{§ 6.}{Zerschneidung der \(J\)-Ebene. Bedeutung der Festsetzungen des vorigen Paragraphen.}
Stellt ein einzelnes Periodenpaar, das wir nun gleich wieder in normierter Form \(\Omega_1(J)\), \(\Omega_2(J)\) annehmen, in der That ein Paar vieldeutiger Functionen von \(J\) dar, so wird man zum Studium dieses Functionenpaars eine mehrblättrige Fläche über der \(J\)-Ebene construieren, in welcher unsere beiden Functionen eindeutig sind. Mögen sich die Verhältnisse nun im weiteren gestalten, wie sie wollen, jedenfalls haben wir im Periodenpaar \(\Omega_1(J)\), \(\Omega_2(J)\), das durch Normierung aus den eindeutig bestimmten Perioden \(\omega_1\), \(\omega_2\) des vorigen Paragraphen hervorgeht, ein erstes Zweigpaar für solche zwei einander zugesellte analytische Functionen von \(J\), wie wir sie hier betrachten.

Will man nun überhaupt einen einzelnen Zweig einer mehrdeutigen Function betrachten, so geht dem anschaulich parallel, dass man aus der bezüglichen \Name{Riemann}'schen Fläche ein einzelnes Blatt herauslöst, das man gerade zum Träger jenes Zweiges gemacht hatte. Nun aber folgt aus \Go{de-1-1-2-s4}{§ 4}, \emph{dass für den Fall unserer Functionen \(\Omega(J)\) Verzweigungspunkte der zugehörigen Fläche über \(J\) jedenfalls nur an den singulären Stellen \(J = 0, 1, \infty\) eintreten können.} Wir müssen demnach aus der gemeinten Fläche ein einzelnes Blatt herauslösen können, wenn wir dasselbe etwa \emph{längs des von \(J = -\infty\) über \(J = 0\) bis \(J = 1\) verlaufenden Teiles der reellen \(J\)-Axe} vom Zusammenhang mit den anderen Blättern abschneiden. So haben wir \Go{de-fig-1-004}{Fig. 4} erlangt, in welcher zugleich die ganze \(J\)-Ebene durch die reelle Axe in zwei \emph{Halbebenen} zerlegt erscheint. Man unterscheidet diese Halbebenen als positive und negative je nach dem in ihnen stattfindenden Zeichen des imaginären Bestandteils von \(J\).

\Figure{1-004}{Fig.~4.}
Mit der solchergestalt erzielten Zerschneidung der \(J\)-Ebene haben wir uns nun den Bestimmungen des vorigen Paragraphen völlig angepasst, so dass es möglich erscheint, \emph{das herausgelöste Blatt zum Träger der dort definierten beiden Zweige \(\Omega_1(J)\), \(\Omega_2(J)\) zu machen.} Wir wollen dies noch ein wenig näher erläutern und benutzen dabei auch noch das Doppelverhältnis der Verzweigungspunkte
\[\lambda = \frac{e_3 - e_2}{e_3 - e_1} \tag{1}\]
als Mittelglied der Rechnung.

\NFolio{I}{40}Es ist geometrisch evident, dass der Wert von \(\lambda\) und also auch der von \(J\) \emph{allein} von der gegenseitigen Lage der drei Verzweigungspunkte \(e_i\) abhängt, und dass somit für jedes ähnliche Dreieck dreier Punkte \(e_1'\), \(e_2'\), \(e_3'\) der entsprechend gebildete Ausdruck (1) wieder denselben Wert \(\lambda\) giebt, ohne dass dabei etwa an der Bedingung \(e_1' + e_2' + e_3' = 0\) festgehalten zu werden brauchte. Davon Gebrauch machend setzen wir an Stelle irgend eines vorgegebenen Dreiecks mit den Ecken \(e_i\) ein solches ähnliches Dreieck mit den Ecken \(e_i'\), dass insbesondere \(e_2' = 0\) und \(e_1' = 1\) ist. Damit liegt dann auch die dritte Ecke dieses neuen Dreiecks völlig fest, sagen wir etwa bei \(y = e\), und nun interpretiert man sofort die Festsetzungen des vorigen Paragraphen dahin, \emph{dass \(e\) auf den in Fig. \(5\) dargestellten Kreisabschnitt eingeschränkt erscheint.} Dieser Kreisabschnitt wird durch die reelle \(y\)-Axe in zwei symmetrische Hälften zerlegt, welche, wie in der Figur angezeigt, dem Falle I bez. II entsprechen. Zudem ist es die Folge der Festsetzungen am Schlusse des letzten Paragraphen, dass von den Randpunkten jenes Kreisabschnittes nur diejenigen als Ecken eines Dreiecks fungieren werden, welche dem stärker ausgezogenen Teile des Randes angehören.

\Figure{1-005}{Fig.~5.}
Jetzt behaupten wir: \emph{Dem Falle I gehört ein \(J\) der positiven Halbebene, dem Falle II ein solches der negativen Halbebene zu}, so dass in der That die Zerschneidung in \Go{de-fig-1-004}{Fig. 4} der Sonderung unserer beiden Fälle I und II entsprechen würde. In der That, es ist jetzt \(\lambda = \frac{e}{e - 1}\) und eben deswegen nach Formel (5) \Go{de-f-I-15}{pag. 15}
\[J = \frac{4(e^2 - e + 1)^3}{27e^2(1 - e)^2}. \tag{2}\]
Hier kann man denn durch elementare Rechnung zeigen, dass ein \(e\) im \emph{Innern} des Raumes I \Go{de-fig-1-005}{Fig. 5} jederzeit auch ein \(J\) im \emph{Innern} der positiven Halbebene nach sich zieht, und dass in entsprechender Weise Raum II und negative Halbebene zugeordnet sind\Fn{Dieser Beweis wird in \Go{de-1-1-3-s2}{§ 2} des folgenden Kapitels ausführlich entwickelt werden.}. Für den Grenzfall eines gleichschenkligen Dreiecks liegt \(e\) auf dem stark gezeichneten Rande von \Go{de-fig-1-005}{Fig. 5}. Hier wird aber in der That vermöge (2) \(J\) reell und zwar kleiner als 1. Auf der Grenze zwischen I und II \Go{de-fig-1-005}{Fig. 5} wird \(J\) reell und grösser als 1 genau entsprechend der Thatsache, \NFolio{I}{41}dass in \Go{de-fig-1-004}{Fig. 4} die beiden Halbebenen längs des zwischen \(J = +1\) und \(J = +\infty\) verlaufenden Teiles der reellen \(J\)-Axe zusammenhängen.

Die ganze Bedeutung der \Go{de-fig-1-005}{Figur 5} werden wir erst im folgenden Kapitel erläutern. Hier hatte sie nur vorläufig den Zweck, eine richtige Würdigung der Vorschriften des \Go{de-1-1-2-s5}{§ 5} herbeizuführen. Indem wir für ein einzelnes \(J\) der positiven Halbebene, etwa \(J_0\), eines der zugehörigen Dreiecke der \(e_1\), \(e_2\), \(e_3\) auswählen, gewinnen wir zugleich eindeutig ein zugehöriges Wertepaar \(\Omega_1(J_0)\), \(\Omega_2(J_0)\), wenn wir die Vorschriften von \Go{de-1-1-2-s5}{§ 5} in Anwendung bringen. Lassen wir nun die Eckpunkte \(e_1\), \(e_2\), \(e_3\) stetig ihre Lage wechseln so jedoch, dass \emph{stets} die Lagenverhältnisse des Falles I oder II zutreffen, so gewinnen wir entsprechend von \(\Omega_1(J_0)\) und \(\Omega_2(J_0)\) aus ein Paar von Wertcomplexen \(\Omega_1(J)\), \(\Omega_2(J)\). Dann ist es aber die Bedeutung dieser Wertcomplexe, \emph{dass wir in ihnen gerade ein Zweigpaar der beiden analytischen Functionen \(\Omega_1(J)\), \(\Omega_2(J)\) erlangen, wenn wir sie von \(\Omega_1(J_0)\) und \(\Omega_2(J_0)\) aus unter Zugrundelegung der durch Fig. \(4\) angezeigten Zerschneidung analytisch fortsetzen.} Dieses zu zeigen war der Zwek\Sic{k005} des gegenwärtigen Paragraphen.

\SecHead{\SecMark{1-1-2-s7}{§ 7. Ansatz für die Umgebung eines singulären Punktes}}{§ 7.}{Ansatz für die Umgebung eines singulären Punktes\Fn{Man vgl. Artikel 3 der in § 4 genannten \Name{Fuchs}'schen Arbeit.}.}
Die beiden durch die vorangehenden Überlegungen sicher begründeten Zweige \(\Omega_1(J)\), \(\Omega_2(J)\) nennen wir hinfort Ausgangszweige und wollen jetzt nachsehen, in welcher Weise sich dieselben fortsetzen, wenn wir \(J\) Umgänge um die singulären Punkte ausführen lassen. Möge einer derselben \(J_0\) sein und mögen \(\Omega_1(J)\), \(\Omega_2(J)\) nach einmaligem positiven Umgang um \(J_0\) in \(\Omega_1'(J)\), \(\Omega_2'(J)\) sich fortsetzen, so haben wir jedenfalls die Darstellungen:
\[\Omega_1' = \alpha\Omega_1 + \beta\Omega_2, \quad \Omega_2' = \gamma\Omega_1 + \delta\Omega_2, \tag{1}\]
weil nämlich \(\Omega_1'\), \(\Omega_2'\) als Integrale der Differentialgleichung (5) \Go{de-1-1-2-s3}{§ 3} mit Hilfe constanter Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) in der Form (1) durch das Fundamentalsystem \(\Omega_1\), \(\Omega_2\) darstellbar sind. Es handelt sich darum zu entscheiden, wie für die einzelnen singulären Punkte \(J = 0, 1, \infty\) diese Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) ausfallen.

Zu dem Ende stellen wir folgende Überlegung an, welche eine Darstellung der Ausgangszweige für die Umgebung des singulären Punktes \(J_0\) anbahnt. Wir suchen uns durch geeignete Constanten \(a\), \(b\) ein solches Integral der Differentialgleichung
\[\Omega = a\Omega_1 + b\Omega_2\] \NFolio{I}{42}zu construieren\Fn{Wir behalten hier kurzweg \(\Omega\) zur Bezeichnung des fraglichen Integrals bei, wodurch aber gar nicht behauptet sein soll, \(\Omega\) sei eine „Periode“ des Integrals \(u\).}, das nach Umgehung von \(J_0\) in sich selbst multipliciert mit einer Constanten \(\varkappa\) übergeht:
\[\Omega'=\varkappa\Omega. \tag{2}\]

Damit diese Gleichung stattfindet, müssen zufolge (1) \(a\) und \(b\) Wurzeln der Gleichungen:
\[\begin{aligned} a\alpha+b\gamma&=\varkappa a, \\ a\beta+b\delta&=\varkappa b \end{aligned}\]
sein, und demgemäss ist \(\varkappa\) an die Bedingung geknüpft:
\[\begin{vmatrix} \alpha-\varkappa, & \gamma \\ \beta\ , & \delta-\varkappa \end{vmatrix}=\varkappa^2-(\alpha+\delta)\varkappa+(\alpha\delta-\beta\gamma)=0. \tag{3}\]
Legen wir statt \(\Omega_1\), \(\Omega_2\) ein anderes Fundamentalsystem zu Grunde, so gelangen wir doch von ihm aus zu der nämlichen Gleichung für \(\varkappa\), wie die Darstellung der Ausgangszweige in diesem neuen Fundamentalsystem leicht bestätigt. Gleichung (3) erscheint demnach unabhängig vom gewählten Fundamentalsystem dem singulären Punkte \(J_0\) zugeordnet.

Es ist eine wichtige Fallunterscheidung, wenn wir sondern, ob Gleichung (3) zusammenfallende oder verschiedene Wurzeln hat. Wir verfolgen zuvörderst nur den letzteren Fall, nennen die beiden Wurzeln \(\varkappa_1\), \(\varkappa_2\) und definieren zwei neue Zahlen \(k_1\) und \(k_2\) durch
\[\varkappa_1=e^{2k_1\pi i}, \quad \varkappa_2=e^{2k_2\pi i}. \tag{4}\]
Diese beiden Grössen \(k_1\), \(k_2\) sind alsdann zunächst nur bis auf ganze Zahlen bestimmt, über die wir sogleich zweckmässig verfügen.

Nun entspreche \(\varkappa_1\) vermöge des zugehörigen Systems \(a\), \(b\) das particuläre Integral \(\Omega^{(1)}\), das der Bedingung (2) genügt. Alsdann wechselt \((J-J_0)^{-k_1}\Omega^{(1)}(J)\) bei Umgehung von \(J_0\) seinen Wert überhaupt nicht mehr, ist vielmehr in der Umgebung von \(J_0\) eindeutig und sonach in eine Reihe nach ansteigenden ganzen Potenzen von \((J-J_0)\) entwickelbar, die wir \(\mathfrak{P}_1(J-J_0)\) nennen. Für \(\Omega^{(1)}\) findet sich so die Darstellung:
\[\Omega^{(1)}(J)=(J-J_0)^{k_1}\mathfrak{P}_1(J-J_0). \tag{5}\]
Wird \((J-J_0)^{-k_1}\cdot\Omega^{(1)}\) für \(J=J_0\) unendlich oder Null, so beginnt unsere Potenzentwicklung mit einem Exponenten \(\lessgtr 0\). Diesen können wir dann aber mit in \(k_1\) hineinnehmen und sonach durch endgültige Bestimmung von \(k_1\) erreichen\Fn{Dem Einwurf, ob nicht vielleicht die so bestimmte Zahl \(k_1\) oder die gleich zu nennende Zahl \(k_2\) unendlich werden, begegnen wir in \Go{de-1-1-2-s9}{§ 9} u. f., wo diese Zahlen auf directem Wege bestimmt werden.}, dass in (5) die Potenzentwicklung für \(J=J_0\) endlich und von Null verschieden ist.

\NFolio{I}{43}In völlig analoger Weise möge \(\varkappa_2\) zum particulären Integral \(\Omega^{(2)}\) führen, für welches entsprechend die Darstellung gilt:
\[\Omega^{(2)}=(J-J_0)^{k_2}\mathfrak{P}_2(J-J_0).\]
Weil \(\varkappa_1\) und \(\varkappa_2\) verschieden sind oder, was auf dasselbe hinauskommt, \((k_1-k_2)\) keine ganze Zahl ist, so wird auch \(\Omega^{(2)}\) nicht bis auf einen constanten Factor mit \(\Omega^{(1)}\) übereinstimmen können, \emph{und es bilden demnach \(\Omega^{(1)}\) und \(\Omega^{(2)}\) für die Umgebung von \(J_0\) ein Fundamentalsystem. In demselben müssen wir für die Ausgangszweige Darstellungen}\Fn{Die Möglichkeit solcher Darstellungen in der Umgebung eines singulären Punktes ist von \Name{Riemann} sogleich mit in die Definition seiner \(P\)-Function aufgenommen; vgl. Riemann's Werke pag. 63 u. 64.} \emph{besitzen:}
\[\begin{aligned} \Omega_1&=a(J-J_0)^{k_1}\mathfrak{P}_1(J-J_0)+b(J-J_0)^{k_2}\mathfrak{P}_2(J-J_0), \\ \Omega_2&=c(J-J_0)^{k_1}\mathfrak{P}_1(J-J_0)+d(J-J_0)^{k_2}\mathfrak{P}_2(J-J_0), \end{aligned} \tag{6}\]
die es nun zu präcisieren gilt.

\SecHead{\SecMark{1-1-2-s8}{§ 8. Vorläufige Bestimmung der Zahlen k₁, k₂}}{§ 8.}{Vorläufige Bestimmung der Zahlen \(k_1\), \(k_2\).}
Man kann nun aus der Differentialgleichung (5) \Go{de-1-1-2-s3}{§ 3} durch einen einfachen Kunstgriff die Werte der Zahlen \(k_1\), \(k_2\) berechnen. Gehen wir zunächst zum singulären Punkt \(J=0\) und reducieren die Coefficienten der Differentialgleichung unter Voraussetzung sehr kleiner Werte für \(J\). Dieselbe nimmt dann die Gestalt an:
\[\frac{d^2\Omega}{dJ^2}+\frac{1}{J}\frac{d\Omega}{dJ}-\frac{\Omega}{36J^2}=0, \tag{1}\]
deren Integrale in grosser Nähe von \(J=0\) mit denen von (5) \Go{de-1-1-2-s3}{§ 3} übereinstimmen. Indem wir somit \(k\) wieder zusammenfassend für \(k_1\) und \(k_2\) schreiben, versuchen wir (1) durch ein Integral
\[\Omega=J^k+\cdots\]
zu befriedigen. Es soll dabei \(J^k\) die niedrigste in der Reihenentwicklung von \(\Omega\) auftretende Potenz von \(J\) sein, gegen welche bei sehr kleinem \(J\) die übrigen verschwinden.

Entwickeln wir nun die linke Seite von (1) nach steigenden Potenzen von \(J\), so müsste, wofern \(\Omega\) wirklich Integral von (1) ist, diese Potenzentwicklung identisch d. h. gliedweise verschwinden. Insbesondere wird aber das Glied höchster Ordnung:
\[\left(k(k-1)+k-\frac{1}{36}\right)J^{k-2}+\cdots\]
Indem wir den hier eintretenden Coefficienten mit Null identisch setzen, \emph{kommt \(k^2-\frac{1}{36}=0\), und wir finden also für \(k\) die beiden Werte}
\NFolio{I}{44}\[k_1=\frac{1}{6}, \quad k_2=-\frac{1}{6}, \tag{2}\]
wie man denn sofort \(aJ^{\frac{1}{6}}+bJ^{-\frac{1}{6}}\) als allgemeinstes Integral von (1) erkennt.

Für \(J=1\) bez. die nächste Umgebung dieses Punktes kürzt man (5) \Go{de-1-1-2-s3}{§ 3} auf
\[\frac{d^2\Omega}{dJ^2}+\frac{d\Omega}{dJ}+\frac{3\Omega}{16(J-1)^2}=0,\]
die wir nun wieder durch ein Integral
\[\Omega=(J-1)^k+\cdots\]
zu befriedigen suchen. Indem wir die linke Seite der gekürzten Differentialgleichung nach ansteigenden Potenzen von \((J-1)\) entwickeln und den Coefficienten des höchsten Gliedes mit Null identisch setzen, folgt
\[k(k-1)+\frac{3}{16}=0,\]
\emph{und also kommen als Werte von \(k\):}
\[k_1=\frac{3}{4}, \quad k_2=\frac{1}{4}, \tag{3}\]
welche wir in der That direct bestätigen werden. Für die beiden singulären Punkte \(J=0\), 1 werden wir dann also Darstellungen von \(\Omega_1\), \(\Omega_2\) in der Form (6) \Go{de-1-1-2-s7}{§ 7} wirklich herstellen können.

Nicht so gestalten sich die Umstände für den dritten singulären Punkt \(J=\infty\). Kürzen wir auch hier für die nächste Umgebung dieses Punktes, so kommt als Differentialgleichung:
\[\frac{d^2\Omega}{dJ^2}+\frac{1}{J}\frac{d\Omega}{dJ}+\frac{31\Omega}{144J^3}=0.\]
Versucht man jetzt durch
\[\Omega=J^k+\cdots\]
zu integrieren, wo nun \(\Omega\) nach absteigenden Potenzen von \(J\) geordnet ist, so folgt durch Nullsetzen des Coefficienten des höchsten Gliedes \(k^2=0\) und also übereinstimmende Wurzeln \(k_1=k_2=0\). \emph{Die Überlegungen des vorigen Paragraphen liefern für \(J=\infty\) nur ein Integral und sind für diesen singulären Punkt sonach noch nicht erschöpfend.} Ohne indes zur Ausfüllung dieser Lücke noch weiter auf die Theorie der linearen Differentialgleichungen einzugehen, wozu freilich die ausgebildete Theorie in der Litteratur vorläge\Fn{Es handelt sich um das Auftreten von Integralen von (5) \Go{de-1-1-2-s3}{§ 3} unter logarithmischer Form. Näheres hierüber findet man ausser in der genannten Arbeit von \Name{Fuchs} und einer weiteren Untersuchung des gleichen Verfassers in Cr. J. Bd. 68 p. 354 (1868) auch in einer älteren Arbeit \Name{Borchardt}'s in Cr. J. Bd. 57 p. 81 (1860), man sehe auch die Arbeit von \Name{Hamburger} in Cr. J. Bd. 76 p. 113 (1873).}, wollen wir vielmehr nach \NFolio{I}{45}Erledigung von \(J=0\) und \(J=1\) den dritten singulären Punkt \(J=\infty\) einer directen Betrachtung unterziehen, welche uns dann auch für dessen Umgebung Darstellungen der Ausgangszweige kennen lehrt.

\SecHead{\SecMark{1-1-2-s9}{§ 9. Durchführung der Untersuchung für den singulären Punkt J=0}}{§ 9.}{Durchführung der Untersuchung für den singulären Punkt \(J=0\).}
Um jetzt die Darstellungen (6) \Go{de-1-1-2-s7}{§ 7} insoweit zu regeln, als wir sie brauchen, bringen wir ein besonderes Dreieck der \(e_1\), \(e_2\), \(e_3\) in Anwendung, welches einen nahezu verschwindenden Wert von \(J\) zur Folge hat. Wie in Kap. 1 verstehen wir unter \(\varrho\) die dritte Einheitswurzel \(e^{\frac{2i\pi}{3}}\) und setzen
\[e_1=1+\frac{1}{3}\delta, \quad e_2=\varrho^2+\frac{\varrho}{3}\delta, \quad e_3=\varrho+\frac{\varrho^2}{3}\delta,\]
wobei \(\delta\) eine sehr kleine Zahl sein soll. Auf Grund der von Kap. 1 her bekannten Formeln
\[e_2e_3+e_3e_1+e_1e_2=-\frac{1}{4}g_2\]
u. s. w. berechnen wir für die rationalen Invarianten
\[\begin{gathered} g_2=4\delta, \quad g_3=4+\frac{4}{27}\delta^3, \quad \Delta=-432+32\delta^3, \\ J=-\frac{4}{27}\delta^3, \quad \frac{g_2}{g_3}=\delta. \end{gathered} \tag{1}\]

Ist der absolute Betrag von \(\delta\) durch \(\varepsilon\) bezeichnet und \(\delta=\varepsilon e^{\vartheta i}\), so erzielen wir den Fall I oder ein der positiven Halbebene (\Go{de-fig-1-004}{Fig. 4}) angehöriges \(J\), falls \(\frac{\pi}{3}<\vartheta<\frac{2\pi}{3}\) gewählt wird, und müssen dementsprechend \Go{de-fig-1-002}{Fig. 2} für die Legung der Perioden heranziehen. Wir wollen dabei insbesondere die Grenzwerte für die Ausgangszweige bestimmen, indem wir \(\delta\) zu Null werden lassen d. h. \emph{von der positiven Halbebene aus uns dem Punkte \(J=0\) annähern.} \Go{de-fig-1-002}{Fig. 2} geht für obige Werte der \(e_i\) mit \(\delta=0\) in nebenstehende \Go{de-fig-1-006}{Fig. 6} über. Dabei geht die zweite Periode \(\omega_2\) in den endlichen, von Null verschiedenen Betrag des Integrals
\NFolio{I}{46}\[\int\frac{dy}{2\sqrt{y^3-1}}\]
über, ausgedehnt über den in der Figur für \(\omega_2\) gezeichneten Periodenweg.

\Figure{1-006}{Fig.~6.}
Bei der Form des eben geschriebenen Integrals und der gegenseitigen Lage der Periodenwege in \Go{de-fig-1-006}{Fig. 6} ist weiter sofort ersichtlich, dass die erste Periode \(\omega_1\) das Product der zweiten mit \(\varrho\) ist:
\[\omega_1=\varrho\cdot\omega_2. \tag{2}\]
Gehen wir von hier aus zu den normierten Perioden, so geschieht dies, indem wir die \(\omega_i\) mit dem gemeinsamen Factor
\[\sqrt{\frac{g_3}{g_2}}=\frac{1}{\sqrt{\delta}}=J^{-\frac{1}{6}}\cdot\sqrt[6]{\frac{-4}{27}}\]
behaften. Indem man somit unter \(\mathfrak{P}_2(0)\) eine gewisse endliche, nicht verschwindende Constante versteht, ist
\[\Omega_1=\varrho J^{-\frac{1}{6}}\mathfrak{P}_2(0), \quad \Omega_2=J^{-\frac{1}{6}}\mathfrak{P}_2(0). \tag{3}\]
Man sieht, wie sich diese Formeln unter (6) \Go{de-1-1-2-s7}{§ 7} subsumieren und zugleich eine Bestätigung für (2) \Go{de-1-1-2-s8}{§ 8} ergeben.

Um jetzt auch den anderen Gliedern in den Darstellungen (6) \Go{de-1-1-2-s7}{§ 7} gerecht zu werden, berechnen wir uns die Näherungswerte für \(\frac{d(\Omega_iJ^{\frac{1}{6}})}{dJ}\) bei verschwindendem \(J\). Hier haben wir nämlich zuvörderst aus den oft genannten Ansätzen
\[\begin{aligned} \frac{d(\Omega_1J^{\frac{1}{6}})}{dJ}&=a\left(k_1+\frac{1}{6}\right)J^{k_1-\frac{5}{6}}\cdot\mathfrak{P}_1(0), \\ \frac{d(\Omega_2J^{\frac{1}{6}})}{dJ}&=c\left(k_1+\frac{1}{6}\right)J^{k_1-\frac{5}{6}}\cdot\mathfrak{P}_1(0). \end{aligned} \tag{4}\]
Andrerseits ist
\[\frac{d(\Omega_iJ^{\frac{1}{6}})}{dJ}=\sqrt[6]{\frac{-4}{27}}\cdot\frac{d\omega_i}{d\delta}\cdot\frac{d\delta}{dJ}\]
und infolge der näherungsweisen Darstellung
\[\omega_i=\int\frac{dy}{\sqrt{4y^3-4\delta y-4}}\]
für verschwindendes \(\delta\):
\[\left(\frac{d\omega_i}{d\delta}\right)_{\delta=0}=\frac{1}{4}\int\frac{y\,dy}{(\sqrt{y^3-1})^3}.\] \NFolio{I}{47}Bei der Gestalt dieses Integrales und der Lage der Periodenwege folgt: Es ist \(\left(\frac{d\omega_2}{d\delta}\right)_{\delta=0}\) eine endliche, nicht verschwindende Zahl, während zugleich
\[\left(\frac{d\omega_1}{d\delta}\right)_{\delta=0}=\varrho^2\left(\frac{d\omega_2}{d\delta}\right)_{\delta=0}\]
zutrifft. Überdies wird \(\frac{d\delta}{dJ}\) mit \(J^{-\frac{2}{3}}\) proportional, so dass wir \(k_1\) unter Bestätigung von (2) \Go{de-1-1-2-s8}{§ 8} mit \(\frac{1}{6}\) identisch finden. Indem wir endlich die Constante \(c\) mit in die Potenzentwicklung \(\mathfrak{P}_1(J)\) hineinnehmen, \emph{entspringt als endgültige Darstellung der Ausgangszweige für die Umgebung des in Rede stehenden Punktes \(J=0\):}
\[\begin{aligned} \Omega_1(J)&=\varrho^2J^{\frac{1}{6}}\mathfrak{P}_1(J)+\varrho J^{-\frac{1}{6}}\mathfrak{P}_2(J), \\ \Omega_2(J)&=J^{\frac{1}{6}}\mathfrak{P}_1(J)+J^{-\frac{1}{6}}\mathfrak{P}_2(J). \end{aligned} \tag{5}\]

Auf Grund dieser Darstellungen ist es nun leicht, die Formeln (1) \Go{de-1-1-2-s7}{§ 7} für den vorliegenden Fall explicit herzustellen, d. h. die Zweige \(\Omega_1'\), \(\Omega_2'\) zu bestimmen, zu denen man bei einmaligem positiven Umgang um \(J=0\) von der positiven Halbebene und den Ausgangszweigen aus gelangt. Nach Zurücklegung dieses einmaligen Umgangs haben nämlich \(J^{\frac{1}{6}}\) und \(J^{-\frac{1}{6}}\) bez. die Factoren \(-\varrho^2\) und \(-\varrho\) angenommen, so dass
\[\begin{aligned} \Omega_1'&=-\varrho J^{\frac{1}{6}}\mathfrak{P}_1(J)-\varrho^2J^{-\frac{1}{6}}\mathfrak{P}_2(J), \\ \Omega_2'&=-\varrho^2J^{\frac{1}{6}}\mathfrak{P}_1(J)-\varrho J^{-\frac{1}{6}}\mathfrak{P}_2(J) \end{aligned}\]
wird. \emph{Der Vergleich mit \((5)\) liefert für die auf dem in Rede stehenden Wege erlangten Zweige die Darstellung:}
\[\Omega_1'=\Omega_1+\Omega_2, \quad \Omega_2'=-\Omega_1. \tag{6}\]

Wir könnten nun eine ähnliche Discussion für den Fall anstellen, dass man sich dem Punkte \(J=0\) von der negativen Halbebene des herausgelösten Blattes (\Go{de-fig-1-004}{Fig. 4}) annähert. Inzwischen kommen wir doch bei der Art der zu Grunde liegenden Zerschneidung der \(J\)-Ebene zu diesem neuen Punkte \(J=0\) vom eben discutierten aus durch einmalige Umkreisung des Punktes \(J=1\) im negativen Sinne. Wissen wir also, wie sich hierbei unsere Ausgangszweige ändern --- und es soll sogleich entwickelt werden --- so könnten wir von (5) aus sofort auch Darstellungen der Ausgangszweige für die Umgebung des von \NFolio{I}{48}der negativen Halbebene aus erreichten Punktes \(J=0\) hinschreiben. Bei dieser Sachlage können wir die weitere Discussion des Punktes \(J=0\) überspringen und wenden uns sofort nach \(J=1\).

\SecHead{\SecMark{1-1-2-s10}{§ 10. Durchführung der Untersuchung für den singulären Punkt J=1}}{§ 10.}{Durchführung der Untersuchung für den singulären Punkt \(J=1\).}
Genau wie soeben \(J=0\) werden wir jetzt \(J=1\) erledigen können. Hier benutzen wir die Lage der Verzweigungspunkte:
\[e_1=1+\frac{1}{2}\delta, \quad e_2=-1+\frac{1}{2}\delta, \quad e_3=-\delta,\]
was für die rationalen Invarianten die Werte zur Folge hat:
\[g_2=4+3\delta^2, \quad g_3=4\delta, \quad \Delta=64-288\delta^2, \quad J-1=\frac{27}{4}\delta^2. \tag{1}\]
Die Lage der Periodenwege für verschwindendes \(\delta\) ist durch \Go{de-fig-1-007}{Fig. 7} gegeben.

\Figure{1-007}{Fig.~7.}
Hier ist ersichtlich \(\omega_2\) identisch mit dem endlichen, von Null verschiedenen Werte des Integrals
\[\omega_2=\int\frac{dy}{2\sqrt{y}\sqrt{y^2-1}}, \tag{2}\]
über den bezüglichen Periodenweg ausgedehnt. Die Beziehung der beiden Integrationswege in \Go{de-fig-1-007}{Fig. 7} zu einander ist eine solche, dass der von \(\omega_1\) aus dem anderen durch eine Drehung dieses letzteren um \(y=0\) und zwar in der Pfeilrichtung der \Go{de-fig-1-007}{Fig. 7} um 180° entspringt; nur dass dann gerade noch die Integrationsrichtung die entgegengesetzte ist. Aber der einfachste Gebrauch der vorliegenden Riemann'schen Fläche lehrt, dass diese Drehung auch dadurch erreicht werden kann, dass \(y\) das Zeichen wechselt, \(\sqrt{y}\) den Factor \(-i\) annimmt, während \(\sqrt{y^2-1}\) unverändert bleibt. Es ist demgemäss
\[-\omega_1=\int\frac{-dy}{-2i\sqrt{y}\sqrt{y^2-1}},\]
wo nun der Integrationsweg wieder der von (2) ist, so dass wir \(\frac{\omega_2}{i}\) erhalten. Wir haben demnach auch für die Grenzwerte der normierten Perioden die Beziehung:
\[\Omega_1=i\Omega_2. \tag{3}\]

\NFolio{I}{49}Aber die normierten Perioden sind nicht mehr endlich, verschwinden vielmehr mit \(\delta\), indem sie mit \(\sqrt{\frac{g_3}{g_2}}\) oder also mit \((J-1)^{\frac{1}{4}}\) proportional werden. Indem man demnach die nun eintretenden Potenzentwicklungen \(\mathfrak{P}(J-1)\) von (6) \Go{de-1-1-2-s7}{§ 7} in zweckmässiger Weise mit Constanten behaftet, fassen wir die geschehenen Überlegungen in die Angabe der Näherungswerte zusammen:
\[\Omega_1=i(J-1)^{\frac{1}{4}}\mathfrak{P}_2(0), \quad \Omega_2=(J-1)^{\frac{1}{4}}\mathfrak{P}_2(0). \tag{4}\]

Auch die Fortsetzung der Überlegung geschieht wie im vorigen Paragraphen. Wir bilden uns zugleich unter Benutzung des Ansatzes (6) \Go{de-1-1-2-s7}{§ 7} die Gleichung:
\[\frac{d\Omega_i(J-1)^{-\frac{1}{4}}}{dJ}=\sqrt[4]{\frac{4}{27}}\cdot\frac{d\omega_i}{d\delta}\cdot\frac{d\delta}{dJ},\]
sowie
\[\begin{aligned} \frac{d\Omega_1(J-1)^{-\frac{1}{4}}}{dJ}&=a\left(k_1-\frac{1}{4}\right)J^{k_1-\frac{5}{4}}\mathfrak{P}_1(0), \\ \frac{d\Omega_2(J-1)^{-\frac{1}{4}}}{dJ}&=c\left(k_1-\frac{1}{4}\right)J^{k_1-\frac{5}{4}}\mathfrak{P}_1(0). \end{aligned}\text{\Sic{k006}\Sic{k007}}\]

Aber \(\frac{d\omega_i}{d\delta}\) ist für \(\delta=0\) eine endliche, nicht verschwindende Constante, nämlich
\[\left(\frac{d\omega_i}{d\delta}\right)_{\delta=0}=\left(\frac{d}{d\delta}\int\frac{dy}{\sqrt{4y^3-4y-4\delta}}\right)_{\delta=0}=\frac{1}{4}\int\frac{dy}{y\sqrt{y}(\sqrt{y^2-1})^3},\]
integriert über den bezüglichen Weg. Demgemäss hat man bei der Form des hier zu Tage getretenen Integrals und der Lage der Periodenwege
\[\left(\frac{d\omega_1}{d\delta}\right)_{\delta=0}=-i\left(\frac{d\omega_2}{d\delta}\right)_{\delta=0}. \tag{5}\]
Überdies wird \(\frac{d\delta}{dJ}\) mit \((J-1)^{-\frac{1}{2}}\) proportional, so dass sich für \(k_1\) unter voller Bestätigung von (3) \Go{de-1-1-2-s8}{§ 8} der Wert \(\frac{3}{4}\) findet. Aus (5) findet sich für die Coefficienten \(a\) und \(c\) die Beziehung \(a=-ic\), und indem wir dann \(c\) mit in die Potenzentwicklung \(\mathfrak{P}_1(J-1)\) hineinnehmen, kommt als Resultat \emph{für die Darstellung der Ausgangszweige in der Umgebung von \(J=1\):}
\[\begin{aligned} \Omega_1&=-i(J-1)^{\frac{3}{4}}\mathfrak{P}_1(J-1)+i(J-1)^{\frac{1}{4}}\mathfrak{P}_2(J-1), \\ \Omega_2&=(J-1)^{\frac{3}{4}}\mathfrak{P}_1(J-1)+(J-1)^{\frac{1}{4}}\mathfrak{P}_2(J-1). \end{aligned} \tag{6}\]

\NFolio{I}{50}Möge man jetzt nach einmaligem Umgange um \(J=1\) im positiven Sinne zu den Zweigen \(\Omega_1'\), \(\Omega_2'\) gelangen, so entspringen deren Darstellungen aus (6), indem man dortselbst \((J-1)^{\frac{1}{4}}\) mit dem Factor \(i\), \((J-1)^{\frac{3}{4}}\) mit dem Factor \(-i\) behaftet. Es ist dabei ohne weiteres ersichtlich, dass
\[\Omega_1'=-\Omega_2, \quad \Omega_2'=\Omega_1 \tag{7}\]
wird, \emph{wodurch für \(J=1\) die explicite Form des Ansatzes \((1)\) § \(7\) gewonnen ist.}

\SecHead{\SecMark{1-1-2-s11}{§ 11. Bestimmungen für die Umgebung von J=∞ und zugehörige Berechnung von Ω₂}}{§ 11.}{Bestimmungen für die Umgebung von \(J=\infty\) und zugehörige Berechnung von \(\Omega_2\).}
Die Grenzwerte der Ausgangszweige für \(J=\infty\) wollen wir späterer Anwendung wegen auch numerisch vollständig berechnen. Einen Ansatz (6) \Go{de-1-1-2-s7}{§ 7} können wir hier nicht benutzen; gleichwohl genügt es, mit Hilfe einer gegen Null convergierenden Grösse \(\delta\) die Punkte \(e_i\) zweckmässig so zu legen, dass \(J\) mit verschwindendem \(\delta\) unendlich wird. Wählt man alsdann die Periodenwege nach Massgabe von \Go{de-1-1-2-s5}{§ 5}, so kommt man, ohne noch \(\delta\) weiter zu beschränken, zu den richtigen Grenzwerten von \(\Omega_1\), \(\Omega_2\). Es empfiehlt sich zu setzen:
\[e_1=-\frac{3}{2}-\delta, \quad e_2=3, \quad e_3=-\frac{3}{2}+\delta,\]
worauf die rationalen Invarianten die Werte erhalten
\[\begin{gathered} g_2=27+4\delta^2, \quad g_3=27-12\delta^2, \quad \Delta=4\cdot 3^8\cdot\delta^2, \\ J=\frac{3}{4\delta^2}, \quad \delta=\frac{\sqrt{3}}{2\sqrt{J}}. \end{gathered} \tag{1}\]

Des weiteren gestatten wir uns von \Go{de-fig-1-002}{Fig. 2} insofern eine ganz unwesentliche Abweichung, als wir die beiden dort von \(e_1\) und \(e_3\) nach \(y=\infty\) auslaufenden Verzweigungsschnitte in einen \(e_1\) und \(e_3\) verbindenden zusammenziehen. Alsdann giebt uns \Go{de-fig-1-008}{Fig. 8} die Lage der Periodenwege für unsere speciellen \(e_i\). Wollen wir auch numerisch genaue Grenzwerte für \(\Omega_i\) haben, so ist vor allen Dingen jetzt darüber zu entscheiden, welches Vorzeichen der Wurzel \(\sqrt{4y^3-g_2y-g_3}\) in einem Punkte, etwa des oberen Blattes, der zweiblättrigen \(y\)-Fläche zutreffen soll. Bestimmen wir in diesem Sinne, dass \(\sqrt{y-e_1}\) und \(\sqrt{y-e_3}\) auf \NFolio{I}{51}der reellen Axe des oberen Blattes rechts von \(e_3\) selbst reell und \emph{positiv} sind, dass dagegen \(\sqrt{y-e_2}\) auf der nämlichen Axe links von \(e_2\) \emph{negativ} imaginär ist.

\Figure{1-008}{Fig.~8.}
Indem wir noch darauf aufmerksam machen, dass für \(\delta=0\) \(\frac{g_2}{g_3}=1\) wird, und dass mithin für verschwindendes \(\delta\) \(\Omega_i=\omega_i\) zutrifft, gehen wir sofort an die Bestimmung des Grenzwertes für \(\Omega_2\) oder \(\omega_2\). Da der bezügliche Periodenweg nirgends einem der Verzweigungspunkte \(e_1\) oder \(e_3\) unendlich nahe kommt, so wird auch für \(\delta=0\) d. h. bei Coincidenz von \(e_1\) und \(e_3\) der Integralwert ein gewisser endlicher sein. Wir setzen sonach in unser Integral einfach \(\delta=0\) und erhalten
\[\omega_2=\int\frac{dy}{2\left(y+\frac{3}{2}\right)\sqrt{y-3}},\]
wo nun der Figur entsprechend zweckmässig über einen beliebig kleinen im oberen Blatte gelegenen Kreis um \(y=-\frac{3}{2}\) integriert wird, und zwar im negativen Sinne der Drehung. Infolge unserer Festsetzungen ist der Wert von \(2\sqrt{y-3}\) im Mittelpunkte dieses Kreises \(-3i\sqrt{2}\), und sonach haben wir unter Benutzung elementarer Regeln:
\[\omega_2=\frac{1}{-3i\sqrt{2}}\int\frac{dy}{y+\frac{3}{2}}=\frac{2i\pi}{3i\sqrt{2}}=\frac{\pi\sqrt{2}}{3}, \tag{2}\]
\emph{womit zugleich der Grenzwert für \(\Omega_2\) gefunden ist.}

\SecHead{\SecMark{1-1-2-s12}{§ 12. Berechnung des Grenzwertes von Ω₁ für J=∞}}{§ 12.}{Berechnung des Grenzwertes von \(\Omega_1\) für \(J=\infty\).}
Sehr viel umständlicher ist die Bestimmung von \(\Omega_1\), und es kommt hierbei zur Erleichterung der Rechnung sehr wesentlich darauf an, den Periodenweg in zweckmässiger Weise zu fixieren. Als besonders brauchbar hat sich \Go{de-fig-1-009}{Fig. 9} erwiesen, in welcher der Integrationsweg aus zwei Kreisen und zwei geradlinigen Stücken zusammengesetzt ist. Das bekannte Verhalten eines elliptischen Integrals bei Annäherung seiner oberen Grenze an einen der Verzweigungspunkte gestattet dann sogleich, den Radius des Kreises um \(e_2\) verschwinden zu lassen, so dass die Integration über die beiden geradlinigen Strecken bis hart an \(e_2=3\) heran geleitet werden kann.

\Figure{1-009}{Fig.~9.}
Sehr viel vorsichtiger muss man bei \(e_3\) verfahren, da hier schliesslich die beiden Verzweigungspunkte \(e_1\) und \(e_3\) coincidieren sollen. Wir \NFolio{I}{52}haben demnach \(\delta\) selbst als Radius des Kreises um \(e_3\) gewählt und zerlegen nun \(\omega_1\) in die Summe von \(K\) und \(L\), wo \(K\) das Integral über den Kreis, \(L\) aber dasjenige über die geradlinige Strecke des oberen Blattes von \(e_3+\delta\) bis \(e_2\) doppelt genommen bedeutet:
\[\begin{aligned} K&=\int\limits_{Kreis}\frac{dy}{2\sqrt{(y-3)\left(y+\frac{3}{2}+\delta\right)\left(y+\frac{3}{2}-\delta\right)}}, \\ L&=\int\limits_{-\frac{3}{2}+2\delta}^{3}\frac{dy}{\sqrt{(y-3)\left(y+\frac{3}{2}+\delta\right)\left(y+\frac{3}{2}-\delta\right)}}. \end{aligned}\]

Zur Berechnung von \(K\) setzen wir, was bei der Form der kreisförmigen Integrationsbahn gestattet ist, \(2\sqrt{y-3}\) mit seinem vom vorigen Paragraphen her bekannten Centralwert vor das Integralzeichen und gewinnen dann in
\[K=\frac{1}{-3i\sqrt{2}}\int\frac{dy}{\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}}\]
ein ausführbares Integral. Unbestimmt integriert ist
\[\int\frac{dy}{\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}}=\text{Const.}+\log\left(y+\frac{3}{2}+\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}\right),\]
wo nun als untere und obere Grenze zwei über einander liegende Punkte der Fläche, nämlich die bei
\[y=-\frac{3}{2}+2\delta\]
gelegenen, einzusetzen sind. Der Integrationskreis umschliesst \emph{einen} der beiden Verzweigungspunkte \(e_1\), \(e_3\), und da die untere Integrationsgrenze im unteren Blatte gelegen ist, so wird dortselbst
\[\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}\]
nach unserer Festsetzung negativ, in der oberen Grenze aber positiv zu nehmen sein. Es folgt sonach bestimmt:
\[\int\frac{dy}{\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}}=\log\left(\frac{2\delta+\sqrt{4\delta^2-\delta^2}}{2\delta-\sqrt{4\delta^2-\delta^2}}\right)=\log\left(\frac{2+\sqrt{3}}{2-\sqrt{3}}\right)\]
\emph{und also als Wert des Integrals \(K\):}
\NFolio{I}{53}\[K=\frac{i\sqrt{2}}{6}\log\left(\frac{2+\sqrt{3}}{2-\sqrt{3}}\right). \tag{1}\]

Umständlicher ist die Auswertung von
\[L=i\int\limits_{-\frac{3}{2}+2\delta}^{3}\frac{dy}{\sqrt{3-y}\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}},\]
wo wir jetzt getreu unserer obigen Festsetzung längs des geradlinigen Integrationsweges \(\sqrt{3-y}\) positiv nehmen müssen. Die Substitution \(y+\frac{3}{2}=z\) führt \(L\) in die neue Form über:
\[L=i\int\limits_{2\delta}^{\frac{9}{2}}\frac{dz}{z\sqrt{\frac{9}{2}-z}}\left\{1-\left(\frac{\delta}{z}\right)^2\right\}^{-\frac{1}{2}}.\]
Der grösste Wert, den \(\left(\frac{\delta}{z}\right)^2\) im Integrationsintervall erhält, liegt in der unteren Grenze \(2\delta\). Es ist also im ganzen Intervall
\[0<\left(\frac{\delta}{z}\right)^2\leqq\frac{1}{4},\]
so dass der Klammerausdruck unter dem letzten Integralzeichen in eine gleichmässig convergente Potenzreihe entwickelt werden kann. Wir schreiben:
\[a_0=1, \quad a_n=\frac{1\cdot 3\cdot 5\cdots(2n-1)}{2\cdot 4\cdot 6\cdots 2n}, \quad n>0,\]
worauf \(L\) die Gestalt zeigt:
\[L=i\int\limits_{2\delta}^{\frac{9}{2}}\frac{dz}{z\sqrt{\frac{9}{2}-z}}\cdot\left\{1+\frac{1}{2}\left(\frac{\delta}{z}\right)^2+\cdots+a_n\left(\frac{\delta}{z}\right)^{2n}+\cdots\right\}.\]
Verstehen wir weiter unter \(A_n\) das Integral
\[A_n=\int\limits_{2\delta}^{\frac{9}{2}}\frac{dz}{z^n\sqrt{\frac{9}{2}-z}},\]
so entspringt durch Integration der einzelnen Glieder unserer Reihe:
\[L=i\sum_{n=0}^{\infty}a_nA_{2n+1}\delta^{2n}, \tag{2}\]
wo nun zunächst die Grössen \(A_n\) zu berechnen sind.

\NFolio{I}{54}Erstlich ist in dieser Hinsicht
\[\begin{gathered} A_1=\int\limits_{2\delta}^{\frac{9}{2}}\frac{dz}{z\sqrt{\frac{9}{2}-z}}=-\frac{\sqrt{2}}{3}\left\{\log\frac{\sqrt{\frac{9}{2}}+\sqrt{\frac{9}{2}-z}}{\sqrt{\frac{9}{2}}-\sqrt{\frac{9}{2}-z}}\right\}_{2\delta}^{\frac{9}{2}}, \\ A_1=\frac{\sqrt{2}}{3}\log\left(\frac{9}{\delta}\right). \end{gathered}\]
Sodann findet man durch partielle Integration:
\[\frac{\sqrt{\frac{9}{2}-z}}{z^n}=-\frac{9n}{2}\int\frac{dz}{z^{n+1}\sqrt{\frac{9}{2}-z}}+\frac{2n-1}{2}\int\frac{dz}{z^n\sqrt{\frac{9}{2}-z}}\]
und also, wenn \(2\delta\) und \(\frac{9}{2}\) als Grenzen eingesetzt werden:
\[\frac{3}{\sqrt{2}\cdot(2\delta)^n}=\frac{9n}{2}A_{n+1}-\frac{2n-1}{2}A_n.\]
Mit Hilfe dieser Recursionsformel drücken wir \(A_{n+1}\) durch die \(A\) mit niederen Indices aus. Man übersieht indes leicht, dass die linke Seite der letzten Gleichung den Term höchster Ordnung für \(A_{n+1}\) abgiebt, da die folgenden Glieder \(A_n\), \(A_{n-1}\) u. s. w. nur noch kleinere Potenzen von \(\frac{1}{\delta}\) bringen und selbst \(A_1\) nur mit \(\log\delta\) in Rechnung kommt. Für sehr kleine \(\delta\) können wir sonach schreiben
\[\begin{gathered} A_{n+1}=\frac{\sqrt{2}}{3n(2\delta)^n}, \\ A_{2n+1}\delta^{2n}=\frac{\sqrt{2}}{6}\cdot\frac{1}{n\cdot 4^n}. \end{gathered}\]

Durch Substitution der gefundenen Werte \(A\) in (2) kommt:
\[L=\frac{i\sqrt{2}}{3}\log\left(\frac{9}{\delta}\right)+\frac{i\sqrt{2}}{6}\sum_{n=1}^{\infty}\frac{a_n}{n}\left(\frac{1}{4}\right)^n,\]
wo jetzt noch der Wert der unendlichen Reihe zu bestimmen ist. Ist \(x\) ein echter Bruch, so hat man
\[\frac{1}{\sqrt{1-x}}=1+\sum_{n=1}^{\infty}a_nx^n,\]
woraus durch Division mit \(x\) und Integration
\NFolio{I}{55}\[\frac{1}{x\sqrt{1-x}}-\frac{1}{x}=\sum_{n=1}^{\infty}a_nx^{n-1},\]
beziehungsweise
\[\text{Const.}-2\log(1+\sqrt{1-x})=\sum_{n=1}^{\infty}\frac{a_n}{n}\cdot x^n\]
hervorgeht. Durch den Specialwert \(x=0\) bestimmt man die Integrationsconstante zu \(2\log 2\), so dass
\[\sum_{n=1}^{\infty}\frac{a_n}{n}\cdot x^n=2\log 2-2\log(1+\sqrt{1-x})\]
wird. Setzt man jetzt \(x=\frac{1}{4}\), so ergiebt sich als Wert der im letzten Ausdruck von \(L\) enthaltenen Reihe:
\[\sum_{n=1}^{\infty}\frac{a_n}{n}\left(\frac{1}{4}\right)^n=4\log 2-2\log(2+\sqrt{3}).\]

Setzen wir das in \(L\) ein und ersetzen nun endlich noch \(\frac{1}{\delta^2}\) durch seinen Wert \(\frac{4J}{3}\), so kommt durch Addition von \(K\) und \(L\) \emph{als der gesuchte Grenzwert der Periode \(\omega_1\) bez. des Ausgangszweiges \(\Omega_1\) für \(J=\infty\):}
\[\omega_1=\Omega_1=\frac{i\sqrt{2}}{6}(\log 1728+\log J). \tag{3}\]

\SecHead{\SecMark{1-1-2-s13}{§ 13. Erledigung des singulären Punktes J=∞. Historische Bemerkungen}}{§ 13.}{Erledigung des singulären Punktes \(J=\infty\). Historische Bemerkungen.}
Als Näherungswerte für die Ausgangszweige haben wir jetzt bei \(J=\infty\) die folgenden erhalten:
\[\Omega_1=\frac{i\sqrt{2}}{6}(3\log 12+\log J), \quad \Omega_2=\frac{\pi\sqrt{2}}{3}.\]
\(\Omega_2\) ist hiernach in der Umgebung von \(J=\infty\) \emph{eindeutig,} während \(\Omega_1\) nach einmaliger Umkreisung von \(J=\infty\) im positiven Sinne übergeht in:
\[\Omega_1'=\frac{i\sqrt{2}}{6}\left(3\log 12+\log J-2i\pi\right)=\Omega_1+\frac{\pi\sqrt{2}}{3}.\]
\emph{Damit ist auch für die Umkreisung von \(J=\infty\) der Ansatz \((1)\) § \(7\) explicite gewonnen, indem}
\[\Omega_1'=\Omega_1+\Omega_2, \quad \Omega_2'=\Omega_2 \tag{1}\]
\emph{wird.} Andrerseits können wir jetzt diese Formeln benutzen, um auf Grund der schon erkannten analytischen Abhängigkeit der Perioden \NFolio{I}{56}von \(J\) Potenzentwicklungen für die Ausgangszweige, in der Umgebung von \(J=\infty\) gültig, anzugeben:
\[\begin{aligned} \Omega_1&=\frac{i\log 12}{\sqrt{2}}\cdot\mathfrak{P}_1\left(\frac{1}{J}\right)+\frac{i\sqrt{2}}{6}\log J\ \mathfrak{P}_2\left(\frac{1}{J}\right), \\ \Omega_2&=\frac{\pi\sqrt{2}}{3}\mathfrak{P}_2\left(\frac{1}{J}\right). \end{aligned} \tag{2}\]
Die Entwicklungen \(\mathfrak{P}_i\) schreiten nach ganzen positiven Potenzen von \(\frac{1}{J}\) fort, während zugleich \(\mathfrak{P}_1(0)=\mathfrak{P}_2(0)=1\) wird.

Alle in den Darstellungen der Ausgangszweige aufgetretenen Potenzentwicklungen drücken sich, wie wir hier historisch anführen, in einfachster Weise durch hypergeometrische Reihen\Fn{Man sehe darüber die schon in \Go{de-1-1-2-s2}{§ 2} genannten Arbeiten, namentlich die Dissertation von \Name{Nimsch}, weil nämlich dort die Bezeichnungsweise mit der hier gebrauchten in Übereinstimmung ist.} aus mit alleiniger Ausnahme der soeben in Formel (2) sich einstellenden Entwicklung \(\mathfrak{P}_1\left(\frac{1}{J}\right)\), die nicht durch die hypergeometrische, vielmehr durch eine mit ihr verwandte, aus ihr durch Grenzübergang entstehende Reihe darzustellen ist\Fn{Dieselbe ist von \Name{Borchardt} in der unter \Go{de-1-1-2-s8}{§ 8} genannten Arbeit eingeführt.}. Betrachtet man die Perioden als Functionen von \(\lambda\) oder \(k^2\), was im Anschluss an die von \Name{Legendre} bereits für diesen Fall berechnete Differentialgleichung in allen älteren Arbeiten geschieht\Fn{In dieser Richtung liegt z. B. eine Untersuchung von \Name{Fuchs} in Crelle's Journ. Bd. 71, p. 121 (1870) vor, wo im wesentlichen diejenige Normalform für das elliptische Integral erster Gattung zu Grunde gelegt ist, die wir im vorigen Kapitel als die Riemann'sche bezeichneten.}, so sind die sich einstellenden Potenzentwicklungen im allgemeinen auch durch hypergeometrische Reihen darstellbar. Indessen tritt dann für \emph{alle} singulären Punkte der Ebene \(\lambda\) in den Darstellungen der Perioden der compliciertere Charakter ein, den wir hier für \(J=\infty\) durch Auftreten eines logarithmischen Gliedes erhielten.

Zum Gebrauch dieser älteren Darstellungen der Perioden musste bei einem in allgemeiner Form vorgegebenen Integral erster Gattung immer vorab der Ausdruck vierten Grades unter dessen Quadratwurzelzeichen in seine Linearfactoren zerlegt werden, um nämlich die unabhängige Variabele \(k^2\) der genannten Darstellungen zu gewinnen. Dem gegenüber darf es als ein Vorzug der neueren Darstellungen angesehen werden, dass wir deren unabhängige Variabele aus den Coefficienten jenes biquadratischen Ausdrucks durch \emph{rationale} Rechnungen herstellen.

\NFolio{I}{57}\SecHead{\SecMark{1-1-2-s14}{§ 14. Verzweigung der Perioden ω₁, ω₂ über der J-Ebene}}{§ 14.}{Verzweigung der Perioden \(\omega_1\), \(\omega_2\) über der \(J\)-Ebene.}
Wenn wir die Gesamtheit der analytischen Fortsetzungen unserer Ausgangszweige \(\Omega_1\), \(\Omega_2\) bilden, so entspricht dem, dass wir über der \(J\)-Ebene eine Riemann'sche Fläche construiert denken, in welcher die beiden analytischen Functionen \(\Omega_1(J)\), \(\Omega_2(J)\) eindeutige Functionen des Ortes sind. Aus dieser Fläche, die nur bei \(J=0\), 1, \(\infty\) verzweigt war, haben wir in \Go{de-1-1-2-s6}{§ 6} ein Blatt herausgelöst und \(\Omega_1\), \(\Omega_2\) in ihrem Verlauf auf diesem Blatte untersucht. Wir wollen jetzt nachsehen, in was für Verzweigungspunkten dieses eine Blatt mit den übrigen zusammenhängt. Dabei lassen wir sofort an Stelle der normierten Perioden wieder die ursprünglichen treten, wo man denn der Vorstellung Raum geben muss, dass bei Veränderung des \(J\) der Quotient \(X=\frac{g_2}{g_3}\) constant erhalten wird.

Nach einmaliger Umkreisung von \(J=\infty\) im positiven Sinne gelangen wir nach (1) \Go{de-1-1-2-s13}{§ 13} von den Ausgangszweigen zu
\[\omega_1'=\omega_1+\omega_2, \quad \omega_2'=\omega_2 \tag{1}\]
und also nach \(n\)-maligem Umgange zu den Zweigen:
\[\omega_1'=\omega_1+n\omega_2, \quad \omega_2'=\omega_2.\]
Zum ersten Zweigpaar kommen wir somit nicht zurück, \emph{so dass unsere Fläche unendlich vielblättrig ist, indem bereits in dem einen bei \(J=\infty\) aufgefundenen Verzweigungspunkte unendlich viele Blätter cyclisch zusammenhängen.} Positive Umkreisung von \(J=1\) führt nach (7) \Go{de-1-1-2-s10}{§ 10} von den Ausgangszweigen zu
\[\omega_1'=-\omega_2, \quad \omega_2'=\omega_1, \tag{2}\]
so dass zwei-, drei-, viermalige Umkreisung der Reihe nach zu den Zweigpaaren \((-\omega_1, -\omega_2)\), \((\omega_2, -\omega_1)\), \((\omega_1, \omega_2)\) führt. \emph{Viermalige Umkreisung von \(J=1\) führt sonach zu dem Ausgangsblatt zurück.} Endlich kommen wir bei positivem Umgang von \(J=0\), wofern wir in der positiven Halbebene des ersten Blattes beginnen, nach (6) \Go{de-1-1-2-s9}{§ 9} zu
\[\omega_1'=\omega_1+\omega_2, \quad \omega_2'=-\omega_1 \tag{3}\]
und werden nun durch wiederholte Ausführung dieses Umganges zu den weiteren Zweigpaaren \((\omega_2, -\omega_1-\omega_2)\), \((-\omega_1, -\omega_2)\), \((-\omega_1-\omega_2, \omega_1)\), \((-\omega_2, \omega_1+\omega_2)\), \((\omega_1, \omega_2)\) geführt. \emph{Sechsmalige Umkreisung von \(J=0\) vom ersten positiven Halbblatt aus führt in dieses zurück.}

Hier ist nun auch der Ort, wo wir den Punkt \(J=0\) des negativen ersten Halbblattes berücksichtigen. Bei der jetzt bekannten Art, wie sich die Ausgangszweige \(\Omega_i\) beim negativen Umgang von \(J=1\) ändern, \NFolio{I}{58}folgt aus (5) \Go{de-1-1-2-s9}{§ 9} als Darstellung dieser Zweige in der Umgebung des genannten Punktes:
\[\begin{aligned} \Omega_1&=J^{\frac{1}{6}}\mathfrak{P}_1(J)+J^{-\frac{1}{6}}\mathfrak{P}_2(J), \\ \Omega_2&=-\varrho^2J^{\frac{1}{6}}\mathfrak{P}_1(J)-\varrho J^{-\frac{1}{6}}\mathfrak{P}_2(J), \end{aligned} \tag{4}\]
wo die Potenzentwicklungen dieselbe Bedeutung haben wie in (5) \Go{de-1-1-2-s9}{§ 9}. Die Umkreisung von \(J=0\) vom ersten negativen Halbblatt aus führt also, wie leicht berechnet, zu
\[\omega_1'=\omega_2, \quad \omega_2'=-\omega_1+\omega_2, \tag{5}\]
\emph{so dass dort gerade wie im positiven Halbblatt sechsfache Umkreisung von \(J=0\) in das erste Blatt zurückführt.}

Für eine Bestätigung unserer Rechnung führe man von einem Punkte des positiven ersten Halbblattes einen geschlossenen Weg aus, der nach einander im positiven Sinne \(J=0\), \(J=1\) und \(J=\infty\) umkreist und der also, da an anderen Stellen Verzweigungspunkte nicht vorkommen, in der That wieder im ersten Halbblatte endigt. Aber zufolge (1), (2), (3) kommen wir bei diesen drei Umgängen von den Ausgangszweigen \((\omega_1, \omega_2)\) der Reihe nach zu den Zweigen \((\omega_1+\omega_2, -\omega_1)\), \((\omega_1-\omega_2, \omega_2)\), \((\omega_1, \omega_2)\) und gelangen somit in der That am Schlusse des Weges zum Ausgangszweigpaar \((\omega_1, \omega_2)\) zurück. Geht man bei dieser Operation vom negativen Halbblatte aus, so hat man die Verzweigungspunkte in der Reihenfolge 0, \(\infty\), 1 zu umkreisen und findet dann wiederum eine Bestätigung für Formeln (1) bis (5).

Wie man sieht, stellen die Formeln (1), (2), (3), (5) \emph{Specialfälle ganzzahliger linearer Substitutionen der Determinante \(1\) dar:}
\[\begin{gathered} \omega_1'=\alpha\omega_1+\beta\omega_2, \quad \omega_2'=\gamma\omega_1+\delta\omega_2, \\ \alpha\delta-\beta\gamma=1. \end{gathered} \tag{6}\]
Da diese vier besondern Substitutionen (1), (2), (3), (5) in der Folge sehr häufig auftreten, so führen wir für sie besondere abkürzende Bezeichnungen ein, indem wir sie der Reihe nach als Substitutionen \(S\), \(T\), \(U\), \(U'\) benennen. Eine allgemeine Substitution (6) heisst dem gegenüber zumeist \(V\), wobei verschiedene solche Substitutionen durch obere oder untere Indices unterschieden werden sollen.

Wenn man auf \(\omega_1'\), \(\omega_2'\) in Formel (6) aufs neue eine Substitution \(V'\) ausübt, so gelangt man zu \(\omega_1''\), \(\omega_2''\), welche aber, wie man leicht ausrechnet, an \(\omega_1\), \(\omega_2\) direct auch wieder nur durch eine Substitution der Art (6) gekettet sind. Wir sprechen diese sehr folgenreiche Eigenschaft der Operationen (6) dahin aus, \emph{dass zwei unter ihnen nach einander} \NFolio{I}{59}\emph{angewandt eine dritte liefern, oder dass sie in ihrer Gesamtheit eine Gruppe bilden}\Fn{„Ikos.“ p. 5 u. f.}. Dabei ist es dann noch sehr wichtig, \emph{dass durch Wiederholung und Combination der Operationen \(S\) und \(T\) jede Substitution \(V\) hergestellt werden kann,} ein Satz, der erst im zweiten Kapitel des folgenden Abschnittes zur Ableitung gelangt.

Kehren wir nun zur Frage nach der Abhängigkeit der Perioden von \(J\) zurück, so sind die Substitutionen (1), (2), (3), (5) ohne Ausnahme solche vom Charakter der \(V\) und andrerseits finden sich unter jenen vieren gerade die Substitutionen \(S\) und \(T\). Es folgt also, sofern wir uns bereits auf den gerade genannten Satz stützen wollen: \emph{Alle Zweige \(\omega_1'\), \(\omega_2'\), in welche wir das Ausgangspaar durch Wege auf der Riemann'schen Fläche fortsetzen können, erscheinen in der Form \((6)\) und zugleich können wir jedes solches Paar \((6)\) durch einen geeigneten Weg erhalten.}

Nun sind aber die Formeln (3), (4) des \Go{de-1-1-2-s1}{§ 1} von den hier betrachteten Formeln (6) dadurch verschieden, dass bei ihnen
\[\alpha\delta-\beta\gamma=\pm 1\]
gesetzt ist, während \((\alpha\delta-\beta\gamma)\) jetzt durchaus \(=+1\) genommen werden muss. \emph{Die Gesamtheit der primitiven Periodenpaare des § \(1\) teilen sich sonach in zwei Classen, je nachdem in Gleichung \((4)\) § \(1\) das obere oder untere Zeichen gilt. Die Gesamtheit der Paare einer einzelnen Classe erscheinen als die zusammenstehenden Zweige eines Paares neben einander gestellter analytischer Functionen von \(J\). Aber es ist nicht möglich, das eine Paar analytischer Functionen durch analytische Fortsetzung in das andere Paar überzuführen.}

Mit diesen Sätzen überblicken wir den wesentlichen Charakter der zwischen \(\omega_1\), \(\omega_2\) und \(J\) bestehenden analytischen Abhängigkeit.

\SecHead{\SecMark{1-1-2-s15}{§ 15. Der Periodenquotient ω als Function von J}}{§ 15.}{Der Periodenquotient \(\omega\) als Function von \(J\).}
Die Schlusssätze des letzten Paragraphen konnten offenbar nur dadurch erhalten werden, dass wir jene beiden Grössen \(\omega_1\), \(\omega_2\) unverbrüchlich neben einander stehend betrachteten. Die Sachlage wird nun bedeutend durchsichtiger, wenn wir diesen Umstand dadurch direct zum Ausdruck bringen, dass wir von den einzelnen \(\omega_1\), \(\omega_2\) zur Betrachtung ihres Quotienten
\[\omega=\frac{\omega_1}{\omega_2} \tag{1}\] \NFolio{I}{60}fortschreiten. \emph{Dieser „Periodenquotient“ \(\omega\) ist als absolute Invariante nur noch Function von \(J\) allein.} Die Eigenart dieser Function von \(J\) entspringt dabei sofort aus den soeben gewonnenen Sätzen. Wir haben es mit einer \emph{unendlich vieldeutigen analytischen Function} von \(J\) zu thun, \emph{deren sämtliche Zweige}
\[\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta} \tag{2}\]
\emph{sind, wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) alle möglichen Zahlquadrupel der Determinante \(1\)}
\[\alpha\delta-\beta\gamma=1\]
\emph{durchlaufen.} Die Verzweigungspunkte sind bei \(J=0\), 1, \(\infty\) gelegen, und zwar setzt sich bei Umgang um dieselben der \emph{„Ausgangszweig“} \(\omega\), der den \(\omega_1\), \(\omega_2\) des vorigen Paragraphen entsprechen soll, in folgender Weise fort:
\[\begin{array}{lc} J=\infty: & \omega'=\omega+1, \\ J=1: & \omega'=-\frac{1}{\omega}, \\ J=0: & \omega'=\frac{\omega+1}{-\omega}, \text{ bez. } \omega'=\frac{1}{-\omega+1}. \end{array}\]
Wir nennen diese Substitutionen auch in vorliegender nichthomogener Gestalt \(S\), \(T\), \(U\) und \(U'\). Für den Ausgangszweig \(\omega\) ist dabei immer an der Zerschneidung \Go{de-fig-1-004}{Fig. 4} der \(J\)-Ebene festgehalten, so dass wir für \(J=0\) die zweifache Möglichkeit \(U\) und \(U'\) haben.

Der Übergang von \(\omega_1\), \(\omega_2\) zur absoluten Invariante \(\omega\) entspricht genau dem Übergange von \(A\), \(B\) zum \(\lambda\), wie auch von \(\mu_1\), \(\mu_2\) zu \(\mu\), wie solches im vorigen Kapitel geschah. Dabei ist denn auch die Analogie zwischen den drei Grössen \(\lambda\), \(\mu\), \(\omega\) eine sehr weit reichende. Freilich ist \(\lambda(J)\) sechswertig, \(\mu(J)\) 24-wertig und im Gegensatze \(\omega(J)\) unendlich vielwertig. Aber in Ansehung der Beziehung, die zwischen den verschiedenen Werten von \(\omega\) besteht, reiht sich diese Function dem \(\lambda\), wie \(\mu\) völlig an. Die sechs Werte \(\lambda\) waren lineare Functionen von einem unter ihnen, das Gleiche galt auch von den 24 Werten \(\mu(J)\). \emph{So ist nun auch jetzt jeder folgende Zweig \(\omega'\) von \(\omega(J)\) eine lineare Function \((2)\) vom Ausgangszweige und also auch von irgend einem Zweige.} Der Diedergruppe der \(\lambda\)-Substitutionen, der Oktaedergruppe der \(\mu\)-Substitutionen entspricht dabei \emph{die Gruppe der ganzzahligen \(\omega\)-Substitutionen der Determinante \(1\).}

Den tiefer liegenden Grund der Zusammengehörigkeit dieser Functionen \(\lambda\), \(\mu\), \(\omega\) von \(J\) werden wir erst im folgenden Kapitel durch Heranziehung neuer Hilfsmittel überblicken. Merken wir uns noch an, \NFolio{I}{61}um die künftigen Entwicklungen zu erleichtern, welches die Werte sind, die der Ausgangszweig \(\omega\) in den Verzweigungspunkten annimmt. Wir entnehmen dieselben ohne Mühe aus den Darstellungen der Perioden für die Umgebung der singulären Stelle\Sic{k008} 0, 1, \(\infty\). Die Verwertung der Formeln (5) \Go{de-1-1-2-s9}{§ 9}, (6) \Go{de-1-1-2-s10}{§ 10}, (2) \Go{de-1-1-2-s13}{§ 13} und (4) \Go{de-1-1-2-s14}{§ 14} ergiebt als Darstellung des Ausgangszweiges \(\omega\) in den Bereichen der Verzweigungspunkte
\[\left\{\begin{array}{ll} J=0: & \left\{\begin{aligned} \omega&=\varrho\cdot\frac{1+\varrho\sqrt[3]{J}\mathfrak{P}^{(0)}(J)}{1+\sqrt[3]{J}\mathfrak{P}^{(0)}(J)}, \quad \text{(posit. Halbeb.)} \\ \omega&=-\varrho^2\cdot\frac{1+\sqrt[3]{J}\mathfrak{P}^{(0)}(J)}{1+\varrho\sqrt[3]{J}\mathfrak{P}^{(0)}(J)}, \quad \text{(negat. Halbeb.)} \end{aligned}\right. \\ J=1: & \omega=i\cdot\frac{1-\sqrt{J-1}\mathfrak{P}^{(1)}(J-1)}{1+\sqrt{J-1}\mathfrak{P}^{(1)}(J-1)}, \\ J=\infty: & 2\pi i\omega=-\log J-3\log 12\cdot\mathfrak{P}^{(\infty)}\left(\frac{1}{J}\right). \end{array}\right. \tag{3}\]
Dabei sind jedesmal die Quotienten der bezüglichen früheren Entwicklungen, also \(\mathfrak{P}_1:\mathfrak{P}_2\), in Reihen nach ganzen positiven Potenzen der beigesetzten Argumente entwickelt gedacht, so dass \(\mathfrak{P}^{(0)}(0)\) und \(\mathfrak{P}^{(1)}(0)\) endlich und von Null verschieden, \(\mathfrak{P}^{(\infty)}(0)\) sogar der Einheit gleich ist. \emph{Aus den angeschriebenen Entwicklungen entnimmt man, dass}
\[\omega(0)=\varrho \text{ bez. } =-\varrho^2, \quad \omega(1)=i \tag{4}\]
\emph{ist, während \(\omega(\infty)\) logarithmisch unendlich wird wie}
\[-\frac{1}{2\pi i}\cdot\log(1728\cdot J). \tag{5}\]

Sollen wir die zu \(\omega(J)\) gehörende Riemann'sche Fläche über der \(J\)-Ebene construieren, so wird die Art, wie das Ausgangsblatt mit den übrigen zusammenhängt, ohne weiteres aus den Darstellungen (3) abgelesen. Im Punkte \(J=0\) finden wir das erste Blatt als eines unter \emph{drei} cyclisch verbundenen, bei \(J=1\) in entsprechender Weise als eines unter \emph{zweien.} Schliesslich hängen bei \(J=\infty\) mit dem ersten Blatte noch \emph{unendlich viele andere im Cyclus zusammen.} Da jeder Zweig von \(\omega\) eine lineare Function des \(\omega\) ist, so schliessen wir sofort weiter, dass jedes folgende Blatt genau so an die übrigen gekettet ist, wie das eben gemeinte Ausgangsblatt.

Wir haben diese letzten Sätze hier nur mehr beiläufig entwickelt. Ein klares Bild über die Abfolge der Blätter der in Rede stehenden Riemann'schen Fläche gewinnt man auf diesem Wege doch nicht. Zu diesem Ende werden vielmehr im folgenden Kapitel neue Hilfsmittel \NFolio{I}{62}verwertet werden. Vorab haben wir noch eine Ergänzung des gegenwärtigen Kapitels zu geben, die dann zugleich in sehr wichtiger Weise das folgende vorbereitet.

\SecHead{\SecMark{1-1-2-s16}{§ 16. Differentialgleichung dritter Ordnung für ω(J). Die s-Functionen}}{§ 16.}{Differentialgleichung dritter Ordnung für \(\omega(J)\). Die \(s\)-Functionen.}
Die Function \(\omega(J)\) genügt einer sehr bemerkenswerten Differentialgleichung dritter Ordnung, welche wir hier von der Differentialgleichung zweiter Ordnung (5) des \Go{de-1-1-2-s3}{§ 3} ableiten wollen. Zwei ein Fundamentalsystem bildende particuläre Integrale dieser letzteren Differentialgleichung waren unsere beiden bestimmt gewählten Perioden \(\Omega_1\), \(\Omega_2\). Wir werden somit aufschreiben können:
\[\begin{aligned} \Omega_1''+p\Omega_1'+q\Omega_1&=0, \\ \Omega_2''+p\Omega_2'+q\Omega_2&=0, \end{aligned} \tag{1}\]
wenn wir unter \(\Omega_i'\) und \(\Omega_i''\) erste und zweite Ableitung von \(\Omega_i\) nach \(J\) verstehen und unter den Abkürzungen \(p\) und \(q\) die rationalen Ausdrücke meinen:
\[p=\frac{1}{J}, \quad q=\frac{\frac{31}{144}J-\frac{1}{36}}{J^2(J-1)^2}.\]

Zur Berechnung der Differentialgleichung für \(\omega\) eliminieren wir zunächst \(q\) aus den beiden Gleichungen (1) und erhalten:
\[(\Omega_2\Omega_1''-\Omega_1\Omega_2'')+p(\Omega_2\Omega_1'-\Omega_1\Omega_2')=0. \tag{2}\]
Indem wir andrerseits unter \(\omega'\), \(\omega''\) etc. die Ableitungen von \(\omega\) nach \(J\) verstehen, kommt aus
\[\omega'=\frac{\Omega_2\Omega_1'-\Omega_1\Omega_2'}{\Omega_2^2}\]
durch logarithmische Differentiation
\[\frac{\omega''}{\omega'}=\frac{\Omega_2\Omega_1''-\Omega_1\Omega_2''}{\Omega_2\Omega_1'-\Omega_1\Omega_2'}-2\frac{\Omega_2'}{\Omega_2},\]
welche Gleichung mit Benutzung von (2) in die folgende übergeht:
\[-\frac{\omega''}{\omega'}=p+2\frac{\Omega_2'}{\Omega_2}. \tag{3}\]

Formel (3) wollen wir nun einerseits differentiieren und andrerseits quadrieren und durch \(-2\) dividieren. So kommen die beiden neuen Gleichungen:
\[\begin{aligned} \frac{\omega'''}{\omega'}-\left(\frac{\omega''}{\omega'}\right)^2&=-p'-2\frac{\Omega_2''}{\Omega_2}+2\left(\frac{\Omega_2'}{\Omega_2}\right)^2, \\ -\frac{1}{2}\left(\frac{\omega''}{\omega'}\right)^2&=-\frac{1}{2}p^2-2p\frac{\Omega_2'}{\Omega_2}-2\left(\frac{\Omega_2'}{\Omega_2}\right)^2, \end{aligned}\]
deren Addition unter Berücksichtigung von (1) auf:
\NFolio{I}{63}\[\frac{\omega'''}{\omega'}-\frac{3}{2}\left(\frac{\omega''}{\omega'}\right)^2=-p'-\frac{1}{2}p^2-\frac{2}{\Omega_2}(\Omega_2''+p\Omega_2')=2q-p'-\frac{1}{2}p^2\]
führt. Setzen wir nun für \(p\) und \(q\) wieder ihre Werte ein und berechnen auch \(p'\), \emph{so kommt als Gestalt der in Aussicht genommenen Differentialgleichung:}
\[\frac{\omega'''}{\omega'}-\frac{3}{2}\left(\frac{\omega''}{\omega'}\right)^2=\frac{4}{9J^2}+\frac{3}{8(1-J)^2}+\frac{23}{72J(1-J)}. \tag{4}\]

Gemäss „Ikos.“ p. 74 hat der links stehende Differentialausdruck, den wir wie dort durch \([\omega]_J\) bezeichnen, die Eigenschaft unverändert sich zu reproducieren, wenn wir \(\omega\) durch eine beliebige lineare Function \(\frac{a\omega+b}{c\omega+d}\) ersetzen. Infolge der Willkürlichkeit der Constanten \(a\), \(b\), \(c\), \(d\), die natürlich nur in ihren Quotienten zur Wirkung kommen, \emph{haben wir in \(\frac{a\omega+b}{c\omega+d}\) das allgemeine Integral der Differentialgleichung \((4)\) vor uns.} In dieser Form sind denn auch notwendigerweise alle Zweige enthalten, zu welchen wir von \(\omega(J)\) aus durch analytische Fortsetzung gelangen können.

Mit (4) haben wir Anschluss gewonnen an diejenige Differentialgleichung dritter Ordnung, welche in „Ikos.“ p. 78 Formel (34) aufgestellt ist und die wir hier in der Form reproducieren:
\[[s]_J=\frac{\nu_1^2-1}{2\nu_1^2(J-1)^2}+\frac{\nu_2^2-1}{2\nu_2^2J^2}+\frac{\frac{1}{\nu_1^2}+\frac{1}{\nu_2^2}-\frac{1}{\nu_3^2}-1}{2J(J-1)}. \tag{5}\]
Es ist dies diejenige Differentialgleichung, welche in Hrn. \Name{Schwarz}' Arbeit\Fn{Ausführlich: \emph{Über diejenigen Fälle, in welchen die Gaussische hypergeometrische Reihe eine algebraische Function ihres vierten Argumentes darstellt.} Crelle's Journ. Bd. 75 (1872).} „Zur Theorie der hypergeometrischen Reihen“ eine fundamentale Stellung einnimmt. Integrale derselben bezeichnen wir deshalb auch als \Name{Schwarz}'sche \emph{\(s\)-Functionen} und werden denselben im folgenden Kapitel eine sehr ausgiebige Untersuchung widmen. Schon hier aber können wir darauf hindeuten, worin die Wesenseinheit der drei Functionen \(\lambda(J)\), \(\mu(J)\), \(\omega(J)\) bestehen wird: \emph{Sie sind alle drei Specialfälle von \(s\)-Functionen, die ersten beiden laut Kapitel \(3\) der Vorlesungen über das Ikosaeder, die dritte, weil thatsächlich Gleichung \((5)\) durch Substitution der besonderen Werte \(\nu_1=2\), \(\nu_2=3\), \(\nu_3=\infty\) in \((4)\) übergeht.}

Fassen wir noch tabellarisch zusammen, welche besonderen Werte der \(\nu_i\) für unsere drei speciellen \(s\)-Functionen in Kraft treten:
\NFolio{I}{64}\[\begin{array}{c|ccc} & \nu_1 & \nu_2 & \nu_3 \\ \hline \lambda & 2 & 3 & 2 \\ \hline \mu & 2 & 3 & 4 \\ \hline \omega & 2 & 3 & \infty \end{array}\]

Für weitere sich hier anschliessende Gesichtspunkte, sowie namentlich betreffs der Beziehung der \(s\)-Functionen überhaupt zu den Riemann'schen \(P\)-Functionen verweisen wir auf „Ikos.“ I Kap. 3 und auf Schwarz' ebengenannte Arbeit\Fn{Ausserdem verweisen wir hier auch noch auf „Ikos.“ p. 132 u. f., wo auch bereits über die Einordnung der Function \(\omega(J)\) in die Kette der \(s\)-Functionen berichtet wurde.}.

\clearpage
\UnitStart{1-1-3}{3}{I, 3. Über gewisse conforme Abbildungen und die aus ihnen entspringenden Dreiecksfunctionen}{4}
\NFolio{I}{65}\ChapNo{Drittes Kapitel.}\ChapTitle{Über gewisse conforme Abbildungen und die aus ihnen entspringenden Dreiecksfunctionen.}
Nachdem bereits soeben die enge Verwandtschaft der drei Functionen \(\lambda(J)\), \(\mu(J)\), \(\omega(J)\) in mannigfachen Zügen hervortrat, ist es der Zweck dieses dritten Kapitels, durch Heranziehung von Hilfsmitteln der conformen Abbildung eben diese Verwandtschaft der genannten drei Functionen noch sehr viel ausgiebiger zu illustrieren. Die vorzunehmenden conformen Abbildungen haben aber noch eine andere Bedeutung für uns, die weiterhin sehr folgenreich wird. Wir fanden, dass \(\lambda(J)\), \(\mu(J)\), \(\omega(J)\) eindeutige Functionen des Ortes in gewissen Riemann'schen Flächen sind, welche die \(J\)-Ebene bez. 6-, 24-, \(\infty\)-blättrig überdecken. So sehr die Verzweigung dieser Flächen eine übersichtliche sein mag, so sind sie gleichwohl ihrer grossen Blätterzahl wegen beim Gebrauch unbequem. Hier bieten uns die in Aussicht stehenden conformen Abbildungen zweckmässige Ersatzmittel jener Flächen. In ihrer grossen Einfachheit geben diese Ersatzmittel wie von selbst zu neuen functionentheoretischen Ideen und Sätzen Anlass, deren Darlegung den Hauptinhalt dieses Kapitels ausmachen wird. Dabei werden wir insbesondere in das Wesen der Functionen \(J(\omega)\), \(\lambda(\omega)\) vollen Einblick gewinnen.

\SecHead{\SecMark{1-1-3-s1}{§ 1. Ersatz vorkommender Riemann'scher Flächen durch einfachere Figuren}}{§ 1.}{Ersatz vorkommender Riemann'scher Flächen durch einfachere Figuren.}
Wir wählen der Gewohnheit wegen als unabhängige Variabele sogleich wieder \(J\), ohne indessen vorerst auf die typische Bedeutung dieser Bezeichnung Bezug zu nehmen. Es liege alsdann eine algebraische Function \(n^{\text{ten}}\) Grades \(z(J)\) vor, aber derart speciell gewählt, dass in der definierenden Gleichung
\[f(z, J)=0 \tag{1}\] \NFolio{I}{66}\emph{\(J\) selbst nur linear vorkommt,} so dass also \(J\) eine rationale Function \(n^{\text{ten}}\) Grades von \(z\) ist.

Die übliche Methode, den Verlauf der Function \(z(J)\) zu verdeutlichen, ist die, dass wir die \(J\)-Ebene \(n\)-fach überdecken und die \(n\) Blätter längs gewisser die eintretenden Verzweigungspunkte verbindender Verzweigungsschnitte zusammenhängen lassen. Dieser gebräuchlichen Vorstellungsweise gegenüber wollen wir folgende Massnahme auf ihre Brauchbarkeit prüfen: \emph{Wir wollen unsere geometrischen Hilfsoperationen nicht mehr über der \(J\)-Ebene, sondern in der Ebene der Function \(z(J)\) selbst ausführen.} Den Übergang zur \(z\)-Ebene veranstalten wir dabei in nachfolgender Weise:

Man zeichne in der \(J\)-Ebene eine in sich zurücklaufende stetig gekrümmte Curve \(C\), welche alle Verzweigungspunkte \(p_1, p_2 \ldots p_l\), an Zahl \(l\), durchsetzen soll (cf. \Go{de-fig-1-010}{Fig. 10}). Längs dieser Linie, welche die Ebene \(J\) in zwei einfach zusammenhängende Teile \(T\) und \(T'\) zerlegt, denken wir uns einen sämtliche \(n\) Blätter der Fläche durchdringenden Schnitt geführt. Hiernächst wählen wir die Verzweigungsschnitte der Fläche so, dass sie überall mit Stücken dieser Schnittcurve zusammenfallen. Wir bauen unsere Riemann'sche Fläche also aus \(n\) über einander liegenden einfach zusammenhängenden Bereichen \(T\), sagen wir \(T_1, T_2 \ldots T_n\), und ebenso vielen anderen \(T_1', T_2' \ldots T_n'\) auf, die längs ihrer Begrenzungscurven in zweckmässiger Weise verbunden sind. Der Anschaulichkeit wegen wollen wir uns dabei die Teile \(T\) vor den \(T'\) durch eine Schraffierung ausgezeichnet denken.

\Figure{1-010}{Fig.~10.}
Innerhalb jedes einzelnen dieser Bereiche \(T\), \(T'\) ist jetzt \(z(J)\) eine eindeutige Function, und wir wollen den Übergang zur \(z\)-Ebene nun dadurch gewinnen, dass wir dort die durch \(z(J)\) vermittelte conforme Abbildung der verschiedenen Bereiche \(T\), \(T'\) bestimmen. Wir beginnen etwa mit dem Bereiche \(T_1\). Das Bild, welches wir \(\mathsf{T}_1\) nennen wollen, ist wieder einfach zusammenhängend und bedeckt ein Stück der \(z\)-Ebene einfach, da \(J\) rational von \(z\) abhängt. Aber die Begrenzung von \(\mathsf{T}_1\) ist nicht mehr überall stetig gekrümmt, zeigt vielmehr eine gewisse Anzahl von Einknickungen, die sich indessen höchstens an den Punkten \(\pi_1, \pi_2, \ldots \pi_l\) finden können, deren Originale die bei \(J=p_1, p_2 \ldots p_l\) gelegenen Randpunkte des Bereiches \(T_1\) sind.

Ist nämlich zuvörderst \(p\) ein beliebiger mit keinem der Verzweigungspunkte \NFolio{I}{67}zusammenfallender Punkt des Randes von \(T_1\) und \(\pi\) sein Bildpunkt, so gilt für die rationale Function \(J(z)\) beim Punkte \(\pi\) die Entwicklung
\[J-p=a_1(z-\pi)+a_2(z-\pi)^2+\cdots\]
mit nicht verschwindendem \(a_1\). In erster Annäherung ist sonach
\[J-p=a_1(z-\pi),\]
d. h. die Begrenzung von \(T_1\), die wir folgerecht mit \(C_1\) bezeichnen, überträgt sich in der Nähe des Punktes \(p\) auf die Begrenzung von \(\mathsf{T}_1\), die analog durch \(\Gamma_1\) bezeichnet sei, in Form eines stetig gekrümmten Stückes von \(\Gamma_1\) zu beiden Seiten des Punktes \(\pi\).

Anders in der Umgebung eines dem Curvenstücke \(C_1\) angehörigen Verzweigungspunktes. Es wird z. B. für die Umgebung des auf \(C_1\) bei \(J=p_i\) gelegenen Verzweigungspunktes die Entwicklung gelten
\[J-p_i=a_{m_i}(z-\pi_i)^{m_i}+a_{m_i+1}(z-\pi_i)^{m_i+1}+\cdots, \tag{2}\]
deren erster Coefficient \(a_{m_i}\) von Null verschieden ist. Dabei wird im allgemeinen\Fn{Der Fall \(m_i=1\), den wir nicht ausschliessen, bedeutet offenbar, dass das gerade vorliegende Blatt in \(p_i\) isoliert verläuft, d. h. dass \(J=p_i\) eine Verzweigungsstelle unserer Riemann'schen Fläche bezeichnet, an welcher der Bereich \(T_1\) nicht beteiligt ist.} \(m_i>1\) sein. Mit dem ersten \(T_1\) tragenden Blatt sind dann im Punkte \(p_i\) andere \((m_i-1)\) Blätter cyclisch verbunden, und es muss \(J\) um den Punkt \(p_i\) \(m_i\) Umläufe beschreiben, bis \(z\) in seiner Ebene um \(\pi_i\) einen einzigen vollführt hat. Die Abbildung der Ebene von \(J\) auf die von \(z\) hört hiernach im Punkte \(\pi_i\) in dem Sinne auf conform zu sein, als sich Winkel mit dem Scheitelpunkte \(p_i\) in ihren Bildern in der \(z\)-Ebene auf den \(m_i^{\text{ten}}\) Teil ihrer ursprünglichen Grösse zusammenziehen. Wir haben also: \emph{Die stetig gekrümmte Curve \(C_1\) überträgt sich auf ein Bogenpolygon \(\Gamma_1\) der \(z\)-Ebene, dessen \(l\) Ecken bei \(z=\pi_1, \pi_2 \ldots \pi_l\) gelegen sind. Im Eckpunkte \(\pi_i\) bilden die hier zusammenstossenden Seiten von \(\Gamma_1\) den Winkel \(\frac{\pi}{m_i}\),} (so dass hiernach \(\Gamma_1\) auch im Punkte \(\pi_i\) stetig gekrümmt erscheint, falls das \(T_1\) tragende Blatt im Punkte \(p_i\) isoliert verläuft). \emph{\(\Gamma_1\) umgrenzt das in der \(z\)-Ebene gelegene conforme Bild von \(T_1\).}

Wir verlassen jetzt den Bereich \(T_1\), indem wir dessen Grenze etwa zwischen den beiden Punkten \(p_i\) und \(p_{i+1}\) überschreiten. Dabei gelangen wir in einen Bereich \(T'\), der \(T_k'\) genannt werden mag, und für welchen nichts hindert, eine der obigen völlig gleiche Betrachtung durchzuführen. Wir werden finden, dass sich \(T_k'\) auf einen Bereich \NFolio{I}{68}\(\mathsf{T}_k'\) abbildet, begrenzt von einem Bogenpolygon \(\Gamma_k'\), das eine seiner Seiten, nämlich die zwischen \(\pi_i\) und \(\pi_{i+1}\), mit \(\Gamma_1\) gemein hat. Dabei werden die nächsten Seiten von \(\Gamma_k'\) mit der eben gemeinten in den Punkten \(\pi_i\) und \(\pi_{i+1}\) bez. die Winkel \(\frac{\pi}{m_i}\) und \(\frac{\pi}{m_{i+1}}\) bilden.

Man mag nun auch \(T_k'\) über einen Verzweigungsschnitt verlassen und den Weg in ähnlicher Weise fortsetzen. Immer wird man durch die entsprechenden Wege der \(z\)-Ebene zu neuen Polygonen gelangen, die mit den nächst vorhergehenden längs einer ihrer stetig gekrümmten Seiten zusammenhängen. Zwei Umstände sind es dabei, welche das endliche Resultat unserer Überlegungen besonders einfach gestalten. \emph{Erstlich werden die \(2n\) Bilder \(\mathsf{T}\), \(\mathsf{T}'\) der Bereiche \(T\), \(T'\) nirgends mit einander collidieren können;} denn auf der \(n\)-blättrigen \(J\)-Fläche nimmt \(z\) jeden Wert nur \emph{einmal} an. Weil aber auch \emph{jeder} Wert \(z\) sich einmal findet, so wird \emph{zweitens durch die fraglichen \(2n\) Bilder \(\mathsf{T}\), \(\mathsf{T}'\) die \(z\)-Ebene vollständig ohne Lücke bedeckt.}

An Stelle der \emph{\Sp{über} einander liegenden die \(J\)-Ebene bedeckenden Blätter} ist sonach eine \emph{Gebietsteilung der \(z\)-Ebene in \Sp{neben} einander liegende Bereiche getreten,} womit der in Aussicht genommene Ersatz der Riemann'schen Fläche gewonnen ist\Fn{Diese Vorstellungsweise ist \Name{Riemann} selbst keineswegs unbekannt gewesen; sie kommt vielmehr z. B. in der aus dem Nachlasse Riemann's stammenden Arbeit \emph{„Über die Fläche vom kleinsten Inhalt bei gegebener Begrenzung“} (Riemann's Werke pag. 283, zuerst publiciert von Hattendorf im 13. Bande der Göttinger Abhandlungen [1867]) zur Geltung, eine Arbeit, die überhaupt in mehrfacher Hinsicht die Keime zu den Entwicklungen enthält, über die wir im Laufe des Kapitels zu berichten haben. Vgl. übrigens \Name{Klein}, Math. Ann. Bd. XIV p. 459 (1878), sowie die weiterhin wiederholt zu nennenden Arbeiten von \Name{Schwarz}.}. Dieses Bild gewinnt noch an Anschaulichkeit, indem wir die den \(T\) entsprechenden \(\mathsf{T}\) im Gegensatz zu den den \(T'\) entsprechenden \(\mathsf{T}'\) schraffieren. \emph{In der \(z\)-Ebene folgen dann schraffierte und nicht schraffierte Polygone alternierend.} Besonders machen wir noch auf die Bilder der Verzweigungspunkte aufmerksam. Sie sind solche Punkte der \(z\)-Ebene, um welche sich \(2m\) der in Rede stehenden Bereiche kranzförmig schaaren, den Punkt selbst mit dem Winkel \(\frac{\pi}{m}\) erreichend (unter \(m\) die Anzahl der Blätter verstanden, welche im Originalpunkt cyclisch verbunden sind). Der ersichtliche Vorteil aber ist der, dass wir \emph{die gesamte Verzweigungsart} der algebraischen Function \(z\) von \(J\), nicht nur das Verhalten in der Umgebung des einzelnen Verzweigungspunktes, thatsächlich \emph{figürlich darstellen} können und nun nicht mehr nötig haben, wie dies sonst der Fall ist, durch zahlreiche zusätzliche Bemerkungen über die Reihenfolge \NFolio{I}{69}der Blätter die zunächst unbestimmte Vorstellung einer vielblättrigen, mit gewissen Verzweigungspunkten ausgestatteten Riemann'schen Fläche zu ergänzen\Fn{Unsere Massnahme erscheint zunächst nur auf solche algebraische Functionen \(z(J)\) anwendbar, deren inverse Functionen \(J(z)\) rational sind, was in der That von den im Text in Betracht kommenden Functionen \(\lambda(J)\) und \(\mu(J)\) gilt. Es ist hier noch nicht der Ort, von der möglichen Verallgemeinerung auch für andere algebraische Functionen zu handeln.}.

\SecHead{\SecMark{1-1-3-s2}{§ 2. Figur zur Darstellung des Zusammenhanges zwischen λ und J}}{§ 2.}{Figur zur Darstellung des Zusammenhanges zwischen \(\lambda\) und \(J\).}
Wenden wir jetzt die eben gegebene allgemeine Erörterung auf den Fall der algebraischen Function \(\lambda(J)\) an, welche wir mit \(J\) durch die Gleichung verknüpft fanden:
\[J:J-1:1=4(\lambda^2-\lambda+1)^3:(2\lambda^3-3\lambda^2-3\lambda+2)^2:27\lambda^2(1-\lambda)^2. \tag{1}\]
Die Lage der Verzweigungspunkte der bezüglichen sechsblättrigen Fläche über der \(J\)-Ebene bestimmen wir nach der in „Ikos.“ pag. 69 gegebenen Vorschrift und finden, dass dieselben ausschliesslich bei \(J=0\), 1, \(\infty\) gelegen sind. Den hier eintretenden Fall eines bei \(J=\infty\) gelegenen Verzweigungspunktes haben wir im vorigen Paragraphen nicht besonders berücksichtigt. Doch bietet die Abbildung der Umgebung eines solchen Verzweigungspunktes auf die \(\lambda\)-Ebene keine besondere Schwierigkeit. Wir haben nur an unserer früheren Bestimmung (\Go{de-f-I-35}{p. 35}) festzuhalten, dass für \(p_i=\infty\) unter \(J-p_i\) einfach \(\frac{1}{J}\) verstanden werden soll. Alsdann bleibt die Entwicklung (2) \Go{de-1-1-3-s1}{§ 1} uneingeschränkt bestehen, und es finden gleichmässig alle dort gezogenen Folgerungen auch nun statt. Ebenso wird es gestattet sein, die Schilderung der in der \(z\)-Ebene gelegenen Figuren auch für den Fall aufrecht zu erhalten, dass einer der Punkte \(\pi\) nach \(z=\infty\) fällt.

Bei der besonderen Lage der Verzweigungspunkte ist es jedenfalls das einfachste, als Curve \(C\) des \Go{de-1-1-3-s1}{§ 1} die reelle \(J\)-Axe zu wählen (cf. \Go{de-fig-1-011}{Fig. 11}), so dass die zu zeichnenden zwölf Gebietsteile der \(\lambda\)-Ebene abwechselnd Bilder der positiven und negativen \(J\)-Halbebene sind (von denen wir die erstere in der Figur schraffiert haben). Die Grenzen dieser Gebietsteile werden demnach durchgehends reellen Werten von \(J\) entsprechen, und wir \NFolio{I}{70}können jene geradezu dadurch bestimmen, dass wir die Bilder der reellen \(J\)-Axe in der \(\lambda\)-Ebene aufsuchen.

\Figure{1-011}{Fig.~11.}
Bemerken wir zu dem Ende zuvörderst, dass \(J\) mit \(\lambda(1-\lambda)\) reell ausfällt. Schreibt man also \(\lambda=x+iy\), so entspringt aus
\[\lambda(1-\lambda)=x-x^2+y^2-iy(2x-1)\]
der Satz, dass \(J\) auf den beiden Geraden \(y(2x-1)=0\) reelle Werte annimmt. Es ist dies einerseits die reelle \(\lambda\)-Axe, andrerseits eine Parallele zur imaginären Axe, die durch \(\lambda=\frac{1}{2}\) geht. Schreiben wir weiter:
\[\frac{27}{4}\cdot J=\frac{(\lambda+\lambda^{-1}-1)^3}{\lambda+\lambda^{-1}-2}=\frac{((1-\lambda)+(1-\lambda)^{-1}-1)^3}{(1-\lambda)+(1-\lambda)^{-1}-2},\]
so folgt, dass \(J\) sowohl mit \((\lambda+\lambda^{-1})\) als mit \(((1-\lambda)+(1-\lambda)^{-1})\) reell ist. Das findet aber zufolge leichter Rechnung auf den beiden Kreisen statt:
\[\begin{aligned} x^2+y^2-1&=0, \\ (x-1)^2+y^2-1&=0, \end{aligned}\]
welche die Mittelpunkte \(\lambda=0\) bez. \(\lambda=1\) mit dem Radius 1 umgeben.

Man entwerfe nun in der \(\lambda\)-Ebene die beiden Geraden und die beiden Kreise, so erscheint dieselbe in der That unserem allgemeinen Ansatze entsprechend in zwölf Gebiete zerlegt (\Go{de-fig-1-012}{Fig. 12}), und wir lesen aus der Zeichnung sofort ab, dass die Bilder der Verzweigungspunkte nach den reellen Punkten \(\lambda=0\), 1, \(\infty\), sowie nach \(\lambda=-1\), \(\frac{1}{2}\), 2 \NFolio{I}{71}und endlich nach den beiden imaginären Punkten \(\lambda=\frac{1\pm i\sqrt{3}}{2}\) zu liegen kommen. Dabei tragen die drei ersten Punkte den Wert \(J=\infty\), die drei folgenden \(J=1\), und in dem letzten Punktepaar verschwindet \(J\). Je zwei neben einander liegende Gebiete der \Go{de-fig-1-012}{Fig. 12} ersetzen uns ein Blatt der sechsfach überdeckten \(J\)-Ebene. Da sieht man denn offen vor Augen, \emph{wie bei \(J=0\) sich die sechs Blätter in zwei Verzweigungspunkten zu je dreien cyclisch zusammenordnen, wie sie dem gegenüber bei \(J=1\), sowie auch bei \(J=\infty\) jedesmal in drei Verzweigungspunkten zu je zweien zusammenhängen.}

\Figure{1-012}{Fig.~12.}
Sehen wir die geraden Linien unserer Figur als Kreise von unendlich grossem Radius an, so haben wir das wichtige Resultat erlangt, \emph{dass ein Zweig der Function \(\lambda(J)\) eine Halbebene von \(J\) auf ein von Kreisbogen begrenztes Dreieck abbildet.} Dabei tragen alle zwölf Kreisbogendreiecke, die in wechselnder Folge positiver und negativer \(J\)-Halbebene entsprechen, \emph{übereinstimmend die Winkel \(\frac{\pi}{3}\), \(\frac{\pi}{2}\), \(\frac{\pi}{2}\).} Wir haben in \Go{de-fig-1-012}{Fig. 12} bereits die unseren allgemeinen Festsetzungen entsprechende Schraffierung hinzugefügt. Die schraffierten Felder entsprechen dabei, wie wir verabredeten, der positiven Halbebene \(J\). Es ist dies leicht zu controlieren, wenn man beachtet, dass die Punkte \(J=0\), 1, \(\infty\) auf dem Rande der genannten Halbebene so auf einander folgen, dass dadurch eine positive Umkreisung der Halbebene indiciert wird. In der That markieren die diesen Punkten in \Go{de-fig-1-012}{Figur 12} als Eckpunkte eines schraffierten Bereiches entsprechenden Stellen gleichfalls eine positive Umkreisung dieses schraffierten Bereiches.

\SecHead{\SecMark{1-1-3-s3}{§ 3. Übertragung der λ-Ebene auf die Kugeloberfläche}}{§ 3.}{Übertragung der \(\lambda\)-Ebene auf die Kugeloberfläche.}
Wie man sah, fand sich auch \(\lambda=\infty\) unter den Bildern der Verzweigungspunkte der \(J\)-Fläche in der \(\lambda\)-Ebene, was den Nachteil hat, dass man die Eigenart der \Go{de-fig-1-012}{Fig. 12} in der Umgebung dieses Punktes nicht wirklich sieht. Da ist es angezeigt, von dem Hilfsmittel der stereographischen Projection der \(\lambda\)-Ebene auf eine Kugeloberfläche Gebrauch zu machen, weil alsdann die Sonderstellung des Punktes \(\lambda=\infty\), die wir begrifflich doch nicht aufrecht erhalten, auch für die Anschauung hinwegfällt. Übrigens ist von dieser Vorstellungsweise bereits in „Ikos.“ I Kap. 2 der ausgedehnteste Gebrauch gemacht, so dass wir nicht erst nötig haben, bei der Einführung derselben in allgemeine Erörterungen einzutreten.

Die Kugel möge den Radius \(\frac{\sqrt{3}}{4}\) haben und die \(\lambda\)-Ebene im Punkte \NFolio{I}{72}\(\lambda=\frac{1}{2}\) berühren. Der Erfolg dieser Wahl ist der, dass die beiden Punkte \(\lambda=\frac{1\pm i\sqrt{3}}{2}\) auf der Kugel diametral werden, während sich die reelle \(\lambda\)-Axe auf einen grössten Kreis überträgt, dessen Ebene zum Verbindungsdurchmesser dieser beiden Punkte \(\lambda=\frac{1\pm i\sqrt{3}}{2}\) senkrecht steht. Das Merkwürdige an der dann entstehenden Kugelteilung ist dieses, \emph{dass die zwölf sphärischen Dreiecke, die den Halbebenen \(J\) entsprechen, alle einander congruent werden,} womit der volle Anschluss an die Figur des Dieders für \(n=3\) gewonnen ist, das sich ja nach den Erörterungen von Kap. 1 \Go{de-1-1-1-s9}{§ 9} an dieser Stelle einfinden musste.

\Figure{1-013}{Fig.~13.}
Wir haben in \Go{de-fig-1-013}{Fig. 13} zwei Ansichten unserer Kugelteilung entworfen und wenigstens teilweise mit der bezüglichen Verteilung der Werte von \(\lambda\) und \(J\) versehen. In der ersten Figur blicken wir gerade auf den Punkt \(\lambda=\frac{1+i\sqrt{3}}{2}\) hin, und das Bild der reellen \(\lambda\)-Axe wird derjenige grösste Kreis, der die sichtbare Halbkugel begrenzt. Auf demselben folgen einander die sechs Punkte \(\lambda=0\), \(\frac{1}{2}\), 1, 2, \(\infty\), \(-1\) in gleichen Intervallen. In der zweiten Figur erscheint der grösste Kreis mit den reellen \(\lambda\)-Werten zur Geraden projiciert, und es liegen nun die beiden Punkte \(\frac{1\pm i\sqrt{3}}{2}\) am Rande der sichtbaren Halbkugel\Fn{Cf. \Name{Klein}, Math. Ann. Bd. XIV, p. 115 (1878).}.

Sollen wir noch einen Augenblick bei der elementaren Ableitung der neuen Figur verweilen, so ist es zuvörderst ein allgemeiner Satz, \emph{dass bei der stereographischen Projection Kreise der Ebene stets wieder in Kreise der Kugeloberfläche übergehen.} Die Spitze des den Kreis der Ebene projicierenden Kegels liegt nämlich auf der Kugeloberfläche, so \NFolio{I}{73}dass diese letztere vom Kegel übrigens nur noch in einer ebenen Curve d. i. einem Kreise geschnitten wird. Dass ausser dem Träger der reellen Werte \(\lambda\) auch die drei complexe Werte von \(\lambda\) tragenden Kreise der \Go{de-fig-1-012}{Figur 12} grösste Kreise der Kugel werden, folgt aus dem Umstande, dass sie durch die beiden Träger der Werte \(\lambda=\frac{1\pm i\sqrt{3}}{2}\) gehen. Endlich folgt die Äquidistanz der sechs reellen Punkte
\[\lambda=-1, 0, \frac{1}{2}\cdots\]
durch ganz elementare Rechnungen.

\SecHead{\SecMark{1-1-3-s4}{§ 4. Rückbeziehung auf das zweite Kapitel}}{§ 4.}{Rückbeziehung auf das zweite Kapitel.}
Auf Grund der jetzt erhaltenen Resultate erscheinen die Entwicklungen von \Go{de-1-1-2-s5}{§§ 5} und 6 des vorigen Kapitels in einem neuen Lichte. Es lag dort der Satz zu Grunde, dass jedes Dreieck mit den Ecken \(e_1\), \(e_2\), \(e_3\) der \(y\)-Ebene mit einem und nur einem Dreiecke ähnlich war, dessen zwei erste Ecken bei \(y=0\), 1 lagen, während die dritte Ecke, die dort \(e\) hiess, auf den in \Go{de-fig-1-005}{Fig. 5} (\Go{de-f-I-40}{p. 40}) eingegrenzten Raum eingeschränkt war. War das freilich ein geometrisch evidenter Satz, so wird jetzt seine Beziehung zur absoluten Invariante unter Benutzung der \Go{de-fig-1-012}{Figur 12} in neuem Sinne verständlich. Wie man sieht, erscheinen die Dreiecke I, II in \Go{de-fig-1-005}{Fig. 5} jetzt geradezu als zwei aus \Go{de-fig-1-012}{Fig. 12} herausgenommene Dreiecke. In der That ist ja die in \Go{de-1-1-3-s6}{§ 6} daselbst benutzte Gleichung (2) gar keine andere, als die zwischen \(J\) und \(\lambda\) selbst bestehende. Die neue Eigenschaft, unter der wir also jetzt den in \Go{de-fig-1-005}{Fig. 5} gezeichneten Bereich kennen lernen, ist die, \emph{dass derselbe das conforme Abbild der \(J\)-Ebene ist, entworfen durch einen einzelnen Zweig der Function \(\lambda(J)\).}

Mit Hilfe dieser Anschauungsweise können wir die in Rede stehenden Entwicklungen des vorigen Kapitels in folgender Weise zusammenfassen. In dem Bereich \Go{de-fig-1-005}{Fig. 5} als in einem conformen Abbilde der \(J\)-Ebene bestimmt ein Wert \(J\) einen und nur einen Punkt \(\lambda=e\), und damit ein und nur ein Dreieck mit den Ecken 0, 1, \(e\). Es giebt eine unendliche Mannigfaltigkeit von Dreiecken, die zu diesem ähnlich sind und zugleich den Punkt \(y=0\) zum Schwerpunkt haben. Schreiben wir
\[u=\int\frac{dy}{2\sqrt{(y-e_1)(y-e_2)(y-e_3)}},\]
so werden \(e_1\), \(e_2\), \(e_3\) immer eines dieser Dreiecke bilden. Irgend eines derselben können wir auswählen und kommen dann durch vorschriftsmässige Legung der in Kap. 2 \Go{de-1-1-2-s5}{§ 5} näher bezeichneten Periodenwege stets zu den richtigen Werten \(\Omega_1(J)\), \(\Omega_2(J)\), unabhängig vom gewählten Dreieck.

\NFolio{I}{74}Der Gewinn dieser zusätzlichen Bemerkung zum vorigen Kapitel ist aber der, dass wir nun in sehr viel bequemerer Weise ersichtlich gemacht haben, warum zu jedem beliebig vorgeschriebenen Werte \(J\) \emph{ein} Punkt \(e\) im Bereich (\Go{de-fig-1-005}{Fig. 5}) und demnach \emph{eine} Schaar ähnlicher Dreiecke mit dem Schwerpunkt \(y=0\) gehört. Werden wir doch sogar, wenn uns erst in einem der folgenden Paragraphen die Beziehung der \(J\)-Halbebene auf ein Kreisbogendreieck in lebendiger Weise vor Augen geführt ist, in \Go{de-fig-1-005}{Fig. 5} die Lage des einem gegebenen \(J\) entsprechenden \(e\) ohne alle Rechnung ungefähr angeben können.

\SecHead{\SecMark{1-1-3-s5}{§ 5. Figuren zur Erläuterung des Zusammenhanges zwischen μ und J}}{§ 5.}{Figuren zur Erläuterung des Zusammenhanges zwischen \(\mu\) und \(J\).}
Um jetzt die Überlegung des \Go{de-1-1-3-s1}{§ 1} auch auf die algebraische Function 24\textsuperscript{sten} Grades \(\mu(J)\) anzuwenden, schreiben wir die zwischen \(J\) und \(\mu\) bestehende Relation in der Form:
\[J=\frac{(\mu^4+\mu^{-4}+14)^3}{108(\mu^4+\mu^{-4}-2)^2}. \tag{1}\]
Es sind auch hier wieder die Verzweigungspunkte der 24-blättrigen Fläche über der \(J\)-Ebene ohne Ausnahme bei \(J=0\), 1, \(\infty\) gelegen, so dass wieder die reelle \(J\)-Axe als Curve \(C\) benutzt werden kann. Es gilt demnach, diejenigen Linienzüge in der Ebene von \(\mu\) zu zeichnen, denen auf Grund von (1) reelle Werte von \(J\) entsprechen.

Jedenfalls ist \(J\) mit \((\mu^4+\mu^{-4})\) reell. Man setze also \(\mu=x+iy\), berechne \((\mu^4+\mu^{-4})\) und setze den imaginären Bestandteil des gewonnenen Ausdrucks gleich Null. Nach Abtrennung eines unbrauchbaren Factors kommt:
\[xy(x+y)(x-y)(x^2+y^2-1)=0.\]
Zu den zu construierenden Linienzügen der \(\mu\)-Ebene gehören also die reelle und imaginäre Axe, die beiden Geraden, welche die Winkel dieser Axen halbieren und der Kreis mit dem Radius 1 um \(\mu=0\), den wir kurz als Einheitskreis bezeichnen.

Führen wir in einer Zeichnung die gefundenen Linien wirklich aus, so entspringen statt der \(2\cdot 24\) Gebietsteile erst 16 solche. Es fehlen also noch neue Linien, die gleichfalls Bilder der reellen \(J\)-Axe sind. Um sie zu finden, gehen wir auf die Beziehung von \(\mu\) zu \(\lambda\) zurück:
\[\lambda=-\left(\frac{\mu^2-1}{2\mu}\right)^2\]
und benutzen den Umstand, dass \(J\) auf dem Einheitskreise der \(\lambda\)-Ebene reelle Werte besitzt. Man wird demgemäss, um die noch fehlenden Linien zu finden, fordern, dass
\NFolio{I}{75}\[\frac{\mu^2-1}{2\mu}=\frac{(x+iy)^2-1}{2(x+iy)}\]
den absoluten Betrag 1 habe oder in anderen Worten, dass Zähler und Nenner im letzten Bruch den nämlichen absoluten Betrag haben sollen. Wir gewinnen als Bedingung
\[(x^2+y^2+2x-1)(x^2+y^2-2x-1)=0,\]
so dass also \(J\) auch noch reell wird auf den beiden Kreisen:
\[(x\pm 1)^2+y^2=2,\]
die mit dem Radius \(\sqrt{2}\) bez. die Punkte \(\mu=\mp 1\) umgeben. Indem man entsprechend von
\[1-\lambda=\left(\frac{\mu^2+1}{2\mu}\right)^2\]
ausgeht, schliessen sich den vorigen noch die beiden Kreise an
\[x^2+(y\pm 1)^2=2,\]
welche mit jenen congruent ausfallen und \(\mu=\pm i\) umgeben.

Zeichnen wir die Gesamtheit der so gefundenen Linien, so zeigen sich nun in der That 48 Gebiete in der \(\mu\)-Ebene abgetrennt, welche diese Ebene ganz bedecken. In der \Go{de-fig-1-014}{Figur 14} ist dies zur Ausführung \NFolio{I}{76}gebracht und zugleich sind die Bilder der positiven \(J\)-Halbebene wieder durch eine Schraffierung ausgezeichnet. Die Verzweigung der algebraischen Function \(\mu(J)\) tritt in \Go{de-fig-1-014}{Fig. 14} wieder deutlich zu Tage. \emph{Bei \(J=0\) werden die \(24\) Zweige acht Male zu je dreien zusammenhängen, bei \(J=1\) zwölf Male zu je zweien und bei \(J=\infty\) sechs Male zu je vier.} Als Hauptresultat aber merken wir uns an, \emph{dass irgend ein Zweig der Function \(\mu(J)\) eine Halbebene von \(J\) auf ein Kreisbogendreieck mit den Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) abbildet.}

\Figure{1-014}{Fig.~14.}
Durch Übertragung auf die Kugeloberfläche wird nicht nur das Verhalten bei \(\mu=\infty\) deutlicher, sondern man kann auch erreichen, dass die 48 Gebietsteile der \(\mu\)-Ebene in ebenso viele sphärische Dreiecke übergehen, die nun abwechselnd mit einander symmetrisch und congruent sind. Zu dem Ende lassen wir die Kugel mit dem Durchmesser 1 unsere Ebene im Punkte \(\mu=0\) berühren und wenden stereographische Projection an. Auf dem Wege gelangen wir gerade zur Gestalt der \emph{oktaedrischen Kugelteilung} zurück (vgl. \Go{de-fig-1-015}{Fig. 15}), wie sie in der Theorie der regulären Körper („Ikos.“ pag. 15 u. f.) zu Grunde gelegt wurde. In der That ist ja Gleichung (1), wie wir schon hervorhoben, ohne weiteres mit der Oktaedergleichung identisch.

\Figure{1-015}{Fig.~15.}
\SecHead{\SecMark{1-1-3-s6}{§ 6. Von der Beziehung eines Kreisbogendreiecks auf die Halbebene von J}}{§ 6.}{Von der Beziehung eines Kreisbogendreiecks auf die Halbebene von \(J\).}
Die Wichtigkeit, welche figürliche Hilfsmittel späterhin für uns haben werden, hält uns noch einen Augenblick bei der conformen Abbildung des vorigen Paragraphen zurück. Irgend zwei neben einander liegende von den 48 Kreisbogendreiecken der \(\mu\)-Ebene, z. B. die beiden in \Go{de-fig-1-016}{Figur 16} gezeichneten, geben uns ein vollständiges Bild der \(J\)-Ebene. Die drei reellen Punkte \(J=0\), 1, \(\infty\) haben wir dabei an ihre bezüglichen Stellen der \(\mu\)-Ebene geschrieben, und man hat sich nun vorzustellen, dass alle Punkte \(J\) mit positivem imaginären Bestandteil in das Innere \NFolio{I}{77}des oberen schraffierten Dreiecks verpflanzt sind, das sie ganz erfüllen, während entsprechend die Punkte der negativen \(J\)-Halbebene sich im unteren Dreieck wiederfinden.

\Figure{1-016}{Fig.~16.}
Die beiden Dreiecke, wie sie in \Go{de-fig-1-016}{Figur 16} gewählt sind, bilden ein grösseres Dreieck, das wir fernerhin ein \emph{Doppeldreieck} nennen können. Es ist wünschenswert, dass die gegenseitige Beziehung vom Doppeldreieck zur \(J\)-Ebene so lebhaft wie möglich erfasst werde, und wir wollen dem dadurch zu Hilfe kommen, dass wir eine Reihe von Linien in der \(J\)-Ebene ziehen, die wir dann in ihren Bildern im Doppeldreieck der \(\mu\)-Ebene verfolgen. In \Go{de-fig-1-017a}{Figur 17}, die übrigens wie auch die \Go{de-fig-1-018a}{Figuren 18}, 19, 20 nur schematische Bedeutung hat, sind eine Reihe äquidistanter, zur reellen \(J\)-Axe paralleler Linien angedeutet und ihre Bilder im Doppeldreieck verfolgt. Die in der positiven \(J\)-Halbebene gelegenen parallelen Linien übertragen sich im Dreieck \(ABC\) auf ein System stetig gekrümmter Curven, die ihre stärkste Krümmung in der Nähe der Punkte \(A\) und \(B\) zeigen und im gemeinsamen Ursprung und Ende \(C\) sämtlich die Kreisbogen \(AC\) bez. \(BC\) berühren. Während sie somit, je näher sie nach \(C\) gelangen, um so mehr sich einander annähern, werden sie übrigens längs ihrer ganzen Ausdehung\Sic{k009} einen nahezu parallelen Verlauf zeigen. Die Parallelen der negativen \(J\)-Halbebene übertragen sich in symmetrischer Weise auf das Kreisbogendreieck \(ABD\).

\Figure{1-017a}{Fig.~17a.}
\Figure{1-017b}{Fig.~17b.}
Nehmen wir ein System von Parallelen der \(J\)-Ebene senkrecht zur reellen Axe und denken diese Linien in der Richtung von positiver zu negativer Halbebene durchlaufen (\Go{de-fig-1-018a}{Fig. 18a}). Es werden dann die Bilder im Doppeldreieck bei \(C\) entspringen, indem sie den dort befindlichen Winkel des Dreiecks gerade halbieren (vgl. \Go{de-fig-1-018b}{Fig. 18b}). Aber nun ist deutlich, dass die Bilder der parallelen Linien ihren gemeinsamen Endpunkt \(D\) nur dann in ununterbrochenem Zuge erreichen können, wenn das Original in der \(J\)-Ebene die reelle Axe zwischen \(J=0\) und \NFolio{I}{78}\(J=1\) kreuzt. Jedes Bild einer anderen der gedachten Parallelen wird im oberen Dreieck seinen Lauf in einem Punkte \(P\) des begrenzenden Kreisbogens beenden müssen, während der Verlauf im unteren Dreieck offenbar völlig symmetrisch ist und demnach sein Ende im Punkte \(P'\) (\Go{de-fig-1-018b}{Fig. 18b}) findet. Die Punkte \(P\) und \(P'\) werden somit denselben Punkt der \(J\)-Ebene abbilden, und indem wir sofort diesen Thatbestand allgemeiner denken, müssen wir den Satz, dass das Doppeldreieck und die \(J\)-Ebene eindeutig auf einander bezogen sind, hiernach in folgender Art modificieren. Jedem Werte \(J=x+iy\) entspricht jedenfalls nur \emph{ein} Punkt des Doppeldreiecks, wofern \(y\gtrless 0\) ist; ebenfalls einer, wenn \(J\) reell positiv und kleiner als 1 ist. Aber ist \(J\) reell und negativ, so haben wir ersichtlich \emph{zwei} Bildpunkte, einen auf dem Bogen \(AC\), einen auf \(AD\), und ist \(J\) reell und grösser als 1, so gibt es ebenfalls \emph{zwei} Bildpunkte, welche auf \(BC\) bez. \(BD\) liegen.

\Figure{1-018a}{Fig.~18a.}
\Figure{1-018b}{Fig.~18b.}
Inzwischen vermögen wir die Schwierigkeit, welche sich sonach der Eindeutigkeit unserer conformen Beziehung entgegenstellt, leicht zu heben. Wir brauchen nur festzusetzen, dass von den Rändern des Kreisbogendreiecks etwa nur die als demselben zugehörig betrachtet werden sollen, welche in \Go{de-fig-1-019}{Fig. 19} stärker gezogen sind\Fn{Dies ist ersichtlich dieselbe Massnahme, deren wir uns schon in \Go{de-fig-1-005}{Fig. 5} bedienten.}. Oder wir können auch bestimmen, dass je zwei entsprechende Punkte von \(BC\) und \(BD\) einerseits und von \(AC\) und \(AD\) andrerseits als identisch erachtet werden sollen, wodurch die begrenzenden Kreisbogen unserer Figur zu Paaren einander zugeordnet sind. Die Pfeile der letzten Figur geben die Reihenfolge dieser Zugehörigkeit an. Wir können sogar durch Verfolg dieser letzten Vorstellung \emph{eine mechanische Überführung unserer Kreisbogenfigur in die \(J\)-Ebene durch successive Formänderung vollführt denken} (wobei \NFolio{I}{79}wir dieser Operation keinerlei analytische Grundlage geben wollen). In der That erreichen wir durch Annäherung der zu einander gehörigen Kreisbogen, welche mit einer Dehnung derselben Hand in Hand gehen soll, nach Durchlaufung der Zwischenstadien, von denen wir einige in \Go{de-fig-1-020}{Figur 20} fixiert haben, endlich die Gestalt der \(J\)-Ebene. Die beiden Kreisbogendreiecke haben sich so bis zur gänzlichen Ausfüllung der \(J\)-Ebene ausgedehnt. Man hat sich dabei vorzustellen, dass je die beiden Ufer der reellen \(J\)-Axe zwischen \(-\infty\) und 0 sowie zwischen 1 und \(+\infty\) im letzten Augenblick zur vollen Überdeckung der Ebene zusammenzuheften sind.

\Figure{1-019}{Fig.~19.}
\Figure{1-020}{Fig.~20.}
Offenbar könnten wir uns den Zusammenhang zwischen der \(J\)-Ebene und den in der \(\lambda\)-Ebene gelegenen Doppeldreiecken durch ganz entsprechende stetige Deformationen klar machen. Ein weiteres lehrreiches Beispiel für den Gebrauch derselben Methode gibt der folgende Paragraph. Späterhin wird ein ausgedehnter Gebrauch von dieser Vorstellungsweise gemacht. Denn es wird durch dieselbe nicht nur die Abhängigkeit eindeutig auf einander bezogener Bereiche der Anschauung \NFolio{I}{80}äusserst lebendig vorgeführt, vielmehr wird dieselbe geradezu als Hilfsmittel zur \emph{Erforschung} algebraischer Abhängigkeiten mit Vorteil herangezogen werden.

\SecHead{\SecMark{1-1-3-s7}{§ 7. Beziehung von λ zu μ durch Figuren erläutert}}{§ 7.}{Beziehung von \(\lambda\) zu \(\mu\) durch Figuren erläutert.}
Die beiden irrationalen Invarianten \(\lambda\) und \(\mu\) fanden wir im Kap. 1 durch die Relation verknüpft:
\[\lambda:\lambda-1:1=\left(\frac{\mu^2-1}{2}\right)^2:\left(\frac{\mu^2+1}{2}\right)^2:-\mu^2, \tag{1}\]
und wir wollen deren Zusammenhang nun auch noch figürlich erläutern. Die Verzweigungspunkte der Function \(\mu(\lambda)\) liegen bei \(\lambda=0\), 1, \(\infty\); wir werden also in der \(\mu\)-Ebene wieder diejenigen Linien construieren, welche auf Grund von (1) reelle Werte von \(\lambda\) abbilden. Es müssen dabei Linienzüge herauskommen, die auch schon in der durch \Go{de-fig-1-014}{Fig. 14} gegebenen Teilung der \(\mu\)-Ebene eine Rolle spielen; denn reelle Werte von \(\lambda\) haben ihrerseits wieder eben solche von \(J\) im Gefolge.

In der That hält es keineswegs schwer zu erkennen, dass \(\lambda\) auf der reellen und imaginären \(\mu\)-Axe, sowie auf dem Einheitskreise der \(\mu\)-Ebene reell ausfällt, und es zerlegen diese drei Linien bereits, wie wir es hier brauchen, die \(\mu\)-Ebene in \(2\cdot 4\) Gebiete. Dieselben haben wieder die Form von \emph{Kreisbogendreiecken, welche jetzt alle acht übereinstimmend die Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{2}\), \(\frac{\pi}{2}\) besitzen.} Wir haben in \Go{de-fig-1-021}{Fig. 21} gleich wieder die Bilder der positiven \(\lambda\)-Halbebene schraffiert und eine Reihe von Werten \(\lambda\), \(\mu\) aufgetragen.

\Figure{1-021}{Fig.~21.}
Zur stereographischen Projection auf die Kugeloberfläche möge der Kugeldurchmesser gleich 1 genommen werden, während ihre Berührung mit der \(\mu\)-Ebene in deren Nullpunkt stattfinden soll; das ist dieselbe Kugelfläche, die wir in \Go{de-1-1-3-s5}{§ 5} benutzten. Es kommt dann die wohlbekannte Figur der \emph{Viererteilung} zum Vorschein (\Go{de-fig-1-022}{Fig. 22}, cf. „Ikos.“ p. 13); denn die drei Grenzlinien der Gebiete in \Go{de-fig-1-021}{Fig. 21} werden drei zu einander senkrechte grösste Kreise.

\Figure{1-022}{Fig.~22.}
Zwei neben einander liegende Dreiecke, die auf der Kugel ein \NFolio{I}{81}Zweieck bilden, geben uns jetzt ein volles Bild der \(\lambda\)-Ebene. Wir können für diesen Zweck z. B. den links von der imaginären Axe und ausserhalb des Einheitskreises gelegenen Teil der \(\mu\)-Ebene wählen (\Go{de-fig-1-023}{Fig. 23}). Die beiden Quadranten des Einheitskreises von \(\mu=-1\) bis \(\mu=i\) und von \(\mu=-1\) bis \(\mu=-i\) tragen dann dieselbe Reihe der Werte von \(\lambda\), sie gehören also einander an im Sinne des vorigen Paragraphen. Gleiches gilt auch von den beiden von \(\mu=i\) und \(\mu=-i\) ausgehenden Teilen der imaginären Axe, was wir in beiden Fällen durch die Pfeile anzudeuten versuchten.

\Figure{1-023}{Fig.~23.}
Deformieren wir den in \Go{de-fig-1-023}{Fig. 23} aufgezeichneten Bereich durch Annäherung seiner zusammengehörigen Grenzen und denken dabei die in dem einzelnen Punkte des Bereichs aufgepflanzten Werte von \(\lambda\) mit fortgezogen, so werden wir auf diese Weise den Bereich zur ganzen \(\lambda\)-Ebene zusammenbiegen können. Ganz besonders lehrreich wird diese Operation, wenn wir nun auch noch die rationale Invariante \(J\) selbst mit in Betracht ziehen. Die Invariante \(\lambda\) war eine sechsdeutige Function von \(J\), und also müssen sich im Bereich der \Go{de-fig-1-023}{Fig. 23}, dessen Punkte die complexen Werte von \(\lambda\) tragen, immer sechs Punkte mit dem gleichen \(J\) zeigen. Aber der Bereich in \Go{de-fig-1-023}{Fig. 23} ist aus der \(\mu\)-Ebene ausgeschnitten, und die Beziehung von \(\mu\) zu \(J\) wurde durch \NFolio{I}{82}\Go{de-fig-1-014}{Fig. 14} versinnlicht. Versehen wir daher die \(\mu\)-Ebene vorab mit der Teilung dieser Figur und schneiden dann erst unseren jetzt in Rede stehenden Bereich aus, so trägt derselbe in der That, wie \Go{de-fig-1-024}{Fig. 24} lehrt, eine Unterteilung in zwölf Gebiete, die abwechselnd der positiven und negativen \(J\)-Halbebene entsprechen. Diese Figur nun wollen wir unserer stetigen Deformation unterwerfen, indem wir die zusammengehörenden Grenzlinien nach Massgabe der Pfeile einander annähern. Wir haben dabei in \Go{de-fig-1-025a}{Fig. 25a} und b einige Übergangsformen gezeichnet (die nur schematische Bedeutung haben) und kommen thatsächlich am Schlusse der Umgestaltung zu der bereits bekannten \Go{de-fig-1-026}{Figur 26} zurück, welche uns oben als \Go{de-fig-1-012}{Figur 12}, \Go{de-f-I-70}{p. 70}, den Zusammenhang von \(\lambda\) und \(J\) erläuterte.

\Figure{1-024}{Fig.~24.}
\Figure{1-025a}{Fig.~25a.}
\Figure{1-025b}{Fig.~25b.}
\Figure{1-026}{Fig.~26.}
\SecHead{\SecMark{1-1-3-s8}{§ 8. Die Kreisverwandtschaft. Sätze über Kreisbogendreiecke}}{§ 8.}{Die Kreisverwandtschaft. Sätze über Kreisbogendreiecke.}
Die Figuren, welche uns in den voraufgehenden Paragraphen den Zusammenhang der Grössen \(J\), \(\lambda\), \(\mu\) erläuterten, sollen jetzt ihrerseits selbst zum Gegenstande der Untersuchung werden. Es gilt verschiedene Gesichtspunkte zu entwickeln, vermöge deren unsere Figuren noch an Bedeutung gewinnen, um uns so den Ansatz zu den allgemeineren Betrachtungen in der zweiten Hälfte dieses Kapitels zu schaffen. Als besonders zweckmässig ziehen wir die Oktaederfigur (vgl. oben \Go{de-fig-1-014}{Fig. 14} \Go{de-f-I-75}{p. 75}) heran, doch gelten unsere Überlegungen ebensowohl auch bei den Figuren für den Zusammenhang von \(J\) und \(\lambda\), wie \(\lambda\) und \(\mu\).

Bei der in \Go{de-fig-1-015}{Fig. 15}, \Go{de-f-I-76}{p. 76}, veranstalteten Projection der Oktaederfigur auf die Kugeloberfläche erschienen die Bilder der positiven \(J\)-Halbebene (und desgleichen auch die Bilder der negativen \(J\)-Halbebene) als 24 mit einander congruente sphärische Dreiecke. Das hatte zur Folge, dass durch Drehungen der Kugel um ihren Mittelpunkt ein einzelnes dieser 24 sphärischen Dreiecke in alle übrigen übergeführt werden konnte. Diese Drehungen stellen sich analytisch\Fn{Wie dies in „Ikos.“ I Kap. 2 in ausführlicher Weise entwickelt wurde.} in der Form linear-gebrochener Substitutionen
\NFolio{I}{83}\[\mu' = \frac{a\mu + b}{c\mu + d} \tag{1}\]
dar, deren explicite Gestalt wir in Kap. 1 \Go{de-1-1-1-s13}{§ 13} reproduciert haben.

Wir verwerten diese Umstände, indem wir sogleich zur \(\mu\)-Ebene zurückgehen. Dabei deuten wir (1), wie auch im Einzelfall die constanten Coefficienten \(a\), \(b\), \(c\), \(d\) beschaffen sein mögen, als eine eindeutige Beziehung dieser Ebene auf sich selbst, durch welche dem Punkte \(\mu\) jeweils der Punkt \(\mu'\) zugeordnet ist. Wir sagen auch wohl, dass durch eine Substitution (1) die \(\mu\)-Ebene in sich selbst transformiert wird. Rechnen wir hier immer die Operation \(\mu' = \mu\), bei welcher die \(\mu\)-Ebene unverändert bleibt, als \emph{identische Substitution} mit, so können wir die vorhin beschriebenen Verhältnisse in den Satz kleiden: \emph{Ein einzelnes Kreisbogendreieck der Fig. \(14\) wird durch gewisse \(24\) linear-gebrochene Substitutionen \((1)\) in die mit ihm gleichartigen Dreiecke der Figur transformiert.} Als unter sich gleichartige Dreiecke sind dabei einerseits die schraffierten gedacht und andrerseits die nichtschraffierten.

Zwei Eigenschaften der gemeinten 24 Substitutionen treten hierbei unmittelbar in Evidenz. Erstens werden die \emph{kreisförmigen} Grenzen eines Dreiecks stets wieder in \emph{kreisförmige} Grenzen eines anderen transformiert, d. h. \emph{gewisse Kreise der \(\mu\)-Ebene gehen wieder in Kreise über.} Zweitens sind die Winkel jenes ersten Dreiecks \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) gleich den ihnen entsprechenden Winkeln des andern, d. h. \emph{die Winkel in den Ecken der Dreiecke bleiben bei unseren Transformationen unverändert.}

Wir haben damit zwei Eigenschaften gefunden, welche nicht nur den besonderen Oktaedersubstitutionen, sondern ganz allgemein den Substitutionen (1) anhaften, und welche sich nicht nur für die Kreise und Winkel der Oktaederfigur zeigen, sondern überhaupt für irgend welche Kreise und Winkel der \(\mu\)-Ebene.

Verstehen wir nämlich für den Augenblick unter \(\mu\) ganz allgemein eine complexe Variabele und deuten \(\mu'\) gesondert in einer Ebene für sich, so ist durch (1) eine \emph{conforme} Abbildung der Ebene von \(\mu\) auf die von \(\mu'\) hergestellt. Nach den bekannten Grundsätzen der Theorie\Fn{Als zweckmässige Einleitung in die Theorie der conformen Abbildungen ist zu nennen \Name{Holzmüller}, \emph{Einführung in die Theorie der isogonalen Verwandtschaften etc.} (Leipzig 1882). Man vgl. insbesondere das 4. Kapitel dortselbst.} der conformen Abbildung ist aber ein beliebiger Winkel im Abbilde gleich dem entsprechenden Winkel im Original, möglicher Weise abgesehen von einzelnen singulären Lagen für den Scheitelpunkt des Winkels, die aber im Falle der linearen Abhängigkeit, mit der wir hier zu thun haben, überhaupt nicht auftreten.

\NFolio{I}{84}Um die andere für die Substitution (1) namhaft gemachte Eigenschaft zu zeigen, spalte man \(\mu\) und \(\mu'\) sowie die Coefficienten von (1) \(a\), \(b\), \(c\), \(d\) in ihre reellen und imaginären Bestandteile, setze also \(\mu = x + iy\), \(\mu' = x' + iy'\) u. s. f. Besteht dann zwischen \(x\) und \(y\) die Gleichung eines Kreises, so zieht dieselbe zufolge völlig elementarer Rechnung für \(x'\) und \(y'\) gleichfalls die Gleichung eines Kreises nach sich. Dabei müssen wir freilich hinzusetzen, dass auch die geraden Linien der \(\mu\)-Ebene, wie der \(\mu'\)-Ebene als Kreise zu gelten haben, nämlich als solche von unendlich grossem Radius.

Die durch Substitution (1) vermittelte Transformation der Ebene von \(\mu\) in die von \(\mu'\) oder auch der \(\mu\)-Ebene in sich ist demnach so beschaffen, \emph{dass Winkel unverändert bleiben, Kreise wieder in Kreise übergehen.} Dieser letzteren Eigenschaft wegen, vermöge deren sich die durch Substitutionen (1) vermittelten conformen Abbildungen vor anderen auszeichnen, nennt man die Ebenen von \(\mu\) und \(\mu'\) oder auch durch (1) auf einander bezogene Bereiche beider Ebenen \emph{kreisverwandt}\Fn{Der Name rührt von \Name{Möbius} her, der die Kreisverwandtschaft zuerst in ausführlicher Weise untersucht hat; man sehe „\emph{Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung}“, Abhdl. d. Kgl. Sächs. Ges. d. W. Bd. II p. 529 (1855), oder auch Möbius' Ges. Werke Bd. II, p. 243. Dortselbst hat das Wort „Kreisverwandtschaft“ freilich eine noch etwas umfassendere Bedeutung; wir werden hierauf im übernächsten Paragraphen zurückkommen.}. Wir werden später noch ausführlich von der Kreisverwandtschaft zweier Ebenen handeln, die wir dann aber stets mit einander zur Deckung gebracht denken\Fn{Nämlich im ersten Kapitel des folgenden Abschnitts. Es ist deshalb nicht unzweckmässig, dieses Kapitel zur weiteren Erläuterung der Entwicklungen des Textes mit heranzuziehen.}.

Indem wir jetzt den Satz aussprechen, dass in unseren Dreiecksfiguren, z. B. \Go{de-fig-1-014}{Fig. 14}, irgend zwei gleichartige Dreiecke kreisverwandt sind, erblicken wir wieder hierin den Specialfall eines sehr viel allgemeineren Satzes. Es lässt sich nämlich leicht der Satz zeigen, \emph{dass je zwei Kreisbogendreiecke, welche die gleichen Winkel in der gleichen Folge haben, stets mit einander kreisverwandt sind.} Auf die Reihenfolge der Winkel muss man dabei achten, wie wir denn schon bemerkten, dass bei der Durchlaufung des Umfangs gleichartiger Dreiecke der Oktaederteilung die Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) immer in der nämlichen Anordnung auf einander folgen.

Der allgemeine Beweis des soeben aufgestellten Satzes lässt sich leicht führen. Mögen nämlich zwei Dreiecke mit den Winkeln \(\alpha\), \(\beta\), \(\gamma\) in gleicher Folge vorliegen, so wollen wir zuvörderst das erste durch eine Substitution (1) derart transformieren, dass der Scheitelpunkt des \NFolio{I}{85}Winkels \(\alpha\) nach dem Nullpunkt der complexen Ebene, der zweite Schnittpunkt der Schenkel von \(\alpha\) nach deren Unendlichkeitspunkt zu liegen kommt\Fn{Bei dieser Betrachtung ist stillschweigend \(\alpha > 0\) vorausgesetzt; der besondere Fall eines Kreisbogendreiecks mit lauter verschwindenden Winkeln kommt unten ausführlich zur Erörterung.}. Man überzeugt sich leicht, dass dadurch die Substitution (1) noch nicht völlig festgelegt ist; doch denken wir sie in irgend einer Weise specificiert. Das neue Dreieck ist nun ein solches mit zwei geradlinigen Seiten, und indem wir eine gleiche Transformation mit dem zweiten Dreiecke vornehmen, erhalten wir zwei neue Dreiecke, die ersichtlich einander ähnlich sind und sich also vermöge einer Substitution \(\mu' = a\mu\) als kreisverwandt erweisen. Eine geeignete Zusammensetzung der drei so benutzten Substitutionen (1) ergiebt uns jetzt eine Substitution, welche das eine gegebene Kreisbogendreieck in das andere überführt.

Zugleich geht aus dieser Überlegung hervor, dass es nur \emph{eine} Substitution (1) giebt, welche zwei kreisverwandte Kreisbogendreiecke in einander überführt. Es geht nämlich ersichtlich das Dreieck mit zwei geradlinigen Seiten nur durch die identische Substitution \(\mu' = \mu\) in sich selbst über.

\SecHead{\SecMark{1-1-3-s9}{§ 9. Von der Symmetrie bezüglich eines Kreises}}{§ 9.}{Von der Symmetrie bezüglich eines Kreises.}
Die oktaedrische Kugelteilung wurde durch neun grösste Kugelkreise hergestellt, die wir uns durch neun Diametralebenen aus der Kugel ausgeschnitten denken können. Diese neun Ebenen waren Symmetrieebenen der Oktaederteilung; denn dieselbe ging gerade in sich selbst über, falls man sie an einer dieser neun Ebenen in elementarem Sinne zur Spiegelung brachte\Fn{Man vgl. hier die Auseinandersetzung über die erweiterten Gruppen in „Ikos.“ I Kap. 1 § 11.}. Nur freilich entsprach dabei jedesmal ein schraffiertes Dreieck einem freien und umgekehrt. Der Begriff der symmetrischen Lage zweier Punkte oder auch zweier Bereiche bezüglich einer Diametralebene der Kugel hat also einen sofort verständlichen, elementaren Sinn. Wir wollen nachsehen, welche geometrischen Beziehungen zwischen dem Schnittkreis der Symmetrieebene und irgend zwei sich spiegelnden Punkten eingetreten sein werden, wenn wir die Kugeloberfläche stereographisch auf die Ebene projiciert haben.

Sei also \(K\) irgend ein Symmetriekreis und \(P_1\), \(P_2\) zwei Punkte der Kugel, die zu einander bezüglich \(K\) symmetrisch gelegen sind. Es wird alsdann die gerade Verbindungslinie von \(P_1\) und \(P_2\) auf der Diametralebene, welche \(K\) ausschneidet, senkrecht stehen. Dieserhalb muss \NFolio{I}{86}das durch diese Verbindungslinie \(\overline{P_1 P_2}\) hindurchgehende Ebenenbüschel die Kugeloberfläche in einem System von Kreisen schneiden, die ohne Ausnahme gegen den Kreis \(K\) orthogonal verlaufen. Es ist überdies ohne Mühe einzusehen, dass überhaupt jeder Kreis durch \(P_1\), der \(K\) unter rechtem Winkel schneidet, auch durch \(P_2\) hindurch zieht.

Wollen wir nun die so gedachte, auf der Kugeloberfläche liegende Configuration stereographisch auf die Ebene übertragen, so müssen wir dabei die beiden Fundamentaleigenschaften der stereographischen Projection als bekannt voraussetzen, dass dieselbe Kreise der Kugel in Kreise der Ebene überträgt und die Winkel unverändert erhält. Wir erhalten dann folgendes Ergebnis: Die Projection des Kreises \(K\) führt auf einen Kreis der Ebene, den wir wieder \(K\) nennen. Durch einen beliebigen Punkt \(P_1\) etwa im Innern des Kreises \(K\) --- denn auch der Punkt \(P_1\) auf der Kugel konnte ja ganz willkürlich gewählt werden --- geht dann ein ganzes System von Kreisen, die \(K\) unter rechtem Winkel schneiden. Alle diese Kreise gehen noch durch \emph{einen} bestimmten Punkt \(P_2\) ausserhalb \(K\), \emph{und dieser Punkt \(P_2\) ist es, den wir nun auch in der Ebene zu \(P_1\) bezüglich des Kreises \(K\) symmetrisch gelegen nennen wollen.} Es bedarf kaum des Hinweises, dass die Beziehung zwischen den beiden Punkten \(P_1\), \(P_2\) eine gegenseitige ist, dass wir also von \(P_2\) beginnend durch die geschilderte Construction zu \(P_1\) geführt worden wären.

Wir erkannten vorhin als die beiden Haupteigenschaften der die Kreisverwandtschaften vermittelnden Substitutionen (1) \Go{de-1-1-3-s8}{§ 8}, dass dieselben Kreise stets wieder in Kreise transformierten und die Winkel unverändert liessen. Da ist denn sofort ersichtlich, dass die Construction, welche uns soeben von \(P_1\) zum bezüglich \(K\) symmetrischen Punkte \(P_2\) führte, bei Fortgang zu einer kreisverwandten Ebene ihren Charakter völlig bewahrt. Werden wir also in dieser \(K\), \(P_1\) und \(P_2\) bez. in \(K'\), \(P_1'\) und \(P_2'\) wiederfinden, so werden die Punkte \(P_1'\), \(P_2'\) einander bezüglich \(K'\) symmetrisch gelegen sein. \emph{Die Symmetrie von Punktepaaren bezüglich eines Kreises erweist sich dergestalt gegenüber der Kreisverwandtschaft als invariant.} Durch diesen Satz erhält dann unsere Betrachtung erst den richtigen Grad von Allgemeinheit. Bislang galt sie doch nur für die Kreise \(K\), welche bei der stereographischen Projection aus den grössten Kugelkreisen entstanden; \emph{sie gilt nun überhaupt für jeden Kreis der Ebene}, da man in der That ohne Mühe erkennt, dass sich ein beliebiger Kreis durch eine Substitution (1) \Go{de-1-1-3-s8}{§ 8} stets in einen andern beliebig vorgeschriebenen überführen lässt\Fn{Das sieht man z. B. leicht mit Hilfe der im ersten Kapitel des folgenden Abschnitts entwickelten anschaulichen Massnahmen.}.

Sollen wir zu einem ersten Punkte \(P_1\) seinen symmetrischen bezüglich \NFolio{I}{87}eines Kreises \(K\) wirklich construieren, so werden wir nur zwei Kreise durch \(P_1\) orthogonal zu \(K\) zu legen brauchen; deren anderer Schnittpunkt ist dann \(P_2\). Ziehen wir etwa erstlich die Gerade durch \(P_1\) und den Mittelpunkt \(C\) von \(K\), welche als Kreis mit unendlich grossem Radius dem in Rede stehenden Kreissystem durch \(P_1\) angehört, und nehmen sodann als zweiten Kreis denjenigen, dessen Mittelpunkt auf dieser geraden Verbindungslinie \(\overline{CP_1}\) gelegen ist. Des näheren giebt \Go{de-fig-1-027}{Fig. 27} diese Verhältnisse wieder. Wir entnehmen aus derselben vermöge elementargeometrischer Betrachtungen die Ähnlichkeit der beiden Dreiecke \(CAP_1\) und \(CP_2A\), welche dann ihrerseits die Gleichung liefert:
\[\overline{CP_1} \cdot \overline{CP_2} = r^2,\]
unter \(r\) den Radius von \(K\) verstanden. So gewinnen wir den Satz, \emph{dass der Punkt \(P_2\) aus \(P_1\) durch die Transformation vermöge reciproker Radien am Kreise \(K\) entspringt.} Die Symmetrie bezüglich \(K\) ist also eine anderweit wohlbekannte Transformation.

\Figure{1-027}{Fig.~27.}
Ist \(K\) ein Kreis mit unendlich grossem Radius d. h. eine Gerade, so erscheint im elementaren Sinne \(P_2\) als Spiegelbild von \(P_1\) an dieser Geraden. Unsere Transformation vermöge reciproker Radien geht dann über in eine Umklappung der Ebene um diese Gerade oder man kann auch sagen in eine \emph{Spiegelung an} dieser Geraden. Wollen wir auch für den allgemeinen Fall eines Kreises \(K\) mit endlichem Radius diesen knappen Ausdruck \emph{der Spiegelung an \(K\)} für die Transformation durch reciproke Radien beibehalten; wir werden dann von zwei geometrischen Gebilden jedes das Spiegelbild des anderen an \(K\) nennen, wenn sie durch die oft genannte Transformation an \(K\) gerade mit einander vertauscht werden.

Eine sehr wichtige Eigenschaft der Spiegelung erkennen wir jetzt durch Rückgang auf den durchlaufenen Entwickelungsgang. Bei der Spiegelung der Kugeloberfläche an einer Diametralebene (hier die Bezeichnung „Spiegelung“ im elementaren Sinne gebraucht) gehen ersichtlich Kreise der Kugeloberfläche wieder in Kreise über, während die Winkel unverändert bleiben. Durch stereographische Projection im Verein mit Anwendung einer Substitution (1) \Go{de-1-1-3-s8}{§ 8} können wir den Schnittkreis jener Diametralebene in einen beliebigen Kreis \(K\) der Ebene transformieren, und dabei geht jene elementare Spiegelung der Kugeloberfläche \NFolio{I}{88}an der Diametralebene in diejenige Operation über, die wir nun auch Spiegelung der Ebene am Kreise \(K\) nannten. Da sehen wir denn, \emph{dass auch bei dieser letzten Spiegelung Kreise stets in Kreise übergeführt werden und alle Winkel unverändert bleiben.} In diesem Sinne reiht sich die Operation der Spiegelung einer Ebene an einem ihrer Kreise durchaus der im vorigen Paragraphen besprochenen durch eine Substitution (1) \Go{de-1-1-3-s8}{§ 8} definierten Transformation einer Ebene an. Inzwischen besteht doch ein Unterschied darin, \emph{dass bei Ausübung einer Spiegelung die Schenkel der Winkel umgelegt werden}, was bei Anwendung einer Substitution (1) \Go{de-1-1-3-s8}{§ 8} nicht stattfindet. Durch Verfolg dieser Sachlage schaffen wir uns sogleich die allgemeinere Auffassung der Kreisverwandtschaft, von der schon unter dem Texte des vorigen Paragraphen die Rede war. Doch bereiten wir auch hier die allgemeinen Sätze durch besondere Betrachtung der \Go{de-fig-1-014}{Fig. 14}, \Go{de-f-I-75}{p. 75}, vor.

\SecHead{\SecMark{1-1-3-s10}{§ 10. Das Symmetriegesetz. Directe und indirecte Kreisverwandtschaft}}{§ 10.}{Das Symmetriegesetz. Directe und indirecte Kreisverwandtschaft.}
Bei dem Entwicklungsgange des vorigen Paragraphen ist es von vornherein deutlich, dass unsere ebenen \Go{de-fig-1-012}{Figuren 12}, 14, 21 von der Gesetzmässigkeit der Symmetrie bezüglich der in ihnen vorkommenden Kreise oder, wie wir kurz sagen wollen, vom \emph{Symmetriegesetz} beherrscht werden. Die Kreise der gemeinten Figuren waren nämlich für die bezüglichen Configurationen auf der Kugel durchgehends Schnittkreise der Kugel mit Symmetrieebenen. So möge man nun vor allen Dingen \Go{de-fig-1-014}{Fig. 14} vornehmen und sich veranschaulichen, wie durch Spiegelung oder, wie man auch sagt, durch \emph{Inversion nach dem Symmetriegesetz} an einem beliebigen der neun Kreise die Figur unter Wechsel der Schraffierung mit sich selbst zur Deckung kommt.

Vor allen Dingen ist es jetzt wichtig, die gewonnene Anschauungsweise für irgend zwei benachbarte Kreisbogendreiecke in \Go{de-fig-1-014}{Fig. 14} zu verfolgen. Von beiden wird das eine das Spiegelbild des andern sein, längs der gemeinsamen kreisförmigen Seite entworfen. Bei dieser Sachlage giebt uns das Symmetriegesetz offenbar ein Mittel, \emph{die ganze Figur \(14\) von einem einzelnen ihrer Kreisbogendreiecke aus entstehen zu lassen.} Wir werden nämlich das gegebene einzelne Dreieck an jeder seiner drei Seiten spiegeln und nun an solchen neu erzeugten Dreiecken immer wieder die nämliche Operation der Spiegelung bezüglich ihrer noch frei gelegenen Seiten wiederholen. Man wird auf dem Wege mit Notwendigkeit zu derjenigen Teilung der Ebene geführt, welche \Go{de-fig-1-014}{Fig. 14} versinnlicht.

Hier können wir nun unsere Auffassung noch in einer wichtigen Weise \NFolio{I}{89}verallgemeinern. Möge irgend ein Kreisbogendreieck mit den Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) gegeben sein, \emph{so wird stets die Vervielfältigung nach dem Symmetriegesetz, in der geschilderten Weise auf dieses Dreieck angewandt, zu einer Ebenenteilung in 48 Kreisbogendreiecke führen, die mit Fig. \(14\) kreisverwandt erscheint.} In der That ist ja jenes gegebene Dreieck, wie wir es auch wählen mögen, entweder mit den schraffierten oder den freien Dreiecken der \Go{de-fig-1-014}{Fig. 14} im Sinne von \Go{de-1-1-3-s8}{§ 8} kreisverwandt. Kreisverwandte Dreiecke aber geben, in entsprechender Weise symmetrisch vervielfältigt, kreisverwandte Figuren. Es ist damit die allgemeinste Auffassung gewonnen, welche wir uns von unseren ebenen Kreisbogenfiguren bilden können: \emph{Es handelt sich um Figuren, welche aus einem Kreisbogendreieck mit besonderen Winkeln, das sonst keiner Beschränkung unterliegt, durch wiederholte Anwendung des Symmetriegesetzes entstehen.}

Ist durch die Betrachtungen des Paragraph 8 die Beziehung zweier gleichartigen Dreiecke der \Go{de-fig-1-014}{Fig. 14} auf einander charakterisiert, so überblicken wir nun auch die Beziehung zweier ungleichartigen Dreiecke dieser Figur auf einander. Das eine geht in das zweite über, wenn wir die Spiegelung an einem Kreise der Figur mit einer gewissen Operation (1) \Go{de-1-1-3-s8}{§ 8} vereinen. Auch nach den auf einander folgenden Anwendungen dieser beiden Operationen werden Kreise jeweils wieder in Kreise übergeführt, Winkel bleiben unverändert, nur dass sich ihre Schenkel umlegen. Wollen wir nun auch ganz allgemein zwei dergestalt auf einander bezogene Figuren einander kreisverwandt nennen, wo wir dann also zwischen \emph{Kreisverwandtschaft mit Umlegung der Winkel und Kreisverwandtschaft ohne Umlegung der Winkel} unterscheiden. Letztere nennen wir auch kurz \emph{directe Kreisverwandtschaft} und ihr insbesondere galten die Überlegungen in \Go{de-1-1-3-s8}{§ 8}. Erstere benennen wir demgegenüber als \emph{indirecte Kreisverwandtschaft} und haben ganz allgemein den Satz, dass sie als Resultat \emph{der directen Kreisverwandtschaft combiniert mit Spiegelung an irgend einem Kreise der Ebene} erscheint. Eine Spiegelung an einem Kreise der complexen Ebene subsumiert sich dabei als besonderer Fall unter die indirecte Kreisverwandtschaft.

Als unmittelbare Folgerungen merken wir uns noch diese an: \emph{Zwei Kreisbogendreiecke, welche die gleichen Winkel in umgekehrter Reihenfolge haben, sind indirect kreisverwandt. Zwei Kreisbogendreiecke, die beide einem dritten indirect kreisverwandt sind, sind unter einander direct kreisverwandt}\Fn{Symmetrische Umformungen geometrischer Figuren an Ebenen oder Kugelflächen, durchaus im obigen Sinne auf den Raum übertragen, sind in der mathematischen Physik seit lange als Operationsmittel im Gebrauch. Die Symmetrie an Ebenen spielt z. B. in \Name{Lamé}, \emph{Leçons sur la théorie analytique de la chaleur} (1861) eine principielle Rolle, und die Symmetrie an Kugelflächen wurde bereits 1845 von \Name{Will. Thomson} in der Elektrostatik benutzt (cf. Liouville's Journ. Bd. 10). Für die Functionentheorie das Symmetriegesetz mit grossem Erfolg verwertet zu haben, ist das Verdienst von Hrn. \Name{Schwarz}, dessen bezügliche Arbeiten wir sogleich nennen.}.

\NFolio{I}{90}\SecHead{\SecMark{1-1-3-s11}{§ 11. Bedeutung des Symmetriegesetzes für die Function μ(J)}}{§ 11.}{Bedeutung des Symmetriegesetzes für die Function \(\mu(J)\).}
Irgend zwei benachbarte Kreisbogendreiecke der \(\mu\)-Ebene bilden ein Doppeldreieck oder ein Kreisbogenviereck, welches conform auf die ganze \(J\)-Ebene bezogen ist, wie wir dies in \Go{de-1-1-3-s6}{§ 6} ausführlich schilderten. Wir fixieren nun zwei Punkte dieser herausgegriffenen Dreiecke, die bezüglich ihrer gemeinsamen Seite symmetrisch liegen, und fragen nach der Lage der beiden durch jene abgebildeten Punkte der \(J\)-Ebene. Nach den Erörterungen von \Go{de-1-1-3-s6}{§ 6} wird man sofort vermuten, \emph{dass diese beiden Punkte der \(J\)-Ebene conjugiert complex sind.} Thatsächlich ist dies auch sofort analytisch beweisbar, falls die gemeinsame Seite \(K\) unserer beiden ausgewählten Dreiecke ein Stück der reellen \(\mu\)-Axe ist. Die beiden symmetrischen Punkte der von uns betrachteten Dreiecke sind dann conjugiert complex und ziehen ebensolche Werte von \(J\) nach sich, da die Oktaedergleichung durchgehends reelle Coefficienten hat.

Hat \(K\) diese einfache Lage nicht, so können wir doch immer durch
\[\mu' = \frac{a\mu + b}{c\mu + d}\]
zu einer solchen kreisverwandten Ebene \(\mu'\) gehen, in der das Bild von \(K\) ein Stück \(K'\) der reellen Axe geworden ist. \(J\) ist dann auch in \(\mu'\) durch eine Gleichung mit reellen Coefficienten darstellbar, da doch den unendlich vielen reellen Werten \(\mu'\) auf \(K'\) reelle \(J\) zugehören. Bezüglich der Geraden \(K'\) symmetrische Punkte der neuen Dreiecke entsprechen also conjugiert complexen \(J\), und also gilt dasselbe von den bezüglich \(K\) symmetrischen Punkten der ursprünglichen beiden Dreiecke.

Jetzt möge man nach dieser kurzen Ergänzung die Entstehungsweise der \Go{de-fig-1-014}{Fig. 14}, \Go{de-f-I-75}{p. 75}, aus einem ihrer Dreiecke, wie wir sie im vorigen Paragraphen schilderten, in functionentheoretischem Sinne interpretieren. Mit einem einzelnen etwa schraffierten Ausgangsdreieck ist der Wertcomplex \Sp{eines} Zweiges von \(\mu(J)\) in der positiven Halbebene gegeben. Wir setzen uns vor, von hier aus durch analytische Fortsetzung die Function \(\mu(J)\) zu untersuchen. Diese Aufgabe wird durch \NFolio{I}{91}das Symmetriegesetz völlig erledigt. Wir wollen etwa die reelle \(J\)-Axe zwischen 0 und 1 überschreiten und also diejenige Seite \(K\) des Ausgangsdreiecks in's Auge fassen, welche der Strecke 0-1 der reellen \(J\)-Axe entspricht. \emph{Dann werden wir als conformes Abbild der negativen \(J\)-Halbebene dasjenige Dreieck erhalten, welches sich aus dem Ausgangsdreiecke durch Inversion an \(K\) ergiebt.} Indem wir noch betonen, dass bezüglich \(K\) symmetrische Punkte des ursprünglichen und invertierten Dreiecks conjugiert complexen \(J\) entsprechen, \emph{hat in der That das Symmetriegesetz die Fortsetzung von \(\mu(J)\) in die negative Halbebene hinein völlig bestimmt.}

In derselben Weise hätte man nun weiter zu gehen und jetzt die reelle \(J\)-Axe etwa zwischen 0 und \(-\infty\) oder zwischen 1 und \(\infty\) zu überschreiten. Offenbar würde man durch Anwendung des gleichen Schlussverfahrens schliesslich zu den sämtlichen Kreisbogendreiecken der Figur und damit zu sämtlichen Zweigen von \(\mu(J)\) gelangen. Wir werden sagen dürfen, \emph{dass die Entstehung der ganzen Teilung aus einem einzelnen Dreieck der Durchführung analytischer Fortsetzungen von einem Zweige \(\mu(J)\) aus nicht nur entspricht, dass vielmehr jener geometrische Vorgang diesen analytischen Process geradezu vertritt.} Jedes neu entspringende schraffierte Dreieck giebt einen neuen Zweig für die positive \(J\)-Halbebene, jedes neue nicht-schraffierte Dreieck einen solchen für die negative.

Wie bequem dieser geometrische Ersatz des abstracten Processes der analytischen Fortsetzung ist, erläutern wir noch an einem dabei zu Tage tretenden Umstande. Die 48 Dreiecke der \Go{de-fig-1-014}{Figur 14} reihen sich glatt an einander und bedecken in ihrer Gesamtheit die \(\mu\)-Ebene gerade \emph{einfach.} Irgend ein Einzelwert \(\mu_0\) gehört demnach einem bestimmten Dreieck an, so dass ihm \emph{ein} bestimmter Wert von \(J\) entspricht. \emph{Aus der \Sp{einfachen} Überdeckung der \(\mu\)-Ebene mit Kreisbogendreiecken folgt demgemäss, dass die zu \(\mu(J)\) inverse Function \(J(\mu)\) \Sp{eindeutig} von ihrem Argumente abhängt.} Die einfache Überdeckung selbst aber ist, vermöge des Symmetriegesetzes, Folge der Annahme des ersten Kreisbogendreiecks, und an dieser Annahme wieder ist nach dem in \Go{de-1-1-3-s8}{§ 8} gegebenen Satze nichts wesentlich, als die Grösse der dem Kreisbogendreieck angehörenden Winkel.

\NFolio{I}{92}\SecHead{\SecMark{1-1-3-s12}{§ 12. Allgemeine Erörterung der functionentheoretischen Bedeutung des Symmetriegesetzes}}{§ 12.}{Allgemeine Erörterung der functionentheoretischen Bedeutung des Symmetriegesetzes\Fn{Hier vgl. man nun \Name{Schwarz}' Originalarbeit, \emph{Über einige Abbildungsaufgaben}, Cr. J. Bd. 70 p. 105 (1869).}.}
Die Folgerungen des vorigen Paragraphen werden für uns erst dann von allgemeiner Bedeutung, wenn wir die Principien desselben von den besonderen dort vorliegenden Voraussetzungen frei gemacht haben. Das geschieht durch folgende Erörterung. Sei für die positive \(J\)-Halbebene eindeutig eine analytische Function \(f(J)\) definiert, welche diese Halbebene auf einen Bereich \(B\) der \(f\)-Ebene derart conform abbildet, dass eine Strecke der reellen \(J\)-Axe etwa die zwischen \(J_0\) und \(J_1\) sich auf ein \emph{kreisförmiges Stück \(K\) in der Begrenzung von \(B\)} überträgt. Längs dieses Stückes spiegeln wir \(B\) nach dem Symmetriegesetz und mögen dergestalt den benachbarten Bereich \(\overline{B}\) erhalten. Es wird alsdann ganz allgemein behauptet, \emph{dass \(f(J)\) bei Überschreitung der \(J\)-Axe zwischen \(J_0\) und \(J_1\) eine analytische Fortsetzung in die negative \(J\)-Halbebene zulässt, welch' letztere eben durch die erreichte Fortsetzung auf \(\overline{B}\) abgebildet wird; insbesondere werden bezüglich \(K\) symmetrische Punkte von \(B\) und \(\overline{B}\) conjugiert imaginäre \(J\) abbilden.}

In der That gehe man, wie wir es oben schon im speciellen Falle thaten, durch Ausübung einer Substitution
\[f' = \frac{af + b}{cf + d} \tag{1}\]
zu einer solchen kreisverwandten Figur, dass sich \(K\) auf ein Stück \(K'\) der reellen \(f'\)-Axe überträgt. Aus \(B\) und \(\overline{B}\) entstehen \(B'\) und \(\overline{B'}\), die im elementaren Sinne bezüglich \(K'\) symmetrisch sind. Es genügt, unseren Satz für \(f'\) unter Zugrundelegung der neuen Figur zu zeigen, da er sich dann bei der bekannten Eigenart der Kreisverwandtschaft ohne weiteres auf die frühere Sachlage überträgt. Wir gehen hierbei einen indirecten Weg. Function \(f'\) ist mit \(f\) für die positive \(J\)-Halbebene definiert. Pflanzen wir jetzt in unabhängiger Weise in den Punkten der negativen Halbebene derart Functionswerte \(\overline{f'}\) auf, dass in conjugiert complexen Punkten \(J\) die Werte \(f'\) und \(\overline{f'}\) selbst conjugiert complex sind und beweisen nun umgekehrt, dass \(\overline{f'}\) gerade die analytische Fortsetzung von \(f'\) vorstellt!

Nach den Principien der Functionentheorie stellt der Wertcomplex \(\overline{f'}\) für den Bereich der negativen \(J\)-Halbebene eine analytische Function von \(J\) dar, so gut wie \(f'\) für die positive. Da aber \(f'\) für alle reellen Punkte \(J\) zwischen \(J_0\) und \(J_1\) reell ist, so gehen erstens die Wertcomplexe \(f'\) und \(\overline{f'}\) über diese Strecke der reellen \(J\)-Axe stetig in einander über, \NFolio{I}{93}fürs zweite beachte man, dass für die Umgebung eines reellen Punktes \(J\) zwischen \(J_0\) und \(J_1\) bei der angezeigten Sachlage \(f'\) eine Taylor'sche Entwicklung mit \emph{reellen} Coefficienten zulässt. Im Convergenzbezirk dieser Reihe, der in beide Halbebenen gleichförmig hineingreift, entsprechen demgemäss conjugiert complexen \(J\) eben solche Werte der dargestellten Function. Es stellt sich demnach bei Überschreitung der reellen Axe zwischen \(J_0\) und \(J_1\) thatsächlich \(\overline{f'}\) als analytische Fortsetzung von \(f\)\Sic{k010} ein, wie zu beweisen war.

\SecHead{\SecMark{1-1-3-s13}{§ 13. Begriffsbestimmung und Fundamentaleigenschaften der Dreiecks- oder s-Functionen}}{§ 13.}{Begriffsbestimmung und Fundamentaleigenschaften der Dreiecks- oder \(s\)-Functionen.}
Wir haben gegenwärtig den wichtigsten Wendepunkt des Kapitels erreicht; die Function \(\mu(J)\) und die Teilung der \(\mu\)-Ebene haben wir ausgebeutet und an ihr eine Reihe wichtiger Begriffe und Massnahmen eingeübt; \emph{die nämlichen Processe sollen jetzt unter allgemeineren Prämissen zur Anwendung gelangen. An Stelle des Kreisbogendreiecks mit den Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) soll nämlich allgemein das Kreisbogendreieck mit den Winkeln \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) treten, und wir wollen dann versuchen von ihm aus alle die Folgerungen zu ziehen, die wir soeben vom besonderen Oktaederdreieck aus haben ziehen können.}

Mögen die drei Winkel in der Reihe \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) so auf einander folgen wie die Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) in einem schraffierten Dreieck der \Go{de-fig-1-014}{Figur 14}, \emph{so existiert jedenfalls in der positiven \(J\)-Halbebene eine einzige, eindeutig definierte Function von \(J\), welche diese Halbebene derart conform auf das Dreieck abbildet, dass in den Scheitelpunkten der Winkel \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) bez. die Werte \(J = 1\), \(0\), \(\infty\) stattfinden.} Wir nennen diese Function ihrer Definition wegen eine Dreiecksfunction und bezeichnen sie nach dem Vorgange von Hrn. \Name{Schwarz}\Fn{\(s\) soll hier die Abkürzung von „sphaera“ sein und darauf hindeuten, dass man die einfachste Vorstellung von dem Verlaufe unserer Function erhält, indem man sich die in Betracht kommenden Kreisbogendreiecke durch stereographische Projection auf die Kugel übertragen denkt.} durch
\[s(\alpha, \beta, \gamma; J).\]
Für ihre Existenz und eindeutige Bestimmtheit könnten wir uns auf den bekannten Grundsatz der Riemann'schen Functionentheorie von der Möglichkeit der conformen Beziehung zweier einfach zusammenhängenden Bereiche auf einander berufen. Aber sogleich in einem der folgenden Paragraphen werden wir den Existenzbeweis noch in einer directen Weise führen.

\NFolio{I}{94}Vorab stellen wir die Fundamentaleigenschaften der \(s\)-Function zusammen, wie sie sich vermittelst des Symmetriegesetzes nun ohne weiteres ergeben. Alles werden wir im wesentlichen erledigt haben, wenn wir die geometrische Aufgabe durchführen, das gegebene Dreieck vermittelst des Symmetriegesetzes zu vervielfältigen und die schliesslich bei diesem Process zu Tage tretende Figur zu überblicken. Nehmen wir an, dass dies bereits geschehen sei. Zwecks grösserer Anschaulichkeit wollen wir dabei wieder das erste Dreieck und alle diejenigen, die aus ihm durch eine gerade Zahl von Inversionen hervorgehen, schraffieren, die anderen unschraffiert lassen. Wir haben dann den Satz: \emph{Jedes schraffierte Dreieck der erzeugten Figur giebt uns den Wertcomplex eines durch analytische Fortsetzung von \(s\) erreichbaren Zweiges unserer Function für die positive Halbebene \(J\), jedes freie Dreieck leistet ein gleiches für die negative Halbebene \(J\). Soviel Dreiecke der einzelnen Art die entspringende Figur zusammensetzen, so viel Zweige hat unsere analytische Function \(s(\alpha, \beta, \gamma; J)\).} Da aber alle Dreiecke der einzelnen Art unter sich direct kreisverwandt sind, \emph{so ist jeder Zweig von \(s(\alpha, \beta, \gamma; J)\) eine lineare Function jedes anderen.} Trifft es sich, dass die Dreiecke der Figur \emph{nicht mit einander collidieren}, sondern sich glatt an einander reihen, wie die der \Go{de-fig-1-014}{Figur 14}, \emph{so wird die inverse Function \(J(s)\) eindeutig von ihrem Argumente abhängen}\Fn{Alles dies sind Folgerungen, welche im Anschlusse an Riemann zuerst Hr. \Name{Schwarz} vermöge des Symmetriegesetzes entwickelt hat; cf. dessen schon gen. Arbeit, \emph{Über diejenigen Fälle, in welchen die Gauss'sche hypergeometrische Reihe eine algebraische Function ihres \(4^{\text{ten}}\) Argumentes ist}, Crelle's Journ. Bd. 75 (1872). Die sämtlichen Entwicklungen der noch folgenden Paragraphen des gegenwärtigen Kapitels gehen auf diese Arbeit zurück.}.

\SecHead{\SecMark{1-1-3-s14}{§ 14. Reihenentwicklungen für einen Zweig der s-Function}}{§ 14.}{Reihenentwicklungen für einen Zweig der \(s\)-Function.}
Zur Vorbereitung für einige demnächst auszuführende Rechnungen untersuchen wir die Gestalt von Reihenentwicklungen, welche die \(s\)-Function nach Potenzen von \(J\) zulässt. Doch genügt es zumeist, wenn wir nur die Gestalt der Anfangsglieder solcher Entwicklungen aufstellen. Dabei können wir nicht umgehen, in ausgiebigerer Weise von den Principien der Theorie der conformen Abbildung Gebrauch zu machen.

Sei \(J_0\) ein beliebiger Punkt der \(J\)-Ebene, vorerst nur abgesehen von den dreien \(J = 0\), 1, \(\infty\), sei weiter \(s\) irgend ein specieller Zweig unserer Function, der für \(J_0\) den Wert \(s_0\) annimmt. Es wird alsdann durch \(s\) die Umgebung von \(J_0\) conform auf diejenige von \(s_0\) abgebildet, und es lässt demgemäss \((s - s_0)\) eine Entwicklung \emph{nach positiven ganzen Potenzen von \((J - J_0)\) zu:}
\NFolio{I}{95}\[s - s_0 = c_1(J - J_0) + c_2(J - J_0)^2 + \cdots, \tag{1}\]
\emph{in welcher der Coefficient \(c_1\) des ersten Gliedes eine endliche, von Null verschiedene Zahl ist.}

Anders wird der Charakter der Entwicklungen für die Umgebung eines der Punkte \(J = 1\), 0, \(\infty\), welche in der That singuläre Punkte für die durch den Zweig \(s\) vermittelte Abbildung der \(J\)-Ebene sind. Wir müssen hier auf die drei Winkel \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) unserer Kreisbogendreiecke zurückgehen und bemerken vorab, dass zufolge ihrer Einführung die drei Zahlen \(\alpha\), \(\beta\), \(\gamma\) als reell und positiv und zwar \(< 2\) anzusehen sind\Fn{Letzteres wäre an sich keineswegs notwendig; es ist aber im Texte nicht nötig, dass wir eine allgemeinere Voraussetzung machen.}. \emph{Dabei schliessen wir aber die untere Grenze \(0\) für diese Zahlen keineswegs aus.}

Wir wollen nun zuvörderst die positive \(J\)-Halbebene und also unter den beiden zum Zweige \(s\) gehörigen Dreiecken das schraffierte in Augenschein nehmen. Sei dann \(J_0\) einer der drei singulären Punkte, \(\nu\) die ihm zugehörige Zahl aus der Reihe \(\alpha\), \(\beta\), \(\gamma\), die zunächst \(> 0\) sei, und \(s_0\) die bezügliche Ecke des gedachten Dreiecks. Wir beschreiben um \(J_0\) mit sehr kleinem Radius einen Kreis, der einen kleinen halbkreisförmigen Bereich in der positiven Halbebene um \(J_0\) ausschneidet. Im conformen Abbild erscheint dieser Halbkreis annähernd zu einem kleinen Kreisausschnitt mit dem Centriwinkel \(\nu\pi\) und dem Scheitelpunkt \(s_0\) deformiert\Fn{Man erinnere sich hier an die in \Go{de-1-1-3-s6}{§ 6} beschriebene mechanische Überführung des Kreisbogendreiecks in die Halbebene.}. Aber genau wird eine derartige Abbildung des Halbkreises auf den Kreisausschnitt durch die Function \(s_0 + c(J - J_0)\)\Sic{k011} geleistet, wenn wir die Constante \(c\) dabei in richtiger Weise bestimmen. \emph{Für die Umgebung von \(J_0\) erschliessen wir solchergestalt als angenäherte Darstellung von \(s\):}
\[s - s_0 = c(J - J_0)^{\nu}. \tag{2}\]

Diese Überlegung gilt aber nur, wenn \(\nu > 0\) ist, und den Fall \(\nu = 0\) haben wir jetzt noch besonders zu betrachten. Nun wird jener kleine Halbkreis um \(J_0\) annähernd auf ein kleines gleichschenkliges Kreisbogendreieck abgebildet, dessen Basiswinkel rechte sind, während der Winkel an der Spitze bei \(s_0\) verschwindet. Gehen wir durch Ausübung der Substitution \(s' = \frac{1}{s - s_0}\) zur kreisverwandten \(s'\)-Ebene, so erscheint jenes sehr kleine gleichschenklige Dreieck jetzt in Gestalt eines sich ins Unendliche ziehenden Bandes, das von zwei geraden Parallelen und einer dritten zu jenen senkrecht stehenden Geraden begrenzt wird. Aber genau wird eine solche Abbildung des um \(J_0\) abgegrenzten halbkreisförmigen Bereichs durch die Function
\NFolio{I}{96}\[a \log b(J - J_0) = a \log (J - J_0) + c\]
geleistet, wenn wir darin die Constanten \(a\), \(b\) oder auch \(a\), \(c\) in richtiger Weise bestimmen. \emph{Für \(\nu = 0\) finden wir sonach für die nächste Umgebung von \(J_0\) als angenäherte Darstellung unseres Zweiges \(s\):}
\[s - s_0 = \frac{1}{a \log b(J - J_0)}. \tag{3}\]

\SecHead{\SecMark{1-1-3-s15}{§ 15. Differentialgleichung dritter Ordnung für die s-Function}}{§ 15.}{Differentialgleichung dritter Ordnung für die \(s\)-Function.}
Mit Hilfe der entwickelten Sätze sind wir leicht im Stande, eine Differentialgleichung dritter Ordnung anzugeben, der die \(s\)-Function als Integral zugehört. In „Ikos.“ p. 74 ist der Nachweis geführt, dass der Differentialausdruck dritter Ordnung:
\[[s]_J = \frac{\frac{d^3 s}{dJ^3}}{\frac{ds}{dJ}} - \frac{3}{2}\left(\frac{\frac{d^2 s}{dJ^2}}{\frac{ds}{dJ}}\right)^2 \tag{1}\]
(derselbe, zu dem wir in \Go{de-1-1-2-s16}{§ 16} des vorigen Kapitels gekommen waren) unverändert bleibt, wenn man \(s\) durch eine beliebige linear-gebrochene Function seiner selbst ersetzt. Nun sind, zufolge unserer geometrischen Construction, alle Zweige, in welche man einen ersten Zweig unserer Function \(s(\alpha, \beta, \gamma; J)\) fortsetzen kann, solche lineare Functionen dieses ersten. Der Ausdruck \([s]_J\) hat demnach für alle Zweige von \(s\) den nämlichen Wert und ist somit \emph{eine eindeutige Function von \(J\)}, die wir jetzt berechnen wollen.

Zu dem Ende wollen wir die Unstetigkeitsstellen von \([s]_J\) in der \(J\)-Ebene feststellen und dürfen dabei nach dem gerade Gesagten unter \(s\) irgend einen Zweig unserer Function verstehen. Ist \(J_0\) irgend ein Punkt der \(J\)-Ebene, abgesehen nur von den drei singulären, so bringen wir zur Berechnung unseres Differentialausdrucks dritter Ordnung die Entwicklung (1) \Go{de-1-1-3-s14}{§ 14} in Anwendung. Es zeigt sich, dass keine der ersten drei Ableitungen von \(s\) nach \(J\) bei \(J_0\) unstetig wird, dass überdies die erste Ableitung den von Null verschiedenen Wert \(c_1\) annimmt. \emph{Die eindeutige Function \([s]_J\) von \(J\) hat somit bei \(J_0\) einen endlichen Wert.} Unstetigkeitspunkte derselben können also nur in den singulären Stellen \(J = 1\), 0, \(\infty\) vorkommen.

Bringt man für \(J = 1\), 0, \(\infty\) nach (2) \Go{de-1-1-3-s14}{§ 14} die Näherungsdarstellungen in Anrechnung:
\[s - s_1 = c_1(J - 1)^{\alpha}, \quad s - s_0 = c_2 J^{\beta}, \quad s - s_\infty = c_3 \left(\frac{1}{J}\right)^{\gamma},\]
\(\alpha\), \(\beta\), \(\gamma\) vorab \(> 0\) vorausgesetzt, so berechnen sich sofort für unsere \NFolio{I}{97}eindeutige Function \([s]_J\) \emph{in den Umgebungen von \(J = 1\), \(0\), \(\infty\) bez. die Anfangsterme:}
\[\frac{1 - \alpha^2}{2(J - 1)^2}, \quad \frac{1 - \beta^2}{2J^2}, \quad \frac{1 - \gamma^2}{2J^2}. \tag{2}\]

\emph{Diese Ausdrücke bleiben auch dann noch in Kraft, wenn eine oder mehrere der Zahlen \(\alpha\), \(\beta\), \(\gamma\) mit Null identisch werden.} Alsdann nämlich haben wir von der Darstellung (3) \Go{de-1-1-3-s14}{§ 14} für \(s\) auszugehen, können aber auch, da \([s]_J\) unverändert bleibt, wenn wir \(s\) durch eine lineare Function seiner selbst ersetzen, für die Berechnung von \([s]_J\) \(s\) direct mit \(\log (J - J_0)\) identificieren. Da erhält man für ein endliches \(J_0\) angenähert \([s]_J = \frac{1}{2(J - J_0)^2}\), was sich in der That für \(J_0 = 1\) oder 0 vermöge der Specialwerte \(\alpha = 0\) bez. \(\beta = 0\) unter (2) subsumiert. Für \(J_0 = \infty\) und also \((J - J_0) = \frac{1}{J}\) kommt aber \([s]_J = \frac{1}{2J^2}\), was wirklich vermöge \(\gamma = 0\) aus der dritten Annäherung (2) entspringt.

Bei den Eigenschaften, die wir nunmehr für unsere Function \([s]_J\) kennen gelernt haben, schliessen wir, dass sie \emph{eine rationale Function \(4^{\text{ten}}\) Grades von \(J\) ist mit den beiden Unstetigkeitspunkten \(J = 0\) und \(J = 1\).} Unter Berücksichtigung von (2) setzen wir demnach an:
\[[s]_J = \frac{1 - \alpha^2}{2(J - 1)^2} + \frac{A}{J - 1} + \frac{1 - \beta^2}{2J^2} + \frac{B}{J} + C\]
mit noch unbestimmten Constanten \(A\), \(B\), \(C\). Zur Bestimmung derselben entwickeln wir diesen Ausdruck von \([s]_J\) bei \(J = \infty\) in eine Reihe nach absteigenden Potenzen von \(J\):
\[[s]_J = C + \frac{A + B}{J} + \frac{2 - \alpha^2 - \beta^2 + 2A}{2} \cdot \frac{1}{J^2} + \cdots\]
und haben somit, um der dritten Formel (2) gerecht zu werden, für \(A\), \(B\), \(C\) die Gleichungen
\[\begin{gathered} C = 0, \quad A + B = 0, \\ 2 - \alpha^2 - \beta^2 + 2A = 1 - \gamma^2, \end{gathered}\]
die zu ihrer Bestimmung hinreichen. \emph{Wir finden dergestalt, dass die \(s\)-Function \(s(\alpha, \beta, \gamma; J)\) Integral der Differentialgleichung}\Fn{Die hier gegebene Ableitung derselben ist genau derjenigen der Gleichung (34) in „Ikos.“ p. 78 nachgebildet, welche letztere übrigens als Specialfall in der Gleichung (3) des Textes enthalten ist.} \emph{dritter Ordnung ist:}
\[[s]_J = \frac{1 - \alpha^2}{2(J - 1)^2} + \frac{1 - \beta^2}{2J^2} + \frac{\alpha^2 + \beta^2 - \gamma^2 - 1}{2J(J - 1)}. \tag{3}\]

Ist \(s\) irgend ein Partikularintegral dieser Differentialgleichung, so ist jedes andere Integral \(s'\) derselben in der Form darstellbar
\NFolio{I}{98}\[s' = \frac{as + b}{cs + d}; \tag{4}\]
denn die Quotienten der Integrationsconstanten \(a\), \(b \cdots\) geben hier gerade den richtigen Grad der Allgemeinheit. Aber für uns bedeutet (4) eine Kreisverwandtschaft, und nun beachten wir, dass alle Eigenschaften der \(s\)-Function, von denen wir bei Definition dieser Function ausgingen, gegenüber der Kreisverwandtschaft Invarianz besitzen. Es folgt: \emph{Jedes Integral der Differentialgleichung \((3)\) hat den Charakter der \(s\)-Function.} Speciell hat jeder Zweig der \(s\)-Function, der sich aus dem ursprünglich angenommenen durch analytische Fortsetzung ergiebt, wieder denselben Charakter wie dieser.

Mit der Aufstellung der Differentialgleichung (3) ist nun auch der Beweis der Existenz der \(s\)-Function, wegen dessen wir uns oben auf allgemeine Riemann'sche Principien beriefen, auf Grund bekannter Sätze der Theorie der Differentialgleichungen geliefert\Fn{Noch bemerken wir, dass sich \(s\) als Quotient zweier nicht durch eine lineare Relation verbundenen Lösungen der Differentialgleichung zweiter Ordnung \[\frac{d^2 y}{dJ^2} + \frac{1 - \beta + (\alpha + \beta - 2)J}{J(1 - J)} \cdot \frac{dy}{dJ} + \frac{\gamma^2 - (1 - \alpha - \beta)^2}{4J(1 - J)} \cdot y = 0\] darstellt. Man wolle zum Beweise dieser Behauptung das dritte Kapitel in Abschnitt I von „Ikos.“ zu Rate ziehen und dortselbst insbesondere auch noch die Beziehungen unserer obigen Entwicklungen zu Riemann's \(P\)-Function vergleichen. Man sehe auch die unter \Go{de-f-I-94}{p. 94} genannte Arbeit von \Name{Schwarz}.}. Umgekehrt hätte man bei dieser Sachlage die Differentialgleichung selbst zum Ausgangspunkte machen können, um von ihr aus Definition und Eigenschaften der \(s\)-Function zu gewinnen. Thatsächlich ist dies der Gang, den Hr. \Name{Schwarz} in seiner unter \Go{de-1-1-3-s13}{§ 13} genannten Arbeit eingeschlagen hat.

\SecHead{\SecMark{1-1-3-s16}{§ 16. Zusammenstellung früher bereits vorgekommener Dreiecksfunctionen}}{§ 16.}{Zusammenstellung früher bereits vorgekommener Dreiecksfunctionen.}
Beispiele von Dreiecksfunctionen treten bereits im früheren mehrfach auf. Recapitulieren wir zunächst aus den Vorlesungen über das Ikosaeder, \emph{so sind sämtliche Irrationalitäten der regulären Körper Dreiecksfunctionen;} denn sie leisten alle die conforme Abbildung einer Halbebene auf Kreisbogendreiecke mit bestimmten Winkeln. (Es ist allerdings, wenn wir an den Entwicklungen von „Ikos.“ festhalten, die Lage dieser Dreiecke auf der Kugel keine ganz willkürliche, so dass wir mit partikulären \(s\)-Functionen zu thun haben.) So werden wir die \emph{Irrationalität des Dieders} durch
\NFolio{I}{99}\[s\left(\frac{1}{2}, \frac{1}{2}, \frac{1}{n}; J\right)\]
bezeichnen können und haben bereits im vorigen Kapitel die beiden besonderen Fälle
\[\lambda(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{2}; J\right), \quad \mu(\lambda) = s\left(\frac{1}{2}, \frac{1}{2}, \frac{1}{2}; \lambda\right)\]
zu betrachten gehabt. Die \emph{Tetraeder-Irrationalität} nennen wir weiterhin\Fn{Cf. unten \Go{de-1-1-3-s18}{§ 18}.} \(\xi(J)\). Als partikulärer \(s\)-Function kommen ihr die Werte \(\alpha = \frac{1}{2}\), \(\beta = \frac{1}{3}\), \(\gamma = \frac{1}{3}\) zu, so dass wir schreiben können:
\[\xi(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{3}; J\right).\]
Die \emph{Oktaeder-Irrationalität} trat in den beiden vorigen Kapiteln wiederholt als \(\mu(J)\) auf, so dass es genügen wird, nochmals an die Gleichung
\[\mu(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{4}; J\right)\]
zu erinnern, deren wir schon am Schlusse des letzten Kapitels gedachten. Endlich wollen wir hinfort die \emph{Ikosaeder-Irrationalität} durch \(\zeta(J)\) bezeichnen; diese ist dann als partikuläre \(s\)-Function definiert durch
\[\zeta(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{5}; J\right).\]

Das wichtigste Resultat aber, das sich hier einstellt, ist dieses, \emph{dass auch \(\omega(J)\) eine Dreiecksfunction ist;} denn in der That erwähnten wir schon vorgreifend am Schlusse des vorigen Kapitels, dass die Differentialgleichung für \(\omega(J)\) (Formel (4) \Go{de-f-I-63}{p. 63}) ein besonderer Fall der Differentialgleichung der \(s\)-Function sei, und wir gewinnen jene wirklich, indem wir in diese letztere die besonderen Werte
\[\alpha = \frac{1}{2}, \quad \beta = \frac{1}{3}, \quad \gamma = 0\]
eintragen. So haben wir \(\omega(J)\) als partikuläre \(s\)-Function zu definieren durch
\[\omega(J) = s\left(\frac{1}{2}, \frac{1}{3}, 0; J\right)\]
und gewinnen nun den Fundamentalsatz: \emph{Ein Zweig der Function \(\omega(J)\) z. B. der Ausgangszweig bildet die einzelne \(J\)-Halbebene auf ein Kreisbogendreieck mit den Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(0\) ab}\Fn{Cf. unten \Go{de-1-1-3-s21}{§ 21}.}. Alle Sätze des vorigen Kapitels, die wir über \(\omega(J)\) entwickelten, subsumieren sich nun unter die Eigenschaften, die wir allgemein für die \(s\)-Functionen erkannten. So \NFolio{I}{100}z. B. war jeder Zweig von \(\omega(J)\) eine lineare Function eines beliebigen z. B. des Ausgangszweiges; so fanden\Fn{Man sehe die Formeln (3) und (5) pg. 61.} wir weiter als Näherungsdarstellungen für den Ausgangszweig in der positiven \(J\)-Halbebene bei \(J = 0\), 1, \(\infty\) bez.
\[\omega - \varrho = c_0 J^{\frac{1}{3}}, \quad \omega - i = c_1(J - 1)^{\frac{1}{2}}, \quad \omega = \frac{i}{2\pi} \log (1728 \cdot J), \tag{1}\]
die sich ersichtlich unter die Formeln des \Go{de-1-1-3-s14}{§ 14} subsumieren. Als Argumente für die Ecken des Ausgangsdreiecks erscheinen dabei die wohlbestimmten Werte \(\varrho\), \(i\) und \(\infty\).

Endlich haben wir noch einer \(s\)-Function zu gedenken, welche den bisherigen Entwicklungen keineswegs fremd ist; es ist die Function \(\omega(\lambda)\). Wird gleich die Thatsache, dass \(\omega(\lambda)\) eine \(s\)-Function ist, später in directer Weise zu Tage treten, so wollen wir doch den Nachweis schon hier liefern, um insbesondere die Werte von \(\alpha\), \(\beta\), \(\gamma\) festzustellen, welche dieser \(s\)-Function eigentümlich sind. Sicher ist \(\omega(\lambda)\) durch Vermittlung von \(J\) eine analytische Function, und es ist auch sogleich zu sehen, \emph{dass alle Zweige dieser Function \(\omega(\lambda)\) linear in einem einzelnen darstellbar sein werden.} Beschreibt nämlich \(\lambda\) einen geschlossenen Weg in seiner Ebene, so wird am Schlusse desselben \(J(\lambda)\) wieder seinen ersten Wert annehmen, und demnach muss \(\omega\) entweder gleichfalls wieder seinen Anfangswert angenommen haben oder doch in eine lineare Function dieses Anfangswertes übergegangen sein. Bei dieser Sachlage wird \([\omega]_\lambda\) eine eindeutige Function von \(\lambda\) sein, die wir berechnen wollen. Wir wiederholen dabei durchaus die Überlegung des \Go{de-1-1-3-s15}{§ 15}, operieren mit einem Zweige \(\omega\) von \(\omega(\lambda)\) und legen übrigens die in \Go{de-fig-1-012}{Fig. 12}, \Go{de-f-I-70}{p. 70}, gegebene Teilung der \(\lambda\)-Ebene der Betrachtung zu Grunde.

Sei \(\lambda_0\) zunächst ein beliebiger Punkt, der nicht gerade in einen Eckpunkt von Dreiecken der \Go{de-fig-1-012}{Fig. 12} fällt, so sei dortselbst \(J = J_0\) und \(\omega = \omega_0\). Die Umgebung von \(\lambda\)\Sic{k012} überträgt sich conform auf die von \(J_0\) und diese wieder in gleicher Art auf die von \(\omega_0\), \emph{so dass \([\omega]_\lambda\) in \(\lambda_0\) nicht unstetig werden kann.} Sei zweitens \(\lambda_0\) einer der beiden Werte, für welche \(J\) verschwindet, so ist das für \(\omega(J)\) ein singulärer Wert von \(J\). Inzwischen haben wir dann, unter \(\omega_0\) den zugehörigen Wert von \(\omega\) verstanden, neben einander annähernd
\[\lambda - \lambda_0 = c_0 J^{\frac{1}{3}}, \quad \omega - \omega_0 = c_1 J^{\frac{1}{3}},\]
so dass \(\omega - \omega_0 = c(\lambda - \lambda_0)\) wird und \([\omega]_\lambda\) für \(\lambda_0\) nicht unstetig werden kann. Genau das nämliche Resultat erhalten wir für jeden der drei Werte \(\lambda\), für welche \(J = 1\) wird, und es bleiben sonach nur \NFolio{I}{101}noch allein die drei Punkte \(\lambda = 0\), 1, \(\infty\) zu untersuchen, in denen \(J = \infty\) wird. Sei einer von ihnen \(\lambda_0\), und \(\omega_0\) zugehöriger Wert des Zweiges \(\omega\), so haben wir nunmehr zu gleicher Zeit:
\[\lambda - \lambda_0 = c : J^{\frac{1}{2}}, \quad \omega - \omega_0 = \frac{1}{a \log bJ}.\]
Eliminieren wir \(J\), so kommt mit gewissen zwei neuen Constanten \(A\), \(B\):
\[\omega - \omega_0 = \frac{1}{A \log B(\lambda - \lambda_0)}\FnM.\]\FnT{Hiermit erklärt sich die frühere (p. 56) Bemerkung, dass bei Darstellung der Perioden \(\omega_1\), \(\omega_2\) als Functionen von \(\lambda\) für die Umgebung \emph{jedes} der singulären Punkte \(\lambda = 0\), 1, \(\infty\) Logarithmen auftreten.}

Unter Berücksichtigung dieser Angaben ist nach Analogie von \Go{de-1-1-3-s15}{§ 15} sofort das Resultat zu überblicken. \emph{Als Differentialgleichung findet sich:}
\[[\omega]_\lambda = \frac{1}{2(J - 1)^2} + \frac{1}{2J^2} - \frac{1}{2J(J - 1)},\text{\Sic{k013}}\]
\emph{und man hat also:}
\[\omega(\lambda) = s(0, 0, 0; \lambda).\]
Hieraus schliessen wir sofort: \emph{Irgend ein Zweig der Function \(\omega(\lambda)\) leistet die Abbildung einer \(\lambda\)-Halbebene auf ein Kreisbogendreieck mit durchgehends verschwindenden Winkeln.}

Überblicken wir noch einmal die im Laufe des Paragraphen namhaft gemachten Dreiecksfunctionen, so muss uns die Thatsache auffallen, \emph{dass alle hier zur Geltung kommenden Werte von \(\alpha\), \(\beta\), \(\gamma\) rationale Brüche mit dem Zähler \(1\) sind.} Alle genannten Dreiecksfunctionen sind sonach in der allgemeinen Form
\[s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right)\]
enthalten, wo die \(\nu_i\) \emph{ganze} Zahlen oder auch \(\infty\) bedeuten sollen. Die bei den betrachteten Functionen eintretenden Zahlwerte der \(\nu\) fassen wir in der Tabelle zusammen
\[\begin{array}{l|c|c|c} & \nu_1 & \nu_2 & \nu_3 \\ \hline\hline \mu(\lambda) & 2 & 2 & 2 \\ \lambda(J) & 2 & 3 & 2 \\ \xi(J) & 2 & 3 & 3 \\ \mu(J) & 2 & 3 & 4 \\ \zeta(J) & 2 & 3 & 5 \\ \omega(J) & 2 & 3 & \infty \\ \omega(\lambda) & \infty & \infty & \infty \end{array}\]

\NFolio{I}{102}\SecHead{\SecMark{1-1-3-s17}{§ 17. Arteinteilung der Dreiecksfunctionen}}{§ 17.}{Arteinteilung der Dreiecksfunctionen.}
In einem letzten Teile des vorliegenden Kapitels bringen wir jetzt unsere Untersuchung der Dreiecksfunctionen dadurch zum vorläufigen Abschluss, dass wir das Symmetriegesetz thatsächlich ausbeuten, um uns aus einem ersten vorgegebenen Dreiecke mit den Winkeln \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) durch Vervielfältigung diejenige Figur herzustellen, die alle wesentlichen Eigenschaften von \(s(\alpha, \beta, \gamma; J)\) zur Anschauung bringt. Hier soll nun freilich nicht jedes mögliche Zahlsystem für \(\alpha\), \(\beta\), \(\gamma\) zugelassen werden; wir sondern vielmehr nur diejenigen \(s\)-Functionen zur näheren Untersuchung aus, \emph{deren inverse Functionen \(J(s)\) eindeutig sind.} Da ist es eine erste Bedingung, die wir fordern müssen, dass sich die Dreiecke bei ihrer Vervielfältigung glatt um ihre Ecken herum anordnen. Sie sollen also die Umgebungen solcher Ecken einfach und ohne mit einander zu collidieren bedecken, wie wir dies von der Oktaederteilung her gewohnt sind. Wir wollen sogleich diese Forderung in eine Bedingung für die Zahlen \(\alpha\), \(\beta\), \(\gamma\) umsetzen, welch' letztere wir vorerst von Null verschieden voraussetzen.

Betrachten wir zunächst die Umgebung des Scheitelpunktes etwa vom Winkel \(\alpha\pi\). Wir dürfen in einfachster Weise dessen Schenkel als gerade voraussetzen; denn es ist sofort ersichtlich, dass diejenigen Eigenschaften der Dreiecke, um welche es sich hier handelt, sich auf kreisverwandte Figuren invariant übertragen. Sollen wir nun vom so gedachten Ausgangsdreieck aus, wenn wir es um den Scheitelpunkt des Winkels \(\alpha\pi\) herum vervielfältigen, thatsächlich nach \emph{einmaligem} Umkreis zu diesem nämlichen Dreieck zurückgeführt werden, so ist offenbar die einzige Bedingung dafür diese, \emph{dass die Zahl \(\alpha\) ein rationaler Bruch mit dem Zähler \(1\) ist:}
\[\alpha = \frac{1}{\nu_1}.\]
In der That wird für einen solchen Wert von \(\alpha\) der Scheitelpunkt des Winkel\Sic{k014} \(\alpha\pi\) im Mittelpunkt eines Kranzes von \(2\nu_1\) abwechselnd symmetrischen und congruenten Kreisbogendreiecken liegen, welche die Umgebung dieses Mittelpunktes vollständig und einfach bedecken. Völlig analogen Charakter trägt, wie schon angedeutet, die entspringende Figur bei allgemeinerer Lage des Kreisbogendreiecks, nur dass dann an Stelle der elementaren Symmetrie und Congruenz der \(2\nu_1\) Dreiecke, allgemein zu reden, indirecte und directe Kreisverwandtschaft tritt\Fn{Zur Veranschaulichung der geschilderten Verhältnisse dienen die oben benutzten wie die sogleich mitzuteilenden Figuren.}.

Indem wir die Gültigkeit dieser Überlegung sofort auch auf \(\beta\) \NFolio{I}{103}und \(\gamma\) ausdehnen, entspringt der Satz: \emph{Eine \(s\)-Function, deren inverse Function \(J(s)\) eindeutig ist, hat notwendig die Form des vorigen Paragraphen:}
\[s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right). \tag{1}\]
Dass aber auch jede \(s\)-Function dieser Gestalt eine eindeutige inverse Function \(J(s)\) hat, werden wir im Laufe der nächsten Paragraphen erkennen. Derselbe Satz gilt auch noch, wie wir erst weiter unten zeigen, wenn man unendlich grosse Werte der \(\nu\) zulässt. Von hier aus wird dann die am Schlusse des vorigen Paragraphen besprochene Erscheinung ihre richtige Würdigung erfahren.

Indem nun unsere weitere Betrachtung auf die \(s\)-Functionen (1) d. i. auf die partikulären Lösungen von (5) \Go{de-f-I-63}{p. 63} eingeschränkt bleibt, begründen wir eine Einteilung derselben in \emph{drei Arten} auf folgende Weise. \emph{Zur ersten Art rechnen wir die \(s\)-Functionen \((1)\), für welche}
\[\frac{1}{\nu_1} + \frac{1}{\nu_2} + \frac{1}{\nu_3} > 1\]
\emph{ist; für die zweite Art soll diese Summe gleich \(1\), für die dritte kleiner als \(1\) sein.} Es ist zweckmässig, das erste Dreieck sich jederzeit so gelagert zu denken, dass es zwei gerade Seiten hat. Wir können alsdann an diesem Dreieck unsere Arteinteilung sehr leicht charakterisieren. Im ersten Falle wird die dritte Seite des Dreiecks ihre \emph{concave} Krümmung dem Innern des Dreiecks zuwenden, im dritten Fall dagegen ihre \emph{convexe}, während ein zur zweiten Art gehöriges Dreieck gedachter Form \emph{geradlinig} ist.

\SecHead{\SecMark{1-1-3-s18}{§ 18. Die s-Functionen erster Art}}{§ 18.}{Die \(s\)-Functionen erster Art.}
Man zeigt leicht oder entnimmt aus „Ikos.“ p. 117 u. f., dass die einzigen Lösungen von
\[\frac{1}{\nu_1} + \frac{1}{\nu_2} + \frac{1}{\nu_3} > 1\]
in ganzen Zahlen \(\nu\) die nachstehend tabellarisch zusammengestellten sind:
\[\begin{array}{c|c|c} \nu_1 & \nu_2 & \nu_3 \\ \hline\hline 2 & 2 & n \\ 2 & 3 & 3 \\ 2 & 3 & 4 \\ 2 & 3 & 5 \end{array}.\]
Wir haben sonach den Satz: \emph{Die \(s\)-Functionen erster Art sind identisch mit den Irrationalitäten der regulären Körper}\Fn{Hält man an den bestimmten Gleichungsformen, die in „Ikos.“ als Definition dieser Irrationalitäten gegeben werden, fest, so wird der Satz des Textes in präciserer Fassung lauten: \emph{Die \(s\)-Functionen erster Art sind irgendwelche lineare Functionen der Irrationalitäten der regulären Körper.}}. Für die erste der vier \NFolio{I}{104}aufgeschriebenen Möglichkeiten haben wir bereits im Anfang des Kapitels zwei Beispiele gehabt\Fn{Über die Bedeutung des Grenzfalls \(n = \infty\) vgl. man „Ikos.“ p. 128.} (\(n = 2\), 3), und ebenso ist dortselbst der dritte Fall \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{4}; J\right)\) bereits erledigt. Es erübrigt den zweiten und vierten Fall noch durch Figuren zu erläutern, wobei wir immer das Ausgangsdreieck mit zwei geradlinigen Seiten versehen.

Vom Dreieck mit den Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{3}\) kommen wir zu der in \Go{de-fig-1-028}{Fig. 28} dargestellten Überdeckung einer complexen Ebene, deren Variabele wir \(\xi\) nennen. Durch zweckmässige Projection auf die Kugeloberfläche entspringt die \emph{Tetraederteilung} derselben, welche \Go{de-fig-1-029}{Fig. 29} wiedergiebt. Die \(\xi\)-Ebene ist, wie man sieht, von einem Complex von \(2 \cdot 12\) Dreiecken einfach überdeckt. Es folgt daraus: \emph{Die Function}
\[\xi(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{3}; J\right)\]
\emph{ist eine algebraische Function \(12^{\text{ten}}\) Grades, deren inverse Function \(J(\xi)\) eindeutig und also rational ist.} Bei der Orientierung der Dreiecksteilung in der \(\xi\)-Ebene, wie sie in \Go{de-fig-1-028}{Fig. 28} vorliegt, haben wir
\[J : J - 1 : 1 = \xi^3(\xi^3 + 8)^3 : (\xi^6 - 20\xi^3 - 8)^2 : 64(\xi^3 - 1)^3, \tag{1}\]
welche Form der \emph{Tetraedergleichung} durch die Substitution:
\[\frac{z_1}{z_2\sqrt{2 + \sqrt{3}}} = \frac{\xi - 1 + \sqrt{3}}{\xi - 1 - \sqrt{3}}, \quad Z = \frac{1}{J} \tag{2}\]
aus Formel (61\textsuperscript{b}) in „Ikos“. p. 60
\NFolio{I}{105}\[\begin{aligned} Z : Z - 1 : 1 = \left(z_1^4 - 2\sqrt{3}z_1^2z_2^2 - z_2^4\right)^3 &: -12\sqrt{3}\left(z_1z_2(z_1^4 + z_2^4)\right)^2 \\ &: \left(z_1^4 + 2\sqrt{3}z_1^2z_2^2 - z_2^4\right)^3 \end{aligned}\]
hervorgeht.

\Figure{1-028}{Fig.~28.}
\Figure{1-029}{Fig.~29.}
Endlich führt die Vervielfältigung des Dreiecks mit den Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{5}\) auf die in \Go{de-fig-1-030}{Fig. 30} dargestellte Überdeckung der \(\zeta\)-Ebene mit \(2 \cdot 60\) Kreisbogendreiecken, die auf die Kugel projiciert in \Go{de-fig-1-031}{Fig. 31} die \emph{Ikosaederteilung} hervorbringen. \emph{Sonach ist \(\zeta(J)\) eine algebraische Function \(60^{\text{sten}}\) Grades von \(J\) mit inverser rationaler Function \(J(\zeta)\).} Die stattfindende Relation ist die \emph{Ikosaedergleichung}\Fn{Cf. „Ikos.“ I. Kap. 2 §§ 13, 14.} mit der Form:
\[\begin{aligned} J : J - 1 : 1 = {}& (-\zeta^{20} - 1 + 228(\zeta^{15} - \zeta^5) - 494\zeta^{10})^3 \\ &: -(\zeta^{30} + 1 + 522(\zeta^{25} - \zeta^5) - 10005(\zeta^{20} + \zeta^{10}))^2 \\ &: 1728\,\zeta^5(\zeta^{10} + 11\zeta^5 - 1)^5. \end{aligned}\]

\Figure{1-030}{Fig.~30.}
\NFolio{I}{106}Indem wir vorgreifend bemerken, dass die zur zweiten und dritten Art gehörigen Dreiecke bei der Vervielfältigung stets zu unendlich vielen neuen Dreiecken führen, können wir den Satz aufstellen: \emph{Die \(s\)-Functionen erster Art oder die Irrationalitäten der regulären Körper sind die einzigen \(s\)-Functionen, welche \Sp{algebraische} Functionen von \(J\) mit \Sp{rationalen} inversen Functionen darstellen.}

\Figure{1-031}{Fig.~31.}
\SecHead{\SecMark{1-1-3-s19}{§ 19. Die s-Functionen zweiter Art}}{§ 19.}{Die \(s\)-Functionen zweiter Art.}
Lösungen der Gleichung
\[\frac{1}{\nu_1} + \frac{1}{\nu_2} + \frac{1}{\nu_3} = 1\]
in ganzen Zahlen \(\nu_1\), \(\nu_2\), \(\nu_3\) giebt es überhaupt nur drei, die wir wieder tabellarisch aufstellen:
\[\begin{array}{c|c|c} \nu_1 & \nu_2 & \nu_3 \\ \hline\hline 2 & 3 & 6 \\ 2 & 4 & 4 \\ 3 & 3 & 3 \end{array}.\]
Die bezüglichen Ausgangsdreiecke können, wie wir schon sagten, geradlinig angenommen werden, und wir gelangen so zu den drei in \Go{de-fig-1-032}{Fig. 32} dargestellten Überdeckungen der Ebene.

Die gegenwärtigen Fälle schliessen sich an die soeben besprochenen insofern an, als auch jetzt die Dreiecke \emph{die \Sp{ganze} \(s\)-Ebene einfach und vollständig} bedecken. Das Neue ist, dass hier zu diesem Zweck eine \emph{unendliche} Anzahl von Dreiecken erforderlich ist. Eine ganz besondere Rolle spielt der unendlich ferne Punkt der \(s\)-Ebene, und wir mögen ihn deshalb der Anschauung noch zugänglicher machen, indem wir zu \NFolio{I}{107}einer kreisverwandten Figur übergehen, bei der er in die endliche Lage des Punktes \(P\) gelangen soll. Für diesen Fall ist das gegebene Ausgangsdreieck von wirklichen Kreisen begrenzt, \emph{die alle drei durch den Punkt \(P\) gehen.} Wie wir dann auch immer bei der fortschreitenden Bedeckung der \(s\)-Ebene mit Kreisbogendreiecken neue Grenzkreise durch Spiegelung hervorrufen, stets werden doch diese letzteren wieder durch den Punkt \(P\) hindurchlaufen. Dabei ist das Spiel der entstehenden Figur ein solches, dass sie nach und nach anwachsend sich von allen Seiten jenem gedachten Punkte annähert. So lange aber eine endliche Zahl von Spiegelungen vorgenommen ist, bleibt immer noch ein endlicher Bereich um den Punkt \(P\), der von Dreiecken frei ist. \emph{Erst durch eine unendliche Folge von Dreiecken werden wir \(P\) rings erreichen können und seine Umgebung voll und einfach bedecken.} Dabei müssen die Dreiecke in ihren Dimensionen gegen den Punkt \(P\) hin, falls derselbe im Endlichen liegt, unendlich klein werden; \emph{denn in jeder noch so kleinen Umgebung von \(P\) liegt eine unendliche Zahl von ihnen.}

\Figure{1-032}{Fig.~32.}
Eine \(s\)-Function zweiter Art ist sonach \emph{unendlich vieldeutig} von \(J\) abhängig, und ihre inverse Function \(J(s)\) \emph{ist zwar eindeutig, aber transcendent.} Der Punkt \(P\) ist für \(J(s)\) \emph{ein wesentlich singulärer Punkt;} denn \(J(s)\) nimmt in jeder noch so kleinen Umgebung von \(P\) jeden complexen Wert unendlich oft an\Fn{Die hier besprochenen \(s(J)\) und ihre inversen Functionen \(J(s)\) sind, falls man die Dreiecke geradlinig annimmt, sehr bekannt. Alsdann ist nämlich \(J(s)\) eine eindeutige doppelt-periodische Function ihres Argumentes, wie man denn sofort aus den Dreiecken der \Go{de-fig-1-032}{Figuren 32} bezügliche Periodenparallelogramme aufbaut. Die Gestalt dieser Parallelogramme ist dabei in jedem Falle eine charakteristische. Function \(s(J)\) erscheint sonach in diesen Fällen als elliptisches Integral erster Gattung, dessen obere Grenze \(J\) ist, während seine absolute Invariante je einer festen Zahl gleich ist. Für letztere berechnet man in den drei Fällen bez. 0, 1, 0.}.

\NFolio{I}{108}\SecHead{\SecMark{1-1-3-s20}{§ 20. Die s-Functionen dritter Art}}{§ 20.}{Die \(s\)-Functionen dritter Art.}
Alle unendlich vielen in den beiden vorigen Paragraphen noch nicht genannten Tripel ganzer Zahlen \(\nu_1\), \(\nu_2\), \(\nu_3\) definieren \(s\)-Functionen dritter Art. Bei ihnen werden wir durch das Symmetriegesetz zu völlig neuen Ergebnissen geführt, die um so mehr interessieren müssen, als ja die beiden späterhin besonders in Betracht kommenden \(s\)-Functionen \(\omega(J)\), \(\omega(\lambda)\) solche der dritten Art sind.

Versieht man vorübergehend ein vorgegebenes zur dritten Art gehöriges Dreieck, für welches wir zunächst an der Voraussetzung endlicher \(\nu_i\) festhalten, mit zwei geradlinigen Seiten, so ist die dritte Seite, wie wir schon bemerkten, gegen das Dreieck convex gekrümmt. Es giebt infolge dieses letzten Umstandes einen bestimmten reellen Kreis der Ebene, der die drei Grenzlinien des Dreiecks unter rechtem Winkel schneidet. Dieser Kreis, der sogleich die grösste Bedeutung gewinnen wird, soll der \emph{Orthogonalkreis} heissen. Indem wir von diesem Ausgangsdreiecke jetzt zu einer beliebigen kreisverwandten Figur übergehen, bleiben diese Verhältnisse offenbar invariant, und wir sagen demnach: \emph{Jedes zur dritten Art gehörige Kreisbogendreieck besitzt einen einzigen reellen Orthogonalkreis}\Fn{Für ein Dreieck der ersten Art wird der Orthogonalkreis imaginär, für ein solches der zweiten Art zieht er sich als unendlich kleiner reeller Kreis auf den Punkt \(P\) zusammen, in welchem sich die Seiten eines solchen Dreiecks kreuzen.}.

Jetzt zerlegt jeder einzelne Grenzkreis des vorgegebenen Dreiecks die Fläche des Orthogonalkreises, in dessen Innerem wir das Dreieck gelegen denken, in zwei sichelförmige Bereiche, welche bei Spiegelung an jenem Grenzkreise mit einander permutiert werden. Es entspringen daraus die beiden höchst wichtigen Sätze: Durch Inversion nach dem Symmetriegesetz erhalten wir aus dem ersten Dreieck ein zweites, das mit jenem den Orthogonalkreis gemeinsam hat und gleichfalls im Innern desselben liegt. Wir schliessen sofort: \emph{Wie weit man auch den Vervielfältigungsprocess fortsetzen mag, alle entspringenden Dreiecke haben wieder den nämlichen Orthogonalkreis wie das erste und alle liegen mit jenem ersten im Innern dieses Kreises.}

Wir haben späterer Anwendung wegen besondere Veranlassung, die \(s\)-Function \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{7}; J\right)\) zu betrachten, und die ihr entsprechende Figur ist in 33\Sic{k015} begonnen. Der äussere Kreis ist der Orthogonalkreis, und nun tritt die merkwürdige Erscheinung ein, dass, in welcher Richtung wir die Inversion der Dreiecke von der schon gewonnenen Figur aus weiter fortsetzen mögen, wir freilich immer neue Dreiecke erhalten, aber doch den Orthogonalkreis nicht überschreiten werden. Je näher wir vielmehr dem Orthogonalkreise zustreben, um so mehr \NFolio{I}{109}werden die neu entspringenden Dreiecke zusammenschrumpfen, so dass alle noch im Innern des Kreises Platz finden. Dabei ist es von grösster Wichtigkeit, \emph{dass jedes in endlicher Entfernung vom Orthogonalkreis gelegene Dreieck auch eine endliche Grösse hat.} Wir sehen dergestalt: \emph{In jeder noch so kleinen endlichen Entfernung vom Orthogonalkreis ist das Spiel der entstehenden Dreiecke genau das nämliche, das wir bei den grösseren Dreiecken in der Mitte des Orthogonalkreises vor Augen sehen. Immer wieder werden sich die Dreiecke glatt an einander reihen und mit wachsender Anzahl das Innere des Orthogonalkreises mehr und mehr vollständig und einfach bedecken. Nur erst in unendlicher Nähe jedes Punktes vom Orthogonalkreise werden die Dreiecke, die sich hier in unendlichen Mengen von allen Richtungen aus dem Innern dieses Kreises zusammendrängen, in ihren Dimensionen unendlich klein.}

\Figure{1-033}{Fig.~33.}
Die sehr merkwürdige so erhaltene Dreiecksfigur sehen wir nun im \NFolio{I}{110}Sinne von \Go{de-1-1-3-s1}{§ 1}, (\Go{de-f-I-65}{p. 65}), als Ersatz der Riemann'schen Fläche für \(s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right)\) an und wollen die Fundamentaleigenschaften dieser Function und ihrer inversen aus derselben ablesen. Wir sehen sofort: Es ist \(s(J)\) eine unendlich vieldeutige Function von \(J\), deren inverse Function \(J(s)\) zufolge der \emph{einfachen} Überdeckung des Innern vom Orthogonalkreise eben \emph{in diesem Innern eine eindeutige Function ihres Argumentes} ist. Sie hat dabei in jedem Bereich, der im Innern des oft genannten Kreises liegt und seiner Peripherie nirgends unendlich nahe kommt, den Charakter einer \emph{rationalen} Function, indem sie nur in der endlichen Zahl der Dreiecksecken dritter Art, welche auf jenen Bereich entfallen, unendlich wird, und zwar je algebraisch \(\nu_3\)-fach. Indem aber je zwei benachbarte Dreiecke der Teilung ein conformes Abbild der \(J\)-Ebene liefern, wird \(J(s)\) in noch so kleiner Umgebung eines auf dem Orthogonalkreise selbst gelegenen Punktes jeden Wert unendlich oft annehmen: \emph{Der Orthogonalkreis bildet eine überall dichte Folge von wesentlich singulären Punkten für \(J(s)\).}

Definiert man \(J(s)\) für einen Bereich im Innern des Orthogonalkreises durch eine Potenzreihe, so reicht, wie man weiss, deren Convergenzkreis um den gewählten Mittelpunkt bis zum nächsten Unstetigkeitspunkte gerade heran. Bildet man jetzt analytische Fortsetzungen, so wird man sich mit den Convergenzkreisen der weiterhin folgenden Reihenentwicklungen zwischen den gesetzmässig im Innern des Orthogonalkreises liegenden Unstetigkeitsstellen von \(J(s)\) hindurchwinden können. Aber diese Punkte liegen immer dichter, je mehr wir uns dem Orthogonalkreise nähern und folgen auf einander in dessen grösster Nähe unendlich dicht. Wir schliessen, dass die Convergenzradien unserer Entwicklungen bei Annäherung an den Orthogonalkreis immer kleiner und kleiner werden und endlich in dessen grösster Nähe verschwindend klein werden. \emph{Können wir sonach auch durch analytische Fortsetzung von \(J(s)\) dem Orthogonalkreise beliebig nahe kommen, so erscheint es unmöglich ihn zu überschreiten;} in diesem Sinne heisst derselbe \emph{die natürliche Grenze der Function \(J(s)\).}\Fn{Die hiermit entwickelten Resultate dürften die interessantesten sein, welche Hr. \Name{Schwarz} vermittelst des Symmetriegesetzes erzielt hat. Die Existenz natürlicher Grenzen analytischer Functionen, welche bis dahin nur in einzelnen Fällen bemerkt worden war (vgl. bezügliche Angaben in Schwarz' \Go{de-f-I-94}{p. 94} genannter Arbeit), wird hierdurch zu einer in allen Einzelheiten anschauungsmässig verständlichen Thatsache erhoben.}

\SecHead{\SecMark{1-1-3-s21}{§ 21. Die zu ω(λ) und ω(J) gehörigen Dreiecksfiguren}}{§ 21.}{Die zu \(\omega(\lambda)\) und \(\omega(J)\) gehörigen Dreiecksfiguren.}
Die Betrachtung des vorigen Paragraphen umfasst formell die beiden von früher her bekannten \(s\)-Functionen \(\omega(\lambda)\) und \(\omega(J)\) noch \NFolio{I}{111}nicht mit, da wir zur Vereinfachung der Ausdrucksweise vorläufig die ganzen Zahlen \(\nu_i\) als endlich voraussetzten. Inzwischen bleiben doch für unendliche \(\nu\) und insbesondere für jene beiden uns späterhin zumeist interessierenden \(s\)-Functionen dritter Art alle wesentlichen soeben gewonnenen Anschauungen bestehen, was wir zuvörderst für \(\omega(\lambda) = s(0, 0, 0; \lambda)\) zeigen.

Nehmen wir in einfachster Weise das Ausgangsdreieck mit den drei Winkeln 0 als gleichseitig an, so ist sogleich evident, dass der dem Dreieck umschriebene Kreis Orthogonalkreis wird. Hier ziehen sich also die Spitzen des Dreiecks bis zum Orthogonalkreise heran, und es wird, sofern wir nun den Vervielfältigungsprocess vor sich gehen lassen, ersichtlich jedes neu erzeugte Dreieck seine drei Spitzen zum Orthogonalkreise senden. Übrigens geschieht das Anwachsen des Dreieckscomplexes hier noch sehr viel durchsichtiger, als in den Fällen endlicher \(\nu\), wie die nebenstehende \Go{de-fig-1-034}{Fig. 34} bezeugen wird. Brechen wir den Process nach Erzeugung einer endlichen Zahl von Dreiecken ab, so haben wir vollständig und einfach das Innere eines Bogenpolygons mit Dreiecken bedeckt, wo in der Kette der Grenzkreise des Polygons je zwei benachbarte einander in einem Punkte des Orthogonalkreises berühren, während sie alle auf dem gemeinsamen Orthogonalkreise senkrecht stehen. Jede weitere Spiegelung reiht ein neues Dreieck zwischen dem spiegelnden Kreise und dem Orthogonalkreise der schon gebildeten Figur an. Nach und nach erscheint der Orthogonalkreis immer dichter von Spitzen der Dreiecke übersäet, und in der fertigen Figur strahlt von jedem solchen Punkte des Orthogonalkreises ein Fächer von unendlich vielen neben einander angereihten Dreiecken in das Innere der Figur hinein.

\Figure{1-034}{Fig.~34.}
Wir verweilen nicht beim Beweise des elementaren Satzes, dass jedes Kreisbogendreieck, dessen sämtliche Winkel verschwinden, mit dem gerade zum Ausgangsdreiecke gewählten gleichseitigen Dreiecke \NFolio{I}{112}kreisverwandt ist. Auf Grund dieses Satzes ist insbesondere die zu \(\omega(\lambda)\) gehörende Figur mit der in \Go{de-fig-1-034}{Fig. 34} gegebenen kreisverwandt. Wir haben also für die inverse Function \(\lambda(\omega)\) vor allen Dingen: \(\lambda(\omega)\) \emph{ist eine eindeutige Function von \(\omega\), die jedoch eine kreisförmige natürliche Grenze}\Fn{Die insonderheit die reelle \(\omega\)-Axe ist, wie sich sogleich zeigen wird.} \emph{hat, über welche hinüber wir die Function nicht fortsetzen können.} In jedem Bereich im Innern der natürlichen Grenze, welcher dieser letztern nirgends unendlich nahe kommt, hat \(\lambda(\omega)\) \emph{den Charakter einer ganzen Function}; in der That liegen ja die Unstetigkeitspunkte unendlich dicht geschaart sämtlich auf dem Orthogonalkreise.

Letzten Endes haben wir einen sehr bequemen Übergang von \Go{de-fig-1-034}{Fig. 34} zum Kreisbogendreieck\Fn{Cf. \Name{Klein}, Amtlicher Bericht der Naturforscherversammlung zu München, 1877 (\Go{de-f-I-104}{p. 104}), wo dieser Übergang zum ersten Male geschildert ist.} mit den Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0. Wir werden im ersten gleichseitigen Dreieck der \Go{de-fig-1-034}{Fig. 34} die drei Höhen ziehen und haben dasselbe dann dergestalt in sechs Kreisbogendreiecke zerlegt, die gerade die beabsichtigten Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0 aufweisen. Diese \NFolio{I}{113}können dann thatsächlich nach dem Symmetriegesetz als aus einem einzigen derselben hervorgegangen gedacht werden, indem ja je zwei benachbarte ohne weiteres bezüglich ihrer gemeinsamen Seite symmetrisch sind. Der Vervielfältigungsprocess auf die neuen Dreiecke angewandt wird dann ersichtlich das Resultat haben, dass eine analoge Unterteilung in sechs Dreiecke für jedes Dreieck der \Go{de-fig-1-034}{Fig. 34} stattfindet, und wir werden dergestalt zur \Go{de-fig-1-035}{Fig. 35} geführt, deren weitere Eigenart nach den voraufgehenden Erörterungen wohl sofort verständlich ist.

\Figure{1-035}{Fig.~35.}
Sicherlich ist nun wieder die zu \(\omega(J)\) gehörige Figur mit der gezeichneten kreisverwandt und, um erstere selbst zu gewinnen, brauchen wir nur auf den in \Go{de-1-1-3-s16}{§ 16} begründeten Satz zurückzugehen, dass der Ausgangszweig \(\omega(J)\) die positive \(J\)-Halbebene auf ein Kreisbogendreieck abbildet, dessen \(J = 0\), 1, \(\infty\) entsprechende Ecken bez. nach \(\omega = \varrho\), \(i\), \(\infty\) fallen. Gehen wir also von \Go{de-fig-1-035}{Fig. 35} zu einer kreisverwandten Figur, in der das Ausgangsdreieck die solchergestalt angezeigte Lage hat, so kommt \Go{de-fig-1-036}{Fig. 36}, \emph{in der nun}\Fn{In Übereinstimmung mit der soeben für \(\lambda(\omega)\) gemachten Bemerkung.} \emph{der Orthogonalkreis zur reellen \(\omega\)-Axe geworden ist, während die positive \(\omega\)-Halbebene lückenlos und einfach von Kreisbogendreiecken bedeckt ist.} Da haben wir jetzt den Ersatz der Riemann'schen Fläche für \(\omega(J)\) vor Augen, den wir zu Anfang dieses Kapitels in Aussicht nahmen, und sehen, wie sich die am Schlusse des vorigen Kapitels für diese Function gegebenen Sätze \NFolio{I}{114}anschaulich darlegen. Insonderheit aber haben wir dem vorigen Kapitel gegenüber die neuen Resultate: \emph{Die inverse Function \(J(\omega)\) ist eine eindeutige transcendente Function von \(\omega\), welche in der ganzen positiven \(\omega\)-Halbebene, aber nirgendwo sonst existiert. Die reelle Axe ist natürliche Grenze für \(J(\omega)\).} Irgend zwei neben einander liegende Dreiecke der \Go{de-fig-1-036}{Fig. 36} geben, wie wir wissen, ein vollständiges Abbild der \(J\)-Ebene. Ziehen wir dann noch vom vorigen Kapitel den Satz heran, dass es insbesondere \emph{die ganzzahligen Substitutionen der Determinante \(1\)}
\[\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}, \quad \alpha\delta - \beta\gamma = 1 \tag{1}\]
sein müssen, welche die Kreisverwandtschaft gleichartiger Dreiecke in \Go{de-fig-1-036}{Fig. 36} vermitteln, und dass gerade auch die Gesamtheit dieser Substitutionen in der Figur zur Geltung kommen muss, so entspringen die fundamentalen Resultate: \emph{\(J(\omega)\) ändert bei Ausführung der Substitutionen \((1)\) seinen Wert nicht, und zwei Werte von \(\omega\), welche denselben Wert von \(J\) liefern, sind durch eine Substitution \((1)\) verbunden.} Es sind das Sätze, auf die wir noch wiederholt zurückkommen werden.

\Figure{1-036}{Fig.~36.}
Die vom zweiten Kapitel her bleibenden Fragen in Ansehung des Wesens der Function \(\omega(J)\) und ihrer inversen Function \(J(\omega)\) haben sich nun gelöst, und indem wir in allen während der bisherigen Entwicklung überhaupt betrachteten Grössen Dreiecksfunctionen specieller Art erkannten, haben wir mit deren gründlicher Beschreibung in diesem Kapitel einen ersten Abschluss unserer Untersuchung erreicht. Es gilt, nunmehr auf dem gewonnenen Grunde diejenigen Problemstellungen zu entwickeln, deren Erledigung der Inhalt aller noch folgenden Betrachtungen sein soll\Fn{Wir fügen hier nachträglich noch einige Bemerkungen für die Betrachtung der \(s\)-Functionen auf der Kugeloberfläche an (cf. Fussnote \Go{de-f-I-93}{p. 93}), da sich vermöge derselben die oben getroffene Arteinteilung dieser Functionen besonders einfach kennzeichnen lässt. Nach stereographischer Projection der zu einer einzelnen \(s\)-Function gehörigen Teilung auf die Kugelfläche erscheint letztere ganz oder teilweise mit einer Teilung in Kreisbogendreiecke überdeckt, deren Seiten wir uns durch Ebenen ausgeschnitten denken wollen. Die drei dem einzelnen Dreieck dabei zugehörigen Ebenen bilden eine dreiseitige Ecke und die zwei benachbarten Dreiecken entsprechenden Ecken haben eine Seite und den Scheitelpunkt gemein. Eben dieser Punkt wird dann ersichtlich für alle übrigen den Dreiecken der Teilung entsprechenden dreiseitigen Ecken den Scheitelpunkt abgeben, und nun haben wir den einfachen Satz: \emph{Für die \(s\)-Functionen erster Art liegt dieser gemeinsame Scheitelpunkt im Innern der Kugel, für die zweite Art auf derselben, endlich für die dritte Art ausserhalb derselben.} Im letzten Falle ist der Berührungskreis des dem gedachten Punkte zugehörigen Tangentialkegels die natürliche Grenze. Für \(\omega(J)\) kommen wir später auf diese Verhältnisse nochmals zurück.}.

\clearpage
\UnitStart{1-1-4}{3}{I, 4. Entwicklung der Begriffsbestimmungen und Grundprobleme einer Theorie der elliptischen Modulfunctionen}{4}
\NFolio{I}{115}\ChapNo{Viertes Kapitel.}\ChapTitle{Entwicklung der Begriffsbestimmungen und Grundprobleme einer Theorie der elliptischen Modulfunctionen.}
Unter den besonderen im vorigen Kapitel betrachteten Dreiecksfunctionen haben diejenigen der ersten Art als Irrationalitäten der regulären Körper in „Ikos.“ eine eingehende Behandlung erfahren, während diejenigen der zweiten Art als besondere elliptische Integrale erster Gattung sich in die allgemeine Theorie dieser letzteren einordnen lassen. Demgegenüber bieten die Dreiecksfunctionen dritter Art noch ein weites Feld eingehender Untersuchung, bei der man wiederum die Gesichtspunkte mit Erfolg heranzieht, welche bei der ersten Art massgeblich gewesen sind. Unter den Dreicksfunctionen\Sic{k016} dritter Art bietet aber \(\omega(J)\) die mannigfachsten und am leichtesten zugänglichen Beziehungspunkte zu sonstigen ausgebildet vorliegenden Teilen der Mathematik. Die Aufgabe, die wir uns bei dieser Sachlage stellen, ist die, \emph{für die Function}
\[\omega(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{\infty}; J\right)\]
\emph{eine Behandlung zu versuchen, welche in Ansehung aller grundlegenden Gesichtspunkte an der in „Ikos.“ gegebenen Theorie der Irrationalitäten der regulären Körper ihr Modell finden soll.} Als Prototyp dieser Irrationalitäten betrachten wir diejenige des \emph{Ikosaeders:}
\[\zeta(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{5}; J\right),\]
und es ist die Absicht des vorliegenden Kapitels, aus den Vergleichpunkten der beiderlei Functionen \(\omega(J)\) und \(\zeta(J)\) die Grundfragen zu entwickeln, um die es sich bei unserem Unternehmen handeln wird\Fn{In der That ist dieser Gesichtspunkt des Vergleichs von \(\omega\) und \(\zeta\) für Klein bei Ausführung seiner ersten Untersuchungen über Modulfunctionen massgeblich gewesen.}.

Inzwischen müssen wir vorab eine Reihe analytischer Rechnungen durchführen, um auf Seiten der Function \(\omega(J)\) insoweit Material zu schaffen, dass der in Aussicht stehende Vergleich ohne Unterbrechung \NFolio{I}{116}durchgeführt werden kann. Diese Rechnungen versehen uns zugleich mit wichtigen Aufschlüssen über wechselseitige Beziehungen unter den Grössen \(g_2\), \(g_3\), \(\omega_1\), \(\omega_2\) u. a.

\SecHead{\SecMark{1-1-4-s1}{§ 1. Die Legendre'sche Relation}}{§ 1.}{Die Legendre'sche Relation.}
Es handelt sich zuvörderst um die Ableitung der sogenannten Legendre'schen Relation, welche man bei einer grossen Zahl analytischer Entwicklungen zur Hand haben muss. Bezeichnet man durch \(\Omega_1\), \(\Omega_2\) irgend ein primitives Periodenpaar in normierter Form, und sind wieder \(-\mathsf{H}_1\), \(-\mathsf{H}_2\), gerade wie \Go{de-f-I-33}{p. 33}, die für die nämlichen Periodenwege berechneten Perioden des Integrals zweiter Gattung, so kennen wir aus (4) \Go{de-f-I-34}{p. 34} für diese Grössen die Relationen:
\[\begin{aligned} 36J(J - 1)\frac{d\Omega_i}{dJ} &= 3(J + 2)\Omega_i - 2(J - 1)\mathsf{H}_i, \\ 24J(J - 1)\frac{d\mathsf{H}_k}{dJ} &= 3J\Omega_k - 2(J + 2)\mathsf{H}_k, \end{aligned} \tag{1}\]
in denen \(i\), \(k\) die Zahlen 1, 2 in einer beliebigen der beiden Folgen sind. Multiplicieren wir die Gleichungen (1) bez. mit \(2\mathsf{H}_k\) und \(3\Omega_i\) und addieren, so kommt:
\[72J(J - 1)\left(\Omega_i \frac{d\mathsf{H}_k}{dJ} + \mathsf{H}_k \frac{d\Omega_i}{dJ}\right) = 9J\Omega_1\Omega_2 - 4(J - 1)\mathsf{H}_1\mathsf{H}_2.\]
Bei der Gestalt der rechten Seite bleibt auch die linke beim Wechsel von \(i\) und \(k\) unverändert, so dass
\[\frac{d\,\Omega_1\mathsf{H}_2}{dJ} = \frac{d\,\Omega_2\mathsf{H}_1}{dJ}\]
und daraus durch Integration
\[\Omega_1\mathsf{H}_2 - \Omega_2\mathsf{H}_1 = \omega_1\eta_2 - \omega_2\eta_1 = c \tag{2}\]
folgt, unter \(c\) eine von \(J\) unabhängige, also numerische Grösse und unter \(\eta_i\) die den \(\mathsf{H}_i\) entsprechenden nicht normierten Perioden verstanden.

Zur Bestimmung von \(c\) gehen wir nochmals auf die erste der Gleichungen (1) zurück und denken dieselbe sowohl für \(i = 1\) als für \(i = 2\) aufgeschrieben. Diese beiden Gleichungen vereinen wir zur Elimination der ersten auf ihren rechten Seiten stehenden Glieder, wodurch unter Benutzung von (2)
\[\Omega_2 \frac{d\Omega_1}{dJ} - \Omega_1 \frac{d\Omega_2}{dJ} = \frac{c}{18J}\]
erhalten wird. Hier kann die linke Seite durch \(\Omega_2^2 \frac{d\omega}{dJ}\) ersetzt werden, wodurch die Gleichung
\NFolio{I}{117}\[18\Omega_2^2 d\omega = c \cdot \frac{dJ}{J} = c\,d \log J \tag{3}\]
entspringt, an die wir auch im folgenden Paragraphen wieder anknüpfen.

Um \(c\) zu bestimmen, dürfen wir ein beliebiges primitives Periodenpaar sowie einen beliebigen Wert von \(J\) heranziehen. Nehmen wir das Ausgangspaar und setzen \(J = \infty\), so ist zufolge (2) \Go{de-f-I-51}{p. 51} und (5) \Go{de-f-I-61}{p. 61}:
\[\Omega_2 = \frac{\pi\sqrt{2}}{3}, \quad 2\pi i\omega = -3 \log 12 - \log J\]
und also \(18\Omega_2^2 d\omega\) direct berechnet:
\[18\Omega_2^2 d\omega = 2\pi i d \log J.\]
Der Vergleich mit (3) ergiebt \(c = 2i\pi\) und damit:
\[\omega_1\eta_2 - \omega_2\eta_1 = 2i\pi, \tag{4}\]
\emph{welches die Legendre'sche Relation ist}\Fn{Man zeigt diese Relation zumeist durch Ausführung eines gewissen bestimmten Integrals; man vgl. darüber die verbreiteten Lehrbücher über die Theorie der elliptischen Functionen. Die Ableitung des Textes findet sich wohl zuerst in \Name{Kummer}'s Arbeit über die hypergeometrische Reihe im 15\textsuperscript{ten} Bande des Crelle'schen Journals.}.

\SecHead{\SecMark{1-1-4-s2}{§ 2. Die rationalen Invarianten g₂, g₃, Δ als Functionen der Perioden ω₁, ω₂}}{§ 2.}{Die rationalen Invarianten \(g_2\), \(g_3\), \(\Delta\) als Functionen der Perioden \(\omega_1\), \(\omega_2\).}
Um die rationalen Invarianten in ihrer Abhängigkeit von \(\omega_1\), \(\omega_2\) zu studieren, gehen wir auf die Fundamentaleigenschaften von \(J(\omega)\) zurück, wie sie im letzten Paragraphen des vorigen Kapitels erkannt wurden. Unter Beibehaltung der dortigen Bezeichnungsweise differentiieren wir die Gleichung \(J\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) = J(\omega)\) nach \(\omega\) und bezeichnen mit \(J'\) die Ableitung von \(J\) nach seinem Argumente. Es kommt dergestalt:
\[J'\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) \frac{d}{d\omega}\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) = \frac{1}{(\gamma\omega + \delta)^2} J'\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) = J'(\omega).\]
Dividiert man durch \(\omega_2^2\), so kommt die wichtige Gleichung:
\[\frac{1}{(\gamma\omega_1 + \delta\omega_2)^2} J'\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) = \frac{1}{\omega_2^2} J'(\omega). \tag{1}\]

\emph{Eindeutige homogene Functionen der beiden Variabelen \(\omega_1\), \(\omega_2\) sollen hinfort Formen heissen}, womit wir uns der Bezeichnung der Algebra nur anschliessen. Es ist dann also \(\frac{dJ}{\omega_2^2 d\omega}\) eine Form \((-2)^{\text{ter}}\) Dimension. \emph{Dieselbe bleibt zufolge \((1)\) bei allen ganzzahligen Substitutionen:}
\NFolio{I}{118}\[\omega_1' = \alpha\omega_1 + \beta\omega_2, \quad \omega_2' = \gamma\omega_1 + \delta\omega_2 \tag{2}\]
\emph{der Determinante \(\alpha\delta - \beta\gamma = 1\) unverändert}\Fn{Der eigentümliche Differentiationsprocess, der hier von \(J(\omega)\) zur Form führte und bei ähnlichen Übergängen später ganz allgemein zur Verwendung kommt, ist von Hrn. \Name{Hurwitz} angegeben; vgl. dessen noch oft zu nennende Arbeit: „\emph{Grundlagen einer independenten Theorie der elliptischen Modulfunctionen und Theorie der Multiplicatorgleichungen erster Stufe}“, Math. Annalen Bd. XVIII p. 559 (1881).}.

Jetzt schreibe man in (3) \Go{de-1-1-4-s1}{§ 1} statt der normierten Periode \(\Omega_2\) ihren Wert \(\omega_2\sqrt{\frac{g_3}{g_2}}\), statt \(J\) den Quotienten \(\frac{g_2^3}{\Delta}\), sowie endlich statt \(c\) den inzwischen bekannt gewordenen Wert dieser Grösse. Jene Gleichung heisst dann:
\[\frac{dJ}{\omega_2^2 d\omega} = \frac{9g_2^2 g_3}{\pi i\Delta}. \tag{3}\]
Erinnern wir uns überdies an die von (4) \Go{de-f-I-15}{p. 15} her bekannte Relation:
\[J : J - 1 : 1 = g_2^3 : 27g_3^2 : \Delta, \tag{4}\]
so berechnen sich durch zweckmässige Combinationen von (3) und (4) für die rationalen Invarianten \(g_2\), \(g_3\), \(\Delta\) die Darstellungen:
\[\begin{aligned} g_2 &= \left(\frac{dJ}{\omega_2^2 d\omega}\right)^2 \frac{\pi^2}{3J(1 - J)}, \\ g_3 &= \left(\frac{dJ}{\omega_2^2 d\omega}\right)^3 \frac{\pi^3 i}{27J^2(1 - J)}, \\ \Delta &= \left(\frac{dJ}{\omega_2^2 d\omega}\right)^6 \frac{\pi^6}{27J^4(1 - J)^3}. \end{aligned} \tag{5}\]

\emph{Die Grössen \(g_2\), \(g_3\), \(\Delta\) sind demnach eindeutige homogene Functionen oder, wie wir kurz sagen, Formen der \((-4)^{\text{ten}}\) bez. \((-6)^{\text{ten}}\) und \((-12)^{\text{ten}}\) Dimension in \(\omega_1\), \(\omega_2\), welche die Eigenschaft haben in sich überzugehen, wenn man \(\omega_1\), \(\omega_2\) einer ganzzahligen linearen Substitution \((2)\) der Determinante \(1\) unterwirft:}
\[\begin{aligned} g_2(\alpha\omega_1 + \beta\omega_2, \gamma\omega_1 + \delta\omega_2) &= g_2(\omega_1, \omega_2), \\ g_3(\alpha\omega_1 + \beta\omega_2, \gamma\omega_1 + \delta\omega_2) &= g_3(\omega_1, \omega_2), \\ \Delta(\alpha\omega_1 + \beta\omega_2, \gamma\omega_1 + \delta\omega_2) &= \Delta(\omega_1, \omega_2). \end{aligned} \tag{6}\]

\SecHead{\SecMark{1-1-4-s3}{§ 3. Functionaldeterminanten der Formen g₂, g₃, Δ}}{§ 3.}{Functionaldeterminanten der Formen \(g_2\), \(g_3\), \(\Delta\).}
Bei dem Verhalten der \(g_2\), \(g_3\), \(\Delta\) gegenüber den \(\omega\)-Substitutionen (2) kann man diese Grössen auch als transcendente Functionen von \(\omega_1\), \(\omega_2\) mit der Benennung von \emph{Invarianten} belegen. Wir wollen dies Sachverhältnis \NFolio{I}{119}geradezu dadurch verwerten, dass wir auf unsere Formen \(g_2\), \(g_3\), \(\Delta\) solche Processe anwenden, welche die Invariantentheorie für die Bildung von Covarianten gegebener Formen an die Hand giebt. Wir werden solchergestalt entweder zu neuen Formen gelangen, die gleichfalls gegenüber den \(\omega\)-Substitutionen invariant sind, oder wir werden doch, wofern wir wieder auf \(g_2\), \(g_3\), \(\Delta\) geführt werden sollten, neue Relationen zwischen diesen Grössen gewinnen. Mögen in diesem Sinne zunächst \emph{Functionaldeterminanten} irgend zweier unserer drei Formen untersucht werden.

Wir merken uns vorab für die nächsten Rechnungen die drei aus dem Euler'schen Satze von den homogenen Functionen entspringenden Gleichungen:
\[\begin{aligned} \omega_1 \frac{\partial g_2}{\partial\omega_1} + \omega_2 \frac{\partial g_2}{\partial\omega_2} &= -4g_2, \\ \omega_1 \frac{\partial g_3}{\partial\omega_1} + \omega_2 \frac{\partial g_3}{\partial\omega_2} &= -6g_3, \\ \omega_1 \frac{\partial \log \Delta}{\partial\omega_1} + \omega_2 \frac{\partial \log \Delta}{\partial\omega_2} &= -12, \end{aligned} \tag{1}\]
wobei die in der letzten Gleichung gewählte abweichende Schreibart (die Einführung von \(\log \Delta\) an Stelle von \(\Delta\)) sich weiterhin als zweckmässig erweisen wird. Aus \(J = \frac{g_2^3}{\Delta}\) entnehmen wir durch logarithmische Differentiation noch\Sic{k017} \(\omega_1\) bez. \(\omega_2\):
\[\begin{aligned} \frac{1}{J} \frac{dJ}{\omega_2^2 d\omega} \cdot \omega_2 &= \frac{3}{g_2} \frac{\partial g_2}{\partial\omega_1} - \frac{\partial \log \Delta}{\partial\omega_1}, \\ -\frac{1}{J} \frac{dJ}{\omega_2^2 d\omega} \cdot \omega_1 &= \frac{3}{g_2} \frac{\partial g_2}{\partial\omega_2} - \frac{\partial \log \Delta}{\partial\omega_2}, \end{aligned}\]
welche Gleichungen wir zur Elimination ihrer ersten Glieder rechter Hand vereinen. Indem wir dabei die Functionaldeterminante von \(g_2\) und \(\log \Delta\)
\[\begin{vmatrix} \frac{\partial g_2}{\partial\omega_1}, & \frac{\partial \log \Delta}{\partial\omega_1} \\ \frac{\partial g_2}{\partial\omega_2}, & \frac{\partial \log \Delta}{\partial\omega_2} \end{vmatrix}\]
abkürzend durch \(T(g_2, \log \Delta)\) bezeichnen, kommt unter Benutzung von (1):
\[-\frac{4g_2}{J} \cdot \frac{dJ}{\omega_2^2 d\omega} = T(g_2, \log \Delta).\]
Ersetzt man jetzt die linke Seite auf Grund von (3) \Go{de-1-1-4-s2}{§ 2}, so kommt als \emph{Darstellung von \(g_3\) durch \(g_2\) und \(\log \Delta\):}
\NFolio{I}{120}\[g_3(\omega_1, \omega_2) = -\frac{\pi i}{36} \cdot \begin{vmatrix} \frac{\partial g_2}{\partial\omega_1}, & \frac{\partial \log \Delta}{\partial\omega_1} \\ \frac{\partial g_2}{\partial\omega_2}, & \frac{\partial \log \Delta}{\partial\omega_2} \end{vmatrix}, \tag{2}\]
so dass sich in der That die Einführung von \(\log \Delta\) an Stelle von \(\Delta\) als nützlich erwiesen hat.

Dass die Dimension von \(T(g_2, \log \Delta)\) die \((-6)^{\text{te}}\) ist, konnte man von vornherein angeben, wie sich denn auch sofort \(T(g_3, \log \Delta)\) und \(T(g_2, g_3)\) als Invarianten \((-8)^{\text{ter}}\) und \((-12)^{\text{ter}}\) Dimension erweisen. Formel (2) regt die Vermutung an, dass auch diese Invarianten nicht neu sind, sondern vielleicht auf \(g_2^2\) und \(\Delta\) zurückkommen, die in der That gerade die richtige Dimension besitzen. Das trifft auch wirklich zu, wie folgende Rechnung beweist.

Durch logarithmische Differentiation von \(J - 1 = \frac{27g_3^2}{\Delta}\) folgt:
\[\begin{aligned} \frac{1}{J - 1} \frac{dJ}{\omega_2^2 d\omega} \cdot \omega_2 &= \frac{2}{g_3} \frac{\partial g_3}{\partial\omega_1} - \frac{\partial \log \Delta}{\partial\omega_1}, \\ -\frac{1}{J - 1} \frac{dJ}{\omega_2^2 d\omega} \cdot \omega_1 &= \frac{2}{g_3} \frac{\partial g_3}{\partial\omega_2} - \frac{\partial \log \Delta}{\partial\omega_2}, \end{aligned}\]
welche Gleichungen wir erstlich zur Elimination ihrer beiden ersten Glieder rechter Hand verbinden. Es kommt
\[-\frac{6g_3}{J - 1} \frac{dJ}{\omega_2^2 d\omega} = -\frac{2}{\pi i} g_2^2 = T(g_3, \log \Delta)\]
oder:
\[g_2^2 = -\frac{\pi i}{2} \begin{vmatrix} \frac{\partial g_3}{\partial\omega_1}, & \frac{\partial \log \Delta}{\partial\omega_1} \\ \frac{\partial g_3}{\partial\omega_2}, & \frac{\partial \log \Delta}{\partial\omega_2} \end{vmatrix}. \tag{3}\]
In ähnlicher Weise findet sich gleichfalls aus den beiden soeben durch logarithmische Differentiation von \(J - 1 = \frac{27g_3^2}{\Delta}\) gewonnenen Gleichungen:
\[\frac{4g_2}{J - 1} \frac{dJ}{\omega_2^2 d\omega} = \frac{2}{g_3} T(g_2, g_3) - T(g_2, \log \Delta)\]
und daraus nach kurzer Rechnung:
\[\Delta = \frac{3\pi i}{2} \begin{vmatrix} \frac{\partial g_2}{\partial\omega_1}, & \frac{\partial g_3}{\partial\omega_1} \\ \frac{\partial g_2}{\partial\omega_2}, & \frac{\partial g_3}{\partial\omega_2} \end{vmatrix}, \tag{4}\]
\emph{so dass in der That alle drei Functionaldeterminanten auf unsere Formen selbst wieder zurückführen.}

\NFolio{I}{121}\SecHead{\SecMark{1-1-4-s4}{§ 4. Die Perioden des Integrals zweiter Gattung als Functionen von ω₁, ω₂}}{§ 4.}{Die Perioden des Integrals zweiter Gattung als Functionen von \(\omega_1\), \(\omega_2\).}
Bevor wir die Betrachtung des vorigen Paragraphen durch Hereinnahme weiterer, Covarianten bildender Processe fortführen, schalten wir hier eine gleichfalls sehr wichtige Entwicklung ein, welche uns die Perioden \(\eta_1\), \(\eta_2\) als Functionen von \(\omega_1\), \(\omega_2\) kennen lehrt. Die erste der Differentialgleichungen (1) \Go{de-1-1-4-s1}{§ 1} dividieren wir durch \(\Omega_1\) und schreiben zugleich \(\omega\) als unabhängige Variabele:
\[36J(J - 1)\frac{d \log \Omega_1}{d\omega} = \frac{dJ}{d\omega} \left\{3(J + 2) - 2(J - 1)\frac{\mathsf{H}_1}{\Omega_1}\right\}.\]

Hieraus wollen wir \(\eta_1\) berechnen und ersetzen zu dem Ende die normierten Perioden in bekannter Weise durch die ursprünglichen und zugleich \(J\) und \(\frac{dJ}{d\omega}\) durch ihre Ausdrücke in \(g_2\) und \(g_3\):
\[12\pi i \frac{d \log \Omega_1}{\omega_2^2 d\omega} = \frac{g_2^2}{g_3} - 18\frac{g_3}{g_2} - 6\frac{\eta_1}{\omega_1}.\]

Man kann nun die Änderung \(d\omega\) von \(\omega\) dadurch herstellen, dass man \(\omega_2\) allein ändert unter constantem \(\omega_1\). Dabei ist dann
\[\frac{d \log \Omega_1}{d\omega} = -\frac{\omega_2^2}{\omega_1} \frac{\partial}{\partial\omega_2} \log \left(\omega_1 \sqrt{\frac{g_3}{g_2}}\right) = \frac{\omega_2^2}{2\omega_1} \left(\frac{1}{g_2} \frac{\partial g_2}{\partial\omega_2} - \frac{1}{g_3} \frac{\partial g_3}{\partial\omega_2}\right),\]
so dass wir
\[6\pi i \left(\frac{1}{g_2} \frac{\partial g_2}{\partial\omega_2} - \frac{1}{g_3} \frac{\partial g_3}{\partial\omega_2}\right) = \omega_1 \frac{g_2^2}{g_3} - 18\omega_1 \frac{g_3}{g_2} - 6\eta_1 \tag{1}\]
erhalten.

Um den Wert der linken Seite dieser Gleichung noch in anderer Form zu erlangen, lösen wir die Gleichungen (1) \Go{de-1-1-4-s3}{§ 3} paarweise nach \(\omega_1\) auf:
\[\begin{aligned} \omega_1 T(g_2, \log \Delta) = -\frac{36}{\pi i} \omega_1 g_3 &= 12\frac{\partial g_2}{\partial\omega_2} - 4g_2 \frac{\partial \log \Delta}{\partial\omega_2}, \\ \omega_1 T(g_3, \log \Delta) = -\frac{2}{\pi i} \omega_1 g_2^2 &= 12\frac{\partial g_3}{\partial\omega_2} - 6g_3 \frac{\partial \log \Delta}{\partial\omega_2}, \end{aligned}\]
oder anders geschrieben
\[\begin{aligned} 6\pi i \frac{\partial g_2}{\partial\omega_2} &= -18g_3\omega_1 + 2\pi i g_2 \frac{\partial \log \Delta}{\partial\omega_2}, \\ 6\pi i \frac{\partial g_3}{\partial\omega_2} &= -g_2^2\omega_1 + 3\pi i g_3 \frac{\partial \log \Delta}{\partial\omega_2}. \end{aligned}\]

Hieraus ergiebt sich sofort
\[6\pi i \left(\frac{1}{g_2} \frac{\partial g_2}{\partial\omega_2} - \frac{1}{g_3} \frac{\partial g_3}{\partial\omega_2}\right) = \omega_1 \frac{g_2^2}{g_3} - 18\omega_1 \frac{g_3}{g_2} - \pi i \frac{\partial \log \Delta}{\partial\omega_2},\]
so dass der Vergleich mit (1)
\[6\eta_1 = \pi i \frac{\partial \log \Delta}{\partial\omega_2}\] \NFolio{I}{122}liefert. In völlig analoger Weise entwickelt man den Ausdruck für \(\eta_2\) und \emph{hat dadurch als Darstellung der \(\eta_1\), \(\eta_2\) in Abhängigkeit von \(\omega_1\), \(\omega_2\):}
\[6\eta_1 = \pi i \frac{\partial \log \Delta}{\partial\omega_2}, \quad 6\eta_2 = -\pi i \frac{\partial \log \Delta}{\partial\omega_1}\FnM. \tag{2}\]\FnT{Von hier aus gewinnt man durch (1) § 3 sofort die Legendre'sche Relation wieder.}

Auf Grund dieses Ergebnisses wollen wir untersuchen, wie sich \(\eta_1\), \(\eta_2\) ändern, wenn wir \(\omega_1\), \(\omega_2\) einer ihrer ganzzahligen Substitutionen
\[\omega_1' = \alpha\omega_1 + \beta\omega_2, \quad \omega_2' = \gamma\omega_1 + \delta\omega_2 \tag{3}\]
unterwerfen. Möge \(\eta_1\), \(\eta_2\) in \(\eta_1'\), \(\eta_2'\) übergehen, so ist, da doch \(\Delta\) bei Ausführung von (3) unverändert bleibt:
\[6\eta_1' = \pi i \frac{\partial \log \Delta}{\partial\omega_2'}, \quad 6\eta_2' = -\pi i \frac{\partial \log \Delta}{\partial\omega_1'}.\]
Sehen wir jetzt \(\omega_1'\), \(\omega_2'\) als unabhängige Variabele an, so ist
\[\omega_1 = \delta\omega_1' - \beta\omega_2', \quad \omega_2 = -\gamma\omega_1' + \alpha\omega_2',\]
und man hat:
\[6\eta_1' = \pi i \left(\frac{\partial \log \Delta}{\partial\omega_1} \frac{\partial\omega_1}{\partial\omega_2'} + \frac{\partial \log \Delta}{\partial\omega_2} \frac{\partial\omega_2}{\partial\omega_2'}\right)\]
d. i.
\[\eta_1' = \alpha\eta_1 + \beta\eta_2.\]
In derselben Weise findet sich \(\eta_2'\); man hat zusammenfassend:
\[\eta_1' = \alpha\eta_1 + \beta\eta_2, \quad \eta_2' = \gamma\eta_1 + \delta\eta_2. \tag{4}\]
\emph{Die Perioden \(\eta_1\), \(\eta_2\) erfahren bei Anwendung von \((3)\) genau die nämliche Substitution wie die \(\omega_1\), \(\omega_2\), was man dahin ausdrückt, dass man sie mit \(\omega_1\), \(\omega_2\) cogredient nennt}\Fn{Man vgl. auch die Definition der Cogredienz in „Ikos.“ p. 211. Dass übrigens die beiderlei Periodenpaare cogredient sind, wäre von vornherein selbstverständlich gewesen, wenn wir in Kap. 2 statt mit analytischen Entwicklungen mit den Periodenwegen direct gearbeitet hätten. Die Substitutionen der \(\omega_1\), \(\omega_2\) hätten dann nicht eigentlich Eigenschaften von \(\omega_1\), \(\omega_2\) ausgesprochen, sondern vielmehr solche der Periodenwege. Diese aber waren für die \(\eta_i\) gerade die nämlichen wie für \(\omega_i\).}.

\SecHead{\SecMark{1-1-4-s5}{§ 5. Berechnung der Hesse'schen Determinante H(Δ)}}{§ 5.}{Berechnung der Hesse'schen Determinante \(H(\log \Delta)\).}
Als Fortsetzung der Betrachtungen von \Go{de-1-1-4-s4}{§ 4} wollen wir jetzt noch die Hesse'sche Determinante
\[H(\log \Delta) = \begin{vmatrix} \frac{\partial^2 \log \Delta}{\partial\omega_1^2}, & \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2} \\ \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2}, & \frac{\partial^2 \log \Delta}{\partial\omega_2^2} \end{vmatrix}\]
berechnen. Wir gehen zu dem Ende auf (1) \Go{de-1-1-4-s1}{§ 1} zurück:
\NFolio{I}{123}\[\begin{aligned} 24J(J - 1)\frac{d\mathsf{H}_1}{dJ} &= 3J\Omega_1 - 2(J + 2)\mathsf{H}_1, \\ 24J(J - 1)\frac{d\mathsf{H}_2}{dJ} &= 3J\Omega_2 - 2(J + 2)\mathsf{H}_2, \end{aligned}\]
aus welchen Gleichungen wir die zweiten Glieder rechts eliminieren. Es kommt unter Benutzung der Legendre'schen Relation
\[4(J - 1)\frac{d}{dJ}\left(\frac{\mathsf{H}_1}{\mathsf{H}_2}\right) = \frac{\pi i}{\mathsf{H}_2^2}.\]
Macht man hier \(\omega\) zur unabhängigen Variabelen und ersetzt \(J\) und die \(\mathsf{H}_i\) auf Grund der schon gewonnenen Formeln, so ist:
\[\frac{3g_2}{\pi^2} = \left(\frac{\partial \log \Delta}{\omega_2 \partial\omega_1}\right)^2 \frac{d}{d\omega} \left(\frac{\frac{\partial \log \Delta}{\partial\omega_2}}{\frac{\partial \log \Delta}{\partial\omega_1}}\right)\]
die Folge der letzten Gleichung.

Jetzt werde die Änderung \(d\omega\) einerseits durch partielle Änderung von \(\omega_1\), das andere Mal durch ebensolche von \(\omega_2\) hervorgerufen. Dann spaltet sich die letzte Gleichung in die beiden:
\[\begin{aligned} \frac{3g_2\omega_2}{\pi^2} &= -\frac{\partial \log \Delta}{\partial\omega_2} \frac{\partial^2 \log \Delta}{\partial\omega_1^2} + \frac{\partial \log \Delta}{\partial\omega_1} \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2}, \\ \frac{3g_2\omega_1}{\pi^2} &= +\frac{\partial \log \Delta}{\partial\omega_2} \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2} - \frac{\partial \log \Delta}{\partial\omega_1} \frac{\partial^2 \log \Delta}{\partial\omega_2^2}, \end{aligned}\]
woraus nun durch Auflösung etwa nach \(\frac{\partial \log \Delta}{\partial\omega_2}\)
\[-\frac{\partial \log \Delta}{\partial\omega_2} \cdot H(\log \Delta) = \frac{3g_2}{\pi^2} \left(\omega_1 \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2} + \omega_2 \frac{\partial^2 \log \Delta}{\partial\omega_2^2}\right)\]
entspringt. Aber \(\frac{\partial \log \Delta}{\partial\omega_2}\) ist homogen von \((-1)^{\text{ter}}\) Dimension in \(\omega_1\), \(\omega_2\), so dass nach dem Euler'schen Satze die rechts stehende Klammer gerade mit dem Factor \(-\frac{\partial \log \Delta}{\partial\omega_2}\) der linken Seite übereinstimmt. Indem wir durch diesen Betrag heben, kommt:
\[g_2 = \frac{\pi^2}{3} \begin{vmatrix} \frac{\partial^2 \log \Delta}{\partial\omega_1^2}, & \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2} \\ \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2}, & \frac{\partial^2 \log \Delta}{\partial\omega_2^2} \end{vmatrix},\]
so dass auch \(H(\log \Delta)\) wieder eine schon bekannte Form ist.

Als wichtigstes Resultat der letztdurchlaufenen Entwicklungen fassen wir nochmals zusammen: \emph{Von numerischen Factoren abgesehen ist \(g_2\) die Hesse'sche Determinante von \(\log \Delta\), \(g_3\) aber die Functionaldeterminante von \(g_2\) und \(\log \Delta\)}\Fn{Dieser Satz wurde zuerst von \Name{Klein} in einem Briefe an Brioschi über Multiplicatorgleichungen (vom 30. Dec. 1878) ausgesprochen; der betreffende Brief wurde in den Rendiconti del Istituto Lombardo (2. Jan. 1879) und später Math. Ann. Bd. 15 p. 86 gedruckt (Über Multiplicatorgleichungen). Die analytischen Entwicklungen der drei letzten Paragraphen sind zuerst vom Herausgeber durchgeführt.}.

\NFolio{I}{124}\SecHead{\SecMark{1-1-4-s6}{§ 6. Abbildungen, durch ω(J) und ζ(J) vermittelt. Ikosaeder- und Modulgleichung}}{§ 6.}{Abbildungen, durch \(\omega(J)\) und \(\zeta(J)\) vermittelt. Ikosaeder- und Modulgleichung.}
Indem wir nun beginnen, die beiden Functionen \(\omega(J)\) und \(\zeta(J)\) mit einander zu vergleichen, gehen wir zuvörderst nochmals auf die conformen Abbildungen des vorigen Kapitels zurück; denn bereits in diesem Betracht zeigte sich die grösste Analogie zwischen den beiden in Rede stehenden Functionen. \emph{Beide Male, sowohl in der \(\omega\)- wie in der \(\zeta\)-Ebene, war ein von Kreisbogen begrenztes Dreieck conformes Abbild der einzelnen, etwa der positiven Halbebene \(J\).} Die Ecken der Dreiecke waren in beiden Fällen die Bildpunkte von \(J = 1\), 0, \(\infty\); nur dass für das Dreieck der \(\zeta\)-Ebene an diesen Stellen bez. die Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{5}\) stattfanden, während im Dreieck der \(\omega\)-Ebene an den entsprechenden Stellen sich die Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0 einstellten, so dass der dritte Winkel geändert erscheint.

Bei den soeben gekennzeichneten Abbildungen ist aber nur je ein einzelner Zweig der vieldeutigen Functionen \(\zeta(J)\), \(\omega(J)\) zur Verwendung gekommen. Den Übergang zu den Abbildern, wie sie durch die übrigen Zweige entstehen, gab uns beide Male das Gesetz der Symmetrie. Dadurch kam die Teilung der \(\zeta\)-Ebene in 120 Dreiecke zu Tage, während sich in der \(\omega\)-Ebene die reelle Axe als natürliche Grenze für \(J(\omega)\) dem weiteren Fortschritt der Spiegelungen entgegensetzte, nun aber die positive \(\omega\)-Halbebene mit unendlich vielen Dreiecken überdeckt erschien. Hatten wir somit in \(\zeta(J)\) eine 60-wertige algebraische Function ihres Argumentes, \emph{so ist im Gegensatze dazu \(\omega(J)\) unendlich vieldeutig}, ein Umstand, der die Theorie dieser Function zu einer sehr viel beziehungsreicheren macht, als diejenige von \(\zeta(J)\) ist.

In beiden Fällen sind aber die vieldeutigen Functionen solche, \emph{deren inverse Functionen eindeutig sind}. Dabei ist \(J(\zeta)\) eine rationale Function sechzigsten Grades, während \(J(\omega)\) eine eindeutige transcendente Function von \(\omega\) ist, die auf Grund der bei uns gewählten Festsetzungen nur in der positiven \(\omega\)-Halbebene existiert. Wir bezeichnen durch \(R(\zeta)\) den Ausdruck jener rationalen Function sechzigsten Grades von \(\zeta\). Dann haben wir als Gleichung sechzigsten Grades für \(\zeta\) mit dem Parameter \(J\) die \emph{Ikosaedergleichung}:
\[R(\zeta) - J = 0.\] \NFolio{I}{125}Entsprechend sei \(F(\omega)\) der Ausdruck der fraglichen transcendenten Function von \(\omega\) (den wir im folgenden Kapitel thatsächlich herstellen), \emph{so bilden wir für \(\omega\) die transcendente Gleichung mit dem Parameter \(J\)}:
\[F(\omega) - J = 0\]
und stellen diese als \emph{„Modulgleichung“} der Ikosaedergleichung parallel. An diese beiden Gleichungen knüpfen wir nun die Fortsetzung unseres Vergleiches an.

\SecHead{\SecMark{1-1-4-s7}{§ 7. Formentheoretischer Vergleich der Ikosaeder- und der Modulgleichung}}{§ 7.}{Formentheoretischer Vergleich der Ikosaeder- und der Modulgleichung.}
Die Ikosaedergleichung bekam in „Ikos.“ I Kap. 2 die Gestalt:
\[J : J - 1 : 1 = H^3(\zeta_1, \zeta_2) : - T^2(\zeta_1, \zeta_2) : 1728 f^5(\zeta_1, \zeta_2). \tag{1}\]
Es waren dabei \(f\), \(H\), \(T\) die drei \emph{Ikosaederformen}, die wir in nicht-homogener Form \Go{de-f-I-105}{p. 105} reproduciert haben. Diese Formen stellen ganze rationale homogene Functionen der Variabelen \(\zeta_1\), \(\zeta_2\) dar, in welche \(\zeta = \frac{\zeta_1}{\zeta_2}\) gespalten wurde. Die Ikosaederformen hatten die Eigenschaft, unverändert zu bleiben, wenn \(\zeta_1\), \(\zeta_2\) einer der 120 homogenen Ikosaedersubstitutionen von der Determinante 1 unterworfen wurden. Zwischen den drei Ikosaederformen bestanden neben der selbstverständlichen Relation
\[1728 f^5 = T^2 + H^3 \tag{2}\]
überdies noch die beiden anderen:
\[\begin{gathered} H(\zeta_1, \zeta_2) = \frac{1}{121} \begin{vmatrix} \frac{\partial^2 f}{\partial \zeta_1^2}, & \frac{\partial^2 f}{\partial \zeta_1 \partial \zeta_2} \\ \frac{\partial^2 f}{\partial \zeta_1 \partial \zeta_2}, & \frac{\partial^2 f}{\partial \zeta_2^2} \end{vmatrix}, \\ T(\zeta_1, \zeta_2) = - \frac{1}{20} \begin{vmatrix} \frac{\partial f}{\partial \zeta_1}, & \frac{\partial f}{\partial \zeta_2} \\ \frac{\partial H}{\partial \zeta_1}, & \frac{\partial H}{\partial \zeta_2} \end{vmatrix}, \end{gathered} \tag{3}\]
was man alles in Kap. 2 von „Ikos.“ I nachsehen kann.

Auf der anderen Seite kennen wir, der Gleichung (1) entsprechend, als Gestalt der Modulgleichung:
\[J : J - 1 : 1 = g_2^3(\omega_1, \omega_2) : 27 g_3^2(\omega_1, \omega_2) : \Delta(\omega_1, \omega_2), \tag{4}\]
wo nun \(g_2\), \(g_3\), \(\Delta\) die in \Go{de-1-1-4-s2}{§ 2} betrachteten eindeutigen homogenen Functionen von \(\omega_1\), \(\omega_2\) sind, die wir fortan als \emph{„Modulformen“} den Ikosaederformen gegenüberstellen. Dabei ist die Fundamentaleigenschaft \NFolio{I}{126}dieser Modulformen, dass sie ihren Wert nicht ändern bei Anwendung ganzzahliger linearer Substitutionen der Determinante 1 auf die Variabelen \(\omega_1\), \(\omega_2\), Substitutionen, die wir den Ikosaedersubstitutionen entsprechend als \emph{die homogenen Modulsubstitutionen} bezeichnen werden.

Zwischen den Modulformen bestehen ausser der selbstverständlichen Relation
\[g_2^3 - 27 g_3^2 = \Delta,\]
die (2) entspricht, noch eine Reihe weiterer, die in den voraufgehenden Paragraphen gewonnen wurden. Unter ihnen ziehen wir als (3) analog gebildet insonderheit diese heran
\[\begin{gathered} g_2(\omega_1, \omega_2) = \frac{\pi^2}{3} \begin{vmatrix} \frac{\partial^2 \log \Delta}{\partial \omega_1^2}, & \frac{\partial^2 \log \Delta}{\partial \omega_1 \partial \omega_2} \\ \frac{\partial^2 \log \Delta}{\partial \omega_1 \partial \omega_2}, & \frac{\partial^2 \log \Delta}{\partial \omega_2^2} \end{vmatrix}, \\ g_3(\omega_1, \omega_2) = - \frac{\pi i}{36} \begin{vmatrix} \frac{\partial g_2}{\partial \omega_1}, & \frac{\partial g_2}{\partial \omega_2} \\ \frac{\partial \log \Delta}{\partial \omega_1}, & \frac{\partial \log \Delta}{\partial \omega_2} \end{vmatrix}. \end{gathered} \tag{5}\]

Wie man sieht, würde die Analogie hier eine durchgängige sein, brächte nicht doch das dritte Glied auf der rechten Seite der Modulgleichung eine Abweichung. Inzwischen ist auch diese nur scheinbar, wie folgende Überlegung zeigt. Die Ikosaederformen tragen in (1) solche Potenzexponenten, welche je mit der halben Anzahl der ihre Verschwindungsstellen umkränzenden Dreiecke übereinstimmen, oder welche, kurz gesagt, mit den Zahlen \(\nu\) in
\[\zeta(J) = s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right)\]
identisch sind. Für die Modulgleichung, bei welcher wir diese Verhältnisse sogleich noch weiter verfolgen, sollte man aus
\[\omega(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{\infty}, J\right)\text{\Sic{k343}}\]
nach Analogie schliessen, dass in (4) rechter Hand die Exponenten 3, 2, \(\infty\) sich zeigen müssten, was doch nur für die beiden ersten Glieder der Proportion zutrifft. Inzwischen hindert nichts die Modulgleichung in der Form zu schreiben:
\[J : J - 1 : 1 = g_2^3 : 27 g_3^2 : \left(1 + \frac{\log \Delta}{n}\right)^n_{(\lim n = \infty)}, \tag{6}\]
und in der That erreichen wir dergestalt durchgängiges Entsprechen mit der Ikosaedergleichung. \emph{Wirklich ist es ja auch, wenn wir \((3)\) und} \NFolio{I}{127}\emph{\((5)\) vergleichen, gar nicht \(\Delta\), welches der Ikosaederform \(f\) entspricht, sondern vielmehr \(\log \Delta\).} Auf die Weise haben wir zugleich eine Begründung für die bereits in \Go{de-1-1-4-s3}{§ 3} zu Tage getretene Erscheinung, dass unsere Formeln beim Gebrauch von \(\log \Delta\) an Stelle von \(\Delta\) einfacher ausfielen.

\SecHead{\SecMark{1-1-4-s8}{§ 8. Weiterer Vergleich der Ikosaeder- und Modulformen}}{§ 8.}{Weiterer Vergleich der Ikosaeder- und Modulformen.}
Wir führen den Vergleich der beiderseitigen Formen noch um einige Schritte weiter aus und ziehen dabei insonderheit die Art des Verschwindens der Ikosaederformen in Betracht\Fn{Das Nähere darüber ist in „Ikos.“ I Kap. 2 § 13 entwickelt.}. Die Form \(H(\zeta_1, \zeta_2)\) verschwand je \emph{einfach} in den zwanzig Seitenmitten des Ikosaeders, welche von je sechs Dreiecken der Teilung umlagert waren. Es entspricht dem \(H\) jetzt die Modulform \(g_2(\omega_1, \omega_2)\), für welche wir die Darstellung kennen:
\[\omega_2^4 g_2 = \left(\frac{dJ}{d\omega}\right)^2 \frac{\pi^2}{3J(1 - J)}. \tag{1}\]
Auf Grund derselben wollen wir die Nullstellen von \(g_2\) in der \(\omega\)-Halbebene bestimmen.

Der Ausdruck (1) zeigt, dass bei endlich und nicht verschwindend gedachtem \(\omega_2\) die Form \(g_2\) jedenfalls für alle solche Stellen der positiven \(\omega\)-Halbebene endlich und von Null verschieden ist, die nicht Dreiecksecken der „Modulteilung“ (\Go{de-fig-1-036}{Fig. 36}) darstellen. Aber in den drei Arten solcher Ecken bedarf \(g_2\) der besonderen Untersuchung.

Hier bereiten die Ecken mit verschwindender Winkelgrösse einige Schwierigkeit, weil sich jedes Dreieck der Teilung mit der so gemeinten Spitze an die reelle Axe heranzieht (cf. \Go{de-fig-1-036}{Fig. 36}), die doch gleichmässig wie für \(J\) auch für die Modulformen eine ununterbrochene Folge wesentlich singulärer Punkte darbietet. \emph{Wir können aber gleichwohl auch in einem solchen Punkte noch von einem bestimmten Werte von \(g_2\) reden, insofern wir uns nämlich jenem Punkte ein für alle Mal auf bestimmter Bahn nähern wollen} (vorausgesetzt natürlich, dass \(g_2\) bei dieser Annäherung einem bestimmten Grenzwerte zustrebt). Nähern wir uns z. B. dem wesentlich singulären Punkte \(\omega = \infty\) auf der imaginären Axe der positiven \(\omega\)-Halbebene, so gilt nach dem Schlussparagraphen des vorigen Kapitels annähernd:
\[\log J + 3 \log 12 = - 2\pi i \omega.\]
Demgemäss wird in der Grenze
\[\omega_2^4 g_2 = - \left(\frac{d \log J}{d\omega}\right)^2 \frac{\pi^2 J}{3(J - 1)} = \frac{4\pi^4}{3}, \tag{2}\] \NFolio{I}{128}\emph{so dass bei diesem Grenzübergang \(\omega_2^4 g_2\) endlich und von Null verschieden bleibt.}

Bei unserer eben geschehenen Annäherung haben wir uns auf der Seite eines Dreiecks der Teilung der \(\omega\)-Halbebene bewegt. Da aber alle Dreiecke dieser Teilung kreisverwandt sind, so können wir zu jeder auf der reellen Axe gelegenen Dreiecksspitze auf einer der oben gedachten kreisverwandten Bahn gelangen und finden dann \emph{mit Rücksicht auf das invariante Verhalten von \(g_2\) gegenüber den Modulsubstitutionen in der so erreichten Spitze für diese Form denselben Charakter wie bei \(\omega = i\infty\).}

Sehr viel einfacher gestaltet sich die Überlegung für die beiden anderen Arten von Ecken. Stossen im Punkte \(\omega_0\) vier Dreiecke der Teilung zusammen, so ist dort unter endlicher, von Null verschiedener Constanten \(a\) in erster Annäherung\Fn{Inversion von (1) \Go{de-f-I-100}{pag. 100}.}
\[J - 1 = a(\omega - \omega_0)^2 + \cdots,\]
woraus sich nach (1) berechnet
\[\omega_2^4 g_2 = - \frac{4a\pi^2}{3} + \cdots \tag{3}\]
Endlich mögen im Punkte \(\omega_0'\) sechs Dreiecke zusammenstossen, so gilt dort
\[J = a'(\omega - \omega_0')^3 + \cdots\]
und also wird
\[\omega_2^4 g_2 = 3a'\pi^2(\omega - \omega_0') + \cdots \tag{4}\]

Wir finden so den Satz: \emph{Die Modulform \(g_2\) ist im Innern der positiven \(\omega\)-Halbebene bei endlichen Werten der \(\omega_1\), \(\omega_2\) durchaus endlich und besitzt dortselbst unendlich viele einfache algebraische Nullpunkte, nämlich alle die Stellen, die von je sechs Dreiecken der Teilung umlagert sind.}

Vermöge der Gleichung
\[27 g_3^2 = g_2^3 \cdot \frac{J - 1}{J}\]
\emph{dehnen wir jetzt diesen Satz sofort auf \(g_3\) aus}, nur dass die \emph{einfachen} Nullstellen dieser Form in den Ecken der Teilung liegen, die von je \emph{vier} Dreiecken umringt sind.

Schliesslich ist \(\Delta = \frac{g_2^3}{J}\) eben infolge dieser Gestalt \emph{im Innern der \(\omega\)-Halbebene bei endlichen \(\omega_1\), \(\omega_2\) allenthalben endlich und von Null verschieden}, und es erweist sich \(\omega_2^{12}\Delta\) bei der oben zu Grunde gelegten Annäherung an eine Spitze der Teilung mit \(J^{-1}\) proportional:
\NFolio{I}{129}\[\left(\frac{\omega_2}{2\pi}\right)^{12} \Delta = \frac{1}{1728 \cdot J} = e^{2\pi i \omega}, \tag{5}\]
\emph{so dass \(\Delta\) dort in demselben Grade verschwindet, wie \(J\) unendlich wird.}

Man erkennt in diesen Resultaten immer die entsprechenden Sätze über das Verschwinden der Ikosaederformen \(H\), \(T\), \(f\) wieder, wobei freilich die Analogie durch den Umstand getrübt wird, dass sich die Dreiecke der Modulteilung mit ihren Spitzen an die natürliche Grenze heranziehen. Diese Complication fällt bei den \(s\)-Functionen
\[s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right)\]
mit durchgehends endlichen \(\nu\) hinweg, und wir bemerken bei dieser Gelegenheit nebenher, dass man die zuletzt gegebenen Entwicklungen ohne Ausnahme auf jede solche \(s\)-Function ausdehnen kann. In der That sind von \Name{Halphen}\Fn{Cf. Comptes Rendus t. 92 (1881, I) p. 856.} für jeden Fall jeweils drei Functionen aufgestellt worden, welche insofern unseren hier discutierten Formentripeln parallel gehen, als die einzelne derselben nur je einfach in der einen Art von Ecken der bezüglichen Teilung verschwindet.

Am glattesten führen sich diese Untersuchungen durch, wenn man, den homogenen \(\omega_1\), \(\omega_2\) entsprechend, \(s\) als den Quotienten zweier Grössen \(s_1\), \(s_2\) auffasst und nun mit den Variabelen \(s_1\), \(s_2\) operiert. Der Differentiationsprocess des \Go{de-1-1-4-s2}{§ 2} ergiebt dann \(\frac{dJ}{s_2^2 ds}\) als Form \((-2)^{\text{ter}}\) Dimension, welche genau die Rolle übernimmt, die oben \(\frac{dJ}{\omega_2^2 d\omega}\) spielte. Wir erwähnen dabei noch als allgemeinen Satz, \emph{dass sich \(J\) als Quotient zweier Formen der Dimension}
\[\frac{2}{\frac{1}{\nu_1} + \frac{1}{\nu_2} + \frac{1}{\nu_3} - 1}\]
\emph{darstellt}, und in der That ist für \(\zeta\) bez. \(\omega\)
\[\frac{2}{\frac{1}{2} + \frac{1}{3} + \frac{1}{5} - 1} = 60, \quad \frac{2}{\frac{1}{2} + \frac{1}{3} + \frac{1}{\infty} - 1} = - 12\]
in Übereinstimmung mit der bekannten Gestalt der Ikosaeder- bez. Modulgleichung.

Wir müssen leider darauf verzichten, diesen interessanten Vergleichspunkten noch weiter nachzugehen.

\NFolio{I}{130}\SecHead{\SecMark{1-1-4-s9}{§ 9. Analogie in der functionentheoretischen Behandlung der beiderseitigen Formenprobleme}}{§ 9.}{Analogie in der functionentheoretischen Behandlung der beiderseitigen Formenprobleme.}
In „Ikos.“ I Kap. 3 wurde als Fundamentalaufgabe der weiteren Theorie diese aufgestellt: \emph{Es ist der Wert von \(J\) numerisch gegeben, man verlangt aus der Ikosaedergleichung die zugehörigen Lösungen \(\zeta\) zu bestimmen.} Diese Aufgabe konnte dann auch in formentheoretische Gestalt umgesetzt werden, wo sie als \emph{Formenproblem} in nachstehender Weise zu fixieren war: \emph{Gegeben sind die numerischen Werte der Ikosaederformen, ihrer Relation \((2)\) § \(7\) entsprechend, man verlangt daraus die zugehörigen Lösungssysteme \(\zeta_1\), \(\zeta_2\) zu bestimmen.}

Diese Aufgabe sprechen wir sofort auch für die Modulgleichung aus. \emph{Das eine Mal ist \(J\) gegeben und die zugehörigen Lösungen \(\omega\) der Modulgleichung sind gesucht; beim entsprechenden Formenproblem haben wir die Modulformen \(g_2\), \(g_3\), \(\Delta\), ihrer Relation \(g_2^3 - 27 g_3^2 = \Delta\) entsprechend, als gegeben anzusehen und suchen die zugehörigen Lösungssysteme \(\omega_1\), \(\omega_2\).}

Die Ikosaederaufgabe wurde im weiteren Verlauf des eben citierten Kap. 3 mit functionentheoretischen Hülfsmitteln in Discussion gezogen. Da galt es zuvörderst, eine \emph{Reduction des Formenproblems} vorzunehmen, darin bestehend, dass man \(\zeta_1\), \(\zeta_2\) nicht direct in Abhängigkeit von den \(f\), \(H\), \(T\) des Ikosaeders untersucht, vielmehr an Stelle dieser drei Grössen zwei andere setzt. Das war einerseits die Form zweiter Dimension
\[X(\zeta_1, \zeta_2) = \frac{H \cdot f}{T}\]
und zweitens \(J\) selbst. In der That konnten \(f\), \(H\), \(T\) in \(X\) und \(J\) rational dargestellt werden\Fn{„Ikos.“ p. 66 Formel (16).}, und nun war die Abhängigkeit der \(\zeta_1\), \(\zeta_2\) von \(X\) so einfach, dass sie sich direct mit \(\sqrt{X}\) proportional erwiesen. Demgemäss waren \(\zeta_1 X^{-\frac{1}{2}}\), \(\zeta_2 X^{-\frac{1}{2}}\) Functionen von \(J\) allein, für deren Studium des weiteren die Thatsache massgeblich wurde, dass sie Lösungen einer linearen homogenen Differentialgleichung zweiter Ordnung waren, von der aus wir zu convergenten Potenzreihen etc. gelangen konnten.

Man wird bei dieser kurzen Skizze sich sofort aller analogen Sätze aus dem vorletzten Kapitel erinnern, das in der That die functionentheoretische Discussion unserer „Modulaufgabe“ in einer Gestalt darstellt, die den bezüglichen Ikosaederentwicklungen in allen wesentlichen Punkten gleicht. So hatten wir, um nur einen Punkt \NFolio{I}{131}herauszugreifen, auch oben eine Reduction des auf die \(\omega_i\) bezüglichen Formenproblems vorgenommen, indem wir \(\omega_1\), \(\omega_2\) statt auf \(g_2\), \(g_3\), \(\Delta\) vielmehr auf \(J\) und
\[X = \frac{g_2}{g_3}\]
als unabhängige Variabele bezogen. Dabei erweist sich jetzt nachträglich dieses \(X\) genau analog dem \(X\) des Ikosaeders als eindeutig und homogen von zweiter Dimension in \(\omega_1\), \(\omega_2\). Die Modulformen selbst aber stellen sich durch \(X\) und \(J\) in der rationalen Gestalt dar:
\[g_2 = \frac{3^3 J}{X^2(J - 1)}, \quad g_3 = \frac{3^3 J}{X^3(J - 1)}, \quad \Delta = \frac{3^9 J^2}{X^6(J - 1)^3}.\]
Im übrigen haben wir ja auch schon oben in Kap. 2 wiederholt auf die entsprechenden Entwicklungen in „Ikos.“ Bezug genommen.

\SecHead{\SecMark{1-1-4-s10}{§ 10. Über algebraische Gleichungen mit einem variabelen Parameter}}{§ 10.}{Über algebraische Gleichungen mit einem variabelen Parameter.}
Überaus folgenreich wird es, wenn wir nunmehr den Vergleich der beiden oft genannten Gleichungen auch für das Gebiet der Galois'schen Theorie durchführen\Fn{Wir müssen hierbei die grundlegenden Erörterungen in „Ikos.“ I Kap. 4 als bekannt voraussetzen.}. Es bedarf dabei jedoch einer vorläufigen Untersuchung, in welchem Sinne die Begriffsbestimmungen der genannten Theorie von den algebraischen Gleichungen, auf die sie sich zunächst bezieht, auf die transcendente Modulgleichung übertragen werden können. In erster Linie handelt es sich in dieser Hinsicht um die Begriffe des \emph{Rational-Bekanntseins} und der \emph{Gruppe der Gleichung}, wobei wir vorab auf deren zwiefache Bedeutung für solche Gleichungen aufmerksam machen müssen, die neben constanten Coefficienten noch \emph{variabele Parameter} enthalten. Wir mögen uns auf den Fall beschränken, dass nur ein solcher Parameter vorliegt. In der That besitzen ja unsere beiden Gleichungen nur einen veränderlichen Parameter, die Grösse \(J\).

Der Rationalitätsbereich einer gerade vorliegenden „algebraischen“ Gleichung dieser Art wird, abgesehen von etwaigen numerischen Grössen, jedenfalls noch den Parameter enthalten. Demgemäss muss eine rational-bekannte Grösse, wofern sie nicht constant ist, den variabelen Parameter in rationaler Weise enthalten. Und hier ist es nun, wo die in der freien Veränderlichkeit begründete Sonderstellung des Parameters gegenüber constanten Grössen eine verschiedenartige Festlegung des Wortes Rationalitätsbereich zur Folge hat. Entweder man lässt es mit der Forderung, den Parameter rational zu enthalten, genug sein \NFolio{I}{132}und erklärt für \emph{rational-bekannt jede im Sinne der Functionentheorie rationale Function des Parameters, gleichviel ob numerische Irrationalitäten im Ausdruck dieser Function enthalten sind oder nicht;} oder aber man nennt rational-bekannt eine rationale Function des Parameters nur dann, wenn deren Coefficienten \emph{in arithmetischer Hinsicht rational aus einem ganz bestimmten Kreise numerisch gegebener Zahlen zusammengesetzt} sind, welche letztere dann im Verein mit dem Parameter den \emph{Rationalitätsbereich} darstellen. Wir nennen den ersten Standpunkt seiner Natur nach den \emph{functionentheoretischen}, letzteren, welcher der umfassendere ist, den \emph{arithmetischen}.

Diese Unterscheidung wird bei Aufstellung der Gruppe der Gleichung fundamental. Im ersten Falle bewegen wir uns ausschliesslich im Gebiet der algebraischen \emph{Functionen}. Wir werden, wofern unsere Gleichung vom \(n^{\text{ten}}\) Grade ist, über der complexen Ebene des Parameters eine zugehörige \(n\)-blättrige Riemann'sche Fläche construieren. Ein Wert des Parameters bedeutet dann im allgemeinen \(n\) getrennte, über einander liegende Punkte dieser Fläche, welche die Träger der \(n\) zugehörigen Wurzeln unserer Gleichung sind. In einfachster Weise können wir hier angeben, welches die Gruppe der Gleichung für den functionentheoretischen Standpunkt sein wird.

Wir denken zu dem Zwecke die zu jenem Werte des Parameters gehörigen Wurzeln in eine erste Anordnung gebracht. Sodann lassen wir den Parameter \emph{in seiner complexen Ebene} von jenem fixierten Punkte aus eine geschlossene Bahn zu ihm zurück beschreiben, die jedoch die Verzweigungsstellen der gedachten Fläche meiden soll. Bei Durchlaufung dieser Bahn haben sich die \(n\) Wurzeln in durchaus eindeutiger Weise geändert und werden von der Reihenfolge abgesehen wieder dasselbe Wertsystem wie am Anfang darstellen. Aber gerade die solchergestalt erzielte Permutation der Wurzeln aus der ersten Anordnung in die zweite ziehen wir heran und wollen alle durch solche geschlossene Wege des Parameters überhaupt zu gewinnenden Permutationen sammeln. \emph{Sie werden eine Permutationsgruppe bilden müssen, und diese ist in dem hier gemeinten functionentheoretischen Sinne die gesuchte Gruppe der Gleichung}\Fn{Nach \Name{Camille Jordan} nennt man diese Gruppe die \Sp{Monodromiegruppe} der vorgelegten Gleichung (man vgl. C. \Name{Jordan}'s Traité des substitutions et des équations algébriques, Paris 1870, p. 277). Diese Gruppe ist übrigens bereits sehr viel früher von \Name{Hermite} u. a. gelegentlich in Betracht gezogen worden.}. In der That wird jede rationale Function der Wurzeln, die ihren Wert nicht ändert, wenn man den Parameter über einen beliebigen geschlossenen Weg beschriebener Art führt, eine rationale Function des Parameters darstellen.

\NFolio{I}{133}Wollen wir jetzt den arithmetischen Standpunkt einnehmen, so ist selbstverständlich das Erste, dass wir nur solche rationale Verbindungen der Wurzeln in Betracht ziehen, welche auch numerisch rational sind. Gesetzt nun, eine solche Function hinge nach den erforderlichen Umsetzungen rational von dem Parameter ab, so muss man doch immer der Möglichkeit Raum geben, dass dieselbe in der so gewonnenen Gestalt noch \emph{numerische Irrationalitäten} enthalten kann, deren Eigenart im Einzelfall durch die Natur der Gleichung bestimmt sein wird. Sind diese Irrationalitäten noch nicht adjungiert, so haben wir für den arithmetischen Standpunkt in der obbeschriebenen Gruppe noch nicht die Galois'sche Gruppe der Gleichung vor uns. \emph{Diese letztere wird vielmehr umfassender sein und jene als Untergruppe in sich enthalten.}

Sind dagegen die in Rede stehenden Irrationalitäten adjungiert, so wird der arithmetische Standpunkt insofern auf den functionentheoretischen zurücksinken, \emph{als dann die in beiden Fällen in Betracht kommenden Gruppen identisch werden}\Fn{Man verfolge diese Verhältnisse insbesondere an der Ikosaedergleichung (vgl. namentlich „Ikos.“ I Kap. 4 § 5), wo die beiderlei Gruppen solche der 60\textsuperscript{sten} bez. 240\textsuperscript{sten} Ordnung sind, während die letztere auf die erstere nach Adjunction von \(e^{\frac{2i\pi}{5}}\) zurücksinkt.}. Immer bleibt es uns aber für den allein functionentheoretischen Standpunkt unbenommen, schon in die rationalen Functionen, die wir aus den Wurzeln zusammensetzen, numerische Irrationalitäten irgend welcher Art aufzunehmen.

\SecHead{\SecMark{1-1-4-s11}{§ 11. Übertragung algebraischer Begriffe auf transcendente Gleichungen}}{§ 11.}{Übertragung algebraischer Begriffe auf transcendente Gleichungen.}
Versuchen wir nunmehr die angedeuteten Überlegungen für eine einen Parameter enthaltende transcendente Gleichung durchzuführen, wie eine solche z. B. unsere Modulgleichung ist, so ergiebt sich zunächst eine völlig zwanglose Ausdehnung des functionentheoretischen Standpunkts auf diesen Fall. Nichts hindert, über der complexen Ebene des Parameters die freilich \(\infty\)-blättrige Riemann'sche Fläche construiert zu denken, welche der transcendenten Gleichung zugehört\Fn{Vgl. oben Kap. 2 \Go{de-1-1-2-s15}{§ 15}.}. Gerade wie oben lassen wir jetzt den Parameter in seiner Ebene geschlossene Wege beschreiben und gewinnen durch jeden derselben eine völlig bestimmt charakterisierte Permutation der Wurzeln, wobei freilich jetzt die Anzahl dieser verschiedenen so erzielbaren Permutationen, wie leicht ersichtlich, über alle Grenzen wachsen muss. \NFolio{I}{134}\emph{Immer bilden sie doch eine durchaus fest charakterisierte Permutationsgruppe unendlich hoher Ordnung, und diese wird die Gruppe unserer Gleichung sein}\Fn{Diese Gruppe werden wir sogleich bei der Modulgleichung in einer durchaus zugänglichen Form wieder finden.}.

Vereinen wir jetzt die unendlich vielen Wurzeln unserer Gleichung in convergente Processe und nehmen dabei jede einzelne Wurzel in functionentheoretisch rationaler Weise auf\Fn{Wir bemerken, dass in \Name{Poincaré}'s Behandlung der Functionen mit unendlichen Gruppen linearer Transformationen in sich derartige Verbindungen unendlich vieler Wurzeln eine principielle Rolle spielen.}. Sei ferner der Wert einer derartigen Verbindung der Wurzeln unveränderlich gegenüber den Permutationen der eben definierten Gruppe; \emph{ersichtlich ist dann und nur dann diese Function der Wurzeln eine eindeutige Function des Parameters.} Als solche aber wird sie für bekannt gelten, indem wir in der That an Stelle der rationalen Functionen unter Anpassung an die Verhältnisse hier überhaupt \emph{die eindeutigen Functionen des Parameters für rational-bekannt oder, besser gesagt, für bekannt erklären.}

Versuchen wir jetzt der Betrachtung noch die arithmetische Verschärfung zu geben, so werden wir von vornherein in die convergenten Processe die einzelne Wurzel auch numerisch rational einführen. Aber man muss beachten, dass gleichwohl mit der Zulassung „unendlicher“ Processe principiell der Unterschied zwischen numerisch Rationalem und Irrationalem verwischt wird. In der That möge man, um auf diese Verhältnisse etwas näher einzugehen, sich eine Function der Wurzeln von geforderter Eigenschaft in \(f = r_0 + r_1 + r_2 + \cdots\) gebildet haben, wobei also das einzelne Glied dieser, als absolut convergent vorausgesetzten Entwicklung von \(f\) eine functionentheoretisch und arithmetisch rational gebaute Function einer oder auch einiger Wurzeln unserer transcendenten Gleichung ist. Diese Function \(f\) der Wurzeln soll zudem so gebildet sein, dass sie unverändert bleibt bei allen Permutationen der Wurzeln, die eine bestimmte, noch nicht näher definierte Gruppe \(G\) bilden; die so gewonnene Function \(f\) wird uns dann als bekannt gelten. Ist ferner \(\alpha\) eine ganz willkürlich gewählte numerische Irrationalität, so können wir dieselbe bekanntermassen in eine absolut convergente Reihe \(\alpha = a_0 + a_1 + a_2 + \cdots\) rationaler Zahlen \(a_0\), \(a_1 \cdots\) entwickeln. Wir denken uns jetzt, wofern die oben durch \(f\) bezeichnete Reihe mehrfach unendlich ist, an erster Stelle solche Glieder \(r_0\), \(r_1\), \(r_2 \cdots\) angeordnet, die für sich genommen eine einfach unendliche Reihe bilden. Diesen Gliedern wollen wir dann, um mit festen Vorstellungen zu thun \NFolio{I}{135}zu haben, die entsprechenden Glieder der für \(\alpha\) angegebenen Entwicklung hinzufügen und haben nun in
\[f' = (a_0 + r_0) + (a_1 + r_1) + (a_2 + r_2) + \cdots\]
eine neue Function der Wurzeln, die alle hier in Betracht kommenden Eigenschaften von \(f\) gleichfalls besitzt. Aber nun gilt mit \(f\) und \(f'\) eo ipso auch die Differenz \(f' - f = \alpha\) für bekannt; es ist also von vornherein jede beliebige numerische Irrationalität \(\alpha\) als bekannt anzusehen, und wir können dieserhalb nur eine solche Gruppe \(G\) unserer Gleichung bilden, welche dem functionentheoretischen Standpunkt entspricht. Wir haben demgemäss das Resultat: \emph{Bei transcendenten Gleichungen mit einem Parameter bleibt der functionentheoretische Standpunkt wesentlich unverändert bestehen, während der arithmetische principiell in Wegfall kommt.}

Wir handeln endlich noch unter Festhaltung allein des functionentheoretischen Standpunktes von einem weiteren sehr wichtigen Begriffe der Algebra, nämlich dem der \emph{Irreducibilität}. Die Ikosaedergleichung ist functionentheoretisch irreducibel, insofern ihre linke Seite, wenn wir sie in der Form einer rationalen ganzen Function von \(\zeta\) und \(J\) schreiben
\[G_1(\zeta) - JG_2(\zeta) = 0,\]
sich nicht in das Product zweier eben solchen Functionen spalten lässt. Aber das ist nur die äussere Erscheinung der Thatsache, dass die bezügliche 60-blättrige Fläche über der \(J\)-Ebene zusammenhängend ist und nicht in getrennte Stücke zerfällt, oder, was dasselbe sagt, dass wir durch geschlossene Wege des \(J\) in seiner Ebene jede Wurzel \(\zeta\) stetig in jede andere überführen können, oder endlich, um es noch anders auszudrücken, dass die Monodromiegruppe der Ikosaedergleichung transitiv ist. Wir werden sofort sagen: \emph{Auch die Modulgleichung ist irreducibel}, wie denn in der That die ihr zugehörige unendlich-blättrige Fläche über der \(J\)-Ebene, bez. die Gebietsteilung in der Halbebene \(\omega\) vermöge der von uns von vornherein eingeführten Definitionen notwendig je ein untrennbares Ganze bilden.

\SecHead{\SecMark{1-1-4-s12}{§ 12. Gruppentheoretischer Vergleich der Ikosaeder- und Modulgleichung}}{§ 12.}{Gruppentheoretischer Vergleich der Ikosaeder- und Modulgleichung.}
Bei der Behandlung der Ikosaedergleichung, wie dieselbe in den „Vorlesungen“ vorliegt, wird die arithmetische Seite des Problems nur einmal ganz vorübergehend\Fn{Am Schluss von \Go{de-1-1-4-s5}{§ 5} in I Kap. 4.} in Betracht gezogen. Der herrschende \NFolio{I}{136}Standpunkt ist durchaus der functionentheoretische, d. i. gerade der, welchen wir auch gegenüber der Modulgleichung einnehmen können. In der That findet denn auch hier wieder völlige Analogie zwischen beiden Gleichungen statt. Erinnern wir uns zuvörderst kurz an die bezüglichen Verhältnisse, wie sie sich beim Ikosaeder gestalten.

Die Ikosaedergleichung hatte eine Gruppe sechzigster Ordnung, deren bündigste Form wir in der Gruppe der sechzig Ikosaedersubstitutionen fanden\Fn{Die Formenprobleme bleiben im Texte zuvörderst ausser Betracht.}. Bezeichnen wir dieselben kurz durch \(S_0(\zeta) = \zeta\), \(S_1(\zeta) \cdots S_{59}(\zeta)\), so ist die Gruppeneigenschaft dieser sechzig Substitutionen ausgedrückt durch
\[S_k(S_i(\zeta)) = S_l(\zeta),\]
was wir kurz in symbolischer Form schreiben wollen:
\[S_k S_i = S_l.\]
In dieser Substitutionsgruppe hatten wir nun freilich nicht den sonst gewohnten Ausdruck für die Gruppe einer Gleichung, die man doch in der Regel als Permutationsgruppe aufstellt. Aber es gelang leicht, den Übergang zu dieser letzteren Form zu finden. Bezeichnet \(\zeta\) eine Wurzel, so sind die sämtlichen Wurzeln durch
\[\zeta, \quad S_1(\zeta), \quad S_2(\zeta), \cdots S_{59}(\zeta) \tag{1}\]
dargestellt, wodurch zugleich eine bestimmte Reihenfolge unter ihnen festgesetzt ist. Wir ordnen die Folge (1) jetzt in
\[S_i(\zeta), \quad S_1 S_i(\zeta), \cdots S_{59} S_i(\zeta) \tag{2}\]
um, wobei \(S_i\) eine der sechzig Substitutionen ist, und haben dergestalt sechzig verschiedene Permutationen von (1) in (2) gewonnen, welche die Gruppe in gewohnter Form darstellen.

In der That konnten die beiderlei Gruppen holoedrisch isomorph auf einander bezogen werden, wenn man der Permutation von (1) in (2) die zu \(S_i\) inverse Substitution \(S_i^{-1}\) entsprechend setzte. Wenn man nämlich nach \(S_i\) jetzt \(S_k\) auf (2) anwendet, so erhalten wir als Resultat der Anwendung beider Operationen in dieser bestimmten Reihenfolge die Permutation von (1) in
\[S_i S_k(\zeta), \quad S_1(S_i S_k(\zeta)), \cdots S_{59}(S_i S_k(\zeta)). \tag{3}\]
Üben wir auf der anderen Seite auf \(\zeta\) zuerst \(S_i^{-1}\) und dann \(S_k^{-1}\) aus, so kommt als Resultat die Substitution
\[S_k^{-1}(S_i^{-1}(\zeta)) = (S_i S_k)^{-1}(\zeta),\]
welche der durch (3) angezeigten Permutation in demselben Sinne zugeordnet ist, wie \(S_i^{-1}\) der durch (2) gegebenen.

\NFolio{I}{137}Alle diese Betrachtungen übertragen sich jetzt sofort auf die Modulgleichung. Wir haben schon in Kap. 2 durch Rechnung gezeigt, dass die Gesamtheit der Modulsubstitutionen:
\[V(\omega) = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}, \quad \alpha\delta - \beta\gamma = 1 \tag{4}\]
eine Gruppe darstellt, die wir nun auch kurz die „Modulgruppe“ nennen. \emph{Sie ist mit der Permutationsgruppe der Modulgleichung holoedrisch isomorph.}

Bringen wir nämlich die Wurzeln der Modulgleichung in die Anordnung:
\[\omega, \quad V_1(\omega), \quad V_2(\omega) \cdots \tag{5}\]
und lassen \(V_i\) der Reihe nach alle Modulsubstitutionen durchlaufen, so bildet die Gesamtheit der Permutationen von (5) in
\[V_i(\omega), \quad V_1 V_i(\omega), \quad V_2 V_i(\omega) \cdots \tag{6}\]
früheren Erörterungen zufolge die Gruppe der Modulgleichung. Denn in der That können wir durch einen zweckmässigen geschlossenen Weg des \(J\) in seiner Ebene infolge der Irreducibilität der Gleichung die erste Wurzel \(\omega\) in irgend eine vorgeschriebene andere \(V_i(\omega)\) stetig überführen; und andrerseits müssen die Änderungen der übrigen Wurzeln durch Angabe dieser \(V_i(\omega)\) bereits mit bestimmt sein, da alle übrigen Wurzeln lineare Functionen einer ersten \(\omega\) sind. Die geschilderte Permutationsgruppe lässt sich aber analog wie beim Ikosaeder dadurch holoedrisch isomorph auf die Modulgruppe beziehen, dass man die besondere durch den Übergang von (5) zu (6) dargestellte Permutation der Substitution \(V_i^{-1}\) zuordnet. \emph{Wir können demgemäss in übertragenem Sinne die Modulgruppe d. i. die Gruppe der Substitutionen}
\[\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}, \quad \alpha\delta - \beta\gamma = 1\]
\emph{geradezu als die Gruppe der Modulgleichung bezeichnen.}

\SecHead{\SecMark{1-1-4-s13}{§ 13. Formulierung der allgemeinen Fundamentalaufgabe}}{§ 13.}{Formulierung der allgemeinen Fundamentalaufgabe.}
Es ist ein Hauptgewinn von Galois' Theorie der Gleichungen, dass eine einzelne vorgegebene Gleichung \(F(x) = 0\) nicht mehr isoliert untersucht wird, sondern eingeordnet erscheint \emph{als ein Glied in die Kette ihrer Resolventen.} Erinnern wir uns kurz an die hier eintretenden Gesichtspunkte\Fn{Wie sie ausführlicher in „Ikos.“ I Kap. 4 §§ 3, 4 zur Entwicklung gelangen.}. Der vorgegebenen Gleichung \(F(x) = 0\) kommt eine Gruppe zu, die wir kurz \(G\) nennen wollen, und in ihr sei eine Untergruppe \(g\) enthalten. Dieser Untergruppe \(g\) gehört in einer Weise, die \NFolio{I}{138}wir hier nicht näher erläutern wollen, eine Resolvente \(f(y) = 0\) von \(F(x) = 0\) zu, und zwar nur \emph{eine} solche Resolvente, wofern wir rational in einander transformierbare Gleichungen als wesentlich verschieden nicht ansehen. Da ist es nun ein Hauptpunkt, dass die Gruppe dieser Resolvente Isomorphismus zur Gruppe \(G\) der Gleichung \(F(x)\) aufweist, wobei dann die wichtige Fallunterscheidung Platz greift, ob dieser Isomorphismus holoedrisch oder meroedrisch ist.

Immer sind die Wurzeln \(y\) der Resolvente rationale Functionen der Wurzeln \(x\) der ursprünglichen Gleichung. Trifft dann der erste der beiden soeben unterschiedenen Fälle zu, d. i. besteht holoedrischer Isomorphismus zwischen den Gruppen von \(F(x) = 0\) und \(f(y) = 0\), so lässt sich auch umgekehrt jede Wurzel \(x\) der ursprünglichen Gleichung rational in den Wurzeln \(y\) der Resolvente und den bekannten Grössen darstellen. Die Auflösung von \(F(x) = 0\) und die von \(f(y) = 0\) sind dann, wie man sich ausdrückt, \emph{äquivalente Probleme.}

Ganz verschieden davon ist der andere Fall des meroedrischen Isomorphismus der beiderlei Gruppen, wo dann Gruppe \(G\) diejenige von höherer Ordnung ist. Bleibt immer die einzelne Wurzel \(y\) rational in den \(x\) und den bekannten Grössen --- denn solcherweise wurde ja die Resolvente \(f(y) = 0\) überhaupt eingeführt ---, so ist nun keineswegs auch die einzelne Wurzel \(x\) rational in den \(y\) mit Hilfe der bekannten Grössen darstellbar. \emph{Jetzt also ist die Lösung von \(f(y) = 0\) ein Problem von einfacherem Charakter gegenüber der Lösung von \(F(x) = 0\)}, und die Lösung von \(f(y) = 0\) wird das Problem der Lösung von \(F(x) = 0\) nur vereinfachen, nicht erschöpfen.

Wollen wir nun auch ferner unter den Resolventen, welche im Einzelfall „äquivalente Probleme“ darbieten, diejenige insbesondere charakterisieren, welche man mit dem Namen der zugehörigen \emph{Galois'schen Resolvente} belegt hat. Alle gemeinten Resolventen haben abstract genommen dieselbe Gruppe; aber es ist das Besondere, dass diese Gruppe genau einfach transitiv ausfällt, wenn wir sie als Permutationsgruppe aus den Wurzeln der betreffenden Galois'schen Resolvente aufbauen. Das hat denn zur Folge, dass mit \emph{einer} Wurzel dieser Resolvente zugleich alle übrigen bekannt sind, indem sie alle rationale Functionen jener einen werden, ein Umstand, der gleichfalls charakteristisch für die Galois'sche Resolvente ist. Der Grad der Galois'schen Resolvente ist freilich höher als der Grad irgend einer ihr zugehörigen Resolvente und sie könnte also unter allen Resolventen als die complicierteste erscheinen; dafür aber werden diese Resolventen alle von jener insofern beherrscht, als jede Wurzel einer niederen Resolvente eine rationale Function einer einzelnen Wurzel der Galois'schen ist.

\NFolio{I}{139}Wir mussten an diese letzten Sätze erinnern, um nun sogleich den Schluss zu ziehen: \emph{Wie die Ikosaedergleichung ist auch die Modulgleichung ihre eigene Galois'sche Resolvente.} Ihre Permutationsgruppe erwies sich ja in der That als einfach transitiv, wie sich denn auch jede ihrer Wurzeln als rationale, nämlich lineare Function einer einzigen unter ihnen \(\omega\) darstellte.

Wenn man es weiter als den Ausbau der Ikosaedertheorie bezeichnen darf, dass die Resolventen der Ikosaedergleichung und unter ihnen namentlich diejenigen der niedersten Grade aufgestellt und untersucht wurden, so wird sich für uns als Fundamentalaufgabe für alle folgenden Erörterungen in entsprechender Weise diese aufdrängen: \emph{Wir wollen die Resolventen der Modulgleichung namhaft machen und untersuchen.} Dabei wollen wir aber nicht etwa besonders diejenigen herausgreifen, welche mit der Modulgleichung äquivalente Probleme definieren und demnach gleichfalls transcendent sind, \emph{sondern es soll sich möglichst um die Gesamtheit solcher Resolventen handeln.} Vornehmlich muss es interessieren, wie wir hier sogleich zum voraus ankündigen, \emph{dass es unter den gemeinten Resolventen auch solche von \Sp{endlichem} Grade giebt.} Sie sind \emph{algebraische Gleichungen mit dem Parameter \(J\)} und ihre Gruppe, die selbstverständlich von endlicher Ordnung ist, wird zur Modulgruppe jedenfalls \emph{Isomorphismus von unendlich hoher Meroedrie} zeigen müssen. Dass wir solchen Resolventen endlichen Grades, wenn sie wirklich existieren, in erster Linie unsere Erörterungen widmen werden, brauchen wir kaum noch zu versichern.

Alle diese Resolventen, mögen sie endlichen oder unendlichen\Sic{k018} hohen Grades sein, werden von der Modulgleichung insofern beherrscht, als jede Wurzel von einer der ersteren, wie wir nun sagen müssen, eine „eindeutige“ Function einer beliebigen einzelnen Wurzel \(\omega\) der Modulgleichung ist. Wir können in diesem Sinne unsere Fundamentalaufgabe auch dahin formulieren, \emph{dass wir diejenigen Gleichungen mit einem variabelen Parameter \(J\) kennen lernen wollen, die sich durch eindeutige Functionen der Wurzel \(\omega\) der Modulgleichung lösen lassen.} In der That ist es ja auch sofort zu sehen, dass jede solche Gleichung dem System unserer Resolventen angehören wird.

\SecHead{\SecMark{1-1-4-s14}{§ 14. Das gruppentheoretische Grundproblem}}{§ 14.}{Das gruppentheoretische Grundproblem.}
Das Mittel, die Gesamtheit der Resolventen einer gegebenen Gleichung aufzufinden, gewinnt die Galois'sche Theorie in der Zerlegung der zur Gleichung gehörigen Gruppe in ihre Untergruppen. Formulieren wir daher als Zielpunkt unserer weiteren Unternehmungen ein erstes \NFolio{I}{140}Grundproblem, dem wir den Namen des \emph{gruppentheoretischen} verleihen: \emph{Es ist die Gruppe der Modulsubstitutionen:}
\[V(\omega) = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}, \quad \alpha\delta - \beta\gamma = 1\]
\emph{gegeben; man soll ihre Untergruppen aufzählen und nach sachgemässen Grundsätzen classificieren.}

Aber während das entsprechende Problem der Ikosaedertheorie, die Zerlegung der endlichen Gruppe 60\textsuperscript{ster} Ordnung in ihre Untergruppen, leicht gelöst war, stehen wir hier vor einem Problem von ausserordentlicher Tiefe, darum freilich auch von ungleich höherem Interesse. Bei späterer Untersuchung zeigt sich von Untergruppen der Modulgruppe eine Mannigfaltigkeit, die wir im einzelnen gar nicht übersehen werden können; und wir werden uns bald genug genötigt sehen, eine sehr specielle Gattung, die an sich betrachtet auch bereits mannigfaltig genug ist, zur eingehenden Untersuchung auszusondern.

Überhaupt teilen sich, was wir hier sogleich vorweg bemerken, alle Untergruppen der Modulgruppe nach folgendem Gesichtspunkte in \emph{zwei} Classen. Seien die Substitutionen irgend einer gerade vorliegenden Untergruppe durch 1, \(v_1\), \(v_2 \cdots\) bezeichnet\Fn{Man bezeichnet bekanntlich bei dieser abgekürzten Schreibweise die identische Substitution durch 1.}, deren Zahl gleichfalls unendlich gross sein kann, so kann man nach den Elementen der Gruppentheorie die Gesamtgruppe in dem Schema anordnen:
\[\begin{array}{llll} 1, & v_1, & v_2, & v_3 \cdots \\ V_1, & v_1 V_1, & v_2 V_1, & v_3 V_1 \cdots \\ V_2, & v_1 V_2, & v_2 V_2, & v_3 V_2 \cdots \\ \hdotsfor{4} \\ \hdotsfor{4} \end{array}\]
Dasselbe ist so gebaut, dass in der ersten Reihe die Substitutionen der Untergruppe Platz finden, während die in jeder neuen Reihe hinzukommende Substitution \(V\) in keiner vorhergehenden Reihe vorkommen soll. Hier sondern wir nun den Fall, dass unser Schema nur erst mit einer \emph{unendlichen} Zahl von Horizontalreihen die gesamte Gruppe der Modulsubstitutionen zu erschöpfen vermag vom anderen, wo zu diesem Ende eine endliche Zahl von Reihen genügt. Diese Zahl, welche sich leicht als von der besonderen Auswahl der Substitutionen \(V_i\) unabhängig erweist und demnach \emph{der Untergruppe eigentümlich ist}, nennen wir deren \emph{Index in Bezug auf die Gesamtheit der Modulsubstitutionen.} Der Index giebt also gewissermassen an, welcher Bruchteil aller Substitutionen auf die Untergruppe entfällt. Wir werden später zumeist \NFolio{I}{141}mit Untergruppen von endlichem Index zu thun haben. Eben diese sind es, die zu den algebraischen Resolventen der Modulgleichung hinführen, von denen bereits im vorigen Paragraphen die Rede war.

\SecHead{\SecMark{1-1-4-s15}{§ 15. Das functionentheoretische Grundproblem}}{§ 15.}{Das functionentheoretische Grundproblem.}
Jedem System gleichberechtigter Untergruppen, das der Problemstellung des vorigen Paragraphen entspricht, gehört eine Resolvente der Modulgleichung zu\Fn{Vgl. über die zu Grunde liegende Auffassung „Ikos.“ I Kap. 4 § 3.}. Die Aufstellung einer solchen Resolvente unserer transcendenten Modulgleichung weicht in keiner Weise principiell von den bezüglichen Vorschriften für algebraische Gleichungen ab. Wir werden uns durch einen convergenten Process mit einer eindeutigen Function der Wurzeln der Modulgleichung versehen, welche unverändert ihren Wert behält, wenn wir diese Wurzeln den Permutationen einer gerade vorliegenden Untergruppe unterwerfen, die aber bei allen übrigen Permutationen ihren Wert wechselt; diese Function ist Wurzel der Resolvente.

Hier kommen wir nun ausführlich auf die bereits am Schlusse von \Go{de-1-1-4-s13}{§ 13} berührten Verhältnisse zurück, die darin begründet waren, dass die Modulgleichung ihre eigene Galois'sche Resolvente ist. Jede Wurzel der Modulgleichung ist, wie wir wissen, eine lineare Function einer einzelnen \(\omega\); der unbestimmte Begriff einer durch convergenten Process zu gewinnenden eindeutigen Function der unendlich vielen Wurzeln geht in den Begriff der \emph{eindeutigen (analytischen) Function der einzigen Grösse \(\omega\)} über; und wenn jene bei den Permutationen einer vorliegenden Untergruppe und nur bei ihnen ihren Wert unverändert erhielt, \emph{so wird diese unverändert bleiben, wenn man ihr Argument \(\omega\) einer Modulsubstitution \(\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}\), \(\alpha\delta - \beta\gamma = 1\) derjenigen Untergruppe unterwirft, die in bekannter Weise mit jener Permutationsuntergruppe holoedrisch isomorph ist; sie wird indessen sich ändern, so oft wir auf \(\omega\) eine andere Modulsubstitution ausüben.}

Eine solche \emph{eindeutige} Function von \(\omega\) nennen wir hinfort eine \emph{Modulfunction} oder aus naheliegendem Grunde eine \emph{elliptische Modulfunction}\Fn{Diese Benennung ist zuerst von Hrn. \Name{Dedekind} in der sogleich zu nennenden fundamentalen Arbeit in Cr. J. Bd. 83 gebraucht.} und sagen von der eben gedachten Modulfunction, \emph{sie gehöre zu der in Rede stehenden Untergruppe von Modulsubstitutionen.} Sie wird dann einer Gleichung mit dem variabelen Parameter \(J\) genügen, welche eine zu jener Untergruppe gehörende Resolvente der Modulgleichung \NFolio{I}{142}abgiebt. Aber ohne schon dieser Resolventen selbst zu gedenken, wollen wir unser \emph{zweites, functionentheoretisches Grundproblem} dahin formulieren, \emph{dass wir für die Untergruppen aus Modulsubstitutionen zugehörige Modulfunctionen gewinnen sollen.} Während der Lösung dieser Aufgabe hat \(\omega\) den Charakter als Wurzel der Modulgleichung vorübergehend völlig abgestreift \emph{und ist dann selbst zur unabhängig veränderlichen Grösse geworden.} Haben wir dann einmal für eine vorgelegte Untergruppe eine zugehörige Modulfunction gefunden, so fügen wir als einen zweiten Teil des functionentheoretischen Grundproblems nun weiter noch die Aufgabe an, \emph{dass wir den Zusammenhang dieser Modulfunction mit dem Parameter \(J\) explicite kennen lernen wollen.} Solcherart würden wir dann die in Betracht kommende Resolvente auch ihrer äusseren Gestalt nach wirklich in Erfahrung gebracht haben.

Die Mittel, welche uns zur Lösung unseres Problems zur Verfügung stehen, sind verschiedener Art. Wir werden uns, wie schon angedeutet, namentlich für solche Modulfunctionen interessieren, welche algebraische Functionen von \(J\) sind. Und hier ist nun das besonders Wichtige, dass es durch \emph{sachgemässen Gebrauch der Modulteilung der \(\omega\)-Halbebene gelingt}, auf geometrischem Wege die Mittel und Ansatzpunkte zur erfolgreichen Anwendung von \emph{Riemann's Theorie der algebraischen Functionen} zu gewinnen\Fn{Näher diesen Satz zu erläutern, müssen wir selbstverständlich hinausschieben und führen nur an, dass die bahnbrechenden Arbeiten in diesem Betracht die folgenden sind: \Name{Dedekind}, \emph{Schreiben an Hrn. Borchardt über die Theorie der elliptischen Modulfunctionen}, Crelle's Journ. Bd. 83 (1877); \Name{Klein}, \emph{Über die Transformation der elliptischen Functionen und die Auflösung der Gleichungen \(5^{\text{ten}}\) Grades, Über die Erniedrigung der Modulgleichungen, Über die Transformation siebenter Ordnung der elliptischen Functionen}, Math. Ann. Bd. 14 (1878).}. Über die Theorie der algebraischen Functionen hinaus werden wir späterhin zumal diejenige der \emph{doppeltperiodischen} Functionen als nutzbringend für die Auflösung des functionentheoretischen Problems heranziehen; der Inhalt des folgenden Kapitels mit seinen der gewöhnlichen Theorie der elliptischen Functionen entnommenen Entwicklungen ist wesentlich mit Rücksicht hierauf gewählt.

Einige Modulfunctionen haben wir bereits in den voraufgehenden Kapiteln kennen gelernt. In der That werden wir den Satz beweisen lernen\Fn{„Ikos.“ p. 132 u. f.}, dass alle \(s\)-Functionen mit \(\nu_1 = 2\), \(\nu_2 = 3\) und beliebigem \(\nu_3 = n\) elliptische Modulfunctionen werden, wenn wir sie in der Form schreiben:
\[s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J(\omega)\right). \tag{1}\] \NFolio{I}{143}Da geben dann insbesondere die Irrationalitäten der regulären Körper die Modulfunctionen
\[\lambda(J(\omega)), \quad \xi(J(\omega)), \quad \mu(J(\omega)), \quad \zeta(J(\omega)), \tag{2}\]
die wir späterhin kurzweg als \(\lambda(\omega)\), \(\xi(\omega)\), \(\mu(\omega)\), \(\zeta(\omega)\) bezeichnen. Die Gleichungen der regulären Körper repräsentieren also Resolventen endlichen Grades der Modulgleichung und definieren dementsprechend Untergruppen der Modulgruppe von endlichem Index. Alle Functionen (1) für \(n > 5\) liefern uns demgegenüber Beispiele solcher Modulfunctionen, die zu Untergruppen mit unendlichem Index gehören. Vor allem muss uns aber \emph{als Typus der elliptischen Modulfunctionen die Function \(J(\omega)\) selbst dastehen}; nur werden für sie alle in den letzten Paragraphen entwickelten allgemeinen gruppentheoretisch-algebraischen Erörterungen bedeutungslos, insofern sie ja zur Gesamtgruppe der Modulsubstitutionen gehört. \(J(\omega)\) ist von vornherein rational bekannt, und es wäre in der That trivial, wollten wir auch noch \(x - J = 0\) eine Resolvente der Modulgleichung nennen.

\SecHead{\SecMark{1-1-4-s16}{§ 16. Die elliptischen Modulformen}}{§ 16.}{Die elliptischen Modulformen.}
Die Modulsubstitutionen hatten wir ursprünglich in der homogenen Form
\[\omega_1' = \alpha\omega_1 + \beta\omega_2, \quad \omega_2' = \gamma\omega_1 + \delta\omega_2 \tag{1}\]
kennen gelernt und waren erst hernach zur nicht homogenen Gestalt
\[\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta} \tag{2}\]
vorgeschritten. Bemerken wir jetzt, dass nicht nur die Substitution (1), sondern auch noch die andere
\[\omega_1' = - \alpha\omega_1 - \beta\omega_2, \quad \omega_2' = - \gamma\omega_1 - \delta\omega_2\]
beim Fortgang zur nichthomogenen Schreibweise (2) liefert; denn in der Substitution (2) ist ein gleichzeitiger Zeichenwechsel der vier Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) völlig bedeutungslos. Wir müssen demnach sagen, dass einer nichthomogenen Modulsubstitution immer \emph{zwei} homogene entsprechen und, indem wir die Gruppe der letzteren kurz als \emph{„homogene Modulgruppe“} bezeichnen, \emph{wird zwischen dieser und der nichthomogenen Modulgruppe hemiedrischer Isomorphismus bestehen.}

Im Anfang dieses Kapitels traten die homogenen Substitutionen in den Vordergrund, als wir vermittelst des Differentiationsprocesses aus der Modulfunction \(J(\omega)\) die Modulformen \(g_2(\omega_1, \omega_2)\), \(g_3(\omega_1, \omega_2)\), \(\Delta(\omega_1, \omega_2)\) herstellten. Aber jetzt ist uns \(J(\omega)\) nur eine erste unter einer unendlichen Folge von Modulfunctionen, die den unendlich vielen \NFolio{I}{144}Untergruppen aus Modulsubstitutionen entsprechen. Da wird sich nun zeigen, dass wir von ihnen allen aus vermöge des Differentiationsprocesses zu homogenen Functionen von \(\omega_1\), \(\omega_2\) gelangen können, die zu den Untergruppen aus homogenen Substitutionen gerade so gehören, wie die Modulfunctionen zu den nichthomogenen Untergruppen. Doch definieren wir diese homogenen Functionen von \(\omega_1\), \(\omega_2\), die wir nun allgemein „Modulformen“ nennen wollen, besser in unabhängiger Weise: \emph{Eine elliptische Modulform soll eine eindeutige homogene Function positiver oder negativer ganzzahliger Dimension von \(\omega_1\), \(\omega_2\) sein, welche unverändert bleibt, wenn wir auf ihre Argumente die Substitutionen einer Untergruppe der homogenen Modulgruppe anwenden.} Wir sagen dann wieder, \emph{die Modulform gehöre zu dieser Untergruppe.}

Wenn wir späterhin, namentlich im vierten Abschnitt, in erster Linie mit den Modulformen operieren, so ist dies jedenfalls der umfassendere Ansatz, indem sich von ihm aus der Rückgang zu den Modulfunctionen in der einfachsten Weise gestaltet. In der That werden zwei Modulformen gleicher Dimension, die zu einer und derselben Untergruppe gehören, in ihrem Quotienten eine Modulfunction liefern, die zur bezüglichen nichthomogenen Untergruppe gehört. So hatten wir ja schon für die Gesamtgruppe als Modulformen der gleichen, nämlich der \((-12)^{\text{ten}}\), Dimension \(g_2^3\) und \(\Delta\) erkannt, und die Modulfunction \(J\) als deren Quotienten dargestellt. Zuvörderst freilich (im dritten Abschnitt) werden wir an erster Stelle Modulfunctionen construieren und von ihnen erst hinterher zu den Modulformen aufsteigen. Eine solche Art zu operieren wird den im zweiten und dritten Abschnitte zur Geltung kommenden geometrischen Methoden durchaus entsprechen.

\ShortRule
Wir haben hiermit alle wichtigen Begriffe unserer späteren Überlegungen zur Definition gebracht, soweit dies überhaupt auf Grund der voraufgehenden Kapitel geschehen konnte. Das nächstfolgende Kapitel bringt, wie schon in Aussicht gestellt, vorab solche Entwicklungen aus der Theorie der doppeltperiodischen Functionen, die uns später zur Hand sein müssen. Wir werden dann, in den folgenden Abschnitten, daran gehen, die beiden formulierten Grundprobleme nach einander aufzulösen.

\clearpage
\UnitStart{1-1-5}{3}{I, 5. Analytische Darstellungen für doppeltperiodische Functionen und Modulformen}{4}
\NFolio{I}{145}\ChapNo{Fünftes Kapitel.}\ChapTitle{Analytische Darstellungen für doppeltperiodische Functionen und Modulformen.}
Nachdem in den voraufgehenden Kapiteln die grundlegenden Eigenschaften der Functionen \(J(\omega)\), \(g_2(\omega_1, \omega_2)\) u. s. w. zur Ableitung kamen, wird man nun auch wünschen, analytische Darstellungen für dieselben zu besitzen, gültig in dem Bereiche, für welche\Sic{k019} diese Functionen überhaupt definiert sind. Solche gewinnen wir auf die einfachste Weise aus den analytischen Darstellungen doppeltperiodischer Functionen, auf welche wir ohnedies hier zurückkommen wollten. Der wiederholte Gebrauch dieser Functionen im Laufe der beiden letzten Abschnitte des vorliegenden Werkes lässt es zur bequemen Rückbeziehung wünschenswert erscheinen, dass wir eine Reihe von Formeln über doppeltperiodische Functionen hier zusammenstellen. Sie werden dann auch hinreichen, um die versprochenen Darstellungen für \(J\), \(g_2\) u. s. w. zu gewinnen.

Von jeder systematischen Entwicklung müssen wir fast durchgehends absehen; es muss in diesem Betracht genügen, jeweils auf die bezüglichen Entwicklungen in den schon in der Einleitung \Go{de-f-I-1}{p. 1} genannten Schriften von \Name{Schwarz} und \Name{Halphen} hinzuweisen. Wir citieren dieselben kurz als S. und H. unter Angabe der Seitenzahl.

\SecHead{\SecMark{1-1-5-s1}{§ 1. Abweichungen in der Bezeichnungsweise}}{§ 1.}{Abweichungen in der Bezeichnungsweise.}
Um einen bequemen Gebrauch der soeben genannten Schriften zu ermöglichen, machen wir vorab auf einige wenige Abweichungen unserer eigenen Bezeichnungsweise von derjenigen aufmerksam, welche von Weierstrass in der Theorie der elliptischen Functionen gebraucht wurde. Ein erster Unterschied liegt bei der Bezeichnung der \emph{Perioden} vor. Ist \(u\) das Integral erster Gattung, so gewinnt Weierstrass die beiden von ihm durch \(\omega\) und \(\omega'\) bezeichneten Grössen, indem \(du\) auf zwei verschiedene Weisen von einem Verzweigungspunkt zu einem anderen integriert wird, eine durchaus auch in der älteren Theorie \NFolio{I}{146}übliche Massnahme. Inzwischen entstehen auf dem Wege nur erst Perioden\emph{hälften}, wie wir oben im zweiten Kapitel gelernt haben. Der eingehendere Vergleich zeigt dabei des näheren, dass die Beziehung zwischen den beiderlei Bezeichnungsweisen diese ist
\[\omega_1 = 2\omega', \quad \omega_2 = 2\omega. \tag{1}\]

Eine ganz entsprechende Abweichung findet bei der Bezeichnung der Perioden des Integrals zweiter Gattung statt. Wir haben hier die Beziehung
\[\eta_1 = 2\eta', \quad \eta_2 = 2\eta, \tag{2}\]
wo \(\eta_1\), \(\eta_2\) die bereits im vorigen Kapitel (\Go{de-f-I-116}{p. 116} u. f.) gebrauchte Bezeichnung, \(\eta\), \(\eta'\) aber die Benennung der Perioden des Integrals zweiter Gattung nach Weierstrass ist.

Für den \emph{Quotienten der Perioden} \(\omega_1\), \(\omega_2\) hat sich in den älteren Arbeiten über Modulfunctionen die Hermite'sche Bezeichnung
\[\omega = \frac{\omega_1}{\omega_2} \tag{3}\]
eingebürgert. Wir halten hier an derselben um so lieber fest, als sie der bezüglichen Bezeichnung der Ikosaeder-Irrationalität genau nachgebildet ist. In Weierstrass' Theorie ist
\[\frac{\omega'}{\omega} = \tau,\]
so dass unser \(\omega\) und das Weierstrass'sche \(\tau\) geradezu die nämliche Grösse bezeichnen.

Weiterhin spielt die Exponentialgrösse
\[r = e^{2\pi i \omega} \tag{4}\]
als \emph{Entwicklungsgrösse} eine wichtige Rolle. Auch sie findet sich bei Weierstrass nicht in dieser Form; vielmehr ist dort geschrieben:
\[e^{\pi i \tau} = h,\]
welche Grösse man sonst im Anschluss an Jacobi mit \(q\) bezeichnet. Man hat also einfach
\[r = h^2 = q^2, \tag{5}\]
so dass neben der Bezeichnung Jacobi's und Weierstrass' hier noch eine dritte eingeführt wird. Aber man wird alsbald erkennen, dass die analytischen Darstellungen gerade derjenigen Grössen, welche Weierstrass gegenüber Jacobi in die Theorie eingeführt hat, durchaus in \emph{ganzen} Potenzen von \(r\) geschehen. Es liegt also von vornherein gar keine Nötigung vor, für die in Rede stehenden Entwicklungen statt des \(r\) etwa dessen Quadratwurzel einzuführen. Im Gegenteil wird man später sehen, dass in gewissem Sinne für einen Teil von Weierstrass' \NFolio{I}{147}Theorie der Gebrauch der Entwicklungsgrösse \(r\) der allein consequente ist, gerade wie alsdann für Jacobi's Theorie die Verwendung der Grösse \(q\) als den Verhältnissen am meisten angepasst erscheint.

Abgesehen von den hiermit namhaft gemachten Punkten konnten wir an allen Bezeichnungsweisen und Voraussetzungen der Schwarz'schen Schrift festhalten.

\SecHead{\SecMark{1-1-5-s2}{§ 2. Die Functionen ℘(u) und ℘'(u). Doppeltperiodische Functionen}}{§ 2.}{Die Functionen \(\wp(u)\) und \(\wp'(u)\). Doppeltperiodische Functionen.}
Das Weierstrass'sche Normalintegral erster Gattung (I, 1, \Go{de-1-1-1-s15}{§ 15}) wollen wir auf der zweiblättrigen Riemann'schen Fläche des Kap. 2 dadurch des näheren fixieren, dass wir als untere Grenze \(y = \infty\) ansetzen:
\[u = \int_{\infty}^{y} \frac{dy}{\sqrt{4y^3 - g_2 y - g_3}}. \tag{1}\]
Bei Abänderung des Weges zwischen \(\infty\) und einer bestimmten oberen Grenze \(y\) kann dieser Integralwert zufolge der Entwicklungen des Kap. 2 um jedes ganzzahlige Multiplum der Perioden etwa \(m_1\omega_1 + m_2\omega_2\) modificiert werden.

Die algebraischen Functionen der zweiblättrigen Fläche sind rational in \(y\) und \(\sqrt{4y^3 - g_2 y - g_3}\), d. i. in der Form darstellbar:
\[R\left(y, \sqrt{4y^3 - g_2 y - g_3}\right), \tag{2}\]
und es entspringt nun die Theorie der doppeltperiodischen Functionen aus der Aufgabe, die gedachten Functionen (2) in ihrer Abhängigkeit von \(u\) zu untersuchen. Sollen wir diese Aufgabe im Riemann'schen Sinne interpretieren, so bedeutet sie, dass wir für das Studium der Functionen (2) an Stelle der zweiblättrigen \(y\)-Fläche die complexe \(u\)-Ebene zu Grunde legen, und es ist alsdann zu allererst festzustellen, in welcher Weise sich jene Fläche vermöge (1) conform auf die \(u\)-Ebene abbildet.

Um solches zu untersuchen, hat man die Fläche durch zwei Querschnitte, die wir etwa längs der Periodenwege unserer Ausgangszweige \(\omega_1\), \(\omega_2\) ausgeführt denken, in eine einfach zusammenhängende zu zerlegen, welche sich alsdann auf einen gleichfalls einfach zusammenhängenden überall im Endlichen gelegenen Bereich der \(u\)-Ebene überträgt. Durch zweckmässige Wahl für die „Gestalt“ der Querschnitte kann man erreichen, \emph{dass dieser Bereich das Innere eines geradlinigen Parallelogramms ist, dessen Ecken bei \(u_0\), \(u_0 + \omega_1\), \(u_0 + \omega_2\), \(u_0 + \omega_1 + \omega_2\) gelegen sind}\Fn{Man findet diese Abbildung in ausführlicher Weise entwickelt in \Name{Thomae}, \emph{Abriss einer Theorie der complexen Functionen und der Thetafunctionen einer Ver-} \emph{änderlichen} (Halle 1873) pag. 104 u. f. oder auch in \Name{Königsberger}, \emph{Vorlesungen über die Theorie der elliptischen Functionen} (Sechzehnte Vorles.) (Leipzig 1874).}.

\NFolio{I}{148}Das Integral \(u\) ist als Function des Ortes in der unzerschnittenen Riemann'schen Fläche unendlich vieldeutig und jeder „Zweig“ \(u'\) dieser Function ist in einem ersten \(u\), wie wir schon bemerkten, in der Form:
\[u' = u + m_1\omega_1 + m_2\omega_2 \tag{3}\]
darstellbar. Wir gewinnen den Satz: \emph{Die unendlich vielen Zweige von \(u(y, \sqrt{4y^3 - g_2 y - g_3})\) bilden die Riemann'sche Fläche auf unendlich viele congruente Parallelogramme ab, welche in ihrer Gesamtheit die \(u\)-Ebene lückenlos und vollständig bedecken.} Wir wollen diese Parallelogrammteilung der \(u\)-Ebene noch so verschieben, dass \(u_0\) insbesondere der Nullpunkt \(u = 0\) wird (cf. \Go{de-fig-1-037}{Fig. 37}). Auch dann können wir noch sagen: \emph{Jedes einzelne dieser Parallelogramme, die wir fortan Periodenparallelogramme nennen, ist wechselweise eindeutig auf die Riemann'sche Fläche bezogen.} Von je zwei gegenüberliegenden Seiten des einzelnen Parallelogramms muss man indessen dabei immer nur eine als demselben zugehörig betrachten\Fn{Man überlege sich, wie sich hier die Ebenenteilungen der \(s\)-Functionen zweiter Art einordnen (\Go{de-f-I-106}{p. 106}, 107). Überhaupt ist es eine sehr nützliche Übung, die hier in Rede stehende conforme Abbildung mit den in Kap. 3 discutierten in Vergleich zu ziehen.}.

\Figure{1-037}{Fig.~37.}
Aus der \emph{einfachen} Bedeckung der \(u\)-Ebene mit Periodenparallelogrammen entspringt jetzt durch einen schon in Kap. 3 geübten Schluss der Satz, dass die Functionen (2), in Abhängigkeit von \(u\) gedeutet, \emph{zu eindeutigen Functionen dieses Argumentes werden.} Sie bleiben unverändert, falls man \(u\) um ein beliebiges ganzzahliges Vielfaches von \(\omega_1\) und \(\omega_2\) vermehrt; eben darum nennt man die in Rede stehenden Grössen \emph{doppeltperiodische Functionen von \(u\).} Im einzelnen Periodenparallelogramm nimmt eine doppeltperiodische Function \emph{jeden complexen Wert eine gleiche Anzahl von Malen an, weil \((2)\) dies auf der Riemann'schen} \NFolio{I}{149}\emph{Fläche thut.} Ist diese Anzahl \(n\), so sprechen wir von einer \emph{doppeltperiodischen Function \(n^{\text{ten}}\) Grades.}

Eine doppeltperiodische Function ersten Grades giebt es nicht; eine solche vom zweiten Grade ist z. B. \(y\), eine solche vom dritten endlich \(\sqrt{4y^3 - g_2 y - g_3}\), welche beiden Functionen wir in Abhängigkeit von \(u\) so schreiben:
\[\begin{gathered} y = \wp(u), \\ \sqrt{4y^2 - g_2 y - g_3} = \wp'(u). \end{gathered}\text{\Sic{k020}} \tag{4}\]
Zwischen \(\wp\) und \(\wp'\) bestehen dann die Relationen
\[\frac{d\wp(u)}{du} = \wp'(u), \quad \wp'^2(u) = 4\wp^3(u) - g_2\wp(u) - g_3. \tag{5}\]
\emph{Zufolge \((2)\) ist jede doppeltperiodische Function rational in \(\wp(u)\) und \(\wp'(u)\).}

\SecHead{\SecMark{1-1-5-s3}{§ 3. Analytische Darstellungen für die Functionen ℘(u), ℘'(u)}}{§ 3.}{Analytische Darstellungen für die Functionen \(\wp(u)\), \(\wp'(u)\).}
Man besitzt für die doppeltperiodischen Functionen \(\wp(u)\), \(\wp'(u)\) eine Reihe analytischer Darstellungen, die hier mitzuteilen sind. Wir beginnen mit den Entwicklungen nach ansteigenden Potenzen von \(u\)\Fn{Vgl. S. p. 10 und 11, H. \Go{de-f-I-93}{p. 93}.}:
\[\begin{aligned} \wp(u) &= \frac{1}{u^2} + \frac{g_2}{2^2 \cdot 5} u^2 + \frac{g_3}{2^2 \cdot 7} u^4 + \frac{g_2^2}{2^4 \cdot 3 \cdot 5^2} u^6 + \frac{3 g_2 g_3}{2^4 \cdot 5 \cdot 7 \cdot 11} u^8 + \cdots \\ \wp'(u) &= - \frac{2}{u^3} + \frac{g_2}{2 \cdot 5} u + \frac{g_3}{7} u^3 + \frac{g_2^2}{2^3 \cdot 5^2} \cdot u^5 + \frac{3 g_2 g_3}{2 \cdot 5 \cdot 7 \cdot 11} u^7 + \cdots, \end{aligned} \tag{1}\]
deren Coefficienten durchgehends \emph{ganze rationale Functionen von \(g_2\) und \(g_3\)} sind. Aus (1) schliessen wir unter Benutzung der Sätze des \Go{de-1-1-5-s2}{§ 2}, dass \(\wp(u)\) für \(u = 0\) und also überhaupt in allen Punkten \(u = m_1\omega_1 + m_2\omega_2\), die wir die Gitterpunkte der Parallelogrammteilung nennen wollen, in zweiter Ordnung algebraisch unendlich wird. An denselben Stellen wird \(\wp'(u)\) von dritter Ordnung algebraisch unendlich. Die Unstetigkeitspunkte von \(\wp(u)\) und \(\wp'(u)\) sind hiermit erschöpft. Der Convergenzkreis von (1) hat \(u = 0\) zum Mittelpunkte und reicht bis an den nächsten Unstetigkeitspunkt gerade heran. Merken wir uns insbesondere noch, \emph{dass \(\wp(u)\) eine gerade, \(\wp'(u)\) eine ungerade Function von \(u\) ist.}

Noch deutlicher treten die Eigenschaften von \(\wp(u)\) und \(\wp'(u)\) an deren Partialbruchentwicklungen\Fn{Vgl. S. p. 10 und 11, H. \Go{de-f-I-378}{p. 378}.} zu Tage:
\[\begin{aligned} \wp(u) &= \frac{1}{u^2} + \sideset{}{'}\sum \left\{\frac{1}{(u - m_1\omega_1 - m_2\omega_2)^2} - \frac{1}{(m_1\omega_1 + m_2\omega_2)^2}\right\}, \\ \wp'(u) &= - 2 \sum \frac{1}{(u - m_1\omega_1 - m_2\omega_2)^3}. \end{aligned} \tag{2}\] \NFolio{I}{150}Die Summen sind hier auszudehnen über alle Combinationen zweier ganzen Zahlen \(m_1\), \(m_2\), nur dass in der ersten Summe die Combination \(m_1 = m_2 = 0\) auszulassen ist, was durch den oberen Index am Summenzeichen angedeutet sein soll. Diese Reihen convergieren für jeden endlichen Wert \(u\) unbedingt\Fn{Man vgl. darüber \Name{Eisenstein}'s bereits \Go{de-f-I-24}{p. 24} genannte Abhandlung, die für die Einführung der doppeltperiodischen Functionen vermittelst der Partialbruchentwicklungen fundamental ist. Dortselbst finden sich in der That bereits die Grössen \(\wp\), \(\wp'\), \(g_2\), \(g_3\), \(e_1\), \(e_2\), \(e_3\) der Weierstrass'schen Theorie durch ihre doppelt unendlichen Reihen definiert vor. Formel (5) \Go{de-f-I-285}{p. 285} in Eisenstein's Mathematischen Abhandlungen ist geradezu identisch mit der algebraischen Relation (5) \Go{de-1-1-5-s2}{§ 2} des Textes.}, wobei wir freilich für einen Gitterpunkt jeweils von einem dortselbst unendlich werdenden Gliede der einzelnen Entwicklung (2) absehen müssen. Wir folgern weiter aus (2), \emph{dass \(\wp\) und \(\wp'\) homogene Functionen \((-2)^{\text{ter}}\) bez. \((-3)^{\text{ter}}\) Dimension der drei Argumente \(u\), \(\omega_1\), \(\omega_2\) sind}, was man selbstverständlich ebenso gut auch aus der ursprünglichen Definition unserer Functionen hätte ablesen können. Schreiben wir, um die Abhängigkeit auch von \(\omega_1\), \(\omega_2\) hervorzuheben, ausführlich
\[\wp(u\,|\,\omega_1, \omega_2), \quad \wp'(u\,|\,\omega_1, \omega_2),\]
so können doch diese Grössen wegen (1) nur insoweit von den Perioden abhängen, als sie durch die Modulformen \(g_2\), \(g_3\) bereits völlig bestimmt sind. Sie werden also insofern das Verhalten dieser Modulformen teilen, \emph{als auch sie unverändert bleiben, falls man auf die Perioden eine homogene Modulsubstitution ausübt.} Wir haben also unter \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) irgend vier ganze Zahlen der Determinante 1 verstanden:
\[\wp(u | \alpha\omega_1 + \beta\omega_2, \gamma\omega_1 + \delta\omega_2) = \wp(u\,|\,\omega_1, \omega_2) \tag{3}\]
und entsprechend für \(\wp'\). Übrigens folgen diese Formeln auch aus (2).

Letzten Endes führen wir noch die trigonometrischen Reihen\Fn{Vgl. H. \Go{de-f-I-426}{p. 426}.} an:
\[\begin{aligned} \wp(u) &= - \frac{\eta_2}{\omega_2} + \left(\frac{\pi}{\omega_2}\right)^2 \cdot \frac{1}{\sin^2 \frac{\pi u}{\omega_2}} - \frac{8\pi^2}{\omega_2^2} \cdot \sum_{m=1}^{\infty} \frac{m r^m}{1 - r^m} \cos \frac{2m\pi u}{\omega_2}, \\ \wp'(u) &= - 2 \left(\frac{\pi}{\omega_2}\right)^3 \cdot \frac{\operatorname{cotg} \frac{\pi u}{\omega_2}}{\sin^2 \frac{\pi u}{\omega_2}} + \frac{16\pi^3}{\omega_2^3} \cdot \sum_{m=1}^{\infty} \frac{m^2 r^m}{1 - r^m} \sin \frac{2m\pi u}{\omega_2}, \end{aligned} \tag{4}\]
in welchen Ausdrücken die Perioden nicht mehr symmetrisch enthalten sind.

\NFolio{I}{151}\SecHead{\SecMark{1-1-5-s4}{§ 4. Doppelt unendliche Reihen für g₂ und g₃}}{§ 4.}{Doppelt unendliche Reihen für \(g_2\) und \(g_3\).}
Durch elementare Rechnung gelingt es, die soeben mitgeteilte Entwicklung (2) von \(\wp(u)\) in eine Reihe nach ansteigenden Potenzen von \(u\) umzusetzen\Fn{Vgl. H. \Go{de-f-I-366}{p. 366}.}. Dieselbe heisst:
\[\begin{aligned} \wp(u) = \frac{1}{u^2} &+ 2u \sideset{}{'}\sum \frac{1}{(m_1\omega_1 + m_2\omega_2)^3} + 3u^2 \sideset{}{'}\sum \frac{1}{(m_1\omega_1 + m_2\omega_2)^4} + \cdots \\ &+ (n + 1)u^n \sideset{}{'}\sum \frac{1}{(m_1\omega_1 + m_2\omega_2)^{n+2}} + \cdots. \end{aligned}\]
Der Vergleich der Coefficienten von \(u^2\) und \(u^4\) mit den entsprechenden in (1) \Go{de-1-1-5-s3}{§ 3} ergiebt jetzt \emph{für die Modulformen \(g_2\), \(g_3\) die nachfolgenden doppelt unendlichen Reihen:}
\[\begin{aligned} \frac{1}{60} g_2(\omega_1, \omega_2) &= \sideset{}{'}\sum \frac{1}{(m_1\omega_1 + m_2\omega_2)^4}, \\ \frac{1}{140} g_3(\omega_1, \omega_2) &= \sideset{}{'}\sum \frac{1}{(m_1\omega_1 + m_2\omega_2)^6}, \end{aligned} \tag{1}\]
in welchen die Summenzeichen dieselbe Bedeutung haben, wie in (2) \Go{de-1-1-5-s3}{§ 3}. Nach Eisenstein's Untersuchungen convergieren diese Entwicklungen unbedingt für alle diejenigen Werte der Perioden \(\omega_1\), \(\omega_2\), deren Quotient \(\omega\) nicht reell ist. Sie convergieren also insbesondere für solche \(\omega_1\), \(\omega_2\), welche einen dem Innern der positiven Halbebene angehörenden Quotienten \(\omega\) geben, und allein für diesen Bereich ist es uns ja um Darstellungen der Modulformen \(g_2\), \(g_3\) zu thun.

Einige der Haupteigenschaften von \(g_2\) und \(g_3\) treten in (1) unmittelbar in Evidenz, so z. B. dass sie homogen in der \((-4)^{\text{ten}}\) bez. \((-6)^{\text{ten}}\) Dimension in \(\omega_1\), \(\omega_2\) sind, ferner dass sie gegenüber allen homogenen Modulsubstitutionen invariant sind; denn in der That bewirkt die Ausübung einer solchen nur eine Umänderung in der Reihenfolge der Glieder in (1).

Bei der Leichtigkeit, mit welcher die Reihen (1) und ähnlich gebildete Entwicklungen ihren Charakter als Modulformen offenbaren, lag es nahe, von ihnen aus den Eingang in die Betrachtung von \(g_2\) und \(g_3\) zu suchen, indem man diese Grössen geradezu durch (1) definierte. Es ist damit der Ansatz zu einer von der Theorie der doppeltperiodischen Functionen unabhängigen Entwicklung der Modulformen gegeben, der in der That durch Hrn. Hurwitz zur Durchbildung gelangt ist\Fn{Man sehe \Name{Hurwitz}, \emph{Grundlagen einer independenten Theorie der elliptischen Modulfunctionen und Theorie der Multiplicatorgleichungen erster Stufe}, Math. Ann. Bd. 18 p. 528 (1881).}. Es wird an genannter Stelle auf dieser Grundlage \NFolio{I}{152}zuvörderst eine Theorie derjenigen Modulformen entwickelt, die zur Gesamtgruppe der Modulsubstitutionen gehören. Aber auch die directe Bildung von Modulformen für Untergruppen aus Modulsubstitutionen erscheint möglich, worüber eine Andeutung in Hurwitz' Arbeit \Go{de-f-I-560}{p. 560} gegeben ist\Fn{Noch in allgemeinerer Weise ist diese „Methode der directen Bildungsweise“ von Hrn. \Name{Poincaré} in Anwendung gebracht worden, der sie dann überhaupt zum Fundament seiner Behandlung der Functionen mit linearen Transformationen in sich machte. Man sehe die zahlreichen seit 1881 erschienenen Abhandlungen Poincaré's in den Comptes Rendus, den Math. Ann. Bd. 19 und den Acta mathematica.}. Wir müssen uns hier mit dieser Andeutung begnügen; auch die späteren Entwicklungen führen uns leider nicht zur Wiederaufnahme dieses Gedankens zurück.

\SecHead{\SecMark{1-1-5-s5}{§ 5. Einfach unendliche Reihen für g₂, g₃ und die Perioden η₁, η₂}}{§ 5.}{Einfach unendliche Reihen für \(g_2\), \(g_3\) und die Perioden \(\eta_1\), \(\eta_2\).}
Andere Darstellungen von \(g_2\) und \(g_3\) gewinnt man von (4) \Go{de-1-1-5-s3}{§ 3} aus, wobei zugleich Entwicklungen für die Perioden \(\eta_1\), \(\eta_2\) entspringen. Entwickeln wir das in der citierten Darstellung von \(\wp(u)\) auftretende Glied \(\left(\frac{\pi}{\omega_2}\right)^2 \cdot \frac{1}{\sin^2 \frac{\pi u}{\omega_2}}\) in eine Reihe nach Potenzen von \(u\), so haben wir für \(\wp(u)\) die Darstellung:
\[\begin{aligned} \wp(u) - \frac{1}{u^2} = - \frac{\eta_2}{\omega_2} &+ \frac{1}{3}\left(\frac{\pi}{\omega_2}\right)^2 + \frac{1}{3 \cdot 5}\left(\frac{\pi}{\omega_2}\right)^4 u^2 + \frac{2}{3 \cdot 7 \cdot 9}\left(\frac{\pi}{\omega_2}\right)^6 u^4 + \cdots \\ &- 8\left(\frac{\pi}{\omega_2}\right)^2 \cdot \sum_{m=1}^{\infty} \frac{m r^m}{1 - r^m} \cos \frac{2m\pi u}{\omega_2}. \end{aligned}\]
Hier bilde man auch noch die zweite und vierte Ableitung und setze in den drei so entspringenden Formeln \(u = 0\). Wir haben dann:
\[\begin{aligned} \left\{\wp(u) - \frac{1}{u^2}\right\}_{u=0} &= - \frac{\eta_2}{\omega_2} + \frac{1}{3}\left(\frac{\pi}{\omega_2}\right)^2 - 8\left(\frac{\pi}{\omega_2}\right)^2 \cdot \sum_{m=1}^{\infty} \frac{m r^m}{1 - r^m}, \\ \left\{\wp''(u) - \frac{6}{u^4}\right\}_{u=0} &= \frac{2}{15}\left(\frac{\pi}{\omega_2}\right)^4 + 32\left(\frac{\pi}{\omega_2}\right)^4 \cdot \sum_{m=1}^{\infty} \frac{m^3 r^m}{1 - r^m}, \\ \left\{\wp''''(u) - \frac{120}{u^6}\right\}_{u=0} &= \frac{16}{7 \cdot 9}\left(\frac{\pi}{\omega_2}\right)^6 - 128\left(\frac{\pi}{\omega_2}\right)^6 \cdot \sum_{m=1}^{\infty} \frac{m^5 r^m}{1 - r^m}. \end{aligned}\]
Die nämlichen Nullwerte berechne man jetzt andrerseits von den Darstellungen (1) \Go{de-1-1-5-s3}{§ 3} aus, wo sie bez. die Werte 0, \(\frac{g_2}{10}\), \(\frac{6g_3}{7}\) bekommen. Durch Identischsetzen der beiderseits gefundenen Werte kommen zunächst \emph{für \(g_2\) und \(g_3\) die neuen Entwicklungen}\Fn{Cf. H. \Go{de-f-I-446}{p. 446}. Die Überleitung der Formeln (1) \Go{de-1-1-5-s4}{§ 4} in die obigen Darstellungen von \(g_2\), \(g_3\) hat Hr. \Name{Hurwitz} in seiner soeben genannten Arbeit ohne Zuhilfenahme doppeltperiodischer Functionen geleistet.}
\NFolio{I}{153}\[\begin{aligned} \left(\frac{\omega_2}{2\pi}\right)^4 g_2 &= \frac{1}{12} + 20 \sum_{m=1}^{\infty} \frac{m^3 r^m}{1 - r^m}, \\ \left(\frac{\omega_2}{2\pi}\right)^6 g_3 &= \frac{1}{216} - \frac{7}{3} \sum_{m=1}^{\infty} \frac{m^5 r^m}{1 - r^m}. \end{aligned} \tag{1}\]
Ferner findet sich durch Vergeich\Sic{k021} der beiden Werte für \(\left\{\wp(u) - \frac{1}{u^2}\right\}_{u=0}\) eine Darstellung der Periode \(\eta_2\) des Integrals zweiter Gattung, aus welcher man hernach unter Gebrauch der Legendre'schen Relation eine ebensolche für \(\eta_1\) erlangt. Man kommt dabei auf:
\[\begin{aligned} \frac{3\eta_2\omega_2}{\pi^2} &= 1 - 24 \sum_{m=1}^{\infty} \frac{m r^m}{1 - r^m}, \\ \frac{3\eta_1\omega_1}{\pi^2} &= - \frac{6i\omega}{\pi} + \omega^2 - 24\omega^2 \sum_{m=1}^{\infty} \frac{m r^m}{1 - r^m}. \end{aligned} \tag{2}\]

Der Convergenzbezirk aller dieser Entwicklungen (1), (2) ist der Einheitskreis der \(r\)-Ebene. Thatsächlich wird aber für jedes der positiven Halbebene angehörige \(\omega\) der absolute Betrag von \(r = e^{2\pi i \omega}\) kleiner als 1, während dieser Betrag für reelles \(\omega\) gleich 1 ist. Für den uns allein interessierenden Bereich der positiven \(\omega\)-Halbebene sind somit die Entwicklungen (1), (2) unmittelbar brauchbar. In der negativen \(\omega\)-Halbebene convergieren die Reihenentwicklungen (1), (2) nicht mehr.

Der unendlich ferne Punkt der imaginären \(\omega\)-Axe giebt \(r = 0\) und entspricht also dem Nullpunkt der \(r\)-Ebene. Dabei giebt (1) als Grenzwert von \(g_2\):
\[g_2 = \frac{4}{3} \cdot \left(\frac{\pi}{\omega_2}\right)^4,\]
was in der That mit (2) \Go{de-f-I-127}{p. 127} in Übereinstimmung ist.

\SecHead{\SecMark{1-1-5-s6}{§ 6. Productdarstellung der Discriminante Δ. Die Modulgleichung in expliciter Form}}{§ 6.}{Productdarstellung der Discriminante \(\Delta\). Die Modulgleichung in expliciter Form.}
Mit Hilfe der Relationen (2) \Go{de-f-I-122}{pag. 122} können wir von den eben mitgeteilten Darstellungen der \(\eta_1\), \(\eta_2\) zu einer sehr wichtigen Productdarstellung für die Discriminante \(\Delta\) gelangen. Formeln (2) des vorigen Paragraphen gestatten die Schreibweise:
\[\begin{aligned} \frac{6i}{\pi} \eta_2 &= \frac{\partial \log \Delta}{\partial \omega_1} = \frac{\partial}{\partial \omega_1} \left\{2i\pi\omega + 24 \sum_{m=1}^{\infty} \log (1 - r^m)\right\}, \\ - \frac{6i}{\pi} \eta_1 &= \frac{\partial \log \Delta}{\partial \omega_2} = \frac{\partial}{\partial \omega_2} \left\{\log \omega_2^{-12} + 2\pi i \omega + 24 \sum_{m=1}^{\infty} \log (1 - r^m)\right\}. \end{aligned}\] \NFolio{I}{154}Integrieren wir beide Gleichungen und combinieren sie behufs Bestimmung der Integrationsconstanten, so kommt:
\[\log \Delta = \text{const.} + \log \omega_2^{-12} + 2\pi i \omega + \sum_{m=1}^{\infty} \log (1 - r^m)^{24}.\]
Unter \(c\) einen numerischen Factor verstanden, haben wir sonach:
\[\Delta = \frac{c}{\omega_2^{12}} r \prod_{m=1}^{\infty} (1 - r^m)^{24}.\]
Die Bestimmung des Factors \(c\) geschieht durch Rückgang auf (5) \Go{de-f-I-129}{pag. 129}, welche Formel für \(r = 0\) in erster Annäherung \(\left(\frac{2\pi}{\omega_2}\right)^{12} \cdot r\) als Wert von \(\Delta\) ergiebt. Es ist demnach \(c = (2\pi)^{12}\), und \emph{man gewinnt als Productdarstellung der Discriminante}\Fn{Zur Entwicklung von (1) vgl. man namentlich noch \Name{Hurwitz} in Math. Ann. Bd. 18 p. 551, 552. Die fundamentale Function \(\eta(\omega)\) in \Name{Dedekind}'s Arbeiten über elliptische Modulfunctionen (vgl. ausser der schon genannten Abhandlung in Crelle's Journ. Bd. 83 noch die \emph{Erläuterungen zu Riemann's Fragmenten über die Grenzfälle der elliptischen Modulfunctionen} in Riemann's Werken p. 438) ist identisch mit \(\sqrt{\frac{\omega_2}{2\pi}} \cdot \sqrt[24]{\Delta}\).}:
\[\Delta(\omega_1, \omega_2) = \left(\frac{2\pi}{\omega_2}\right)^{12} r \prod_{m=1}^{\infty} (1 - r^m)^{24}. \tag{1}\]

Dieses Product giebt den Wert von \(\Delta\) für jeden im Innern der positiven \(\omega\)-Halbebene gelegenen Punkt \(\omega\). Dass \(\Delta\) für jeden rationalen Punkt der reellen \(\omega\)-Axe d. i. in den Spitzen der Moduldreiecke verschwindet, tritt in (1) ebenso unmittelbar in Evidenz, wie dass im Innern der positiven Halbebene ein Nullpunkt von \(\Delta\) nicht mehr gelegen sein kann.

Aus den gewonnenen Darstellungen von \(g_2\), \(g_3\), \(\Delta\) ergiebt sich nun auch endlich \emph{die explicite Darstellung der Modulgleichung}, nämlich in der Form:
\[\begin{aligned} J : J - 1 : 1 = &\left(\frac{1}{12} + 20 \sum_{m=1}^{\infty} \frac{m^3 e^{2m\pi i \omega}}{1 - e^{2m\pi i \omega}}\right)^3 \\ &: 27 \left(\frac{1}{216} - \frac{7}{3} \sum_{m=1}^{\infty} \frac{m^5 e^{2m\pi i \omega}}{1 - e^{2m\pi i \omega}}\right)^2 \\ &: e^{2\pi i \omega} \prod_{m=1}^{\infty} (1 - e^{2m\pi i \omega})^{24}. \end{aligned} \tag{2}\]

\NFolio{I}{155}\SecHead{\SecMark{1-1-5-s7}{§ 7. Die Function σ(u|ω₁, ω₂)}}{§ 7.}{Die Function \(\sigma(u\,|\,\omega_1,\penalty300  \omega_2)\).}
Nachdem durch die vorangehenden Mitteilungen die Entwicklungen des vierten Kapitels ergänzt wurden, kommen die nun folgenden Sätze über die \(\sigma\)- und \(\vartheta\)-Functionen erst unten im vierten Abschnitt zur Verwendung. Doch schliessen wir sie bereits hier an, um nicht späterhin noch einmal zu einem Excurse genötigt zu sein.

Wir bilden uns zuvörderst das Integral\Fn{Man beachte, dass hier, wie sogleich in (3), durch die angehängte Reihenentwicklung die Integrationsconstante jedesmal mitbestimmt ist.}
\[Z(u) = \int \wp(u) du = - \frac{1}{u} + \frac{g_2}{2^2 \cdot 3 \cdot 5} \cdot u^3 + \frac{g_3}{2^2 \cdot 5 \cdot 7} u^5 + \cdots, \tag{1}\]
das sich durch die Substitution
\[\wp(u) = y, \quad du = \frac{dy}{\sqrt{4y^3 - g_2 y - g_3}}\]
sogleich als \emph{Integral zweiter Gattung} zu erkennen giebt (cf. \Go{de-f-I-33}{p. 33}). Man hat demgemäss die Formeln
\[Z(u + \omega_1) = Z(u) - \eta_1, \quad Z(u + \omega_2) = Z(u) - \eta_2, \tag{2}\]
sowie den Satz, dass \(Z(u)\) in den Gitterpunkten \(m_1\omega_1 + m_2\omega_2\) unendlich wird wie
\[- \frac{1}{u - m_1\omega_1 - m_2\omega_2}.\]
Integrieren wir nochmals
\[\int Z(u) du = - \log u + \frac{g_2}{2^4 \cdot 3 \cdot 5} \cdot u^4 + \frac{g_3}{2^3 \cdot 3 \cdot 5 \cdot 7} u^6 + \cdots \tag{3}\]
und gehen dann zu
\[\sigma(u\,|\,\omega_1, \omega_2) = e^{-\int Z(u) du} = u - \frac{g_2}{2^4 \cdot 3 \cdot 5} u^5 - \frac{g_4}{2^3 \cdot 3 \cdot 5 \cdot 7} u^7 - \cdots,\text{\Sic{k022}} \tag{4}\]
so haben wir eine Function erlangt, \emph{die in den Gitterpunkten einfach verschwindet und im übrigen in der ganzen endlichen \(u\)-Ebene endlich und von Null verschieden ist.}

Die solchergestalt erhaltene Weierstrass'sche \(\sigma\)-Function erweist sich für die ganze Theorie der doppeltperiodischen Functionen als fundamental. Ihre wesentlichsten Eigenschaften sind die folgenden. Sie ist eine \emph{ungerade Function ihres ersten Argumentes}:
\[\sigma(-u) = - \sigma(u), \tag{5}\]
sie ist in ihren \emph{drei} Argumenten \(u\), \(\omega_1\), \(\omega_2\) \emph{homogen in erster Dimension}:
\[\sigma(\nu u | \nu\omega_1, \nu\omega_2) = \nu\sigma(u\,|\,\omega_1, \omega_2), \tag{6}\] \NFolio{I}{156}sie zeigt gegenüber Modulsubstitutionen das Verhalten einer \emph{zur Gesamtgruppe gehörenden Modulform}:
\[\sigma(u | \alpha\omega_1 + \beta\omega_2, \gamma\omega_1 + \delta\omega_2) = \sigma(u\,|\,\omega_1, \omega_2), \tag{7}\]
sie nimmt endlich bei Vermehrung von \(u\) um Perioden \emph{eine Exponentialgrösse als Factor} an, indem man in der That von (2) aus leicht die Formeln gewinnt:
\[\sigma(u + \omega_1) = - e^{\eta_1\left(u + \frac{\omega_1}{2}\right)} \cdot \sigma(u), \quad \sigma(u + \omega_2) = - e^{\eta_2\left(u + \frac{\omega_2}{2}\right)} \cdot \sigma(u), \tag{8}\]
von denen man unter Anwendung der Legendre'schen Relation zu der allgemeineren aufsteigt\Fn{Man vgl. hierzu durchweg S. p. 5 u. f., H. Kap. 6.}:
\[\begin{gathered} \sigma(u + m_1\omega_1 + m_2\omega_2) = \\ (-1)^{m_1 m_2 + m_1 + m_2} \cdot e^{(m_1\eta_1 + m_2\eta_2)\left(u + \frac{m_1\omega_1 + m_2\omega_2}{2}\right)} \cdot \sigma(u). \end{gathered} \tag{9}\]

\SecHead{\SecMark{1-1-5-s8}{§ 8. Productdarstellung der σ-Function}}{§ 8.}{Productdarstellung der \(\sigma\)-Function.}
An analytischen Darstellungen der \(\sigma\)-Function haben wir soeben bereits in (4) \Go{de-1-1-5-s7}{§ 7} die Reihe nach positiven Potenzen von \(u\) kennen gelernt. Dieselbe convergiert für alle endlichen Werte von \(u\), sofern der Quotient \(\omega\) der Perioden eine nicht-reelle Grösse ist. Eine fundamentale Darstellung in Gestalt eines doppelt-unendlichen Productes sehe man in S. p. 5 Formel (1) nach. Wir überspringen dieselbe, da sie weiterhin nicht zur Verwendung kommt. Dagegen ist für uns die folgende Productdarstellung\Fn{Cf. S. p. 8, H. \Go{de-f-I-400}{p. 400}.} wichtig:
\[\begin{aligned} \sigma(u\,|\,\omega_1, \omega_2) = &\frac{\omega_2}{\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \sin \frac{\pi u}{\omega_2} \cdot \\ &\prod_{m=1}^{\infty} \frac{\sin \left(m\omega - \frac{u}{\omega_2}\right)\pi \cdot \sin \left(m\omega + \frac{u}{\omega_2}\right)\pi}{\sin^2 m\omega\pi}. \end{aligned} \tag{1}\]

Unter Gebrauch der Bezeichnungen
\[e^{2\pi i \omega} = r, \quad e^{\frac{2\pi i u}{\omega_2}} = z\]
nimmt diese Entwicklung auch noch die anderen Formen an:
\[\sigma(u) = \frac{\omega_2}{\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \sin \frac{\pi u}{\omega_2} \cdot \prod_{m=1}^{\infty} \frac{1 - 2r^m \cos \frac{2\pi u}{\omega_2} + r^{2m}}{(1 - r^m)^2}, \tag{2}\]
\[\sigma(u) = \frac{\omega_2}{\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \frac{z^{\frac{1}{2}} - z^{-\frac{1}{2}}}{2i} \cdot \prod_{m=1}^{\infty} \frac{1 - r^m z^{-1}}{1 - r^m} \cdot \prod_{m=1}^{\infty} \frac{1 - r^m z}{1 - r^m}. \tag{3}\]

\NFolio{I}{157}\SecHead{\SecMark{1-1-5-s9}{§ 9. Darstellung doppeltperiodischer Functionen durch σ(u)}}{§ 9.}{Darstellung doppeltperiodischer Functionen durch \(\sigma(u)\).}
Eine wichtige Verwendung findet die \(\sigma\)-Function bei der Darstellung doppeltperiodischer Functionen \(n^{\text{ten}}\) Grades\Fn{Cf. S. p. 15, H. \Go{de-f-I-209}{p. 209} u. f.}. Sei \(\varphi(u)\) eine solche, deren \(n\) Nullpunkte in einem ersten Periodenparallelogramme bei \(u = a_1\), \(a_2, \cdots a_n\) gelegen sind, während die \(n\) Unstetigkeitspunkte in dem nämlichen Parallelogramm \(u = b_1\), \(b_2, \cdots b_n\) sind. Es gilt alsdann zufolge des Abel'schen Theorems\Fn{Man sehe z. B. H. \Go{de-f-I-215}{p. 215}.} zwischen diesen Werten von \(u\) die Relation
\[\sum_{i=1}^{n} (b_i - a_i) = m_1\omega_1 + m_2\omega_2, \tag{1}\]
wo \(m_1\), \(m_2\) zwei bestimmte ganze Zahlen sind. Um jetzt eine Darstellung von \(\varphi(u)\) durch die \(\sigma\)-Function zu leisten, bilde man den Quotienten
\[\frac{\sigma(u - a_1) \sigma(u - a_2) \cdots \sigma(u - a_n)}{\sigma(u - b_1) \sigma(u - b_2) \cdots \sigma(u - b_n)}.\]
Derselbe stellt eine eindeutige Function von \(u\) dar, welche die Null- und Unstetigkeitspunkte genau mit \(\varphi(u)\) gemein hat. Bei Vermehrung des \(u\) um Perioden verhält sich der Quotient gerade so, wie die Exponentialgrösse
\[e^{(m_1\eta_1 + m_2\eta_2)u},\]
wie aus (8) \Go{de-1-1-5-s7}{§ 7} folgt. Aber diese Exponentialgrösse wird in der ganzen endlichen \(u\)-Ebene nirgends Null oder unendlich. \emph{Deshalb stellt uns die Verbindung}
\[e^{-(m_1\eta_1 + m_2\eta_2)u} \cdot \frac{\sigma(u - a_1) \sigma(u - a_2) \cdots \sigma(u - a_n)}{\sigma(u - b_1) \sigma(u - b_2) \cdots \sigma(u - b_n)}\]
\emph{eine doppeltperiodische Function mit den Null- und Unstetigkeitsstellen von \(\varphi(u)\) vor.} Nach bekannten Sätzen kann dieselbe von \(\varphi(u)\) nur mehr um einen von \(u\) unabhängigen Factor abweichen, so dass wir für \(\varphi(u)\) die Darstellung gewinnen:
\[\varphi(u) = C \cdot e^{-(m_1\eta_1 + m_2\eta_2)u} \cdot \frac{\sigma(u - a_1) \sigma(u - a_2) \cdots \sigma(u - a_n)}{\sigma(u - b_1) \sigma(u - b_2) \cdots \sigma(u - b_n)}. \tag{2}\]

Beispiele für diese allgemeine Formel sind die Darstellungen\Fn{Cf. H. \Go{de-f-I-196}{p. 196}.} von \(\wp(u)\) und \(\wp'(u)\). Verschwindet \(\wp(u)\) für \(u = a\), so hat man
\[\begin{aligned} \wp(u) &= - \frac{\sigma(u - a) \cdot \sigma(u + a)}{\sigma^2(a) \cdot \sigma^2(u)}, \\ \wp'(u) &= - \frac{2\sigma\left(u - \frac{\omega_1}{2}\right) \cdot \sigma\left(u - \frac{\omega_2}{2}\right) \cdot \sigma\left(u + \frac{\omega_1 + \omega_2}{2}\right)}{\sigma\left(\frac{\omega_1}{2}\right) \cdot \sigma\left(\frac{\omega_2}{2}\right) \cdot \sigma\left(\frac{\omega_1 + \omega_2}{2}\right) \cdot \sigma^3(u)}, \end{aligned} \tag{3}\] \NFolio{I}{158}wie man auch auf Grund der nämlichen Schlussweise leicht
\[\wp(u) - \wp(v) = - \frac{\sigma(u - v) \cdot \sigma(u + v)}{\sigma^2(u) \cdot \sigma^2(v)} \tag{4}\]
nachweist\Fn{Aus (3) folgert man leicht \(e_1 = \wp\left(\frac{\omega_1}{2}\right)\), \(e_2 = \wp\left(\frac{\omega_2}{2}\right)\), \(e_3 = \wp\left(\frac{\omega_1 + \omega_2}{2}\right)\).}.

\SecHead{\SecMark{1-1-5-s10}{§ 10. Die Functionen σλ, μ(u|ω₁, ω₂)}}{§ 10.}{Die Functionen \(\sigma_{\lambda, \mu}(u\,|\,\omega_1,\penalty300  \omega_2)\).}
Besonders folgenreich wird für uns die Betrachtung desjenigen Falles der Formel (2) \Go{de-1-1-5-s9}{§ 9}, dass alle \(n\) Nullpunkte von \(\varphi(u)\) in einen einzigen \(u = a\) und gleichfalls alle \(n\) Unstetigkeitspunkte in einen \(u = b\) concidieren\Sic{k023}. Wir setzen dann insbesondere noch voraus, dass \(u = b\) der Nullpunkt der \(u\)-Ebene sei, so dass zufolge (1) \Go{de-1-1-5-s9}{§ 9}
\[a = \frac{\lambda\omega_1 + \mu\omega_2}{n} \tag{1}\]
wird, mit \emph{ganzen} Zahlen \(\lambda\), \(\mu\). Wir können hier \(\lambda\) und \(\mu\) auf die Werte \(\lambda\), \(\mu = 0,\penalty300  1,\penalty300  2,\penalty300  \cdots (n - 1)\) eingeschränkt denken. Da überdies noch die Combination \(\lambda = \mu = 0\) \(\varphi(u)\) zu einer von \(u\) unabhängigen Constanten macht und also nicht weiter in Betracht kommt, so bleiben noch \((n^2 - 1)\) brauchbare Combinationen \(\lambda\), \(\mu\) über. Ihnen entsprechen ebenso viele Functionen, die wir
\[\varphi_{\lambda, \mu}(u) = C_{\lambda, \mu} e^{(\lambda\eta_1 + \mu\eta_2)u} \cdot \frac{\sigma^n\left(u - \frac{\lambda\omega_1 + \mu\omega_2}{n}\right)}{\sigma^n(u)}\]
schreiben.

Hier ist es nun sehr wichtig, \emph{dass auch die \(n^{\text{te}}\) Wurzel aus einer beliebigen dieser Grössen noch eine eindeutige Function von \(u\) ist:}
\[\tau_{\lambda, \mu}(u) = \sqrt[n]{\varphi_{\lambda, \mu}(u)} = c_{\lambda, \mu} \cdot e^{\frac{\lambda_1\eta_1 + \mu\eta_2}{n} \cdot u} \cdot \frac{\sigma\left(u - \frac{\lambda\omega_1 + \mu\omega_2}{n}\right)}{\sigma(u)}.\text{\Sic{k024}} \tag{2}\]
Diese Function wird im Parallelogramme nur einmal Null und einmal unendlich, aber sie ändert sich bei Vermehrung von \(u\) um Perioden, allgemein gesagt, um eine multiplicative \(n^{\text{te}}\) Einheitswurzel. \emph{Es findet sich nämlich ohne Mühe auf Grund von \((9)\) § \(7\):}
\[\tau_{\lambda, \mu}(u + m_1\omega_1 + m_2\omega_2) = e^{\frac{2i\pi}{n}(m_1\mu - m_2\lambda)} \cdot \tau_{\lambda, \mu}(u). \tag{3}\]

Die Constante \(c_{\lambda, \mu}\), welche für jede unserer \((n^2 - 1)\) Functionen in besonderer Weise gewählt werden kann, bleibt hier völlig ausser Betracht. Immerhin wollen wir doch schon beiläufig mitteilen, dass sie in einem späteren Abschnitt in eigentümlicher Weise bestimmt wird. Sie ist nur von \(u\) unabhängig, kann aber ganz wohl noch eine Function der Perioden sein. Um späterhin ein möglichst einfaches \NFolio{I}{159}Verhalten unserer Functionen gegenüber den Modulsubstitutionen zu erzwingen, wird sich die Einführung der folgenden Grösse als zweckmässig erweisen\Fn{In dieser Form hat \Name{Klein} die \(\sigma_{\lambda, \mu}(u)\) im ersten Abschnitt der Abhandlung: \emph{Über die elliptischen Normalcurven der \(n^{\text{ten}}\) Ordnung und zugehörige Modulfunctionen der \(n^{\text{ten}}\) Stufe} (Abh. der Kgl. Sächs. Ges. d. W. Bd. 13 Nr. 4, 1885) gegeben.}:
\[\sigma_{\lambda, \mu}(u\,|\,\omega_1, \omega_2) = e^{\frac{\lambda\eta_1 + \mu\eta_2}{n}\left(u - \frac{\lambda\omega_1 + \mu\omega_2}{2n}\right)} \sigma\left(u - \frac{\lambda\omega_1 + \mu\omega_2}{n}\right). \tag{4}\]
Es ist dann insbesondere \(\sigma_{0, 0}(u) = \sigma(u)\) und man hat:
\[\tau_{\lambda, \mu}(u\,|\,\omega_1, \omega_2) = \frac{\sigma_{\lambda, \mu}(u\,|\,\omega_1, \omega_2)}{\sigma(u\,|\,\omega_1, \omega_2)}. \tag{5}\]
Ohne irgend auf die Bedeutung dieser Wahl für \(c_{\lambda, \mu}\) hier einzugehen, wollen wir doch die durch (4) definierten Grössen im besonderen Falle \(n = 2\) noch näher verfolgen, um auf die Weise den Übergang zu den Jacobi'schen \(\vartheta\)-Functionen zu finden.

\SecHead{\SecMark{1-1-5-s11}{§ 11. Übergang zu den ϑ-Functionen}}{§ 11.}{Übergang zu den \(\vartheta\)-Functionen.}
Für \(n = 2\) haben wir unter Einschluss von \(\sigma_{0, 0}(u) = \sigma(u)\) im ganzen vier Functionen \(\sigma_{\lambda, \mu}(u)\), für welche wir aus (2) \Go{de-1-1-5-s8}{§ 8} die nachstehenden Productdarstellungen gewinnen\Fn{Die von \Name{Weierstrass} aufgestellten Functionen \(\sigma_1(u)\), \(\sigma_2(u)\), \(\sigma_3(u)\) sind \[\sigma_1(u) = \frac{\sigma_{01}(u)}{\sigma_{01}}, \quad \sigma_2(u) = \frac{\sigma_{11}(u)}{\sigma_{11}}, \quad \sigma_3(u) = \frac{\sigma_{10}(u)}{\sigma_{10}},\] wenn wir allgemein mit \(\sigma_{\lambda, \mu}\) den Wert von \(\sigma_{\lambda, \mu}(u)\) für \(u = 0\) verstehen. Man vgl. übrigens S. p. 36 und H. \Go{de-f-I-188}{p. 188}.}:
\[\begin{aligned} \sigma(u) &= \frac{\omega_2}{\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \sin \frac{\pi u}{\omega_2} \cdot \frac{\prod\limits_{m=1}^{\infty} \left(1 - 2r^m \cos \frac{2\pi u}{\omega_2} + r^{2m}\right)}{\prod\limits_{m=1}^{\infty} (1 - r^m)^2}, \\ \sigma_{10}(u) &= \frac{\omega_2}{2i\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \frac{\prod\limits_{m=1}^{\infty} \left(1 - 2r^{\frac{2m-1}{2}} \cos \frac{2\pi u}{\omega_2} + r^{2m-1}\right)}{r^{\frac{1}{8}} \prod\limits_{m=1}^{\infty} (1 - r^m)^2}, \\ \sigma_{01}(u) &= - \frac{\omega_2}{\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \cos \frac{\pi u}{\omega_2} \cdot \frac{\prod\limits_{m=1}^{\infty} \left(1 + 2r^m \cos \frac{2\pi u}{\omega_2} + r^{2m}\right)}{\prod\limits_{m=1}^{\infty} (1 - r^m)^2}, \\ \sigma_{11}(u) &= - \frac{1 + i}{\sqrt{2}} \cdot \frac{\omega_2}{2\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \frac{\prod\limits_{m=1}^{\infty} \left(1 + 2r^{\frac{2m-1}{2}} \cos \frac{2\pi u}{\omega_2} + r^{2m-1}\right)}{r^{\frac{1}{8}} \prod\limits_{m=1}^{\infty} (1 - r^m)^2}. \end{aligned} \tag{1}\]

\NFolio{I}{160}Die hier auftretenden Producte lassen jetzt eine elegante Reihenentwicklung zu, wenn wir auf eine von \Name{Jacobi}\Fn{Man sehe „Fundamenta nova theoriae functionum ellipticarum“ (Königsberg, 1829) Artikel 64.} aufgestellte identische Gleichung zurückgehen:
\[\prod_{m=1}^{\infty} \left(1 + r^{\frac{2m-1}{2}} z\right)\left(1 + r^{\frac{2m-1}{2}} z^{-1}\right) = \frac{1 + \sum\limits_{m=1}^{\infty} r^{\frac{m^2}{2}} (z^m + z^{-m})}{\prod\limits_{m=1}^{\infty} (1 - r^m)}.\]
In der That setzen sich die bei \(\sigma_{10}(u)\) und \(\sigma_{11}(u)\) auftretenden Producte auf Grund dieser Gleichung direct in Reihen um und aus diesen leiten wir dann für die beiden anderen Producte entsprechende Reihen ab. \emph{Die dergestalt zu Tage tretenden Reihen sind nun direct die Jacobi'schen \(\vartheta\)-Functionen:}
\[\begin{aligned} \vartheta_0\left(\frac{\pi u}{\omega_2}, r\right) &= 1 - 2r^{\frac{1}{2}} \cos \frac{2u\pi}{\omega_2} + 2r^{\frac{4}{2}} \cos \frac{4u\pi}{\omega_2} - 2r^{\frac{9}{2}} \cos \frac{6u\pi}{\omega_2} + \cdots, \\ \vartheta_1\left(\frac{\pi u}{\omega_2}, r\right) &= 2r^{\frac{1}{8}} \sin \frac{\pi u}{\omega_2} - 2r^{\frac{9}{8}} \sin \frac{3\pi u}{\omega_2} + 2r^{\frac{25}{8}} \sin \frac{5\pi u}{\omega_2} - \cdots, \\ \vartheta_2\left(\frac{\pi u}{\omega_2}, r\right) &= 2r^{\frac{1}{8}} \cos \frac{\pi u}{\omega_2} + 2r^{\frac{9}{8}} \cos \frac{3\pi u}{\omega_2} + 2r^{\frac{25}{8}} \cos \frac{5\pi u}{\omega_2} + \cdots, \\ \vartheta_3\left(\frac{\pi u}{\omega_2}, r\right) &= 1 + 2r^{\frac{1}{2}} \cos \frac{2u\pi}{\omega_2} + 2r^{\frac{4}{2}} \cos \frac{4u\pi}{\omega_2} + 2r^{\frac{9}{2}} \cos \frac{6u\pi}{\omega_2} + \cdots. \end{aligned} \tag{2}\]

Indem man die in diesen Reihen auftretenden trigonometrischen Functionen durch ihre bezüglichen Ausdrücke in der Exponentialgrösse ersetzt, nehmen diese Reihenentwicklungen die andere vielfach zur Verwendung kommende Gestalt an:
\[\begin{aligned} \vartheta_0\left(\frac{\pi u}{\omega_2}, r\right) &= \sum_{m=-\infty}^{\infty} e^{m^2\omega\pi i + m\left(\frac{2u}{\omega_2} - 1\right)\pi i}, \\ \vartheta_1\left(\frac{\pi u}{\omega_2}, r\right) &= \sum_{m=-\infty}^{\infty} e^{\left(m + \frac{1}{2}\right)^2 \omega\pi i + \left(m + \frac{1}{2}\right)\left(\frac{2u}{\omega_2} - 1\right)\pi i}, \\ \vartheta_2\left(\frac{\pi u}{\omega_2}, r\right) &= \sum_{m=-\infty}^{\infty} e^{\left(m + \frac{1}{2}\right)^2 \omega\pi i + \left(m + \frac{1}{2}\right)\frac{2u}{\omega_2}\pi i}, \\ \vartheta_3\left(\frac{\pi u}{\omega_2}, r\right) &= \sum_{m=-\infty}^{\infty} e^{m^2\omega\pi i + m \cdot \frac{2u}{\omega_2}\pi i}. \end{aligned} \tag{3}\]

\NFolio{I}{161}Indem wir hier die auf den linken Seiten der letzten Formeln für die Reihen eingeführte Bezeichnungsweise benutzen, kommt unter Gebrauch der \Go{de-f-I-154}{p. 154} für die Discriminante \(\Delta(\omega_1, \omega_2)\) aufgestellten Productentwicklung aus (1) folgende \emph{Beziehung zwischen Jacobi's \(\vartheta\)-Functionen und den zu \(n = 2\) gehörenden \(\sigma_{\lambda, \mu}(u)\)}:
\[\begin{aligned} \sigma(u\,|\,\omega_1, \omega_2) &= \frac{e^{\frac{\eta_2 u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2\pi}} \sqrt[8]{\Delta}} \cdot \vartheta_1\left(\frac{\pi u}{\omega_2}, r\right), \\ \sigma_{10}(u\,|\,\omega_1, \omega_2) &= \frac{-i e^{\frac{\eta_2 u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2\pi}} \sqrt[8]{\Delta}} \cdot \vartheta_0\left(\frac{\pi u}{\omega_2}, r\right), \\ \sigma_{01}(u\,|\,\omega_1, \omega_2) &= \frac{-e^{\frac{\eta_2 u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2\pi}} \sqrt[8]{\Delta}} \cdot \vartheta_2\left(\frac{\pi u}{\omega_2}, r\right), \\ \sigma_{11}(u\,|\,\omega_1, \omega_2) &= \frac{-\frac{1 + i}{\sqrt{2}} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2\pi}} \sqrt[8]{\Delta}} \cdot \vartheta_3\left(\frac{\pi u}{\omega_2}, r\right). \end{aligned} \tag{4}\]

Die \(\vartheta\)-Functionen sind entgegen den \(\sigma_{\lambda, \mu}(u)\) von nullter Dimension in \(u\), \(\omega_1\), \(\omega_2\); sie enthalten auch die Perioden nicht mehr wie diese symmetrisch, verhalten sich vielmehr besonders einfach gegen \(\omega_2\), indem sie entweder geradezu um \(\omega_2\) periodisch sind oder bei Vermehrung von \(u\) um \(\omega_2\) nur das Zeichen wechseln. Im einzelnen ist das Verhalten der \(\vartheta\) bei Vermehrung von \(u\) um \(\omega_1\) und \(\omega_2\) durch das Formelsystem zum Ausdruck gebracht\Fn{Cf. S. p. 44, 45 und H. \Go{de-f-I-254}{p. 254}.}:
\[\begin{aligned} \vartheta_0\left(\frac{\pi u}{\omega_2} + \omega, r\right) &= - e^{-\left(\frac{2u}{\omega_2} + \omega\right)\pi i} \vartheta_0\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_1\left(\frac{\pi u}{\omega_2} + \omega, r\right) &= - e^{-\left(\frac{2u}{\omega_2} + \omega\right)\pi i} \vartheta_1\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_2\left(\frac{\pi u}{\omega_2} + \omega, r\right) &= e^{-\left(\frac{2u}{\omega_2} + \omega\right)\pi i} \vartheta_2\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_3\left(\frac{\pi u}{\omega_2} + \omega, r\right) &= e^{-\left(\frac{2u}{\omega_2} + \omega\right)\pi i} \vartheta_3\left(\frac{\pi u}{\omega_2}, r\right), \end{aligned}\text{\Sic{k025}\Sic{k026}\Sic{k027}\Sic{k028}} \tag{5}\]
\NFolio{I}{162}\[\begin{aligned} \vartheta_0\left(\frac{\pi u}{\omega_2} + 1, r\right) &= \vartheta_0\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_1\left(\frac{\pi u}{\omega_2} + 1, r\right) &= - \vartheta_1\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_2\left(\frac{\pi u}{\omega_2} + 1, r\right) &= - \vartheta_2\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_3\left(\frac{\pi u}{\omega_2} + 1, r\right) &= \vartheta_3\left(\frac{\pi u}{\omega_2}, r\right). \end{aligned}\text{\Sic{k029}\Sic{k030}\Sic{k031}\Sic{k032}} \tag{6}\]

Die grosse Bedeutung der \(\vartheta\)-Functionen ist in der ausserordentlichen Eleganz ihrer Reihenentwicklungen (2) begründet, welche eben dieser ihrer Einfachheit wegen künftighin bei den verschiedensten Gelegenheiten zu brauchen sind. Solches wird insbesondere im vierten Abschnitte der Fall sein.

\clearpage
\Drop{\Here-1-2-0}{2}{II. Behandlung des gruppentheoretischen Grundproblems}
\UnitStart{1-2-1}{3}{II, 1. Von den linearen Substitutionen einer Variabelen und ihrer geometrischen Deutung}{4}
\NFolio{I}{163}\PartHead{Zweiter Abschnitt.}{Behandlung des gruppentheoretischen Grundproblems.}
\ChapNo{Erstes Kapitel.}\ChapTitle{Von den linearen Substitutionen einer Variabelen und ihrer geometrischen Deutung.}
Im vierten Kapitel des voraufgehenden Abschnitts hatten wir die beiden Probleme angekündigt, deren Behandlung die nun folgenden Abschnitte gewidmet sein sollen. Unter diesen beiden Problemen verlangt das zweite, functionentheoretische die voraufgehende Erledigung des ersten, gruppentheoretischen. Beginnen wir also mit diesem und versuchen, \emph{die Untergruppen der Modulgruppe aufzufinden und zu untersuchen.}

Die Modulsubstitutionen waren specielle Beispiele linear-gebrochener Substitutionen einer Variabelen. Wir haben schon oben gesehen, dass alle solche Substitutionen geometrisch zu den als \emph{Kreisverwandtschaften} bezeichneten conformen Abbildungen hinführen. Für die künftigen Zwecke ist indes mit dieser Angabe die Lehre von der geometrischen Bedeutung der linear-gebrochenen Substitutionen noch nicht hinreichend durchgebildet, und wir gehen daher vorerst daran, in diesem Betracht die nötige Ergänzung zu schaffen. Unsere Betrachtung wird leicht verständlicher Weise zu den Entwicklungen im dritten Kapitel des vorigen Abschnitts mannigfache Beziehungspunkte darbieten.

\SecHead{\SecMark{1-2-1-s1}{§ 1. Arteinteilung der linearen Substitutionen einer Veränderlichen}}{§ 1.}{Arteinteilung der linearen Substitutionen einer Veränderlichen.}
Indem wir unter \(z\) eine complexe Variabele verstehen, sei uns in
\[z' = \frac{az + b}{cz + d} \tag{1}\]
eine allgemeine lineare Substitution vorgelegt. Wir werden dabei fortan \(z\) und \(z'\) (und dadurch werden unsere neuen Betrachtungen ihr Charakteristisches \NFolio{I}{164}erhalten) stets \emph{in derselben complexen Ebene} deuten. Diese Ebene ist dann vermöge (1) ein-eindeutig auf sich selbst bezogen. Es lassen sich dabei \emph{zwei} Lagen von \(z\) ausfindig machen, für welche der zugeordnete Punkt \(z'\) eben wieder mit \(z\) zusammenfällt; setzt man nämlich in (1) \(z' = z\), so kommt für \(z\) die quadratische Gleichung:
\[cz^2 + (d - a)z - b = 0,\]
deren beide Wurzeln die gemeinten beiden Werte von \(z\) ergeben. Nennen wir diese sich selbst entsprechenden Punkte Fixpunkte, so folgt der Satz: \emph{Die Substitution \((1)\) besitzt zwei Fixpunkte, nämlich:}
\[z_1, z_2 = \frac{a - d \pm \sqrt{(a - d)^2 + 4bc}}{2c}. \tag{2}\]

Jetzt sondern wir die Substitutionen (1) in \emph{zwei Arten}, deren erste die Substitutionen \emph{mit getrennt liegenden Fixpunkten}, deren zweite diejenigen \emph{mit zusammenfallenden Fixpunkten} umfasst. Eine Substitution der zweiten Art, durch die Bedingung
\[(a - d)^2 + 4bc = 0\]
charakterisiert, soll auch eine \emph{parabolische} Substitution heissen.

Die Substitutionen der ersten Art d. i. diejenigen mit getrennt liegenden Fixpunkten verteilen wir noch auf Unterarten. Es ist \(\frac{z' - z_1}{z' - z_2}\) eine lineare Function von \(z\), die für \(z = z_1\) verschwindet und für \(z = z_2\) unendlich wird. Demgemäss muss sich Substitution (1) auf die Form bringen lassen:
\[\frac{z' - z_1}{z' - z_2} = k \cdot \frac{z - z_1}{z - z_2}, \tag{3}\]
und man berechnet in der That sehr leicht für den hier auftretenden Factor \(k\) die Form:
\[k = \frac{(a + d - \sqrt{(a - d)^2 + 4bc})^2}{4(ad - bc)}.\]
Sei jetzt der absolute Betrag von \(k\) mit \(\varkappa\) bezeichnet, so schreiben wir \(k = \varkappa \cdot e^{\vartheta i}\) und sondern unsere Substitutionen mit getrennt liegenden Fixpunkten noch weiter in folgende drei Unterarten:

I. In eine erste Unterart fassen wir die Substitutionen mit \(\vartheta = 0\) zusammen und benennen sie als \emph{hyperbolische} Substitutionen. Bei ihnen ist sonach \(k = \varkappa\) eine reelle positive Zahl:
\[\frac{z' - z_1}{z' - z_2} = \varkappa \cdot \frac{z - z_1}{z - z_2}.\]

II. Die zweite Unterart bestehe aus den Substitutionen mit \(\varkappa = 1\), für welche demnach \(k\) eine complexe Zahl vom absoluten Betrage 1 ist:
\NFolio{I}{165}\[\frac{z'-z_1}{z'-z_2}=e^{\vartheta i}\cdot\frac{z-z_1}{z-z_2}.\]
Substitutionen dieser Form nennen wir weiterhin \emph{elliptische}\Fn{Die Namen „elliptische“, „parabolische“, „hyperbolische“ Substitutionen sind von \Name{Klein} in der \Go{de-f-I-142}{p. 142} genannten Arbeit über elliptische Functionen und Gleichungen fünften Grades, Math. Ann. Bd. 14 (1878), eingeführt. Es sind das übrigens Benennungen, die einer verbreiteten Ausdrucksweise der Geometrie nachgebildet sind. So z. B. spricht \Name{Steiner} von elliptischen, parabolischen oder hyperbolischen Involutionen auf einer Geraden, je nachdem die beiden Doppelpunkte der Involution conjugiert imaginär, zusammenfallend oder drittens reell getrennt liegend sind. Des ferneren benennt man den einzelnen Punkt einer krummen Fläche als einen elliptischen, parabolischen oder hyperbolischen, je nachdem die beiden in ihm an die Fläche zu legenden Haupttangenten imaginär, zusammenfallend oder reell getrennt sind. U. s. w.}.

III. Endlich sollen Substitutionen, für welche zugleich \(\varkappa\gtrless 1\) und \(\vartheta\) von Null verschieden ist, \emph{loxodromische} heissen. Es ist ersichtlich, dass sich jede loxodromische Substitution durch Combination einer gewissen hyperbolischen mit einer gewissen elliptischen Substitution erzielen lässt\Fn{Der Name „loxodromische Substitution“, dessen Bedeutung sogleich (\Go{de-1-2-1-s3}{§ 3}) mitgeteilt wird, ist von \Name{Klein} in der Abhandlung \emph{„Neue Beiträge zur Riemann'schen Functionentheorie“} Math. Ann. Bd. 21 (1882) benutzt. Die loxodromischen Substitutionen kommen übrigens nur noch in den nächsten Paragraphen beiläufig in Betracht; späterhin treten sie bei den von uns anzustellenden Untersuchungen nicht mehr auf.}.

\SecHead{\SecMark{1-2-1-s2}{§ 2. Geometrische Deutung der Substitutionen mit getrennt liegenden Fixpunkten für besondere Lage der letzteren}}{§ 2.}{Geometrische Deutung der Substitutionen mit getrennt liegenden Fixpunkten für besondere Lage der letzteren.}
Indem wir hier vorerst die Substitutionen mit getrennt liegenden Fixpunkten des näheren verfolgen, wollen wir eine geometrische Deutung derselben benutzen, welche den verschiedenen Charakter der drei soeben namhaft gemachten Unterarten sehr anschaulich macht. Den einzelnen Punkt \(z\), dem vermöge (3) \Go{de-1-2-1-s1}{§ 1} der Punkt \(z'\) entspricht, denken wir zu dem Zwecke auf einer in der complexen Ebene \emph{continuierlich verlaufenden Bahn} in \(z'\) übergeführt. Den so von \(z\) nach \(z'\) wandernden Punkt nennen wir \(\zeta\), und zwar wollen wir seine Bahn durch die Gleichung festlegen:
\[\frac{\zeta-z_1}{\zeta-z_2}=k^\eta\cdot\frac{z-z_1}{z-z_2},\tag{1}\]
in welcher \(\eta\) als \emph{reelle} Zahl von 0 bis 1 wachsen soll. Die ganze \(z\)-Ebene wird bei der durch (1) geregelten Überführung des einzelnen Punktes \(z\) in \(z'\), allgemein zu reden, eine continuierliche Formänderung erleiden, bei der ihre einzelnen Teile unter Verschiebung von ihrer Stelle sich entweder zusammenziehen oder dehnen. Immerhin wollen \NFolio{I}{166}wir doch sagen, die Ebene \emph{bewege} sich in sich selbst, und das Ganze unserer durch (1) festgelegten Bewegung soll uns ein Bild für die Eigenart der gerade vorliegenden Substitution (3) \Go{de-1-2-1-s1}{§ 1} sein.

Um nun die „Bewegungen“ der Ebene, wie sie der getroffenen Verabredung zufolge unseren drei Unterarten von Substitutionen zukommen, in einfachster Weise zu charakterisieren, gehen wir vorerst durch die Substitution \(\overline{z}=\frac{z-z_1}{z-z_2}\) zur kreisverwandten \(\overline{z}\)-Ebene. Indem wir sogleich wieder den oberen Index in der Bezeichnung der complexen Variabelen fortlassen, heisst das nichts anderes, als dass wir zuvörderst die Substitutionen \(z'=kz\) mit den speciell gelegenen Fixpunkten \(z=0\) und \(z=\infty\) betrachten sollen. An Stelle der Gleichung (1) tritt alsdann die andere
\[\zeta=k^\eta\cdot z,\tag{2}\]
wobei die einzelnen Bestandteile dieser Gleichung ihre obige Bedeutung bewahrt haben.

Mögen wir nun in (2) sogleich eine \emph{hyperbolische} Substitution vor uns haben, so ist \(k\) eine reelle positive Zahl, die wir wie oben \(\varkappa\) nennen. Man sieht, dass unter dieser Voraussetzung der einzelne Punkt \(\zeta\) sich auf der Geraden bewegt, die durch den Nullpunkt der \(z\)-Ebene und den bezüglichen Punkt \(z\) bestimmt ist. Auf dieser Geraden wandert \(\zeta\) vom Punkte \(z\) aus entweder gegen den Nullpunkt hin oder von ihm fort, je nachdem \(\varkappa<1\) oder \(>1\) ist. \emph{Das Geradenbüschel der \(z\)-Ebene durch den Nullpunkt derselben wollen wir in diesem Sinne als das System der \Sp{Bahncurven} für die vorliegende Bewegung bezeichnen.}

Wir geben nun noch der besonderen Vorstellung Raum, dass \(\eta\) in gleichmässiger Zunahme von 0 bis 1 wächst. Alsdann wird der einzelne Punkt \(\zeta\) sich mit einer Geschwindigkeit auf seiner Bahncurve bewegen, die durch den absoluten Betrag von
\[\frac{d\zeta}{d\eta}=\zeta\cdot\log\varkappa\]
gemessen wird \emph{und sich sonach mit dem Abstande des Punktes \(\zeta\) vom Nullpunkte \(z=0\) als proportional erweist.} Nun ist also die Geschwindigkeit, mit der die wandernden Punkte die einzelne Stelle der \(z\)-Ebene passieren, für diese Stelle eine gleichbleibende; wir haben eine gleichförmige Bewegung der \(z\)-Ebene in sich vor uns, die in dem Momente angehalten wird, in welchem der von \(z\) auslaufende Punkt \(\zeta\) die Endlage \(\zeta=z'\) erreicht.

Neben dem System der Bahncurven führen wir jetzt noch ein zweites System von Curven ein, die einzeln überall orthogonal zu den Bahncurven verlaufen sollen. Dieses System, das wir als \emph{das System der Niveaulinien unserer Bewegung} benennen wollen, besteht im vorliegenden Falle offenbar \emph{aus den concentrischen Kreisen der \(z\)-Ebene} \NFolio{I}{167}\emph{um \(z=0\) als Mittelpunkt.} Nach dem, was wir soeben über die Geschwindigkeit der wandernden Punkte \(\zeta\) sagten, werden diese Niveaulinien ersichtlich beim Fortgang der Bewegung in einander übergehen, indem sie sich alle verengern oder erweitern, je nachdem \(\varkappa<1\) oder \(>1\) ist. In der durch \Go{de-fig-1-038}{Fig. 38} gegebenen Zeichnung ist (für den besonderen Fall \(\varkappa=\frac{4}{3}\)) die Anordnung so getroffen, dass die einzelne Niveaulinie durch Ausübung der Substitution, welche wir hier betrachten, gerade in die nächstfolgende übergeführt wird. Es werden dann die Intervalle zwischen den Niveaulinien für die ganze \(z\)-Ebene ein Mass der an der einzelnen Stelle stattfindenden Geschwindigkeit der wandernden Punkte abgeben, und es müssen die Radien der in die Figur aufzunehmenden Kreise gegen den Nullpunkt hin wie die Glieder einer convergenten geometrischen Reihe abnehmen, so dass bei Annäherung an den Nullpunkt die Kreise immer näher an einander rücken und solchergestalt zu unendlich vielen den Nullpunkt umringen.

\Figure{1-038}{Fig.~38.}
Gehen wir zur \emph{elliptischen} Substitution \(z'=e^{\vartheta i}\cdot z\), so bedeutet dieselbe in einfachster Weise \emph{eine Drehung der \(z\)-Ebene um ihren Nullpunkt durch den Winkel \(\vartheta\).} Die beiden Curvensysteme der \Go{de-fig-1-038}{Fig. 38} haben ihre Rolle gerade gewechselt. \emph{Die concentrischen Kreise um \(z=0\) sind die Bahncurven geworden, das zu diesen orthogonale Geradenbüschel durch \(z=0\) giebt die Niveaulinien, welche bei der Bewegung in einander übergehen.}

Endlich folgt für eine \emph{loxodromische} Substitution aus (2) durch Differentiation nach \(\eta\):
\[d\zeta=\zeta d\eta\cdot(\log\varkappa+\vartheta i).\] \NFolio{I}{168}Das Element \(d\zeta\) der Bahncurve wird also gegen die Richtung des Strahles von \(z=0\) nach \(z=\zeta\) um denjenigen Winkel \(\Theta\) gedreht erscheinen, den wir unter positiv gerechneter Quadratwurzel aus
\[\cos\Theta=\frac{\log\varkappa}{\sqrt{\log^2\varkappa+\vartheta^2}},\quad \sin\Theta=\frac{\vartheta}{\sqrt{\log^2\varkappa+\vartheta^2}}\]
berechnen. Die einzelne Bahncurve ist hiernach dadurch definiert, dass sie das Büschel der Geraden durch den Nullpunkt \(z=0\) unter einem constanten Winkel \(\Theta\) schneidet, der ersichtlich weder 0 noch ein anderes Multiplum von \(\frac{\pi}{2}\) ist. \emph{Die Bahncurven einer loxodromischen Substitution stellen sonach ein System congruenter logarithmischer Spiralen dar,} wie sie in \Go{de-fig-1-039}{Fig. 39} für den Specialfall \(\varkappa=\frac{8}{9}\), \(\vartheta=\frac{\pi}{12}\) durch die mit Pfeilen versehenen Curven zur Anschauung gebracht werden\Fn{Man vgl. über logarithmische Spiralen, sowie insbesondere über die hier in Betracht kommende Figur \Name{Holzmüller}, \emph{Einführung in die Theorie der isogonalen Verwandtschaften u. s. w.} (Leipzig 1882) namentlich § 93 und \Go{de-fig-1-058}{Fig. 58}.}. Zum System der Bahncurven verläuft ein zweites System von logarithmischen Spiralen orthogonal. \emph{Diese letzteren liefern uns die Niveaulinien der vorliegenden Ebenenbewegung,} und es sind insonderheit in \Go{de-fig-1-039}{Fig. 39} die Niveaulinien \NFolio{I}{169}wieder in solchem Abstande von einander aufgenommen, dass die einzelne unter ihnen bei Ausführung der Substitution gerade in die benachbarte übergeht.

\Figure{1-039}{Fig.~39.}
\SecHead{\SecMark{1-2-1-s3}{§ 3. Projection der erhaltenen Figuren auf die Kugeloberfläche}}{§ 3.}{Projection der erhaltenen Figuren auf die Kugeloberfläche\Fn{Cf. „Ikos.“ p. 29.}.}
In den Erörterungen des vorigen Paragraphen, die an Formel (2) \Go{de-f-I-166}{p. 166} anknüpften, lag der eine Fixpunkt der Substitution im unendlich fernen Punkte der \(z\)-Ebene, was den Nachteil hat, dass die Bewegung der \(z\)-Ebene in seiner Umgebung der directen Anschauung unzugänglich bleibt. Zur Ergänzung werden wir eine stereographische Projection der \(z\)-Ebene auf die Kugeloberfläche vornehmen, ein Hilfsmittel, das wir auch für die Folge zu wiederholtem Gebrauche in Bereitschaft halten müssen. Wir lassen die Kugel im Nullpunkte die \(z\)-Ebene berühren. Alsdann kommen die beiden Fixpunkte der Substitution auf der Kugeloberfläche in diametrale Lage, und wir wollen sie als die beiden \emph{Pole} der Kugel bezeichnen. Das Geradenbüschel durch den Nullpunkt der Ebene geht in das zu diesen Polen gehörende System der \emph{Meridiankreise} über, während die concentrischen Kreise der Ebene um \(z=0\) die \emph{Parallelkreise} der Kugel ergeben. Wir wählen ferner den Durchmesser der Kugel gleich Eins. Charakterisieren wir dann den einzelnen Parallelkreis durch den Winkel \(\varphi\), den seine Kugelradien mit dem Radius zum Pole \(z=0\) bilden, so entfällt ein Punkt \(\zeta\) der Ebene mit der Entfernung \(|\zeta|\) von deren Nullpunkte auf den Parallelkreis vom Winkel
\[\varphi=2\operatorname{arctg}|\zeta|.\]

Sehen wir uns nunmehr die „Bewegungen“ der Kugel in sich an, wie sie den drei Unterarten von Substitutionen entsprechen. Überaus einfach erledigt sich die \emph{elliptische} Substitution \(z'=e^{\vartheta i}\cdot z\) des vorigen Paragraphen; \emph{sie hat die elementare Bedeutung einer Drehung der Kugel durch den Winkel \(\vartheta\) um ihre die beiden Pole verbindende Axe.} Andrerseits entspricht der oben betrachteten \emph{hyperbolischen} Substitution eine solche Bewegung der Kugel in sich, \emph{bei der die einzelnen Punkte über die Meridiane hinwandern.} Sämtliche Punkte, die einmal einem Parallelkreise angehören, werden dabei im Fortgang der Bewegung stets wieder einen Parallelkreis bilden. Als Mass der Geschwindigkeit haben wir dabei
\[\frac{d\varphi}{d\eta}=\frac{2\log\varkappa}{|\zeta|+\frac{1}{|\zeta|}},\]
so dass dieselbe am „Äquator“ der Kugel am grössten wird und gegen die beiden Pole hin \emph{in gleicher Weise} bis 0 abnimmt. Wollen wir demnach \NFolio{I}{170}z. B. \Go{de-fig-1-038}{Fig. 38} auf die Kugeloberfläche projicieren, so werden sich gegen den Pol \(z=\infty\) hin die Kreise ebenso häufen müssen, wie wir dies oben für die Umgebung von \(z=0\) geschildert haben. Für die beiderlei jetzt besprochenen Arten von Substitutionen erkennt man, dass die Rollen, die im Einzelfalle den beiden Polen der Kugel zugewiesen sind, mit einander gleichwertig sind\Fn{Nur dass die „Richtung“ der Bewegung beim einen immer gerade die entgegengesetzte ist, als beim anderen.}, so dass in der That nun dem Fixpunkte \(z=\infty\) die Besonderheit genommen ist, die ihm in der \(z\)-„Ebene“ anhaftete.

Man dehnt diese Bemerkungen sofort auch auf die loxodromischen Substitutionen aus, bei denen wir nicht mehr ausführlich verweilen. Bemerken wir nur noch, dass die einzelne Bahncurve in eine Linie der Kugeloberfläche übergeht, welche die Meridiane allenthalben unter dem constanten Winkel \(\Theta\) schneidet. Eine so definierte Linie, die sich dann gleichmässig um beide Pole unendlich oft windet, heisst eben eine \emph{Loxodrome.} Diese Linien gaben also zur Benennung der bezüglichen Substitutionen Anlass\Fn{Noch erwähnen wir, dass durch Centralprojection der Kugel auf einen längs des Äquators berührenden Cylinder die \(z\)-Ebene auf dieser Cylinderfläche in einer Gestalt wiedergefunden ist, für welche \emph{alle} in den beiden letzten Paragraphen betrachteten Substitutionen den Charakter elementarer Verschiebungen des Cylinders in sich erhalten. Den elliptischen Substitutionen entsprechen Drehungen des Cylinders um seine Axe, den hyperbolischen aber Verschiebungen desselben in Richtung der Axe, während die loxodromischen nach wie vor aus jenen zusammenzusetzen sind, so dass ihnen die Schraubenbewegungen des Cylinders in sich entsprechen.}.

\SecHead{\SecMark{1-2-1-s4}{§ 4. Bahncurven und Niveaulinien bei allgemeiner Lage der Fixpunkte}}{§ 4.}{Bahncurven und Niveaulinien bei allgemeiner Lage der Fixpunkte.}
Es ist nun sehr leicht die Betrachtung der letzten Paragraphen auch für den Fall zweier beliebig im Endlichen liegenden Fixpunkte \(z_1\), \(z_2\) durchzuführen. Man wird entweder die im vorigen Paragraphen beschriebene Kugeloberfläche mit ihren Bahncurven und Niveaulinien derart stereographisch auf die Ebene beziehen, dass die beiden Pole gerade nach \(z_1\) und \(z_2\) projiciert werden, oder man kann noch einfacher an die in \Go{de-1-2-1-s2}{§ 2} geschilderten ebenen Figuren anknüpfen und von dort aus auf Grund der Eigenschaft der Kreisverwandtschaft sofort zur allgemeinen Lage der Fixpunkte übergehen.

Die Bahncurven der \emph{hyperbolischen} Substitution, welche auf der Kugel durch die Meridiane gebildet wurden, sind dabei ersichtlich in \NFolio{I}{171}\emph{dem Büschel der durch \(z_1\) und \(z_2\) hindurchlaufenden Kreise} gegeben. Ein zweites Büschel von Kreisen, zum eben gemeinten allenthalben \emph{orthogonal} verlaufend, entspringt aus den Parallelkreisen der Kugel und giebt uns die \emph{Niveaulinien} der hyperbolischen Substitution mit den Fixpunkten \(z_1\), \(z_2\). In \Go{de-fig-1-040}{Fig. 40} ist dies zur Anschauung gebracht, und man mag sich wieder vorstellen, dass durch einmalige Ausübung der zu Grunde liegenden hyperbolischen Substitution die einzelne in der Figur gezeichnete Niveaulinie in die nächstfolgende übergeführt wird. Der Abstand der Niveaulinien von einander ist alsdann ein Mass für die Geschwindigkeit an der betreffenden Stelle, und es müssten sich die Niveaulinien der Figur, wenn man ein Gesamtbild der Bewegung haben wollte, in der nächsten Umgebung der Fixpunkte \(z_1\), \(z_2\) immer dichter an einander drängen.

\Figure{1-040}{Fig.~40.}
Für die \emph{elliptischen} Substitutionen mit den Fixpunkten \(z_1\), \(z_2\) haben die beiden Kreissysteme der \Go{de-fig-1-040}{Fig. 40} ihre Rollen gerade wieder gewechselt. Nun sind die durch \(z_1\), \(z_2\) hindurchlaufenden Kreise zu Niveaulinien geworden, und es müssten die in die Figur aufzunehmenden Linien dieser Art bei gewisser Reihenfolge sich in \(z_1\) und \(z_2\) immer unter dem Winkel \(\vartheta\) treffen, wenn wir die Zeichnung wieder so einrichten wollten, dass die einzelne Niveaulinie durch einmalige Anwendung der gemeinten elliptischen Substitution in die bei der festgesetzten Reihenfolge nächstfolgende übergeht.

Endlich übertragen sich die beiden in \Go{de-fig-1-039}{Fig. 39} gegebenen, gegen \NFolio{I}{172}einander orthogonalen Spiralensysteme einer \emph{loxodromischen} Substitution in zwei gleichfalls \emph{gegen einander orthogonale Systeme von Doppelspiralen}\Fn{Man vgl. hier überall \Name{Holzmüller}'s schon unter Seite 168 genanntes Buch, namentlich für die Doppelspiralen § 19 desselben.}, deren einzelne sich um jeden der beiden Fixpunkte \(z_1\), \(z_2\) unendlich oft windet. Das System der Bahncurven ist in \Go{de-fig-1-041}{Fig. 41} wieder durch Pfeile ausgezeichnet, welche die Richtung der Bewegung anzeigen sollen. Die einzelne dieser Bahncurven schneidet die Kreise durch \(z_1\) und \(z_2\) allenthalben unter dem gleichen Winkel \(\Theta\).

\Figure{1-041}{Fig.~41.}
\SecHead{\SecMark{1-2-1-s5}{§ 5. Erledigung der parabolischen Substitutionen}}{§ 5.}{Erledigung der parabolischen Substitutionen.}
Wir haben nun letzten Endes noch von den Substitutionen mit zusammenfallenden Fixpunkten zu handeln, die wir oben als \emph{parabolische} Substitutionen bezeichneten. Sei
\[z'=\frac{az+b}{cz+d}\tag{1}\]
eine solche, so erfüllen die vier Coefficienten die Bedingung
\[(a-d)^2+4bc=0,\]
und man erhält als Stelle der \(z\)-Ebene, in welcher die beiden Fixpunkte coincidieren:
\[z_0=\frac{a-d}{2c}.\]

Gehen wir durch Ausführung der Transformation \(\overline{z}=\frac{1}{z-z_0}\) zur \NFolio{I}{173}kreisverwandten \(\overline{z}\)-Ebene, so muss sich Substitution (1) in eine solche parabolische Substitution für \(\overline{z}\) transformieren, deren beide Fixpunkte bei \(\overline{z}=\infty\) coincidieren. Eine Substitution dieser Art muss, wie ein Blick auf die in \Go{de-1-2-1-s1}{§ 1} allgemein für die Fixpunkte \(z_1\), \(z_2\) aufgestellte quadratische Gleichung lehrt, die Bedingungen \(z=0\)\Sic{k033}, \(a=d\) erfüllen, und also haben wir es hier insbesondere mit den Substitutionen
\[\overline{z}'=\overline{z}+A\tag{2}\]
zu thun. Gehen wir zur Variabelen \(z\) zurück, so entspringt der Satz, \emph{dass sich die parabolische Substitution \((1)\) auf folgende Form bringen lässt:}
\[\frac{1}{z'-z_0}=\frac{1}{z-z_0}+A.\tag{3}\]

Eine geometrische Deutung bringen wir zuvörderst für die Substitution (2) in Vorschlag. Die Bezeichnungen \(\zeta\) und \(\eta\) in der alten Bedeutung gebrauchend, wollen wir der die Substitution (2) repräsentierenden Ebenenbewegung die Gleichung
\[\overline{\zeta}=\overline{z}+A\cdot\overline{\eta}\text{\Sic{k034}}\]
zu Grunde legen. Dadurch ist nichts anderes, \emph{als eine Parallelverschiebung der Ebene in sich} dargestellt, bei welcher der einzelne Punkt \(\overline{z}\) auf \emph{gerader Linie} zum zugeordneten Punkte \(\overline{z}'\) hinwandert. Durch die Richtung dieser Bewegung ist ein System \emph{paralleler Geraden} der \(z\)\Sic{k035}-Ebene festgelegt, \emph{und dieses giebt uns ersichtlich die Bahncurven für die vorliegende Substitution. Das zu den Bahncurven orthogonale System paralleler Geraden stellt die Niveaulinien dar,} die wir \emph{äquidistant} nehmen müssen, falls die einzelne unter ihnen durch einmalige Anwendung der Substitution in die nächstfolgende übergehen soll.

Für den allgemeineren Fall einer parabolischen Substitution mit endlich gelegenem Fixpunkt \(z_0\) legen wir der repräsentierenden Ebenenbewegung entsprechend die Gleichung zu Grunde:
\[\frac{1}{\zeta-z_0}=\frac{1}{z-z_0}+A\cdot\eta.\]
Der Übergang von dem soeben beschriebenen Specialfalle zur jetzt vorliegenden Gestalt der Bahncurven und Niveaulinien geschieht dann in einfachster Weise auf Grund der Sätze über die Kreisverwandtschaft. Das einzelne System paralleler Geraden erscheint in der \(z\)-Ebene als \emph{ein System durch \(z_0\) hindurchlaufender Kreise, die einander alle in diesem Punkte \(z_0\) berühren.} Ein solches System von Kreisen wird also zuvörderst das System unserer Bahncurven sein, und wir können auch sofort die Orientierung dieses Kreissystems in der \(z\)-Ebene angeben, indem wir darauf Bezug nehmen, dass wir unter den Bahncurven \NFolio{I}{174}eine geradlinige besitzen, die demgemäss als gemeinsame Tangente aller übrigen fungiert. Auf dieser Bahncurve ist nämlich der Punkt \(z=\infty\) gelegen und eben deshalb auch der Punkt \(z=\frac{a}{c}\), welcher jenem vermöge (1) zugewiesen ist; die gemeinsame Tangente aller unserer Bahncurven ist sonach die Gerade durch \(z_0=\frac{a-d}{2c}\) und \(z=\frac{a}{c}\). Ein anderes eben solches Kreissystem durch \(z_0\) giebt die Niveaulinien unserer parabolischen Substitution ab. Es entsteht aus dem System der Bahnlinien einfach durch Drehung der \(z\)-Ebene um \(z_0\) durch den Winkel \(\frac{\pi}{2}\), wie solches des näheren \Go{de-fig-1-042}{Fig. 42} andeutet.

\Figure{1-042}{Fig.~42.}
Auf Grund von \Go{de-fig-1-042}{Fig. 42} stellt sich eine parabolische Substitution als Grenzfall sowohl der hyperbolischen wie der elliptischen dar, \emph{so dass wir jene geradezu als Übergangsfall zwischen diesen beiden Arten von Substitutionen ansehen können.} In der That, lässt man in der \Go{de-fig-1-040}{Fig. 40} die beiden Fixpunkte bis zur Coincidenz sich einander annähern, so kommt \Go{de-fig-1-042}{Fig. 42} zum Vorschein, gleichgültig, welches der beiden Kreissysteme in \Go{de-fig-1-040}{Fig. 40} die Bahncurven, welches die Niveaulinien lieferte.

Es lässt sich sogar allgemein eine parabolische Substitution als Grenzfall einer loxodromischen ansehen, falls sich die Fixpunkte der \NFolio{I}{175}letzteren bis zur Coincidenz einander genähert haben. Der Übergang ist freilich von \Go{de-fig-1-041}{Fig. 41} aus nicht so evident, wie von \Go{de-fig-1-040}{Fig. 40} aus; doch können wir hier an die Stelle der geometrischen Vergleichung eine analytische Entwicklung setzen, welche gar nicht auf die besondere Unterart der Substitution Bezug nimmt, von der wir beim Grenzübergang ausgehen mögen. Wir werden in (3) \Go{de-1-2-1-s1}{§ 1} die besonderen Werte \(z_2=z_0\), \(z_1=z_0+dz_0\) eintragen, und müssen alsdann nur Sorge tragen, dass der Factor \(k\) mit verschwindendem \(dz_0\) sich der Einheit nähert. Das erreichen wir durch den Wert \(k=1-A\cdot dz_0\), wo \(A\) eine Constante ist. Substitution (3) \Go{de-1-2-1-s1}{§ 1} hat dann die Form
\[1-\frac{dz_0}{z'-z_0}=(1-A\cdot dz_0)\left(1-\frac{dz_0}{z-z_0}\right)\]
oder nach kurzer Rechnung, für limes \(dz_0=0\):
\[\frac{1}{z'-z_0}=\frac{1}{z-z_0}+A,\]
womit in der That Formel (3) wiedergewonnen ist.

\SecHead{\SecMark{1-2-1-s6}{§ 6. Über die bei den s-Functionen erster und zweiter Art auftretenden Substitutionen}}{§ 6.}{Über die bei den \(s\)-Functionen erster und zweiter Art auftretenden Substitutionen.}
Die voraufgehenden Entwicklungen sollen jetzt eine erste Verwendung erfahren, welche sich auf die im dritten Kapitel des ersten Abschnitts untersuchten \(s\)-Functionen bezieht. In der Dreiecksteilung, welche für die einzelne \(s\)-Function aus dem Symmetriegesetz entsprang, waren immer die Dreiecke der einzelnen Art (d. i. entweder die schraffierten Dreiecke oder die freien) mit einander direct kreisverwandt und gingen dementsprechend in einander über durch gewisse linear-gebrochene Substitutionen von \(s\). Da können wir nun die Frage aufwerfen, wie diese für die einzelne \(s\)-Function auftretenden Substitutionen sich in das Schema einordnen, welches wir für linear-gebrochene Substitutionen überhaupt in den voraufgehenden Paragraphen gewonnen haben. Wir betrachten in diesem Sinne zuvörderst die \(s\)-Functionen erster und zweiter Art, für welche die bezüglichen Dreiecksteilungen oben vollzählig mitgeteilt wurden.

Wenn wir die Dreiecksteilungen für die \(s\)-Functionen erster Art in geeigneter Weise auf die Kugeloberfläche projicierten, so entsprangen gerade die viererlei verschiedenen den regulären Körpern entsprechenden Kugelteilungen (man vgl. die \Go{de-fig-1-013}{Fig. 13}, 15, \Go{de-f-I-72}{p. 72}, 76 u. s. w.). Die Operationen, welche die einzelne Kugelteilung mit sich zur Deckung brachten, waren ausnahmslos \emph{Drehungen der Kugel um gewisse Durchmesser.} Wir gewinnen somit den Satz: \emph{Die bei den \(s\)-Functionen erster Art auftretenden Substitutionen sind durchweg elliptische.}

\NFolio{I}{176}Analytisch bestätigt man dies sofort. In „Ikos.“ p. 34 giebt Formel (14) den allgemeinsten Ausdruck für eine Substitution, die eine „Drehung der Kugel um ihren Mittelpunkt“ bedeutet und die also alle hier in Frage kommenden Substitutionen umfasst. Die gemeinte Formel ist:
\[z'=\frac{(d+ic)z-(b-ia)}{(b+ia)z+(d-ic)},\]
wobei \(a\), \(b\), \(c\), \(d\) reelle der Bedingung
\[a^2+b^2+c^2+d^2=1\]
genügende Zahlen sind. Hier berechne man nun nach Vorschrift von \Go{de-1-2-1-s1}{§ 1} die dort mit \(k\) bezeichnete Grösse. Man findet für dieselbe:
\[k=(2d^2-1)-i\cdot 2d\sqrt{1-d^2},\]
welches in der That eine complexe Zahl vom absoluten Betrage 1 ist.

Bei den \(s\)-Functionen zweiter Art legen wir die in \Go{de-fig-1-032}{Fig. 32} (\Go{de-f-I-107}{p. 107}) gegebenen geradlinigen Dreiecksteilungen zu Grunde. Dann werden die direct kreisverwandten Dreiecke der einzelnen Teilung mit einander congruent, und die bezüglichen Bewegungen der Ebene in sich gewinnen den elementaren Charakter congruenter Verschiebungen derselben in sich. Aber unter dieser Form traten die Ebenenbewegungen oben nur an zwei Stellen auf, nämlich bei den \emph{elliptischen Substitutionen, deren einer Fixpunkt nach dem unendlich fernen Punkte der Ebene fällt,} und bei den \emph{parabolischen Substitutionen wieder mit festbleibendem unendlich fernen Punkte.} Wir hatten dabei entweder Drehungen der Ebene um den einen im Endlichen gelegenen Fixpunkt der elliptischen Substitution, oder Parallelverschiebungen. \emph{Beide Arten von Substitutionen kommen bei den \(s\)-Functionen zweiter Art thatsächlich vor,} wie ein Blick auf \Go{de-fig-1-032}{Fig. 32} sofort lehren wird. Die Ecken der Dreiecke geben dabei die im Endlichen gelegenen Fixpunkte der elliptischen Substitutionen ab.

Analytisch sind die hier in Rede stehenden Substitutionen in der allgemeinen Form enthalten
\[z'=e^{\frac{\nu i\pi}{6}}\cdot z+A,\]
wo \(\nu\) eine ganze Zahl, \(A\) irgend eine Constante bedeuten soll. Ist diese Zahl \(\nu\) durch 12 teilbar, so haben wir eine parabolische Substitution, anderenfalls eine elliptische, deren im Endlichen gelegener Fixpunkt \(z_1=\frac{A}{1-e^{\frac{\nu i\pi}{6}}}\) ist. Es wäre ein Leichtes, für die drei Fälle von \(s\)-Functionen zweiter Art nun auch noch explicite die eintretenden Werte von \(\nu\) und \(A\) zu bestimmen.

\NFolio{I}{177}\SecHead{\SecMark{1-2-1-s7}{§ 7. Die bei der s-Function s(12, 13, 17; J) auftretenden Arten von Substitutionen}}{§ 7.}{Die bei der \(s\)-Function \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{7}; J\right)\) auftretenden Arten von Substitutionen.}
Discutieren wir im Sinne des vorigen Paragraphen nun auch die Dreiecksteilungen der \(s\)-Functionen dritter Art. Als Prototyp für diejenigen Fälle, bei denen die Kreisbogendreiecke lauter von 0 verschiedene Winkel haben, betrachten wir wieder \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{7}; J\right)\) und bringen sonach die in \Go{de-fig-1-033}{Fig. 33} (\Go{de-f-I-109}{p. 109}) angedeutete Teilung zur Verwendung. Den Orthogonalkreis dieser Teilung, dessen Inneres vollständig von unendlich vielen Dreiecken erfüllt ist, denken wir der Einfachheit halber als Einheitskreis der \(s\)-Ebene fixiert und wollen überdies noch die Dreiecksteilung nach dem Symmetriegesetz am Orthogonalkreise invertieren. Das ausserhalb desselben entspringende Spiegelbild entsteht dann einfach dadurch, dass wir die Kreise, welche in der inneren Teilung die Dreiecke von einander sondern, ausserhalb des Orthogonalkreises voll ausziehen.

Nach diesen Verabredungen überzeugen wir uns zunächst durch zweckmässigen Gebrauch der in den voraufgehenden Paragraphen dargestellten Figuren von der Richtigkeit des nachfolgenden Satzes: \emph{Wird durch irgend eine gerade vorliegende Substitution ein Kreis in sich selbst transformiert, so ist er entweder Bahncurve dieser Substitution oder im besonderen Falle auch Niveaulinie derselben, wenn nämlich letztere elliptisch von der Periode zwei ist.} In diesem besonderen Falle wird nämlich das Innere des gedachten Kreises durch Anwendung der Substitution gerade in den ausserhalb desselben gelegenen Teil der complexen Ebene transformiert. Jedenfalls ist es also unmöglich, dass ein Kreis durch eine loxodromische Substitution in sich transformiert wird. Es entspringt daraus das Resultat: \emph{Die bei der einzelnen \(s\)-Function dritter Art auftretenden Substitutionen können nicht loxodromisch sein;} denn immer wird ja der Orthogonalkreis in sich übergeführt. \emph{Zudem ist derselbe stets Bahncurve,} weil ein Punkt im Innern des Orthogonalkreises durch irgend eine der in Betracht kommenden Substitutionen stets wieder in einen im Innern dieses Kreises gelegenen Punkt übergeführt wird.

Gehen wir nun insbesondere zu \Go{de-fig-1-033}{Fig. 33} zurück, so ist zur einzelnen Ecke \(s_0\) der inneren Teilung als entsprechender Eckpunkt der äusseren der zu \(s_0\) bezüglich des Orthogonalkreises symmetrische Punkt \(\frac{1}{\overline{s}_0}\)\Fn{Unter \(\overline{s}_0\) ist immer der conjugiert complexe Wert von \(s_0\) verstanden.} zugeordnet. \emph{Je zwei solche Punkte \(s_0\), \(\frac{1}{\overline{s}_0}\) geben offenbar ein Paar von Fixpunkten} \NFolio{I}{178}\emph{für eine oder mehrere elliptische Substitutionen ab, welche unsere Teilung mit sich selbst zur Deckung bringen.} Die Form dieser Substitutionen ist allgemein
\[\frac{s'-s_0}{s'-\frac{1}{\overline{s}_0}}=e^{\frac{2m\pi i}{n}}\cdot\frac{s-s_0}{s-\frac{1}{\overline{s}_0}}\]
mit ganzen Zahlen \(m\), \(n\), und es ist insonderheit \(n=2, 3, 7\) je nach der Art der Ecke \(s_0\), welche gerade vorliegt. Die durch die beiden Fixpunkte der Substitution hindurchziehenden Kreise der Teilung gehören zu den Niveaulinien der vorliegenden Substitution, während als Bahncurve nur der Orthogonalkreis allein in der Figur sichtbar ist.

Mit den unendlich vielen Ecken der Teilung giebt es solchergestalt unendlich viele elliptische Substitutionen, welche jene in sich überführen. Aber wir beachten doch, dass die Ecken dem Orthogonalkreise immer näher und näher kommen, so dass auch die Entfernung je zweier einander entsprechenden Ecken der inneren und äusseren Teilung immer kleiner ausfällt. Wir werden sagen: \emph{Unsere weiter und weiter sich einstellenden elliptischen Substitutionen nehmen immer mehr den Charakter der parabolischen an.} Freilich erreichen sie ihn nie ganz; ja, man kann sogar zeigen, \emph{dass parabolische Substitutionen im vorliegenden Falle überhaupt nicht auftreten.} An gegenwärtiger Stelle freilich sind wir gezwungen diesen Beweis zu überspringen; doch wird sich späterhin Gelegenheit finden, eine Andeutung darüber einzufügen.

Letzten Endes zeigen sich nun aber auch noch \emph{hyperbolische} Substitutionen, welche unsere Dreiecksteilung mit sich zur Deckung bringen, in ganz ausserordentlicher Mannigfaltigkeit. Hierüber an gegenwärtiger Stelle eine erschöpfende Darstellung zu liefern, bleibt gänzlich ausgeschlossen; mag es vielmehr genügen, wenn wir eine ganz specielle Classe in Betracht kommender hyperbolischer Substitutionen verfolgen, diejenigen nämlich, für welche die \Go{de-fig-1-033}{Fig. 33} ausser dem Orthogonalkreise noch je eine weitere Bahncurve aufweist. Greifen wir irgend einen Kreis auf, der die innere Teilung durchzieht. Derselbe erscheint aus Seiten der Kreisbogendreiecke zusammengesetzt, und immer die erste und siebente Seite gehören zu schraffierten Dreiecken, welche in ähnlicher Weise am herausgegriffenen Kreise gelegen sind. Die Substitution aber, welche das eine von solchen zwei Dreiecken in das andere, an siebenter Stelle folgende überführt, besitzt ersichtlich den ausgewählten Kreis zur Bahncurve und dessen beide Schnittpunkte mit dem Orthogonalkreise zu Fixpunkten. \emph{Ihr Charakter als hyperbolische Substitution ist sonach evident.} Ist nun gleich die Anzahl der hyperbolischen Substitutionen, \NFolio{I}{179}deren Existenz solcherart sofort aus der Figur erkannt wird, unbegrenzt gross und bedecken deren Fixpunkte den Orthogonalkreis auch überall dicht, so darf man dennoch keineswegs glauben, dass mit ihnen die Gesamtheit der hier in Betracht kommenden hyperbolischen Substitutionen erschöpft ist. Inzwischen würde es wohl nicht gelingen, die Gesamtheit dieser Substitutionen mit den hier zur Verfügung stehenden Mitteln in übersichtlicher Weise darzustellen. Wir kommen sonach hier bei den \(s\)-Functionen dritter Art durch den blossen Anblick der Dreiecksteilung nur erst zu einer ganz vorläufigen Kenntnis der zugehörigen hyperbolischen Substitutionen.

\SecHead{\SecMark{1-2-1-s8}{§ 8. Die Arten der Modulsubstitutionen, aus der Modulteilung entnommen}}{§ 8.}{Die Arten der Modulsubstitutionen, aus der Modulteilung entnommen.}
Gehen wir nun endlich auf die Modulsubstitutionen zurück und bestimmen durch Gebrauch der \Go{de-fig-1-035}{Figuren 35} oder 36 (\Go{de-f-I-112}{p. 112}, 113), soweit dies ohne Mühe gelingen will, welche Arten unter diesen Substitutionen vertreten sind.

Da ist zuvörderst, wenn wir uns etwa an \Go{de-fig-1-035}{Figur 35} halten, das Auftreten unendlich vieler \emph{elliptischer} Substitutionen evident. Nehmen wir irgend einen Eckpunkt \(\omega_0\) der Teilung, an den \emph{zwei} schraffierte Dreiecke heranreichen, so giebt dieser im Verein mit seinem bezüglich des Orthogonalkreises symmetrisch gelegenen Punkte ersichtlich \emph{das Paar von Fixpunkten für eine elliptische Substitution ab,} welche die Modulteilung in sich transformiert. Bei einmaliger Anwendung dieser Substitution permutieren sich die beiden an \(\omega_0\) heranreichenden schraffierten Dreiecke. Wenden wir sie noch ein zweites Mal an, so wird dadurch jedes unserer beiden Dreiecke wieder an seine ursprüngliche Stelle verlegt. Sonach muss die in Rede stehende elliptische Substitution mit sich selbst combiniert die identische Substitution geben, und wir benennen sie in diesem Sinne als \emph{eine Substitution von der Periode zwei.}

Nehmen wir ferner einen Eckpunkt der Teilung, in welchem \emph{drei} schraffierte Dreiecke zusammenlaufen, so giebt dieser mit seinem ausserhalb des Orthogonalkreises gelegenen symmetrischen Punkte das Paar von Fixpunkten \emph{für eine elliptische Substitution, die sich aus der Figur sogleich als eine solche von der Periode drei zu erkennen giebt.} Ausser den damit namhaft gemachten elliptischen Substitutionen giebt es unter den Modulsubstitutionen nicht noch weitere derartige; denn immer würde eine elliptische Substitution einen der beiden Fixpunkte im Inneren des Orthogonalkreises besitzen, wo er ersichtlich einen Eckpunkt der Teilung bilden müsste.

Neu gegenüber dem vorigen Paragraphen ist hier, dass sich unter \NFolio{I}{180}den Modulsubstitutionen auch \emph{parabolische} in unendlicher Zahl vorfinden. Möge man in der That in \Go{de-fig-1-035}{Fig. 35} den Eckpunkt eines beliebigen schraffierten Dreiecks sich wählen, mit dem dasselbe an den Orthogonalkreis heranreicht. Von diesem Punkte strahlt ein ganzer Fächer von unendlich vielen abwechselnd schraffierten und freien Dreiecken in das Innere des Orthogonalkreises herein. Da giebt es eine Modulsubstitution, welche jedes schraffierte oder freie Dreieck des gedachten Fächers in das nach der einen Seite hin zunächst auf dasselbe folgende Dreieck derselben Art überführt. Die gemeinsame Spitze aller Dreiecke dieses Fächers bleibt dabei fest, und die von ihr entspringenden Kreise der Modulteilung werden in einander übergeführt. Die so bezeichneten, einander berührenden Kreise sind ersichtlich Niveaulinien der in Rede stehenden Substitution, \emph{und diese ist solchergestalt als eine parabolische erkannt.} Der Orthogonalkreis ist übrigens, wie wir wissen, überall dicht von Spitzen der Moduldreiecke bedeckt. Wir können daher auch sagen: \emph{Die Fixpunkte der parabolischen Modulsubstitutionen bedecken den Orthogonalkreis überall dicht.}

Letzten Endes wollen wir nun auch die \Go{de-fig-1-035}{Figuren 35}, 36 dazu benutzen, um die ausserordentliche Mannigfaltigkeit der hyperbolischen Substitutionen, durch welche die Modulteilung in sich übergeht, der Anschauung nahe zu legen. Machen wir zuvörderst darauf aufmerksam, \emph{dass die Kreise der Modulfigur in zwei Gattungen zerfallen, je nachdem sie aus zwei oder aus vier Dreiecksseiten bestehen}\Fn{Man beachte, dass in \Go{de-fig-1-034}{Fig. 34} (\Go{de-f-I-111}{p. 111}) ausschliesslich die Kreise der ersten Gattung zur Geltung kommen.}. Ein Kreis \(K\) der ersten Gattung, um von der zweiten hier nicht weiter zu reden, wird durch eine Modulsubstitution jederzeit wieder in einen ebensolchen \(K'\) transformiert. Man kann geradezu zwei solche Kreise \(K\), \(K'\) willkürlich wählen und hat dann jedesmal \emph{zwei} Modulsubstitutionen, welche \(K\) in \(K'\) überführen; in der That wird ja jede der beiden Substitutionen \(K\) in \(K'\) transformieren, welche ein einzelnes dem Kreise \(K\) anliegendes, etwa schraffiertes Dreieck in das eine der beiden an \(K'\) liegenden schraffierten Dreiecke überführt.

Insbesondere ordne man zwei derartige Kreise \(K\), \(K'\) einander zu, welche die in nebenstehender Figur schematisch angedeutete Lage gegen einander haben; des näheren soll das an \(K\) liegende in die Figur aufgenommene Dreieck in das an \(K'\) gezeichnete durch die bezügliche Modulsubstitution übergehen. Zuordnungen von Kreisen \(K\), \(K'\), welche gerade diese Lagenverhältnisse darbieten, lassen sich, wie \NFolio{I}{181}ein Blick auf \Go{de-fig-1-035}{Fig. 35} bezeugt, noch in der allermannigfaltigsten Weise auswählen. In \Go{de-fig-1-043}{Fig. 43} sind zur Veranschaulichung der Substitution, welche \(K\) in verlangter Weise in \(K'\) überführt, eine Reihe von Kreisbogen gezeichnet, von denen insbesondere die mit Pfeilen versehenen Bahncurven darstellen. Die übrigen sollen einige Zwischenlagen des Kreises \(K\) während seiner Überführung nach \(K'\) darstellen\Fn{Wir bemerken, dass \(K\) und \(K'\) im allgemeinen keineswegs zu den Niveaulinien dieser Substitution gehören.}; der die Zeichnung nach aussen abgrenzende, aus zwei Bahncurven sich zusammensetzende Kreis ist als Orthogonalkreis der Modulteilung gedacht. \emph{Bei der gegenseitigen Lage dieser Kreisbogen ist evident, dass wir es mit einer hyperbolischen Modulsubstitution zu thun haben.}

\Figure{1-043}{Fig.~43.}
Mit der unendlichen Mannigfaltigkeit möglicher Zuordnungen bezeichneter Art von Kreispaaren \(K\), \(K'\) ist die Zahl der hyperbolischen Modulsubstitutionen selbst unendlich gross, und deren Fixpunkte bedecken den Orthogonalkreis dementsprechend jedenfalls überall dicht. Das ist aber Alles, was sich auf dem eingeschlagenen geometrischen Wege ohne Mühe ergiebt. Der arithmetischen Untersuchung bleibt es vorbehalten, hier noch ausstehende Lücken zu ergänzen. Da werden wir denn die Modulsubstitutionen in ihrer ursprünglichen Form als die ganzzahligen linearen Substitutionen der Determinante 1:
\[\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta},\quad \alpha\delta-\beta\gamma=1\]
aufgreifen und werden ihnen entsprechend als Modulteilung fortan nur noch die in \Go{de-fig-1-036}{Fig. 36} angedeutete Dreiecksteilung der \(\omega\)-Halbebene betrachten. Wie werden wir nun hier den Coefficienten sogleich ansehen können, ob wir im Einzelfall eine elliptische, parabolische oder hyperbolische Substitution vor uns haben? Wie werden sich des weiteren die Fixpunkte der parabolischen und diejenigen der hyperbolischen Substitutionen arithmetisch charakterisieren lassen, von denen ebensowohl die ersten die reelle \(\omega\)-Axe überall dicht überdecken, wie die zweiten? Diese Fragen sollen im folgenden Paragraphen beantwortet werden.

\SecHead{\SecMark{1-2-1-s9}{§ 9. Eine vorläufige arithmetische Betrachtung der Modulsubstitutionen}}{§ 9.}{Eine vorläufige arithmetische Betrachtung der Modulsubstitutionen.}
Die Fixpunkte der beliebigen Modulsubstitution \(\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) ergeben sich durch Auflösung der ganzzahligen quadratischen Gleichung
\[\gamma\omega^2+(\delta-\alpha)\omega-\beta=0\]
als an den beiden Stellen gelegen
\NFolio{I}{182}\[\omega_1, \omega_2=\frac{\alpha-\delta\pm\sqrt{(\alpha+\delta)^2-4}}{2\gamma}.\tag{1}\]
Für die in \Go{de-1-2-1-s1}{§ 1} mit \(k\) bezeichnete Grösse findet sich hier:
\[k=\frac{\left(\alpha+\delta-\sqrt{(\alpha+\delta)^2-4}\right)^2}{4}.\tag{2}\]
Unter Gebrauch der somit definierten Abkürzungen lässt sich die vorgelegte Modulsubstitution, wie wir wissen, in die Gestalt setzen:
\[\frac{\omega'-\omega_1}{\omega'-\omega_2}=k\cdot\frac{\omega-\omega_1}{\omega-\omega_2}.\]
Bei der Gestalt (2) von \(k\) hängt es allein von dem Werte der Summe \((\alpha+\delta)\) ab, welcher Art die gerade betrachtete Modulsubstitution angehört. Wir werden diese Summe \((\alpha+\delta)\) im folgenden immer \(\geqq 0\) voraussetzen, was gegebenen Falls durch gleichzeitigen Zeichenwechsel der vier Substitutionscoefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) erreichbar ist. Wir unterscheiden dementsprechend folgende vier Fälle:

I. \(\alpha+\delta=0\).

Die Fixpunkte der Substitution sind die beiden conjugiert complexen Punkte:
\[\omega_1, \omega_2=\frac{\alpha\pm i}{\gamma},\tag{3}\]
\(k\) wird gleich \(-1\) und die Substitution gewinnt die Form
\[\frac{\omega'-\omega_1}{\omega'-\omega_2}=-\frac{\omega-\omega_1}{\omega-\omega_2}.\]
\emph{Wir finden sonach für \(\alpha+\delta=0\) elliptische Substitutionen von der Periode zwei.} Setzen wir auch gleich hinzu, dass deren \emph{Gesamtheit} solchergestalt gefunden ist; denn es werden weiterhin elliptische Substitutionen dieser Periode nicht mehr auftreten. Zur Classe dieser Substitutionen gehört die früher mit \(T\) bezeichnete; denn sie hatte die Form \(T(\omega)=\frac{-1}{\omega}\).

II. \(\alpha+\delta=1\).

Die hierher gehörigen Substitutionen haben zu Fixpunkten
\[\omega_1, \omega_2=\frac{\alpha+\varrho^{\pm 1}}{\gamma},\tag{4}\]
während sich als Wert von \(k\) entweder \(\varrho\) oder \(\varrho^{-1}\) findet, unter \(\varrho\) immer die complexe dritte Einheitswurzel \(\frac{-1+i\sqrt{3}}{2}\) verstanden. Als allgemeine Form der Substitutionen tritt also hier
\[\frac{\omega'-\omega_1}{\omega'-\omega_2}=\varrho^{\pm 1}\cdot\frac{\omega-\omega_1}{\omega-\omega_2}\]
ein, \emph{und wir erkennen in ihnen elliptische Substitutionen der Periode drei;} \NFolio{I}{183}\emph{zugleich bilden sie deren Gesamtheit.} Als Beispiel einer hierher gehörigen Substitution nennen wir \(U(\omega)=\frac{\omega+1}{-\omega}\).

III. \(\alpha+\delta=2\).

Da haben wir zusammenfallende Fixpunkte
\[\omega_1=\omega_2=\frac{\alpha-1}{\gamma}\tag{5}\]
und zugleich tritt dies nur für \(\alpha+\delta=2\) ein. \emph{Die Substitutionen mit \(\alpha+\delta=2\) geben die Gesamtheit der parabolischen Modulsubstitutionen. Als Fixpunkte derselben stellen sich die sämtlichen rationalen Punkte der reellen \(\omega\)-Axe dar.} Insbesondere gehört hierher die Substitution \(S\), deren Gestalt durch \(\omega'=\omega+1\) gegeben ist. Den Fixpunkt derselben \(\omega=\infty\) werden wir also den rationalen reellen Werten von \(\omega\) zuzurechnen haben.

IV. \(\alpha+\delta>2\).

\emph{Alle nun noch übrig bleibenden, die jetzt vorgeschriebene Bedingung erfüllenden Substitutionen sind hyperbolische.} Die Fixpunkte \(\omega_1\), \(\omega_2\) der einzelnen sind getrennt liegende Punkte der reellen \(\omega\)-Axe und des näheren sind diese Werte \(\omega_1\), \(\omega_2\) dadurch charakterisiert, \emph{dass sie die irrationalen Wurzeln einer ganzzahligen quadratischen Gleichung sind.} Dass dabei auch jede ganzzahlige quadratische Gleichung nichtquadratischer Discriminante mit reellen Wurzeln eben in diesen Wurzeln die Fixpunkte thatsächlich eintretender hyperbolischer Modulsubstitutionen giebt, wird ein Hauptsatz des übernächsten Kapitels sein.

Sollen wir übrigens auch hier ein einzelnes Beispiel einer hyperbolischen Substitution betrachten, so mag
\[\omega'=\frac{\omega-1}{-\omega+2}\]
als solches gelten. Nach leichter Umrechnung nimmt diese Substitution die Form an:
\[\frac{\omega'-\frac{1-\sqrt{5}}{2}}{\omega'-\frac{1+\sqrt{5}}{2}}=\frac{7-3\sqrt{5}}{2}\cdot\frac{\omega-\frac{1-\sqrt{5}}{2}}{\omega-\frac{1+\sqrt{5}}{2}}.\]

\SecHead{\SecMark{1-2-1-s10}{§ 10. Die Begriffe der Äquivalenz und des Fundamentalbereichs für eine Gruppe linearer Substitutionen}}{§ 10.}{Die Begriffe der Äquivalenz und des Fundamentalbereichs für eine Gruppe linearer Substitutionen.}
Nachdem wir durch die gegebenen Entwicklungen eine Reihe wichtiger Anschauungen für die linear-gebrochenen Substitutionen einer Variabelen gewonnen haben, sollen jetzt zwei Begriffe eingeführt werden, von denen namentlich der zweite den gegenwärtigen und den folgenden Abschnitt unseres Buches durchaus beherrscht.

Es möge irgend eine Substitution \(z'=V(z)\) gegeben sein, gleichviel \NFolio{I}{184}welcher Art. \emph{Geht irgend ein beliebiger Punkt \(z_0\) der complexen Ebene durch einmalige oder öfter wiederholte Anwendung dieser Substitution \(V\) in \(z_0'\) über, so wollen wir diesen Punkt \(z_0'\) mit \(z_0\) bezüglich der Substitution \(V\) äquivalent nennen.} Bezeichnen wir also, wie schon früher, durch \(V^n\) die durch \(n\)-malige Wiederholung von \(V\) entspringende Substitution, so werden zuvörderst mit einem willkürlich gewählten Punkte \(z_0\) alle Punkte
\[z_0^{(1)}=V(z_0),\quad z_0^{(2)}=V^2(z_0),\quad \cdots z_0^{(n)}=V^n(z_0),\quad \cdots\]
bezüglich \(V\) äquivalent sein. Verstehen wir aber dann wieder unter \(V^{-1}\) die zu \(V\) inverse Substitution, so werden bezüglich \(V\) mit jenem Punkte \(z_0\) auch die Punkte
\[z_0^{(-1)}=V^{-1}(z_0),\quad z_0^{(-2)}=V^{-2}(z_0),\quad \cdots z_0^{(-n)}=V^{-n}(z_0),\quad \cdots\]
äquivalent sein; denn in der That soll die Äquivalenz zweier Punkte durchaus ein \emph{gegenseitiges} Entsprechen für dieselben festlegen, so dass also, wenn \(z_0=V(z_0^{(-1)})\) mit \(z_0^{(-1)}\) äquivalent ist, eben deshalb schon \(z_0^{(-1)}\) umgekehrt mit \(z_0\) für äquivalent gilt. Ausser den nun namhaft gemachten Punkten \(z_0\), \(z_0^{(1)}\), \(z_0^{(-1)}\), \(z_0^{(2)}\), \(z_0^{(-2)}\cdots\), deren Anzahl je nach der Eigenart von \(V\) endlich oder unendlich gross ist, giebt es aber nicht noch neue bezüglich \(V\) mit \(z_0\) äquivalente Punkte in der complexen Ebene.

Alle hier zur Verwendung gekommenen Substitutionen
\[V^n, (n=0, \pm 1, \pm 2\cdots)\]
bilden nun gerade die Operationen einer \emph{cyclischen Gruppe,} deren Erzeugende \(V\) ist\Fn{Wir erinnern daran, dass mit der einzelnen Substitution \(V\) auch deren inverse \(V^{-1}\) als gegeben gedacht wird.}. Wir werden also sagen: Bezüglich \(V\) sind irgend zwei Punkte der complexen Ebene dann und nur dann äquivalent, wenn der eine in den anderen durch eine Substitution dieser cyclischen Gruppe übergeführt wird. Demgemäss werden wir uns von vornherein der Sachlage besser anbequemen, \emph{wenn wir zwei solche Punkte „bezüglich dieser cyclischen Gruppe äquivalent“ nennen und also den Äquivalenzbegriff nicht an die einzelne Substitution \(V\), vielmehr sogleich an die aus ihr zu erzeugende cyclische Gruppe knüpfen.}

Hier können wir nun in der Verallgemeinerung noch einen wichtigen Schritt thun. Möge nämlich überhaupt eine Gruppe von linearen Substitutionen gegeben sein, so wollen wir ganz davon absehen, ob diese Gruppe cyclisch ist, oder wie sonst ihre Structur beschaffen sein mag. \emph{Immer wollen wir doch zwei Punkte \(z\), \(z'\) der complexen Ebene einander bezüglich dieser Gruppe äquivalent nennen, wenn \(z\) durch irgend eine Substitution der Gruppe in \(z'\) übergeführt wird.} So nennen wir im \NFolio{I}{185}folgenden Kapitel bezüglich der Modulgruppe zwei Punkte \(\omega\) äquivalent, wenn der eine in den anderen durch eine Modulsubstitution übergeführt wird.

Neben den so gewonnenen Äquivalenzbegriff stellen wir nun einen zweiten Begriff, den wir sogleich für irgend eine vorgegebene Gruppe linearer Substitutionen aussprechen, unangesehen die besondere Structur, welche dieselbe haben mag. Wir denken in der complexen \(z\)-Ebene einen Bereich abgegrenzt, welcher durch folgende Forderung jener Gruppe zugeordnet ist: \emph{Für jeden Punkt der complexen \(z\)-Ebene soll der Bereich \Sp{einen und nur einen} Punkt als äquivalent bezüglich der Gruppe aufweisen.} Kann man in der That einen solchen Bereich in der \(z\)-Ebene ausfindig machen, so wollen wir ihn \emph{einen Fundamentalbereich der vorgelegten Gruppe} nennen. Damit haben wir nun den überaus wichtigen Begriff gewonnen, den wir baldigst genauer umgrenzen und durchbilden werden, um ihn dann späterhin zu einer langen Reihe von Anwendungen zu verwerten.

Der Begriff des Fundamentalbereichs einer Gruppe linearer Substitutionen ist bei der geometrischen Untersuchung specieller analytischer Functionen seit lange hervorgetreten. In der That haben wir derartige Fundamentalbereiche vor uns, wenn wir in der Theorie der doppeltperiodischen Functionen die Ebene in lauter congruente Parallelogramme zerlegen. Fassen wir bei den Dreiecksnetzen der Schwarz'schen \(s\)-Function ein schraffiertes mit einem benachbarten freien Dreieck zusammen, so haben wir einen Fundamentalbereich der zugehörigen Gruppe linearer Substitutionen, wie wir dies unten noch weiter ausführen, etc.

In anderer Form herrscht der Begriff des Fundamentalbereichs seit lange in der Zahlentheorie, wo wir z. B. an die Lehre von den binären quadratischen Formen von negativer Determinante erinnern. Man handelt von der Äquivalenz und Reduction derselben, und da werden wir nun im übernächsten Kapitel zu zeigen haben, dass dies gar nichts anderes ist, als Betrachtung der Äquivalenz bezüglich der Modulgruppe und Einführung eines Fundamentalbereichs dieser Gruppe. In der That ist denn auch der geometrische Begriff des Fundamentalbereichs der Modulgruppe wesentlich von dort aus gewonnen. Es ist \Name{Dedekind} gewesen, welcher in seiner grundlegenden Arbeit\Fn{\emph{Schreiben an Herrn Borchardt über die Theorie der elliptischen Modulfunctionen,} Cr. J. Bd. 83 (1877).} im 83\textsuperscript{sten} Bande des Crelle'schen Journals die Lehre von der Reduction der quadratischen Formen in ein geometrisches Gewand kleidete und auf die Weise den Begriff dessen schuf, was wir demnächst den \NFolio{I}{186}Fundamentalbereich der Modulgruppe nennen werden. Zu der vollen Allgemeinheit, in der wir den Begriff des Fundamentalbereichs im folgenden gebrauchen, wurde derselbe sodann von \Name{Klein} in seinen ersten Arbeiten über elliptische Modulfunctionen entwickelt\Fn{In Vorlesungen und Abhandlungen seit 1877. Man sehe die drei \Go{de-f-I-142}{p. 142} unter dem Texte citierten Abhandlungen in Bd. 14 der Math. Annalen (1878); ferner die Mitteilung \emph{„Zur Theorie der elliptischen Modulfunctionen“} in den Sitzungsberichten der Münchener Akademie vom December 1879 (später abgedruckt in Bd. 17 der Math. Annalen, 1880). --- Die Arbeiten von \Name{Poincaré}, in welchen dieser an seinem Teile den Begriff des Fundamentalbereichs zu Grunde legt, beginnen 1881. An sie schliesst sich mit neuen Verallgemeinerungen die weitere Abhandlung von \Name{Klein} im 21\textsuperscript{sten} Bande der Math. Annalen (1882): \emph{„Neue Beiträge zur Riemann'schen Functionentheorie“,} wo zahlreiche Citate auf die sonst in Betracht kommende Litteratur gegeben werden.}.

Die grosse Wichtigkeit, welche der genannte Begriff für alles Folgende besitzt, veranlasst uns schon an dieser ersten Stelle, wo wir Gelegenheit dazu haben, mit Ausführlichkeit von ihm zu handeln. Gehen wir demnach nun zu den cyclischen Gruppen zurück, welche sich aus einer Substitution \(V\) erzeugen lassen, und versuchen für diesen einfachsten Fall über die Gestalt des zugehörigen Fundamentalbereichs feste Anschauungen auszubilden, welche uns hernach in den complicierteren Fällen zu statten kommen sollen.

\SecHead{\SecMark{1-2-1-s11}{§ 11. Gestalt des Fundamentalbereichs einer cyclischen Gruppe im hyperbolischen und parabolischen Falle}}{§ 11.}{Gestalt des Fundamentalbereichs einer cyclischen Gruppe im hyperbolischen und parabolischen Falle.}
Wenn wir jetzt versuchen, einen Fundamentalbereich für die cyclische Gruppe zu construieren, welche sich aus einer vorliegenden Substitution \(z'=V(z)\) erzeugen lässt, so werden uns dabei die Figuren, welche wir im ersten Teil dieses Kapitels zur Deutung der einzelnen Substitution \(V\) entwarfen, von bedeutendem Vorteil sein. Möge zuvörderst \(V\) hyperbolisch sein, dann ist die cyclische Gruppe der Subtitutionen\Sic{k036} \(V^n\) von unendlich hoher Ordnung. Sei \(V\) durch \Go{de-fig-1-040}{Fig. 40} (\Go{de-f-I-171}{p. 171}) gedeutet, so dachten wir uns doch die Niveaulinien dieser Figur in solchen Intervallen angebracht, dass jegliche durch einmalige Anwendung der Substitution \(V\) in die nächstfolgende übergeführt wird. Da wählen wir uns nun zwei solchergestalt auf einander folgende Niveaulinien willkürlich aus und betrachten den ringförmigen Bereich, den beide einschliessen (man vgl. \Go{de-fig-1-044}{Fig. 44}, in der übrigens der Abstand der Niveaulinien von einander der Deutlichkeit halber etwas grösser als in \Go{de-fig-1-040}{Fig. 40} gewählt wurde). Wir behaupten: \emph{Der so gewonnene Bereich ist ein Fundamentalbereich für unsere cyclische Gruppe, sofern wir uns noch entschliessen, von den Randpunkten dieses Bereichs nur diejenigen \NFolio{I}{187}des einen Grenzkreises, etwa des in Figur \(44\) stärker markierten, dem Bereiche als zugehörig zu betrachten.}

Zum Beweise bringen wir die Operationen \(V^n\) der Gruppe auf unseren Bereich selbst zur Anwendung und gedenken dabei der Ebenenbewegungen, durch welche wir oben diese Substitutionen deuteten. Aus dem schraffierten Bereiche der \Go{de-fig-1-044}{Fig. 44} entspringen dergestalt den Substitutionen \(V^n\) der Gruppe entsprechend unendlich viele neue Bereiche. Zwecks einer kurzen Bezeichnung wollen wir den einzelnen derselben nach der Substitution \(V^n\), vermöge deren er aus dem schraffierten Bereiche hervorgeht, selbst als „den Bereich \(V^n\)“ benennen; der schraffierte Bereich bekommt dabei den Namen 1 der identischen Substitution. Es ist auf Grund der früheren Sätze über hyperbolische Substitutionen sofort zu sehen, wie alle diese unendlich vielen Bereiche \(V^n\) \((n=-\infty\cdots+\infty)\) sich in der complexen Ebene einlagern werden. Neben den Bereich 1 schliesst sich zur einen Seite der Bereich \(V\) glatt an, zur anderen aber \(V^{-1}\), und so lagern sich auch allgemein neben \(V^n\) zu beiden Seiten \(V^{n-1}\) und \(V^{n+1}\), ohne noch eine Lücke zwischen einander zu lassen und ohne einen Punkt der complexen Ebene gemeinsam zu besitzen. Denn die Punkte auf dem gemeinsamen Grenzkreise zweier benachbarten Bereiche \(V^n\), \(V^{n+1}\) werden wir ja unserer Verabredung entsprechend als nur dem einen, \(V^n\), zugehörig betrachten dürfen.

\Figure{1-044}{Fig.~44.}
Das alles folgt aus dem blossen Anblick der \Go{de-fig-1-044}{Fig. 44}, wenn wir uns erinnern, in welchen Intervallen die Niveaulinien auf einander folgen sollten. Früher wurde ausführlich geschildert, wie sich diese Niveaulinien um die beiden Fixpunkte der Substitution \(V\) enger und enger zusammenziehen. So werden nun die Bereiche \(V^n\), je mehr der Exponent \(n\) nach der positiven oder negativen Seite hin wächst, um so schmaler werdend den einen oder anderen Fixpunkt umringen, wo dann um den einen wie um den anderen noch unendlich viele stets sich glatt an einander reihende Bereiche \(V^n\) Platz finden. Letzten \NFolio{I}{188}Endes ist die complexe Ebene von den unendlich vielen Bereichen \emph{überall lückenlos, aber auch überall einfach} bedeckt, wobei freilich den Fixpunkten selbst eine besondere Rolle zukommt, deren Charakter aus der gegebenen Schilderung leicht erkannt wird.

Dass der Bereich 1 wirklich einen Fundamentalbereich für die Gruppe der Substitutionen \(V^n\) abgiebt, ist nun evident. Mögen wir irgend einen Punkt \(z_0\) der complexen Ebene auswählen\Fn{Indes soll \(z_0\) keiner der Fixpunkte sein. Streng genommen besteht der Fundamentalbereich aus dem Bereiche 1 im Verein mit den beiden isoliert liegenden Fixpunkten; doch haben wir für unsere ferneren Zwecke diese Verschärfung der Vorstellung nicht nötig.}, so gehört derselbe einem bestimmten Ringraume \(V^n\) an. Demnach ist \(z=V^{-n}(z_0)\) ein mit \(z_0\) äquivalenter Punkt im Bereiche 1. Ist aber andrerseits \(z_0\) ein beliebiger Punkt im Bereiche 1, so gehört, wie wir auch einen von 0 verschiedenen Exponenten \(n\) wählen mögen, der Punkt \(V^n(z_0)\) dem Ringe \(V^n\) und eben deshalb nicht dem Bereiche 1 an. Die Bestimmung über die Grenzpunkte des Bereiches 1 musste aber getroffen werden, damit dies ohne Ausnahme gilt; denn in der That geht ja der eine dieser Grenzkreise durch Anwendung von \(V\) in den anderen über.

\Figure{1-045}{Fig.~45.}
Die Ausführlichkeit, mit der wir nunmehr beim Falle einer hyperbolischen Substitution \(V\) verweilten, gestattet uns jetzt für die beiden anderen Fälle einer parabolischen oder elliptischen Substitution \(V\) um \NFolio{I}{189}so grössere Kürze. Zuvörderst erledigt sich der Fall einer parabolischen Substitution \(V\) fast von selbst durch die Bemerkung, dass man eine solche als Grenzfall einer hyperbolischen Substitution für coincidierende Fixpunkte betrachten kann. Lassen wir in der That in \Go{de-fig-1-044}{Fig. 44} die Fixpunkte einander unendlich nahe kommen und zwar so, dass die Bahncurven und Niveaulinien der Figur gerade den für die parabolische Substitution \(V\) vorliegenden Verhältnissen sich anpassen! \emph{In Fig. \(45\) erhalten wir dann im schraffierten Bereiche \(V^0=1\) thatsächlich einen Fundamentalbereich für die cyclische Gruppe der unendlich vielen parabolischen Substitutionen \(V^n\),} wie man leicht nach Analogie der vorhergehenden Besprechung der hyperbolischen Substitution \(V\) überblickt.

Nur auf den einen Fall müssen wir noch ausdrücklich eingehen, dass der Fixpunkt der parabolischen Substitution \(V\) unendlich fern liegt. Dann sind die Bahncurven und Niveaulinien zwei gegen einander orthogonale Systeme paralleler Gerader. \emph{Wieder umgrenzen uns jetzt irgend zwei unter den Niveaucurven, von denen die eine aus der andern durch \(V\) entsteht, einen Fundamentalbereich. Derselbe besitzt die Gestalt eines Ebenenbandes.} Von den Randpunkten dieses Bereiches gehören, wie früher, nur die der \emph{einen} Niveaulinie (etwa der in der \Go{de-fig-1-046}{Fig. 46} stark ausgezogenen) demselben an; in der That sind ja wieder die Punkte der beiden Grenzlinien unseres Bereiches einander äquivalent, indem die eine in die andere durch Anwendung der erzeugenden Substitution \(V\) der Gruppe übergeführt wird.

\Figure{1-046}{Fig.~46.}
\SecHead{\SecMark{1-2-1-s12}{§ 12. Fortsetzung: Fall einer elliptischen Substitution V. Willkür in der Gestalt des Fundamentalbereichs einer cyclischen Gruppe}}{§ 12.}{Fortsetzung: Fall einer elliptischen Substitution \(V\). Willkür in der Gestalt des Fundamentalbereichs einer cyclischen Gruppe.}
Wesentlich anders gestalten sich die Verhältnisse für den Fall einer elliptischen Substitution \(V\), den wir jetzt betrachten. Wir wollen \(V\) sogleich in der Form aufschreiben:
\[\frac{z'-z_1}{z'-z_2}=e^{\vartheta i}\cdot\frac{z-z_1}{z-z_2}.\]

Hier müssen wir eine Fallunterscheidung treffen, indem wir zuvörderst voraussetzen, \emph{die Zahl \(\vartheta\) stehe zu \(\pi\) in einem numerisch rationalen Verhältnis \(\vartheta=2\pi\cdot\frac{p}{q}\),} wo \(p\) und \(q\) als ganze Zahlen ohne gemeinsamen Teiler gedacht sind. In diesem Falle entspringt durch Wiederholung \NFolio{I}{190}von \(V\) eine cyclische Gruppe der \emph{endlichen} Ordnung \(q\), die ersichtlich aus folgenden Substitutionen besteht:
\[\frac{z'-z_1}{z'-z_2}=e^{\frac{2\mu\pi i}{q}}\cdot\frac{z-z_1}{z-z_2},\quad (\mu=1, 2, \cdots q).\]
\emph{Wir werden \(V\) dementsprechend als eine elliptische Substitution der Periode \(q\) bezeichnen.}

Irgend einen Kreisbogen, der die beiden Fixpunkte \(z_1\), \(z_2\) von \(V\) verbindet, nehmen wir jetzt als erste Niveaulinie an und wenden die \(q\) Substitutionen der Gruppe auf dieselbe an. Es entspringt ein System von \(q\) Niveaulinien, so gelegen, dass je zwei auf einander folgende in den Fixpunkten sich unter dem Winkel \(\frac{2\pi}{q}\) treffen. Die ganze Ebene ist auf diese Weise in \(q\) sichelförmige Bereiche zerlegt, deren einzelner von zwei auf einander folgenden unserer \(q\) Niveaulinien eingegrenzt ist. \emph{Irgend einen dieser Bereiche können wir nun als Fundamentalbereich unserer Gruppe verwerten und müssen ihm dann freilich wieder nur die Punkte der einen Grenzlinie zuerteilen.} \Go{de-fig-1-047}{Fig. 47} versinnlicht diese Verhältnisse für den Specialfall \(q=8\).

\Figure{1-047}{Fig.~47.}
Zum Beweise werden wir auch hier wieder die \(q\) Bereiche, die wir soeben durch die Niveaulinien abteilten, nach dem früheren Princip \NFolio{I}{191}mit den Substitutionen der Gruppe als Namen belegen, wobei der Exponent \(n\) von \(V^n\), weil \(V^q=1\) ist, beliebig modulo \(q\) reduciert werden kann. Liegt jetzt ein Punkt \(z_0\) im Bereiche \(V^n\), so ist ihm \(z=V^{-n}(z_0)\) im Bereiche 1 äquivalent. Andrerseits überblickt man sofort, dass im letzteren nicht noch zwei äquivalente Punkte ausfindig gemacht werden können.

\emph{Steht zweitens die Zahl \(\vartheta\) zu \(2\pi\) nicht in einem rationalen Verhältnisse,} so ist keine unter den Substitutionen \(V^n\) mit \(n\gtrless 0\) die identische und man sagt alsdann, die elliptische Substitution \(V\) sei aperiodisch. Ein Punkt geht durch immer erneute Anwendung von \(V\) stets in neue Lagen über, welche nach und nach die ihm zugehörige Bahncurve überall dichter und dichter überlagern. Es werden sonach zum einzelnen Punkte äquivalente stets in seiner grössten Nähe zu finden sein, und es müsste der Fundamentalbereich, wenn wir auch hier von einem solchen sprechen wollten, eine unendlich schmale Sichel mit den beiden Spitzen \(z_1\), \(z_2\) sein, wobei aber die geometrische Vorstellung eines „Bereiches“ hinfällig geworden ist. \emph{Ein eigentlicher Fundamentalbereich existiert also in diesem Falle nicht.} Übrigens treten Substitutionen dieser Art in der Folge gar nicht auf, und wir haben deshalb nicht nötig, noch länger bei ihnen zu verweilen.

Indem wir es unterlassen, hier auch noch auf die loxodromischen Substitutionen einzugehen, müssen wir jedoch noch darauf hinweisen, aus welcher Mannigfaltigkeit möglicher Gestalten wir voraufgehend die Fundamentalbereiche im besonderen ausgewählt hatten. In der That ist der Fundamentalbereich einer Gruppe an sich noch etwas sehr Willkürliches. Es liegt ja im Begriffe des Fundamentalbereichs nur, dass er zu \emph{jedem} Punkte der Ebene \emph{einen} als äquivalent aufweise. Haben wir ihn also im Einzelfall einmal in einer speciellen Weise fixiert, so können wir nun nach Willkür Punkte oder Teile desselben abtrennen und durch äquivalente ersetzen. Immer wird dann auch der so entstehende neue Bereich den Forderungen eines Fundamentalbereichs genügen, so gut wie der frühere.

Im allgemeinen wird der neue Bereich, von dem wir gerade sprachen, aus getrennt liegenden Stücken bestehen, und das ist jedenfalls eine Complication, von der wir absehen werden. Aber auch durchaus zusammenhängend kann im einzelnen Falle der Fundamentalbereich noch in mannigfaltigster Weise gewählt werden. Möge man sich die Lage der Bahncurven und Niveaulinien der gegebenen erzeugenden Substitution \(V\) noch einmal vorstellen und eine irgendwie gestaltete Linie \(C\) zeichnen, welche nur der \emph{einen} Bedingung genügen soll, \emph{jede Bahncurve zu schneiden und jede nur einmal.} Auf diese Linie wenden \NFolio{I}{192}wir alle Operationen \(V^n\) der cyclischen Gruppe an, wodurch sie in eine endliche oder unendlich grosse Zahl neuer Lagen \(C^{(n)}\) übergeht, je nachdem wir mit einer Gruppe endlicher oder unendlich hoher Ordnung zu thun haben. Immer werden wir dann durch irgend zwei benachbarte unter unseren Curven \(C^{(n)}\), sofern es überhaupt einen Fundamentalbereich unserer Gruppe giebt, einen Bereich eingrenzen, der allen Anforderungen eines Fundamentalbereichs der vorgelegten Gruppe entspricht\Fn{Es würde sogar statthaft sein, dass \(C^{(0)}\) die einzelne Bahncurve \emph{öfter als einmal} schneidet, sofern nur diese Linie \(C^{(0)}\) weder sich selbst noch eine der anderen \(C^{(n)}\) überkreuzt; die Annahme des Textes empfiehlt sich nur durch ihre besondere Anschaulichkeit.}. Unter allen diesen Bereichen sind die oben zunächst angegebenen die einfachsten. Sie entstehen, wenn wir die Curven \(C^{(n)}\) als Niveaulinien wählen (wo jetzt nur noch die Auswahl der ersten \(C^{(0)}\) der Willkür anheim gestellt ist). Wir haben auch in der Folge keine Veranlassung, von diesen einfachsten Gestalten der Fundamentalbereiche cyclischer Untergruppen abzuweichen.

\SecHead{\SecMark{1-2-1-s13}{§ 13. Besondere Ausführungen für die Modulsubstitutionen. Die elliptischen Modulsubstitutionen}}{§ 13.}{Besondere Ausführungen für die Modulsubstitutionen. Die elliptischen Modulsubstitutionen.}
In der Gruppe der Modulsubstitutionen, auf welche wir jetzt noch besonders Bezug nehmen, waren an cyclischen Untergruppen elliptischer Substitutionen nach \Go{de-1-2-1-s9}{§ 9} zuvörderst solche der \emph{zweiten} Ordnung enthalten. Eine unter ihnen möge die Substitutionen \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) und \(V^2(\omega)=\omega\) enthalten, wo dann also \(\alpha+\delta=0\) ist. Um für diese cyclische Gruppe einen bestimmten, in der Folge festzuhaltenden Fundamentalbereich zu construieren, markieren wir uns vorab die beiden Fixpunkte von \(V\):
\[\omega_1, \omega_2=\frac{\alpha\pm i}{\gamma}.\]
Die im vorigen Paragraphen mit \(q\) bezeichnete Zahl ist hier gleich 2, und sonach werden die beiden den Fundamentalbereich eingrenzenden Niveaulinien einen \emph{ganzen} Kreis zusammensetzen. Wir treffen die Anordnung insbesondere derart, dass die Fixpunkte auf diesem Kreise diametral gelegen sind oder, was dasselbe ist, dass die einzelne unserer beiden Niveaulinien gerade einen Halbkreis darstellt. Den \emph{ausserhalb} des so gewonnenen Kreises belegenen Teil der Ebene wählen wir zum Fundamentalbereich und haben ihn in nachfolgender \Go{de-fig-1-048}{Fig. 48} schraffiert. Von den Randpunkten des Bereichs sollen nur diejenigen der stärker gezogenen Niveaulinie diesem zugehören.

\NFolio{I}{193}Aus \Go{de-fig-1-048}{Fig. 48} lesen wir den Satz ab: \emph{Von zwei bezüglich der in Rede stehenden cyclischen Gruppe äquivalenten Punkten hat einer vom reellen Punkte \(\omega=\frac{\alpha}{\gamma}\) eine Entfernung}\Fn{Bei Angabe dieser Entfernung sehe man vorkommenden Falls von einem negativen Zeichen des \(\gamma\) ab.} \(\leqq\frac{1}{\gamma}\). Wir schliessen insbesondere: \emph{Die Fixpunkte der hierher gehörigen Substitutionen können höchstens die Entfernung \(1\) von der reellen Axe erreichen.} Solches tritt für \(\gamma=1\) ein und also z. B. für die Substitution \(T\), deren Fundamentalbereich man sich insonderheit nach Vorschrift von \Go{de-fig-1-048}{Fig. 48} vorstellen möge.

\Figure{1-048}{Fig.~48.}
Es giebt ferner cyclische Untergruppen der Ordnung \emph{drei} aus \emph{elliptischen} Modulsubstitutionen. Sei \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) Erzeugende einer solchen Untergruppe, so haben wir als Fixpunkte dieser Substitution\Fn{Hier und in der nächsten Folge ist immer an der oben (\Go{de-1-2-1-s9}{§ 9}) bereits geschehenen Festsetzung \(\alpha+\delta\geqq 0\) festgehalten.}
\[\omega_1, \omega_2=\frac{2\alpha-1\pm i\sqrt{3}}{2\gamma}.\]
Als erste Niveaulinie wählen wir die \emph{gerade Verbindungslinie} von \(\omega_1\), \(\omega_2\), die dann infolge des hier vorliegenden Wertes \(q=3\) durch \(V\) im ganzen noch in \emph{zwei} weitere Lagen übergeht, welche einander in den Fixpunkten unter den Winkeln \(\frac{2\pi}{3}\) treffen. Diese beiden letzteren Niveaulinien sollen uns den Fundamentalbereich der vorliegenden cyclischen Gruppe eingrenzen, für welchen das Nähere aus \Go{de-fig-1-049}{Fig. 49} hervorgeht. Aus dieser Figur ziehen wir noch die Folgerung: \emph{Unter zwei hinsichtlich unserer cyclischen Gruppe äquivalenten Punkten hat stets der eine entweder vom Punkte \(\omega=\frac{\alpha}{\gamma}\) oder von \(\omega=\frac{\alpha-1}{\gamma}\) eine Entfernung \(<\frac{1}{\gamma}\)\Sic{k344}.} \NFolio{I}{194}Und hieraus: \emph{Die grösste Entfernung, welche die Fixpunkte der hierher gehörigen Substitutionen von der reellen Axe erreichen können, ist \(\frac{\sqrt{3}}{2}\).} Solches tritt für \(\gamma=1\) ein und also insbesondere für die Substitution \(U\).

\Figure{1-049}{Fig.~49.}
\SecHead{\SecMark{1-2-1-s14}{§ 14. Fortsetzung: Festsetzungen für die parabolischen und hyperbolischen Modulsubstitutionen}}{§ 14.}{Fortsetzung: Festsetzungen für die parabolischen und hyperbolischen Modulsubstitutionen.}
Ist jetzt \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) eine \emph{parabolische} Modulsubstitution, d. h. ist \(\alpha+\delta=2\), so entspringt durch Wiederholung von \(V\) eine cyclische Gruppe unendlich hoher Ordnung. Mögen wir erstlich den Fall eines in unendlicher Ferne gelegenen Fixpunktes haben, wo dann \(V\) die Gestalt \(V(\omega)=\omega+\beta\) besitzt. \emph{In diesem Falle grenzen wir den Fundamentalbereich durch zwei Gerade ein, welche in den Entfernungen \(\pm\frac{1}{2}\beta\) zur imaginären Axe parallel laufen.} Die Punkte der durch \(\omega=-\frac{1}{2}\beta\) hindurchziehenden Grenzlinie sollen dem Bereiche zugerechnet werden. Dieser Vorschrift entsprechend werden wir insbesondere den Fundamentalbereich für den Fall \(V(\omega)=\omega+1\) construieren.

Ist der dritte Coefficient \(\gamma\) der parabolischen Substitution nicht gleich Null, so ist der Fixpunkt derselben der rationale reelle Punkt \(\omega=\frac{\alpha-1}{\gamma}\). Dann ist es zweckmässig die Niveaulinien zur Eingrenzung des Fundamentalbereichs so zu wählen, dass die entspringende Figur in elementarem Sinne Symmetrie bezüglich des Fixpunktes zeigt. Die Grenzkreise des Fundamentalbereichs sollen also congruent ausfallen und zu beiden Seiten des Fixpunktes gelegen sein, wie das in nebenstehender Figur zum Ausdruck gebracht ist. Wir berechnen mühelos die Bestimmungsstücke dieser Kreise. Ist deren Durchmesser \(d\), so sind ihre Schnittpunkte mit der reellen Axe ausser den beiden im Fixpunkt vereinten bei \(\frac{\alpha-1}{\gamma}\pm d\) gelegen. Aber von diesen zwei Punkten muss der eine durch die Substitution in den anderen übergeführt werden. Man hat demnach die Gleichung:
\[\frac{\alpha-1}{\gamma}+d=V\left(\frac{\alpha-1}{\gamma}-d\right)\] \NFolio{I}{195}und findet durch Lösung derselben für \(d\) ausser dem selbstverständlich eintretenden Werte \(d=0\) noch denjenigen, welchen wir suchen, nämlich \(d=\frac{2}{\gamma}\). Hieraus ist die Werteverteilung in \Go{de-fig-1-050}{Fig. 50} gewonnen.

\Figure{1-050}{Fig.~50.}
Als sofort verständliche Folgerungen ziehen wir wieder: \emph{Von zwei bezüglich der aus \(V(\omega)=\omega+\beta\) entspringenden cyclischen Gruppe äquivalenten Punkten hat höchstens \Sp{einer} von der imaginären \(\omega\)-Axe einen Abstand \(<\frac{1}{2}\beta\).} Und entsprechend aus \Go{de-fig-1-050}{Fig. 50}: \emph{Sind zwei Punkte bezüglich der aus der parabolischen Substitution \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\), \((\gamma\gtrless 0)\) entspringenden cyclischen Gruppe äquivalent, so hat der eine von ihnen vom Punkte \(\omega=\frac{\alpha}{\gamma}\) oder vom anderen \(\omega=\frac{\alpha-2}{\gamma}\) eine Entfernung \(\leqq\frac{1}{\gamma}\).}

Sei endlich \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) eine hyperbolische Substitution, so markiere man zunächst die beiden reellen irrationalen Fixpunkte \(\omega_1\), \(\omega_2\) derselben. Alsdann wähle man zu Grenzen des Fundamentalbereichs diejenigen beiden mit einander congruent ausfallenden Niveaulinien, deren eine durch \(V\) in die andere übergeführt wird. Da haben wir denn eine Werteverteilung, wie sie in \Go{de-fig-1-051}{Fig. 51} angegeben ist. Um diese zu verificieren, bezeichnen wir die Schnittpunkte der ersten der beiden Niveaulinien mit der reellen Axe durch \(x_1\) und \(x_2\), und zwar liege \(x_2\) zwischen den Fixpunkten der Substitution. Es werden dann die Schnittpunkte der reellen Axe und der anderen Grenze des Fundamentalbereichs bei \(V(x_2)\) und \(V(x_1)\) gelegen sein. Nun verfolge man allgemein die Entfernung \(V(\omega)-\omega\) zwischen zwei einander vermöge unserer Substitution zugeordneten reellen Punkten \(\omega\), was mit Hilfe der \Go{de-fig-1-040}{Fig. 40} (\Go{de-f-I-171}{p. 171}) ohne Mühe geschieht. Man sieht leicht, dass
\[f(\omega)=V(\omega)-\omega=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}-\omega\]
vom Zeichen abgesehen für \(x_1\) ein Minimum, für \(x_2\) dagegen ein Maximum wird. Lösen wir aber \(\frac{df}{d\omega}=0\) nach \(\omega\) auf, so erhalten wir
\[x_1, x_2=\frac{-\delta\pm 1}{\gamma},\]
wodurch unsere Kreise die Radien \(\frac{1}{\gamma}\) erhalten. Damit bestätigt man \NFolio{I}{196}in der That sofort die in \Go{de-fig-1-051}{Fig. 51} angegebene Werteverteilung von \(\omega\). Merken wir uns letzten Endes wieder den Satz an: \emph{Von zwei Punkten, die bezüglich der aus der hyperbolischen Substitution \(V\) entspringenden cyclischen Gruppe äquivalent sind, liegt stets einer entweder vom Punkte \(\omega=\frac{\alpha}{\gamma}\) oder von \(\omega=\frac{-\delta}{\gamma}\) in einer Entfernung \(\leqq\frac{1}{\gamma}\).}

\Figure{1-051}{Fig.~51.}
Blicken wir nochmals auf die für die vier Arten der Modulsubstitutionen nun gemachten Bestimmungen zurück, so zeigt sich insbesondere noch, dass der gerade zuletzt ausgesprochene Satz über die Lage äquivalenter Punkte in dieser Form ganz allgemein für alle Modulsubstitutionen gilt. In der That geht er ja in die vorgenannten partikulären Sätze über, wenn wir den dort vorliegenden Fällen entsprechend \(-\delta\) bez. durch \(\alpha\), \(\alpha-1\), \(\alpha-2\) ersetzen. Dieser Umstand ist wesentlich darin begründet, dass wir alle bezüglichen Fundamentalbereiche durch Kreise vom Radius \(\frac{1}{\gamma}\) abgegrenzt haben. Man wolle diese Bemerkungen für später festhalten.

Einen Teil desjenigen Problems, dessen Behandlung Aufgabe dieses ganzen Abschnitts ist, haben wir nun bereits gelöst. Wir haben eine Reihe grundlegender Resultate über die in der Modulgruppe enthaltenen \emph{cyclischen Untergruppen} gewonnen. Freilich bedürfen diese cyclischen Untergruppen weiterhin durchaus noch der ergänzenden Untersuchung. Aber dieselbe benötigt entwickeltere Hilfsmittel; wir wollen diese Untersuchung im folgenden Kapitel erst vorbereiten und dann im übernächsten Kapitel erledigen. Vorab haben wir noch eine Ergänzung zu geben, welche an die früheren Sätze über indirecte Kreisverwandtschaft anknüpft.

\SecHead{\SecMark{1-2-1-s15}{§ 15. Von den Substitutionen der Veränderlichen z, welche indirecte Kreisverwandtschaften bedeuten}}{§ 15.}{Von den Substitutionen der Veränderlichen \(z\), welche indirecte Kreisverwandtschaften bedeuten\Fn{Die in den drei folgenden Paragraphen mitgeteilten Entwicklungen sind zuerst vom Herausgeber durchgeführt worden.}.}
Im dritten Kapitel des vorigen Abschnitts (\Go{de-f-I-89}{p. 89}) haben wir neben die directe auch noch die indirecte Kreisverwandtschaft zweier Ebenen oder einer Ebene mit sich selbst gestellt. Die Eigenart dieser letzteren Verwandtschaft war die, dass zwar auch bei ihr Kreisen stets wieder Kreise zugeordnet waren und die Winkel der einen Ebene mit den ihnen entsprechenden der verwandten an Grösse übereinstimmten: Aber darin bestand das Besondere, dass beim Übergang von einem Winkel zu seinem entsprechenden die Schenkel desselben umgelegt wurden. Eine besondere indirecte Kreisverwandtschaft der complexen \(z\)-Ebene \NFolio{I}{197}hatten wir damals durch die Spiegelung derselben an ihrer reellen Axe hergestellt und bringen diese Spiegelung nun analytisch durch die Transformation von \(z\) in
\[z'=\overline{z}\]
zum Ausdruck, wobei \(\overline{z}\) der zu \(z\) conjugiert complexe Wert ist. Dieser besondere Fall, mit der allgemeinsten directen Kreisverwandtschaft combiniert, gab die allgemeinste indirecte Kreisverwandtschaft. Letztere finden wir also dargestellt durch:
\[\overline{V}(z)=\frac{a\overline{z}+b}{c\overline{z}+d},\tag{1}\]
wenn \(z'=\frac{az+b}{cz+d}\) eine beliebige der voraufgehend besprochenen Substitutionen ist\Fn{Cf. „Ikos.“ p. 30 Formel (2).}. Diese Substitutionen (1) wollen wir hinfort als \emph{Operationen oder Substitutionen zweiter Art} bezeichnen und stellen ihnen die bislang allein betrachteten linearen Substitutionen als solche von der ersten Art gegenüber.

Eine Operation zweiter Art \(\overline{V}\), mit sich selbst combiniert, ergiebt eine solche von erster Art:
\[\overline{V}^2=V.\tag{2}\]
Hierbei unterscheiden wir die Fälle, ob die so zu Tage tretende Substitution \(V\) die identische oder eine hyperbolische oder parabolische u. s. w. ist und gründen darauf eine Einteilung der Substitutionen zweiter Art in Unterarten. Beginnen wir sogleich damit, diejenigen Substitutionen \(\overline{V}\) näher zu untersuchen, welche \(\overline{V}^2=1\) geben und also als \emph{Substitutionen von der Periode zwei} zu bezeichnen sind.

Die zu (1) inverse Substitution ist
\[\overline{V}^{-1}(z)=\frac{-\overline{d}\overline{z}+\overline{b}}{+\overline{c}\overline{z}-\overline{a}},\tag{3}\]
wobei \(\overline{a}\) zu \(a\) u. s. w. conjugiert complex sein soll. \(\overline{V}\) ist dann und nur dann von der Periode zwei, wenn \(\overline{V}^{-1}\) mit \(\overline{V}\) identisch ist. Versuchen wir also die Coefficienten in (1) und (3) proportional zu setzen:
\[-\overline{d}=\pi a,\quad \overline{b}=\pi b,\quad \overline{c}=\pi c,\quad -\overline{a}=\pi d\]
und discutieren die solchergestalt erhaltenen vier Gleichungen.

Ist wenigstens einer der beiden Coefficienten \(b\), \(c\) von 0 verschieden, so können wir ihn auch als reell voraussetzen, was nötigen Falls durch die offenbar noch freistehende Behaftung der vier Coefficienten in (1) mit einem geeigneten gemeinsamen Factor erreicht wird. Dann aber ist ersichtlich der soeben eingeführte Proportionalitätsfactor \(\pi=1\), und indem \NFolio{I}{198}wir noch die Coefficienten in ihre reellen und imaginären Bestandteile \(a=a_1+ia_2\) u. s. w. trennen, kommt als Gestalt von \(\overline{V}\):
\[\overline{V}(z)=\frac{(a_1+ia_2)\overline{z}+b_1}{c_1\overline{z}-(a_1-ia_2)},\tag{4}\]
\emph{welche Substitution zweiter Art thatsächlich die Periode zwei besitzt.}

Verchwinden\Sic{k037} andrerseits zugleich \(b\) und \(c\), so erkennt man sofort als hinreichende und notwendige Bedingung für die Identität von (1) und (3) die, dass \(\frac{a}{d}\) eine Zahl vom absoluten Betrage 1 ist. Die Operationen dieser Art subsumieren sich aber offenbar unter die Substitutionen der Form (4), und wir gewinnen dergestalt den Satz: \emph{Die Operationen zweiter Art von der Periode zwei werden durch die Substitutionen der Gestalt \((4)\) gerade erschöpfend dargestellt.}

Um die Fixpunkte der Substitution (4), wofern sie solche hat, zu berechnen, setzen wir in (4) \(\overline{V}(z)=z=x+iy\) und erhalten
\[c_1(x^2+y^2)-2a_1x-2a_2y-b_1=0,\tag{5}\]
eine Gleichung, aus welcher sich die imaginären Bestandteile identisch fortgehoben haben. In (5) haben wir nun die Gleichung eines \emph{Kreises} der complexen \(z\)-Ebene vor uns, der reell oder unendlich klein oder schliesslich imaginär ist, je nachdem
\[a_1^2+a_2^2+b_1c_1\gtreqqless 0\]
ist. Links steht hier die Determinante der Substitution (4), negativ genommen. Da der Wert 0 für dieselbe ausgeschlossen ist, \emph{so haben wir eine erneute Teilung der hier in Rede stehenden Operationen in \Sp{zwei} Unterarten, je nachdem der Kreis \((5)\), welcher die vermöge \(\overline{V}\) sich selbst entsprechenden Punkte liefert, reell oder imaginär ist,} d. h. mit anderen Worten, \emph{je nachdem die Determinante der Substitution \((4)\) negativ oder positiv ist.} Die Operationen der ersten dieser beiden Unterarten sind diejenigen, welche wir im vorigen Abschnitt als \emph{Spiegelungen} bezeichneten. Wir wollen jetzt diese Benennung überhaupt auf die Substitutionen zweiter Art der Periode zwei ausdehnen und nennen dementsprechend den der einzelnen derartigen Substitution zugehörigen Kreis (5), gleichgültig ob er reell oder imaginär ist, ihren \emph{Symmetrie- oder Spiegelkreis.}

Sei nunmehr die Substitution (1) von einer höheren als der zweiten Periode, so bilden wir uns vor allem die Substitution erster Art
\[\overline{V}^2(z)=\frac{(a\overline{a}+b\overline{c})z+a\overline{b}+b\overline{d}}{(c\overline{a}+d\overline{c})z+c\overline{b}+d\overline{d}}\tag{6}\]
und bezeichnen die hier auftretenden Coefficienten abgekürzt bez. durch \(a'\), \(b'\), \(c'\), \(d'\). Die Determinante derselben ist
\NFolio{I}{199}\[a'd'-b'c'=(ad-bc)(\overline{a}\overline{d}-\overline{b}\overline{c})\]
und also \emph{eine reelle positive Zahl.} Desgleichen hat die Summe des ersten und vierten Coefficienten
\[a'+d'=a\overline{a}+d\overline{d}+b\overline{c}+\overline{b}c\]
ersichtlich einen \emph{reellen} Zahlwert. Diese beiden Angaben genügen, um zu erkennen, \emph{dass \((6)\) niemals eine loxodromische Substitution sein kann.} In der That ist die in \Go{de-1-2-1-s1}{§ 1} (\Go{de-f-I-164}{p. 164}) mit \(k\) bezeichnete Zahl, für die Substitution \(\overline{V}^2\) berechnet:
\[k=\frac{\left(a'+d'-\sqrt{(a'+d')^2-4(a'd'-b'c')}\right)^2}{4(a'd'-b'c')},\]
so dass für die hier eintretenden Werte von \(a'\), \(b'\), \(c'\), \(d'\) der Zahlwert von \(k\) entweder reell und positiv oder complex vom absoluten Betrage 1 ist, womit unsere gerade geschehene Behauptung dargethan ist. Wenn wir also \(\overline{V}\) als hyperbolische Substitution zweiter Art bezeichnen, falls \(\overline{V}^2\) eine ebensolche Substitution erster Art ist, und so fort, so haben wir \emph{als Unterarten der Operationen zweiter Art nur noch die hyperbolische, parabolische und elliptische} zu nennen. Die Substitution \(\overline{V}\) gehört in die erste, zweite oder dritte dieser Unterarten, je nachdem die erste, zweite oder dritte der Bedingungen
\[(a\overline{a}+d\overline{d}+b\overline{c}+\overline{b}c)^2\gtreqqless 4(ad-bc)(\overline{a}\overline{d}-\overline{b}\overline{c})\tag{7}\]
zutrifft.

Indem wir jetzt nach den Fixpunkten einer Substitution \(\overline{V}\) fragen, beachten wir, dass jeder derselben auch für die Substitution erster Art \(\overline{V}^2\) Fixpunkt sein müsste. Sonach kann \(\overline{V}\) höchstens zwei Fixpunkte besitzen, die noch dazu für eine parabolische Substitution \(\overline{V}\) in einen coincidieren müssten. Um dies genauer zu untersuchen, bezeichnen wir die Fixpunkte von \(\overline{V}^2\) mit \(z_1\) und \(z_2\). Unter Anwendung von \(\overline{V}\) werden diese beiden Punkte entweder permutiert oder jeder für sich bleibt an seiner Stelle; in der That wolle man beachten, dass mit \(z_1\) auch \(z_1'=\overline{V}(z_1)\) infolge von
\[\overline{V}^2(z_1')=\overline{V}(\overline{V}^2(z_1))=\overline{V}(z_1)=z_1'\]
Fixpunkt der Substitution erster Art \(\overline{V}^2\) ist. \emph{Eine parabolische Substitution \(\overline{V}\) hat sonach stets einen Fixpunkt,} während weiterhin die Sachlage die ist, \emph{dass unter Anwendung von \(\overline{V}\) die beiden Fixpunkte \(z_1\), \(z_2\) von \(\overline{V}^2\) einzeln an ihrer Stelle bleiben, falls \(\overline{V}\) hyperbolisch ist, dass dagegen \(z_1\), \(z_2\) durch \(\overline{V}\) permutiert werden, falls diese Substitution elliptisch ist.} Beim Beweise dieser Behauptung ist es statthaft, die beiden Fixpunkte \(z_1\), \(z_2\) von \(\overline{V}^2\) in einer beliebig gewählten speciellen Lage anzunehmen. Benutzen \NFolio{I}{200}wir also, wie schon öfter, \(z_1=0\), \(z_2=\infty\). Eine Substitution \(\overline{V}\), welche diese beiden Punkte einzeln an ihrer Stelle lässt, hat notwendig die Form \(z'=a\overline{z}\); andrerseits hat eine Substitution \(\overline{V}\), die jene Punkte permutiert, die Form \(z'=\frac{b}{\overline{z}}\). Da ist nun wirklich die erste unter diesen beiden Operationen hyperbolisch, die zweite elliptisch, wie man durch Berechnung der bezüglichen Substitutionen \(\overline{V}^2\) sofort bestätigt.

\SecHead{\SecMark{1-2-1-s16}{§ 16. Erweiterung einer cyclischen Gruppe nicht-loxodromischer Operationen erster Art durch zugehörige Spiegelungen}}{§ 16.}{Erweiterung einer cyclischen Gruppe nicht-loxodromischer Operationen erster Art durch zugehörige Spiegelungen.}
Sei \(V\) zunächst irgend eine hyperbolische oder elliptische Substitution, \(\overline{V}\) aber eine Spiegelung. Aus ihnen bilden wir uns die Substitution erster Art:
\[V'=\overline{V}^{-1}V\overline{V}\tag{1}\]
und sagen, sie entstehe aus \(V\) durch \emph{Transformation}\Fn{Cf. „Ikos.“ p. 6, 7.} vermöge der Spiegelung \(\overline{V}\). Sind \(z_1\), \(z_2\) die Fixpunkte von \(V\), so sind \(\overline{V}(z_1)\) und \(\overline{V}(z_2)\) diejenigen von \(V'\), wie man sofort zeigt. Verlangen wir also, dass \(V\) und \(V'\) die nämlichen Fixpunkte besitzen, so muss Operation \(\overline{V}\) die Punkte \(z_1\), \(z_2\) entweder einzeln in sich transformieren oder permutieren. Beschränken wir uns hier der Einfachheit wegen auf Spiegelungen \(\overline{V}\) mit \emph{reellem} Symmetriekreis, so ziehen wir nun zweckmässig \Go{de-fig-1-040}{Fig. 40} (\Go{de-f-I-171}{p. 171}) mit ihren beiden Kreissystemen heran, durch welche wir seinerzeit die Substitution \(V\) geometrisch deuteten. Wir gewinnen so ohne weiteres den Satz: \emph{Sollen \(V'\) und \(V\) die nämlichen Fixpunkte besitzen, so ist dazu nur die eine Bedingung erforderlich, dass der Symmetriekreis von \(\overline{V}\) Bahncurve oder Niveaulinie der Substitution \(V\) ist.}

Wollen wir des näheren untersuchen, zu welcher Substitution \(V'\) wir dergestalt geführt werden, so dürfen wir uns für die explicite Rechnung ersichtlich wieder der Fixpunkte \(z_1=0\), \(z_2=\infty\) bedienen und können überdies unter den Bahncurven, sowie unter den Niveaulinien speciell gewählte als Symmetriekreise der in Anwendung zu bringenden Spiegelungen zu Grunde legen. Schreiben wir also erstlich \(V(z)=\varkappa z\), unter \(V\) eine hyperbolische Substitution verstehend, und bringen die Spiegelung an einer zugehörigen Bahncurve \(\overline{V}(z)=\overline{z}\) zur Anwendung. Da zeigt sich sofort, dass \(\overline{V}^{-1}V\overline{V}=V\) ist. Bringen wir indes die Spiegelung an einer bezüglichen Niveaulinie \(\overline{V}(z)=\frac{1}{\overline{z}}\) zur Verwendung, so zeigt sich ebenso leicht die Richtigkeit der Gleichung
\[\overline{V}^{-1}V\overline{V}=V^{-1}.\] \NFolio{I}{201}Indem wir dieselbe Betrachtung sofort auch für eine elliptische Substitution \(V\) durchführen, ergiebt sich das Resultat: \emph{Durch Spiegelung \(\overline{V}_B\) an einer Bahncurve wird eine elliptische oder hyperbolische Substitution \(V\) stets in sich transformiert:}
\[\overline{V}_B^{-1}V\overline{V}_B=V;\tag{2}\]
\emph{durch Spiegelung \(\overline{V}_N\) an einer Niveaulinie wird hingegen \(V\) in ihre inverse Substitution}
\[\overline{V}_N^{-1}V\overline{V}_N=V^{-1}\tag{3}\]
\emph{transformiert.}

\emph{In völlig gleicher Form gilt dieser Satz auch für die parabolischen Substitutionen.} Setzen wir nämlich \(V(z)=z+b\), unter \(b\) eine reelle Zahl verstanden, so ist \(\overline{V}_B(z)=\overline{z}\) Spiegelung an einer Bahncurve, \(\overline{V}_N(z)=-\overline{z}\) aber eine solche an einer Niveaulinie. Da bestätigt man nun sofort, dass auch unter der jetzigen Bedeutung von \(V\), \(\overline{V}_B\), \(\overline{V}_N\) die Gleichungen (2) und (3) gelten.

Die Formeln (2), (3) geben nun den Ansatzpunkt zu einer weiteren sehr wichtigen Folgerung. Wenn wir neben der nicht-loxodromischen Substitution \(V\) auch noch die Spiegelung \(\overline{V}\) an einer ihrer Bahncurven oder Niveaulinien als Erzeugende einer Gruppe ansetzen, so wird diese Gruppe sicher die Substitutionen
\[V^n,\quad V^n\overline{V},\quad (n=0, \pm 1, \pm 2, \cdots)\tag{4}\]
besitzen. Da ist es nun die Folge der Gleichung (2) bez. (3), dass hiermit auch \emph{alle} Operationen der gemeinten Gruppe angegeben sind; denn auf Grund dieser Gleichungen lässt sich jede aus \(V\) und \(\overline{V}\) erzeugbare Operation entweder auf die Form \(V^n\) oder \(V^n\overline{V}\) bringen, je nachdem dabei die Spiegelung \(\overline{V}\) eine gerade oder ungerade Anzahl von Malen Anwendung fand. Die gewonnene Gruppe enthält die cyclische Gruppe der Substitutionen \(V^n\) als Untergruppe; dabei nehmen wir nur eine schon in den Vorlesungen über das Ikosaeder\Fn{Cf. „Ikos.“ p. 23, 24.} gebrauchte Ausdrucksweise wieder auf, wenn wir sagen, \emph{jene Gruppe entstehe aus dieser ihrer cyclischen Untergruppe durch Erweiterung vermöge einer zugehörigen Spiegelung \(\overline{V}\).} Zwecks einer kurzen Benennung werden wir auch wohl von einer \emph{erweiterten cyclischen Gruppe} sprechen, ohne damit behaupten zu wollen, dass diese selbst eine cyclische Gruppe sei.

Die Eigenart einer solchen erweiterten Gruppe ist nun sehr verschieden, je nachdem die zur Erweiterung verwendete Spiegelung an \NFolio{I}{202}einer Bahncurve oder einer Niveaulinie der Substitution \(V\) geschah. Betrachten wir zuvörderst den ersten Fall, bei dem also Gleichung (2) zur Verwendung kommt, so enthält die erweiterte Gruppe ausser der schon namhaft gemachten cyclischen Untergruppe der Substitutionen \(V^n\) vor allem auch noch diejenige umfassendste cyclische Untergruppe, welche aus der Operation zweiter Art \(V\overline{V}\) sich erzeugen lässt. Diese Operation \(V\overline{V}\) ergiebt mit sich selbst combiniert \(V^2\):
\[(V\overline{V})^2=V^2,\tag{5}\]
wie aus (2) sofort entspringt, \emph{und es stimmt sonach \(V\overline{V}\) in Ansehung der Unterart mit \(V^2\) und also auch mit \(V\) überein.} Auf Grund von (5) sind dann die Operationen der aus \(V\overline{V}\) entspringenden cyclischen Gruppe insgesamt durch
\[V^{2m},\quad V^{2m+1}\overline{V},\quad (m=0, \pm 1, \pm 2\cdots)\]
dargestellt.

Diese Bemerkungen gewinnen noch an Bedeutung, wenn wir beweisen, \emph{dass wir auf diesem Wege überhaupt zu allen cyclischen Gruppen gelangen können, die sich aus Operationen zweiter Art mit einer Periode \(>2\) herstellen lassen. In der That lässt sich jede solche Operation durch Combination einer nicht-loxodromischen Substitution \(V\) mit der Spiegelung \(\overline{V}\) an einer zu \(V\) gehörigen Bahncurve in der Gestalt \(V\overline{V}\) darstellen.} Wir werden diesen Satz leicht durch explicite Rechnung verificieren, bei der wir die Fixpunkte der in Betracht kommenden Substitutionen bei \(z=0\) und \(z=\infty\) bez. bei \(z=\infty\) allein annehmen, letzteres im Falle wir mit parabolischen Substitutionen zu thun haben. Für unsere drei Unterarten von Substitutionen kommen nämlich bei dieser speciellen Lage der Fixpunkte die Formen:
\[z'=\varkappa e^{\vartheta i}\cdot\overline{z},\quad z'=\frac{\varkappa e^{\vartheta i}}{\overline{z}},\quad z'=e^{\vartheta i}\overline{z}+(\varkappa_1+i\varkappa_2)e^{\frac{\vartheta i}{2}},\]
die wir sogleich in zweckmässiger Gestalt herrichteten. Die einzelne dieser Substitutionen kann nun als Combination \(V\overline{V}\) dargestellt werden, wenn bez. \(V\) und \(\overline{V}\) die Bedeutungen haben:
\[\begin{aligned} V(z)&=\varkappa z, & \overline{V}(z)&=e^{\vartheta i}\overline{z}, \\ V(z)&=e^{\vartheta i}z, & \overline{V}(z)&=\frac{\varkappa}{\overline{z}}, \\ V(z)&=z+\varkappa_1e^{\frac{\vartheta i}{2}}, & \overline{V}(z)&=e^{\vartheta i}\overline{z}+\varkappa_2ie^{\frac{\vartheta i}{2}}. \end{aligned}\]
Hier ist aber in der That in allen drei Fällen \(\overline{V}\) Spiegelung an einer Bahncurve von \(V\). Übrigens zeigt sich auch auf's leichteste, \emph{dass die} \NFolio{I}{203}\emph{einzelne Operation zweiter Art auch nur auf eine Weise in der gemeinten Gestalt \(V\overline{V}\) darstellbar ist.}

Ist auf der anderen Seite \(\overline{V}\) Spiegelung an einer Niveaulinie von \(V\), so hat die erweiterte Gruppe eine wesentlich andere Structur. Da man aus (3) leicht \(\overline{V}V^n\overline{V}=V^{-n}\) für jeden ganzzahligen Exponenten \(n\) ableitet, \emph{so ist jede der jetzt in Rede stehenden erweiterten Gruppe angehörende Substitution zweiter Art \(V^n\overline{V}\) eine Spiegelung, deren Symmetriekreis ersichtlich Niveaulinie von \(V\) ist.} Die erweiterte Gruppe hat somit abstract genommen den Typus einer \emph{Diedergruppe.} Bemerken wir letzten Endes noch, dass sich unsere Gruppe durch gewisse Paare ihr angehöriger Spiegelungen erzeugen lässt; das leisten z. B. die beiden Spiegelungen \(\overline{V}\) und \(\overline{V}'=V\overline{V}\).

\SecHead{\SecMark{1-2-1-s17}{§ 17. Fundamentalbereiche für die zuletzt betrachteten erweiterten Gruppen}}{§ 17.}{Fundamentalbereiche für die zuletzt betrachteten erweiterten Gruppen.}
In Übertragung unserer oben eingeführten Begriffe nennen wir zwei Punkte der \(z\)-Ebene bezüglich einer erweiterten Gruppe besprochener Art einander äquivalent, wenn der eine in den anderen durch eine Operation erster Art \(V^n\) oder eine solche der zweiten Art \(V^n\overline{V}\) der Gruppe übergeht. Ein Fundamentalbereich der erweiterten Gruppe wird ein solcher Bereich sein, der für jeden beliebigen Punkt der Ebene einen und nur einen als äquivalent bezüglich der erweiterten Gruppe aufweist. Die ausführliche Entwicklung der Fundamentalbereiche führen wir hier nur bei der zweiten eben zuletzt besprochenen Classe erweiterter Gruppen durch, bei denen \(\overline{V}\) Spiegelung an einer Niveaulinie von \(V\) war; diese Gruppen allein sind für spätere Verwendung von Wichtigkeit\Fn{Übrigens lassen sich die erweiterten Gruppen der ersten Classe leicht erledigen. Man ziehe, wie es auch im Texte geschieht, die früher angegebenen Gestalten des Fundamentalbereichs für die im Einzelfall in Betracht kommende cyclische Gruppe der Substitutionen \(V^n\) heran. Durch die als Symmetriekreis von \(\overline{V}\) fungierende Bahncurve von \(V\) wird dieser Bereich in zwei bezüglich dieser Bahncurve symmetrische Teile zerlegt, von denen man einen zum Fundamentalbereich der erweiterten Gruppe auswählen kann. Die Gestalt desselben und die Zugehörigkeit der Randpunkte zu diesem wird man mit Hilfe der früheren \Go{de-fig-1-044}{Figuren 44} (\Go{de-f-I-187}{p. 187}) etc. leicht feststellen. Durch einmalige Anwendung der Substitution \(V\) entspringt aus dem so gewonnenen Bereich ein neuer, demselben benachbarter. Mit ihm vereint giebt er leicht ersichtlich einen Fundamentalbereich für diejenige cyclische Gruppe, welche sich aus der Operation \(V\overline{V}\) erzeugen lässt, eine Operation, die sich, wie wir nochmals erinnern, als die allgemeinste der zweiten Art ansehen lässt. Wir überlassen jedoch weitere diesbezügliche Ausführungen dem Leser. Dass übrigens der Fundamentalbereich für die aus einer einzelnen Spiegelung mit reellem Symmetriekreis zu erzeugende cyclische Gruppe zweiter Ordnung entweder aus dem Inneren des bezüglichen Symmetriekreises oder aus dem ausserhalb desselben verlaufenden Teile der Ebene besteht, dürfte sofort evident sein.}. Auch hier mag die eingehendere Behandlung des hyperbolischen Falles genügen.

\NFolio{I}{204}Setzen wir, die oft gebrauchte specielle Lage der Fixpunkte wieder benutzend, \(V(z)=\varkappa z\) und also \(\overline{V}(z)=\frac{\varkappa'}{\overline{z}}\) mit positiven reellen Zahlen \(\varkappa\), \(\varkappa'\), deren erste noch dazu von 1 verschieden sein muss, so gehören der erweiterten Gruppe insbesondere die Operationen zweiter Art \(z'=\frac{\varkappa^n\varkappa'}{\overline{z}}\) an, deren Symmetriekreise durch
\[x^2+y^2=\varkappa^n\varkappa',\quad (n=-\infty\cdots+\infty)\tag{1}\]
gegeben sind. Wir bezeichnen den einzelnen unter ihnen im Anschluss an die ihm zugehörige Zahl \(n\) durch \(K_n\). Es ist aufs leichteste bestätigt, dass durch einmalige Anwendung der Substitution \(V\) der Kreis \(K_n\) in \(K_{n+2}\) übergeführt wird. Constatieren wir also, dass irgend zwei Kreise \(K_n\) und \(K_{n+2}\) einen Fundamentalbereich für die ursprüngliche cyclische Gruppe der Substitutionen \(V^n\) eingrenzen. Wir wollen diesen Bereich kurz \(B\) nennen.

Der Bereich \(B\) wird alsdann durch den Kreis \(K_{n+1}\) in zwei ringförmige Bereiche zerlegt, \emph{die einander bezüglich dieses Kreises symmetrisch sind;} denn in der That sind die beiden auf \(K_n\) bez. \(K_{n+2}\) liegenden Punkte \(\sqrt{\varkappa^n\varkappa'}\), \(\sqrt{\varkappa^{n+2}\cdot\varkappa'}\) einander bezüglich \(K_{n+1}\) symmetrisch. Einen dieser beiden den Bereich \(B\) zusammensetzenden Ringe nennen wir \(\overline{B}\) \emph{und besitzen dann in ihm einen Fundamentalbereich für unsere erweiterte Gruppe.}

In der That hat jeder Punkt \(z\) der Ebene einen äquivalenten \(z_0\) im Bereiche \(B\). Liegt \(z_0\) aber nicht schon selbst im Bereiche \(\overline{B}\), so gilt dies sicher von dem mit ihm äquivalenten Punkte \(z_0'=V^{n+1}\overline{V}(z_0)\). Andrerseits kann \(\overline{B}\) keine zwei bezüglich der erweiterten Gruppe äquivalente Punkte aufweisen. Jedenfalls könnte nämlich der eine von zwei solchen nicht durch eine der Gruppe angehörende Operation erster Art in den anderen übergehen, da \(\overline{B}\) gänzlich innerhalb des Fundamalbereichs\Sic{k038} \(B\) der ursprünglichen Gruppe gelegen ist. Durch eine Operation zweiter Art der Gruppe können aber solche zwei Punkte auch nicht in einander übergehen, weil sonst der Symmetriekreis dieser Operation zwischen beiden Punkten hindurchziehen müsste, was doch bei der Lage der Kreise (1) ausgeschlossen ist. Sonach haben \NFolio{I}{205}wir in \(\overline{B}\) wirklich einen Fundamentalbereich für die erweiterte Gruppe. Wir setzen noch ergänzend hinzu, \emph{dass hier die Randpunkte ausnahmslos als dem Bereiche zugehörig zu betrachten sind.}

Wir nennen jetzt \(\overline{B}\) nach der identischen Substitution 1 und benennen entsprechend, gerade wie das oben in \Go{de-1-2-1-s11}{§ 11} auch geschah, den aus \(\overline{B}\) durch die einzelne Operation der erweiterten Gruppe entspringenden Bereich nach dieser Operation. Der Gesamtheit der Substitutionen der erweiterten Gruppe entsprechen solchergestalt unendlich viele ringförmige Bereiche, \emph{welche sich allenthalben glatt an einander legen und in ihrer Gesamtheit die \(z\)-Ebene vollständig und einfach bedecken.} In der That folgern wir ja aus der Begriffsbestimmung des Fundamentalbereichs, dass ein beliebig herausgegriffener Punkt \(z\) in einem, aber auch nur in einem dieser den Substitutionen der Gruppe zugeordneten ringförmigen Bereiche gelegen ist\Fn{Wofern er nicht gerade auf dem Grenzkreise zweier benachbarten Bereiche gelegen ist.}.

Unsere unendlich vielen ringförmigen Bereiche sind nun, wie eine mühelose Rechnung zeigt, gerade diejenigen, in welche die \(z\)-Ebene durch die Kreise (1) zerlegt wird. Daher treten für die Gestaltung der Ringe und für ihre Häufung gegen die Fixpunkte hin die bereits von früher her bekannten Verhältnisse ein. Wir haben in \Go{de-fig-1-052}{Fig. 52} versucht, dieselben durch eine Zeichnung zu erläutern. In dieser sind beide Fixpunkte als im Endlichen gelegen angenommen und überdies die Constanten \(\varkappa\), \(\varkappa'\) so gewählt, dass unter den Kreisen (1) auch \NFolio{I}{206}die \emph{gerade} Niveaulinie vorkommt. Je zwei benachbarte Ringe sind dann durch eine der Gruppe angehörende Operation zweiter Art indirect kreisverwandt auf einander bezogen. Wir haben daher unsere frühere Massnahme der wechselnden Schraffierung wieder zur Ausübung gebracht.

\Figure{1-052}{Fig.~52.}
Wir müssen hier endlich noch von der Willkür in der Gestalt des Fundamentalbereichs \(\overline{B}\) handeln. Abgesehen davon, dass wir für denselben einen beliebigen unter den Ringen in \Go{de-fig-1-052}{Fig. 52} auswählen können, \emph{ist derselbe offenbar gestaltlich völlig bestimmt}\Fn{Vorausgesetzt ist übrigens, dass der Fundamentalbereich \(\overline{B}\) zusammenhängend sein, d. h. nicht in getrennt liegende Stücke zerfallen soll.}, indem er von zwei auf einander folgenden Kreisen (1) begrenzt erscheint, welche letztere mit der erweiterten Gruppe fest gegeben sind. Wir haben hier also einen sehr bemerkenswerten Unterschied gegenüber den Fundamentalbereichen für die cyclischen Gruppen aus Operationen erster Art allein; in der That konnten ja diese Bereiche noch in der mannigfaltigsten Weise gestaltet werden\Fn{Die Bestimmtheit der Gestalt von \(\overline{B}\) hat übrigens ihren Grund in dem Umstande, dass sich die erweiterte Gruppe aus Spiegelungen erzeugen lässt; in der That haben wir als solche erzeugende Spiegelungen am Schlusse des vorigen Paragraphen die beiden \(\overline{V}\) und \(V\overline{V}\) erkannt. Es ist im Texte nicht Raum, auf diese Verhältnisse noch näher einzugehen.}. Wollen wir von der erweiterten Gruppe aus zur ursprünglichen cyclischen Gruppe der Substitutionen \(V^n\) als zu einer Untergruppe jener zurückkehren, so ist ja bereits durch unsere obige Entwicklung der einzuschlagende Weg vorgezeichnet. \emph{Wir werden offenbar zwei neben einander liegende Ringe der Fig. \(52\) zu einem grösseren Ringe zu vereinen haben, welcher uns den gesuchten Fundamentalbereich auf diesem Wege giebt.} Wir erwähnen diesen an gegenwärtiger Stelle selbstverständlichen Satz nur deshalb, weil wir ihn späterhin zu verallgemeinern haben werden.

\Figure{1-053}{Fig.~53.}
Für den elliptischen und parabolischen Fall nehmen die Überlegungen \NFolio{I}{207}einen völlig analogen Weg, wobei dann auch die entspringenden Resultate den eben erhaltenen durchaus entsprechen. Es schien deshalb nicht erforderlich, hier noch einmal in die Einzelheiten der Erörterung einzuführen. Mag es genügen, dass wir die eintretenden Verhältnisse noch durch zwei Figuren (\Go{de-fig-1-053}{Fig. 53}, 54) illustrieren, die ohne weiteres verständlich sein werden. Der elliptische Fall setzt dabei, wie auch oben, das Verhältnis der bezüglichen Zahl \(\vartheta\) zu \(2\pi\) als ein numerisch rationales voraus.

\Figure{1-054}{Fig.~54.}
\ShortRule
Nach der somit abgeschlossenen allgemeinen Betrachtung der Operationen zweiter Art könnten wir jetzt insbesondere zu den Modulsubstitutionen zurückgehen und neben den oben untersuchten nun auch Modulsubstitutionen zweiter Art in Betracht ziehen. Das sind jedoch Erörterungen, die wir besser für das folgende Kapitel vorbehalten.

\clearpage
\UnitStart{1-2-2}{3}{II, 2. Von der Modulgruppe und der ihr entsprechenden Teilung der ω-Halbebene}{4}
\NFolio{I}{208}\ChapNo{Zweites Kapitel.}\ChapTitle{Von der Modulgruppe und der ihr entsprechenden Teilung der \(\omega\)-Halbebene.}
Im zehnten Paragraphen des vorigen Kapitels haben wir die Begriffe der Äquivalenz und des Fundamentalbereichs allgemein für Gruppen linearer Substitutionen festgelegt. Dieselben wurden dann insbesondere verfolgt für die cyclischen Gruppen, sowie für gewisse aus ihnen durch Erweiterung vermöge einer zugehörigen Spiegelung entspringende Gruppen. Im nun beginnenden neuen Kapitel wollen wir jene beiden oft genannten Begriffe auf die Modulgruppe anwenden. Wir werden dabei Gelegenheit haben, in ausführlichster Weise auf die Modulteilung der \(\omega\)-Halbebene zurückzugehen, die uns nun schon bei verschiedenen Gelegenheiten entgegen trat. Das gegenwärtige Kapitel soll dazu dienen, die Anschauung jener eigentümlichen Dreiecksfigur, sowie ihrer Beziehung zur Modulgruppe in solcher Weise zu beleben, wie es die spätere Verwendung derselben zur Behandlung unseres gruppentheoretischen Grundproblems als wünschenswert erscheinen lässt.

\SecHead{\SecMark{1-2-2-s1}{§ 1. Vorläufige Angaben über den Fundamentalbereich der Modulgruppe}}{§ 1.}{Vorläufige Angaben über den Fundamentalbereich der Modulgruppe.}
Wir nannten schon oben zwei Punkte \(\omega'\), \(\omega\) der complexen \(\omega\)-Ebene einander \emph{bezüglich der Modulgruppe äquivalent, wenn der eine aus dem anderen durch irgend eine Modulsubstitution:}
\[\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}\]
\emph{hervorgeht.} Punktepaare dieser Art werden im folgenden immer wieder zu betrachten sein; wollen wir daher bei Angabe ihrer Äquivalenz den Zusatz „bezüglich der Modulgruppe“ sparen, so oft er als selbstverständlich gelten kann.

Unter den cyclischen Gruppen giebt es, wie wir bei Gelegenheit sahen, solche, für welche Fundamentalbereiche nicht existieren. Es sind diejenigen cyclischen Gruppen, welche aus sogenannten aperiodischen elliptischen Substitutionen erzeugt wurden. Um so mehr müssen wir bei einer nichtcyclischen \NFolio{I}{209}Gruppe linearer Substitutionen, welche uns durch ihre Substitutionen gegeben ist, die Frage nach der Existenz eines zugehörigen Fundamentalbereichs zunächst als eine offene betrachten. Aber gerade wie bei der Mehrzahl der cyclischen Gruppen wollen wir auch hier bei der Modulgruppe diese Frage dadurch zur Erledigung bringen, dass wir einen zugehörigen Fundamentalbereich thatsächlich angeben.

Bei diesem Unternehmen machen wir von dem selbstverständlichen Grundsatz Gebrauch, dass Punkte, die bezüglich einer cyclischen Untergruppe der Modulgruppe äquivalent sind, eben deswegen auch bezüglich der Modulgruppe selbst äquivalent sind. Wir schliessen sofort: \emph{Ein Fundamentalbereich der Modulgruppe lässt sich jedesmal völlig innerhalb des Fundamentalbereichs irgend einer der Modulgruppe angehörigen cyclischen Untergruppe anordnen.}

Wählen wir hierbei zuerst die aus der Operation \(S(\omega) = \omega + 1\) zu erzeugende cyclische Untergruppe parabolischer Substitutionen. Deren Fundamentalbereich war\Fn{Cf. \Go{de-1-2-1-s14}{§ 14} des vorigen Kapitels (\Go{de-f-I-194}{p. 194}).} als ein Ebenenband fixiert, das von zwei zur imaginären Axe in der Entfernung \(\pm\frac{1}{2}\) von derselben parallelen Geraden begrenzt wurde. Die Punkte der linken Grenzlinie dieses Bereiches sollten demselben zugerechnet werden.

Als eine zweite cyclische Untergruppe nehmen wir die aus \(T(\omega) = -\frac{1}{\omega}\) entspringende, deren Fundamentalbereich der ausserhalb des Einheitskreises belegene Teil der \(\omega\)-Ebene war\Fn{Man sehe die \Go{de-fig-1-048}{Fig. 48} (\Go{de-f-I-193}{p. 193}).}. Dabei sollten diejenigen Grenzpunkte demselben zugerechnet werden, welche den zwischen \(+i\) und \(-i\) über \(-1\) verlaufenden Halbkreis bilden.

Den Fundamentalbereich der Modulgruppe könnten wir demnach einerseits so geformt annehmen, dass er gänzlich zwischen den beiden zur imaginären Axe in den Entfernungen \(\pm\frac{1}{2}\) parallelen Geraden gelegen ist, andrerseits aber auch so, dass er sich ganz ausserhalb des Einheitskreises der \(\omega\)-Ebene befindet. Die Frage, die wir hier weiter aufwerfen, ist aber die: Können wir den gesuchten Bereich nicht so gestalten, dass er die beiden angegebenen Lageneigentümlichkeiten zu gleicher Zeit besitzt? Bringen wir die beiderlei beschriebenen zu \(S\) und \(T\) gehörenden Fundamentalbereiche zur Überlagerung, was in \Go{de-fig-1-055}{Fig. 55} (\Go{de-f-I-210}{p. 210}) geschieht, so bedecken sie gemeinsam einen Bereich der \(\omega\)-Ebene, der aus zwei getrennten zur reellen Axe symmetrischen Stücken besteht, wie sie in der Figur durch Schraffierung hervorgehoben wurden. Wird sich also innerhalb des so eingegrenzten, aus \NFolio{I}{210}zwei getrennt liegenden Stücken bestehenden Bereiches ein Fundamentalbereich der Modulgruppe eingrenzen lassen?

\emph{Thatsächlich aber haben wir in dem in Fig. \(55\) schraffierten Bereiche selbst bereits einen Fundamentalbereich der Modulgruppe gefunden}, wie wir in dem folgenden Paragraphen zum Nachweis bringen. Bemerken wir nur vorab erst, dass uns die Gestalt des gewonnenen Bereiches keineswegs fremd ist. Der in der positiven Halbebene belegene Teil desselben wird durch die imaginäre Axe in zwei symmetrische Hälften zerlegt, deren linke gerade das Ausgangsdreieck der \Go{de-fig-1-036}{Fig. 36} (\Go{de-f-I-113}{p. 113}) darstellt. Der obere Teil des in \Go{de-fig-1-055}{Fig. 55} gezeichneten Bereiches stellt also den Complex eines schraffierten und eines ihm benachbarten freien Dreiecks der Modulteilung dar und bildet gerade selbst wieder ein Kreisbogendreieck, jedoch mit den Winkeln
\[\frac{\pi}{3}, \frac{\pi}{3}, 0.\]
Der untere Teil des Bereiches \Go{de-fig-1-055}{Fig. 55} ist einfach das Spiegelbild des oberen an der reellen \(\omega\)-Axe.

\Figure{1-055}{Fig.~55.}
Wollten wir schon jetzt in ausführlicher Weise die Modulteilung zum erneuten Gebrauch heranziehen, so würden wir in der That mit Hilfe einer kurzen Schlusskette in \Go{de-fig-1-055}{Fig. 55} einen Fundamentalbereich der Modulgruppe erkennen. Es würde ein solches Verfahren sogar besonders gut unserer allgemeinen Absicht entsprechen, die geometrische Anschauung und die gruppentheoretische Begriffsbildung in fortwährender lebendiger Beziehung zu halten. Inzwischen wollen wir den Beweis unseres Satzes vorerst auf directem, zahlentheoretischen Wege führen, weil wir uns einerseits derart besser an das voraufgehende Kapitel anschliessen und andererseits so weitere später doch nicht zu umgehende Sätze gewinnen werden. Unsere Überlegung zerfällt in zwei Teile, einen negativen, in welchem wir zeigen, dass der Bereich \Go{de-fig-1-055}{Fig. 55} keine zwei äquivalente Punkte enthält, und einen positiven, wo zu beweisen ist, dass wirklich jeder Punkt der \(\omega\)-Ebene einen äquivalenten im Bereiche besitzt\Fn{Für den hier zunächst einzuschlagenden Gedankengang kann man als Originalarbeiten erstlich den oft genannten \Name{Dedekind}'schen Brief an Borchardt in Crelle's Journal Bd. 83 vergleichen, dann aber auch namentlich \Name{Hurwitz}' Abhandlung \emph{„Grundlagen einer independenten Theorie der elliptischen Modulfunctionen u. s. w.“} Math. Annalen Bd. 18 (1881), p. 528.}.

\NFolio{I}{211}\SecHead{\SecMark{1-2-2-s2}{§ 2. Nähere Betrachtung des Fundamentalbereichs. Negativer Teil des erforderlichen Nachweises}}{§ 2.}{Nähere Betrachtung des Fundamentalbereichs. Negativer Teil des erforderlichen Nachweises.}
Wir zeigen zunächst, dass in dem oft genannten Bereich \Go{de-fig-1-055}{Fig. 55} keine zwei bezüglich der Modulgruppe äquivalente Punkte existieren können, was durch Rückgang auf die in den \Go{de-1-2-1-s13}{§§ 13} und 14 des vorigen Kapitels entwickelten Sätze ohne Mühe geschieht. Wären etwa entgegen unserer Behauptung \(\omega'\) und \(\omega\) zwei im Bereiche gelegene äquivalente Punkte, so kann bei der Art, wie wir den Bereich gewonnen haben, diese Äquivalenz sicher weder durch eine Operation
\[S^\beta(\omega) = \omega + \beta,\]
noch auch durch \(T(\omega) = -\frac{1}{\omega}\) vermittelt sein. Zwar geht die linke gerade Grenze des Bereiches durch Anwendung der Substitution \(S\) in die rechte über, aber von beiden sollte ja auch nur die eine dem Bereiche zugehören. Desgleichen sind auf den beiden kreisbogenförmigen Grenzstücken des Bereiches die Punkte immer zu Paaren äquivalent, indem sie durch die Operation \(T\) in einander übergeführt werden. Aber von diesen beiden Grenzstücken sollten ja auch immer nur die stärker gezeichneten Hälften dem Bereiche zugehörige Punkte liefern.

Notwendig müsste also die Äquivalenz der beiden supponierten Punkte \(\omega'\), \(\omega\) unseres Bereiches durch eine Substitution \(\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}\) vermittelt werden, die ein \(\gamma \gtrless 0\) hat und von \(T\) verschieden ist. Dann aber nehmen wir den früher (\Go{de-f-I-196}{p. 196}) erhaltenen Satz zu Hilfe: Unter den beiden hinsichtlich einer solchen Substitution äquivalenten Punkten \(\omega'\), \(\omega\) liegt wenigstens der eine vom reellen Punkte \(\frac{\alpha}{\gamma}\) oder vom anderen \(\frac{-\delta}{\gamma}\) in einer Entfernung \(\leqq \frac{1}{\gamma}\), \(\gamma\) dabei als positiv gedacht. Nun ziehe man die Lage unseres Bereiches in der \(\omega\)-Ebene heran. Liegen wirklich \(\omega'\) und \(\omega\) beide in demselben, so hätten wir dem genannten Satze zufolge, wie man sieht, notwendig \(\gamma = 1\), während zugleich eine der Zahlen \(\alpha\) oder \(\delta\) verschwinden müsste. Wir sehen uns dergestalt auf die Substitutionen beschränkt:
\[\omega' = \frac{\alpha\omega - 1}{\omega}, \quad \omega' = \frac{-1}{\omega + \delta}.\]
Aber die Substitutionen der ersten Form sind die inversen zu den in \NFolio{I}{212}der zweiten Form enthaltenen. Da nun inverse Substitutionen der nämlichen cyclischen Untergruppe angehören, so können wir die weitere Betrachtung auf \(\omega' = \frac{\alpha\omega - 1}{\omega}\) beschränken. Den Fundamentalraum dieser Substitution bez. der aus ihr entspringenden cyclischen Gruppe hatten wir früher durch zwei Kreise mit dem Radius 1 um \(\omega = 0\) und \(\omega = \alpha\) eingegrenzt; jedesmal sollten dabei die Punkte des um \(\omega = 0\) gelegten Kreises dem so gestalteten Fundamentalbereiche zugehören. Man braucht sich diese geometrischen Verhältnisse nur klar vorzustellen, um zu erkennen, dass der Bereich \Go{de-fig-1-055}{Fig. 55} bei beliebigem Werte von \(\alpha\) gänzlich innerhalb des für die Substitution \(\omega' = \frac{\alpha\omega - 1}{\omega}\) angegebenen Fundamentalbereiches gelegen ist. Damit ist aber die Unmöglichkeit unserer Annahme, dass die äquivalenten Punkte \(\omega'\), \(\omega\) beide im oft genannten Bereiche liegen, zur Evidenz gebracht.

Den geometrischen Inhalt unserer bisherigen Überlegung können wir in Kürze noch folgendermassen zusammenfassen. Wir denken uns für alle in der Modulgruppe enthaltenen cyclischen Untergruppen die Fundamentalbereiche zu gleicher Zeit in der \(\omega\)-Ebene entworfen, und zwar gerade in den Gestalten, die wir im vorigen Kapitel für dieselben auswählten. Da zeigt sich, dass ein Bereich (nämlich der in \Go{de-fig-1-055}{Fig. 55} schraffierte) ausnahmslos \emph{allen} jenen einzelnen Fundamentalbereichen gemeinsam ist. Dass dieser dann keine \emph{zwei} bezüglich der Modulgruppe äquivalente Punkte besitzt, ist sogleich deutlich. Dass er aber auch für \emph{jeden} beliebigen Punkt \(\omega\) einen äquivalenten aufweist, müssen wir nun noch ausführlicher zeigen.

\SecHead{\SecMark{1-2-2-s3}{§ 3. Fortsetzung: Positiver Teil des Nachweises. Willkür in der Gestalt des Fundamentalbereichs}}{§ 3.}{Fortsetzung: Positiver Teil des Nachweises. Willkür in der Gestalt des Fundamentalbereichs.}
Um den noch erforderlichen Nachweis zu führen, müssen wir für die Punkte der \(\omega\)-Ebene eine dreifache Lage unterscheiden. Die reelle \(\omega\)-Axe ist Bahncurve für jede Modulsubstitution. Ein Punkt der positiven Halbebene ist deshalb stets nur wieder mit einem ebensolchen äquivalent, desgleichen ein Punkt der reellen Axe stets wieder mit einem reellen und endlich ein Punkt der negativen Halbebene nur wieder mit einem Punkte dieser letzteren. Für einen im \emph{Innern} der einzelnen Halbebene gelegenen Punkt müssen wir demnach einen äquivalenten in demjenigen Dreiecksraum nachweisen, welchen \Go{de-fig-1-055}{Fig. 55} für eben diese Halbebene liefert. Hier gestatten aber beide Halbebenen durchaus die nämliche Behandlungsweise, und es wird genügen, wenn wir dieselbe für eine, etwa die positive durchführen. Die Punkte der reellen Axe betrachten wir hernach für sich.

\NFolio{I}{213}Indem wir nun rein arithmetisch verfahren wollen, stellen wir uns zuvörderst die Bedingung dafür auf, dass ein Punkt \(\omega' = x' + iy'\) dem Dreiecksraum \Go{de-fig-1-055}{Fig. 55} der positiven Halbebene angehört. Es ist ersichtlich diese:
\[-\frac{1}{2} \leqq x' < \frac{1}{2}, \quad x'^2 + y'^2 \geqq 1, \tag{1}\]
mit dem Zusatz jedoch, dass beim Zutreffen des letztgeschriebenen Gleichheitszeichens an Stelle der ersten Ungleichung
\[-\frac{1}{2} \leqq x' \leqq 0 \tag{2}\]
tritt. Wenn wir indes für irgend einen Punkt der positiven Halbebene \(\omega = x + iy\), \((y > 0)\) einen äquivalenten \(\omega'\) im Dreiecksraum nachweisen wollen, so genügt es, die Bedingungen (1) allein zu berücksichtigen; denn wäre etwa zufällig \(0 < x' < \frac{1}{2}\), \(x'^2 + y'^2 = 1\), so hätten wir doch in \(\omega'' = -\frac{1}{\omega'} = -x' + iy'\) einen mit \(\omega'\) äquivalenten Punkt, der den Bedingungen (1), (2) völlig entspräche.

An den willkürlich gewählten Punkt \(\omega = x + iy\), der nur der einen Bedingung genügen soll, eine von Null verschiedene positive Ordinate \(y\) und übrigens endliche \(x\), \(y\) zu besitzen, reihen wir nun, wofern er nicht selbst schon den Bedingungen (1) entspricht, durch abwechselnde Anwendung zweier gewissen Operationen eine endliche Kette mit \(\omega\) äquivalenter Punkte \(\omega_1\), \(\omega_2\), \(\cdots\), deren letzter den Bedingungen (1) entsprechen wird. Erstlich nämlich gehen wir zum äquivalenten Punkte
\[\omega_1 = S^{a_1}(\omega) = \omega + a_1\]
und können dabei die ganze positive oder negative Zahl \(a_1\) nur in \emph{einer} Weise so bestimmen, dass der reelle Bestandteil \(x_1\) von
\[\omega_1 = x_1 + iy_1\]
der Ungleichung
\[-\frac{1}{2} \leqq x_1 < \frac{1}{2} \tag{3}\]
genügt. Ist zugleich \(x_1^2 + y_1^2 \geqq 1\), so genügen wir mit dem nun gefundenen Punkte \(\omega_1\) bereits den Anforderungen (1). Wo nicht, wenden wir auf \(\omega_1\) die Operation \(T\) an, die zum neuen mit \(\omega\) äquivalenten Punkte
\[\omega_2 = -\frac{1}{\omega_1} = -\frac{x_1}{x_1^2 + y_1^2} + i\frac{y_1}{x_1^2 + y_1^2}\]
hinführt. Da \(\omega\) und \(\omega_1\) dieselbe Ordinate \(y = y_1\) haben und zugleich \(x_1^2 + y_1^2 < 1\) ist, \emph{so wird die Ordinate \(y_2\) von \(\omega_2 = x_2 + iy_2\) grösser sein als diejenige von \(\omega\). Nehmen wir insbesondere \(y = y_1 \leqq \frac{1}{2}\), so wird sogar zufolge \((3)\) \(y_2\) mindestens doppelt so gross wie \(y_1\) sein.}

\NFolio{I}{214}Es ist jetzt möglich, dass \(\omega_2 = x_2 + iy_2\) den Bedingungen (1) genügt, und wir sind dann am Ziele. Ist das aber nicht der Fall, so wiederholen wir dieselben beiden Operationen, die wir gerade auf das anfängliche \(\omega = x + iy\) anwandten. Wir schreiten zuvörderst zu
\[\omega_3 = S^{a_2}(\omega_2) = \omega_2 + a_2\]
fort und wählen dabei die ganze Zahl \(a_2\) derart, dass \(x_3\) in \(\omega_3 = x_3 + iy_3\) der Ungleichung \(-\frac{1}{2} \leqq x_3 < \frac{1}{2}\) genügt. Dann haben wir in \(\omega_3\) entweder den gesuchten, den Bedingungen (1) genügenden Punkt gefunden oder bringen aufs neue die Operation \(T\) zur Anwendung, indem wir zum neuen äquivalenten Punkte \(\omega_4 = -\frac{1}{\omega_3}\) vorgehen.

Jetzt behaupten wir, \emph{dass durch solche abwechselnde Anwendungen der Operationen \(S\) und \(T\) und zwar nach einer endlichen Anzahl von Schritten auf alle Fälle ein Punkt \(\omega_n\) erreicht wird, der thatsächlich die Bedingungen \((1)\) erfüllt.} Gehen wir nämlich von einem Punkte unserer Reihe durch die Operation \(T\) zum folgenden, so gelangen wir, wie oben auseinandergesetzt, zu einem Punkte mit grösserer Ordinate und zwar ist die Ordinate gegen die vorhergehende wenigstens \emph{verdoppelt}, falls letztere \(\leqq \frac{1}{2}\) war. Sicher werden wir also nach einer endlichen Reihe von Schritten zu einem Punkte \(\omega_k = x_k + iy_k\) gelangen, der, wenn er nicht (1) selbst erfüllt, doch den Bedingungen
\[-\frac{1}{2} \leqq x_k < \frac{1}{2}, \quad y_k > \frac{1}{2}, \quad x_k^2 + y_k^2 < 1 \tag{4}\]
genügt. Dann aber wird, wie wir nun zeigen wollen, \(\omega_{k+2}\) sicher den Forderungen (1) genügen.

Der Wert \(\omega_{k+2}\) ist nämlich gegeben durch
\[\omega_{k+2} = x_{k+2} + iy_{k+2} = \frac{-x_k + a(x_k^2 + y_k^2)}{x_k^2 + y_k^2} + i\frac{y_k}{x_k^2 + y_k^2},\]
wo die ganze Zahl \(a\) so bestimmt zu denken ist, dass
\[-\frac{1}{2} \leqq x_{k+2} < \frac{1}{2}\]
ist. Daneben leitet man aus (4) leicht
\[(1 - ax_k)^2 + a^2y_k^2 \geqq x_k^2 + y_k^2\]
ab, wie auch die ganze Zahl \(a\) heissen mag, und diese Ungleichung setzt sich nach kürzester Rechnung in
\[\left\{\frac{-x_k + a(x_k^2 + y_k^2)}{x_k^2 + y_k^2}\right\}^2 + \left\{\frac{y_k}{x_k^2 + y_k^2}\right\}^2 \geqq 1\]
d. i. in
\NFolio{I}{215}\[x_{k+2}^2 + y_{k+2}^2 \geqq 1\]
um. \emph{Punkt \(\omega_{k+2}\) erfüllt also thatsächlich die Bedingungen \((1)\).}

Die Punkte der positiven \(\omega\)-Halbebene und also auch die der negativen Halbebene sind damit erledigt. Wenden wir uns jetzt zu den Punkten der reellen Axe. Dabei haben wir eine grundsätzliche Sonderung zwischen den rationalen und irrationalen reellen Punkten \(\omega\) zu treffen.

Sei \(\omega = \frac{\alpha}{\gamma}\) ein beliebiger unter den ersteren, so denken wir den Bruch \(\frac{\alpha}{\gamma}\) auf seine kleinste Benennung gebracht und können dann nach elementaren Sätzen der Zahlentheorie leicht eine Modulsubstitution \(\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}\) ausfindig machen, welche als ersten und dritten Coefficienten gerade Zähler und Nenner jenes Bruches hat. Vermöge der gewählten Modulsubstitution erweist sich jetzt \(\omega = \infty\) mit \(\omega' = \frac{\alpha}{\gamma}\) äquivalent. Aber der erstere dieser Punkte, den wir im Anschluss an \Go{de-fig-1-055}{Fig. 55} noch besser als \(\omega = i\infty\) bezeichnen, gehört dem Dreiecksraum dieser Figur an, indem in der That \(\omega = i\infty\) die eine Ecke desselben abgiebt, was man in unmittelbar einleuchtender Weise nach stereographischer Projection der \(\omega\)-Ebene auf eine Kugeloberfläche überblickt. Wir haben als Resultat, welches wir hier erreichen wollten: \emph{Ein reeller rationaler Punkt \(\omega\) ist mit dem Punkte \(\omega = i\infty\) unseres Dreiecksraumes} (\Go{de-fig-1-055}{Fig. 55}, \Go{de-f-I-210}{p. 210}) \emph{äquivalent.} Es folgt hieraus nebenbei, dass alle rationalen reellen Punkte unter einander äquivalent sind.

Ist \(\omega\) jetzt ferner ein reeller irrationaler Punkt, so ist, welche Modulsubstitution auch vorliegen mag, \(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\) stets wieder ein endlicher irrationaler reeller Punkt. Aber von Punkten der reellen Axe gehört nur \(\omega = \infty\) dem Bereiche \Go{de-fig-1-055}{Fig. 55} an, und diesen Punkt müssen wir, wie gerade gefunden wurde, den reellen rationalen zurechnen. Irgend einen \emph{irrationalen} reellen Punkt besitzt also der oft genannte Bereich nicht. Bei dieser Sachlage würde es weitergehende Betrachtungen wesentlich neuen Charakters erfordern, wenn wir unseren Fundamentalbereich dermassen ausstatten wollten, dass er auch für jeden irrationalen reellen Punkt einen äquivalenten Punkt aufweist. Wir entschliessen uns demnach, an vorliegender Stelle von den irrationalen reellen Punkten überhaupt abzusehen, werden übrigens auch in der Folge zumeist genötigt sein, von einer tiefer dringenden Untersuchung dieser Punkte Abstand zu nehmen.

Wir gewinnen solchergestalt unter Verschärfung unserer bisherigen Ausdrucksweise folgendes Resultat: \emph{Der beschriebene von Kreisbogen bez.} \NFolio{I}{216}\emph{Geraden begrenzte Dreiecksraum mit den Ecken \(\omega = \varrho\), \(-\varrho^2\), \(+i\infty\) ist Fundamentalbereich der Modulgruppe für die positive \(\omega\)-Halbebene unter Einschluss der reellen rationalen Punkte \(\omega\). Einen entsprechenden Satz spricht man sofort für die negative Halbebene und den ihr angehörigen Dreiecksraum der Fig. \(55\) aus.}

Hinzusetzen müssen wir hier übrigens, dass die Gestalt des Fundamentalbereichs der Modulgruppe von vornherein in ähnlichem Grade unbestimmt ist, wie wir dies oben bei den Fundamentalbereichen für die aus Operationen erster Art gebildeten cyclischen Gruppen erkannten. Beachten wir etwa nur den Fundamentalbereich für die positive Halbebene, so benutze man, dass dessen Randcurven teils durch \(S\), teils durch \(T\) mit einander correspondieren. Mag man also am Rande des Bereiches ein irgendwie geformtes Stück auslösen und durch Ausübung der bezüglichen Substitution \(S\) oder \(T\) an der entsprechenden anderen Randstelle wieder anheften, immer wird man wieder einen Fundamentalbereich der Modulgruppe für die positive Halbebene gewinnen. Dass aber in der That auf diesem Wege für die Randcurven des Fundamentalbereichs noch die mannigfaltigsten Gestalten gewonnen werden können, dürfte sofort evident sein. Inzwischen knüpfen die folgenden Entwicklungen zweckmässig an die in \Go{de-fig-1-055}{Fig. 55} zu Grunde gelegte specielle Gestalt des Fundamentalbereichs an.

\SecHead{\SecMark{1-2-2-s4}{§ 4. Einfach und mehrfach äquivalente Punkte}}{§ 4.}{Einfach und mehrfach äquivalente Punkte.}
Hat man bei irgend einer Gelegenheit zwei Punkte \(\omega\), \(\omega'\) als äquivalent erkannt, so kann es sich darum handeln zu entscheiden, wie viele Modulsubstitutionen den einen in den anderen überführen. Sind dies im ganzen die \(m\) verschiedenen Substitutionen
\[\omega' = V_i(\omega), \quad (i = 1, 2, 3, \ldots, m), \tag{1}\]
so nennen wir \(\omega'\), \(\omega\) mit einander \(m\)-fach äquivalent. Die Frage ist, ob es Paare äquivalenter Punkte mit \(m > 1\) giebt.

Seien \(\omega'\) und \(\omega\) in der positiven Halbebene gelegen, so setzen wir in (1) für \(\omega'\) z. B. seinen Wert \(V_1(\omega)\) und gewinnen dadurch die \(m\) neuen Gleichungen \(\omega = V_1^{-1}V_i(\omega)\), welche wir unter der Abkürzung \(V_1^{-1}V_i = V_i'\) auch
\[\omega = V_i'(\omega), \quad (i = 1, 2, \cdots, m)\]
schreiben. Diese \(m\) Substitutionen, von denen die erste die identische ist, sind durchgehends von einander verschieden. Ist \(m > 1\), so erweist sich somit \(\omega\) als Fixpunkt einer Substitution \(V_i\)\Sic{k039}, welche \NFolio{I}{217}bei der angenommenen Lage des Punktes \(\omega\) nur eine \emph{elliptische} sein kann. Gehen wir also die Fixpunkte der elliptischen Substitutionen durch, die im \Go{de-1-2-1-s9}{§ 9} des vorigen Kapitels (\Go{de-f-I-182}{p. 182}) aufgezählt wurden.

Erstlich mag \(\omega = \frac{\alpha + i}{\gamma}\) sein, so gehörte zu diesem Fixpunkte eine cyclische Gruppe \emph{zweiter} Ordnung von elliptischen Substitutionen. In diesem Falle ist also \(m = 2\). Nun hat man aber sofort den Satz: Ist \(\omega\) mit sich selbst \(m\)-fach äquivalent, so gilt dasselbe auch von jedem mit \(\omega\) äquivalenten Punkte. Wir suchen jetzt denjenigen Punkt unseres Fundamentalbereichs, der mit \(\omega = \frac{\alpha + i}{\gamma}\) äquivalent ist. Nach dem angegebenen Satze muss dieser auch mit sich zweifach äquivalent und also unter der Form \(\frac{\alpha + i}{\gamma}\) enthalten sein, da es nicht noch andere elliptische Substitutionen der Periode zwei giebt, als die unter I (\Go{de-f-I-182}{p. 182}) genannten. Soll aber \(\frac{\alpha + i}{\gamma}\) im Fundamentalbereich gelegen sein, so muss
\[-\frac{1}{2} \leqq \frac{\alpha}{\gamma} < \frac{1}{2}, \quad \left(\frac{\alpha}{\gamma}\right)^2 + \left(\frac{1}{\gamma}\right)^2 \geqq 1\]
sein. Da haben wir nun für die positive Halbebene als \emph{einzige} Lösung dieser Ungleichungen \(\alpha = 0\), \(\gamma = 1\), welche den Fixpunkt \(\omega = i\) für die aus \(T(\omega) = -\frac{1}{\omega}\) zu erzeugende cyclische Gruppe abgiebt. Zusammenfassend haben wir das Resultat: \emph{Zwei Punkte \(\omega'\) und \(\omega\) der positiven Halbebene sind stets und nur dann mit einander zweifach äquivalent, wenn sie mit \(\omega = i\) äquivalent sind; die in Rede stehenden Punkte sind diejenigen der Gestalt \(\omega = \frac{\alpha + i}{\gamma}\).}

Aber es gab noch eine zweite Gattung cyclischer Untergruppen aus elliptischen Substitutionen, nämlich solche von der Ordnung \emph{drei.} Die beiden Fixpunkte einer derartigen Untergruppe der Modulgruppe waren bei \(\frac{2\alpha - 1 \pm i\sqrt{3}}{2\gamma}\) gelegen. \emph{Alle somit festgelegten Punkte und zugleich keine weiteren sind sich selbst dreifach äquivalent.} Wollen wir nachsehen, wie viele von ihnen im Fundamentalbereich gelegen sind; dass es dort wenigstens \emph{einen} giebt, ist sicher. Wir haben zu solchem Zweck die ganzzahligen Lösungen der beiden Ungleichungen:
\[-\frac{1}{2} \leqq \frac{2\alpha - 1}{2\gamma} < \frac{1}{2}, \quad \left(\frac{2\alpha - 1}{2\gamma}\right)^2 + \frac{3}{(2\gamma)^2} \geqq 1 \tag{2}\]
aufzustellen. Aus der ersten von beiden entnehmen wir
\[4\alpha^2 - 4\alpha + 1 \leqq \gamma^2,\]
während die zweite
\NFolio{I}{218}\[\alpha^2 - \alpha + 1 \geqq \gamma^2\]
giebt. Durch Subtraction folgt für \(\alpha\) die Ungleichung \(3\alpha^2 \leqq 3\alpha\), so dass \(\alpha\) nur 0 oder \(+1\) sein kann. Für \(\alpha = 0\) liefert die zweite Bedingung (2) \(\gamma = \pm 1\), wovon sich auf Grund der ersten nur \(\gamma = +1\) als tauglich erweist. Diese erste Lösung \(\alpha = 0\), \(\gamma = 1\) führt auf \(\omega = \varrho\), wofern wir auf die positive Halbebene allein achtgeben. Nehmen wir weiter \(\alpha = 1\), so giebt die zweite Ungleichung (2) wieder \(\gamma = \pm 1\); nun ist aber auf Grund der ersten nur \(\gamma = -1\) tauglich. Inzwischen führt auch diese zweite noch existierende Lösung \(\alpha = 1\), \(\gamma = -1\) doch nur zum schon gefundenen Punkte \(\omega = \varrho\) zurück, so dass dieser der \emph{einzige} mit sich selbst dreifach äquivalente Punkt des Fundamentalraums ist. Als Resultat entspringt: \emph{Zwei Punkte der positiven Halbebene sind stets und nur dann mit einander dreifach äquivalent, wenn sie mit \(\varrho\) äquivalent sind.} Endlich folgt als Ergänzung: \emph{Für zwei äquivalente Punkte im „Innern“ der positiven Halbebene ist \(m\) jederzeit gleich \(1\), sofern der ihnen äquivalente Punkt im Fundamentalbereich von \(i\) und \(\varrho\) verschieden ist.}

Wir wenden uns ferner zur Betrachtung der reellen Punkte, die sich ohne weiteres erledigen. \emph{Für irgend zwei rationale reelle Punkte unter Einschluss von \(\omega = i\infty\) ist stets \(m = \infty\)}, eine leichte Folge des Umstandes, dass jeder solche Punkt Fixpunkt einer cyclischen Gruppe parabolischer Modulsubstitutionen ist.

Die Betrachtung der negativen Halbebene ist mit derjenigen der positiven zugleich mit erledigt. Auch in den weiterhin eintretenden Erörterungen bietet die negative Halbebene gegen die positive keinerlei Besonderheit. Wir werden sie demnach fortan nicht mehr besonders betrachten.

\SecHead{\SecMark{1-2-2-s5}{§ 5. Die Substitutionen S und T als Erzeugende der Modulgruppe}}{§ 5.}{Die Substitutionen \(S\) und \(T\) als Erzeugende der Modulgruppe.}
Sei \(\omega' = V(\omega)\) irgend eine Modulsubstitution. Wir wollen uns das hier auftretende \(\omega'\) als Punkt im Fundamentalbereich denken, der jedoch von \(\varrho\) und \(i\) verschieden sein soll. Punkt \(\omega\) liegt alsdann irgendwo in der positiven Halbebene und ist zufolge unserer Festsetzung mit \(\omega'\) nur einfach äquivalent. In \Go{de-1-2-2-s3}{§ 3} sahen wir nun, wie man diesen Punkt \(\omega\) durch eine Folge von Anwendungen der Substitutionen \(S\) und \(T\) in seinen äquivalenten Punkt \(\omega'\) überführen kann. Sei bei dieser Gelegenheit \(S\) \(a_1\)-mal, sodann \(T\), dann wieder \(S\) \(a_2\)-mal und so fort angewandt, so schreiben wir symbolisch:
\[\omega' = S^{a_n}TS^{a_{n-1}}T\cdots S^{a_2}TS^{a_1}(\omega). \tag{1}\] \NFolio{I}{219}Hier wird \(n\), wie wir oben sahen, jedesmal eine \emph{endliche} ganze Zahl sein. Rechnet man die so gewonnene Substitution (1) wirklich aus, so muss man gerade die gegebene Substitution \(V\) erhalten, weil \(\omega'\) und \(\omega\) nur einfach äquivalent sind. \emph{Man kann demnach jede Modulsubstitution \(V\) durch eine endliche Kette von Anwendungen der beiden \(S\), \(T\) in der Form \((1)\) herstellen, was wir symbolisch durch}
\[V = S^{a_n}TS^{a_{n-1}}T\cdots S^{a_2}TS^{a_1} \tag{2}\]
\emph{andeuten. In diesem Sinne benennen wir \(S\) und \(T\) als erzeugende Substitutionen der Modulgruppe}\Fn{Entsprechend lässt sich die homogene Modulgruppe aus den beiden homogenen Substitutionen \(S: \omega_1' = \omega_1 + \omega_2\), \(\omega_2' = \omega_2\) und \(T: \omega_1' = -\omega_2\), \(\omega_2' = \omega_1\) erzeugen. Denn sicher erhält man in Formel (2) des Textes, wenn dortselbst \(S\) und \(T\) diese homogenen Substitutionen sind, die eine der beiden dem Symbol \(V\) entsprechenden homogenen Substitutionen (cf. \Go{de-f-I-143}{p. 143}); die andere ist dann einfach \(VT^2\). Hiermit ist zugleich der oben (\Go{de-f-I-59}{p. 59}) postulierte Satz über die Herstellung aller Zweigpaare von \(\Omega_1(J)\), \(\Omega_2(J)\) aus den Ausgangszweigen bewiesen.}.

Es muss sich demnach z. B. die Substitution \(U(\omega) = \frac{\omega + 1}{-\omega}\) durch \(S\) und \(T\) ausdrücken lassen. \emph{Thatsächlich ist, wie man sofort findet:}
\[U = S^{-1}T. \tag{3}\]
Aus dieser Formel entspringt sofort \(TSU = 1\), und wir haben ja auch schon früher (\Go{de-f-I-58}{p. 58}) gesehen, dass die auf einander folgenden Anwendungen von \(U\), \(S\) und \(T\) zur identischen Substitution führen, welche Thatsache uns damals freilich in wesentlich anderer Gestalt entgegentrat. Da \(U\) von der Periode drei ist, so haben wir in \((S^{-1}T)^3\) die identische Substitution; es ist also \((S^{-1}T)^3 = 1\), eine Gleichung, die wir leicht noch in die andere Form überführen:
\[STSTST = 1. \tag{4}\]
Wir nennen diese Gleichung \emph{eine zwischen \(S\) und \(T\) bestehende Relation}\Fn{Solcher Relationen bestehen für \(S\) und \(T\) übrigens nur die beiden \(T^2 = 1\) und \(STSTST = 1\), wie noch im gegenwärtigen Abschnitt Kap. 9 \Go{de-1-2-9-s1}{§ 1} ausführlich gezeigt werden soll.} und folgern aus ihr z. B. für die zu \(S\) inverse Substitution den Ausdruck \(S^{-1} = TSTST\).

Endlich wollen wir noch Gleichung (1) in expliciter Form aufschreiben. Die Gestalten von \(S\) und \(T\), nämlich
\[S(\omega) = \omega + 1, \quad T(\omega) = -\frac{1}{\omega},\]
liefern in diesem Sinne aus (1)
\NFolio{I}{220}\[\omega' = a_n - \cfrac{1}{a_{n-1} - \ddots - \cfrac{1}{a_2 - \cfrac{1}{a_1 + \omega}}},\]
so dass wir also eine \emph{Kettenbruchentwicklung} für die Substitution \(V\) erlangt haben.

\SecHead{\SecMark{1-2-2-s6}{§ 6. Überdeckung der ω-Halbebene mit äquivalenten Kreisbogendreiecken der Winkel π3, π3, 0}}{§ 6.}{Überdeckung der \(\omega\)-Halbebene mit äquivalenten Kreisbogendreiecken der Winkel \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), 0.}
Im vorigen Kapitel hatten wir z. B. für den Fall einer cyclischen Gruppe aus hyperbolischen Substitutionen die ganze \(z\)-Ebene mit sich an einander anschliessenden ringförmigen Bereichen bedeckt, welche nach den Operationen \(V^n\) der Gruppe benannt wurden. Der Bereich 1 (der identischen Substitution entsprechend) war der anfängliche Fundamentalbereich der cyclischen Gruppe, der Bereich \(V^n\) ging aus ihm durch die Substitution \(V^n\) hervor. An der Art der Überdeckung der Ebene durch diese Bereiche \(V^n\) konnten die wichtigsten Eigenschaften der cyclischen Gruppe zur Versinnlichung gebracht werden.

Wir werden jetzt ähnliche Entwicklungen für die Modulgruppe durchführen, wobei wir uns auf Betrachtung der positiven Halbebene beschränken wollen. Den dort gelegenen Teil unseres oben construierten Fundamentalbereichs belegen wir mit dem Namen der identischen Substitution 1 und benennen ihn auch wohl, wie früher schon sehr häufig, als \emph{Ausgangsraum} oder \emph{Ausgangsdreieck.}

Der Bereich 1 hat die Form eines Kreisbogendreiecks, dessen zwei Ecken im Inneren der Halbebene bei \(\omega = \varrho\) und \(\omega = -\varrho^2\) gelegen sind, während die dritte Ecke als der Punkt \(\omega = \infty\) auf der reellen Axe liegt\Fn{Man halte hier immer die stereographische Projection der \(\omega\)-Ebene auf eine Kugelfläche zur Veranschaulichung in Bereitschaft.}. Die drei Kreise, welche die Seiten des Dreiecks 1 liefern, stehen dabei senkrecht auf der reellen Axe. Wenden wir jetzt eine beliebige Modulsubstitution \(V\) an, so geht das Ausgangsdreieck 1 in eine neue Lage über, die wir nach der dabei benutzten Substitution selbst mit \(V\) benennen. Dieser Bereich \(V\) ist alsdann seinerseits ein Kreisbogendreieck, dessen Seiten von Kreisen gebildet werden, die zur reellen Axe senkrecht stehen, und dessen Winkel wieder \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), 0 sind. Die Ecke mit dem Winkel 0 liegt auf der reellen Axe und zwar in einem rationalen Punkte \(\frac{\alpha}{\gamma}\) derselben. Die beiden anderen Ecken sind zwei Punkte im Inneren der Halbebene, die bez. mit \(\varrho\) und \(-\varrho^2\) äquivalent sind. Zwischen diesen beiden Ecken liegt auf der Berandung des \NFolio{I}{221}Dreiecks \(V\) ein Punkt, der mit \(\omega = i\) äquivalent ist. Von den Randpunkten des so bezeichneten Dreiecks werden nur diejenigen demselben als zugehörig anzusehen sein, welche entweder auf der Seite vom reellen rationalen Eckpunkt bis zu der mit \(\varrho\) äquivalenten Ecke \(V(\varrho)\) oder aber auf der sich hier anschliessenden Seite zwischen \(V(\varrho)\) und \(V(i)\) gelegen sind.

Jetzt denken wir uns der Gesamtheit der Modulsubstitutionen entsprechend die Gesamtheit solcher Dreiecke \(V\) construiert. Die gegenseitigen Lagerungsverhältnisse derselben müssen dann in charakteristischer Weise zum Ausdruck bringen, dass wir im Ausgangsdreieck thatsächlich einen Fundamentalbereich der Modulgruppe besitzen. Fixieren wir uns im Innern der positiven Halbebene einen beliebigen Punkt \(\omega'\), der indes vorerst weder mit \(i\) noch mit \(\varrho\) äquivalent sein soll, so hat derselbe, wie wir wissen, im Fundamentalbereich einen und nur einen äquivalenten Punkt \(\omega\) und zwar ist er mit demselben \emph{einfach} äquivalent, indem etwa \(\omega' = V(\omega)\) wird. Wir schliessen, dass \(\omega'\) einem einzigen bestimmten Dreieck \(V\) angehört, welches von \(\omega'\) überstrichen wird, wenn \(\omega\) das Ausgangsdreieck 1 beschreibt. \emph{Die Kreisbogendreiecke \(V\) überdecken sonach in ihrer Gesamtheit die ganze positive Halbebene, ohne irgendwo eine Lücke zu lassen, und schliessen sich andrerseits, ohne mit einander zu collidieren, glatt an einander an.} Soll nämlich ein Punkt mehr als einem Dreieck zugehören, so muss er nach unserer früheren Entwickelung entweder mit \(\varrho\) oder \(i\) äquivalent sein; \(\varrho\) und \(i\) aber liegen auf der Begrenzung unseres Ausgangsdreiecks, so dass in den genannten Punkten auch nicht etwa mehrere Dreiecke über einander greifen, sondern nur an einander stossen. Wir werden hier an der Verabredung festhalten, die wir betreffs Zugehörigkeit der Randpunkte zu den Dreiecken getroffen haben. Die Sachlage ist dann die, dass an den einzelnen mit \(\varrho\) äquivalenten Punkt immer \emph{drei} Dreiecke \(V\) heranragen, \emph{denen dieser Punkt als zugehörig zu betrachten ist}, an jeden mit \(i\) äquivalenten Punkt aber je \emph{zwei} Dreiecke.

Wir haben auf diese Weise independent eine Reihe von Sätzen gewonnen, welche wir auf der anderen Seite aus der uns bereits bekannten Modulteilung der \(\omega\)-Halbebene ohne weiteres hätten ablesen können. Benutzen wir nun diese, um die geschilderten Verhältnisse geradezu durch eine Figur zu illustrieren. Wir sagten schon im vorigen Kapitel (\Go{de-f-I-180}{p. 180}), dass die Kreise der Modulteilung (\Go{de-fig-1-036}{Fig. 36}, \Go{de-f-I-113}{p. 113}) in zwei Gattungen sich teilen, je nachdem sie aus zwei oder vier Dreiecksseiten zusammengesetzt sind. Denken wir die Kreise der ersten Gattung sämtlich aus der Figur herausgenommen und übrigens die früher gebrauchte abwechselnde Schraffierung der Dreiecke der Modulteilung \NFolio{I}{222}vernichtet, so entspringt gerade die Figur, welche den letzt voraufgehenden Betrachtungen entspricht. Wir haben in \Go{de-fig-1-056}{Fig. 56} dieses des näheren ausgeführt und dabei in das einzelne Dreieck die ihm zugehörige Substitution \(V\) in der Form eingetragen, wie sie sich aus den Erzeugenden \(S\) und \(T\) zusammensetzt. Dreieck 1 ist dabei durch Schraffierung besonders hervorgehoben.

In \Go{de-fig-1-056}{Fig. 56} veranschauliche man sich nun namentlich die Zugehörigkeit der Randpunkte zu den einzelnen Dreiecken. Um diese zum Ausdruck zu bringen, sind die Randkreise immer nach Seite des zugehörigen Dreiecks doppelt ausgezogen. Da sieht man denn, dass auch die auf der Berandung der Dreiecke liegenden Punkte im allgemeinen nur einem Dreiecke zuzurechnen sind. Nur ein mit \(i\) äquivalenter Punkt gehört auch so noch zwei Dreiecken an und ein mit \(\varrho\) äquivalenter Punkt sogar dreien von den sechs Dreiecken, welche ihn rings umlagern. Auf solche Weise kommt die mehrfache Äquivalenz dieser besonderen Punkte mit sich selbst geometrisch zum Ausdruck.

\Figure{1-056}{Fig.~56.}
Zur positiven Halbebene rechneten wir übrigens auch noch die rationalen reellen Punkte. Auch sie betreffend giebt uns die in Rede stehende Dreiecksteilung die Versinnlichung eines in \Go{de-1-2-2-s4}{§ 4} aufgestellten Satzes. Jeder solche Punkt \(\omega = \frac{\alpha}{\gamma}\) war mit sich selbst \(\infty\)-fach äquivalent. Darin erblicken wir jetzt nur die abstracte Formulierung des geometrischen Satzes, dass von jedem rationalen reellen Punkte ein Büschel von unendlich vielen Dreiecken der Teilung in die \(\omega\)-Halbebene hineinstrahlt.

Wir benutzen endlich \Go{de-fig-1-056}{Fig. 56} noch zur Einübung einer weiterhin \NFolio{I}{223}öfter wiederkehrenden Überlegung. Das einzelne Dreieck \(V\) ist längs seiner drei Seiten von drei neuen Dreiecken umlagert, dessen\Sic{k040} Benennungen wir ausfindig machen wollen. Ist \(V\) das Ausgangsdreieck 1, so ist es umlagert von den drei Dreiecken \(S\), \(T\), \(S^{-1}\), wie in \Go{de-fig-1-056}{Fig. 56} angedeutet. Ist \(V\) irgend eine andere Modulsubstitution, so überstreicht \(\omega' = V(\omega)\) das Dreieck \(V\), wenn \(\omega\) das Dreieck 1 beschreibt. Überstreicht des weiteren \(\omega\) das Dreieck \(S\), so beschreibt \(V(\omega)\) das mit \(V\) längs des Kreises von \(V(i\infty)\) nach \(V(-\varrho^2)\) benachbarte Dreieck. Gerade dasselbe benachbarte Dreieck erhalten wir auch, wenn \(\omega\) in \(\omega' = V(\omega + 1) = VS(\omega)\) das Ausgangsdreieck beschreibt. \emph{Das in Rede stehende zum Dreiecke \(V\) benachbarte Dreieck hat also den Namen \(VS\). In genau analoger Weise erhalten wir für die beiden anderen benachbarten Dreiecke in leicht ersichtlicher Zuordnung die Namen \(VT\), \(VS^{-1}\).} Beachten wir endlich noch, dass \(U\) und \(U^2\) die Namen der beiden Dreiecke sind, denen im Verein mit dem Ausgangsdreieck 1 der Punkt \(\varrho\) zugehört. Wie soeben folgern wir dann mühelos: \emph{Der einzelne mit \(\varrho\) äquivalente Punkt \(V(\varrho)\) gehört immer den drei Dreiecken zu: \(V\), \(VU\), \(VU^2\).}

\SecHead{\SecMark{1-2-2-s7}{§ 7. Erweiterung der Modulgruppe durch Spiegelungen}}{§ 7.}{Erweiterung der Modulgruppe durch Spiegelungen.}
Wir haben im vorigen Kapitel die dort besprochenen cyclischen Gruppen der Substitutionen \(V^n\) durch zugehörige Spiegelungen erweitert. War zu diesem Ende bei der einzelnen solchen Gruppe die Spiegelung \(\overline{V}\) zur Anwendung gebracht, so bestand „die erweiterte Gruppe“ aus den Substitutionen \(V^n\), \(V^n\overline{V}\), \((n = 0,\penalty300  \pm 1,\penalty300  \pm 2,\penalty300  \cdots)\). Wir wollen hier versuchen, ob auch die Modulgruppe in analoger Weise einer Erweiterung fähig ist. Die allgemeine Form für die Operationen zweiter Art, welche Spiegelungen darstellen, war (cf. Formel (4), \Go{de-f-I-198}{p. 198}):
\[\overline{V}(\omega) = \frac{(a_1 + ia_2)\overline{\omega} + b_1}{c_1\overline{\omega} - (a_1 - ia_2)}. \tag{1}\]
Lassen wir dahin gestellt, ob der spiegelnde Kreis von \(\overline{V}\) reell oder imaginär ist, d. i. in anderen Worten, ob die Determinante unserer Substitution \(-a_1^2 - a_2^2 - b_1c_1\) negativ oder positiv ist. Immer aber wollen wir doch annehmen, dass diese Determinante den Wert \(-1\) oder \(+1\) habe:
\[a_1^2 + a_2^2 + b_1c_1 = \pm 1, \tag{2}\]
was man durch Modification der vier Substitutionscoefficienten um einen gemeinsamen reellen Factor nötigenfalls stets erreichen kann.

Wenn wir jetzt die Modulgruppe durch die Spiegelung \(\overline{V}\) erweitern, so wird sich in der erweiterten Gruppe neben jeder Modulsubstitution \NFolio{I}{224}\(V\) jedenfalls die Operation zweiter Art \(V\overline{V}\) vorfinden. Aber genau wie oben bei den cyclischen Gruppen werden wir nun fordern, dass die genannten Substitutionen \(V\), \(V\overline{V}\) bereits die ganze erweiterte Gruppe bilden, dass in dieser letzteren also nicht noch neue Operationen erster oder zweiter Art enthalten sein sollen. Zu dem Ende muss offenbar \emph{mit jeder Substitution \(V\) auch \(\overline{V}V\overline{V}\) eine Modulsubstitution sein}, was wir, einen gewohnten Sprachgebrauch der Gruppentheorie benutzend, dahin formulieren, \emph{dass \(\overline{V}\) mit der Modulgruppe vertauschbar sein soll.} Die so gestellte Forderung befriedigt die Spiegelung \(\overline{V}\) nun stets, wenn sie die beiden Operationen \(S\) und \(T\) in sich transformiert. Man zeigt das leicht durch Verwendung des Satzes, dass \(S\) und \(T\) Erzeugende der Modulgruppe sind, sofern man beachtet, dass \(\overline{V}\) selbst, als Spiegelung, die Periode zwei besitzen muss. Wollen wir also nachsehen, ob wir Spiegelungen \(\overline{V}\) ausfindig machen können, für welche sowohl \(\overline{V}S\overline{V}\) wie auch \(\overline{V}T\overline{V}\) wiederum eine Modulsubstitution darstellt.

Indem wir in sofort verständlicher Abkürzung die beiden Operationen erster Art \(\overline{V}S\overline{V}\), \(\overline{V}T\overline{V}\) nur insoweit namhaft machen, dass wir jeweils nur ihre vier Coefficienten hinschreiben, folgt aus (1) bei der bekannten Gestalt von \(S\) und \(T\):
\[\begin{aligned} \overline{V}S\overline{V} &= \begin{Bmatrix} a_1^2 + a_1c_1 + a_2^2 + b_1c_1 + i\cdot a_2c_1, & -a_1^2 + a_2^2 - i\cdot 2a_1a_2 \\ c_1^2, & a_1^2 + a_2^2 - a_1c_1 + b_1c_1 - i\cdot a_2c_1 \end{Bmatrix}, \\ \overline{V}T\overline{V} &= \begin{Bmatrix} a_1b_1 - a_1c_1 - i\cdot a_2(b_1 + c_1), & a_1^2 - a_2^2 + b_1^2 + i\cdot 2a_1a_2 \\ -a_1^2 + a_2^2 - c_1^2 + i\cdot 2a_1a_2, & -a_1(b_1 - c_1) + i\cdot a_2(b_1 + c_1) \end{Bmatrix}. \end{aligned} \tag{3}\]
Hier sollen wir nun Modulsubstitutionen haben. Identificieren wir also diese Substitutionen (3) Coefficient für Coefficient mit den Substitutionen \(\begin{pmatrix} e\alpha, & e\beta \\ e\gamma, & e\delta \end{pmatrix}\), wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) vier ganze Zahlen der Determinante 1 sind, während um der Allgemeinheit willen ein zunächst noch nicht näher bekannter reeller oder complexer Factor \(e\) in den Ausdruck dieser Modulsubstitutionen mit aufgenommen wurde. Wir schliessen indes sofort, dass dieser Factor notwendig \(\pm 1\) ist. Denn die Determinante der Substitutionen (3) bestimmt sich auf Grund von (2) zu 1, so dass auch \(e^2(\alpha\delta - \beta\gamma) = e^2 = 1\) sein muss. Indem wir also vom \(e\) ganz absehen können, bleibt überhaupt nur die \emph{eine} Bedingung zu fordern, dass die Coefficienten in den beiden Substitutionen (3) reelle ganze Zahlen sein sollen. Das ist aber nur möglich, wenn entweder \(a_2\) verschwindet oder, wofern \(a_2 \lessgtr 0\) ist, wenn \(a_1 = b_1 = c_1 = 0\) ist. Die letztere Bedingung führt auf die besondere Operation:
\NFolio{I}{225}\[\omega' = \overline{\omega}, \tag{4}\]
welche übrigens thatsächlich den Anforderungen genügt, indem für sie \(\overline{V}S\overline{V} = S\), \(\overline{V}T\overline{V} = T\) wird. Verfolgen wir andrerseits weiter die Operationen mit \(a_2 = 0\), die wir mit Unterdrückung der unteren Indices der nun durchgehends reellen Coefficienten folgendermassen schreiben:
\[\overline{V}(\omega) = \frac{a\overline{\omega} + b}{c\overline{\omega} - a}, \quad -a^2 - bc = \pm 1. \tag{5}\]
Die Gleichungen (3) nehmen jetzt die besondere Gestalt an:
\[\begin{aligned} \overline{V}S\overline{V} &= \begin{pmatrix} a^2 + ac + bc, & -a^2 \\ c^2, & a^2 - ac + bc \end{pmatrix}, \\ \overline{V}T\overline{V} &= \begin{pmatrix} a(b - c), & a^2 + b^2 \\ -a^2 - c^2, & -a(b - c) \end{pmatrix}. \end{aligned}\]
Aus der ersten dieser beiden Gleichungen folgt, dass \(a\) und \(c\) ganze Zahlen sein müssen, die zweite fordert dann auch für \(b\) einen ganzzahligen Wert. Weitere Bedingungen sind nicht zu befriedigen. Daher der Satz: \emph{Die Modulgruppe ist ausser durch \((4)\) auch noch der Erweiterung durch irgend eine Operation der Form \((5)\) fähig, wenn dortselbst \(a\), \(b\), \(c\) ganze reelle Zahlen sind.}

Mit den unendlich vielen Operationen (5) erhalten wir nun aber keineswegs unendlich viele Erweiterungen der Modulgruppe, sondern überhaupt nur \emph{zwei} verschiedene. Erweitern wir nämlich erstlich durch (4), so haben wir als Operationen zweiter Art der erweiterten Gruppe:
\[V\overline{V}(\omega) = \frac{\alpha\overline{\omega} + \beta}{\gamma\overline{\omega} + \delta}, \tag{6}\]
unter denen die Spiegelungen durch \(\delta = -\alpha\) charakterisiert sind. Alle ganzzahligen Operationen (5) \emph{positiver} Determinante sind also in der auf diese Weise erweiterten Gruppe bereits enthalten und würden daher an Stelle von (4) gesetzt zu keiner anderen erweiterten Gruppe führen. Erweitern wir aber durch die Operation (5) \emph{negativer} Determinante \(\omega' = -\overline{\omega}\), so gewinnen wir als Operationen zweiter Art der erweiterten Gruppe:
\[V\overline{V}(\omega) = \frac{\alpha\overline{\omega} - \beta}{\gamma\overline{\omega} - \delta}, \tag{7}\]
welche nun alle ganzzahligen Operationen (5) negativer Determinante umfassen (nämlich für \(\alpha = \delta\)).

Von den beiden möglichen Erweiterungen der Modulgruppe hat \NFolio{I}{226}nur die letztere, die Erweiterung durch Operationen zweiter Art der Determinante \(-1\), weiterhin für uns Bedeutung. Man bestätigt nämlich leicht, dass durch eine Operation (6) ein Punkt der einen Halbebene \(\omega\) stets in einen solchen der \emph{anderen} Halbebene transformiert wird, \emph{während durch \((7)\) jeder Punkt \(\omega\) in einen Punkt der nämlichen Halbebene übergeführt wird.} Vorgreifend aber bemerken wir, dass späterhin nur den Operationen eine functionentheoretische Bedeutung beigemessen wird, welche einen beliebigen Punkt der einzelnen Halbebene stets wieder in einen Punkt der \emph{nämlichen} Halbebene transformieren\Fn{Man vergleiche dazu auch die obigen functionentheoretischen Erörterungen auf Seite 113 und 114.}. \emph{Fortan verstehen wir demgemäss unter der erweiterten Modulgruppe immer nur diejenige von den beiden in Rede stehenden Gruppen, welche die Operationen \((7)\) als Substitutionen zweiter Art enthält.} Nennen wir also allein diese Operationen \emph{Modulsubstitutionen zweiter Art} und bezeichnen sie generell durch die Abkürzung \(\overline{V}(\omega)\).

Die in der erweiterten Gruppe enthaltenen Operationen zweiter Art stellen übrigens keineswegs durchgehends Spiegelungen dar. Solches thun nur diejenigen mit \(\alpha = \delta\). Die so bezeichneten Spiegelungen besitzen sämtlich, da sie von der Determinante \(-1\) sind, \emph{reellen} spiegelnden Kreis. In der That stellt sich derselbe durch die Gleichung
\[\left(x - \frac{\alpha}{\gamma}\right)^2 + y^2 = \left(\frac{1}{\gamma}\right)^2, \tag{8}\]
oder falls \(\gamma = 0\) ist, durch
\[2x = \beta \tag{9}\]
dar, \(\omega = x + iy\) gesetzt. Machen wir noch zum Unterschied darauf aufmerksam, dass unter den Operationen (6) nur die \emph{eine} \(\omega' = \overline{\omega}\) einen reellen Symmetriekreis hat.

Um zu unterscheiden, welcher Unterart die in der erweiterten Modulgruppe enthaltenen Operationen zweiter Art angehören, schreiben wir die Ungleichung (7) \Go{de-f-I-199}{p. 199} in den hier vorliegenden Coefficienten, wo sie die Form annimmt:
\[(\alpha^2 + \delta^2 - 2\beta\gamma)^2 = \{(\alpha - \delta)^2 + 2\}^2 \gtreqqless 4.\]
Sehen wir von dem Falle \(\alpha = \delta\) ab, der auf die Spiegelungen führt, so ist offenbar stets \(\{(\alpha - \delta)^2 + 2\}^2 > 4\), und also gewinnen wir vermöge der an der citierten Stelle angegebenen allgemeinen Regel den Satz: \emph{Die Operationen zweiter Art der erweiterten Modulgruppe sind} \NFolio{I}{227}\emph{entweder Spiegelungen oder hyperbolische Substitutionen zweiter Art; elliptische oder parabolische Substitutionen dieser Art kommen in der erweiterten Gruppe nicht vor.}

\SecHead{\SecMark{1-2-2-s8}{§ 8. Der Fundamentalbereich der erweiterten Modulgruppe}}{§ 8.}{Der Fundamentalbereich der erweiterten Modulgruppe.}
Irgend zwei Punkte der positiven \(\omega\)-Halbebene werden wir bezüglich der erweiterten Modulgruppe äquivalent nennen, wenn der eine durch irgend eine Modulsubstitution der ersten oder zweiten Art in den anderen übergeht. Ein Fundamentalbereich der erweiterten Modulgruppe muss für jeden beliebigen Punkt der positiven Halbebene einen und nur einen äquivalenten Punkt aufweisen. Wollen wir versuchen, einen Bereich dieser Art ausfindig zu machen.

Zu dem Ende ziehen wir die durch (8), (9) \Go{de-1-2-2-s7}{§ 7} dargestellten Kreise heran, welche die Spiegelkreise für die Modulsubstitutionen zweiter Art der Periode zwei waren. Sicher darf durch das „Innere“ des gesuchten Bereiches keiner dieser Kreise hindurchziehen, vielmehr müssen sie analog wie oben bei den erweiterten cyclischen Gruppen, sofern sie überhaupt an dem jetzt gesuchten Fundamentalbereich Teil nehmen, Randcurven desselben abgeben. Ungewiss bleibt dabei noch, ob man den Fundamentalbereich ausschliesslich durch solche Spiegelkreise eingrenzen kann. Gleichung (9) \Go{de-1-2-2-s7}{§ 7} stellt ein System zur imaginären Axe paralleler Geraden dar, die immer in dem Intervalle \(\frac{1}{2}\) auf einander folgen. Zwei auf einander folgende unter ihnen sind z. B. durch \(x = 0\) und \(2x + 1 = 0\) fixiert. Wir haben sie in \Go{de-fig-1-057}{Fig. 57} aufgezeichnet und ihnen auch noch denjenigen Kreis hinzugesellt, welcher durch (8) \Go{de-1-2-2-s7}{§ 7} unter den besonderen Werten \(\alpha = 0\), \(\gamma = 1\) gegeben ist.

\Figure{1-057}{Fig.~57.}
Die bezeichneten drei Linien grenzen das in der Figur schraffierte Kreisbogendreieck mit den Ecken bei \(\omega = i\), \(\varrho\), \(i\infty\) und den Winkeln bez. \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0 ein. Man zeigt durch eine leichte Überlegung, dass keiner der Kreise (8), (9) \Go{de-1-2-2-s7}{§ 7} durch das Innere des so gewonnenen Bereiches hindurchzieht. Dieser Bereich ist uns nun sehr bekannt; in der That haben wir in ihm das \emph{Ausgangsdreieck} wieder erhalten, von dem aus im vorigen Abschnitt nach dem Symmetriegesetz die ganze \NFolio{I}{228}Modulteilung entsprang. \emph{Hier lernen wir dieses Ausgangsdreieck in seiner Eigenschaft als Fundamentalbereich der erweiterten Modulgruppe kennen; denn in der That bildet dasselbe einen solchen}, was leicht gezeigt wird.

Soll nämlich der Punkt \(\omega = x + iy\) im construierten Bereich liegen, so ist zu dem Ende die notwendige und hinreichende Bedingung
\[-\frac{1}{2} \leqq x \leqq 0, \quad x^2 + y^2 \geqq 1. \tag{1}\]
Aber wo wir auch einen Punkt in der Halbebene annahmen, stets konnten wir doch einen mit ihm äquivalenten Punkt \(\omega' = x' + iy'\) nachweisen, der den Bedingungen (1), (2) \Go{de-1-2-2-s3}{§ 3} entsprach. Ist jetzt die unter (1) gegebene Bedingung \(-\frac{1}{2} \leqq x' \leqq 0\) für diesen Punkt nicht zugleich erfüllt, so gehen wir noch zum äquivalenten Punkt \(\omega'' = -\overline{\omega'}\) weiter. Dieser wird dann sicher der Bedingung (1) genügen und also im fraglichen Bereiche liegen. Hiermit ist die erste wesentliche Eigenschaft eines Fundamentalbereichs als vorhanden nachgewiesen.

Andrerseits dürfen, wenn wir es mit einem Fundamentalbereiche zu thun haben sollen, im Bereiche \Go{de-fig-1-057}{Fig. 57} keine \emph{zwei} bezüglich der erweiterten Gruppe einander äquivalente Punkte gelegen sein. Solche lassen sich aber in der That nicht ausfindig machen. Wären nämlich die beiden verschiedenen äquivalenten Punkte \(\omega'\), \(\omega\) unserem Bereiche angehörig, so kann nach früheren Sätzen sicher keine Modulsubstitution erster Art \(\omega\) in \(\omega'\) überführen. Wir hätten also \(\omega' = \overline{V}(\omega)\), wo \(\overline{V}\) eine Modulsubstitution zweiter Art sein müsste. Da aber schreibe man \(\omega'' = -\overline{\omega}\), und es müssten \(\omega''\) und \(\omega' = \overline{V}(-\overline{\omega}'') = V(\omega'')\) zwei verschiedene äquivalente Punkte sein, die beide den Bedingungen (1), (2) \Go{de-1-2-2-s3}{§ 3} genügen und die doch an einander durch eine Modulsubstitution \emph{erster} Art gebunden wären. Solche zwei Punkte giebt es nicht, und eben deshalb können auch die beiden supponierten Punkte \(\omega'\), \(\omega\) in unserem Bereiche nicht ausfindig gemacht werden, wie wir beweisen wollten. Übrigens geht zugleich aus unserer Überlegung hervor, dass selbst auf dem Rande unseres Bereiches Paare bezüglich der erweiterten Modulgruppe äquivalenter Punkte nicht ausfindig gemacht werden können. \emph{Wir werden also dem nun gefundenen Fundamentalbereiche der erweiterten Gruppe seine Randpunkte ohne Ausnahme zurechnen}, im Gegensatz zu der Sachlage, die wir oben für den Fundamentalbereich der ursprünglichen Modulgruppe kennen lernten.

Benennen wir nun den gewonnenen Fundamentalbereich mit dem Namen 1 der identischen Substitution, um unsere alte Massnahme \NFolio{I}{229}auch hier aufzunehmen. Durch irgend eine Operation der erweiterten Gruppe wird der Bereich 1 alsdann in ein neues Kreisbogendreieck mit den Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0 transformiert, das wieder den Namen der zur Verwendung gekommenen Substitution tragen soll. \emph{Die so entspringenden Dreiecke, wie sie der Gesamtheit der Modulsubstitutionen erster und zweiter Art entsprechen, werden dann die positive \(\omega\)-Halbebene vollständig und ohne Lücke bedecken.} Das schliessen wir, wie schon öfter in ähnlicher Weise, aus der allgemeinen Definition des Begriffs Fundamentalbereich.

Aber nun haben wir den vollen Anschluss an das voraufgehende dritte Kapitel erlangt; denn die uns hier vorliegende Bedeckung der Halbebene mit Kreisbogendreiecken ist gerade die, \emph{welche durch die Modulteilung (Fig. \(36\), p. \(113\)) bewerkstelligt wird.} In der That war ja der Fundamentalbereich der erweiterten Gruppe mit dem Ausgangsdreieck jener Teilung identisch, und die Substitutionen, welche die directe Kreisverwandtschaft des Ausgangsdreiecks mit den übrigen schraffierten Dreiecken der Teilung darstellten, waren ja gerade die Modulsubstitutionen \(V(\omega) = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}\). \emph{Ganz entsprechend können aber die nicht-schraffierten Dreiecke durch die Substitutionen zweiter Art \(\overline{V}(\omega) = \frac{\alpha\overline{\omega} - \beta}{\gamma\overline{\omega} - \delta}\) aus dem schraffierten Ausgangsdreieck hergestellt werden;} denn das freie Dreieck, welches sich längs der imaginären Axe an das schraffierte Ausgangsdreieck anlegt, ist augenscheinlich durch \(\omega' = -\overline{\omega}\) gegeben, und aus diesem entstehen die sämtlichen anderen freien Dreiecke durch die Operationen erster Art \(V(\omega)\).

Erscheint sonach unsere bereits vom ersten Abschnitt her bekannte Figur in einem neuen Lichte\Fn{Man beachte auch, dass wir in (8) und (9) \Go{de-1-2-2-s7}{§ 7} die Kreise der Modulteilung geradezu durch ihre Gleichungen charakterisiert haben. Leicht könnte man dabei noch für die Coefficienten dieser Gleichungen arithmetisch die Kennzeichen angeben, ob ein Kreis der einen oder der anderen der beiden früher unterschiedenen Gattungen vorliegt.}, so können wir sie nun umgekehrt benutzen, um neue Sätze für die erweiterte Modulgruppe abzuleiten. Da haben wir z. B. als sofort ersichtliche Folgerungen: Ein Punkt im „Innern“ des Bereiches 1 (\Go{de-fig-1-057}{Fig. 57} \Go{de-f-I-227}{p. 227}) ist bezüglich der erweiterten Modulgruppe mit sich selbst einfach äquivalent, indem er nur durch die identische Substitution in sich übergeht. Ein Punkt auf der Berandung dieses Bereiches, jedoch von einem Eckpunkt verschieden, ist mit sich selbst zweifach äquivalent; denn er ist Fixpunkt einer in Betracht kommenden Spiegelung. Aber die Eckpunkte \(\omega = i\), \(\varrho\), \(i\infty\) \NFolio{I}{230}sind sich selbst bez. vierfach, sechsfach und \(\infty\)-fach äquivalent. Der Grad der Äquivalenz anderer Punktepaare der Halbebene wird dann in schon einmal geübter Schlussfolgerung durch Zurückgehen auf die bezüglichen äquivalenten Punkte des Fundamentalbereichs festgestellt.

\SecHead{\SecMark{1-2-2-s9}{§ 9. Vergleich der Fundamentalbereiche der ursprünglichen und erweiterten Modulgruppe}}{§ 9.}{Vergleich der Fundamentalbereiche der ursprünglichen und erweiterten Modulgruppe.}
Die Bedeutung der letzten Erörterungen können wir noch dadurch in ein helleres Licht setzen, dass wir den Fundamentalbereich der erweiterten Modulgruppe mit demjenigen der ursprünglichen vergleichen, welche letztere nur die Modulsubstitutionen erster Art umfasste. Diesen letzteren Bereich behalten wir dabei in der früher beschriebenen Gestalt bei und kommen vor allen sogleich auf die Überdeckung der Halbebene durch Kreisbogendreiecke mit den Winkeln \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), 0 zurück, wie wir sie oben in \Go{de-1-2-2-s6}{§ 6} zu skizzieren hatten. Da wir hier neben einander immer mit Kreisbogendreiecken verschiedener Arten zu thun haben werden, so empfiehlt es sich, vorab noch eine Verschärfung unserer Ausdrucksweise zu verabreden. Wir wollen nämlich, so oft es zur Unterscheidung wünschenswert ist, die Kreisbogendreiecke der eigentlichen Modulteilung (\Go{de-fig-1-036}{Fig. 36}, \Go{de-f-I-113}{p. 113}) d. h. diejenigen mit den Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0, welche soeben nach den Operationen der erweiterten Modulgruppe benannt wurden, als \emph{Elementardreiecke} bezeichnen. Alsdann besteht der Fundamentalbereich der ursprünglichen Modulgruppe aus denjenigen beiden benachbarten Elementardreiecken, welche als gemeinsame Seite den Teil der imaginären \(\omega\)-Axe von \(+i\) bis \(+i\infty\) besitzen. Diese zwei Elementardreiecke bilden wiederum ein Kreisbogendreieck, nämlich eines mit den Winkeln \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), 0, und gemäss seiner eben beschriebenen Bildung wollen wir es als ein \emph{Doppeldreieck}\Fn{Im Sinne der jetzigen Construction könnte man den Fundamentalbereich der ursprünglichen Gruppe auch Kreisbogenviereck nennen, insofern der Rand desselben aus \emph{vier} Elementardreiecksseiten besteht. Dass der Fundamentalbereich der ursprünglichen Gruppe aus zwei Fundamentalbereichen der erweiterten besteht, kommt, wie wir sagen können, darauf hinaus, dass die ursprüngliche Gruppe halb soviel Substitutionen besitzt als die erweiterte. Dieses Sachverhältnis wird uns noch wiederholt beschäftigen.} bezeichnen.

So sollen nun überhaupt, so oft diese Verschärfung der Ausdrucksweise von Vorteil ist, die in \Go{de-1-2-2-s6}{§ 6} beschriebenen Dreiecke als Doppeldreiecke benannt werden. Immer nämlich entsteht das einzelne durch Combination zweier benachbarter Elementardreiecke, welche diejenige \NFolio{I}{231}Seite gemeinsam haben, der in den beiden Dreiecken die Winkel 0 und \(\frac{\pi}{2}\) anliegen. Im Sinne des \Go{de-1-2-2-s6}{§ 6} trägt das einzelne solche Doppeldreieck den Namen derjenigen Substitution \emph{erster} Art, den wir im vorigen Paragraphen seinem schraffierten Elementardreiecke beilegten. Das Doppeldreieck 1 nennen wir dabei nach wie vor auch \emph{Ausgangsdreieck für die ursprüngliche Modulgruppe}, während das Elementardreieck 1 \emph{Ausgangsdreieck für die erweiterte Modulgruppe} heisst.

Besonders interessant ist es, wenn wir die Willkür in der Gestaltung der beiden Fundamentalbereiche vergleichend in Betracht ziehen. Wir haben oben schon mitgeteilt, dass der Fundamentalbereich der ursprünglichen Gruppe in der mannigfachsten Weise begrenzt werden konnte, und dass es nur die einfachste Art war, wenn wir denselben durch Kreise bez. Gerade eingrenzten. \emph{Demgegenüber ist der Fundamentalbereich der erweiterten Gruppe von vornherein völlig fest bestimmt} (immer vorausgesetzt, dass wir ihn \emph{zusammenhängend} wählen wollen), weil seine Grenzen als Spiegelkreise gewisser Modulsubstitutionen zweiter Art fest liegen, und es bleibt hier nur die eine Willkür, dass wir uns unter den Elementardreiecken der Modulteilung nach Belieben eines zum Fundamentalbereich auswählen können.

Dieser Satz gewinnt noch an Interesse durch Hinweis auf die erweiterten cyclischen Gruppen am Schlusse des vorigen Kapitels. Auch deren Fundamentalbereiche waren in ähnlicher Weise gestaltlich fest bestimmt. Aber wir konnten doch die Erweiterung einer cyclischen Gruppe noch in mannigfaltiger Weise vornehmen, indem der cyclischen Gruppe als Operation zweiter Art die Spiegelung an irgend einer beliebigen der in Betracht kommenden Niveaulinien hinzugesetzt werden konnte. Ganz anders bei der Modulgruppe, die nur in zwei Weisen der Erweiterung fähig war. Ja, wenn wir uns auf die positive \(\omega\)-Halbebene beschränkten, was Rücksichtnahme auf künftige Entwicklungen gebot, so blieb nur noch die \emph{eine} Art der Erweiterung als möglich über, die wir thatsächlich vornahmen. Wählt man also bei der Construction der oft genannten Fundamentalbereiche eine Darstellung, welche die Gruppenerweiterung zum Princip macht und also zuvörderst vom Fundamentalbereiche der \emph{erweiterten} Gruppe handelt (sofern eine solche existiert), während von da aus in der beschriebenen Weise zur ursprünglichen Gruppe vorgegangen wird, so ist in der Gestaltung unserer Bereiche jede Willkür, die nicht dem Begriffe des Fundamentalbereichs als notwendig anhaftet, von vornherein ausgeschlossen\Fn{Wir gedenken hier endlich auch noch der drei im vorigen Abschnitt besprochenen Arten von \(s\)-Functionen. Für sie alle liesse sich eine Theorie durchbilden, die der hier für \(\omega(J)\) entworfenen bis in die Einzelheiten analog gebaut sein würde. In jedem besonderen Falle hätten wir eine ursprüngliche Gruppe linearer Substitutionen der Variabelen \(s\), welche dann auch durch Hinzunahme gewisser Operationen zweiter Art zu einer erweiterten Gruppe ausgestaltet werden könnte. Da hätte man dann im einzelnen Dreieck der bezüglichen Teilung einen Fundamentalbereich für die erweiterte Gruppe, in zwei neben einander liegenden aber, die, allgemein zu reden, ein Kreisbogenviereck bilden, einen Fundamentalbereich der ursprünglichen Gruppe.}.

\NFolio{I}{232}\SecHead{\SecMark{1-2-2-s10}{§ 10. Die erzeugenden Operationen der erweiterten Gruppe}}{§ 10.}{Die erzeugenden Operationen der erweiterten Gruppe.}
Das Ausgangsdreieck der erweiterten Gruppe, welches als solches den Namen 1 der identischen Substitution trägt, geht durch die drei Spiegelungen an der imaginären Axe, an der durch \(2x + 1 = 0\) dargestellten Geraden und endlich am Einheitskreise in die drei benachbarten Dreiecke über. Für diese drei Operationen zweiter Art führen wir die besonderen Benennungen \(A\) bez. \(B\) und \(C\) ein. Es soll also sein (cf. die gleich mitzuteilende \Go{de-fig-1-058}{Figur 58})
\[A(\omega) = -\overline{\omega}, \quad B(\omega) = -\overline{\omega} - 1, \quad C(\omega) = \frac{1}{\overline{\omega}}, \tag{1}\]
Substitutionen, die in ihrer Bedeutung als Spiegelungen von der Periode zwei sind:
\[A^2 = 1, \quad B^2 = 1, \quad C^2 = 1. \tag{2}\]

Jetzt sei durch \(V(\omega)\) irgend ein schraffiertes oder freies Elementardreieck benannt\Fn{Wir begreifen hier also unter \(V\) zugleich auch die Modulsubstitutionen zweiter Art mit.}, so dass \(\omega' = V(\omega)\) dieses Dreieck beschreibt, wenn \(\omega\) das Ausgangsdreieck überstreicht. Man wird dann leicht sehen, dass die drei mit \(V\) benachbarten Elementardreiecke die Namen \(VA\), \(VB\), \(VC\) tragen. Nun kann man durch Fortgang zu benachbarten Dreiecken vom Elementardreieck 1 aus überhaupt zu jedem anderen Elementardreieck gelangen. Also folgt aus der gerade erklärten Benennung benachbarter Dreiecke leicht der Satz: \emph{Die drei Operationen \(A\), \(B\), \(C\) sind Erzeugende der erweiterten Gruppe, so dass sich jede Substitution dieser Gruppe symbolisch als Product aus den Factoren \(A\), \(B\), \(C\) schreiben lässt}\Fn{Die Erzeugung der erweiterten Gruppe aus den Operationen \(A\), \(B\), \(C\) entspricht nun gerade der im vorigen Abschnitt geschilderten Entstehung der Modulfigur vermöge des Symmetriegesetzes vom Ausgangsdreieck aus.}. Man bemerke dabei, dass infolge der Gleichungen (2) in diesem Producte nicht derselbe Factor zweimal hinter einander oder gar noch öfter einzutreten braucht.

Je nachdem eine Operation der erweiterten Gruppe durch eine \NFolio{I}{233}gerade oder ungerade Anzahl von Anwendungen der drei Substitutionen \(A\), \(B\), \(C\) hergestellt wird, ist sie von der ersten oder zweiten Art. Insbesondere folgt der Satz: \emph{Die Substitutionen der ursprünglichen Gruppe müssen sich erzeugen lassen aus den besonderen unter ihnen:}
\[AB, BA, AC, CA, BC, CB, \tag{3}\]
\emph{die ersichtlich paarweise zu einander invers sind.}

Zur Kenntnisnahme der Bedeutung der Operationen (3) haben wir in \Go{de-fig-1-058}{Fig. 58} eine Reihe von Elementardreiecken gezeichnet und mit den Namen der bezüglichen Substitutionen versehen. Da sieht man nun leicht, \emph{dass aus den Formeln \((3)\) gerade unsere alten Operationen \(S\), \(T\), \(U\) aufs neue entspringen:}
\[\begin{aligned} AB &= S, & BA &= S^{-1}, \\ AC &= T, & CA &= T, \\ BC &= U, & CB &= U^{-1}. \end{aligned} \tag{4}\]

\Figure{1-058}{Fig.~58.}
Insbesondere entnehmen wir den Formeln (4) neue geometrische Definitionen der Substitutionen \(S\), \(T\), \(U\). \emph{So z. B. bedeutet \(T\) eine Spiegelung an der imaginären Axe combiniert mit einer solchen am Einheitskreise}, wobei es gleichgültig ist, in welcher Folge diese Operationen ausgeübt werden. Umgekehrt gewinnen wir aus der bekannten Periodicität der Substitutionen \(T\) und \(U\) für die Erzeugenden \(A\), \(B\), \(C\) der erweiterten Gruppe ausser den schon mitgeteilten Relationen (2) noch die beiden anderen:
\[ACAC = 1, \quad BCBCBC = 1. \tag{5}\]
Von diesen constatiert die erste nur die bereits genannte Vertauschbarkeit von \(A\) und \(C\).

\NFolio{I}{234}\SecHead{\SecMark{1-2-2-s11}{§ 11. Transformationen der Modulteilung in sich. Bereiche, welche von einem rationalen reellen Punkte ausstrahlen}}{§ 11.}{Transformationen der Modulteilung in sich. Bereiche, welche von einem rationalen reellen Punkte ausstrahlen.}
Wenn wir irgend eine Modulsubstitution der ersten oder zweiten Art ausführen, so wird die Modulteilung der \(\omega\)-Halbebene, in ihrer Gesamtheit betrachtet, dadurch in sich selbst transformiert. Freilich wird die Benennung der Elementardreiecke im Sinne des \Go{de-1-2-2-s8}{§ 8} hierbei eine Modification erfahren und, wofern eine Operation zweiter Art zur Ausführung kam, müsste zugleich die Schraffierung gewechselt werden, wenn die Figur nachher wieder den ursprünglichen Anblick darbieten sollte.

Unter diesen Transformationen der Modulfigur in sich kamen im vorigen Abschnitte bereits die Spiegelungen an den jetzt in \Go{de-1-2-2-s7}{§ 7} Formel (8) und (9) betrachteten Symmetriekreisen in ausgiebiger Weise zur Geltung. Hier aber wollen wir den Übergang unserer Figur in sich selbst unter Anwendung einer Modulsubstitution \emph{erster} Art noch ein wenig näher schildern. Da kommen uns die geometrischen Deutungen dieser Substitutionen durch ihre Bahncurven und Niveaulinien, wie wir sie im vorigen Kapitel entwickelten, aufs neue zu statten; denn sie geben uns das Mittel, die durch die einzelne Substitution bezeichnete Überführung der Figur in sich der Anschauung nahe zu legen. Volle Anschaulichkeit ist aber gerade das Ziel, das wir in dieser Hinsicht anstreben.

Hier hätten wir nun zunächst von den beiden Arten elliptischer Substitutionen zu handeln, die oben unterschieden wurden, je nachdem der in der positiven Halbebene \(\omega\) gelegene Fixpunkt mit \(\varrho\) oder \(i\) äquivalent ist\Fn{Man ziehe etwa noch besonders die Substitutionen \(T\) und \(U\) selbst heran und suche in \Go{de-fig-1-036}{Fig. 36}, \Go{de-f-I-113}{p. 113}, die Elementardreiecke auf, welche bei den bezüglichen Transformationen der Figur in sich in einander übergehen.}. Wir wollen indes dabei nicht verweilen, weil eine solche Discussion der elliptischen Modulsubstitutionen bereits in ausreichender Weise in \Go{de-1-2-1-s8}{§ 8} des vorigen Kapitels gegeben ist.

Wichtiger wird es, dass wir nunmehr die \emph{parabolischen} Substitutionen ausführlich in Betracht ziehen. Eine unter ihnen habe den Fixpunkt \(\frac{\alpha}{\gamma}\), so wollen wir uns vorab erst noch darüber unterrichten, welcher Art die Lagerungsverhältnisse der Doppeldreiecke in der Nähe dieses Punktes sind. Eines dieser Doppeldreiecke sei \(V_0 = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). Es strahlt dann vom Punkte \(\frac{\alpha}{\gamma}\) in die Halbebene ein Fächer von unendlich vielen Dreiecken hinein, welche die Namen
\NFolio{I}{235}\[V_n = \begin{pmatrix} \alpha, & n\alpha + \beta \\ \gamma, & n\gamma + \delta \end{pmatrix}, \quad (n = -\infty \cdots +\infty)\]
besitzen. Der von der Gesamtheit dieser Dreiecke mit gemeinsamer Spitze \(\frac{\alpha}{\gamma}\) bedeckte Bereich soll \(B\left(\frac{\alpha}{\gamma}\right)\) genannt werden. Wir wollen die Form desselben jetzt des näheren untersuchen\Fn{Für die Darstellung des Textes ist namentlich Dedekind's Erörterung in Cr. J. Bd. 83 p. 273 massgeblich gewesen.}, was um so wichtiger ist, als augenscheinlich die Gesamtheit der Dreiecke der Modulfigur durch den Inbegriff der von sämtlichen rationalen Punkten \(\frac{\alpha}{\gamma}\) ausstrahlenden Bereiche \(B\left(\frac{\alpha}{\gamma}\right)\) erschöpft wird.

Zu den Bereichen \(B\left(\frac{\alpha}{\gamma}\right)\) gehört auch \(B(i\infty)\), und gerade dieser Bereich ist der Anschauung besonders leicht zugänglich. Ziehen wir zur reellen Axe zwei Parallele durch \(\omega = i\) bez. \(\omega = \varrho\), so verläuft die Begrenzung dieses Bereiches, wie in \Go{de-fig-1-059}{Figur 59} zur Anschauung gebracht ist, zwischen diesen beiden Parallelen. Sie ist gebildet durch eine unendliche Kette von Kreisbogen, welche sämtlich die durch \(\omega = i\) gezogene Horizontalgerade berühren und dann zu beiden Seiten des jeweiligen Berührungspunktes bis zu der durch \(\varrho\) hindurchlaufenden Horizontalgeraden sich erstrecken, welche letztere sie unter dem Winkel \(\frac{\pi}{6}\) erreichen.

\Figure{1-059}{Fig.~59.}
Vermöge der bekannten Sätze über die Kreisverwandtschaft erfahren wir hieraus sofort die Gestalt eines beliebigen Bereiches \(B\left(\frac{\alpha}{\gamma}\right)\). Wir ziehen zwei die reelle Axe in \(\omega = \frac{\alpha}{\gamma}\) berührende Kreise, den ersten durch \(\frac{\alpha i + \beta}{\gamma i + \delta}\), den zweiten durch \(\frac{\alpha\varrho + \beta}{\gamma\varrho + \delta}\). Wir entwerfen sodann eine Kette von Kreisbogen, welche durchgehends zwischen jenen beiden Kreisen gelegen sind. Den ersten sollen alle diese Bogen berühren, den zweiten sollen sie immer unter dem Winkel \(\frac{\pi}{6}\) erreichen. Das System dieser consecutiven Kreisbogen ist völlig bestimmt, wenn \NFolio{I}{236}wir etwa noch für einen ersten unter ihnen den Punkt \(\frac{\alpha i + \beta}{\gamma i + \delta}\) als Berührungspunkt mit dem kleineren unter jenen beiden Kreisen angeben. Der Bereich bietet sonach den hier in \Go{de-fig-1-060}{Fig. 60} angedeuteten Anblick dar\Fn{Diese \Go{de-fig-1-060}{Figur 60} ist übrigens nur schematisch zu verstehen; es wird z. B. im allgemeinen nicht eintreten, dass die Seite eines dem Bereiche \(B\left(\frac{\alpha}{\gamma}\right)\) angehörenden Elementardreiecks geradlinig ausfällt.}.

\Figure{1-060}{Fig.~60.}
Möge man sich jetzt auf geradliniger Bahn dem Punkte \(\omega = \frac{\alpha}{\gamma}\) von der positiven Halbebene aus annähern, und zwar zunächst senkrecht gegen die reelle Axe. Diese Bahn wird nur eine \emph{endliche} Zahl von Elementardreiecken durchziehen; denn sie wird sich alsbald in demjenigen Dreiecke von \(B\left(\frac{\alpha}{\gamma}\right)\) befinden, dessen beide von \(\frac{\alpha}{\gamma}\) auslaufenden Grenzen einander ihre convexe Seite zukehren. Erreicht unsere Bahn die reelle Axe unter endlichem, jedoch nicht rechtem Winkel, so wird sie stets vor Erreichung des Zieles \emph{unendlich viele} Dreiecke durchziehen. \emph{Aber sie wird nach Durchlaufung einer endlichen Zahl von Dreiecken in \(B\left(\frac{\alpha}{\gamma}\right)\) hineinführen und alsbald nur noch Dreiecke dieses Bereiches, diese dann freilich in unendlicher Zahl durchlaufen.} Ähnliche Verhältnisse treten ein, wenn wir uns dem Punkte \(\omega = \frac{\alpha}{\gamma}\) auf krummliniger Bahn nähern, die unter endlichem Winkel auf die reelle Axe auftrifft. Ja, wir können sogar annehmen, dass unsere Bahn am Ziele die reelle Axe berührt. \emph{Wenn nur dortselbst} \NFolio{I}{237}\emph{der Krümmungsradius unserer Bahn kleiner ist als der Radius jenes obigen Kreises durch \(\frac{\alpha}{\gamma}\)} und \emph{\(\frac{\alpha i + \beta}{\gamma i + \delta}\), so werden wir immer nach Durchlaufung einer endlichen Zahl von Dreiecken weiterhin durchaus im Bereiche \(B\left(\frac{\alpha}{\gamma}\right)\) verbleiben.}

Nach diesem Versuche, die Lagenverhältnisse der vom Fixpunkt \(\frac{\alpha}{\gamma}\) einer parabolischen Substitution \(V\) ausstrahlenden Dreiecke zu erklären, möge man der Ebenenbewegung gedenken, durch welche wir diese Substitution \(V\) deuteten. Der Bereich \(B\left(\frac{\alpha}{\gamma}\right)\) wird dabei in sich übergeführt, indem seine Dreiecke ohne ihre Reihenfolge zu ändern eine „Verschiebung“ innerhalb des Bereiches nach der einen oder anderen Richtung erfahren (wobei sich das einzelne Dreieck, wenn wir auf seine Dimensionen achten wollen, ersichtlich dehnen oder zusammenziehen wird). Alle von \(\omega = \frac{\alpha}{\gamma}\) ausgehenden Seiten dieser Dreiecke fungieren dabei als Niveaulinien von \(V\), und indem wir sie über \(B\left(\frac{\alpha}{\gamma}\right)\) hinaus verlängern, gewinnen wir eine Anschauung davon, wie die ausserhalb \(B\left(\frac{\alpha}{\gamma}\right)\) gelegenen Dreiecke in einander übergehen. Da sieht man vor allem, wie bei öfter wiederholter Anwendung von \(V\) aus der einen der beiden Spitzen, mit denen sich die positive Halbebene zwischen dem Bereiche \(B\left(\frac{\alpha}{\gamma}\right)\) und der reellen Axe an \(\omega = \frac{\alpha}{\gamma}\) herandrängt, unaufhörlich neue Dreiecke hervorquellen, während die bislang vorhandenen Dreiecke auf die andere Spitze zu gedrängt werden und in dieser versiegen. Immer werden dabei die übrigen Bereiche \(B\left(\frac{\alpha'}{\gamma'}\right)\) in einander ungeteilt übergehen, d. h. ohne dass der einzelne etwa zerstückt würde. In jenen beiden unendlich schmal auslaufenden Spitzen zwischen \(B\left(\frac{\alpha}{\gamma}\right)\) und der reellen Axe sind also noch unbegrenzt viele Bereiche \(B\left(\frac{\alpha'}{\gamma'}\right)\) enthalten, wie sehr wir uns auch in diesen Spitzen dem Punkte \(\frac{\alpha}{\gamma}\) genähert haben mögen. Dies stimmt durchaus mit jener Vorstellung von der Modulteilung überein, wie sie schon im vorigen Abschnitt gewonnen wurde.

Nun endlich möge man auch eine \emph{hyperbolische} Modulsubstitution \(V\) in Betracht ziehen, deren beide Fixpunkte, wie wir wissen, reell und irrational sind. Aber wie beschaffen auch ein irrationaler reeller Punkt \(\omega_0\) sein mag, nähern wir uns demselben aus der positiven Halbebene \NFolio{I}{238}auf einer Bahn, die etwa gegen die reelle Axe senkrecht gerichtet oder unter endlichem Winkel geneigt ist, so wird diese immer \emph{unendlich viele Bereiche \(B\left(\frac{\alpha}{\gamma}\right)\)} durchziehen, ehe sie zum Ziele \(\omega_0\) kommt. Fort und fort werden übrigens die durchzogenen Bereiche \(B\left(\frac{\alpha}{\gamma}\right)\) kleiner und kleiner werden, und es werden also die hierbei in Betracht kommenden rationalen Werte \(\frac{\alpha}{\gamma}\) sich dem Werte nach mehr und mehr dem irrationalen Zahlwerte \(\omega_0\) annähern, der aber für endlich bleibende Zahlen \(\alpha\) und \(\gamma\) nie vollständig erreicht wird.

Die Bahncurven einer hyperbolischen Substitution \(V\) ziehen nun gerade in der hier gemeinten Weise an die beiden irrationalen Fixpunkte hinan (nämlich so, dass sie die reelle Axe unter endlichem Winkel schneiden). Da wird also die Modulteilung unter Anwendung von \(V\) derart in sich transformiert werden, dass der einzelne Bereich \(B\left(\frac{\alpha}{\gamma}\right)\) in der Kette derjenigen Bereiche \(B\) verschoben wird, welche in eben skizzierter Weise mit ihm auf die nämliche Bahncurve aufgereiht sind. Es ist dabei keineswegs gesagt, dass \(B\left(\frac{\alpha}{\gamma}\right)\) durch einmalige Anwendung von \(V\) etwa in den nächstfolgenden Bereich \(B\left(\frac{\alpha'}{\gamma'}\right)\) dieser Reihe übergeht; \(B\left(\frac{\alpha}{\gamma}\right)\) könnte gleich in den 2\textsuperscript{ten}, 3\textsuperscript{ten}, sagen wir gleich in den \(\nu^{\text{ten}}\) übergehen. Nur ist dabei \(\nu\) eine \emph{endliche} Zahl; denn zwischen der ersten und neuen Lage von \(B\left(\frac{\alpha}{\gamma}\right)\) findet sich doch nur eine endliche Zahl von Elementardreiecken vor. Aber freilich müssen wir bei all diesen Betrachtungen sehr betonen, dass die in Rede stehende Bahncurve dem „Innern“ der positiven Halbebene angehören soll. Leicht sieht man nämlich, dass die gemeinte Zahl \(\nu\) für die nämliche Substitution grösser und grösser wird, je mehr sich die herausgegriffene Bahncurve in ihrem Gesamtverlaufe der reellen Axe annähert. Auf die beiden Bahncurven, welche von den Stücken der reellen Axe gebildet werden, die durch die beiden Fixpunkte von \(V\) begrenzt sind\Fn{Die eine von diesen beiden Bahncurven zieht durch den Punkt \(\omega = \infty\), wo sie jedoch als zusammenhängend zu denken ist; man übertrage sich die Figur auf die complexe \(\omega\)-Kugel.}, findet unsere Überlegung keine Anwendung. Die hiermit besprochenen Verhältnisse gewinnen übrigens, wie wir hier voraus bemerken, unter Zugrundelegung der zur reellen Axe orthogonalen Bahncurve von \(V\) im folgenden Kapitel eine wichtige Anwendung auf die Theorie der ganzzahligen quadratischen Formen.

\NFolio{I}{239}\SecHead{\SecMark{1-2-2-s12}{§ 12. Projection der Modulfigur in eine geradlinige Dreiecksfigur}}{§ 12.}{Projection der Modulfigur in eine geradlinige Dreiecksfigur.}
Zum Schlusse besprechen wir noch eine merkwürdige Projection der Modulteilung, die wir allerdings weiterhin nicht gebrauchen werden, die aber wegen ihrer innigen Beziehung zur synthetischen Geometrie besonders bemerkenswert ist. Man beziehe in irgend welcher nicht näher zu specificierenden Weise die \(\omega\)-Ebene stereographisch auf eine Kugeloberfläche, wobei irgend ein Kugelkreis \(K\) Träger der reellen Werte \(\omega\) wird. \(K\) zerlegt die ganze Kugelfläche in zwei Kugelcalotten, von denen die eine der positiven \(\omega\)-Halbebene entspricht. Diese Calotte wird der Modulteilung entsprechend eine Überdeckung mit unendlich vielen Kreisbogendreiecken tragen, deren Seiten von Kreislinien gebildet werden, welche auf \(K\) orthogonal stehen.

Wir denken uns jetzt alle diese Dreiecksseiten, welche die Symmetriekreise der Modulteilung lieferten, auf der Kugeloberfläche durch bezügliche Ebenen zum Ausschnitt gebracht. Da der durch die einzelne solche Ebene auf der Kugel ausgeschnittene Kreis zu \(K\) orthogonal verläuft, so geht diese Ebene durch den Pol \(P\), welcher der zu \(K\) gehörenden Ebene bezüglich der Kugel zugeordnet ist. Die Gesamtheit der Ebenen, welche den Symmetriekreisen der Modulteilung solchergestalt entsprechen, gehört also dem Ebenenbündel durch \(P\) an. Dabei entspricht dem einzelnen Elementardreieck der positiven \(\omega\)-Halbebene ersichtlich eine dreiseitige Ecke, welche von drei Ebenen unseres Ebenenbündels eingegrenzt wird. Alle diese dreiseitigen Ecken schliessen sich gerade glatt an einander und erfüllen vollständig das Innere des zum Kugelkreis \(K\) gehörenden vom Punkte \(P\) ausgehenden Tangentenkegels, indem sie sich gegen dessen Mantel hin allenthalben unendlich dicht zusammendrängen.

Bringen wir nun unser System dreiseitiger Ecken mit einer beliebigen Ebene \(E\) zum Durchschnitt, die jedoch \(P\) nicht enthalten soll. Diese wird dann den eben gemeinten Tangentenkegel in einem Kegelschnitt durchschneiden, und wir wollen insbesondere, der Einfachheit halber, \(E\) so gelegt denken, dass dieser eine Ellipse werde. Jede dreiseitige Ecke bildet dann im ebenen Durchschnitt \emph{ein geradliniges Dreieck, und die Gesamtheit dieser den Elementardreiecken der positiven Halbebene eindeutig zugeordneten geradlinigen Dreiecke bedeckt das Innere jener Ellipse vollständig und ohne Lücke.} Wir denken uns die geradlinigen \NFolio{I}{240}Dreiecke, wie in \Go{de-fig-1-061}{Fig. 61} angedeutet, wechselweise schraffiert, wobei die schraffierten Dreiecke im Ellipseninneren den schraffierten Dreiecken der \(\omega\)-Halbebene zugewiesen sein sollen. Damit haben wir die neue Form der Dreiecksteilung gewonnen, um die es sich handeln sollte.

\Figure{1-061}{Fig.~61.}
Nun ist die Sachlage die, dass wir für eine independente Erzeugung unserer neuen Figur auf Grund weniger Sätze der projectiven Geometrie eine überaus elegante Constructionsregel besitzen. Wir erinnern zuvörderst daran, dass man in der Geometrie verschiedene Kegelschnitte unter sich, sowie auch Kegelschnitte auf gerade Punktreihen projectiv zu beziehen pflegt. In zwei solchen auf einander projectiv bezogenen Gebilden entsprechen dann insbesondere stets vier harmonischen Punkten des einen wieder vier ebensolche Punkte des anderen. Dabei ist die Beziehung völlig festgelegt, wenn wir drei Punkten des einen Gebildes nach Willkür drei Punkte des anderen zuordnen.

Nun liegt zwischen der reellen \(\omega\)-Axe und der Ellipse (\Go{de-fig-1-061}{Fig. 61}) durch Vermittlung des Kreises \(K\) eine eindeutige Beziehung vor. Man erkennt diese Zuordnung sofort als eine projective, \emph{so dass insbesondere vier harmonischen Punkten auf der reellen \(\omega\)-Axe ein gleichfalls harmonisches Punktquadrupel auf der Ellipse entspricht.} Darüber hinaus beachte man, dass die in Rede stehende projective Beziehung erst dadurch eindeutig festgelegt ist, dass man drei Punkten der reellen \(\omega\)-Axe nach Willkür drei Punkte der Ellipse zuordnet. In der That enthält unsere oben vollzogene Projection so viele willkürliche Elemente, dass wir nicht nur unsere Ellipse beliebig annehmen mögen, sondern dann noch drei reellen Punkten \(\omega\) drei Punkte der Ellipse willkürlich zuweisen können.

In diesem Sinne sind hierneben in \Go{de-fig-1-062}{Fig. 62} drei Punkte der Ellipse den Punkten \(\omega = 0\), 1, \(\infty\) zugeordnet und nach diesen \(\omega\)-Werten benannt. Demnächst fixieren wir in der \(\omega\)-Halbebene die drei durch
\[\begin{gathered} x = 0, x = 1, \\ \left(x - \frac{1}{2}\right)^2 + y^2 = \frac{1}{4} \end{gathered}\]
dargestellten Symmetriekreise, von denen der erste die Punkte \(\omega = 0\) und \(\omega = \infty\), der zweite die Punkte \(\omega = \infty\) und \(\omega = 1\), der dritte endlich \(\omega = 1\) und \(\omega = 0\) verbindet. Diese drei Symmetriekreise \NFolio{I}{241}werden in der Ellipse die geraden Verbindungslinien der drei markierten Punkte ergeben. Das aus sechs Elementardreiecken bestehende Kreisbogendreieck mit den Ecken \(\omega = 0\), 1, \(\infty\), wie es von jenen drei Symmetrielinien eingegrenzt wird, giebt uns also in der Ebene \(E\) das geradlinige Dreieck mit den drei \(\omega = 0\), 1, \(\infty\) entsprechenden Punkten der Ellipse als Ecken.

\Figure{1-062}{Fig.~62.}
Nach dem Symmetriegesetz lagern wir nun in der \(\omega\)-Ebene um jenes Kreisbogendreieck mit den Ecken \(\omega = 0\), 1, \(\infty\) drei neue benachbarte Dreiecke, die dann jeweils auch aus sechs Elementardreiecken bestehen. Wir richten auf irgend eines dieser drei Dreiecke unsere Aufmerksamkeit. Dasselbe hat mit dem ursprünglichen Dreieck zwei Ecken gemein; \emph{aber die dritte Ecke des neuen Dreiecks ist von der dritten des ursprünglichen durch die beiden gemeinsamen Ecken harmonisch getrennt}, wie das im Symmetriegesetz begründet liegt. Wollen wir jetzt diese Verhältnisse auf das eine schon gezeichnete geradlinige Dreieck der \Go{de-fig-1-062}{Fig. 62} übertragen, so entspringt aus der projectiven Beziehung der reellen \(\omega\)-Axe auf die Ellipse der nachfolgende Satz: Neben das erste Dreieck, das die \(\omega = 0\), 1, \(\infty\) entsprechenden Punkte der Ellipse zu Ecken hat, lagern sich drei neue. \emph{Das einzelne von ihnen hat mit dem ersten zwei Ecken gemein, während seine dritte Ecke von der dritten Ecke des ersten Dreiecks durch die gemeinsamen Eckpunkte auf der Ellipse harmonisch getrennt ist.}

Für die Construction des vierten harmonischen Punktes auf der Ellipse ziehen wir nun eine sehr bekannte Regel heran und benennen dabei die Punkte der Ellipse geradezu nach den bezüglichen reellen \(\omega\)-Werten. Man ziehe in den drei Punkten 0, 1, \(\infty\) der Ellipse die drei Tangenten, welche ein der Ellipse umschriebenes Dreieck bilden. In diesem verbinde man jede Ecke mit dem Berührungspunkte der gegenüberliegenden Seite durch eine Gerade. \emph{Diese drei Geraden schneiden dann auf der Ellipse die drei den Werten \(\omega = -1\), \(\frac{1}{2}\), \(2\) entsprechenden Punkte aus und liefern in ihnen die neuen Ecken für die dem ersten benachbarten Dreiecke. Aber zugleich werden diese drei Geraden die Unterteilung jenes ersten Dreiecks in seine sechs Elementardreiecke ergeben;} denn sie entsprechen ersichtlich denjenigen Symmetriekreisen der \(\omega\)-Halbebene, welche dort das Analoge leisten.

Wir haben diese Verhältnisse in \Go{de-fig-1-062}{Fig. 62} veranschaulicht, und man überzeuge sich nun an der Hand dieser Figur, dass die Construction, wie wir sie eben für das Dreieck mit den Ecken 0, 1, \(\infty\) ausführten, jetzt aufs neue Anwendung gestattet auf die neu hinzugekommenen benachbarten Dreiecke. Da werden wir z. B. für das Dreieck mit den Ecken \NFolio{I}{242}0, \(\frac{1}{2}\), 1 das entsprechende umschriebene Dreieck vollständig zeichnen und nun wieder die Ecken dieses Dreiecks mit den gegenüberliegenden Berührungspunkten seiner Seiten durch Gerade verbinden. So werden wir neben den beiden neuen benachbarten Dreiecken zugleich die Unterteilung des jetzt betrachteten in seine sechs Elementardreiecke gewinnen. Es ist ersichtlich, wie diese Constructionsregel immer wieder aufs neue ihre Anwendung findet. Letzten Endes werden wir das ganze Innere der Ellipse einfach und lückenlos mit lauter geradlinigen Dreiecken überdeckt haben, welche sich gegen die Ellipse selbst allenthalben in unendlichen Schaaren herandrängen. Dies ist dann eine mit dem Lineal allein construierbare Figur, welche der Modulteilung der \(\omega\)-Halbebene genau entspricht und statt ihrer z. B. auch für zahlentheoretische Zwecke mit besonderem Vorteil benutzt werden kann\Fn{Ich habe diese Figur (an die sich eine Menge weiterer geometrischer Bemerkungen anknüpfen) in meinen Vorlesungen von 1877 an wiederholt zur Sprache gebracht, weil dieselbe auch unter rein synthetischen Gesichtspunkten sehr bemerkenswert ist. Sie giebt uns nämlich das übersichtlichste Bild für die constructive Erledigung der in der synthetischen Geometrie fundamentalen Aufgabe, ein einförmiges Grundgebilde (hier unsere Ellipse) dadurch mit unendlich vielen Elementen zu überdecken, dass man zu drei willkürlich gegebenen Elementen desselben immer wieder das vierte harmonische construiert. Im Herbst 1873 hatte ich mit dem verstorbenen \Name{Clifford} eine lebhafte Unterhaltung darüber, dass man es als Aufgabe der modernen Mathematik betrachten müsse, die uns überkommenen, getrennt neben einander stehenden mathematischen Disciplinen in lebendige Wechselwirkung zu setzen; wir kamen überein, dass dies für synthetische Geometrie und Zahlentheorie am schwierigsten sein möchte. \emph{Die Figur \((62)\) des Textes stellt diese Verbindung her.} Man wolle in dieser Hinsicht insbesondere die zahlentheoretischen Entwicklungen des folgenden Kapitels vergleichen. \NPar \Name{Klein}.}.

\clearpage
\UnitStart{1-2-3}{3}{II, 3. Von den ganzzahligen binären quadratischen Formen und der Gleichberechtigung der Modulsubstitutionen}{4}
\NFolio{I}{243}\ChapNo{Drittes Kapitel.}\ChapTitle{Von den ganzzahligen binären quadratischen Formen und der Gleichberechtigung der Modulsubstitutionen.}
Fanden wir soeben die Modulteilung der \(\omega\)-Halbebene in innigster Beziehung zur synthetischen Geometrie stehend, so soll in diesem Kapitel deren zahlentheoretische Bedeutung durch Eingehen auf ein besonderes Kapitel der Zahlentheorie näher entwickelt werden. Es soll sich um die ganzzahligen binären quadratischen Formen handeln und insbesondere um ihre Äquivalenz und Reduction. Ohnedies ist dieser Excurs erforderlich für die weitere Einzelbetrachtung der aus den Modulsubstitutionen gebildeten cyclischen Gruppen, deren Untersuchung wir im ersten Kapitel unterbrachen.

Übrigens sind im Verlaufe dieses Kapitels unter Modulsubstitutionen schlechtweg immer nur die Operationen erster Art verstanden. Dreieck sagen wir demnach kurz, wo statt dessen genauer Doppeldreieck stehen sollte, und äquivalente Punkte sind immer homologe Punkte zweier Doppeldreiecke. Es wäre keineswegs unmöglich, auch die Operationen zweiter Art der erweiterten Modulgruppe heranzuzuziehen\Sic{k041}. Doch berühren wir dieselben nur an einer einzigen Stelle unter dem Texte nebenher.

\SecHead{\SecMark{1-2-3-s1}{§ 1. Benennung der quadratischen Formen}}{§ 1.}{Benennung der quadratischen Formen\Fn{Man vgl. hier überall den vierten Abschnitt in \Name{Dirichlet}, \emph{Vorlesungen über Zahlentheorie}, herausgegeben und mit Zusätzen versehen von \Name{Dedekind} (dritte Auflage, Braunschweig 1879).}.}
Man ist in der Zahlentheorie gewohnt, die binäre quadratische Form im Anschluss an Gauss in der Gestalt:
\[ax^2 + 2bxy + cy^2 \tag{1}\]
zu fixieren. Von den drei ganzen Zahlen \(a\), \(2b\), \(c\) ist also die mittlere von vornherein als gerade angenommen, eine Festsetzung, von der wir \NFolio{I}{244}nur ganz beiläufig einmal abweichen werden. Als abgekürzte Bezeichnung für die quadratische Form (1) brauchen wir fortan diese:
\[(a, b, c).\]

Die ganze Zahl \(b^2 - ac\) bezeichnet man als \emph{Determinante der quadratischen Form:}
\[D = b^2 - ac. \tag{2}\]

Bei den weiterhin zu besprechenden Problemen ist der Wert der Determinante für die einzelne quadratische Form von grösster Wichtigkeit. Ist die Determinante eine positive Quadratzahl einschliesslich der Null, so lässt sich die Form (1) in zwei Linearfactoren mit rationalen numerischen Coefficienten spalten. Solche Formen bleiben hier ganz ausser Betracht. Die übrigen Formen teilen wir je nach dem Vorzeichen von \(D\) in quadratische Formen von \emph{positiver} und solche von \emph{negativer Determinante} ein. Bei diesen letzteren müssen ersichtlich der erste und dritte Coefficient \(a\) und \(c\) das gleiche Vorzeichen tragen. Je nachdem dieses das positive oder negative ist, spricht man in diesem Falle von einer \emph{positiven bez. negativen Form.}

Endlich bezeichnet man die grösste ganze Zahl \(\sigma\), welche \(a\), \(2b\) und \(c\) zugleich teilt, \emph{als Teiler der quadratischen Form \((a, b, c)\).}

Nachdem wir so an die wichtigsten in der Theorie der quadratischen Formen gebräuchlichen Benennungen erinnert haben, wenden wir uns jetzt sogleich zur Betrachtung des ersten Hauptproblems dieser Theorie, desjenigen von der Äquivalenz der quadratischen Formen.

\SecHead{\SecMark{1-2-3-s2}{§ 2. Von der Äquivalenz der quadratischen Formen}}{§ 2.}{Von der Äquivalenz der quadratischen Formen.}
Wir fassen hier das Äquivalenzproblem der Formen nicht in der allgemeinsten Gestalt, sondern sogleich derart specialisiert, wie es weiterhin gebraucht wird. Es seien \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) vier ganze Zahlen der Determinante 1:
\[\alpha\delta - \beta\gamma = 1,\]
so schreiben wir
\[x' = \alpha x + \beta y, \quad y' = \gamma x + \delta y\]
und führen an Stelle der \(x\), \(y\) die \(x'\), \(y'\) in eine vorliegende quadratische Form ein. Es entspringt dergestalt die Gleichung
\[ax^2 + 2bxy + cy^2 = a'x'^2 + 2b'x'y' + c'y'^2,\]
wobei sich die \(a'\), \(b'\), \(c'\) ohne Mühe durch die \(a\), \(b\), \(c\) und die Substitutionscoefficienten \(\alpha\), \(\beta\), \(\gamma\)\Sic{k042} darstellen lassen. Die beiden Formen
\[(a, b, c), \quad (a', b', c')\]
tragen alsdann den Namen \emph{äquivalenter Formen}, und es entspringt das \NFolio{I}{245}Problem, die Formenäquivalenz der näheren Untersuchung zu unterziehen.

Die Substitution \(x'=-x\), \(y'=-y\) lässt jegliche Form unverändert, und also führen auch die beiden Substitutionen
\[x'=\alpha x+\beta y, \quad y'=\gamma x+\delta y\]
und
\[x'=-\alpha x-\beta y, \quad y'=-\gamma x-\delta y\]
die einzelne Form in die nämliche neue über. Das hat ersichtlich zur Folge, \emph{dass wir gerade unsere nicht-homogenen Modulsubstitutionen}
\[\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}, \quad \alpha\delta-\beta\gamma=1 \tag{1}\]
\emph{als diejenigen Substitutionen ansprechen können, welche die quadratischen Formen in äquivalente überführen.} Dieser Auffassungsweise werden wir dann dadurch Rechnung tragen, dass wir statt der Zahlen \(x\), \(y\) deren Quotienten \(\omega=x:y\) einführen und dementsprechend unsere einzelne quadratische Form \((a, b, c)\) auch wohl in der Gestalt
\[a\omega^2+2b\omega+c\]
schreiben. Nur müssen wir dann jedesmal nach Ausführung einer Substitution (1) zur Entfernung des dabei sich einstellenden Nenners mit \((\gamma\omega'-\alpha)^2\) multiplicieren.

Nachdem wir so Fühlung mit dem vorigen Kapitel gewonnen haben, machen wir noch kurz auf die Thatsache aufmerksam, \emph{dass äquivalente Formen stets die gleiche Determinante besitzen;} es entspricht dieser Satz der in der Algebra wohlbekannten Invarianteneigenschaft der Discriminante quadratischer Formen.

Wir geben nun gleich die beiden Probleme an, um deren Auflösung es sich in der Lehre von der Äquivalenz der Formen zunächst handelt. Liegen zwei Formen \emph{derselben} Determinante vor, so gilt es erstlich zu entscheiden, \emph{ob sie äquivalent sind oder nicht.} Trifft Äquivalenz zu, so reiht sich dem das zweite Problem an: \emph{Alle Substitutionen}
\[\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\]
\emph{anzugeben, welche die eine Form in die andere überführen.}

Bei der Beantwortung dieser Fragen zeigen die Formen positiver Determinante ein ganz anderes Verhalten als diejenigen von negativer. In jeder Beziehung einfacher gestaltet sich die Untersuchung der letzteren; mit ihnen werden wir also beginnen. Wir sprechen dabei ausschliesslich von positiven Formen dieser Art, da für negative genau die nämlichen Sätze gelten. Gehen diese Formen doch aus den ersteren einfach durch Multiplication mit \(-1\) hervor.

\NFolio{I}{246}\SecHead{\SecMark{1-2-3-s3}{§ 3. Repräsentation der Formen negativer Determinante und Reduction derselben}}{§ 3.}{Repräsentation der Formen negativer Determinante und Reduction derselben.}
Die positive quadratische Form \((a, b, c)\) habe die negative Determinante \(D=b^2-ac\). Bei der weiteren Betrachtung dieser Form sollen die Variabelen derselben als unbeschränkt veränderlich angesehen werden, und es darf dementsprechend \(\omega\) in
\[a\omega^2+2b\omega+c\]
auch beliebige complexe Werte annehmen. Von dieser Erlaubnis machen wir Gebrauch, indem wir die Wurzeln der Gleichung:
\[a\omega^2+2b\omega+c=0\]
in die Betrachtung einführen. Es sind die beiden conjugiert complexen \(\omega\)-Werte:
\[\omega=\frac{-b\pm\sqrt{D}}{a}.\]

Durch die Lage eines dieser Punkte, etwa des in der positiven Halbebene gelegenen und übrigens durch den Wert der Determinante ist die in Rede stehende Form eindeutig bestimmt. Jener complexe Wert \(\omega\) ist nämlich Wurzel einer eindeutig bestimmten quadratischen Gleichung mit reellen Coefficienten:
\[\omega^2+2\lambda\omega+\mu=0.\]
Unsere fragliche Form muss also notwendig in der Gestalt
\[\varkappa\omega^2+2\varkappa\lambda\omega+\varkappa\mu\]
enthalten sein. Da sie aber positiv ist und die Determinante \(D\) besitzt, so ist \(\varkappa\) notwendig dem \emph{positiven} Werte gleich:
\[\varkappa=\sqrt{\frac{-D}{\mu-\lambda^2}}.\]

Wir haben somit das Recht, \emph{eine beliebige Form der Determinante \(D\) durch den Punkt der positiven Halbebene:}
\[\omega=\frac{-b+\sqrt{D}}{a}\]
\emph{zu repräsentieren.} Vermöge dieser Repräsentation besitzen wir in der Modulteilung der \(\omega\)-Halbebene ein überaus bequemes Hilfsmittel, die für die Formen negativer Determinante aufgeworfenen Probleme zu lösen, bez. die seit lange in der Zahlentheorie bekannte Lösung derselben durch Mittel der Anschauung zu versinnlichen. Wir führen das erstlich für die Frage nach der Äquivalenz zweier Formen weiter aus.

Wir verabreden zunächst: \emph{Gehört der eine hier in Betracht kommende, die Form \((a, b, c)\) repräsentierende Punkt \(\omega\) dem Ausgangsdreiecke an,} \NFolio{I}{247}\emph{so nennen wir diese Form „reduciert“.} Unsere Theorie der Modulteilung giebt dann sofort den Satz: \emph{Jede Form ist mit einer und nur einer reducierten Form äquivalent.} Denn der Begriff der Formäquivalenz deckt sich vermöge der eingeführten Repräsentation der Formen bei gegebener negativer Determinante völlig mit dem Begriff der Äquivalenz, wie wir ihn für die Punkte der \(\omega\)-Halbebene oben definiert haben.

Die Frage, wann zwei Formen gleicher Determinante \((a, b, c)\) und \((a', b', c')\) äquivalent sind, erledigt sich nun so: Man suche diejenigen beiden Substitutionen
\[V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}, \quad V'(\omega)=\frac{\alpha'\omega+\beta'}{\gamma'\omega+\delta'},\]
welche bez. die Punkte
\[\omega=\frac{-b+\sqrt{D}}{a}, \quad \omega'=\frac{-b'+\sqrt{D}}{a'}\]
in das Ausgangsdreieck verlegen. \emph{Findet es sich, dass die Punkte nach geschehener Verlegung coincidieren, so sind die Formen äquivalent. Zugleich entspringt in}
\[\omega'=V'^{-1}V(\omega)\]
\emph{thatsächlich eine Substitution, welche die eine Form in die andere überführt.}

Es ist nur eine andere Ausdrucksweise dieses Resultats, wenn wir dasselbe im gewöhnlichen Sprachgebrauch der Zahlentheorie so fassen: Man gehe von den gegebenen Formen \emph{zu den reducierten,} mit denen sie bez. äquivalent sind. \emph{Diese letzteren müssen identisch sein, falls Äquivalenz der gegebenen Formen stattfinden soll.}

\SecHead{\SecMark{1-2-3-s4}{§ 4. Zahl der Substitutionen, welche die Äquivalenz zweier Formen mit D<0 vermitteln}}{§ 4.}{Zahl der Substitutionen, welche die Äquivalenz zweier Formen mit \(D<0\) vermitteln.}
Auch die zweite unter unseren Fragen, nämlich die nach der Zahl der Substitutionen, welche die gegebene Form in eine mit ihr äquivalente überführen, beantwortet sich sofort auf Grund des \Go{de-1-2-2-s4}{§ 4} im vorigen Kapitel. Zwei Formen \((a, b, c)\) und \((a', b'\ c')\)\Sic{k345} nennen wir mit einander \(m\)-fach äquivalent, wenn es im ganzen \(m\) verschiedene Substitutionen (1) \Go{de-1-2-3-s2}{§ 2} giebt, welche etwa die erste in die zweite überführen. Die beiden repräsentierenden Punkte
\[\omega=\frac{-b+\sqrt{D}}{a}, \quad \omega'=\frac{-b'+\sqrt{D}}{a'},\]
werden dann im Sinne des vorigen Kapitels gleichfalls \(m\)-fach äquivalent sein. Daher das Resultat: \emph{Sind die Werte \(\omega\), \(\omega'\) entweder mit \(i\) oder \(\varrho\) äquivalent, so giebt es zwei bez. drei verschiedene Substitutionen, welche \((a, b, c)\) in \((a', b', c')\) überführen; in allen übrigen Fällen aber nur eine einzige.}

\NFolio{I}{248}Wollen wir uns insbesondere noch die reducierten Formen ansehen, die zu den Ausnahmefällen zweifacher bez. dreifacher Äquivalenz gehören. Im ersten Falle \emph{muss \(\omega=i\) der repräsentierende Punkt sein und also die Form diese sein:}
\[a\omega^2+a=(a, 0, a),\]
so dass die Determinante ein negatives Quadrat ist. Im anderen Falle \emph{mit dem repräsentierenden Punkte \(\varrho\) ist die Gestalt der Form:}
\[2b\omega^2+2b\omega+2b=(2b, b, 2b),\]
und also ist die Determinante ein negatives dreifaches Quadrat.

Im allgemeinen wird, dem Gesagten zufolge, eine Form nur durch die identische Substitution \(\omega'=\omega\) in sich transformiert, in den Ausnahmefällen durch zwei bez. drei Substitutionen, die eine cyclische Gruppe bilden. So geht ersichtlich \((a, 0, a)\) ausser bei der Identität \(\omega'=\omega\) noch bei der Substitution
\[T(\omega)=-\frac{1}{\omega}\]
in sich über, desgleichen die Form \((2b, b, 2b)\) noch bei den beiden Substitutionen:
\[U(\omega)=\frac{\omega+1}{-\omega}, \quad U^2(\omega)=\frac{-1}{\omega+1}.\]

\SecHead{\SecMark{1-2-3-s5}{§ 5. Äusseres Kennzeichen reducierter Formen. Endlichkeit der Classenanzahl}}{§ 5.}{Äusseres Kennzeichen reducierter Formen. Endlichkeit der Classenanzahl.}
Man kann es leicht einer gegebenen Form an den Werten ihrer Coefficienten \(a\), \(b\), \(c\) ansehen, ob sie reduciert ist oder nicht. Soll in der That:
\[ax^2+2bxy+cy^2\]
reduciert sein, so muss
\[\omega=\frac{-b+i\sqrt{-D}}{a} \tag{1}\]
dem Ausgangsdreiecke (\Go{de-fig-1-063}{Fig. 63}) angehören. Der reelle Teil dieses \(\omega\)-Wertes muss also, wie wir noch einmal aus der Figur ablesen, der Ungleichung genügen:
\[-\frac{1}{2}\leqq-\frac{b}{a}<\frac{1}{2},\]
welche in geordnete Form übergeführt so lautet:
\[-a<2b\leqq a.\]

\Figure{1-063}{Fig.~63.}
Andrerseits darf der absolute Betrag von (1) nicht unter die Einheit herabsinken, so dass noch hinzukommt:
\NFolio{I}{249}\[\left(-\frac{b}{a}\right)^2+\left(\frac{\sqrt{-D}}{a}\right)^2\geqq 1,\]
welche Ungleichung wir infolge der Eigenschaft unserer Form als einer \emph{positiven} sofort zusammenziehen in:
\[c\geqq a.\]

Eine weitere Bemerkung erheischt nur noch der Fall \(c=a\), also derjenige einer Form
\[ax^2+2bxy+ay^2.\]
Diese Form wird durch die Operation \(T\) übergeführt in
\[ax^2-2bxy+ay^2,\]
und von beiden ist infolge unserer früheren Verabredung über die Zugehörigkeit der Randpunkte zum Ausgangsdreieck nur die mit nicht-negativem zweiten Gliede reduciert. Zusammenfassend gilt also: \emph{Eine quadratische Form \((a, b, c)\) heisst reduciert, falls:}
\[-a<2b\leqq a, \quad a\leqq c\]
\emph{ist, bez. wenn für \(a=c\) ausserdem noch die folgende Bedingung zutrifft:}
\[b\geqq 0\FnM.\]\FnT{Jetzt überblickt man nun auch, auf welchem Wege man von der Theorie der quadratischen Formen aus zum Fundamentalbereich der Modulgruppe vordringen konnte, wie wir schon oben bei der ersten Erwähnung des Wortes Fundamentalbereich historisch anführten (cf. p. 185). In der That darf man annehmen, dass diese eben jetzt erhaltenen rein zahlentheoretischen Bedingungen für die reducierten Formen, welche in dieser Gestalt längst in der Zahlentheorie im Gebrauch sind, für \Name{Dedekind} den nächsten Ausgangspunkt bildeten, von welchem aus derselbe vermöge geometrischer Deutung dieser Bedingungen den Bereich gewann, den wir als Fundamentalbereich der Modulgruppe benennen. --- An dieser Stelle gedenken wir nun auch der erweiterten Modulgruppe. Da ist die Sachlage einfach die, dass zwei Formen, die im Sinne des zahlentheoretischen Sprachgebrauchs \emph{uneigentlich} äquivalent heissen, durch zwei Punkte der positiven \(\omega\)-Halbebene repräsentiert werden, welche homolog in zwei \emph{ungleichartigen} Elementardreiecken der Modulteilung sind und also mit einander durch eine Modulsubstitution zweiter Art correspondieren. Liegt im speciellen der repräsentierende Punkt einer Form auf einem Kreise der Modulteilung, so wird diese Form sich selbst sowohl eigentlich wie uneigentlich äquivalent sein. Hierher gehören insbesondere die sogenannten ambigen Formen; der repräsentierende Punkt einer solchen liegt auf einer verticalen Geraden der Modulteilung.}

Diese Ungleichungen werden uns jetzt leicht zur Kenntnis eines weiteren wichtigen Satzes aus der Theorie der quadratischen Formen verhelfen. Es ist, wie man sieht, für eine reducierte Form:
\[b^2-D=ac\geqq a^2\geqq 4b^2,\]
woraus folgt:
\[-\frac{1}{3}D\geqq b^2.\]

\NFolio{I}{250}Trifft das Gleichheitszeichen zu, so kann \(b\) nur positiv sein. Verstehen wir deshalb unter der nachfolgenden Quadratwurzel deren positiven Wert, so ist
\[-\sqrt{-\frac{1}{3}D}<b\leqq\sqrt{-\frac{1}{3}D}.\]

Bei vorgeschriebenem \(D\) ist deshalb für \(b\) nur eine \emph{endliche} Reihe von Werten zugänglich. Für gewähltes \(b\) ist dann weiter:
\[b^2-D=ac,\]
und da die links stehende bestimmte Zahl nur auf eine \emph{endliche} Anzahl von Weisen in zwei Factoren \(a\), \(c\) zerlegt werden kann, die sich überdies durch die Forderung \(0<a\leqq c\) noch weiter reduciert, so ist für gegebenes \(D\) die Zahl der möglichen reducierten Formen eine beschränkte.

In der Regel spricht man diesen Satz in etwas anderer Form aus. Man vereint nämlich alle mit einander äquivalenten quadratischen Formen in eine \emph{Classe von Formen.} Jede Classe enthält dann nur eine reducierte Form und der gerade gefundene Satz lässt sich so aussprechen: \emph{Die Anzahl der Classen quadratischer Formen von gegebener negativer Determinante ist jederzeit \Sp{endlich}}\Fn{In den noch im letzten Abschnitt des näheren namhaft zu machenden Arbeiten von \Name{Gierster} und \Name{Hurwitz} über Relationen zwischen den Classenanzahlen quadratischer Formen negativer Determinante finden die voraufgehenden Erörterungen nicht unmittelbar Anwendung. Dortselbst konnte nämlich die Annahme eines ausschliesslich geraden zweiten Coefficienten der Formen zweckmässiger Weise nicht aufrecht erhalten werden; derselbe kann daselbst jeden ganzzahligen Wert annehmen, eine Bestimmung, die übrigens auch sonst vielfach im Gebrauch ist. Die in den gemeinten Arbeiten von Gierster und Hurwitz gebrauchte Bezeichnungsweise ist \(Px^2+Qxy+Ry^2=(P, Q, R)\), wobei als Determinante dieser Form \(D=-\Delta=Q^2-4PR\) zu bezeichnen ist. Alle soeben im Texte gegebenen Entwicklungen lassen sich selbstverständlich ohne Mühe übertragen. Die als positiv angenommene quadratische Form \((P, Q, R)\) wird durch \(\omega=\frac{-Q+i\sqrt{\Delta}}{2P}\) repräsentiert. Das Kennzeichen einer reducierten Form ist \(-P<Q\leqq P\), \(P\leqq R\), wozu noch für \(P=R\) als dritte Bedingung \(Q\geqq 0\) kommt. Daraus bestimmt man für reducierte Formen leicht \(-\sqrt{\frac{\Delta}{3}}<Q\leqq\sqrt{\frac{\Delta}{3}}\) und beweist ganz ähnlich wie im Texte die Endlichkeit der Classenanzahl für gegebene negative Determinante \(-\Delta\).}.

\SecHead{\SecMark{1-2-3-s6}{§ 6. Repräsentation der Formen positiver Determinante}}{§ 6.}{Repräsentation der Formen positiver Determinante\Fn{Die Verwendung der Modulteilung für die Theorie der quadratischen Formen positiver Determinante geschah zuerst durch \Name{Stephen Smith} in der Arbeit „\emph{Sur les équations modulaires}“, welche, 1874 geschrieben und zunächst der Pariser Akademie vorgelegt, späterhin in den Atti della Accademia Reale dei Lincei Bd. I (1877) Aufnahme fand. Der Raum für die reducierten Formen ist dort freilich nicht wie im Texte fixiert, vielmehr hat er die Gestalt desjenigen Bereiches, den wir sehr bald als Fundamentalbereich der Congruenzgruppe 2\textsuperscript{ter} Stufe kennen lernen werden (cf. Fig. 67, p. 276). Dadurch ist unmittelbarer Anschluss an \Name{Gauss}' Behandlungsweise der Formen von positiver Determinante erreicht, wobei dann freilich die Äquivalenz gegenüber den Entwicklungen des Textes eine Einschränkung erfährt, von der wir erst im folgenden Kapitel des genaueren handeln. Die Darstellung des Textes wurde in der Hauptsache von \Name{Klein} in seiner Vorlesung vom Sommer 1879 gegeben.}.}
Um vieles schwieriger gestaltet sich die Durchführung einer entsprechenden Theorie für die Formen positiver nicht-quadratischer Determinante \NFolio{I}{251}\(D\). Wir suchen hier von vornherein nach einer zweckmässigen Art, die einzelne solche Form \((a, b, c)\) geometrisch zu repräsentieren. Die Gleichung
\[a\omega^2+2b\omega+c=0\]
wird nunmehr befriedigt durch die beiden reellen irrationalen Werte:
\[\omega_1=\frac{-b+\sqrt{D}}{a}, \quad \omega_2=\frac{-b-\sqrt{D}}{a}.\]
Unter der Bestimmung, \(\sqrt{D}\) stets positiv zu nehmen, nennen wir \(\omega_1\) die erste, \(\omega_2\) die zweite Wurzel. Die hier gewählte Bezeichnung \(\omega_1\), \(\omega_2\), die übrigens nur vorübergehend in Betracht kommt, wird man wohl kaum mit derjenigen der Periode des elliptischen Integrals erster Gattung verwechseln. Nunmehr verbinden wir \(\omega_1\) und \(\omega_2\) durch einen der positiven \(\omega\)-Halbebene angehörenden Halbkreis, dessen Gleichung also diese ist:
\[a(x^2+y^2)+2bx+c=0, \quad (\omega=x+iy).\]
\emph{Dieser Kreis zusammen mit dem Zahlwert von \(D\) mag uns die Form \((a, b, c)\) repräsentieren.} Aber diese Repräsentation ist noch eine zweideutige, indem durch den einzelnen derartigen Halbkreis und den zugehörigen Wert von \(D\) gleichzeitig noch die beiden Formen \((a, b, c)\) und \((-a, -b, -c)\) repräsentiert sind. Demgemäss wollen wir uns den Halbkreis mit einem Pfeile versehen denken, \emph{der von der ersten Wurzel zur zweiten hinführt.} Je nachdem dann der Pfeil nach rechts oder links weist, ist der erste Coefficient \(a\) der Form negativ oder positiv.

Nebenbei merken wir hier noch den Satz an, \emph{dass bei Übergang zu einer äquivalenten Form die erste Wurzel \(\omega_1\) jedesmal wieder in die erste \(\omega_1'\) der äquivalenten Form übergeht.} In der That, wendet man auf \((a, b, c)\) die Substitution
\[V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\]
an, so geht die erste Wurzel \(\omega_1\) der gegebenen Form über in
\NFolio{I}{252}\[\omega_1'=\frac{-b'+\sqrt{D}}{a'},\]
wobei \(\sqrt{D}\) nach wie vor positiv zu nehmen ist. Bei Ausführung der Substitution \(V\) geht also nicht nur der die erste Form repräsentierende Halbkreis in den zur zweiten Form gehörigen über, sondern die Pfeilrichtung des ersten Kreises giebt, der Transformation mit unterworfen, für den zweiten Kreis die richtige Pfeilrichtung ab.

\SecHead{\SecMark{1-2-3-s7}{§ 7. Erster Ansatz zur Transformation einer Form positiver Determinante in sich}}{§ 7.}{Erster Ansatz zur Transformation einer Form positiver Determinante in sich.}
Die erste Frage, welche uns in das Studium der Äquivalenz von Formen positiver Determinante einführen soll, ist diese: \emph{Giebt es Modulsubstitutionen, welche die Form \((a, b, c)\) in sich transformieren?} Sicherlich wird eine derartige Substitution die beiden Punkte \(\omega_1\), \(\omega_2\) an ihrer Stelle lassen; denn eine Permutation derselben ist nach dem Schlusssatze des vorigen Paragraphen ausgeschlossen, da doch der erste Coefficient \(a\) der Form nicht das Zeichen wechseln, sondern erhalten bleiben soll.

Soll es nun Substitutionen geben, welche die irrationalen Punkte \(\omega_1\), \(\omega_2\) an ihrer Stelle lassen, so müssen dieselben \emph{hyperbolische sein, die dann insgesamt eine cyclische Gruppe hyperbolischer Substitutionen bilden werden.} Greifen wir irgend eine dieser fraglichen Substitutionen
\[V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\]
heraus und untersuchen die Möglichkeit, sie von der quadratischen Form \((a, b, c)\) aus wirklich zu erreichen.

Wir werden davon ausgehen müssen, dass die Gleichungen
\[\begin{gathered} a\omega^2+2b\omega+c=0, \\ \gamma\omega^2+(\delta-\alpha)\omega-\beta=0, \end{gathered}\]
von denen die zweite die Fixpunkte der in Rede stehenden Substitution \(V\) bestimmt, dieselben Wurzeln haben sollen, und dass also ihre linken Seiten bis auf einen constanten Factor übereinstimmen müssen. Sei jetzt \((a, b, c)\) eine Form vom Teiler \(\sigma\), so haben wir anzusetzen:
\[\begin{aligned} &\sigma\gamma &&=au, \\ &\sigma(\delta-\alpha) &&=2bu, \\ &\sigma\beta &&=-cu, \end{aligned} \tag{1}\]
unter \(u\) eine bestimmte ganze Zahl verstanden. Überdies wollen wir noch die jedenfalls gerade ganze Zahl \(\sigma(\alpha+\delta)\) mit \(2t\) bezeichnen. Wir berechnen uns dann noch für \(\alpha\) und \(\delta\) einzeln:
\NFolio{I}{253}\[\sigma\alpha=t-bu, \quad \sigma\delta=t+bu. \tag{2}\]
Es ist hiernach:
\[\sigma^2(\alpha\delta-\beta\gamma)=\sigma^2=t^2-Du^2,\]
\emph{und also sind \(t\) und \(u\) zwei ganze Zahlen, die der Gleichung:}
\[\frac{t^2-Du^2}{\sigma^2}=1 \tag{3}\]
\emph{genügen.}

Sind \(t\) und \(u\) umgekehrt irgend zwei dieser Gleichung genügende Zahlen, so können wir uns auf Grund obiger Formeln aus diesen \(t\) und \(u\) im Verein mit \(a\), \(2b\), \(c\) vier Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) einer gesuchten hyperbolischen Substitution herstellen. Unsere Frage nach der Möglichkeit der Transformation von \((a, b, c)\) in sich ist sonach auf die andere \emph{nach der Auflösbarkeit der Gleichung} (3) zurückgeführt.

\SecHead{\SecMark{1-2-3-s8}{§ 8. Bericht über die Pell'sche Gleichung}}{§ 8.}{Bericht über die Pell'sche Gleichung.}
Die letztgefundene Gleichung
\[\frac{t^2-Du^2}{\sigma^2}=1 \tag{1}\]
wird nach dem englischen Mathematiker Pell als die \emph{Pell'sche Gleichung} benannt. Sie lässt für \(t\) und \(u\) jedenfalls die triviale Lösung \(t=\pm\sigma\), \(u=0\) zu. Inzwischen ist es eine Hauptleistung von \Name{Lagrange} in der Theorie der Zahlen, nachgewiesen zu haben, \emph{dass auch hierüber hinaus die Pell'sche Gleichung für \(D>0\) noch durch weitere Zahlenpaare \(t\), \(u\) befriedigt werden kann, die beide von Null verschieden sind.} Indem wir den Beweis der Existenz derartiger Lösungen aufschieben (um ihn in \Go{de-1-2-3-s13}{§ 13} zu bringen), gehen wir zuvörderst gleich zur Nutzanwendung dieses Lagrange'schen Satzes für die sonstige Theorie der Pell'schen Gleichung, sowie dann weiter für unsere die quadratischen Formen positiver Determinante betreffenden Fragen.

Wir wollen dabei \(t\) sowohl wie \(u\) positiv annehmen; denn die vier Lösungen \(\pm t\), \(\pm u\) sind kaum wesentlich verschieden. Giebt es mehrere derartige positive Lösungen, so sei eine zweite \(t'\), \(u'\), eine dritte \(t''\), \(u''\) u. s. w. Wir bilden dann unter positiv genommener Quadratwurzel \(\sqrt{D}\) das nachfolgende Product:
\[\left(\frac{t+u\sqrt{D}}{\sigma}\right)^{\alpha}\cdot\left(\frac{t'+u'\sqrt{D}}{\sigma}\right)^{\alpha'}\cdot\left(\frac{t''+u''\sqrt{D}}{\sigma}\right)^{\alpha''}\cdots, \tag{2}\]
in welches wir beliebig viele unserer Lösungen in beliebigen Multiplicitäten \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\) zusammengefasst denken. Durch elementare Rechnung lässt sich dies Product wieder auf die Form:
\NFolio{I}{254}\[\frac{t^{(\nu)}+u^{(\nu)}\sqrt{D}}{\sigma}\]
bringen, und nun behaupten wir, \emph{dass die übrigens positiven Zahlen \(t^{(\nu)}\), \(u^{(\nu)}\) gleichfalls wieder eine Lösung von \((1)\) darstellen.} In der That haben wir die beiden Gleichungen:
\[\left(\frac{t\pm u\sqrt{D}}{\sigma}\right)^{\alpha}\cdot\left(\frac{t'\pm u'\sqrt{D}}{\sigma}\right)^{\alpha'}\cdots=\frac{t^{(\nu)}\pm u^{(\nu)}\sqrt{D}}{\sigma},\]
(wobei wir einmal die oberen, das zweite Mal die unteren Zeichen nehmen). Das Product dieser beiden Gleichungen liefert direct:
\[1=\frac{{t^{(\nu)}}^2-D{u^{(\nu)}}^2}{\sigma^2}.\]

Je grösser \(t\), um so grösser muss offenbar auch das zugehörige \(u\) sein, welches mit \(t\) zusammen (1) löst. Man kann demnach von einer \emph{kleinsten positiven Lösung der Pell'schen Gleichung} sprechen, die durch \(T\), \(U\) bezeichnet sein möge. Wir nehmen jetzt im Producte (2) für alle Factoren übereinstimmend diese kleinste Lösung \(T\), \(U\) und bilden dementsprechend die Potenz
\[\left(\frac{T+U\sqrt{D}}{\sigma}\right)^n=\frac{t_n+u_n\sqrt{D}}{\sigma}. \tag{3}\]

In \(t_n\), \(u_n\) ist so eine unendliche Menge positiver Lösungen der Pell'schen Gleichung gewonnen, \emph{ja geradezu deren Gesamtheit,} wie wir nun behaupten. Da nämlich die linke Seite der letzten Gleichung mit wachsendem \(n\) selbst unbegrenzt wächst, so müsste, falls noch eine neue Lösung \(t\), \(u\) hinzukommen sollte, \(\frac{t+u\sqrt{D}}{\sigma}\) dem Werte nach zwischen zwei auf einander folgenden Potenzen von \(\frac{T+U\sqrt{D}}{\sigma}\) gelegen sein:
\[\frac{t_n+u_n\sqrt{D}}{\sigma}<\frac{t+u\sqrt{D}}{\sigma}<\frac{t_n+u_n\sqrt{D}}{\sigma}\cdot\frac{T+U\sqrt{D}}{\sigma}.\]
Schreiben wir alsdann
\[\frac{t+u\sqrt{D}}{\sigma}\cdot\frac{t_n-u_n\sqrt{D}}{\sigma}=\frac{T_0+U_0\sqrt{D}}{\sigma},\]
so wäre:
\[1<\frac{T_0+U_0\sqrt{D}}{\sigma}<\frac{T+U\sqrt{D}}{\sigma},\]
d. h. es wäre nicht \(T\), \(U\), sondern \(T_0\), \(U_0\) die kleinste positive Lösung.

Es soll jetzt \(n\) in der Gleichung (3) auch 0 und negative ganze Zahlen durchlaufen. Ersichtlich ist
\NFolio{I}{255}\[\begin{aligned} &t_0=\sigma, &&u_0=0 \\ &t_{-n}=t_n, &&u_{-n}=-u_n. \end{aligned}\]

\emph{Für \(n=-\infty\cdots+\infty\) haben wir in den solcherweise definierten \(t_n\), \(u_n\) alle Lösungen der Pell'schen Gleichung, bei denen \(t_n\) nicht negativ ist.}

\SecHead{\SecMark{1-2-3-s9}{§ 9. Herstellung aller Substitutionen, die eine Form positiver Determinante in sich transformieren}}{§ 9.}{Herstellung aller Substitutionen, die eine Form positiver Determinante in sich transformieren.}
Gehen wir zurück auf die Darstellung der hyperbolischen Substitutionen, welche die Form von positiver Determinante \((a, b, c)\) in sich transformieren, durch die ganzzahligen Lösungen der Pell'schen Gleichung:
\[\begin{aligned} &\sigma\alpha=t-bu, &&\sigma\beta=-cu, \\ &\sigma\gamma=au, &&\sigma\delta=t+bu, \end{aligned} \tag{1}\]
so ist zuvörderst soviel deutlich, dass ein simultaner Zeichenwechsel von \(t\) und \(u\) einen eben solchen für \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) nach sich zieht und demnach nicht auf eine wesentlich verschiedene Substitution führt. Wir werden also \emph{alle} gesuchten Substitutionen erhalten, \emph{wenn wir nur die am Schluss des letzten Paragraphen vermerkten Lösungen zulassen.}

Sei nun neben der ersten in (1) verwendeten Lösung \(t\), \(u\) der Pell'schen Gleichung eine zweite durch \(t'\), \(u'\) gegeben, so entspreche ihr die Substitution \(\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\). Wie vorhin leiten wir aus den beiden in Rede stehenden Lösungen die dritte ab:
\[\frac{t+u\sqrt{D}}{\sigma}\cdot\frac{t'+u'\sqrt{D}}{\sigma}=\frac{t''+u''\sqrt{D}}{\sigma},\]
wobei explicite:
\[t''=\frac{tt'+Duu'}{\sigma}, \quad u''=\frac{tu'+t'u}{\sigma}\]
ist. Entspreche dieser dritten Lösung die hyperbolische Substitution \(\begin{pmatrix} \alpha'', & \beta'' \\ \gamma'', & \delta'' \end{pmatrix}\), so zeigt eine einfache Rechnung, \emph{dass diese dritte Substitution gerade durch Combination der beiden ersteren entsteht:}
\[\begin{pmatrix} \alpha'', & \beta'' \\ \gamma'', & \delta'' \end{pmatrix}=\begin{pmatrix} \alpha\alpha'+\beta\gamma', & \alpha\beta'+\beta\delta' \\ \gamma\alpha'+\delta\gamma', & \gamma\beta'+\delta\delta' \end{pmatrix}.\]
Nun sei insonderheit der kleinsten positiven Lösung \(T\), \(U\) die Substitution
\[V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\]
zugeordnet. Dann haben wir als hauptsächliches Resultat: \emph{Der Lösung \(t_n\), \(u_n\) entspricht die durch \(n\)-malige Wiederholung von \(\omega'=V(\omega)\) entspringende Substitution \(\omega'=V^n(\omega)\).} Die Zahl \(n\) durchläuft dabei alle \NFolio{I}{256}ganzzahligen (positiven, wie negativen) Werte, und insonderheit ist \(V^0=1\) die Identität.

Hiermit aber haben wir den für die Kenntnis der hyperbolischen Substitutionen fundamentalen Satz erhalten: \emph{Sind die irrationalen Punkte \(\omega_1\), \(\omega_2\) die Wurzeln einer ganzzahligen quadratischen Gleichung, so gehört zu diesen Punkten als Fixpunkten jedesmal eine cyclische Gruppe hyperbolischer Substitutionen.} Es erledigt sich damit auch unsere Frage nach der Äquivalenz einer Form positiver Determinante mit sich selbst: \emph{Eine Form \((a, b, c)\) mit \(D>0\) wird stets durch unendlich viele hyperbolische Substitutionen in sich transformiert, nämlich durch alle diejenigen, welche \(\omega_1\), \(\omega_2\) zu Fixpunkten haben. Zugleich erschöpft die cyclische Gruppe dieser Substitutionen die Gesamtheit derer, die \((a, b, c)\) in sich überführen.}

\SecHead{\SecMark{1-2-3-s10}{§ 10. Lage des eine Form positiver Determinante repräsentierenden Halbkreises in der ω-Halbebene}}{§ 10.}{Lage des eine Form positiver Determinante repräsentierenden Halbkreises in der \(\omega\)-Halbebene.}
Der Halbkreis, durch welchen wir in \Go{de-1-2-3-s6}{§ 6} eine vorliegende Form \((a, b, c)\) positiver Determinante repräsentierten, gehört als Bahncurve derjenigen cyclischen Gruppe hyperbolischer Substitutionen an, welche wir dieser Form soeben zugeordnet fanden. Erinnern wir uns jetzt an die Gestalt des Fundamentalbereichs dieser cyclischen Gruppe, wie wir ihn im ersten Kapitel fixierten, und denken insbesondere die \(\omega\)-Ebene den einzelnen Substitutionen der cyclischen Gruppe entsprechend in die unendlich vielen bezüglich unserer Gruppe äquivalenten ringförmigen Bereiche zerlegt, die sich gegen die Fixpunkte \(\omega_1\), \(\omega_2\) hin mehr und mehr zusammenzogen. Mit der \(\omega\)-Ebene wird auch der \((a, b, c)\) repräsentierende Halbkreis durch diese Bereiche in unendlich viele sich gegen \(\omega_1\) und \(\omega_2\) häufende Kreisbogenstücke zerlegt, die bezüglich der in Rede stehenden cyclischen Gruppe und \emph{also auch bezüglich der Modulgruppe äquivalent sind}\Fn{Man vergleiche die im ersten Kapitel (\Go{de-f-I-187}{p. 187}) für die hyperbolischen Substitutionen mitgeteilte Figur.}.

Denken wir uns jetzt die gesamte Modulteilung in der \(\omega\)-Halbebene aufgetragen und greifen einen einzelnen der Bogen heraus, in welche wir soeben den repräsentierenden Halbkreis zerlegt fanden. Wir können das Sachverhältnis so wählen, dass der Anfangspunkt dieses Bogens gerade auf der Grenze eines Doppeldreiecks liegt; \emph{alsdann wird der Bogen gerade eine bestimmte endliche Zahl von sagen wir \(\mu\) Doppeldreiecken durchsetzen.} In der That liegt er ja ganz im Innern der Halbebene, und sein Endpunkt ist mit dem Anfangspunkte äquivalent.

\NFolio{I}{257}Insgesamt wird nun der Halbkreis durch die Doppeldreiecke der Modulteilung in unendlich viele Kreisbogen zerschnitten, die sich gegen \(\omega_1\) und \(\omega_2\) häufen. Aber in der Reihe dieser Bogen ist, wie wir sahen, der \(n^{\text{te}}\) jedesmal mit dem \((n+\mu)^{\text{ten}}\) äquivalent. Wollen wir also alle diese unendlich vielen den einzelnen Doppeldreiecken angehörigen Bogen immer durch die gerade in Betracht kommenden Modulsubstitutionen in das Ausgangsdreieck verlegen, \emph{so wird dieses doch nur von \(\mu\) Bogen durchsetzt erscheinen,} deren einzelner dann freilich unendlich oft überdeckt gedacht werden muss.

Zur näheren Erläuterung knüpfen wir noch an die Vorstellungen in \Go{de-1-2-2-s11}{§ 11} des vorigen Kapitels an. Dort bezeichneten wir mit \(B\left(\frac{\alpha}{\gamma}\right)\) den Complex derjenigen Doppeldreiecke, die vom rationalen reellen Punkte \(\frac{\alpha}{\gamma}\) ausstrahlten. Nun wird sicher der \((a, b, c)\) repräsentierende Halbkreis unendlich viele solche Bereiche \(B\left(\frac{\alpha}{\gamma}\right)\) durchziehen, deren zugehörige Punkte \(\frac{\alpha}{\gamma}\) z. B. gegen \(\omega_1\) hin bald grösser bald kleiner als \(\omega_1\) sind und diesen Punkt in immer engere Grenzen einschliessen\Fn{Man vgl. insbesondere die Schlussbetrachtung in \Go{de-1-2-2-s11}{§ 11} des vorigen Kapitels.}. Aber das oben herausgegriffene \(\mu\) consecutive Doppeldreiecke durchsetzende Stück des Halbkreises durchzieht nur eine beschränkte Reihe von Bereichen, deren Anzahl in der That noch kleiner als \(\mu\) sein wird. In \Go{de-fig-1-064}{Fig. 64} ist schematisch der Fall dargestellt, dass unser Halbkreis den besonderen Bereich \(B(i\infty)\) durchsetzt. Man zählt dabei sofort ab, dass von den genannten \(\mu\) auf einander folgenden Doppeldreiecken fünf auf den Bereich \(B(i\infty)\) entfallen, und bewerkstelligt mühelos die Verlegung der fünf durch diese Doppeldreiecke auf unserem Halbkreise abgeschnittenen Bogen in das Ausgangsdreieck. Indem wir dies in \Go{de-fig-1-064}{Fig. 64} ausführen, ist nun auch leicht ersichtlich, \NFolio{I}{258}wie allgemein die \(\mu\) das Ausgangsdreieck durchsetzenden Bogen mit einander correspondieren. Denken wir sie in einer Reihe durchlaufen, wie sie vordem im Halbkreise auf einander folgten, so geht jedesmal der Endpunkt eines Bogens entweder durch die Substitution \(S\) bez. \(S^{-1}\) (die im Falle der \Go{de-fig-1-064}{Fig. 64} allein zur Verwendung kommt), oder durch \(T\) in den Anfangspunkt des folgenden über. Zwischen zwei auf einander folgenden Anwendungen von \(T\) kommt dabei \(S\) immer ein oder mehrere Male zur Verwendung. Anwendung von \(T\) bedeutet jedesmal, dass der \((a, b, c)\) repräsentierende Halbkreis an der gerade erreichten Stelle in einen neuen Bereich \(B\left(\frac{\alpha}{\gamma}\right)\) eintritt. Nachdem wir solchergestalt \((\mu-1)\) Male hinter einander \(S\) oder \(T\) zur Ausübung gebracht haben, werden wir beim \(\mu^{\text{ten}}\) Male gerade wieder zu dem Bogen zurückgeführt, von dem wir ausgingen. Unsere \(\mu\) das Ausgangsdreieck durchsetzenden Bogen bilden in diesem Sinne eine geschlossene Kette.

\Figure{1-064}{Fig.~64.}
Die Veranschaulichung dieser Verhältnisse wird sich jetzt als völlig ausreichend erweisen, um auch für die Formen positiver Determinante das Äquivalenzproblem zu erledigen.

\SecHead{\SecMark{1-2-3-s11}{§ 11. Von den reducierten Formen und ihren Perioden. Erledigung des Äquivalenzproblems}}{§ 11.}{Von den reducierten Formen und ihren Perioden. Erledigung des Äquivalenzproblems.}
Nach solchen Vorbereitungen gehen wir dazu über, von der Äquivalenz der Formen positiver Determinante zu handeln. Wir stellen auch hier wieder die Definition einer reducierten Form an die Spitze: \emph{Die Form \((a, b, c)\) positiver Determinante soll reduciert heissen, falls ihr repräsentierender Halbkreis das Ausgangsdreieck schneidet.} Wir nennen sie dabei eine \emph{Hauptreducierte,} falls der repräsentierende Halbkreis die untere kreisförmige Grenze des Ausgangsdreiecks schneidet, \emph{Nebenreducierte} im anderen Falle. (Cf. \Go{de-fig-1-065}{Fig. 65}.)

\Figure{1-065}{Fig.~65.}
Nun folgt sofort aus den vorausgeschickten Entwicklungen: \emph{Eine Form positiver Determinante \((a, b, c)\) ist im ganzen mit \(\mu\) verschiedenen reducierten Formen äquivalent,} wo \(\mu\) die mehrfach genannte endliche und von 0 verschiedene positive ganze Zahl der das Ausgangsdreieck durchsetzenden Bogen ist, in die auf oben bezeichnete Art der \((a, b, c)\) repräsentierende Halbkreis transformiert wird. In der That, mögen wir irgend eines von den durch den repräsentierenden \NFolio{I}{259}Halbkreis durchschnittenen Dreiecken herausgreifen, dem die Substitution \(V\) angehöre, und dann vermittelst der zu \(V\) inversen Substitution \(V^{-1}\) die Form \((a, b, c)\) bez. ihren Halbkreis transformieren; jedesmal entspringt auf dem Wege eine zu \((a, b, c)\) äquivalente reducierte Form.

Die \(\mu\) reducierten mit \((a, b, c)\) äquivalenten Formen lassen sich nun, wie die \(\mu\) Kreisbogen des Ausgangsdreiecks, in eine geschlossene Kette von \(\mu\) Gliedern an einander reihen, wobei jede folgende Form aus der vorhergehenden durch Ausübung von \(S\) oder \(T\) entsteht; zwischen zwei Anwendungen von \(T\) kommt dann die Substitution \(S\) stets ein oder mehrere Male zur Ausübung. Diese Reihe der \(\mu\) Formen nennt man \emph{eine Periode reducierter Formen. Die ganze Classe der mit \((a, b, c)\) äquivalenten Formen können wir dann auch durch die so erhaltene Formenperiode repräsentieren.}

Das erste Problem aus der Theorie der Äquivalenz für die Formen von positiver Determinante haben wir jetzt in folgender Weise zu beantworten: \emph{Sind zwei Formen \((a, b, c)\) und \((a', b', c')\) äquivalent, so müssen sie dieselbe Periode reducierter Formen besitzen.} Zugleich entspringt durch die beiderseitige Überführung von \((a, b, c)\) und \((a', b', c')\) in die reducierten Formen bei zutreffender Äquivalenz eine Substitution \(\omega'=V(\omega)\), welche \((a, b, c)\) in \((a', b', c')\) überführt. Durch Vereinigung von \(V\) mit den hyperbolischen Substitutionen, die \((a, b, c)\) in sich transformieren, entstehen alle übrigen Substitutionen, die gleichfalls \((a, b, c)\) in die mit ihr äquivalente Form \((a', b', c')\) transformieren. \emph{Damit ist das zweite Äquivalenzproblem von selbst mit erledigt.}

\SecHead{\SecMark{1-2-3-s12}{§ 12. Äusseres Kennzeichen reducierter Formen. Endlichkeit der Classenanzahl}}{§ 12.}{Äusseres Kennzeichen reducierter Formen. Endlichkeit der Classenanzahl.}
Soll der Halbkreis, der durch die Gleichung
\[a^2(x^2+y^2)+2abx+ac=0 \tag{1}\]
dargestellt wird und eine vorliegende Form \((a, b, c)\) repräsentiert, das Ausgangsdreieck durchsetzen, so muss wenigstens einer der beiden Punkte \(\omega=\varrho\), \(-\varrho^2\) in seinem Innern gelegen sein. Liegen beide darin, so ist die bezügliche Form \((a, b, c)\) Nebenreducierte; falls nur einer von beiden dem Innern dieses Kreises angehört, ist \((a, b, c)\) Hauptreducierte. Diese beiden Punkte \(\varrho\), \(-\varrho^2\) haben aber die Coordinaten
\[x=\mp\frac{1}{2}, \quad y=\frac{\sqrt{3}}{2}.\]
Indem wir diese Werte in die Kreisgleichung (1) einsetzen, finden wir, \emph{dass die Ungleichung}
\[a(a\pm b+c)<0\] \NFolio{I}{260}\emph{entweder für das eine der beiden fraglichen Zeichen oder für beide stattfinden muss, je nachdem \((a, b, c)\) Haupt- oder Nebenreducierte ist.}

Aus der gewonnenen Ungleichung ziehen wir im Verein mit:
\[D=b^2-ac\]
die neue:
\[a^2\pm ab+b^2<D.\]
Ist \(D\) gegeben, so sind die für reducierte Formen zulässigen Wertcombinationen \(a\), \(b\) an Zahl beschränkt. Da nun \(c\) mit \(a\), \(b\), \(D\) zugleich gegeben ist, so existiert für gegebene Determinante nur eine endliche Zahl reducierter Formen. Um so mehr wird \emph{die Anzahl der Classen äquivalenter Formen von positiver Determinante \(D\) eine endliche sein.}

\SecHead{\SecMark{1-2-3-s13}{§ 13. Existenzbeweis für die kleinste positive Lösung T, U der Pell'schen Gleichung}}{§ 13.}{Existenzbeweis für die kleinste positive Lösung \(T\), \(U\) der Pell'schen Gleichung.}
Wir haben oben (\Go{de-f-I-253}{p. 253}) vorab nur erst historisch mitgeteilt, dass die Lösbarkeit der Pell'schen Gleichung allgemein durch Lagrange bewiesen sei. Die vorangehenden Erörterungen können wir nun aber ausbeuten, um jetzt nachträglich in anschaulicher Weise die Existenz von Lösungen der Pell'schen Gleichung durch nicht-verschwindende \(t\), \(u\) darzuthun. Wir skizzieren den einzuschlagenden Gedankengang kurz in folgender Weise.

Bei gegebener Determinante \(D\) greife man als einfachste Form
\[(1, 0, -D)\]
auf, lehre ihre Deutung durch einen Kreis und gebe sodann Definition und äussere Kennzeichen der Reduciertheit, aus welchen letzteren insbesondere noch die Endlichkeit der Anzahl der Reducierten folgt.

Demnächst gehe man von der Form \((1, 0, -D)\) durch wiederholte Anwendung von \(S\) bez. \(T\) zu äquivalenten reducierten Formen und beginne so unter stetem Hinblick auf die Figur die Formenperiode zu bilden. Sie kann nur eine endliche Zahl von Formen umfassen, denn alle ihre Formen haben die gleiche Determinante \(D\) und sind reduciert. Somit werden wir in gekennzeichneter Weise etwa nach \(\mu\) berechneten Formen zur ersten \((1, 0, -D)\) zurückgeführt. Fassen wir nunmehr die bis dahin zur Verwendung gekommenen \(S\), \(T\) zu:
\[S^aTS^bT\cdots(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta} \tag{1}\]
zusammen, so haben wir eine offenbar von der Identität verschiedene Substitution erhalten, die \((1, 0, -D)\) in sich transformiert.

Jetzt bilde man wie in \Go{de-1-2-3-s7}{§ 7} die allgemeine Gestalt der Substitutionen, die unsere Form in sich transformieren. Die gefundene \NFolio{I}{261}Substitution (1) muss zu denselben gehören, und es wird sich also schreiben lassen:
\[\alpha=T, \quad \beta=DU, \quad \gamma=U, \quad \delta=T.\]
Die dadurch definierten ganzen und von Null verschiedenen Zahlen \(T\), \(U\) genügen wegen \(\alpha\delta-\beta\gamma=1\) der Bedingung:
\[T^2-DU^2=1.\]
\emph{Es ist demnach in \(T\), \(U\) eine Lösung der Pell'schen Gleichung \(t^2-Du^2=1\) gefunden,} und zwar, wie wir wissen, gerade die kleinste Lösung, aus der alle übrigen in oben gekennzeichneter Weise hergestellt werden.

Handelt es sich um die allgemeinere Gleichung
\[t^2-Du^2=\sigma^2\]
so gehe man von der für diesen Fall einfachsten Form \(\left(\sigma, 0, -\frac{D}{\sigma}\right)\) aus und lege Schritt für Schritt die nämliche Gedankenentwicklung zurück.

Hiermit ist die Betrachtung der Theorie der quadratischen Formen, soweit wir derselben hier nachgehen wollten, zum Abschlusse gekommen.

\SecHead{\SecMark{1-2-3-s14}{§ 14. Transformation der Modulsubstitutionen}}{§ 14.}{Transformation der Modulsubstitutionen.}
Hat sonach die Modulteilung der \(\omega\)-Halbebene für die Zahlentheorie schönste Bedeutung, so können wir nun umgekehrt diese letztere benutzen, um für die Modulsubstitutionen noch eine Reihe ergänzender Sätze aufzustellen. Wir bezeichnen durch
\[W(\omega)=\frac{a\omega+b}{c\omega+d}\]
eine beliebige lineare Substitution von \(\omega\), die also irgend welche nur der einen Bedingung \(ad-bc\gtrless 0\) genügende Coefficienten haben mag, während wir für die Modulsubstitutionen nach wie vor die Bezeichnung
\[V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\]
vorbehalten. Die zu \(W\) inverse Substitution schreiben wir:
\[W^{-1}(\omega)=\frac{+d\omega-b}{-c\omega+a}\]
und definieren nun eine neue Substitution \(V'\), indem wir folgende Combination der eben genannten Operationen bilden:
\[V'(\omega)=W^{-1}VW(\omega). \tag{1}\]

Man sagt dann, \emph{\(V'\) entstehe aus \(V\) durch Transformation vermöge der Operation \(W\)}\Fn{Cf. „Ikos.“ p. 6, 7, sowie \Go{de-f-I-232}{p. 232}--234.}. Das Merkwürdige dieser weiterhin sehr wichtigen \NFolio{I}{262}Massnahme ist, dass alle Substitutionen \(V'\), die durch Transformation vermittelst \emph{einer und derselben} Operation \(W\) aus der Gesamtheit der Modulsubstitutionen \(V\) entstehen, \emph{ihrerseits wie die \(V\) eine Gruppe bilden;} denn es ist:
\[W^{-1}V_1W\cdot W^{-1}V_2W=W^{-1}V_1V_2W.\]
Ordnet man der Substitution \(V_i\) der ursprünglichen Gruppe die aus ihr entspringende \(V_i'\) der „transformierten Gruppe“ zu, so lehrt die letzte Gleichung überdies noch, \emph{dass zwischen den beiderseitigen Gruppen das Verhältnis des holoedrischen Isomorphismus besteht.}

Der nächste Schritt zum Besonderen ist, dass wir nunmehr \(W(\omega)\) selbst als Modulsubstitution wählen. Dann ist auf Grund von (1) auch die transformierte Substitution \(V'\) eine Modulsubstitution. Dabei lehren die einfachsten Beispiele, \emph{dass \(V'\) im allgemeinen von \(V\) verschieden ist.} Immerhin ist doch, falls \(W\) Modulsubstitution ist, die eben gemeinte Gruppe der transformierten Substitutionen keine andere als die Modulgruppe selbst, \emph{und also ist dergestalt unsere Modulgruppe holoedrisch isomorph auf sich selbst bezogen.}

Es sind dies alles Begriffe, die in den folgenden Kapiteln eine besondere Wichtigkeit erlangen; hier verfolgen wir sie zuvörderst nur nach einer Richtung. \emph{Im Falle die transformierende Substitution \(W\) selbst eine Modulsubstitution erster Art ist, nennen wir die ursprüngliche und transformierte Modulsubstitution}
\[V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad V'=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\]
\emph{mit einander gleichberechtigt.} Leicht findet man dabei explicite:
\[\begin{aligned} &\alpha'=ad\alpha-ab\gamma+cd\beta-bc\delta, &&\beta'=bd\alpha+d^2\beta-b^2\gamma-bd\delta, \\ &\gamma'=-ac\alpha-c^2\beta+a^2\gamma+ac\delta, &&\delta'=-bc\alpha-cd\beta+ab\gamma+ad\delta. \end{aligned} \tag{2}\]

Hier bilden wir noch die Summe des ersten und vierten Coefficienten \(\alpha'\), \(\delta'\):
\[\alpha'+\delta'=(ad-bc)(\alpha+\delta)=\alpha+\delta.\]
\emph{Gleichberechtigte Substitutionen haben somit gleiche Summe des ersten und vierten Coefficienten.} Es kann demnach eine elliptische Substitution stets nur wieder mit einer ebensolchen der gleichen Periode gleichberechtigt sein; desgleichen kann eine parabolische Substitution nur mit einer parabolischen, eine hyperbolische nur mit einer hyperbolischen gleichberechtigt sein. In wie weit diese Sätze umkehrbar sind, soll nunmehr zum Schluss dieses Kapitels untersucht werden.

\NFolio{I}{263}\SecHead{\SecMark{1-2-3-s15}{§ 15. Gleichberechtigung im Falle elliptischer und parabolischer Substitutionen}}{§ 15.}{Gleichberechtigung im Falle elliptischer und parabolischer Substitutionen.}
Möge \(T'\) irgend eine elliptische Modulsubstitution der Periode zwei sein, um mit diesen zu beginnen, so gehört zu derselben als Fixpunkt der mit \(i\) äquivalente Punkt \(V(i)\). Alsdann tragen die beiden an diesen Punkt heranragenden Doppeldreiecke der Modulteilung auf Grund früherer Untersuchungen die Namen \(V\) und \(VT\), so dass
\[\omega=V(\omega''), \quad \omega'=VT(\omega'') \tag{1}\]
äquivalente Punkte dieser beiden Doppeldreiecke sind, wenn \(\omega''\) irgend ein Punkt im Ausgangsdreieck ist. Aus (1) folgt
\[\omega'=VTV^{-1}(\omega)\]
als Gleichung zwischen \(\omega'\) und \(\omega\). Aber nach der Voraussetzung war \(T'\) die Substitution, welche die beiden in Rede stehenden Dreiecke in einander überführt. Da wir nun \(\omega\) aufs leichteste so wählen können, dass \(\omega\) mit \(\omega'\) nur einfach äquivalent ist, so kommt als Darstellung von \(T'\):
\[T'=VTV^{-1}, \tag{2}\]
so dass \(T'\) aus \(T\) durch Transformation vermöge der Substitution \(V^{-1}\) entspringt. \emph{Sonach sind alle elliptischen Substitutionen der Periode zwei mit \(T\) und also alle unter einander gleichberechtigt.}

Die elliptischen Substitutionen der Periode drei zerfallen in zwei Gattungen, je nachdem der im Sinne von \Go{de-f-I-165}{p. 165} der einzelnen Substitution zugehörige Winkel \(\vartheta\) gleich \(\frac{2\pi}{3}\) oder \(\frac{4\pi}{3}\) ist; (den damals mit \(z_1\) bezeichneten Punkt denken wir dabei als den in der positiven Halbebene gelegenen Fixpunkt unserer Substitution). Zur ersten Gattung gehört insbesondere die Substitution \(U\), und wir zeigen jetzt mühelos, \emph{dass alle übrigen Substitutionen dieser Gattung mit \(U\) und also unter einander gleichberechtigt sind.} Sei in der That \(U'\) eine Substitution dieser Gattung, deren Fixpunkt \(V(\varrho)\) sein soll. Wie wir sahen, transformiert alsdann die Substitution \(U'\) das Dreieck \(V\) in das Dreieck \(VU\). Sind demnach \(\omega'\) und \(\omega\) zwei einfach äquivalente Punkte dieser beiden Dreiecke, so hat man neben einander die Gleichungen:
\[\omega'=U'(\omega), \quad \omega'=VUV^{-1}(\omega),\]
aus welchen \(U'=VUV^{-1}\), d. i. die Gleichberechtigung von \(U\) und \(U'\) entspringt.

In derselben Weise zeigt man, dass die in der zweiten Gattung vereinten elliptischen Substitutionen der Periode drei mit \(U^{-1}=U^2\) und also überhaupt unter einander gleichberechtigt sind. \emph{Aber eine Substitution aus der ersten dieser beiden Gattungen ist niemals mit einer} \NFolio{I}{264}\emph{solchen aus der zweiten Gattung gleichberechtigt.} Wir beweisen das hier durch Angabe eines bequemen arithmetischen Unterscheidungszeichens für unsere beiden in Rede stehenden Gattungen. Denken wir nämlich die Coefficienten einer hierher gehörigen Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) derart fixiert, dass \(\alpha+\delta=+1\) wird, \emph{so haben die Substitutionen der ersten Gattung ein positives \(\beta\) und negatives \(\gamma\), die Substitutionen der zweiten Gattung dagegen ein negatives \(\beta\) und ein positives \(\gamma\).} In der That ist die allgemeinste Form einer mit \(U=\begin{pmatrix} 1, & 1 \\ -1, & 0 \end{pmatrix}\) gleichberechtigten Substitution zufolge (2) \Go{de-1-2-3-s14}{§ 14}
\[\begin{pmatrix} ad+ab+cd, & b^2+bd+d^2 \\ -a^2-ac-c^2, & -ab-bc-cd \end{pmatrix},\]
welche wirklich als Summe des ersten und vierten Coefficienten \(+1\) und als zweiten Coefficienten eine positive, als dritten aber eine negative Zahl hat. Indem man sodann auch noch die mit \(U^2=\begin{pmatrix} 0, & -1 \\ 1, & 1 \end{pmatrix}\) gleichberechtigten Substitutionen in allgemeinster Form aufstellt, verificiert man mühelos unsere Behauptungen vollständig.

Statt hier übrigens an die früheren Sätze über die Benennung benachbarter Doppeldreiecke der Modulteilung anzuknüpfen, hätten wir auch rein arithmetisch verfahren und direct mit der besonderen Gestalt der elliptischen Substitutionen arbeiten können. Eine Überlegung dieser Art bringen wir jetzt bei den parabolischen Substitutionen in Anwendung\Fn{Umgekehrt könnte man wieder letztere durch eine mehr geometrisch gefasste Überlegung ersetzen.}.

Sei \(S'\) irgend eine besondere parabolische Substitution, so können wir dieselbe sogleich in der Gestalt anschreiben:
\[S'=\begin{pmatrix} \alpha, & \beta \\ \gamma, & 2-\alpha \end{pmatrix}.\]
Ihr Fixpunkt ist bei \(\omega=\frac{\alpha-1}{\gamma}\) gelegen. Möge dieser Bruch \(\frac{\alpha-1}{\gamma}\) auf seine kleinste Benennung gebracht
\[\frac{\alpha-1}{\gamma}=\frac{d}{-c}\]
lauten, so werden wir, unter \(\lambda\) eine gewisse ganze Zahl verstehend:
\[\alpha-1=\lambda d, \quad \gamma=-\lambda c\]
zu schreiben haben. \(S'\) nimmt so nach kurzer Rechnung die Gestalt an:
\NFolio{I}{265}\[S'=\begin{pmatrix} 1+\lambda d, & \frac{\lambda d^2}{c} \\ -\lambda c, & 1-\lambda d \end{pmatrix}.\]
Da \(\beta\) ganzzahlig ist, so muss \(\lambda\) durch \(c\) teilbar sein. Schreiben wir demgemäss \(\lambda=c\varkappa\), so ist
\[S'=\begin{pmatrix} 1+\varkappa cd, & \varkappa d^2 \\ -\varkappa c^2, & 1-\varkappa cd \end{pmatrix}.\]
Die hierbei auftretende ganze Zahl \(\varkappa\) nennen wir die \emph{Amplitude der parabolischen Substitution \(S'\)} und bezeichnen diese letztere genauer durch \(S_\varkappa'\). Schreiben wir dann kurz \(S_1'=S'\), so beweist eine leichte Rechnung, dass
\[S_\varkappa'=S'^\varkappa, \quad (\varkappa=-\infty\cdots+\infty)\]
ist. \emph{Wir haben also in den \(S_\varkappa'\) die Substitutionen derjenigen cyclischen Gruppe gewonnen, deren Erzeugende die Substitution \(S'\) der Amplitude \(1\) ist.}

Da \(c\) und \(d\) relativ prim sind, so können wir ihnen jetzt zwei weitere ganze Zahlen \(a\), \(b\) zugesellen, so dass:
\[ad-bc=1\]
wird. Vermöge der Substitution \(W\):
\[W=\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\]
transformieren wir sodann \(S'^\varkappa\) und finden nach kurzer Rechnung:
\[WS'^\varkappa W^{-1}=\begin{pmatrix} 1, & \varkappa \\ 0, & 1 \end{pmatrix}=S^\varkappa.\]
Leicht ergänzt man dieses Resultat zum Schlusssatz: \emph{Zwei parabolische Substitutionen sind stets und nur dann gleichberechtigt, wenn sie dieselbe Amplitude haben.}

\SecHead{\SecMark{1-2-3-s16}{§ 16. Gleichberechtigung hyperbolischer Substitutionen}}{§ 16.}{Gleichberechtigung hyperbolischer Substitutionen.}
Die elliptischen Substitutionen standen in engster Beziehung zu denjenigen quadratischen Formen, deren Determinante ein negatives einfaches bez. dreifaches Quadrat ist, und wir hätten für die parabolischen Substitutionen soeben in gleicher Weise die quadratischen Formen mit verschwindender Determinante heranziehen können. Jedenfalls werden wir nun aber die in Ansehung der hyperbolischen Substitutionen noch schwebenden Fragen durch Verwertung der früher für die quadratischen Formen positiver Determinante erhaltenen Sätze erledigen.

Sei eine cyclische Gruppe hyperbolischer Substitutionen gegeben, deren Erzeugende
\NFolio{I}{266}\[V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\]
ist. Die Fixpunkte derselben findet man durch Nullsetzen der quadratischen Form
\[2\gamma\omega^2+2(\delta-\alpha)\omega-2\beta. \tag{1}\]
Der repräsentierende Halbkreis dieser Form sei uns zugleich Repräsentant der Substitution \(V\). Wir merken uns überdies noch die Determinante der Form (1):
\[D=(\alpha+\delta)^2-4, \tag{2}\]
sowie ihren Teiler \(\sigma\).

Wir haben nun gesehen, wie man die Substitutionen \(V^n\) der cyclischen Gruppe durch die unendlich vielen Lösungen der Pell'schen Gleichung
\[t^2-Du^2=\sigma^2\]
herstellen kann. Insbesondere entsprang aus der kleinsten positiven Lösung \(T\), \(U\) die Substitution \(V\) selbst, aus \(t_n\) und \(u_n\) aber \(V^n\). Es war dabei
\[\frac{t_n+u_n\sqrt{D}}{\sigma}=\left(\frac{T+U\sqrt{D}}{\sigma}\right)^n,\]
und wenn wir den Exponenten \(n\) hierbei wieder die \emph{Amplitude} der Substitution \(V^n\) nennen, so kommt für dieselbe die Darstellung\Fn{Diese Darstellung steht insofern in engster Beziehung zu der früheren Schreibart der Substitutionen \Go{de-f-I-164}{p. 164}, als die dort mit \(k\) bezeichnete Zahl für die Substitution \(V^n\) gerade die Form \(k=\left(\frac{t_n+u_n\sqrt{D}}{\sigma}\right)^2\) annimmt.}:
\[n=\frac{\log\left(\frac{t_n+u_n\sqrt{D}}{\sigma}\right)}{\log\left(\frac{T+U\sqrt{D}}{\sigma}\right)}. \tag{3}\]

Wählen wir jetzt irgend eine Modulsubstitution \(W\) und transformieren durch dieselbe unsere cyclische Gruppe der hyperbolischen Substitutionen \(V^n\). Es entspringt dabei eine holoedrisch isomorphe cyclische Gruppe hyperbolischer Substitutionen, welche
\[V'(\omega)=W^{-1}VW(\omega) \tag{4}\]
zur Erzeugenden hat. Der besonderen Substitution \(V^n\) der Amplitude \(n\) ist dabei \(V'^n\) mit der gleichen Amplitude \(n\) zugeordnet, so dass wir jedenfalls fordern werden: \emph{Sollen zwei hyperbolische Substitutionen \NFolio{I}{267}gleichberechtigt sein, so müssen sie die gleiche Amplitude in ihren bezüglichen cyclischen Untergruppen haben}\Fn{Indessen bemerken wir noch nebenbei, dass es besondere hyperbolische Substitutionen giebt, die mit ihren inversen gleichberechtigt sind, wo dann der im Texte ausgesprochene Satz in sofort ersichtlicher Weise zu ergänzen sein würde. Im einzelnen solchen Fall geht der repräsentierende Halbkreis durch unendlich viele mit \(\omega=i\) äquivalente Punkte. Die bezüglichen quadratischen Formen sind solche, die mit Hauptreducierten der Gestalt \((a, b, -a)\) äquivalent sind. Offenbar wird also jede mögliche Zerlegung des Einzelwertes \(D\) in die Summe zweier Quadrate \(D=b^2+a^2\) auf Substitutionen dieser besonderen Art führen.}.

Inzwischen ist die so gefundene Bedingung für die Gleichberechtigung zweier Substitutionen \(V\), \(V'\) noch nicht hinreichend. Wir müssen vielmehr darüber hinaus noch beachten, dass die repräsentierenden Halbkreise der beiden Substitutionen
\[V(\omega)\text{ und }V'(\omega)=W^{-1}VW(\omega)\]
mit einander äquivalent sind, indem der eine in den anderen durch Ausführung der Substitution \(W^{-1}\) übergeht. Zum Beweise genügt es, wenn wir darthun, dass die Fixpunkte \(\omega_1\), \(\omega_2\) von \(V\) durch Ausübung von \(W^{-1}\) in diejenigen der anderen Substitution \(V'\) übergehen. Setzt man aber für \(\omega\) den Wert \(\omega_i'=W^{-1}(\omega_i)\), \((i=1, 2)\), so kommt
\[V'(\omega_i')=W^{-1}VWW^{-1}(\omega_i)=W^{-1}(\omega_i)=\omega_i',\]
und es ist also \(\omega_i'\) wirklich Fixpunkt von \(V'\). \emph{Gleichberechtigte hyperbolische Substitutionen \(V\), \(V'\) haben sonach äquivalente repräsentierende Kreise}\Fn{Entsprechend entnehmen wir aus der oben gegebenen Entwicklung den Satz: Gleichberechtigte elliptische oder parabolische Substitutionen haben äquivalente Fixpunkte.}.

Hierin erkennt man nun aber auch leicht die ausreichende Ergänzung der zunächst angegebenen Bedingung, so dass wir die Frage nach der Gleichberechtigung zweier hyperbolischen Substitutionen unter Verwertung des früher für die Äquivalenz der Formen positiver Determinante erhaltenen Hauptsatzes in folgender Art beantworten: Man untersuche vorab, ob die beiden Substitutionen gleiche Amplitude haben. Trifft dies zu, so transformiere man den die eine Substitution repräsentierenden Halbkreis in oben ausführlich erörterter Weise in die \(\mu\) das Ausgangsdreieck durchsetzenden Bogen und führe die nämliche Operation auch mit dem Halbkreise der anderen Substitution aus. \emph{Die beiden Substitutionen gleicher Amplitude sind dann und nur dann gleichberechtigt, wenn wir beide Male zu demselben System von Bogen geführt werden.}

\NFolio{I}{268}\SecHead{\SecMark{1-2-3-s17}{§ 17. Gleichberechtigung der in der Modulgruppe enthaltenen cyclischen Untergruppen}}{§ 17.}{Gleichberechtigung der in der Modulgruppe enthaltenen cyclischen Untergruppen.}
Endlich wollen wir zum Schluss den Begriff der Gleichberechtigung von einzelnen Substitutionen auf die cyclischen Gruppen ausdehnen, die in der Modulgruppe enthalten sind. Es liegt sehr nahe, dass wir zwei cyclische Untergruppen der Modulgruppe dann gleichberechtigt nennen werden, wenn sie sich aus zwei gleichberechtigten Modulsubstitutionen erzeugen lassen. Wenden wir diese Festsetzung zuvörderst auf die \emph{elliptischen} Modulsubstitutionen an, so entspringt der Satz: \emph{Alle cyclischen Untergruppen zweiter Ordnung und desgleichen auch alle cyclischen Untergruppen der dritten Ordnung sind gleichberechtigt.} Jene werden nämlich aus den elliptischen Modulsubstitutionen der Periode zwei, diese aus denjenigen der Periode drei erzeugt.

Benennen wir des weiteren eine cyclische Untergruppe der Modulgruppe als eine „umfassendste“, wenn sie nicht in einer noch umfassenderen gleichfalls der Modulgruppe angehörenden cyclischen Gruppe als Untergruppe enthalten ist, \emph{so werden alle umfassendsten cyclischen Untergruppen aus parabolischen Modulsubstitutionen mit einander gleichberechtigt sein}; denn ihre Erzeugenden sind die parabolischen Modulsubstitutionen der Amplitude 1. In der einzelnen solchen umfassendsten cyclischen Gruppe werden dann immer diejenigen Substitutionen wieder eine Untergruppe für sich bilden, deren Amplitude durch eine beliebig gewählte ganze Zahl teilbar ist, welche letztere dann die niederste bei den Substitutionen dieser Untergruppe eintretende Amplitude ist. Der allgemeine Satz ist dann der, \emph{dass je zwei cyclische Untergruppen parabolischer Modulsubstitutionen gleichberechtigt sind, wenn die niedersten in diesem Sinne für die beiden Gruppen in Betracht kommenden Amplituden einander gleich sind.}

Anders natürlich gestalten sich die Dinge für die aus \emph{hyperbolischen} Modulsubstitutionen bestehenden cyclischen Untergruppen. Bringen wir die gleichberechtigten Untergruppen dieser Art immer in eine Classe zusammen, \emph{so erhalten wir leicht ersichtlich noch eine unbegrenzte Mannigfaltigkeit solcher Classen,} auch wenn wir vorerst ganz allein von den umfassendsten hier in Betracht kommenden cyclischen Untergruppen handeln. Indem wir nämlich hier etwa nur primitive quadratische Formen zulassen, d. i. solche, bei denen \(a\), \(b\), \(c\) Zahlen ohne einen allen gemeinsamen Teiler sind, haben wir offenbar den Satz, dass die eben genannten Classen gleichberechtigter cyclischer Untergruppen den Classen primitiver quadratischer Formen positiver Determinante wechselweise eindeutig zugeordnet sind. Die Anzahl der letzteren Classen ist \NFolio{I}{269}aber schon deshalb unendlich gross, weil es unendlich viele positive ganzzahlige \(D\) giebt. Dass übrigens in zwei gleichberechtigten umfassendsten cyclischen Gruppen hyperbolischer Modulsubstitutionen wieder gleichberechtigte Untergruppen enthalten sind, folgert man leicht, wie vorhin bei den parabolischen Modulsubstitutionen\Fn{Eine besondere Stellung nehmen dann wieder die Classen derjenigen cyclischen Untergruppen ein, die durch gewisse Modulsubstitutionen der Periode zwei in sich transformiert werden. Es sind das die Classen, welche Operationen der Gestalt \(\begin{pmatrix} \alpha, & \beta \\ \beta, & \delta \end{pmatrix}\) enthalten, bez. deren entsprechende Formclassen reducierte Formen der Gestalt \((a, b, -a)\) besitzen.}.

\ShortRule
Die Betrachtungen der letzten Paragraphen haben die Untersuchung der in der Modulgruppe enthaltenen cyclischen Untergruppen soweit gefördert, wie wir sie hier überhaupt geben wollten. Nachdem wir damit nun schon einen Teil unseres gruppentheoretischen Problems zur Erledigung gebracht haben, ist es jetzt an uns, zur Betrachtung nichtcyclischer Untergruppen der Modulgruppe vorzugehen.

\clearpage
\UnitStart{1-2-4}{3}{II, 4. Besprechung einer besonderen in der Modulgruppe enthaltenen Untergruppe}{4}
\NFolio{I}{270}\ChapNo{Viertes Kapitel.}\ChapTitle{Besprechung einer besonderen in der Modulgruppe enthaltenen Untergruppe.}
In den drei voraufgehenden Kapiteln haben wir neben einer Reihe grundlegender Erörterungen unser gruppentheoretisches Grundproblem insoweit behandelt, dass wir uns über die cyclischen Untergruppen in der Modulgruppe unterrichteten. Nun aber bilden die cyclischen Untergruppen nur einen verschwindend kleinen Bruchteil aller der Modulgruppe angehörigen Untergruppen. Wollen wir also jetzt versuchen, uns auch über die nichtcyclischen Untergruppen zu orientieren. Dabei wird uns das auch oben bereits wichtige Hilfsmittel der Fundamentalbereiche von wesentlichstem Nutzen sein. Der Plan unserer Untersuchung ist der, dass wir zuvörderst eine besondere Untergruppe, die seit lange her bekannt ist, aufgreifen und an ihr alle diejenigen Begriffe erläutern, welche hernach bei der allgemeinen Untersuchung der Untergruppen massgeblich werden. Dieser besonderen Untergruppe ist das gegenwärtige Kapitel gewidmet.

\SecHead{\SecMark{1-2-4-s1}{§ 1. Definition der Untergruppen Γ' und Γ'}}{§ 1.}{Definition der Untergruppen \(\Gamma'\) und \(\overline{\Gamma}'\).}
Zwei besondere Modulsubstitutionen erster Art, die wir, wie auch bisher schon häufig, nur durch Angabe ihrer Coefficienten namhaft machen, seien:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad \begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}.\]
Durch Combination derselben entspringt die dritte:
\[\begin{pmatrix} \alpha'', & \beta'' \\ \gamma'', & \delta'' \end{pmatrix}=\begin{pmatrix} \alpha\alpha'+\beta\gamma', & \alpha\beta'+\beta\delta' \\ \gamma\alpha'+\delta\gamma', & \gamma\beta'+\delta\delta' \end{pmatrix}.\]
Trifft es sich, dass sowohl \(\beta\) wie \(\beta'\) gerade ist, so sieht man, dass auch \(\beta''\) eine gerade Zahl werden wird. Die Substitutionen mit geradem \(\beta\) geben also unter sich combiniert stets wieder solche, sie bilden eine Untergruppe der Modulgruppe. Auch gerade \(\gamma\), \(\gamma'\) haben ein gerades \(\gamma''\) im Gefolge, und wir können insbesondere zusammenfassend den Satz \NFolio{I}{271}aufstellen: \emph{Alle Modulsubstitutionen erster Art mit geraden zweiten und dritten Coefficienten \(\beta\), \(\gamma\) bilden für sich eine Gruppe, welche somit eine Untergruppe der Modulgruppe darstellt.} Die Coefficienten \(\alpha\), \(\delta\) der betreffenden Substitutionen sind natürlich ungerade.

Die so definierte Untergruppe ist es, deren Untersuchung das gegenwärtige Kapitel gewidmet sein soll. Wir bedienen uns hierbei einer kurzen Bezeichnungsweise, indem wir die Gesamtgruppe der Modulsubstitutionen erster Art, d. i. die ursprüngliche Modulgruppe, durch \(\Gamma\) bezeichnen. Die soeben definierte Untergruppe soll daneben mit \(\Gamma'\) bezeichnet werden, bis eine sachgemässere Benennung für dieselbe gewonnen ist (vergl. den Schluss von \Go{de-1-2-4-s6}{§ 6}, \Go{de-f-I-283}{p. 283}).

Es handelt sich nun zuvörderst darum, für die Gruppe \(\Gamma'\) eine Theorie zu entwickeln, welche an der Behandlung der Gruppe \(\Gamma\) im zweiten Kapitel des gegenwärtigen Abschnitts ihr Modell findet. Ein Moment wird freilich im Laufe der Besprechung als wesentlich neu hinzukommen, und das ist naturgemäss \emph{die Rückbeziehung der Gruppe \(\Gamma'\) auf die Gruppe \(\Gamma\),} von der sie ja eine Untergruppe ist. Gerade in diesem Gesichtspunkte der Rückbeziehung auf \(\Gamma\) ist die Möglichkeit begründet, die in Aussicht stehende Untersuchung der Gruppe \(\Gamma'\) hernach zu verallgemeinern.

Von vornherein ist für uns von Wichtigkeit, dass die Gruppe \(\Gamma'\) gerade wie die Gesamtgruppe \(\Gamma\) der Erweiterung vermöge einer Spiegelung fähig ist. Hier wollen wir uns aber keineswegs auf eine allgemeine Untersuchung über die Möglichkeit einer solchen Erweiterung einlassen, vielmehr gehen wir sogleich zu derjenigen besonderen Erweiterung, welche uns im folgenden die besten Dienste leistet. Die Modulsubstitutionen mit geradem \(\beta\), \(\gamma\), welche also unsere Untergruppe \(\Gamma'\) bilden, mögen für den Zweck der gegenwärtigen sowie auch der weiter folgenden Überlegungen in irgend eine Reihenfolge gebracht durch \(v_0=1\), \(v_1\), \(v_2\), \(\cdots\) bezeichnet sein, wobei die erste, \(v_0\), die Identität sein soll. Wir wollen zur Erweiterung alsdann \(A(\omega)=-\overline{\omega}\) verwenden, so dass neben jede einzelne Substitution erster Art \(v_i\) unserer Untergruppe noch \(v_iA\) als Operation zweiter Art tritt. Die leichteste Rechnung beweist, dass die Substitution \(A\) mit der Gruppe \(\Gamma'\) vertauschbar ist, \emph{so dass die Gesamtheit der Operationen \(v_i\), \(v_iA\) thatsächlich wieder eine Gruppe bildet. Diese nennen wir die erweiterte Gruppe \(\Gamma'\)} und bezeichnen sie kurz durch \(\overline{\Gamma}'\), während die Operationen zweiter Art \(v_iA\) der so gewonnenen Gruppe auch wohl \(\overline{v}_i\) geschrieben werden. In ganz entsprechender Weise bezeichnen wir fortan die im zweiten Kapitel gewonnene erweiterte Modulgruppe durch \(\overline{\Gamma}\); \emph{in dieser \(\overline{\Gamma}\) ist dann die Gruppe \(\overline{\Gamma}'\) als Untergruppe enthalten.}

\NFolio{I}{272}Unsere erste Aufgabe soll jetzt die sein, Fundamentalbereiche für die Gruppen \(\Gamma'\) und \(\overline{\Gamma}'\) zu construieren. Nach den Erfahrungen des zweiten Kapitels wird es vorteilhaft sein, in diesem Betracht mit der erweiterten Gruppe \(\overline{\Gamma}'\) zu beginnen, indem wir dann in der That gestaltlich fest bestimmte Fundamentalbereiche für unsere Gruppen erwarten dürfen, wofern sich die Verhältnisse hier ähnlich gestalten sollten, wie im zweiten Kapitel bei der Untersuchung der Gruppen \(\Gamma\), \(\overline{\Gamma}\).

\SecHead{\SecMark{1-2-4-s2}{§ 2. Der Fundamentalbereich für Γ'}}{§ 2.}{Der Fundamentalbereich für \(\overline{\Gamma}'\).}
Unter den Substitutionen zweiter Art unserer erweiterten Untergruppe \(\overline{\Gamma}\)\Sic{k043}:
\[\overline{v}(\omega)=\frac{\alpha\overline{\omega}-\beta}{\gamma\overline{\omega}-\delta}\]
stellen diejenigen mit \(\alpha=\delta\) auf Grund unserer früheren Entwicklungen Spiegelungen dar. Für die einzelne solche Spiegelung ist nach Formel (5) \Go{de-f-I-198}{p. 198} der Symmetriekreis durch
\[\gamma(x^2+y^2)-2\alpha x+\beta=0 \tag{1}\]
gegeben, wo nun \(\beta\) und \(\gamma\) keiner anderen Bedingung unterworfen sind, als dass sie gerade genommen werden müssen, während
\[\alpha^2-\beta\gamma=1 \tag{2}\]
ist.

\emph{Die Gesamtheit der in der positiven Halbebene verlaufenden Halbkreise \((1)\) stellt nun gerade die Gattung derjenigen Halbkreise der Modulteilung (\Go{de-fig-1-036}{Fig. 36}, \Go{de-f-I-113}{p. 113}) dar, welche aus je \Sp{zwei} Elementardreieckseiten zusammengesetzt sind.} Wollen wir uns nämlich für die Kreise dieser Gattung allgemein die Gleichung aufstellen, so beachten wir, dass sie alle mit einem unter ihnen, etwa mit dem durch \(x=0\) dargestellten, äquivalent bezüglich \(\Gamma\) waren. Ist aber eine beliebige Modulsubstitution erster Art
\[\omega'=\frac{\alpha'\omega+\beta'}{\gamma'\omega+\delta'},\]
und lässt man \(\omega'\) die imaginäre \(\omega\)-Axe beschreiben, so beschreibt \(\omega\) zufolge elementarer Rechnung den Kreis:
\[2\alpha'\gamma'(x^2+y^2)+2(\alpha'\delta'+\beta'\gamma')x+2\beta'\delta'=0. \tag{3}\]
Diese Gleichung subsumiert sich unter die Gleichungen (1); denn sie hat gerade ganze Zahlen zu Coefficienten, welche überdies der Bedingung
\[(\alpha'\delta'+\beta'\gamma')^2-2\alpha'\gamma'\cdot 2\beta'\delta'=1\]
genügen. Andrerseits aber lässt sich (1) stets auf die Form (3) bringen. Benennen wir nämlich den grössten Teiler von \((\alpha+1)\) und \(\gamma\), \NFolio{I}{273}der doch eine gerade Zahl sein wird, durch \(2\tau\), so definieren wir von den Coefficienten der Gleichung (1) aus die vier Zahlen \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) durch:
\[\alpha'=-\frac{\gamma}{2\tau}, \quad \beta'=\frac{\alpha+1}{2\tau}, \quad \gamma'=-\tau, \quad \delta'=\frac{\beta\tau}{\alpha+1}=\frac{\tau(\alpha-1)}{\gamma}.\]
Die ersten drei derselben stellen sich sofort als \emph{ganze} Zahlen dar, während man für die vierte den gleichen Charakter sehr leicht auf Grund von (2) erkennt. Da man endlich noch sofort verificiert, dass \(\alpha'\delta'-\beta'\gamma'=1\) ist, so können wir unsere vier Zahlen als Coefficienten einer gewissen Modulsubstitution erster Art ansehen. Indem wir dann die Coefficienten von (1) durch \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) ausdrücken, gewinnen wir in der That eine Gleichung, welche sich unter (3) subsumiert.

Nehmen wir auf Grund dieses Resultates aus der Modulteilung, wie wir sie von früher her kennen, alle aus je vier Dreiecksseiten gebildeten Halbkreise heraus, so verbleibt uns diejenige Teilung der \(\omega\)-Halbebene, welche durch die Symmetriekreise der in der Gruppe \(\overline{\Gamma}'\) enthaltenen Spiegelungen bewerkstelligt wird. Diese Massnahme ist nun gerade entgegengesetzt dem Übergange, welcher uns oben (\Go{de-f-I-111}{p. 111}, 112) von \Go{de-fig-1-034}{Fig. 34} zu \Go{de-fig-1-035}{Fig. 35} führte. Also gewinnen wir jetzt durch die Kreise (1) eine mit \Go{de-fig-1-034}{Fig. 34} kreisverwandte Teilung der \(\omega\)-Halbebene in unendlich viele mit lauter verschwindenden Winkeln ausgestattete Kreisbogendreiecke. In \Go{de-fig-1-066}{Fig. 66} haben wir einige derselben entworfen und dieselben im Anschluss an \Go{de-fig-1-034}{Fig. 34} wechselweise schraffiert und frei gelassen.

\Figure{1-066}{Fig.~66.}
\emph{Ein jedes dieser Dreiecke, z. B. das in der Figur mit \(1\) bezeichnete, ist,} so behaupten wir nun, \emph{ein Fundamentalbereich für die erweiterte Gruppe \(\overline{\Gamma}'\).} Notieren wir gleich, dass unter den drei Randcurven des \NFolio{I}{274}so gewählten Dreiecks die beiden Geraden durch \(x=0\), \(x+1=0\) gegeben werden, während die dritte Seite durch \(\left(x+\frac{1}{2}\right)^2+y^2=\left(\frac{1}{2}\right)^2\) dargestellt ist. Die Punkte des Dreiecks 1 sind also charakterisiert durch die beiden Bedingungen:
\[-1\leqq x\leqq 0, \quad x^2+x+y^2\geqq 0. \tag{4}\]

Dass aber das Dreieck 1 thatsächlich ein Fundamentalbereich für \(\overline{\Gamma}'\) ist, folgt nun so. Erstlich sind alle Dreiecke der \Go{de-fig-1-066}{Fig. 66} mit einem unter ihnen z. B. dem Dreieck 1 bezüglich \(\overline{\Gamma}'\) äquivalent; denn je zwei benachbarte Dreiecke gehen durch die zum bezüglichen Symmetriekreis (1) gehörende Spiegelung \(\overline{v}\) in einander über. Da diese Dreiecke aber in ihrer Gesamtheit die ganze \(\omega\)-Halbebene bedecken, so existiert für jeden Punkt der letzteren wenigstens ein bezüglich der \(\overline{\Gamma}'\) äquivalenter Punkt im Dreieck 1. Wären andrerseits \(\omega'\), \(\omega\) zwei bezüglich der \(\overline{\Gamma}'\) äquivalente Punkte im Innern des Dreiecks 1, so könnte doch sicher nicht \(\omega'=v(\omega)\) sein. Denn eine solche Operation \(v\) würde jedenfalls nicht die Form \(\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix}\) haben können, da Dreieck 1 ganz innerhalb eines Fundamentalbereichs von \(S\) gelegen ist. Unsere supponierte Substitution \(v\) müsste also einen von 0 verschiedenen dritten Coefficienten \(\gamma\) haben, und wir setzen etwa \(v=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). Dann aber gewinnt der Satz Anwendung, dass wenigstens der eine unserer beiden äquivalenten Punkte \(\omega'\), \(\omega\) von einem der beiden reellen Punkte \(\frac{\alpha}{\gamma}\), \(-\frac{\delta}{\gamma}\) eine Entfernung \(\leqq\frac{1}{\gamma}\) besitzen muss. Unter Rücksicht darauf, dass gegenwärtig \(\gamma\) stets eine gerade und also \(\alpha\) und \(\delta\) ungerade Zahlen sind, folgt in der That aus den bezeichneten Lagenverhältnissen durch eine leichte Betrachtung, dass von jenen beiden Punkten \(\omega'\), \(\omega\) höchstens der eine dem Dreieck 1 angehören kann. Nun könnte es aber zweitens sein, dass die beiden bezüglich der \(\overline{\Gamma}'\) äquivalenten Punkte \(\omega'\), \(\omega\) des Dreiecks 1 durch eine in jener Gruppe enthaltene Operation zweiter Art \(\overline{v}\) zusammengeordnet wären. Dann spiegele man etwa den Punkt \(\omega'\) an der imaginären Axe, wobei er in einen Punkt \(\omega''\) des in \Go{de-fig-1-066}{Fig. 66} mit \(a\) bezeichneten Dreiecks übergeht. Dieser Punkt \(\omega''\) würde dann aus \(\omega\) durch eine Substitution \(v\) entspringen, was man jedoch gerade durch die eben schon benutzte Schlussfolgerung als unmöglich erkennt. Das Dreieck 1 birgt also keine zwei bezüglich der \(\overline{\Gamma}'\) äquivalente Punkte und ist somit thatsächlich ein Fundamentalbereich dieser Gruppe, woraus wir nun sogleich eine Reihe weiterer Folgerungen ziehen.

\NFolio{I}{275}\SecHead{\SecMark{1-2-4-s3}{§ 3. Die Erzeugenden von Γ' und Γ'}}{§ 3.}{Die Erzeugenden von \(\overline{\Gamma}'\) und \(\Gamma'\).}
Ordnen wir den gerade gefundenen Fundamentalbereich der \(\overline{\Gamma}'\) der identischen Substitution 1 zu, so sind überhaupt die sämtlichen Dreiecke der in \Go{de-fig-1-066}{Fig. 66} angedeuteten Halbebenenteilung einzeln den Operationen \(v\), \(\overline{v}\) der \(\overline{\Gamma}'\) eindeutig zugeordnet, und es entsprechen insbesondere immer die schraffierten Dreiecke den Operationen erster Art \(v\). Hier sehen wir nun, dass Punkte \(\omega\) auf der Grenze zweier benachbarten Dreiecke sich selbst bezüglich der \(\overline{\Gamma}'\) immer zweifach äquivalent sind, indem sie ausser durch die identische Substitution noch durch diejenige Spiegelung in sich selbst transformiert werden, welche eben jene zwei benachbarten Dreiecke permutiert. Eine höhere als zweifache Äquivalenz mit sich selbst bezüglich der \(\overline{\Gamma}'\) kommt nur für die Ecken der Dreiecke vor\Fn{In der That kommt ja unter den Substitutionen \(v\) keine elliptische vor. Es fehlen nämlich diejenigen von der Periode drei, weil \(\alpha\) und \(\delta\) für die Substitutionen \(v\) beide ungerade sind und also \(\alpha+\delta=1\) hier ausgeschlossen bleibt; es fehlen ferner diejenigen der Periode zwei, weil bei diesen \(-\beta\gamma=\alpha^2+1\) sein müsste, während doch \(\alpha^2+1\) niemals eine durch 4 teilbare Zahl sein kann.}; eine einzelne solche, in einem reellen rationalen Punkte \(\omega\) gelegen, ist mit sich selbst \(\infty\)-fach äquivalent, da sie gemeinsame Ecke für unendlich viele Dreiecke der \Go{de-fig-1-066}{Fig. 66} ist.

Nachdem wir dies kurz bemerkten, verfolgen wir nunmehr die drei Spiegelungen der \(\overline{\Gamma}'\), welche das Dreieck 1 der \Go{de-fig-1-066}{Fig. 66} in die drei unmittelbar benachbarten, nicht schraffierten Dreiecke überführen. Diese Spiegelungen nennen wir abgekürzt \(a\), \(b\), \(c\) in der in der Figur angezeigten Reihenfolge und berechnen sehr leicht als explicite Gestalt unserer drei Substitutionen:
\[a(\omega)=-\overline{\omega}, \quad b(\omega)=-\overline{\omega}-2, \quad c(\omega)=\frac{\overline{\omega}}{-2\overline{\omega}-1}, \tag{1}\]
(wobei natürlich \(a\) nur eine andere Schreibweise für die sonst mit \(A\) bezeichnete Operation ist). Überhaupt aber bilden diese drei Operationen \(a\), \(b\), \(c\) für die Gruppe \(\overline{\Gamma}'\) das, was die Substitutionen \(A\), \(B\), \(C\) für \(\overline{\Gamma}\) waren. In der That erkennt man aus der Figur, \emph{dass \(a\), \(b\), \(c\) ein System von Erzeugenden für die erweiterte Gruppe \(\overline{\Gamma}'\) bilden.} Jede Substitution \(v\), \(\overline{v}\) dieser Gruppe lässt sich also symbolisch als Product aus Factoren \(a\), \(b\), \(c\) schreiben, und wir brauchen insbesondere, um jedes solche Product zu bilden, nicht dieselbe Substitution zweimal hinter einander oder noch öfter auszuüben, da ja \(a\), \(b\), \(c\) als Spiegelungen den Gleichungen:
\[a^2=1, \quad b^2=1, \quad c^2=1\]
genügen. Je nachdem die Factorenanzahl eines einzelnen solchen Productes \NFolio{I}{276}gerade oder ungerade ist, wird dasselbe eine Operation erster oder zweiter Art der Gruppe \(\overline{\Gamma}'\) darstellen.

Aus besagten Verhältnissen ergiebt sich für die Substitutionen \(v\), welche für sich genommen die Gruppe \(\Gamma'\) bilden, dass sie sich aus den sechs unter ihnen: \(ab\), \(ac\), \(bc\), \(ba\), \(ca\), \(cb\) werden erzeugen lassen. Aber von diesen sechs Operationen \(v\) sind die drei letzten die inversen der drei ersten, und da wir bei unserer Fassung des Gruppenbegriffs mit der einzelnen Substitution auch immer deren inverse gegeben denken, so wird man die \(\Gamma'\) aus den Substitutionen
\[s(\omega)=ab(\omega), \quad t(\omega)=ac(\omega), \quad u(\omega)=bc(\omega) \tag{2}\]
herstellen können. Aber auch hier lässt sich noch eine Reduction vornehmen, indem ersichtlich
\[u=bc=ba\cdot ac=s^{-1}t\]
wird. Die Verhältnisse gestalten sich also ganz ähnlich, wie oben bei der Gesamtgruppe \(\Gamma\) (\Go{de-f-I-219}{p. 219}, 233). Wir haben den Satz: \emph{Die in \((2)\) definierten Substitutionen \(s\) und \(t\) sind Erzeugende der Untergruppe \(\Gamma'\).} Explicit lauten diese beiden Substitutionen:
\[s(\omega)=\omega+2, \quad t(\omega)=\frac{\omega}{2\omega+1}. \tag{3}\]
Ihrer Art nach sind dieselben, wie die Formeln zeigen, parabolische Substitutionen und zwar solche der Amplitude \(\pm 2\).

\SecHead{\SecMark{1-2-4-s4}{§ 4. Der einfachste Fundamentalbereich für Γ'}}{§ 4.}{Der einfachste Fundamentalbereich für \(\Gamma'\).}
Wir wollen die beiden Kreisbogendreiecke 1 und \(a\) des vorigen Paragraphen zu einem grösseren Bereiche combinieren, welcher das in \Go{de-fig-1-067}{Fig. 67} dargestellte \emph{Kreisbogenviereck} abgiebt. \emph{Dieses Viereck ist ein Fundamentalbereich für die ursprüngliche Untergruppe \(\Gamma'\).} Erstlich ist nämlich klar, dass, wo immer wir auch einen Punkt der \(\omega\)-Halbebene fixieren mögen, derselbe stets bezüglich der Gruppe \(\Gamma'\) einen äquivalenten Punkt im Viereck \Go{de-fig-1-067}{Fig. 67} besitzt (der dessen schraffiertem oder freiem Dreieck angehört, je nachdem jener Punkt selbst in einem schraffierten oder freien Dreiecke der in \Go{de-fig-1-066}{Fig. 66} angedeuteten Ebenenüberdeckung gelegen \NFolio{I}{277}ist). Andrerseits besitzt unser Viereck keine zwei bezüglich \(\Gamma'\) äquivalente Punkte, was wir in der That bereits \Go{de-f-I-274}{p. 274} bewiesen haben. Freilich sind bezüglich der \(\overline{\Gamma}'\), wie die Figur zeigt, die Punkte des Vierecks immer zu Paaren äquivalent, indem je zwei solche stets durch die Spiegelung \(a\) zusammengeordnet werden; aber die Operation \(a\) gehört ja als von der zweiten Art der Gruppe \(\Gamma'\) nicht an, so dass die Punkte jener Paare einander bezüglich \(\Gamma'\) nicht äquivalent sind\Fn{Ganz analog gestaltete sich oben am Schlusse von II, 1 die Beziehung des Fundamentalbereichs einer cyclischen Gruppe zu demjenigen der bezüglichen erweiterten Gruppe. Auch dort konnte der letztere Bereich aus dem ersteren durch symmetrische Halbierung hergestellt werden.}.

\Figure{1-067}{Fig.~67.}
Bei dieser Erörterung spielen selbstverständlich die auf der Berandung des Vierecks gelegenen Punkte eine besondere Rolle. In der That sieht man, dass die beiden Geraden, welche nach rechts und links unser Viereck abschliessen, bezüglich der \(\Gamma'\) äquivalent ausfallen; denn die eine von ihnen wird durch die Substitution \(s(\omega)=\omega+2\) in die andere transformiert. Desgleichen sind die beiden nach unten hin das Viereck begrenzenden Halbkreise bezüglich \(\Gamma'\) äquivalent, indem der eine durch die Operation \(t(\omega)=\frac{\omega}{2\omega+1}\) in den anderen übergeht. Das sind aber gerade die Erzeugenden der Gruppe \(\Gamma'\), so dass wir den Satz aussprechen werden: \emph{Die Grenzkreise des Fundamentalbereichs der \(\Gamma'\) sind zu Paaren einander zugeordnet, und jedem dieser Paare gehört eine der erzeugenden Substitutionen der \(\Gamma'\) in der Weise zu, dass durch diese Substitution der eine Kreis des Paares in den anderen übergeführt wird.} In der \Go{de-fig-1-067}{Figur 67} ist die Zuordnung dieser Grenzkreise durch Pfeile angedeutet. Damit aber das Viereck, in Übereinstimmung mit diesen Erläuterungen, den Anforderungen eines Fundamentalbereichs für die \(\Gamma'\) vollends entspricht, rechnen wir fortan von den Randpunkten desselben nur die auf den in der Figur stärker markierten Grenzkreisen gelegenen dem Vierecke zu.

Auf diese letztere Bestimmung müssen wir Rücksicht nehmen, wenn wir rein arithmetisch die Bedingungen formulieren wollen, denen die Punkte des Fundamentalbereichs der \(\Gamma'\) genügen. Unter Rücksicht auf die Gleichungen der Grenzkreise findet man dann leicht den Satz: \emph{Ein Punkt \(\omega=x+iy\) gehört dann und nur dann dem Fundamentalbereiche der \(\Gamma'\) an, wenn folgende Bedingungen erfüllt sind:}
\[-1\leqq x<+1, \quad x^2\pm x+y^2\geqq 0. \tag{1}\]
Dabei ist hinzuzusetzen, \emph{dass letztere Bedingung, so lange wir das Zeichen \(>\) anwenden, sowohl für das obere wie untere Zeichen gelten soll,} \NFolio{I}{278}\emph{dass aber das Gleichheitszeichen in derselben höchstens für das obere Zeichen \(+\) zutreffen darf.}

Unser oft genanntes Kreisbogenviereck soll jetzt selbst den Namen 1 der identischen Substitution bekommen, der vorhin nur seinem schraffierten Teile beigelegt war. Der Bereich 1 wird uns dann als \emph{Ausgangsviereck oder Ausgangsraum der Gruppe \(\Gamma'\)} dienen, von dem aus wir den Substitutionen \(v\) der \(\Gamma'\) entsprechend die Überdeckung der ganzen \(\omega\)-Halbebene mit Kreisbogenvierecken leisten. Das einzelne unter ihnen soll dann wieder den Namen \(v\) der Substitution tragen, durch die es aus dem Viereck 1 entsprang. Die Gesamtheit dieser den Substitutionen \(v\) entsprechenden Vierecke werden alsdann die \(\omega\)-Halbebene \emph{einfach und lückenlos} bedecken, wie wir durch schon öfter geübte Schlussfolgerung beweisen. In der That brauchen wir aber auf diesen Nachweis hier gar nicht näher einzugehen; denn wir kommen von der bekannten in \Go{de-fig-1-066}{Fig. 66} angedeuteten Halbebenenüberdeckung durch Kreisbogendreiecke direct zur jetzt gemeinten Überdeckung, indem wir jedes schraffierte Dreieck \(v\) derselben mit dem benachbarten freien Dreieck \(va\) zum Kreisbogenviereck \(v\) combinieren. Man denke sich diese Operation insbesondere für die in \Go{de-fig-1-066}{Fig. 66} aufgenommenen Dreiecke ausgeführt, wobei man denn auch erkennt, dass das Viereck 1 rings von den vier neuen Vierecken \(s\), \(s^{-1}\), \(t\), \(t^{-1}\) umlagert ist\Fn{Das Ausgangsviereck der Gruppe \(\Gamma'\) tritt in der neueren Litteratur bereits mehrfach auf. Man sehe z. B. die schon \Go{de-f-I-63}{p. 63} genannte Arbeit von \Name{Schwarz} Cr. J. Bd. 75 p. 318 und 319, sowie namentlich, was die Beziehung zur Modulteilung angeht, die gleichfalls bereits öfter genannte Arbeit von \Name{Klein} in Bd. 14 der Math. Ann. p. 119 u. f. Des weiteren liegt der früher genannten Arbeit von \Name{St. Smith} über die quadratischen Formen positiver Determinante der Fundamentalbereich der Gruppe \(\Gamma'\) als Ausgangsraum zu Grunde, eine Abweichung gegen unsere obige Darstellung, deren wir bereits bei Gelegenheit (\Go{de-f-I-251}{p. 251}) gedachten. Vor allem aber dürfte es interessant sein, dass sich schon bei \Name{Gauss} im Verein mit den Substitutionen, welche hier die \(\Gamma'\) bilden, die Vorstellung eines in der complexen Ebene der den Substitutionen unterworfenen Variabelen gelegenen Bereiches findet, welcher ganz unzweideutig mit unserem Ausgangsviereck im wesentlichen übereinstimmt. Man sehe den dritten Band der Gauss'schen Werke p. 478, wo sich die Substitutionen der \(\Gamma'\) völlig charakterisiert finden, und wo der gemeinte Bereich durch eine Figur wiedergegeben ist, in der freilich die halbkreisförmigen Randcurven nur mangelhaft zu erkennen sind. In der That ist es aber aus den an der citierten Stelle bei Gauss vorliegenden functionentheoretischen Bemerkungen unzweifelhaft, dass Gauss die richtige Figur im Sinne hatte.}.

\SecHead{\SecMark{1-2-4-s5}{§ 5. Ansatz zur Rückbeziehung der Untergruppe Γ' auf die Gesamtgruppe Γ}}{§ 5.}{Ansatz zur Rückbeziehung der Untergruppe \(\Gamma'\) auf die Gesamtgruppe \(\Gamma\).}
Die bisherigen Entwicklungen zeigen die grösste Analogie zwischen den Gruppen \(\Gamma\) und \(\Gamma'\), deren letztere sich bis hierher in der That \NFolio{I}{279}gerade so behandeln liess, wie im vorletzten Kapitel die Gruppe \(\Gamma\). Nun aber soll es gelten, die Beziehung zwischen den beiden Gruppen \(\Gamma\) und \(\Gamma'\) zum Gegenstande der Untersuchung zu machen, und dabei kommen wir zu wesentlich neuen Gesichtspunkten. Da die nächsten Betrachtungen durchaus auf diese beiden Gruppen eingeschränkt bleiben, so erlauben wir uns für die Äquivalenz der Punkte der \(\omega\)-Halbebene eine abgekürzte Bezeichnungsweise. Punkte, die bezüglich der Gruppe \(\Gamma'\) äquivalent sind, sollen kurz „relativ äquivalent“ heissen, während Punkte, die bezüglich der Gesamtgruppe \(\Gamma\) äquivalent sind, schlechtweg „äquivalent“ genannt werden sollen.

In diesem Sinne werden relativ äquivalente Punkte stets auch äquivalent heissen müssen; denn die Substitution \(v\), welche den einen jener Punkte in den anderen transformiert, gehört als Modulsubstitution auch der Gruppe \(\Gamma\) an. Aber nicht jede Modulsubstitution gehört der Gruppe \(\Gamma'\) an, so dass nicht beliebige zwei äquivalente Punkte darum schon relativ äquivalent zu nennen sind. Es ist demnach auch sehr wohl möglich, dass im Innern des Fundamentalbereichs der Gruppe \(\Gamma'\) noch Paare oder Tripel u. s. w. äquivalenter Punkte ausfindig gemacht werden können. Wir wollen geradezu die Aufgabe stellen, zu untersuchen, wie es mit der Äquivalenz der Punkte im Innern des Kreisbogenvierecks \Go{de-fig-1-067}{Fig. 67} beschaffen ist.

Um hierüber zu entscheiden, erinnern wir daran, dass äquivalente Punkte homolog in den Doppeldreiecken der Modulteilung gelegen sind. Indem wir aber die Dreiecke der Modulteilung in unser Kreisbogenviereck eintragen, entspringt die nebenstehend abgebildete \Go{de-fig-1-068}{Fig. 68}. Wir entnehmen aus derselben den wichtigen Satz: \emph{Der Fundamentalbereich der Untergruppe \(\Gamma'\) stellt einen Complex von zwölf Elementardreiecken der Modulteilung dar, von denen die Hälfte schraffiert, die Hälfte frei ist. Daher ist der einzelne Punkt des Kreisbogenvierecks stets einer unter \Sp{sechs} diesem Viereck angehörigen äquivalenten Punkten.} So z. B. haben wir in \Go{de-fig-1-068}{Fig. 68} und zwar im Elementardreieck 1 einen Punkt \(\omega_0\) fixiert. Mit ihm sind dann die homologen Punkte \(\omega_1\), \(\omega_2\), \(\cdots\), \(\omega_5\) in den übrigen schraffierten Dreiecken der Figur äquivalent.

\Figure{1-068}{Fig.~68.}
\NFolio{I}{280}Wollen wir die Substitutionen ausrechnen, durch welche derartige sechs äquivalente Punkte \(\omega_0\), \(\omega_1\), \(\cdots\), \(\omega_5\) des Kreisbogenvierecks mit einander verbunden sind, \emph{so macht es einen Unterschied aus, ob diese Punkte schraffierten oder freien Dreiecken angehören.} Im ersteren Falle, auf welchen sich also direct \Go{de-fig-1-068}{Fig. 68} bezieht, nehmen wir \(\omega_0\) im Elementardreieck 1 an und finden dann nach Regeln des vorletzten Kapitels ohne Mühe
\[\begin{aligned} &\omega_0=\omega_0, &&\omega_1=\frac{\omega_0+1}{-\omega_0}, &&\omega_2=\frac{-1}{\omega_0+1}, \\ &\omega_3=\omega_0+1, &&\omega_4=\frac{-1}{\omega_0}, &&\omega_5=\frac{\omega_0}{\omega_0+1}, \end{aligned} \tag{1}\]
sechs Substitutionen, die wir der Reihe nach durch \(V_0=1\), \(V_1\), \(\cdots\), \(V_5\) bezeichnen. Liegen unsere sechs Punkte hingegen in den sechs freien Elementardreiecken der \Go{de-fig-1-068}{Fig. 68} und unter ihnen etwa \(\omega_0\) im Dreieck \(A\), so treten an Stelle der Substitutionen (1), wie man leicht zeigt,
\[\begin{aligned} &\omega_0=\omega_0, &&\omega_1=\frac{\omega_0-1}{\omega_0}, &&\omega_2=\frac{-1}{\omega_0-1}, \\ &\omega_3=\omega_0-1, &&\omega_4=\frac{-1}{\omega_0}, &&\omega_5=\frac{\omega_0}{-\omega_0+1}, \end{aligned} \tag{2}\]
welche Substitutionen wir bez. durch \(V_0'=1\), \(V_1'\), \(\cdots\), \(V_5'\) bezeichnen.

Die beiden so gefundenen Reihen von je sechs Operationen \(V_i\), \(V_i'\) stimmen nur insofern überein, als \(V_0'=V_0\), \(V_4'=V_4\) ist; in allen übrigen Fällen ist aber \(V_i'\) von \(V_i\) verschieden. Dieser Mangel an Übereinstimmung zwischen freien und schraffierten Elementardreiecken würde für weiter zu ziehende Folgerungen sehr störend sein, wenn er sich nicht durch einen einfachen Kunstgriff überwinden liesse. Wir erinnern daran, dass der Fundamentalbereich der nur aus Operationen \emph{erster} Art bestehenden Gruppe \(\Gamma'\) früheren Erläuterungen zufolge (\Go{de-f-I-191}{p. 191}) gestaltlich in der mannigfaltigsten Weise gewählt werden kann. Haben wir ihn einmal in bestimmter Weise gewählt wie z. B. in \Go{de-fig-1-067}{Fig. 67}, wo dann die Randcurven zu Paaren einander relativ äquivalent sind, so hindert nichts, dass wir an irgend einer Stelle des Randes ein Stück aus dem Bereiche herauslösen und auf dieses gesondert diejenige Substitution der Untergruppe \(\Gamma'\) anwenden, welche es an der bezüglichen, relativ äquivalenten Stelle des Randes anhängt; der so modificierte Bereich wird ebensowohl ein Fundamentalbereich von \(\Gamma'\) sein, wie der ursprüngliche. Derartige Gestaltänderungen mögen wir nun auch wiederholt anwenden, immer werden wir doch so zu neuen Bereichen geführt, die gleichfalls Fundamentalbereiche für \(\Gamma'\) abgeben. Um einen kurzen Ausdruck zu haben, wollen wir die in Rede stehende Operation als „\emph{erlaubte Abänderung}“ des Fundamentalbereichs benennen.

\NFolio{I}{281}Durch erlaubte Abänderung des Fundamentalbereichs \Go{de-fig-1-068}{Fig. 68} können wir nun Übereinstimmung zwischen den zu den freien und schraffierten Dreiecken gehörigen Substitutionen \(V\), \(V'\) erzielen. In der That trenne man zuvörderst vom Bereiche \Go{de-fig-1-068}{Fig. 68} die drei links von der Linie \(x=-\frac{1}{2}\) gelegenen Elementardreiecke ab und trage sie durch Ausübung der Substitution \(s(\omega)=\omega+2\) an der rechts liegenden geraden Grenzlinie des Bereiches wieder an. Dadurch erhalten wir die nebenstehend (\Go{de-fig-1-069}{Fig. 69}) wiedergegebene Gestalt für den Fundamentalbereich, wobei man vor allem darauf achtgeben wolle, in welcher Zuordnung nun die Randcurven relativ äquivalent sind (es ist dies in der Figur durch Pfeile angedeutet). Im jetzt erhaltenen Bereich schneide man noch die links unten und rechts unten gelegenen Elementardreiecke ab und hefte sie durch Ausführung der bezüglichen Substitutionen \(v\) an den relativ äquivalenten Stellen (d. h. in der Mitte unten) wieder an; dergestalt entspringt \Go{de-fig-1-070}{Fig. 70}.

\Figure{1-069}{Fig.~69.}
\Figure{1-070}{Fig.~70.}
Wollen wir nun unter Zugrundelegung dieses Fundamentalbereichs die sechs Substitutionen berechnen, welche einen Punkt \(\omega_0\) etwa des Doppeldreiecks 1 in die sechs im Bereich gelegenen äquivalenten Punkte überführen, so zeigt sich thatsächlich ein Unterschied zwischen schraffierten und freien Dreiecken nicht mehr. In jedem Falle erhalten wir:
\[\begin{aligned} &\omega_0=\omega_0, &&\omega_1=\frac{\omega_0-1}{\omega_0}, &&\omega_2=\frac{-1}{\omega_0-1}, \\ &\omega_3=\omega_0+1, &&\omega_4=\frac{-1}{\omega_0}, &&\omega_5=\frac{\omega_0}{\omega_0+1}, \end{aligned} \tag{3}\]
sechs Substitutionen, die wir jetzt \(V_0=1\), \(V_1\), \(\cdots\), \(V_5\) nennen wollen, da die bisher mit dieser Bezeichnung belegten Substitutionen (1) nicht \NFolio{I}{282}weiter in Betracht kommen. Diese \(V_i\) sind denn auch bereits in der richtigen Folge in \Go{de-fig-1-070}{Fig. 70} eingetragen. Den so gestalteten Fundamentalbereich (\Go{de-fig-1-070}{Fig. 70}) für die Untergruppe \(\Gamma'\) wollen wir bei den nächsten Betrachtungen zu Grunde legen. Wir betonen ausdrücklich, \emph{dass sich derselbe aus gewissen sechs Doppeldreiecken der Modulteilung zusammensetzen lässt.}

\SecHead{\SecMark{1-2-4-s6}{§ 6. Repräsentantensystem und Index für die Untergruppe Γ'. Bezeichnung Γ₆ statt Γ'}}{§ 6.}{Repräsentantensystem und Index für die Untergruppe \(\Gamma'\). Bezeichnung \(\Gamma_6\) statt \(\Gamma'\).}
Ein völlig beliebiges Doppeldreieck der Modulteilung trage im früher erörterten Sinne den Namen der Substitution \(V\). Ist also \(\omega'\) ein Punkt im „Innern“ dieses Dreiecks, \(\omega\) aber sein äquivalenter Punkt im Ausgangsdreieck der Gruppe \(\Gamma\), so ist
\[\omega'=V(\omega). \tag{1}\]
Der Punkt \(\omega\)\Sic{k044} besitzt andrerseits einen relativ äquivalenten Punkt \(\omega''\) im Fundamentalbereiche der \(\Gamma'\), und es sei etwa \(\omega'=v_k(\omega'')\). Der so gemeinte Punkt \(\omega''\) liege nun im Doppeldreieck \(V_i\) der \Go{de-fig-1-070}{Fig. 70}, so dass \(\omega''=V_i(\omega)\) und also weiter
\[\omega'=v_kV_i(\omega) \tag{2}\]
wird, wobei \(\omega\) und \(\omega'\) wieder die in (1) enthaltenen Punkte sind. Da wir aber \(\omega'\) im „Innern“ seines Dreiecks \(V\) annahmen, so sind die Punkte \(\omega\) und \(\omega'\) nur einfach äquivalent, und wir dürfen aus (1) und (2) auf die Identität der Substitutionen \(V\) und \(v_kV_i\) schliessen. \emph{Jede beliebige Modulsubstitution erster Art \(V\) lässt sich sonach in der Gestalt:}
\[V=v_kV_i \tag{3}\]
\emph{darstellen, und zwar nur in einer einzigen Weise,} wie wir nun noch zeigen wollen. Gesetzt nämlich, es gäbe für \(V\) neben der Darstellung (3) noch eine zweite \(v_mV_l\), so wäre
\[V_i(\omega)=v_k^{-1}v_mV_l(\omega)=v_nV_l(\omega),\]
wobei wir unter \(\omega\) jeden beliebigen Punkt verstehen dürfen. Sei derselbe jetzt im Ausgangsdreieck der Gruppe \(\Gamma\) gelegen und zwar im „Innern“ desselben, so liegen die beiden Punkte \(V_i(\omega)\) und \(V_l(\omega)\) im „Innern“ des Fundamentalbereichs der Gruppe \(\Gamma'\). Dieselben sind nun auf Grund der letzten Gleichung relativ äquivalent; deshalb müssen sie bei ihrer bezeichneten Lage coincidieren. Überdies sind dieselben auch nur \emph{einfach} relativ äquivalent; wir haben sonach \(v_k^{-1}v_m=v_n=1\), d. i. \(v_k=v_m\) und eben deshalb \(V_i=V_l\), was zu zeigen war.

Wenn wir nun auf Grund des gewonnenen Satzes das Substitutionenschema anschreiben:
\NFolio{I}{283}\[\begin{array}{llllll} 1, & v_1, & v_2, & \cdots, & v_k, & \cdots, \\ V_1, & v_1V_1, & v_2V_1, & \cdots, & v_kV_1, & \cdots, \\ V_2, & v_1V_2, & v_2V_2, & \cdots, & v_kV_2, & \cdots, \\ \hdotsfor{6} \\ V_5, & v_1V_5, & v_2V_5, & \cdots, & v_kV_5, & \cdots, \end{array} \tag{4}\]
\emph{so umfasst dasselbe die Gesamtheit der Substitutionen der Gruppe \(\Gamma\), und es ist jede einzelne derselben auch nur einmal aufgeführt.} Die Substitutionen der Gruppe \(\Gamma\) erscheinen so der Untergruppe \(\Gamma'\) entsprechend in sechs Classen (Horizontalreihen des Schemas) angeordnet, wobei die erste Classe gerade die Substitutionen der Untergruppe \(\Gamma'\) umfasst. Die einzelne dieser Classen ist völlig charakterisiert durch Angabe einer einzigen ihrer Substitutionen; wir wollen sagen, dass jede solche Substitution ihre ganze Classe \emph{repräsentiert.} Es liegt offenbar am nächsten, zu diesem Ende die in der ersten Verticalreihe des Schemas (4) untergebrachten Substitutionen \(V_0=1\), \(V_1\), \(V_2\), \(\cdots\), \(V_5\) selbst zu verwerten. Wir drücken diese Sachlage durch den folgenden Satz aus: \emph{Die sechs Substitutionen \(V_0=1\), \(V_1\), \(V_2\), \(\cdots\), \(V_5\) bilden ein der Untergruppe \(\Gamma'\) entsprechendes Repräsentantensystem für die Gesamtgruppe \(\Gamma\) oder, ausführlicher gesprochen, für die sechs Classen, in welche sich die Substitutionen von \(\Gamma\) der Untergruppe \(\Gamma'\) entsprechend spalten.}

Im Anschluss daran wollen wir hier noch einen Ausdruck einführen, der gelegentlich schon im vorigen Abschnitt genannt wurde und in der Folge vielfach auftritt. Um die \emph{Anzahl} der Repräsentanten \(V_i\) hervortreten zu lassen, werden wir fortan sagen, \emph{die Gruppe \(\Gamma'\) habe als Untergruppe von \(\Gamma\) den Index sechs}\Fn{Wir nehmen hier ersichtlich nur die \Go{de-f-I-140}{p. 140} begonnenen Entwicklungen wieder auf. Es handelt sich hier wie auch im folgenden Paragraphen um ganz elementare Sätze der Gruppentheorie, die als solche wohlbekannt sind. Das Eigentümliche der im Texte gegebenen Darstellung liegt in der fortwährenden Bezugnahme auf die Figuren der \(\omega\)-Halbebene.}. Dieser Index in Bezug auf die Gesamtheit \(\Gamma\) möge nun geradezu in die Bezeichnung der Untergruppe aufgenommen werden. \emph{Wir wollen nämlich fortan statt der vorläufigen Bezeichnung \(\Gamma'\) die inhaltreichere Bezeichnung \(\Gamma_6\) in Anwendung bringen.} In diesem Sinne könnte die Gesamtgruppe \(\Gamma\) auch als \(\Gamma_1\) bezeichnet werden\Fn{Wie hier der Fundamentalbereich der \(\Gamma_6\) sich aus \emph{sechs} Fundamentalbereichen der \(\Gamma\) aufbaut, so fanden wir oben in \Go{de-1-2-4-s4}{§ 4} den Fundamentalbereich der \(\Gamma'\) aus zwei Fundamentalbereichen der \(\overline{\Gamma}'\) bestehend; in der That handelt es sich hier um einander entsprechende Sätze, indem nämlich \(\Gamma'\) als Untergruppe der \(\overline{\Gamma}'\) vom Index zwei zu bezeichnen ist. Ebenso umfasst der Fundamentalbereich von \(\Gamma\) zwei Fundamentalbereiche von \(\overline{\Gamma}\) (zwei Elementardreiecke). Wir haben hier überall Specialfälle eines späterhin hervortretenden allgemeinen Satzes, den wir schon hier in folgender Weise formulieren: \emph{Wenn eine Gruppe in einer zweiten als Untergruppe vom Index \(\mu\) enthalten ist, so umfasst der Fundamentalbereich der ersteren Gruppe \(\mu\) Fundamentalbereiche der zweiten.}}.

\NFolio{I}{284}\SecHead{\SecMark{1-2-4-s7}{§ 7. Die Γ₆ als ausgezeichnete Untergruppe}}{§ 7.}{Die \(\Gamma_6\) als ausgezeichnete Untergruppe.}
Sei \(V\) irgend eine beliebige Modulsubstitution erster Art, so wollen wir jetzt die Substitutionen \(v_k\) der Untergruppe \(\Gamma_6\) durch \(V\) transformieren. Die einzelne Substitution \(v_k\) gehe dabei über in \(v_k'\), so dass
\[v_k'=V^{-1}v_kV \tag{1}\]
sein wird. Die Gesamtheit der so entspringenden Substitutionen \(v_k'\) bildet, wie wir wissen, wieder eine Gruppe, welche vermöge der Zuordnung von \(v_k\) und \(v_k'\) holoedrisch isomorph auf \(\Gamma_6\) bezogen ist. Bezeichnen wir die Gruppe der Substitutionen \(v_k'\) mit \(\Gamma_6'\) und nehmen für dieselbe eine bereits im vorigen Kapitel bei den cyclischen Untergruppen zur Verwendung gekommene Ausdrucksweise wieder auf, \emph{indem wir die Untergruppe \(\Gamma_6'\) mit \(\Gamma_6\) innerhalb der Gesamtgruppe \(\Gamma\) gleichberechtigt nennen,} was wir symbolisch durch
\[\Gamma_6'=V^{-1}\Gamma_6V \tag{2}\]
ausdrücken wollen.

Ist \(V\) eine Substitution der Gruppe \(\Gamma_6\) selbst, also \(V=v_l\), so folgt aus der Gruppeneigenschaft von \(\Gamma_6\), dass \(\Gamma_6'\) identisch mit \(\Gamma_6\) wird:
\[\Gamma_6=v_l^{-1}\Gamma_6v_l.\]
Hieraus aber folgt weiter, dass die Substitutionen der einzelnen Horizontalreihe des Schemas (4) \Go{de-1-2-4-s6}{§ 6}, zur Transformation von \(\Gamma_6\) angewandt, stets wieder auf die nämliche zu \(\Gamma_6\) gleichberechtigte Gruppe \(\Gamma_6'\) führen; denn es ist stets
\[(v_mV_i)^{-1}\Gamma_6(v_mV_i)=V_i^{-1}(v_m^{-1}\Gamma_6v_m)V_i=V_i^{-1}\Gamma_6V_i,\]
welches auch die besonders ausgewählte Substitution \(v_m\) ist. \emph{Demzufolge bekommen wir bereits alle mit \(\Gamma_6\) gleichberechtigten Untergruppen, wenn wir zur Transformation nur die sechs Substitutionen des Repräsentantensystems verwenden; die Zahl der mit \(\Gamma_6\) gleichberechtigten Untergruppen, diese selbst als solche mitgezählt, kann daher den Index \(6\) der Untergruppe \(\Gamma_6\) nicht überschreiten.}

Es ist aber gar nicht nötig, dass die Anzahl der verschiedenen, solchergestalt mit \(\Gamma_6\) gleichberechtigten Untergruppen wirklich dem Index 6 gleichkommt, und in der That gestalten sich die Verhältnisse hier derart, \emph{dass \(\Gamma_6\) nur mit sich selbst gleichberechtigt erscheint, d. h. durch jede irgendwie gewählte Modulsubstitution erster Art \(V\) in} \NFolio{I}{285}\emph{sich transformiert wird.} Greifen wir nämlich eine beliebige Substitution \(v_k=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) auf und benennen zum Unterschiede die Coefficienten von \(V\) durch lateinische Buchstaben, so ist die in (1) definierte Substitution \(v_k'\) gegeben durch:
\[v_k'=\begin{pmatrix} ad\alpha+cd\beta-ab\gamma-bc\delta, & -b^2\gamma+bd(\alpha-\delta)+d^2\beta \\ a^2\gamma-ac(\alpha-\delta)-c^2\beta, & -bc\alpha-cd\beta+ab\gamma+ad\delta \end{pmatrix}.\]
Da nun bei geraden \(\beta\), \(\gamma\) sowohl \(\alpha\) wie \(\delta\) ungerade sind, so ist \((\alpha-\delta)\) gerade, und \(v_k'\) selber gehört, welche Modulsubstitution erster Art auch \(V\) sein mag, der Untergruppe \(\Gamma_6\) an.

Eine Untergruppe, welche durch \emph{jede} Substitution der Gesamtgruppe in sich transformiert wird und also innerhalb derselben nur mit sich selbst gleichberechtigt ist, heisst \emph{in der Gesamtgruppe ausgezeichnet oder eine ausgezeichnete Untergruppe der Gesamtgruppe}\Fn{Man bestätigt sofort nachträglich, dass z. B. auch die ursprüngliche Modulgruppe \(\Gamma\) eine ausgezeichnete Untergruppe der erweiterten \(\overline{\Gamma}\), des weiteren \(\Gamma'=\Gamma_6\) eine solche der \(\overline{\Gamma}'\) ist. Für die Begriffsbestimmung der ausgezeichneten Untergruppen vergleiche man übrigens „Ikos.“ p. 6, 7, sowie die dort genannten Werke über Gruppentheorie.}. \emph{In diesem Sinne nennen wir \(\Gamma_6\) eine ausgezeichnete Untergruppe der Modulgruppe \(\Gamma\).} Wir bringen das so gewonnene Resultat sogleich zu einer sehr wichtigen Verwendung.

\SecHead{\SecMark{1-2-4-s8}{§ 8. Endliche Gruppe G₆, der Γ₆ entsprechend. Die Γ₂ und die drei gleichberechtigten Γ₃}}{§ 8.}{Endliche Gruppe \(G_6\), der \(\Gamma_6\) entsprechend. Die \(\Gamma_2\) und die drei gleichberechtigten \(\Gamma_3\).}
Auf Grund der eben gewonnenen Sätze werden wir jetzt der ausgezeichneten Untergruppe \(\Gamma_6\) eine endliche Gruppe sechster Ordnung \(G_6\) zuordnen\Fn{Zur Regelung der Bezeichnungsweise führen wir hier ausdrücklich an, dass durch griechische Buchstaben \(\Gamma_\mu\) fortan stets Untergruppen der Modulgruppe bezeichnet sein sollen, und dass die unten angehängte Zahl \(\mu\) jedesmal den \emph{Index} derselben in Bezug auf \(\Gamma\) bedeutet. \(G_n\) sollen anderweitig eintretende Gruppen sein, und es soll dabei immer unter der angehängten Zahl \(n\) deren \emph{Ordnung} verstanden sein.}, die wir dann sogleich selbst wieder in zweckmässiger Weise verwenden werden.

Wir greifen irgend zwei Modulsubstitutionen erster Art auf, die wir an der Hand des Schema (4) \Go{de-1-2-4-s6}{§ 6} in der Form \(v_gV_h\), \(v_iV_j\) schreiben. Die erste soll also der \((h+1)^{\text{ten}}\), die zweite der \((j+1)^{\text{ten}}\) Horizontalreihe des Schemas angehören. Wir combinieren diese beiden Substitutionen, indem wir auf die Variabele \(\omega\) erst die zweite, dann die erste \NFolio{I}{286}Substitution angewandt denken. Es entspringt dergestalt die Substitution \(v_gV_hv_iV_j\). Aber auf Grund des Umstandes, dass \(\Gamma_6\) ausgezeichnet in \(\Gamma\) enthalten ist, können wir stets
\[V_hv_i=v_kV_h\]
setzen, wo \(v_k\) eine bestimmte andere Substitution der Gruppe \(\Gamma_6\) ist. Indem wir dann noch \(V_hV_j\) ausrechnen, was
\[V_hV_j=v_lV_m \tag{1}\]
geben möge, schreibt sich unsere vorhin erzeugte Substitution:
\[v_gV_hv_iV_j=v_gv_kV_hV_j=v_gv_kv_l\cdot V_m=v_nV_m.\]
Infolge (1) ist der Zahlwert von \(m\) hier einzig und allein von \(h\) und \(j\) abhängig, so dass wir den Satz aussprechen: \emph{Combiniert man in vorgeschriebener Reihenfolge zwei völlig beliebige Substitutionen aus bestimmten zwei Horizontalreihen des Schemas mit einander, so entspringt eine Substitution, die einer bestimmten dritten Horizontalreihe angehört.} Combinieren wir z. B. zwei der nämlichen Horizontalreihe angehörende Substitutionen mit einander, so finden sich durch Heranziehung von (3) \Go{de-f-I-281}{p. 281} nach leichter Zwischenrechnung die Resultate: Zwei Substitutionen der zweiten Reihe geben eine solche der dritten, zwei Substitutionen der dritten Reihe aber eine solche der zweiten, während eine Substitution der zweiten Reihe mit einer solchen der dritten Reihe in beliebiger Reihenfolge verbunden stets eine der ersten Reihe angehörige ergiebt. Gehörten aber die Substitutionen entweder beide der vierten oder der fünften oder endlich der sechsten Reihe an, so entspringt durch ihre Combination stets eine solche der ersten Reihe\Fn{Man vergl. übrigens die sogleich folgenden Formeln (3).}. Es beruht dies Verhalten, wie wir ausdrücklich betonen, nur darauf, dass \(\Gamma_6\) eine ausgezeichnete Untergruppe von \(\Gamma\) ist.

Diese Verhältnisse gestatten jetzt eine neue Auffassungsweise, die wir durch folgende Überlegung einführen. Bei dem eben erhaltenen Satze war die Unterscheidung der Substitutionen einer und derselben Horizontalreihe des Schemas verwischt, während dafür die verschiedenen Horizontalreihen gegen einander strenge gesondert waren. Wir werden jetzt dementsprechend die Substitutionen jeder einzelnen unserer Horizontalreihen und insbesondere die Substitutionen \(v\) der Untergruppe \(\Gamma_6\) als von einander nur unwesentlich verschieden ansehen\Fn{Wir machen schon hier darauf aufmerksam, dass wir diesen Schritt baldigst (in \Go{de-1-2-4-s11}{§ 11}, \Go{de-f-I-294}{p. 294}) durch eine elegante geometrische Massnahme stützen werden.}, was wir dadurch ausdrücken wollen, dass wir unter Einführung eines Äquivalenzzeichens
\[v_g\sim v_h,\quad v_gV_i\sim v_hV_i\] \NFolio{I}{287}schreiben, gleichgültig welche ganzen Zahlen hier \(g\) und \(h\) sind. Wir können dementsprechend sagen: \emph{Sobald wir die Substitutionen der Untergruppe \(\Gamma_6\) als unter einander nicht verschieden ansehen, reduciert sich die Gesamtheit der Modulsubstitutionen erster Art auf nur sechs verschiedene Operationen \(V_0'\), \(V_1',\cdots,V_5'\) (wobei \(V_i'\) noch eine ganz willkürliche Operation der \((i+1)^{\text{ten}}\) Horizontalreihe des oft genannten Schemas sein kann).}

Zwei unter den sechs gewählten Substitutionen \(V_i'\) geben mit einander combiniert eine Substitution, welche im Sinne der gerade getroffenen Verabredung mit einer dritten unter ihnen für identisch gilt:
\[V_i'V_k'\sim V_l'. \tag{2}\]
Dabei werden wir den am Eingang des Paragraphen entwickelten Satz nochmals dahin aussprechen, \emph{dass den beiden in \((2)\) gerade vorliegenden Zahlen \(i\), \(k\) diese ganz bestimmte Zahl \(l\) zugeordnet ist, völlig unabhängig davon, welche besondere Substitution \(V_i'\) wir aus der einzelnen Horizontalreihe auswählten.} Wir wollen demnach für \(V_i'\) kurz wieder \(V_i\) und insbesondere für \(V_0'\) 1 schreiben, indem wir zu vorliegendem Zwecke statt der allgemeinen \(V_i'\) wieder die \Go{de-f-I-281}{p. 281} eingeführten Repräsentanten der sechs Horizontalreihen heranziehen. Einige besondere Fälle der Formel (2), aus denen sich alle übrigen Combinationen unserer sechs Substitutionen leicht herstellen lassen, haben wir hier zusammengestellt:
\[\begin{array}{lll} V_1^2\sim V_2, & V_2^2\sim V_1, & V_1V_2\sim 1, \\ V_3^2\sim 1, & V_4^2\sim 1, & V_5^2\sim 1, \\ V_1V_3\sim V_5, & V_1V_4\sim V_3, & V_1V_5\sim V_4. \end{array} \tag{3}\]

Jetzt werden wir offenbar auf Grund der Formeln (2), (3) den Satz aussprechen können: \emph{Vermöge unserer neuen Auffassung bilden die Operationen \(V_i\) eine Gruppe; dieselbe ist von sechster Ordnung, so dass wir sie als \(G_6\) benennen werden, und erweist sich vermöge \((3)\) als eine Diedergruppe.} Wir wiederholen: \emph{Die Gesamtgruppe \(\Gamma\) reduciert sich auf eine Diedergruppe \(G_6\), sobald man die sämtlichen Substitutionen der \(\Gamma_6\) mit einer unter ihnen z. B. der Identität \(1\) als identisch erachtet.}

Endlich führen wir für diese Verhältnisse eine kurze Bezeichnungsweise ein, welche die Sachlage in besonders charakteristischer Weise kennzeichnet. Wir können nämlich offenbar sagen, \emph{dass zwischen einer Diedergruppe \(G_6\) und der Modulgruppe \(\Gamma\) das Verhältnis des Isomorphismus vorliegt; freilich ist dies ein Isomorphismus von unendlich hoher Meroedrie.} Der einzelnen Operation \(V_i\) der \(G_6\), welche man sich in irgend einer Form gegeben denken kann\Fn{Man denke z. B. an die in „Ikos.“ zur Behandlung kommenden Diedergruppen \(G_6\).}, wird dabei die Gesamtheit der in einer bestimmten Horizontalreihe von (4) \Go{de-1-2-4-s6}{§ 6} enthaltenen Modulsubstitutionen \NFolio{I}{288}zugeordnet sein; der einzelnen Modulsubstitution aber entspricht umgekehrt nur eine bestimmte Operation der \(G_6\). Es ist bei isomorpher Zuordnung zweier Gruppen ein allgemeiner Satz, dass der identischen Substitution 1 der Gruppe kleinerer Ordnung in der anderen Gruppe die Substitutionen einer in dieser ausgezeichneten Untergruppe zugeordnet sind. Das trifft hier, wie wir bemerken, in der That zu, indem der Operation 1 der \(G_6\) die Substitutionen \(v\) der \(\Gamma_6\) entsprechen.

Hier nun sogleich unsere weitere Verwertung der Diedergruppe \(G_6\). Innerhalb derselben kommen zwei Arten cyclischer Untergruppen in Betracht\Fn{Man sehe über die Structur der Diedergruppe „Ikos.“ p. 9 u. f. und vergleiche übrigens auch die Formelgruppe (3) des Textes.}. Erstlich haben wir eine in der \(G_6\) ausgezeichnete Untergruppe dritter Ordnung \(G_3\), welche die Substitutionen 1, \(V_1\), \(V_2\) umfasst, sodann sind drei gleichberechtigte \(G_2\) der zweiten Ordnung zu nennen, welche einzeln neben der Identität 1 noch die Substitutionen \(V_3\) bez. \(V_4\), \(V_5\) enthalten. \emph{Jeder dieser vier Untergruppen ist nun in der isomorphen Gruppe \(\Gamma\) notwendig eine Untergruppe zugeordnet,} so dass wir dergestalt im ganzen zur Kenntnis von vier neuen Untergruppen der Modulgruppe gelangen. Da haben wir erstlich der \(G_3\) entsprechend eine Untergruppe, in welcher die Substitutionen der ersten drei Reihen des Schemas (4) \Go{de-1-2-4-s6}{§ 6} vereint sind. Wollen wir ihr entsprechend die Substitutionen der Gesamtgruppe \(\Gamma\) in ein Schema anordnen analog, wie (4) \Go{de-1-2-4-s6}{§ 6} der \(\Gamma_6\) entspricht, so ordnen sich die ersten drei Reihen von (4) \Go{de-1-2-4-s6}{§ 6} nun in der ersten Horizontalreihe des neuen Schemas an, die folgenden drei Reihen von (4) \Go{de-1-2-4-s6}{§ 6} aber in einer zweiten. \emph{Wir haben also eine Untergruppe vom Index zwei, \(\Gamma_2\), gefunden und bestätigen noch mühelos, dass sie in \(\Gamma\) ausgezeichnet enthalten ist.}

In völlig gleicher Weise finden wir, \emph{dass den drei gleichberechtigten Untergruppen \(G_2\) der \(G_6\) in der Modulgruppe drei gleichberechtigte Untergruppen vom Index drei \(\Gamma_3\), \(\Gamma_3'\), \(\Gamma_3''\) entsprechen,} welche einzeln neben den Substitutionen der \(\Gamma_6\) bez. noch diejenigen der vierten, fünften und sechsten Reihe (4) \Go{de-1-2-4-s6}{§ 6} umfassen. In der That folgt ja die Existenz dieser Untergruppen auch schon direct aus den in der mittleren Reihe von (3) angegebenen Formeln. Nur dass sie gleichberechtigt sind, könnte man auch noch auf directem Wege zu bestätigen wünschen. Aber in der That findet man durch Rückgang auf die unter (3) \Go{de-f-I-281}{p. 281} angegebene Bedeutung der Substitutionen \(V_k\)
\[V_1^{-1}\cdot v_gV_3\cdot V_1=v_h\cdot V_1^{-1}V_3V_1=v_hV_5,\]
sowie andrerseits
\NFolio{I}{289}\[V_2^{-1}\cdot v_mV_3\cdot V_2=v_n\cdot V_2^{-1}V_3V_2=v_nV_4,\]
wodurch die Gleichberechtigung der drei in Rede stehenden Untergruppen \(\Gamma_3\) zur Evidenz gebracht ist.

\SecHead{\SecMark{1-2-4-s9}{§ 9. Die Fundamentalbereiche F₃ der gleichberechtigten Γ₃}}{§ 9.}{Die Fundamentalbereiche \(F_3\) der gleichberechtigten \(\Gamma_3\).}
Für die drei gleichberechtigten Untergruppen \(\Gamma_3\) des vorigen Paragraphen sollen nunmehr zugehörige Fundamentalbereiche angegeben werden, was durch zweckmässigen Gebrauch des Fundamentalbereichs der Untergruppe \(\Gamma_6\) ohne besondere Mühe gelingt. Beginnen wir sogleich mit der ersten unter unseren drei Gruppen \(\Gamma_3\), welche die Substitutionen \(v_k\), \(v_kV_3\) enthält, erinnern uns der expliciten Gestalt der \(V_3\), welche keine andere ist als die Substitution \(S\), und nehmen übrigens den Fundamentalbereich der \(\Gamma_6\) in seiner ursprünglichen durch \Go{de-fig-1-067}{Fig. 67} oder 68 (\Go{de-f-I-276}{p. 276}, 279) gegebenen Gestalt an.

Da \(\Gamma_6\) in der vorliegenden \(\Gamma_3\) als Untergruppe enthalten ist, so kann man für irgend einen beliebig in der Halbebene aufgegriffenen Punkt einen bezüglich der \(\Gamma_3\) äquivalenten im Bereich \Go{de-fig-1-068}{Fig. 68} sicher nachweisen. Liegt dann etwa dieser äquivalente Punkt nicht von selbst schon innerhalb der beiden zur imaginären Axe parallelen Geraden \(x=\pm\frac{1}{2}\), so können wir ihn ersichtlich durch Ausübung der Substitution \(V_3=S\) oder \(V_3^{-1}=S^{-1}\), welche ja beide der \(\Gamma_3\) angehören, in den zwischen diesen beiden Geraden verlaufenden Teil des Bereiches \Go{de-fig-1-068}{Fig. 68} hinein verlegen. Dieser hierneben in \Go{de-fig-1-071}{Fig. 71} zur Darstellung gebrachte Teil des Fundamentalbereichs der \(\Gamma_6\) weist sonach für jeden Punkt der Halbebene einen bezüglich der \(\Gamma_3\) äquivalenten auf. Aber es kann andrerseits keine zwei bezüglich der \(\Gamma_3\) äquivalente Punkte \(\omega\), \(\omega'\) in seinem Innern geben. Sicher ist nämlich ausgeschlossen, dass zwei solche etwa existierende Punkte durch eine Substitution \(v\) mit einander correspondieren. Es wäre somit
\[\omega'=v_kV_3(\omega).\]
Nun ist aber bei der Lage von \(\omega\) entweder \(V_3(\omega)\) oder \(V_3^{-1}(\omega)\) im Bereiche der \Go{de-fig-1-068}{Fig. 68} gelegen. Nennen wir diesen Punkt \(\omega''\), so wäre \(\omega=V_3^{\pm 1}(\omega'')\) und \(\omega'=v_kV_3V_3^{\pm 1}(\omega'')=v_l(\omega'')\), eine Gleichung, die deshalb unmöglich ist, weil wir in \Go{de-fig-1-068}{Fig. 68} einen Fundamentalbereich der \(\Gamma_6\) besitzen. \emph{Wir erkennen sonach in Figur \(71\) einen Fundamentalbereich \NFolio{I}{290}der Gruppe \(\Gamma_3\)}\Fn{Wir haben hier eine neue Bestätigung des in der Note \Go{de-f-I-284}{p. 284} angegebenen Satzes. In der That bemerke man, dass \(\Gamma_6\) innerhalb der \(\Gamma_3\) Untergruppe vom Index zwei ist; dem entspricht es denn, dass sich der Fundamentalbereich der \(\Gamma_6\) aus zwei Fundamentalbereichen der \(\Gamma_3\) zusammensetzen lässt, was am anschaulichsten durch Vergleich der \Go{de-fig-1-071}{Figuren 71} und 69 (\Go{de-f-I-281}{p. 281}) hervortritt.} und haben nur noch festzusetzen, welche Randpunkte dem Bereiche zugehören sollen. In der That sind diese ja wieder paarweise bezüglich der \(\Gamma_3\) äquivalent, indem die linke gerade Grenzlinie durch Anwendung von \(V_3=S\) in die rechte übergeht, die beiden unteren kreisförmigen Randcurven aber vermöge der Substitution \(v=t\) correspondieren. Diesem Sachverhalte entsprechende Festsetzungen, welche wohl keiner weiteren Erläuterung bedürfen, sind in \Go{de-fig-1-071}{Fig. 71} angedeutet.

\Figure{1-071}{Fig.~71.}
Für die beiden Gruppen \(\Gamma_3'\) und \(\Gamma_3''\) tritt eine völlig analoge Überlegung ein, die wir eben deshalb hier nicht ins einzelne auszuführen brauchen. Bei der \(\Gamma_3'\) beachte man, dass \(V_4\) mit der Substitution \(T\) identisch ist, und dass deshalb in dem in \Go{de-fig-1-072}{Fig. 72} angedeuteten Bereiche für jeden Punkt der Halbebene ein bezüglich \(\Gamma_3'\) äquivalenter zu finden ist. Da sich aber auch keine zwei bezüglich \(\Gamma_3'\) äquivalente Punkte in demselben finden lassen, \emph{so ist er Fundamentalbereich von \(\Gamma_3'\).} Ebenso findet man den Fundamentalbereich für \(\Gamma_3''\) in der in \Go{de-fig-1-073}{Fig. 73} gegebenen Gestalt.

\Figure{1-072}{Fig.~72.}
Hier ist es nun besonders lehrreich, die Beziehungen der drei gefundenen Fundamentalbereiche unter einander näher zu verfolgen, und wir entwickeln zuvörderst einen darauf bezüglichen allgemeinen Satz. Irgend eine unserer bisher gefundenen Untergruppen nennen wir \(\Gamma_\mu\) und bezeichnen deren Substitutionen vorübergehend selbst wieder durch 1, \(v_1\), \(v_2\), \(\cdots\), während ihr Fundamentalbereich \(F_\mu\) heissen soll. Es giebt dann zum beliebigen Punkt \(\omega'\) der Halbebene nur einen bezüglich \(\Gamma_\mu\) äquivalenten Punkt \(\omega\) in \(F_\mu\):
\[\omega'=v_k(\omega). \tag{1}\] \NFolio{I}{291}Jetzt führen wir irgend eine beliebige Modulsubstitution erster Art \(V\) aus, die wir uns wieder im Sinne von \Go{de-f-I-166}{p. 166} durch eine „Bewegung“ der Halbebene in sich bewerkstelligt denken. Der Fundamentalbereich \(F_\mu\) gehe dergestalt über in den Bereich \(F_\mu'\), wobei die neuen Randcurven gerade in der Folge einander zugeordnet sein sollen, wie die ursprünglichen. Zugleich gehen durch unsere Transformation die beiden soeben mit \(\omega\) und \(\omega'\) bezeichneten, durch (1) verbundenen Punkte in \(\omega_1=V(\omega)\) und \(\omega_1'=V(\omega')\) über, welche letztere dann offenbar durch:
\[\omega_1'=Vv_kV^{-1}(\omega_1)\]
verbunden sind. Unter Rücksicht auf die Bedeutung von \(F_\mu\) folgt sonach ohne weiteres, dass ein beliebiger Punkt der Halbebene in einen und nur einen Punkt des Bereiches \(F_\mu'\) durch eine Substitution aus der Reihe \(Vv_0V^{-1}\), \(Vv_1V^{-1}\), \(Vv_2V^{-1}\), \(\cdots\) übergeführt werden kann. Aber das sind gerade die Substitutionen der mit \(\Gamma_\mu\) gleichberechtigten Untergruppe \(\Gamma_\mu'=V\Gamma_\mu V^{-1}\), so dass wir den Satz gewonnen haben: \emph{Transformieren wir irgend eine vorliegende Untergruppe durch eine Modulsubstitution erster Art \(V\), so erhalten wir einen Fundamentalbereich der neuen Untergruppe aus dem der ersteren, indem wir auf diesen die zu \(V\) inverse Substitution \(V^{-1}\) ausüben.}

\Figure{1-073}{Fig.~73.}
Diesen Satz wolle man nun durch Einzelbetrachtung der drei für die Untergruppen \(\Gamma_3\) angegebenen Fundamentalbereiche bestätigen. Es ist, wie man durch explicite Rechnung sofort beweist, z. B.
\[T^{-1}\Gamma_3T=\Gamma_3'',\quad S^{-1}\Gamma_3'S=\Gamma_3''. \tag{2}\]
Demgemäss muss der in \Go{de-fig-1-071}{Fig. 71} gezeichnete Bereich durch Ausführung der Substitution \(T\) in den in \Go{de-fig-1-073}{Fig. 73} dargestellten Bereich übergehen. Bei der Eigenart der früher ausführlich geschilderten, \(T\) entsprechenden Ebenenbewegung ist dies sofort evident. Wenden wir des ferneren, der zweiten Gleichung (2) entsprechend, auf den Bereich \Go{de-fig-1-072}{Fig. 72} die Substitution \(S^{-1}\) an, so erhalten wir den hierneben (\Go{de-fig-1-074}{Fig. 74}) angegebenen Bereich, der ein Fundamentalbereich der Untergruppe \(\Gamma_3''\) sein muss. Derselbe hat nun freilich nicht direct die in \Go{de-fig-1-073}{Fig. 73} angegebene Gestalt, doch geht er leicht ersichtlich durch „erlaubte Abänderung“ in diese über. In der \NFolio{I}{292}That brauchen wir nur vom Bereiche \Go{de-fig-1-074}{Fig. 74} das links von der Geraden \(x=-1\) gelegene Stück desselben abzutrennen und für sich vermöge der zur Untergruppe gehörenden Substitution \(S^2\) zu transformieren, um dergestalt direct zu \Go{de-fig-1-073}{Fig. 73} zurückzugelangen.

\Figure{1-074}{Fig.~74.}
An dem jetzt vorliegenden Material der zu den \(\Gamma_3\) gehörigen Fundamentalbereiche hat sich sonach unser allgemeiner Satz über die Fundamentalbereiche gleichberechtigter Untergruppen völlig bestätigt.

\SecHead{\SecMark{1-2-4-s10}{§ 10. Erneute Betrachtung des Fundamentalbereichs F₆ der Untergruppe Γ₆}}{§ 10.}{Erneute Betrachtung des Fundamentalbereichs \(F_6\) der Untergruppe \(\Gamma_6\).}
Zu neuen Gesichtspunkten gelangen wir durch Anwendung des allgemeinen im vorigen Paragraphen gewonnenen Satzes auf den Fundamentalbereich \(F_6\) der ausgezeichneten Untergruppe \(\Gamma_6\). Indem wir auf \(F_6\) die Substitution erster Art \(V^{-1}\) ausüben, geht dieser Bereich in \(F_6'\) über, der als Fundamentalbereich zu der mit \(\Gamma_6\) gleichberechtigten Untergruppe \(\Gamma_6'=V^{-1}\Gamma_6V\) gehört. Aber als ausgezeichnete Untergruppe ist \(\Gamma_6\) nur mit sich selbst gleichberechtigt, so dass auch \(F_6'\) Fundamentalbereich von \(\Gamma_6\) ist und also durch erlaubte Abänderung in \(F_6\) selbst übergeführt werden kann. \emph{Von erlaubter Abänderung abgesehen wird sonach der Fundamentalbereich \(F_6\) der ausgezeichneten Untergruppe \(\Gamma_6\) durch jede Modulsubstitution erster Art in sich selbst transformiert.}

Wenn wir diesen Satz explicite an den Figuren prüfen wollen, so ist keineswegs erforderlich, dass wir nun auch jede Modulsubstitution erster Art zur Ausübung bringen und dabei das Verhalten von \(F_6\) prüfen. Es genügt vielmehr, die sechs Substitutionen des Repräsentantensystems oder, wofern wir, was hier zweckmässiger ist, die in \Go{de-fig-1-068}{Fig. 68} (\Go{de-f-I-279}{p. 279}) gegebene Gestalt des Fundamentalbereichs \(F_6\) zu Grunde legen, diejenigen sechs Substitutionen auszuüben, durch welche das Elementardreieck 1 dieser Figur in deren sechs schraffierte Dreiecke übergeführt wird; denn die Substitutionen \(v\) der \(\Gamma_6\) selbst werden ja \(F_6\) sicher von erlaubter Abänderung abgesehen in sich überführen. Aber wir können hier noch eine weitere Reduction vornehmen. Zeigt sich nämlich, dass \(F_6\) im oft genannten Sinne sowohl durch \(S\) als \(T\) in sich übergeführt wird, so wird dieser Bereich auch durch jede andere Modulsubstitution in sich transformiert, denn jede lässt sich aus \(S\) und \(T\) erzeugen.

Die Wirkung dieser beiden Operationen wolle man nun in der That an \Go{de-fig-1-068}{Fig. 68} verfolgen. Aufs leichteste erledigt sich zunächst die Substitution \(T\); denn bei der Art, wie die Elementardreiecke der Modulteilung durch Ausübung der Substitution \(T\) paarweise permutiert werden, ist sofort evident, dass \(T\) den in \Go{de-fig-1-068}{Fig. 68} gezeichneten Dreieckscomplex \NFolio{I}{293}gerade in sich überführt, wobei dann aber auch die durch die Pfeile angedeutete Beziehung der Randcurven auf einander nach wie vor dieselbe ist. Wenden wir \(S\) auf \(F_6\) an, so bekommen wir zuvörderst einen zwischen den beiden Geraden \(x=0\) und \(x=2\) gelegenen Bereich \(F_6'\). Indessen machen wir hier von der erlaubten Abänderung Gebrauch, dass wir die rechts von \(x=1\) liegende Hälfte von \(F_6'\) abtrennen und vermöge der zur \(\Gamma_6\) gehörenden Substitution \(S^{-2}\) an der relativ äquivalenten Stelle wieder anhängen. Dergestalt wird man wiederum zur Gestalt \Go{de-fig-1-068}{Fig. 68} von \(F_6\) zurückgeführt, so dass sich die oben angegebene Eigenschaft dieses Bereiches thatsächlich bestätigt hat. Übrigens bemerkt man leicht, dass sich bei derartigen Transformationen von \(F_6\) in sich eine feste Regel über die Zugehörigkeit der Randpunkte zum Bereich nicht aufrecht erhalten lässt. Rechnen wir z. B. die in \Go{de-fig-1-067}{Fig. 67} (\Go{de-f-I-276}{p. 276}) stark markierten Randcurven des Bereichs \(F_6\) demselben zu und üben nun etwa die Operation \(T\) aus, so werden diese stark gezeichneten Randcurven gerade in die beiden anderen Seiten des Kreisbogenvierecks \(F_6\) übergeführt. Zweckmässiger Weise wird man also hier überhaupt unentschieden lassen, welche von je zwei einander zugeordneten Randcurven des Bereiches \(F_6\) diesem zugehören soll.

Die Ausübung der Operationen \(S\) und \(T\) hat sich hier noch einigermassen einfach bewerkstelligen lassen. Wollten wir aber auch noch andere Operationen \(V\) direct ausüben, ohne von ihrer Zusammensetzung aus \(S\) und \(T\) Gebrauch zu machen, so würden wir schwerfälligen Betrachtungsweisen nicht immer aus dem Wege gehen können. In der That wird man auch bei Untersuchungen der vorliegenden Art den fortwährenden Gebrauch „erlaubter Abänderungen“ nur als einen Notbehelf ansehen müssen, den wir um so lieber vermeiden werden, da es wirklich eine andere Massnahme giebt, welche die gerade gefundenen Eigenschaften von \(F_6\) zur unmittelbaren Anschauung bringt. Bei diesen Eigenschaften ist, wie man bemerkt, einzig die Aufeinanderfolge der Elementardreiecke von \(F_6\) wesentlich, wie sie sich in deren Lagerung und in der durch die Pfeile der \Go{de-fig-1-068}{Fig. 68} angedeuteten Zuordnung der Randcurven des Bereiches \(F_6\) ausspricht. Jede etwa stetig verlaufende Formänderung von \(F_6\), welche die Aufeinanderfolge der Dreiecke dieses Bereiches intact lässt, giebt uns daher eine neue Gestalt für \(F_6\), welche ihrerseits ebenfalls geeignet ist, die am Eingang des Paragraphen aufgestellte Eigenschaft von \(F_6\) der Anschauung vorzuführen. Wir wollen uns dementsprechend jetzt \(F_6\) aus dem Zusammenhang der \(\omega\)-Halbebene herausgeschnitten denken, und eine besondere stetige Formänderung mit dem so isolierten Bereiche vornehmen. Die \NFolio{I}{294}so entstehende neue Gestalt unseres Bereiches erweist sich dann thatsächlich zur Veranschaulichung der in Rede stehenden Eigenschaften von \(F_6\) besonders geeignet, wie wir denn auch auf diesem Wege zum weiteren Verfolg der in den voraufgehenden \Go{de-1-2-4-s8}{§§ 8} und 9 gegebenen Entwicklungen wichtigste Hilfsmittel gewinnen werden.

\SecHead{\SecMark{1-2-4-s11}{§ 11. Zusammenlegung des Fundamentalbereichs F₆ zur diedrisch geteilten Kugel. Beziehung der Diederteilung auf die Modulteilung}}{§ 11.}{Zusammenlegung des Fundamentalbereichs \(F_6\) zur diedrisch geteilten Kugel. Beziehung der Diederteilung auf die Modulteilung.}
Wir haben bereits oben (vgl. \Go{de-fig-1-020}{Fig. 20} \Go{de-f-I-79}{p. 79}) Gelegenheit gehabt, von einer gewissen stetigen Formänderung eines Kreisbogendreiecks mit paarweise auf einander bezogenen Randpunkten zu handeln, aus welchem wir damals eine einfach bedeckte Ebene herstellten. Einen ähnlichen Änderungsprocess wollen wir jetzt mit dem Kreisbogenviereck \Go{de-fig-1-068}{Fig. 68} (\Go{de-f-I-279}{p. 279}) vornehmen, dessen Randpunkte ja auch in der durch die Pfeile angezeigten Weise zu Paaren auf einander bezogen sind. Möge das Viereck eine stetig verlaufende Dehnung erfahren, wobei die einander zugeordneten Randpunkte mehr und mehr einander genähert werden. Es schien zweckmässig, diesen Vorgang durch eine Reihe von Zeichnungen zu erläutern, die in \Go{de-fig-1-075a}{Fig. 75a}, b, c, d zusammengestellt sind\Fn{Ersichtlich stehen die geometrischen Massnahmen des Textes in engster Beziehung zu den \Go{de-f-I-81}{p. 81}, 82 durchgeführten Überlegungen (insbesondere vergleiche man die damaligen \Go{de-fig-1-024}{Figuren 24} und 25 mit den jetzigen 75b, c, d). Die Verwandtschaft der beiderseitigen Entwicklungen werden wir späterhin mit Hilfe von bezüglichen functionentheoretischen Sätzen des folgenden Abschnitts leicht überblicken.}. Dieselben überheben uns \NFolio{I}{295}der Mühe, noch weiter bei den Einzelheiten der Formänderung zu verweilen, und wir werden demnach sogleich das endliche Resultat derselben in Augenschein nehmen. Wir wollen nämlich schliesslich die auf einander bezogenen Randpunkte, welche in der \(\omega\)-Halbebene bezüglich \(\Gamma_6\) äquivalent waren, zur Coincidenz bringen und geradezu zusammengeheftet uns vorstellen. So entspringt \Go{de-fig-1-076}{Fig. 76}, in welcher wir direct unsere frühere \Go{de-fig-1-012}{Fig. 12} (\Go{de-f-I-70}{p. 70}) wieder erkennen. Wenn wir nun noch zur Projection dieser Figur auf die Kugeloberfläche gehen, wie sie oben \Go{de-fig-1-013}{Fig. 13} (\Go{de-f-I-72}{p. 72}) giebt, so haben wir diejenige Gestalt erhalten, in welche wir den Bereich \(F_6\) umwandeln wollten. Wir haben so das Resultat: \emph{Durch stetige Deformation des Fundamentalbereichs der Untergruppe \(\Gamma_6\) kann man aus demselben die diedrisch geteilte Kugel} (\Go{de-fig-1-013}{Fig. 13}) \emph{herstellen.}

\Figure{1-075a}{Fig.~75a.}
\Figure{1-075b}{Fig.~75b.}
\Figure{1-075c}{Fig.~75c.}
\Figure{1-075d}{Fig.~75d.}
Dass wir soeben am Schlusse der stetigen Formänderung geradezu die diedrisch geteilte Kugel erhielten, wird für die Anschaulichkeit der durchgeführten Massnahme nur ein Gewinn sein. Inzwischen können wir den Deformationsprocess von \(F_6\), der schliesslich zur Zusammenheftung der auf einander bezogenen Randcurven von \(F_6\) führt, noch in mannigfaltigst abgeänderter Weise durchführen. Da hätten wir die diedrisch geteilte Ebene oder Kugel in irgend einer verzerrten Form gewonnen; aber immer wären die „Lagenverhältnisse“ der Dreiecke gegen einander doch die nämlichen geblieben, und wir könnten in der That auch jede solchergestalt entstehende Figur zu der Mehrzahl der Anwendungen benutzen, die wir mit \Go{de-fig-1-076}{Fig. 76} im Sinne haben. --- Bemerken wir übrigens hier sogleich, dass sich in analoger Weise auch die Bereiche \(F_3\) der \(\Gamma_3\) zu einfach überdeckten Ebenen (oder Kugeln) zusammenlegen lassen, wie wir das in einem der nächsten Paragraphen wirklich durchführen werden. Die Verallgemeinerung unserer Massnahme besprechen wir im nächsten Kapitel; dieselbe wird für unsere gruppentheoretischen, sowie functionentheoretischen Erörterungen allgemein von weitgehendster Bedeutung sein.

\Figure{1-076}{Fig.~76.}
\NFolio{I}{296}Kehren wir nunmehr zum Fundamentalbereich \(F_6\) und zur gewonnenen abgeänderten Form desselben zurück. Es erscheint zuvörderst als das Wichtigste, dass relativ äquivalente Punkte in der neuen Gestalt von \(F_6\) zu identischen geworden sind. Diese Bemerkung bezieht sich zunächst nur auf die Randpunkte des Fundamentalbereichs in der \(\omega\)-Halbebene, man kann sie aber auch leicht auf die Punkte der \(\omega\)-Halbebene überhaupt ausdehnen. Die Dreiecke des Fundamentalbereichs \(F_6\) sind den Dreiecken der Diederteilung (\Go{de-fig-1-013}{Fig. 13}, \Go{de-f-I-72}{p. 72}) wechselweise eindeutig zugeordnet. Wir können aber auch ohne Störung dieser Sachlage die Auffassung in folgender Weise verallgemeinern. Das Doppeldreieck 1 des Bereiches \(F_6\) ordnen wir demjenigen Doppeldreieck der Diederteilung zu, in welches jenes bei der beschriebenen Umgestaltung von \(F_6\) übergeführt wird, wobei dann auch die Seiten des einen Dreiecks eindeutig denen des anderen zugeordnet sind. Nun wollen wir überhaupt jedem Dreiecke der Modulteilung ein Dreieck der Diederteilung zuweisen, indem wir für die Beziehung der Modulteilung auf die Diederteilung die Bestimmung aufstellen, \emph{dass benachbarten Dreiecken der einen Teilung immer im gleichen Sinne benachbarte Dreiecke der anderen Teilung zugeordnet sein sollen.} „Im gleichen Sinne benachbart“ nennen wir die Dreiecke jedes dieser beiden Paare deshalb, weil sie so neben einander liegen sollen, dass die gemeinsame Seite des einen Dreieckpaares auch wirklich der gemeinsamen Seite des andern Paares entspricht. Durch unsere Festsetzungen sind übrigens die Dreiecke der einen Teilung denen der anderen nur erst als ganze zugeordnet, wobei freilich die Ecken und Seiten des einen Dreiecks denen eines ihm entsprechenden Dreiecks der anderen Teilung eindeutig zugewiesen sind. Inzwischen erleichtert es die Ausdrucksweise weiterhin sehr, wenn wir auch die inneren Punkte des einen Dreiecks denen des anderen eindeutig zuweisen. Wie wir dies des näheren ausführen, bleibt hier willkürlich; nur werden wir so zuordnen, dass ein stetiger Weg im einen Dreieck einem gleichfalls stetig verlaufenden Wege im anderen entspricht. Überdies geben wir folgende Vorschrift: Zeigt sich, dass ausser einem ersten Moduldreiecke noch ein zweites durch unsere Festsetzungen einem gewissen Diederdreiecke zugeordnet ist, so weisen wir die Punkte des letzteren den Punkten dieses zweiten Moduldreiecks derart zu, \emph{dass äquivalente Punkte jener beiden Moduldreiecke jedesmal dem nämlichen Punkte des Diederdreiecks entsprechen.}

Man sieht, dass solchergestalt thatsächlich die Beziehung von \(F_6\) auf die Diederteilung, wie wir sie vorhin durch \Go{de-fig-1-075a}{Fig. 75} hergestellt hatten, getroffen wird. Inzwischen hat unsere jetzige Auffassung einen weiteren Spielraum. Mögen wir nämlich von irgend einem Punkte \(\omega\) in \(F_6\) eine \NFolio{I}{297}stetig verlaufende Bahn zum relativ äquivalenten Punkte \(s(\omega)\) ziehen und andrerseits bei der festgesetzten Beziehung der Modulteilung auf die Diederteilung in der letzteren den entsprechenden Weg verzeichnen. Dieser wird in dem \(\omega\) zugeordneten Punkte beginnen und wird, wie man mühelos sieht, auf geschlossenem Wege zuletzt zu seinem Anfangspunkte zurückführen. Das also ist jetzt überhaupt die Sachlage, \emph{dass je zwei relativ äquivalente Punkte \(\omega\) auf denselben Punkt der Diederteilung bezogen sind.} In Übereinstimmung hiermit werden wir sagen dürfen: \emph{Einem einzelnen Doppeldreieck der Modulteilung entspricht immer ein bestimmtes Doppeldreieck der Diederteilung, während umgekehrt dem einzelnen Doppeldreieck dieser letzteren Teilung stets die Gesamtheit der unendlich vielen mit einem bestimmten Doppeldreieck von \(F_6\) relativ äquivalenten Moduldreiecke entspricht.}

Durch die Zusammenlegung von \(F_6\) zur Diederteilung haben wir sonach erreicht, dass den abstracten Vorstellungen, welche den Ausführungen des \Go{de-1-2-4-s8}{§ 8} zu Grunde liegen, eine concrete geometrische Deutung zuerteilt ist. Dort wollten wir alle Substitutionen \(V_i\), \(v_1V_i\), \(v_2V_i\), \(\cdots\) für identisch ansehen: Hier sind beim Fortgang von der \(\omega\)-Halbebene zum Dieder thatsächlich alle jenen Substitutionen zugeordneten Doppeldreiecke in ein einziges Doppeldreieck der Diederteilung übergegangen.

Alle diese Ausführungen finden in entsprechender Weise auch auf die Fundamentalbereiche \(F_3\) der \(\Gamma_3\) Anwendung, wie wir wenigstens zum Teil baldigst belegen werden. Vorerst aber fügen wir hier sogleich diejenigen weiter sich hier anschliessenden besonderen Folgerungen an, welche allein bei der \(\Gamma_6\), als einer „ausgezeichneten“ Untergruppe, statthaben.

\SecHead{\SecMark{1-2-4-s12}{§ 12. Deutung der Gruppe G₆ an der diedrisch geteilten Kugel. Regularität des Fundamentalbereichs F₆}}{§ 12.}{Deutung der Gruppe \(G_6\) an der diedrisch geteilten Kugel. Regularität des Fundamentalbereichs \(F_6\).}
Hat sich soeben die neue Gestalt, in welche wir den Fundamentalbereich \(F_6\) überführten, bereits für die geometrische Deutung der den \Go{de-1-2-4-s8}{§ 8} begründenden Überlegungen als zweckmässig erwiesen, so werden wir dieselbe jetzt vor allem auch für die Entwicklungen des vorletzten Paragraphen (\Go{de-f-I-292}{p. 292}, 293) verwerten. Der in der \(\omega\)-Halbebene lagernde Fundamentalbereich \(F_6\) der \(\Gamma_6\) als einer \emph{ausgezeichneten} Untergruppe der Modulgruppe hatte die Eigenschaft, durch die sechs Substitutionen 1, \(V_1\), \(V_2\), \(\cdots\), \(V_5\) von erlaubten Abänderungen abgesehen in sich selbst übergeführt zu werden. Das kommt nun in sehr viel anschaulicherer Weise bei der Diederteilung zur Geltung. Bei ihr haben wir in der That nicht nötig, immer erst noch erlaubte Abänderungen vorzunehmen, \NFolio{I}{298}wie sie das Operieren mit dem ursprünglichen Bereiche \(F_6\) erschwerten: \emph{Die Diederteilung geht ohne weiteres durch die sechs Operationen, welche ein einzelnes ihrer Doppeldreiecke in ein anderes überführen, in sich selbst über.}

Hiermit haben wir nun für die Gruppe \(G_6\), die wir im \Go{de-1-2-4-s8}{§ 8} der „ausgezeichneten“ Untergruppe \(\Gamma_6\) zuordneten, die zweckmässigste Deutung gewonnen. Mögen bei der Umformung, die wir mit dem Fundamentalbereich \(F_6\) vornahmen und die uns zur Diederteilung hinführte, die Doppeldreiecke unverändert ihre Namen 1, \(V_1\), \(V_2\), \(\cdots\), \(V_5\) behalten haben. Da werden wir dann offenbar der Operation der \(G_6\), die wir oben durch \(V_k\) bezeichneten, diejenige Diederdrehung zuordnen, welche das Diederdreieck 1 nach \(V_k\) verschiebt. Man erkennt (durch Rückgang auf die „Modulsubstitutionen“ \(V_k\)) aufs leichteste, \emph{dass hierdurch \(G_6\) auf die Gruppe der Diederdrehungen holoedrisch isomorph bezogen ist.} Der Diedertypus unserer \(G_6\), den wir oben (\Go{de-f-I-287}{p. 287}) in abstracter Weise erschlossen hatten, wird also durch die Zusammenlegung des Bereiches \(F_6\) von vornherein evident.

Jetzt wollen wir umgekehrt den Namen der „regulären“ Kugelteilung, welcher doch u. a. auch für die Diederteilung im Gebrauch ist, zugleich auf den Fundamentalbereich \(F_6\) der \(\omega\)-Halbebene übertragen. \emph{Wir wollen denselben selbst einen regulären nennen und bezeichnen also als Regularität die oft genannte Eigenschaft des Bereiches \(F_6\), durch alle sechs Operationen des Repräsentantensystems der \(\Gamma_6\) von erlaubter Abänderung abgesehen in sich transformiert zu werden.} Wir werden (im folgenden Paragraphen) demgegenüber die Fundamentalbereiche der Untergruppen \(\Gamma_3\) (\Go{de-fig-1-071}{Fig. 71}--73) als irregulär bezeichnen. Die hier in Rede stehende Eigenschaft des Fundamentalbereichs \(F_6\), durch alle sechs Operationen 1, \(V_1\), \(V_2\), \(\cdots\), \(V_5\) in sich übergeführt zu werden, war übrigens, wie wir schon wiederholt betonten, eine Folge des Umstandes, dass \(\Gamma_6\) in der Gesamtgruppe \(\Gamma\) ausgezeichnet ist. \emph{Die Regularität des Fundamentalbereichs \(F_6\) ist sonach die geometrische Erscheinungsform der Thatsache, dass \(\Gamma_6\) ausgezeichnete Untergruppe der Modulgruppe \(\Gamma\) ist.}

Äusserlich lässt sich die genannte Regularität zur vollen Anschaulichkeit allein an dem zur Diederkugel zusammengelegten Bereich \(F_6\) bringen, wo sie sich durch die regelmässige Anordnung der sechs Doppeldreiecke ausspricht. Vor allem ist es wichtig, dass wir hier schliesslich noch die Ecken der Elementardreiecke im zusammengelegten Bereich \(F_6\) näher in Augenschein nehmen, welche wir in sofort verständlicher Weise als mit \(\varrho\) bez. \(i\) und \(i\infty\) äquivalente Punkte benennen. Man bemerkt zunächst: \emph{Während die Punkte von \(F_6\) im allgemeinen \NFolio{I}{299}zu je sechs äquivalent sind, tritt für diese Ecken eine Reduction ein, indem wir offenbar zwei mit \(\varrho\) und je drei mit \(i\) und \(i\infty\) äquivalente Punkte in \(F_6\) zu verzeichnen haben} (cf. \Go{de-fig-1-076}{Fig. 76}, \Go{de-f-I-295}{p. 295}). Ist aber einer der beiden mit \(\varrho\) äquivalenten Punkte von sechs Elementardreiecken umlagert, \emph{so verlangt offenbar die Regularität von \(F_6\), dass dies auch vom anderen gilt;} ist einer der drei mit \(i\infty\) äquivalenten Eckpunkte von vier Elementardreiecken umlagert, so gilt zufolge der Regularität das Gleiche von den beiden anderen u. s. w., Sätze, deren Zutreffen man ja sofort durch den Anblick der Diederteilung bestätigt.

\SecHead{\SecMark{1-2-4-s13}{§ 13. Zusammenbiegung der Fundamentalbereiche F₃ zu einfach bedeckten Ebenen. Irregularität der F₃}}{§ 13.}{Zusammenbiegung der Fundamentalbereiche \(F_3\) zu einfach bedeckten Ebenen. Irregularität der \(F_3\).}
Wie wir schon in Aussicht nahmen, wollen wir nun auch die Fundamentalbereiche \(F_3\) der drei gleichberechtigten Untergruppen \(\Gamma_3\) in ganz ähnlicher Weise einer stetigen Umformung unterwerfen, wie soeben den Bereich \(F_6\). Wir werden dergestalt einerseits die Irregularität der \(F_3\) figürlich erläutern, des weiteren aber werden wir so (im folgenden Paragraphen) zu wichtigen neuen Betrachtungen vorgehen, welche sich auf die Symmetrie unserer Fundamentalbereiche beziehen.

In \Go{de-fig-1-071}{Fig. 71} (\Go{de-f-I-289}{p. 289}) ist der Fundamentalbereich \(F_3\) der ersten unserer drei Untergruppen \(\Gamma_3\) zur Darstellung gebracht. Wollen wir denselben in der That einer derartigen stetigen Formänderung unterziehen, dass die auf einander bezogenen Randcurven bis zur Coincidenz zusammengebogen werden. Das ist des näheren in \Go{de-fig-1-077a}{Fig. 77a}, b, c ausgeführt; des leichteren Überblicks wegen haben wir die Ecken der Elementardreiecke durch Buchstaben bezeichnet, und zwar benannten wir die mit \(\varrho\) äquivalenten Ecken von \(F_3\) durch \(a\), die mit \(i\) äquivalenten durch \(b\), \(b'\), endlich die mit \(i\infty\) äquivalenten Punkte \(c\), \(c'\), wie dies die drei \Go{de-fig-1-077a}{Figuren 77} anzeigen.

\Figure{1-077a}{Fig.~77a.}
\Figure{1-077b}{Fig.~77b.}
\Figure{1-077c}{Fig.~77c.}
Die in \Go{de-fig-1-077c}{Fig. 77c} gegebene Zeichnung stellt uns den fertig zusammengebogenen Bereich \(F_3\) bei möglichst bequemer Anordnung seiner \NFolio{I}{300}Teile dar. Die Ecken der Elementardreiecke sind jetzt ohne Ausnahme auf der verticalen Geraden der neuen Figur gelegen, der Punkt \(c'\) ist im Unendlichen geblieben. Die beiden Elementardreiecke, welche in der \(\omega\)-Halbebene das Doppeldreieck \(T\) zusammensetzten, sind auch in der neuen Gestalt von \(F_3\) noch eigentliche Dreiecke mit geraden oder stetig gekrümmten Seiten. Alle übrigen Dreiecke der ursprünglichen Gestalt von \(F_3\) sind dagegen, strenge genommen, Zweiecke geworden; inzwischen bezeichnen wir sie nach wie vor als Dreiecke, die dann in der einen Ecke (\(b'\) bez. \(c'\)) einen Winkel von 180° besitzen. Dem schraffierten Ausgangsdreieck der \(\omega\)-Halbebene entspricht in der dritten \Go{de-fig-1-077a}{Fig. 77} das links ausserhalb gelegene schraffierte Dreieck mit den Ecken \(a\), \(b\), \(c'\), deren letztere dem Punkte \(\omega=i\infty\) zugeordnet ist.

Die gegenseitigen Lagenverhältnisse der sechs Elementardreiecke von \(F_3\) werden jedenfalls noch deutlicher hervortreten, wenn wir die neue, geschlossene Gestalt von \(F_3\) auf die Kugeloberfläche übertragen; es wird so zugleich die scheinbare Sonderstellung des gerade erwähnten, unendlich fernen Eckpunktes \(c'\) zum Fortfall kommen. Die stereographische Projection der \Go{de-fig-1-077c}{Figur 77c} auf die Kugeloberfläche wollen wir derart vornehmen, dass die verticale Gerade jener Figur ein grösster Kreis der Kugel werde, auf dem die drei Punkte \(a\), \(b\), \(c\) äquidistant gelegen sind. Die linke Seite unserer \Go{de-fig-1-077c}{Figur 77c} überträgt sich alsdann auf die eine durch jenen grössten Kreis abgeschnittene Halbkugel, die wir (von aussen gesehen) in \Go{de-fig-1-078b}{Fig. 78b} gezeichnet haben. Die andere Halbkugel trägt eine Einteilung in drei Bereiche, welche den in \Go{de-fig-1-078b}{Fig. 78b} dargestellten bezüglich der Ebene des öfters genannten grössten Kugelkreises genau symmetrisch ist; nur wird dabei, wie ein Blick auf \Go{de-fig-1-077c}{Fig. 77c} oder auch auf die in \Go{de-fig-1-078a}{Fig. 78a} gegebene Ansicht der Kugel bestätigt, einem schraffierten Dreieck jedesmal ein freies entsprechen und umgekehrt.

\Figure{1-078a}{Fig.~78a.}
\Figure{1-078b}{Fig.~78b.}
Ziehen wir jetzt auch die beiden anderen Gruppen \(\Gamma_3'\), \(\Gamma_3''\) des \Go{de-1-2-4-s8}{§ 8} mit in Betracht. Dieselben waren mit \(\Gamma_3\) gleichberechtigt, und dem entsprach die Thatsache, dass der Fundamentalbereich \(F_3\) der \(\Gamma_3\) durch Ausübung gewisser Modulsubstitutionen in die Fundamentalbereiche \(F_3'\) und \(F_3''\) der beiden Gruppen \(\Gamma_3'\), \(\Gamma_3''\) übergeführt werden konnte. Dabei mussten freilich, wenn wir solcherart die in \Go{de-fig-1-072}{Fig. 72} und 73 angegebenen Gestalten von \(F_3'\) bez. \(F_3''\) erreichen wollten, möglicher Weise erst noch erlaubte Abänderungen vorgenommen \NFolio{I}{301}werden. Wollen wir aber nun auch unsere Bereiche \(F_3'\) und \(F_3''\) durch Zusammenbiegung auf einander bezogener Randcurven umformen, so ist es ja ganz gleichgiltig, ob wir von den \Go{de-fig-1-072}{Figuren 72}, 73 ausgehen oder von irgend welchen anderen, aus ihnen durch erlaubte Abänderungen entspringenden. Wir könnten also auch für \(F_3'\) und \(F_3''\) direct von denjenigen Gestalten ausgehen, welche durch Ausübung der Modulsubstitutionen \(T\) bez. \(S^{-1}\) aus \(F_3\) entsprangen (\Go{de-f-I-291}{p. 291}). Da aber bedenke man, dass die Wirkung dieser Modulsubstitutionen auf \(F_3\) gleichfalls durch eine stetig verlaufende Umformung dieses Bereichs erreicht werden kann\Fn{Im Sinne der \Go{de-1-2-4-s2}{§§ 2}--5 in II, 1.}; \emph{es werden demnach offenbar durch Zusammenbiegung des Fundamentalbereichs \(F_3'\) bez. \(F_3''\) der mit \(\Gamma_3\) gleichberechtigten Untergruppen \(\Gamma_3'\), \(\Gamma_3''\) Figuren entspringen, welche in der allgemeinen Anordnung ihrer Teile, auf die es hier allein ankommt, von der Figur \(77\text{c}\), bez. \(78\) nicht verschieden sein können.}

\Figure{1-079}{Fig.~79.}
Die nähere Ausführung, die wir hier für \(F_3'\) durchführen, bestätigt dies. Man wird leicht die stetige Umformung des in \Go{de-fig-1-072}{Fig. 72} dargestellten Bereiches vornehmen und gelangt am Schlusse derselben zur \Go{de-fig-1-079}{Fig. 79}, in welcher ausser der Benennung der Ecken auch noch einige bezügliche Werte von \(\omega\) zur leichteren Orientierung hinzugesetzt sind. Die so gewonnene Figur ist nun in der That, was die Lagenverhältnisse ihrer Dreiecke angeht, von der \Go{de-fig-1-077c}{Figur 77c} gar nicht verschieden. Wenn das in den ebenen Figuren noch nicht hinreichend deutlich zu Tage tritt, so wolle man \Go{de-fig-1-079}{Fig. 79} wiederum stereographisch auf die Kugeloberfläche projicieren. Richten wir diese Projection wieder so ein, dass die verticale Gerade in \Go{de-fig-1-079}{Fig. 79} auf der Kugel ein grösster Kreis wird und auf ihm die drei Punkte \(a\), \(b\), \(c\) äquidistant liegen, so werden wir in der That gerade wieder zur \Go{de-fig-1-078a}{Fig. 78} zurückgeführt. Man beachte dabei noch als wichtig, \emph{dass nun das schraffierte Dreieck mit den Ecken \(a\), \(b'\), \(c\) dem elementaren Ausgangsdreieck der \(\omega\)-Halbebene zugeordnet ist.} Auf ganz entsprechende Weise würden wir auch von \(F_3''\) aus zur \Go{de-fig-1-078a}{Fig. 78} gelangen; dann aber ist dem Ausgangsdreieck der \(\omega\)-Halbebene das dritte, auf der unteren, in \Go{de-fig-1-078b}{Fig. 78b} nicht sichtbaren Halbkugel gelegene schraffierte Dreieck zugeordnet.

In den \Go{de-fig-1-078a}{Figuren 78} tritt nun die Irregularität der \(F_3\) deutlich zu Tage. Betrachten wir z. B. die Ecken der Dreiecke, so haben wir unter ihnen zwei, wie wir kurz sagen, mit \(i\) äquivalente Punkte \(b\) und \(b'\); dieselben sind aber keineswegs für \Go{de-fig-1-078a}{Fig. 78} gleichbedeutend, vielmehr ist der erste von ihnen, nämlich \(b\), von vier, der andere \(b'\) von \NFolio{I}{302}zweien der sechs Elementardreiecke der \Go{de-fig-1-078a}{Fig. 78} umlagert. Weiter haben wir zwei mit \(i\infty\) äquivalente Punkte, nämlich \(c\) und \(c'\), und auch hier ist wieder der erste von vier, der andere von nur zwei Dreiecken umgeben.

Wir können uns auch noch in folgender Weise von der Irregularität unseres Bereiches \(F_3\) Rechenschaft ablegen: Gäbe es im Repräsentantensystem der \(\Gamma_3\) (von der Identität abgesehen) eine Substitution, welche \(F_3\) in sich überführte, möglicherweise unter Zuhilfenahme erlaubter Abänderungen, so müsste die in den \Go{de-fig-1-078a}{Fig. 78} dargestellte Kugeloberfläche mit ihrer Einteilung in sechs Teilbereiche derart in sich verschoben werden können, dass die Teilung mit sich selbst zur Deckung käme. Hier werden wir nun freilich keineswegs verlangen, dass die Verschiebung der Kugel in sich eine blosse congruente Verschiebung sein soll, wie es bei der diedrisch geteilten Kugel der Fall ist; denn wir haben ja auch bei Herstellung der in den \Go{de-fig-1-078a}{Fig. 78} gegebenen Kugelteilung gar nicht auf irgend welche bestimmte metrische Verhältnisse, sondern nur auf die Lagenbeziehungen der Dreiecke Gewicht gelegt. Demgemäss müssten wir der in Rede stehenden Kugeloberfläche bei ihrer Verschiebung in sich irgend welche stetig verlaufende Dehnungen oder Zusammenziehungen gestatten. Wir können das sogar noch abstracter auffassen, indem wir sagen: \emph{Die Kugeloberfläche müsste eine stetige eindeutige Beziehung auf sich selbst zulassen, bei der ihre Einteilung in sechs abwechselnd schraffierte und freie Dreiecke wieder sich selbst entspräche.} Des näheren müsste dabei, da unserer eindeutigen Beziehung eine Modulsubstitution erster Art zu Grunde liegen sollte, ein schraffiertes Dreieck jedesmal einem ebensolchen entsprechen, wie auch ein freies wieder nur einem freien; jeder Ecke eines Dreiecks aber müsste stets wieder eine gleichartige Ecke zugeordnet sein.

Unter Berücksichtigung dieser Gesichtspunkte versuche man nun die Kugelteilung der \Go{de-fig-1-078a}{Fig. 78} eindeutig auf sich selbst zu beziehen. Der Kreis mit den Ecken \(a\), \(b'\), \(c\cdots\) muss notwendig sich selbst entsprechen, und auf ihm ist insbesondere der Punkt \(a\) sich selbst zugeordnet. Der Punkt \(b\) könnte entweder sich selbst oder dem Punkte \(b'\) zugeordnet sein; aber letzteres ist deshalb undenkbar, weil \(b\) von vier, \(b'\) nur von zwei Elementardreiecken umgeben ist. In analoger Weise findet man, dass überhaupt alle Punkte \(a\), \(b\), \(b'\), \(c\), \(c'\) notwendig sich selbst entsprechen, womit denn der Satz evident ist: \emph{Unsere Kugelteilung lässt nur eine eindeutige Beziehung beabsichtigter Art auf sich selbst zu, und das ist die identische, bei der jeder Punkt sich selbst entspricht.} Dieses ist aber in der That, was wir hier zeigen wollten.

\NFolio{I}{303}\SecHead{\SecMark{1-2-4-s14}{§ 14. Die Symmetrie der Bereiche F₃. Der regulär-symmetrische Bereich F₆}}{§ 14.}{Die Symmetrie der Bereiche \(F_3\). Der regulär-symmetrische Bereich \(F_6\).}
Hat sich die betrachtete Kugelteilung nun auch in der That als irregulär erwiesen, so gestattet sie doch noch eine solche stetige eindeutige Beziehung auf sich selbst, bei der ein schraffiertes Dreieck jedesmal einem freien und umgekehrt entspricht. In der That bemerkte man ja bereits, dass unsere Kugelteilung (\Go{de-fig-1-078a}{Fig. 78}) in der Ebene des im vorigen Paragraphen wiederholt genannten grössten Kreises eine Symmetrieebene besass, was denn auch sofort in den ebenen \Go{de-fig-1-077c}{Figuren 77c} und 79 evident ist. Spiegelung an den verticalen Geraden dieser Figuren bringt dieselben (unter gleichzeitigem Wechsel der Schraffierung) mit sich selbst zur Deckung.

Die gefundenen Symmetrieverhältnisse haben nun umgekehrt ihre wichtigste gruppentheoretische Bedeutung, und wir gehen, um sie zu erkennen, etwa zur ursprünglichen Gestalt von \(F_3\) (\Go{de-fig-1-071}{Fig. 71}, \Go{de-f-I-289}{p. 289}) zurück. Die soeben gefundene Symmetrielinie (d. i. der oft genannte grösste Kreis der \Go{de-fig-1-078a}{Fig. 78}) zerlegt sich beim Rückgang zu \Go{de-fig-1-071}{Fig. 71} teils in die imaginäre \(\omega\)-Axe, teils in die zwei Paare von Randcurven, welche \Go{de-fig-1-071}{Figur 71} nach aussen abschliessen. Diese Linien sind Kreise der Modulteilung, und nun werden wir die besprochene Symmetrie dahin interpretieren, \emph{dass durch Spiegelung an den gemeinten Kreisen der Modulteilung der Fundamentalbereich \(F_3\) (unter Wechsel der Schraffierung und von erlaubten Abänderungen abgesehen) in sich selbst übergeführt wird.} Thatsächlich ist dies für die Spiegelung \(A\) auch in der \(\omega\)-Halbebene sofort evident; aber auch für die anderen hier in Betracht kommenden Spiegelungen \(\overline{V}\) können wir uns von der Richtigkeit des gerade behaupteten Satzes durch directe Betrachtung der \Go{de-fig-1-071}{Fig. 71} überzeugen. \emph{Umgekehrt aber wird der Fundamentalbereich \(F_3\) nicht mit sich selbst symmetrisch sein können bezüglich irgend eines der übrigen, ihn durchziehenden Kreise der Modulteilung.}

Jetzt überzeuge man sich durch eine Betrachtung, die derjenigen in \Go{de-1-2-4-s9}{§ 9} durchaus gleichkommt, von der Richtigkeit des folgenden Satzes: Transformieren wir \(F_3\) vermöge der Modulsubstitution zweiter Art \(\overline{V}\), so erhalten wir aus \(F_3\) einen Fundamentalbereich für die mit \(\Gamma_3\) in der erweiterten Modulgruppe \(\overline{\Gamma}\) gleichberechtigte Untergruppe \(\overline{V}\Gamma_3\overline{V}^{-1}\). \emph{Zeigt sich dabei, dass der so gewonnene Fundamentalbereich durch erlaubte Abänderungen wieder in \(F_3\) übergeführt werden kann, so ist \(\Gamma_3\) mit \(\overline{V}\) vertauschbar.} Durch Anwendung dieses Satzes auf die vorab entwickelten geometrischen Verhältnisse gewinnen wir das Resultat: \emph{Die Untergruppe \(\Gamma_3\) ist mit jeder solchen Spiegelung \(\overline{V}\) vertauschbar, in Bezug auf} \NFolio{I}{304}\emph{deren Spiegelkreis \(F_3\) in oft genanntem Sinne mit sich selbst symmetrisch ist.} Insbesondere ist also:
\[A\Gamma_3=\Gamma_3A,\quad B\Gamma_3=\Gamma_3B. \tag{1}\]
Demgegenüber ist aus dem Vergleich von \Go{de-fig-1-071}{Fig. 71} und 73 sofort deutlich, dass
\[C\Gamma_3C=\Gamma_3'' \tag{2}\]
sein wird; denn in der That geht \(F_3\) durch Ausübung der Spiegelung \(C\) in \(F_3''\) über.

Wir führten hier die Betrachtung ins einzelne nur für \(\Gamma_3\) durch; denn sie erledigt sich für die beiden anderen Gruppen \(\Gamma_3'\), \(\Gamma_3''\) genau in analoger Weise. Begnügen wir uns also in Ansehung dieser letzteren Gruppen damit, dass wir etwa angeben, wie die drei erzeugenden Operationen \(A\), \(B\), \(C\) der \(\overline{\Gamma}\) die \(\Gamma_3'\) und \(\Gamma_3''\) transformieren. In diesem Betracht liest man ohne Mühe aus den bezüglichen Fundamentalbereichen (\Go{de-fig-1-072}{Fig. 72}, 73) die nachfolgenden Resultate ab:
\[\begin{array}{lll} A\Gamma_3'A=\Gamma_3', & B\Gamma_3'B=\Gamma_3'', & C\Gamma_3'C=\Gamma_3', \\ A\Gamma_3''A=\Gamma_3'', & B\Gamma_3''B=\Gamma_3', & C\Gamma_3''C=\Gamma_3. \end{array} \tag{3}\]
Bei der bekannten Darstellung der Operationen \(S\) und \(T\) durch \(A\), \(B\), \(C\) (cf. Formeln (4) \Go{de-f-I-233}{p. 233}) erhält man von hier aus die Formeln (2) \Go{de-f-I-291}{p. 291} sofort wieder\Fn{Man bemerke noch: Indem z. B. \(\Gamma_3\) mit der Spiegelung \(A\) vertauschbar ist, wird diese Gruppe im früheren Sinne der Erweiterung vermöge \(A\) fähig. Wir erhalten so eine erweiterte Gruppe \(\overline{\Gamma}_3\), in welcher neben jeder schon in \(\Gamma_3\) enthaltenen Modulsubstitution erster Art \(V\) auch noch die Operation zweiter Art \(VA\) sich findet. Ein Fundamentalbereich für \(\overline{\Gamma}_3\) wird uns alsdann durch eine der beiden symmetrischen Hälften geliefert, in welche \(F_3\) (\Go{de-fig-1-071}{Fig. 71}) durch die imaginäre \(\omega\)-Axe zerlegt wird.}.

Unsere soeben auf die Symmetrie der \(F_3\) gegründeten gruppentheoretischen Betrachtungen finden nun endlich auch noch ausgedehnte Anwendung auf die Gruppe \(\Gamma_6\). Wirklich ist ja die Diederteilung (\Go{de-fig-1-013}{Fig. 13}, \Go{de-f-I-72}{p. 72}) mit sich selbst bezüglich aller ihrer vier Kreise symmetrisch und geht damit ausser durch die sechs Diederdrehungen noch durch sechs Operationen zweiter Art in sich über. Wir schliessen sofort: \emph{Der Fundamentalbereich \(F_6\) geht durch Spiegelung an irgend einem denselben durchziehenden Kreise der Modulteilung, sowie damit überhaupt durch jede Modulsubstitution zweiter Art} (möglicherweise abgesehen von erlaubten Abänderungen) \emph{in sich über.} Für die Spiegelungen \(A\), \(B\), \(C\) ist dies an der ursprünglichen Gestalt von \(F_6\) (\Go{de-fig-1-068}{Fig. 68}, \Go{de-f-I-279}{p. 279}) auch leicht direct evident. Die soeben gefundene Eigenart des Bereiches \(F_6\) wollen wir kurz dadurch kennzeichnen, \emph{dass wir den Bereich \(F_6\), bez. die Anordnung seiner zwölf Elementardreiecke regulär-symmetrisch nennen;} \NFolio{I}{305}\emph{die regulär-symmetrische Teilung des Dieders bez. des Fundamentalbereiches \(F_6\) ist uns dann ersichtlich das geometrische Bild für \Sic{k045}Thatsache, dass \(\Gamma_6\) in der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnet enthalten ist}\Fn{\(\Gamma_6\) erscheint sonach überhaupt durch jede Operation zweiter Art der Erweiterung fähig. Doch kommen wir aus leicht ersichtlichem Grunde bereits zu allen hier möglichen erweiterten Gruppen \(\overline{\Gamma}_6\), wenn wir \(\Gamma_6\) der Reihe nach mit den sechs Operationen zweiter Art \(A\), \(V_1A\), \(V_2A\), \(\cdots\), \(V_5A\) combinieren, \(V_1\), \(V_2\), \(\cdots\) in der Bedeutung von \Go{de-1-2-4-s6}{§ 6} (\Go{de-f-I-282}{p. 282}) gebraucht. Die durch Erweiterung mit \(A\) entspringende \(\overline{\Gamma}_6\) ist die im Anfang des Kapitels ausführlich betrachtete \(\overline{\Gamma}'\).}.

Selbstverständlich erscheinen noch die beiden folgenden Sätze, die wir hier nur deshalb namhaft machen, weil wir späterhin unter allgemeineren Voraussetzungen zu ihnen zurückkommen werden: \emph{Ist nur erst bekannt, dass \(F_6\) bezüglich der drei zu den Spiegelungen \(A\), \(B\), \(C\) gehörenden Symmetriekreise symmetrisch ist, so ist \(F_6\) deshalb bereits im Sinne von} \Go{de-1-2-4-s12}{§ 12} (\Go{de-f-I-297}{p. 297}) \emph{regulär und überdies an allen Kreisen der Modulteilung} (immer von erlaubten Abänderungen abgesehen) \emph{symmetrisch;} denn \(A\), \(B\), \(C\) waren Erzeugende von \(\overline{\Gamma}\). Andrerseits aber: \emph{Bemerken wir nur, dass \(F_6\) regulär und an einem Kreise der Modulteilung symmetrisch ist, so ist \(F_6\) deshalb schon an allen übrigen Kreisen dieser Teilung symmetrisch.}

Wir haben nunmehr an den Untergruppen \(\Gamma_3\) und \(\Gamma_6\) alle diejenigen Begriffsbestimmungen in ausführlicher Weise zur Erläuterung gebracht, welche jetzt sogleich für die Exposition einer allgemeinen Theorie der Untergruppen der Modulgruppe grundlegend sein werden. Indem wir aber im folgenden Kapitel zu der gerade genannten Untersuchung sehr allgemeiner Art aufrücken, werden wir dabei immer unsere \(\Gamma_3\) und \(\Gamma_6\) als zweckmässige Einzelbeispiele im Sinne behalten müssen.

\SecHead{\SecMark{1-2-4-s15}{§ 15. Vorläufige Bemerkungen über die functionentheoretische Bedeutung der Untergruppe Γ₆}}{§ 15.}{Vorläufige Bemerkungen über die functionentheoretische Bedeutung der Untergruppe \(\Gamma_6\).}
Wir nehmen hier noch Gelegenheit, auf die Beziehung unserer Untergruppe \(\Gamma_6\) zu gewissen functionentheoretischen Sätzen des dritten Kapitels im ersten Abschnitt hinzuweisen, eine Beziehung, die so unmittelbar auf der Hand liegt, dass wir unseren jetzigen Gedankengang kaum unterbrechen, indem wir sie heranziehen. Wir lernten damals (\Go{de-f-I-101}{p. 101}) in
\[\omega(\lambda)=s(0, 0, 0; \lambda) \tag{1}\]
eine Function kennen, welche die Halbebene von \(\lambda\) auf ein Kreisbogendreieck \NFolio{I}{306}der \(\omega\)-Ebene mit lauter verschwindenden Winkeln abbildete. Wie dieses Kreisbogendreieck, dessen Ecken die Punkte
\[\lambda=0, 1, \infty\]
abbildeten, in der \(\omega\)-Ebene orientiert war, blieb oben (\Go{de-f-I-111}{p. 111}, 112) unentschieden. Machen wir hier einige ergänzende Mitteilungen darüber, die gleichwohl auch hier noch einen vorläufigen Charakter tragen sollen, da wir erst im folgenden Abschnitt auf Gegenstände dieser Art ausführlich eingehen.

Man erinnere sich zuvörderst, dass ein einzelnes Elementardreieck der Modulteilung ein conformes Abbild der positiven oder negativen \(J\)-Halbebene ist. Auf den Kreisen der Modulteilung nimmt also \(J(\omega)\) stets reelle Werte an, und \Go{de-fig-1-036}{Fig. 36} (\Go{de-f-I-113}{p. 113}) lehrt, dass auf den Kreisen der einen Gattung (aus je zwei Dreiecksseiten bestehend) \(J\) stets positiv und \(\geqq 1\) ist, während auf den Kreisen der anderen Gattung die übrigen reellen Werte von \(J\) sich finden.

Man ziehe des weiteren Gleichung (5) \Go{de-f-I-15}{p. 15} zwischen \(\lambda\) und \(J\) heran oder besser sogleich \Go{de-fig-1-012}{Fig. 12} (\Go{de-f-I-70}{p. 70}), welche jene Gleichung versinnlicht. Man liest aus dieser Figur ab, dass ein reelles \(\lambda\) ein positives reelles \(J\geqq 1\) zur Folge hat, und dass umgekehrt für ein solches \(J\) auch stets \(\lambda\) reell ist. Es entspringt so der Satz: Auf den Kreisen der zur \(\Gamma_6\) gehörigen Dreiecksteilung (\Go{de-fig-1-066}{Fig. 66}, \Go{de-f-I-273}{p. 273}), welche ja gerade aus den Kreisen jener einen Gattung der Modulteilung bestand, wird \(\lambda(\omega)\) stets reell sein; umgekehrt werden aber andere Punkte \(\omega\) keine reellen Werte \(\lambda(\omega)\) tragen. Daher denn das Resultat: \emph{Ein geeigneter Ausgangszweig der Function \(\omega(\lambda)\) bildet die eine Halbebene \(\lambda\) auf das im Anschluss an die \(\overline{\Gamma}_6\) oben} (\Go{de-f-I-273}{p. 273}) \emph{mit dem Namen \(1\) belegte Kreisbogendreieck ab, während das Kreisbogenviereck, welches im Anschluss an die \(\Gamma_6\) den Namen \(1\) bekam} (\Go{de-fig-1-067}{Fig. 67}, \Go{de-f-I-276}{p. 276}), \emph{das durch den genannten Zweig entworfene conforme Abbild der gesamten \(\lambda\)-Ebene ist.}

Dieser Verhältnisse wegen kamen wir auch zur diedrischen Einteilung der \(\lambda\)-Ebene, wenn wir den Fundamentalbereich \(F_6\) der \(\Gamma_6\) durch Zusammenbiegung seiner auf einander bezogenen Randcurven deformierten (\Go{de-f-I-294}{p. 294}); denn die Ebene \(\lambda\) wird ja, wie wir früher sahen, durch ihre Beziehung zur \(J\)-Ebene gerade diedrisch eingeteilt. Die endliche Gruppe \(G_6\), von der im Voraufgehenden so oft die Rede war, findet dabei ihren analytischen Ausdruck in den sechs linearen Substitutionen von \(\lambda\), welche die Relation zwischen \(\lambda\) und \(J\) in sich transformieren. Diese linearen Substitutionen lauteten (cf. \Go{de-f-I-15}{p. 15}):
\[\begin{array}{lll} \lambda'=\lambda, & \lambda'=\frac{\lambda-1}{\lambda}, & \lambda'=\frac{1}{1-\lambda}, \\ \lambda'=1-\lambda, & \lambda'=\frac{1}{\lambda}, & \lambda'=\frac{\lambda}{\lambda-1}, \end{array}\] \NFolio{I}{307}und wir bemerken, dass sie gerade in dieser Reihenfolge den oben durch \(V_0\), \(V_1\), \(\cdots\), \(V_5\) bezeichneten Substitutionen (3), \Go{de-f-I-281}{p. 281} entsprechen.

Mag es genügen insoweit auf diese Verhältnisse eingegangen zu sein, deren endgiltige Erledigung, wie wir schon bemerkten, erst dem folgenden Abschnitte vorbehalten bleibt. Es geht aus diesen Erörterungen hervor (was später von den Gesamtentwicklungen des gegenwärtigen zweiten Abschnitts gelten wird), \emph{dass die Betrachtungen des nun zu Ende geführten Kapitels und insbesondere die dabei gegebenen Figuren nicht nur eine gruppentheoretische, sondern auch eine functionentheoretische Bedeutung haben.}

\clearpage
\UnitStart{1-2-5}{3}{II, 5. Allgemeiner Ansatz für die Behandlung der Untergruppen der Modulgruppe}{4}
\NFolio{I}{308}\ChapNo{Fünftes Kapitel.}\ChapTitle{Allgemeiner Ansatz für die Behandlung der Untergruppen der Modulgruppe.}
Das gegenwärtige Kapitel soll zeigen, dass die soeben bei der Behandlung der Gruppe \(\Gamma_6\) massgeblich gewesenen Begriffe für die sämtlichen der Modulgruppe angehörenden Untergruppen ihre Brauchbarkeit behalten. Wir nehmen bei den Erörterungen dieses Kapitels irgend eine solche Untergruppe als gegeben an und werden mit gewissen auf sie bezüglichen gruppentheoretischen Sätzen sowie namentlich mit einem ihr zugehörigen Fundamentalbereiche zu arbeiten haben. Zum voraus bemerken wir gleich, dass es sich zunächst nur um Modulsubstitutionen erster Art und also um Untergruppen von \(\Gamma\) handeln soll; Erweiterungen durch Modulsubstitutionen zweiter Art werden freilich schon im Laufe des Kapitels zwischendurch wieder in Betracht kommen. Alle Überlegungen, die wir durchführen werden, haben in den Entwicklungen des vorigen Kapitels ihr Modell; der Leser wird also gut thun, bei irgend welchen ihm entgegentretenden Schwierigkeiten immer wieder auf die ausführlicheren Darlegungen im vorigen Kapitel zurückzugehen.

Es wird kaum nötig sein, die Wichtigkeit der Überlegungen des gegenwärtigen, sowie übrigens auch des folgenden Kapitels für die ganze Theorie der elliptischen Modulfunctionen noch besonders zu betonen; sie bilden zusammen mit den functionentheoretischen Betrachtungen des folgenden Abschnitts, welche sich unmittelbar an dieselben anschliessen, das eigentliche Fundament der genannten Theorie\Fn{Vergl. hierzu wiederholt die \Go{de-f-I-142}{p. 142} unter dem Texte genannten Abhandlungen von \Name{Klein} im 14\textsuperscript{ten} Bande der Math. Annalen (1878), sodann besonders noch dessen Note: \emph{Zur Theorie der elliptischen Modulfunctionen,} in den Münchener Berichten vom Dec. 1879, (Math. Annalen Bd. 17, p. 62). Es sind dortselbst die grundlegenden Gesichtspunkte für die Entwicklungen des Textes skizziert.}.

\SecHead{\SecMark{1-2-5-s1}{§ 1. Index und Repräsentantensystem einer gegebenen Untergruppe}}{§ 1.}{Index und Repräsentantensystem einer gegebenen Untergruppe.}
Sei durch irgend eine Untersuchung die Existenz einer Untergruppe \(\Gamma'\) der Modulgruppe \(\Gamma\) erkannt, so wollen wir für \(\Gamma'\) zunächst \NFolio{I}{309}die in \Go{de-1-2-4-s6}{§ 6} des vorigen Kapitels für die \(\Gamma_6\) durchgeführte Untersuchung verallgemeinern. Die Gruppe \(\Gamma'\), die als nicht-cyclisch angenommen wird, ist von unendlich hoher Ordnung\Fn{In der That giebt es in der Modulgruppe keine nicht-cyclischen Untergruppen endlicher Ordnung. Sollten nämlich solche existieren, so müssten sie laut „Ikos.“ p. 116 u. f. die Structur einer der in der Theorie der regulären Körper auftretenden Gruppen haben. Da es aber nur cyclische Untergruppen zweiter und dritter Ordnung in der Modulgruppe giebt, so könnten nicht-cyclische Untergruppen endlicher Ordnung derselben höchstens noch den Dieder- oder Tetraedertypus zeigen. Dass sich aber solche Untergruppen aus Modulsubstitutionen erster Art nicht aufbauen lassen, zeigt man mühelos direct.}; wir denken ihre unendlich vielen Substitutionen in irgend einer Reihenfolge durch
\[v_0=1, \quad v_1, \quad v_2, \cdots\]
bezeichnet. Sei nun \(V_1\) eine Operation der Gesamtgruppe, die nicht zugleich der Untergruppe \(\Gamma'\) angehört. Man zeigt dann, wie in den Elementen der Gruppentheorie, dass die in den beiden Reihen
\[\begin{array}{lllll} 1, & v_1, & v_2, & v_3, & \cdots \\ V_1, & v_1V_1, & v_2V_1, & v_3V_1, & \cdots \end{array}\]
aufgeführten Substitutionen durchgehends von einander verschieden sind. Giebt es überdies noch eine weitere Modulsubstitution erster Art \(V_2\), die sich in keiner der beiden geschriebenen Reihen findet, so kommen mit ihr gleich alle unendlich vielen Substitutionen \(v_kV_2\) der Gruppe \(\Gamma\) als neu hinzu, die wir in einer weiteren Horizontalreihe den beiden schon aufgestellten anreihen. Giebt es wiederum noch eine neue Modulsubstitution erster Art \(V_3\), so reihen wir mit ihr alle Substitutionen \(v_kV_3\) an und verfahren in ersichtlicher Weise nach dieser Vorschrift weiter.

Jetzt unterscheiden wir zwei Fälle. Entweder kann unsere Untergruppe \(\Gamma'\) so beschaffen sein, dass, soweit wir auch Horizontalreihen immer aufs neue nach der gegebenen Vorschrift anreihen mögen, doch immer noch Modulsubstitutionen in der Gesamtgruppe \(\Gamma\) übrig bleiben, die noch nicht untergebracht sind und demnach zu neuen Horizontalreihen Anlass geben. Andrerseits kann es sein, dass sich alle Operationen der Gruppe \(\Gamma\) in der endlichen Zahl von, sagen wir, \(\mu\) Horizontalreihen:
\[\begin{array}{llll} 1, & v_1, & v_2, & \cdots \\ V_1, & v_1V_1, & v_2V_1, & \cdots \\ V_2, & v_1V_2, & v_2V_2, & \cdots \\ \hdotsfor{4} \\ V_{\mu-1}, & v_1V_{\mu-1}, & v_2V_{\mu-1}, & \cdots \end{array} \tag{1}\] \NFolio{I}{310}erschöpfend unterbringen lassen, wobei im aufgestellten Schema nun auch jede Operation der Gruppe \(\Gamma\) nur einmal genannt ist.

Für beide Arten von Untergruppen werden wir weiterhin eine grosse Mannigfaltigkeit von Beispielen kennen lernen. Indes wollen wir doch vorab unsere Begriffsbestimmungen an den Untergruppen der letzteren Art befestigen, für welche also die Operationen der Gesamtgruppe \(\Gamma\) sich in der \emph{endlichen} Zahl von \(\mu\) Reihen (1) anordnen lassen. Elementare Betrachtungen zeigen, dass diese Anzahl der Horizontalreihen ganz allein durch die vorgelegte Gruppe \(\Gamma'\) bedingt ist und nicht etwa noch von der Auswahl der Substitutionen \(V_1\), \(V_2\), \(\cdots\) abhängt. Die fragliche Anzahl werden wir also als ein Attribut der Gruppe \(\Gamma'\) ansehen müssen \emph{und nennen sie den Index der Untergruppe \(\Gamma'\) in Bezug auf die Gesamtgruppe \(\Gamma\).} Wie oben möge fortan auch allgemein der Index \(\mu\) mit in die Bezeichnung der gerade betrachteten Untergruppe aufgenommen werden, indem wir \(\Gamma_\mu\) statt \(\Gamma'\) schreiben\Fn{Wir haben hier nur der Vollständigkeit halber diese elementar-gruppentheoretische Erörterung von \Go{de-f-I-140}{p. 140} des ersten Abschnitts nochmals kurz skizziert.}.

Die einzelne Reihe in dem der Untergruppe \(\Gamma_\mu\) entsprechenden Schema (1) kann eindeutig durch Angabe einer einzelnen ihrer Substitutionen charakterisiert werden. Indem wir also aus jeder Horizontalreihe (1) nach Belieben eine Substitution herausgreifen, erhalten wir das, \emph{was wir ein Repräsentantensystem der Untergruppe \(\Gamma_\mu\) bezüglich der Gesamtgruppe \(\Gamma\) nennen werden.} Ein solches Repräsentantensystem werden z. B. die \(\mu\) Substitutionen 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) bilden, welche die erste Verticalreihe im Schema (1) zusammensetzen. Besitzt die gerade betrachtete Untergruppe keinen endlichen Index \(\mu\), so wird natürlich auch die Zahl der ein Repräsentantensystem bildenden Substitutionen unbegrenzt gross werden.

\SecHead{\SecMark{1-2-5-s2}{§ 2. Herstellung eines zur vorliegenden Untergruppe Γμ gehörenden Fundamentalbereichs Fμ}}{§ 2.}{Herstellung eines zur vorliegenden Untergruppe \(\Gamma_\mu\) gehörenden Fundamentalbereichs \(F_\mu\).}
Wir verbinden mit diesen Überlegungen jetzt die erneute Betrachtung der Modulteilung.

Möge eine Untergruppe \(\Gamma_\mu\) der Modulgruppe von endlichem Index \(\mu\) vorliegen. Zwei bezüglich derselben äquivalente Punkte \(\omega\) oder auch zwei Doppeldreiecke der Modulteilung, welche also durch eine Substitution \(v_k\) der Untergruppe in einander übergeführt werden, nennen wir kurz „relativ äquivalent“. Die folgende Überlegung, welche übrigens im Princip mit der Betrachtung des vorigen Paragraphen übereinkommt, wird uns dann mit einem \emph{Fundamentalbereich} für \(\Gamma_\mu\) versehen und ergiebt überdies \NFolio{I}{311}denselben sogleich in einer zweckmässigen Gestalt. Wie im vorigen Kapitel der Fundamentalbereich \(F_6\) der \(\Gamma_6\) sich aus sechs Doppeldreiecken aufbauen liess, \emph{welche den sechs Substitutionen eines Repräsentantensystems zugeordnet waren,} so wird nun, wie wir sogleich voraus bemerken, der mit \(F_\mu\) zu bezeichnende Fundamentalbereich der \(\Gamma_\mu\) aus \(\mu\) Doppeldreiecken bestehen, deren zugehörige Substitutionen \(V\) ein Repräsentantensystem für \(\Gamma_\mu\) abgeben. Und wie \(F_6\) ein \emph{durchaus zusammenhängender Bereich} war, so wird auch \(F_\mu\), in zweckmässiger Weise construiert, aus einem einzigen Stücke bestehen.

Jedenfalls soll \(F_\mu\) das Doppeldreieck 1 enthalten, von dem ausgehend wir nun durch successive Anfügung immer neuer Doppeldreiecke nach gewisser Vorschrift den ganzen Bereich \(F_\mu\) construieren wollen. Doppeldreieck 1 ist von einem Kranze weiterer Doppeldreiecke der Modulteilung umgeben, welche jedenfalls nicht alle mit 1 relativ äquivalent sind\Fn{Sonst enthielte \(\Gamma_\mu\) die Substitutionen \(S\) und \(T\) und würde mit der Gesamtheit \(\Gamma\) identisch sein.}. Wählen wir eines derselben, das wir um der Allgemeinheit willen \(V_1'\) nennen, aus und verknüpfen es mit 1 zu einem Complex von zwei Doppeldreiecken. Aus dem nun diesen Complex umgebenden Kranze von Doppeldreiecken wählen wir ein drittes aus, das weder mit 1, noch mit \(V_1'\) relativ äquivalent ist und fügen selbiges (wofern sich ein solches im gedachten Dreieckskranze überhaupt ausfindig machen lässt) jenen beiden ersten Dreiecken 1, \(V_1'\) an, mit denen es nun einen zusammenhängenden Complex von drei Doppeldreiecken bildet. So fahren wir fort, indem wir immer wieder aufs neue, solange es möglich ist, dem gerade erreichten zusammenhängenden Dreieckscomplex aus den benachbarten Doppeldreiecken ein solches weiter anhängen, das nicht schon mit einem Doppeldreiecke des bereits gebildeten Complexes relativ äquivalent ist.

Aber der beschriebene Process muss alsbald zum Abschluss kommen, da man doch für unsere Untergruppe vom Index \(\mu\) überhaupt im ganzen nur \(\mu\) Doppeldreiecke ausfindig machen kann, von denen keine zwei relativ äquivalent sind. Indem wir also in bezeichneter Weise \(\mu_0\leqq\mu\) Doppeldreiecke zu einem zusammenhängenden Complex vereint haben, wird nun jedes demselben nach aussen gerade benachbarte Doppeldreieck \(D_a\) mit einem im Complex liegenden Doppeldreiecke \(D_i\) relativ äquivalent sein. Da beachte man dann weiter, dass \(D_i\) notwendig hart am Rande des Complexes liegen wird; denn eines der \(D_a\) benachbarten Doppeldreiecke gehört dem Complexe an und ist doch mit einem \(D_i\) benachbarten Dreiecke relativ äquivalent, welches letztere \NFolio{I}{312}eben deshalb dem Complexe nicht angehören kann. Es wird solchergestalt \(D_i\) mit einer seiner Seiten eine Randcurve des Complexes liefern, welche mit einer anderen von \(D_a\) gelieferten Randcurve relativ äquivalent ist. \emph{Die Randcurven des Dreieckscomplexes sind hiernach paarweise einander als relativ äquivalent zugeordnet.} Wir wollen daraufhin dem von unseren Dreiecken überdeckten Bereiche insofern fortan eine schärfere Definition geben, \emph{als wir immer nur die Punkte der einen von zwei dergestalt einander zugewiesenen Randcurven dem Complexe zurechnen.}

Mit Hilfe dieses Satzes ist es nun sehr leicht zu erkennen, \emph{dass wir in dem construierten Complexe von Doppeldreiecken bereits einen vollen Fundamentalbereich der Untergruppe \(\Gamma_\mu\) besitzen.}

In der That können sich erstlich in demselben keine zwei relativ äquivalente Punkte finden. Solche zwei Punkte müssten nämlich homolog in zwei Doppeldreiecken gelegen sein, welche dann ersichtlich nach ihrer ganzen Ausdehnung relativ äquivalent wären. Wofern nun unsere zwei Punkte nicht gerade auf dem Rande des Dreieckscomplexes gelegen sind, müssten aber diese beiden als relativ äquivalent erkannten Doppeldreiecke dem Complexe angehören, was doch bei der Art, wie wir denselben aufbauten, ausgeschlossen erscheint. Die auf dem Rande des Complexes gelegenen Punkte werden freilich immer zu Paaren relativ äquivalent sein; in diesem Betracht aber haben wir schon vorab die notwendige Festsetzung gemacht.

Des weiteren aber werden wir für einen beliebigen der positiven Halbebene angehörigen Punkt \(\omega\) einen relativ äquivalenten im Innern des oft genannten Complexes nachweisen können. Ziehen wir nämlich von einem beliebigen Punkte \(\omega_0\) des Complexes eine ganz in der positiven Halbebene verlaufende Linie nach dem gewählten Punkte \(\omega\) und durchlaufen dieselbe von \(\omega_0\) an. Ein erster Teil unserer Linie liegt im Complexe; an einer bestimmten Stelle aber überschreiten wir dessen Grenze und durchlaufen demnächst das hart an der Grenze liegende äussere Dreieck \(D_a\). Dieses jedoch ist mit einem Dreieck \(D_i\) des Complexes relativ äquivalent, und wir können also für den nun folgenden Teil unserer Bahn einen relativ äquivalenten Weg ausfindig machen, der zuvörderst jenes Dreieck \(D_i\), demnächst aber eine Reihe weiterer Dreiecke der Modulteilung durchsetzt. Indem wir so gleichzeitig zwei relativ äquivalente Wege beschrieben denken, wird dieser letztere zunächst im Innern des Complexes verlaufende Weg alsbald wieder an einer neuen Stelle dessen Grenze überschreiten, um nun in \(D_a'\) einzutreten. Ist dann wieder \(D_a'\) mit \(D_i'\) relativ äquivalent, so wiederholen wir unsere Zurückwerfung in das Innere des Complexes auch für das nächste Stück der nach \(\omega\) führenden Bahn und so fort.

\NFolio{I}{313}Leicht sieht man, wie diese Überlegung zum Abschluss kommen wird. Unsere ursprüngliche Bahn von \(\omega_0\) nach \(\omega\) durchsetzt nur eine endliche Zahl von Dreiecken, da sie ganz innerhalb der positiven Halbebene verlaufen sollte. Dieselbe überträgt sich demnach auch nur auf eine endliche Zahl in bezeichneter Weise mit Stücken der Bahn relativ äquivalenter Linien, die den Complex durchziehen. Die letzte derselben wird in einem Punkte \(\omega'\) des Complexes zu Ende kommen, wenn gleichzeitig ausserhalb der Endpunkt \(\omega\) der Bahn erreicht ist. Jener erstere Endpunkt \(\omega'\) ist sonach in der That ein mit \(\omega\) relativ äquivalenter Punkt im Innern des Dreieckscomplexes.

\emph{Hiermit aber ist der in Aussicht genommene Beweis vollständig geführt.}

Dass die soeben mit \(\mu_0\) bezeichnete Anzahl der Doppeldreiecke unseres Complexes gerade mit dem Index \(\mu\) der Untergruppe \(\Gamma_\mu\) in Übereinstimmung sein muss, ist nun leicht hinterher zu erkennen. In der That muss ja \(F_\mu\) für jedes beliebig ausgewählte Doppeldreieck der Modulteilung ein relativ äquivalentes aufweisen. Aber die zu relativ äquivalenten Doppeldreiecken gehörenden Substitutionen stehen in der nämlichen Horizontalreihe des Schemas (1) \Go{de-f-I-309}{p. 309}. Wir sehen also, dass \(\mu_0\) nicht kleiner als \(\mu\) sein kann, was mit \(\mu_0\leqq\mu\) in der That \(\mu_0=\mu\) ergiebt. --- Die \(\mu\) Substitutionen, deren bezügliche Dreiecke den construierten Fundamentalbereich zusammensetzen, werden wir geradezu, wie oben bei der \(\Gamma_6\), zum Repräsentantensystem für die \(\Gamma_\mu\) wählen können.

Seiner Gestalt nach ist der erhaltene Fundamentalbereich \(F_\mu\) ein \emph{einfach zusammenhängendes Kreisbogenpolygon} mit paarweise auf einander bezogenen Rändern. Wir werden denselben demnach auch sehr häufig als \emph{Fundamentalpolygon} (cf. Math. Ann. Bd. 14, p. 133) bezeichnen. Übrigens ist die Gestalt unseres Bereiches \(F_\mu\) im hohen Grade willkürlich. Immer könnte man beliebige Stücke am Rande des Bereiches ausschneiden und dieselben dafür vermöge der gerade in Betracht kommenden Substitutionen an den bezüglichen relativ äquivalenten Randstellen wieder anheften. Die beiden Ufer des Schnittes, vermöge dessen wir das betreffende Stück aus \(F_\mu\) auslösten, liefern dann für die neue Form dieses Bereiches zwei auf einander bezogene Randcurven. Wir werden diese Massnahme wie oben als \emph{„erlaubte Abänderung“} des Fundamentalbereichs \(F_\mu\) bezeichnen und dieselbe im folgenden des öfteren zur Verwendung bringen. Dabei soll es sich aber immer nur um Abtrennung eines oder mehrerer \emph{ganzer} Elementardreiecke handeln, so dass \(F_\mu\) auch nach Ausführung der Abänderung immer wieder von gewissen Kreisen der Modulteilung begrenzt erscheint.

\NFolio{I}{314}Letzten Endes sei noch darauf aufmerksam gemacht, dass die Überlegungen des gegenwärtigen Paragraphen ausnahmslos in Kraft bleiben auch für den Fall einer Untergruppe von unendlich hohem Index, wie man durch Recapitulation des durchlaufenen Gedankengangs leicht bestätigen wird. Da erhalten wir dann freilich als Fundamentalbereich \(F_\infty\) ein einfach zusammenhängendes Kreisbogenpolygon von unendlich vielen Seiten, von dem aber im übrigen alle die Bemerkungen gelten, welche wir soeben auf den Fall eines endlichen \(\mu\) bezogen.

\SecHead{\SecMark{1-2-5-s3}{§ 3. Überdeckung der ω-Halbebene mit Polygonen, die der Untergruppe Γμ entsprechen. Erzeugung der Γμ}}{§ 3.}{Überdeckung der \(\omega\)-Halbebene mit Polygonen, die der Untergruppe \(\Gamma_\mu\) entsprechen. Erzeugung der \(\Gamma_\mu\).}
Möge für irgend eine vorgelegte Untergruppe \(\Gamma_\mu\) in obbeschriebener Weise ein Fundamentalpolygon \(F_\mu\) construiert sein, das also aus einem einfach zusammenhängenden Complex von \(2\mu\) bez. auch unendlich vielen Elementardreiecken besteht (je nachdem wir mit einer Untergruppe von endlichem oder unendlich hohem Index zu thun haben). Vermöge einer beliebigen Substitution \(v_k\) der Untergruppe \(\Gamma_\mu\) wird \(F_\mu\) in ein neues Polygon übergeführt, welches wir \(F_\mu^{(k)}\) nennen wollen. Denke man sich dann der Gesamtheit der Substitutionen der Untergruppe \(\Gamma_\mu\) entsprechend in der \(\omega\)-Halbebene alle zugehörigen Polygone \(F_\mu^{(0)}=F_\mu\), \(F_\mu^{(1)}\), \(F_\mu^{(2)}\), \(\cdots\) entworfen. Da treten nun völlig allgemein die Verhältnisse ein, die wir oben bereits für die Gesamtgruppe \(\Gamma\) wie auch für \(\Gamma_6\) kennen lernten. Da \(F_\mu\) einen Fundamentalbereich für \(\Gamma_\mu\) bildet, so ziehen wir wieder als eine unmittelbare Folgerung aus der Begriffsbestimmung des Fundamentalbereichs: \emph{Jene Polygone \(F_\mu^{(k)}\) werden in ihrer Gesamtheit die Halbebene vollständig überdecken, ohne dass irgendwo zwei von ihnen über einander träten; sie werden sich vielmehr allenthalben glatt an einander legen, ohne irgendwo zu collidieren.}

Benennen wir nunmehr wie früher das einzelne Polygon nach der Substitution \(v_k\), vermöge deren es aus \(F_\mu\) hervorgeht, selbst als \(v_k\), so wollen wir nunmehr denjenigen Kranz von Polygonen in Betracht ziehen, welcher das erste 1 oder \(F_\mu\) rings umgiebt. Mag die Zahl dieser Polygone \(m\) sein, wo alsdann \(m\) für Untergruppen von endlichem Index stets endlich, für solche von unendlich hohem Index im allgemeinen auch unendlich gross sein wird. Wir denken geradezu die auf diese \(m\) Polygone bezüglichen Operationen der Untergruppe durch \(v_1\), \(v_2\), \(\cdots\), \(v_m\) bezeichnet und also in der gedachten Reihe der Substitutionen von \(\Gamma_\mu\) nächst der Identität \(v_0=1\) an erster Stelle untergebracht. Nun hat das Polygon \(v_i=F_\mu^{(i)}\) mit dem Fundamentalpolygon \NFolio{I}{315}\(1=F_\mu\) eine Randcurve gemein. Es wird demgemäss die Substitution \(v_i\) eine bestimmte andere Randcurve von \(F_\mu\) in die eben gemeinte überführen, welche also mit jener relativ äquivalent sein muss. Auf solche Weise zeigt sich: \emph{Die \(m\) Substitutionen \(v_1\), \(v_2\), \(\cdots\), \(v_m\) sind diejenigen, welche die relative Äquivalenz der paarweise auf einander bezogenen Randcurven von \(F_\mu\) vermitteln; dabei findet sich neben der einzelnen Substitution \(v_i\) unter diesen \(m\) Substitutionen auch stets deren inverse \(v_i^{-1}=v_k\).}

Ist jetzt \(v\) irgend ein beliebiges unter den Polygonen, mit denen wir die \(\omega\)-Halbebene bedeckten, so ist auch dieses wieder von \(m\) weiteren Polygonen umkränzt. Die Namen der letzteren bringen wir gerade wie oben an entsprechender Stelle bei der \(\Gamma_6\) in Erfahrung; es sind offenbar diese: \(vv_1\), \(vv_2\), \(\cdots\), \(vv_m\). Wenn wir also vom Polygon 1 immer zu benachbarten Polygonen fortgehen, werden wir für alle diese auf Namen geführt, die sich in der Form \(v_{i_1}v_{i_2}v_{i_3}\cdots\) darstellen, wobei \(i_1\), \(i_2\), \(i_3\), \(\cdots\) jedesmal Zahlen aus der Reihe 1, 2, 3, \(\cdots\), \(m\) sind. Da wir aber durch Fortgang zu benachbarten Polygonen überhaupt zu \emph{jedem} vorhandenen Polygone gelangen können, so entspringt der Satz, \emph{dass sich jede Operation der Untergruppe \(\Gamma_\mu\) als eine Combination der \(m\) Operationen \(v_1\), \(v_2\), \(\cdots\), \(v_m\) darstellen lässt. Diese \(m\) Substitutionen bilden also ein System von Erzeugenden für die Untergruppe \(\Gamma_\mu\).} Die Anzahl \(m\) dieser Erzeugenden ist, wie sich hier von selbst ergiebt, für Untergruppen von endlichem Index jederzeit selbst \emph{endlich}\Fn{Wollten wir den Satz, dass mit jeder Substitution auch ihre inverse als gegeben gilt, strenge handhaben, so würden wir das System der Erzeugenden \(v_1\), \(v_2\), \(\cdots\), \(v_m\) offenbar noch weiter reducieren können.}, für Untergruppen von unendlich hohem Index ist sie aber \emph{im allgemeinen selbst unendlich gross}\Fn{In der That kann die letzte Behauptung nur beschränkt ausgesprochen werden. Nehmen wir z. B. als Notbehelf für die Veranschaulichung des Falles \(\mu=\infty\) eine \emph{cyclische} Untergruppe der Modulgruppe, so ist bei ihr \(m\) sogar nur gleich 2.}.

\SecHead{\SecMark{1-2-5-s4}{§ 4. Transformation von Untergruppen. Gleichberechtigte und ausgezeichnete Untergruppen}}{§ 4.}{Transformation von Untergruppen. Gleichberechtigte und ausgezeichnete Untergruppen.}
Die Erörterungen über Transformation der Untergruppen \(\Gamma_3\) und \(\Gamma_6\) im vorigen Kapitel und die daraus gezogenen Folgerungen übertragen sich ebenfalls ohne weiteres auf den allgemeinen Fall. Transformieren wir die Substitutionen \(v_k\) einer vorgelegten Untergruppe \(\Gamma_\mu\) durch eine beliebig gewählte Modulsubstitution erster Art \(V\) und schreiben dabei
\[v_k'=V^{-1}v_kV,\] \NFolio{I}{316}so bilden die Substitutionen \(v_k'\) wieder eine Untergruppe, die \(\Gamma_\mu'\) heissen mag, und die durch die Zuordnung von \(v_k'\) zu \(v_k\) holoedrisch isomorph auf \(\Gamma_\mu\) bezogen ist. Wir sagen, \(\Gamma_\mu'\) \emph{entstehe aus \(\Gamma_\mu\) durch Transformation vermöge \(V\):}
\[\Gamma_\mu'=V^{-1}\Gamma_\mu V, \tag{1}\]
\emph{und nennen \(\Gamma_\mu'\) und \(\Gamma_\mu\) innerhalb der Gesamtgruppe \(\Gamma\) gleichberechtigt.}

Ist \(v_k\) eine Substitution der Untergruppe \(\Gamma_\mu\), so ist \(v_k^{-1}\Gamma_\mu v_k=\Gamma_\mu\) infolge der Gruppeneigenschaft von \(\Gamma_\mu\). Des weiteren folgt:
\[(v_kV_i)^{-1}\Gamma_\mu(v_kV_i)=V_i^{-1}v_k^{-1}\Gamma_\mu v_kV_i=V_i^{-1}\Gamma_\mu V_i,\]
wobei \(V_i\) ein beliebiger der \(\mu\) von uns für die Untergruppe \(\Gamma_\mu\) gewählten Repräsentanten sein soll. Wir werden demnach bereits alle mit \(\Gamma_\mu\) gleichberechtigten Untergruppen gewinnen, wenn wir zur Transformation von \(\Gamma_\mu\) nur die \(\mu\) Substitutionen des zugehörigen Repräsentantensystems zulassen. \emph{Demgemäss ist die Anzahl \(\nu\) der verschiedenen mit \(\Gamma_\mu\) gleichberechtigten Untergruppen (\(\Gamma_\mu\) selbst als solche immer mitgezählt) gleich oder kleiner als \(\mu\)}\Fn{Eine wesentliche Verschärfung dieses Satzes folgt weiter unten in \Go{de-1-2-5-s8}{§ 8}, \Go{de-f-I-326}{p. 326}.}; wir wollen sie durch \(\Gamma_\mu\), \(\Gamma_\mu'\), \(\cdots\), \(\Gamma_\mu^{(\nu-1)}\) bezeichnen.

Im äussersten Falle kann eine Untergruppe einzig mit sich selbst gleichberechtigt sein. Sie wird dann durch jede Modulsubstitution erster Art in sich transformiert; man kann auch sagen, jede Modulsubstitution erster Art sei mit der Untergruppe \(\Gamma_\mu\) vertauschbar, da man in der That in diesem Falle (1) in die Form setzen kann:
\[V\Gamma_\mu=\Gamma_\mu V.\]
\emph{Untergruppen \(\Gamma_\mu\) dieser Art heissen in der Gesamtgruppe \(\Gamma\) ausgezeichnet.} Dieselben werden alsbald eine bevorzugte Stellung einnehmen. Um eine Untergruppe \(\Gamma_\mu\) als ausgezeichnet in der Gesamtgruppe zu erkennen, genügt es übrigens ersichtlich, die Vertauschbarkeit von \(S\) und von \(T\) mit derselben darzuthun.

Weiter werden wir nun neben den Modulsubstitutionen erster Art auch solche der zweiten Art zur Transformation zulassen.

Um hier vorab kurz zu recapitulieren, so wird sich jede Modulsubstitution zweiter Art auf die Form \(v_kV_iA\) bringen lassen, für \(v_k\) und \(V_i\) die bisherige Bedeutung beibehalten. Offenbar kann man somit die gesamten Operationen der erweiterten Modulgruppe \(\overline{\Gamma}\), der \(\Gamma_\mu\) entsprechend, in ein Schema von \(2\mu\) Horizontalreihen einreihen, dessen erste Hälfte gerade das Schema (1), \Go{de-f-I-309}{p. 309} darstellt, während die Substitutionen der letzten \(\mu\) Horizontalreihen aus jenem Schema (1) einfach dadurch entstehen, dass man die einzelne Substitution \(v_kV_i\) desselben mit \(A\) zu \(v_kV_iA\) verbindet. Wir werden sagen, \(\Gamma_\mu\) \emph{sei innerhalb} \NFolio{I}{317}\emph{der \(\overline{\Gamma}\) als Untergruppe des Index \(2\mu\) enthalten, wobei man dann als zugehöriges Repräsentantensystem zweckmässiger Weise die \(2\mu\) Operationen \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\), \(A\), \(V_1A\), \(\cdots\), \(V_{\mu-1}A\) auswählt.}

Jetzt werden wir offenbar schon alle mit \(\Gamma_\mu\) innerhalb der erweiterten Modulgruppe gleichberechtigten Untergruppen gewinnen, wenn wir \(\Gamma_\mu\) vermöge der Operationen des eben ausgewählten Repräsentantensystems transformieren. Wir erhalten da erstlich die \(\nu\) bereits innerhalb \(\Gamma\) mit \(\Gamma_\mu\) gleichberechtigten Gruppen \(\Gamma_\mu\), \(\Gamma_\mu'\), \(\cdots\), \(\Gamma_\mu^{(\nu-1)}\) wieder, und werden alsdann jede einzelne derselben noch vermöge \(A\) zu transformieren haben, um in
\[\begin{array}{llll} \Gamma_\mu, & \Gamma_\mu', & \cdots, & \Gamma_\mu^{(\nu-1)}, \\ A\Gamma_\mu A, & A\Gamma_\mu'A, & \cdots, & A\Gamma_\mu^{(\nu-1)}A \end{array} \tag{2}\]
die Gesamtheit der mit \(\Gamma_\mu\) innerhalb \(\overline{\Gamma}\) gleichberechtigten Untergruppen zu besitzen.

Hier hat man nun zwischen zwei Möglichkeiten zu unterscheiden. Eine elementare Betrachtung zeigt, dass in der zweiten Reihe (2) \(\nu\) verschiedene, gleichfalls bereits innerhalb der ursprünglichen \(\Gamma\) gleichberechtigte Untergruppen stehen. Diese letzteren Gruppen werden entweder von den \(\nu\) Gruppen der ersten Reihe (2) durchgehends verschieden sein, oder beide Reihen stellen, von der Reihenfolge abgesehen, die nämlichen \(\nu\) Untergruppen dar (letzterer Fall findet bei den \(\Gamma_3\) des vorigen Kapitels statt). \emph{Im ersteren dieser beiden Fälle ist \(\Gamma_\mu\) innerhalb \(\overline{\Gamma}\) eine von \(2\nu\) gleichberechtigten Untergruppen. Wir haben alsdann den beiden Reihen \((2)\) entsprechend zwei Systeme von je \(\nu\) innerhalb der ursprünglichen \(\Gamma\) gleichberechtigten Untergruppen; diese beiden Systeme sind noch nicht innerhalb \(\Gamma\) gleichberechtigt, sie werden es indessen innerhalb der erweiterten \(\overline{\Gamma}\). Im zweiten Falle ist \(\Gamma_\mu\) auch in der erweiterten \(\overline{\Gamma}\) nur mit jenen \(\nu\) Untergruppen gleichberechtigt, die auch schon innerhalb der ursprünglichen \(\Gamma\) gleichberechtigt ausfielen.}

Weiter bemerkt man sofort, dass im ersten der beiden eben unterschiedenen Fälle \(\Gamma_\mu\) mit keiner einzigen Operation zweiter Art vertauschbar ist (was sogleich auch von den übrigen Untergruppen (2) gilt). \emph{Jetzt also ist \(\Gamma_\mu\) \Sp{nicht} der Erweiterung durch eine Operation zweiter Art fähig.} Im letzteren Falle dagegen ist \(A\Gamma_\mu A\) eine auch schon innerhalb \(\Gamma\) mit \(\Gamma_\mu\) gleichberechtigte Untergruppe, etwa \(V_i^{-1}\Gamma_\mu V_i\), und wir folgern dann aus \(A\Gamma_\mu A=V_i^{-1}\Gamma_\mu V_i\), \emph{dass nunmehr \(\Gamma_\mu\) mit der Operation zweiter Art \(\overline{V}=V_iA\) vertauschbar ist und also durch Combination mit derselben eine erweiterte \(\overline{\Gamma}_\mu\) bildet.} Wir mussten hier an Stelle der früher allein zur Geltung gekommenen Erweiterungen durch Spiegelungen \NFolio{I}{318}allgemeiner solche durch Operationen zweiter Art heranziehen. Dabei kommen wir immer auf jenen specielleren Fall zurück, so oft die erweiterte \(\overline{\Gamma}_\mu\) wenigstens eine Spiegelung enthält; ersichtlich wäre nämlich \(\Gamma_\mu\) mit dieser vertauschbar und würde mit ihr combiniert die gerade betrachtete \(\overline{\Gamma}_\mu\) ergeben. Von vornherein freilich scheint die Existenz auch solcher \(\Gamma_\mu\)\Sic{k046} nicht ausgeschlossen, die keine einzige Spiegelung enthalten. Inzwischen ist kein einziges Beispiel einer derartigen \(\overline{\Gamma}_\mu\) bekannt, und es werden in der That fernerhin allein wieder die Erweiterungen durch Spiegelungen in Betracht kommen\Fn{Die erweiterten Gruppen \(\overline{\Gamma}\) und \(\overline{\Gamma}_6\) enthielten nicht nur selbst unendlich viele Spiegelungen, sondern konnten \emph{ausschliesslich} aus Spiegelungen erzeugt werden. Es hatte dieser Umstand die wichtige Folge, dass die Fundamentalbereiche jener Gruppen von vornherein gestaltlich fest bestimmt waren. Die weiterhin in Betracht kommenden Gruppen \(\overline{\Gamma}_\mu\) sind, wie eingehendere Untersuchungen zeigen, im allgemeinen nicht mehr ausschliesslich aus Spiegelungen erzeugbar. Demgemäss fällt auch der Vorzug der gestaltlichen Bestimmtheit für die Fundamentalbereiche dieser Gruppen \(\overline{\Gamma}_\mu\) hinweg.}.

Letzten Endes machen wir auch hier wieder den besonders wichtigen Specialfall \(\nu=1\) namhaft. Wir haben alsdann eine in der ursprünglichen \(\Gamma\) ausgezeichnete Untergruppe \(\Gamma_\mu\), \emph{welche nun offenbar entweder auch in der erweiterten \(\overline{\Gamma}\) ausgezeichnet ist oder innerhalb der letzteren eine von zwei gleichberechtigten Untergruppen darstellt, deren andere durch \(A\Gamma_\mu A\) gegeben ist.} Wir merken uns schliesslich noch den ohne weiteres einleuchtenden Satz: Ist eine vorgelegte Untergruppe \(\Gamma_\mu\) mit den Spiegelungen \(A\), \(B\), \(C\) vertauschbar, so ist sie in der erweiterten Modulgruppe ausgezeichnet enthalten.

\SecHead{\SecMark{1-2-5-s5}{§ 5. Von den Fundamentalpolygonen gleichberechtigter und ausgezeichneter Untergruppen}}{§ 5.}{Von den Fundamentalpolygonen gleichberechtigter und ausgezeichneter Untergruppen.}
Für irgend eine vorgelegte Untergruppe \(\Gamma_\mu\) von endlichem oder unendlich hohem Index \(\mu\) sei in \(F_\mu\) ein aus den \(\mu\) Doppeldreiecken 1, \(V_1\), \(V_2\), \(\ldots\), \(V_{\mu-1}\) bestehendes Fundamentalpolygon in früher erklärter Weise gewonnen. Auf \(F_\mu\) wollen wir dann die Modulsubstitution erster Art \(V_i^{-1}\) anwenden, welche das Doppeldreieck \(V_i\) des Fundamentalpolygons \(F_\mu\) nach dem Ausgangsdreieck 1 verlegt. Möge der aus \(F_\mu\) solchergestalt entspringende Bereich \(F_\mu^{(i)}\) heissen. Die Zuordnung der Randcurven von \(F_\mu\) soll bei dieser Transformation eine Veränderung nicht erlitten haben, d. h. in \(F_\mu^{(i)}\) sollen immer zwei solche Randcurven auf einander bezogen sein, die in ihrer ursprünglichen Lage als Randcurven von \(F_\mu\) bereits einander zugeordnet waren. Sind zwei der letzteren \(K'\) und \(K\), so hatten wir
\NFolio{I}{319}\[K'=v_k(K), \tag{1}\]
wo \(k\) unter Beibehaltung der Bezeichnung des \Go{de-1-2-5-s3}{§ 3} eine Zahl aus der Reihe 1, 2, \(\cdots\), \(m\) ist. Durch Ausführung der Substitution \(V_i^{-1}\) gehe jetzt \(K\) in \(K_1=V_i^{-1}(K)\) und \(K'\) in \(K_1'=V_i^{-1}(K')\) über. Als Beziehung zwischen \(K_1'\) und \(K_1\) findet sich dann aus (1)
\[K_1'=V_i^{-1}v_kV_i(K_1),\]
so dass \(V_i^{-1}v_kV_i\), \((k=1,\penalty300  2,\penalty300  \cdots,\penalty300  m)\) die Substitutionen sind, welche die auf einander bezogenen Randcurven von \(F_\mu^{(i)}\) in einander überführen. Das sind aber gerade die erzeugenden Substitutionen der mit \(\Gamma_\mu\) gleichberechtigten Untergruppe
\[\Gamma_\mu'=V_i^{-1}\Gamma_\mu V_i,\]
so dass \(F_\mu^{(i)}\) ein Fundamentalbereich dieser \(\Gamma_\mu'\) sein wird. \emph{Durch Ausführung der \(\mu\) Substitutionen \(V_i^{-1}\) gewinnen wir demnach aus dem Polygon \(F_\mu\) der Untergruppe \(\Gamma_\mu\) die Polygone aller mit \(\Gamma_\mu\) innerhalb der Gruppe \(\Gamma\) gleichberechtigten Untergruppen.}

Wird die Untergruppe \(\Gamma_\mu\) durch \(V_i^{-1}\) in sich transformiert, so muss sich das also an der Gestalt des Fundamentalbereichs \(F_\mu\) dahin aussprechen, dass \(F_\mu^{(i)}\) durch erlaubte Abänderung in \(F_\mu\) übergeführt werden kann. \emph{Das Fundamentalpolygon \(F_\mu\) einer ausgezeichneten Untergruppe \(\Gamma_\mu\) von \(\Gamma\) muss demgemäss, von erlaubter Abänderung abgesehen, durch \Sp{alle} \(\mu\) Substitutionen \(V_i^{-1}\) und also überhaupt durch jede Modulsubstitution erster Art in sich transformiert werden. Ein Fundamentalpolygon dieser Art wollen wir \Sp{regulär} nennen}\Fn{Eingehende Bemerkungen über die Regularität folgen weiter unten in \Go{de-1-2-5-s10}{§ 10}, \Go{de-f-I-333}{p. 333} u. f., wo dann auch die bezüglichen Litteraturnachweise gegeben sind.}. Die Regularität eines Fundamentalpolygons wird bereits hinlänglich dadurch erkannt, dass ein solches (von erlaubter Abänderung abgesehen) durch die beiden Substitutionen \(S\) und \(T\) in sich transformiert wird\Fn{Bezüglich der typischen Form eines derartigen regulären Fundamentalpolygons müssen wir auf die künftigen Beispiele verweisen.}.

Ganz ähnlich gestalten sich die Verhältnisse bei Transformation einer Untergruppe \(\Gamma_\mu\) durch eine Operation zweiter Art. Gehen wir z. B. vermöge der Spiegelung \(\overline{V}\) zu der mit \(\Gamma_\mu\) innerhalb \(\overline{\Gamma}\) gleichberechtigten Gruppe \(\Gamma_\mu'=\overline{V}\Gamma_\mu\overline{V}\), so werden wir einen Fundamentalbereich für diese aus dem zu \(\Gamma_\mu\) gehörenden Polygone \(F_\mu\) herstellen, indem wir letzteres am Symmetriekreise von \(\overline{V}\) zur Spiegelung bringen, wobei man natürlich die Schraffierung der Elementardreiecke umzuändern hat und je zwei Randcurven des neuen Bereichs immer dann zusammenordnen muss, wenn sie vor Ausführung von \(\overline{V}\) als \NFolio{I}{320}Kanten des ursprünglichen \(F_\mu\) einander zugewiesen waren. Da ergiebt sich insbesondere der Satz: \emph{Eine Untergruppe \(\Gamma_\mu\) ist der Erweiterung vermöge der Spiegelung \(\overline{V}\) fähig unter der Bedingung, dass das Polygon \(F_\mu\) von \(\Gamma_\mu\) durch die Spiegelung \(\overline{V}\), von erlaubter Abänderung abgesehen, in sich selbst übergeführt wird.} Wir wollen \(F_\mu\) in dem Falle \emph{bezüglich des Spiegelkreises von \(\overline{V}\) mit sich selbst symmetrisch} nennen. Ist insonderheit \(\overline{V}=A\), so wird man demgemäss die Elementardreiecke von \(F_\mu\) derart anordnen können, dass die Gestalt von \(F_\mu\) im elementaren Sinne Symmetrie an der imaginären \(\omega\)-Axe aufweist. Die eine der beiden durch diese Axe abgeschnittenen Hälften von \(F_\mu\) bildet alsdann einen Fundamentalbereich für die aus \(\Gamma_\mu\) durch Erweiterung vermöge \(A\) entspringende Untergruppe \(\overline{\Gamma}_\mu\). Welche Randpunkte diesem Bereiche zuzurechnen sind, und wie die Randcurven desselben zu Paaren einander zuzuordnen sind, entscheidet man im Einzelfalle leicht von der Gestalt des Bereiches \(F_\mu\) aus.

Ist \(\Gamma_\mu\) nicht nur in \(\Gamma\), sondern sogar innerhalb der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnet, so ist \(F_\mu\) bezüglich \emph{aller} diesen Bereich durchziehenden Kreise, von erlaubter Abänderung abgesehen, mit sich selbst symmetrisch. \emph{Ein Fundamentalpolygon dieser Art soll regulär-symmetrisch heissen, da es in der That auch stets Regularität im obigen Sinne besitzen wird.} Um ein Polygon \(F_\mu\) als regulär-symmetrisch zu erkennen, genügt es schon, die Symmetrie desselben an den Spiegelkreisen der drei Operationen \(A\), \(B\), \(C\) zu constatieren\Fn{Auch über die Symmetrie der Fundamentalpolygone vergleiche man unten in \Go{de-1-2-5-s10}{§ 10} und 11, \Go{de-f-I-333}{p. 333} u. f., noch weitergehende Bemerkungen.}.

\SecHead{\SecMark{1-2-5-s6}{§ 6. Von den endlichen Gruppen Gμ und G₂μ, welche einer ausgezeichneten Untergruppe Γμ entsprechen}}{§ 6.}{Von den endlichen Gruppen \(G_\mu\) und \(G_{2\mu}\), welche einer ausgezeichneten Untergruppe \(\Gamma_\mu\) entsprechen.}
Die Entwicklungen, welche in \Go{de-1-2-4-s8}{§ 8} des vorigen Kapitels für die ausgezeichnete Untergruppe \(\Gamma_6\) durchgeführt wurden, übertragen sich jetzt fast Wort für Wort auf den allgemeinen Fall einer ausgezeichneten Untergruppe \(\Gamma_\mu\) von endlichem oder nicht-endlichem Index \(\mu\). Ziehen wir nämlich das der ausgezeichneten Untergruppe \(\Gamma_\mu\) entsprechende Schema (1) \Go{de-f-I-309}{p. 309} heran, so beweisen wir durch eine Schlussfolgerung, die derjenigen in \Go{de-1-2-4-s8}{§ 8} des vorigen Kapitels bis ins einzelne gleicht, den Satz: \emph{Combiniert man in vorgeschriebener Reihenfolge zwei völlig \Sp{beliebige} Substitutionen aus bestimmten zwei Horizontalreihen des eben gemeinten Schema, so entspringt eine Substitution, die einer \Sp{bestimmten} dritten Horizontalreihe angehört.}

\NFolio{I}{321}Hier werden wir nun wieder gerade wie oben den vorliegenden Verhältnissen zweckmässiger Weise dadurch Rechnung tragen, dass wir uns entschliessen, \emph{die Substitutionen \(v\) der Untergruppe \(\Gamma_\mu\) zeitweise als von einander nicht verschieden anzusehen.} Wir bezeichnen dies durch das Äquivalenzzeichen:
\[v_g\sim v_h\]
und haben dann als unmittelbare Folgerung daraus \(v_gV_i\sim v_hV_i\) anzumerken. Infolge dieses letzten Umstandes gelten uns alle in der einzelnen Horizontalreihe unseres Schemas untergebrachten Operationen als nicht verschieden, und also entspringt nun allgemein der Satz: \emph{Falls wir die Substitutionen der in der Gesamtheit \(\Gamma\) ausgezeichneten Untergruppe \(\Gamma_\mu\) als von einander nicht verschieden ansehen, reducieren sich die Operationen der Gesamtgruppe \(\Gamma\) auf nur \(\mu\) verschiedene.}

Als diese \(\mu\) verschiedenen Substitutionen werden wir je eine aus der einzelnen Horizontalreihe des Schemas nach Belieben auswählen und mögen so etwa das System der Substitutionen \(V_0'\), \(V_1'\), \(V_2'\), \(\cdots\), \(V_{\mu-1}'\) erlangt haben. Es ist dann
\[V_i'V_k'\sim V_l', \tag{1}\]
und wir werden dem am Eingang des Paragraphen aufgestellten Satze nun dahin Ausdruck geben, \emph{dass den beiden in \((1)\) gerade vorliegenden Zahlen \(i\), \(k\) diese ganz bestimmte Zahl \(l\) in der bezeichneten Weise zugeordnet ist, völlig unabhängig davon, welche besondere Substitution \(V'\) wir aus der einzelnen Horizontalreihe auswählten.} Nehmen wir demnach fortan als Substitutionen \(V_i'\) wieder diejenigen \(\mu\) Modulsubstitutionen erster Art, welche den \(\mu\) Doppeldreiecken eines für \(\Gamma_\mu\) etwa ausgewählten Fundamentalbereichs \(F_\mu\) entsprechen, und schreiben also \(V_i'=V_i\) und insbesondere \(V_0'=V_0=1\).

Der Formel \(V_iV_k\sim V_l\) werden wir jetzt dadurch eine präcise Deutung verschaffen, dass wir sagen: \emph{Die \(\mu\) Operationen \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) bilden infolge unserer Verabredung eine Gruppe \(G_\mu\), deren Ordnung \(\mu\) mit dem Index der ausgezeichneten Untergruppe \(\Gamma_\mu\) übereinstimmt und also jenachdem endlich oder unendlich hoch ist.} Der erste Satz des vorliegenden Paragraphen lehrt dann, \emph{dass diese Gruppe \(G_\mu\) isomorph auf die Modulgruppe \(\Gamma\) bezogen werden kann,} nämlich dadurch, dass wir der einzelnen Operation der \(G_\mu\), deren „Symbol“ \(V_i\) ist, alle diejenigen Modulsubstitutionen erster Art zuordnen, welche in der \((i+1)^{\text{ten}}\) Horizontalreihe des oft genannten Schemas enthalten sind. \emph{Der Isomorphismus von \(G_\mu\) und \(\Gamma\) ist also ein solcher von unendlich hoher Meroedrie.}

Diese Sätze sind durchgängig nur dann in Geltung, wenn \(\Gamma_\mu\) ausgezeichnete Untergruppe von \(\Gamma\) ist. Haben wir in \(\Gamma_\mu\) sogar eine in \NFolio{I}{322}der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnete Untergruppe, so gestatten die geschehenen Entwicklungen dementsprechend eine weitere Ergänzung. Da denke man an das schon soeben eingeführte Schema von \(2\mu\) Horizontalreihen, in welches sich der \(\Gamma_\mu\) entsprechend die Substitutionen der Gruppe \(\overline{\Gamma}\) anordnen lassen. \emph{Setzen wir dann wieder \(v_g\sim v_h\), so reducieren sich die Substitutionen der \(\overline{\Gamma}\) auf nur \(2\mu\) verschiedene, als welche wir \(1\), \(V_1\), \(\cdots\), \(V_{\mu-1}\), \(A\), \(V_1A\), \(\cdots\), \(V_{\mu-1}A\) annehmen.} Unter Aufrechterhaltung unserer Festsetzung \(v_g\sim v_h\) werden wir dann den Satz gewinnen, dass jene \(2\mu\) Operationen \emph{eine Gruppe} \(G_{2\mu}\) bilden. \emph{Aus dem Umstande, dass \(\Gamma_\mu\) in der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnet sein sollte, entspringt also die Möglichkeit, in sofort ersichtlicher Weise zwischen den Gruppen \(G_{2\mu}\) und \(\overline{\Gamma}\) einen Isomorphismus von unendlich hoher Meroedrie zu begründen.} Auch dieser Satz wird späterhin von Bedeutung werden; vorab freilich wollen wir ausschliesslich bei der \(G_\mu\) verweilen und die aus der Betrachtung dieser Gruppe zu gewinnende Ausbeute für die Behandlung unseres gruppentheoretischen Grundproblems in allgemeinen Zügen skizzieren.

\SecHead{\SecMark{1-2-5-s7}{§ 7. Allgemeine Gesichtspunkte für die Zerlegung der Gruppen Gμ in ihre Untergruppen}}{§ 7.}{Allgemeine Gesichtspunkte für die Zerlegung der Gruppen \(G_\mu\) in ihre Untergruppen.}
Die Gruppen \(G_\mu\), welche wir soeben den ausgezeichneten Untergruppen \(\Gamma_\mu\) der Modulgruppe \(\Gamma\) hinzugesellten, spielen in der Folge eine überaus wichtige Rolle, und es ist namentlich die Zerlegung der einzelnen \(G_\mu\) in die Gesamtheit ihrer Untergruppen eines unserer wichtigsten Hilfsmittel zur Auffindung von Untergruppen der Modulgruppe. Ehe wir diese Behauptung des näheren erläutern, wollen wir vorerst eine Reihe von Gesichtspunkten erörtern, welche weiterhin bei Zerlegung solcher Gruppen \(G_\mu\) massgeblich sein werden. Die Regeln, die wir hier (und im folgenden Paragraphen) entwickeln wollen, haben übrigens durchaus allgemein gruppentheoretische Bedeutung und gehören zu den verbreitetsten Hilfsmitteln gruppentheoretischer Untersuchungen; natürlich werden wir diesen allgemeinen Entwicklungen hier nur insoweit nachgehen, wie wir sie künftighin notwendig zur Hand haben müssen. Wir setzen dabei zunächst \(\mu\) als endlich voraus und gehen erst am Schlusse des gegenwärtigen Paragraphen auf die Frage ein, inwieweit unsere Erörterungen für den Fall \(\mu=\infty\) Giltigkeit behalten.

Liege eine Gruppe unserer Art \(G_\mu\) der endlichen Ordnung \(\mu\) vor, so bezeichnen wir deren Operationen wie bisher durch die Symbole 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\), die dann im gegenwärtigen Sinne ihren Charakter \NFolio{I}{323}als Modulsubstitutionen eingebüsst haben\Fn{In \Go{de-1-2-5-s10}{§ 10} (\Go{de-f-I-336}{p. 336}) werden wir für die Operationen der \(G_\mu\) wieder eine concrete Bedeutung gewinnen (man vgl. übrigens \Go{de-1-2-4-s12}{§ 12} des vorigen Kapitels, \Go{de-f-I-297}{p. 297}).}. Sei \(G_\tau\) eine Untergruppe von \(G_\mu\), so ist \(\tau\) Teiler von \(\mu\), und wir setzen
\[\mu=\tau\cdot\mu_\tau, \tag{1}\]
unter \(\mu_\tau\) den ganzzahligen Quotienten von \(\mu\) und \(\tau\) verstanden. Bezeichnen wir, dem bisherigen Brauche entsprechend, diejenigen unter den Operationen \(V_k\), welche die Untergruppe \(G_\tau\) zusammensetzen, im speciellen durch 1, \(v_1\), \(v_2\), \(\cdots\), \(v_{\tau-1}\), so bringen wir durch bekannte Überlegung die \(\mu\) Operationen von \(G_\mu\) in dem rechteckigen Schema unter:
\[\begin{array}{llll} 1, & v_1, & \cdots, & v_{\tau-1} \\ V_{a_1}, & v_1V_{a_1}, & \cdots, & v_{\tau-1}V_{a_1} \\ V_{a_2}, & v_1V_{a_2}, & \cdots, & v_{\tau-1}V_{a_2} \\ \hdotsfor{4} \\ \hdotsfor{4} \\ V_{a_{\mu_\tau-1}}, & v_1V_{a_{\mu_\tau-1}}, & \cdots, & v_{\tau-1}V_{a_{\mu_\tau-1}}, \end{array} \tag{2}\]
das wir fortan kurz \(S_{\mu_\tau}\) nennen wollen. Wir werden demnach sagen, \emph{\(G_\tau\) besitze als Untergruppe von \(G_\mu\) den Index \(\mu_\tau\),} und wir wählen die \(\mu_\tau\) Operationen der ersten Verticalreihe von \(S_{\mu_\tau}\) zum \emph{Repräsentantensystem für} \(G_\tau\), Begriffe, welche den oben für die Modulgruppe eingeführten genau nachgebildet sind.

Jetzt bemerke man weiter: Sind zwei Operationen \(V_i\), \(V_k\) der \(G_\mu\) mit der Untergruppe \(G_\tau\) vertauschbar, so gilt dies auch von der dritten \(V_iV_k\). Sammeln wir also alle mit \(G_\tau\) vertauschbaren Operationen, so besitzen wir in ihnen die Operationen einer Untergruppe \(G_{\tau'}\), welche ersichtlich \(G_\tau\) in sich enthalten wird. Wir schliessen hieraus zunächst, dass der Teiler \(\tau'\) von \(\mu\) ein Multiplum von \(\tau\) darstellt; umgekehrt folgt dann aus
\[\mu=\tau\cdot\mu_\tau=\tau'\cdot\mu_{\tau'}, \tag{3}\]
\emph{dass \(\mu_{\tau'}\) Teiler von \(\mu_\tau\) sein wird.} Wir denken übrigens die Operationen von \(G_{\tau'}\) durch 1, \(v_1\), \(v_2\), \(\cdots\), \(v_{\tau'-1}\) bezeichnet (wobei die \(\tau\) Operationen von \(G_\tau\) an erster Stelle aufgeführt sind) und wählen 1, \(V_{a_1'}\), \(V_{a_2'}\), \(\cdots\), \(V_{a_{\mu_{\tau'}-1}'}\) zum Repräsentantensystem für \(G_{\tau'}\).

Die construierte Gruppe \(G_{\tau'}\) umfasst gerade alle diejenigen Operationen, welche \(G_\tau\) in sich transformieren; sie ist also die umfassendste Untergruppe von \(G_\mu\), innerhalb deren \(G_\tau\) ausgezeichnet ist. Wollen wir zur kurzen Charakteristik dieser Sachlage die Ausdrucksweise verabreden, \emph{\(G_\tau\) sei relativ ausgezeichnet, nämlich ausgezeichnet in der umfassendsten} \NFolio{I}{324}\emph{Untergruppe \(G_{\tau'}\).} Unter diesen Umständen behaupten wir, \emph{dass \(G_\tau\) innerhalb der Gesamtgruppe \(G_\mu\) eine von \(\mu_{\tau'}\) gleichberechtigten Untergruppen ist, die wir in der Form schreiben können:}
\[G_\tau,\quad V_{a_1'}^{-1}G_\tau V_{a_1'}, \cdots, V_{a_{\mu_{\tau'}-1}'}^{-1}G_\tau V_{a_{\mu_{\tau'}-1}'}. \tag{4}\]

In der That können von den Gruppen (4) keine zwei identisch sein. Wäre nämlich etwa
\[V_{a_i'}^{-1}G_\tau V_{a_i'}=V_{a_k'}^{-1}G_\tau V_{a_k'},\quad (i\gtrless k),\]
so würde \(V_{a_i'}V_{a_k'}^{-1}\) die Gruppe \(G_\tau\) in sich transformieren und also eine Operation \(v_l\) aus der Reihe 1, \(v_1\), \(\cdots\), \(v_{\tau'-1}\) sein. Wir würden dann für \(V_{a_i'}\) die Form \(V_{a_i'}=v_lV_{a_k'}\) berechnen, was gegen die Eigenschaft der Operationen 1, \(V_{a_1'}\), \(V_{a_2'}\), \(\cdots\), ein Repräsentantensystem für \(G_{\tau'}\) vorzustellen, verstiesse. Dass andrerseits ausser den Gruppen (4) nicht noch weitere mit \(G_\tau\) gleichberechtigt sind, folgt aus dem Umstande, dass die Operationen der einzelnen Horizontalreihe des zu \(G_{\tau'}\) gehörenden Schema \(S_{\mu_{\tau'}}\) ersichtlich \(G_\tau\) je in \emph{dieselbe} andere Gruppe transformieren werden.

Vor allem merken wir uns noch den Satz an: \emph{Die Anzahl \(\mu_{\tau'}\) der mit \(G_\tau\) gleichberechtigten Untergruppen (sie selbst stets mitgerechnet) ist ein Teiler des zu \(G_\tau\) gehörenden Index \(\mu_\tau\).}

Der Fortgang von einer Untergruppe \(G_\tau\) zu derjenigen umfassendsten Untergruppe \(G_{\tau'}\), in welcher jene relativ ausgezeichnet ist, wird künftighin in den durchzuführenden Einzelfällen ein oft wiederholt anzuwendendes Hilfsmittel sein. Welcher Gang für unsere Untersuchung dabei einzuschlagen ist, können wir in allgemeinen Zügen so skizzieren: Unser Ziel ist Aufzählung aller Untergruppen von \(G_\mu\). Wir werden dabei zuvörderst durch Wiederholung der einzelnen Operationen von \(G_\mu\) deren Perioden bestimmen, um solchergestalt zur Kenntnis der \emph{cyclischen} Untergruppen von \(G_\mu\) zu gelangen. Man ordne sodann immer die gleichberechtigten unter diesen cyclischen Untergruppen zusammen und zähle deren Anzahl ab. Haben wir etwa \(\mu_{\tau'}\) gleichberechtigte cyclische Untergruppen \(G_\tau\) der Ordnung \(\tau\) gefunden, so entspringt vermöge unserer obigen Überlegung sofort der Satz, \emph{dass die einzelne unter ihnen relativ ausgezeichnet in einer Gruppe \(G_{\tau'}\) der Ordnung \(\tau'=\tau\cdot\frac{\mu_\tau}{\mu_{\tau'}}\) ist.} Diese neuen Gruppen \(G_{\tau'}\) mögen dann wieder ein System von \(\mu_{\tau''}\) gleichberechtigten bilden, so entspringt aufs neue der Satz, dass die einzelne \(G_{\tau'}\) relativ ausgezeichnet ist in einer \(G_{\tau''}\) der Ordnung \(\tau''=\tau'\cdot\frac{\mu_{\tau'}}{\mu_{\tau''}}\). Diese Schlussweise kommt ersichtlich immer \NFolio{I}{325}dann zu Ende, wenn wir zu einem System von gleichberechtigten Untergruppen gelangt sind, deren Anzahl mit ihrer Ordnung multipliciert die Ordnung \(\mu\) der Gesamtgruppe \(G_\mu\) ergiebt. So sehr man nun betonen muss, dass diese Methode noch keineswegs ohne weiteres Gewähr leistet, zur Gesamtheit der Untergruppen von \(G_\mu\) zu führen, so wird sie gleichwohl in allen späterhin zur Sprache kommenden Einzelfällen von Gruppen \(G_\mu\) mit grösster Leichtigkeit zur Kenntnis der weitaus grössten Zahl in Betracht kommender Untergruppen thatsächlich hinleiten\Fn{Die im vorigen Kapitel besprochene \(G_6\) ist noch nicht hinreichend compliciert, um die abstracten Regeln des Textes zweckmässig zu illustrieren; wir müssen vielmehr auf die späteren bezüglichen Beispiele verweisen. Inzwischen ist ja die gegebene Regel für die Zerlegung jeder Gruppe verwendbar, und man versäume insbesondere nicht z. B. die Ikosaedergruppe \(G_{60}\) nach dieser Regel zu zerlegen. Im Texte können wir an dieser Stelle wegen Mangel an Raum ein Beispiel nicht einflechten.}.

Gehen wir nun zum Falle \(\mu=\infty\). Bei einer \(G_\infty\) wird in dem Schema, welches wir (2) entsprechend für irgend eine in Betracht kommende Untergruppe \(G_\tau\) herstellen, entweder die Anzahl der Horizontal- oder die der Verticalreihen oder gar beide zugleich unendlich gross. Das hindert nicht, von einem endlichen oder unendlich hohen Index der Untergruppe \(G_\tau\) zu sprechen, sowie für dieselbe ein Repräsentantensystem aufzustellen. Des weiteren bleiben die Erörterungen über die umfassendste Untergruppe, in der eine andere relativ ausgezeichnet ist, vollständig in Geltung. Aber freilich bleibt hier für eine grössere Anzahl verschiedener Möglichkeiten Raum; eine Untergruppe \(G_\tau\) kann in der Gesamtgruppe \(G_\infty\) ausgezeichnet sein, sie kann mit einer endlichen, ja schliesslich auch mit einer unendlich grossen Zahl weiterer Untergruppen von \(G_\infty\) gleichberechtigt sein.

Übrigens ist die Zerlegung einer \(G_\infty\) ein Problem, das möglicherweise infolge seiner Compliciertheit einer übersichtlichen Lösung überhaupt nicht fähig ist, während demgegenüber die Zerlegung einer \(G_\mu\) von endlicher Ordnung immer durch eine endliche Anzahl von Schritten zu Ende gebracht werden kann. In der That werden wir auch unsere oben gegebene Zerlegungsregel immer nur auf Fälle endlicher Ordnungen \(\mu\) anwenden.

\SecHead{\SecMark{1-2-5-s8}{§ 8. Bedeutung des vorigen Paragraphen für unser gruppentheoretisches Grundproblem. Planmässige Erledigung des letzteren}}{§ 8.}{Bedeutung des vorigen Paragraphen für unser gruppentheoretisches Grundproblem. Planmässige Erledigung des letzteren.}
Indem wir nunmehr die Bedeutung aufweisen wollen, welche der Zerlegung einer der in \Go{de-1-2-5-s6}{§ 6}, \Go{de-f-I-320}{p. 320} aufgetretenen Gruppen \(G_\mu\) für die \NFolio{I}{326}Lösung unseres Grundproblems zukommt, gehen wir davon aus, dass die einzelne jener Gruppen \(G_\mu\) isomorph auf die Modulgruppe bezogen wurde. Einer Modulsubstitution erster Art entsprach dabei immer eine und nur eine Operation von \(G_\mu\), umgekehrt entsprachen einer Operation von \(G_\mu\) bestimmte Modulsubstitutionen in unendlicher Zahl. Insbesondere waren der identischen Operation von \(G_\mu\) die Modulsubstitutionen der ausgezeichneten Untergruppe \(\Gamma_\mu\) zugeordnet, die allererst zur Bildung der Gruppe \(G_\mu\) Anlass gab.

Bei dieser Sachlage ist nun der einzelnen Untergruppe \(G_\tau\) auf Grund der hier in Betracht kommenden Sätze der Gruppentheorie eine bestimmte Untergruppe der Modulgruppe \(\Gamma\) zugeordnet. Dieselbe wird aus denjenigen Modulsubstitutionen bestehen, welche den Operationen der Untergruppe \(G_\tau\) durch den Isomorphismus zugeordnet sind, und also werden wir für diese Untergruppe der Modulgruppe \(\Gamma\) ein Schema gewinnen, wenn wir im Schema (2), \Go{de-f-I-323}{p. 323}, der Gruppe \(G_\tau\) an Stelle der einzelnen Operation alle ihr entsprechenden Modulsubstitutionen setzen. Wir haben so den Satz gewonnen: \emph{Der einzelnen Untergruppe \(G_\tau\) von \(G_\mu\) entspricht eindeutig eine bestimmte Untergruppe \(\Gamma_{\mu_\tau}\) der Gruppe \(\Gamma\) vom Index \(\mu_\tau\), wobei ersichtlich \(\Gamma_{\mu_\tau}\) ihrerseits die Gruppe \(\Gamma_\mu\) als Untergruppe in sich enthält.}

\emph{Umgekehrt gewinnen wir aber auf diesem Wege auch die Gesamtheit derjenigen Untergruppen der Modulgruppe, die \(\Gamma_\mu\) in sich enthalten.} Irgend eine solche Untergruppe wird nämlich, da sie \(\Gamma_\mu\) enthält, aus den Substitutionen einer gewissen Anzahl von Horizontalreihen des zu \(\Gamma_\mu\) gehörenden Schemas zusammengesetzt sein. Die Zahl dieser Horizontalreihen möge \(\tau\) sein; dann werden die \(\tau\) Operationen von \(G_\mu\), welche jenen Horizontalreihen zugeordnet sind, notwendig eine Untergruppe \(G_\tau\) von \(G_\mu\) bilden, die also der gedachten Untergruppe der Modulgruppe eindeutig zugeordnet ist, und von der aus wir demnach jene Untergruppe von \(\Gamma\) in oben gekennzeichneter Weise hätten erlangen können.

Ist \(G_\tau\) nun innerhalb \(G_{\tau'}\), also relativ ausgezeichnet, so zeigt man auf Grund des hier vorliegenden Isomorphismus ohne Mühe, dass auch die entsprechenden Gruppen \(\Gamma_{\mu_\tau}\) und \(\Gamma_{\mu_{\tau'}}\) in dem nämlichen Verhältnisse zu einander stehen. \emph{Insbesondere wird \(\Gamma_{\mu_\tau}\) in der umfassendsten Gruppe \(\Gamma_{\mu_{\tau'}}\) relativ ausgezeichnet sein, wenn \(G_{\tau'}\) die umfassendste Untergruppe ist, in der \(G_\tau\) ausgezeichnet ist.} Ist also \(G_\tau\) innerhalb \(G_\mu\) mit \(\mu_{\tau'}\) Untergruppen gleichberechtigt, so ist entsprechend \(\Gamma_{\mu_\tau}\) eine von \(\mu_{\tau'}\) innerhalb \(\Gamma\) gleichberechtigten Untergruppen. Da hierbei \(\mu_{\tau'}\) Teiler von \(\mu_\tau\) ist, so kommt der Satz (cf. Note \Go{de-f-I-316}{p. 316}): \emph{Die Anzahl der mit einer vorliegenden Untergruppe von endlichem Index innerhalb der} \NFolio{I}{327}\emph{Gesamtheit \(\Gamma\) gleichberechtigten Untergruppen ist stets ein Teiler dieses Index.}

Infolge dieser Sachlage erscheint es nun angezeigt, bei Aufsuchung von Untergruppen der Modulgruppe zuvörderst \emph{das Hauptaugenmerk auf die Gewinnung ausgezeichneter Untergruppen \(\Gamma_\mu\) zu legen, um alsdann zu den nicht ausgezeichneten Untergruppen von der Zerlegung der bezüglichen Gruppen \(G_\mu\) aus vorzudringen.} Diese Bemerkung gewinnt um so mehr Bedeutung, als sich zeigen lässt, \emph{dass eine Untergruppe irgend welcher Art \(\Gamma_\mu\) von endlichem Index stets eine Untergruppe \(\Gamma_{\mathsf{M}}\) von gleichfalls endlichem Index in sich enthält, die in der Gesamtgruppe \(\Gamma\) ausgezeichnet ist.}

Ehe wir diese Behauptung darthun, wolle man den Satz erhärten, dass die gemeinsamen Substitutionen zweier beliebigen Untergruppen \(\Gamma_{\mu_1}\), \(\Gamma_{\mu_2}\) der endlichen Indices \(\mu_1\), \(\mu_2\) eine Untergruppe \(\Gamma_{\mu_3}\) bilden, deren Index \(\mu_3\leqq \mu_1\cdot\mu_2\) ist. Sind nämlich die Operationen der \(\Gamma_{\mu_1}\) durch 1, \(v_1^{(1)}\), \(v_2^{(1)}\), \(\cdots\) bezeichnet, ein Repräsentantensystem für diese Untergruppe aber durch 1, \(V_1^{(1)}\), \(V_2^{(1)}\), \(\cdots\), \(V_{\mu_1-1}^{(1)}\), so wollen wir die Operationen \(v_k^{(1)}\) jener ersten \(\Gamma_{\mu_1}\) jetzt der zweiten Gruppe \(\Gamma_{\mu_2}\) entsprechend in ein Schema anordnen. In der ersten Reihe desselben werden die \(\Gamma_{\mu_1}\) und \(\Gamma_{\mu_2}\) gemeinsamen Substitutionen 1, \(v_1\), \(v_2\), \(\cdots\) aufzuschreiben sein, während ersichtlich die Zahl der Horizontalreihen dieses Schemas \(\mu_2'\leqq\mu_2\) sein wird. Wollen wir dieselben durch die besonderen Substitutionen 1, \(V_1^{(2)}\), \(V_2^{(2)}\), \(\cdots\), \(V_{\mu_2'-1}^{(2)}\) repräsentieren. Eine beliebige Modulsubstitution \(V\) gestattet jetzt die Darstellung:
\[V=v_g^{(1)}V_i^{(1)}=v_hV_k^{(2)}V_i^{(1)},\quad (i=0, 1, \cdots, \mu_1-1; k=0, 1, \cdots, \mu_2'-1).\]
Die \(\mu_3=\mu_1\mu_2'\leqq\mu_1\mu_2\) Substitutionen \(V_k^{(2)}V_i^{(1)}\) bilden demgemäss ein Repräsentantensystem für die Gruppe \(\Gamma_{\mu_3}\) der Substitutionen
\[1, v_1, v_2, \cdots, v_k\cdots,\]
welche zugleich in \(\Gamma_{\mu_1}\) und \(\Gamma_{\mu_2}\) enthalten sind, so dass in der That unsere obige Behauptung bezüglich der \(\Gamma_{\mu_3}\) sich bestätigt.

Kehren wir nun zur oben vorgelegten Untergruppe \(\Gamma_\mu\) von endlichem Index \(\mu\) zurück. Mögen im ganzen die \(\nu\) Gruppen
\[\Gamma_\mu, \Gamma_\mu', \cdots, \Gamma_\mu^{(\nu-1)}\tag{1}\]
innerhalb \(\Gamma\) mit \(\Gamma_\mu\) gleichberechtigt sein, so ist \(\nu\) als Teiler von \(\mu\) gleichfalls endlich. Man schliesst nun sofort aus dem eben bewiesenen Zwischensatze, dass die gemeinsamen Substitutionen der \(\nu\) Gruppen (1) eine Untergruppe \(\Gamma_{\mathsf{M}}\) von \emph{endlichem} Index \(\mathsf{M}\leqq\mu^\nu\) bilden. \emph{Diese \(\Gamma_{\mathsf{M}}\) aber ist innerhalb \(\Gamma\) ausgezeichnet.} Transformieren wir nämlich durch die beliebige Modulsubstitution erster Art \(V\), so ist den durch diese \NFolio{I}{328}Transformation aus (1) entstehenden \(\nu\) Untergruppen die Gruppe \(\Gamma_{\mathsf{M}}'=V^{-1}\Gamma_{\mathsf{M}}V\) gemein. Aber diese \(\nu\) transformierten Gruppen stellen ja die \(\nu\) Gruppen (1) nur vielleicht in anderer Reihenfolge dar, so dass in der That stets \(\Gamma_{\mathsf{M}}'=\Gamma_{\mathsf{M}}\) ist, welches auch die Substitution \(V\) sein mag. Zugleich entspringt aus unserer Überlegung der Satz: \emph{Die solchergestalt gefundene Gruppe \(\Gamma_{\mathsf{M}}\) ist die umfassendste in der Gesamtheit \(\Gamma\) ausgezeichnete Untergruppe, welche in der vorgelegten Untergruppe \(\Gamma_\mu\) enthalten ist.}

Hätte man also Kenntnis erlangt von der Gesamtheit ausgezeichneter Untergruppen der Modulgruppe von \emph{endlichem} Index, so würde alsdann die Aufstellung \emph{aller} nicht-ausgezeichneten Untergruppen von endlichem Index auf die Zerlegung von Gruppen \emph{endlicher} Ordnung in ihre Untergruppen zurückkommen.

\SecHead{\SecMark{1-2-5-s9}{§ 9. Zusammenbiegung des Fundamentalbereichs Fμ zur geschlossenen Fläche. Geschlecht p einer Untergruppe Γμ. Beziehung zur ω-Halbebene}}{§ 9.}{Zusammenbiegung des Fundamentalbereichs \(F_\mu\) zur geschlossenen Fläche. Geschlecht \(p\) einer Untergruppe \(\Gamma_\mu\). Beziehung zur \(\omega\)-Halbebene.}
Es hat in \Go{de-1-2-4-s11}{§ 11} des vorigen Kapitels (\Go{de-f-I-294}{p. 294}) zur Deutung der damals in Betracht kommenden Verhältnisse die besten Dienste gethan, dass wir den Fundamentalbereich \(F_6\) der \(\Gamma_6\) aus der \(\omega\)-Halbebene herausschnitten und aus demselben durch Zusammenbiegung der auf einander bezogenen Randcurven eine geschlossene Fläche herstellten. Wir werden zur besseren Deutung unserer letzten Erörterungen versuchen, eine ähnliche Massnahme allgemein für irgend eine vorgelegte ausgezeichnete oder nicht-ausgezeichnete Untergruppe \(\Gamma_\mu\) durchzuführen. Übrigens betonen wir hier ausdrücklich, dass unsere nächstfolgenden Betrachtungen sich nur erst auf die Untergruppen eines endlichen Index \(\mu\) beziehen sollen. Dass sie wesentlich auch für \(\mu=\infty\) bestehen bleiben, werden wir späterhin an ausführlich zu betrachtenden Beispielen bemerken.

Denken wir uns also das Fundamentalpolygon \(F_\mu\) einer Untergruppe \(\Gamma_\mu\) in irgend einer particulären Weise gewählt und schneiden dasselbe längs seiner Randcurven aus der \(\omega\)-Halbebene heraus. Diese Randcurven des so isolierten einfach zusammenhängenden Bereiches sind paarweise auf einander bezogen, und nun denken wir frei im Raume eine Deformation von \(F_\mu\) vorgenommen, bei der die auf einander bezogenen Randcurven einander angenähert werden; schliesslich sollen sie sogar zusammengeheftet werden, und zwar so, dass je zwei vordem relativ äquivalente Randpunkte von \(F_\mu\) nun zur Coincidenz gebracht sind. Der Deformationsprocess, den wir dabei verwenden, hat \NFolio{I}{329}nur der einen Bedingung zu genügen, überall stetig zu verlaufen. \emph{Wir haben auf dem Wege aus dem Polygon \(F_\mu\) eine geschlossene Fläche hergestellt, die wir auch wieder \(F_\mu\) nennen, und die eine sogleich noch näher zu betrachtende Einteilung in \(2\mu\) abwechselnd schraffierte und freie Dreiecke trägt.} Die Gestalt dieser geschlossenen Fläche ist noch im hohen Grade willkürlich, und wir wollen entgegen unserer oben bei der \(\Gamma_6\) verfolgten Massnahme in diesem Betracht besondere Verabredungen hier nicht treffen. Haben wir also einmal eine particuläre Gestalt für die Fläche \(F_\mu\) erhalten, so wird es erlaubt sein, dieselbe hinterher noch einer ganz beliebigen nur ohne Zerreissen vor sich gehenden stetigen Formänderung zu unterwerfen; der Gebrauch, den wir hier von der geschlossenen Fläche \(F_\mu\) zu machen gedenken, wird dadurch nicht beeinträchtigt.

Für die in Rede stehende, geschlossene Fläche \(F_\mu\) ist es nun völlig gleichgiltig, von welcher besonderen Gestalt des Polygons \(F_\mu\) in der \(\omega\)-Halbebene wir ausgingen. In der That ziehe man diejenigen Linienzüge auf der Fläche in Betracht, welche aus den zusammengehefteten Randcurven des Polygons hervorgingen. Wir werden dieselben offenbar als ein „Schnittssystem\Sic{k047}“ der Fläche im Riemann'schen Sinne auffassen können (durch welches dieselbe dann in eine einfach zusammenhängende Fläche zerschnitten wird). Da heisst nun „erlaubte Abänderung“, wie wir sie für das Polygon \(F_\mu\) in der \(\omega\)-Halbebene definierten, nichts anderes, als „Ersetzung des gezogenen Schnittsystems durch ein neues“, eine Operation also, die an der Fläche \(F_\mu\) selbst keinerlei Änderung hervorbringt.

Wollen wir uns insbesondere sogleich ansehen, welche Sätze sich betreffs der Aufeinanderfolge der \(2\mu\) Elementardreiecke aufstellen lassen, die unsere Fläche \(F_\mu\) netzartig umspannen. Wir werden dabei speciell die Umgebungen derjenigen Punkte der Fläche in Augenschein nehmen, welche aus den Ecken der Dreiecke des Polygons \(F_\mu\) entspringen und die wir in sofort verständlicher Weise als Punkte bezeichnen, die mit \(\varrho\), \(i\) oder \(i\infty\) äquivalent sind. Ein einzelner von den mit \(\varrho\) äquivalenten Punkten der Fläche kann erstlich von sechs Elementardreiecken umlagert sein, eine Sachlage, die uns von der \(\omega\)-Halbebene her sehr geläufig ist. Andrerseits könnte es aber auch sein, dass derselbe nur von zwei Elementardreiecken umlagert ist. Immer dann tritt dies ein, wenn in der \(\Gamma_\mu\) diejenige elliptische Modulsubstitution der Periode drei enthalten ist, welche den in Rede stehenden Punkt in der \(\omega\)-Halbebene zum Fixpunkt hat. Der fragliche Punkt wird alsdann auf dem Rande des Polygons \(F_\mu\) liegen, da die sechs ihn umgebenden Moduldreiecke zu je drei relativ äquivalent werden. Man dehnt diese Betrachtung \NFolio{I}{330}sofort auf die mit \(i\) und \(i\infty\) äquivalenten Punkte aus\Fn{Im speciellen bemerken wir noch für die parabolischen Substitutionen: Ist \(V\) eine in der \(\Gamma_\mu\) enthaltene parabolische Substitution mit dem Fixpunkte \(\omega_0\), so giebt es einen mit \(\omega_0\) relativ äquivalenten Punkt, an den sich das Polygon \(F_\mu\) der \(\Gamma_\mu\) mit einer Spitze heranzieht. Wir haben diesen an gegenwärtiger Stelle sofort einleuchtenden Satz nur deshalb angeführt, um auf die Möglichkeit seiner Verallgemeinerung für die bei den \(s\)-Functionen (1), \Go{de-f-I-103}{p. 103}, auftretenden Gruppen linearer Substitutionen aufmerksam zu machen. In der That sind es Betrachtungen dieser Art, durch welche man die betreffs der parabolischen Substitutionen oben (\Go{de-f-I-178}{p. 178}) geschehene Behauptung zu verificieren vermag.}. Beim Ausspruch des entspringenden allgemeinen Satzes bedienen wir uns der sogleich verständlichen Ausdrucksweise, dass wir von der Umgebung eines der in Rede stehenden Punkte sagen, sie werde von einer gewissen Anzahl „im Cyclus zusammenhängender Dreiecke“ gebildet. Dann haben wir den Satz: \emph{Bei einem mit \(\varrho\) äquivalenten Punkte der Fläche hängen entweder sechs oder zwei Elementardreiecke im Cyclus zusammen.} Entsprechend findet man, \emph{dass bei einem mit \(i\) äquivalenten Punkte entweder vier oder zwei Elementardreiecke im Cyclus zusammenhängen;} letzteres in dem Falle, dass die zu dem bezüglichen Punkte der \(\omega\)-Halbebene als Fixpunkte gehörige elliptische Modulsubstitution der Periode zwei in der \(\Gamma_\mu\) enthalten ist. \emph{Endlich wird ein mit \(i\infty\) äquivalenter Punkt von \(2n\) Elementardreiecken rings umlagert sein, wo \(n\) irgend eine beliebige ganze Zahl ist.} Um sie im Einzelfall zu bestimmen, müssen wir auf den bezüglichen rationalen reellen Punkt \(\omega\) zurückgehen und die zu ihm als Fixpunkt gehörigen parabolischen Substitutionen aufstellen. Denken wir dieselben nach der Grösse ihrer Amplitude in eine Reihe angeordnet, so ist diejenige der Amplitude \(n\) die erste von ihnen, welche der Untergruppe \(\Gamma_\mu\) angehört. --- Für alle diese Sätze sind die im vorigen Kapitel betrachteten Untergruppen zweckmässige Beispiele, bei deren ausführlicher Betrachtung wir indes hier nicht noch einmal verweilen können.

Bei der Untergruppe \(\Gamma_6\) des vorigen Kapitels waren die Verhältnisse insofern äusserst einfache, als sich die Polygone \(F_3\) und \(F_6\) direct zu einer Kugeloberfläche zusammenbiegen liessen. Im allgemeinen müssen wir aber durchaus der Möglichkeit Raum geben, dass wir unter unseren geschlossenen Flächen \(F_\mu\) auch solche finden, die einen höheren Zusammenhang als die Kugeloberfläche darbieten. Allgemein misst man bekanntlich die Höhe des Zusammenhanges einer geschlossenen Fläche durch die Anzahl der Querschnitte, durch welche dieselbe in solcher Weise zerschnitten wird, dass sie, obwohl selbst noch zusammenhängend, durch jeden erneut noch hinzukommenden Querschnitt \NFolio{I}{331}in getrennte Stücke zerlegt wird\Fn{Näheres über den im Texte gemeinten Flächenzusammenhang findet man z. B. im siebenten Kapitel des schon \Go{de-f-I-28}{p. 28} genannten \Name{Neumann}'schen Werkes, oder auch in der Schrift von \Name{Klein}: \emph{Über Riemann's Theorie der algebraischen Functionen und ihrer Integrale} (Leipzig, 1881).}. Ist diese übrigens stets gerade Anzahl \(2p\), so spricht man von \emph{einem Geschlechte \(p\) der geschlossenen Fläche \(F_\mu\).} Diese Zahl \(p\) erscheint durch Vermittlung der geschlossenen Fläche \(F_\mu\) eindeutig auch dem Polygon \(F_\mu\) und der Untergruppe \(\Gamma_\mu\) zugeordnet. Wir werden dieselbe also als ein Attribut der Untergruppe fassen und demnach fortan \emph{von einem Geschlechte \(p\) einer vorgelegten Untergruppe \(\Gamma_\mu\) sprechen} (cf. Math. Ann. Bd. 17, p. 64).

Die Kugeloberfläche ist eine Fläche des Geschlechtes \(p=0\). Zu einer solchen aber liessen sich im vorigen Kapitel das Fundamentalviereck der Untergruppe \(\Gamma_6\) sowie die Fundamentalbereiche \(F_3\) der Untergruppen \(\Gamma_3\) zusammenlegen. Die im vorigen Kapitel betrachteten Untergruppen \(\Gamma_6\) und \(\Gamma_3\) sind also solche vom Geschlechte \(p=0\). Besonders verdient es aber betont zu werden, \emph{dass auch die Gesamtgruppe \(\Gamma\) ein Geschlecht \(p=0\) besitzt.} In der That wird man ja das Doppeldreieck 1 der Modulteilung, wenn wir es nach oben gegebener Vorschrift deformieren, aufs leichteste zu einer einfach bedeckten Kugel oder Ebene zusammenbiegen können (wobei dann insbesondere durch zweckmässige Ausführung dieser Operation die complexe Ebene der Grösse \(J(\omega)\) erreicht werden kann)\Fn{Genau wie im Texte könnten wir auch den in II, 1 besprochenen cyclischen Gruppen irgend welcher Operationen erster Art ein Geschlecht zuteilen. Durch Rückgang auf die bezüglichen Fundamentalbereiche (\Go{de-fig-1-044}{Fig. 44}, 47, \Go{de-f-I-187}{p. 187}, 190) würden wir da die Sätze erhalten: \emph{Eine cyclische Gruppe elliptischer Substitutionen ist vom Geschlechte \(p=0\), eine solche aus hyperbolischen Substitutionen aber vom Geschlechte \(p=1\).} Einer Gruppe parabolischer Substitutionen dagegen müssen wir das Geschlecht \(p=1\) oder \(p=0\) erteilen, je nachdem wir den Fundamentalbereich derselben (cf. \Go{de-fig-1-045}{Fig. 45}, \Go{de-f-I-188}{p. 188}) im bezüglichen Fixpunkte zusammenhängend oder unterbrochen denken.}.

Treffen wir nun wieder gerade wie oben bei der \(\Gamma_6\) derartige Verabredungen, dass die geschlossene Fläche \(F_\mu\) nicht nur, wie bisher, auf das einzelne Polygon \(F_\mu\) bezogen erscheint, sondern dass wir es ganz allgemein mit \emph{einer Beziehung der Oberfläche \(F_\mu\) zur \(\omega\)-Halbebene} zu thun haben.

Durch unsere anfängliche Construction sind die \(\mu\) Doppeldreiecke des Polygons \(F_\mu\), welche die Namen 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) hatten, wechselweise eindeutig den \(\mu\) Doppeldreiecken der Fläche \(F_\mu\) zugeordnet, welche letztere ja aus jenen durch die vorgenommene Deformation des Polygons entsprangen. Wollen wir also auch für die \NFolio{I}{332}\(\mu\) Doppeldreiecke der Fläche \(F_\mu\) diese Namen 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) bez. beibehalten. Da sind einander denn irgend zwei benachbarte Dreiecke \(V_i\), \(V_k\) der Fläche jeweils \emph{in demselben Sinne} benachbart, wie die beiden entsprechenden Dreiecke \(V_i\), \(V_k\) im Polygon \(F_\mu\). Wir können geradezu die Beziehung des Polygons auf die Fläche dadurch festgelegt denken, \emph{dass wir das Dreieck \(1\) des Polygons dem Dreieck \(1\) der Fläche zuordnen und von da ab immer benachbarten Dreiecken des Polygons im gleichen Sinne benachbarte Dreiecke der Fläche entsprechen lassen.} Dadurch sind die Dreiecke freilich zunächst nur als ganze einander zugeordnet; doch halten wir an der Vorstellung fest, dass auch für die inneren Punkte je zweier einander entsprechender Dreiecke eine stetige eindeutige Beziehung vorliegt, wie sie ja in der That durch die stetige Überführung des Polygons \(F_\mu\) in die Fläche \(F_\mu\) festgelegt ist.

Diese Auffassungsweise gestattet nun direct auch die ausserhalb des Polygons \(F_\mu\) gelegenen Teile der \(\omega\)-Halbebene auf die Fläche zu beziehen. Überschreiten wir nämlich, immer unsere eben gegebene Regel aufrecht erhaltend, jetzt die Grenze des Polygons \(F_\mu\) an irgend einer Stelle, so werden wir zuvörderst zu einem ausserhalb am Rande des Polygons \(F_\mu\) gelegenen Moduldreieck \(v_kV_i\) gelangen. Dem ist dann vermöge unserer Festsetzung auf der Fläche \(F_\mu\) dasjenige Doppeldreieck zugeordnet, das bereits den Namen \(V_i\) erhalten hat; denn wir hatten das Polygon \(F_\mu\) ja derart deformiert, dass die auf einander bezogenen Randcurven desselben zur Deckung kamen. Auch hier ist dann zunächst nur erst das Moduldreieck \(v_kV_i\) als ganzes dem Dreieck \(V_i\) der Fläche zugeordnet; doch denken wir wieder auch die inneren Punkte dieser beiden Dreiecke in stetiger Weise einander zugeordnet und zwar derart, dass relativ äquivalente Punkte in den beiden Moduldreiecken \(V_i\), \(v_kV_i\) dem nämlichen Punkte von \(F_\mu\) entsprechen, wie wir denn auch weiter die in diesem Betracht bei der \(\Gamma_6\) (\Go{de-f-I-296}{p. 296}) ausführlich gegebenen Vorschriften im vollen Umfange aufnehmen. Hier wird man nun die Überlegung mühelos weiter verfolgen und als endliches Resultat derselben überblicken: \emph{Die geschlossene Fläche \(F_\mu\) und die positive \(\omega\)-Halbebene sind auf einander ein-\(\infty\)-deutig bezogen, indem jedem Doppeldreieck der Halbebene \(v_kV_i\) ein Doppeldreieck der Fläche, nämlich \(V_i\), einem einzelnen Doppeldreieck der Fläche \(V_l\) aber die unendlich vielen Moduldreiecke \(V_l\), \(v_1V_l\), \(v_2V_l\), \(\cdots\) zugeordnet sind}\Fn{Wollen wir wechselweise eindeutige Beziehung von Halbebene und Fläche haben, so müssen wir letztere unendlich oft überdeckt denken, wobei dann die verschiedenen Blätter in denjenigen Linien in einander übergehen würden, welche, aus den Randcurven des Polygons \(F_\mu\) entspringend, schon vorhin ein Schnittsystem der Fläche \(F_\mu\) lieferten. In der That haben wir so die unendlich vielen Polygone \(F_\mu\), \(F_\mu'\), \(\cdots\) „über“ einander gelagert, welche wir oben in \Go{de-1-2-5-s3}{§ 3} (\Go{de-f-I-314}{p. 314}) „neben“ einander in der \(\omega\)-Halbebene einlagerten.}.

\NFolio{I}{333}Irgend zwei relativ äquivalente Punkte \(\omega\) und \(\omega'=v_k(\omega)\) sind sonach auf den gleichen Punkt der Fläche \(F_\mu\) bezogen. Wenn man also zwischen solchen zwei Punkten \(\omega\), \(\omega'\) eine in der Halbebene verlaufende Bahn zieht und selbige bei der nun begründeten Zuordnung auf die Oberfläche \(F_\mu\) überträgt, so finden wir sie auf \(F_\mu\) als \emph{eine geschlossene Linie} wieder. (Dabei macht es für anderweitige Untersuchungen bei einer Fläche \(F_\mu\) mit einem Geschlechte \(p>0\) eine wichtige Fallunterscheidung aus, ob eine solche geschlossene Linie auf der Fläche ohne Zerreissen auf einen Punkt zusammengezogen werden kann oder nicht.)

\SecHead{\SecMark{1-2-5-s10}{§ 10. Besondere Ausführungen für die ausgezeichneten Untergruppen Γμ. Regularität und Symmetrie der zugehörigen Fläche Fμ}}{§ 10.}{Besondere Ausführungen für die ausgezeichneten Untergruppen \(\Gamma_\mu\). Regularität und Symmetrie der zugehörigen Fläche \(F_\mu\).}
Während die bisherigen auf die Flächen \(F_\mu\) bezüglichen Entwicklungen ohne Unterschied für ausgezeichnete und nicht-ausgezeichnete Untergruppen \(\Gamma_\mu\) galten, folgen nun eine Reihe besonderer Ausführungen, welche allein die in der Gesamtheit \(\Gamma\) ausgezeichneten Untergruppen \(\Gamma_\mu\) betreffen. Setzen wir vorerst nur voraus, die Modulsubstitution \(V_k\) (welche man als eine der \(\mu\) Substitutionen
\[1, V_1, V_2, \cdots, V_{\mu-1}\]
denken mag), transformiere \(\Gamma_\mu\) in sich oder sei mit \(\Gamma_\mu\) vertauschbar. Für die Gestalt des Fundamentalpolygons \(F_\mu\) war diese Thatsache gleichbedeutend mit der anderen, dass dasselbe durch \(V_k\), von erlaubter Abänderung abgesehen, in sich transformiert wurde. Durch diese Transformation erleiden die Dreiecke des Polygons eine Permutation, bei deren Ausführung ersichtlich benachbarte Dreiecke immer wieder im gleichen Sinne benachbarte Dreiecke werden. Doch müssen wir, wenn dies uneingeschränkt gelten soll, auch zwei am Rande des Polygons gelegene Dreiecke benachbart nennen, wenn ihre auf dem Rande liegenden Seiten relativ äquivalent sind. Dieses letzteren Zusatzes sind wir nun überhoben, wenn wir das Polygon zur geschlossenen Fläche zusammengelegt denken. Wir werden hier den Satz aussprechen dürfen: \emph{Die Vertauschbarkeit der Substitution \(V_k\) mit \(\Gamma_\mu\) ist gleichbedeutend mit der Möglichkeit einer eindeutigen Transformation der Fläche \(F_\mu\) oder, noch genauer, der auf \(F_\mu\) befindlichen} \NFolio{I}{334}\emph{Dreiecksteilung in sich, derjenigen Transformation nämlich, bei welcher Dreieck \(1\) in Dreieck \(V_k\), übrigens aber benachbarte Dreiecke stets wieder in benachbarte übergehen.}

So konnte die Fläche \(F_6\) des vorigen Kapitels mit ihrer Einteilung in sechs Doppeldreiecke derart in sich transformiert werden, dass das Doppeldreieck 1 in ein beliebig unter den sechsen gewähltes \(V_k\) überging, während die übrigen Dreiecke dann entsprechend permutiert wurden\Fn{Demgegenüber haben wir an der geschlossenen Fläche \(F_3\), welche im vorigen Kapitel aus dem Fundamentalbereiche der \(\Gamma_3\) hergestellt wurde, dortselbst (\Go{de-f-I-302}{p. 302}) ausführlich gezeigt, dass dieselbe eine Transformation in sich von der im Texte geforderten Art nicht zulässt.}. Diese Transformationen konnten wir sogar durch eine continuierliche Verschiebung der Oberfläche \(F_6\) in sich, d. h. durch eine Drehung der Kugel \(F_6\) um ihren Mittelpunkt versinnlichen. Zur Klarstellung der Verhältnisse bemerken wir hier nebenher, dass in allen Fällen einer Fläche \(F_\mu\) des Geschlechtes \(p=0\), sowie zum Teil auch noch bei dem Geschlechte \(p=1\) eine jede im Sinne des eben ausgesprochenen Satzes etwa eintretende Transformation der Fläche in sich ebenfalls durch eine continuierliche Verschiebung derselben in sich hergestellt werden kann; für alle Flächen \(F_\mu\) mit \(p>1\) ist aber eine derartige Versinnlichung einer Transformation derselben in sich von vornherein ausgeschlossen.

Wenden wir uns nun sogleich zum äussersten Fall einer in der Gesamtgruppe \(\Gamma\) ausgezeichneten Untergruppe \(\Gamma_\mu\). Für eine solche \(\Gamma_\mu\) gewinnen wir sofort den Satz: \emph{Die Vertauschbarkeit jeder Modulsubstitution erster Art mit der Untergruppe \(\Gamma_\mu\) ist gleichbedeutend mit der Möglichkeit, die bezügliche Fläche \(F_\mu\) auf \(\mu\) verschiedene Weisen derart in sich zu transformieren, dass die Einteilung derselben in \(\mu\) Doppeldreiecke in sich selbst übergeführt wird.} (Unter diesen \(\mu\) Weisen zählt die identische Transformation, bei der jeder Punkt von \(F_\mu\) sich selbst entspricht, selbstverständlich als eine solche mit.) Wie wir das Polygon \(F_\mu\) einer ausgezeichneten Untergruppe \(\Gamma_\mu\) regulär nannten, so wollen wir nun von der bezüglichen geschlossenen Fläche \(F_\mu\) sagen, \emph{sie besitze eine reguläre Einteilung in \(\mu\) Doppeldreiecke} (cf. Math. Ann. Bd. 14, p. 459). Und in der That tritt hier die volle Bedeutung des Begriffs der Regularität aufs einfachste hervor, wie denn überhaupt der Ausdruck „Regularität“ von hier stammt. Wählen wir irgend zwei Doppeldreiecke der regulär geteilten Oberfläche \(F_\mu\), so giebt es eine zugehörige Transformation, welche \(F_\mu\) derart in sich überführt, dass das eine der gewählten Doppeldreiecke in das andere übergeht. Indem wir hier nur auf die Lagenbeziehungen der Doppeldreiecke der Fläche \(F_\mu\) achten und \NFolio{I}{335}von metrischen Beziehungen gänzlich absehen, zeigt sich also bei der Aneinanderlagerung der Doppeldreiecke zum \(F_\mu\) umspannenden Dreiecksnetze eine derartige Regelmässigkeit, \emph{dass sich die \(\mu\) Doppeldreiecke um eines unter ihnen gerade so anordnen wie um jedes andere.} Im speciellen muss sich die Regularität auch in der Anordnung der Doppeldreiecke um die mit \(\varrho\), \(i\) und \(i\infty\) äquivalenten Punkte der Fläche zeigen. Wir haben da offenbar den Satz: \emph{Bei einer regulären Fläche wird jeder Punkt der einzelnen dieser drei Kategorien immer von genau so vielen Elementardreiecken umlagert sein, wie jeder andere Punkt der nämlichen Kategorie.}

Wollen wir nach zweckmässigen Beispielen für die Veranschaulichung unserer allgemeinen Erörterungen suchen, so fassen wir den Begriff einer regulär geteilten geschlossenen Oberfläche in völlig independenter Weise. Wir werden jede, mit einer Einteilung in \(\mu\) Bereiche versehene, geschlossene Oberfläche so benennen, wenn sich dieselbe auf solche \(\mu\) Weisen eindeutig auf sich selbst beziehen lässt, dass jenen \(\mu\) Bereichen dabei gerade die Rolle zufällt, welche soeben im speciellen die \(\mu\) Doppeldreiecke spielten. Da sind uns denn vor allem wichtigste Beispiele die den gewöhnlichen regulären Körpern entsprechenden regulären Einteilungen der Kugeloberfläche. Wähle man z. B. die Ikosaederteilung; die sechzig Bereiche derselben sind geradezu auch Doppeldreiecke und die nähere Betrachtung zeigt, dass dieselben sich um ihre Eckpunkte in einer Weise schaaren, welche sich den bei unseren Flächen \(F_\mu\) vorliegenden Verhältnissen direct subsumiert\Fn{Dasselbe tritt auch für die übrigen regulären Kugelteilungen mit einer einzigen Ausnahme ein. Wir werden diesen Umstand im folgenden Kapitel weiter verfolgen.}. Diese regulären Kugelteilungen liefern uns selbstverständlich nur Beispiele regulär geteilter Oberflächen des Geschlechtes \(p=0\), und man zeigt, dass diese letzteren hierbei völlig erschöpft werden. Was die zunächst weiter in Betracht kommenden Geschlechter \(p=1\), 2, 3 angeht, so verweisen wir hier auf die diesen Gegenständen gewidmeten Abhandlungen von Hrn. \Name{Dyck}, die wir noch häufig zu nennen haben werden\Fn{\emph{Über regulär verzweigte Riemann'sche Flächen und die durch sie definierten Irrationalitäten} (Dissertation, München 1879), \emph{Über Untersuchung und Aufstellung\Sic{k408} von Gruppe und Irrationalität regulärer Riemann'scher Flächen,} Math. Ann. Bd. 17 p. 473 (1880), \emph{Gruppentheoretische Studien,} Math. Ann. Bd. 20 p. 1 (1881). Weitergehende Litteraturnachweise findet man namentlich in der letztgenannten Arbeit.}. In denselben sind die regulär geteilten Oberflächen sogleich in ihrer vollen functionentheoretischen Bedeutung in Discussion gezogen, die wir hier (soweit sie überhaupt für uns in Betracht kommt) erst späterhin kennen lernen werden.

\NFolio{I}{336}Indem wir jetzt zu unserer regulär geteilten Fläche \(F_\mu\) zurückkehren, bemerken wir, dass die \(\mu\) Transformationen derselben in sich offenbar \emph{eine Gruppe der \(\mu^{\text{ten}}\) Ordnung} bilden. \emph{Diese Gruppe ist nun holoedrisch isomorph mit derjenigen Gruppe \(G_\mu\), welche wir oben der zu Grunde liegenden ausgezeichneten Untergruppe \(\Gamma_\mu\) zuordneten,} wobei dann der durch das Symbol \(V_k\) bezeichneten Operation von \(G_\mu\) diejenige Transformation von \(F_\mu\) in sich zuzuweisen ist, bei der das Doppeldreieck 1 in dasjenige mit dem Namen \(V_k\) übergeführt wird. Den holoedrischen Isomorphismus bemerkt man in der That aufs leichteste, wenn man auf die den beiderlei Gruppen zu Grunde liegenden Modulsubstitutionen und Moduldreiecke zurückgeht. Wirklich kommt ja auch die isomorphe Beziehung von \(G_\mu\) auf \(\Gamma\), wie sie in \Go{de-1-2-5-s6}{§ 6} zur Aufstellung kam, genau überein mit der Beziehung der Doppeldreiecke der geschlossenen Fläche \(F_\mu\) auf die Doppeldreiecke der \(\omega\)-Halbebene, indem wir \(V_k\) das eine Mal als Operation einer Gruppe, das andere Mal als Doppeldreieck interpretieren. Unser gefundenes Resultat wird um so wichtiger erscheinen, \emph{als wir damit eine concrete Bedeutung für die Gruppe \(G_\mu\) gewonnen haben,} während bislang die einzelne Operation derselben doch nur ein Symbol für eine gewisse unendliche Reihe für identisch geltender Modulsubstitutionen war\Fn{Es ist empfehlenswert, dass man diese Verhältnisse auch noch unter Heranziehung der unendlich oft überdeckten Fläche \(F_\mu\) durchdenkt, von welcher in der Note \Go{de-f-I-332}{p. 332} u. f. die Rede war.}.

Mit sehr viel grösserer Kürze gehen wir jetzt auf den Fall ein, dass die vorgelegte Untergruppe \(\Gamma_\mu\) auch in der erweiterten Gesamtgruppe \(\overline{\Gamma}\) ausgezeichnet enthalten ist. Dann geht das Fundamentalpolygon \(F_\mu\) nicht nur durch die \(\mu\) Operationen \(V_k\), sondern auch noch durch die \(\mu\) Operationen zweiter Art \(V_kA\) von erlaubter Abänderung abgesehen in sich über, unter welchen Operationen sich insbesondere auch die Spiegelungen an den \(F_\mu\) durchziehenden Kreisen der Modulteilung finden. Wir nannten in diesem Falle das Polygon \(F_\mu\) \emph{regulär-symmetrisch} und werden jetzt diese Benennung auf die bezügliche geschlossene Fläche \(F_\mu\) übertragen, indem wir sagen, \emph{dieselbe trage eine regulär-symmetrische Einteilung in \(2\mu\) Elementardreiecke.} Abgesehen von den bislang besprochenen \(\mu\) Transformationen der Fläche \(F_\mu\) in sich kommen hier noch \(\mu\) neue hinzu, die wir als „Transformationen mit Umlegung der Winkel“ bezeichnen werden. Auch durch sie wird das Dreiecksnetz der Fläche \(F_\mu\) unter Aufrechterhaltung seiner Continuität in sich übergeführt, doch so, dass schraffierte und nicht-schraffierte Dreiecke gegen einander vertauscht \NFolio{I}{337}werden. Insbesondere finden sich unter diesen \(\mu\) Transformationen auch solche, bei denen ganze aus Dreiecksseiten bestehende Linienzüge der Fläche Punkt für Punkt in sich selbst übergeführt werden. Derartige Transformationen, die den Spiegelungen der \(\omega\)-Halbebene entsprechen, werden wir \emph{symmetrische} Umformungen der Fläche \(F_\mu\) in sich nennen; \emph{überhaupt aber nennen wir jede Fläche, die eine oder mehrere solche Umformungen in sich gestattet, eine symmetrische}\Fn{Die symmetrischen Flächen wurden zum ersten Male in der schon oben (\Go{de-f-I-331}{p. 331}) genannten Schrift von \Name{Klein}: \emph{„Über Riemann's Theorie etc.“} in allgemeiner Weise betrachtet; hieran schliesst sich die Abhandlung von G. \Name{Weichold}, \emph{Über symmetrische Riemann'sche Flächen und die Periodicitätsmoduln der zugehörigen Abel'schen Normalintegrale erster Gattung,} in der „Zeitschrift für Mathematik und Physik“ Bd. 28 p. 321 (1883). Wir werden noch mehrfach Gelegenheit haben, auf die betreffende Theorie zurückzukommen, bei der es sich übrigens zum Unterschied von den gegenwärtig im Texte vorliegenden Überlegungen um „conforme“ symmetrische Beziehungen einer Fläche auf sich selbst handelt.}. Im speciellen wird die in Rede stehende regulär-symmetrische Fläche \(F_\mu\) längs \emph{jeder} aus Dreiecksseiten ihrer Teilung zusammengesetzten Linie Symmetrie zeigen; denn die zu Grunde liegende, in der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnete Untergruppe \(\Gamma_\mu\) ist ja als solche mit allen in \(\overline{\Gamma}\) enthaltenen Spiegelungen vertauschbar. Dass es sich bei allen diesen geometrischen Aussagen hier allenthalben nur um Lagenbeziehungen, nicht um Massbeziehungen handelt, brauchen wir kaum noch einmal hinzuzusetzen.

Letzten Endes bemerken wir noch, dass die \(2\mu\) Transformationen unserer regulär-symmetrischen Fläche in sich wieder eine \emph{Gruppe} bilden werden, in der man sofort die \(G_{2\mu}\) des \Go{de-1-2-5-s6}{§ 6} erkennt.

\SecHead{\SecMark{1-2-5-s11}{§ 11. Teilweise Regularität oder Symmetrie der Flächen Fμ bei relativ ausgezeichneten Untergruppen Γμ}}{§ 11.}{Teilweise Regularität oder Symmetrie der Flächen \(F_\mu\) bei relativ ausgezeichneten Untergruppen \(\Gamma_\mu\).}
Wir haben bislang allein den äussersten Fall betrachtet, dass eine vorgelegte Untergruppe \(\Gamma_\mu\) in der Gesamtgruppe \(\Gamma\) bez. \(\overline{\Gamma}\) ausgezeichnet ist. Unsere gegebenen Entwicklungen lassen sich aber auch auf die übrigen Gruppen \(\Gamma_\mu\) verallgemeinern. Wir müssen da auf die umfassendste Gruppe \(\Gamma_{\mu'}\) zurückgehen, in welcher die gerade betrachtete \(\Gamma_\mu\) ausgezeichnet enthalten ist. Der Index \(\mu'\) derselben ist ein Teiler von \(\mu\) und also ist \(\frac{\mu}{\mu'}=\tau\) eine \emph{ganze} Zahl. Dieselbe ergiebt zufolge der Entwicklungen in \Go{de-1-2-5-s7}{§§ 7}, 8 (\Go{de-f-I-322}{p. 322} u. f.) den Index, welcher \(\Gamma_\mu\) als einer Untergruppe von \(\Gamma_{\mu'}\) zukommt. Wir können das aber auch dahin \NFolio{I}{338}ausdrücken, dass es im Repräsentantensystem der Untergruppe \(\Gamma_\mu\) im ganzen \(\tau\) der \(\Gamma_{\mu'}\) angehörende Substitutionen giebt. Sie mögen durch 1, \(V_1\), \(V_2\), \(\cdots\), \(V_\tau\)\Sic{k048} bezeichnet sein.

Die \(\tau\) gewonnenen Substitutionen 1, \(V_1\), \(V_2\), \(\cdots\), \(V_\tau\)\Sic{k049} sind diejenigen unter den \(\mu\) Substitutionen des zu \(\Gamma_\mu\) gehörenden Repräsentantensystems, welche mit \(\Gamma_\mu\) vertauschbar sind und eben deshalb das bezügliche Polygon \(F_\mu\) von erlaubter Abänderung abgesehen in sich überführen. Wir finden so: \emph{Unter den angegebenen Verhältnissen lässt die zu \(\Gamma_\mu\) gehörende geschlossene Fläche \(\tau\) solche Transformationen in sich zu, bei der\Sic{k050} ihre Einteilung in \(\mu\) Doppeldreiecke mit sich selbst zur Deckung kommt.} Hier kommen wir nun für \(\tau=\mu\) und also \(\Gamma_{\mu'}=\Gamma\) auf den im vorigen Paragraphen abgehandelten Fall zurück, während wir für \(\tau=1\) in \(\Gamma_\mu\) eine nur in sich selbst ausgezeichnet enthaltene Untergruppe haben. Im letzteren Falle nennen wir die Teilung der zugehörigen Fläche \(F_\mu\) \emph{irregulär,} während wir für die zwischenliegenden Fälle \(1<\tau<\mu\) von einer \emph{teilweisen Regularität} der bezüglichen Flächen \(F_\mu\) sprechen\Fn{In diesem Falle geben gewisse \(\mu'\) dem Polygon \(F_\mu\) angehörige Doppeldreiecke ein Polygon \(F_{\mu'}\) für \(\Gamma_{\mu'}\). Wir fassen dieselben auf der Fläche \(F_\mu\) zum Bereich \(F_{\mu'}\) zusammen und werden durch Ausübung der \(\tau\) Transformationen von \(F_\mu\) in sich \(F_{\mu'}\) im ganzen in \(\tau\) Bereiche transformieren, die nun unsere Fläche \(F_\mu\) vollständig umspannen. Sie bilden dann für die Oberfläche \(F_\mu\) ersichtlich wieder eine reguläre Einteilung im allgemeinen Sinne des vorigen Paragraphen.}.

An dieser Stelle werden wir auch noch derjenigen Untergruppen gedenken, welche der Erweiterung vermöge einer Spiegelung \(\overline{V}\) fähig sind; denn das heisst offenbar, \(\Gamma_\mu\) sei in der solchergestalt entspringenden erweiterten Gruppe \(\overline{\Gamma}_\mu\) relativ ausgezeichnet. Wir können das Polygon \(F_\mu\) so gelegt denken, dass der Spiegelkreis von \(\overline{V}\) durch \(F_\mu\) hindurchzieht. Man sieht so, \emph{dass die geschlossene Fläche \(F_\mu\) eine symmetrische ist;} denn sie lässt jedenfalls \emph{eine} \(\overline{V}\) entsprechende symmetrische Umformung in sich zu, bei welcher die aus dem Spiegelkreis von \(\overline{V}\) entspringende Linie der Fläche \(F_\mu\) und vielleicht auch noch weitere Linien derselben\Fn{Zur näheren Erläuterung müssen wir hier durchaus auf die späteren Einzelausführungen verweisen.} punktweise sich selbst entsprechen. Dass aber unsere Fläche gar nicht bezüglich aller Linien ihrer Teilung mit sich selbst symmetrisch zu sein braucht, könnten wir etwa dadurch andeuten, dass wir sie im gegenwärtigen Falle teilweise symmetrisch nennen. Doch würde das mit der oben (\Go{de-f-I-337}{p. 337}) eingeführten Begriffsbestimmung der „symmetrischen Fläche“ nicht in Übereinstimmung sein.

\NFolio{I}{339}Zweckmässige Beispiele liefern hier die \(\Gamma_3\) des vorigen Kapitels. Die ihnen zugehörigen \(F_3\) sind irregulär und teilweise symmetrisch, wie man leicht bemerken wird.

\SecHead{\SecMark{1-2-5-s12}{§ 12. Regeln zur Berechnung des Geschlechtes p einer Untergruppe Γμ. Diophantische Gleichung für ausgezeichnete Untergruppen}}{§ 12.}{Regeln zur Berechnung des Geschlechtes \(p\) einer Untergruppe \(\Gamma_\mu\). Diophantische Gleichung für ausgezeichnete Untergruppen.}
Um eine bequeme Formel für die Berechnung des Geschlechts \(p\) einer vorgelegten Untergruppe \(\Gamma_\mu\) zu gewinnen, denken wir uns die Elementardreiecke der zugehörigen geschlossenen Fläche \(F_\mu\) um der Einfachheit willen als ebene und dementsprechend als geradlinig begrenzt. Wir haben dann in \(F_\mu\) ein im allgemeinen mehrfach zusammenhängendes Polyeder vor uns, welches wir als ein solches \emph{vom Geschlechte \(p\)} bezeichnen werden. Die einzelnen Elementardreiecke geben dessen Flächen, die Dreiecksseiten dessen Kanten, die mit \(\varrho\), \(i\), \(i\infty\) äquivalenten Punkte auf \(F_\mu\) endlich die Ecken des Polyeders. Die Anzahlen dieser drei Elemente unseres Polyeders bezeichnen wir bez. durch \(f\), \(k\) und \(e\) und haben dann auf Grund des verallgemeinerten Euler'schen Satzes für Polyeder unserer Art zwischen diesen Anzahlen und dem Geschlechte \(p\) von \(F_\mu\) die Gleichung\Fn{Da der Beweis der Verallgemeinerung des Euler'schen Polyedersatzes für \(p>0\) nicht sehr bekannt zu sein scheint, so schalten wir hier eine kurze Andeutung über denselben ein. Man zerschneide vorab durch \(2p\) Querschnitte die Fläche \(F_\mu\) derart in eine einfach zusammenhängende, dass die Querschnitte \emph{eine} in sich zurücklaufende Randcurve für \(F_\mu\) bilden. (Man vgl. hier die in Betracht kommenden Erörterungen im ersten Kapitel des folgenden Abschnitts und namentlich auch die dort gegebene Figur.) Man verfährt nun zunächst genau wie beim elementaren Beweis für \(p=0\), indem man nach und nach alle nicht von den Querschnitten durchzogenen Dreiecke des Polyeders abträgt und dabei jedesmal die rückbleibenden Zahlen \(e\), \(f\), \(k\) controliert. Die Überlegung ist in der That genau die elementare, da wir einen \emph{einfach} zusammenhängenden Dreieckscomplex abtragen. Sind alle von Querschnitten nicht durchzogenen Dreiecke fort, so bleiben uns nun \(2p\) einzeln ringförmig geschlossene Ketten von Dreiecken, die teils direct, teils durch weitere als Bänder fungierende Dreiecksketten mit einander vereint sind und solchergestalt ein zusammenhängendes Gerippe der Fläche \(F_\mu\) bilden. Jetzt trenne man jede der gedachten \(2p\) Dreiecksketten längs einer ihrer Kanten auf, wodurch die gerade erreichte Anzahl \(k\) bei unveränderten \(e\), \(f\) einen Zuwachs um \(2p\) erfährt. Dergestalt erhält man wieder einen \emph{einfach} zusammenhängenden Dreieckscomplex und bringt den Beweis durch die bekannte elementare Überlegung zum Abschluss. Man hat also in der für \(p=0\) geltenden Formel nur \(k\) um \(2p\) zu vermindern, um die allgemein gültige Formel zu erhalten, so dass sich (1) in der That bestätigt.}:
\[e+f=k-2p+2.\tag{1}\]

\NFolio{I}{340}Um diese Formel in eine für uns zweckmässigere Gestalt überzuführen, bemerken wir zuvörderst, dass \(f\) mit der Anzahl \(2\mu\) der Elementardreiecke unserer Fläche \(F_\mu\) identisch ist. Formel (1) kann man also in die Gestalt überführen:
\[p=-\mu+1+\frac{1}{2}(k-e).\]
Des weiteren denken wir die Ecken des Polyeders d. i. die mit \(i\), \(\varrho\) oder \(i\infty\) äquivalenten Punkte auf \(F_\mu\) in irgend einer Reihenfolge mit den Nummern 1, 2, 3, \(\cdots\), \(e\) versehen. Möge dann die \(\nu^{\text{te}}\) unter ihnen von \(2n_\nu\) Elementardreiecken umlagert sein (cf. \Go{de-f-I-330}{p. 330}), so werden in ihr \(2n_\nu\) Kanten des Polyeders zusammenlaufen. Bilden wir jetzt die Summe \(\sum\limits_{\nu=1}^{e}2n_\nu\), so ist in ihr jede Kante offenbar doppelt gezählt, so dass wir \(k=\sum\limits_{\nu=1}^{e}n_\nu\) erhalten. Da überdies die Gliederzahl dieser Summe gleich \(e\) ist, so haben wir:
\[k-e=\sum_{\nu=1}^{e}(n_\nu-1)\]
\emph{und erhalten demgemäss als endgültige Formel für das Geschlecht \(p\) unserer Untergruppe \(\Gamma_\mu\):}
\[p=-\mu+1+\sum_{\nu=1}^{e}\frac{n_\nu-1}{2}.\tag{2}\]

Insbesondere verfolgen wir diese Formel für den Fall einer in \(\Gamma\) ausgezeichneten Untergruppe \(\Gamma_\mu\). Für eine solche haben äquivalente Ecken immer die gleiche Zahl \(n_\nu\), und zwar ist für die mit \(i\) äquivalenten Ecken nach \Go{de-1-2-5-s9}{§ 9} u. f. \(n_\nu\) entweder 1 oder 2, desgleichen ist für die mit \(\varrho\) äquivalenten Ecken \(n_\nu\) entweder 1 oder 3, während für die dritte Kategorie d. h. für die mit \(i\infty\) äquivalenten Ecken der eintretende Zahlwert \(n_\nu\) von vornherein noch nicht näher bestimmt ist. Nennen wir diese drei für unsere ausgezeichnete Untergruppe \(\Gamma_\mu\) in Betracht kommenden Anzahlen bez. \(n_i\), \(n_\varrho\), \(n_\infty\), \emph{so heisse fortan die Zusammenstellung:}
\[\{n_i,\quad n_\varrho,\quad n_\infty\}\]
\emph{das zur ausgezeichneten Untergruppe \(\Gamma_\mu\) gehörige Verzweigungsschema}\Fn{Die Bedeutung dieser Benennung werden wir später noch eingehender erläutern.}. Nun lässt sich die Anzahl der Ecken der drei Kategorien im gegenwärtigen \NFolio{I}{341}Falle leicht berechnen. Das einzelne Elementardreieck beteiligt sich mit je einer Ecke an der einzelnen der drei Kategorien der in Rede stehenden Punkte von \(F_\mu\). Da nun der einzelne z. B. mit \(\varrho\) äquivalente Punkt von \(2n_\varrho\) Dreiecken umlagert ist, so wird \(\frac{2\mu}{2n_\varrho}\) die Anzahl der Punkte dieser Kategorie sein. Entsprechend finden sich auf \(F_\mu\) im ganzen \(\frac{\mu}{n_i}\) mit \(i\) und endlich \(\frac{\mu}{n_\infty}\) mit \(i\infty\) äquivalente Punkte. Die unter (2) gegebene Formel gestattet demnach für eine ausgezeichnete Untergruppe folgende specielle Schreibweise:
\[p=-\mu+1+\frac{\mu}{n_i}\cdot\frac{n_i-1}{2}+\frac{\mu}{n_\varrho}\cdot\frac{n_\varrho-1}{2}+\frac{\mu}{n_\infty}\cdot\frac{n_\infty-1}{2}.\tag{3}\]

Formel (3) ist eine \emph{diophantische Bedingung} für Verzweigungsschema, Index und Geschlecht einer ausgezeichneten Untergruppe, die durch \emph{jede} in der \(\Gamma\) enthaltene ausgezeichnete Untergruppe befriedigt wird. \emph{Wir dürfen aber keineswegs diesen Satz ohne weiteres umkehren.} Einer Lösung von (3) in ganzen Zahlen kann möglicherweise eine ausgezeichnete \(\Gamma_\mu\) entsprechen; es können aber auch ebenso gut mehrere oder überhaupt keine ausgezeichnete \(\Gamma_\mu\) existieren, welche einer gefundenen Lösung von (3) entsprechen.

Wir bringen jetzt die Formel (3) sogleich zur Verwendung, indem wir fragen, ob es ausgezeichnete \(\Gamma_\mu\) vom Verzweigungsschema \(\{1, 1, n_\infty\}\) giebt. In diesem Falle nimmt (3) nach leichter Zwischenrechnung die Gestalt an:
\[p=1-\frac{\mu(n_\infty+1)}{2n_\infty}.\]
Bei der Bedeutung von \(p\), \(\mu\) und \(n_\infty\) folgt notwendig \(p=0\) und \(\mu(n_\infty+1)=2n_\infty\), woraus sich
\[n_\infty=\frac{\mu}{2-\mu}\]
berechnet. Da aber \(n_\infty\) eine ganze positive Zahl sein soll, so ist offenbar \(\mu=1\), \(n_\infty=1\), woraus man sofort schliesst, \emph{dass die Gesamtgruppe \(\Gamma\) die einzige hiergehörige Gruppe ist.}

In entsprechender Weise discutiere man die beiden Schemata \(\{2, 1, n_\infty\}\) und \(\{1, 3, n_\infty\}\), wobei man beachte, dass unter den sich einstellenden Lösungen von (3) in ganzen Zahlen nur die brauchbar sein können, \emph{bei denen \(n_\infty\) Teiler von \(\mu\) ist.} Man findet so nur zwei Möglichkeiten:
\[\begin{array}{llll} p=0, & \mu=2, & \text{Schema:} & \{2, 1, 2\}, \\ p=0, & \mu=3, & \ldots & \{1, 3, 3\}, \end{array}\]
denen, wie wir beiläufig anführen, in der That zwei ausgezeichnete Untergruppen \NFolio{I}{342}\(\Gamma_2\) und \(\Gamma_3\) entsprechen\Fn{Die \(\Gamma_2\) ist diejenige Untergruppe, welche wir unter dieser Bezeichnung bereits in \Go{de-1-2-4-s8}{§ 8} des vorigen Kapitels (\Go{de-f-I-288}{p. 288}) kennen lernten.}. \emph{Alle übrigen ausgezeichneten Untergruppen \(\Gamma_\mu\) besitzen das Verzweigungsschema \(\{2, 3, n\}\) und genügen also der diophantischen Gleichung:}
\[12np+\mu(6-n)=12n,\tag{4}\]
in der wir fortan den Index bei \(n_\infty\) unterdrücken.

Discutieren wir (4) sogleich für die niedersten Werte von \(p\), wobei wir vorgreifend immer sogleich anzeigen, für welche der entspringenden Lösungen Untergruppen späterhin wirklich auftreten werden.

Erstlich haben wir für \(p=0\), da \(n\) in diesem Falle ersichtlich \(<6\) sein muss, \emph{folgende vier Möglichkeiten:}
\[\begin{array}{lll} \mu=6, & \text{Schema:} & \{2, 3, 2\}, \\ \mu=12, & \ldots & \{2, 3, 3\}, \\ \mu=24, & \ldots & \{2, 3, 4\}, \\ \mu=60, & \ldots & \{2, 3, 5\}, \end{array}\tag{5}\]
in denen uns wohlbekannte Zahlen entgegentreten, und deren jeder wir im folgenden Kapitel je eine entsprechende Untergruppe \(\Gamma_\mu\) zuordnen werden.

Wir setzen ferner \(p=1\) und finden \(n=6\), \emph{so dass die ausgezeichneten Untergruppen \(\Gamma_\mu\) des Geschlechtes \(p=1\) diejenigen vom Schema \(\{2, 3, 6\}\) sind;} \(\mu\) bleibt zunächst unbestimmt, und dem entspricht der Umstand, \emph{dass es in der Modulgruppe ausgezeichnete Untergruppen mit \(p=1\) in unendlicher Zahl giebt.}

Für alle Geschlechter \(p>1\) schreiben wir (4) in der Form:
\[\mu=n\cdot\frac{12(p-1)}{n-6},\tag{6}\]
wo nun \(12(p-1)\) durch \((n-6)\) teilbar sein muss, da \(n\) Teiler von \(\mu\) ist. \emph{Bei gegebenem \(p\) giebt es hier also nur eine begrenzte Zahl von Lösungen \(\mu\), \(n\).} Für die niedersten Werte von \(p\) und \(n\) stellen wir hier einige Lösungen tabellarisch zusammen:
\[\begin{array}{c|c|r} p & n & \mu \\ \hline\hline 2 & 7 & 84 \\ 2 & 8 & 48 \\ 2 & 9 & 36 \\ 3 & 7 & 168 \\ 3 & 8 & 96 \end{array}\tag{7}\] \NFolio{I}{343}Für die zweite, vierte und fünfte dieser Lösungen werden wir späterhin in der That ausgezeichnete Untergruppen \(\Gamma_{48}\), \(\Gamma_{168}\), \(\Gamma_{96}\) kennen lernen.

\ShortRule
Diese letzten Erörterungen sind hier selbstverständlich nur ganz vorläufige; denn sie ergeben uns nur die Möglichkeit der Existenz gewisser ausgezeichneter Untergruppen, nicht schon diese selbst. Um so mehr haben wir aber nun Veranlassung, nach Mitteln zu suchen, welche uns die thatsächlich existierenden Untergruppen der Modulgruppe kennen lehren.

\clearpage
\UnitStart{1-2-6}{3}{II, 6. Definition sämtlicher Untergruppen der Modulgruppe durch die Flächen Fμ}{4}
\NFolio{I}{344}\ChapNo{Sechstes Kapitel.}\ChapTitle{Definition sämtlicher Untergruppen der Modulgruppe durch die Flächen \(F_\mu\).}
Im vorigen Kapitel dachten wir uns eine beliebige Untergruppe der Modulgruppe \(\Gamma\) als gegeben und haben an ihr in abstracter Weise eine Reihe von Begriffsbestimmungen eingeübt. Nun ist es an uns, die Frage nach den wirklich existierenden Untergruppen von \(\Gamma\) aufzuwerfen und uns also nach Mitteln umzusehen, vermöge deren wir diese Untergruppen zu definieren im Stande sind. Wir werden in diesem Sinne zuvörderst eine allgemeine Massnahme zur Bestimmung sämtlicher Untergruppen der Modulgruppe zu entwickeln haben. Darüber hinaus aber werden wir im gegenwärtigen und den nächst folgenden Kapiteln einen Teil der Untergruppen von \(\Gamma\) wirklich bis ins einzelne kennen lernen, wobei uns dann diese besonderen Untergruppen die allgemeinen Erörterungen des vorigen Kapitels in schönster Weise veranschaulichen werden.

\SecHead{\SecMark{1-2-6-s1}{§ 1. Methode, durch Fundamentalpolygone oder Flächen Fμ Untergruppen zu definieren: Der Verzweigungssatz}}{§ 1.}{Methode, durch Fundamentalpolygone oder Flächen \(F_\mu\) Untergruppen zu definieren: Der Verzweigungssatz.}
Im vorigen Kapitel haben wir einer vorgelegten Untergruppe \(\Gamma_\mu\) von endlichem Index \(\mu\) (denn auch hier schieben wir die Betrachtung des Falles \(\mu=\infty\) noch hinaus) ein Fundamentalpolygon \(F_\mu\) zugeordnet und dieses zur geschlossenen Fläche \(F_\mu\) zusammengebogen. Die Eigenart von \(F_\mu\) in der einen oder anderen Gestalt müssen wir uns hier noch einmal deutlich vergegenwärtigen, und wir knüpfen etwa sogleich an das Netz der \(2\mu\) abwechselnd schraffierten und freien Elementardreiecke an, welches die geschlossene Fläche \(F_\mu\) umspannt. Diese Dreiecke schaarten sich in charakteristischer Weise um ihre Eckpunkte, welche letztere in drei Kategorien zerfielen, je nachdem sie in der \(\omega\)-Halbebene mit \(\omega=i\), \(\varrho\) oder \(i\infty\) äquivalent waren. Da wir diese Eckpunkte der Dreiecke auf \(F_\mu\) hinfort sehr häufig zu nennen haben werden, so wollen wir die mit \(i\) äquivalenten kurz durch \(a_1\), \(a_2\), \(a_3\), \(\cdots\) bezeichnen und zusammenfassend als die Punkte \(a\) von \(F_\mu\) benennen; entsprechend heissen die mit \(\varrho\) äquivalenten Eckpunkte \NFolio{I}{345}kurz die Punkte \(b\) und endlich die mit \(i\infty\) äquivalenten die Punkte \(c\) von \(F_\mu\), wobei wir in beiden Fällen zur Unterscheidung verschiedener Punkte derselben Kategorie wieder untere Indices bei \(b\) oder \(c\) zur Verwendung bringen. Nun sprach sich die Eigenart unseres Dreiecksnetzes vor allem in folgenden Lagenbeziehungen aus: \emph{Ein einzelner Punkt \(a\) unserer Fläche war entweder von zwei oder vier neben einander liegenden Elementardreiecken}\Fn{Es ist ein nicht völlig strenger Ausdruck, wenn wir sagen, dass gegebenen Falls zwei „Dreiecke“ einen Punkt \(a\) umlagern. Indessen werden wir ihn doch beibehalten und also einen solchen Punkt \(a\) als Eckpunkt zweier Dreiecke ansehen, die dort einen Winkel von 180° haben.} \emph{umlagert; ein einzelner Punkt \(b\) war desgleichen von zwei oder sechs, ein einzelner Punkt \(c\) endlich von irgend einer geraden Anzahl neben einander liegender Elementardreiecke umlagert.}

Man beachte jetzt, dass umgekehrt durch Angabe des Fundamentalpolygons \(F_\mu\) unsere vorliegende Untergruppe \(\Gamma_\mu\) hätte definiert werden können; denn die auf einander bezogenen Randcurven dieses Polygons bestimmen ein System von erzeugenden Substitutionen von \(\Gamma_\mu\) und damit diese Untergruppe selbst. Ebenso gut könnten wir aber auch \(\Gamma_\mu\) durch die geschlossene Fläche \(F_\mu\) definiert denken, wenn nur dabei noch festgestellt ist, welches Doppeldreieck der Fläche dem Ausgangsdreieck 1 der \(\omega\)-Halbebene zugeordnet ist. Aufs leichteste werden wir nämlich die Fläche rückwärts in der \(\omega\)-Halbebene ausbreiten, indem wir zuvörderst das eben gemeinte Doppeldreieck aus der Fläche ausschneiden und über dem Doppeldreieck 1 der Halbebene ausbreiten, sowie dann weiter Elementardreieck für Elementardreieck von der Fläche abtragen und in der \(\omega\)-Halbebene an richtiger Stelle anlagern. Wir werden diese Massnahme noch in mannigfaltigster Weise ausführen können; es ist aber nach den Überlegungen in \Go{de-1-2-5-s9}{§ 9} des vorigen Kapitels (\Go{de-f-I-328}{p. 328} u. f.) sofort deutlich, dass hierdurch die zugehörige Untergruppe \(\Gamma_\mu\) keinerlei Änderung erfährt. In der That lassen sich alle Polygone der \(\omega\)-Halbebene, welche wir durch verschiedenartige Abtragung der Elementardreiecke erhalten mögen, aus einem unter ihnen z. B. dem ursprünglichen Polygon \(F_\mu\) durch \emph{erlaubte Abänderung} herstellen.

Hätten wir übrigens nicht wie soeben das Doppeldreieck 1 der Fläche, sondern vielmehr ein anderes, etwa \(V_k\), dem Ausgangsdreieck 1 der Halbebene zugeordnet und dann auf Grund dieser Zuordnung die Fläche in der Halbebene ausgebreitet, so würden wir ersichtlich ein Polygon \(F_\mu'\) erhalten haben, welches aus obigem \(F_\mu\) vermöge der Substitution \(V_k^{-1}\) hergestellt wird. Dieses Polygon \(F_\mu'\) ist aber zufolge \Go{de-1-2-5-s5}{§ 5} des \NFolio{I}{346}vorigen Kapitels (\Go{de-f-I-318}{p. 318}) dasjenige der mit \(\Gamma_\mu\) gleichberechtigten Untergruppe \(\Gamma_\mu'=V_k^{-1}\Gamma_\mu V_k\), und also haben wir den Satz: \emph{Durch die geschlossene Fläche \(F_\mu\) ist die vorgelegte Untergruppe \(\Gamma_\mu\) oder eine mit ihr gleichberechtigte definiert, je nachdem wir das Doppeldreieck \(1\) der Fläche oder ein anderes dem Doppeldreieck \(1\) der Halbebene zuordnen.}

Diese Überlegungen führen uns nun mühelos zu dem Hauptsatze hin, um welchen es uns hier zu thun ist. Es möge jetzt nämlich irgend eine völlig beliebige geschlossene Fläche gegeben sein, umspannt von einem Netze von \(2\mu\) Dreiecken, welche diejenigen charakteristischen Lagerungsverhältnisse darbieten, die wir vorhin als bei den Flächen \(F_\mu\) vorhanden erkannten: \emph{Immer definiert uns dann im Sinne unserer vorhergehenden Überlegung diese unabhängig gegebene geschlossene Fläche vermöge ihrer Dreiecksteilung ein System gleichberechtigter Untergruppen der Modulgruppe vom Index \(\mu\), unter denen wir dadurch eine einzelne charakterisieren, dass wir ein bestimmtes Doppeldreieck der Fläche dem Doppeldreieck \(1\) der Halbebene zuordnen.} Wir benennen den so aufgestellten Hauptsatz fortan als „Verzweigungssatz“, wobei wir die volle Bedeutung dieser Benennung erst später aufweisen werden\Fn{Cf. Math. Ann. Bd. 14, p. 128 (Note).}. Die unabhängig gegebene Fläche heisse sogleich \(F_\mu\); die Eckpunkte ihrer Teilung wird man im Einzelfalle leicht in die drei Kategorien sondern und dann in obiger Weise wieder als Punkte \(a\), \(b\), \(c\) bezeichnen; endlich denken wir uns auch sogleich die Elementardreiecke der Fläche in richtiger Folge abwechselnd schraffiert und frei gelassen, wodurch wir nun unsere Fläche \(F_\mu\) in zweckmässiger Art zum Beweise des Verzweigungssatzes vorgerichtet haben.

\SecHead{\SecMark{1-2-6-s2}{§ 2. Herstellung einer Beziehung zwischen der geteilten Fläche Fμ und der ω-Halbebene}}{§ 2.}{Herstellung einer Beziehung zwischen der geteilten Fläche \(F_\mu\) und der \(\omega\)-Halbebene.}
Bevor wir zum eigentlichen Nachweise des Verzweigungssatzes übergehen, soll durch ein schon öfter angewandtes Verfahren eine bestimmte Beziehung zwischen der gegebenen Fläche \(F_\mu\) und der \(\omega\)-Halbebene hergestellt werden. Wir ordnen zuvörderst irgend ein schraffiertes Dreieck der auf \(F_\mu\) gelegenen Teilung dem schraffierten Ausgangsdreieck der \(\omega\)-Halbebene zu, wobei die Ecken \(a\), \(b\), \(c\) des ersteren Dreiecks den Punkten \(\omega=i\), \(\varrho\), \(i\infty\) bez. zuzuweisen sind, und auch die sonstigen Punkte der beiderseitigen Dreiecke einander nach irgend einem stetigen Gesetze wechselweise eindeutig entsprechen mögen. Darüber hinaus sollen ferner in analoger Weise benachbarten Dreiecken auf \(F_\mu\) stets im gleichen Sinne benachbarte Dreiecke der \NFolio{I}{347}Modulteilung entsprechen und umgekehrt; finden sich dabei zwei verschiedene Moduldreiecke als dem nämlichen Dreiecke der Fläche \(F_\mu\) entsprechend, so ordnen wir die inneren Punkte wieder derart einander zu, dass äquivalente Punkte der beiden Moduldreiecke demselben Punkte der Fläche entsprechen. Da sowohl die Fläche, wie die Halbebene „zusammenhängende“ Dreiecksnetze tragen, so werden wir solcherart jedem Dreieck von \(F_\mu\) wenigstens ein Moduldreieck, jedem Moduldreiecke aber umgekehrt wenigstens ein Dreieck der Fläche zugewiesen finden.

Seien jetzt \(\omega\) und \(p\) irgend zwei einander entsprechende Punkte der Halbebene und Fläche, so wollen wir genauer nachsehen, in welcher Art die Umgebungen unserer beiden Punkte auf einander bezogen sind. Wir werden das in der Weise thun, dass wir den einen Punkt auf kleiner kreisförmiger Bahn umschreiten und zusehen, wie der entsprechende Umgang um den anderen Punkt ausfällt. Sind unsere beiden Punkte \(\omega\), \(p\) nicht gerade Ecken der bezüglichen Teilungen, so ist die Sache sehr einfach, \emph{es zieht dann einmalige Umkreisung von \(\omega\) einmalige von \(p\) nach sich und umgekehrt.} Das Gleiche gilt auch, wenn \(p\) ein Punkt \(a\) oder \(b\) ist, wofern nur die Zahl der \(p\) umgebenden Dreiecke dieselbe ist, also 4 oder 6, wie die Zahl der den zugeordneten Punkt \(\omega\) umgebenden. Dagegen ändert sich die Sachlage in diesem Falle, wenn \(p\), was ja auch vorkommen kann, von nur zwei Dreiecken umgeben ist: \emph{Alsdann hat einmalige Umkreisung von \(\omega\), je nachdem wir in \(p\) einen Punkt \(a\) oder \(b\) haben, zwei- bez. dreimalige Umkreisung von \(p\) zur Folge.} Eine besondere Rolle spielen endlich die Punkte \(c\) in diesem Betracht. Ist \(p\) ein solcher, so ist der zugeordnete Punkt \(\omega\) (um nicht gerade von dem besonderen Werte \(\omega=i\infty\) zu sprechen) ein rationaler reeller Punkt \(\omega=\frac{\alpha}{\gamma}\). Die \(2n\) um \(p\) im Cyclus zusammenhängenden Elementardreiecke sind alsdann den Dreiecken des Bereiches \(B\left(\frac{\alpha}{\gamma}\right)\) zugewiesen\Fn{Hier ist die Bezeichnungsweise aus II, 2 \Go{de-1-2-2-s11}{§ 11}, \Go{de-f-I-235}{p. 235} wieder aufgenommen.}, welcher nun die Rolle der Umgebung von \(\omega=\frac{\alpha}{\gamma}\) spielt. Indem wir auf den Wegen zu den Punkten \(c\) bez. \(\frac{\alpha}{\gamma}\) eines der \(2n\) Dreiecke um \(c\) einem bestimmten Dreieck von \(B\left(\frac{\alpha}{\gamma}\right)\) zugewiesen fanden, \emph{erscheint jetzt die Umgebung von \(c\) auf \(B\left(\frac{\alpha}{\gamma}\right)\) ein-\(\infty\)-deutig bezogen.} Jedem Dreieck von \(B\left(\frac{\alpha}{\gamma}\right)\) finden wir nämlich offenbar \emph{ein} Dreieck aus der Umgebung von \(c\) zugeordnet; einem der letzteren aber unendlich viele von \(B\left(\frac{\alpha}{\gamma}\right)\), \NFolio{I}{348}welche immer in Intervallen von \(2n\) Elementardreiecken im Dreiecksfächer \(B\left(\frac{\alpha}{\gamma}\right)\) auf einander folgen.

Möge nun wieder ein beliebiger Punkt \(\omega\) im „Innern“ der Halbebene angenommen sein, während \(p\) ein ihm entsprechender Punkt von \(F_\mu\) ist. Von \(\omega\) aus wollen wir einen kleinen sich nicht selbst überkreuzenden geschlossenen Weg bis \(\omega\) zurückzeichnen, der vielleicht in einem einzigen Moduldreieck verläuft, vielleicht auch in benachbarte Dreiecke übertritt und möglicher Weise auch einen mit \(\varrho\) oder \(i\) äquivalenten Punkt umgeht. Dabei denken wir uns diesen Weg in der Richtung durchlaufen, dass er den kleinen von ihm eingeschlossenen Bereich im \emph{positiven} Sinne umgeht. Wir betrachten den entsprechenden Weg, den der zugehörige Punkt auf \(F_\mu\) beschreibt. Offenbar wird derselbe zufolge der Überlegungen, die wir gerade durchführten, ebenfalls geschlossen sein und also zu \(p\) zurückführen, mag er dabei vorkommenden Falls einen einzelnen Punkt \(a\) oder \(b\) der Fläche \(F_\mu\) mehrfach umkreisen oder nicht. Auf unseren beiden geschlossenen Bahnen mögen nun \(\omega'\) und \(p'\) irgend zwei einander entsprechende Punkte sein. Da machen wir jetzt \(\omega'\) zum Ausgangspunkt einer ähnlichen geschlossenen Bahn, wobei wir anfangs eine kleine Strecke des schon gezogenen Weges entgegen der damaligen Fortschreitungsrichtung durchlaufen, im übrigen aber bis zum Endpunkt \(\omega'\) hin jene erstere Bahn nicht weiter treffen wollen. Die neue Bahn schliesst in der \(\omega\)-Halbebene einen kleinen Bereich ein, welcher sich längs der nun doppelt durchlaufenen Strecke an den schon eingegrenzten ersten Bereich anlegt. Entsprechend werden wir auf \(F_\mu\) von \(p'\) aus anfangs eine Strecke lang die schon gezogene Linie im entgegengesetzten Sinne durchlaufen, hernach aber abbiegen, um auf geschlossenem Wege nach \(p'\) zurück zu gelangen. Indem wir nunmehr in der Halbebene von jenem Punkte \(\omega\) aus unter Beibehaltung der bisherigen Bewegungsrichtung in ununterbrochenem Zuge die beiden geschlossenen Wege durchlaufen, können wir die doppelt beschriebene Strecke offenbar sparen und gewinnen einen grösseren von \(\omega\) entspringenden geschlossenen Weg. Wir haben dann offenbar demselben entsprechend auf \(F_\mu\) einen von \(p\) entspringenden und gleichfalls \emph{geschlossenen} Weg. Da aber die \(\omega\)-Halbebene einen „einfach“ zusammenhängenden Bereich darstellt, so kann man durch Fortsetzung des eingeschlagenen Verfahrens überhaupt zu \emph{jedem} von \(\omega\) entspringenden geschlossenen Wege der Halbebene gelangen. Wir gewinnen also den wichtigen Satz: \emph{Bei der vorliegenden Beziehung zwischen Fläche \(F_\mu\) und \(\omega\)-Halbebene ist jeder, einem geschlossenen Wege der Halbebene entsprechende Weg der} \NFolio{I}{349}\emph{Fläche \(F_\mu\) gleichfalls geschlossen.} Setzen wir dabei noch ausdrücklich hinzu, dass der geschlossene Weg der Halbebene auch beliebig sich selbst überkreuzen darf. Immer lässt er sich nämlich in einem solchen Falle aus mehreren sich nicht überkreuzenden geschlossenen Wegen zusammensetzen, und wenn für diese einzeln der ausgesprochene Satz gilt, so gilt er offenbar auch für den ganzen Weg, den sie zusammensetzen.

Wir ziehen nun sogleich eine wichtige Folgerung aus diesem Resultate. Mögen wir auf Grund der zu Beginn des Paragraphen geschehenen Festsetzung einem beliebig herausgegriffenen Moduldreieck ein bestimmtes Dreieck auf \(F_\mu\) zugeordnet finden. Wie wir dann auch weiter vermöge des verabredeten Continuitätsgesetzes den sich anschliessenden Moduldreiecken Dreiecke von \(F_\mu\) zuweisen, kommen wir auf irgend einem geschlossenen Wege in der \(\omega\)-Halbebene noch einmal zum eben gemeinten Moduldreieck zurück, so finden wir ihm wieder jenes nämliche Dreieck auf \(F_\mu\) zugeordnet; denn wir haben dann auf \(F_\mu\) notwendig auch einen geschlossenen Weg beschrieben. Wir haben so den Satz bewiesen, der die Grundlage aller folgenden Entwicklungen ist: \emph{Bei der vorliegenden Beziehung zwischen der Fläche \(F_\mu\) und der \(\omega\)-Halbebene ist einem Dreieck der letzteren jederzeit nur ein \Sp{einziges} Dreieck der Fläche \(F_\mu\) zugeordnet.}

Dass umgekehrt einem Dreieck von \(F_\mu\) unendlich viele Moduldreiecke entsprechen, und dass also einem geschlossenen Wege auf der Fläche keineswegs stets geschlossene Wege der Halbebene entsprechen, brauchen wir nicht erst zu beweisen.

\SecHead{\SecMark{1-2-6-s3}{§ 3. Ausbreitung der Fläche Fμ in die ω-Halbebene. Beweis des Verzweigungssatzes. Nächste Anwendungen}}{§ 3.}{Ausbreitung der Fläche \(F_\mu\) in die \(\omega\)-Halbebene. Beweis des Verzweigungssatzes. Nächste Anwendungen.}
Mit Hilfe der so gewonnenen Einsicht ist es nun sehr leicht, den in \Go{de-1-2-6-s1}{§ 1} aufgestellten Verzweigungssatz zu verificieren. Zu dem Ende wollen wir jetzt die Fläche \(F_\mu\) auf folgende Weise in der \(\omega\)-Halbebene ausbreiten. Das schraffierte Elementardreieck von \(F_\mu\), welches wir dem schraffierten Ausgangsdreieck der Modulteilung zuordneten, schneiden wir aus der Fläche heraus und breiten es über dieses letztere Dreieck aus. Dann tragen wir ein weiteres an der entstandenen Öffnung der Fläche gelegenes Dreieck ab und lagern es dem schon übertragenen Dreieck in der \(\omega\)-Halbebene an. Wir fahren so fort, bis alle \(2\mu\) Dreiecke der Fläche übertragen sind. Keine zwei verschiedene Dreiecke von \(F_\mu\) können dabei auf das nämliche Moduldreieck ausgebreitet sein, denn sonst wäre letzteres bei der im vorigen Paragraphen untersuchten Beziehung von Fläche auf Halbebene zwei Dreiecken von \(F_\mu\) \NFolio{I}{350}zugeordnet. \emph{Wir gewinnen sonach in der Halbebene einen zusammenhängenden Complex von \(2\mu\) neben einander liegenden Elementardreiecken,} der übrigens noch in sehr verschiedener Gestalt auftreten kann, je nach der Reihenfolge, in der wir die Dreiecke von \(F_\mu\) abtrugen. Benennen wir unseren Dreieckscomplex als \emph{Polygon \(F_\mu\).}

Das Polygon \(F_\mu\) wird eine Anzahl freier Randcurven haben, die zu Paaren auf einander bezogen sind; in der That werden wir immer solche zwei Randcurven desselben einander zuordnen, deren Bilder auf \(F_\mu\) coincidieren. Denken wir uns die betreffenden, die Randcurven des Polygons liefernden Linienzüge der Teilung von \(F_\mu\) stärker markiert oder geradezu \(F_\mu\) längs dieser Linienzüge zerschnitten. Irgend einem Moduldreieck, welches hart am Rande, aber ausserhalb des Polygons \(F_\mu\) liegt, entspricht jetzt im Sinne des vorigen Paragraphen ersichtlich ein Dreieck der Fläche, das an einem gewissen der eben ausgeführten Schnitte der Fläche gelegen ist, und dieses wieder ging bei der nun geschehenen Ausbreitung der Fläche in der Halbebene auf ein gewisses hart am Rande, aber innerhalb des Polygons gelegenes Dreieck über. Die Modulsubstitution erster Art, welche das erste dieser Dreiecke in das dritte überführt, ist offenbar gerade diejenige, welche die eine hier in Betracht kommende Randcurve des Polygons \(F_\mu\) in die andere transformiert. Wir stellen uns jetzt auf solche Weise das ganze System der Modulsubstitutionen erster Art auf, welche die Correspondenz zwischen den Randcurven des Polygons \(F_\mu\) zum Ausdruck bringen. Seien diese Modulsubstitutionen erster Art durch
\[v_1, v_2, \cdots, v_{m-1}, v_m\tag{1}\]
bezeichnet.

Gehe jetzt ein beliebiger Punkt \(\omega\) durch Anwendung einer dieser Operationen \(v_k\) in \(\omega'=v_k(\omega)\) über, so denken wir uns \(\omega\) mit \(\omega'\) durch eine in der \(\omega\)-Halbebene verlaufende Bahn verbunden. \emph{Diese Bahn wird sich dann stets auf eine geschlossene Linie der Fläche übertragen.} Denn wie wir gerade bei der Einführung von \(v_k\) sahen, sind gewisse zwei Moduldreiecke \(V\) und \(V'=v_kV\) auf dasselbe Doppeldreieck der Fläche \(F_\mu\) bezogen. Bei der Art unserer Zuordnung der Fläche \(F_\mu\) und der \(\omega\)-Halbebene entspricht dann sofort auch den beiden Doppeldreiecken \(V'S\) und \(VS\) das nämliche Doppeldreieck der Fläche \(F_\mu\), wie denn auch \(V'T\) und \(VT\) einem und demselben Doppeldreieck der Fläche zugeordnet sind. In sehr bekannter Weise schliessen wir hieraus, dass überhaupt je zwei Punkten \(\omega\) und \(\omega'=v_k(\omega)\) der Halbebene ein und derselbe Punkt der Fläche \(F_\mu\) zugewiesen ist.

Wollen wir nunmehr noch durch erlaubte Abänderung, die wir offenbar mit unserem Polygon \(F_\mu\) gerade so gut vornehmen können, \NFolio{I}{351}wie früher mit den Fundamentalpolygonen der Untergruppen, das Polygon \(F_\mu\) derart umgestalten, dass sich die \(2\mu\) Elementardreiecke zu \(\mu\) Doppeldreiecken der Modulteilung zusammenordnen\Fn{Wir denken also hier mit \(F_\mu\) diejenige Umgestaltung vorgenommen, der \Go{de-f-I-281}{p. 281} das dort untersuchte Polygon \(F_6\) unterworfen wurde.}. Diese letzteren mögen die Doppeldreiecke 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) der Modulteilung sein, Benennungen, die wir sofort auch auf die Doppeldreiecke der Fläche \(F_\mu\) übertragen denken.

Jetzt erzeugen wir durch Combination und Wiederholung der Substitutionen (1) eine Gruppe \(\Gamma'\), welche als Untergruppe in der Modulgruppe \(\Gamma\) enthalten ist (vielleicht auch, was wir einstweilen noch als Möglichkeit zulassen müssen, mit dieser Gruppe \(\Gamma\) selbst zusammenfällt). Seien die neu hinzukommenden Substitutionen von \(\Gamma'\) (indem wir auch die Identität in dieselben mit aufnehmen) durch 1, \(v_{m+1}\), \(v_{m+2}\), \(\cdots\) bezeichnet. Da \emph{jede} Randcurve des Polygons \(F_\mu\) auf eine andere bezogen wurde (vermöge einer Substitution (1)), so ergiebt die unveränderte Wiederholung der \Go{de-f-I-312}{p. 312} vorgenommenen Überlegung, dass zu \emph{jedem} Punkte \(\omega'\) der Halbebene wenigstens \emph{ein} bezüglich \(\Gamma'\) äquivalenter Punkt \(\omega\) im Polygon \(F_\mu\) nachgewiesen werden kann. Liege jetzt \(\omega'\) im Doppeldreieck \(V\) der Halbebene, während der relativ äquivalente Punkt \(\omega\) dem innerhalb \(F_\mu\) gelegenen Doppeldreieck \(V_k\) angehöre. Es giebt alsdann für \(V\) eine Darstellung:
\[V=v_iV_k,\tag{2}\]
da doch gerade \(\omega'\) und \(\omega\) bezüglich \(\Gamma'\) äquivalent sein sollten. Aber eine Bahn von \(\omega\) nach \(\omega'\) zieht sich auf der Fläche \(F_\mu\), weil einer Operation \(v\) entsprechend, auf einen geschlossenen Weg zusammen. \(V_k\) ist also dasjenige wohlbestimmte Doppeldreieck von \(F_\mu\), welches wir im vorigen Paragraphen eindeutig dem Moduldreieck \(V\) zugeordnet fanden. In (2) erscheint so mit gegebenem \(V\) auch \(V_k\) und demnach auch Substitution \(v_i=VV_k^{-1}\) eindeutig bestimmt. Man hat so den wichtigen Satz: \emph{Jede Modulsubstitution erster Art gestattet auf eine einzige Weise eine Darstellung} (2).

Denken wir uns jetzt aus unseren hier in Rede stehenden Modulsubstitutionen \(v_i\), \(V_k\) ein Schema construiert, welches der äusseren Form nach mit dem Schema (1), \Go{de-f-I-309}{p. 309}, übereinstimmt, so ist in demselben dem Gesagten zufolge \emph{jede} Modulsubstitution erster Art aufgeführt und jede nur \emph{einmal,} wobei die Substitutionen der Gruppe \(\Gamma'\) in der ersten Horizontalreihe angeordnet sind. Diese drei Eigenschaften des aufgebauten Schema genügen, um in ihm das zur Untergruppe \(\Gamma'\) im Sinne von \Go{de-1-2-5-s1}{§ 1} des vorigen Kapitels (\Go{de-f-I-308}{p. 308}) gehörige Schema zu erkennen. So \NFolio{I}{352}haben wir das Resultat: \emph{\(\Gamma'\) ist keineswegs mit der Gesamtgruppe \(\Gamma\) identisch, sondern eine Untergruppe \(\Gamma_\mu\) derselben vom Index \(\mu\). Wir erkennen in \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) ein Repräsentantensystem derselben, im Polygon \(F_\mu\) einen Fundamentalbereich, in den Substitutionen \(v_1\), \(v_2\), \(\cdots\), welche die Kanten des Fundamentalbereichs paarweise zusammenordnen, ein System erzeugender Substitutionen und endlich in der Fläche \(F_\mu\) die \(\Gamma_\mu\) im Sinne von § \(9\) des vorigen Kapitels zugehörige geschlossene Fläche.} Damit aber haben wir den vollen Beweis des Verzweigungssatzes geführt. Dass wir nun die sämtlichen Entwicklungen des vorigen Kapitels umkehren können, dass wir insbesondere durch eine regulär geteilte Fläche \(F_\mu\) eine ausgezeichnete Untergruppe \(\Gamma_\mu\) definieren u. s. w., sind Folgerungen, die sich jetzt nach \Go{de-1-2-6-s1}{§ 1}, \Go{de-f-I-344}{p. 344} u. f., von selbst verstehen. Vor allem aber ist wesentlich, dass wir auch noch der einfachen und lückenlosen Bedeckung der \(\omega\)-Halbebene mit unendlich vielen Bereichen \(F_\mu\), \(F_\mu^{(1)}\), \(F_\mu^{(2)}\), \(\cdots\) gedenken, die wir nach \Go{de-1-2-5-s3}{§ 3} des vorigen Kapitels (\Go{de-f-I-314}{p. 314}) den Operationen 1, \(v_1\), \(v_2\), \(\cdots\) unserer gewonnenen Untergruppe \(\Gamma_\mu\) zuordnen. Da haben wir denn für die im vorigen Paragraphen gegebene 1-\(\infty\)-deutige Beziehung der „Fläche“ \(F_\mu\) auf die \(\omega\)-Halbebene die bequemste Anschauung gewonnen, indem in der That die Bereiche \(F_\mu\), \(F_\mu^{(1)}\), \(\cdots\) alle die unendlich vielen Bilder der Fläche in der \(\omega\)-Halbebene darstellen.

Im Verzweigungssatz besitzen wir hiernach ein völlig allgemeines Mittel, die Untergruppen der Modulgruppe zu definieren; wir können solchergestalt geradezu zu deren Gesamtheit gelangen. Alle Untergruppen z. B. eines gegebenen endlichen Index \(\mu\) aufzustellen, bietet sich nun als eine durchführbare Aufgabe dar. Wir würden übrigens bei ihrer Erledigung statt mit den geschlossenen Flächen sogleich zweckmässiger mit den Polygonen \(F_\mu\) arbeiten. Alle möglichen Complexe zu \(\mu\) Doppeldreiecken würden wir uns zunächst bilden, die man etwa vom Ausgangsdreieck 1 aus aufbauen kann. Für den einzelnen Complex würden wir dann eine Zuordnung der Randcurven festzustellen haben, die der einzigen Bedingung genügt, dass beim Fortgang zur bezüglichen geschlossenen Fläche \(F_\mu\) die Anordnung der Dreiecke auf der letzteren den Vorbedingungen des Verzweigungssatzes genügt. Diese Zuordnung der Randcurven mag für den einzelnen Dreieckscomplex noch in mannigfaltigster Weise herstellbar sein. Jedes solchergestalt fertig hergestellte Polygon \(F_\mu\) definiert dann eine Untergruppe \(\Gamma_\mu\), wobei aber alle durch erlaubte Abänderung aus einander entspringenden Polygone die nämliche \(\Gamma_\mu\) definieren. Man wird auf Grund des eben durchlaufenen Gedankenganges leicht erkennen, \emph{dass es nur eine endliche Anzahl von Untergruppen \(\Gamma_\mu\) des endlichen Index \(\mu\)} \NFolio{I}{353}\emph{giebt;} aber es gehört nur ein geringes Mass praktischer Handhabung der Modulteilung dazu, um einzusehen, dass bei nicht ganz niederen Zahlwerten von \(\mu\) die Anzahl der bezüglichen \(\Gamma_\mu\) alsbald eine ausserordentlich beträchtliche wird.

\SecHead{\SecMark{1-2-6-s4}{§ 4. Die Kugelnetze der regulären Körper und die ausgezeichneten Untergruppen der Modulgruppe Γ vom Geschlechte p=0}}{§ 4.}{Die Kugelnetze der regulären Körper und die ausgezeichneten Untergruppen der Modulgruppe \(\Gamma\) vom Geschlechte \(p=0\).}
Von der directen nun gewonnenen Methode zur Aufstellung von Untergruppen von \(\Gamma\) wollen wir jetzt diejenige Verwendung machen, die im Anschlusse an unsere früheren Betrachtungen besonders nahe liegt. Wir betrachten die in der Theorie der regulären Körper auftretenden \emph{regulär-symmetrischen Dreiecksteilungen der Kugeloberfläche.} Unter denselben erfüllen offenbar diejenigen des Dieders mit \(n=3\) (\Go{de-fig-1-013}{Fig. 13}, \Go{de-f-I-72}{p. 72}), des Tetraeders (\Go{de-fig-1-029}{Fig. 29}, \Go{de-f-I-104}{p. 104}), des Oktaeders (\Go{de-fig-1-015}{Fig. 15}, \Go{de-f-I-76}{p. 76}) und des Ikosaeders (\Go{de-fig-1-031}{Fig. 31}, \Go{de-f-I-106}{p. 106}) die Vorbedingungen des Verzweigungssatzes. \emph{Jene Teilungen der Kugel definieren uns also vier in der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnete Untergruppen \(\Gamma_6\), \(\Gamma_{12}\), \(\Gamma_{24}\) und \(\Gamma_{60}\) der Modulgruppe \(\Gamma\). Das Geschlecht dieser vier Untergruppen ist \(p=0\), und ihre bezüglichen Verzweigungsschemata findet man bereits in der Tabelle} (5) \Go{de-f-I-342}{p. 342} \emph{vor. Die unseren Gruppen entsprechenden endlichen Gruppen \(G_6\), \(G_{12}\), \(G_{24}\), \(G_{60}\) sind holoedrisch isomorph mit den Gruppen der Drehungen der bezüglichen regulären Körper in sich}\Fn{Die hier auftretende \(\Gamma_6\) ist mit der im vorletzten Kapitel untersuchten Untergruppe \(\Gamma_6\) identisch.}. Es entspringt also die Möglichkeit, diese vier Gruppen einzeln auf die Modulgruppe in bekannter Weise isomorph zu beziehen, wie denn auch das gleiche Verhältnis zwischen den zu jenen vier regulären Körpern gehörigen durch Spiegelungen erweiterten Gruppen einerseits und der erweiterten Modulgruppe \(\overline{\Gamma}\) andrerseits besteht. Setzen wir noch hinzu, \emph{dass ausser jenen vier Untergruppen \(\Gamma_\mu\) nicht noch andere vom Geschlecht \(p=0\) in der Modulgruppe \(\Gamma\) ausgezeichnet enthalten sind} (so dass also jeder Nummer des \Go{de-f-I-342}{p. 342} mitgeteilten Schemas immer nur \emph{eine} Untergruppe entspricht). Wir werden diesen auf \Go{de-1-2-5-s12}{§ 12} des vorigen Kapitels beruhenden Satz im folgenden Abschnitt noch weiter besprechen\Fn{Man sehe die Erörterungen über Galois'sche Hauptmoduln im nächsten Abschnitt und ziehe daneben die Entwicklungen „Ikos.“ p. 117 u. f. heran. Vergl. übrigens auch die bezüglichen Entwicklungen in Bd. 14 der Math. Ann. p. 149 u. f.}.

Vor allem wird man nun auch die Fundamentalpolygone für unsere jetzt gefundenen Gruppen, in möglichst zweckmässiger Gestalt fixiert, vor sich sehen wollen. Da die \(\Gamma_6\), wie wir bereits andeuteten, durch \NFolio{I}{354}das vorletzte Kapitel erledigt ist, so gehen wir sogleich zur \(\Gamma_{12}\) und haben in \Go{de-fig-1-080}{Fig. 80} die bereits oben in \Go{de-fig-1-028}{Fig. 28}, \Go{de-f-I-104}{p. 104}, mitgeteilte tetraedrische Teilung der Ebene in etwas geänderter Lage reproduciert. Diejenigen Dreiecksseiten, welche beim Fortgang zum Polygon \(F_{12}\) Randcurven desselben geben sollen, haben wir stärker ausgezogen. Ordnet man alsdann etwa das links oberhalb in \Go{de-fig-1-080}{Fig. 80} sich nach dem unendlich fernen Punkte der zu Grunde liegenden complexen Ebene hinziehende schraffierte Tetraederdreieck dem Ausgangsdreieck der Modulteilung zu, so biegt sich die tetraedrisch geteilte Kugel (oder Ebene) \(F_{12}\) auf das in \Go{de-fig-1-081}{Fig. 81} gegebene Fundamentalpolygon \(F_{12}\) der \(\Gamma_{12}\) zurück. Von der Zusammengehörigkeit der Randcurven dieses Polygons ist sogleich in der Figur Vermerk genommen. Auf Grund dieser Angaben berechnen sich \emph{als erzeugende Substitutionen der ausgezeichneten Untergruppe \(\Gamma_{12}\):}
\[v_1=\begin{pmatrix} 1, & 3 \\ 0, & 1 \end{pmatrix},\quad v_2=\begin{pmatrix} 1, & 0 \\ -3, & 1 \end{pmatrix},\quad v_3=\begin{pmatrix} -2, & 3 \\ -3, & 4 \end{pmatrix},\quad v_4=\begin{pmatrix} 4, & 3 \\ -3, & -2 \end{pmatrix},\tag{1}\]
von denen wir dann auch an Ort und Stelle in der \Go{de-fig-1-081}{Figur 81} Vermerk genommen haben.

\Figure{1-080}{Fig.~80.}
Etwas kürzer werden wir die beiden zurückbleibenden Gruppen \(\Gamma_{24}\) und \(\Gamma_{60}\) behandeln, da wir hier offenbar die Oktaeder- bez. Ikosaederteilung einer ganz analogen Deformation zu unterwerfen haben, wie soeben die Tetraederteilung. Für die \(\Gamma_{24}\) findet sich so als möglichst übersichtlich gestaltetes Fundamentalpolygon \(F_{24}\) das in \Go{de-fig-1-082}{Fig. 82} dargestellte. Aus der bereits in der Figur angedeuteten Zusammengehörigkeit der Randcurven von \(F_{24}\) finden sich dabei folgende Substitutionen als \emph{Erzeugende der Untergruppe \(\Gamma_{24}\):}
\NFolio{I}{355}\[v_1=\begin{pmatrix} 1, & 4 \\ 0, & 1 \end{pmatrix},\quad v_2=\begin{pmatrix} 1, & 0 \\ -4, & 1 \end{pmatrix},\quad v_3=\begin{pmatrix} -3, & 4 \\ -4, & 5 \end{pmatrix},\quad v_4=\begin{pmatrix} -7, & 16 \\ -4, & 9 \end{pmatrix},\quad v_5=\begin{pmatrix} -11, & 36 \\ -4, & 13 \end{pmatrix}.\tag{2}\]

\Figure{1-081}{Fig.~81.}
Die beiden hiermit gefundenen Polygone \(F_{12}\) und \(F_{24}\) können wir aus sechs bez. acht abwechselnd symmetrischen und congruenten Streifen aufbauen, deren einzelner zwischen zwei auf einander folgenden Geraden der Modulteilung eingelagert erscheint. Entsprechend findet man, dass sich das aus dem Ikosaeder entspringende Polygon \(F_{60}\) der Untergruppe \(\Gamma_{60}\) aus zehn an einander gereihten, abwechselnd symmetrischen und congruenten Streifen aufbaut. Es wird demnach genügen, wenn wir dieses Polygon \(F_{60}\) der Raumersparnis wegen nur \NFolio{I}{356}teilweise aufzeichnen, was in \Go{de-fig-1-083}{Fig. 83} geschehen ist. Durch Heranziehung der oben in \Go{de-fig-1-030}{Fig. 30}, \Go{de-f-I-105}{p. 105}, mitgeteilten Ikosaederteilung bestimmt man mühelos, in welcher Folge die Randcurven von \(F_{60}\) auf einander bezogen sind, und findet daraus endlich als \emph{System der Erzeugenden für die Untergruppe \(\Gamma_{60}\):}
\[\begin{gathered} v_1=\begin{pmatrix} 1, & 5 \\ 0, & 1 \end{pmatrix},\quad v_2=\begin{pmatrix} 1, & 0 \\ -5, & 1 \end{pmatrix},\quad v_3=\begin{pmatrix} -4, & 5 \\ -5, & 6 \end{pmatrix},\quad v_4=\begin{pmatrix} 6, & 5 \\ -5, & -4 \end{pmatrix}, \\ v_5=\begin{pmatrix} -9, & 20 \\ -5, & 11 \end{pmatrix},\quad v_6=\begin{pmatrix} 11, & 20 \\ -5, & -9 \end{pmatrix},\quad v_7=\begin{pmatrix} -9, & 5 \\ -20, & 11 \end{pmatrix},\quad v_8=\begin{pmatrix} 11, & 5 \\ -20, & -9 \end{pmatrix}, \\ v_9=\begin{pmatrix} -29, & 45 \\ -20, & 31 \end{pmatrix},\quad v_{10}=\begin{pmatrix} 31, & 45 \\ -20, & -29 \end{pmatrix},\quad v_{11}=\begin{pmatrix} 49, & 120 \\ 20, & 49 \end{pmatrix}. \end{gathered}\tag{3}\]

\Figure{1-082}{Fig.~82.}
\Figure{1-083}{Fig.~83.}
\SecHead{\SecMark{1-2-6-s5}{§ 5. Über die den Functionen s(12, 13, 1n; J) entsprechenden Untergruppen Γₙ}}{§ 5.}{Über die den Functionen \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right)\) entsprechenden Untergruppen \(\Gamma_{\{n\}}\).}
Die Irrationalitäten der eben betrachteten regulären Körper bildeten im dritten Kapitel des ersten Abschnitts die vier ersten Glieder in der Reihe der \(s\)-Functionen \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right)\), \((n=2,\penalty300  3,\penalty300  4,\penalty300  \cdots)\). Sie erschöpfen zugleich diejenigen unter diesen \(s\)-Functionen, welche im Sinne unserer früheren Erörterungen der ersten Art angehörten (cf. \Go{de-f-I-102}{p. 102}). Anschliessend folgte in der Reihe als fünftes Glied für \(n=6\) eine \(s\)-Function zweiter Art, während der ganze Rest für \(n>6\) der dritten Art angehörte. Greifen wir jetzt irgend eine \(s\)-Function mit \(n\geqq 6\) aus der Reihe heraus und bezeichnen ihre Dreiecksteilung kurz als „Teilung \((2, 3, n)\)“. Möge ausserdem um der einfachen Ausdrucksweise willen das schraffierte Ausgangsdreieck der Teilung \((2, 3, n)\) so fixiert werden, dass die beiden Schenkel desselben, welche den Winkel \(\frac{\pi}{n}\) einschliessen, geradlinig werden, während der Scheitelpunkt dieses Winkels im Nullpunkt der complexen \(s\)-Ebene liegt. Für \(n>6\) sei dann immer die dritte Seite des Ausgangsdreiecks so gewählt, dass der in diesen Fällen auftretende Orthogonalkreis der Teilung \((2, 3, n)\) mit dem Einheitskreise der complexen \(s\)-Ebene zusammenfällt. Endlich sei unser Ausgangsdreieck noch so gerichtet, dass der gemeinsame Schenkel seiner Winkel \(\frac{\pi}{n}\) und \(\frac{\pi}{2}\) auf die negativ imaginäre \(s\)-Axe zu liegen kommt. Es sind dies lauter Bestimmungen, welche wir bereits oben, \Go{de-fig-1-033}{Fig. 33} (\Go{de-f-I-109}{p. 109}), im Falle \(n=7\) eingehalten haben.

Nun ist es sehr interessant, \emph{dass die Anordnung der Dreiecke in der Teilung \((2, 3, n)\) genau den Vorbedingungen des Verzweigungssatzes genügt, und dass wir in der That diesen Satz auf unsere Teilung \((2, 3, n)\) gerade} \NFolio{I}{357}\emph{so gut anwenden können, wie auf jede Fläche \(F_\mu\) mit einer endlichen Zahl von Dreiecken.} Um dies des näheren zu belegen, soll das Ausgangsdreieck der Teilung \((2, 3, n)\) dem Ausgangsdreieck der Modulteilung entsprechend gesetzt werden. Wir können dann ferner, zumal da wir hier sogar \emph{beiderseits} mit einfach zusammenhängenden Dreiecksteilungen zu thun haben, vermöge der Vorschrift des \Go{de-1-2-6-s2}{§ 2} sicher jedem Dreieck der einen Teilung wenigstens eines der anderen zugewiesen finden und denken dabei immer im Sinne der früheren Erörterungen auch die inneren Punkte solcher zwei Dreiecke einander zugeordnet. Die Punkte \(a\) und \(b\) der Teilung \((2, 3, n)\) sind von vier bez. sechs Elementardreiecken umlagert, genau wie es in der \(\omega\)-Halbebene der Fall ist. Finden wir also einmal auf Grund unserer getroffenen Vorschriften in \(\omega\) und \(s\) zwei besondere einander entsprechende Punkte der beiden Teilungen, wobei wir nur die Punkte \(c\) für \(s\) und also die rationalen reellen Punkte für \(\omega\) vorab ausschliessen, so zeigt sich nun sofort, \emph{dass die Umgebungen dieser beiden Punkte wechselweise eindeutig auf einander bezogen sind.} Dabei wollen wir unter der Umgebung eines Punktes \(s\) fortan insbesondere das Innere eines Kreises um \(s\) verstehen, der bis an den nächsten Punkt \(c\) der Teilung gerade heranreicht, und denken dann die Umgebung des entsprechenden Punktes \(\omega\) in solcher Weise fixiert, dass sie derjenigen von \(s\) eindeutig zugewiesen ist.

Anders ist die Sachlage, wenn der erste der beiden in Rede stehenden Punkte \(s\), \(\omega\) ein Eckpunkt \(c\) der Teilung ist, wobei dann \(\omega\) ein rationaler reeller Punkt \(\frac{\alpha}{\gamma}\) wird. Da betrachten wir als Umgebung dieses Punktes \(s\) den Kranz von \(2n\) Dreiecken, der ihn umgiebt, und finden diesen, wie schon früher (\Go{de-f-I-347}{p. 347}) ausführlich erörtert wurde, 1-\(\infty\)-deutig auf den Bereich \(B\left(\frac{\alpha}{\gamma}\right)\) bezogen. Findet sich in der That einmal eines jener \(n\) Doppeldreiecke am fraglichen Punkte \(c\) dem Moduldreieck \(V\) mit der Spitze \(\omega=\frac{\alpha}{\gamma}\) zugewiesen, so führt eine einmalige, etwa im positiven Sinne ausgeführte Umkreisung jenes Punktes \(c\) zum gerade gedachten Doppeldreiecke der Teilung \((2, 3, n)\) zurück, während der entsprechende Weg im Bereiche \(B\left(\frac{\alpha}{\gamma}\right)\) vom Doppeldreieck \(V\) nach dem neuen \(VS^n\) hinführt. Dieses letztere aber entsteht aus dem Doppeldreieck \(V\) einfach dadurch, dass man auf \(V\) die parabolische Modulsubstitution \(VS^nV^{-1}\) der Amplitude \(n\) anwendet. Merken wir uns also den Satz: \emph{Ein einmaliger geschlossener Umgang um einen Punkt \(c\) der Teilung \((2, 3, n)\) giebt, wie wir ihn auch in der} \NFolio{I}{358}\emph{\(\omega\)-Halbebene übertragen finden mögen, dort einen nicht geschlossenen Weg mit einem Anfangspunkt \(\omega\) und dem Endpunkt}
\[\omega'=S_k^n(\omega),\tag{1}\]
\emph{wobei \(S_k\) eine gewisse parabolische Substitution der Amplitude \(+1\) ist, deren Fixpunkt jenem umkreisten Punkte \(c\) zugewiesen ist.}

Nun ergiebt die Erörterung des \Go{de-1-2-6-s2}{§ 2} den Satz, dass jeder geschlossene Weg, den man in der \(\omega\)-Halbebene ziehen kann, in der Teilung \((2, 3, n)\) immer wieder einen geschlossenen Weg giebt. Wir könnten hier sogar mit denselben Mitteln auch umgekehrt zeigen: Einem geschlossenen Wege der Teilung \((2, 3, n)\), der sich, ohne über einen Punkt \(c\) fortgezogen zu werden, auf einen Punkt zusammenziehen lässt, kann nur wieder ein „geschlossener“ Weg der Halbebene \(\omega\) entsprechen. Weiter folgt daraus wie oben: \emph{Einem Moduldreieck ist immer nur \Sp{ein} Dreieck der Teilung \((2, 3, n)\) zugeordnet. Einem Dreiecke der letzteren entsprechen aber auch hier unendlich viele Moduldreiecke.}

Des weiteren werden wir hier, um nicht ganz den obigen Gedankengang zu reproducieren, in folgender Art die Schlussweise fortsetzen: Alle linearen Substitutionen erster Art der complexen Variabelen \(s\), durch welche die Teilung \((2, 3, n)\) in sich selbst übergeführt wird, bilden eine Gruppe unendlich hoher Ordnung, die wir \(G_{\{n\}}\) nennen wollen und deren Substitutionen wir kurz durch 1, \(W_1\), \(W_2\), \(W_3\), \(\cdots\) bezeichnen. Nach ihnen benennen wir in gewohnter Weise die Doppeldreiecke der Teilung \((2, 3, n)\), genau so, wie wir die Dreiecke der Modulteilung durch die Modulsubstitutionen \(V\) benennen. Durch die Beziehung der beiden Teilungen auf einander wird so eine Zuordnung zwischen \(G_{\{n\}}\) und der Modulgruppe \(\Gamma\) hergestellt, bei der jeder Modulsubstitution \(V\) eine bestimmte Operation \(W\), umgekehrt jeder Operation \(W\) unendlich viele \(V\) zugewiesen werden. Diese Zuordnung der beiden Gruppen \(G_{\{n\}}\) und \(\Gamma\) erkennt man dann auf Grund der Beziehung zwischen den beiden Teilungen aufs leichteste als Isomorphismus. \emph{Demgemäss entsprechen der identischen Substitution \(1\) der Gruppe \(G_{\{n\}}\) die Operationen \(1\), \(v_1\), \(v_2\), \(\cdots\) einer ausgezeichneten Untergruppe der Modulgruppe vom Index \(\infty\), die wir durch \(\Gamma_{\{n\}}\) bezeichnen wollen.}

Übertragen wir die Dreiecke von \((2, 3, n)\) nun thatsächlich in die \(\omega\)-Halbebene, so werden sie dort ein Fundamentalpolygon für \(\Gamma_{\{n\}}\) zusammensetzen, das wir entsprechend \(F_{\{n\}}\) nennen\Fn{Diese Operation der Ausbreitung über der \(\omega\)-Halbebene lässt sich für die Teilung \((2, 3, 6)\) noch leicht explicite durchführen; man vergleiche darüber die Abhandlung des \Sp{Herausgebers}, \emph{Über die ausgezeichneten Untergruppen vom Geschlechte \(p=1\), welche in der Gruppe der linearen \(\omega\)-Substitutionen enthalten sind,} Math. Ann. Bd. 30, p. 345 (1887).}. Möge dabei \NFolio{I}{359}das Doppeldreieck \(W_k\) über das Doppeldreieck \(V_k\) gebreitet sein, \emph{so werden wir nun in den Modulsubstitutionen \(1\), \(V_1\), \(V_2\), \(\cdots\) ein Repräsentantensystem für \(\Gamma_{\{n\}}\) besitzen.} Thatsächlich haben wir ja in der Teilung \((2, 3, n)\) für unsere Untergruppe \(\Gamma_{\{n\}}\) vom Index \(\infty\) das, was für eine Untergruppe von endlichem Index \(\mu\) die geschlossene Fläche \(F_\mu\) ist, und es reducieren sich die Modulsubstitutionen erster Art auf die Substitutionen des eben genannten Systems 1, \(V_1\), \(V_2\), \(\cdots\), wenn wir die Operationen der \(\Gamma_{\{n\}}\) als unter einander identisch ansehen. Übrigens gestattet die Gruppe \(G_{\{n\}}\), wie der blosse Anblick der Teilung \((2, 3, n)\) bestätigt, Erweiterung vermöge der Spiegelung an einem Kreise der Teilung \((2, 3, n)\). Wir schliessen sofort, \emph{dass die Untergruppe \(\Gamma_{\{n\}}\) vom Index \(\infty\) nicht nur in \(\Gamma\), sondern auch in der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnet ist}\Fn{Lässt man an Stelle der Modulteilung die zur \(\Gamma_6\) gehörende Dreiecksteilung (cf. \Go{de-fig-1-066}{Fig. 66}, \Go{de-f-I-273}{p. 273}) treten, so kann man überhaupt alle Functionen \(s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; \lambda\right)\) genau so verwerten, wie im Texte \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right)\). Doch verfolgen wir diesen Gegenstand nicht weiter, da wir dergestalt zu ausgezeichneten Untergruppen nur von \(\Gamma_6\), nicht aber von \(\Gamma\) geführt werden.}.

Um jetzt für unsere Untergruppe \(\Gamma_{\{n\}}\) ein System von erzeugenden Substitutionen zu berechnen, beachten wir, dass ein in der Halbebene \(\omega\) zwischen zwei bezüglich \(\Gamma_{\{n\}}\) äquivalenten Punkten gezogener Weg in der Teilung \((2, 3, n)\) ein geschlossener Weg wird, dass aber auch umgekehrt jeder geschlossene Weg \(C\) der Teilung \((2, 3, n)\), wie wir ihn auch übertragen mögen, in der Halbebene zwei relativ äquivalente Punkte \(\omega\) und \(\omega'=v_k(\omega)\) verbindet. Lässt sich nun \(C\) auf einen Punkt zusammenziehen, ohne dabei über einen Punkt \(c\) der Teilung hinweggezogen zu werden, so entspricht ihm, wie wir bereits oben bemerkten, die identische Substitution \(v_k=1\). Schliesst \(C\) dagegen \emph{einen} Punkt \(c\) ein, den er etwa im positiven Sinne umgeht, so ist \(v_k=S_i^n\) eine parabolische Substitution der Amplitude \(+n\); schliesst \(C\) zwei Punkte \(c\) im positiven Sinne ein, so ist \(v_k=S_i^nS_k^n\) etc. etc. Man folgert sofort: Ein beliebiger geschlossener Weg, der die Teilung \((2, 3, n)\) durchzieht, verbindet, in die Halbebene \(\omega\) übertragen, zwei Punkte \(\omega\) und \(\omega'\):
\[\omega'=S_i^{\nu_in}S_k^{\nu_kn}S_l^{\nu_ln}\cdots S_r^{\nu_rn}(\omega),\tag{2}\]
wo unter den \(\nu\) beliebige ganze positive oder negative Zahlen verstanden werden. \emph{Demnach stellt eine gewisse Reihe parabolischer Substitutionen der Amplitude \(n\) ein System von Erzeugenden für \(\Gamma_{\{n\}}\) dar.} Nun sind andrerseits alle parabolischen Substitutionen der gleichen Amplitude, \NFolio{I}{360}wie wir wissen, mit einander gleichberechtigt. Nehmen wir hinzu, dass \(\Gamma_{\{n\}}\) in \(\Gamma\) ausgezeichnet ist, so kommt der Satz, dass \emph{alle} parabolischen Substitutionen der Amplitude \(n\) in \(\Gamma_{\{n\}}\) enthalten sind. \emph{Letztere Gruppe \(\Gamma_{\{n\}}\) werden wir also sicher durch die Gesamtheit dieser Substitutionen \(S_k^n\) erzeugen.} Explicite haben die in Rede stehenden Operationen zufolge leichter Rechnung die Gestalt:
\[S_k^n(\omega)=\frac{(1-\alpha\gamma n)\omega+\alpha^2n}{-\gamma^2n\omega+1+\alpha\gamma n},\tag{3}\]
wobei \(\alpha\), \(\gamma\) alle Paare zu einander relativ primer Zahlen durchlaufen sollen.

\SecHead{\SecMark{1-2-6-s6}{§ 6. Bedeutung der Γₙ für die Lösung des gruppentheoretischen Grundproblems. Classeneinteilung der Untergruppen}}{§ 6.}{Bedeutung der \(\Gamma_{\{n\}}\) für die Lösung des gruppentheoretischen Grundproblems. Classeneinteilung der Untergruppen.}
Die Heranziehung der Untergruppen \(\Gamma_{\{n\}}\) ist für eine systematische Lösung des gruppentheoretischen Grundproblems von grossem Nutzen, was wir nunmehr auseinanderzusetzen haben. Möge irgend eine Untergruppe \(\Gamma_\mu\) des endlichen Index \(\mu\) vorliegen, so denken wir ein Fundamentalpolygon für dieselbe in der \(\omega\)-Halbebene abgegrenzt, dieses dann aber sogleich zur geschlossenen Fläche \(F_\mu\) zusammengelegt. Die Dreiecksteilung dieser Fläche \(F_\mu\) wird eine bestimmte, endliche Anzahl von Punkten \(c\) aufweisen, und letztere seien bez. von \(2n_1\), \(2n_2\), \(2n_3\), \(\cdots\) Elementardreiecken kranzförmig umlagert. Ist jetzt \(\omega=\frac{\alpha}{\gamma}\) ein beliebig aufgegriffener rationaler reeller Punkt der \(\omega\)-Halbebene, so möge derselbe bezüglich \(\Gamma_\mu\) mit dem Punkte \(c_i\) von \(F_\mu\) äquivalent sein, welcher letztere Punkt auf der geschlossenen Fläche von \(2n_i\) Elementardreiecken umlagert sei. Leicht finden wir dann auf Grund einer Überlegung, wie wir sie auch schon im vorigen Paragraphen durchzuführen hatten, dass die parabolische Substitution \(S_i^{n_i}\) der Amplitude \(n_i\), die den Punkt \(\frac{\alpha}{\gamma}\) zum Fixpunkt besitzt, der Untergruppe \(\Gamma_\mu\) angehört. Wir mögen jetzt die gleiche Überlegung auf die übrigen rationalen reellen Punkte \(\omega\) anwenden. Indem wir sodann das kleinste gemeinschaftliche Vielfache der oben eingeführten Zahlen \(n_1\), \(n_2\), \(n_3\), \(\cdots\) durch \(n\) bezeichnen, haben wir offenbar das Resultat: \emph{In der \(\Gamma_\mu\) sind alle parabolischen Substitutionen der Amplitude \(n\) enthalten.} Dieses aber heisst, \emph{dass \(\Gamma_{\{n\}}\) in \(\Gamma_\mu\) als Untergruppe enthalten ist.} Da zugleich sämtliche parabolischen Substitutionen, welche der Einzelpunkt \(c_i\), wie wir kurz sagen wollen, für \(\Gamma_\mu\) liefert, durch \(n_i\) teilbare Amplituden haben, so ist überdies aufs leichteste zu sehen, dass \emph{nicht schon eine frühere Gruppe \(\Gamma_{\{n-1\}}\), \(\Gamma_{\{n-2\}}\), \(\cdots\) in \(\Gamma_\mu\) als Untergruppe \NFolio{I}{361}enthalten sein kann.} Um für die hiermit entwickelte Sachlage einen kurzen Ausdruck zu besitzen, wollen wir fortan \(\Gamma_\mu\) als \emph{eine Untergruppe \(n^{\text{ter}}\) Classe} bezeichnen.

Die Gruppe \(G_{\{n\}}\) der Operationen 1, \(W_1\), \(W_2\), \(\cdots\) des vorigen Paragraphen steht zur Modulgruppe bekannter Weise im Verhältnis des Isomorphismus von unendlich hoher Meroedrie. Dabei entsprechen nun ersichtlich die zur \(n^{\text{ten}}\) Classe gehörigen Untergruppen der Modulgruppe wechselweise eindeutig den einzelnen Untergruppen der Gruppe \(G_{\{n\}}\). Statt also die Untergruppen \(n^{\text{ter}}\) Classe der Modulgruppe direct aufzusuchen, können wir unser Problem auch dahin formulieren, dass wir \(G_{\{n\}}\) in die Gesamtheit ihrer Untergruppen zerlegen sollen. \emph{Wir haben solchergestalt unser gruppentheoretisches Grundproblem den verschiedenen Werten von \(n\) entsprechend in eine unendliche Reihe analoger Probleme von einfacherem Charakter zerlegt.} Bei jedem einzelnen dieser Probleme ist die Dreiecksteilung \((2, 3, n)\) das, was für das Gesamtproblem die Modulteilung selbst ist, wie wir denn auch alle Begriffsbestimmungen und Massnahmen, die wir für die Untergruppen der Modulgruppe eingeführt haben, auf die Untergruppen von \(G_{\{n\}}\) übertragen werden.

Vornehmlich gewinnen die gerade durchgeführten Überlegungen für die \emph{Fundamentalpolygone} der Untergruppen \(n^{\text{ter}}\) Classe Bedeutung; gehen wir also auf diese ein wenig näher ein. In \(\Gamma_\mu\) möge eine zur \(n^{\text{ten}}\) Classe gehörige Untergruppe des endlichen Index \(\mu\) vorliegen, deren in der \(\omega\)-Halbebene gelegenes Fundamentalpolygon \(F_\mu\) sei. Dieses Polygon werde jetzt auf Grund der zwischen der \(\omega\)-Halbebene und der Teilung \((2, 3, n)\) festgesetzten Beziehung in die letztere übertragen. Keine zwei Doppeldreiecke von \(F_\mu\) können hierbei über das nämliche Doppeldreieck der Teilung \((2, 3, n)\) gelagert erscheinen; selbige wären nämlich bezüglich der \(\Gamma_{\{n\}}\) und demnach auch bezüglich der \(\Gamma_\mu\) äquivalent und als solche nicht \emph{beide} dem Polygon \(F_\mu\) angehörig. Wir gewinnen also ein aus \(\mu\) Doppeldreiecken bestehendes Polygon \(F_\mu\)\Sic{k051} der Teilung \((2, 3, n)\), dessen Randcurven durch diejenigen Operationen der \(G_{\{n\}}\) auf einander bezogen sind, welche durch den Isomorphismus gewissen unter den Erzeugenden von \(\Gamma_\mu\) zugeordnet sind. \emph{\(F_\mu'\) ist sonach das Fundamentalpolygon derjenigen Untergruppe der \(G_{\{n\}}\), welche der \(\Gamma_\mu\) zugeordnet ist.} Ganz wie in der \(\omega\)-Halbebene werden wir demgemäss durch wiederholte, auf Grund der Zuordnung der Kanten ausgeführte Reproduction von \(F_\mu'\) eine einfache und vollständige Bedeckung der Teilung \((2, 3, n)\) mit Polygonen \(F_\mu'\) gewinnen. In der That wird man bereits bemerkt haben, dass das Polygon \(F_\mu'\) den Bedingungen eines für die Teilung \((2, 3, n)\) geltenden Verzweigungssatzes Genüge \NFolio{I}{362}leistet. Letzterer wird offenbar hier gerade so zu formulieren sein, wie es oben für die Modulteilung selbst geschah, nur dass auch für die Punkte \(c\) noch eine Bedingung hinzukommt; \emph{in der That wird ja die Anzahl der Doppeldreiecke, die auf der geschlossenen Fläche einen einzelnen Punkt \(c\) umgeben, notwendig ein Teiler von \(n\) sein müssen.} Unter diesem Gesichtspunkte hatten wir aber gerade die Classeneinteilung der Untergruppen oben eingeführt.

Der Wert dieser Überlegungen ist in der Verschiedenheit der Gestalt unserer beiden Polygone \(F_\mu\) und \(F_\mu'\) begründet. Schon wiederholt haben wir bemerkt, dass für die Mehrzahl der Anwendungen, welche wir künftighin von den Fundamentalpolygonen zu machen haben, einzig die Lagenverhältnisse der Doppeldreiecke in Betracht kommen. Hier leistet also \(F_\mu'\) jedenfalls dieselben Dienste wie \(F_\mu\). Das Wichtige ist aber, dass das in der Teilung \((2, 3, n)\) ausgebreitete Polygon \(F_\mu'\) stets sehr viel übersichtlicher gestaltet ist als \(F_\mu\). \emph{In der That werden wir uns desselben an Stelle des ursprünglichen in der \(\omega\)-Halbebene gelegenen Polygons bei der Mehrzahl der künftigen Untersuchungen mit Vorteil bedienen.} Freilich sollte man zuvörderst meinen, dass das Operieren mit der \emph{geschlossenen} Fläche \(F_\mu\) überall das vorteilhafteste sei, weil man da gar nicht mehr mit offenen Randcurven zu thun hat. Dem aber steht entgegen, dass die directe Anschauung einer in zahlreiche Dreiecke geteilten geschlossenen Fläche höheren Geschlechtes \(p\) sich nur schwierig bewerkstelligen lässt. Wie leicht sich dagegen mit den in der Teilung \((2, 3, n)\) gelegenen Polygonen arbeiten lässt, wollen wir in den folgenden Paragraphen an ein paar ausführlich zu betrachtenden Beispielen durchführen. Wir werden zu diesem Ende zweckmässig ausgezeichnete Untergruppen heranziehen, welchen wir ja überhaupt bei der Aufzählung der Untergruppen in erster Linie unsere Aufmerksamkeit zuwenden wollten. Schalten wir daher hier vorerst noch einige allgemeine Bemerkungen über ausgezeichnete Untergruppen \(n^{\text{ter}}\) Classe ein.

Man weiss aus \Go{de-1-2-5-s8}{§ 8} des vorigen Kapitels, dass jede nicht-ausgezeichnete Untergruppe der Modulgruppe vom endlichen Index \(\mu\) in sich eine Untergruppe \(\Gamma_{\mu'}\) von gleichfalls endlichem Index \(\mu'\) enthält, die in der Gesamtgruppe \(\Gamma\) ausgezeichnet ist. \emph{Ist dabei \(\Gamma_\mu\) von \(n^{\text{ter}}\) Classe, so gilt dasselbe auch für \(\Gamma_{\mu'}\).} Da nämlich \(\Gamma_{\{n\}}\) ausgezeichnet ist, so wird diese Gruppe in allen mit \(\Gamma_\mu\) gleichberechtigten Untergruppen zugleich enthalten sein und demnach auch der Gruppe \(\Gamma_{\mu'}\) angehören. \emph{Dass übrigens jede ausgezeichnete Untergruppe \(n^{\text{ter}}\) Classe das Verzweigungsschema \(\{2, 3, n\}\) besitzt,} dürfte ohne weiteres einleuchten.

Eine planmässige Erledigung unserer dem ganzen gegenwärtigen \NFolio{I}{363}Abschnitt zu Grunde liegenden Problemstellung würde die sein, dass wir die den verschiedenen Werten von \(n\) zugehörigen Classen der Reihe nach der Einzeluntersuchung unterwerfen. Dabei würden wir dem Gesagten zufolge bei der einzelnen Classe vorerst die in Betracht kommenden ausgezeichneten Untergruppen namhaft zu machen haben und dann wiederum von der einzelnen solchen ausgezeichneten Untergruppe nach \Go{de-1-2-5-s8}{§ 8} des vorigen Kapitels zu den nicht-ausgezeichneten vorgehen. Die Fundamentalpolygone der ausgezeichneten Untergruppen \(n^{\text{ter}}\) Classe besitzen, wie wir gerade sagten, durchgängig das Verzweigungsschema \(\{2, 3, n\}\). Lagern wir sie in die Teilungen \((2, 3, n)\) ein, so werden gegenüber der ursprünglichen in der \(\omega\)-Halbebene gelegenen Gestalt nur noch solche offene Randcurven übrig bleiben, welche in jener ursprünglichen Gestalt durch \emph{hyperbolische} Modulsubstitutionen mit einander correspondierten. Hierin ist aber, wie wir bald sehen werden, ein ausserordentlicher Vorteil begründet.

Wollen wir hier sogleich betreffs der niedersten Werte von \(n\) einige besondere Angaben machen. Für die ersten Fälle \(n=2\), 3, 4, 5 kommt \(G_{\{n\}}\) auf die Gruppen \(G_6\), \(G_{12}\), \(G_{24}\), \(G_{60}\) der regulären Körper zurück, deren Zerlegung in die bezüglichen Untergruppen bereits in den Vorlesungen über das Ikosaeder geleistet ist. Für sich allein steht die Classe \(n=6\), bei der wir mit der Teilung \((2, 3, 6)\) einer \(s\)-Function zweiter Art zu thun haben. Die Verhältnisse sind für diesen Fall noch leicht zu überblicken, und man kann z. B., wie wir hier nebenher anführen, ohne besondere Mühe die Gesamtheit der hierher gehörigen ausgezeichneten Untergruppen charakterisieren\Fn{Dieselben sind von Hrn. \Name{Dyck} teils in der Arbeit \emph{„Über Aufstellung und Untersuchung von Gruppe und Irrationalität regulärer Riemann'scher Flächen“,} Math. Ann. Bd. 17 p. 473 (1880), teils in den \emph{„Gruppentheoretischen Studien“,} Math. Ann. Bd. 20 p. 1 (1881) angegeben worden, und wurden späterhin vom \Sp{Herausgeber} ausführlich untersucht; vergleiche die schon \Go{de-f-I-358}{p. 358} genannte Arbeit.}. Dass diese Untergruppen keine anderen sind, als diejenigen, welche wir sonst die ausgezeichneten Untergruppen des Geschlechtes \(p=1\) nannten, ist vom Schluss des vorigen Kapitels (\Go{de-f-I-342}{p. 342}) her bekannt. Die übrigen Fälle \(n=7\), 8, \(\cdots\) bekommen insofern wieder einen übereinstimmenden Charakter, als ihnen allen Teilungen \((2, 3, n)\) von \(s\)-Functionen dritter Art zu Grunde liegen. Wir werden in den Schlussparagraphen des gegenwärtigen Kapitels in dieser Hinsicht ein zu \(n=7\) gehörendes Beispiel ausführlich heranziehen.

Wenn wir vorstehend unsere Betrachtung immer auf Untergruppen \(\Gamma_\mu\) von endlichem Index bezogen, so würde dies übrigens gar nicht hindern, vorkommenden Falls auch von Untergruppen \(n^{\text{ter}}\) Classen\Sic{k052} \NFolio{I}{364}vom Index \(\infty\) zu handeln; ersichtlich werden uns ja die in \(G_{\{n\}}\) enthaltenen Untergruppen vom Index \(\infty\) solche liefern. Desgleichen könnte man auch den Grenzfall \(n=\infty\) heranziehen, wo wir dann also zuvörderst die Aufgabe hätten, die ausgezeichneten Untergruppen der Classe \(\infty\) namhaft zu machen. Sie alle haben ein Verzweigungsschema \(\{2, 3, \infty\}\), und es coincidiert \(G_{\{\infty\}}\) mit der Gesamtmodulgruppe \(\Gamma\), während \(\Gamma_{\{\infty\}}\) nur die eine Operation \(\omega'=\omega\) umfasst. Doch darf man, wie wir hier zum Schlusse und ganz beiläufig anführen, keineswegs glauben, dass diese nur aus der Identität bestehende \(\Gamma_{\{\infty\}}\) die einzige ausgezeichnete Untergruppe der Classe \(\infty\) ist\Fn{Ausgezeichnete Untergruppen der Classe \(\infty\) sind vom \Sp{Herausgeber} wiederholt betrachtet worden; man vergleiche die Arbeit \emph{„Über die Substitutionsgruppen, welche zu den aus dem Legendre'schen Integralmodul \(k^2(\omega)\) gezogenen Wurzeln gehören“} (namentlich \Go{de-1-2-6-s6}{§ 6}), Math. Ann. Bd. 28 p. 99 (1886), ferner \emph{„Über ausgezeichnete Untergruppen in der Gruppe der elliptischen Modulfunctionen“} (vergl. vornehmlich die Note zu p. 232 dortselbst) Math. Ann. Bd. 31 (1887).}.

\SecHead{\SecMark{1-2-6-s7}{§ 7. Besprechung einer besonderen ausgezeichneten Untergruppe sechster Classe vom Index 72}}{§ 7.}{Besprechung einer besonderen ausgezeichneten Untergruppe sechster Classe vom Index 72.}
Die in der \(\omega\)-Halbebene gelegenen Fundamentalpolygone der in \Go{de-1-2-6-s4}{§ 4} (\Go{de-f-I-353}{p. 353}) besprochenen ausgezeichneten Untergruppen \(\Gamma_{\{n\}}\) für die Werte \(n=2\), 3, 4, 5 konnten durchgehends aus \(2n\) abwechselnd symmetrischen und congruenten Streifen zusammengesetzt werden. Durch diese Gestalten der Polygone wurde die Vertauschbarkeit der bezüglichen Untergruppen mit den Operationen \(S\) und \(A\) zur Anschauung gebracht. Wollen wir jetzt bei grösseren Werten von \(n\) Untergruppen \(n^{\text{ter}}\) Classe, die in der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnet sein sollen, durch ihre in der \(\omega\)-Halbebene gelegenen Fundamentalpolygone definieren, so werden wir dieselben zweckmässiger Weise entsprechend wählen, d. h. ebenfalls aus \(2n\) abwechselnd symmetrischen und congruenten Verticalstreifen aufbauen. Bei der zwischen der \(\omega\)-Halbebene und der \(s\)-Teilung bestehenden Beziehung kommt dies darauf hinaus, dass wir die zugehörigen Polygone rings um den Mittelpunkt \(s=0\) der Teilung \((2, 3, n)\) derart anordnen, dass sie aus \(2n\) abwechselnd symmetrischen und congruenten Ausschnitten bestehen. Wie dies gemeint ist, erläutern wir sogleich an dem für \(n=6\) in Aussicht genommenen Beispiele.

Die Teilung \((2, 3, 6)\), welche durch die dritte Zeichnung in \Go{de-fig-1-032}{Fig. 32} (\Go{de-f-I-107}{p. 107}) versinnlicht wurde, hat den besonders elementaren Charakter, dass sie aus geradlinigen Dreiecken besteht. Von ihnen \NFolio{I}{365}haben wir \(2\cdot 72\) abwechselnd schraffierte und freie Dreiecke in \Go{de-fig-1-084}{Fig. 84} zu einem regelmässigen Sechseck zusammengelegt, das um den Punkt \(s=0\) symmetrisch angeordnet ist. Jedesmal zwei gegenüberliegende Seiten dieses Sechsecks wollen wir jetzt einander zuordnen, eine Bestimmung, von der auch neben \Go{de-fig-1-084}{Fig. 84} Vermerk genommen ist. Wenn wir also z. B. die mit 1 bezeichnete Seite des Sechsecks parallel mit sich selbst bis zu Seite 4 hinüber verschieben, so definieren wir dadurch im Sinne von Kapitel 1 dieses Abschnitts eine erzeugende Substitution der zu unserem Polygone gehörigen Untergruppe von \(G_{\{6\}}\). Die gemeinte Untergruppe wird also aus gewissen drei Operationen erzeugt werden können, und es ist hier sogar besonders leicht zu sehen, wie durch wiederholte Anwendung dieser drei erzeugenden Operationen auf unser Sechseck nach und nach die ganze \(s\)-Ebene lückenlos und einfach von solchen Sechsecken bedeckt wird. In der That handelt es sich ja nur um Zusammensetzung von paarweise vertauschbaren Operationen.

\Figure{1-084}{Fig.~84.}
Wir wollen uns jetzt denken, dass unser Sechseck auf Grund der Zuordnung der Randcurven zu einer geschlossenen Fläche \(F_{72}\) zusammengebogen wird\Fn{Es ist keineswegs leicht (und im Texte auch nicht erforderlich), sich eine solche geschlossene \(F_{72}\) lebhaft vorzustellen. Eben hierin liegt der schon oben bemerkte Vorzug, den die Betrachtung des in die Teilung \((2, 3, n)\) eingelagerten Polygons vor der Betrachtung geschlossener Flächen hat. Der gleiche Umstand kommt bei den auf \(n=7\) bezüglichen Entwicklungen des folgenden Paragraphen noch entschiedener zur Geltung.}. Diese \(F_{72}\) wird dann von einer Einteilung \NFolio{I}{366}in \(2\cdot 72\) abwechselnd schraffierte und freie Dreiecke bedeckt sein. Dabei werden sich die Dreiecke zu je vieren um 36 Punkte \(a\) schaaren, wie das zum Teil schon in der ebenen \Go{de-fig-1-084}{Figur 84} direct sichtbar ist. Nur gewisse sechs Punkte \(a\) der geschlossenen Fläche sind auf denjenigen Linien derselben gelegen, welche bei Wiederausbreitung der Fläche in der \(s\)-Ebene die Seiten des Sechsecks ergeben. Da sind dann immer zwei von den vier einen solchen Punkt \(a\) umgebenden Dreiecken von den zwei anderen getrennt, und alle vier im einzelnen Falle zusammengehörige Dreiecke kommen so an die Berandung des Polygons zu liegen. Des ferneren umlagern die \(2\cdot 72\) Dreiecke zu je sechs 24 Punkte \(b\) der geschlossenen Fläche, was übrigens in \Go{de-fig-1-084}{Fig. 84} ohne Einschränkung sichtbar ist. Endlich finden sich auf der Fläche 12 Punkte \(c\), von je 12 Elementardreiecken der Teilung umgeben. Sieben von diesen zwölf Punkten sieht man im Innern des Sechsecks der \Go{de-fig-1-084}{Fig. 84} vollzählig von ihren 12 Dreiecken umgeben; drei weitere Punkte \(c\) entspringen aus den drei Paaren einander gegenüberliegender Seitenmittelpunkte desselben; endlich liefern die sechs Ecken des Sechsecks die beiden noch fehlenden Punkte \(c\), und zwar geben die in \Go{de-fig-1-084}{Fig. 84} mit \(c_3\), \(c_4\), \(c_5\) bezeichneten Ecken den einen unter ihnen, die drei Ecken \(c_2\), \(c_6\), \(c_7\) aber den anderen.

Nunmehr gilt es, in möglichst einfacher Weise zu erkennen, dass wir es bei unserer \(F_{72}\) mit einer regulär-symmetrischen Fläche zu thun haben. Wir bemerken zunächst, dass im Polygon der \Go{de-fig-1-084}{Fig. 84} thatsächlich ein solches vorliegt, das um seinen Mittelpunkt \(s=0\) herum aus zwölf abwechselnd symmetrischen und congruenten Ausschnitten zusammengesetzt ist. Drehen wir dasselbe also um \(s=0\) durch den Winkel \(\frac{\pi}{3}\), so geht es in sich über und es sind zugleich nach Ausführung der Drehung die Kanten in derselben Weise zugeordnet wie vordem. Desgleichen wird unser Polygon \(F_{72}\) direct in sich selbst übergeführt, wenn wir die \(s\)-Ebene an ihrer imaginären Axe spiegeln. Denken wir uns also das Polygon \(F_{72}\) in die \(\omega\)-Halbebene übertragen, so definiert dasselbe auf Grund des Verzweigungssatzes eine Untergruppe \(\Gamma_{72}\) sechster Classe vom Index 72, welche mit den Substitutionen \(S\) und \(A\) vertauschbar ist; denn diese Substitutionen sind ja gerade den Operationen zugeordnet, durch welche wir soeben das Sechseck in sich transformierten. Auf der anderen Seite wolle \NFolio{I}{367}man nun mit dem Sechseck \(F_{72}\) eine erlaubte Abänderung in folgender Weise vornehmen (vgl. \Go{de-fig-1-084}{Fig. 84}, in der diese Abänderung angedeutet ist): Man trenne erstlich das Dreieck mit den Ecken \(c_1\), \(c_2\), \(c_3\) ab und hänge dasselbe längs der Seite 6 als Dreieck \(c_5c_6c_8\) wieder an; in gleicher Weise trage man das Dreieck \(c_1c_2c_4\) in die neue Lage \(c_5c_7c_9\) hinüber. Da ist nun aus dem Sechseck ein Rechteck mit den Ecken \(c_3\), \(c_4\), \(c_8\), \(c_9\) geworden, dessen Mittelpunkt der zum Ausgangsdreieck gehörende Punkt \(a\) ist. Zieht man auch noch die für dieses Rechteck geltende Zuordnung der Randcurven in Betracht, so ist sofort zu sehen: Drehung des Rechtecks um seinen Mittelpunkt durch den Winkel \(\pi\) führt dasselbe mitsamt der ursprünglichen Zuordnung seiner Seiten in sich selbst über. Aber dieser Drehung, als einer Operation der \(G_{\{6\}}\), ist die Modulsubstitution \(T\) zugeordnet; auch diese ist sonach mit der \(\Gamma_{72}\) vertauschbar. Damit aber haben wir, was wir wollen: \emph{Unsere Gruppe sechster Classe \(\Gamma_{72}\) ist ausgezeichnet in der erweiterten Modulgruppe \(\overline{\Gamma}\); das zugehörige Fundamentalpolygon \(F_{72}\) ist sonach ein regulär-symmetrisches.}

Wir wollen jetzt noch die erzeugenden Substitutionen der \(\Gamma_{72}\) berechnen. Zu diesem Zwecke müssen wir das Polygon \(F_{72}\) thatsächlich irgendwie in der \(\omega\)-Halbebene ausbreiten. Wir übertragen zu dem Ende zuvörderst einen der zwölf Ausschnitte der \Go{de-fig-1-084}{Fig. 84}, etwa denjenigen, welcher sich rechts an die negativ imaginäre \(s\)-Axe anlegt. In der \(\omega\)-Halbebene wird daraus ein Complex von zwölf Elementardreiecken entspringen, der sich rechts an die imaginäre \(\omega\)-Axe anlagert. Man überzeugt sich leicht, dass er die in \Go{de-fig-1-085}{Fig. 85} dargestellte Form aufweist. Aus zwölf solchen Streifen, die einander abwechselnd symmetrisch und congruent sind, bauen wir das ganze Polygon \(F_{72}\) in der \(\omega\)-Halbebene auf; sechs unter ihnen denken wir dabei zur rechten, die anderen sechs zur linken Seite der imaginären \(\omega\)-Axe an einander gereiht, so dass also das ganze Polygon zwischen den beiden durch \(\omega=+3\) bez. \(\omega=-3\) hindurchziehenden Geraden der Modulteilung eingelagert erscheint.

\Figure{1-085}{Fig.~85.}
Die unteren, halbkreisförmigen Randcurven des so erhaltenen Fundamentalpolygons der \(\Gamma_{72}\) können wir am einfachsten jedesmal durch Angabe der beiden rationalen reellen \(\omega\)-Werte charakterisieren, die den Fusspunkten zugehören, in denen der einzelne solche Kreisbogen die reelle \NFolio{I}{368}\(\omega\)-Axe trifft. So werden wir z. B. sagen, dass der eine in \Go{de-fig-1-085}{Fig. 85} dargestellte Parallelstreif unseres Polygons die beiden Randcurven \((0, 1/3)\) und \((1/3, 1/2)\) habe. Aus \Go{de-fig-1-084}{Fig. 84} müssen wir jetzt ablesen, wie die Zusammenordnung der Randcurven unseres neuen, in der \(\omega\)-Halbebene gelegenen Polygons \(F_{72}\) zu treffen sind\Sic{k053}.

Wir nehmen eine gewisse Gattung von Randcurven vorweg. Zuerst sind die beiden, \(F_{72}\) nach rechts und links abschliessenden verticalen Geraden einander zuzuweisen, von denen die eine durch die Substitution
\[v_1(\omega)=S^6(\omega)=\omega+6 \tag{1}\]
in die andere übergeht. Dann ferner gehört die Randcurve \((-3, -8/3)\) mit \((8/3, 3)\) zusammen, deren erste in die zweite durch
\[v_2(\omega)=\frac{17\omega+48}{6\omega+17} \tag{2}\]
übergeführt wird. Des weiteren gehören jedesmal die beiden Randcurven zu einander, welche bez. in den fünf Punkten \(\omega=0\), \(\pm 1\), \(\pm 2\) sich berühren. Die fünf Substitutionen, deren einzelne immer die eine Randcurve eines solchen Paares in die andere Randcurve desselben überführt, sind beziehungsweise:
\[\begin{gathered} v_3(\omega)=\frac{\omega}{-6\omega+1}, \quad v_4(\omega)=\frac{7\omega+6}{-6\omega-5}, \quad v_5(\omega)=\frac{5\omega-6}{6\omega-7}, \\ v_6(\omega)=\frac{13\omega+24}{-6\omega-11}, \quad v_7(\omega)=\frac{11\omega-24}{6\omega-13}. \end{gathered} \tag{3}\]

Den hiermit erledigten Randcurven unseres Polygons entsprechen nur erst solche Linien in der ursprünglichen Form von \(F_{72}\), welche in \Go{de-fig-1-084}{Fig. 84} im Innern des Sechsecks verlaufen und also erst bei Fortgang zur \(\omega\)-Halbebene den Charakter als Randcurven bekommen. Es fehlt noch die Betrachtung der Randcurven, die den Sechseckseiten der ursprünglichen Gestalt von \(F_{72}\) entsprechen. Die Zusammengehörigkeit derselben entnimmt man natürlich sofort aus den bezüglichen Bestimmungen der \Go{de-fig-1-084}{Fig. 84}. Wir stellen hier sogleich tabellarisch je zwei einander zugeordnete Randcurven neben einander und schreiben jedesmal diejenige Modulsubstitution daneben, durch welche die erste Randcurve in richtiger Weise in die zweite übergeführt wird. Man findet so die Tabelle:
\[\begin{aligned} &(-8/3, -5/2), \quad (1/2, 2/3); \quad v_8(\omega)=\frac{7\omega+18}{12\omega+31}, \\ &(-5/3, -3/2), \quad (3/2, 5/3); \quad v_9(\omega)=\frac{19\omega+30}{12\omega+19}, \\ &(-2/3, -1/2), \quad (5/2, 8/3); \quad v_{10}(\omega)=\frac{31\omega+18}{12\omega+7}, \end{aligned} \tag{4}\]
\NFolio{I}{369}\[\begin{aligned} &(1/3, 1/2), \quad (-5/2, -7/3); \quad v_{11}(\omega)=\frac{-29\omega+12}{12\omega-5}, \\ &(4/3, 3/2), \quad (-3/2, -4/3); \quad v_{12}(\omega)=\frac{-17\omega+24}{12\omega-17}, \\ &(7/3, 5/2), \quad (-1/2, -1/3); \quad v_{13}(\omega)=\frac{-5\omega+12}{12\omega-29}. \end{aligned} \tag{5}\]

\emph{In den solchergestalt gewonnenen dreizehn Operationen \(v_1\), \(v_2\), \(\cdots\), \(v_{13}\) besitzen wir nun ein System von Erzeugenden unserer ausgezeichneten Untergruppe \(\Gamma_{72}\).} Wir schliessen damit vorläufig die an \Go{de-fig-1-084}{Fig. 84} anknüpfende Betrachtung, indem wir uns vorbehalten, auf die gewonnene \(\Gamma_{72}\) und insbesondere auf die Gestalt der erzeugenden Operationen \(v_k\) im nächsten Kapitel nochmals zurückzukommen. Wir haben die Betrachtung um so lieber etwas ausführlicher gestaltet, weil die sämtlichen von uns besprochenen einzelnen Überlegungen allgemeine Bedeutung haben und sofort in einem complicierteren Falle zu erneuter Anwendung kommen sollen.

\SecHead{\SecMark{1-2-6-s8}{§ 8. Definition einer speciellen ausgezeichneten Untergruppe siebenter Classe vom Index 168}}{§ 8.}{Definition einer speciellen ausgezeichneten Untergruppe siebenter Classe vom Index 168\Fn{Betreffs der hier über die \(G_{168}\) gegebenen Resultate vergleiche man \Name{Klein}'s Arbeit „\emph{Über die Transformation siebenter Ordnung der elliptischen Functionen}“, Math. Ann. Bd. 14 (1878). Die hier in den §§ 8 bis 12 auf rein geometrischer Basis gegebenen Entwicklungen über die \(G_{168}\), sowie gleicher Weise die soeben mitgeteilte Untersuchung der \(\Gamma_{72}\) rühren vom \Sp{Herausgeber} her.}.}
Der Rest des gegenwärtigen Kapitels ist der Aufstellung und Untersuchung einer besonderen Untergruppe siebenter Classe gewidmet, welche zu den interessantesten Untergruppen gehört, denen wir überhaupt im Laufe unserer Untersuchungen begegnen. In Formel (6) \Go{de-f-I-342}{p. 342} haben wir eine diophantische Relation kennen gelernt, welche das Geschlecht \(p\) und den Index \(\mu\) einer ausgezeichneten Untergruppe \(n^{\text{ter}}\) Classe verband. Für \(n=7\) lautet diese Relation:
\[\mu=84(p-1).\]
Da \(p>1\) sein muss, so ist die niederste für uns in Betracht kommende Lösung dieser Relation \(p=2\), \(\mu=84\); sodann folgt \(p=3\), \(\mu=168\). Wollten wir inzwischen versuchen, nach Massgabe der ersten dieser beiden Lösungen um den Mittelpunkt der \Go{de-fig-1-033}{Fig. 33} (\Go{de-f-I-109}{p. 109}) ein Polygon aus 14 abwechselnd symmetrischen und congruenten Ausschnitten aufzubauen (dessen einzelner aus zwölf Elementardreiecken bestehen müsste), so würden wir doch, wie wir hier nicht ausführen, mit der Zuordnung der Randcurven nicht zurecht kommen; wir verfolgen also gleich den zweiten Fall \(p=3\), \(\mu=168\). Da muss der einzelne unserer 14 Ausschnitte 24 Elementardreiecke umfassen, und nun zeigt sich die \NFolio{I}{370}interessante Thatsache, \emph{dass sich immer \(24\) Elementardreiecke der Teilung \((2, 3, 7)\) in gewisser Folge zu einem grösseren Kreisbogendreiecke mit den Winkeln \(\frac{\pi}{7}\), \(\frac{\pi}{7}\), \(\frac{\pi}{7}\) zusammenlegen}, welches letztere nunmehr den einzelnen Ausschnitt für unser sogleich noch näher zu definierendes Polygon \(F_{168}\) abgeben soll. Man vergleiche hierzu \Go{de-fig-1-086}{Fig. 86}, in welcher in der That 14 Ausschnitte beschriebener Art abwechselnd symmetrisch und congruent an einander gelagert sind.

\Figure{1-086}{Fig.~86.}
Es handelt sich nunmehr weiter darum, in welcher Folge wir die 14 Randcurven des so gewonnenen Dreieckscomplexes zusammenordnen wollen. Da sind nun von vornherein viele Fälle denkbar; aber wir führen hier ohne Beweis an, dass nur eine \emph{einzige} Art, die Randcurven zuzuordnen, in gewünschter Weise auf eine ausgezeichnete \(\Gamma_{168}\) führt. Diese Zuordnung vereinigt jede in \Go{de-fig-1-086}{Fig. 86} mit einer ungeraden Nummer bezeichnete Begrenzungslinie mit derjenigen geradzahligen Linie, deren Nummer modulo 14 um 5 grösser ist; es ist dies in den der \Go{de-fig-1-086}{Fig. 86} beigegebenen Tabellen noch näher ausgeführt. Wir werden uns sogleich mit dem Nachweise beschäftigen, dass solcherweise wirklich eine \NFolio{I}{371}regulär-symmetrische \(F_{168}\) entsteht. Vorab beachte man, wie sich auf Grund unserer Festsetzungen die am Rande des Polygons gelegenen Ecken der Dreiecke auf der entsprechenden geschlossenen Fläche \(F_{168}\) zu Punkten \(a\), \(b\), \(c\) zusammenordnen. In dieser Hinsicht verdient insbesondere bemerkt zu werden, dass sich unter den 14 Ecken des Polygons die 1\textsuperscript{te}, 3\textsuperscript{te}, 5\textsuperscript{te}, \(\cdots\), 13\textsuperscript{te} auf der Fläche \(F_{168}\) zu einem Punkte \(c\) vereinen, desgleichen die 2\textsuperscript{te}, 4\textsuperscript{te}, \(\cdots\), 14\textsuperscript{te} zu einem zweiten. \emph{Insgesamt giebt es auf der geschlossenen Fläche \(F_{168}\) \(84\) Punkte \(a\), \(56\) Punkte \(b\), \(24\) Punkte \(c\)}, Anzahlen, denen wir noch häufig begegnen werden.

Wir wenden uns jetzt zu dem Nachweise, dass unsere \(F_{168}\) regulär-symmetrisch ist. Das Verfahren ist dabei dasselbe, wie vorhin bei der \(F_{72}\). Wir sagen zunächst: Das in \Go{de-fig-1-086}{Fig. 86} dargestellte Polygon geht mitsamt der Zuordnung seiner Randcurven in sich selbst über, wenn wir es um seinen Mittelpunkt durch den Winkel \(\frac{2\pi}{7}\) drehen. Durchaus das Gleiche gilt, wenn wir \Go{de-fig-1-086}{Fig. 86} an der verticalen, durch ihren Mittelpunkt hindurchziehenden Geraden spiegeln. Aber jene Drehung und diese Spiegelung sind Operationen, welche die Teilung \((2, 3, 7)\) in sich überführen, und sie entsprechen als solche den Modulsubstitutionen \(S\) und \(A\). Wir schliessen sofort: \emph{Die durch unser Polygon \(F_{168}\) definierte Untergruppe siebenter Classe \(\Gamma_{168}\) ist mit \(S\) und \(A\) vertauschbar.} Um zu zeigen, dass sie auch mit \(T\) vertauschbar ist, nehmen wir mit \Go{de-fig-1-086}{Fig. 86} eine erlaubte Abänderung vor, welche unser Polygon in die durch \Go{de-fig-1-087}{Fig. 87} veranschaulichte Form überführt. Durch Vergleich der beiderlei Gestalten wird man sich leicht überzeugen, welche Abänderungen den Übergang von \Go{de-fig-1-086}{Fig. 86} zu 87 bewerkstelligen. Wir haben zuvörderst am Ausschnitt 6 der \Go{de-fig-1-086}{Fig. 86} einen auch in die Ausschnitte 5 und 7 übergreifenden Complex von 21 Dreiecken abgestreift und selbigen, wie es dementsprechend geschehen muss, an der Randcurve 1 angetragen; so entspringt die in \Go{de-fig-1-087}{Fig. 87} durch 15 bezeichnete Randcurve. Des ferneren wurde vom 4\textsuperscript{ten} und 5\textsuperscript{ten} Ausschnitt der \Go{de-fig-1-086}{Fig. 86} ein Complex von 12 Dreiecken abgetrennt und übertragen, wodurch die Randcurven 12 und 13 in \Go{de-fig-1-087}{Fig. 87} entstehen. Endlich wurden auch noch vom 7\textsuperscript{ten} Ausschnitt 6 Dreiecke fortgenommen und am 12\textsuperscript{ten} angetragen. Damit wir nach wie vor mit einer bezüglich der verticalen Geraden symmetrischen Figur zu thun haben, nehmen wir endlich noch an den Ausschnitten 9, 10, 8 u. s. w. die symmetrisch entsprechenden Übertragungen von Dreiecken vor. So entsteht \Go{de-fig-1-087}{Fig. 87}, wo man sich nun überzeugen wolle, dass die neben der Figur tabellarisch angegebene Zuordnung der Randcurve\Sic{k054} die richtige ist. Unser Polygon zeigt jetzt nicht nur bezüglich \NFolio{I}{372}der verticalen Geraden Symmetrie, sondern es geht auch vollständig in sich über, wenn wir es an dem anderen, durch den Punkt \(a_1\) horizontal hindurchgehenden Kreise der Teilung \((2, 3, 7)\) spiegeln. Aber dieser Punkt \(a_1\) entspricht dem Punkte \(\omega=i\), und die eben gemeinte Spiegelung ist daher der Modulsubstitution \(C\) zugeordnet. Wir finden so, dass \(\Gamma_{168}\) nicht nur mit \(A\), sondern auch mit \(C\) und also endlich auch mit \(AC=T\) vertauschbar ist. So entspringt das in Aussicht genommene Resultat: \emph{Die durch Fig. \(86\) definierte Untergruppe \(\Gamma_{168}\) siebenter Classe vom Geschlecht \(p=3\) ist in der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnet; das zugehörige Fundamentalpolygon \(F_{168}\) ist sonach regulär-symmetrisch.}

\Figure{1-087}{Fig.~87.}
Um jetzt auch in der \(\omega\)-Halbebene ein Fundamentalpolygon für \(\Gamma_{168}\) anzugeben, werden wir zunächst den Ausschnitt 1 der \Go{de-fig-1-086}{Fig. 86} in der Modulteilung in möglichst übersichtlicher Weise ausbreiten. Wir erhalten dabei etwa den durch \Go{de-fig-1-088}{Fig. 88} versinnlichten Dreieckscomplex. Die Randcurve 1 des Ausschnitts hat sich bei diesem Übergange in die beiden Halbkreise \((2/7, 1/3)\), \((1/3, 3/7)\) übertragen; zugleich treten zwei neue Randcurven \((0, 2/7)\) und \((3/7, 1/2)\) auf, welche bei \Go{de-fig-1-086}{Fig. 86} im Innern des Polygons mit anderen Randcurven zusammengebogen lagen. \NFolio{I}{373}Lagern wir neben den so gewonnenen Parallelstreifen etwa nach rechts hin noch 13 weitere mit ihm abwechselnd symmetrische und congruente an, so haben wir einen Fundamentalbereich für \(\Gamma_{168}\) hergestellt.

\Figure{1-088}{Fig.~88.}
Zum Schluss wollen wir wieder ein System von Erzeugenden für die \(\Gamma_{168}\) berechnen.

Wir berücksichtigen zu dem Zwecke zuvörderst diejenigen Randcurven des Fundamentalpolygons, die, wie wir gerade entwickelten, erst beim Fortgang zur \(\omega\)-Halbebene entstehen. Da haben wir zuerst die beiden verticalen Geraden einander zuzuordnen, die rechts und links \(F_{168}\) abschliessen; die eine geht in die andere durch die Substitution:
\[\omega'=\omega+7 \tag{1}\]
über. Ferner sind einander zugeordnet die Randcurven \((0, 2/7)\) und \((47/7, 7)\), und ihnen entspricht in derselben Weise:
\[\omega'=\frac{48\omega-7}{7\omega-1}. \tag{2}\]
Lassen wir \(\nu\) der Reihe nach die Werte 1, 2, \(\cdots\), 6 durchlaufen, so sind \((\nu-2/7, \nu)\) und \((\nu, \nu+2/7)\) sechs fernere Paare zugeordneter Randcurven; die bezüglichen sechs Substitutionen sind:
\[\omega'=\frac{(1+7\nu)\omega-7\nu^2}{+7\omega+(1-7\nu)}. \tag{3}\]
Desgleichen haben wir für \(\nu=0,\penalty300  1,\penalty300  \cdots,\penalty300  6\) sieben Paare einander zugeordneter Randcurven in \((\nu+3/7, \nu+1/2)\), \((\nu+1/2, \nu+4/7)\); ihnen gehören die sieben Operationen zu:
\[\omega'=\frac{(15+28\nu)\omega-7(1+2\nu)^2}{28\omega-(13+28\nu)}. \tag{4}\]

Jetzt bleiben noch diejenigen Randcurven, die auch bereits in \Go{de-fig-1-086}{Fig. 86} als solche fungierten. Wir haben da erstlich die sieben Paare \((\nu+2/7, \nu+1/3)\), \((\nu+8/3, \nu+19/7)\) für \(\nu=0,\penalty300  1,\penalty300  \cdots,\penalty300  6\) mit den sieben bezüglichen Substitutionen:
\[\omega'=\frac{(113+42\nu)\omega-7(5+18\nu+6\nu^2)}{42\omega-(13+42\nu)}. \tag{5}\] \NFolio{I}{374}Wir haben dann noch, \(\nu\) in derselben Bedeutung beibehalten, die sieben Paare \((\nu+1/3, \nu+3/7)\), \((\nu+18/7, \nu+8/3)\), denen wir ebenso viele Substitutionen zuordnen:
\[\omega'=\frac{(55+21\nu)\omega-21(1+3\nu+\nu^2)}{21\omega-(8+21\nu)}. \tag{6}\]

\emph{Die unter \((1)\) bis \((6)\) namhaft gemachten Substitutionen, insgesamt \(29\) an Zahl, bilden ein System von Erzeugenden für unsere Untergruppe \(\Gamma_{168}\).}

\SecHead{\SecMark{1-2-6-s9}{§ 9. Die endliche Gruppe G₁₆₈. Die Untergruppen G₇ und G₂₁ der G₁₆₈}}{§ 9.}{Die endliche Gruppe \(G_{168}\). Die Untergruppen \(G_7\) und \(G_{21}\) der \(G_{168}\).}
Sehen wir die Operationen von \(\Gamma_{72}\) oder \(\Gamma_{168}\) als unter einander nicht wesentlich verschieden an, so reduciert sich die Modulgruppe \(\Gamma\) auf nur 72 bez. 168 verschiedene Operationen, welche in bekannter Weise eine \(G_{72}\) bez. \(G_{168}\) bilden. Die letztere, als die für später wichtigere Gruppe, wollen wir hier noch besonders verfolgen und uns speciell über deren Structur unterrichten.

Die Gruppe \(G_{168}\) der Ordnung 168 haben wir als eine Gruppe eindeutiger Transformationen der geschlossenen Fläche \(F_{168}\) in sich zu deuten. Man wolle also bemerken, dass die Zerlegung dieser \(G_{168}\) in ihre Untergruppen eine Aufgabe ist, die sich ihrer Eigenart nach der Zerlegung der Ikosaedergruppe an die Seite stellt. In der That, wir fanden in \Go{de-1-2-6-s4}{§ 4} eine ausgezeichnete Untergruppe \(\Gamma_{60}\) von \(\Gamma\), deren Fundamentalpolygon, zweckmässig zusammengelegt, die ikosaedrisch geteilte Kugel giebt. Die bezügliche \(G_{60}\) konnten wir somit als die Gruppe der Ikosaederdrehungen deuten und eben durch Zuhilfenahme des Ikosaeders ihre Structur erfahren. Entsprechend werden wir nun unsere \(G_{168}\) in ihrer geometrischen Form als Gruppe der Transformationen der \(F_{168}\) in sich auf ihre Structur untersuchen. Dabei haben wir Gelegenheit, die schon wiederholt betonte, sehr viel grössere Brauchbarkeit des in \Go{de-fig-1-086}{Fig. 86} dargestellten Polygons vor der geschlossenen Fläche \(F_{168}\) zu erkennen\Fn{Eine solche geschlossene Fläche \(F_{168}\) wird hier in der That notwendig sehr compliciert. Vergleiche übrigens wegen einer anderweitigen Versinnlichung einer solchen Fläche die Abhandlung von Hrn. \Name{Haskell}, \emph{Über die zur Curve} \[\lambda^3\mu+\mu^3\nu+\nu^3\lambda=0\] \emph{im projectiven Sinne gehörige mehrfache Überdeckung der Ebene} (Göttinger Dissertation, 1889).}.

In der Structur unserer \(G_{168}\) lässt sich interessanter Weise eine Analogie zur Structur der Ikosaedergruppe bis in's einzelne verfolgen. Wir wählen demgemäss den Vergleich der \(G_{168}\) mit der Ikosaedergruppe bei den folgenden Entwicklungen zum Ausgangspunkt.

\NFolio{I}{375}Auf dem Ikosaeder, das wir kurz als \(F_{60}\) bezeichnen werden, lagen zwölf Punkte \(c\), um mit ihnen zu beginnen. Diesen zwölf Punkten \(c\) waren sechs gleichberechtigte cyclische Untergruppen \(G_5\) der \(G_{60}\) zugeordnet, deren einzelne zwei Punkte \(c\) zu Fixpunkten besass, während sich bei Ausführung dieser \(G_5\) die übrigen zehn Punkte \(c\) in zwei Reihen zu je fünf cyclisch permutierten. Ganz analog bei unserer \(G_{168}\): Da haben wir 24 Punkte \(c\) und man fasse nun zunächst insonderheit denjenigen in's Auge, der im Mittelpunkt der \Go{de-fig-1-086}{Fig. 86} gelegen ist. Drehung durch den Winkel \(\frac{2\pi}{7}\) um diesen Punkt transformiert das Polygon \(F_{168}\) in sich, und nun entspringt ersichtlich durch Wiederholung dieser Drehung eine in der \(G_{168}\) enthaltene cyclische \(G_7\). Man sehe nach, wie sich bei Ausübung dieser \(G_7\) die anderen 23 Punkte \(c\) verhalten. Zwei Kränze von je sieben solchen Punkten erblickt man direct im Innern des Polygons \Go{de-fig-1-086}{Fig. 86}; die 7 Punkte des einzelnen Kranzes vertauschen sich bei der \(G_7\) offenbar cyclisch. Ein dritter Kranz von 7, sich ebenso verhaltenden Punkten liegt in denjenigen Punkten \(c\) von \(F_{168}\) vor, deren Umgebungen jedesmal durch die Randcurven des Polygons in zwei Teile zerlegt erscheinen. Endlich bleiben auf \(F_{168}\) noch zwei Punkte \(c\), diejenigen nämlich, welche sich bei Zusammenlegung des Polygons aus den 14 Ecken desselben zusammensetzen; man überzeugt sich sofort, dass diese beiden Punkte \(c\) Fixpunkte unserer \(G_7\) sind. Fassen wir zusammen, so haben wir: \emph{Die gefundene \(G_7\) hat drei Punkte \(c\) zu Fixpunkten, während sich die übrigen \(21\) Punkte \(c\) bei Ausführung der \(G_7\) in drei Systemen zu je sieben cyclisch permutieren.}

So führt nun überhaupt jeder der 24 Punkte \(c\) zur Aufstellung einer cyclischen \(G_7\), welcher er als Fixpunkt zugehört, und da alle 24 Punkte \(c\) bezüglich der \(G_{168}\) mit einander äquivalent sind, so werden alle so entspringenden \(G_7\) innerhalb der Gesamtgruppe \(G_{168}\) gleichberechtigt sein\Fn{Man erinnere sich hier des „Ikos.“ p. 12 angegebenen, auch bereits oben in II, 3 wiederholt zur Geltung gekommenen Princips über Gleichberechtigung solcher Operationen, deren Fixpunkte äquivalent sind.}. Inzwischen gelangen wir auf diese Weise keineswegs zu 24 verschiedenen \(G_7\); vielmehr überzeuge man sich etwa durch Heranziehung der oben besonders betrachteten \(G_7\), dass, wenn die zu \(c_1\) im eben gemeinten Sinne gehörige \(G_7\) auch noch \(c_2\) und \(c_3\) zu Fixpunkten besitzt, eben diese beiden letzteren Punkte \(c_2\), \(c_3\) von sich aus gerade zu der nämlichen \(G_7\) führen. Immer drei der 24 Punkte \(c\) geben also dieselbe \(G_7\), so dass wir schliessen: \emph{In der \(G_{168}\) giebt es \(8\) gleichberechtigte cyclische Untergruppen \(G_7\) der Ordnung \(7\).} Diesen acht Gruppen entsprechend ordnen sich die 24 Punkte \(c\) zu je drei in 8 Tripel zusammen, \NFolio{I}{376}eine Anordnung, deren wir im folgenden Paragraphen und späterhin noch häufig zu gedenken haben. Es entspricht diese Anordnung übrigens der Verteilung der 12 Ikosaederecken auf 6 Paare einander gegenüberliegender.

Jetzt bringen wir sofort die in \Go{de-1-2-5-s7}{§ 7} des vorigen Kapitels (\Go{de-f-I-322}{p. 322}) allgemein entwickelten gruppentheoretischen Schlussweisen in Anwendung. Die einzelne \(G_7\) als eine unter 8 gleichberechtigten Gruppen ist im ganzen mit \(168:8=21\) Operationen der \(G_{168}\) vertauschbar, die eine \(G_{21}\) bilden. \emph{So entspringen acht gleichberechtigte Untergruppen \(G_{21}\) der Ordnung \(21\)}, die ersichtlich den 6 gleichberechtigten \(G_{10}\) des Ikosaeders entsprechen. In der That ist diese Analogie auch geometrisch vollständig durchführbar, was im folgenden Paragraphen geleistet wird. Wir beginnen dabei mit einer erneuten Betrachtung der geometrischen Verhältnisse, und führen insbesondere ein neues Element der Anschauung, die 28 \emph{Symmetrielinien} der \(F_{168}\) ein. Vermöge derselben erfahren wir dann auch Näheres über die Structur der gerade gefundenen acht \(G_{21}\); wir lernen zugleich eine Reihe weiterer Untergruppen der \(G_{168}\) kennen, deren Gesamtheit wir überhaupt im Laufe der gerade vorliegenden Paragraphen aufstellen werden.

\SecHead{\SecMark{1-2-6-s10}{§ 10. Die 28 Symmetrielinien der F₁₆₈ und die Untergruppen G₃ und G₆ der G₁₆₈}}{§ 10.}{Die 28 Symmetrielinien der \(F_{168}\) und die Untergruppen \(G_3\) und \(G_6\) der \(G_{168}\).}
Wie wir die Ikosaederteilung in \Go{de-fig-1-031}{Fig. 31} (\Go{de-f-I-106}{p. 106}) darstellten, wird sie durch 15 grösste Kreise der Kugel bewerkstelligt, welche mit einander bezüglich der \(G_{60}\) äquivalent waren und durchgehends Symmetriekreise der gemeinten Teilung darstellten. Wollen wir die analogen Verhältnisse für unsere regulär-symmetrische, geschlossene Fläche \(F_{168}\) untersuchen, so wird auch hier jede Linie ihrer Einteilung eine Symmetrielinie dieser Teilung sein; \emph{wir werden also jede solche Linie kurz als eine Symmetrielinie der Fläche \(F_{168}\) bezeichnen.} Man verfolge nun zuvörderst an der ebenen \Go{de-fig-1-086}{Fig. 86} eine einzelne solche Symmetrielinie, etwa diejenige, welche vertical durch die Mitte dieser Figur hindurchzieht. Um zu beurteilen, wie sich diese Linie über ihre in \Go{de-fig-1-086}{Fig. 86} eintretenden beiden Endpunkte hinaus auf der Fläche fortsetzt, müssen wir vorab mit Hilfe der Zuordnung der Randcurven nachsehen, wie sich die an den Ecken des Polygons gelegenen Dreiecke zu den Umgebungen der beiden bezüglichen Punkte \(c\) der Fläche zusammenfügen. Da ist es denn unschwer zu erkennen, dass sich die Randcurven 5 und 10 (\Go{de-fig-1-086}{Fig. 86}) auf der geschlossenen Fläche zu einer Linie zusammenlegen, die im Verein mit dem unserer verticalen Geraden entsprechenden Curvenstück eine auf der Fläche \(F_{168}\) \NFolio{I}{377}geschlossene Symmetrielinie abgiebt. Diese Symmetrielinie besteht im ganzen aus 18 Dreiecksseiten. Die Reihenfolge der auf ihr liegenden Punkte \(a\), \(b\), \(c\) ist in \Go{de-fig-1-089}{Fig. 89} angegeben, die einen längs der Symmetrielinie aus der geschlossenen Fläche ausgeschnittenen Gürtel in schematischer Weise versinnlicht.

Aus der in \Go{de-fig-1-089}{Fig. 89} mitgeteilten Zeichnung wolle man nun insbesondere entnehmen, dass jede der drei Arten von Dreiecksseiten, die es giebt, sich mit sechs Seiten an der Bildung unserer Symmetrielinie beteiligt. Es folgt daraus der wichtige Satz, \emph{dass alle Symmetrielinien unserer \(F_{168}\) mit einander äquivalent sind.} Auf einer beliebig vorgegebenen Symmetrielinie greife man nämlich irgend eine Dreiecksseite auf. Zu letzterer lässt sich auf der hierneben dargestellten Symmetrielinie sofort eine äquivalente Seite auffinden. Da wird dann diejenige Operation der \(G_{168}\), welche die erste dieser Seiten in die zweite transformiert, zugleich die eine Symmetrielinie in die andere überführen. Indem also alle Symmetrielinien die durch \Go{de-fig-1-089}{Fig. 89} versinnlichte Gestalt besitzen, werden sie insbesondere alle aus je 18 Dreiecksseiten bestehen. Aus der Gesamtzahl der \(3\cdot 168\) Dreiecksseiten entstehen sonach im ganzen \(3\cdot 168:18=28\) Symmetrielinien. Daher das wichtige Resultat, welches dem zu Anfang angegebenen Satze von der Ikosaederteilung entspricht: \emph{Die regulär-symmetrische Teilung unserer Fläche \(F_{168}\) wird durch \(28\) unter einander äquivalente Symmetrielinien bewerkstelligt.} (Man vgl. Math. Ann. Bd. 14, p. 465).

\Figure{1-089}{Fig.~89.}
Indem die einzelne Symmetrielinie durch die 168 Operationen der \(G_{168}\) nur in 28 Symmetrielinien übergeführt wird, muss sie durch \(168:28=6\) Operationen in sich transformiert werden; dieselben bilden notwendig eine \(G_6\). Constatieren wir also: \emph{Den \(28\) unter einander äquivalenten Symmetrielinien entsprechen \(28\) gleichberechtigte Untergruppen \(G_6\) sechster Ordnung der \(G_{168}\)}\Fn{Man könnte zunächst glauben, dass die einzelne \(G_6\) immer zugleich mehrere Symmetrielinien in sich überführen möchte, wobei dann die Zahl der \(G_6\) ein Teiler von 28 wäre, aber nicht 28 selbst. Das würde aber wider die gleich zu besprechende Thatsache streiten, dass die in der einzelnen \(G_6\) enthaltene \(G_3\) nur \emph{zwei} von den 56 Punkten \(b\) zu Fixpunkten hat.}. Solches wird durch \Go{de-fig-1-089}{Fig. 89} unmittelbar \NFolio{I}{378}zur Evidenz gebracht, und wir erkennen dabei zugleich in unseren \(G_6\) Untergruppen der \(G_{168}\) vom \emph{Diedertypus}. In der That wird ja unsere in \Go{de-fig-1-089}{Fig. 89} dargestellte Symmetrielinie zuvörderst durch eine Operation der Periode drei in sich übergeführt, welche sich schematisch als Drehung durch 120° um den Mittelpunkt der Figur darstellt. Fürs zweite wird die gemeinte Linie ersichtlich noch durch drei Operationen der Periode zwei in sich übergeführt, die auf dieser Linie in \(a_1\), \(a_4\) bez. \(a_2\), \(a_5\) und \(a_3\), \(a_6\) je ein Paar von Fixpunkten besitzen; man kann sich diese Operationen als Umklappungen der Figur um drei sich in ihrem Mittelpunkte kreuzende Durchmesser denken.

Den Diedertypus der in Rede stehenden \(G_6\) können wir hier anschaulich sogar noch weiter verfolgen, indem wir nämlich in unserer geteilten Fläche \(F_{168}\) ein der \Go{de-fig-1-013}{Figur 13} (\Go{de-f-I-72}{p. 72}) entsprechendes Gerüst von vier Symmetrielinien aufsuchen. Die Diederteilung besitzt drei äquivalente Kreise, die gemeinsam durch zwei, einander diametrale Punkte der Kugel laufen, und einen vierten, jene orthogonal schneidenden Kreis (cf. \Go{de-fig-1-013}{Fig. 13}). Diesem letzteren Kreise müssen wir offenbar die Symmetrielinie der \Go{de-fig-1-089}{Fig. 89} entsprechend setzen, während die anderen drei Kreise der Diederteilung den durch die Punkte \(a\) der \Go{de-fig-1-089}{Fig. 89} ziehenden anderen Symmetrielinien gegenüber zu stellen sind. Wolle man jetzt diese Symmetrielinien in \Go{de-fig-1-086}{Fig. 86}, \Go{de-f-I-370}{p. 370}, verfolgen. Da wird man das interessante Resultat erblicken: \emph{Die Symmetrielinie durch \(a_1\) zieht auch durch \(a_4\), diejenige durch \(a_2\) durch \(a_5\), die durch \(a_3\) durch \(a_6\); besagte drei Symmetrielinien gehen überdies gemeinsam durch die beiden mit \(b_1\) und \(b_2\) bezeichneten Punkte der Fig. \(86\), abgesehen aber von \(b_1\) und \(b_2\) haben keine zwei unter ihnen einen Punkt gemeinsam.} Wir haben also in der That der \(G_6\) entsprechend auf der \(F_{168}\) eine Figur, die durchaus an die Diederconfiguration erinnert.

Jetzt aber schliessen wir sofort weiter: \emph{Die beiden soeben mit \(b_1\) und \(b_2\) bezeichneten Punkte müssen Fixpunkte der in der betrachteten \(G_6\) enthaltenen cyclischen \(G_3\) sein.} Das beweist man vermittelst der \Go{de-fig-1-086}{Fig. 86} auch leicht direct. In der That setze man in derselben das Ausgangsdreieck dem an der gemeinsamen Spitze der 7\textsuperscript{ten} und 8\textsuperscript{ten} Randcurve liegenden Doppeldreiecke entsprechend und lasse von hier aus weiter benachbarten Dreiecken immer im gleichen Sinne benachbarte entsprechen. Da wird man finden, dass der Punkt \(b_1\), wie \(b_2\), sich selbst zugeordnet ist, dass aber dies auch die einzigen Fixpunkte der bezüglichen \(G_3\) sind. Merken wir uns also den Satz: \emph{In der \(G_{168}\) giebt es \(28\) cyclische Untergruppen \(G_3\) von der dritten Ordnung; jede derselben besitzt zwei zu den Punkten \(b\) gehörige Fixpunkte.} Das stimmt denn \NFolio{I}{379}damit überein, dass wir auf der Fläche \(F_{168}\) in der That 56 unter einander äquivalente Punkte \(b\) zu verzeichnen hatten\Fn{Erinnern wir hier wieder kurz an die entsprechenden Untergruppen der \(G_{60}\). Den 28 \(G_3\) des Textes entsprechen dort 15 \(G_2\), bei deren Operationen die 15 Symmetriekreise des Ikosaeders bez. in sich verschoben werden. Im ganzen aber wird die einzelne Symmetrielinie durch die 4 Operationen einer Vierergruppe \(G_4\) in sich transformiert, wobei diese \(G_4\) offenbar den obigen \(G_6\) entsprechen. Darin freilich liegt eine Abweichung, dass eine einzelne dieser \(G_4\) immer zugleich drei Symmetriekreise in sich überführt, so dass die Zahl gleichberechtigter \(G_4\) auf \(15:3=5\) zurückgeht.}.

Kehren wir nun noch kurz zur Betrachtung der im vorigen Paragraphen gewonnenen acht gleichberechtigten \(G_{21}\) zurück. Die sieben Geraden, welche in \Go{de-fig-1-086}{Fig. 86}, \Go{de-f-I-370}{p. 370}, durch die Mitte des Polygons hindurchziehen, vereinen sich mit den sieben Paaren von Randcurven zu ebenso vielen Symmetrielinien. Diese sieben Symmetrielinien gehen allesamt durch die drei Fixpunkte \(c_1\), \(c_3\), \(c_5\) der ursprünglich studierten \(G_7\), haben aber übrigens keinen Schnittpunkt gemeinsam. Hierin liegt, wie man bemerkt, eine sehr einfache Definition der Tripel zusammengehöriger Punkte \(c\)\Fn{Man ziehe hier und weiterhin immer wieder das Ikosaeder zum Vergleich in Betracht, ohne dass wir dies ins einzelne stets besonders ausführen.}. Da ziehe man nun die \(G_3\) heran, welche zu einer dieser sieben Symmetrielinien im soeben dargelegten Sinne gehört. Aus \Go{de-fig-1-089}{Fig. 89} sieht man, dass die Operationen der \(G_3\) die drei Punkte \(c_1\), \(c_3\), \(c_5\) cyclisch permutieren, und aus dem Umstande entnimmt man leicht das Resultat, dass die Operationen der \(G_3\) mit der zu den Fixpunkten \(c_1\), \(c_3\), \(c_5\) gehörigen \(G_7\) vertauschbar sind. \emph{Jene sieben Symmetrielinien liefern also \(7\) \(G_3\) und deren von der Identität verschiedene \(14\) Operationen bilden im Verein mit der \(G_7\) die dieser Gruppe zugeordnete \(G_{21}\).} Die Structur der Gruppen \(G_{21}\) ist damit vollständig aufgewiesen; man könnte dieselben als \emph{halbmetacyclische} Gruppen bezeichnen (cf. unten II, 9).

\SecHead{\SecMark{1-2-6-s11}{§ 11. Die 21 kürzesten Linien der F₁₆₈ und die Untergruppen G₈, G₄, G₂ in der G₁₆₈}}{§ 11.}{Die 21 kürzesten Linien der \(F_{168}\) und die Untergruppen \(G_8\), \(G_4\), \(G_2\) in der \(G_{168}\).}
Um eine Reihe weiterer Untergruppen der \(G_{168}\) aufzustellen, haben wir in \Go{de-fig-1-086}{Fig. 86} eine einzelne Bahncurve derjenigen, übrigens hyperbolischen Substitution von \(s\) durch das Polygon gelegt, welche die Randcurve 10 in die zugeordnete Randcurve 5 überführt. Auf der geschlossenen Fläche \(F_{168}\) wird die eben gemeinte Bahncurve eine geschlossene Linie liefern, und um für diese einen zweckmässigen Namen zu besitzen, benennen wir sie (auf Grund einer nahe liegenden Überlegung) als \emph{eine kürzeste Linie auf der Fläche \(F_{168}\)}. Wie \NFolio{I}{380}man sieht, durchzieht diese kürzeste Linie nur acht freie, sowie acht schraffierte Dreiecke des Polygons\Fn{Will man etwa bezweifeln, dass die 8 Punkte \(a\) dieser Dreiecke zugleich auf einer Bahncurve der Teilung \((2, 3, 7)\) gelegen sein\Sic{k055}, so setze man an Stelle der punktierten Linie die in die Figur gleichfalls aufgenommene Zickzacklinie; diese letztere leistet für unsere Zwecke dasselbe, wie jene.}. Wir wollen diese acht Dreiecke jeder Art mit den Nummern 1, 2, \(\cdots\), 8 belegen, und zwar nummerieren wir dabei in der Reihe von links nach rechts. Hier ist nun sofort evident: Wird ein von der kürzesten Linie durchzogenes Dreieck in eines der acht anderen, mit ihm gleichartigen transformiert, so geht die kürzeste Linie in sich über, und zugleich giebt es in der \(G_{168}\) keine andere als diese acht Operationen, welche die betrachtete Linie in sich transformieren. Durch oft geübte Schlussweise folgt hieraus: \emph{Es giebt auf der geschlossenen Fläche überhaupt \(168:8=21\) kürzeste Linien beschriebener Art; dieselben sind alle unter einander äquivalent.}

Die acht Operationen, welche unsere in \Go{de-fig-1-086}{Fig. 86} gezogene kürzeste Linie in sich überführen, bilden eine Untergruppe \(G_8\) vom Diedertypus. Wolle man nämlich das oben mit der Nummer 1 belegte freie Dreieck in das dritte überführen, so hat man damit eine Operation der Periode 4 charakterisiert, wie aus der Figur unmittelbar ersichtlich. Ausser dieser \(G_4\) gehören der \(G_8\) noch vier Operationen der Periode zwei an, deren einzelne jedesmal zwei von den 8 auf der kürzesten Linie gelegenen Punkten \(a\) zu Fixpunkten hat; in der That wird z. B. diejenige Operation der \(G_{168}\), welche die freien Dreiecke 1, 2 permutiert, zugleich auch die freien Dreiecke 5, 6 austauschen, wie man aufs leichteste mit Hilfe der kürzesten Linie selbst darthut u. s. w. Der Diedertypus der \(G_8\) ist damit zur Evidenz gebracht.

Wird durch die in Rede stehende \(G_8\) nur die \emph{eine} kürzeste Linie in sich übergeführt, von deren Betrachtung wir hier ausgingen, so giebt es in der \(G_{168}\) ersichtlich 21 gleichberechtigte Diedergruppen \(G_8\). Dem gegenüber könnte es freilich auch eintreten, dass durch die fragliche \(G_8\) nicht nur eine, sondern immer zugleich mehrere, etwa drei kürzeste Linien in sich übergeführt würden, wobei es dann nur 7 gleichberechtigte \(G_8\) gäbe. Um hierüber zu entscheiden, bemerke man, dass in jeder \(G_8\) eine cyclische \(G_4\), in jeder solchen \(G_4\) aber eine cyclische \(G_2\) ausgezeichnet enthalten ist; können wir zeigen, dass die Zahl der gleichberechtigten \(G_2\) in der \(G_{168}\) 21 ist, so gilt dasselbe von der Anzahl der \(G_4\) und der \(G_8\).

Als Erzeugende der in der oben besonders betrachteten \(G_4\) enthaltenen \(G_2\) werden wir diejenige Operation bezeichnen, welche das \NFolio{I}{381}freie Dreieck 1 unserer kürzesten Linie in das freie Dreieck 5 überführt. Durch diese Operation wird aber ganz offenbar diejenige Symmetrielinie in sich übergeführt, die vertical durch die Mitte der \Go{de-fig-1-086}{Figur 86} zieht. Demgemäss wissen wir schon aus vorigem Paragraphen, dass besagte \(G_2\) auf dieser Symmetrielinie zwei Fixpunkte \(a\) hat; unsere \(G_2\) gehört also zu den Gruppen, bei deren Operationen Punkte \(a\) erhalten bleiben. Die Gesamtzahl dieser Punkte war 84. Möge also jede unserer \(G_2\) \(m\) Fixpunkte \(a\) besitzen, so wird die Anzahl gleichberechtigter Untergruppen \(G_2\) dieser Art offenbar \(\frac{84}{m}\) sein. Zur Bestimmung von \(m\) ist nun die in \Go{de-fig-1-087}{Fig. 87}, \Go{de-f-I-372}{p. 372}, gegebene Anordnung des Polygons sehr brauchbar. Diese Figur setzt sich aus vier abwechselnd indirect und direct kreisverwandten Quadranten zusammen, welche von den beiden durch den Punkt \(a_1\) der \Go{de-fig-1-087}{Fig. 87} gehenden Symmetriekreisen begrenzt werden. Betrachten wir nun diejenige der hier gemeinten Operationen der Periode zwei, welche \(a_1\) zum Fixpunkt hat. Dieselbe permutiert den ersten und dritten, sowie auch den zweiten und vierten unserer Quadranten. Jetzt wollen wir direct zusehen, welche Punkte \(a\) bei dieser Operation sich selbst zugeordnet sind. Offenbar kann ausser \(a_1\) kein Punkt \(a\), der im Innern des Polygons \Go{de-fig-1-087}{Fig. 87} liegt, sich selbst entsprechen. Weitere etwa vorhandene Fixpunkte der gedachten Operation haben wir also auf der Berandung unseres Polygons zu suchen. Da ist zuvörderst deutlich, dass die vier in \Go{de-fig-1-087}{Fig. 87} mit \(a_2\) bezeichneten Ecken für die geschlossene Fläche in der That einen Fixpunkt \(a\) unserer \(G_2\) liefern, während alle übrigen Ecken Punkte \(b\) oder \(c\) liefern. Der Rest der in Betracht kommenden Fixpunkte ist unter den von den Ecken verschiedenen Randpunkten \(a\) zu suchen. Nun geht bei \Go{de-fig-1-087}{Fig. 87} die Randcurve mit der Nummer \(\nu\) durch Ausführung der zu Grunde liegenden Operation in die \((\nu+16)^{\text{te}}\) Randcurve über. Soll also eine Randcurve einen Fixpunkt \(a\) der gesuchten Art tragen, so muss sie ersichtlich durch die für \Go{de-fig-1-087}{Fig. 87} geltende Zusammengehörigkeit der Ränder der \((\nu+16)^{\text{ten}}\) Randcurve zugewiesen sein. Wolle man demnach in der Tabelle der \Go{de-fig-1-087}{Fig. 87} nachsehen, wie oft die Differenz der Nummern einander zugewiesener Randcurven 16 ist. Das trifft zweimal ein, nämlich bei 5---21 und 12---28. Wir finden so in \(a_3\) und \(a_4\) noch zwei weitere Fixpunkte, ausser welchen nun aber noch andere nicht existieren. Es ist sonach \(m=4\) und wir gewinnen zusammenfassend das Resultat: \emph{Den \(21\) kürzesten Linien entsprechend giebt es in der \(G_{168}\) im ganzen \(21\) gleichberechtigte cyclische \(G_4\) und in ihnen ebenso viele cyclische \(G_2\); bei den Operationen der Periode \(4\) bleibt selbstverständlich} \NFolio{I}{382}\emph{kein Punkt der \(F_{168}\) fest, die einzelne \(G_2\) aber besitzt je vier von den \(84\) Punkten \(a\) zu Fixpunkten. Als eine unter \(21\) gleichberechtigten ist die einzelne \(G_2\) vertauschbar mit acht Operationen einer \(G_8\), und wir kommen so zurück zu den \(21\) gleichberechtigten Diedergruppen \(G_8\), die wir bereits oben kennen lernten}\Fn{Den 21 \(G_4\) der \(G_{168}\) entsprechen in der Ikosaedergruppe \(G_{60}\) die 10 \(G_3\) und den 21 Diedergruppen \(G_8\) der \(G_{168}\) die 10 Diedergruppen \(G_6\) der \(G_{60}\), wie wir später noch näher auf arithmetischem Wege darthun wollen.}.

Berechnen wir jetzt die Gesamtzahl der verschiedenen, nun zur Geltung gekommenen Operationen der \(G_{168}\). Die 8 \(G_7\) enthielten \(8\cdot 6\) verschiedene Operationen der Periode 7, die 28 \(G_3\) desgleichen \(28\cdot 2\) Operationen der Periode 3, die 21 \(G_4\) endlich \(21\cdot 3\) Operationen der Periode 4 bez. 2. Fügen wir ihnen hinterher noch die Identität hinzu, so sind das zusammen \(8\cdot 6+28\cdot 2+21\cdot 3+1=168\) Operationen. \emph{Im Vorhergehenden haben wir also alle Operationen der \(G_{168}\) berücksichtigt und daher alle cyclischen Untergruppen der \(G_{168}\) kennen gelernt.} An nichtcyclischen Untergruppen der \(G_{168}\) finden sich ausser den schon genannten \(G_{21}\), \(G_6\) und \(G_8\) aber noch zwei weitere Arten, zu deren Aufstellung wir sehr leicht von den 21 gleichberechtigten \(G_8\) aus gelangen, wie wir im folgenden Paragraphen zeigen wollen\Fn{Es schien zweckmässig, dabei an Stelle der bisherigen geometrischen Überlegungen nunmehr ein abstractes Schlussverfahren zu verwenden.}.

\SecHead{\SecMark{1-2-6-s12}{§ 12. Die Vierergruppen G₄ und Oktaedergruppen G₂₄ in der G₁₆₈}}{§ 12.}{Die Vierergruppen \(G_4\) und Oktaedergruppen \(G_{24}\) in der \(G_{168}\).}
Nennen wir \(v_1\) die Erzeugende einer cyclischen \(G_4\), die wir beliebig aus der Zahl der 21 gleichberechtigten Gruppen dieser Art auswählen; \(v_2\) sei eine von \(v_1^2\) verschiedene, mit \(G_4\) vertauschbare Operation der Periode zwei. Alsdann haben wir in
\[\begin{array}{cccc} 1, & v_1, & v_1^2, & v_1^3 \\ v_2, & v_2v_1, & v_2v_1^2, & v_2v_1^3 \end{array} \tag{1}\]
die Operationen einer der 21 gleichberechtigten Diedergruppen \(G_8\). Hier stehen in der zweiten Reihe lauter Operationen der Periode zwei, und es ist z. B. \(v_2v_1v_2v_1=1\), was wir auch
\[v_2^{-1}v_1v_2=v_1^{-1} \tag{2}\]
schreiben können; die Operation \(v_1\) wird also durch \(v_2\) in ihre inverse Operation transformiert.

Bemerke man jetzt, dass innerhalb unserer \(G_8\) die vier Operationen
\[v_1^2, \quad v_2, \quad v_2v_1^2, \quad 1 \tag{3}\] \NFolio{I}{383}für sich eine Untergruppe \(G_4\) vom Vierertypus bilden, wie aus (2) leicht folgt. Da man des weiteren aus (2) leicht \(v_1^{-1}v_2v_1=v_2v_1^2\) und \(v_1^{-1}(v_2v_1^2)v_1=v_2\) ableitet, so wird diese \(G_4\) durch \(v_1\) und sonach überhaupt durch alle Operationen der \(G_8\) in sich transformiert. In ganz analoger Weise bilden die vier Operationen
\[v_1^2, \quad v_2v_1, \quad v_2v_1^3, \quad 1 \tag{4}\]
ebenfalls eine Vierergruppe \(G_4'\), die wiederum mit allen Operationen der \(G_8\) vertauschbar ist\Fn{Wir kommen hiermit auf die Sätze über Gleichberechtigung der Untergruppen zweiter Ordnung einer Diedergruppe von geradem \(n\) zurück; man vergl. darüber „Ikos.“ p. 10, 11.}.

Ohne weiteres steht hiernach fest, dass wir innerhalb jeder der 21 \(G_8\) zwei Vierergruppen finden, von denen die eine mit \(G_4\), die andere mit \(G_4'\) gleichberechtigt sein wird. Aber es ist sehr zu betonen, dass wir solchergestalt nicht 21 verschiedene mit \(G_4\) gleichberechtigte Vierergruppen erhalten, sondern nur sieben. Bei Gewinnung der durch (3) gegebenen \(G_4\) gingen wir nämlich von derjenigen \(G_8\) aus, die \(v_1^2\) als ausgezeichnete Operation der Periode zwei enthielt. Gehen wir ein anderes Mal von der \(G_8\) aus, die \(v_2\) in solcher Weise enthält, so werden wir innerhalb dieser \(G_8\) zwei Vierergruppen finden, von denen eine gerade wieder die \(G_4\) der Operationen (3) ist, und ebenfalls gelangen wir zur nämlichen \(G_4\) von der \(G_8\) aus, die \(v_2v_1^2\) ausgezeichnet enthält. Daher geht in der That die Zahl der solcher Weise entstehenden gleichberechtigten Vierergruppen auf \(21:3=7\) zurück.

Indem übrigens dieselbe Bemerkung auf \(G_4'\) Anwendung findet, gewinnen wir zwei Systeme von je 7 Vierergruppen, wobei dem ersteren Systeme \(G_4\), dem anderen \(G_4'\) angehört. Die sieben Gruppen des einzelnen Systemes sind, wie wir schon bemerkten, unter einander gleichberechtigt; es tritt aber hierüber hinaus die Frage ein, ob die Gruppen des einen Systems mit denen des anderen gleichberechtigt sein mögen oder nicht. Sicher sind ja innerhalb der einzelnen \(G_8\) die beiden in ihr nachgewiesenen Vierergruppen nicht gleichberechtigt; aber es könnte sein, dass dieselben doch mit einander gleichberechtigt würden, sobald man von der \(G_8\) zur Gesamtgruppe \(G_{168}\) aufsteigt. Solches ist indes \emph{nicht} der Fall. Gäbe es nämlich 14 gleichberechtigte Vierergruppen, so müsste deren einzelne mit den \(168:14=12\) Operationen einer \(G_{12}\) vertauschbar sein. Nun wissen wir aber bereits, dass die einzelne Vierergruppe mit den 8 Operationen einer sie enthaltenden \(G_8\) vertauschbar ist; selbige \(G_8\) wäre somit in einer \(G_{12}\) enthalten, was \NFolio{I}{384}unmöglich ist. Wir haben solchergestalt das Resultat gewonnen: \emph{Es giebt in der \(G_{168}\) zwei Systeme von je sieben gleichberechtigten Vierergruppen \(G_4\); diese beiden Systeme sind unter einander \Sp{nicht} gleichberechtigt.}

Als eine unter sieben gleichberechtigten Untergruppen ist die einzelne Vierergruppe mit 24 Operationen der \(G_{168}\) vertauschbar, die eine \(G_{24}\) bilden. Wollen wir hier zum Schluss noch die Structur dieser \(G_{24}\) ein wenig näher untersuchen. \emph{Dass sie eine Vierergruppe ausgezeichnet enthält}, ist gerade nur die Umkehrung des vorletzten Satzes. \emph{Sie wird überdies diejenigen drei cyclischen \(G_4\) enthalten}, welche die drei, in jener Vierergruppe auftretenden Operationen der Periode zwei in sich schliessen. Die gemeinten drei cyclischen \(G_4\) enthalten zusammen zehn verschiedene Operationen der \(G_{24}\), und es bleiben also noch 14 weitere zurück, deren Eigenart wir noch zu bestimmen haben. Nun wird die einzelne unserer 7 \(G_{24}\) sicher wenigstens eine \(G_3\) enthalten\Fn{Zufolge des zu den Elementen der Gruppentheorie gehörenden Cauchy'schen Satzes.}. Solcher \(G_3\) haben wir 28 gleichberechtigte und nehmen jetzt an, dass sich jede derselben an \(\nu\) verschiedenen unter den 7 \(G_{24}\) beteilige. Dann werden sich offenbar \(28\nu\) \(G_3\) auf unsere 7 \(G_{24}\) verteilen (jede \(G_3\) so oft gezählt, als sie in den \(G_{24}\) auftritt), so dass auf die einzelne \(G_{24}\) im ganzen \(28\nu:7=4\nu\) Gruppen \(G_3\) entfallen. Diese liefern \(8\nu\) Operationen der Periode drei, welche sonach unter jenen 14 noch nicht bestimmten Operationen der \(G_{24}\) Platz finden müssen. Es ist demgemäss \(8\nu\leqq 14\), d. i. \(\nu=1\), \emph{so dass die \(G_{24}\) vier cyclische Untergruppen \(G_3\) enthält.} Nunmehr bleiben nur noch 6 Operationen der \(G_{24}\) unbekannt; diese können aber nur solche der Periode zwei sein, da die \(G_{168}\) anderweitige Operationen für die \(G_{24}\) nicht mehr zu liefern vermag. Merken wir uns also, \emph{dass in der \(G_{24}\) endlich noch \(6\) cyclische Untergruppen \(G_2\) enthalten sind.}

Die in der \(G_{24}\) nachgewiesenen cyclischen Untergruppen stimmen nun, was Zahl und Ordnung angeht, bis ins einzelne mit den cyclischen Untergruppen der \emph{Oktaedergruppe} überein, und auch der Umstand, dass unsere \(G_{24}\) eine Vierergruppe ausgezeichnet enthält, kommt auf eine wohlbekannte Eigenschaft der Oktaedergruppe zurück. In der That haben wir in unserer \(G_{24}\) eine Untergruppe vom Oktaedertypus vor uns, wie wir später sehen werden, übrigens auch hier ohne Mühe beweisen könnten. Indem wir uns vorbehalten, diesen Nachweis später zu erbringen, formulieren wir hier sogleich das Resultat: \emph{Es giebt in der \(G_{168}\) zwei Systeme von je sieben gleichberechtigten \NFolio{I}{385}Untergruppen \(G_{24}\) vom Oktaedertypus.} Damit sind nun aber, wie wir gleichfalls hier vorgreifend anführen, alle in der \(G_{168}\) überhaupt enthaltenen Untergruppen thatsächlich erschöpft\Fn{Die im letzten Paragraphen betrachteten Untergruppen stellen sich offenbar in Parallele mit den fünf Vierergruppen und den bezüglichen fünf Tetraedergruppen, die in der Ikosaedergruppe enthalten sind. Bemerke man übrigens auch noch, dass die \(G_{168}\), wie die \(G_{60}\), einfach ist, d. i. keine ausgezeichnete Untergruppe enthält, ein für später besonders wichtiger Umstand, den wir hier indessen nur erst beiläufig erwähnen können.}; es ist also das Problem, mit dem wir uns in den letzten Paragraphen beschäftigten, thatsächlich zu Ende geführt.

\ShortRule
Nunmehr würde sich die Aufgabe anschliessen, zur Modulgruppe selbst wieder zurückzugehen, um den gefundenen Untergruppen der \(G_{168}\) entsprechend ebenso viele Untergruppen siebenter Classe der Modulgruppe zu definieren und des näheren der Untersuchung zu unterwerfen. Hier werden aber keineswegs alle den Untergruppen der \(G_{168}\) entsprechenden Gruppen das gleiche Interesse verdienen. Behalten wir uns also vor, die gekennzeichnete Aufgabe späterhin nur für diejenigen der hier in Rede stehenden Untergruppen explicite durchzuführen, für welche der Gang unserer weiteren Entwicklung dies wünschenswert erscheinen lässt.

Überhaupt aber brechen wir hier die geometrischen Betrachtungen der letzten Kapitel ab. Der Verzweigungssatz hat uns in dem jetzt zu Ende geführten Kapitel auf Grund genauer Betrachtung der Figuren zur Kenntnis einer Reihe von Untergruppen geführt, deren Gewinnung auf dem durchlaufenen Wege deshalb keinen besonderen Schwierigkeiten begegnete, weil die bezüglichen Fundamentalpolygone noch übersichtlich genug gestaltet waren. Vermöge derselben Methodik könnten wir hier auch noch einige weitere ausgezeichnete Untergruppen vorlegen und der näheren Untersuchung unterziehen. Aber wir dürfen nicht verschweigen, dass diese concrete Art der geometrischen Betrachtungsweise zur expliciten Aufstellung von Untergruppen der Modulgruppe nur einen äusserst beschränkten Spielraum der Anwendung besitzt, da sich in der That die Polygone bei nicht mehr ganz niederen Anzahlen der sie zusammensetzenden Dreiecke nicht mehr direct überblicken lassen.

Wollen wir also in der expliciten Aufstellung der Untergruppen der Modulgruppe vorwärts kommen, so werden wir noch andere, über die unmittelbare geometrische Anschauung hinausgehende Hilfsmittel \NFolio{I}{386}zur Definition von Untergruppen heranziehen müssen. Solche entspringen für uns aus der \emph{arithmetischen Betrachtung} der Modulsubstitutionen, zu welcher wir nun übergehen wollen. Freilich bleibt auch da eine erschöpfende Theorie zunächst ausgeschlossen; wir gewinnen aber mit grosser Leichtigkeit eine Reihe bemerkenswerter neuer Resultate. In der That werden wir auf dem bezeichneten Wege in den nächsten Kapiteln zu einer ganzen Gattung wichtiger ausgezeichneter Untergruppen geführt, als deren niederste Specialfälle wir die \(\Gamma_6\), \(\Gamma_{12}\), \(\Gamma_{24}\), \(\Gamma_{60}\), \(\Gamma_{72}\) und \(\Gamma_{168}\) des gegenwärtigen Kapitels wiedererkennen werden.

\clearpage
\UnitStart{1-2-7}{3}{II, 7. Von den in der Modulgruppe enthaltenen Congruenzgruppen der nteⁿ Stufe}{4}
\NFolio{I}{387}\ChapNo{Siebentes Kapitel.}\ChapTitle{Von den in der Modulgruppe enthaltenen Congruenzgruppen der \(n^{\text{ten}}\) Stufe.}
Durch die bisherigen Erörterungen ist das gruppentheoretische Grundproblem in gewisser Weise zur Lösung gebracht. Wir können die Untergruppen durch ihre Fundamentalpolygone und damit jeweils durch ein System von erzeugenden Substitutionen definieren, und es ist z. B. die Aufzählung aller Untergruppen eines gegebenen endlichen Index \(\mu\) auf eine ausführbare Kette von Operationen zurückgeführt.

Haben wir solchergestalt einmal eine Untergruppe \(\Gamma_\mu\) gewonnen, so wird man doch nun sicher auch die tiefer gehende Frage aufwerfen können, welche arithmetischen Merkmale die besonderen in der \(\Gamma_\mu\) enthaltenen Modulsubstitutionen vor den übrigen voraus haben, denen zufolge jene Substitutionen, unter sich combiniert, immer nur wieder eine Substitution aus „ihrer“ Reihe erzeugen und also eine „Gruppe“ \(\Gamma_\mu\) bilden. Gewiss würde eine erschöpfende Behandlung dieser arithmetischen Seite des gruppentheoretischen Grundproblems ein notwendiges Glied in der vollständigen Lösung dieses Problems sein; aber die Umstände bringen es mit sich, dass wir in diesem Betracht zunächst noch weit von einer abschliessenden Behandlung unseres Problems entfernt sind. In der That bleibt in dem hiermit gekennzeichneten Gebiete für künftig durchzuführende Untersuchungen noch ein weiter Spielraum. Versuchen wir hier immerhin, wenigstens für die im vorigen Kapitel explicit aufgestellten Gruppen die arithmetische Fragestellung zu erledigen. Wir werden auf dem Wege wenigstens eine erste Classe von Untergruppen der Modulgruppe gewinnen, die wir auch arithmetisch zu beherrschen vermögen.

\SecHead{\SecMark{1-2-7-s1}{§ 1. Die Hauptcongruenzgruppe nter Stufe}}{§ 1.}{Die Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe.}
Die erste in der Reihe der Untergruppen \(\Gamma_{\{n\}}\) war die im vierten Kapitel \Go{de-f-I-270}{p. 270} u. f. untersuchte \(\Gamma_6\). Wir hatten dieselbe gleich anfangs auf arithmetischem Wege eingeführt, indem wir sie durch die Forderung \NFolio{I}{388}festlegten, dass die Coefficienten \(\beta\), \(\gamma\) ihrer Substitutionen gerade sein sollten, oder dass sie also alle den Congruenzen
\[\alpha\equiv\delta\equiv\pm 1, \quad \beta\equiv\gamma\equiv 0, \Mod{2}\]
genügenden Modulsubstitutionen erster Art enthalten sollte. Von hier aus gewinnen wir leicht einen ersten Gesichtspunkt für die vorgelegte Frage nach dem arithmetischen Charakter der Untergruppen, den wir etwa zuvörderst für die Gruppe \(\Gamma_{\{n\}}\) zu erforschen versuchen. Ein Blick auf die erzeugenden Substitutionen der \(\Gamma_{\{n\}}\) (Formel (3) \Go{de-f-I-360}{p. 360}) überzeugt uns, dass dieselben ohne Ausnahme den Congruenzen genügen:
\[\alpha\equiv\delta\equiv\pm 1, \quad \beta\equiv\gamma\equiv 0, \Mod{n}; \tag{1}\]
und nun bemerkt man sofort, \emph{dass ganz allgemein zwei Modulsubstitutionen erster Art:}
\[V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad V'=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}, \tag{2}\]
\emph{die beide den Congruenzen \((1)\) genügen, mit einander combiniert in}
\[VV'=\begin{pmatrix} \alpha\alpha'+\beta\gamma', & \alpha\beta'+\beta\delta' \\ \gamma\alpha'+\delta\gamma', & \gamma\beta'+\delta\delta' \end{pmatrix}\]
\emph{eine Substitution liefern, die wiederum den Congruenzen \((1)\) genügt. Alle Modulsubstitutionen erster Art, welche \((1)\) befriedigen, bilden sonach eine Untergruppe, die wir als Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe benennen und durch \(\Gamma_{\mu(n)}\) bezeichnen wollen}\Fn{Indem wir hier von einer \Sp{Haupt}congruenzgruppe \(n^{\text{ter}}\) Stufe sprechen, ist schon durch den Ausdruck angedeutet, dass wir späterhin noch andere Congruenzgruppen \(n^{\text{ter}}\) Stufe gewinnnen\Sic{k056} werden; man vgl. darüber \Go{de-1-2-7-s6}{§ 6} dieses Kapitels \Go{de-f-I-399}{p. 399}.}.

Die Gruppe \(\Gamma_{\{2\}}=\Gamma_6\) ist, wie wir sehen, mit der Hauptcongruenzgruppe 2\textsuperscript{ter} Stufe ohne weiteres identisch. Allgemein ist vorerst nur zu schliessen, dass \(\Gamma_{\{n\}}\) eine Untergruppe der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe ist; es bleibt aber noch zu entscheiden, ob \(\Gamma_{\{n\}}\) direct mit \(\Gamma_{\mu(n)}\) identisch ist oder nicht. Trifft ersteres zu, so haben wir den arithmetischen Charakter von \(\Gamma_{\{n\}}\) erschöpfend gekennzeichnet, indem wir in ihr die Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe erkennen; fällt indessen \(\Gamma_{\{n\}}\) mit dieser Hauptcongruenzgruppe nicht zusammen, so haben wir den arithmetischen Charakter der Substitutionen von \(\Gamma_{\{n\}}\) vermöge der Congruenzen (1) nur erst teilweise aufgewiesen. Welcher von beiden Fällen für das einzelne \(n\) zutrifft, wollen wir jetzt dadurch zur Entscheidung bringen, dass wir vor allen Dingen die Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe der näheren Betrachtung unterziehen. Überhaupt ist es diese Untergruppe, welche fortan im Mittelpunkt der Untersuchung stehen wird.

\NFolio{I}{389}Zur Ableitung eines ersten wichtigen Satzes transformiere man die beliebige Modulsubstitution erster Art \(V\) vermöge der Spiegelungen \(A\), \(B\), \(C\). Eine leichte Zwischenrechnung ergiebt:
\[\begin{gathered} A^{-1}VA=\begin{pmatrix} \alpha, & -\beta \\ -\gamma, & \delta \end{pmatrix}, \quad C^{-1}VC=\begin{pmatrix} \delta, & \gamma \\ \beta, & \alpha \end{pmatrix}, \\ B^{-1}VB=\begin{pmatrix} \alpha+\gamma, & \alpha-\beta+\gamma-\delta \\ -\gamma, & -\gamma+\delta \end{pmatrix}. \end{gathered}\]
Gehört \(V\) der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe an, so gilt ersichtlich ein Gleiches von jeder dieser drei Operationen, und somit folgt aus früheren Sätzen: \emph{Die Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe \(\Gamma_{\mu(n)}\) ist in der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnet.} Dieselbe erscheint demnach der Erweiterung durch irgend eine beliebig gewählte Spiegelung fähig. Dass sie übrigens im Sinne des vorigen Kapitels \emph{der \(n^{\text{ten}}\) Classe} angehört und also ein Verzweigungsschema \(\{2, 3, n\}\) besitzt, brauchen wir nicht erst noch ausführlich zu beweisen.

\SecHead{\SecMark{1-2-7-s2}{§ 2. Die Modulsubstitutionen modulo n betrachtet. Die zur Γμ₍ₙ₎ gehörende Gruppe Gμ₍ₙ₎}}{§ 2.}{Die Modulsubstitutionen modulo \(n\) betrachtet. Die zur \(\Gamma_{\mu(n)}\) gehörende Gruppe \(G_{\mu(n)}\).}
Zur ferneren Discussion treffen wir hier die Verabredung, dass irgend zwei Modulsubstitutionen \emph{einander modulo \(n\) congruent} heissen sollen, wenn die Congruenzen der ersten oder zweiten nachfolgenden Reihe zutreffen:
\[\left.\begin{aligned} &\alpha'\equiv\alpha, & &\beta'\equiv\beta, & &\gamma'\equiv\gamma, & &\delta'\equiv\delta \\ &\alpha'\equiv-\alpha, & &\beta'\equiv-\beta, & &\gamma'\equiv-\gamma, & &\delta'\equiv-\delta \end{aligned}\right\}\Mod{n}. \tag{1}\]
Wir drücken solches hinfort kurz durch die Formel
\[V'\equiv V, \Mod{n}\]
aus. Unter Gebrauch dieser Bezeichnungsweise wird man sagen können, \emph{dass \(\Gamma_{\mu(n)}\) aus allen mit der identischen Substitution \(1\) modulo \(n\) congruenten Substitutionen:}
\[V\equiv 1, \Mod{n} \tag{2}\]
\emph{besteht.}

Die somit definierte Congruenz der Modulsubstitutionen erster Art ist von folgenden Sätzen beherrscht: Ist eine von irgend zwei Substitutionen \(V\), \(V'\) (immer mod. \(n\) gedacht) der Identität congruent, so ist \(VV'\) mit der anderen congruent. Sind ein ander Mal zwei Substitutionen \(V\), \(V'\) unter einander congruent, so ist \(V'V^{-1}\equiv 1\); sind aber \(V\) und \(V'\) incongruent, so ist \(V'V^{-1}\) nicht mit der Identität congruent. Von den aufgestellten Sätzen gelten zugleich die Umkehrungen, wie man alles aufs leichteste durch Rechnung zeigt.

\NFolio{I}{390}Auf Grund dieser Verhältnisse folgt betreffs des zur \(\Gamma_{\mu(n)}\) im Sinne von II, 5 \Go{de-1-2-5-s1}{§ 1} gehörenden Schemas: \emph{Alle in der einzelnen Horizontalreihe angeordneten Substitutionen sind modulo \(n\) einander congruent, und umgekehrt sind keine, zwei verschiedenen Horizontalreihen angehörende Substitutionen modulo \(n\) congruent.} Und weiter: \emph{Die Anzahl \(\mu(n)\) der Horizontalreihen ist gleich der Anzahl modulo \(n\) incongruenter Modulsubstitutionen erster Art.} Nehmen wir demnach die Substitutionscoefficienten einer Modulsubstitution nur noch modulo \(n\) oder, wie wir kurz sagen wollen, unterscheiden wir die Modulsubstitutionen nur noch mod. \(n\), so reduciert sich die Gesamtgruppe \(\Gamma\) auf eine Gruppe \(G_{\mu(n)}\), welche der Hauptcongruenzgruppe, als einer ausgezeichneten Untergruppe, in bekannter Weise zugeordnet ist\Fn{Die erweiterte Modulgruppe \(\overline{\Gamma}\) reduciert sich in entsprechender Weise auf eine \(\overline{G}_{2\mu(n)}\) die aus \(G_{\mu(n)}\) etwa durch Zusatz der Operation \(A\) entspringt. Wir werden späterhin diese \(\overline{G}_{2\mu(n)}\) wieder mit in Betracht ziehen; bei den nächsten grundlegenden Betrachtungen wird es indes zweckmässig sein, \(G_{\mu(n)}\) allein im Auge zu behalten.}. \emph{Diese \(G_{\mu(n)}\) ist durch Vermittlung der Hauptcongruenzgruppe \(\Gamma_{\mu(n)}\) auf die Gesamtgruppe der Modulsubstitutionen isomorph bezogen.}

Um aber noch eine sehr viel bequemere Definition für die Operationen der Gruppe \(G_{\mu(n)}\) zu gewinnen, denken wir die Coefficienten einer beliebigen Modulsubstitution erster Art \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) mod. \(n\) auf ihre kleinsten nicht negativen Reste reduciert. Mögen auch diese Reste wieder \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) heissen, wo aber nun diese ganzen Zahlen im allgemeinen nur noch eine \emph{modulo \(n\) mit der Einheit congruente} Determinante haben:
\[\alpha\delta-\beta\gamma\equiv 1, \Mod{n}. \tag{3}\]
Reducieren wir jetzt die erste Horizontalreihe des gedachten Schemas mod. \(n\), so erhalten wir nur die \emph{zwei} verschiedenen Zahlquadrupel bezeichneter Art \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\) und \(\begin{pmatrix} n-1, & 0 \\ 0, & n-1 \end{pmatrix}\); reducieren wir entsprechend irgend eine andere Horizontalreihe, so erhalten wir bestimmte \emph{zwei} der Congruenz (3) genügende Zahlquadrupel:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \text{ und } \begin{pmatrix} n-\alpha, & n-\beta \\ n-\gamma, & n-\delta \end{pmatrix},\]
die mod. \(n\) stets verschieden sind. Überdies ist ersichtlich, dass sich keine zwei verschiedene Reihen auf dasselbe Paar von Zahlquadrupeln reducieren können. Nun aber gelingt es auf der anderen Seite (wie \NFolio{I}{391}wir sogleich ausführen) leicht, umgekehrt zu irgend einem der Congruenz (3) genügenden Zahlquadrupel eine mod. \(n\) congruente Modulsubstitution nachzuweisen. Wir haben also das Resultat: \emph{Der Index der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe ist halb so gross, als die Anzahl modulo \(n\) incongruenter Lösungen der Congruenz \((3)\). Die diesen Lösungen entsprechenden Zahlquadrupel \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) können wir als Operationen der Gruppe \(G_{\mu(n)}\) ansprechen.} Mit ihnen werden wir dann gerade wie mit Modulsubstitutionen rechnen, nur dass wir nach Combination zweier Operationen die Coefficienten jedesmal wieder modulo \(n\) reducieren; dabei ist natürlich stets zu beachten, dass je zwei Quadrupel \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) und \(\begin{pmatrix} n-\alpha, & n-\beta \\ n-\gamma, & n-\delta \end{pmatrix}\), die sich also, mod. \(n\) genommen, nur im Vorzeichen ihrer Zahlen unterscheiden, ein und dieselbe Operation der \(G_{\mu(n)}\) darstellen. Wir werden die Bezeichnung 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu(n)-1}\) für die solchergestalt definierten Operationen vom\Sic{k057} \(G_{\mu(n)}\) beibehalten und merken uns endlich noch an, \emph{dass die Gruppe \(G_{\mu(n)}\) aus ihren beiden Operationen:}
\[\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}, \quad \begin{pmatrix} 0, & 1 \\ n-1, & 0 \end{pmatrix},\]
\emph{die wir als Operationen der \(G_{\mu(n)}\) durch \(S\) und \(T\) bezeichnen werden, erzeugt werden kann.} In der That sind ja beim Isomorphismus der Gruppe \(G_{\mu(n)}\) und der Modulgruppe \(\Gamma\) diese beiden Operationen den Modulsubstitutionen \(S\) bez. \(T\) zugeordnet, welche letztere erzeugende Substitutionen der Modulgruppe \(\Gamma\) waren.

Ergänzend haben wir noch den soeben als richtig angenommenen Satz zu zeigen: Sind \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) irgend vier ganze, die Congruenz (3) befriedigende Zahlen, so lassen sich immer vier weitere ganze Zahlen \(a\), \(b\), \(c\), \(d\) derart bestimmen, dass
\[\alpha'=\alpha+na, \quad \beta'=\beta+nb, \quad \gamma'=\gamma+nc, \quad \delta'=\delta+nd\]
der Gleichung \(\alpha'\delta'-\beta'\gamma'=1\) Genüge leisten. Zum Beweise nehmen wir einfach \(a=0\) und können dann \(b\) jedenfalls so bestimmen, dass \(\beta'\) relative Primzahl gegen \(\alpha'\) ist. Ist nämlich \(\alpha'\) prim gegen \(n\), so kann man \(b\) so bestimmen, dass die Congruenz \(\beta'=\beta+nb\equiv 1, \Mod{\alpha'}\) erfüllt ist, worauf \(\beta'\) jedenfalls relativ prim zu \(\alpha'\) ist. Haben aber \(\alpha'\) und \(n\) Primfactoren gemein, so wird infolge (3) \(\beta'\) sicher durch diese nicht teilbar sein. Wolle man alsdann diese Primfactoren aus \(\alpha'\) abstreifen, wonach die gegen \(n\) relativ prime Zahl \(\alpha_0'\) rückbleiben möge. Dann können wir offenbar durch passende Wahl von \(b\) die Congruenz \(\beta'=\beta+nb\equiv 1, \Mod{\alpha_0'}\) befriedigen und finden so \NFolio{I}{392}ein gegen \(\alpha'\) primes \(\beta'\). Für die nun gefundenen \(\alpha'\), \(\beta'\) ist nach wie vor \(\alpha'\delta-\beta'\gamma\equiv 1, \Mod{n}\) und wir setzen dementsprechend:
\[\alpha'\delta-\beta'\gamma=1+en.\]
Ersetzt man in dieser Gleichung \(\gamma\) und \(\delta\) durch \(\gamma'\) und \(\delta'\), so ist
\[\alpha'\delta'-\beta'\gamma'-n(\alpha'd-\beta'c)=1+en,\]
und wenn hier endlich noch \(c\) und \(d\) der Bedingung \(\alpha'd-\beta'c=-e\) gemäss gewählt werden, was bei relativ primen \(\alpha'\), \(\beta'\) keine Schwierigkeiten hat, so entspringt in der That, was wir wollten:
\[\alpha'\delta'-\beta'\gamma'=1.\]

\SecHead{\SecMark{1-2-7-s3}{§ 3. Von den homogenen Modulsubstitutionen und ihren Gruppen. Die homogene Hauptcongruenzgruppe nter Stufe}}{§ 3.}{Von den homogenen Modulsubstitutionen und ihren Gruppen. Die homogene Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe.}
In den voraufgehenden Kapiteln, wo die Betrachtung der Modulteilung und der in ihr abgegrenzten Fundamentalpolygone durchaus im Vordergrunde stand, war der Gebrauch der nicht-homogenen Modulsubstitutionen allein am Platze. Für den Rest des gegenwärtigen Abschnitts nimmt indessen die Untersuchung, wie wir bereits sagten, einen vorwiegend arithmetischen Charakter an, wodurch es zweckmässig wird, fortan auch wieder die homogenen Modulsubstitutionen
\[\omega_1'=\alpha\omega_1+\beta\omega_2, \quad \omega_2'=\gamma\omega_1+\delta\omega_2 \tag{1}\]
heranzuziehen. In dieser Gestalt lernten wir unsere Substitutionen ja allererst kennen (cf. \Go{de-f-I-57}{p. 57} u. f.), und wir haben bereits im vierten Kapitel des ersten Abschnitts (\Go{de-f-I-143}{p. 143}) die Gesamtheit der Substitutionen (1) als homogene Modulgruppe bezeichnet und deren hemiedrischen Isomorphismus zur nicht-homogenen Modulgruppe aufgewiesen. Hernach (Note zu \Go{de-f-I-219}{p. 219}) erkannten wir in den beiden Substitutionen
\[\begin{aligned} &S: & &\omega_1'=\omega_1+\omega_2, & &\omega_2'=\omega_2, \\ &T: & &\omega_1'=-\omega_2, & &\omega_2'=\omega_1 \end{aligned}\]
ein System von Erzeugenden für die homogene Modulgruppe, um auch hieran noch kurz zu erinnern.

Auch noch weiter hätten wir im Verlaufe des gegenwärtigen Abschnitts an einigen Stellen der homogenen Modulsubstitutionen gedenken können. Direct zu ihnen wurden wir z. B. in Kap. 3 geführt, als es sich um Transformation und Äquivalenz der quadratischen Formen handelte (cf. \Go{de-f-I-244}{p. 244}). Vor allem aber hätten wir auch im ersten Kapitel die homogenen Modulsubstitutionen heranziehen können, um von den cyclischen Gruppen zu handeln, die durch Wiederholung der einzelnen unter jenen Substitutionen erzeugt werden. Stellen wir hier nachträglich in dieser Hinsicht einige Sätze zusammen.

\NFolio{I}{393}Durch den Isomorphismus unserer beiden Gruppen ist der Identität 1 der nicht-homogenen Modulgruppe eine ausgezeichnete Untergruppe zweiter Ordnung der homogenen Modulgruppe zugeordnet, die ersichtlich die Substitutionen \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\), \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\) enthält, welche als homogene Substitutionen gedacht in der That von einander verschieden sind. Indem wir also, so oft \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) die homogene Modulsubstitution (1) bedeuten soll, einen gleichzeitigen Zeichenwechsel der vier Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) nicht mehr vornehmen dürfen, schliessen wir übrigens durch leichteste Rechnung, dass \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) die einzige homogene Modulsubstitution der Periode \emph{zwei} ist. Es folgt daraus sogleich der Satz, \emph{dass es in der homogenen Modulgruppe keine Untergruppe vom Index zwei geben kann, die der nicht-homogenen Modulgruppe holoedrisch isomorph wäre;} denn es fehlen ja, wie wir gerade sagten, in der homogenen Gruppe die cyclischen Untergruppen zweiter Ordnung\Fn{Die ausgezeichnete aus nicht-homogenen Modulsubstitutionen bestehende \(\Gamma_2\), von der \Go{de-f-I-288}{p. 288} die Rede war, enthält die elliptischen Substitutionen der Periode zwei nicht. Ihr ist nun in der That durch den Isomorphismus eine „homogene“ \(\Gamma_2\) zugeordnet, innerhalb deren eine mit der nicht-homogenen \(\Gamma_2\) „holoedrisch“ isomorphe Untergruppe enthalten ist, die in der gesamten homogenen Gruppe eine \(\Gamma_4\) ist; wir können das hier nur nebenher anführen. Vergl. übrigens das entsprechende Problem in „Ikos.“ p. 44 u. f.}.

Den cyclischen Untergruppen 2\textsuperscript{ter} und 3\textsuperscript{ter} Ordnung der nicht-homogenen Gruppe sind in der homogenen Gruppe Untergruppen der vierten bez. sechsten Ordnung zugeordnet. Auch diese beiden Arten von Untergruppen müssen \emph{cyclisch} sein, wie wiederum aus dem Umstande folgt, dass \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) die einzige homogene Modulsubstitution der Periode zwei ist. In der That bestätigt man den cyclischen Charakter der gedachten Untergruppen 4\textsuperscript{ter} und 6\textsuperscript{ter} Ordnung aufs leichteste durch Rechnung, wobei sich nebenher noch der Satz zeigt: \emph{Eine homogene Modulsubstitution mit \(\alpha+\delta=+1\) ist von der Periode sechs; sie ist dagegen von der Periode drei, wenn \(\alpha+\delta=-1\) ist.}

Einer cyclischen Untergruppe aus parabolischen Substitutionen der nicht-homogenen Gruppe ist in der anderen hemiedrisch isomorph eine Untergruppe zugeordnet, die nicht mehr die Structur der cyclischen Gruppe besitzt. Man benutze z. B. die aus \(S\) entspringende nicht-homogene Gruppe. Die entsprechende homogene Gruppe enthält dann neben einander (und zwar als nicht gleichberechtigt) zwei umfassendste \NFolio{I}{394}cyclische Untergruppen, deren eine aus \(\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}\), deren andere aus \(\begin{pmatrix} -1, & -1 \\ 0, & -1 \end{pmatrix}\) erzeugt wird. Jedesmal das zweite Glied haben diese beiden cyclischen Gruppen gemeinsam.

Ähnlich wie bei den parabolischen gestalten sich die Dinge für die aus hyperbolischen nicht-homogenen Substitutionen entspringenden cyclischen Untergruppen der Modulgruppe; wir verfolgen das nicht weiter\Fn{Auch die Modulsubstitutionen zweiter Art hätten wir homogen \[\omega_1'=\alpha\overline{\omega}_1-\beta\overline{\omega}_2, \quad \omega_2'=\gamma\overline{\omega}_1-\delta\overline{\omega}_2\] schreiben können, wo sie mit den homogenen Modulsubstitutionen erster Art zusammen „die homogene erweiterte Modulgruppe“ gebildet hätten. Es hat natürlich keine Schwierigkeit, auch auf sie unsere Untersuchungen auszudehnen.}.

Um jetzt zur Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe zurückzulenken, so erweist sich dieselbe auf Grund der soeben gegebenen Entwicklungen hemiedrisch isomorph mit einer ausgezeichneten Untergruppe der homogenen Modulgruppe vom Index \(\mu(n)\), welche alle homogenen Modulsubstitutionen enthält, die mod. \(n\) mit \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\) oder \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) congruent ausfallen. Aber es ist sehr wichtig, dass innerhalb der so gefundenen homogenen Gruppe eine Untergruppe enthalten ist, die mit der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe holoedrisch isomorph ist. \emph{In der That bestätigt man sofort, dass alle mit \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\) congruenten homogenen Modulsubstitutionen, d. i. alle den Congruenzen}
\[\alpha\equiv\delta\equiv+1, \quad \beta\equiv\gamma\equiv 0, \Mod{n} \tag{2}\]
\emph{genügenden eine Untergruppe bilden, die in sofort verständlicher Weise holoedrisch isomorph auf die nicht-homogene Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe bezogen ist.} Die so gefundene ausgezeichnete Untergruppe, welche wir fortan „\emph{die homogene Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe}“ nennen, besitzt ersichtlich in der homogenen Modulgruppe den Index \(2\mu(n)\). Indem wir sie in der weiteren Betrachtung zu Grunde legen, haben wir den bedeutenden Vorteil, dass sich die Operationen der bezüglichen homogenen \(G_{2\mu(n)}\) direct ohne Einschränkung von den \(2\mu(n)\) incongruenten Lösungen der Congruenz
\[\alpha\delta-\beta\gamma\equiv 1, \Mod{n} \tag{3}\]
hernehmen lassen, während vordem, bei der nicht-homogenen Hauptcongruenzgruppe, immer zwei verschiedene solche Lösungen je dieselbe Operation von \(G_{\mu(n)}\) bestimmten\Fn{Wir haben hier die bei den nicht-homogenen Untergruppen massgeblich gewesenen Begriffe, als Index u. s. w., sofort auch auf die homogenen Untergruppen in Anwendung gebracht. Das ist in der That zufolge leichter Überlegung statthaft. Es handelt sich bei diesen Begriffen um gruppentheoretische Beziehungen ganz allgemeiner Art, die nicht an der Modulgruppe als solcher haften.}.

\NFolio{I}{395}\SecHead{\SecMark{1-2-7-s4}{§ 4. Berechnung des Index μ(n) der Hauptcongruenzgruppe nter Stufe}}{§ 4.}{Berechnung des Index \(\mu(n)\) der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe.}
Die Berechnung des Index der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe beginnen wir mit der Ableitung einer wichtigen Eigenschaft der Zahl \(\mu(n)\). Mögen \(n_1\) und \(n_2\) zwei relative Primzahlen sein und liege eine Lösung der Congruenz
\[\alpha\delta-\beta\gamma\equiv 1, \Mod{n_1\cdot n_2} \tag{1}\]
vor. Reducieren sich die vier ganzen Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) mod. \(n_1\) auf die kleinsten, nicht negativen Reste \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\), mod. \(n_2\) aber auf \(\alpha_2\), \(\beta_2\), \(\gamma_2\), \(\delta_2\), so gewinnen wir in diesen beiden Zahlquadrupeln zwei bestimmte Lösungen der Congruenzen bez.
\[\begin{aligned} \alpha_1\delta_1-\beta_1\gamma_1&\equiv 1, \Mod{n_1}, \\ \alpha_2\delta_2-\beta_2\gamma_2&\equiv 1, \Mod{n_2}. \end{aligned} \tag{2}\]
Umgekehrt aber können wir unter den \(2\mu(n_1)\) und \(2\mu(n_2)\) Lösungen dieser beiden Congruenzen (2) völlig willkürlich zwei auswählen, die wir nun \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\) bez. \(\alpha_2\), \(\beta_2\), \(\gamma_2\), \(\delta_2\) nennen, und können dann immer eine bestimmte Lösung \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) von (1) ausfindig machen, die sich mod. \(n_1\) bez. \(n_2\) auf diese beiden gewählten Lösungen reduciert. In der That haben wir nichts weiter zu thun, als den vier Forderungen:
\[\left.\begin{array}{l} \alpha=\alpha_1+n_1a_1\equiv\alpha_2 \\ \beta=\beta_1+n_1b_1\equiv\beta_2 \\ \hdotsfor{1} \end{array}\right\}\Mod{n_2}\]
zu genügen, was bei relativ primen \(n_1\) und \(n_2\) durch zweckmässige Wahl von \(a_1\), \(b_1\), \(c_1\), \(d_1\) leicht geschieht. Wir finden solchergestalt den Satz: \emph{Bei relativ primen \(n_1\), \(n_2\) ist die Zahl incongruenter Lösungen von \((1)\) das Product der beiden Anzahlen incongruenter Lösungen der Congruenzen \((2)\).} Wir haben also die Formel:
\[2\mu(n_1\cdot n_2)=2\mu(n_1)\cdot 2\mu(n_2). \tag{3}\]

Für die Modulsubstitutionen hat dieses Resultat, worauf wir später zurückkommen, wichtige Sätze im Gefolge. Wenn wir uns des Ausdrucks bedienen, dass es mod. \(n\) \(2\mu(n)\) Typen homogener Modulsubstitutionen giebt, so entspringt u. a. das Resultat: \emph{In der einzelnen Horizontalreihe des zur Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe gehörenden Schemas giebt es modulo \(n'\) noch Substitutionen jedes Typus, vorausgesetzt dass \(n'\) prim gegen \(n\) ist.} Insbesondere folgt: \emph{Wenn wir die Substitutionen der homogenen Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe modulo \(n'\) reducieren, so} \NFolio{I}{396}\emph{kommen wir auf die \Sp{gesamten} Operationen der \(G_{2\mu(n')}\) zurück.} Dasselbe gilt entsprechend auch für die nicht-homogenen Gruppen.

Kehren wir nunmehr zur Bestimmung der Anzahl \(2\mu(n)\) zurück. Offenbar ist es zweckmässig, \(n\) in seine Primfactoren zu spalten:
\[n=q_1^{\nu_1}\cdot q_2^{\nu_2}\cdot q_3^{\nu_3}\cdots; \tag{4}\]
wir haben dann auf Grund von (3)
\[2\mu(n)=2\mu(q_1^{\nu_1})\cdot 2\mu(q_2^{\nu_2})\cdots. \tag{5}\]
Unsere Aufgabe der Bestimmung von \(\mu(n)\) ist hiermit auf den Fall zurückgeführt, dass \(n\) eine Primzahlpotenz \(q^\nu\) ist. Aber letztere Aufgabe kann selbst weiter reduciert werden. Aus der Entwicklung am Schluss des vorletzten Paragraphen folgert man nämlich vermöge einer kurzen Zwischenbetrachtung den Satz: Sind \(\alpha\) und \(\beta\) irgend zwei nicht zugleich durch \(q\) teilbare Zahlen, so kann man stets zwei Zahlen \(\gamma\), \(\delta\) finden, die
\[\alpha\delta-\beta\gamma\equiv 1, \Mod{q^\nu}\]
befriedigen, und zwar berechnet sich das allgemeinste Lösungssystem \(\gamma\), \(\delta\) aus einem speciellen \(\gamma_0\), \(\delta_0\) durch die Gleichungen
\[\gamma=\gamma_0+\alpha t, \quad \delta=\delta_0+\beta t,\]
wo \(t\) eine beliebige ganze Zahl ist. Da nun \(\alpha\) und \(\beta\) nicht zugleich durch \(q\) teilbar sind, so zählt man sofort ab, dass es hier im ganzen \(q^\nu\) mod. \(q^\nu\) incongruente Lösungen \(\gamma\), \(\delta\) giebt. Demgemäss ist \(2\mu(q^\nu)\) das \(q^\nu\)-fache der Anzahl incongruenter Zahlenpaare \(\alpha\), \(\beta\), für welche \(\alpha\) und \(\beta\) nicht zugleich durch \(q\) teilbar sind.

Um jetzt diese letztere Anzahl zu bestimmen, wählen wir zuvörderst für \(\alpha\) einen der \((q^\nu-q^{\nu-1})\) durch \(q\) nicht teilbaren Reste mod. \(q^\nu\); alsdann kann für \(\beta\) ein ganz beliebiger Rest gewählt werden, was \(q^\nu(q^\nu-q^{\nu-1})\) brauchbare Zahlenpaare \(\alpha\), \(\beta\) giebt. Ist dagegen \(\alpha\) einer der \(q^{\nu-1}\) durch \(q\) teilbaren Reste von \(q^\nu\), so haben wir \(\beta\) auf die \((q^\nu-q^{\nu-1})\) nicht durch \(q\) teilbaren Reste einzuschränken, was noch \(q^{\nu-1}(q^\nu-q^{\nu-1})\) weitere Paare \(\alpha\), \(\beta\) ergiebt. Insgesamt ist also die Anzahl brauchbarer Zahlenpaare \(\alpha\), \(\beta\)
\[q^\nu(q^\nu-q^{\nu-1})+q^{\nu-1}(q^\nu-q^{\nu-1})=q^{2\nu-2}(q^2-1).\]
\emph{Somit kommt für \(2\mu(q^\nu)\) der Wert:}
\[2\mu(q^\nu)=q^{3\nu}\left(1-\frac{1}{q^2}\right).\]
\emph{Der Index der homogenen Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe}\Fn{Vgl. die Entwicklungen \Go{de-f-I-93}{p. 93} u. f. in C. \Name{Jordan}, \emph{Traité des substitutions et des équations algébriques}, Paris (1870) [oder auch Oeuvres de \Name{Galois}, Liouville's Journal Bd. 11 (1846)].} \emph{aber wird:}
\NFolio{I}{397}\[2\mu(n)=n^3\left(1-\frac{1}{q_1^2}\right)\left(1-\frac{1}{q_2^2}\right)\left(1-\frac{1}{q_3^2}\right)\cdots. \tag{6}\]

Wenn wir von hier aus zur nicht-homogenen Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe zurückkehren wollen, so werden wir zuvörderst zur homogenen Hauptcongruenzgruppe dieser Stufe die homogene Substitution \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) hinzusetzen und erhalten durch Combination, wie das oben des näheren ausgeführt wurde, diejenige homogene Untergruppe, welche durch den hemiedrischen Isomorphismus der nicht-homogenen Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe zugeordnet war. \emph{Es findet sich demnach als Index der nicht-homogenen Hauptcongruenzgruppe \(\Gamma_{\mu(n)}\):}
\[\mu(n)=\frac{n^3}{2}\left(1-\frac{1}{q_1^2}\right)\left(1-\frac{1}{q_2^2}\right)\left(1-\frac{1}{q_3^2}\right)\cdots. \tag{7}\]

Hierbei tritt aber ein Ausnahmefall ein, den wir bislang der Kürze wegen übergingen: Für \(n=2\) ist \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) bereits in der homogenen Hauptcongruenzgruppe enthalten, so dass hier nicht etwa durch Zusatz derselben \emph{eine Erniedrigung} des Index auf die Hälfte erzielt würde. \emph{Der Index der nicht-homogenen Hauptcongruenzgruppe \(2^{\text{ter}}\) Stufe ist also demjenigen der homogenen direct gleich und findet sich aus Formel \((6)\) als sechs}; solches ist uns ja von Kapitel 4 her seit lange bekannt.

\SecHead{\SecMark{1-2-7-s5}{§ 5. Vergleich der Γₙ und der Hauptcongruenzgruppen Γμ₍ₙ₎. Hauptcongruenzgruppen des vorigen Kapitels}}{§ 5.}{Vergleich der \(\Gamma_{\{n\}}\) und der Hauptcongruenzgruppen \(\Gamma_{\mu(n)}\). Hauptcongruenzgruppen des vorigen Kapitels.}
Vor allen Dingen folgt aus den Abzählungen des vorigen Paragraphen das wichtige Resultat, \emph{dass die Hauptcongruenzgruppe eine Untergruppe der Modulgruppe von \Sp{endlichem} Index ist.} Damit ist denn sogleich gegeben, dass für alle Fälle \(n\geqq 6\) die früher untersuchte Gruppe \(\Gamma_{\{n\}}\) wohl eine Untergruppe der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe ist, aber mit dieser selbst nicht coincidiert; in der That waren ja alle Gruppen \(\Gamma_{\{6\}}\), \(\Gamma_{\{7\}}\), \(\cdots\) Untergruppen vom Index \(\infty\). In Ansehung dieser Gruppen \(\Gamma_{\{n\}}\) für \(n\geqq 6\) ist sonach die in \Go{de-1-2-7-s1}{§ 1} des gegenwärtigen Kapitels aufgeworfene arithmetische Fragestellung durch unsere bisherigen Betrachtungen nur erst teilweise gelöst. Wir werden am Schlusse dieses Kapitels noch einige sich hier anschliessende, übrigens wesentlich negative Resultate entwickeln. Indessen wird auch durch sie die für die Gruppen \(\Gamma_{\{6\}}\), \(\Gamma_{\{7\}}\cdots\) noch bleibende Hauptfrage nach dem arithmetischen Charakter ihrer Substitutionen nicht erledigt.

Wir stellen jetzt eine Tabelle zusammen, in welche wir für einige \NFolio{I}{398}der niedersten Stufenzahlen \(n\) Index \(\mu\) und Geschlecht\Fn{Dasselbe bestimmt man aus \(\mu\) und \(n\) auf Grund von Formel (6) \Go{de-f-I-342}{p. 342}.} \(p\) der bezüglichen Hauptcongruenzgruppen aufnehmen. Man berechnet:
\[\begin{array}{r|r|r} n & \mu & p \\ \hline\hline 2 & 6 & 0 \\ 3 & 12 & 0 \\ 4 & 24 & 0 \\ 5 & 60 & 0 \\ 6 & 72 & 1 \\ 7 & 168 & 3 \end{array} \quad \begin{array}{r|r|r} n & \mu & p \\ \hline\hline 8 & 192 & 5 \\ 9 & 324 & 10 \\ 10 & 360 & 13 \\ 11 & 660 & 26 \\ 12 & 576 & 25 \\ 16 & 1536 & 81 \end{array} \tag{1}\]

Da ist nun zuvörderst das wichtige Resultat evident: \emph{Für}
\[n=2, 3, 4, 5\]
\emph{sind die Untergruppen \(\Gamma_{\{n\}}\) mit den bezüglichen Hauptcongruenzgruppen identisch}; in der That ist ja stets \(\Gamma_{\{n\}}\) in der \(\Gamma_{\mu(n)}\) enthalten, für die genannten vier Werte ist aber der von früher bekannte Index von \(\Gamma_{\{n\}}\) in der Gesamtgruppe \(\Gamma\) beziehungsweise in Übereinstimmung mit demjenigen von \(\Gamma_{\mu(n)}\). \emph{Für \(n=2,\penalty300  3,\penalty300  4,\penalty300  5\) sind wir also über den arithmetischen Charakter der Untergruppen \(\Gamma_{\{n\}}\) vollständig aufgeklärt.}

Des weiteren aber liefert uns, wie obige Tabelle zeigt, die Hauptcongruenzgruppe 6\textsuperscript{ter} Stufe eine ausgezeichnete Untergruppe sechster Classe vom Index 72, sowie diejenige der 7\textsuperscript{ten} Stufe eine ausgezeichnete Untergruppe siebenter Classe vom Index 168. Da drängt sich die Vermutung auf, ob vielleicht diese Untergruppen \(\Gamma_{72}\) und \(\Gamma_{168}\) identisch sein mögen mit den beiden Untergruppen dieser Indices, welche für die sechste bez. siebente Classe im vorigen Kapitel auf Grund des Verzweigungssatzes definiert wurden. Um hierüber zu entscheiden, müssen wir auf die erzeugenden Substitutionen\Fn{Man vgl. Formel (1) bis (5) in \Go{de-1-2-6-s7}{§ 7}, bez. Formel (1) bis (6) in \Go{de-1-2-6-s8}{§ 8} des vorigen Kapitels.} jener beiden Untergruppen des vorigen Kapitels zurückgehen. Wir constatieren aufs leichteste: \emph{Alle Erzeugenden der ersten dieser beiden Gruppen sind mod. \(6\), alle Erzeugenden der zweiten sind mod. \(7\) mit der Identität congruent.} Jene beiden Gruppen werden somit jedenfalls bez. in den Hauptcongruenzgruppen der Stufen 6 und 7 enthalten sein. Nun besassen aber die genannten Gruppen dieselben Indices 72, 168, wie diese Hauptcongruenzgruppen; wir folgern also, dass sie mit ihnen coincidieren müssen. Daher das Resultat: \emph{Die durch die Polygone Fig. \(84\) p. \(365\) und Fig. \(86\)} \NFolio{I}{399}\emph{p. \(370\) definierten ausgezeichneten Untergruppen sechster und siebenter Classe sind mit den Hauptcongruenzgruppen der Stufen sechs bez. sieben identisch.}

Aber über die nun berücksichtigten Gruppen hinaus gewannen wir ja im vorigen Kapitel durch Zerlegung der \(G_{168}\) in ihre Untergruppen auf Grund vorher entwickelter Sätze noch eine ganze Reihe weiterer Untergruppen siebenter Classe und hätten in ähnlicher Weise auch durch Zerlegung der \(G_{72}\), \(G_{60}\) u. s. w. Untergruppen der sechsten, der fünften u. s. w. Classe definieren können. Wie werden wir diesen Untergruppen an gegenwärtiger Stelle gerecht werden können? Um das zu entwickeln, ziehen wir hier sogleich ganz allgemein die der Hauptcongruenzgruppe \(\Gamma_{\mu(n)}\) zugeordnete endliche \(G_{\mu(n)}\) heran und werden bei der Gelegenheit zur Bestimmung des allgemeinen Begriffs der Congruenzgruppen \(n^{\text{ter}}\) Stufe aufsteigen, auf welche wir bereits oben in der Note \Go{de-f-I-388}{p. 388} Bezug nahmen.

Auf die Angaben unserer Tabelle (1) für \(n>7\) werden wir erst später zurückkommen.

\SecHead{\SecMark{1-2-7-s6}{§ 6. Allgemeines über Congruenzgruppen nter Stufe}}{§ 6.}{Allgemeines über Congruenzgruppen \(n^{\text{ter}}\) Stufe.}
Der nicht-homogenen Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe entspricht, wie wir wissen, eine Gruppe \(G_{\mu(n)}\), auf welche sich die Gesamtgruppe \(\Gamma\) reduciert, wenn wir die modulo \(n\) congruenten Modulsubstitutionen als nicht verschieden ansehen. Die Bedeutung, welche die Zerlegung dieser Gruppe \(G_{\mu(n)}\) in ihre Untergruppen für die Lösung unseres gruppentheoretischen Problems besitzt, ist in \Go{de-1-2-5-s8}{§ 8} des vorletzten Kapitels (\Go{de-f-I-325}{p. 325}) allgemein zur Erörterung gekommen. Die Zerlegung der \(G_{\mu(n)}\) führt in dort geschilderter Weise zur Kenntnis \emph{aller} Untergruppen von \(\Gamma\), welche ihrerseits die Hauptcongruenzgruppe \(\Gamma_{\mu(n)}\) in sich enthalten. Nehmen wir wieder den Ausdruck auf, dass es \(\mu(n)\) mod. \(n\) verschiedene Typen nicht-homogener Modulsubstitutionen \(V\) giebt, so werden wir in angezeigter Weise offenbar \emph{zu Untergruppen geführt, die aus \Sp{allen} Substitutionen bestehen, welche modulo \(n\) auf eine bestimmte Reihe von Typen zurückkommen}; die diesen letzteren Typen entsprechenden Operationen der \(G_{\mu(n)}\) bilden alsdann eine Untergruppe der \(G_{\mu(n)}\), eben diejenige, welche uns zur Kenntnis der gerade gemeinten Untergruppe von \(\Gamma\) hingeleitet hat.

Die nun gefundene Art von Untergruppen der Modulgruppe, \emph{die sich in arithmetischer Hinsicht offenbar vollständig durch Congruenzen modulo \(n\) charakterisieren lassen}, sollen jetzt überhaupt als \emph{Congruenzgruppen \(n^{\text{ter}}\) Stufe} bezeichnet werden. Die Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe \NFolio{I}{400}ist dann gemeinsame Untergruppe von allen übrigen zu dieser Stufe gehörigen Congruenzgruppen, und wir gelangen zur Kenntnis der \emph{Gesamtheit} dieser letzteren durch Zerlegung der Gruppe \(G_{\mu(n)}\) in die Gesamtheit ihrer Untergruppen. Haben wir insbesondere einmal eine Untergruppe \(G_\nu\) der Ordnung \(\nu\) in der \(G_{\mu(n)}\) ausfindig gemacht, so wird ihr eine solche Congruenzgruppe \(n^{\text{ter}}\) Stufe entsprechen, innerhalb deren die Hauptcongruenzgruppe den Index \(\nu\) besitzt, die also ihrerseits in der Gesamtgruppe \(\Gamma\) den Index \(\frac{\mu(n)}{\nu}\) haben wird. In der That würde ja auch der in Rede stehenden \(G_\nu\) innerhalb der \(G_{\mu(n)}\) dieser Index zukommen. Diese Beziehung der Hauptcongruenzgruppe \(\Gamma_{\mu(n)}\) zur eben gemeinten Congruenzgruppe \(n^{\text{ter}}\) Stufe \(\Gamma_{\frac{\mu(n)}{\nu}}\) vom Index \(\frac{\mu(n)}{\nu}\) werden wir dann wieder geometrisch durch die bezüglichen Fundamentalpolygone erläutern können. Das Polygon \(F_{\mu(n)}\) der Hauptcongruenzgruppe \(\Gamma_{\mu(n)}\) wird sich in \(\nu\) bezüglich der \(\Gamma_{\frac{\mu(n)}{\nu}}\) relativ äquivalente Teilbereiche zerlegen, von denen ein beliebiger zum Fundamentalbereich \(F_{\frac{\mu(n)}{\nu}}\) der \(\Gamma_{\frac{\mu(n)}{\nu}}\) gewählt werden kann.

Man sieht, dass es sich in letzterem Betracht um Verhältnisse handelt, deren allgemeine Gültigkeit wir schon im vorletzten Kapitel erörterten. Das wesentlich Neue aber ist, dass wir hier specielle Gruppen \(G_{\mu(n)}\) in einer Gestalt definiert haben, welche der Untersuchung mit arithmetischen Hilfsmitteln in hohem Grade zugänglich sind. \emph{Indem wir also in der Zerlegung der \(G_{\mu(n)}\) in ihre Untergruppen unsere nächste und wichtigste Aufgabe sehen, mögen die ihnen entsprechenden Congruenzgruppen selbst und deren Fundamentalpolygone in der \(\omega\)-Halbebene zuvörderst ausser Betracht bleiben.} Den Rückgang zu ihnen, der ja hernach keine Schwierigkeiten zu bieten vermag, schieben wir vielmehr bis dahin zurück, wo wir in anderweitiger Gedankenverbindung die Polygone als solche unmittelbar zu brauchen haben.

Verabreden wir hier sogleich noch eine geringe Verschärfung unserer Ausdrucksweise. Haben wir zusammengesetzte Stufenzahlen z. B. \(n=6\), so wird die bezügliche Hauptcongruenzgruppe \(\Gamma_{72}\) z. B. auch in allen denjenigen Untergruppen enthalten sein, die wir schon für die zweite Stufe kennen gelernt haben, so dass die Zerlegung der \(G_{72}\) aufs neue auch zu diesen hinführen würde. Gleichwohl werden wir diese letzteren Untergruppen nicht der sechsten, vielmehr der zweiten Stufe zuerteilen, da bereits Congruenzen mod. 2 zu ihrer vollen Charakterisierung hinreichen. \emph{Allgemein wollen wir} \NFolio{I}{401}\emph{daher eine Congruenzgruppe der \(n^{\text{ten}}\) Stufe zuerteilen, wenn sie sich vollständig durch \(n\), aber nicht schon durch einen Teiler von \(n\) als Zahlmodul charakterisieren lässt.}

Besonders interessant ist es, noch auf die Gruppen des vorigen Kapitels z. B. die \(\Gamma_{168}\) zurückzukommen. Letztere ist uns jetzt die Hauptcongruenzgruppe 7\textsuperscript{ter} Stufe, und demnach fassen wir die bezügliche \(G_{168}\) als die Gruppe der mod. 7 incongruenten Substitutionen. Bei ihrer Zerlegung müssen wir also alle diejenigen Untergruppen wiederfinden, deren Existenz wir in der \(G_{168}\) des vorigen Kapitels durch geometrische Überlegungen erschlossen. Betrachten wir z. B. die parabolischen Substitutionen \(S(\omega)=\omega+1\), \(S^2(\omega)=\omega+2\), u. s. w. mod. 7, so werden sie sich auf nur \emph{sieben} verschiedene Operationen \(S\), \(S^2\), \(\cdots\), \(S^6\), \(S^7\equiv 1\) reducieren, die offenbar eine cyclische \(G_7\) innerhalb der \(G_{168}\) bilden. Thatsächlich fanden wir ja seinerzeit solche \(G_7\) und bewiesen damals, dass die einzelne unter ihnen vertauschbar war mit 21 Operationen der \(G_{168}\), die eine \(G_{21}\) bildeten. Wollen wir jetzt arithmetisch die Gestalt dieser 21 Operationen \(V\) aufstellen, so müssen wir der Bedingung Ausdruck verleihen, dass die Operation \(V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) die Erzeugende \(S\) jener \(G_7\) in eine wieder der \(G_7\) angehörende Substitution transformiert; stets und nur unter dieser Bedingung wird die Operation \(V\) der gemeinten \(G_{21}\) angehören. Die in Rede stehende Bedingung heisst aber explicite:
\[V^{-1}SV\equiv\begin{pmatrix} 1+\gamma\delta, & \delta^2 \\ -\gamma^2, & 1-\gamma\delta \end{pmatrix}\equiv\begin{pmatrix} 1, & \nu \\ 0, & 1 \end{pmatrix}, \Mod{7},\]
wo \(\nu\) irgend eine ganze Zahl ist. Man sieht sonach, dass \(\gamma\equiv 0, \Mod{7}\) sein muss; zugleich genügt jede Operation mit \(\gamma\equiv 0\) unserer Forderung. Und in der That giebt es mod. 7 von incongruenten Operationen dieser Art gerade 21; es sind dies ausser den Operationen der \(G_7\) selbst diejenigen der Typen:
\[V\equiv\begin{pmatrix} 2, & \beta \\ 0, & 4 \end{pmatrix}, \quad V\equiv\begin{pmatrix} 4, & \beta \\ 0, & 2 \end{pmatrix}, \Mod{7}.\]
Beide Male durchläuft \(\beta\) ein Restsystem modulo 7, so dass wir hier wirklich noch 14 neue Operationen \(V\) vor uns haben. Aufs leichteste zeigt man dabei auch direct, dass die gekennzeichneten 21 Operationen für sich eine \(G_{21}\) bilden. Dass übrigens die 14 zuletzt genannten Operationen ohne Ausnahme der Periode drei angehören (was wir auch schon von früher her wissen), berechnet man gleichfalls ohne weiteres; in der That entspringt durch Wiederholung der einzelnen Operation \(V\equiv\begin{pmatrix} 2, & \beta \\ 0, & 4 \end{pmatrix}\) sofort \(V^2\equiv\begin{pmatrix} 4, & -\beta \\ 0, & 2 \end{pmatrix}\), \(V^3\equiv 1\), so dass wir in \(V\) die Erzeugende \NFolio{I}{402}einer cyclischen \(G_3\) gewonnen haben. Wir unterlassen, die Betrachtung hier noch weiter fortzuführen; denn wir würden auf solche Art doch nur Entwicklungen vorgreifen, wie wir sie in den nächsten Kapiteln noch in ausgiebigster Weise durchzuführen haben.

Zum Schluss müssen wir hier auch noch auf die homogenen Modulsubstitutionen Bezug nehmen. Dieselben reducieren sich, wie wir wissen, mod. \(n\) auf \(2\mu(n)\) incongruente Operationen, welche die homogene Gruppe \(G_{2\mu(n)}\) bilden. Die Untergruppen dieser \(G_{2\mu(n)}\) liefern uns dann offenbar die homogenen Congruenzgruppen \(n^{\text{ter}}\) Stufe, und das Verhältnis derselben zur homogenen Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe gestaltet sich ganz analog, wie das entsprechende Verhältnis bei den nicht-homogenen Gruppen. Hat man übrigens bereits die nicht-homogene \(G_{\mu(n)}\) in ihre Untergruppen zerlegt, so kann man die Zerlegung der homogenen \(G_{2\mu(n)}\) auf Grund des zwischen den beiderlei Gruppen bestehenden hemiedrischen Isomorphismus leicht leisten. Jedesmal ist einer nicht-homogenen Untergruppe \(G_\nu\) eine homogene \(G_{2\nu}\) der doppelten Ordnung zugeordnet, und man hat dann im Einzelfall nur zu untersuchen, ob in dieser \(G_{2\nu}\) sich etwa homogene Untergruppen \(G_\nu\) finden lassen, die zur nicht-homogenen \(G_\nu\) holoedrisch isomorph sind. Auch hierfür werden wir im folgenden Kapitel ausführliche Beispiele beibringen.

\SecHead{\SecMark{1-2-7-s7}{§ 7. Über ein wichtiges Princip der Gruppentheorie}}{§ 7.}{Über ein wichtiges Princip der Gruppentheorie.}
Bevor wir weitergehen, müssen wir hier eine Erörterung von allgemein gruppentheoretischer Bedeutung einschalten, die dann sogleich für unsere fernere Besprechung der Congruenzgruppen verwertet werden soll\Fn{Die folgenden Entwicklungen wurden vom \Sp{Herausgeber} hinzugefügt. Übrigens ist das im Texte benutzte gruppentheoretische Princip als solches nicht neu, sondern ist jedenfalls in speciellen Fällen bereits verschiedentlich zur Geltung gekommen. Einer bekannten Eigenschaft der Flächen zweiten Grades entsprechend stellt sich dasselbe sofort ein, wenn man Gruppen orthogonaler Substitutionen bei vier Veränderlichen untersucht. Vergl. z. B. \Name{Goursat}, \emph{Sur les substitutions orthogonales et les divisions regulières\Sic{k058} de l'espace}, Annales de l'Ecole Normale, sér. 3, t. VI (1889).}. Es mögen zwei Gruppen gleichartiger, aber nicht näher definierter Operationen \(G_s\) und \(G_t\) der endlichen Ordnung \(s\) bez. \(t\) gegeben sein. Die Operationen der einen sollen 1, \(v_1\), \(v_2\), \(\cdots\), \(v_{s-1}\) heissen, die der anderen 1, \(w_1\), \(w_2\), \(\cdots\), \(w_{t-1}\), und es soll die Bedingung bestehen, dass jede Operation aus der ersten dieser beiden Reihen mit jeder aus der zweiten vertauschbar ist, was wir symbolisch durch
\[v_iw_k=w_kv_i \tag{1}\]
ausdrücken. Unter dieser Voraussetzung entspringt durch Combination \NFolio{I}{403}von \(G_s\) und \(G_t\) eine Gruppe \(G_{st}\) der Ordnung \(st\), deren Operationen wir zweckmässig in dem Schema anordnen:
\[\begin{array}{ccccc} 1, & v_1, & v_2, & \cdots & v_{s-1}, \\ w_1, & v_1w_1, & v_2w_1, & \cdots & v_{s-1}w_1, \\ w_2, & v_1w_2, & v_2w_2, & \cdots & v_{s-1}w_2, \\ \hdotsfor{5} \\ w_{t-1}, & v_1w_{t-1}, & v_2w_{t-1}, & \cdots & v_{s-1}w_{t-1}. \end{array} \tag{2}\]
Innerhalb dieser \(G_{st}\) bilden die beiden vorgegebenen Gruppen \(G_s\) und \(G_t\) ausgezeichnete Untergruppen. Wir nehmen an, dass wir die Zerlegung dieser letzteren Gruppen \(G_s\), \(G_t\) in ihre Untergruppen vollständig geleistet haben. Es soll gelten, die Hilfsmittel zu entwickeln, um von hieraus die Untergruppen von \(G_{st}\) in einfachster Weise zu gewinnen.

Ist \(G_\sigma\) eine beliebig herausgegriffene Untergruppe von \(G_s\), \(G_\tau\) eine ebensolche von \(G_t\), so wird durch Combination von \(G_\sigma\) und \(G_\tau\) ersichtlich eine \(G_{\sigma\tau}\) entspringen. Denken wir uns die \(\sigma\) Operationen der \(G_\sigma\) in der ersten Horizontalreihe von (2) an erster Stelle angeordnet, und entsprechend die \(\tau\) Operationen von \(G_\tau\) in der ersten Verticalreihe von (2), so werden die \(\sigma\tau\) Operationen von \(G_{\sigma\tau}\) ein Rechteck von \(\sigma\) Vertical- und \(\tau\) Horizontalreihen füllen, das an der linken oberen Ecke im Schema (2) eingelagert ist. \emph{Nach der Art ihrer Herstellung nennen wir \(G_{\sigma\tau}\) eine combinierte Untergruppe von \(G_{st}\).} Die Sachlage ist nun die, dass es ausser den combinierten Untergruppen von \(G_{st}\) im allgemeinen auch noch weitere giebt, deren Eigenart nun festzustellen ist.

Sei zu dem Ende \(G\) irgend eine noch gar nicht näher specificierte Untergruppe von \(G_{st}\). Möge diese Untergruppe \(G\) mit \(G_s\) eine Untergruppe gemein haben, die wir wieder \(G_\sigma\) nennen, und deren Operationen 1, \(v_1\), \(v_2\), \(\cdots\), \(v_{\sigma-1}\) seien; desgleichen habe \(G\) mit \(G_t\) eine Untergruppe \(G_\tau\) mit den Operationen 1, \(w_1\), \(w_2\), \(\cdots\), \(w_{\tau-1}\) gemeinsam. \emph{Dann wird notwendig die aus diesen beiden Gruppen \(G_\sigma\) und \(G_\tau\) entspringende combinierte Gruppe \(G_{\sigma\tau}\) in \(G\) enthalten sein, und man sieht zugleich, dass \(G_{\sigma\tau}\) die umfassendste in \(G\) enthaltene combinierte Gruppe ist.}

Jetzt erhärten wir durch elementare gruppentheoretische Betrachtungen den folgenden Satz: \(G\) enthält aus der einzelnen Horizontalreihe (2) entweder \(\sigma\) oder keine Operation, entsprechend aus der einzelnen Verticalreihe entweder \(\tau\) Operationen oder gar keine. Giebt es demnach in \(G\) ausser den Operationen der \(G_{\sigma\tau}\) noch eine weitere, so können wir diese unter zweckmässiger Anordnung des Schemas (2) \(v_\sigma w_\tau\) nennen und finden dann sogleich in \(G\) noch \(\sigma\tau\) neue Operationen, die durch Combination von \(v_\sigma w_\tau\) mit der \(G_{\sigma\tau}\) entspringen. Denken wir \NFolio{I}{404}diese \(\sigma\tau\) Operationen im Schema (2) an den Kreuzungspunkten der Horizontalreihen\Sic{k059} \((\sigma+1)\), \((\sigma+2)\), \(\cdots\), \(2\sigma\) mit den Verticalreihen\Sic{k060} \((\tau+1)\), \((\tau+2)\), \(\cdots\), \(2\tau\) angeordnet. Sind auch nun die Operationen von \(G\) noch nicht erschöpft, so komme noch \(v_{2\sigma}w_{2\tau}\) und damit wieder sogleich \(\sigma\tau\) neue Operationen hinzu, die wir uns auf entsprechende Weise in (2) als drittes Rechteck angeordnet denken. Möge dann weiter noch \(v_{3\sigma}w_{3\tau}\) und so fort hinzukommen, bis endlich mit \(v_{(\varkappa-1)\sigma}w_{(\varkappa-1)\tau}\) und den bezüglichen \(\sigma\tau\) durch Combination von \(v_{(\varkappa-1)\sigma}w_{(\varkappa-1)\tau}\) und \(G_{\sigma\tau}\) entspringenden Operationen die ganze Gruppe \(G\) erschöpft ist. Die letztere wird alsdann \(\varkappa\cdot\sigma\tau\) verschiedene Operationen enthalten und wir bezeichnen sie sonach fortan als \(G_{\varkappa\sigma\tau}\). \emph{Nach Analogie unserer gewohnten Ausdrucksweise werden wir \(G_{\sigma\tau}\) als eine Untergruppe des Index \(\varkappa\) von \(G_{\varkappa\sigma\tau}\) bezeichnen und haben in den \(\varkappa\) Operationen}
\[1, v_\sigma w_\tau, v_{2\sigma}w_{2\tau}, \cdots, v_{(\varkappa-1)\sigma}w_{(\varkappa-1)\tau} \tag{3}\]
\emph{ein Repräsentantensystem für \(G_{\sigma\tau}\) als Untergruppe von \(G_{\varkappa\sigma\tau}\).}

Die hier aufgetretenen \(\varkappa\sigma\) Operationen 1, \(v_1\), \(v_2\), \(\cdots\), \(v_{(\varkappa-1)\sigma}\)\Sic{k061}, die teils als solche, teils mit Operationen \(w\) combiniert sich in \(G_{\varkappa\sigma\tau}\) finden, werden nun eine Untergruppe \(G_{\varkappa\sigma}\) von \(G_s\) formieren. In der That, sind \(v_i\) und \(v_k\) zwei beliebige unter diesen \(\varkappa\sigma\) Operationen, so finden sich in \(G_{\varkappa\sigma\tau}\) notwendig zwei Operationen \(v_iw_g\), \(v_kw_h\) und mit ihnen auch \((v_iv_k)\cdot(w_gw_h)\), so dass auch \((v_iv_k)\) zu den genannten \(\varkappa\sigma\) Operationen \(v\) gehört. In entsprechender Weise werden die \(\varkappa\tau\) Operationen 1, \(w_1\), \(w_2\), \(\cdots\), \(w_{(\varkappa-1)\tau}\)\Sic{k346} eine Untergruppe \(G_{\varkappa\tau}\) von \(G_t\) herstellen, und da bilden wir nun aus \(G_{\varkappa\sigma}\) und \(G_{\varkappa\tau}\) die combinierte Gruppe \(G_{\varkappa^2\sigma\tau}\). \emph{Diese wird dann die kleinste combinierte Untergruppe von \(G_{st}\) sein, in der \(G_{\varkappa\sigma\tau}\) enthalten ist.} Indem wir aber \(G_{\varkappa\sigma\tau}\) solchergestalt zwischen den beiden combinierten Untergruppen \(G_{\sigma\tau}\) und \(G_{\varkappa^2\sigma\tau}\) gelegen finden, werden wir unsere fragliche Gruppe \(G_{\varkappa\sigma\tau}\) zur Unterscheidung von den combinierten Gruppen als eine \emph{intermediäre Untergruppe} von \(G_{st}\) bezeichnen.

Um unsere Überlegung noch weiter fortzusetzen, haben wir jetzt den wichtigen Satz, \emph{dass die mit \(G_\sigma\) bezeichnete Untergruppe innerhalb \(G_{\varkappa\sigma}\) ausgezeichnet ist.} Ist nämlich \(v_i\) eine Operation der \(G_\sigma\), also \(i<\sigma\), \(v_k\) aber irgend eine Operation der \(G_{\varkappa\sigma}\), so giebt es in \(G_{\varkappa\sigma\tau}\) eine Operation \(w_lv_k\), und damit ist auch \((w_lv_k)^{-1}v_i(w_lv_k)=v_k^{-1}v_iv_k\) in \(G_{\varkappa\sigma\tau}\) enthalten. Zugleich gehört aber diese letztere Operation ihrer Gestalt nach zur \(G_s\), und ist also, als in \(G_s\) und \(G_{\varkappa\sigma\tau}\) gemeinsam enthalten, eine Operation von \(G_\sigma\): Thatsächlich ist somit überhaupt \(v_k^{-1}G_\sigma v_k=G_\sigma\). \emph{Analog ist \(G_\tau\) ausgezeichnete Untergruppe von \(G_{\varkappa\tau}\)}, und wir schliessen hieraus auf Grund von (1) sofort, \emph{dass auch \(G_{\sigma\tau}\) ausgezeichnete Untergruppe \NFolio{I}{405}von \(G_{\varkappa^2\sigma\tau}\) und also selbstverständlich auch von \(G_{\varkappa\sigma\tau}\) ist.} Ein Repräsentantensystem für \(G_\sigma\) als Untergruppe von \(G_{\varkappa\sigma}\) werden wir in
\[1, v_\sigma, v_{2\sigma}, \cdots, v_{(\varkappa-1)\sigma} \tag{4}\]
besitzen, während ein ebensolches für \(G_\tau\) als Untergruppe von \(G_{\varkappa\tau}\) aus den Operationen
\[1, w_\tau, w_{2\tau}, \cdots, w_{(\varkappa-1)\tau} \tag{5}\]
gebildet wird.

Man sehe jetzt die Operationen der \(G_{\sigma\tau}\) als nicht wesentlich von einander verschieden an, eine Massnahme, die wir bei ausgezeichneten Untergruppen ja bereits des öfteren getroffen haben. Da reduciert sich denn die \(G_{\varkappa\sigma}\) auf eine \(g_\varkappa^{(v)}\), die wir als die Gruppe der Operationen (4) ansprechen können; desgleichen wird aus \(G_{\varkappa\tau}\) die \(g_\varkappa^{(w)}\) der Operationen (5), während unsere intermediäre Gruppe \(G_{\varkappa\sigma\tau}\) selbst auf die \(g_\varkappa\) der Operationen (3) zurückgehen wird. Hier besteht nun als Hauptsatz unserer Erörterung der folgende: \emph{Die soeben eingeführten Gruppen \(g_\varkappa^{(v)}\) und \(g_\varkappa^{(w)}\) lassen sich holoedrisch isomorph auf einander beziehen, dadurch nämlich, dass man die \(\nu^{\text{te}}\) Operation der Reihe \((4)\) der \(\nu^{\text{ten}}\) in der Reihe \((5)\) zuordnet, wobei \(\nu\) die Zahlen \(1\), \(2\), \(3\), \(\cdots\), \(\varkappa\) zu durchlaufen hat.} Combinieren wir nämlich irgend zwei Operationen \(v_{\alpha\sigma}w_{\alpha\tau}\) und \(v_{\beta\sigma}w_{\beta\tau}\) der \(g_\varkappa\), so entspringt wieder eine Operation dieser Gruppe \(g_\varkappa\). Es ist also unter Gebrauch eines schon früher (\Go{de-f-I-321}{p. 321}) bei analoger Gelegenheit verwendeten Äquivalenzzeichens \(v_{\alpha\sigma}w_{\alpha\tau}\cdot v_{\beta\sigma}w_{\beta\tau}\sim v_{\gamma\sigma}w_{\gamma\tau}\), eine Gleichung, die sich sofort in die beiden spaltet:
\[v_{\alpha\sigma}v_{\beta\sigma}\sim v_{\gamma\sigma}, \quad w_{\alpha\tau}w_{\beta\tau}\sim w_{\gamma\sigma},\text{\Sic{k062}}\]
womit unsere Behauptung zur Evidenz gebracht ist.

Das soeben gewonnene Resultat können wir nunmehr auch umkehren und gewinnen so den hier in Aussicht genommenen Hauptsatz über die Existenz der intermediären Untergruppen. Wir setzen voraus, dass die Zerlegung der \(G_s\) auf zwei Untergruppen \(G_\sigma\) und \(G_{\varkappa\sigma}\) geführt habe, von denen die erstere in der letzteren ausgezeichnet enthalten sei; in der nämlichen Beziehung zu einander mögen die beiden in der \(G_t\) aufgefundenen Untergruppen \(G_\tau\) und \(G_{\varkappa\tau}\) stehen. Indem wir die Operationen der \(G_\sigma\) als von einander nicht wesentlich verschieden ansehen, gehe \(G_{\varkappa\sigma}\) auf eine \(g_\varkappa^{(v)}\) zurück, deren Operationen wir sogleich wieder durch (4) bezeichnet denken. Analog gehe \(G_{\varkappa\tau}\) auf eine \(g_\varkappa^{(w)}\) der Operationen (5) zurück, sofern wir die Operationen der \(G_\tau\) nicht mehr von einander verschieden ansehen. \emph{Jeder möglichen holoedrisch isomorphen Zuordnung der Gruppen \(g_\varkappa^{(v)}\) und \(g_\varkappa^{(w)}\) entspricht dann eine intermediäre Untergruppe \(G_{\varkappa\sigma\tau}\), welche zwischen den aus \(G_\sigma\), \(G_\tau\) bez. \(G_{\varkappa\sigma}\), \(G_{\varkappa\tau}\) entspringenden \NFolio{I}{406}combinierten Untergruppen \(G_{\sigma\tau}\) und \(G_{\varkappa^2\sigma\tau}\) von \(G_{st}\) eingeschlossen ist.} Ist nämlich jener holoedrische Isomorphismus etwa dadurch zu Wege gebracht, dass man \(v_\sigma\) mit \(v_\tau\)\Sic{k063}, \(v_{2\sigma}\) mit \(v_{2\tau}\)\Sic{k064} u. s. w. entsprechend setzt, so combiniere man diese Operationen zu den \(\varkappa\) neuen 1, \(v_\sigma w_\tau\), \(v_{2\sigma}w_{2\tau}\), \(\cdots\), \(v_{(\varkappa-1)\sigma}w_{(\varkappa-1)\tau}\), die dann eine Untergruppe \(g_\varkappa\) in der durch Combination von \(g_\varkappa^{(v)}\) und \(g_\varkappa^{(w)}\) entspringenden \(g_{\varkappa^2}\) bilden. Von dieser \(g_\varkappa\) aus schliessen wir nun vermöge einer wiederholt angewandten Überlegung rückwärts auf die Existenz einer intermediären \(G_{\varkappa\sigma\tau}\), welche durch Combination der \(G_{\sigma\tau}\) mit den 1, \(v_\sigma w_\tau\), \(v_{2\sigma}w_{2\tau}\), \(\cdots\), \(v_{(\varkappa-1)\sigma}w_{(\varkappa-1)\tau}\) entspringt, wofern wir letztere Operationen nun wieder als solche der Gruppe \(G_{\varkappa^2\sigma\tau}\) deuten, ohne noch die Operationen der \(G_{\sigma\tau}\) als unter einander identisch zu denken.

Inwiefern diese Entwicklungen bei den Congruenzgruppen Anwendung finden, wollen wir jetzt des näheren auseinandersetzen.

\SecHead{\SecMark{1-2-7-s8}{§ 8. Erläuterung der Entwicklungen des vorigen Paragraphen durch die zur sechsten Stufe gehörende G₇₂}}{§ 8.}{Erläuterung der Entwicklungen des vorigen Paragraphen durch die zur sechsten Stufe gehörende \(G_{72}\).}
Vorstehende allgemeine Erörterungen finden nun auf unsere Fragen Anwendung, wenn es gilt, die bei zusammengesetzten Stufenzahlen \(n\) eintretenden endlichen Gruppen \(G_{\mu(n)}\) in ihre Untergruppen zu zerlegen. Es wird zweckmässig sein, dass wir die Art dieser Anwendung vorerst an einem Beispiele erläutern, bevor wir dieselbe für den allgemeinsten Fall einer zusammengesetzten Stufenzahl erörtern. Wir wählen die Stufe \(n=6\), bei der es sich um die Zerlegung derjenigen \(G_{72}\) handelt, welche wir bereits im vorigen Kapitel auf geometrischem Wege definiert hatten. Auf Grund der eben entwickelten Sätze werden wir die Zerlegung der \(G_{72}\) ohne Mühe leisten, wenn wir die Zerlegung der zu \(n=2\) und \(n=3\) gehörenden \(G_6\) bez. \(G_{12}\) zuvor bereits ausführten. Aber diese \(G_6\) ist ja eine Diedergruppe, während \(G_{12}\) dem Tetraedertypus angehört; beiderseits ist also von den „Vorlesungen über das Ikosaeder“ her die Structur bekannt.

Die Hauptcongruenzgruppe sechster Stufe \(\Gamma_{72}\) ist in derjenigen der dritten Stufe enthalten. Da letztere in der Gesamtgruppe \(\Gamma\) vom Index zwölf ist, so wird es in der zur sechsten Stufe gehörenden \(G_{72}\) im ganzen \(72:12=6\) mit der Identität modulo 3 congruente Operationen geben, die wir
\[1, v_1, v_2, v_3, v_4, v_5 \tag{1}\]
nennen wollen. Diese Substitutionen werden innerhalb der \(G_{72}\) eine ausgezeichnete \(G_6\) bilden, weil nämlich die Hauptcongruenzgruppe dritter Stufe ihrerseits in der Gesamtgruppe \(\Gamma\) ausgezeichnet ist. Unter den \NFolio{I}{407}sechs Substitutionen (1) können keine zwei modulo 2 congruent sein. Wäre nämlich \(v_i\equiv v_k, \Mod{2}\), so würde sofort \(v_iv_k^{-1}\equiv 1, \Mod{2}\) folgen, während doch alle sechs Substitutionen (1) mod. 3 unter einander congruent sind:
\[1\equiv v_1\equiv v_2\equiv\cdots\equiv v_5, \quad \Mod{3}. \tag{2}\]
Demgemäss wäre \(v_iv_k^{-1}\) sowohl modulo 2 als modulo 3 mit der Identität congruent, und also auch modulo 6, wie man sofort zeigt. Daraus aber ergäbe sich \(v_i\equiv v_k, \Mod{6}\), so dass \(v_i\) und \(v_k\) dieselbe Operation der \(G_{72}\) darstellen müssten. Wir bemerken solcherart, dass wir in (1) ein System modulo 2 incongruenter Substitutionen besitzen, \emph{und können sonach die aus ihnen bestehende \(G_6\) als die zur Hauptcongruenzgruppe zweiter Stufe \(\Gamma_6\) gehörende endliche \(G_6\) ansprechen.}

In völlig entsprechender Weise wird es in der \(G_{72}\) zwölf modulo 2 mit der Identität congruente Substitutionen
\[1, w_1, w_2, \cdots, w_{11} \tag{3}\]
geben, die eine in der \(G_{72}\) ausgezeichnete \(G_{12}\) bilden. In (3) haben wir dann ein System modulo 3 incongruenter Substitutionen vor uns, \emph{so dass die eben genannte \(G_{12}\) als die zur Hauptcongruenzgruppe dritter Stufe gehörende endliche \(G_{12}\) angesehen werden kann und als solche den Tetraedertypus besitzt.}

Da unsere \(G_{12}\) in der \(G_{72}\) ausgezeichnet ist, haben wir jedenfalls \(v_i^{-1}w_kv_i\equiv w_l, \Mod{6}\). Indem wir aber letztere Congruenz nur mod. 3 nehmen, heisst sie infolge von (2) \(w_k\equiv w_l, \Mod{3}\), woraus sich die Identität von \(w_k\) und \(w_l\) ergiebt. Wir haben also:
\[v_iw_k\equiv w_kv_i, \quad \Mod{6}, \tag{4}\]
d. h. \emph{innerhalb unserer \(G_{72}\) ist jede Substitution \(v_i\) aus der Reihe \((1)\) mit jeder Substitution \(w_k\) aus der Reihe \((3)\) vertauschbar.} Durch Combination von \(G_6\) und \(G_{12}\) entsteht jetzt die \(G_{72}\) selbst; wir haben ihre Operationen in dem Schema
\[\begin{array}{lllll} 1, & v_1, & v_2, & \cdots, & v_5 \\ w_1, & v_1w_1, & v_2w_1, & \cdots, & v_5w_1 \\ w_2, & v_1w_2, & v_2w_2, & \cdots, & v_5w_2 \\ \hdotsfor{5} \\ w_{11}, & v_1w_{11}, & v_2w_{11}, & \cdots, & v_5w_{11} \end{array}\]
vor Augen.

Wie man sieht, sind die den Entwicklungen des vorigen Paragraphen zu Grunde liegenden Voraussetzungen bei unserer \(G_{72}\) völlig erfüllt; ziehen wir also nun auch für dieselbe die Folgerungen, welche oben ganz allgemein für die \(G_{st}\) galten.

Zunächst werden wir eine grössere Reihe combinierter Untergruppen \NFolio{I}{408}der \(G_{72}\) unmittelbar angeben können, indem wir die Untergruppen der \(G_6\) einzeln mit denen der \(G_{12}\) combinieren. Darüber hinaus treten aber auch noch intermediäre Untergruppen auf und wenigstens eine derselben wollen wir hier etwas ausführlicher betrachten. In der \(G_6\) giebt es eine ausgezeichnete Untergruppe \(G_3\), deren Substitutionen 1, \(v_1\), \(v_2\) seien. Wählen wir diese \(G_3\) für die oben allgemein mit \(G_\sigma\) bezeichnete Untergruppe, wobei dann \(G_{\varkappa\sigma}\) unsere jetzige \(G_6\) sein soll. In der \(G_{12}\) giebt es eine Vierergruppe \(G_4\) und in dieser drei \(G_2\), welche einzeln innerhalb der \(G_4\) ausgezeichnet sind. Die Operationen der \(G_4\) seien 1, \(w_1\), \(w_2\), \(w_3\); eine besonders herausgegriffene \(G_2\) enthalte 1 und \(w_1\). Wir nehmen dann diese \(G_2\) als die oben durch \(G_\tau\) bezeichnete Gruppe, während die \(G_{\varkappa\tau}\) nun unsere Vierergruppe \(G_4\) sein wird. An Stelle der \(g_\varkappa^{(v)}\) und \(g_\varkappa^{(w)}\) treten hier zwei Gruppen zweiter Ordnung \(g_2\). Diese bezieht man nun in der That sofort auf \emph{eine} bestimmte Weise holoedrisch isomorph auf einander, wie sich denn überhaupt stets zwei cyclische Gruppen gleicher Ordnung in diese Beziehung zu einander setzen lassen. Man sieht, hier sind alle Bedingungen für die Existenz einer intermediären \(G_{2\cdot 2\cdot 3}\) erfüllt; wollen wir deren Substitutionen jetzt auch noch explicite kennen lernen.

Durch Combination der Vierergruppe \(G_4\) und der \(G_6\) der Substitutionen (1) entspringt eine \(G_{24}\), deren Operationen, in gewohnter Weise angeordnet, diese sind:
\[G_4\left\{\overbrace{\begin{array}{r|l} G_2\left\{\overbrace{\begin{array}{lll} 1, & \begin{pmatrix} 1, & 3 \\ 3, & 4 \end{pmatrix}, & \begin{pmatrix} 2, & 3 \\ 3, & 5 \end{pmatrix} \\ \begin{pmatrix} 1, & 2 \\ 2, & 5 \end{pmatrix}, & \begin{pmatrix} 1, & 5 \\ 5, & 2 \end{pmatrix}, & \begin{pmatrix} 2, & 1 \\ 1, & 1 \end{pmatrix} \end{array}}^{G_3}\right. & \begin{array}{lll} \begin{pmatrix} 1, & 3 \\ 0, & 1 \end{pmatrix}, & \begin{pmatrix} 1, & 0 \\ 3, & 1 \end{pmatrix}, & \begin{pmatrix} 2, & 3 \\ 3, & 2 \end{pmatrix} \\ \begin{pmatrix} 1, & 5 \\ 2, & 5 \end{pmatrix}, & \begin{pmatrix} 1, & 2 \\ 5, & 5 \end{pmatrix}, & \begin{pmatrix} 2, & 1 \\ 1, & 4 \end{pmatrix} \end{array} \\ \hline \begin{array}{lll} \begin{pmatrix} 1, & 4 \\ 4, & 5 \end{pmatrix}, & \begin{pmatrix} 1, & 1 \\ 1, & 2 \end{pmatrix}, & \begin{pmatrix} 2, & 5 \\ 5, & 1 \end{pmatrix} \\ \begin{pmatrix} 3, & 2 \\ 4, & 3 \end{pmatrix}, & \begin{pmatrix} 3, & 5 \\ 1, & 0 \end{pmatrix}, & \begin{pmatrix} 0, & 1 \\ 5, & 3 \end{pmatrix} \end{array} & \begin{array}{lll} \begin{pmatrix} 1, & 1 \\ 4, & 5 \end{pmatrix}, & \begin{pmatrix} 1, & 4 \\ 1, & 5 \end{pmatrix}, & \begin{pmatrix} 2, & 5 \\ 5, & 4 \end{pmatrix} \\ \begin{pmatrix} 3, & 5 \\ 4, & 3 \end{pmatrix}, & \begin{pmatrix} 3, & 2 \\ 1, & 3 \end{pmatrix}, & \begin{pmatrix} 0, & 1 \\ 5, & 0 \end{pmatrix} \end{array} \end{array}}^{G_6}\right.\]
Indem für uns \(\varkappa=2\) ist, wird \(\begin{pmatrix} 1, & 1 \\ 4, & 5 \end{pmatrix}\) die oben mit \(v_\sigma w_\tau\) bezeichnete Operation. Die combinierte Untergruppe \(G_{2\cdot 3}\) ist, wie man sofort berechnet, eine cyclische \(G_6\), und die Vereinigung von deren sechs Substitutionen mit \(\begin{pmatrix} 1, & 1 \\ 4, & 5 \end{pmatrix}\) führt auf die sechs im letzten Rechteck des eben aufgestellten Schemas angeführten Operationen, die man übrigens \NFolio{I}{409}ohne Mühe als solche der Periode zwei erkennt. \emph{Die intermediäre \(G_{12}\), aus diesen letzten sechs Substitutionen und der combinierten \(G_{2\cdot 3}\) bestehend, erweist sich dergestalt als eine Gruppe \(G_{12}\) vom Diedertypus.}

\SecHead{\SecMark{1-2-7-s9}{§ 9. Reduction des Problems der Zerlegung der Gruppen Gμ₍ₙ₎, bez. G₂μ₍ₙ₎. Historisches}}{§ 9.}{Reduction des Problems der Zerlegung der Gruppen \(G_{\mu(n)}\), bez. \(G_{2\mu(n)}\). Historisches.}
Die Entwicklungen der vorigen Paragraphen haben allgemeine Bedeutung für diejenigen Stufenzahlen \(n=n_1\cdot n_2\), die aus zwei gegen einander relativ primen Zahlen \(n_1\), \(n_2\) zusammengesetzt sind. Um dies in Allgemeinheit zu erörtern, müssen wir uns indessen der homogenen Substitutionen bedienen, was für den Fall \(n=6\) des vorigen Paragraphen noch nicht unbedingt nötig war.

Zwei homogene Modulsubstitutionen sind stets und nur dann modulo \(n\) congruent, wenn sie einander mod. \(n_1\) und mod. \(n_2\) einzeln genommen congruent sind\Fn{Man zeigt leicht, dass dieser Satz bei den nicht-homogenen Substitutionen nicht gilt. Da giebt es vielmehr stets \emph{zwei} modulo \(n\) incongruente Operationen, die beide modulo \(n_1\) und modulo \(n_2\), einzeln genommen, \(\equiv 1\) sind; z. B. sind die beiden modulo 12 verschiedenen Typen \(\begin{pmatrix} 7, & 0 \\ 0, & 7 \end{pmatrix}\), \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\) doch beide sowohl mod. 3 wie mod. 4 der Identität congruent. Eben dieser Sachlage wegen müssen wir im Texte die homogenen Substitutionen heranziehen. Eine Ausnahme findet übrigens wieder für den Fall statt, dass eine der Zahlen \(n_1\), \(n_2\) gleich 2 ist; alsdann gilt der Satz für die nicht-homogenen Substitutionen genau in der Form, wie er im Texte für die homogenen aufgestellt wurde. Hierher gehört das im vorigen Paragraphen betrachtete Beispiel \(n=6\), weshalb wir auch dort mit den nicht-homogenen Substitutionen unbeschadet arbeiten konnten.}. Es wird nun in der \(G_{2\mu(n)}\) der mod. \(n\) incongruenten Substitutionen eine gewisse Reihe modulo \(n_2\) mit der Identität congruenter Substitutionen sich finden. Unter den Substitutionen dieser Reihe können keine zwei modulo \(n_1\) congruent ausfallen, während andrerseits in derselben noch alle \(2\mu(n_1)\) modulo \(n_1\) incongruenten Typen auftreten müssen, letzteres deshalb, weil nach \Go{de-1-2-7-s4}{§ 4}, \Go{de-f-I-395}{p. 395} auch in der Hauptcongruenzgruppe \(n_2^{\text{ter}}\) Stufe noch alle Typen mod. \(n_1\) vorkommen. Die Zahl der mod. \(n_2\) mit der Identität congruenten Substitutionen der \(G_{2\mu(n)}\) ist sonach \(2\mu(n_1)\). \emph{Letztere werden dabei eine in der \(G_{2\mu(n)}\) ausgezeichnete Untergruppe \(G_{2\mu(n_1)}\) bilden;} möge sie aus
\[1, v_1, v_2, \cdots, v_{2\mu(n_1)-1} \tag{1}\]
bestehen. Diese \(2\mu(n_1)\) Operationen können wir auf der anderen Seite als ein Repräsentantensystem der homogenen Hauptcongruenzgruppe \(\Gamma_{2\mu(n_1)}\) in Bezug auf die Gesamtgruppe \(\Gamma\) ansehen; \emph{besagte \(G_{2\mu(n_1)}\) ist sonach die zur Stufe \(n_1\) gehörige endliche Gruppe \(2\mu(n_1)^{\text{ter}}\) Ordnung.} In \NFolio{I}{410}ganz entsprechender Weise bilden die modulo \(n_1\) mit der Identität congruenten Substitutionen eine ausgezeichnete \(G_{2\mu(n_2)}\) in der \(G_{2\mu(n)}\), welche als die zur Stufe \(n_2\) gehörige endliche Gruppe \(2\mu(n_2)^{\text{ter}}\) Ordnung aufgefasst werden kann. Die Substitutionen derselben sollen heissen:
\[1, w_1, w_2, \cdots, w_{2\mu(n_2)-1}. \tag{2}\]

Da die \(G_{2\mu(n_1)}\) ausgezeichnet in \(G_{2\mu(n)}\) enthalten ist, so haben wir jedenfalls
\[w_k^{-1}v_iw_k\equiv v_l, \Mod{n_1\cdot n_2}.\]
Betrachten wir diese Congruenz aber nur mod. \(n_1\), so kommt \(v_i\equiv v_l\Mod{n_1}\), da \(w_k\equiv 1, \Mod{n_1}\) ist. Inzwischen sind doch die Substitutionen (1) mod. \(n_1\) alle verschieden; wir haben also notwendig \emph{\(i=l\), so dass jede Operation \((1)\) mit jeder einzelnen Operation \((2)\) vertauschbar ist:}
\[v_iw_k\equiv w_kv_i, \Mod{n}. \tag{3}\]

\emph{Die Gruppe \(G_{2\mu(n)}\) entsteht jetzt offenbar durch Combination ihrer beiden Untergruppen \(G_{2\mu(n_1)}\), \(G_{2\mu(n_2)}\);} in der That ist ja auch (cf. 3 \Go{de-f-I-395}{p. 395}):
\[2\mu(n)=2\mu(n_1)\cdot 2\mu(n_2).\]

Man sieht, dass wiederum alle Vorbedingungen für die Entwicklungen von \Go{de-1-2-7-s7}{§ 7}, \Go{de-f-I-402}{p. 402} erfüllt sind, und dass demgemäss die dort durch \(G_{st}\) bezeichnete Gruppe nun direct mit der \(G_{2\mu(n)}\) identificiert werden kann. Man wird also auf Grund der an der gemeinten Stelle entwickelten Regeln die Gesamtheit aller in \(G_{2\mu(n)}\) enthaltenen Untergruppen durch einfache Massnahmen aufstellen können, wenn wir zuvor die Gruppen \(G_{2\mu(n_1)}\) und \(G_{2\mu(n_2)}\) einzeln vollständig in ihre Untergruppen zerlegt denken. \emph{Wir haben solchergestalt das Problem der Zerlegung der \(G_{2\mu(n)}\) im wesentlichen auf die beiden einfacheren Probleme der Zerlegung der Gruppen \(G_{2\mu(n_1)}\) und \(G_{2\mu(n_2)}\) zurückgeführt.} Wie wir nun die Reduction unserer Aufgabe noch weiterführen werden, liegt auf der Hand. Möge die Zerlegung der Zahl \(n\) in ihre Primfactoren auf \(n=q^\nu\cdot q_1^{\nu_1}\cdot q_2^{\nu_2}\cdots\) führen, so werden wir zuvörderst die Gruppen \(G_{2\mu(q^\nu)}\), \(G_{2\mu(q_1^{\nu_1})}\), \(\cdots\) einzeln zerlegen, worauf nun die Regeln von \Go{de-1-2-7-s7}{§ 7} zu wiederholten Malen anzuwenden sein würden. Bei dieser Sachlage brauchen wir also gar nicht die Gruppe \(G_{2\mu(n)}\) für alle möglichen Werte von \(n\) zu zerlegen; \emph{vielmehr hat sich unser Problem im wesentlichen darauf reduciert, dass wir für alle Primzahlpotenzen \(q^\nu\) die Zerlegung der bezüglichen \(G_{2\mu(q^\nu)}\) thatsächlich ableisten.} Alsdann aber würden wir für jedes uns vorgelegte \(n\) die vielleicht umfänglichen, aber doch im Princip elementaren Massnahmen des \Go{de-1-2-7-s7}{§ 7} auszuüben haben, um auf Grund der geleisteten Zerlegung der Gruppen \(G_{2\mu(q^\nu)}\) nun auch die Zerlegung von \(G_{2\mu(n)}\) zu erledigen.

\NFolio{I}{411}Wir wollen nun sogleich mitteilen, in wie weit die hier vorgelegten Probleme heutzutage ihre Auflösung gefunden haben. Die Zerlegung der nicht-homogenen \(G_{\mu(q^\nu)}\) für eine beliebige Primzahlpotenz ist in der That durch Hrn. \Name{Gierster} geliefert worden\Fn{Man sehe die Arbeit: \emph{„Über die Galois'sche Gruppe der Modulargleichung, wenn der Transformationsgrad die Potenz einer Primzahl \(>2\) ist“,} Math. Ann. Bd. 26, p. 309 (1885).}. (Nur blieb dabei vorerst der Fall \(q=2\) ausser Betracht, der sich nicht ohne weiteres unter den allgemeinen Fall subsumiert). Nehmen wir hinzu, dass von hier aus der Fortgang zu den homogenen Gruppen \(G_{2\mu(q^\nu)}\) ohne besondere Mühe geleistet werden könnte, so wird man zufolge der gerade vorausgeschickten Bemerkungen das Problem der Zerlegung der Gruppen \(G_{2\mu(n)}\) und damit zugleich das Problem der Aufstellung aller Congruenzgruppen als ein im wesentlichen gelöstes ansehen dürfen und wird in diesem Sinne die grosse Bedeutung der genannten Gierster'schen Arbeit anerkennen.

Freilich wird es für uns im folgenden der Kürze halber nicht statthaft sein, Hrn. \Name{Gierster} bis zum allgemeinen Fall der Primzahlpotenz \(q^\nu\) zu folgen. Wir werden vielmehr in ausführlicher Weise nur den niedersten hierbei in Betracht kommenden Fall der einfachen Primzahl \(q\) berücksichtigen. \emph{In der That soll eben dieses in den beiden folgenden Kapiteln unsere Aufgabe sein: Die vollständige Zerlegung der nicht-homogenen Gruppe \(G_{\mu(q)}\) zu entwickeln} (womit wir uns dann die Mittel zur Aufstellung aller Congruenzgruppen von Primzahlstufe verschafft haben werden). Auch für diesen Fall der Primzahlstufe \(q\) ist eine Arbeit von Hrn. \Name{Gierster} grundlegend gewesen\Fn{Man sehe \Name{Gierster}'s Abhandlung \emph{„Die Untergruppe\Sic{k065} der Galois'schen Gruppe der Modulargleichung für den Fall eines primzahligen Transformationsgrades“,} Math. Ann. Bd. 18, p. 319 (1881).}, indem in derselben zum ersten Male die \(G_{\mu(q)}\) \Sp{vollständig} zerlegt und zugleich der Beweis dieser Vollständigkeit beigebracht wurde. Ein grosser Teil der in der \(G_{\mu(q)}\) enthaltenen Untergruppen ist freilich schon früher von J. A. \Name{Serret}\Fn{Man vergl. die bezüglichen Mitteilungen von \Name{Serret} in den Comptes Rendus von 1859 und 1860, sowie dessen \emph{Cours d'algèbre supérieure} t. II \Go{de-f-II-363}{p. 363} u. f.} aufgestellt und untersucht worden. Das gilt, wie wir hier zum Schluss vorläufig anführen, insbesondere von den cyclischen Untergruppen der \(G_{\mu(q)}\), die im nächstfolgenden Kapitel zur Aufstellung gelangen sollen. Auf die ersten Untersuchungen, welche \Name{Galois} über die hier in Betracht kommenden Fragen ausgeführt hat, werden wir noch verschiedentlich zurückkommen\Fn{Oeuvres de Galois l. c. (Lettre à Mr. Chevalier vom 29. Mai 1832).}.

\NFolio{I}{412}\SecHead{\SecMark{1-2-7-s10}{§ 10. Das Verzweigungsschema ausgezeichneter Congruenzgruppen}}{§ 10.}{Das Verzweigungsschema ausgezeichneter Congruenzgruppen.}
Am Schlusse des gegenwärtigen Kapitels fügen wir noch einige Entwicklungen an, vermöge deren wir die Tragweite unserer Methode, durch Congruenzen modulo \(n\) Untergruppen der Modulgruppe zu definieren, bezeichnen wollen. Wir handeln dabei zweckmässiger Weise vorerst vom Verzweigungsschema einer ausgezeichneten Congruenzgruppe der \(n^{\text{ten}}\) Stufe, die wir \(\Gamma^{(n)}\) nennen wollen. Da \(\Gamma^{(n)}\) die Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe als Untergruppe in sich enthält, so wird sich das Polygon der letzteren durch eine bestimmte Anzahl von Polygonen der \(\Gamma^{(n)}\) einfach und vollständig bedecken lassen. Es entspringt daraus insbesondere der Satz, dass das Verzweigungsschema der ausgezeichneten \(\Gamma^{(n)}\) \(\left\{2, 3, \frac{n}{\tau}\right\}\) sein wird, wo \(\tau\) ein Teiler der Zahl \(n\) ist. Dass hier nun \(\tau\) notwendig 1 ist, d. h. \emph{dass jede im Sinne von § \(6\), p. \(401\), eigentlich zur \(n^{\text{ten}}\) Stufe gehörige Congruenzgruppe stets das Verzweigungsschema \(\{2, 3, n\}\) besitzt,} wollen wir jetzt zeigen.

Wir zerlegen zu dem Ende die Stufenzahl \(n\) in ihre Primfactoren \(n=q^\nu\cdot q_1^{\nu_1}\cdot q_2^{\nu_2}\cdots\) und greifen einen derselben, etwa \(q\), heraus, wobei wir voraussetzen, dass der ihm zugehörige Exponent \(\nu>1\) sei. Da zufolge (7) \Go{de-f-I-397}{p. 397} unter diesen Umständen \(\mu(n)=q^3\cdot\mu\left(\frac{n}{q}\right)\) ist, so wird es in der \(G_{\mu(n)}\) der mod. \(n\) incongruenten Substitutionen im ganzen \(q^3\) mit der Identität mod. \(\frac{n}{q}\) congruente Substitutionen geben. Die Gestalt derselben bestimmt man sofort zu:
\[V\equiv\begin{pmatrix} 1+a\frac{n}{q}, & b\frac{n}{q} \\ c\frac{n}{q}, & 1-a\frac{n}{q} \end{pmatrix}, \quad \Mod{n}, \tag{1}\]
wobei \(a\), \(b\), \(c\) unabhängig von einander Restsysteme modulo \(q\) durchlaufen sollen. Diese \(q^3\) Operationen bilden innerhalb der \(G_{\mu(n)}\) eine ausgezeichnete Untergruppe \(G_{q^3}\); denn es ist die Hauptcongruenzgruppe \(\left(\frac{n}{q}\right)^{\text{ter}}\) Stufe, die sich modulo \(n\) genommen auf die in Rede stehende \(G_{q^3}\) reduciert. Die Structur dieser \(G_{q^3}\) ist aufs leichteste in Erfahrung zu bringen. Bezeichnen wir die einzelne Operation (1) kurz durch \((a, b, c)\), so hat man auf Grund leichter Rechnung für die Combination zweier unter ihnen die Formel:
\[(a, b, c)\cdot(a', b', c')=(a+a', b+b', c+c').\]
Wir entnehmen daraus, dass erstlich jede Substitution (1), die Identität ausgenommen, die Periode \(q\) besitzt, dass aber weiter je zwei Substitutionen \NFolio{I}{413}(1) mit einander vertauschbar sind. Es giebt demzufolge in der \(G_{q^3}\) im ganzen \((q^2+q+1)\) cyclische \(G_q\), während je zwei unter ihnen combiniert eine \(G_{q^2}\) liefern. Eine solche \(G_{q^2}\) haben wir z. B. in den \(q^2\) Operationen \((0, b, c)\) vor uns, welche sich aus den beiden \((0, 1, 0)\) und \((0, 0, 1)\) erzeugen lassen. Ziehen wir hieraus noch die Folgerung, dass sich die \(G_{q^3}\) erzeugen lässt aus den drei Operationen:
\[V_1=\begin{pmatrix} 1, & \frac{n}{q} \\ 0, & 1 \end{pmatrix}, \quad V_2=\begin{pmatrix} 1, & 0 \\ -\frac{n}{q}, & 1 \end{pmatrix}, \quad V_3=\begin{pmatrix} 1+\frac{n}{q}, & \frac{n}{q} \\ -\frac{n}{q}, & 1-\frac{n}{q} \end{pmatrix}, \tag{2}\]
in welchen wir übrigens drei mit einander gleichberechtigte parabolische Modulsubstitutionen der Amplitude \(\left(\frac{n}{q}\right)\) erkennen.

Eine Congruenzgruppe \(\left(\frac{n}{q}\right)^{\text{ter}}\) Stufe wird sich modulo \(n\) stets auf eine solche Untergruppe der \(G_{\mu(n)}\) reducieren, welche unsere \(G_{q^3}\) in sich enthält. Aber auch der umgekehrte Satz gilt offenbar: Reduciert sich eine durch Congruenzen modulo \(n\) vollständig definierbare Untergruppe \(\Gamma_{\mu'}\) der Modulgruppe modulo \(n\) auf eine solche Untergruppe der \(G_{\mu(n)}\), welche die \(G_{q^3}\) in sich enthält, so enthält \(\Gamma_{\mu'}\) bereits die Hauptcongruenzgruppe \(\left(\frac{n}{q}\right)^{\text{ter}}\) Stufe in sich und ist der \(\left(\frac{n}{q}\right)^{\text{ten}}\) oder einer noch niedrigeren Stufe zuzuerteilen. Bei Anwendung dieses Satzes kann man sich offenbar damit begnügen, in der mod. \(n\) reducierten \(\Gamma_{\mu'}\) die drei Operationen (2) nachzuweisen; gelingt dies, so wird sich in der reducierten \(\Gamma_{\mu'}\) die ganze \(G_{q^3}\) finden. Ist überdies \(\Gamma_{\mu'}\) in der Gesamtgruppe \(\Gamma\) ausgezeichnet, so wird in der mod. \(n\) reducierten \(\Gamma_{\mu'}\) mit der einzelnen Substitution (2) auch jede der beiden anderen auftreten. Hiernach vereinfacht sich unser Satz dahin, dass wir sagen: \emph{Eine in der Modulgruppe \(\Gamma\) ausgezeichnete Untergruppe, die sich durch Congruenzen mod. \(n\) vollständig definieren lässt, in der sich aber eine mod. \(n\) mit \(\begin{pmatrix} 1, & \frac{n}{q} \\ 0, & 1 \end{pmatrix}\) congruente Substitution findet, wird sich auch bereits durch Congruenzen mod. \(\frac{n}{q}\) vollständig definieren lassen.}

Ein entsprechender Satz gilt auch für den Fall, dass nur die erste Potenz der Primzahl \(q\) in \(n\) aufgeht; inzwischen liegen die Verhältnisse hier in mehrfachem Betracht etwas anders. Wir schreiben \(n=q\cdot n'\), wobei also \(n'\) eine durch \(q\) nicht mehr teilbare Zahl sein wird, und gehen übrigens zweckmässig für einen Augenblick auf die \NFolio{I}{414}homogenen Modulsubstitutionen zurück. In der homogenen \(G_{2\mu(n)}\) giebt es \(2\mu(q)\) mit der Identität modulo \(n'\) congruente Operationen, die eine ausgezeichnete \(G_{2\mu(q)}\) bilden. In dieser \(G_{2\mu(q)}\) haben wir die Gruppe modulo \(q\) incongruenter homogener Modulsubstitutionen vor uns, und wir wissen von dieser Gruppe, dass sie sich z. B. aus denjenigen beiden in ihr enthaltenen Operationen herstellen lässt, die modulo \(q\) mit \(S\) bez. \(T\) congruent sind. Gehen wir zu den nicht-homogenen Substitutionen zurück, so werden sich dabei alle diejenigen homogenen Untergruppen der \(G_{2\mu(n)}\), welche die mit \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) modulo \(n\) congruente homogene Substitution enthalten, auf nicht-homogene Untergruppen der \(G_{\mu(n)}\) jeweils der halben Ordnung reducieren; alle \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) mod. \(n\) nicht enthaltende homogene Untergruppen behalten beim Rückgang zur nicht-homogenen \(G_{\mu(n)}\) ihre Ordnung bei. Zu den Untergruppen letzterer Art gehört nun auch die \(G_{2\mu(q)}\), und in der That giebt es \(2\mu(q)\) verschiedene, mit der Identität modulo \(n'\) congruente Operationen in der \(G_{\mu(n)}\). Es liegt also zwischen der nicht-homogenen \(G_{2\mu(q)}\) und der homogenen \(G_{2\mu(q)}\) \Sp{holo}edrischer Isomorphismus vor, bei dem eine Operation der letzteren Gruppe nicht-homogen geschrieben direct die entsprechende Operation der ersteren Gruppe giebt, während umgekehrt eine Operation der ersten nur unter bestimmter Fixierung des Vorzeichens ihrer Coefficienten in die entsprechende homogene Substitution gespalten werden kann. Immerhin ist offenbar, dass den beiden mit \(S\) und \(T\) mod. \(q\) congruenten Operationen der homogenen \(G_{2\mu(q)}\) die beiden mit den nicht-homogenen Substitutionen \(S\) bez. \(T\) modulo \(q\) congruenten Operationen der nicht-homogenen \(G_{2\mu(q)}\) zugewiesen sind; letztere sind also \emph{erzeugende} Operationen der nicht-homogenen \(G_{2\mu(q)}\)\Fn{Man vergl. hier auch die Note auf der folgenden Seite.}.

Liege jetzt wieder eine (nicht-homogene) Untergruppe \(\Gamma_{\mu'}\) der Modulgruppe \(\Gamma\) vor, die sich durch Congruenzen modulo \(n\) völlig charakterisieren lässt. Finden sich alsdann in der mod. \(n\) reducierten \(\Gamma_{\mu'}\) zwei Operationen, die modulo \(n'\) mit der Identität, modulo \(q\) aber bez. mit \(S\) und \(T\) congruent sind, so umfasst \(\Gamma_{\mu'}\) die Hauptcongruenzgruppe der Stufe \(n'\) in sich und lässt sich bereits durch Congruenzen mod. \(\frac{n}{q}\) vollständig charakterisieren. Ist insbesondere \(\Gamma_{\mu'}\) eine ausgezeichnete Untergruppe, und ist \(V\) diejenige Operation der \(\Gamma_{\mu'}\), die mod. \(n'\) mit 1, mod. \(q\) aber mit \(S\) congruent ist, so wird neben \(V\) in \NFolio{I}{415}der Untergruppe \(\Gamma_{\mu'}\) auch \(T^{-1}VT=TVT\) und also auch \(VTVTV=V'\) vorkommen; offenbar aber ist \(V'\equiv 1, \Mod{n'}\) und \(V'\equiv STSTS\Mod{q}\), welche letztere Substitution \(STSTS\) keine andere ist als \(T\)\Fn{Man bemerke übrigens, dass Substitution \(V'=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\), obschon sie \(\equiv 1\Mod{n'}\) ist und modulo \(q\) die Periode zwei besitzt, dennoch als Operation der \(G_{\mu(n)}\) d. h. modulo \(n\) betrachtet von der Periode \emph{vier} ist. Ist nämlich \[V'^2=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix},\] so berechnet man sofort \(\beta'\equiv\gamma'\equiv 0, \Mod{n}\), aber \(\alpha'\equiv\delta'\equiv -1, \Mod{q}\) und \(\alpha'\equiv\delta'\equiv +1, \left(\text{mod. }\frac{n}{q}\right)\); mod. \(n\) genommen können also \(\alpha'\) und \(\delta'\) weder mit \(+1\) noch mit \(-1\) congruent sein. Wohl aber zeigt man leicht \(V'^4\equiv 1, \Mod{n}\).}. Daher endlich das Resultat: \emph{Findet sich in der ausgezeichneten Untergruppe \(\Gamma_{\mu'}\), die sich vollständig durch Congruenzen modulo \(n\) charakterisieren lässt, eine Substitution, die modulo \(\frac{n}{q}\) mit \(1\), modulo \(q\) aber mit \(S\) congruent ist, so lässt sich \(\Gamma_{\mu'}\) bereits vollständig durch Congruenzen modulo \(\frac{n}{q}\) definieren.}

Die durchgeführte Betrachtung bringen wir nun in Anwendung auf die im Eingang des Paragraphen mit \(\Gamma^{(n)}\) bezeichnete ausgezeichnete Congruenzgruppe. Dieselbe sollte zur \(n^{\text{ten}}\) Stufe gehören und damit haben wir, wie wir hier nochmals betonen, bereits zum Ausdruck gebracht, dass \(\Gamma^{(n)}\) nicht schon durch Congruenzen bezüglich eines Teilers von \(n\), der von \(n\) selbst verschieden ist, definiert werden kann. Man setze jetzt, es sei das Verzweigungsschema von \(\Gamma^{(n)}\) \(\left\{2, 3, \frac{n}{\tau}\right\}\), so werden alle parabolischen Modulsubstitutionen, deren Amplitude durch \(\frac{n}{\tau}\) teilbar ist, in \(\Gamma^{(n)}\) enthalten sein. Teile jetzt die Primzahl \(q\), welche in \(n\) in der Potenz \(\nu>1\) enthalten sei, \(\frac{n}{\tau}\) nur in der Potenz \(\nu'<\nu\), so ist \(\frac{n}{q}\) sicher durch \(\frac{n}{\tau}\) teilbar, und \(\begin{pmatrix} 1, & \frac{n}{q} \\ 0, & 1 \end{pmatrix}\) ist eine in \(\Gamma^{(n)}\) enthaltene Substitution. Unter diesen Umständen könnte \(\Gamma^{(n)}\) nicht zur \(n^{\text{ten}}\) Stufe gehören. Sei zweitens \(q\) nur in erster Potenz in \(n\) enthalten, finde sich aber in \(\frac{n}{\tau}\) überhaupt nicht mehr. Dann teilt \(\frac{n}{\tau}\) jedenfalls die Zahl \(\frac{n}{q}=n'\); in \(\Gamma^{(n)}\) finden sich also die parabolischen Substitutionen \(V=\begin{pmatrix} 1, & bn' \\ 0, & 1 \end{pmatrix}\), und hier kann man die ganze Zahl \(b\) leicht so wählen, dass \(bn'\equiv 1, \Mod{q}\) wird, da \(n'\) relativ \NFolio{I}{416}prim gegen \(q\) ist. Die so in \(\Gamma^{(n)}\) nachgewiesene Operation \(V\) würde aber \(\equiv 1, \Mod{n'}\) und \(\equiv S, \Mod{q}\) sein, so dass auch unter diesen Umständen \(\Gamma^{(n)}\) nicht zur \(n^{\text{ten}}\) Stufe gehören könnte. Zusammenfassend finden wir also, dass \(q\) in \(\frac{n}{\tau}\) auf alle Fälle ebenso oft enthalten sein muss als in \(n\). Da die nämliche Überlegung für alle in \(n\) enthaltenen Primzahlen passt, so entspringt die Identität von \(\frac{n}{\tau}\) und \(n\) und damit das Resultat, um welches es uns hier zu thun war: \emph{Eine ausgezeichnete Congruenzgruppe der \(n^{\text{ten}}\) Stufe besitzt das Verzweigungsschema \(\{2, 3, n\}\).}

\SecHead{\SecMark{1-2-7-s11}{§ 11. Congruenzcharakter der Untergruppen nter Classe. Tragweite der Congruenzgruppen}}{§ 11.}{Congruenzcharakter der Untergruppen \(n^{\text{ter}}\) Classe. Tragweite der Congruenzgruppen.}
Aus dem Schlusssatze des vorigen Paragraphen wollen wir jetzt endlich eine Reihe von Folgerungen ziehen, auf die wir bereits im Anfang des \Go{de-1-2-7-s5}{§ 5}, \Go{de-f-I-397}{p. 397} hindeuteten. Im Anschluss an den damaligen Gedankengang knüpfen wir an die zur Zahl \(n\) gehörige, oben durch \(\Gamma_{\{n\}}\) bezeichnete ausgezeichnete Untergruppe vom Index \(\infty\) an\Fn{Wobei wir also \(n\geqq 6\) nehmen.}. Die Substitutionen derselben wollen wir bezüglich des beliebig gewählten Zahlmoduls \(m\) reducieren. Dabei werden wir entweder alle \(\mu(m)\) Typen mod. \(m\) incongruenter Substitutionen erhalten, oder es finden sich nicht alle, sondern nur einige von ihnen, die alsdann innerhalb der \(G_{\mu(m)}\) eine \emph{ausgezeichnete} Untergruppe abgeben; man entnimmt letzteres leicht aus dem Umstande, dass \(\Gamma_{\{n\}}\) in \(\Gamma\) ausgezeichnet enthalten ist. Im ersteren dieser beiden Fälle ist \(\Gamma_{\{n\}}\) durch Congruenzen mod. \(m\) in keiner Weise eingeschränkt, im letzteren ist sie Untergruppe einer ausgezeichneten Congruenzgruppe \(m^{\text{ter}}\) Stufe. Diese Untergruppe besitzt nun ein Verzweigungsschema \(\{2, 3, m\}\), und andrerseits muss sich das zugehörige Fundamentalpolygon nach früheren Sätzen nicht nur glatt in die Teilung \((2, 3, n)\) einlagern lassen, sondern auch, durch die bezüglichen erzeugenden Substitutionen reproduciert, zu einer \emph{einfachen} Bedeckung der Teilung \((2, 3, n)\) hinführen. Es ist demnach notwendig \(m\) ein Teiler der Zahl \(n\). Nun wissen wir aber bereits, dass \(\Gamma_{\{n\}}\) Untergruppe der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe ist. Daher gewinnen wir den Satz: \emph{\(\Gamma_{\{n\}}\) ist freilich Untergruppe der Hauptcongruenzgruppe \(\Gamma_{\mu(n)}\) und damit überhaupt Untergruppe der Congruenzgruppen der Stufe \(n\) oder \(\frac{n}{\tau}\), wo \(\tau\) ein beliebiger Teiler von \(n\) ist; sie ist aber \Sp{nicht} Untergruppe irgend einer anderen Congruenzgruppe irgend welcher Stufe.} Wir können das auch dahin aussprechen: \emph{Die Substitutionen \(v\) der \(\Gamma_{\{n\}}\)} \NFolio{I}{417}\emph{sind an die Bedingung \(v\equiv 1, \Mod{n}\) geknüpft; alle übrigen darüber hinaus noch hinzukommenden arithmetischen Merkmale dieser Substitutionen sind solche, die sich nicht in unserer Weise durch Congruenzen bezüglich fester Zahlmoduln \(m\) charakterisieren lassen}\Fn{Dieser den Congruenzcharakter der Untergruppen \(\Gamma_{\{n\}}\) betreffende Satz wurde von Hrn. \Name{Pick} gelegentlich einer Correspondenz desselben mit dem Herausgeber (Sommer 1886) ohne Beweis geäussert. Die im Texte gerade vorliegenden Entwicklungen, sowie überhaupt die principielle Verwertung der Untergruppen \(\Gamma_{\{n\}}\) gehen auf anderweit nicht veröffentlichte Untersuchungen des \Sp{Herausgebers} zurück.}.

Liege jetzt irgend eine Untergruppe \(\Gamma_\mu\) von endlichem Index \(\mu\) vor, so wollen wir zuvörderst deren Classe bestimmen, welche sich als die \(n^{\text{te}}\) finde. Alsdann ist \(\Gamma_{\{n\}}\) Untergruppe von \(\Gamma_\mu\), und es finden sich selbstverständlich in \(\Gamma_\mu\), mod. \(m\) betrachtet, alle diejenigen Typen von Modulsubstitutionen, die auch schon in \(\Gamma_{\{n\}}\) enthalten sind. Mit Rücksicht auf den soeben für \(\Gamma_{\{n\}}\) gefundenen Satz entspringt daher hier das wichtige Resultat: \emph{Ist eine Untergruppe \(n^{\text{ter}}\) Classe der Modulgruppe in einer Congruenzgruppe enthalten, so ist deren Stufe \(n\) oder ein Teiler von \(n\).}

Haben wir die Untergruppe \(\Gamma_\mu\) etwa auf Grund des Verzweigungssatzes definiert, und sollen wir alsdann entscheiden, ob sich ihre arithmetische Eigenart vollständig oder auch nur zum Teil in unserer Weise durch Congruenzen charakterisieren lässt, so ist das einzuschlagende Verfahren nach dem soeben gewonnenen Satze das folgende: Wir reducieren die erzeugenden Substitutionen von \(\Gamma_\mu\) mod. \(n\), wo \(n\) die Classe von \(\Gamma_\mu\) ist, eine Reduction, die auf die Operationen \(V_1\), \(V_2\), \(V_3\), \(\cdots\) führen möge. Durch Combination und Wiederholung derselben gewinnen wir eine bestimmte Untergruppe der \(G_{\mu(n)}\) und haben nun folgende Fälle zu unterscheiden: \emph{Entweder coincidiert die erhaltene Untergruppe von \(G_{\mu(n)}\) mit \(G_{\mu(n)}\) selbst, und dann ist \(\Gamma_\mu\) auch mod. \(n\) durch keine Congruenzen eingeschränkt, oder wir haben eine eigentliche Untergruppe von \(G_{\mu(n)}\), und diese charakterisiert dann die Einschränkung, welche man für \(\Gamma_\mu\) durch Congruenzen angeben kann. Ergiebt insbesondere die fragliche Untergruppe von \(G_{\mu(n)}\) eine Congruenzgruppe \(n^{\text{ter}}\) Stufe, deren Index mit dem Index \(\mu\) der anfänglich vorgelegten \(\Gamma_\mu\) übereinstimmt, so ist \(\Gamma_\mu\) geradezu identisch mit jener Congruenzgruppe und kann sonach durch Congruenzen modulo \(n\) \Sp{vollständig} definiert werden.} Im ersten dieser Fälle hat man übrigens gar nicht nötig, alle Operationen der \(G_{\mu(n)}\) aus den \(V_1\), \(V_2\), \(\cdots\) wirklich herzustellen; vielmehr genügt es, zwei mit \(S\) bez. \(T\) mod. \(n\) congruente Substitutionen aus den \(V_1\), \(V_2\), \(\cdots\) \NFolio{I}{418}herzustellen; diese beiden werden dann, wie wir wissen, sicher die gesamte \(G_{\mu(n)}\) erzeugen\Fn{Dieser für praktische Zwecke äusserst wichtige Kunstgriff, von dem auch bereits im vorigen Paragraphen ausgedehnter Gebrauch gemacht wurde, ist zuerst von \Name{Pick} auf eine im Texte späterhin noch explicite vorkommende Gattung von Untergruppen angewendet; vgl. dessen Arbeit: \emph{Über gewisse ganzzahlige lineare Substitutionen, welche sich nicht durch algebraische Congruenzen erklären lassen,} Math. Ann. Bd. 28, p. 119 (1886).}.

Angesichts der gewonnenen Resultate charakterisiert sich die Tragweite der im folgenden fast ausschliesslich zur Verwendung kommenden Methode, durch Congruenzen modulo \(n\) Untergruppen der Modulgruppe \(\Gamma\) zu definieren, dem Gesamtumfange des gruppentheoretischen Problems gegenüber als eine äusserst geringe\Fn{Dass nicht jede Untergruppe der Modulgruppe eine Congruenzgruppe ist, wurde von \Name{Klein} in ausdrücklicher Weise zuerst in der schon \Go{de-f-I-308}{p. 308} genannten der Münchener Akademie im Dec. 1879 vorgelegten Note: \emph{Zur Theorie der elliptischen Modulfunctionen} (abgedruckt Math. Ann. Bd. 17) angegeben. Dortselbst ist denn auch das Wort \Sp{Congruenzgruppe} zuerst gebraucht. Man vergl. hier übrigens auch noch die bereits bei Gelegenheit genannte Arbeit des \Sp{Herausgebers}: \emph{Über die Substitutionsgruppen, welche zu den aus dem Legendre'schen Integralmodul gezogenen Wurzeln gehören,} Math. Ann. Bd. 28 (1886).}. Indem man für die Untergruppen \(n^{\text{ter}}\) Classe sogleich die bezügliche Dreiecksteilung \((2, 3, n)\) zu Grunde legt und in ihr, dem Verzweigungssatze folgend, Fundamentalpolygone für die Untergruppen \(n^{\text{ter}}\) Classe absondert, zeigt sich die Anzahl von Untergruppen \(n^{\text{ter}}\) Classe als unbegrenzt gross; aber immer nur eine \emph{endliche} Anzahl unter ihnen lässt sich vollständig durch Congruenzen, und zwar mod. \(n\), definieren. Welche Merkmale arithmetischer Art für die Substitutionen der übrigen Untergruppen \(n^{\text{ter}}\) Classe zur Geltung kommen, ist uns zur Zeit noch unbekannt; aber es scheint, dass sich hier der künftigen Forschung noch ein weites Feld wichtiger zahlentheoretischer Entdeckungen darbietet.

\clearpage
\UnitStart{1-2-8}{3}{II, 8. Die cyclischen Untergruppen in den zur Primzahlstufe q gehörenden Gruppen Gq(q²-1)2, Gq₍q₂₋₁₎ und Gq₍q₂₋₁₎}{4}
\NFolio{I}{419}\ChapNo{Achtes Kapitel.}\ChapTitle{Die cyclischen Untergruppen in den zur Primzahlstufe \(q\) gehörenden Gruppen \(G_{\frac{q(q^2-1)}{2}}\), \(G_{q(q^2-1)}\) und \(\overline{G}_{q(q^2-1)}\).}
Bereits im \Go{de-1-2-8-s9}{§ 9} des letzten Kapitels wurde das Thema der Entwicklungen angegeben, welche den Rest des gegenwärtigen Abschnitts ausfüllen sollen. Wir wollen für den allgemeinen Fall der Primzahlstufe \(q\) die zugehörige endliche Gruppe \(G_{\frac{q(q^2-1)}{2}}\) in ihre Untergruppen zerlegen und uns so die Mittel zur Aufstellung aller Congruenzgruppen von Primzahlstufe schaffen. Indem wir gelegentlich auch die homogenen Substitutionen mit in Betracht ziehen, fassen wir aber namentlich unsere Aufgabe in dem Sinne etwas weiter, dass wir auch die Modulsubstitutionen zweiter Art zwischendurch mit verfolgen. Die erweiterte Modulgruppe \(\overline{\Gamma}\) reduciert sich, modulo \(q\) genommen, auf eine \(\overline{G}_{q(q^2-1)}\), in welcher die \(G_{\frac{q(q^2-1)}{2}}\) ausgezeichnete Untergruppe vom Index zwei ist; auch diese erweiterte \(\overline{G}_{q(q^2-1)}\) wollen wir also mit in Betracht ziehen.

Indem wir \(q=2\), 3 bei Seite lassen, sind die niedersten Specialwerte \(q=5\) und 7. Für beide Fälle ist uns die Zerlegung wenigstens der \(G_{\frac{q(q^2-1)}{2}}\) bereits vollständig bekannt; für \(q=5\) von den Vorlesungen über das Ikosaeder her, für \(q=7\) auf Grund der letzten Entwicklungen im vorletzten Kapitel. In der Structur der beiden für \(q=5\) und 7 eintretenden Gruppen \(G_{60}\) bez. \(G_{168}\) erkannten wir bereits oben mannigfache Analogien; das kommt jetzt darauf hinaus, dass eben \(q=5\), 7 Specialfälle der allgemeinen Primzahlstufe \(q\) sind, und dass eben deswegen in den Gruppen \(G_{60}\) und \(G_{168}\) die Structur der allgemeinen \(G_{\frac{q(q^2-1)}{2}}\) in entsprechender Weise zum Ausdruck kommen muss. Auf der anderen Seite können wir die früheren Entwicklungen über \(q=5\), 7 sehr zweckmässig zur Illustrierung unserer weiter folgenden allgemeinen Erörterungen verwerten; da werden uns namentlich die geometrischen, das Polygon \(F_{168}\) betreffenden Entwicklungen \NFolio{I}{420}von grossem Werte sein, wenn es sich darum handeln soll, entsprechende Überlegungen für die allgemeine Primzahlstufe durchzuführen, was wir uns doch auch zum Ziele stecken werden. Die Behandlung der somit bezeichneten Aufgaben teilen wir jetzt so ein, dass wir im gegenwärtigen achten Kapitel die cyclischen Untergruppen von \(G_{\frac{q(q^2-1)}{2}}\), \(G_{q(q^2-1)}\) und \(\overline{G}_{q(q^2-1)}\) behandeln, im folgenden aber die nicht-cyclischen. Zuvörderst handelt es sich also um Untersuchungen, die, wie wir schon oben des näheren angaben, zuerst von J. A. \Name{Serret} durchgeführt sind\Fn{Die erweiterte \(\overline{G}_{q(q^2-1)}\), sowie die geometrischen Vorstellungen, mit denen wir hier arbeiten, kommen bei Serret natürlich nicht vor.}.

Ein bei Durchführung der in Aussicht genommenen Untersuchungen sehr zweckmässiges zahlentheoretisches Hilfsmittel müssen wir hier vorab (in den beiden ersten Paragraphen) besprechen, da man es zumeist in den Elementen der Zahlentheorie nicht zu behandeln pflegt.

\SecHead{\SecMark{1-2-8-s1}{§ 1. Die Galois'schen imaginären Zahlen}}{§ 1.}{Die Galois'schen imaginären Zahlen.}
Möge eine Congruenz zweiten Grades mit einer Unbekannten \(x^2\equiv N, \Mod{q}\) vorgelegt sein, in welcher \(N\) ein beliebig, aber fest gewählter quadratischer Nichtrest von \(q\) ist. Dieser Congruenz kann durch keine reelle ganze Zahl genügt werden. Das veranlasst uns dazu, mit \Name{Galois}\Fn{Man vergl. hierzu \Name{Galois}' Originalarbeit: \emph{Sur la théorie des nombres,} Bulletin des Sciences Mathématiques de Férussac, Bd. 13 p. 428 (1830), oder auch \Name{Serret}, \emph{Cours d'algèbre supérieure,} Bd. 2 p. 179 oder endlich \Name{Camille Jordan}, \emph{Traité des substitutions et des équations algébriques,} p. 14. Im Texte kommt übrigens die Galois'sche Schöpfung nicht in ihrer vollen Allgemeinheit in Betracht.} eine dem Gebiete der reellen Zahlen nicht angehörige imaginäre Zahl \(\varepsilon\) dadurch zu definieren, dass wir festsetzen, es solle
\[\varepsilon^2\equiv N, \quad \Mod{q} \tag{1}\]
sein. Die Schöpfung dieser imaginären Zahl \(\varepsilon\) wird man sofort als einen Schritt erkennen, der sich völlig analog der Einführung der imaginären Einheit \(i\) vermöge der Gleichung \(x^2=-1\) an die Seite stellt. So werden wir nun auch vermittelst der reellen ganzen Zahlen \(m\), \(n\), \(\cdots\) und unserer imaginären Zahl \(\varepsilon\) die complexen ganzen Zahlen
\[m+n\varepsilon\]
aufbauen, deren es leicht erweislich mod. \(q\) im ganzen \(q^2\) incongruente giebt, die reellen Zahlen hierbei mit eingerechnet.

Sollen wir sogleich die Tragweite der Einführung dieser complexen \NFolio{I}{421}Zahlen \(m+n\varepsilon\) charakterisieren, so sei uns eine beliebige Congruenz zweiten Grades mit ganzzahligen reellen Coefficienten
\[ax^2+2bx+c\equiv 0, \quad \Mod{q}\]
vorgelegt. Dieselbe führen wir sofort auf die andere Gestalt über:
\[(ax+b)^2\equiv b^2-ac, \quad \Mod{q}. \tag{2}\]
Ist nun hier \((b^2-ac)\) quadratischer Rest von \(q\) oder durch \(q\) teilbar, so können wir sofort zwei bez. eine reelle Zahl \(x\) angeben, welche unserer Congruenz genügt. Ist demgegenüber \(b^2-ac\equiv N'\) Nichtrest von \(q\), so können wir eine Zahl \(d\) finden, welche der Congruenz \(N'\equiv d^2N\) genügt, unter \(N\) den bestimmten in (1) enthaltenen Nichtrest verstanden. Dann aber besitzt (2) offenbar die beiden Wurzeln\Fn{Unter \(\frac{b}{a}\) meinen wir hier diejenige reelle ganze Zahl, welche mit \(a\) multipliciert ein mod. \(q\) mit \(b\) congruentes Product bildet.}
\[x\equiv-\frac{b}{a}\pm\frac{d}{a}\cdot\varepsilon\equiv m\pm n\varepsilon, \quad \Mod{q}.\]
Zwei complexe Zahlen dieser Art, die sich also nur im Vorzeichen des imaginären Bestandteiles unterscheiden, sollen fortan conjugiert complex heissen. Wir merken uns also den Satz: \emph{Eine im Gebiete der reellen ganzen Zahlen irreducibele Congruenz zweiten Grades wird im Gebiete unserer complexen Zahlen reducibel und besitzt dann zwei conjugiert complexe Wurzeln \(m\pm n\varepsilon\).}

Eine Congruenz höheren, etwa \(\nu^{\text{ten}}\) Grades mit einer Unbekannten \(f_\nu(x)\equiv 0, \Mod{q}\) wird in \emph{dem} Falle eigentliche complexe Wurzeln \(m+n\varepsilon\), d. i. solche mit nicht durch \(q\) teilbaren \(n\), besitzen, wenn \(f_\nu(x)\) im Gebiete der reellen ganzen Zahlen Factoren zweiten Grades enthält, die im gewöhnlichen Sinne irreducibel sind. Es ist aber hier vor allem zu betonen, \emph{dass die Gesamtzahl incongruenter reeller oder complexer Wurzeln \((m+n\varepsilon)\) der Congruenz \(f_\nu(x)\equiv 0\) den Grad \(\nu\) derselben nicht überschreiten kann.} Dieser Satz folgt unter Zugrundelegung des Gebietes der \(q^2\) incongruenten Zahlen \(m+n\varepsilon\) genau in derselben Weise aus der Primzahleigenschaft von \(q\), wie man ihn in den Elementen der Zahlentheorie\Fn{Man vergleiche hier und in der nächsten Folge den zweiten Abschnitt der \emph{Dirichlet'schen Vorlesungen über Zahlentheorie,} herausgegeben von \Name{Dedekind}.} allein für das Gebiet der reellen ganzen Zahlen nachweist.

Ist \(\mathsf{A}=m+n\varepsilon\) irgend eine der \((q^2-1)\) nicht-verschwindenden Zahlen unseres Systems, so sei \(\overline{\mathsf{A}}\) ihre conjugiert complexe: \(\overline{\mathsf{A}}=m-n\varepsilon\). \emph{Es gilt alsdann stets die wichtige Congruenz:}
\[\overline{\mathsf{A}}\equiv\mathsf{A}^q, \quad \Mod{q}. \tag{3}\] \NFolio{I}{422}Entwickeln wir nämlich \((m+n\varepsilon)^q\) nach dem binomischen Lehrsatz, so bekommen alle Glieder der Entwicklung mit Ausnahme des ersten und letzten durch \(q\) teilbare Coefficienten:
\[(m+n\varepsilon)^q\equiv m^q+n^q\cdot\varepsilon^q\equiv m^q+n^q\cdot\varepsilon\cdot N^{\frac{q-1}{2}}.\]
Hier ist nun nach dem Fermat'schen Lehrsatze für die reellen Zahlen \(m^q\equiv m\), \(n^q\equiv n\), sowie für \(N\) als quadratischen Nichtrest von \(q\) \(N^{\frac{q-1}{2}}\equiv -1\). Wir haben also in der That
\[(m+n\varepsilon)^q\equiv m-n\varepsilon,\]
womit die Congruenz (3) verificiert ist.

Sofort folgt nun aus (3) weiter \(\mathsf{A}\equiv\overline{\mathsf{A}}^q\equiv\mathsf{A}^{q^2}, \Mod{q}\), welche Congruenz wir, insofern \(\mathsf{A}\) von Null verschieden ist, auf die Form reducieren können:
\[\mathsf{A}^{q^2-1}\equiv 1, \quad \Mod{q}. \tag{4}\]
In dieser Congruenz haben wir \emph{die Verallgemeinerung des Fermat'schen Lehrsatzes} für unsere complexen Zahlen vor uns. Da die Zahl \(\mathsf{A}\) nur der einen Bedingung genügen soll, nicht mit \(0\Mod{q}\) congruent zu sein, so hat Congruenz (4) die wichtige Eigenschaft, gerade soviele incongruente Wurzeln \(m+n\varepsilon\) zu besitzen, als ihr Grad anzeigt. Wir folgern daraus in bekannter Überlegung: \emph{Ist \(\tau\) irgend ein Teiler von \(q^2-1\), so besitzt die Congruenz}
\[x^\tau-1\equiv 0, \quad \Mod{q}\]
\emph{gerade \(\tau\) incongruente Wurzeln \(m+n\varepsilon\).} Ist \(\mathsf{A}\) eine unter ihnen und besitzt dieselbe zugleich die Eigenschaft, nicht schon einer Congruenz \(x^{\tau'}-1\equiv 0\) mit \(\tau'<\tau\) zu genügen, so wollen wir sagen, \(\mathsf{A}\) \emph{gehöre zum Exponenten \(\tau\).} Es ist dabei besonders wichtig, \emph{dass es auch Zahlen giebt, die in diesem Sinne zum Exponenten \((q^2-1)\) gehören,} und die wir also innerhalb des hier vorliegenden Zahlgebietes als \emph{die primitiven Wurzeln der Primzahl \(q\)} zu bezeichnen haben.

Der Existenzbeweis dieser Primitivwurzeln, um denselben hier etwas näher auszuführen, gelingt genau durch dieselbe Überlegung, wie bei ausschliesslich reellen Zahlen. Wir zerlegen erstlich \((q^2-1)\) in seine reellen Primfactoren:
\[q^2-1=p_1^{\nu_1}p_2^{\nu_2}\cdots\]
und beweisen die Existenz einer zum Exponenten \(p_1^{\nu_1}\) gehörenden Zahl \(\mathsf{A}\). Gehörte nämlich von den \(p_1^{\nu_1}\) incongruenten Wurzeln von \(x^{p_1^{\nu_1}}\equiv 1\) keine zum Exponenten \(p_1^{\nu_1}\), so würden sie alle schon der Congruenz \(x^{p_1^{\nu_1-1}}\equiv 1\) genügen, was bei ihrer Anzahl \(p_1^{\nu_1}\) undenkbar \NFolio{I}{423}erscheint. In gleicher Weise sieht man die Existenz einer zu \(p_2^{\nu_2}\) u. s. w. gehörenden Zahl ein. Mögen nun andrerseits \(\tau_1\) und \(\tau_2\) zwei gegen einander relativ prime Teiler von \((q^2-1)\) sein, und möge \(\mathsf{A}_1\) zum Exponenten \(\tau_1\), \(\mathsf{A}_2\) zum Exponenten \(\tau_2\) gehören; alsdann gehört
\[\mathsf{A}=\mathsf{A}_1\mathsf{A}_2^{\tau_2-1}\equiv\mathsf{A}_1\mathsf{A}_2^{-1}\]
zum Exponenten \(\tau_1\tau_2\). Soll in der That \(\mathsf{A}^\tau\equiv 1\) sein, so würde \(\mathsf{A}_1^\tau\equiv\mathsf{A}_2^\tau\) folgen. Aber eine Potenz von \(\mathsf{A}_1\) kann nur zu einem Exponenten gehören, der \(\tau_1\) teilt, gleichwie eine Potenz von \(\mathsf{A}_2\) zu einem \(\tau_2\) teilenden Exponenten gehört. Sonach muss \(\mathsf{A}_1^\tau\equiv\mathsf{A}_2^\tau\) zum gemeinsamen Teiler 1 von \(\tau_1\) und \(\tau_2\) als Exponenten gehören, d. h. es ist
\[\mathsf{A}_1^\tau\equiv\mathsf{A}_2^\tau\equiv 1, \quad \Mod{q}.\]
Zufolge dieser Congruenz ist \(\tau\) Multiplum von \(\tau_1\) und \(\tau_2\), also wenigstens \(\tau=\tau_1\tau_2\), für welchen Wert aber auch sicher \(\mathsf{A}^\tau\equiv 1\) wird. Hier sieht man nun, dass sich thatsächlich aus den zu den einzelnen Exponenten \(p_1^{\nu_1}\), \(p_2^{\nu_2}\), \(\cdots\) gehörenden Zahlen direct eine Primitivwurzel von \(q\) herstellen lässt. Nennen wir dieselbe sogleich selbst wieder \(\mathsf{A}\), so gehört ersichtlich \(\mathsf{A}^{\frac{q^2-1}{\tau}}\) zum Exponenten \(\tau\); \emph{wir können also für jeden Teiler \(\tau\) von \((q^2-1)\) zugehörige Zahlen \(\mathsf{A}\) wirklich angeben.}

Hier ist endlich der Ort, wo wir noch mit wenigen Worten auf die zum Exponenten \((q+1)\) gehörenden Zahlen eingehen. Sei \(j\) eine unter ihnen, so sind die \((q+1)\) incongruenten Wurzeln der Congruenz
\[x^{q+1}\equiv 1, \quad \Mod{q} \tag{5}\]
durch \(j\), \(j^2\), \(j^3\), \(\cdots\), \(j^q\), 1 dargestellt. Unter ihnen ist, wie man leicht sieht, \(j^{\frac{q+1}{2}}\equiv -1\), und also unterscheiden sich hierbei immer zwei solche Wurzeln \(j^\mu\), \(j^{\mu'}\), für welche die Differenz von \(\mu\) und \(\mu'\) den Wert \(\frac{q+1}{2}\) besitzt, nur durch das Vorzeichen. Auf der anderen Seite ist \(j\) conjugiert complex mit \(j^q\equiv j^{-1}\), \emph{so dass wir in \((j+j^{-1})\) eine reelle, in \((j-j^{-1})\) eine, wie wir sagen werden, rein imaginäre Zahl vor uns haben;} letzteres in dem Sinne, als das Quadrat von \((j-j^{-1})\) ein reeller quadratischer Nichtrest von \(q\) sein wird. Da wir für \(N\) in (1) eine particuläre Wahl noch nicht getroffen haben, so setzen wir fortan geradezu
\[\varepsilon=j-j^{-1}. \tag{6}\]

Merken wir uns hier noch die beiden sich anschliessenden sofort ersichtlichen Sätze: \emph{Soll das Product von \(\mathsf{A}\) und ihrer conjugiert complexen Zahl \(\overline{\mathsf{A}}\) modulo \(q\) mit \(1\) congruent sein, so ist \(\mathsf{A}\) eine Potenz von \(j\).} Wollen wir unsere \(q^2\) incongruenten Zahlen statt durch \(\varepsilon\) lieber durch \NFolio{I}{424}\(j\) darstellen, so werden sie die Gestalt \((a+bj)\) erhalten, wo \(a\) und \(b\) reelle ganze Zahlen sind; \emph{conjugiert complex sind alsdann jedesmal die beiden \((a+bj)\) und \((a+bj^{-1})\).}

\SecHead{\SecMark{1-2-8-s2}{§ 2. Imaginäre Gestalt der Gruppe Gq(q²-1)2}}{§ 2.}{Imaginäre Gestalt der Gruppe \(G_{\frac{q(q^2-1)}{2}}\).}
Es mögen jetzt \(\mathsf{A}\) und \(\mathsf{B}\) zwei aus der Reihe unserer \(q^2\) incongruenten Zahlen sein, zwischen denen die Bedingung besteht:
\[\mathsf{A}\overline{\mathsf{A}}-\mathsf{B}\overline{\mathsf{B}}\equiv 1, \quad \Mod{q}, \tag{1}\]
unter \(\overline{\mathsf{A}}\) und \(\overline{\mathsf{B}}\) die zu \(\mathsf{A}\) bez. \(\mathsf{B}\) conjugiert complexen Zahlen verstanden. Wir bauen dann aus diesen Zahlen \(\mathsf{A}\), \(\mathsf{B}\) die Substitution auf:
\[W(\xi)\equiv\frac{\mathsf{A}\xi+\mathsf{B}}{\overline{\mathsf{B}}\xi+\overline{\mathsf{A}}}, \quad \Mod{q},\]
wobei wir durch das Congruenzzeichen andeuten wollten, dass hier überall die Coefficienten der Substitutionen nur mod. \(q\) gerechnet werden sollen. Zugleich erlauben wir auch wieder den vier Coefficienten der einzelnen Substitution \(W\) einen gleichzeitigen Zeichenwechsel. \emph{Alle der Bedingung \((1)\) entsprechenden Substitutionen \(W\) bilden, wie man durch directe Rechnung zeigt, eine Gruppe \(G'\); von derselben wollen wir nachweisen, dass sie sich auf unsere Gruppe \(G_{\frac{q(q^2-1)}{2}}\) der \(\frac{q(q^2-1)}{2}\) modulo \(q\) incongruenten Modulsubstitutionen:}
\[V(\omega)\equiv\frac{\alpha\omega+\beta}{\gamma\omega+\delta}, \quad \Mod{q},\]
\emph{holoedrisch isomorph beziehen lässt.}

In der That, schreiben wir die einzelne Substitution \(W\) explicit:
\[W(\xi)\equiv\frac{(m+n\varepsilon)\xi+(r+s\varepsilon)}{(r-s\varepsilon)\xi+(m-n\varepsilon)}, \quad \Mod{q}, \tag{2}\]
so haben wir in \(m\), \(n\), \(r\), \(s\) vier reelle ganze Zahlen, die der Bedingung genügen:
\[m^2-n^2\varepsilon^2-r^2+s^2\varepsilon^2\equiv 1, \quad \Mod{q}.\]
Letztere Congruenz wollen wir in die Form setzen
\[(m-r)(m+r)-(n+s)\cdot N(n-s)\equiv 1\]
und auf Grund derselben vier reelle ganze Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) durch die Congruenzen definieren:
\[\alpha\equiv m-r, \quad \delta\equiv m+r, \quad \beta\equiv -(n+s), \quad \gamma\equiv -N(n-s), \quad \Mod{q}, \tag{3}\]
wo nun ersichtlich die Determinante dieser vier ganzen Zahlen mod. \(q\) mit 1 congruent ist: \(\alpha\delta-\beta\gamma\equiv 1, \Mod{q}\). Letzterem Umstande \NFolio{I}{425}zufolge giebt es in der \(G_{\frac{q(q^2-1)}{2}}\) eine Operation \(V(\omega)\equiv\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\), welche gerade die in (3) gewonnenen Zahlen zu Coefficienten besitzt. Der einzelnen Operation \(W\) der \(G'\) ist solchergestalt stets eine bestimmte Operation \(V\) von \(G_{\frac{q(q^2-1)}{2}}\) zugeordnet. Aber die Congruenzen (3) lassen sich sofort eindeutig umkehren, wodurch wir jedem Zahlquadrupel \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) der Determinante 1 vier ganze Zahlen:
\[m\equiv\frac{\alpha+\delta}{2}, \quad r\equiv-\frac{\alpha-\delta}{2}, \quad n\equiv-\frac{\beta+\gamma N^{-1}}{2}, \quad s\equiv-\frac{\beta-\gamma N^{-1}}{2} \tag{4}\]
eindeutig zuordnen, die zur Bildung einer bestimmten Substitution (2) Anlass geben. Da überdies noch zufolge (3) und (4) ein gleichzeitiger Zeichenwechsel von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) einen ebensolchen von \(m\), \(n\), \(r\), \(s\) nach sich zieht, so erkennen wir: \emph{Die Operationen der beiden Gruppen \(G_{\frac{q(q^2-1)}{2}}\) und \(G'\) sind wechselweise eindeutig einander zugeordnet;} die letztere Gruppe \(G'\) nennen wir dementsprechend fortan \(G'_{\frac{q(q^2-1)}{2}}\), da sie doch also auch die Ordnung \(\frac{q(q^2-1)}{2}\) haben muss.

\emph{Durch die begründete Zuordnung der beiderlei Gruppen \(G_{\frac{q(q^2-1)}{2}}\) und \(G'_{\frac{q(q^2-1)}{2}}\) ist nun holoedrischer Isomorphismus zwischen denselben hergestellt.} Wir beweisen das hier in einfachster Weise dadurch, dass wir die eine Gruppe geradezu in die andere transformieren, die Ausdrucksweise „Transformation“ einer Substitution bez. einer Gruppe von Substitutionen dabei in dem Sinne gebraucht, wie wir sie allgemein \Go{de-f-I-261}{p. 261} definierten. Man setze nämlich
\[\xi=Q(\omega)=\frac{-\varepsilon\omega+1}{+\varepsilon\omega+1} \tag{5}\]
und führe die hierdurch angezeigte Transformation der \(G'_{\frac{q(q^2-1)}{2}}\) aus. Die einzelne Operation (2), \(\xi'\equiv W(\xi)\), geht dann über in
\[\omega'\equiv Q^{-1}WQ(\omega), \quad \Mod{q}.\]
Indem wir dieselbe explicite ausrechnen, lassen wir sogleich den sich einstellenden gemeinsamen Factor \(-2\varepsilon\) der vier Coefficienten fort, um eine Substitution der Determinante 1 zu erhalten, und gewinnen solcherweise:
\[\omega'\equiv Q^{-1}WQ(\omega)\equiv\frac{(m-r)\omega-(n+s)}{-(n-s)\varepsilon^2\omega+(m+r)}.\] \NFolio{I}{426}Das ist nun wirklich zufolge (3) diejenige Operation \(V\) der \(G_{\frac{q(q^2-1)}{2}}\), die wir der gerade vorliegenden Operation \(W\) zugewiesen hatten.

Holoedrisch isomorphe Gruppen können im abstracten Sinne für identisch gelten, insofern man dabei nur auf die Structur der Gruppen sieht, die Form ihrer Darstellung aber als nebensächlich betrachtet. In diesem Sinne wollen wir fortan sagen, \emph{\(G'_{\frac{q(q^2-1)}{2}}\) sei die Gruppe \(G_{\frac{q(q^2-1)}{2}}\) in imaginärer Gestalt.} Man überblickt sofort, dass sich auch die homogene \(G_{q(q^2-1)}\) in imaginäre Gestalt setzen lässt. In der That haben wir ja zu dem Ende weiter nichts zu thun, als die einzelne nicht-homogene Substitution (2) bekanntermassen in zwei homogene zu spalten. Gleichzeitiger Zeichenwechsel der vier Coefficienten führt dann die eine von beiden in die andere über.

Etwas vorsichtiger müssen wir bei Umsetzung der erweiterten \(\overline{G}_{q(q^2-1)}\) in imaginäre Form verfahren. Bei dieser Massnahme ist es nämlich wesentlich, dass wir \(\xi\) als eine dem Gebiete der complexen Zahlen des vorigen Paragraphen angehörige veränderliche Grösse auffassen. Alsdann wird die zu \(\omega=\frac{-\xi+1}{\varepsilon\xi+\varepsilon}\) conjugiert complexe Zahl \(\overline{\omega}=\frac{-\overline{\xi}+1}{-\varepsilon\overline{\xi}-\varepsilon}\) sein, und es entspricht der Modulsubstitution \(\omega'=-\overline{\omega}\) offenbar die Operation \(\xi'=\overline{\xi}\), die wir, ebenso wie bisher die Operation \(\omega'=-\overline{\omega}\), durch \(A\) bezeichnen wollen. \emph{Die Operationen zweiter Art in der erweiterten \(\overline{G}'_{q(q^2-1)}\) gewinnen damit die Form}
\[\overline{W}(\xi)=WA(\xi)\equiv\frac{(m+n\varepsilon)\overline{\xi}+(r+s\varepsilon)}{(r-s\varepsilon)\overline{\xi}+(m-n\varepsilon)}, \tag{6}\]
und wir haben insonderheit noch für die Operation erster Art \(AWA\) die Gestalt:
\[AWA(\xi)\equiv\frac{(m-n\varepsilon)\xi+(r-s\varepsilon)}{(r+s\varepsilon)\xi+(m+n\varepsilon)}. \tag{7}\]
Dass die solchergestalt getroffene Erweiterung die richtige ist, lehrt übrigens direct Formel (7). Wir entnehmen aus derselben zuvörderst, dass \(G'_{\frac{q(q^2-1)}{2}}\) thatsächlich mit der Operation \(A(\xi)\) vertauschbar ist, und dass also der Zusatz der letzteren zur \(G'_{\frac{q(q^2-1)}{2}}\) zu einer erweiterten \(\overline{G}'_{q(q^2-1)}\) hinführt. Des weiteren aber ist \(AWA\) durch (4) thatsächlich der Operation \(AVA(\omega)=\frac{\alpha\omega-\beta}{-\gamma\omega+\delta}\) zugeordnet, und daraus folgert man leicht, dass \(\overline{G}'_{q(q^2-1)}\) auf die erweiterte Gruppe \(\overline{G}_{q(q^2-1)}\) holoedrisch \NFolio{I}{427}isomorph bezogen ist. Wir dürfen demnach wieder \(\overline{G}'_{q(q^2-1)}\) als imaginäre Gestalt von \(\overline{G}_{q(q^2-1)}\) bezeichnen.

Bei der Zerlegung unserer Gruppen ist es der grosse Vorteil der hier vorab gegebenen Erörterungen, dass wir für die Darstellung der Operationen der Gruppen nicht mehr auf die gewöhnlichen \(\omega\)-Substitutionen allein angewiesen sind. Je nach dem vorliegenden Zwecke werden wir vielmehr bald mit der reellen, bald mit der imaginären Gestalt der Gruppen erfolgreicher operieren. (Der Gebrauch der letzteren Gestalt ist übrigens von J. A. \Name{Serret} l. c. eingeführt.)

\SecHead{\SecMark{1-2-8-s3}{§ 3. Die cyclischen Untergruppen Gq der Ordnung q}}{§ 3.}{Die cyclischen Untergruppen \(G_q\) der Ordnung \(q\).}
Jetzt greifen wir unsere Aufgabe, die Gruppe der \(\frac{q(q^2-1)}{2}\) mod. \(q\) incongruenten Modulsubstitutionen in ihre Untergruppen zu zerlegen, wirklich an. Es sollte sich hier zuvörderst darum handeln, deren cyclische Untergruppen namhaft zu machen, und wir gehen bei diesem Unternehmen einen rein inductiven Weg. Indem wir uns zunächst der reellen Form der Gruppe bedienen, unterwerfen wir die Operation \(S(\omega)\equiv\omega+1\) und die aus ihr durch Wiederholung entspringende cyclische Gruppe der Untersuchung. Dabei bedienen wir uns gerade wie auch schon bei der \(G_{168}\) des vorletzten Kapitels weiterhin in ausgiebiger Weise der Grundsätze, die für Gruppenzerlegungen unserer Art allgemein im \Go{de-1-2-8-s8}{§ 8} des fünften Kapitels (\Go{de-f-I-325}{p. 325}) entwickelt wurden.

Aus der Operation \(S\) entspringt durch Wiederholung eine cyclische Untergruppe \(q^{\text{ter}}\) Ordnung \(G_q\), welche die Operationen umfasst:
\[S, S^2, S^3, \cdots, S^{q-1}, S^q\equiv 1. \tag{1}\]
Diese Gruppe, als von Primzahlordnung, kann durch jede ihrer Substitutionen, die Identität 1 allein ausgenommen, erzeugt werden. Wir wählen jetzt aus der \(G_q\) die von der Identität verschiedene Operation \(S^\nu\) und transformieren dieselbe durch \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\). Es entspringt nach kurzer Rechnung:
\[V^{-1}S^\nu V(\omega)\equiv\frac{(1+\gamma\delta\nu)\omega+\delta^2\nu}{-\gamma^2\nu\omega+(1-\gamma\delta\nu)}. \tag{2}\]
Soll \(V^{-1}S^\nu V\equiv S^\nu\) sein, so haben wir ersichtlich für \(V\) die beiden Bedingungen \(\gamma\equiv 0\), \(\delta\equiv\pm 1, \Mod{q}\), durch welche wir gerade zu den \(q\) Operationen (1) zurückgeführt werden. Es ist demnach \(S^\nu\) im ganzen nur mit \(q\) Operationen der \(G_{\frac{q(q^2-1)}{2}}\) vertauschbar, und wir schliessen auf Grund der soeben citierten Entwicklungen des fünften \NFolio{I}{428}Kapitels: \emph{Die Operation \(S^\nu\) ist eine von \(\frac{q(q^2-1)}{2}:q=\frac{q^2-1}{2}\) gleichberechtigten.}

Soll die in (2) dargestellte Operation \(V^{-1}S^\nu V\) wieder der aus \(S\) entspringenden \(G_q\) angehören, so muss \(V\) nur der Bedingung \(\gamma\equiv 0\) genügen, während \(\delta\) beliebig bleibt. Von den Substitutionen der \(G_q\) sind also \(S^\nu\), \(S^{2^2\nu}\), \(S^{3^2\nu}\), \(\cdots\) mit \(S^\nu\) in der Gesamtheit gleichberechtigt. Wir werden sonach die \((q-1)\) von der Identität verschiedenen Operationen (1) zu je \(\frac{q-1}{2}\) in zwei Classen verteilen, je nachdem der Exponent der einzelnen Operation (1) quadratischer Rest oder Nichtrest von \(q\) ist. \emph{Die \(\frac{q-1}{2}\) Operationen der einzelnen dieser beiden Classen sind dann innerhalb der Gesamtheit mit einander gleichberechtigt.}

Die \(\frac{q^2-1}{2}\) mit \(S^\nu\) gleichberechtigten Operationen verteilen sich hiernach zu je \(\frac{q-1}{2}\) auf die mit \(G_q\) gleichberechtigten cyclischen Untergruppen. Da zwei beliebige unter diesen Gruppen, als von Primzahlordnung \(q\), nur die Identität gemeinsam haben können, so folgt ohne weiteres: \emph{In der \(G_{\frac{q(q^2-1)}{2}}\) giebt es \(\frac{q^2-1}{2}:\frac{q-1}{2}=(q+1)\) gleichberechtigte cyclische Untergruppen \(G_q\) der Ordnung \(q\), von denen die Gruppe der Operationen \((1)\) ein Beispiel ist.}

Insgesamt enthalten diese \((q+1)\) Untergruppen \(G_q\), abgesehen von der Identität, \((q+1)(q-1)=q^2-1\) verschiedene Operationen, die, wie wir soeben sahen, auf zwei Systeme von je \(\frac{q^2-1}{2}\) unter einander gleichberechtigten zu verteilen sind. Jetzt beachte man noch, dass für die Operationen (1) \(k=\frac{\alpha+\delta}{2}=\pm 1\) ist. Aber die Summe des ersten und vierten Substitutionscoefficienten ist, vom Vorzeichen abgesehen, für gleichberechtigte Substitutionen stets die nämliche. Sprechen wir also zum Schluss den Satz aus: \emph{Für die \((q^2-1)\) soeben namhaft gemachten Operationen der Periode \(q\) genügt die gerade mit \(k\) bezeichnete Zahl \(\frac{\alpha+\delta}{2}\) der Bedingung \(k^2-1\equiv 0, \Mod{q}\).}

\SecHead{\SecMark{1-2-8-s4}{§ 4. Die cyclischen Untergruppen Gq-12 der Ordnung q-12}}{§ 4.}{Die cyclischen Untergruppen \(G_{\frac{q-1}{2}}\) der Ordnung \(\frac{q-1}{2}\).}
Um eine zweite Art cyclischer Untergruppen namhaft zu machen, verstehen wir unter \(a\) eine im Sinne des \Go{de-1-2-8-s1}{§ 1} zum Exponenten \((q-1)\) gehörende Zahl, die also reell sein wird und im Gebiete der reellen Zahlen Primitivwurzel der Primzahl \(q\) heisst. Es giebt alsdann in der \(G_{\frac{q(q^2-1)}{2}}\) eine Operation der Gestalt
\NFolio{I}{429}\[v(\omega)\equiv\frac{a\omega}{a^{-1}}, \quad \Mod{q}, \tag{1}\]
aus welcher durch Wiederholung zufolge leichter Rechnung
\[v^\nu(\omega)\equiv\frac{a^\nu\omega}{a^{-\nu}}, \quad \Mod{q} \tag{2}\]
entspringt. Unter den successiven Potenzen von \(a\) ist \(a^{\frac{q-1}{2}}\) die erste, welche mit \(\pm 1\) congruent ausfällt, indem nämlich
\[a^{\frac{q-1}{2}}\equiv -1, \Mod{q}\]
wird. Demgemäss ist unter den Operationen (2) \(v^{\frac{q-1}{2}}\) die erste, welche mod. \(q\) mit der Identität congruent ausfällt. \emph{Es entspringt also aus \(v\) durch Wiederholung eine cyclische Untergruppe \(G_{\frac{q-1}{2}}\) der Ordnung \(\frac{q-1}{2}\), welche die Substitutionen umfasst:}
\[v, v^2, v^3, \cdots, v^{\frac{q-1}{2}}\equiv 1, \quad \Mod{q}. \tag{3}\]

Diese \(G_{\frac{q-1}{2}}\) betreffend fügen wir hier gleich noch zwei Bemerkungen an. Soll erstlich eine Operation der \(G_{\frac{q(q^2-1)}{2}}\) mit Null congruentes \(\beta\) und \(\gamma\) haben, so hat dieselbe offenbar die Form (2), so dass wir die Operationen der \(G_{\frac{q-1}{2}}\) auch durch die Congruenzen \(\beta\equiv 0\), \(\gamma\equiv 0\) definieren können. Fürs zweite wollen wir untersuchen, wann \(G_{\frac{q-1}{2}}\) Operationen der Periode zwei enthält. In diesem Falle müsste offenbar die Primzahl \(q\) die Form \(q=4h+1\) haben, und es ist dann \(-1\) quadratischer Rest von \(q\). Soll unter diesen Umständen die Operation (2) die Periode zwei besitzen, so muss \(a^{2\nu}\equiv\pm 1\) sein; es folgt \(a^\nu\equiv\pm 1\) oder \(a^\nu\equiv\pm\sqrt{-1}\), wenn wir unter dem Symbol \(\sqrt{-1}\) die eine der beiden Zahlen verstehen wollen, deren Quadrate mod. \(q\) mit \(-1\) congruent sind. Man überblickt hier sogleich das Resultat: \emph{Für Primzahlen der Form \(q=4h+1\) giebt es in der \(G_{\frac{q-1}{2}}\) \Sp{eine} Operation der Periode zwei, nämlich:}
\[v^{\frac{q-1}{4}}(\omega)\equiv\frac{\sqrt{-1}\omega}{-\sqrt{-1}}, \quad \Mod{q}. \tag{4}\]

Eine beliebige unter den Substitutionen \(v^\nu\) der \(G_{\frac{q-1}{2}}\), die Identität \NFolio{I}{430}allein ausgenommen, soll jetzt durch eine Operation \(V\) der \(G_{\frac{q(q^2-1)}{2}}\) transformiert werden. Wir gelangen zu der mit \(v^\nu\) gleichberechtigten Operation
\[V^{-1}v^\nu V(\omega)\equiv\frac{\{a^\nu+\beta\gamma(a^\nu-a^{-\nu})\}\omega+\beta\delta(a^\nu-a^{-\nu})}{-\alpha\gamma(a^\nu-a^{-\nu})\omega+\{a^{-\nu}-\beta\gamma(a^\nu-a^{-\nu})\}} \tag{5}\]
und knüpfen an die Gestalt derselben wieder die Fragestellungen, die wir an analoger Stelle im vorigen Paragraphen aufwarfen. Soll \(V^{-1}v^\nu V\) selber der \(G_{\frac{q-1}{2}}\) angehören, so haben wir für die Operation \(V\) die Bedingungen
\[\beta\delta\equiv 0, \quad \alpha\gamma\equiv 0, \quad \Mod{q}, \tag{6}\]
da man leicht nachweist, dass \((a^\nu-a^{-\nu})\) nicht durch \(q\) teilbar ist. Zufolge der ersten Congruenz ist entweder \(\beta\) oder \(\delta\) durch \(q\) teilbar. Wählen wir die erste Möglichkeit \(\beta\equiv 0\), so müssen wir der zweiten Congruenz (6) durch \(\gamma\equiv 0\) genügen. In diesem Falle ist also \(V\) wieder eine Substitution der Form (2), und wir haben dann in der That direct \(V^{-1}v^\nu V\equiv v^\nu\). Genügen wir dagegen der ersten Congruenz (6) durch \(\delta\equiv 0\), so erfordert die zweite \(\alpha\equiv 0\), und wir erhalten
\[V(\omega)\equiv\frac{\beta}{\gamma\omega}, \quad \beta\gamma\equiv -1, \quad \Mod{q}. \tag{7}\]
In dem Falle wird
\[V^{-1}v^\nu V(\omega)\equiv\frac{a^{-\nu}\omega}{a^\nu}, \quad \Mod{q},\]
so dass \(v^\nu\) durch eine Operation (7) in ihre inverse Operation \(v^{-\nu}\) transformiert wird. Wir erhalten auf Grund dieser Entwicklung die nachfolgenden Resultate: \emph{Die einzelne, von der Identität verschiedene Operation \(v^\nu\) der \(G_{\frac{q-1}{2}}\) ist nur mit den \(\frac{q-1}{2}\) Operationen dieser cyclischen Untergruppe vertauschbar; durch die Operationen der Form \((7)\), deren Anzahl gleichfalls \(\frac{q-1}{2}\) sein muss}\Fn{Denn die Gesamtzahl der Operationen, die \(v^\nu\) in eine mit ihr gleichberechtigte Operation transformieren, ist bekanntermassen gerade so gross, wie die Anzahl der mit \(v^\nu\) vertauschbaren Operationen.}\emph{, wird \(v^\nu\) in ihre inverse Operation \(v^{-\nu}\) transformiert.} Eine besondere Stellung nimmt hierbei natürlich die eine für \(q=4h+1\) in der \(G_{\frac{q-1}{2}}\) enthaltene Operation der Periode zwei ein. Diese ist nämlich mit ihrer inversen identisch \emph{und wird sonach im ganzen durch die \(2\cdot\frac{q-1}{2}\) Operationen \((2)\) und \((7)\) in sich transformiert.} Umgekehrt \NFolio{I}{431}entnehmen wir daraus: \emph{Die Operation \(v^\nu\) ist eine unter \(q(q+1)\) gleichberechtigten, wofern ihre Periode \(>2\) ist; die möglicherweise eintretende Operation \(v^\nu\) der Periode zwei gehört einem System von \(\frac{q(q+1)}{2}\) gleichberechtigten Operationen an.}

Ist \(v'\) eine mit \(v\) gleichberechtigte Operation, die jedoch weder mit \(v\) noch \(v^{-1}\) identisch sein soll, so entspringt durch Wiederholung von \(v'\) eine mit \(G_{\frac{q-1}{2}}\) gleichberechtigte cyclische Untergruppe \(G'_{\frac{q-1}{2}}\). Wir behaupten, diese beiden Gruppen können, die Identität abgerechnet, keine Operation gemein haben. Sollte nämlich eine von der Identität verschiedene Operation \(v'^\mu\equiv v^\nu, \Mod{q}\) sein, so würde daraus sofort \(v'^{-1}v^\nu v'\equiv v^\nu\) entspringen, und es müsste also \(v'\) eine mit \(v^\nu\) vertauschbare Operation der Periode \(\frac{q-1}{2}\) sein. Da die Operationen (7) ausnahmslos zur Periode zwei gehören, wie man durch directe Rechnung bestätigt, so müsste zufolge der oben gefundenen Verhältnisse \(v'\) eine in der \(G_{\frac{q-1}{2}}\) enthaltene Operation der Periode \(\frac{q-1}{2}\) sein; denn nur diese Operationen der Periode \(\frac{q-1}{2}\) sind mit \(v^\nu\) vertauschbar. Wir finden so das Resultat: Sollte \(G'_{\frac{q-1}{2}}\) mit \(G_{\frac{q-1}{2}}\) ausser der Identität noch eine weitere Operation gemeinsam haben, so müsste die erzeugende Operation \(v'\) der \(G'_{\frac{q-1}{2}}\) notwendig in der Gruppe \(G_{\frac{q-1}{2}}\) enthalten sein, und damit würden die beiden Gruppen \(G_{\frac{q-1}{2}}\) und \(G'_{\frac{q-1}{2}}\) überhaupt identisch ausfallen. Man folgert daraus mühelos weiter, dass irgend zwei verschiedene mit \(G_{\frac{q-1}{2}}\) gleichberechtigte Untergruppen ausser der Identität 1 eine gemeinsame Operation nicht besitzen können.

Nehmen wir zu den soeben erkannten Verhältnissen die bereits oben bewiesene Thatsache hinzu, dass von den \(q(q+1)\) mit \(v^\nu\) gleichberechtigten Operationen je \emph{zwei} auf die einzelne \(G_{\frac{q-1}{2}}\) entfallen, so entspringt das Hauptresultat: \emph{In der \(G_{\frac{q(q^2-1)}{2}}\) giebt es \(\frac{q(q+1)}{2}\) mit einander gleichberechtigte cyclische Untergruppen \(G_{\frac{q-1}{2}}\) der Ordnung \(\frac{q-1}{2}\).} Abgesehen von der Identität sind in diesen Gruppen im ganzen \(\frac{q(q+1)(q-3)}{4}\) verschiedene Operationen enthalten; \emph{für dieselben ist durchgängig \((k^2-1)\)} \NFolio{I}{432}\emph{quadratischer Rest von \(q\),} \(k\) in derselben Bedeutung wie am Schlusse des vorigen Paragraphen gebraucht. In der That tritt diese Eigenschaft an den Operationen (2) nach kurzer Rechnung in Evidenz; damit gilt sie aber allgemein für die hier in Rede stehenden Operationen.

\SecHead{\SecMark{1-2-8-s5}{§ 5. Die cyclischen Untergruppen Gq+12 der Ordnung q+12}}{§ 5.}{Die cyclischen Untergruppen \(G_{\frac{q+1}{2}}\) der Ordnung \(\frac{q+1}{2}\).}
Wir haben weiter eine dritte Gattung von cyclischen Untergruppen zu besprechen, welche zu den soeben gefundenen \(G_{\frac{q-1}{2}}\) die grösste Analogie zeigen. Inzwischen tritt dieselbe nur erst dann in die Erscheinung, falls wir uns der imaginären Gestalt unserer Gruppe bedienen. Es giebt in der \(G'_{\frac{q(q^2-1)}{2}}\), wenn wir die Bezeichnungen der beiden ersten Paragraphen wieder aufnehmen sollen, eine Operation der Gestalt:
\[w(\xi)\equiv\frac{j\xi}{j^{-1}}, \quad \Mod{q}, \tag{1}\]
aus der durch \(\nu\)-malige Wiederholung
\[w^\nu(\xi)\equiv\frac{j^\nu\xi}{j^{-\nu}}, \quad \Mod{q} \tag{2}\]
entspringt. Die erste unter den Potenzen von \(j\), die mit \(\pm 1\) congruent ausfällt, ist \(j^{\frac{q+1}{2}}\), indem in der That \(j^{\frac{q+1}{2}}\equiv -1\) wird. Demgemäss ist die erste unter den Substitutionen (2), die mod. \(q\) mit der Identität congruent ist, \(w^{\frac{q+1}{2}}\), und es entspringt aus (1) eine cyclische Untergruppe \(G_{\frac{q+1}{2}}\) der Ordnung \(\frac{q+1}{2}\).

Die gewonnene \(G_{\frac{q+1}{2}}\) umfasst alle Operationen der \(G'_{\frac{q(q^2-1)}{2}}\), welche durch \(q\) teilbare zweite und also auch dritte Coefficienten haben; denn wir fanden ja oben, dass jede dem Zahlgebiete des \Go{de-1-2-8-s1}{§ 1} angehörige Zahl, die mit ihrer conjugiert complexen Zahl multipliciert ein mit 1, mod. \(q\) congruentes Product liefert, eine Potenz der Zahl \(j\) ist. Die \(G_{\frac{q+1}{2}}\) besitzt ferner \emph{eine} Operation der Periode zwei in
\[w^{\frac{q+1}{4}}(\xi)\equiv\frac{\sqrt{-1}\xi}{-\sqrt{-1}}, \tag{3}\]
falls die Primzahl \(q\) die Form \(4h-1\) hat und also \(-1\) quadratischer Nichtrest von \(q\) ist.

\NFolio{I}{433}Jetzt transformieren wir (2) durch eine beliebige Operation
\[W(\xi)\equiv\frac{\mathsf{A}\xi+\mathsf{B}}{\overline{\mathsf{B}}\xi+\overline{\mathsf{A}}}\]
der Gesamtgruppe und erhalten als mit (2) gleichberechtigt die Operation
\[W^{-1}w^\nu W(\xi)\equiv\frac{\{j^\nu+\mathsf{B}\overline{\mathsf{B}}(j^\nu-j^{-\nu})\}\xi+\mathsf{B}\overline{\mathsf{A}}(j^\nu-j^{-\nu})}{-\mathsf{A}\overline{\mathsf{B}}(j^\nu-j^{-\nu})\xi+\{j^{-\nu}-\mathsf{B}\overline{\mathsf{B}}(j^\nu-j^{-\nu})\}}. \tag{4}\]
Soll diese Operation wieder der \(G_{\frac{q+1}{2}}\) angehören, so muss der zweite und dritte Coefficient mit Null congruent werden, was für \(W\) die beiden Bedingungen giebt:
\[\mathsf{B}\overline{\mathsf{A}}(j^\nu-j^{-\nu})\equiv 0, \quad \mathsf{A}\overline{\mathsf{B}}(j^\nu-j^{-\nu})\equiv 0, \quad \Mod{q}. \tag{5}\]

Wir überzeugen uns nun vorab schnell von der Richtigkeit des folgenden Satzes: Ist das Product von zweien unserer complexen ganzen Zahlen \(\mathsf{A}_1\), \(\mathsf{A}_2\) modulo \(q\) mit Null congruent, so ist wenigstens einer der Factoren \(\mathsf{A}_1\), \(\mathsf{A}_2\) mit Null congruent. Ist nämlich etwa \(\mathsf{A}_1\) nicht congruent Null, so gilt dasselbe auch von der conjugierten Zahl \(\overline{\mathsf{A}}_1\), und man erkennt aufs leichteste in \(\mathsf{A}_1\overline{\mathsf{A}}_1\) eine reelle, nicht durch \(q\) teilbare Zahl. Jetzt aber folgt aus \(\mathsf{A}_1\mathsf{A}_2\equiv 0\) sofort \(\mathsf{A}_1\overline{\mathsf{A}}_1\cdot\mathsf{A}_2\equiv 0\) und also ist, wenn wir mit der reellen ganzen Zahl \((\mathsf{A}\overline{\mathsf{A}})^{-1}\)\Sic{k066} multiplicieren, \(\mathsf{A}_2\equiv 0\), was wir beweisen wollten.

Nun ist in (5) jedenfalls \((j^\nu-j^{-\nu})\) von Null verschieden, da wir doch die zu transformierende Operation \(w^\nu\) von der Identität verschieden wählen wollen. Genügen wir alsdann den Congruenzen (5) durch die Wahl \(\mathsf{B}\equiv 0\), so kommen wir für \(W\) auf die \(\frac{q+1}{2}\) Operationen (2) zurück, die auch in der That ausnahmslos mit \(w^\nu\) vertauschbar sind. Soll aber \(\mathsf{B}\) nicht durch \(q\) teilbar sein, so erfordern die Congruenzen (5) notwendig \(\mathsf{A}\equiv 0\), was auf
\[W(\xi)\equiv\frac{\mathsf{B}}{\overline{\mathsf{B}}\xi}, \quad \mathsf{B}\overline{\mathsf{B}}\equiv -1, \quad \Mod{q} \tag{6}\]
führt. Diese Operationen transformieren \(w^\nu\) in ihre inverse Substitution
\[W^{-1}w^\nu W(\xi)\equiv\frac{j^{-\nu}\xi}{j^\nu}, \quad \Mod{q},\]
so dass insbesondere die Anzahl der verschiedenen Operationen (6), die übrigens durchgehends die Periode zwei besitzen, wieder \(\frac{q+1}{2}\) sein muss\Fn{Wir machen im Texte nicht jedesmal besonders auf die fortwährend stattfindende Analogie zur Entwicklung des vorigen Paragraphen aufmerksam.}. Zusammenfassend sprechen wir hiernach die Resultate aus: \NFolio{I}{434}\emph{Die einzelne von der Identität verschiedene Operation der gefundenen cyclischen Untergruppe ist mit \(\frac{q+1}{2}\) Operationen der \(G'_{\frac{q(q^2-1)}{2}}\) vertauschbar und also eine von \(q(q-1)\) in der Gesamtheit gleichberechtigten Operationen. Doch gilt dies nur, falls die betrachtete Operation nicht von der Periode zwei ist; trifft letzteres zu, so ist sie im ganzen mit \((q+1)\) Operationen vertauschbar und also eine von \(\frac{q(q-1)}{2}\) gleichberechtigten Operationen.}

Die weiter folgenden Überlegungen gestalten sich Wort für Wort genau so wie im vorigen Paragraphen. Wir erkennen auch hier, dass zwei mit \(G_{\frac{q+1}{2}}\) gleichberechtigte Untergruppen ausser der Identität keine Operation gemeinsam haben können. Da nun unter den \(\frac{q+1}{2}\) Operationen (2) in der Gesamtheit gleichberechtigt immer nur je zwei inverse \(w^\nu\) und \(w^{-\nu}\) sind, so folgt aus der eben getroffenen Abzählung der hier in Betracht kommenden Operationen: \emph{In der Gruppe \(G_{\frac{q(q^2-1)}{2}}\) giebt es \(\frac{q(q-1)}{2}\) mit einander gleichberechtigte cyclische Untergruppen \(G_{\frac{q+1}{2}}\) der Ordnung \(\frac{q+1}{2}\).} In diesen sind von der Identität abgesehen im ganzen \(\frac{q(q-1)^2}{4}\) verschiedene Operationen enthalten. \emph{Für dieselben ist durchgängig \((k^2-1)\) quadratischer Nichtrest von \(q\).} In der That beweist man solches wieder direct leicht an den Operationen (2); damit ist unsere Behauptung dann gleich allgemein verificiert.

\SecHead{\SecMark{1-2-8-s6}{§ 6. Von der Gesamtheit der cyclischen Untergruppen. Vorläufige Bezugnahme auf die Flächen Fq(q²-1)2}}{§ 6.}{Von der Gesamtheit der cyclischen Untergruppen. Vorläufige Bezugnahme auf die Flächen \(F_{\frac{q(q^2-1)}{2}}\).}
Die Anzahlen der in den drei voraufgehenden Paragraphen zur Geltung gekommenen Operationen waren, immer von der Identität abgesehen, \(q^2-1\), \(\frac{q(q+1)(q-3)}{4}\), \(\frac{q(q-1)^2}{4}\). Im ganzen haben wir nun also unter Einrechnung der Identität
\[q^2-1+\frac{q(q+1)(q-3)}{4}+\frac{q(q-1)^2}{4}+1=\frac{q(q^2-1)}{2}\]
Operationen, d. i. die gesamten Operationen der \(G_{\frac{q(q^2-1)}{2}}\) in Rücksicht gezogen. Wir schliessen daraus insbesondere, dass wir die sämtlichen cyclischen Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) kennen gelernt haben, sobald wir \NFolio{I}{435}hier noch derjenigen Untergruppen gedenken, die in den \(G_{\frac{q\pm 1}{2}}\) der beiden letzten Paragraphen enthalten sind. Diese werden leicht erledigt sein.

Ist \(\sigma\) irgend ein Teiler von \(\frac{q-1}{2}\), jedoch von \(\frac{q-1}{2}\) selbst verschieden, ist ferner \(v\) die Erzeugende irgend einer der im vorletzten Paragraphen aufgestellten \(G_{\frac{q-1}{2}}\), so wird ersichtlich \(v^\sigma\) eine Operation der Periode \(\frac{q-1}{2\sigma}\) sein. Andrerseits überzeugt man sich durch elementare zahlentheoretische Überlegung, dass jede in dieser \(G_{\frac{q-1}{2}}\) enthaltene Operation der Periode \(\frac{q-1}{2\sigma}\) in der Gestalt \(v^{\nu\sigma}\) darstellbar ist. Es giebt demgemäss in \(G_{\frac{q-1}{2}}\) eine und nur eine cyclische Untergruppe der Ordnung \(\frac{q-1}{2\sigma}\). Zusammenfassend haben wir also das Resultat: \emph{In der \(G_{\frac{q(q^2-1)}{2}}\) sind für jeden Teiler \(\sigma<\frac{q-1}{2}\) der Zahl \(\frac{q-1}{2}\) im ganzen \(\frac{q(q+1)}{2}\) gleichberechtigte cyclische Untergruppen \(G_{\frac{q-1}{2\sigma}}\) der Ordnung \(\frac{q-1}{2\sigma}\) enthalten.} Durch eine ganz analoge Überlegung entspringt der Satz: \emph{In der \(G_{\frac{q(q^2-1)}{2}}\) giebt es für jeden Teiler \(\tau<\frac{q+1}{2}\) der Zahl \(\frac{q+1}{2}\) im ganzen \(\frac{q(q-1)}{2}\) gleichberechtigte cyclische Untergruppen \(G_{\frac{q+1}{2\tau}}\) der Ordnung \(\frac{q+1}{2\tau}\).}

Unter den nun gefundenen Untergruppen kommen stets solche der Ordnungen zwei und drei vor. Bedeutet nämlich \(\left(\frac{q}{3}\right)\) das in der Theorie der quadratischen Reste gebräuchliche Legendre'sche Zeichen, so ist \(\left(\frac{q}{3}\right)=+1\) oder \(-1\), je nachdem \(q\), durch 3 geteilt, den Rest \(+1\) oder \(-1\) lässt. Immer ist also \(\frac{q-\left(\frac{q}{3}\right)}{6}\) eine \emph{ganze} Zahl, und zwar haben wir in ihr entweder einen Teiler von \(\frac{q-1}{2}\) oder \(\frac{q+1}{2}\). Indem wir diesen Teiler für \(\sigma\) bez. \(\tau\) in den gerade erhaltenen Satz substituieren, entspringt das Resultat: \emph{In der \(G_{\frac{q(q^2-1)}{2}}\) giebt es \(\frac{1}{2}q\left[q+\left(\frac{q}{3}\right)\right]\)} \NFolio{I}{436}\emph{gleichberechtigte cyclische Untergruppen \(G_3\) der Ordnung drei.} In entsprechender Weise erhält man unter Gebrauch des Legendre'schen Zeichens \(\left(\frac{-1}{q}\right)=(-1)^{\frac{q-1}{2}}\) den weiteren Satz: \emph{In der \(G_{\frac{q(q^2-1)}{2}}\) giebt es \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\) gleichberechtigte cyclische Untergruppen \(G_2\) der Ordnung zwei.} Hierüber hinaus giebt es aber nicht noch weitere Untergruppen dieser Ordnungen zwei und drei in der \(G_{\frac{q(q^2-1)}{2}}\). Wir merken uns übrigens noch den durch directe Rechnung leicht beweisbaren Satz: \emph{Die hier gefundenen \(q\left[q+\left(\frac{q}{3}\right)\right]\) gleichberechtigten Operationen der Periode drei sind diejenigen, für welche \(\alpha+\delta\equiv\pm 1, \Mod{q}\) ist. Desgleichen decken sich die \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\) gleichberechtigten Operationen der Periode zwei mit denjenigen Operationen der \(G_{\frac{q(q^2-1)}{2}}\), für welche \(\alpha+\delta\equiv 0\) ist.}

Diese letzten Gruppen setzen wir nun gleich wieder in Beziehung mit dem zur \(\Gamma_{\frac{q(q^2-1)}{2}}\) gehörigen Polygon \(F_{\frac{q(q^2-1)}{2}}\) bez. der zugehörigen geschlossenen Fläche. Ganz allgemein hatten wir doch, um hier kurz zu recapitulieren, die \(\frac{q(q^2-1)}{2}\) Operationen unserer \(G_{\frac{q(q^2-1)}{2}}\) durch ebenso viele eindeutige Transformationen der geschlossenen Fläche \(F_{\frac{q(q^2-1)}{2}}\) in sich anschaulich gedeutet. Diese eindeutigen Transformationen der Fläche in sich waren solche, bei deren Ausführung die Einteilung der \(F_{\frac{q(q^2-1)}{2}}\) in \(\frac{q(q^2-1)}{2}\) Doppeldreiecke mit sich selbst zur Deckung kam, und zwar ging dabei ein einzelnes Elementardreieck jedesmal wieder in ein Dreieck gleicher Art über. Die Lagerung der Dreiecke auf der geschlossenen Fläche war aber so beschaffen, dass sich um die \(\frac{q(q^2-1)}{4}\) Punkte \(a\) je vier Elementardreiecke lagerten, desgleichen um die \(\frac{q(q^2-1)}{6}\) Punkte \(b\) je sechs, endlich um die \(\frac{q^2-1}{2}\) Punkte \(c\) jedesmal \(2q\) Elementardreiecke.

Nachdem wir solches in Erinnerung gebracht haben, gehen wir auf die in der Modulgruppe enthaltenen cyclischen Untergruppen der Ordnung drei zurück, um etwa mit ihnen zu beginnen. Zu jedem in der \(\omega\)-Halbebene mit \(\varrho\) äquivalenten Punkte war wechselweise eindeutig \NFolio{I}{437}eine Untergruppe der Ordnung drei aus elliptischen Modulsubstitutionen zugeordnet. Reducieren wir die Modulgruppe mod. \(q\), so werden diese Untergruppen der Ordnung drei die obigen \(\frac{1}{2}q\left[q+\left(\frac{q}{3}\right)\right]\) gleichberechtigten \(G_3\) liefern, da eine elliptische Modulsubstitution der Periode drei mod. \(q\) nicht mit der Identität congruent sein kann. Es wird also zu jedem Punkte \(b\) der geschlossenen Fläche \(F_{\frac{q(q^2-1)}{2}}\) eine \(G_3\) derart zugeordnet sein, dass bei den dieser Gruppe \(G_3\) entsprechenden Transformationen der Fläche in sich der in Rede stehende Punkt \(b\) in sich selbst übergeht. Aber es ist gar nicht nötig, dass zwei verschiedenen Punkten \(b\) auch zwei verschiedene, der \(G_{\frac{q(q^2-1)}{2}}\) angehörige \(G_3\) zugeordnet sind. Es tritt vielmehr der Fall ein, dass zwei verschiedene in der Modulgruppe enthaltene cyclische Untergruppen dritter Ordnung mod. \(q\) congruent ausfallen, auch ohne dass die zugehörigen Fixpunkte bezüglich der Hauptcongruenzgruppe \(q^{\text{ter}}\) Stufe äquivalent sind. In der That haben wir ja nur \(\frac{1}{2}q\left[q+\left(\frac{q}{3}\right)\right]\) gleichberechtigte \(G_3\) und demgegenüber \(\frac{q(q^2-1)}{6}\) Punkte \(b\). Da aber alle \(G_3\) gleichberechtigt sind, so entnehmen wir daraus sofort den Satz: \emph{Jede der \(\frac{1}{2}q\left[q+\left(\frac{q}{3}\right)\right]\) \(G_3\) besitzt \(\frac{1}{3}\left[q-\left(\frac{q}{3}\right)\right]\) Fixpunkte \(b\) auf der geschlossenen Fläche.} Als Fixpunkte der \(G_3\) bezeichnen wir dabei natürlich diejenigen Punkte, welche durch die zur \(G_3\) gehörigen Transformationen der Fläche \(F_{\frac{q(q^2-1)}{2}}\) sich selbst zugewiesen sind.

Auf die cyclischen Untergruppen zweiter Ordnung der Modulgruppe, sowie auf diejenigen aus parabolischen Modulsubstitutionen sind genau die nämlichen Überlegungen anwendbar. Wir werden sofort die bezüglichen Resultate hier angeben dürfen: \emph{Jede der \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\) gleichberechtigten Untergruppen \(G_2\) der \(G_{\frac{q(q^2-1)}{2}}\) besitzt \(\frac{1}{2}\left[q-\left(\frac{-1}{q}\right)\right]\) Fixpunkte auf der geschlossenen Fläche, welche Punkte \(a\) dieser letzteren sind. Endlich besitzt jede der \((q+1)\) gleichberechtigten \(G_q\) an Fixpunkten auf \(F_{\frac{q(q^2-1)}{2}}\) im ganzen \(\frac{q-1}{2}\) Punkte \(c\) dieser Fläche.} --- Derartige, die Fläche \(F_{\frac{q(q^2-1)}{2}}\) betreffende geometrische Überlegungen werden wir auch weiterhin immer zwischendurch ausführen, um dadurch die arithmetische Betrachtung unserer Gruppen in zweckmässiger Weise zu versinnlichen, \NFolio{I}{438}sowie auch die früheren auf die Fälle \(q=5\), 7 bezüglichen geometrischen Entwicklungen zu verallgemeinern\Fn{Wir nennen schon jetzt hierauf bezügliche Überlegungen der Hrn. \Name{Klein} und \Name{Dyck}, auf die wir übrigens hernach noch zurückkommen müssen; siehe \Name{Dyck}, \emph{Versuch einer übersichtlichen Darstellung der Riemann'schen Fläche, welche der Galois'schen Resolvente der Modulargleichung für Primzahltransformation der elliptischen Functionen entspricht,} Math. Ann. Bd. 18, p. 507 (1881).}.

Specialisieren wir nunmehr die gewonnenen allgemeinen Resultate für \(q=5\), so müssen wir auf die cyclischen Gruppen der Drehungen des Ikosaeders in sich zurückkommen. In der That liefern die \((q+1)\) \(G_q\) des \Go{de-1-2-8-s3}{§ 3} nunmehr sechs cyclische \(G_5\), und entsprechend kommen aus den \Go{de-1-2-8-s4}{§§ 4} und 5 fünfzehn gleichberechtigte \(G_2\) und zehn gleichberechtigte \(G_3\). Zu diesen beiden letzteren Arten cyclischer Untergruppen führen übrigens auch unsere letzten allgemeinen Erörterungen über die \(G_3\) und \(G_2\). Die Fixpunkte der cyclischen Untergruppen der \(G_{60}\) anlangend, so ergiebt sich als gemeinsamer Wert von \(\frac{q-1}{2}\), \(\frac{1}{2}\left[q-\left(\frac{-1}{q}\right)\right]\) und \(\frac{1}{3}\left[q+\left(\frac{q}{3}\right)\right]\)\Sic{k067} für \(q=5\) die Anzahl 2. Alles das ist bekanntermassen in Übereinstimmung mit der Ikosaedergruppe und der Figur des Ikosaeders. Besonders interessant ist es auch noch, zu beobachten, wie unsere nun auf arithmetischem Wege erzielten allgemeinen Resultate für \(q=7\) wirklich in voller Übereinstimmung mit dem sind, was wir im vorletzten Kapitel auf rein geometrischem Wege über die cyclischen Untergruppen der \(G_{168}\) erfahren haben; man wird das sofort ins einzelne verfolgen. Mit der allgemeinen Angabe der cyclischen Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) ist augenscheinlich der Grund für die früher bemerkten, zwischen den Gruppen \(G_{60}\) und \(G_{168}\) bestehenden Analogien aufgewiesen.

\SecHead{\SecMark{1-2-8-s7}{§ 7. Die cyclischen Untergruppen der homogenen Gq₍q₂₋₁₎}}{§ 7.}{Die cyclischen Untergruppen der homogenen \(G_{q(q^2-1)}\).}
Äusserst einfach erledigt sich jetzt die Aufzählung der cyclischen Untergruppen, die in der homogenen \(G_{q(q^2-1)}\) enthalten sind. Da diese Gruppe hemiedrisch isomorph auf die \(G_{\frac{q(q^2-1)}{2}}\) bezogen ist, so wird zuvörderst der identischen Operation der letzteren \emph{eine ausgezeichnete \(G_2\)} der ersteren entsprechen. Dieselbe umfasst ausser der Identität die Operation der Periode zwei \(\omega_1'=-\omega_1\), \(\omega_2'=-\omega_2\), welche wir als Operation der \(G'_{q(q^2-1)}\) in der Gestalt \(\xi_1'=-\xi_1\), \(\xi_2'=-\xi_2\) zu schreiben haben. Die in Rede stehende Operation, welche übrigens aus \NFolio{I}{439}der homogen geschriebenen Substitution \(T\) durch einmalige Wiederholung entsteht, \emph{wird mit jeder Operation der \(G_{\frac{q(q^2-1)}{2}}\)\Sic{k068} vertauschbar sein,} da die aus ihr entspringende \(G_2\) in der Gesamtgruppe ausgezeichnet ist.

Wir haben nun ganz allgemein den Satz: \emph{Jeder cyclischen Untergruppe der \(G_{\frac{q(q^2-1)}{2}}\) ist eine \Sp{cyclische} Untergruppe der doppelten Ordnung in der \(G_{q(q^2-1)}\) durch den Isomorphismus der beiden Gruppen zugeordnet.} Das galt soeben schon für die aus der Identität allein bestehende Untergruppe \(G_1\) der \(G_{\frac{q(q^2-1)}{2}}\), insofern derselben die homogene \(G_2\) entsprach. Die allgemeine Gültigkeit des gerade ausgesprochenen Satzes ergiebt sich aus der folgenden Überlegung.

Die homogene Operation \(S\): \(\omega_1'=\omega_1+\omega_2\), \(\omega_2'=\omega_2\) erweist sich gerade wie die nicht-homogene Operation \(S\) als von der Periode \(q\). Combinieren wir jene aber mit \(T^2\), so werden wir in \(ST^2\) zufolge der vorausgeschickten Bemerkungen über \(T^2\) eine Operation der Periode \(2q\) vor uns haben, indem in der That \((ST^2)^q\equiv T^2\), aber erst \((ST^2)^{2q}\equiv 1\) wird. \emph{Es giebt sonach in der \(G_{q(q^2-1)}\) im ganzen \((q+1)\) gleichberechtigte cyclische \(G_{2q}\) der Ordnung \(2q\); innerhalb derselben finden sich ebenso viele, d. i. \((q+1)\) gleichberechtigte \(G_q\), aber nur eine \(G_2\).}

Nehmen wir ferner die homogene Operation \(v\):
\[\omega_1'\equiv a\omega_1, \quad \omega_2'\equiv a^{-1}\omega_2\]
heran, die Zahl \(a\) in der Bedeutung des \Go{de-1-2-8-s4}{§ 4}, d. i. als reelle Primitivwurzel von \(q\) gebraucht, so erweist sich selbige sofort als von der Periode \((q-1)\). Daher erfahren wir: \emph{Es giebt in der \(G_{q(q^2-1)}\) im ganzen \(\frac{q(q+1)}{2}\) mit einander gleichberechtigte cyclische Untergruppen \(G_{q-1}\) der Ordnung \((q-1)\).} Wir schliessen sogleich weiter an, was man leicht bestätigt: \emph{Innerhalb der jetzt gefundenen \(G_{q-1}\) giebt es für jeden Teiler \(\sigma<\frac{q-1}{2}\) von \((q-1)\) ebenso viele, d. i. \(\frac{q(q+1)}{2}\) gleichberechtigte cyclische \(G_{\frac{q-1}{\sigma}}\), während überdies noch die schon wiederholt genannte \(G_2\) allen \(G_{q-1}\) gemeinsam ist.}

Endlich ist die homogene Substitution \(w\): \(\xi_1'\equiv j\xi_1\), \(\xi_2'\equiv j^{-1}\xi_2\) eine solche der Periode \((q+1)\), und man erkennt, dass bei den hier in Betracht kommenden Gruppen die Verhältnisse wieder ganz ähnlich liegen, wie bei den soeben besprochenen. \emph{Es giebt in der \(G_{q(q^2-1)}\) im ganzen \(\frac{q(q-1)}{2}\) gleichberechtigte cyclische \(G_{q+1}\) und innerhalb derselben} \NFolio{I}{440}\emph{für jeden Teiler \(\tau<\frac{q+1}{2}\) von \((q+1)\) im ganzen \(\frac{q(q-1)}{2}\) gleichberechtigte cyclische Untergruppen \(G_{\frac{q+1}{\tau}}\); ausserdem ist den \(G_{q+1}\) natürlich wieder die ausgezeichnete \(G_2\) gemeinsam.}

Hiermit sind alle cyclischen Untergruppen der homogenen \(G_{q(q^2-1)}\) namhaft gemacht.

\SecHead{\SecMark{1-2-8-s8}{§ 8. Cyclische Untergruppen der Gq₍q₂₋₁₎ für den Fall q=4h+1}}{§ 8.}{Cyclische Untergruppen der \(\overline{G}_{q(q^2-1)}\) für den Fall \(q=4h+1\)\Fn{Die in den beiden folgenden Paragraphen gegebenen Entwicklungen sind erst neuerdings vom \Sp{Herausgeber} durchgeführt worden und werden hier zum ersten Male mitgeteilt.}.}
Wenn wir jetzt endlich noch die \(\overline{G}_{q(q^2-1)}\) in Betracht ziehen, so werden wir die cyclischen Untergruppen auch dieser Gruppe im engsten Anschluss an diejenigen der \(G_{\frac{q(q^2-1)}{2}}\) charakterisieren können. Entspringt nämlich aus der einzelnen Operation \(\overline{V}(\omega)\equiv\frac{\alpha\overline{\omega}-\beta}{\gamma\overline{\omega}-\delta}\) eine cyclische \(\overline{G}_{2\varkappa}\), so ist innerhalb derselben eine cyclische \(G_\varkappa\) enthalten, die aus
\[\overline{V}^2(\omega)=V(\omega)\equiv\frac{(\alpha^2-\beta\gamma)\omega-\beta(\alpha-\delta)}{\gamma(\alpha-\delta)\omega+(\delta^2-\beta\gamma)} \tag{1}\]
erzeugt wird. Von den bekannten Gruppen \(G_\varkappa\) der letzteren Art werden wir leicht zu den \(\overline{G}_{2\varkappa}\) vordringen können.

Sei zuvörderst \(\varkappa=1\), so wird es sich um die cyclischen \(\overline{G}_2\) in der \(\overline{G}_{q(q^2-1)}\) handeln. Ist \(\overline{V}\) Erzeugende einer solchen, so wird \(\overline{V}^2\equiv 1, \Mod{q}\) sein müssen. Solches ist erstlich für alle Substitutionen \(\overline{V}\) mit \(\alpha\equiv\delta\) der Fall, und deren giebt es im ganzen \(\frac{q(q+1)}{2}\); in der That bestimmt man die Zahl incongruenter Lösungen von \(\alpha^2-\beta\gamma\equiv 1\) sehr leicht zu \(q(q+1)\). \emph{Die gefundenen \(\frac{q(q+1)}{2}\) Operationen, unter denen sich auch \(A(\omega)=-\overline{\omega}\) findet, sind nun in der \(\overline{G}_{q(q^2-1)}\) mit einander gleichberechtigt.} Um das zu zeigen, bestimmen wir die Anzahl der mit \(A\) vertauschbaren Operationen erster Art \(V\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). Da müssen wir fordern \(AVA\equiv V\) oder explicite:
\[\begin{pmatrix} \alpha, & -\beta \\ -\gamma, & \delta \end{pmatrix}\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \Mod{q},\]
d. i. ausführlich geschrieben:
\[\alpha\equiv\pm\alpha, \quad \beta\equiv\mp\beta, \quad \gamma\equiv\mp\gamma, \quad \delta\equiv\pm\delta,\] \NFolio{I}{441}wo entweder die vier oberen oder die vier unteren Zeichen gelten. Durch Combination der ersten und dritten, sowie der zweiten und vierten dieser Congruenzen folgt
\[\alpha\gamma\equiv 0, \quad \beta\delta\equiv 0, \Mod{q},\]
Congruenzen, die gerade mit den unter (6) \Go{de-f-I-430}{p. 430} genannten in Übereinstimmung sind. In der That erweisen sich die \((q-1)\) damals aus diesen Bedingungen hergeleiteten Operationen \(V\) und nur diese mit \(A\) vertauschbar. Neben \(V\) wird dann immer auch noch \(VA\) mit \(A\) vertauschbar sein, und zugleich muss sich jede mit \(A\) vertauschbare Operation zweiter Art unter diesen \((q-1)\) Operationen \(VA\) finden. \(A\) ist demnach innerhalb der \(\overline{G}_{q(q^2-1)}\) mit \(2(q-1)\) Operationen vertauschbar und also eine unter \(\frac{q(q+1)}{2}\) gleichberechtigten. Da man nun leicht durch Rechnung zeigt, \emph{dass für gleichberechtigte Operationen zweiter Art der Wert von}
\[\overline{k}^2+1=\left(\frac{\alpha-\delta}{2}\right)^2+1 \tag{2}\]
\emph{derselbe ist,} so verificiert man damit sofort, dass wirklich, wie wir behaupteten, jene \(\frac{q(q+1)}{2}\) Substitutionen \(\overline{V}\) mit \(\alpha\equiv\delta\) ein System gleichberechtigter Operationen der \(\overline{G}_{q(q^2-1)}\) bilden.

Soll es noch eine weitere \(\overline{G}_2\) geben, so muss auf Grund von (1) für ihre Erzeugende \(\beta\equiv\gamma\equiv 0\) und \(\alpha^2\equiv\delta^2\equiv\pm 1\) sein. Das obere Zeichen führt hier zur Operation \(A\) zurück. Soll aber das untere gelten, \emph{so muss offenbar \(q\) die Form \((4h+1)\) haben, was wir demnach hier bis auf weiteres annehmen wollen.} Alsdann finden wir noch \emph{eine isoliert auftretende und demnach ausgezeichnete \(\overline{G}_2\), die}
\[\overline{V}(\omega)\equiv\frac{\sqrt{-1}\cdot\overline{\omega}}{\sqrt{-1}}, \Mod{q} \tag{3}\]
\emph{zur Erzeugenden hat,} das Symbol \(\sqrt{-1}\) dabei in dem schon früher (\Go{de-f-I-429}{p. 429}) erläuterten Sinne gebraucht.

Für die rückständigen Operationen \(\overline{V}\) ist \((\alpha-\delta)\gtrless 0, \Mod{q}\). Berechnen wir sonach aus (1) für \(\overline{V}^2\) die früher (\Go{de-f-I-428}{p. 428}) mit \((k^2-1)\) bezeichnete Zahl, so findet sich, \(\overline{k}\) in der Bedeutung von (2) gebraucht:
\[\left(\frac{k^2-1}{q}\right)=\left(\frac{\overline{k}^2+1}{q}\right).\]
\emph{Die Periodicität einer Operation \(\overline{V}\) hängt also in erster Linie vom quadratischen Charakter von \((\overline{k}^2+1)\) ab,} gerade wie sie für die Operationen \(V\) \NFolio{I}{442}durch den quadratischen Charakter von \((k^2-1)\) bedingt ist. So erhalten wir durch Rückgang auf die bezüglichen Sätze über die \(G_{\frac{q(q^2-1)}{2}}\): \emph{Die Periode einer Operation \(\overline{V}\) mit \(\overline{k}^2+1\equiv 0, \Mod{q}\) ist ein Teiler von \(2q\); des ferneren ist die Periode von \(\overline{V}\) ein Teiler von \((q-1)\) oder \((q+1)\), je nachdem \((\overline{k}^2+1)\) quadratischer Rest oder Nichtrest von \(q\) ist.} Indem wir diese drei Fälle jetzt nacheinander durchsprechen, greifen wir immer eine einzelne, in Betracht kommende Operation \(V\) auf und suchen für dieselbe diejenigen Operationen \(\overline{V}\) zu bestimmen, welche in \(\overline{V}^2\) eben jene herausgegriffene Operation erster Art \(V\) ergeben. Gemeinsam werden wir die so gemeinten Operationen zweiter Art durch das Symbol \(\sqrt{V}\) bezeichnen.

Setzt man zunächst in (1) für \(V\) im speciellen die Operation \(S\) ein, so zeigt eine leichte Zwischenbetrachtung, dass es für unseren Fall \(q=4h+1\) eine und nur eine Operation \(\sqrt{S}\) giebt, nämlich:
\[\sqrt{S}(\omega)\equiv\frac{\sqrt{-1}\cdot\overline{\omega}+\frac{\sqrt{-1}}{2}}{\sqrt{-1}}, \Mod{q}. \tag{4}\]
\emph{Dieselbe ist Erzeugende einer cyclischen \(\overline{G}_{2q}\), und solcher Untergruppen wird es in der \(\overline{G}_{q(q^2-1)}\) im ganzen \((q+1)\) gleichberechtigte geben.} Sollen zwei unter diesen Gruppen eine Operation gemeinsam haben, so kann dies abgesehen von der Identität nur eine Operation \(\overline{V}\) der Periode zwei sein, da doch auch die bezügliche Operation erster Art \(\overline{V}^2\) beiden Gruppen gemeinsam sein müsste. Unter den Operationen \((\sqrt{S})^\nu\) ist aber allein
\[\sqrt{S}^q(\omega)\equiv\frac{\sqrt{-1}\cdot\overline{\omega}}{\sqrt{-1}}\]
von der Periode zwei, eine Operation, die wir als eine in der \(\overline{G}_{q(q^2-1)}\) ausgezeichnete erkannten, und die also thatsächlich allen \((q+1)\) \(\overline{G}_{2q}\) gemeinsam ist. \emph{Ausser dieser Operation sind in den \(\overline{G}_{2q}\) im ganzen \((q^2-1)\) verschiedene Operationen \(\overline{V}\) enthalten; dieselben sind alle von der Periode \(2q\) und haben \(\overline{k}^2+1\equiv 0, \Mod{q}\).}

Wir wenden uns nun sogleich zu den Operationen \(\overline{V}\) mit quadratischem Nichtrest \((\overline{k}^2+1)\), da diese sich nämlich im gegenwärtigen Falle einer Primzahl \(q=4h+1\) leichter erledigen lassen, als die Operationen mit quadratischem Reste \((\overline{k}^2+1)\). Wir werden hier die imaginäre Gestalt unserer Gruppe benutzen müssen und gehen insbesondere auf die in \Go{de-1-2-8-s5}{§ 5} (\Go{de-f-I-432}{p. 432}) durch \(w\) bezeichnete Operation \(w(\xi)\equiv\frac{j\xi}{j^{-1}}\) der \NFolio{I}{443}Periode \(\frac{q+1}{2}\) zurück. Derselben gesellt sich als Operation \(\sqrt{w}\) die nachfolgende zu:
\[\sqrt{w}(\xi)\equiv\frac{j^{\frac{q+3}{4}}\sqrt{-1}}{j^{-\frac{q+3}{4}}\sqrt{-1}\cdot\overline{\xi}}, \Mod{q}, \tag{5}\]
und wir bemerken im voraus, dass weiterhin nicht noch eine andere Operation \(\sqrt{w}\) eintritt. Da \(\sqrt{w}\) die Periode \((q+1)\) besitzt, \emph{so finden sich in der \(\overline{G}_{q(q^2-1)}\) im ganzen \(\frac{q(q-1)}{2}\) gleichberechtigte cyclische Untergruppen \(\overline{G}_{q+1}\).} Die aus (5) entspringende \(\overline{G}_{q+1}\) enthält die \((q+1)\) Operationen:
\[\xi'\equiv\frac{j^\nu\xi}{j^{-\nu}}, \quad \xi'\equiv\frac{j^\nu\sqrt{-1}}{j^{-\nu}\sqrt{-1}\cdot\overline{\xi}}, \Mod{q}. \tag{6}\]
Sollen zwei verschiedene unter den \(\overline{G}_{q+1}\) ausser der Identität noch eine weitere Operation gemeinsam haben, so kann selbige bekanntlich keine Operation erster Art sein, müsste vielmehr eine solche zweiter Art der Periode zwei sein. Aber unter den Substitutionen (6) ist nur \(\xi'\equiv\frac{\sqrt{-1}}{\sqrt{-1}\cdot\overline{\xi}}\) allein von dieser Periode; letztere Substitution muss in der That allen \(\overline{G}_{q+1}\) gemeinsam sein, denn wir haben in ihr wieder die uns bereits bekannte in der Gesamtgruppe \(\overline{G}_{q(q^2-1)}\) ausgezeichnete Operation \(\overline{V}\) der Periode zwei vor uns. Wir zählen daraufhin leicht ab, \emph{dass in den \(\overline{G}_{q+1}\) im ganzen \(\frac{q(q-1)^2}{4}\) verschiedene Operationen zweiter Art enthalten sind.}

Indem wir endlich zu den \(\frac{q(q+1)}{2}\) gleichberechtigten \(G_{\frac{q-1}{2}}\) gehen, brauchen wir \(v\) wieder in der Bedeutung des \Go{de-1-2-8-s4}{§ 4}: \(v(\omega)\equiv\frac{a\omega}{a^{-1}}\). Schon am Anfang des Paragraphen fanden wir, dass \emph{sämtliche} Operationen der aus \(v\) entspringenden \(G_{\frac{q-1}{2}}\) mit \(A\) vertauschbar waren, eine Thatsache, die für die sämtlichen Operationen keiner anderen \(G_{\frac{q-1}{2}}\) zutrat\Sic{k069}. Wir finden so den wichtigen Satz: \emph{Die \(\frac{q(q+1)}{2}\) Gruppen \(G_{\frac{q-1}{2}}\) sind den \(\frac{q(q+1)}{2}\) mit \(A\) gleichberechtigten Operationen wechselweise eindeutig zugeordnet, und zwar in dem Sinne, dass mit der einzelnen der letzteren Operationen jede einzelne Operation der zugeordneten \(G_{\frac{q-1}{2}}\) vertauschbar} \NFolio{I}{444}\emph{ist.} Indem wir jedesmal die mit \(A\) gleichberechtigte Operation zur bezüglichen \(G_{\frac{q-1}{2}}\) hinzusetzen, \emph{gewinnen wir insgesamt \(\frac{q(q+1)}{2}\) gleichberechtigte erweiterte \(\overline{G}_{q-1}\),} welche den Rest der noch nicht genannten Operationen zweiter Art enthalten. \emph{Diese \(\overline{G}_{q-1}\) sind nun nicht etwa cyclisch, vielmehr sind die umfassendsten in denselben enthaltenen cyclischen Untergruppen solche von der Ordnung \(\frac{q-1}{2}\).} Durch Iteration von \(v^\nu A\) entspringt nämlich die Operation \(v^{2\nu}\), so dass \(v^\nu A\) in der That höchstens die Periode \(\frac{q-1}{2}\) haben kann. Wir erblicken zugleich, \emph{dass nur den Operationen \(v^{2\nu}\) der in der \(G_{\frac{q-1}{2}}\) enthaltenen \(G_{\frac{q-1}{4}}\) Operationen \(\sqrt{v^{2\nu}}\) zugeordnet sind und zwar immer zwei, indem thatsächlich jede der beiden Operationen}
\[\begin{gathered} \sqrt{v^{2\nu}}(\omega)=v^\nu A(\omega)\equiv\frac{a^\nu\overline{\omega}}{-a^{-\nu}}, \\ \sqrt{v^{2\nu}}(\omega)=v^{\nu+\frac{q-1}{4}}A(\omega)\equiv\frac{a^\nu\sqrt{-1}\cdot\overline{\omega}}{a^{-\nu}\sqrt{-1}} \end{gathered} \tag{7}\]
\emph{iteriert auf \(v^{2\nu}\) führt.} An Operationen zweiter Art der Periode zwei sind in jeder \(\overline{G}_{q-1}\) zwei verschiedene enthalten; z. B. haben unter den Substitutionen (7) die beiden \(A\) und \(v^{\frac{q-1}{4}}A\) diese Periode, deren letztere man sogleich als die ausgezeichnete \(\overline{V}\) der Periode zwei erkennt. Die Gesamtzahl der übrigen, ausserdem noch in den \(\overline{G}_{q-1}\) enthaltenen Operationen zweiter Art ist \(\frac{q(q+1)(q-5)}{4}\); deren Perioden sind \(\frac{q-1}{2\sigma}\), wo \(\sigma\) ein Teiler von \(\frac{q-1}{2}\), und zwar \(\sigma<\frac{q-1}{4}\), ist.

Mit den nun vollständig beschriebenen cyclischen Untergruppen der erweiterten Gruppe \(\overline{G}_{q(q^2-1)}\) haben wir zugleich die Gesamtheit der in dieser \(\overline{G}_{q(q^2-1)}\) enthaltenen Operationen zweiter Art kennen gelernt, da in der That
\[1+\frac{q(q+1)}{2}+(q^2-1)+\frac{q(q-1)^2}{4}+\frac{q(q+1)(q-5)}{4}=\frac{q(q^2-1)}{2}\]
ist. Wir unterlassen, nun auch noch die in den \(\overline{G}_{q\pm 1}\) enthaltenen cyclischen Untergruppen in erschöpfender Weise zu charakterisieren\Fn{Bei den \(\overline{G}_{q+1}\) hätte dies keine Schwierigkeit; bei den \(\overline{G}_{q-1}\) müssten aber immer erneute Fallunterscheidungen getroffen werden, je nach den Resten, welche \(q\) mod. 16, 32, 64, u. s. w. lässt.}.

\NFolio{I}{445}\SecHead{\SecMark{1-2-8-s9}{§ 9. Cyclische Untergruppen der Gq₍q₂₋₁₎ für den Fall q=4h-1}}{§ 9.}{Cyclische Untergruppen der \(\overline{G}_{q(q^2-1)}\) für den Fall \(q=4h-1\).}
Ungleich viel einfacher gestaltet sich die Structur der \(\overline{G}_{q(q^2-1)}\) im nun noch zu erledigenden Falle einer Primzahl \(q\) der Form \(4h-1\). Da giebt es zuvörderst ausser den am Anfang des vorigen Paragraphen namhaft gemachten \(\frac{q(q+1)}{2}\) gleichberechtigten \(\overline{G}_2\) nicht noch weitere \(\overline{G}_2\). Ferner kommen überhaupt keine Operationen \(\overline{V}\) der Periode \(2q\) vor, da \((\overline{k}^2+1)\) nicht durch \(q\) teilbar sein kann.

Nach wie vor sind die Operationen \(v^\nu(\omega)\equiv\frac{a^\nu\omega}{a^{-\nu}}\) mit \(A\) vertauschbar. Jetzt aber ist die entsprechende erweiterte \(\overline{G}_{q-1}\) cyclisch, indem wirklich \(v^{\frac{q+1}{4}}A\), mit sich selbst combiniert, die Operation \(v\) giebt und sonach die Periode \((q-1)\) haben muss. \emph{Wir finden demgemäss in der \(\overline{G}_{q(q^2-1)}\) jetzt \(\frac{q(q+1)}{2}\) gleichberechtigte cyclische \(\overline{G}_{q-1}\), in denen dann die oben genannten \(\overline{G}_2\) enthalten sind.} Insgesamt sind in diesen Gruppen \(\frac{q(q^2-1)}{4}\) verschiedene Operationen zweiter Art enthalten, für welche durchgehends \((\overline{k}^2+1)\) quadratischer Rest ist, und mit denen die Gesamtheit der Operationen von Restcharakter erschöpft ist.

Um jetzt die Operationen mit quadratischem Nichtrest \((\overline{k}^2+1)\) zu erledigen, betrachten wir eine besondere Operation der Gestalt:
\[\overline{w}(\xi)\equiv\frac{\mathsf{B}}{\overline{\mathsf{B}}\cdot\overline{\xi}}, \Mod{q}, \tag{1}\]
in welcher also \(\mathsf{B}\) der Bedingung \(\mathsf{B}\overline{\mathsf{B}}\equiv-1\) genügen muss. Durch Iteration von (1) entspringt \(\overline{w}^2(\xi)\equiv\frac{\mathsf{B}^2\cdot\xi}{\overline{\mathsf{B}}^2}\), worin wir eine Operation derjenigen \(G_{\frac{q+1}{2}}\) vor uns haben, die aus \(w(\xi)\equiv\frac{j\xi}{j^{-1}}\) entspringt. Sei etwa \(\mathsf{B}^2\equiv j^\mu, \Mod{q}\), so behaupten wir, dass \(\mu\) eine \emph{ungerade} Zahl ist; anderenfalls wäre nämlich offenbar \(\mathsf{B}\overline{\mathsf{B}}\equiv\mathsf{B}^{q+1}\equiv 1\), was doch gegen die über \(\mathsf{B}\) gemachte Voraussetzung streitet. Setzen wir also \(\mathsf{B}^2\equiv j^{1-2\lambda}\), so wird \((\mathsf{B}j^\lambda)^2\equiv j\) sein, und damit ist offenbar
\[\sqrt{w}(\xi)\equiv\frac{\mathsf{B}j^\lambda}{\overline{\mathsf{B}}j^{-\lambda}\cdot\overline{\xi}}, \Mod{q} \tag{2}\]
eine Operation der Periode \((q+1)\). \emph{Wir gewinnen solchergestalt \(\frac{q(q-1)}{2}\) gleichberechtigte cyclische Untergruppen \(\overline{G}_{q+1}\), deren einzelne eine cyclische} \NFolio{I}{446}\emph{\(G_{\frac{q+1}{2}}\) in sich enthält.} Unter den Operationen erster Art \(w^\nu\) sind nur denjenigen mit \emph{ungeraden} Exponenten \(\nu\) Operationen zweiter Art \(\sqrt{w^\nu}\) zugeordnet und zwar jedesmal \emph{zwei}. So führt z. B. auf \(w\) ausser der Operation (2) durch Iteration auch noch:
\[\sqrt{w}(\xi)\equiv\frac{\mathsf{B}j^{\lambda+\frac{q+1}{4}}}{\overline{\mathsf{B}}j^{-\lambda-\frac{q+1}{4}}\cdot\overline{\xi}}.\]
Da keine zwei \(\overline{G}_{q+1}\) ausser der Identität eine Operation gemeinsam haben können, so sind in den \(\overline{G}_{q+1}\) im ganzen \(\frac{q(q^2-1)}{4}\) Operationen zweiter Art enthalten, d. i. gerade der ganze Rest der von den \(\overline{G}_{q-1}\) her noch bleibenden Operationen dieser Art.

\SecHead{\SecMark{1-2-8-s10}{§ 10. Von den symmetrischen Umformungen der Fläche Fq(q²-1)2 in sich}}{§ 10.}{Von den symmetrischen Umformungen der Fläche \(F_{\frac{q(q^2-1)}{2}}\) in sich.}
Unter den Operationen der erweiterten Gruppe \(\overline{G}_{q(q^2-1)}\) sind für die geometrische Betrachtung der geschlossenen Fläche namentlich diejenigen von der Periode zwei von Wichtigkeit. Sie bedeuten derartige eindeutige Transformationen der \(F_{\frac{q(q^2-1)}{2}}\) in sich, bei denen die Winkel umgelegt werden, und die, ein zweites Mal angewandt, jeden Punkt der Fläche wieder an seine ursprüngliche Stelle zurückverlegen. Nennen wir eine solche Transformation der Fläche \(F_{\frac{q(q^2-1)}{2}}\) in sich kurz eine \emph{symmetrische Umformung} derselben. Schon oben haben wir ganz allgemein geschlossene Flächen mit symmetrischen Umformungen in sich als symmetrische Flächen bezeichnet\Fn{Man vergl. hier die bereits \Go{de-f-I-337}{p. 337} genannten Abhandlungen über symmetrische Flächen.} und haben nunmehr eine wichtige Fallunterscheidung zu kennzeichnen, welche man für symmetrische Umformungen beschriebener Art eingeführt hat. Es kann sein, dass bei Ausführung einer solchen eine oder mehrere geschlossene Linien der Fläche Punkt für Punkt in sich übergeführt werden, Linien, welche wir dann als \emph{Übergangs- oder Symmetrielinien} bezeichnen werden; es kann zweitens sein, dass kein einziger Punkt der Fläche in sich transformiert wird. Im ersten Falle sprechen wir von einer symmetrischen Umformung mit Übergangscurven und teilen \NFolio{I}{447}weiter nach Anzahl derselben ein; im zweiten Falle haben wir eine symmetrische Umformung ohne Übergangscurve\Fn{Der weiteren Einteilung der symmetrischen Flächen in orthosymmetrische und diasymmetrische (cf. die \Name{Weichold}'sche Arbeit) können wir im Texte nicht nachgehen und bemerken in diesem Betracht nur noch, dass unsere \(F_{\frac{q(q^2-1)}{2}}\), sofern nur ihr Geschlecht \(p>0\) ist, d. i. für \(q>5\), stets diasymmetrische Flächen sind.}.

Unter den symmetrischen Umformungen, wie sie für die \(F_{\frac{q(q^2-1)}{2}}\) von den \(\overline{G}_2\) geliefert werden, steht nun zuvörderst im Falle \(q=4h+1\) die der ausgezeichneten \(\overline{G}_2\) entsprechende isoliert. Bei Ausführung derselben kann kein Punkt der geschlossenen Fläche in sich übergehen. Sollte nämlich die \(\overline{G}_2\) auf dem Rande irgend eines der \(q(q^2-1)\) Elementardreiecke von \(F_{\frac{q(q^2-1)}{2}}\) einen Fixpunkt haben, so müssten alle zu letzteren homologen Punkte der übrigen Dreiecke gleichfalls Fixpunkte der \(\overline{G}_2\) sein, da diese \(\overline{G}_2\) in \(\overline{G}_{q(q^2-1)}\) ausgezeichnet ist; solches erkennt man aufs leichteste als unmöglich. Wir schliessen: \emph{Für Primzahlstufen \(q\) der Form \(q=4h+1\) lässt \(F_{\frac{q(q^2-1)}{2}}\) eine ausgezeichnete symmetrische Umformung zu, bei welcher keine Übergangscurve auftritt.} Für \(q=5\) erkennt man hierin sofort diejenige Transformation der ikosaedrisch geteilten Kugel in sich, bei der der einzelne Punkt in den diametral gegenüberliegenden übergeführt wird.

\emph{Hierüber hinaus kommen für jede Primzahlstufe \(q\) noch weitere \(\frac{q(q+1)}{2}\) gleichberechtigte symmetrische Umformungen der \(F_{\frac{q(q^2-1)}{2}}\) hinzu, welche Symmetrielinien haben}\Fn{Man vergl. hier das auf S. 438 ausführlich gegebene Citat.}. In der That haben wir ja hier mit denjenigen Operationen der \(\overline{G}_{q(q^2-1)}\) zu thun, die bei der Reduction mod. \(q\) aus den Spiegelungen der erweiterten Modulgruppe entspringen. Wollen wir also die hier in Rede stehenden \(\frac{q(q+1)}{2}\) symmetrischen Umformungen kurz wieder als \emph{Spiegelungen} bezeichnen. Solcher Spiegelungen hatten wir in der That für \(q=5\) im ganzen fünfzehn, den fünfzehn Symmetriekreisen der Ikosaederteilung entsprechend. Auch für \(q=7\) kommen wir auf bekannte Verhältnisse zurück; da haben wir 28 Spiegelungen, und ihnen entsprechen offenbar die 28 Symmetrielinien der \(F_{168}\), von denen wir oben (\Go{de-f-I-376}{p. 376}) bereits ausführlich handelten.

Im allgemeinen Falle sind die Verhältnisse durchaus den besonderen \NFolio{I}{448}für \(q=7\) analog gebildet, so dass unsere damaligen Überlegungen Schritt für Schritt auch hier Anwendung finden. Indem wir den Elementardreiecken auf der geschlossenen Fläche in ihren Ecken durchgehends die Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{q}\) geben, setzt sich \emph{jede} Dreiecksseite über ihre Endpunkte hinaus in stetiger Krümmung in bestimmte andere fort. Die einzelne Dreiecksseite erscheint so als Glied in einer ganzen Kette solcher Seiten, die zusammen eine geschlossene, stetig gekrümmte Linie auf der Fläche \(F_{\frac{q(q^2-1)}{2}}\) abgeben. Man überzeugt sich sofort an der Hand der Dreiecksteilung \((2, 3, q)\), dass auf dieser geschlossenen Linie die Abfolge der Punkte \(a\), \(b\), \(c\) gerade dieselbe ist, wie sie schon bei \(q=7\) hervortrat; immer haben wir, wie dort (cf. \Go{de-fig-1-089}{Fig. 89}, \Go{de-f-I-377}{p. 377}), Perioden zu je sechs Punkten in der Reihenfolge \(c\), \(a\), \(c\), \(b\), \(a\), \(b\), so zwar, dass die sechs Dreiecksseiten zwischen dem einzelnen Punkte \(c\) und dem an sechster Stelle in der Reihe auf ihn folgenden Punkte (der wieder ein Punkt \(c\) ist) gerade aus \emph{zwei} Symmetriekreisen der Modulteilung entspringen, welche letztere uns übrigens je einen einzelnen aus den beiden Gattungen dieser Kreise darstellen.

Da die \(F_{\frac{q(q^2-1)}{2}}\) regulär ist, so schliessen wir genau wie oben bei der \(F_{168}\), \emph{dass alle fraglichen geschlossenen Linien der Teilung der \(F_{\frac{q(q^2-1)}{2}}\) mit einander äquivalent sind}; sie werden also insbesondere alle aus gleichviel Dreiecksseiten bestehen. Da ferner \(F_{\frac{q(q^2-1)}{2}}\) regulär-\emph{symmetrisch} ist, \emph{so wird jede unserer Linien eine Symmetrielinie für \(F_{\frac{q(q^2-1)}{2}}\) sein und als Übergangscurve zu einer unserer \(\frac{q(q+1)}{2}\) Spiegelungen gehören.} Besitzt nun eine dieser Spiegelungen im ganzen etwa \(d\) Übergangslinien, so gilt dasselbe auch von den übrigen, da sie alle mit einander gleichberechtigt sind. Wir haben dann also im ganzen \(\frac{d\cdot q(q+1)}{2}\) Symmetrielinien bezeichneter Art, und da jede Dreiecksseite unserer Teilung einer Symmetrielinie angehört, so wird die einzelne solche sich aus je \(\frac{3(q-1)}{d}\) Dreiecksseiten zusammensetzen. Bemerken wir endlich noch, \emph{dass die einzelne unserer \(\frac{d\cdot q(q+1)}{2}\) Symmetrielinien sich selbst nicht überkreuzt}; sie würde ja anderenfalls bei der bezüglichen Spiegelung nicht Punkt für Punkt an ihrer Stelle bleiben können.

Für die besonderen Fälle \(q=5\) und \(q=7\) war \(d=1\), da wir \NFolio{I}{449}seinerzeit wirklich 15 bez. 28 Symmetrielinien fanden. Wollen wir hier letzten Endes im allgemeinen Falle die Zahl \(d\) charakterisieren, so gehen wir etwa im besonderen auf diejenige Symmetrielinie ein, auf welcher die Eckpunkte \(c\), \(a\) des \Sp{Ausgangs}dreiecks der Einteilung unserer geschlossenen Fläche gelegen sind. Verfolgen wir von hier aus die an der in Rede stehenden Symmetrielinie gelegenen Dreiecke, so folgt vom Ausgangsdreieck aus gerechnet an siebenter Stelle wieder ein Dreieck, das gerade so zur Symmetrielinie gelegen ist, wie das Ausgangsdreieck; beim weiteren Fortgang über die Symmetrielinie aber wiederholen sich die Verhältnisse periodisch. Die Substitution, welche das Ausgangsdreieck in das eben genannte andere Dreieck überführt, berechnet man ohne Mühe und findet, dass sie sich mod. \(q\) auf
\[V(\omega)\equiv\frac{2\omega}{2^{-1}}\]
reduciert. Wollen wir also die Seiten, welche unsere Symmetrielinie zusammensetzen, abzählen, so sei etwa die das Ausgangsdreieck durchziehende die erste. Die 7\textsuperscript{te} gehört dann dem Dreieck \(V\) an, die 13\textsuperscript{te} dem Dreieck \(V^2\) u. s. w. Aber die \(\left(\frac{3(q-1)}{d}+1\right)^{\text{te}}\) sollte wieder dem Ausgangsdreieck angehören; es muss also
\[V^{\frac{q-1}{2d}}(\omega)\equiv\frac{2^{\frac{q-1}{2d}}\omega}{2^{-\frac{q-1}{2d}}}\equiv 1, \Mod{q}\]
sein, während dies von keiner voraufgehenden Potenz von \(V\) gelten soll. Wir haben also das Resultat: \emph{Man bestimme die niederste Potenz der Zahl \(2\), die modulo \(q\) mit \(+1\) oder \(-1\) congruent wird; ist dies die \(\nu^{\text{te}}\), so ist \(d=\frac{q-1}{2\nu}\) die gesuchte Zahl \(d\).} So ist z. B. \(d\) immer gleich 1, wenn 2 primitive Wurzel der Primzahl \(q\) ist. Der niederste Fall, bei dem \(d>1\) ausfällt, ist \(q=17\); da ist \(2^4\equiv-1\), und man gewinnt \(d=2\). Weiter folgt 31 mit \(d=3\), 41 mit \(d=2\) u. s. w.\Fn{Das hier zu Tage getretene unregelmässige Verhalten der verschiedenen Primzahlen \(q\) steht in Beziehung zu der Verschiedenartigkeit in der Structur der \(\overline{G}_{q-1}\), deren wir auf Seite 444 unter dem Texte gedachten.}

\ShortRule
Eine grosse Reihe weiterer Bemerkungen über die Symmetrielinien der \(F_{\frac{q(q^2-1)}{2}}\) versparen wir bis an passende Stellen des folgenden \NFolio{I}{450}Kapitels, in welchem es sich um die nicht-cyclischen Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) handeln soll. Bei der geometrischen Interpretation dieser Untergruppen durch die Flächen \(F_{\frac{q(q^2-1)}{2}}\) werden in der That die Symmetrielinien zur Veranschaulichung der in Betracht kommenden Verhältnisse die wichtigsten Dienste leisten.

\clearpage
\UnitStart{1-2-9}{3}{II, 9. Aufzählung aller nicht-cyclischen Untergruppen der zur Primzahlstufe q gehörenden Gruppe Gq(q²-1)2}{4}
\NFolio{I}{451}\ChapNo{Neuntes Kapitel.}\ChapTitle{Aufzählung aller nicht-cyclischen Untergruppen der zur Primzahlstufe \(q\) gehörenden Gruppe \(G_{\frac{q(q^2-1)}{2}}\).}
Auf Grund der Entwicklungen des vorigen Kapitels werden sich nun leicht auch die nicht-cyclischen Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) angeben lassen. Die vollständige Aufzählung derselben soll die Hauptaufgabe des gegenwärtigen Kapitels sein. Daneben werden wir noch wiederholt auf die homogene \(G_{q(q^2-1)}\), sowie auf die erweiterte \(\overline{G}_{q(q^2-1)}\) Bezug nehmen; aber in Ansehung dieser Gruppen würde eine erschöpfende Untersuchung, wenn auch keineswegs schwierig, so doch umständlich und für unsere künftigen Zwecke keineswegs erforderlich sein.

Von den zu nennenden Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) sind diejenigen, welche wir als halbmetacyclische bezeichnen, sowie die vom Diedertypus bereits von \Name{Serret} aufgestellt worden\Fn{An der \Go{de-f-I-411}{p. 411} angegebenen Stelle.}. Die weiter in Betracht kommenden Untergruppen vom Tetraeder-, Oktaeder- und Ikosaedertypus sind für die allgemeine Primzahlstufe erst von Hrn. \Name{Gierster} abgeleitet und untersucht worden, sowie wir ihm auch den Vollständigkeitsbeweis für die hier abzuleitende Zerlegung der \(G_{\frac{q(q^2-1)}{2}}\) verdanken\Fn{Man vergleiche die \Go{de-f-I-411}{p. 411} genannte Arbeit \Name{Gierster}'s im 18\textsuperscript{ten} Bande der Math. Annalen.}.

Die in den beiden ersten Paragraphen des Nachfolgenden gegebenen Überlegungen, die uns zu sehr interessanten Sätzen von allgemeiner gruppentheoretischer Bedeutung hinführen, können wir für die ferneren Entwicklungen dieses Kapitels nicht mehr entbehren. Inhaltlich stehen sie freilich auch schon zu früheren Kapiteln in der innigsten Beziehung.

\NFolio{I}{452}\SecHead{\SecMark{1-2-9-s1}{§ 1. Von den erzeugenden Substitutionen der zu einer beliebigen Zahl n gehörenden Gruppe Gₙ}}{§ 1.}{Von den erzeugenden Substitutionen der zu einer beliebigen Zahl \(n\) gehörenden Gruppe \(G_{\{n\}}\).}
Wir gehen noch einmal zurück auf die oft gebrauchte Dreiecksteilung \((2, 3, n)\) und die ihr zugehörige Gruppe \(G_{\{n\}}\) von Substitutionen erster Art, die jene Teilung mit sich selbst zur Deckung bringen. Diese \(G_{\{n\}}\) hatten wir oben auf die Modulgruppe \(\Gamma\) meroedrisch isomorph bezogen und wollen jetzt diejenigen Operationen der \(G_{\{n\}}\), welche dabei den Modulsubstitutionen \(S\) und \(T\) zugeordnet sind, selbst wieder \(S\) und \(T\) nennen. In letzteren beiden Operationen besitzen wir dann ein System von Erzeugenden der \(G_{\{n\}}\); dabei ist \(S\) von der Periode \(n\), während \(T\) und \(ST\) (gerade wie auch die entsprechenden Modulsubstitutionen) die Periode zwei bez. drei besitzen. Wir können das so ausdrücken, \emph{dass die Erzeugenden \(S\) und \(T\) der \(G_{\{n\}}\) die Relationen}
\[S^n=1, \quad T^2=1, \quad (ST)^3=1 \tag{1}\]
\emph{befriedigen.} Jetzt behaupten wir, \emph{dass ausser} (1) \emph{für \(S\) und \(T\) nicht noch eine weitere, wesentlich neue Relation bestehen kann.}

Der Sinn dieser Behauptung ist der folgende. Eine Relation für \(S\) und \(T\) gewinnen wir immer dann, wenn irgend eine Combination der \(S\), \(T\), die wir symbolisch als Product \(\Pi(S, T)=S^aT^bS^c\cdots\) schreiben, auf die identische Operation führt; die betreffende Relation ist alsdann \(\Pi(S, T)=1\). Da haben wir zunächst solche Relationen, die unabhängig von der besonderen Bedeutung der Operationen \(S\), \(T\) bestehen, und die wir weiterhin als \emph{identische} bezeichnen wollen. Es werden das offenbar zunächst die folgenden vier sein:
\[SS^{-1}=1, \quad S^{-1}S=1, \quad TT^{-1}=1, \quad T^{-1}T=1. \tag{2}\]
Weiter rechnen wir dahin aber auch diejenigen, welche durch Combination oder Ineinanderschachtelung dieser vier Relationen entspringen, so z. B. \(S^2S^{-2}=1\) oder \(S^3TS^{-1}ST^{-1}S^{-3}=1\). Einschaltung oder Herausnahme von Factoren \(SS^{-1}\), \(S^{-1}S\) etc., welche einmal oder wiederholt an irgend welchen Stellen eines beliebig vorgelegten symbolischen Productes \(\Pi(S, T)\) vorgenommen werden, bezeichnen wir fernerhin als „identische Umformung“ des Productes. Jede identische Relation wird sich sonach durch identische Umformung auf die Gestalt \(1=1\) bringen lassen. Demgegenüber sind die Formeln (1) als „wesentliche Relationen“ zu bezeichnen, da sie nur erst auf Grund der besonderen Bedeutung bestehen, welche unseren Operationen \(S\), \(T\) zukommt. Weil sie aber einmal bestehen, so dürfen wir an beliebigen Stellen eines symbolischen Productes \(\Pi(S, T)\) einmal oder öfter wiederholt Factoren
\[S^n, S^{-n}, T^2, T^{-2}, (ST)^3, (ST)^{-3} \tag{3}\] \NFolio{I}{453}einschalten oder herausnehmen, ohne dass dabei die durch \(\Pi(S, T)\) dargestellte Substitution der \(G_{\{n\}}\) eine andere wird. Der Sinn unserer obigen Behauptung ist jetzt offenbar der, \emph{dass irgend eine vorgefundene Relation \(\Pi(S, T)=1\) durch solche Ein- und Ausschaltungen von Factoren} (3) \emph{im Verein vielleicht mit identischen Umformungen jederzeit selbst in eine identische Relation umgewandelt werden kann.}

Der Beweis unserer dermassen interpretierten Behauptung ist durch Rückgang auf die Teilung \((2, 3, n)\) vermöge geometrischer Überlegungen aufs leichteste zu führen. Liege ein Product allgemeinster Gestalt \(\Pi(ST)=S^\alpha T^\beta S^\gamma T^\delta S^\varepsilon\cdots\)\Sic{k070} vor, welches die identische Substitution der \(G_{\{n\}}\) darstellt: \(\Pi(S, T)=1\), so wollen wir das Product \(\Pi\) in folgender Weise geometrisch deuten. Von einem Punkte des Ausgangsdreiecks der Teilung \((2, 3, n)\) ziehen wir \emph{eine die Ecken \(a\), \(b\), \(c\) der Teilung durchgehends meidende Linie \(C\)}, welche der Reihe nach die Doppeldreiecke \(1,\penalty300  S,\penalty300  S^2,\penalty300  \cdots,\penalty300  S^\alpha,\penalty300  S^\alpha T,\penalty300  S^\alpha T^2,\penalty300  \cdots,\penalty300  S^\alpha T^\beta,\penalty300  S^\alpha T^\beta S,\penalty300  \cdots\) durchläuft, wo \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \varepsilon,\penalty300  \cdots\) gerade die in \(\Pi(S, T)\) auftretenden Exponenten sind. Indem wir \(C\) so weiter nach Massgabe der expliciten Gestalt von \(\Pi(S, T)\) hinleiten, werden wir letzten Endes im Doppeldreieck \(\Pi(S, T)=1\) das Ausgangsdreieck selbst wieder erreichen und lassen dortselbst die Curve \(C\) in ihrem Anfangspunkte endigen; sie wird demgemäss eine im Inneren der Teilung \((2, 3, n)\) verlaufende, übrigens beliebig oft sich selbst überkreuzende geschlossene Linie darstellen.

Curve \(C\), welche die Ecken \(a\), \(b\), \(c\) durchgehends vermeiden sollte, wird eben dieserhalb umgekehrt das Product \(\Pi(S, T)\) \emph{eindeutig} bestimmen. Wir müssen uns nun vergewissern, was es für dieses Product für Folgen hat, wenn wir \(C\) einer stetig verlaufenden Gestaltsänderung unterwerfen, die jedoch derart beschränkt sein soll, dass bei ihrer Ausführung die Linie \(C\) über keinen der Eckpunkte \(a\), \(b\), \(c\) der Teilung \((2, 3, n)\) hinübergezogen wird. So beschränkte Abänderungen können wir entweder nur noch dadurch hervorrufen, dass wir einmal oder wiederholt \(C\) über eine einzelne Dreiecksseite zu einer Ausbuchtung in das benachbarte Doppeldreieck hinüberziehen, von dem aus \(C\) dann aber gleich wieder zu jenem ersteren Doppeldreieck zurückkehren würde, oder aber dadurch, dass wir derartige Ausbuchtungen zum Verschwinden bringen\Fn{Man habe hier immer die \Go{de-fig-1-033}{Fig. 33}, \Go{de-f-I-109}{p. 109}, vor Augen, welche die Teilung \((2, 3, 7)\) zur Darstellung bringt.}. Da ist nun sofort evident, dass einmalige Ausführung oder Wegnahme einer solchen Ausbuchtung für \(\Pi(S, T)\) darauf hinaus kommt, dass wir an bestimmter Stelle einen der Factoren \NFolio{I}{454}(2) ein- oder ausschalten. Wir überblicken also das Resultat: \emph{Die gekennzeichneten stetigen Gestaltänderungen von \(C\) bedeuten für \(\Pi(S, T)\) identische Umformungen.}

Nun folgt aus dem Umstande, dass die Teilung \((2, 3, n)\) einen einfach zusammenhängenden Bereich bedeckt, der auch in der Functionentheorie ausgiebig zur Verwendung kommende bekannte Satz, dass sich \(C\) durch die hier erlaubten Umänderungen unter Festhaltung seines Anfangspunktes in einen solchen Weg \(C'\) umwandeln lässt, der sich aus einer Reihe von jenem Anfangspunkt entspringender und in bestimmter Folge zu durchlaufender „Schleifen“ zusammensetzt\Fn{Man vergl. z. B. \Name{Clebsch-Gordan}, \emph{Theorie der Abel'schen Functionen} (Leipzig, 1866) p. 82 u. f.}. Dabei verstehen wir unter einer Schleife einen Weg, der von jenem Anfangspunkte aus immer unter Meidung der Ecken \(a\), \(b\), \(c\) in die unmittelbare Nähe einer einzelnen, bestimmten unter diesen Ecken hinzieht, selbige ein oder mehrere Male in der einen oder anderen Richtung umkreist, um alsdann auf der schon durchlaufenen Bahn zum Anfangspunkte zurückzukehren. Man bemerke also, dass sich \(\Pi(S, T)=1\) durch identische Umformung der linken Seite auf die Form \(\pi_1(S, T)\cdot\pi_2(S, T)\cdots=1\) bringen lässt, wo sich nun die einzelnen Factoren links auf die einzelnen, \(C'\) zusammensetzenden Schleifen beziehen. Das einzelne dieser Producte \(\pi_\varkappa(S, T)\) hat jetzt auf Grund der Gestalt der bezüglichen Schleife selbst eine charakteristische Form; \(\pi_\varkappa\) wird sich nämlich offenbar aus drei Bestandteilen zusammensetzen: Erstlich einem Producte \(S^\alpha T^\beta\cdots S^\zeta T^\eta S^\vartheta\), dem Wege zum in Betracht kommenden Eckpunkte hin, alsdann folgt, je nach der Art der Ecke und der Anzahl und Richtung der Umkreisungen, einer der Factoren (3) in gewisser Potenz; den Schluss bildet, dem Rückwege entsprechend, das zu jenem ersten Product inverse \(S^{-\vartheta}T^{-\eta}S^{-\zeta}\cdots T^{-\beta}S^{-\alpha}\). Haben wir also etwa eine Ecke \(c\), so ist
\[\pi_\varkappa(S, T)=S^\alpha T^\beta\cdots S^\zeta T^\eta S^\vartheta\cdot S^{\nu n}\cdot S^{-\vartheta}T^{-\eta}S^{-\zeta}\cdots T^{-\beta}S^{-\alpha}.\]
Hier ist nun sofort evident, dass durch einmalige oder öfter wiederholte Herausnahme eines Factors (3) die Relation \(\pi_\varkappa(S, T)=1\) zu einer identischen umgestaltet werden kann. Damit ist aber unsere am Anfang des Paragraphen aufgestellte Behauptung in der That verificiert.

Bemerken wir zum Schluss noch, was man ja leicht überblicken wird, dass die gewonnenen Resultate auch für den Grenzfall \(n=\infty\), d. i. für die Modulgruppe \(\Gamma\), ihre Gültigkeit bewahren: \emph{Die erzeugenden Modulsubstitutionen \(S\), \(T\) genügen ausser \(T^2=1\), \((ST)^3=1\) nicht noch weiteren Relationen.} Desgleichen hat die Übertragung unserer Überlegungen \NFolio{I}{455}auch auf die übrigen im 3\textsuperscript{ten} Kapitel des vorigen Abschnitts besprochenen Dreiecksteilungen und zugehörigen Gruppen keinerlei Schwierigkeit, weil wir auch da immer mit Dreiecksteilungen zu thun haben, welche einen \emph{einfach zusammenhängenden} Bereich (das Innere des jeweiligen Orthogonalkreises bez. eine ganze complexe Ebene) \emph{einfach} überdecken.

\SecHead{\SecMark{1-2-9-s2}{§ 2. Der Dyck'sche Satz über Erzeugung der mit Gₙ holoedrisch isomorphen Gruppen}}{§ 2.}{Der Dyck'sche Satz über Erzeugung der mit \(G_{\{n\}}\) holoedrisch isomorphen Gruppen.}
Die Erzeugung aller Substitutionen \(V\) der \(G_{\{n\}}\) aus den beiden besonderen linearen Substitutionen \(S\) und \(T\) kommt jetzt auf Grund der gewonnenen Resultate einzig und allein auf eine Aufgabe der Combinatorik hinaus. Wir werden alle denkbaren Producte \(\Pi(S, T)\) bilden und immer unter denen, die durch identische Umformungen bez. Einschaltung von Factoren (3) \Go{de-1-2-9-s1}{§ 1} in einander überführbar sind, ein particuläres nach Willkür auswählen. \emph{So erhalten wir jede Operation \(V\) von \(G_{\{n\}}\) und jede nur \Sp{einmal}.} Ersteres ist sofort evident, denn die oft genannten Abänderungen des Productes \(\Pi(S, T)\) werden ja auf Grund von \Go{de-1-2-9-s1}{§ 1} die dargestellte Substitution \(V=\Pi(S, T)\) nicht modificieren. Würden nun aber noch zwei nicht in einander überführbare Producte \(\Pi_1\), \(\Pi_2\) ein und dieselbe Substitution \(V\) darstellen, so wäre \(\Pi_1(S, T)=\Pi_2(S, T)\). Versteht man alsdann unter \(\Pi_2^{-1}(S, T)\) das zu \(\Pi_2\) inverse Product, das also die Factoren von \(\Pi_2\) in entgegengesetzter Folge und mit entgegengesetzten Exponenten besitzt, so würden wir unter bezeichneten Umständen in \(\Pi_1(S, T)\cdot\Pi_2^{-1}(S, T)=1\) eine wesentlich neue Relation besitzen, was doch undenkbar ist.

Man prüfe nun noch einmal die gerade gezogenen Schlüsse und wird bemerken, dass wir dabei von der specifischen Bedeutung der \(S\), \(T\) als linearer Substitutionen einer Variabelen gänzlich abgesehen haben. Überall ist nur dies \Sp{Eine} für die Gültigkeit unserer Schlüsse vorauszusetzen, \emph{dass \(S\) und \(T\) gleichartige, allein den Relationen} (1) \Go{de-1-2-9-s1}{§ 1} \emph{genügende Operationen irgend welcher Art sind, die wiederholt und mit einander combiniert wieder Operationen derselben Art erzeugen.} Allein infolge dieser Voraussetzung über \(S\) und \(T\) werden die durch jene particulär gewählten Producte \(\Pi(S, T)\) definierten Operationen \(V\), wie wir ganz abstracter Weise schliessen, in ihrer Gesamtheit eine bestimmte Gruppe bilden, welche letztere mit unserer \(G_{\{n\}}\) identisch wird, wofern wir den Erzeugenden \(S\), \(T\) obige Bedeutung als bestimmte linear-gebrochene Substitutionen einer Variabelen wieder verleihen.

Wollen wir das nun, noch etwas anders gestaltet, in dem folgenden \NFolio{I}{456}Satze aussprechen, dessen Bedeutung für die Gruppentheorie übrigens eine ganz allgemeine ist: \emph{Zwei gleichartige Operationen \(S'\), \(T'\), die combiniert immer wieder Operationen derselben Art herstellen, die des ferneren den Relationen}
\[S'^n=1, \quad T'^2=1, \quad (S'T')^3=1, \tag{1}\]
\emph{darüber hinaus aber nicht noch wesentlich neuen genügen, sind die Erzeugenden einer mit \(G_{\{n\}}\) holoedrisch isomorphen Gruppe \(G'_{\{n\}}\).} Das hier zu Tage tretende Princip der Definition von Gruppen durch erzeugende Operationen, deren Bedeutung gar nicht specificiert ist, zwischen denen aber gewisse Relationen vorgeschrieben sind, ist nach dem Vorgang von \Name{Cayley}\Fn{Man sehe dessen Arbeit „\emph{The theory of groups}“ in Bd. 1 des American Journal of Mathematics (1878).} durch \Name{Dyck} für die Gruppentheorie des näheren dargelegt worden\Fn{Cf. \emph{Gruppentheoretische Studien}, Math. Ann. Bd. 20, p. 1 (1882).}. Insbesondere ist unser gerade gewonnener Satz für die Specialfälle \(n=2,\penalty300  3,\penalty300  4,\penalty300  5\) auch explicit an citierter Stelle von Hrn. \Name{Dyck} abgeleitet worden. Wollen wir also diesen Satz künftighin als den \emph{Dyck}'schen Satz bezeichnen.

Das besondere Interesse, welches diesen ersten Fällen \(n=2,\penalty300  3,\penalty300  4,\penalty300  5\) anhaftet, ist darin begründet, dass hier die aus \(S'\), \(T'\) entspringenden Gruppen endliche sind und bez. den Dieder-, Tetraeder-, Oktaeder- und Ikosaedertypus zeigen. Das muss man auch auf directem combinatorischen Wege einsehen können, wie wir hier für \(n=3\) thatsächlich ausführen wollen. Indem wir der Kürze halber die oberen Indices in der Bezeichnung der Operationen fortlassen, mögen uns irgend zwei gleichartige Operationen \(S\) und \(T\) gegeben sein, welche keinen anderen Relationen als
\[S^3=1, \quad T^2=1, \quad (ST)^3=1 \tag{2}\]
genügen. Die dritte Relation schreiben wir sogleich noch mit Hilfe der zweiten und ersten in die neuen Formen um
\[STSTS=T, \quad STS=TS^2T \tag{3}\]
und wollen nun die aus \(S\) und \(T\) zu erzeugende Gruppe \(G\) herstellen.

In \(G\) wird sicher die Operation \(R=S^{-1}TS=S^2TS\) auftreten, die als mit \(T\) gleichberechtigt von der Periode zwei ist. Dabei ist \(R\) von \(T\) verschieden; denn wäre \(S^2TS=T\), so hätten wir die Relation \(TS^2TS=1\). Auf Grund von (3) und (2) setzt man letztere Gleichung aber sofort in \(STS^{-1}=1\) um, welche sicher nicht bestehen kann, da linker Hand eine mit \(T\) gleichberechtigte und also von der Identität verschiedene Operation steht. Indem wir weiter \(RT\) bilden, \NFolio{I}{457}haben wir eine neue Operation der Periode zwei gewonnen; denn zufolge (3) und (2) ist
\[(RT)^2=S\cdot STSTS\cdot STST=S\cdot T\cdot STST=1.\]
Dementsprechend ist \(RT=(RT)^{-1}=T^{-1}R^{-1}=TR\), d. h. \(R\) und \(T\) sind mit einander vertauschbar. \emph{Es werden also die vier Operationen \(1\), \(R\), \(T\), \(RT\) für sich eine \(G_4\) bilden, die ersichtlich den Vierertypus besitzt.}

Die gewonnene \(G_4\) ist nun mit der Operation \(S\) vertauschbar. In der That wird \(T\) durch \(S\) in \(R\) transformiert, wie wir schon oben sahen. Weiter aber folgert man unter Anwendung von (3)
\[S^{-1}RST=S\cdot TS^2T=S^2TS=R,\]
so dass \(S^{-1}RS=RT\) wird. Durch Benutzung dieser schon gewonnenen Resultate folgt dann drittens
\[S^{-1}RTS=S^{-1}RS\cdot S^{-1}TS=RTR=T,\]
so dass wirklich \(S^{-1}G_4S=G_4\) und demnach auch \(S^{-2}G_4S^2=G_4\) zutrifft, was wir auch \(SG_4=G_4S\), \(S^2G_4=G_4S^2\) schreiben können.

Man bilde sich nun die Operationen:
\[\begin{array}{cccc} 1, & T, & R, & RT, \\ S, & TS, & RS, & RTS, \\ S^2, & TS^2, & RS^2, & RTS^2. \end{array}\]
Zufolge der gerade bewiesenen Gleichungen \(SG_4=G_4S, \cdots\) zeigt man sofort, \emph{dass dieselben eine Gruppe bilden.} Dabei können aber keine zwei der aufgeschriebenen zwölf Operationen identisch werden; \emph{unsere Gruppe muss vielmehr eine \(G_{12}\) der Ordnung zwölf sein}, da sie ja sowohl eine \(G_3\), als eine \(G_4\) in sich enthält. Aufs leichteste erkennt man nun weiter, dass \(G_{12}\) den Tetraedertypus besitzt, indem man die cyclischen Untergruppen der \(G_{12}\) studiert. Wir wollen dies hier ins einzelne nicht weiter ausführen.

\SecHead{\SecMark{1-2-9-s3}{§ 3. Nichtcyclische Untergruppen der Gq(q²-1)2 und Gq₍q₂₋₁₎, an denen sich eine Gq beteiligt}}{§ 3.}{Nichtcyclische Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) und \(G_{q(q^2-1)}\), an denen sich eine \(G_q\) beteiligt.}
Nach diesen vorbereitenden Entwicklungen kehren wir zu unserer Hauptaufgabe zurück, die in der \(G_{\frac{q(q^2-1)}{2}}\) enthaltenen nicht-cyclischen Untergruppen namhaft zu machen. Wir ziehen dabei zuvörderst die \((q+1)\) gleichberechtigten cyclischen \(G_q\) heran, um von ihnen aus unsere gewohnte Schlussweise zu beginnen. Als eine von \((q+1)\) \NFolio{I}{458}gleichberechtigten ist z. B. die aus der Substitution \(S\) entspringende \(G_q\) vertauschbar im ganzen mit \(\frac{q(q^2-1)}{2}:(q+1)=\frac{q(q-1)}{2}\) Operationen, die eine \(G_{\frac{q(q-1)}{2}}\) bilden. Wie wir schon oben erfuhren, sind dies die Operationen mit durch \(q\) teilbarem \(\gamma\):
\[\omega'\equiv\frac{\alpha\omega+\beta}{\alpha^{-1}}, \Mod{q}, \tag{1}\]
und wir werden demzufolge sehr leicht erkennen, welche cyclischen Untergruppen ausser der schon genannten \(G_q\) in der \(G_{\frac{q(q-1)}{2}}\) enthalten sind. Da haben wir zuvörderst die aus der Operation (1) \Go{de-f-I-429}{p. 429} zu erzeugende \(G_{\frac{q-1}{2}}\) damit aber auch die mit ihr gleichberechtigten Gruppen
\[G_{\frac{q-1}{2}}^{(\nu)}=S^{-\nu}G_{\frac{q-1}{2}}S^\nu, \quad \nu=0, 1, 2, \cdots, (q-1).\]
Keine zwei von diesen Gruppen können identisch sein; es wäre sonst \(G_{\frac{q-1}{2}}\) mit einer von der Identität verschiedenen Potenz von \(S\) und also auch mit \(S\) selbst vertauschbar, was nicht der Fall ist. \emph{Die Gruppe \(G_{\frac{q(q-1)}{2}}\) setzt sich sonach aus einer einzelnen \(G_q\) und gewissen \(q\) gleichberechtigten \(G_{\frac{q-1}{2}}\) zusammen}, welche Gruppen in der That gerade \(\frac{q(q-1)}{2}\) verschiedene Operationen liefern. Da aber nur \emph{eine} \(G_q\) in der \(G_{\frac{q(q-1)}{2}}\) enthalten ist, so schliessen wir sofort: \emph{Es giebt in der \(G_{\frac{q(q^2-1)}{2}}\) insgesamt gerade \((q+1)\) gleichberechtigte Untergruppen \(G_{\frac{q(q-1)}{2}}\) bezeichneter Structur.}

Hier reihen wir sogleich weitere nicht-cyclische Untergruppen an, die in den \(G_{\frac{q(q-1)}{2}}\) enthalten sind. In jeder \(G_{\frac{q-1}{2}}\) war \emph{eine} \(G_{\frac{q-1}{2\sigma}}\) enthalten für jeden Teiler \(\sigma\) von \(\frac{q-1}{2}\), der \(<\frac{q-1}{2}\) ist. \emph{Dementsprechend giebt es in jeder \(G_{\frac{q(q-1)}{2}}\) eine \(G_{\frac{q(q-1)}{2\sigma}}\), welche alle Substitutionen enthält:}
\[\omega'\equiv\frac{a^{\nu\sigma}\omega+\beta}{a^{-\nu\sigma}}, \Mod{q},\]
unter \(a\) wie auch früher eine primitive Wurzel von \(q\) verstanden. Aber man bemerkt leicht, dass es in der einzelnen \(G_{\frac{q(q-1)}{2}}\) hierüber hinaus \NFolio{I}{459}nicht noch weitere Untergruppen giebt, an denen sich die bezügliche \(G_q\) selbst beteiligt.

\emph{Hiermit sind nun überhaupt alle Untergruppen erschöpft, an denen sich Operationen der Periode \(q\) beteiligen.} Sollte nämlich die Operation \(S\) noch in einer von den nun erwähnten verschiedenen Untergruppe \(G\) von \(G_{\frac{q(q^2-1)}{2}}\) vorkommen, so müsste in \(G\) wenigstens \Sp{eine} Operation \(V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) mit nicht durch \(q\) teilbarem \(\gamma\) vorkommen; anderenfalls wäre ja \(G\) in der \(G_{\frac{q(q-1)}{2}}\) enthalten. Mit \(S\) und \(V\) ist in \(G\) auch \(S^{\frac{1-\alpha}{\gamma}}VS^{\frac{1-\delta}{\gamma}}\) enthalten, wobei wir wie üblich unter \(\frac{1-\alpha}{\gamma}\), \(\frac{1-\delta}{\gamma}\) diejenigen ganzen Zahlen meinen, die, mit \(\gamma\) multipliciert, mod. \(q\) bez. die Reste \(1-\alpha\), \(1-\delta\) geben. Aber es ist zufolge leichter Rechnung
\[S^{\frac{1-\alpha}{\gamma}}VS^{\frac{1-\delta}{\gamma}}\equiv\begin{pmatrix} 1, & 0 \\ \gamma, & 1 \end{pmatrix}, \Mod{q}.\]
Weiter finden sich mit der so gewonnenen Substitution in \(G\) auch
\[\left.\begin{aligned} \left(S^{\frac{1-\alpha}{\gamma}}VS^{\frac{1-\delta}{\gamma}}\right)^{-\frac{1}{\gamma}}&\equiv\begin{pmatrix} 1, & 0 \\ -1, & 1 \end{pmatrix} \\ S\left(S^{\frac{1-\alpha}{\gamma}}VS^{\frac{1-\delta}{\gamma}}\right)^{-\frac{1}{\gamma}}S&\equiv\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}=T \end{aligned}\right\} \Mod{q}.\]
Die Gruppe \(G\) enthält demnach \(S\) und \(T\) und ist also die Gesamtgruppe \(G_{\frac{q(q^2-1)}{2}}\) selbst.

Wir gedenken hier auch noch der homogenen Gruppen, welche obigen \(G_{\frac{q(q-1)}{2}}\) durch den hemiedrischen Isomorphismus zugewiesen sind. Es werden dies offenbar \(G_{q(q-1)}\) sein, und der oben besonders betrachteten \(G_{\frac{q(q-1)}{2}}\) entspricht speciell die \(G_{q(q-1)}\) der Operationen
\[\omega_1'\equiv\alpha\omega_1+\beta\omega_2, \quad \omega_2'\equiv\alpha^{-1}\omega_2, \Mod{q}.\]
Die Gruppe dieser Substitutionen benennt man anderweit als \emph{metacyclische Gruppe}\Fn{Man sehe die Note in „Ikos.“ p. 12.}. Wollen wir hier diesen Namen übernehmen und dann überhaupt unsere \((q+1)\) gleichberechtigten \(G_{q(q-1)}\) als die metacyclischen Untergruppen der homogenen \(G_{q(q^2-1)}\) bezeichnen. Entsprechend \NFolio{I}{460}sollen die nicht-homogenen \(G_{\frac{q(q-1)}{2}}\) als die \emph{halbmetacyclischen Untergruppen} der \(G_{\frac{q(q^2-1)}{2}}\) bezeichnet werden.

Die damit eingeführten Namen braucht man gelegentlich auch für die \(G_{\frac{q(q-1)}{\sigma}}\) resp. für die entsprechenden nicht-homogenen \(G_{\frac{q(q-1)}{2\sigma}}\). Da wir indessen künftig zumeist nur mit den \(G_{q(q-1)}\) bez. \(G_{\frac{q(q-1)}{2}}\) zu thun haben, so werden wir von dieser Erweiterung der eben eingeführten Bezeichnungsweise absehen.

\SecHead{\SecMark{1-2-9-s4}{§ 4. Die halbmetacyclischen Untergruppen bei beliebiger Stufenzahl n}}{§ 4.}{Die halbmetacyclischen Untergruppen bei beliebiger Stufenzahl \(n\).}
Die halbmetacyclischen \(G_{\frac{q(q-1)}{2}}\) führen zu den wichtigsten nicht-ausgezeichneten Congruenzgruppen \(q^{\text{ter}}\) Stufe, die überhaupt existieren, und wir werden späterhin auch die entsprechenden Congruenzgruppen bei zusammengesetzten Stufenzahlen gelegentlich gebrauchen müssen. Wollen wir also gleich hier die dazu erforderliche Untersuchung für beliebige Stufenzahl \(n=q^\nu q_1^{\nu_1}q_2^{\nu_2}\cdots\) einschalten.

Vorerst mögen einige, auch in der Zahlentheorie in Gebrauch befindliche Zeichen erklärt werden, die wir hier und späterhin gelegentlich benötigen. In üblicher Weise setzen wir:
\[\varphi(n)=n\left(1-\frac{1}{q}\right)\left(1-\frac{1}{q_1}\right)\cdots, \tag{1}\]
welches bekanntlich die Anzahl der zu \(n\) relativ primen Zahlclassen mod. \(n\) ist. Des weiteren aber schreiben wir:
\[\psi(n)=n\left(1+\frac{1}{q}\right)\left(1+\frac{1}{q_1}\right)\cdots, \tag{2}\]
so dass sich der Index der homogenen Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe \(2\mu(n)\) in der folgenden Weise darstellt:
\[2\mu(n)=n\varphi(n)\psi(n). \tag{3}\]

Betrachten wir nunmehr die nicht-homogene Substitution \(S\) modulo \(n\), so erkennt man sofort, dass \(S^n\) die niederste ihrer Potenzen ist, die mit 1 congruent ausfällt. Innerhalb der zur \(n^{\text{ten}}\) Stufe gehörenden \(G_{\mu(n)}\) ist sonach \(S\) die Erzeugende einer cyclischen Untergruppe \(G_n\) der Ordnung \(n\). Nun sei \(V\) eine mit dieser \(G_n\) vertauschbare Operation der \(G_{\mu(n)}\), so soll es gelten, die Gestalt dieser Substitution \(V\) in Erfahrung zu bringen. Die notwendige und hinreichende Bedingung, welcher \(V\) genügen muss, ist die, dass \(S\) durch \(V\) in irgend eine Substitution \(S^\nu\) der \(G_n\) transformiert wird: \(V^{-1}SV\equiv S^\nu, \Mod{n}\). \NFolio{I}{461}Wir rechnen diese Congruenz aus und spalten sie in üblicher Weise unter Aufnahme eines Factors \(e=\pm 1\) in die vier
\[1+\gamma\delta\equiv e, \quad 1-\gamma\delta\equiv e, \quad -\gamma^2\equiv 0, \quad \delta^2\equiv e\nu.\]
Indem wir \(n>4\) annehmen, folgt durch Addition der beiden ersten Congruenzen \(e=+1\), so dass sich diese Congruenzen sofort auf \(\gamma\delta\equiv 0\) kürzen. Multiplicieren wir die so gewonnene Congruenz mit \(\alpha\) und addieren zu derselben die dritte jener vier eben geschriebenen Congruenzen, nachdem wir sie mit \(\beta\) multiplicierten, so folgt
\[\gamma(\alpha\delta-\beta\gamma)\equiv\gamma\equiv 0.\]
Man bemerke überdies, dass die Bedingung \(\gamma\equiv 0\) für unsere Zwecke hinreichend ist, und dass somit alle Operationen
\[V(\omega)\equiv\frac{\alpha\omega+\beta}{\alpha^{-1}}, \Mod{n} \tag{4}\]
der \(G_{\mu(n)}\) mit \(G_n\) vertauschbar sind.

Um jetzt die Anzahl incongruenter Substitutionen (4) abzuzählen, berücksichtige man, dass \(\alpha\) hier nur der einen Bedingung zu genügen hat, gegen \(n\) relativ prim zu sein; \(\alpha\) ist also auf \(\varphi(n)\) Zahlclassen eingeschränkt, während \(\beta\) ganz beliebig bleibt. Indem immer noch ein gleichzeitiger Zeichenwechsel der Coefficienten von \(V\) ohne Änderung der Substitution \(V\) selbst vorgenommen werden kann, haben wir in der \(G_{\mu(n)}\) im ganzen \(\frac{1}{2}n\varphi(n)\) mit \(G_n\) vertauschbare Operationen. Daraus ziehen wir einerseits den Schluss, \emph{dass die Operationen} (4) \emph{in der \(G_{\mu(n)}\) eine Untergruppe \(G_{\frac{1}{2}n\varphi(n)}\) bilden}, des weiteren aber, \emph{dass es im ganzen \(\mu(n):\frac{1}{2}n\varphi(n)=\psi(n)\) gleichberechtigte cyclische \(G_n\) in der \(G_{\mu(n)}\) giebt.}

Was nun die Structur dieser \(G_{\frac{1}{2}n\varphi(n)}\) anlangt)\Sic{k071} die wir übrigens wieder als halbmetacyclische Untergruppen bezeichnen werden) so bemerkt man innerhalb derselben ausser der \(G_n\) leicht \(n\) gleichberechtigte \(G_{\frac{1}{2}\varphi(n)}\), welche die Verallgemeinerung der cyclischen \(G_{\frac{q-1}{2}}\) darstellen (übrigens aber keineswegs in allen Fällen cyclische Structur zeigen). Alle Operationen (4) mit einem von \(\pm 1\) verschiedenen \(\alpha\) gehören in die eine oder andere dieser \(G_{\frac{1}{2}\varphi(n)}\), so dass also jedenfalls nur die \emph{eine} \(G_n\) in der \(G_{\frac{1}{2}n\varphi(n)}\) enthalten ist, deren Operationen durch \(\alpha=1\) charakterisiert sind. Wollen wir daraus noch den Schluss ziehen: \emph{Es giebt in der} \NFolio{I}{462}\emph{\(G_{\mu(n)}\) im ganzen \(\psi(n)\) gleichberechtigte halbmetacyclische Untergruppen \(G_{\frac{1}{2}n\varphi(n)}\) der Ordnung \(\frac{1}{2}n\varphi(n)\).}

\SecHead{\SecMark{1-2-9-s5}{§ 5. Zerlegung der Fläche Fq(q²-1)2 in q-12 Polygonkränze}}{§ 5.}{Zerlegung der Fläche \(F_{\frac{q(q^2-1)}{2}}\) in \(\frac{q-1}{2}\) Polygonkränze\Fn{Vgl. das p. 438 in der Note gegebene Citat.}.}
Zur Primzahlstufe \(q\) zurückkehrend können wir uns jetzt an der Hand der halbmetacyclischen \(G_{\frac{q(q-1)}{2}}\) über die Gestalt der Fläche \(F_{\frac{q(q^2-1)}{2}}\) einen sehr bequemen Überblick verschaffen. Auf dieser Fläche liegen im ganzen \(\frac{q^2-1}{2}\) Punkte \(c\), jeder im Kreise umlagert von \(q\) Doppeldreiecken, die zusammengenommen ein Polygon von \(q\) Seiten bilden. Diese \(\frac{q^2-1}{2}\) Polygone überdecken unsere Fläche gerade einfach und vollständig; es ist dies ein erstes, verhältnismässig einfaches Bild, das wir uns von der Fläche machen wollen. Um einen einzelnen unter diesen Punkten \(c\) zu charakterisieren, gehen wir auf die \(q\) incongruenten Substitutionen zurück, welche zu den ihn umgebenden Doppeldreiecken gehören. Ist eine unter denselben \(V\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\), so sind sie alle durch \(VS^\nu\equiv\begin{pmatrix} \alpha, & \beta+\nu\alpha \\ \gamma, & \delta+\nu\gamma \end{pmatrix}\) dargestellt, wo \(\nu\) ein Restsystem mod. \(q\) durchlaufen soll. Da kann man also den einzelnen Punkt \(c\) etwa durch Angabe des Zahlenpaares \(\alpha\), \(\gamma\) charakterisieren, das den ersten und dritten Coefficienten in den bezüglichen Substitutionen \(VS^\nu\) abgiebt; wir werden geradezu vom Punkte \((\alpha, \gamma)\) sprechen und gewinnen solchergestalt alle Punkte \(c\), indem wir \(\alpha\) und \(\gamma\) ein System mod. \(q\) incongruenter Paare nicht zugleich durch \(q\) teilbarer Zahlen durchlaufen lassen und dabei immer \((\alpha, \gamma)\) und \((-\alpha, -\gamma)\) als nicht verschieden ansehen.

Nun haben wir schon oben (\Go{de-f-I-437}{p. 437}) gesehen, dass die einzelne \(G_q\) \(\frac{q-1}{2}\) Fixpunkte \(c\) besitzt. Dieselben sollen jetzt des näheren für die aus \(S\) entspringende \(G_q\) angegeben werden. Durch Ausübung der Substitution \(S\) geht das Doppeldreieck \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) in \(\begin{pmatrix} \alpha+\gamma, & \beta+\delta \\ \gamma, & \delta \end{pmatrix}\) und also der Punkt \((\alpha, \gamma)\) in \((\alpha+\gamma, \gamma)\) über. Soll also \((\alpha, \gamma)\) Fixpunkt von \(G_q\) sein, so muss \(\gamma\equiv 0, \Mod{q}\) sein, was in der That gerade \(\frac{q-1}{2}\) Punkte \(c\) giebt: \emph{Die Fixpunkte der aus \(S\) entspringenden \(G_q\) sind die folgenden Punkte \(c\):}
\[(1, 0), \quad (2, 0), \cdots, \left(\frac{q-1}{2}, 0\right). \tag{1}\]

\NFolio{I}{463}Die \(q\) Doppeldreiecke, welche den einzelnen Punkt \(c\) umgeben, denken wir uns jetzt, wie sie auf einander folgen, numeriert, und zwar soll, wofern \(V\) die Nummer 1 hat, \(VS\) die 2, \(VS^2\) die 3 etc. bekommen. Wenn wir also z. B. am Punkte \((\alpha, 0)\) das Dreieck \(\begin{pmatrix} \alpha, & 0 \\ 0, & \alpha^{-1} \end{pmatrix}\) als erstes rechnen, so wird \(\begin{pmatrix} \alpha, & \alpha \\ 0, & \alpha^{-1} \end{pmatrix}\) zweites, allgemein \(\begin{pmatrix} \alpha, & (\nu-1)\alpha \\ 0, & \alpha^{-1} \end{pmatrix}\) das \(\nu^{\text{te}}\) werden. Jetzt transformiert \(S\) das Dreieck
\[\begin{pmatrix} \alpha, & 0 \\ 0, & \alpha^{-1} \end{pmatrix}\text{ in }\begin{pmatrix} \alpha, & \alpha^{-1} \\ 0, & \alpha^{-1} \end{pmatrix}\equiv\begin{pmatrix} \alpha, & \alpha^{-2}\cdot\alpha \\ 0, & \alpha^{-1} \end{pmatrix};\]
d. h. das erste Dreieck wird durch \(S\) in das \((\alpha^{-2}+1)^{\text{te}}\) übergeführt. Für die \(\frac{q-1}{2}\) Punkte (1) durchläuft aber \(\alpha^{-2}\) gerade die \(\frac{q-1}{2}\) quadratischen Reste von \(q\). Wenn also hier der Ausdruck gestattet ist, Substitution \(S\) bedeute eine „Drehung“ jedesmal der \(q\) Doppeldreiecke um den einzelnen Fixpunkt \(c\)\Fn{Man vergesse hier nicht, dass eine der Transformationen unserer Fläche \(F_{\frac{q(q^2-1)}{2}}\) in sich bei höherem Geschlechte \(p\) sich nicht durch continuierliche Verschiebung der Fläche in sich bewerkstelligen lässt; das Wort „Drehung“ wird also im Texte nur in übertragenem Sinne gebraucht.}, \emph{so wird die Geschwindigkeit dieser Drehung für keine zwei unter den \(\frac{q-1}{2}\) Fixpunkten} (1) \emph{die nämliche sein.} Setzen wir vielmehr als Masseinheit die beim Punkte \((1, 0)\) stattfindende Geschwindigkeit an, so werden die Geschwindigkeiten bei den \(\frac{q-1}{2}\) Punkten (1) gerade durch die \(\frac{q-1}{2}\) ganzen Zahlen gemessen sein, \emph{welche die incongruenten quadratischen Reste der Primzahl \(q\) darstellen.}

Gehen wir nun von den \(q\) Doppeldreiecken \(VS^\nu\equiv\begin{pmatrix} \alpha, & \beta+\nu\alpha \\ \gamma, & \delta+\nu\gamma \end{pmatrix}\) zu den \(q\) nach aussen hin benachbarten Dreiecken \(VS^\nu T\equiv\begin{pmatrix} \beta+\nu\alpha, & -\alpha \\ \delta+\nu\gamma, & -\gamma \end{pmatrix}\), so werden keine zwei derselben ihre Ecke \(c\) gemeinsam haben. Wir kommen vielmehr solchergestalt zu \(q\) neuen Punkten \((\beta+\nu\alpha, \delta+\nu\gamma)\), welche ersichtlich mit ihren aus je \(q\) Doppeldreiecken bestehenden Polygonen das innere Polygon um \((\alpha, \gamma)\) rings umschliessen. In \Go{de-fig-1-090}{Fig. 90} (\Go{de-f-I-464}{p. 464}) ist solches für den Specialfall \(q=7\) dargestellt, vermöge dessen man sich leicht auch im allgemeinen Fall die Verhältnisse veranschaulicht. Wollen wir den Kranz der \((q+1)\) Polygone, der sich solchergestalt um den Punkt \((\alpha, \gamma)\) symmetrisch anordnet, kurz als einen \emph{Polygonkranz} \NFolio{I}{464}bezeichnen und insbesondere die um die \(\frac{q-1}{2}\) Punkte (1) gelegenen Polygonkränze dieser Art in Rücksicht ziehen. Um das Polygon mit dem Mittelpunkt \((\alpha, 0)\) lagern sich rings die \(q\) Polygone mit den Mittelpunkten \((0,\penalty300  \alpha^{-1}),\penalty300  (1,\penalty300  \alpha^{-1}),\penalty300  \cdots,\penalty300  (q-1,\penalty300  \alpha^{-1})\). Man sieht also: Zu den \(\frac{q-1}{2}\) unter (1) genannten Punkten \(c\) gehören ebensoviele Polygonkränze, \emph{von denen keine zwei ein Polygon gemeinsam haben.} Da es aber nicht mehr als \(\frac{q^2-1}{2}\) Polygone zu je \(q\) Doppeldreiecken giebt, so werden jene \(\frac{q-1}{2}\) Polygonkränze gerade alle \(\frac{q(q^2-1)}{2}\) Doppeldreiecke der Fläche \(F_{\frac{q(q^2-1)}{2}}\) erschöpfen. \emph{Wir können demgemäss den \((q+1)\) gleichberechtigten \(G_q\) entsprechend die ganze Dreiecksteilung der Fläche \(F_{\frac{q(q^2-1)}{2}}\) auf \((q+1)\) verschiedene Arten aus \(\frac{q-1}{2}\) Polygonkränzen in bezeichneter Weise aufbauen.}

\Figure{1-090}{Fig.~90.}
Gedenken wir endlich noch der cyclischen \(G_{\frac{q-1}{2}}\), die in der zur betrachteten \(G_q\) gehörenden \(G_{\frac{q(q^2-1)}{2}}\)\Sic{k072} enthalten sind. Die Operation \(V(\omega)\equiv\frac{a\omega+\beta}{a^{-1}}\) (unter \(a\) eine Primitivwurzel von \(q\) verstanden) transformiert zufolge leichter Rechnung den Punkt \((\alpha, 0)\) in \((a\alpha, 0)\). Wir \NFolio{I}{465}schliessen sofort: \emph{Bei Ausführung der Operationen einer der \(q\) hier in Betracht kommenden \(G_{\frac{q-1}{2}}\) permutieren sich die \(\frac{q-1}{2}\) Punkte} (1) \emph{unter einander und zwar cyclisch.} Eine sehr anschauliche geometrische Deutung dieses Satzes gewinnen wir baldigst, nachdem wir noch näher die Beziehung der \(\frac{q(q+1)}{2}\) gleichberechtigten \(G_{\frac{q-1}{2}}\) zu den \(\frac{d\cdot q(q+1)}{2}\) Symmetrielinien der Fläche \(F_{\frac{q(q^2-1)}{2}}\) der Discussion unterworfen haben, was im übernächsten Paragraphen geschehen soll.

Man veranschauliche sich die besprochenen geometrischen Verhältnisse insbesondere in den Specialfällen \(q=5, 7\). Für den ersteren ist \Go{de-fig-1-030}{Fig. 30}, \Go{de-f-I-105}{p. 105} oder auch deren stereographische Projection auf die Kugeloberfläche \Go{de-fig-1-031}{Fig. 31}, \Go{de-f-I-106}{p. 106} heranzuziehen, wo man nun in der That mühelos den ganzen Complex der sechzig Doppeldreiecke in zwei Polygonkränze unserer Art zerlegt (und zwar auf sechs verschiedene Weisen). Für den Fall \(q=7\) ist bereits soeben in \Go{de-fig-1-090}{Fig. 90} ein einzelner Polygonkranz mitgeteilt; aus drei solchen wird sich die ganze Fläche \(F_{168}\) aufbauen.

\SecHead{\SecMark{1-2-9-s6}{§ 6. Die in der Gq(q²-1)2 enthaltenen Untergruppen vom Diedertypus}}{§ 6.}{Die in der \(G_{\frac{q(q^2-1)}{2}}\) enthaltenen Untergruppen vom Diedertypus.}
Indem wir jetzt zu den übrigen cyclischen Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) vorgehen, zeigt sich auch an dieser Stelle die völlige Analogie der \(G_{\frac{q-1}{2}}\) mit den \(G_{\frac{q+1}{2}}\). Wir können diese zweierlei Gruppen geradezu zusammenfassend als die \(\frac{q(q\mp 1)}{2}\) gleichberechtigten \(G_{\frac{q\pm 1}{2}}\) bezeichnen und wollen dann unsere folgenden Überlegungen sowohl auf das obere, wie das untere Zeichen einzeln beziehen.

Da die einzelne \(G_{\frac{q\pm 1}{2}}\) eine unter \(\frac{q(q\mp 1)}{2}\) gleichberechtigten Untergruppen ist, so wird sie insgesamt mit
\[\frac{q(q^2-1)}{2}:\frac{q(q\mp 1)}{2}=q\pm 1\]
Operationen der \(G_{\frac{q(q^2-1)}{2}}\) vertauschbar sein, die alsdann eine \(G_{q\pm 1}\) bilden. Aus \Go{de-1-2-8-s4}{§ 4} des vorigen Kapitels (\Go{de-f-I-428}{p. 428} u. f.) kennen wir als Beispiel einer \(G_{q-1}\) diejenige der Operationen:
\NFolio{I}{466}\[v^\nu(\omega)\equiv\frac{a^\nu\omega}{a^{-\nu}}, \quad v_2v^\nu(\omega)\equiv\frac{-a^{-\nu}}{a^\nu\omega}, \Mod{q}, \tag{1}\]
während wir entsprechend das Beispiel einer \(G_{q+1}\) unter imaginärer Gestalt angeben (cf. \Go{de-f-I-432}{p. 432} u. f.):
\[w^\nu(\xi)\equiv\frac{j^\nu\xi}{j^{-\nu}}, \quad w_2w^\nu(\xi)\equiv\frac{\mathsf{B}j^\nu}{\overline{\mathsf{B}}j^{-\nu}\cdot\xi}, \Mod{q}. \tag{2}\]
Erinnern wir daneben an die auch im vorigen Kapitel schon benutzten Congruenzen:
\[v_2v^\nu v_2\equiv v^{-\nu}, \quad w_2w^\nu w_2\equiv w^{-\nu}, \Mod{q}. \tag{3}\]

Die einzelne der so gewonnenen Untergruppen \(G_{q\pm 1}\) enthält, wie man sieht, neben einer cyclischen \(G_{\frac{q\pm 1}{2}}\) nur noch \(\frac{q\pm 1}{2}\) Operationen der Periode zwei. Das ist aber gerade der Typus der Diedergruppen (cf. „Ikos.“ p. 10 u. f.); wir werden also sagen: \emph{Es giebt in der \(G_{\frac{q(q^2-1)}{2}}\) \(\frac{q(q+1)}{2}\) gleichberechtigte Diedergruppen \(G_{q-1}\), sowie \(\frac{q(q-1)}{2}\) ebensolche Gruppen \(G_{q+1}\).}

Von den Zahlen \(\frac{q\pm 1}{2}\) ist die eine gerade, die andere ungerade, und dementsprechend ist die gegenseitige Stellung der Operationen der Periode zwei in der Diedergruppe \(G_{q-1}\) eine ganz andere als in der \(G_{q+1}\). In der \(G_{q\pm 1}\) mit ungeradem \(\frac{q\pm 1}{2}\) giebt es überhaupt nur \(\frac{q\pm 1}{2}\) Operationen der Periode zwei, die sicher innerhalb der Gesamtgruppe, aber auch schon innerhalb der Diedergruppe \(G_{q\pm 1}\) gleichberechtigt sind. In der \(G_{q\pm 1}\) mit geradem \(\frac{q\pm 1}{2}\) ist zuvörderst eine innerhalb eben dieser \(G_{q\pm 1}\) ausgezeichnete Operation der Periode zwei enthalten, die von der cyclischen \(G_{\frac{q\pm 1}{2}}\) geliefert wird; des weiteren aber finden sich noch zwei Systeme von je \(\frac{q\pm 1}{4}\) gleichberechtigten Operationen der Periode zwei, welche beide wohl innerhalb der Gesamtgruppe, aber keineswegs innerhalb der \(G_{q\pm 1}\) gleichberechtigt sind. Es sind das sehr bekannte Sätze über die Structur der Diedergruppe. Da sie indessen an vorhin citierter Stelle („Ikos.“ p. 10 u. f.) geometrisch auf Grund der diedrischen Kugelteilung abgeleitet sind, so mag es gestattet sein, hier noch einen abstracten Beweis derselben einzuschalten.

Aus (3) folgt sofort \(v^{-\nu}v_2v^\nu\equiv v_2v^{2\nu}\). Ist nun \(\frac{q-1}{2}\) ungerade, so durchläuft \(2\nu\) mit \(\nu\) ein Restsystem mod. \(\frac{q-1}{2}\), und es wird \(v_2\) demnach vermöge der \(\frac{q-1}{2}\) Operationen \(v^\nu\) gerade in sämtliche Operationen \(v_2v^\nu\) \NFolio{I}{467}transformiert. Ist andrerseits \(\frac{q-1}{2}\) gerade, so wird die Operation der Periode zwei \(v^{\frac{q-1}{4}}\) durch alle \((q-1)\) Operationen (1), wie wir ja schon von früher her (\Go{de-f-I-430}{p. 430}) wissen, in sich transformiert. Die beiden Reihen zu je \(\frac{q-1}{4}\) gleichberechtigten Operationen sind dann:
\[\begin{array}{lllll} v_2, & v_2v^2, & v_2v^4, & \cdots, & v_2v^{\frac{q-5}{2}}, \\ v_2v, & v_2v^3, & v_2v^5, & \cdots, & v_2v^{\frac{q-3}{2}}. \end{array} \tag{4}\]
Da ist es nun nicht möglich, dass \(v_2v^\nu\) innerhalb der \(G_{q-1}\) mit mehr als \(\frac{q-1}{4}\) Operationen gleichberechtigt ist, weil sie in der That mit den vier eine \(G_4\) bildenden Operationen
\[1, \quad v^{\frac{q-1}{4}}, \quad v_2v^\nu, \quad v_2v^\nu v^{\frac{q-1}{4}} \tag{5}\]
vertauschbar ist\Fn{Wir brauchen kaum zu betonen, dass sich für die Operationen \(w\) die Entwicklung genau so gestaltet.}.~---

Die beschriebenen Verhältnisse haben nun ihre wichtigen Folgen, falls wir jetzt auch auf die Untergruppen Bezug nehmen wollen, die sich in der einzelnen Diedergruppe \(G_{q\pm 1}\) vorfinden mögen. Verstehen wir unter \(\tau\) irgend einen Teiler von \(\frac{q\pm 1}{2}\), der indessen jetzt der Beschränkung \(\tau<\frac{q\pm 1}{4}\) unterliegen soll\Fn{Der für das eine der beiden Zeichen eintretende Teiler \(\tau=\frac{q\pm 1}{4}\) verlangt besondere Untersuchung, die in \Go{de-1-2-9-s8}{§ 8} folgt.}, so giebt es in der einzelnen cyclischen \(G_{\frac{q\pm 1}{2}}\), wie wir wissen, \Sp{eine} cyclische \(G_{\frac{q\pm 1}{2\tau}}\), die ausgezeichnet in der bezüglichen Diedergruppe \(G_{q\pm 1}\) enthalten ist. \(G_{\frac{q\pm 1}{2\tau}}\) wird also insbesondere mit der einzelnen Operation der Periode zwei \(v_2v^\nu\) (bez. \(w_2w^\nu\)) vertauschbar sein und giebt demnach, mit ihr combiniert, eine \(G_{\frac{q\pm 1}{\tau}}\), welche man sofort wieder als Diedergruppe erkennt. In der \(G_{q-1}\) der Operationen (1) finden sich dergestalt im ganzen \(\tau\) Gruppen \(G_{\frac{q-1}{\tau}}\) dieser Art mit den Substitutionen:
\[\begin{gathered} v^\tau, \quad v^{2\tau}, \quad v^{3\tau}, \quad \cdots, \quad v^{\frac{q-1}{2\tau}\cdot\tau}\equiv 1, \\ v_2v^{\mu+\tau}, \quad v_2v^{\mu+2\tau}, \quad v_2v^{\mu+3\tau}, \quad \cdots, \quad v_2v^{\mu+\frac{q-1}{2\tau}\cdot\tau}\equiv v_2v^\mu, \end{gathered} \tag{6}\] \NFolio{I}{468}wobei \(\mu\) eine Zahl aus der Reihe \(\mu=1,\penalty300  2,\penalty300  \cdots,\penalty300  \tau\) sein soll. Wir wollen hier sogleich entscheiden, ob diese \(\tau\) Gruppen \(G_{\frac{q-1}{\tau}}\) in der \(G_{\frac{q(q^2-1)}{2}}\) gleichberechtigt sind oder nicht. Sollen wir eine derselben in eine andere transformieren, so wird dabei offenbar die cyclische \(G_{\frac{q-1}{2\tau}}\) der in der ersten Reihe (6) stehenden Operationen in sich übergehen müssen; dann dürfen wir aber nur die Operationen (1) zur Transformation anwenden, denn diese allein sind mit jener \(G_{\frac{q-1}{2\tau}}\) vertauschbar. Zwei unserer \(\tau\) Gruppen \(G_{\frac{q-1}{\tau}}\), die innerhalb der Gesamtheit gleichberechtigt sind, sind dies daher auch schon innerhalb der \(G_{q-1}\). Hier ist nun sogleich offenbar: Ist \(\tau\) eine ungerade Zahl, so gehören die Operationen der zweiten Reihe (6) zur Hälfte in die erste, zur Hälfte in die zweite Reihe (4); da sind also alle \(\tau\) \(G_{\frac{q-1}{\tau}}\) in einander transformierbar. Ist dagegen \(\tau\) gerade, so sind die Operationen der zweiten Reihe (6) entweder nur in der ersten oder nur in der zweiten Reihe (4) enthalten; dann also haben wir \Sp{zwei} unter einander nicht gleichberechtigte Systeme von je \(\frac{\tau}{2}\) gleichberechtigten \(G_{\frac{q-1}{\tau}}\).

Indem wir sofort überblicken, dass für die Operationen \(w\) genau entsprechende Überlegungen stattfinden, ziehen wir sogleich die gesamten \(\frac{q(q\mp 1)}{2}\) \(G_{q\pm 1}\) in Betracht. Offenbar haben wir das Resultat namhaft zu machen: \emph{Für jeden ungeraden Teiler \(\tau<\frac{q\pm 1}{4}\) von \(\frac{q\pm 1}{2}\) giebt es in der \(G_{\frac{q(q^2-1)}{2}}\) im ganzen \(\frac{\tau\cdot q(q\mp 1)}{2}\) gleichberechtigte Untergruppen \(G_{\frac{q\pm 1}{\tau}}\) vom Diedertypus; für jeden geraden Teiler \(\tau<\frac{q\pm 1}{4}\) von \(\frac{q\pm 1}{2}\) haben wir indes zwei Systeme von je \(\frac{\tau q(q\mp 1)}{4}\) gleichberechtigten Diedergruppen \(G_{\frac{q\pm 1}{\tau}}\), welche beide aber unter einander nicht gleichberechtigt sind.}

\SecHead{\SecMark{1-2-9-s7}{§ 7. Zusammensetzung der Polygonkränze zur Fläche Fq(q²-1)2}}{§ 7.}{Zusammensetzung der Polygonkränze zur Fläche \(F_{\frac{q(q^2-1)}{2}}\).}
An die soeben gewonnenen Diedergruppen \(G_{q-1}\) schliessen wir jetzt einige geometrische Entwicklungen, welche uns insonderheit ein \NFolio{I}{469}sehr übersichtliches Bild der Fläche \(F_{\frac{q(q^2-1)}{2}}\) liefern werden. Es zeigte sich seiner Zeit, dass die Spiegelung \(A\) gerade nur mit den \((q-1)\) unter (1) \Go{de-f-I-466}{p. 466} stehenden Operationen erster Art vertauschbar war. Die \(\frac{q(q+1)}{2}\) in der erweiterten \(\overline{G}_{q(q^2-1)}\) vorgefundenen Spiegelungen sind solcherweise den \(\frac{q(q+1)}{2}\) gleichberechtigten Diedergruppen \(G_{q-1}\) eindeutig zugeordnet, was wir nun geometrisch in übersichtlichster Weise durch Rückgang auf die \(\frac{d\cdot q(q+1)}{2}\) Symmetrielinien der \(F_{\frac{q(q^2-1)}{2}}\) deuten. Wir verfolgen hier, der Kürze wegen, nur den einfachsten Fall \(d=1\), für welchen die \(\frac{q(q+1)}{2}\) Symmetrielinien in dem Sinne eindeutig den \(\frac{q(q+1)}{2}\) \(G_{q-1}\) zugewiesen sind, \emph{dass die einzelne Symmetrielinie durch die \((q-1)\) Operationen der bezüglichen \(G_{q-1}\) und durch keine weiteren in sich übergeführt wird.} Dabei tritt denn der Diedertypus der \(G_{q-1}\) aufs deutlichste zu Tage: Den Substitutionen der in der \(G_{q-1}\) enthaltenen cyclischen \(G_{\frac{q-1}{2}}\) entsprechen solche Transformationen der Symmetrielinie in sich, welche, die Symmetrielinie für sich betrachtet, durch continuierliche Verschiebungen derselben in sich bewerkstelligt werden können (cf. \Go{de-fig-1-089}{Fig. 89}, \Go{de-f-I-377}{p. 377}). Den \(\frac{q-1}{2}\) Operationen der Periode zwei aber kommen solche Transformationen der Symmetrielinie in sich zu, welche wir im entsprechenden Sinne als Umklappungen derselben jedesmal um zwei auf ihr diametral gelegene Punkte \(a\) bezeichnen werden. Auch für den Umstand, dass bei geradem \(\frac{q-1}{2}\) die gemeinten Operationen der Periode zwei in zwei verschiedene, nicht gleichberechtigte Classen zerfallen, wird man aufs leichteste durch blossen Anblick der soeben genannten Figur die geometrische Interpretation auffinden.

Auf Grund der inzwischen für die cyclischen \(G_{\frac{q-1}{2}}\) gewonnenen Resultate können wir jetzt die geometrischen Betrachtungen des vorletzten Paragraphen in wichtiger Weise ergänzen. Dort zerlegten wir der einzelnen \(G_{\frac{q(q-1)}{2}}\) entsprechend die ganze Fläche \(F_{\frac{q(q-1)}{2}}\)\Sic{k073} in \(\frac{q-1}{2}\) Polygonkränze, welche für die damals besonders betrachtete \(G_{\frac{q(q-1)}{2}}\) die Mittelpunkte \((\alpha, 0)\) hatten. Indem wir an dieser Gruppe \(G_{\frac{q(q-1)}{2}}\) \NFolio{I}{470}der Operationen \(\omega'\equiv\frac{\alpha\omega+\beta}{\delta}\) auch hier noch festhalten, sind es nun gerade die \(q\) durch den Mittelpunkt \((1, 0)\) des ersten Polygonkranzes ziehenden Symmetrielinien, welche den \(q\) in der \(G_{\frac{q(q-1)}{2}}\) enthaltenen cyclischen Untergruppen \(G_{\frac{q-1}{2}}\) in soeben bezeichnetem Sinne zugewiesen sind; in der That sahen wir schon oben (\Go{de-f-I-449}{p. 449}), dass zu der das Ausgangs-Doppeldreieck halbierenden Symmetrielinie die \(G_{\frac{q-1}{2}}\) der Operationen \(v^\nu(\omega)\equiv\frac{a^\nu\omega}{a^{-\nu}}\) gehört. Erinnern wir uns ferner noch, dass durch die Operationen der in der \(G_{\frac{q(q-1)}{2}}\) enthaltenen Gruppen \(G_{\frac{q-1}{2}}\) die \(\frac{q-1}{2}\) Mittelpunkte \((\alpha, 0)\) der Polygonkränze unter einander cyclisch permutiert wurden, so entspringt unter Rücksichtnahme auf die inzwischen erkannte geometrische Bedeutung der \(G_{\frac{q-1}{2}}\) nachfolgender Satz: \emph{Die \(q\) hier in Rede stehenden Symmetrielinien haben nicht nur in \((1, 0)\) einen ihnen allen gemeinsamen Schnittpunkt, sondern sie ziehen alle auch durch \((2,\penalty300  0),\penalty300  (3,\penalty300  0),\penalty300  \cdots,\penalty300  \left(\frac{q-1}{2},\penalty300  0\right)\), während über diese \(\frac{q-1}{2}\) allen gemeinsamen Schnittpunkte hinaus keine zwei derselben sich sonst noch treffen.}

Umgekehrt aber folgern wir hieraus: \emph{Längs der einzelnen dieser Symmetrielinien erscheinen die \(\frac{q-1}{2}\) Polygonkränze, welche wir im vorletzten Paragraphen um die Mittelpunkte \((\alpha, 0)\) anordneten, gleichsam wie \(\frac{q-1}{2}\) auf eine geschlossene Kette gereihte Glieder.} Wir gewinnen auf diese Weise eine sehr lebendige Vorstellung von der Gestalt der \(F_{\frac{q(q^2-1)}{2}}\), zumal wenn wir die Entwicklungen von \Go{de-f-I-463}{p. 463} u. f. hinzunehmen, und man versäume nicht, auch hier wiederum die für die Specialfälle \(q=5, 7\) früher mitgeteilten Figuren zur besonderen Veranschaulichung des gerade gewonnenen Satzes zu verwerten. Da sich übrigens im allgemeinen Falle die \(F_{\frac{q(q^2-1)}{2}}\) auf \((q+1)\) verschiedene Weisen in je \(\frac{q-1}{2}\) Polygonkränze spalten lässt, und andererseits durch den einzelnen Mittelpunkt \((\alpha, \gamma)\) im ganzen \(q\) Symmetrielinien hindurchziehen, so wird sich die gekennzeichnete Anordnung der \(F_{\frac{q(q^2-1)}{2}}\) in eine Kette von Polygonkränzen im ganzen auf \(q(q+1)\) verschiedene Weisen bewerkstelligen lassen. Die einzelne der \(\frac{q(q+1)}{2}\) Symmetrielinien \NFolio{I}{471}wird also immer bei zwei verschiedenen unter diesen \(q(q+1)\) Anordnungen zur Verwendung kommen. In der That liegen ja auch auf der einzelnen Symmetrielinie \((q-1)\) Punkte \(c\), von denen die Hälfte bei der einen, die andere Hälfte bei der anderen für diese Symmetrielinie in Betracht kommenden Anordnung die Mittelpunkte der Polygonkränze liefert.

\SecHead{\SecMark{1-2-9-s8}{§ 8. Die in der Gq(q²-1)2 enthaltenen Vierergruppen}}{§ 8.}{Die in der \(G_{\frac{q(q^2-1)}{2}}\) enthaltenen Vierergruppen.}
Unter den beiden Zahlen \((q\pm 1)\) ist \(q-\left(\frac{-1}{q}\right)\) die durch 4 teilbare, und also haben wir innerhalb der Diedergruppen \(G_{q-\left(\frac{-1}{q}\right)}\) eine ausgezeichnete Substitution der Periode zwei, die wir jetzt kurz \(V_2\) nennen, sowie zwei Systeme von je \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) gleichberechtigten Substitutionen der Periode zwei. Ist \(V_2'\) irgend eine der letzteren Substitutionen\Fn{Es erscheint zweckmässig, hier die Periode der einzelnen Substitutionen \(V\) als unteren Index an \(V\) anzuhängen.}, so sind \(V_2\) und \(V_2'\) mit einander vertauschbar und also ist \(V_2V_2'\) wieder eine Substitution der Periode zwei, \(V_2''\), die sich natürlich gleichfalls in der gerade vorliegenden \(G_{q-\left(\frac{-1}{q}\right)}\) vorfindet. Infolge der Congruenz \(V_2V_2'\equiv V_2'', \Mod{q}\) bemerkt man aufs leichteste, dass die vier Operationen
\[1, \quad V_2, \quad V_2', \quad V_2'' \tag{1}\]
für sich eine Untergruppe \(G_4\) der \(G_{\frac{q(q^2-1)}{2}}\) bilden, die ersichtlich den \emph{Vierertypus} besitzt\Fn{Cf. „Ikos.“ p. 12 u. f.}. Auf der anderen Seite kann \(V_2\) jedenfalls nur mit einer solchen Operation der Periode zwei eine Vierergruppe erzeugen, mit der sie vertauschbar ist; das sind nun aber, wie wir schon aus vorigem Kapitel wissen, gerade nur die in der \(G_{q-\left(\frac{-1}{q}\right)}\) enthaltenen Substitutionen der Periode zwei, und wir werden also auf dem bezeichneten Wege zur Kenntnis \emph{aller} in der \(G_{\frac{q(q^2-1)}{2}}\) enthaltenen Vierergruppen gelangen.

Beachte man weiter, dass es offenbar innerhalb der einzelnen \(G_{q-\left(\frac{-1}{q}\right)}\) im ganzen \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) Vierergruppen giebt, an denen sich \(V_2\) beteiligt. \NFolio{I}{472}Werden dieselben zunächst innerhalb der \(G_{q-\left(\frac{-1}{q}\right)}\) alle mit einander gleichberechtigt sein oder nicht? Um hier vorerst die Voraussetzung \(\left(\frac{-1}{q}\right)=+1\) zu machen, so sind innerhalb der \(G_{q-\left(\frac{-1}{q}\right)}\) ganz offenbar alle \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) Gruppen \(G_4\) gleichberechtigt, wenn \(V_2'\) und \(V_2''\) nicht der nämlichen Horizontalreihe (4) \Go{de-f-I-467}{p. 467} angehören; sie zerfallen indessen in zwei Systeme von je \(\frac{1}{8}\left[q-\left(\frac{-1}{q}\right)\right]\) gleichberechtigten \(G_4\), wenn \(V_2'\), \(V_2''\) entweder beide in der ersten oder beide in der zweiten Horizontalreihe (4) \Go{de-f-I-467}{p. 467} stehen. Dieses Resultat kleidet sich nun in überaus einfache Form durch Rückgang auf die beiden Congruenzen:
\[V_2\equiv v^{\frac{q-\left(\frac{-1}{q}\right)}{4}}, \quad V_2''\equiv V_2'v^{\frac{q-\left(\frac{-1}{q}\right)}{4}}, \Mod{q}.\]
Wir sprechen das Resultat gleich auch für den Fall \(\left(\frac{-1}{q}\right)=-1\) aus (wo wir zur Begründung statt der \(v\) die \(w\) würden in Betracht ziehen müssen): \emph{Der erste der beiden unterschiedenen Fälle tritt für ungerades \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) ein, d. i. für Primzahlen der Form \(q=8h\pm 3\), der zweite bei geradem \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\), d. i. für Primzahlen der Form \(q=8h\pm 1\).}

Machen wir für den letzteren Fall, einer sogleich zu ziehenden Folgerung wegen, hier noch auf die Diedergruppe \(G_8\) aufmerksam, welche die Substitutionen umfasst:
\[\begin{gathered} 1, \quad v^{\frac{q-\left(\frac{-1}{q}\right)}{8}}, \quad V_2\equiv v^{\frac{q-\left(\frac{-1}{q}\right)}{4}}, \quad v^{-\frac{q-\left(\frac{-1}{q}\right)}{8}}, \\ V_2', \quad V_2'v^{\frac{q-\left(\frac{-1}{q}\right)}{8}}, \quad V_2'V_2\equiv V_2'', \quad V_2'v^{-\frac{q-\left(\frac{-1}{q}\right)}{8}}. \end{gathered}\text{\Sic{k074}}\]
In dieser \(G_8\) ist die \(G_4\) der Operationen (1) ausgezeichnet enthalten, was man festhalten wolle.

Jetzt sind zwar in der einzelnen \(G_{q-\left(\frac{-1}{q}\right)}\) im ganzen \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) verschiedene \(G_4\) bezeichneter Art enthalten. Wenn wir aber die gesamten \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\) gleichberechtigten \(G_{q-\left(\frac{-1}{q}\right)}\) in Betracht ziehen, \NFolio{I}{473}so finden wir keineswegs \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\cdot\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]=\frac{q(q^2-1)}{8}\) verschiedene \(G_4\), vielmehr im ganzen nur \(\frac{q(q^2-1)}{24}\). In der That werden wir ja z. B. zur \(G_4\) der Operationen (1) ein zweites Mal von derjenigen \(G_{q-\left(\frac{-1}{q}\right)}\) aus geführt, welche \(V_2'\) ausgezeichnet enthält, und endlich ein drittes Mal von der \(G_{q-\left(\frac{-1}{q}\right)}\) aus, welche \(V_2''\) in dieser Weise enthält. Dass übrigens diese \(\frac{q(q^2-1)}{24}\) \(G_4\) für \(q=8h\pm 3\) alle gleichberechtigt sind, ist nach den obigen Entwicklungen sofort offenbar. Nur für den anderen Fall \(q=8h\pm 1\) haben wir noch darüber zu entscheiden, ob wir da zwei unterschiedene Systeme von je \(\frac{q(q^2-1)}{48}\) gleichberechtigten \(G_4\) haben, oder ob beide Systeme, in der Gesamtgruppe \(G_{\frac{q(q^2-1)}{2}}\) betrachtet, gleichberechtigt werden. Hier ziehen wir den Gesichtspunkt heran, der sich an gleicher Stelle auch schon bei der speciellen Untersuchung der zu \(q=7\) gehörenden \(G_{168}\) als nützlich erwies. Wäre der letztgenannte Fall der zutreffende, so wäre die einzelne \(G_4\) als eine unter \(\frac{q(q^2-1)}{24}\) gleichberechtigten nur mit den \emph{zwölf} Operationen einer \(G_{12}\) vertauschbar; diese \(G_{12}\) müsste dann die \(G_8\) der unter (2) stehenden Operationen als Untergruppe in sich enthalten, was widersprechend ist. Nach alledem haben wir das Hauptresultat: \emph{Es giebt in der \(G_{\frac{q(q^2-1)}{2}}\) der modulo \(q\) incongruenten Substitutionen \(\frac{q(q^2-1)}{24}\) Vierergruppen \(G_4\); dieselben sind im Falle \(q=8h\pm 3\) unter einander gleichberechtigt, während sie sich für Primzahlen \(q=8h\pm 1\) in zwei unter einander nicht gleichberechtigte Systeme von je \(\frac{q(q^2-1)}{48}\) gleichberechtigten \(G_4\) zerlegen.}

Hier noch zwei zusätzliche Bemerkungen über die gewonnenen Vierergruppen.

\emph{Erstlich betonen wir nochmals ausdrücklich, dass es in der \(G_{\frac{q(q^2-1)}{2}}\) ausser den gefundenen \(\frac{q(q^2-1)}{24}\) \(G_4\) nicht noch weitere Untergruppen \(G_4\) vom Vierertypus giebt.} Wir sahen nämlich schon, dass sich die einzelne Substitution der Periode zwei im ganzen an \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) Vierergruppen beteiligt. Indem wir diese Zahl mit der Anzahl \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\) aller in \NFolio{I}{474}\(G_{\frac{q(q^2-1)}{2}}\) enthaltenen Operationen der Periode zwei multiplicieren, erhalten wir offenbar die dreifache Anzahl aller in \(G_{\frac{q(q^2-1)}{2}}\) enthaltenen Vierergruppen. Die Zahl der letzteren ist demnach wirklich \(\frac{q(q^2-1)}{24}\).

Des ferneren wollen wir entscheiden, ob vielleicht die für \(q=8h\pm 1\) eintretenden beiden Systeme von je \(\frac{q(q^2-1)}{48}\) gleichberechtigten \(G_4\), die doch in der \(G_{\frac{q(q^2-1)}{2}}\) nicht gleichberechtigt waren, dieses vielleicht in der erweiterten \(\overline{G}_{q(q^2-1)}\) sind\Fn{Die über Erweiterungsfähigkeit durch Operationen zweiter Art, über Gleichberechtigung der Untergruppen innerhalb der \(\overline{G}_{q(q^2-1)}\) u. s. w. hier und in den folgenden Paragraphen mitgeteilten Entwicklungen beruhen auf anderweit nicht veröffentlichten Untersuchungen des \Sp{Herausgebers}. Diese Angaben sind hier und in der Folge übrigens immer nur durchaus beiläufig gemacht; in der That sollte ja auch eine erschöpfende Zerlegung der \(\overline{G}_{q(q^2-1)}\) hier keineswegs angestrebt werden.}. \emph{Sicher wird das für \(q=8h+1\) nicht der Fall sein}; denn da werden uns die Vierergruppen von den Diedergruppen \(G_{q-1}\) geliefert, welche den Spiegelungen der \(\overline{G}_{q(q^2-1)}\) eindeutig zugeordnet waren. Wir werden also für eine vorgelegte \(G_4\) sofort (und zwar noch auf drei Weisen) eine Spiegelung ausfindig machen, welche mit den Operationen der \(G_4\) einzeln und also mit der \(G_4\) selbst vertauschbar ist. Haben wir also in der \(G_{\frac{q(q^2-1)}{2}}\) bereits
\[24=\frac{q(q^2-1)}{2}:\frac{q(q^2-1)}{48}\]
mit \(G_4\) vertauschbare Operationen\Fn{Die wir im folgenden Paragraphen sogleich näher untersuchen.}, so werden wir durch Combination derselben mit der eben gemeinten Spiegelung im ganzen 48 mit der \(G_4\) vertauschbare Operationen der \(\overline{G}_{q(q^2-1)}\) gewinnen. Mehr kann es nicht geben, da doch \(G_4\) bereits in der \(G_{\frac{q(q^2-1)}{2}}\) eine von \(\frac{q(q^2-1)}{48}\) gleichberechtigten Untergruppen ist. \emph{Bezeichnete \(48\) Operationen werden sonach eine erweiterte \(\overline{G}_{48}\) bilden, und wir sehen, dass die einzelne \(G_4\) auch in der \(\overline{G}_{q(q^2-1)}\) nur eine unter \(\frac{q(q^2-1)}{48}\) gleichberechtigten Gruppen ist.}

Demgegenüber zeigt sich, \emph{dass für \(q=8h-1\) beide Systeme von Vierergruppen innerhalb der \(\overline{G}_{q(q^2-1)}\) mit einander gleichberechtigt} \NFolio{I}{475}\emph{sind.} Existierte nämlich auch nun irgend eine Operation \(\overline{V}\), die eine vorgelegte \(G_4\) in sich transformiert, so würde aus \(G_4\) und dieser \(\overline{V}\) eine \(\overline{G}_8\) entspringen, deren vier Operationen \(\overline{V}\) notwendig Spiegelungen wären. In der That giebt es zufolge des ersten Satzes \Go{de-f-I-446}{p. 446}, der hier bei \(q=8h-1\) offenbar Anwendung gestattet, für keine in unserer \(G_4\) enthaltene \(V_2\) eine zugehörige \(\sqrt{V_2}\). Mit \(\overline{G}_8\) würde dann weiter eine gleichberechtigte \(\overline{G}_8'\) existieren, die insbesondere die Spiegelung \(A\) enthielte, und da bemerke man, dass die drei Operationen \(V_2\), \(V_2'\), \(V_2''\) dieser \(\overline{G}_8'\) durch \(A\) entweder einzeln in sich transformiert werden, oder dass dies doch wenigstens von einer unter ihnen gelten muss, während alsdann die beiden anderen durch \(A\) permutiert werden. Prüfen wir diese beiden Fälle nach einander. Die mit \(A\) vertauschbaren Operationen der Periode zwei sind gegenwärtig diejenigen der Form \(\omega'\equiv\frac{-a^\nu}{a^\nu\omega}\)\Sic{k075}. Es müssten demnach im ersteren unserer beiden Fälle
\[V_2(\omega)\equiv\frac{-a^\nu}{a^{-\nu}\omega}, \quad V_2'(\omega)\equiv\frac{-a^{\nu'}}{a^{-\nu'}\omega}, \quad V_2''(\omega)\equiv\frac{-a^{\nu''}}{a^{-\nu''}\omega}\]
die drei Operationen der Periode zwei unserer \(G_4\) sein. Dann aber wäre
\[V_2V_2'(\omega)\equiv\frac{a^{\nu-\nu'}\omega}{a^{\nu'-\nu}},\]
was gegen \(V_2V_2'\equiv V_2''\) offenbar streitet. Im anderen Falle käme\Fn{Wir fanden schon \Go{de-f-I-436}{p. 436}, dass die Operationen der Periode zwei \(\alpha+\delta\equiv 0\) haben.}
\[\begin{gathered} V_2(\omega)\equiv\frac{-a^\nu}{a^{-\nu}\omega}, \quad V_2'(\omega)\equiv\frac{\alpha\omega+\beta}{\gamma\omega-\alpha}, \quad V_2''(\omega)\equiv\frac{\alpha\omega-\beta}{-\gamma\omega-\alpha}, \\ V_2(\omega)\equiv V_2'V_2''(\omega)\equiv\frac{(\alpha^2-\beta\gamma)\omega-2\alpha\beta}{2\alpha\gamma\omega+(\alpha^2-\beta\gamma)}\equiv\frac{-a^\nu}{a^{-\nu}\omega}. \end{gathered}\]
Hier müssten also die drei Zahlen \(\alpha\), \(\beta\), \(\gamma\) zugleich den beiden Bedingungen \(\alpha^2+\beta\gamma\equiv-1\), \(\alpha^2-\beta\gamma\equiv 0\) genügen, was ersichtlich
\[(2\alpha)^2\equiv-2, \Mod{q}\]
zur Folge hat. Letztere Congruenz ist indessen nicht möglich, da \((-2)\) Nichtrest jeder Primzahl der Form \(q=8h-1\) ist. \emph{\(G_4\) ist sonach auch in der Gesamtgruppe \(\overline{G}_{q(q^2-1)}\) nur mit \(24\) Operationen (erster Art) vertauschbar und also innerhalb der \(\overline{G}_{q(q^2-1)}\) eine von \(\frac{q(q^2-1)}{24}\) gleichberechtigten \(G_4\)}, wie wir das ja zeigen wollten.

\NFolio{I}{476}\SecHead{\SecMark{1-2-9-s9}{§ 9. Die Untergruppen der Gq(q²-1)2 vom Tetraeder- und Oktaedertypus}}{§ 9.}{Die Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) vom Tetraeder- und Oktaedertypus.}
Für Primzahlstufen \(q\) der Form \(q=8h\pm 3\) ist die einzelne Vierergruppe \(G_4\) eine unter \(\frac{q(q^2-1)}{24}\) gleichberechtigten Gruppen; sie ist demnach vertauschbar mit zwölf Operationen der \(G_{\frac{q(q^2-1)}{2}}\), die innerhalb derselben eine \(G_{12}\) bilden. Für Primzahlstufen \(q\) der Form \(q=8h\pm 1\) ist die einzelne \(G_4\) eine unter \(\frac{q(q^2-1)}{24}\)\Sic{k076} gleichberechtigten Untergruppen; sie ist also vertauschbar mit 24 Operationen der \(G_{\frac{q(q^2-1)}{2}}\), die eine \(G_{24}\) bilden. Wir behaupten: \emph{Jene \(G_{12}\) besitzt den Tetraeder-, diese \(G_{24}\) den Oktaedertypus.}

Seien nämlich wieder 1, \(V_2\), \(V_2'\), \(V_2''\) die Operationen der \(G_4\), so wird, wenn wir es etwa vorerst mit einer \(G_{12}\) zu thun haben, selbige bekanntlich wenigstens eine Untergruppe \(G_3\) besitzen, welche aus der Operation \(V_3\) der Periode drei entspringen möge. Transformieren wir \(G_4\) vermöge dieser \(V_3\), so werden dabei die Substitutionen \(V_2\), \(V_2'\), \(V_2''\) entweder einzeln in sich transformiert, oder diese drei Operationen permutieren sich cyclisch. Von diesen beiden Möglichkeiten trifft nun die letztere zu\Fn{Der ersteren hier nicht in Betracht kommenden Möglichkeit entspricht, allgemein zu reden, eine \(G_{12}\) mit drei gleichberechtigten cyclischen \(G_6\) und einer ausgezeichneten cyclischen \(G_3\), die den \(G_6\) gemeinsam ist. Ausser dieser \(G_{12}\) und der Tetraedergruppe giebt es keine andere \(G_{12}\) mit ausgezeichnet in ihr enthaltener Vierergruppe.}; freilich wird \(V_2\), im Falle \(q-\left(\frac{-1}{q}\right)\) auch durch 3 teilbar ist, durch diejenigen beiden Operationen der Periode drei in sich transformiert, welche mit \(V_2\) derselben cyclischen \(G_{\frac{q-\left(\frac{-1}{q}\right)}{2}}\) angehören; aber diese Operationen werden dann jedenfalls nicht auch noch \(V_2'\) und \(V_2''\) in sich transformieren, wie man aus den früheren, die \(G_{\frac{q-\left(\frac{-1}{q}\right)}{2}}\) betreffenden Sätzen leicht schliesst. Wir setzen demnach an:
\[V_3^{-1}V_2V_3\equiv V_2', \quad V_3^{-1}V_2'V_3\equiv V_2'', \quad V_3^{-1}V_2''V_3\equiv V_2. \tag{1}\]
Mit \(V_3\) und \(V_2\) wird nun auch \(V_3V_2\) der \(G_{12}\) angehören, und zwar ist diese Operation \(V_3V_2\) von der Periode drei. Wir können nämlich schreiben \((V_3V_2)^3=V_3V_2V_3^{-1}\cdot V_3^{-1}V_2V_3\cdot V_2\), was auf Grund von (1) \NFolio{I}{477}soviel wie \(V_2''V_2'V_2\) d. h. die Identität ist. \(V_3\) und \(V_2\) sind also zwei Operationen, die den Bedingungen genügen:
\[V_3^3\equiv 1, \quad V_2^2\equiv 1, \quad (V_3V_2)^3\equiv 1, \Mod{q};\]
unsere \(G_{12}\), die aus \(V_3\) und \(V_2\) erzeugt wird, ist sonach zufolge des Dyck'schen Satzes eine Tetraedergruppe.

Haben wir zweitens im Falle \(q=8h\pm 1\) mit einer \(G_{24}\) zu thun, so schliessen wir zuvörderst genau so, wie oben. Die \(G_{24}\) wird eine \(G_3\) besitzen und hat demnach eine \(G_{12}\) vom Tetraedertypus als Untergruppe in sich. Hierüber hinaus fanden wir schon im vorigen Paragraphen, dass die \(G_4\) mit den Operationen einer Diedergruppe \(G_8\) vertauschbar ist, die wir nun:
\[\begin{array}{cccc} 1, & V_4, & V_4^2\equiv V_2, & V_4^{-1}, \\ V_2', & V_4V_2', & V_2V_2', & V_4^{-1}V_2' \end{array}\]
schreiben wollen. Solcher Diedergruppen giebt es den drei Operationen \(V_2\), \(V_2'\), \(V_2''\) entsprechend im ganzen drei, und sie liefern die zwölf Operationen, welche die \(G_{24}\) noch ausser denen der \(G_{12}\) enthält. Das sind denn ersichtlich sechs Operationen der Periode vier \(V_4^{\pm 1}\), \(V_4'^{\pm 1}\), \(V_4''^{\pm 1}\), sowie sechs neue Operationen der Periode zwei \(V_4V_2'\), \(V_4^{-1}V_2'\equiv V_4V_2''\), u. s. w.; man zeigt nämlich mühelos, dass irgend zwei der drei in Rede stehenden \(G_8\) ausser den \(V_2\), \(V_2'\), \(V_2''\) keine Operationen der Periode zwei gemeinsam haben können.

Dieses ist nun alles in Übereinstimmung mit bekannten Verhältnissen der Oktaedergruppe. Dass unsere \(G_{24}\) aber wirklich den Oktaedertypus besitzt, zeigen wir wieder auf Grund des Dyck'schen Satzes. In der \(G_{24}\) finden sich acht Substitutionen der Periode drei, die ja schon in der \(G_{12}\) enthalten sind. Combinieren wir dieselben mit der einzelnen Operation \(V_4\), so erhalten wir acht verschiedene der \(G_{24}\), aber nicht schon der \(G_{12}\) angehörige Operationen; unter denselben müssen sich also wenigstens zwei von der Periode zwei befinden. Sei in diesem Sinne etwa \(V_3'V_4\equiv V_2'''\) dieser Periode angehörig, so haben wir umgekehrt in \(V_4V_2'''\) eine Substitution der Periode drei. Nun sind, wie man aufs leichteste zeigt, \(V_4\) und \(V_2'''\) Erzeugende unserer \(G_{24}\); da jene aber den Bedingungen
\[V_4^4\equiv 1, \quad V_2'''^2\equiv 1, \quad (V_4V_2''')^3\equiv 1, \Mod{q}\]
genügen, so haben wir in der \(G_{24}\) thatsächlich eine Oktaedergruppe.

Jetzt haben wir nur noch auf die bekannte Thatsache zurückzugehen, dass sowohl die Oktaedergruppe, wie auch die Tetraedergruppe nur \emph{eine} Vierergruppe ausgezeichnet enthält, um auf Grund des vorigen Paragraphen sofort das Resultat auszusprechen: \emph{Für Primzahlstufen \(q\)} \NFolio{I}{478}\emph{der Form \(q=8h\pm 3\) giebt es in der \(G_{\frac{q(q^2-1)}{2}}\) im ganzen \(\frac{q(q^2-1)}{24}\) gleichberechtigte Untergruppen \(G_{12}\) vom Tetraedertypus. Für Primzahlstufen \(q\) der Form \(q=8h\pm 1\) giebt es in der \(G_{\frac{q(q^2-1)}{2}}\) zwei unter einander nicht gleichberechtigte Systeme von je \(\frac{q(q^2-1)}{48}\) gleichberechtigten Oktaedergruppen \(G_{24}\).} Da aber in jeder Oktaedergruppe eine Tetraedergruppe ausgezeichnet enthalten ist, so kommt weiter: \emph{Es giebt für \(q=8h\pm 1\) in der \(G_{\frac{q(q^2-1)}{2}}\) zwei Systeme von je \(\frac{q(q^2-1)}{48}\) Tetraedergruppen \(G_{12}\).} Des weiteren aber zieht man mühelos noch diese Folgerungen aus den bezüglichen Sätzen des vorigen Paragraphen: \emph{Im Falle \(q=8h+1\) sind die \(G_{24}\) der Erweiterung durch Operationen zweiter Art der \(\overline{G}_{q(q^2-1)}\) fähig; wir haben da in letzterer Gruppe zwei Systeme von je \(\frac{q(q^2-1)}{48}\) gleichberechtigten \(\overline{G}_{48}\), die beide aber auch innerhalb der \(\overline{G}_{q(q^2-1)}\) nicht gleichberechtigt sind. Im Gegensatz dazu werden für \(q=8h-1\) die zweimal \(\frac{q(q^2-1)}{48}\) Oktaedergruppen \(G_{24}\) innerhalb der \(\overline{G}_{q(q^2-1)}\) \Sp{alle} mit einander gleichberechtigt und lassen dementsprechend eine Erweiterung durch Operationen zweiter Art der \(\overline{G}_{q(q^2-1)}\) \Sp{nicht} zu. Diese letzteren Sätze übertragen sich ohne weiteres auch auf die in den \(G_{24}\) enthaltenen \(G_{12}\).}~---

Wenn wir bislang überall von der einzelnen Gruppe auf diejenige Gruppe weiter schlossen, in welcher jene erstere ausgezeichnet enthalten ist, so wolle man jetzt bemerken, dass uns diese Art zu schliessen zur Kenntnis weiterer Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) nicht mehr hinzuführen vermag: Die halbmetacyclischen \(G_{\frac{q(q^2-1)}{2}}\)\Sic{k077}, die Diedergruppen \(G_{q\pm 1}\), endlich die eben gefundenen Oktaedergruppen \(G_{24}\), resp. die Tetraedergruppen \(G_{12}\) (für \(q=8h\pm 3\)) sind durchgehends nur noch mit ihren eigenen Substitutionen vertauschbar. Weitere Untergruppen der hiermit aufgezählten Typen kann es nun aber auch in der \(G_{\frac{q(q^2-1)}{2}}\) nicht mehr geben; denn jede Diedergruppe enthält eine cyclische ausgezeichnet, und letztere haben wir alle zur Aufstellung von Diedergruppen verwertet; eine Oktaedergruppe enthält eine Vierergruppe ausgezeichnet, und wieder sind diese \(G_4\) alle zur Verwendung gekommen u. s. w. Soll es bei dieser Sachlage noch weitere Untergruppen in der \(G_{\frac{q(q^2-1)}{2}}\) geben, so müssen dieselben von der Art sein, \NFolio{I}{479}dass sie keine Untergruppe der bis jetzt vorgekommenen Typen ausgezeichnet enthalten. Solcher Anforderung genügt unter den uns von früher her bekannten Gruppen die Ikosaedergruppe, und wirklich werden wir nun sehen, dass es in gewissen Fällen Untergruppen \(G_{60}\) vom Ikosaedertypus in der \(G_{\frac{q(q^2-1)}{2}}\) giebt.

\SecHead{\SecMark{1-2-9-s10}{§ 10. Aufstellung und Abzählung der in der Gq(q²-1)2 enthaltenen Untergruppen vom Ikosaedertypus}}{§ 10.}{Aufstellung und Abzählung der in der \(G_{\frac{q(q^2-1)}{2}}\) enthaltenen Untergruppen vom Ikosaedertypus.}
Soll die \(G_{\frac{q(q^2-1)}{2}}\) eine Untergruppe vom Ikosaedertypus enthalten, so muss ihre Ordnung \(\frac{q(q^2-1)}{2}\) durch 60 teilbar sein; unsere hier folgenden Entwicklungen gelten also jedenfalls nur für Primzahlen \(q\) der Form \(q=10h\pm 1\). In beiden Fällen ergiebt in der That der Dyck'sche Satz die Existenz von Ikosaedergruppen \(G_{60}\). Betrachten wir zuvörderst \(q=10h+1\), so giebt es in der aus \(v(\omega)\equiv\frac{a\omega}{a^{-1}}\) erzeugten \(G_{\frac{q-1}{2}}\) vier Operationen der Periode fünf, von denen wir eine durch \(V_5(\omega)\equiv\frac{a^\sigma\omega}{a^{-\sigma}}\) bezeichnen wollen. Wir combinieren dieselbe mit der Operation \(V_2(\omega)\equiv\frac{\alpha\omega+\beta}{\gamma\omega-\alpha}\) der Periode zwei, die wir so gewählt denken, dass
\[V_5V_2(\omega)\equiv\frac{a^\sigma\alpha\omega+a^\sigma\beta}{a^{-\sigma}\gamma\omega-a^{-\sigma}\alpha}, \Mod{q}\]
der Periode drei angehört. Zu dem Zwecke setze man unter Fixierung des Vorzeichens von \(\alpha\), \(\beta\), \(\gamma\):
\[\alpha(a^\sigma-a^{-\sigma})\equiv 1, \quad -\beta\gamma(a^\sigma-a^{-\sigma})^2\equiv a^{2\sigma}-1+a^{-2\sigma}, \Mod{q},\]
wobei wir ausdrücklich noch darauf aufmerksam machen, dass die rechte Seite der letzten Congruenz bei der hier vorliegenden Bedeutung von \(a^\sigma\) nicht durch \(q\) teilbar sein kann. Die an \(V_2\) gestellte Forderung ergiebt ersichtlich für \(\alpha\) einen ganz bestimmten Wert, während das Product \(\beta\gamma\) nur gehalten ist, mod. \(q\) mit einer gewissen von 0 verschiedenen Zahl congruent zu sein. Demgemäss giebt es \((q-1)\) verschiedene \(V_2\) der geforderten Art, und indem wir berücksichtigen, dass es in der \(G_{\frac{q(q^2-1)}{2}}\) für gegenwärtigen Fall \(2q(q+1)\) Operationen der Periode fünf giebt, merken wir uns als erstes Resultat an: \emph{Es giebt} \NFolio{I}{480}\emph{für \(q=10h+1\) in der \(G_{\frac{q(q^2-1)}{2}}\) insgesamt \(2q(q^2-1)\) Paare von Operationen \(V_5\), \(V_2\), die der Bedingung:}
\[V_5^5\equiv 1, \quad V_2^2\equiv 1, \quad (V_5V_2)^3\equiv 1, \Mod{q} \tag{1}\]
\emph{genügen.}

Genau derselbe Satz gilt nun auch für \(q=10h-1\). Da werden wir
\[V_5(\xi)\equiv\frac{j^\tau\xi}{j^{-\tau}}, \quad V_2(\xi)\equiv\frac{\mathsf{A}\xi+\mathsf{B}}{\overline{\mathsf{B}}\xi-\mathsf{A}}\]
schreiben müssen und genügen dann der Forderung \((V_5V_2)^3\equiv 1\) durch solche Werte von \(\mathsf{A}\), \(\mathsf{B}\), welche die Bedingungen befriedigen:
\[\mathsf{A}(j^\tau-j^{-\tau})\equiv 1, \quad \mathsf{B}\overline{\mathsf{B}}\equiv\mathsf{B}^{q+1}\equiv-(\mathsf{A}^2+1), \Mod{q}.\]
Hier ist wieder \(\mathsf{A}\) fest bestimmt und, wie man sieht, thatsächlich als „rein imaginäre Zahl“, wobei dann auch wieder \((\mathsf{A}^2+1)\) infolge der Bedeutung von \(j^\tau\), als einer zum Exponenten 5 bez. 10 gehörigen Zahl, notwendig relativ prim gegen \(q\) ist. Des ferneren hat die Congruenz \(\mathsf{B}^{q+1}\equiv-(\mathsf{A}^2+1)\) im ganzen gerade \((q+1)\) incongruente Wurzeln; genügt derselben nämlich \(\mathsf{B}_0\), so thun das Gleiche \(\mathsf{B}_0,\penalty300  \mathsf{B}_0j,\penalty300  \mathsf{B}_0j^2,\penalty300  \cdots,\penalty300  \mathsf{B}_0j^q\); und es muss überdies jede weitere Wurzel \(\mathsf{B}_0'\) in \(\frac{\mathsf{B}_0'}{\mathsf{B}_0}\) eine Wurzel der Congruenz \(\left(\frac{\mathsf{B}_0'}{\mathsf{B}_0}\right)^{q+1}\equiv 1\) geben, weshalb \(\mathsf{B}_0'\) notwendig die Form \(\mathsf{B}_0j^\nu\) hat\Fn{Dass aber thatsächlich wenigstens eine Wurzel \(\mathsf{B}_0\) eintritt, sieht man so: Man erhebe alle \((q^2-1)\) incongruenten, von Null verschiedenen complexen Zahlen \((m+n\varepsilon)\) auf die \((q+1)^{\text{te}}\) Potenz. Wir erhalten dabei lauter reelle Zahlen, aber keine mehr als \((q+1)\) Mal. Da es aber nur \((q-1)\) incongruente durch \(q\) nicht teilbare reelle Zahlen mod. \(q\) giebt, so kommt hierbei thatsächlich \emph{jede} der letzteren als \((q+1)^{\text{te}}\) Potenz gewisser complexer Zahlen vor.}. Jetzt giebt es somit für die festgewählte Operation \(V_5\) im ganzen \((q+1)\) unserer Forderung genügende Operationen \(V_2\). Da aber im gegenwärtigen Falle \(2q(q-1)\) verschiedene \(V_5\) in der \(G_{\frac{q(q^2-1)}{2}}\) enthalten sind, \emph{so haben wir wirklich auch für \(q=10h-1\) im ganzen \(2q(q^2-1)\) der Bedingung} (1) \emph{genügende Substitutionenpaare \(V_5\), \(V_2\).}

Jene \(2q(q^2-1)\) Substitutionenpaare erzeugen nun ebenso viele \(G_{60}\) vom Ikosaedertypus\Fn{Man könnte hier vielleicht noch den Nachweis fordern, dass zwischen \(V_5\), \(V_2\) ausser den Relationen (1) nicht noch weitere bestehen. Sollte letzteres der Fall sein, so würde vielleicht nicht die \(G_{60}\) selbst, vielmehr nur eine Untergruppe derselben erzeugt werden. Ersichtlich könnte letztere nur von der Ordnung 30 sein, aber eine \(G_{30}\) giebt es bekanntlich in der Ikosaedergruppe \(G_{60}\) nicht.}, und wir erhalten auf diese Weise sicher \NFolio{I}{481}die Gesamtheit der in der \(G_{\frac{q(q^2-1)}{2}}\) enthaltenen Ikosaedergruppen. Aber dieselben sind keineswegs alle von einander verschieden, und um in diesem Betracht die Abzählung der verschiedenen \(G_{60}\) unserer Art durchzuführen, müssen wir vorab erst noch untersuchen, aus wieviel solchen ihr angehörigen Paaren \(V_5\), \(V_2\) die einzelne Ikosaedergruppe hergestellt werden kann. Betrachten wir die \(G_{60}\) der mod. 5 incongruenten Substitutionen, welche ja den Ikosaedertypus besitzt, so ist z. B.
\[S^\nu(\omega)\equiv\omega+\nu, \Mod{5}\]
mit einem gegen 5 primen \(\nu\) eine ihrer \(V_5\). Man berechnet aufs leichteste, dass gerade nur die fünf Operationen:
\[V_2(\omega)\equiv\frac{\alpha\omega-(\alpha^2+1)\nu}{\nu^{-1}-\alpha}, \Mod{5}\text{\Sic{k078}}\]
mit willkürlich bleibendem \(\alpha\) der Bedingung \((V_5V_2)^3\equiv 1\) genügen. Da es aber 24 Operationen der Periode fünf in der \(G_{60}\) giebt, so lassen sich in letzterer Gruppe im ganzen \(24\cdot 5=120\) Paare \(V_5\), \(V_2\) ausfindig machen, die \((V_5V_2)^3\equiv 1\) befriedigen. Indem wir also oben jede \(G_{60}\) 120 Male herstellten, entspringt als Resultat: \emph{In der \(G_{\frac{q(q^2-1)}{2}}\) giebt es, wofern \(q=10h\pm 1\) ist, im ganzen \(\frac{q(q^2-1)}{60}\) Untergruppen \(G_{60}\) vom Ikosaedertypus.}

Wir werden nun leicht darüber entscheiden, ob diese \(\frac{q(q^2-1)}{60}\) Untergruppen \(G_{60}\) alle unter einander gleichberechtigt sind oder sich in mehrere Systeme gleichberechtigter \(G_{60}\) spalten. Jedenfalls ist die einzelne \(G_{60}\) mit \(60\cdot\nu\) Operationen der \(G_{\frac{q(q^2-1)}{2}}\) vertauschbar, wo \(\nu\) eine noch nicht näher bekannte \emph{ganze} Zahl ist. Jene \(G_{60}\) ist sonach eine unter \(\frac{q(q^2-1)}{120\cdot\nu}\) gleichberechtigten Untergruppen, woraus schon hervorgeht, dass jedenfalls nicht alle \(\frac{q(q^2-1)}{60}\) Ikosaedergruppen innerhalb der Gesamtgruppe gleichberechtigt sein können.

Sei jetzt zunächst \(q=8h'\pm 3\), so beachten wir, dass jede \(G_{60}\) fünf Tetraedergruppen \(G_{12}\) besitzt. Wir gewinnen also in den \(\frac{q(q^2-1)}{120\cdot\nu}\) \(G_{60}\) insgesamt \(\frac{5q(q^2-1)}{120\cdot\nu}\) solche \(G_{12}\), und indem sich die einzelne derselben immer an \(\mu\) verschiedenen \(G_{60}\) beteiligt, finden sich insgesamt \(\frac{5q(q^2-1)}{120\mu\nu}\) gleichberechtigte \(G_{12}\). Nach \Go{de-1-2-9-s9}{§ 9} ist aber diese Anzahl mit \(\frac{q(q^2-1)}{24}\) identisch, so dass \(\mu\nu=1\) und also \(\mu=\nu=1\) ist. Daher der Satz: \NFolio{I}{482}\emph{Für \(q=10h\pm 1=8h'\pm 3\) giebt es in der \(G_{\frac{q(q^2-1)}{2}}\) im ganzen zwei unter einander nicht gleichberechtigte Systeme von je \(\frac{q(q^2-1)}{120}\) gleichberechtigten Untergruppen \(G_{60}\) vom Ikosaedertypus; die einzelne Tetraedergruppe \(G_{12}\) beteiligt sich dabei immer an zwei Untergruppen \(G_{60}\), deren eine dem einen, deren andere dem zweiten jener beiden Systeme angehört.}

Im Falle \(q=8h\pm 1\) hatten wir zwei Systeme von je \(\frac{q(q^2-1)}{48}\) gleichberechtigten \(G_{12}\). Da folgert man dann, \(\mu\) und \(\nu\) in der eben gebrauchten Bedeutung beibehaltend, sofort \(\mu\nu=2\), was die doppelte Möglichkeit \(\mu=2\), \(\nu=1\), bez. \(\mu=1\), \(\nu=2\) giebt. Um bei der Entscheidung hierüber umständlichen Betrachtungen zu entgehen, nehmen wir auf den in \Go{de-1-2-9-s12}{§ 12} zu erhärtenden Satz Bezug, dass es in der \(G_{\frac{q(q^2-1)}{2}}\) eine \(G_{120}\) oder eine Gruppe noch höherer Ordnung, in der eine unserer \(G_{60}\) ausgezeichnet wäre, nicht giebt. Man entnimmt daraus sofort, dass \(\mu=2\), \(\nu=1\) zutrifft, womit sich dann ergiebt: \emph{Auch für \(q=10h\pm 1=8h'\pm 1\) giebt es zwei unter einander nicht gleichberechtigte Systeme von je \(\frac{q(q^2-1)}{120}\) gleichberechtigten Untergruppen \(G_{60}\) des Ikosaedertypus in der \(G_{\frac{q(q^2-1)}{2}}\); die einzelne \(G_{12}\) beteiligt sich nun immer an zwei gleichberechtigten \(G_{60}\)}\Fn{Nebenher erwähnen wir hier noch eine interessante Art, die Operationen einer einzelnen \(G_{60}\) auf directem Wege anzugeben. In „Ikos.“ p. 41 sind die 120 homogenen Ikosaedersubstitutionen in solcher Form aufgestellt, dass die Coefficienten rational aus 5\textsuperscript{ten} Einheitswurzeln bestehen und übrigens eine Determinante 1 geben. Da ersetze man nun die primitive 5\textsuperscript{te} Einheitswurzel \(\varepsilon\) durch eine zum Exponenten 5 mod. \(q\) gehörige ganze Zahl (die übrigens reell oder imaginär ist, je nachdem \(q=10h+1\) oder \(10h-1\) ist). Gehen wir dann noch zur nicht-homogenen Schreibweise, so haben wir 60 eine Ikosaedergruppe bildende Operationen der \(G_{\frac{q(q^2-1)}{2}}\) thatsächlich aufgeschrieben. Dieselbe Massnahme lässt sich übrigens auch bei den Tetraeder- und Oktaedergruppen in Anwendung bringen, worüber man alles Nähere bei Hrn. \Name{Gierster} a. a. O. nachsehen wolle.}.

Jetzt könnten wir auch noch die Frage behandeln, ob vielleicht die zwei für \(q=10h\pm 1\) gefundenen Systeme der \(G_{60}\) innerhalb der \(\overline{G}_{q(q^2-1)}\) gleichberechtigt werden oder nicht; für den letzteren Fall würden wir in der \(\overline{G}_{q(q^2-1)}\) erweiterte \(\overline{G}_{120}\) besitzen, im ersteren jedoch nicht. Nun bemerkt man aber die Existenz solcher \(\overline{G}_{120}\) sofort für den Fall \(q=4h'+1\); da giebt es nämlich eine in der gesamten \(\overline{G}_{q(q^2-1)}\) ausgezeichnete Operation \(\overline{V}\) der Periode zwei, die mit irgend einer \(G_{60}\) combiniert offenbar eine erweiterte \(\overline{G}_{120}\) liefert, und zwar \NFolio{I}{483}eine solche vom Typus der erweiterten Ikosaedergruppe (cf. „Ikos.“ p. 23). \emph{Für \(q=4h'+1\) sind sonach die beiden Systeme der \(G_{60}\) auch innerhalb der erweiterten Gruppe \(\overline{G}_{q(q^2-1)}\) \Sp{nicht} gleichberechtigt.} Für \(q=4h'-1\) können in der \(\overline{G}_{q(q^2-1)}\) jedenfalls keine \(\overline{G}_{120}\) vom Typus der bei \(q=4h'+1\) gefundenen erweiterten Ikosaedergruppe existieren; denn in einer derartigen \(\overline{G}_{120}\) giebt es stets eine ausgezeichnete \(\overline{V}\) der Periode zwei (cf. \Go{de-f-I-447}{p. 447}), und eine mit den 60 Operationen einer \(G_{60}\) vertauschbare \(\overline{V}\) dieser Periode giebt es in der \(\overline{G}_{q(q^2-1)}\) bekanntlich für diesen Fall nicht. Doch ist von vornherein gar nicht ausgeschlossen, dass sich nun vielleicht die einzelne \(G_{60}\) zu einer \(\overline{G}_{120}\) von anderem Typus erweitern lässt. Da wir inzwischen zur erschöpfenden Beantwortung der in Rede stehenden Frage wenigstens bei \(q=8h'+3\) noch etwas weiter ausholen müssten, so mag hier die vorläufige Angabe genügen, dass jedenfalls in dem späterhin zumeist interessierenden Falle \(q=11\) die hier eintretenden beiden Systeme von je 11 \(G_{60}\) thatsächlich innerhalb der erweiterten Gesamtgruppe gleichberechtigt werden. Wir beweisen das späterhin auf directem Wege.

\SecHead{\SecMark{1-2-9-s11}{§ 11. Allgemeine Bedingungsgleichungen für die Ordnung einer Untergruppe von Gq(q²-1)2}}{§ 11.}{Allgemeine Bedingungsgleichungen für die Ordnung einer Untergruppe von \(G_{\frac{q(q^2-1)}{2}}\).}
Letzten Endes bleibt uns in Ansehung unserer \(G_{\frac{q(q^2-1)}{2}}\) hier nur noch die eine Aufgabe, zu zeigen, dass ausser den jetzt aufgezählten Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) weitere innerhalb derselben nicht mehr existieren. Unser Nachweis gründet sich dabei auf einen zuerst von \Name{Camille Jordan}\Fn{C. \Name{Jordan}, \emph{Mémoire sur les équations différentielles linéaires à intégrale algébrique}, Crelle's Journ. Bd. 84 (1878).} bei ähnlicher, aber noch allgemeinerer Fragestellung eingeschlagenen Gedankengang, der dann von Hrn. \Name{Gierster}\Fn{In der oft genannten Arbeit im 18\textsuperscript{ten} Bande der Math. Annalen, p. 358.} für unser hier vorliegendes Problem im besonderen durchgebildet wurde.

Sei \(G_Q\) irgend eine Untergruppe der \(G_{\frac{q(q^2-1)}{2}}\), so soll es sich zuvörderst darum handeln, einige für \(Q\) gültige Bedingungen zu gewinnen. Hierbei bemerken wir vorab, dass wir oben (\Go{de-f-I-459}{p. 459}) \emph{alle} Untergruppen kennen lernten, an denen sich Untergruppen \(G_q\) beteiligten. Auf diese brauchen wir sonach hier nicht mehr Bezug zu nehmen und \emph{können demgemäss \(Q\) als einen Teiler von \(\frac{q^2-1}{2}\) voraussetzen.}

\NFolio{I}{484}Nun möge \(G_{\pi_1}\) eine erste „umfassendste“ cyclische Untergruppe von \(G_Q\) sein, wobei also nach dem gerade Gesagten \(\pi_1\) eine Zahl \(\frac{q\pm 1}{2\tau}\) ist. \(G_{\pi_1}\) soll aber in dem Sinne als eine umfassendste cyclische Untergruppe von \(G_Q\) bezeichnet werden, dass sich in \(G_Q\) nicht noch eine umfassendere cyclische Untergruppe \(G_{\nu\pi_1}\) finden soll, die \(G_{\pi_1}\) in sich enthielte. Zufolge dieser Festsetzung werden sich aus der die Gruppe \(G_{\pi_1}\) enthaltenden cyclischen \(G_{\frac{q\pm 1}{2}}\) ausser den Operationen der \(G_{\pi_1}\) selbst nicht noch weitere an der \(G_Q\) beteiligen. \(G_{\pi_1}\) ist bei dieser Sachlage „innerhalb \(G_Q\)“ entweder nur mit ihren eigenen \(\pi_1\) Operationen vertauschbar oder aber ausser diesen noch mit weiteren \(\pi_1\), letzteres, im Falle sich in \(G_Q\) Operationen\Fn{Wir halten auch hier noch an der Massregel fest, durch den unteren Index die Periode der einzelnen Operation zu bezeichnen.} \(V_2\) finden sollten, welche die einzelne Operation von \(G_{\pi_1}\) in ihre inverse transformieren. Dass die Zahl dieser \(V_2\), wofern sich solche in \(G_Q\) überhaupt finden, gleichfalls \(\pi_1\) sein muss, sieht man mühelos ein. \emph{Verstehen wir also unter \(\sigma_1\) entweder \(1\) oder \(2\)}, so haben wir als erstes Resultat, dass es innerhalb \(G_Q\) im ganzen \(\frac{Q}{\sigma_1\pi_1}\) mit \(G_{\pi_1}\) gleichberechtigte cyclische Untergruppen der Ordnung \(\pi_1\) giebt, die offenbar alle, wie \(G_{\pi_1}\) selbst, umfassendste cyclische Untergruppen von \(G_Q\) sind. Da keine zwei unter ihnen ausser der Identität eine Operation gemeinsam haben können, so sind in den gewonnenen \(\frac{Q}{\sigma_1\pi_1}\) Gruppen insgesamt
\[\frac{(\pi_1-1)Q}{\sigma_1\pi_1}\]
verschiedene Operationen enthalten.

Entweder bilden jetzt diese Substitutionen im Verein mit der Identität die gesamte \(G_Q\), oder es kommen in dieser Gruppe noch weitere Operationen vor. Im letzten Falle werden wir eine zweite gleichfalls umfassendste cyclische Untergruppe \(G_{\pi_2}\) von \(G_Q\) aufgreifen können, die dann ausser der Identität mit keiner der voraufgehenden \(G_{\pi_1}\) eine Operation gemeinsam haben kann. Wir schliessen wieder in gleicher Weise wie soeben auf die innerhalb \(G_Q\) mit \(G_{\pi_2}\) gleichberechtigten Untergruppen und finden solchergestalt insgesamt
\[\frac{(\pi_2-1)Q}{\sigma_2\pi_2}\]
neue Operationen in \(G_Q\) vor.

So weiter schliessend, mögen wir endlich die gesamten Operationen der \(G_Q\) in \(\nu\) verschiedene Systeme jedesmal gleichberechtigter, umfassendster \NFolio{I}{485}cyclischer Untergruppen angeordnet haben. Jedes dieser Systeme liefert, immer abgesehen von der Identität,
\[\frac{(\pi_i-1)Q}{\sigma_i\pi_i},\quad (i=1, 2, \cdots, \nu)\]
verschiedene Operationen der \(G_Q\), wobei keine dieser Operationen zugleich in zwei verschiedenen Systemen enthalten sein kann. Indem wir also alle diese einzelnen Anzahlen zusammenzählen und die Identität mit einrechnen, müssen wir die Anzahl \(Q\) aller Operationen der \(G_Q\) wieder erhalten. \emph{Es besteht also zwischen den hier in Rede stehenden Zahlen die Identität:}
\[Q=1+\sum_{i=1}^{\nu}\frac{(\pi_i-1)Q}{\sigma_i\pi_i}.\tag{1}\]

Ein paar zusätzliche Bedingungen für \(Q\) reihen wir hier noch an. Erstlich ist selbstverständlich
\[Q\geqq\sigma_i\pi_i\tag{2}\]
für alle in Betracht kommenden Werte \(i\). Fürs zweite mögen in \(G_Q\) zwei nicht gleichberechtigte cyclische Untergruppen \(G_{\pi_i}\), \(G_{\pi_\varkappa}\) \emph{ungerader} Ordnungen \(\pi_i\), \(\pi_\varkappa\) vorkommen, deren Erzeugende wir \(V_{\pi_i}\) bez. \(V_{\pi_\varkappa}\) nennen. Dann hat man in den beiden Reihen
\[\begin{aligned} &G_{\pi_i},\quad V_{\pi_\varkappa}^{-1}G_{\pi_i}V_{\pi_\varkappa},\quad V_{\pi_\varkappa}^{-2}G_{\pi_i}V_{\pi_\varkappa}^{2},\quad \cdots,\quad V_{\pi_\varkappa}^{-\pi_\varkappa+1}G_{\pi_i}V_{\pi_\varkappa}^{\pi_\varkappa-1},\\ &G_{\pi_\varkappa},\quad V_{\pi_i}^{-1}G_{\pi_\varkappa}V_{\pi_i},\quad V_{\pi_i}^{-2}G_{\pi_\varkappa}V_{\pi_i}^{2},\quad \cdots,\quad V_{\pi_i}^{-\pi_i+1}G_{\pi_\varkappa}V_{\pi_i}^{\pi_i-1} \end{aligned}\]
\((\pi_i+\pi_\varkappa)\) cyclische Untergruppen der \(G_Q\) vor uns, die aufs leichteste als durchgehends von einander verschieden erkannt werden. Die Gruppen der ersten Reihe bringen im ganzen \(\pi_\varkappa(\pi_i-1)\) von der Identität verschiedene Operationen der \(G_Q\), diejenigen der zweiten Reihe \(\pi_i(\pi_\varkappa-1)\) eben solche. Für \(Q\) entspringt daraus als fernere Bedingungsgleichung:
\[Q\geqq 2\pi_i\pi_\varkappa-\pi_i-\pi_\varkappa+1.\tag{3}\]

\SecHead{\SecMark{1-2-9-s12}{§ 12. Beweis für die Vollständigkeit der gegebenen Zerlegung von Gq(q²-1)2}}{§ 12.}{Beweis für die Vollständigkeit der gegebenen Zerlegung von \(G_{\frac{q(q^2-1)}{2}}\).}
Discutieren wir nunmehr die wichtigste der für \(Q\) aufgestellten Bedingungsgleichungen, nämlich die Gleichung (1) \Go{de-1-2-9-s11}{§ 11}, die wir nach \(Q\) aufgelöst in der Form schreiben:
\[Q=\frac{1}{1-\sum_{i=1}^{\nu}\frac{\pi_i-1}{\sigma_i\pi_i}}.\tag{1}\] \NFolio{I}{486}Da hier \(\sigma_i\) immer nur eine der Zahlen 1, 2 sein kann, so ist der kleinste Wert, den das einzelne Glied \(\frac{\pi_i-1}{\sigma_i\pi_i}\) der im Nenner der rechten Seite von (1) auftretenden Summe haben kann, offenbar \(\frac{1}{4}\). Da aber andrerseits die Zahl \(Q\) positiv ist, so kann unsere in Rede stehende Summe höchstens drei Glieder haben. Verfolgen wir nun nach einander Gleichung (1) in diesen drei Fällen \(\nu=1, 2, 3\), so zeigt sich, dass jedesmal nur eine ganz beschränkte Zahl von Lösungen derselben in ganzen Zahlen \(Q\), \(\pi_i\), \(\sigma_i\) existiert. Wir haben dieselben hier vollzählig aufgeschrieben:
\[\begin{gathered} \nu=1,\quad \sigma_1=1;\quad \pi_1=\pi_1,\quad Q=\pi_1,\\ \nu=2\left\{\begin{array}{llll} \sigma_1=\sigma_2=2; & \pi_1=\pi_1, & \pi_2=\pi_2; & Q=\frac{2\pi_1\pi_2}{\pi_1+\pi_2},\\ \sigma_1=2, \sigma_2=1; & \pi_1=\pi_1, & \pi_2=2; & Q=2\pi_1,\\ \sigma_1=1, \sigma_2=2; & \pi_1=3, & \pi_2=2; & Q=12, \end{array}\right.\\ \nu=3\left\{\begin{array}{lllll} \sigma_1=\sigma_2=\sigma_3=2; & \pi_1=\pi_1, & \pi_2=2, & \pi_3=2; & Q=2\pi_1,\\ \sigma_1=\sigma_2=\sigma_3=2; & \pi_1=3, & \pi_2=3, & \pi_3=2; & Q=12,\\ \sigma_1=\sigma_2=\sigma_3=2; & \pi_1=4, & \pi_2=3, & \pi_3=2; & Q=24,\\ \sigma_1=\sigma_2=\sigma_3=2; & \pi_1=5, & \pi_2=3, & \pi_3=2; & Q=60. \end{array}\right. \end{gathered}\]
Hier verstösst die erste Lösung mit \(\nu=2\) gegen die Bedingung (2) \Go{de-1-2-9-s11}{§ 11}, die zweite mit \(\nu=3\) aber gegen (3) \Go{de-1-2-9-s11}{§ 11}. Indem wir sie ausschalten, bleiben noch die folgenden zurück:
\[\nu=1,\quad \sigma_1=1,\quad \pi_1=\pi_1,\quad Q=\pi_1,\tag{2}\]
\[\left\{\begin{array}{lllll} \nu=2; & \sigma_1=2,\quad \sigma_2=1; & \pi_1=\pi_1, & \pi_2=2; & Q=2\pi_1,\\ \nu=3; & \sigma_1=\sigma_2=\sigma_3=2; & \pi_1=\pi_1, & \pi_2=\pi_3=2; & Q=2\pi_1, \end{array}\right.\tag{3}\]
\[\nu=2;\quad \sigma_1=1,\quad \sigma_2=2;\quad \pi_1=3,\quad \pi_2=2;\quad Q=12,\tag{4}\]
\[\nu=3;\quad \sigma_1=\sigma_2=\sigma_3=2;\quad \pi_1=4,\quad \pi_2=3,\quad \pi_3=2;\quad Q=24,\tag{5}\]
\[\nu=3;\quad \sigma_1=\sigma_2=\sigma_3=2;\quad \pi_1=5,\quad \pi_2=3,\quad \pi_3=2;\quad Q=60.\tag{6}\]

Man erkennt aufs leichteste, wie sich die im Laufe der beiden letzten Kapitel gefundenen Untergruppen der \(G_{\frac{q(q^2-1)}{2}}\) in dieses Schema einordnen. Aber jede den Bedingungen (2) bis (6) genügende \(G_Q\) findet sich auch thatsächlich unter unseren oben aufgestellten Untergruppen, wie wir nun noch ins einzelne belegen wollen.

Hier machen die Fälle (2), (3) nicht die geringste Schwierigkeit. Wir haben es da offenbar mit cyclischen Gruppen, Dieder- und Vierergruppen \NFolio{I}{487}zu thun, und von solchen Untergruppen giebt es in der \(G_{\frac{q(q^2-1)}{2}}\), wie wir wissen, ausser den oben angegebenen nicht noch neue. Auch (4) und (5) erledigen sich leicht; eine diesen Bedingungen genügende Untergruppe besitzt den Tetraeder- bez. Oktaedertypus, die wir in ihrer Gesamtheit oben gewannen. Thatsächlich gelingt es leicht in einer nach (4) gehörenden \(G_{12}\), sowie in einer nach (5) gehörenden \(G_{24}\) eine Vierergruppe als ausgezeichnet nachzuweisen, wodurch unsere gerade geschehene Behauptung über den Typus der \(G_{12}\) und \(G_{24}\) dargethan ist. In der That ist in einer \(G_{12}\) die einzelne \(V_2\) infolge \(\sigma_2=2\) mit 2 weiteren \(V_2\) vertauschbar. Da aber insgesamt nur drei \(V_2\) in der \(G_{12}\) enthalten sind, so bilden diese im Verein mit der Identität notwendig eine in der \(G_{12}\) ausgezeichnete Vierergruppe. Bei der \(G_{24}\) bemerke man zuvörderst, dass dieselbe drei gleichberechtigte cyclische \(G_4\) enthält, deren Erzeugende wir \(V_4\), \(V_4'\), \(V_4''\) nennen. Transformieren wir diese drei cyclischen \(G_4\) durch eine einzelne der drei eben aufgeschriebenen Substitutionen, so wird die eine \(G_4\) in sich transformiert, die anderen beiden werden entweder auch in sich transformiert oder permutieren sich mit einander. In beiden Fällen aber transformiert offenbar \(V_4^2\), sowie dann auch \(V_4'^2\), \(V_4''^2\), jede \(G_4\) in sich, so dass die drei in den \(G_4\) enthaltenen gleichberechtigten \(V_2\) mit einander vertauschbar sind und also eine in der \(G_{24}\) ausgezeichnete Vierergruppe bilden.

So bleibt nur noch der Fall (6) zu betrachten. Eine hierher gehörige \(G_{60}\) enthält im ganzen 6 \(G_5\), 10 \(G_3\) und 15 \(G_2\) als cyclische Untergruppen, sowie infolge
\[\sigma_1=\sigma_2=\sigma_3=2\]
weiter 6 \(G_{10}\) und 10 \(G_6\) vom Diedertypus, sowie 5 gleichberechtigte Vierergruppen \(G_4\), deren Anzahl aus bekanntem Grunde den dritten Teil der Anzahl der \(G_2\) darstellt. Als eine unter 5 gleichberechtigten ist dann die einzelne \(G_4\) in einer \(G_{12}\) ausgezeichnet, welche den Tetraedertypus besitzt, und es entspringen in solcher Art in der \(G_{60}\) fünf gleichberechtigte \(G_{12}\) des genannten Typus. Das ist alles wohlbekannter Weise in Übereinstimmung mit der Structur der Ikosaedergruppe; dass wir aber eine solche hier wirklich haben, zeigt man unter mehrfacher Verwendung des Dyck'schen Satzes durch die nachfolgende Überlegung: Eine einzelne der in der \(G_{60}\) enthaltenen \(V_3\) wollen wir der Reihe nach mit den 15 \(V_2\) zu \(V_3V_2\) combinieren. Ist \(V_3V_2=V_2'\), so erzeugen \(V_3\) und \(V_2\) eine Diedergruppe \(G_6\); in der That beteiligt sich \(V_3\) an \emph{einer} solchen \(G_6\), so dass drei Substitutionen \(V_2\) in \(V_3V_2\) wieder eine Substitution der Periode zwei bilden. Ist \(V_3V_2=V_3'\), so erzeugen \(V_3\) \NFolio{I}{488}und \(V_2\) eine Tetraedergruppe, und da sich \(V_3\), wie man leicht abzählt, nur an zwei solchen \(G_{12}\) beteiligt, so giebt es sechs der Bedingung \((V_3V_2)^3\equiv 1\) genügende Operationen \(V_2\) in der \(G_{60}\). Irgend eine von den 6 noch rückbleibenden \(V_2\) giebt nun \(V_3V_2=V_5\), welche Gleichung wir sofort in \(V_5V_2=V_3\) invertieren. Hier entspringt aus \(V_5\) und \(V_2\) eine Ikosaedergruppe, welches unsere zu Grunde liegende \(G_{60}\) sein muss. Die den Bedingungen (6) genügenden Untergruppen besitzen also ausnahmslos den Ikosaedertypus, und die Untergruppen dieses Typus haben wir in \Go{de-1-2-9-s10}{§ 10} alle kennen gelernt.

Damit ist nun in der That der Nachweis vollständig geführt, \emph{dass unsere oben entwickelte Zerlegung der \(G_{\frac{q(q^2-1)}{2}}\) erschöpfend gewesen ist.}

\SecHead{\SecMark{1-2-9-s13}{§ 13. Einfachheit der Gq(q²-1)2. Der Galois'sche Satz. Schlussbemerkungen}}{§ 13.}{Einfachheit der \(G_{\frac{q(q^2-1)}{2}}\). Der Galois'sche Satz. Schlussbemerkungen.}
Indem wir hier am Schlusse des Kapitels noch einmal den Blick auf die durchlaufenen Entwicklungen zurückwerfen, werden wir vor allem dem wichtigen Satze noch Worte geben, dass in der \(G_{\frac{q(q^2-1)}{2}}\) keine ausgezeichnete Untergruppe enthalten ist, von den beiden trivialen Fällen abgesehen, dass eine solche Gruppe entweder nur die Identität enthält oder mit der \(G_{\frac{q(q^2-1)}{2}}\) selbst zusammenfällt. \emph{In der \(G_{\frac{q(q^2-1)}{2}}\) besitzen wir also eine \Sp{einfache} Gruppe;} oder, wie wir es auch ausdrücken können: \emph{Es giebt nur eine ausgezeichnete Congruenzgruppe der Primzahlstufe \(q\), nämlich die Hauptcongruenzgruppe \(\Gamma_{\frac{q(q^2-1)}{2}}\).}

Wenn wir schon beim Ausspruch dieses letzten Satzes auf die Congruenzgruppen \(q^{\text{ter}}\) Stufe selbst wieder Bezug nahmen, so könnten wir ja nun ganz allgemein zu ihnen wieder zurückgehen. Da hätten wir denn jedem Systeme von gleichberechtigten Untergruppen \(G_Q\) der \(G_{\frac{q(q^2-1)}{2}}\) ein System von ebenso vielen gleichberechtigten Congruenzgruppen \(\Gamma_{\frac{q(q^2-1)}{2Q}}\) \(q^{\text{ter}}\) Stufe vom Index \(\frac{q(q^2-1)}{2Q}\) zuzuordnen. Es würde die Aufgabe entspringen, für jedes solche System in der \(\omega\)-Halbebene Fundamentalpolygone \(F_{\frac{q(q^2-1)}{2Q}}\) abzusondern, deren einzelnes, wie wir sagen werden, „einen \(Q^{\text{ten}}\) Teil“ des Polygons \(F_{\frac{q(q^2-1)}{2}}\) darstellt; wir \NFolio{I}{489}hätten die Geschlechter \(p\) für diese Untergruppen zu bestimmen u. s. w. Es ist aber weder interessant noch unserer künftigen Untersuchungen wegen nötig, diese Aufgaben hier im vollen Umfange zu lösen; wir wollen es vielmehr der ferneren Entwicklung anheimstellen, welche von den Congruenzgruppen \(q^{\text{ter}}\) Stufe der eingehenden Untersuchung besonders wert erscheinen, und werden dann speciell für diese die Lösung der eben gekennzeichneten Aufgaben leicht nachträglich erledigen.

Die eben geschehene Entschliessung soll uns nicht hindern, schon hier wenigstens der Frage nachzugehen, welches denn die Congruenzgruppen \(q^{\text{ter}}\) Stufe von „kleinstem Index“ sind. Sie werden offenbar den Untergruppen grösster Ordnung der \(G_{\frac{q(q^2-1)}{2}}\) zugeordnet sein. Nun waren die Ordnungen derjenigen Untergruppen von \(G_{\frac{q(q^2-1)}{2}}\), die nicht noch in umfassenderen von der Gesamtgruppe \(G_{\frac{q(q^2-1)}{2}}\) selbst verschiedenen Untergruppen enthalten sind, die folgenden:
\[\frac{q(q-1)}{2},\quad (q-1),\quad (q+1),\quad 12,\quad 24,\quad 60,\tag{1}\]
wobei freilich die Ordnung 12 nur für Stufenzahlen der Form \(q=8h\pm 3\), die nicht zugleich die Form \(10h'\pm 1\) haben, in Betracht kommt, desgleichen die Ordnung 24 nur für \(q=8h\pm 1\) und 60 nur für \(q=10h\pm 1\). Da wir doch \(q\geqq 5\) voraussetzen, so wird stets \(\frac{q(q-1)}{2}>q+1>q-1\) erfüllt sein, so dass wir nur noch \(\frac{q(q-1)}{2}\) und die letzten drei unter (1) angegebenen Zahlen zu vergleichen haben. Da trifft nun in der That \(\frac{q(q-1)}{2}\leqq 12\) für \(q=5\), \(\frac{q(q-1)}{2}\leqq 24\) für den hier allein in Betracht kommenden Fall \(q=7\), desgleichen \(\frac{q(q-1)}{2}\leqq 60\) allein für \(q=11\) zu; darüber hinaus aber ist \(\frac{q(q-1)}{2}\) unter allen Umständen grösser als die übrigen in (1) angegebenen Zahlen. Wir haben damit den interessanten und folgereichen Satz gewonnen: \emph{Die den halbmetacyclischen \(G_{\frac{q(q-1)}{2}}\) entsprechenden \((q+1)\) gleichberechtigten Congruenzgruppen \(\Gamma_{q+1}\) \(q^{\text{ter}}\) Stufe vom Index \((q+1)\) sind im allgemeinen Falle der Primzahlstufe \(q\) die Congruenzgruppen von niederstem Index. Ausnahmen treten nur für \(q=5, 7, 11\) ein, wo wir bez. den \(G_{12}\), \(G_{24}\) und \(G_{60}\) entsprechend bei \(q=5\) ein System, bei \(q=7\) und \(11\) aber beide Male zwei Systeme von je \(q\) gleichberechtigten \(\Gamma_q\) des Index \(q\) zu verzeichnen haben.}

\NFolio{I}{490}Dass solchergestalt für \(q=5, 7, 11\), aber auch nur für diese, eine Ausnahme von der allgemeinen Regel eintritt, ist bereits von \Name{Galois}\Fn{Vgl. den Brief \Name{Galois}' an seinen Freund Auguste Chevalier, veröffentlicht in der Revue encyclopédique von 1832, sowie später im Verein mit Galois' gesammelten Werken in Liouville's Journal Bd. 11 (1846). Letztere sind neuerdings (Berlin, 1889) von H. \Name{Maser} in deutscher Ausgabe veröffentlicht.} erkannt worden; wollen wir also unseren soeben formulierten Satz künftig kurz als den \Sp{Galois'schen Satz} citieren\Fn{Der erste Beweis des Galois'schen Satzes rührt wohl von \Name{Betti} her, \emph{Sopra l'abassamento della equazione modulari delle funzione ellitiche\Sic{k079}}, in Tortolini's Annali di scienze matematiche etc. Bd. 3\Sic{k080} (1853). Man sehe übrigens die schon öfter genannte Arbeit \Name{Klein}'s, \emph{Über die Erniedrigung der Modulargleichungen}, Math. Ann. Bd. 14, wo zahlreiche weitere Citate gegeben sind.}. Übrigens erscheint der betreffende Satz bei Galois noch unvermittelt, und es ist erst das Verdienst von Hrn. \Name{Gierster}, den ausnahmsweisen Charakter der drei Fälle \(q=5, 7, 11\) auf das richtige Mass zurückgeführt zu haben. Nach Auffindung z. B. der \(G_{60}\) in der \(G_{\frac{q(q^2-1)}{2}}\) für \(q=10h\pm 1\) würden wir den Galois'schen Satz im besonderen für \(q=10h\pm 1\) so auszusprechen haben: \emph{Für alle Primzahlstufen gekennzeichneter Form giebt es zwei Systeme von je \(\frac{q(q^2-1)}{120}\) gleichberechtigten Congruenzgruppen \(\Gamma_{\frac{q(q^2-1)}{120}}\) vom Index \(\frac{q(q^2-1)}{120}\), die also für \(q=11\) zweimal \(11\) gleichberechtigte \(\Gamma_{11}\) liefern.} Entsprechende Sätze wird man sofort von den \(G_{12}\) und \(G_{24}\) aus formulieren.

\ShortRule
Indem wir hiermit überhaupt die Entwicklungen des zweiten Abschnitts abschliessen, kennzeichnen wir noch einmal mit wenigen Worten, inwieweit wir nun eine Auflösung unseres gruppentheoretischen Grundproblems erlangt haben. Nach der allgemeinen geometrischen Einleitung (Kap. 1, 2) und der sich hierauf stützenden zahlentheoretischen Untersuchung der cyclischen Untergruppen der Modulgruppe (Kap. 3) folgte die theoretische Auflösung unseres Problems in Form einer allgemeinen Exposition der Theorie der Untergruppen (insbesondere derjenigen von endlichem Index) auf geometrischer Grundlage (Kap. 5, 6). Die so gewonnenen allgemeinen Ansätze haben wir dann durch ausführliche Untersuchung der Congruenzgruppen und insbesondere derjenigen von Primzahlstufe teils auf geometrischer (Kap. 6), teils auf wesentlich arithmetischer Grundlage (Kap. 7, 8, 9) zu abgeschlossenen Einzelbetrachtungen durchgebildet.

\NFolio{I}{491}Dem wird nun genau der Gang der jetzt zu unternehmenden Behandlung des functionentheoretischen Grundproblems entsprechen. Indem wir uns gleich anfangs auf Untergruppen von endlichem Index beschränken (weil für höhere Untergruppen die erforderlichen functionentheoretischen Hülfsmittel noch nicht bereit stehen), werden wir zuerst auf geometrischer Grundlage eine allgemeine Exposition für die Auflösung des functionentheoretischen Problems entwerfen; alsdann folgt die specielle Ausführung der allgemeinen Ansätze für das Gebiet der Congruenzgruppen. In directer Weise gelingt die Durchführung dieses Planes allerdings nur für niedere Stufenzahlen, über deren Betrachtung wir darum im folgenden Abschnitte noch nicht hinausgehen.

\clearpage
\Drop{\Here-1-3-0}{2}{III. Behandlung des functionentheoretischen Grundproblems}
\UnitStart{1-3-1}{3}{III, 1. Grundlegung von Riemann's Theorie der algebraischen Functionen und ihrer Integrale}{4}
\NFolio{I}{492}\PartHead{Dritter Abschnitt.}{Behandlung des functionentheoretischen Grundproblems.}
\ChapNo{Erstes Kapitel.}\ChapTitle{Grundlegung von Riemann's Theorie der algebraischen Functionen und ihrer Integrale.}
Das zweite Problem, dessen Auflösung für die Durchführung der \Go{de-f-I-137}{p. 137} u. f. formulierten Fundamentalaufgabe notwendig war, benannten wir \Go{de-f-I-141}{p. 141} als das „functionentheoretische“. Wie damals ausführlich auseinandergesetzt wurde, hatte es zur Aufgabe, \emph{die elliptischen Modulfunctionen aufzustellen und zu untersuchen, welche in \Sp{dem} Sinne zur einzelnen, etwa vorliegenden Untergruppe \(\Gamma_\mu\) der Modulgruppe \(\Gamma\) gehören, dass sie sich gegenüber den Transformationen ihres Argumentes \(\omega\) durch die Substitutionen von \(\Gamma_\mu\), aber keinen anderen Transformationen gegenüber invariant verhalten.}

Für die Lösung dieses Problems ist die im voraufgehenden Abschnitte entwickelte Theorie der Fundamentalpolygone \(F_\mu\) von grösster Bedeutung; denn es gelingt, wie wir ja bereits oben (\Go{de-f-I-142}{p. 142}) andeuteten, die von \Name{Riemann} in die Theorie der algebraischen Functionen eingeführten geometrischen Anschauungsweisen und Massnahmen direct an die Fundamentalpolygone anzuknüpfen. Bevor wir dies ins einzelne belegen, wird es nötig sein, in einem kurzen Excurse gesondert auf Riemann's bezügliche Theorie einzugehen (Kap. 1 und 2 des gegenwärtigen Abschnitts). Wir beabsichtigen dabei nicht erschöpfend zu verfahren, sondern werden unseren Excurs nur soweit ausdehnen, als dies im Hinblick auf die künftige Verwendung desselben und auf die sonst zur Verfügung stehenden litterarischen Hülfsmittel erforderlich erscheint\Fn{Die beiden hier in Betracht kommenden Originalarbeiten \Name{Riemann}'s sind: \emph{Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse} (Inauguraldissertation, Göttingen, 1851), \emph{Theorie der Abel'schen} \emph{Functionen} (Crelle's Journal, Bd. 54, 1857). Von den zahlreichen an dieselben anknüpfenden Darstellungen anderer Mathematiker werden wir in der Folge besonders häufig zu nennen haben: \Name{Neumann}, \emph{Vorlesungen über Riemann's Theorie der Abel'schen Integrale} (2\textsuperscript{te} Aufl., Leipzig, 1884) und \Name{Klein}, \emph{Über Riemann's Theorie der algebraischen Functionen und ihrer Integrale} (Leipzig, 1882). Wir citieren die erste dieser beiden Schriften im Laufe des nun beginnenden Kapitels kurz durch Angabe des Autors unter Beifügung der betreffenden Seitenzahl.}.

\NFolio{I}{493}\SecHead{\SecMark{1-3-1-s1}{§ 1. Die mehrblättrige Riemann'sche Fläche Fₙ über einer Ebene}}{§ 1.}{Die mehrblättrige Riemann'sche Fläche \(F_n\) über einer Ebene.}
Bereits im ersten Abschnitt haben wir des öfteren\Fn{In I, 2 \Go{de-1-1-2-s1}{§ 1} (\Go{de-f-I-27}{p. 27}) bei der Einführung der Perioden des elliptischen Integrals erster Gattung, sowie in I, 3 \Go{de-1-1-3-s1}{§ 1} (\Go{de-f-I-65}{p. 65}) beim Ersatz gewisser Riemann'scher Flächen durch in Bereiche geteilte Ebenen.} Gelegenheit gehabt, mit mehrblättrigen Riemann'schen Flächen zu arbeiten. Für die nun folgenden Entwicklungen sind dieselben geradezu das Fundament unserer Überlegungen, und wir wollen demgemäss einige bei ihrer Ausgestaltung wichtige Punkte vorab kurz in Erinnerung bringen.

Es möge eine algebraische Function \(n^{\text{ten}}\) Grades \(w(z)\) vorliegen, welche wir definiert denken durch die algebraische Gleichung
\[f(w, z)=0,\]
in der also \(w\) bis auf den \(n^{\text{ten}}\), \(z\) etwa bis auf den \(m^{\text{ten}}\) Grad ansteigt. Zur Versinnlichung des Verlaufs dieser algebraischen Function \(w\) bedient man sich bekanntermassen der zugehörigen \(n\)-blättrigen Riemann'schen Fläche über der Ebene der complexen Variabelen \(z\), eine Fläche, die wir in der Folge kurz durch \(F_n\) bezeichnen wollen. Dabei hängen die Blätter von \(F_n\) zu zweien oder auch mehreren in gewissen „Verzweigungspunkten“ mit einander zusammen. Doch ist die Gesamtzahl dieser Verzweigungspunkte jedenfalls eine endliche; denn dieselben können bekanntlich nur an jenen Stellen \(z\) stattfinden, die zugleich den beiden Gleichungen
\[f(w, z)=0,\quad \frac{\partial f(w, z)}{\partial w}=0\tag{1}\]
genügen. Durch Umkreisung der Verzweigungspunkte gelangt man aus einem ersten Blatte in andere hinein, wie denn diese Blätter überhaupt so mit einander zusammenhängen, dass sie ein Bild für den Zusammenhang der \(n\) Zweige unserer Function \(w(z)\) abgeben\Fn{Zur Einführung in den Gebrauch mehrblättriger Riemann'scher Flächen benutzt man zweckmässig \Name{Neumann} Kap. 4 und 5.}.

In Anbetracht des Zusammenhanges der \(n\) Blätter unter einander findet nun ein wichtiger Fallunterschied statt. Entweder nämlich kann man aus einem ersten Blatte durch zweckmässige Wege eines sich stetig bewegenden Punktes \(z\) in alle übrigen Blätter hineingelangen, \NFolio{I}{494}oder die Zahl der solchergestalt erreichbaren Blätter ist nur eine beschränkte, sagen wir \(n'<n\). Im letzteren Falle wird unsere \(n\)-blättrige Fläche zerfallen, indem ja jene \(n'\) Blätter für sich eine Fläche bilden, welche mit den übrigen \((n-n')\) Blättern ausser Zusammenhang steht. Wohlbekannter Weise kommt dies darauf hinaus, dass sich die ganze rationale Function \(f(w, z)\) von \(w\) und \(z\) in das Product von mehreren, gleichfalls in \(w\) und \(z\) ganzen rationalen Functionen spalten lässt, wobei dann der eine der entspringenden Factoren in \(w\) auf den Grad \(n'\) ansteigt und diejenigen \(n'\) Zweige unserer algebraischen Function \(w(z)\) umfasst, welche durch die \(n'\) Blätter der für sich abgespaltenen Fläche versinnlicht werden. Indem nun aber diese \(n'\)-blättrige Fläche nicht mehr in getrennte Stücke zerfällt, wird jener Factor \(f'(w, z)\) vom Grade \(n'\) in \(w\) irreducibel sein. Wir werden fortan diesen irreducibelen Factor und also die algebraische Function \(w(z)\) vom Grade \(n'\), durch \(f'(w, z)=0\) definiert, allein betrachten. Indem wir sogleich wieder die oberen Indices bei \(n'\) und \(f'\) fortlassen, kommt dies darauf hinaus, \emph{dass wir die zu Grunde liegende Gleichung \(f(w, z)=0\) als irreducibel voraussetzen und also mit einer nicht-zerfallenden Riemann'schen Fläche \(F_n\) zu thun haben.}

Weiter erinnern wir an die Einteilung der Riemann'schen Flächen in Geschlechter. Die oben \Go{de-f-I-27}{p. 27} u. f. zu Grunde gelegte Fläche konnte durch zwei geeignet gewählte Querschnitte in eine „einfach zusammenhängende“ zerschnitten werden, d. i. in eine solche, die zwar selbst noch zusammenhängend ist, die aber durch jeden neuen Querschnitt in getrennte Stücke zerlegt wird. Unsere hier vorliegende, noch nicht näher specificierte \(n\)-blättrige Fläche \(F_n\) wird sich in ganz entsprechender Weise durch eine \emph{gerade} Anzahl von, sagen wir, \(2p\) Querschnitten dermassen zerschneiden lassen, dass sie zwar selbst noch zusammenhängend ist, aber durch jeden \((2p+1)^{\text{ten}}\) Querschnitt in getrennte Teile zerlegt wird. Die solchergestalt zu Tage tretende Zahl \(p\) behält unabänderlich denselben Wert, welches Querschnittsystem wir auch zu Grunde legen mögen\Fn{Cf. \Name{Neumann}, Kap. 7.}; wir bezeichnen dieselbe weiterhin als \emph{das Geschlecht der Riemann'schen Fläche \(F_n\)} und haben also in der zweiblättrigen Fläche mit vier Verzweigungspunkten (cf. \Go{de-f-I-27}{p. 27}) eine solche des Geschlechtes \(p=1\). Noch merken wir uns als wichtig die Relation an, welche zwischen der Blätterzahl \(n\), dem Geschlechte \(p\) und der Anzahl \(\nu\) der in den einzelnen Verzweigungspunkten zusammenhängenden Blätter besteht. Dieselbe lautet:
\[p=-n+1+\sum\frac{\nu-1}{2},\tag{2}\] \NFolio{I}{495}wobei die Summe über alle der Fläche \(F_n\) angehörenden Verzweigungspunkte auszudehnen ist\Fn{Wir gedenken hier sogleich der geschlossenen Flächen \(F_\mu\) des vorigen Abschnitts, die wir gleichfalls nach dem im Texte zur Geltung gekommenen Princip in Geschlechter einteilten (cf. \Go{de-f-I-330}{p. 330}). Unsere damaligen Vorstellungen werden sich mit den jetzigen baldigst zusammenschliessen.}.

Ein besonders zweckmässiges Querschnittsystem gewinnt man in folgender Art. Von einem willkürlich ausgewählten Punkte \(z_0\) in einem Blatte unserer Riemann'schen Fläche \(F_n\) ziehen wir einen ersten sich selbst nicht überkreuzenden Querschnitt, der nicht gerade in \(z_0\), wohl aber in einem anderen seiner früheren Punkte endigt. In \Go{de-fig-1-091}{Fig. 91} ist derselbe schematisch durch die aus \(c_1\) und der geschlossenen Curve \(a_1\) zusammengesetzte Linie angedeutet. Dieser Querschnitt soll die Fläche jedenfalls nicht in getrennte Stücke zerschneiden, und es muss somit die Möglichkeit vorliegen, vom einen Ufer der Linie \(a_1\) auf geschlossenem, \(a_1\) nicht überkreuzenden Wege zum gegenüber liegenden Uferpunkte hinzugelangen. Ein derartiger geschlossener Weg ist in \Go{de-fig-1-091}{Fig. 91} schematisch angedeutet und mit \(b_1\) bezeichnet; wir wollen ihn zum zweiten Querschnitt der Riemann'schen Fläche \(F_n\) wählen\Fn{Bei einer Fläche \(F_n\) des Geschlechtes \(p=1\), z. B. der \(F_2\) mit 4 Verzweigungspunkten, ist hiermit die Zerschneidung in eine einfach zusammenhängende Fläche geleistet. In der That subsumiert sich ja auch die auf jene \(F_2\) bezügliche \Go{de-fig-1-001}{Fig. 1}, \Go{de-f-I-28}{p. 28}, direct unter die Vorschrift des Textes; nur wurde damals der erste Querschnitt nicht mit dem hier durch \(c_1\) bezeichneten Linienstück versehen, welches letztere in der That bei \(p=1\) nicht in Betracht kommt.}. Ist das Geschlecht unserer Fläche \(p>1\), so werden wir in ganz entsprechender Weise von \(z_0\) aus noch ein zweites solches Querschnittpaar herstellen können, das in \Go{de-fig-1-091}{Fig. 91} einerseits durch \(c_2\), \(a_2\) und andrerseits durch \(b_2\) schematisch angedeutet ist. \emph{In der That kann man bei einer Fläche \(F_n\) vom Geschlechte \(p\) insgesamt \(p\) derartige Querschnittpaare von \(z_0\) aus ziehen, und hat dann durch diese die Zerschneidung der \(F_n\) in eine einfach zusammenhängende Fläche geleistet.} Das \(i^{\text{te}}\) Querschnittpaar werden wir dabei, gerade wie die beiden ersten, aus drei Linien \(c_i\), \(a_i\), \(b_i\) aufbauen und denken dieselben immer, wie \Go{de-fig-1-091}{Fig. 91} näher kennzeichnet, in gewissem Sinne durchlaufen, um gelegentlich von einem rechten und linken Ufer der einzelnen Linien \(c_i\), \(a_i\), \(b_i\) sprechen zu können. Unsere Figur, welche den Fall \(p=2\) versinnlicht, wird sofort veranschaulichen, wie die \(F_n\) \NFolio{I}{496}des Geschlechtes \(p\) durch den Complex der \(2p\) Querschnitte mit \emph{einer} zusammenhängenden Randcurve versehen ist, bei deren Durchlaufung dann jedesmal beide Ufer der einzelnen Linie \(c_i\), \(a_i\), \(b_i\) beschrieben werden, das linke im Sinne der Pfeilrichtung, das rechte in dem dazu entgegengesetzten. Benennen wir unsere dergestalt verabredeten \(2p\) Querschnitte künftighin als \emph{ein normales Querschnittsystem der \(F_n\).}

\Figure{1-091}{Fig.~91.}
Letzten Endes bringen wir eine bereits wiederholt von uns verwendete Massregel zum Gebrauch, indem wir an die Stelle der Ebene der complexen Variabelen \(z\) die aus ihr durch stereographische Projection entspringende Kugeloberfläche setzen. Unsere \(n\)-blättrig überdeckte Ebene geht dabei in eine „\emph{\(n\)-blättrige Riemann'sche Kugelfläche \(F_n\) des Geschlechtes \(p\)}“ über. In derselben spielt die Stelle \(z=\infty\) nicht mehr die besondere Rolle, die ihr bei der \(z\)-Ebene für die Anschauung zukommt; eine derartige Ausnahmestellung von \(z=\infty\) entspricht in der That auch keineswegs dem Sinne der weiterhin von uns anzustellenden Überlegungen.

\SecHead{\SecMark{1-3-1-s2}{§ 2. Die zur betrachteten Fläche Fₙ gehörenden algebraischen Functionen}}{§ 2.}{Die zur betrachteten Fläche \(F_n\) gehörenden algebraischen Functionen.}
An der einzelnen Stelle \(z\) liegen in unserer Fläche \(F_n\) \(n\) Punkte über einander, und die in diesen Punkten stattfindenden Werte der Function \(w\) gewinnen wir durch Auflösung der Gleichung \(f(w, z)=0\), in welcher wir für \(z\) den gedachten Specialwert eingetragen denken. Die so entspringenden \(n\) Werte \(w\), die sich nun in ganz bestimmter Weise auf die \(n\) Blätter der Fläche verteilen, sind im allgemeinen von einander verschieden. Ausnahmen hiervon treten nur ein erstlich, wenn an der gewählten Stelle \(z\) ein Verzweigungspunkt \Sic{k081}\(F_n\) gelegen ist. Hängen in demselben etwa \(\nu\) Blätter zusammen, so werden die \(\nu\) diesen Blättern entsprechenden Zweige von \(w\) für jene Stelle \(z\) den nämlichen Wert annehmen. Wir müssen aber auch zweitens der Möglichkeit Raum geben, dass bei \(z\) \emph{in zwei oder noch mehreren dortselbst nicht mit einander zusammenhängenden Blättern} der nämliche Wert \(w\) stattfinden kann. Ein solches Wertsystem \(w\), \(z\) wird dann nicht nur den beiden Gleichungen \(f(w, z)=0\) und \(\frac{\partial f(w, z)}{\partial w}=0\) genügen, sondern es wird notwendig auch noch \(\frac{\partial f(w, z)}{\partial z}=0\) befriedigt sein, indem nämlich die Gleichung \(f(w, z)=0\), für den fraglichen Wert \(w\) nach \(z\) aufgelöst, eine mehrfache Wurzel \(z\) besitzen muss. Wertsysteme \(w\), \(z\) dieser besonderen Art (die in zwei oder noch mehreren getrennten Punkten von \(F_n\) stattfinden) treten hiernach sicher nur in endlicher Zahl auf. Wir werden somit umgekehrt den Satz aussprechen können: \emph{Ein} \NFolio{I}{497}\emph{einzelnes, der Gleichung \(f(w, z)=0\) genügendes Wertsystem \(w\), \(z\) findet, allgemein zu reden, nur in \Sp{einem} Punkte der \(F_n\) statt, welcher letztere also durch Angabe dieses Systems \(w\), \(z\) definiert werden kann; hiervon ist höchstens eine endliche Anzahl von Wertsystemen \(w\), \(z\) ausgenommen, deren einzelnes in mehr als einem, aber weniger als \((n+1)\) Punkten der \(F_n\) stattfindet.} Diese letzteren besonderen Wertsysteme werden uns aber weiterhin, eben weil sie nur in endlicher Zahl vorhanden sind, nicht wesentlich stören.

Wir kommen jetzt ausführlich darauf zurück, dass \(z\) in der Gleichung \(f(w, z)=0\) bis auf den \(m^{\text{ten}}\) Grad ansteigen sollte. Wählen wir sonach irgend einen complexen Wert \(w\), so giebt die Auflösung von \(f(w, z)=0\) nach \(z\) stets \(m\) Werte \(z\) als zugehörig. Wir werden dies dahin ausdrücken, dass der einzelne complexe Wert \(w\) immer in \(m\) (verschiedenen oder teilweise coincidierenden) Punkten der \(F_n\) stattfindet, und benennen in diesem Sinne \(w\) als \emph{\(m\)-wertige algebraische Function von \(z\).}

Mögen wir nun einen beliebigen Wert \(w_0\) von \(w\) herausgreifen, der in einem bei \(z_0\) gelegenen Punkte der Fläche \(F_n\) stattfindet. Bei speciellen Untersuchungen werden wir alsdann häufig die Frage zu erörtern haben, wie viele von den \(m\) zu \(w_0\) gehörigen Punkten der \(F_n\) an dieser bei \(z_0\) gelegenen Stelle der Fläche coincidieren; wir müssen zur Beantwortung derselben Reihenentwicklungen in Anspruch nehmen. Bekanntlich lässt sich \((w-w_0)\) bei \(z_0\), allgemein zu reden, in eine Reihe nach ansteigenden ganzen Potenzen von \((z-z_0)\) entwickeln:
\[w-w_0=a_0(z-z_0)^{\mu}+a_1(z-z_0)^{\mu+1}+a_2(z-z_0)^{\mu+2}+\cdots,\tag{1}\]
wobei der Exponent \(\mu\) des ersten Gliedes eine positive ganze Zahl ist. \emph{Eben diese Zahl \(\mu\) ist es dann, welche uns angiebt, wie viele von den fraglichen \(m\) Punkten an jener bei \(z_0\) gelegenen Stelle coincidieren.} Hierbei haben wir jedoch betreffs der durchgängigen Gültigkeit von (1) noch einige ergänzende Zusätze zu machen. Es ist nämlich zunächst vorausgesetzt, dass weder \(w_0\) noch \(z_0\) den Wert \(\infty\) haben. Indessen haben wir zur Hebung dieser Besonderheit nichts weiter nötig, als die bereits in der Note unter Seite 35 verabredete Festsetzung auch hier festzuhalten, dass wir unter \((w-w_0)\) oder \((z-z_0)\) nichts anderes als \(\left(\frac{1}{w}\right)\) bez. \(\left(\frac{1}{z}\right)\) verstehen wollen, falls \(w_0\) bez. \(z_0=\infty\) ist. Des ferneren aber setzt Formel (1) voraus, dass der betrachtete, bei \(z_0\) gelegene Punkt der \(F_n\) nicht gerade ein Verzweigungspunkt der Fläche sei; indessen können wir auch diese Besonderheit durch eine analoge Festsetzung über \((z-z_0)\) heben. Ist nämlich der fragliche Punkt ein Verzweigungspunkt, in dem \(\nu\) Blätter zusammenhängen, so müssen wir bekanntlich \NFolio{I}{498}statt nach \((z-z_0)\) vielmehr nach ansteigenden Potenzen von \((z-z_0)^{\frac{1}{\nu}}\) entwickeln; in dem ersten dabei auftretenden Exponenten \(\mu\) dieser Entwicklungsgrösse werden wir wieder die gesuchte Anzahl erhalten. Wollen wir also für den in Rede stehenden Fall unter \((z-z_0)\) kurzer Hand \((z-z_0)^{\frac{1}{\nu}}\) verstehen. --- Man sieht übrigens, dass in jedem Einzelfall die Grösse, nach der wir entwickeln, an der betrachteten Stelle der \(F_n\), wie wir sagen werden, jeweils einfach algebraisch verschwindet.

Man bilde sich nunmehr eine beliebige rationale Function von \(w\) und \(z\), die wir \(w'\) nennen wollen:
\[w'=R(w, z).\tag{2}\]
Diese Function \(w'\) wird alsdann mit \(w\) und \(z\) selbst im einzelnen Punkte von \(F_n\) einen eindeutig bestimmten Wert haben oder, wie wir sagen wollen, auf der Fläche \(F_n\) eine eindeutige Function sein. Dabei werden dem einzelnen Werte \(z\) stets \(n\) im allgemeinen verschiedene\Fn{Für besonders construierte Functionen \(R(w, z)\) kann es allerdings vorkommen;\Sic{k082} dass die Anzahl der verschiedenen beim einzelnen \(z\) eintretenden Werte \(w'\) ein von \(n\) selbst verschiedener Teiler \(\tau\) der Zahl \(n\) ist. Wir sehen im Texte zunächst von diesem Falle ab; bei ihm ist \(w'\) Wurzel einer irreducibelen Relation \(\tau^{\text{ten}}\) Grades, die von sich aus nicht schon zur gesamten \(F_n\) hinführen würde, vielmehr zu einer solchen \(F_\tau\), aus der erst durch \((n:\tau)\)-fache Überlagerung die \(F_n\) herstellbar wäre. Inzwischen umfasst der sogleich zu gebende allgemeine Begriff der „algebraischen Function der \(F_n\)“ auch die hier zunächst ausgeschlossenen besonderen \(R(w, z)\).} Werte \(w'\) entsprechen, die man durch Substitution der bezüglichen Werte \(w\) in (2) erhält. Die symmetrischen Verbindungen dieser \(n\) Werte \(w'\) werden aber eindeutig und darum rational von \(z\) abhängen, und also folgern wir sofort, dass auch \(w'\) Wurzel einer irreducibeln Gleichung \(n^{\text{ten}}\) Grades \(f'(w', z)=0\) ist. Indem in dieser Gleichung \(f'(w', z)=0\) die Grösse \(z\) etwa bis auf die \(m'^{\text{te}}\) Potenz ansteige, erkennen wir in \(w'\) eine \(m'\)-wertige algebraische Function von \(z\), die von sich aus gerade auch zur hier zu Grunde liegenden Fläche \(F_n\) hingeführt hätte. Wir werden also diese Überlegung dahin zusammenfassen, dass wir sagen: \emph{Alle unter der Form (2) erscheinenden Grössen \(w'\) sind algebraische Functionen unserer \(n\)-blättrigen Fläche \(F_n\).} Inwiefern dieser Satz umkehrbar ist, haben wir jetzt zu erörtern.

Dabei ist es von grundlegender Bedeutung, dass wir die solchergestalt gewonnenen algebraischen Functionen (2) der \(F_n\) in einer völlig independenten Weise definieren können. Möge uns nämlich eine Function\Fn{Bezüglich der allgemeinen Begriffsbestimmung einer Function von \(z\) vergleiche man etwa \Name{Neumann} p. 10 u. f.} \(w'\) von \(z\) vorgelegt sein, die in solcher Weise von \(z\) abhängig \NFolio{I}{499}ist, \emph{dass sie sich als eindeutige Function des Ortes in unserer \(F_n\) auffassen lässt.} Des ferneren soll diese Function \(w'\) in der \(F_n\) allenthalben \emph{stetig} sein, mit Ausnahme einer \emph{endlichen} Anzahl von Punkten, in deren einzelnem \(w'\) \emph{in endlicher ganzzahliger Ordnung algebraisch unendlich} wird\Fn{Zusammenfassend können wir der neueren Ausdrucksweise folgend die von \(w'\) geforderten Eigenschaften dadurch bezeichnen, dass sie in der \(F_n\) eine eindeutige Function ohne wesentlich singuläre Punkte sein soll.}. \emph{Alle so charakterisierten Functionen \(w'\) und nur diese wollen wir hinfort als die algebraischen Functionen der \(F_n\) bezeichnen.} Wir behaupten alsdann: \emph{Es ist \(w'\) in der Gestalt (2) als rationale Function von \(w\) und \(z\) darstellbar, so dass sich die Gesamtheit der jetzt allgemein charakterisierten algebraischen Functionen der \(F_n\) gerade mit den vorhin schon aufgestellten Grössen \(R(w, z)\) deckt.}

Um solches zu zeigen, werden wir die soeben gemeinte Darstellung von \(w'\) durch \(w\) und \(z\) wirklich leisten müssen. Man benenne zu dem Ende die Werte von \(w\) und \(w'\), welche in den \(n\) bei einer beliebigen Stelle \(z\) über einander liegenden Punkten von \(F_n\) stattfinden, durch \(w_1,\penalty300  w_2,\penalty300  \cdots,\penalty300  w_n\), bez. \(w_1',\penalty300  w_2',\penalty300  \cdots,\penalty300  w_n'\). Indem man alsdann unter \(i\) irgend eine Zahl aus der Reihe \(0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  (n-1)\) versteht, bilde man die symmetrische Verbindung
\[w_1^iw_1'+w_2^iw_2'+w_3^iw_3'+\cdots+w_n^iw_n'.\]
Dieselbe nimmt offenbar in den \(n\) bei \(z\) über einander liegenden Punkten den nämlichen Wert an und ist sonach bereits von \(z\) allein eindeutig abhängig. Des näheren aber ist sie zufolge der für \(w\) und \(w'\) hier gültigen Voraussetzungen von \(z\) rational abhängig, wie man auf Grund wohlbekannter functionentheoretischer Sätze schliesst. Wir schreiben uns nun das System der \(n\) auf diesem Wege zu gewinnenden Gleichungen auf:
\[\begin{array}{rrrl} w_1'+ & w_2'+\cdots+ & w_n' & =r^{(0)}(z),\\ w_1w_1'+ & w_2w_2'+\cdots+ & w_nw_n' & =r^{(1)}(z),\\ \hdotsfor{4}\\ w_1^{n-1}w_1'+ & w_2^{n-1}w_2'+\cdots+ & w_n^{n-1}w_n' & =r^{(n-1)}(z). \end{array}\tag{3}\]
Selbiges stellt uns ein System von \(n\) linearen Gleichungen mit den \(n\) Unbekannten \(w_1',\penalty300  w_2',\penalty300  \cdots,\penalty300  w_n'\) dar, und es ist das Quadrat der Determinante dieses Gleichungssystems nach bekannten Sätzen eine nicht identisch verschwindende rationale Function von \(z\). Jetzt stellt sich durch Auflösung von (3) nach \(w_1'\) dieser Wert als Quotient dar, dessen Nenner die eben gemeinte Determinante, dessen Zähler aber eine rationale Function von \(z,\penalty300  w_2,\penalty300  w_3,\penalty300  \cdots,\penalty300  w_n\) ist, wobei noch dazu diese letzteren \((n-1)\) Argumente \(w_2, \cdots, w_n\) in der Determinante des Zählers von \(w_1'\) derart enthalten sind, dass bei Vertauschung von zweien \NFolio{I}{500}unter ihnen dieser Zähler nur einen Zeichenwechsel erleidet. Wir bemerken sogleich: Indem wir den Quotienten \(w_1'\) durch die in seinem Nenner stehende Determinante erweitern, wird der neue Nenner rational in \(z\), der neue Zähler aber symmetrisch in \(w_2,\penalty300  w_3,\penalty300  \cdots,\penalty300  w_n\). Aber man erkennt leicht, dass eine symmetrische Function dieser \((n-1)\) Wurzeln \(w_2, \ldots, w_n\) von \(f(w, z)=0\) rational in \(z\) und der Wurzel \(w_1\) darstellbar ist. Wir gewinnen dergestalt für \(w_1'\) die Darstellung:
\[w_1'=R(w_1, z).\]
In derselben Form werden sich dann auch die übrigen Zweige \(w_2', w_3', \ldots\) in \(w_2\) bez. \(w_3, \ldots\) und \(z\) darstellen lassen, wie man entweder auf directem Wege durch Wiederholung des soeben eingeschlagenen Schlussverfahrens oder durch analytische Fortsetzung jenes ersten Zweiges \(w_1'\) erhärtet. Überhaupt ist somit \(w'=R(w, z)\), wodurch unsere betreffs der Function \(w'\) geschehene Behauptung verificiert ist\Fn{Es mag befremden, dass die beiden Grössen \(w\), \(z\) zur rationalen Darstellung aller Functionen \(w'\) ausreichen. Es ist ja keineswegs ausgeschlossen, dass sich vereinzelte Wertsysteme \(w\), \(z\) ausfindig machen lassen, die in mehr als einem Punkte von \(F_\mu\)\Sic{k083} stattfinden, und in solchen Punkten hat doch eine beliebig herausgegriffene Function \(w'\) im allgemeinen verschiedene Werte. Der hierin gegen die Möglichkeit der Darstellung \(w'=R(w, z)\) liegende Widerspruch hebt sich durch den Umstand weg, dass für ein derartiges Wertsystem Zähler und Nenner der rationalen Function \(R\) zugleich verschwinden, worauf der sog. „wahre“ Wert von \(w\)\Sic{k084}, den man durch Grenzübergang findet, an den verschiedenen Stellen \((w, z)\) sehr wohl verschieden ausfallen kann.}.

Die Function \(w\), von der wir anfänglich ausgingen, ordnet sich hiernach ein in den ganzen Complex der nunmehr vollständig charakterisierten algebraischen Functionen der Fläche \(F_n\) (zu denen übrigens, wie man bemerkt, auch \(z\) selbst zu rechnen ist). Bei dieser Sachlage hätten wir statt \(w\) irgend eine andere Function (2) zu Grunde legen können, die an \(z\) durch eine irreducibele Relation \(n^{\text{ten}}\) Grades \(f'(w', z)=0\) geknüpft ist. Auch von hier aus hätten wir gerade unsere vorliegende \(F_n\) gewonnen und würden nun deren sämtliche algebraische Functionen rational in \(w'\) und \(z\) darstellen können\Fn{Mit Riemann benennen wir die Functionen (2) als ein „System gleichverzweigter algebraischer Functionen von \(z\)“. Übrigens kommen wir auf eine wesentlich allgemeinere Auffassung dieser Verhältnisse im folgenden Kapitel zurück.}.

\SecHead{\SecMark{1-3-1-s3}{§ 3. Die zur betrachteten Fläche Fₙ gehörenden Integrale}}{§ 3.}{Die zur betrachteten Fläche \(F_n\) gehörenden Integrale.}
Die wichtigste Verwendung findet die in \Go{de-1-3-1-s1}{§ 1} eingeführte Riemann'sche Fläche \(F_n\) bei der Untersuchung der zu ihren algebraischen Functionen gehörenden Integrale \(j\), welche wir auf Grund von (2) \Go{de-f-I-498}{p. 498} in der allgemeinen Gestalt
\NFolio{I}{501}\[j=\int\limits_{z_0, w_0}^{z, w}R(w, z)dz\tag{1}\]
aufschreiben. Dabei ist eine auf der Fläche festgewählte untere Integrationsgrenze durch \(z_0\), \(w_0\), die variabel gedachte obere Grenze aber durch \(z\), \(w\) bezeichnet. Wir benennen (1) kurz als „ein zur \(F_n\) gehörendes Integral“.

Vorab erinnern wir an die Einteilung dieser Integrale in drei Gattungen, je nach der Art ihrer Unstetigkeitspunkte auf der Fläche \(F_n\)\Fn{Cf. \Name{Neumann}, Kap. 9.}. \emph{In die erste Gattung rechnet man diejenigen Integrale, welche auf der Fläche überall endlich sind.} Wir werden späterhin noch ausführlich zu zeigen haben, dass auf jeder Fläche \(F_n\) eines Geschlechtes \(p>0\) Integrale dieser Gattung thatsächlich existieren. Man wird dabei sehen, dass für diese Gattung die Unstetigkeitspunkte der unter dem Integralzeichen (1) stehenden Function \(R(w, z)\) durchgehends in den Verzweigungspunkten von \(F_n\) liegen, woselbst sie überdies ganz bestimmte Multiplicitäten haben müssen. Dieserhalb kommen wir stets zu einem nicht der ersten Gattung angehörigen Integrale \(j\), wenn \(R(w, z)\) nicht in dieser speciellen Art auf \(F_n\) unendlich wird. Jedenfalls können wir (um hier noch weiter zu sondern) die in (1) unter dem Integralzeichen stehende Grösse in der Umgebung einer bei \(z_0\) gelegenen Stellen\Sic{k085} näherungsweise in der Gestalt darstellen:
\[\frac{a_\nu d(z-z_0)}{(z-z_0)^{\nu}}+\frac{a_{\nu-1}d(z-z_0)}{(z-z_0)^{\nu-1}}+\cdots+\frac{a_1d(z-z_0)}{z-z_0}+a_0d(z-z_0),\tag{2}\]
für \((z-z_0)\) die \Go{de-f-I-497}{p. 497} getroffenen Bestimmungen aufrecht erhalten. Hier scheiden wir nun, wofern \(\nu\geqq 1\), den Fall \(a_1=0\) vom anderen, wo \(a_1\) eine von Null verschiedene Constante ist. Daher die fernere Einteilung der Integrale: \emph{Wir benennen (1) als ein Integral der zweiten Gattung, wenn es auf der \(F_n\) nur algebraische Unstetigkeitspunkte besitzt; wir benennen es als ein solches von der dritten Gattung, wenn es ausser etwaigen algebraischen Unstetigkeitspunkten auch noch logarithmische besitzt.} In der That liefert (2) im Falle \(a_1\gtrless 0\) für \(j\) bei \(z_0\) ein Glied \(a_1\log(z-z_0)\). Den hierbei auftretenden Coefficienten \(a_1\) nennt man das logarithmische Residuum des in Rede stehenden Unstetigkeitspunktes und hat, wie wir nebenher bemerken, den Satz, dass die Summe der Residuen, die für die sämtlichen logarithmischen Unstetigkeitspunkte irgend eines einzelnen Integrals dritter Gattung eintreten, verschwindet\Fn{Cf. \Name{Neumann}, p. 203.}. Ein einfachstes Integral zweiter Gattung würde offenbar das sein, welches an einer bei \(z_0\) gelegenen Stelle der \(F_n\) unstetig wird, wie \(\frac{1}{z-z_0}\), im \NFolio{I}{502}übrigen aber auf der \(F_n\) allenthalben stetig ist. Wir könnten es als ein elementares Integral zweiter Gattung benennen; in der That werden wir später Integrale dieser Art herstellen und ausführlich zu untersuchen haben. Endlich wäre ein einfachstes Integral dritter Gattung ein solches mit nur zwei logarithmischen Unstetigkeitspunkten \(z_1\), \(w_1\) und \(z_2\), \(w_2\), in denen sich \(j\) verhält wie \(\log(z-z_1)\) bez. \(-\log(z-z_2)\), während sonstige Unstetigkeitspunkte für \(j\) auf der \(F_n\) nicht auftreten. Auf Integrale dieser Art werden wir gleichfalls bald noch zurückkommen; indessen verschieben wir ihre gründlichere Besprechung bis in einen späteren Abschnitt.

Etwas ausführlicher gehen wir hier auf die Periodicität der Integrale \(j\) ein, um späterhin bei der Untersuchung derselben nicht noch einmal verweilen zu müssen. Das Geschlecht unserer Fläche \(p>0\) vorausgesetzt, kann man auf derselben immer geschlossene Curven ziehen, die sich ohne Zerreissen nicht auf einen Punkt zusammenziehen lassen. \emph{Führen wir ein vorliegendes Integral \(j\) von einem Punkte dieser geschlossenen Curve über deren ganze Länge bis zum Ausgangspunkte zurück, so hat dasselbe einen Wertzuwachs gewonnen, den man als eine Periode von \(j\) bezeichnet}\Fn{Es ist diese Begriffsbestimmung genau in Übereinstimmung mit der \Go{de-f-I-27}{p. 27} und 28 im besonderen Falle \(p=1\) abgegebenen Definition der Perioden.}. Jene geschlossene Curve benennen wir als die bezügliche Periodenbahn und haben den Satz, dass bei einem Integral der ersten oder zweiten Gattung die Periode unverändert ihren Wert behält, wenn wir die Periodenbahn irgend welcher ohne Zerreissen vor sich gehender Gestaltsänderung auf der \(F_n\) unterwerfen. Bei einem Integral dritter Gattung \(j\) müssen wir immer auch noch auf die logarithmischen Unstetigkeitspunkte Rücksicht nehmen. Umkreisen wir einen einzelnen solchen, etwa bei \(z_0\) gelegenen, im positiven Sinne, so wird \(j\) um die additive Constante \(2a_1\pi i\) wachsen, wenn sich \(j\) dortselbst wie \(a_1\log(z-z_0)\) verhält. Hier werden wir also eine gerade vorliegende Periodenbahn nicht über einen logarithmischen Unstetigkeitspunkt von \(j\) hinüberziehen dürfen, wenn die bezügliche Periode bei der Verschiebung der Bahn eine Wertänderung nicht erfahren soll.

Geschlossene Wege bezeichneter Art, die zu Periodenbahnen tauglich sind, haben wir nun vor allen Dingen in den Curven \(a_i\), \(b_i\) vor uns, welche (im Verein mit den Linien \(c_i\)) in \Go{de-fig-1-091}{Fig. 91}, \Go{de-f-I-495}{p. 495}, das normale Querschnittsystem unserer \(F_n\) bildeten. Möge ein vorliegendes Integral, in der Pfeilrichtung der \Go{de-fig-1-091}{Fig. 91} über die Curve \(a_i\) geführt, um die Periode \(\omega_1^{(i)}\) zunehmen, desgleichen, über \(b_i\) geführt, um \NFolio{I}{503}die Periode \(\omega_2^{(i)}\). Finden wir dann als Wert unseres Integrales für einen gerade betrachteten Punkt der Fläche \(j\), \emph{so ist der allgemeinste durch analytische Fortsetzung erreichbare Wert des Integrales in diesem Punkte der \(F_n\) durch:}
\[j'=j+\sum_{i=1}^{p}\alpha_i\omega_1^{(i)}+\sum_{i=1}^{p}\beta_i\omega_2^{(i)}\tag{3}\]
\emph{gegeben, wobei die \(\alpha\), \(\beta\) irgend welche ganze Zahlen sind.} Hinzusetzen müssen wir natürlich noch, dass für Integrale dritter Gattung \(j\) überdies auch noch solche additive Constante hinzukommen, die von Umkreisungen der logarithmischen Unstetigkeitspunkte herrühren.

Der Beweis dieser Behauptung gestaltet sich allgemein gerade so, wie er sich oben \Go{de-f-I-28}{p. 28} u. f. im Specialfall \(p=1\) ableisten liess. Wir denken \(F_n\) durch das normale Querschnittsystem (\Go{de-fig-1-091}{Fig. 91}, \Go{de-f-I-495}{p. 495}) in eine einfach zusammenhängende Fläche zerschnitten. In derselben sind alsdann die Integrale erster und zweiter Gattung (um hier der Kürze wegen nur von diesen zu handeln) eindeutige Functionen des Ortes. Inzwischen wird das einzelne gerade betrachtete Integral \(j\) in einander gegenüberliegenden Uferpunkten der Schnitte \(a_i\), \(b_i\), \(c_i\), allgemein zu reden, nicht die gleichen Werte haben. So wird zunächst am Ende der Linie \(b_i\) der Wert von \(j\) um \(\omega_2^{(i)}\) grösser sein, als am Ursprung von \(b_i\). Da man aber den Kreuzungspunkt der Periodenbahn \(b_i\) mit \(a_i\) beliebig nach rechts oder links über \(a_i\) hinschieben kann, ohne den Wert \(\omega_2^{(i)}\) dadurch zu ändern, so bemerken wir, \emph{dass \(j\) zu beiden Ufern des Schnittes \(a_i\) allenthalben die constante Wertdifferenz \(\omega_2^{(i)}\) aufweist,} und zwar ist dieses der Betrag, um welchen der Wert des Integrals \(j\) am rechten Ufer den am linken Ufer stattfindenden übertrifft. Durch leichte Fortsetzung\Fn{Man vergleiche hier übrigens allenthalben die ausführlichen Darlegungen in \Name{Neumann}, Kap. 8 und 9.} dieser Überlegung bemerkt man, dass auch längs \(c_i\) unser auf die zerschnittene Fläche eingeschränktes Integral \(j\) eine constante Wertdifferenz aufweist; \emph{diese aber ist in einfachster Weise stets Null,} wie man durch Aufstellung der Werte von \(j\) in den drei an die Mündung von \(c_i\) in \(a_i\) sich heranziehenden Spitzen der zerschnittenen \(F_n\) beweist. \emph{Endlich besitzt \(j\) längs des Schnittes \(b_i\) die constante Wertdifferenz \(\omega_1^{(i)}\),} und zwar ist dies zufolge der \Go{de-fig-1-091}{Fig. 91} der Betrag, um welchen der Wert von \(j\) am \emph{linken} Ufer von \(b_1\)\Sic{k086} den im gegenüberliegenden Punkte stattfindenden Wert \(j\) übertrifft. --- Haben wir jetzt in irgend einem Punkte der \(F_n\) den Integralwert \(j\) erreicht und beschreiben von hier aus in der unzerschnittenen \(F_n\) eine beliebige \NFolio{I}{504}Periodenbahn, so möge nach Durchlaufung derselben \(j\) in \(j'\) übergegangen sein. Da brauchen wir dann nur abzuzählen, wie oft und in welcher Richtung diese Periodenbahn die einzelnen Curven \(a_i\), \(b_i\) schneidet, um direct die ganzen Zahlen \(\alpha\), \(\beta\) der Relation (3) zu gewinnen, welche \(j'\) mit \(j\) verknüpft. Dass übrigens durch geeignete Periodenwege auch \emph{jede} Combination ganzer Zahlen \(\alpha_i\), \(\beta_i\) erreicht werden kann, dürfte auf Grund der hiermit gegebenen Deduction ohne weiteres evident sein.

Zum Schlusse müssen wir noch ganz besonders betonen, dass wir gerade wie im vorigen Paragraphen für die algebraischen Functionen nun auch für die Integrale der Fläche \(F_n\) eine independente Definition aufstellen können. \emph{Es möge nämlich in \(j\) eine Function von \(z\) vorliegen, die auf der \(F_n\) überall stetig ist, höchstens abgesehen von einer endlichen Anzahl besonderer Punkte der \(F_n\), in denen \(j\) entweder algebraisch von ganzzahliger Ordnung oder logarithmisch unendlich wird, habe ferner die so beschränkte Function \(j\) die Eigenschaft, bei Durchlaufung eines geschlossenen Weges auf der unzerschnittenen \(F_n\), allgemein zu reden, eine additive Constante anzunehmen, so ist sie ein Integral der Riemann'schen Fläche \(F_n\) im voraufgehend erklärten Sinne dieses Wortes.} In der That wird ja die Ableitung \(\frac{dj}{dz}\) eine eindeutige Function auf der \(F_n\), und man erkennt überdies sofort an \(\frac{dj}{dz}\) alle charakteristischen Eigenschaften einer algebraischen Function der \(F_n\). Es ist sonach \(\frac{dj}{dz}=R(w, z)\), wodurch für die hier definierte Function \(j\) direct die Darstellung (1) gewonnen ist.

\SecHead{\SecMark{1-3-1-s4}{§ 4. Die zur betrachteten Fläche Fₙ gehörenden Potentiale}}{§ 4.}{Die zur betrachteten Fläche \(F_n\) gehörenden Potentiale.}
Es sei jetzt durch \(w\) irgend eine der in den voraufgehenden beiden Paragraphen betrachteten Functionen bezeichnet, d. i. entweder eine algebraische Function der Fläche oder das Integral einer solchen. Wir wollen dann \(w\) in seinen reellen und imaginären Bestandteil spalten, indem wir \(w=u+iv\) schreiben, und setzen zugleich für die unabhängige Variabele \(z\) deren entsprechenden Ausdruck \(z=x+iy\). Der somit vollzogene Schritt ist nicht nur für den Gang unserer weiterhin einzuschlagenden Entwicklung erforderlich, sondern er ist überhaupt von fundamentaler Bedeutung für die Riemann'sche Theorie der algebraischen Functionen. Jetzt werden nämlich \(u\) und \(v\) reelle Functionen der beiden unabhängigen reellen Variabelen \(x\), \(y\) sein, und zwar genügen \(u\) und \(v\) als solche sehr bekannter Weise\Fn{Vergl. \Name{Neumann} p. 12.} den Differentialgleichungen:
\NFolio{I}{505}\[\frac{\partial u}{\partial x}=\frac{\partial v}{\partial y},\quad \frac{\partial u}{\partial y}=-\frac{\partial v}{\partial x},\tag{1}\]
\[\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0,\quad \frac{\partial^2v}{\partial x^2}+\frac{\partial^2v}{\partial y^2}=0.\tag{2}\]
Aber man benennt Integrale \(u\) der Differentialgleichung (2) im Sprachgebrauch der mathematischen Physik als \emph{Potentiale.} Durch Spaltung von \(w\) in die Potentiale \(u\) und \(v\) haben wir also Anschluss gewonnen an die Anschauungsweisen der mathematischen Physik, was geschichtlich für die Entwicklung der Riemann'schen Theorie von grösster Bedeutung gewesen ist\Fn{Man vergl. die Vorrede der \Go{de-f-I-493}{p. 493} genannten Schrift von \Name{Klein}.}.

Die Wichtigkeit der Einführung der Potentiale für unsere ferneren Entwicklungen wird in den weiter folgenden Paragraphen hinreichend evident werden. Hier haben wir vorab noch einige allgemeine, sie betreffende Begriffsbestimmungen und Erklärungen abzugeben. Indem wir vor allem daran festhalten, dass \(w\) eine zu unserer \(F_n\) gehörende Function sein sollte, werden wir die bezüglichen Potentiale \(u\) und \(v\) gleichfalls als zur Fläche \(F_n\) gehörig bezeichnen. Dabei sollen immer solche zwei der \(F_n\) zugehörige Potentiale \(u\) und \(v\), welche in \((u+iv)\) eine Function der Fläche ergeben, als \emph{conjugierte Potentiale} bezeichnet werden. Es ist dann besonders folgereich, \emph{dass jedes Potential sein conjugiertes Potential bis auf eine additive Constante eindeutig bestimmt;} in der That stellt sich z. B. \(v\) auf Grund der Relationen (1) durch \(u\) in der Form:
\[v=\int\limits_{x_0, y_0}^{x, y}\left(\frac{\partial u}{\partial x}dy-\frac{\partial u}{\partial y}dx\right)\tag{3}\]
dar, wo wegen (2) unter dem Integralzeichen ein exactes Differential steht und nur die untere irgendwie anzunehmende Integrationsgrenze durch \(u\) allein noch nicht näher bestimmt ist\Fn{Vergl. \Name{Neumann} p. 388 u. f.}.

Die zu den algebraischen Functionen der \(F_n\) gehörenden Potentiale benennen wir als \emph{algebraische Potentiale} der Fläche und sprechen in ganz analoger Weise den Integralen entsprechend kurz von \emph{Potentialen erster, zweiter und dritter Gattung} der Fläche \(F_n\). Alle diese Potentiale sind auch einer unabhängigen Definition fähig, wie wir späterer Verwendung halber insbesondere für die Potentiale erster und zweiter Gattung noch näher ausführen. \emph{Ein Potential \(u\), das auf der \(F_n\) überall stetig ist und bei Durchlaufung von eigentlichen Periodenwegen, allgemein gesagt, um eine Constante wächst, ist ein solches der ersten} \NFolio{I}{506}\emph{Gattung.} Es wird nämlich das conjugierte Potential \(v\) in einem solchen Falle wegen (3) den nämlichen Charakter wie \(u\) besitzen, so dass \((u+iv)\) sich auf Grund der im voraufgehenden Paragraphen entwickelten Sätze als Integral erster Gattung zu erkennen giebt. Ferner aber: \emph{Haben wir in \(u\) ein Potential, das auf \(F_n\) überall stetig ist, mit Ausnahme einer endlichen Zahl von Punkten, in deren einzelnem dasselbe unstetig wird, wie der reelle Teil einer gewissen Function}
\[\frac{a_\nu}{(z-z_0)^{\nu}}+\frac{a_{\nu-1}}{(z-z_0)^{\nu-1}}+\cdots+\frac{a_1}{z-z_0}+a_0\tag{4}\]
\emph{mit ganzzahligem \(\nu\), und besitzt \(u\) überdies die wiederholt gekennzeichnete Periodeneigenschaft, so haben wir in ihm ein Potential zweiter Gattung vor uns.} Insonderheit kann es vorkommen, dass ein Potential zweiter Gattung \(u\) auf der unzerschnittenen \(F_n\) \emph{eindeutig} ist (was, wie wir sehen werden, bei den Potentialen erster Gattung nicht eintreten kann); dann wird aber das conjugierte Potential \(v\) zufolge seiner Integralform (3) im allgemeinen noch ein solches sein, das bei der Durchlaufung von Periodenwegen um Constante zunimmt\Fn{Nur erst solche Potentiale \(u\) der in Rede stehenden Art, deren conjugierte Potentiale gleichfalls eindeutig sind, sind algebraische.}. Es wird im speciellen weiterhin ein solches eindeutiges Potential zweiter Gattung der \(F_n\) eine wesentliche Rolle spielen, das nur in einem, beliebig vorzuschreibenden Punkte der Fläche \(F_n\) unstetig wird, und zwar wie der reelle Teil von \(\frac{c}{z-z_0}\), unter \(z_0\) den zum Unstetigkeitspunkte gehörigen Wert von \(z\) verstanden; wir bezeichnen dieses Potential weiterhin als ein \emph{elementares Potential zweiter Gattung.} --- Es würde schliesslich nicht schwer halten, hier auch noch die Potentiale dritter Gattung einer directen Definition zu unterziehen.

Wir arbeiten im folgenden gelegentlich mit einer geometrischen Versinnlichung unserer Potentiale \(u\) durch gewisse Flächen. Indem uns die Ebene der complexen Variabelen \(z\) nach Spaltung von \(z\) in \(x\) und \(y\) zur Coordinatenebene \(x\), \(y\) geworden ist, wollen wir jetzt im Nullpunkte \(x=y=0\) senkrecht zu dieser Ebene eine dritte Coordinatenaxe errichten, welche wir nun gleich wieder als \(z\)-Axe benennen, da die Bezeichnung \(z\) für die complexe Variabele \((x+iy)\) zuvörderst nicht in Betracht kommt. Liege nun ein Potential \(u\) vor, \emph{so versinnlichen wir dasselbe vermöge der durch:}
\[z-u(x, y)=0\tag{5}\]
\emph{dargestellten Fläche.} Wir haben darin eine zusammenhängende Fläche, die sich senkrecht über allen Unstetigkeitspunkten von \(u\) in charakteristischer \NFolio{I}{507}Weise ins Unendliche zieht\Fn{Modelle solcher Flächen sind für einige besondere Potentiale von Hrn. \Name{Dyck} angefertigt und im Brill'schen Verlage (Darmstadt) erschienen.}, die ferner von der einzelnen \(z\)-Ordinate jedesmal in \(n\) oder unendlich vielen Punkten durchstossen wird, je nachdem \(u\) auf der \(F_n\) eindeutig oder unendlich-vieldeutig ist.

Sei unser Potential \(u\) in der Umgebung irgend eines Punktes der \(F_n\) mit den Coordinaten \(x_0\), \(y_0\) stetig, so können wir es für diese Umgebung nach dem Taylor'schen Satze in eine Reihe entwickeln. Indem wir dabei noch \(u(x_0, y_0)=u_0=z_0\) schreiben, finden wir in der Nähe des Punktes \(x_0\), \(y_0\), \(z_0\) unsere Fläche (5) dargestellt durch:
\[\begin{gathered} (z-z_0)=(x-x_0)\frac{\partial u_0}{\partial x_0}+(y-y_0)\frac{\partial u_0}{\partial y_0}\\ +\frac{1}{2}\left\{(x-x_0)^2\frac{\partial^2u_0}{\partial {x_0}^2}+2(x-x_0)(y-y_0)\frac{\partial^2u_0}{\partial x_0\partial y_0}+(y-y_0)^2\frac{\partial^2u_0}{\partial {y_0}^2}\right\}+\cdots \end{gathered}\tag{6}\]
Wir wollen auf Grund dieser Gleichung eine einfache geometrische Interpretation der Differentialrelation (2) \Go{de-f-I-505}{p. 505} entwickeln. Das Bündel der Geraden des Raumes der \(x\), \(y\), \(z\) durch den Punkt \(x_0\), \(y_0\), \(z_0\) ist dargestellt durch:
\[\frac{x-x_0}{\alpha}=\frac{y-y_0}{\beta}=\frac{z-z_0}{\gamma},\tag{7}\]
wobei \(\alpha\), \(\beta\), \(\gamma\) drei endliche Verhältnisgrössen sind. Wollen wir unter diesen Geraden insbesondere die Haupttangenten der Fläche (6) im Punkte \(x_0\), \(y_0\), \(z_0\) haben, d. i. diejenigen Linien, welche an der fraglichen Stelle drei auf einander folgende Punkte mit der Fläche gemein haben, so müssen wir in (6) \(x-x_0=\varkappa\alpha\), \(y-y_0=\varkappa\beta\), \(z-z_0=\varkappa\gamma\) substituieren, alsdann die linke Seite von (6) nach Potenzen des Parameters \(\varkappa\) ordnen und die Coefficienten von \(\varkappa\) und \(\varkappa^2\) mit Null identisch setzen. Solchergestalt ergeben sich für \(\alpha\), \(\beta\), \(\gamma\) die beiden homogenen Gleichungen:
\[\begin{gathered} \alpha\frac{\partial u_0}{\partial x_0}+\beta\frac{\partial u_0}{\partial y_0}-\gamma=0,\\ \alpha^2\frac{\partial^2u_0}{\partial {x_0}^2}+2\alpha\beta\frac{\partial^2u_0}{\partial x_0\partial y_0}+\beta^2\frac{\partial^2u_0}{\partial {y_0}^2}=0. \end{gathered}\tag{8}\]
Gleichung (2) \Go{de-f-I-505}{p. 505} besagt nun, dass die Wurzeln \(\frac{\alpha}{\beta}\) der zweiten dieser beiden Gleichungen stets reell sind, und dass deren Product der \Sic{k087}Einheit gleich ist. Dies heisst aber geometrisch: \emph{Unsere Fläche (6) ist im betrachteten Punkte \(x_0\), \(y_0\), \(z_0\) (und also in jedem nicht singulären Punkte) hyperbolisch gekrümmt, und es geben ihre beiden dort stattfindenden Haupttangenten, auf die \(xy\)-Ebene projiciert, zwei einander senkrecht schneidende Gerade.} Hiermit ist die beabsichtigte Interpretation der Gleichung (2) gefunden.

\NFolio{I}{508}\SecHead{\SecMark{1-3-1-s5}{§ 5. Formulierung des Existenztheorems bei beliebig gegebener Riemann'scher Fläche Fₙ. Plan des Beweises}}{§ 5.}{Formulierung des Existenztheorems bei beliebig gegebener Riemann'scher Fläche \(F_n\). Plan des Beweises.}
In den voraufgehenden Erörterungen war \(F_n\) überall diejenige Riemann'sche Fläche über der \(z\)-Ebene, welche der ursprünglich vorgelegten irreducibelen Relation \(f(w, z)=0\) entsprach. In unseren späteren Entwicklungen wird aber die Sachlage umgekehrt die sein, dass uns \(n\)-blättrige Riemann'sche Flächen über einer Ebene \emph{independent} vorgelegt sind, ohne dass von vornherein irgend eine Relation \(f(w, z)=0\) bekannt wäre, für welche die einzelne solche Fläche ein Mittel der Versinnlichung wäre. In der That können wir uns ja ganz unabhängig, nämlich auf rein geometrischem Wege über der \(z\)-Ebene eine \(n\)-blättrige, zusammenhängende Riemann'sche Fläche \(F_n\) mit einer endlichen Anzahl irgend wie gelegener Verzweigungspunkte und mit irgend wie geregeltem Blätterzusammenhange construiert denken und haben jetzt offenbar umgekehrt die Fragestellung auszusprechen: \emph{Gehört zu der so gegebenen Fläche \(F_n\) stets ein wirklich existierendes System von algebraischen Functionen und Integralen, wie wir ein solches in den voraufgehenden Paragraphen für die dort zu Grunde liegende \(F_n\) kennen lernten?}

Es ist nun ein Fundamentalsatz von Riemann's Theorie der algebraischen Functionen, dass diese Frage thatsächlich in \emph{bejahendem} Sinne zu beantworten ist, dass also zur gegebenen \(F_n\) wirklich immer ein solches System von Functionen gehört, \emph{welches letztere demgemäss durch die \(F_n\) geradezu als definiert angesehen werden kann.} Wir werden fortan den somit ausgesprochenen Grundsatz der Riemann'schen Theorie kurz als das „Existenztheorem“ bezeichnen. Trotz der principiellsten Wichtigkeit, welche man bei unseren ferneren, die elliptischen Modulfunctionen betreffenden Entwicklungen dem Existenztheoreme zuerkennen muss, bleibt es für uns gänzlich ausgeschlossen, einen erschöpfenden Nachweis desselben hier zu erbringen. Es muss vielmehr genügen, dass wir auf die Hauptgesichtspunkte dieses Nachweises hindeuten, um uns sodann in Betracht aller weiteren Ausführungen auf die diesem Gegenstande gewidmeten Einzeldarstellungen zu beziehen. Vorab noch ein paar historische Bemerkungen.

\Name{Riemann} selbst glaubte (in seinen beiden \Go{de-f-I-492}{p. 492} genannten Abhandlungen) das Existenztheorem in einer hier nicht näher zu erörternden Weise vermöge einer der Variationsrechnung entstammenden Schlussweise zum Nachweis bringen zu können, welche schon lange in der Potentialtheorie der Ebene und des Raumes im Gebrauche war und von Riemann zu Ehren seines Lehrers Dirichlet als \emph{Dirichlet'sches Princip} bezeichnet wurde. Es ist indessen diese Schlussweise von \NFolio{I}{509}\Name{Weierstrass} als unzureichend erkannt worden, womit denn die von Riemann gegebene Begründung seines Existenztheorems hinfällig wurde. Inzwischen ist es den Herren \Name{Schwarz} und C. \Name{Neumann} gelungen, die betreffenden Sätze der Potentialtheorie und damit das Riemann'sche Existenztheorem in anderer Weise zu stützen\Fn{Vergl. die Zusammenstellung der bezüglichen Citate in Klein's Abhandlung, \emph{Neue Beiträge zur Riemann'schen Functionentheorie,} Math. Ann. Bd. 21 p. 156. --- In seiner Schrift über Riemann's Theorie hat Klein auf einen genauen Beweis des Existenztheorems überhaupt verzichtet und dafür diejenigen physikalischen Betrachtungen in den Vordergrund gerückt, aus welchen die sämtlichen dem Existenztheoreme verwandten Potentialsätze ursprünglich entstanden sind. Es giebt dies der Darstellung eine besondere Anschaulichkeit, auf die wir im Texte leider haben verzichten müssen, da wir nicht zu weit ausholen durften. Übrigens betrachtet Klein daselbst Functionen nicht nur auf solchen geschlossenen Flächen, die über einer Ebene ausgebreitet sind, sondern überhaupt auf beliebig im Raume verlaufenden geschlossenen Flächen. Die hierin liegende Verallgemeinerung ist für weitergehende functionentheoretische Untersuchungen durchaus wesentlich; für die im Texte zu gebenden Entwicklungen ist dieselbe aber nicht nötig und soll daher gleichfalls bei Seite gelassen werden. --- In neuerer Zeit hat Hr. \Name{Jules Riemann} in seiner Dissertation: \emph{Sur le problème de Dirichlet} (Paris, 1888) eine zusammenhängende Darstellung der Schwarz'schen Untersuchungen geliefert, während andrerseits die betreffenden Originalarbeiten durch das Erscheinen von \Name{Schwarz}' \emph{Gesammelten Mathematischen Abhandlungen} (Berlin, 1890, in 2 Bänden) in erhöhtem Masse zugänglich geworden sind. Vergl. insbesondere die Zusätze in Bd. 2 daselbst p. 356--362.}. Diese Arbeiten, die bis zum Beginn der siebziger Jahre zurückreichen, sind in dem Umfange, wie wir sie hier brauchen, (nämlich allein für geschlossene Flächen) 1884 mit der Veröffentlichung des öfter genannten Neumann'schen Werkes als abgeschlossen anzusehen. Daher werden wir, um die Hauptgesichtspunkte des in Rede stehenden Nachweises zu skizzieren, uns eng an das soeben genannte Werk anschliessen, auf welches wir dann bezüglich aller Einzelausführungen verweisen.

Dem Gesagten zufolge wird es sich zunächst nicht darum handeln, die Existenz von \emph{Functionen} auf unserer beliebig gewählten Fläche \(F_n\) zu beweisen, vielmehr haben wir zuvörderst mit den \emph{Potentialen} zu beginnen. Unter ihnen ist es das im vorigen Paragraphen definierte elementare Potential zweiter Gattung, welches wir zunächst gewinnen wollen, um von ihm aus ohne besondere Mühe die Potentiale erster und dritter Gattung abzuleiten. Sonach ist es unser nächstes Ziel, \emph{auf \(F_n\) die Existenz eines eindeutigen Potentials \(u\) zu beweisen, welches überall stetig ist, nur dass es in einem bei \(z_0\) gelegenen Punkte der Fläche sich gerade so verhält, wie der reelle Teil der Function} \(\frac{c}{z-z_0}\), unter \(c\) eine beliebige complexe Constante verstanden. Bemerken \NFolio{I}{510}wir sogleich, dass dieses Potential, wofern es überhaupt existiert, ein völlig bestimmtes ist. Gäbe es nämlich zwei Potentiale \(u'\) und \(u\) der geforderten Eigenschaft, so wäre ihre Differenz \((u'-u)\) ein eindeutiges Potential \emph{erster} Gattung, das in jenem bei \(z_0\) gelegenen Punkte den Wert Null hätte. Ein „eindeutiges“ Potential erster Gattung ist aber, wie wir \Go{de-f-I-523}{p. 523} zeigen werden, mit einer Constanten identisch, welche hier offenbar im speciellen den Wert Null besitzt.

Zum Beweise der Existenz des eben gemeinten Potentials zweiter Gattung hat man nun zwei wesentlich verschiedene Untersuchungen anzustellen, deren erstere wir gleich in folgender Weise skizzieren: Möge in irgend einem Blatte von \(F_n\) ein kreisförmiger Bereich \(K\) abgegrenzt sein, der zuvörderst weder in seinem Innern noch auf seinem Rande einen Verzweigungspunkt der \(F_n\) trägt. Auf der Peripherie von \(K\) denken wir eine stetige, im übrigen aber willkürliche Folge reeller Werte aufgetragen. Man kann dann zeigen: \emph{Es giebt im Bereiche \(K\) ein eindeutiges, überall stetiges Potential, welches stetig in die vorgeschriebenen Randwerte übergeht;} des ferneren aber: \emph{Es giebt auf \(K\) ein Potential, das alle soeben namhaft gemachten Eigenschaften besitzt, nur dass es in einem Punkte von \(K\) unstetig wird, wie der reelle Teil von} \(\frac{c}{z-z_0}\). Allgemein bezeichnet man das Problem der Bildung eines Potentials für einen Bereich \(B\) bei vorgeschriebenen Randwerten, sowie fest charakterisierten Unstetigkeitsstellen im Innern von \(B\), als „Randwertaufgabe“. Es ist der Charakter dieser Aufgabe, dass sie nur eine \emph{einzige} Lösung zulässt, wofern sie sich überhaupt auflösen lässt\Fn{Cf. \Name{Neumann} p. 393--396.}. Für den Kreis kann man, wie wir schon eben aussprachen, diese Lösung thatsächlich und zwar auf ziemlich einfache Weise angeben; wir werden dies im folgenden Paragraphen noch ausführlicher entwickeln.

Ist die Randwertaufgabe für kreisförmige Bereiche \(K\) wirklich gelöst, so ist sie dadurch zugleich für alle solche Bereiche mitgelöst, \emph{welche sich conform auf den Kreis \(K\) abbilden lassen.} Ein Fall ist hierbei für uns besonders wichtig. Möge der Mittelpunkt von \(K\) bei \(z=z_1\) gelegen sein, so schreibe man \(z'-z_1'=(z-z_1)^{\nu}\) und suche das conforme Abbild von \(K\) in der \(z'\)-Ebene auf. Dasselbe stellt offenbar einen \(\nu\)-fach überdeckten Kreis dar, wobei im Mittelpunkt ein Verzweigungspunkt eintritt, in welchem alle \(\nu\) über einander geschichteten Blätter cyclisch mit einander zusammenhängen. Solche \(\nu\)-fach überdeckten Bereiche werden wir weiterhin um die Verzweigungspunkte unserer \(F_n\) herum abzusondern haben. Auch für sie lässt sich also die Randwertaufgabe lösen, sobald wir dieselbe erst für einfach bedeckte Kreise \(K\) gelöst haben.

\NFolio{I}{511}An diesen ersten Teil unserer Untersuchung schliesst sich nun zwecks voller Erledigung des Existenztheorems eine zweite wesentlich anders geartete Überlegung. Wir denken auf \(F_n\) zwei Bereiche \(B_1\) und \(B_2\) eingegrenzt, die sich beliebig durch die verschiedenen Blätter der \(F_n\) hindurchziehen dürfen und irgend welche Verzweigungspunkte der \(F_n\) enthalten können. Wir setzen voraus, dass \(B_1\) und \(B_2\) zum Teil über einander greifen und solchergestalt einen kleineren, in einem oder mehreren Blättern von \(F_n\) gelegenen Bereich gemeinsam bedecken; heisse dieser kleinere Bereich \(b\), wärend\Sic{k088} \(B_1\) und \(B_2\) zusammengenommen den Bereich \(B\) formieren mögen. Jetzt bestehe die Voraussetzung, dass wir im Besitze einer Auflösungsmethode der Randwertaufgabe sowohl für \(B_1\) wie für \(B_2\) einzeln genommen sind. Man kann alsdann den Nachweis führen, \emph{dass sich auch für den durch Verschmelzung von \(B_1\) und \(B_2\) entspringenden Bereich \(B\) die Randwertaufgabe lösen lässt.} Dieser Existenzbeweis eines die Randwertaufgabe für \(B\) befriedigenden Potentials wird durch sogenanntes \emph{alternierendes Verfahren} geführt; den ganzen hiermit bezeichneten Ansatz benennt man als \emph{Combinationsmethode.} Wir werden diese Combinationsmethode im übernächsten Paragraphen in einem einfachsten Beispiele erläutern. Die mannigfaltigen, je nach der Gestalt der Bereiche \(B_1\) und \(B_2\) hier möglichen Einzelfälle können wir nicht alle ausführlich nennen und verweisen diesbezüglich wieder auf das Werk von \Name{Neumann} (Kap. 18).

Wie sich die beiden so gekennzeichneten Untersuchungen zum Existenzbeweise des Elementarpotentials zweiter Gattung auf der gegebenen \(F_n\) zusammenschliessen, liegt jetzt sehr nahe. Wir identificieren zunächst \(B_1\) und \(B_2\) mit zwei kreisförmigen Bereichen \(K_1\) und \(K_2\), für welche wir einzeln die Randwertaufgabe zu lösen vermögen, und werden letztere dann auch für den aus \(K_1\) und \(K_2\) durch Verschmelzung entspringenden Bereich \(B\) lösen können. Alsdann verschmelzen wir \(B\) aufs neue mit einem Kreise \(K_3\) und fahren so fort, unsere Fläche \(F_n\) dachziegelartig durch alle ihre Blätter hin mit Kreisscheiben zu überdecken, bis schliesslich keine Lücke mehr bleibt. Dabei werden wir natürlich immer, so oft wir uns einem Verzweigungspunkte angenähert haben, nicht eine einfache Kreisscheibe, vielmehr einen mehrfach überdeckten Kreis von oben beschriebener Art anzuhängen haben. Welche stetigen Randwertfolgen wir bei unserem grösser und grösser werdenden Bereiche \(B\) zur Herstellung zugehöriger Potentiale benutzen wollen, ist völlig in unser Belieben gestellt. Dagegen haben wir die Vorschrift, überall stetige Potentiale zu construieren, so lange der für das endlich zu erreichende Potential zweiter Gattung vorgeschriebene Unstetigkeitspunkt noch nicht innerhalb \(B\) gelegen ist. Haben wir aber \NFolio{I}{512}einmal den Bereich über diesen Punkt hinüber ausgedehnt, so müssen unsere Potentiale fortan an dieser Stelle in vorgeschriebener Weise unendlich werden, übrigens aber allenthalben stetig sein. Ist schliesslich in dieser Weise die Fläche \(F_n\) durch alle ihre Blätter hindurch mit Kreisscheiben völlig überdeckt (so dass jede Lücke und damit jeder Randpunkt verschwunden ist), so haben wir, wie man sofort bemerkt, damit von selbst am Schlusse gerade dasjenige Potential gewonnen, dessen Existenz wir beweisen wollten\Fn{Vergl. hier \Name{Neumann}, p. 454.}.

Unsere nächste Aufgabe ist jetzt, wie schon in Aussicht genommen, auf die beiden hier in Frage kommenden Specialuntersuchungen, nämlich auf die Lösung der Randwertaufgabe für kreisförmige Bereiche, sowie auf die Combinationsmethode noch ein wenig näher einzugehen.

\SecHead{\SecMark{1-3-1-s6}{§ 6. Lösung der Randwertaufgabe für kreisförmige Bereiche}}{§ 6.}{Lösung der Randwertaufgabe für kreisförmige Bereiche\Fn{Cf. \Name{Neumann}, Kap. 17.}.}
Indem wir jetzt zunächst einige ausführlichere Angaben über die Lösung der Randwertaufgabe für kreisförmige Bereiche machen, denken wir als Kreis \(K\) der Einfachheit halber den Einheitskreis der \(xy\)-Ebene gewählt und nehmen nun auf der Peripherie desselben irgend eine stetige Folge reeller Werte gegeben an. Es gilt dann, ein auf \(K\) überall stetiges und eindeutiges Potential \(u\) anzugeben, das stetig in die aufgepflanzten Randwerte übergeht. Wir verfahren zur Lösung dieser Aufgabe wie folgt.

\Figure{1-092}{Fig.~92.}
Ein beliebiger Punkt auf der Peripherie von \(K\) habe die Coordinaten \(x_0\), \(y_0\), ein beliebiger Punkt im Innern von \(K\) aber \(x\), \(y\). Die durch diese beiden Punkte zu legende Sehne des Kreises \(K\) werde durch den letzteren Punkt in die beiden Abschnitte \(t\) und \(t'\) zerlegt, wie hierneben in \Go{de-fig-1-092}{Fig. 92} angegeben. Der Quotient
\[\frac{t'}{t}=\frac{1-x^2-y^2}{(x-x_0)^2+(y-y_0)^2}\tag{1}\]
bildet dann, unter constanten \(x_0\), \(y_0\) als Function von \(x\), \(y\) gedeutet, wie man durch leichte Rechnung bestätigt, für das ganze Innere von \(K\) ein überall stetiges Potential; in den Randpunkten von \(K\) selbst wollen wir zuvörderst den Quotienten (1) noch nicht näher untersuchen. Wir bezeichnen jetzt den im Punkte \(x_0\), \(y_0\) vorgeschriebenen Randwert des gesuchten Potentials durch \(u_s\) und benennen zugleich ein bei \(x_0\), \(y_0\) liegendes Element des Randes von \(K\) durch \(ds\) (cf. \NFolio{I}{513}\Go{de-fig-1-092}{Fig. 92}). Wir bilden dann das Product \(\frac{t'}{t}u_sds\) und stellen, jetzt unter constant gedachten \(x\), \(y\), die nachfolgende Summe von solchen Potentialen her:
\[u(x, y)=\frac{1}{2\pi}\int\frac{t'}{t}u_sds,\tag{2}\]
geführt über die ganze Peripherie von \(K\)\Fn{Das auf der rechten Seite der Formel (2) stehende Integral, welches sich übrigens noch in eine ganze Reihe verschiedener Gestalten überführen lässt, heisst das \Name{Poisson}'sche. Man vergl. bezüglich dieser Benennung die Angaben von Schwarz in einer sogleich zu nennenden Arbeit in Crelle's Journal Bd. 74 p. 227.}. \emph{Die dergestalt erhaltene, im Innern von \(K\) überall stetige Function \(u(x, y)\) von \(x\) und \(y\) ist, wie wir nun behaupten, das gesuchte Potential \(u\).}

Dass wir es in (2) in der That mit einem Potentiale zu thun haben, ist an sich klar, weil jeder Factor \(\frac{t'}{t}\) ein solches vorstellt. Es ist also nur noch zu zeigen, dass das Potential (2) bei Annäherung an die Peripherie von \(K\) stetig in die dort aufgepflanzten Randwerte übergeht; wir ziehen zu solchem Ende eine von Hrn. \Name{Schwarz} angegebene Interpretation der Formel (2) heran\Fn{Vergl. Ges. Abhandlungen, II p. 360.}. In \Go{de-fig-1-092}{Fig. 92} ist auch noch die durch den Endpunkt des Elementes \(ds\) und den Punkt \(x\), \(y\) bestimmte Sehne des Kreises \(K\) gezogen, wobei nun das Bogenelement \(ds\) über den Punkt \(x\), \(y\) hinüber in das Element \(ds'\) projiciert erscheint. Dabei ist ersichtlich \(\frac{t'ds}{t}=ds'\), so dass wir Formel (2) in die nachfolgende Gestalt transformieren können:
\[u(x, y)=\frac{1}{2\pi}\int u_sds'=\frac{1}{2\pi}\int u_{s'}ds.\tag{3}\]
\emph{Der Wert von \(2\pi\cdot u(x, y)\) wird hiernach gefunden, indem man das Bogenelement \(ds\) mit demjenigen Randwerte \(u_{s'}\) multipliciert, welcher am anderen Endpunkte der durch die Lage von \(ds\) und den Punkt \(x\), \(y\) bestimmten Sehne stattfindet, und das so entstehende Differential \(u_{s'}ds\) über die Peripherie von \(K\) integriert.} Es bedarf nur einer kurzen Überlegung dieser Verhältnisse, um einzusehen, dass \(u(x, y)\) bei Annäherung des Punktes \(x\), \(y\) an einen Randpunkt von \(K\) in den gerade dort vorgeschriebenen Wert stetig übergeht. Die vorgelegte Aufgabe ist sonach in der That durch das in (2) gegebene Potential \(u(x, y)\) gelöst\Fn{Ob dabei das für das Innere von \(K\) definierte Potential \(u(x, y)\) auch auf dem Rande dieses Bereiches partielle Ableitungen nach \(x\) und \(y\) besitzt, sowie der Differentialgleichung (2) \Go{de-f-I-505}{p. 505} genügt, hängt augenscheinlich von den gewählten Randwerten ab. Es ist übrigens für uns nicht erforderlich, auf speciellere Fragen dieser Art hier einzugehen. Man vergl. vielmehr in diesem Betracht die bereits eben erwähnte Abhandlung von \Name{Schwarz}, \emph{Zur Integration der partiellen Differentialgleichung \(\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0\)}, Crelle's Journ. Bd. 74 (1871) oder Ges. Abh. II, p. 184, sowie auch die Abhandlung von \Name{Prym}, \emph{Zur Integration der partiellen Differentialgleichung \(\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0\)}, in Crelle's Journal, Bd. 73 (1871).}.

\NFolio{I}{514}Der Fall, dass für \(u\) im Inneren von \(K\) ein Unstetigkeitspunkt der von uns zu betrachtenden Art vorgeschrieben ist, erledigt sich jetzt mühelos. Möge \(u\) im Punkte \(z_0\) von \(K\) unstetig werden wie der reelle Teil von \(\frac{c}{z-z_0}\). Dieser reelle Teil \(u'\) giebt für \(K\) ein Potential ab, dessen Randwerte wir mit \(u_s'\) bezeichnen wollen, während die für \(u\) vorgeschriebenen Randwerte wie bisher \(u_s\) heissen. Wir bilden uns dann durch Subtraction der beiderseitigen Randwertfolgen die dritte \(u_s^{(0)}=u_s-u_s'\) und stellen auf Grund der soeben gewonnenen Regel das zu diesen Randwerten \(u_s^{(0)}\) gehörige auf \(K\) überall stetige Potential \(u^{(0)}\) auf. \emph{Alsdann ist offenbar}
\[u=u'+u^{(0)}\tag{4}\]
\emph{das von uns gesuchte Potential, dessen Existenz hiermit bewiesen ist.}

\SecHead{\SecMark{1-3-1-s7}{§ 7. Beschreibung der Combinationsmethode in einem speciellen Falle}}{§ 7.}{Beschreibung der Combinationsmethode in einem speciellen Falle.}
Um nun auch über den Inhalt der \emph{Combinationsmethode} kurz Bericht zu erstatten, nehmen wir an, dass die beiden im vorletzten Paragraphen mit \(B_1\) und \(B_2\) bezeichneten Bereiche in einfachster Weise Kreise \(K_1\), \(K_2\) seien, die sich in zwei Punkten \(P\), \(Q\) schneiden (cf. \Go{de-fig-1-093}{Fig. 93}). Wie wir soeben sahen, sind wir dann thatsächlich in der Lage, für \(K_1\) und \(K_2\) einzeln die Randwertaufgabe zu lösen. Dabei ist es jetzt besonders nützlich, für diese in \(K_1\) und \(K_2\) existierenden Potentiale auf die am Schluss von \Go{de-1-3-1-s4}{§ 4} (\Go{de-f-I-506}{p. 506}) geschilderte geometrische Interpretation der Potentiale zurückzukommen. Wir denken uns also ein einzelnes z. B. auf \(K_1\) existierendes Potential durch eine Fläche versinnlicht, welche über \(K_1\) schwebt und in eine über der Berandung von \(K_1\) hängende Randcurve eingespannt ist. Indem wir hier der Einfachheit wegen Unstetigkeitspunkte für die zu construierenden Potentiale innerhalb \(K_1\) (sowie auch \(K_2\)) nicht vorschreiben, wird die einzelne der eben gemeinten Flächen durch Angabe ihrer über der Peripherie von \(K_1\) schwebenden Randcurve völlig bestimmt sein.

\Figure{1-093}{Fig.~93.}
\NFolio{I}{515}Ehe wir vorwärts gehen, müssen wir vorerst noch auf eine Eigenschaft unserer Potentiale hindeuten, die wir sogleich anschauungsmässig mit Hilfe der bezüglichen Flächen skizzieren. \emph{Die beiden Punkte der einzelnen Fläche mit grösster und kleinster Ordinate \(z\) sind stets auf dem Rande derselben d. i. über der Peripherie von \(K_1\) zu finden, niemals im Innern der Fläche}\Fn{\Name{Neumann}, p. 395; man vergl. auch obige Entwicklung über die durchgängige hyperbolische Krümmung der Flächen (\Go{de-f-I-507}{p. 507}).}. Die über dem Rande von \(K_1\) für unsere Fläche stattfindenden Höhenschwankungen werden also durch den innern Verlauf der Fläche mehr und mehr ausgeglichen. Zieht man insbesondere durch das Innere der Fläche hindurch irgend eine Curve, so wird der Unterschied der Ordinaten \(z\) des höchsten und tiefsten Punktes der Fläche längs dieser Curve zum entsprechenden auf dem Rande stattfindenden Unterschied in einem Verhältnis stehen, dessen Zahlwert ein \emph{echter}, von der Einheit um eine \emph{endliche} Differenz verschiedener Bruch ist\Fn{Ueber die genauere Durchbildung und den Beweis dieser Angaben vergl. man \Name{Neumann}, Kap. 16 \Go{de-1-3-1-s3}{§ 3}, \Go{de-f-I-397}{p. 397} u. f.}. Wir brauchen kaum hinzuzufügen, dass diese zunächst an \(K_1\) angeknüpften Bemerkungen selbstverständlich in völlig gleicher Weise auch für \(K_2\) gelten.

Wie schon in Fig. 92\Sic{k089} angedeutet ist, soll der von \(K_1\) und \(K_2\) zugleich bedeckte Bereich \(b\) heissen, während durch Verschmelzung von \(K_1\) und \(K_2\) längs \(b\) der grössere Bereich \(B\) entstehe. Für die auf den beiden Peripherien durch die Punkte \(P\) und \(Q\) abgeschnittenen Bogen nehmen wir die in der Figur angegebenen Bezeichnungen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) auf. Nun ist uns längs der aus \(\alpha\) und \(\delta\) bestehenden Berandung von \(B\) eine stetige Folge reeller Werte gegeben, die wir längs \(\alpha\) und \(\delta\) bez. durch \(u_\alpha\) und \(u_\delta\) bezeichnen. Unsere Aufgabe ist, \emph{ein auf \(B\) überall stetiges und eindeutiges Potential zu bilden, das stetig in diese Randwerte \(u_\alpha\), \(u_\delta\) übergeht.} Wir verfahren zur Lösung derselben, wie folgt.

Längs \(\alpha\) denken wir uns die Werte \(u_\alpha\) als Ordinaten aufgetragen, denken sodann längs \(\gamma\) irgend welche stetige reelle Wertfolge \(u_\gamma\) willkürlich ausgewählt, nur dass sie über \(P\) und \(Q\) hinüber stetig in die Werte \(u_\alpha\) übergehen soll, und errichten die Werte \(u_\gamma\) gleichfalls als Ordinaten. Dergestalt ist über der Peripherie von \(K_1\) eine Randcurve beschrieben, in welche wir nunmehr die das bezügliche Potential \(u^{(1)}\) versinnlichende Fläche einspannen. Die längs \(\beta\) stattfindenden Werte von \(u^{(1)}\) mögen zusammengefasst \(u_\beta^{(1)}\) heissen; selbige bilden im Verein mit \(u_\delta\) eine längs des Randes von \(K_2\) vorgeschriebene stetige Folge reeller Werte. Wir spannen jetzt die diesen Randwerten entsprechende \NFolio{I}{516}Fläche über \(K_2\) aus, die uns das Potential \(u^{(2)}\) versinnliche; letztere Fläche wird dann mit der soeben schon über \(K_1\) ausgespannten Fläche über \(\beta\) zusammengeheftet sein. Umgekehrt bezeichnen wir nun wieder die Werte von \(u^{(2)}\) über \(\gamma\) durch \(u_\gamma^{(2)}\) und haben dann in \(u_\alpha\) und \(u_\gamma^{(2)}\) eine brauchbare Randwertfolge für \(K_1\); ihr entsprechend wollen wir über \(K_1\) eine neue Fläche ausspannen, die dem Potential \(u^{(3)}\) angehören möge. Dieses Potential benutzen wir dann gerade wie \(u^{(1)}\) für die Gewinnung eines neuen Potentials \(u^{(4)}\) für \(K_2\) u. s. w. In dieser Bildung von Potentialen abwechselnd für \(K_1\) und \(K_2\) nach der beschriebenen Regel besteht nun gerade die Combinationsmethode, die wir hier schildern wollten\Fn{Der Grundgedanke dieser Methode ist aus der mathematischen Physik hergenommen; wir erinnern z. B. daran, wie man sich den Ladungsprocess zweier einander influenzierender leitender Körper mit Elektricität vorstellt.}.

In der That lässt sich jetzt vor allen Dingen der Nachweis erbringen, dass der beschriebene Process ein \emph{convergenter} ist. Über \(K_1\) ist eine Reihe von Flächen ausgespannt, welche die Potentiale \(u^{(1)},\penalty300  u^{(3)},\penalty300  u^{(5)},\penalty300  \cdots\) versinnlichen. Der Unterschied zwischen zwei auf einander folgenden Flächen verschwindet, wie wir behaupten, mehr und mehr, je weiter wir in der Reihe fortgehen. Diese Flächen nähern sich also einer gewissen Ruhelage an, \emph{welche letztere für \(K_1\) eine eindeutige, überall stetige Function \(u^{(\infty)}=u_1\) von \(x\) und \(y\) definiert.} Man ziehe nämlich den Unterschied \(U^{(2k-1)}=u^{(2k+1)}-u^{(2k-1)}\) von zwei auf einander folgenden unter unseren Potentialen in Betracht und setze übrigens entsprechend \(U^{(2k)}=u^{(2k+2)}-u^{(2k)}\) für den Bereich \(K_2\). \(U^{(2k-1)}\) ist durch eine über \(K_1\) ausgespannte Fläche versinnlicht, die in Fig. 92\Sic{k090} linker Hand in den Bogen \(\alpha\) selbst eingespannt ist, rechts aber längs \(\gamma\) sich über die \(xy\)-Ebene erheben oder unter dieselbe herabsinken mag. Nach den über die Flächen unserer Art vorausgeschickten Bemerkungen sind die Höhenschwankungen der eben gemeinten Fläche \(U^{(2k-1)}\) längs \(\beta\) kleiner als die längs \(\gamma\) stattfindenden. Aber gerade über \(\beta\) ist die zu \(U^{(2k)}\) gehörende Fläche an die Fläche von \(U^{(2k-1)}\) angeheftet, während auf der andern Seite die Fläche von \(U^{(2k)}\) in den Bogen \(\delta\) selbst eingespannt ist. Wir schliessen jetzt umgekehrt, dass die Höhenschwankungen dieser letzteren Fläche über \(\gamma\) geringer sind, als diejenigen, welche dieselbe längs \(\beta\) zeigt. Da aber nun wieder über \(\gamma\) an diese Fläche die zu \(U^{(2k+1)}\) gehörende Fläche angeheftet ist, so erblickt man leicht das Resultat: Die Fläche von \(U^{(2k+1)}\), die übrigens linker Hand gleichfalls in den Bogen \(\alpha\) eingespannt ist, zeigt längs \(\gamma\) geringere Höhenschwankungen als die Fläche von \(U^{(2k-1)}\). Indem \NFolio{I}{517}wir den verticalen Unterschied zwischen dem höchsten und tiefsten Punkte dieser Flächen längs \(\gamma\) durch \(M(U_\gamma^{(2k+1)})\) bez. \(M(U_\gamma^{(2k-1)})\) bezeichnen, ist sonach:
\[M(U_\gamma^{(2k+1)})\leqq eM(U_\gamma^{(2k-1)}),\tag{1}\]
wobei wir noch besonders betonen, dass \(e\) hier einen von \(k\) unabhängigen echten, um eine endliche Differenz von der Einheit verschiedenen Bruch bedeuten darf. Nunmehr können wir das für \(K_1\) definierte Potential \(u^{(2k+1)}\) offenbar durch die Reihe
\[u^{(2k+1)}=u^{(1)}+U^{(1)}+U^{(3)}+\cdots+U^{(2k-1)}\tag{2}\]
darstellen. Da aber, wie wir wissen, der grösste und kleinste Wert eines auf \(K_1\) existierenden Potentials stets auf dem Rande von \(K_1\) sich findet, so hat man aus (1) die Folgerung zu ziehen, dass die unter (2) gegebene Reihe auch für unendlich wachsende Zahl \(k\) im ganzen Bereiche \(K_1\) eine endliche Summe \(u^{(\infty)}=u_1\) hat; denn dies trifft längs der ganzen Berandung von \(K_1\) zu.

Des näheren aber ergiebt sich aus (1) vermöge einer Überlegung, die wir hier nicht reproducieren können\Fn{Cf. \Name{Neumann}, p. 432 u. f.}, dass der Wert \(u_1\) dieser Summe eine in \(K_1\) überall stetige, eindeutige und der Differentialgleichung (2) \Go{de-f-I-505}{p. 505} genügende Grösse darstellt. In der That ist dieser letztere Umstand mit der blossen Endlichkeit der Grösse \(u_1\) noch keineswegs bewiesen. Freilich werden ja die Potentiale \(U^{(1)},\penalty300  U^{(3)},\penalty300  U^{(5)},\penalty300  \cdots\) oder, wie wir gleich sagen werden, die Flächen \(U^{(1)}, U^{(3)}, \cdots\), einzeln genommen, immer flacher und flacher sich gestalten, aber dennoch könnten sie in ihrer Summe (2) eine Fläche \(u^{(2k+1)}\) zusammensetzen, die mit wachsendem \(k\) immer mehr wellig wird, um schliesslich bei \(k=\infty\) zu einer Fläche zu werden, die in jedem endlichen, wenn auch noch so kleinen Teile Höhenschwankungen aufweist. Dann würde \(u_1\) im allgemeinen keine Ableitungen nach \(x\) und \(y\) besitzen und könnte also auch kein Integral der Differentialgleichung (2) \Go{de-f-I-505}{p. 505} vorstellen. Inzwischen ist das Eintreten derartiger Verhältnisse, wie man l. c. nachsehen wolle, ausgeschlossen, und wir werden also den Satz formulieren können: \emph{\(u_1\) stellt ein auf \(K_1\) überall stetiges, eindeutiges Potential dar.} --- Ein Gleiches beweist man in völlig analoger Weise für diejenige Grösse \(u_2\), der die Reihe der Potentiale \(u^{(2)},\penalty300  u^{(4)},\penalty300  u^{(6)},\penalty300  \cdots\) mehr und mehr zustrebt.

Um zum Schlusse zu kommen, bemerke man nunmehr, dass die Potentiale \(u^{(1)}\), \(u^{(2)}\), \(u^{(3)}, \cdots\) für den Bereich \(b\) mit den Randcurven \(\beta\) und \(\gamma\) zugleich definiert sind. Da wollen wir für beliebiges \(k\) die \NFolio{I}{518}Differenz zwischen \(u^{(2k)}\) und \(u^{(2k-1)}\) durch \(\overline{U}^{(k)}\) bezeichnen und in ihrem Verlauf über den Bereich \(b\) hin näher betrachten. Da \(u^{(2k)}\) und \(u^{(2k-1)}\) längs \(\beta\) dieselben Werte haben, so ist für jeden Punkt dieses Kreisbogens \(U^{(k)}=u^{(2k)}-u^{(2k-1)}=0\)\Sic{k091}. Längs \(\gamma\) ist \(u^{(2k-1)}\) allenthalben mit \(u^{(2k-2)}\) gleich; hier ist also
\[\overline{U}^{(k)}=u^{(2k)}-u^{(2k-2)}=U^{(2k-2)},\]
und nun wissen wir, dass bei unendlich wachsendem \(k\) die Werte von \(U^{(2k-2)}\) für den ganzen Bereich \(K_2\) und damit auch für alle Punkte der Curve \(\gamma\) gegen Null convergieren. Es wird demnach das Potential \(\overline{U}^{(\infty)}=u_2-u_1\) für die ganze Berandung von \(b\) und also auch für alle inneren Punkte dieses Bereichs verschwinden. Indem aber hiernach \(u_1\) und \(u_2\) auf dem von \(K_1\) und \(K_2\) gemeinsam bedeckten Bereiche \(b\) identisch ausfallen, \emph{stellen sie, zusammen betrachtet, ein einziges für den ganzen Bereich \(B\) definiertes eindeutiges, überall stetiges Potential dar. Dass dieses nun gerade das verlangte Potential ist,} geht aus unserer anfänglichen Entwicklung ohne weiteres hervor.

Wir haben solcherweise in einem speciellen Falle alle diejenigen Gesichtspunkte namhaft gemacht, welche auch bei einem erschöpfenden Nachweise des Existenztheorems sich als ausreichend erweisen. Solches wird man in der That bei dem Studium des Neumann'schen Werkes bemerken.

\SecHead{\SecMark{1-3-1-s8}{§ 8. Herstellung der Potentiale dritter und erster Gattung}}{§ 8.}{Herstellung der Potentiale dritter und erster Gattung.}
Indem wir jetzt zu unserer beliebig gewählten Riemann'schen Fläche \(F_n\) zurückkehren, dürfen wir zufolge des nun vollendeten Excurses annehmen, dass auf derselben thatsächlich ein eindeutiges Potential zweiter Gattung \(u\) existiert, welches nur in einem bei der willkürlich gewählten Stelle \(z_0\) gelegenen Punkte der \(F_n\) unstetig wird, wo es sich wie der reelle Teil von \(\frac{c}{z-z_0}\) verhält. Dieses Potential \(u\) lässt sich nun leicht noch so umgestalten, dass wir von ihm aus ohne Mühe die Potentiale erster und dritter Gattung der \(F_n\) gewinnen können. Man wolle zu dem Ende \(u\) mit der unendlich kleinen \emph{reellen} Zahl \(da\) multiplicieren und \(uda=u_{z_0}\) setzen, während man andrerseits das Product der endlichen complexen Constanten \(c\) mit \(da\) als complexes Differential \(dz_0=cda\) schreibe. Man bemerkt ohne weiteres: \emph{Das Elementarpotential \(u_{z_0}\) ist auf der \(F_n\) bis auf jenen bei \(z_0\) gelegenen Punkt überall eindeutig, stetig und mit \(dz_0\) von gleicher Grössenordnung; in dem einen soeben ausgeschlossenen Punkte verhält es sich aber wie der reelle Teil von \(\frac{dz_0}{z-z_0}\).} Betonen wir noch ausdrücklich, dass dieses \NFolio{I}{519}Elementarpotential \(u_{z_0}\) durch das Differential \(dz_0\) und Angabe seines Unstetigkeitspunktes auf der \(F_n\) eindeutig bestimmt ist (cf. \Go{de-f-I-510}{p. 510}).

Um jetzt wieder mit Grössen endlicher Ordnung zu thun zu haben, müssen wir unendlich viele solche Potentiale \(u_{z_0}\) zusammen addieren. Wir wollen solches in zwei charakteristisch unterschiedenen Weisen hier wirklich durchführen. Möge man zuvörderst auf der Fläche \(F_n\) das Differential \(dz_0\) am Unstetigkeitspunkte \(z_0\) von \(u_{z_0}\) antragen, um das solchergestalt vom fraglichen Punkte bei \(z_0\) zum benachbarten \((z_0+dz_0)\) führende Linienelement fortan als Axe des Potentials \(u_{z_0}\) zu bezeichnen. Diese Axe ist alsdann durch ihren Anfangspunkt auf der \(F_n\), ihre Länge und Richtung völlig bestimmt, und wir bemerken jetzt weiter, \emph{dass das Elementarpotential zweiter Gattung \(u_{z_0}\) seinerseits durch Angabe seiner Axe eindeutig bestimmt ist.} Nun wollen wir einerseits Elementarpotentiale unserer Art in unendlicher Zahl derart an einander reihen, dass der Anfangspunkt der Axe jedes folgenden Potentials mit dem Endpunkt der Axe des ihm voraufgehenden coincidiert, wobei sich dann alle in Betracht kommenden Axen etwa, wie \Go{de-fig-1-094}{Fig. 94} anzeigt, zu einer gebrochenen Linie zusammensetzen, die von \(z_0=a\) nach \(z_0=b\) hinführen möge. Wir wollen diese Massnahme kurz als „axiale“ Aneinanderreihung von Elementarpotentialen \(u_{z_0}\) bezeichnen. Andrerseits denke man sich die soeben zur Verwendung gekommenen Axen etwa um ihre Anfangspunkte samt und sonders in der Richtung wachsender Winkel um 90° gedreht, so erhalten wir die schon gezogene Linie von \(z_0=a\) nach \(z_0=b\) mit lauter gegen sie senkrecht verlaufenden Axen besetzt, wie \Go{de-fig-1-095}{Fig. 95} zeigt. Hierbei sprechen wir dann von einer „transversalen“ Aneinanderreihung der diesen Axen zugehörigen Potentiale\Fn{Man vergl. hier, namentlich auch wegen der Beziehungen der beiden in Aussicht genommenen Massnahmen zur mathematischen Physik (Aneinanderreihung magnetischer Moleküle), die bezüglichen Angaben von \Name{Klein} im 21\textsuperscript{ten} Bande der Mathem. Ann. p. 161 und 162. Bei \Name{Neumann} (Kap. 18) wird der Existenzbeweis zunächst nicht auf das Elementarpotential zweiter Gattung gerichtet, vielmehr auf die Potentiale dritter Gattung, die wir erst aus denen der zweiten herstellen.}.

\Figure{1-094}{Fig.~94.}
\Figure{1-095}{Fig.~95.}
Die axiale Aneinanderreihung erledigt sich jetzt sehr einfach. Möge die Kette der an einander gehängten Axen, wie wir schon annahmen, bei \(z_0=a\) beginnen und bei \(z_0=b\) endigen, während dieselbe \NFolio{I}{520}zwischen diesen beiden Punkten den in \Go{de-fig-1-094}{Fig. 94} schematisch dargestellten Verlauf zeigt. Durch Summierung aller bezüglichen Elementarpotentiale zweiter Gattung entstehe das Potential \(u_{a, b}\), das wir als Integral
\[u_{a, b}=\int\limits_{z_0=a}^{z_0=b}u_{z_0},\tag{1}\]
genommen über die in \Go{de-fig-1-094}{Fig. 94} dargestellte Bahn, schreiben können. Um das Verhalten des Potentials \(u_{a, b}\) in der Umgebung der zurückgelegten Integrationsbahn zu untersuchen, müssen wir auf das Verhalten jedes einzelnen Elementarpotentials \(u_{z_0}\) in seinem Unstetigkeitspunkte zurückgehen. Offenbar wird sich \(u_{a, b}\) in Bezug auf Unstetigkeiten wie der reelle Teil des Integrals
\[\int\limits_{z_0=a}^{z_0=b}\frac{dz_0}{z-z_0}\]
verhalten. Aber es ist
\[\int\limits_{z_0=a}^{z_0=b}\frac{dz_0}{z-z_0}=\log\left(\frac{z-a}{z-b}\right),\tag{2}\]
und also ist dieser fragliche reelle Teil in der Umgebung der Integrationsbahn überall eindeutig und stetig, letzteres jedoch nur bis auf die beiden Punkte \(z=a\) und \(z=b\), in denen er wie der reelle Teil von \(\log(z-a)\) bez. \(-\log(z-b)\) unstetig wird. Da \(u_{a, b}\) in allen übrigen Teilen der Fläche \(F_n\) aber jedenfalls eindeutig und stetig ist, so entspringt das Resultat: \emph{Durch axiale Aneinanderreihung von Elementarpotentialen zweiter Gattung \(u_{z_0}\) entspringt ein auf der \(F_n\) eindeutiges Potential dritter Gattung mit zwei logarithmischen Unstetigkeitspunkten, die im Anfangs- und Endpunkt der Kette der Axen gelegen sind.}

Hierbei bietet sich eine neue Auffassung des Elementarpotentials zweiter Gattung dar. Setzen wir nämlich in \(u_{a, b}\) für \(a\) und \(b\) bez. die Specialwerte \(z_0\) und \((z_0+dz_0)\), so geht \(u_{a, b}\) ersichtlich wieder in das Elementarpotential zweiter Gattung \(u_{z_0}\) über. \emph{Letzteres können wir sonach als eindeutiges Potential dritter Gattung mit zwei einander unendlich nahe liegenden logarithmischen Unstetigkeitspunkten ansehen.} Durch diese Auffassungsweise wird es besonders leicht verständlich, weshalb bei der in (1) ausgeführten Aneinanderreihung im innern Verlaufe der Integrationsbahn alle Unstetigkeitspunkte zum Wegfall kommen, während nur am Anfang und Ende derselben je ein logarithmischer Unstetigkeitspunkt zurückbleibt.

Um nun die transversale Aneinanderreihung unter Zugrundelegung der \Go{de-fig-1-095}{Fig. 95} durchzuführen, müssen wir uns zuvörderst mit denjenigen \NFolio{I}{521}eindeutigen Elementarpotentialen \(u_{z_0}'\) versehen, die in Anbetracht der Lage des Unstetigkeitspunktes mit den unter (1) zur Verwendung gekommenen Potentialen übereinstimmen, nur dass die Axen durchgehends um 90° gedreht erscheinen. Wir werden uns diese Potentiale \(u_{z_0}'\) ohne Mühe verschaffen. In der That war im Anfang des Paragraphen die mit \(c\) bezeichnete complexe Constante ganz willkürlich. Denke man also nur an Stelle von \(c\) vielmehr \(ic\), dementsprechend statt \(dz_0\) jetzt \(idz_0\) gesetzt, so werden wir durch Wiederholung der obigen Massnahmen statt \(u_{z_0}\) gerade zu den beabsichtigten Grössen \(u_{z_0}'\) gelangen. Wir haben also das Resultat: \emph{Das Elementarpotential \(u_{z_0}'\) ist auf der \(F_n\) bis auf jenen bei \(z_0\) gelegenen Punkt überall eindeutig, stetig und mit \(dz_0\) von gleicher Ordnung; im soeben ausgeschlossenen Punkte verhält es sich aber wie der reelle Teil von \(\frac{idz_0}{z-z_0}\).}

Indem wir jetzt wieder längs der schon in (1) gebrauchten Bahn die Aneinanderreihung vornehmen, kommt unter Aufnahme eines geeigneten numerischen Factors:
\[u_{a, b}'=\frac{-1}{2\pi}\int\limits_{z_0=a}^{z_0=b}u_{z_0}'.\tag{3}\]
Bei der Untersuchung dieses Integrales hat man sich zunächst die Fläche \(F_n\) längs des Integrationsweges zerschnitten zu denken, wobei dann ein Überschreiten des Querschnittes der Variabelen \(z\) zu verbieten ist. Möge die solchergestalt vorbereitete Riemann'sche Fläche kurz \(F_n'\) heissen. Ohne alsdann sogleich nach den Werten des Integrals in Punkten der Integrationsbahn selbst zu fragen, werden wir jedenfalls für alle anderen Teile der \(F_n'\) in \(u_{a, b}'\) ein eindeutiges stetiges Potential besitzen. Aber man bemerke, dass in gegenüberliegenden Punkten des Querschnitts dieses eindeutige Potential \(u_{a, b}'\) der \(F_n'\) die constante Wertdifferenz 1 zeigen wird; denn in diesem Betracht muss sich, wie man leicht sieht, \(u_{a, b}'\) gerade so wie der reelle Teil von
\[\frac{-1}{2\pi}\int\limits_{z_0=a}^{z_0=b}\frac{idz_0}{z-z_0}=\frac{-i}{2\pi}\log\frac{z-a}{z-b}\tag{4}\]
auf der \(F_n'\) verhalten. Nun aber bilde man sich aus \(u_{a, b}'\) die unendlich vielen auf der \(F_n'\) eindeutigen Functionen \(u_{a, b}'\pm 1\), \(u_{a, b}'\pm 2, \cdots\). Diese, in zweckmässiger Folge angereiht, liefern uns offenbar die unendlich vielen Zweige eines auf der unzerschnittenen Fläche überall stetigen Potentials, das also, wie wir noch besonders hervorheben (auf Grund von Formel 4) selbst in den beiden Punkten \(z=a, b\) stetig bleibt. Man sieht, \emph{dass wir auf diesem Wege ein vieldeutiges Potential} \NFolio{I}{522}\emph{dritter Gattung erlangt haben}, das bei positiver Umkreisung des Punktes \(z=a\) um \(+1\), bei positiver Umkreisung von \(z=b\) aber um \(-1\) sich ändert, \emph{und dessen zunächst erhaltener einzelner Zweig \(u_{a, b}'\) auf dem rechten Ufer des oben gezogenen Querschnitts um \(+1\) grösser ist als auf dem linken}\Fn{Wir denken uns diesen Querschnitt in der Richtung von \(a\) nach \(b\) durchlaufen, so dass die Pfeile der \Go{de-fig-1-095}{Fig. 95} vom rechten zum linken Ufer weisen.}.

Zu wesentlich neuen Ergebnissen werden wir nun geführt, wenn wir für den hier wiederholt benutzten Integrationsweg eine Periodenbahn der \(F_n\) zu Grunde legen, \emph{wobei wir also das Geschlecht \(p\) unserer \(F_n\) grösser als Null vorauszusetzen haben.} Da wird sich der bei der axialen Aneinanderreihung zu Beginn der Integration am Anfangspunkte der Bahn zunächst eintretende Unstetigkeitspunkt beim Abschluss derselben gerade fortheben, so dass die in den beiden Fällen entspringenden Potentiale \(u\) und \(u'\) \emph{auf der ganzen Fläche \(F_n\) endlich und stetig} sind. Dabei bemerkt man sofort, dass \(u\) auch auf der unzerschnittenen \(F_n\) eindeutig ist und also nach einem sogleich zu beweisenden Satze mit einer Constanten identisch ist. \emph{Demgegenüber besitzen wir in \(u'\) ein Potential, das auf der längs der Integrationsbahn zerschnittenen Riemann'schen Fläche \(F_n\) eindeutig ist, dabei aber längs des Querschnittes die constante Wertdifferenz \(+1\) aufweist.} Auf der unzerschnittenen \(F_n\) werden wir also in \(u'\) ein Potential besitzen, \emph{welches freilich überall stetig, dafür aber nicht mehr eindeutig ist, vielmehr eben jener constanten Wertdifferenz entsprechend die Periode \(+1\) besitzt.} Damit haben wir also in \(u'\) ein Potential \emph{erster} Gattung der \(F_n\) gewonnen und werden von hieraus deren Gesamtheit leicht bilden\Fn{Man könnte übrigens auch noch in Betracht ziehen, was entstehen wird, wenn wir transversale Aneinanderreihung (3) längs einer geschlossenen Curve vornehmen, welche die \(F_n\) in zwei getrennte Stücke zerlegt. Da erhalten wir offenbar zunächst zwei getrennte, überall stetige Functionen für beide Bereiche, die längs jener geschlossenen Curve um \(+1\) differieren. Aber diese Functionen müssen nun einfache Constante sein; vermehrt man nämlich die eine Function um \(+1\), so werden sie zusammengenommen ein auf der ganzen Fläche stetiges eindeutiges Potential abgeben, und ein solches ist eine Constante. Hiermit ist zugleich evident geworden, warum die Entwicklungen des Textes \(p>0\) voraussetzen.}.

Von den jetzt gewonnenen Potentialen erster und zweiter Gattung werden wir nun sogleich wieder zu den Integralen dieser Gattungen übergehen. Den entsprechenden Übergang zu den Integralen dritter Gattung verschieben wir bis zu einer späteren Gelegenheit.

\NFolio{I}{523}\SecHead{\SecMark{1-3-1-s9}{§ 9. Zwei Hülfssätze über Potentiale und Integrale der ersten Gattung}}{§ 9.}{Zwei Hülfssätze über Potentiale und Integrale der ersten Gattung.}
Um die Gesamtheit der Integrale \emph{erster} Gattung auf unserer willkürlich gewählten Fläche \(F_n\) zu überblicken, müssen wir die bezüglichen Potentiale selbst noch ein wenig näher verfolgen. Wir schalten deshalb an dieser Stelle die Ableitung zweier Hülfssätze ein, deren ersten wir bereits wiederholt benutzten. Bei diesen die Potentiale und Integrale \emph{erster} Gattung betreffenden Erörterungen ist selbstverständlich, wie wir wiederholen, das Geschlecht der \(F_n\) als \(p>0\) vorauszusetzen. Wo es nötig ist, möge man zur Zerschneidung der \(F_n\) ein normales Querschnittsystem (cf. \Go{de-fig-1-091}{Fig. 91}, \Go{de-f-I-495}{p. 495}) zu Grunde legen; zum Zwecke einer kurzen Bezeichnung benennen wir die solchergestalt zerschnittene Fläche durch \(F_n'\).

Um die in Aussicht genommenen Hülfssätze abzuleiten, verstehen wir unter \(w=u+iv\) irgend eine Function, die auf einem in der \(F_n\) eingegrenzten Bereiche allenthalben eindeutig und stetig ist. Zufolge elementarer Betrachtungen\Fn{Dies ist ein Specialfall des sog. \Name{Green}'schen Satzes, cf. \Name{Neumann} p. 26.} besteht dann die Identität:
\[\int\int\left\{\left(\frac{\partial u}{\partial x}\right)^2+\left(\frac{\partial u}{\partial y}\right)^2\right\}dxdy=\int udv,\text{\Sic{k092}}\]
wobei das links stehende Integral über das ganze Innere des gedachten Bereiches, das Integral rechter Hand aber über dessen ganze Berandung in positiver Richtung zu erstrecken ist. Wir wollen Formel (1) dahin specialisieren, dass wir unter \(u\) ein Potential erster Gattung und also unter \(v\) das ihm conjugierte Potential erster Gattung verstehen, für den zu Grunde liegenden Bereich aber die zerschnittene Fläche \(F_n'\) wählen. Die in Betracht kommende Berandung setzt sich alsdann aus den Linien \(a_k\), \(b_k\), \(c_k\) der \Go{de-fig-1-091}{Fig. 91}, \Go{de-f-I-495}{p. 495} zusammen, und zwar ist jedesmal das linke Ufer in der Pfeilrichtung, das rechte aber in der entgegengesetzten Richtung zu durchlaufen.

Hier können wir nun zunächst mühelos den Beweis liefern, \emph{dass ein auf der \(F_n\) eindeutiges Potential erster Gattung mit einer Constanten identisch ist,} ein Satz, den wir bereits wiederholt zur Verwendung brachten. In der That nehme man an, es sei \(u\) auf der \(F_n\) ein eindeutiges Potential erster Gattung, während natürlich das conjugierte Potential \(v\) zunächst als vieldeutiges Potential erster Gattung anzusehen ist, dessen Vieldeutigkeit sich aber auf das etwaige Zutreten von Perioden beschränkt. Man betrachte nun auf der über den Rand von \(F_n'\) führenden Integrationsbahn zwei Linienelemente, die bezüglich \NFolio{I}{524}einer der Linien \(a_k\), \(b_k\), \(c_k\) einander gerade gegenüber liegen. Für beide Elemente hat \(u\) den nämlichen Wert, \(dv\) dagegen hat im einen Element gerade den entgegengesetzten Wert, wie im anderen; die Integrationsrichtung im einen Element ist ja derjenigen im anderen gerade entgegengesetzt und \(dv\) als solches ist auf unserer Fläche eindeutig. Man sieht, dass sich die Beträge, welche die beiden in Rede stehenden Elemente für unser Integral liefern, gerade gegenseitig fortheben, woraus dann ohne weiteres der Schluss entspringt, dass für gegenwärtigen Fall die rechte Seite von (1) verschwindet. Das Integral auf der linken Seite von (1) setzt sich aber, wie man sieht, aus lauter reellen, nicht negativen Differentialen zusammen. Wir schliessen sofort, dass dieselben in unserem Falle ohne Ausnahme verschwinden müssen. Sonach ist für die ganze Fläche \(\frac{\partial u}{\partial x}=\frac{\partial u}{\partial y}=0\), d. h. es ist \(u\) mit einer Constanten identisch, wie wir behaupteten.

Mit denselben Mitteln können wir jetzt ferner den folgenden, gleichfalls häufig zu verwendenden Satz beweisen: \emph{Ein zur \(F_n\) gehörendes Integral erster Gattung \(w=u+iv\), welches stets einen verschwindenden Integralwert liefert, wenn man es über irgend eine der \(p\) Curven \(b_k\) führt, oder (anders ausgedrückt) das, auf die zerschnittene Fläche \(F_n'\) eingeschränkt, längs der Querschnitte \(a_k\) keine Wertdifferenzen aufweist, ist mit einer Constanten identisch.}

Es wird nämlich auch für die nun in Rede stehenden Potentiale \(u\), \(v\) die rechte Seite von (1) verschwinden, wenn wir als Integrationsbahn wieder die soeben zu Grunde gelegte benutzen. Für diejenigen Teile dieser Bahn, die sich aus den Ufern der Linien \(a_k\), \(c_k\) zusammensetzen, liegen die Verhältnisse in der That gerade, wie in dem soeben besprochenen Falle. Betrachte man des ferneren die beiden Strecken unserer Bahn, welche von den beiden Ufern etwa der Linie \(b_k\) geliefert werden. In zwei einander gegenüberliegenden Elementen zur linken und rechten Seite von \(b_k\) habe der reelle Teil unseres vorgelegten Integrales \(w\) bez. die Werte \(u\) und \((u+\tau)\), wo also \(\tau\) eine längs des Schnittes \(b_k\) feste Constante bedeutet. Ist weiter das Differential des imaginären Teiles vom Integral \(w\) im Elemente linker Hand \(dv\), so hat es (da wieder die Integrationsrichtung auf der rechten Seite die entgegengesetzte ist) rechts den Wert \(-dv\), und beide Elemente zusammen liefern für das Randintegral auf der rechten Seite von (1) den Betrag
\[udv-(u+\tau)dv=-\tau dv.\]
Die ganze Linie \(b_k\) (d. i. ihre beiden Ufer) ergeben sonach für die rechte Seite von (1) den Beitrag \(-\tau\int\limits_{b_k}dv\), wo dieses Integral jetzt in \NFolio{I}{525}der Pfeilrichtung der \Go{de-fig-1-091}{Fig. 91}, \Go{de-f-I-495}{p. 495} über die geschlossene Linie \(b_k\) auszudehnen ist. Eben dieses letzte Integral \(\int dv\) ist aber zufolge unserer Voraussetzung mit Null identisch, weil es denjenigen Betrag liefert, welchen \(v\), auf \(F_n'\) eingeschränkt, längs \(a_k\) als Wertdifferenz aufweist. Die rechte Seite von (1) verschwindet demnach wieder, womit sich unsere Behauptung bestätigt.

\SecHead{\SecMark{1-3-1-s10}{§ 10. Die 2p Potentiale und die p Integrale erster Gattung der Fₙ}}{§ 10.}{Die \(2p\) Potentiale und die \(p\) Integrale erster Gattung der \(F_n\).}
Das am Schlusse des vorletzten Paragraphen auf unserer willkürlich gewählten \(F_n\) gefundene Potential erster Gattung \(u\) wird zu einer eindeutigen Function des Punktes der Fläche, wenn wir diese letztere längs der damals benutzten Periodenbahn wieder zerschneiden und \(u\) auf die so erhaltene zerschnittene Fläche einschränken. Am rechten Ufer des Schnittes weist alsdann \(u\) Werte auf, die jeweils um den Betrag \(+1\) den im gegenüberliegenden Punkt stattfindenden Wert übertreffen.

Für die hier gemeinte Periodenbahn wollen wir nun nach und nach die \(2p\) geschlossenen Linien \(a_k\), \(b_k\) zu Grunde legen und finden dementsprechend \(2p\) Potentiale \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\), wobei im Sinne der gerade reproducierten Angaben \(u_k\) zur Linie \(a_k\), \(u_{p+k}\) aber zu \(b_k\) gehöre. Es soll also \(u_1\), um es nochmals zu betonen, auf der \(F_n'\) eindeutig sein und dabei einzig nur am Schnitt \(a_1\) eine nicht-verschwindende Wertdifferenz (nämlich \(+1\)) aufweisen u. s. w. Wir bemerken, \emph{dass die \(2p\) hiermit eingeführten Potentiale erster Gattung \(u_1, u_2, \cdots\) durch ihre Periodicitätseigenschaften bis auf additive Constante fest bestimmt sind.} Giebt es nämlich ein Potential erster Gattung \(u_1'\), das dieselben Periodicitätseigenschaften wie \(u_1\) besitzt, so ist \((u_1'-u_1)\) auf der \(F_n\) durchweg eindeutig und also nach dem gerade bewiesenen Hülfssatze mit einer Constanten identisch.

Wir behaupten jetzt weiter: \emph{Es giebt auf der \(F_n\) ein Potential erster Gattung \(u\), das, auf die \(F_n'\) eingeschränkt, an den \(2p\) Schnitten \(a_k\), \(b_k\) beliebig ausgewählte \(2p\) reelle Wertdifferenzen \(A_k\), \(B_k\) aufweist}\Fn{Wie bisher, meinen wir mit \(A_k\), \(B_k\) immer den Überschuss der am rechten Ufer des bezüglichen Querschnitts stattfindenden Werte über die am linken Ufer.}; \emph{dieses Potential \(u\) ist bis auf eine additive Constante fest bestimmt.} Letzterer Umstand folgt ohne weiteres durch die Überlegung, die wir soeben schon bei \(u_1\) zur Verwendung brachten. Die Existenz des Potentials \(u\) ergiebt sich aber sofort aus seiner Darstellung vermöge \NFolio{I}{526}der eben aufgestellten Potentiale \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\). In der That ist diese Darstellung durch:
\[u = \sum_{k=1}^{p}(A_k u_k + B_k u_{p+k}) + C \tag{1}\]
geleistet, wobei \(A_k\), \(B_k\) jene ausgewählten reellen Zahlen sind, \(C\) aber die willkürlich bleibende reelle Constante bedeutet.

Während sonach auf der einen Seite sich alle Potentiale erster Gattung der \(F_n\) linear in den \(2p\) Potentialen \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\) ausdrücken lassen, bilden ihrerseits diese letzteren, wie wir hier noch zu betonen haben, \emph{ein System linear-unabhängiger Grössen.} Bestände nämlich zwischen denselben die lineare Identität mit reellen Coefficienten:
\[\sum_{k=1}^{p}(\alpha_k u_k + \beta_k u_{p+k}) = c, \tag{2}\]
so verfolge man doch auf der \(F_n'\) die linke Seite von (2) in ihrer Eigenschaft als Potential erster Gattung. Dasselbe wird an den Schnitten \(a_k\), \(b_k\) bez. die Wertdifferenzen \(\alpha_\varkappa\)\Sic{k093}, \(\beta_\varkappa\)\Sic{k094} aufweisen. Da es indessen auf der ganzen \(F_n\) mit \(c\) identisch sein soll, so folgt
\[\alpha_k = \beta_k = 0\]
und daraus auch \(c=0\). Eine Identität (2) kann also nicht bestehen\Fn{Wir brauchen kaum hervorzuheben, dass sich ein System von \(2p\) linear-unabhängigen Potentialen erster Gattung noch in der mannigfaltigsten Weise wählen lässt. Jedes System von \(2p\) linearen Functionen der \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\) mit reellen Coefficienten liefert ein solches, wenn nur die \(2p\)-gliedrige Determinante der hierbei auftretenden Coefficienten der \(u_k\) einen von Null verschiedenen Wert hat.}.

Um jetzt zu den Integralen erster Gattung selbst zu gelangen, mag \(v_k\) dasjenige Potential erster Gattung sein, welches zu dem soeben mit \(u_k\) bezeichneten Potentiale conjugiert ist. Wir bilden uns dann zunächst die \(2p\) zur \(F_n\) gehörigen Integrale der ersten Gattung:
\[w_k = u_k + iv_k\]
und gewinnen aus den gerade vorausgeschickten Entwicklungen über die Potentiale den Satz: \emph{Jedes zur \(F_n\) gehörende Integral erster Gattung \(w = u + iv\) lässt sich (und zwar nur auf eine Weise) vermittelst reeller Coefficienten \(A_k\), \(B_k\) in der Form:}
\[w = \sum_{k=1}^{p}(A_k w_k + B_k w_{k+p}) + C' \tag{3}\]
\emph{darstellen, wobei \(C'\) eine im allgemeinen complexe Constante ist.} Das Potential \(u\) nämlich, welches den reellen Teil von \(w\) darstellt, gestattet eine Darstellung (1), und es wird sich alsdann das conjugierte \NFolio{I}{527}Potential \(v\) in der nämlichen Gestalt durch die \(v_k\) darstellen lassen, nur dass dabei das constante Glied einen anderen Wert bekommen mag. Aus diesen beiden Darstellungen setzt man dann leicht die Formel (3) zusammen.

Nun aber sind die so in ihrer Gesamtheit gewonnenen Integrale erster Gattung „complexe“ Functionen der \(F_n\), und es entspricht diesem Umstande durchaus, wenn wir an Stelle der soeben bei der Darstellung (3) zur Verwendung gebrachten reellen Coefficienten nun auch complexe gebrauchen wollen. Dann mag es sehr wohl sein, dass wir zur linearen Darstellung aller Integrale erster Gattung der \(F_n\) keineswegs die gesamten \(2p\) Integrale \(w_1,\penalty300  w_2,\penalty300  \cdots,\penalty300  w_{2p}\) benötigen. Denken wir uns, um hier Klarheit zu gewinnen, aus der Reihe der \(w\) ein solches System von \(q\leqq 2p\) Integralen herausgenommen, die selbst noch linear-unabhängig sind, jedoch zur linearen Darstellung jedes \((q+1)^{\text{ten}}\) Integrales erster Gattung der \(F_n\) ausreichend sind; diese \(q\) Integrale nennen wir etwa \(w_1',\penalty300  w_2',\penalty300  \cdots,\penalty300  w_q'\). Da gilt es nun zuvörderst, den Wert der hier mit \(q\) bezeichneten Zahl in Erfahrung \Sic{k095}bringen.

Bemerke man zu dem Ende, dass sich jedes Integral erster Gattung \(w = u + iv\) der \(F_n\) jedenfalls nur in einer einzigen Weise linear in der Gestalt
\[u + iv = \sum_{l=1}^{q}(\alpha_l + i\beta_l)(u_l' + iv_l') + c_1 + ic_2\]
durch die \(q\) Integrale \(w_l' = u_l' + iv_l'\) darstellen lässt. Indem wir hier \(u\) mit dem reellen Bestandteil der rechten Seite identificieren, entspringt das Resultat: Das beliebige Potential erster Gattung \(u\) lässt sich auf \emph{eine und nur auf eine} Weise durch die \(2q\) Potentiale \(u_l'\), \(v_l'\) darstellen. Dieserhalb ist offenbar \(q=p\); denn da die eben gemeinte Darstellung von \(u\) in den \(2q\) Potentialen \(u_l'\), \(v_l'\) überhaupt möglich ist, so muss notwendig \(2q\geqq 2p\) sein; da andrerseits diese Darstellung nur in \emph{einer} Weise zu leisten ist, müssen die \(u_l'\), \(v_l'\) linear unabhängig sein, so dass \(2q\leqq 2p\) ist\Fn{Es folgt dies alles ohne weiteres aus den betreffs der Potentiale erster Gattung zu Anfang des gegenwärtigen Paragraphen gewonnenen Resultaten.}. Wir haben so bewiesen: \emph{Aus der Gesamtheit der zur \(F_n\) gehörenden Integrale erster Gattung lässt sich (und zwar wieder auf die mannigfaltigste Weise) ein System von \(p\) linear-unabhängigen Integralen auswählen, in denen nun jedes \((p+1)^{\text{te}}\) linear mit constanten Coefficienten darstellbar ist.} Ein besonders zweckmässiges System von \(p\) linear-unabhängigen Integralen erster Gattung werden wir im folgenden Paragraphen einführen.

\NFolio{I}{528}\SecHead{\SecMark{1-3-1-s11}{§ 11. Die p Normalintegrale erster Gattung der Fₙ}}{§ 11.}{Die \(p\) Normalintegrale erster Gattung der \(F_n\).}
Die beiden Hülfssätze des vorletzten Paragraphen geben betreffs der Potentiale und Integrale erster Gattung der \(F_n\) zu einer sehr merkwürdigen Gegenüberstellung Anlass.

Unter allen Potentialen erster Gattung der Fläche \(F_n\) lassen sich im ganzen \(2p\) linear-unabhängige auswählen, unter allen Integralen erster Gattung in entsprechender Weise im ganzen \(p\). Es giebt auf der \(F_n\) ein Potential erster Gattung \(u\), welches, auf die \(F_n'\) eingeschränkt, längs der \(2p\) Linien \(a_k\), \(b_k\) beliebig gewählte reelle Wertdifferenzen\Fn{Immer könnten diese Wertdifferenzen als Perioden von \(u\) bezeichnet werden, woran wir hier nebenher erinnern wollen.} aufweist; durch diese Wertdifferenzen ist \(u\) bis auf eine additive Constante bestimmt. Insbesondere haben wir \(2p\) linear-unabhängige Potentiale \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\) vermöge ihrer Wertdifferenzen in solcher Weise definiert, dass sie, wie oben ausführlich erörtert, den \(2p\) Curven \(a_k\), \(b_k\) in charakteristischer Art zugeordnet waren. \emph{In ganz analoger Art lassen sich die Integrale der ersten Gattung der Hälfte der Querschnitte, etwa den \(p\) Linien \(a_k\) zuordnen}, wie wir nun näher auszuführen haben. Vorab bemerke man, \emph{dass ein Integral erster Gattung \(w\) seinerseits bis auf eine Constante durch die \(p\) Wertdifferenzen bestimmt ist, welche es, auf \(F_n'\) eingeschränkt, längs der Linien \(a_k\) aufweist.} In der That ergiebt sich dies aus dem zweiten Hülfssatze des \Go{de-1-3-1-s9}{§ 9} gerade so, wie der analoge Satz für die Potentiale aus dem ersten Hülfssatze daselbst folgt. Hier würde die Analogie eine vollständige sein, wenn wir die \(p\) Wertdifferenzen an den Linien \(a_k\) beliebig (reell oder complex) auswählen könnten und dann immer der Existenz eines zugehörigen Integrals erster Gattung der \(F_n\) sicher sein würde\Sic{k096}. Wirklich ist dies aber statthaft, wie wir hier durch Einführung eines Systems von \(p\) „Normalintegralen“ der ersten Gattung beweisen wollen.

Sei ein System von \(p\) linear-unabhängigen Integralen erster Gattung der \(F_n\) durch \(w_1,\penalty300  w_2,\penalty300  \cdots,\penalty300  w_p\) bezeichnet. Das einzelne unter ihnen, \(w_k\), besitze, auf die \(F_n'\) eingeschränkt, längs der Curve \(a_i\) die Wertdifferenz \(\mathsf{A}_{ik}\). Die \(p\)-gliedrige Determinante \(|\mathsf{A}_{i\varkappa}|\)\Sic{k097} dieser \(p^2\) Zahlen \(\mathsf{A}_{ik}\) hat, wie wir zunächst behaupten, notwendig einen von Null verschiedenen Wert. Wäre sie nämlich mit Null identisch, so könnte man nach bekannten Sätzen \(p\) nicht durchgängig verschwindende Constante \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_p\) finden, für welche bei allen \(p\) Werten von \(i\)
\[c_1\mathsf{A}_{i1} + c_2\mathsf{A}_{i2} + \cdots + c_p\mathsf{A}_{ip} = 0\]
erfüllt wäre. Die linken Seiten dieser \(p\) Gleichungen geben aber die Wertdifferenzen des Integrals \((c_1w_1 + c_2w_2 + \cdots + c_pw_p)\) an den \NFolio{I}{529}Querschnitten \(a_i\). Letzteres ist also, da die fraglichen Wertdifferenzen alle verschwinden, nach \Go{de-1-3-1-s9}{§ 9} mit einer Constanten, etwa \(-c_0\), identisch, so dass eine Gleichung mit nicht durchgehends verschwindenden Coefficienten identisch bestehen würde:
\[c_0 + c_1w_1 + \cdots + c_pw_p = 0.\]
Dies widerspricht indessen der über die \(w\) gemachten Voraussetzung, linear-unabhängig zu sein, und also ist notwendig \(|\mathsf{A}_{ik}|\gtrless 0\).

Wir bilden uns jetzt für die \(F_n\) ein neues System von \(p\) Integralen erster Gattung:
\[\begin{array}{l} j_1 = c_{11}w_1 + c_{12}w_2 + \cdots + c_{1p}w_p, \\ j_2 = c_{21}w_1 + c_{22}w_2 + \cdots + c_{2p}w_p, \\ \hdotsfor{1} \\ j_p = c_{p1}w_1 + c_{p2}w_2 + \cdots + c_{pp}w_p, \end{array}\text{\Sic{k098}}\]
wobei die \(p^2\) Coefficienten \(c\) durch nachfolgende Überlegung bestimmt werden. Wir wollen verlangen, dass das einzelne Integral \(j_i\), auf \(F_n'\) eingeschränkt, unter den \(p\) Schnitten \(a\) nur an dem einzigen \(a_i\) eine von Null verschiedene Wertdifferenz, und zwar \(+1\), aufweist. Die \(p\) Coefficienten \(c_{i1},\penalty300  c_{i2},\penalty300  \cdots,\penalty300  c_{ip}\) müssen demgemäss den \(p\) linearen Gleichungen
\[\begin{aligned} & c_{i1}\mathsf{A}_{k1} + c_{i2}\mathsf{A}_{k2} + \cdots + c_{ip}\mathsf{A}_{kp} = 0, \quad k\gtrless i, \\ & c_{i1}\mathsf{A}_{i1} + c_{i2}\mathsf{A}_{i2} + \cdots + c_{ip}\mathsf{A}_{ip} = 1 \end{aligned}\]
genügen. Durch diese aber sind die \(c_{i1},\penalty300  c_{i2},\penalty300  \cdots,\penalty300  c_{ip}\) gerade eindeutig bestimmt, da, wie wir soeben sahen, die Determinante \(|\mathsf{A}_{ik}|\gtrless 0\) ist.

Wie man jetzt nachträglich leicht bestätigt, bilden die \(p\) solchergestalt gewonnenen Integrale (1) ein System linear-unabhängiger Grössen; wir wollen dieselben kurz als \emph{die Normalintegrale erster Gattung der \(F_n\)} bezeichnen\Fn{Dieselben sind offenbar mit dem zu Grunde gelegten normalen Querschnittsystem zugleich bestimmt. Letzteres lässt sich aber, gerade wie wir dies schon bei \(p=1\) erkannten (cf. \Go{de-f-I-28}{p. 28} u. f.), auch im allgemeinen Falle auf unendlich viele Weisen auswählen. Dementsprechend lassen sich auch Systeme von Normalintegralen erster Gattung der \(F_n\) auf unendlich viele Weisen fixieren. --- Wir können auf diesen wichtigen Gegenstand hier leider nicht näher eingehen.}. Diese \(p\) Normalintegrale \(j\) stehen nun zu den \(p\) Querschnitten \(a_i\) gerade in derjenigen Zuordnung, wie die Potentiale \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\) des vorigen Paragraphen zu den \(2p\) Curven \(a_i\), \(b_i\). Die Analogie zwischen den Potentialen und Integralen erster Gattung findet daher wirklich in dem Umfange statt, wie wir am Anfang des gegenwärtigen Paragraphen angaben.

Die Wertdifferenzen, welche die \(j\), auf der \(F_n'\) betrachtet, an den Querschnitten \(b\) aufweisen, sind uns von vornherein nicht näher bekannt. \NFolio{I}{530}Wir wollen dieselben übrigens, wofern wir sie gelegentlich gebrauchen sollten, durch \(\tau_{ik}\) bezeichnen, und man entnehme das Nähere aus der hier für die Wertdifferenzen oder, anders ausgedrückt, für die Perioden der Normalintegrale entworfenen Tabelle:
\[\begin{array}{c|cccc|cccc} & a_1, & a_2, & \cdots, & a_p & b_1, & b_2, & \cdots, & b_p \\ \hline\hline j_1 & 1, & 0, & \cdots, & 0 & \tau_{11}, & \tau_{12}, & \cdots, & \tau_{1p} \\ j_2 & 0, & 1, & \cdots, & 0 & \tau_{21}, & \tau_{22}, & \cdots, & \tau_{2p} \\ \hdotsfor{9} \\ j_p & 0, & 0, & \cdots, & 1 & \tau_{p1}, & \tau_{p2}, & \cdots, & \tau_{pp}. \end{array}\]
Unter den \(p^2\) Grössen \(\tau_{ik}\) sind übrigens jedesmal die beiden \(\tau_{i\varkappa}\)\Sic{k099} und \(\tau_{\varkappa i}\)\Sic{k100} einander gleich. Auf den Beweis dieser Behauptung, sowie auf fernere sich hier anschliessende Sätze\Fn{Man vergl. in dieser Hinsicht \Name{Neumann}, p. 246 u. f.} gehen wir hier nicht ein, da wir sie künftighin doch nicht verwenden werden.

\SecHead{\SecMark{1-3-1-s12}{§ 12. Die Integrale, insbesondere die Normalintegrale zweiter Gattung der Fₙ}}{§ 12.}{Die Integrale, insbesondere die Normalintegrale zweiter Gattung der \(F_n\).}
Während die letztvoraufgehenden Entwicklungen das Geschlecht \(p\) der Fläche \(F_n\) stets \(>0\) vorausgesetzt hatten, gilt die nachfolgende an die Potentiale zweiter Gattung anknüpfende Betrachtung gleichmässig auch für die Flächen \(F_n\) des Geschlechtes \(p=0\). Inzwischen wollen wir doch hier vorerst \(p>0\) voraussetzen, um hernach die auf den Fall \(p=0\) bezüglichen besonders einfachen Folgerungen in einem Paragraphen für sich zu entwickeln.

Auf unserer willkürlich gewählten Fläche \(F_n\) giebt es, wie wir früher sahen, ein eindeutiges Potential \(u\), das zugleich überall stetig ist bis auf einen willkürlich auf der \(F_n\) gewählten, etwa bei \(z_0\) gelegenen Punkt, in dem \(u\) wie der reelle Teil von \(\frac{1}{z-z_0}\) unendlich wird. Das mit \(u\) conjugierte Potential sei \(v\); dasselbe wird, wie \(u\), ein Potential zweiter Gattung der \(F_n\) vorstellen, ist jedoch auf der \(F_n\) im allgemeinen vieldeutig. Setzen wir jetzt \(u\) und \(v\) zu \(w_{z_0} = u + iv\) zusammen, so haben wir in \(w_{z_0}\) eine complexe Function der \(F_n\) gewonnen, die überall stetig ist bis auf jenen einen bei \(z_0\) gelegenen Punkt, in welchem \(w_{z_0}\) unendlich wird wie \(\frac{1}{z-z_0}\), die ferner auf der \(F_n'\) eindeutig ist und längs der Schnitte \(a_i\), \(b_i\) lauter rein imaginäre Wertdifferenzen aufweist. Hiernach ist zufolge früherer Sätze \(w_{z_0}\) \emph{ein Integral zweiter Gattung der \(F_n\)}, und wir bezeichnen \(w_{z_0}\) noch genauer als ein \emph{zu jenem Punkte \(z_0\) gehöriges Integral zweiter Gattung.}

\NFolio{I}{531}Auf Grund des ersten Hülfssatzes in \Go{de-1-3-1-s9}{§ 9}, \Go{de-f-I-523}{p. 523} beweist man jetzt mühelos, dass \(w_{z_0}\) durch die namhaft gemachten Eigenschaften bis auf eine additive Constante bestimmt ist. Sehen wir nunmehr von der Forderung ab, dass die constanten Wertdifferenzen längs der \(a_i\), \(b_i\) rein imaginär sein sollen, verlangen wir vielmehr ein Integral \(w_{z_0}'\) zu besitzen, das übrigens alle Eigenschaften von \(w_{z_0}\) hat, nur dass die fraglichen Wertdifferenzen irgend welche complexen Beträge haben dürfen, so ist \(w_{z_0}'\) noch keineswegs fest bestimmt. Vielmehr genügt den gestellten Anforderungen ersichtlich jede Function
\[w_{z_0}' = w_{z_0} + c_0 + c_1j_1 + c_2j_2 + \cdots + c_pj_p, \tag{1}\]
wobei \(w_{z_0}\) das soeben gemeinte besondere Integral ist, die Grössen \(c\) irgend welche complexe Constante, die \(j\) aber unsere Normalintegrale erster Gattung bedeuten. Man bemerkt zugleich, dass jedes zur Stelle \(z_0\) gehörige Integral zweiter Gattung der \(F_n\) in der Gestalt (1) darstellbar ist.

Hier ist jetzt besonders bemerkenswert, dass wir die Constanten \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_p\) in der Art bestimmen können, \emph{dass das dargestellte Integral \(w_{z_0}'\), auf die \(F_n'\) eingeschränkt, längs aller \(p\) Querschnitte \(a_i\) verschwindende Wertdifferenzen aufweist.} Sind nämlich die Wertdifferenzen des \(w_{z_0}\) an den fraglichen Querschnitten \(a_i\) durch \(\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_p\) bezeichnet, so schreiben wir unter Einführung einer besonderen Bezeichnungsweise
\[Z_{z_0} = w_{z_0} - \nu_1j_1 - \nu_2j_2 - \cdots - \nu_pj_p. \tag{2}\]
Die so definierte Grösse nennen wir \emph{das zur Stelle \(z_0\) gehörende Normalintegral zweiter Gattung}; dasselbe hat in der That, auf die \(F_n'\) eingeschränkt, längs der Curven \(a_i\) keine Wertdifferenzen. Aus dem zweiten Satze des \Go{de-1-3-1-s9}{§ 9}, \Go{de-f-I-524}{p. 524}, folgt, \emph{dass das Normalintegral \(Z_{z_0}\) durch seine Unstetigkeitsstelle bis auf eine additive Constante fest bestimmt ist.}

Die constanten Wertdifferenzen, welche \(Z_{z_0}\) an den \(p\) Querschnitten \(b\) aufweist, sollen \(\tau_1,\penalty300  \tau_2,\penalty300  \cdots,\penalty300  \tau_p\) heissen. Für diese Zahlen \(\tau_k\) giebt es eine sehr wichtige Darstellung vermittelst der Normalintegrale erster Gattung, von welcher wir künftighin Gebrauch zu machen haben. Bringen wir also gleich jetzt diese Darstellung zur Ableitung! Wir integrieren zu dem Ende das Differential \(Z_{z_0}dj_k\) über die ganze Berandung der \(F_n'\), und zwar in der bereits in \Go{de-1-3-1-s9}{§ 9}, \Go{de-f-I-523}{p. 523}, gewählten Richtung. Dabei kommen dann gerade wieder die Betrachtungen zur Geltung, die auch an der soeben citierten Stelle massgeblich waren. Es liefern zunächst die Linien \(c_i\) und \(a_i\) keinen Beitrag für unser Integral \(\int Z_{z_0}dj_k\), da \(Z_{z_0}\) längs dieser Schnitte keine von Null verschiedene Differenzen aufweist. Des ferneren werden sich wieder die beiden auf die Ufer des einzelnen Querschnitts \(b_i\) bezüglichen Teile unseres Randintegrals \NFolio{I}{532}zusammenfassen lassen und liefern \(-\tau_i\int dj_k\), wo letzteres Integral in der Pfeilrichtung der \Go{de-fig-1-091}{Fig. 91}, \Go{de-f-I-495}{p. 495} über die geschlossene Curve \(b_i\) auszudehnen ist. Vermöge der Definition der Normalintegrale \(j\) hat aber dieses Integral stets den Wert Null, so oft \(i\gtrless k\) ist, dagegen den Wert \(+1\), falls \(i=k\) ist. Als Gesamtbetrag unseres Integrales über den Rand der \(F_n'\) findet sich so:
\[\int Z_{z_0}dj_k = -\tau_k. \tag{3}\]

Jetzt dürfen wir unbeschadet des Integralwertes die Integrationsbahn auf der \(F_n'\) zusammenziehen, wenn wir dieselbe nur nicht über die bei \(z=z_0\) liegende Unstetigkeitsstelle von \(Z_{z_0}\) hinüberziehen. Insbesondere kann man, da \(F_n'\) einfach zusammenhängend ist, die fragliche Bahn auf einen beliebig kleinen Kreis um diesen Unstetigkeitspunkt zusammenziehen, welcher bei der hier vorliegenden Integrationsrichtung im positiven Sinne zu durchlaufen sein wird. Denken wir den Radius des Kreises sehr klein gewählt, so können wir zum Zwecke der Auswertung des Integrals
\[Z_{z_0} = \frac{1}{z-z_0}, \quad dj_k = \left(\frac{dj_k}{dz}\right)_{z=z_0}\cdot dz\]
setzen, wobei in der letzten Formel die Ableitung von \(j_k\) im Unstetigkeitspunkte von \(Z_{z_0}\) genommen sein soll. Wir finden solcherweise:
\[\int Z_{z_0}dj_k = \left(\frac{dj_k}{dz}\right)_{z=z_0}\cdot\int\frac{dz}{z-z_0} = 2i\pi\left(\frac{dj_k}{dz}\right)_{z=z_0}. \tag{4}\]
\emph{Durch Vergleich von \((3)\) und \((4)\) ergiebt sich die beabsichtigte Darstellung von \(\tau_k\):}
\[\tau_k = -2i\pi\left(\frac{dj_k}{dz}\right)_{z=z_0}. \tag{5}\]

\ShortRule
Die sich hier ohne weiteres anschliessenden Folgerungen für \(p=0\), auf die wir schon oben hinwiesen, leiten uns in das eigentliche Gebiet der algebraischen Functionen der \(F_n\) zurück. Von den letzteren handeln wir im folgenden Kapitel im Zusammenhang.

\clearpage
\UnitStart{1-3-2}{3}{III, 2. Weiterführung von Riemann's Theorie der algebraischen Functionen}{4}
\NFolio{I}{533}\ChapNo{Zweites Kapitel.}\ChapTitle{Weiterführung von Riemann's Theorie der algebraischen Functionen.}
Im voraufgehenden Kapitel haben wir auf unserer beliebig gewählten Fläche \(F_n\) die Existenz von Integralen der ersten und zweiten Gattung erkannt und hätten mühelos auch diejenigen der dritten Gattung herstellen können, die wir jedoch erst bei einer späteren Gelegenheit heranziehen. Auf Grund der so bezeichneten Resultate hat es nun keine Schwierigkeit mehr, die Aufstellung auch der algebraischen Functionen der \(F_n\) zu leisten, was in der That der Zweck des gegenwärtigen Kapitels ist. Da es sich später in erster Linie um die algebraischen Functionen der \(F_n\) handeln wird, so werden wir hier bei Aufstellung derselben ein wenig länger verweilen müssen. Insbesondere müssen wir denjenigen Besonderheiten gerecht werden, welche der einzelnen \(F_n\) je nach ihrem Geschlechte \(p\) zukommen. Wir beginnen in diesem Sinne geradezu mit einer speciellen Betrachtung über die Geschlechter \(p=0\) und \(p=1\).

\SecHead{\SecMark{1-3-2-s1}{§ 1. Die algebraischen Functionen auf einer Riemann'schen Fläche Fₙ des Geschlechtes p=0}}{§ 1.}{Die algebraischen Functionen auf einer Riemann'schen Fläche \(F_n\) des Geschlechtes \(p=0\).}
Ein erstes wichtiges Resultat unserer bisherigen Entwicklungen ist eine besonders einfache Theorie für den Fall, dass unsere beliebig gewählte Fläche \(F_n\) dem Geschlechte \(p=0\) angehört. Sehen wir sogleich zu, was in diesem Falle aus den Integralen erster und zweiter Gattung wird, die wir oben allgemein einführten.

Wir wiederholen erstlich: Auf der \(F_n\) des Geschlechtes \(p=0\) giebt es keinen eigentlichen Periodenweg, demgemäss kein Potential der ersten Gattung und also auch kein Integral dieser Gattung. Die oben aufgestellten Potentiale der zweiten Gattung existieren demgegenüber auf allen Flächen und also auch auf denen des Geschlechtes \(p=0\). Das Besondere, was für den letzten Fall eintritt, besteht aber darin, dass ein solches Potential \(u\) auf der \(F_n\) nicht nur eindeutig gewählt werden kann, sondern unter allen Umständen eindeutig ist, wieder weil eigentliche Periodenwege auf der \(F_n\) nicht existieren. Aus \NFolio{I}{534}dem nämlichen Grunde ist dann auch das zu \(u\) conjugierte Potential \(v\) auf der \(F_n\) eindeutig. Wir besitzen demgemäss, wenn wir übrigens die Potentiale \(u\), \(v\) hier gerade so gewählt denken, wie in \Go{de-1-3-2-s12}{§ 12}, \Go{de-f-I-530}{p. 530} des vorigen Kapitels, in \(w = u + iv\) eine auf der \(F_n\) \emph{eindeutige Function, welche überall stetig ist, abgesehen nur von einem übrigens willkürlich gewählten, bei \(z_0\) gelegenen Punkte, wo sich \(w\) wie \(\frac{1}{z-z_0}\) verhält und also einfach unendlich wird.}

Auf Grund der Entwicklungen \Go{de-f-I-498}{p. 498} u. f. erkennt man hiernach in \(w\) sofort \emph{eine einwertige algebraische Function der Fläche}, die also jeden complexen Wert in einem und nur einem Punkte der \(F_n\) annimmt. Allgemein wollen wir jetzt eine einwertige algebraische Function unserer \(F_n\) als eine \emph{Hauptfunction} dieser Fläche bezeichnen und sind dann jedenfalls der Existenz wenigstens einer solchen Hauptfunction, wie wir gerade sehen, gewiss. Verstehen wir aber sogleich unter \(w\) irgend eine Hauptfunction unserer Fläche \(F_n\) des Geschlechtes \(p=0\), so wird man aus den schon eben citierten Entwicklungen des vorigen Kapitels ohne weiteres folgern, dass zwischen \(w\) und \(z\) eine irreducibele algebraische Relation \(f(w, z)=0\) besteht, in der \(w\) bis auf den \(n^{\text{ten}}\) Grad ansteigt, \(z\) aber nur im ersten Grade enthalten ist. \emph{Infolge des letzteren Umstandes ist \(z\) als rationale Function der Hauptfunction \(w\):}
\[z = r(w) \tag{1}\]
\emph{darstellbar.}

Mit \(w\) gehören nun alle rationalen Functionen von \(w\) und \(z\) als algebraische Functionen zur Fläche \(F_n\), und wir gewinnen so bekanntlich (cf. \Go{de-f-I-499}{p. 499}) die Gesamtheit der zur \(F_n\) gehörenden algebraischen Functionen. Da wir aber zufolge (1) \(z\) seinerseits wieder als rationale Function von \(w\) darstellen können, so erhalten wir den für spätere Verwendung überaus wichtigen Satz: \emph{Das System der zu unserer Fläche des Geschlechtes \(p=0\) gehörenden algebraischen Functionen deckt sich mit dem System der rationalen Functionen \(R(w)\) unserer zur \(F_n\) gehörenden Hauptfunction \(w\).} Dieser Satz ist, wie leicht zu sehen, für die Flächen des Geschlechtes \(p=0\) charakteristisch.

Wir haben bislang nur erst die Existenz einer einzigen Hauptfunction \(w\) der \(F_n\) bewiesen, was ja für die Aufstellung der soeben erhaltenen Sätze ausreichend war. Jetzt wollen wir uns über die Gesamtheit der Hauptfunctionen der \(F_n\) unterrichten. Sei also \(w'\) eine zweite, so wird dieselbe rational in \(w\) darstellbar sein \(w' = R(w)\), und zwar muss diese rationale Function \(R\) \emph{linear} sein:
\[w' = \frac{aw+b}{cw+d}, \tag{2}\] \NFolio{I}{535}da in der That mit \(w\) auch \(w'\) auf der \(F_n\) einwertig sein soll. Man bemerkt umgekehrt, dass jedes solche in der Gestalt (2) dargestellte \(w'\) eine Hauptfunction der \(F_n\) ist, wofern nur (damit \(w'\) nicht eine Constante wird) die Determinante \((ad-bc)\) einen von Null verschiedenen Zahlwert hat. Die in den vier Coefficienten von (2) liegende Willkürlichkeit ist indessen nur eine \(\infty^3\)-fache, da wir dieselben mit einem beliebigen von Null verschiedenen gemeinsamen Factor versehen können, ohne damit \(w'\) zu ändern. Merken wir uns also: \emph{Es giebt auf unserer \(F_n\) des Geschlechtes Null \(\infty^3\) Hauptfunctionen, die alle in jeder einzelnen, beliebig unter ihnen gewählten linear darstellbar sind.}

Es fragt sich, wie wir unter all' diesen Hauptfunctionen der \(F_n\) eine besondere in einfachster Weise zu charakterisieren vermögen. Die zu diesem Zweck zu gebende Regel stellen wir gleich so auf, wie sie späterhin häufigst zur Verwendung kommen wird. Wir fixieren uns drei getrennt liegende Punkte der \(F_n\), in denen die der Darstellung der übrigen zunächst zu Grunde gelegte particuläre Hauptfunction \(w\) die Werte \(w_0\), \(w_1\), \(w_2\) annehmen möge. \emph{Eine zu construierende Hauptfunction \(w'\) soll in diesen drei Punkten bez. die Werte \(0\), \(1\), \(\infty\) annehmen;} durch diese Bestimmung ist alsdann \(w'\), wie wir behaupten, gerade vollständig bestimmt. Setzen wir nämlich die drei zugleich eintretenden Wertsysteme \(w\), \(w'\) in (2) ein, so erhalten wir die drei Gleichungen:
\[aw_0 + b = 0, \quad cw_2 + d = 0, \quad cw_1 + d = aw_1 + b,\]
welche sich zur endgültigen Bestimmung der Quotienten der \(a\), \(b\), \(c\), \(d\) gerade als ausreichend erweisen und
\[w' = \frac{w-w_0}{w-w_2}\cdot\frac{w_1-w_2}{w_1-w_0} \tag{3}\]
ergeben.

Besonders interessant ist es endlich (wegen der Rückbeziehung auf frühere Untersuchungen), wenn wir die complexe Ebene irgend einer particulär gewählten Hauptfunction \(w\) neben die gegebene Riemann'sche Fläche \(F_n\) stellen. Da \(w\) eine einwertige algebraische Function der \(F_n\) ist, andrerseits aber zu jedem Punkte von \(F_n\) nur ein Wert von \(w\) gehört, so ist offenbar jene Ebene auf die \(F_n\) Punkt für Punkt wechselweise eindeutig bezogen. Daher das folgende (wiederum für \(p=0\) charakteristische) Resultat: \emph{Die gegebene \(n\)-blättrige Fläche \(F_n\) des Geschlechtes Null lässt sich conform auf eine einfach bedeckte Ebene abbilden, nämlich die complexe Ebene der Hauptfunction \(w\)}\Fn{Für diese durch \(w(z)\) vermittelte Abbildung sind die Verzweigungspunkte der \(F_n\) singuläre Stellen im Sinne von \Go{de-f-I-83}{p. 83} (letzter Absatz).}. Damit haben wir nun in Übereinstimmung mit Formel (1) des gegenwärtigen Paragraphen \NFolio{I}{536}direct den Ansatzpunkt wiedergewonnen, wo unsere \Go{de-f-I-65}{p. 65} u. f. durchgeführten Überlegungen beginnen. Jene bewahren also ihre Bedeutung ganz allgemein für alle Riemann'schen Flächen des Geschlechtes \(p=0\), und so werden wir z. B. für unseren Fall in der complexen Ebene der Hauptfunction \(w\) die \(n\) über einander liegenden Blätter der \(F_n\) in \(n\) neben einander liegende Bereiche der Ebene \(w\) conform übertragen finden. Die verschiedenen Ebenen aber, welche den verschiedenen Hauptfunctionen \(w\) derselben \(F_n\) entsprechen, stehen, in Übereinstimmung mit der Formel (2) des gegenwärtigen Paragraphen, in Kreisverwandtschaft. Wir werden für diese allgemeinen Sätze später eine grosse Reihe von Beispielen kennen lernen.

\SecHead{\SecMark{1-3-2-s2}{§ 2. Die algebraischen Functionen auf einer Riemann'schen Fläche Fₙ des Geschlechtes p=1}}{§ 2.}{Die algebraischen Functionen auf einer Riemann'schen Fläche \(F_n\) des Geschlechtes \(p=1\).}
Kaum minder einfach gestaltet sich die Erledigung des Falles, dass unsere beliebig gewählte Fläche \(F_n\) dem Geschlechte \(p=1\) angehört. Auf einer solchen Fläche \(F_n\) existiert zuvörderst nach unseren bezüglichen Erörterungen \Go{de-f-I-527}{p. 527} ein \emph{Integral der ersten Gattung}, welches wir im Anschluss an die früher (\Go{de-f-I-145}{p. 145} u. f.) von uns gebrauchte Bezeichnungsweise \(u\) nennen. Jedes andere der Fläche zugehörige Integral erster Gattung \(u'\) ist alsdann, wie wir wissen, eine lineare ganze Function \(u' = au + b\) von jenem beliebig particulär gewählten Integral \(u\) und es würde nicht schwer halten, aus der Gesamtheit dieser Integrale ein einzelnes durch geeignete Massnahmen zu charakterisieren. Das Integral \(u\) ist, wofern wir es auf die durch die Querschnitte \(a_1\) und \(b_1\) zerschnittene Fläche einschränken, vom Punkte derselben eindeutig abhängig. Die dabei längs der beiden Querschnitte eintretenden Wertdifferenzen bezeichnen wir, wie üblich, durch \(\omega_1\) und \(\omega_2\).

Das Integral \(u\) spielt nun für unsere Fläche mit \(p=1\) insofern eine ganz ähnliche Rolle, wie soeben bei \(p=0\) die einzelne Hauptfunction, als die Beschreibung der zur \(F_n\) gehörenden Functionen besonders einfach ausfällt, wenn wir die letzteren in ihrer Abhängigkeit vom Integral \(u\) betrachten. Die hiermit bezeichnete Aufgabe ist offenbar für unsere allgemeine Fläche des Geschlechtes \(p=1\) dieselbe, die wir \Go{de-f-I-147}{p. 147} für die damals speciell betrachtete \(F_2\) mit vier Verzweigungspunkten aussprachen. Wollen wir also auch hier vor allen Dingen nachsehen, wie sich die conforme Abbildung gestaltet, welche das Integral \(u\) von der durch \(a_1\), \(b_1\) zerschnittenen Fläche \(F_n\) leistet. Das Fundament dieser Untersuchung ist der nachfolgende, später noch zu belegende Satz: \emph{Hat \(u\) in einem beliebig gewählten Punkte \(z_0\)} \NFolio{I}{537}\emph{der \(F_n\) den Wert \(u_0\), so wird die Umgebung dieses Punktes der \(F_n\) vermöge \(u\) auf die einfach bedeckte Umgebung des \(u_0\) glatt abgebildet}\Fn{Ist \(z_0\) ein Verzweigungspunkt der \(F_n\), so wird die Umgebung desselben auf der Fläche \(F_n\) sich selbst mehrfach überdecken; gleichwohl ist ihr Abbild in der \(u\)-Ebene ein einfach bedeckter Bereich um \(u_0\). Diese Verhältnisse werden weiter unten in \Go{de-1-3-2-s6}{§ 6} näher bewiesen.}. Das Abbild der ganzen \(F_n'\) in der \(u\)-Ebene wird demnach einen einfach zusammenhängenden, ganz im Endlichen gelegenen Bereich derselben darstellen, \emph{der keinen Verzweigungspunkt enthält.} Dieser Bereich wird, wofern wir die Schnitte \(a_1\), \(b_1\) selbst stetig gekrümmt annehmen, von vier stetig gekrümmten Randcurven eingegrenzt sein, welche die Abbilder der vier Ufer von \(a_1\) und \(b_1\) sind. Es wird dabei eine erste der vier Randcurven unseres Bereiches durch die Substitution \(u' = u + \omega_1\) in die gegenüberliegende übergeführt werden, desgleichen eine dritte Randcurve durch \(u' = u + \omega_2\) in die ihr gegenüberliegende vierte.

Die gerade gewonnenen Ergebnisse fassen wir kurz in den Satz zusammen: \emph{Die Fläche \(F_n'\) wird vermöge des Integrales \(u\) conform auf ein im allgemeinen krummliniges Parallelogramm der \(u\)-Ebene abgebildet, dessen gegenüberliegende Seiten durch die soeben geschriebenen Substitutionen \(u' = u + \omega_1\) bez. \(u' = u + \omega_2\) in einander überführbar sind.} Damit haben wir ein Resultat erhalten, das sich dem oben (\Go{de-f-I-147}{p. 147}) für die \(F_2\) mitgeteilten direct an die Seite stellt. Wie damals, können wir es auch nun wieder durch geeignete Legung der Schnitte \(a_1\), \(b_1\), bez. durch ein zweckmässig gewähltes particuläres \(u\) erreichen, dass das fragliche Parallelogramm der \(u\)-Ebene geradlinig wird und die Ecken \(u=0\), \(\omega_1\), \(\omega_2\), \(\omega_1+\omega_2\) bekommt. Wenn wir alsdann unsere Fläche durch die unendlich vieldeutige Function \(u\) abbilden, wie letztere entsteht, falls wir beliebige Überschreitungen unserer beiden Querschnitte zulassen, so finden sich, gerade wie wir dies schon in \Go{de-fig-1-037}{Fig. 37}, \Go{de-f-I-148}{p. 148}, darstellten, als die unendlich vielen Abbilder der Fläche in der \(u\)-Ebene unendlich viele mit einander congruente Parallelogramme, welche diese Ebene lückenlos und einfach bedecken. Dadurch ist alsdann eine ein-\(\infty\)-deutige conforme Beziehung der \(u\)-Ebene auf unsere Fläche \(F_n\) begründet, bei welcher einem Punkte der \(u\)-Ebene immer \emph{ein} Punkt der \(F_n\), einem Punkte der \(F_n\) aber stets solche unendlich viele Punkte der \(u\)-Ebene entsprechen, welche homolog in den unendlich vielen Parallelogrammen dieser Ebene gelegen sind\Fn{Wir haben diese Verhältnisse um so ausführlicher skizziert, als sie ja augenscheinlich die allergrösste Analogie zu gewissen Untersuchungen des vorigen Abschnitts darbieten. In der That setze man an Stelle der \(u\)-Ebene die \(\omega\)-Halbebene, an Stelle des Periodenparallelogramms das Fundamentalpolygon \(F_\mu\) einer Untergruppe der Modulgruppe, endlich an Stelle der Fläche \(F_n\) die geschlossene Fläche \(F_\mu\), welche jenem Polygon entspricht; und man wird für die Sätze des Textes fast Wort für Wort die früheren analogen Sätze erhalten. Man wolle an dieser Bemerkung festhalten, da die hiermit gefundene Analogie nicht nur für die bis jetzt besprochenen geometrischen Verhältnisse besteht, sondern durchaus auch in den sich beiderseits anschliessenden functionentheoretischen Gesichtspunkten in Kraft bleibt. In der That werden wir im nächsten Kapitel genau die nämlichen Schlussweisen und Gedankenentwicklungen, die sich im Texte betreffs der \(u\)-Ebene und der Fläche \(F_n\) sogleich anreihen, für den anderen Fall der Polygone \(F_\mu\) und geschlossenen Flächen \(F_n\)\Sic{k101} durchzuführen haben.}.

\NFolio{I}{538}Nunmehr steht der vollen Anwendung unserer früheren Entwicklungen aus I, 5 nichts mehr im Wege. Wir werden uns aus \(u\), \(\omega_1\), \(\omega_2\) vermöge der Formeln (2) \Go{de-f-I-149}{p. 149} vorab die beiden Functionen \(\wp(u\,|\,\omega_1,\penalty300  \omega_2)\), \(\wp'(u\,|\,\omega_1,\penalty300  \omega_2)\) construieren und dann den Satz heranziehen, dass alle doppeltperiodischen Functionen \(n^{\text{ten}}\) Grades von \(u\), \(\omega_1\), \(\omega_2\) rationale Functionen \(R(\wp, \wp')\) von \(\wp\) und \(\wp'\) sind. Jetzt interpretiere man \(u\) wieder als Function auf unserer \(n\)-blättrigen Fläche \(F_n\) über der \(z\)-Ebene. Da geht dann z. B. die Function \(\wp(u)\) über in eine analytische Function \(\wp(u(z))\) von \(z\), welche auf der unzerschnittenen \(F_n\) \emph{eindeutig} ist; thatsächlich gehen ja beliebige Periodenwege der \(F_n\), auf Grund der geschilderten Beziehung der \(F_n\) zur \(u\)-Ebene in letztere übertragen, dort in Linien zwischen homologen Punkten zweier Parallelogramme über. Zudem ist die Function \(\wp(u(z))\) auf der \(F_n\) überall stetig bis auf einen Punkt (\(u=0\)), wo sie algebraisch im zweiten Grade unendlich wird. \emph{Wir erkennen demnach in \(\wp(u(z))\) eine zweiwertige algebraische Function der \(F_n\).} Sofort schliesst man jetzt allgemein vermöge der gleichen Überlegung: \emph{Die doppeltperiodischen Functionen \(m^{\text{ten}}\) Grades von \(u\), \(\omega_1\), \(\omega_2\) liefern, auf die \(F_n\) übertragen, die sämtlichen \(m\)-wertigen algebraischen Functionen derselben und umgekehrt}\Fn{Diese Umkehrung des ausgesprochenen Satzes haben wir bereits \Go{de-f-I-148}{p. 148} für den damals betrachteten speciellen Fall in Anwendung gebracht.}.

Wir haben auf diese Weise nicht nur den Existenzbeweis für die algebraischen Functionen unserer Fläche \(F_n\) erbracht, sondern wir entnehmen zugleich eine einfache Regel für die Darstellung aller dieser algebraischen Functionen durch einige unter ihnen aus den bezüglichen früheren Sätzen. Eine einwertige algebraische Function existiert auf unserer \(F_n\) nicht (cf. \Go{de-f-I-149}{p. 149}); in der That würde eine solche die \(F_n\) auf eine einfach bedeckte Kugelfläche conform übertragen (welche letztere wir etwa als Träger der complexen Werte jener einwertigen \NFolio{I}{539}Function denken), und eine solche Kugelfläche hat das Geschlecht \(p=0\), nicht aber \(p=1\), wie es doch sein müsste. Demgegenüber giebt es auf der \(F_n\) zweiwertige Functionen, und eine specielle unter ihnen sei \(\wp\), welche der doppeltperiodischen Function \(\wp(u\,|\,\omega_1,\penalty300  \omega_2)\) entsprechen soll. In derselben Weise gehe die dreiwertige algebraische Function \(\wp'\) der \(F_n\) aus der doppeltperiodischen Function \(\wp'(u\,|\,\omega_1,\penalty300  \omega_2)\) hervor. Wir haben dann ersichtlich den Satz: \emph{Alle algebraischen Functionen der \(F_n\) sind als rationale Functionen \(R(\wp, \wp')\) der beiden besonderen unter ihnen \(\wp\), \(\wp'\) darstellbar, welche letztere mit einander durch die Relation verknüpft sind:}
\[\wp'^2 = 4\wp^3 - g_2\wp - g_3. \tag{1}\]
\emph{Umgekehrt sind alle Functionen \(R(\wp, \wp')\) algebraische Functionen auf der Fläche.}

Wenn wir vorhin bei \(p=0\) die gegebene \(F_n\) vermöge einer zugehörigen Hauptfunction abbildeten, so wollen wir hier eine entsprechende Massnahme durchführen, indem wir nämlich unsere \(F_n\) des Geschlechtes \(p=1\) vermöge ihrer zweiwertigen Function \(\wp\) oder irgend einer anderen auf ihr existierenden zweiwertigen Function abbilden. Insofern der einzelne complexe Wert \(\wp\) immer in zwei Punkten der \(F_n\) stattfindet, werden stets zwei Punkte beim Fortgang zur complexen Ebene \(\wp\) über einander zu lagern sein, und wir gelangen solchergestalt überhaupt zu einer doppelten Überlagerung der ganzen \(\wp\)-Ebene. Freilich werden, wie wir wissen, für vereinzelte Werte \(\wp\) (z. B. \(\wp=\infty\)) die beiden bezüglichen Punkte der \(F_n\) coincidieren. In der \(\wp\)-Ebene werden dann an solchen Stellen die beiden über einander liegenden Blätter mit einander zusammenhängen. Thatsächlich müssen ja auch die beiden fraglichen Blätter irgendwie mit einander verzweigt sein, um eine „zusammenhängende“ Riemann'sche Fläche \(F_2\) bilden zu können, da doch auch die gegebene Fläche \(F_n\) zusammenhängend ist. Die Anzahl der in dieser Weise für die \(F_2\) eintretenden Verzweigungspunkte bestimmt sich auf Grund der Formel (2) \Go{de-f-I-494}{p. 494} zu vier. Daher denn das Resultat: \emph{Unsere gegebene Fläche \(F_n\) des Geschlechtes \(p=1\) wird durch die Function \(\wp\) oder irgend eine andere ihrer zweiwertigen Functionen auf eine zweiblättrige Riemann'sche Fläche mit vier Verzweigungspunkten abgebildet.} Hiermit ist denn zur vollen Evidenz gebracht, dass es sich jetzt bei unserer willkürlich gewählten \(F_n\) mit \(p=1\) im Princip um genau die nämlichen Verhältnisse handelt, die wir oben in I, 5 bereits erledigten.

\NFolio{I}{540}\SecHead{\SecMark{1-3-2-s3}{§ 3. Die algebraischen Functionen auf einer Riemann'schen Fläche Fₙ eines beliebigen Geschlechtes}}{§ 3.}{Die algebraischen Functionen auf einer Riemann'schen Fläche \(F_n\) eines beliebigen Geschlechtes.}
Sei nun die vorgelegte Fläche \(F_n\) eine ganz beliebige mit irgend einem Geschlechte \(p\), das wir nur der Kürze halber als \(>1\) annehmen. Auch unter dieser Voraussetzung gelingt es jetzt leicht, den Existenzbeweis zugehöriger algebraischer Functionen zu liefern, und zwar verwerten wir hierbei zweckmässig die zur \(F_n\) gehörenden Integrale zweiter Gattung in ihrer \Go{de-f-I-531}{p. 531} eingeführten Normalform \(Z_z\).

Wir wählen uns auf der \(F_n\) eine Reihe von \(m\) etwa bei \(z = z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) gelegenen Punkten, von denen keine zwei zusammenfallen, noch auch in der \(F_n\) über einander gelegen sein sollen. Wir wollen versuchen, eine \(m\)-wertige algebraische Function der \(F_n\) zu construieren, die an den bezeichneten \(m\) Stellen je einfach algebraisch unendlich wird. Setzen wir vorab voraus, es existiere eine derartige algebraische Function \(w\), und dieselbe werde an jener bei \(z=z_i\) gelegenen Stelle unendlich wie \(\frac{c_i}{z-z_i}\). Man bilde sich alsdann das zu jener Stelle gehörende Normalintegral \(Z_{z_i}\) und untersuche den Ausdruck
\[w - c_1Z_{z_1} - c_2Z_{z_2} - \cdots - c_mZ_{z_m} \tag{1}\]
in Bezug auf sein Verhalten auf der \(F_n\). Derselbe ist auf der \(F_n\) offenbar überall stetig; dabei ist er auf der \(F_n'\) eindeutig und besitzt längs der Schnitte \(a\) und \(b\) constante Wertdifferenzen, er ist also ein Integral erster Gattung. Aber für die Schnitte \(a\) sind diese Wertdifferenzen durchgehends Null, da dies für jedes einzelne Integral \(Z_z\) gilt. Der Ausdruck (1) muss demnach (cf. \Go{de-f-I-524}{p. 524}) auf der \(F_n\) mit einer \emph{Constanten} \(c_0\) identisch sein, und also gewinnen wir für \(w\) die Darstellung:
\[w = c_0 + c_1Z_{z_1} + c_2Z_{z_2} + \cdots + c_mZ_{z_m}. \tag{2}\]

Kehren wir jetzt zurück zur Frage nach der Existenz einer algebraischen Function, die in jenen \(m\) Punkten und sonst nirgends je einfach unendlich wird. Eine solche müsste, wie wir sehen, eine Darstellung (2) zulassen; knüpfen wir also an diese unsere fernere Discussion, wobei aber jetzt die Constanten \(c\) irgend welche noch nicht näher bestimmte Werte haben. Die rechte Seite von (2) stellt im allgemeinen ein Integral zweiter Gattung mit \(m\) Unstetigkeitspunkten dar. Schränken wir dasselbe auf \(F_n'\) ein, so zeigt es längs der Schnitte \(a\) keine von Null verschiedene Wertdifferenzen. Längs \(b_k\) möge \(Z_{z_i}\) die Differenz \(\tau_k^{(i)}\) besitzen, so weist längs dieses Schnittes \NFolio{I}{541}die auf der rechten Seite von (2) stehende Summe die Differenz \(\sum_{i=1}^{m} c_i\tau_k^{(i)}\) auf. Soll also die in Rede stehende Summe auf der \(F_n\) eindeutig sein, \emph{so ist notwendig und hinreichend, dass für alle \(p\) Werte \(k = 1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  p\) die Identität}
\[c_1\tau_k^{(1)} + c_2\tau_k^{(2)} + \cdots + c_m\tau_k^{(m)} = 0 \tag{3}\]
\emph{erfüllt ist.}

Unser Problem ist hierdurch zurückgeführt auf die Auflösung eines Systems von \(p\) homogenen linearen Gleichungen nach den \(m\) Unbekannten \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_m\). Ohne hier sogleich in erschöpfender Weise weiter zu schliessen, ist jedenfalls soviel deutlich, dass für \(m\geqq p+1\) unser Gleichungsystem (3) eine oder mehrere Lösungen in nicht durchgehends verschwindenden \(c\) zulässt. Nehmen wir eines dieser Lösungsysteme, um es auf der rechten Seite von (2) einzutragen, so stellt diese rechte Seite eine eindeutige und damit, wie man sofort erkennt, eine algebraische Function der \(F_n\) dar, die wir nun wieder \(w\) nennen. Sind alle Coefficienten \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_m\) von Null verschieden, so ist \(w\) \(m\)-wertig. Es könnten aber auch einige unter diesen Coefficienten verschwinden, und wir wollen in diesem Sinne sagen, dass \(w\) \emph{im allgemeinen} eine \(m\)-wertige algebraische Function der \(F_n\) sei. \emph{Als solche ist sie mit \(z\) verbunden durch eine irreducibele algebraische Gleichung \(f(w, z)=0\), in der \(w\) bis auf den \(n^{\text{ten}}\), \(z\) aber bis auf den \(m^{\text{ten}}\) Grad ansteigt}\Fn{Auch hier müssen wir wieder des in der zweiten Note \Go{de-f-I-498}{p. 498} besprochenen besonderen Falls gedenken. Zufolge der damaligen Erörterungen könnte es vielleicht eintreten, dass \(w\) in der irreducibelen Relation \(f(w, z)=0\) nur auf den Grad \(\frac{n}{\tau}\) anstiege, welche letztere von sich aus zu einer Fläche \(F_{\frac{n}{\tau}}\) führen würde, aus der erst durch \(\tau\)-fache Überlagerung unsere \(F_n\) entspränge. Dann findet sich jedes zusammengehörige Wertsystem \(w\), \(z\) in der \(F_n\) \(\tau\) Male. Für die im Texte mit \(w\) bezeichnete Function kann dieser Fall indessen nicht eintreten, da dem Werte \(w=\infty\) ausdrücklich \(m\) \emph{verschiedene} Werte \(z\) zugeordnet sein sollten.}. Jetzt sind mit \(w\) auch alle rationalen Functionen \(R(w, z)\) algebraische Functionen der \(F_n\), und umgekehrt sind alle algebraischen Functionen der \(F_n\) in dieser Gestalt \(R(w, z)\), wie wir wissen, darstellbar. \emph{Die Existenz der algebraischen Functionen ist damit für unsere beliebig gewählte \(F_n\) des Geschlechtes \(p\) in erschöpfender Weise dargelegt.}

Setzen wir noch hinzu, dass eine Darstellung (2) für jede algebraische Function \(w\) unserer \(F_n\) geleistet werden kann. Freilich versagt unser ursprünglicher Ansatz, wofern von den \(m\) Unstetigkeitspunkten \NFolio{I}{542}von \(w\) einige oder gar alle mit einander coincidieren. Findet dies statt, so wähle man (um Weitläufigkeiten, wie Einführung von Integralen mit mehrfachen Unendlichkeitsstellen, zu vermeiden) die Constante \(a\) in \(w' = \frac{1}{w-a}\) derart, dass die \(m\) Unstetigkeitspunkte von \(w'\) durchgehends getrennt liegen (was keine Schwierigkeit hat). Statt \(w\) werden wir dann \(w'\) der Darstellung (2) unterziehen können.

Im Anschluss an die entsprechenden Überlegungen bei \(p=0\) und \(p=1\) handeln wir hier schliesslich noch von der Abbildung der \(F_n\) vermöge einer ihrer algebraischen Functionen \(w\). Sei die \(m\)-wertige Function \(w\) mit \(z\) durch die irreducibele Relation \(f(w, z)=0\) verknüpft, und sei \(w\) derart gewählt, dass das einzelne Wertsystem \(w\), \(z\) im allgemeinen nur in \emph{einem} Punkte der \(F_n\) eintritt. Man wolle jetzt in \(f(w, z)=0\) die Variabele \(w\) als unabhängig auffassen und dementsprechend die Relation \(f(w, z)=0\) durch eine \(m\)-blättrige Fläche \(F_m\) über der complexen \(w\)-Ebene versinnlichen. Auch auf dieser \(F_m\) findet das einzelne Wertsystem \(w\), \(z\) im allgemeinen nur in einem Punkte statt, und es sind offenbar auf diese Weise die beiden Flächen \(F_n\) und \(F_m\) wechselweise eindeutig auf einander bezogen. Da aber \(w\) eine algebraische Function von \(z\) ist, so können wir dieses Resultat offenbar dahin aussprechen: \emph{Die gegebene Fläche \(F_n\) wird durch eine ihr angehörende \(m\)-wertige algebraische Function \(w\) conform auf eine \(m\)-blättrige Fläche \(F_m\) über der \(w\)-Ebene abgebildet} (cf. Note \Go{de-f-I-535}{p. 535}).

Die algebraischen Functionen der \(F_m\) sind die Grössen \(R(w, z)\), coincidieren also geradezu mit denen der \(F_n\). Wir werden dies Sachverhältnis in folgender Weise interpretieren: Die algebraischen Functionen der \(F_n\) betrachten wir als abhängig vom einzelnen Punkte der \(F_n\). Indem wir diesen Punkt in die \(F_m\) über der \(w\)-Ebene hinüberwerfen, \emph{denken wir den im fraglichen Punkte stattfindenden Wert der einzelnen algebraischen Function mit übertragen.} Insgesamt überträgt sich unsere Function alsdann in eine algebraische Function der \(F_m\). In völlig gleicher Weise entspringen aus den Integralen der drei Gattungen auf der \(F_n\) bei der Übertragung die zur \(F_m\) gehörenden Integrale bez. der nämlichen Gattung. Wir können also zur Untersuchung unseres hier in Rede stehenden Systems der algebraischen Functionen \(R(w, z)\) und ihrer Integrale unter unendlich vielen Riemann'schen Flächen, die alle auf einander wechselweise eindeutig bezogen sind, eine nach Willkür auswählen. Damit ist die besondere Stellung des \(z\) in den bisherigen Entwicklungen auf das richtige Mass zurückgeführt; in der That erscheint jetzt \(z\) coordiniert eingeordnet in das ganze System der hier algebraisch mit einander verwandten \NFolio{I}{543}Grössen \(R(w, z)\), unter denen erst dadurch eine einzelne besonders ausgezeichnet wird, dass wir unter all' jenen Riemann'schen Flächen eine specielle zu Grunde legen. Oder auch: Unter all' den verschiedenen eindeutig auf einander abbildbaren Riemann'schen Flächen, welche den verschiedenen Functionen \(R(w, z)\) entsprechen, ist die \(F_n\), von der wir ausgingen, nur insofern ausgezeichnet, als wir gerade \(R(w, z)=z\) als die unabhängig veränderliche Function betrachten wollen\Fn{Um keine einzelne der Functionen \(R(w, z)\) zu bevorzugen, benennen wir deren Inbegriff im folgenden gern mit einem aus den \Name{Weierstrass}'schen Vorlesungen stammenden Ausdruck als \emph{algebraisches Gebilde.} \NPar Ihr klares geometrisches Substrat findet die hiermit bezeichnete Ansicht, wenn man mit \Name{Klein} in dessen oben genanntem Schriftchen (\Go{de-f-I-493}{p. 493}, Note) den Aufbau der Riemann'schen Theorie damit beginnt, dass man nicht eine mehrblättrige Fläche über der \((x+iy)\)-Ebene, sondern irgend eine geschlossene Fläche zu Grunde legt, die dann durch jede einzelne auf ihr existierende „algebraische“ (i. e. eindeutige) Function auf eine mehrblättrige Fläche über der Ebene abgebildet wird. Leider können wir dieser allgemeineren Auffassung der Theorie im Texte nicht weiter nachgehen; es ist dies aber auch insofern nicht nötig, als wir bei den weiterhin in Betracht kommenden Riemann'schen Flächen eine ausgezeichnete algebraische Function immer von vornherein kennen.}.

\SecHead{\SecMark{1-3-2-s4}{§ 4. Die Functionen φ einer Fₙ von höherem Geschlechte}}{§ 4.}{Die Functionen \(\varphi\) einer \(F_n\) von höherem Geschlechte.}
Nachdem voraufgehend auf unserer willkürlich gewählten \(F_n\) in allen Fällen die Existenz zugehöriger algebraischer Functionen bewiesen ist, gilt es nun im Falle \(p>1\) noch tiefer in die Untersuchung derselben einzuführen. Wir definieren zu dem Ende von den Integralen erster Gattung aus eine besondere Art algebraischer Functionen der \(F_n\), die berufen sind, weiterhin eine sehr wichtige Rolle zu spielen.

Sei \(w_1,\penalty300  w_2,\penalty300  \cdots,\penalty300  w_p\) ein System von \(p\) linear-unabhängigen Integralen erster Gattung der \(F_n\), \(w\) aber ein beliebiges \((p+1)^{\text{tes}}\) solches Integral. Letzteres stellt sich durch jene \(p\) Integrale in der Form:
\[w = \alpha_0 + \alpha_1w_1 + \alpha_2w_2 + \cdots + \alpha_pw_p \tag{1}\]
mit constanten Coefficienten \(\alpha\) dar. Durch Differentiation von \(w\) nach \(z\) entspringt, wie wir schon gelegentlich bemerkten, eine algebraische Function der \(F_n\); wir nennen dieselbe allgemein
\[\varphi = \frac{dw}{dz}\]
und bezeichnen in entsprechender Weise die aus \(w_1,\penalty300  w_2,\penalty300  \cdots,\penalty300  w_p\) zu bildenden Functionen durch \(\varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_p\). \emph{Letztere sind alsdann linear unabhängig}; bestände nämlich eine Relation:
\NFolio{I}{544}\[\beta_0 + \beta_1\varphi_1 + \beta_2\varphi_2 + \cdots + \beta_p\varphi_p = 0\]
identisch, so würde durch Integration nach \(z\)
\[\beta_0z + \beta_1w_1 + \beta_2w_2 + \cdots + \beta_pw_p = c \tag{2}\]
folgen, unter \(c\) die Integrationsconstante verstanden. Damit aber die linke Seite der letzten Gleichung auch für \(z=\infty\) ihren Wert \(c\) behält, muss offenbar \(\beta_0=0\) sein, womit (2) zu einer linearen Identität zwischen den \(w_i\) wird, die doch zufolge unserer Voraussetzung nicht existieren kann. Indem sich also die \(p\) Functionen \(\varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_p\) thatsächlich als linear-unabhängig erweisen, entspringt durch Differentiation von (1) der wichtige Satz: \emph{Jede zur \(F_n\) gehörende Function \(\varphi\) ist eine lineare homogene Verbindung}
\[\varphi = \alpha_1\varphi_1 + \alpha_2\varphi_2 + \cdots + \alpha_p\varphi_p \tag{3}\]
\emph{von \(p\) besonders ausgewählten, linear-unabhängigen Functionen \(\varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_p\).}

Um jetzt die Wertigkeit einer beliebigen Function \(\varphi\) auf der \(F_n\) zu bestimmen, greifen wir irgend einen etwa bei \(z_0\) gelegenen Punkt der \(F_n\) auf, in welchem das zu \(\varphi\) gehörige Integral erster Gattung \(w\) den Wert \(w_0\) haben möge. Es gilt dann in der Umgebung von \(z_0\) für das jedenfalls endliche \(w\) die Darstellung:
\[w - w_0 = a_1(z-z_0) + a_2(z-z_0)^2 + \cdots, \tag{4}\]
wobei wir aber noch darauf Bezug nehmen müssen, welche Bedeutung wir dem Ausdruck \((z-z_0)\) für besondere Lage des Punktes \(z_0\) zuerkennen wollten. Erstlich haben wir nämlich im Falle \(z_0=\infty\) an Stelle der Entwicklung (4) die folgende
\[w - w_0 = \frac{a_1}{z} + \frac{a_2}{z^2} + \cdots, \tag{5}\]
während für einen Verzweigungspunkt \(z_0\), in dem \(\nu\) Blätter zusammenhängen, die Entwicklung eintritt:
\[w - w_0 = a_1(z-z_0)^{\frac{1}{\nu}} + a_2(z-z_0)^{\frac{2}{\nu}} + \cdots. \tag{6}\]

Es werden sich auf der Fläche \(F_n\) besondere Punkte ausfindig machen lassen, für welche in der bezüglichen Entwicklung (4) der erste Coefficient \(a_1\) verschwindet; an solchen Stellen wird alsdann die algebraische Function \(\varphi = \frac{dw}{dz}\) verschwinden. Aber wir bemerken, dass wir in den besonderen Entwicklungen (5) und (6), insofern es sich hier um ein beliebiges Integral erster Gattung \(w\) handeln soll, die Coefficienten \(a_1\gtrless 0\) annehmen müssen. Den speciellen Fall, dass auch in diesen nur für eine endliche Anzahl von Punkten gültigen Entwicklungen ein oder einige der aufgeschriebenen Anfangscoefficienten \NFolio{I}{545}\(a_1, a_2, \cdots\) verschwinden, werden wir hernach noch besonders zu erklären haben.

Durch Differentiation unserer Formeln (4) bis (6) kommt jetzt sofort: In jedem Verzweigungspunkte wird \(\varphi\) algebraisch unendlich im Grade \((\nu-1)\), da in der That aus (6):
\[\varphi = \frac{dw}{dz} = \frac{a_1}{\nu}(z-z_0)^{-\frac{\nu-1}{\nu}} + \cdots\]
folgt und \((z-z_0)^{\frac{1}{\nu}}\) im fraglichen Punkte auf der \(F_n\) einfach algebraisch verschwindet. Zugleich wird \(\varphi\), wie ohne weiteres ersichtlich, an keiner anderen Stelle der \(F_n\) unendlich. Als Wertigkeit von \(\varphi\) ergiebt sich sonach unter Gebrauch von (2) \Go{de-f-I-494}{p. 494}:
\[\sum(\nu-1) = 2p-2+2n, \tag{7}\]
wo sich die Summe linker Hand auf die sämtlichen Verzweigungspunkte der \(F_n\) bezieht. Hieraus schliessen wir sofort, dass \(\varphi\) auf der \(F_n\) im ganzen \((2p-2+2n)\) Nullpunkte besitzt. Von letzteren liegen \(2n\) bei \(z=\infty\), da \(\varphi\) in der That auf Grund von (5) in jedem der \(n\) Blätter bei \(z=\infty\) algebraisch im Grade zwei verschwindet\Fn{Wir nehmen hier der Kürze halber an, dass bei \(z=\infty\) kein Verzweigungspunkt der \(F_n\) gelegen ist, was keine wesentliche Einschränkung ist.}. So bleiben noch \((2p-2)\) Nullpunkte rückständig und von diesen hat, wie wir sogleich (in \Go{de-1-3-2-s6}{§ 6}) noch zu zeigen haben, kein einziger auf der \(F_n\) eine von vornherein bestimmte Lage. Sprechen wir also zusammenfassend den Satz aus: \emph{Unsere Functionen \(\varphi\) haben auf der \(F_n\) \((2p-2)\) bewegliche Nullpunkte, während die übrigen Nullpunkte, sowie alle Unstetigkeitspunkte für die sämtlichen verschiedenen \(\varphi\) die nämliche Lage besitzen.}

Hier ist nun auch evident, was das Verschwinden von \(a_1\) in einer Entwicklung (5) oder (6) zu bedeuten hat. In dem Falle wird offenbar einer der \((2p-2)\) beweglichen Nullpunkte in denjenigen besonderen Punkt hineingerückt sein, für dessen Umgebung die fragliche Reihenentwicklung gilt. Infolge der schon betonten Beweglichkeit jener \((2p-2)\) Punkte müssen wir also in der That bei einem allgemeinen \(w\) in (5) und (6) \(a_1\gtrless 0\) annehmen. Sollte übrigens einer der \((2p-2)\) beweglichen Nullpunkte bei einem speciell vorliegenden \(\varphi\) in einen der Unstetigkeitspunkte hineingerückt sein, so wollen wir ihn auch dort noch als Nullpunkt rechnen, der dann freilich mit einem \((\nu-1)\)-fachen Unstetigkeitspunkte coincidiert. Eine entsprechende Bemerkung soll auch für den Fall gelten, dass einer jener beweglichen Nullpunkte nach \(z=\infty\) fällt.

\NFolio{I}{546}Diese letztere Auffassung erscheint besonders dann als zweckmässig, wenn wir, was im folgenden zumeist geschieht, \Sp{Quotienten} aus den zu unserer Fläche \(F_n\) gehörenden Functionen \(\varphi\) betrachten. Indem nämlich auf Grund unserer Verabredung die sämtlichen \(\varphi\) in den Verzweigungspunkten und bei \(z=\infty\) übereinstimmendes Verhalten zeigen, kommen für den Quotienten zweier unter ihnen: \(\varphi\), \(\varphi'\) nur noch je die \((2p-2)\) beweglichen Nullpunkte derselben zur Geltung. \emph{Wir haben also in einem solchen Quotienten eine \((2p-2)\)-wertige oder auch noch geringerwertige algebraische Function der \(F_n\), letzteres dann, wenn die beweglichen Nullpunkte von \(\varphi\) zum Teil mit denen von \(\varphi'\) coincidieren.}

Die \(\varphi\)-Quotienten gewinnen eine ganz besondere Bedeutung, wenn wir auf die Anschauungen des vorigen Paragraphen zurückgehen, nach denen die \(F_n\) eine ist unter unendlich vielen, wechselweise eindeutig auf einander bezogenen Riemann'schen Flächen. Zu jeder derselben wird im Sinne der bisherigen Entwicklungen ein besonderes System von Functionen \(\varphi\) gehören; denn bei Zugrundelegung einer \(F_m\) an Stelle der \(F_n\) müssen wir ja, um die zur \(F_m\) gehörigen \(\varphi\) zu erhalten, die Differentiale der Integrale erster Gattung durch das Differential derjenigen algebraischen Function dividieren, die \(F_n\) auf \(F_m\) abbildet. Wenn wir aber \(\varphi\)-Quotienten bilden, so handelt es sich allein noch um die Quotienten von Differentialen der Integrale erster Gattung. Da kommt wirklich jede Beziehung auf irgend eine particuläre unter jenen unendlich vielen Flächen in Wegfall, und wir werden also den Satz aufstellen können: \emph{Die \(\varphi\)-Quotienten der Fläche \(F_n\) gehen bei Transformation der \(F_n\) durch eine zugehörige \(m\)-wertige algebraische Function direct in die \(\varphi\)-Quotienten der bezüglichen \(F_m\) über; sie verhalten sich also gegenüber der in Rede stehenden Transformation invariant.}

\SecHead{\SecMark{1-3-2-s5}{§ 5. Der Riemann-Roch'sche Satz}}{§ 5.}{Der Riemann-Roch'sche Satz.}
Im vorletzten Paragraphen haben wir für den Fall eines beliebigen Geschlechtes \(p>1\) nur erst im allgemeinen die Existenz algebraischer Functionen auf unserer \(F_n\) zum Nachweise gebracht; eine etwas tiefer dringende Betrachtung dieser Functionen haben wir hier nachzuholen, wobei uns die inzwischen aufgestellten Functionen \(\varphi\) wesentliche Dienste leisten sollen.

Wir knüpfen hier unmittelbar an den in \Go{de-1-3-2-s3}{§ 3} verfolgten Gedankengang und insbesondere an Formel (3) \Go{de-f-I-541}{p. 541} an. Übrigens denken wir die vorgeschriebenen \(m\) Unstetigkeitstellen bei \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) so gewählt, dass keine derselben in einem Verzweigungspunkte der \(F_n\) gelegen ist oder nach \(z=\infty\) fällt. Es liegt freilich eine solche Einschränkung \NFolio{I}{547}keineswegs im Wesen unserer anzustellenden Untersuchung begründet; sie wird vielmehr hier nur deshalb eingeführt, um unsere Entwicklung nicht dadurch zu complicieren, dass jene \(m\) Unstetigkeitstellen mit festen Null- und Unstetigkeitspunkten der Functionen \(\varphi\) collidieren. In der That könnten wir ja auch, wofern dies eintreten sollte, an Stelle der \(F_n\) eine \(F_m\) der Betrachtung zu Grunde legen, die wir derartig auswählen, dass sie unserer Forderung genügt. Durch diese Forderung ist also keinerlei Einschränkung unseres weiterhin aufzustellenden Hauptsatzes begründet.

Es soll sich jetzt darum handeln, die Anzahl aller algebraischen Functionen aufzustellen, die nirgendwo sonst auf der \(F_n\) unendlich werden, als an den bezeichneten Stellen \(z_i\), und auch an diesen nicht mehr als einfach. Wir führen zu dem Ende dasjenige System von \(p\) Functionen \(\varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_p\) ein, welches den \Go{de-f-I-529}{p. 529} definierten \(p\) Normalintegralen \(j_1,\penalty300  j_2,\penalty300  \cdots,\penalty300  j_p\) entspricht. Dann ist auf Grund von (5) \Go{de-f-I-532}{p. 532} die zum Integral \(Z_{z_i}\) gehörende Periode \(\tau_k^{(i)}\) jeweils vom Factor \(-2i\pi\) abgesehen nichts anderes als der Wert \(\varphi_k(z_i)\) der Function \(\varphi_k\) im bezüglichen bei \(z_i\) gelegenen Unstetigkeitspunkt, und also nimmt das System der \(m\)\Sic{k102} Gleichungen (3) \Go{de-f-I-541}{p. 541} die Gestalt an:
\[\begin{array}{l} c_1\varphi_1(z_1) + c_2\varphi_1(z_2) + \cdots + c_m\varphi_1(z_m) = 0, \\ c_1\varphi_2(z_1) + c_2\varphi_2(z_2) + \cdots + c_m\varphi_2(z_m) = 0, \\ \hdotsfor{1} \\ c_1\varphi_p(z_1) + c_2\varphi_p(z_2) + \cdots + c_m\varphi_p(z_m) = 0. \end{array} \tag{1}\]
Dieses Gleichungsystem haben wir nun weiter zu discutieren.

Seien unter den Gleichungen (1) im ganzen \(\tau\) die Folgen der übrigen \((p-\tau)\) Gleichungen, so denken wir uns diese letzteren \((p-\tau)\) Gleichungen etwa an erster Stelle im Systeme (1) angeordnet. Es ist alsdann möglich, durch zweckmässige lineare Verbindungen der linken Seiten der \((p-\tau)\) ersten Gleichungen (1) jede der linken Seiten der \(\tau\) letzten Gleichungen identisch, d. i. unabhängig von den \(c\), herzustellen. Noch ausführlicher sprechen wir diesen Satz dahin aus, dass sich \((p-\tau)\) Constante \(\alpha_k^{(l)}\) finden lassen, für welche die Gleichung
\[\varphi_{p-\tau+l}(z_i) = \alpha_1^{(l)}\varphi_1(z_i) + \alpha_2^{(l)}\varphi_2(z_i) + \cdots + \alpha_{p-\tau}^{(l)}\varphi_{p-\tau}(z_i) \tag{2}\]
bei allen \(\tau\cdot m\) Wertcombinationen \(i = 1,\penalty300  2,\penalty300  \cdots,\penalty300  m\); \(l = 1,\penalty300  2,\penalty300  \cdots,\penalty300  \tau\) erfüllt ist.

Nunmehr können wir aber die eben gewonnenen \(\tau\cdot m\) Gleichungen (2) auch dahin interpretieren, dass jede der \(\tau\) speciellen Functionen:
\[\varphi_{p-\tau+l}' = \varphi_{p-\tau+l} - \alpha_1^{(l)}\varphi_1 - \alpha_2^{(l)}\varphi_2 - \cdots - \alpha_{p-\tau}^{(l)}\varphi_{p-\tau} \tag{3}\] \NFolio{I}{548}mit \(l = 1,\penalty300  2,\penalty300  3,\penalty300  \cdots \tau\) ausnahmslos in allen \(m\) Stellen bei \(z_1,\penalty300  z_2,\penalty300  z_3,\penalty300  \cdots,\penalty300  z_m\) verschwindet. An diese Auffassung der Sache werden wir jetzt weitere Folgerungen knüpfen. Man bemerke nämlich, dass wir die \(p\) Functionen
\[\varphi_1, \varphi_2, \cdots, \varphi_{p-\tau}, \varphi_{p-\tau+1}', \varphi_{p-\tau+2}', \cdots, \varphi_p' \tag{4}\]
an Stelle der ursprünglichen als ein System linear-unabhängiger Functionen \(\varphi\) gebrauchen können, da sich in der That die ursprünglichen \(\varphi\) vermöge (3) linear in den Functionen (4) darstellen lassen. Indem hiernach insbesondere die letzten \(\tau\) unter den Functionen (4) linear-unabhängig sind, \emph{existieren unserer über die Gleichungen \((1)\) gemachten Annahme entsprechend \(\tau\) linear-unabhängige Functionen \(\varphi\), deren jede in allen \(m\) Punkten \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) verschwindet.}

Jetzt behaupten wir weiter, dass nicht noch ein \((\tau+1)^{\text{tes}}\), von jenen \(\tau\) Functionen \(\varphi\) linear-unabhängiges \(\varphi\) zugleich in allen \(m\) Punkten \(z_i\) verschwinden kann. Ein solches würde nämlich eine Darstellung
\[\varphi = \beta_1\varphi_1 + \beta_2\varphi_2 + \cdots + \beta_{p-\tau}\varphi_{p-\tau} + \gamma_1\varphi_{p-\tau+1}' + \cdots + \gamma_\tau\varphi_p'\]
mit nicht durchgehends verschwindenden \(\beta\) besitzen, und es wäre, wenn \(\varphi\) in der That in allen \(m\) Punkten \(z_i\) verschwände, offenbar infolge von (2):
\[\beta_1\varphi_1(z_i) + \beta_2\varphi_2(z_i) + \cdots + \beta_{p-\tau}\varphi_{p-\tau}(z_i) = 0\]
für alle \(m\) Werte \(i = 1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  m\) erfüllt. Das aber würde heissen, dass auch die \((p-\tau)\) ersten Gleichungen (1) nicht von einander linear unabhängig sind, was wir doch annahmen. Wenn wir also anfangs sagten, dass von den \(p\) Gleichungen (1) im ganzen \(\tau\) die Folge der übrigen sind, so werden wir die solchergestalt definierte Zahl \(\tau\) auch noch dadurch erklären können, dass wir sagen: \emph{Es lassen sich genau \(\tau\) linear-unabhängige Functionen \(\varphi\) ausfindig machen}\Fn{Und zwar natürlich wieder auf die mannigfaltigste Weise.}, \emph{deren jede in allen \(m\) Punkten \(z_i\) verschwindet.}

Durch Auflösung des Gleichungsystems (1) drücken sich jetzt \((p-\tau)\) unter den Coefficienten \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_m\) durch die übrigen \((m-p+\tau)\) linear und homogen aus; diese letzteren \((m-p+\tau)\) Coefficienten bleiben dann aber durchaus willkürlich wählbar. Hierbei muss man bemerken, dass in einem etwa vorliegenden Lösungsystem \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_m\) selbstverständlich auch mit Null identische \(c\) eingehen können. Das hat dann jedesmal zur Folge, dass aus (2) \Go{de-f-I-540}{p. 540} der betreffende Term ausfällt, und also die Wertigkeit der dargestellten Function um eine Einheit abnimmt. Insbesondere könnte sogar der Fall eintreten, dass bei \emph{allen} möglichen Lösungsystemen der \(c\) z. B. der letzte Coefficient \(c_m\) verschwände. Dann würde die Wertigkeit der \NFolio{I}{549}in Rede stehenden Functionen durchweg \(\leqq(m-1)\) sein. Wenn wir hier also die Gesamtheit der Lösungsysteme von (1) aufstellen wollen, so erhalten wir die Gesamtheit derjenigen algebraischen Functionen der \(F_n\) von einer Wertigkeit \(\leqq m\), \emph{die an der einzelnen der \(m\) vorgeschriebenen Stellen entweder einfach unendlich werden oder aber endlich sind, die aber doch sicher in allen übrigen Punkten der \(F_n\) endlich bleiben}\Fn{Dass es Fälle giebt, in denen in der That einzelne der vorgegebenen Punkte \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) aus der Reihe der Unstetigkeitspunkte herausfallen, ist insbesondere von den Herren \Name{Brill} und \Name{Nöther} in deren sogleich zu nennender Abhandlung in Bd. 7 der Math. Ann. betont worden.}. Da von den Coefficienten \(c\) im ganzen \((m-p+\tau)\) willkürlich bleiben, so haben wir in Anbetracht der so charakterisierten algebraischen Functionen der \(F_n\) den Satz, \emph{dass sie sich alle aus \((m-p+\tau)\) linear-unabhängigen besonderen Functionen ihrer Art linear mit constanten Coefficienten aufbauen lassen.} Diese lineare Darstellung enthält aber im allgemeinen noch eine additive Constante \(c_0\), wie man in (2) \Go{de-f-I-540}{p. 540} sieht. Indem wir hierauf Rücksicht nehmen, werden wir das gewonnene Resultat so formulieren können: \emph{Die allgemeinste algebraische Function unserer Art enthält im ganzen noch \((m-p+\tau+1)\) willkürliche Constante linear und homogen.}

Die hiermit geleistete Abzählung ist von \Name{Riemann} in Nr. 5 seiner „Abel'schen Functionen“ nur erst begonnen worden und wurde dann von \Name{Roch} genau in der Weise, wie wir es schilderten, zu Ende geführt\Fn{Man vergl. die \Name{Roch}'sche Arbeit, \emph{Über die Anzahl der willkürlichen Constanten in algebraischen Functionen}, Crelle's Journ. Bd. 64, p. 372 (1865).}. In diesem Sinne benennen wir den in Rede stehenden Satz künftighin als den \emph{Riemann-Roch'schen Satz.} Derselbe gehört infolge seiner grossen Allgemeinheit zu den wichtigsten Grundlagen der Theorie der algebraischen Functionen.

\SecHead{\SecMark{1-3-2-s6}{§ 6. Ausdehnung des Riemann-Roch'schen Satzes auf p=0 und p=1. Eine besondere Anwendung desselben bei p>1}}{§ 6.}{Ausdehnung des Riemann-Roch'schen Satzes auf \(p=0\) und \(p=1\). Eine besondere Anwendung desselben bei \(p>1\).}
In den drei letzten Paragraphen haben wir das Geschlecht \(p\) unserer willkürlich gewählten Fläche stets \(>1\) vorausgesetzt. Inzwischen gelten die gewonnenen Resultate in einfachster Weise auch in den beiden Fällen \(p=0\) und \(p=1\), wie wir hier nachträglich belegen wollen.

Erstlich bei \(p=0\) giebt es, wie wir sahen, keine Integrale erster Gattung, während an Stelle der Integrale zweiter Gattung die Hauptfunctionen eintraten. Ist eine unter ihnen particulär gewählte durch \NFolio{I}{550}\(w\) bezeichnet und ist \(w_i\) der Wert von \(w\) im Punkte \(z_i\) der \(F_n\), so können wir geradezu an Stelle des Integrals \(Z_{z_i}\) in (2) \Go{de-f-I-540}{p. 540} für den gegenwärtigen Fall den Ausdruck \(\frac{1}{w-w_i}\) treten lassen. Suchen wir jetzt nach einer algebraischen Function \(w'\) der \(F_n\), welche in \(m\) bei \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) gewählten Punkten der \(F_n\) je einfach unendlich wird, sonst aber endlich bleibt, so haben wir offenbar als allgemeinsten Ausdruck derselben:
\[w' = c_0 + \frac{c_1}{w-w_1} + \frac{c_2}{w-w_2} + \cdots + \frac{c_m}{w-w_m}, \tag{1}\]
wo \(c_0,\penalty300  c_1,\penalty300  \cdots,\penalty300  c_m\) irgend welche Constante sind. An Stelle von (2) \Go{de-f-I-540}{p. 540} tritt also bei \(p=0\) die \emph{Partialbruchzerlegung} für den Ausdruck \(R(w)\) der fraglichen Function \(w'\). Im übrigen aber ergiebt die Abzählung der in (1) auftretenden Constanten: \emph{Unter der Bestimmung, dass im Falle \(p=0\) für \(\tau\) einfach Null gesetzt wird, gilt der Riemann-Roch'sche Satz auch für die Flächen \(F_n\) des Geschlechtes \(p=0\).} Man bemerkt übrigens leicht, \emph{dass sich im gegenwärtigen Falle in mannigfachster Weise \(m\) linear-unabhängige Functionen \((1)\) als \(m\)-wertige Functionen der \(F_n\) wählen lassen;} ein Ausfallen einzelner Unendlichkeitstellen, welches wir soeben im allgemeinen Falle als möglich bezeichnet hatten, findet also bei \(p=0\) jedenfalls nicht statt.

Bei \(p=1\) haben wir die Besonderheit, dass auf der \(F_n\) nur eine einzige Function \(\varphi\) existiert. Dieselbe wird bei \(z=\infty\) in jedem Blatte der \(F_n\) im zweiten Grade verschwinden, sowie im einzelnen Verzweigungspunkte \((\nu-1)\)-fach unendlich werden. In allen übrigen Punkten der \(F_n\) wird dagegen \(\varphi\) endlich und von Null verschieden sein. Wir bemerken nebenher: In diesen Verhältnissen ist der früher (\Go{de-f-I-537}{p. 537}) benutzte Satz begründet, dass bei Abbildung der \(F_n\) durch das Integral \(u = \int\varphi dz\) die Umgebung jedes Punktes \(z_0\) der \(F_n\) sich glatt auf die einfach bedeckte Umgebung eines bezüglichen Punktes \(u_0\) abbildet. Dies findet nämlich statt, falls an der bezeichneten Stelle \((u-u_0)\) in erster Annäherung mit \((z-z_0)\) proportional ist, diesen letzteren Ausdruck \((z-z_0)\) für die Verzweigungspunkte etc. immer im früher erklärten Sinne gebraucht. Dass aber die in Rede stehende Proportionalität von \((u-u_0)\) und \((z-z_0)\) thatsächlich für \emph{alle} Punkte der \(F_n\) stattfindet, ist, wie man leicht ins einzelne verfolgt, die unmittelbare Folge der vorausgeschickten Angaben über Null- und Unstetigkeitstellen von \(\varphi\)\Fn{Man versäume nicht, die entsprechende Überlegung auch bei \(p>1\) durchzuführen. In der Abbildung der \(F_n'\) durch ein Integral \(\int\varphi dz\) wird ein Verzweigungspunkt nur an denjenigen Stellen auftreten, welche einen der \((2p-2)\) beweglichen Nullpunkte von \(\varphi\) abbilden. Wir führen ohne Beweis an, dass die fragliche Abbildung aus \(p\) über einander geschichteten Parallelogrammen besteht, wobei je zwei unmittelbar über einander liegende Parallelogramme durch zwei Verzweigungspunkte verbunden sind. Insgesamt treten also in der That \((2p-2)\) solche Verzweigungspunkte auf (vergl. Riemann, Abel'sche Functionen, Nr. 12).}.

\NFolio{I}{551}Alle an die Integrale zweiter Gattung voraufgehend geknüpften Entwicklungen, \emph{insbesondere also auch die Ableitung des Riemann-Roch'schen Satzes bleiben jetzt für \(p=1\) uneingeschränkt in Geltung.} Es tritt nur zufolge der gerade durchgeführten Überlegung dieselbe Vereinfachung, wie bei \(p=0\) ein, \emph{dass nämlich \(\tau\) stets den Wert Null hat.} Auch darin gleicht der Fall \(p=1\) dem Falle \(p=0\), dass wir die eine bei ihm allein zu befriedigende Gleichung (1\Sic{k103}) \Go{de-f-I-541}{p. 541}, wie man sofort sieht, jedenfalls durch lauter nicht verschwindende \(c\) befriedigen können. \emph{Für das gewählte System der \(m\) Unstetigkeitspunkte \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) existieren also auch bei \(p=1\) zugehörige algebraische Functionen, die wirklich \(m\)-wertig sind}, was man für später festhalten wolle.

Letzten Endes fügen wir hier noch mit Hülfe des Riemann-Roch'schen Satzes den Beweis unserer im letzten\Sic{k347} Paragraphen unbewiesen gelassenen Behauptung an, dass bei \(p>1\) jene \((2p-2)\) Nullpunkte der Functionen \(\varphi\) auch wirklich alle auf der \(F_n\) beweglich sind. Nehme man nämlich im Gegenteil an, dass in einem etwa bei \(z_1\) gelegenen Punkte sämtliche Functionen \(\varphi\) verschwinden. Wir wollen alsdann nachsehen, wieviele \emph{ein}wertige Functionen auf der \(F_n\) existieren, die bei \(z_1\) unendlich werden. Der Riemann-Roch'sche Satz giebt für diese Anzahl den Wert \(m-p+\tau+1 = 2\), da \(m=1\), \(\tau=p\) zufolge unserer Annahme zutrifft. Diese Functionen können sich auch, wie ein Blick auf Formel (1) \Go{de-f-I-547}{p. 547} zeigt, nicht etwa alle auf nullwertige Functionen, d. h. Constante, reducieren. Es müssten also auf der \(F_n\) wirklich einwertige algebraische Functionen existieren, was wohlbekannter Weise bei \(p>0\) undenkbar ist, weil sich sonst die Riemann'sche Fläche, deren \(p>0\), conform auf eine schlichte Ebene übertragen liesse. Wir können das gewonnene Resultat in folgender prägnanter Form aussprechen: \emph{Unter den \(\varphi\)-Quotienten der \(F_n\) giebt es jedenfalls auch solche, deren Wertigkeit gleich \((2p-2)\) ist.}

\SecHead{\SecMark{1-3-2-s7}{§ 7. Der Brill-Nöther'sche Reciprocitätssatz. Die Specialfunctionen}}{§ 7.}{Der Brill-Nöther'sche Reciprocitätssatz. Die Specialfunctionen.}
Es möge \(w\) eine \(m\)-wertige algebraische Function der \(F_n\) mit \(p>1\) sein, deren \(m\) Unstetigkeitspunkte bei \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) gelegen sind; wir nehmen an, dass keine zwei von diesen \(m\) Punkten der \(F_n\) \NFolio{I}{552}coincidieren. Die allgemeinste algebraische Function, welche an diesen \(m\) Stellen oder auch nur an einigen unter ihnen je einfach unendlich wird und sonst endlich ist, enthält zufolge des Riemann-Roch'schen Satzes im ganzen noch \((m-p+\tau+1)\) willkürliche Constante linear. Wir wollen jetzt zwei Fälle unterscheiden, je nachdem die hierbei auftretende ganze Zahl \(\tau=0\) oder \(>0\) ist. \emph{In jenem Falle \((\tau=0)\) nennen wir die vorgelegte Function \(w\) eine allgemeine, in diesem Falle \((\tau>0)\) heisse sie eine Specialfunction.} Mit dieser letzteren Benennung belegen wir also, um es zu wiederholen, jede \(m\)-wertige algebraische Function der \(F_n\), in deren \(m\) Unstetigkeitspunkten eine oder mehrere Functionen \(\varphi\) verschwinden. Sicher ist hiernach die Wertigkeit einer Specialfunction \(m\leqq 2p-2\). Was sich des näheren über diese Specialfunctionen der \(F_n\) aussagen lässt, wollen wir jetzt untersuchen.

Sei also die anfänglich vorgelegte Function \(w\) eine Specialfunction, und seien die \(\tau\) linear-unabhängigen in ihren Unstetigkeitspunkten verschwindenden Functionen \(\varphi\) in irgend einer particulären Weise gewählt und durch \(\varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_\tau\) bezeichnet. Die beweglichen Nullpunkte einer beliebigen unter ihnen, etwa der ersten \(\varphi_1\), seien bei \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m,\penalty300  z_{m+1},\penalty300  \cdots,\penalty300  z_{2p-2}\) gelegen, von denen die ersten \(m\) die gegebenen Unstetigkeitspunkte unserer Specialfunction \(w\) sind. Man bilde sich alsdann die folgende, noch \(\tau\) willkürliche Parameter \(\alpha\) enthaltende Function:
\[w' = \frac{\alpha_1\varphi_1 + \alpha_2\varphi_2 + \cdots + \alpha_\tau\varphi_\tau}{\varphi_1}, \tag{1}\]
welche zufolge ihrer Darstellung gleichfalls eine Specialfunction ist. Wie man sieht, ist \(w'\) eine von denjenigen algebraischen Functionen der \(F_n\), welche in den \(m' = 2p-2-m\) Punkten \(z_{m+1},\penalty300  z_{m+2},\penalty300  \cdots,\penalty300  z_{2p-2}\) oder auch nur in einigen unter ihnen je einfach unendlich werden, übrigens aber endlich bleiben. Die allgemeinste Function dieser Art enthält zufolge des Riemann-Roch'schen Satzes genau \((m'-p+\tau'+1)\) willkürliche Parameter, unter \(\tau'\) die Anzahl linear-unabhängiger \(\varphi\) verstanden, die in den fraglichen \(m'\) Punkten \(z_{m+1}, \cdots\) verschwinden. Nun enthält aber die hierher gehörige Function \(w'\) bereits \(\tau\) Parameter; es folgt daraus, dass notwendig
\[\tau\leqq m'-p+\tau'+1 \tag{2}\]
sein muss.

Eine völlig analoge Überlegung knüpfen wir nunmehr an eine particuläre unter den Functionen (1). Die \(\tau'\) linear-unabhängigen, in den \(m'\) Punkten \(z_{m+1}, \cdots\) verschwindenden Functionen \(\varphi\) seien \(\varphi_1,\penalty300  \varphi_2',\penalty300  \varphi_3',\penalty300  \cdots,\penalty300  \varphi_{\tau'}'\), wobei die erste unter ihnen, \(\varphi_1\), die bislang \NFolio{I}{553}schon mit dieser Benennung belegte Function ist. Man bilde dann die folgende, \(\tau'\) willkürliche Constante enthaltende Function
\[w'' = \frac{\beta_1\varphi_1 + \beta_2\varphi_2' + \cdots + \beta_{\tau'}\varphi_{\tau'}'}{\varphi_1}. \tag{3}\]
Ersichtlich gehört dieselbe zu denjenigen Functionen, die in den \(m\) Punkten \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) bez. in einigen unter ihnen unendlich werden, sonst aber überall endlich sind; und also findet man durch erneute Anwendung des Riemann-Roch'schen Satzes:
\[\tau'\leqq m-p+\tau+1. \tag{4}\]

Nun wolle man die Formeln (2) und (4) zusammenaddieren, was mit Rücksicht auf \(m+m' = 2p-2\) das Resultat \(\tau+\tau'\leqq\tau+\tau'\) ergiebt. Wir schliessen auf Grund desselben jetzt umgekehrt, \emph{dass sowohl in \((2)\) als \((4)\) das Gleichheitszeichen allein Gültigkeit hat}, und dass also zwischen den hier in Rede stehenden ganzen Zahlen die Gleichungen bestehen:
\[\begin{aligned} \tau &= m'-p+\tau'+1, \\ \tau' &= m-p+\tau+1, \end{aligned} \tag{5}\]
von denen übrigens vermöge \(m+m' = 2p-2\) jede eine Folge der anderen ist. Hieraus entspringen weiter mehrere wichtige Sätze. Wir formulieren zunächst den nachfolgenden Satz, der die zwischen den Specialfunctionen (1) und (3) bestehende gegenseitige Beziehung charakterisiert: \emph{Gehören zu \(m\) unter den \((2p-2)\) beweglichen Nullpunkten einer beliebigen Function \(\varphi\) im oft genannten Sinne im ganzen \(\infty^{\tau'}\) Specialfunctionen der \(F_n\)}\Fn{Damit soll gesagt sein, dass die allgemeinste unter ihnen \(\tau'\) variabele Parameter linear enthält oder sich aus \((\tau'-1)\) besonderen Functionen ihrer Art linear mit Hülfe einer additiven Constanten zusammensetzt, (cf. Formel (3) des Textes).}, \emph{so gehört zu den \(m' = 2p-2-m\) übrigen Nullpunkten desselben \(\varphi\) ein System von \(\infty^\tau\) Specialfunctionen, wobei dann \(\tau\) und \(\tau'\) an die Identitäten \((5)\) geknüpft sind.}

Der hiermit gewonnene Satz ist zuerst vollständig von \Name{Brill} und \Name{Nöther} aufgestellt worden\Fn{In der schon \Go{de-f-I-549}{p. 549} erwähnten wichtigen Arbeit: \emph{Über die algebraischen Functionen und ihre Anwendung in der Geometrie}, Math. Ann. Bd. 7, p. 269 (1873).}, wurde von denselben aber an der eben citierten Stelle schlechtweg als der Riemann-Roch'sche Satz benannt\Fn{Man vergl. die Einleitung (\Go{de-f-I-271}{p. 271}), sowie \Go{de-1-3-2-s5}{§ 5} (\Go{de-f-I-280}{p. 280}) der soeben genannten Abhandlung; vergl. ferner die Erläuterungen, welche Hr. \Name{Brill} neuerdings zu der hier berührten Prioritätsfrage in Bd. 36 der Mathematischen Annalen giebt (\emph{Über algebraische Correspondenzen} II, cf. insbesondere p. 321 u. f. daselbst).}. \NFolio{I}{554}Inzwischen geht der in Rede stehende Satz doch in Ansehung der durch ihn begründeten Reciprocität zwischen verschiedenen Systemen von Specialfunctionen in charakteristischer Weise über den (oben dargestellten) eigentlichen Riemann-Roch'schen Satz hinaus. Wir weichen dieserhalb von der durch die beiden genannten Autoren ursprünglich eingeführten Benennung ab, indem wir den fraglichen Satz hier vielmehr als den \emph{Brill-Nöther'schen Reciprocitätssatz} benennen.

Eine weitere wichtige Folgerung entnehmen wir jetzt aus dem Umstande, dass nach Formel (5) unter (3) die allgemeinste zu den \(m\) Punkten \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) im oft genannten Sinne gehörige algebraische Function der \(F_n\) angegeben ist. In der That setzt sich die Function (3) aus \((\tau'-1)\) speciellen Functionen ihrer Art \(\frac{\varphi_2'}{\varphi_1},\penalty300  \frac{\varphi_3'}{\varphi_1},\penalty300  \cdots,\penalty300  \frac{\varphi_{\tau'}'}{\varphi_1}\) linear zusammen. Aber unter den zu \(z_1, \ldots, z_m\) gehörigen Functionen findet sich auch die anfangs vorgelegte Function \(w\). Da dieselbe eine beliebige Specialfunction der \(F_n\) sein sollte, so folgt mit Rücksicht auf die rechte Seite von (3): \emph{Jede Specialfunction der \(F_n\) lässt sich als Quotient zweier Functionen \(\varphi\) darstellen}, ein Satz, dessen Umkehrung ohne weiteres evident ist. Damit ist denn zugleich in einfachster Weise ausgesprochen, dass alle hier vorliegenden, die Specialfunctionen der \(F_n\) betreffenden Entwicklungen eine Bedeutung besitzen, \emph{die von der besonderen, der Betrachtung zu Grunde gelegten Riemann'schen Fläche \(F_n\) unabhängig ist}\Fn{Der Satz, dass jede Specialfunction \(w\) ein \(\varphi\)-Quotient ist, lässt sich übrigens leicht direct beweisen. Verschwinde etwa \(\varphi\) in den Unstetigkeitspunkten von \(w\), so wird \(\varphi\cdot w\) eine algebraische Function, die sich in den Verzweigungspunkten der \(F_n\), sowie bei \(z=\infty\) gerade wie \(\varphi\) verhält, im übrigen aber jedenfalls nicht unstetig wird. Es genügt das bereits, um in \(\int\varphi w dz\) ein Integral erster Gattung und somit in \(\varphi w = \varphi'\) eine Function \(\varphi\) der \(F_n\) zu erkennen. Damit ist aber der fragliche Satz dargethan. Von hieraus gewinnt man dann rückwärts aufs neue den Brill-Nöther'schen Reciprocitätssatz.}.

Sei uns jetzt irgend eine algebraische Function \(w\) der \(F_n\) vorgelegt, deren Wertigkeit \(m<p+1\) sein möge. Da nun infolge des Riemann-Roch'schen Satzes für jede existierende algebraische Function \(m-p+\tau>0\) sein wird, so schliessen wir, dass bei \(m<p+1\) notwendig \(\tau>0\) sein muss. Wir folgern hiernach: \emph{Jede algebraische Function der \(F_n\) mit einer Wertigkeit \(m<p+1\) ist eine Specialfunction und gestattet als solche eine Darstellung als Quotient zweier Functionen \(\varphi\).}

Die Aufstellung und Untersuchung der zu einer Fläche \(F_n\) gehörenden Specialfunctionen gehört zu den interessantesten, aber auch schwierigsten Teilen der Riemann'schen Theorie und ist bislang keineswegs \NFolio{I}{555}einer abgeschlossenen Lösung zugänglich gewesen. Hier ist es in der That, wo man den Artunterschieden der Flächen ein und desselben Geschlechtes in ausgiebiger Weise gerecht werden muss; denn es kann bei dem nämlichen \(p\) für zwei unterschiedene Flächen (d. h. für zwei Flächen, die nicht vermöge zugehöriger algebraischer Functionen in einander überführbar sind) die Theorie der bezüglichen Specialfunctionen sich sehr verschiedenartig gestalten\Fn{Vergl. \Name{Brill} und \Name{Nöther} l. c., sowie die eben (\Go{de-f-I-553}{p. 553}) genannte Arbeit von \Name{Brill} in Bd. 36 der Math. Annalen.}. Wir sind hier übrigens um so weniger verpflichtet, auf die hiermit berührten Fragen ausführlich einzugehen, als wir doch später keine Gelegenheit haben würden, von einer bezüglichen Darlegung Gebrauch zu machen. Mögen also die nachfolgenden Bemerkungen genügen.

Indem wir zur rationalen Darstellung der algebraischen Functionen der \(F_n\) neben \(z\) die Function \(w\) zu Grunde legen, gehen wir auf die \(p\) linearen Gleichungen (1) \Go{de-f-I-547}{p. 547} zurück und setzen die dort gebrauchten Functionen \(\varphi\) in ihre rationalen Ausdrücke \(\varphi_k = R_k(w, z)\) in \(w\) und \(z\) um. Die fraglichen Gleichungen schreiben sich dann:
\[c_1R_k(w_1, z_1) + c_2R_k(w_2, z_2) + \cdots + c_mR_k(w_m, z_m) = 0 \tag{6}\]
mit \(k = 1,\penalty300  2,\penalty300  \cdots,\penalty300  p\). Dabei sind die \(m\) Wertsysteme \(w\), \(z\) jedesmal durch die zwischen \(w\) und \(z\) bestehende Gleichung \(f(w, z)=0\) verknüpft, so dass wir neben (6) noch die weiteren \(m\) Gleichungen haben:
\[f(w_1, z_1) = 0, \quad f(w_2, z_2) = 0, \cdots, f(w_m, z_m) = 0. \tag{7}\]
Soll es sich jetzt um die Gesamtheit der \(m\)-wertigen Functionen der \(F_n\) handeln, so wird man nicht nur die \(c\), sondern auch die \(2m\) Grössen \(w_1, z_1; w_2, z_2; \cdots\) als variabel ansehen müssen. Jedes Lösungsystem der Gleichungen (6), (7) liefert uns dann (vermöge der bezüglichen Gleichung (2) \Go{de-f-I-540}{p. 540}) eine zugehörige algebraische Function unserer Fläche.

Hier tritt nun insbesondere die Frage auf, welches bei vorgegebener \(F_n\) der kleinste Wert von \(m\) ist, für den noch zugehörige Functionen auf der \(F_n\) existieren. Sei \(w\) eine \(m\)-wertige Function, so gilt dasselbe von \(w' = \frac{1}{w-a}\) und dabei kann man offenbar \(a\) stets so wählen, dass einer von den Unstetigkeitspunkten der Function \(w'\) eine beliebig vorgeschriebene Lage auf \(F_n\) hat. Giebt es also für ein bestimmtes \(m\) überhaupt ein Lösungsystem von (6) und (7), so giebt \NFolio{I}{556}es auch noch ein solches, wenn etwa das Wertsystem \(z_m\), \(w_m\), natürlich unter Berücksichtigung der Relation \(f(w_m, z_m)=0\), beliebig gewählt ist. Es bleiben uns dann aber in unseren Relationen nur noch die \((2m-2)\) Unbekannten \(w_1, z_1; \cdots; w_{m-1}, z_{m-1}\), zu denen als weitere Unbekannte noch die \((m-1)\) Quotienten der \(c\) hinzutreten. Insgesamt haben wir also \((3m-3)\) Unbekannte, mit denen wir \((m+p-1)\) Gleichungen befriedigen müssen. Nehmen wir an, dass diese Gleichungen von einander unabhängig sind, so erhalten wir stets und nur dann Lösungsysteme, wenn \(m+p-1\leqq 3m-3\) ist. Indem wir diese Ungleichung nach \(m\) auflösen, entspringt der Satz: \emph{Auf der \(F_n\) giebt es zugehörige algebraische Functionen nur für diejenigen Werte \(m\), die der Ungleichung genügen:}
\[m\geqq\frac{p+2}{2}. \tag{8}\]

Inzwischen dürfen wir diesen Satz nur sehr bedingungsweise aussprechen; und wirklich ist es äusserst leicht, Ausnahmen von demselben nachzuweisen. Man construiere z. B. irgend eine zweiblättrige Fläche über der \(z\)-Ebene mit \((2p+2)\) Verzweigungspunkten, so gehört dieselbe zum Geschlechte \(p\) und besitzt in \(z\) doch eine zweiwertige algebraische Function. Ebenso weist man durch Construction geeigneter dreiblättriger Flächen etc. die Existenz von Flächen des Geschlechtes \(p\) mit drei-, vier- etc. wertigen algebraischen Functionen nach. Da haben wir also specielle Flächen des Geschlechtes \(p\), für welche der Minimalwert von \(m\) unter die durch (8) gegebene Grenze herabsinkt. Wir behaupten jedoch: \emph{Nicht jede Fläche des Geschlechtes \(p\) besitzt zweiwertige algebraische Functionen u. s. w.} Freilich können wir uns hier beim allgemeinen Beweise dieses Satzes nicht aufhalten; jedenfalls werden wir in dem später zumeist interessierenden Falle \(p=3\) noch ausführlich auf die gerade geschehene Behauptung zurückkommen.

\SecHead{\SecMark{1-3-2-s8}{§ 8. Einführung der Sprechweise der analytischen Geometrie}}{§ 8.}{Einführung der Sprechweise der analytischen Geometrie.}
Für eine zweckmässige Verwertung und Weiterbildung der gewonnenen Resultate ist es in manchem Betracht günstig, sich eines Sprachgebrauchs zu bedienen, der in der analytischen Geometrie entwickelt ist, sowie alsdann in die Anschauungsweisen der letzteren unsere functionentheoretischen Fragen auf eine sogleich zu bezeichnende Art einzukleiden. Die Grundlagen hierfür sind durch die Theorie \emph{der algebraischen Curven} gegeben, wie diese seitens der Geometer entwickelt vorlag, als Riemann auftrat. Die nähere Verbindung der Riemann'schen Theorie mit der Theorie der Curven ist dann durch \Name{Clebsch} inauguriert \NFolio{I}{557}und insbesondere von \Name{Brill} und \Name{Nöther} entwickelt worden\Fn{Vergl. die schon auf Seite 553 genannte Arbeit im 7\textsuperscript{ten} Bande der Math. Annalen (1873), sowie die von \Name{Lindemann} bearbeiteten \emph{Vorlesungen über Geometrie} von \Name{Clebsch} (sechste Abteilung, 1876).}. Übrigens führt diese Methode in einer gewissen, weiterhin noch näher zu bezeichnenden Hinsicht über Riemann hinaus; sie hat also nicht bloss formale Bedeutung.

Möge ein System von \(\nu\) linear-unabhängigen, \(m\)-wertigen algebraischen Functionen der \(F_n\) in \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) vorgegeben sein, die alle übereinstimmend in den nämlichen \(m\) Punkten der \(F_n\) unendlich werden. Es handelt sich dann um den einfachen Gedanken: \emph{diese \(\nu\) variabelen Grössen \(w\) als Punktcoordinaten im Raume von \(\nu\) Dimensionen \(R_\nu\) anzusehen.} Dieser Schritt bedarf, wenn er nicht zu Unklarheiten führen soll, in zweierlei Hinsicht der näheren Erläuterung; und wir wollen hier eine solche um so lieber geben, als gewöhnlich etwas rasch über die dabei in Betracht kommenden Gesichtspunkte hinweggegangen wird, woraus man erklären mag, dass auf Seiten der Functionentheoretiker vielfach noch immer eine gewisse Abneigung gegen die in Rede stehende Denkweise bemerkbar ist.

Wir betonen zuvörderst, dass wir mit der Interpretation der \(w\) als gewöhnlicher Coordinaten noch keineswegs die Möglichkeit \emph{complexer Werte} für dieselben aufgeben wollen. In der That stellen wir uns hiermit ja durchaus nicht in Widerspruch gegen die Auffassungsweisen, die in der analytischen Geometrie der Ebene und des Raumes gäng und gäbe sind; auch dort betrachtet man die Coordinaten erforderlichen Falles als beliebiger complexer Werte fähig und behält also die der unmittelbaren Anschauung der reellen Gebilde entstammenden Ausdrucksweisen für ein Gebiet algebraischer Untersuchungen bei, das der directen Anschauung zunächst nicht unterliegt und derselben nur in künstlicher Weise zugänglich gemacht werden kann\Fn{Nämlich durch die v. \Name{Staudt}'sche Interpretation, auf die wir im Texte nicht weiter eingehen (v. Staudt, Beiträge zur Geometrie der Lage, Nürnberg 1856--61).}. Hierbei lassen sich nun, was den Wortlaut der Sätze angeht, gewisse Inconsequenzen nicht vermeiden. Nehmen wir z. B. den niedersten Fall \(\nu=1\), so haben wir nur eine Coordinate \(w_0\) und dementsprechend einen Raum \(R_1\) von einer Dimension heranzuziehen, den wir in üblicher Weise durch die Punkte \emph{einer festen geraden Linie} interpretieren wollen. Was wir aber mit dem \(R_1\) meinen, ist doch im Grunde ein zweidimensionales Gebiet, nämlich die Gesamtheit der \emph{complexen Werte} der Grösse \(w_0\), dieselbe Gesamtheit, die wir bisher in einer „Ebene“ zu deuten gewöhnt waren. So wird also fortan als \NFolio{I}{558}„mehrfach überdeckte Gerade“ zu bezeichnen sein, was bisher eine „mehrblättrige Fläche über der Ebene der complexen Variabelen“ genannt wurde. Dieser Wechsel der Bezeichnung mag unbequem sein, es liegt in ihm aber keinerlei wirkliche Schwierigkeit. Es wird nämlich weiterhin der Zusammenhang unserer Darstellung über den Sinn der jedesmal gebrauchten Ausdrucksweise niemals einen Zweifel aufkommen lassen.

Fernerhin machen wir auf den Umstand aufmerksam, dass wir sogleich \emph{beliebig viele}, nämlich \(\nu\) Coordinaten \(w\) neben einander stellen und damit also geometrische Betrachtungen und Constructionen in einem Raume \(R_\nu\) von \(\nu\) Dimensionen in Aussicht nehmen. Möge man auch hierin nichts weiter als die Tendenz erkennen, dass wir in einem der directen Anschauung nicht zugänglichen Gebiete die geschmeidige Ausdrucksweise der gewöhnlichen Geometrie festhalten wollen.

Übrigens ist es interessant zu sehen, wie die hier befürwortete Massnahme trotz der lange vorausgegangenen Auseinandersetzungen von \Name{Grassmann} (1844) u. A. in der Theorie der algebraischen Curven nur langsam Boden gewonnen hat. In der wiederholt genannten Arbeit von \Name{Brill} und \Name{Nöther} z. B. ist ausdrücklich immer nur von Curven des \(R_2\) oder \(R_3\) die Rede, trotzdem daselbst alle Mittel beisammen sind, um gleicherweise auch den \(R_4, R_5, \cdots\) zu berücksichtigen. Die erste der hierher gehörigen Arbeiten, in welcher die mehrfach ausgedehnten Räume als durchaus gleichberechtigt angesehen werden, dürfte diejenige von \Name{Clifford} sein (\emph{on the Classification of Loci}, Philosophical Transactions, Bd. 169, Jan. 1879). Dass endlich in der Reihenfolge der Räume \(R_\nu\) der \(R_1\) als vollgültiges Glied mitgezählt sein will (wodurch dann die ganze Theorie der über der \((x+iy)\)-Ebene gelegenen mehrblättrigen Flächen sich, wie schon angedeutet, in eine Theorie der mehrfach überdeckten geraden Linie verwandelt) ist wohl zuerst von \Name{Klein} an verschiedenen Stellen betont worden (vergl. z. B. den Aufsatz: \emph{Über unendlich viele Normalformen des elliptischen Integrals erster Gattung} in den Sitzungsberichten der Münchener Akademie von 1880, bez. in Bd. 17 der Math. Annalen). Die Riemann'sche Functionentheorie gebraucht ersichtlich nur den \(R_1\): die Inbetrachtnahme der \(R_2, R_3, \cdots\) kommt jetzt neu dazu. Dass dies vorteilhaft sein kann, werden wir leicht ermessen, wenn wir bedenken, dass in der Geometrie der Ebene, bez. des eigentlichen Raumes zahlreiche Verhältnisse sich viel übersichtlicher gestalten, als in der Geometrie der geraden Linie.

\SecHead{\SecMark{1-3-2-s9}{§ 9. Die Curve des Raumes Rν von ν Dimensionen}}{§ 9.}{Die Curve des Raumes \(R_\nu\) von \(\nu\) Dimensionen.}
Wir haben den aufgestellten Ansatz jetzt näher auszuführen. Die Grössen \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\), die wir bisher auf der gegebenen Riemann'schen \NFolio{I}{559}Fläche betrachtet hatten, sollen fortan, sagten wir, als Punktcoordinaten im \(R_\nu\) gedeutet werden. Indem wir die sämtlichen Wertsysteme der \(w\) in Betracht ziehen, welche den verschiedenen Punkten unserer Riemann'schen Fläche entsprechen, erhalten wir offenbar die Punkte einer bestimmten im \(R_\nu\) gelegenen \emph{Curve}, und diese Curve wird uns also fortan statt der Riemann'schen Fläche das Gegenbild des algebraischen Gebildes sein.

Hier werden wir nun von vornherein zwei Möglichkeiten aus einander zu halten haben: Es kann sein, dass das einzelne, für uns in Betracht kommende Wertsystem der \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) allgemein zu reden nur je in einem Punkte unserer Riemann'schen Fläche statt hat, es kann aber auch sein, dass dasselbe in je \(\mu\) Punkten der Riemann'schen Fläche auftritt. Im ersteren Falle entspricht unsere Curve der gegebenen Riemann'schen Fläche Punkt für Punkt eindeutig (womit nicht ausgeschlossen sein soll, dass einzelne Ausnahmen vorkommen können, wenn nämlich unsere Curve mehrfache Punkte hat, in denen verschiedene Zweige derselben zusammenstossen). Im anderen Falle müssen wir, um die Eindeutigkeit der Beziehung herzustellen, zu einem Mittel greifen, welches wir soeben bereits bei der geraden Linie (die den \(R_1\) vorstellte) wie von selbst zur Anwendung brachten. Wir werden uns nämlich \emph{die Curve des \(R_\nu\) \(\mu\)-fach überdeckt denken.} Die \emph{Ordnung} der Curve wird aber im ersteren Falle gleich \(m\), im zweiten gleich \(\frac{m}{\mu}\) sein; denn die linke Seite der linearen Gleichung
\[\alpha_0w_0 + \alpha_1w_1 + \cdots + \alpha_{\nu-1}w_{\nu-1} + \alpha_\nu = 0 \tag{1}\]
mit beliebig gewählten Coefficienten \(\alpha\) hat unserer Voraussetzung zufolge auf der Riemann'schen Fläche \(m\) \emph{Null}punkte; ebenso viele \emph{Schnitt}punkte wird also der durch diese Gleichung dargestellte lineare Raum \(R_{\nu-1}\) mit unserer Curve haben, sofern wir letztere nur, um Eindeutigkeit der Beziehung zur Riemann'schen Fläche herzustellen, erforderlichen Falles mehrfach überdeckt denken. Von den \(m\) so entstehenden Schnittpunkten fallen dabei aber ersichtlich je \(\mu\) in einen Punkt zusammen, so dass wir nur \(\frac{m}{\mu}\) unterschiedene Schnittpunkte haben, w. z. b. w.

Bemerken wir noch besonders, weshalb wir die \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) im vorigen Paragraphen ausdrücklich der Bedingung unterworfen hatten, linear unabhängig zu sein. Wären sie es nicht, bestünde also für \emph{sämtliche} Werte, welche sie auf der Riemann'schen Fläche annehmen, eine Gleichung (1), so würde die entsprechende Gleichung für unsere Curve des \(R_\nu\) identisch erfüllt sein; unsere Curve läge also nicht \emph{eigentlich} im \(R_\nu\), sondern bereits in dem durch (1) dargestellten \(R_{\nu-1}\).

\NFolio{I}{560}Es wird nun darauf ankommen, die sämtlichen Überlegungen, die wir über die auf gegebener Riemann'scher Fläche existierenden Functionen anstellten, in geometrischer Form unter Bezugnahme auf unsere Curve zu wiederholen. Wir wollen etwa zunächst im Falle einer einfach überdeckten Curve die Bedeutung der zur Riemann'schen Fläche gehörenden algebraischen Functionen im Raume \(R_\nu\) in Betracht ziehen. Da die \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) das einzelne ihnen auf der Riemann'schen Fläche zugängliche Wertsystem nach Voraussetzung, allgemein zu reden, nur in \emph{einem} Punkte derselben annehmen sollen, so werden sich, wie leicht zu sehen, die in Rede stehenden algebraischen Functionen \emph{rational} durch die \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) ausdrücken (wie wir das oben \Go{de-f-I-499}{p. 499} im speciellen Falle einer Curve des \(R_2\) ganz ausführlich darlegten). Umgekehrt wird aber auch jede rationale Function der \(w\) ihrerseits eine algebraische Function der Fläche liefern. Wir wollen jetzt die einzelne solche rationale Function der \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) in den Quotienten zweier ganzen Functionen spalten:
\[R(w_0, w_1, \cdots, w_{\nu-1}) = \frac{\Psi(w_0, w_1, \cdots, w_{\nu-1})}{\mathsf{X}(w_0, w_1, \cdots, w_{\nu-1})}. \tag{2}\]
Die Punkte unserer Riemann'schen Fläche, in denen \(R\) einen beliebig gewählten Wert \(C\) annimmt, erscheinen dann als diejenigen Punkte unserer Curve, in denen die Gleichung
\[\Psi - C\mathsf{X} = 0 \tag{3}\]
erfüllt ist, ohne dass \(\Psi\) und \(\mathsf{X}\) zugleich verschwinden. Wollen wir jetzt der Kürze halber die durch \(\Psi=0\) oder \(\mathsf{X}=0\) dargestellte Mannigfaltigkeit als eine \emph{Fläche} des Raumes \(R_\nu\) benennen (wie wir denn auch entsprechend die linearen Mannigfaltigkeiten (1), so oft es kein Missverständnis veranlasst, als \emph{Ebenen} bezeichnen werden). Gleichung (3) giebt dann, was man in der Geometrie ein \emph{Flächenbüschel} nennt. Dabei benennt man diejenigen Punkte, in denen gleichzeitig \(\Psi\) und \(\mathsf{X}\) verschwinden (sofern solche überhaupt auftreten), als \emph{Basispunkte} des Büschels (3). Nach alledem correspondieren also den Punkten unserer Riemann'schen Fläche, in denen \(R=C\) wird, \emph{diejenigen Schnittpunkte unserer Curve mit der durch \((3)\) dargestellten Fläche, welche von den Basispunkten des bezüglichen Büschels verschieden sind.}

Oder (um ein anderes Beispiel derartiger Übersetzungen zu geben) wir wollen der Reihe nach diejenigen Curven des \(R_1,\penalty300  R_2,\penalty300  R_3,\penalty300  \cdots\) betrachten, die unserer Riemann'schen Fläche correspondieren, wenn wir erstlich allein \(w_0\) gegeben ansehen, dann \(w_0\) und \(w_1\) neben einander, dann \(w_0\), \(w_1\), \(w_2\) etc. Wir haben also der Reihe nach eine gerade Linie, eine ebene Curve, eine eigentliche Raumcurve (des \(R_3\)) etc. Und welches wird deren gegenseitige geometrische Beziehung sein? \NFolio{I}{561}Wenn wir von den Coordinaten \(x\), \(y\) eines Punktes der Ebene nur das \(x\) allein auffassen, so entspricht dem geometrisch, dass wir diesen Punkt auf die \(x\)-Axe „projicieren“. \emph{So werden unsere auf einander folgenden Curven jede eine Projection der folgenden sein.} Hier ist nun völlig deutlich, was wir am Ende des vorigen Paragraphen nur erst andeuteten, dass es nämlich einfacher sein kann, grössere Werte von \(\nu\) in Betracht zu ziehen, statt kleinere. In der That können eine ebene Curve, eine Raumcurve etc. elegante Eigenschaften besitzen, die in der Projection verloren gehen oder doch nur umständlich zu erkennen sind\Fn{Wir berühren damit eine allgemeine Methode der geometrischen Deduction. Man. vergl. z. B. G. \Name{Veronese}: \emph{Behandlung der projectiven Verhältnisse der Räume von verschiedenen Dimensionen durch das Princip des Projicierens und des Schneidens}, Math. Ann. Bd. 19 (1881), sowie interessante Untersuchungen von \Name{Segre} und Anderen.}.

\SecHead{\SecMark{1-3-2-s10}{§ 10. Die äquivalenten Punktsysteme. Homogene Coordinaten. Die projective Auffassung}}{§ 10.}{Die äquivalenten Punktsysteme. Homogene Coordinaten. Die projective Auffassung.}
Die kurzen Angaben des vorigen Paragraphen genügen bereits, um deutlich erkennen zu lassen, in welcher Hinsicht die Betrachtung der im \(R_\nu\) gelegenen Curve geeignet ist, zu einer Erweiterung der bisher auseinandergesetzten functionentheoretischen Begriffsbildungen hinzuleiten. Wir haben bislang, so oft es sich auf einer Riemann'schen Fläche um eine algebraische Function handelte, unsere Aufmerksamkeit immer ganz besonders dem System der zugehörigen Unendlichkeitspunkte zugewendet. Nun stellten wir aber eine solche Function in (2) des vorigen Paragraphen in der Gestalt \(R = \frac{\Psi}{\mathsf{X}}\) dar, und \(\mathsf{X}=0\) ist, geometrisch zu reden, unter den Flächen des Büschels \(\Psi - C\mathsf{X} = 0\) keineswegs notwendig ausgezeichnet. Wir werden also den sämtlichen, durch die wechselnden Werte von \(C\) festgelegten Punktsystemen unserer Curve dieselbe Aufmerksamkeit zuwenden wollen, wie seither dem \(C=\infty\) entsprechenden Systeme allein. In der That können wir ja auch unsere Function \(R\) leicht durch eine solche ersetzen, bei welcher irgend eines dieser Punktsysteme, etwa das durch
\[\Psi - C'\mathsf{X} = 0,\]
gegebene, die Unendlichkeitspunkte abgiebt, während gleichzeitig irgend ein anderes Punktsystem, z. B. das durch
\[\Psi - C''\mathsf{X} = 0,\]
dargestellte, die Nullpunkte liefert. Wir brauchen da statt \(R = \frac{\Psi}{\mathsf{X}}\) nur den Quotienten
\NFolio{I}{562}\[\frac{\Psi - C''\mathsf{X}}{\Psi - C'\mathsf{X}} \tag{1}\]
zu betrachten. \emph{Daher wollen wir fortan die hier in Rede stehenden Punktsysteme so benennen, dass keines vor dem anderen ausgezeichnet erscheint.} Allgemein nämlich sollen zwei solche Punktsysteme unserer Curve (oder Riemann'schen Fläche), welche die Null- und Unendlichkeitsstellen einer Function \(R\) abgeben können, \emph{äquivalente} Punktsysteme genannt werden. Die unendlich vielen durch
\[R = C, \quad \text{ bez. } \Psi - C\mathsf{X} = 0 \tag{2}\]
dargestellten Punktsysteme sind dann alle unter einander äquivalent und bilden mit Rücksicht darauf, dass \(C\) in der Gleichung (2) linear auftritt, \emph{eine einfach unendliche lineare Schaar äquivalenter Punktsysteme}\Fn{\Name{Brill} und \Name{Nöther} gebrauchen l. c. statt des Wortes „äquivalent“ den Ausdruck „corresidual“; das Wort „äquivalent“ in dem im Texte gemeinten Sinne wurde von \Name{Dedekind} und \Name{Weber} eingeführt (Crelle's Journal, Bd. 92, 1880).}.

Ganz entsprechende Betrachtungen können wir jetzt offenbar anstellen, indem wir statt der einzelnen Function \(R\) eine lineare Verbindung von mehreren etwa \(\mu\) beliebigen rationalen Functionen der \(w_0, w_1, \cdots\):
\[R + \alpha_1R_1 + \cdots + \alpha_{\mu-1}R_{\mu-1} \tag{3}\]
(wo die \(\alpha\) beliebig veränderliche Parameter vorstellen) als Ausgangspunkt wählen. Wir werden nämlich jede solche lineare Verbindung auf die Gestalt bringen können:
\[\frac{\Psi + \alpha_1\Psi_1 + \cdots + \alpha_{\mu-1}\Psi_{\mu-1}}{\mathsf{X}},\]
wo die \(\Psi\), \(\mathsf{X}\) ganze rationale Functionen unserer Coordinaten \(w\) sind, und werden dann finden, dass je zwei Punktsysteme:
\[\left\{\begin{aligned} & \Psi + \alpha_1'\Psi_1 + \cdots + \alpha_{\mu-1}'\Psi_{\mu-1} - C'\mathsf{X} = 0, \\ & \Psi + \alpha_1''\Psi_1 + \cdots + \alpha_{\mu-1}''\Psi_{\mu-1} - C''\mathsf{X} = 0 \end{aligned}\right. \tag{4}\]
(wo die \(\alpha'\), \(\alpha''\), \(C'\), \(C''\) irgendwelche Constante bedeuten) einander äquivalent sind\Fn{Jedoch rechnen wir immer die „Basispunkte“, in denen \(\Psi,\penalty300  \Psi_1,\penalty300  \cdots,\penalty300  \Psi_{\mu-1},\penalty300  \mathsf{X}\) gemeinsam verschwinden, dem einzelnen Punktsystem nicht zu.}. \emph{Da haben wir nun der Formel \((4)\) entsprechend eine \(\mu\)-fach unendliche lineare Schaar äquivalenter Punktsysteme.} Alle diese Punktsysteme interessieren uns jetzt gleichförmig; wir bevorzugen kein einzelnes von ihnen, so wenig wir unter all' den verschiedenen rationalen Functionen, die wir uns den Formeln (4) entsprechend bilden können:
\[\frac{\Psi + \alpha_1''\Psi_1 + \cdots + \alpha_{\mu-1}''\Psi_{\mu-1} - C''\mathsf{X}}{\Psi + \alpha_1'\Psi_1 + \cdots + \alpha_{\mu-1}'\Psi_{\mu-1} - C'\mathsf{X}},\]
eine besondere vor den anderen herausgreifen.

\NFolio{I}{563}Man erkennt, dass sich so die Lehre von den durch ihre Unendlichkeitspunkte bestimmten algebraischen Functionen umsetzt in eine Theorie der linearen Schaaren zu einander äquivalenter Punktsysteme. Insbesondere verwandelt sich dabei der Riemann-Roch'sche Satz in den anderen, \emph{dass ein System von \(m\) Punkten unserer Curve, in welchen im ganzen \(\tau\) linear-unabhängige Functionen \(\varphi\) verschwinden, jedesmal einer \((m-p+\tau)\)-fach unendlichen linearen Schaar äquivalenter Punktsysteme angehört.}

Wir haben diese Entwicklung in möglichst kurzer Weise vorgetragen, ohne besonders von denjenigen Punkten unserer Curve zu reden, die im \(R_\nu\) unendlich weit liegen, d. h. denen unendlich grosse Werte unserer Coordinaten \(w\) zugehören. Wollen wir aber genauer untersuchen, so werden wir zu demjenigen analytischen Hülfsmittel greifen müssen, ohne welches allgemeinere Untersuchungen über algebraische Curven überhaupt undenkbar sind, \emph{zum Hülfsmittel der homogenen Coordinaten.} Statt der \(\nu\) Grössen \(w_0, \cdots, w_{\nu-1}\) führen wir alsdann die \emph{Verhältnisse} von \((\nu+1)\) Grössen \(x_0, \cdots, x_\nu\) ein, indem wir etwa schreiben:
\[w_0 : w_1 : \cdots : w_{\nu-1} : 1 = x_0 : x_1 : \cdots : x_{\nu-1} : x_\nu, \tag{5}\]
und verwandeln so die rationalen ganzen Functionen \(\Psi\), \(\mathsf{X}\) der \(w\), die wir gerade betrachteten, in rationale ganze \emph{homogene} Functionen der \(x\) (sogenannte \emph{Formen} der \(x\)). Wir wollen dies hier für die allgemeinen Functionen (3) nicht weiter ausführen, beschränken uns vielmehr jetzt auf die linearen Functionen:
\[w_0 + \alpha_1w_1 + \cdots + \alpha_{\nu-1}w_{\nu-1}. \tag{6}\]
Indem wir dieselben in die Gestalt setzen:
\[\frac{x_0 + \alpha_1x_1 + \cdots + \alpha_{\nu-1}x_{\nu-1}}{x_\nu}, \tag{7}\]
erkennen wir, dass die \(\infty\)-fernen Punkte unserer Curve (die durch \(x_\nu=0\) ausgeschnitten werden) mit jedem Punktsysteme äquivalent sind, das von einer beliebigen „Ebene“:
\[x_0 + \alpha_1x_1 + \cdots + \alpha_{\nu-1}x_{\nu-1} - Cx_\nu = 0 \tag{8}\]
ausgeschnitten wird, und dass wir den \(\infty^\nu\) Ebenen entsprechend, die es in unserem \(R_\nu\) giebt, auf unserer Curve \emph{eine \(\nu\)-fach unendliche lineare Schaar äquivalenter Punktsysteme} besitzen.

Und nun erinnere man sich der Auffassungsweise der \emph{projectiven Geometrie.} Vermöge derselben erscheint das Coordinatensystem der \(x\) nur als eines unter unendlich vielen gleichberechtigten, welche letztere gegeben sind durch:
\NFolio{I}{564}\[x_i' = \sum a_{ik}x_k, (i, k = 0, 1, \cdots \nu; |a_{ik}|\gtrless 0) \tag{9}\]
und also aus jenem System durch lineare Substitution entspringen. Es kommt dies darauf hinaus, dass wir zur Darstellung der Curve an Stelle der \((\nu+1)\) Ebenen \(x_k=0\) irgend \((\nu+1)\) linear-unabhängige Ebenen \(x_i'=0\) setzen dürfen. Im Hinblick auf die Punktsysteme, welche auf unserer Curve von den Ebenen des Coordinatensystems ausgeschnitten werden, findet hierin offenbar unser oben aufgestellter Grundsatz, \emph{äquivalente Punktsysteme als gleichberechtigt zu betrachten, also auch die Darstellung einer linearen Schaar äquivalenter Punktsysteme nicht gerade auf bestimmte einzelne dieser Systeme zu gründen}, seinen präcisen Ausdruck. Folgeweise werden wir fortan die Curve des \(R_\nu\) durchweg im \emph{projectiven Sinne} betrachten\Fn{Unter algebraischen Gesichtspunkten führt die Entwicklung des Textes dahin, auf der Curve des \(R_\nu\) allgemein die aus den \(x_0,\penalty300  x_1,\penalty300  \cdots,\penalty300  x_\nu\) zu bildenden \emph{Formen} im Sinne der \emph{Invariantentheorie} zu betrachten. Wir werden später bei Gelegenheit auf diesen Gedanken zurückgreifen und verweisen hier einstweilen auf die Darstellung bei \Name{Klein}: \emph{Zur Theorie der Abel'schen Functionen} (Math. Ann. Bd. 36, 1889).}. Zwei Curven, welche durch eine Substitution (9) in einander übergeführt werden können, erscheinen uns dann als identisch. Wir haben also der \(\nu\)-fach unendlichen linearen Schaar äquivalenter Punktsysteme (8) entsprechend in diesem Sinne eine einzige, völlig bestimmte Curve des \(R_\nu\). \emph{In demselben Sinne wird jeder einfach, zweifach, \(\ldots\) unendlichen linearen Schaar äquivalenter Punktsysteme, die wir auf der Riemann'schen Fläche construieren mögen, jedesmal eine wohlbestimmte Curve des \(R_1, R_2, \cdots\) entsprechen.} Dies ist nun die endgültige Auffassungsweise, zu der wir hier durchdringen wollten, und mit der wir in den folgenden Paragraphen zu arbeiten haben werden.

\SecHead{\SecMark{1-3-2-s11}{§ 11. Von den Normalcurven Cm}}{§ 11.}{Von den Normalcurven \(C_m\).}
Die linearen Schaaren äquivalenter Punktsysteme, die wir vorhin auf einer Riemann'schen Fläche unterschieden, können nach verschiedenen Rücksichten in Arten geteilt werden. Jedes System vorgegebener \(m\) Punkte gehört nach dem Riemann-Roch'schen Satze, wie wir bereits bemerkten, einer \((m-p+\tau)\)-fach unendlichen linearen Schaar an. Hier liegt es nun am nächsten zu unterscheiden, ob \(\tau=0\) oder \(>0\). Im ersteren Falle sprechen wir weiterhin von einer \emph{allgemeinen} Schaar, im zweiten in Anlehnung an die Ausdrucksweise des \Go{de-1-3-2-s7}{§ 7} von einer „\emph{Specialschaar}“\Fn{Cf. \Name{Brill} und \Name{Nöther}, l. c.}. Aber es ist ein anderer Unterschied, \NFolio{I}{565}auf den wir hier vor allem unsere Aufmerksamkeit richten wollen.

Wir müssen zu dem Zwecke vorab einen etwas schwierigen Punkt erläutern\Fn{Cf. \Name{Brill} und \Name{Nöther}, l. c.}. Sind \(m\) Punkte nach Belieben gegeben, so kann es sein, dass einer oder auch mehrere dieser Punkte \emph{allen} den \(\infty^{m-p+\tau}\) Punktsystemen, die mit dem System der gegebenen Punkte äquivalent sind, \emph{gemeinsam} ist. Es tritt dies dann ein, wenn in den \((m-1)\), oder \((m-2)\), \(\cdots\) übrigen Punkten \((\tau+1)\), bez. \((\tau+2)\), \(\cdots\) Functionen \(\varphi\) verschwinden. In der That wird dann die Gesamtheit der mit den \((m-1)\), \((m-2)\), \(\cdots\) bleibenden Punkten äquivalenten Punktsysteme ebenfalls \(\infty^{m-p+\tau}\) sein: \emph{Sofern wir also von dem festliegenden \(1^{\text{ten}}\), \(2^{\text{ten}}\), \(\cdots\) Punkte absehen, kommen wir auf dieselben Punktsysteme, mögen wir von den \(m\) gegebenen Punkten oder von den \((m-1)\), den \((m-2)\), \(\cdots\) ausgehen.} Die fraglichen Punktsysteme enthalten eben nicht mehr je \(m\), sondern nur noch \((m-1)\) bez. \((m-2)\), \(\cdots\) \emph{bewegliche} Punkte. --- Dieser Möglichkeit gegenüber werden wir nun eine naheliegende vereinfachende Verabredung treffen. Wir werden festsetzen, dass wir bei jeder vorgelegten linearen Schaar äquivalenter Punktsysteme immer nur die \emph{beweglichen} Punkte der einzelnen Systeme ins Auge fassen und die so entstehende Zahl mit \(m\) bezeichnen wollen. Nur vermöge dieser Verabredung sind die folgenden Sätze genau.

Die Unterscheidung, welche wir in die Theorie der linearen Schaaren einführen wollen, ist nun diese. Es sei eine Schaar gegeben, bei welcher das einzelne System \(m\) (bewegliche) Punkte enthält. Dann ist die betreffende Schaar entweder mit der Gesamtschaar identisch, welche sich zu ihrem einzelnen Systeme von \(m\) Punkten nach dem Riemann-Roch'schen Satze hinzuconstruieren lässt und \((m-p+\tau)\)-fach ausgedehnt ist, oder sie ist in dieser Gesamtschaar nur enthalten. Im ersteren Falle wollen wir von einer \emph{Vollschaar}, im anderen von einer \emph{Teilschaar} reden. Die Zahl \(\nu\) der in einer Teilschaar vorkommenden Parameter ist natürlich \(<(m-p+\tau)\).

Wir betrachten jetzt wieder die Curve des \(R_\nu\). Da unser Punktsystem nach Voraussetzung je \(m\) bewegliche Punkte enthalten sollte, wird die bezügliche Curve, wenn anders wir sie als einfach überdeckt annehmen dürfen, die \(m^{\text{te}}\) Ordnung besitzen, sie ist eine \(C_m\). Jetzt unterscheiden wir, ob wir von einer Vollschaar oder einer Teilschaar ausgingen. Im ersteren Falle ist
\[\nu=m-p+\tau; \tag{1}\]
\emph{wir sprechen dann von einer Normalcurve \(C_m\).} Ersichtlich haben neben \NFolio{I}{566}den Normalcurven die anderen \(C_m\) (die den Teilschaaren entsprechen) nur eine untergeordnete Bedeutung. \emph{Alle diese in niederen Räumen gelegenen \(C_m\) können nämlich aus der zugehörigen Normalcurve des \(R_{m-p+\tau}\) durch wiederholte Projection abgeleitet werden.} In der That wird sich ihre analytische Darstellung aus der folgenden Formel:
\[w_0:w_1:\cdots:w_{m-p+\tau-1}:1=x_0:x_1:\cdots:x_{m-p+\tau}, \tag{2}\]
welche zur Normalcurve führt, dadurch ergeben, dass man einige der \(w\), d. h. der \(x\), weglässt. Umgekehrt ist die Normalcurve \(C_m\) selbst sicher nicht Projection einer in einem höheren Raume enthaltenen Curve \(m^{\text{ter}}\) Ordnung. Dies schliesst nicht aus, dass sie Projection einer Curve von der Ordnung \((m+1)\), \((m+2)\), \(\cdots\) sein mag; wir werden die betreffende Projection dann nur so auszuführen haben, dass sie von einem Punkte aus geschieht, welcher der zu projicierenden Curve selbst angehört (alsdann nämlich sinkt bei der Projection die Ordnung der Curve, wie wir hier nicht weiter ausführen wollen).

Der Vollständigkeit wegen wollen wir jetzt doch auch noch den Fall \emph{mehrfach überdeckter} Normalcurven in Betracht ziehen. Handele es sich um eine \(\mu\)-fache Überdeckung, wobei also unsere Normalcurve eine \(\mu\)-fach zählende Curve der Ordnung \(\frac{m}{\mu}\) ist. Da ist nun auf Grund elementarer analytisch-geometrischer Überlegungen klar, dass in einem Raume von \((m-p+\tau)\) Dimensionen keine Curve eigentlich enthalten sein kann, deren Ordnung \(<m-p+\tau\) wäre (jede Curve niederer Ordnung, die dem \(R_{m-p+\tau}\) angehört, ist bereits in einem Raume niederer Dimension enthalten). Daher ergiebt sich die Ungleichung, die uns später nützlich sein wird:
\[\frac{m}{\mu}\geqq m-p+\tau\]
oder
\[\mu\leqq\frac{m}{m-p+\tau}. \tag{3}\]

\SecHead{\SecMark{1-3-2-s12}{§ 12. Die rationalen und die elliptischen Normalcurven insbesondere}}{§ 12.}{Die rationalen und die elliptischen Normalcurven insbesondere.}
Wir specificieren jetzt die Ausführungen des vorigen Paragraphen für die beiden niedersten Fälle \(p=0\) und \(p=1\), in denen beiden gegenüber der allgemeinen Theorie die besondere Vereinfachung eintritt, dass die Zahl \(\tau\) des Riemann-Roch'schen Satzes stets gleich Null ist. Hierdurch kommen die Complicationen, die zu Anfang des vorigen Paragraphen besprochen wurden, bei ihnen von selbst zum Wegfall.

Was zunächst den Fall \(p=0\) angeht, so haben wir bei ihm als einfachste auf der Riemann'schen Fläche existierende Functionen die \NFolio{I}{567}\emph{Hauptfunctionen} (vgl. \Go{de-1-3-2-s1}{§ 1}, \Go{de-f-I-533}{p. 533} u. f.), von denen wir hier gleich eine, die wir \(z\) nennen wollen, der Betrachtung zu Grunde legen. Ferner sei
\[a_1, a_2, \cdots, a_m\]
eine erste Reihe von \(m\) Stellen der Fläche,
\[b_1, b_2, \cdots, b_m\]
eine zweite solche Reihe. In
\[\frac{(z-a_1)(z-a_2)\cdots(z-a_m)}{(z-b_1)(z-b_2)\cdots(z-b_m)} \tag{1}\]
haben wir dann eine zur Fläche gehörige algebraische Function, welche in den Punkten \(a\) (und nirgendwo sonst) verschwindet und in den Punkten \(b\) (und nirgendwo sonst) unendlich wird. Wir sehen: \emph{Je zwei Systeme von \(m\) Punkten sind auf der Fläche einander äquivalent.} Es stimmt dies mit der Abzählung des Riemann-Roch'schen Satzes (cf. \Go{de-f-I-563}{p. 563}) überein, welche für jedes System von \(m\) Punkten im vorliegenden Falle eine \(m\)-fach unendliche lineare Schaar von äquivalenten Punktsystemen ergiebt. Es folgt, \emph{dass es (für unsere projective Anschauung) bei \(p=0\) im Raume \(R_m\) nur eine einzige Normalcurve \(C_m\) giebt.} Dieselbe ist als \emph{rationale Normalcurve \(C_m\)} in der neueren geometrischen Litteratur wohlbekannt\Fn{Vgl. beispielsweise die zusammenhängende Darstellung von \Name{Franz Meyer} in dessen Buche: \emph{Apolarität und rationale Curven} (Tübingen, 1883).}. Um sie darzustellen, schreiben wir:
\[x_0:x_1:\cdots:x_m=g_0(z):g_1(z):\cdots:g_m(z), \tag{2}\]
unter den \(g\) linear-unabhängige ganze rationale Functionen \(m^{\text{ten}}\) Grades von \(z\) verstanden. Als speciellen Fall haben wir für \(m=1\) die einfach überdeckte gerade Linie, für \(m=2\) den Kegelschnitt der Ebene, etc. Übrigens giebt es für den projectiven Standpunkt überhaupt nur \emph{eine} eigentlich im \(R_m\) gelegene \(C_m\); in der That hat jede solche \(C_m\) das Geschlecht \(p=0\), wie man leicht aus dem Umstande folgert, dass sie sich durch wiederholte Projection jeweils von einem ihrer Punkte aus in eine \(C_1\) des \(R_1\) d. h. eine einfache gerade Linie projicieren lässt.

Ziehen wir nun den Fall \(p=1\) in Betracht. Als einfachste zu einer Riemann'schen Fläche des Geschlechtes 1 gehörige Gleichungsform haben wir früher die folgende hergestellt:
\[\wp'^2=4\wp^3-g_2\wp-g_3, \tag{3}\]
und hier ist die absolute Invariante \(\frac{g_2^3}{g_3^2}\) eine Constante, welche in keiner Weise modificiert werden kann, deren Wert also für das betrachtete Gebilde \(p=1\) charakteristisch ist. Man drückt dies gewöhnlich dahin aus, dass man sagt: \emph{die Gebilde \(p=1\) haben einen Modul.} Es ist dies ein erster wesentlicher Unterschied von dem Falle \(p=0\).

\NFolio{I}{568}Wir betrachten nunmehr auf dem einzelnen durch (3) gegebenen Gebilde lineare Schaaren äquivalenter Punktsysteme. Der Riemann-Roch'sche Satz ergiebt in dieser Hinsicht: \emph{Jedes System von \(m\) Punkten gehört einer \((m-1)\)-fach unendlichen linearen Schaar an.}

Wir schliessen daraus, dass es auf unserer zu (3) gehörenden Riemann'schen Fläche im Ganzen einfach unendlich viele solcher linearer Schaaren von Systemen zu je \(m\) Punkten giebt, und dass man also von (3) aus \emph{auf einfach unendlich viele Weisen zu Normalcurven \(C_m\) des \(R_{m-1}\) übergehen kann.} Da haben wir bei \(m=2\) die doppelt überdeckte Gerade (von der wir seit lange wissen, dass sie, um zum Geschlechte \(p=1\) zu gehören, 4 Verzweigungspunkte tragen muss), bei \(m=3\) die ebene Curve dritter Ordnung, etc. etc.

Die nähere Betrachtung der solchergestalt entstehenden Normalcurven stützt man am besten auf die Theorie der elliptischen Functionen. Sei
\[u=\int\frac{d\wp}{\sqrt{4\wp^3-g_2\wp-g_3}} \tag{4}\]
das eine zu (3) gehörige überall endliche Integral. Die Coordinaten der Punkte der Normalcurve \(C_m\) erweisen sich dann als zu solchen doppeltperiodischen Functionen von \(u\) proportional, die innerhalb des Periodenparallelogramms der \(u\)-Ebene \(m\) Male verschwinden. Und hier ergiebt sich nun eine sehr merkwürdige Thatsache. Der Formel
\[u'=u+C \tag{5}\]
entsprechend, geht unsere Gleichung (3) auf einfach unendlich viele Weisen in sich selbst über. Hierbei permutieren sich dann gerade die verschiedenen einfach unendlich vielen \((m-1)\)-fach ausgedehnten linearen Schaaren von Systemen zu je \(m\) Punkten, die wir vorhin fanden. Die Folge ist, \emph{dass die Normalcurven \(C_m\), welche man diesen verschiedenen Schaaren entsprechend von \((3)\) aus ableiten kann, (wie wir kurz sagen wollen) alle unter einander identisch ausfallen.} Wir kommen hierauf weiter unten, wo von der Theorie dieser Normalcurven ausführlich gehandelt werden soll, noch einmal zurück und begnügen uns einstweilen damit, auf die Schrift von \Name{Klein} zu verweisen: \emph{Über die elliptischen Normalcurven der \(n^{\text{ten}}\) Ordnung und zugehörige Modulfunctionen der \(n^{\text{ten}}\) Stufe} (Abhandl. der K. sächs. Ges. der Wiss., Math.-phys. Classe, Bd. 13, 1885)\Fn{Vgl. auch \Name{Segre}: \emph{Remarques sur les transformations uniformes des courbes elliptiques en elles-mêmes}, Math. Ann. Bd. 27 (1886).}.

\NFolio{I}{569}\SecHead{\SecMark{1-3-2-s13}{§ 13. Die Fälle p>1: die Normalcurve der φ}}{§ 13.}{Die Fälle \(p>1\): die Normalcurve der \(\varphi\).}
Unter den verschiedenen Normalcurven, welche einer Riemann'schen Fläche \(p>1\) zugehören, wollen wir hier etwas näher nur eine betrachten, welche in der Folge besonders wichtig ist. Bezeichnen wir \(p\) linear-unabhängige zur Fläche gehörige überall endliche Integrale durch \(j_1\), \(j_2\), \(\cdots\), \(j_p\), so lieferten die \(p\) Differentialquotienten
\[\frac{dj_1}{dz}, \frac{dj_2}{dz}, \cdots, \frac{dj_p}{dz} \tag{1}\]
\(p\) linear-unabhängige Functionen \(\varphi\). \emph{Diesen Functionen \(\varphi\) wollen wir jetzt \(p\) homogene Veränderliche \(x_1\), \(x_2\), \(\cdots\), \(x_p\) proportional setzen,} was offenbar darauf hinauskommt, die fortlaufende Proportion zu schreiben:
\[x_1:x_2:\cdots:x_p=dj_1:dj_2:\cdots:dj_p. \tag{2}\]
Indem wir mit den Differentialen \(dj\) unsere Riemann'sche Fläche beschreiben, durchläuft der so bestimmte Punkt mit den Coordinaten \(x\) eine Curve, welche dem Raume \(R_{p-1}\) eigentlich angehört, insofern die \(\varphi\) bez. die \(dj\) linear-unabhängig sind. \emph{Diese Curve ist es, welche wir fortan als Normalcurve der \(\varphi\) bezeichnen.}

Wir haben früher gesehen, dass die Functionen \(\varphi\) je in \((2p-2)\) „beweglichen“ Punkten der Fläche verschwinden, und dass keiner dieser \((2p-2)\) Nullpunkte allen Functionen \(\varphi\) gemeinsam ist. Hiernach ist die Ordnung unserer Curve, sofern wir die Curve \(\mu\)-fach überdeckt denken wollen, \(\frac{2p-2}{\mu}\). Aber nun ziehen wir Ungleichung (3) \Go{de-f-I-566}{p. 566} heran. Wir haben in derselben hier \(m=2p-2\), \(\tau\) aber \(=1\) zu setzen (insofern es sich ja um Punktsysteme handelt, in deren jedem \emph{eine} Function \(\varphi\) verschwindet). Dies giebt:
\[\mu\leqq\frac{2p-2}{p-1}, \text{ d. h. } \mu\leqq 2.\]

Wir haben also zwei Fälle aus einander zu halten:

\emph{Entweder ist unsere Curve nur einfach überdeckt, sie ist dann von der \((2p-2)^{\text{ten}}\) Ordnung, und alle zu unserer Riemann'schen Fläche gehörenden algebraischen Functionen lassen sich rational durch die Verhältnisse der \(\varphi\) ausdrücken;}~---

\emph{oder unsere Curve ist doppelt überdeckt, die Curve als solche ist von der \((p-1)^{\text{ten}}\) Ordnung und demnach (weil „eigentlich“ im \(R_{p-1}\) gelegen) vom Geschlechte Null.}

Wir werden den ersten Fall den \emph{allgemeinen}, den zweiten den \emph{hyperelliptischen} nennen. In der That tritt nur im Falle \(p=2\) (wo wir als Normalcurve der \(\varphi\) notwendig die doppeltüberdeckte Gerade haben) der hyperelliptische Fall immer ein; für alle grösseren Werte \NFolio{I}{570}von \(p\) ist er als Ausnahmefall aufzufassen. Indem wir uns vorbehalten, sogleich noch genauer auf den hyperelliptischen Fall einzugehen, fügen wir hier noch eine besondere Bemerkung über den allgemeinen Fall bei.

Wir haben früher gelernt, dass alle auf einer Riemann'schen Fläche existierenden Specialfunctionen sich als Quotienten linearer Verbindungen der \(\varphi\) darstellen. Es kommt dies jetzt darauf hinaus, dass alle auf der Fläche existierenden \emph{Specialschaaren} aus unserer Normalcurve der \(\varphi\) durch lineare Aggregate (Büschel, Bündel etc.) von \emph{Ebenen} ausgeschnitten werden. Seien
\[\psi_1=0, \quad \psi_2=0, \cdots, \psi_\nu=0\]
\(\nu\) linear-unabhängige Ebenen, welche ein solches lineares Aggregat festlegen,
\[\psi_{\nu+1}=0, \cdots, \psi_p=0\]
seien weitere \((p-\nu)\) unter einander und von den \(\psi_1\), \(\cdots\), \(\psi_\nu\) linear-unabhängige Ebenen. Schreiben wir dann, indem wir Punktcoordinaten \(y\) einführen:
\[y_1:y_2:\cdots:y_\nu=\psi_1:\psi_2:\cdots:\psi_\nu, \tag{3}\]
so haben wir die unserer Specialschaar entsprechende \emph{Specialcurve}; schreiben wir entsprechend
\[y_1:\cdots:y_\nu:\cdots:y_p=\psi_1:\cdots:\psi_\nu:\cdots:\psi_p, \tag{4}\]
so haben wir, auf das Coordinatensystem der \(y\) bezogen, unsere anfängliche Normalcurve der \(\varphi\). Nun geht Formel (3) aus Formel (4) hervor, indem wir beiderseits die letzten \((p-\nu)\) Glieder weglassen: \emph{Die Specialcurve entsteht also aus der Normalcurve der \(\varphi\) durch \((p-\nu)\)-malige Projection.}

Übrigens ist die Frage nach der Art der in jedem Falle existierenden Specialcurven eine solche, die nicht für alle Curven eines Geschlechtes \(p\) gleichzeitig zu beantworten ist, bei der vielmehr Artunterschiede gemacht werden müssen (cf. \Go{de-f-I-555}{p. 555}). Wir werden hierüber also auch keine allgemeinen Untersuchungen anstellen, verweisen vielmehr schon hier auf die verschiedenen, auch in allgemeinerer Hinsicht interessanten einzelnen Fälle, mit denen wir später zu thun haben werden\Fn{Wegen näherer Angaben über die Normalcurve der \(\varphi\) und der aus ihr abzuleitenden Specialcurven vergleiche insbesondere \Name{Weber}: \emph{Über gewisse in der Theorie der Abel'schen Functionen auftretende Ausnahmefälle}, Math. Ann. Bd. 13 (1878), \Name{Nöther}: \emph{Über die invariante Darstellung algebraischer Functionen}, Math. Ann. Bd. 17 (1880), sowie kleinere Notizen von \Name{Kraus} und von \Name{Nöther} in Bd. 16, bez. Bd. 26 der Math. Ann. (1879, 1886).}.

\NFolio{I}{571}\SecHead{\SecMark{1-3-2-s14}{§ 14. Die Fälle p>1: Der hyperelliptische Fall}}{§ 14.}{Die Fälle \(p>1\): Der hyperelliptische Fall.}
Als Normalcurve der \(\varphi\) hatten wir im hyperelliptischen Falle die doppelt überdeckte \(C_{p-1}\) des \(R_{p-1}\). Eine solche \(C_{p-1}\) kann immer, als vom Geschlechte Null, auf eine gerade Linie eindeutig bezogen werden. Das hyperelliptische Gebilde kann also stets durch eine doppeltüberdeckte gerade Linie (oder, in anderer Sprache, durch eine zweiblättrige Riemann'sche Fläche über der \(z\)-Ebene) versinnlicht werden. Die beiden Blätter werden dabei, damit das Geschlecht \(=p\) werde, in \(2p+2\) Punkten zusammenhängen müssen. Sei \(f_{2p+2}(z)=0\) die Gleichung, durch welche wir diese \(2p+2\) Punkte (Verzweigungspunkte) festlegen können. \emph{Es müssen sich dann die sämtlichen zum hyperelliptischen Gebilde gehörigen algebraischen Functionen rational durch \(z\) und \(\sqrt{f_{2p+2}(z)}\) darstellen lassen.} Insbesondere aber merken wir uns den leicht indirect beweisbaren Satz: \emph{Jede unserem Gebilde angehörende zweiwertige Function ist linear in \(z\).}

\emph{Umgekehrt erweist sich das durch \(z\), \(\sqrt{f_{2p+2}(z)}\) definierte algebraische Gebilde} (wofern nur \(f_{2p+2}(z)=0\) lauter getrennte Wurzeln hat) \emph{in allen Fällen als hyperelliptisches Gebilde vom Geschlechte \(p\)}\Fn{Demnach ist für \(p>1\) jede zweiblättrige Fläche und also überhaupt jede \(F_n\) mit zweiwertigen Functionen hyperelliptisch.}. Es ergeben sich nämlich
\[j_1=\int\frac{dz}{\sqrt{f(z)}}, \quad j_2=\int\frac{z\,dz}{\sqrt{f(z)}}, \cdots, j_p=\int\frac{z^{p-1}dz}{\sqrt{f(z)}} \tag{1}\]
als die zugehörigen Integrale erster Gattung, und wir haben also:
\[\varphi_1:\varphi_2:\cdots:\varphi_p=1:z:\cdots:z^{p-1}. \tag{2}\]
Die Verhältnisse der \(\varphi\) sind demnach in der That nicht im Stande, den einzelnen Punkt des Gebildes festzulegen, nehmen vielmehr jedesmal in solchen zwei Punkten, die sich nur durch das Vorzeichen der Quadratwurzel \(\sqrt{f(z)}\) unterscheiden, dieselben Werte an.

Mit diesen Sätzen sind die hyperelliptischen Gebilde so einfach charakterisiert, dass es überflüssig scheint, noch länger bei ihnen zu verweilen\Fn{Vermöge der Darstellung des Textes erscheinen die hyperelliptischen Gebilde als ein \emph{Grenzfall} der allgemeinen Gebilde, der dann eintritt, wenn die Normalcurve der \(\varphi\), die im allgemeinen eine einfach zählende \(C_{2p-2}\) ist, insbesondere in eine doppeltzählende \(C_{p-1}\) ausartet. Diese Auffassungsweise wurde für \(p=3\) von \Name{Klein} gegeben, siehe dessen Aufsatz: \emph{Über den Verlauf der Abel'schen Integrale bei den Curven \(4^{\text{ten}}\) Grades}, II. (Math. Ann. Bd. 11, 1876), für allgemeines \(p\) wurde sie wohl zuerst von \Name{Kraus} in der soeben bereits citierten Note ausgesprochen (\emph{Über aussergewöhnliche Specialgruppen auf algebraischen} \emph{Curven}, Math. Ann. Bd. 16, 1879). Man hatte bis dahin den hyperelliptischen Fall dem allgemeinen Falle gegenüber mehr oder minder als wirklichen Ausnahmefall angesehen.}.

\NFolio{I}{572}\SecHead{\SecMark{1-3-2-s15}{§ 15. Schlussbemerkung}}{§ 15.}{Schlussbemerkung.}
Unsere allgemeinen, die Riemann'sche Theorie der algebraischen Functionen betreffenden Entwicklungen sind nunmehr, soweit dieselben hier gegeben werden sollten, zum Abschluss gekommen. Wir haben nicht nur für eine beliebig vorgelegte Riemann'sche Fläche \(F_n\) die Existenz zugehöriger algebraischer Functionen bewiesen, sondern wir haben auch für alle möglichen Fälle in bestimmter Weise solche algebraische Functionen der \(F_n\) ausgewählt, in denen sich die übrigen rational darstellen. Zu solchem Ende legten wir (um hier kurz zu recapitulieren) bei \(p=0\) eine einzelne Hauptfunction zu Grunde, bei \(p=1\) eine zweiwertige im Verein mit einer dreiwertigen Function, etwa geradezu diejenigen, die den doppeltperiodischen \(\wp(u)\), \(\wp'(u)\) entsprachen. Bei einer Fläche \(F_n\) mit \(p>1\) hatten wir zu unterscheiden, ob ein hyperelliptisches Gebilde vorlag oder nicht. In jenem Falle war uns eine zweiwertige Function \(z\) zusammen mit der bezüglichen Wurzel \(\sqrt{f(z)}\), wie wir kurz sagen, ein volles Functionssystem, in diesem Falle konnten wir als derartiges System die Verhältnisse von \(p\) linear-unabhängigen Functionen \(\varphi\) heranziehen.

Mit alledem soll aber keineswegs behauptet sein, dass bei besonderen Flächen \(F_n\) eines höheren \(p\) nicht auch noch andere Systeme von Functionen existieren mögen, welche z. B. das zugehörige System der \(\varphi\) an Brauchbarkeit bezüglich der gerade durchzuführenden Untersuchungen übertreffen mögen. Thatsächlich werden wir solche zweckmässigere Functionssysteme auf späterhin zu betrachtenden Flächen in ausgiebigster Weise vorfinden. Es sind dies übrigens in der Mehrzahl der Fälle Systeme von Specialfunctionen, d. h. also von solchen Functionen, deren einzelne sich als Quotient zweier linearer Verbindungen der \(\varphi\) darstellt.

\clearpage
\UnitStart{1-3-3}{3}{III, 3. Allgemeine Auflösung des functionentheoretischen Grundproblems}{4}
\NFolio{I}{573}\ChapNo{Drittes Kapitel.}\ChapTitle{Allgemeine Auflösung des functionentheoretischen Grundproblems.}
Wenn wir jetzt nach Massgabe des \Go{de-f-I-141}{p. 141} formulierten functionentheoretischen Grundproblems für die einzelne Untergruppe der Modulgruppe \(\Gamma\) zugehörige Modulfunctionen aufsuchen wollen, so ist es bei dem von uns gewählten Gange der Darstellung von grundlegender Bedeutung, dass wir für eine hier in Betracht kommende Gruppe von vornherein eine Function kennen, die gerade im Sinne unseres Problems bei \emph{allen} Substitutionen dieser Gruppe und \emph{nur} bei diesen unverändert bleibt. Wirklich gehört ja in dieser Art die eindeutige Function \(J(\omega)\) zur Gesamtgruppe \(\Gamma\) selbst, wie wir schon oben (\Go{de-f-I-113}{p. 113} u. f.) in ausführlicher Weise erörterten; des näheren fanden wir gerade die einfach bedeckte \(J\)-Ebene als conformes Abbild eines einzelnen Doppeldreiecks der Modulteilung.

Die erneute Heranziehung der Function \(J(\omega)\) hat nun aber nicht nur die Bedeutung für uns, dass wir vermöge derselben das functionentheoretische Problem in einem Specialfalle lösen können, vielmehr werden wir \(J(\omega)\) hier zu einem sehr viel weitergehenden Gebrauche heranziehen. Wir wollen nämlich die Existenz und Eigenart von Modulfunctionen auch für die übrigen Untergruppen \(\Gamma_\mu\) der Modulgruppe jetzt dadurch erschliessen, dass wir diese Modulfunctionen nicht sogleich in ihrer Abhängigkeit von \(\omega\), vielmehr als Functionen von \(J\) auffassen. Gerade in diesem Umstande ist die charakteristische Wendung des Gedankens begründet, welche der nun darzustellenden Theorie das Gepräge giebt; und man wird bald sehen, wie uns eben bei dieser Fassung unserer Aufgabe der Excurs des vorigen Kapitels die Hülfsmittel zu ihrer Durchführung an die Hand giebt. In der That ist es das \emph{Riemann'sche Existenztheorem} der vorigen Kapitel, welches uns nun zugleich \emph{den Existenzbeweis der gesuchten Modulfunctionen} für alle Untergruppen \(\Gamma_\mu\) liefern wird, nur dass wir uns dabei auf die Behandlung endlicher \(\mu\) beschränkt sehen.

Indem wir aber die somit umgrenzte Entwicklung wirklich durchführen, wird unsere Darstellung den Höhepunkt erreichen, dem die \NFolio{I}{574}Mehrzahl aller voraufgehenden Untersuchungen zustrebte. Thatsächlich darf man es als das Hauptergebnis der ersten bezüglichen Arbeiten von \Name{Klein}\Fn{Es sind hiermit in erster Linie die \Go{de-f-I-142}{p. 142} genannten Abhandlungen im 14\textsuperscript{ten} Bande der Math. Ann. gemeint, sodann auch die \Go{de-f-I-418}{p. 418} ausführlich genannte Note: \emph{Zur Theorie der elliptischen Modulfunctionen}, in welcher letzteren die aus den concreten Beispielen der ersten Arbeiten abzuziehende allgemeine Theorie in kurzen Zügen skizziert ist.} ansehen, dass in der nun zu beschreibenden Weise die Anwendung von Riemann's Theorie auf die zunächst rein gruppentheoretisch-algebraische Fragestellung nach den Resolventen der Modulgleichung ermöglicht wurde, wobei dann die fertig vorliegende Riemann'sche Theorie sogleich eine Menge fruchtbringender Ansätze ergab. Die bezüglichen Überlegungen in allgemeiner Form vorzuführen, ist der Zweck des gegenwärtigen Kapitels; sie durch Einzelbeispiele zu exemplificieren, bieten uns die folgenden Kapitel Gelegenheit.

Das Fundament für unsere anzustellende Untersuchung gewinnen wir in der in den ersten Paragraphen des Kapitels durchgeführten Abbildungsaufgabe.

\SecHead{\SecMark{1-3-3-s1}{§ 1. Umwandlung der Polygone bez. der geschlossenen Flächen Fμ in Riemann'sche Flächen}}{§ 1.}{Umwandlung der Polygone bez. der geschlossenen Flächen \(F_\mu\) in Riemann'sche Flächen.}
Sei uns in \(\Gamma_\mu\) irgend eine in \(\Gamma\) enthaltene Untergruppe des endlichen Index \(\mu\) vorgelegt, so greifen wir ein Fundamentalpolygon \(F_\mu\) derselben beliebig auf und legen selbiges zur geschlossenen Fläche \(F_\mu\) zusammen. Dabei möge jedoch der dem einzelnen Punkte des ursprünglichen Polygons eigentümliche Wert \(J(\omega)\) mit diesem Punkte fest verbunden vorgestellt werden, so dass also auch der entsprechende Punkt der Fläche \(F_\mu\) jeweils mit dem bezüglichen Werte \(J\) behaftet erscheint. Die Werte \(J\), welche solchergestalt auf der Fläche \(F_\mu\) aufgetragen erscheinen, werden sich dann bei stetigem Fortgange über die Fläche selbst stetig ändern, abgesehen nur von den Eckpunkten \(c\) der auf der Fläche liegenden Dreiecksteilung, in welch' letzteren \(J\) jedesmal unendlich wird.

Ein einzelner complexer Wert \(J\) wird nun im ganzen immer in \(\mu\) Punkten der Fläche stattfinden, die homolog in den \(\mu\) Doppeldreiecken der Teilung von \(F_\mu\) gelegen sind; wir können in diesem Sinne \(J\) durch Übertragung einer wohlbekannten Ausdrucksweise als eine \(\mu\)-wertige Function auf der \(F_\mu\) benennen. Solche \(\mu\) Punkte der Fläche mit gleichem \(J\) sind nun jeweils durchgängig von einander getrennt gelegen, wenn der betreffende Wert \(J\) von 0, 1, \(\infty\) verschieden \NFolio{I}{575}ist. Dagegen tritt teilweise Coincidenz der \(\mu\) Punkte für die besonderen Werte \(J=1\), 0, \(\infty\) ein, welche bez. in den Punkten \(a\), \(b\), \(c\) der Einteilung von \(F_\mu\) stattfinden. Aus der gegenseitigen Gruppierung der Dreiecke auf der \(F_\mu\) (cf. \Go{de-f-I-345}{p. 345}) entspringt in dieser Hinsicht ohne weiteres: \emph{Die \(\mu\) Punkte der \(F_\mu\) mit \(J=1\) liegen entweder alle von einander getrennt, oder sie coincidieren teilweise oder ganz zu \Sp{Paaren}; desgleichen liegen die \(\mu\) Punkte mit \(J=0\) entweder durchweg getrennt, oder sie coincidieren teilweise oder ganz zu je \Sp{dreien}; endlich können die \(\mu\) Punkte der \(F_\mu\) mit \(J=\infty\) in irgendwelchen Multiplicitäten an den Stellen \(c\) zusammenfallen.}

Die geschlossene Fläche \(F_\mu\) (und damit zugleich das ursprüngliche Polygon) soll nunmehr vermöge der solchergestalt auf derselben getroffenen Werteverteilung des \(J\) auf die Ebene der complexen Variabelen \(J\) abgebildet werden. Die Durchführung dieser Aufgabe ist uns ihrer Art nach durchaus nicht fremd; vielmehr wolle man bemerken, dass dieselbe in allen wesentlichen Punkten übereinstimmt mit der im vorigen Kapitel öfter herangezogenen Operation, eine \(n\)-blättrige Riemann'sche Fläche durch eine ihrer \(m\)-wertigen algebraischen Functionen auf eine \(m\)-blättrige zu übertragen. Wirklich haben wir ja auch schon soeben \(J\) als eine \(\mu\)-wertige Function der Fläche \(F_\mu\) bezeichnet und erblicken nun sofort: \emph{Als Abbild der geschlossenen Fläche \(F_\mu\) entspringt über der \(J\)-Ebene eine geschlossene \(\mu\)-blättrige Riemann'sche Fläche,} die wir nun dem früheren Brauche gemäss sogleich selbst wieder \(F_\mu\) nennen wollen. Die \(\mu\) schraffierten Elementardreiecke der geschlossenen Fläche \(F_\mu\), deren jedes ja bei seiner ursprünglichen Lage in der \(\omega\)-Halbebene allererst ein Abbild der positiven \(J\)-Halbebene war, liefern jetzt umgekehrt wieder die \(\mu\) positiven Halbblätter der Riemann'schen Fläche \(F_\mu\); desgleichen entspringen aus den \(\mu\) freien Dreiecken die \(\mu\) negativen Halbblätter unserer Riemann'schen Fläche.

Vor allem aber ist es wichtig, dass wir über die Verzweigung der gewonnenen mehrblättrigen Fläche sofort bestimmte Angaben machen können. Wir haben zunächst: \emph{Bei einer von \(J=1\), \(0\), \(\infty\) verschiedenen Stelle werden jedenfalls alle \(\mu\) Blätter isoliert verlaufen;} denn auf der im Raume gelegenen Fläche \(F_\mu\) fand ein von 1, 0, \(\infty\) verschiedener Wert \(J\) immer in \(\mu\) durchgehends getrennten Punkten statt. Verzweigungspunkte werden demnach notwendig nur an diesen drei speciellen Stellen \(J=1\), 0, \(\infty\) eintreten können, und zwar finden wir für diese offenbar: \emph{Bei \(J=1\) verläuft das einzelne Blatt unserer Riemann'schen Fläche \(F_\mu\) entweder isoliert, oder es hängt noch mit einem zweiten zusammen; bei \(J=0\) ist das einzelne Blatt entweder isoliert, oder es ist eines von drei cyclisch verbundenen; die bei \(J=\infty\) eintretenden \NFolio{I}{576}Verzweigungen sind von vornherein nicht näher angebbar, vielmehr dürfen hier die Blätter zu beliebigen Anzahlen in Verzweigungspunkten cyclisch zusammengeordnet sein.}

Bemerken wir weiter, dass das Geschlecht \(p\), welches der Riemann'schen Fläche \(F_\mu\) nach Formel (2) \Go{de-f-I-494}{p. 494} zukommt, selbstverständlicher Weise identisch ist mit dem Geschlechte \(p\), das wir im vorigen Abschnitte (\Go{de-f-I-331}{p. 331}) dem zu Grunde liegenden Polygon \(F_\mu\) bez. der Gruppe \(\Gamma_\mu\) zuerteilten. Diese letztere Zahl \(p\) war ja das Geschlecht der im Raume geschlossenen Fläche \(F_\mu\), und diese muss, als wechselweise eindeutig auf die \(\mu\)-blättrige Riemann'sche Fläche \(F_\mu\) bezogen, zu demselben Geschlechte gehören, wie die letztere. Wirklich handelt es sich auch beide Male, (2) \Go{de-f-I-340}{p. 340} und (2) \Go{de-f-I-494}{p. 494}, bei der Berechnung von \(p\) um die nämliche Formel.

Unsere gerade geschehenen Entwicklungen stehen in engster Beziehung zu den Erörterungen in I, 3, \Go{de-1-1-3-s1}{§ 1} (\Go{de-f-I-65}{p. 65} u. f.), wobei freilich der damals durchlaufene Gedankengang dem hier vorliegenden gerade entgegengesetzt ist. Damals haben wir \(\mu\)-blättrige Riemann'sche Flächen (des Geschlechtes \(p=0\)) in einfach bedeckte geschlossene Flächen (nämlich Kugeloberflächen) mit einer Einteilung in \(\mu\) Bereiche verwandelt. Hier haben wir umgekehrt unsere in \(\mu\) Doppeldreiecke geteilte geschlossene Fläche \(F_\mu\) in eine \(\mu\)-blättrige Riemann'sche Fläche über einer Ebene umgesetzt. Dabei ist sehr zu betonen, dass unsere jetzigen Voraussetzungen insofern allgemeinere sind, als wir ja hier von einem ganz beliebigen Geschlechte \(p\) handeln, während die soeben citierten Entwicklungen (\Go{de-f-I-65}{p. 65} u. f.) durchaus \(p=0\) voraussetzen\Fn{Auf die Verallgemeinerung für beliebiges Geschlecht haben wir bereits \Go{de-f-I-69}{p. 69} hingedeutet. Gerade wie wir hier an Stelle unserer \(\mu\)-blättrigen Flächen \(F_\mu\) über der \(J\)-Ebene die im Raume geschlossenen Flächen \(F_\mu\) setzen können, lassen sich überhaupt beliebige mehrblättrige Riemann'sche Flächen eines beliebigen Geschlechtes in einfach bedeckte geschlossene im Raume gelegene Flächen umsetzen. Man vergleiche in diesem Betracht die schon oft genannte Schrift von \Name{Klein} über Riemann, sowie die bezügliche Note auf Seite 543. In dieser Schrift handelt es sich übrigens, wie wir betonen müssen, durchweg um \emph{conforme} Beziehungen der gewöhnlichen Riemann'schen Flächen auf im Raume geschlossene Flächen. Im Texte, wo die letzteren Flächen nur zur Veranschaulichung der allgemeinen Zusammenhangsverhältnisse herangezogen werden, genügt es, wenn wir eine stetige eindeutige Beziehung zwischen der mehrblättrigen Riemann'schen Fläche und der räumlichen \(F_\mu\) festlegen.}. Wie übrigens damals die Kugeloberfläche mit ihrer Einteilung in manchem Betracht sehr viel zweckmässiger war als die bezügliche mehrblättrige Riemann'sche Fläche, so werden wir auch in der Folge häufig für die \(\mu\)-blättrige Fläche über der \(J\)-Ebene die im Raume \NFolio{I}{577}gelegene Fläche \(F_\mu\) mit ihren \(\mu\) Doppeldreiecken an die Stelle setzen, welche letztere wir in diesem Sinne geradezu als „\emph{die im Raume gelegene Riemann'sche Fläche \(F_\mu\)}“ bezeichnen\Fn{Vgl. Math. Ann. Bd. 14, p. 152.}. Dieser Ersatz der mehrblättrigen \(F_\mu\) ist bei manchen anschaulichen Überlegungen nahezu unentbehrlich, so z. B., wenn es gilt, den besonderen Charakter ausgezeichneter \(\Gamma_\mu\) vermöge anschaulicher Eigenschaften der \(F_\mu\) zu bezeichnen (cf. \Go{de-f-I-333}{p. 333} u. f., sowie die weiter unten in \Go{de-1-3-3-s8}{§ 8}, \Go{de-f-I-599}{p. 599} u. f. folgenden Entwicklungen).

Lässt sich übrigens (wie soeben unter dem Texte bemerkt) eine mehrblättrige Fläche ohne Zerreissen stets in eine einfach bedeckte, im Raume geschlossene Fläche verwandeln, so werden insbesondere alle \(\mu\)-blättrigen Flächen über der \(J\)-Ebene, welche nur bei \(J=1\), 0, \(\infty\), und zwar dort in der charakteristischen Weise verzweigt sind, im Raume geschlossene Flächen liefern, deren Einteilung in \(\mu\) Doppeldreiecke den Bedingungen des Verzweigungssatzes (\Go{de-f-I-345}{p. 345}) genügt. Wir haben also das Resultat\Fn{Will man die Umsetzung der \(\mu\)-blättrigen Fläche in eine im Raume geschlossene Gestalt an dieser Stelle vermeiden, so lassen sich übrigens auch alle oben (\Go{de-f-I-346}{p. 346} u. f.) zum Beweise des Verzweigungssatzes beigebrachten Überlegungen in leicht ersichtlicher Weise direct an die \(\mu\)-blättrige Fläche über der \(J\)-Ebene anknüpfen.}: \emph{Jede \(\mu\)-blättrige Riemann'sche Fläche bezeichneter Art des Geschlechtes \(p\) über der \(J\)-Ebene definiert gerade in der nämlichen Weise, wie die im Raume gelegene \(F_\mu\), ein System gleichberechtigter Untergruppen \(\Gamma_\mu\) des Index \(\mu\) und des Geschlechtes \(p\)}\Fn{Vgl. Math. Ann. Bd. 14, p. 128.}. Das ist denn die den gegenwärtigen Verhältnissen angepasste Formulierung des Verzweigungssatzes; im Hinblick aber auf diese Form unseres Satzes, die also von bestimmt verzweigten Flächen über der \(J\)-Ebene ausgeht, wurde bereits oben die Benennung „Verzweigungssatz“ eingeführt.

\SecHead{\SecMark{1-3-3-s2}{§ 2. Betrachtung der Functionen ω(J) und s(J) auf der Riemann'schen Fläche Fμ}}{§ 2.}{Betrachtung der Functionen \(\omega(J)\) und \(s(J)\) auf der Riemann'schen Fläche \(F_\mu\).}
Mit der soeben durchgeführten Umwandlung des Polygons \(F_\mu\) der vorgegebenen Untergruppe \(\Gamma_\mu\) in eine \(\mu\)-blättrige Riemann'sche Fläche über der \(J\)-Ebene haben wir nun den vollen Anschluss an die in den letzten Kapiteln entwickelte Theorie \Name{Riemann}'s gewonnen, was im Laufe dieses Kapitels des weiteren ausgebeutet werden soll. Wir werden dabei die Bezeichnung \(F_\mu\) häufig zu brauchen haben, und um dann immer sogleich kurz angeben zu können, ob damit das Polygon in \NFolio{I}{578}der \(\omega\)-Halbebene oder die Fläche über der \(J\)-Ebene gemeint ist, möge das erstere noch genauer \(F_\mu^{(\omega)}\), die letztere aber \(F_\mu^{(J)}\) genannt werden. \(F_\mu\) schlechtweg behalten wir etwa für die im Raume gelegene Riemann'sche Fläche vor, während die vorübergehend auch zu brauchende Bezeichnung \(F_\mu^{(s)}\) das in die zur bezüglichen \(s\)-Function gehörende Dreiecksteilung \((2, 3, n)\) eingelagerte Polygon sein soll. Übrigens werden wir uns dieser specielleren Bezeichnungen nur so lange bedienen, als es der Deutlichkeit wegen wünschenswert erscheint.

Bevor wir auf diejenigen Functionen von \(J\) zu sprechen kommen, welche nach dem Riemann'schen Existenztheorem auf der Fläche \(F_\mu\) existieren, ziehen wir hier zur umfassenderen Begründung der im vorigen Paragraphen hergestellten Beziehung zwischen \(F_\mu^{(J)}\) und der \(\omega\)-Halbebene die Function \(\omega(J)\) in ihrem Verhalten auf der Riemann'schen Fläche \(F_\mu^{(J)}\) in Betracht. Diese Auffassung von \(\omega(J)\) als einer auf \(F_\mu^{(J)}\) existierenden Function begründen wir etwa dadurch, dass wir die im Ausgangsdreieck der \(\omega\)-Halbebene stattfindenden Werte \(\omega\) als Functionswerte \(\omega(J)\) in das bezügliche Blatt von \(F_\mu^{(J)}\) übertragen denken, um von hier aus analytische Fortsetzungen über die Fläche hin zu veranstalten. Die Haupteigenschaften dieser Function \(\omega(J)\) der \(F_\mu^{(J)}\) werden wir zweckmässig unter Zugrundelegung der im Raume gelegenen Riemann'schen Fläche \(F_\mu\) wie folgt beschreiben:

\emph{Die Function \(\omega(J)\) ist jedenfalls in der Umgebung jedes Punktes der \(F_\mu\), ausgenommen die Ecken \(a\), \(b\), \(c\) der Teilung, endlich, eindeutig und stetig.} Haben wir aber in einer Ecke \(a\) einmal \(\omega_0\) als einen dort stattfindenden Wert von \(\omega\) erreicht, so ist dort bekanntlich in erster Annäherung \((\omega-\omega_0)=c_1\sqrt{J-1}\), während wir entsprechend in einem Punkte \(b\) annähernd \((\omega-\omega_0)=c_0\sqrt[3]{J}\) erhalten\Fn{Man vergleiche die speciellen Formeln (1) \Go{de-f-I-100}{p. 100}.}. Wir finden so: \emph{Auch in der Umgebung eines Punktes \(a\) oder \(b\) ist \(\omega(J)\) eindeutig und stetig, wofern derselbe von vier bez. sechs Elementardreiecken umgeben ist; andrenfalls aber ist \(\omega(J)\) dort in sofort ersichtlicher Weise verzweigt.} Haben wir endlich in einem Punkte \(c\) für \(\omega(J)\) den Wert \(\frac{\alpha}{\gamma}\) erreicht, so gilt dortselbst in erster Annäherung:
\[\left(\omega-\frac{\alpha}{\gamma}\right)=\frac{2\pi i}{\gamma^2\log J}, \tag{1}\]
wobei \(J\) im Punkte \(c\) algebraisch \(\nu\)-fach unendlich wird, unter \(2\nu\) die Zahl der Elementardreiecke verstanden, die den fraglichen Punkt \(c\) umgeben. Indem also hier entweder \(\omega\) selbst oder eine geeignete lineare \NFolio{I}{579}Function von \(\omega\) logarithmisch unstetig wird, \emph{ist jeder einzelne Punkt \(c\) ein Verzweigungspunkt für unsere Function \(\omega(J)\), in welchem unendlich viele Zweige derselben zusammenhängen.}

Anschliessend hieran stellen wir diejenigen Eigenschaften von \(\omega(J)\) zusammen, welche den Periodicitätseigenschaften der Integrale entsprechen. Wir haben da durch directe Übertragung wohlbekannter Eigenschaften von \(\omega\) den folgenden Hauptsatz: \emph{Die analytische Function \(\omega(J)\) der \(F_\mu\) substituiert sich bei Durchlaufung irgend welcher geschlossener Wege auf der Riemann'schen Fläche, allgemein zu reden, gebrochen \Sp{linear}, mögen wir nun mit einem eigentlichen Periodenwege zu thun haben oder nicht;} die unveränderte Reproduction des \(\omega\) rechnen wir dabei als identische Substitution mit ein. Ohne auf die dabei eintretenden Einzelheiten noch näher einzugehen, wollen wir hier sogleich eine derartige Zerschneidung von \(F_\mu\) einführen, dass in der entspringenden zerschnittenen Fläche \(\omega(J)\) eine eindeutige Function des Ortes ist; wir isolieren solchergestalt einen einzelnen Zweig der analytischen Function \(\omega(J)\). Zu diesem Ende ist vor allem ein normales Querschnittsystem herzustellen, bestehend aus \(3p\) zweckmässig gezogenen Linien \(a_i\), \(b_i\), \(c_i\). Hierüber hinaus müssen wir beachten, dass \(\omega(J)\) in allen Punkten \(c\) und möglicherweise auch in einigen Punkten \(a\), \(b\) verzweigt ist. Von jedem einzelnen dieser Verzweigungspunkte aus müssen wir einen einzelnen Schnitt bis an das schon gezogene Querschnittsystem heranführen; doch sollen diese hinzukommenden Schnitte weder sich selbst überkreuzen, noch unter einander collidieren. Man bemerkt sehr leicht, dass auch nun noch die beiderseitigen Ufer aller gezogenen Schnitte eine in sich zurücklaufende Randcurve für die zerschnittene Fläche abgeben.

Aus der gegenseitigen Beziehung der Fläche \(F_\mu\) und der \(\omega\)-Halbebene\Fn{Cf. \Go{de-f-I-346}{p. 346} u. f.} (auf die wir übrigens sogleich noch etwas ausführlicher zurückkommen müssen) folgt jetzt sehr leicht, dass \(\omega(J)\), auf die nun zerschnittene \(F_\mu\) eingeschränkt, eindeutig vom einzelnen Punkte abhängt. Hierbei werden die am einen Ufer eines der Schnitte stattfindenden Werte von \(\omega(J)\) aus den jeweils am gegenüberliegenden Ufer eintretenden Werten durch eine lineare Substitution entspringen, und diese Substitution bleibt die nämliche jedesmal für eine derartige Strecke des einzelnen Schnittes, welche zwischen den Einmündungsstellen anderer Schnitte in jenen gerade betrachteten Schnitt verläuft\Fn{Dabei werden wir, wie man leicht bemerkt, längs der Schnitte \(a_i\), \(b_i\), \(c_i\) mit hyperbolischen Substitutionen zu thun haben, dagegen kommen parabolische und elliptische Substitutionen für jene zusätzlichen Schnitte, welche von den Punkten \(c\) bez. \(a\) und \(b\) ausgehen.}. \NFolio{I}{580}Wollen wir jetzt die zerschnittene \(F_\mu\) durch einen einzelnen solcherweise isolierten Zweig von \(\omega(J)\) auf die Ebene von \(\omega\) abbilden! Was wir so erhalten, ist uns äusserst bekannt: \emph{Ersichtlich werden wir zurückgeführt zum Fundamentalpolygon \(F_\mu^{(\omega)}\) der anfänglich vorgelegten Gruppe \(\Gamma_\mu\), und zwar entweder zur ursprünglichen Gestalt von \(F_\mu^{(\omega)}\) oder doch zu einer solchen, die aus jener durch erlaubte Abänderung hervorgeht}\Fn{Wollen wir direct zur ursprünglichen Gestalt von \(F_\mu^{(\omega)}\) zurück, so werden wir zu Schnitten der Fläche \(F_\mu\) offenbar nur Linien der auf der \(F_\mu\) verzeichneten Dreiecksteilung zu gebrauchen haben.}. Indem wir aber in \(\omega(J)\) eine vieldeutige Function der \(F_\mu^{(J)}\) besitzen, werden die unendlich vielen durch analytische Fortsetzung erreichbaren Zweige von \(\omega(J)\) als Abbilder der zerschnittenen Fläche unendlich viele Polygone liefern, die in ihrer Gesamtheit wohlbekannter Weise die \(\omega\)-Halbebene lückenlos und einfach bedecken. Die gegenseitige Beziehung der Riemann'schen Fläche \(F_\mu\) und der \(\omega\)-Halbebene hat somit ihre volle analytische Grundlage gewonnen. --- Man wolle überdies noch bemerken, dass es sich jetzt um eine ganz bestimmte conforme Beziehung zwischen der Fläche \(F_\mu^{(J)}\) und der \(\omega\)-Halbebene handelt, während diese Beziehung, wie wir sie im vorigen Abschnitte nur erst vorläufig dachten (\Go{de-f-I-346}{p. 346} u. f.), noch gewisse hier fortfallende Willkürlichkeiten betreffs der Zuordnung der im Innern der einzelnen Dreiecke gelegenen Punkte einschloss. Auch gegenüber dem vorigen Paragraphen haben wir den Unterschied, dass es sich hier um eine conforme und nicht nur um eine stetige eindeutige Beziehung von \(F_\mu^{(J)}\) auf \(F_\mu^{(\omega)}\) handelt.

Die Auffassung von \(\omega(J)\) als einer zur Riemann'schen Fläche \(F_\mu^{(J)}\) gehörenden complexen Function begründet den Ausblick auf eine sehr interessante Erweiterung der Riemann'schen Theorie über die in den beiden vorigen Kapiteln eingehaltenen Grenzen hinaus. Wir können nämlich offenbar die Integrale einer Riemann'schen Fläche als diejenigen Functionen derselben bezeichnen, welche (neben ihrer Art unstetig zu werden) durch die Eigenschaft definiert sind, \emph{dass sie bei Durchlaufung geschlossener Wege irgend welche ganze parabolische Substitutionen erfahren.} Da ist es denn nur eine durchaus consequente Weiterbildung der Theorie, wenn wir nun auf einer Riemann'schen Fläche auch solche Functionen heranziehen, \emph{die sich bei Durchlaufung geschlossener Wege beliebig linear, aber keineswegs ausschliesslich parabolisch oder ganz substituieren.} Das Beispiel einer solchen Function auf \NFolio{I}{581}unserer \(F_\mu^{(J)}\) ist \(\omega(J)\); ein weiteres Beispiel, das allerdings nicht direct zur Sache gehört, besprechen wir hier noch kurz nebenher.

In der That soll unsere hier folgende Zwischenbetrachtung der Function \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right)\) gelten, welche wir im speciellen auf der zu einer \emph{ausgezeichneten} \(\Gamma_\mu\) der \(n^{\text{ten}}\) Classe gehörenden \(F_\mu^{(J)}\) deuten wollen. Erinnern wir vorab an die Bedeutung dieser Function für die niedersten Werte von \(n\). Bei \(n=2\), 3, 4, 5 haben die bezüglichen Flächen \(F_6^{(J)}\), \(F_{12}^{(J)}\), \(\ldots\) bekanntlich das Geschlecht \(p=0\), und wir bemerken sofort: \emph{Hier ist das zugehörige \(s\) jeweils eine Hauptfunction der \(F_{\mu(n)}^{(J)}\).} Möge weiter \(n>5\) sein, so hat doch \(F_\mu^{(J)}\), welche in Betracht kommende \(\Gamma_\mu\) wir auch heranziehen, das Verzweigungsschema \(\{2, 3, n\}\). Da betrachte man das Verhalten der zugehörigen Function \(s\) bei den speciellen Werten \(J=1\), 0, \(\infty\) (cf. \Go{de-f-I-96}{p. 96}, 97) und wird ohne weiteres den fundamentalen Satz erkennen: \emph{\(s\) ist auf der ganzen Fläche \(F_\mu\) (d. i. auch in den Punkten \(a\), \(b\), \(c\) der Teilung) eine unverzweigte Function, die bei Durchlaufung geschlossener Wege sich linear (und zwar im allgemeinen gebrochen) reproduciert.}

Die so gewonnene Function muss nun bereits eindeutig sein, wenn wir sie auf die nur erst durch die Linien \(c_i\), \(a_i\), \(b_i\) zerschnittene Fläche einschränken. Was sich dabei als Abbild der so zerschnittenen \(F_\mu\) in der \(s\)-Ebene ergeben wird, ist aus früheren Untersuchungen sofort ersichtlich: Wir gelangen offenbar zu dem in der \(s\)-Ebene eingelagerten Polygon \(F_\mu^{(s)}\), das entweder der ursprünglichen Gestalt des Polygons \(F_\mu^{(\omega)}\) direct entspricht oder doch durch erlaubte Abänderung aus dieser hervorgeht. Umgekehrt entnehmen wir daraus, \emph{dass durch die Function \(s\) die Umgebung jedes Punktes der \(F_\mu^{(J)}\) conform auf die einfach bedeckte Umgebung eines entsprechenden Punktes der \(s\)-Ebene abgebildet wird,} wobei sich alsdann die unendlich vielen Bilder der zerschnittenen Fläche, die durch die Gesamtheit der Zweige von \(s\) geliefert werden, in der bekannten einfachen Weise neben einander lagern.

Wir setzen noch hinzu, dass bei \(n=6\) die Substitutionen des zugehörigen \(s\) ganz und zwar parabolisch werden, wofern wir an der durch \Go{de-fig-1-032}{Fig. 32}, \Go{de-f-I-107}{p. 107} gegebenen particulären Auswahl dieser \(s\)-Function festhalten: \emph{Hier also ist \(s\) offenbar ein Integral erster Gattung der \(F_\mu\),} und thatsächlich gehörte ja jede ausgezeichnete \(\Gamma_\mu\) der sechsten Classe dem Geschlechte \(p=1\) an, womit sich das isolierte Auftreten \emph{eines} Integrals erster Gattung motiviert. In höheren Fällen erscheint also die Function \(s\) als Verallgemeinerung der Hauptfunction bei \(p=0\) (\(n=2\), 3, 4, 5) bez. des Integrals erster Gattung bei \(p=1\) (\(n=6\))\Fn{Wir haben uns bei diesen Verhältnissen um so lieber einen Augenblick aufgehalten, als den gerade ausgesprochenen Sätzen durchgehends eine allgemeine Bedeutung für beliebige Riemann'sche Flächen zukommt. Man vergleiche in diesem Betracht die Entwicklungen über die \(\eta\)-Function in der oft genannten Arbeit von \Name{Klein}: \emph{Neue Beiträge zur Riemann'schen Functionentheorie}, Math. Ann. Bd. 21 (1882). Im Verfolg dieser Verhältnisse findet man die gesamte Theorie der Modulfunctionen eingeordnet als Specialfall in die allgemeinere Theorie der Functionen mit linearen Transformationen in sich. Wir müssen betreffs der letzteren auf das soeben gegebene Citat, sowie auf die weiter unten (am Schlusse des vorliegenden Bandes) zu machenden ausführlicheren Mitteilungen verweisen. Dortselbst werden wir dann auch Gelegenheit finden, auf die wichtigen, hier in Betracht kommenden Forschungen \Name{Poincaré}'s Bezug zu nehmen.}.

\NFolio{I}{582}\SecHead{\SecMark{1-3-3-s3}{§ 3. Die Functionen der Fμ⁽J⁾ in Abhängigkeit von ω betrachtet}}{§ 3.}{Die Functionen der \(F_\mu^{(J)}\) in Abhängigkeit von \(\omega\) betrachtet.}
Zufolge der Entwicklungen der beiden voraufgehenden Kapitel existieren auf unserer vorgelegten, durchaus specificierten Riemann'schen Fläche \(F_\mu^{(J)}\) algebraische Functionen und deren Integrale. Unter den letzteren ziehen wir vorab nur diejenigen der ersten Gattung heran und nennen ein einzelnes solches Integral \(j\), während eine beliebige algebraische Function der Fläche durch \(z\) bezeichnet sei. Die Aufgabe, mit der wir uns hier beschäftigen wollen, ist die, dass wir \(z\) und \(j\) in ihrer Abhängigkeit von der gleichfalls zur \(F_\mu^{(J)}\) gehörenden Function \(\omega(J)\) in Discussion ziehen, wobei wir dann \(z\) und \(j\) des genaueren als \(z(\omega)\) und \(j(\omega)\) schreiben wollen. Um diese Aufgabe durchzuführen, stellen wir uns vorab die aus den voraufgehenden Entwicklungen ohne weiteres entspringenden Sätze zusammen: \emph{Die unendlich vielen Abbilder der zweckmässig zerschnittenen \(F_\mu^{(J)}\), die den unendlich vielen Zweigen der zur Fläche gehörenden Function \(\omega(J)\) entsprechen, gehen aus einem unter ihnen durch Ausübung derjenigen Substitutionen \(\omega'=v_k(\omega)\) hervor, welche unsere anfänglich vorgelegte \(\Gamma_\mu\) bilden.} Aber weiter: Ein geschlossener Weg innerhalb der \(\omega\)-Halbebene lässt sich stets ohne Zerreissen auf einen Punkt zusammenziehen. Bei der 1-\(\infty\)-deutigen Zuordnung der Fläche \(F_\mu\) zur \(\omega\)-Halbebene entspricht einem geschlossenen Wege der Halbebene notwendig ein derartiger geschlossener Weg der \(F_\mu\), der sich ebenfalls auf einen Punkt zusammenziehen lässt. Daher erhalten wir das Resultat: \emph{Ein eigentlicher Periodenweg der \(F_\mu^{(J)}\) giebt, wie wir ihn auch auf die \(\omega\)-Halbebene übertragen mögen, dortselbst stets einen Weg, der zwei bezüglich der \(\Gamma_\mu\) äquivalente aber nicht identische Punkte verbindet} (cf. \Go{de-f-I-346}{p. 346} u. f.).

Nunmehr ziehe man dasjenige Blatt der Riemann'schen Fläche \(F_\mu^{(J)}\) in Betracht, welches dem Ausgangsdreieck der \(\omega\)-Halbebene correspondiert. Den in jenem Blatte stattfindenden Wertcomplex \(z\), \(j\) übertrage man als Functionswerte \(z(\omega)\), \(j(\omega)\) in das Ausgangsdreieck und wolle von hieraus durch Fortsetzung die analytischen Functionen \NFolio{I}{583}\(z(\omega)\), \(j(\omega)\) herstellen; wir führen das unter nochmaligem Gebrauch der \(F_\mu^{(J)}\) etwa dadurch aus, dass wir von jenem Blatte der \(F_\mu^{(J)}\) aus über die Fläche hin irgend welche Wege beschreiben und dann immer die correspondierenden Wege des \(\omega\) einerseits, sowie die Werte von \(z\) und \(j\) andrerseits verfolgen. Wie wir die letztere Massnahme auch durchführen mögen, immer werden wir nur auf die positive \(\omega\)-Halbebene eingeschränkt bleiben, hier aber auch jeden Punkt durch zweckmässige Wege auf der Fläche \(F_\mu^{(J)}\) erreichen können. Daher als erstes Resultat: \emph{Unsere Functionen \(z(\omega)\), \(j(\omega)\) existieren nur innerhalb der positiven Halbebene und besitzen in der reellen \(\omega\)-Axe eine natürliche Grenze}\Fn{Vergleiche die bez. Erörterungen \Go{de-f-I-110}{p. 110} u. f., die wir hier nicht noch einmal wiederholen.}.

Möge man jetzt für irgend einen speciellen Punkt \(\omega_0\) der Halbebene im Verfolg der soeben in Aussicht genommenen analytischen Fortsetzungen als zugehörige Werte \(z_0\) und \(j_0\) gefunden haben, so beschreibe man von \(\omega_0\) aus innerhalb der Halbebene einen ganz beliebigen geschlossenen Weg nach \(\omega_0\) zurück. Dieser Weg giebt auf die Fläche \(F_\mu\) übertragen dort einen solchen geschlossenen Weg, der sich ohne Zerreissen auf einen Punkt zusammenziehen lässt. Haben wir daher am Schlusse unseres Weges in der Halbebene den Punkt \(\omega_0\) wieder erreicht, so sind \(z\) und \(j\) wieder in ihre anfänglichen Werte \(z_0\), \(j_0\) übergegangen. Dem einzelnen Punkte der Halbebene kommt sonach nur ein bestimmter Wert von \(z(\omega)\), sowie \(j(\omega)\) zu, oder in anderen Worten: \emph{Die Functionen \(z(\omega)\) und \(j(\omega)\) sind innerhalb des Bereiches, in welchem sie überhaupt existieren, eindeutige Functionen des Argumentes \(\omega\).}

Endlich benutzen wir den Umstand, dass sich ganz allgemein geschlossene Wege der Fläche in Wege zwischen relativ äquivalenten Punkten \(\omega\) der Halbebene auseinanderlegen, dass aber auch umgekehrt jeder Weg zwischen relativ äquivalenten Punkten \(\omega\) auf der Fläche \(F_\mu\) einen geschlossenen Weg ergiebt. Offenbar folgt das Resultat: \emph{Die Function \(z(\omega)\) behält unverändert ihren Wert bei, wenn man ihr Argument \(\omega\) vermöge einer zur \(\Gamma_\mu\) gehörenden Substitution \(v_k\) transformiert; \(j(\omega)\) nimmt demgegenüber eine der Substitution \(v_k\) eindeutig zugeordnete, aber von \(\omega\) unabhängige additive Constante \(c_k\) an}\Fn{Betreffs der Einführung der Functionen \(z(\omega)\) vergleiche man das zu Beginn des Kapitels gegebene Citat. Die \(j(\omega)\) sind explicit wohl zuerst in einem speciellen Falle von Hrn. \Name{Poincaré} in Betracht gezogen worden (cf. dessen Abhandlung \emph{Sur l'intégration algébrique des équations linéaires}, Comptes Rendus, Bd. 97, p. 1189, 1883). Die nähere Untersuchung der Functionen \(j(\omega)\) verdankt man jedoch Hrn. \Name{Hurwitz}; man sehe dessen Note: \emph{Zur Theorie der Modulargleichungen} Göttinger Nachrichten, 1883, sowie eine Reihe sich anschliessender glänzender Publicationen, in denen Hr. \Name{Hurwitz} die fraglichen Functionen von \(\omega\) auf später noch zu besprechende Probleme der Zahlentheorie in Anwendung bringt.}:
\[z(v_k(\omega))=z(\omega), \quad j(v_k(\omega))=j(\omega)+c_k. \tag{1}\]

\NFolio{I}{584}Wir wollen im folgenden Paragraphen die Eigenart der nun gewonnenen Functionen \(z(\omega)\) und \(j(\omega)\) noch näher charakterisieren, um sodann in \Go{de-1-3-3-s5}{§ 5} zu untersuchen, inwiefern wir vermittelst derselben eine \emph{Auflösung des functionentheoretischen Grundproblems} zu leisten vermögen. Vorab hängen wir hier im Anschluss an die Betrachtung am Ende des vorigen Paragraphen noch die folgende Überlegung an. Ist \(s\) wieder kurz die zur Classe \(n\) von \(\Gamma_\mu\) gehörende Function
\[s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right),\]
so bemerke man, dass zwischen der bezüglichen Dreiecksteilung \((2, 3, n)\) und der Fläche \(F_\mu\) eine 1-\(\infty\)-deutige Beziehung besteht, die derjenigen zwischen der Modulteilung und der Fläche \(F_\mu\) in allen wesentlichen Punkten gleicht. Insbesondere findet man durch eine ganz ähnliche Überlegung wie vorhin, \emph{dass die Functionen \(z\) und \(j\) der Fläche \(F_\mu^{(J)}\), in Abhängigkeit von \(s\) gedeutet, eindeutige Functionen dieses Argumentes sind, die aber nur in dem von der Teilung \((2, 3, n)\) bedeckten Bereiche existieren}\Fn{Ein entsprechender Satz für beliebige Riemann'sche Flächen wurde von \Name{Klein} Math. Ann. Bd. 21 p. 214 ausgesprochen.}.

Letzten Endes gedenke man auch noch der zwischen der Teilung \((2, 3, n)\) und der Modulteilung \Go{de-f-I-356}{p. 356} u. f. begründeten 1-\(\infty\)-deutigen Beziehung, wobei dem einzelnen Punkte \(s\) immer solche unendlich viele Punkte \(\omega\) entsprachen, welche mit einem unter ihnen bezüglich der zugehörigen \(\Gamma_{\{n\}}\) äquivalent waren. Wir bemerken jetzt nachträglich leicht: Indem wir \(s\) als Function von \(\omega\) betrachten, wird durch \(s(\omega)\) ein einzelnes Polygon der \(\Gamma_{\{n\}}\) gerade einfach auf den von der Teilung \((2, 3, n)\) bedeckten Bereich abgebildet; diese Function \(s(\omega)\) erweist sich dabei als eine eindeutige\Fn{Wir haben hier einen Specialfall des allgemeinen vermöge der Schlussweisen des Textes beweisbaren Satzes: Die \(s\)-Function \(s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right)\) ist eine eindeutige Function der anderen \(s\left(\frac{1}{\alpha_1\nu_1}, \frac{1}{\alpha_2\nu_2}, \frac{1}{\alpha_3\nu_3}; J\right)\), wobei die \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) irgend welche ganze Zahlen sein dürfen. Indem wir insbesondere \(\alpha_1=\alpha_2=\alpha_3=\infty\) wählen und noch statt \(J\) die Bezeichnung \(\lambda\) setzen, folgt: Jede beliebige \(s\)-Function unserer Art \(s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; \lambda\right)\) ist eindeutig in \(s(0, 0, 0; \lambda)\). Erteilen wir nunmehr dem \(\lambda\) wieder die Bedeutung von \Go{de-f-I-305}{p. 305} u. f., so ist \(s(0, 0, 0; \lambda)=\omega(\lambda)\), und also kommt das Resultat: \emph{Jede Function:} \[s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; \lambda\right)\] \emph{ist eine eindeutige Function von \(\omega\).} Man vergleiche hierzu \Name{Klein} Math. Ann. Bd. 14 p. 159, unten, und „Ikos.“ p. 131, sowie die Arbeit von \Name{Papperitz}: \emph{Über die Darstellung der hypergeometrischen Transcendenten durch eindeutige Functionen}, Math. Ann. Bd. 34 (1888). In noch wesentlich allgemeinerer Form tritt das hiermit zur Sprache gekommene Princip der Eindeutigkeit bei \Name{Poincaré} auf.}, nur in der positiven \NFolio{I}{585}\(\omega\)-Halbebene existierende Function von \(\omega\), die in allen bezüglich der Gruppe \(\Gamma_{\{n\}}\) äquivalenten Punkten denselben Wert annimmt. Umgekehrt wird der oft genannte Bereich der \(s\)-Ebene durch die unendlich vielen Zweige der vieldeutigen Function \(\omega(s)\) auf die unendlich vielen Polygone der \(\Gamma_{\{n\}}\) abgebildet, welche in wohlbekannter Weise die positive \(\omega\)-Halbebene lückenlos und einfach bedecken. --- Wir brauchen übrigens auf diese die \(s\)-Functionen betreffende Sätze weiterhin nicht mehr zurückzukommen.

\SecHead{\SecMark{1-3-3-s4}{§ 4. Charakter der z(ω), j(ω), als der für die Γμ gesuchten Modulfunctionen}}{§ 4.}{Charakter der \(z(\omega)\), \(j(\omega)\), als der für die \(\Gamma_\mu\) gesuchten Modulfunctionen.}
Indem wir zu den soeben gewonnenen Functionen \(z(\omega)\) und \(j(\omega)\) zurückkehren, soll es sich namentlich darum handeln, den Charakter derselben insoweit anzugeben, dass diese Functionen dadurch völlig bestimmt sind. Möge etwa, um vorerst von \(z(\omega)\) allein zu handeln, das ursprüngliche \(z\) auf der \(\mu\)-blättrigen Riemann'schen Fläche \(F_\mu^{(J)}\) eine \(m\)-wertige algebraische Function sein. Wenn wir alsdann \(F_\mu^{(J)}\) in irgend einer Weise auf ein zur anfänglich ausgewählten \(\Gamma_\mu\) gehörendes Polygon \(F_\mu^{(\omega)}\) der \(\omega\)-Halbebene ausbreiten, so werden wir von der einzelnen Function \(z(\omega)\) neben dem bereits im vorigen Paragraphen für dieselbe erkannten Charakter vor allem den Satz auszusprechen haben, \emph{dass sie innerhalb des Polygons \(F_\mu^{(\omega)}\) nirgends einen wesentlich singulären Punkt besitzt, vielmehr jeden complexen Wert gerade \(m\) Male annimmt}\Fn{Man kann dies auch dahin aussprechen, dass die Function \(z(\omega)\) „innerhalb des Polygons \(F_\mu^{(\omega)}\)“ den Charakter einer rationalen Function besitzen soll.}.

Hierbei ist vorerst noch der näheren Erläuterung bedürftig, was es heisst, \(z(\omega)\) zeige „innerhalb des Polygons“ das gerade ausgesprochene Verhalten; wir müssen zu dem Ende auf die Riemann'sche Fläche \(F_\mu^{(J)}\) selbst zurückgreifen, sowie auf das Verhalten ihrer algebraischen Functionen d. i., ausführlich gesprochen, der zu ihr gehörenden eindeutigen Functionen ohne wesentlich singuläre Punkte. Ist in einem bei \(J_0\) gelegenen Punkte der Fläche \(z_0\) der Wert des gerade betrachteten \(z\), so besitzen wir nach unseren früheren ausführlichen Darlegungen \NFolio{I}{586}(\Go{de-f-I-497}{p. 497} u. f.) für die Umgebung des fraglichen Punktes \(J_0\) eine Darstellung unserer Function:
\[z-z_0=a_1(J-J_0)+a_2(J-J_0)^2+\cdots, \tag{1}\]
wobei wir noch kurz an die besondere Bedeutung von \((z-z_0)\) bez. \((J-J_0)\) bei besonderen Lagen von \(z_0\) und \(J_0\) erinnern wollen (cf. \Go{de-f-I-497}{p. 497}): Es sollte \((z-z_0)\) für \(z_0=\infty\) nichts anderes als \(\frac{1}{z}\) bedeuten, was entsprechend auch für \(J\) gilt, während überdies \((J-J_0)\) die Bedeutung \(\sqrt[\nu]{J-J_0}\) haben soll, falls der betrachtete Punkt bei \(J_0\) ein Verzweigungspunkt mit \(\nu\) dortselbst cyclisch zusammenhängenden Blättern ist. Zeigt nunmehr das erste in (1) thatsächlich auftretende Glied den Exponenten \(n\), so haben wir bekanntlich zu sagen, es nehme \(z\) an der betreffenden Stelle \(n\)-fach den Wert \(z_0\) an. Bei der ausführlich geschilderten Beziehung der Fläche \(F_\mu^{(J)}\) auf die \(\omega\)-Halbebene entspringen jetzt aus diesen nochmals in Erinnerung gebrachten Sätzen des vorletzten Kapitels ohne weiteres die nachfolgenden Resultate:

Ist \(\omega_0\) \emph{ein beliebiger Punkt im Innern} der positiven Halbebene, so besitze \(z\) dortselbst den ganz bestimmten Wert \(z_0\). Es existiert alsdann für die Umgebung von \(\omega_0\) eine Darstellung
\[z-z_0=\alpha_1(\omega-\omega_0)+\alpha_2(\omega-\omega_0)^2+\cdots \tag{2}\]
für \((z-z_0)\) nach ansteigenden Potenzen von \((\omega-\omega_0)\). Ist \(\omega_0\) von einer Ecke der Modulteilung verschieden, und trägt das niederste in (2) wirklich eintretende Glied den Exponenten \(n\), so sagen wir wieder, \emph{es werde \(z\) an jener Stelle \(n\)-fach gleich \(z_0\)}, und zwar gilt dieser Satz, mögen wir nun das Verhalten von \(z\) allgemein in der Halbebene \(\omega\) oder auch sogleich innerhalb des Polygones \(F_\mu^{(\omega)}\) abschätzen.

Die Betrachtung ist aber auf das Polygon \(F_\mu^{(\omega)}\) einzuschränken, sobald der betrachtete Punkt \(\omega_0\) \emph{eine Ecke der Modulteilung} ist; denn diese entsprechen den Verzweigungspunkten der \(F_\mu^{(J)}\).

Sei erstlich \(\omega_0\) \emph{ein mit \(\omega=i\) äquivalenter Punkt}, so haben wir die Fallunterscheidung zu machen, ob der betreffende Punkt der geschlossenen Fläche \(F_\mu\) von vier oder zwei Elementardreiecken umlagert ist. Im ersteren Falle bleibt die soeben im Anschluss an (2) für ausserhalb der Ecken gelegene beliebige Punkte \(\omega_0\) ausgesprochene Regel bestehen; im letzteren Falle (wo \((J-J_0)\) in erster Linie mit \((\omega-\omega_0)^2\) proportional ist) haben wir jedoch an Stelle von (2) die Entwicklung
\[z-z_0=\alpha_1(\omega-\omega_0)^2+\alpha_2(\omega-\omega_0)^4+\cdots; \tag{3}\]
und hier müssen wir nun offenbar sagen, \emph{es nehme \(z\) an der fraglichen} \NFolio{I}{587}\emph{Stelle \(\omega_0\) den Wert \(z_0\) „innerhalb des Polygons“ \(n\)-fach an, wenn der erste in \((3)\) wirklich auftretende Exponent \(2n\) ist.} Eine völlig analoge Bemerkung gilt ersichtlich für die mit \(\omega=\varrho\) äquivalenten Ecken der Modulteilung; wir unterlassen, dieselbe noch besonders auszusprechen.

Eine besondere Betrachtung erfordern nun noch \emph{die Spitzen, mit denen unser Polygon \(F_\mu^{(\omega)}\) die reelle Axe erreicht.} Um in einer einzelnen unter ihnen den Wert von \(z(\omega)\) festzustellen, werden wir uns derselben durchaus innerhalb des Polygons annähern. Im übrigen aber brauchen wir nur daran zu erinnern, dass \(J-J_0\) an fraglicher Stelle die Bedeutung \(J^{-\frac{1}{\nu}}\) hat (wenn \(2\nu\) die Anzahl der die betreffende Stelle der geschlossenen Fläche \(F_\mu\) umgebenden Dreiecke ist), und dass \(J^{-1}\) dortselbst in erster Annäherung mit
\[r'=e^{2\pi i\frac{+\delta\omega-\beta}{-\gamma\omega+\alpha}}\]
proportional ausfällt (cf. Formel (1) \Go{de-f-I-578}{p. 578}), unter \(\omega_0=\frac{\alpha}{\gamma}\) den Wert von \(\omega\) für die in Rede stehende Spitze verstanden. In dieser Entwicklungsgrösse \(r'\) haben wir nun sofort für \(z\) die Darstellung:
\[z(\omega)-z_0=\alpha_1r'^{\frac{1}{\nu}}+\alpha_2r'^{\frac{2}{\nu}}+\alpha_3r'^{\frac{3}{\nu}}+\cdots \tag{4}\]
und werden jetzt den Satz aufzustellen haben: \emph{\(z(\omega)\) wird innerhalb des Polygons \(F_\mu^{(\omega)}\) in der fraglichen Spitze bei \(\omega_0=\frac{\alpha}{\gamma}\) den Wert \(z_0\) \(n\)-fach annehmen, wenn der erste in \((4)\) wirklich auftretende Exponent \(\frac{n}{\nu}\) ist.} Setzen wir in (4) noch \(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) statt \(\omega\) ein, so geht \(r'\) direct in unsere Entwicklungsgrösse \(r\) über (cf. (4) \Go{de-f-I-146}{p. 146}). Die Darstellung (4) ergiebt dabei:
\[z\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)-z_0=\alpha_1r^{\frac{1}{\nu}}+\alpha_2r^{\frac{2}{\nu}}+\alpha_3r^{\frac{3}{\nu}}+\cdots, \tag{5}\]
und wir haben nun einfach bei \(\omega=i\infty\) zu untersuchen, um das Verhalten von \(z\left(\frac{\alpha}{\gamma}\right)\) in Erfahrung zu bringen. Bei späteren Anwendungen wird die so ermöglichte Einschränkung der Untersuchung auf die Spitze \(\omega=i\infty\) gelegentlich eine Erleichterung der Rechnung herbeiführen.

Jetzt heisst unsere am Eingang des Paragraphen formulierte Behauptung, \(z(\omega)\) habe „innerhalb des Polygons“ keinen singulären Punkt, offenbar nichts anderes, \emph{als dass \(z(\omega)\) allenthalben Entwicklungen vom Typus \((2)\), bez. \((3)\) und \((4)\) zulasse.} Im übrigen aber fassen wir die \NFolio{I}{588}Haupteigenschaften von \(z(\omega)\) noch einmal in folgender Weise zusammen: \emph{\(z(\omega)\) ist eine nur in der positiven Halbebene existierende eindeutige analytische Function von \(\omega\), die unverändert bleibt, wenn man das Argument \(\omega\) durch irgend eine zur \(\Gamma_\mu\) gehörende Substitution \(v_k\) transformiert, die also in relativ äquivalenten Stellen der verschiedenen Polygone \(F_\mu^{(\omega)}\) stets denselben Wert hat; die Function \(z(\omega)\) nimmt überdies einen beliebigen Einzelwert, z. B. den Wert \(\infty\), in dem soeben erläuterten Sinne innerhalb eines einzelnen Polygons der \(\Gamma_\mu\) insgesamt jeweils \(m\) Male an, wobei \(m\) eine zunächst nicht näher bestimmte ganze Zahl ist.} Setzen wir vor allem hinzu, \emph{dass die Function \(z(\omega)\) durch ihre somit aufgezählten Eigenschaften als definiert anzusehen ist,} was ohne weiteres aus den bezüglichen Sätzen über die algebraischen Functionen der \(F_\mu^{(J)}\) entspringt.

Man wird lange erkannt haben, dass wir in den \(z(\omega)\) gerade derartige Functionen gewonnen haben, wie sie uns unser functionentheoretisches Grundproblem (cf. \Go{de-f-I-141}{p. 141} u. f.) für die \(\Gamma_\mu\) zu finden aufgab. Wollen wir in der That neben den damals postulierten Eigenschaften der elliptischen Modulfunctionen jetzt noch die Forderung hinzusetzen, dass sie in Bezug auf Entwickelbarkeit in Potenzreihen (2), (3), (4) den Charakter unserer \(z(\omega)\) teilen sollen, so entspringt nun ohne weiteres der \emph{Fundamentalsatz: \Sp{Für jede Untergruppe} \(\Gamma_\mu\) \Sp{von endlichem Index existieren zugehörige elliptische Modulfunctionen, nämlich die von uns gewonnenen} \(z(\omega)\); \Sp{andere als diese aber giebt es nicht.}} Indem wir sonach in allgemeinem Ansatze das functionentheoretische Grundproblem vermöge der Riemann'schen Theorie haben lösen können, werden wir nun sogleich weiter zu betrachten haben, wie sich die gewonnene Lösung ins einzelne ausgestaltet. Vorab gedenken wir aber erst noch der Functionen \(j(\omega)\), da wir auch diese späterhin mannigfaltig zu gebrauchen haben.

Indem wir auch \(j(\omega)\) als eine zur \(\Gamma_\mu\) gehörende elliptische Modulfunction bezeichnen, bleiben wir freilich nicht direct im ursprünglichen Rahmen unseres functionentheoretischen Grundproblems, und es erscheint demnach zweckmässig, in Anlehnung an die Verhältnisse auf der Fläche \(F_\mu^{(J)}\) \(j(\omega)\) als eine „\emph{transcendente}“ Modulfunction der \(\Gamma_\mu\) zu bezeichnen, während wir demgegenüber \(z(\omega)\) eine „\emph{algebraische}“ Modulfunction der \(\Gamma_\mu\) nennen werden. Die für die Beurteilung von \(z(\omega)\) im einzelnen Punkte des Polygons gegebenen Regeln finden ohne weiteres auch auf \(j(\omega)\) ihre Anwendung, wo wir dann bemerken werden, dass \(j(\omega)\) innerhalb des Polygons allenthalben endlich und stetig ist. Mögen etwa \(j_1(\omega)\), \(j_2(\omega)\), \(\cdots\), \(j_p(\omega)\) einem System linear-unabhängiger Integrale erster Gattung der \(F_\mu^{(J)}\) entsprechen, so merken wir uns für spätere \NFolio{I}{589}Anwendung vor allem noch den sofort ersichtlichen Satz\Fn{Den Beweis desselben führt man wieder ohne weiteres durch Rückgang auf die Riemann'sche Fläche \(F_\mu^{(J)}\).}: \emph{Ist \(j(\omega)\) eine eindeutige Function von \(\omega\), welche gegenüber der einzelnen Substitution der \(\Gamma_\mu\), allgemein zu reden, eine additive Constante annimmt, welche überdies im Polygon der \(\Gamma_\mu\) keinen wesentlich singulären Punkt besitzt und dortselbst \Sp{überall endlich} ist, so ist \(j(\omega)\) in der Form darstellbar:}
\[j(\omega)=c_0+c_1j_1(\omega)+c_2j_2(\omega)+\cdots+c_pj_p(\omega). \tag{6}\]

\SecHead{\SecMark{1-3-3-s5}{§ 5. Die vollen Modulsysteme der Untergruppen Γμ und die zugehörigen algebraischen Resolventen der Modulgleichung}}{§ 5.}{Die vollen Modulsysteme der Untergruppen \(\Gamma_\mu\) und die zugehörigen algebraischen Resolventen der Modulgleichung.}
Für eine beliebig vorgelegte Untergruppe \(\Gamma_\mu\) von endlichem Index haben wir soeben die Existenz und Eigenart zugehöriger (algebraischer) Modulfunctionen erkannt und werden nun weiter zu überlegen haben, wie sich vermöge derselben die Auflösung des functionentheoretischen Grundproblems in seinem Gesamtumfange (cf. \Go{de-f-I-142}{p. 142}) gestaltet.

Zu einer erschöpfenden Behandlung der zur vorgegebenen \(\Gamma_\mu\) gehörigen Functionen \(z(\omega)\) wird vornehmlich auch gehören, dass wir analytische Darstellungen derselben explicite kennen lernen. Hierzu sind in den Formeln (2) bis (5) des vorigen Paragraphen die erforderlichen Ansätze enthalten. Die weitere Durchbildung derselben müssen wir aber selbstverständlich bis an eine Stelle verschieben, wo wir specielle Einzelbeispiele von Modulfunctionen wirklich besitzen. Wir kommen demgemäss erst in einem späteren Abschnitte auf die hiermit beregte Frage wieder zurück, wo wir dann insbesondere die in (5) \Go{de-f-I-587}{p. 587} angesetzte Entwicklung für unsere bis dahin gewonnenen Modulfunctionen zu realisieren haben werden.

Hier wenden wir uns vielmehr sogleich der anderen Seite unseres Problems zu, dass wir nämlich den algebraischen Zusammenhang der zur \(\Gamma_\mu\) gehörenden Modulfunctionen teils unter sich, vor allem aber mit \(J(\omega)\) erforschen sollen: Gerade auf diesem Wege werden wir ja zu unserem Ziele, Resolventen der Modulgleichung aufzustellen, vordringen. Bemerke man nun vor allen Dingen den aus den voraufgehenden Entwicklungen ohne weiteres entspringenden Hauptsatz: \emph{Zwischen den zur \(\Gamma_\mu\) gehörenden (algebraischen) Modulfunctionen bestehen diejenigen algebraischen Relationen, welche zwischen den bezüglichen algebraischen Functionen der zugehörigen \(F_\mu^{(J)}\) in Geltung sind.} Wir haben also mit Rücksicht auf die hier zur Verwendung kommenden Sätze des vorigen Kapitels den nachfolgenden auf alle Untergruppen \(\Gamma_\mu\) von endlichem \NFolio{I}{590}Index passenden Ansatz: \emph{Unter den zur \(\Gamma_\mu\) gehörenden Modulfunctionen lässt sich eine etwa \(m\)-wertige \(z(\omega)\) derart auswählen, dass ein einzelnes System zusammengehöriger Werte \(z(\omega)\), \(J(\omega)\), allgemein zu reden, immer nur in einem Punkte des Polygons \(F_\mu^{(\omega)}\) der \(\Gamma_\mu\) eintritt. Diese Function \(z(\omega)\) ist alsdann mit \(J\) durch eine irreducibele algebraische Relation}
\[f(z, J)=0 \tag{1}\]
\emph{verbunden, in welcher \(z\) auf den \(\mu^{\text{ten}}\), \(J\) aber auf den \(m^{\text{ten}}\) Grad ansteigt. Jeder zur \(\Gamma_\mu\) gehörende Modul}\Fn{Wir gebrauchen diesen kürzeren Ausdruck „Modul“ hinfort häufig für Modulfunction; auch schon \Go{de-f-I-26}{p. 26} kam derselbe zur Verwendung.} \emph{\(z'(\omega)\) ist alsdann rational in \(z\) und \(J\) darstellbar:}
\[z'=R(z, J), \tag{2}\]
\emph{und wir benennen in diesem Sinne \(z\) und \(J\) als ein volles Modulsystem der \(\Gamma_\mu\). Hierbei haben wir nun in \((1)\) direct die zur \(\Gamma_\mu\) gehörende algebraische Resolvente der Modulgleichung vor uns.}

Anschliessend hieran werden wir jetzt umgekehrt auf Grund des Verzweigungssatzes (cf. \Go{de-f-I-577}{p. 577}) die Gesamtmannigfaltigkeit der algebraischen Resolventen der Modulgleichung ohne weiteres charakterisieren können. Möge nämlich in \(f(z, J)=0\) irgend eine algebraische Relation zwischen den Variabelen \(z\) und \(J\) vorliegen, die von sich aus zu einer \(\mu\)-blättrigen Riemann'schen Fläche \(F_\mu^{(J)}\) über der \(J\)-Ebene hinleite, welche den Anforderungen des Verzweigungssatzes genüge: \emph{Alsdann kann man \(z\) auf \(\mu\) verschiedene Arten als Function von \(\omega\) deuten, je nach dem Blatte der \(\mu\)-blättrigen Fläche, welches man gerade dem Ausgangsdreieck der Modulteilung zuweist; alle diese \(\mu\) Functionen sind eindeutig von \(\omega\) abhängig und gehören als algebraische Modulfunctionen zu den durch jene Fläche \(F_\mu^{(J)}\) definierten gleichberechtigten Untergruppen \(\Gamma_\mu\).} Auf Grund früherer Sätze folgt noch leicht: \emph{Ist \(z(\omega)\) eine unserer in Rede stehenden Functionen, und gehört die besondere Untergruppe \(\Gamma_\mu\) zu derselben, so sind die zusammengehörigen \(\mu\) Functionen durch}
\[z(\omega), \quad z(V_1(\omega)), \quad z(V_2(\omega)), \quad \cdots, \quad z(V_{\mu-1}(\omega)) \tag{3}\]
\emph{dargestellt, unter \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) ein Repräsentantensystem der \(\Gamma_\mu\) verstanden} (vergl. auch unten \Go{de-1-3-3-s8}{§ 8}, \Go{de-f-I-599}{p. 599} u. f.).

Die nun gegebenen Entwicklungen gelten ohne Ausnahme für jede Untergruppe von endlichem Index. Inzwischen besitzen wir vom vorigen Kapitel her alle Mittel, den besonderen Artunterschieden der Untergruppen \(\Gamma_\mu\) noch in ausgedehnterer Weise gerecht zu werden.

\NFolio{I}{591}Möge nämlich erstlich eine \(\Gamma_\mu\) des Geschlechtes \(p=0\) vorliegen, so werden wir insbesondere die Hauptfunctionen der \(F_\mu^{(J)}\) heranziehen. Einer particulär gewählten entspreche die Modulfunction \(\tau(\omega)\), die wir nun fortan als \emph{einen zur \(\Gamma_\mu\) gehörenden Hauptmodul} bezeichnen wollen. Mit \(\tau\) sind dann auch sämtliche Grössen
\[\tau'=\frac{a\tau+b}{c\tau+d}, \quad ad-bc\gtrless 0 \tag{4}\]
Hauptmoduln der \(\Gamma_\mu\), und wir gewinnen solchergestalt deren Gesamtheit; einen beliebigen unter ihnen werden wir dadurch fixieren, dass wir für denselben in drei getrennten Punkten des Polygons \(F_\mu^{(\omega)}\) drei verschiedene Werte nach Willkür vorschreiben (vergl. hier überall \Go{de-f-I-535}{p. 535}). In \(\tau(\omega)\) besitzen wir nun direct eine Modulfunction, \emph{die das Polygon \(F_\mu^{(\omega)}\) der \(\Gamma_\mu\) conform auf die einfach bedeckte \(\tau\)-Ebene abbildet}\Fn{Beispiele hierzu folgen weiter unten in grosser Zahl.}; und wir sprechen hier noch besonders den Satz aus: \emph{Zwei Punkte der Halbebene \(\omega\), die den nämlichen Wert unseres Hauptmoduls \(\tau(\omega)\) tragen, sind bezüglich der \(\Gamma_\mu\) äquivalent.}

Möge ferner \(\Gamma_\mu\) dem elliptischen oder hyperelliptischen Falle angehören, so werden wir zweckmässig eine zweiwertige Function \(z_1(\omega)\) mit einer dreiwertigen \(z_2(\omega)\), bez. eine zweiwertige \(z_1(\omega)\) mit einer \((2p+2)\)-wertigen Function \(z_2(\omega)\) zusammenstellen, indem wir uns dabei direct an die früheren Entwicklungen über diese Fälle anlehnen. Solche zwei Moduln sind dann stets zur rationalen Darstellung der übrigen zur \(\Gamma_\mu\) gehörenden ausreichend: \emph{sie bilden ein volles Modulsystem.}

Im allgemeinen Falle des Geschlechtes \(p\) werden wir dagegen etwa \(p\) linear-unabhängige Grössen
\[\varphi_1(\omega)=\frac{dj_1}{dJ}, \quad \varphi_2(\omega)=\frac{dj_2}{dJ}, \quad \cdots, \quad \varphi_p(\omega)=\frac{dj_p}{dJ} \tag{5}\]
zu einem vollen Modulsystem zusammenstellen, die \(j\) dabei im Sinne des vorigen Paragraphen gebraucht. Um hier unseren Ansatz noch ein wenig weiter auszuspinnen, legen wir für eine \(\Gamma_\mu\) mit \(p>0\) ganz allgemein die \(\nu\) zugehörigen Moduln
\[z_0(\omega), \quad z_1(\omega), \quad \cdots, \quad z_{\nu-1}(\omega) \tag{6}\]
als volles Modulsystem zu Grunde. Diese Moduln setzen wir dann in bekannter Weise als Coordinaten eines Raumes \(R_\nu\) an \emph{und finden solchergestalt das Polygon der \(\Gamma_\mu\) vermöge \((6)\) wechselweise eindeutig auf eine diesem Raume angehörende algebraische Curve \(C_m\) bezogen.} Diese letztere \(C_m\) könnten wir dann algebraisch darstellen durch die zwischen den \NFolio{I}{592}Moduln (6) bestehenden algebraischen Relationen, wie denn überhaupt alle bezüglichen Sätze aus der letzten Hälfte des vorigen Kapitels ohne weiteres Anwendung gestatten.

Den hiermit dargelegten besonderen Moduln entsprechen auf der anderen Seite wieder besondere Gestalten für die algebraischen Resolventen der Modulgleichung, die wir nunmehr noch allgemein in die Discussion ziehen wollen.

Sei zuerst die gegebene Untergruppe \(\Gamma_\mu\) vom Geschlechte \(p=0\) und \(\tau(\omega)\) ein zugehöriger Hauptmodul; alsdann ist \(J\) als eine zur \(\Gamma_\mu\) gehörende \(\mu\)-wertige Modulfunction selbst eine rationale Function \(\mu^{\text{ten}}\) Grades von \(\tau\): \(J=\frac{\Phi(\tau)}{\mathsf{X}(\tau)}\), wobei also \(\Phi\) und \(\mathsf{X}\) ganze Functionen \(\mu^{\text{ten}}\) Grades von \(\tau\) sein sollen. Weiter bezeichnen wir noch \((\Phi-\mathsf{X})\) kurz durch \(\Psi\) und haben dann als typische Form für die gesuchte Resolvente:
\[J:J-1:1=\Phi(\tau):\Psi(\tau):\mathsf{X}(\tau), \tag{7}\]
an welcher Gestalt wir weiterhin immer festhalten wollen\Fn{Die fragliche Gestalt der Resolventen kam schon in Abschnitt I ausgiebig zur Verwendung; man vergl. z. B. \Go{de-f-I-104}{p. 104} u. f.}.

Entsprechend können wir auch bei einer \(\Gamma_\mu\) mit \(p>0\) verfahren. Hier werden wir uns zuvörderst die Darstellung von \(J\) in der Gestalt
\[J:J-1:1=\Phi(z_0, z_1, \cdots):\Psi(z_0, z_1, \cdots):\mathsf{X}(z_0, z_1, \cdots) \tag{8}\]
verschaffen, müssen dann aber, um den Gesamtausdruck der bezüglichen Resolvente \(\mu^{\text{ten}}\) Grades zu gewinnen, zu dieser Gleichung (8) noch die zwischen den Moduln \(z\) bestehenden algebraischen Relationen hinzusetzen. Hier besteht dann gegenüber den Resolventen (1) und (7) nur insofern ein durchaus unwesentlicher Unterschied, dass als Wurzel der Resolvente nicht eine einzelne Grösse (wie \(z\) in (2\Sic{k104}) und \(\tau\) in (7)) auftritt, sondern vielmehr das einzelne System zusammengehöriger Werte der \(\nu\) Grössen \(z_0\), \(z_1\), \(\cdots\), \(z_{\nu-1}\).

Ehe wir übrigens daran gehen, alle diese allgemeinen Erörterungen durch besondere Beispiele zu illustrieren, müssen wir noch den hier in Betracht kommenden Gesichtspunkten der Galois'schen Gleichungstheorie ausgedehnter gerecht werden. Es soll sich hierbei in erster Linie darum handeln, die uns von gruppentheoretischer Seite her wohlbekannten Fälle symmetrischer, gleichberechtigter und ausgezeichneter Untergruppen \(\Gamma_\mu\) in ihrer functionentheoretischen Eigenart noch weiter zu verfolgen.

\NFolio{I}{593}\SecHead{\SecMark{1-3-3-s6}{§ 6. Allgemeine Erörterung über die symmetrischen Untergruppen}}{§ 6.}{Allgemeine Erörterung über die symmetrischen Untergruppen.}
Die soeben in Aussicht genommene besondere Discussion eröffnen wir mit der Betrachtung desjenigen Falles, dass eine gerade vorliegende Untergruppe \(\Gamma_\mu\) mit einer in der erweiterten Modulgruppe \(\overline{\Gamma}\) enthaltenen Spiegelung \(\overline{V}\) vertauschbar ist. Wie wir früher sahen (cf. \Go{de-f-I-336}{p. 336} u. f.), gestattet alsdann die geschlossene Riemann'sche Fläche \(F_\mu\) eine der Spiegelung \(\overline{V}\) entsprechende symmetrische Umformung in sich, bei welcher eine oder mehrere auf der Fläche verlaufende Symmetrielinien Punkt für Punkt sich selbst zugeordnet waren. In Anlehnung an eine auch sonst übliche Bezeichnungsweise (vergl. das Citat \Go{de-f-I-337}{p. 337}) benannten wir in diesem Falle die geschlossene Fläche \(F_\mu\) als eine symmetrische. Sehen wir zu, welche besonderen Folgerungen wir für die Moduln unserer \(\Gamma_\mu\) unter diesen Umständen zu ziehen vermögen. Dabei wollen wir den einzelnen Punkt der Fläche \(F_\mu\) kurz durch den Wert \(\omega\) charakterisieren, der im bezüglichen Punkte des ursprünglichen Polygons \(F_\mu^{(\omega)}\) stattfindet. Es hat dies den Vorteil, dass wir dann je zwei bei der symmetrischen Umformung der \(F_\mu\) in einander übergehende Punkte kurz durch \(\omega\) und \(\overline{V}(\omega)\) bezeichnen können.

Jetzt besitzen wir in \(J(\omega)\) eine zur Riemann'schen Fläche \(F_\mu\) gehörende \(\mu\)-wertige algebraische Function, welche auf jeder zu \(\overline{V}\) gehörenden Symmetrielinie überall \emph{reelle} Werte aufweist; denn in der That entspringt jede solche Symmetrielinie von \(F_\mu\) aus Kreisen der Modulteilung, auf welchen letzteren \(J(\omega)\) durchgehends reelle Werte hat. Hier ist nun ein erster wichtiger Satz, \emph{dass wir überhaupt von jeder algebraischen Function \(z\) der \(F_\mu\) aus ohne Mühe eine gleichfalls zur \(F_\mu\) gehörende algebraische Function \(z'\) bilden können, die ihrerseits wie \(J\) in jedem Punkte der in Rede stehenden Symmetrielinien einen reellen Wert besitzt.} Die vorgelegte Function habe nämlich in irgend zwei einander symmetrischen Punkten der \(F_\mu\) die Werte \(z(\omega)\) und \(z(\overline{V}(\omega))\). Denken wir uns alsdann den Functionswert \(z(\overline{V}(\omega))\) vom Punkte \(\overline{V}(\omega)\), wo er stattfindet, nach \(\omega\) selbst hinübergetragen, d. h. fassen wir \(z(\overline{V}(\omega))\) als von \(\omega\) abhängig auf, so werden diese Werte \(z(\overline{V}(\omega))\) (zufolge der Differentialrelationen (1) \Go{de-f-I-505}{p. 505}) freilich nicht direct eine zur \(F_\mu\) gehörende algebraische Function constituieren. Aber wir brauchen ersichtlich nur an Stelle von \(z(V(\omega))\)\Sic{k105} seinen conjugiert complexen Wert \(\bar{z}(\overline{V}(\omega))\) zu setzen, um in den nun in den Punkten \(\omega\) der Fläche aufgepflanzten Werten \(\bar{z}(\overline{V}(\omega))\) wieder den Wertcomplex einer zur Fläche gehörenden algebraischen Function zu besitzen. Bilde man nunmehr durch Addition
\NFolio{I}{594}\[z'(\omega)=z(\omega)+\bar{z}(\overline{V}(\omega)), \tag{1}\]
so genügt die hiermit gewonnene algebraische Function \(z'\) der \(F_\mu\) der Gleichung
\[z'(\overline{V}(\omega))=\bar{z}'(\omega). \tag{2}\]
\emph{Die Function \(z'\) nimmt sonach in je zwei symmetrischen Punkten der Fläche \(F_\mu\) conjugiert complexe Werte an und ist demgemäss in jedem auf einer Symmetrielinie selbst gelegenen Punkte reell.}

Unsere gerade durchgeführte Betrachtung kann dadurch illusorisch werden, dass \(z'\) nicht eigentlich eine Function der \(F_\mu\) ist, sondern vielmehr mit einer Constanten identisch wird. Sollte dies eintreten, so wird jedenfalls der Wert dieser Constanten, die wir \(2c\) nennen wollen, ein reeller sein, da Formel (2) sowie der daran geknüpfte Satz in Gültigkeit bleibt. In diesem Falle wird sich Gleichung (1) in die nachfolgende umsetzen lassen:
\[iz(\omega)-ic=-i\bar{z}(\overline{V}(\omega))+ic.\]
Es entspringt also jetzt in
\[z'(\omega)=iz(\omega)-ic\]
eine sicher nicht mit einer Constanten identische algebraische Function der \(F_\mu\), die (2) befriedigt und auf den Symmetrielinien von \(\overline{V}\) durchweg reelle Zahlwerte annimmt. Hiermit ist die Herstellung einer gewünschten algebraischen Function von \(z\) aus in allen Fällen geleistet.

Mit Unterdrückung des oberen Index sei jetzt \(z\) irgend eine algebraische Function der \(F_\mu\) von der Art, dass sie in den symmetrischen Punkten conjugiert complexe Werte annimmt und deshalb auf den Symmetrielinien durchweg reell ist. Die Unstetigkeitspunkte von \(z\) werden offenbar auf der Fläche \(F_\mu\) in symmetrischer Weise gelagert sein, sie genügen aber überdies in Ansehung ihrer Anzahl und Lage nur noch den überhaupt durch die Eigenart der Riemann'schen Fläche \(F_\mu\) für sie vorgeschriebenen Bedingungen. Da folgert man denn ohne Mühe, dass sich die gedachte Function \(z\) stets noch so auswählen lässt, dass dieselbe im Verein mit \(J\) zur rationalen Darstellung aller übrigen algebraischen Functionen der \(F_\mu\) ausreicht, dass also die entsprechenden Moduln \(z(\omega)\), \(J(\omega)\) ein volles Modulsystem der \(\Gamma_\mu\) abgeben. Hier wird nun offenbar die zwischen \(z\) und \(J\) bestehende irreducibele Relation
\[f(z, J)=0 \tag{3}\]
den unendlich vielen Punkten der oft genannten Symmetrielinien entsprechend durch unendlich viele Systeme reeller Werte \(z\), \(J\) befriedigt werden. Es entspringt daraus als zweites Resultat: \emph{Die zwischen \(z\) und \(J\) bestehende algebraische Gleichung \((3)\) wird im gegenwärtigen Falle lauter} \NFolio{I}{595}\emph{\Sp{reelle} Coefficienten besitzen; zugleich werden sich alle übrigen Moduln der \(\Gamma_\mu\), die der Bedingung \((2)\) genügen, in \(z\) und \(J\) rational mit durchgehends \Sp{reellen} Coefficienten darstellen lassen.}

Die hiermit durchgeführte Massnahme beansprucht übrigens eine ganz allgemein gültige Bedeutung für die symmetrischen Riemann'schen Flächen überhaupt, wie wir nebenher noch anführen wollen\Fn{Vergl. die bezüglichen \Go{de-f-I-337}{p. 337} gegebenen Citate.}. Wir konnten uns soeben im Hinblick auf die künftige Verwendung mit der ausführlichen Betrachtung derjenigen symmetrischen Umformungen von \(F_\mu\) begnügen, welche den in der erweiterten Modulgruppe \(\overline{\Gamma}\) enthaltenen Spiegelungen parallel gehen. Liege aber irgend eine ganz beliebige symmetrische Umformung der \(F_\mu\) in sich vor\Fn{Hierbei ist es ganz gleichgültig, wie gross die Anzahl der zugehörigen Übergangscurven ist. Diese Anzahl kann übrigens, wie wir hier gleichfalls nebenher bemerken, bei einer Fläche des Geschlechtes \(p\) niemals grösser als \((p+1)\) sein, während sie auf der anderen Seite sehr wohl auf Null herabsinken kann. Eine solche symmetrische Umformung ohne Übergangscurven trat z. B. für die zu den Hauptcongruenzgruppen der Primzahlstufen \(q=4h+1\) gehörenden geschlossenen Flächen ein (cf. \Go{de-f-I-447}{p. 447}).}, so lässt sich auch unter ihrer Zugrundelegung jegliche algebraische Function vermöge der oben durchgeführten Überlegung in eine solche Function umwandeln, die bei Ausübung der fraglichen Umformung in ihren conjugiert complexen Wert übergeht. Demgemäss wird man denn auch ganz allgemein für jede symmetrische Fläche zugehörige reelle Gleichungen erzielen können.

\SecHead{\SecMark{1-3-3-s7}{§ 7. Hauptmoduln und Modulsysteme symmetrischer Untergruppen}}{§ 7.}{Hauptmoduln und Modulsysteme symmetrischer Untergruppen.}
Wir verfolgen unsere gerade begonnene Betrachtung über die Symmetrie für diejenigen besonderen Moduln, die wir in der zweiten Hälfte des \Go{de-1-3-3-s5}{§ 5} (\Go{de-f-I-591}{p. 591}) kennen lernten. Sei also erstlich die Untergruppe \(\Gamma_\mu\) des Geschlechtes \(p=0\) mit der Spiegelung \(\overline{V}\) vertauschbar. Zur Auswahl eines zugehörigen Hauptmoduls \(\tau(\omega)\) ziehe man auf der bezüglichen geschlossenen Fläche \(F_\mu\) eine der zu \(\overline{V}\) gehörenden Symmetrielinien heran, fixiere auf derselben irgend drei getrennt liegende Punkte und setze fest, dass in letzteren \(\tau(\omega)\) bez. die Werte 0, 1, \(\infty\) annehmen soll; hierdurch ist, wie wir wissen, der Hauptmodul \(\tau\) gerade eindeutig bestimmt. Nunmehr bilde man ähnlich wie im vorigen Paragraphen von \(\tau(\omega)\) aus die Function
\[\tau'(\omega)=\bar{\tau}(\overline{V}(\omega)). \tag{1}\]
Ohne weiteres erkennt man in derselben wieder einen Hauptmodul der \(\Gamma_\mu\). Aber selbiger nimmt in jenen drei auf der Symmetrielinie \NFolio{I}{596}gewählten Punkten offenbar gleichfalls die Werte 0, 1, \(\infty\) an und ist sonach direct mit \(\tau(\omega)\) identisch. Wir finden also das Resultat: \emph{Der durch obige Vorschrift fixierte Hauptmodul \(\tau(\omega)\) genügt der Gleichung}
\[\tau(\overline{V}(\omega))=\bar{\tau}(\omega) \tag{2}\]
\emph{und ist sonach auf den zu \(\overline{V}\) gehörenden Symmetrielinien durchgehends reell.}

Nun aber erinnere man sich, dass sich gegenwärtigen Falles als geschlossene Fläche \(F_\mu\) direct die complexe Ebene \(\tau\) verwenden lässt. Da ist denn auf Grund von (2) ersichtlich, dass die der Spiegelung \(\overline{V}\) entsprechende symmetrische Umformung von \(F_\mu\) in sich einfach durch eine Umklappung der \(\tau\)-Ebene um ihre reelle Axe bewerkstelligt werden kann, womit zugleich evident geworden ist, \emph{dass beim Geschlechte \(p=0\) der einzelnen Spiegelung \(\overline{V}\) entsprechend immer nur eine einzige Symmetrielinie auftritt.} Folgern wir daraus allgemein unter Benutzung wohlbekannter Sätze über die Kreisverwandtschaft: \emph{Bei beliebiger Auswahl des Hauptmoduls \(\tau\) erscheint die der Spiegelung \(\overline{V}\) entsprechende Symmetrielinie in der \(\tau\)-Ebene als Kreis, und es stellt sich dabei \(\overline{V}\) direct als Spiegelung der \(\tau\)-Ebene an diesem Kreise dar}\Fn{Dass es bei \(p=0\) auch symmetrische Umformungen ohne Übergangscurven giebt, ist uns bereits von \Go{de-f-I-198}{p. 198} her bekannt; wir benannten dieselben dort (unter Zugrundelegung der \(\tau\)-Ebene) als Spiegelungen mit imaginärem Symmetriekreis. Eine derartige Umformung fand sich als ausgezeichnete \(\overline{V}_2\) in der erweiterten Ikosaedergruppe (cf. \Go{de-f-I-447}{p. 447}); im übrigen kommen diese Umformungen im Texte weiter nicht in Betracht.}.

Giebt es mehrere bezüglich der \(\Gamma_\mu\) nicht äquivalente Spiegelungen, welche mit der \(\Gamma_\mu\) vertauschbar sind, so werden in der Abbildung des Fundamentalpolygons der \(\Gamma_\mu\) durch einen zugehörigen Hauptmodul \(\tau(\omega)\) ebensoviele Symmetriekreise auftreten. Wir verweisen hier namentlich auf die im folgenden Kapitel ausführlich zu betrachtenden Hauptmoduln der \emph{ausgezeichneten} Untergruppen mit \(p=0\). Diese Gruppen sind mit allen Spiegelungen \(\overline{V}\) vertauschbar: \emph{Es werden demnach die Dreiecksteilungen der bezüglichen \(\tau\)-Ebenen ausschliesslich durch Kreise bewerkstelligt,} was ja in der That auf wohlbekannte Sätze zurückführt.

Sei uns ferner eine symmetrische Untergruppe \(\Gamma_\mu\) des Geschlechtes \(p=1\) vorgelegt, so wollten wir doch allgemein für eine Untergruppe dieses Geschlechtes eine zweiwertige Function mit einer dreiwertigen zusammenstellen. Um hier direct an den bezüglichen Grössen \(\wp\), \(\wp'\) festzuhalten, so werden die beiden Unstetigkeitspunkte unserer einen Function samt den drei Unstetigkeitspunkten der anderen auf der Fläche \(F_\mu\) in \emph{einen} Punkt coincidieren (cf. \Go{de-f-I-147}{p. 147} u. f.). Aber dieser Punkt ist auf \(F_\mu\) von vornherein willkürlich wählbar, und wir legen \NFolio{I}{597}ihn deshalb auf eine zur hier in Betracht kommenden Spiegelung \(\overline{V}\) gehörende Symmetrielinie. Wenn wir nunmehr von unseren beiden Functionen \(\wp\), \(\wp'\) aus nach der Vorschrift des vorigen Paragraphen neue Functionen \(z\), \(z'\) bilden, die auf den Symmetrielinien von \(\overline{V}\) reell sind, so ist es leicht ersichtlich der Erfolg unserer gerade getroffenen Massnahme, dass die solchergestalt entspringenden Functionen gleichfalls wieder zwei- bez. dreiwertig sind. \emph{Im gegenwärtigen Falle lässt sich sonach zum vollen Modulsystem stets eine zweiwertige Function \(z(\omega)\) mit einer dreiwertigen \(z'(\omega)\) zusammenstellen, die in symmetrischen Punkten conjugiert imaginär und also auf den Symmetrielinien von \(\overline{V}\) reell ausfallen. Die zwischen \(z\), \(z'\) bestehende Relation wird dieserhalb durchweg reelle Coefficienten haben.}

Gehen wir weiter zur Besprechung des Falles, dass die mit \(\overline{V}\) vertauschbare \(\Gamma_\mu\) zum hyperelliptischen Falle führe. Da sei \(z(\omega)\) ein zugehöriger Modul, der aus einer zweiwertigen Function der bezüglichen \(F_\mu\) entspringe. Es wird alsdann auch \(\bar{z}(\overline{V}(\omega))\) eine zweiwertige Function der \(F_\mu\) sein, und dieselbe ist als solche nach \Go{de-f-I-571}{p. 571} linear in \(z(\omega)\) darstellbar. Wir folgern somit ohne weiteres die Richtigkeit der Gleichung:
\[z(\overline{V}(\omega))=\frac{a\bar{z}(\omega)+b}{c\bar{z}(\omega)+d}\]
und entnehmen daraus, dass der Operation \(\overline{V}\) notwendig eine Spiegelung der Ebene von \(z\) an einem \emph{reellen} Symmetriekreise entspricht. Denken wir uns jetzt \(z\) geradezu so gewählt, dass dieser letztere Kreis die reelle \(z\)-Axe wird, und ordnen \(F_\mu\) als zweiblättrige Fläche über der so fixierten \(z\)-Ebene an. Da diese letztere Fläche bei der fraglichen Spiegelung in sich übergeht, so werden ihre \((2p+2)\) Verzweigungspunkte durchgehends zur reellen Axe symmetrisch liegen. Es muss demnach bei der zu \(z\) noch hinzuzusetzenden Function \(\sqrt{f(z)}\) unter dem Wurzelzeichen eine ganze Function von \(z\) mit durchgehends reellen Coefficienten stehen. \emph{Somit wird auch hier zwischen den beiden auszuwählenden Moduln eine Gleichung mit durchaus reellen Coefficienten bestehen.}

Beim allgemeinen Falle des Geschlechtes \(p\) berücksichtigen wir endlich die den Functionen \(\varphi\) entsprechenden Moduln (5) \Go{de-f-I-591}{p. 591}. Indem wir ein volles Modulsystem \(z\), \(J\) der \(\Gamma_\mu\) nach der am Schlusse des vorigen Paragraphen skizzierten Weise auswählen, können wir unsere \(p\) Moduln \(\varphi\) in der Form:
\[\varphi_k=\frac{dj_k}{dJ}=R_k(z, J), \quad (k=1, 2, 3, \cdots, p)\] \NFolio{I}{598}darstellen. Hier zerlegen wir nun die \(p\) Functionen \(R_k\) unter Trennung der reellen und imaginären Bestandteile der constanten Coefficienten in
\[R_k(z, J)=R_k'(z, J)+iR_k''(z, J),\]
wobei die \(2p\) rationalen Functionen \(R'\), \(R''\) durchgängig reelle Coefficienten haben und also mit \(z\) und \(J\) auf den zu \(\overline{V}\) gehörenden Symmetrielinien selbst reell ausfallen. Mit
\[\int R_k(z, J)dJ=\int R_k'(z, J)dJ+i\int R_k''(z, J)dJ\]
stellen jetzt offenbar auch einzeln
\[\int R_k'(z, J)dJ, \quad \int R_k''(z, J)dJ\]
zur \(F_\mu\) gehörende Integrale erster Gattung dar, d. h. es sind alle \(2p\) Grössen \(R_k'\), \(R_k''\) Functionen \(\varphi\) der Fläche, welche nun ersichtlich ausnahmslos der Gleichung \(\varphi(\overline{V}(\omega))=\overline{\varphi}(\omega)\) genügen. Auf der anderen Seite aber lässt sich, wie man sieht, jede Function \(\varphi\) der \(F_\mu\) aus den in Rede stehenden \(2p\) Functionen linear homogen aufbauen, und eben deshalb können wir unter jenen \(2p\) Functionen \(\varphi\) ein System von \(p\) linear unabhängigen auswählen. Wir fassen also zusammen: \emph{Für die vorgelegte, mit der Spiegelung \(\overline{V}\) vertauschbare Untergruppe \(\Gamma_\mu\) können wir stets ein System von \(p\) linear-unabhängigen Moduln \(\varphi_k(\omega)\) derart auswählen, dass den \(p\) Bedingungen}
\[\varphi_k(\overline{V}(\omega))=\overline{\varphi}_k(\omega)\]
\emph{Genüge geschieht; die einzelne dieser \(p\) Functionen wird also in symmetrischen Punkten conjugiert complexe Werte annehmen und auf den bezüglichen Symmetrielinien durchgehends reell sein, während selbstverständlich die zwischen den so gewählten \(\varphi_k\) bestehenden algebraischen Relationen reelle Coefficienten haben.}

Setzen wir diese \(\varphi_k\) zu homogenen Coordinaten eines Raumes \(R_{p-1}\), so wird dem einzelnen Punkte einer der in Rede stehenden Symmetrielinien jederzeit ein \emph{reeller} Punkt in diesem Raume \(R_{p-1}\) zugeordnet sein. Einer ganzen Symmetrielinie entspricht dabei ein reeller Zug der Normalcurve \(C_{2p-2}\) der \(\varphi\), und wir gewinnen das Resultat: \emph{Unter Zugrundelegung des gerade charakterisierten Systems gewinnt die bezügliche Normalcurve \(C_{2p-2}\) gerade soviele reelle Züge, als die Spiegelung \(\overline{V}\) Symmetrielinien auf der Fläche \(F_\mu\) besitzt.}

Dass hier übrigens allenthalben die Resolventen der Modulgleichung, welche nach \Go{de-1-3-3-s5}{§ 5} den nun gewonnenen besonderen Modulsystemen angehören, durchaus reelle Coefficienten besitzen, brauchen wir kaum erst noch ausdrücklich zu betonen.

\NFolio{I}{599}\SecHead{\SecMark{1-3-3-s8}{§ 8. Allgemeines über die Moduln gleichberechtigter und ausgezeichneter Untergruppen}}{§ 8.}{Allgemeines über die Moduln gleichberechtigter und ausgezeichneter Untergruppen.}
Verfolgen wir jetzt weiter, welche charakteristischen Unterschiede für die Moduln einer Untergruppe sich vorfinden, je nachdem diese Untergruppe in der Gesamtgruppe \(\Gamma\) mit anderen gleichberechtigt oder ausgezeichnet ist. Sei uns also irgend eine algebraische Modulfunction \(z(\omega)\) vorgelegt, so mögen die gesamten Substitutionen, bei denen \(z(\omega)\) unverändert bleibt, die Untergruppe \(\Gamma_\mu\) des endlichen Index \(\mu\) bilden. Es ist alsdann \(z\) mit \(J\) durch eine irreducibele Relation \(f(z, J)=0\) verbunden, und wir haben offenbar in \(z(\omega)\), \(J(\omega)\) ein volles Modulsystem der \(\Gamma_\mu\). Seien übrigens die Operationen dieser \(\Gamma_\mu\) durch 1, \(v_1\), \(v_2\), \(\cdots\), ein Repräsentantensystem für \(\Gamma_\mu\) aber durch 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) bezeichnet.

Jetzt bemerke man, dass die Gleichung
\[f\{z(\omega), J(\omega)\}=0 \tag{1}\]
für jeden Punkt \(\omega\) der positiven Halbebene erfüllt ist und eben deshalb in Gültigkeit bleibt, wenn man \(\omega\) durch \(V(\omega)\) ersetzt, unter \(V\) eine beliebige Modulsubstitution erster Art verstanden. Da aber \(J\) bei dieser Transformation von \(\omega\) seinen Wert behält, so erblickt man, dass mit \(z(\omega)\) auch jede Grösse \(z(V(\omega))\) der Gleichung (1) genügt. Unter der Gesamtheit dieser Grössen \(z(V(\omega))\) finden sich aber offenbar nur die \(\mu\) verschiedenen:
\[z(\omega), \quad z(V_1(\omega)), \quad z(V_2(\omega)), \quad \cdots, \quad z(V_{\mu-1}(\omega)), \tag{2}\]
die Substitutionen \(V_k\) in der gerade erläuterten Bedeutung gebraucht. Indem wir diese Grössen als Functionen von \(\omega\) durch
\[z(\omega), \quad z_1(\omega), \quad z_2(\omega), \quad \cdots, \quad z_{\mu-1}(\omega) \tag{3}\]
bezeichnen, entspringt ersichtlich der Satz: \emph{Die \(\mu\) Grössen \((3)\) sind die Wurzeln der irreducibelen Gleichung \((1)\).}

Um die Untergruppen kennen zu lernen, welche zu den Modulfunctionen (3) gehören, folgere man aus der jedenfalls gültigen Gleichung \(z(v_iV_k(\omega))=z(V_k(\omega))\) die nachfolgende:
\[z_k(V_k^{-1}v_iV_k(\omega))=z_k(\omega). \tag{4}\]
Wir entnehmen daraus ohne weiteres das Resultat: \emph{\(z_k(\omega)\) ist eine algebraische Modulfunction, welche bei den Operationen der mit \(\Gamma_\mu\) gleichberechtigten Untergruppe \(\Gamma_\mu^{(k)}=V_k^{-1}\Gamma_\mu V_k\) und nur bei diesen unverändert bleibt.} In diesem Sinne wollen wir die \(\mu\) Grössen (3) als \emph{die mit \(z(\omega)\) gleichberechtigten Modulfunctionen} bezeichnen. (Man vergl. übrigens die oben \Go{de-f-I-590}{p. 590} über den Verzweigungssatz gemachte Bemerkung.)

\NFolio{I}{600}Das gegenseitige Verhältnis zwischen den \(\mu\) gleichberechtigten Moduln (3) gestaltet sich nun ganz verschieden je nach der Stellung der Untergruppe \(\Gamma_\mu\) innerhalb der Gesamtgruppe \(\Gamma\). Indem wir alle Modulsubstitutionen erster Art sammeln, die mit \(\Gamma_\mu\) vertauschbar sind, gewinnen wir bekanntlich eine Untergruppe \(\Gamma_{\mu:\nu}\) von \(\Gamma\), wo \(\nu\) ein Teiler von \(\mu\) ist, und hier hatten wir seiner Zeit die drei Fälle zu unterscheiden, ob \(\nu=1\) oder \(1<\nu<\mu\) oder endlich \(\nu=\mu\) war\Fn{Man vergl. die hier in Betracht kommenden ausführlichen gruppentheoretischen Erörterungen \Go{de-f-I-315}{p. 315} u. f. bez. \Go{de-f-I-333}{p. 333} u. f.}. Im ersten Falle war \(\Gamma_\mu\) nur mit ihren eigenen Substitutionen vertauschbar, und wir nannten dann die zugehörige Fläche \(F_\mu\) bez. ihre Einteilung in \(\mu\) Doppeldreiecke \emph{irregulär}. Im zweiten Falle trat an Stelle dessen die \emph{teilweise Regularität}, im letzten, wo \(\Gamma_\mu\) in der Gesamtgruppe \(\Gamma\) ausgezeichnet war, die \emph{Regularität} schlechtweg. Wollen wir uns vor allen Dingen entschliessen, diese Benennungen auch auf die bezüglichen \(\mu\)-blättrigen Riemann'schen Flächen über der \(J\)-Ebene \(F_\mu^{(J)}\) zu übertragen. Eine reguläre Fläche \(F_\mu^{(J)}\) wird sich also z. B. dadurch charakterisieren, dass sie \(\mu\) Transformationen in sich zulässt, bei deren einzelner die \(\mu\) Blätter der Fläche eine gewisse Permutation erfahren. Überhaupt wird man die Eigenart der regulären und teilweise regulären Riemann'schen Flächen \(F_\mu^{(J)}\) durch Übertragung der bezüglichen Sätze von \Go{de-f-I-334}{p. 334} u. f. leicht erkennen.

Nun zu den functionentheoretischen Folgerungen dieser Sätze! Hierbei giebt uns der Fall gänzlicher Irregularität direct keine besonderen Resultate; unter den beiden anderen Fällen aber nehmen wir denjenigen der Regularität, als den weitaus wichtigsten, vorweg. Jetzt nämlich ist \(\Gamma_\mu\) in der Gesamtheit ausgezeichnet, es gehören also alle \(\mu\) Grössen (3) als Moduln zu der nämlichen Untergruppe \(\Gamma_\mu\), und folgeweise sind sie alle im vollen Modulsystem \(z\), \(J\) dieser Untergruppe rational darstellbar. Wir sprechen also das wichtige Resultat aus: \emph{Bei einer ausgezeichneten Untergruppe \(\Gamma_\mu\) sind die \(m\)\Sic{k106} gleichberechtigten Moduln \((3)\) durch einen beliebigen unter ihnen, etwa \(z\), und \(J\) rational darstellbar:}
\[z_k=R_k(z, J). \tag{5}\]
Sollen wir für den Augenblick nochmals \(z\) als eine zur \(F_\mu^{(J)}\) gehörende algebraische Function von \(J\) auffassen, so werden \(z\), \(z_1\), \(z_2\), \(\ldots\) die \(\mu\) Zweige derselben sein. Wir können dann durch ein einzelnes Wertsystem \(z\), \(J\) den einzelnen Punkt der fraglichen Riemann'schen Fläche charakterisieren. Indem wir aber nach Massgabe von (5) den Punkt \(z\), \(J\) der Fläche in den ihm eindeutig zugewiesenen Punkt \NFolio{I}{601}\(z_k\), \(J\) transformieren, wird die ganze Fläche dabei in sich selbst übergehen. Merken wir uns also: \emph{Die \(\mu\) Transformationen unserer \(\mu\)-blättrigen regulären Fläche in sich finden ihren analytischen Ausdruck in den \(\mu\) Formeln \((5)\).}

Ist \(\Gamma_\mu\) sogar innerhalb \(\overline{\Gamma}\) ausgezeichnet, so werden wir entsprechend die \(F_\mu^{(J)}\) regulär-symmetrisch nennen. Es kommen dann zu den \(\mu\) rationalen Transformationen (5) noch weitere \(\mu\) hinzu, welche durch Combination derselben mit der einzelnen Transformation:
\[z'=\bar{z}, \quad J'=\overline{J}\]
entspringen. Dabei ist das Modulsystem \(z\), \(J\) der \(\Gamma_\mu\) im Sinne des Schlusssatzes von \Go{de-1-3-3-s6}{§ 6} gewählt gedacht.

Wir können übrigens die gewonnenen Resultate auch noch dahin interpretieren, dass wir im Falle einer ausgezeichneten \(\Gamma_\mu\) in \(f(z, J)=0\) eine Gleichung besitzen, deren sämtliche Wurzeln \(z\) sich nach (5) in einer unter ihnen und \(J\) rational darstellen. \emph{Einer ausgezeichneten Untergruppe \(\Gamma_\mu\) entspricht also eine Resolvente \(\mu^{\text{ten}}\) Grades der Modulgleichung, die ihre eigene Galois'sche Resolvente ist} (cf. \Go{de-f-I-138}{p. 138} u. f., sowie „Ikos.“ p. 92). Ist umgekehrt die Gleichung (1) ihre eigene Galois'sche Resolvente, so haben wir auch stets in der zugehörigen \(F_\mu\) eine reguläre Riemann'sche Fläche, sowie in der zugehörigen \(\Gamma_\mu\) eine ausgezeichnete Untergruppe von \(\Gamma\)\Fn{Ganz allgemein können wir eine \(n\)-blättrige Riemann'sche Fläche regulär nennen, wenn sie \(n\) Transformationen in sich zulässt, bei der sich die \(n\) Blätter als ganze permutieren. Ihr wird dann immer eine Gleichung \(n^{\text{ten}}\) Grades entsprechen, die ihre eigene Galois'sche Resolvente ist; man vergl. darüber die \Go{de-f-I-335}{p. 335} genannten Arbeiten von \Name{Dyck}. Überhaupt berühren wir hier die wichtige Theorie der algebraischen Gebilde mit eindeutigen Transformationen in sich, welche die Theorie der eben gemeinten regulären Flächen einschliesst, und für welche uns unsere späteren Entwicklungen äusserst interessante Einzelbeispiele ergeben. Für die allgemeine Theorie dieser Gebilde vergl. man die grundlegende Arbeit von \Name{Hurwitz}: \emph{Über diejenigen algebraischen Gebilde, welche eindeutige Transformationen in sich zulassen}, Göttinger Nachrichten 1887 (Math. Ann. Bd. 32).}.

Auf den zweiten Fall \(1<\nu<\mu\), welchen wir früher kurz als den einer relativ ausgezeichneten \(\Gamma_\mu\) bezeichneten, gehen wir nur mit wenigen Worten ein. Da werden \(\nu\) unter den Repräsentanten 1, \(V_1\), \(\ldots\), \(V_{\mu-1}\) der \(\Gamma_\mu\) in der Untergruppe \(\Gamma_{\mu:\nu}\) enthalten sein; seien dies etwa die \(\nu\) besonderen 1, \(V_{\frac{\mu}{\nu}}\), \(V_{\frac{2\mu}{\nu}}\), \(\ldots\), \(V_{\frac{(\nu-1)\mu}{\nu}}\), während wir 1, \(V_1\), \(V_2\), \(\ldots\), \(V_{\frac{\mu}{\nu}-1}\) als Repräsentantensystem für die \(\Gamma_{\mu:\nu}\) denken. Nun werden offenbar die \(\mu\) Gruppen \(\Gamma_\mu^{(k)}=V_k^{-1}\Gamma_\mu V_k\) immer zu je \(\nu\) identisch, und insbesondere coincidieren mit \(\Gamma_\mu\) alle \(\nu\) Untergruppen \(\Gamma_\mu\), \(\Gamma_\mu^{\left(\frac{\mu}{\nu}\right)}\), \(\Gamma_\mu^{\left(\frac{2\mu}{\nu}\right)}\), \(\cdots\). \NFolio{I}{602}Unter diesen Umständen gehören die mit \(z(\omega)\) gleichberechtigten Modulfunctionen zu je \(\nu\) der nämlichen Untergruppe an, und speciell haben wir als zur \(\Gamma_\mu\) gehörig \(z\), \(z_{\frac{\mu}{\nu}}\), \(z_{\frac{2\mu}{\nu}}\), \(\cdots\), \(z_{\frac{(\nu-1)\mu}{\nu}}\). \emph{Diese \(\nu\) Grössen werden also ausnahmslos in der ersten unter ihnen \(z\) mit Hülfe von \(J\) rational darstellbar sein,} und wir mögen in diesem Sinne etwa
\[z_{\frac{l\mu}{\nu}}=R_{\frac{l\mu}{\nu}}(z, J), \quad l=0, 1, 2, \ldots, (\nu-1) \tag{6}\]
erhalten, wobei die erste Gleichung \(z_0=z\) nur der Vollständigkeit halber mit genannt ist. Die Gleichungen (6) werden uns dann die analytische Darstellung für die \(\nu\) Transformationen der Fläche \(F_\mu\) in sich liefern, welche dieselbe jetzt noch zulässt.

Für den Fall einer irregulären Fläche müssen wir uns endlich mit der negativen Angabe begnügen, dass da keine einzige der gleichberechtigten Modulfunctionen (3) in \(z\) und \(J\) rational darstellbar ist.

\SecHead{\SecMark{1-3-3-s9}{§ 9. Besondere Ausführungen für die Hauptmoduln und Modulsysteme der ausgezeichneten Untergruppen}}{§ 9.}{Besondere Ausführungen für die Hauptmoduln und Modulsysteme der ausgezeichneten Untergruppen.}
Gerade wie vorher bei der Besprechung der Symmetrie specialisieren wir nunmehr auch diejenige der Regularität für die besonderen in \Go{de-1-3-3-s5}{§ 5} \Go{de-f-I-591}{p. 591} aufgestellten Moduln.

Um also mit einer \emph{ausgezeichneten \(\Gamma_\mu\) des Geschlechtes \(p=0\)} zu beginnen, so sei \(\tau(\omega)\) ein Hauptmodul derselben. Die \(\mu\) mit \(\tau\) gleichberechtigten Moduln \(\tau\), \(\tau_1\), \(\tau_2\), \(\ldots\), \(\tau_{\mu-1}\) gehören dann offenbar gleichfalls als Hauptmoduln zur \(\Gamma_\mu\), und daraus folgt, \emph{dass sie durchweg lineare Functionen von \(\tau\) sind:}
\[\tau_k=\frac{a_k\tau+b_k}{c_k\tau+d_k}, \tag{1}\]
womit wir die specielle Form der allgemeinen Gleichung (5) des vorigen Paragraphen für gegenwärtigen Fall erhalten haben\Fn{Liegt sogar eine in der erweiterten Modulgruppe \(\overline{\Gamma}\) ausgezeichnete Untergruppe \(\Gamma_\mu\) vor, so wird man die Überlegung des Textes leicht noch in entsprechender Weise ergänzen.}.

Die Gleichung (1) können wir auch dahin interpretieren, dass \(\tau(\omega)\) bei Transformation seines Argumentes durch eine beliebige Modulsubstitution erster Art \(V=v_iV_k\) eine bestimmte lineare Substitution
\[\tau(V(\omega))=\tau(v_iV_k(\omega))=\frac{a_k\tau(\omega)+b_k}{c_k\tau(\omega)+d_k}\]
erfährt. Aber der Gesamtheit der Modulsubstitutionen erster Art entsprechen dabei im ganzen nur \(\mu\) verschiedene Substitutionen, die, wie \NFolio{I}{603}man sofort sieht, eine Gruppe \(G_\mu\) der Ordnung \(\mu\) bilden werden. Diese Gruppe \(G_\mu\) ist durch ihre hier gegebene Einführung auf die Modulgruppe \(\Gamma\) direct meroedrisch isomorph bezogen; dabei sind ihre Substitutionen den Operationen des zur \(\Gamma_\mu\) gehörenden Repräsentantensystems eindeutig zugewiesen, und man erblickt demnach sofort: \emph{Die hier gewonnene endliche Gruppe \(G_\mu\) der Substitutionen \((1)\) ist holoedrisch isomorph und also, abstract genommen, identisch mit der endlichen \(G_\mu\), welche wir nach p. \(320\) u. f. der ausgezeichneten \(\Gamma_\mu\) zuzuordnen haben}\Fn{Eine entsprechende Entwicklung hätten wir übrigens schon an Formel (5) des vorigen Paragraphen knüpfen können.}. Der Hauptmodul \(\tau\) der \(\Gamma_\mu\) versieht uns in dieser Weise mit einer zweckmässigen analytischen Darstellung unserer von früher her bekannten \(G_\mu\).

Auf der anderen Seite sind wir hier durchaus in Übereinstimmung mit den Entwicklungen \Go{de-f-I-333}{p. 333} u. f. Dort deuteten wir \(G_\mu\) geometrisch als Gruppe der Transformationen der Fläche \(F_\mu\) in sich, bei denen die Einteilung der \(F_\mu\) in \(\mu\) Doppeldreiecke gleichfalls in sich überging. Aber hier können wir als Fläche \(F_\mu\) direct die Ebene oder Kugel wählen, die wir als Trägerin der complexen Werte \(\tau\) denken. \emph{Diese wird dann samt ihrer Einteilung in \(\mu\) Doppeldreiecke durch die \(\mu\) Substitutionen \((1)\) in sich übergeführt.} Hier ist nun auch der Ort, um eine Ergänzung zu \Go{de-f-I-353}{p. 353} hinzuzufügen. Eine Gruppe linearer Substitutionen einer einzigen Variabelen \(\tau\) (und die \(G_\mu\) der Substitutionen (1) ist eine solche) hat notwendig den Typus einer in der Theorie der regulären Körper auftretenden Gruppe (nach „Ikos.“ p. 117 u. f.), und dementsprechend ist die Einteilung der \(\tau\)-Kugel in ihre \(\mu\) Doppeldreiecke notwendig identisch mit einer der wohlbekannten regulären Kugelteilungen\Fn{Unter geeigneter Auswahl des Hauptmoduls \(\tau\).}. Diese aber haben wir, soweit sie dem Verzweigungssatze genügen, bereits sämtlich zur Definition von Untergruppen der Modulgruppe verwandt (cf. \Go{de-f-I-353}{p. 353} u. f.). \emph{Hiernach haben wir damals} (wie wir dort auch schon anführten) \emph{die gesamten ausgezeichneten Untergruppen \(\Gamma_\mu\) des Geschlechtes \(p=0\) kennen gelernt.}

Haben wir jetzt \emph{eine relativ ausgezeichnete \(\Gamma_\mu\) des Geschlechtes \(p=0\)}, so werden sich die bezüglichen \(\nu\) Transformationen (6) \Go{de-1-3-3-s8}{§ 8} nunmehr für einen auszuwählenden Hauptmodul als lineare Substitutionen desselben darstellen. Die damit entspringende Gruppe \(G_\nu\) muss wiederum eine in der Theorie der regulären Körper auftretende sein, und dementsprechend gewinnen wir für die bezügliche Einteilung der \(\tau\)-Kugel das Resultat: Unter geeigneter Auswahl von \(\tau\) wird die fragliche Einteilung eine solche sein, die durch \(\nu\) Drehungen der \(\tau\)-Kugel um ihren Mittelpunkt in sich übergeführt wird. Es müssen sich dabei \NFolio{I}{604}immer \(\frac{\mu}{\nu}\) Doppeldreiecke der Teilung zu einem grösseren Dreieck zusammenlegen, und solcher grösseren Dreiecke überdecken im ganzen \(\nu\) die \(\tau\)-Kugel lückenlos und einfach (vergl. unten \Go{de-fig-1-101}{Fig. 101}, 102).

Indem wir weiter nur noch die in der Gesamtheit \(\Gamma\) \emph{ausgezeichneten} \(\Gamma_\mu\) berücksichtigen, nehmen wir sogleich den \emph{allgemeinen} Fall des Geschlechtes \(p>2\) vorweg, um bei ihm insbesondere ein linear-unabhängiges System der \(\varphi_i=\frac{dj_i}{dJ}\) zu Grunde zu legen. Der mit \(\varphi_i(\omega)\) gleichberechtigte Modul \(\varphi_i(V_k(\omega))\) ist nun gleichfalls ein Modul \(\varphi\) unserer ausgezeichneten \(\Gamma_\mu\), was man etwa durch Rückgang auf die Bestandteile \(dj_i\), \(dJ\) von \(\varphi_i\) erhärten wolle. Der fragliche Modul
\[\varphi_i^{(k)}(\omega)=\varphi_i(V_k(\omega))\]
muss sich demgemäss nach bekannten Sätzen im Modulsystem der \(\varphi_1(\omega)\), \(\varphi_2(\omega)\), \(\ldots\), \(\varphi_p(\omega)\) linear und homogen darstellen lassen. Für das gesamte Modulsystem erhalten wir sonach der Operation \(V_k\) entsprechend eine lineare homogene Substitution der Gestalt:
\[\begin{array}{rcl} \varphi_1^{(k)} & = & \alpha_{11}^{(k)}\varphi_1+\alpha_{12}^{(k)}\varphi_2+\cdots+\alpha_{1p}^{(k)}\varphi_p, \\ \varphi_2^{(k)} & = & \alpha_{21}^{(k)}\varphi_1+\alpha_{22}^{(k)}\varphi_2+\cdots+\alpha_{2p}^{(k)}\varphi_p, \\ \hdotsfor{3} \\ \varphi_p^{(k)} & = & \alpha_{p1}^{(k)}\varphi_1+\alpha_{p2}^{(k)}\varphi_2+\cdots+\alpha_{pp}^{(k)}\varphi_p. \end{array} \tag{2}\]
So entspricht nun jeder einzelnen der \(\mu\) Operationen \(V_k\) eine wohlbestimmte Substitution (2) der Moduln \(\varphi\), \emph{und es werden die so entspringenden \(\mu\) Substitutionen in ihrer Gesamtheit wieder eine Gruppe \(G_\mu\) der endlichen Ordnung \(\mu\) bilden.} Hier haben wir denn im gegenwärtigen Falle eine elegante analytische Darstellung für die zur ausgezeichneten \(\Gamma_\mu\) gehörende endliche Gruppe \(G_\mu\) vor uns.

Gedenken wir hier wieder der Interpretation der \(p\) Moduln \(\varphi\) als homogener Coordinaten eines Raumes \(R_{p-1}\). Was alsdann die Gleichungen (2) darstellen, ist eine \emph{Collineation} dieses Raumes. Haben wir übrigens einmal ein Wertsystem für die ursprünglichen Coordinaten \(\varphi_1\), \(\varphi_2\), \(\ldots\), \(\varphi_p\), das thatsächlich in einem Punkte der Riemann'schen Fläche \(F_\mu\) stattfindet, so wird offenbar das transformierte Wertsystem der \(\varphi_i^{(k)}\) gleichfalls in einem bestimmten anderen Punkte der \(F_\mu\) eintreten. Wir werden dies geometrisch dahin aussprechen, dass bei der einzelnen Collineation (2) ein Punkt der Curve \(C_{2p-2}\) der \(\varphi\) jederzeit wieder in einen auf dieser \(C_{2p-2}\) gelegenen Punkt übergeht. Insgesamt folgt: \emph{Den \(\mu\) Transformationen der zur ausgezeichneten \(\Gamma_\mu\) gehörenden Fläche \(F_\mu\) entsprechend erfährt die Normalcurve \(C_{2p-2}\) der Moduln \(\varphi\) im ganzen \(\mu\) Collineationen in sich.} Diese Collineationen \NFolio{I}{605}der \(C_{2p-2}\) in sich werden natürlich in ihrer Gesamtheit wieder eine Gruppe bilden und geben uns erneut eine eigenartige Interpretation unserer wiederholt genannten \(G_\mu\).

Der Umstand, dass unsere jetzt besprochenen Modulsysteme bez. Hauptmoduln sich gegenüber den Operationen \(V_k\) des zur ausgezeichneten \(\Gamma_\mu\) gehörigen Repräsentantensystems durchgängig \emph{linear} reproducieren, ist für alle expliciten Rechnungen von besonderem Vorteil, was man später wiederholt bemerken wird. Sehen wir also zu, wie sich in diesem Betracht die in \Go{de-1-3-3-s5}{§ 5} für den elliptischen und hyperelliptischen Fall allgemein zu Grunde gelegten Moduln verhalten.

Für eine \emph{ausgezeichnete \(\Gamma_\mu\) des Geschlechtes \(p=1\)} sollte eine zweiwertige und eine dreiwertige Function zum vollen Modulsystem zusammengestellt werden, und wir konnten zu dem Ende geradezu diejenigen Functionen wählen, die den doppeltperiodischen Functionen \(\wp(u)\), \(\wp'(u)\) des bezüglichen elliptischen Gebildes entsprechen. Im Sinne von \Go{de-f-I-559}{p. 559} u. f. kommt dies darauf hinaus, dass wir das Fundamentalpolygon der \(\Gamma_\mu\) auf eine ebene Curve dritter Ordnung \(C_3\) abbilden. Seien etwa \(z_1(\omega)\), \(z_2(\omega)\) unsere beiden Moduln, so möge man jetzt auf \(\omega\) eine der \(\mu\) Substitutionen \(V_k\) ausüben. Die gleichberechtigten Moduln \(z_1^{(k)}(\omega)=z_1(V_k(\omega))\), \(z_2^{(k)}(\omega)=z_2(V_k(\omega))\) werden im vollen Modulsystem \(z_1\), \(z_2\) der \(\Gamma_\mu\) rational darstellbar sein:
\[z_1^{(k)}=R_k(z_1, z_2),\quad z_2^{(k)}=R_k'(z_1, z_2), \tag{3}\]
und gerade wie vorhin bei der \(C_{2p-2}\) der \(\varphi\) \emph{wird nunmehr unsere Curve dritter Ordnung \(C_3\) durch die \(\mu\) rationalen Transformationen \((3)\) eindeutig in sich übergeführt.} Hier müssen wir nun einen später noch ausführlich zu begründenden Satz vorweg nehmen, dass nämlich die elliptische Normalcurve \(n^{\text{ter}}\) Ordnung insgesamt \(2n^2\) Collineationen in sich zulässt, was denn in unserem Falle der \(C_3\) im ganzen 18 Collineationen ergeben würde. \emph{Sonach können sich unter den Transformationen \((3)\) vielleicht \(18\) lineare finden, sicher aber ist der ganze Rest von einem Grade \(\geqq 2\)}\Fn{Hat das elliptische Gebilde verschwindende Invariante \(g_2\) oder \(g_3\), so tritt eine leicht erkennbare Modification dieses Satzes ein.}. Will man also auch hier ausschliesslich mit linearen Transformationen zu thun haben, so wird man bei \(\mu>18\) an Stelle der \(C_3\) eine elliptische Normalcurve höherer Ordnung zu Grunde legen müssen, was wir hier nicht weiter verfolgen wollen.

Gehöre endlich \emph{die in der Gesamtgruppe ausgezeichnete \(\Gamma_\mu\) zum hyperelliptischen Falle,} so legen wir nach \Go{de-f-I-591}{p. 591} die zweiwertige Function \(z\) samt der zugehörigen \(\sqrt{f(z)}\) zu Grunde, die wir als Moduln \NFolio{I}{606}der \(\Gamma_\mu\) durch \(z(\omega)\) und \(z_1(\omega)=\sqrt{f(z)}\) bezeichnen wollen. Betrachten wir da zuvörderst \(z(\omega)\) für sich, so wird jeder mit \(z(\omega)\) gleichberechtigte Modul \(z_k(\omega)\) wieder eine zweiwertige Function der \(F_\mu\) liefern, welch' letztere bekanntermassen von \(z\) linear abhängig ist. Den \(\mu\) Operationen \(V_k\) entsprechen so \(\mu\) lineare Substitutionen von \(z\):
\[z_k=\frac{a_k z+b_k}{c_k z+d_k}, \tag{4}\]
welche insgesamt eine Gruppe bilden. Was die Ordnung dieser letzteren Gruppe angeht, so kann dieselbe nur \(\mu\) oder \(\frac{\mu}{2}\) sein. Unsere hyperelliptische Fläche gestattet nämlich auf alle Fälle die durch \(z'=z\), \(z_1'=-z_1\) dargestellte Transformation in sich. Findet sich diese unter den \(\mu\) Transformationen der \(F_\mu\) in sich, welche der zur \(\Gamma_\mu\) zugehörigen \(G_\mu\) entsprechen, so werden ersichtlich je zwei unter den \(\mu\) Transformationen (4) identisch ausfallen, so dass diese Substitutionen insgesamt eine \(G_{\frac{\mu}{2}}\) bilden. Es ist nun leicht zu sehen, dass der hiermit skizzierte Fall der allein mögliche ist. Man erinnere sich nämlich, dass nach \Go{de-f-I-342}{p. 342} die Classe unserer ausgezeichneten \(\Gamma_\mu\) des Geschlechtes \(p>1\) notwendig \(>6\) ist, und dass diesem Umstande zufolge in der zur \(\Gamma_\mu\) gehörenden \(G_\mu\) die parabolischen Modulsubstitutionen (z. B. \(S\)) cyclische Untergruppen einer Ordnung \(>6\) liefern. Auf der anderen Seite muss die Gruppe der Substitutionen (4) eine solche sein, wie sie in der Theorie der regulären Körper auftritt, und von diesen hat keine hier in Betracht kommende eine cyclische Untergruppe einer Ordnung \(>6\)\Fn{Man könnte vielleicht glauben, dass die Gruppe der Substitutionen (4) eine Diedergruppe sei mit \(n=\mu:2\), oder gar eine cyclische mit \(n=\mu\). In beiden Fällen müssten ersichtlich alle elliptischen Modulsubstitutionen der Periode 3 in der \(\Gamma_\mu\) enthalten sein, was nach \Go{de-f-I-341}{p. 341} ausser von der Gesamtgruppe \(\Gamma\) nur noch von der damals genannten \(\Gamma_2\) der Stufe zwei gilt. Die hiermit bezeichnete Möglichkeit bleibt also im Texte ausgeschlossen.}. Wir haben sonach das Resultat: \emph{Die zweiwertige Function \(z(\omega)\) erfährt gegenüber den \(\mu\) Substitutionen des Repräsentantensystems \(\frac{\mu}{2}\) lineare Substitutionen \((4)\), die eine \(G_{\frac{\mu}{2}}\) bilden; aus ihr entspringt die \(G_\mu\) der ausgezeichneten \(\Gamma_\mu\) durch Combination der \(\frac{\mu}{2}\) Substitutionen \((4)\) mit der einzelnen:}
\[z_1'=-z_1. \tag{5}\]

Diese Überlegung ergiebt uns sogleich ein endgültiges Resultat über das Auftreten von ausgezeichneten Untergruppen \(\Gamma_\mu\), die zum \NFolio{I}{607}hyperelliptischen Falle gehören. Die Gesamtheit der Substitutionen, welche die zweiwertige Function \(z(\omega)\) in sich überführen, bilden nämlich, wie wir gerade sahen, eine \(\Gamma_{\frac{\mu}{2}}\), und zu dieser gehört \(z(\omega)\) als einwertige Function, d. h. als Hauptmodul. Eben der durchgängigen linearen Reproduction des \(z(\omega)\) wegen ist aber diese \(\Gamma_{\frac{\mu}{2}}\) eine \emph{ausgezeichnete} Untergruppe des Geschlechtes \(p=0\). Da überdies die Classe der so gewonnenen ausgezeichneten \(\Gamma_{\frac{\mu}{2}}\) notwendig \(>3\) ist, so haben wir für dieselbe ersichtlich nur die beiden Möglichkeiten der Hauptcongruenzgruppe 4\textsuperscript{ter} Stufe \(\Gamma_{24}\) bez. derjenigen der 5\textsuperscript{ten} Stufe \(\Gamma_{60}\). \emph{Dementsprechend giebt es höchstens zwei zum hyperelliptischen Falle führende ausgezeichnete Untergruppen, nämlich eine \(\Gamma_{48}\) der Classe \(8\) und eine \(\Gamma_{120}\) der Classe \(10\); thatsächlich werden wir solche zwei Untergruppen später wirklich kennen lernen}\Fn{Die hier über die hyperelliptischen Fälle mitgeteilten Sätze wurden zuerst vom \Sp{Herausgeber} entwickelt.}.

\SecHead{\SecMark{1-3-3-s10}{§ 10. Die Galois'schen Probleme und ihre Resolventen. Plan der ferneren Entwicklungen}}{§ 10.}{Die Galois'schen Probleme und ihre Resolventen. Plan der ferneren Entwicklungen.}
Um eine geordnete Auffassung der gesamten letztvoraufgehenden Entwicklungen zu gewinnen, müssen wir noch etwas ausgiebiger die Gesichtspunkte der Galois'schen Gleichungstheorie heranziehen. Wir knüpfen an die zu einer ausgezeichneten Untergruppe \(\Gamma_\mu\) gehörende Resolvente
\[f(z, J)=0 \tag{1}\]
der Modulgleichung. In ihr haben wir eine irreducibele Gleichung \(\mu^{\text{ten}}\) Grades für \(z\) vor uns, deren sämtliche Wurzeln \(z_k\), wie wir in \Go{de-1-3-3-s8}{§ 8} sahen, rational in einer unter ihnen \(z\) und \(J\) darstellbar sind:
\[z_k=R_k(z, J). \tag{2}\]
Wir nannten in diesem Sinne schon vorhin die Gleichung (1) ihre eigene Galois'sche Resolvente; daneben fassen wir jetzt die \(\mu\) Transformationen (2) in ihrer Eigenschaft als eine Gruppe \(G_\mu\) bildend auf, welches unsere wohlbekannte zur \(\Gamma_\mu\) gehörende \(G_\mu\) ist, und haben nun in dieser \(G_\mu\) laut „Ikos.“ p. 90 u. f., abstract genommen, die Galois'sche\Fn{Hiermit ist stets die Monodromiegruppe gemeint.} Gruppe der Gleichung (1) vor uns.

Nur die Einkleidung, nicht aber das Wesen dieser Verhältnisse wird ein anderes, wenn wir an Stelle von \(z\), \(J\) eine grössere Reihe \NFolio{I}{608}von Moduln, etwa die \(\varphi\), zum vollen Modulsystem unserer ausgezeichneten \(\Gamma_\mu\) im allgemeinen Falle eines grösseren \(p\) zu Grunde legen. Da tritt an Stelle der Gleichung (1) nach (8) \Go{de-f-I-592}{p. 592} die nachfolgende:
\[J:J-1:1=\Phi(\varphi_1, \varphi_2, \cdots):\Psi(\varphi_1, \varphi_2, \cdots):\mathsf{X}(\varphi_1, \varphi_2, \cdots), \tag{3}\]
zu welcher dann noch die zwischen den \(\varphi\) bestehenden algebraischen Relationen hinzukommen. An Stelle der einzelnen Wurzel \(z\), welche Gleichung (1) bei gegebenem \(J\) besitzt, tritt nun das einzelne System zusammengehöriger Werte \(\varphi\), welche den letztgenannten Gleichungen bei gegebenem \(J\) genügen. Da aber \(J\) auf der zur \(\Gamma_\mu\) gehörenden \(F_\mu\) eine \(\mu\)-wertige Function ist, so lassen sich die in Rede stehenden Gleichungen im ganzen durch \(\mu\) Wertsysteme der \(\varphi\) auflösen. Hierbei tritt der Galois'sche Charakter dieses Problems unmittelbar dadurch in Evidenz, dass mit einem einzelnen dieser Wertsysteme alle \((\mu-1)\) übrigen rational bekannt sind, indem sie sich ja speciell für das System der \(\varphi\) sogar linear in jenem Wertsysteme darstellen. Wollen wir dies also dahin zusammenfassen, \emph{dass im Sinne unserer Fundamentalaufgabe} (\Go{de-f-I-139}{p. 139}) \emph{den ausgezeichneten Untergruppen \(\Gamma_\mu\) solche Resolventen der Modulgleichung entsprechen, die wir der hier gewählten Einkleidung gemäss als Galois'sche Probleme \(\mu^{\text{ten}}\) Grades bezeichnen.} In Anlehnung an den hiermit dargelegten Charakter der ausgezeichneten Untergruppen wollen wir den in (1) zu Grunde gelegten Modul \(z\) der ausgezeichneten \(\Gamma_\mu\) einen \emph{Galois'schen Modul} nennen und bezeichnen entsprechend den Hauptmodul bez. das volle Modulsystem einer ausgezeichneten \(\Gamma_\mu\) als \emph{Galois'schen Hauptmodul und Galois'sches System.}

Sollen wir jetzt das einzelne unserer Galois'schen Probleme \(\mu^{\text{ten}}\) Grades einer erschöpfenden Behandlung unterziehen, so werden wir diese dadurch einleiten müssen, dass wir die bezügliche Galois'sche Gruppe \(G_\mu\) in ihre gesamten Untergruppen zerlegen; denn damit gewinnen wir die Mittel, die niederen Resolventen unseres Problems zu überblicken. \emph{In ihnen haben wir dann solche Resolventen endlichen Grades der Modulgleichung vor uns, wie sie nicht-ausgezeichneten Untergruppen \(\Gamma_\mu\) entsprechen.} Indem sich aber auf diese Weise die nicht-ausgezeichneten Untergruppen in unsere jetzt vertretene Auffassung einordnen, bleiben wir damit gerade in Übereinstimmung mit der planmässigen Erledigung des gruppentheoretischen Problems, die wir \Go{de-f-I-327}{p. 327} befürwortet haben; danach sollte es sich ja in erster Linie um die Auffindung der ausgezeichneten Untergruppen \(\Gamma_\mu\) handeln, während wir die übrigen erst von ihnen aus, nämlich durch Zerlegung der zugehörigen \(G_\mu\), gewinnen wollten. Es schliesst das ja gar nicht aus, dass wir bei unseren weiter folgenden Einzeluntersuchungen gelegentlich den Entwicklungsgang \NFolio{I}{609}auch einmal gerade entgegengesetzt wählen, indem wir nämlich mit den niederen Resolventen beginnen, um von ihnen aus erst zum Galois'schen Problem aufzusteigen.

So haben wir nun den unendlich vielen ausgezeichneten Untergruppen der Modulgruppe eine unbegrenzte Menge individueller Galois'scher Probleme zugewiesen, die auf der einen Seite samt und sonders von der Modulgleichung beherrscht werden, insofern nämlich die Lösungen dieser Probleme eindeutige Functionen von \(\omega\) sind, die aber umgekehrt ihrerseits im Auflösungsprocess der Modulgleichung jedes eine besondere Phase zu charakterisieren vermag. Als erste Glieder in der Kette dieser Probleme, die Fälle \(p=0\) erschöpfend, ordnen sich den Hauptcongruenzgruppen der niedersten Stufen entsprechend die Probleme der regulären Körper ein. Aber wir finden als naturgemässe Fortsetzung derselben (um hier für den Augenblick an den Hauptcongruenzgruppen festzuhalten) eine ganze unendliche Kette nicht minder interessanter, wenngleich mehr und mehr complicierter Probleme analogen Charakters, die den steigenden Werten der Stufenzahl \(n\) entsprechen.

Wenn es sich nun in der Folge darum handeln soll, alle diese allgemeinen Erörterungen durch zweckmässige Einzelbeispiele zu erläutern, so bietet sich da in der That ein überreicher Stoff der Untersuchung dar, an dem wir uns mit den hier vorbereiteten Mitteln der Riemann'schen Theorie versuchen könnten. Indessen muss es genügen, dass wir die vier immer wiederkehrenden Fälle: \(p=0\), \(p=1\), hyperelliptisch, allgemein, jeweils durch ein oder ein paar explicit durchzuführende Beispiele illustrieren. Dabei aber wählen wir uns solche ausgezeichnete Untergruppen, die wir von früher her völlig beherrschen. Nehmen wir also für \(p=0\) die Hauptcongruenzgruppen der Stufen \(n=2,\penalty300  3,\penalty300  4,\penalty300  5\), womit wir dann schon die Gesamtheit der hier in Betracht kommenden Gruppen erledigt haben. Daran schliessen wir sogleich die Besprechung der beiden hyperelliptischen Fälle, bei denen ja, wie wir schon sahen, die zweiwertigen Functionen direct mit den Galois'schen Hauptmoduln für \(n=4\) bez. \(n=5\) identisch sind. Zugleich erledigen wir im engen Anschluss an die Galois'schen Hauptmoduln eine Reihe weiterer aus ihnen entspringender Moduln, die in der geschichtlichen Entwicklung der Theorie der elliptischen Functionen eine wichtige Rolle gespielt haben und schon deshalb nicht übergangen werden dürfen. Es erübrigt endlich, auch noch für \(p=1\) und für den allgemeinen Fall \(p>2\) je ein Beispiel beizubringen, und wir wählen zu dem Ende neben der \(\Gamma_{72}\) der sechsten Stufe die \(\Gamma_{168}\) der siebenten Stufe, welchen Gruppen wir schon oben (\Go{de-f-I-364}{p. 364} u. f.) eine ausführliche Untersuchung widmeten.

\NFolio{I}{610}Das somit bezeichnete Untersuchungsgebiet zu durchlaufen, ist die Aufgabe, die wir uns für den Rest des gegenwärtigen Abschnitts vorsetzen. Wir werden dabei im Einzelfalle die Moduln endgültig fixieren, die Substitutionssysteme der Moduln, die Resolventen selbst explicite ausrechnen etc. Zugleich sollen die den homogenen Modulsubstitutionen entsprechenden \emph{Modulformen} (cf. \Go{de-f-I-143}{p. 143}), deren wir bislang nicht besonders gedachten, in ausgiebigster Weise zur Verwendung kommen, da sie in der That in manchem Betracht wesentliche Vereinfachungen des Verfahrens bedingen. Alle weiter sich hier anschliessende Probleme und Gesichtspunkte zu verfolgen, bleibt indes den künftigen Abschnitten vorbehalten.

\ShortRule
Übrigens dürfen wir nicht unerwähnt lassen, dass unser nun völlig vorbereiteter directer Riemann'scher Ansatz ohne weiteres doch nur eine beschränkte Zahl von Anwendungen gestattet; in der That erweist er sich über die in den nächsten Kapiteln zu gebenden Entwicklungen hinaus nur noch für ganz wenige Untergruppen \(\Gamma_\mu\) zugkräftig zur Entwicklung von Einzelresultaten. Immer wird es uns gelingen, durch die in Rede stehende Methode unter einer grossen Zahl weiterer Modulfunctionen namentlich auch alle diejenigen kennen zu lernen (in Kap. III, 5), welche in der überlieferten Theorie eine Rolle spielen. Wir werden dabei sehen, wie in der Theorie dieser Grössen manche Gesichtspunkte, die allein durch die Mittel der Theorie der doppeltperiodischen Functionen nur in unvollkommener Weise erläutert werden konnten, vermöge der uns zur Verfügung stehenden Anschauungsweisen in ein neues Licht gerückt werden und damit ihre sachgemässe Erklärung finden.

\clearpage
\UnitStart{1-3-4}{3}{III, 4. Die zu den ausgezeichneten Untergruppen des Geschlechtes p=0 gehörenden Modulfunctionen}{4}
\NFolio{I}{611}\ChapNo{Viertes Kapitel.}\ChapTitle{Die zu den ausgezeichneten Untergruppen des Geschlechtes \(p=0\) gehörenden Modulfunctionen.}
Unserem soeben aufgestellten Plane gemäss widmen wir dieses vierte Kapitel der ausführlichen Besprechung der ausgezeichneten Untergruppen des Geschlechtes \(p=0\), bei denen wir die vorhin allgemein erörterten Gesichtspunkte mühelos explicit durchführen. Diese Untergruppen sind die Hauptcongruenzgruppen \(\Gamma_6\), \(\Gamma_{12}\), \(\Gamma_{24}\) und \(\Gamma_{60}\) der Stufen 2, 3, 4 und 5 und es sind, wie wir schon wiederholt bemerkten, die bezüglichen Galois'schen Probleme 6\textsuperscript{ten}, 12\textsuperscript{ten}, 24\textsuperscript{ten} und 60\textsuperscript{ten} Grades keine anderen als die uns seit lange geläufigen Probleme des Dieders \(n=3\), des Tetraeders, des Oktaeders und des Ikosaeders. Für unsere in Rede stehenden Untergruppen brauchen wir demnach die eigentlichen Riemann'schen Schlüsse noch gar nicht direct in Anwendung zu bringen; unsere Entwicklung werden wir vielmehr unmittelbar an die Theorie der regulären Körper anschliessen, welche in den Vorlesungen über das Ikosaeder zur Darstellung gekommen ist, wie wir denn bereits in den Gleichungen der regulären Körper (cf. Formel (5) \Go{de-f-I-15}{p. 15}, (1) \Go{de-f-I-104}{p. 104} u. s. w.) die unseren Untergruppen \(\Gamma_6\), \(\Gamma_{12}\), \(\cdots\) zugehörigen Resolventen in fertiger Form besitzen. Um so mehr werden wir uns daher einer Seite unserer Fragestellung zuwenden können, für welche wir im vorigen Kapitel eine allgemeine Formulierung nicht gegeben haben, nämlich der formentheoretischen\Fn{An sich sind die formentheoretischen Formulierungen ebensowohl auf allgemeine Principien zu beziehen, wie die functionentheoretischen; vergleiche die Bemerkungen, welche Hr. \Name{Klein} hierüber neuerdings in Bd. 36 der Math. Ann. macht (\emph{Zur Theorie der Abel'schen Functionen}). Indessen sind die betreffenden Überlegungen noch zu neu und bislang zu wenig entwickelt, als dass wir auf dieselben bei der Darstellung des Textes hätten eingehen können.}. Solches soll in der That in der ersten Hälfte des Kapitels geschehen; die eigentliche Riemann'sche Denkweise setzt dann erst wieder bei Beginn der zweiten Hälfte des Kapitels (\Go{de-1-3-4-s7}{§ 7}) ein.

\NFolio{I}{612}In zweierlei Hinsicht können wir in der Reihe der fraglichen Galois'schen Hauptmoduln eine Erweiterung eintreten lassen. Erstlich können wir nämlich die Gesamtgruppe \(\Gamma\) als Congruenzgruppe erster Stufe und damit als erstes Glied in der Kette auffassen, wobei wir als zugehörigen Galois'schen Hauptmodul \(J(\omega)\) selbst haben. In der That werden wir in der Folge mehrfach Gelegenheit haben, auch die „erste Stufe“ gleichmässig mit den übrigen in Betracht zu ziehen. Der anderen Erweiterung der Reihe der Galois'schen Hauptmoduln können wir nur im Vorbeigehen gedenken. Bereits wiederholt bemerkten wir, dass die naturgemässe Fortsetzung unserer Untergruppen \(\Gamma_6\), \(\Gamma_{12}\), \(\cdots\) aus den Gruppen \(\Gamma_{\{6\}}\), \(\Gamma_{\{7\}}\), \(\cdots\) besteht, die wir \Go{de-f-I-356}{p. 356} u. f. einführten. Aber zur \(\Gamma_{\{n\}}\) gehört, wie wir sagen werden, als „Hauptmodul“ die Function \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J(\omega)\right)\), deren eindeutige Abhängigkeit von \(\omega\) wir \Go{de-f-I-584}{p. 584} erkannten. Es hält denn auch nicht schwer, für diese bei \(n>5\) eintretenden transcendenten Moduln ganz allgemein eine grössere Reihe derjenigen Entwicklungen zu wiederholen, die wir für die Galois'schen Hauptmoduln durchführen wollen. Es liegt aber ein näheres Eingehen hierauf ausserhalb unseres Planes.

\SecHead{\SecMark{1-3-4-s1}{§ 1. Fixierung der Galois'schen Hauptmoduln und Zusammenstellung bezüglicher Formeln}}{§ 1.}{Fixierung der Galois'schen Hauptmoduln und Zusammenstellung bezüglicher Formeln.}
Schon \Go{de-f-I-143}{p. 143} brachten wir als Bezeichnungsweise für die Galois'schen Hauptmoduln der \(\Gamma_6\) etc. die nachfolgende in Vorschlag:
\[\lambda(\omega),\quad \xi(\omega),\quad \mu(\omega),\quad \zeta(\omega), \tag{1}\]
an der wir auch weiterhin festhalten. Die Einteilungen der bezüglichen Ebenen, wie sie die \Go{de-fig-1-012}{Figuren 12} \Go{de-f-I-70}{p. 70}, 28 \Go{de-f-I-104}{p. 104}, 14 \Go{de-f-I-75}{p. 75} und 30 \Go{de-f-I-105}{p. 105} geben, gelten uns jetzt nach \Go{de-f-I-354}{p. 354} u. f. als die zu den Flächen \(F_6\), \(F_{12}\), \(F_{24}\) und \(F_{60}\) zusammengelegten Polygone der \(\Gamma_6\) etc., und man wolle bemerken, dass die Moduln (1) sich dadurch eindeutig fixieren lassen, dass man ein einzelnes, beliebig gewähltes schraffiertes Dreieck der in Rede stehenden Einteilungen dem Ausgangsdreieck der Modulteilung zuweist. Dadurch werden nämlich in den Ecken dieses letzteren Dreiecks für den betreffenden Hauptmodul drei wohlbestimmte Werte vorgeschrieben, und durch Angabe solcher Werte in drei Punkten des Polygons ist nach \Go{de-f-I-591}{p. 591} ganz allgemein der Hauptmodul einer Untergruppe \(p=0\) zu fixieren. In diesem Sinne hat es sich als zweckmässig erwiesen, von \Go{de-fig-1-012}{Fig. 12} das links unten befindliche Dreieck dem Ausgangsdreieck der Modulteilung zuzuweisen, von \Go{de-fig-1-028}{Fig. 28} desgleichen das rechts oberhalb befindliche, von \Go{de-fig-1-014}{Fig. 14} wiederum das \NFolio{I}{613}am weitesten rechts oberhalb der reellen Axe liegende Dreieck und endlich von \Go{de-fig-1-030}{Fig. 30} dasjenige Dreieck, welches sich zunächst am Punkte \(\zeta=0\) unterhalb an die reelle \(\zeta\)-Axe anhängt. Es ist nicht schwer zu sehen\Fn{Man ziehe nötigenfalls auch noch die \Go{de-fig-1-080}{Figuren 80} u. f., \Go{de-f-I-354}{p. 354}, zum Gebrauch heran.}, dass wir die Moduln (1) gleichfalls gerade in dieser Weise fixieren, wenn wir an Stelle der eben gegebenen geometrischen Bestimmungen die abstracten Forderungen setzen, wie sie das nachfolgende Formelsystem ausdrückt:
\[\begin{array}{lll} \lambda(i\infty)=\infty, & \lambda(0)=0, & \lambda(1)=1, \\ \xi(i\infty)=\infty, & \xi(0)=1, & \xi(1)=\varrho^2, \\ \mu(i\infty)=\infty, & \mu(0)=1, & \mu(2)=-1, \\ \zeta(i\infty)=0, & \zeta(0)=\varepsilon+\varepsilon^4, & \zeta\left(\frac{2}{5}\right)=\infty, \end{array} \tag{2}\]
\(\varepsilon\) dabei als complexe fünfte Einheitswurzel \(e^{\frac{2i\pi}{5}}\) gedacht.

Die so fixierten Galois'schen Hauptmoduln sind mit \(J\) durch Gleichungen verbunden, welche man unter (5) \Go{de-f-I-15}{p. 15}, (1) \Go{de-f-I-104}{p. 104}, (4) \Go{de-f-I-20}{p. 20}, sowie endlich \Go{de-f-I-105}{p. 105} unten nachsehen wolle. Es sind dies einfach die Gleichungen der regulären Körper, die, wie schon gesagt, gegenwärtig unsere Galois'schen Probleme \(\mu^{\text{ten}}\) Grades zum Ausdruck bringen.

Wir verwenden diese Gleichungen zur Ableitung einiger Näherungsformeln, die wir bei späteren Rechnungen oft brauchen werden. Nach \Go{de-f-I-587}{p. 587} lässt sich eine zur \(n^{\text{ten}}\) Classe gehörende Modulfunction für die Umgebung von \(\omega=i\infty\) in eine Reihe nach ansteigenden ganzen Potenzen von \(r^{\frac{1}{n}}\) entwickeln. Wir wollen für unsere Hauptmoduln (1) jeweils die ersten Glieder dieser Reihenentwicklungen kennen lernen. Wie wir hierbei verfahren, erläutern wir für \(\lambda(\omega)\) ausführlich. Bei \(\omega=i\infty\) wird \(\lambda\) zufolge (2) unendlich, und also giebt (5) \Go{de-f-I-15}{p. 15} näherungsweise \(J=\frac{4}{27}\lambda^2\). Nun erinnere man sich auf der anderen Seite an die Formeln (2) \Go{de-f-I-127}{p. 127} etc., die für den gedachten Punkt \(\omega\) als Näherungswerte von \(g_2\), \(g_3\), \(\Delta\) die folgenden gaben:
\[g_2=\frac{1}{12}\left(\frac{2\pi}{\omega_2}\right)^4,\quad g_3=\frac{1}{216}\left(\frac{2\pi}{\omega_2}\right)^6,\quad \Delta=\left(\frac{2\pi}{\omega_2}\right)^{12} r, \tag{3}\]
und entwickle aus ihnen die auch schon wiederholt angegebene Näherung:
\[J=\frac{g_2^3}{\Delta}=\frac{1}{12^3 r}. \tag{4}\]
Es folgt daraus für \(\lambda^2\) ohne weiteres \(\lambda^2=\frac{1}{2^8 r}\), woraus wir nun noch \(\lambda\) \NFolio{I}{614}zu berechnen haben. Aber auf der imaginären \(\omega\)-Axe wird unserer Festsetzung zufolge \(\lambda\) reell und negativ, während dortselbst \(r=e^{2\pi i\omega}\) reell und positiv ausfällt. Wir finden sonach\Fn{Unter \(r^{\frac{1}{n}}\) ist in der Folge stets die eindeutig bestimmte Grösse \(e^{\frac{2\pi i\omega}{n}}\) verstanden.}:
\[\lambda=-\frac{1}{16}r^{-\frac{1}{2}}. \tag{5}\]
In völlig entsprechender Weise gewinnen wir:
\[\xi=\frac{1}{3}r^{-\frac{1}{3}},\quad \mu=\frac{1}{2}r^{-\frac{1}{4}},\quad \zeta=r^{+\frac{1}{5}}. \tag{6}\]

Allgemein benennen wir fortan eine zur Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe gehörende (algebraische) Modulfunction als \emph{Congruenzmodul \(n^{\text{ter}}\) Stufe.} Wir haben dann vor allen Dingen den Satz auszusprechen: \emph{Die Congruenzmoduln \(2^{\text{ter}}\), \(3^{\text{ter}}\), \(4^{\text{ter}}\) und \(5^{\text{ter}}\) Stufe sind rationale Functionen bez. von \(\lambda\), \(\xi\), \(\mu\) und \(\zeta\), und entsprechend sind die Congruenzmoduln erster Stufe rationale Functionen von \(J\).} Im speciellen werden die mit dem einzelnen unserer Hauptmoduln gleichberechtigten Moduln linear in jenen darstellbar sein, und es entspringt hierbei nach \Go{de-f-I-603}{p. 603} die Aufgabe, die endlichen Gruppen \(G_6\), \(G_{12}\), \(G_{24}\) und \(G_{60}\) durch lineare Substitutionen unserer Galois'schen Hauptmoduln analytisch zum Ausdruck zu bringen. Wie wir diese (übrigens von „Ikos.“ her sehr bekannten) Substitutionen mit unseren hier zur Verfügung stehenden Mitteln in Erfahrung zu bringen haben, zeigen wir wieder am Beispiele \(\lambda(\omega)\). Um zuvörderst die der Modulsubstitution \(S\) entsprechende Substitution von \(\lambda\) zu berechnen, setzen wir an:
\[\lambda(\omega+1)=\frac{a\lambda(\omega)+b}{c\lambda(\omega)+d}.\]
Diese Gleichung besteht unabhängig von \(\omega\), und man setze demgemäss zuvörderst \(\omega=i\infty\), wo wir nach (2) \(\lambda(\omega+1)=\lambda(\omega)=\infty\) als zugehörige Werte haben. Damit diese zugleich unserem eben geschriebenen Ansatze genügen, muss im letzteren \(c=0\) sein, so dass wir einfacher
\[\lambda(\omega+1)=a\lambda(\omega)+b\]
haben werden. Hier setze man nun weiter \(\omega=0\) und findet unter Rücksicht auf (2) sofort \(b=1\), während endlich der Specialwert \(\omega=1\) unter Berücksichtigung von \(\lambda(2)=\lambda(0)=0\) für \(a\) den Wert \(-1\) giebt. In ganz ähnlicher Weise berechnet man der Substitution \(T\) \NFolio{I}{615}entsprechend \(\lambda\left(\frac{-1}{\omega}\right)\) als lineare Function von \(\lambda(\omega)\) und findet so insgesamt\Fn{Selbstverständlich hätten wir diese Substitutionen auch aus der Dreiecksteilung der \(\lambda\)-Ebene auf Grund unserer Bestimmungen über die Zuordnung derselben zur \(\omega\)-Halbebene able en\Sic{k107} können.}
\[\lambda(\omega+1)=1-\lambda(\omega),\quad \lambda\left(\frac{-1}{\omega}\right)=\frac{1}{\lambda(\omega)}. \tag{7}\]
Diese beiden Substitutionen, als \(S\) und \(T\) entsprechend, sind nun bekanntlich Erzeugende der \(G_6\), deren vollständige Aufstellung hiernach ohne Mühe geleistet werden könnte. Durch völlig analoge Überlegungen erhält man für die übrigen Galois'schen Hauptmoduln die nachfolgenden erzeugenden Substitutionen:
\[\begin{aligned} \xi(\omega+1)&=\varrho^2\xi(\omega), & \xi\left(\frac{-1}{\omega}\right)&=\frac{\xi(\omega)+2}{\xi(\omega)-1}, \\ \mu(\omega+1)&=-i\mu(\omega), & \mu\left(\frac{-1}{\omega}\right)&=\frac{\mu(\omega)+1}{\mu(\omega)-1}, \\ \zeta(\omega+1)&=\varepsilon\zeta(\omega), & \zeta\left(\frac{-1}{\omega}\right)&=\frac{-(\varepsilon-\varepsilon^4)\zeta(\omega)+(\varepsilon^2-\varepsilon^3)}{(\varepsilon^2-\varepsilon^3)\zeta(\omega)+(\varepsilon-\varepsilon^4)}. \end{aligned} \tag{8}\]

Die sechs aus (7) entspringenden, die \(G_6\) bildenden \(\lambda\)-Substitutionen sind „Ikos.“ p. 44 genannt, sowie von uns oben \Go{de-f-I-15}{p. 15} reproduciert. Die fertig ausgerechneten zwölf Substitutionen des \(\xi\) sind
\[\xi'=\varrho^i\xi,\quad \xi'=\varrho^i\cdot\frac{\xi+2\varrho^k}{\xi-\varrho^k},\quad (i, k=0, 1, 2).\]
Wir haben dieselben hier angeben müssen, da sie erst durch die unter (2) \Go{de-f-I-104}{p. 104} gegebene Transformation in die „Ikos.“ p. 43 Formel (30b) mitgeteilte Gestalt der Tetraedersubstitutionen übergehen. Die \(G_{24}\) und \(G_{60}\), welche für \(\mu\) und \(\zeta\) aus den unter (8) gegebenen Erzeugenden hervorgehen, haben endlich direct diejenige Gestalt, welche für die Oktaeder- und Ikosaedergruppe in den Formeln (31a) und (32) p. 43 von „Ikos.“ mitgeteilt ist.

\SecHead{\SecMark{1-3-4-s2}{§ 2. Einführung der zu den Galois'schen Hauptmoduln gehörenden Modulformen}}{§ 2.}{Einführung der zu den Galois'schen Hauptmoduln gehörenden Modulformen.}
Wir deuteten schon am Anfang des gegenwärtigen Kapitels an, dass es hier ganz wesentlich unsere Aufgabe sein soll, auch die Modulformen mit in Betracht zu ziehen. Wie wir die zu den Galois'schen Hauptmoduln gehörenden Modulformen einzuführen haben, ist nach Analogie von \Go{de-f-I-117}{p. 117} u. f. sofort evident: wir werden nämlich den Differentiationsprocess, wie er dort auf \(J(\omega)\) angewandt wurde, auf \(\lambda(\omega)\) etc. \NFolio{I}{616}zur Ausübung bringen\Fn{Die Durchführung der hier und in den nächsten Paragraphen gegebenen ormentheoretischen\Sic{k108} Entwicklungen rührt vom \Sp{Herausgeber} her.}. Sei \(\tau(\omega)\) irgend einer unserer vier Hauptmoduln, so gilt bei Anwendung irgend einer Modulsubstitution erster Art, wie wir wissen:
\[\tau\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\frac{a\tau(\omega)+b}{c\tau(\omega)+d}. \tag{1}\]
Indem wir unter \(\tau'\) die Ableitung von \(\tau\) nach dem jeweils beigesetzten Argumente verstehen, folgt aus (1) durch Differentiation nach \(\omega\):
\[\tau'\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)\cdot\frac{1}{(\gamma\omega+\delta)^2}=\frac{ad-bc}{(c\tau(\omega)+d)^2}\cdot\tau'(\omega).\]
Hier nehmen wir links und rechts die reciproken Werte, spalten zugleich \(\omega\) in \(\omega_1\) und \(\omega_2\) und ziehen endlich beiderseits die Quadratwurzel; es folgt auf dem Wege:
\[\pm\sqrt{ad-bc}\cdot\frac{\gamma\omega_1+\delta\omega_2}{\sqrt{\tau'\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)}}=c\cdot\frac{\omega_2\tau(\omega)}{\sqrt{\tau'(\omega)}}+d\cdot\frac{\omega_2}{\sqrt{\tau'(\omega)}}. \tag{2}\]

Um die Bedeutung der hier ausgeführten Wurzelziehung zu erläutern, gehen wir auf die Darstellung von \(J\) als rationale Function des Hauptmoduls \(\tau\) zurück: \(J=r(\tau)\). Durch Differentiation nach \(\omega\) folgt
\[\frac{dJ}{d\omega}=\frac{dr}{d\tau}\cdot\frac{d\tau}{d\omega},\]
woraus wir unter Benutzung von (3) \Go{de-f-I-118}{p. 118} berechnen:
\[\frac{\omega_2}{\sqrt{\frac{d\tau}{d\omega}}}=\frac{\sqrt{\pi i\Delta}}{3g_2\sqrt{g_3}}\cdot\sqrt{\frac{dr}{d\tau}}. \tag{3}\]
Hier steht rechter Hand \emph{eine algebraische Function der beiden Variabelen \(g_2\) und \(g_3\),} wie man aus den einzelnen Bestandteilen unserer Formel schliessen wolle: \emph{Es ist also auch die linke Seite von \((3)\) eine algebraische Function von \(g_2\) und \(g_3\).} Übrigens ist der Radicand \(\frac{d\tau}{d\omega}\) eine eindeutige Function von \(\omega\), die jedenfalls nur in solchen Punkten \(\omega\) verschwinden oder unendlich werden kann, in welchen die Abbildung der \(\tau\)-Ebene auf die \(\omega\)-Halbebene aufhört conform zu sein. Aber wir wissen, dass dies nur in den Spitzen geschieht, mit denen das zu \(\tau(\omega)\) gehörende Fundamentalpolygon an die reelle \(\omega\)-Axe heranreicht, und also besitzt die Quadratwurzel \(\sqrt{\tau'(\omega)}\) nur an gewissen Stellen der reellen \(\omega\)-Axe Verzweigungspunkte. Indem aber unsere Variabelen \(\omega_1\), \(\omega_2\) stets nur solche Veränderungen erleiden dürfen, bei denen \(\omega\) in die negative Halbebene jedenfalls niemals hineingelangt, ist das Umkreisen eines der \NFolio{I}{617}Verzweigungspunkte von \(\sqrt{\tau'(\omega)}\) von vornherein ausgeschlossen. Wir finden damit: \emph{Die auf der linken Seite von \((3)\) stehende algebraische Function von \(g_2\) und \(g_3\) ist innerhalb der ganzen positiven \(\omega\)-Halbebene eine \Sp{eindeutige} Function der beiden Variabelen \(\omega_1\), \(\omega_2\).} Diese eindeutige Function \(\frac{\omega_2}{\sqrt{\tau'(\omega)}}\) ist in den \(\omega_1\), \(\omega_2\) homogen von erster Dimension und bleibt, wie wir sogleich noch sehen werden, unverändert bei den homogenen Substitutionen einer gewissen Untergruppe. Sie hat also alle Eigenschaften, die nach \Go{de-f-I-144}{p. 144} eine \emph{elliptische Modulform} besitzen soll, eine Bezeichnung, welche wir demnach hinfort wieder aufnehmen werden.

Jetzt schreiben wir unter Anlehnung an Gleichung (2):
\[\tau_1(\omega_1, \omega_2)=\frac{\varkappa\omega_2\tau(\omega)}{\sqrt{\frac{d\tau}{d\omega}}},\quad \tau_2(\omega_1, \omega_2)=\frac{\varkappa\omega_2}{\sqrt{\frac{d\tau}{d\omega}}}, \tag{4}\]
wobei wir unter \(\varkappa\) eine im Einzelfall zweckmässig zu bestimmende numerische Constante verstehen. \emph{Wir haben dadurch \(\tau=\frac{\tau_1}{\tau_2}\) in den Quotienten zweier Modulformen erster Dimension \(\tau_1\), \(\tau_2\) zerlegt.} Aus den Formeln (2) und (1) aber entnehmen wir nun sofort:
\[\begin{aligned} \pm\sqrt{ad-bc}\cdot\tau_1(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)&=a\cdot\tau_1(\omega_1, \omega_2)+b\cdot\tau_2(\omega_1, \omega_2), \\ \pm\sqrt{ad-bc}\cdot\tau_2(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)&=c\cdot\tau_1(\omega_1, \omega_2)+d\cdot\tau_2(\omega_1, \omega_2). \end{aligned} \tag{5}\]
\emph{Bei Ausübung homogener Modulsubstitutionen erfahren sonach die Formen \(\tau_1\), \(\tau_2\) homogene binäre Substitutionen der Determinante \(1\), welche von sich aus direct zu den nicht-homogenen Substitutionen \((1)\) zurückführen.} Infolge des doppelten Vorzeichens auf der linken Seite von (5) entspricht dabei jeder Substitution (1) ein Paar nur durch das Vorzeichen der Coefficienten verschiedener Substitutionen (5). Dies entspricht aber genau dem Umstande, dass die nicht-homogene Substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) immer auf zwei homogene führt (cf. \Go{de-f-I-143}{p. 143}); \emph{der einen gehört das obere, der anderen das untere Zeichen in \((5)\) an,} denn in der That bedingt ja ein Zeichenwechsel von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) für unsere Modulformen \emph{erster} Dimension selbst einen Wechsel des Vorzeichens. \emph{Ingesamt\Sic{k109} entspringt sonach neben der \(G_\mu\) der Substitutionen \((1)\) eine homogene \(G_{2\mu}\) von Substitutionen \((5)\), und es gehören also die Modulformen \(\tau_1\), \(\tau_2\) zu einer homogenen Untergruppe \(\Gamma_{2\mu}\) des Index \(2\mu\).} Ob die so zu gewinnenden homogenen \(\Gamma_{2\mu}\) die \Go{de-f-I-394}{p. 394} definierten homogenen Hauptcongruenzgruppen der vorliegenden Stufen sind, oder wie sie sich sonst arithmetisch gestalten mögen, werden wir weiter unten zu untersuchen haben.

\NFolio{I}{618}\SecHead{\SecMark{1-3-4-s3}{§ 3. Endgültige Fixierung der Modulformen λ₁, λ₂ u. s. w}}{§ 3.}{Endgültige Fixierung der Modulformen \(\lambda_1\), \(\lambda_2\) u. s. w.}
Indem wir jetzt die allgemeinen Entwicklungen des vorigen Paragraphen im speciellen durchführen wollen, handelt es sich zuvörderst darum, die bei der Definition der Modulformen in (4) \Go{de-1-3-4-s2}{§ 2} hereingenommene numerische Constante \(\varkappa\) in zweckmässiger Weise zu fixieren. Im Hinblick auf sogleich durchzuführende Rechnungen schreiben wir in diesem Sinne:
\[\begin{aligned} \lambda_1&=-\frac{1+i}{\sqrt{2\pi}}\cdot\frac{\omega_2\lambda}{\sqrt{\frac{d\lambda}{d\omega}}}, & \lambda_2&=-\frac{1+i}{\sqrt{2\pi}}\cdot\frac{\omega_2}{\sqrt{\frac{d\lambda}{d\omega}}}, \\ \xi_1&=\frac{1-i}{2\sqrt{\pi}}\cdot\frac{\omega_2\xi}{\sqrt{\frac{d\xi}{d\omega}}}, & \xi_2&=\frac{1-i}{2\sqrt{\pi}}\cdot\frac{\omega_2}{\sqrt{\frac{d\xi}{d\omega}}}, \\ \mu_1&=\frac{1-i}{2\sqrt{2\pi}}\cdot\frac{\omega_2\mu}{\sqrt{\frac{d\mu}{d\omega}}}, & \mu_2&=\frac{1-i}{2\sqrt{2\pi}}\cdot\frac{\omega_2}{\sqrt{\frac{d\mu}{d\omega}}}, \\ \zeta_1&=\frac{1+i}{\sqrt{20\pi}}\cdot\frac{\omega_2\zeta}{\sqrt{\frac{d\zeta}{d\omega}}}, & \zeta_2&=\frac{1+i}{\sqrt{20\pi}}\cdot\frac{\omega_2}{\sqrt{\frac{d\zeta}{d\omega}}}, \end{aligned} \tag{1}\]
wobei die in die numerischen Bestandteile eingehenden Quadratwurzeln stets positiv genommen sein sollen. Aber auch so bringen die Wurzeln \(\sqrt{\frac{d\lambda}{d\omega}}\), \(\sqrt{\frac{d\xi}{d\omega}}\), \(\cdots\) jeweils noch eine Zweideutigkeit mit sich, über welche wir in üblicher Weise dadurch zu entscheiden haben, dass wir für einen beliebigen in der positiven Halbebene zu wählenden Punkt \(\omega\) die betreffenden Werte \(\sqrt{\frac{d\lambda}{d\omega}}\), \(\cdots\) auch dem Vorzeichen nach endgültig fixieren; nur erst dann haben wir in (1) mit eindeutig bestimmten Modulformen zu thun. Wir verfahren zu diesem Ende so, dass wir aus (5) und (6) \Go{de-f-I-614}{p. 614} die Näherungswerte der Moduln (1) bei Annäherung an den Punkt \(\omega=i\infty\) des Ausgangsdreiecks berechnen, wobei dann im einzelnen der vier Fälle das fragliche Vorzeichen in der einen oder anderen Weise nach Willkür zu wählen ist. Mögen wir in diesem Sinne die folgenden Näherungsformeln haben:
\[\begin{aligned} \lambda_1&=\frac{\omega_2}{4\pi}r^{-\frac{1}{4}}, & \lambda_2&=-\frac{4\omega_2}{\pi}r^{\frac{1}{4}}, \\ \xi_1&=\frac{\omega_2}{2\pi}r^{-\frac{1}{6}}, & \xi_2&=\frac{3\omega_2}{2\pi}r^{\frac{1}{6}}, \end{aligned} \tag{2}\]
\NFolio{I}{619}\[\begin{aligned} \mu_1&=\frac{\omega_2}{2\pi}r^{-\frac{1}{8}}, & \mu_2&=\frac{\omega_2}{\pi}r^{\frac{1}{8}}, \\ \zeta_1&=\frac{\omega_2}{2\pi}r^{\frac{1}{10}}, & \zeta_2&=\frac{\omega_2}{2\pi}r^{-\frac{1}{10}}. \end{aligned} \tag{2}\]
\emph{Hiermit sind unsere Modulformen \(\lambda_1\), \(\lambda_2\), \(\cdots\) eindeutig bestimmt.}

Die binären Substitutionen unserer Moduln sind im vorigen Paragraphen nur erst insoweit bestimmt, dass noch ein Vorzeichen in den betreffenden Formeln fraglich blieb. Es ist hier der Ort, in diesem Betracht zu entscheiden, und wir wollen zu dem Ende für unsere vier Modulsysteme die den homogenen Substitutionen \(S\) und \(T\):
\[\begin{array}{lll} S: & \omega_1'=\omega_1+\omega_2, & \omega_2'=\omega_2, \\ T: & \omega_1'=-\omega_2, & \omega_2'=\omega_1 \end{array} \tag{3}\]
entsprechenden binären Substitutionen endgültig bestimmen, aus denen sich dann die übrigen in bekannter Weise erzeugen lassen. Für die Substitution \(S\) folgt bei \(\lambda_1\), \(\lambda_2\) zufolge der Formeln (7) \Go{de-f-I-615}{p. 615} und (5) \Go{de-f-I-617}{p. 617} jedenfalls der Ansatz:
\[\pm i\lambda_1'=-\lambda_1+\lambda_2,\quad \pm i\lambda_2'=\lambda_2.\]
Aber aus (2) folgt für \(\lambda_2\) bei \(\omega=i\infty\) der Wert \(\lambda_2=-\frac{4\omega_2}{\pi}\cdot e^{\frac{\pi i\omega}{2}}\). Wendet man hierauf die homogene Substitution \(S\) an, d. h. lässt man bei unverändertem \(\omega_2\) den Betrag von \(\omega\) um 1 wachsen, so nimmt jener Näherungswert ersichtlich den Factor \(i\) an: \(\lambda_2'=i\lambda_2\). Es gelten also in dem geschriebenen Ansatz die unteren Zeichen, so dass der Substitution \(S\) die nachfolgende Substitution der \(\lambda_1\), \(\lambda_2\) zugehört:
\[-i\lambda_1'=-\lambda_1+\lambda_2,\quad -i\lambda_2'=\lambda_2.\]
Nach den wiederholt genannten Formeln haben wir weiter für \(T\):
\[\pm i\lambda_1'=\lambda_2,\quad \pm i\lambda_2'=\lambda_1,\]
und um hier über das Vorzeichen zu entscheiden, verfahren wir folgendermassen. Wir berechnen durch Combination der letzten Formel mit der bereits für \(S\) gefundenen:
\[\begin{aligned} \lambda_1(\omega_1-\omega_2, \omega_1)&=\pm\lambda_1(\omega_1, \omega_2)\mp\lambda_2(\omega_1, \omega_2), \\ \lambda_2(\omega_1-\omega_2, \omega_1)&=\pm\lambda_1(\omega_1, \omega_2), \end{aligned}\]
wobei die oberen Zeichen den oberen im Ansatz für \(T\), die unteren aber den unteren entsprechen. Jetzt aber hat die Modulsubstitution \(\omega_1'=\omega_1-\omega_2\), \(\omega_2'=\omega_1\) die Periode sechs; dasselbe muss von der zugehörigen \(\lambda\)-Substitution gelten, da die \(\lambda_1\), \(\lambda_2\) von erster Dimension sind, und nun berechnet man leicht, dass dies nur für die oberen Zeichen der letzten Formel eintritt. Genau die nämlichen Überlegungen führen \NFolio{I}{620}in den drei übrigen Fällen fast ebenso schnell zum Ziele, \emph{und wir erhalten solchergestalt insgesamt als Erzeugende \(S\), \(T\) unserer hier in Rede stehenden homogenen Gruppen \(G_{12}\), \(G_{24}\), \(G_{48}\), \(G_{120}\):}
\[\lambda:\left\{\begin{aligned} S:&& -i\lambda_1'&=-\lambda_1+\lambda_2, & -i\lambda_2'&=\lambda_2, \\ T:&& i\lambda_1'&=\lambda_2, & i\lambda_2'&=\lambda_1, \end{aligned}\right. \tag{4}\]
\[\xi:\left\{\begin{aligned} S:&& \xi_1'&=-\varrho\xi_1, & \xi_2'&=-\varrho^2\xi_2, \\ T:&& -i\sqrt{3}\xi_1'&=\xi_1+2\xi_2, & -i\sqrt{3}\xi_2'&=\xi_1-\xi_2, \end{aligned}\right. \tag{5}\]
\[\mu:\left\{\begin{aligned} S:&& \frac{1-i}{\sqrt{2}}\mu_1'&=-i\mu_1, & \frac{1-i}{\sqrt{2}}\mu_2'&=\mu_2, \\ T:&& i\sqrt{2}\mu_1'&=\mu_1+\mu_2, & i\sqrt{2}\mu_2'&=\mu_1-\mu_2, \end{aligned}\right.\text{\Sic{k348}\Sic{k349}} \tag{6}\]
\[\zeta:\left\{\begin{aligned} S:&& \zeta_1'&=-\varepsilon^3\zeta_1, & \zeta_2'&=-\varepsilon^2\zeta_2, \\ T:&& \sqrt{5}\zeta_1'&=-(\varepsilon-\varepsilon^4)\zeta_1+(\varepsilon^2-\varepsilon^3)\zeta_2, \\ && \sqrt{5}\zeta_2'&=(\varepsilon^2-\varepsilon^3)\zeta_1+(\varepsilon-\varepsilon^4)\zeta_2. \end{aligned}\right. \tag{7}\]

\SecHead{\SecMark{1-3-4-s4}{§ 4. Relationen zwischen den Modulformen λ₁, λ₂ etc. und g₂, g₃. Die Formenprobleme}}{§ 4.}{Relationen zwischen den Modulformen \(\lambda_1\), \(\lambda_2\) etc. und \(g_2\), \(g_3\). Die Formenprobleme.}
Bevor wir die zu den Modulformen \(\lambda_1\), \(\lambda_2\) etc. gehörenden homogenen Untergruppen bestimmen, erledigen wir einige weitere sich hier anschliessende Untersuchungen. Vor allem soll es sich um explicite Aufstellung derjenigen Relationen handeln, durch welche die Modulformen erster Stufe \(g_2\), \(g_3\) mit unseren \(\lambda_1\), \(\lambda_2\) etc. verknüpft sind; durch diese Relationen können wir dann geradezu \(\lambda_1\), \(\lambda_2\) etc. als algebraische Functionen von \(g_2\), \(g_3\) definiert ansehen. Die Rechnungen, welche wir zu solchem Ende anzustellen haben, sind wiederum in allen vier Fällen im Wesen übereinstimmend, so dass es genügen wird, wenn wir sie im ersten Falle der \(\lambda_1\), \(\lambda_2\) ausführlich mitteilen.

Indem wir die Gleichung zwischen \(\lambda\) und \(J\) unter durchgängigem Gebrauch der Modulformen schreiben, lautet sie:
\[\begin{aligned} g_2^3:27g_3^2:\Delta=4(\lambda_1^2-\lambda_1\lambda_2+\lambda_2^2)^3&:(2\lambda_1^3-3\lambda_1^2\lambda_2-3\lambda_1\lambda_2^2+2\lambda_2^3)^2 \\ &:27(\lambda_1\lambda_2(\lambda_1-\lambda_2))^2. \end{aligned}\]
Unter Einführung eines von \(\omega_1\), \(\omega_2\) abhängig zu denkenden Proportionalitätsfactors \(\sigma\) spalten wir diese fortlaufende Proportion in die drei Gleichungen:
\[\begin{aligned} 4(\lambda_1^2-\lambda_1\lambda_2+\lambda_2^2)^3&=g_2^3\cdot\sigma(\omega_1, \omega_2), \\ (2\lambda_1^3-3\lambda_1^2\lambda_2-3\lambda_1\lambda_2^2+2\lambda_2^3)^2&=27g_3^2\cdot\sigma(\omega_1, \omega_2), \\ 27(\lambda_1\lambda_2(\lambda_1-\lambda_2))^2&=\Delta\cdot\sigma(\omega_1, \omega_2). \end{aligned} \tag{1}\] \NFolio{I}{621}Bei den Dimensionen der Modulformen \(g_2\), \(g_3\), \(\Delta\) in \(\omega_1\), \(\omega_2\) erkennt man auf Grund von (1) in \(\sigma\) eine Modulform 18\textsuperscript{ter} Dimension, und also wird \(\Delta^3\sigma^2\) von der nullten Dimension, d. i. eine Modulfunction sein. Wir gewinnen auf Grund der letzten Gleichung (1) für dieselbe sofort die Darstellung:
\[\Delta^3\sigma^2=3^6\cdot\Delta\cdot(\lambda_1, \lambda_2(\lambda_1-\lambda_2))^4.\text{\Sic{k110}}\]
Hier ist \(\Delta\) jedenfalls Modulform erster Stufe (cf. (6) \Go{de-f-I-118}{p. 118}), und man berechnet auf Grund von (4) \Go{de-f-I-620}{p. 620} ohne weiteres, dass auch der andere Bestandteil auf der rechten Seite der letzten Gleichung bei den Operationen \(S\) und \(T\) unverändert bleibt. Dieserhalb ist \(\Delta^3\sigma^2\) Modulfunction erster Stufe und als solche rational in \(J\):
\[\Delta^3\sigma^2=3^6\cdot\Delta\cdot(\lambda_1\lambda_2(\lambda_1-\lambda_2))^4=R(J).\]

Man wolle nun überlegen, an welchen Stellen diese Modulfunction erster Stufe im Ausgangsdreieck unendlich zu werden vermag. Es ist solches höchstens bei \(\omega=i\infty\) möglich; denn in allen übrigen Punkten des Ausgangsdreiecks sind (cf. \Go{de-f-I-128}{p. 128}, 617) \(\Delta\), \(\lambda_1\), \(\lambda_2\) einzeln endlich\Fn{Wir gehen hierbei von der Voraussetzung aus, dass die homogenen Variabelen \(\omega_1\), \(\omega_2\) auf durchaus endliche Werte eingeschränkt werden sollen.}. Aber bei \(\omega=i\infty\) findet sich aus (3) \Go{de-f-I-613}{p. 613} und (2) \Go{de-f-I-618}{p. 618} als Wert unserer Modulfunction einfach \(2^4\cdot 3^6\). Dieselbe wird hiernach im ganzen Ausgangsdreieck nicht unendlich und ist also nach wohlbekannten Sätzen mit einer Constanten identisch. Den Wert dieser Constanten aber haben wir gerade zu \(2^4\cdot 3^6\) bestimmt. Man berechnet so ohne weiteres
\[\sigma=\frac{108}{(\sqrt{\Delta})^3}\]
und erhält aus (1) die endgültigen Formeln:
\[\lambda:\left\{\begin{aligned} \lambda_1^2-\lambda_1\lambda_2+\lambda_2^2&=\frac{3g_2}{\sqrt{\Delta}}, \\ 2\lambda_1^3-3\lambda_1^2\lambda_2-3\lambda_1\lambda_2^2+2\lambda_2^3&=\frac{54g_3}{\sqrt{\Delta\sqrt{\Delta}}}, \\ \lambda_1\lambda_2(\lambda_1-\lambda_2)&=-\frac{2}{\sqrt[4]{\Delta}}. \end{aligned}\right. \tag{2}\]

Hierbei haben wir noch zwei Bemerkungen zu machen: Man sieht erstlich, dass wir aus den Gleichungen (1) beim Fortgang zu (2) jeweils beiderseits die dritte bez. zweite Wurzel gezogen haben. Damit entspringt die merkwürdige Thatsache, die wir sogleich noch näher zu verfolgen haben werden, \emph{dass \(\sqrt[4]{\Delta}\) eine eindeutige Modulform ist.} \NFolio{I}{622}Jedenfalls aber ist \(\sqrt[4]{\Delta}\) erst dann eine \emph{bestimmte} Modulform, wenn wir ihren Wert etwa für \(\omega=i\infty\) unter den offen stehenden vier Möglichkeiten in einer Weise wählen. Wir schreiben in diesem Sinne als Näherungswert bei \(\omega=i\infty\): \(\sqrt[4]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^3 r^{\frac{1}{4}}\) und benutzen für die sogleich zu betrachtende dritte Wurzel \(\sqrt[3]{\Delta}\), von der übrigens ganz ähnliche Bemerkungen gelten, \(\sqrt[3]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^4 r^{\frac{1}{3}}\). Nur unter dieser Voraussetzung sind die Formeln (2), sowie die sogleich unter (3) und (4) mitzuteilenden Relationen correct. --- Eine zweite Bemerkung betrifft die auf den rechten Seiten von (2) auftretenden numerischen Factoren. Der Zahlwert derselben ist offenbar durch die Auswahl der numerischen Factoren \(\varkappa\) (Formel (4), \Go{de-f-I-617}{p. 617}) bedingt, welche wir in die Definition unserer Modulformen \(\lambda_1\), \(\lambda_2\) mit hineinnahmen. In der That haben wir \(\varkappa\) oben so bestimmt, dass die drei Coefficienten auf den rechten Seiten von (2) möglichst kleine, aber durchgehends ganzzahlige Werte bekommen; und es wurden auch bei den übrigen Modulformen \(\xi_1\), \(\xi_2\) u. s. w. die bezüglichen numerischen Factoren im Hinblick auf die unten stehenden Relationen (3) etc. nach dem gleichen Gesichtspunkte gewählt.

Nach dieser ausführlichen Besprechung des ersten Falles genügt es, bei den drei übrigen nur noch kurz die den Gleichungen (2) entsprechenden Relationen zusammenzustellen. Wir finden:
\[\xi:\left\{\begin{aligned} \xi_1^4+8\xi_1\xi_2^3&=\frac{12g_2}{(\sqrt[3]{\Delta})^2}, \\ \xi_1^6-20\xi_1^3\xi_2^3-8\xi_2^6&=\frac{216g_3}{\Delta}, \\ \xi_1^3\xi_2-\xi_2^4&=\frac{3}{\sqrt[3]{\Delta}}, \end{aligned}\right. \tag{3}\]
\[\mu:\left\{\begin{aligned} \mu_1^8+14\mu_1^4\mu_2^4+\mu_2^8&=\frac{12g_2}{\Delta}, \\ \mu_1^{12}-33\mu_1^8\mu_2^4-33\mu_1^4\mu_2^8+\mu_2^{12}&=\frac{216g_3}{\Delta\sqrt{\Delta}}, \\ \mu_1\mu_2(\mu_1^4-\mu_2^4)&=\frac{2}{\sqrt{\Delta}}, \end{aligned}\right. \tag{4}\]
\[\zeta:\left\{\begin{aligned} -(\zeta_1^{20}+\zeta_2^{20})+228(\zeta_1^{15}\zeta_2^5-\zeta_1^5\zeta_2^{15})-494\zeta_1^{10}\zeta_2^{10}&=-\frac{12g_2}{\Delta^2}, \\ (\zeta_1^{30}+\zeta_2^{30})+522(\zeta_1^{25}\zeta_2^5-\zeta_1^5\zeta_2^{25})-10005(\zeta_1^{20}\zeta_2^{10}+\zeta_1^{10}\zeta_2^{20})&=\frac{216g_3}{\Delta^3}, \\ \zeta_1\zeta_2(\zeta_1^{10}+11\zeta_1^5\zeta_2^5-\zeta_2^{10})&=-\frac{1}{\Delta}. \end{aligned}\right. \tag{5}\]

\NFolio{I}{623}Wenn wir durch die Relationen zwischen \(J\) und \(\lambda\) u. s. w. die den vier in Rede stehenden Hauptcongruenzgruppen entsprechenden Galois'schen Probleme der Grade 6, 12, 24 und 60 definieren konnten, so können wir jetzt die vier ihnen entsprechenden \emph{Formenprobleme}\Fn{Vergl. darüber „Ikos.“ p. 63 u. f.} durch die vier Gleichungssysteme (2) bis (5) formuliert denken. Dabei sind \(g_2\), \(g_3\) ihrem Zahlwerte nach beliebig gegeben, während \(\sqrt[3]{\Delta}\) und \(\sqrt[4]{\Delta}\) unter Beobachtung der Relation \(\Delta=g_2^3-27g_3^2\) gewählt werden müssen; gesucht sind die zugehörigen Wertsysteme \(\lambda_1\), \(\lambda_2\) bez. \(\xi_1\), \(\xi_2\) etc. Wir werden in sofort verständlicher Weise sagen, \emph{dass wir hier Galois'sche Formenprobleme der Grade \(12\), \(24\), \(48\) und \(120\) vor uns haben, deren bezügliche Gruppen durch die homogenen \(G_{12}\), \(G_{24}\), \(G_{48}\) und \(G_{120}\) gegeben sind.}

Über alle weiteren Entwicklungen betreffs dieser Probleme, sowie betreffs der Gestalt der Relationen (2) etc. verweisen wir auf die bezüglichen Mitteilungen in den Vorlesungen über das Ikosaeder.

\SecHead{\SecMark{1-3-4-s5}{§ 5. Die eindeutigen Modulformen √[3]Δ, √[4]Δ und √[12]Δ}}{§ 5.}{Die eindeutigen Modulformen \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\) und \(\sqrt[12]{\Delta}\).}
Besonders wichtige Folgerungen knüpfen sich, wie wir bereits andeuteten, an die beiden dritten unter (2) und (3) des vorigen Paragraphen gegebenen Relationen. Wir entnehmen aus denselben:
\[\sqrt[3]{\Delta}=\frac{3}{\xi_1^3\xi_2-\xi_2^4},\quad \sqrt[4]{\Delta}=-\frac{2}{\lambda_1\lambda_2(\lambda_1-\lambda_2)}, \tag{1}\]
und durch deren Division:
\[\sqrt[12]{\Delta}=-\frac{3\lambda_1\lambda_2(\lambda_1-\lambda_2)}{2\xi_2(\xi_1^3-\xi_2^3)}, \tag{2}\]
so dass sich der merkwürdige Satz ergiebt: \emph{Die zwölfte Wurzel aus der Discriminante \(\Delta\), welche übrigens hier dadurch endgültig definiert ist, dass bei \(\omega=i\infty\) näherungsweise}
\[\sqrt[12]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)r^{\frac{1}{12}}\]
\emph{zutrifft, ist eine eindeutige elliptische Modulform; ein Gleiches gilt dann ohne weiteres auch von \(\sqrt[3]{\Delta}\) und \(\sqrt[4]{\Delta}\).}

Die hiermit gewonnenen Modulformen können sich gegenüber homogenen Modulsubstitutionen höchstens noch um multiplicative 12\textsuperscript{te} bez. 3\textsuperscript{te} und 4\textsuperscript{te} Einheitswurzeln ändern, und wir wollen in diesem Betracht vorerst ihr Verhalten bei Ausübung der homogenen Operationen \(S\) und \(T\) in Erfahrung bringen. Die Darstellungen (1) und (2) \NFolio{I}{624}geben uns hier auf Grund der Formeln (4) und (5) \Go{de-f-I-620}{p. 620} durch mühelose Rechnung die nachfolgenden Resultate:
\[\sqrt[3]{\Delta}(\omega_1+\omega_2, \omega_2)=\varrho\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2),\quad \sqrt[3]{\Delta}(-\omega_2, \omega_1)=\sqrt[3]{\Delta}(\omega_1, \omega_2), \tag{3}\]
\[\sqrt[4]{\Delta}(\omega_1+\omega_2, \omega_2)=i\cdot\sqrt[4]{\Delta}(\omega_1, \omega_2),\quad \sqrt[4]{\Delta}(-\omega_2, \omega_1)=i\cdot\sqrt[4]{\Delta}(\omega_1, \omega_2), \tag{4}\]
aus deren Division wir dann weiter folgern:
\[\begin{aligned} \sqrt[12]{\Delta}(\omega_1+\omega_2, \omega_2)&=e^{\frac{\pi i}{6}}\cdot\sqrt[12]{\Delta}(\omega_1, \omega_2), \\ \sqrt[12]{\Delta}(-\omega_2, \omega_1)&=-i\cdot\sqrt[12]{\Delta}(\omega_1, \omega_2). \end{aligned} \tag{5}\]
Durch Wiederholung der Operation \(T\) folgern wir im speciellen
\[\begin{gathered} \sqrt[3]{\Delta}(-\omega_1, -\omega_2)=\sqrt[3]{\Delta}(\omega_1, \omega_2),\quad \sqrt[4]{\Delta}(-\omega_1, -\omega_2)=-\sqrt[4]{\Delta}(\omega_1, \omega_2), \\ \sqrt[12]{\Delta}(-\omega_1, -\omega_2)=-\sqrt[12]{\Delta}(\omega_1, \omega_2). \end{gathered}\]
Es stimmt dies Resultat mit dem Umstande überein, \emph{dass wir in \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\) und \(\sqrt[12]{\Delta}\) Modulformen der Dimension \((-4)\) bez. \((-3)\) und \((-1)\) besitzen,} was ja aus der Dimension \((-12)\) von \(\Delta\) selbst von vornherein bekannt ist.

Bevor wir vom allgemeinen Ausdruck für die Einheitswurzel handeln, um welche sich die einzelne unserer drei Modulformen bei einer beliebigen Modulsubstitution ändert, mögen wir die homogenen Untergruppen aufstellen, welche zu \(\sqrt[3]{\Delta}\) und \(\sqrt[4]{\Delta}\) gehören, womit dann zugleich die zu \(\sqrt[12]{\Delta}\) gehörende homogene Gruppe gewonnen sein wird. Zu \(\sqrt[3]{\Delta}\) wird ersichtlich eine \(\Gamma_3\) vom Index drei, zu \(\sqrt[4]{\Delta}\) eine homogene \(\Gamma_4\) gehören. Jetzt bemerke man, dass zur einzelnen dieser beiden Untergruppen mit der Substitution \(v\) auch jede Substitution \(V^{-1}vV\) gehört, unter \(V\) eine ganz beliebige Modulsubstitution verstanden; man folgert dies ohne Mühe aus dem Umstande, dass unsere Moduln bei Ausübung von \(V\) nur einen von \(\omega\) unabhängigen Factor annehmen. Constatieren wir also: \emph{Die beiden zu \(\sqrt[3]{\Delta}\) und \(\sqrt[4]{\Delta}\) gehörenden homogenen Gruppen \(\Gamma_3\) und \(\Gamma_4\) sind ausgezeichnete Untergruppen.} Nach den beiden ersten Gleichungen (3) und (4) ist in \(\Gamma_3\) die Operation \(S^3\), in \(\Gamma_4\) aber \(S^4\) enthalten, und es finden sich demnach auch alle mit \(S^3\) gleichberechtigten Operationen in \(\Gamma_3\), wie alle mit \(S^4\) gleichberechtigten in \(\Gamma_4\). Sofort entspringt daraus auf Grund früherer Sätze: In \(\Gamma_3\) ist die homogene Hauptcongruenzgruppe dritter, in \(\Gamma_4\) ebendiese Gruppe vierter Stufe enthalten. Wir können das auch dahin aussprechen: \emph{Die Formen \(\sqrt[3]{\Delta}\) und \(\sqrt[4]{\Delta}\) sind Congruenzmoduln dritter bez. vierter Stufe, und eben deshalb ist \(\sqrt[12]{\Delta}\) ein Congruenzmodul der zwölften Stufe.}

Zur endgültigen Bestimmung der \(\Gamma_3\) und \(\Gamma_4\) bemerke man, dass \NFolio{I}{625}die homogene Operation \(T^2\) wohl in \(\Gamma_3\), aber nicht in \(\Gamma_4\) enthalten ist. Es folgt in bekannter Weise, dass der \(\Gamma_3\) eine nicht-homogene ausgezeichnete \(\Gamma_3\), der \(\Gamma_4\) aber eine nicht-homogene ausgezeichnete \(\Gamma_2\) zugeordnet ist. Da muss nun diese nicht-homogene \(\Gamma_3\) der dritten Stufe, modulo 3 reduciert, innerhalb der hier in Betracht kommenden \(G_{12}\) vom Tetraedertypus eine ausgezeichnete \(G_4\) ergeben, während entsprechend die nicht-homogene \(\Gamma_2\) in der zur vierten Stufe gehörenden nicht-homogenen \(G_{24}\) vom Oktaedertypus eine ausgezeichnete \(G_{12}\) ergeben wird. Aber in jener \(G_{12}\) giebt es nur eine ausgezeichnete \(G_4\), nämlich die in ihr enthaltene Vierergruppe, welche sich neben der Identität aus den Operationen der Periode zwei der \(G_{12}\) zusammensetzt, und innerhalb der \(G_{24}\) giebt es nur eine ausgezeichnete \(G_{12}\), nämlich die in ihr enthaltene Tetraedergruppe. Indem wir also daran erinnern, dass in der \(G_{12}\) der modulo 3 incongruenten Substitutionen die Operationen der Periode zwei durch \(\alpha+\delta\equiv 0, \Mod{3}\) charakterisiert sind, folgt erstlich: \emph{Die Modulform \(\sqrt[3]{\Delta}\) bleibt bei allen modulo \(3\) mit einem der folgenden acht Typen:}
\[\begin{array}{llll} \begin{pmatrix} +1, & 0 \\ 0, & +1 \end{pmatrix}, & \begin{pmatrix} 0, & -1 \\ +1, & 0 \end{pmatrix}, & \begin{pmatrix} +1, & +1 \\ +1, & +2 \end{pmatrix}, & \begin{pmatrix} +2, & +1 \\ +1, & +1 \end{pmatrix}, \\ \begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}, & \begin{pmatrix} 0, & +1 \\ -1, & 0 \end{pmatrix}, & \begin{pmatrix} -1, & -1 \\ -1, & -2 \end{pmatrix}, & \begin{pmatrix} -2, & -1 \\ -1, & -1 \end{pmatrix} \end{array} \tag{6}\]
\emph{congruenten homogenen Modulsubstitutionen und nur bei diesen unverändert} (was man übrigens auch leicht durch directe Verwendung der Formeln (3) ableiten kann). Für \(\sqrt[4]{\Delta}\) charakterisieren wir zunächst die vorhin genannte ausgezeichnete \(\Gamma_2\), die übrigens, wie man sofort überblicken wird, zur eindeutigen Modulform \(\sqrt{\Delta}\) gehört\Fn{Mit deren Hülfe sich die Modulfunction \(\frac{g_3}{\sqrt{\Delta}}\) zusammensetzt.}. Die in Rede stehende nicht-homogene \(\Gamma_2\) reduciert sich modulo 4 auf die zwölf Typen:
\[\begin{array}{llll} \begin{pmatrix} +1, & 0 \\ 0, & +1 \end{pmatrix}, & \begin{pmatrix} -1, & +2 \\ 0, & -1 \end{pmatrix}, & \begin{pmatrix} -1, & 0 \\ +2, & -1 \end{pmatrix}, & \begin{pmatrix} +1, & +2 \\ +2, & +5 \end{pmatrix}, \\ \begin{pmatrix} -1, & -1 \\ +1, & 0 \end{pmatrix}, & \begin{pmatrix} +1, & +3 \\ -1, & -2 \end{pmatrix}, & \begin{pmatrix} +3, & +1 \\ -1, & 0 \end{pmatrix}, & \begin{pmatrix} -3, & -7 \\ +1, & +2 \end{pmatrix}, \\ \begin{pmatrix} 0, & +1 \\ -1, & -1 \end{pmatrix}, & \begin{pmatrix} 0, & -1 \\ +1, & +3 \end{pmatrix}, & \begin{pmatrix} -2, & -1 \\ +3, & +1 \end{pmatrix}, & \begin{pmatrix} +2, & +5 \\ -3, & -7 \end{pmatrix}. \end{array} \tag{7}\]
In der That bilden diese zwölf Substitutionen, nicht-homogen aufgefasst, mod. 4 eine Untergruppe \(G_{12}\) innerhalb der \(G_{24}\), und man \NFolio{I}{626}erkennt an dieser \(G_{12}\) auch leicht den Tetraedertypus, indem sich diese Gruppe nämlich aus ihren beiden Substitutionen
\[V_3\equiv\begin{pmatrix} -1, & -1 \\ 1, & 0 \end{pmatrix},\quad V_2\equiv\begin{pmatrix} -1, & 2 \\ 0, & -1 \end{pmatrix},\quad \Mod{4}\]
erzeugen lässt, welche letztere den Bedingungen
\[V_3^3\equiv 1,\quad V_2^2\equiv 1,\quad (V_3V_2)^3\equiv 1 \tag{8}\]
genügen. Aber nun bemerke man, dass \(V_3\) und \(V_2\), unter den hier gewählten Vorzeichen ihrer Coefficienten als homogene Substitutionen gedeutet, gerade wieder den Bedingungen (8) genügen und sonach eine homogene Tetraedergruppe \(G_{12}\) erzeugen. Diese letztere \(G_{12}\) umfasst dann mod. 4 gerade die zwölf Typen (7), wenn wir dieselben unter den gewählten Vorzeichen der Coefficienten als homogene Substitutionen deuten, wie man solches sofort durch Rechnung zeigt\Fn{Der innerhalb der \(G_{24}\) enthaltenen nicht-homogenen \(G_{12}\) vom Tetraedertypus ist hiernach innerhalb der homogenen \(G_{48}\) eine \(G_{24}\) zugeordnet, in welcher letzteren sich aber wiederum eine homogene \(G_{12}\) aussondern lässt; letztere \(G_{12}\) steht zur ursprünglichen nicht-homogenen \(G_{12}\) im Verhältnis des holoedrischen Isomorphismus. Hiervon war bereits unter dem Texte der Seite 393 die Rede.}. Die so gewonnene homogene \(G_{12}\) führt nun zur Untergruppe \(\Gamma_4\) von \(\sqrt[4]{\Delta}\), weil sich nämlich \(\sqrt[4]{\Delta}\) bei den hier mit \(V_3\) und \(V_2\) bezeichneten homogenen Operationen nicht ändert; in der That kann sich \(\sqrt[4]{\Delta}\) bei der Operation \(V_3\) der Periode \emph{drei} nicht ändern, weil sie allgemein bei Ausübung einer Modulsubstitution eine multiplicative \emph{vierte} Einheitswurzel annimmt; weiter ist aber \(V_2\equiv S^2T^2\), so dass sich \(\sqrt[4]{\Delta}\) zufolge (4) auch bei \(V_2\) nicht ändert. Also der Satz: \emph{Die zu \(\sqrt[4]{\Delta}\) gehörende \(\Gamma_4\) ist diejenige ausgezeichnete homogene Congruenzgruppe vierter Stufe, die sich modulo \(4\) auf die zwölf Operationen \((7)\) reduciert}\Fn{Die Bestimmung der Gruppen \(\Gamma_3\), \(\Gamma_4\) ist zuerst durch Hrn. \Name{Hurwitz} in der bereits \Go{de-f-I-118}{p. 118} genannten Arbeit im 18\textsuperscript{ten} Bande der Math. Ann. p. 563 u. f. geschehen.}.

Um jetzt allgemein die Einheitswurzeln zu bestimmen, welche \(\sqrt[3]{\Delta}\) und \(\sqrt[4]{\Delta}\) bei beliebigen Modulsubstitutionen annehmen, setzen wir an:
\[\sqrt[3]{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=\varrho^A\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2) \tag{9}\]
und bestimmen die durch \(A\) bezeichnete, von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) eindeutig abhängige ganze Zahl in folgender Weise. Sei erstlich \(\alpha\equiv\pm 1\Mod{3}\), so üben wir in (9) auf \(\omega_1\) und \(\omega_2\) die Operation \(S^{-\alpha\beta}\) aus und reducieren in dem auf Grund von (3) entspringenden Resultate linker Hand die Coefficienten gelegentlich modulo 3, was beim Congruenzmodul dritter Stufe \(\sqrt[3]{\Delta}\) ohne weiteres statthaft ist. Es folgt:
\NFolio{I}{627}\[\sqrt[3]{\Delta}(\alpha\omega_1, \gamma\omega_1+\alpha\omega_2)=\varrho^{A-\alpha\beta}\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2).\]
Durch Ausübung von \(T\) folgt weiter:
\[\sqrt[3]{\Delta}(-\alpha\omega_2, \alpha\omega_1-\gamma\omega_2)=\varrho^{A-\alpha\beta}\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2),\]
und wenn wir jetzt \(S^{\alpha\gamma}\) und dann erneut \(T\) anwenden, kommt:
\[\sqrt[3]{\Delta}(\omega_1, \omega_2)=\varrho^{A-\alpha\beta+\alpha\gamma}\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2).\]
Wir schliessen daraus, dass für \(\alpha\equiv\pm 1, \Mod{3}\) die Zahl \(A\) durch
\[A\equiv\alpha\beta-\alpha\gamma, \Mod{3} \tag{10}\]
gegeben ist. Für \(\alpha\equiv 0, \Mod{3}\) setzen wir wieder:
\[\sqrt[3]{\Delta}(\beta\omega_2, \gamma\omega_1+\delta\omega_2)=\varrho^A\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2);\]
hier folgt durch Ausübung von \(S^{-\gamma\delta}\) und \(T\) ähnlich wie soeben:
\[A\equiv\gamma\delta, \Mod{3}. \tag{11}\]
Die Congruenzen (10) und (11) lassen sich jetzt in den allgemein gültigen Ausdruck von \(A\) zusammenziehen:
\[A\equiv\alpha^2(\alpha\beta-\alpha\gamma)+(1-\alpha^2)\gamma\delta, \Mod{3}, \tag{12}\]
dem wir übrigens noch leicht die Gestalt verleihen:
\[A\equiv\alpha\beta-\alpha\gamma+\gamma\delta-\alpha^2\gamma\delta\equiv(\alpha^2+\gamma^2)(\alpha\beta+\gamma\delta). \tag{13}\]
\emph{Die bei Transformation von \(\sqrt[3]{\Delta}\) auftretende dritte Einheitswurzel ist sonach allgemein gegeben durch:}
\[\sqrt[3]{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=\varrho^{(\alpha^2+\gamma^2)(\alpha\beta+\gamma\delta)}\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2). \tag{14}\]

Beim Modul vierter Stufe \(\sqrt[4]{\Delta}\) schlagen wir ein völlig analoges Verfahren ein, indem wir
\[\sqrt[4]{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=i^B\cdot\sqrt[4]{\Delta}(\omega_1, \omega_2)\]
ansetzen und wieder in zweckmässiger Folge Substitutionen \(S\) und \(T\) ausüben. Ohne noch einmal die Rechnung explicite durchzuführen, geben wir hier sogleich deren Resultat an. Es findet sich:
\[B\equiv\gamma(1-\alpha^2)(\alpha+\delta+1)+\alpha^2(1-\alpha+\alpha\beta-\alpha\gamma), \Mod{4}. \tag{15}\]
\emph{Das Verhalten der vierten Wurzel \(\sqrt[4]{\Delta}\) aus der Discriminante gegenüber den Modulsubstitutionen ist hiernach gegeben durch:}
\[\sqrt[4]{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=i^{\gamma(1-\alpha^2)(\alpha+\delta+1)+\alpha^2(1-\alpha+\alpha\beta-\alpha\gamma)}\cdot\sqrt[4]{\Delta}(\omega_1, \omega_2). \tag{16}\]
Leicht folgert man daraus noch weiter:
\[\sqrt{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=(-1)^{\alpha\beta+\beta\gamma+\gamma\delta}\cdot\sqrt{\Delta}(\omega_1, \omega_2) \tag{17}\] \NFolio{I}{628}und gewinnt durch zweckmässige Combination von (14) und (16) das entsprechende Verhalten der eindeutigen Modulform \(\sqrt[12]{\Delta}\).\Fn{Die Bestimmung der bei \(\sqrt[3]{\Delta}\) und \(\sqrt[4]{\Delta}\) auftretenden Einheitswurzeln auf dem hier verfolgten Wege ist zuerst durch Hrn. \Name{Hurwitz} l. c. p. 564 u. f. geschehen. In der Theorie der linearen Transformation der \(\vartheta\)-Functionen spielt auch \(\sqrt[8]{\Delta}\) und damit \(\sqrt[24]{\Delta}\) eine wichtige Rolle. Genaue Untersuchungen über das Verhalten der letzteren sind schon früher von Hrn. \Name{Dedekind} angestellt worden, dessen Function \(\eta\) nichts anderes als \(\sqrt{\frac{\omega_2}{2\pi}}\sqrt[24]{\Delta}\) ist. Man vergleiche ausser der schon \Go{de-f-I-142}{p. 142} genannten Arbeit die \emph{„Erläuterungen zu den Riemann'schen Fragmenten über die Grenzfälle der elliptischen Modulfunctionen“} in Riemann's Werken (Leipzig 1876) p. 438. Neuere Untersuchungen über \(\sqrt[24]{\Delta}\) sind durchgeführt von Hrn. Th. \Name{Molien} (vergl. dessen Note: \emph{Über gewisse in der Theorie der elliptischen Functionen auftretende Einheitswurzeln,} Berichte des Kgl. Sächs. Gesellsch. d. W. zu Leipzig, 1885), desgl. von Hrn. \Name{Kiepert} (im Verlauf der Abhandlung: \emph{Über Teilung und Transformation der elliptischen Functionen,} Math. Ann. Bd. 26 (1885),\Sic{k111} sowie endlich im Anschluss an Dedekind von Hrn. H. \Name{Weber} in dessen Arbeit, \emph{Zur Theorie der elliptischen Functionen,} Acta Mathematica Bd. 6 p. 329 u. f. (1885). Im Texte muss \(\sqrt[24]{\Delta}\) ausser Betracht bleiben; denn sie ist in den \(\omega_1\), \(\omega_2\) von der Dimension \(\left(-\frac{1}{2}\right)\) und also nicht mehr eine eindeutige Modulform in dem von uns festgesetzten Sinne.}

\SecHead{\SecMark{1-3-4-s6}{§ 6. Bestimmung der zu den Modulformen λ₁, λ₂, etc. gehörenden homogenen Untergruppen}}{§ 6.}{Bestimmung der zu den Modulformen \(\lambda_1\), \(\lambda_2\), etc. gehörenden homogenen Untergruppen\Fn{Die in diesem Paragraphen gegebenen Entwicklungen wurden erst neuerdings vom \Sp{Herausgeber} durchgeführt.}.}
Vermöge der inzwischen über die Wurzeln aus der Discriminante gewonnenen Resultate ist es jetzt leicht, für die in \Go{de-1-3-4-s3}{§ 3}, \Go{de-f-I-618}{p. 618} eingeführten Modulformen die zugehörigen homogenen Untergruppen zu bestimmen. Beginnen wir die Untersuchung sogleich mit \(\lambda_1\), \(\lambda_2\) und verknüpfen diese Moduln mit \(\sqrt[4]{\Delta}\) zu den beiden neuen Moduln:
\[\lambda_3=\frac{\lambda_1}{\sqrt[4]{\Delta}},\quad \lambda_4=\frac{\lambda_2}{\sqrt[4]{\Delta}}, \tag{1}\]
welche auf Grund von (4) \Go{de-f-I-620}{p. 620} und (4) \Go{de-f-I-624}{p. 624} gegenüber \(S\) und \(T\) das Verhalten
\[\begin{array}{lll} S: & \lambda_3'=-\lambda_3+\lambda_4, & \lambda_4'=\lambda_4, \\ T: & \lambda_3'=-\lambda_4, & \lambda_4'=-\lambda_3 \end{array} \tag{2}\]
zeigen. Nun wolle man aus dem Umstande, dass sich jedes unserer Modulsysteme gegenüber den Modulsubstitutionen stets linear reproduciert, vorab den allgemeinen Satz folgern: \emph{Die gesamten homogenen} \NFolio{I}{629}\emph{Modulsubstitutionen, welche das einzelne unserer Modulsysteme unverändert lassen, bilden eine ausgezeichnete Untergruppe der homogenen Modulgruppe.} Aber man sieht sofort, dass \(\lambda_3\), \(\lambda_4\) bei \(S^2\) und also auch bei allen mit \(S^2\) gleichberechtigten Substitutionen unverändert bleiben. Diese Operationen erzeugen nun die homogene Hauptcongruenzgruppe zweiter Stufe, \emph{und demnach sind \(\lambda_3\) und \(\lambda_4\) Modulformen zweiter Stufe.} Da wir hingegen in \(\sqrt[4]{\Delta}\) bereits einen Congruenzmodul vierter Stufe erkannten, \emph{so sind mit ihm auch \(\lambda_1\) und \(\lambda_2\) Modulformen vierter Stufe} und werden zufolge (1) bei einer mit der Identität modulo 2 congruenten Substitution das Verhalten von \(\sqrt[4]{\Delta}\) zeigen; wir haben also nach (16) \Go{de-f-I-627}{p. 627} für eine Substitution dieser Art:
\[\lambda_1(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=(-1)^{\frac{1-\alpha+\beta-\gamma}{2}}\cdot\lambda_1(\omega_1, \omega_2)\]
und entsprechend für \(\lambda_2\). Im Hinblick auf die unter (7) \Go{de-f-I-625}{p. 625} charakterisierte Untergruppe von \(\sqrt[4]{\Delta}\) folgt jetzt ohne weiteres: \emph{Die zu den Modulformen vierter Stufe \(\lambda_1\), \(\lambda_2\) gehörende ausgezeichnete homogene Congruenzgruppe umfasst alle mod. \(4\) mit den vier Typen:}
\[\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} -1, & 2 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & 0 \\ 2, & -1 \end{pmatrix},\quad \begin{pmatrix} 1, & 2 \\ 2, & 5 \end{pmatrix} \tag{3}\]
\emph{congruenten homogenen Substitutionen.}

Während übrigens die aus \(\lambda_3\), \(\lambda_4\) entspringende \(G_6\) direct die Structur der nicht-homogenen Diedergruppe (\(n=3\)) besitzt, werden wir die aus (4) \Go{de-f-I-620}{p. 620} entspringende homogene \(G_{12}\) der Formen \(\lambda_1\), \(\lambda_2\), da sie auf die \(G_6\) hemiedrisch isomorph bezogen ist, als eine homogene Diedergruppe (\(n=3\)) bezeichnen\Fn{Wir müssen hier von vornherein mit der Möglichkeit rechnen, dass sich eine nicht-homogene \(G_6\) des eindeutig bestimmten Diedertypus möglicherweise noch in mehreren wesentlich verschiedenen Arten zu homogenen \(G_{12}\) erweitern lässt, d. h. dass für eine homogene Diedergruppe \(G_{12}\) noch mehrere unterschiedene Structuren möglich sind. Die gleiche Bemerkung gilt auch für die übrigen Gruppen der regulären Körper.}. Diese homogene \(G_{12}\) enthält, wie man leicht nachweist, eine cyclische \(G_6\) und drei cyclische \(G_4\) als Untergruppen. Der Vollständigkeit halber rechnen wir uns auch noch die zwischen \(\lambda_3\) und \(\lambda_4\) einerseits und \(g_2\), \(g_3\) andrerseits bestehenden Relationen aus. Man findet aus (2) \Go{de-f-I-621}{p. 621} für \(\lambda_3\), \(\lambda_4\) sofort:
\[\left\{\begin{aligned} \lambda_3^2-\lambda_3\lambda_4+\lambda_4^2&=\frac{3g_2}{\Delta}, \\ 2\lambda_3^3-3\lambda_3^2\lambda_4-3\lambda_3\lambda_4^2+2\lambda_4^3&=\frac{54g_3}{\Delta\sqrt{\Delta}}, \\ -\lambda_3\lambda_4(\lambda_3-\lambda_4)&=\frac{2}{\Delta}. \text{ --- } \end{aligned}\right. \tag{4}\]

\NFolio{I}{630}In ganz analoger Weise definieren wir jetzt neben dem System \(\xi_1\), \(\xi_2\) die beiden weiteren Modulformen \((-1)^{\text{ter}}\) Dimension:
\[\xi_3=\xi_1\sqrt[6]{\Delta},\quad \xi_4=\xi_2\sqrt[6]{\Delta}. \tag{5}\]
Diese Formen erfahren gegenüber den homogenen Substitutionen \(S\) und \(T\) die Änderungen:
\[\begin{aligned} S:&& \xi_3'&=\xi_3, & \xi_4'&=\varrho\xi_4, \\ T:&& i\sqrt{3}\xi_3'&=\xi_3+2\xi_4, & i\sqrt{3}\xi_4'&=\xi_3-\xi_4, \end{aligned} \tag{6}\]
so dass \(\xi_3\), \(\xi_4\) gegenüber \(S^3\) invariant sind und sich demzufolge als Moduln \emph{dritter} Stufe erweisen. Da \(\xi_3\), \(\xi_4\) aber von ungerader Dimension in den \(\omega_1\), \(\omega_2\) sind, so werden sie bei \(T^2\) das Zeichen wechseln, \emph{und es entspringt aus \((6)\) eine homogene Tetraedergruppe \(G_{24}\), welche uns offenbar direct die zur homogenen Hauptcongruenzgruppe dritter Stufe gehörende endliche \(G_{24}\) darstellt.} Merken wir uns für \(\xi_3\), \(\xi_4\) sogleich auch die den Relationen (4) entsprechenden Gleichungen:
\[\left\{\begin{aligned} \xi_3^4+8\xi_3\xi_4^3&=12g_2, \\ \xi_3^6-20\xi_3^3\xi_3^4-8\xi_4^6&=216g_3, \\ \xi_3^3\xi_4-\xi_4^4&=3\sqrt[3]{\Delta}. \end{aligned}\right.\text{\Sic{k112}} \tag{7}\]

Jetzt ist besonders interessant, dass auch aus den Operationen (5) \Go{de-f-I-620}{p. 620} eine homogene Gruppe von 24 Operationen der \(\xi_1\), \(\xi_2\) entspringt, die mit den eben betrachteten Substitutionen der \(\xi_3\), \(\xi_4\), im ganzen betrachtet, übereinstimmt. \emph{Die \(G_{24}\) der \(\xi_1\), \(\xi_2\) zeigt also den eben schon gewonnenen homogenen Tetraedertypus. Inzwischen sind die Formen \(\xi_1\), \(\xi_2\) ebenso wie \(\sqrt[6]{\Delta}\) Congruenzmoduln der sechsten Stufe;} sie gehören also zu einer ausgezeichneten homogenen \(\Gamma_{24}\) der Stufe sechs, deren bezügliche endliche \(G_{24}\) dieselbe Structur besitzt, wie die zur Hauptcongruenzgruppe vierter\Sic{k113} Stufe \(\Gamma_{24}\) gehörige homogene \(G_{24}\). Um jene \(\Gamma_{24}\) der 6\textsuperscript{ten} Stufe zu bestimmen, schreiben wir uns zunächst die mod. 6 verschiedenen, mod. 3 mit 1 congruenten nicht-homogenen Substitutionen auf:
\[\begin{pmatrix} 1, & 3 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 3, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 3 \\ 3, & 4 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ 3, & -5 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ -3, & 4 \end{pmatrix}.\]
Die entsprechenden zwölf homogenen Substitutionen werden zur Hälfte \(\xi_1\), \(\xi_2\) im Vorzeichen ändern, zur Hälfte unverändert lassen; die letzteren sechs werden unsere fragliche \(\Gamma_{24}\) mod. 6 charakterisieren. Nun lassen die sechs eben geschriebenen Substitutionen, unter Festhaltung der \NFolio{I}{631}für ihre Coefficienten gewählten Vorzeichen, \(\xi_3\), \(\xi_4\), \(\sqrt[3]{\Delta}\) einzeln unverändert, während \(\sqrt{\Delta}\) nach (17) \Go{de-f-I-627}{p. 627} bei der ersten, zweiten und letzten Substitution das Zeichen wechselt, bei den drei übrigen aber unverändert bleibt. Mit Rücksicht auf die ungerade Dimension der \(\xi_3\), \(\xi_4\) folgert man hieraus mühelos: \emph{Die zu \(\xi_1\), \(\xi_2\) gehörende homogene \(\Gamma_{24}\) sechster Stufe umfasst alle modulo \(6\) mit:}
\[\begin{pmatrix} -1, & 3 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & 0 \\ 3, & -1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 3 \\ 3, & 4 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ 3, & -5 \end{pmatrix},\quad \begin{pmatrix} 2, & -3 \\ 3, & -4 \end{pmatrix} \tag{8}\]
\emph{congruenten homogenen Modulsubstitutionen.} Dass diese sechs Typen modulo 6 thatsächlich eine ausgezeichnete \(G_6\) in der homogenen \(G_{144}\) bilden, kann man natürlich auch direct beweisen.~---

Unter Zurückschiebung von \(\mu_1\), \(\mu_2\) nehmen wir jetzt erst \(\zeta_1\), \(\zeta_2\) vorweg, weil nämlich hier Schritt für Schritt die nämliche Überlegung Anwendung findet, wie soeben bei \(\xi_1\), \(\xi_2\). Wir schreiben:
\[\zeta_3=\zeta_1\sqrt{\Delta},\quad \zeta_4=\zeta_2\sqrt{\Delta}, \tag{9}\]
welche Modulformen nach (7) \Go{de-f-I-620}{p. 620} und (17) \Go{de-f-I-627}{p. 627} bei \(S\) und \(T\) die Änderungen erleiden:
\[\begin{aligned} S:&& \zeta_3'&=\varepsilon^3\zeta_3, & \zeta_4'&=\varepsilon^2\zeta_4, \\ T:&& \sqrt{5}\zeta_3'&=(\varepsilon-\varepsilon^4)\zeta_3-(\varepsilon^2-\varepsilon^3)\zeta_4, & \sqrt{5}\zeta_4'&=-(\varepsilon^2-\varepsilon^3)\zeta_3-(\varepsilon-\varepsilon^4)\zeta_4. \end{aligned} \tag{10}\]
\emph{Die Operation \(S^5\) lässt \(\zeta_3\), \(\zeta_4\) unverändert, so dass wir in ihnen Modulformen fünfter Stufe und übrigens \((-5)^{\text{ter}}\) Dimension besitzen.} Die aus (10) entspringende homogene Ikosaedergruppe stellt uns also die zur Hauptcongruenzgruppe fünfter Stufe gehörende homogene \(G_{120}\) dar. Mit \(g_2\), \(g_3\) sind \(\zeta_3\), \(\zeta_4\) verbunden durch:
\[\left\{\begin{aligned} H(\zeta_3, \zeta_4)&=-12g_2\Delta^8, \\ T(\zeta_3, \zeta_4)&=216g_3\Delta^{12}, \\ f(\zeta_3, \zeta_4)&=-\Delta^5, \end{aligned}\right. \tag{11}\]
wobei \(H\), \(T\), \(f\) die wohlbekannten Ikosaederformen sind.

Andrerseits entspringt aus (7) \Go{de-f-I-620}{p. 620} eine \(G_{120}\), deren Substitutionen, im ganzen betrachtet, wieder mit denen von \(\zeta_3\), \(\zeta_4\) völlig übereinstimmen. \emph{Aber \(\zeta_1\), \(\zeta_2\) sind Modulformen zehnter Stufe und gehören als solche zu einer ausgezeichneten homogenen \(\Gamma_{120}\) dieser Stufe, deren entsprechende \(G_{120}\), wie wir sehen, dieselbe Structur besitzt, wie die zur homogenen Hauptcongruenzgruppe fünfter Stufe gehörende \(G_{120}\). Die fragliche \(\Gamma_{120}\) der zehnten Stufe reduciert sich mod. \(10\) genommen auf die sechs Substitutionen:}
\[\begin{pmatrix} -1, & 5 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & 0 \\ 5, & -1 \end{pmatrix},\quad \begin{pmatrix} -6, & 5 \\ 5, & -6 \end{pmatrix},\quad \begin{pmatrix} 1, & 5 \\ 5, & 6 \end{pmatrix},\quad \begin{pmatrix} 6, & 5 \\ 5, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}. \text{ --- } \tag{12}\]

\NFolio{I}{632}Eine besondere Stellung nimmt das nun noch übrig bleibende Modulsystem \(\mu_1\), \(\mu_2\) ein. Hier können wir zuvörderst das Eintreffen derjenigen Möglichkeiten beobachten, die wir bei der homogenen Diedergruppe unter dem Texte \Go{de-f-I-629}{p. 629} in Aussicht stellten. Aus den Formeln (6) \Go{de-f-I-620}{p. 620} entspringt, wie wir sogleich noch näher sehen werden, eine homogene \(G_{48}\), die als eine homogene Oktaedergruppe zu bezeichnen sein wird. Wir betonen dabei besonders, dass den cyclischen \(G_4\) der nicht-homogenen Oktaedergruppe in dieser homogenen \(G_{48}\) \emph{cyclische} \(G_8\) entsprechen, wie man aus der ersten der eben citierten Formeln ohne weiteres abliest. Auf der anderen Seite entspricht aber der homogenen Hauptcongruenzgruppe vierter Stufe eine \(G_{48}\), die wir mit demselben Rechte als homogene Oktaedergruppe bezeichnen. In dieser \(G_{48}\) ist aber der aus \(S\) entspringenden nicht-homogenen \(G_4\) die homogene \(G_8\) der Operationen:
\[\begin{gathered} \begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 3 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \\ \begin{pmatrix} -1, & -1 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & -2 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & -3 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix} \end{gathered}\]
zugeordnet, und diese ist, wie man sofort bemerkt, keineswegs cyclisch. Wir haben also da zwei von einander verschiedene homogene Oktaedergruppen.

Beim System der \(\mu_1\), \(\mu_2\) verfügen wir nun über keinen Zusatzfactor, der diese Moduln etwa analog wie die voraufgehenden in solche von der vierten Stufe zu verwandeln fähig wäre, und man hat in der That bislang kein Modulsystem gefunden, das sich mit der homogenen Oktaedergruppe \(G_{48}\) vom letzteren Typus holoedrisch isomorph substituierte. Bei dieser Sachlage ist der Beweis, dass die \(\mu_1\), \(\mu_2\) der achten Stufe angehören, etwas umständlicher. Wir verfahren nämlich in diesem Betracht, wie folgt:

Durch Combination unserer Moduln \(\mu_1\), \(\mu_2\) mit der vierten Wurzel aus der Discriminante definieren wir die beiden Modulformen \((-2)^{\text{ter}}\) Dimension:
\[\mu_3=\mu_1\sqrt[4]{\Delta},\quad \mu_4=\mu_2\sqrt[4]{\Delta}, \tag{13}\]
welche gegenüber \(S\) und \(T\) das Verhalten zeigen:
\[\begin{aligned} S:&& \mu_3'&=\frac{1+i}{\sqrt{2}}\mu_3, & \mu_4'&=\frac{-1+i}{\sqrt{2}}\mu_4, \\ T:&& -\sqrt{2}\mu_3'&=\mu_3+\mu_4, & -\sqrt{2}\mu_4'&=\mu_3-\mu_4, \end{aligned} \tag{14}\]
(und dieserhalb übrigens wiederum zu einer wesentlich neuen homogenen \NFolio{I}{633}Oktaedergruppe Anlass geben). Mit \(g_2\), \(g_3\) erweisen sich diese neuen Moduln verbunden durch die Relationen:
\[\left\{\begin{aligned} \mu_3^8+14\mu_3^4\mu_4^4+\mu_4^8&=12g_2\Delta, \\ \mu_3^{12}-33\mu_3^8\mu_4^4-33\mu_3^4\mu_4^8+\mu_4^{12}&=216g_3\Delta\sqrt{\Delta}, \\ \mu_3\mu_4(\mu_3^4-\mu_4^4)&=2\Delta. \end{aligned}\right. \tag{15}\]

Von den jetzt definierten Moduln \(\mu_3\), \(\mu_4\) können wir nun zeigen, dass sie der achten Stufe angehören, wofern wir hier eine später noch ausführlich zu betrachtende nicht-homogene ausgezeichnete Congruenzgruppe \(\Gamma_{48}\) der achten Stufe zum Gebrauch heranziehen. Dieselbe lässt sich, wie wir hier vorgreifend bemerken, aus \(S^8\), den beiden Substitutionen \(\begin{pmatrix} 17, & 4 \\ 4, & 1 \end{pmatrix}\), \(\begin{pmatrix} -15, & 4 \\ -4, & 1 \end{pmatrix}\), sowie aus denjenigen ferneren Substitutionen erzeugen, welche aus den beiden soeben angeführten durch wiederholte Transformation vermöge \(S\) entspringen. Man beweist nun in der That ohne Mühe auf Grund von (14), dass für \(k=3, 4\) die Gleichungen:
\[\begin{aligned} \mu_k(\pm 17\omega_1\pm 4\omega_2, \pm 4\omega_1\pm\omega_2)&=\mu_k(\omega_1, \omega_2), \\ \mu_k(\mp 15\omega_1\pm 4\omega_2, \mp 4\omega_1\pm\omega_2)&=\mu_k(\omega_1, \omega_2) \end{aligned}\]
erfüllt sind, und man schliesst in bekannter Weise daraus sofort, dass auch alle mit den soeben ausgeübten gleichberechtigten Substitutionen \(\mu_3\) und \(\mu_4\) unverändert lassen. Da \(\mu_3\), \(\mu_4\) aber auch bei \(S^8\) in sich übergehen, so gehören sie in der That zur fraglichen \(\Gamma_{48}\), die sich übrigens, wie man leicht berechnet, mod. 8 auf die vier nicht-homogenen Typen \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\), \(\begin{pmatrix} 5, & 4 \\ 0, & 5 \end{pmatrix}\), \(\begin{pmatrix} 5, & 0 \\ 4, & 5 \end{pmatrix}\), \(\begin{pmatrix} 1, & 4 \\ 4, & 1 \end{pmatrix}\) reduciert. Merken wir uns also als Resultat: \emph{Die beiden Formen \(\mu_3\) und \(\mu_4\) sind Congruenzmoduln achter Stufe \((-2)^{\text{ter}}\) Dimension und gehören zu einer ausgezeichneten homogenen \(\Gamma_{48}\), welche alle modulo \(8\) mit:}
\[\begin{gathered} \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 5, & 4 \\ 0, & 5 \end{pmatrix},\quad \begin{pmatrix} 5, & 0 \\ 4, & 5 \end{pmatrix},\quad \begin{pmatrix} 1, & 4 \\ 4, & 1 \end{pmatrix}, \\ \begin{pmatrix} 7, & 0 \\ 0, & 7 \end{pmatrix},\quad \begin{pmatrix} 3, & 4 \\ 0, & 3 \end{pmatrix},\quad \begin{pmatrix} 3, & 0 \\ 4, & 3 \end{pmatrix},\quad \begin{pmatrix} 7, & 4 \\ 4, & 7 \end{pmatrix} \end{gathered} \tag{16}\]
\emph{congruenten homogenen Modulsubstitutionen umfasst.}

Da sich nun \(\sqrt[4]{\Delta}\) bereits oben als ein Congruenzmodul der vierten Stufe erwies, so erkennen wir jetzt in \(\mu_1\), \(\mu_2\), die doch der vierten Stufe nicht angehören können, gleichfalls Moduln der \emph{achten} Stufe. Dabei gehören sie zu einer ausgezeichneten homogenen \(\Gamma_{48}\) dieser Stufe, die man unter Rücksichtnahme auf das Verhalten von \(\sqrt[4]{\Delta}\) durch ganz analoge Überlegungen in Erfahrung bringt, wie vorhin die \NFolio{I}{634}Gruppen von \(\xi_1\), \(\xi_2\) und \(\zeta_1\), \(\zeta_2\). Es findet sich, \emph{dass die fragliche ausgezeichnete \(\Gamma_{48}\) sich mod. \(8\) auf die acht homogenen Operationen:}
\[\begin{gathered} \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 5, & 0 \\ 4, & 5 \end{pmatrix},\quad \begin{pmatrix} 5, & 4 \\ 0, & 5 \end{pmatrix},\quad \begin{pmatrix} 1, & 4 \\ 4, & 1 \end{pmatrix}, \\ \begin{pmatrix} 3, & 0 \\ 0, & 3 \end{pmatrix},\quad \begin{pmatrix} 7, & 4 \\ 0, & 7 \end{pmatrix},\quad \begin{pmatrix} 7, & 0 \\ 4, & 7 \end{pmatrix},\quad \begin{pmatrix} 3, & 4 \\ 4, & 3 \end{pmatrix} \end{gathered} \tag{17}\]
\emph{reduciert.} Dass die durch (16) und (17) charakterisierten Untergruppen \(G_8\) der zur achten Stufe gehörenden homogenen \(G_{384}\) ausgezeichnete sind, beweist man in der That auch leicht direct.

Hiermit kommen unsere an die Galois'schen Hauptmoduln sich anknüpfenden formentheoretischen Betrachtungen zum Abschluss.

\SecHead{\SecMark{1-3-4-s7}{§ 7. Die sechs gleichberechtigten Γ₆ der fünften Stufe und die zugehörige F₆}}{§ 7.}{Die sechs gleichberechtigten \(\Gamma_6\) der fünften Stufe und die zugehörige \(F_6\).}
In dem nun beginnenden zweiten Teile des gegenwärtigen Kapitels schreiten wir zu Untersuchungen wesentlich anderen Charakters vor, indem wir nämlich nunmehr auch die nicht ausgezeichneten Congruenzgruppen der bislang behandelten Stufen untersuchen wollen. Nach unseren hier in Betracht kommenden allgemeinen Erörterungen (\Go{de-1-3-3-s10}{§ 10} des vorigen Kapitels) entspricht dem einzelnen System gleichberechtigter Untergruppen \(\Gamma_\mu\) dieser Art eine Resolvente \(\mu^{\text{ten}}\) Grades des bezüglichen Galois'schen Problems. Wir werden also in erster Linie die Aufstellung solcher Resolventen als unsere Aufgabe ansehen. Eine erschöpfende Durchführung dieser Aufgabe bleibt hier indessen gänzlich ausgeschlossen; vielmehr wenden wir uns sogleich zur fünften Stufe, da sich in der That die analogen Entwicklungen für die voraufgehenden Stufen in allereinfachster Weise durchführen lassen\Fn{Wir verweisen in diesem Betracht schon hier auf das zu Beginn des folgenden Paragraphen zu gebende Citat.}. Auch bei der fünften Stufe beabsichtigen wir keineswegs, die Gesamtheit der Resolventen des Problems sechzigsten Grades anzugeben; vielmehr wollen wir nur diejenigen beiden Systeme von Untergruppen der fünften Stufe heranziehen, welche den kleinsten Index aufweisen. Das sind nach \Go{de-f-I-489}{p. 489} einerseits \emph{sechs gleichberechtigte} \(\Gamma_6\), die den halbmetacyclischen Untergruppen der \(G_{60}\) entsprechen, sodann aber zufolge des Galois'schen Satzes \emph{fünf gleichberechtigte} \(\Gamma_5\). Wir gewinnen von ihnen aus eine Resolvente sechsten und eine fünften Grades der Ikosaedergleichung, Resolventen, die ja freilich schon in der Ikosaedertheorie die fundamentalste Rolle spielten. Wir müssen hier aber um so mehr \NFolio{I}{635}auf diese Gleichungen eingehen, als gerade die Art, wie wir sie ableiten wollen, allgemein für die Theorie der Modulfunctionen charakteristisch ist und weiterhin in einer ganzen Reihe von Fällen zur Verwendung gelangt.

Eine einzelne unter den sechs gleichberechtigten \(\Gamma_6\) (um mit diesen zu beginnen) ist nach (1) \Go{de-f-I-458}{p. 458} z. B. diejenige Untergruppe, welche alle Substitutionen der Gestalt:
\[v(\omega)\equiv\frac{\alpha\omega+\beta}{\delta}, \Mod{5} \tag{1}\]
enthält. Diese \(\Gamma_6\) enthält die Substitution \(S\); ein Fundamentalpolygon \(F_6\) der \(\Gamma_6\) muss sich also ganz innerhalb der beiden durch \(\omega=\pm\frac{1}{2}\) ziehenden Geraden der Modulteilung anordnen lassen und stellt übrigens einen zehnten Teil des in \Go{de-fig-1-083}{Fig. 83} \Go{de-f-I-355}{p. 355} angedeuteten Polygons der \(\Gamma_{60}\) dar. Es ist nicht besonders schwer zu sehen, dass das Polygon der fraglichen \(\Gamma_6\) die hier in \Go{de-fig-1-096}{Fig. 96} angegebene Gestalt besitzt. Inzwischen wollen wir zum Beweise der Richtigkeit der \Go{de-fig-1-096}{Fig. 96} umgekehrt von ihr aus auf Grund des Verzweigungssatzes eine Untergruppe definieren und zeigen, dass dieselbe unsere durch (1) gegebene \(\Gamma_6\) ist. Die Substitutionen \(v_1\), \(v_2\), \(v_3\), \(v_4\), vermöge deren die einander zugeordneten Randcurven der \Go{de-fig-1-096}{Fig. 96} mit einander correspondieren, berechnen sich aufs leichteste zu:
\[v_1(\omega)=\omega+1,\quad v_2(\omega)=\frac{\omega}{5\omega+1},\quad v_3(\omega)=\frac{2\omega-1}{5\omega-2},\quad v_4(\omega)=\frac{2\omega+1}{-5\omega-2}; \tag{2}\]
\emph{dieselben haben in der That alle die Form \((1)\).} Um aber zu zeigen, dass das in \Go{de-fig-1-096}{Fig. 96} gezeichnete Polygon dem Verzweigungssatze \NFolio{I}{636}genügt, müssen wir dasselbe durch Zusammenbiegung auf einander bezogener Randcurven zur geschlossenen Fläche \(F_6\) zusammenlegen. Diese Fläche lässt sich in einfachster Weise zu einer Ebene gestalten, da es sich nämlich in \Go{de-fig-1-096}{Fig. 96} um ein Polygon des Geschlechtes \(p=0\) handelt. Die zwölf Elementardreiecke der \Go{de-fig-1-096}{Fig. 96} geben solcherweise zu der in \Go{de-fig-1-097}{Fig. 97} angedeuteten Einteilung der Ebene Anlass. Um die Entstehung dieser letzteren Figur aus der ersteren noch leichter zu überblicken, haben wir beiderseits die Doppeldreiecke, wie sie einander entsprechen, mit den Nummern 1 bis 6 versehen; zugleich sind in der letzteren Figur die durch Zusammenheftung auf einander bezogener Randcurven entstehenden Linien des besseren Überblicks halber stärker markiert. --- Die Ebenenteilung der \Go{de-fig-1-097}{Fig. 97} entspricht nun, wie man sich überzeugen wolle, gerade vollständig den Anforderungen des Verzweigungssatzes (cf. \Go{de-f-I-345}{p. 345}), \emph{und also werden wir in den gezeichneten Figuren thatsächlich Polygon und Fläche \(F_6\) der vorgelegten \(\Gamma_6\) besitzen.}

\Figure{1-096}{Fig.~96.}
\Figure{1-097}{Fig.~97.}
Die zur \(\Gamma_6\) gehörende sechsblättrige Riemann'sche Fläche \(F_6\) über der \(J\)-Ebene werden wir sogleich zu verwenden haben; stellen wir also schon hier ihre Verzweigung fest. Dieselbe liegt in der Ebenenteilung der \Go{de-fig-1-097}{Fig. 97} offen am Tage; in der That ist ja diese Figur im Sinne von \Go{de-f-I-65}{p. 65} u. f. ein zweckmässiger Ersatz der in Rede stehenden Riemann'schen Fläche \(F_6\). Wir lesen demnach unmittelbar aus \Go{de-fig-1-097}{Fig. 97} ab: \emph{Die Fläche \(F_6\) ist ausschliesslich bei \(J=0, 1, \infty\) verzweigt; und zwar ordnen sich bei \(J=0\) die sechs Blätter zu je drei in zwei Verzweigungspunkte zusammen, bei \(J=1\) verlaufen zwei Blätter isoliert, die vier anderen hängen zu Paaren in zwei Verzweigungspunkten zusammen, endlich bei \(J=\infty\) verläuft ein Blatt isoliert, während die übrigen fünf cyclisch mit einander verzweigt sind.} Hiervon haben wir nun sogleich eine interessante Anwendung zu machen.

\SecHead{\SecMark{1-3-4-s8}{§ 8. Aufstellung der Resolvente sechsten Grades}}{§ 8.}{Aufstellung der Resolvente sechsten Grades\Fn{Die hier zur Aufstellung der Resolvente in Anwendung gebrachte Methode ist zuerst von \Name{Klein} in dem Aufsatz: \emph{Über lineare Differentialgleichungen}, Math. Ann. Bd. 12 (1877) entwickelt und dann in den p. 142 ausführlich genannten Arbeiten ausgiebig benutzt worden. Zu den dortselbst berechneten Gleichungen gehören neben der Resolvente des Textes auch die entsprechenden auf die Stufen 2, 3, 4 bezüglichen Resolventen, weiter solche der Stufen 5, 7, 13, von denen im Texte erst weiter unten gehandelt wird.}.}
Die Untergruppe \(\Gamma_6\) des vorigen Paragraphen gehört zum Geschlechte \(p=0\) und besitzt somit einen Hauptmodul \(\tau(\omega)\). Die complexe Ebene von \(\tau\) können wir dann bekanntlich geradezu als die der \Go{de-fig-1-097}{Fig. 97} zu Grunde liegende Ebene betrachten und werden jedenfalls \NFolio{I}{637}den Hauptmodul so fixieren wollen, dass die in \Go{de-fig-1-097}{Fig. 97} auftretende Gerade die reelle \(\tau\)-Axe werde; es hat das nach den bezüglichen Entwicklungen in \Go{de-1-3-3-s7}{§ 7} des vorigen Kapitels keine Schwierigkeit. In der That bleiben wir mit dieser Absicht in Übereinstimmung, wenn wir zuvörderst
\[\tau(i\infty)=0,\quad \tau(0)=\infty \tag{1}\]
setzen. Hiermit ist freilich \(\tau\) erst bis auf einen constanten Factor definiert; inzwischen werden wir den letzteren baldigst in zweckmässiger Weise festlegen. Verfolgen wir vorerst die Beziehung von \(\tau\) zu \(J\), welche uns (zufolge \Go{de-1-3-3-s5}{§ 5} des vorigen Kapitels) den Ausdruck der gewünschten Resolvente sechsten Grades liefert.

Zwischen \(\tau\) und \(J\) besteht eine algebraische Relation, deren allgemeine Form in (7) \Go{de-f-I-592}{p. 592} angegeben ist. Dabei bedeuten für gegenwärtigen Fall \(\Phi\), \(\Psi\), \(\mathsf{X}\) ganze Functionen sechsten Grades von \(\tau\), die gleich Null gesetzt diejenigen Werte von \(\tau\) liefern, welche bez. den Werten \(J=0, 1, \infty\) entsprechen. Aber nun sehe man in \Go{de-fig-1-097}{Fig. 97} nach, dass die sechs Punkte \(\tau\) mit \(J=0\) an zwei getrennten Stellen zu je drei coincidieren, was wir schon in etwas anderer Form am Schlusse des vorigen Paragraphen aussprachen. Es muss demnach \(\Phi(\tau)=0\) zwei dreifache Wurzeln haben, so dass wir setzen werden:
\[\Phi(\tau)=(\tau^2+a\tau+b)^3.\]
In völlig entsprechender Weise liest man für \(\Psi\) und \(\mathsf{X}\) aus \Go{de-fig-1-097}{Fig. 97} oder dem Schlusssatze des vorigen Paragraphen die Ansätze ab:
\[\Psi(\tau)=(\tau^2+c\tau+d)(\tau^2+e\tau+f)^2,\quad \mathsf{X}(\tau)=g\tau.\]
Beim Ausdruck für \(\mathsf{X}\) haben wir zugleich berücksichtigt, dass zufolge unserer Auswahl des Hauptmoduls \(\tau\) die fünffache Wurzel von \(\mathsf{X}=0\) bei \(\tau=\infty\), die einfache bei \(\tau=0\) gelegen ist; die \(a\), \(b\), \(c\), \(\cdots\) sind hierbei noch nicht näher bekannte numerische Grössen. Merken wir uns also, \emph{dass wir auf Grund der im vorigen Paragraphen gefundenen Verzweigung von \(\tau\) über \(J\) als Gestalt der in Rede stehenden Relation die folgende ansetzen müssen:}
\[J:J-1:1=(\tau^2+a\tau+b)^3:(\tau^2+c\tau+d)(\tau^2+e\tau+f)^2:g\tau. \tag{2}\]
Wenn wir hier übrigens den Coefficienten von \(\tau^6\) in \(\Phi\) direct gleich 1 annahmen, so war dies deshalb statthaft, weil \(\tau=\infty\) nicht zu den Wurzeln von \(\Phi=0\) gehört. Dass aber dann auch in \(\Psi=0\) der höchste Coefficient gleich 1 zu nehmen ist, folgt deshalb, weil die Gleichung \(\Phi-\mathsf{X}=\Psi\) ersichtlich identisch bestehen muss.

Nun aber ist besonders interessant, dass wir vermöge der vorgetragenen Überlegungen die in Aussicht genommene Resolvente vom \NFolio{I}{638}sechsten Grade nicht nur in der durch (2) gegebenen zum Teil noch unbestimmten Gestalt haben ansetzen können, \emph{dass wir vielmehr von hier aus mit Hülfe einiger weniger Rechnungen die fertige Form unserer Resolvente gewinnen können, ohne dass wir etwa noch wesentlich neue Hülfsmittel heranziehen müssten}\Fn{Es liegt dies offenbar daran, dass unsere \(F_6\) durch Angabe ihrer bei \(J=0, 1, \infty\) gelegenen Verzweigungspunkte bereits vollständig bestimmt ist, was man auch geometrisch leicht bestätigen kann.}. Bevor wir diese Rechnungen durchführen, müssen wir \(\tau\) endgültig fixieren, und wir wollen das dadurch thun, dass wir die in (2) enthaltene Constante \(g\) mit \(-1728\) identisch setzen. Damit gewinnt \(\tau\), wie man leicht aus (2) berechnet, bei \(\omega=0\) den Näherungswert:
\[\tau=-e^{-\frac{2\pi i}{5\omega}},\text{\Sic{k350}}\]
ist also endgültig bestimmt und zwar (in Übereinstimmung mit unserer obigen Festsetzung) auf der imaginären \(\omega\)-Axe als \emph{reelle} Grösse.

Zur Bestimmung der noch unbekannten Coefficienten \(a\), \(b\), \(c\), \(\cdots\) benutzen wir nun die identische Gleichung \(\Phi-\mathsf{X}=\Psi\). Man beweise nämlich durch elementare Betrachtung, dass die Functionaldeterminante von \(\Phi\) und \(\mathsf{X}\):
\[\Phi\frac{d\mathsf{X}}{d\tau}-\mathsf{X}\frac{d\Phi}{d\tau}=-5g(\tau^2+a\tau+b)^2\left(\tau^2+\frac{a}{5}\tau-\frac{b}{5}\right)\text{\Sic{k114}}\]
den in \(\Phi-\mathsf{X}=\Psi\) quadratisch enthaltenen Factor \((\tau^2+e\tau+f)\) noch in erster Potenz besitzen wird. Da aber \(\Psi\) mit \(\Phi\) sicher keinen linearen Factor gemeinsam hat, so kommt als notwendige Folgerung die Identität:
\[\tau^2+e\tau+f=\tau^2+\frac{2a}{5}\tau-\frac{b}{5},\]
welche uns \(e=\frac{2a}{5}\), \(f=-\frac{b}{5}\) liefert.

Mit Hülfe der so berechneten Werte \(e\), \(f\) schreibe man jetzt die Identität \(\Phi-\mathsf{X}=\Psi\) ausführlich; sie lautet:
\[\begin{gathered} \tau^6+3a\tau^5+3(a^2+b)\tau^4+(a^3+6ab)\tau^3+3(b^2+a^2b)\tau^2+(3ab^2+1728)\tau+b^3 \\ =(\tau^2+c\tau+d)\left(\tau^4+\frac{4a}{5}\tau^3+\frac{4a^2-10b}{25}\tau^2-\frac{4ab}{25}\tau+\frac{b^2}{25}\right). \end{gathered}\]
In ihr müssen nun gleich hohe Potenzen rechts und links die nämlichen Coefficienten aufweisen. Vergleichen wir aber zunächst die 5\textsuperscript{ten} Potenzen und die Absolutglieder, so kommt:
\[c=\frac{11a}{5},\quad d=25b.\]
Die vierten Potenzen liefern
\NFolio{I}{639}\[b=\frac{a^2}{20},\]
und endlich die zweiten\Sic{k351} unter Verwertung der schon gefundenen Beziehungen:
\[a^5=-10^5.\]
Da aber unsere Gleichung infolge der symmetrischen Auswahl von \(\tau\) durchweg reelle Coefficienten besitzt, so ist notwendig \(a=-10\), und damit finden sich ingesamt\Sic{k115} für die unbekannten Constanten in (2) die durchgängig rationalen Zahlwerte:
\[a=-10,\quad b=5,\quad c=-22,\quad d=125,\quad e=-4,\quad f=-1.\]
\emph{Unsere gesuchte Resolvente sechsten Grades hat demnach die fertige Form}\Fn{Cf. „Ikos.“ p. 111 Formel (49).}:
\[\begin{aligned} J:J-1:1=(\tau^2-10\tau+5)^3&:(\tau^2-22\tau+125)(\tau^2-4\tau-1)^2 \\ &:-1728\tau. \end{aligned} \tag{3}\]

Wir bezeichnen Gleichung (3) fortan als die \emph{functionentheoretische} Gestalt unserer Resolvente sechsten Grades und setzen ihr eine zweite \emph{formentheoretische} Gestalt gegenüber. In der ersteren Gestalt ist nämlich die Unbekannte \(\tau\) eine Modulfunction, in der letzteren wird entsprechend die Unbekannte eine Modulform sein. Wir gelangen zu ihr, indem wir vorab die Aufgabe lösen, den Hauptmodul \(\tau\) als rationale Function von \(\zeta\) darzustellen. Statt aber hier in die Einzelheiten der Ableitung dieser Darstellung \(\tau=R(\zeta)\) einzuführen, geben wir sogleich als fertiges Resultat
\[\tau=\frac{125}{\zeta^5-\frac{1}{\zeta^5}+11} \tag{4}\]
an und wollen nun umgekehrt an der rechten Seite von (4) alle wesentlichen Eigenschaften von \(\tau\) nachweisen. Die rechte Seite von (4) bleibt in der That bei den zehn \(\zeta\)-Substitutionen
\[\zeta'=\varepsilon^\nu\zeta,\quad \zeta'=\frac{-\varepsilon^\nu}{\zeta},\quad (\nu=0, 1, 2, 3, 4)\]
unverändert, welche zufolge leichter Rechnung die unserer \(\Gamma_6\) zugeordnete Untergruppe \(G_{10}\) der \(G_{60}\) bilden\Fn{Man vergl. die ausführliche Angabe der 60 Ikosaedersubstitutionen in „Ikos.“ p. 43 Formel (32).}. Da wir überdies in (4) eine rationale Function zehnten Grades von \(\zeta\) haben, so wird dieselbe auf dem Polygon der \(\Gamma_6\) einwertig sein und also einen Hauptmodul der \(\Gamma_6\) abgeben. Derselbe wird, wie man aus (2) \Go{de-f-I-613}{p. 613} berechnet, bei \(\omega=i\infty\) zu Null, bei \(\omega=0\) aber \(\infty\), stimmt also mit \(\tau\) jedenfalls bis auf einen numerischen Factor. Dass aber letzterer mit 1 identisch \NFolio{I}{640}ist, ergiebt sich, weil die rechte und linke Seite von (4) bei \(\omega=i\infty\) übereinstimmend die Annäherung \(-125r\) besitzt, was man auf Grund von (3) \Go{de-f-I-639}{p. 639} bez. (6) \Go{de-f-I-614}{p. 614} leicht zeigt. Gleichung (4) giebt sonach in der That die richtige Darstellung von \(\tau\) als Function von \(\zeta\).

Jetzt schreiben wir unter Heranziehung der Formen \(\zeta_1\), \(\zeta_2\) die Gleichung (4) in der homogenen Gestalt:
\[\tau=\frac{125\zeta_1^6\zeta_2^6}{\zeta_1\zeta_2(\zeta_1^{10}+11\zeta_1^5\zeta_2^5-\zeta_2^{10})}.\]
Aber was hier im Nenner steht, ist nach (5) \Go{de-f-I-622}{p. 622} nichts anderes, als \(-\Delta^{-1}\), so dass wir für \(\tau\) die merkwürdige Darstellung:
\[\tau=-125\zeta_1^6\zeta_2^6\Delta \tag{5}\]
gewinnen. Wir sehen: \emph{Auch noch \(\sqrt[6]{\frac{\tau}{-\Delta}}\) ist eine eindeutige Modulform fünfter Stufe; denn sie ist unter zweckmässiger Fixierung der sechsten Einheitswurzel mit \(\zeta_1\zeta_2\sqrt{5}\) identisch.} Freilich gehört \(\zeta_1\zeta_2\sqrt{5}\) nicht direct zur \(\Gamma_6\), indem diese Grösse nämlich bei der Substitution \(\zeta_1'=-\zeta_2\), \(\zeta_2'=\zeta_1\) noch einen Zeichenwechsel erleidet. Jedenfalls aber gehört dieser Gruppe wieder die Modulform:
\[z=\sqrt[3]{\frac{\tau}{-\Delta}}=5\zeta_1^2\zeta_2^2 \tag{6}\]
an, und dieses \(z\) wollen wir jetzt an Stelle von \(\tau\) in (3) substituieren. Vorerst setzen wir die Proportion (3) in die Gleichung um:
\[-\frac{\tau}{\Delta}=\left(\frac{\tau^2-10\tau+5}{12g_2}\right)^3,\]
um aus ihr durch Ausziehen der dritten Wurzel
\[z=\frac{\tau^2-10\tau+5}{12g_2}\]
zu gewinnen. Dass übrigens bei dieser letzten Operation nicht etwa eine complexe dritte Einheitswurzel als Factor der linken oder rechten Seite auftritt, zeigt man unter Rücksicht auf die Darstellung (6) von \(z\) wieder durch Annäherung an \(\omega=i\infty\). Indem wir jetzt in der letzten Gleichung vollends \(\tau=-z^3\Delta\) substituieren, kommt als Gleichung für \(z\):
\[z^6+\frac{10}{\Delta}z^3-\frac{12g_2}{\Delta^2}z+\frac{5}{\Delta^2}=0, \tag{7}\]
\emph{womit die in Aussicht genommene formentheoretische Gestalt unserer Resolvente gewonnen ist}\Fn{In „Ikos.“ p. 110--112 ist die Anordnung gerade umgekehrt, wie hier im Texte, indem zuerst die formentheoretische Resolvente aufgestellt und aus ihr die functionentheoretische abgeleitet wird.}.

\NFolio{I}{641}Man wolle bemerken, dass die linke Seite der Gleichung (7) in den \(\omega_1\), \(\omega_2\) Homogeneität zeigt, indem nämlich jedes Glied derselben in \(\omega_1\), \(\omega_2\) von der Dimension 24 ist. In der That ist ja \(z\) Modulform vierter Dimension. Da übrigens \(\sqrt[3]{\Delta}\) der Dimension \((-4)\) angehört, so ist \(x=-z\sqrt[3]{\Delta}\) von der Dimension Null und stellt also eine Modulfunction dar. Die Substitution von \(x\) statt \(z\) in die letzte Gleichung giebt die oft benutzte Gestalt unserer Resolvente:
\[x^6-10x^3+\frac{12g_2}{\sqrt[3]{\Delta}}\cdot x+5=0. \tag{8}\]

Indessen gehört diese Gleichung nicht eigentlich der fünften, sondern der fünfzehnten Stufe an; wirklich ist ja auch \(x=z\sqrt[3]{\Delta}\)\Sic{k116} eine Modulfunction der fünfzehnten Stufe\Fn{Bei der fünften Stufe würde man übrigens bleiben, wenn man statt \(z\) die Function \(x=-g_2z\) substituiert. Es kommt dann als Resolvente (cf. „Ikos.“ p. 111): \[x^6-10Jx^3+12J^2x+5J^2=0.\]}.

\SecHead{\SecMark{1-3-4-s9}{§ 9. Näheres über die Resolvente sechsten Grades. Die Frage nach ihrem Affect}}{§ 9.}{Näheres über die Resolvente sechsten Grades. Die Frage nach ihrem Affect.}
Die Gleichungen sechsten Grades des vorigen Paragraphen sind Resolventen der Ikosaedergleichung und besitzen als solche eine Galois'sche Gruppe\Fn{Damit ist hier immer die Monodromiegruppe gemeint.} sechzigster Ordnung. Wir wollen diesen Satz hier nochmals unter Zugrundelegung der formentheoretischen Resolvente
\[z^6+\frac{10}{\Delta}z^3-\frac{12g_2}{\Delta^2}z+\frac{5}{\Delta^2}=0 \tag{1}\]
ableiten und sodann eine Reihe weiterer algebraischer Überlegungen an diese besonders interessante Form unserer Resolvente knüpfen.

Wir nennen die sechs Wurzeln von (1) im Anschluss an eine schon von Galois gebrauchte Bezeichnungsweise \(z_\infty\), \(z_0\), \(z_1\), \(z_2\), \(z_3\), \(z_4\), und zwar sei \(z_\infty\) der im vorigen Paragraphen schlechthin durch \(z\) bezeichnete Modul:
\[z_\infty=z(\omega_1, \omega_2)=5\zeta_1^2\zeta_2^2, \tag{2}\]
während wir alsdann weiter im Anschluss an \Go{de-fig-1-096}{Fig. 96}, \Go{de-f-I-635}{p. 635}:
\[z_\nu=z(-\omega_2, \omega_1-\nu\omega_2) \tag{3}\]
schreiben. Lassen wir jetzt \(J\) in seiner Ebene irgend welche geschlossene Wege beschreiben, so kommt das darauf hinaus, dass wir auf \(\omega\) irgend welche Modulsubstitutionen ausüben. Denken wir uns nun die sechs Wurzeln von (1) in die soeben schon geschriebene Anordnung gebracht und üben alsdann der formentheoretischen Gestalt von (1) entsprechend \NFolio{I}{642}homogene Modulsubstitutionen aus, so ist jeder solchen eine bestimmte Permutation der \(z_\infty\), \(z_0\), \(z_1\), \(\cdots\) zugeordnet\Fn{Will man übrigens lieber bei den nicht-homogenen Substitutionen bleiben, so kann man auch an Stelle von (1) die auf der vorigen Seite unter dem Texte mitgeteilte Form der Resolvente zu Grunde legen.}. Es entsprechen dabei den Substitutionen \(S\) und \(T\) die Permutationen:
\[\begin{aligned} S:&\quad z_\infty'=z_\infty,\quad z_\nu'=z_{\nu-1}, \\ T:&\left\{\begin{array}{lll} z_\infty'=z_0, & z_0'=z_\infty, & z_2'=z_2, \\ z_1'=z_4, & z_4'=z_1, & z_3'=z_3, \end{array}\right. \end{aligned} \tag{4}\]
wie man leicht zum Nachweis bringt. Da aber alle sechs \(z\) Moduln fünfter Stufe sind und überdies in den \(\omega_1\), \(\omega_2\) gerade Dimension aufweisen, so erhalten wir insgesamt nur sechzig Permutationen, die eine aus den beiden Permutationen (4) zu erzeugende \(G_{60}\) bilden. \emph{Diese \(G_{60}\) ist offenbar mit der Ikosaedergruppe holoedrisch isomorph und giebt uns die Galois'sche Gruppe der Gleichung \((1)\) in ihrer elementaren Form als Permutationsgruppe, und zwar unter Zugrundelegung des Rationalitätsbereichs der Coefficienten von \((1)\).} Wirklich ist jede Function der sechs Wurzeln, die ihren Wert bei den sechzig Permutationen der \(G_{60}\) nicht ändert, eine Modulform erster Stufe; als solche ist sie mit Rücksicht auf die Dimension der \(z\) in \(g_2\) und \(J\), und also auch in den Coefficienten von (1) rational darstellbar, d. h. sie ist für uns rational bekannt.

Wir können hier die Frage aufwerfen, wie man bei dieser Sachlage die Eigenart der besonderen Gleichung (1) gegenüber der allgemeinen Gleichung sechsten Grades in zweckmässigster Weise charakterisieren kann, oder (um es mit dem \Name{Kronecker}'schen Ausdruck zu bezeichnen) wie man den \emph{Affect} der Gleichung (1) am einfachsten angeben kann. Wir werden hier dem allgemeinen Brauche dadurch folgen, dass wir uns mit irgend einer rationalen Function \(f\) der sechs Wurzeln versehen, die so gebildet ist, dass sie bei den sechzig Permutationen der \(G_{60}\) numerisch unverändert bleibt, bei allen übrigen Permutationen der sechs Grössen \(z_\infty\), \(z_0\), \(\cdots\) indessen ihren Wert ändert. Eine derartige Function \(f\) nennen wir eine \emph{Affectfunction} von (1) und ziehen aus dem Fundamentalsatze der Galois'schen Theorie ganz allgemein das Resultat, dass irgend eine Affectfunction von (1) in einer particulär gewählten und übrigens den symmetrischen Functionen der sechs Wurzeln rational ist. Gegenwärtig wäre alsdann ein solches \(f\) gegenüber der Gesamtgruppe aller \(6!\) Permutationen der \(z\) noch eine \(\frac{6!}{60}=12\)-wertige Function und würde als solche einer Gleichung zwölften Grades genügen, deren Coefficienten sich aus den symmetrischen Functionen der \(z\) \NFolio{I}{643}rational aufbauen. Übrigens kann es vielleicht zweckmässig sein, statt einer einzelnen solchen Affectfunction mehrere rationale Functionen \(f\), \(f'\), \(\cdots\), der sechs Wurzeln zu setzen, die insgesamt gerade wieder bei jenen 60 Permutationen und nur bei diesen numerisch unverändert bleiben, während die einzelne Function vielleicht auch noch darüber hinaus bei anderen Permutationen der \(z\) ihren Wert nicht ändert; man bemerkt leicht, dass ein solches System \(f\), \(f'\), \(\cdots\), die einzelne Affectfunction zu ersetzen vermag. \emph{Den Affect von \((1)\) werden wir also dadurch in kürzester Weise fixieren können, dass wir irgend eine einzelne Affectfunction \(f\) oder ein solches Affectfunctions-System wirklich angeben.}

Es wäre nun nicht schwer, für die Gleichung (1) eine einzelne Affectfunction auf directem Wege aufzubauen; das betreffende Verfahren würde aber für ähnlich gebaute höhere Gleichungen, mit denen wir später zu thun haben, nicht mehr anwendbar sein. Wir wollen demnach zur Erledigung unserer Frage noch andere Mittel heranziehen und erinnern uns zu diesem Ende mit Vorteil des Umstandes, dass unsere Resolvente (1) eine besondere Ausdrucksform für ein ternäres Formenproblem, nämlich das „Problem der \(\mathsf{A}\)“ ist, welches letztere in „Ikos.“ II Kap. 4 in ausgiebiger Weise betrachtet worden ist. Besagte Formen \(\mathsf{A}\) müssen wir demnach vorab in Erinnerung bringen. Dieser Schritt bringt es denn freilich mit sich, dass wir an Stelle der Gleichung sechsten Grades für \(z\) vielmehr die Gleichung zwölften Grades der Betrachtung zu Grunde legen werden, der \(\sqrt{z}\) genügt. Wir werden sogleich bemerken, dass auch diese eine Resolvente der Ikosaedergleichung ist.

\SecHead{\SecMark{1-3-4-s10}{§ 10. Das Modulsystem der A. Affect der Resolvente zwölften Grades}}{§ 10.}{Das Modulsystem der \(\mathsf{A}\). Affect der Resolvente zwölften Grades.}
Nach Massgabe von „Ikos.“ II, 4 (\Go{de-f-I-211}{p. 211} u. f.) bezeichnen wir die drei quadratischen Verbindungen der Formen \(\zeta_1\), \(\zeta_2\) in der folgenden Art:
\[\mathsf{A}_0=-\zeta_1\zeta_2,\quad \mathsf{A}_1=\zeta_2^2,\quad \mathsf{A}_2=-\zeta_1^2. \tag{1}\]
In diesen \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\) haben wir drei Modulformen fünfter Stufe zweiter Dimension gewonnen, die ihrerseits den Hauptmodul \(\zeta\) in der Gestalt:
\[\zeta=-\frac{\mathsf{A}_0}{\mathsf{A}_1}=\frac{\mathsf{A}_2}{\mathsf{A}_0} \tag{2}\]
darstellen. Zwischen den \(\mathsf{A}\) besteht offenbar die Relation
\[\mathsf{A}_0^2+\mathsf{A}_1\mathsf{A}_2=0, \tag{3}\]
welche man, wenn man will, als homogen geschriebene Gleichung eines Kegelschnitts auffassen kann; dieser letztere ist alsdann im Sinne unserer allgemeinen Entwicklungen \Go{de-f-I-591}{p. 591} wechselweise eindeutig auf das Polygon der Hauptcongruenzgruppe fünfter Stufe bezogen.

\NFolio{I}{644}Das Verhalten der \(\mathsf{A}\) bei Ausübung homogener Modulsubstitutionen berechnen wir ohne weiteres aus dem entsprechenden Verhalten der \(\zeta_1\), \(\zeta_2\). Wir finden, dass sich die \(\mathsf{A}\) ternär homogen substituieren, und erhalten insbesondere für die Operationen \(S\) und \(T\) aus (7) \Go{de-f-I-620}{p. 620} die nachfolgenden Substitutionen (cf. „Ikos.“ p. 213, Formel (4)):
\[\left\{\begin{aligned} S:&\quad \mathsf{A}_0'=\mathsf{A}_0,\quad \mathsf{A}_1'=\varepsilon^4\mathsf{A}_1,\quad \mathsf{A}_2'=\varepsilon\mathsf{A}_2, \\ T:&\left\{\begin{aligned} \sqrt{5}\mathsf{A}_0'&=\mathsf{A}_0+\mathsf{A}_1+\mathsf{A}_2, \\ \sqrt{5}\mathsf{A}_1'&=2\mathsf{A}_0+(\varepsilon^2+\varepsilon^3)\mathsf{A}_1+(\varepsilon+\varepsilon^4)\mathsf{A}_2, \\ \sqrt{5}\mathsf{A}_2'&=2\mathsf{A}_0+(\varepsilon+\varepsilon^4)\mathsf{A}_1+(\varepsilon^2+\varepsilon^3)\mathsf{A}_2. \end{aligned}\right. \end{aligned}\right. \tag{4}\]
Durch Wiederholung und Combination dieser Substitutionen erhalten wir eine mit der Ikosaedergruppe holoedrisch isomorphe \(G_{60}\) ternärer \(\mathsf{A}\)-Substitutionen, deren vollständige Aufstellung keine Schwierigkeiten haben würde. Als besonders bemerkenswerten Umstand nennen wir noch, dass die \(\mathsf{A}\) infolge ihrer geraden Dimension insgesamt nur 60 Substitutionen bilden, im Gegensatze zu den Formen \(\zeta_1\), \(\zeta_2\), welche als solche der ersten Dimension eine \emph{homogene} Ikosaedergruppe \(G_{120}\) herstellen.

Indem wir die drei Ikosaederformen \(H\), \(T\), \(f\) derart schreiben, dass sie sich ganz und rational aus den quadratischen Verbindungen der \(\zeta_1\), \(\zeta_2\) aufbauen, können wir sie ohne weiteres als ganze homogene Functionen der Grade 10 bez. 15 und 6 in den \(\mathsf{A}\) darstellen und gewinnen dann an Stelle der Formeln (5) \Go{de-f-I-622}{p. 622} das System der drei Gleichungen:
\[\begin{gathered} \Phi(\mathsf{A}_0, \mathsf{A}_1, \mathsf{A}_2)=-\frac{12g_2}{\Delta^2},\quad \Psi(\mathsf{A}_0, \mathsf{A}_1, \mathsf{A}_2)=\frac{216g_3}{\Delta^3}, \\ \mathsf{X}(\mathsf{A}_0, \mathsf{A}_1, \mathsf{A}_2)=-\frac{1}{\Delta}, \end{gathered} \tag{5}\]
wo linker Hand die drei in Rede stehenden Formen gemeint sind. Dieselben verhalten sich gegenüber den Operationen (4), nötigenfalls unter Benutzung der Identität (3), invariant und lassen sich eben infolge dieser Identität in eine grosse Reihe verschiedener Gestalten umsetzen\Fn{Man sehe z. B. die in „Ikos.“ p. 215 mitgeteilten Formen \(C'\), \(D\), \(B'\), welche bis auf numerische Factoren (unter Obacht auf (3)) mit den Formen \(\Phi\), \(\Psi\), \(\mathsf{X}\) identisch sind. Die Formen \(C'\), \(D\), \(B'\) haben indes noch eine weitergehende Bedeutung: sie verhalten sich gegenüber den Substitutionen (4) invariant, auch ohne dass man das Bestehen der Identität (3) voraussetzt. Auf die in diesem Umstande liegende Verallgemeinerung können wir an dieser Stelle nicht eingehen.}. Man denke sich jetzt die drei Formen \(\Phi\), \(\Psi\), \(\mathsf{X}\) mit Rücksicht auf die zwischen ihnen bestehende Relation:
\[\Phi^3+\Psi^2+1728\mathsf{X}^5=0\text{\Sic{k352}}\] \NFolio{I}{645}beliebig gewählt und verlange dann die zugehörigen, Gleichung (3) befriedigenden Wertsysteme \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\) zu berechnen. Das so gestellte Problem sechzigsten Grades werden wir als \emph{das Formenproblem der \(\mathsf{A}\)} bezeichnen und erkennen dessen Galois'schen Charakter äusserlich daran, dass sich alle sechzig Lösungssysteme \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\) in einem unter ihnen vermöge der aus (4) entspringenden Substitutionen linear darstellen.

Nun ist die Sachlage die, dass unser soeben formuliertes Problem der \(\mathsf{A}\) die Gleichung sechsten Grades (1) \Go{de-f-I-641}{p. 641} oder, was einfacher ist, die Gleichung zwölften Grades:
\[(\sqrt{z})^{12}+\frac{10}{\Delta}(\sqrt{z})^6-\frac{12g_2}{\Delta^2}(\sqrt{z})^2+\frac{5}{\Delta^2}=0,\tag{6}\]
welcher \(\sqrt{z}\) genügt\Fn{Dieselbe gehört, wie man sich durch (6) \Go{de-f-I-640}{p. 640} leicht überzeugen kann, zu denjenigen sechs \(\Gamma_{12}\), die den sechs cyclischen \(G_5\) innerhalb der \(G_{60}\) entsprechen.}, zur Resolvente hat. \emph{In der That gestatten die Quadratwurzeln aus den \(z\) in den \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\) eine sehr elegante Darstellung}, die aus den Formeln (6) \Go{de-f-I-640}{p. 640} und (3) \Go{de-f-I-641}{p. 641} mit Rücksicht auf das Verhalten der \(\mathsf{A}\) bei \(S\) und \(T\) entspringt:
\[\begin{aligned}\sqrt{z_\infty}&=-\sqrt{5}\mathsf{A}_0,\\ \sqrt{z_\nu}&=\mathsf{A}_0+\varepsilon^\nu\mathsf{A}_1+\varepsilon^{4\nu}\mathsf{A}_2\FnM,\end{aligned}\tag{7}\]\FnT{Der Fortgang von \(z\) zu \(\sqrt{z}\) erfordert die Auswahl des zunächst fraglichen Vorzeichens. Wie dasselbe für die in den Formeln (7) aufgenommenen Modulformen \(\sqrt{z}\) fixiert ist, geht aus den rechten Seiten dieser Formeln hervor.}
und andrerseits erweisen sich auch die Coefficienten von (6) als rationale Functionen der beim Probleme der \(\mathsf{A}\) bekannten Grössen \(\Phi\), \(\mathsf{X}\). Beiläufig bemerken wir, dass das in (7) auftretende Schema von \Name{Jacobi} allgemein für \((n+1)\) Grössen formuliert wurde (unter \(n\) eine ungerade Primzahl verstanden), und dass man daher nach dem Vorschlage \Name{Brioschi}'s, Gleichungen der hier auftretenden Art \Name{Jacobi}'sche Gleichungen nennt\Fn{Man vergl. übrigens „Ikos.“ p. 147, 150.}.

Um jetzt den Affect der Gleichung (6) äusserlich erkennbar festzulegen, haben wir einfach auf das Problem der \(\mathsf{A}\) Bezug zu nehmen. Aus den Relationen (7) berechnen wir uns
\[\begin{gathered}5\mathsf{A}_0=-\sqrt{5}\sqrt{z_\infty},\\ 5\mathsf{A}_1=\sum_{\nu=0}^{4}\varepsilon^{-\nu}\sqrt{z_\nu},\quad 5\mathsf{A}_2=\sum_{\nu=0}^{4}\varepsilon^{\nu}\sqrt{z_\nu},\end{gathered}\tag{8}\]
während andrerseits aus den nämlichen Relationen auch noch folgt:
\NFolio{I}{646}\[\begin{gathered}\sqrt{5}\sqrt{z_\infty}+\sum_{\nu}\sqrt{z_\nu}=0,\\ \sum_{\nu}\varepsilon^{2\nu}\sqrt{z_\nu}=0,\quad \sum_{\nu}\varepsilon^{3\nu}\sqrt{z_\nu}=0.\end{gathered}\tag{9}\]
Hier schliessen wir aus (8), dass nicht nur \(\Phi\) und \(\mathsf{X}\), sondern auch \(\Psi\) rational in den \(\sqrt{z}\) ist, und wir denken uns neben den Coefficienten von (6) auch den Wert von \(\Psi\), der aus diesen Coefficienten nur erst durch eine Quadratwurzel zu berechnen ist, ausdrücklich gegeben. \emph{In dem so fixierten Rationalitätsbereich werden alsdann die linken Seiten von \((9)\) für unsere Gleichung zwölften Grades ein Affectfunctions-System bilden.} In der That sind die linken Seiten von (9), ohne in den Wurzeln von (6) symmetrisch zu sein, rational bekannt, indem sie in einfachster Weise den Wert Null haben. Sie genügen aber auch, um den Affect festzulegen. Denn nehmen wir die Gleichungen (9) als bestehend an, so definieren die Formeln (8) drei, die Identität (3) \Go{de-f-I-643}{p. 643} erfüllende Grössen \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\), für welche wir dann umgekehrt aus unserer Gleichung (6) und dem adjungierten Werte \(\Psi\) das „Problem der \(\mathsf{A}\)“ formulieren können. Aber dieses Problem hat nur 60 Lösungen, und dem geht es, wie wir hier nicht noch ins einzelne darlegen wollen, parallel, dass die linken Seiten von (9) insgesamt nur bei gewissen 60 Permutationen der \(\sqrt{z}\) ihren Wert nicht ändern, eben denjenigen, welche die Galois'sche Gruppe von (6) abgeben.

\SecHead{\SecMark{1-3-4-s11}{§ 11. Die fünf gleichberechtigten Γ₅ der fünften Stufe und die zugehörige Fläche F₅}}{§ 11.}{Die fünf gleichberechtigten \(\Gamma_5\) der fünften Stufe und die zugehörige Fläche \(F_5\)\Fn{Diesem und dem folgenden Paragraphen liegt die Arbeit von \Name{Klein}, \emph{Über die Erniedrigung der Modulargleichungen}, Math. Ann. Bd. 14 (1878) zu Grunde.}.}
Nach dem \Go{de-f-I-489}{p. 489} formulierten Galois'schen Satze giebt es bei \(q=5\) als Congruenzgruppen von niederstem Index fünf gleichberechtigte \(\Gamma_5\), welche den fünf gleichberechtigten Tetraedergruppen \(G_{12}\) innerhalb der Ikosaedergruppe \(G_{60}\) zugeordnet sind. Wir wollen diese Gruppen jetzt des näheren untersuchen, um die ihnen entsprechende Resolvente fünften Grades der Ikosaedergleichung wiederum auf functionentheoretisch-geometrischem Wege aufzustellen.

Sei \(\Gamma_5\) eine einzelne unter den fraglichen Gruppen, \(G_{12}\) aber die ihr entsprechende Untergruppe der \(G_{60}\). In dieser \(G_{12}\) ist alsdann sicher die \(G_5\) der fünf Substitutionen 1, \(S\), \(S^2\), \(S^3\), \(S^4\) nicht enthalten, und wir entnehmen daraus ohne weiteres, dass unter den fünf Doppeldreiecken 1, \(S\), \(S^2\), \(S^3\), \(S^4\) keine zwei bezüglich der \(\Gamma_5\) äquivalent sind. \NFolio{I}{647}Da aber für die \(\Gamma_5\) insgesamt nur fünf inäquivalente Doppeldreiecke existieren, so folgt, dass wir ein Fundamentalpolygon für die \(\Gamma_5\) aus diesen fünf Doppeldreiecken aufbauen können. Statt ihrer können wir aber auch die Doppeldreiecke \(S^{-2}\), \(S^{-1}\), 1, \(S\), \(S^2\) wählen, wie solches in \Go{de-fig-1-098}{Fig. 98} geschehen ist, wo diese Dreiecke dann mit den Nummern 1 bis 5 versehen sind.

\Figure{1-098}{Fig.~98.}
Hier werden nun jedenfalls die beiden geraden Randcurven, welche \Go{de-fig-1-098}{Fig. 98} nach rechts und links hin abschliessen, einander zuzuordnen sein; denn sie correspondieren durch die Substitution \(S^5\). Es fragt sich nun weiter, wie die zehn unteren freien Elementardreiecksseiten der \Go{de-fig-1-098}{Fig. 98} einander zuzuordnen sind. Ohne hier in die Einzelheiten der Untersuchung einzuführen, constatieren wir sogleich, dass die in \Go{de-fig-1-098}{Fig. 98} angedeutete Zuordnung jedenfalls zu einer unserer \(\Gamma_5\) führt. Erstlich nämlich lässt sich das Polygon \Go{de-fig-1-098}{Fig. 98} durch Zusammenbiegen auf einander bezogener Randcurven in eine einfach bedeckte Ebene verwandeln, deren in \Go{de-fig-1-099}{Fig. 99} gegebene Einteilung, wie man sich überzeugen wolle, den Bedingungen des Verzweigungssatzes vollständig genügt. Es definiert also das Polygon \Go{de-fig-1-098}{Fig. 98} eine \(\Gamma_5\) und zwar eine solche der fünften Classe, wie man an der Zahl der bei \(\omega=i\infty\) zusammenhängenden Dreiecke sieht. Aber eine Untergruppe fünfter Classe ist nach bekannten Sätzen des vorigen Abschnitts notwendig eine Congruenzgruppe fünfter Stufe, und da giebt es als zum Index 5 gehörig nur die eine Art unserer fünf gleichberechtigten \(\Gamma_5\). \emph{\Go{de-fig-1-098}{Fig. 98} stellt uns also wirklich das Polygon, \Go{de-fig-1-099}{Fig. 99} die geschlossene Fläche \(F_5\) einer unserer \(\Gamma_5\) dar.} Die Polygone der übrigen vier \(\Gamma_5\) gewinnen wir einfach dadurch, dass wir in \Go{de-fig-1-098}{Fig. 98} nicht das Dreieck 3, sondern der Reihe nach die Dreiecke 1, 2, 4, 5 als Ausgangsdreieck der Modulteilung ansehen\Fn{Es entspringt zugleich aus der Überlegung des Textes, dass sich die Randcurven der \Go{de-fig-1-098}{Fig. 98} in anderen als den hiermit zur Geltung gekommenen Arten nicht zuordnen lassen, wofern wir mit dem Verzweigungssatz in Übereinstimmung bleiben wollen. Damit begründet sich dann wieder die Thatsache, dass die sogleich zu berechnende Resolvente fünften Grades nach Auswahl des Hauptmoduls durch die blosse Angabe der Verzweigungspunkte der \(F_5^{(J)}\) bereits eindeutig bestimmt ist.}.

\Figure{1-099}{Fig.~99.}
\NFolio{I}{648}Dieses Resultat kann man übrigens rein rechnerisch in folgender Weise bestätigen. Die Erzeugenden der zunächst betrachteten \(\Gamma_5\) sind neben \(S^5\) die drei in \Go{de-fig-1-098}{Fig. 98} durch \(v_1\), \(v_2\), \(v_3\) bezeichneten Substitutionen. Wir berechnen für deren Gestalt sehr leicht:
\[v_1(\omega)=\frac{\omega+3}{-\omega-2},\quad v_2(\omega)=\frac{-1}{\omega},\quad v_3(\omega)=\frac{2\omega-3}{\omega-1}.\tag{1}\]
Hier befriedigen \(v_1\), \(v_2\) die Congruenzen:
\[{v_1}^3\equiv 1,\quad {v_2}^2\equiv 1,\quad (v_1v_2)^3\equiv 1, \Mod{5},\]
erzeugen also, modulo 5 betrachtet, eine Tetraedergruppe \(G_{12}\). Dieser \(G_{12}\) gehört dann aber auch die Operation \(v_3\) an, denn wir berechnen sofort, dass modulo 5 die Congruenz \(v_3\equiv {v_1}^2v_2\) besteht.

Die Verzweigung der unseren \(\Gamma_5\) zugehörigen fünfblättrigen Fläche \(F_5\) über der \(J\)-Ebene liegt in \Go{de-fig-1-099}{Fig. 99} offen vor Augen. Wir stellen die Lage und Art der Verzweigungspunkte hier zum Schlusse ausführlich zusammen: \emph{Bei \(J=1\) verläuft ein Blatt der \(F_5\) isoliert, die vier anderen sind zu Paaren in zwei Verzweigungspunkten mit einander verbunden; bei \(J=0\) verlaufen zwei Blätter isoliert, während die übrigen drei in einem Verzweigungspunkte cyclisch zusammenhängen; bei \(J=\infty\) hängen alle fünf Blätter in einem Verzweigungspunkte cyclisch zusammen.} Diese Sätze werden wir sogleich zur Verwendung zu bringen haben.

\SecHead{\SecMark{1-3-4-s12}{§ 12. Aufstellung der Resolvente fünften Grades}}{§ 12.}{Aufstellung der Resolvente fünften Grades.}
Die Gewinnung der Resolvente fünften Grades geschieht jetzt in ganz ähnlicher Weise, wie diejenige der Resolvente sechsten Grades in \Go{de-1-3-4-s8}{§ 8}. Die durch \Go{de-fig-1-098}{Fig. 98} definierte \(\Gamma_5\) ist vom Geschlechte \(p=0\), besitzt also einen Hauptmodul, den wir \(\tau\) nennen wollen. Wir werden denselben jedenfalls so fixieren, dass die verticale Symmetrielinie der \Go{de-fig-1-099}{Fig. 99} die reelle \(\tau\)-Axe wird. Solches trifft zu, wenn wir in den drei Punkten \(\omega=i\), \(\varrho\), \(i\infty\) für \(\tau(\omega)\) die Werte:
\[\tau(i)=0,\quad \tau(\varrho)=3,\quad \tau(i\infty)=\infty\tag{1}\]
festsetzen.

Indem dann wieder \(\tau\) mit \(J\) durch eine Relation der Form (7) \Go{de-f-I-592}{p. 592} verbunden ist, specificieren wir auf Grund der Angaben am Schlusse des vorigen Paragraphen diese Relation zu dem Ansatze:
\NFolio{I}{649}\[J:J-1:1=(\tau^2+a\tau+b)(\tau-3)^3:\tau(\tau^2+c\tau+d)^2:e,\tag{2}\]
wobei \(a\), \(b\), \(c\), \(d\), \(e\) noch zu bestimmende numerische Coefficienten sind. Zur Auswertung derselben berechnen wir uns die Functionaldeterminante von \(\mathsf{X}\) und \(\Psi\), welche hier in einfachster Weise:
\[e\frac{d\Psi}{d\tau}=5e(\tau^2+c\tau+d)\left(\tau^2+\frac{3c}{5}\tau+\frac{d}{5}\right)\tag{3}\]
wird. Auf Grund der Identität \(\Phi=\Psi+\mathsf{X}\) finden wir durch elementare Überlegung, dass (3) den cubischen Factor von \(\Phi\) noch quadratisch enthalten wird. Da aber \(\Phi\) und \(\Psi\) jedenfalls keine Linearfactoren gemeinsam haben können, so entspringt aus der gerade gegebenen Überlegung die Identität:
\[\tau^2+\frac{3c}{5}\tau+\frac{d}{5}=(\tau-3)^2,\]
so dass wir \(c=-10\), \(d=45\) finden. Des weiteren wird die Functionaldeterminante
\[\mathsf{X}\frac{d\Phi}{d\tau}-\Phi\frac{d\mathsf{X}}{d\tau}=5e(\tau-3)^2\left(\tau^2+\frac{4a-6}{5}\tau+\frac{3b-3a}{5}\right)\]
den quadratischen Factor \((\tau^2-10\tau+45)\) von \(\Psi\) noch linear enthalten, woraus man sofort die Identität
\[\tau^2+\frac{4a-6}{5}\tau+\frac{3b-3a}{5}=\tau^2-10\tau+45\]
zieht. Der Vergleich der Coefficienten giebt \(a=-11\), \(b=64\), während wir endlich für \(e\) den Wert
\[e=\Phi(0)-\Psi(0)=-1728\]
finden. \emph{Die einfachste functionentheoretische Gestalt der Resolvente fünften Grades ist demnach in fertig ausgerechneter Form}\Fn{Cf. „Ikos.“ p. 102 Formel (21), wo die hier mit \(\tau\) bezeichnete Grösse \(r\) genannt ist. Über die Darstellung derselben in \(\zeta\) sehe man „Ikos.“ p. 103 u. f. Ebendaselbst sind noch zahlreiche andere Formen der Resolvente fünften Grades berechnet.}:
\[J:J-1:1=(\tau^2-11\tau+64)(\tau-3)^3:\tau(\tau^2-10\tau+45)^2:-1728.\tag{4}\]

Um eine formentheoretische Gestalt für die Resolvente fünften Grades zu gewinnen, ziehen wir zuvörderst aus der Proportion (4) die Gleichung:
\[\frac{1728\cdot 27{g_3}^2}{-\Delta}=\tau(\tau^2-10\tau+45)^2\]
und führen sodann die Modulform fünfter Stufe sechster Dimension:
\[z=\sqrt{\frac{\tau}{-\Delta}}=\frac{6^3g_3}{\Delta(\tau^2-10\tau+45)}\tag{5}\]
ein, wobei das zunächst fragliche Vorzeichen von \(z\) durch den rechter \NFolio{I}{650}Hand stehenden Ausdruck dieses Moduls eindeutig bestimmt ist. Indem man durchgehends \(\tau\) durch \(z\) ersetzt, \emph{kommt als formentheoretische Gestalt der Resolvente}\Fn{Vergl. „Ikos.“ p. 105 Formel (27).}:
\[z^5+\frac{10}{\Delta}z^3+\frac{45}{\Delta^2}z-\frac{216g_3}{\Delta^3}=0.\tag{6}\]
Noch andere einfache Gestalten für die in Rede stehende Resolvente erhalten wir durch die Substitution \(x=z\sqrt{-\Delta}\), wobei
\[x^5-10x^3+45x+\frac{216g_3}{\sqrt{-\Delta}}=0\tag{7}\]
entspringt (die eigentlich der zehnten Stufe angehört), oder auch durch die Substitution \(y=3g_3z\), wodurch wir erhalten:
\[3y^5+10(J-1)y^3+15(J-1)^2y-8(J-1)^3=0.\tag{8}\]

Wir haben hier in einer Reihe verschiedener Formen eine Gleichung fünften Grades mit einer Monodromiegruppe sechzigster Ordnung kennen gelernt. Diese Gruppe wird sich als Permutationsgruppe der fünf Wurzeln aus den sechzig geraden Vertauschungen derselben zusammensetzen. Als Affectfunction könnten wir daher gegenwärtig in einfachster Weise das Differenzenproduct der Wurzeln vorlegen, und thatsächlich ist dasselbe rational bekannt, nämlich rational in \(g_2\) und \(g_3\) darstellbar. Man vergleiche darüber die Entwicklungen in „Ikos.“ p. 108 und 109, wo sich für drei verschiedene Gestalten der Resolvente das fragliche Differenzenproduct rational in den bekannten Grössen berechnet findet.

\ShortRule
Hiermit sind die beiden interessantesten Resolventen für das zur fünften Stufe gehörende Problem sechzigsten Grades zur Besprechung gelangt. Die so gegebenen Entwicklungen müssen nun überhaupt zur Charakterisierung der ausgezeichneten Untergruppen des Geschlechtes \(p=0\) hinreichend sein.

\clearpage
\UnitStart{1-3-5}{3}{III, 5. Über Modulfunctionen, die sich aus den Galois'schen Hauptmoduln herstellen lassen}{4}
\NFolio{I}{651}\ChapNo{Fünftes Kapitel.}\ChapTitle{Über Modulfunctionen, die sich aus den Galois'schen Hauptmoduln herstellen lassen.\Fn{Die Entwicklungen des gegenwärtigen Kapitels sind, soweit nichts anderes angegeben ist, aus älteren Untersuchungen des \Sp{Herausgebers} hervorgegangen.}}
Im Anschluss an die voraufgehend entworfene Theorie der Galois'schen Hauptmoduln lässt sich jetzt eine ganze Reihe weiterer Untergruppen functionentheoretisch behandeln, indem sich nämlich deren Moduln teils durch einfache Operationen aus den Galois'schen Hauptmoduln herstellen, teils aber mit Hülfe der bei den Galois'schen Hauptmoduln zu Tage getretenen Gesetze explicite leicht gewinnen lassen. Hierfür werden wir im Laufe des gegenwärtigen Kapitels eine Anzahl von Beispielen kennen lernen. Bei der Auswahl derselben ist erstlich die Absicht massgeblich, für den hyperelliptischen, sowie elliptischen Fall ausführliche Untersuchungen beizubringen, und wir erledigen in diesem Sinne am Anfang des Kapitels die beiden ausgezeichneten Untergruppen \(\Gamma_{48}\) und \(\Gamma_{120}\), welche nach \Go{de-f-I-607}{p. 607} zu hyperelliptischen Flächen führen, während der Abschluss des Kapitels einer zusammenhängenden Untersuchung der zu \(p=1\) gehörenden ausgezeichneten \(\Gamma_{72}\) gewidmet ist. Auf der anderen Seite müssen wir hier auf diejenigen Modulfunctionen zu sprechen kommen, welche seit langer Zeit in der Theorie der elliptischen Functionen betrachtet worden sind. Dieselben gehören im Sinne unserer Ausdrucksweise zu den Stufen 4, 8, 16; inzwischen ist es aus Gründen der Darstellung zweckmässig, die Behandlung dieser Moduln vor der Untersuchung der zur Stufe 6 gehörenden \(\Gamma_{72}\) vorweg zu nehmen. Wir kommen auf die in Rede stehenden Grössen demnach sogleich nach Erledigung der hyperelliptischen Fälle zu sprechen.

\SecHead{\SecMark{1-3-5-s1}{§ 1. Die zu hyperelliptischen Gebilden führenden ausgezeichneten Γ₄₈ und Γ₁₂₀}}{§ 1.}{Die zu hyperelliptischen Gebilden führenden ausgezeichneten \(\Gamma_{48}\) und \(\Gamma_{120}\).}
Im vorletzten Kapitel (\Go{de-f-I-607}{p. 607}) haben wir gesehen, dass es unter allen ausgezeichneten Untergruppen \(\Gamma_\mu\) der Modulgruppe höchstens zwei \NFolio{I}{652}geben kann, deren zugehörige Modulfunctionen ein hyperelliptisches Gebilde abgeben. Die erste unter ihnen war eine zur achten Classe gehörende \(\Gamma_{48}\), und wir wollen jetzt untersuchen, ob denn eine solche Gruppe wirklich existiert.

Als die zu den Modulformen \((-2)^{\text{ter}}\) Dimension \(\mu_3\), \(\mu_4\) gehörende Gruppe lernten wir diejenige homogene ausgezeichnete Congruenzgruppe achter Stufe kennen, welche sich modulo 8 genommen auf die unter (16) \Go{de-f-I-633}{p. 633} gegebenen Substitutionen reducierte. Wie man sieht, enthält diese homogene \(\Gamma_{48}\) die Operation \(T^2\), so dass ihr in der nicht-homogenen Modulgruppe \(\Gamma\) eine Untergruppe \(\Gamma_{48}\) achter Stufe von dem nämlichen Index 48 zugeordnet ist. Die so gewonnene ausgezeichnete nicht-homogene Congruenzgruppe achter Stufe besteht aus allen modulo 8 mit:
\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 4\\ 4, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 4\\ 0, & 5\end{pmatrix},\quad \begin{pmatrix}5, & 0\\ 4, & 5\end{pmatrix}\tag{1}\]
congruenten Substitutionen und gehört, wie man sofort berechnet, zum Geschlechte \(p=2\), so dass für sie der hyperelliptische Fall thatsächlich vorliegt.

Die in Rede stehende \(\Gamma_{48}\) ist in der Hauptcongruenzgruppe vierter Stufe als Untergruppe vom Index zwei enthalten, und es wird sich demgemäss umgekehrt das Polygon \(F_{48}\) der \(\Gamma_{48}\) aus zwei Polygonen der eben gemeinten \(\Gamma_{24}\) aufbauen lassen. Thatsächlich erhalten wir ein \(F_{48}\), indem wir an dem in \Go{de-fig-1-082}{Fig. 82} (\Go{de-f-I-355}{p. 355}) angegebenen Dreieckscomplex einen völlig gleichen nach rechts hin anlagern und dessen untere Randcurven nach dem Gesetze\Fn{Wir benutzen hier wieder die schon \Go{de-f-I-368}{p. 368} u. f. zur Geltung gekommene Schreibweise.}:
\[\begin{gathered}(\nu-1/2, \nu)-(\nu+4, \nu+9/2),\quad (\nu, \nu+1/2)-(\nu+7/2, \nu+4);\\ \nu=0, 1, 2, 3\end{gathered}\]
zusammenordnen. Man rechnet nämlich leicht aus, dass die dieser Zuordnung entsprechenden erzeugenden Substitutionen modulo 8 alle zu den Typen (1) gehören. Dem Aufbau des Polygons \(F_{48}\) aus zwei Polygonen \(F_{24}\) vierter Stufe entspricht nun weiter der Umstand, dass wir die geschlossene Fläche \(F_{48}\) in einfachster Weise durch doppelte Überdeckung der oktaedrisch geteilten Kugel erzielen können. Beide Blätter werden dabei, damit \(p=2\) wird, in sechs Verzweigungspunkten zusammenhängen, und man bemerkt sofort, dass diese nirgendwo anders als in den sechs Ecken des Oktaeders gelegen sein können.

\NFolio{I}{653}Die functionentheoretische Behandlung der \(\Gamma_{48}\) erledigt sich hiernach fast von selbst. Als zweiwertige Function der \(F_{48}\) werden wir etwa den Hauptmodul \(\mu\) des vorigen Kapitels heranziehen, der dann in den sechs eben genannten Verzweigungspunkten die Werte 0, \(\infty\), \(\pm 1\), \(\pm i\) besitzt. Wir schliessen nach \Go{de-f-I-571}{p. 571} ohne weiteres: \emph{Die beiden Grössen:}
\[\mu, \sqrt{\mu(\mu^4-1)}\tag{2}\]
\emph{bilden ein volles Modulsystem der \(\Gamma_{48}\)}\Fn{Ein mehr symmetrisch gebautes volles System der \(\Gamma_{48}\) hat man, wie wir nebenbei bemerken, in den beiden Grössen \({\mu_1}^2\mu_2\cdot\sqrt[4]{\Delta}\), \(\mu_1{\mu_2}^2\cdot\sqrt[4]{\Delta}\).}. Gegenüber den Substitutionen der zur \(\Gamma_{48}\) gehörenden endlichen \(G_{48}\) erfährt \(\mu\) nur 24 lineare Substitutionen (in Übereinstimmung mit dem hierauf bezüglichen Satze \Go{de-f-I-606}{p. 606}). Es verdient demgegenüber bemerkt zu werden, dass wir in
\[\mu_3=\mu_1\sqrt[4]{\Delta},\quad \mu_4=\mu_2\sqrt[4]{\Delta}\tag{3}\]
zwei zur \(\Gamma_{48}\) gehörende Modulformen besitzen, \emph{welche eine mit der nicht-homogenen \(G_{48}\) holoedrisch isomorphe Gruppe von 48 binären Substitutionen erleiden.} Denselben einfachen Charakter hat demgemäss auch das System der beiden Modulfunctionen der \(\Gamma_{48}\):
\[\mu_5=\frac{\mu_3g_2}{g_3},\quad \mu_6=\frac{\mu_4g_2}{g_3};\]
in ihnen haben wir dann wieder ein volles Modulsystem der \(\Gamma_{48}\), indem sich in der That die beiden Grössen (2) ohne Mühe in der nachfolgenden Gestalt rational durch \(\mu_5\) und \(\mu_6\) ausdrücken lassen:
\[\mu=\frac{\mu_5}{\mu_6},\quad \sqrt{\mu(\mu^4-1)}=\frac{\mu_6}{9\sqrt{2}}\cdot\frac{\mu^{12}-33\mu^8-33\mu^4+1}{\mu^8+14\mu^4+1}.\]

Die \(\Gamma_{48}\) ist die erste von uns ausführlich betrachtete Gruppe eines Geschlechtes \(p>0\); wir ergreifen die Gelegenheit, die beiden ihr zugehörigen Integrale erster Gattung gleichfalls explicite in die Untersuchung einzuführen. Unter Aufnahme eines geeigneten Zahlenfactors schreiben wir dieselben nach \Go{de-f-I-571}{p. 571} in der Gestalt:
\[j_1(\omega)=-\frac{3}{2\sqrt{2}}\int\frac{\mu d\mu}{\sqrt{\mu(\mu^4-1)}},\quad j_2(\omega)=-\frac{3}{2\sqrt{2}}\int\frac{d\mu}{\sqrt{\mu(\mu^4-1)}},\]
die wir jetzt noch in eine sehr viel elegantere Form umsetzen werden. Zuvörderst berechnen wir nämlich aus (1), \Go{de-f-I-618}{p. 618} unter Gebrauch von (3) für das Differential \(d\mu\) die Darstellung:
\[d\mu=\frac{{\omega_2}^2d\omega}{4\pi i{\mu_2}^2}=\frac{-\sqrt{\Delta}(\omega_1d\omega_2-\omega_2d\omega_1)}{4\pi i{\mu_4}^2}.\] \NFolio{I}{654}Dabei ist das Differential \({\omega_2}^2d\omega\) rechter Hand durch \(-(\omega_1d\omega_2-\omega_2d\omega_1)\) ersetzt, eine Schreibweise von \({\omega_2}^2d\omega\), bei der die Invarianz dieses Ausdrucks gegenüber der Anwendung von homogenen Modulsubstitutionen unmittelbar evident ist. Andrerseits zieht man aus (15) \Go{de-f-I-633}{p. 633} ohne weiteres:
\[\frac{1}{\sqrt{\mu(\mu^4-1)}}=\frac{{\mu_4}^3}{\sqrt{2\Delta}},\]
so dass die beiden Integrale der \(\Gamma_{48}\) die Gestalt annehmen:
\[j_1=\frac{3}{16\pi i}\int\mu_3(\omega_1d\omega_2-\omega_2d\omega_1),\quad j_2=\frac{3}{16\pi i}\int\mu_4(\omega_1d\omega_2-\omega_2d\omega_1).\tag{4}\]

Die in die Integrale aufgenommenen Zahlenfactoren sind so abgeglichen, dass die Coefficienten der ersten Glieder in den Reihenentwicklungen von \(j_1\), \(j_2\) nach \(r^{\frac{1}{8}}\) möglichst einfach werden. In der That finden wir durch Verwendung von (6) \Go{de-f-I-614}{p. 614} als bei \(\omega=i\infty\) gültig:
\[j_1=3r^{\frac{1}{8}}+\cdots,\quad j_2=2r^{\frac{3}{8}}+\cdots.\tag{5}\]
Mit Hülfe dieser Formeln können wir übrigens auch direct den Beweis führen, dass die beiden unter (4) gegebenen Integrale \(j_1\) und \(j_2\) im Polygon der \(\Gamma_{48}\) allenthalben endlich sind, und wir gehen auf den dabei durchzuführenden Gedankengang um so lieber ein, als wir denselben späterhin bei ähnlichen Gelegenheiten noch wiederholt zu verwenden haben. Man bemerke zunächst, dass die auf den rechten Seiten von (4) stehenden Modulfunctionen zufolge ihrer Bauart sicher nicht im Innern des Polygons, sondern höchstens noch in dessen Spitzen unstetig werden können. In der bei \(\omega=i\infty\) gelegenen Spitze bleiben sie aber zufolge (5) offenbar endlich. Wollen wir dann weiter in \(\omega=\frac{\alpha}{\gamma}\) untersuchen, so bemerken wir, dass zufolge der linearen Reproduction der \(\mu_3\), \(\mu_4\) gegenüber den Modulsubstitutionen \(j_1\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)\) eine lineare ganze Function:
\[j_1\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=Aj_1(\omega)+Bj_2(\omega)+C\]
der beiden Grössen (4) mit von \(\omega\) unabhängigen endlichen Coefficienten \(A\), \(B\), \(C\) ist. Der Wert von \(j_1\left(\frac{\alpha}{\gamma}\right)\) ist sonach \(C\) d. i. endlich, und wir finden ein analoges Resultat sofort auch für \(j_2\left(\frac{\alpha}{\gamma}\right)\). Die Functionen (4) erweisen sich demnach thatsächlich im ganzen Polygon \(F_{48}\) als endlich.

\NFolio{I}{655}Sehr viel kürzer werden wir jetzt den zweiten unter den ausgezeichneten Untergruppen \(\Gamma_\mu\) vorkommenden hyperelliptischen Fall erledigen können. Diesem Falle sollte eine \(\Gamma_{120}\) zu Grunde liegen, die zur Classe 10 gehört und deshalb ein Geschlecht \(p=5\) besitzen würde. Es giebt nun in der That eine ausgezeichnete Congruenzgruppe zehnter Stufe \(\Gamma_{120}\), welche alle modulo 10 mit
\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 5\\ 5, & 6\end{pmatrix},\quad \begin{pmatrix}6, & 5\\ 5, & 1\end{pmatrix}\tag{6}\]
congruenten Substitutionen umfasst und sonach in der Hauptcongruenzgruppe fünfter Stufe als Untergruppe vom Index zwei enthalten ist. Letzterem Umstande zufolge lässt sich das Polygon \(F_{120}\) der \(\Gamma_{120}\) aus dem in \Go{de-fig-1-083}{Fig. 83} (\Go{de-f-I-355}{p. 355}) gegebenen Dreieckscomplex wieder durch Verdoppelung desselben unter geeigneter Änderung des Kantenzusammenhanges herstellen, während sich die bezügliche geschlossene Fläche als doppelt überdeckte ikosaedrisch geteilte Kugel anordnen lässt, wobei die zwölf Verzweigungspunkte offenbar die zwölf Ecken des Ikosaeders sind.

Dass wir hier eine hyperelliptische Fläche haben, ist sofort evident. Ersichtlich ist ja auf derselben \(\zeta\) eine zweiwertige Function, und wir gewinnen ohne weiteres den Satz: \emph{Die beiden Grössen:}
\[\zeta, \sqrt{\zeta(\zeta^{10}+11\zeta^5-1)}\tag{7}\]
\emph{bilden ein volles Modulsystem der ausgezeichneten \(\Gamma_{120}\).} Mag es genügen, wenn wir im Anschluss hieran nur noch die zugehörigen fünf Integrale erster Gattung aufstellen. Wir schreiben dieselben:
\[j_\alpha=\left(\alpha+\frac{1}{2}\right)\int\frac{\zeta^\alpha d\zeta}{\sqrt{\zeta(\zeta^{10}+11\zeta^5-1)}},\quad \alpha=0, 1, 2, 3, 4\]
und wollen dieselben einer ähnlichen Transformation unterziehen, wie vorhin die Integrale der \(\Gamma_{48}\). Wir finden aus den bezüglichen Formeln des vorigen Kapitels:
\[\begin{gathered}d\zeta=\frac{\omega_1d\omega_2-\omega_2d\omega_1}{10\pi i{\zeta_2}^2},\\ \frac{1}{\sqrt{\zeta(\zeta^{10}+11\zeta^5-1)}}=i{\zeta_2}^6\sqrt{\Delta},\end{gathered}\]
und also kommt für die Integrale die neue Gestalt:
\[j_\alpha(\omega)=\frac{2\alpha+1}{20\pi}\int\zeta_1^\alpha\zeta_2^{4-\alpha}\cdot\sqrt{\Delta}\cdot(\omega_1d\omega_2-\omega_2d\omega_1).\tag{8}\]
Die numerischen Factoren sind hier wieder so gewählt, dass die ersten \NFolio{I}{656}Coefficienten der Reihenentwicklungen nach \(r^{\frac{1}{10}}\) möglichst einfach ausfallen; wir haben nämlich als bei \(\omega=i\infty\) gültig:
\[j_\alpha=r^{\frac{2\alpha+1}{10}}+\cdots.\]
Dass wir hieran wieder einen directen Beweis für die durchgängige Endlichkeit unserer Grössen im Polygon \(F_{120}\) knüpfen könnten, brauchen wir kaum noch hinzuzusetzen\Fn{Fernere Entwicklungen über die zehnte Stufe findet man in der Inauguraldissertation des \Sp{Herausgebers} (Leipzig, 1885).}.

\SecHead{\SecMark{1-3-5-s2}{§ 2. Die eindeutigen Modulfunctionen √[n]λ, √[n]1-λ u. s. w}}{§ 2.}{Die eindeutigen Modulfunctionen \(\sqrt[n]{\lambda}\), \(\sqrt[n]{1-\lambda}\) u. s. w.}
Eine wesentlich anders geartete Kette von Untersuchungen, die sich durch die nächstfolgenden Paragraphen hindurchziehen wird, macht uns u. a. mit mehreren aus den Galois'schen Hauptmoduln entspringenden Grössen bekannt, die in der Theorie der elliptischen Functionen seit langer Zeit eine wichtige Rolle spielen. Wir knüpfen dabei an die schon unter (6) \Go{de-f-I-21}{p. 21} aufgestellte Relation:
\[\lambda:\lambda-1:1=(\mu^2-1)^2:(\mu^2+1)^2:-4\mu^2\tag{1}\]
und wollen uns vorab überzeugen, dass dieselbe auch noch mit der im vorigen Kapitel getroffenen Fixierung der Moduln \(\lambda\) und \(\mu\) in Übereinstimmung ist. Man verfolge zu dem Ende die Wertverteilung der auf dem Polygon der Hauptcongruenzgruppe vierter Stufe (\Go{de-fig-1-082}{Fig. 82}, \Go{de-f-I-355}{p. 355}) vierwertigen Function \(\lambda\). Wie man leicht bemerkt, liegen die vier Nullpunkte von \(\lambda\) thatsächlich zu Paaren bei \(\mu=+1\) und \(\mu=-1\) vereint, die Unstetigkeitspunkte aber zu Paaren bei \(\mu=0\) und \(\mu=\infty\), und man führt auf diesem Wege mühelos die Bestätigung von (1) zu Ende.

Jetzt ziehen wir aus (1) die beiden Formeln:
\[\sqrt{\lambda}=i\frac{\mu^2-1}{2\mu},\quad \sqrt{1-\lambda}=\frac{\mu^2+1}{2\mu}\tag{2}\]
und erkennen vermöge derselben in \(\sqrt{\lambda}\) und \(\sqrt{1-\lambda}\) \emph{eindeutige Modulfunctionen und zwar solche der vierten Stufe}, wobei dann die infolge der Quadratwurzeln zunächst fraglichen Vorzeichen von \(\sqrt{\lambda}\) und \(\sqrt{1-\lambda}\) durch die auf den rechten Seiten von (2) stehenden Ausdrücke eindeutig fixiert sind. Umgekehrt ergiebt sich aus den Formeln (2) die folgende Darstellung von \(\mu\):
\[\mu=-i\sqrt{\lambda}+\sqrt{1-\lambda}.\tag{3}\] \NFolio{I}{657}Es können demgemäss die beiden Grössen \(\sqrt{\lambda}\), \(\sqrt{1-\lambda}\), neben einander gestellt, geradezu als \emph{ein volles Modulsystem für die Hauptcongruenzgruppe vierter Stufe} an Stelle von \(\mu\) treten. Verbunden sind sie alsdann durch die selbstverständliche Relation:
\[(\sqrt{\lambda})^2+(\sqrt{1-\lambda})^2=1,\]
die wir im Sinne unserer allgemeinen Entwicklungen \Go{de-f-I-591}{p. 591} u. f. als einen auf das Polygon der \(\Gamma_{24}\) eindeutig bezogenen Kreis (oder Kegelschnitt) zu deuten haben.

Nun ist es sehr interessant, \emph{dass nicht nur \(\sqrt{\lambda}\) und \(\sqrt{1-\lambda}\), sondern ganz allgemein \(\sqrt[n]{\lambda}\), \(\sqrt[n]{1-\lambda}\) für jegliche ganze Zahl \(n\) eindeutige Modulfunctionen darstellen}, ein Resultat, das wir ohne Mühe aus dem Verzweigungssatze gewinnen werden. Man ziehe nämlich die \Go{de-fig-1-013}{Fig. 13}, \Go{de-f-I-72}{p. 72}, heran, welche uns die \(\lambda\)-Kugel versinnlicht, und denke dieselbe derart \(n\)-fach überdeckt, wie es etwa vorerst \(\sqrt[n]{\lambda}\) verlangt. Da werden also die \(n\) Blätter im ganzen in zwei, bei \(\lambda=0\) und \(\lambda=\infty\) gelegenen Verzweigungspunkten mit einander zusammenhängen, wo dann beidemal alle \(n\) Blätter cyclisch in einander übergehen. Indem wir für die Eckpunkte der Dreiecke, in denen \(J=1\), 0, \(\infty\) wird, wieder die alte Benennung der Punkte \(a\) bez. \(b\) und \(c\) heranziehen, überblickt man hierbei sehr leicht: Auf unserer \(n\)-blättrigen Fläche liegen im ganzen \(3n\) Punkte \(a\), jeder umgeben von vier Elementardreiecken, des ferneren liegen auf derselben \(2n\) Punkte \(b\), jeder umgeben von je sechs Dreiecken, während sich die Punkte \(c\) in zwei Kategorien zerlegen. Da haben wir erstlich zwei Punkte \(c\), nämlich die beiden Verzweigungspunkte, deren jeder von \(4n\) Elementardreiecken umgeben ist, und es bleiben sodann noch \(n\) fernere Punkte (in denen \(\lambda=1\) wird), deren einzelner von vier Dreiecken umlagert ist. \emph{Nach dem Verzweigungssatze} (\Go{de-f-I-345}{p. 345}) \emph{definiert diese Fläche eine in der Modulgruppe enthaltene Untergruppe \(\Gamma_{6n}\) des Index \(6n\) und der Classe \(2n\); dieselbe erweist sich sofort als vom Geschlechte \(p=0\) und besitzt als zugehörigen Hauptmodul \(\sqrt[n]{\lambda(\omega)}\)}\Fn{Entsprechende Überlegungen führt man sofort auch für \(\sqrt[n]{1-\lambda}\) durch; die Gruppe \(\Gamma_{6n}'\) dieses Hauptmoduls ist einfach \(\Gamma_{6n}'=S^{-1}\Gamma_{6n}S\).}.

Um ein Fundamentalpolygon dieser \(\Gamma_{6n}\) zu erhalten, müssen wir die beschriebene \(n\)-blättrige Fläche in der \(\omega\)-Halbebene ausbreiten. Gebrauchen wir hier als \(\lambda\)-Ebene die in \Go{de-fig-1-012}{Fig. 12} (\Go{de-f-I-70}{p. 70}) gegebene Zeichnung und denken in derselben die negative reelle Axe als Verzweigungsschnitt, über welchen hinüber wir von jedem einzelnen Blatte in \NFolio{I}{658}das nächstfolgende geführt werden! Führen wir jetzt längs dieses Verzweigungsschnittes einen durch alle Blätter hindurchgehenden Schnitt, um die solchergestalt isolierten \(n\) Blätter jedes für sich in je ein Polygon \(F_6\) der Hauptcongruenzgruppe zweiter Stufe zurückzubiegen, so werden diese Polygone \(F_6\) (um das Polygon \(F_{6n}\) zu erhalten) jeweils längs derjenigen Randcurven neben einander zu lagern sein, die dem oberen und unteren Ufer der negativen \(\lambda\)-Axe im einzelnen Blatte entsprechen. Aber wir müssen, um die Blätter in die bezüglichen Polygone \(F_6\) zurückzuverwandeln, nun auch noch jedes einzelne Blatt für sich längs der positiven \(\lambda\)-Axe zwischen 0 und 1 durchschneiden; hieraus entspringen für jedes \(F_6\) zwei halbkreisförmige Randcurven, die also als zusammengehörig anzusehen sind\Fn{Vergl. den \Go{de-f-I-294}{p. 294} u. f. beschriebenen entgegengesetzten Umwandlungsprocess eines Polygons \(F_6\) in die \(\lambda\)-Ebene.}. So lagern sich nun die \(n\) Polygone direct in der Art neben einander, wie durch \Go{de-fig-1-100}{Fig. 100} im speciellen Falle \(n=3\) versinnlicht ist, und wir haben ausser der schon in der Figur angedeuteten Zuordnung der unteren Randcurven nun auch noch die beiden nach rechts und links das Gesamtpolygon abschliessenden Geraden auf einander zu beziehen.

\Figure{1-100}{Fig.~100.}
Aus \Go{de-fig-1-100}{Figur 100} berechnen wir jetzt sofort ein System von Erzeugenden der Untergruppe \(\Gamma_{6n}\); es zeigt sich, \emph{dass die \(\Gamma_{6n}\) aus der Substitution \(S^{2n}\) im Verein mit den \(n\) weiteren Substitutionen:}
\[\omega'=\frac{(4\nu+3)\omega-(8\nu^2+8\nu+2)}{2\omega-(4\nu+1)},\quad \nu=0, 1, 2,\cdots, (n-1)\tag{4}\]
\emph{hergestellt werden kann.} Die Erzeugenden der zu \(\sqrt[n]{1-\lambda}\) gehörenden \(\Gamma_{6n}'\) entspringen (zufolge der Note auf der vorigen Seite) aus den hiermit gegebenen Substitutionen einfach durch Transformation vermöge der Operation \(S\).

Unser Verfahren, durch Wurzelziehungen aus \(\lambda\) höhere Hauptmoduln herzustellen, hat übrigens eine ganz allgemeine Bedeutung. Möge irgend eine Untergruppe \(\Gamma_\mu\) des Geschlechtes \(p=0\) vorliegen, \NFolio{I}{659}so wähle man auf der geschlossenen Fläche \(F_\mu\) zwei Punkte \(c\) der auf derselben gelegenen Dreiecksteilung nach Willkür aus und fixiere den zugehörigen Hauptmodul \(\tau\) derart, dass im einen dieser beiden Punkte \(\tau=0\), im anderen \(\tau=\infty\) zutrifft. Da bemerkt man nun, genau wie vorhin bei \(\sqrt[n]{\lambda}\), dass die zu \(\sqrt[n]{\tau}\) gehörige \(n\)-blättrige Fläche über der \(\tau\)-Ebene eine Teilung in \(2n\mu\) Elementardreiecke trägt, welche durchgängig dem Verzweigungssatze genügt. Daher der Satz: \emph{Mit \(\tau\) ist auch \(\sqrt[n]{\tau}\) für jede positive Zahl \(n\) eine eindeutige Modulfunction, und zwar gehört dieselbe als Hauptmodul zu einer Untergruppe \(\Gamma_{n\mu}\) des Index \(n\mu\) und des Geschlechtes \(p=0\).}\Fn{Die Verallgemeinerung auf \(p>0\) lassen wir hier der Kürze halber ausser Betracht.}

Im speciellen wollen wir uns noch anmerken: \(\sqrt[3]{\xi-1}\) ist Hauptmodul einer \(\Gamma_{36}\) des Geschlechtes Null, die neben \(S^9\) noch folgende Substitutionen zu Erzeugenden hat:
\[\begin{gathered}\omega'=\frac{(3\nu+1)\omega-3\nu^2}{3\omega-(3\nu-1)},\quad \nu=1, 2, 4, 5, 7, 8;\\ \omega'=\frac{(3\nu+8)\omega-(3\nu^2+9\nu+3)}{3\omega-(3\nu+1)},\quad \nu=0, 3, 6.\end{gathered}\tag{5}\]
Mit \(\sqrt[3]{\xi-1}\) sind gleichberechtigt die beiden Hauptmoduln \(\sqrt[3]{\xi-\varrho}\) und \(\sqrt[3]{\xi-\varrho^2}\); die zu den bezüglichen Untergruppen gehörenden Erzeugenden entspringen aus (5) durch Transformation vermöge \(S^2\) bez. \(S\).

\SecHead{\SecMark{1-3-5-s3}{§ 3. Aufzählung aller unter den Grössen √[n]λ u. s. w. enthaltenen Congruenzmoduln}}{§ 3.}{Aufzählung aller unter den Grössen \(\sqrt[n]{\lambda}\) u. s. w. enthaltenen Congruenzmoduln.}
Während wir im Laufe unserer gegenwärtigen Untersuchungen für gewöhnlich von etwa vorliegenden Untergruppen \(\Gamma_\mu\) der Modulgruppe auf die Existenz zugehöriger Modulfunctionen schliessen, war die Entwicklung des vorigen Paragraphen gerade die umgekehrte. Dort gewannen wir z. B. die eindeutigen Modulfunctionen \(\sqrt[n]{\lambda}\) direct durch Wurzelziehung aus dem Galois'schen Hauptmodul zweiter Stufe und haben dann erst hernach für die zugehörige \(\Gamma_{6n}\) wenigstens insofern eine vollständige Definition gewonnen, als wir deren Erzeugende angaben. Aber man weiss, dass hiermit ein vollständiger Einblick in den arithmetischen Charakter dieser Untergruppen \(\Gamma_{6n}\) noch keineswegs erlangt ist. Um so mehr drängt sich jetzt die Frage auf, wie wir die gesamten Substitutionen der einzelnen \(\Gamma_{6n}\) durch ihre zahlentheoretischen Kennzeichen direct erschöpfend zu definieren vermögen. \NFolio{I}{660}Man wird nach unseren bezüglichen Bemerkungen auf Seite 418 voraussehen, dass wir eine volle Auflösung dieses Problems zur Zeit nicht zu geben vermögen, und in der That müssen wir für die wirklich durchzuführenden Entwicklungen eine sehr viel engere Grenze ziehen: Es soll sich nämlich nur um die Entscheidung der Frage handeln, welche von den im vorigen Paragraphen gewonnenen Untergruppen Congruenzgruppen sind. Wir können das auch dahin ausdrücken, \emph{dass wir die durch Wurzelziehung aus den Galois'schen Hauptmoduln zu gewinnenden Congruenzmoduln namhaft machen wollen.}

Um die Lösung zu vereinfachen, führen wir vorab die folgende Entwicklung durch. Seien \(n_1\) und \(n_2\) irgend zwei relative Primzahlen, so kann man stets zwei der Gleichung \(an_1+bn_2=1\) genügende ganze Zahlen \(a\), \(b\) finden und hat für dieselben:
\[\left(\sqrt[n_1]{\lambda}\right)^b\left(\sqrt[n_2]{\lambda}\right)^a=\sqrt[n_1n_2]{\lambda}.\tag{1}\]
Man ersieht aus dieser Gleichung, dass jede zugleich in den beiden zu \(\sqrt[n_1]{\lambda}\) und \(\sqrt[n_2]{\lambda}\) gehörenden Untergruppen \(\Gamma_{6n_1}\) und \(\Gamma_{6n_2}\) enthaltene Substitution auch \(\sqrt[n_1n_2]{\lambda}\) in sich transformiert, d. h. der bezüglichen \(\Gamma_{6n_1n_2}\) angehört. Umgekehrt wird aber jede Operation der \(\Gamma_{6n_1n_2}\) selbstverständlich sowohl der \(\Gamma_{6n_1}\) wie der \(\Gamma_{6n_2}\) angehören, und wir können demnach \(\Gamma_{6n_1n_2}\) geradezu als gemeinsame Untergruppe von \(\Gamma_{6n_1}\) und \(\Gamma_{6n_2}\) definieren. Den arithmetischen Charakter der \(\Gamma_{6n_1n_2}\) werden wir also vollständig aufgewiesen haben, wenn wir solches für die Untergruppen \(\Gamma_{6n_1}\) und \(\Gamma_{6n_2}\) einzeln abgeleistet haben, und wir brauchen dieserhalb der directen Untersuchung nur diejenigen Untergruppen \(\Gamma_{6n}\) zu unterwerfen, bei denen \(n\) eine Primzahlpotenz \(q^\alpha\) ist. Bei diesem Unternehmen werden wir übrigens die allgemeinen Entwicklungen \Go{de-f-I-416}{p. 416} u. f. heranzuziehen haben.

Für die Rechnung empfiehlt es sich, an Stelle der durch die Operationen (4) \Go{de-f-I-658}{p. 658} zu erzeugenden \(\Gamma_{6n}\) die mit ihr gleichberechtigte Untergruppe \(\Gamma_{6n}'=TS^{-1}\Gamma_{6n}ST\) zu setzen, welche durch Combination und Wiederholung der Operationen \((TS^{2n}T)\) und
\[v_\nu(\omega)=\frac{(4\nu+1)\omega-2}{8\nu^2\omega-(4\nu-1)},\quad \nu=0, 1, 2,\cdots, (n-1)\tag{2}\]
entspringt. In Ansehung des allgemeinen Congruenzcharakters gilt von \(\Gamma_{6n}\) genau dasselbe wie von \(\Gamma_{6n}'\). Ist aber \(\Gamma_{6n}'\) überhaupt eine Congruenzgruppe, so ist deren Stufe \(2n\) oder ein Teiler von \(2n\), wie \Go{de-f-I-417}{p. 417} gezeigt ist. Sei nun \(n=q^\alpha\) und \(q\) zunächst eine beliebige ungerade Primzahl, so werden wir die Operationen (2) modulo \(2q^\alpha\) zu reducieren haben, um zu sehen, was für eine Untergruppe der bezüglichen \NFolio{I}{661}\(G_{\mu(2q^\alpha)}\) durch dieselben erzeugt wird. Da ist es nun ein erstes wichtiges Resultat, \emph{dass die Substitutionen \((2)\) modulo 2 genommen alle mit der Identität congruent sind, während sie modulo \(q^\alpha\) sämtliche \(\mu(q^\alpha)\) verschiedenen Typen erzeugen.} Jene Behauptung ist selbstverständlich richtig, diese beweisen wir dadurch, dass wir zwei mit \(S\) und \(T\) modulo \(q^\alpha\) congruente Substitutionen aus (2) herstellen (cf. \Go{de-f-I-417}{p. 417}, unten). Thatsächlich ist, wie man leicht berechnet:
\[{v_0}^{-\frac{1}{2}}\equiv S,\quad {v_0}^{\frac{3}{2}}{v_{\frac{1}{4}}}^2{v_0}^{-\frac{1}{2}}\equiv T, \Mod{q^\alpha}\FnM.\]\FnT{Hierbei bedeutet wieder \(\frac{a}{b}\) diejenige ganze Zahl, welche mit \(b\) multipliciert modulo \(q^\alpha\) einen mit \(a\) congruenten Rest giebt.}
Ein Blick auf die \Go{de-f-I-402}{p. 402} u. f. gegebenen Entwicklungen überzeugt uns bei dieser Sachlage, dass die aus (2) entspringende Untergruppe der \(G_{\mu(2q^\alpha)}\) diejenige \(G_{\mu(q^\alpha)}\) ist, welche alle mod. 2 mit der Identität congruenten Operationen der \(G_{\mu(2q^\alpha)}\) umfasst. \emph{Die \(\Gamma_{6q^\alpha}\) erleidet somit modulo \(2q^\alpha\) keine andere Einschränkung, als dass ihre Substitutionen nur modulo 2 mit 1 congruent sind.} Die \(\Gamma_{6q^\alpha}\) ist also gewiss keine Congruenzgruppe.

Es bleibt übrig, dass wir noch den Fall \(n=2^\alpha\) untersuchen, wobei wir also die Operationen (2) modulo \(2^{\alpha+1}\) zu reducieren haben werden. Sei hier zuvörderst \(\alpha>3\) vorausgesetzt, so erinnern wir daran, dass innerhalb der zur Stufe \(2^{\alpha+1}\) gehörenden \(\Gamma_{\mu(2^{\alpha+1})}\)\Sic{k353} im ganzen acht modulo \(2^\alpha\) mit der Identität congruente Substitutionen enthalten sind, nämlich die folgenden:
\[V\equiv\begin{pmatrix}1+e_12^\alpha, & e_22^\alpha\\ e_32^\alpha, & 1-e_12^\alpha\end{pmatrix},\quad e_1, e_2, e_3=0, 1,\tag{3}\]
die alsdann innerhalb der \(G_{\mu(2^{\alpha+1})}\) eine Untergruppe \(G_8\) bilden (cf. \Go{de-f-I-412}{p. 412}). Jede Congruenzgruppe der Stufe \(2^{\alpha+1}\), welche die \(G_8\) der Substitutionen (3) enthält, lässt sich alsdann bereits durch Congruenzen modulo \(2^\alpha\) vollständig charakterisieren. Thatsächlich aber können wir aus den Operationen (2) leicht die acht Typen (3) modulo \(2^{\alpha+1}\) herstellen. Wir berechnen uns zuvörderst:
\[v_\nu^\tau(\omega)=\frac{(4\nu\tau+1)\omega-2\tau}{8\nu^2\tau\omega-(4\nu\tau-1)}\tag{4}\]
und bewahrheiten dann vermöge dieser Formel nach kürzester Rechnung die Congruenzen modulo \(2^{\alpha+1}\)
\[\begin{gathered}{v_0}^{2^{\alpha-1}}\equiv\begin{pmatrix}1, & 2^\alpha\\ 0, & 1\end{pmatrix},\quad v_{2^{\alpha-2}}{v_0}^{-1}\equiv\begin{pmatrix}1+2^\alpha, & 0\\ 0, & 1+2^\alpha\end{pmatrix},\\ v_0^{-2^{\alpha-4}}v_2^{-2^{\alpha-4}}v_1^{2^{\alpha-3}}\equiv\begin{pmatrix}1, & 0\\ 2^\alpha, & 1\end{pmatrix},\FnM\end{gathered}\]\FnT{Auf der rechten Seite der letzten Congruenz tritt jedoch für \(\alpha=4\) der Typus \(\begin{pmatrix}1, & 2^\alpha\\ 2^\alpha, & 1\end{pmatrix}\) ein; dieser Umstand beeinträchtigt die weiterhin im Texte gezogenen Schlüsse nicht.} \NFolio{I}{662}aus denen nun in der That durch Combination die ganze \(G_8\) der Operationen (3) entspringt. Die \(\Gamma_{6\cdot 2^\alpha}\) unterliegt demgemäss, modulo \(2^{\alpha+1}\) reduciert, höchstens derartigen Einschränkungen, die auch bereits modulo \(2^\alpha\) vollständig angegeben werden können. Reducieren wir aber die Erzeugenden der \(\Gamma_{6\cdot 2^\alpha}\) modulo \(2^\alpha\), so können wir, sofern auch noch \(\alpha-1>3\) ist, genau die nämliche Schlussweise wie soeben durchführen und finden, dass sich die etwa modulo \(2^\alpha\) bestehenden Einschränkungen auch schon modulo \(2^{\alpha-1}\) erschöpfend ausdrücken lassen. So weiter schliessend setzen wir die Betrachtung fort, bis wir endlich den Zahlmodul \(2^{3+1}=16\) erreicht haben. Hier müssen wir dann wieder directe Betrachtungen anstellen und merken uns vorab den Satz: \emph{Ist die \(\Gamma_{6\cdot 2^\alpha}\) für \(\alpha>3\) überhaupt durch Congruenzen unserer Art eingeschränkt, so ist der zugehörige Zahlmodul \(16\).}

So haben wir jetzt die Operationen (3)\Sic{k354} modulo 16 zu reducieren, und hier erzeugen sie die 32 Typen mit willkürlich bleibendem \(\tau\):
\[\begin{pmatrix}1, & 2\tau\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 2\tau\\ 8, & 13\end{pmatrix},\quad \begin{pmatrix}9, & 2\tau\\ 0, & 9\end{pmatrix},\quad \begin{pmatrix}13, & 2\tau\\ 8, & 5\end{pmatrix}, \Mod{16},\tag{5}\]
welche innerhalb der bezüglichen \(G_{1536}\) eine \(G_{32}\) festlegen\Fn{Man vergl. die Tabelle \Go{de-f-I-398}{p. 398}.} und \emph{demgemäss eine Congruenzgruppe sechzehnter Stufe \(\Gamma_{48}\) definieren.} Diese aber ist, wie man sieht, nicht bereits modulo 8 vollständig darstellbar, sondern vielmehr eine eigentliche Gruppe des\Sic{k117} Stufe 16. Da nun die \(\Gamma_{6n}\) für \(n=8\) gerade eine Untergruppe des Index 48 ist, \emph{so coincidiert die \(\Gamma_{6\cdot 8}\) direct mit der durch \((5)\) definierten Congruenzgruppe sechzehnter Stufe} (vergl. den Hauptsatz \Go{de-f-I-417}{p. 417}). Nun findet sich sofort weiter: \emph{Die \(\Gamma_{6\cdot 4}\) ist eine Congruenzgruppe achter Stufe, welche alle modulo \(8\) mit}
\[\begin{pmatrix}1, & 2\tau\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 2\tau\\ 0, & 5\end{pmatrix}\tag{6}\]
\emph{congruenten Substitutionen umfasst.} Und weiter: \emph{Die \(\Gamma_{6\cdot 2}\) ist eine Congruenzgruppe vierter Stufe, welche alle modulo \(4\) mit}
\[\begin{pmatrix}1, & 2\tau\\ 0, & 1\end{pmatrix}\tag{7}\]
\emph{congruenten Substitutionen umfasst.}

Indem wir aber die Gesamtentwicklungen dieses Paragraphen zusammennehmen, folgt der Hauptsatz: \emph{Unter allen im vorigen Paragraphen definierten Gruppen \(\Gamma_{6\cdot n}\) sind nur die vier für \(n=1,\penalty300  2,\penalty300  4,\penalty300  8\) Congruenzgruppen; \NFolio{I}{663}alle übrigen sind nur insofern durch Congruenzen bezüglich fester Moduln eingeschränkt, als die einzelne unter ihnen in einer bestimmten der soeben namhaft gemachten Congruenzgruppen \(\Gamma_6\), \(\Gamma_{12}\), \(\Gamma_{24}\), \(\Gamma_{48}\) enthalten ist.} Anders ausgedrückt heisst dies: \emph{Unter den unendlich vielen Modulfunctionen \(\sqrt[n]{\lambda}\) sind ausser \(\lambda\) selbst nur die drei: \(\sqrt{\lambda}\), \(\sqrt[4]{\lambda}\), \(\sqrt[8]{\lambda}\) Congruenzmoduln; alle übrigen werden wir dagegen als Nichtcongruenzmoduln bezeichnen müssen}\Fn{Die erste Mitteilung dieses Resultates findet sich (ohne Beweis) in der wiederholt genannten Note von \Name{Klein}: \emph{Zur Theorie der elliptischen Modulfunctionen}, Math. Ann. Bd. 17 (1879). Beweise des fraglichen Satzes wurden späterhin von Hrn. \Name{Pick} (vergl. dessen für die Darstellung des Textes verwertete Abhandlung: \emph{Über gewisse ganzzahlige lineare Substitutionen, welche sich nicht durch algebraische Congruenzen erklären lassen}, Math. Ann. Bd. 28, 1886), sowie auch vom \Sp{Herausgeber} in der \Go{de-f-I-418}{p. 418} gen. Arbeit nachgetragen.}. \emph{Die gleichen Sätze gelten für \(\sqrt[n]{1-\lambda}\).}

Für die übrigen aus den Galois'schen Hauptmoduln durch Wurzelziehungen entspringenden Modulfunctionen lassen sich sofort die entsprechenden Fragen aufwerfen und mit den nämlichen Hülfsmitteln beantworten. Wir stellen hier sogleich die Resultate der bezüglichen Untersuchungen zusammen: \emph{Unter den aus dem Hauptmodul dritter Stufe entspringenden Modulfunctionen \(\sqrt[n]{\xi-1}\), \(\sqrt[n]{\xi-\varrho}\), \(\sqrt[n]{\xi-\varrho^2}\) sind einzig diejenigen für \(n=3\) Congruenzmoduln, und zwar solche von der neunten Stufe; die zu \(\sqrt[3]{\xi-1}\) gehörende \(\Gamma_{36}\) besteht aus allen modulo \(9\) mit}
\[\begin{pmatrix}4, & -3\tau\\ 3\tau, & 7\end{pmatrix},\quad \begin{pmatrix}7, & -3\tau\\ 3\tau, & 4\end{pmatrix},\quad \begin{pmatrix}1, & -3\tau\\ 3\tau, & 1\end{pmatrix},\quad \tau=0, 1, 2\tag{8}\]
\emph{congruenten Substitutionen. Unter allen Wurzeln aus \(\mu\) sind nur die drei gleichberechtigten \(\sqrt{\mu}\), \(\sqrt{\frac{\mu+1}{\mu-1}}\), \(\sqrt{\frac{\mu+i}{\mu-i}}\) Congruenzmoduln, und zwar solche der achten Stufe; die zu \(\sqrt{\mu}\) gehörende \(\Gamma_{48}\) ist definiert durch:}
\[\begin{pmatrix}1, & 0\\ 4, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 4\\ 4, & 5\end{pmatrix},\quad \begin{pmatrix}5, & 4\\ 0, & 5\end{pmatrix},\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix}, \Mod{8}.\tag{9}\]
\emph{Sämtliche auf Grund der p. \(659\) entwickelten Regel aus \(\zeta\) herstellbaren Modulfunctionen aber sind Nichtcongruenzmoduln.}

\SecHead{\SecMark{1-3-5-s4}{§ 4. Besondere Untersuchung der Congruenzmoduln √[8]λ, √[8]1-λ}}{§ 4.}{Besondere Untersuchung der Congruenzmoduln \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1-\lambda}\).}
Die im vorigen Paragraphen gewonnenen Moduln \(\sqrt[4]{\lambda}\), \(\sqrt[8]{\lambda}\) sind diejenigen, welche in der überlieferten Theorie der elliptischen Functionen seit lange fast ausschliesslich betrachtet worden sind. Es kann dabei als auffallend bemerkt werden, dass man in der Entwicklung \NFolio{I}{664}der gedachten Theorie Anlass fand, gerade bei der achten Wurzel aus \(\lambda\) stehen zu bleiben, und nicht auch noch die sechzehnte oder irgend eine andere in Betracht zog, zumal sie doch \emph{alle} eindeutige Functionen des Periodenverhältnisses \(\omega\) sind. Die Erklärung dieses Umstandes finden wir in den Sätzen des vorigen Paragraphen: \emph{Unter allen Wurzeln aus \(\lambda\) sind nur \(\sqrt{\lambda}\), \(\sqrt[4]{\lambda}\), \(\sqrt[8]{\lambda}\) Congruenzmoduln;} und in der That darf man den Satz aufstellen, \emph{dass alle diejenigen eindeutigen Functionen des Periodenverhältnisses \(\omega\), welche sich in der überlieferten Theorie als notwendige Glieder der Entwicklungen vorfinden, Congruenzmoduln sind und sein müssen.}

Eine besonders eingehende Untersuchung haben die in Rede stehenden Moduln als eindeutige Functionen von \(\omega\) zuerst durch Hrn. \Name{Hermite} erfahren\Fn{In der Abhandlung: \emph{Sur la résolution de l'équation du cinquième degré}, Comptes rendus, Bd. 46, p. 508--515 (1858). Unter den hauptsächlichsten an die Hermite'schen Resultate anknüpfenden Arbeiten steht denselben der Zeit nach am nächsten die Abhandlung von \Name{Stephen Smith}, \emph{Report on the theory of numbers}, Part. VI, Reports of the British Association for the advancement of sciences 1865. In derselben werden die Substitutionen, welche \(\sqrt[8]{\lambda}\), \(\sqrt[4]{\lambda}\), u. s. w. in sich überführen, modulo 16, 8 u. s. w. charakterisiert, und St. Smith erkannte, was für uns interessant ist, auch bereits umgekehrt, dass zwei Zahlwerte \(\omega\) mit positivem imaginären Bestandteil, die gleiche \(\sqrt[8]{\lambda}\), \(\sqrt[4]{\lambda}\) u. s. w. besitzen, notwendig durch eine der modulo 16 bez. 8, u. s. w. charakterisierten Substitutionen verknüpft sind. Wie man sieht, ist damit ein charakteristisches Merkmal der Grössen \(\sqrt[8]{\lambda}\) u. s. w. in ihrer Eigenschaft als \emph{Haupt}moduln ihrer Untergruppe ausgesprochen. Dass übrigens dieser Satz für die Vorstellungsweisen der überlieferten Theorie der elliptischen Functionen nicht hinreichend vermittelt und demnach überraschend auftritt, darf man aus gelegentlichen Äusserungen Hermite's schliessen [vergl. dessen Anmerkung zu einer Abhandlung von Fuchs in Crelle's Journal Bd. 83, p. 229\Sic{k119} (1877), sowie die bez. Erläuterungen von Dedekind ebenda].}. In der Absicht, auf die hiermit gemeinten Entwicklungen vom Standpunkte unserer Theorie ein wenig näher einzugehen, wollen wir vorab die Hermite'sche, sowie die auch sonst gebräuchliche Bezeichnungsweise mit der unsrigen in Beziehung setzen. Es ist übrigens für die Rechnung eine Erleichterung, wenn wir an Stelle von \(\sqrt[8]{\lambda}\) lieber \(\sqrt[8]{-\lambda}\) setzen, welchen Modul wir dadurch endgültig fixieren, dass wir auf der imaginären \(\omega\)-Axe für denselben reelle positive Werte vorschreiben. Mit \(\lambda\) gleichberechtigt sind z. B. auch \(1-\lambda\), sowie \(\frac{\lambda}{1-\lambda}\)\Sic{k118}, und wir müssen, was wir noch bald einsehen werden, neben \(\sqrt[8]{\lambda}\) auch noch \(\sqrt[8]{1-\lambda}\) und \(\sqrt[8]{\frac{\lambda}{\lambda-1}}\) setzen, um unserer Betrachtung die richtige Symmetrie zu geben. Auch die beiden letztgenannten \NFolio{I}{665}Moduln wollen wir durch die Bestimmung fixieren, dass sie auf der imaginären \(\omega\)-Axe reell und positiv sein sollen. Insbesondere haben wir also als Grenze bei \(\omega=i\infty\) (cf. 5 \Go{de-f-I-614}{p. 614}):
\[\sqrt[8]{-\lambda}=\frac{1}{\sqrt{2}}r^{-\frac{1}{16}},\quad \sqrt[8]{1-\lambda}=\frac{1}{\sqrt{2}}r^{-\frac{1}{16}},\quad \sqrt[8]{\frac{\lambda}{\lambda-1}}=1.\tag{1}\]
Jetzt schreiben wir:
\[\varphi(\omega)=\frac{1}{\sqrt[8]{1-\lambda}},\quad \psi(\omega)=\sqrt[8]{\frac{\lambda}{\lambda-1}},\quad \chi(\omega)=\sqrt[8]{-\lambda}\tag{2}\]
und haben dann in \(\varphi\) und \(\psi\) direct die Bezeichnung Hermite's wiedergegeben\Fn{Vergl. auch \Name{Königsberger}, \emph{Vorlesungen über die Theorie der elliptischen Functionen} (Leipzig, 1874) Bd. II Vorl. 27, sowie eine bezügliche frühere Abhandlung in Band 3 der Mathem. Annalen (1871). Es muss hierbei ausdrücklich bemerkt werden, dass die Bezeichnung \(\chi\), die sich im Texte wie von selbst aufdrängt, in den soeben namhaft gemachten Arbeiten in mehrfach wechselnder Bedeutung gebraucht wird. Hermite versteht unter \(\chi\) die dritte Wurzel \(\sqrt[3]{\varphi\psi}\), eine Grösse, auf die wir bald ausführlich zurückkommen; Königsberger nennt das Product \(\varphi\psi\) direct \(\chi\). Will man aber in \(\varphi\), \(\psi\), \(\chi\) drei in unserem Sinne gleichberechtigte Moduln haben, so muss man unter \(\chi\) wie im Texte den Quotienten \(\frac{\psi}{\varphi}\) verstehen. --- Man vergl. übrigens auch die im folgenden Paragraphen noch ausführlich zu nennende Arbeit von \Name{Schläfli} in Bd. 72 von Crelle's Journ., wo die Bezeichnung wieder die Hermite'sche ist.}, während wir, wie schon gesagt, \(\chi(\omega)\) der Symmetrie halber hinzuzusetzen haben. Die Grössen \(\varphi\) und \(\psi\) sind aber keine anderen als die sonst durch \(\sqrt[4]{k}\) und \(\sqrt[4]{k'}\) bezeichneten Moduln, unter \(k^2\) den sogenannten Legendre'schen Integralmodul, unter \(k'^2\) aber den complementären Modul \(k'^2=1-k^2\) verstanden\Fn{Man vergl. die bezüglichen Bemerkungen \Go{de-f-I-26}{p. 26}.}. Merken wir uns also für gelegentliche Verwendung die Formeln:
\[\sqrt[4]{k}=\frac{1}{\sqrt[8]{1-\lambda}},\quad \sqrt[4]{k'}=\sqrt[8]{\frac{\lambda}{\lambda-1}},\quad \sqrt[4]{\frac{k'}{k}}=\sqrt[8]{-\lambda}.\tag{3}\]

Eine eingehende Untersuchung der Moduln \(\varphi\), \(\psi\), \(\chi\) werden wir jedenfalls damit beginnen müssen, dass wir auf die zu ihnen gehörenden Congruenzgruppen sechzehnter Stufe vom Index 48 zurückgehen; mögen wir diese Gruppen bez. \(\Gamma_{48}\), \(\Gamma_{48}'\), \(\Gamma_{48}''\) benennen. Da erinnere man sich nun, dass \(\lambda\) durch die Operation \(T\) in \(\frac{1}{\lambda}\), durch \(S\) aber in \((1-\lambda)\) transformiert wird. Bis auf eine Einheitswurzel \NFolio{I}{666}geht also \(\varphi\) durch \(T\) in \(\psi\), durch \(S\) aber in \(\frac{1}{\chi}\) über, woraus wir denn schliessen, dass zwischen unseren drei Gruppen die Beziehungen bestehen:
\[\Gamma_{48}'=T^{-1}\Gamma_{48}T,\quad \Gamma_{48}''=S^{-1}\Gamma_{48}S.\tag{4}\]
\(\Gamma_{48}''\) ist direct die Untergruppe von \(\sqrt[8]{\lambda}\), an deren Stelle wir doch im vorigen Paragraphen die Untergruppe \(TS^{-1}\Gamma_{48}''ST\) setzten. Was wir also unter (5) \Go{de-f-I-662}{p. 662} kennen lernten, ist unsere jetzige \(\Gamma_{48}'\); die anderen beiden Gruppen stellen wir daraus vermöge der jetzigen Gleichung (4) her. Es ist übrigens besonders folgenreich, dass wir die Substitutionen unserer Untergruppen unter Gebrauch des Legendre'schen Zeichen\Sic{k120} \(\left(\frac{2}{a}\right)\) in einer einfachen Form zusammenfassen können. Wir haben nämlich:
\[\left.\begin{aligned}\Gamma_{48}:\quad v_{a,b}&\equiv\begin{pmatrix}a, & 4-4\left(\frac{2}{a}\right)\\ 2b, & a+4-4\left(\frac{2}{a}\right)\end{pmatrix},\\ \Gamma_{48}':\quad v_{a,b}'&\equiv\begin{pmatrix}a, & 2b\\ 4-4\left(\frac{2}{a}\right), & a+4-4\left(\frac{2}{a}\right)\end{pmatrix},\\ \Gamma_{48}'':\quad v_{a,b}''&\equiv\begin{pmatrix}a+2b, & -2b\\ 2b, & a-2b+4-4\left(\frac{2}{a}\right)\end{pmatrix},\end{aligned}\right\}\Mod{16},\tag{5}\]
wobei von den beiden Zahlen \(a\), \(b\) die erste ungerade sein soll, während die andere beliebig ist. In der That wolle man sich überzeugen, dass die 32 modulo 16 unterschiedenen Substitutionen \(v_{a,b}'\) gerade die unter (5) \Go{de-f-I-662}{p. 662} gegebenen sind; die Operationen \(v_{a,b}\) und \(v_{a,b}''\) entspringen dann durch Transformation vermöge \(T\) und \(S\).

Jetzt bestätige man durch directe Rechnung den Satz: Die drei Gruppen (5) werden sowohl durch \(S\) als durch \(T\) in einander transformiert und bilden dieserhalb ein System von drei (und nicht mehr) mit einander gleichberechtigten Untergruppen. Hierin hat man den Grund zu sehen, warum wir neben die Hauptmoduln \(\varphi\) und \(\psi\) als dritten noch \(\chi\) setzen mussten. Jede unserer Gruppen (4) muss hiernach relativ ausgezeichnet in einer Untergruppe des Index drei enthalten sein, und man erkennt in den solchergestalt entspringenden \(\Gamma_3\), \(\Gamma_3'\), \(\Gamma_3''\) unschwer diejenigen drei gleichberechtigten Untergruppen zweiter Stufe, welche den drei cyclischen \(G_2\) innerhalb der Diedergruppe \(G_6\) entsprechen. Die drei fraglichen Gruppen findet man definiert durch:
\NFolio{I}{667}\[\left.\begin{aligned}\Gamma_3&:\quad \begin{pmatrix}1, & 0\\ 1, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\\ \Gamma_3'&:\quad \begin{pmatrix}1, & 1\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\\ \Gamma_3''&:\quad \begin{pmatrix}0, & -1\\ 1, & 0\end{pmatrix},\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\end{aligned}\right\}\Mod{2}.\tag{6}\]
Man bestätigt in der That auch durch directe Rechnung leicht, dass \(\Gamma_{48}\) mit den Operationen von \(\Gamma_3\) vertauschbar ist u. s. w.

Zufolge unserer allgemeinen Erörterungen \Go{de-f-I-603}{p. 603} (unten) wird sich die \(\Gamma_3\), bezüglich der \(\Gamma_{48}\) reduciert, auf eine endliche \(G_{16}\) zusammenziehen, und wir erhalten so insgesamt von den Gruppen (5) aus drei Gruppen \(G_{16}\), \(G_{16}'\), \(G_{16}''\) von gleichem Typus. Da es sich hier übrigens um \(\Gamma_{48}\) des Geschlechtes \(p=0\) handelt, so muss dieser Typus zu denjenigen gehören, welche in der Theorie der regulären Körper auftreten. Wir haben es dieserhalb entweder mit cyclischen oder diedrischen \(G_{16}\) zu thun. Man wird sofort sehen, dass die letztere Alternative zutrifft, und dass sich z. B. für \(\varphi\) die in Rede stehende \(G_{16}\) durch die Substitutionen:
\[\varphi'=e^{\frac{\nu\pi i}{4}}\varphi,\quad \varphi'=\frac{e^{\frac{\nu\pi i}{4}}}{\varphi}\tag{7}\]
darstellt. Zu diesem Ende müssen wir indessen eingehender auf das Verhalten unserer Moduln gegenüber beliebigen Modulsubstitutionen Bezug nehmen, was im folgenden Paragraphen geschehen soll.

\SecHead{\SecMark{1-3-5-s5}{§ 5. Verhalten von φ, ψ, χ gegenüber beliebigen Modulsubstitutionen}}{§ 5.}{Verhalten von \(\varphi\), \(\psi\), \(\chi\) gegenüber beliebigen Modulsubstitutionen.}
Es ist zunächst ganz leicht, das Verhalten unserer oft genannten drei Moduln bei Ausübung der erzeugenden Substitutionen \(S\) und \(T\) in Erfahrung zu bringen; wir brauchen zu dem Ende nur unter Benutzung der Angaben des vorigen Paragraphen auf das Verhalten von \(\lambda\) selbst zurückzugehen. Um hier ein einzelnes Beispiel wirklich durchzurechnen, so haben wir nach (7) \Go{de-f-I-615}{p. 615} die Formel \(-\lambda(\omega+1)=-(1-\lambda(\omega))\) und also durch Ausziehen der achten Wurzel unter Benutzung von (2) \Go{de-f-I-665}{p. 665}:
\[\chi(\omega+1)=\frac{\sqrt[8]{-1}}{\varphi(\omega)}.\]
Um hier den noch unbekannten Wert der 16\textsuperscript{ten} Einheitswurzel \(\sqrt[8]{-1}\) zu bestimmen, berechnen wir auf Grund von (1) \Go{de-f-I-665}{p. 665} für die linke und rechte Seite der letzten Gleichung den Näherungswert bei \(\omega=i\infty\) \NFolio{I}{668}und finden dann durch Vergleich \(\sqrt[8]{-1}=e^{-\frac{\pi i}{8}}\). Insgesamt folgen durch derartige Überlegungen die sechs Formeln:
\[\begin{gathered}\varphi(\omega+1)=\frac{e^{\frac{\pi i}{8}}}{\chi(\omega)},\quad \psi(\omega+1)=\frac{1}{\psi(\omega)},\quad \chi(\omega+1)=\frac{e^{-\frac{\pi i}{8}}}{\varphi(\omega)},\\ \varphi\left(\frac{-1}{\omega}\right)=\psi(\omega),\quad \psi\left(\frac{-1}{\omega}\right)=\varphi(\omega),\quad \chi\left(\frac{-1}{\omega}\right)=\frac{1}{\chi(\omega)},\end{gathered}\tag{1}\]
sowie dann weiter durch Wiederholung von \(S\):
\[\begin{gathered}\varphi(\omega+2b)=e^{\frac{b\pi i}{4}}\varphi(\omega),\quad \psi(\omega+2b)=\psi(\omega),\\ \chi(\omega+2b)=e^{-\frac{b\pi i}{4}}\chi(\omega).\end{gathered}\tag{2}\]
Hiermit ergiebt sich bereits die Richtigkeit der Angaben am Schlusse des vorigen Paragraphen, sowie insbesondere der Formeln (7) dortselbst.

Um unsere Entwicklung jetzt noch allgemeiner zu gestalten, verstehen wir unter \(V=\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}\) eine mit der Identität modulo 2 congruente Substitution und haben dann (um mit \(\varphi\) zu beginnen):
\[\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=e^{\frac{\nu\pi i}{4}}\varphi(\omega).\tag{3}\]
Hierbei bedeutet \(\nu\) eine von den Substitutionscoefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) eindeutig abhängige ganze Zahl. Wir werfen die Frage auf, wie sich diese Abhängigkeit des \(\nu\) darstellen lässt, und ob vielleicht insbesondere ähnlich wie bei \(\sqrt[3]{\Delta}\) und \(\sqrt[4]{\Delta}\) die Zahl \(\nu\) als eine ganze rationale Function der \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) geschrieben werden kann. Hierzu bemerken wir vorab: \emph{Wäre \(\varphi\) Nichtcongruenzmodul, so wäre diese einfachste Abhängigkeit des \(\nu\) von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) jedenfalls ausgeschlossen; dieselbe erscheint also als ein charakteristisches Merkmal für einen Congruenzmodul.} Ist nämlich \(\nu\) ganze rationale Function der Coefficienten, so werden modulo 16 congruente Substitutionen offenbar dasselbe \(e^{\frac{\nu\pi i}{4}}\) liefern, womit denn unsere Behauptung bestätigt ist.

Nun ist es aber sehr leicht, eine gewünschte Darstellung für \(\nu\) thatsächlich zu liefern. Schreiben wir Formel (3) etwa noch kürzer \(\varphi(V(\omega))=\varkappa\varphi(\omega)\) und üben hier auf \(\omega\) diejenige besondere Operation der \(\Gamma_{48}\) aus, die wir im Anschluss an (5) \Go{de-f-I-666}{p. 666} durch \(v_{\delta,-\frac{1}{2}\gamma}\) bezeichnen. Rechter Hand wird dabei \(\varphi(\omega)\) direct in sich transformiert, während wir die links entspringende Substitution \(Vv_{\delta,-\frac{1}{2}\gamma}\) sogleich modulo 16 reducieren. Es folgt solchergestalt:
\NFolio{I}{669}\[\varphi\left(\omega+\beta\delta+4\left[1-\left(\frac{2}{\delta}\right)\right]\right)=\varkappa\varphi(\omega).\]
Aber der Wert der linken Seite entspringt direct aus (2), und wir erhalten so durch Vergleich ohne weiteres die Bedeutung von \(\varkappa\):
\[\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\left(\frac{2}{\delta}\right)e^{\frac{\pi i}{8}\beta\delta}\varphi(\omega).\]
Um directen Anschluss an die Hermite'sche Formel zu erhalten, üben wir hier noch auf \(\omega\) die zu \(V\) inverse Operation \(V^{-1}\) aus und schreiben alsdann statt \(-\delta\) und \(-\alpha\) wieder \(\alpha\) und \(\delta\). So kommt
\[\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\left(\frac{2}{\alpha}\right)e^{\frac{\pi i}{8}\alpha\beta}\varphi(\omega),\tag{4}\]
womit die gewünschte Formel gegeben ist.

Wir wiederholen, dass die Richtigkeit der Formel (4) die Bedingungen \(\alpha\equiv\delta\equiv 1\), \(\beta\equiv\gamma\equiv 0, \Mod{2}\) voraussetzt; aber es ist sehr leicht, auch für die übrigen fünf Typen modulo 2 incongruenter Substitutionen durch zweckmässige Combination von (1) und (4) entsprechende Formeln zu entwickeln. Man übe z. B. in (4) auf \(\omega\) die Operation \(T\) aus und findet unter Benutzung von (1)
\[\varphi\left(\frac{\beta\omega-\alpha}{\delta\omega-\gamma}\right)=\left(\frac{2}{\alpha}\right)e^{\frac{\pi i}{8}\alpha\beta}\psi(\omega),\]
woraus unter Wechsel der Bezeichnung der Substitutionscoefficienten sofort
\[\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\left(\frac{2}{\beta}\right)e^{-\frac{\pi i}{8}\alpha\beta}\psi(\omega)\]
entspringt. Diese Formel gilt dann ersichtlich unter der Bedingung \(\alpha\equiv\delta\equiv 0\), \(\beta\equiv\gamma\equiv 1, \Mod{2}\). Oder, um ein anderes Beispiel beizubringen, man übe auf (4) die Substitution \(S\) aus. Dieselbe giebt
\[\varphi\left(\frac{\alpha\omega+\alpha+\beta}{\gamma\omega+\gamma+\delta}\right)=\left(\frac{2}{\alpha}\right)e^{\frac{\pi i}{8}(\alpha\beta+1)}\frac{1}{\chi(\omega)},\]
woraus wieder unter Wechsel der Bezeichnungsweise und Benutzung von
\[\left(\frac{2}{\alpha}\right)=e^{\frac{\pi i}{8}(1-\alpha^2)}\]
die Formel entspringt:
\[\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=e^{\frac{\pi i}{8}\alpha\beta}\frac{1}{\chi(\omega)};\]
dieselbe gilt nun offenbar für \(\alpha\equiv\beta\equiv\delta\equiv 1\), \(\gamma\equiv 0, \Mod{2}\). Ebenso mühelos ergeben sich die drei noch rückständigen Typen, und wir stellen die Resultate hier insgesamt gleich tabellarisch zusammen:
\NFolio{I}{670}\[\left\{\begin{aligned}&\alpha\equiv\delta\equiv 1,\quad \beta\equiv\gamma\equiv 0;& &\varphi'=\left(\frac{2}{\alpha}\right)e^{\frac{\pi i}{8}\alpha\beta}\varphi,\\ &\alpha\equiv\gamma\equiv\delta\equiv 1,\quad \beta\equiv 0;& &\varphi'=\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{8}\alpha\beta}\frac{1}{\varphi},\\ &\alpha\equiv\delta\equiv 0,\quad \beta\equiv\gamma\equiv 1;& &\varphi'=\left(\frac{2}{\beta}\right)e^{-\frac{\pi i}{8}\alpha\beta}\psi,\\ &\alpha\equiv 0,\quad \beta\equiv\gamma\equiv\delta\equiv 1;& &\varphi'=\left(\frac{2}{\beta}\right)e^{\frac{\pi i}{8}\alpha\beta}\frac{1}{\psi},\\ &\alpha\equiv\beta\equiv\gamma\equiv 1,\quad \delta\equiv 0;& &\varphi'=e^{-\frac{\pi i}{8}\alpha\beta}\chi,\\ &\alpha\equiv\beta\equiv\delta\equiv 1,\quad \gamma\equiv 0;& &\varphi'=e^{\frac{\pi i}{8}\alpha\beta}\frac{1}{\chi},\end{aligned}\right.\tag{5}\]
wobei sich die Congruenzen sämtlich auf den Zahlmodul 2 beziehen. Durch Benutzung von \(\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\psi\left(\frac{\gamma\omega+\delta}{-\alpha\omega-\beta}\right)\) entnehmen wir aus (5) sofort entsprechende Formeln für \(\psi\); es sind dies unter Festhaltung der soeben eingehaltenen Reihenfolge für die Typen modulo 2 incongruenter Substitutionen die sechs Formeln:
\[\left\{\begin{aligned}&\psi'=\left(\frac{2}{\delta}\right)e^{-\frac{\pi i}{8}\gamma\delta}\psi,& &\psi'=e^{-\frac{\pi i}{8}\gamma\delta}\chi,& &\psi'=\left(\frac{2}{\gamma}\right)e^{\frac{\pi i}{8}\gamma\delta}\varphi,\\ &\psi'=e^{\frac{\pi i}{8}\gamma\delta}\frac{1}{\chi},& &\psi'=\left(\frac{2}{\gamma}\right)e^{-\frac{\pi i}{8}\gamma\delta}\frac{1}{\varphi},& &\psi'=\left(\frac{2}{\delta}\right)e^{\frac{\pi i}{8}\gamma\delta}\frac{1}{\psi}.\end{aligned}\right.\tag{6}\]
Wir unterlassen, auch noch eine entsprechende Tabelle für \(\chi\) zu entwerfen, die man sich ja auf Grund von \(\chi=\frac{\psi}{\varphi}\) aus (5) und (6) sofort herstellt\Fn{Die unter (5) und (6) aufgestellten Formelsysteme sind zuerst von \Name{Hermite} in der \Go{de-f-I-664}{p. 664} gen. Abhandlung mitgeteilt worden; eine eigenartige Ableitung derselben ist späterhin durch \Name{Schläfli} gegeben in der Abh.: \emph{Beweis der Hermite'schen Verwandlungstafeln für die elliptischen Modularfunctionen}, Crelle's Journ. Bd. 72 (1870); man vergl. auch die \Go{de-f-I-665}{p. 665} cit. Abhandlungen \Name{Königsberger}'s. Über die Möglichkeit, die Formeln des Textes aus dem Verhalten von \(\sqrt[24]{\Delta}\) bez. von \(\log\Delta\) abzuleiten, sehe man \Name{Dedekind} in Riemann's Werken p. 439.}.

\SecHead{\SecMark{1-3-5-s6}{§ 6. Zusammenstellung weiterer Congruenzmoduln}}{§. 6.}{Zusammenstellung weiterer Congruenzmoduln.}
Entwicklungen, wie wir sie hier im Anschluss an den Hauptmodul \(\lambda\) durchgeführt haben, lassen sich in ganz analoger Weise auch an die Hauptmoduln \(\xi\) und \(\mu\) knüpfen; denn auch bei den letzteren waren einige unter den bezüglichen Wurzeln Congruenzmoduln. So erkannten wir, um dies hier noch ein wenig näher zu skizzieren, in \NFolio{I}{671}\(\sqrt[3]{\xi-1}\) einen zur neunten Stufe gehörenden Modul, und die Erzeugenden der zugehörigen \(\Gamma_{36}\) waren die unter (8) \Go{de-f-I-663}{p. 663} gegebenen Operationen. Durch Combination derselben finden wir, dass \(\Gamma_{36}\) modulo 9 reduciert die neun Typen:
\[v_{a,b}(\omega)\equiv\frac{a\omega+3b}{-3b\omega+\left(\frac{a}{3}\right)a^2}, \Mod{9}\tag{1}\]
liefert. Diese Gruppe ist nun eine unter sechs gleichberechtigten, und als zugehörige Hauptmoduln können wir \(\sqrt[3]{\xi-1}\), \(\sqrt[3]{\xi-\varrho}\), \(\sqrt[3]{\xi-\varrho^2}\), sowie die Quotienten der ersten und zweiten, ersten und dritten, sowie zweiten und dritten dieser drei Wurzeln brauchen. Bei dieser Sachlage ist \(\Gamma_{36}\) relativ ausgezeichnet in einer \(\Gamma_6\); aber hier finden wir nicht sechs solche \(\Gamma_6\), sondern nur drei, die der dritten Stufe angehören und den drei cyclischen \(G_2\) der Tetraedergruppe entsprechen. Es wird sonach die einzelne \(\Gamma_6\) immer zwei von unseren sechs gleichberechtigten \(\Gamma_{36}\) ausgezeichnet enthalten. \(\Gamma_6\) giebt übrigens, bezüglich einer zugehörigen \(\Gamma_{36}\) reduciert, eine endliche \(G_6\), an der man sofort den Diedertypus erkennt.

Da können wir denn auch sofort weiter die dritte Einheitswurzel angeben, welche z. B. \(\sqrt[3]{\xi-1}\) bei Ausübung einer Operation der zugehörigen \(\Gamma_6\) als Factor annimmt. Wir werden z. B. für eine der Identität modulo 3 congruente Substitution ansetzen können:
\[\sqrt[3]{\xi-1}\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\varkappa\cdot\sqrt[3]{\xi-1}(\omega),\]
wo \(\varkappa\) die zu bestimmende dritte Einheitswurzel ist. Hier übe man auf \(\omega\) die unter (1) gegebene Substitution \(v_{\delta,\frac{1}{3}\gamma}\) aus und findet:
\[\sqrt[3]{\xi-1}(\omega+\alpha\gamma+\beta\delta)=\varkappa\cdot\sqrt[3]{\xi-1}(\omega).\]
Indem man dann noch direct das Verhalten unseres Moduls bei Anwendung von \(S^3\) feststellt, kommt sofort:
\[\sqrt[3]{\xi-1}\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=e^{-\frac{2\pi i}{9}(\alpha\gamma+\beta\delta)}\cdot\sqrt[3]{\xi-1}(\omega),\tag{2}\]
eine Formel, die sich der Gleichung (4) des vorigen Paragraphen direct an die Seite stellt.

Ganz entsprechende Überlegungen gelten für \(\mu\). Da haben wir, um auch das noch kurz zusammenzufassen, in \(\sqrt{\mu}\) einen Congruenzmodul achter Stufe, dessen \(\Gamma_{48}\) sich zufolge (9) \Go{de-f-I-663}{p. 663} aus allen mit
\[v_{a,b}(\omega)\equiv\frac{a\omega+2-2\left(\frac{2}{a}\right)}{4b\omega+a}, \Mod{8}\tag{3}\] \NFolio{I}{672}congruenten Operationen zusammensetzt. In gewohnter Weise schliessen wir daraus weiter, dass \(\sqrt{\mu}\) bei einer beliebigen Substitution mit \(\gamma\equiv 0\Mod{4}\) die Änderung erleidet:
\[\sqrt{\mu}\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{4}\alpha\beta}\sqrt{\mu}.\tag{4}\]

Besonders interessant aber dürfte sein, dass wir in \(\sqrt[8]{1-\mu^4}\) einen Congruenzmodul der 32\textsuperscript{sten} Stufe haben. Dies würden wir ganz wohl in unserer bisher üblichen Art beweisen können; inzwischen gewinnen wir hier durch Gebrauch der sogenannten Transformation zweiten Grades eine derartige Erleichterung des Verfahrens, dass wir nicht umhin können, dieselbe heranzuziehen, wenn auch ihre ausführliche Besprechung an eine andere Stelle unseres Werkes gehört. Man bilde sich, indem man \(\frac{\omega}{2}\) an Stelle von \(\omega\) setzt, die eindeutige Function \(\mu^4\left(\frac{\omega}{2}\right)\) von \(\omega\) und übe auf dieselbe eine beliebige mit der Identität modulo 2 congruente Substitution aus. Es kommt:
\[\mu^4\left(\frac{1}{2}\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\mu^4\left(\frac{\alpha\left(\frac{\omega}{2}\right)+\left(\frac{\beta}{2}\right)}{2\gamma\left(\frac{\omega}{2}\right)+\delta}\right)=\mu^4\left(\frac{\omega}{2}\right);\]
denn es ist offenbar
\[\begin{pmatrix}\alpha, & \frac{\beta}{2}\\ 2\gamma, & \delta\end{pmatrix}\equiv\begin{pmatrix}1, & \pm\frac{\beta}{2}\\ 0, & 1\end{pmatrix}, \Mod{4}.\]
Wir schliessen ohne weiteres auf die Existenz einer Gleichung \(\mu^4\left(\frac{\omega}{2}\right)=R(\lambda(\omega))\) und merken uns sogleich, dass die linke Seite dieser Gleichung in \(i\infty\), 0, 1 des Polygons zweiter Stufe (\Go{de-fig-1-068}{Fig. 68}, \Go{de-f-I-279}{p. 279}) gleich \(\infty\) bez. 1, 0 wird, während im Innern des Polygons jedenfalls Null- oder Unstetigkeitsstellen nicht mehr auftreten. Bei der Werteverteilung des \(\lambda\) folgt sogleich, dass \(1-\mu^4\left(\frac{\omega}{2}\right)\) mit einer ganzen positiven Potenz von \(\lambda\) proportional ist:
\[1-\mu^4\left(\frac{\omega}{2}\right)=c\lambda^a,\]
wo wir nun zur Auswertung von \(a\) und \(c\) die Annäherung bei \(\omega=i\infty\) für die rechte und linke Seite dieser Gleichung nach (5) und (6) \Go{de-f-I-614}{p. 614} berechnen. Durch Vergleich findet sich aufs leichteste:
\[1-\mu^4\left(\frac{\omega}{2}\right)=\lambda(\omega).\tag{5}\] \NFolio{I}{673}Üben wir gleich noch auf \(\omega\) die Operation \(\begin{pmatrix}1, & 0\\ -1, & 1\end{pmatrix}\) aus, so kommt bei der bekannten Wirkung derselben auf \(\mu\) und \(\lambda\) die Gleichung:
\[1-\frac{1}{\mu^4\left(\frac{\omega}{2}\right)}=\frac{\lambda(\omega)}{\lambda(\omega)-1}.\tag{6}\]

Nunmehr ziehe man aus (5) rechter und linker Hand die achte Wurzel und schreibe \(2\omega\) für \(\omega\):
\[\sqrt[8]{1-\mu^4(\omega)}=\sqrt[8]{\lambda(2\omega)}.\]
Wird auf \(\omega\) eine mit 1 mod. 32 congruente Substitution ausgeübt, so erfährt dabei, wie man leicht berechnet, \(2\omega\) eine mod. 16 mit 1 congruente Substitution. Die rechte Seite der letzten Gleichung bleibt bei dieser Substitution unverändert und also auch die linke, \emph{welche demgemäss einen Congruenzmodul \(32^{\text{ster}}\) Stufe darstellt.}

Zur genaueren Betrachtung ist es zweckmässiger, aus (6) die achte Wurzel zu ziehen, wobei wir rechts direct die Function \(\psi(\omega)\) erhalten (cf. (2) \Go{de-f-I-665}{p. 665}). Dieselbe bleibt bis auf eine vortretende Einheitswurzel bei jeder mod. 2 mit 1 congruenten Substitution unverändert. Wir sahen aber schon, dass die Ausführung einer derartigen Operation für \(\frac{\omega}{2}\) eine solche Modulsubstitution nach sich zieht, die einen durch 4 teilbaren dritten Coefficienten hat. Des näheren ist jene Einheitswurzel \(\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{8}\alpha\gamma}\), während die letztgemeinte Substitution \(\begin{pmatrix}\alpha, & \frac{\beta}{2}\\ 2\gamma, & \delta\end{pmatrix}\) wird. Indem wir hier sogleich statt \(\omega\), \(\beta\), \(\gamma\) bez. \(2\omega\), \(2\beta\), \(\frac{1}{2}\gamma\) schreiben, folgt aus alledem offenbar der Satz: \emph{Übt man auf \(\omega\) eine beliebige Substitution mit \(\gamma\equiv 0, \Mod{4}\) aus, so erfährt \(\frac{\sqrt[8]{\mu^4-1}}{\sqrt{\mu}}\) die Änderung:}
\[\left[\frac{\sqrt[8]{\mu^4-1}}{\sqrt{\mu}}\right]'=\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{16}\alpha\gamma}\cdot\frac{\sqrt[8]{\mu^4-1}}{\sqrt{\mu}},\tag{7}\]
woraus denn noch durch Multiplication mit (4) entspringt:
\[(\sqrt[8]{\mu^4-1})'=e^{-\frac{\pi i}{16}\alpha(\gamma+4\beta)}\cdot\sqrt[8]{\mu^4-1}.\tag{8}\]
Als unmittelbare Folgerungen ziehen wir noch: \emph{Die Bedingung \(4\beta+\gamma\equiv 0, \Mod{32}\) definiert eine Gruppe \(\Gamma_{48}\) der Stufe \(32\) vom Geschlechte \(p=0\)}, die übrigens, wie wir nebenbei bemerken, eine von sechs gleichberechtigten Untergruppen \(\Gamma_{48}\) ist.

Einen wichtigen Gebrauch machen wir noch von den Formeln
\NFolio{I}{674}\[\lambda_3\lambda_4(\lambda_3-\lambda_4)=-\frac{2}{\Delta},\quad \xi_3^3\xi_4-\xi_4^4=3\sqrt[3]{\Delta},\]
die im vorigen Kapitel (\Go{de-f-I-629}{p. 629} u. f.) abgeleitet wurden. Wir entnehmen aus ihnen ohne weiteres:
\[\sqrt[3]{\lambda(\lambda-1)}=-\frac{2}{\lambda_4\sqrt[3]{4\Delta}},\quad \sqrt{\xi^3-1}=\frac{\sqrt{3\Delta}}{{\xi_4}^2\sqrt[3]{\Delta}},\tag{9}\]
und also folgt aus den bezüglichen Angaben des vorigen Kapitels, \emph{dass \(\sqrt[3]{\lambda(\lambda-1)}\) und \(\sqrt{\xi^3-1}\) Congruenzmoduln der sechsten Stufe sind.} Ihr Verhalten gegenüber der Ausübung von Modulsubstitutionen entspringt ohne weiteres aus den Formeln (14) und (17) \Go{de-f-I-627}{p. 627}:
\[\begin{gathered}\sqrt[3]{\lambda(\lambda-1)}'=\varrho^{-(\alpha^2+\gamma^2)(\alpha\beta+\gamma\delta)}\cdot\sqrt[3]{\lambda(\lambda-1)};\quad \gamma\equiv 0, \Mod{2},\\ \sqrt{\xi^3-1}'=(-1)^{\alpha\beta+\beta\gamma+\gamma\delta}\cdot\sqrt{\xi^3-1};\quad \gamma\equiv 0, \Mod{3},\end{gathered}\tag{10}\]
wobei diese Formeln indessen nur für die rechts angehängten Congruenzbedingungen gelten. Ziehen wir noch aus den Tabellen \Go{de-f-I-670}{p. 670} die unter der Bedingung \(\gamma\equiv 0, \Mod{2}\) gültige Formel heran:
\[\sqrt[8]{\lambda(\lambda-1)}'=\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{8}\alpha(2\beta+\gamma)}\cdot\sqrt[8]{\lambda(\lambda-1)},\tag{11}\]
so entspringt damit zugleich durch zweckmässige Combination von (10) und (11) das Verhalten \emph{des Congruenzmoduls achtundvierzigster Stufe} \(\sqrt[24]{\lambda(\lambda-1)}\), der natürlich wieder Hauptmodul ist\Fn{Die Modulfunction \(\sqrt[24]{\lambda(\lambda-1)}\) ist übrigens mit derjenigen Grösse gleichberechtigt, welche Hermite durch \(\chi\) bezeichnet; vergleiche dessen Abhandlung: \emph{Sur la résolution de l'équation du quatrième degré}, Comptes Rendus Bd. 46 (1858), woselbst auch eine Tabelle für das Verhalten von \(\chi\) gegenüber linearen Substitutionen des \(\omega\) berechnet wird.}. Hat man übrigens einmal den Congruenzcharakter der Wurzeln aus \(\lambda\) erkannt, so ist es nun ein Leichtes nachträglich zu zeigen, \emph{dass unter allen Wurzeln \(\sqrt[n]{\lambda(\lambda-1)}\) nur \(\sqrt[24]{\lambda(\lambda-1)}\) und die aus ihr durch Erheben zu ganzen Potenzen entspringenden Wurzeln Congruenzmoduln sind} (vergl. Math. Ann. Bd. 28, p. 123 oder p. 117)\Fn{Dieses Resultat ist um so wichtiger, als dadurch die frühere, durch Hermite vertretene Auffassung des Wesens der Wurzeln \(\sqrt[n]{\lambda(\lambda-1)}\) eine grundsätzliche Modification erfährt. Hermite betont nämlich (in der eben genannten Abhandlung), dass man aus dem Producte der beiden Functionen \(\varphi(\omega)\) und \(\psi(\omega)\) auch noch durch Ausziehen der dritten Wurzel zu einer \emph{eindeutigen} Function von \(\omega\) gelange. Wie im Texte entwickelt, ist indessen die Hauptbedeutung gerade der \emph{dritten} Wurzel \(\sqrt[3]{\varphi\psi}\) nicht in deren Eindeutigkeit in \(\omega\) zu suchen (denn diese kommt, wie wir wissen, allen Wurzeln aus \(\varphi\psi\) zu), vielmehr ist \(\sqrt[3]{\varphi\psi}\) durch ihre Eigenschaft als \emph{Congruenzmodul} vor allen übrigen Grössen \(\sqrt[n]{\varphi\psi}\) ausgezeichnet.}. Aus (9) sieht man übrigens, \NFolio{I}{675}dass auch noch \(\sqrt[4]{\xi^3-1}\) Congruenzmodul ist, und zwar der zwölften Stufe. Holen wir dann auch noch \(\sqrt[3]{\xi-1}\), \(\sqrt[3]{\xi-\varrho}\) etc. heran, so können wir als zur 36\textsuperscript{sten} Stufe gehörig den Hauptmodul \(\sqrt[12]{\xi^3-1}\) aufstellen. --- Ähnliche Entwicklungen könnten wir auch an \(\mu\) und \(\zeta\) knüpfen.

Es wurde schon gelegentlich betont, dass die in der überlieferten Theorie der elliptischen Functionen vorkommenden Moduln durchgehends Congruenzmoduln sind, und zwar gehören dieselben fast ausschliesslich den Stufen 2, 4, 8, d. i. allgemein \(2^\nu\) an, wie denn im Mittelpunkt dieser Entwicklungen die Moduln sechzehnter Stufe \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\) stehen. Übrigens ist bei der nahen Verwandtschaft von \(\lambda\) und \(\mu\) die Kenntnis der aus \(\mu\) entspringenden Congruenzmoduln seit lange vorhanden, nur dass dieselben nicht aus dem \(\mu\) als solchem, sondern vielmehr auf complicierterem Wege aus \(k\), \(k'\) hergestellt werden. Wir wollen zur näheren Erläuterung dieser Beziehung hier noch einige von den aus \(\mu\) herzustellenden Congruenzmoduln in \(k\), \(k'\) umschreiben. Erstlich entspringt aus (2) \Go{de-f-I-656}{p. 656} im Verein mit (3) \Go{de-f-I-665}{p. 665}:
\[\frac{\mu^2+1}{2\mu}=\frac{1}{k},\quad \frac{\mu^2-1}{2\mu}=\frac{k'}{k};\]
durch Addition und Wurzelziehung folgt also:
\[\mu=\frac{1+k'}{k},\quad \sqrt{\mu}=\frac{\sqrt{1+k'}}{\sqrt{k}},\tag{12}\]
so dass wir in \(\sqrt{1+k'}\) einen Modul achter Stufe erkennen. Weiter folgt aus der ersten Formel (12) nach leichter Zwischenrechnung:
\[k'\left(\frac{1+k'}{2}\right)^2=\frac{(\mu^4-1)k^4}{16}.\]
Durch Ausziehen der achten Wurzel entspringt rechts ein Congruenzmodul 32\textsuperscript{ster} Stufe; also gehört auch
\[\sqrt[4]{\frac{1+k'}{2}\sqrt{k'}}\tag{13}\]
als Congruenzmodul der Stufe 32 an. Dass übrigens \(\sqrt[12]{kk'}\) Congruenzmodul 48\textsuperscript{ster} Stufe ist, wird man aus (9) und (11) sofort entnehmen\Fn{Irrationalitäten der hier besprochenen Art finden sich zahlreich in der Abhandlung von Hrn. \Name{Schröter}: \emph{De aequationibus modularibus}, Regiomonti, 1854; im übrigen sehe man die sachlichen und litterarischen Zusammenstellungen in \Name{Enneper}, \emph{Elliptische Functionen, Theorie und Geschichte}, 2\textsuperscript{te} Aufl. bearbeitet von \Name{Felix Müller} (Halle, 1890) p. 471 u. f.}.

\NFolio{I}{676}\SecHead{\SecMark{1-3-5-s7}{§ 7. Die aus den betrachteten Moduln zu bildenden Galois'schen Systeme}}{§ 7.}{Die aus den betrachteten Moduln zu bildenden Galois'schen Systeme.}
In unseren voraufgehenden Entwicklungen sind wir insofern von unserem allgemeinen Programm abgewichen, als wir immer die einzelnen Hauptmoduln, nicht aber die von ihnen aus zu gewinnenden ausgezeichneten Untergruppen der Betrachtung unterwarfen. Es wird jetzt ein Leichtes sein, dass wir die so gemeinten ausgezeichneten Untergruppen noch nachträglich namhaft machen. Inzwischen lassen wir uns auf eingehendere Untersuchung derselben keineswegs ein, beziehen uns vielmehr in dieser Beziehung auf die in Betracht kommenden Originalarbeiten.

Indem wir hier die Stufen in natürlicher Folge anreihen, haben wir erstlich von den beiden Moduln sechster Stufe \(\sqrt[3]{\lambda(\lambda-1)}\) und \(\sqrt{\xi^3-1}\) zu handeln. Für den ersten gehen wir auf die Darstellung (9) \Go{de-f-I-674}{p. 674} zurück, wo man direct sieht\Fn{Vergl. das Verhalten von \(\lambda_4\), wie es durch Formel (2) \Go{de-f-I-628}{p. 628} gegeben ist.}, dass er einer ist unter den drei gleichberechtigten Moduln:
\[\frac{2}{\lambda_3\sqrt[3]{4\Delta}},\quad \frac{2}{\lambda_4\sqrt[3]{4\Delta}},\quad \frac{2}{(\lambda_3-\lambda_4)\sqrt[3]{4\Delta}}.\tag{1}\]
Wir schliessen sofort: Alle Modulsubstitutionen, welche die drei Moduln (1) in sich transformieren, bilden eine ausgezeichnete \(\Gamma_\mu\) der Stufe 6 und eben deswegen des Geschlechtes \(p=1\). An Stelle von (1) können wir übrigens die beiden Moduln
\[\lambda,\quad \sqrt[3]{\lambda(\lambda-1)}\tag{2}\]
als Galois'sches System dieser \(\Gamma_\mu\) brauchen, die dann durch die Relation vom Geschlechte 1:
\[[\sqrt[3]{\lambda(\lambda-1)}]^3-[\lambda]^2+[\lambda]=0\]
verknüpft sind. In der That lässt sich sofort jeder der Moduln (1) rational in \(\lambda\), \(\sqrt[3]{\lambda(\lambda-1)}\) darstellen, wie auch umgekehrt \(\lambda\) rational in den Moduln (1). Zufolge (10) \Go{de-f-I-674}{p. 674} enthält übrigens unsere \(\Gamma_\mu\) alle den Bedingungen
\[\beta\equiv\gamma\equiv 0, \Mod{2},\quad \alpha\beta+\gamma\delta\equiv 0, \Mod{3}\]
genügenden Substitutionen. Das sind mod. 6 genommen gerade vier, welche in dem \Go{de-f-I-408}{p. 408} gegebenen Schema in der ersten Verticalreihe stehen. Merken wir uns also den Satz: \emph{Das Modulsystem \(\lambda\), \(\sqrt[3]{\lambda(\lambda-1)}\) definiert eine ausgezeichnete Congruenzgruppe sechster Stufe \(\Gamma_{18}\), die alle mit}
\NFolio{I}{677}\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 2\\ 2, & 5\end{pmatrix},\quad \begin{pmatrix}1, & 4\\ 4, & 5\end{pmatrix},\quad \begin{pmatrix}3, & 2\\ 4, & 3\end{pmatrix}, \Mod{6}\tag{3}\]
\emph{congruenten Substitutionen umfasst.}

Eine ganz ähnliche Entwicklung knüpft sich an \(\sqrt{\xi^3-1}\). Wir haben da zufolge (9) \Go{de-f-I-674}{p. 674} und (6) \Go{de-f-I-630}{p. 630} das Galois'sche System
\[\frac{\sqrt{3\Delta}}{{\xi_4}^2\sqrt[3]{\Delta}},\quad \frac{\sqrt{3\Delta}}{(\xi_3-\xi_4)^2\sqrt[3]{\Delta}},\quad \frac{\sqrt{3\Delta}}{(\xi_3-\varrho\xi_4)^2\sqrt[3]{\Delta}},\quad \frac{\sqrt{3\Delta}}{(\xi_3-\varrho^2\xi_4)^2\sqrt[3]{\Delta}};\tag{4}\]
aber dasselbe lässt sich durch
\[\xi,\quad \sqrt{\xi^3-1}\tag{5}\]
ersetzen, für welche beiden Moduln alsdann die Relation
\[[\sqrt{\xi^3-1}]^2-[\xi]^3+1=0\]
besteht. In der That sieht man zuvörderst leicht, dass sich die Moduln (4) mit Hülfe von \(\xi\) im ersten unter ihnen, d. i. in \(\sqrt{\xi^3-1}\), rational darstellen. Umgekehrt haben wir durch Quotientenbildung aus (4) sofort die drei Moduln \((\xi-1)^2\), \((\xi-\varrho)^2\), \((\xi-\varrho^2)^2\) und damit
\[-\frac{1}{6}\left\{(\xi-1)^2+\varrho^2(\xi-\varrho)^2+\varrho(\xi-\varrho^2)^2\right\}=\xi.\]
Zufolge (10) \Go{de-f-I-674}{p. 674} bleiben die Moduln (5) bei allen die Congruenzen
\[\beta\equiv\gamma\equiv 0, \Mod{3},\quad \alpha\beta+\beta\gamma+\gamma\delta\equiv 0\Mod{2}\]
befriedigenden Substitutionen ungeändert. Es sind dies, mod. 6 genommen, die drei als \(G_3\) zusammengefassten Operationen in der ersten Horizontalreihe des Schemas \Go{de-f-I-408}{p. 408}. Also der Satz: \emph{Die beiden Grössen \(\xi\) und \(\sqrt{\xi^3-1}\) definieren eine ausgezeichnete Congruenzgruppe sechster Stufe \(\Gamma_{24}\), die alle mit}
\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 3\\ 3, & 4\end{pmatrix},\quad \begin{pmatrix}2, & 3\\ 3, & 5\end{pmatrix}, \Mod{6}\tag{6}\]
\emph{congruenten Substitutionen enthält.}

Fundamentalpolygone \(F_{18}\) und \(F_{24}\) für unsere Untergruppen sondern wir innerhalb der \Go{de-fig-1-084}{Fig. 84} \Go{de-f-I-365}{p. 365} aufs leichteste ab. Dieselben haben in einfachster Weise die Gestalt regulärer Sechsecke, wo wir dann jedesmal je zwei gegenüberliegende Seiten einander zuzuweisen haben\Fn{Man vergleiche die Arbeit des \Sp{Herausgebers}: \emph{Die Congruenzgruppen der sechsten Stufe}, Math. Ann. Bd. 28\Sic{k121} (1886), insbesondere p. 103 und 113.}.

Weiter verweilen wir einen Augenblick bei den drei gleichberechtigten Moduln achter Stufe \(\sqrt[4]{\lambda}\), \(\sqrt[4]{1-\lambda}\), \(\sqrt[4]{\frac{\lambda}{\lambda-1}}\). Da der dritte rational in den beiden ersten ist, so haben wir bereits in
\NFolio{I}{678}\[\sqrt[4]{\lambda}, \sqrt[4]{1-\lambda}\tag{7}\]
ein Galois'sches System für eine ausgezeichnete \(\Gamma_\mu\) der achten Stufe. Die zu dem einen unserer drei Moduln gehörende \(\Gamma_{24}\) ist in (6) \Go{de-f-I-662}{p. 662} definiert. Bilden wir dann \(\Gamma_{24}'=T\Gamma_{24}T\) und sammeln die gemeinsamen Substitutionen von \(\Gamma_{24}\) und \(\Gamma_{24}'\), so erhalten wir für die ausgezeichnete \(\Gamma_\mu\) insgesamt die beiden Typen:
\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 0\\ 0, & 5\end{pmatrix}, \Mod{8}.\tag{8}\]
Da aber mod. 8 im ganzen 192 incongruente Substitutionen existieren, so haben wir den Satz: \emph{Zum Modulsystem \((7)\) gehört eine ausgezeichnete \(\Gamma_{96}\) der Stufe \(8\), die durch \((8)\) direct definiert ist und deren Geschlecht sich als \(p=3\) findet.} Die Grössen (7) sind an einander geheftet durch die Relation:
\[[\sqrt[4]{\lambda}]^4+[\sqrt[4]{1-\lambda}]^4=1,\]
die wir im Sinne unserer allgemeinen Theorie (\Go{de-f-I-559}{p. 559} u. f.) als Gleichung einer ebenen Curve vierter Ordnung deuten werden. Da haben wir also direct die für unser Gebilde \(p=3\) existierende Normalcurve der \(\varphi\)\Fn{Man vergleiche hierzu zwei Arbeiten von Hrn. \Name{Dyck} im 17\textsuperscript{ten} Bande der Math. Ann. (1880). In der ersten (\emph{Über Aufstellung und Untersuchung von Gruppe und Irrationalität regulärer Riemann'scher Flächen}, l. c. p. 473) wird das Polygon \(F_{96}\) mitgeteilt und die Zerlegung der \(G_{96}\) geleistet; in der zweiten Arbeit (\emph{Notiz über eine reguläre Riemann'sche Fläche vom Geschlechte drei und die zugehörige Normalcurve vierter Ordnung}, l. c. p. 510) untersucht Hr. \Name{Dyck} die im Texte gerade erwähnte \(C_4\) und zieht insbesondere eine Reihe invariantentheoretischer Folgerungen aus dem Umstande, dass diese \(C_4\) eine Gruppe von 96 \emph{Collineationen} in sich zulässt.}.

Ganz kurz erwähnen wir noch, dass die drei Moduln
\[\sqrt{\mu}, \sqrt{\frac{\mu+1}{\mu-1}}, \sqrt{\frac{\mu+i}{\mu-i}}\tag{9}\]
ein Galois'sches System für die Hauptcongruenzgruppe \(\Gamma_{192}\) achter Stufe abgeben, und dass das System
\[\sqrt[3]{\xi-1},\quad \sqrt[3]{\xi-\varrho},\quad \sqrt[3]{\xi-\varrho^2}\tag{10}\]
in demselben Sinne zur neunten Stufe gehört. Endlich geben
\[\sqrt[8]{\lambda},\quad \sqrt[8]{1-\lambda}\tag{11}\]
ein volles Modulsystem für eine ausgezeichnete \(\Gamma_{384}\) der Stufe 16, die durch die Congruenzen
\NFolio{I}{679}\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 8\\ 8, & 13\end{pmatrix},\quad \begin{pmatrix}9, & 0\\ 0, & 9\end{pmatrix},\quad \begin{pmatrix}13, & 8\\ 8, & 5\end{pmatrix}, \Mod{16}\]
definiert ist. Man entnimmt alle diese Angaben ohne besondere Mühe aus den bezüglichen Entwicklungen des \Go{de-1-3-5-s3}{§ 3}\Fn{Für die in diesem Paragraphen zur Betrachtung gekommenen Stufen findet man eine Reihe von Resolventen in Hrn. \Name{Gierster}'s Arbeit: \emph{Notiz über Modulargleichungen bei zusammengesetztem Transformationsgrad}, Math. Annalen Bd. 14 (1878).}.

\SecHead{\SecMark{1-3-5-s8}{§ 8. Aufstellung einiger Congruenzgruppen sechster Stufe}}{§ 8.}{Aufstellung einiger Congruenzgruppen sechster Stufe\Fn{Für die den Abschluss des gegenwärtigen Kapitels bildenden Paragraphen vergleiche man die Arbeit des \Sp{Herausgebers}: \emph{Die Congruenzgruppen sechster Stufe}, Math. Ann. Bd. 29 (1886), sowie namentlich die dort beigegebene Figurentafel. Übrigens wurde die hier zur Darstellung kommende Behandlung der sechsten Stufe erst neuerdings vom \Sp{Herausgeber} durchgeführt.}.}
Nachdem wir bereits im Voraufgehenden mehrfach die sechste Stufe gestreift haben, schreiten wir jetzt zu einer mehr systematischen Betrachtung derselben und wollen zu dem Ende vorab einige wichtige Congruenzgruppen sechster Stufe namhaft machen. Wir gehen zuvörderst auf die beiden soeben schon betrachteten \(\Gamma_{18}\) und \(\Gamma_{24}\) zurück, die, modulo 6 reduciert, zwei Gruppen vierter bez. dritter Ordnung liefern, welche wir kurz \(g_4\) und \(g_3\) nennen wollen. Dieselben umfassen bez. die Substitutionen:
\[\left.\begin{aligned}g_4&:\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 2\\ 2, & 5\end{pmatrix},\quad \begin{pmatrix}1, & 4\\ 4, & 5\end{pmatrix},\quad \begin{pmatrix}3, & 2\\ 4, & 3\end{pmatrix}\\ g_3&:\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 3\\ 3, & 4\end{pmatrix},\quad \begin{pmatrix}2, & 3\\ 3, & 5\end{pmatrix}\end{aligned}\right\}, \Mod{6}.\tag{1}\]

Demnächst ziehen wir die Substitution \(S\) heran und legen zur Untersuchung derselben das in \Go{de-fig-1-084}{Fig. 84}, \Go{de-f-I-365}{p. 365} gegebene Polygon \(F_{72}\) der \(\Gamma_{72}\) heran. \(S\) bedeutet eine Drehung von \(F_{72}\) um den Mittelpunkt des Sechsecks durch den Winkel \(\frac{\pi}{3}\). Man wolle sich da erinnern, wie sich die auf dem Rande des Sechsecks gelegenen Dreiecksecken zu Punkten \(c\) zusammenlegen (\Go{de-f-I-366}{p. 366}) und wird dann leicht bemerken, dass bei Ausübung von \(S\) unter den zwölf Punkten \(c\) der geschlossenen \(F_{12}\)\Sic{k122} nur der \emph{eine} der Stelle \(\omega=i\infty\) entsprechende Punkt \(c\) fest bleibt. Da \(S\) modulo 6 die Periode 6 hat, so folgt sofort: \emph{Die aus \(S\) zu erzeugende cyclische \(G_6\) ist eine unter zwölf gleichberechtigten Untergruppen der \(G_{72}\).}

In dieser aus \(S\) entspringenden Gruppe \(G_6\) bilden die drei Operationen \NFolio{I}{680}1, \(S^2\), \(S^4\) eine cyclische \(G_3\), bei der ausser dem Mittelpunkte der \Go{de-fig-1-084}{Fig. 84} noch die beiden weiteren Punkte \(c\) in sich übergehen, die sich aus den sechs Ecken des Sechsecks zusammensetzen. Indem also \(G_3\), wie wir kurz sagen, um drei unter den zwölf Punkten \(c\) dreht, wird \(G_3\) eine unter vier gleichberechtigten Untergruppen der \(G_{72}\) sein. \emph{Ihnen entsprechend haben wir vier gleichberechtigte Congruenzgruppen \(\Gamma_{24}\), deren einzelne demgemäss in einer \(\Gamma_4\) relativ ausgezeichnet ist.} Die einzelne dieser \(\Gamma_4\) reduciert sich aber, bezüglich ihrer \(\Gamma_{24}\) genommen, auf eine endliche \(G_6\), deren Typus wir sogleich feststellen wollen.

Zu solchem Ende schneiden wir uns aus \Go{de-fig-1-084}{Fig. 84} ein Polygon \(F_{24}\) für unsere \(\Gamma_{24}\) aus, indem wir vom Mittelpunkt der Figur nach den beiden Ecken \(c_6\) und \(c_7\) zwei geradlinig verlaufende Schnitte führen. Der damit entspringende rautenförmige Dreieckscomplex ist dann dadurch zum Polygon \(F_{24}\) auszugestalten, dass wir einerseits die beiden eben entspringenden Schnittränder, fürs zweite aber die beiden in \Go{de-fig-1-084}{Fig. 84} durch 1 und 6 bezeichneten Sechseckseiten einander zuordnen. Wir sehen sofort: \(\Gamma_{24}\) \emph{ist vom Geschlechte \(p=0\) und also \(G_6\) entweder cyclisch oder diedrisch.} Indem wir aber \(F_{24}\) auf Grund der Kantenzuordnung zur vollständig bedeckten Ebene auseinander biegen, entspringt \Go{de-fig-1-101}{Fig. 101}. Da liefert die in \Go{de-fig-1-084}{Fig. 84} unser \(F_{24}\) vom Mittelpunkt nach \(c_5\) durchziehende Symmetrielinie das mittlere Stück der \Go{de-fig-1-101}{Fig. 101} vertical teilenden Symmetrielinie. Die Fortsetzungen der letzteren Linie nach oben und unten werden alsdann durch diejenigen beiden Paare von Randcurven gebildet, die wir im Polygon \(F_{24}\) soeben einander zuordneten. Mit diesen Angaben wird es leicht gelingen, in die gegenseitige Beziehung unserer beiden Figuren klaren Einblick zu gewinnen. Hier sehen wir nun in \Go{de-fig-1-101}{Fig. 101} die vier Symmetriekreise der Diederteilung (\Go{de-fig-1-012}{Fig. 12}, \Go{de-f-I-70}{p. 70}) direct vor Augen: \emph{Die zur \(\Gamma_{24}\) im obigen Sinne gehörende \(G_6\) ist also eine Diedergruppe}, ein Umstand, den wir baldigst functionentheoretisch zu verwerten haben.

\Figure{1-101}{Fig.~101.}
Merken wir uns sogleich noch, dass wir als Repräsentantensystem \NFolio{I}{681}der zur \(\Gamma_{24}\) gehörenden \(\Gamma_4\) die vier unter (1) gegebenen Operationen der \(g_4\) ansehen können\Fn{Man zeigt nämlich sofort, dass \(\Gamma_{24}\) unter den Operationen der \(g_4\) nur durch die erste in sich transformiert wird.}. Wenn wir also durch \(\Gamma_{24}\), \(\Gamma_{24}'\), \(\Gamma_{24}''\), \(\Gamma_{24}'''\) unsere vier gleichberechtigten Untergruppen bezeichnen, \emph{entspringen sie alle aus der ersten unter ihnen durch die vier Operationen der \(g_4\).}

Indem wir auf die anfänglich aus \(S\) hergestellte \(G_6\) zurückgehen, verfolgen wir nun in ähnlicher Weise deren aus 1, \(S^3\) bestehende Untergruppe \(G_2\). Bei Ausübung von \(S^3\) bleiben aber ausser dem Mittelpunkte in \Go{de-fig-1-084}{Fig. 84} noch die weiteren drei Punkte \(c\) an Ort und Stelle, welche aus den Mittelpunkten der Sechseckseiten hervorgehen. Indem wir also insgesamt vier Fixpunkte haben, \emph{entspringen drei gleichberechtigte \(G_2\) und demnach ebensoviele gleichberechtigte Congruenzgruppen \(\Gamma_{36}\).} Die einzelne \(\Gamma_{36}\) ist bei dieser Sachlage innerhalb einer \(\Gamma_3\) ausgezeichnet, welch' letztere sich bezüglich der \(\Gamma_{36}\) auf eine endliche \(G_{12}\) reduciert. Es liegt uns wieder die Aufgabe ob, die Structur derselben in Erfahrung zu bringen.

Indem wir \Go{de-fig-1-084}{Fig. 84} längs der horizontal durch ihre Mitte ziehenden Symmetrielinie zerschneiden, können wir etwa aus der unteren Hälfte durch geeignete Zusammenordnung der Randlinien ein Polygon \(F_{36}\) für unsere \(\Gamma_{36}\) herstellen. Wir müssen da, wie man durch leichte Betrachtung findet, die rechte Hälfte des eben geführten Schnittes der linken zuordnen, sodann bei den Sechseckseiten 1 und 6 jeweils gleichfalls die eine Hälfte der einzelnen Seite der anderen; endlich aber bleiben noch die beiden verticalen nach rechts und links unser Polygon \(F_{36}\) begrenzenden Geraden einander zuzuordnen. Wir folgern vor allen Dingen wieder: \emph{Unsere \(\Gamma_{36}\) gehört zum Geschlechte \(p=0\), und also ist \(G_{12}\) eine in der Theorie der regulären Körper auftretende Gruppe.}

Die Zusammenlegung des Polygons \(F_{36}\) zur geschlossenen Fläche gestaltet sich hier in besonders übersichtlicher Weise. Indem wir diejenigen Punkte \(c\) der \Go{de-fig-1-084}{Fig. 84}, bei denen die Nummern 1, 2, 5, 6 geschrieben sind, kurz als Punkte 1, 2, 5, 6 benennen, den Mittelpunkt der \Go{de-fig-1-084}{Fig. 84} aber kurz als Punkt 0 bezeichnen, fixiere man die fünf geraden Verbindungslinien der folgenden, jedesmal in eine Klammer neben einander gestellten Punkte: \((0, 1)\), \((0, 6)\), \((5, 6)\), \((6, 1)\), \((1, 2)\). Längs dieser Linien denke man das Polygon \(F_{36}\) eingeknickt, wobei es nun gelingt, ohne weitere Formänderungen aus \(F_{36}\) ein gewöhnliches reguläres Tetraeder herzustellen. Indem wir dasselbe aus seinem Mittelpunkt auf eine concentrische Kugeloberfläche projicieren, diese dann aber stereographisch in geeigneter Weise auf eine Ebene beziehen, \NFolio{I}{682}entspringt \Go{de-fig-1-102}{Fig. 102}. In derselben sehen wir sofort die Symmetriekreise der \emph{Tetraederteilung} vor Augen, \emph{und also ist unsere \(G_{12}\) eine Tetraedergruppe.}

Wir haben solchergestalt zwei interessante Beispiele für unsere allgemeinen Erörterungen über relativ ausgezeichnete Untergruppen vom Geschlechte \(p=0\) erhalten, die wir nun sogleich noch für die functionentheoretische Behandlung der sechsten Stufe specificieren. Merken wir uns vorab noch, \emph{dass die mit \(\Gamma_{36}\) gleichberechtigten Untergruppen aus ihr durch Transformation vermöge der unter \((1)\) gegebenen Operationen der ausgezeichneten \(g_3\) entspringen.}

\Figure{1-102}{Fig.~102.}
\SecHead{\SecMark{1-3-5-s9}{§ 9. Die Congruenzmoduln sechster Stufe y(ω) und x(ω)}}{§ 9.}{Die Congruenzmoduln sechster Stufe \(y(\omega)\) und \(x(\omega)\).}
Die Untergruppen \(\Gamma_{24}\) des vorigen Paragraphen waren vom Geschlechte Null; es gehört also zu der einzelnen unter ihnen, z. B. zu der soeben besonders betrachteten \(\Gamma_{24}\), ein Hauptmodul, den wir wegen seiner durch \Go{de-fig-1-101}{Fig. 101} begründeten Verwandtschaft mit der Diederirrationalität \(\lambda\) durch \(l(\omega)\) bezeichnen. Für die Fixierung von \(l(\omega)\) halten wir an den Vorschriften der \Go{de-fig-1-012}{Fig. 12}, \Go{de-f-I-70}{p. 70} fest, wobei wir dann noch zu bestimmen haben, dass der obere Teil der verticalen Symmetrielinie der \Go{de-fig-1-101}{Fig. 101} die positive reelle \(l\)-Axe sein soll. Gehen \NFolio{I}{683}wir auf dieser Symmetrielinie von oben nach unten, so durchschneidet sie die übrigen Symmetriekreise der \Go{de-fig-1-101}{Fig. 101} der Reihe nach in den Punkten \(l=\infty\), 2, 1, \(\frac{1}{2}\), 0, \(-1\). Indem wir diese Punkte rückwärts im Polygon \(F_{24}\) verfolgen und von da ab in die \(\omega\)-Halbebene zurückverlegen, finden sich als zugehörige Werte von \(\omega\) bez. \(\pm\frac{2}{3}\), \(\pm 1\), \(i\infty\), 0, \(\pm\frac{1}{3}\), \(\pm\frac{1}{2}\).

Unter den 24 mit \(l\) gleichberechtigten Moduln sind sechs lineare Functionen von \(l\), deren Gestalt man auf \Go{de-f-I-15}{p. 15} unten angegeben findet. Diese sechs Substitutionen des \(l\) bilden eine Diedergruppe \(G_6\), und es wird insbesondere den drei unter (1) \Go{de-f-I-679}{p. 679} gegebenen Operationen der ausgezeichneten \(g_3\) die in dieser Diedergruppe enthaltene ausgezeichnete \(G_3\) entsprechen. Thatsächlich wird ja, wie man noch nachträglich bestätigen wolle, unsere \(\Gamma_{24}\) durch die Operationen der \(g_3\) in sich transformiert, und wir finden leicht:
\[l\left(\frac{\omega+3}{3\omega+10}\right)=\frac{l(\omega)-1}{l(\omega)},\quad l\left(\frac{2\omega+3}{3\omega+5}\right)=\frac{1}{1-l(\omega)}.\tag{1}\]
Andrerseits haben wir für die Operation \(S\):
\[l(\omega+1)=\frac{1}{l(\omega)}.\tag{2}\]

Für einige noch durchzuführende Rechnungen setzen wir jetzt an Stelle von \(l(\omega)\) zweckmässig
\[y(\omega)=\frac{1+l(\omega)}{1-l(\omega)}\tag{3}\]
als Hauptmodul der \(\Gamma_{24}\) an. Aus den für \(l\) gemachten Angaben findet sich dann für \(y(\omega)\) ohne weiteres die Werteverteilung:
\[\begin{gathered}y(i\infty)=\infty,\quad y(0)=3,\quad y\left(\pm\frac{1}{2}\right)=0,\\ y(\pm 1)=-3,\quad y\left(\pm\frac{1}{3}\right)=1,\quad y\left(\pm\frac{2}{3}\right)=-1.\end{gathered}\tag{4}\]
Die sechs linearen Substitutionen des \(y\) aber werden:
\[y'=\pm y,\quad y'=\pm\frac{y+3}{y-1},\quad y'=\pm\frac{y-3}{y+1};\]
insbesondere haben wir den Formeln (1) und (2) entsprechend:
\[\begin{gathered}y\left(\frac{\omega+3}{3\omega+10}\right)=\frac{y(\omega)-3}{y(\omega)+1},\quad y\left(\frac{2\omega+3}{3\omega+5}\right)=-\frac{y(\omega)+3}{y(\omega)-1},\\ y(\omega+1)=-y(\omega).\end{gathered}\tag{5}\]

Den Hauptmodul der vorhin besonders betrachteten \(\Gamma_{36}\) benennen wir wegen seiner Verwandtschaft zur Tetraederirrationalität \(\xi\) durch \NFolio{I}{684}\(x(\omega)\) und halten an der üblichen Werteverteilung fest, nach welcher die vier Tetraederecken die Werte \(x=\infty\), 1, \(\varrho\), \(\varrho^2\) bekommen. Indem wir wieder die Schnittpunkte der Symmetriekreise von \Go{de-fig-1-102}{Fig. 102} rückwärts in die \(\omega\)-Halbebene verlegen, findet sich als Werteverteilung für \(x(\omega)\) die folgende:
\[\begin{gathered}x(i\infty)=\infty,\quad x\left(-\frac{1}{2}\right)=\varrho^2,\quad x\left(\frac{1}{2}\right)=\varrho,\quad x\left(\frac{3}{2}\right)=1,\\ x\left(\frac{1}{3}\right)=0,\quad x(0)=-2,\quad x(-1)=-2\varrho,\quad x(1)=-2\varrho^2.\end{gathered}\tag{6}\]
Die zwölf Substitutionen des \(x\) sind nach \Go{de-f-I-615}{p. 615} durch:
\[x'=\varrho^\alpha x,\quad x'=\varrho^\alpha\frac{x+2\varrho^\beta}{x-\varrho^\beta}\]
gegeben, und es liefert uns insbesondere die in (1) \Go{de-f-I-679}{p. 679} geschriebene \(g_4\) die ausgezeichnete Vierergruppe innerhalb der Tetraedergruppe:
\[\begin{gathered}x\left(\frac{\omega+2}{2\omega+5}\right)=\frac{\varrho x(\omega)+2\varrho^2}{x(\omega)-\varrho},\quad x\left(\frac{\omega+4}{4\omega+17}\right)=\frac{\varrho^2x(\omega)+2\varrho}{x(\omega)-\varrho^2},\\ x\left(\frac{3\omega+2}{4\omega+3}\right)=\frac{x(\omega)+2}{x(\omega)-1},\end{gathered}\tag{7}\]
während wir andererseits für \(S\) leicht berechnen:
\[x(\omega+1)=\varrho^2\cdot x(\omega).\tag{8}\]

Auf der geschlossenen Fläche \(F_{72}\) ist \(y\) eine dreiwertige, \(x\) aber eine zweiwertige Function; beide Functionen zusammengenommen werden sonach genügen, den einzelnen Punkt der Fläche zu definieren: \emph{Die beiden Moduln \(x(\omega)\), \(y(\omega)\) bilden ein Galois'sches System für die Hauptcongruenzgruppe sechster Stufe \(\Gamma_{72}\).} Um die zwischen ihnen bestehende Relation in Erfahrung zu bringen, bemerke man, dass \(y^2\) und \(x^3\) zwei auf dem Gesamtpolygon \(F_{72}\) sechswertige Functionen sind, die zufolge (5) und (8) bei Ausübung der Substitution \(S\) unverändert bleiben. Sie sind demnach \emph{ein}wertige Functionen auf dem Polygon \(\Gamma_{12}\)\Sic{k123} der aus \(S\) entspringenden \(G_6\) des Geschlechtes \(p=0\), und also wird z. B. \(y^2\) eine lineare Function von \(x^3\) sein\Fn{Die Wurzel \(\tau\) der von Hrn. \Name{Gierster} l. c. (Math. Ann. Bd. 14) p. 541 unter No. 2 berechneten Resolvente zwölften Grades ist: \[\tau=\frac{36}{y^2-9}=-\frac{36}{x^3+8}.\]}. Setzen wir sogleich hinzu, dass diese lineare Function eine ganze Function ist, da \(y^2\) und \(x^3\) bei \(\omega=i\infty\) zugleich unendlich werden. Man schreibe demnach vorläufig:
\[y^2=ax^3+b\]
und substituiere zur Bestimmung von \(a\) und \(b\) für \(\omega\) in diese Gleichung \NFolio{I}{685}nach einander die beiden Werte 0, \(\frac{1}{2}\). Indem wir für \(x\) und \(y\) die bezüglichen unter (4) und (6) gegebenen Werte eintragen, kommen zwei lineare Gleichungen für \(a\) und \(b\), aus denen wir \(a=-b=-1\) berechnen. \emph{Die zwischen \(x\) und \(y\) bestehende Relation ist also:}
\[x^3+y^2=1. \tag{9}\]

Als mit \(y\) gleichberechtigte Moduln haben wir nach den Mitteilungen des vorigen Paragraphen die folgenden:
\[y_1(\omega)=y\left(\frac{\omega+2}{2\omega+5}\right), \quad y_2(\omega)=y\left(\frac{\omega+4}{4\omega+17}\right), \quad y_3(\omega)=y\left(\frac{3\omega+2}{4\omega+3}\right).\]
Dieselben werden im Modulsystem der \(x\), \(y\) rationale Functionen sein, und wir nehmen uns vor, die Gestalt dieser Functionen \(y_i=R_i(x,y)\) in Erfahrung zu bringen. Da unabhängig von \(\omega\) stets \(y^2=1-x^3\) ist, so folgt aus Formel (7) für \(y_1\) zunächst
\[{y_1}^2=1-\left(\frac{\varrho x+2\varrho^2}{x-\varrho}\right)^3=\frac{-9(x^2\varrho+x\varrho^2+1)}{(x-\varrho)^3}.\]
Hier muss es nun möglich sein, die rechte Seite mit Hülfe von \(y\) derart umzugestalten, dass das Quadrat einer rationalen Function von \(x\) und \(y\) dasteht. Thatsächlich folgt durch Erweiterung mit \((x-\varrho)\) nach elementarer Zwischenrechnung:
\[{y_1}^2=\frac{9(1-x^3)}{(\varrho^2x-1)^4}=\left\{\frac{3y}{(\varrho^2x-1)^2}\right\}^2.\]
Beim Ausziehen der Quadratwurzel setzen wir behufs Bestimmung des Vorzeichens etwa den Specialwert \(\omega=-1\) ein und finden:
\[y_1=-\frac{3y}{(\varrho^2x-1)^2}.\]
Indem wir auch noch die beiden andern Formeln (7) verwerten, \emph{findet sich insgesamt für die Moduln \(y_1\), \(y_2\), \(y_3\) die Darstellung:}
\[y_1=\frac{-3y}{(\varrho^2x-1)^2}, \quad y_2=\frac{-3y}{(\varrho x-1)^2}, \quad y_3=\frac{-3y}{(x-1)^2}. \tag{10}\]

Wiederum in völlig analoger Weise erledigt sich \(x\). Da haben wir für die drei gleichberechtigten \(\Gamma_{36}\) als Hauptmoduln neben \(x\):
\[x_1(\omega)=x\left(\frac{\omega+3}{3\omega+10}\right), \quad x_2(\omega)=\left(\frac{2\omega+3}{3\omega+5}\right),\text{\Sic{k124}}\]
deren Ausdrücke in \(x\), \(y\) wir von den Formeln (5) aus leicht berechnen. In der That ist z. B.
\[{x_1}^3=1-\left(\frac{y-3}{y+1}\right)^2=\frac{8(y-1)}{(y+1)^2}.\]
Hier folgt durch Erweiterung mit \((y+1)\):
\NFolio{I}{686}\[{x_1}^3=\frac{8(y^2-1)}{(y+1)^3}=\left(\frac{-2x}{y+1}\right)^3,\]
wo wir nun beim Ausziehen der dritten Wurzel die vortretende Einheitswurzel durch den Specialwert \(\omega=-4\) bestimmen. \emph{Wir finden auf solche Weise für die Moduln \(x_1\), \(x_2\) die Darstellungen in \(x\), \(y\):}
\[x_1=\frac{-2x}{y+1}, \quad x_2=\frac{2x}{y-1}. \tag{11}\]

Wir werden diese Formeln sogleich zu einer weiteren Anwendung benutzen.

\SecHead{\SecMark{1-3-5-s10}{§ 10. Die 72 Transformationen der C₃ in sich. Geometrische Sätze}}{§ 10.}{Die 72 Transformationen der \(C_3\) in sich. Geometrische Sätze.}
Vermöge des Modulsystems \(x\), \(y\) haben wir im vorigen Paragraphen das Polygon \(F_{72}\) eindeutig auf die durch
\[y^2=-x^3+1 \tag{1}\]
dargestellte ebene Curve dritter Ordnung bezogen. Indem wir Gleichung (1) mit der allgemeinen Gleichung (1) \Go{de-f-I-539}{p. 539} vergleichen, sehen wir, dass für unser algebraisches Gebilde des Geschlechtes 1 die rationale Invariante \(g_2\) verschwindet. Wir haben es also hier mit dem \emph{äquianharmonischen} Falle eines elliptischen Gebildes zu thun (cf. \Go{de-f-I-13}{p. 13} oben). Der \(G_{72}\) entsprechend wird unsere \(C_3\) \emph{eine Gruppe von 72 eindeutigen Transformationen} in sich zulassen, als deren Erzeugende wir
\[\begin{aligned} S&: & x'&=\varrho^2x, & y'&=-y, \\ T&: & x'&=\frac{2x+2y-1}{2x-y+1}, & y'&=\frac{3(x-1)^2+3y}{(x-1)^2-3y} \end{aligned}\text{\Sic{k125}} \tag{2}\]
berechnen\Fn{Die beiden letzteren Formeln stellt man sofort durch Combination von \(\begin{pmatrix} 3, & 2 \\ 4, & 3 \end{pmatrix}\) und \(\begin{pmatrix} 2, & 3 \\ 3, & 5 \end{pmatrix}\) unter nachheriger Anwendung von \(S^3\) her; die Wirkung letzterer Substitutionen aber auf \(x\) und \(y\) ist im vorigen Paragraphen angegeben.}.

Hier tritt nun die Frage ein, wie viele unter diesen 72 Transformationen in einfachster Weise Collineationen sind, und wir teilen in diesem Betracht vorerst den Satz mit, dass eine elliptische \(C_3\) im äquianharmonischen Falle insgesamt 54 Collineationen in sich gestattet. Im allgemeinen Falle haben wir deren freilich nur 18; hier aber tritt zu der sogemeinten \(G_{18}\) als neue Collineation noch die Operation \(x'=\varrho x\) der Periode drei, woraus die \(G_{54}\) entspringt.

Bilden wir uns sogleich die transcendente Darstellung dieser Collineationsgruppen vermöge des zu unserem elliptischen Gebilde gehörenden Integrals erster Gattung \(u\). Schon wiederholt bemerkten wir, dass dieses Integral nichts anderes als die \(s\)-Function ist, in \NFolio{I}{687}deren Ebene \Go{de-fig-1-084}{Fig. 84}, \Go{de-f-I-365}{p. 365} wir unser Polygon \(F_{72}\) einlagerten. Dieses Sechseck müssen wir sonach durch erlaubte Abänderung in das bezügliche Periodenparallelogramm umwandeln können, was man in der That aufs leichteste ausführen wird. Insbesondere kann man solches in der Weise thun, dass den Erzeugenden \(S\) und \(T\) die Substitutionen:
\[S:\ u'=-\varrho^2u, \quad T:\ u'=-u+\frac{\omega_1+\omega_2}{6} \tag{3}\]
von \(u\) entsprechen, unter \(\omega_1\), \(\omega_2\) die Perioden unseres elliptischen Gebildes verstanden. Unter Gebrauch der damit in Vorbereitung gebrachten Bezeichnungsweise stellt sich die im allgemeinen Falle für eine ebene elliptische \(C_3\) existierende Collineationsgruppe transcendent in der Form:
\[u'=\pm u+\frac{\alpha\omega_1+\beta\omega_2}{3} \tag{4}\]
dar, womit im äquianharmonischen Falle noch \(u'=\varrho u\) zu combinieren ist\Fn{Man vergl. hier überall die Abhandlung von \Name{Klein}, \emph{Über die elliptischen Normalcurven der \(n^{\text{ten}}\) Ordnung u. s. w.}, Abh. der Math.-phys. Classe der Kgl. Sächs. Gesellsch. der Wissenschaften, Bd. 13, insbesondere p. 357; wir kommen auf diese Theorie später noch zurück.}.

Indem wir zu unserer speciellen \(C_3\) und zu ihrer \(G_{72}\) zurückkehren, wird die letztere Gruppe mit der jetzt wiederholt genannten Collineationsgruppe \(G_{54}\) höchstens eine Untergruppe \(G_{18}\) gemein haben. In der That aber findet man der Operation \(\begin{pmatrix} 1, & 3 \\ 3, & 10 \end{pmatrix}\) der Periode drei entsprechend:
\[x':y':1=-2x:(y-3):(y+1), \tag{5}\]
\emph{woraus denn durch Combination mit der unter \((2)\) für \(S\) angegebenen Collineation wirklich eine in der \(G_{72}\) enthaltene \(G_{18}\) von Collineationen der \(C_3\) in sich entspringt.} Nebenher führen wir noch an, dass diese \(G_{18}\) keineswegs die auch im allgemeinen Falle für eine \(C_3\) existierende Collineationsgruppe ist, dass unsere \(G_{18}\) vielmehr mit dieser letztgemeinten Gruppe nur eine diedrische \(G_6\) gemeinsam hat.

Wir bringen hier endlich noch eine interessante Anwendung derjenigen Sätze, welche die Theorie der elliptischen Functionen für die Betrachtung der ebenen Curven dritter Ordnung geliefert hat; es handelt sich dabei in erster Linie um Tangentenconstructionen an der \(C_3\)\Fn{Vergl. die von \Name{Lindemann} bearbeiteten Vorlesungen von \Name{Clebsch} über Geometrie (Leipzig, 1876) p. 602 u. f.}, ohne dass wir indessen bei der elementaren Ableitung unserer mitzuteilenden Sätze ausführlich verweilen. Wir wollen die Lagerungsverhältnisse \NFolio{I}{688}derjenigen Punkte unserer \(C_3\) charakterisieren, welche den Ecken \(a\), \(b\), \(c\) der Dreiecke des Polygons \(F_{72}\) entsprechen und stellen in diesem Betracht vorab den Satz auf, der unmittelbar aus der Gestalt des Polygons folgt: \(J\), als rationale Function auf der \(C_3\) gedeutet, nimmt den einzelnen complexen Wert in 72, im allgemeinen getrennt liegenden Punkten an; \emph{nur für \(J=1\) fallen diese Punkte zu Paaren in die 36 Punkte \(a\) zusammen, für \(J=0\) zu dreien in die 24 Punkte \(b\), für \(J=\infty\) zu je sechs in die zwölf Punkte \(c\).} Um mit diesen letzteren zwölf Punkten \(c\) zu beginnen, so besitzen, wie man leicht findet, drei unter ihnen die Argumente \(u=0\), \(\frac{\omega_1+\omega_2}{3}\), \(\frac{2\omega_1+2\omega_2}{3}\). Nach bekannten Sätzen haben wir also in ihnen \emph{Wendepunkte} der \(C_3\) (1), und zwar sind dies die drei reellen Wendepunkte derselben, für welche die Wendetangenten durch die beiden Linien \(y\pm 1=0\) und die unendlich ferne Gerade der \(xy\)-Ebene geliefert werden.

Von einem Wendepunkte aus kann man noch drei von der Wendetangente verschiedene Tangenten an die \(C_3\) legen. Führen wir das von unseren drei reellen Wendepunkten aus, so entspringen neun fernere Punkte in den Berührungspunkten dieser Tangenten; \emph{es sind damit die neun noch fehlenden Punkte \(c\) auf unserer \(C_3\) markiert.}

Von jedem der eben gewonnenen neun Punkte lassen sich vier Tangenten an die \(C_3\) legen, die Tangente in dem betreffenden Punkte selbst nicht mitgezählt. \emph{In den 36 dabei entspringenden Berührungspunkten besitzen wir die 36 Punkte \(a\) der \(C_3\).}

Endlich besitzen wir in den sechs imaginären Wendepunkten 6 unter den 24 Punkten \(b\) der \(C_3\). \emph{Die Berührungspunkte der \(3\cdot 6\) von ihnen aus noch möglichen Tangenten liefern den Rest der Punkte \(b\).}

\SecHead{\SecMark{1-3-5-s11}{§ 11. Die Moduln √[3]λ(λ-1), √ξ³-1. Die ausgezeichnete Γ₆}}{§ 11.}{Die Moduln \(\sqrt[3]{\lambda(\lambda-1)}\), \(\sqrt{\xi^3-1}\). Die ausgezeichnete \(\Gamma_6\).}
Der Vollständigkeit halber fügen wir hier noch einige kurze Entwicklungen an, welche erstlich die Darstellung der Moduln sechster Stufe \(\sqrt[3]{\lambda(\lambda-1)}\), \(\sqrt{\xi^3-1}\) im vollen Modulsystem \(x\), \(y\) bezwecken, fürs zweite aber eine bislang noch nicht explicite genannte ausgezeichnete Congruenzgruppe vom Index 6 berücksichtigen sollen.

Wir knüpfen an den Umstand, dass die zum Modul \(x(\omega)\) gehörende \(\Gamma_{36}\) Untergruppe der Hauptcongruenzgruppe \(\Gamma_{12}\) dritter Stufe ist, woraus wir umgekehrt entnehmen, dass \(\xi\) eine rationale Function dritten Grades von \(x\) ist: \(\xi=R(x)\). Aber bei \(\omega=i\infty\) werden \(\xi\) und \(x\) in gleichem Grade unendlich, so dass offenbar die im Zähler von \(R\) stehende ganze Function von \(x\) auf den dritten, die im Nenner stehende aber bis auf den zweiten Grad steigen wird. Sonach ist auch \NFolio{I}{689}noch \(\frac{\xi}{x}\) vom dritten Grade in \(x\), und da dieser Quotient sich gegenüber der Substitution \(S\) invariant verhält, so muss er linear in \(x^3\) sein. So haben wir den Ansatz
\[\xi=\frac{ax^3+b}{x^2}.\]
Hier tragen wir die Specialwerte \(\omega=0\), \(\frac{1}{2}\) ein und finden auf solche Weise zwei Gleichungen für \(a\) und \(b\), die zur Bestimmung dieser Coefficienten ausreichen. Eine ganz ähnliche Behandlung gestattet \(\lambda\), und wir finden solcherart für \(\lambda\) und \(\xi\):
\[\lambda=\frac{(3-y)^3(1+y)}{16y^3}, \quad \xi=\frac{x^3-4}{-3x^2}. \tag{1}\]

Von hier aus schliessen wir nun in folgender Weise weiter: Der Modul \(\sqrt[3]{\lambda(\lambda-1)}\) bleibt bei der zu \(x\) gehörenden \(\Gamma_{36}\) invariant, \(\sqrt{\xi^3-1}\) desgleichen bei der zu \(y\) gehörenden \(\Gamma_{24}\). Indem wir also aus (1) den rationalen Ausdruck für \(\lambda(\lambda-1)\) berechnen und an Stelle von \(y\) den Modul \(x\) einführen, muss die dritte Potenz einer rationalen Function von \(x\) entspringen. In gleicher Weise wird sich für \((\xi^3-1)\) das Quadrat einer rationalen Function von \(y\) zeigen. Die Rechnung bestätigt das wirklich, indem sie nämlich auf die nachfolgenden Darstellungen der beiden in Rede stehenden Functionen führt:
\[\sqrt[3]{\lambda(\lambda-1)}=\frac{x(8+x^3)}{2^{\frac{8}{3}}(1-x^3)}, \quad \sqrt{\xi^3-1}=\frac{(y^2-9)y}{3^{\frac{3}{2}}(y^2-1)}. \tag{2}\]

Die noch zu besprechende \(\Gamma_6\) gewinnen wir sehr leicht von \(\sqrt[6]{\Delta}\) aus. Wir sahen schon früher, dass diese Modulform \((-2)^{\text{ter}}\) Dimension zu einer ausgezeichneten homogenen Untergruppe sechster Stufe vom Index 6 gehört. Aber infolge der geraden Dimension von \(\sqrt[6]{\Delta}\) in \(\omega_1\), \(\omega_2\) wird in dieser Untergruppe sicher auch die Operation \(T^2\) enthalten sein, \emph{so dass ihr beim Fortgang zu den nicht-homogenen Substitutionen eine ausgezeichnete nicht-homogene \(\Gamma_6\) der sechsten Stufe entspricht.} Dieses ist die Gruppe, welche wir hier noch erwähnen mussten. Auf Grund von (14) und (17) \Go{de-f-I-627}{p. 627} werden ihre Substitutionen durch die Congruenzen \(\alpha\beta+\gamma\delta\equiv 0, \Mod{3}\), \(\alpha\beta+\beta\gamma+\gamma\delta\equiv 0, \Mod{2}\) charakterisiert sein, die sich übrigens mod. 6 genommen in die eine zusammenziehen lassen:
\[\alpha\beta+3\beta\gamma+\gamma\delta\equiv 0, \Mod{6}. \tag{3}\]
Nebenher bemerken wir, dass sich die \(\Gamma_6\), modulo 6 genommen, auf eine ausgezeichnete \(G_{12}\) reduciert, welche den in der Note \Go{de-f-I-476}{p. 476} erwähnten Typus zeigt. Die zu Anfang in \Go{de-1-3-5-s8}{§ 8}, \Go{de-f-I-679}{p. 679} aufgestellten \(g_4\) und \(g_3\) sind Untergruppen der hier in Rede stehenden \(G_{12}\).

\NFolio{I}{690}Ein Galois'sches Modulsystem für unsere \(\Gamma_6\) verschaffen wir uns aufs leichteste. Mit \(\sqrt[6]{\Delta}\) werden zur \(\Gamma_6\) offenbar auch die beiden Grössen:
\[\sqrt{J-1}=\frac{3\sqrt{3}\,g_3}{\sqrt{\Delta}}, \quad \sqrt[3]{J}=\frac{g_2}{\sqrt[3]{\Delta}} \tag{4}\]
gehören, deren erste auf dem Polygon \(F_6\) der \(\Gamma_6\) dreiwertig, deren andere zweiwertig ist. \emph{Zusammengenommen bilden sie also gerade das gesuchte Modulsystem und erscheinen an einander gebunden durch die Relation des Geschlechtes \(p=1\):}
\[(\sqrt{J-1})^2=(\sqrt[3]{J})^3-1. \tag{5}\]

Von hier aus gewinnen wir eine sehr elegante Darstellung für das Integral erster Gattung sechster Stufe. Wir schreiben dasselbe unter Aufnahme eines numerischen Factors \(\varkappa\) im Anschluss an (5):
\[u=\varkappa\int\frac{d\sqrt[3]{J}}{\sqrt{J-1}}=\frac{\varkappa i}{3}\int\frac{dJ}{J^{\frac{2}{3}}\sqrt{1-J}}.\]
Nun aber entspringt durch Ausziehen der 6\textsuperscript{ten} Wurzel aus der dritten Relation (5) \Go{de-f-I-118}{p. 118} nach leichter Umgestaltung:
\[\sqrt[6]{\Delta}(\omega_1d\omega_2-\omega_2d\omega_1)=\frac{\pi}{\sqrt{3}}\frac{dJ}{J^{\frac{2}{3}}\sqrt{1-J}}.\]
Setzen wir also \(\varkappa=-\pi i\sqrt{3}\), \emph{so gelangen wir für \(u\) zur Darstellung}
\[u=\int\sqrt[6]{\Delta}(\omega_1d\omega_2-\omega_2d\omega_2),\text{\Sic{k126}} \tag{6}\]
womit sich umgekehrt \(\sqrt[6]{\Delta}\) als eindeutige Modulform sechster Stufe direct in der Gestalt:
\[\sqrt[6]{\Delta}=\frac{du}{\omega_1d\omega_2-\omega_2d\omega_1} \tag{7}\]
darstellt. Auf Formel (6) werden wir noch gelegentlich zurückkommen müssen.

Dass wir übrigens für die ausgezeichneten Untergruppen \(\Gamma_{18}\), \(\Gamma_{24}\), \(\Gamma_{72}\) als zugehörige Integrale erster Gattung bis auf numerische Factoren gerade wieder die in (6) gegebene Function \(u\) gewinnen (was wir schon gelegentlich bemerkten), lässt sich nun hinterher leicht auch direct bestätigen. Erstlich nämlich kommt unter Gebrauch der Formeln (5) \Go{de-f-I-15}{p. 15} und (1) \Go{de-f-I-104}{p. 104} vermöge einer elementaren Zwischenrechnung die Identität:
\[\int\frac{d\sqrt[3]{J}}{\sqrt{J-1}}=\frac{-2}{\sqrt[6]{108}}\int\frac{d\lambda}{\sqrt[3]{\lambda^2(1-\lambda)^2}}=2\int\frac{d\xi}{\sqrt{\xi^3-1}},\]
wo wir nun rechts thatsächlich die zur \(\Gamma_{18}\) bez. \(\Gamma_{24}\) gehörenden Integrale \NFolio{I}{691}haben. Endlich stellt man unter Gebrauch der Formeln (1) und (2) von hier aus mühelos die Gleichung her:
\[\int\frac{d\sqrt[3]{J}}{\sqrt{J-1}}=2\sqrt{3}\int\frac{dx}{y},\text{\Sic{k355}}\]
wo nun rechter Hand wirklich das zur \(\Gamma_{72}\) gehörende Integral erster Gattung steht.

Zum Schluss möge noch bemerkt sein, dass die hier gegebene Behandlung der Hauptcongruenzgruppe sechster Stufe \(\Gamma_{72}\) auch für die übrigen in der Modulgruppe enthaltenen ausgezeichneten Untergruppen des Geschlechts \(p=1\) Anwendung gestatten\Sic{k127}. Inzwischen würde es zu weit führen, wenn wir auf dieselben hier noch ausführlich eingehen wollten\Fn{Man vergl. in diesem Betracht die Arbeit des \Sp{Herausgebers}: \emph{Über die ausgezeichneten Untergruppen vom Geschlechte \(p=1\), welche in der Gruppe der linearen \(\omega\)-Substitutionen enthalten sind,} Math. Ann. Bd. 30 (1887).}.

\clearpage
\UnitStart{1-3-6}{3}{III, 6. Die Modulsysteme zα und Aγ der siebenten Stufe}{4}
\NFolio{I}{692}\ChapNo{Sechstes Kapitel.}\ChapTitle{Die Modulsysteme \(z_\alpha\) und \(\mathsf{A}_\gamma\) der siebenten Stufe\Fn{Inhaltlich ist dieses und das folgende Kapitel zumeist eine Reproduction der oft genannten Abhandlung von \Name{Klein}: \emph{Über Transformation siebenter Ordnung der elliptischen Functionen,} Math. Ann. Bd. 14 (1878). Die über die Curve sechster Ordnung der \(\mathsf{A}_\gamma\) gegebenen Entwicklungen wurden von Hrn. \Name{Klein} in der Arbeit \emph{„Über Auflösung gewisser Gleichungen vom \(7^{\text{ten}}\) und \(8^{\text{ten}}\) Grade“,} Math. Ann. Bd. 15 (1879) hinzugefügt. Die formentheoretische Durchbildung ist überall erst vom \Sp{Herausgeber} gemacht worden.}.}
Um unseren \Go{de-f-I-609}{p. 609} aufgestellten Plan der Untersuchung völlig zu erschöpfen, bleibt uns jetzt noch übrig, die zur Hauptcongruenzgruppe siebenter Stufe \(\Gamma_{168}\) gehörenden Modulfunctionen ausführlich zu betrachten. Diese \(\Gamma_{168}\) ist vom Geschlechte \(p=3\), und zwar gehört sie, wie wir wissen, zum allgemeinen (nicht hyperelliptischen) Falle, so dass wir von drei linear-unabhängigen Functionen \(\varphi\) aus ein zur \(\Gamma_{168}\) gehörendes volles Modulsystem gewinnen. Wir werden diese Functionen \(\varphi\) sogleich in zweckmässiger Weise zu drei Modulformen siebenter Stufe \(z_\alpha\) ausgestalten und gewinnen in ihnen ein Grössensystem, dessen nähere Untersuchung zu den interessantesten Entwicklungen gehört, denen wir hier überhaupt begegnen. Von diesen Modulformen \(z_\alpha\) aus definieren wir alsdann ein neues System von Moduln siebenter Stufe \(\mathsf{A}_\gamma\), dessen nähere Betrachtung das gegenwärtige Kapitel abschliesst. Wie sich das Galois'sche Problem 168\textsuperscript{ten} Grades auf Grund dieser verschiedenen Modulformen darstellt, und welche Gestalt die niederen Resolventen dieses Problems besitzen, wird Gegenstand der Untersuchung für das nächste Kapitel sein.

\SecHead{\SecMark{1-3-6-s1}{§ 1. Einführung der Modulformen zα und der Curve C₄}}{§ 1.}{Einführung der Modulformen \(z_\alpha\) und der Curve \(C_4\).}
Sind \(j_1\), \(j_2\), \(j_4\) drei zur \(\Gamma_{168}\) gehörende linear-unabhängige Integrale erster Gattung\Fn{Es ist zweckmässig, als untere Indices der \(j\) die 3 quadratischen Reste von 7 zu gebrauchen.}, so wollen wir die Differentiale \(dj_\alpha\) derselben durch das gegenüber allen homogenen Modulsubstitutionen invariante Differential \((\omega_1d\omega_2-\omega_2d\omega_1)=-{\omega_2}^2d\omega\) dividieren, um uns auf diesem Wege die drei \emph{Modulformen siebenter Stufe} \((-2^{\text{ter}})\) \emph{Dimension:}
\NFolio{I}{693}\[z_\alpha(\omega_1, \omega_2)=\frac{dj_\alpha}{\omega_1d\omega_2-\omega_2d\omega_1} \tag{1}\]
zu verschaffen. Statt derselben könnten wir natürlich auch jedes linear-unabhängige System dreier linearer homogener Verbindungen der \(z_\alpha\) zu Grunde legen, und es wird bald unsere Aufgabe sein, aus der Gesamtheit dieser Systeme ein besonderes auszuwählen.

Eine ganze Reihe von Sätzen betreffs unserer Formen (1) gehen aus den bezüglichen allgemeinen Erörterungen des dritten Kapitels (\Go{de-f-I-604}{p. 604} u. f.) ohne weiteres hervor. Vor allem werden wir sagen: \emph{Der Quotient}
\[\frac{\alpha_1z_1+\alpha_2z_2+\alpha_4z_4}{\beta_1z_1+\beta_2z_2+\beta_4z_4} \tag{2}\]
\emph{irgend zweier linearen Verbindungen unserer Moduln ist, wofern er nicht überhaupt constant ist, entweder eine vierwertige oder eine dreiwertige Function auf der Fläche \(F_{168}\)}, letzteres in dem Falle, dass unter den vier beweglichen Nullpunkten des Zählers von (2) ein einzelner mit einem der vier beweglichen Nullpunkte des Nenners coincidiert. Wir werden uns aber hier sogleich auf einen noch allgemeineren Standpunkt stellen und nach den Null- und Unstetigkeitspunkten der \emph{Formen} \(z_\alpha\) im Polygon \(F_{168}\) fragen\Fn{Wir halten hierbei, wie überhaupt stets beim Gebrauch der Modulformen, an der Vorstellung der \(\omega_1\), \(\omega_2\) als durchaus stetiger, und also überall endlicher, niemals zugleich verschwindender Variabelen fest, deren Quotient \(\omega\) auf die Halbebene bez. auf das Polygon \(F_{168}\) eingeschränkt ist; den Rechnungen des Textes liegen im übrigen die allgemeinen Erörterungen \Go{de-f-I-586}{p. 586} u. f. zu Grunde.}. Wir schreiben zu dem Ende Formel (1) in die Gestalt um
\[z_\alpha=-\frac{dj_\alpha}{dJ}\cdot\frac{dJ}{{\omega_2}^2d\omega},\]
woraus unter Benutzung von (3) \Go{de-f-I-118}{p. 118} für unsere Formen \(z_\alpha\) die Darstellung:
\[z_\alpha=-\frac{dj_\alpha}{dJ}\cdot\frac{9{g_2}^2g_3}{\pi i\Delta} \tag{3}\]
entspringt. Nun wird auf der \(F_{168}\) in einem Punkte \(a\) der erste Factor rechter Hand einfach unendlich, aber in demselben Grade verschwindet dortselbst \(g_3\) bei endlichen \(g_2\) und \(\Delta\) (cf. \Go{de-f-I-128}{p. 128}), so dass \(z_\alpha\) selbst endlich bleibt. In gleicher Weise zeigt sich, dass auch in den Punkten \(b\) die Formen \(z_\alpha\) endlich und von Null verschieden sind. In einem Punkte \(c\) ist \(\frac{dj_\alpha}{dJ}\) im Grade 8 Null\Fn{Hier ist in erster Annäherung \((j-j_0)=cJ^{-\frac{1}{7}}\), woraus man die im Text gemachte Angabe sofort bestätigt.}, während auf der \(F_{168}\) gemessen \NFolio{I}{694}\(\Delta\) im Grade sieben verschwindet und \(g_2\), \(g_3\) endlich bleiben. Fassen wir also zusammen: \emph{Ausser den vier beweglichen Nullpunkten des einzelnen \(z_\alpha\) verschwindet dasselbe in jedem Punkte \(c\) der \(F_{168}\) einfach und ist übrigens auf der \(F_{168}\) endlich und von Null verschieden}\Fn{Diese Angaben gelten, strenge genommen, nicht von \(z_\alpha\), sondern nur erst von der eindeutigen Function \({\omega_2}^2z_\alpha\) von \(\omega\) allein. Man wolle z. B. bemerken, dass man gemäss unserer Vorschrift zum Punkte \(\omega=i\infty\) nur dadurch gelangen kann, dass man \(\omega_2\) zu Null werden lässt. Aber von diesem Verschwinden des \(\omega_2\) ist bei den Angaben des Textes nicht weiter Notiz genommen, und zwar deshalb, weil es gleichmässig für alle Modulformen derselben Dimension in der nämlichen Weise eintritt. --- Noch directer lässt sich der in Rede stehende Einwurf durch eine entsprechend modificierte Festsetzung über die Veränderlichkeit der \(\omega_1\), \(\omega_2\) zur Erledigung bringen. Halten wir nämlich im übrigen an unseren bezüglichen eben geschehenen Angaben fest, nur dass (in Anlehnung an \Go{de-f-I-55}{p. 55}) der Punkt \(\omega=i\infty\) dadurch erreicht wird, dass wir \(\omega_1\) in \(i\log 1728J\), \(\omega_2\) aber in \(2\pi\) überführen (was dann für die rationalen reellen Punkte \(\omega\) eine entsprechende Festsetzung nach sich zieht), so werden ersichtlich die Angaben des Textes ohne weiteren Zusatz gelten.}.

Bei der Ausübung homogener Modulsubstitutionen erfahren unsere \(z_\alpha\) notwendig insgesamt 168 verschiedene ternäre Substitutionen:
\[\begin{aligned} z_1'&=a_{11}z_1+a_{12}z_2+a_{14}z_4, \\ z_2'&=a_{21}z_1+a_{22}z_2+a_{24}z_4, \\ z_4'&=a_{41}z_1+a_{42}z_2+a_{44}z_4, \end{aligned} \tag{4}\]
welche eine mit der nicht-homogenen \(G_{168}\) \emph{holoedrisch} isomorphe ternäre Gruppe ergeben. Hierbei zeigt sich ein wichtiger Unterschied zwischen dem System \(z_1\), \(z_2\), \(z_4\) und z. B. dem Modulsystem fünfter Stufe \(\zeta_1\), \(\zeta_2\); es bildete nämlich das letztere eine homogene \(G_{120}\), welche zur nicht-homogenen Ikosaedergruppe nur erst \emph{hemiedrisch} isomorph war. --- Nun sogleich die ferneren Resultate: Die ternäre \(G_{168}\) lässt sich aus den beiden besonderen Operationen erzeugen, die den Modulsubstitutionen \(S\) und \(T\) entsprechen. Diese beiden ternären Operationen müssen offenbar die Perioden sieben bez. zwei haben, und deshalb werden ihre bezüglichen Substitutionsdeterminanten \(|a_{ik}|\) eine siebente resp. zweite Einheitswurzel sein. Seien diese Einheitswurzeln \(e^{\frac{2\pi i\alpha}{7}}\) und \(e^{\pi i\beta}\), so ist die Determinante der ternären Substitution \(ST\) offenbar \(e^{\frac{(2\alpha+7\beta)\pi i}{7}}\). Aber \(ST\) ist von der Periode drei und also die letztgeschriebene Einheitswurzel eine dritte. Die beiden Zahlen \(\alpha\), \(\beta\) genügen demnach der Congruenz
\[6\alpha+21\beta\equiv 0, \Mod{14},\]
woraus man ohne weiteres \(\alpha\equiv 0, \Mod{7}\), \(\beta\equiv 0, \Mod{2}\) schliesst. Daher der Satz: \emph{Die 168 ternären Substitutionen \((4)\) sind ausnahmslos solche von der Determinante 1.}

\NFolio{I}{695}Alle Modulfunctionen siebenter Stufe sind homogene rationale Functionen nullter Dimension der drei Grössen \(z_1\), \(z_2\), \(z_4\). Diese drei Grössen aber sind an einander geknüpft durch \emph{eine homogene biquadratische Relation}, die wir durch
\[f(z_1, z_2, z_4)=0 \tag{5}\]
gegeben denken. Es ist die wichtigste Eigenschaft dieser Relation, \emph{dass ihre linke Seite durch die 168 verschiedenen ternären Substitutionen \((4)\) in sich transformiert wird.} Indem wir die \(z_\alpha\) als homogene Coordinaten einer Ebene deuten, stellt uns Gleichung (5) \emph{eine Curve vierter Ordnung \(C_4\)} dar, welche wechselweise eindeutig auf das Fundamentalpolygon \(F_{168}\) bezogen ist. \emph{Diese ebene \(C_4\) gestattet eine Gruppe von 168 Collineationen in sich, welche in \((4)\) ihren Ausdruck finden.} Die damit gefundene Thatsache eröffnet uns die Möglichkeit, Hülfsmittel der ternären Invariantentheorie auf unsere \(C_4\) in Anwendung zu bringen, was uns alsbald zur Aufstellung der wichtigsten Folgerungen Anlass bietet. Merken wir uns vorab noch, dass die Auswahl eines speciellen Modulsystems \(z_\alpha\) jetzt auf die Fixierung eines besonderen Coordinatendreiecks für unsere \(C_4\) hinauskommt; unter diesem Gesichtspunkt werden wir ein System \(z_1\), \(z_2\), \(z_4\) denn auch baldigst einzuführen haben.

\SecHead{\SecMark{1-3-6-s2}{§ 2. Geometrische Bedeutung der Punkte a, b, c auf der C₄}}{§ 2.}{Geometrische Bedeutung der Punkte \(a\), \(b\), \(c\) auf der \(C_4\).}
Um eine erste Anwendung invariantentheoretischer Überlegungen auf unsere Curve \(C_4\) durchzuführen, erinnern wir daran, dass \(J\) selbst auf der \(C_4\) eine 168-wertige Function ist. Den Einzelwert nimmt dieselbe in 168 im allgemeinen getrennt liegenden Punkten an; nur für \(J=1\) fallen diese 168 Punkte zu je zweien an 84 Stellen zusammen, welche wir nun auch auf der \(C_4\) als die 84 Punkte \(a\) bezeichnen; weiter fallen für \(J=0\) die zugehörigen 168 Punkte der \(C_4\) zu je dreien in die 56 Punkte \(b\), und endlich coincidieren für \(J=\infty\) die 168 Punkte zu je sieben in den 24 Punkten \(c\) der \(C_4\). Da wolle man nun bemerken, dass allgemein 168 Punkte der \(C_4\) mit gleichem \(J\) sich bei den Collineationen der \(C_4\) in sich als geschlossenes System permutieren. Insbesondere aber folgern wir: \emph{Die 84 Punkte \(a\) permutieren sich bei den 168 Collineationen nur unter einander, und ein} \NFolio{I}{696}\emph{Gleiches gilt vom System der 56 Punkte \(b\), sowie endlich auch von den 24 Punkten \(c\).}

Einer sogleich durchzuführenden Anwendung halber stellen wir uns auf Grund dieser Überlegungen das allgemeinste Punktsystem der \(C_4\) auf, das die Eigenschaft hat, sich gegenüber den 168 Collineationen geschlossen zu permutieren. Indem wir gar nicht ausschliessen, dass die Punkte dieses Systems in irgend welchen Multiplicitäten coincidieren, bemerke man hier nur soviel, \emph{dass die Punktanzahl eines derartigen Systems notwendig in der Gestalt}
\[168\alpha+84\beta+56\gamma+24\delta \tag{1}\]
\emph{muss geschrieben werden können, wobei \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) ganze, nicht negative Zahlen sind.} In der That muss sich ja ein System fraglicher Art aus den vorhin besonders charakterisierten Systemen zusammensetzen, und da bemerkt man sofort, dass wir auf die Anzahl (1) geführt werden, wofern im einzelnen Punkte \(a\) je \(\beta\), im einzelnen Punkte \(b\) je \(\gamma\) etc. Punkte des Systems vereint liegen.

Nun ist es besonders interessant, dass man aus der Theorie der Curven auf einer ebenen \(C_4\) verschiedene derartige Punktsysteme bereits kennt, welche sich ganz allgemein gegenüber Collineationen der \(C_4\) in sich geschlossen permutieren müssen. Man bemerke z. B., dass bei Ausführung linearer Transformation ein Wendepunkt einer \(C_4\) auf der transformierten Curve notwendig wieder ein Wendepunkt wird. Nun giebt es auf jeder Curve vierter Ordnung 24 Wendepunkte, die entweder getrennt liegen, oder auch irgendwie teilweise coincidieren mögen. Immer haben wir auf unserer \(C_4\) in deren Wendepunkten ein System von 24 Punkten, wie wir solche Systeme unter (1) allgemein betrachteten. Indem wir aber die Anzahl (1) mit 24 identificieren, folgt \(\alpha=\beta=\gamma=0\), \(\delta=1\), womit denn sofort der Satz bewiesen ist: \emph{Die 24 Punkte \(c\) sind die Wendepunkte unserer Curve \(C_4\), die eben dieserhalb auf der \(C_4\) durchgehends getrennt liegen.}

Man kennt ferner in den Berührungspunkten einer Doppeltangente der \(C_4\) ein Punktepaar, das bei linearer Transformation stets wieder in das Paar von Berührungspunkten einer Doppeltangente der transformierten \(C_4\) übergeht. Eine Curve vierter Ordnung aber hat 28 Doppeltangenten, und also besitzen wir in den bezüglichen 56 Berührungspunkten ein zweites Punktsystem unserer Art auf der \(C_4\) der \(z_\alpha\). Indem wir aber die Anzahl (1) mit 56 gleichsetzen, ist die einzige Lösung der so entspringenden diophantischen Gleichung in nicht negativen ganzen Zahlen \(\alpha\), \(\beta\), \(\cdots\) durch \(\alpha=\beta=\delta=0\), \(\gamma=1\) gegeben. Damit haben wir den Satz bewiesen: \emph{Die 56 Punkte \(b\) der \(C_4\) sind die} \NFolio{I}{697}\emph{Berührungspunkte ihrer 28 Doppeltangenten; diese Berührungspunkte liegen also (als Punkte \(b\)) wiederum durchgängig von einander getrennt.}

Etwas weniger bekannt dürfte ein drittes System von Punkten unserer Art sein, die wir nach \Name{Cayley} als die sextactischen Punkte der \(C_4\) bezeichnen. Ihr Charakter ist der, dass in einem einzelnen solchen Punkte ein Kegelschnitt mit der \(C_4\) sechs consecutive Schnittpunkte gemein haben kann, womit von selbst gesagt ist, dass die sextactischen Punkte ihren Charakter gegenüber linearer Transformation bewahren. Man kann zeigen, dass auf einer \(C_4\) im ganzen 84 Punkte dieser Art existieren\Fn{Man vergl. betreffs der obigen Angaben \Name{Cayley}, Philosophical Transactions 155 (1854\Sic{k128}) p. 545. Die Anzahl der sextactischen Punkte auf der allgemeinen Curve \(n^{\text{ter}}\) Ordnung ist \(n(12n-27)\).}, und die 84 Punkte müssen also auf unserer \(C_4\) wieder ein System von Punkten darstellen, die sich bei den 168 Collineationen unter sich permutieren. Setzen wir aber die Anzahl (1) mit 84 identisch, so ist die einzige Lösung \(\beta=1\), \(\alpha=\gamma=\delta=0\), und damit haben wir den Satz erhärtet: \emph{Die 84 Punkte \(a\) unserer Curve vierter Ordnung sind die sextactischen Punkte derselben; letztere liegen also durchgängig von einander, sowie auch von den Wendepunkten und Berührungspunkten der Doppeltangenten getrennt.}

Nach diesen ersten Resultaten gehen wir auf die Structur der \(G_{168}\) zurück, wie sie oben \Go{de-f-I-374}{p. 374} u. f. entwickelt wurde. Allen dort aufgestellten Gruppen werden wir jetzt die entsprechenden Collineationsgruppen der \(C_4\) in sich gegenüber zu stellen haben und gewinnen durch ausführliche Betrachtung derselben eine Fülle interessanter geometrischer Sätze über die \(C_4\).

\SecHead{\SecMark{1-3-6-s3}{§ 3. Die acht Wendedreiecke und die acht G₂₁. Auswahl besonderer zα}}{§ 3.}{Die acht Wendedreiecke und die acht \(G_{21}\). Auswahl besonderer \(z_\alpha\).}
In der \(G_{168}\) fanden wir seinerzeit acht gleichberechtigte \(G_7\), deren einzelne auf der Fläche \(F_{168}\) jeweils drei Punkte \(c\) zu Fixpunkten hatte. In diesem Sinne gehörten zu der aus \(S\) entspringenden \(G_7\) die drei Fixpunkte, welche bei der ursprünglichen Lage des Polygons \(F_{168}\) in der \(\omega\)-Halbebene die Spitzen \(\omega=i\infty\), \(\frac{2}{7}\), \(\frac{3}{7}\) abgaben (cf. \Go{de-fig-1-088}{Fig. 88}, \Go{de-f-I-373}{p. 373}). Diese drei Fixpunkte wurden cyclisch permutiert bei derjenigen \(G_3\), die durch Wiederholung der fortan durch \(U\) zu bezeichnenden Operation
\[U\equiv\begin{pmatrix} 2, & 0 \\ 0, & 4 \end{pmatrix}, \Mod{7} \tag{1}\] \NFolio{I}{698}entspringt. Als Ganzes betrachtet, wird demgemäss das fragliche Tripel von Punkten \(c\) durch diejenige halbmetacyclische \(G_{24}\)\Sic{k129} in sich übergeführt, welche aus \(S\) und \(U\) zu erzeugen ist und also die Operationen
\[\omega'\equiv\frac{\alpha\omega+\beta}{\delta}, \Mod{7}\]
umfasst. Die acht Tripel der Punkte \(c\) auf \(F_{168}\) entsprechen solchergestalt den acht halbmetacyclischen \(G_{21}\), die wir in der \(G_{168}\) vorfanden.

Indem wir nun diese Verhältnisse in geometrischem Gewande als Sätze über unsere \(C_4\) verfolgen wollen, knüpfen wir an den Umstand, dass jede Wendetangente die \(C_4\) noch in \emph{einem} weiteren Punkte schneidet. So gewinnen wir in diesen weiteren Punkten von den Wendetangenten aus insgesamt wieder ein System von 24 Punkten auf der \(C_4\), und man bemerkt ohne weiteres, dass auch dieses System die im vorigen Paragraphen oft genannte Eigenschaft hat, sich gegenüber der \(G_{168}\) geschlossen zu permutieren. Inzwischen sahen wir schon vorhin, dass es nur \emph{ein} System zu 24 Punkten dieser Art giebt, nämlich das System der Punkte \(c\), d. h. die 24 Wendepunkte selbst. Wir folgern also aus dieser Überlegung den Satz: \emph{Jede der 24 Wendetangenten schneidet unsere \(C_4\) in einem weiteren Wendepunkte.}

Auf Grund dieser Verhältnisse lassen sich die Wendetangenten in eigentümlicher Weise zu geschlossenen Ketten anordnen. Mag man nämlich von einem einzelnen Wendepunkte aus die zugehörige Wendetangente ziehen; sie schneidet einen weiteren Wendepunkt auf der \(C_4\) aus, und wir ziehen nun sogleich die zu diesem Punkte gehörende Wendetangente. Da finden wir als weiteren Schnittpunkt der letzteren mit der \(C_4\) einen neuen Wendepunkt, dessen Tangente wir nun gleichfalls den vorhergehenden beiden anhängen. Da alle Punkte \(c\), d. h. alle Wendepunkte, gleichberechtigt sind, werden wir auf diesem Wege nach einer endlichen Zahl von Schnitten zum ersten Wendepunkte zurückgelangen, wobei wir dann eine ganze geschlossene Kette von Wendetangenten gezogen haben. Wie gross wird vor allen Dingen die Anzahl der Tangenten sein, welche diese Kette zusammensetzen? Bemerke man, um hierüber zu entscheiden, dass es in der \(G_{168}\) sieben Collineationen giebt, welche die \(C_4\) derart in sich überführen, dass der zum Ausgangspunkte unserer Kette gewählte Wendepunkt dabei erhalten bleibt. Damit wird auch die betreffende Wendetangente bei den fraglichen Collineationen erhalten bleiben, und es müssen also, wie man sofort überblickt, auch alle übrigen unsere Kette zusammensetzenden Tangenten resp. Wendepunkte durch die fragliche \(G_7\) in sich übergehen. Nun aber hat eine \(G_7\) drei Fixpunkte \(c\), und also \NFolio{I}{699}besteht die in Rede stehende Kette von Wendetangenten (da sie unmöglich nur eine oder zwei Wendetangenten enthalten kann) gerade aus \emph{drei} solchen. Wir werden sagen, dass diese Tangenten ein \emph{Wendedreieck} bilden, und haben nun der Anordnung der 24 Punkte \(c\) in die acht Tripel entsprechend folgenden wichtigen Satz über unsere \(C_4\) aufzustellen: \emph{Die 24 Wendetangenten ordnen sich in der gekennzeichneten Weise in acht Wendedreiecke an, deren einzelnes, als Ganzes betrachtet, bei den Collineationen einer bestimmten unter den acht gleichberechtigten \(G_{21}\) erhalten bleibt.}

Wir bringen jetzt dadurch ein neues Element in die Entwicklung hinein, dass wir eines unter diesen acht Wendedreiecken zum Coordinatendreieck in der Ebene der \(C_4\) zu Grunde legen. Mögen wir etwa zuvörderst in demjenigen Punkte \(c\), welcher der Stelle \(\omega=i\infty\) entspricht, die Wendetangente an die \(C_4\) legen und selbige als Seite \(z_1=0\) des Coordinatendreiecks ansetzen. Die beiden anderen Punkte des zu \(\omega=i\infty\) gehörenden Tripels sind diejenigen, welche den Spitzen \(\omega=\frac{2}{7}\) und \(\omega=\frac{3}{7}\) entsprechen, und es handelt sich hier um Entscheidung der Frage, welcher von diesen beiden Punkten von \(z_1=0\) auf der \(C_4\) ausgeschnitten wird. Wir sagen, dass es der der Spitze \(\omega=\frac{2}{7}\) entsprechende ist, und werden im folgenden Paragraphen die Richtigkeit dieser Behauptung erkennen. Ziehen wir nun in dem so erreichten Punkte die Tangente, die wir \(z_2=0\) nennen, und vervollständigen endlich das Coordinatendreieck durch die dritte Tangente \(z_4=0\).

Durch diese Bestimmungen sind die Modulformen \(z_\alpha\) als solche erst bis auf numerische Factoren bestimmt; doch wollen wir hier gleich solche Verabredungen treffen, dass auch diese letzteren als endgültig fixiert anzusehen sind. Bemerken wir zu diesem Ende, dass die „beweglichen“ Nullpunkte unserer Moduln \(z_\alpha\) in den vier Schnittpunkten der Geraden \(z_\alpha=0\) und der \(C_4\) unmittelbar vor Augen liegen. So sehen wir denn, dass von den vier „beweglichen“ Nullpunkten von \(z_1\) drei bei \(\omega=i\infty\) im Polygon vereint liegen, und da ohnedies ein einfacher „fester“ Nullpunkt für \(z_1\) an der betrachteten Stelle gelegen ist, so wird, wie man sofort überblickt, \({\omega_2}^2z_1\) bei \(\omega=i\infty\) in erster Annäherung mit \(r^{\frac{4}{7}}\) proportional sein. \emph{Wir fixieren jetzt unsere Modulform dadurch endgültig, dass wir für sie an der betrachteten Stelle die Annäherung vorschreiben:}
\[z_1=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}. \tag{2}\]
Etwas anders verfahren wir bei \(z_2\) und \(z_4\). Hier gehe man davon \NFolio{I}{700}aus, dass bei Anwendung der unter (1) gegebenen Substitution \(U\) die Seiten unseres Coordinatendreiecks in leicht ersichtlicher Folge cyclisch permutiert werden. Für unsere Modulformen haben wir dementsprechend bei Ausübung von \(U\) die Substitution:
\[z_1'=c_4z_4, \quad z_4'=c_2z_2, \quad z_2'=c_1z_1,\]
wobei die \(c\) drei der Bedingung \(c_1c_2c_4=1\) genügende Zahlen sind (cf. \Go{de-f-I-694}{p. 694}), im übrigen aber davon abhängen, wie wir die noch ausstehenden numerischen Factoren für \(z_2\), \(z_4\) fixieren. \emph{Letzterem Umstande zufolge werden \(z_2\), \(z_4\) sich endgültig dadurch bestimmen lassen, dass wir \(c_4=c_2=1\) setzen, worauf wir als Definition der Modulformen \(z_2\), \(z_4\) diese haben:}
\[\begin{aligned} z_4(\omega_1, \omega_2)&=z_1(2\omega_1+7\omega_2, 7\omega_1+25\omega_2), \\ z_2(\omega_1, \omega_2)&=z_4(2\omega_1+7\omega_2, 7\omega_1+25\omega_2). \end{aligned}\]
Die dritte Constante \(c_2\)\Sic{k130} ist damit von selbst gleich 1, und wir haben also der Operation \(U\) entsprechend die Substitution:
\[z_1'=z_4, \quad z_4'=z_2, \quad z_2'=z_1. \tag{3}\]

Die nämliche Überlegung, die uns soeben zu Formel (2) führte, ergiebt ohne Mühe allgemein:
\[z_1=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}, \quad z_2=\varkappa_2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{7}}, \quad z_4=\varkappa_4\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{2}{7}} \tag{4}\]
als Näherungswerte bei \(\omega=i\infty\). Welche Werte indessen die hier aufgenommenen numerischen Factoren \(\varkappa\) besitzen, können wir an gegenwärtiger Stelle noch nicht entscheiden.

Die Operation \(S\) transformiert jede unserer drei Wendetangenten \(z_\alpha=0\) einzeln in sich; bei Ausübung von \(S\) wird sich also \(z_\alpha\) bis auf einen numerischen Factor reproducieren. Wie dieser letztere heisst, ist aus den Formeln (4) ohne weiteres evident. Indem wir für \(e^{\frac{2i\pi}{7}}\) abkürzend \(\varepsilon\) schreiben, haben wir offenbar zusammenfassend:
\[z_\alpha(\omega_1+\omega_2, \omega_2)=\varepsilon^{4\alpha}z_\alpha(\omega_1, \omega_2).\]
Durch Combination dieser Formel mit (3) finden wir mühelos die Gestalt derjenigen ternären \(G_{21}\), welche der im Anfang des Paragraphen besonders namhaft gemachten halbmetacyclischen \(G_{21}\) entspricht. In der That ist die Operation \(S^\mu U^\nu\) als ternäre Substitution gegeben durch:
\[S^\mu U^\nu:\quad z_\alpha'=\varepsilon^{4\mu\alpha}z_{4^\nu\alpha}, \quad \begin{aligned} \mu&=0, 1, \cdots, 7, \\ \nu&=0, 1, 2. \end{aligned}\text{\Sic{k131}} \tag{5}\]
Hiermit haben wir dann zugleich alle Substitutionen der \(G_{168}\) aufgeschrieben, welche das Coordinatendreieck in sich transformieren.

\NFolio{I}{701}\SecHead{\SecMark{1-3-6-s4}{§ 4. Aufstellung der Gleichung der C₄. Der reelle Curvenzug}}{§ 4.}{Aufstellung der Gleichung der \(C_4\). Der reelle Curvenzug.}
Ohne sogleich die geometrische Bedeutung auch der übrigen Collineationen der \(G_{168}\) zu verfolgen, wollen wir vorab die Ergebnisse des vorigen Paragraphen zur weiteren Verwendung bringen. Es gelingt vermöge derselben zunächst ausserordentlich einfach, die Gleichung \(f(z_1, z_2, z_4)=0\) der \(C_4\) explicite aufzustellen. Von den Schnittpunkten der \(C_4\) mit \(z_2=0\) lagen drei auf \(z_1=0\), einer auf \(z_4=0\), und also wird \(f(z_1, z_2, z_4)\) für \(z_2=0\) in \(a{z_1}^3z_4\) übergehen, unter \(a\) eine nicht verschwindende Constante verstanden. In entsprechender Weise wird für \(z_1=0\) die ganze homogene Function vierten Grades \(f\) in \(b{z_4}^3z_2\) sowie endlich für \(z_4=0\) in \(c{z_2}^3z_1\) übergehen. Wir dürfen also für \(f\) die Gestalt ansetzen:
\[f=a{z_1}^3z_4+b{z_4}^3z_2+c{z_2}^3z_1+(dz_1+ez_2+fz_4)z_1z_2z_4.\]

Aber \(f=0\) soll durch \(U\), d. h. bei cyclischer Permutation der \(z_\alpha\), in sich übergehen, und also ist des genaueren
\[f={z_1}^3z_4+{z_4}^3z_2+{z_2}^3z_1+dz_1z_2z_4(z_1+z_2+z_4),\]
wobei wir den sicher von Null verschiedenen Coefficienten \(a\) sogleich mit der Einheit identisch setzten. Jetzt übe man \(S\) aus, wobei \(f\) bis auf einen Factor in sich übergehen muss. Aber dieser Factor ist einfach gleich 1, da die drei ersten Glieder von \(f\) bei Anwendung von \(S\) durchaus unverändert bleiben. Somit ist
\[f={z_1}^3z_4+{z_4}^3z_2+{z_2}^3z_1+dz_1z_2z_4(\varepsilon^4z_1+\varepsilon z_2+\varepsilon^2z_4),\]
und wir erblicken ohne weiteres, dass \(d\) gleich Null sein muss. \emph{Die Gleichung unserer Curve vierter Ordnung mit 168 Collineationen in sich ist hiernach, auf ein Wendedreieck bezogen, vermöge der Verabredungen \((3)\) des vorigen Paragraphen explicite durch}
\[f(z_1, z_2, z_4)={z_1}^3z_4+{z_4}^3z_2+{z_2}^3z_1=0 \tag{1}\]
\emph{gegeben.}

Die so gewonnene Formel (1) wollen wir jetzt zunächst benutzen, um die unter (4) des vorigen Paragraphen gemachten Angaben um einen weiteren Schritt zu vervollständigen. Man berechnet aus den eben gemeinten Formeln, dass \(f(z_1, z_2, z_4)\) bei \(\omega=i\infty\) näherungsweise durch
\[f(z_1, z_2, z_4)=({\varkappa_4}^3\varkappa_2-{\varkappa_2}^3)\left(\frac{2\pi}{\omega_2}\right)^8r\]
gegeben ist. Nun soll \(f=0\) identisch d. h. unabhängig von \(\omega\) bestehen, und das ist, da \(\varkappa_2\gtrless 0\) sein muss, nur möglich, falls \({\varkappa_4}^3-{\varkappa_2}^2=0\) \NFolio{I}{702}ist. Indem wir fortan kurz \(\varkappa\) statt \(\varkappa_2\) schreiben, ersetzen wir also die Formeln (4) des vorigen Paragraphen durch die anderen:
\[z_1=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}, \quad z_2=\varkappa\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{7}}, \quad z_4=\varkappa^{\frac{2}{3}}\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{2}{7}}. \tag{2}\]

Die linke Seite der Gleichung (1) ist eine biquadratische ternäre Form der \(z_\alpha\), welche, wie wir schon sagten, bei Ausübung der Operation \(S\) absolut unverändert bleibt. Gegenüber der Operation \(T\) bleibt sie entweder auch unverändert, oder sie erleidet einen Zeichenwechsel. Aber man bedenke doch, dass im letzteren Falle auch bei \(ST\), mithin auch bei \((ST)^3\) Zeichenwechsel von \(f\) eintritt, während doch \((ST)^3=1\) ist. Somit wird auch \(T\) die Form \(f\) direct in sich transformieren, und wir folgern den späterhin zur Verwendung kommenden Satz: \emph{Die biquadratische ternäre Form \(f\) wird durch alle 168 ternären \(z_\alpha\)-Substitutionen unverändert in sich transformiert.}

Die weiter in diesem Paragraphen angehängte Besprechung hat wesentlich den Zweck, an unsere allgemeinen Erörterungen über Symmetrie der Flächen \(F_\mu\) Anschluss zu bekommen, sowie auch eine gelegentlich im vorigen Paragraphen aufgestellte Behauptung zu beweisen. Die durch
\[{z_1}^3z_4+{z_4}^3z_2+{z_2}^3z_1=0\]
dargestellte ebene Curve vierter Ordnung besitzt einen reellen Curvenzug, für welchen eine elementare Untersuchung im wesentlichen die hierneben in \Go{de-fig-1-103}{Fig. 103} angedeutete Gestalt giebt\Fn{Vergl. den zweiten Abschnitt in der bereits \Go{de-f-I-374}{p. 374} genannten, kürzlich (Juli 1890) erschienenen Dissertation von Hrn. \Name{Haskell}, in welcher die zur \(C_4\) des Textes „im projectiven Sinne gehörende“ mehrfache Überdeckung der Ebene untersucht wird. (Es handelt sich dabei um die „neue Art von Riemann'schen Flächen“, welche Hr. \Name{Klein} in Bd. 7 der Math. Ann. (1874) eingeführt hat, Betrachtungen, die wir leider im Text nicht weiter verfolgen können.)}. Man bemerkt, dass dieser reelle Zug bei cyclischer Permutation der \(z_\alpha\) in sich übergeführt wird. Aber durch die entsprechende Operation \(U\) wurde diejenige Symmetrielinie der Fläche \(F_{168}\) in sich übergeführt, die in \Go{de-fig-1-086}{Fig. 86}, \Go{de-f-I-370}{p. 370} vertical durch die Mitte der Figur zog, und die wir \NFolio{I}{703}dann in \Go{de-fig-1-089}{Fig. 89}, \Go{de-f-I-377}{p. 377} noch gesondert darstellten. So haben wir in Übereinstimmung mit den allgemeinen Erörterungen (\Go{de-f-I-598}{p. 598}) den bemerkenswerten Satz gewonnen, \emph{dass die in Rede stehende Symmetrielinie sich in der Ebene der \(z_\alpha\) auf den in Fig. \(103\) abgebildeten Curvenzug überträgt.} Wir verfolgen dies nun noch weiter ins einzelne.

\Figure{1-103}{Fig.~103.}
Auf der fraglichen Symmetrielinie sind insgesamt je sechs Punkte \(a\), \(b\), \(c\) gelegen, die wir in \Go{de-fig-1-089}{Fig. 89} durch Nummern unterschieden haben. Wir folgern: \emph{Unsere \(C_4\) besitzt an sextactischen Punkten, Berührungspunkten von Doppeltangenten, endlich Wendepunkten jedesmal sechs reelle, die auf dem in Fig. \(103\) dargestellten Zuge gelegen sind.} Thatsächlich sehen wir diese dreimal sechs Punkte in \Go{de-fig-1-103}{Fig. 103} direct vor Augen und haben sie dortselbst in derselben Weise wie in \Go{de-fig-1-089}{Fig. 89} bezeichnet. Ausser dem Coordinatendreieck, von dem wir ausgingen, besitzt die \(C_4\) sonach noch ein zweites reelles Wendedreieck, das in \Go{de-fig-1-103}{Fig. 103} punktiert angedeutet ist. Vor allem aber übersehen wir jetzt den Beweis des Satzes, dass die Wendetangente \(z_1=0\) denjenigen Wendepunkt auf der \(C_4\) ausschneidet, welcher der Spitze \(\omega=\frac{2}{7}\) zugeordnet ist. Thatsächlich ist ja nur unter dieser Annahme die Abfolge der Punkte \(a\), \(b\), \(c\) auf dem reellen Zug der \(C_4\) die nämliche, wie auf der Symmetrielinie in \Go{de-fig-1-089}{Fig. 89}, \Go{de-f-I-377}{p. 377}\Fn{Wir machen noch besonders darauf aufmerksam, dass die Aufstellung der Gleichung der \(C_4\) unabhängig ist von der Annahme, dass die Wendetangente \(z_1=0\) zur Spitze \(\omega=\frac{2}{7}\) führt (so dass also in der Schlussweise des Textes nicht etwa ein Zirkel vorliegt).}.

\SecHead{\SecMark{1-3-6-s5}{§ 5. Aufstellung der 168 ternären Substitutionen. Zusätzliche Bemerkungen}}{§ 5.}{Aufstellung der 168 ternären Substitutionen. Zusätzliche Bemerkungen.}
Es ist nun auch ein Leichtes alle 168 ternären Substitutionen der \(z_\alpha\) explicite aufzustellen, nachdem wir die \(z_\alpha\) einmal endgültig fixiert haben, sowie bereits die Gestalt der Operationen \(S\) und \(U\) als \(z_\alpha\)-Substitutionen kennen lernten. Alles wird hier darauf ankommen, die ternäre Substitution \(T\):
\[\left\{\begin{aligned} z_1'&=a_1z_1+a_2z_2+a_4z_4,\\ z_2'&=b_1z_1+b_2z_2+b_4z_4,\\ z_4'&=c_1z_1+c_2z_2+c_4z_4 \end{aligned}\right.\tag{1}\]
in Erfahrung zu bringen, die übrigens, wie wir uns durch blossen Anblick der \Go{de-fig-1-103}{Fig. 103} überzeugen, neun durchgehends von Null verschiedene Coefficienten besitzt. Es sind drei Schritte, die uns zur expliciten Kenntnis der Substitutionscoefficienten in (1) führen.

Erstlich beweisen wir durch einfache Rechnung die Richtigkeit \NFolio{I}{704}der Congruenz \(UT\equiv TU^2, \Mod{7}\). Indem wir aber nach einander die Wirkung der beiden Operationen \(UT\) und \(TU^2\) auf die \(z_\alpha\) ausüben, erhalten wir die beiden folgenden ternären Substitutionen, die wir kurz durch das Schema ihrer Coefficienten angeben:
\[\begin{pmatrix} c_1, & c_2, & c_4 \\ a_1, & a_2, & a_4 \\ b_1, & b_2, & b_4 \end{pmatrix},\quad \begin{pmatrix} a_4, & a_1, & a_2 \\ b_4, & b_1, & b_2 \\ c_4, & c_1, & c_2 \end{pmatrix}.\]
Da haben wir nun, weil wir doch mit einer und derselben Substitution zu thun haben, die Coefficienten des ersten Schemas einzeln mit den entsprechenden des zweiten identisch zu setzen. Hierdurch drücken sich ohne weiteres sechs unserer Coefficienten in den drei übrigen aus, womit denn für \(T\) die bereits mehr specificierte Gestalt gewonnen ist:
\[\left\{\begin{aligned} z_1'&=az_1+bz_2+cz_4,\\ z_2'&=bz_1+cz_2+az_4,\\ z_4'&=cz_1+az_2+bz_4. \end{aligned}\right.\tag{2}\]

Fürs zweite benutzen wir den Umstand, dass sowohl \(TS\), wie auch \(TS^{-1}\) die Periode drei besitzt, und beweisen vorab noch auf völlig elementarem Wege, dass für eine ternäre Substitution der Periode drei die Summe der Diagonalglieder mit Null identisch ist. Indem wir also die Substitution (2) einmal mit \(S\), sodann mit \(S^{-1}\) combinieren, entspringen für die Mittelglieder \(a\), \(c\), \(b\) die beiden linearen Gleichungen:
\[\begin{gathered} \varepsilon^4a+\varepsilon c+\varepsilon^2b=0,\\ \varepsilon^3a+\varepsilon^6c+\varepsilon^5b=0. \end{gathered}\]
Wir finden daraus für \(a\), \(c\) und \(b\) die Werte:
\[a=k(\varepsilon-\varepsilon^6),\quad c=k(\varepsilon^2-\varepsilon^5),\quad b=k(\varepsilon^4-\varepsilon^3),\tag{3}\]
wobei wir unter \(k\) eine noch nicht näher bekannte endliche und von Null verschiedene Zahl verstehen.

Der dritte Schritt gilt endlich der Bestimmung von \(k\). Zu dem Zwecke verwerten wir den Umstand, dass \(T\) die Periode zwei besitzt. Die Substitution (2) muss also mit ihrer Inversen identisch sein, und wir haben dementsprechend z. B. die Gleichung \(a=bc-a^2\). Setzen wir hier die Werte (3) ein, so kommt unter Benutzung von
\[\varepsilon+\varepsilon^2+\varepsilon^4-\varepsilon^3-\varepsilon^5-\varepsilon^6=i\sqrt{7}\tag{4}\]
nach kurzer Zwischenrechnung \(k=\frac{1}{-i\sqrt{7}}\). \emph{Die fertige Gestalt der ternären Substitution \(T\) ist sonach gegeben durch:}
\NFolio{I}{705}\[T:\left\{\begin{aligned} -i\sqrt{7}\,z_1'&=(\varepsilon-\varepsilon^6)z_1+(\varepsilon^4-\varepsilon^3)z_2+(\varepsilon^2-\varepsilon^5)z_4,\\ -i\sqrt{7}\,z_2'&=(\varepsilon^4-\varepsilon^3)z_1+(\varepsilon^2-\varepsilon^5)z_2+(\varepsilon-\varepsilon^6)z_4,\\ -i\sqrt{7}\,z_4'&=(\varepsilon^2-\varepsilon^5)z_1+(\varepsilon-\varepsilon^6)z_2+(\varepsilon^4-\varepsilon^3)z_4, \end{aligned}\right.\tag{5}\]
drei Formeln, die wir auch in die eine zusammenfassen können:
\[-i\sqrt{7}\,z_\alpha'=\sum_{\beta=1,2,4}\left(\varepsilon^{(\alpha\beta)^2}-\varepsilon^{-(\alpha\beta)^2}\right)z_\beta.\tag{6}\]

Jetzt ist es ein Leichtes, durch Combination von (6) mit (5) \Go{de-f-I-700}{p. 700} die gesamten 168 ternären Substitutionen in übersichtlicher Form hinzuschreiben. Wir finden:
\[\begin{aligned} &S^\mu U^\nu,\quad z_\alpha'=\varepsilon^{4\mu\alpha}z_{4^\nu\cdot\alpha},\\ &S^\lambda TS^\mu U^\nu,\quad -i\sqrt{7}\,z_\alpha'=\sum_{\beta=1,2,4}\left(\varepsilon^{(\alpha\beta)^2}-\varepsilon^{-(\alpha\beta)^2}\right)\varepsilon^{4(\lambda\alpha+\mu\beta)}z_{4^\nu\cdot\beta}. \end{aligned}\tag{7}\]

Wir benutzen diese Gelegenheit, um hier noch ein paar zusätzliche Bemerkungen anzuschliessen. Erstlich schreiben wir
\[y_\alpha=-z_\alpha\frac{\omega_2^2d\omega}{dJ},\]
sowie allgemein:
\[y=\frac{dj}{dJ},\]
unter \(j\) ein beliebiges Integral erster Gattung der \(F_{168}\) verstanden. Es ist alsdann
\[y=c_1y_1+c_2y_2+c_4y_4\tag{8}\]
mit von \(\omega\) unabhängigen Coefficienten \(c\). Die \(y_\alpha\) reproducieren sich bei Anwendung irgend einer Modulsubstitution linear mit der Determinante 1, und ein Gleiches gilt, wie man sofort bemerkt, von den drei Moduln \(\frac{dy_\alpha}{dJ}\), sowie auch von \(\frac{d^2y_\alpha}{dJ^2}\) u. s. w., welche Systeme in der That die nämliche Substitution erfahren, wie die \(y_\alpha\) selbst. Jetzt bilde man aus (8) durch Differentiation die vier Gleichungen:
\[\frac{d^\nu y}{dJ^\nu}=c_1\frac{d^\nu y_1}{dJ^\nu}+c_2\frac{d^\nu y_2}{dJ^\nu}+c_4\frac{d^\nu y_4}{dJ^\nu}\]
für \(\nu=0,\penalty300  1,\penalty300  2,\penalty300  3\), und eliminiere aus denselben die drei Grössen \(c_1\), \(c_2\), \(c_4\). Die entspringende viergliedrige Determinante ordne man nach \(\frac{d^3y}{dJ^3}\), \(\frac{d^2y}{dJ^2}\), \(\cdots\) und findet dabei solche Coefficienten, die zufolge ihrer Determinantenform leicht ersichtlich gegenüber allen Modulsubstitutionen invariant sind. Da sich aber diese Coefficienten aus algebraischen Functionen von \(J\), nämlich den Ableitungen der \(y_\alpha\) aufbauen, so werden sie selbst rational in \(J\) sein, \emph{und also genügen die \(y\) einer} \NFolio{I}{706}\emph{homogenen linearen Differentialgleichung dritter Ordnung mit rationalen Coefficienten:}
\[\frac{d^3y}{dJ^3}+R_1(J)\frac{d^2y}{dJ^2}+R_2(J)\frac{dy}{dJ}+R_3(J)y=0.\]

Diese Differentialgleichung ist von \Name{Halphen}\Fn{\emph{Sur une équation différentielle du troisième ordre,} Math. Ann. Bd. 24 (1884).} und \Name{Hurwitz}\Fn{\emph{Über eine besondere homogene lineare Differentialgleichung,} Math. Ann. Bd. 26 (1885).} betrachtet worden, auf deren bezügliche Abhandlungen wir demnach behufs ausführlicherer Entwicklung verweisen. Mag es genügen, wenn wir die explicite Gestalt der fraglichen Gleichung hier noch ohne Beweis mitteilen; sie ist gegeben durch\Fn{\Name{Hurwitz}, l. c. p. 120 Formel (8).}:
\[\begin{gathered} J^2(J-1)^2\frac{d^3y}{dJ^3}+J(J-1)(7J-4)\frac{d^2y}{dJ^2}\\ +\left\{\frac{72}{7}J(J-1)-\frac{20}{9}(J-1)+\frac{3}{4}J\right\}\frac{dy}{dJ}+\left\{\frac{72\cdot 11}{7^3}(J-1)+\frac{5}{8}+\frac{2}{63}\right\}y=0. \end{gathered}\tag{9}\]

Die Normalintegrale erster Gattung der \(F_{168}\) sind von \Name{Hurwitz} und \Name{Poincaré}\Fn{\Name{Hurwitz}, l. c. p. 123, \Name{Poincaré} in der \Go{de-f-I-583}{p. 583} ausführlich genannten Abhandlung.} betreffs ihrer Periodeneigenschaften untersucht worden. Wir wollen auch in diesem Betracht das Hauptresultat kurz historisch mitteilen, weil es nicht ohne Interesse ist, benutzen dasselbe jedoch weiterhin in keiner Weise. Als Periodenschema (cf. \Go{de-f-I-530}{p. 530}) für die betreffenden Normalintegrale findet sich bei geeigneter Zerschneidung der zugehörigen Riemann'schen Fläche:
\[\left.\begin{array}{llllll} 1, & 0, & 0, & \tau, & \tau-1, & -\tau \\ 0, & 1, & 0, & \tau-1, & -\tau, & \tau \\ 0, & 0, & 1, & -\tau, & \tau, & \tau-1 \end{array}\right\},\quad \left(\tau=\frac{1+i\sqrt{7}}{4}\right).\]
Darin liegt, wie man sieht, der interessante Satz, dass jedes dieser drei Normalintegrale, für sich genommen, ein elliptisches ist. Denn seine sämtlichen Perioden setzen sich aus nur zwei Grössen ganzzahlig zusammen.

\SecHead{\SecMark{1-3-6-s6}{§ 6. Die in der G₁₆₈ enthaltenen Collineationen der Perioden drei und zwei}}{§ 6.}{Die in der \(G_{168}\) enthaltenen Collineationen der Perioden drei und zwei.}
Da wir nunmehr über ausreichende analytische Hülfsmittel verfügen, nehmen wir die geometrischen Überlegungen der \Go{de-1-3-6-s2}{§§ 2} und 3 wieder auf und wenden uns zunächst zur ausführlichen Besprechung der cyclischen \(G_3\) und \(G_2\) innerhalb der \(G_{168}\).

\NFolio{I}{707}Bei Gelegenheit der Betrachtung der 28 Symmetrielinien auf der Fläche \(F_{168}\) (\Go{de-f-I-377}{p. 377} u. f.) fanden wir in der \(G_{168}\) 28 gleichberechtigte cyclische Untergruppen \(G_3\), welche den Symmetrielinien wechselweise eindeutig zugeordnet sind. Bei Ausübung der einzelnen \(G_3\) erschien die zugehörige Symmetrielinie, gesondert betrachtet, in sich verschoben, was wir noch besonders durch \Go{de-fig-1-089}{Fig. 89}, \Go{de-f-I-377}{p. 377} veranschaulichten. Zudem hatte die einzelne \(G_3\) zwei Fixpunkte \(b\) auf der \(F_{168}\), und in diesem Sinne gehörten z. B. die beiden in \Go{de-fig-1-086}{Fig. 86}, \Go{de-f-I-370}{p. 370} mit \(b_1\) und \(b_2\) bezeichneten Punkte zu der aus \(U\) zu erzeugenden \(G_3\), welche ihrerseits derjenigen Symmetrielinie zugeordnet war, die vertical durch die Mitte der eben genannten Figur hindurchzog.

Nun aber bemerke man auf der anderen Seite, dass eine Collineation der \(C_4\) in sich, bei der ein Berührungspunkt \(b\) einer Doppeltangente in sich übergeht, notwendig diese Doppeltangente selbst in sich überführt. Daher der Satz: \emph{Die 28 Doppeltangenten unserer \(C_4\) sind den 28 \(G_3\) in dem Sinne eindeutig zugeordnet, dass die einzelne Doppeltangente durch die Collineationen der zugehörigen \(G_3\) in sich übergeführt wird.} Ordnen wir aber eine Gerade collinear sich selbst zu, so giebt es wohlbekannter Weise stets zwei sich selbst entsprechende Punkte auf der Geraden. \emph{Auf den Doppeltangenten liefern dann offenbar die so entspringenden \(2\cdot 28\) sich selbst entsprechenden Punkte die 56 Punkte \(b\) der \(C_4\).}

Indem aber durch diese Betrachtung zugleich eine eindeutige Zuordnung zwischen den 28 Symmetrielinien der \(F_{168}\) und den 28 Doppeltangenten der \(C_4\) begründet ist, wollen wir hier insbesondere diejenige Doppeltangente samt ihren Berührungspunkten ausrechnen, die der zu \(U\) gehörenden Symmetrielinie und also dem in \Go{de-1-3-6-s4}{§ 4} gefundenen reellen Curvenzuge der \(C_4\) (\Go{de-fig-1-103}{Fig. 103}, \Go{de-f-I-702}{p. 702}) entspricht. Die beiden fraglichen Punkte \(b\) müssen sich unter den Fixpunkten der durch \(z_\alpha'=z_{4\alpha}\) dargestellten Collineation finden. Setzen wir aber diese \(z_\alpha'\) den \(z_\alpha\) proportional, so finden sich als solche Fixpunkte ausser dem nicht auf der \(C_4\) gelegenen Punkte \(z_1:z_2:z_4=1:1:1\) noch die beiden:
\[z_1:z_2:z_4=1:\varrho^{\pm 1}:\varrho^{\mp 1},\tag{1}\]
welche Punkte vermöge der besonderen von uns in \Go{de-fig-1-103}{Fig. 103} festgehaltenen Maassverhältnisse keine anderen sind, \emph{als die zu unserem Coordinatensystem gehörenden beiden imaginären Kreispunkte auf der unendlich fernen Geraden.} Diese letzteren Punkte liegen denn auch thatsächlich auf der \(C_4\), wie man sofort bestätigt, und liefern \emph{in der unendlich fernen Geraden des Coordinatensystems}
\[z_1+z_2+z_4=0\tag{2}\]
\emph{(als ihrer Verbindungslinie) die gesuchte zu \(U\) gehörende Doppeltangente.}

\NFolio{I}{708}Von hieraus ist es nun ein Leichtes, die Coordinaten der übrigen Punkte \(b\), sowie die Gleichungen der übrigen Doppeltangenten herzustellen. Wir haben zu dem Ende offenbar auf die Coordinaten (1) bez. auf die Gleichung (2) geeignete unter den Substitutionen (7) \Go{de-f-I-705}{p. 705} auszuüben. Insbesondere stellen wir zum Zwecke späterer Verwendung die Gleichungen für die drei in Fig. (103) \Go{de-f-I-702}{p. 702} sichtbaren Doppeltangenten auf und finden als solche:
\[z_1(\varepsilon^\alpha-\varepsilon^{-\alpha})^2+z_2(\varepsilon^{2\alpha}-\varepsilon^{-2\alpha})^2+z_4(\varepsilon^{4\alpha}-\varepsilon^{-4\alpha})^2=0,\tag{3}\]
wo \(\alpha\) nach einander die Werte 1, 2, 4 annehmen soll. Wollen wir alsdann noch auf die vier Gleichungen (2) und (3) nach einander die sieben Operationen \(S^\nu\) anwenden, so haben wir alle 28 Doppeltangenten gewonnen.~---

Wir gehen weiter zur Besprechung der 21 gleichberechtigten \(G_2\), die wir \Go{de-f-I-381}{p. 381} in der \(G_{168}\) vorfanden, und deren einzelne jedesmal vier Punkte \(a\) zu Fixpunkten besass. Vorab haben wir ganz allgemein die Eigenart ternärer Collineationen der Periode zwei festzustellen, zu welchem Ende wir die nachfolgende Betrachtung anstellen.

Von einer Collineation, die jede Gerade der Ebene sich selbst zuordnet, erkennt man ohne weiteres, dass sie auch jeden Punkt der Ebene in sich überführt; eine solche muss also die identische Collineation sein. Ist uns also irgend eine Collineation \(V\) der Periode zwei vorgelegt, so wird es stets möglich sein, zwei Gerade \(a_z=0\), \(b_z=0\) derart ausfindig zu machen, dass sie durch \(V\) in die nicht mit ihnen zusammenfallenden Geraden \(a_z'=0\) und \(b_z'=0\) übergehen, und dass überhaupt von den vier so fixierten Geraden keine zwei über einander fallen. Da nun \(V\) die Periode zwei besitzt, so werden umgekehrt bei Ausübung von \(V\) die Geraden \(a_z'=0\) und \(b_z'=0\) wiederum in \(a_z=0\) und \(b_z=0\) übergehen, und wir entnehmen daraus das Resultat, dass der Schnittpunkt von \(a_z=0\) und \(a_z'=0\), sowie auch derjenige von \(b_z=0\) und \(b_z'=0\) durch \(V\) in sich selbst übergeht.

Auf diese Verhältnisse gründen wir nun eine neue Coordinatenbestimmung in der zu Grunde liegenden Ebene. Die Verbindungslinie der beiden soeben für \(V\) gewonnenen Fixpunkte sei \(x_1=0\), während \(a_z=0\) und \(b_z=0\) bez. die Seiten \(x_2=0\) und \(x_3=0\) des neuen Coordinatendreiecks liefern mögen. Die Collineation \(V\) dürfen wir dann unter Aufnahme eines Proportionalitätsfactors \(\sigma\) in der Gestalt ansetzen:
\[\sigma x_1'=-x_1,\quad \sigma x_2'=ax_1+bx_2,\quad \sigma x_3'=cx_1+dx_3\]
und wollen nun der Forderung Ausdruck geben, dass die so aufgeschriebene Collineation die Periode zwei besitzt. Eine leichte Rechnung \NFolio{I}{709}ergiebt, dass dies nur für \(b=d=1\) der Fall ist, womit sich \(V\) in der Gestalt darstellt:
\[\sigma x_1'=-x_1,\quad \sigma x_2'=ax_1+x_2,\quad \sigma x_3'=cx_1+x_3.\tag{4}\]

Jetzt schreiben wir unter erneuter Änderung des Coordinatensystems:
\[y_1=x_1,\quad y_2=ax_1+2x_2,\quad y_3=cx_1+2x_3\]
und transformieren damit die Formeln (4) in
\[\sigma y_1'=-y_1,\quad \sigma y_2'=y_2,\quad \sigma y_3'=y_3.\tag{5}\]
Auf Grund dieses Resultats ist \(V\) eine solche Collineation, die man als eine \emph{Perspectivität}\Fn{Vergl. z. B. \Name{Clebsch-Lindemann}, \emph{Vorlesungen über Geometrie} (Leipzig, 1876) p. 256.} zu bezeichnen pflegt. Festbleibende Elemente von \(V\) sind einerseits alle Punkte der Geraden \(y_1=0\), der „Axe der Perspectivität“, überdies aber noch der ausserhalb der Axe gelegene Punkt \(y_2=0\), \(y_3=0\), das „Centrum der Perspectivität“. Alle übrigen Punkte permutieren sich zu Paaren, und zwar so, dass die Verbindungslinie je zweier durch \(V\) einander zugeordneter Punkte durch das Centrum \(y_2=y_3=0\) geht. Ist hiermit der allgemeine Charakter der Perspectivitäten gekennzeichnet, so kommt für unsere besondere Operation \(V\) auf Grund von (5) noch die specielle Eigenschaft hinzu, dass je zwei einander zugeordnete Punkte durch den Schnittpunkt ihrer Verbindungslinie mit der Axe einerseits und durch das Centrum der Perspectivität andrerseits von einander harmonisch getrennt sind. In diesem Sinne benennen wir \(V\) als harmonische Perspectivität und haben als Resultat unserer nun beendeten Zwischenbetrachtung den Satz: \emph{Jede Collineation der Periode zwei ist eine harmonische Perspectivität.}

Dieser Satz klärt uns zugleich im wesentlichen über die nun zu betrachtende geometrische Bedeutung der 21 gleichberechtigten \(G_2\) auf, welche wir \Go{de-f-I-381}{p. 381} in der \(G_{168}\) fanden. Wir haben in dieser Hinsicht offenbar den Satz: \emph{Den \(G_2\) entsprechend geht unsere \(C_4\) durch 21 harmonische Perspectivitäten in sich über.} Bei einer Perspectivität der \(C_4\) in sich bleiben notwendig die vier Schnittpunkte der bezüglichen Axe mit der \(C_4\) an ihrer Stelle. Also weiter das Resultat: \emph{Die 84 sextactischen Punkte der \(C_4\) werden von 21 geraden Linien, nämlich von den zu den in Rede stehenden Perspectivitäten gehörenden Axen ausgeschnitten.} Da aber die einzelne \(G_2\) nur vier Fixpunkte auf der Fläche \(F_{168}\) hatte, \emph{so werden die 21 Perspectivitätscentren selber nicht auf der Curve vierter Ordnung gelegen sein.}

\NFolio{I}{710}Hiermit ist die geometrische Bedeutung der in der \(G_{168}\) enthaltenen Collineationsgruppen \(G_3\) und \(G_2\) vollständig aufgewiesen\Fn{In ausgiebiger Weise werden übrigens analytisch die Doppeltangenten, Perspectivitätsaxen etc. von Hrn. \Name{Haskell} in der \Go{de-f-I-702}{p. 702} genannten Abhandlung untersucht.}.

\SecHead{\SecMark{1-3-6-s7}{§ 7. Die in der G₁₆₈ enthaltenen Collineationsgruppen G₆, G₄ und G₂₄}}{§ 7.}{Die in der \(G_{168}\) enthaltenen Collineationsgruppen \(G_6\), \(G_4\) und \(G_{24}\).}
In besonders beziehungsreicher Weise gestalten sich die geometrischen Resultate des vorigen Paragraphen aus, wenn wir nun auch noch die 28 Diedergruppen \(G_6\) (cf. \Go{de-f-I-377}{p. 377}), sowie die \(2\cdot 7\) Vierergruppen \(G_4\) und Oktaedergruppen \(G_{24}\) (cf. \Go{de-f-I-382}{p. 382}) in die Betrachtung hineinziehen.

Die einzelne der 28 gleichberechtigten \(G_3\) erwies sich früher mit drei verschiedenen Operationen \(V_2\) der Periode zwei vertauschbar, was sich uns geometrisch so darstellte, dass die beiden Fixpunkte der \(G_3\) durch die fraglichen drei Operationen \(V_2\) unter einander vertauscht wurden\Fn{Man vergl. die geometrischen Erörterungen \Go{de-f-I-378}{p. 378}.}. Wir werden jetzt folgern: Die einzelne Doppeltangente wird durch drei unter den 21 Perspectivitäten in sich transformiert, wobei dann die beiden Berührungspunkte derselben permutiert werden. \emph{Es liegen sonach auf der einzelnen Doppeltangente stets drei Perspectivitätscentren, und es wird diese Tangente insgesamt gerade durch die Collineationen einer in der \(G_{168}\) enthaltenen \(G_6\) in sich übergeführt,} in Übereinstimmung mit den Verhältnissen, die wir früher für die der Doppeltangente zugewiesene Symmetrielinie fanden.

Die einzelne \(V_2\) beteiligte sich aber immer an vier verschiedenen unter den in Rede stehenden 28 gleichberechtigten Diedergruppen \(G_6\). Durch die einzelne harmonische Perspectivität werden also immer zugleich vier Doppeltangenten der \(C_4\) in sich übergeführt, so dass wir jetzt umgekehrt den Satz auszusprechen haben: \emph{Durch das einzelne der 21 Perspectivitätscentren laufen insgesamt je vier Doppeltangenten hindurch.}

Wollen wir beispielsweise auf der zu \(U\) gehörenden durch (2) \Go{de-f-I-707}{p. 707} gegebenen Doppeltangente die drei Perspectivitätscentren berechnen, die alsdann den Collineationen \(T\), \(TU\), \(TU^2\) angehören werden, so bemerke man, dass dieselben offenbar durch die drei unter (3) \Go{de-f-I-708}{p. 708} gegebenen reellen Doppeltangenten ausgeschnitten werden. Durch Auflösung der beiden Gleichungen:
\[\begin{gathered} z_1(\varepsilon^\alpha-\varepsilon^{-\alpha})^2+z_2(\varepsilon^{2\alpha}-\varepsilon^{-2\alpha})^2+z_4(\varepsilon^{4\alpha}-\varepsilon^{-4\alpha})^2=0,\\ z_1+z_2+z_4=0 \end{gathered}\tag{1}\] \NFolio{I}{711}finden wir demnach sofort als Coordinaten der fraglichen drei Centren:
\[\begin{gathered} z_1:z_2:z_4=(\varepsilon^\alpha-\varepsilon^{4\alpha}-\varepsilon^{-4\alpha}+\varepsilon^{-\alpha})\\ :(\varepsilon^{2\alpha}-\varepsilon^\alpha-\varepsilon^{-\alpha}+\varepsilon^{-2\alpha}):(\varepsilon^{4\alpha}-\varepsilon^{2\alpha}-\varepsilon^{-2\alpha}+\varepsilon^{-4\alpha}), \end{gathered}\tag{2}\]
wobei \(\alpha\) nach einander die drei Zahlwerte 1, 2, 4 annehmen soll. Umgekehrt werden durch das unter (2) geschriebene Perspectivitätscentrum ausser den beiden Doppeltangenten (1) noch zwei weitere hindurchgehen. Wir finden, dass dieselben conjugiert imaginär ausfallen; denn eine elementare Rechnung ergiebt als ihre Gleichungen:
\[z_1\cdot\varepsilon^{\pm 2\alpha}(\varepsilon^{4\alpha}-\varepsilon^{-4\alpha})^2+z_2\cdot\varepsilon^{\pm 4\alpha}(\varepsilon^\alpha-\varepsilon^{-\alpha})^2+z_4\cdot\varepsilon^{\pm\alpha}(\varepsilon^{2\alpha}-\varepsilon^{-2\alpha})^2=0.\tag{3}\]

Wir fanden oben (\Go{de-f-I-378}{p. 378}) für die einzelne \(G_6\) ein System von vier Symmetrielinien, die sich gegenüber den Operationen der \(G_6\) gerade so verhalten, wie die vier Symmetriekreise der Diederteilung \(n=3\) bei den bezüglichen Verschiebungen der Kugel in sich. Gehen wir von den Symmetrielinien der \(F_{168}\) zu den ihnen zugeordneten Doppeltangenten der \(C_4\) über, so werden sich dort entsprechende Verhältnisse für die Collineationen der \(G_6\) zeigen. Für dieselbe haben wir erstlich eine ausgezeichnete Doppeltangente, diejenige, welche wir schon bisher der in der \(G_6\) enthaltenen \(G_3\) zugeordnet fanden, sodann aber drei gleichberechtigte Doppeltangenten, deren sechs Berührungspunkte diejenigen Punkte \(b\) sind, welche, auf der \(F_{168}\) betrachtet, auf der zur eben genannten ausgezeichneten Doppeltangente gehörenden Symmetrielinie gelegen sind. Wir haben alsdann den Satz: \emph{Bei den Collineationen der in Rede stehenden \(G_6\) geht die ausgezeichnete Doppeltangente durchweg in sich selbst über, während sich die drei gleichberechtigten Doppeltangenten auf alle sechs Arten permutieren.}

Um auch hier ein Beispiel anzuführen, so gehört zu der aus \(T\) und \(U\) entspringenden \(G_6\) als ausgezeichnete Doppeltangente im Falle unserer Figur die unendlich ferne Gerade (2) p. 307\Sic{k132}, während die drei reellen Doppeltangenten (3) \Go{de-f-I-708}{p. 708} die drei gleichberechtigten sind. Man sieht in der That in \Go{de-fig-1-103}{Fig. 103} \Go{de-f-I-702}{p. 702} direct, wie sich dieselben bei den sechs reellen Collineationen der \(C_4\) unter einander permutieren. Multiplicieren wir die linken Seiten der drei Gleichungen (3) \Go{de-f-I-708}{p. 708} mit einander, so kommt unter Forthebung des Factors \(-7\):
\[(z_1^3+\cdots)+5(z_1^2z_2+\cdots)+6(z_1^2z_4+\cdots)+13z_1z_2z_4=0\FnM.\tag{4}\]\FnT{Durch die Punkte soll angedeutet werden, dass in der einzelnen Klammer neben jedes thatsächlich aufgeführte Glied noch die beiden anderen zu setzen sind, die aus ihm durch die Operationen \(U\) und \(U^2\) entspringen.}
\emph{Diese Gleichung wird offenbar bei den Collineationen der \(G_6\) in sich übergehen, \NFolio{I}{712}und es wird ein Gleiches auch noch von der Gleichung gelten, die aus} (4) \emph{durch Multiplication mit} (2) \Go{de-f-I-707}{p. 707} \emph{entspringt:}
\[(z_1^4+\cdots)+6(z_1^3z_2+\cdots)+11(z_1^2z_2^2+\cdots)+24z_1z_2z_4(z_1+\cdots)=0.\text{ ---}\tag{5}\]

An Vierergruppen gab es innerhalb der \(G_{168}\) zwei Systeme von je sieben solchen \(G_4\), und es beteiligte sich die einzelne \(V_2\) stets an einer einzelnen \(G_4\) jedes Systems. Insgesamt ist also \(V_2\) mit weiteren vier Operationen der Periode zwei vertauschbar, und das heisst nun offenbar geometrisch: \emph{Auf der einzelnen der 21 Perspectivitätsaxen liegen jedesmal vier Perspectivitätscentra, so dass umgekehrt durch jedes Centrum vier solche Axen gehen müssen.} Greifen wir eine einzelne Vierergruppe auf, so werden sich die drei zugehörigen Axen offenbar zu einem Dreieck zusammenlegen, in dem jede Ecke das zur gegenüberliegenden Seite gehörende Centrum ist. Das Verhalten der Seiten dieses Dreiecks gegenüber den Operationen der \(G_4\) werden wir dem Verhalten der drei Symmetriekreise der Viererteilung (\Go{de-fig-1-022}{Fig. 22}, \Go{de-f-I-80}{p. 80}) an die Seite zu stellen haben. \emph{Übrigens werden sich die 21 Axen auf zwei Weisen zu je sieben solchen Dreiecken zusammenordnen lassen.} Diese \(2\cdot 7\) Dreiecke sind dann ihrerseits den \(2\cdot 7\) Oktaedergruppen \(G_{24}\), welche sich innerhalb der \(G_{168}\) finden, in dem Sinne eindeutig zugeordnet, dass das einzelne Dreieck, als ganzes betrachtet, bei den Collineationen seiner \(G_{24}\) in sich übergeht; die Seiten des Dreiecks werden sich dabei auf alle sechs möglichen Weisen permutieren.

Vor allem aber ist es wichtig, betreffs der zwei Systeme von je sieben Oktaedergruppen \(G_{24}\) noch die folgende Betrachtung durchzuführen: Innerhalb der einzelnen \(G_{24}\) sind vier gleichberechtigte \(G_3\) enthalten, welche sich bei Transformation durch die Operationen der \(G_{24}\) auf alle 24 Weisen permutieren. (Sie entsprechen ja den vier Würfeldiagonalen in der Oktaederconfiguration, und diese werden thatsächlich durch die Oktaederdrehungen auf alle Weisen permutiert.) Den \(G_3\) aber sind die Doppeltangenten der \(C_4\) zugeordnet; also der Satz: \emph{Jeder Oktaedergruppe \(G_{24}\) innerhalb der \(G_{168}\) ist ein Quadrupel von Doppeltangenten zugeordnet, die sich bei den Collineationen der \(G_{24}\) auf alle 24 Weisen permutieren. Die 28 Doppeltangenten aber lassen sich auf zwei verschiedene Arten zu je sieben Quadrupeln dieser Art anordnen, so dass die einzelne Doppeltangente jedesmal an einem Quadrupel der einen und an einem Quadrupel der andern Art teilnimmt.}

Über die gegenseitigen Lagerungsverhältnisse der Doppeltangenten eines einzelnen solchen Quadrupels gewinnen wir nun leicht in folgender Weise Aufschluss: Wir greifen eine einzelne Doppeltangente \(t\) auf, welche im Sinne unseres soeben erhaltenen Resultates zur \(G_{24}\) gehören\Sic{k133}. \NFolio{I}{713}Die zu \(t\) gehörende \(G_3\) wird sich dann in der \(G_{24}\) finden; entspringe diese \(G_3\) etwa aus \(V_3\). Auf \(t\) liegen insgesamt drei Perspectivitätscentra, und man bemerkt sofort, dass die drei zugehörigen \(V_2\) in \(G_{24}\) enthalten sind\Fn{Da die Oktaedergruppe Untergruppen \(G_6\) enthält.}. Die einzelne \(V_2\) ist aber infolge der Structur der Oktaedergruppe noch mit \emph{einer} zweiten \(G_3\) innerhalb der \(G_{24}\) vertauschbar, so dass durch das fragliche Centrum von \(V_2\) noch \emph{eine} zweite Tangente des Quadrupels hindurchzieht. Jetzt erinnern wir uns, dass durch dieses Centrum ausser \(t\) insgesamt noch drei Tangenten \(t_1\), \(t_2\), \(t_3\) hindurchziehen, welch' letztere durch Ausübung von \(V_3\) und \(V_3^2\) in \(t_1'\), \(t_2'\), \(t_3'\) bez. \(t_1''\), \(t_2''\), \(t_3''\) übergehen mögen. Unser Quadrupel ist dann offenbar eines von den dreien:
\[(t, t_i, t_i', t_i''),\quad i=1, 2, 3.\tag{6}\]
Aber eines von diesen Quadrupeln wird mit dem unter (5) gegebenen gleichberechtigt sein und gehört wie jenes einem System von 28 gleichberechtigten Quadrupeln an. \emph{Die beiden dann noch bleibenden Quadrupel} (6) \emph{sind nun offenbar gerade diejenigen beiden gesuchten, an denen sich \(t\) beteiligt.}

Sollen wir auch hier ein Beispiel durchrechnen, so wählen wir etwa wieder für \(t\) die unendlich ferne Doppeltangente unserer Figur und haben derselben dann ersichtlich die beiden unter (3) \Go{de-f-I-711}{p. 711} gegebenen Tripel zuzufügen. Sind diese beiden Quadrupel etwa durch \(Q_t=0\) und \(Q_t'=0\) dargestellt, so finden wir nach kurzer Rechnung für \(Q_t\) und \(Q_t'\) die ausführlichen Gestalten:
\[\left\{\begin{aligned} Q_t&=(z_1^4+\cdots)-(1-i\sqrt{7})(z_1^3z_2+\cdots)+\frac{1-i\sqrt{7}}{2}(z_1^2z_2^2+\cdots)\\ &\quad -4z_1z_2z_4(z_1+\cdots),\\ Q_t'&=(z_1^4+\cdots)-(1+i\sqrt{7})(z_1^3z_2+\cdots)+\frac{1+i\sqrt{7}}{2}(z_1^2z_2^2+\cdots)\\ &\quad -4z_1z_2z_4(z_1+\cdots).\text{ ---} \end{aligned}\right.\tag{7}\]

Hiermit findet die geometrische Interpretation der Untergruppen der \(G_{168}\), die sich also durch blosse Benutzung der Doppeltangenten und Perspectivitätsaxen formulieren lässt, ihren Abschluss.

\SecHead{\SecMark{1-3-6-s8}{§ 8. Die drei Arten von Kegelschnitten durch acht Punkte b}}{§ 8.}{Die drei Arten von Kegelschnitten durch acht Punkte \(b\).}
Die Resultate unserer bisherigen Untersuchungen über die Curve vierter Ordnung der \(z_\alpha\) benutzen wir jetzt zu einer Reihe fernerer Entwicklungen, welche uns späterhin namentlich für die Betrachtung der Resolventen des Galois'schen Problems 168\textsuperscript{ten} Grades nützlich sein werden.

\NFolio{I}{714}Wir greifen irgend vier Doppeltangenten unserer \(C_4\) auf, multiplicieren die linken Seiten ihrer Gleichungen mit einander und finden so das fragliche Quadrupel durch eine Gleichung vierten Grades dargestellt, die wir abkürzend durch \(Q=0\) bezeichnen. Dem Viereck \(Q=0\) ist alsdann unsere Curve vierter Ordnung \(f(z_\alpha)=0\) in dem Sinne eingeschrieben, dass die \(C_4\) jede Seite des Vierecks in zwei Punkten \(b\) berührt. Aber man bemerke, dass in demselben Sinne überhaupt jede \(C_4\) des ganzen Büschels
\[Q+\varkappa f=0\tag{1}\]
dem fraglichen Viereck eingeschrieben ist, indem sie gleichzeitig das Viereck \(Q=0\) wieder in den nämlichen acht Punkten \(b\) berührt. Die Frage, die wir hier aufwerfen wollen, ist nun die, ob sich vielleicht im Büschel der Curven vierter Ordnung (1) doppelt zählende Kegelschnitte finden. Einfach gezählt würde ein solcher Kegelschnitt auf dem Viereck \(Q=0\) die acht in Rede stehenden Punkte \(b\) ausschneiden\Fn{Die allgemeinere Theorie der Curven 4\textsuperscript{ter} Ordnung belehrt uns, dass die Frage des Textes in der That für 315 der aus den Doppeltangenten aufzustellenden Quadrupel zu bejahen ist; vergl. z. B. \Name{Clebsch-Lindemann}, \emph{Vorlesungen über Geometrie,} p. 852; wir verfolgen dies indes im Texte nicht weiter.}.

Nun lernten wir im vorigen Paragraphen drei besondere Systeme von Quadrupeln \(Q\) kennen, deren erstes 28 gleichberechtigte, deren letzte je sieben gleichberechtigte Quadrupel umfasste. Als Beispiel für das erste System haben wir für \(Q=0\) die unter (5) \Go{de-f-I-712}{p. 712} explicite gegebene Gleichung einzusetzen. Dieses specielle Quadrupel besteht aus den drei in \Go{de-fig-1-103}{Fig. 103} \Go{de-f-I-702}{p. 702} sichtbaren reellen Doppeltangenten im Verein mit der unendlich fernen Geraden der Ebene und ist der \(G_6\) der reellen Collineationen der \(C_4\) in sich zugeordnet. Da haben wir nun in der Figur direct vor Augen, dass im zugehörigen Büschel der \(C_4\) ein doppelt zählender Kegelschnitt enthalten ist. In der That liegen ja die sechs reellen Punkte \(b\), wie in der Figur angedeutet, auf einem Kreise; dieser geht dann von selbst durch die beiden in Betracht kommenden imaginären Punkte \(b\), welche ja durch die beiden imaginären Kreispunkte gebildet werden. Die Rechnung bestätigt dieses Resultat sofort. Die Gleichung des Kegelschnitts werden wir in der Gestalt:
\[z_1^2+z_2^2+z_4^2+a(z_2z_4+z_4z_1+z_1z_2)=0\tag{2}\]
anzusetzen haben. Weiter tragen wir in (1) für \(Q\) und \(f\) ihre Ausdrücke (5) \Go{de-f-I-712}{p. 712} und (1) \Go{de-f-I-701}{p. 701} ein und haben dann \(\varkappa\) in solcher Weise zu bestimmen, dass \((Q+\varkappa f)\) das Quadrat der linken Seite \NFolio{I}{715}von (2) wird. Das ist, wie man leicht ausrechnet, nur in einer Weise möglich, nämlich für \(\varkappa=6\), \(a=3\):
\[Q+6f=(z_1^2+z_2^2+z_4^2+3z_1z_2+3z_2z_4+3z_4z_1)^2.\]
\emph{Wir erhalten also in}
\[z_1^2+z_2^2+z_4^2+3(z_1z_2+z_2z_4+z_4z_1)=0\tag{3}\]
\emph{einen Kegelschnitt durch die fraglichen acht Punkte \(b\), und dieser Kegelschnitt gehört natürlich selbst wieder einem System von 28 bezüglich der \(G_{168}\) gleichberechtigten Kegelschnitten an.}

Noch sehr viel folgenreicher wird es, wenn wir jetzt die beiden Systeme von je sieben Quadrupeln heranziehen, von denen die in (7) \Go{de-f-I-713}{p. 713} gegebenen \(Q_t\) und \(Q_t'\) Beispiele sind. Auch hier findet sich im einzelnen Büschel der \(C_4\) jedesmal \emph{ein} doppelt zählender Kegelschnitt, indem wir z. B.
\[Q_t-(1-i\sqrt{7})f=\left\{z_1^2+z_2^2+z_4^2-\frac{1-i\sqrt{7}}{2}(z_1z_2+z_2z_4+z_4z_1)\right\}^2\]
sofort bestätigen. Die sieben gleichberechtigten Kegelschnitte gehen aber aus einem unter ihnen durch wiederholte Anwendung der Operation \(S\) hervor\Fn{Man bemerke etwa, dass die Operationen 1, \(S\), \(S^2\), \(\ldots\), \(S^6\) ein Repräsentantensystem für die zugehörige \(G_{24}\) abgeben.}. Also haben wir das nachfolgende wichtige Resultat zu formulieren: \emph{Die 56 Punkte \Sic{k134}der \(C_4\) lassen sich auf zwei verschiedene Arten zu je acht durch sieben gleichberechtigte Kegelschnitte ausschneiden. Die Kegelschnitte der einen Art sind gegeben durch:}
\[\varepsilon^\nu z_1^2+\varepsilon^{2\nu}z_2^2+\varepsilon^{4\nu}z_4^2-\frac{1-i\sqrt{7}}{2}(\varepsilon^{5\nu}z_1z_2+\varepsilon^{3\nu}z_2z_4+\varepsilon^{6\nu}z_4z_1)=0,\tag{4}\]
\emph{diejenigen der anderen Art durch:}
\[\varepsilon^\nu z_1^2+\varepsilon^{2\nu}z_2^2+\varepsilon^{4\nu}z_4^2-\frac{1+i\sqrt{7}}{2}(\varepsilon^{5\nu}z_1z_2+\varepsilon^{3\nu}z_2z_4+\varepsilon^{6\nu}z_4z_1)=0.\tag{5}\]

Wie die zuletzt betrachteten Doppeltangentenquadrupel, so sind die \(2\cdot 7\) Kegelschnitte (4) und (5) den \(2\cdot 7\) Oktaedergruppen \(G_{24}\) eindeutig zugeordnet, und zwar so, \emph{dass der einzelne Kegelschnitt durch die 24 Collineationen seiner \(G_{24}\) in sich übergeführt wird.} Wir stellen uns aber hier sogleich auf den noch allgemeineren Standpunkt, dass wir die linken Seiten der Gleichungen (4) und (5) als \emph{Modulformen siebenter Stufe \((-4)^{\text{ter}}\) Dimension} auffassen. Merken wir uns sogleich für die spätere Anwendung, dass die einzelne dieser Formen im Polygon erstlich an bestimmten acht mit \(\omega=\varrho\) äquivalenten Stellen je einfach, ausserdem aber in allen Spitzen je zweifach verschwindet\Fn{Infolge der bezüglichen Eigenschaft der \(z_\alpha\).}, sonst indessen \NFolio{I}{716}allenthalben endlich und von Null verschieden ist. Die einzelne unserer \(2\cdot 7\) Modulformen wird sich gegenüber den Operationen ihrer \(G_{24}\) je bis auf einen Factor reproducieren. Da indessen die \(G_{24}\) aus einer \(V_4\) und einer \(V_2\) zu erzeugen ist, welche in \(V_4V_2\) eine Operation \(V_3\) liefern, so sieht man leicht, \emph{dass sich die fragliche Form bei den 24 Operationen bis auf das Vorzeichen reproduciert.} Wir werden später leicht erkennen, dass sie überhaupt unverändert bleibt.

\SecHead{\SecMark{1-3-6-s9}{§ 9. Die Berührungscurven dritter Ordnung der C₄. Ausgezeichnetes System derselben}}{§ 9.}{Die Berührungscurven dritter Ordnung der \(C_4\). Ausgezeichnetes System derselben.}
Ein besonders interessanter Teil der Theorie der Curven vierter Ordnung handelt von den \emph{Berührungscurven dritter Ordnung} derselben\Fn{Man vergl. betreffs derselben etwa \Name{Clebsch-Lindemann}, \emph{Vorl. über Geometrie} p. 852, sowie die Entwicklungen über Wurzelfunctionen dritter Ordnung in \Name{Weber}, \emph{Theorie der Abel'schen Functionen vom Geschlechte 3} (Berlin, 1876) p. 119.}. In der Absicht, einzelne derselben für unsere besondere \(C_4\) der \(z_\alpha\) näher zu betrachten, bringen wir vorab folgende allgemeine Sätze in Erinnerung.

Wird eine durch \(f=0\) dargestellte \(C_4\) von der durch \(g=0\) gegebenen \(C_3\) in sechs Punkten einfach berührt, so nennen wir die \(C_3\) eine Berührungscurve der \(C_4\). Für eine nicht zerfallende \(C_4\) können wir stets Berührungscurven \(C_3\) angeben; jedes beliebig aufgegriffene Tripel von Doppeltangenten bildet eine solche. Aber es gelingt leicht, von der einzelnen durch \(g=0\) dargestellten Berührungs-\(C_3\) aus ein ganzes System von \(\infty^3\) derartigen Curven für die \(C_4\) aufzustellen. Es gehen nämlich durch die sechs Berührungspunkte von \(g=0\) insgesamt noch \(\infty^3\) Curven dritter Ordnung der Ebene, da die einzelne \(C_3\) erst durch neun ihrer Punkte bestimmt ist. Dieses System von \(\infty^3\) Curven dritter Ordnung schneidet ausser den sechs Berührungspunkten von \(g=0\) die \(C_4\) noch in \(\infty^3\) ferneren Punktsextupeln, \emph{und jedes solche Sextupel liefert,} wie wir behaupten, \emph{das System der Berührungspunkte für eine gewisse Berührungs-\(C_3\) der Curve vierter Ordnung.}

Sei nämlich \(h=0\) eine beliebige unter den \(\infty^3\) Curven dritter Ordnung durch die sechs Berührungspunkte von \(g=0\), so geht die durch \(h^2=0\) dargestellte \(C_6\) durch die sämtlichen zwölf Schnittpunkte von \(f=0\) und \(g=0\). Dieserhalb lässt sich vermöge einer bekannten Schlussweise der Geometrie die linke Seite der Gleichung \(h^2=0\) in der Gestalt darstellen:
\[h^2=\mathsf{A}(z)\cdot f+\mathsf{B}(z)\cdot g,\tag{1}\]
wobei \(\mathsf{A}\) und \(\mathsf{B}\) ganze homogene Functionen zweiten bez. dritten Grades \NFolio{I}{717}der drei homogenen Coordinaten sind. Hier erblickt man nun aufs leichteste in \(\mathsf{B}=0\) diejenige Berührungs-\(C_3\), welche im Sinne unserer Behauptung zur Curve \(h=0\) gehört.

Nebenher bemerken wir, dass es für eine \(C_4\) insgesamt 64 verschiedene Systeme von je \(\infty^3\) derartigen Berührungscurven \(C_3\) giebt, 36 von gerader, 28 von ungerader Charakteristik, wie man im Anschluss an die Theorie der zugehörigen \(\vartheta\)-Functionen sagt\Fn{Diese Systeme sind zuerst von \Name{Hesse} untersucht worden; siehe dessen Abhandlung: \emph{Über Determinanten und ihre Anwendung in der Geometrie, insbesondere auf Curven vierter Ordnung,} Crelle's Journ. Bd. 49 (1855). Wegen der Beziehung zu den Thetafunctionen vergl. \Name{Clebsch}: \emph{Über die Anwendung der Abel'schen Functionen in der Geometrie,} Cr. Journ. Bd. 63 (1864), sowie \Name{Clebsch-Lindemann} und \Name{Weber} l. c.}. Die 28 Systeme der letzteren Art stehen zu den 28 Doppeltangenten der \(C_4\) in einer charakteristischen Beziehung, worüber man die angegebenen Litteraturnachweise vergleichen wolle. Vor allem aber merken wir uns noch den Satz: \emph{Zwei durch \(\mathsf{B}=0\) und \(g=0\) dargestellte Berührungs-\(C_3\) gehören stets und nur dann demselben Systeme an, wenn \(\mathsf{B}\) und \(g\) einer Gleichung}
\[\mathsf{B}g=h^2-\mathsf{A}f\tag{2}\]
\emph{genügen können oder, was auf dasselbe hinauskommt, wenn die zwölf Berührungspunkte von \(\mathsf{B}=0\) und \(g=0\) auf einer Curve dritter Ordnung \(h=0\) liegen.}

Indem wir jetzt zu unserer speciellen \(C_4\) der \(z_\alpha\) zurückkehren, bemerken wir, dass offenbar auch deren acht Wendedreiecke als Berührungscurven \(C_3\) aufgefasst werden können, wobei dann die sechs Berührungspunkte jeder einzelnen dieser Curven noch zu Paaren an drei Stellen \(c\) coincidieren. Diesen besonderen Berührungscurven soll nun unsere fernere Betrachtung gelten, und wir versehen uns demnach vor allen Dingen mit den Gleichungen derselben. Als erstes Wendedreieck nehmen wir etwa unser Coordinatendreieck der \(z_\alpha\), welches also durch \(z_1z_2z_4=0\) dargestellt ist. Ein zweites entspringt aus ihm durch die Operation \(T\), aus dem so gewonnenen die übrigen sechs durch Ausübung der Operationen \(S\), \(S^2\), \(\ldots\), \(S^6\). Um die entstehenden Formeln in bequemer Gestalt zu haben, schreiben wir
\[\Delta\delta_\infty=7z_1z_2z_4,\]
wobei der Factor \(\Delta\) linker Hand späterhin mit der Discriminante der Modulfunctionen identisch gesetzt werden soll und zur Vereinfachung weiterhin auftretender Formeln aufgenommen wurde. Wir schreiben alsdann weiter \(\delta_\nu(\omega_1, \omega_2)=\delta_\infty(-\omega_2, \omega_1+\nu\omega_2)\), wobei \(\nu\) die Zahlen 0, 1, \(\ldots\), 6 durchlaufen soll. Eine kurze Rechnung ergiebt:
\NFolio{I}{718}\[\left\{\begin{aligned} \Delta\delta_\infty&=+7z_1z_2z_4,\\ \Delta\delta_\nu&=-z_1z_2z_4+\varepsilon^{5\nu}(z_1^3-z_4^2z_2)+\varepsilon^{3\nu}(z_2^3-z_1^2z_4)+\varepsilon^{6\nu}(z_4^3-z_2^2z_1)\\ &\quad -2(\varepsilon^{2\nu}z_1^2z_2+\varepsilon^{4\nu}z_2^2z_4+\varepsilon^\nu z_4^2z_1); \end{aligned}\right.\tag{3}\]
durch Nullsetzen dieser acht Ausdrücke sind dann unsere acht Wendedreiecke dargestellt.

Fügen wir gleich noch an, dass diese acht Dreiecke ohne weiteres den acht gleichberechtigten halbmetacyclischen \(G_{21}\) zugeordnet sind, wie wir denn schon wiederholt sahen, dass \(\Delta\delta_\infty\), als Modulform 7\textsuperscript{ter} Stufe gedeutet, bei allen Operationen
\[\omega'\equiv\frac{\alpha\omega+\beta}{\delta}, \Mod{7}\]
unverändert bleibt. Bei den 168 Collineationen der \(z_\alpha\) bilden die in Rede stehenden 8 Dreiecke eine Permutationsgruppe \(F_{168}\)\Sic{k135}, als deren Erzeugende wir uns merken:
\[\left\{\begin{aligned} S:&\quad \delta_\infty(\omega_1+\omega_2, \omega_2)=\delta_\infty(\omega_1, \omega_2),\quad \delta_\nu(\omega_1+\omega_2, \omega_2)=\delta_{\nu+1}(\omega_1, \omega_2),\\ T:&\quad \delta_\infty(-\omega_2, \omega_1)=\delta_0(\omega_1, \omega_2),\quad \delta_\nu(-\omega_2, \omega_1)=\delta_{-\frac{1}{\nu}}(\omega_1, \omega_2), \end{aligned}\right.\tag{4}\]
wobei in den beiden rechts stehenden Gleichungen die Indices mod. 7 zu nehmen sind.

Es drängt sich nunmehr die Frage auf, zu wieviel verschiedenen unter den 64 Systemen von Berührungs-\(C_3\) die acht Wendedreiecke gehören. \emph{Sie sind, behaupten wir, alle in dem nämlichen Systeme enthalten.} Wir zeigen dies ohne weiteres, indem wir bemerken, dass unsere \(\delta\) die folgende Identität befriedigen:
\[-\frac{1}{7}\Delta\delta_\infty\cdot\Delta\delta_\nu=h_\nu^2(z_\alpha)-(\varepsilon^{6\nu}z_1z_4+\varepsilon^{3\nu}z_4z_2+\varepsilon^{5\nu}z_2z_1)f(z_\alpha),\tag{5}\]
\(h\) dabei abkürzend in der Bedeutung gebraucht:
\[h_\nu(z_\alpha)=z_1z_2z_4+\varepsilon^{3\nu}z_1^2z_4+\varepsilon^{5\nu}z_4^2z_2+\varepsilon^{6\nu}z_2^2z_1.\tag{6}\]
Es giebt also für unsere besondere \(C_4\) der \(z_\alpha\) ein ausgezeichnetes System von Berührungscurven dritter Ordnung\Fn{und zwar von gerader Charakteristik, weil sonst eine der 28 Doppeltangenten vor den anderen ausgezeichnet sein müsste, was, wie wir wissen, bei unserer Curve nicht der Fall ist.}, dasjenige, welches unsere acht Wendedreiecke in sich enthält. \emph{Ein System von Curven dritter Ordnung \(h=0\), das in seinen beweglichen Schnittpunkten mit der \(C_4\) die Berührungspunktsextupel für unser in Rede stehendes System von Berührungs-\(C_3\) ausschneidet, werden wir im Anschluss an} (5) \emph{darstellen durch:}
\[h(z_\alpha)=\varkappa_0z_1z_2z_4+\varkappa_1z_1z_2^2+\varkappa_2z_2z_4^2+\varkappa_4z_4z_1^2=0.\tag{7}\]
In der That bemerkt man sofort durch directe Rechnung, dass jede \NFolio{I}{719}der durch (7) gegebenen \(\infty^3\) Curven dritter Ordnung mit unserer \(C_4\) in den Ecken des Coordinatendreiecks der \(z_\alpha\), wie es sein muss, je zwei Schnittpunkte gemein hat. \emph{Die zur einzelnen Curve \(h(z_\alpha)=0\) gehörende Berührungscurve dritter Ordnung ist dann durch}
\[\begin{gathered} \Delta g=-\varkappa_0^2z_1z_2z_4+(\varkappa_1^2z_1^3+\cdots)-2(\varkappa_1\varkappa_2z_2^2z_4+\cdots)\\ -[(2\varkappa_0\varkappa_1-\varkappa_4^2)z_1z_2^2+\cdots]=0 \end{gathered}\tag{8}\]
\emph{gegeben,} wobei wir die für die linke Seite dieser Gleichung eingeführte Abkürzung \(\Delta g\) in Übereinstimmung mit Formel (5) wählten. Wirklich zeigt man ja sofort durch directe Rechnung das identische Bestehen der Gleichung:
\[-\frac{1}{7}\Delta\delta_\infty\cdot\Delta g=h^2-(\varkappa_1^2z_1z_2+\varkappa_2^2z_2z_4+\varkappa_4^2z_4z_1)\cdot f.\tag{9}\]
Wie sich hier die Gleichungen (3) und (5) unter (7) und (8\Sic{k136}) subsumieren, wird man sofort überblicken. --- Für Gleichung (7) machen wir endlich noch die zusätzliche Bemerkung, dass wir natürlich an Stelle von \(\Delta\delta_\infty=0\) jedes der sieben anderen Wendedreiecke gerade so gut zum Ausgangspunkte für die Construction eines Netzes von \(C_3\) hätten machen können, das dieselben Punktsextupel auf der \(C_4\) ausschneidet wie (7).

\SecHead{\SecMark{1-3-6-s10}{§ 10. Einführung des Modulsystems der Aγ}}{§ 10.}{Einführung des Modulsystems der \(\mathsf{A}_\gamma\).}
Die Entwicklungen des voraufgehenden Paragraphen werden besonders folgenreich, falls wir die \(z_\alpha\) nun wieder als Moduln der siebenten Stufe ansehen wollen. Dieser Annahme gemäss werden wir \(f(z_\alpha)=0\) zu setzen haben, und damit entnehmen wir aus den Gleichungen (5) und (9) des vorigen Paragraphen durch Wurzelziehung:
\[\sqrt{\delta_\infty}\cdot\sqrt{\delta_\nu}=i\sqrt{7}\cdot\frac{h_\nu}{\Delta},\quad \sqrt{\delta_\infty}\cdot\sqrt{g}=i\sqrt{7}\cdot\frac{h}{\Delta}.\tag{1}\]
Es zeigt sich sonach, dass die Producte \(\sqrt{\delta_\infty}\cdot\sqrt{\delta_\nu}\), sowie ganz allgemein \(\sqrt{\delta_\infty}\cdot\sqrt{g}\) Moduln der siebenten Stufe sind. Da knüpfen wir nun unsere weitere Entwicklung an die Frage, ob vielleicht dasselbe von den Factoren \(\sqrt{\delta_\infty}\), \(\sqrt{\delta_\nu}\) etc. einzeln gilt. Thatsächlich werden wir diese Frage im bejahenden Sinne zu beantworten haben: \emph{Die fraglichen Factoren sind, auch einzeln genommen, eindeutige Modulformen, und zwar solche der \(7^{\text{ten}}\) Stufe,} welches letztere wir übrigens erst durch Aufnahme des Bestandteils \(\Delta\) in die Formeln des vorigen Paragraphen bewirkt haben.

Die geschehene Behauptung brauchen wir ersichtlich nur für eine einzelne unter den Grössen \(\sqrt{g}\), etwa für \(\sqrt{\delta_\infty}\) zu beweisen; damit \NFolio{I}{720}gilt sie dann zugleich für alle. Wir gehen zu dem Ende auf die erste Formel (3) \Go{de-f-I-718}{p. 718} zurück und interpretieren im Anschluss an dieselbe \(z_1z_2z_4\Delta^{-1}\) als Modulform siebenter Stufe sechster Dimension, um insbesondere die Null- und Unstetigkeitspunkte derselben auf dem Polygon \(F_{168}\) aufzuzählen. Aber es ist erstlich jedes \(z_\alpha\) im einzelnen Punkte \(c\) einfach Null, während \(\Delta\) dortselbst je siebenfach verschwindet. Überdies kommen noch diejenigen zwölf Nullpunkte hinzu, welche von den Schnittpunkten der \(C_4\) mit \(z_1z_2z_4=0\) herrühren. Bei der bekannten Lage der letzteren ziehen wir sogleich zusammenfassend den Schluss: \(z_1z_2z_4\Delta^{-1}\) wird in den 24 Puncten \(c\) je vierfach unendlich, ausgenommen die drei Eckpunkte des Wendedreiecks \(\Delta\delta_\infty=0\), in welchen letzteren die in Rede stehende Grösse endlich und nicht-verschwindend bleibt; das letztere gilt dann von \(z_1z_2z_4\Delta^{-1}\) zugleich in allen übrigen Punkten des Polygons \(F_{168}\).

Wenn wir nun im Anschluss an diese Überlegung von \(z_1z_2z_4\Delta^{-1}\) durch Wurzelziehung zu
\[\mathsf{A}_0=\sqrt{\frac{z_1z_2z_4}{-\Delta}}\tag{2}\]
übergehen (welche Bezeichnung wir an Stelle von \(\sqrt{\delta_\infty}\) einführen), so haben wir damit nach bekannten Sätzen \emph{eine eindeutige Modulform dritter Dimension} definiert\Fn{Man bemerke z. B., dass \(\mathsf{A}_0^4\Delta\) eine Modulfunction 7\textsuperscript{ter} Stufe ist, welche nur in den Spitzen des Polygons 0 oder \(\infty\) wird; demgemäss ist bekanntlich (cf. \Go{de-f-I-659}{p. 659}) \(\sqrt[4]{\Delta\mathsf{A}_0^4}\) Modulfunction und also \(\mathsf{A}_0\) Modulform.}, welche sich bei Operationen der Hauptcongruenzgruppe siebenter Stufe, vielleicht vom Zeichen abgesehen, reproduciert. Inzwischen werden wir später noch sehen, dass die Modulform \(\mathsf{A}_0\) gegenüber den genannten Operationen direct unverändert bleibt, und wir benennen sie in diesem Sinne schon jetzt als \emph{einen Modul der siebenten Stufe.} Unter Vorbehalt dieses letzteren Nachweises hat sich sonach unsere obige Behauptung betreffs der \(\sqrt{g}\) bestätigt. --- Für die nächsten Entwicklungen ist es übrigens hinreichend, in \(\mathsf{A}_0\) und damit in den \(\sqrt{g}\) überhaupt (eindeutige) Modulformen erkannt zu haben.

Die Modulform \(\mathsf{A}_0\), mit der wir uns jetzt weiter beschäftigen, ist, wie aus der bisherigen Überlegung ohne weiteres hervorgeht, \emph{in den 21 von den Eckpunkten des Coordinatendreiecks der \(z_\alpha\) verschiedenen Punkten \(c\) je zweifach unendlich, in allen übrigen Punkten der \(F_{168}\), die drei rückständigen Punkte \(c\) eingeschlossen, erweist sich \(\mathsf{A}_0\) endlich und nicht-verschwindend. Dass \(\mathsf{A}_0\) einer von acht gleichberechtigten Moduln ist, welche den acht Wendedreiecken und damit den acht \(G_{21}\) eindeutig zugeordnet sind,} wird man sogleich überblicken.

\NFolio{I}{721}Weiter wird man es baldigst als fundamental anerkennen, wenn wir unter allen ferneren Moduln \(\sqrt{g}\) gewisse drei näher in Betracht ziehen, die wir etwa durch Rückgang auf (8) \Go{de-f-I-719}{p. 719} einführen. Indem wir \(\varkappa_0=1\), \(\varkappa_1=\varkappa_2=\varkappa_4=0\) setzen, gewinnen wir in \(\sqrt{g}\) wiederum den Modul \(\mathsf{A}_0\). Nehmen wir jetzt ein zweites Mal \(\varkappa_1=1\), sodann \(\varkappa_2=1\), endlich \(\varkappa_4=1\) und jeweils die drei anderen Grössen verschwindend, so reihen sich dementsprechend dem \(\mathsf{A}_0\) die drei weiteren Moduln an:
\[\mathsf{A}_1=\sqrt{\frac{z_1^3+z_2z_4^2}{\Delta}},\quad \mathsf{A}_2=\sqrt{\frac{z_2^3+z_4z_1^2}{\Delta}},\quad \mathsf{A}_4=\sqrt{\frac{z_4^3+z_1z_2^2}{\Delta}}.\tag{3}\]
Was zunächst die gruppentheoretische Stellung dieser Moduln angeht, so sieht man, dass sie sich von einer Einheitswurzel abgesehen gegenüber der Operation \(S\) reproducieren, durch \(U\) aber permutiert werden. Wir schliessen sofort: \emph{Unsere Grössen gehören einem System von 24 gleichberechtigten Moduln an, die sich in acht, den \(G_{21}\) zugeordnete Tripel zerlegen.} So gehören die drei Moduln (3) mit \(\mathsf{A}_0\) zur nämlichen \(G_{21}\).

Die vier Grössen \(\mathsf{A}_\gamma\) sind bisher nur erst bis aufs Vorzeichen bestimmt, und um in diesem Betracht eine besondere Auswahl zu treffen, werden wir vorab für \(\mathsf{A}_0\) im Anschluss an (2) \Go{de-f-I-702}{p. 702} die bei \(\omega=i\infty\) gültige Annäherung festsetzen:
\[\mathsf{A}_0=\left(\frac{\omega_2}{2\pi}\right)^3\cdot\varkappa^{\frac{5}{6}},\tag{4}\]
wo \(\varkappa\) die schon in den eben citierten Formeln (2) \Go{de-f-I-702}{p. 702} enthaltene numerische Constante ist. Eine analoge Festsetzung für die drei anderen \(\mathsf{A}_\gamma\) aber möge man aus den Formeln:
\[\frac{\mathsf{A}_1}{\mathsf{A}_0}=\frac{z_2}{z_4},\quad \frac{\mathsf{A}_2}{\mathsf{A}_0}=\frac{z_4}{z_1},\quad \frac{\mathsf{A}_4}{\mathsf{A}_0}=\frac{z_1}{z_2}\tag{5}\]
entnehmen. Dieselben entspringen aus (2) und (3) unter Rücksicht auf \(f(z_\alpha)=0\) sehr leicht bis auf die Vorzeichen. Indem wir aber die letzteren wie in Formel (5) wählen, sind die \(\mathsf{A}_\gamma\) nun in der That endgültig bestimmt.

Ihrerseits benutzen wir jetzt die Formeln (5) weiter, um bei dem bekannten Verhalten von \(\mathsf{A}_0\) und \(z_\alpha\) die Null- und Unstetigkeitspunkte der drei anderen \(\mathsf{A}_\gamma\) auf dem Polygon in Erfahrung zu bringen. Wir finden nach kurzer Betrachtung: \emph{In den Punkten \(c\) wird \(\mathsf{A}_\gamma\) je doppelt unendlich, ausgenommen allein die drei Eckpunkte \(c_\alpha\) des Coordinatendreiecks\Fn{\(c_\alpha\) soll der Berührungspunkt der Tangente \(z_\alpha=0\) der \(C_4\) sein.}; \(\mathsf{A}_\gamma\) wird nämlich im Punkte \(c_\gamma\) einfach \(\infty\), im Punkte \(c_{4\gamma}\) zweifach \(\infty\), während es im Punkte \(c_{2\gamma}\) im Grade drei verschwindet.} In allen übrigen Punkten des Polygons ist aber \(\mathsf{A}_\gamma\) endlich und von Null verschieden.

\NFolio{I}{722}Eine noch gleichmässigere Auffassung dieser Verhältnisse bilden wir uns dadurch, dass wir die vier Moduln \(\mathsf{A}_\gamma\) in allen 24 Punkten \(c\) je mit einem zweifachen Unstetigkeitspunkte behaftet denken. Man bemerkt sofort, dass bei dieser Auffassung jedes \(\mathsf{A}_\gamma\) insgesamt \emph{sechs} Nullpunkte auf dem Polygon besitzt: \emph{und zwar liegen dieselben für \(\mathsf{A}_0\) zu Paaren in den drei Punkten \(c_\gamma\), während für \(\mathsf{A}_\gamma\) (mit \(\gamma=1, 2, 4\)) ein Nullpunkt bei \(c_\gamma\), die übrigen fünf bei \(c_{2\gamma}\) vereint liegen.} Abgesehen von den damit gekennzeichneten Null- und Unstetigkeitspunkten giebt es aber auf dem Polygon keine weiteren für unsere Modulformen \(\mathsf{A}_\gamma\).

Nunmehr bilde man sich mit beliebigen Constanten \(\varkappa\) den Ausdruck
\[\varkappa_0\mathsf{A}_0+\varkappa_1\mathsf{A}_1+\varkappa_2\mathsf{A}_2+\varkappa_4\mathsf{A}_4\tag{6}\]
und dividiere selbigen durch \(\mathsf{A}_0\). Der Quotient wird eine algebraische Function der \(F_{168}\) darstellen, und zwar eine solche mit sechs Unstetigkeitspunkten, sofern \(\varkappa_1\), \(\varkappa_2\), \(\varkappa_4\) von Null verschieden sind. Zugleich bemerkt man, dass die fragliche Function nur dann mit einer Constanten (nämlich 0) identisch sein kann, wenn alle vier \(\varkappa=0\) sind; die vier \(\mathsf{A}_\gamma\) sind also, wie wir sagen werden, linear-unabhängig. \emph{In} (6) \emph{haben wir demgemäss ein System von \(\infty^3\) Moduln siebenter Stufe mit sechs beweglichen Nullpunkten gewonnen, und letztere Punktsextupel bilden} (um die Bezeichnungsweise von \Go{de-f-I-562}{p. 562} u. f. zu brauchen) \emph{eine \(\infty^3\)-fache Vollschaar.} Diese Schaar ist uns äusserst bekannt; indem wir nämlich auf Grund von (5) in dem mit Null identisch gesetzten Ausdruck (6) die \(\mathsf{A}\) durch die \(z_\alpha\) ersetzen, gelangen wir zu der unter (7) \Go{de-f-I-718}{p. 718} gegebenen Gleichung \(h(z_\alpha)=0\) zurück. Bei der Bedeutung dieser letzteren Gleichung folgt ohne weiteres: \emph{Das System der Nullpunkte von} (6) \emph{erscheint, auf der \(C_4\) betrachtet, direct mit den Berührungspunktsextupeln unseres ausgezeichneten Systems der Berührungs-\(C_3\) identisch.} Man wird es also als Zweck der Einführung des Modulsystems der \(\mathsf{A}_\gamma\) bezeichnen dürfen, dass wir vermöge dieser Grössen die oft genannte \(\infty^3\)-fache Schaar von Berührungspunktsextupeln in der einfachsten Weise, nämlich durch Nullsetzen des linearen Ausdrucks (6) zur Darstellung bringen können.

Von den mannigfachen, hieran knüpfenden Folgerungen behandeln wir zuvörderst diejenigen, welche uns zu den Formeln des vorigen Paragraphen zurückführen.

\SecHead{\SecMark{1-3-6-s11}{§ 11. Beziehungen zwischen √δ und Aγ. Das Substitutionssystem der Aγ}}{§ 11.}{Beziehungen zwischen \(\sqrt{\delta}\) und \(\mathsf{A}_\gamma\). Das Substitutionssystem der \(\mathsf{A}_\gamma\).}
Nachdem sich soeben für die Darstellung der \(\infty^3\)-fachen Vollschaar der oft genannten Punktsextupel bereits die vier Grössen \(\mathsf{A}_\gamma\) als hinreichend \NFolio{I}{723}erwiesen haben, ziehen wir eine beliebige unter den Modulformen \(\sqrt{g}\) heran. Die sechs Berührungspunkte der durch \(g=0\) gegebenen Berührungs-\(C_3\) (cf. Formel (1) \Go{de-f-I-719}{p. 719}) liefern die Nullpunkte der Form \(\sqrt{g}\), und letztere bilden also eines der Punktsysteme der gemeinten Schaar. Hieraus entnimmt man mühelos, dass sich \(\sqrt{g}\) in der Form (6) darstellen lassen muss, und in der That zieht man aus den Formeln des vorletzten Paragraphen nach kurzer Rechnung:
\[\sqrt{g}=\varkappa_0\mathsf{A}_0+\varkappa_1\mathsf{A}_1+\varkappa_2\mathsf{A}_3+\varkappa_4\mathsf{A}_4.\text{\Sic{k137}}\]
Darin sind die speciellen Formeln enthalten
\[\left\{\begin{aligned} \sqrt{\delta_\infty}&=-i\sqrt{7}\mathsf{A}_0,\\ \sqrt{\delta_\nu}&=\mathsf{A}_0+\varepsilon^{-\nu}\mathsf{A}_1+\varepsilon^{-2\nu}\mathsf{A}_2+\varepsilon^{-4\nu}\mathsf{A}_4, \end{aligned}\right.\tag{1}\]
die übrigens direct aus (5) \Go{de-f-I-718}{p. 718} hervorgehen. \emph{Ihnen zufolge stellen sich die acht Grössen \(\sqrt{\delta}\) in den vier \(\mathsf{A}_\gamma\) vermöge eines Jacobi'schen Schemas dar} (cf. \Go{de-f-I-645}{p. 645}). Wie übrigens beim Übergange von \(\delta\) zu \(\sqrt{\delta}\) die Vorzeichen dieser Moduln siebenter Stufe gewählt sind, geht aus den rechten Seiten der Gleichungen (1) hervor.

Durch zweckmässige Combination der Formeln (1) gelingt es, umgekehrt \emph{die \(\mathsf{A}_\gamma\) durch die Wurzeln \(\sqrt{\delta}\) darzustellen,} und zwar in der folgenden Weise:
\[\left\{\begin{aligned} 7\mathsf{A}_0&=i\sqrt{7}\sqrt{\delta_\infty}=\sum\sqrt{\delta_\nu},\\ 7\mathsf{A}_1&=\sum\varepsilon^\nu\sqrt{\delta_\nu},\\ 7\mathsf{A}_2&=\sum\varepsilon^{2\nu}\sqrt{\delta_\nu},\\ 7\mathsf{A}_4&=\sum\varepsilon^{4\nu}\sqrt{\delta_\nu}, \end{aligned}\right.\tag{2}\]
wobei die Summenzeichen sich auf \(\nu\) beziehen und über die Werte 0, 1, 2, \(\cdots\), 6 auszudehnen sind. Andrerseits kommen die folgenden für die \(\sqrt{\delta}\) bestehenden Identitäten:
\[\sum\varepsilon^{-\nu}\sqrt{\delta_\nu}=0,\quad \sum\varepsilon^{-2\nu}\sqrt{\delta_\nu}=0,\quad \sum\varepsilon^{-4\nu}\sqrt{\delta_\nu}=0.\tag{3}\]

Gegenüber den homogenen Modulsubstitutionen bilden die \(\sqrt{\delta}\) eine Permutationsgruppe, bei der jedoch auch Zeichenwechsel der einzelnen Grössen eintreten werden. Die Ordnung der so entspringenden Gruppe wird übrigens nicht 168, sondern \(2\cdot 168\) sein. In der That haben wir ja nun mit Modulformen \emph{ungerader} Dimension zu thun, die also bei Ausübung der homogenen Operation \(T^2\) einen Zeichenwechsel erfahren. Hiermit erhalten wir auf Grund der Formeln (2) und (1) \NFolio{I}{724}zugleich über das Verhalten der \(\mathsf{A}_\gamma\) bei homogenen Modulsubstitutionen Aufschluss. Ein transformiertes \(\mathsf{A}_\gamma\) drücken wir linear durch die permutierten \(\sqrt{\delta}\), i. e. durch die ursprünglichen \(\sqrt{\delta}\) aus; letztere aber ersetzen wir nach (1) durch lineare Combinationen der ursprünglichen \(\mathsf{A}_\gamma\). Also der Satz: \emph{Die vier Moduln \(\mathsf{A}_\gamma\) reproducieren sich gegenüber homogenen Modulsubstitutionen linear\Fn{Die lineare Reproduction der \(\mathsf{A}_\gamma\) lässt sich auch aus unseren bezüglichen allgemeinen Erörterungen \Go{de-f-I-564}{p. 564} u. f. folgern. Man bemerke, dass die \(\infty^3\)-fache Schaar der Nullpunktsysteme von (6) \Go{de-f-I-722}{p. 722}, als ausgezeichnet, bei den 168 Collineationen der \(C_4\) in sich übergeht.}. Dabei werden sie aber im Gegensatz zu den \(z_\alpha\) als Modulformen ungerader Dimension eine quaternäre Substitutionsgruppe der Ordnung \(2\cdot 168\) bilden, die mit der homogenen \(G_{2\cdot 168}\) holoedrisch isomorph ist\Fn{Man beachte hier allenthalben die Analogie der gegenwärtigen Entwicklungen zu denen über die fünfte Stufe (\Go{de-f-I-643}{p. 643} u. f.). Wir werden auf diese Gesichtspunkte am Schlusse des folgenden Kapitels im Zusammenhang eingehen.}.}

Um das Substitutionssystem der \(\mathsf{A}_\gamma\) zu berechnen, müssen wir etwa die Wirkung der beiden in (1) und (2) \Go{de-f-I-57}{p. 57} fixierten homogenen Substitutionen \(S\) und \(T\) auf die \(\mathsf{A}_\gamma\) bestimmen. Hier bietet zunächst \(S\) nicht die geringste Schwierigkeit. Da \(\delta_\infty\) gegenüber \(S\) invariant ist, so kann \(\mathsf{A}_0\) höchstens noch einen Zeichenwechsel erfahren; indessen wird, wie man unter Gebrauch der Näherungsformel (4) \Go{de-f-I-721}{p. 721} leicht sieht, auch \(\mathsf{A}_0\) direct unverändert bleiben. Nun entspringt weiter das Verhalten von \(\mathsf{A}_1\), \(\mathsf{A}_2\), \(\mathsf{A}_4\) aus (5) \Go{de-f-I-721}{p. 721} unter Benutzung des entsprechenden Verhaltens der \(z_\alpha\); wir finden zusammenfassend:
\[S:\quad \mathsf{A}_0'=\mathsf{A}_0,\quad \mathsf{A}_1'=\varepsilon^{-1}\mathsf{A}_1,\quad \mathsf{A}_2'=\varepsilon^{-2}\mathsf{A}_2,\quad \mathsf{A}_4'=\varepsilon^{-4}\mathsf{A}_4.\tag{4}\]
Umgekehrt folgt hieraus unter Gebrauch von (1) für die \(\sqrt{\delta}\):
\[S:\quad \sqrt{\delta_\infty'}=\sqrt{\delta_\infty},\quad \sqrt{\delta_\nu'}=\sqrt{\delta_{\nu+1}}.\tag{5}\]

Etwas umständlicher ist die Bestimmung der quaternären Substitution \(T\). Wir schreiben uns zuvörderst für die Wirkung von \(T\) auf \(\sqrt{\delta}\) aus (4) \Go{de-f-I-718}{p. 718} die nachfolgenden Ansätze ab:
\[\begin{gathered} \sqrt{\delta_\infty'}=e\sqrt{\delta_0},\\ \sqrt{\delta_1'}=e_1\sqrt{\delta_6},\quad \sqrt{\delta_2'}=e_2\sqrt{\delta_3},\quad \sqrt{\delta_4'}=e_4\sqrt{\delta_5}, \end{gathered}\]
wobei die \(e_\alpha\) die Bedeutung von \(+1\) oder \(-1\) haben. Hier ist, wie wir zunächst behaupten, \(e_1=e_2=e_4=e\). Zum Beweise entnehmen wir aus (1) \Go{de-f-I-723}{p. 723} und (5) \Go{de-f-I-721}{p. 721}:
\[\frac{\sqrt{\delta_1'}}{\sqrt{\delta_\infty'}}=\frac{-1}{i\sqrt{7}}\left(1+\varepsilon^{-1}\frac{z_2'}{z_4'}+\varepsilon^{-2}\frac{z_4'}{z_1'}+\varepsilon^{-4}\frac{z_1'}{z_2'}\right),\tag{6}\]
\NFolio{I}{725}\[\frac{\sqrt{\delta_6}}{\sqrt{\delta_0}} = \frac{1 + \varepsilon\frac{z_2}{z_4} + \varepsilon^2\frac{z_4}{z_1} + \varepsilon^4\frac{z_1}{z_2}}{1 + \frac{z_2}{z_4} + \frac{z_4}{z_1} + \frac{z_1}{z_2}}, \tag{7}\]
während wir auf der anderen Seite identisch
\[\frac{\sqrt{\delta_1'}}{\sqrt{\delta_\infty'}} = \frac{e_1}{e}\frac{\sqrt{\delta_6}}{\sqrt{\delta_0}} \tag{8}\]
haben. Jetzt setze man in der letzten Gleichung \(\omega = i\infty\), wobei von den drei in (7) enthaltenen \(z_\alpha\)-Quotienten der zweite, \(\frac{z_4}{z_1}\), in der höchsten Ordnung \(\infty\) wird, so dass der Wert des Ausdrucks (7) einfach \(\varepsilon^2\) wird. Andrerseits gewinnt man aus (5) \Go{de-f-I-705}{p. 705} für die in (6) enthaltenen \(z_\alpha'\) die Proportion:
\[z_1' : z_2' : z_4' = (\varepsilon^4 - \varepsilon^3) : (\varepsilon^2 - \varepsilon^5) : (\varepsilon - \varepsilon^6),\]
woraus sich sofort berechnet:
\[\frac{z_1'}{z_2'} = \varepsilon^2 + \varepsilon^5, \quad \frac{z_2'}{z_4'} = \varepsilon + \varepsilon^6, \quad \frac{z_4'}{z_1'} = \varepsilon^4 + \varepsilon^3.\]
Also lautet (8) für \(\omega = i\infty\) explicite
\[1 + \varepsilon^{-1}(\varepsilon + \varepsilon^6) + \varepsilon^{-2}(\varepsilon^4 + \varepsilon^3) + \varepsilon^{-4}(\varepsilon^2 + \varepsilon^5) = -\frac{e_1}{e}\cdot\varepsilon^2\cdot i\sqrt{7},\]
wo nun weiter durch Ausrechnung der linken Seite \(e_1 = e\) entspringt. In genau analoger Weise findet man \(e_2 = e\) und \(e_4 = e\). Den Wert von \(e\) aber bestimmt man auf Grund einer schon öfter durchgeführten Überlegung durch die Forderung, dass \(ST\) erst sechsmal wiederholt die Identität giebt. Es findet sich so \(e = +1\) und damit als Permutation \(T\) der \(\sqrt{\delta}\) in fertiger Form:
\[\left\{\begin{aligned} &\sqrt{\delta_\infty'} = \sqrt{\delta_0}, \quad \sqrt{\delta_0'} = -\sqrt{\delta_\infty}, \\ &\sqrt{\delta_1'} = \sqrt{\delta_6}, \quad \sqrt{\delta_2'} = \sqrt{\delta_3}, \quad \sqrt{\delta_4'} = \sqrt{\delta_5}. \end{aligned}\right. \tag{9}\]
Nun verfahren wir nach der oben angegebenen Vorschrift. Wir drücken \(\mathsf{A}_\gamma'\) vermöge (2) und (9) in den ursprünglichen \(\sqrt{\delta}\) aus und sodann diese in den \(\mathsf{A}_\gamma\). Nach kurzer Rechnung finden wir für \(T\):
\[T: \left\{\begin{aligned} -i\sqrt{7}\mathsf{A}_0' &= \mathsf{A}_0 + \mathsf{A}_1 + \mathsf{A}_2 + \mathsf{A}_4, \\ -i\sqrt{7}\mathsf{A}_1' &= 2\mathsf{A}_0 + (\varepsilon^2 + \varepsilon^5)\mathsf{A}_1 + (\varepsilon + \varepsilon^6)\mathsf{A}_2 + (\varepsilon^4 + \varepsilon^3)\mathsf{A}_4, \\ -i\sqrt{7}\mathsf{A}_2' &= 2\mathsf{A}_0 + (\varepsilon + \varepsilon^6)\mathsf{A}_1 + (\varepsilon^4 + \varepsilon^3)\mathsf{A}_2 + (\varepsilon^2 + \varepsilon^5)\mathsf{A}_4, \\ -i\sqrt{7}\mathsf{A}_4' &= 2\mathsf{A}_0 + (\varepsilon^4 + \varepsilon^3)\mathsf{A}_1 + (\varepsilon^2 + \varepsilon^5)\mathsf{A}_2 + (\varepsilon + \varepsilon^6)\mathsf{A}_4. \end{aligned}\right. \tag{10}\]
In (4) und (10) zusammen haben wir jetzt \emph{die Erzeugenden der quaternären Substitutionsgruppe \(G_{2\cdot 168}\) der Modulformen \(\mathsf{A}_\gamma\)}. Es würde \NFolio{I}{726}keinerlei Schwierigkeit haben, von hieraus die gesamte quaternäre Gruppe in übersichtlicher Form herzustellen.

Hier besitzen wir nun alle Mittel, um in den \(\mathsf{A}_\gamma\) thatsächlich Moduln der \emph{siebenten} Stufe zu erkennen. Wir werden die Erzeugenden der homogenen Hauptcongruenzgruppe siebenter Stufe aus \(S\) und \(T\) aufbauen und vermöge (4) und (10) die Wirkung derselben auf die \(\mathsf{A}_\gamma\) berechnen. Die \(\mathsf{A}_\gamma\) erweisen sich direct als unverändert, wie man bei zweckmässigen\Sic{k138} Verfahren ohne viel Rechnung sieht. Immerhin wollen wir doch bemerken, dass uns späterhin andere Mittel zur Verfügung stehen, in den \(\mathsf{A}_\gamma\) auf ganz directem Wege Modulformen der siebenten Stufe zu erkennen.

\SecHead{\SecMark{1-3-6-s12}{§ 12. Die Raumcurve sechster Ordnung der Aγ}}{§ 12.}{Die Raumcurve sechster Ordnung der \(\mathsf{A}_\gamma\).}
Unsere Untersuchungen über das Modulsystem der \(\mathsf{A}_\gamma\) erscheinen in einer besonders übersichtlichen Gestalt, wenn wir auf die Schlusssätze des vorletzten Paragraphen die allgemeinen Erörterungen über Normalcurven \Go{de-f-I-565}{p. 565} u. f. in Anwendung bringen. Im Sinne dieser Erörterungen bilden die Systeme der Nullpunkte der Moduln (6) \Go{de-f-I-722}{p. 722}, wie wir schon betonten, eine \(\infty^3\)-fache Vollschaar von Punktsextupeln, und zwar sind die sechs Punkte dieser Systeme ohne Ausnahme beweglich. Setzen wir also die \(\mathsf{A}_\gamma\) als homogene Coordinaten des Raumes \(R_3\), \emph{so erscheint die Riemann'sche Fläche \(F_{168}\) auf eine eigentlich in diesem Raume gelegene Curve sechster Ordnung eindeutig bezogen, die wir hinfort als die \(C_6\) der \(\mathsf{A}_\gamma\) bezeichnen.}

Über diese Curve ziehen wir aus den voraufgehenden Entwicklungen ohne weiteres die nachfolgenden Sätze: Die \(C_6\) der \(\mathsf{A}_\gamma\) ist durch Vermittlung der Riemann'schen Fläche \(F_{168}\) eindeutig auf die \(C_4\) der \(z_\alpha\) bezogen; ihre rationale Darstellung erfährt diese Beziehung durch die schon unter (5) \Go{de-f-I-721}{p. 721} aufgestellten Formeln:
\[\frac{\mathsf{A}_1}{\mathsf{A}_0} = \frac{z_2}{z_4}, \quad \frac{\mathsf{A}_2}{\mathsf{A}_0} = \frac{z_4}{z_1}, \quad \frac{\mathsf{A}_4}{\mathsf{A}_0} = \frac{z_1}{z_2}. \tag{1}\]
Eine directe Darstellung der \(C_6\) zu liefern behalten wir uns für den nächsten Paragraphen vor. Die \(C_6\) der \(\mathsf{A}_\gamma\) geht durch 168 verschiedene Collineationen des Raumes \(R_3\) in sich über. Die Erzeugenden dieser Collineationsgruppe sind in den Formeln (4) und (10) des vorigen Paragraphen gegeben. Auf die Zahl von 168 Collineationen kommen wir hier übrigens deshalb zurück, weil geometrische Bedeutung bei unserem Ansatze ja nur den Quotienten der \(\mathsf{A}_\gamma\) zukommt, und also ein gleichzeitiger Zeichenwechsel der \(\mathsf{A}_\gamma\) jeden Punkt des \(R_3\) an seiner Stelle lässt. Dass endlich die Punktsextupel, in welchen die \(C_4\) der \(z_\alpha\) von \NFolio{I}{727}den Berührungs-\(C_3\) des ausgezeichneten Systems berührt wird, auf der \(C_6\) diejenigen Punktsysteme werden, welche durch die Ebenen des \(R_3\) der \(\mathsf{A}_\gamma\) ausgeschnitten werden, ist bei der Art, wie wir die \(C_6\) eingeführt haben, von vornherein selbstverständlich.

Vor allen Dingen aber gestatten jetzt unsere Sätze über das Verschwinden der Formen \(\mathsf{A}_\gamma\) eine elegante Deutung. Die durch \(\mathsf{A}_0 = 0\) dargestellte Ebene wollen wir eine \emph{Hauptebene} im Raume \(R_3\) der \(\mathsf{A}_\gamma\) nennen. Gegenüber den 168 Collineationen giebt es dann insgesamt \emph{acht} gleichberechtigte Hauptebenen, als deren Gleichungen wir aus den Formeln (10) und (4) des vorigen Paragraphen
\[\mathsf{A}_0 = 0, \quad \mathsf{A}_0 + \varepsilon^{-\nu}\mathsf{A}_1 + \varepsilon^{-2\nu}\mathsf{A}_2 + \varepsilon^{-4\nu}\mathsf{A}_4 = 0 \tag{2}\]
entnehmen. Die sechs Nullpunkte von \(\mathsf{A}_0\) lagen zu Paaren vereint an den drei Stellen \(c_1\), \(c_2\), \(c_4\); also der Satz: \emph{Jede der Hauptebenen berührt die \(C_6\) in drei getrennt liegenden Punkten, und die Gesamtheit der so entspringenden \(3 \cdot 8\) Berührungspunkte liefert uns direct das System der \(24\) Punkte \(c\) auf der \(C_6\).}

Die durch \(\mathsf{A}_1 = 0\), \(\mathsf{A}_2 = 0\), \(\mathsf{A}_4 = 0\) dargestellten Ebenen des \(R_3\) sollen \emph{Nebenebenen} genannt werden. Bei den 168 Collineationen gewinnen wir dann insgesamt 24 Nebenebenen, die mit einander gleichberechtigt sind, und deren Gleichungen wir mühelos aus (10) \Go{de-f-I-725}{p. 725} abschreiben könnten. Bei der Lage der Nullpunkte der einzelnen Form \(\mathsf{A}_\gamma\) entspringt das Resultat: \emph{Die einzelne Nebenebene hat an einer bestimmten Stelle \(c\) fünf consecutive Schnittpunkte mit der \(C_6\) gemein, berührt letztere daselbst also vierfach, und schneidet alsdann noch einen weiteren Punkt \(c\) auf der \(C_6\) aus.}

Im Verfolg dieses Satzes kommen wir für die 24 Nebenebenen zu einer ganz analogen Anordnung, wie wir sie für die 24 Wendetangenten der \(C_4\) der \(z_\alpha\) kennen lernten. Es zeigt sich, dass dem einzelnen von einer Hauptebene ausgeschnittenen Tripel von Punkten \(c\) der \(C_6\) je ein Tripel von Nebenebenen zugeordnet ist. Selbiges bildet mit der bezüglichen Hauptebene ein \emph{Tetraeder, und derartiger Tetraeder haben wir offenbar acht gleichberechtigte, die den acht halbmetacyclischen \(G_{21}\) in wohlbekannter Weise zugeordnet sind.} Eines unter diesen Tetraedern ist unser Coordinatentetraeder der \(\mathsf{A}_\gamma\), und letzteres wird in sich übergeführt durch die \(G_{21}\) der Operationen
\[\omega' \equiv \frac{\alpha\omega + \beta}{\delta}, \Mod{7}. \tag{3}\]

Einer im folgenden Paragraphen durchzuführenden Anwendung wegen benennen wir diejenigen Eckpunkte der in Rede stehenden Tetraeder, die den Hauptebenen gegenüber liegen, als die \emph{acht Hauptpunkte}, während demgegenüber die 24 anderen Eckpunkte als die \NFolio{I}{728}24 \emph{Nebenpunkte} zu bezeichnen sein würden. Die Coordinaten des dem Tetraeder der \(\mathsf{A}_\gamma\) angehörenden Hauptpunktes sind
\[\mathsf{A}_0 : \mathsf{A}_1 : \mathsf{A}_2 : \mathsf{A}_4 = 1 : 0 : 0 : 0, \tag{4}\]
die Coordinaten der sieben übrigen Hauptpunkte berechnen sich von hier aus durch zweckmässigen Gebrauch von (4) und (10) \Go{de-1-3-6-s11}{§ 11} zu:
\[\mathsf{A}_0 : \mathsf{A}_1 : \mathsf{A}_2 : \mathsf{A}_4 = 1 : 2\varepsilon^{-\nu} : 2\varepsilon^{-2\nu} : 2\varepsilon^{-4\nu}. \tag{5}\]
Man bemerkt schliesslich ohne weiteres, dass die 24 Nebenpunkte die Punkte \(c\) der Curve sechster Ordnung sind, während die acht Hauptpunkte überhaupt nicht auf der \(C_6\) gelegen sind.

\SecHead{\SecMark{1-3-6-s13}{§ 13. Directe Darstellung der C₆ der Aγ. Die C₆ als Kegelspitzencurve eines Bündels von Flächen zweiter Ordnung}}{§ 13.}{Directe Darstellung der \(C_6\) der \(\mathsf{A}_\gamma\). Die \(C_6\) als Kegelspitzencurve eines Bündels von Flächen zweiter Ordnung.}
Wir haben bislang die \(C_6\) der \(\mathsf{A}_\gamma\) noch nicht direct algebraisch dargestellt und wollen jetzt zum Schluss die Ableistung dieser Aufgabe im Zusammenhang mit einer sehr interessanten geometrischen Entwicklung bringen, welch' letztere uns die eindeutige Beziehung der \(C_6\) der \(\mathsf{A}_\gamma\) auf die \(C_4\) der \(z_\alpha\) in ganz neuem Lichte erscheinen lässt.

Vorab entwickeln wir uns aus (1) \Go{de-f-I-726}{p. 726} im Verein mit \(f(z_\alpha) = 0\) die folgenden vier zwischen den Modulformen \(\mathsf{A}_\gamma\) identisch bestehenden Relationen:
\[\left\{\begin{aligned} &\mathsf{A}_0^3 = \mathsf{A}_1\mathsf{A}_2\mathsf{A}_4, \\ &\mathsf{A}_0\mathsf{A}_1^2 + \mathsf{A}_1\mathsf{A}_4^2 + \mathsf{A}_2\mathsf{A}_0^2 = 0, \\ &\mathsf{A}_0\mathsf{A}_2^2 + \mathsf{A}_2\mathsf{A}_1^2 + \mathsf{A}_4\mathsf{A}_0^2 = 0, \\ &\mathsf{A}_0\mathsf{A}_4^2 + \mathsf{A}_4\mathsf{A}_2^2 + \mathsf{A}_1\mathsf{A}_0^2 = 0. \end{aligned}\right. \tag{1}\]
Die erste unter ihnen entspringt aus (1) \Go{de-f-I-726}{p. 726} direct; zur Ableitung der andern drei Relationen dividiere man \(f(z_\alpha) = 0\) der Reihe nach durch die drei Glieder von \(f\) und ersetze die \(z_\alpha\)-Quotienten auf Grund von (1) \Go{de-f-I-726}{p. 726} durch die \(\mathsf{A}_\gamma\). Die Gleichungen (1) werden wir als \emph{Flächen dritter Ordnung} im Raume der \(\mathsf{A}_\gamma\) interpretieren und bemerken, \emph{dass die \(C_6\) der \(\mathsf{A}_\gamma\) auf jeder einzelnen unter diesen Flächen vollständig gelegen ist.} Aber es entspringt hier die Frage, ob die \(C_6\) durch diese vier Flächen \emph{rein} ausgeschnitten wird oder nicht. Ohne hierüber auf directem Wege zu entscheiden, bringen wir hier vielmehr die in Aussicht genommene geometrische Entwicklung, welche uns alsdann die Entscheidung über die aufgeworfene Frage an die Hand giebt\Fn{Die allgemeine Theorie, auf welche wir hier Bezug nehmen, rührt von \Name{Hesse} her, der sie in den beiden Abhandlungen: \emph{Über Determinanten und ihre} \emph{Anwendung in der Geometrie}, \emph{Über Doppeltangenten der ebenen Curve vierter Ordnung}, Cr. Journal Bd. 49, 1855 entwickelt hat. Wir kleiden übrigens die Hesse'sche Theorie sogleich in die Bezeichnungsweisen und Voraussetzungen ein, wie sie im Texte vorliegen.}.

\NFolio{I}{729}Wir haben am Schlusse des vorigen Paragraphen die Coordinaten der acht Hauptpunkte im Raume der \(\mathsf{A}_\gamma\) angegeben (Formel (4) und (5) \Go{de-1-3-6-s12}{§ 12}) und stellen jetzt die Behauptung auf, \emph{dass diese acht Punkte die Grundpunkte eines Bündels von Flächen zweiter Ordnung sind.} Ohne in diesem Betracht allgemeine Sätze als bekannt vorauszusetzen, geben wir vielmehr direct in:
\[2\mathsf{A}_0\mathsf{A}_4 - \mathsf{A}_2^2 = 0, \quad 2\mathsf{A}_0\mathsf{A}_1 - \mathsf{A}_4^2 = 0, \quad 2\mathsf{A}_0\mathsf{A}_2 - \mathsf{A}_1^2 = 0 \tag{2}\]
drei offenbar nicht demselben Büschel angehörende Flächen zweiter Ordnung, deren jede zufolge leichter Rechnung durch die sämtlichen acht Hauptpunkte hindurchgeht. Indem wir also in den \(z_1 : z_2 : z_4\) zunächst nichts weiter als beliebig variabele Parameter sehen, haben wir in
\[z_1(2\mathsf{A}_0\mathsf{A}_4 - \mathsf{A}_2^2) + z_2(2\mathsf{A}_0\mathsf{A}_1 - \mathsf{A}_4^2) + z_4(2\mathsf{A}_0\mathsf{A}_2 - \mathsf{A}_1^2) = 0 \tag{3}\]
direct das Flächenbündel hingeschrieben, dessen Existenz wir behaupteten.

Was die Gestalt der drei Flächen (2) anlangt, so erkennt man in ihnen leicht Kegel 2\textsuperscript{ten} Grades, welche bez. die drei unter den Ecken des Coordinatentetraeders befindlichen Nebenpunkte zu Spitzen haben, während sie im übrigen jeweils die Hauptebene \(\mathsf{A}_0 = 0\) und eine der Nebenebenen \(\mathsf{A}_\gamma = 0\) in charakteristischer Weise berühren. Im Anschluss hieran wollen wir jetzt ganz allgemein die unter den Flächen des Bündels (3) befindlichen Kegel verfolgen. Damit werden wir, wie man gleich sehen wird, für \(z_1 : z_2 : z_4\) \emph{eine} Bedingung erhalten, so dass es im Bündel (3) im ganzen \(\infty^1\) Kegel giebt. Was aber das Wichtigste ist, die Spitzen dieser Kegel werden im Raume der \(\mathsf{A}_\gamma\) eine einfach unendliche Mannigfaltigkeit d. i. eine \emph{Curve} bilden. Wir bezeichnen dieselbe als \emph{die zum Bündel \((3)\) gehörende Kegelspitzencurve.}

Um die Gleichungen der so gemeinten Curve \(C\) zu gewinnen, erinnern wir daran, dass, falls \(F(\mathsf{A}_\gamma) = 0\) einen Kegel darstellt, für dessen Spitze die vier Ableitungen \(\frac{\partial F}{\partial \mathsf{A}_\gamma} = 0\) zu gleicher Zeit verschwinden. Indem wir diese vier Ableitungen für (3) bilden und mit Null identisch setzen, entspringt das System der vier Gleichungen:
\NFolio{I}{730}\[\begin{array}{rrrl} z_1\mathsf{A}_4 & + z_2\mathsf{A}_1 & + z_4\mathsf{A}_2 & = 0, \\ & z_2\mathsf{A}_0 & - z_4\mathsf{A}_1 & = 0, \\ -z_1\mathsf{A}_2 & & + z_4\mathsf{A}_0 & = 0, \\ z_1\mathsf{A}_0 & - z_2\mathsf{A}_4 & & = 0. \end{array} \tag{4}\]
Hier erhalten wir nun durch Elimination der \(\mathsf{A}\) die Discriminante von (3) in der Gestalt:
\[\begin{vmatrix} 0, & z_1, & z_2, & z_4 \\ z_1, & -z_2, & 0, & 0 \\ z_2, & 0, & -z_4, & 0 \\ z_4, & 0, & 0, & -z_1 \end{vmatrix} = 0. \tag{5}\]
Wenn wir aber jetzt die \(z_\alpha\) als homogene Coordinaten einer Ebene deuten, so stellt (5) \emph{eine Curve vierter Ordnung \(C_4\)} in dieser Ebene dar, und wir haben ohne weiteres den Satz: \emph{Jedem Punkte dieser \(C_4\) entspricht eindeutig ein Kegel \((3)\) und damit ein Punkt der Kegelspitzencurve \(C\) und umgekehrt.} Die Gleichungen dieser letzteren Curve \(C\) aber entspringen einfach durch Elimination der \(z_\alpha\) aus (4) in Gestalt der mit Null identisch gesetzten Matrix:
\[\begin{vmatrix} \mathsf{A}_4, & \mathsf{A}_1, & \mathsf{A}_2 \\ 0, & \mathsf{A}_0, & -\mathsf{A}_1 \\ -\mathsf{A}_2, & 0, & \mathsf{A}_0 \\ \mathsf{A}_0, & -\mathsf{A}_4, & 0 \end{vmatrix} = 0, \tag{6}\]
die wir also, ausführlich geschrieben, in die vier Gleichungen zu spalten haben:
\[\begin{gathered} \begin{vmatrix} 0, & \mathsf{A}_0, & -\mathsf{A}_1 \\ -\mathsf{A}_2, & 0, & \mathsf{A}_0 \\ \mathsf{A}_0, & -\mathsf{A}_4, & 0 \end{vmatrix} = 0, \quad \begin{vmatrix} \mathsf{A}_4, & \mathsf{A}_1, & \mathsf{A}_2 \\ 0, & \mathsf{A}_0, & -\mathsf{A}_1 \\ \mathsf{A}_0, & -\mathsf{A}_4, & 0 \end{vmatrix} = 0, \\ \begin{vmatrix} \mathsf{A}_4, & \mathsf{A}_1, & \mathsf{A}_2 \\ 0, & \mathsf{A}_0, & -\mathsf{A}_1 \\ -\mathsf{A}_2, & 0, & \mathsf{A}_0 \end{vmatrix} = 0, \quad \begin{vmatrix} \mathsf{A}_4, & \mathsf{A}_1, & \mathsf{A}_2 \\ -\mathsf{A}_2, & 0, & \mathsf{A}_0 \\ \mathsf{A}_0, & -\mathsf{A}_4, & 0 \end{vmatrix} = 0. \end{gathered} \tag{7}\]

Um jetzt zum Schluss zu kommen, rechnen wir uns die Determinanten (5) bez. (7) explicite aus. An Stelle von (5) erhalten wir:
\[z_1^3z_4 + z_4^3z_2 + z_2^3z_1 = 0. \tag{8}\]
Also das Resultat: \emph{Die auf die Kegelspitzencurve wechselweise eindeutig bezogene ebene \(C_4\) ist unsere wohlbekannte \(C_4\) der \(z_\alpha\).} Berechnen wir andrerseits die vier Gleichungen (7), welche die Kegelspitzencurve rein darstellen, ausführlich, so kommen wir gerade auf die vier Relationen (1) \NFolio{I}{731}zurück. Also das fernere Resultat: \emph{Die \(C_6\) der \(\mathsf{A}_\gamma\) ist entweder ein Bestandteil der Kegelspitzencurve oder mit der letzteren geradezu identisch, je nachdem die vier Gleichungen \((1)\) zur Darstellung der \(C_6\) noch nicht hinreichend sind oder diese Curve rein darstellen.} Von diesen beiden Fällen ist jedoch nur der letztere möglich, denn die Kegelspitzencurve ist ja durch Vermittlung der \(C_4\) der \(z_\alpha\) auf die \(C_6\) der \(\mathsf{A}_\gamma\) \emph{wechselweise} eindeutig bezogen\Fn{Man kann übrigens den nämlichen Schluss auch dadurch ziehen, dass man durch zweckmässige Untersuchung der Gleichungen (6) in der Kegelspitzencurve eine Raumcurve sechster Ordnung erkennt.}. \emph{Somit ist unsere Curve sechster Ordnung der \(\mathsf{A}_\gamma\) die Kegelspitzencurve des Bündels \((3)\) von Flächen zweiter Ordnung, und als solche wird sie durch die Relationen \((1)\) rein dargestellt.}

Die gegenseitige Beziehung der beiderlei Curven auf einander kann man jetzt leicht durch Auflösung der Gleichungen (4) darstellen. Wir können offenbar die \(\mathsf{A}_\gamma\) auf vier verschiedene Arten mit ganzen rationalen Functionen dritten Grades der \(z_\alpha\) proportional setzen, wie wir umgekehrt die \(z_\alpha\) auf sechsfache Weise mit ganzen rationalen Functionen zweiten Grades der \(\mathsf{A}_\gamma\) proportional finden. Aber alle diese Proportionen lassen sich vermöge (1) und (7) aus (1) \Go{de-f-I-726}{p. 726} herleiten, bringen uns also nichts Neues.

\ShortRule
Die Theorie der Modulsysteme \(z_\alpha\) und \(\mathsf{A}_\gamma\) der siebenten Stufe schliessen wir hiermit ab; sie wird sich in der vorgelegten Form als völlig ausreichend für die Behandlung des bezüglichen Galois'schen Problems erweisen.

\clearpage
\UnitStart{1-3-7}{3}{III, 7. Das Galois'sche Problem 168ten Grades und seine Resolventen 8ten und 7ten Grades. – Schlussbemerkungen}{4}
\NFolio{I}{732}\ChapNo{Siebentes Kapitel.}\ChapTitle{Das Galois'sche Problem 168\textsuperscript{ten} Grades und seine Resolventen 8\textsuperscript{ten} und 7\textsuperscript{ten} Grades. --- Schlussbemerkungen.}
Die ausführliche Begründung der zur Stufe \(q = 7\) gehörenden Modulsysteme \(z_\alpha\) und \(\mathsf{A}_\gamma\), die wir im vorigen Kapitel gaben, gestattet uns jetzt, verhältnismässig mühelos das Galois'sche Problem 168\textsuperscript{ten} Grades anzusetzen, welches zur Hauptcongruenzgruppe \(\Gamma_{168}\) gehört. Sofern wir nur auf die Primzahlstufen sehen, ist dieses Problem das nächste in der Reihe der Probleme, die sich an das Ikosaederproblem (\(q = 5\)) anreihen. Wie übrigens dort zur expliciten Kenntnisnahme der Ikosaedergleichung eine Reihe \emph{invariantentheoretischer} Schlüsse diente („Ikos.“ p. 56), so werden wir auf ganz analogem Wege auch hier bei der Gleichung 168\textsuperscript{ten} Grades verfahren. Die Zerlegung der endlichen \(G_{168}\), wie wir sie früher kennen lernten, giebt uns alsdann weiter den Überblick über die \emph{Resolventen} des in Rede stehenden Galois'schen Problems. Von diesen Resolventen werden wir zur expliciten Untersuchung natürlich nur die niedersten heranziehen. Es ist das erstens eine solche vom Grade acht, diejenige nämlich, welche den acht gleichberechtigten halbmetacyclischen \(G_{21}\) entspricht. Sodann haben wir den zwei Systemen von je sieben gleichberechtigten \(G_{24}\) entsprechend zwei Resolventen siebenten Grades, und die Existenz dieser Resolventen giebt dem Galois'schen Satze (\Go{de-f-I-490}{p. 490}) zufolge der Stufe \(q = 7\) das besondere Interesse, welches dieselbe vor der allgemeinen Primzahlstufe \(q > 11\) voraushat.

\SecHead{\SecMark{1-3-7-s1}{§ 1. Die drei Covarianten der ternären biquadratischen Form f(zα)}}{§ 1.}{Die drei Covarianten der ternären biquadratischen Form \(f(z_\alpha)\).}
Unsere biquadratische ternäre Form
\[f(z_\alpha) = z_1^3z_4 + z_4^3z_2 + z_2^3z_1 \tag{1}\]
geht, wie wir oben (\Go{de-f-I-702}{p. 702}) fanden, bei Ausübung der 168 ternären \(z_\alpha\)-Substitutionen (7) \Go{de-f-I-705}{p. 705}, welche die Determinante Eins hatten, unverändert in sich selbst über; dabei denken wir fortan, wie gleich betont sein mag, die drei \(z_\alpha\) als unabhängig veränderliche Grössen und werden dieselben erst wieder in \Go{de-1-3-7-s2}{§ 2}, indem wir \(f = 0\) setzen, mit \NFolio{I}{733}unseren Moduln der 7\textsuperscript{ten} Stufe identificieren. Nach den Elementen der Invariantentheorie wird notwendig jede mit \(f(z_\alpha)\) covariante Form gleichfalls bei den 168 Substitutionen der \(z_\alpha\) unverändert erhalten bleiben. Indem wir also die bezüglichen Hülfsmittel der Invariantentheorie zur Verwendung bringen, werden wir von \(f(z_\alpha)\) aus neue Formen kennen lernen, welche die in Rede stehende Eigenschaft mit \(f(z_\alpha)\) teilen.

Eine Covariante von \(f(z_\alpha)\) ist aber erstlich die \emph{Hesse'sche Determinante} der Form \(f\), für welche wir die Bezeichnung einführen wollen:
\[54\mathsf{X}(z_1, z_2, z_4) = \begin{vmatrix} \frac{\partial^2 f}{\partial z_1^2}, & \frac{\partial^2 f}{\partial z_1 \partial z_2}, & \frac{\partial^2 f}{\partial z_1 \partial z_4} \\ \frac{\partial^2 f}{\partial z_1 \partial z_2}, & \frac{\partial^2 f}{\partial z_2^2}, & \frac{\partial^2 f}{\partial z_2 \partial z_4} \\ \frac{\partial^2 f}{\partial z_1 \partial z_4}, & \frac{\partial^2 f}{\partial z_2 \partial z_4}, & \frac{\partial^2 f}{\partial z_4^2} \end{vmatrix}. \tag{2}\]
Der Factor 54 ist linker Hand aufgenommen, damit \(\mathsf{X}(z_\alpha)\) in ausgerechneter Form möglichst einfach ausfällt. Man findet nämlich nach kurzer Zwischenrechnung:
\[\mathsf{X}(z_1, z_2, z_4) = 5z_1^2z_2^2z_4^2 - z_1z_4^5 - z_4z_2^5 - z_2z_1^5. \tag{3}\]
Um sogleich von der geometrischen Bedeutung der durch \(\mathsf{X}(z_\alpha) = 0\) dargestellten \(C_6\) zu handeln, insoweit wir dieselbe nötig haben, so wolle man zunächst durch eine leichte Rechnung zeigen, dass diese \(C_6\) jedenfalls die \(C_4\) der \(z_\alpha\) nicht als einen Bestandteil enthält. Demgemäss wird die \(C_6\) auf der \(C_4\) ein System von 24 Punkten ausschneiden, und dieses Punktsystem muss ersichtlich durch alle 168 Collineationen in sich übergeführt werden. Es giebt aber auf unserer \(C_4\) nach der \Go{de-f-I-696}{p. 696} durchgeführten Überlegung nur ein einziges derartiges Punktsystem, nämlich das der Punkte \(c\). Also haben wir den Satz: \emph{Die durch Nullsetzen der Form \((3)\) gegebene ebene Curve sechster Ordnung schneidet auf der \(C_4\) der \(z_\alpha\) die 24 Punkte \(c\) aus} (was übrigens auf einen wohlbekannten Satz aus der analytischen Geometrie zurückkommt).

Des ferneren bilden wir uns etwa die Covariante:
\[9\Phi(z_1, z_2, z_4) = \begin{vmatrix} \frac{\partial^2 f}{\partial z_1^2}, & \frac{\partial^2 f}{\partial z_1 \partial z_2}, & \frac{\partial^2 f}{\partial z_1 \partial z_4}, & \frac{\partial \mathsf{X}}{\partial z_1} \\ \frac{\partial^2 f}{\partial z_2 \partial z_1}, & \frac{\partial^2 f}{\partial z_2^2}, & \frac{\partial^2 f}{\partial z_2 \partial z_4}, & \frac{\partial \mathsf{X}}{\partial z_2} \\ \frac{\partial^2 f}{\partial z_4 \partial z_1}, & \frac{\partial^2 f}{\partial z_4 \partial z_2}, & \frac{\partial^2 f}{\partial z_4^2}, & \frac{\partial \mathsf{X}}{\partial z_4} \\ \frac{\partial \mathsf{X}}{\partial z_1}, & \frac{\partial \mathsf{X}}{\partial z_2}, & \frac{\partial \mathsf{X}}{\partial z_4}, & 0 \end{vmatrix}, \tag{4}\]
deren ausgerechnete Gestalt\Fn{Die ausgerechnete Form der Covariante \(\Phi\), sowie des sogleich anzugebenden \(\Psi\) ist von Hrn. \Name{Gordan} veröffentlicht worden; man sehe dessen Arbeit: \emph{Über die typische Darstellung der ternären biquadratischen Form \(f(z_\alpha)\)}, Math. Ann. Bd. 17 p. 372 (1880). In den Formeln (5) u. s. w. des Textes bringen wir übrigens eine schon von \Go{de-f-I-711}{p. 711} gewohnte Abkürzung in Anwendung.} die nachfolgende ist:
\NFolio{I}{734}\[\begin{aligned} \Phi(z_1, z_2, z_4) &= z_1^{14} + z_2^{14} + z_4^{14} - 34z_1z_2z_4(z_1^{10}z_4 + \cdots) - 250z_1z_2z_4(z_1^8z_2^3 + \cdots) \\ &+ 375z_1^2z_2^2z_4^2(z_1^6z_4^2 + \cdots) + 18(z_1^7z_2^7 + \cdots) + 126z_1^3z_2^3z_4^3(z_1^3z_2^2 + \cdots). \end{aligned}\text{\Sic{k356}} \tag{5}\]
Hier sieht man wieder direct, dass \(\Phi\) jedenfalls nicht die Form \(f(z_\alpha)\) als Factor enthält, und dass demgemäss die durch \(\Phi = 0\) dargestellte Curve vierzehnter Ordnung die \(C_4\) der \(z_\alpha\) nicht als Bestandteil enthält. Die \(C_{14}\) wird also die \(C_4\) in einem gegenüber der \(G_{168}\) invarianten System von 56 Punkten schneiden, und dass dieses nur aus den Punkten \(b\) der \(C_4\) bestehen kann, ist von \Go{de-f-I-696}{p. 696} her bekannt. Also der Satz: \emph{Die durch \(\Phi = 0\) dargestellte \(C_{14}\) schneidet auf der \(C_4\) die 56 Punkte \(b\), d. i. die Berührungspunkte der 28 Doppeltangenten aus.}

Um in ähnlicher Weise endlich auch noch die 84 sextactischen Punkte der \(C_4\) zu erledigen, werden wir nach einer Covariante 21\textsuperscript{sten} Grades in den \(z_\alpha\) suchen. In der That findet sich eine solche in der Functionaldeterminante von \(f\), \(\mathsf{X}\), \(\Phi\):
\[14\Psi(z_1, z_2, z_4) = \begin{vmatrix} \frac{\partial f}{\partial z_1}, & \frac{\partial \Phi}{\partial z_1}, & \frac{\partial \mathsf{X}}{\partial z_1} \\ \frac{\partial f}{\partial z_2}, & \frac{\partial \Phi}{\partial z_2}, & \frac{\partial \mathsf{X}}{\partial z_2} \\ \frac{\partial f}{\partial z_4}, & \frac{\partial \Phi}{\partial z_4}, & \frac{\partial \mathsf{X}}{\partial z_4} \end{vmatrix}, \tag{6}\]
welche in ausgerechneter Form so lautet:
\[\begin{aligned} \Psi(z_1, z_2, z_4) &= z_1^{21} + z_2^{21} + z_4^{21} - 7z_1z_2z_4(z_1^{17}z_4 + \cdots) + 217z_1z_2z_4(z_1^{15}z_2^3 + \cdots) \\ &- 308z_1^2z_2^2z_4^2(z_1^{13}z_4^2 + \cdots) - 57(z_1^{14}z_4^7 + \cdots) - 289(z_1^{14}z_2^7 + \cdots) \\ &+ 4018z_1^3z_2^3z_4^3(z_1^{10}z_2^2 + \cdots) + 637z_1^3z_2^3z_4^3(z_1^9z_4^3 + \cdots) \\ &+ 1638z_1z_2z_4(z_1^{10}z_4^8 + \cdots) - 6279z_1^2z_2^2z_4^2(z_1^9z_2^6 + \cdots) \\ &+ 7007z_1^5z_2^5z_4^5(z_1^5z_2 + \cdots) - 10010z_1^4z_2^4z_4^4(z_1^5z_4^4 + \cdots) \\ &+ 3432z_1^7z_2^7z_4^7. \end{aligned}\text{\Sic{k357}} \tag{7}\]
Da auch \(\Psi\) offenbar nicht den Factor \(f(z_\alpha)\) enthält, so schliessen wir in üblicher Weise: \emph{Die durch \(\Psi = 0\) dargestellte ebene \(C_{21}\)} (die übrigens nichts anderes als das Aggregat der 21 Perspectivitätsaxen darstellt) \emph{schneidet auf der \(C_4\) der \(z_\alpha\) die 84 sextactischen Punkte \(a\) aus}\Fn{Es verdient bemerkt zu werden, dass \(f\), \(\Phi\), \(\Psi\), \(\mathsf{X}\) das zur Form \(f\) gehörende „volle Formensystem“ bilden, sofern wir uns nur auf Punktcoordinaten \(z_\alpha\) beschränken; vergl. überall die grundlegende Arbeit von \Name{Klein} (Math. Ann. Bd. 14, hier speciell p. 448). Führt man auch Liniencoordinaten \(u_\alpha\) ein, so wächst der Kreis der Formen nicht unbeträchtlich, cf. \Name{Gordan}: \emph{Über das volle Formensystem} \emph{der ternären biquadratischen Form \(f(z_\alpha)\)}, Math. Ann. Bd. 17 p. 217 (1880). Als ein wichtiges Resultat letzterer Abhandlung erwähnen wir noch, dass es Hrn. Gordan gelungen ist, den besonderen Charakter der biquadratischen Form \(f(z_\alpha)\) vor der allgemeinen biquadratischen ternären Form auf rein invariantentheoretischem Wege zu fixieren. Ist \(\varphi = 2(ffu)^4\), \(i = \frac{4}{3}f_\varphi^4\), so ist \(f_\varphi^2 - \frac{i}{8}u_z^2 \equiv 0\) die notwendige und hinreichende Bedingung (cf. Math. Ann. Bd. 17, p. 227).}.

\NFolio{I}{735}\SecHead{\SecMark{1-3-7-s2}{§ 2. Die Φ, Ψ, X als Modulformen erster Stufe. Formulierung des Galois'schen Problems 168sten Grades}}{§ 2.}{Die \(\Phi\), \(\Psi\), \(\mathsf{X}\) als Modulformen erster Stufe. Formulierung des Galois'schen Problems 168\textsuperscript{sten} Grades.}
Nunmehr legen wir den \(z_\alpha\) wieder ihre Bedeutung als Modulformen der siebenten Stufe bei. Alsdann wird \(f(z_\alpha)\) mit Null identisch sein, \emph{während \(\mathsf{X}(z_\alpha)\), \(\Phi(z_\alpha)\), \(\Psi(z_\alpha)\) Modulformen der Dimensionen \((-12)\), \((-28)\) und \((-42)\) werden, die gegenüber allen homogenen Modulsubstitutionen unverändert bleiben und demgemäss der ersten Stufe angehören.} Es gelingt nun sofort, über das Verschwinden und Unendlichwerden dieser Moduln erster Stufe auf Grund der bezüglichen Sätze über die \(z_\alpha\) eine Reihe von Angaben zu machen. Wir gelangen so insbesondere zur Kenntnis der Beziehungen, durch welche die \(\Phi\), \(\Psi\), \(\mathsf{X}\) an die Modulformen \(g_2\), \(g_3\), \(\Delta\) gekettet sind.

Um mit \(\mathsf{X}\) zu beginnen, so haben wir da erstlich diejenigen Nullpunkte namhaft zu machen, welche wir in den Schnittpunkten der Curve \(\mathsf{X} = 0\) mit der \(C_4\) der \(z_\alpha\) vor Augen haben. Es sind das 24 einfache Nullpunkte von \(\mathsf{X}\), die sich auf die 24 Punkte \(c\) der Fläche \(F_{168}\) verteilen. Darüber hinaus aber müssen wir beachten, dass die \(z_\alpha\) übereinstimmend in den Punkten \(c\) der \(F_{168}\) je einfach Null sind (cf. \Go{de-f-I-694}{p. 694}), und dass \(\mathsf{X}\) in den \(z\) homogen in 6\textsuperscript{ter} Dimension ist. Wir bemerken, dass hiernach in jedem Punkte \(c\) für \(\mathsf{X}\) noch je sechs einfache Nullpunkte hinzukommen, und finden so den Satz: Die Modulform erster Stufe \(\mathsf{X}\) wird im einzelnen Punkte \(c\) des Polygons \(F_{168}\) je siebenfach zu Null und ist sonst allenthalben endlich und von Null verschieden. Auf dem Polygon erster Stufe d. i. im Ausgangsdreieck betrachtet wird also \(\mathsf{X}\) in der Ecke \(\omega = i\infty\) einfach Null und ist sonst endlich und von Null verschieden. Genau dasselbe haben wir seiner Zeit von \(\Delta\) kennen gelernt (\Go{de-f-I-128}{p. 128} u. f.) und finden jetzt (da beide Grössen von der gleichen Dimension in den \(\omega_1\), \(\omega_2\) sind) in \(\mathsf{X} : \Delta\) eine Modul\emph{function} erster Stufe, die im Ausgangsdreieck allenthalben endlich und von Null verschieden ist. Nach bekannten Sätzen ist eine derartige Function mit einer Constanten \(c_1\) identisch, womit wir den Ansatz gewonnen haben: \(\mathsf{X} = c_1\Delta\).

Eine völlig analoge Überlegung erweist sich auf \(\Phi\) und \(\Psi\) anwendbar. \NFolio{I}{736}Indem wir dieselbe nicht noch besonders durchführen, schreiben wir sogleich zusammenfassend den Ansatz auf:
\[\mathsf{X} = c_1\Delta, \quad \Phi = c_2g_2\Delta^2, \quad \Psi = c_3g_3\Delta^3. \tag{1}\]

Um hier die Factoren \(c\) zu bestimmen, berechnen wir zuvörderst die Annäherungen der letzten Formeln bei \(\omega = i\infty\), indem wir uns zu dem Ende für die \(z_\alpha\) von (2) \Go{de-f-I-702}{p. 702} die Näherungswerte
\[z_2 = \varkappa\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{7}}, \quad z_4 = \varkappa^{\frac{2}{3}}\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{2}{7}}, \quad z_1 = -\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}} \tag{2}\]
heranholen. Unter dieser Voraussetzung bestimmt man leicht aus den Formeln des vorigen Paragraphen einige Anfangsglieder der Reihenentwicklungen für \(\Phi\), \(\Psi\), \(\mathsf{X}\):
\[\left\{\begin{aligned} \left(\frac{\omega_2}{2\pi}\right)^{28}\Phi &= \varkappa^{14}r^2 + 234\varkappa^{\frac{35}{3}}r^3 + \cdots \\ \left(\frac{\omega_2}{2\pi}\right)^{42}\Psi &= \varkappa^{21}r^3 - 513\varkappa^{\frac{56}{3}}r^4 + \cdots \\ \left(\frac{\omega_2}{2\pi}\right)^{12}\mathsf{X} &= -\varkappa^{\frac{17}{3}}r + \cdots \end{aligned}\right. \tag{3}\]
Indem wir stets nur die ersten Glieder benutzen und übrigens für \(g_2\), \(g_3\), \(\Delta\) die Formeln (3) \Go{de-f-I-613}{p. 613} verwerten, erhält man sofort:
\[c_1 = -\varkappa^{\frac{17}{3}}, \quad c_2 = 12\varkappa^{14}, \quad c_3 = 216\varkappa^{21}.\]
Da ist nun noch \(\varkappa\) selbst zu bestimmen, zu welchem Ende man die Relation \(g_2^3 - 27g_3^2 = \Delta\) mit Hülfe der soeben gewonnenen Werte von \(c_1\), \(c_2\), \(c_3\) in
\[\Psi^2 - \Phi^3 = 12^3\varkappa^{\frac{7}{3}}\mathsf{X}^7 \tag{4}\]
umrechnen wolle. Als Näherungswert der linken Seite findet sich vermöge (3) sogleich \(-12^3\varkappa^{\frac{119}{3}}r^7\), während die rechte Seite von (4) \(-12^3\varkappa^{\frac{126}{3}}r^7\) ergiebt. Man sieht, dass \(\varkappa^{\frac{7}{3}} = 1\) sein muss, und folgert daraus \(\varkappa = 1\), da man in der That aus Sätzen des vorigen Kapitels leicht entnimmt, dass die Factoren \(\varkappa\), \(\varkappa^{\frac{2}{3}}\) in (2) notwendig reell sind. \emph{So haben wir an Stelle von \((2)\) endgültig:}
\[z_1 = -\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}, \quad z_2 = \left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{7}}, \quad z_4 = \left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{2}{7}} \tag{5}\]
\emph{und gewinnen damit zugleich als Relationen zwischen \(\Phi\), \(\Psi\), \(\mathsf{X}\) einerseits und \(g_2\), \(g_3\), \(\Delta\) andrerseits:}
\NFolio{I}{737}\[\Phi = 12g_2\Delta^2, \quad \Psi = 216g_3\Delta^3, \quad \mathsf{X} = -\Delta, \tag{6}\]
\emph{während wir endlich als eine zwischen den \(\Phi\), \(\Psi\) und \(\mathsf{X}\) bestehende Relation aus \((4)\) die nachfolgende entnehmen}\Fn{Dieser Formel entspricht eine Identität zwischen den drei\Sic{k139} Formen \(f\), \(\Phi\), \(\Psi\), \(\mathsf{X}\) der unabhängigen Variabelen \(z_1\), \(z_2\), \(z_4\), welche von \Name{Gordan} im 17. Bande der Math. Ann. p. 371 explicite berechnet wurde und so lautet: \[\begin{aligned} \Psi^2 = \Phi^3 &+ 1728\mathsf{X}^7 - 88if^2\mathsf{X}\Phi^2 + 16\cdot 63if\mathsf{X}^4\Phi + 17\cdot 64i^2f^4\mathsf{X}^2\Phi - 256if^7\Phi \\ &- 128\cdot 469i^2f^3\mathsf{X}^5 + 43\cdot 512i^3f^6\mathsf{X}^3 - 2048i^4f^9\mathsf{X}; \end{aligned}\] hier ist \(i\) die \Go{de-f-I-735}{p. 735} (Anm.) definierte Invariante.}:
\[\Phi^3 - \Psi^2 + 1728\mathsf{X}^7 = 0. \tag{7}\]

Im Anschluss an die Gleichungen (6) kann man jetzt \emph{das Galois'sche Problem \(168^{\text{sten}}\) Grades in formentheoretischer Gestalt} wie folgt definieren: \emph{Es sind \(g_2\), \(g_3\), \(\Delta\) ihrer Relation gemäss numerisch gegeben; man verlangt aus den Gleichungen \((6)\), denen wir auch noch die Gleichung \(f(z_\alpha) = 0\) hinzuzufügen haben, die zugehörigen Lösungssysteme \(z_1\), \(z_2\), \(z_4\) zu berechnen.} Wir können diese Aufgabe kurz als das \emph{Formenproblem der \(z_\alpha\)} bezeichnen. Um aber unser Problem in \emph{functionentheoretischer} Gestalt auszusprechen, setzen wir etwa \(z_1 = x\), \(z_2 = y\), \(z_4 = 1\), wobei die Formeln (6) und \(f(z_\alpha) = 0\) die folgenden Gleichungen liefern:
\[J : J - 1 : 1 = \Phi^3(x, y, 1) : \Psi^2(x, y, 1) : -1728\mathsf{X}^7(x, y, 1), \tag{8}\]
\[x^3 + xy^3 + y = 0. \tag{9}\]
Unser \emph{Gleichungsproblem \(168^{\text{sten}}\) Grades} ist nun, \emph{bei gegebenem \(J\) aus diesen Gleichungen die zugehörigen Lösungssysteme \(x\), \(y\) zu berechnen.}

Im Gegensatz zu den bei \(n = 5\), 4 u. s. w. eintretenden Problemen gehört das Formenproblem der \(z_\alpha\) keineswegs dem doppelten, sondern vielmehr demselben Grade an, wie das Gleichungsproblem (der übrigens leicht auch durch directe Betrachtung der soeben angegebenen Formeln zu 168 bestimmt wird). Es ist dieser Umstand natürlich in der \emph{geraden} Dimension der Moduln \(z_\alpha\) begründet, oder auch darin, dass die Zahl der homogenen Substitutionen der \(z_\alpha\) ebenso gross (\(= 168\)) ist, wie die Zahl der nicht-homogenen.

\SecHead{\SecMark{1-3-7-s3}{§ 3. Das Problem der Aγ. Erwähnung der erweiterten Probleme}}{§ 3.}{Das Problem der \(\mathsf{A}_\gamma\). Erwähnung der erweiterten Probleme.}
Resultate, wie wir sie in den beiden voraufgehenden Paragraphen für die \(z_\alpha\) gewonnen haben, lassen sich bis zu einem gewissen Grade auch beim Modulsystem der \(\mathsf{A}_\gamma\) aufstellen. Es tritt da vorerst die Frage ein, ob sich ähnlich wie in der Ebene der \(z_\alpha\) bei der \(C_4\) vielleicht im \NFolio{I}{738}Raume der \(\mathsf{A}_\gamma\) Flächen angeben lassen, welche auf der \(C_6\) der \(\mathsf{A}_\gamma\) die besonderen Systeme der Punkte \(a\), \(b\), \(c\) \emph{rein} ausschneiden. Da ist denn sogleich zu sehen: Für die 56 Punkte \(b\) ist dies sicher unmöglich, aus dem einfachen Grunde, weil 56 nicht durch 6 teilbar ist. Dagegen werden wir versuchen wollen, die 24 Punkte \(c\) durch eine Fläche \emph{vierter} Ordnung \(\mathsf{X}'(\mathsf{A}_\gamma) = 0\), sowie die 84 Punkte \(a\) durch eine Fläche \emph{vierzehnter} Ordnung \(\Psi'(\mathsf{A}_\gamma) = 0\) rein auszuschneiden, und es wird uns das in der That ohne Mühe gelingen.

Wofern diese Flächen wirklich existieren sollten, knüpfen wir an ihre Gleichungen vorab die folgende Entwicklung. Indem wir den \(\mathsf{A}_\gamma\) ihre Bedeutung als Moduln siebenter Stufe dritter Dimension wiedergeben, \emph{erkennen wir} (gerade wie vorhin in \(\Phi(z_\alpha)\) etc.) \emph{nun in \(\mathsf{X}'(\mathsf{A}_\gamma)\) und \(\Psi'(\mathsf{A}_\gamma)\) Modulformen erster Stufe und \(12^{\text{ter}}\) bez. \(42^{\text{ter}}\) Dimension.} Dabei können wir wieder die Null- und Unstetigkeitspunkte dieser Moduln ohne weiteres angeben, wie wir etwa für \(\mathsf{X}'(\mathsf{A}_\gamma)\) explicite durchführen. Zunächst haben wir von den Schnittpunkten der \(C_6\) mit der Fläche \(\mathsf{X}' = 0\) her 24 einfache Nullpunkte, die sich auf die 24 Punkte \(c\) des Polygons verteilen. Überdies aber werden alle \(\mathsf{A}_\gamma\) in den Punkten \(c\) jeweils doppelt unendlich (cf. \Go{de-f-I-722}{p. 722}); und wir ziehen daraus zusammenfassend die Folgerung, dass \(\mathsf{X}'(\mathsf{A}_\gamma)\) in den Punkten \(c\) jeweils siebenfach unendlich wird, während diese Grösse sonst im \(F_{168}\) allenthalben endlich und nicht-verschwindend ist. Genau dasselbe gilt von \(\Delta^{-1}\), wenn wir diesen Modul auf der Fläche \(F_{168}\) betrachten. Da zudem \(\mathsf{X}'\cdot\Delta\) von nullter Dimension ist, so erkennt man in diesem Producte ohne weiteres eine Constante. Eine ähnliche Schlussfolgerung wird man leicht für \(\Psi'\) durchführen und gewinnt damit die Ansätze:
\[\mathsf{X}'(\mathsf{A}_\gamma) = \frac{c_1}{\Delta}, \quad \Psi'(\mathsf{A}_\gamma) = \frac{c_2g_3}{\Delta^4}. \tag{1}\]

Die fraglichen Flächen vierter und vierzehnter Ordnung werden wir nun thatsächlich ohne Mühe durch Rückgang auf die Modulform \(\mathsf{A}_0\) gewinnen können. Wir besassen in \(-7\mathsf{A}_0^2\) eine unter \emph{acht} gleichberechtigten Modulformen, die insgesamt gegeben waren durch:
\[-7\mathsf{A}_0^2, \quad (\mathsf{A}_0 + \varepsilon^{-\nu}\mathsf{A}_1 + \varepsilon^{-2\nu}\mathsf{A}_2 + \varepsilon^{-4\nu}\mathsf{A}_4)^2, \quad \nu = 0, 1, 2, \cdots, 6. \tag{2}\]
Gegenüber den \(2\cdot 168\) quaternären \(\mathsf{A}_\gamma\)-Substitutionen werden sich diese acht Grössen unter einander permutieren, und es muss demnach jede symmetrische Function der letzteren bei den fraglichen Substitutionen unverändert bleiben. Man bilde in diesem Sinne die beiden nachfolgenden symmetrischen Verbindungen von (2), die wir sogleich mit der oben bereits eingeführten Benennung \(\mathsf{X}'\), \(\Psi'\) belegen:
\NFolio{I}{739}\[\left\{\begin{aligned} 28\mathsf{X}'(\mathsf{A}_\gamma) &= 49\mathsf{A}_0^4 + \sum_\nu(\mathsf{A}_0 + \varepsilon^{-\nu}\mathsf{A}_1 + \varepsilon^{-2\nu}\mathsf{A}_2 + \varepsilon^{-4\nu}\mathsf{A}_4)^4, \text{ oder } \\ \mathsf{X}'(\mathsf{A}_\gamma) &= 2\mathsf{A}_0^4 + 6\mathsf{A}_0\mathsf{A}_1\mathsf{A}_2\mathsf{A}_4 + \mathsf{A}_1^3\mathsf{A}_4 + \mathsf{A}_4^3\mathsf{A}_2 + \mathsf{A}_2^3\mathsf{A}_1, \end{aligned}\right. \tag{3}\]
und andrerseits:
\[7\Psi'(\mathsf{A}_\gamma) = -7^7\mathsf{A}_0^{14} + \sum_\nu(\mathsf{A}_0 + \varepsilon^{-\nu}\mathsf{A}_1 + \varepsilon^{-2\nu}\mathsf{A}_2 + \varepsilon^{-4\nu}\mathsf{A}_4)^{14}, \tag{4}\]
wobei wir die ausgerechnete Gestalt von \(\Psi'\) hier nicht angeben, da dieselbe etwas umfänglich ausfällt\Fn{Man vergl. jedoch das Nähere über die ausführliche Gestalt von (4) in der hier in Betracht kommenden Abhandlung \Name{Brioschi}'s: \emph{Über die Jacobi'sche Modulargleichung vom achten Grade}, Math. Ann. Bd. 15 (1879).}. Diese aus den Modulformen siebenter Stufe zusammengesetzten Ausdrücke \(\mathsf{X}'\) und \(\Psi'\) können nun jedenfalls nicht mit Null identisch sein. Indem wir nämlich für die \(\mathsf{A}_\gamma\) bei \(\omega = i\infty\) nachträglich die Näherungsformeln verificieren:
\[\begin{aligned} \mathsf{A}_0 &= \left(\frac{\omega_2}{2\pi}\right)^3, & \mathsf{A}_1 &= \left(\frac{\omega_2}{2\pi}\right)^3r^{-\frac{1}{7}}, \\ \mathsf{A}_2 &= -\left(\frac{\omega_2}{2\pi}\right)^3r^{-\frac{2}{7}}, & \mathsf{A}_4 &= -\left(\frac{\omega_2}{2\pi}\right)^3r^{\frac{3}{7}}, \end{aligned} \tag{5}\]
finden wir nach leichter Zwischenrechnung als Anfangsglieder der bei \(\omega = i\infty\) gültigen Reihenentwicklungen von \(\mathsf{X}'\) und \(\Psi'\):
\[\mathsf{X}' = -\left(\frac{\omega_2}{2\pi}\right)^{12}r^{-1}, \quad \Psi' = \left(\frac{\omega_2}{2\pi}\right)^{42}r^{-4}. \tag{6}\]
Auf Grund dieser Überlegung besitzen wir in \(\mathsf{X}'\) und \(\Psi'\) in der That zwei nicht-verschwindende Modulformen der ersten Stufe.

Nun wolle man andrerseits wieder den Raum \(R_3\) der \(\mathsf{A}_\gamma\) heranziehen und in diesem die Gleichungen \(\mathsf{X}'(\mathsf{A}_\gamma) = 0\), \(\Psi'(\mathsf{A}_\gamma) = 0\) als Fläche vierter bez. vierzehnter Ordnung deuten. Die \(C_6\) der \(\mathsf{A}_\gamma\) kann nicht vollständig auf diesen Flächen gelegen sein (weil sonst \(\mathsf{X}'\), \(\Psi'\), als Modulformen gedeutet, identisch verschwinden müssten), vielmehr wird sie von ersterer Fläche in 24, von letzterer in 84 Punkten geschnitten, und dass diese Punktsysteme unsere wohlbekannten Punkte \(c\) und \(a\) sind, folgern wir durch eine oft vollzogene Schlussweise. Die am Anfang des Paragraphen gesuchten Flächen werden also thatsächlich durch Nullsetzen der Ausdrücke (3) und (4) geliefert.

Betrachten wir jetzt wieder \(\omega_1\), \(\omega_2\) als unabhängige Variabele, so benutze man zur expliciten Berechnung der Formeln (1) die Annäherungen (6) bei \(\omega = i\infty\). \emph{Unter Rücksicht auf \((3)\) p. \(613\) findet sich als Darstellung von \(\Psi\)\Sic{k140} und \(\mathsf{X}\)\Sic{k141} in \(g_3\) und \(\Delta\):}
\NFolio{I}{740}\[\mathsf{X}'(\mathsf{A}_\gamma) = -\frac{1}{\Delta}, \quad \Psi'(\mathsf{A}_\gamma) = \frac{216g_3}{\Delta^4}; \tag{7}\]
\emph{damit ist \(J\) als 168-wertige Function auf der \(C_6\) dargestellt durch:}
\[J - 1 = -\frac{\Psi'^2}{1728\mathsf{X}'^7} \tag{8}\]
\emph{und wird also durch ein Flächenbüschel \(28^{\text{ster}}\) Ordnung rein zum Ausschnitt gebracht.}

Die Grössen \(\mathsf{A}_\gamma\) auch ferner noch als Modulformen siebenter Stufe gedacht, knüpfen wir jetzt an (8) den Ausspruch des \emph{Gleichungsproblems der \(\mathsf{A}_\gamma\): Es ist uns \(J\) seinem Zahlwerte nach gegeben, wir verlangen unter Berücksichtigung der Relationen \((1)\) p. \(728\) aus \((8)\) die Verhältnisse der \(\mathsf{A}_\gamma\) zu bestimmen.} Dieses Problem 168\textsuperscript{ten} Grades kommt geometrisch darauf hinaus, bei gegebenem \(J\) die zugehörigen Punkte auf der \(C_6\) der \(\mathsf{A}_\gamma\) zu bestimmen. Beim \emph{Formenproblem der \(\mathsf{A}_\gamma\)} haben wir an die Formeln (7) anzuknüpfen. Die rechten Seiten derselben sind uns beliebig numerisch gegeben: \emph{wir verlangen aus diesen beiden Gleichungen im Verein mit den zwischen den \(\mathsf{A}_\gamma\) bestehenden Identitäten diese Grössen selbst zu berechnen. Im Gegensatz zum Formenproblem der \(z_\alpha\) ist dasjenige der \(\mathsf{A}_\gamma\) vom Grade \(2\cdot 168\).}

Es ist hier endlich der Ort, einer naheliegenden Erweiterung unserer Probleme zu gedenken. Sobald es sich darum handelte, das einzelne unter diesen Problemen zu formulieren, haben wir bislang die Grössen \(z_\alpha\) bez. \(\mathsf{A}_\gamma\) als Moduln der siebenten Stufe, nicht aber als beliebig veränderliche Grössen betrachtet. Mit anderen Worten: wir haben vorausgesetzt, dass es sich um Punkte \(z\) unserer Curve vierter Ordnung oder \(\mathsf{A}\) unserer Curve sechster Ordnung handeln solle. Nun aber können wir, um vorerst allein von den \(z_\alpha\) zu handeln, folgende Erweiterung des Standpunkts eintreten lassen: Wir sehen die \(z_\alpha\) als beliebige veränderliche Grössen an, stellen ihre 168 ternären Substitutionen auf und bilden uns die vier gegenüber diesen Substitutionen absolut invarianten Formen \(f\), \(\Phi\), \(\Psi\), \(\mathsf{X}\), wobei sich übrigens \(\Psi^2\) als ganze Function der drei anderen Formen darstellt (cf. \Sic{k142}737, Note). \emph{Jetzt geben wir die Zahlwerte von \(f\), \(\Phi\), \(\Psi\), \(\mathsf{X}\) dieser Relation gemäss und übrigens beliebig und verlangen nun, die zugehörigen Wertsysteme der \(z_\alpha\) zu berechnen.} Indem wir nur auf die Verhältnisse der \(z_\alpha\) sehen, kommt dies darauf hinaus, zugehörige Punkte in der Ebene der \(z_\alpha\) zu bestimmen, die aber jetzt nur dann auf der \(C_4\) der \(z_\alpha\) gelegen sind, falls wir \(f = 0\) nehmen, was ja nicht ausgeschlossen, aber doch ein ganz specieller Fall ist. Die hiermit ausgesprochene Aufgabe wollen wir \emph{das erweiterte Problem der \(z_\alpha\)} nennen und kommen auf dasselbe \NFolio{I}{741}bei Gelegenheit zurück. Einstweilen verweisen wir auf bezügliche Entwicklungen von \Name{Klein} im 15\textsuperscript{ten} Annalenbande\Fn{In der Arbeit: \emph{Über Auflösung gewisser Gleichungen vom siebenten und achten Grade} (1879).} und bemerken zugleich noch, dass den \Go{de-f-I-734}{p. 734} genannten Arbeiten von \Name{Gordan} durchweg die hiermit bezeichnete Auffassungsweise der \(z_\alpha\) zu Grunde liegt. --- Dass wir in entsprechender Weise auch ein erweitertes Problem der \(\mathsf{A}_\gamma\) aufstellen könnten, ist ohne weiteres ersichtlich. Inzwischen müssten wir, um dasselbe explicite zu formulieren, neben den Formen \(\Psi'\), \(\mathsf{X}'\), die wir oben aufstellten, noch eine ganze Reihe invarianter Formen bilden (die alle selbstverständlich für Punkte unserer Curve sechster Ordnung verschwinden); wir gehen daher hier auf die Einzelheiten nicht ein\Fn{Vergl. die bereits auf \Go{de-f-I-739}{p. 739} genannte Arbeit von \Name{Brioschi}; die sämtlichen von Brioschi berechneten Coefficienten der allgemeinen Jacobi'schen Gleichung achten Grades sind Formen der im Text gesuchten Art. --- Übrigens ist das entsprechend bei \(q = 5\) eintretende erweiterte Problem der \(\mathsf{A}_\gamma\) in „Ikos.“ Kap. II, 4 ausführlich behandelt; alle wesentlichen Gesichtspunkte der dortigen Entwicklung würden auch hier bei \(q = 7\) in Kraft bleiben.}.

\SecHead{\SecMark{1-3-7-s4}{§ 4. Functionentheoretische Aufstellung der Resolvente achten Grades}}{§ 4.}{Functionentheoretische Aufstellung der Resolvente achten Grades\Fn{Vergl. Math. Ann. Bd. 14, p. 136, 37, 141--143.}.}
Es soll jetzt die Besprechung der für die siebente Stufe aufgestellten Galois'schen Probleme dadurch ausgestaltet werden, dass wir deren niederste Resolventen aufstellen und untersuchen. Wir beginnen hier mit dem Gleichungsproblem 168\textsuperscript{ten} Grades und verfolgen diejenige Resolvente achten Grades desselben, welche den acht halbmetacyclischen Untergruppen \(G_{21}\) der \(G_{168}\) zugeordnet ist. Unter den bezüglichen Congruenzgruppen ziehen wir zum speciellen Gebrauch diejenige \(\Gamma_8\) heran, welche die Operationen:
\[v(\omega) \equiv \frac{\alpha\omega + \beta}{\delta}, \Mod{7} \tag{1}\]
enthält, um solcherweise später den bequemsten Anschluss an die Entwicklungen des vorigen Kapitels zu besitzen.

Um zuvörderst ein Fundamentalpolygon für die gewählte \(\Gamma_8\) in der \(\omega\)-Halbebene abzugrenzen, bemerken wir, dass unter den acht Modulsubstitutionen 1, \(T\), \(TS\), \(TS^2\), \(\cdots\), \(TS^6\) keine zwei bezüglich der \(\Gamma_8\) relativ äquivalent sind, wie man durch Rechnung bestätigt. Diese acht Operationen werden also ein Repräsentantensystem für die \(\Gamma_8\) bilden, und die ihnen entsprechenden Doppeldreiecke werden \NFolio{I}{742}ein bezügliches Fundamentalpolygon \(F_8\) aufbauen. Zwecks besserer Übersicht wollen wir indessen die drei Doppeldreiecke \(TS^4\), \(TS^5\), \(TS^6\) durch die ihnen relativ äquivalenten \(TS^{-3}\), \(TS^{-2}\), \(TS^{-1}\) ersetzen. Die acht Doppeldreiecke ordnen sich alsdann gegen die imaginäre \(\omega\)-Axe symmetrisch an, und in der That wird ja das Polygon \(F_8\) bezüglich der imaginären Axe mit sich selbst symmetrisch sein müssen, da \(\Gamma_8\) mit der Spiegelung \(A\) vertauschbar ist.

Um jetzt den gewonnenen Dreieckscomplex zum Polygon \(F_8\) auszugestalten, haben wir die Randcurven desselben auf die in \Go{de-fig-1-104}{Fig. 104} angezeigte Art einander zuzuordnen. Dass aber diese Zuordnung die richtige ist, beweisen wir zunächst durch folgende rein geometrische Überlegungen auf Grund des Verzweigungssatzes. Jedenfalls werden die beiden von \(\omega = 0\) ausstrahlenden Randcurven einander zuzuweisen sein, da auf der geschlossenen \(F_8\) der von \(\omega = 0\) herrührende Punkt \(c\) von nicht mehr als 14 Elementardreiecken umlagert sein kann. Ein zweiter Punkt \(c\) der geschlossenen \(F_8\) wird von \(\omega = i\infty\) herrühren, und dieser kann dann nur noch von zwei Elementardreiecken umgeben sein. Demzufolge werden die beiden nach rechts und links unseren Dreieckscomplex abgrenzenden Geraden einander zuzuweisen sein.

\Figure{1-104}{Fig.~104.}
Betrachten wir ferner die Punkte \(b\) der geschlossenen \(F_8\) oder auch gleich die Stelle \(J = 0\) der Riemann'schen Fläche \(F_8^{(J)}\). Von den acht Blättern werden dort jedenfalls zwei isoliert verlaufen (zufolge des Verzweigungssatzes), und diese müssen von solchen mit \(\omega = \varrho\) äquivalenten Ecken in der \Go{de-fig-1-104}{Fig. 104} herrühren, die bei der Symmetrie der ganzen Figur selbst bezüglich der imaginären \(\omega\)-Axe symmetrisch gelegen sind; sehen wir uns also daraufhin die Eckpunkte des Polygons \Go{de-fig-1-104}{Fig. 104} an. Jedenfalls können die beiden fraglichen Punkte nicht der mit \(\omega = \varrho\) äquivalente Punkt von \(TS^2\) und der symmetrische sein. In diesem Falle müssten wir nämlich die offene Kante des schraffierten Dreiecks \(TS^2\) mit derjenigen des freien \NFolio{I}{743}Dreiecks \(TS\) zusammenordnen; das aber widerstreitet der bereits erkannten Zusammenordnung der beiden geraden Grenzen unseres Polygons. Wie man sieht, bleibt nichts übrig, als dass die beiden Ecken der \Sic{k143}\(\omega = \varrho\) äquivalente Punkt von \(TS^3\), sowie der mit \(\omega = -\varrho^2\) äquivalente Punkt von \(TS^{-3}\) sind. Die Zuordnung der Randcurven ist demnach so zu vollenden, wie es in \Go{de-fig-1-104}{Fig. 104} durch die Pfeile \(v_3\) und \(v_4\) angedeutet ist.

Um jetzt hinterher eine arithmetische Bestätigung dieses Resultates zu geben, berechnen wir uns explicite die vier erzeugenden Substitutionen \(v_1\), \(v_2\), \(v_3\), \(v_4\), welche die \(\Gamma_8\) der \Go{de-fig-1-104}{Fig. 104} zufolge besitzt. Um etwa mit \(v_3\) zu beginnen, so erblickt man in \(v_3\) diejenige Operation, welche das Doppeldreieck \(TS^{-2}\) in \(TS^{-3}T\) transformiert. Wir haben also ohne weiteres die Identität \(v_3TS^{-2} = TS^{-3}T\) und damit
\[v_3 = TS^{-3}TS^2T.\]
In ähnlicher Weise zeigt sich überhaupt:
\[v_4 = TS^2TS^{-3}T, \quad v_1 = S, \quad v_2 = TS^7T.\]
Ausführlich berechnet findet sich:
\NFolio{I}{744}\[v_1 = \begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}, \quad v_2 = \begin{pmatrix} 1, & 0 \\ -7, & 1 \end{pmatrix}, \quad v_3 = \begin{pmatrix} 2, & -1 \\ 7, & -3 \end{pmatrix}, \quad v_4 = \begin{pmatrix} 3, & 1 \\ -7, & -2 \end{pmatrix},\]
Substitutionen, die in der That ohne Ausnahme die Congruenz (1) befriedigen.

\Figure{1-105}{Fig.~105.}
Als wichtigstes Resultat der bisherigen Entwicklung entspringt die Thatsache, \emph{dass die acht gleichberechtigten \(\Gamma_8\) dem Geschlechte \(p = 0\) angehören.} In der That legt sich das Polygon \(F_8\) zu der in \Go{de-fig-1-105}{Fig. 105} gegebenen einfach bedeckten Ebene \(F_8\) zusammen, deren Einteilung in \(2\cdot 8\) abwechselnd schraffierte und freie Bereiche in wohlbekannter Weise aus den Dreiecken der \Go{de-fig-1-104}{Fig. 104} entspringt. Als Verzweigung der achtblättrigen Riemann'schen Fläche \(F_8^{(J)}\) lesen wir aus \Go{de-fig-1-105}{Fig. 105} ohne weiteres ab: \emph{Bei \(J = 0\) verlaufen zwei Blätter isoliert, die anderen sechs hängen zu je dreien in zwei Verzweigungspunkten zusammen; bei \(J = 1\) hängen die acht Blätter zu je zweien in vier Verzweigungspunkten zusammen; bei \(J = \infty\) verläuft ein Blatt isoliert, die anderen sieben sind mit einander in einem Verzweigungspunkte cyclisch verbunden.}

Dieses Resultat versieht uns mit allen Mitteln, die zu den \(\Gamma_8\) gehörende Resolvente
\[J : J - 1 : 1 = \Phi(\tau) : \Psi(\tau) : \mathsf{X}(\tau)\]
durch eine kurze Rechnung endgültig anzugeben\Fn{Dass die Resolvente auf Grund der gemachten Angaben sich bereits \emph{eindeutig} bestimmen lässt, kommt natürlich auf die Thatsache zurück, dass es nur eine Fläche \(F_8\) mit den beschriebenen Verzweigungspunkten giebt.}; wir werden sofort sagen: \(\Phi(\tau)\) besteht aus einem einzelnen quadratischen Factor und der dritten Potenz eines zweiten quadratischen Factors u. s. w. Dabei wollen wir den Hauptmodul \(\tau\) durch die Bedingungen
\[\tau(i\infty) = 0, \quad \tau(0) = \infty \tag{2}\]
bis auf einen Factor bestimmen und fixieren diesen letzteren dadurch, dass wir den Ansatz aufschreiben:
\[J : J - 1 : 1 = (\tau^2 + a\tau + 49)(\tau^2 + b\tau + c)^3 : (\tau^4 + d\tau^3 + e\tau^2 + f\tau + g)^2 : h\tau.\]
Man wolle nämlich bemerken, dass das dritte Glied im ersten Factor von \(\Phi\) sicher von Null verschieden ist, da \(\tau = 0\) nicht Wurzel von \(\Phi(\tau) = 0\) sein darf. Indem wir aber das fragliche Glied mit 49 identisch setzen, ist, wie man leicht bemerkt, der in die Definition von \(\tau\) noch aufzunehmende numerische Factor bis auf das Vorzeichen fest bestimmt; über das letztere werden wir sogleich entscheiden. Dass wir übrigens die Coefficienten der höchsten Glieder in \(\Phi\) und \(\Psi\) sogleich mit 1 identisch annahmen, war zufolge der Identität \(\Phi - \mathsf{X} = \Psi\) statthaft.

\NFolio{I}{745}Für die Berechnung der noch unbestimmten Coefficienten \(a\), \(b\), \(\cdots\) bilde man sich vor allem die Functionaldeterminante von \(\Phi\) und \(\mathsf{X}\). Da benutzten wir schon öfters den Umstand, dass dieselbe den quadratischen Factor von \(\Psi(\tau)\) noch linear enthalten muss. Nun aber ist \(\Psi\) selbst ein reines Quadrat, und also muss die fragliche Functionaldeterminante den Factor
\[\Psi^{\frac{1}{2}}(\tau) = (\tau^4 + d\tau^3 + e\tau^2 + f\tau + g)\]
enthalten. Aber sie reduciert sich nach Abstreifung eines jedenfalls unbrauchbaren Factors geradezu auf den Ausdruck vierten Grades:
\[\tau^4 + \frac{1}{7}(6a + 4b)\tau^3 + \frac{1}{7}(245 + 3ab + c)\tau^2 + 14b\tau - 7c;\]
dieser Ausdruck ist also direct mit \(\Psi^{\frac{1}{2}}\) identisch, wodurch sich die Zahlen \(d\), \(e\), \(f\), \(g\) in \(a\), \(b\), \(c\) ausdrücken. --- Auf der anderen Seite muss die Functionaldeterminante von \(\Psi\) und \(\mathsf{X}\) den cubischen Factor von \(\Phi\) noch quadratisch enthalten und dieser Umstand giebt uns nach kurzer Überlegung die neue Identität
\[\tau^4 + \frac{5}{7}d\tau^3 + \frac{3}{7}e\tau^2 + \frac{1}{7}f\tau - \frac{1}{7}g = \tau^4 + 2b\tau^3 + (b^2 + 2c)\tau^2 + 2bc\tau + c^2.\]

Aus den hiermit zur Verfügung stehenden Gleichungen zwischen den Coefficienten berechnet man nun ohne Mühe:
\[\begin{gathered} b = \frac{5}{13}a, \quad c = 1, \quad d = \frac{14}{13}a, \quad f = \frac{70}{13}a, \quad g = -7, \\ e = \frac{246}{7} + \frac{15}{91}a^2 = \frac{14}{3} + \frac{175}{507}a^2, \end{gathered}\]
und es folgt weiter aus der letzten Gleichung \(a = \pm 13\). Das hier noch fragliche Vorzeichen haben wir willkürlich zu wählen und werden erst dadurch den Hauptmodul \(\tau\) endgültig fixiert haben. Wollten wir in der That lieber \(-\tau\) statt \(\tau\) als Hauptmodul zu Grunde legen, so sieht man, dass dies für unsere Resolvente auf einen einfachen Zeichenwechsel der Coefficienten \(a\), \(b\), \(d\), \(f\), \(h\) hinausläuft. Wir setzen also \(a = 13\) und finden dann zugleich aus der Identität \(\Phi - \mathsf{X} = \Psi\), dass \(h = 1728\) sein muss. \emph{Als Gestalt der in Aussicht genommenen Resolvente achten Grades gewinnen wir somit:}
\[\begin{aligned} J : J - 1 : 1 &= (\tau^2 + 13\tau + 49)(\tau^2 + 5\tau + 1)^3 \\ &: (\tau^4 + 14\tau^3 + 63\tau^2 + 70\tau - 7)^2 : 1728\tau. \end{aligned} \tag{3}\]
Insofern die Wurzeln derselben Modul\emph{functionen} sind, wollen wir sie hinfort als \emph{die functionentheoretische Resolvente achten Grades} bezeichnen.

\NFolio{I}{746}\SecHead{\SecMark{1-3-7-s5}{§ 5. Ausdrücke der Moduln τ in den zα. Die formentheoretischen Resolventen achten Grades}}{§ 5.}{Ausdrücke der Moduln \(\tau\) in den \(z_\alpha\). Die formentheoretischen Resolventen achten Grades.}
Um die Hauptmoduln \(\tau\), wie wir sie im vorigen Paragraphen für die gleichberechtigten \(\Gamma_8\) fixierten, in den \(z_\alpha\) darzustellen, greifen wir auf den Umstand zurück, dass das Product \(z_1z_2z_4\) bei allen Operationen (5) \Go{de-f-I-700}{p. 700} unverändert bleibt. Dasselbe wird also auch von \(z_1^2z_2^2z_4^2\cdot\Delta^{-1}\) gelten, und da diese Grösse überdies in den \(\omega_1\), \(\omega_2\) von nullter Dimension ist, so wird \(z_1^2z_2^2z_4^2\cdot\Delta^{-1}\) eine rationale Function des zum Polygon \Go{de-fig-1-104}{Fig. 104} gehörenden Hauptmoduls \(\tau\) sein. Aber wir erinnern uns, dass diese rationale Function \(z_1^2z_2^2z_4^2\cdot\Delta^{-1}\) jedenfalls nur in den Spitzen des Polygons \(F_8\) Null oder unendlich werden kann, und derartige Spitzen hat \(F_8\) nur zwei, die bei \(\omega = i\infty\) und \(\omega = 0\) liegen; untersuchen wir also die fragliche Grösse an diesen beiden Stellen. Bei \(\omega = i\infty\) verschwindet, wie wir schon öfters abzählten, \(z_1z_2z_4\) im Polygon \(F_{168}\) siebenfach, und sonach wird dortselbst \(z_1^2z_2^2z_4^2\cdot\Delta^{-1}\) im Polygon \(F_{168}\) siebenfach, und also im Polygon \(F_8\) gemessen einfach verschwinden. Ebenso leicht bemerkt man, dass in der anderen bei \(\omega = 0\) gelegenen Spitze von \(F_8\) die fragliche Grösse einfach unendlich wird (was man auch a priori aus dem gerade erhaltenen Resultate schliessen kann, da doch die Zahl der Unendlichkeitsstellen im Polygon ebenso gross sein muss, wie die Zahl der Nullstellen). Demzufolge muss \(z_1^2z_2^2z_4^2\cdot\Delta^{-1}\) bis auf einen numerischen Factor mit \(\tau\) identisch sein:
\[\tau(\omega) = c\cdot\frac{z_1^2z_2^2z_4^2}{\Delta}. \tag{1}\]

Um \(c\) zu bestimmen, berechnen wir den Näherungswert für die rechte und linke Seite der letzten Gleichung bei \(\omega = i\infty\). Daselbst wird \(\tau\) verschwinden, und also ziehen wir aus Formel (3) \Go{de-f-I-745}{p. 745}
\[J = \frac{1}{1728\cdot r} = \frac{49}{1728\cdot\tau}, \quad \tau = 49r.\]
Den Näherungswert für die rechte Seite von (1) berechne man aus (5) \Go{de-f-I-736}{p. 736} und (3) \Go{de-f-I-613}{p. 613} und findet durch Vergleich \(c = 49\). \emph{Als Darstellung des Hauptmoduls \(\tau\) in den \(z_\alpha\) findet sich so:}
\[\tau(\omega) = \frac{(7z_1z_2z_4)^2}{\Delta}, \tag{2}\]
\emph{und man berechnet von hieraus unter Gebrauch der Formeln} (3) \Go{de-f-I-718}{p. 718} \emph{entsprechende Darstellungen für die mit \(\tau\) gleichberechtigten Moduln im vollen Modulsystem \(z_\alpha\)}\Fn{Indem wir (2) unter Gebrauch von (6) \Go{de-f-I-737}{p. 737} in \[49z_1^2z_2^2z_4^2 + \tau\mathsf{X}(z_\alpha) = 0\] umsetzen, können wir sagen: Die 21-wertige Function \(\tau\) wird auf der \(C_4\) der \(z_\alpha\) durch ein Büschel von Curven sechster Ordnung ausgeschnitten. Von den 24 Schnittpunkten sind also nur 21 beweglich, die drei übrigen fest. Man sieht leicht, dass diese letzteren in den Ecken des Coordinatendreiecks der \(z_\alpha\) liegen.}.

\NFolio{I}{747}Aus Formel (2) ziehen wir unter Benutzung von (3) \Go{de-f-I-718}{p. 718} die fernere Gleichung
\[\sqrt{\frac{\tau}{\Delta}} = \frac{7z_1z_2z_4}{\Delta} = \delta_\infty. \tag{3}\]
\emph{Es ist also auch noch die hier links stehende Quadratwurzel eine Modulform siebenter Stufe, die insbesondere zur \(\Gamma_8\) gehört.} Freilich wolle man bemerken, dass \(\sqrt{\tau}\) für sich genommen eine Modulfunction 14\textsuperscript{ter} Stufe ist; aber sie ist eben eine solche, die durch Division mit \(\sqrt{\Delta}\) zur siebenten Stufe zurückgebracht wird.

Haben sich soeben die acht Wurzeln von (3) \Go{de-f-I-745}{p. 745} aufs nächste mit den acht Moduln \(\delta_\infty\), \(\delta_0\), \(\delta_1\), \(\cdots\) verwandt erwiesen, so werden wir jetzt umgekehrt die Gleichung (3) \Go{de-f-I-745}{p. 745} benutzen können, um von ihr aus \emph{eine Gleichung achten Grades mit den acht Wurzeln \(\delta_\infty\), \(\delta_0\), \(\delta_1\), \(\cdots\)} herzustellen. Damit werden wir dann eine anders gestaltete Resolvente für die acht gleichberechtigten \(\Gamma_8\) gewinnen. Zu solchem Ende ziehen wir zunächst aus der Proportion (3) \Go{de-f-I-745}{p. 745} die Gleichung
\[\frac{g_3^2}{\Delta} = \frac{(\tau^4 + 14\tau^3 + 63\tau^2 + 70\tau - 7)^2}{216^2\tau}.\]
Hier substituieren wir auf Grund von (3) für \(\tau\) das Product \(\delta^2\Delta\), können alsdann auf der rechten und linken Seite der letzten Gleichung die Wurzel ziehen und erhalten
\[\delta^8\Delta^4 + 14\delta^6\Delta^3 + 63\delta^4\Delta^2 + 70\delta^2\Delta - 7 = \pm 216\delta g_3,\]
wo wir nun vor weiteren Umformungen das Vorzeichen der rechten Seite bestimmen müssen. Zu dem Ende verstehen wir unter \(\delta\) im speciellen die Wurzel \(\delta_\infty\) und berechnen die Näherungswerte für die rechte und linke Seite unserer Gleichung bei \(\omega = i\infty\). Dabei zeigt sich, dass das obere Zeichen das richtige ist, und wir haben nach leichter Umsetzung:
\[\delta^8 + \frac{14}{\Delta}\delta^6 + \frac{63}{\Delta^2}\delta^4 + \frac{70}{\Delta^3}\delta^2 - \frac{216g_3}{\Delta^4}\delta - \frac{7}{\Delta^4} = 0, \tag{4}\]
eine Gleichung, die wir hinfort als \emph{formentheoretische Resolvente achten Grades des Problems 168\textsuperscript{ten} Grades} benennen\Fn{Vergl. die analogen Entwicklungen bei \(q = 5\) Seite 639 u. f.}.

Um derartige formentheoretische Resolventen aufzustellen, giebt es übrigens noch eine ganz andere Methode, von der wir hier nebenher \NFolio{I}{748}handeln (cf. Math. Ann. Bd. 14, p. 452). Sehen wir etwa \(y = 7z_1z_2z_4 = \Delta\delta_\infty\) als Unbekannte einer Gleichung achten Grades an, so sind deren Coefficienten, als symmetrische Verbindungen der acht gleichberechtigten \(y\), ganze rationale Functionen der \(z_\alpha\) von leicht angebbarem Grade. Aber diese letzteren Functionen ändern sich bei den 168 Substitutionen nicht, müssen also Moduln der ersten Stufe darstellen und sind als solche in \(g_2\), \(g_3\) oder auch vermöge (6) \Go{de-f-I-737}{p. 737} in \(\Phi\), \(\Psi\), \(\mathsf{X}\) rational. Da kann man nun aus dem Umstande, dass die fraglichen Verbindungen der \(y\) \emph{ganze} Functionen der \(z_\alpha\) sind, den Schluss ziehen, dass ihre rationalen Ausdrücke in \(\Phi\), \(\Psi\), \(\mathsf{X}\) auch \emph{ganz} sind. Auf Grund dieses Satzes gehe man die Coefficienten der Gleichung achten Grades einzeln durch. Der Coefficient von \(y^7\) ist in den \(z_\alpha\) von dritter Dimension, und nun giebt es keine ganze rationale Function der \(\Phi\), \(\Psi\), \(\mathsf{X}\), welche diese Dimension in den \(z_\alpha\) aufwiese; also ist der fragliche Coefficient 0. Des ferneren: die einzige ganze Function der \(\Phi\), \(\Psi\), \(\mathsf{X}\), welche in den \(z_\alpha\) von sechster Dimension ist, haben wir in \(\mathsf{X}\) selbst vor uns; sonach besitzen wir in \(a\mathsf{X}\) (\(a\) als numerische Constante gedacht) den Coefficienten von \(y^6\). So weiter schliessend finden wir, dass die fragliche Gleichung achten Grades notwendig die Gestalt zeigen muss:
\[y^8 + a\mathsf{X}y^6 + b\mathsf{X}^2y^4 + c\mathsf{X}^3y^2 + d\Psi y + e\mathsf{X}^4 = 0,\]
wobei die \(a\), \(b\), \(c\), \(\cdots\) numerische Coefficienten sind.

Zur Bestimmung der \(a\), \(b\), \(c\), \(\cdots\) kann man jetzt verschiedene Wege gehen. Entweder man berechnet für die symmetrischen Functionen der \(y\) aus (5) \Go{de-f-I-736}{p. 736} das Anfangsglied der Entwicklung nach \(r\) in der Nähe von \(\omega = i\infty\), führt dieselbe Rechnung für \(\mathsf{X}\), \(\Psi\) durch und findet durch Vergleich die \(a\), \(b\), \(\cdots\); oder man setzt für \(y\) etwa den Ausdruck \(7z_1z_2z_4\), für \(\mathsf{X}\) und \(\Psi\) aber gleichfalls ihre Ausdrücke in den \(z_\alpha\) ein und verlangt, dass sich solcherart die letzte Gleichung unter Zuhülfenahme von \(f(z_\alpha) = 0\) als eine identische erweise, was eine hinreichende Anzahl von Bedingungen für die Zahlen \(a\), \(b\), \(\cdots\) ergiebt\Fn{Man bemerkt leicht, dass sich unter Einhaltung dieser letzteren Methode, sowie unter leichter Modification des voraufgehenden Gedankenganges auch für das erweiterte Problem der \(z_\alpha\) eine Resolvente achten Grades ergiebt. Eine solche ist in der That von \Name{Klein} berechnet worden; vergl. Math. Ann. Bd. XV p. 266 Formel (13), sowie die Correctur bei \Name{Gordan}, Math. Ann. Bd. XVII, p. 375, Note.}. Für uns wird natürlich die explicite Gestalt der letzten Gleichung aus (4) durch die einfache Substitution
\[\delta = y\Delta^{-1}, \quad \mathsf{X} = -\Delta, \quad \Psi = 216g_3\Delta^3\]
entspringen, wobei wir dann erhalten:
\[y^8 - 14\mathsf{X}y^6 + 63\mathsf{X}^2y^4 - 70\mathsf{X}^3y^2 - \Psi y - 7\mathsf{X}^4 = 0. \tag{5}\]

\NFolio{I}{749}Wir wollen jetzt in (4) auf Grund von (1) \Go{de-f-I-723}{p. 723} die Substitution \(\delta = -7\mathsf{A}^2\) ausführen und solcherweise \emph{die Gleichung 16\textsuperscript{ten} Grades} herstellen:
\[\mathsf{A}^{16} + \frac{2}{7\Delta}\mathsf{A}^{12} + \frac{9}{7^3\Delta^2}\mathsf{A}^8 + \frac{10}{7^5\Delta^3}\mathsf{A}^4 + \frac{216g_3}{7^7\Delta^4}\mathsf{A}^2 - \frac{1}{7^7\Delta^4} = 0. \tag{6}\]
\emph{Hier haben wir offenbar eine Resolvente des Formenproblems der \(\mathsf{A}_\gamma\) gewonnen.} Unter den 16 Wurzeln von (6) unterscheiden sich acht von den übrigen acht nur durch das Zeichen; jene acht stellen sich in den vier Grössen \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\), \(\mathsf{A}_4\) durch das Jacobi'sche Schema (1) \Go{de-f-I-723}{p. 723} dar und ergeben durch Umkehrung dieses Schemas unmittelbar Darstellungen der vier Moduln \(\mathsf{A}_\gamma\) in den Wurzeln von (6)\Fn{Man vergl. die Formeln (2) \Go{de-f-I-723}{p. 723}, in denen an Stelle der Wurzeln von Gleichung (6) des Textes immer die Grössen \(\sqrt{\delta}\) stehen.}. Indem wir bei dieser Sachlage die Gleichung (6) wieder als \emph{eine Jacobi'sche Gleichung sechzehnten Grades} bezeichnen, gelten im übrigen für unsere Gleichungen ganz analoge Bemerkungen, wie wir sie bezüglich des Affectes u. s. w. an die bei der fünften Stufe auftretenden Resolventen sechsten und zwölften Grades zu knüpfen hatten. Nur die ungerade Dimension der jetzigen \(\mathsf{A}_\gamma\) bedingt (gegenüber der geraden Dimension der Modulformen \(\mathsf{A}_\gamma\) der fünften Stufe) immer eine entsprechende Modification. So gehört Gleichung (6) zu derartigen homogenen \(\Gamma_{16}\), welche die Operation \(T^2\) nicht enthalten, und denen eben deshalb in der nicht-homogenen Modulgruppe \(\Gamma\) nur die \(\Gamma_8\) des vorigen Paragraphen zugewiesen sind. Dagegen hatten wir an analoger Stelle bei der fünften Stufe homogene \(\Gamma_{12}\), denen auch innerhalb \(\Gamma\) nicht-homogene Untergruppen des gleichen Index \emph{zwölf} zugeordnet waren.

\SecHead{\SecMark{1-3-7-s6}{§ 6. Die beiden Resolventen siebenten Grades in functionentheoretischer Gestalt}}{§ 6.}{Die beiden Resolventen siebenten Grades in functionentheoretischer Gestalt\Fn{Die durchzuführende Entwicklung ist von \Name{Klein} zuerst in der Abhandlung: \emph{Über Erniedrigung der Modulargleichungen}, Math. Ann. Bd. 14 (1878) gegeben worden.}.}
Wir schliessen unsere Betrachtungen über die siebente Stufe dadurch ab, dass wir endlich die beiden zufolge des Galois'schen Theorems für \(q = 7\) existierenden Resolventen siebenten Grades aufstellen und untersuchen. Die Aufstellung in functionentheoretischer Gestalt gelingt wieder vermöge der wiederholt und zuletzt im vorletzten Paragraphen zur Verwendung gebrachten functionentheoretisch-geometrischen Schlussweise, die wir aber hier zweckmässig einmal in genau umgekehrter Anordnung benutzen.

\NFolio{I}{750}Eine einzelne von den \(2\cdot 7\) hier in Betracht kommenden Untergruppen \(\Gamma_7\), die wir nach Willkür herausgreifen, reduciert sich bekanntlich, modulo 7 genommen, auf eine Oktaedergruppe \(G_{24}\). Man denke sich für die letztere auf der geschlossenen \(F_{168}\) ein Fundamentalpolygon \(F_7\) festgelegt und ziehe betreffs der Gestalt des letzteren folgende vorläufige Schlüsse. Die \(G_{24}\) enthält im ganzen 9 \(G_2\), und jede derselben besitzt vier Punkte \(a\) zu Fixpunkten, so dass insgesamt für 36 Punkte \(a\) die beiden an den einzelnen unter ihnen heranragenden Doppeldreiecke bezüglich der \(G_{24}\) äquivalent sind. Von den \(2\cdot 36\) so in Betracht kommenden Doppeldreiecken müssen nun offenbar je 24 bezüglich der \(G_{24}\) äquivalent sein, und es entfallen eben deswegen \emph{drei} auf das Polygon \(F_7\). Daher sogleich für die Riemann'sche Fläche \(F_7^{(J)}\) das Resultat: \emph{Von den sieben Blättern der \(F_7^{(J)}\) verlaufen drei bei \(J = 1\) isoliert, die anderen vier sind zu Paaren verbunden.} Des ferneren hat \(G_{24}\) vier Untergruppen \(G_3\), und da die einzelne je zwei Fixpunkte \(b\) hat, so werden im ganzen bei acht Punkten \(b\) jeweils die drei umgebenden Doppeldreiecke relativ äquivalent werden. Da aber die \(3\cdot 8\) so in Betracht kommenden Dreiecke zu je 24 relativ äquivalent sein müssen, so folgt ohne weiteres: \emph{Bei \(J = 0\) verläuft ein Blatt der \(F_7^{(J)}\) isoliert, während die übrigen sechs zu dreien in zwei Verzweigungspunkten vereint sind.} Da endlich die \(G_{24}\) keine einzige \(G_7\) enthält, so zieht man den Schluss: \emph{Bei \(J = \infty\) sind alle sieben Blätter von \(F_7^{(J)}\) cyclisch mit einander verzweigt.}

Nunmehr beweise man durch Formel (2) \Go{de-f-I-494}{p. 494}, \emph{dass eine so verzweigte \(F_7\) jedenfalls das Geschlecht \(p = 0\) besitzt}, wie auch im übrigen der Zusammenhang der Blätter beschaffen sein mag. Unsere \(\Gamma_7\) besitzt also einen Hauptmodul \(\tau\), und unter Gebrauch desselben wird die zur \(\Gamma_7\) gehörende Resolvente die Gestalt annehmen:
\[J : J - 1 : 1 = \Phi(\tau) : \Psi(\tau) : \mathsf{X}(\tau). \tag{1}\]
Man sehe nunmehr zu, inwieweit durch die bislang geschehenen Angaben diese Gleichung specificiert werden kann. Um vor allem den Hauptmodul \(\tau\), den wir zu Grunde legen wollen, zu fixieren, soll \(\tau = \infty\) in der \(F_7^{(J)}\) mit dem einen bei \(J = \infty\) gelegenen Punkte zusammenfallen, während \(\tau = 0\) bei \(J = 0\) in dem einen dort isoliert verlaufenden Blatte stattfinden mag. Dadurch ist unser Hauptmodul bis auf einen Factor bestimmt, welchen letzteren wir sogleich in ähnlicher Weise wie im vorletzten Paragraphen bestimmen werden. Der Erfolg dieser Auswahl des \(\tau\) ist jedenfalls, dass \(\mathsf{X}\) mit einer einfachen Constanten identisch wird, während \(\Phi\) den Factor \(\tau\) erhält. Im übrigen bringe man nun die über die Verzweigung der \(F_7^{(J)}\) gemachten Angaben \NFolio{I}{751}in Anwendung und findet an Stelle von (1) den ausführlicheren Ansatz:
\[J : J - 1 : 1 = \tau(\tau^2 + a\tau + 7b)^3 : (\tau^3 + c\tau^2 + d\tau + e)(\tau^2 + f\tau + g)^2 : h. \tag{2}\]
Die Coefficienten der höchsten Glieder \(\tau^7\) in \(\Phi\) und \(\Psi\), die sicher von Null verschieden sind, haben wir auf Grund der Identität \(\Phi - \mathsf{X} = \Psi\) wieder mit 1 identificieren dürfen, während übrigens zur Kürzung der weiterhin eintretenden Rechnung in das dritte Glied des cubischen Factors von \(\Phi\) der Bestandteil 7 aufgenommen wurde.

Bei der besonderen Gestalt von \(\mathsf{X}(\tau)\) wird die Functionaldeterminante von \(\Phi\) und \(\mathsf{X}\) einfach die Ableitung von \(\Phi\), diejenige von \(\Psi\) und \(\mathsf{X}\) aber die Ableitung von \(\Psi\). Indem wir auf diese Ableitungen unsere oft geübte Schlussweise anwenden, gewinnen wir für die Berechnung der unbestimmten Coefficienten in (2) die beiden identisch bestehenden Gleichungen:
\[\tau^2 + \frac{4a}{7}\tau + b = \tau^2 + f\tau + g, \tag{3}\]
\[\begin{aligned} 7\tau^4 + (6c + 5f)\tau^3 + (5d + 4cf + 3g)\tau^2 &+ (4e + 3df + 2cg)\tau + (dg + 2ef) \\ &= 7\tau^4 + 14a\tau^3 + 7(a^2 + 14b)\tau^2 + 98ab\tau + 343b^2. \end{aligned} \tag{4}\]

Hier behaupten wir nun zuvörderst, dass \(a \gtrless 0\) ist. Wäre nämlich \(a = 0\), so wäre zufolge (3) auch \(f = 0\) und nach (4) alsdann auch noch \(c = 0\) und \(e = 0\). In diesem Falle hätten also \(\Phi\) und \(\Psi\) den Linearfactor \(\tau\) gemein, was jedenfalls unmöglich ist. Bei dieser Sachlage dürfen wir den Hauptmodul \(\tau\) dadurch endgültig fixieren, dass wir \(a\) etwa mit 7 identificieren. Gleichung (3) liefert alsdann insgesamt:
\[a = 7, \quad f = 4, \quad b = g. \tag{5}\]
Unter Benutzung von (5) liefern weiter die Glieder \(\tau^3\), \(\tau^2\), \(\tau\) von (4)
\[c = 13, \quad d = 27 + 19b, \quad e = -81 + 108b, \tag{6}\]
während andrerseits der Vergleich der Absolutglieder in (4), sowie die Identität \(\Phi(0) - h = \Psi(0)\) unter Benutzung von (6) und (5) für \(b\) und \(h\) die Bedingungen liefert:
\[4b^2 - 11b + 8 = 0, \quad h = 81b^2 - 108b^3. \tag{7}\]
Für die noch nicht bestimmten Coefficienten finden sich sonach die beiden Wertsysteme:
\[\begin{aligned} b = g &= \frac{11 \pm i\sqrt{7}}{8}, & d &= \frac{425 \pm 19i\sqrt{7}}{8}, \\ e &= \frac{135 \pm 27i\sqrt{7}}{2}, & h &= -\frac{351 \pm 189i\sqrt{7}}{4}. \end{aligned} \tag{8}\]

\NFolio{I}{752}Diesem Resultate zufolge giebt es überhaupt \emph{nur zwei} Gleichungen (1) vom siebenten Grade, welche die am Eingang des Paragraphen beschriebene Verzweigung besitzen. \emph{Das müssen nun gerade unsere beiden functionentheoretischen Resolventen siebenten Grades sein, und also findet sich als Gestalt derselben:}
\[\begin{aligned} J : J - 1 : 1 &= \tau\left(\tau^2 + 7\tau + \frac{77 \pm 7i\sqrt{7}}{8}\right)^3 \\ &: \left(\tau^3 + 13\tau + \frac{425 \pm 19i\sqrt{7}}{8}\tau + \frac{135 \pm 27i\sqrt{7}}{2}\right)\cdot\left(\tau^2 + 4\tau + \frac{11 \pm i\sqrt{7}}{8}\right)^2 \\ &: -\frac{351 \pm 189i\sqrt{7}}{4}. \end{aligned}\text{\Sic{k144}} \tag{9}\]

Wie wir sehen, giebt es überhaupt nur zwei Riemann'sche Flächen \(F_7^{(J)}\), welche die oben beschriebene Verzweigung über der \(J\)-Ebene aufweisen. Gelingt es uns also, eine einfach bedeckte Ebene in \(2\cdot 7\) abwechselnd schraffierte und freie dreieckige Bereiche zu teilen, die sich um ihre Ecken \(a\), \(b\), \(c\) in der hier in Rede stehenden Art gruppieren, so wird diese Einteilung von sich aus eine unserer beiden Resolventen (9) definieren. Nun wolle man sich überzeugen, dass eine solche Einteilung in \Go{de-fig-1-106}{Fig. 106} thatsächlich vorliegt; sie wird also der einen Gleichung (9) angehören. Insbesondere bemerke man die Unsymmetrie der Einteilung in \Go{de-fig-1-106}{Fig. 106}. Klappt man die dieser Einteilung zu \NFolio{I}{753}Grunde liegende Ebene um eine in ihr verlaufende Gerade um und wechselt zugleich die Schraffierung, so werden wir offenbar die zur anderen Resolvente (9) gehörende Einteilung gewinnen\Fn{Dieses ist in Übereinstimmung mit dem früher (\Go{de-f-I-478}{p. 478}) erkannten Satze, dass die \(2\cdot 7\) Untergruppen \(\Gamma_7\) in der erweiterten Modulgruppe \(\overline{\Gamma}\) sämtlich mit einander gleichberechtigt sind.}.

\Figure{1-106}{Fig.~106.}
Diese Sätze können wir wieder durch eine directe Betrachtung stützen, indem wir nun zum Schluss die Ebenenteilung \Go{de-fig-1-106}{Fig. 106} in ein Fundamentalpolygon \(F_7\) der \(\omega\)-Halbebene zurückbiegen. Wir denken diese Ebene dabei längs des stärker markierten Linienzuges durchschnitten und identificieren sodann das Doppeldreieck 1 der \Go{de-fig-1-106}{Fig. 106} mit dem Doppeldreieck 1 der Modulteilung. So gewinnen wir das in \Go{de-fig-1-107}{Fig. 107} dargestellte Fundamentalpolygon, das von sich aus eine bestimmte \(\Gamma_7\) definiert. Die Erzeugenden dieser \(\Gamma_7\) benennen wir im Anschluss an \Go{de-fig-1-107}{Fig. 107} durch \(v_1\), \(v_2\), \(\cdots\), \(v_6\) und haben durch leichte Betrachtung als deren Bedeutung:
\[\begin{gathered} v_1 = S^7, \quad v_2 = T, \quad v_3 = S^{-2}TS^2, \quad v_4 = S^{-3}TS^3, \\ v_5 = STS^{-2}, \quad v_6 = S^{-1}TS^{-3}, \end{gathered}\]
was ausgerechnet die folgenden Substitutionen liefert:
\[\begin{aligned} v_1 &= \begin{pmatrix} 1, & 7 \\ 0, & 1 \end{pmatrix}, & v_2 &= \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, & v_3 &= \begin{pmatrix} 2, & 5 \\ -1, & -2 \end{pmatrix}, \\ v_4 &= \begin{pmatrix} 3, & 10 \\ -1, & -3 \end{pmatrix}, & v_5 &= \begin{pmatrix} 1, & -3 \\ 1, & -2 \end{pmatrix}, & v_6 &= \begin{pmatrix} 1, & -2 \\ -1, & 3 \end{pmatrix}. \end{aligned} \tag{10}\]
Man reduciere jetzt die Operationen (10) modulo 7, um zu sehen, auf welche Untergruppe der \(G_{168}\) sich die \(\Gamma_7\) dabei reduciert. Es treten aber folgende modulo 7 gültigen Congruenzen in Kraft:
\[v_1 \equiv 1, \quad v_3 \equiv v_2v_6^{-1}v_2v_6v_2, \quad v_4 \equiv v_2v_6^2v_2, \quad v_5 \equiv v_2v_6,\]
so dass die fragliche Untergruppe der \(G_{168}\) bereits durch \(v_2\) und \(v_6\) \NFolio{I}{754}erzeugt werden kann. Diese Operationen genügen nun den Bedingungen:
\[v_6^4 \equiv 1, \quad v_2^2 \equiv 1, \quad (v_6v_2)^3 \equiv 1, \quad \Mod{7}\]
und erzeugen demzufolge eine Untergruppe \(G_{24}\) vom Oktaedertypus (cf. \Go{de-f-I-456}{p. 456}). Damit sind wir zum Ausgangspunkt der Entwicklung wieder zurückgelangt.

\Figure{1-107}{Fig.~107.}
\SecHead{\SecMark{1-3-7-s7}{§ 7. Darstellung der zu den Γ₇ gehörenden Moduln τ durch die zα}}{§ 7.}{Darstellung der zu den \(\Gamma_7\) gehörenden Moduln \(\tau\) durch die \(z_\alpha\).}
Um die Hauptmoduln \(\tau\) der beiden Resolventen siebenten Grades im vollen Modulsystem der \(z_\alpha\) rational darzustellen, kommen wir auf die \(2\cdot 7\) den \(G_{24}\) zugewiesenen Kegelschnitte durch je acht Punkte \(b\) zurück (cf. \Go{de-f-I-715}{p. 715}). Die linken Seiten ihrer Gleichungen:
\[\left\{\begin{aligned} x_\nu(z_\alpha) &= \varepsilon^\nu z_1^2 + \varepsilon^{2\nu}z_2^2 + \varepsilon^{4\nu}z_4^2 - \frac{1 + i\sqrt{7}}{2}(\varepsilon^{-\nu}z_1z_4 + \varepsilon^{-2\nu}z_2z_1 + \varepsilon^{-4\nu}z_4z_2), \\ y_\nu(z_\alpha) &= \varepsilon^\nu z_1^2 + \varepsilon^{2\nu}z_2^2 + \varepsilon^{4\nu}z_4^2 - \frac{1 - i\sqrt{7}}{2}(\varepsilon^{-\nu}z_1z_4 + \varepsilon^{-2\nu}z_2z_1 + \varepsilon^{-4\nu}z_4z_2) \end{aligned}\right. \tag{1}\]
betrachten wir jetzt als Moduln siebenter Stufe auf dem Polygon \(F_{168}\). Der einzelne dieser Moduln war der einzelnen \(G_{24}\) in dem Sinne zugeordnet, dass er sich bei den Substitutionen dieser Gruppe (vielleicht vom Vorzeichen abgesehen) reproducierte. Wir werden jetzt sogleich sehen, dass er bei den gedachten 24 Operationen überhaupt unverändert bleibt; und zwar bemerken wir dies, indem wir die Beziehung der Moduln (1) zu den ihnen durch die \(G_{24}\) eindeutig zugewiesenen Moduln \(\tau\) des vorigen Paragraphen aufsuchen.

Zur speciellen Grösse \(x_\nu\) gehöre im Sinne der soeben ausgesprochenen Sätze der Hauptmodul \(\tau\); alsdann möge man die Null- und Unstetigkeitspunkte dieser beiden Grössen auf dem Polygon \(F_{168}\) in Vergleich ziehen. Für \(x_\nu\) haben wir wie immer zwei Arten von Nullpunkten zu unterscheiden, je nachdem dieselben von Schnittpunkten des Kegelschnitts \(x_\nu = 0\) mit der \(C_4\) oder aber von ein für allemal festliegenden gemeinsamen Nullpunkten der drei \(z_\alpha\) herrühren. Die letztere Art liefert uns jeweils einen zweifachen Nullpunkt in den 24 Punkten \(c\), die erstere Art acht einfache Nullpunkte in gewissen acht Punkten \(b\). Diese letzteren acht Punkte werden notwendig durch die zugehörige \(G_{24}\) unter sich permutiert, und man folgert aus diesem Umstande mühelos, dass wir es hier mit denjenigen acht Punkten \(b\) zu thun haben müssen, in deren einzelnem der bezügliche Hauptmodul \(\tau\) dreifach verschwindet. Da \(x_\nu\) im übrigen auf der Fläche \(F_{168}\) weder verschwindet noch unendlich wird, so bemerkt man leicht, dass der \NFolio{I}{755}Quotient \(\frac{x_\nu^3}{\Delta}\) auf der Fläche \(F_{168}\) genau in derselben Weise 0 und \(\infty\) wird, wie das fragliche \(\tau\). Da überdies der eben gebildete Quotient in den \(\omega_1\), \(\omega_2\) von nullter Dimension ist und also eine Modul\emph{function} siebenter Stufe darstellt, so wird derselbe bis auf einen constanten Factor mit \(\tau\) übereinstimmen, und wir haben damit den Ansatz gewonnen:
\[\frac{x_\nu^3(z_\alpha)}{\Delta} = \varkappa\cdot\tau(\omega), \tag{2}\]
wo \(\varkappa\) eine reine Zahl ist.

Den Wert von \(\varkappa\) werden wir wieder durch Näherungsrechnungen bei \(\omega = i\infty\) bestimmen; indessen gestalten sich dieselben hier deshalb etwas umständlicher, weil wir dabei zugleich entscheiden müssen, ob der hier in Betracht kommende Modul \(\tau\) Wurzel der ersten oder zweiten Resolvente (9) \Go{de-f-I-752}{p. 752} ist. Aus dem gemeinsamen Ausdruck dieser beiden Resolventen verschaffen wir uns zuvörderst die beiden Anfangsglieder der Reihenentwicklungen der 14 Moduln \(\tau\) bei \(\omega = i\infty\). Wir werden dieselben in der Gestalt
\[\tau = ar^{-\frac{1}{7}} + b + \cdots\]
anzusetzen haben (cf. \Go{de-f-I-587}{p. 587}) und ziehen andrerseits nach kurzer Zwischenrechnung aus (9) \Go{de-f-I-752}{p. 752}:
\[\left(\frac{1 \mp i\sqrt{7}}{4}\right)^7\cdot 1728J = \tau^7 + 21\tau^6 + \cdots.\]
Indem wir hier links und rechts nur auf die beiden Glieder mit \(r^{-1}\) und \(r^{-\frac{6}{7}}\) Rücksicht nehmen, haben wir identisch:
\[\left(\frac{1 \mp i\sqrt{7}}{4}\right)^7r^{-1} = a^7r^{-1} + 7a^6(b + 3)r^{-\frac{6}{7}}.\]
\emph{Als Anfangsglieder der 14 Reihenentwicklungen für die \(\tau\) kommt so:}
\[\tau = \varepsilon^\mu\frac{1 \mp i\sqrt{7}}{4}r^{-\frac{1}{7}} - 3 + \cdots, \tag{3}\]
wo \(\mu\) ein Restsystem modulo 7 zu durchlaufen hat.

Auf der anderen Seite findet man für \(x_\nu\) näherungsweise (cf. (5) \Go{de-f-I-736}{p. 736}):
\[x_\nu = \varepsilon^{2\nu}z_2^2 - \frac{1 + i\sqrt{7}}{2}\varepsilon^{3\nu}z_2z_4 = \left(\frac{2\pi}{\omega_2}\right)^4\left(\varepsilon^{2\nu}r^{\frac{2}{7}} - \frac{1 + i\sqrt{7}}{2}\varepsilon^{3\nu}r^{\frac{3}{7}} + \cdots\right)\FnM, \tag{4}\]\FnT{Man muss hierbei den Umstand benutzen, dass \(z_\alpha\cdot r^{-\frac{4\alpha}{7}}\), als eine gegenüber \(S\) invariante Function, in eine Reihe nach \emph{ganzen} Potenzen von \(r\) entwickelbar ist.} \NFolio{I}{756}so dass wir aus Formel (2) die Identität ableiten:
\[\varepsilon^{6\nu}r^{\frac{6}{7}} - \frac{1 + i\sqrt{7}}{2}\cdot 3r + \cdots = \frac{1 \mp i\sqrt{7}}{4}\cdot\varkappa\cdot\varepsilon^\mu r^{\frac{6}{7}} - 3\varkappa r + \cdots.\]
Die Vergleichung der zweiten Glieder liefert hier \(\varkappa = \frac{1 + i\sqrt{7}}{2}\), diejenige der ersten Glieder alsdann weiter \(\mu = -\nu\) und die Gültigkeit des oberen Zeichens. \emph{Den Moduln \(x_\nu\) gehören demgemäss die oberen Zeichen in der Resolvente \((9)\) p. \(752\) an, den \(y_\nu\) dagegen die unteren. Andrerseits finden wir als Darstellung der Moduln \(\tau\) der ersten Resolvente in den \(z_\alpha\) explicite:}
\[\frac{1 + i\sqrt{7}}{2}\cdot\tau(\omega) = \frac{x_\nu^3(z_\alpha)}{\Delta}, \tag{5}\]
während man für die Darstellung der anderen sieben Hauptmoduln \(\tau\) nur \(x_\nu\) mit \(y_\nu\) zu vertauschen hat und dann gleichzeitig linker Hand das Zeichen von \(i\) wechseln muss. Gleichung (5) kann man übrigens wieder dahin interpretieren, dass \(\tau\) als 24-wertige Function auf der \(C_4\) der \(z_\alpha\) durch das Büschel von Curven sechster Ordnung:
\[x_\nu^3(z_\alpha) + \frac{1 + i\sqrt{7}}{2}\tau\cdot\mathsf{X}(z_\alpha) = 0\]
dargestellt wird.

\SecHead{\SecMark{1-3-7-s8}{§ 8. Aufstellung und Untersuchung der formentheoretischen Resolventen siebenten Grades}}{§ 8.}{Aufstellung und Untersuchung der formentheoretischen Resolventen siebenten Grades.}
Aus Formel (5) des vorigen Paragraphen ist ersichtlich, dass \(x_\nu\) bei den Operationen der zugehörigen \(G_{24}\) völlig unverändert bleibt; würde dabei nämlich noch ein Zeichenwechsel eintreten, so müsste dasselbe ja vom Hauptmodul \(\tau\) gelten, entgegen der Natur desselben. Indem also \(x_\nu\) eine \emph{siebenwertige} Modulform siebenter Stufe ist, können wir diese Grösse zur Wurzel \emph{einer formentheoretischen Resolvente siebenten Grades} setzen, der dann insgesamt die sieben gleichberechtigten Moduln \(x_\nu\) genügen.

Die eben gemeinte Resolvente wollen wir einmal auf formentheoretischem Wege ansetzen und bemerken zu dem Ende, dass die symmetrischen Functionen der \(x_\nu\) wieder ganze rationale Functionen der in \Go{de-1-3-7-s1}{§ 1} (\Go{de-f-I-733}{p. 733}) gegebenen Formen \(\Phi(z_\alpha)\), \(\Psi(z_\alpha)\), \(\mathsf{X}(z_\alpha)\) sind. Aber der Coefficient von \(x^6\) in der gesuchten Gleichung wird in den \(z_\alpha\) die Dimension zwei zeigen und muss eben deswegen verschwinden, weil es keine ganze Function der \(\Phi\), \(\Psi\), \(\mathsf{X}\) giebt, welche die \(z_\alpha\) im zweiten Grade enthielte. Durch Fortsetzung dieser Betrachtung ergiebt sich als Gestalt der fraglichen Gleichung siebenten Grades:
\NFolio{I}{757}\[x^7 + a\mathsf{X}\cdot x^4 + b\mathsf{X}^2\cdot x + c\Phi = 0, \tag{1}\]
wo die \(a\), \(b\), \(c\) drei noch nicht bestimmte numerische Coefficienten sind.

Zur Bestimmung von \(a\), \(b\), \(c\) verstehen wir unter \(x\) insbesondere die Wurzel \(x_0\), entwickeln die linke Seite von (1) nach ansteigenden Potenzen von \(r^{\frac{1}{7}}\), gültig bei \(\omega = i\infty\), und müssen dann verlangen, dass die entspringende Reihe gliedweise mit Null identisch ist, insofern ja die Gleichung (1) unabhängig von \(\omega\) erfüllt sein soll. Da es sich übrigens um die Berechnung von drei Grössen handelt, so müssen wir die drei ersten Glieder der Reihenentwicklung haben und vervollständigen die für \(x_\nu\) in (4) \Go{de-f-I-755}{p. 755} gegebene Entwicklung erst noch durch das dritte Glied, das übrigens von \(\varepsilon^{4\nu}z_4^2\) in (1) \Go{de-f-I-754}{p. 754} herrührt. Wir finden speciell für \(x_0\) oder \(x\):
\[x = \left(\frac{2\pi}{\omega_2}\right)^4\left\{r^{\frac{2}{7}} - \frac{1 + i\sqrt{7}}{2}r^{\frac{3}{7}} + r^{\frac{4}{7}} + \cdots\right\},\]
während wir für \(\mathsf{X}\) und \(\Phi\) die betreffenden Entwicklungen aus (3) \Go{de-f-I-736}{p. 736} heranholen. So ergiebt sich nach kurzer Zwischenrechnung als Reihenentwicklung für die linke Seite von (1):
\[\begin{aligned} r^2(1 + c) &- r^{\frac{15}{7}}\left(a + \frac{7 + 7i\sqrt{7}}{2}\right) \\ &+ r^{\frac{16}{7}}\left(b + 2a(1 + i\sqrt{7}) + \frac{-49 + 21i\sqrt{7}}{2}\right) + \cdots. \end{aligned}\]
Indem wir die drei Coefficienten einzeln mit Null identisch setzen, folgt sofort:
\[c = -1, \quad a = -\frac{7 + 7i\sqrt{7}}{2}, \quad b = -\frac{35 - 7i\sqrt{7}}{2}. \tag{2}\]
\emph{Als Gestalt der formentheoretischen Resolvente der \(x_\nu\) findet sich so:}
\[x^7 - \frac{7 + 7i\sqrt{7}}{2}\mathsf{X}\cdot x^4 - \frac{35 - 7i\sqrt{7}}{2}\mathsf{X}^2\cdot x - \Phi = 0, \tag{3}\]
\emph{womit wir dann ohne weiteres als Resolvente der \(y_\nu\) hinschreiben:}
\[y^7 - \frac{7 - 7i\sqrt{7}}{2}\mathsf{X}\cdot y^4 - \frac{35 + 7i\sqrt{7}}{2}\mathsf{X}^2\cdot y - \Phi = 0\FnM. \tag{4}\]\FnT{Entsprechende Resolventen für das erweiterte Problem der \(z_\alpha\) sind von Hrn. \Name{Klein} in Bd. 15 der Math. Ann. p. 266 angegeben worden.}

Andrerseits wird man zu diesen Resolventen von (9) \Go{de-f-I-752}{p. 752} aus dadurch geführt werden, dass man an Stelle von \(\tau\) die \(x\) bez. \(y\) substituiert. Wir schreiben z. B. die erste functionentheoretische Resolvente (welche auf die \(x_\nu\) führt) in der Gestalt:
\NFolio{I}{758}\[\left(\frac{1 - i\sqrt{7}}{4}\right)^7\cdot 1728J = \tau\left(\tau^2 + 7\tau + \frac{77 + 7i\sqrt{7}}{8}\right)^3,\]
multiplicieren mit \(\left(\frac{1 + i\sqrt{7}}{2}\right)^7\) und führen statt \(\tau\) die \(x\) ein. Indem wir dann noch mit \(\Delta^7\) multiplicieren, kommt:
\[12^3g_2^3\Delta^6 = x^3\left(x^6 + \frac{7 + 7i\sqrt{7}}{2}\Delta x^3 - \frac{35 - 7i\sqrt{7}}{2}\Delta^2\right)^3.\]
Beim Ausziehen der dritten Wurzel braucht man, wie leicht gezeigt wird, eine complexe dritte Einheitswurzel nicht einzuführen und erhält demzufolge als Resolvente der \(x_\nu\):
\[x^7 + \frac{7 + 7i\sqrt{7}}{2}\Delta\cdot x^4 - \frac{35 - 7i\sqrt{7}}{2}\Delta^2\cdot x - 12g_2\Delta^2 = 0. \tag{5}\]
Von hieraus wird man vermöge der Relationen (6) \Go{de-f-I-737}{p. 737} sofort zur obigen Gestalt (3) unserer Resolvente zurückgeführt\Fn{Die hiermit behandelte Resolvente 7\textsuperscript{ten} Grades, deren Existenz ja bereits \Name{Galois} erkannte, ist schon vor längerer Zeit Gegenstand der Untersuchung von \Name{Hermite} gewesen; vergl. insbesondere dessen Aufsatz: \emph{Sur l'abaissement de l'équation modulaire du huitième degré}, Tortolini's Annali di Matematica, II, p. 59 (1860), wo sich in der That eine der Gleichung (5) des Textes enge verwandte Gestalt der Resolvente berechnet vorfindet. Im übrigen verweisen wir auf die ausführlichen litterarischen Nachweise in der Arbeit von \Name{Klein}: \emph{Über Erniedrigung der Modulargleichungen}, Math. Ann. Bd. 14 (man sehe namentlich die Einleitung und die Schlussbemerkung dieser Abhandlung), sowie andrerseits auf die hier in Betracht kommende Arbeit von \Name{Gordan}: \emph{Über Gleichungen siebenten Grades mit einer Gruppe von 168 Substitutionen}, Math. Ann. Bd. 20, p. 515 (1882).}.

Wir bemerken jetzt, \emph{dass sich die quadratischen Verbindungen der \(z_\alpha\) in den \(x_\nu\) bez. \(y_\nu\) rational und zwar linear darstellen lassen.} In der That folgt aus den Formeln (1) des vorigen Paragraphen ohne weiteres:
\[\left\{\begin{aligned} &7z_1^2 = \sum\varepsilon^{-\nu}x_\nu, \quad 7z_2^2 = \sum\varepsilon^{-2\nu}x_\nu, \quad 7z_4^2 = \sum\varepsilon^{-4\nu}x_\nu, \\ &7z_1^2 = \sum\varepsilon^{-\nu}y_\nu, \quad 7z_2^2 = \sum\varepsilon^{-2\nu}y_\nu, \quad 7z_4^2 = \sum\varepsilon^{-4\nu}y_\nu, \\ &-z_1z_4 = \frac{1 - i\sqrt{7}}{28}\sum\varepsilon^\nu x_\nu = \frac{1 + i\sqrt{7}}{28}\sum\varepsilon^\nu y_\nu, \\ &-z_2z_1 = \frac{1 - i\sqrt{7}}{28}\sum\varepsilon^{2\nu}x_\nu = \frac{1 + i\sqrt{7}}{28}\sum\varepsilon^{2\nu}y_\nu, \\ &-z_4z_2 = \frac{1 - i\sqrt{7}}{28}\sum\varepsilon^{4\nu}x_\nu = \frac{1 + i\sqrt{7}}{28}\sum\varepsilon^{4\nu}y_\nu. \end{aligned}\right. \tag{6}\]
Hieraus entspringt unter Rücksicht auf (1) \Go{de-f-I-754}{p. 754} die interessante Thatsache, \emph{dass sich die einzelne Wurzel \(x\) der Resolvente \((3)\) linear und homogen in den Wurzeln von \((4)\) darstellen lässt, während sich umgekehrt} \NFolio{I}{759}\emph{die einzelne Wurzel \(y_\nu\) in gleicher Gestalt durch die \(x\) darstellt.} So finden wir z. B. für die \(y\):
\[(1 + i\sqrt{7})y_\nu = -2(x_{\nu+3} + x_{\nu+5} + x_{\nu+6}); \tag{7}\]
doch sind diese Relationen nur insoweit bestimmt, dass ihre rechten Seiten noch um die mit einem beliebigen Factor versehene Summe \((x_0 + x_1 + \cdots + x_6)\) vermehrt werden darf\Sic{k145}. In der That ist ja diese Summe mit Null identisch (während eine weitere lineare Identität zwischen den \(x\) leicht erweislich nicht existieren kann). Als Darstellung der \(x\) in den \(y\) findet sich entweder direct oder durch Inversion der Formeln (7) (unter Benutzung des gerade hervorgehobenen Umstandes):
\[(1 - i\sqrt{7})x_\nu = -2(y_{\nu+1} + y_{\nu+2} + y_{\nu+4}). \text{ --- } \tag{8}\]

Wir gedenken noch der hierher gehörigen Entwicklungen \Name{Gordan}'s (in der soeben namhaft gemachten Arbeit in Bd. 20 der Math. Ann.), Entwicklungen, die sich übrigens gleichförmig auf die Resolventen 7\textsuperscript{ten} Grades des erweiterten Problems beziehen. Als Hauptergebnis derselben dürfen wir hinstellen, dass vermöge der Relationen (7) und (8) die symmetrischen Functionen der Wurzeln der einen Gleichung \emph{das volle System der Affectfunctionen} für die andere Gleichung liefern, die letzte Ausdrucksweise in dem Sinne gebraucht, dass sich in ihnen jede andere in den Wurzeln der Gleichung ganze Affectfunction der fraglichen Gleichung rational und ganz darstellen lässt. Setzen wir wieder \(f(z_\alpha) = 0\), so überträgt sich der ausgesprochene Satz ohne weiteres auf unsere Gleichungen (3) und (4).

\SecHead{\SecMark{1-3-7-s9}{§ 9. Vergleich der Stufen q = 5 und q = 7. Plan der ferneren Entwicklung}}{§ 9.}{Vergleich der Stufen \(q = 5\) und \(q = 7\). Plan der ferneren Entwicklung.}
Im Laufe unserer nun abgeschlossenen Entwicklungen über die siebente Stufe hatten wir bereits mannigfach Gelegenheit, auf die Beziehungspunkte derselben zu den bei \(q = 5\) vorliegenden Verhältnissen hinzudeuten. Wir kommen hier zum Schluss auf dieselben um so lieber nochmals zurück, als wir damit zugleich einen Vorausblick auf die später zu gebende Verallgemeinerung der durchgeführten Untersuchungen verbinden können.

Um sogleich an die beiderseits eingeführten Modulsysteme anzuknüpfen, so werden wir offenbar die beiden Moduln \(\zeta_1\), \(\zeta_2\) der fünften Stufe den drei \(z_\alpha\) der Stufe \(q = 7\) gegenüberzustellen haben. Das Entsprechen dieser beiden Systeme gründet sich in erster Linie auf ihr analoges Verhalten gegenüber der Ausübung von Modulsubstitutionen, wobei wir auf die ähnliche Structur der beiderlei Gruppen \(G_{60}\) und \(G_{168}\) zurückgreifen müssen. Die \(\zeta_\alpha\) blieben bis auf eine \NFolio{I}{760}multiplicativ zutretende fünfte Einheitswurzel unverändert, wenn wir die Operation \(S\) ausübten, sie permutierten sich dagegen bei den mit \(S\) vertauschbaren \(V_2\) (vom Zeichen abgesehen). Diesen \(V_2\) entsprechen in der \(G_{168}\) die mit \(S\) vertauschbaren \(V_3\), und wir wissen, dass sich die \(z_\alpha\) gegenüber diesen \(V_3\) cyclisch permutieren, während sie bei Ausübung von \(S\) eine 7\textsuperscript{te} Einheitswurzel als Factor annehmen. Überhaupt aber wolle man bemerken, dass die gesamten \(\zeta_\alpha\)-Substitutionen mit Hülfe der fünften Einheitswurzeln im wesentlichen gerade so aufgebaut sind, wie die \(z_\alpha\)-Substitutionen aus siebenten Einheitswurzeln (cf. Formel (7) \Go{de-f-I-620}{p. 620} und Formeln (5), (7) \Go{de-f-I-705}{p. 705}). Nur ist hier immer der eine Unterschied zu constatieren, dass die \(\zeta_\alpha\) von ungerader, die \(z_\alpha\) aber von gerader Dimension sind, was denn zur Folge hat, dass die \(\zeta_\alpha\) in bekannter Weise eine \(G_{2\cdot 60}\), die \(z_\alpha\) aber nur eine \(G_{168}\) erleiden.

Das Entsprechen in den Structuren der \(G_{60}\) und \(G_{168}\) fanden wir seiner Zeit darin begründet, dass beide Gruppen Specialfälle der zur Primzahlstufe \(q\) gehörenden \(G_{\frac{q(q^2-1)}{2}}\) waren. In letzterer Gruppe ergab \(S\) eine cyclische \(G_q\), und den cyclischen \(G_2\) und \(G_3\) der \(G_{60}\) bez. \(G_{168}\) entsprachen allgemein die cyclischen \(G_{\frac{q-1}{2}}\). Da werden wir nun später ganz allgemein ein System von \(\frac{q-1}{2}\) Moduln \(q^{\text{ter}}\) Stufe kennen lernen, die sich zu den soeben gekennzeichneten Untergruppen gerade so stellen, wie die \(\zeta_\alpha\) bei \(q = 5\) und die \(z_\alpha\) bei \(q = 7\) zu den bezüglichen Gruppen, die des ferneren gegenüber den Modulsubstitutionen ein System linearer Substitutionen erleiden, die aus \(q^{\text{ten}}\) Einheitswurzeln genau so aufgebaut sind, wie die \(z_\alpha\)-Substitutionen aus 7\textsuperscript{ten}, die \(\zeta_\alpha\)-Substitutionen aus 5\textsuperscript{ten} Einheitswurzeln. Diese Modulformen werden in den \(\omega_1\), \(\omega_2\) eine Dimension zeigen, welche mod. 2 mit \(\frac{q+1}{2}\) congruent ist, und \(\frac{q+1}{2}\) ist in der That für \(q = 5\) ungerade, für \(q = 7\) gerade.

Hierüber hinaus wird man sofort die drei Moduln \(\mathsf{A}_\gamma\) bei \(q = 5\) mit den vier \(\mathsf{A}_\gamma\) der siebenten Stufe in Parallele stellen und in diesem Betracht die in der That ganz analogen Formeln, welche die Systeme der \(\mathsf{A}_\gamma\) mit den \(\zeta_\alpha\) bez. den \(z_\alpha\) verbinden, sowie andrerseits die beiderlei Substitutionssysteme der \(\mathsf{A}_\gamma\) vergleichen. Und in der That werden wir späterhin die beiden genannten Modulsysteme als Specialfälle eines bei der \(q^{\text{ten}}\) Stufe existierenden Systems von \(\frac{q+1}{2}\) Grössen \(\mathsf{A}_\gamma\) kennen lernen, an denen wir alle wichtigen, oben für die \(\mathsf{A}_\gamma\) der Stufen \(q = 5\), 7 aufgestellten Formeln verallgemeinert finden werden. Diese Moduln \(q^{\text{ter}}\) Stufe \(\mathsf{A}_\gamma\) werden übrigens in den \(\omega_1\), \(\omega_2\) eine Dimension zeigen, \NFolio{I}{761}die modulo 2 mit \(\frac{q-1}{2}\) congruent ist, was wieder für \(q = 5\) und 7 auf die wohlbekannten Verhältnisse zurückkommt.

Indem wir unter Gebrauch der eingeführten Modulsysteme beiderseits für \(q = 5\), 7 die bezüglichen Galois'schen Probleme ausführlich formulieren konnten, entsprachen einander wiederum ins einzelne die von uns betrachteten Resolventen der beiderlei Probleme. Der Resolvente sechsten Grades bei \(q = 5\) stellte sich bei \(q = 7\) die Resolvente achten Grades an die Seite, und wir überblicken sofort, dass wir ihnen entsprechend bei der allgemeinen Primzahlstufe eine Resolvente \((q + 1)^{\text{ten}}\) Grades besitzen, nämlich diejenige, die den \((q + 1)\) halbmetacyclischen \(G_{\frac{q(q-1)}{2}}\) zugehört.

Minder durchschlagend ist es, wenn wir der Resolvente fünften Grades bei \(q = 5\) die beiden Resolventen siebenten Grades bei \(q = 7\) gegenüberstellen. Hier weiss man ja auch, dass das Herabsinken des Grades auf die Stufenzahl \(q\) selbst eine particuläre Eigenschaft ist, welche die Stufen \(q = 5\), 7 nur noch mit \(q = 11\) teilen. Immer aber werden wir es als eine unserer Hauptaufgaben für später ansehen müssen, dass wir die beiden Resolventen 11\textsuperscript{ten} Grades bei \(q = 11\) in einfachster Weise wirklich bilden.

Um die hiermit gekennzeichneten Verallgemeinerungen unserer bisherigen Entwicklungen zu ermöglichen, werden wir uns indes zweckmässig mit neuen Hülfsmitteln versehen müssen. Es würde freilich möglich sein, z. B. auch noch die 11\textsuperscript{te} Stufe unter Anwendung der directen Riemann'schen Schlussweise völlig zu erledigen\Fn{Man sehe in diesem Betracht die Abhandlung von \Name{Klein}: \emph{Über Transformation elfter Ordnung der elliptischen Functionen}, Math. Ann. Bd. 15, p. 533 (1879).}; indessen hält es für die einzuführenden Moduln bei wachsender Stufenzahl immer schwerer, sich mit den Anfangsgliedern der Reihenentwicklungen zu versehen, und letzterer bedarf man zu ausführlichen Rechnungen, wie wir wiederholt erfahren haben, allenthalben. Es erscheint demnach geboten, für die höheren Stufenzahlen von analytischen Darstellungen der zu gebrauchenden Moduln geradezu unseren Ausgangspunkt zu nehmen; und da ist es nun wichtig, dass uns derartige Darstellungen bei passendem Ansatz durch die \emph{Transformation und Teilung der doppeltperiodischen Functionen} geliefert werden. Das Eingehen auf diesen Gegenstand, das bei der bezeichneten Sachlage unsere nächste Aufgabe sein muss, hat aber auf der anderen Seite auch noch den Zweck, dass wir die voraufgehend in Geltung gewesenen Methoden und Gesichtspunkte geradezu in ihrer Anwendbarkeit auf die Theorie der Transformation \NFolio{I}{762}und Teilung der doppeltperiodischen Functionen prüfen wollen. Wir werden dabei nicht nur diese ganze Theorie in das übersichtliche Schema der voraufgehenden Entwicklungen eingeordnet finden, sondern wir werden eben in unseren früheren Entwicklungen die Mittel haben, in mehrfachem Betracht über die Transformationstheorie Aufschlüsse zu geben, welche die überlieferte Gestalt dieser Theorie nur erst unvollkommen zu ermitteln vermochte. Überhaupt aber gewinnen wir von da aus vollständige \emph{analytische Darstellungen für diejenigen Moduln, die wir im Laufe der letzten vier Kapitel kennen gelernt haben, in ihrer Abhängigkeit von \(\omega_1\), \(\omega_2\).} Derartige Darstellungen zu liefern ist ja eine der Aufgaben, deren Ableistung wir uns vorgenommen hatten (cf. \Go{de-f-I-589}{p. 589}). --- Indem wir so einiger Hauptaufgaben gedenken, welche in unseren ferneren Entwicklungen zu behandeln sein werden, wollen wir noch ausdrücklich zufügen, dass wir daselbst auch den \emph{zahlentheoretischen Anwendungen} der Transformationstheorie und der Modulfunctionen überhaupt gerecht zu werden hoffen. Im übrigen darf es als selbstverständlich angesehen werden, dass wir bei diesem kurzen Überblick nur die Hauptzweige unserer künftigen Entwicklungen kennzeichnen konnten.

\SecHead{\SecMark{1-3-7-s10}{§ 10. Von der Bedeutung der Modulfunctionen für die Theorie der allgemeinen linear-automorphen Functionen}}{§ 10.}{Von der Bedeutung der Modulfunctionen für die Theorie der allgemeinen linear-automorphen Functionen.}
Letzten Endes können wir nicht unterlassen, einen Blick auf eine weitere sehr wichtige Verwendung der vorausgehenden Untersuchungen zu werfen, die freilich über den engeren Gegenstand der Modulfunctionen hinausweist. Man darf nämlich die Theorie der Modulfunctionen, und zwar gerade die hier vorgeführte Behandlung derselben, als eine Vorstufe zu den allgemeinen Entwicklungen betrachten, welche \Name{Poincaré} und \Name{Klein} über eindeutige Functionen mit linearen Transformationen in sich gegeben haben. Dahin gehören denn z. B. auch diejenigen Functionen, welche wir früher dadurch erhielten, dass wir die algebraischen Functionen einer Fläche \(F_\mu\) in Abhängigkeit von der bezüglichen \(s\)-Function auffassten, oder endlich noch allgemeiner, dass wir die algebraischen Functionen einer beliebigen \(F_n\) auf die zugehörige \(\eta\)-Function (vergl. die Note \Go{de-f-I-581}{p. 581}) bezogen\Fn{Hr. \Name{Poincaré} hat über die gedachten Functionen ausser einer grossen Reihe kleinerer mit dem Jahre 1881 beginnender Noten in der\Sic{k146} Comptes Rendus zunächst 1881 einen Aufsatz in den Mathematischen Annalen (Bd. 19: \emph{Sur les fonctions uniformes qui se reproduisent par des substitutions linéaires}), dann ferner in den Jahren 1882--84 fünf grössere Abhandlungen in den ersten Bänden der Acta mathematica veröffentlicht; dieselben sind: 1) \emph{Théorie des groupes fuchsiens} (Bd. 1, p. 1), 2) \emph{Mémoire sur les fonctions fuchsiennes} (Bd. 1, p. 193), 3) \emph{Mémoire sur les groupes kleinéens} (Bd. 3, p. 49), 4) \emph{Sur les groupes des équations linéaires} (Bd. 4, p. 201), 5) \emph{Mémoire sur les fonctions zétafuchsiennes} (Bd. 5, p. 209). Die bezüglichen Arbeiten von Hrn. \Name{Klein} sind ausser den früher immer wieder namhaft gemachten Abhandlungen über Modulfunctionen (cf. die Nachweise \Go{de-f-I-142}{p. 142} und 308): \emph{Über eindeutige Functionen mit linearen Transformationen in sich} (Math. Ann. Bd. 19 und 20, 1882), \emph{Neue Beiträge zur Riemann'schen Functionentheorie} (Math. Ann. Bd. 21, 1882). Hr. \Name{Klein} bezeichnet die hier in Betracht kommenden Functionen neuerdings als \emph{linear-automorphe Functionen} oder wohl auch kurzweg als \emph{automorphe Functionen.}}.

\NFolio{I}{763}Für die Theorie der hiermit gemeinten Functionen erweisen sich nun in der That alle Hauptgesichtspunkte der allgemeinen Erörterungen unserer obigen Abschnitte II und III als fundamental. Um das zu belegen, erinnern wir hier zuvörderst nur an die in II, 1 entworfene Theorie der linearen Substitutionen und der zu den Gruppen linearer Substitutionen gehörenden Fundamentalbereiche. Diese Theorie weist keinerlei besondere Bezugnahme auf die Modulgruppe auf, passt vielmehr gleichmässig auf alle Gruppen linearer Substitutionen. Wir lernten dabei den Unterschied zwischen Gruppen mit endlichem Fundamentalbereich und Gruppen ohne einen solchen kennen (cf. \Go{de-f-I-191}{p. 191} und 209) und bemerkten, dass nur Gruppen der ersteren Art in der Theorie der eindeutigen Functionen in Betracht kommen können. Insofern für eine derartige Gruppe durch die Kantenzuordnung des Fundamentalbereichs ein System von erzeugenden Substitutionen gegeben war, konnte die Gruppe durch das Fundamentalpolygon geradezu als definiert angesehen werden, ein Satz, von welchem wir für die aus Modulsubstitutionen bestehenden Gruppen einen weitgehenden Gebrauch machten.

Bei der Bildung „der zu einer Gruppe gehörenden Functionen“\Fn{Die Ausdrucksweise ist genau so zu verstehen, wie wir sie oben bei den aus Modulsubstitutionen bestehenden Gruppen gebrauchten.} sind Poincaré und Klein verschiedene Wege gegangen. Während nämlich der erstere durch direct angesetzte convergente Reihen von charakteristischer Bauart\Fn{Dieselbe beruht auf einer wichtigen Verallgemeinerung der Eisenstein'schen Reihen für die doppeltperiodischen Functionen.} zugehörige Functionen herstellte, war für Klein der Anschluss an die Riemann'sche Theorie der algebraischen Functionen und die zugehörigen Existenztheoreme der gewiesene Weg. In der That dürfte hier für uns sofort verständlich sein, wie sich ganz im Sinne unseres dritten Abschnittes das einzelne Polygon einer Gruppe auch im allgemeineren Falle durch Zusammenfaltung seiner auf einander bezogener\Sic{k147} Ränder in eine im Raum gelegene Riemann'sche Fläche umsetzen lässt, und wie wir nun weiter von den auf dieser Fläche existierenden eindeutigen Functionen ohne wesentlich singuläre Punkte die für unsere Gruppe gesuchten Functionen hernehmen. Auf die \NFolio{I}{764}letzteren überträgt sich also ohne weiteres der ganze Apparat der Riemann'schen Theorie genau in der Weise, wie wir das oben im speciellen für die Modulfunctionen kennen lernten.

Es ist übrigens für uns von besonderem Interesse, dass Poincaré vermöge seiner Reihen direct nur diejenigen Functionen bildet, welche er als „\emph{fonctions théta}“ bezeichnet, und aus denen erst durch Quotientenbildung die bei den Substitutionen der Gruppe unveränderlichen Functionen hervorgehen. Es muss uns diese Sachlage sofort verständlich sein; denn jene gemeinten Functionen entsprechen direct unseren Modul\emph{formen}, und die Analogie wäre eine noch augenfälligere geworden, falls sich Hr. Poincaré der \emph{homogenen Schreibweise} bedient hätte. Letztere dürfen wir aber für die vorliegenden Zwecke um so mehr als sachgemäss anerkennen, als die Formen gegenüber den homogenen Substitutionen direct invariant sind, während sich Poincaré's „fonctions théta“ bei Ausübung einer zugehörigen Substitution immer noch um einen von der letzteren abhängigen Factor ändern.

Wenn nun in der That für die so umgrenzte Theorie der automorphen Functionen die elliptischen Modulfunctionen die ersten bis ins einzelne betrachteten Beispiele liefern, so mag man nach den Gründen forschen, warum die geschichtliche Entwicklung gerade diese Beispiele als erste an die Hand gab. Man wird da erstlich die enge Verwandtschaft der Modulfunctionen mit den doppeltperiodischen Functionen, sodann aber den besonders zugänglichen arithmetischen Charakter der Modulgruppe anführen. Man muss wohl in letzterem Umstande den Hauptgesichtspunkt sehen; denn auch der erstere führt auf ihn zurück, wie leicht weiter ausgeführt werden könnte.

Hier finden wir also allgemein eine Sachlage, wie wir sie oben (\Go{de-f-I-387}{p. 387}) bei der Besprechung des gruppentheoretischen Problems der Modulfunctionen insbesondere kennen lernten. \emph{Nur diejenigen automorphen Functionen vermögen wir in erschöpfender Weise zu behandeln, deren zugehörige Gruppen wir von arithmetischer Seite beherrschen}, und das sind einstweilen allein die Congruenzgruppen innerhalb der Modulgruppe und einige wenige Gruppen verwandter Art. Zwischen der Zahlentheorie und der Mannigfaltigkeit der geometrischen Figuren, deren Bildungsgesetz wir überblicken, besteht eben zur Zeit noch ein Missverhältnis. Wir können in diesem Betracht nur wiederholen, was wir schon einmal (\Go{de-f-I-418}{p. 418}) betonten, dass nämlich die Zahlentheorie von der Fülle der sich hier geometrisch aufdrängenden Probleme eine wesentliche Weiterentwicklung erfahren dürfte, und müssen nun hinzusetzen, dass eben hiervon eine exacte Durchbildung der Theorie der automorphen Functionen abzuhängen scheint.

\clearpage
\Drop{\Here-vol2}{1}{Band II}
\UnitStart{R2}{2}{Band II. Titel, Vorrede und Inhalt}{4}
\NFolio{II}{I}\Center{FELIX KLEIN,}
\Center{VORLESUNGEN}
\Center{ÜBER DIE}
\Center{THEORIE DER ELLIPTISCHEN MODULFUNCTIONEN}
\Center{AUSGEARBEITET UND VERVOLLSTÄNDIGT}
\Center{VON}
\Center{\textsc{Dr.} ROBERT FRICKE.}
\ShortRule
\Center{ZWEITER BAND.}
\Center{FORTBILDUNG UND ANWENDUNG DER THEORIE.}
\ShortRule
\Center{MIT EINIGEN IN DEN TEXT GEDRUCKTEN FIGUREN.}
\Center{LEIPZIG,}
\Center{DRUCK UND VERLAG VON B. G. TEUBNER.}
\Center{1892.}
\clearpage\NFolio{II}{III}\ChapTitle{\SecMark{R2-h3}{Vorrede}Vorrede.}
Wenn ich bei der Herausgabe des zweiten Bandes der „Vorlesungen über die Theorie der elliptischen Modulfunctionen“ noch einmal die Gelegenheit zu einigen einleitenden Worten ergreife, so lasse ich mich dabei durch eine didactische Absicht leiten. Infolge des nicht geringen Umfanges, den die Bearbeitung der Modulfunctionen angenommen hat, liegt nämlich einigermassen die Gefahr vor, dass zumal dem Studierenden bei der Lectüre des Werkes und bei der Aufsuchung seiner Hauptgedanken die Zeit mangelt oder die Kraft erlahmt. Nun ist ja freilich die Umfänglichkeit des vorliegenden Buches zum guten Teil eine Folge jener Breite der Darstellung, deren ich mich eben zur Erleichterung des einführenden Studiums von vornherein befleissigt habe. Andrerseits stellen doch zahlreiche Entwicklungen nur eine Art Concession an sonstige Auffassungsweisen unserer Gegenstände vor, andere Untersuchungen wieder haben nur den Charakter von Einzelausführungen, denen ein systematisches Studium ohne Einbusse für das Gesamtverständnis wenigstens nicht überall gewidmet zu werden braucht. Dabei ist es zweifellos für den Anfänger nicht immer leicht, einer gerade vorliegenden Untersuchung sogleich mit sicherem Urteil anzusehen, welche Stellung derselben im Gesamtaufbau des Buches zukommt; ich glaube demnach der Brauchbarkeit des letzteren nur dienen zu können, wenn ich hier in der fraglichen Hinsicht ein paar Fingerzeige zu geben mir erlaube.

Jedenfalls denke ich es mir weitaus am zweckmässigsten, das Studium des Buches mit den drei ersten Kapiteln des zweiten Abschnitts zu beginnen, wobei man gern, wenn man will, die auf Abschnitt I zurückbezüglichen §§ 6 bis 8 im Kapitel II, 1 zuvörderst überspringen mag. Immerhin wird § 9 verständlich sein, wenn man sich nur den Begriff der Modulsubstitution aus Abschnitt I aneignen will\Fn{Zur Auffindung der betreffenden Stellen bediene man sich des am Schlusse vorliegenden Bandes angefügten Sachregisters.}. Demnächst würde das systematische Studium des Kapitels I, 3 \NFolio{II}{IV}anzuempfehlen sein, insofern in den vier bis nun genannten Kapiteln das eigentliche Fundament für die Theorie der Modulfunctionen zu erblicken ist. Wenn sich übrigens im zuletztgenannten Kapitel I, 3 zahlreiche Beziehungen teils auf vorangegangene Entwicklungen teils auf die Vorlesungen über das Ikosaeder finden, so hoffe ich sollen dieselben mehr anregen als das Verständnis erschweren.

Die Bezugnahme auf die Theorie der elliptischen Functionen in ihrer hergebrachten Gestalt weist aus dem wesentlichen Gedankenkreise des Buches hinaus. In diesem Sinne kann ich nur sehr betonen, dass die Kapitel I, 1 und I, 2 sowie Teile von I, 4 in keiner Weise zu den grundlegenden zu rechnen sind, dass ihnen vielmehr nur eine beiläufige Bedeutung zuzurechnen ist. Ich kann demnach auch nur raten, man wolle sich beim anfänglichen Studium nach Absolvierung der vier oben genannten Kapitel II, 1, 2, 3, I, 3 sogleich die beiden Grundprobleme der Modullehre zu eigen machen, wie sie im Kapitel I, 4 Seite 139 ff. entwickelt sind, um demnächst in einer gleich zu bezeichnenden Weise das Studium fortzusetzen. Im übrigen wird der Kenner der Ikosaedertheorie schon von selbst nach der ausführlichen Begründung jener beiden Grundprobleme in den §§ 6 bis 13 des Kapitels I, 4 greifen. Dass aber durch das Kapitel I, 2 sowie durch die Anfangsparagraphen von I, 4 die Wünsche der Differentialgleichungstheoretiker ausreichende Berücksichtigung gefunden haben, darf ich gewiss hoffen.

Als ganz wesentliche Erörterungen muss ich jetzt weiter diejenigen bezeichnen, welche den Inhalt der beiden Kapitel II, 4, 5 ausmachen. Zumal sind es die geometrischen Überlegungen und Massnahmen, die hier durch immer erneute Einübung zur Gewohnheit werden sollen; und es ist eine durchaus missverständliche Auffassung, wollte man in den fraglichen Kapiteln der Geometrie nur eine nebensächliche Rolle, etwa als Mittel der Veranschaulichung sonstiger (analytischer) Massnahmen, zuerteilen. Die hier bezweckte Schulung in der anschauungsmässigen Behandlung gruppentheoretischer und functionentheoretischer Gegenstände ist namentlich auch für die Theorie der automorphen Functionen (auf welche unser Buch doch vorbereiten soll) von der allergrössten Wichtigkeit.

Weit eher dürfte in den beiden folgenden Kapiteln II, 6, 7 eine Kürzung der Lectüre zulässig sein; ich kann hier als unentbehrlich geradezu nur die drei ersten Paragraphen von II, 6 und die fünf ersten von II, 7 bezeichnen. Alles übrige, sowie namentlich auch die beiden Kapitel II, 8 und II, 9 haben den Charakter von Einzelausführungen. Hiermit soll diesen Specialentwicklungen die Bedeutung, welche sie für sich haben mögen, keineswegs abgesprochen werden; \NFolio{II}{V}es wäre ja in der That unzweckmässig gewesen, hätten wir bis dahin beständig Hülfsmittel auf Hülfsmittel für künftige Untersuchung gehäuft, wenn wir deren Brauchbarkeit nun nicht auch unmittelbar an der Materie unserer Untersuchung aufweisen wollten. Gleichwohl muss man es einigermassen dem Leser überlassen, aus den mannigfachen gruppentheoretischen Einzelheiten der genannten Kapitel nach eigenem Urteil und Geschmack eine Auswahl zu treffen. Es sei nur noch betont, dass die halbmetacyclischen Untergruppen von \Go{de-f-II-460}{pag. 460} in den späteren Teilen des Werkes immer wieder eine Rolle spielen, und dass vor allem der \Go{de-f-II-489}{pag. 489} formulierte wunderbare Satz von Galois im Verein mit seinen künftigen Anwendungen (\Go{de-f-I-646}{pag. 646} und 749 im ersten Bande, \Go{de-f-II-419}{pag. 419} des zweiten Bandes) wohl die schönste Zierde der Theorie der Modulfunctionen geliefert hat.

Die functionentheoretischen Ausführungen betreffend, so greifen die beiden Kapitel III, 1, 2, und dann zugleich auch ihre Fortsetzung im zweiten Bande (Kapitel VI, 1, 2 daselbst) über die eigentliche Gedankenentwicklung der Modulfunctionen hinaus, insofern die genannten Kapitel einen für sich stehenden Abriss der allgemeinen Riemann'schen Theorie der algebraischen Functionen liefern. Dass in der Fortentwicklung der Modulfunctionen übrigens immer nur einzelne Resultate der genannten allgemeinen Theorie zur Verwertung kommen, durfte nicht hindern, dem Leser die Kenntnisnahme auch des Weges, der zu diesen Resultaten hinführt, wenigstens zu ermöglichen. Aber ich kann nicht zweifeln, dass ein Leser, welcher sich nur den Sinn der Existenztheoreme, die Eigenart der Functionen \(\varphi\), sowie endlich einiges Wenige über die curventheoretische Vorstellungsweise zu eigen gemacht hat, in den Abschnitten III, IV, V kaum Schwierigkeiten finden wird. Das volle Verständnis der allgemeinen Theorie der algebraischen Correspondenzen und der Modularcorrespondenzen setzt indessen durchaus einen etwas weiter gehenden Überblick über die Theorie der algebraischen Functionen voraus und erfordert das eingehendere Studium der genannten Kapitel.

Die Anwendbarkeit der allgemeinen Riemann'schen Existenztheoreme auf das functionentheoretische Grundproblem der Modullehre führt im Kapitel III, 3 zur allgemeinen Auflösung dieses Problems, und man darf in diesem Sinne das Kapitel III, 3 als den wesentlichen Mittelpunkt des ganzen Werkes ansehen. Von den weiter folgenden vier letzten Kapiteln des dritten Abschnitts gilt wieder dasselbe, wie von den Schlusskapiteln des zweiten Abschnitts, nämlich dass sie Einzelausführungen darstellen, und zwar hier von der allgemeinen Theorie in III, 3. Dass hierbei die weitaus interessanteste Theorie \NFolio{II}{VI}der siebenten Stufe an die letzte Stelle gelangte, hat seinen Grund in der Absicht, dass ihr gegenüber Entwicklungen, wie die zur achten und sechzehnten Stufe gehörenden, die doch zumal auch historisch einiges Interesse beanspruchen, nicht gar zu sehr in den Hintergrund gedrängt erscheinen möchten.

War schon im bisherigen dem Leser mehrfach anheimgestellt, gemäss seinen eigenen Zwecken eine Auswahl aus dem dargebotenen Stoffe zu treffen, so gilt dies in noch weit höherem Grade von dem gesamten Inhalte des zweiten Bandes. Umfangreiche Partieen sind hier als zur Theorie der elliptischen Functionen gehörig anzusehen, und dies gilt in erster Linie vom grössten Teile des vierten Abschnitts. Die Transformationstheorie nimmt hier im Gegensatze zur Teilung der doppeltperiodischen Functionen den breiteren Raum ein; und ich will nicht unterlassen, das Kapitel IV, 2 sowie die Paragraphen 6, 7, 8 und 9 im Kapitel IV, 3 als die wichtigsten zu bezeichnen. Mit den fünf ersten Paragraphen des Kapitels IV, 3 aber ist es ein eigen Ding. Zur systematischen Ableitung der in der Transformationstheorie höherer Stufe eintretenden Fragen erschien mir die Einschaltung der abstracten und folglich schwierigen Überlegungen in §§ 3 und 4 des in Rede stehenden Kapitels nötig; aber die Möglichkeit der Transformationsgleichungen und speciell der Modulargleichungen in „Specialfällen“ von Congruenzmoduln höherer Stufe wird man mit Hülfe der §§ 6 ff. von IV, 3 sicher auch ohne die allgemeinen Principien in §§ 3, 4 klarlegen können. Als zwei weiterhin gar nicht mehr zur Verwendung kommende Entwicklungen möchte ich endlich die in § 10 und 11 des fraglichen Kapitels bezeichnen.

Es wäre wohl nutzlos, die Anweisungen für das Studium des vorliegenden Werkes in der bisherigen detaillierten Weise fortzuführen. Es wird sich aus den übrig bleibenden Kapiteln des zweiten Bandes auch ohnedies der Geometer die Theorie der elliptischen Normalcurven und die der Correspondenzen herausgreifen, der Analytiker aber die Darstellungen in den Kapiteln V, 2 bis V, 4, zumal die merkwürdigen Potenzreihen in V, 3. Es findet des ferneren der Arithmetiker die mannigfachen Anwendungen auf die Theorie der binären quadratischen Formen und ihre Classenzahlrelationen vor, während endlich für den Functionentheoretiker der Ausbau der Theorie der elliptischen Functionen nach Seite der Modulargleichungen und -Correspondenzen in Betracht kommt.

Nur in letzterer Beziehung sei hier noch eine Bemerkung gestattet. Man wird vielleicht finden, dass die Theorie der Modulargleichungen \NFolio{II}{VII}in Abschnitt V zu weit in die Einzelheiten hineingetrieben sei. Ich kann hierauf --- wenn anders es überhaupt einer Abwehr bedarf --- nur mit dem gleichen Gedanken antworten, den ich mir oben schon einmal erlaubte: was hilft die wiederholte Angabe, durch die Theorie der Modulfunctionen seien die überkommenen Probleme der elliptischen Functionen ein gut Teil weiter gelöst, wenn wir nicht, wo es angeht, zeigen, dass dem wirklich so ist!

Unserer Behandlung der Modularcorrespondenzen entspringt vielleicht der gegenteilige Vorwurf, nicht hinreichend weit den Einzelentwicklungen gerecht zu werden, die hier einmal vorliegen. Der Kundige weiss ja, dass es sich hier um das vielumworbene Gebiet der \(\vartheta\)-Relationen und irrationalen Modulargleichungen handelt. Gewiss sei gleich zugegeben, dass nur ein sehr begrenzter Ausschnitt aus den vielfachen hierher gehörenden Untersuchungen directe Berücksichtigung (in VI, 6) finden konnte. Aber hier lag es auch durchaus nicht im Sinne unseres Werkes, das Überkommene durch neue Einzelresultate zu überbieten; vielmehr lag aller Nachdruck darauf, an einer enge umgrenzten Auswahl von Beispielen die neue Auffassung der irrationalen Modulargleichungen klarzulegen, die dann künftighin ihren Weg auch zu den übrigen \(\vartheta\)-Relationen finden mag. Und der Wert dieser neuen Auffassung schien darin zu bestehen, dass die irrationalen Modulargleichungen nicht als unverstandene Producte einer zufällig geleiteten analytischen Rechnung erschienen, dass sie vielmehr als Darstellungsformen gewisser Modularcorrespondenzen und damit als notwendige Glieder einer geometrisch-algebraischen Gedankenentwicklung auftraten, deren wirksame Zugkraft man in sonstigen Gebieten der Functionentheorie nicht in Frage stellt.~---

Vielleicht sollte ich hier am Schlusse des Vorwortes mir noch eine kurze Mitteilung über die geplante Fortsetzung der „Vorlesungen über die Theorie der Modulfunctionen“ erlauben; aber ich könnte doch nur wiederholen, was in Anbetracht einer künftigen Behandlung der „automorphen Functionen“ in den Schlusszeilen unseres gegenwärtigen Buches in Aussicht genommen ist.

\Sp{Kiel}, den 31. Juli 1892.

\Right{\textbf{Robert Fricke.}}
\clearpage\NFolio{II}{VIII}\ChapTitle{\SecMark{R2-h4}{Inhalts-Verzeichnis}Inhalts-Verzeichnis.}
\TocPart{Vierter Abschnitt.}{Einführung von Teilungs- und Transformationsgrössen und deren algebraischen Relationen.}{2-4-0}
\TocChap{Erstes Kapitel.}{Die Teilwerte doppeltperiodischer Functionen und die speciellen Teilungsgleichungen.}{2-4-1}
\TocSec{§ 1.}{Gruppentheoretische Grundlagen für die Theorie der elliptischen Functionen}{2}{2-4-1-s1}
\TocSec{§ 2.}{Entwicklung der Grundprobleme der Theorie der elliptischen Functionen}{5}{2-4-1-s2}
\TocSec{§ 3.}{Gruppentheoretische Untersuchung der \(n^{\text{ten}}\) Teilwerte \(f_{\lambda\mu}\) einer doppeltperiodischen Function erster Stufe}{8}{2-4-1-s3}
\TocSec{§ 4.}{Die zu den Teilwerten \(f_{\lambda\mu}\) gehörenden Teilungsgleichungen}{10}{2-4-1-s4}
\TocSec{§ 5.}{Algebraischer Charakter der \(f_{\lambda\mu}\). Die Teilwerte \(\wp_{\lambda\mu}\), \(\wp_{\lambda\mu}'\)}{12}{2-4-1-s5}
\TocSec{§ 6.}{Methode zur Bestimmung der Coefficienten der Teilungsgleichungen}{15}{2-4-1-s6}
\TocSec{§ 7.}{Normierung der \(\wp_{\lambda\mu}\), \(\wp_{\lambda\mu}'\). Specialbetrachtungen für \(n=3, 4, 5\)}{18}{2-4-1-s7}
\TocSec{§ 8.}{Einführung der Functionen \(\sigma_{\lambda\mu}(u\,|\,\omega_1, \omega_2)\)}{22}{2-4-1-s8}
\TocSec{§ 9.}{Gruppentheoretische Untersuchung der \(\sigma\)-Teilwerte}{24}{2-4-1-s9}
\TocSec{§ 10.}{Functionentheoretische Untersuchung der \(\sigma\)-Teilwerte}{26}{2-4-1-s10}
\TocSec{§ 11.}{Specialbetrachtung der \(\sigma_{\lambda\mu}\) für \(n=2\) und 3}{29}{2-4-1-s11}
\TocSec{§ 12.}{Specialbetrachtung der \(\sigma_{\lambda\mu}\) für \(n=5\) und 7. Verallgemeinerung}{31}{2-4-1-s12}
\TocChap{Zweites Kapitel.}{Die Transformation \(n^{\text{ter}}\) Ordnung erster Stufe und die Transformationsgleichungen erster Stufe.}{2-4-2}
\TocSec{§ 1.}{Erste Einführung der Transformation \(n^{\text{ter}}\) Ordnung erster Stufe. Die functionentheoretischen Repräsentanten}{37}{2-4-2-s1}
\TocSec{§ 2.}{Das Transformationspolygon \(n^{\text{ter}}\) Ordnung}{40}{2-4-2-s2}
\TocSec{§ 3.}{Zweite Einführung der Transformation \(n^{\text{ter}}\) Ordnung erster Stufe. Die arithmetischen Repräsentanten}{44}{2-4-2-s3}
\TocSec{§ 4.}{Beziehung zwischen den functionentheoretischen und arithmetischen Repräsentanten}{46}{2-4-2-s4}
\NFolio{II}{IX}\TocSec{§ 5.}{Verzweigung und Geschlecht des Transformationspolygons \(n^{\text{ter}}\) Ordnung}{49}{2-4-2-s5}
\TocSec{§ 6.}{Functionentheoretische Betrachtung der Transformation. Die Transformationsgleichungen}{52}{2-4-2-s6}
\TocSec{§ 7.}{Die Transformationsgleichungen für \(J(\omega)\). Begriff der Modulargleichung}{54}{2-4-2-s7}
\TocSec{§ 8.}{Ersatz der Modulargleichung bei den Ordnungen des Geschlechtes \(p=0\)}{58}{2-4-2-s8}
\TocSec{§ 9.}{Zusammenhang der Hauptmoduln \(\tau\) mit der transformierten Discriminante \(\Delta\)}{62}{2-4-2-s9}
\TocSec{§ 10.}{Weitere Formeln für die transformierte Discriminante \(\Delta\)}{65}{2-4-2-s10}
\TocSec{§ 11.}{Bemerkungen über die Formeln für die transformierten \(\Delta\)}{68}{2-4-2-s11}
\TocSec{§ 12.}{Einführung der zur ersten Stufe adjungierten formentheoretischen Transformationsgleichungen}{72}{2-4-2-s12}
\TocSec{§ 13.}{Von der Existenz der formentheoretischen Transformationsgleichungen bei Primzahlordnung \(n=q\) und \(n=q^2\)}{74}{2-4-2-s13}
\TocSec{§ 14.}{Gestalt der Transformationsgleichungen für die Wurzeln aus \(\Delta\)}{77}{2-4-2-s14}
\TocSec{§ 15.}{Historisches über die formentheoretischen Transformationsgleichungen}{80}{2-4-2-s15}
\TocChap{Drittes Kapitel.}{Allgemeine Grundlagen für die Transformation \(n^{\text{ter}}\) Ordnung einer beliebigen Modulfunction.}{2-4-3}
\TocSec{§ 1.}{Charakter einer transformierten Modulfunction}{84}{2-4-3-s1}
\TocSec{§ 2.}{Gruppe einer transformierten Modulfunction \(z'\). Reducibilität der Relation \(f(z', J)=0\)}{86}{2-4-3-s2}
\TocSec{§ 3.}{Excurs über ein allgemeines Princip der Gruppentheorie: Der Fall ausgezeichneter Untergruppen}{88}{2-4-3-s3}
\TocSec{§ 4.}{Fortsetzung des Excurses: Der Fall beliebiger Untergruppen}{91}{2-4-3-s4}
\TocSec{§ 5.}{Gleichberechtigung der transformierten Moduln \(z'(\omega)\)}{94}{2-4-3-s5}
\TocSec{§ 6.}{Angaben über die Beziehung zwischen \(z'\) und \(z\). Ausschluss der Nichtcongruenzmoduln}{96}{2-4-3-s6}
\TocSec{§ 7.}{Die Transformationsgleichung für einen Congruenzmodul \(z\) beliebiger Stufe}{99}{2-4-3-s7}
\TocSec{§ 8.}{Von den Modulargleichungen höherer Stufe}{102}{2-4-3-s8}
\TocSec{§ 9.}{Die Repräsentantensysteme für Transformation \(n^{\text{ter}}\) Ordnung \(m^{\text{ter}}\) Stufe}{105}{2-4-3-s9}
\TocSec{§ 10.}{Ein besonderer Satz für den Fall nicht relativ primer \(m\), \(n\)}{108}{2-4-3-s10}
\TocSec{§ 11.}{Berechnung von \(\omega\) bei gegebenem Modul durch Transformationsketten}{111}{2-4-3-s11}
\TocChap{Viertes Kapitel.}{Von der Aufstellung der Modulargleichungen höherer Stufe unter besonderer Berücksichtigung von \(m=5\) und 16.}{2-4-4}
\TocSec{§ 1.}{Existenz und Anzahl der Modulargleichungen für einige Hauptmoduln}{118}{2-4-4-s1}
\TocSec{§ 2.}{Vertauschbarkeit der Argumente im Ausdruck der Modulargleichungen}{122}{2-4-4-s2}
\TocSec{§ 3.}{Invariantentheoretische Aufstellungsmethode der Modulargleichungen}{126}{2-4-4-s3}
\TocSec{§ 4.}{Bildung der Formensysteme durch Polarisation im Falle der Cogredienz}{130}{2-4-4-s4}
\TocSec{§ 5.}{Von der Tragweite des Falles der Cogredienz}{133}{2-4-4-s5}
\TocSec{§ 6.}{Die vollen Formensysteme für die Modulargleichungen des Ikosaeders}{137}{2-4-4-s6}
\TocSec{§ 7.}{Die vollen Formensysteme für die Jacobi'schen Modulargleichungen}{141}{2-4-4-s7}
\NFolio{II}{X}\TocSec{§ 8.}{Weitere Hülfsmittel bei der Aufstellung der Modulargleichungen. Geschichtliches}{144}{2-4-4-s8}
\TocSec{§ 9.}{Beispiele von Modulargleichungen \(m=5, 16\). Bemerkung über Nichtcongruenzmoduln}{150}{2-4-4-s9}
\TocSec{§ 10.}{Irrationale Gestalten der Jacobi'schen Modulargleichungen, Modularcorrespondenzen und \(\vartheta\)-Relationen}{154}{2-4-4-s10}
\TocChap{Fünftes Kapitel.}{Anwendung der Modulargleichungen erster Stufe auf die Theorie der ganzzahligen binären quadratischen Formen.}{2-4-5}
\TocSec{§ 1.}{Neue Sätze zur geometrischen Interpretation der binären quadratischen Formen}{161}{2-4-5-s1}
\TocSec{§ 2.}{Die aus der Modulargleichung entspringende Smith'sche Curve für Formen positiver Determinante}{165}{2-4-5-s2}
\TocSec{§ 3.}{Übertragung der Smith'schen Curve auf das Transformationspolygon}{169}{2-4-5-s3}
\TocSec{§ 4.}{Einführung der singulären Moduln erster Stufe \(n^{\text{ter}}\) Ordnung}{174}{2-4-5-s4}
\TocSec{§ 5.}{Beziehung der singulären Moduln zu den quadratischen Formen negativer Determinante}{177}{2-4-5-s5}
\TocSec{§ 6.}{Aufstellung der Classenzahlrelationen erster Stufe}{182}{2-4-5-s6}
\TocSec{§ 7.}{Die „eigentlich“ zur \(n^{\text{ten}}\) Ordnung gehörenden singulären Moduln und ihre Betrachtung im Transformationspolygon}{185}{2-4-5-s7}
\TocSec{§ 8.}{Geschichtliches über die Gleichung der complexen Multiplication}{190}{2-4-5-s8}
\TocSec{§ 9.}{Specialerläuterungen im Anschluss an die Ordnungen \(n=5\) und 7}{196}{2-4-5-s9}
\TocChap{Sechstes Kapitel.}{Anwendung der Ikosaedermodulargleichungen auf die Theorie der ganzzahligen binären quadratischen Formen.}{2-4-6}
\TocSec{§ 1.}{Die Modulargleichungen 5\textsuperscript{ter} Stufe und die Formen positiver Determinante}{204}{2-4-6-s1}
\TocSec{§ 2.}{Ansätze für die Berechnung der Classenzahlrelationen fünfter Stufe}{207}{2-4-6-s2}
\TocSec{§ 3.}{Arithmetische Abzählung der Nullpunkte im Innern des Polygons}{213}{2-4-6-s3}
\TocSec{§ 4.}{Erster Teil der functionentheoretischen Untersuchung in den Polygonspitzen}{218}{2-4-6-s4}
\TocSec{§ 5.}{Zweiter Teil der functionentheoretischen Untersuchung in den Polygonspitzen}{223}{2-4-6-s5}
\TocSec{§ 6.}{Zusammenstellung der Resultate über die Polygonspitzen}{228}{2-4-6-s6}
\TocSec{§ 7.}{Das System der Classenzahlrelationen fünfter Stufe. Angabe der Classenzahlrelationen dritter Stufe}{231}{2-4-6-s7}
\NFolio{II}{XI}\TocPart{Fünfter Abschnitt.}{Analytische Behandlung des functionentheoretischen Grundproblems für die Congruenzgruppen.}{2-5-0}
\TocChap{Erstes Kapitel.}{Einführung in die Theorie der elliptischen Normalcurven \(n^{\text{ter}}\) Ordnung.}{2-5-1}
\TocSec{§ 1.}{Die Definition der elliptischen Normalcurve \(n^{\text{ter}}\) Ordnung und die eindeutigen Transformationen derselben in sich}{237}{2-5-1-s1}
\TocSec{§ 2.}{Geometrisches über die Normalcurve aus der Methode des Projicierens}{242}{2-5-1-s2}
\TocSec{§ 3.}{Das kanonische Coordinatensystem der Normalcurve}{246}{2-5-1-s3}
\TocSec{§ 4.}{Das singuläre Coordinatensystem der \(C_3\). Die zu \(n=3\) gehörigen \(X_\alpha\)}{250}{2-5-1-s4}
\TocSec{§ 5.}{Darstellungen der \(X_\alpha\) durch die \(\sigma\)-Function bei \(n=3\)}{254}{2-5-1-s5}
\TocSec{§ 6.}{Das singuläre Coordinatensystem der \(X_\alpha\) bei beliebigem \(n\)}{257}{2-5-1-s6}
\TocSec{§ 7.}{Erste Normierung der \(X_\alpha\). Darstellung der Collineationsgruppe \(G_{2n^2}\) durch die \(X_\alpha\)}{261}{2-5-1-s7}
\TocSec{§ 8.}{Reihenentwicklungen der \(X_\alpha\) bei beliebigem \(n\)}{265}{2-5-1-s8}
\TocSec{§ 9.}{Die quadratischen Relationen zwischen den \(X_\alpha\)}{267}{2-5-1-s9}
\TocSec{§ 10.}{Theorie der Teilung und Transformation auf Grundlage der elliptischen Normalcurven}{270}{2-5-1-s10}
\TocChap{Zweites Kapitel.}{Die Grössen \(X_\alpha\) betrachtet als Functionen der Perioden \(\omega_1\), \(\omega_2\).}{2-5-2}
\TocSec{§ 1.}{Endgültige Normierung der \(X_\alpha\) bei ungeradem \(n\)}{274}{2-5-2-s1}
\TocSec{§ 2.}{Stufe der \(X_\alpha\) bei ungeradem \(n\). Analytische Darstellungen}{277}{2-5-2-s2}
\TocSec{§ 3.}{Die Modulformen \(z_\alpha\), \(y_\alpha, \ldots\) bei ungeradem \(n\)}{280}{2-5-2-s3}
\TocSec{§ 4.}{Endgültige Normierung der \(X_\alpha\) bei geradem \(n\)}{285}{2-5-2-s4}
\TocSec{§ 5.}{Stufe der \(X_\alpha\) bei geradem \(n\). Analytische Darstellungen}{287}{2-5-2-s5}
\TocSec{§ 6.}{Die Modulformen \(z_\alpha\), \(y_\alpha, \ldots\) bei geradem \(n\)}{289}{2-5-2-s6}
\TocSec{§ 7.}{Transformation der \(X_\alpha\) durch \(S\) und \(T\) bei ungeradem \(n\)}{291}{2-5-2-s7}
\TocSec{§ 8.}{Transformation der \(X_\alpha\) durch \(S\) und \(T\) bei geradem \(n\)}{297}{2-5-2-s8}
\TocSec{§ 9.}{Anzahl der singulären Coordinatenpolyeder. Die \(X_\alpha\)-Gruppe für eine Primzahl \(n=q\)}{300}{2-5-2-s9}
\TocSec{§ 10.}{Excurs über die Summen von Gauss}{304}{2-5-2-s10}
\TocSec{§ 11.}{Isomorphismus der \(X_\alpha\)-Gruppe mit sich selbst bei Ersatz von \(\varepsilon\) durch \(\varepsilon^p\)}{309}{2-5-2-s11}
\TocSec{§ 12.}{Die Substitutionsgruppen der \(y_\alpha\) und \(z_\alpha\). Biquadratische Relationen zwischen den \(z_\alpha\)}{312}{2-5-2-s12}
\TocChap{Drittes Kapitel.}{Bildung neuer Functionen \(n^{\text{ter}}\) Stufe durch bilineare Verbindungen der \(X_\alpha\).}{2-5-3}
\TocSec{§ 1.}{Die 2- und 3-gliedrigen Bilinearverbindungen \(B_\alpha\) der \(X_\alpha\)}{319}{2-5-3-s1}
\TocSec{§ 2.}{Die drei Arten I, II, III von \(p\)-gliedrigen Bilinearverbindungen \(B_\alpha^{(p, n)}\) der \(X_\alpha\)}{324}{2-5-3-s2}
\TocSec{§ 3.}{Reihenentwicklung der Moduln \(\mathsf{A}_\alpha\) für gegen 6 prime \(n\)}{329}{2-5-3-s3}
\NFolio{II}{XII}\TocSec{§ 4.}{Darstellung und Mannigfaltigkeit der \(B_\alpha^{(p, n)}\) des Falles I. Die Functionen \(\mathsf{X}_\alpha(u, v)\)}{333}{2-5-3-s4}
\TocSec{§ 5.}{Darstellungen für die \(B_\alpha\) bez. \(\mathsf{X}_\alpha\) der Fälle II, III}{337}{2-5-3-s5}
\TocSec{§ 6.}{Die ganzzahligen quadratischen Formen \(f(\xi, \eta)\) der Fälle II, III}{341}{2-5-3-s6}
\TocSec{§ 7.}{Mannigfaltigkeit der Functionssysteme \(\mathsf{X}_\alpha\) im Falle II}{346}{2-5-3-s7}
\TocSec{§ 8.}{Mannigfaltigkeit der Functionssysteme \(\mathsf{X}_\alpha\) im Falle III}{349}{2-5-3-s8}
\TocSec{§ 9.}{Die aus den \(\mathsf{X}_\alpha\) entspringenden Modulformen \(\mathsf{A}_\alpha\), \(z_\alpha\), \(y_\alpha, \ldots\)}{351}{2-5-3-s9}
\TocSec{§ 10.}{Reihenentwicklung der Modulformen \(\mathsf{A}_\alpha\), \(z_\alpha, \ldots\) im Falle I}{354}{2-5-3-s10}
\TocSec{§ 11.}{Reihenentwicklung der \(\mathsf{A}_\alpha\), \(z_\alpha, \ldots\) im Falle II. Umordnung nach ansteigenden Potenzen von \(r\)}{357}{2-5-3-s11}
\TocChap{Viertes Kapitel.}{Formentheoretisch-analytische Ausführungen im Gebiete der niedersten Stufenzahlen.}{2-5-4}
\TocSec{§ 1.}{Principien für die Betrachtung ganzer algebraischer Modulformen}{362}{2-5-4-s1}
\TocSec{§ 2.}{Die ganzen Modulformen 2\textsuperscript{ter} Stufe und ihre Bildungsgesetze}{365}{2-5-4-s2}
\TocSec{§ 3.}{Die Moduln 3\textsuperscript{ter} Stufe \(\xi_3\), \(\xi_4\), \(\sqrt[3]{\Delta}\). Beziehung zu den \(\wp_{\lambda\mu}\), \(\wp_{\lambda\mu}'\)}{369}{2-5-4-s3}
\TocSec{§ 4.}{Die zur 3\textsuperscript{ten} Stufe adjungierten Formen \(\sqrt[6]{\Delta}\) und \(y_\alpha\)}{373}{2-5-4-s4}
\TocSec{§ 5.}{Die ganzen Modulformen 4\textsuperscript{ter} Stufe. Formeln für \(\sqrt[4]{\Delta}\) und \(\mu(\omega)\)}{376}{2-5-4-s5}
\TocSec{§ 6.}{Die beiden digredienten binären \(z_\alpha\)-Systeme bei \(n=5\)}{379}{2-5-4-s6}
\TocSec{§ 7.}{Formeln für den Hauptmodul \(\zeta(\omega)\). Darstellung des zweiten \(z_\alpha\)-Systems fünfter Stufe durch die \(\zeta_1\), \(\zeta_2\)}{383}{2-5-4-s7}
\TocSec{§ 8.}{Formentheoretische Gestalt der Resolvente 5\textsuperscript{ten} Grades 5\textsuperscript{ter} Stufe}{386}{2-5-4-s8}
\TocSec{§ 9.}{Das ternäre Modulsystem der \(\mathsf{A}_\alpha\) bei \(n=5\)}{388}{2-5-4-s9}
\TocSec{§ 10.}{Reihenentwicklungen der Moduln 6\textsuperscript{ter} Stufe \(y(\omega)\), \(x(\omega)\)}{390}{2-5-4-s10}
\TocSec{§ 11.}{Potenzreihen für die Moduln \(z_\alpha\), \(\mathsf{A}_\alpha\) 7\textsuperscript{ter} Stufe}{392}{2-5-4-s11}
\TocSec{§ 12.}{Das quaternäre System der \(\mathsf{B}_\alpha\) bei \(n=7\)}{395}{2-5-4-s12}
\TocChap{Fünftes Kapitel.}{Die Modulsysteme elfter Stufe und die zugehörigen Resolventen elften und zwölften Grades.}{2-5-5}
\TocSec{§ 1.}{Die drei \(z_\alpha\)-Systeme elfter Stufe}{402}{2-5-5-s1}
\TocSec{§ 2.}{Von den algebraischen Relationen zwischen den \(z_\alpha\). Specialbetrachtung der \(z_\alpha^{(1)}\)}{406}{2-5-5-s2}
\TocSec{§ 3.}{Die zur \(G_{660}\) gehörenden invarianten Verbindungen der \(z_\alpha\). Beziehungen zu \(g_2\), \(g_3\), \(\Delta\)}{410}{2-5-5-s3}
\TocSec{§ 4.}{Die zu den \(z_\alpha\)-Systemen gehörenden geometrischen Gebilde der Grade 20, 80, 50 im \(R_4\)}{414}{2-5-5-s4}
\TocSec{§ 5.}{Durchschnitt der Curven \(C_{20}\), \(C_{80}\) und der Regelfläche \(F_{100}\) mit den Räumen \(\Phi=0\), \(\Psi=0\)}{416}{2-5-5-s5}
\TocSec{§ 6.}{Die Untergruppen \(G_{60}\) vom Ikosaedertypus. Zugehöriges Polygon \(F_{11}\)}{419}{2-5-5-s6}
\TocSec{§ 7.}{Die einfachsten Moduln der \(\Gamma_{11}\)}{422}{2-5-5-s7}
\TocSec{§ 8.}{Die beiden Resolventen 11\textsuperscript{ten} Grades in functionen- und formentheoretischer Gestalt}{426}{2-5-5-s8}
\TocSec{§ 9.}{Das Transformationspolygon 11\textsuperscript{ter} Ordnung vom Geschlechte \(p=1\)}{429}{2-5-5-s9}
\TocSec{§ 10.}{Die einwertigen Formen \(\mathsf{A}\), \(\mathsf{B}\) und die 2-wertige Function \(\tau\) der \(\Gamma_{12}\)}{431}{2-5-5-s10}
\NFolio{II}{XIII}\TocSec{§ 11.}{Die 3-wertigen Moduln \(\mathsf{E}\) und \(\tau'\) der \(\Gamma_{12}\). Relation zwischen \(\tau\) und \(\tau'\)}{434}{2-5-5-s11}
\TocSec{§ 12.}{Transformation 11\textsuperscript{ter} Ordnung von \(g_2\), \(g_3\), \(\Delta\). Die functionentheoretische Resolvente 12\textsuperscript{ten} Grades}{437}{2-5-5-s12}
\TocSec{§ 13.}{Die formentheoretischen Resolventen 12\textsuperscript{ten} Grades}{441}{2-5-5-s13}
\TocChap{Sechstes Kapitel.}{Von den durch die Modulargleichungen erster Stufe definierten algebraischen Gebilden bei \(n>11\).}{2-5-6}
\TocSec{§ 1}{Das Transformationspolygon 31\textsuperscript{ster} Ordnung und seine Modulformen der Dimension \(-1\) und \(-2\)}{446}{2-5-6-s1}
\TocSec{§ 2.}{Modulsystem der \(\Gamma_{32}\). Anwendung auf singuläre Moduln der Ordnung 31}{449}{2-5-6-s2}
\TocSec{§ 3.}{Durchführung der Transformation 31\textsuperscript{ster} Ordnung}{452}{2-5-6-s3}
\TocSec{§ 4.}{Transformationspolygon und zugehöriges Modulsystem bei \(n=35\)}{457}{2-5-6-s4}
\TocSec{§ 5.}{Die Hauptmoduln der Transformation \(n=5, 7\) auf dem Polygon \(n=35\)}{461}{2-5-6-s5}
\TocSec{§ 6.}{Das Transformationspolygon \(n=47\) und seine Modulformen}{463}{2-5-6-s6}
\TocSec{§ 7.}{Die hyperelliptische Relation bei der Transformation \(n=47\)}{466}{2-5-6-s7}
\TocSec{§ 8.}{Grundlagen für die Transformation 71\textsuperscript{ster} Ordnung}{470}{2-5-6-s8}

\TocPart{Sechster Abschnitt.}{Theorie der Modularcorrespondenzen und der aus ihnen hervorgehenden Classenzahlrelationen.}{2-6-0}
\TocChap{Erstes Kapitel.}{Neue Ausführungen zu Riemann's Theorie der algebraischen Functionen.}{2-6-1}
\TocSec{§ 1.}{Die Integrale dritter Gattung \(Q_{\xi\eta}^{xy}\), insbesondere die Normalintegrale \(\Pi_{\xi\eta}^{xy}\)}{476}{2-6-1-s1}
\TocSec{§ 2.}{Perioden von \(\Pi_{\xi\eta}^{xy}\). Vertauschbarkeit von Parameter und Argument}{479}{2-6-1-s2}
\TocSec{§ 3.}{Das Abel'sche Theorem}{481}{2-6-1-s3}
\TocSec{§ 4.}{Grundlagen und Geschichte der formentheoretischen Betrachtungsweise}{484}{2-6-1-s4}
\TocSec{§ 5.}{Algebraische Formen, insbesondere ganze algebraische Formen \(G(z_1, z_2)\)}{486}{2-6-1-s5}
\TocSec{§ 6.}{Der Satz von der Minimalbasis}{489}{2-6-1-s6}
\TocSec{§ 7.}{Formentheoretische Darstellung der Integrale der drei Gattungen}{493}{2-6-1-s7}
\TocSec{§ 8.}{Die Formentheorie auf ternärer Grundlage}{497}{2-6-1-s8}
\TocSec{§ 9.}{Einführung der Primform \(P(x, y)\)}{502}{2-6-1-s9}
\TocSec{§ 10.}{Periodicitätseigenschaften von \(P(x, y)\). Beziehung zur \(\vartheta\)-Function}{506}{2-6-1-s10}
\TocSec{§ 11.}{Darstellung der algebraischen Functionen und Integrale durch \(P(x, y)\)}{510}{2-6-1-s11}
\TocSec{§ 12.}{Vom Umkehrproblem und seiner Auflösung}{512}{2-6-1-s12}
\TocChap{Zweites Kapitel.}{Allgemeine Theorie der algebraischen Correspondenzen und des Correspondenzprincips.}{2-6-2}
\TocSec{§ 1.}{Die Correspondenzen und das Correspondenzprincip der Geometer}{519}{2-6-2-s1}
\TocSec{§ 2.}{Die allgemeinen Integralansätze für die Correspondenzen}{523}{2-6-2-s2}
\TocSec{§ 3.}{Von der Gesamtheit der algebraischen Gebilde des Geschlechtes \(p\)}{527}{2-6-2-s3}
\NFolio{II}{XIV}\TocSec{§ 4.}{Die singulären Riemann'schen Flächen. Singuläre und gewöhnliche Correspondenzen}{530}{2-6-2-s4}
\TocSec{§ 5.}{Primformdarstellung der gewöhnlichen Correspondenzen. Die Cayley-Brill'sche Correspondenzformel}{534}{2-6-2-s5}
\TocSec{§ 6.}{Arithmetische Grundlegung der allgemeinen Correspondenztheorie}{540}{2-6-2-s6}
\TocSec{§ 7.}{Minimalbasis für alle Lösungssysteme \((\pi_\varepsilon)\) einer Fläche \(F_n\)}{543}{2-6-2-s7}
\TocSec{§ 8.}{Existenz der Correspondenzen. Auswahl einer Minimalbasis \([K_\varepsilon]\) von Correspondenzen}{547}{2-6-2-s8}
\TocSec{§ 9.}{Primformdarstellung aller Correspondenzen einer \(F_n\). Die Hurwitz'sche Correspondenzformel}{550}{2-6-2-s9}
\TocSec{§ 10.}{Über Riemann'sche Flächen mit eindeutigen Transformationen in sich}{554}{2-6-2-s10}
\TocChap{Drittes Kapitel.}{Theorie der Integrale erster Gattung bei den Congruenzgruppen von Primzahlstufe.}{2-6-3}
\TocSec{§ 1.}{Formentheorie einer \(F_\mu\) auf Grundlage der \(\omega_1\), \(\omega_2\)}{558}{2-6-3-s1}
\TocSec{§ 2.}{Modulformen 1\textsuperscript{ter} und 3\textsuperscript{ter} Gattung. Auswahl der Integrale \(j\) bei einer Primzahlstufe \(q\)}{562}{2-6-3-s2}
\TocSec{§ 3.}{Specielles über die Integrale \(j\) des Teilungspolygons}{566}{2-6-3-s3}
\TocSec{§ 4.}{Allgemeines Bildungsgesetz für die Integrale \(j\) \(q^{\text{ter}}\) Stufe}{572}{2-6-3-s4}
\TocSec{§ 5.}{Princip der ganzzahligen Entwicklungscoefficienten der \(j(\omega | \alpha)\), \(j(\omega | \beta)\)}{576}{2-6-3-s5}
\TocSec{§ 6.}{Einführung der Entwicklungsfunctionen \(\psi(m)\), \(\chi(m)\)}{579}{2-6-3-s6}
\TocSec{§ 7.}{Arithmetische Definition von \(\psi_1\) bei \(q=7, 11\). Das binäre Entwicklungsprincip}{582}{2-6-3-s7}
\TocSec{§ 8.}{Die Entwicklungsfunctionen 11\textsuperscript{ter} Stufe. Das quaternäre Entwicklungsprincip}{585}{2-6-3-s8}
\TocSec{§ 9.}{Resultate über Integrale niederer zusammengesetzter Stufen}{589}{2-6-3-s9}
\TocSec{§ 10.}{Sonstige Fragestellungen über die Integrale erster Gattung}{592}{2-6-3-s10}
\TocChap{Viertes Kapitel.}{Specielle Theorie der Modularcorrespondenzen \(n^{\text{ter}}\) Ordnung einer beliebigen Stufe.}{2-6-4}
\TocSec{§ 1.}{Definition und Eigenart der Modularcorrespondenzen}{597}{2-6-4-s1}
\TocSec{§ 2.}{Integralansatz für die Correspondenzen 6\textsuperscript{ter} Stufe}{600}{2-6-4-s2}
\TocSec{§ 3.}{Integralansatz für die Correspondenzen 7\textsuperscript{ter} Stufe}{603}{2-6-4-s3}
\TocSec{§ 4.}{Mitteilung des Ansatzes für die Correspondenzen der \(\Gamma_{96}\) 8\textsuperscript{ter} Stufe}{607}{2-6-4-s4}
\TocSec{§ 5.}{Primformdarstellung und Coincidenzen einer Correspondenz im Falle einer einzelnen Entwicklungsfunction}{608}{2-6-4-s5}
\TocSec{§ 6.}{Integralansatz für die Correspondenzen einer Primzahlstufe \(q\)}{611}{2-6-4-s6}
\TocSec{§ 7.}{Durchführung des Integralansatzes für \(q=11\)}{616}{2-6-4-s7}
\TocSec{§ 8.}{Bemerkungen zur Auswahl einer Basis von Correspondenzen \(q^{\text{ter}}\) Stufe}{619}{2-6-4-s8}
\TocSec{§ 9.}{Basis von Correspondenzen \(q^{\text{ter}}\) Stufe für einen Rest \(n\)}{621}{2-6-4-s9}
\TocSec{§ 10.}{Basis von Correspondenzen \(q^{\text{ter}}\) Stufe für einen Nichtrest \(n\)}{626}{2-6-4-s10}
\TocSec{§ 11.}{Primformdarstellung der Correspondenzen \(q^{\text{ter}}\) Stufe in den ausgewählten Basen}{627}{2-6-4-s11}
\TocSec{§ 12.}{Abzählung der Coincidenzen bei den Correspondenzen \(q^{\text{ter}}\) Stufe}{630}{2-6-4-s12}
\NFolio{II}{XV}\TocChap{Fünftes Kapitel.}{Die Classenzahlrelationen einer beliebigen Primzahlstufe, mit besonderen Ausführungen für \(q=7\) und 11.}{2-6-5}
\TocSec{§ 1.}{Vorbereitung zur arithmetischen Bestimmung der Coincidenzenanzahl}{637}{2-6-5-s1}
\TocSec{§ 2.}{Nullpunkte von \(h(\omega)\) im Polygoninnern. Fallunterscheidung I, II, III}{641}{2-6-5-s2}
\TocSec{§ 3.}{Abzählung der Nullpunkte von \(h(\omega)\) in den Fällen I, II, III}{643}{2-6-5-s3}
\TocSec{§ 4.}{Hülfssatz über die Anzahl incongruenter Lösungen einer Congruenz zweiten Grades}{647}{2-6-5-s4}
\TocSec{§ 5.}{Abzählung der Nullpunkte von \(h(\omega)\) in den Polygonspitzen}{649}{2-6-5-s5}
\TocSec{§ 6.}{Zusammenstellung der Resultate über die Anzahl \(\nu(n)\)}{654}{2-6-5-s6}
\TocSec{§ 7.}{Die beiden Systeme der Classenzahlrelationen siebenter Stufe}{656}{2-6-5-s7}
\TocSec{§ 8.}{Ansatz für die Classenzahlrelationen \(q^{\text{ter}}\) Stufe}{660}{2-6-5-s8}
\TocSec{§ 9.}{Die beiden Systeme der Classenzahlrelationen elfter Stufe}{663}{2-6-5-s9}
\TocChap{Sechtes\Sic{k148} Kapitel.}{Von der algebraischen Darstellung der Modularcorrespondenzen, mit speciellen Ausführungen für \(q=7\).}{2-6-6}
\TocSec{§ 1.}{Von den algebraischen Functionen zweier Flächenpunkte}{668}{2-6-6-s1}
\TocSec{§ 2.}{Darstellung der Correspondenzen durch algebraische Gleichungen}{673}{2-6-6-s2}
\TocSec{§ 3.}{Von der Willkür der im Falle einer nicht-negativen Wertigkeit eintretenden Gleichung \(\Phi(x_i | y_i)=0\)}{676}{2-6-6-s3}
\TocSec{§ 4.}{Auswahl dreier speciellen Classen von Modularcorrespondenzen}{679}{2-6-6-s4}
\TocSec{§ 5.}{Die nullwertigen Correspondenzen der Gruppen \(\Gamma_{168}\), \(\Gamma_{96}\), \(\Gamma_{384}\)}{681}{2-6-6-s5}
\TocSec{§ 6.}{Allgemeines über Schnittsystem-Correspondenzen. Aussonderung derselben bei den Curven \(C_4\), \(C_8\) der \(\Gamma_{96}\), \(\Gamma_{384}\)}{685}{2-6-6-s6}
\TocSec{§ 7.}{Die Schnittsystem Correspondenzen\Sic{k149} bei der \(C_4\) der \(\Gamma_{168}\)}{687}{2-6-6-s7}
\TocSec{§ 8.}{Invariantentheoretischer Ansatz der Correspondenzgleichungen}{690}{2-6-6-s8}
\TocSec{§ 9.}{Aufstellung einiger biternären Invarianten der Gruppe \(G_{168}\)}{693}{2-6-6-s9}
\TocSec{§ 10.}{Die Correspondenzgleichungen 7\textsuperscript{ter} Stufe für \(n=3, 6, 19, 12\)}{696}{2-6-6-s10}
\TocSec{§ 11.}{Mitteilung fertiger Correspondenzgleichungen für die Gruppen \(\Gamma_{96}\) und \(\Gamma_{384}\)}{699}{2-6-6-s11}

\clearpage
\Drop{\Here-2-4-0}{2}{IV. Einführung von Teilungs- und Transformationsgrössen und deren algebraischen Relationen}
\UnitStart{2-4-1}{3}{IV, 1. Die Teilwerte doppeltperiodischer Functionen und die speciellen Teilungsgleichungen}{4}
\NFolio{II}{1}\PartHead{Vierter Abschnitt.}{Einführung von Teilungs- und Transformationsgrössen und deren algebraischen Relationen.}
\ChapNo{Erstes Kapitel.}\ChapTitle{Die Teilwerte doppeltperiodischer Functionen und die speciellen Teilungsgleichungen.}
In der Einleitung zum ersten Abschnitt unserer Entwicklungen über die Modulfunctionen haben wir bereits auf die enge Beziehung der letzteren zur Theorie der elliptischen Functionen hingewiesen. Es trat aber diese Beziehung im weiteren Fortgang der gruppentheoretischen sowie functionentheoretischen Erörterungen, wie sie im zweiten und dritten Abschnitt zu entwickeln waren, durchaus zurück. Nunmehr aber wollen wir jene Beziehung wieder aufnehmen und es geradezu als \emph{wesentlichsten Zielpunkt unserer künftigen Entwicklungen hinstellen, dass wir das Ineinandergreifen der beiden genannten mathematischen Disciplinen insoweit beschreiben wollen, als uns das heutzutage vorliegende Untersuchungsmaterial die Mittel dazu giebt.} Man wird dabei zuvörderst die im ersten Bande gewonnenen functionen- und gruppentheoretischen Anschauungsweisen auf ihre Brauchbarkeit prüfen wollen, welche ihnen bei der Auflösung der für uns in Betracht kommenden Probleme der überlieferten Theorie der elliptischen Functionen zukommt. Indem wir diese Absicht zu einem Teile im gegenwärtigen vierten Abschnitt durchführen, werden wir von den in Rede stehenden Problemen und ihrer Auflösung nicht nur ein in manchem Betracht inhaltvolleres, sowie der Natur möglichst gemässes Bild entfalten, sondern wir werden auch in einer zielbewussten Fortentwicklung jener Probleme über den Rahmen der Überlieferung hinaus geführt werden. Im folgenden fünften Abschnitt sollen uns dann umgekehrt die doppeltperiodischen \NFolio{II}{2}Functionen Hilfe leisten, um die functionentheoretische Betrachtung der Congruenzmoduln und die Lösung unserer algebraischen Fundamentalaufgaben bis zu demjenigen Abschluss zu führen, welcher nach den bezüglichen Entwicklungen im ersten Bande erwünscht sein muss. Endlich soll der sechste Abschnitt für ein vom vierten her bleibendes Problem die Erledigung bringen, die wir darum hinausschieben müssen, weil sie sich erst nach Einschaltung gewisser allgemeiner Untersuchungen gestalten lässt; es werden diese letzteren Untersuchungen eine Weiterführung jener grundlegenden functionentheoretischen Entwicklungen darstellen, mit denen wir den dritten Abschnitt begannen.

Sei übrigens vorweg noch folgende Bemerkung gestattet. Eine \emph{erschöpfende} Behandlung aller somit in Aussicht genommenen Untersuchungen ist gegenwärtig für uns weder möglich noch erforderlich. Überall werden wir uns vielmehr damit begnügen dürfen, durch Beschreibung der zur Zeit wirklich ausgeführten Untersuchungen den Weg gewiesen zu haben, den eine für die Zukunft anzustrebende allseitige Durchführung unseres Programms zu gehen hätte. Ein tieferes Eingehen auf die \emph{überlieferte} Theorie der elliptischen Functionen selbst erachten wir gleichfalls nicht als zu unserer Aufgabe gehörig; wir dürfen, was die Einzelheiten der früheren Entwicklung angeht, auf die älteren Lehrbücher, vornehmlich aber auf die umfassende geschichtliche Darstellung des \Name{Enneper}'schen Werkes verweisen\Fn{\Name{Enneper}, \emph{Theorie und Geschichte der elliptischen Functionen}, 2. Aufl., bearbeitet von \Name{Felix Müller} (Halle, 1890).}. Auf der anderen Seite wollen wir schon hier auf das neuerdings erschienene Buch von Hrn. H. \Name{Weber} über „\emph{Elliptische Functionen und algebraische Zahlen}“ aufmerksam machen\Fn{Braunschweig, 1890.}, in welchem namentlich der dritte, arithmetische Teil manchen bislang schwieriger zugänglichen Gegenstand dem allgemeinen Verständnis gewonnen hat.

\SecHead{\SecMark{2-4-1-s1}{§ 1. Gruppentheoretische Grundlagen für die Theorie der elliptischen Functionen}}{§ 1.}{Gruppentheoretische Grundlagen für die Theorie der elliptischen Functionen.}
Die doppeltperiodischen Functionen \(\wp\) und \(\wp'\) lernten wir in I \Go{de-f-I-149}{p. 149} u. f.\Fn{Wir geben die Citate auf den ersten Band stets in dieser Form; Citate mit blosser Seitenzahl beziehen sich immer auf den vorliegenden Band.} als von den drei Argumenten \(u\), \(\omega_1\), \(\omega_2\) abhängige Functionen kennen, die unverändert blieben einerseits bei Ausübung einer beliebigen homogenen Modulsubstitution (also einer linearen Substitution der \(\omega_1\), \(\omega_2\) allein), andererseits bei Vermehrung des \(u\) um \NFolio{II}{3}ganzzahlige Vielfache der Perioden \(\omega_1\), \(\omega_2\). Die beiderlei auf die Argumente ausgeübten Umänderungen ziehen wir dadurch in eins zusammen, dass wir auf die drei Variabelen \(u\), \(\omega_1\), \(\omega_2\) \emph{eine beliebige ternäre ganzzahlige Substitution der Determinante \(1\) und der Gestalt:}
\[u'=u+m_1\omega_1+m_2\omega_2,\quad \omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2 \tag{1}\]
ausgeübt denken. Diese Substitutionen bilden in ihrer Gesamtheit eine \emph{ternäre Gruppe}, die \(\Gamma^{(3)}\) heisse, und es gelten für die Combination zweier in ihr enthaltenen Operationen in einer sofort verständlichen Bezeichnungsweise die Regeln:
\[\left\{\begin{aligned} &m_1''=m_1'+m_1\alpha'+m_2\gamma',\quad m_2''=m_2'+m_1\beta'+m_2\delta', \\ &\alpha''=\alpha\alpha'+\beta\gamma',\quad \beta''=\alpha\beta'+\beta\delta',\quad \gamma''=\gamma\alpha'+\delta\gamma',\quad \delta''=\gamma\beta'+\delta\delta'. \end{aligned}\right. \tag{2}\]
Alle Operationen der \(\Gamma^{(3)}\) von der Gestalt:
\[u'=u+m_1\omega_1+m_2\omega_2,\quad \omega_1'=\omega_1,\quad \omega_2'=\omega_2 \tag{3}\]
bilden eine in der \(\Gamma^{(3)}\) enthaltene \emph{ausgezeichnete unäre Untergruppe}, die wir \(\Gamma^{(1)}\) nennen; und auf der anderen Seite bilden alle Operationen:
\[u'=u,\quad \omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2 \tag{4}\]
eine \emph{nicht-ausgezeichnete binäre Untergruppe} \(\Gamma^{(2)}\), die wir direct als die homogene Modulgruppe auffassen können. Hier können wir nun durch Anwendung der Begriffsbestimmungen der Gruppentheorie auf \(\Gamma^{(3)}\) für die Theorie der doppeltperiodischen Functionen in derselben Weise ein systematisch geordnetes Bild gewinnen, wie wir dies bislang durch entsprechende Betrachtungen auf dem engeren Gebiete der elliptischen Modulfunctionen allein gethan haben. Es mögen hier einleitend die Grundlagen einer solchen Betrachtungsweise in aller Kürze skizziert werden.

Fürs erste können wir nach den \emph{Untergruppen} der \(\Gamma^{(3)}\) fragen. Dabei ist es freilich nicht der allgemeinste Ansatz, aber es reicht doch für unsere Zwecke völlig aus, wenn wir folgenden zuvörderst an die \(\Gamma^{(1)}\) anknüpfenden Gedankengang einschlagen. Die Untergruppen eines endlichen Index der Gruppe \(\Gamma^{(1)}\) sind, wie man sofort bemerkt, ausnahmslos Congruenzgruppen, und wir können deren Gesamtheit durch den bereits in I \Go{de-f-I-320}{p. 320} u. f. ausgebildeten Entwicklungsgang in Erfahrung bringen. In diesem Sinne reduciere man \(\Gamma^{(1)}\) modulo \(n\) auf eine endliche Gruppe \(G_{n^2}\) der Ordnung \(n^2\), welch' letztere nunmehr in ihre Untergruppen zu zerlegen ist. Unter den \(n^2\) modulo \(n\) incongruenten Zahlenpaaren \(m_1\), \(m_2\) giebt es aber im ganzen \(\varphi(n)\cdot\psi(n)\) solche Paare, bei denen der grösste gemeinsame Teiler von \(m_1\), \(m_2\) prim gegen \(n\) ist\Fn{Die Bedeutung von \(\varphi\) und \(\psi\) findet man in I \Go{de-f-I-460}{p. 460} angegeben.}. Jede zugehörige Substitution \(u'=u+m_1\omega_1+m_2\omega_2\) \NFolio{II}{4}erzeugt modulo \(n\) eine cyclische \(G_n\), welche offenbar noch aus \(\varphi(n)-1\) weiteren, in ihr enthaltenen Substitutionen dieser Art hätte hergestellt werden können. Wir finden solcherweise innerhalb der \(G_{n^2}\) im ganzen \(\psi(n)\) cyclische \(G_n\), denen wir ebenso viele Untergruppen \(\Gamma_n^{(1)}\) der \(\Gamma^{(1)}\) zuordnen; diese \(\psi(n)\) Congruenzgruppen \(\Gamma_n^{(1)}\) sind zwar nicht innerhalb der \(\Gamma^{(1)}\) gleichberechtigt, sie werden es jedoch innerhalb \(\Gamma^{(3)}\), wie wir nebenher bemerken. Hierüber hinaus notieren wir auch noch die Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe \(\Gamma_{n^2}^{(1)}\), welche der identischen Substitution der \(G_{n^2}\) zuzuordnen ist.

Indem wir auf der anderen Seite die \(\Gamma^{(2)}\) für sich einer analogen Betrachtung unterziehen, kommen wir direct zum ursprünglichen gruppentheoretischen Modulproblem zurück. Es wird sich dann aber weiter darum handeln, durch Combination der Untergruppen von \(\Gamma^{(1)}\) mit denen von \(\Gamma^{(2)}\) ternäre Untergruppen von \(\Gamma^{(3)}\) zu gewinnen, und in diesem Betracht findet sich eine gewisse, wenn auch nicht weit reichende organische Beziehung zwischen den beiden Gruppen \(\Gamma^{(1)}\) und \(\Gamma^{(2)}\). \emph{Combinieren wir nämlich eine jener \(\psi(n)\) Gruppen \(\Gamma_n^{(1)}\) mit einer Untergruppe \(\Gamma_\nu^{(2)}\) von \(\Gamma^{(2)}\) und verlangen, dass die ersten Zeilen in den Substitutionen der so erzeugten Gruppe nur Operationen der \(\Gamma_n^{(1)}\) aufweisen sollen, so muss \(\Gamma_\nu^{(2)}\) in einer gewissen der \(\psi(n)\) gleichberechtigten Congruenzgruppen \(n^{\text{ter}}\) Stufe \(\Gamma_{\psi(n)}^{(2)}\) enthalten sein} (cf. 1\Sic{k150} \Go{de-f-I-461}{p. 461}). Ist z. B. \(\Gamma_n^{(1)}\) durch \(m_1\equiv 0, \Mod{n}\) definiert, so folgern wir aus (2), dass die soeben formulierte Bedingung nur unter der Voraussetzung \(\gamma'\equiv 0, \Mod{n}\) erfüllt sein kann; durch diese letztere Congruenz ist aber gerade eine jener Gruppen \(\Gamma_{\psi(n)}^{(2)}\) festgelegt. Indem wir die \(\Gamma_n^{(1)}\) einzeln geradezu mit ihren zugehörigen \(\Gamma_\psi^{(2)}\) combinieren, entspringen \(\psi(n)\) gleichberechtigte ternäre Congruenzgruppen \(n^{\text{ter}}\) Stufe \(\Gamma_{n\psi(n)}^{(3)}\). --- Neben ihnen merken wir vor allem noch die \emph{ternäre Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe} an, die alle modulo \(n\) zur Identität congruenten ternären Substitutionen (1) umfasst, und deren Index in der gesamten \(\Gamma^{(3)}\) sich zu \(n^3\varphi(n)\psi(n)\) berechnet. Durch Zerlegung der zugehörigen endlichen \(G_{n^3\varphi\psi}\) in ihre Untergruppen könnten wir in bekannter Weise alle ternären Congruenzgruppen \(n^{\text{ter}}\) Stufe ableiten. Die hier zu Tage tretende endliche Gruppe \(G_{n^3\varphi\psi}\) ist im Falle \(n=2\) eine \(G_{24}\) vom Oktaedertypus, im Falle \(n=3\) eine \(G_{216}\), die eine auch von anderer Seite her bekannte Structur zeigt u. s. w.\Fn{Untergruppen der \(\Gamma^{(2)}\), welche nicht mehr allein durch Congruenzen bezüglich eines festen Zahlmoduls definierbar sind, haben wir hier ganz ausser Acht gelassen; es würden andernfalls unsere gleich zu entwickelnden functionentheoretischen Formulierungen zu weit über das hergebrachte Schema der elliptischen Functionen hinausgreifen.}

\NFolio{II}{5}Für das Studium der Untergruppen von \(\Gamma^{(1)}\) kann man von \emph{der Parallelogrammteilung der \(u\)-Ebene} genau denselben Gebrauch machen, zu welchem wir beim gruppentheoretischen Grundproblem des zweiten Abschnitts die Modulteilung heranzogen. Die Fundamentalpolygone der \(u\)-Ebene sind dabei in einfachster Weise stets Parallelogramme, deren gegenüberliegende Seiten jeweils auf einander bezogen sind. Insbesondere aber werden wir der ternären Hauptcongruenzgruppe \(\Gamma_{n^3\varphi\psi}^{(3)}\) als Fundamentalbereich ein \emph{Paar} von Polygonen zuweisen: das eine ist ein Parallelogramm der \(u\)-Ebene, das aus \(n^2\) Elementarparallelogrammen besteht, das andere ist das in der \(\omega\)-Halbebene gelegene Polygon der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe \(\Gamma_{n\varphi\psi}^{(2)}\). In analoger Weise gestaltet man auch für die \(\psi\) Gruppen \(\Gamma_{n\psi}^{(3)}\) Paare von Polygonen der \(u\)-Ebene und der \(\omega\)-Halbebene zu Fundamentalbereichen.

\SecHead{\SecMark{2-4-1-s2}{§ 2. Hinzutretende functionentheoretische Momente. Entwicklung der Grundprobleme der Theorie der elliptischen Functionen}}{§ 2.}{Hinzutretende functionentheoretische Momente. Entwicklung der Grundprobleme der Theorie der elliptischen Functionen.}
Den voraufgehenden gruppentheoretischen Überlegungen reihen sich nun unmittelbar die nachfolgenden functionentheoretischen an:

\emph{Eine eindeutige, homogene Function der drei Argumente \(u\), \(\omega_1\), \(\omega_2\) benennen wir stets und nur unter den drei folgenden Bedingungen als eine \Sp{doppeltperiodische oder elliptische Function \(n^{\text{ter}}\) Stufe}:}

\emph{sie muss ungeändert bleiben, wenn man auf ihre Argumente eine Operation der Hauptcongruenzgruppe \(\Gamma_{n^3\varphi\psi}^{(3)}\) ausübt;}

\emph{sie soll, bei stehenden \(\omega_1\), \(\omega_2\) als Function von \(u\) gedeutet, im Fundamentalparallelogramm der \(\Gamma_{n^2}^{(1)}\) wesentlich singuläre Punkte nicht aufweisen;}

\emph{sie soll endlich für constante Werte des \(u\) als Function der \(\omega_1\), \(\omega_2\) den Charakter einer algebraischen Modulform \(n^{\text{ter}}\) Stufe besitzen} (cf. I \Go{de-f-I-616}{p. 616} u. f.)\Fn{Man vergl. übrigens hiermit die Definitionsweise der hyperelliptischen Functionen bei \Name{Burkhardt}, \emph{Systematik der hyperelliptischen Functionen} (nach Vorträgen von F. \Name{Klein}), Math. Ann. Bd. 35 p. 217 ff. (1889); die betreffende Definition kann dort allerdings nicht ganz so principiell gefasst werden, wie hier im Texte für die elliptischen Functionen geschieht, weil man im Falle der hyperelliptischen Functionen immer mit Functionen mehrerer Variabelen zu thun hat, deren algebraische Singularitäten sich minder einfach charakterisieren lassen, auch statt der Fundamentalpolygone Fundamentalräume in Betracht zu ziehen sind, deren Eigenart man noch nicht beherrscht.}.

Als die beiden Grundprobleme der Theorie der elliptischen Functionen aber können wir die folgenden anreihen: \emph{Erstlich soll man elliptische Functionen erster und höherer Stufe wirklich bilden, fürs zweite} \NFolio{II}{6}\emph{aber die zwischen allen diesen Grössen bestehenden Beziehungen der Untersuchung unterwerfen.}

In dieser principiellen Weise ist das Problem der elliptischen Functionen explicit wohl noch nicht gestellt worden. Inzwischen hat sich die historische Entwicklung der Theorie thatsächlich in der somit bezeichneten Richtung bewegt, wobei eine directe Auflösung allerdings nur für die beiden niedersten Fälle der ersten und zweiten Stufe gegeben wurde: für die erste Stufe liegt die \Name{Weierstrass}'sche Theorie vor, für die zweite aber die \Name{Jacobi}'sche (womit zugleich das gegenseitige Verhältnis dieser beiden Theorien auf das einfachste gekennzeichnet ist). In der That erkennt man sofort in \(\wp(u\,|\,\omega_1,\penalty300 \omega_2)\), \(\wp'(u\,|\,\omega_1,\penalty300 \omega_2)\), \(g_2\), \(g_3\) elliptische Functionen \emph{erster} Stufe und hat umgekehrt den Satz, dass jede solche Function erster Stufe rational in \(\wp\), \(\wp'\), \(g_2\), \(g_3\) darstellbar ist. Der zweiten Stufe liegt, wie wir bemerkten, eine ternäre \(G_{24}\) vom Oktaedertypus zu Grunde, und in letzterer giebt es bekanntlich drei gleichberechtigte \(G_2\), welche zusammengefügt die ausgezeichnete Vierergruppe innerhalb der \(G_{24}\) bilden. Diesen \(G_2\) entsprechen ebenso viele gleichberechtigte ternäre \(\Gamma_{12}^{(3)}\) zweiter Stufe. Indem wir ihnen drei zweckmässig gewählte, gleichberechtigte doppeltperiodische Functionen zweiter Stufe zuweisen und selbige durch Zufügung geeigneter Factoren homogen von der Dimension Null gestalten, werden wir zu den drei Jacobi'schen Functionen sin am \(u\), cos am \(u\), \(\Delta\) am \(u\) geführt. Da in der Jacobi'schen Theorie überhaupt allenthalben an der Dimension Null festgehalten wird, so muss zugleich an Stelle der Formen \(g_2\), \(g_3\) erster Stufe hier die Modul\emph{function} zweiter Stufe \(\lambda\) treten, welche nun aber wieder im Verein mit sin am, cos am, \(\Delta\) am zur rationalen Darstellung aller elliptischen Functionen zweiter Stufe der Dimension Null ausreicht.

Eine entsprechende Theorie dritter oder höherer Stufe liegt, wie bereits angedeutet, bislang nicht ausgebildet vor, obgleich es nicht schwer wäre, eine solche zu entwerfen (vgl. die Entwicklungen des fünften Abschnitts)\Fn{Vgl. auch den Aufsatz von \Name{Klein}: \emph{Über unendlich viele Normalformen des elliptischen Integrals erster Gattung} in den Sitzungsberichten der Münchener Akademie von 1880 (abgedruckt in Bd. 17 der Mathematischen Annalen).}. Dagegen kennt man seit lange zweierlei Mittel, auf indirectem Wege aus elliptischen Functionen niederer Stufe solche einer höheren Stufe herzustellen. Wir geben diese Hilfsmittel hier kurz an, indem wir sie ausschliesslich auf die Functionen \emph{erster Stufe} anwenden. Fürs erste bezeichnen wir als \emph{\(n\)-Teilung} den Übergang von
\[\wp(u\,|\,\omega_1,\omega_2),\quad \wp'(u\,|\,\omega_1,\omega_2)\]
zu den neuen Functionen
\NFolio{II}{7}\[\wp\left(\frac{u+\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right),\quad \wp'\left(\frac{u+\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right), \tag{1}\]
wobei \(\lambda\), \(\mu\) irgend zwei ganze Zahlen sein sollen. Ohne für den Augenblick auf die Natur dieser Grössen (1) des näheren einzugehen, bemerken wir hier nur, dass sie wirklich in unserem Sinne doppeltperiodische Function\Sic{k151} \(n^{\text{ter}}\) Stufe vorstellen. Auf der anderen Seite benennt man als \emph{Transformation \(n^{\text{ter}}\) Ordnung} den Übergang von
\[\wp(u\,|\,\omega_1,\omega_2),\quad \wp'(u\,|\,\omega_1,\omega_2),\quad g_2(\omega_1,\omega_2),\quad g_3(\omega_1,\omega_2)\]
zu den Grössen
\[\wp(u|n\omega_1,\omega_2),\quad \wp'(u|n\omega_1,\omega_2),\quad g_2(n\omega_1,\omega_2),\quad g_3(n\omega_1,\omega_2). \tag{2}\]
Die so gewonnenen Grössen gehören als Functionen von \(u\) zu der durch \(m_1\equiv 0, \Mod{n}\) definierten Congruenzgruppe \(\Gamma_n^{(1)}\); als elliptische Functionen \(n^{\text{ter}}\) Stufe gehören sie zur bezüglichen ternären \(\Gamma_{n\psi(n)}^{(1)}\)\Sic{k152}. Da im Gegensatz zur Teilung die Transformation \(n^{\text{ter}}\) Ordnung eine auf die Perioden (und zwar ausschliesslich auf diese) angewandte Operation vorstellt, so unterliegen derselben selbstverständlich auch \(g_2\) und \(g_3\), und man kann sich, wenn man will, auf Betrachtung der Transformation allein von \(g_2\) und \(g_3\) beschränken; man wolle diesen Umstand für später festhalten. Die hiermit definierten Operationen der Teilung und Transformation \(n^{\text{ter}}\) Ordnung lassen sich zwanglos auch auf beliebige doppeltperiodische Functionen höherer Stufe anwenden; wir werden in diesem Sinne später von einer \emph{Teilung bez. Transformation \(n^{\text{ter}}\) Ordnung \(m^{\text{ter}}\) Stufe} sprechen.

Wir bezeichneten die \emph{Herstellung} geeigneter doppeltperiodischer Functionen oben als das erste Problem; als zweites Problem aber gaben wir an, dass die \emph{Beziehungen} zwischen den elliptischen Functionen der verschiedenen Stufen der Untersuchung unterworfen werden sollen. Der hierbei eintretende Hauptsatz ist aber der, \emph{dass eine elliptische Function \(n^{\text{ter}}\) Stufe stets eine \Sp{algebraische} Function von \(\wp\), \(\wp'\), \(g_2\), \(g_3\) ist.} Man kann diesen Satz mit Hilfe Riemann'scher Principien beweisen; inzwischen werden wir die Durchführung dieses Nachweises, sowie auch eine präcisere Ausgestaltung und Verallgemeinerung des Satzes als Untersuchungsgegenstände einer ausführlichen Theorie der elliptischen Functionen ansehen dürfen. Für uns sollen hier ausschliesslich die bei der Teilung und Transformation \(n^{\text{ter}}\) Ordnung auftretenden algebraischen Relationen in Betracht kommen. Aber auch diese Relationen werden wir weiterhin nur insoweit zu berücksichtigen haben, als sie in das engere Modulprogramm hineingehören. Wir wollen demnach an Stelle der Teilung schlechtweg die sogenannte \emph{„specielle“ Teilung} setzen; die letztere beschäftigt sich mit \NFolio{II}{8}denjenigen Functionen von \(\omega_1\), \(\omega_2\) allein, die aus den Grössen von der Art (1) durch die Substitution \(u=0\) entspringen. Dass diese, als \emph{\(n^{\text{te}}\) Teilwerte} zu bezeichnenden Modulformen wirklich algebraische sind, werden wir späterhin noch explicite nachweisen. Wir wollen des ferneren an Stelle der Transformation \(n^{\text{ter}}\) Ordnung schlechtweg die \emph{specielle Transformation einer Modulfunction oder Modulform} treten lassen. Während wir aber die Teilung nur der ersten Stufe und auch diese nur nebenher durchführen wollen, soweit es für die Zwecke einer allgemeinen Orientierung sowie für spätere Anwendungen erforderlich scheint, werden wir die Transformation \(n^{\text{ter}}\) Ordnung nicht nur für die erste, sondern auch für die höheren Stufen ausführlicher besprechen. Diese verschiedenartige Berücksichtigung zweier coordinierter Probleme ruht nicht auf principiellen Erwägungen, sondern ist wesentlich durch den Stand der Vorarbeiten bedingt.

\SecHead{\SecMark{2-4-1-s3}{§ 3. Gruppentheoretische Untersuchung der nteⁿ Teilwerte fλμ einer doppeltperiodischen Function erster Stufe}}{§ 3.}{Gruppentheoretische Untersuchung der \(n^{\text{ten}}\) Teilwerte \(f_{\lambda\mu}\) einer doppeltperiodischen Function erster Stufe.}
Ist \(f(u\,|\,\omega_1,\penalty300 \omega_2)\) irgend eine doppeltperiodische Function der ersten Stufe, so wolle man sich deren \(n^{\text{te}}\) Teilwerte herstellen und bezeichne dieselben durch:
\[f_{\lambda,\mu}(\omega_1,\omega_2)=f\left(\frac{\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right), \tag{1}\]
wobei \(\lambda\), \(\mu\) offenbar auf ein System von \(n^2\) modulo \(n\) incongruenten Zahlenpaaren eingeschränkt werden darf. Als besonders wichtige Beispiele von Teilwerten dieser Art haben wir diejenigen der \(\wp\)-Function \(\wp_{\lambda,\mu}\), sowie die \(\wp_{\lambda,\mu}'\), und jedenfalls lässt sich \(f_{\lambda,\mu}\) mit Hilfe von \(g_2\), \(g_3\) in \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) rational darstellen. Aber infolge des besonderen Charakters der \(\wp\)- und \(\wp'\)-Function haften diesen letzteren Teilwerten particuläre Eigenschaften an, die wir um der Allgemeinheit willen von den \(f_{\lambda,\mu}\) vorab nicht voraussetzen wollen. Man nehme also von \(f\) an, dass es als Function von \(u\) weder gerade noch ungerade sei, dass ferner keine der Zahlcombinationen \((\lambda,\mu)\) infolge Verschwindens oder Unendlichwerdens von \(f_{\lambda,\mu}\) auszulassen ist; letzterer Umstand tritt offenbar bei den \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) für die Combination \(\lambda=\mu=0\) ein. Nach diesen Festsetzungen mögen die \(n^2\) Teilwerte \(f_{\lambda,\mu}\) als Functionen von \(\omega_1\), \(\omega_2\) nach einander der gruppentheoretischen und functionentheoretischen Betrachtung unterzogen werden.

Die durchzuführende gruppentheoretische Betrachtung steht nun in engster Beziehung zu den Entwicklungen in I \Go{de-f-I-460}{p. 460} u. f., wenn wir uns die letzteren, was keine Schwierigkeit hat, für homogene Modulsubstitutionen \NFolio{II}{9}durchgeführt denken\Fn{Für homogene Substitutionen kommt übrigens, wie man sich leicht überzeugt, die damalige Bedingung \(n>4\) in Fortfall. Im Falle \(n=1\) wolle man übereinstimmend \(\varphi=\psi=1\) nehmen.}. Man ziehe nämlich zunächst den besonderen Teilwert \(f_{0,1}\) heran und übe auf denselben eine beliebige Modulsubstitution aus. Es folgt:
\[f_{0,1}(\alpha\omega_1+\beta\omega_2,\gamma\omega_1+\delta\omega_2)=f_{\gamma,\delta}(\omega_1,\omega_2), \tag{2}\]
und also wird \(f_{0,1}\) nur durch die \(n\) modulo \(n\) unterschiedenen Operationen 1, \(S\), \(S^2\), \(\ldots\), \(S^{n-1}\) in sich transformiert. \emph{Nach den l. c. gegebenen Sätzen gehört somit \(f_{0,1}\) zu einer homogenen Congruenzgruppe \(\Gamma_{\varphi(n)\psi(n)}\) der \(n^{\text{ten}}\) Stufe und ist deshalb eine unter \(\varphi(n)\psi(n)\) mit einander gleichberechtigten Modulformen \(n^{\text{ter}}\) Stufe.} Aus (2) können wir unter Rücksicht auf die in I \Go{de-f-I-390}{p. 390} ff. durchgeführte Überlegung diese \(\varphi(n)\psi(n)\) Moduln \(n^{\text{ter}}\) Stufe sofort angeben: \emph{Es sind einfach alle diejenigen Teilwerte \(f_{\lambda,\mu}\), bei denen der grösste gemeinsame Factor \(\tau\) von \(\lambda\) und \(\mu\) prim gegen \(n\) ist.} Aber es giebt, wie wir wissen, im ganzen nur \(\psi(n)\) gleichberechtigte Gruppen \(\Gamma_{\varphi\psi}\); \emph{daher müssen zu jeder dieser Untergruppen insgesamt \(\varphi(n)\) unserer Modulformen \(f_{\lambda,\mu}\) gehören.} So gehören z. B. die \(\varphi(n)\) Moduln \(f_{0,\mu}\), in denen \(\mu\) ein System incongruenter und gegen \(n\) primer Zahlen durchläuft, gemeinsam zu derjenigen \(\Gamma_{\varphi\psi}\), die sich mod. \(n\) auf die \(n\) Substitutionen \(S^\nu\) reduciert. Solche \(\varphi(n)\) zusammengehörige Teilwerte werden unter einander permutiert durch die Operationen einer derjenigen Gruppen \(G_{\varphi(n)}\), welche mit der bezüglichen \(G_n\) combiniert die zugehörige metacyclische \(G_{n\varphi(n)}\) bilden (cf. I \Go{de-f-I-461}{p. 461}). Verbindungen jener \(\varphi(n)\) Teilwerte, welche gegenüber den Operationen der \(G_{\varphi(n)}\) unveränderlich sind, werden uns also Grössen liefern, die zu der metacyclischen \(G_{n\varphi(n)}\) oder, besser gesagt, zur bezüglichen Congruenzgruppe \(\Gamma_{\psi(n)}\) gehören, was wir hier nebenher bemerken wollten\Fn{Diese letzteren Verhältnisse sind in ausgiebiger Weise von Hrn. \Name{Kiepert} verfolgt in der Arbeit: \emph{Über Teilung und Transformation der elliptischen Functionen}, Math. Ann. Bd. 26 (1885). Der einfachste Fall ist der, dass der Teilungsgrad \(n\) eine Primzahl \(q\) ist; alsdann werden die Gruppen \(G_{\varphi(n)}\), wie wir wissen, cyclisch, was im allgemeinen keineswegs der Fall ist.}.

Haben jetzt weiter \(\lambda\), \(\mu\), \(n\) den grössten Teiler \(\tau>1\) gemeinsam, so ist \(f_{\lambda,\mu}\) „eigentlich“ ein \(\left(\frac{n}{\tau}\right)^{\text{ter}}\) Teilwert und gehört demnach zur Stufe \(\frac{n}{\tau}\). Zur Sicherstellung der voraufgehenden Entwicklungen haben wir also den Zusatz zu machen: \emph{Eigentlich zur \(n^{\text{ten}}\) Stufe gehören überhaupt nur jene \(\varphi(n)\psi(n)\) gleichberechtigten Teilwerte, von denen \(f_{0,1}\) ein einzelner war.} Indem aber die Gesamtzahl der eigentlich und uneigentlich \NFolio{II}{10}zur \(n^{\text{ten}}\) Stufe gehörenden Teilwerte \(f_{\lambda,\mu}\), wie wir fanden, \(n^2\) ist, entspringt die Gleichung:
\[\sum_{\tau}\varphi\left(\frac{n}{\tau}\right)\psi\left(\frac{n}{\tau}\right)=n^2, \tag{3}\]
wo über die gesamten Teiler \(\tau\) von \(n\) zu summieren ist; für \(\tau=n\) haben wir die Grösse erster Stufe \(f_{0,0}\), welche natürlich in Formel (3) mitgezählt ist.

Die für die Functionen \(\wp(u)\), \(\wp'(u)\) eintretenden Besonderheiten kann man nunmehr leicht angeben. Hier fallen erstlich die Werte \(\wp_{0,0}\), \(\wp_{0,0}'\) aus, die beide \(\infty\) sind. Überdies kommen, weil \(\wp\) eine gerade, \(\wp'\) aber eine ungerade Function von \(u\) ist, direct die I \Go{de-f-I-460}{p. 460} für nicht-homogene Modulsubstitutionen gegebenen Abzählungen zur Geltung; wir haben also \(\frac{1}{2}\varphi(n)\psi(n)\) eigentlich zur \(n^{\text{ten}}\) Stufe gehörende \(\wp_{\lambda,\mu}\) und ebenso viel wesentlich verschiedene \(\wp_{\lambda,\mu}'\), während wir einfach durch Zeichenwechsel dieser Moduln die andere Hälfte der \(n^{\text{ten}}\) Teilwerte \(\wp_{\lambda,\mu}'\) erhalten. Eine bekannte Ausnahmerolle spielt hier nur wieder der Fall \(n=2\), wo wir nicht \(\frac{1}{2}\varphi(n)\psi(n)\), sondern direct \(\varphi(n)\psi(n)=3\) verschiedene Teilwerte haben. Doch gilt dies letztere Resultat nur für \(\wp\); denn die Function \(\wp'(u)\) wird an den drei Stellen \(u=\frac{\lambda\omega_1+\mu\omega_2}{2}\) mit Null identisch, so dass wir überhaupt keine zweite\Sic{k153} \(\wp'\)-Teilwerte besitzen. Die Gesamtzahl der wesentlich verschiedenen beim \(n^{\text{ten}}\) Teilungsgrad entspringenden Teilwerte von \(\wp\) und \(\wp'\) ist sonach \(\frac{n^2-1}{2}\) für ungerades \(n\); dagegen haben wir bei geradem \(n\) im ganzen \(\frac{n^2+2}{2}\) Teilwerte \(\wp_{\lambda,\mu}\) und \(\frac{n^2-4}{2}\) wesentlich verschiedene \(\wp_{\lambda,\mu}'\).

\SecHead{\SecMark{2-4-1-s4}{§ 4. Die zu den Teilwerten fλ,μ gehörenden Teilungsgleichungen}}{§ 4.}{Die zu den Teilwerten \(f_{\lambda,\mu}\) gehörenden Teilungsgleichungen.}
Im allgemeinsten Falle der am Anfang des vorigen Paragraphen gedachten Modulformen \(f_{\lambda,\mu}\) war ein eigentlich zur \(n^{\text{ten}}\) Stufe gehörendes \(f_{\lambda,\mu}\) eines unter \(\varphi(n)\psi(n)\) gleichberechtigten. Indem wir sogleich im folgenden Paragraphen den ausführlichen Beweis der algebraischen Natur der Moduln \(f_{\lambda,\mu}\) nachholen, haben wir hier als wichtiges unmittelbares Ergebnis der in Bd. I entwickelten Principien: \emph{Es ist \(f_{\lambda,\mu}\) Wurzel einer irreducibelen\Fn{Die Irreducibilität, wie die sogleich anzugebende Monodromiegruppe, bezieht sich hier stets auf den Rationalitätsbereich \(g_2\), \(g_3\). Übrigens wird, indem wir uns auf die allgemeinen Principien von Bd. I beziehen, ein neues Moment in die Theorie der Teilungsgleichungen eingeführt; man hat bisher die Existenz der Teilungsgleichungen immer ausschliesslich aus dem Additionstheorem der doppeltperiodischen Functionen abgeleitet.} algebraischen Gleichung des Grades \(\varphi(n)\psi(n)\):}
\NFolio{II}{11}\[f^{\varphi\psi}+R_1(g_2,g_3)f^{\varphi\psi-1}+R_2(g_2,g_3)f^{\varphi\psi-2}+\cdots+R_{\varphi\psi}(g_2,g_3)=0, \tag{1}\]
\emph{deren Coefficienten rationale Functionen von \(g_2\) und \(g_3\) sind.} Wir bezeichnen diese Relation als eine \emph{Teilungsgleichung} oder auch genauer als eine \emph{specielle Teilungsgleichung} für den \(n^{\text{ten}}\) Teilungsgrad, wobei wir durch letztere Bezeichnung die vorliegende Relation (1) von der allgemeinen Teilungsgleichung unterscheiden wollen, die im Sinne des im vorletzten Paragraphen (\Go{de-f-II-7}{p. 7}) namhaft gemachten Hauptsatzes bei der Teilung der doppeltperiodischen Functionen auftritt. Durch die hier gewählte Herleitung ist zugleich ohne weiteres evident, \emph{dass die Teilungsgleichung \((1)\) eine Resolvente des bei der \(n^{\text{ten}}\) Stufe auftretenden Galois'schen Problems \(2\mu(n)^{\text{ten}}\) Grades ist}, und wir können also umgekehrt sagen, die Gleichung (1) habe eine Galois'sche Gruppe\Fn{Gemeint ist hier wieder die Monodromiegruppe. Auch die eigentliche Galois'sche Gruppe ist wenigstens für einige Teilungsgleichungen näher untersucht worden; man sehe die hierauf bezügliche Note des folgenden Paragraphen.} der Ordnung \(2\mu(n)\). So gehört als Galois'sche Resolvente der Gleichung (1) des fünften Teilungsgrades die homogene Ikosaedergleichung zu, derjenigen des siebenten Grades aber etwa das homogene Problem der \(\mathsf{A}_\gamma\) vom Grade \(2\cdot 168\) (cf. I \Go{de-f-I-740}{p. 740} (7)). Ist \(n\) eine zusammengesetzte Zahl, so könnte man alle auf die Teiler von \(n\) als Teilungsgrade bezüglichen Gleichungen (1) mit einander multiplicieren, um solcherweise eine Gleichung vom Grade \(n^2\) zu erhalten, welcher alle beim Teilungsgrad \(n\) auftretenden Teilwerte genügen. Wir wollen diese Gleichung fernerhin im Gegensatze zu der \emph{irreducibelen} Gleichung (1) kurz als die zum Teilungsgrade \(n\) gehörende \emph{reducibele} Teilungsgleichung bezeichnen.

Ist \(f(u)\) eine ungerade Function, so fallen in (1) alle Coefficienten \(R_\nu\) mit ungeraden Exponenten als identisch verschwindend aus; solches tritt z. B. für \(\wp_{\lambda,\mu}'\) ein. Ist \(f(u)\) gerade, wie z. B. \(\wp(u)\), so tritt eine Modification unserer bisherigen Untersuchung für alle Teilungsgrade \(n>2\) ein. Hier wird offenbar (1) reducibel, indem die linke Seite dieser Gleichung in das Quadrat eines Ausdrucks vom Grade \(\frac{1}{2}\varphi(n)\psi(n)\) übergeht. Dieser Ausdruck, für sich gleich Null gesetzt:
\[f^{\frac{1}{2}\varphi\psi}+R_1(g_2,g_3)f^{\frac{1}{2}\varphi\psi-1}+\cdots+R_{\frac{1}{2}\varphi\psi}(g_2,g_3)=0, \tag{2}\]
liefert uns jetzt die irreducibele Teilungsgleichung, deren Gruppe ersichtlich die Ordnung \(\mu(n)\) besitzt.

Um auch die reducibele Teilungsgleichung für \(\wp\) bez. \(\wp'\) in Bezug auf ihren Grad sogleich näher zu charakterisieren, müssen wir wieder, wie am Schluss des vorigen Paragraphen, ein ungerades \(n\) von einem \NFolio{II}{12}geraden sondern. Für ungerade \(n\) wird die vom allgemeinen Falle \(f_{\lambda,\mu}\) her bekannte Gleichung vom Grade \(n^2\) deshalb zuvörderst auf den Grad \((n^2-1)\) sinken, weil die eine der in Betracht kommenden Wurzeln \(\wp_{0,0}\) bez. \(\wp_{0,0}'\) den Wert \(\infty\) hat; ausserdem aber wird die linke Seite der Gleichung für \(\wp\) das Quadrat eines Ausdrucks vom Grade \(\frac{n^2-1}{2}\). Bei geradem \(n\) tritt wieder Reduction des Grades auf \((n^2-1)\) ein; sodann aber spaltet sich bei \(\wp'\) der Factor \(\wp'^3\), bei \(\wp\) aber \((4\wp^3-g_2\wp-g_3)\) ab, während im letzteren Falle das Quadrat eines Ausdrucks vom Grade \(\frac{n^2-4}{2}\) zurück bleibt.

\SecHead{\SecMark{2-4-1-s5}{§ 5. Der algebraische Charakter der fλ,μ. Besondere Eigenschaften der Teilwerte ℘λ,μ, ℘λ,μ'}}{§ 5.}{Der algebraische Charakter der \(f_{\lambda,\mu}\). Besondere Eigenschaften der Teilwerte \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\).}
Um den voraufgehend bereits wiederholt benutzten algebraischen Charakter der Teilwerte \(f_{\lambda,\mu}\) darzuthun, sowie um weiter eine Reihe besonderer Eigenschaften der \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) abzuleiten, erscheint es zweckmässig, an analytische Darstellungen dieser letzteren Teilwerte anzuknüpfen. Dieselben entspringen aus den Reihenentwicklungen (4) in I \Go{de-f-I-150}{p. 150} unter Benutzung von Formel (2) in I \Go{de-f-I-153}{p. 153}. Unter \(\varepsilon\) die primitive \(n^{\text{te}}\) Einheitswurzel \(e^{\frac{2i\pi}{n}}\) verstanden, ergeben sich zunächst für diejenigen Teilwerte, welche ein \(\lambda>0\) haben, die Darstellungen
\[\begin{aligned} \left(\frac{\omega_2}{2\pi}\right)^2\wp_{\lambda,\mu}=&-\frac{1}{12}-\varepsilon^\mu r^{\frac{\lambda}{n}}\left(\sum_{s=0}^{\infty}\varepsilon^{\mu s}r^{\frac{\lambda s}{n}}\right)^2 \\ &+\sum_{s=1}^{\infty}\sum_{t=1}^{\infty}s\left(2r^{st}-\varepsilon^{s\mu}r^{\frac{s(nt+\lambda)}{n}}-\varepsilon^{-s\mu}r^{\frac{s(nt-\lambda)}{n}}\right), \end{aligned} \tag{1}\]
\[\begin{aligned} \left(\frac{\omega_2}{2i\pi}\right)^3\wp_{\lambda,\mu}'=&\left(\varepsilon^\mu r^{\frac{\lambda}{n}}+\varepsilon^{2\mu}r^{\frac{2\lambda}{n}}\right)\left(\sum_{s=0}^{\infty}\varepsilon^{\mu s}r^{\frac{\lambda s}{n}}\right)^3 \\ &+\sum_{s=1}^{\infty}\sum_{t=1}^{\infty}s^2\left(\varepsilon^{s\mu}r^{\frac{s(nt+\lambda)}{n}}-\varepsilon^{-s\mu}r^{\frac{s(nt-\lambda)}{n}}\right). \end{aligned} \tag{2}\]
Bei \(\lambda=0\) lassen sich die Reihen mühelos noch etwas weiter zusammenziehen; dortselbst erhalten wir
\[\left(\frac{\omega_2}{2\pi}\right)^2\wp_{0,\mu}=-\frac{1}{12}+\frac{1}{4\sin^2\frac{\mu\pi}{n}}+\sum_{m=1}^{\infty}h_\mu(m)r^m, \tag{3}\]
\NFolio{II}{13}\[\left(\frac{\omega_2}{2\pi}\right)^3\wp_{0,\mu}'=-\frac{\cos\frac{\mu\pi}{n}}{4\sin^3\frac{\mu\pi}{n}}+\sum_{m=1}^{\infty}h_\mu'(m)r^m, \tag{4}\]
und es haben \(h\) und \(h'\) die nachfolgende Bedeutung:
\[\left\{\begin{aligned} h_\mu(m)&=2\sum_t t\left(1-\cos\frac{2t\mu\pi}{n}\right), \\ h_\mu'(m)&=2\sum_t t^2\sin\frac{2t\mu\pi}{n}, \end{aligned}\right. \tag{5}\]
summiert über alle Teiler \(t\) von \(m\).

Alle diese Reihenentwicklungen (1) bis (4) subsumieren sich unter die allgemeine Gestalt:
\[a_0+a_1r^{\frac{1}{n}}+a_2r^{\frac{2}{n}}+\cdots\FnM,\]\FnT{cf. Formel (5) I p. 587.}
und wir betonen einer in \Go{de-2-4-1-s6}{§ 6} zu ziehenden Folgerung wegen schon hier, dass sich die Coefficienten \(a_0\), \(a_1\), \(\ldots\) numerisch rational, und zwar mit Ausnahme von \(a_0\) sogar \emph{ganz} aus der \(n^{\text{ten}}\) Einheitswurzel \(\varepsilon^\mu\) aufbauen. Vor allem aber gelingt es jetzt mühelos, \emph{den algebraischen Charakter unserer Teilwerte zur Evidenz zu bringen.} Aus der Natur der Functionen \(\wp(u)\) und \(\wp'(u)\) entnimmt man ohne weiteres, dass irgend ein Teilwert \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) niemals in einem im Innern des Polygons \(n^{\text{ter}}\) Stufe gelegenen Punkte unendlich werden kann. In der Spitze des Polygons bei \(\omega=i\infty\) aber werden \(\omega_2^2\wp_{\lambda,\mu}\), \(\omega_2^3\wp_{\lambda,\mu}'\), allgemein zu reden, mit einer ganzzahligen Potenz von \(r^{\frac{1}{n}}\) proportional, und in den übrigen Spitzen des Polygons erkennt man vermöge der in I \Go{de-f-I-587}{p. 587} für diesen Fall vorbereiteten Regel den gleichen Charakter der Teilwerte. \emph{Es haben demnach \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\), innerhalb des Polygons betrachtet, nirgends einen wesentlich singulären Punkt und sind eben deshalb algebraische Modulformen \(n^{\text{ter}}\) Stufe. --- Dasselbe gilt denn sofort auch allgemein für die \(f_{\lambda,\mu}\)}, da sich diese Teilwerte, wie wir ja bereits bemerkten, rational in \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\), \(g_2\), \(g_3\) darstellen lassen.

Indem wir jetzt zu den irreducibeln Teilungsgleichungen für \(\wp\) und \(\wp'\) zurückkehren, bemerke man, dass die Coefficienten derselben \emph{ganze} symmetrische Verbindungen der in Betracht kommenden Teilwerte sind. Nun aber werden, wie wir schon sagten, die \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) im Innern des Polygons \(n^{\text{ter}}\) Stufe nicht unendlich, und also können jene Coefficienten \(R_\nu(g_2,g_3)\) der Teilungsgleichungen im Ausgangsdreieck höchstens noch in der Spitze \(\omega=i\infty\) unendlich werden. Sei jetzt die \NFolio{II}{14}Dimension von \(R_\nu\) in \(\omega_1\), \(\omega_2\) durch \(-\varkappa\) bezeichnet, so wird \(R_\nu^{12}\Delta^{-\varkappa}\) eine Modulfunction erster Stufe sein, die im Ausgangsdreieck höchstens bei \(\omega=i\infty\) unendlich wird. Wir haben demnach in \(R_\nu^{12}\Delta^{-\varkappa}\) eine \emph{ganze} rationale Function von \(J\), etwa des \(\sigma^{\text{ten}}\) Grades:
\[R_\nu^{12}\Delta^{-\varkappa}=aJ^\sigma+bJ^{\sigma-1}+\cdots+h.\]
Wenn man jetzt für \(J\) den Quotienten \(g_2^3:\Delta\) einführt und \(\varkappa-\sigma=\tau\) schreibt, so wird
\[R_\nu^{12}=\Delta^\tau.G(g_2,g_3),\]
wo \(\tau\) eine negative oder positive ganze Zahl, \(G\) aber eine ganze rationale Function von \(g_2\), \(g_3\) ist, die (zufolge der vorletzten Formel) bei \(\omega=i\infty\) bis auf eine Potenz von \(\omega_2\) mit einer endlichen, von Null verschiedenen Grösse identisch wird. Sonach wird \(\omega_2^{12\varkappa}R_\nu^{12}\) bei \(\omega=i\infty\) mit \(r^\tau\) proportional, und nun bemerke man, dass in den Reihenentwicklungen für \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) Potenzen von \(r\) mit negativen Exponenten überall nicht auftreten. Dieserhalb ist \(\tau\geqq 0\), und wir können \(\Delta^\tau G(g_2,g_3)\) in \(G'(g_2,g_3)\) zusammenfassen; ist aber die zwölfte Potenz von \(R_\nu(g_2,g_3)\) eine \emph{ganze} Function von \(g_2\), \(g_3\), so gilt ein Gleiches von \(R_\nu\) selbst. Damit haben wir den Hauptsatz gewonnen: \emph{Die Teilwerte \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) genügen den Gleichungen:}
\[\left\{\begin{aligned} &\wp^{\frac{1}{2}\varphi\psi}+G_2\wp^{\frac{1}{2}\varphi\psi-1}+G_4\wp^{\frac{1}{2}\varphi\psi-2}+\cdots+G_{\varphi\psi}=0, \\ &\wp'^{\varphi\psi}+G_6'\wp'^{\varphi\psi-2}+G_{12}'\wp'^{\varphi\psi-4}+\cdots+G_{3\varphi\psi}'=0, \end{aligned}\right. \tag{6}\]
\emph{wo \(G_\nu\), \(G_\nu'\) \Sp{ganze} rationale Functionen von \(g_2\), \(g_3\), \((-\nu)^{\text{ter}}\) Dimension in den \(\omega_1\), \(\omega_2\) sind.} Wir benennen in diesem Sinne die \(n^{\text{ten}}\) Teilwerte der Functionen \(\wp\) und \(\wp'\) als \emph{ganze} Modulformen \(n^{\text{ter}}\) Stufe.

Nun aber giebt es bei der Dimension der \(g_2\), \(g_3\) keine ganze Function der \(g_2\), \(g_3\), die in den \(\omega_1\), \(\omega_2\) die \((-2)^{\text{te}}\) Dimension hätte; es ist also \(G_2\) identisch Null. Die einzig existierende Function \(G_4\) ist \(ag_2\), wo \(a\) numerisch ist; die einzige \(G_6\) ist \(bg_3\) u. s. w. Dank unseres formentheoretischen Ansatzes sind wir also ohne weiteres im Stande, für gegebenes \(n\) die in Rede stehenden Coefficienten der Teilungsgleichung bis auf numerische Bestandteile anzugeben. So haben wir bei noch nicht specificiertem \(n\) die Anfangsglieder:
\[\begin{aligned} \wp^{\frac{1}{2}\varphi\psi}&+ag_2\wp^{\frac{1}{2}\varphi\psi-2}+bg_3\wp^{\frac{1}{2}\varphi\psi-3}+cg_2^2\wp^{\frac{1}{2}\varphi\psi-4} \\ &+dg_2g_3\wp^{\frac{1}{2}\varphi\psi-5}+\cdots=0, \end{aligned} \tag{7}\]
\[\begin{aligned} \wp'^{\varphi\psi}&+a'g_3\wp'^{\varphi\psi-2}+(b'g_2^3+c'g_3^2)\wp'^{\varphi\psi-4} \\ &+(d'g_2^3g_3+e'g_3^3)\wp'^{\varphi\psi-6}+\cdots=0\FnM. \end{aligned}\text{\Sic{k154}\Sic{k155}} \tag{8}\]\FnT{Die älteren Arbeiten über unseren Gegenstand beziehen sich natürlich alle auf die Teilungsgleichungen für die Functionen zweiter Stufe sin am \(u\) etc. Diesen Gleichungen gelten denn auch die Entwicklungen über die zugehörigen Galois'schen Gruppen, deren wir in der Note zu p. 11 im Vorbeigehen gedachten. Die betreffenden Arbeiten, welche letzteren Gegenstand zum ersten Male erschöpfend behandeln, sind die von \Name{Sylow}, \emph{Sur le groupe de l'équations pour la division des périodes des fonctions elliptiques}, Forhandlingar i Videnskabs-Selskabet i Christiania (1871) und \Name{Kronecker}, \emph{Über die algebraischen Gleichungen, von denen die Teilung der elliptischen Functionen abhängt}, Berliner Monatsberichte 1875. Durch diese Entwicklungen, in denen übrigens die weiterhin noch zu erwähnenden Abel'schen Relationen eine wichtige Rolle spielen, wird als diejenige numerische Irrationalität, durch deren Adjunction die Galois'sche Gruppe auf die Monodromiegruppe zurückkommt, die im Texte mit \(\varepsilon\) bezeichnete primitive \(n^{\text{te}}\) Einheitswurzel angegeben. Neuerdings ist auf diesen Gegenstand auch Hr. \Name{Weber} in seiner Abhandlung „\emph{Zur Theorie der elliptischen Functionen}“, Acta mathem. Bd. 6 (1885) zurückgekommen. Der Satz über die Adjunction des \(\varepsilon\) gilt übrigens ohne jede Modification auch für die zur Teilung erster Stufe gehörenden Gleichungen (7) und (8) des Textes.}

\NFolio{II}{15}\SecHead{\SecMark{2-4-1-s6}{§ 6. Methode zur endgültigen Bestimmung der Coefficienten G(g₂,g₃). Das Absolutglied der Teilungsgleichung der ℘λ,μ'}}{§ 6.}{Methode zur endgültigen Bestimmung der Coefficienten \(G(g_2,g_3)\). Das Absolutglied der Teilungsgleichung der \(\wp_{\lambda,\mu}'\).}
Zur endgültigen Bestimmung der numerischen Bestandteile innerhalb der Coefficienten \(G_\nu(g_2,g_3)\) der speciellen Teilungsgleichungen (7), (8) \Go{de-2-4-1-s5}{§ 5} kann man z. B. nach einer weiterhin noch sehr häufig zur Anwendung kommenden Methode\Fn{Diese Methode wurde in unwesentlich modificierter Gestalt auch bereits in Bd. I gelegentlich zur Anwendung gebracht; man vgl. z. B. die Rechnungen \Go{de-f-I-755}{p. 755} und 757.} wie folgt verfahren: Man entwickele auf Grund der Reihen des \Go{de-2-4-1-s5}{§ 5} diejenigen ganzen symmetrischen Functionen der gerade in Betracht kommenden Teilwerte in eine Reihe nach \(r\), welche die gewünschten Coefficienten von (7) bez. (8) \Go{de-2-4-1-s5}{§ 5} geben. Die einzelne solche Potenzentwicklung wird nur noch ganze Potenzen von \(r\) aufweisen, und die auftretenden Coefficienten dieser Potenzen werden rationale Zahlen sein. In der That kann im einzelnen Coefficienten die Einheitswurzel \(\varepsilon\) nur noch insoweit enthalten sein, dass dieser Coefficient unverändert bleibt, wenn wir \(\varepsilon\) durch eine andere primitive \(n^{\text{te}}\) Einheitswurzel ersetzen. Auf der anderen Seite aber ist der in Rede stehende Coefficient der Teilungsgleichung:
\[G_\nu(g_2,g_3)=\sum_{\sigma,\tau}a_\sigma g_2^\sigma g_3^\tau,\]
summiert über alle nicht negativen ganzzahligen Lösungen der Gleichung \(4\sigma+6\tau=\nu\); und wenn wir hier für \(g_2\), \(g_3\) ihre Entwicklungen nach ansteigenden Potenzen von \(r\) einsetzen, so entspringt eine zweite Entwicklung von \(G_\nu\) nach \(r\). In dieser sind die Coefficienten (immer von einer gemeinsamen Potenz von \(\left(\frac{2\pi}{\omega_2}\right)\) abgesehen) lineare \NFolio{II}{16}homogene Functionen der unbekannten Zahlen \(a_\sigma\) mit rationalen numerischen Bestandteilen. Indem wir aber entsprechende Coefficienten der beiderseitigen Entwicklungen von \(G_\nu\) nach \(r\) mit einander identificieren, erhalten wir lineare Gleichungen zur Bestimmung der \(a_\sigma\), aus denen sich die \(a_\sigma\) offenbar als rationale Zahlen bestimmen lassen. Merken wir uns also zugleich den Satz: \emph{Die Coefficienten der Teilungsgleichungen für \(\wp\) und \(\wp'\) sind ganze Functionen von \(g_2\), \(g_3\) mit \Sp{rationalen} Zahlencoefficienten.}

Um nach dieser Methode etwa die für \(n=3\) existierende Gleichung
\[\wp^4+ag_2\wp^2+bg_3\wp+cg_2^2=0 \tag{1}\]
zu berechnen, genügt bereits die Berücksichtigung der ersten Glieder
\[g_2=\frac{1}{12}\left(\frac{2\pi}{\omega_2}\right)^4,\quad g_3=\frac{1}{216}\left(\frac{2\pi}{\omega_2}\right)^6.\]
Schreiben wir alsdann noch abkürzend \(x\) für \(\left(\frac{\omega_2}{2\pi}\right)^2\wp\), so wird aus (1)
\[x^4+\frac{a}{12}x^2+\frac{b}{216}x+\frac{c}{144}=0. \tag{2}\]
Andererseits haben wir für die vier dritten Teilwerte die Anfangsglieder:
\[\left(\frac{\omega_2}{2\pi}\right)^2\wp_{0,1}=\frac{1}{4},\quad \left(\frac{\omega_2}{2\pi}\right)^2\wp_{\lambda,\mu}=-\frac{1}{12},\quad (\lambda>0),\]
so dass (2) identisch sein wird mit
\[\left(x-\frac{1}{4}\right)\left(x+\frac{1}{12}\right)^3=x^4-\frac{1}{24}x^2-\frac{1}{216}x-\frac{1}{48\cdot 144}=0.\]
Daraus bestimmen sich \(a\), \(b\), \(c\) ohne weiteres, und wir erhalten:
\[\wp^4-\frac{1}{2}g_2\wp^2-g_3\wp-\frac{1}{48}g_2^2=0 \tag{3}\]
als fertige Teilungsgleichung.

Auch im allgemeinen Falle eines beliebigen Teilungsgrades würde man ohne besondere Mühe die Anfangsterme der Teilungsgleichungen ausführlich angeben können; darüber hinaus aber können wir wenigstens im Falle von \(\wp'\) über das Absolutglied \(G_{3\varphi\psi}'\) eine Reihe interessanter Sätze angeben. Wir müssen in diesem Betracht die folgenden Bemerkungen vorausschicken, welche einen principiellen Unterschied zwischen den Teilwerten \(\wp_{\lambda,\mu}\) und \(\wp_{\lambda,\mu}'\) bei allen eingehenderen functionentheoretischen Betrachtungen begründen. Die Nullstellen von \(\wp'(u)\) in der \(u\)-Ebene liegen bekanntermassen (cf. I \Go{de-f-I-157}{p. 157} (3)) an den Stellen \(\frac{\lambda\omega_1+\mu\omega_2}{2}\), (wobei \(\lambda\) und \(\mu\) nicht beide zugleich gerade sein sollen). Bei \(n>2\) hat also \(\wp_{\lambda,\mu}'\) die besonders wichtige Eigenschaft, \emph{für alle Punkte \(\omega\) im Innern der Halbebene nicht nur endlich, sondern} \NFolio{II}{17}\emph{auch von Null verschieden zu sein.} Demgegenüber hängt die Lage der Nullpunkte von \(\wp(u)\) in der \(u\)-Ebene durchaus vom Quotienten \(\omega\) der Perioden ab, und es giebt immer specielle Werte von \(\omega\), für welche eine Nullstelle von \(\wp(u)\) nach einem vorgeschriebenen Perioden-\(n\)-teil \(\frac{\lambda\omega_1+\mu\omega_2}{n}\) zu liegen kommt. Das heisst dann gerade, dass an solchen Stellen \(\omega\) der Teilwert \(\wp_{\lambda,\mu}\) verschwindet.

Nach dieser Überlegung erkennt man für \emph{ungerades \(n\)}\Fn{Bei geradem \(n\) tritt leicht ersichtlich eine unwesentliche Modification der Betrachtung ein.} im Absolutglied \(G_{3\varphi\psi}'\) der \(\wp'\)-Teilungsgleichung eine Modulform erster Stufe \((-3\varphi\psi)^{\text{ter}}\) Dimension, die im Innern der Halbebene allenthalben endlich und nicht-verschwindend ist. Nach bekannten Sätzen haben wir also direct die Identität:
\[G_{3\varphi\psi}'(g_2,g_3)=\varkappa\cdot\Delta^{\frac{1}{4}\varphi\psi} \tag{4}\]
mit einer numerischen Constanten \(\varkappa\).

Die endgültige Bestimmung dieser Constanten \(\varkappa\) wollen wir (bis aufs Vorzeichen) durchführen, was in gewohnter Weise durch eine Näherungsrechnung bei \(\omega=i\infty\) angebahnt wird. Unter Rücksichtnahme auf die Anfangsterme der Reihenentwicklungen für die \(\wp_{\lambda,\mu}'\) kommt offenbar:
\[\pm\varkappa=\prod\frac{\cos\frac{\mu\pi}{n}}{4\sin^3\frac{\mu\pi}{n}}, \tag{5}\]
wo \(\mu\) ein System incongruenter und zu \(n\) relativ primer Zahlen zu durchlaufen hat. Wir wollen dies Product kurz \(P(n)\) benennen, schreiben dagegen \(Q(n)\) für dasjenige Product (5), bei dem \(\mu\) ein volles Restsystem von \(n\) mit Ausnahme von \(\mu=0\) durchläuft. Nach Sätzen der Kreisteilungstheorie ist \(P(n)=\pm q^{-3}\), wenn \(n\) Potenz der Primzahl \(q\) ist; dagegen ist \(P(n)=\pm 1\), so oft die ungerade Zahl \(n\) wenigstens zwei verschiedene Primfactoren \(q_1\), \(q_2\) besitzt.

Um indessen diesen Satz hier nicht als bekannt vorauszusetzen, skizzieren wir kurz einen Beweis desselben. Jedenfalls ist:
\[Q(n)=\prod_\tau P\left(\frac{n}{\tau}\right), \tag{6}\]
wo \(\tau\) alle Teiler von \(n\) durchläuft, und ferner verificiert man leicht:
\[Q(n)=\pm n^{-3}. \tag{7}\]
Jetzt haben wir (unter \(q\) eine ungerade Primzahl verstanden) offenbar \(Q(q^\nu):Q(q^{\nu-1})=P(q^\nu)\), und also folgt nach (7) gemäss unserer Behauptung:
\NFolio{II}{18}\[P(q^\nu)=\pm q^{-3}. \tag{8}\]
Sind ferner \(q_1\) und \(q_2\) von einander verschiedene ungerade Primzahlen, so ist \(Q(q_1q_2)=P(q_1)P(q_2)P(q_1q_2)\), und also nach (7) und (8):
\[P(q_1q_2)=\pm 1. \tag{9}\]
Allgemeiner haben wir nach (6):
\[\begin{gathered} Q(q_1^{\nu_1}q_2^{\nu_2})=Q(q_1^{\nu_1})Q(q_2^{\nu_2})\cdot\prod_{\mu_i}P(q_1^{\mu_1}q_2^{\mu_2}),\quad 0<\mu_i\leqq\nu_i, \\ \prod_{\mu_i}P(q_1^{\mu_1}q_2^{\mu_2})=\pm 1. \end{gathered}\]
Wissen wir aber, dass alle Factoren dieses Products mit Ausnahme des einen \(P(q_1^{\nu_1}q_2^{\nu_2})\) mit \(\pm 1\) identisch sind, so ist offenbar auch \(P(q_1^{\nu_1}q_2^{\nu_2})=\pm 1\). Mit Hülfe von (9) folgt also durch den Schluss der vollständigen Induction \(P(q_1^{\nu_1}q_2^{\nu_2})=\pm 1\). Man nimmt leicht noch eine dritte, eine vierte Primzahl hinzu und beweist solcherweise unseren Satz allgemein.

Mit Hülfe dieser Überlegungen aber haben wir das merkwürdige Resultat gewonnen: \emph{Bei ungeradem \(n\) ist das Absolutglied der irreducibelen \(\wp'\)-Teilungsgleichung entweder}
\[\pm q^{-3}\Delta^{\frac{1}{4}\varphi\psi}\quad\text{\emph{oder}}\quad\pm\Delta^{\frac{1}{4}\varphi\psi}, \tag{10}\]
\emph{je nachdem \(n\) Potenz der Primzahl \(q\) ist, oder doch wenigstens zwei von einander verschiedene Primfactoren aufweist.}

\SecHead{\SecMark{2-4-1-s7}{§ 7. Normierung der ℘λ,μ, ℘λ,μ'. Specialbetrachtungen für n=3, 4, 5}}{§ 7.}{Normierung der \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\). Specialbetrachtungen für \(n=3\), 4, 5.}
Wennschon die Brauchbarkeit formentheoretischer Betrachtungen bei der Aufstellung der Teilungsgleichungen aus den voraufgehenden Entwicklungen evident sein dürfte, so kann man doch insbesondere bei niederen Stufenzahlen auch durch functionentheoretische Schlussweisen zur Kenntnis dieser Gleichungen gelangen. Zu diesem Ende würde das Nächstliegende sein, dass wir die Teilwerte durch Zusatz gewisser Factoren der \emph{ersten} Stufe zu Modul\emph{functionen} normierten; wir würden in diesem Sinne an Stelle von \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) beziehungsweise die Grössen
\[\frac{g_2}{g_3}\wp_{\lambda,\mu},\quad \frac{\wp_{\lambda,\mu}'^2}{g_3} \tag{1}\]
betrachten. Aber hierbei begeben wir uns des Vorteils, mit Functionen zu thun zu haben, welche im Innern der \(\omega\)-Halbebene nirgends unendlich werden; und dieserhalb ziehen wir vor, weiterhin die folgenden normierten Teilwerte zu gebrauchen:
\NFolio{II}{19}\[x_{\lambda,\mu}=\frac{\wp_{\lambda,\mu}}{\sqrt[6]{\Delta}},\quad y_{\lambda,\mu}=\frac{\wp_{\lambda,\mu}'}{\sqrt[4]{\Delta}}, \tag{2}\]
die in der That die gekennzeichnete Eigenschaft mit den \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) gemein haben.

Nun aber sind die Zusatzfactoren in (2) von der sechsten bez. vierten Stufe. Wir gehen also in beiden Fällen aus dem Rationalitätsbereich \(g_2\), \(g_3\) hinaus, und zwar tritt für die \(x_{\lambda,\mu}\) zufolge I \Go{de-f-I-690}{p. 690} an dessen Stelle der Rationalitätsbereich \(\sqrt{J-1}\), \(\sqrt[3]{J}\). Die Coefficienten der \(x_{\lambda,\mu}\)-Teilungsgleichung sind dementsprechend ganze rationale Functionen von \(\sqrt{J-1}\) und \(\sqrt[3]{J}\), und es wird diese Gleichung die Anfangsterme besitzen:
\[x^{\frac{1}{2}\varphi\psi}+a\sqrt[3]{J}\cdot x^{\frac{1}{2}\varphi\psi-2}+b\sqrt{J-1}\cdot x^{\frac{1}{2}\varphi\psi-3}+c\left(\sqrt[3]{J}\right)^2\cdot x^{\frac{1}{2}\varphi\psi-4}+\cdots=0.\]
Besonders einfach gestalten sich die Verhältnisse bei \(y_{\lambda,\mu}\). Hier kommt offenbar nur \(\sqrt{\Delta}\) zur Geltung, und also besteht der Rationalitätsbereich aus der einzigen Grösse:
\[Y=\frac{g_3}{\sqrt{\Delta}}=\frac{1}{3\sqrt{3}}\sqrt{J-1}. \tag{3}\]
Die Teilungsgleichung gewinnt daraufhin die Gestalt:
\[y^{\varphi\psi}+aY\cdot y^{\varphi\psi-2}+\cdots+G_\nu(Y)\cdot y^{\varphi\psi-2\nu}+\cdots+G_{\frac{1}{2}\varphi\psi}=0, \tag{4}\]
wobei \(G_\nu(Y)\) eine ganze rationale Function höchstens vom \(\nu^{\text{ten}}\) Grade in \(Y\) mit rationalen Zahlencoefficienten ist. Der letzte Term ist dabei stets von \(Y\) unabhängig, und zwar haben wir für ungerade \(n\):
\[G_{\frac{1}{2}\varphi\psi}=\pm q^{-3}\text{ oder }=\pm 1, \tag{5}\]
je nachdem der eine oder andere der beiden am Schlusse von \Go{de-2-4-1-s6}{§ 6} (\Go{de-f-II-18}{p. 18}) charakterisierten Fälle eintritt.

Unter den zu Modulfunctionen normierten Teilwerten sind nun insbesondere diejenigen der \(\wp'\)-Function einer directen functionentheoretischen Betrachtung auf dem Polygon sehr leicht zugänglich, und wir wollen in dieser Richtung für ein paar Anfangswerte \(n\) hier einige Entwicklungen über die \(\wp_{\lambda,\mu}'\) geben. Wir gewinnen so einerseits Kenntnis der Beziehungen dieser Teilwerte zu jenen Modulfunctionen, die wir in I auf rein functionentheoretischem Wege für die betreffenden Stufenzahlen \(n\) kennen lernten, andrerseits erhalten wir eben auf diesem Wege neue Mittel, die betreffenden Teilungsgleichungen ohne Benutzung der in \Go{de-2-4-1-s5}{§ 5} und 6 entwickelten Ansätze in fertiger Form anzugeben.

Im Falle des Teilungsgrades \(n=3\) wollen wir eine von (2) noch etwas verschiedene Normierung anwenden. Wir besitzen hier in \(\wp_{01}'\), \NFolio{II}{20}\(\sqrt[3]{\Delta}\) und der in I \Go{de-f-I-630}{p. 630} definierten Grösse \(\xi_4\) drei Modulformen dritter Stufe, welche nur in den Spitzen des Polygons dritter Stufe (I \Go{de-f-I-354}{p. 354} \Go{de-fig-1-081}{Fig. 81}) verschwinden oder unendlich werden können. Das Gleiche gilt also auch von der Modulfunction
\[\frac{\wp_{01}'\xi_4}{\sqrt[3]{\Delta}}, \tag{6}\]
welche überdies bei der Substitution \(S\) unverändert bleibt, wie man mit Hülfe von I \Go{de-f-I-624}{p. 624} (3) und \Go{de-f-I-630}{p. 630} (6) leicht verificiert. Letzterem Umstande zufolge ist die Modulfunction (6) bereits rational in \(\xi^3\), und es genügt für die Untersuchung von (6) bereits der dritte Teil des cit. Polygons, den wir etwa zwischen den in \(\omega=\pm\frac{1}{2}\) senkrecht stehenden Geraden der Modulteilung eingrenzen. Dieser Teil bildet für sich genommen das Polygon \(F_4\) der durch \(\gamma\equiv 0\Mod{3}\) charakterisierten Congruenzgruppe \(\Gamma_4\) und besitzt im ganzen nur zwei Spitzen (\(\omega=i\infty\), 0), in denen \(\xi^3=\infty\) bez. \(=1\) wird\Fn{Man gewinnt übrigens bei beliebigem \(n\) ein „Polygon der Teilungsgleichung“ oder, kurz gesagt, ein \(n^{\text{tes}}\) Teilungspolygon \(F_{\frac{1}{2}\varphi\psi}\) in ganz entsprechender Weise, indem man aus dem Gesamtpolygon \(n^{\text{ter}}\) Stufe genau so einen \(n^{\text{ten}}\) Teil herausschneidet. Die Zusammengehörigkeit der Randcurven lässt sich dabei immer leicht bestimmen, sofern dieselbe für das Gesamtpolygon \(n^{\text{ter}}\) Stufe bekannt ist.}. Sofern also die Modulfunction (6) nicht einer Constanten gleich ist, wird sie in der einen dieser Spitzen \(\infty\), in der andern im gleichen Grade (auf \(F_4\) gemessen) Null werden. Wir haben dementsprechend den Ansatz:
\[\frac{\wp_{01}'\xi_4}{\sqrt[3]{\Delta}}=c(\xi^3-1)^\nu, \tag{7}\]
wo \(c\) eine Constante, \(\nu\) aber eine positive oder negative ganze Zahl oder aber die Null bedeutet. Formel (7) specificieren wir jetzt für \(\omega=i\infty\), indem wir die Näherungswerte von \(\xi_4\) und \(\sqrt[3]{\Delta}\) aus I l. c., denjenigen von \(\wp_{01}'\) aus (4) \Go{de-f-II-13}{p. 13} abschreiben:
\[-\frac{1}{\sqrt{3}}=c(27r)^{-\nu}.\]
Hier ergiebt sich unmittelbar \(\nu=0\), \(c=-\frac{1}{\sqrt{3}}\) und damit als Darstellung von \(\wp_{01}'\):
\[\wp_{01}'=-\frac{\sqrt[3]{\Delta}}{\xi_4\sqrt{3}}, \tag{8}\]
\emph{so dass die \(\wp'\)-Teilwerte in engster Beziehung zu den reciproken Werten der mit \(\xi_4\) gleichberechtigten Modulformen stehen.}

\NFolio{II}{21}Um von hier aus die Teilungsgleichung zu berechnen, combinieren wir (8) mit der dritten Gleichung (7) in I \Go{de-f-I-630}{p. 630} und finden:
\[\xi_4=-\frac{\sqrt[3]{\Delta}}{\wp_{01}'\sqrt{3}},\quad \xi_3^3=-\frac{\Delta}{3\sqrt{3}\wp_{01}'^3}-3\sqrt{3}\wp_{01}'.\]
Setzen wir diese Werte in die zweite Gleichung (7) I \Go{de-f-I-630}{p. 630} ein, so entspringt mit Unterdrückung der unteren Indices von \(\wp_{01}'\) direct:
\[\wp'^8-8g_3\wp'^6-\frac{2}{3}\Delta\wp'^4-3^{-3}\Delta^2=0 \tag{9}\]
in voller Übereinstimmung mit unseren voraufgehenden Entwicklungen als Teilungsgleichung für den dritten Teilungsgrad.

Für \(n=4\) findet sich durch eine ebenso leichte Untersuchung die engste Beziehung der \(\wp_{\lambda,\mu}'\) zu den verschiedenen gleichberechtigten Gestalten des Hauptmoduls \(\mu\). Wir haben nämlich einfach:
\[\wp_{01}'=-\mu\sqrt[4]{\Delta} \tag{10}\]
und gewinnen von hier aus durch zweckmässigen Gebrauch der Octaedergleichung (I \Go{de-f-I-20}{p. 20} (4)) als Teilungsgleichung:
\[\begin{aligned} \wp'^{12}-54g_3\wp'^{10}&-33\Delta\wp'^8+108g_3\Delta\wp'^6-33\Delta^2\wp'^4 \\ &-54g_3\Delta^2\wp'^2+\Delta^3=0. \end{aligned} \tag{11}\]

Für \(n=5\) könnte man die Teilungsgleichung am zweckmässigsten an die Resolvente sechsten Grades knüpfen, indem man z. B. die Teilwerte \(\wp_{01}'\), \(\wp_{02}'\) in ihrer Beziehung zu dem in I \Go{de-f-I-637}{p. 637} aufgestellten Hauptmodul \(\tau\) untersucht. Man beweist in dieser Hinsicht ohne besondere Mühe die Relationen:
\[\wp_{01}'^2\wp_{02}'^2=-\frac{\Delta}{\tau},\quad \wp_{01}'^2+\wp_{02}'^2=\frac{-216g_3}{\tau^2-4\tau-1} \tag{12}\]
und könnte von hier aus mit Hülfe einiger Rechnungen die Teilungsgleichung entwickeln. Aber schon hierbei würden wir bemerken, was wir weiterhin für unsere functionentheoretischen Zwecke von den Teilwerten zu gewärtigen haben, so einfach sich auch soeben die Verhältnisse bei \(n=3\) und 4 gestalteten. Freilich liefern uns die Teilwerte für allgemeine Stufenzahlen \(n\) Resolventen der betreffenden Galois'schen Probleme der Grade \(\mu(n)\) bez. \(2\mu(n)\); aber diese Resolventen sind vom Grade \(\varphi(n)\psi(n)\) (homogen gedacht), während wir doch wissen, dass es stets Resolventen \(\psi(n)^{\text{ten}}\) Grades giebt. So werden wir denn auch weiterhin auf anderen Wegen neue Moduln \(n^{\text{ter}}\) Stufe kennen lernen, die ein weit einfacheres functionentheoretisches Verhalten darbieten und eben deshalb unserer Absicht, die niedersten Resolventen der Galois'schen Probleme \(\mu(n)^{\text{ten}}\) Grades kennen zu lernen und diese Probleme selbst in geeigneter Weise zu formulieren, sehr viel mehr entsprechen.

\NFolio{II}{22}\SecHead{\SecMark{2-4-1-s8}{§ 8. Einführung der Functionen σλ,μ(u|ω₁,ω₂)}}{§ 8.}{Einführung der Functionen \(\sigma_{\lambda,\mu}(u\,|\,\omega_1,\penalty300 \omega_2)\).}
Wie die \(\sigma\)-Function in der Theorie der doppeltperiodischen Functionen als das einfachste Element zu betrachten ist, so könnte man vermuten, dass die Übertragung der \(n\)-Teilung auf die \(\sigma\)-Function besonders zweckmässige Teilgrössen liefern möchte. Wir werden in der That ohne Mühe sehen, dass die den voraufgehenden Entwicklungen zu Grunde liegenden gruppentheoretischen Erörterungen (\Go{de-2-4-1-s3}{§ 3}, \Go{de-f-II-8}{p. 8} ff.) für die Teilgrössen
\[\sigma\left(\frac{\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right) \tag{1}\]
im wesentlichen ihre Bedeutung behalten werden. Inzwischen gestalten sich hier des genaueren die Verhältnisse deshalb etwas schwieriger, weil sich \(\sigma(u)\) bei Vermehrung von \(u\) um Perioden um eine multiplicative Exponentialgrösse ändert. Dies hat nämlich zur Folge, dass sich der Teilwert (1) bei Ausübung einer mit der Identität mod. \(n\) congruenten Substitution im allgemeinen um einen von \(\omega_1\), \(\omega_2\) abhängigen Exponentialfactor ändert. Wir haben in den Grössen (1) also jedenfalls noch keine algebraischen Modulformen; aber es gelingt, aus ihnen durch eine sehr einfache Modification solche herzustellen.

Betrachten wir z. B. die besondere Teilgrösse \(\sigma\left(\frac{\omega_1}{n}\,\Big|\,\omega_1,\penalty300 \omega_2\right)\) und üben auf dieselbe die mit 1 mod. \(n\) congruente Substitution \(S^n\):
\[\omega_1'=\omega_1+n\omega_2,\quad \omega_2'=\omega_2\]
aus. Wir haben nach I \Go{de-f-I-156}{p. 156} (8) ohne weiteres:
\[\sigma\left(\frac{\omega_1'}{n}\,\Big|\,\omega_1',\omega_2'\right)=e^{\frac{2\omega_1\eta_2+n\omega_2\eta_2}{2n}+\pi i}\sigma\left(\frac{\omega_1}{n}\,\Big|\,\omega_1,\omega_2\right). \tag{2}\]
Hier aber knüpfen wir an den rechts auftretenden Exponenten die folgende Entwicklung: Die Perioden \(\eta_1\), \(\eta_2\) sind (cf. I \Go{de-f-I-122}{p. 122}) mit \(\omega_1\), \(\omega_2\) cogredient; es ist also:
\[\omega_1'\eta_1'-\omega_1\eta_1=n(\omega_1\eta_2+\omega_2\eta_1)+n^2\omega_2\eta_2,\]
und wenn wir hier rechter Hand die Legendre'sche Relation (I \Go{de-f-I-117}{p. 117}) anwenden:
\[\frac{\omega_1'\eta_1'}{2n^2}-\frac{\omega_1\eta_1}{2n^2}+\frac{(n+1)\pi i}{n}=\frac{2\omega_1\eta_2+n\omega_2\eta_2}{2n}+\pi i.\]
Rechts steht in der letzten Formel gerade der Exponent von (2), und also geht diese Formel sofort über in:
\[e^{-\frac{\omega_1'\eta_1'}{2n^2}}\sigma\left(\frac{\omega_1'}{n}\,\Big|\,\omega_1',\omega_2'\right)=e^{\frac{(n+1)\pi i}{n}}\cdot e^{-\frac{\omega_1\eta_1}{2n^2}}\sigma\left(\frac{\omega_1}{n}\,\Big|\,\omega_1,\omega_2\right). \tag{3}\] \NFolio{II}{23}Wenn wir demgemäss \(\sigma\left(\frac{\omega_1}{n}\right)\) noch mit dem Factor \(e^{-\frac{\omega_1\eta_1}{2n^2}}\) versehen und \(e^{-\frac{\eta_1\omega_1}{2n^2}}\sigma\left(\frac{\omega_1}{n}\right)\) als \(n^{\text{ten}}\) \(\sigma\)-Teilwert bezeichnen wollen, so ist der bei \(S^n\) auftretende Factor von \(\omega_1\), \(\omega_2\) unabhängig, und zwar eine \(n^{\text{te}}\) oder \((2n)^{\text{te}}\) Einheitswurzel, je nachdem \(n\) ungerade oder gerade ist. Wenden wir auf den so gewonnenen Teilwert eine beliebige Modulsubstitution an, indem wir als deren ersten und zweiten Coefficienten sogleich \(\lambda\) und \(\mu\) schreiben, und setzen endlich noch (zur Vereinfachung späterer Formeln) das negative Zeichen hinzu, \emph{so erhalten wir als allgemeine Gestalt eines \(n^{\text{ten}}\) \(\sigma\)-Teilwertes:}
\[\sigma_{\lambda,\mu}(\omega_1,\omega_2)=-e^{-\frac{(\lambda\eta_1+\mu\eta_2)(\lambda\omega_1+\mu\omega_2)}{2n^2}}\sigma\left(\frac{\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right). \tag{4}\]

Ehe wir die genauere Untersuchung dieser Grössen unternehmen, müssen wir zur Vorbereitung späterer Untersuchungen die gegenwärtige Entwicklung mit derjenigen von I \Go{de-f-I-158}{p. 158} in Beziehung setzen. Auf Grund alleiniger Betrachtung der Abhängigkeit von \(u\) hatten wir damals die Grösse construiert:
\[c_{\lambda,\mu}\cdot e^{\frac{(\lambda\eta_1+\mu\eta_2)u}{n}}\cdot\sigma\left(u-\frac{\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right), \tag{5}\]
wo \(c_{\lambda,\mu}\) von \(u\) unabhängig war, aber sehr wohl noch von den Perioden abhängen durfte. Diesen Factor \(c_{\lambda,\mu}\) werden wir jetzt offenbar so bestimmen wollen, dass (5) für \(u=0\) in (4) übergeht; dann heisst die Function (5) ausführlich geschrieben:
\[\sigma_{\lambda,\mu}(u\,|\,\omega_1,\omega_2)=e^{\frac{\lambda\eta_1+\mu\eta_2}{n}\left(u-\frac{\lambda\omega_1+\mu\omega_2}{2n}\right)}\sigma\left(u-\frac{\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right), \tag{6}\]
ebendieselbe Grösse, die wir auch bereits I \Go{de-f-I-159}{p. 159} vorläufig namhaft machten\Fn{Teilwerte der \(\sigma\)-Function, bez. der \(\vartheta\)-Functionen sind von jeher in der Theorie der elliptischen Functionen unter mehr oder minder principiellen Gesichtspunkten betrachtet worden. Die im Texte zu Grunde gelegte Normierung, vermöge deren das \emph{einzelne} \(\sigma_{\lambda,\mu}\) als eine algebraische Modulform erscheint, wurde von \Name{Klein} eingeführt in der nun wiederholt zu nennenden Abhandlung: \emph{Über die elliptischen Normalcurven der \(n^{\text{ten}}\) Ordnung und zugehörige Modulfunctionen der \(n^{\text{ten}}\) Stufe} (Abh. der Kgl. Sächs. Ges. d. Wiss. Bd. 13 Nr. 4, 1885). Wir citieren diese Abhandlung fortan kurzweg als „Normalcurven“.}.

Für \(n=1\) kommt in (6) nur die eine Combination \(\lambda=\mu=0\) in Betracht, und wir erhalten solcherweise die ursprüngliche \(\sigma\)-Function wieder. Indem wir aber für höhere \(n\) die zunächst sich aufdrängenden \NFolio{II}{24}Grössen \(\sigma\left(u-\frac{\lambda\omega_1+\mu\omega_2}{n}\right)\) in der angegebenen Weise ausgestalten, haben wir das denkbar einfachste Verhalten derselben gegenüber Vermehrung des \(u\) um Perioden, sowie gegenüber der Ausübung von Modulsubstitutionen d. i. gegenüber den ternären Operationen der in \Go{de-2-4-1-s1}{§ 1} eingeführten \(\Gamma^{(3)}\) erreicht, wie wir nun noch ins einzelne zu entwickeln haben. Für die Vermehrung des \(u\) um Perioden entnehmen wir die betreffende Fundamentalformel ohne Rechnung aus I \Go{de-f-I-158}{p. 158} (3) unter Rücksicht auf I \Go{de-f-I-156}{p. 156} (9); sie lautet:
\[\begin{gathered} \sigma_{\lambda,\mu}(u+m_1\omega_1+m_2\omega_2) \\ =(-1)^{m_1m_2+m_1+m_2}\cdot e^{(m_1\eta_1+m_2\eta_2)\left(u+\frac{m_1\omega_1+m_2\omega_2}{2}\right)+\frac{2i\pi}{n}(m_1\mu-m_2\lambda)}\cdot\sigma_{\lambda,\mu}(u). \end{gathered} \tag{7}\]
Über die Ausübung von Modulsubstitutionen müssen wir eine etwas ausführlichere Untersuchung anstellen, wobei wir übrigens vorübergehend die Variabele \(u\) auch noch beibehalten mögen.

\SecHead{\SecMark{2-4-1-s9}{§ 9. Ausführliche gruppentheoretische Untersuchung der σ-Teilwerte}}{§ 9.}{Ausführliche gruppentheoretische Untersuchung der \(\sigma\)-Teilwerte.}
Um eine mit 1 modulo \(n\) congruente homogene Modulsubstitution auch äusserlich als solche zu kennzeichnen, schreiben wir sie:
\[\omega_1'=(an+1)\omega_1+bn\omega_2,\quad \omega_2'=cn\omega_1+(dn+1)\omega_2. \tag{1}\]
Die Function \(\sigma_{\lambda,\mu}(u)\) gehe durch Ausübung von (1) in \(\sigma_{\lambda,\mu}'(u)\) über; dieses \(\sigma_{\lambda,\mu}'(u)\) stellt sich dann mit Hülfe von (7) \Go{de-2-4-1-s8}{§ 8}, sowie der Legendre'schen Relation nach kurzer Rechnung in der Gestalt dar:
\[\begin{gathered} \sigma_{\lambda,\mu}'(u) \\ =(-1)^{\lambda^2(ab+a+b)+\lambda\mu(ad+bc)+\mu^2(cd+c+d)}e^{\frac{\pi i}{n}(b\lambda^2+(d-a)\lambda\mu-c\mu^2)}\sigma_{\lambda,\mu}(u). \end{gathered} \tag{2}\]
Functionen, die bei Ausübung der Substitutionen einer \(\Gamma_\mu\) sich bis auf multiplicative Einheitswurzeln reproducieren, sollen \emph{dieser Untergruppe \(\Gamma_\mu\) adjungiert} genannt werden. In diesem Sinne sprechen wir den Satz aus: \emph{Die zum Teilungsgrad \(n\) gehörenden \(\sigma_{\lambda,\mu}(u)\) sind insgesamt der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe oder, kurz gesagt, der \(n^{\text{ten}}\) Stufe adjungiert.}

Um zu sehen, welcher Stufe die \(\sigma_{\lambda,\mu}(u)\) absolut angehören, schreiben wir uns erstlich die von den vier Zahlen \(a\), \(b\), \(c\), \(d\) jedenfalls erfüllte Bedingung
\[(ad-bc)n+a+d=0 \tag{3}\]
auf und müssen nun die ungeraden \(n\) von den geraden scheiden.

Im ersteren Falle (d. i. bei ungeradem \(n\)) folgern wir aus (3) die Congruenzen:
\NFolio{II}{25}\[ad+bc\equiv a-d,\quad ab+a\equiv cd+d\equiv 0,\quad \Mod{2},\]
die wir zur Umgestaltung von (2) verwerten. Unter der Abkürzung \(e^{\frac{2i\pi}{n}}=\varepsilon\) geht Formel (2) über in:
\[\sigma_{\lambda,\mu}'(u)=\varepsilon^{\frac{n-1}{2}(-b\lambda^2+(a-d)\lambda\mu+c\mu^2)}\cdot\sigma_{\lambda,\mu}(u). \tag{4}\]
Man prüfe jetzt nach einander die drei Combinationen \((\lambda,\mu)=(0,1)\), \((1,0)\), \((1,1)\) und überblickt sofort, dass notwendig \(b\equiv c\equiv a-d\equiv 0, \Mod{n}\) sein muss, wenn die gesamten bei \(n\)-Teilung entspringenden \(\sigma_{\lambda,\mu}(u)\) durch Ausübung der in Rede stehenden Substitution in sich übergeführt werden sollen. Die letzte Congruenz \(a-d\equiv 0, \Mod{n}\) spaltet sich mit Rücksicht auf (3) in \(a\equiv d\equiv 0, \Mod{n}\), und also entspringt das Resultat: \emph{Bei ungeradem \(n\) bilden diejenigen Substitutionen, welche die gesamten \(\sigma_{\lambda,\mu}(u)\) unverändert lassen, die homogene Hauptcongruenzgruppe \(\Gamma_{2\mu(n^2)}\) der Stufe \(n^2\).}

Für ein gerades \(n\) schreiben wir die auf der rechten Seite von (2) auftretende Einheitswurzel:
\[\varepsilon^{\frac{1}{2}\left\{\lambda^2(nab+na+nb+b)+\lambda\mu(n(ad-bc)+d-a)+\mu^2(ncd+nc+nd-c)\right\}}. \tag{5}\]
Damit dieselbe für alle Combinationen \((\lambda,\mu)\) die Einheit selbst sei, ist hinreichend und notwendig:
\[\left.\begin{aligned} nab+na+nb+b&\equiv 0, \\ n(ad-bc)+d-a&\equiv 0, \\ ncd+nc+nd-c&\equiv 0, \end{aligned}\right\}\Mod{2n}. \tag{6}\]
Die mittlere dieser Congruenzen ergiebt mit Hülfe von (3) \(a\equiv d\equiv 0, \Mod{n}\), und daraufhin geht die erste und dritte in \((n+1)b\equiv 0\) bez. \((n-1)c\equiv 0\) über, woraus wir sofort schliessen \(b\equiv c\equiv 0, \Mod{2n}\). Dementsprechend fordert dann wieder die zweite Congruenz (6) \(a\equiv d, \Mod{2n}\), womit nun aber die sämtlichen Forderungen zur Erledigung gekommen sind. Wir gestalten das gewonnene Resultat zu dem Satze aus: \emph{Die Modulsubstitutionen, welche bei geradem \(n\) die gesamten \(\sigma_{\lambda,\mu}(u)\) in sich transformieren, bilden diejenige ausgezeichnete homogene Congruenzgruppe \(\Gamma_{\mu(2n^2)}\), welche sich modulo \(2n^2\) auf die Substitutionen:}
\[\begin{pmatrix} n^2+1, & 0 \\ 0, & n^2+1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \Mod{2n^2} \tag{7}\]
\emph{reduciert.}

Was die zu einem \emph{einzelnen} \(\sigma_{\lambda,\mu}(u)\) gehörende Untergruppe anlangt, so treten hier die allgemein für Teilwerte in \Go{de-2-4-1-s3}{§ 3} \Go{de-f-II-8}{p. 8} ff. entwickelten Gesichtspunkte unter unwesentlichen Modificationen in Kraft.

\NFolio{II}{26}Erstlich zerfallen alle \(n^2\) beim Teilungsgrad \(n\) eintretenden \(\sigma_{\lambda,\mu}(u)\) der Formel (3) \Go{de-f-II-10}{p. 10} entsprechend in ebensoviel getrennte Systeme als \(n\) Teiler hat; dabei gehören zum Teiler \(\frac{n}{\tau}\) im ganzen \(\varphi\left(\frac{n}{\tau}\right)\psi\left(\frac{n}{\tau}\right)\) verschiedene \(\sigma_{\lambda,\mu}(u)\), und im speciellen gehören zu \(n\) selbst diejenigen \(\varphi(n)\psi(n)\) Grössen \(\sigma_{\lambda,\mu}(u)\), in welchen der grösste gemeinsame Teiler von \(\lambda\) und \(\mu\) prim gegen \(n\) ist.

Ferner sind die \(\varphi(n)\psi(n)\) eigentlich zum Grade \(n\) gehörenden \(\sigma_{\lambda,\mu}\) mit einander gleichberechtigt und gruppieren sich zu je \(\varphi(n)\) in \(\psi(n)\) verschiedene Systeme, welch' letztere bestimmten \(\psi(n)\) gleichberechtigten Untergruppen zugeordnet sind. Diese Untergruppen entspringen aus der den gesamten \(n^2\) Grössen \(\sigma_{\lambda,\mu}(u)\) soeben zugeordneten ausgezeichneten \(\Gamma_{2\mu(n^2)}\) bez. \(\Gamma_{\mu(2n^2)}\) durch Zusatz einer jeweils modulo \(n\) wohlcharakterisierten parabolischen Substitution der Amplitude 1. So werden wir für die \(\varphi(n)\) Grössen \(\sigma_{0,\mu}(u)\) zur eben gedachten ausgezeichneten Untergruppe die Substitution \(S\) hinzusetzen, um durch Combination die zu den \(\sigma_{0,\mu}\) gehörende Gruppe zu erzeugen.

Für ausführliche Untersuchungen ist es übrigens von Wichtigkeit, dass die \(n^{\text{te}}\) bez. \((2n)^{\text{te}}\) Potenzen der \(\sigma_{\lambda,\mu}(u)\) absolut der \(n^{\text{ten}}\) Stufe angehören. Des Näheren aber sind die diesen Potenzen der \(\sigma_{\lambda,\mu}\) zugehörenden Congruenzgruppen \(n^{\text{ter}}\) Stufe eben dieselben, welche an analoger Stelle im ersten Teile des Kapitels bei den Teilwerten \(f_{\lambda,\mu}\) auftraten.

Allenthalben dachten wir hier die \(\lambda\), \(\mu\) gleich auf ein System von \(n^2\) mod. \(n\) incongruenten Zahlenpaaren eingeschränkt. Immerhin mögen wir uns jedoch noch die unwesentliche Modification anmerken, welche die \(\sigma_{\lambda,\mu}(u)\) erleiden, falls wir \(\lambda\) und \(\mu\) um beliebige ganzzahlige Vielfache \(an\) bez. \(bn\) der Zahl \(n\) vermehren; es ergiebt sich mit Hülfe der Legendre'schen Relation leicht:
\[\sigma_{\lambda+an,\mu+bn}(u)=(-1)^{a^2+ab+b^2}\cdot e^{-\frac{\pi i}{n}(a\mu-b\lambda)}\sigma_{\lambda,\mu}(u). \tag{8}\]

\SecHead{\SecMark{2-4-1-s10}{§ 10. Functionentheoretische Betrachtung der Teilwerte σλ,μ}}{§ 10.}{Functionentheoretische Betrachtung der Teilwerte \(\sigma_{\lambda,\mu}\).}
In den Functionen des vorigen Paragraphen setzen wir nunmehr \(u=0\) und kehren damit zu den \(\sigma\)-Teilwerten
\[\sigma_{\lambda,\mu}(\omega_1,\omega_2)=-e^{-\frac{(\lambda\omega_1+\mu\omega_2)(\lambda\eta_1+\mu\eta_2)}{2n^2}}\sigma\left(\frac{\lambda\omega_1+\mu\omega_2}{n}\right) \tag{1}\]
zurück. Dieser Schritt erfordert eine ergänzende Bemerkung zur gruppentheoretischen Darlegung des vorigen Paragraphen. Die \(\sigma\)-Function ist eine ungerade Function ihres ersten Argumentes \(u\), und eben deshalb wird die Gleichung
\NFolio{II}{27}\[\sigma_{-\lambda,-\mu}(\omega_1,\omega_2)=-\sigma_{\lambda,\mu}(\omega_1,\omega_2) \tag{2}\]
bestehen. Von den \(\varphi(n)\psi(n)\) eigentlich zum Teilungsgrade \(n\) gehörenden Teilwerten unterscheidet sich demnach wieder die eine Hälfte von der andern nur durch das Vorzeichen (jedoch wie oben vom particulären Falle \(n=2\) abgesehen). Wir werden also bereits alle \(\frac{1}{2}\varphi(n)\psi(n)\) wesentlich verschiedenen \(\sigma_{\lambda,\mu}\) gewinnen, wenn wir \(\lambda\) auf das Intervall
\[0\leqq\lambda\leqq\frac{n}{2} \tag{3}\]
einschränken.

Um jetzt die functionentheoretische Eigenart unserer neuen Teilwerte zu erkennen, gehen wir auf I \Go{de-f-I-161}{p. 161} (4) zurück und ziehen aus der ersten dieser Formeln die nachfolgende Relation:
\[-\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}\cdot\sigma_{\lambda,\mu}(\omega_1,\omega_2)=e^{\frac{(\lambda^2\omega+\lambda\mu)i\pi}{2n^2}}\vartheta_1\left(\frac{\lambda\omega+\mu}{n}\pi,r\right),\text{\Sic{k156}} \tag{4}\]
wodurch die Zurückführung der \(\sigma_{\lambda,\mu}\) auf Teilwerte der Function \(\vartheta_1\) geleistet ist. Benutzen wir nun für \(\vartheta_1\) die I \Go{de-f-I-160}{p. 160} (3) gegebene Reihe, so kommt nach kurzer Zwischenrechnung die sehr wertvolle analytische Darstellung:
\[\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}\cdot\sigma_{\lambda,\mu}(\omega_1,\omega_2)=i\varepsilon^{\frac{\mu(\lambda+n)}{2n}}\sum_{m=-\infty}^{\infty}(-1)^m\varepsilon^{\mu m}r^{\frac{1}{2}\left(m+\frac{2\lambda+n}{2n}\right)^2}, \tag{5}\]
die eine im Innern der \(\omega\)-Halbebene stets convergente Reihenentwicklung für unsere Teilwerte liefert. Bei \(\omega=i\infty\) finden wir auf Grund von (5) die Näherungswerte:
\[\begin{gathered} \sigma_{0,\mu}=-\frac{\omega_2}{\pi}\sin\frac{\mu\pi}{n}, \\ \sigma_{\lambda,\mu}=\frac{\omega_2}{2i\pi}\varepsilon^{\frac{\mu(\lambda-n)}{2n}}r^{\frac{\lambda(\lambda-n)}{2n^2}},\quad \lambda>0, \end{gathered} \tag{6}\]
während nach unserm Princip von I \Go{de-f-I-587}{p. 587} vermöge der Relation:
\[\sigma_{\lambda,\mu}(\alpha\omega_1+\beta\omega_2,\gamma\omega_1+\delta\omega_2)=\sigma_{\alpha\lambda+\gamma\mu,\beta\lambda+\delta\mu}(\omega_1,\omega_2) \tag{7}\]
das Verhalten von \(\sigma_{\lambda,\mu}(\omega_1,\omega_2)\) bei Annäherung an den Punkt \(\omega=\frac{\alpha}{\gamma}\) mit demjenigen von \(\sigma_{\alpha\lambda+\gamma\mu,\beta\lambda+\delta\mu}\) bei Annäherung an \(\omega=i\infty\) übereinstimmt. \emph{Hiermit haben wir in den Teilwerten \(\sigma_{\lambda,\mu}\) algebraische Modulformen (der ersten Dimension) erkannt und können auf dieselben deswegen die von \(\text{I}\) gelieferten Hülfsmittel in Anwendung bringen.}

Bevor wir dies unternehmen, müssen wir noch der Productentwicklung der \(\sigma_{\lambda,\mu}\) gedenken, wie sie aus I \Go{de-f-I-159}{p. 159} Formel (1) zu entnehmen ist; es findet sich nach kurzer Zwischenrechnung:
\NFolio{II}{28}\[\begin{gathered} \sqrt[12]{\Delta}\cdot\sigma_{\lambda,\mu} \\ =-i\varepsilon^{\frac{\mu(\lambda-n)}{2n}}r^{\frac{\lambda(\lambda-n)}{2n^2}+\frac{1}{12}}\prod_{m=0}^{\infty}\left(1-\varepsilon^\mu r^{m+\frac{\lambda}{n}}\right)\prod_{m=1}^{\infty}\left(1-\varepsilon^{-\mu}r^{m-\frac{\lambda}{n}}\right), \end{gathered} \tag{8}\]
und wir folgern aus dieser Darstellung ohne weiteres den wichtigen Satz: \emph{Wie die \(\wp_{\lambda,\mu}'\) sind auch die Teilwerte \(\sigma_{\lambda,\mu}\) im Innern der \(\omega\)-Halbebene allenthalben endlich und von Null verschieden.}

Zwischen den beiden Darstellungen (5) und (8) für die \(\sigma_{\lambda,\mu}\) besteht ein principieller Unterschied, den wir nicht unerwähnt lassen dürfen. Beide Male ist \(\sigma_{\lambda,\mu}\) mit einer derartigen Grösse multipliciert, dass das Product nur noch von \(\omega\) allein abhängt; aber der Zusatzfactor ist in (5) ein wesentlich anderer als in (8). Unter den Wurzeln aus \(\Delta\) ist nach I \Go{de-f-I-623}{p. 623} einzig \(\sqrt[12]{\Delta}\) eine eindeutige Modulform (sowie natürlich deren ganze Potenzen); \(\sqrt[8]{\Delta}\cdot\sigma_{\lambda,\mu}\) ist also überhaupt nicht mehr eine eindeutige Modulform und kann nur erst wieder durch Multiplication mit \(\sqrt{\frac{\omega_2}{2\pi}}\) zu einer von \(\omega\) eindeutig abhängigen Grösse werden. Hat das entspringende Product also nicht mehr das glatte Verhalten einer Modulform\Fn{Wir verweisen hier auf die diesen Gegenstand betreffenden gruppentheoretischen Erörterungen im zweiten Teile des nächstfolgenden Kapitels; vgl. auch die bezüglichen Bemerkungen am Eingang vom dritten Kapitel des nächsten Abschnitts (\Go{de-2-4-1-s1}{§ 1} daselbst).}, so besitzen wir doch für dasselbe von der \(\vartheta_1\)-Reihe aus eine höchst brauchbare Reihenentwicklung, was man z. B. aus einem Vergleich der Formel (5) mit den oben (\Go{de-f-II-12}{p. 12}) für die \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) gegebenen Entwicklungen ermessen wolle. \emph{Im Gegensatz zur Reihe \((5)\) haben wir in der Productentwicklung \((8)\) direct eine eindeutige algebraische Modulfunction \(\sqrt[12]{\Delta}\cdot\sigma_{\lambda,\mu}\) vor uns;} dieselbe ist der \(n^{\text{ten}}\) Stufe adjungiert und hat die zweckmässige Eigenschaft, dass ihre Null- und Unstetigkeitspunkte ausschliesslich in den Spitzen des Polygons gelegen sind.

Was wir nun noch allgemein über den functionentheoretischen Charakter der \(\sigma_{\lambda,\mu}\) zu sagen haben, ist leicht erledigt. Bei ungeradem \(n\) sind die \(n^{\text{ten}}\) Potenzen der \(\varphi\psi\) eigentlich zum Teilungsgrade \(n\) gehörenden \(\sigma_{\lambda,\mu}\) die Wurzeln einer irreducibelen Gleichung \(\varphi\psi^{\text{ten}}\) Grades, in welcher alle ungeraden Potenzen der Unbekannten ausfallen. Die Coefficienten dieser \emph{speciellen Teilungsgleichung für \(n\)-Teilung der \(\sigma\)-Function} sind rational in \(g_2\), \(g_3\) und haben leicht ersichtlich die Gestalt \(\Delta^\nu\cdot G(g_2,g_3)\). Da sich aber in den Reihenentwicklungen von \(\sigma_{\lambda,\mu}\) Anfangsglieder mit negativen Exponenten von \(r\) zeigen, so wird \(\nu\) im \NFolio{II}{29}allgemeinen eine negative ganze Zahl sein, \emph{und also sind im Gegensatz zu \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) die \(\sigma\)-Teilwerte keineswegs ganze algebraische Modulformen}\Fn{Es verdient betont zu werden, dass demgegenüber die in (8) gegebenen Modulfunctionen \(\sqrt[12]{\Delta}\cdot\sigma_{\lambda,\mu}\) \emph{ganze} algebraische Functionen von \(J\) sind.}. Für gerades \(n\) gelten entsprechende Sätze unter geringen Modificationen: An Stelle der \(n^{\text{ten}}\) Potenzen der \(\sigma_{\lambda,\mu}\) treten jetzt die \((2n)^{\text{ten}}\), während der Grad der irreducibeln Teilungsgleichung auf \(\frac{1}{2}\varphi\psi\) zurücksinkt (den particulären Fall \(n=2\) wieder ausgenommen). Man bemerkt sonach, dass die äussere Gestalt der Teilungsgleichung bei geraden und ungeraden \(n\) gar keine Verschiedenheit aufweist.

\SecHead{\SecMark{2-4-1-s11}{§ 11. Specialuntersuchung der σλ,μ für n=2 und 3}}{§ 11.}{Specialuntersuchung der \(\sigma_{\lambda,\mu}\) für \(n=2\) und 3.}
Haben sich die \(\sigma\)-Teilwerte in bequemer Weise dem Schema der allgemeinen Theorie der Modulfunctionen eingeordnet, so werden wir nunmehr in Kürze die Frage streifen, inwieweit die \(\sigma_{\lambda,\mu}\) zweckmässige Hülfsmittel zur Behandlung unseres functionentheoretischen Grundproblems gewähren. Wie bei den \(\wp_{\lambda,\mu}\) bahnen wir diese Untersuchung wieder dadurch an, dass wir für niederste Stufenzahlen \(n\) die uns von I her bekannten einfachsten Moduln mit den \(\sigma_{\lambda,\mu}\) in Vergleich stellen.

Für \(n=2\) haben wir die drei Teilwerte \(\sigma_{01}\), \(\sigma_{10}\), \(\sigma_{11}\), deren vierte Potenzen zur zweiten Stufe gehören. Wir ziehen die in I \Go{de-f-I-628}{p. 628} (1) definierten Modulformen zweiter Stufe vierter Dimension \(\lambda_3\), \(\lambda_4\) heran und betrachten insbesondere das Product \(\sigma_{01}^4\lambda_4^{-1}\), welches eine gegenüber der Operation \(S\) invariante Modulfunction zweiter Stufe darstellt. Selbige wird sich bereits auf dem zweiten Teilungspolygon\Fn{Wir benannten schon in einer Note des \Go{de-2-4-1-s7}{§ 7} (\Go{de-f-II-20}{p. 20}) als \(n^{\text{tes}}\) Teilungspolygon denjenigen \(n^{\text{ten}}\) Ausschnitt aus dem Gesamtpolygon \(n^{\text{ter}}\) Stufe, welcher in den Fundamentalbereich der Operation \(S\) entfällt.} betrachten lassen, welch' letzteres zwei Spitzen \(\omega=0\), \(i\infty\) hat. \(\sigma_{01}^4\lambda_4^{-1}\) ist nun entweder mit einer Constanten identisch oder wird in besagten zwei Spitzen 0 bez. \(\infty\). Von beiden Fällen findet aber ersterer statt, da man \(-8\) als Näherungswert von \(\sigma_{01}^4\lambda_4^{-1}\) bei \(\omega=i\infty\) findet. Wir haben also die Relation \(\sigma_{01}^4=-8\lambda_4\), und wenn wir auf selbige erst \(T\), sodann aber auf die entspringende Formel \(S\) ausüben, kommt als Gesamtdarstellung unserer drei Teilwerte:
\[\sigma_{01}^4=-8\lambda_4,\quad \sigma_{10}^4=8\lambda_3,\quad \sigma_{11}^4=-8(\lambda_3-\lambda_4). \tag{1}\]
Unmittelbare Folgen aus (1) sind die Relationen:
\[\sigma_{01}^4+\sigma_{10}^4+\sigma_{11}^4=0, \tag{2}\]
\[\lambda(\omega)=-\left(\frac{\sigma_{10}}{\sigma_{01}}\right)^4,\quad 1-\lambda(\omega)=-\left(\frac{\sigma_{11}}{\sigma_{01}}\right)^4. \tag{3}\] \NFolio{II}{30}Mit Hinblick auf (7) \Go{de-2-4-1-s9}{§ 9} finden wir unmittelbar den in I \Go{de-f-I-678}{p. 678} ausgesprochenen Satz bestätigt, dass \(\sqrt[4]{\lambda}\), \(\sqrt[4]{1-\lambda}\) das Modulsystem einer ausgezeichneten \(\Gamma_{96}\) achter Stufe bilden, und erkennen jetzt in (2) direct die homogen geschriebene Gleichung der bereits l. c. namhaft gemachten Normalcurve \(C_4\) der \(\Gamma_{96}\).

Die zweiten Teilwerte \(\sigma_{\lambda,\mu}\) haben wir übrigens bereits I \Go{de-f-I-161}{p. 161} betrachtet und entnehmen aus den damaligen Formeln (4) die nachfolgenden Beziehungen zu den Nullwerten der drei geraden \(\vartheta\)-Functionen:
\[\sigma_{01}=\frac{-\vartheta_2}{\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}},\quad \sigma_{10}=\frac{-i\vartheta_0}{\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}},\quad \sigma_{11}=\frac{-\frac{1+i}{\sqrt{2}}\vartheta_3}{\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}}. \tag{4}\]
Führen wir auf der andern Seite durch I \Go{de-f-I-665}{p. 665} (3) an Stelle von \(\lambda\) die Moduln \(k\), \(k'\) der überlieferten Theorie der elliptischen Functionen ein, so setzen sich (2) und (3) in die sehr bekannten Formeln um:
\[\begin{gathered} \vartheta_0^4+\vartheta_2^4=\vartheta_3^4, \\ k^2=\frac{\vartheta_2^4}{\vartheta_3^4},\quad k'^2=\frac{\vartheta_0^4}{\vartheta_3^4}. \end{gathered} \tag{5}\]

Wir erledigen sogleich auch noch \(n=3\), wo die Zahl der wesentlich verschiedenen Teilwerte vier ist. Unter Benutzung des I \Go{de-f-I-630}{p. 630} (5) gegebenen Modulsystems betrachten wir \((\sigma_{01}\xi_4)^3\) auf dem dritten Teilungspolygon, wo wir in bekannter Weise den Ansatz \((\sigma_{01}\xi_4)^3=a(\xi^3-1)^\nu\) haben. Die Auswertung bei \(\omega=i\infty\) giebt \(a=-3\sqrt{3}\), \(\nu=-1\), und von da aus gewinnen wir unter wiederholter Anwendung der homogenen Operationen \(T\) und \(S\) die vier gewünschten Darstellungen:
\[\begin{gathered} \sigma_{10}^3=\frac{\xi_3-\xi_4}{-i\sqrt[3]{\Delta}},\quad \sigma_{11}^3=\frac{\varrho^2\xi_3-\xi_4}{-i\sqrt[3]{\Delta}},\quad \sigma_{12}^3=\frac{\varrho\xi_3-\xi_4}{-i\sqrt[3]{\Delta}}, \\ \sigma_{01}^3=-\frac{\xi_4\sqrt{3}}{\sqrt[3]{\Delta}}. \end{gathered} \tag{6}\]
Indem wir die drei ersten dieser Formeln durch die vierte dividieren, entspringen folgende merkwürdige Darstellungen des Hauptmoduls \(\xi\) durch die dritten Teilwerte\Fn{Diese Formeln sind zuerst von Hrn. \Name{Bianchi} auf anderem Wege gewonnen worden; man sehe dessen Arbeit: \emph{Über die Normalformen dritter und fünfter Stufe des elliptischen Integrals erster Gattung}, Math. Ann. Bd. 17 (1880).}:
\[\xi-1=i\sqrt{3}\left(\frac{\sigma_{10}}{\sigma_{01}}\right)^3,\quad \varrho^2\xi-1=i\sqrt{3}\left(\frac{\sigma_{11}}{\sigma_{01}}\right)^3,\quad \varrho\xi-1=i\sqrt{3}\left(\frac{\sigma_{12}}{\sigma_{01}}\right)^3. \tag{7}\] \NFolio{II}{31}Aus (7) wiederum entnehmen wir die Bestätigung des I \Go{de-f-I-678}{p. 678} aufgestellten Satzes, dass \(\sqrt[3]{\xi-1}\), \(\sqrt[3]{\xi-\varrho}\), \(\sqrt[3]{\xi-\varrho^2}\) Congruenzmoduln neunter Stufe sind und ein volles Modulsystem für die bezügliche Hauptcongruenzgruppe bilden. --- Es hat sich durch diese Betrachtungen herausgestellt, \emph{dass bei \(n=2\) und \(3\) die \(\sigma_{\lambda,\mu}\) in der That die einfachsten Moduln ihrer Stufen unmittelbar ergeben.}

\SecHead{\SecMark{2-4-1-s12}{§ 12. Specialbetrachtung der σλ,μ für n=5 und 7. Verallgemeinerung}}{§ 12.}{Specialbetrachtung der \(\sigma_{\lambda,\mu}\) für \(n=5\) und 7. Verallgemeinerung.}
Bei \(n=5\) würden wir wieder ein einzelnes \(\sigma_{\lambda,\mu}\) durch einen geeigneten Zusatzfactor zu einer Modulfunction fünfter Stufe normieren können, um diese dann als rationale Function von \(\zeta\) darzustellen. Aber man findet bei einer derartigen Untersuchung, dass sich jetzt das einzelne \(\sigma_{\lambda,\mu}\) bei weitem nicht mehr so einfach verhält, wie bei \(n=2\) und \(n=3\); es ist vielmehr charakteristisch, dass wir die von I her bekannten einfachsten Moduln fünfter Stufe erst dadurch wiedererlangen, dass wir die \(\sigma_{\lambda,\mu}\) in merkwürdig gebaute Producte vereinen\Fn{Es stimmt dies wiederum überein mit der Tendenz der \Go{de-f-II-9}{p. 9} gen. Abhandlung des Hrn. \Name{Kiepert}, sowie anderweitiger Untersuchungen desselben Verfassers; wir werden auf dieselben später noch ausführlicher zurückkommen.}.

Unsere Moduln \(\zeta_\alpha\), \(\mathsf{A}_\gamma\) der fünften Stufe verhielten sich gegenüber der speciellen parabolischen Substitution \(S\) besonders einfach. Indem wir also von \(\sigma\)-Producten ausgehen wollen, von denen dasselbe gilt, bilden wir uns etwa zuvörderst den Ausdruck:
\[\sigma_{10}\sigma_{11}\sigma_{12}\sigma_{13}\sigma_{14}. \tag{1}\]
Bei \(\omega=i\infty\) geht derselbe über in \(-i\varepsilon\left(\frac{\omega_2}{2\pi}\right)^5r^{-\frac{2}{5}}\), wie aus (6) \Go{de-f-II-27}{p. 27} leicht folgt. Multiplicieren wir (1) sonach mit der in I \Go{de-f-I-631}{p. 631} (9) definierten Modulform \(\zeta_4\), die bei \(\omega=i\infty\) zu \(\left(\frac{2\pi}{\omega_2}\right)^5r^{\frac{2}{5}}\) wird und der Dimension \((-5)\) angehört, so kommt eine der fünften Stufe adjungierte Modulfunction, welche der Bedingung
\[\lim_{\omega=i\infty}(\sigma_{10}\sigma_{11}\sigma_{12}\sigma_{13}\sigma_{14}\cdot\zeta_4)=-i\varepsilon \tag{2}\]
genügt. Durch eine ganz analoge Betrachtung folgt:
\[\lim_{\omega=i\infty}(\sigma_{20}\sigma_{21}\sigma_{22}\sigma_{23}\sigma_{24}\cdot\zeta_3)=-i\varepsilon^2, \tag{3}\]
eine Formel, die man übrigens auch durch Ausübung einer modulo 5 mit \(\begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix}\) congruenten Modulsubstitution aus (2) herleiten kann.

\NFolio{II}{32}Die fünften Potenzen der in (2) und (3) betrachteten Modulfunctionen gehören jedenfalls der fünften Stufe an, und da sie eben vermöge (2) und (3) zugleich gegenüber der Substitution \(S\) unverändert bleiben, so lassen sie sich bereits vollständig auf dem fünften Teilungspolygon betrachten (cf. \Go{de-fig-1-083}{Fig. 83} I \Go{de-f-I-355}{p. 355}). Dieses Polygon \(F_{12}\) hat (geschlossen gedacht) vier Punkte \(c\), die von den Spitzen \(\omega=i\infty\), 0, \(\frac{2}{5}\), \(\frac{1}{2}\) herrühren; nur in diesen vier Stellen \(c\) können Null- oder Unstetigkeitspunkte unserer Functionen liegen. Aber im ersten Punkte \(c(i\infty)\) bleiben zufolge (2) und (3) beide endlich und nicht-verschwindend, und das Gleiche gilt auch an der dritten Stelle \(c(\frac{2}{5})\), da sich nach I \Go{de-f-I-587}{p. 587} hierselbst die eine unserer Functionen gerade so verhält, als die andere in \(c(i\infty)\). Jetzt bemerke man, dass sich \(\sigma_{\lambda,\mu}\) bei \(\omega=0\) so verhält wie \(\sigma_{\mu,-\lambda}\) bei \(\omega=i\infty\), und dass überdies das Verschwinden oder Unendlichwerden eines \(\sigma_{\lambda,\mu}\) ausschliesslich durch den ersten der unteren Indices bestimmt wird. Der Quotient unserer beiden Functionen (2), (3) wird also in \(c(0)\) endlich bleiben, und dasselbe gilt dann wieder in \(c(\frac{1}{2})\), da der Übergang von der einen Stelle zur anderen von constanten Factoren abgesehen nur wieder auf eine Permutation der beiden Functionen hinauskommt. Man setze jetzt, unsere beiden Functionen wären in \(c(0)\) im gleichen Grade zu Null geworden, so müsste dasselbe in \(c(\frac{1}{2})\) stattfinden, und sie hätten auf dem Teilungspolygon wohl Nullpunkte, aber keinen Unstetigkeitspunkt. Da sie aus demselben Grunde in \(c(0)\) nicht \(\infty\) sein können, so bleibt nichts übrig, als dass sie mit Constanten identisch sind, und also folgt aus (2) und (3):
\[\prod_{\mu=0}^{4}\sigma_{1,\mu}=-i\varepsilon\zeta_4^{-1},\quad \prod_{\mu=0}^{4}\sigma_{2,\mu}=-i\varepsilon^2\zeta_3^{-1}, \tag{4}\]
womit sich unsere am Eingang des Paragraphen gemachte Bemerkung bestätigt hat.

Als Darstellung des Hauptmoduls \(\zeta\) durch die \(\sigma_{\lambda,\mu}\) findet sich so\Fn{Auch diese Formel ist von Hrn. \Name{Bianchi} l. c. von andrer Seite her entwickelt worden.}:
\[\zeta=\varepsilon\prod_{\mu=0}^{4}\left(\frac{\sigma_{1,\mu}}{\sigma_{2,\mu}}\right). \tag{5}\]

Um einige sich anschliessende Gleichungen zu entwickeln, knüpfen wir an den Umstand, dass das Product aller zwölf verschiedenen fünften \(\sigma_{\lambda,\mu}\) leicht ersichtlich bis auf einen Factor mit \(\Delta^{-1}\) übereinstimmen muss; thatsächlich findet sich durch gewohnte Näherungsrechnung bei \(\omega=i\infty\) die Relation:
\NFolio{II}{33}\[\varepsilon^2\prod_{\lambda,\mu}\sigma_{\lambda,\mu}=\frac{-\sqrt{5}}{\Delta}. \tag{6}\]
Spalten wir hier die beiden Producte (4) ab und ersetzen sie durch ihre in (4) gegebenen Werte, so kommt:
\[\sigma_{01}\sigma_{02}=\frac{\zeta_3\zeta_4\sqrt{5}}{\Delta}=\zeta_1\zeta_2\sqrt{5},\]
woraus unter Gebrauch der Bezeichnungen von I \Go{de-f-I-643}{p. 643} sich ergiebt:
\[\sigma_{01}\sigma_{02}=-\mathsf{A}_0\sqrt{5}. \tag{7}\]

Die ausführliche Begründung dieser für \(n=5\) gegebenen Formeln gestattet in dem nun noch zu besprechenden Falle \(n=7\) sehr viel grössere Kürze. Indem wir hier einen ganz analogen Gedankengang einschlagen, bilden wir uns die vier Producte:
\[\sigma_{01}\sigma_{02}\sigma_{03},\quad \prod_{\mu=0}^{6}\sigma_{\alpha,\mu},\quad (\alpha=1,2,4),\]
von denen wir zuvörderst die drei letzten betrachten. Das einzelne unter ihnen ist von der Dimension 7, und da die zu \(n=7\) gehörenden \(z_\alpha\) und \(\mathsf{A}_\gamma\) (cf. I \Go{de-f-I-692}{p. 692} u. f.) den Dimensionen \(-2\) bez. \(+3\) angehören, sind die drei Grössen
\[\Delta\mathsf{A}_0z_{\alpha^2}^{-1}\cdot\prod_{\mu=0}^{6}\sigma_{\alpha,\mu} \tag{8}\]
der siebenten Stufe adjungierte Modulfunctionen. Zufolge leichter Rechnung erfüllen dieselben die Bedingung:
\[\lim_{\omega=i\infty}\left(\Delta\mathsf{A}_0z_{\alpha^2}^{-1}\cdot\prod_{\mu=0}^{6}\sigma_{\alpha,\mu}\right)=-i\varepsilon^{-2\alpha}; \tag{9}\]
sie bleiben dieserhalb gegenüber \(S\) invariant und lassen sich also bereits vollständig auf dem siebenten Teilungspolygon untersuchen, dessen eine Hälfte durch \Go{de-fig-1-088}{Figur 88} I \Go{de-f-I-373}{p. 373} gegeben ist. Hier tritt nun eine Betrachtung ein, die bis ins einzelne der soeben bei \(n=5\) durchgeführten gleicht, und wir finden am Schlusse derselben wieder, dass die drei Functionen (8) mit Constanten identisch sein müssen. Die Werte dieser Constanten gehen aus (9) hervor, und wir erhalten also folgende Beziehung der siebenten \(\sigma_{\lambda,\mu}\) zu dem Modulsystem \(z_\alpha\) siebenter Stufe:
\[i\varepsilon^{2\alpha}\cdot\Delta\mathsf{A}_0\prod_{\mu=0}^{6}\sigma_{\alpha,\mu}=z_{\alpha^2}(\omega_1,\omega_2). \tag{10}\]

Das Product aller 24 verschiedenen \(\sigma_{\lambda,\mu}\) wird mit \(\Delta^{-2}\) proportional sein, und zwar findet sich genau:
\NFolio{II}{34}\[\sigma_{01}\sigma_{02}\sigma_{04}\prod_\alpha\prod_\mu\sigma_{\alpha,\mu}=\frac{i\sqrt{7}}{\Delta^2}. \tag{11}\]
Mit Hülfe von (10) und I \Go{de-f-I-720}{p. 720} (2) folgt hieraus:
\[\sigma_{01}\sigma_{02}\sigma_{04}=-\mathsf{A}_0\sqrt{7}, \tag{12}\]
genau analog der soeben bei \(n=5\) aufgetretenen Formel (7). Umgekehrt können wir jetzt an Stelle von (10) setzen:
\[\varepsilon^{2\alpha}\cdot\sigma_{01}\sigma_{02}\sigma_{04}\prod_{\mu=0}^{6}\sigma_{\alpha,\mu}=i\sqrt{7}\Delta^{-1}\cdot z_{\alpha^2}(\omega_1,\omega_2), \tag{13}\]
und diese Formeln sind um so bemerkenswerter, als ihnen für \(n=5\), wie man leicht ausrechnet, die Formeln:
\[\begin{aligned} \varepsilon^4\sigma_{01}\sigma_{02}\prod_{\mu=0}^{4}\sigma_{1,\mu}&=-i\sqrt{5}\Delta^{-1}\zeta_3(\omega_1,\omega_2), \\ \varepsilon^3\sigma_{01}\sigma_{02}\prod_{\mu=0}^{4}\sigma_{2,\mu}&=-i\sqrt{5}\Delta^{-1}\zeta_4(\omega_1,\omega_2) \end{aligned} \tag{14}\]
ersichtlich bis ins einzelne gleichgebildet sind.

Diese augenscheinliche Analogie zwischen \(n=5\) und \(n=7\) legt den Versuch nahe, entsprechende Entwicklungen z. B. für beliebige Primzahlen \(n\) an die dort eintretenden \(\frac{n^2-1}{2}\) Grössen \(\sigma_{\lambda,\mu}\) zu knüpfen. Wir würden in dieser Weise den Formeln (13) und (14) entsprechend ein System von \(\frac{n-1}{2}\) Moduln \(z_\alpha\) der \(n^{\text{ten}}\) Stufe, sowie (7) und (12) entsprechend eine einzelne Grösse \(n^{\text{ter}}\) Stufe \(\mathsf{A}_0\) sofort hinschreiben können, und es würde auch nicht schwer halten, eine gruppentheoretische Erörterung über diese Modulformen auf Grund der bezüglichen Entwicklungen in I \Go{de-f-I-419}{p. 419} u. f. zu geben. Und nun gehören wirklich die solcherweise aus den \(\sigma_{\lambda,\mu}\) zusammengesetzten Modulformen zu den einfachsten und brauchbarsten, deren wir überhaupt im Gesamtverlauf unserer functionentheoretischen Untersuchungen habhaft werden können. Nur lässt uns der hier vorliegende Ansatz, der in der Hauptsache allein von der Aufsuchung der Null- und Unendlichkeitsstellen der Functionen ausgeht, für den allgemeinen Fall \(n\) zum guten Teil im Unklaren über die wichtigsten Eigenschaften jener Grössen und über ihre Beziehung zu anderen, gleichfalls bemerkenswerten Functionen der \(n^{\text{ten}}\) Stufe. Indem wir demnach die Besprechung der \(\sigma_{\lambda,\mu}\) (und damit überhaupt der Teilwerte) an dieser Stelle abbrechen, bemerken \NFolio{II}{35}wir zum voraus, dass uns jene Moduln \(z_\alpha\) und \(\mathsf{A}_0\) im folgenden Abschnitt wieder begegnen werden, wo wir zu ihrer Untersuchung wesentlich neue Hülfsmittel zur Hand haben werden\Fn{Es mag übrigens schliesslich noch bemerkt werden, das\Sic{k157} auch die \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) in einfacher Weise durch die \(\sigma_{\lambda,\mu}\) dargestellt werden können; man vergl. \Name{Klein} „Normalcurven“, p. 15, oder auch die bezüglichen Formeln im zweiten Kapitel des nächsten Abschnitts.}.

\ShortRule
An die somit beendete Betrachtung der speciellen Teilung erster Stufe könnten wir nun eine Darstellung der Teilung höherer und also in erster Linie der zweiten Stufe reihen. Wir würden da von den Teilwerten der drei Functionen sin am, cos am, \(\Delta\) am zu handeln haben und müssten den \(\sigma\)- bez. \(\vartheta_1\)-Teilwerten offenbar die Teilwerte der drei geraden \(\sigma\)- bez. \(\vartheta\)-Functionen gegenüberstellen. Eine systematische Darstellung der Eigenschaften dieser Grössen auf Grundlage unserer in Bd. I entworfenen Theorie würde nicht schwierig sein, ist indessen zur Zeit noch nicht ausgeführt worden. Indem wir also von einer solchen Darstellung hier absehen, bemerken wir noch, dass eben diese aus der zweiten Stufe entspringenden Grössen nicht nur in der älteren Literatur, sondern auch in den neueren Arbeiten von \Name{Kronecker} (Berliner Berichte von 1886) und \Name{Weber} l. c. ausführliche Berücksichtigung finden.

\clearpage
\UnitStart{2-4-2}{3}{IV, 2. Die Transformation nter Ordnung erster Stufe und die Transformationsgleichungen erster Stufe}{4}
\NFolio{II}{36}\ChapNo{Zweites Kapitel.}\ChapTitle{Die Transformation \(n^{\text{ter}}\) Ordnung erster Stufe und die Transformationsgleichungen erster Stufe\Fn{Für das zweite Kapitel ist grundlegend die bereits öfter genannte Arbeit von Hrn. \Name{Klein}, \emph{Über die Transformation der elliptischen Functionen und die Auflösung der Gleichungen fünften Grades}, Math. Ann. Bd. 14 (1878). Unter den neueren Arbeiten kommt für uns namentlich die inhaltreiche Abhandlung von Hrn. \Name{Kiepert} in Betracht: \emph{Über die Transformation der elliptischen Functionen bei zusammengesetztem Transformationsgrade}, Math. Ann. Bd. 32 (1887); hieran schliesst sich die weitere Abhandlung des gleichen Verfassers: \emph{Über gewisse Vereinfachungen der Transformationsgleichungen in der Theorie der elliptischen Functionen}, Math. Ann. Bd. 37 (1890).}.}
Neben der Teilung \(n^{\text{ten}}\) Grades hat in der Theorie der elliptischen Functionen seit langer Zeit die sogenannte Transformation \(n^{\text{ter}}\) Ordnung eine wichtige und umfassende Rolle gespielt. Auch sie versieht uns, wie wir schon andeuteten, mit einem Mittel, Modulfunctionen höherer Stufe aus solchen niederer Stufen herzustellen. Inzwischen verfolgen wir die hieraus für unsere ferneren Zwecke entspringenden Ergebnisse vorab noch nicht weiter; \emph{es soll sich vielmehr in erster Linie darum handeln, die überlieferte Transformationstheorie ihrem Wesen nach mit unseren von Bd. I gelieferten Hülfsmitteln zur Darstellung zu bringen.} Wir werden dabei den Gedankengang genau so wie im voraufgehenden Kapitel wählen; man kann die Transformation \(n^{\text{ter}}\) Ordnung auf Grössen der ersten und andrerseits auf Grössen höherer Stufe anwenden; dem ersteren Zwecke ist das gegenwärtige Kapitel ausschliesslich gewidmet\Fn{Indem wir also die Betrachtung der höheren Stufen hinausschieben, werden wir auch erst späterhin auf die älteren Arbeiten über die Transformationstheorie Bezug nehmen können, da diese ja durchgängig an den Legendre'schen Integralmodul beziehungsweise die aus ihm durch Wurzelziehung entspringenden Congruenzmoduln anknüpfen.}. Auch im einzelnen ist der Gedankengang wie vorhin: wir werden die Transformation \(n^{\text{ter}}\) Ordnung in gruppentheoretischer, sodann in functionentheoretischer Hinsicht untersuchen und endlich \NFolio{II}{37}Einzelbetrachtungen folgen lassen, deren Zweck vielfach der ist, den Leser auf dem ausgedehnten, hier in Betracht kommenden Gebiete zunächst einigermassen zu orientieren.

\SecHead{\SecMark{2-4-2-s1}{§ 1. Erste Einführung der Transformation nter Ordnung erster Stufe und gruppentheoretische Untersuchung derselben. Die functionentheoretischen Repräsentanten}}{§ 1.}{Erste Einführung der Transformation \(n^{\text{ter}}\) Ordnung erster Stufe und gruppentheoretische Untersuchung derselben. Die functionentheoretischen Repräsentanten.}
Wir verstehen unter \(F(\omega_1,\omega_2)\) eine beliebige Modulform der ersten Stufe (oder auch eine doppeltperiodische Function der ersten Stufe, auf welche die zunächst durchzuführenden gruppentheoretischen Betrachtungen gerade so gut passen, wie für die Modulformen). Man setze alsdann neben die Grösse \(F(\omega_1,\omega_2)\) als neue Function der beiden Variabelen \(\omega_1\), \(\omega_2\) die folgende:
\[F'(\omega_1,\omega_2)=F\left(\omega_1,\frac{\omega_2}{n}\right) \tag{1}\]
und benenne den Übergang von \(F\) zu \(F'\) als \emph{Transformation \(n^{\text{ter}}\) Ordnung erster Stufe}\Fn{Vgl. die vorläufigen Angaben in Formel (2) \Go{de-f-II-7}{p. 7}.}. Dieser letztere Zusatz betrifft aber nicht die Definition der Transformation \(n^{\text{ter}}\) Ordnung (die wir späterhin für die Moduln höherer Stufe genau so wählen werden); er zielt vielmehr ab auf die durchzuführende Theorie dieser Transformation \(n^{\text{ter}}\) Ordnung, die für die Functionen bez. Formen der ersten Stufe ihren besonderen und zwar wieder einfachsten Charakter gegenüber den höheren Stufen zeigt.

Den transformierten Modul erster Stufe \(F\left(\omega_1,\frac{\omega_2}{n}\right)\) unterwerfen wir zuerst der näheren \emph{gruppentheoretischen} Betrachtung. Wir üben zu diesem Zwecke eine beliebige Modulsubstitution auf \(\omega_1\) und \(\omega_2\) aus und fragen, ob sich eine Untergruppe finden lässt, welcher \(F\left(\omega_1,\frac{\omega_2}{n}\right)\) als Modulform angehört. Deren Substitutionen würden also der Bedingung genügen müssen:
\[F\left(\alpha\omega_1+\beta\omega_2,\frac{\gamma\omega_1+\delta\omega_2}{n}\right)=F\left(\omega_1,\frac{\omega_2}{n}\right),\]
die wir übrigens sofort in die zweckmässigere Gestalt umschreiben:
\[F\left(\alpha\omega_1+n\beta\cdot\frac{\omega_2}{n},\frac{\gamma}{n}\cdot\omega_1+\delta\cdot\frac{\omega_2}{n}\right)=F\left(\omega_1,\frac{\omega_2}{n}\right). \tag{2}\]
Hier ist offenbar auf die Argumente \(\omega_1\), \(\frac{\omega_2}{n}\) die lineare Substitution mit den vier Coefficienten \(\alpha\), \(n\beta\), \(\frac{1}{n}\gamma\), \(\delta\) angewandt, und indem wir noch die um der Allgemeinheit willen notwendige Annahme machen, \NFolio{II}{38}dass \(F(\omega_1,\omega_2)\) bei keinen anderen linearen Substitutionen, als denen der Modulgruppe, unverändert bleibt, entspringt als hinreichende und notwendige Bedingung für das Bestehen von (2) die folgende:
\[\gamma\equiv 0, \Mod{n}. \tag{3}\]
\emph{Ein transformierter Modul \((1)\) ist demgemäss eine (algebraische) Modulform der \(n^{\text{ten}}\) Stufe; sie bleibt des näheren bei allen durch \((3)\) charakterisierten Substitutionen unverändert, die nach \(\text{I}\) p. \(461\) eine homogene Congruenzgruppe \(\Gamma_{\psi(n)}\) des Index \(\psi(n)\) bilden.} Diese \(\Gamma_{\psi(n)}\) enthält offenbar auch die homogene Operation \(T^2\). Beim Fortgang zu den nicht-homogenen Substitutionen bewahrt \(\Gamma_{\psi(n)}\) demgemäss ihren Index \(\psi(n)\) und geht dann direct in die I \Go{de-f-I-461}{p. 461} genannte Gruppe der Substitutionen:
\[v(\omega)\equiv\frac{\alpha\omega+\beta}{\alpha^{-1}}, \Mod{n} \tag{4}\]
über. Dieserhalb gilt unsere Erörterung ohne jede Modification für die Modul\emph{functionen} erster Stufe; es ist das einfach der Specialfall, dass die Dimension von \(F(\omega_1,\omega_2)\) die nullte ist. Dass aber die transformierten Grössen (1) in der That \emph{algebraische} Modulformen sind (wie wir schon andeuteten), wird durch späterhin zur Besprechung kommende Figuren zur unmittelbaren Evidenz gebracht.

Nach dem gewonnenen Resultat ist \(F\left(\omega_1,\frac{\omega_2}{n}\right)\) eine unter \(\psi(n)\) gleichberechtigten Modulformen:
\[F^{(\nu)}(\omega_1,\omega_2)=F\left(\alpha_\nu\omega_1+\beta_\nu\omega_2,\frac{\gamma_\nu\omega_1+\delta_\nu\omega_2}{n}\right), \tag{5}\]
die wir offenbar dadurch herstellen werden, dass wir \(\begin{pmatrix} \alpha_\nu, & \beta_\nu \\ \gamma_\nu, & \delta_\nu \end{pmatrix}\) ein Repräsentantensystem der \(\Gamma_{\psi(n)}\) der Operationen (4) durchlaufen lassen. \emph{Diese \(\psi(n)\) Grössen \(F'\), \(F''\), \(\ldots\), \(F^{(\psi)}\) gehören dann zu den \(\psi(n)\) gleichberechtigten Congruenzgruppen \(\Gamma_{\psi(n)}\).}

Um der so bezeichneten Sachlage noch besser gerecht zu werden, wollen wir die Transformation \(n^{\text{ter}}\) Ordnung insofern von vornherein etwas allgemeiner fassen, \emph{dass wir als transformierte Moduln \(F\) überhaupt alle Formen:}
\[F\left(\alpha\omega_1+\beta\omega_2,\frac{\gamma\omega_1+\delta\omega_2}{n}\right) \tag{6}\]
\emph{erklären.} Da werden sich dann alle diese den unendlich vielen Modulsubstitutionen entsprechenden Moduln (6) offenbar in \(\psi(n)\) Classen anordnen, wobei alle Formen der einzelnen Classe als Functionen der \(\omega_1\), \(\omega_2\) betrachtet identisch sind. Eine einzelne Form aus jeder Classe wird letztere demnach repräsentieren können, und so mögen wir als Repräsentanten der \(\nu^{\text{ten}}\) Classe die in (5) gegebene Form \(F^{(\nu)}\) wählen.

\NFolio{II}{39}Wir haben unserer Betrachtung, um sie zu erleichtern, durch Voranstellung der Form \(F\) sogleich eine concrete Basis gegeben. Nichts hindert, von dieser Voraussetzung zu abstrahieren. \emph{Offenbar bezeichnen wir dann als Transformation \(n^{\text{ter}}\) Ordnung den Übergang von \(\omega_1\), \(\omega_2\) zu}
\[\omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\frac{\gamma\omega_1+\delta\omega_2}{n} \tag{7}\]
\emph{und werden immer bezüglich der Modulgruppe äquivalente \(\omega_1'\), \(\omega_2'\) in eine Classe vereinen. Dabei entspringen nur \(\psi(n)\) verschiedene Classen, und wir können als deren Repräsentanten die \(\psi(n)\) Paare:}
\[\omega_1^{(\nu)}=\alpha_\nu\omega_1+\beta_\nu\omega_2,\quad \omega_2^{(\nu)}=\frac{\gamma_\nu\omega_1+\delta_\nu\omega_2}{n} \tag{8}\]
\emph{heranziehen.}

Für den Fall eines primzahligen \(n=q\) können wir die \(\psi(n)=q+1\) Repräsentanten ohne Mühe fertig angeben. Hier haben wir nämlich (unter zweckmässiger Anpassung der Bezeichnungsweise an die Verhältnisse) als Repräsentanten der \(\Gamma_{q+1}\) der Operationen (4):
\[V_\infty(\omega)=\omega,\quad V_\nu(\omega)=\frac{-1}{\omega+\nu},\quad (\nu=0,1,\ldots,q-1),\]
was man leicht durch Rechnung bestätigt. Als die \((q+1)\) Repräsentanten (8) ergeben sich demnach:
\[\omega_1^{(\infty)}=\omega_1,\quad \omega_2^{(\infty)}=\frac{\omega_2}{q};\quad \omega_1^{(\nu)}=-\omega_2,\quad \omega_2^{(\nu)}=\frac{\omega_1+\nu\omega_2}{q}, \tag{9}\]
und es folgen für diesen Fall als die \((q+1)\) gleichberechtigten Moduln (5):
\[F^{(\infty)}=F\left(\omega_1,\frac{\omega_2}{q}\right),\quad F^{(\nu)}=F\left(-\omega_2,\frac{\omega_1+\nu\omega_2}{q}\right).\FnM \tag{10}\]\FnT{Cf. \Name{Klein} l. c. p. 130.}

Wir haben endlich noch die Stellung der \(\psi(n)\) Untergruppen \(\Gamma_{\psi(n)}\) gegenüber einigen anderen Congruenzgruppen der \(n^{\text{ten}}\) Stufe in Kürze zu charakterisieren. Vor allem wollen wir die ausgezeichnete Congruenzgruppe \(n^{\text{ter}}\) Stufe betrachten, welche den gemeinsamen Bestandteil aller \(\Gamma_{\psi(n)}\) ausmacht. Man transformiere die \(\Gamma_{\psi(n)}\) der Operationen (4) durch \(T\); die entspringende gleichberechtigte \(\Gamma_{\psi(n)}'\) ist durch \(\beta\equiv 0\) gegeben. Die Operationen der gesuchten Untergruppe erfüllen sonach die Bedingung \(\beta\equiv\gamma\equiv 0, \Mod{n}\). So oft aber in einer solchen Substitution \(\alpha\) von \(\delta\) modulo \(n\) verschieden ist, wird dieselbe durch \(S\) in eine Substitution mit \(\beta\gtrless 0, \Mod{n}\) transformiert. Nur erst die Substitutionen
\NFolio{II}{40}\[v(\omega)\equiv\frac{\alpha\omega}{\alpha}, \Mod{n} \tag{11}\]
bilden eine ausgezeichnete Untergruppe, und dass diese die gesuchte Gruppe ist, bemerkt man sofort. Die Anzahl incongruenter Substitutionen (11) ist nun offenbar (\(n>2\) vorausgesetzt\Fn{Für \(n=2\) erkennt man sofort die Hauptcongruenzgruppe als die gesuchte ausgezeichnete Untergruppe.}) gleich der halben Anzahl incongruenter Lösungen der Congruenz \(x^2\equiv 1, \Mod{n}\), welch' letztere Anzahl in den Elementen der Zahlentheorie\Fn{Cf. \Name{Dirichlet-Dedekind}, Zahlentheorie p. 87 der dritten Aufl.} bestimmt wird. \emph{Daraufhin finden wir als Index der den \(\Gamma_{\psi(n)}\) gemeinsamen ausgezeichneten Untergruppe:}
\[\frac{n\varphi(n)\psi(n)}{2^{\varkappa+\sigma}}=\frac{\mu(n)}{2^{\varkappa+\sigma-1}}, \tag{12}\]
\emph{unter \(\varkappa\) die Anzahl der verschiedenen in \(n\) enthaltenen ungeraden Primzahlen verstanden, unter \(\sigma\) aber \(2\), \(1\) oder \(0\), je nachdem \(n\) durch \(8\) teilbar oder das Vierfache einer ungeraden Zahl oder endlich keines von beiden ist.}

Man wolle endlich noch das Verhältnis betrachten, in welchem die \(\psi(n)\) Gruppen \(\Gamma_{\psi(n)}\) zu den \(\psi(n)\) bei den Teilwerten eintretenden Gruppen \(\Gamma_{\varphi(n)\psi(n)}\) stehen. Diese beiden Reihen von je \(\psi(n)\) Gruppen sind einander zugeordnet, so dass die einzelne \(\Gamma_{\varphi\psi}\) in einer bestimmten \(\Gamma_\psi\) als Untergruppe des Index \(\varphi(n)\) enthalten ist. Die Bildung symmetrischer Functionen jener \(\varphi(n)\) zur einzelnen \(\Gamma_{\varphi\psi}\) gehörenden Teilwerte stellt sich uns jetzt also in einem neuen Lichte dar: Durch Processe dieser Art wird man offenbar den Übergang von den Teilwerten zu den transformierten Moduln desselben \(n\) zu suchen haben\Fn{Man vgl. hierzu wieder die Arbeiten von Hrn. \Name{Kiepert}, z. B. die erste der am Anfang des vorliegenden Kapitels genannten Abhandlungen desselben.}.

\SecHead{\SecMark{2-4-2-s2}{§ 2. Das Transformationspolygon nter Ordnung}}{§ 2.}{Das Transformationspolygon \(n^{\text{ter}}\) Ordnung.}
Wie wir im vorigen Kapitel das Polygon der \(\Gamma_{\frac{1}{2}\varphi\psi}\) der nicht-homogenen Substitutionen \(\omega'\equiv\omega+\beta, \Mod{n}\) als das \(n^{\text{te}}\) Teilungspolygon bezeichneten, so heisse jetzt das Polygon der speciellen \(\Gamma_{\psi(n)}\) der Substitutionen:
\[v(\omega)\equiv\frac{\alpha\omega+\beta}{\alpha^{-1}}, \Mod{n} \tag{1}\]
\emph{Transformationspolygon \(n^{\text{ter}}\) Ordnung \(F_{\psi(n)}\) oder kurz \(n^{\text{tes}}\) Transformationspolygon.} Bei der Art, wie wir \(\Gamma_\psi\) unter den \(\psi\) gleichberechtigten Gruppen auswählten, besteht dieses Polygon aus \(\psi(n)\) Doppeldreiecken, die offenbar durchgehends zwischen den beiden in \(\omega=\pm\frac{1}{2}\) senkrecht stehenden Geraden der Modulteilung angeordnet werden können. \NFolio{II}{41}Das Teilungspolygon \(F_{\frac{1}{2}\varphi\psi}\) wird sich aus \(\frac{1}{2}\varphi\) Transformationspolygonen \(F_\psi\) aufbauen lassen, und zwar wird dem für die geschlossene Fläche \(F_{\frac{1}{2}\varphi\psi}\) eine \emph{reguläre} Einteilung in \(\frac{1}{2}\varphi\) Bereiche \(F_{\psi(n)}\) entsprechen, dem Umstande zufolge, dass die \(\Gamma_{\frac{1}{2}\varphi\psi}\) innerhalb der \(\Gamma_\psi\) ausgezeichnet ist. Die entsprechende endliche \(G_{\frac{1}{2}\varphi}\) von Transformationen der \(F_{\frac{1}{2}\varphi\psi}\) in sich ist alsdann, wie man auf Grund früherer Untersuchungen leicht verificiert, stets und nur in den Fällen cyclisch, wenn es für das gerade betrachtete \(n\) zum Exponenten \(\frac{1}{2}\varphi(n)\) gehörende Zahlen giebt.

Für \(n=2\) fallen Transformations- und Teilungspolygon zusammen. Dasselbe gilt für diejenigen weiteren \(n\), bei denen \(\varphi(n)=2\) ist, d. i. für \(n=3\), 4, 6. Die betreffenden Figuren erhält man für \(n=3\), 4 einfach dadurch, dass man ein geeignetes Drittel bez. Viertel aus den bezüglichen Gesamtpolygonen (\Go{de-fig-1-081}{Fig. 81}, 82 I \Go{de-f-I-354}{p. 354}) ausschneidet. Für \(n=6\) gewinnt man \(F_{\frac{1}{2}\varphi\psi}=F_\psi\) direct durch Verdoppelung der \Go{de-fig-1-085}{Fig. 85} I \Go{de-f-I-367}{p. 367}. Das Polygon \(F_{\psi(5)}\) wolle man in \Go{de-fig-1-096}{Fig. 96} I \Go{de-f-I-635}{p. 635} nachsehen, \(F_{\psi(7)}\) desgleichen in \Go{de-fig-1-104}{Fig. 104} I \Go{de-f-I-742}{p. 742}. Man wird für die beiden letzteren Fälle \(q=5\), 7 leicht die betreffenden Teilungspolygone mit Hülfe der zugehörigen in I gegebenen Figuren aus zwei bez. drei Polygonen \(F_\psi\) zusammensetzen. Übrigens erkennt man von \(F_{\psi(5)}\) und \(F_{\psi(7)}\) aus sehr leicht die Gestalt von \(F_\psi\) für beliebige Primzahl \(n=q\): \(F_{q+1}\) wird da offenbar am zweckmässigsten aus den \((q+1)\) Doppeldreiecken:
\[1,\quad T,\quad TS^{\pm 1},\quad TS^{\pm 2},\quad \ldots,\quad TS^{\pm\frac{q-1}{2}} \tag{2}\]
zusammenzusetzen sein, deren freie Randcurven man natürlich dann noch in richtiger Weise einander zuzuordnen hat. Durch die Operation \(T\) geht dieses Polygon \(F_\psi\) in das \(F_\psi'\) der Dreiecke:
\[T,\quad 1,\quad S^{\pm 1},\quad S^{\pm 2},\quad \ldots,\quad S^{\pm\frac{q-1}{2}} \tag{3}\]
über, das also zu der mit \(\Gamma_\psi\) gleichberechtigten Untergruppe \(\Gamma_\psi'=T\Gamma_\psi T\) gehören würde und gleichfalls eine ganz besonders übersichtliche Gestaltung darbietet\Fn{Von diesen Polygonen \(F_\psi'\) ging Hr. \Name{Klein} ursprünglich in der am Eingang des Kapitels genannten Arbeit aus, und von hieraus eben entstand die allgemeine Theorie der Fundamentalpolygone; vgl. die \Go{de-fig-1-009}{Fig. 9}, 11, 13 daselbst.}.

\emph{Das Transformationspolygon \(F_{\psi(n)}\) ist für jedes \(n\) in Bezug auf die imaginäre \(\omega\)-Axe sich selbst symmetrisch;} die bezügliche geschlossene Fläche \(F_\psi\) gestattet also stets eine der Modulsubstitution zweiter Art \(A\) correspondierende symmetrische Umformung in sich, ein Umstand, den wir späterhin bei der functionentheoretischen Untersuchung zu verwerten \NFolio{II}{42}haben werden. Ungleich interessanter ist übrigens eine Transformation \emph{erster} Art, welche gleichfalls bei allgemeinem \(n\) das Polygon \(F_\psi\) und entsprechend die geschlossene Fläche \(F_\psi\) in sich überführt, eine Thatsache, vermöge deren wir überhaupt die Transformation \(n^{\text{ter}}\) Ordnung hätten einführen können.

\Figure{2-001}{Fig.~1.}
Um hierauf näher einzugehen, wolle man die Modulsubstitution \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) durch die auch späterhin noch sehr häufig zu gebrauchende lineare Substitution:
\[W(\omega)=-\frac{1}{n\omega}=\frac{-(\sqrt{n})^{-1}}{\sqrt{n}\omega} \tag{4}\]
transformieren. Wir finden als transformierte Operation:
\[V'(\omega)=W^{-1}VW(\omega)=\frac{-\delta\omega+n^{-1}\gamma}{n\beta\omega-\alpha}, \tag{5}\]
so dass \(V'\) stets und nur dann selbst wieder eine Modulsubstitution ist, \NFolio{II}{43}wenn \(V\) unserer \(\Gamma_{\psi(n)}\) angehörte. Man kann dies bei der Gestalt von (5) des näheren auch dahin ausdrücken, \emph{dass die Modulgruppe \(\Gamma\) durch \((4)\) in eine Gruppe \(\Gamma'=W^{-1}\Gamma W\) transformiert wird, und dass dabei als grösster gemeinsamer Bestandteil von \(\Gamma\) und \(\Gamma'\) unsere \(\Gamma_{\psi(n)}\) eintritt.}

Insofern jetzt \(\Gamma_\psi\) mit \(W\) vertauschbar ist, \emph{wird nach bekannten Sätzen das Polygon \(F_\psi\), von erlaubter Abänderung abgesehen, durch \(W\) in sich transformiert.} Dabei wird man übrigens nicht erwarten dürfen, dass diese erlaubten Abänderungen, wie bei unseren früheren Untersuchungen, sich immer durch Abtrennung \emph{ganzer} Elementardreiecke bewerkstelligen lassen; vielmehr ist dies bei dem Charakter der Operation \(W\) im allgemeinen ausgeschlossen. Freilich gestalten sich die Verhältnisse bei einigen niederen \(n\) besonders einfach; man betrachte z. B. die hieroben für \(n=6\) entworfene \Go{de-fig-2-001}{Fig. 1}, wo sich das transformierte Polygon ohne jede Abänderung mit dem ursprünglichen deckt; aber schon für \(n=5\) bemerkt man in \Go{de-fig-2-002}{Fig. 2} die Notwendigkeit von Zerstückungen einzelner Dreiecke\Fn{Für \(n=11\) hat Hr. \Name{Papperitz} die fragliche Figur gezeichnet und näher betrachtet; vgl. dessen Abhandlung „\emph{Untersuchungen über die algebraische Transformation der hypergeometrischen Functionen}“ Math. Ann. Bd. 26\Sic{k158} (1886).}. Zum Verständnis dieser \NFolio{II}{44}Figuren, welche berufen sind, gelegentlich noch eine sehr wichtige Rolle bei unseren Überlegungen zu spielen, bemerke man folgendes: Die durch verticale Schraffierung ausgezeichneten Dreiecke bilden das in der ursprünglichen \(\omega\)-Halbebene gelegene Polygon \(F_\psi\). Indem wir nun \(\omega'=W(\omega)\) ausüben und dabei diese Operation in der von I \Go{de-f-I-165}{p. 165} ff. her gewohnten Weise als Umformung der \(\omega\)-Ebene in sich vorstellen, gehen die Dreiecke von \(F_\psi\) in die durch horizontale Schraffierung ausgezeichneten Dreiecke der Figur über. Man sieht, dass die letzteren, für sich genommen, in der \(\omega'\)-Halbebene ein Polygon für die mit \(\Gamma_\psi\) gleichberechtigte \(\Gamma_\psi'\) (gebildet aus \(\omega'\)-Substitutionen) zusammensetzen; die rechnerische Bestätigung dieser Erscheinung wird man leicht durchführen.

\Figure{2-002}{Fig.~2.}
Dass übrigens die \(F_{\psi(n)}\) jetzt insgesamt eine \(\overline{G}_4\) von Transformationen in sich zulässt (bestehend aus 1, \(W\), \(A\), \(WA\)), brauchen wir kaum noch auszusprechen. Die beiden Transformationen \(W\) und \(WA\) der geschlossenen Fläche in sich werden weiter unten (Kap. 5 dieses Abschn.) zu sehr interessanten zahlentheoretischen Folgerungen verwandt werden.

\SecHead{\SecMark{2-4-2-s3}{§ 3. Zweite Einführung der Transformation nter Ordnung erster Stufe. Die arithmetischen Repräsentanten}}{§ 3.}{Zweite Einführung der Transformation \(n^{\text{ter}}\) Ordnung erster Stufe. Die arithmetischen Repräsentanten\Fn{Neben den vorhin schon genannten Abhandlungen kommt hier namentlich der in Bd. I oft genannte Brief \Name{Dedekind}'s an Borchardt „\emph{Über die Theorie der elliptischen Modulfunctionen}“ Crelle's Journ. Bd. 83 (1877) in Betracht.}.}
Bevor wir das nun gewonnene Fundament für die functionentheoretische Besprechung der Transformation verwerten, müssen wir einer anderen Einführung der Transformation \(n^{\text{ter}}\) Ordnung gedenken, die wir sogleich unter Gebrauch nicht-homogener Substitutionen ableisten. Wenn wir die Ausübung einer Modulsubstitution \(V\) als Transformation \emph{erster} Ordnung bezeichnen wollen, so wird man es nur als eine folgerichtige Begriffserweiterung ansehen, \emph{wenn wir als Transformation \(n^{\text{ter}}\) Ordnung die Ausübung der Substitution:}
\[\omega'=\frac{a\omega+b}{c\omega+d},\quad ad-bc=n \tag{1}\]
\emph{mit ganzen Zahlen \(a\), \(b\), \(c\), \(d\) der positiven Determinante \(n\) erklären.} Aufs leichteste sieht man, dass es unendlich viele Substitutionen (1) und also auch für \emph{ein} ursprüngliches \(\omega\) unendlich viele transformierte \(\omega'\) giebt; aber wir wollen wieder alle mit einander (bezüglich der Modulgruppe) äquivalenten \(\omega'\) in eine Classe vereinen. \emph{Eine Classe von Transformationen \(n^{\text{ter}}\) Ordnung wird alsdann gebildet von allen Substitutionen}
\NFolio{II}{45}\[\omega'=V\left(\frac{a\omega+b}{c\omega+d}\right)=\frac{(\alpha a+\beta c)\omega+(\alpha b+\beta d)}{(\gamma a+\delta c)\omega+(\gamma b+\delta d)}, \tag{2}\]
\emph{bei denen \(a\), \(b\), \(c\), \(d\) eine bestimmte Lösung von \(ad-bc=n\) vorstellen, \(V\) dagegen die gesamte Modulgruppe \(\Gamma\) durchläuft.}

Aus der Classe (2) werde jetzt eine einzelne Substitution als Repräsentant ausgewählt, was offenbar durch bestimmte und zweckentsprechende Wahl von \(V\) zu bewerkstelligen ist. Der grösste gemeinsame Teiler der beiden Zahlen \(a\) und \(c\) sei \(A\); wir schreiben alsdann:
\[\gamma=-\frac{c}{A},\quad \delta=\frac{a}{A}, \tag{3}\]
welches offenbar zwei relative Primzahlen sind. Wir nehmen dieselben zum dritten bez. vierten Coefficienten von \(V\), und ein zugehöriges Paar von Coefficienten \(\alpha\), \(\beta\) sei alsdann \(\alpha_0\), \(\beta_0\); das allgemeinste derartige Paar ist durch
\[\alpha=\alpha_0-\frac{c}{A}\varepsilon,\quad \beta=\beta_0+\frac{a}{A}\varepsilon \tag{4}\]
gegeben, wo \(\varepsilon\) eine beliebige ganze Zahl ist. Führen wir die ganze Zahl \(D\) durch die Bedingung \(n=AD\) ein, so kommt an Stelle von (2)
\[\omega'=\frac{A\omega+(\alpha_0 b+\beta_0 d)+D\varepsilon}{D},\]
und hier bestimmen wir endlich \(\varepsilon\) durch die Bedingung
\[0\leqq\alpha_0 b+\beta_0 d+D\varepsilon<D.\]
Da auf diese Weise \(V\) eindeutig bestimmt ist, so haben wir als Resultat: \emph{In jeder Classe \((2)\) von Transformationen \(n^{\text{ter}}\) Ordnung giebt es eine und nur eine Substitution der Form:}
\[\omega'=\frac{A\omega+B}{D},\quad AD=n,\quad 0\leqq B<D, \tag{5}\]
\emph{in welcher die ganzen Zahlen \(A\), \(B\), \(D\) die in \((5)\) rechts angehängten Bedingungen erfüllen.} Es erscheint zweckmässig, die einzelne Classe durch die ihr angehörige Substitution (5) zu repräsentieren; zugleich wollen wir die so gemeinten Substitutionen kurz als \emph{arithmetische Repräsentanten} bezeichnen, weil sich dieselben nämlich vorzüglich für arithmetische Anwendungen der Transformation \(n^{\text{ter}}\) Ordnung als brauchbar erweisen.

Um die Anzahl der unterschiedenen Substitutionen (5) zu bestimmen, wird man \(D\) alle Teiler der Zahl \(n\) durchlaufen lassen, während für stehenden Wert \(D\) die Zahl \(B\) ein Restsystem modulo \(D\) beschreiben muss. \emph{Die Anzahl aller Classen von Transformationen \(n^{\text{ter}}\) Ordnung ist sonach gleich der Summe aller Teiler der Zahl \(n\), eine zahlentheoretische \NFolio{II}{46}Function von \(n\), die wir hinfort durch das Symbol \(\Phi(n)\) bezeichnen wollen.} Die Anzahl der in \Go{de-2-4-2-s1}{§ 1} aufgestellten Repräsentanten für Transformation \(n^{\text{ter}}\) Ordnung, die wir (wie schon in der Überschrift von \Go{de-2-4-2-s1}{§ 1} angedeutet) hinfort als \emph{die functionentheoretischen Repräsentanten} zu bezeichnen haben werden, war demgegenüber \(\psi(n)\); es ist das eine im allgemeinen von \(\Phi(n)\) verschiedene Zahl. Das nähere Verhältnis des einen zum anderen Repräsentantensystem haben wir demnach nun festzustellen.

\SecHead{\SecMark{2-4-2-s4}{§ 4. Beziehung zwischen den functionentheoretischen und den arithmetischen Repräsentanten. Erweiterung der Transformation nter Ordnung}}{§ 4.}{Beziehung zwischen den functionentheoretischen und den arithmetischen Repräsentanten. Erweiterung der Transformation \(n^{\text{ter}}\) Ordnung.}
Durch eine leichte Betrachtung folgert man, dass der grösste gemeinsame Teiler \(\tau\) der vier Coefficienten \(a\), \(b\), \(c\), \(d\) von (1) \Go{de-2-4-2-s3}{§ 3} zugleich für die vier Coefficienten aller Substitutionen (2) \Go{de-2-4-2-s3}{§ 3} den grössten gemeinsamen Teiler abgiebt: \emph{Dieser Teiler \(\tau\) ist also ein Attribut der ganzen Classe.}

Jetzt hatten die functionentheoretischen Repräsentanten, wenn wir dieselben gleich nicht-homogen schreiben wollen, die Gestalt:
\[\omega^{(\nu)}=n\cdot\frac{\alpha_\nu\omega+\beta_\nu}{\gamma_\nu\omega+\delta_\nu}, \tag{1}\]
wo die rechts angehängte Modulsubstitution ein Repräsentantensystem der oft genannten \(\Gamma_{\psi(n)}\) zu durchlaufen hat. Diese Substitution (1) subsumiert sich offenbar unter (1) \Go{de-2-4-2-s3}{§ 3}, und zwar haben wir des näheren \(\tau=1\). \emph{Jedem functionentheoretischen Repräsentanten entspricht sonach ein arithmetischer, dessen \(\tau\) gleich \(1\) ist.}

Sind umgekehrt \(A\), \(B\), \(D\) irgend drei den Bedingungen \(AD=n\), \(0\leqq B<D\) genügende positive Zahlen ohne gemeinsamen Teiler \(>1\), so können wir immer eine Modulsubstitution \(V\) ausfindig machen, die der Gleichung:
\[V\left(\frac{A\omega+B}{D}\right)=n\cdot V'(\omega) \tag{2}\]
genügt, unter \(V'\) wieder eine Modulsubstitution verstanden. Die linke Seite von (2) lautet nämlich ausführlich geschrieben:
\[V\left(\frac{A\omega+B}{D}\right)=\frac{\alpha A\omega+(\alpha B+\beta D)}{\gamma A\omega+(\gamma B+\delta D)}, \tag{3}\]
und also müssen wir zur Bestimmung von \(V\) die Congruenzen:
\[\alpha A\equiv 0,\quad \alpha B+\beta D\equiv 0, \Mod{n} \tag{4}\]
discutieren. Hierbei benenne man mit \(\sigma\) den grössten gemeinsamen Teiler von \(A\) und \(B\) und verstehe unter \(\zeta_0\), \(\varepsilon_0\) zwei der Gleichung
\NFolio{II}{47}\[\zeta\frac{A}{\sigma}-\varepsilon\frac{B}{\sigma}=1 \tag{5}\]
genügende ganze Zahlen; die allgemeinste Lösung von (5) ist dann:
\[\zeta=\zeta_0+\eta\frac{B}{\sigma},\quad \varepsilon=\varepsilon_0+\eta\frac{A}{\sigma},\]
wo die ganze Zahl \(\eta\) willkürlich bleibt. Inzwischen denken wir doch \(\eta\) so bestimmt, dass \(\varepsilon\) prim gegen \(\sigma\) ist. Dies hat keine Schwierigkeit: Erstlich ist nämlich \(\varepsilon\) als Lösung von (5) prim gegen alle die Primteiler von \(\sigma\), die \(\frac{A}{\sigma}\) teilen. Spalten wir diese von \(\sigma\) ab, so bleibe \(\sigma_0\), welch' letztere Zahl nun gegen \(\frac{A}{\sigma}\) prim ist. Eben deshalb können wir jetzt \(\eta\) so bestimmen, dass \(\varepsilon\) relativ prim gegen \(\sigma_0\) und also gegen \(\sigma\) wird. Man setze nun einfach:
\[\alpha=\varepsilon D,\quad \beta=\sigma=\zeta A-\varepsilon B,\]
womit zwei relative Primzahlen gewonnen sind, die (4) befriedigen. Ein zugehöriges Zahlenpaar \(\gamma\), \(\delta\) wählen wir willkürlich und haben dadurch \(V\) bestimmt. Unter Einführung der neuen Bezeichnungen
\[\varepsilon=\alpha',\quad \zeta=\beta',\quad \gamma A=\gamma',\quad \gamma B+\delta D=\delta'\]
haben wir vier ganze Zahlen \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) der Determinante
\[\alpha'\delta'-\beta'\gamma'=\varepsilon D\delta-(\zeta A-\varepsilon B)\gamma=\alpha\delta-\beta\gamma=1\]
gewonnen; sie liefern uns ersichtlich die Coefficienten der (2) befriedigenden Substitution \(V'\). \emph{Jedem arithmetischen Repräsentanten vom Teiler \(\tau=1\) ist sonach ein functionentheoretischer Repräsentant zugeordnet.}

Haben wir nunmehr eine Transformation (5) \Go{de-2-4-2-s3}{§ 3} vom Teiler \(\tau>1\), so erhalten wir durch Fortheben desselben eine solche der Determinante \(\frac{n}{\tau^2}\), auf welche direct die soeben durchgeführte Betrachtung passt, insofern ihre drei Coefficienten einen gemeinsamen Teiler \(>1\) nicht aufweisen. Wir sprechen demnach sogleich den Hauptsatz aus: \emph{Unter den \(\Phi(n)\) Classen des vorigen Paragraphen sind stets und nur diejenigen von gleichem \(\tau\) in unserem Sinne mit einander gleichberechtigt; die Zahl der Classen für das einzelne \(\tau\) ist \(\psi\left(\frac{n}{\tau^2}\right)\), und wir erhalten demnach die zahlentheoretische Relation:}
\[\Phi(n)=\sum_{\tau}\psi\left(\frac{n}{\tau^2}\right), \tag{6}\]
\emph{summiert über alle quadratischen Teiler \(\tau^2\) von \(n\).} Formel (6) bietet eine gewisse Analogie zur Gleichung (3) \Go{de-f-II-10}{p. 10} dar, und in der That knüpfen sich an (6) ähnliche Bemerkungen wie damals an (3) \Go{de-f-II-10}{p. 10}. \NFolio{II}{48}Die Transformation im Sinne des vorigen Paragraphen werden wir als \emph{erweiterte Transformation \(n^{\text{ter}}\) Ordnung} bezeichnen und demgegenüber diejenige des \Go{de-2-4-2-s1}{§ 1} als \emph{eigentliche.} Jene besteht offenbar aus dem Inbegriff aller eigentlichen Transformationen der Ordnungen \(\frac{n}{\tau^2}\). So oft \(n\) quadratische Teiler nicht aufweist, ist \(\Phi(n)=\psi(n)\); dies ist insbesondere für Primzahlen \(n\) der Fall, wo man die beiderlei Repräsentantensysteme aufs leichteste in einander überführt. Natürlich kommt bei rein quadratischen \(n\) für die erweiterte Transformation auch diejenige der \emph{ersten} Ordnung mit in Betracht.~---

Als eine abgekürzte Bezeichnung für unsere beiden Arten von Repräsentanten verabreden wir diese:
\[R_i(\omega)=\frac{A_i\omega+B_i}{D_i},\quad R_i'(\omega)=n\frac{\alpha_i\omega+\beta_i}{\gamma_i\omega+\delta_i}, \tag{7}\]
wo \(i\) für eigentliche Transformation die Zahlen \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  \psi-1\) durchläuft, dagegen als Index von \(R\) bei erweiterter Transformation die Zahlreihe \(0,\penalty300  1,\penalty300  \ldots,\penalty300  \Phi(n)-1\). In einem und nur einem Falle stimmen beide Repräsentanten (7) mit einander überein, offenbar für \(A_i=n\), \(B_i=0\), \(D_i=1\); wir denken uns diesen Repräsentanten als ersten \(R_0'=R_0\) in den Reihen (7) angeordnet.

Von \Go{de-2-4-2-s1}{§ 1} her wissen wir, dass die \(\psi(n)\) Repräsentanten (7) der eigentlichen Transformation \(n^{\text{ter}}\) Ordnung den \(\psi(n)\) gleichberechtigten Untergruppen \(\Gamma_\psi^{(i)}\) eindeutig zugeordnet sind, insofern durch Ausübung einer Substitution \(v^{(i)}\) der \(\Gamma_\psi^{(i)}\) auf das in \(R_i'(\omega)\) bez. \(R_i(\omega)\) enthaltene Argument \(\omega\) nur eine andere Transformation derselben Classe gewonnen wird:
\[R_i'(v^{(i)}(\omega))=V(R_i'(\omega)). \tag{8}\]
Man wird es aber sofort als den wesentlichen Unterschied zwischen \(R\) und \(R'\) ansehen, dass bei Auswahl der \(R'\) Bezug genommen ist auf eine besondere unter jenen Untergruppen \(\Gamma_\psi\) (auf diejenige nämlich, welche der Classe \(R_0=R_0'\) zugewiesen ist), während bei \(R_i\) eine derartige Rücksichtnahme nicht vorliegt. Indem wir also vorhin \(\psi(n)\) Modulsubstitutionen \(V_i\) mit der Bedingung \(V_iR_i=R_i'\) als existierend nachwiesen, wird durch Anhängung dieser \(V_i\) dem Repräsentantensystem \(R_i\) eine besondere Beziehung zur \(\Gamma_\psi^{(0)}\) aufgedrückt. Ebenso könnten wir aber auch jede der \((\psi-1)\) anderen \(\Gamma_\psi\) berücksichtigen und solcherweise z. B. \(\psi(n)\) Substitutionen \(V_i'\) ausfindig machen, so dass sich das Repräsentantensystem:
\[V_i'R_i(\omega)=R_i''(\omega)=\frac{1}{n}\frac{\alpha_i'\omega+\beta_i'}{\gamma_i'\omega+\delta_i'} \tag{9}\] \NFolio{II}{49}zur \(\Gamma_\psi'=T^{-1}\Gamma_\psi^{(0)}T\) ebenso verhielte, wie die \(R_i'\) zur \(\Gamma_\psi^{(0)}\). Was aber den bevorzugten Gebrauch der \(\Gamma_\psi^{(0)}\) als besonders vorteilhaft erscheinen lässt, ist letzten Endes nichts anderes als der Umstand, dass \(\Gamma_\psi^{(0)}\) die Substitution \(S\) enthält, und dass dementsprechend die zur \(\Gamma_\psi^{(0)}\) gehörenden Modulfunctionen Entwicklungen nach \emph{ganzen} Potenzen von \(r\) zulassen müssen.

\SecHead{\SecMark{2-4-2-s5}{§ 5. Verzweigung und Geschlecht des Transformationspolygons nter Ordnung}}{§ 5.}{Verzweigung und Geschlecht des Transformationspolygons \(n^{\text{ter}}\) Ordnung.}
Einen ersten Gebrauch des arithmetischen Repräsentantensystems machen wir bei der Bestimmung der Verzweigung und des Geschlechts der Transformationsfläche \(n^{\text{ter}}\) Ordnung \(F_{\psi(n)}\)\Fn{So werden wir offenbar kurz das zur geschlossenen Fläche zusammengelegte Transformationspolygon \(n^{\text{ter}}\) Ordnung nennen dürfen.}. Sei
\[V_0=1,\quad V_1, \ldots,\quad V_{\psi-1}\]
ein Repräsentantensystem der \(\Gamma_\psi\), so besteht das Polygon \(F_\psi\) aus den \(\psi\) Doppeldreiecken \(1,\penalty300  V_1,\penalty300  \ldots,\penalty300  V_{\psi-1}\), und wir haben:
\[V_i'R_i(\omega)=nV_i(\omega), \tag{1}\]
wo natürlich auch die \(V_i'\) andere als die in (9) \Go{de-2-4-2-s4}{§ 4} gemeinten Substitutionen sind.

Jetzt fixiere man auf der geschlossenen \(F_\psi\) einen der Eckpunkte \(a\); derselbe sei im Polygon \(F_\psi\) der mit \(\omega=i\) äquivalente Punkt des Doppeldreiecks \(V_i\), welch' letzteres die in Rede stehende Ecke noch mit dem andern Dreieck \(V_iT\) gemeinsam hat. Wir bemerken sofort: Punkt \(a\) ist auf der geschlossenen \(F_\psi\) dann und nur dann von zwei Elementardreiecken umlagert, wenn die beiden Transformationen:
\[V_i'R_iT(\omega)=nV_iT(\omega),\quad V_i'R_i(\omega)=nV_i(\omega) \tag{2}\]
in dieselbe Classe gehören, wenn sich also eine der Bedingung
\[VR_iT(\omega)=R_i(\omega) \tag{3}\]
genügende Modulsubstitution \(V\) finden lässt. Existiert ein solches \(V\) nicht, so ist \(a\) von vier Elementardreiecken umlagert.

Für die Discussion von (3) schreiben wir diese Gleichung explicite:
\[V\left(\frac{B\omega-A}{D\omega}\right)=\frac{A\omega+B}{D} \tag{4}\]
und haben durch Identificierung derselben mit (2) \Go{de-f-II-45}{p. 45} von dorther sofort alle Mittel, um die Betrachtung zu Ende zu führen. Wie man an jener Stelle nachsehen wolle, muss \(A\) grösster gemeinsamer Teiler \NFolio{II}{50}von \(B\) und \(D\) sein; da wir aber mit eigentlicher Transformation zu thun haben, so folgt daraus \(A=1\), \(D=n\) und \(B\) prim gegen \(n\). Als dritten und vierten Coefficienten der Substitution \(V\) haben wir weiter nach (3) \Go{de-2-4-2-s3}{§ 3}:
\[\gamma=-n,\quad \delta=B\]
und müssen also \(\alpha\) und \(\beta\) aus
\[\alpha B+\beta n=1 \tag{5}\]
bestimmen, worauf Gleichung (4) in der Gestalt erscheint:
\[\frac{\omega-\alpha}{n}=\frac{\omega+B}{n}.\]
Es folgt weiter \(\alpha=-B\), womit Gleichung (5) zur Congruenz:
\[B^2\equiv -1, \Mod{n} \tag{6}\]
Anlass giebt. So oft andrerseits diese Congruenz erfüllt ist, haben wir in:
\[V(\omega)=\frac{B\omega-\frac{B^2+1}{n}}{n\omega-B}\]
die gesuchte Modulsubstitution \(V\) und gewinnen so unmittelbar das Resultat: \emph{Ist \(\varepsilon_1\) die Anzahl incongruenter Lösungen der Congruenz \((6)\), so giebt es auf der geschlossenen \(F_\psi\) im ganzen \(\varepsilon_1\) Punkte \(a\), die je nur von zwei Elementardreiecken umlagert sind; die übrigen \(\frac{1}{2}(\psi-\varepsilon_1)\) Punkte \(a\) sind von je vier Dreiecken umringt.}

Ein einzelner Punkt \(b\) der \(F_\psi\) sei jetzt ferner im Polygon die mit \(\omega=\varrho\) äquivalente Ecke von \(V_i\); \(b\) wird stets und nur dann von nur zwei Elementardreiecken umlagert sein, wenn es eine Modulsubstitution \(V\) giebt, die der Bedingung \(VR_iU(\omega)=R_i(\omega)\) oder explicite
\[V\left(\frac{(A-B)\omega+A}{-D\omega}\right)=\frac{A\omega+B}{D} \tag{7}\]
genügt. Jetzt ist \(A\) grösster Teiler von \((A-B)\) und \(D\), und also ist wiederum \(A=1\), \(D=n\), \(\gamma=n\), \(\delta=1-B\), während für \(\alpha\), \(\beta\)
\[\alpha(1-B)-\beta n=1 \tag{8}\]
gilt. Indem wir (7) herstellen, soweit diese Gleichung bislang bestimmt ist, findet sich wieder \(\alpha=B\), worauf (8) die Congruenz
\[B^2-B+1\equiv 0, \Mod{n} \tag{9}\]
liefert. Andrerseits, so oft diese Congruenz erfüllt ist, haben wir in:
\[V(\omega)=\frac{B\omega+\frac{B^2-B+1}{-n}}{n\omega+(1-B)}\] \NFolio{II}{51}auch wirklich die gesuchte Substitution gefunden. \emph{Ist also \(\varepsilon_0\) die Anzahl incongruenter Lösungen von \((9)\), so sind \(\varepsilon_0\) Punkte \(b\) der \(F_\psi\) von je zwei Elementardreiecken umlagert; die zurückbleibenden \(\frac{1}{3}(\psi-\varepsilon_0)\) Punkte \(b\) sind von je sechs Dreiecken umlagert.}

Rage endlich das Doppeldreieck \(V_i\) mit seiner dritten Ecke an den Punkt \(c\) heran, der auf der \(F_\psi\) insgesamt von \(2\nu\) Elementardreiecken umlagert sei. Da \(\Gamma_\psi\) eine Untergruppe \(n^{\text{ter}}\) Classe ist, so ist \(\nu\) sicher ein Teiler von \(n\). Um aber genaueres über \(\nu\) zu erfahren, müssen wir \(VR_iS^\nu(\omega)=R_i(\omega)\) oder explicite
\[V\left(\frac{A\omega+\nu A+B}{D}\right)=\frac{A\omega+B}{D} \tag{10}\]
ansetzen, und es ist jetzt \(\nu\) die kleinste positive Zahl, für welche sich in (10) eine zugehörige Modulsubstitution \(V\) finden lässt. Hier erhalten wir nach den Regeln des \Go{de-2-4-2-s3}{§ 3} ohne weiteres \(\alpha=\delta=1\), \(\gamma=0\), \(\nu A+\beta D=0\); ist also \(t\) der grösste gemeinsame Teiler von \(A\) und \(D\), so ist offenbar \(\nu=\frac{D}{t}\). Um aber für stehenden Wert \(D\) alle zugehörigen \(R_i(\omega)\) zu erhalten, müssen wir \(B\) bekanntlich prim gegen \(t\) und übrigens im Intervall \(0\leqq B<D\) wählen. Man zählt sofort ab, dass es \(\frac{D}{t}\varphi(t)\) verschiedene \(B\) dieser Art giebt, was nebenher die Relation:
\[\psi(n)=\sum_{D}\frac{D}{t}\varphi(t) \tag{11}\]
zur Folge hat. \emph{Die \(\frac{D}{t}\varphi(t)\) Doppeldreiecke, welche für den Einzelwert \(D\) eintreten, werden sich auf der geschlossenen \(F_\psi\) zu \(\varphi(t)\) Kränzen von je \(\frac{D}{t}\) Doppeldreiecken anordnen und solcherweise \(\varphi(t)\) Punkte \(c\) der geschlossenen Fläche umringen.}

Die Bestimmung des Geschlechts \(p\) unserer Fläche \(F_\psi\) kann jetzt auf Grund von I \Go{de-f-I-340}{p. 340} Formel (2) ohne weiteres geschehen. Wir erhalten:
\[p=-\psi+1+\frac{1}{4}(\psi-\varepsilon_1)+\frac{1}{3}(\psi-\varepsilon_0)+\frac{1}{2}\sum_{D}\varphi(t)\left(\frac{D}{t}-1\right),\]
\emph{was sich mit Hülfe von \((11)\) zu folgender Schlussformel zusammenzieht:}
\[p=1+\frac{1}{12}\psi-\frac{1}{3}\varepsilon_0-\frac{1}{4}\varepsilon_1-\frac{1}{2}\sum_{D}\varphi(t).\FnM \tag{12}\]\FnT{Diese Formel ist zuerst von Hrn. \Name{Gierster} aufgestellt worden; vgl. dessen „\emph{Notiz über Modulargleichungen bei zusammengesetztem Transformationsgrad}“, Math. Ann. Bd. 14 (1879).}

\NFolio{II}{52}Bei Primzahlen \(n=q>3\) haben wir für \(D\) nur die beiden Werte \(D=1, q\), und beide Male ist \(\varphi(t)=1\); überdies finden wir durch elementare zahlentheoretische Regeln:
\[\psi=q+1,\quad \varepsilon_1=1+\left(\frac{-1}{q}\right),\quad \varepsilon_0=1+\left(\frac{q}{3}\right),\]
wo in die beiden letzten Formeln rechter Hand das in der Theorie der quadratischen Reste gebräuchliche \Name{Legendre}'sche Zeichen aufgenommen ist. Formel (12) giebt demnach als \emph{Geschlecht des Transformationspolygons von Primzahlordnung \(q\):}
\[p=-\frac{1}{2}+\frac{1}{12}q-\frac{1}{3}\left(\frac{q}{3}\right)-\frac{1}{4}\left(\frac{-1}{q}\right). \tag{13}\]

Die nähere Berechnung zeigt, dass die einzigen Primzahlordnungen, welche für \(\Gamma_\psi\) ein Geschlecht \(p=0\) ergeben,
\[q=2, 3, 5, 7, 13 \tag{14}\]
sind; dem Falle \(q=11\) kommt das Geschlecht \(p=1\) zu. Des weiteren haben unter den zusammengesetzten Ordnungen \(n\) nur
\[n=4, 6, 8, 9, 10, 12, 16, 18, 25 \tag{15}\]
das Geschlecht \(p=0\)\Fn{Cf. die bis \(n=61\) gehende Tabelle, welche Hr. \Name{Kiepert} in seiner am Anfang des Kapitels genannten Arbeit in Bd. 32 der Math. Ann. aufgestellt hat.}.

\SecHead{\SecMark{2-4-2-s6}{§ 6. Functionentheoretische Betrachtung der Transformation. Die Transformationsgleichungen}}{§ 6.}{Functionentheoretische Betrachtung der Transformation. Die Transformationsgleichungen.}
Für die functionentheoretische Besprechung der (eigentlichen) Transformation \(n^{\text{ter}}\) Ordnung haben wir unmittelbar an die Erörterungen des \Go{de-2-4-2-s1}{§ 1} anzuknüpfen und verstehen also unter \(F(\omega_1, \omega_2)\) eine algebraische Modulform erster Stufe, die aber auch von nullter Dimension sein darf. Dass dann auch \(F\left(\omega_1, \frac{\omega_2}{n}\right)\) als ein zur \(\Gamma_\psi\) gehörender Modul \(n^{\text{ter}}\) Stufe \emph{algebraisch} ist, dürfte aus den doppelt geteilten Polygonen des \Go{de-2-4-2-s2}{§ 2} sofort evident werden. Unsere Schlussweisen aus Bd. I sind hiermit ohne weiteres anwendbar und liefern uns das Resultat: \emph{Der transformierte Modul \(F\left(\omega_1, \frac{\omega_2}{n}\right)\) ist Wurzel einer irreducibelen algebraischen Gleichung \(\psi^{\text{ten}}\) Grades:}
\[x^\psi+R_1(g_2, g_3)x^{\psi-1}+R_2(g_2, g_3)x^{\psi-2}+\cdots+R_\psi(g_2, g_3)=0, \tag{1}\]
\emph{deren Coefficienten rationale Functionen von \(g_2\), \(g_3\) sind.} Wir wollen eine solche Gleichung kurz als \emph{eine zur Ordnung \(n\) gehörende Transformationsgleichung} benennen und werden zwischen \emph{formen-} und \emph{functionentheoretischen} \NFolio{II}{53}Transformationsgleichungen unterscheiden. Im letzteren Falle werden wir an Stelle von (1) auch
\[x^\psi+R_1(J)x^{\psi-1}+\cdots+R_\psi(J)=0 \tag{2}\]
schreiben können. In diesem unmittelbaren Schluss auf die Existenz der Gleichungen (1) und (2) hat man wieder einen Erfolg unserer in I entwickelten algebraischen Principien zu erkennen. Im Gegensatz dazu führte man sonst die Transformationsgleichungen mittelbarer Weise als Resolventen der Teilungsgleichungen ein, vermöge eines Gedankengangs, den wir schon wiederholt, und zwar zuletzt am Schlusse von \Go{de-2-4-2-s1}{§ 1} des vorliegenden Kapitels erwähnten. Die Existenz der Teilungsgleichungen ihrerseits erschloss man, wie wir schon anführten, auf Grund des Additionstheorems der doppeltperiodischen Functionen.

\emph{Nach \((12)\) § \(1\) haben die zur \(n^{\text{ten}}\) Ordnung gehörenden Transformationsgleichungen eine Monodromiegruppe der Ordnung:}
\[\frac{\mu(n)}{2^{\varkappa+\sigma-1}}=\frac{n\varphi(n)\psi(n)}{2^{\varkappa+\sigma}}, \tag{3}\]
\emph{\(\varkappa\) und \(\sigma\) in der damaligen Bedeutung gebraucht.} Umgekehrt ausgesprochen sind also jene Transformationsgleichungen Resolventen eines \Name{Galois}'schen Problems \(n^{\text{ter}}\) Stufe von dem in (3) angegebenen Grade. Hier haben wir aber immer und nur dann den Grad des zur Stufe \(n\) gehörenden \Name{Galois}'schen Hauptproblems (desjenigen, welches der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe entspricht), wenn \(n=2\) oder 4 oder gleich einer Primzahlpotenz oder endlich dem Doppelten einer solchen ist.

Hat \(n\) quadratische Teiler, so können wir in der bereits erläuterten Weise Erweiterung der Transformation \(n^{\text{ter}}\) Ordnung eintreten lassen, indem wir die eigentlichen Transformationen aller Ordnungen \(\frac{n}{\tau^2}\) zusammenfassen. Wenn wir dann für eine und dieselbe Form \(F(\omega_1, \omega_2)\) alle bezüglichen irreducibelen Transformationsgleichungen bilden und das Product ihrer linken Seiten mit Null identisch setzen, so entspringt \emph{eine zur Ordnung \(n\) gehörende reducibele Transformationsgleichung.} Der Grad derselben ist gleich \(\Phi(n)\), der Teilersumme von \(n\).

Nach diesen allgemeinen Erörterungen haben wir diejenigen besonderen Folgerungen zu betrachten, welche mit einer besonderen Auswahl des zu transformierenden Moduls gegeben sind. Nehmen wir erstlich \(F\) als \emph{ganze} algebraische Modulform erster Stufe\Fn{d. i. eine \emph{ganze} rationale Function von \(g_2\), \(g_3\).}, wobei wir als einfachste Beispiele \(g_2\), \(g_3\) und \(\Delta\) haben. Da alsdann das ursprüngliche und also auch das transformierte \(F\) im Innern der Halbebene \NFolio{II}{54}nirgends unendlich wird, überdies aber die Reihenentwicklung für \(F\) bei \(\omega=i\infty\) nur \emph{positive} Exponenten von \(r\) aufweist (was dann unter Gebrauch der arithmetischen Repräsentanten auch für die transformierten \(F\) erkannt wird), so findet hier die schon einmal (\Go{de-f-II-13}{p. 13} u. f.) gegebene Überlegung Schritt für Schritt wieder Verwendung, und wir finden den Satz: \emph{Ist \(F\) eine \Sp{ganze} Modulform erster Stufe, so genügt das transformierte \(F\) einer irreducibelen Gleichung \(\psi^{\text{ten}}\) Grades:}
\[x^\psi+G_1(g_2, g_3)x^{\psi-1}+\cdots+G_\psi(g_2, g_3)=0, \tag{4}\]
\emph{deren Coefficienten \Sp{ganze} rationale Functionen von \(g_2\), \(g_3\) sind.} --- \emph{Ganze} Modulformen der ersten Stufe geben also transformiert \emph{ganze} Modulformen \(n^{\text{ter}}\) Stufe.

Bei der expliciten Aufstellung einer Gleichung (4) kommt natürlich wieder der formentheoretische Ansatz in Betracht, der uns bereits in I (\Go{de-f-I-756}{p. 756}) und im voraufgehenden Kapitel bei den Teilwerten von \(\wp\), \(\wp'\) wesentliche Dienste leistete. So haben wir z. B. für \(F=g_2\) an Stelle von (4) bis auf numerische Bestandteile:
\[x^\psi+ag_2x^{\psi-1}+bg_2^2x^{\psi-2}+(cg_2^3+dg_3^2)x^{\psi-3}+\cdots=0, \tag{5}\]
oder für \(F=\Delta\):
\[x^\psi+(ag_2^3+bg_3^2)x^{\psi-1}+(cg_2^6+dg_2^3g_3^2+eg_3^2)x^{\psi-2}+\cdots=0.\text{\Sic{k159}} \tag{6}\]
Die numerischen Coefficienten \(a\), \(b\), \(c\ldots\) sind hier stets \emph{rationale} Zahlen, die man nach den bereits oben (\Go{de-f-II-15}{p. 15}) bei den Teilungsgleichungen aus einander gesetzten Methoden finden kann\Fn{Transformationsgleichungen für \(g_2\), \(g_3\) hat auf Veranlassung von \Name{Weierstrass} zuerst Hr. \Name{Felix Müller} in seiner Dissertation „\emph{De transformatione functionum ellipticarum}“, Berlin (1867), aufgestellt. Vergl. auch \Name{Brioschi} in den Comptes Rendus Bd. 79 (1874): „\emph{Sur une formule de transformation des fonctions elliptiques}“.}.

\SecHead{\SecMark{2-4-2-s7}{§ 7. Fortsetzung: Die Transformationsgleichungen für J(ω). Begriff der Modulargleichung}}{§ 7.}{Fortsetzung: Die Transformationsgleichungen für \(J(\omega)\). Begriff der Modulargleichung.}
Unter den functionentheoretischen Transformationsgleichungen werden vor allem diejenigen für \(J(\omega)\) interessieren. Schreiben wir aber \(J'=J(n\omega)\), so wird \(J'\), sowie sämtliche mit \(J'\) gleichberechtigte Moduln, im Innern der Halbebene allenthalben endlich sein. Für diesen Fall werden demgemäss die Coefficienten der Transformationsgleichung durchgehends \emph{ganze} rationale Functionen von \(J\):
\[J'^\psi+G_1(J)\cdot J'^{\psi-1}+\cdots+G_\psi(J)=0, \tag{1}\]
eine Gleichung, deren linke Seite wir durch \(f(J', J)\) bezeichnen wollen. Der Grad der ganzen Functionen \(G(J)\) bleibt zunächst unbekannt; nur \NFolio{II}{55}werden wir sogleich sehen, dass kein \(G\) den \(\psi^{\text{ten}}\) Grad überschreiten kann. Um (1) explicite zu gewinnen, könnte man demnach etwa alle \(G\) als ganze Functionen \(\psi^{\text{ten}}\) Grades mit unbestimmten Coefficienten anschreiben und letztere nach einer der wiederholt genannten Methoden bestimmen. Man würde sich dabei z. B. aus I \Go{de-f-I-154}{p. 154} (2) eine Potenzentwicklung nach \(r\) für \(J(\omega)\) verschaffen, von der man eine Anzahl Anfangsglieder wirklich berechnet haben müsste. Daraus würde man eine entsprechende Entwicklung für \(J'=J(n\omega)\) unmittelbar abschreiben und vermöge beider Entwicklungen die linke Seite von (1) selbst in eine Reihe nach ansteigenden Potenzen von \(r\) umwandeln. Die Coefficienten der letzteren, die aus wohlbekanntem Grunde alle mit Null identisch sein müssen, sind aber lineare Functionen der in (1) als unbestimmt angesetzten Grössen, für deren Bestimmung solcherweise eine hinreichende Anzahl linearer Gleichungen sich ergiebt. Dass aber in der That ein und nur ein Lösungssystem hierbei eintritt, entnimmt man leicht aus der Existenz und Irreducibilität der Gleichung (1). Übrigens erhalten wir aus der Natur der Reihenentwicklung für \(J\) hier wieder die Erkenntnis, dass die numerischen Coefficienten der Gleichung (1) durchgängig \emph{reelle rationale} Zahlen sind\Fn{Eingehender handelt von den zahlentheoretischen Eigenschaften der Coefficienten der Gleichung (1) die Note von Hrn. \Name{Pick} „\emph{Zur Lehre von den Modulargleichungen der elliptischen Functionen}“, Berichte der Wiener Akademie Bd. 91 p. 138 (1885).}. Da sich aber die beschriebene Methode bei wirklicher Durchführung äusserst umständlich gestaltet, auch wenn man die uns bekannte Verzweigung von \(J'\) als Function von \(J\) berücksichtigt, so sehen wir von der Durchrechnung eines Beispiels ganz ab\Fn{Die für \(n=3\) eintretende Gleichung vierten Grades ist von \Name{Stephen Smith} berechnet und hat die Gestalt: \[\begin{aligned} & x(x+2^7.3.5^3)^3+y(y+2^7.3.5^3)^3 \\ & -2^{16}x^3y^3+2^{11}.3^2.31x^2y^2(x+y)-2^2.3^3.9907xy(x^2+y^2) \\ & +2.3^4.13.193.6367x^2y^2+2^8.3^5.5^3.4471xy(x+y)-2^{15}.5^6.22973xy=0, \end{aligned}\] wo \(x=\frac{27}{4}J\), \(y=\frac{27}{4}J'\) genommen ist; vgl. Proceedings of the London Mathematical Society 1878, p. 242 und 1879, p. 87.}.

Das Transformationspolygon wird durch die Spiegelung \(A\) in sich transformiert, und da hierbei sowohl \(J(\omega)\) wie \(J(n\omega)\) in ihre conjugiert complexen Werte übergeführt werden, so müssen die numerischen Coefficienten in (1) durchgehends reell sein. Während wir aber letzteren Umstand soeben bereits auf anderem Wege erkannten, ist es nun besonders wichtig, die Existenz der Transformation \(W\) [cf. (4) \NFolio{II}{56}\Go{de-f-II-42}{p. 42}] des Polygons \(F_\psi\) in sich für die weitere Untersuchung von (1) zu verwerten. Üben wir nämlich in \(f(J', J)=0\) oder, ausführlich geschrieben, in \(f(J(n\omega), J(\omega))=0\) auf \(\omega\) die Operation der Periode zwei \(W(\omega)=\frac{-1}{n\omega}\) aus, so kommt, da \(J\) gegenüber \(T\) invariant ist,
\[f(J(\omega), J(n\omega))=0,\text{ d. i. }f(J, J')=0;\]
\emph{es ist demgemäss \(J'\) dieselbe algebraische Function von \(J\), wie umgekehrt \(J\) von \(J'\).} Wir benutzen nun aber weiter den Umstand, dass die linke Seite von (1) eine irreducibele ganze Function von \(J\), \(J'\) ist. Daraus ist erstlich zu schliessen, dass die linke Seite \(f(J', J)\) der Gleichung (1) bei Vertauschung ihrer beiden Argumente bis auf einen constanten Factor \(\varkappa\) in sich selbst übergehen muss, d. h. dass die Relation identisch besteht:
\[f(J, J')=\varkappa f(J', J).\]
Indem wir in dieser, für willkürliche \(J\), \(J'\) geltenden, Gleichung die Bezeichnungen \(J\), \(J'\) der Variabeln vertauschen, folgt
\[f(J', J)=\varkappa f(J, J'),\]
und also ist \(\varkappa=\pm 1\), so dass wir nur noch zwischen den beiden Gleichungen: \(f(J, J')=\pm f(J', J)\) zu entscheiden haben. Wäre aber hier das untere Zeichen das richtige, so wäre in
\[f(J, J')-f(J', J)=-2f(J', J)\]
die rechte und also auch die linke Seite irreducibel, entgegen der offenbar zutreffenden Thatsache, dass die linke Seite den Factor \((J'-J)\) besitzt. Notwendig ist demnach \(f(J, J')=f(J', J)\) für unabhängig gedachte \(J\), \(J'\), und wir haben das Resultat: \emph{Die linke Seite der Transformationsgleichung \(\psi(n)^{\text{ten}}\) Grades für \(J\) ist eine irreducibele symmetrische ganze Function von \(J\) und \(J'\).}

Der besonders charakteristische Zug, welcher mit der Betrachtung der Modulfunction \(J\) hier eingetreten ist, dürfte wohl der sein, dass der transformierte Modul \emph{allein an seinen ursprünglichen Wert} durch eine algebraische Relation \(\psi(n)^{\text{ten}}\) Grades gebunden ist. Indem hierdurch unter den bislang betrachteten Transformationsgleichungen diejenige für \(J\) besonders ausgezeichnet ist\Fn{Man sehe z. B. die unter (5) und (6) \Go{de-2-4-2-s6}{§ 6} angegebenen Gleichungen, deren Coefficienten immer zugleich aus \(g_2\) und \(g_3\) zusammengesetzt sind.}, wollen wir für sie noch eine specielle Benennung einführen, und wir folgen hierbei einem alten Brauche, wenn wir sie als eine \emph{Modulargleichung} bezeichnen. Als bestimmenden Charakter einer Modulargleichung unter allen sonst aufstellbaren Transformationsgleichungen aber sehen wir an, \emph{dass sie eine} \NFolio{II}{57}\emph{irreducibele Relation \(\psi^{\text{ten}}\) Grades zwischen dem ursprünglichen und transformierten Werte einer Modulfunction sei, dass ihre linke Seite Vertauschbarkeit des ursprünglichen und transformierten Moduls oder, kurz gesagt, ihrer beiden Argumente zulasse, dass endlich die Monodromiegruppe der Modulargleichung die in \((12)\) p. \(40\) gegebene Ordnung aufweise}\Fn{Cf. \Name{Klein}, Mathem. Annalen Bd. 17 p. 67 (1879).}. In der That treffen diese Eigenschaften bei den Transformationsgleichungen höherer Stufe zu, welche \Name{Jacobi} und Andere ihrer Zeit als Modulargleichungen bezeichnet haben.

Aufs leichteste unterrichtet man sich über den Umfang aller bei der ersten Stufe eintretenden Modulargleichungen. Jede Modulfunction erster Stufe \(F(\omega)\) ist mit ihrer transformierten \(F'(\omega)=F(n\omega)\) durch eine irreducibele algebraische Relation verbunden; denn beide sind Moduln der \(\Gamma_\psi\). Ist aber \(F\) im Ausgangsdreieck \(m\)-wertig, so ist leicht ersichtlich der Grad dieser Relation \(m\psi(n)\). Daher das Resultat: \emph{Nur für die \Sp{Hauptmoduln} erster Stufe existieren Modulargleichungen, für diese aber stets;} in der That sind sie ja alle lineare Functionen von \(J\).

Die Modulargleichungen für \(J\) sind wiederholt Gegenstand der Untersuchung gewesen. Unter den wichtigsten bezüglichen Arbeiten haben wir an erster Stelle wieder Hrn. \Name{Dedekind}'s oft genanntes Schreiben an Borchardt\Fn{Crelle's Journal Bd. 83 (1877).} zu nennen, in welchem die in Rede stehenden Gleichungen als Valenzgleichungen eingeführt werden. Die am Eingang des Kapitels ausführlich genannten Untersuchungen von Hrn. \Name{Klein}\Fn{Mathem. Annalen Bd. 14 (1878).} betreffen zumal die unter (14) \Go{de-f-II-52}{p. 52} zusammengestellten Primzahlfälle des Geschlechtes \(p=0\); man konnte für dieselben auf indirectem Wege explicite Formeln herstellen, wie wir sogleich sehen werden. Mit Hülfe der von Hrn. Klein eingeführten Principien hat alsdann Hr. \Name{Gierster}\Fn{Vergl. das Citat \Go{de-f-II-51}{p. 51}.} die zusammengesetzten Ordnungen \(n\) des Geschlechtes \(p=0\) erledigt (cf. (15) \Go{de-f-II-52}{p. 52}). Es schliessen sich hier auch die Untersuchungen von Hrn. \Name{Kiepert} an, die zu Anfang des Kapitels genannt wurden; dieselben konnten dank der Aufnahme weiterer Hülfsmittel, namentlich der Teilwerte von \(\wp\) und \(\sigma\) (die zur Herstellung möglichst einfacher, zum Transformationspolygon gehöriger Moduln benutzt werden) weit über die Anfangsfälle \(p=0\) ausgedehnt werden. Einige von den hiermit erwähnten Untersuchungen werden wir weiterhin noch ausführlicher kennen lernen. Endlich haben wir \NFolio{II}{58}noch der beiden hierher gehörigen Arbeiten von Hrn. \Name{Weber}\Fn{\emph{Zur Theorie der elliptischen Functionen,} Acta mathem. Bd. 6 und 10\Sic{k160} (1885 und 89). Die von Hrn. \Name{Weber} benutzte Bezeichnungsweise \(j(\omega)\) hat die Bedeutung \(j(\omega)=12^3J(\omega)\); der Gebrauch der Bezeichnung \(j\) hat für arithmetische Betrachtungen, die sich an die Modulargleichungen anschliessen, wichtige Vorteile im Gefolge, insofern die Reihenentwicklung von \(j\) nach Potenzen von \(r\) nur ganzzahlige Coefficienten aufweist. Vgl. auch \Name{Pick} in den Math. Annalen Bd. 25 und 26 (1885).} zu gedenken, in denen die Modulargleichungen von \(J\) zu Untersuchungen arithmetischen Charakters verwertet werden; wir kommen auf die letzteren Gegenstände weiter unten zurück. --- Zumeist ist in all' diesen Arbeiten die wirkliche Herstellung der Modulargleichungen oder eines Aequivalents derselben das wesentlichste Ziel der Untersuchung gewesen. Ein tieferes Eingehen auf die algebraische Natur der Modulargleichungen, auf ihren Affect und auf die Darstellung des letzteren durch zweckmässig gewählte Affectfunctionen (vgl. die Erläuterungen in I \Go{de-f-I-642}{p. 642} u. f.) musste dabei vorläufig zurückstehen und kann auch bei der folgenden Darstellung nicht in den Vordergrund gerückt werden.

\SecHead{\SecMark{2-4-2-s8}{§ 8. Ersatz der Modulargleichung bei den zum Geschlechte p=0 gehörenden Ordnungen}}{§ 8.}{Ersatz der Modulargleichung bei den zum Geschlechte \(p=0\) gehörenden Ordnungen.}
Die im vorigen Paragraphen zur Herstellung der fertigen Modulargleichungen \(f(J', J)=0\) angegebene Methode führt, wie wir schon bemerkten, nur mit Hülfe umständlicher Rechnungen zum Ziele; man sieht sich dieserhalb darauf angewiesen, zu indirecten Mitteln die Zuflucht zu nehmen. Solche Mittel giebt aber die functionentheoretische Discussion des Fundamentalpolygons. Auf dem Transformationspolygon \(F_\psi\) ist \(J(\omega)\) wie auch \(J(n\omega)\) eine \(\psi\)-wertige Function, während wir doch von Bd. I her wissen, dass es auf der Fläche \(F_\psi\) im allgemeinen Functionen von sehr viel geringerer Wertigkeit giebt. So giebt es in allen Fällen \(p=0\), die wir unter (14) und (15) \Go{de-f-II-52}{p. 52} zusammenstellten, für die bezüglichen Gruppen \(\Gamma_\psi\) Hauptmoduln. Die Benutzung der letzteren, sowie der mindestwertigen Functionen in den weiter folgenden Fällen \(p>0\), für die jetzt in Rede stehenden Fragen werden wir aber sofort als den für uns gewiesenen Weg anerkennen. Für die Transformationsordnungen \(n=2,\penalty300  3,\penalty300  4,\penalty300  5,\penalty300  6,\penalty300  7\) können wir hier unmittelbar auf die bezüglichen Rechnungen von Bd. I zurückgreifen und gestalten solcherweise die Entwicklung wie folgt\Fn{\Name{Klein}, Mathem. Annalen Bd. 14 p. 141 u. f.}:

Als Hauptmodul des Polygons \(F_{\psi(2)}\) (linke Hälfte der \Go{de-fig-1-069}{Fig. 69} in \NFolio{II}{59}I \Go{de-f-I-281}{p. 281}) brauchen wir, um weiterhin möglichst einfache Formeln zu gewinnen, zweckmässig:
\[\tau(\omega)=\frac{-1}{4\lambda(1-\lambda)}. \tag{1}\]
Aus der Diedergleichung (5) I \Go{de-f-I-15}{p. 15} folgt als Zusammenhang dieses \(\tau\) mit \(J(\omega)\) nach kurzer Rechnung:
\[J:J-1:1=(4\tau+1)^3:(8\tau-1)^2(\tau+1):27\tau. \tag{2}\]
Nunmehr üben wir die Operation \(W(\omega)=\frac{-1}{2\omega}\) der Periode zwei aus, wobei \(J(\omega)\) und \(\tau(\omega)\) übergehen in
\[J'(\omega)=J\left(\frac{-1}{2\omega}\right)=J(2\omega),\quad \tau'(\omega)=\tau\left(\frac{-1}{2\omega}\right), \tag{3}\]
während wir aus Gleichung (2) die nachfolgende zwischen \(J'\) und \(\tau'\) sofort abschreiben:
\[J':J'-1:1=(4\tau'+1)^3:(8\tau'-1)^2(\tau'+1):27\tau'. \tag{4}\]
Die Grösse \(\tau'(\omega)\), die wir unter (3) erhielten, ist offenbar Hauptmodul der Gruppe \(W^{-1}\Gamma_\psi W\). Aber diese letztere Gruppe ist nach \Go{de-2-4-2-s2}{§ 2} keine andere als \(\Gamma_\psi\) selbst, \emph{und also ist \(\tau'\) eine lineare Function von \(\tau\).} Die Gestalt der letzteren bringen wir leicht in Erfahrung. Da nämlich \(W\) die beiden Punkte \(\omega=i\infty\) und \(\omega=0\), denen bez. die Werte \(\tau=0, \infty\) zukommen, gerade permutiert, so wird es sich einfach um eine Relation der Gestalt \(\tau'=\frac{\varkappa}{\tau}\) handeln, wo wir nun allein noch die numerische Constante \(\varkappa\) zu bestimmen haben. Zu diesem Ende berechnen wir uns die Anfangsterme der Reihenentwicklungen für \(\tau\) und \(\tau'\) bei \(\omega=i\infty\). Da \(\tau\) hier verschwindet, so entspringt erstlich aus (2)
\[J=\frac{1}{12^3r}=\frac{1}{27\tau};\quad \tau(\omega)=64r+\cdots, \tag{5}\]
woraus wir schliessen, dass \(\tau\) auf der imaginären \(\omega\)-Axe positiv ausfällt. \(\tau'\) wird bei \(\omega=i\infty\) unendlich, und also liefert (4):
\[J(2\omega)=\frac{1}{12^3r^2}=\frac{64\tau'^2}{27};\quad \tau'=\frac{1}{64}r^{-1}+\cdots. \tag{6}\]
Das hier gewählte Vorzeichen von \(\tau'\) bestimmt sich durch die Bemerkung, dass \(\tau'\) auf der imaginären \(\omega\)-Axe offenbar das nämliche Vorzeichen besitzt wie \(\tau\). Jetzt folgt aus (5) und (6)
\[\lim_{\omega=i\infty}\tau(\omega).\tau'(\omega)=1,\]
und also ist allgemein \(\tau'(\omega)=\frac{1}{\tau(\omega)}\). Wenn man will, könnte man jetzt aus der somit gewonnenen Gleichung \(\tau'.\tau=1\) und den beiden \NFolio{II}{60}Gleichungen (2) und (4) die beiden Grössen \(\tau\) und \(\tau'\) eliminieren, um auf solche Art die irreducibele Relation zwischen \(J'\) und \(J\), d. h. die Modulargleichung, zu gewinnen. \emph{Wir bringen demgegenüber kurzweg den Complex der drei Gleichungen:}
\[\left\{\begin{aligned} & J:J-1:1=(4\tau+1)^3:(\tau+1)(8\tau-1)^2:27\tau, \\ & J':J'-1:1=(4\tau'+1)^3:(\tau'+1)(8\tau'-1)^2:27\tau', \\ & \tau'\tau=1 \end{aligned}\right. \tag{7}\]
\emph{als Ersatz der fertigen Modulargleichung für Transformation zweiter Ordnung in Vorschlag.}

Man überblickt sofort, dass die Entwicklung in genau analoger Weise bei allen zum Geschlechte \(p=0\) gehörenden Ordnungen \(n\) durchführbar ist. So gebrauchen wir bei \(n=3\) und \(n=4\) die beiden Hauptmoduln:
\[\tau=\frac{1}{\xi^3-1},\quad \tau=\frac{2}{\mu^4-1}, \tag{8}\]
die ersichtlich wieder so ausgewählt sind, dass die Relationen zwischen \(\tau'(\omega)=\tau(W(\omega))\) und \(\tau(\omega)\) die Gestalt \(\tau\tau'=\varkappa\) gewinnen. Die Relationen zwischen \(\tau\) und \(J\) ergeben sich unmittelbar aus der Tetraeder- und Oktaedergleichung, und eben jene Relationen werden wir dann wieder wie vorhin zur Bestimmung von \(\varkappa\) verwerten. \emph{Man findet so als Ersatz der Modulargleichungen bei \(n=3\) und \(n=4\) bez. die Gleichungssysteme:}
\[\left\{\begin{aligned} & J:J-1:1=(\tau+1)(9\tau+1)^3:(27\tau^2+18\tau-1)^2:64\tau, \\ & J':J'-1:1=(\tau'+1)(9\tau'+1)^3:(27\tau'^2+18\tau'-1)^2:64\tau', \\ & \tau'\tau=1; \end{aligned}\right. \tag{9}\]
\[\left\{\begin{aligned} & J:J-1:1=(4\tau^2+8\tau+1)^3:(8\tau^3+24\tau^2+15\tau-1)^2 \\ & \quad :27\tau(\tau+2), \\ & J':J'-1:1=(4\tau'^2+8\tau'+1)^3:(8\tau'^3+24\tau'^2+15\tau'-1)^2 \\ & \quad :27\tau'(\tau'+2), \\ & \tau'\tau=4. \end{aligned}\right. \tag{10}\]

Bei \(n=5\) und \(n=7\) behalten wir die zugehörigen Modulformen \(\tau\) direct in der Gestalt bei, wie wir sie in I \Go{de-f-I-639}{p. 639} und \Go{de-f-I-745}{p. 745} fixierten, nur dass wir bei \(n=5\) uns einen Zeichenwechsel des \(\tau\) erlauben wollen. Wir finden alsdann auf Grund der damaligen functionentheoretischen Resolventen als \emph{Ausdruck der Transformationen \(n=5\) und \(n=7\) bez.:}
\NFolio{II}{61}\[\left\{\begin{aligned} & J:J-1:1=(\tau^2+10\tau+5)^3:(\tau^2+22\tau+125)(\tau^2+4\tau-1)^2 \\ & \quad :1728\tau, \\ & J':J'-1:1=(\tau'^2+10\tau'+5)^3:(\tau'^2+22\tau'+125)(\tau'^2+4\tau'-1)^2 \\ & \quad :1728\tau', \\ & \tau\tau'=125; \end{aligned}\right. \tag{11}\]
\[\left\{\begin{aligned} & J:J-1:1=(\tau^2+13\tau+49)(\tau^2+5\tau+1)^3 \\ & \quad :(\tau^4+14\tau^3+63\tau^2+70\tau-7)^2:1728\tau, \\ & J':J'-1:1=(\tau'^2+13\tau'+49)(\tau'^2+5\tau'+1)^3 \\ & \quad :(\tau'^4+14\tau'^3+63\tau'^2+70\tau'-7)^2:1728\tau', \\ & \tau\tau'=49. \end{aligned}\right. \tag{12}\]

Für den Fall der Transformation \emph{sechster} Ordnung, die wir auch noch ausführlich erledigen wollen, gehe man auf die Entwicklungen in I \Go{de-f-I-683}{p. 683} u. f. zurück. Wir teilten bereits dort mit, dass von Hrn. \Name{Gierster} als Hauptmodul \(\tau(\omega)\) der \(\Gamma_\psi\)
\[\tau=\frac{-36}{x^3+8} \tag{13}\]
gebraucht sei, die Function \(x(\omega)\) in der l. c. vorliegenden Bedeutung benutzt. Eliminieren wir dieses \(x\) zwischen (13) und der zweiten Gleichung (1) in I \Go{de-f-I-689}{p. 689}, so ergiebt sich als Darstellung von \(\xi^3\) in \(\tau\):
\[\xi^3=\frac{4(\tau+3)^3}{\tau(2\tau+9)^2}. \tag{14}\]
Setzt man diesen Ausdruck für \(\xi^3\) in die Tetraedergleichung ein, so entspringt die Relation zwischen \(J\) und \(\tau\). Im übrigen gelten wieder dieselben Schlüsse, wie in den vorhin besprochenen Fällen, \emph{und wir finden als Ersatz der Modulargleichung für Transformation sechster Ordnung das Gleichungssystem:}
\[\left\{\begin{aligned} & J:J-1:1=4(\tau+3)^3(\tau^3+9\tau^2+21\tau+3)^3 \\ & \quad :(\tau^2+6\tau+6)^2(2\tau^4+24\tau^3+96\tau^2+126\tau-9)^2 \\ & \quad :27\tau(\tau+4)^3(2\tau+9)^2, \\ & J':J'-1:1=4(\tau'+3)^3(\tau'^3+9\tau'^2+21\tau'+3)^3:\cdots, \\ & \tau\tau'=18. \end{aligned}\right. \tag{15}\]

Auch noch der Fall \(n=13\) ist in der wiederholt genannten Arbeit von Klein (Bd. 14 der Annalen) erledigt. Die Rechnung wurde seinerzeit von Hrn. \Name{Gierster} durchgeführt und gestaltete sich principiell nicht anders als bei \(n=5\) und \(n=7\); mögen wir hier etwa kurz das Resultat anführen:
\NFolio{II}{62}\[\left\{\begin{aligned} & J:J-1:1=(\tau^2+5\tau+13)(\tau^4+7\tau^3+20\tau^2+19\tau+1)^3 \\ & \quad :(\tau^2+6\tau+13)(\tau^6+10\tau^5+46\tau^4+108\tau^3 \\ & \quad\quad +122\tau^2+38\tau-1)^2 \\ & \quad :1728\tau \\ & J':J'-1:1=(\tau'^2+5\tau'+13)\ldots, \\ & \tau\tau'=13. \end{aligned}\right. \tag{16}\]

Weitere Beispiele, die sich principiell in analoger Weise durchführen lassen, wolle man in den im vorigen Paragraphen angegebenen Arbeiten von \Name{Gierster} und \Name{Kiepert} nachsehen. Wir kommen übrigens im folgenden Abschnitt gelegentlich nochmals auf diese Gegenstände zurück, wo wir dann eben die Mittel zur Hand haben werden, uns besonders einfache Moduln der Gruppen \(\Gamma_{\psi(n)}\) zu verschaffen.

\SecHead{\SecMark{2-4-2-s9}{§ 9. Zusammenhang der Hauptmoduln τ mit der transformierten Discriminante Δ(ω₁, ω₂)}}{§ 9.}{Zusammenhang der Hauptmoduln \(\tau\) mit der transformierten Discriminante \(\Delta(\omega_1, \omega_2)\).}
Die Transformation \(n^{\text{ter}}\) Ordnung erster Stufe liefert uns Moduln für diejenigen Congruenzgruppen \(n^{\text{ter}}\) Stufe, die wir wenigstens für Primzahlstufen \(q>11\) früher bestimmt als diejenigen von niederstem Index erkannten. In den Transformationsgleichungen hat man also, allgemein zu reden, Resolventen \(n^{\text{ter}}\) Stufe \emph{von niederstem Grade} für beliebige Stufenzahlen gewonnen, und unter diesen Resolventen zeichnen sich, theoretisch genommen, die soeben besprochenen Modulargleichungen für \(J\) vor allen übrigen aus. Wenn es sich aber um wirkliche Herstellung einer solchen Resolvente handelt, so haben wir wenigstens für die niedersten Stufen z. B. für \(q=7\) die Erfahrung gemacht, dass die Resolvente achten Grades, der \(J(7\omega)\) genügt, um vieles umfänglicher ausfällt, als etwa die in I \Go{de-f-I-745}{p. 745} aufgestellte Resolvente (3), der \(\tau\) genügt. Man wird als Grund dieser Erscheinung angeben, dass für \Sic{k161}in Rede stehenden Fall \(q=7\) ein transformierter Hauptmodul erster Stufe auf dem Polygon \(F_{\psi(7)}\) stets achtwertig ist, während \(\tau\) auf dem nämlichen Polygon einwertig ausfällt. Es hat sich nun gezeigt, \emph{dass man nicht nur bei \(n=7\) zur Resolvente achten Grades des \(\tau\), sondern ganz allgemein zu gestaltlich besonders einfachen Transformationsgleichungen dadurch gelangt, dass man die Transformation \(n^{\text{ter}}\) Ordnung auf die Discriminante \(\Delta\) anwendet.} Indem wir aber diesen Gegenstand weiterhin eingehender verfolgen wollen, gewinnen wir zunächst im speciellen für die sämtlichen Hauptmoduln \(\tau\) des vorigen Paragraphen eine Reihe merkwürdiger Darstellungen durch die Discriminante \(\Delta\)\Fn{Man sehe hier wieder \Name{Klein}, Bd. 14 der Math. Annalen, p. 144 ff.}.

\NFolio{II}{63}Die Grösse \(\Delta\left(\omega_1, \frac{\omega_2}{n}\right)\) ist eine zur \(\Gamma_\psi\) gehörende Modul\emph{form.} Um unsere Untersuchung also direct auf dem Polygon \(F_\psi\) erledigen zu können, dividieren wir jene Form etwa durch \(\Delta(\omega_1, \omega_2)\); es entspringt so die zur \(\Gamma_\psi\) gehörende Function:
\[F(\omega)=\frac{\Delta\left(\omega_1, \frac{\omega_2}{n}\right)}{\Delta(\omega_1, \omega_2)}=\frac{n^{12}\Delta(n\omega_1, \omega_2)}{\Delta(\omega_1, \omega_2)}, \tag{1}\]
welche durch die Eigenschaft ausgezeichnet ist, nur in den Spitzen des Polygons \(F_\psi\) verschwinden oder unendlich werden zu können. Wie das letztere des näheren geschieht, können wir vermöge unseres oft angewandten Princips unmittelbar feststellen. Rage an eine beliebige Spitze von \(F_\psi\) das Dreieck \(V\) heran, so besitze die durch \(nV\) repräsentierte Classe von Transformationen \(n^{\text{ter}}\) Ordnung den arithmetischen Repräsentanten \(R(\omega)=\frac{A\omega+B}{D}\). Die Function (1) wird dann in jener Spitze gerade so verschwinden bez. unendlich werden, wie
\[\frac{\Delta(A\omega_1+B\omega_2, D\omega_2)}{\Delta(\omega_1, \omega_2)} \tag{2}\]
bei \(\omega=i\infty\). Gebrauchen wir demgemäss die Bezeichnung \(t\) im Sinne von \Go{de-2-4-2-s5}{§ 5} (\Go{de-f-II-51}{p. 51}), so werden in der gemeinten Spitze \(\frac{D}{t}\) Doppeldreiecke von \(F_\psi\) im Cyclus zusammenhängen; nach unseren bezüglichen Regeln (I \Go{de-f-I-587}{p. 587}) ist also für die Abschätzung des Verhaltens von (2) bei \(\omega=i\infty\) die Grösse \(r^{\frac{t}{D}}\) als einfach verschwindend anzusehen. Da sich aber (2) bei \(\omega=i\infty\) von einem Factor abgesehen wie \(r^{\frac{A}{D}-1}\) verhält, so schliessen wir sofort: \emph{Die Function \((1)\) wird in dem fraglichen Punkte \(c\) der geschlossenen Fläche \(F_\psi\) im Grade}
\[\frac{A-D}{t}=\frac{n-D^2}{Dt} \tag{3}\]
\emph{verschwinden.}

Bringen wir jetzt diese Überlegung für die im vorigen Paragraphen ausführlich betrachteten Fälle in Anwendung! Dieselben gehören alle dem Geschlechte \(p=0\) zu, und also werden wir die in Betracht kommenden Grössen (1) in den zugehörigen uns bekannten Hauptmoduln \(\tau\) rational darstellen können. In den Fällen \(n=2,\penalty300  3,\penalty300  5,\penalty300  7,\penalty300  13\) besitzt \(F_\psi\) jeweils nur \emph{zwei} Spitzen; offenbar muss die eine unter ihnen den Nullpunkt, die andere den Unstetigkeitspunkt von (1) tragen. Da aber an diesen Stellen zugleich Null- und Unstetigkeitspunkte des jeweiligen \(\tau\) gelegen sind und andrerseits die Functionen (1) zufolge \NFolio{II}{64}der allgemeinen Regel (3) bei \(\omega=i\infty\) im Grade \((n-1)\), auf \(F_\psi\) gemessen, verschwinden, so gilt offenbar der Ansatz:
\[\frac{\Delta\left(\omega_1, \frac{\omega_2}{n}\right)}{\Delta(\omega_1, \omega_2)}=\varkappa_n\tau_n^{n-1}(\omega), \tag{4}\]
wo wir zur Unterscheidung die Ordnung \(n\) als unteren Index an \(\tau\) angehängt haben. Zur Bestimmung der Constanten \(\varkappa_n\) berechne man des genaueren als Annäherung der linken Seite bei \(\omega=i\infty\) den Wert \(n^{12}r^{n-1}\), während die entsprechenden Näherungswerte für die \(\tau_n\) bereits im vorigen Paragraphen benutzt wurden. Durch Vergleich beider findet sich \(\varkappa\), \emph{und wir erhalten solcherweise in den fünf in Rede stehenden Fällen als Darstellungen der transformierten Discriminante:}
\[\left\{\begin{aligned} \Delta\left(\omega_1, \frac{\omega_2}{2}\right) & =2^6\tau_2(\omega)\Delta(\omega_1, \omega_2), \\ \Delta\left(\omega_1, \frac{\omega_2}{3}\right) & =3^6\tau_3^2(\omega)\Delta(\omega_1, \omega_2), \\ \Delta\left(\omega_1, \frac{\omega_2}{5}\right) & =\tau_5^4(\omega)\Delta(\omega_1, \omega_2), \\ \Delta\left(\omega_1, \frac{\omega_2}{7}\right) & =\tau_7^6(\omega)\Delta(\omega_1, \omega_2), \\ \Delta\left(\omega_1, \frac{\omega_2}{13}\right) & =\tau_{13}^{12}(\omega)\Delta(\omega_1, \omega_2). \end{aligned}\right. \tag{5}\]
Wir haben hier auch gleich noch die für \(n=13\) eintretende Formel angeschlossen, welche man mit Hülfe der Gleichung (16) des vorigen Paragraphen leicht verificiert.

Das Transformationspolygon \(F_{\psi(4)}\) hat drei Spitzen, den Werten \(D=1, 2, 4\) entsprechend. Da für dieselben \(\frac{D}{t}=1, 1, 4\) wird, so hängen an diesen drei Stellen in \(F_\psi\) bez. 1, 1 und 4 Doppeldreiecke zusammen. In der That bestätigt dies der Anblick der \Go{de-fig-1-082}{Fig. 82} (I \Go{de-f-I-355}{p. 355}), deren vierter Teil \(F_\psi\) ist; wir finden dabei, dass den Ecken \(\omega=i\infty, 0, \frac{1}{2}\) bez. die Zahlen \(D=1, 4, 2\) zugeordnet sind. Nach (3) wird also die zu betrachtende Function (1) an den drei Stellen \(\omega=i\infty, 0, \frac{1}{2}\) in \(F_\psi\) bez. dreifach 0, dreifach \(\infty\) und endlich sein, was wir in den Ansatz zusammenziehen: \(F^{(4)}(\omega)=\varkappa_4\tau_4^3\). Bei \(n=6\) hat \(F_{\psi(6)}\), wie man in \Go{de-fig-2-001}{Fig. 1} \Go{de-f-II-42}{p. 42} nachsehen wolle, die vier inäquivalenten Ecken \(\omega=i\infty,\penalty300  0,\penalty300  \frac{1}{3},\penalty300  \frac{1}{2}\), die man ohne weiteres den Werten \(D=1,\penalty300  6,\penalty300  2,\penalty300  3\) zugeordnet findet; an diesen Stellen wird \(F^{(6)}(\omega)\) zufolge (3) bez. gleich \(0^5\), \(\infty^5\), \(0^1\), \(\infty^1\), was unter Rücksicht auf die zugehörigen Werte des Hauptmoduls \(\tau_6\) wiederum einen Ansatz \NFolio{II}{65}liefert, der den bisherigen ganz ähnlich ist. Durch gewohnte Näherungsrechnung bei \(\omega=i\infty\) bestimmen wir die in den Ansätzen noch unbekannten multiplicativen Constanten. \emph{Es kommen auf die Weise für \(n=4\) und \(6\) als Darstellungen der transformierten Discriminante:}
\[\left\{\begin{aligned} \Delta\left(\omega_1, \frac{\omega_2}{4}\right) & =2^9\tau_4^3(\omega)\Delta(\omega_1, \omega_2), \\ \Delta\left(\omega_1, \frac{\omega_2}{6}\right) & =2^4\tau_6^5\cdot\frac{2\tau_6+9}{\tau_6+4}\cdot\Delta(\omega_1, \omega_2).\FnM \end{aligned}\right. \tag{6}\]\FnT{Für die weiter in den Fällen zusammengesetzter \(n\) des Geschlechtes \(p=0\) sich anschliessenden Formeln muss man eine ergänzende Mitteilung berücksichtigen, welche Hr. \Name{Gierster} auf Veranlassung der Untersuchungen von Hrn. \Name{Kiepert} seiner p. 51 genannten Abhandlung hat folgen lassen. Diese Ergänzung ist in Bd. 26 der Mathem. Annalen (1886) unter dem Titel: \emph{Bemerkung zu dem Aufsatze „Notiz über Modulargleichungen bei zusammengesetztem Transformationsgrad“} erschienen.}

\SecHead{\SecMark{2-4-2-s10}{§ 10. Zusammenstellung weiterer Formeln für die transformierten Δ}}{§ 10.}{Zusammenstellung weiterer Formeln für die transformierten \(\Delta\).}
Bevor wir die Formeln des vorigen Paragraphen zur Untersuchung der Transformationsgleichungen für \(\Delta\) verwenden, leiten wir aus ihnen eine Reihe weiterer Gleichungen ab, welche die transformierten \(\Delta\) mit den uns von früher her bekannten Modulfunctionen in Beziehung setzen.

Im Falle \(n=2\) führen wir an Stelle von \(\tau_2\) wieder den Ausdruck dieses Hauptmoduls in \(\lambda\) [cf. Formel (1) \Go{de-2-4-2-s8}{§ 8}] ein, üben auf diese Gleichung erstlich die Modulsubstitution \(T\), dann aber auf die so entspringende Formel die Substitution \(S\) aus und erhalten solcherweise die drei gleichberechtigten Relationen:
\[\left\{\begin{aligned} \Delta\left(\omega_1, \frac{\omega_2}{2}\right) & =\frac{16\Delta}{\lambda(\lambda-1)}, \\ \Delta\left(\frac{\omega_1}{2}, \omega_2\right) & =\frac{16\lambda^2\Delta}{1-\lambda}, \\ \Delta\left(\frac{\omega_1+\omega_2}{2}, \omega_2\right) & =\frac{16(1-\lambda)^2\Delta}{\lambda}, \end{aligned}\right. \tag{1}\]
wobei rechts als Argumente von \(\lambda\) und \(\Delta\) stets \(\omega_1\) und \(\omega_2\) gedacht sind. Durch Quotientenbildung aus diesen Formeln entspringen bemerkenswerte und anderweitig sehr häufig benutzte Darstellungen für die drei in Band I \Go{de-f-I-665}{p. 665} eindeutig definierten Modulfunctionen der sechzehnten Stufe:
\NFolio{II}{66}\[\left\{\begin{aligned} \sqrt[8]{-\lambda} & =\sqrt[24]{\frac{\Delta\left(\frac{\omega_1}{2}, \omega_2\right)}{\Delta\left(\omega_1, \frac{\omega_2}{2}\right)}}, \\ \sqrt[8]{1-\lambda} & =e^{-\frac{\pi i}{24}}\sqrt[24]{\frac{\Delta\left(\frac{\omega_1+\omega_2}{2}, \omega_2\right)}{\Delta\left(\omega_1, \frac{\omega_2}{2}\right)}}, \\ \sqrt[8]{\frac{\lambda}{\lambda-1}} & =e^{+\frac{\pi i}{24}}\sqrt[24]{\frac{\Delta\left(\frac{\omega_1}{2}, \omega_2\right)}{\Delta\left(\frac{\omega_1+\omega_2}{2}, \omega_2\right)}}. \end{aligned}\right. \tag{2}\]
Die rechter Hand gezogenen 24\textsuperscript{sten} Wurzeln sind hier dadurch fixiert gedacht, dass wir bei \(\omega=i\infty\) die Annäherung
\[\lim\sqrt[24]{\Delta}=\sqrt{\frac{2\pi}{\omega_2}}r^{\frac{1}{24}} \tag{3}\]
vorschreiben. Nach I \Go{de-f-I-674}{p. 674} ist neben den drei Grössen (2) auch noch \(\sqrt[24]{\lambda(\lambda-1)}\) Congruenzmodul, und zwar von der Stufe 48; (1) liefert die Darstellung:
\[\sqrt[24]{\lambda(\lambda-1)}=\sqrt[24]{\frac{16\Delta(\omega_1, \omega_2)}{\Delta\left(\omega_1, \frac{\omega_2}{2}\right)}} \tag{4}\]
und entsprechende Formeln für die gleichberechtigten Moduln.

Diesen sehr bekannten Formeln reihen sich weitere der dritten Stufe adjungierte an, die weniger verbreitet sind. Wir gewinnen da aus (5) \Go{de-2-4-2-s9}{§ 9} sogleich die Relation:
\[\sqrt[12]{\xi^3-1}=\sqrt[4]{3}\sqrt[24]{\frac{\Delta(\omega_1, \omega_2)}{\Delta\left(\omega_1, \frac{\omega_2}{3}\right)}}, \tag{5}\]
sowie durch Ausübung von \(S\) und \(T\) auf dieselbe nach kurzer Rechnung:
\[\left\{\begin{aligned} & \sqrt[3]{\xi-1}:\sqrt[3]{\xi-\varrho}:\sqrt[3]{\xi-\varrho^2} \\ & =\sqrt[24]{\Delta}\left(\frac{\omega_1}{3}, \omega_2\right):e^{-\frac{\pi i}{36}}\sqrt[24]{\Delta}\left(\frac{\omega_1+\omega_2}{3}, \omega_2\right):e^{\frac{\pi i}{36}}\sqrt[24]{\Delta}\left(\frac{\omega_1-\omega_2}{3}, \omega_2\right). \end{aligned}\right. \tag{6}\]
Hier treten linker Hand gerade nur diejenigen der dritten Stufe adjungierten Wurzelausdrücke auf, die wir in I \Go{de-f-I-663}{p. 663} als Congruenzmoduln erkannten.

Eine wesentlich anders geartete Formelgruppe gewinnen wir in den Fällen \(n=5, 7\) von den bezüglichen Gleichungen (5) des vorigen Paragraphen aus.

Für \(n=5\) folgt unter Benutzung von I \Go{de-f-I-640}{p. 640} (5) sofort:
\NFolio{II}{67}\[\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta^5(\omega_1, \omega_2)}=\left(\frac{\tau}{\Delta}\right)^4=(125\zeta_1^6\zeta_2^6)^4,\]
woraus durch Ausziehen der 24\textsuperscript{sten} Wurzel und Benutzung von I \Go{de-f-I-643}{p. 643} (1) sich die Relationen ergeben:
\[\sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta^5(\omega_1, \omega_2)}}=\sqrt{5}\zeta_1\zeta_2,\quad \sqrt[24]{\frac{\Delta(5\omega_1, \omega_2)}{\Delta^5(\omega_1, \omega_2)}}=-\mathsf{A}_0\FnM. \tag{7}\]\FnT{Wir geben nicht immer wieder insbesondere an, dass beim Ausziehen einer Wurzel behufs Bestimmung auftretender Einheitswurzeln eine Näherungsrechnung bei \(\omega=i\infty\) durchzuführen ist.}
Interessant gestaltet sich auch die Beziehung der hier in Rede stehenden Grösse zu den Teilwerten des vorigen Kapitels. Wir haben dabei die Formeln (12) \Go{de-f-II-21}{p. 21} und (7) \Go{de-f-II-33}{p. 33} heranzuziehen und finden:
\[\sqrt[8]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta^5(\omega_1, \omega_2)}}=\frac{1}{\wp_{01}'\cdot\wp_{02}'},\quad \sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta^5(\omega_1, \omega_2)}}=\sigma_{01}\sigma_{02}. \tag{8}\]

Die für \(n=7\) auf analogem Wege abzuleitenden Formeln zeigen mit den soeben gewonnenen die grösste Ähnlichkeit; z. B. finden wir da, ohne noch einmal die Einzelheiten der Rechnung hier vorzuführen:
\[\sqrt[24]{\frac{\Delta(7\omega_1, \omega_2)}{\Delta^7(\omega_1, \omega_2)}}=\mathsf{A}_0,\quad \sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{7}\right)}{\Delta^7(\omega_1, \omega_2)}}=-\sigma_{01}\sigma_{02}\sigma_{04}. \tag{9}\]

Die hiermit aufgedeckten Beziehungen der transformierten \(\Delta\) zu den Teilwerten werden wir späterhin ganz allgemein kennen lernen. Für Primzahlordnung \(n=q\) können wir schon jetzt die betreffenden Formeln ohne jede Rechnung angeben dank des Umstandes, dass das Transformationspolygon \(F_{\psi(q)}\) nur \emph{zwei} Spitzen \(\omega=i\infty\) und \(\omega=0\) hat. Indem wir nämlich unter die transformierte Grösse \(\Delta\left(\omega_1, \frac{\omega_2}{q}\right)\) die \(q^{\text{te}}\) Potenz von \(\Delta(\omega_1, \omega_2)\) setzen, kommt eine Modulform \(12(q-1)^{\text{ter}}\) Dimension, die zur \(\Gamma_\psi\) gehört und in der einen Spitze, nämlich \(\omega=i\infty\), endlich und von Null verschieden ist. Nun betrachte man die 8\textsuperscript{te} Potenz des Productes \(\wp_{01}'\wp_{02}'\ldots\wp_{0,\frac{q-1}{2}}'\); dieselbe hat die Dimension \(-12(q-1)\), gehört gleichfalls zur \(\Gamma_\psi\) und ist wieder bei \(\omega=i\infty\) endlich und von Null verschieden. Da unsere beiden Grössen aber nur in den Spitzen von \(F_\psi\) verschwinden oder \(\infty\) werden können, so ist ihr zur Dimension \emph{Null} gehöriges Product eine Modul\emph{function} der \(\Gamma_\psi\), für deren Null- und Unstetigkeitspunkte zusammen nur noch die \emph{eine} Spitze \(\omega=0\) von \(\Gamma_\psi\) zur Verfügung ist; es folgt so:
\NFolio{II}{68}\[\left(\wp_{01}'\wp_{02}'\ldots\wp_{0,\frac{q-1}{2}}'\right)^8\cdot\frac{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}{\Delta^q(\omega_1, \omega_2)}=\text{const.}\]
Indem man eine völlig analoge Überlegung auf das entsprechend gebildete \(\sigma\)-Product anwendet, kommen unter Gebrauch der numerischen Constanten \(\varkappa\) und \(\varkappa'\) die beiden Formeln:
\[\begin{aligned} \sqrt[8]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}{\Delta^q(\omega_1, \omega_2)}} & =\frac{\varkappa'}{\wp_{01}'\wp_{02}'\cdots\wp_{0,\frac{q-1}{2}}'}, \\ \sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}{\Delta^q(\omega_1, \omega_2)}} & =\varkappa\cdot\sigma_{01}\sigma_{02}\cdots\sigma_{0,\frac{q-1}{2}}. \end{aligned} \tag{10}\]
Es würde ein Leichtes sein, durch unser gewohntes Hülfsmittel der Annäherungsrechnung bei \(\omega=i\infty\) auch noch den Wert der hier eintretenden Constanten \(\varkappa\), \(\varkappa'\) in Erfahrung zu bringen; doch würde uns diese Rechnung nur noch weiter von dem eigentlichen Ziele unserer gegenwärtigen Untersuchung ablenken.

\SecHead{\SecMark{2-4-2-s11}{§ 11. Zusätzliche Bemerkungen über die für die transformierten Δ gefundenen Formeln}}{§ 11.}{Zusätzliche Bemerkungen über die für die transformierten \(\Delta\) gefundenen Formeln.}
In Bd. I \Go{de-f-I-623}{p. 623} u. f. haben wir die Modulformen \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\), \(\sqrt[12]{\Delta}\) untersucht und in ihnen Congruenzmoduln der Stufen 3, 4 und 12 erkannt. Die Formeln des vorigen Paragraphen, in denen ausschliesslich Congruenzmoduln zur Geltung kommen, legen es nun durchaus nahe, auch die vierundzwanzigste Wurzel der Discriminante \(\sqrt[24]{\Delta}\) in Betracht zu ziehen. Es ist \(\sqrt[24]{\Delta}\) in den \(\omega_1\), \(\omega_2\) von \(\left(-\frac{1}{2}\right)^{\text{ter}}\) Dimension und darum vor allen Dingen nicht mehr eine eindeutige Function von \(\omega_1\), \(\omega_2\) (selbst unter der bei uns immer stattfindenden Voraussetzung, dass \(\omega\) in der positiven Halbebene verbleibt). Demgegenüber ist es freilich sehr leicht, \(\omega_1\), \(\omega_2\) solchen Beschränkungen zu unterwerfen, dass \(\sqrt[24]{\Delta}\) von den beschränkten Veränderlichen eindeutig abhängt. Denken wir etwa die Ebene \(\omega_2\) längs der positiven reellen Axe durchschnitten und verbieten dem \(\omega_2\) ein Überschreiten dieses Schnittes, so wird nach dieser Einschränkung leicht ersichtlich nicht nur \(\sqrt[24]{\Delta}\), sondern überhaupt jede \(\sqrt[n]{\Delta}\), sowie \(\log\Delta\), eine eindeutige Function von \(\omega_1\), \(\omega_2\) werden; wir haben, um dies zu sehen, nur für \(\Delta(\omega_1, \omega_2)\) zu schreiben \(\omega_2^{-12}\cdot\Delta(\omega, 1)\). Wenn wir alsdann die Ausübung einer Modulsubstitution
\NFolio{II}{69}\[\omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2 \tag{1}\]
derart bewerkstelligen wollen, dass wir die Variabelen von \(\omega_1\), \(\omega_2\) nach \(\omega_1'\), \(\omega_2'\) auf zusammenhängender Bahn sich hinbewegen lassen, ohne dass \(\omega_2\) den Schnitt und \(\omega\) seine reelle Axe überschreitet, \emph{so werden wir dementsprechend eine Formel erhalten:}
\[\sqrt[n]{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=e^{\frac{2\nu\pi i}{n}}\sqrt[n]{\Delta}(\omega_1, \omega_2), \tag{2}\]
\emph{wo \(\nu\) eine, mod. \(n\) zu nehmende, eindeutig von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) abhängende ganze Zahl ist.}

\emph{Gleichwohl passen auf die solcherweise erhaltene Formel \((2)\) allgemein nicht mehr diejenigen gruppentheoretischen Grundbegriffe der Modullehre, die überall das Princip unserer Überlegungen abgegeben haben.} Combinieren wir nämlich mit (1), \(n\) nicht als Teiler von 12 vorausgesetzt, eine zweite Modulsubstitution, so ist es keineswegs erlaubt, in unserer von früherher\Sic{k162} sehr gewohnten Weise die beiden entsprechenden Formeln (2) gleichfalls zu combinieren, um die Wirkung der dritten Modulsubstitution zu erhalten; denn indem wir auf \(\omega_1\), \(\omega_2\) in (2) jene zweite Modulsubstitution ausüben und dabei \(\omega_1\), \(\omega_2\) in bezeichneter Weise einschränken, wird die vom linker Hand eintretenden Argumente \(\omega_2'=\gamma\omega_1+\delta\omega_2\) beschriebene Bahn \emph{keineswegs} allgemein wieder jener Beschränkung unterworfen sein, die positive reelle \(\omega_2\)-Axe nicht zu überkreuzen\Fn{Wollten wir aber mit Hrn. \Name{Dedekind} die in der \(\omega\)-Halbebene eindeutige Function \(\eta(\omega)=\sqrt{\frac{\omega_2}{2\pi}}\sqrt[24]{\Delta}\) einführen, so würde nun freilich die Combinationsfähigkeit der Substitutionen im Sinne des Textes wieder eintreten. Dafür aber verändert sich dieses \(\eta\) bei Ausübung einer Substitution im allgemeinen noch um einen von \(\omega\) abhängenden Factor, so dass eben dieserhalb die consequente Anwendung unserer gruppentheoretischen Grundbegriffe versagen würde.}.

So fanden wir denn auch innerhalb der Modulgruppe ausgezeichnete Untergruppen des Index \(n\) der \(n^{\text{ten}}\) Stufe \emph{nur} für \(n=2,\penalty300  3,\penalty300  4,\penalty300  6,\penalty300  12\), und zwar existierten dieselben für \(n=2, 3, 6\) sowohl in der homogenen wie in der nicht-homogenen \(\Gamma\), für \(n=4\) und 12 aber nur in der homogenen; für alle übrigen Stufen \(n\) existierten aber \emph{ausgezeichnete} Gruppen des Index \(n\) nicht mehr. Sollen wir also für unsere Untersuchungen diejenige Grenze ziehen, welche durch die Structur der Modulgruppe gegeben ist, so werden wir von einer Betrachtung von \(\sqrt[24]{\Delta}\) oder auch von \(\sqrt[8]{\Delta}\) absehen. Es ist dies um so bemerkenswerter, als an der hier vorliegenden Stelle die überlieferte Theorie der elliptischen Functionen um einen Schritt weiter geht; in der That betrachtet \NFolio{II}{70}dieselbe, wie wir gleich noch näher andeuten werden, auch noch die \emph{achte} Wurzel der Discriminante \(\sqrt[8]{\Delta}\), die sich doch unserem gruppentheoretisch-eindeutigen Untersuchungsgebiete nicht mehr einfügt. Dass aber dafür unsere Hülfsmittel in diesem letzteren beschränkteren Gebiete geeignet sind, über alle eintretenden Fragen und Gesichtspunkte der Transformationstheorie erschöpfende und sachgemässe Auskunft zu erteilen, mögen zumal auch die Entwicklungen der nachfolgenden Kapitel belegen.

Es soll uns die hiermit bezeichnete Sachlage übrigens nicht abhalten, das Hauptresultat früherer Untersuchungen über \(\sqrt[n]{\Delta}\) hier kurz anzuführen, weil dasselbe im engen Zusammenhang mit oben von uns erhaltenen Resultaten steht. Für \(n=8\) ist die in (2) auftretende Zahl \(\nu\) im wesentlichen durch ältere Untersuchungen \Name{Hermite}'s festgestellt\Fn{Liouville's Journal, série 2, Bd. 3 (1858).}, die an die lineare Transformation der \(\vartheta\)-Functionen anknüpfen; für allgemeines \(n\) ist die Zahl \(\nu\) von \Name{Dedekind} untersucht\Fn{Man sehe die I \Go{de-f-I-628}{p. 628} namhaft gemachten Ausführungen desselben in Riemann's Werken p. 438 ff.}, für \(n=24\) haben wir bereits in I \Go{de-f-I-628}{p. 628} ausführliche Citate gegeben. Es hat sich dabei ergeben, dass nur für \(n=8\) und damit für \(n=24\) ein Ausdruck für \(\nu\) aufgefunden werden konnte, in dem neben rationalen ganzen Functionen der \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) keine höheren zahlentheoretischen Functionen eingehen, als ein multiplicativ auftretendes Legendre'sches Zeichen; für die übrigen \(n\) erschien dies nicht möglich. Dies muss mit Hülfe der I \Go{de-f-I-664}{p. 664} u. f. entwickelten Gesichtspunkte über Nichtcongruenzmoduln\Fn{Man vgl. insbesondere auch den cursiv gedruckten Satz in I \Go{de-f-I-668}{p. 668}.} die Formeln des vorigen Paragraphen in neuer Weise verständlich machen. Wenden wir z. B. die beiden Transformationen \(q^{\text{ter}}\) Ordnung \(\omega'=q\omega\) und \(\omega'=\frac{\omega}{q}\) an, so wird der \emph{Quotient} der beiden Grössen:
\[\sqrt[n]{\Delta}(q\omega_1, \omega_2),\quad \sqrt[n]{\Delta}(\omega_1, q\omega_2)\]
wiederum unserer Betrachtungsweise zugänglich sein, indem er eine der \(q^{\text{ten}}\) Stufe \emph{adjungierte} Modulfunction vorstellt. \emph{Aber absolut genommen ist dieselbe, wie man zeigen kann, immer nur dann ein Congruenzmodul, wenn \(n=24\) oder ein Teiler dieser Zahl ist;} in der That stimmt dies überein mit den gesamten, im vorigen Paragraphen gewonnenen Formeln.

Auch für die Entwicklungen in \Go{de-2-4-2-s9}{§ 9} bieten die hier in Rede stehenden Gesichtspunkte zu einigen Bemerkungen Anlass. Wir lernten dort die ausserordentliche Einfachheit der Primzahlpolygone \(F_{\psi(q)}\) \NFolio{II}{71}kennen, die nur zwei Spitzen hatten. Infolge dessen besassen die geschlossenen Flächen \(F_{\psi(q)}\) nur zwei Punkte \(c\), in deren einem die zugehörige Function \(\Delta(q\omega_1, \omega_2):\Delta(\omega_1, \omega_2)\) im Grade \((q-1)\) Null, im andern ebenso \(\infty\) wurde, während diese Function sonst allenthalben endlich und nicht-verschwindend war. Man wolle bemerken, \emph{dass ebendieselbe Einfachheit ausserdem auch noch den Ordnungen \(n=q^2\), aber auch nur diesen anhaftet}\Fn{Die hier und weiterhin betreffs der Primzahlquadrate gegebenen Auseinandersetzungen rühren vom \Sp{Herausgeber} her.}. In der That stellt man \(F_{\psi(q^2)}\) aufs leichteste durch \(q\) an einander gereihte Polygone \(F_{\psi(q)}\) her, wobei dann \(F_{\psi(q^2)}\) ausser den Spitzen \(i\infty\), 0 noch die \((q-1)\) weiteren
\[\omega=\pm\frac{1}{q},\quad \pm\frac{1}{2q},\quad \ldots,\quad \pm\frac{1}{\frac{q-1}{2}\cdot q}\]
bekommt. Aber die letzteren entsprechen den Repräsentanten \(A=D=q\), \(0<B<q\); in ihnen allen ist also \(\Delta(q^2\omega_1, \omega_2):\Delta(\omega_1, \omega_2)\) nach (3) \Go{de-f-II-63}{p. 63} endlich und nicht-verschwindend. Da andrerseits bei allen übrigen \(n\) weitere Spitzen mit \(A\gtrless D\) hinzukommen, so merken wir uns den Satz: \emph{Nur falls die Ordnung \(n\) eine Primzahl \(q\) oder das Quadrat einer solchen ist, wird auf der geschlossenen \(F_\psi\) die Function}
\[\Delta(n\omega_1, \omega_2):\Delta(\omega_1, \omega_2)\]
\emph{nur \Sp{einen} Null- und \Sp{einen} Unstetigkeitspunkt haben, und zwar jeweils einen solchen vom Grade \((n-1)\).}

Man verfolge nun für die somit charakterisierten Ordnungen \(n\) auf der Fläche \(F_\psi\) die Grösse:
\[\sqrt[n-1]{\frac{\Delta(n\omega_1, \omega_2)}{\Delta(\omega_1, \omega_2)}}; \tag{3}\]
sie wird auf der Fläche \(F_\psi\) eine unverzweigte Function mit einem einfachen Null- und einem ebensolchen Unstetigkeitspunkte darstellen, die sich aber nach Zurücklegung von Periodenbahnen, allgemein zu reden, um eine multiplicative \((n-1)^{\text{te}}\) Einheitswurzel geändert hat\Fn{Man nennt solche Grössen Wurzelfunctionen der Fläche; vgl. z. B. auf der Fläche \(p=1\) die in I \Go{de-f-I-158}{p. 158} unter (2) gegebenen Functionen \(\tau_{\lambda,\mu}\).}. Der zutretende Factor ist aber nicht stets notwendig eine primitive \((n-1)^{\text{te}}\) Einheitswurzel, und nun setze man insbesondere den Fall, dass \(F_\psi\) das Geschlecht \(p=0\) habe. Da es dann überhaupt keine Periodenwege giebt, so ist auch (3) auf der \(F_\psi\) eindeutig und giebt uns offenbar eine Hauptfunction derselben. In diesem Falle ist also (3) Hauptmodul der \(\Gamma_\psi\) und damit zugleich Congruenzmodul. Nach obigen Bemerkungen über die Wurzeln aus \(\Delta\) werden wir demgemäss \NFolio{II}{72}schliessen, dass \((n-1)\) ein Teiler von 24 ist; es folgt dann: Unter den Primzahlordnungen können zum Geschlechte \(p=0\) nur \(q=2,\penalty300  3,\penalty300  5,\penalty300  7,\penalty300  13\) gehören, unter den Primzahlquadraten nur \(q^2=4, 9, 25\). Das ist nun in der That in Übereinstimmung mit den Mitteilungen am Schluss des \Go{de-2-4-2-s5}{§ 5} (\Go{de-f-II-52}{p. 52}).

\SecHead{\SecMark{2-4-2-s12}{§ 12. Einführung der zur ersten Stufe adjungierten formentheoretischen Transformationsgleichungen}}{§ 12.}{Einführung der zur ersten Stufe adjungierten formentheoretischen Transformationsgleichungen.}
Die bei der \(n^{\text{ten}}\) Ordnung auftretende, unter (6) \Go{de-f-II-54}{p. 54} allgemein angesetzte Transformationsgleichung für \(\Delta\) war eine zur \(n^{\text{ten}}\) Stufe gehörende Resolvente vom niedersten, nämlich \(\psi(n)^{\text{ten}}\) Grade. Um auf der linken Seite derselben der Bequemlichkeit halber mit Modulfunctionen zu thun zu haben, dividieren wir durch \(\Delta^\psi(\omega_1, \omega_2)\), wodurch besagte Gleichung die Gestalt gewinnt:
\[x^\psi+G_1(J)\cdot x^{\psi-1}+\cdots+G_\psi(J)=0. \tag{1}\]
Es ist dabei \(G_\nu\) eine ganze Function des \(J\) höchstens vom \(\nu^{\text{ten}}\) Grade (in \(G_\psi\) insbesondere erkennt man leicht eine Constante), während die Wurzeln von (1) die Quotienten der transformierten Discriminante durch die ursprüngliche sind. Trotz ihrer Dimension Null wollen wir übrigens die Gleichung (1) nach wie vor als eine formentheoretische Transformationsgleichung benennen.

Aus den Formeln des \Go{de-2-4-2-s9}{§ 9} (\Go{de-f-II-64}{p. 64}) entspringen nun über die Natur der Gleichung (1) die merkwürdigsten Ergebnisse. Wir betrachten etwa nach einander einige der dort herangezogenen Specialwerte \(n\) und beginnen mit \(n=5\). Die Gleichung (1) ist im Rationalitätsbereich \(J\) irreducibel; \emph{setzt man aber nach \((5)\) p. \(64\) \(\tau^4\) an Stelle von \(x\) ein, so entspringt eine reducibele Gleichung, indem ja in der That die früher in} I \emph{p. \(639\) für \(\tau\) aufgestellte Resolvente}\Fn{Man erinnere sich, dass wir zwischendurch den Hauptmodul \(\tau\) gegen Bd. I im Zeichen geändert haben.}:
\[(\tau^2+10\tau+5)^3-1728J\tau=0 \tag{2}\]
\emph{als Factor auftreten muss} (aus dem man die übrigen durch wiederholte Anwendung der Operation \(\tau'=i\tau\) ableitet). Dieselbe Operationsweise lässt sich noch einmal wiederholen, wie wir schon in Bd. I \Go{de-f-I-640}{p. 640} durchgeführt haben: Durch die Substitution \(\tau=z^3\) wurde aus (2) aufs neue eine reducibele Gleichung, \emph{nur dass wir dabei eine Erweiterung des Rationalitätsbereiches, nämlich auf \(\sqrt[3]{J}\), vornehmen mussten.} Der eine der drei entspringenden Factoren lautete:
\NFolio{II}{73}\[z^6+10z^3-12\sqrt[3]{J}z+5=0, \tag{3}\]
wobei natürlich \(\sqrt[3]{J}\) unter den drei Möglichkeiten in eindeutiger Weise fixiert zu denken ist. Indem wir als erstes, wesentliches Attribut einer Transformationsgleichung ihren Grad \(\psi(n)\) ansehen, wollen wir diese Überlegung in den folgenden, übrigens nur vorläufigen Satz zusammenfassen: \emph{Bei Transformation fünfter Ordnung existieren auch für}
\[\tau=\sqrt[4]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta(\omega_1, \omega_2)}},\quad z=\sqrt[12]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta(\omega_1, \omega_2)}} \tag{4}\]
\emph{Transformationsgleichungen, deren letzterer freilich der Rationalitätsbereich \(\sqrt[3]{J}\) zu Grunde liegt.} Der weitere Fortschritt zur 24\textsuperscript{sten} Wurzel ist aber \emph{nicht} statthaft, wie wir noch sehen werden.

Analoge, jedoch nicht völlig gleiche Verhältnisse finden wir bei \(n=7\) vor. Hier werden wir nach (5) \Go{de-f-II-64}{p. 64} in (1) die Substitution \(x=\tau^6\) ausführen und erhalten eine reducibele Gleichung 48\textsuperscript{sten} Grades, die in sechs irreducibele Gleichungen zerfällt. Eine darunter ist unsere Resolvente (3) in I \Go{de-f-I-745}{p. 745}:
\[(\tau^4+14\tau^3+63\tau^2+70\tau-7)^2-1728(J-1)\tau=0. \tag{5}\]
Setzen wir jetzt aufs neue \(\tau=z^2\), so tritt nochmals Reducibilität ein, und die eine der beiden entspringenden irreducibeln Gleichungen ist:
\[z^8+14z^6+63z^4+70z^2+24\sqrt{3}\sqrt{J-1}\cdot z-7=0. \tag{6}\]
Also das Resultat: \emph{Bei Transformation siebenter Ordnung giebt es Transformationsgleichungen auch noch für}
\[\tau=\sqrt[6]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{7}\right)}{\Delta(\omega_1, \omega_2)}},\quad z=\sqrt[12]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{7}\right)}{\Delta(\omega_1, \omega_2)}}; \tag{7}\]
\emph{für die letztere muss jedoch der Rationalitätsbereich auf \(\sqrt{J-1}\) erweitert werden.}

Endlich ist im Falle der Transformation dreizehnter Ordnung nach der letzten Formel (5) \Go{de-f-II-64}{p. 64}:
\[\tau_{13}=\sqrt[12]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{13}\right)}{\Delta(\omega_1, \omega_2)}}. \tag{8}\]
\emph{Hier also giebt es für die \Sp{zwölfte} Wurzel \((8)\) eine Transformationsgleichung, und zwar ohne dass eine Erweiterung des Rationalitätsbereichs von \((1)\) erforderlich wäre.}

\NFolio{II}{74}Gleichungen \(\psi^{\text{ten}}\) Grades für die transformierten Wurzeln aus \(\Delta\), wie wir sie nun fanden, wollen wir jetzt allgemein als \emph{der ersten Stufe adjungierte Transformationsgleichungen} benennen. Wir sehen durch Vergleich mit Bd. I, dass dieselben für \(n=5\) und 7 die einfachsten Resolventen \(\psi^{\text{ten}}\) Grades liefern, die es für diese Stufen giebt. Um so mehr werden wir jetzt auch für allgemeinere Stufenzahlen die Transformation der Wurzeln aus \(\Delta\) für die Gewinnung zweckmässiger Resolventen \(\psi^{\text{ten}}\) Grades verwerten. Wir fügen in diesem Betracht sogleich für \(n=25\) das folgende, aus dem vorigen Paragraphen unmittelbar entspringende Resultat an. Es ist im Falle \(n=25\) das Transformationspolygon \(F_\psi\) vom Geschlechte \(p=0\), und als zugehörigen Hauptmodul haben wir:
\[\tau_{25}=\sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{25}\right)}{\Delta(\omega_1, \omega_2)}}. \tag{9}\]
\emph{Es existiert sonach bei \(n=25\) sogar für die \(24^{\text{ste}}\) Wurzel der Discriminante eine Transformationsgleichung, und zwar ist auch hier keinerlei Erweiterung des ursprünglichen Rationalitätsbereichs erforderlich.}

\SecHead{\SecMark{2-4-2-s13}{§ 13. Fundamentalsätze über die Existenz der zur ersten Stufe adjungierten Transformationsgleichungen in den Fällen n=q und n=q²}}{§ 13.}{Fundamentalsätze über die Existenz der zur ersten Stufe adjungierten Transformationsgleichungen in den Fällen \(n=q\) und \(n=q^2\).}
Die mannigfachen Angaben des vorigen Paragraphen lassen sich leicht zu einer einheitlichen Gesamtauffassung vereinen, die wir hier dadurch geben wollen, dass wir für Primzahlordnung \(q\), sowie Primzahlquadratordnung \(q^2\) die Frage nach der Existenz der in Rede stehenden Gleichungen vollständig erledigen. Wir haben dabei einen sehr wesentlichen Gebrauch von der Gleichung
\[\sqrt[8]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{n}\right)}{\Delta^n(\omega_1, \omega_2)}}=\frac{\varkappa}{\wp_{01}'\wp_{02}'\cdots\wp_{0,\frac{n-1}{2}}'} \tag{1}\]
zu machen, die wir am Schlusse des zehnten Paragraphen (\Go{de-f-II-68}{p. 68}) für Primzahlen \(n=q\) bewiesen haben\Fn{Durch diese Formel charakterisiert sich die Transformationsgleichung für \(\sqrt[8]{\overline{\Delta}}:\sqrt[8]{\Delta^n}\) unmittelbar als Resolvente der Teilungsgleichung für die \(\wp'\), worauf wir schon früher (\Go{de-f-II-53}{p. 53}) Bezug nahmen.}. Späterhin werden wir dieselben überhaupt für ungerade Zahlen \(n\) beweisen; zunächst genügt es, ihre Gültigkeit auch noch im Falle \(n=q^2\) einzusehen. Letzteres gelingt \NFolio{II}{75}leicht infolge der einfachen Gestalt, welche das Polygon \(F_{\psi(q^2)}\) bezitzt\Sic{k163} (cf. oben \Go{de-f-II-70}{p. 70}). Man wolle nämlich nach den bekannten Regeln feststellen, wie sich der einzelne Teilwert \(\wp_{0\mu}'\) in der Spitze \(\pm\frac{1}{\nu q}\) des Polygons verhält, und wird leicht bemerken, dass das Product im Nenner von (1) an besagter Stelle des Polygons im Grade \(\frac{q^2-1}{8}\) verschwindet. Links können wir schreiben:
\[\sqrt[8]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q^2}\right)}{\Delta^{q^2}(\omega_1, \omega_2)}}=\Delta^{-\frac{q^2-1}{8}}\cdot\sqrt[8]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q^2}\right)}{\Delta(\omega_1, \omega_2)}},\]
und es bleibt der zweite Factor rechts an bezeichneter Stelle endlich und von Null verschieden. Hiermit sind wieder alle Mittel zu dem Schlusse gegeben, dass die linke Seite von (1), mit dem \(\wp'\)-Producte multipliciert, eine Function des \(F_{\psi(q^2)}\) liefert, die auf diesem Polygon weder verschwindet, noch unendlich wird.

Jetzt sei \(g\) eine Primitivwurzel von \(q^2\), \(n\) hingegen entweder die Zahl \(q\) oder \(q^2\). Es ist dann die Operation \(V\):
\[V:\quad \omega_1'\equiv g^{-1}\omega_1,\quad \omega_2'\equiv g\omega_2, \Mod{n} \tag{2}\]
von der Periode \(\varphi(n)\), bez. als nicht-homogene Substitution von der Periode \(\frac{1}{2}\varphi(n)\), und sie führt, mit \(S\) combiniert, in bekannter Weise zur \(\Gamma_\psi\). Das Product \(P_n\) im Nenner der rechten Seite von (1) wollen wir daraufhin in den beiden hier vorliegenden Fällen \(n=q\) und \(n=q^2\) so anordnen:
\[P_q=\prod_{\nu=0}^{\frac{1}{2}\varphi(q)-1}\wp_{0,g^\nu}',\quad P_{q^2}=\prod_{\nu=0}^{\frac{q^2-q}{2}-1}\wp_{0,g^\nu}'\prod_{\nu'=0}^{\frac{q-3}{2}}\wp_{0,g^{\nu'}q}', \tag{3}\]
wobei links die zu \(n=q\), rechts die zu \(n=q^2\) gehörenden Teilwerte gemeint sind.

Nach diesen Vorbereitungen kehren wir zu unserer Hauptfrage zurück und bemerken zunächst, dass wir an Stelle der Resolventen (3), (6) \Go{de-2-4-2-s12}{§ 12} bereits in I l. c. solche Resolventen gesetzt hatten, die freilich nicht mehr die nullte Dimension in \(\omega_1\), \(\omega_2\) zeigten, dafür aber eine Erweiterung des ursprünglichen Rationalitätsbereichs \(g_2\), \(g_3\) nicht erforderten. Das kommt jetzt einfach darauf hinaus, dass wir an Stelle der Wurzeln aus \(\Delta\left(\omega_1, \frac{\omega_2}{n}\right):\Delta(\omega_1, \omega_2)\) vielmehr diejenigen aus \(\Delta\left(\omega_1, \frac{\omega_2}{n}\right):\Delta^n(\omega_1, \omega_2)\) setzen. Da wir ungerades \(n\) haben, so gehört
\NFolio{II}{76}\[\sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{n}\right)}{\Delta^n(\omega_1, \omega_2)}} \tag{4}\]
als eindeutige Modulform in den Kreis unserer Betrachtungen hinein; eine weitere Wurzelziehung aber ist im allgemeinen nicht statthaft.

Um jetzt in principieller Weise über die Existenz von Transformationsgleichungen fraglicher Art zu entscheiden, müssen wir das Verhalten der Grösse (4) und ihrer Potenzen gegenüber den Modulsubstitutionen in Betracht ziehen. Wir nehmen dabei \(q>3\) an, da in der That der Fall \(q=3\) durch unsere früheren Einzeluntersuchungen als erledigt angesehen werden kann, und discutieren zunächst die dritte Potenz der Grösse (4), die nach (1), von einem numerischen Factor abgesehen, mit dem reciproken Werte des unter (3) gegebenen Productes \(P_q\) bez. \(P_{q^2}\) identisch ist. Wie man nun sieht, ändert die Operation \(S\) weder \(P_q\) noch \(P_{q^2}\). Anders die unter (2) geschriebene Operation \(V\): Unter Ausübung dieser letzteren geht \(\wp_{0,g^\nu}'\) in \(\wp_{0,g^{\nu+1}}'\) über, und da
\[g^{\frac{1}{2}\varphi(q)}\equiv -1, \Mod{q},\quad g^{\frac{1}{2}\varphi(q^2)}\equiv -1, \Mod{q^2}\]
wird, andrerseits aber stets
\[\wp_{0,-1}'=-\wp_{0,1}'\]
ist, so wird bei Ausübung von \(V\) das Product \(P_q\) das Zeichen wechseln, \(P_{q^2}\) dagegen unverändert bleiben: \emph{Gegenüber der \(\Gamma_\psi\) bleibt bei \(n=q^2\) die dritte, bei \(n=q\) aber erst die sechste und noch nicht die dritte Potenz des Moduls \((4)\) unverändert.}

Um die achte Potenz der Grösse (4) zu erledigen, gehen wir auf die in I \Go{de-f-I-627}{p. 627} bewiesene Formel (14) zurück und üben daraufhin eine der \(\Gamma_\psi\) angehörende Operation aus, für welch' letztere also \(\frac{\gamma}{n}\) eine ganze Zahl ist. Man bemerkt sofort, dass die fragliche achte Potenz den Factor:
\[\varrho^{\left(\alpha^2+\left(\frac{\gamma}{n}\right)^2\right)\left(\alpha\beta n+\frac{\gamma}{n}\delta\right)-n(\alpha^2+\gamma^2)(\alpha\beta+\gamma\delta)} \tag{5}\]
annimmt, und hier ist nun zufolge unserer Voraussetzung eines gegen 3 relativ primen \(n\) der Exponent stets eine durch 3 teilbare ganze Zahl.

Indem wir zusammenfassen, folgt:

\emph{Für Primzahlquadratordnung \(n=q^2\) bleibt die Grösse \((4)\) gegenüber der \(\Gamma_{\psi(q^2)}\) durchaus unverändert, für Primzahlordnung \(n=q\) bleibt nur erst das Quadrat der jetzt in Betracht kommenden Grösse \((4)\) gegenüber der zugehörigen \(\Gamma_{\psi(q)}\) unverändert.}

\emph{Es existieren demgemäss bei Primzahlquadratordnung Transformationsgleichungen \NFolio{II}{77}für die \(24^{\text{ste}}\) Wurzel der Discriminante}\Fn{Für \(n=9\) tritt leicht ersichtlich eine Gleichung für die 8\textsuperscript{te} Wurzel an deren Stelle.}, \emph{bei Primzahlordnung selbst aber nur erst für die \(12^{\text{te}}\).}

Dass natürlich damit auch für alle diejenigen Wurzeln, deren Grade 24 bez. 12 teilen, Transformationsgleichungen existieren, brauchen wir nicht noch besonders auszuführen. Setzen wir endlich hinzu: sofern wir hier stets vom Quotienten der transformierten Discriminante und der \(n^{\text{ten}}\) Potenz der ursprünglichen ausgehen, fallen die Coefficienten aller dieser Transformationsgleichungen rational in \(g_2\) und \(g_3\) aus. --- Ein Teil der Specialsätze des vorigen Paragraphen hat sich solcherweise unter allgemeine Regeln subsumieren lassen\Fn{Die im Texte gegebene functionentheoretische Begründung der Transformationsgleichungen für die Wurzeln aus \(\Delta\), insbesondere auch die dabei durchgeführte Berücksichtigung der Primzahlquadrate \(q^2\) rührt vom \Sp{Herausgeber} her; die ausgedehnte Litteratur über unseren Gegenstand stellen wir erst am Schlusse des vorliegenden Kapitels zusammen.}.

\SecHead{\SecMark{2-4-2-s14}{§ 14. Gestalt der Transformationsgleichungen für die Wurzeln aus Δ}}{§ 14.}{Gestalt der Transformationsgleichungen für die Wurzeln aus \(\Delta\).}
Unseren eingehenderen Betrachtungen über die äussere Gestalt der Transformationsgleichungen für die Wurzeln aus \(\Delta\) schicken wir einen sehr einfachen formentheoretischen Satz voraus, der auch in zahlreichen Untersuchungen des folgenden Abschnitts eine fundamentale Rolle spielen wird. Es gilt nämlich: \emph{Eine ganze rationale Function \(G(g_2, g_3)\) von \(g_2\), \(g_3\), die bei \(\omega=i\infty\) mit \(r^\nu\) proportional wird, enthält den Factor \(\Delta^\nu\).} Wählt man nämlich zwei möglichst kleine, nicht-negative ganze Zahlen \(\alpha\), \(\beta\) derart, dass die Dimension von \(g_2^\alpha g_3^\beta G\) ein Multiplum von 12, etwa \(-12\lambda\), wird, und dividiert durch \(\Delta^\lambda\), so entspringt eine \emph{ganze} Function von \(J\), die zufolge ihres Verhaltens bei \(\omega=i\infty\) den \((\lambda-\nu)^{\text{ten}}\) Grad in \(J\) besitzt. Es besteht also die Gleichung
\[\frac{g_2^\alpha g_3^\beta G(g_2, g_3)}{\Delta^\lambda}=\frac{G'(g_2, g_3)}{\Delta^{\lambda-\nu}}\]
identisch; ebendeshalb muss aber die Function \(G'\) durch \(g_2^\alpha g_3^\beta\) teilbar sein, und wir erhalten
\[G(g_2, g_3)=\Delta^\nu G''(g_2, g_3), \tag{1}\]
wobei nun offenbar \(G''\) bei \(\omega=i\infty\) einer endlichen, nicht-verschwindenden Grenze zustrebt.

Nachdem wir diesen Satz festgestellt haben, besprechen wir zuvörderst den wichtigeren Fall der Primzahltransformation \(n=q\). Die einfachsten Resolventen werden uns von einer möglichst hohen Wurzel \NFolio{II}{78}aus \(\Delta\) geliefert; also ziehen wir gleich die zwölfte heran. Wir schreiben:
\[x=\sqrt[12]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}{\Delta^q(\omega_1, \omega_2)}} \tag{2}\]
und bemerken, dass zufolge (1) p. 73\Sic{k164} \(\frac{1}{x}\) und also auch die damit gleichberechtigten Grössen \emph{ganze} algebraische Modulformen sind. Es genügt also \(x^{-1}\) einer Gleichung \(\psi=(q+1)^{\text{ten}}\) Grades, deren Coefficienten \emph{ganze} Functionen von \(g_2\), \(g_3\) sind, und man erkennt insbesondere im Absolutglied bis auf eine multiplicative Constante leicht die \(\frac{\psi(q-1)}{12}=\left(\frac{q^2-1}{12}\right)^{\text{te}}\) Potenz von \(\Delta(\omega_1, \omega_2)\). Ohne weiteres folgt daraus: \emph{Die Grösse \((2)\) ist Wurzel der Gleichung:}
\[x^{q+1}+\frac{G_1(g_2, g_3)}{\Delta^{\lambda_1}}x^q+\cdots+\frac{G_q(g_2, g_3)}{\Delta^{\lambda_q}}x+c\Delta^{-\frac{q^2-1}{12}}=0, \tag{3}\]
\emph{in deren Coefficienten die \(G_i\) ganze rationale Functionen von \(g_2\), \(g_3\) sind; wir denken aus den \(G\) alle etwa zunächst eintretenden Factoren \(\Delta\) herausgenommen, worauf die \(G\) bei \(\omega=i\infty\) gegen eine endliche, nicht-verschwindende Grenze convergieren, während die ganzzahligen Exponenten \(\lambda\leqq\frac{q^2-1}{12}\) sind.} Die hiermit gewonnene Resolvente \((q+1)^{\text{ten}}\) Grades \(q^{\text{ter}}\) Stufe ist die denkbar günstigste, die uns bislang entgegen getreten ist; für \(q=5\) und 7 giebt sie geradezu diejenigen Resolventen sechsten und achten Grades, die wir in I \Go{de-f-I-640}{p. 640} (7) und \Go{de-f-I-747}{p. 747} (4) diesen Stufen als einfachste überhaupt existierende Resolventen zuwiesen.

Um Gleichung (3) in eine solche von der Dimension Null umzusetzen, substituiere man
\[y=x\Delta^{\frac{q-1}{12}}=\sqrt[12]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}{\Delta(\omega_1, \omega_2)}} \tag{4}\]
und findet für \(y\) die Gleichung:
\[y^{q+1}+\frac{G_1(g_2, g_3)}{\Delta^{\lambda_1-\frac{q-1}{12}}}\cdot y^q+\cdots+\frac{G_q(g_2, g_3)}{\Delta^{\lambda_q-q\cdot\frac{q-1}{12}}}\cdot y+c=0. \tag{5}\]
Da haben wir offenbar eine Fallunterscheidung für \(q\) modulo 12 zu treffen: Für \(q\equiv 1, \Mod{12}\) sind die Coefficienten von (5) rational in \(g_2\), \(g_3\); ist aber \(q\equiv 5, 7\) oder endlich 11, so findet sich bez. noch \(\sqrt[3]{\Delta}\), \(\sqrt{\Delta}\) oder endlich zugleich \(\sqrt[3]{\Delta}\) und \(\sqrt{\Delta}\). Da die Coefficienten übrigens von der Dimension Null sind und im Nenner nur eine Potenz von \(\Delta\) steht, so folgt: \emph{Je nachdem \(q\equiv 1,\penalty300  5,\penalty300  7,\penalty300  11,\penalty300  \Mod{12}\) ist, sind} \NFolio{II}{79}\emph{die Coefficienten von \((5)\) bez. rational und ganz in \(J\), \(\sqrt[3]{J}\), \(\sqrt{J-1}\) oder endlich in \(\sqrt[3]{J}\) und \(\sqrt{J-1}\) zusammengenommen.} Hiermit haben sich eine Reihe weiterer Einzeleigenschaften der Gleichungen des \Go{de-2-4-2-s12}{§ 12} unter allgemeine Regeln subsumieren lassen.

Endlich gedenken wir noch einer dritten Gestalt der Gleichung (3), derjenigen nämlich, die durch die Substitution
\[z=x\Delta^{\frac{q}{12}}=\sqrt[12]{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)} \tag{6}\]
entspringt. Wir erhalten
\[z^{q+1}+\Delta^{\frac{q}{12}-\lambda_1}G_1z^q+\Delta^{2\frac{q}{12}-\lambda_2}G_2z^{q-1}+\cdots+c\Delta^{\frac{q+1}{12}}=0, \tag{7}\]
und hier ist das Wichtige, dass die Exponenten \(\frac{\nu q-12\lambda_\nu}{12}\) von \(\Delta\) durchgehends \emph{positive} Zahlen sein müssen, da \(z\) eine \emph{ganze} algebraische Modulform ist. Um (7) noch etwas zweckmässiger zu schreiben, bestimmen wir die ganze Zahl \(\varkappa_\nu\) durch die Bedingungen:
\[\nu q-12\lambda_\nu\equiv\varkappa_\nu, \Mod{12},\quad 0\leqq\varkappa_\nu<12 \tag{8}\]
und schreiben zugleich \(\Delta^{\frac{\nu q-12\lambda_\nu-\varkappa_\nu}{12}}G_\nu(g_2, g_3)=G_\nu'(g_2, g_3)\); es geht dann (7) über in:
\[z^{q+1}+\Delta^{\frac{\varkappa_1}{12}}G_1'z^q+\Delta^{\frac{\varkappa_2}{12}}G_2'z^{q-1}+\cdots+c\Delta^{\frac{q+1}{12}}=0. \tag{9}\]

Die Dimension des \((\nu+1)^{\text{ten}}\) Coefficienten \(\Delta^{\frac{\varkappa_\nu}{12}}G_\nu'\) in den \(\omega_1\), \(\omega_2\) ist \(-\nu\); ist also \(G_\nu'\) von der Dimension \(-\delta_\nu\), so haben wir die Gleichung \(\delta_\nu=\nu-\varkappa_\nu\). Hiermit haben wir einen interessanten formentheoretischen Ansatz für (9) gewonnen, wobei es insbesondere ins Gewicht fällt, dass alle diejenigen \(G_\nu'\) identisch verschwinden müssen, für welche \(\delta_\nu\) nicht eine der Zahlen \(0,\penalty300  4,\penalty300  6,\penalty300  8,\penalty300  \ldots\) ist. So erhalten wir z. B. im Falle \(q=12h+5\) als Anfangswerte \(\varkappa_1=5\), \(\varkappa_2=10\), \(\varkappa_3=3, \ldots\), \(\delta_1=-4\), \(\delta_2=-8\), \(\delta_3=0, \ldots\) und finden solcherweise sogleich den auf die Form (3) umgerechneten Ansatz:
\[\begin{aligned} & x^{q+1}+\frac{\alpha}{\Delta^{3h+1}}x^{q-2}+\frac{\beta g_2}{\Delta^{5h+2}}x^{q-4}+\frac{\gamma}{\Delta^{6h+2}}x^{q-5}+\frac{\delta g_2}{\Delta^{8h+3}}x^{q-7} \\ & \quad +\frac{\varepsilon}{\Delta^{9h+3}}x^{q-8}+\frac{\zeta g_2^2}{\Delta^{10h+4}}x^{q-9}+\frac{\eta g_2}{\Delta^{11h+4}}x^{q-10}+\cdots \\ & \quad\quad +\frac{\vartheta}{\Delta^{12h^2+10h+2}}=0, \end{aligned} \tag{10}\]
wobei die \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) numerische Factoren sind. Für den einfachsten \NFolio{II}{80}Fall \(h=0\) finden wir unsere alte Resolvente sechsten Grades wieder, die in der That die Gestalt besass (cf. I \Go{de-f-I-640}{p. 640} (7)):
\[x^6+\frac{\alpha}{\Delta}x^3+\frac{\beta g_2}{\Delta^2}x+\frac{\gamma}{\Delta^2}=0. \tag{11}\]
Für die Berechnung der numerischen Coefficienten in (10) könnte man wieder dieselben Regeln verwerten, die wir bereits bei den Teilungsgleichungen u. s. w. auseinandersetzten. Inzwischen versparen wir die Besprechung von weiteren Einzelbeispielen bis in den nächsten Abschnitt, wo wir mit erneuten Hülfsmitteln und unter erweiterten Gesichtspunkten den hier in Rede stehenden Resolventen wieder begegnen werden.~---

Welche Besonderheiten den nun gegebenen Entwicklungen gegenüber für den Fall \(n=q^2\) eintreten, wird man sofort ergänzen. Wir haben hier vor allen Dingen
\[x=\sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q^2}\right)}{\Delta^{q^2}(\omega_1, \omega_2)}} \tag{12}\]
als Wurzel einer Resolvente \((q^2+q)^{\text{ten}}\) Grades zu setzen, den einzigen Fall \(q=3\) ausgenommen. Die Coefficienten dieser Resolvente sind rational in \(g_2\), \(g_3\) und besitzen dieselbe Form, die wir bereits in (3) kennen lernten. Da \(q^2\equiv 1\Mod{24}\) ist, so werden die Coefficienten der (5) entsprechenden Resolvente nullter Dimension \emph{ohne jene Fallunterscheidung rationale ganze Functionen von \(J\).} Für \(q^2=25\) ergiebt sich übrigens die fertige Gleichung in der zuletzt gemeinten Gestalt zufolge (9) \Go{de-f-II-74}{p. 74} unmittelbar aus jenen Relationen, welche Hr. Gierster l. c. für diese Ordnung berechnet hat.

\SecHead{\SecMark{2-4-2-s15}{§ 15. Historische Notizen über die zur ersten Stufe adjungierten Transformationsgleichungen}}{§ 15.}{Historische Notizen über die zur ersten Stufe adjungierten Transformationsgleichungen.}
Auf die Betrachtung der Transformationsgleichungen (3) etc. wurden die Herren \Name{Kiepert} und \Name{Klein} von verschiedenen Seiten aus ungefähr zu der gleichen Zeit geführt. Unter den Arbeiten von Hrn. Kiepert (die von der Theorie der doppeltperiodischen Functionen ausgehen und ausgedehnten Gebrauch von den Gleichungen (10) \Go{de-f-II-68}{p. 68} sowie von analogen Relationen machen) ist zunächst zu nennen diejenige über \emph{Auflösung der Gleichungen fünften Grades} (Göttinger Nachrichten 1878 oder auch Crelle's Journal Bd. 87), wo der Fall \(n=5\) behandelt wird, dann drei Arbeiten „\emph{Zur Transformationstheorie der elliptischen Functionen}“ (Crelle's Journal Bd. 87 und 88, 1879; Bd. 95, \NFolio{II}{81}1883), die den Fall einer beliebigen Primzahl betreffen. In der bereits auf \Go{de-f-II-9}{p. 9} des vorliegenden Bandes genannten Arbeit „\emph{Über Teilung und Transformation der elliptischen Functionen}“ (Math. Ann. Bd. 26, 1885) dehnt Hr. Kiepert seine Untersuchungen auf die allgemeinen Gleichungen aus, welche für den Fall eines beliebigen Transformationsgrades an Stelle der Gleichung (5) treten, und entwickelt insbesondere die Theorie der im Falle eines Primzahlquadrates auftretenden Gleichungen (12). Unter den Arbeiten \Name{Klein}'s kommt ausser der zu Anfang des Kapitels genannten (in welcher alle vorstehend für die Fälle \(n=5, 7, 13\) entwickelten Überlegungen mitgeteilt sind) noch ein an Hrn. Brioschi gerichteter Brief vom 30. Dec. 1878 in Betracht\Fn{Abgedruckt in den Rendiconti del Istituto Lombardo vom 2. Januar 1879, sowie in den Math. Ann. Bd. 15, p. 86--88. Vorläufige Untersuchungen über die in Rede stehenden Gleichungen hatte Hr. \Name{Brioschi} kurz vorher im neunten Bande der Annali di matematica (ser. 2) gegeben: „\emph{Sopra una classe di equazioni modulari}“ (Nov. 1878). Übrigens ist die Transformationsgleichung achten Grades für \(n=7\) in ihrer \Go{de-f-II-61}{p. 61} mitgeteilten ursprünglichen Gestalt sowie auch in der Gestalt (6) \Go{de-f-II-73}{p. 73} von Hrn. \Name{Klein} zuerst in zwei der Erlanger Societät vorgelegten Noten vom März und Mai 1878 veröffentlicht worden.}, in welchem Hr. \Name{Klein} insbesondere den vorhin an Gleichung (9) geknüpften formentheoretischen Ansatz bespricht, auch die Gleichung für \(n=11\) zum ersten Male mitteilt\Fn{Hr. Kiepert hat in seinen citierten Arbeiten eine grosse Reihe weiterer Zahlenbeispiele gegeben, so in Bd. 87 und 95 des Journals die Gleichungen (5) für \(n=17\), 19 und 23, in Bd. 26 der Annalen die Gleichung (12) für \(n=25\) und 49.}. Ausgeführt wurden die in diesem Briefe berührten Ideen sodann von Hrn. \Name{Hurwitz} in dessen oft genannter Arbeit „\emph{Grundlagen einer independenten Theorie der elliptischen Modulfunctionen und Theorie der Multiplicatorgleichungen erster Stufe}“ (Math. Ann. 18, 1881); es wird dort die Gleichung (5) für den Fall eines beliebigen zu 12 relativ primen \(n\) betrachtet, und zwar ist im Gegensatz zu den von uns soeben durchgeführten Überlegungen die Methode die, dass die ursprüngliche und transformierte zwölfte Wurzel der Discriminante, \(\sqrt[12]{\Delta}\), in ihrem Verhalten gegenüber beliebigen Modulsubstitutionen untersucht wird. Dabei wird insbesondere das Verhalten der Transformationsgleichung für \(J=0\) und \(J=1\) erläutert. --- Die Benennung „Multiplicatorgleichung erster Stufe“, welche im Titel der Hurwitz'schen Arbeit auftritt und auch von Hrn. \Name{Klein} gebraucht wird, bezieht sich darauf, dass bei der Transformation \(n^{\text{ter}}\) Ordnung des in \Name{Weierstrass}'scher Form vorgelegten elliptischen Integrals erster Gattung, nach Normierung des Integrals durch Zufügung des Factors \(\sqrt[12]{\Delta}\), der Quotient \(\sqrt[12]{\frac{\overline{\Delta}}{\Delta}}\) in der That die Bedeutung des „Multiplicators“ \NFolio{II}{82}bekommt. Ein näheres Eingehen auf die hiermit gemeinte Auffassung bleibt an gegenwärtiger Stelle ausgeschlossen, insofern dieselbe den leitenden Gesichtspunkten unserer Darstellung fremd ist; es muss genügen, dass wir diesbezüglich auf die Abhandlung von \Name{Klein} in Bd. 14 der Mathematischen Annalen und wegen der analogen, in der \Name{Jacobi}'schen Theorie auftretenden Gleichungen auf die Lehrbücher über elliptische Functionen verweisen\Fn{Vgl. insbesondere \Name{Königsberger}, \emph{Vorlesungen über die Theorie der elliptischen Functionen,} Leipzig 1874, sowie die Monographie von \Name{Joubert}, \emph{Sur les équations qui se rencontrent dans la théorie de la transformation des fonctions elliptiques,} Paris 1876. An letzterer Stelle wird das besondere Verhalten, welches die Primzahlquadrate in dieser Theorie zeigen, zum ersten Male erwähnt.}. Diese letzteren Gleichungen bezeichnet Hr. \Name{Klein} im Sinne unseres allgemeinen gruppentheoretischen Schemas als Multiplicatorgleichungen zweiter Stufe. Übrigens werden wir den in Rede stehenden Gleichungen, wie schon bemerkt, im nächsten Abschnitte noch einmal begegnen und wesentliche Eigenschaften derselben, für die uns jetzt noch der Ansatz fehlt, kennen lernen. Auch stellen wir dort alle Mittel zur Verfügung, die Gleichung (5), welche sich ja nur auf Primzahltransformation bezieht, für beliebige Ordnungen \(n\) zu verallgemeinern.

Die Transformationsgleichung (9) für die zwölfte Wurzel aus \(\Delta\) nannten wir der ersten Stufe adjungiert; eigentlich ist sie eine zur \emph{zwölften} Stufe gehörige Gleichung. Indem wir aber hierauf Gewicht legen, entspringt der Satz, dass auch für Moduln höherer Stufe unter Umständen Transformationsgleichungen \(\psi^{\text{ten}}\) Grades existieren können, und dass dieselben gelegentlich einfacher ausfallen, als die Gleichungen der ersten Stufe. Zu der gleichen Bemerkung führt die Theorie der \Name{Jacobi}'schen Multiplicatorgleichungen, die wir gerade im Vorbeigehen streiften. Von diesem Gesichtspunkte geleitet, werden wir jetzt principiell die Transformation \(n^{\text{ter}}\) Ordnung \emph{höherer} Stufe zu betrachten haben.

\clearpage
\UnitStart{2-4-3}{3}{IV, 3. Allgemeine Grundlagen für die Transformation nter Ordnung beliebiger Modulfunctionen}{4}
\NFolio{II}{83}\ChapNo{Drittes Kapitel.}\ChapTitle{Allgemeine Grundlagen für die Transformation \(n^{\text{ter}}\) Ordnung beliebiger Modulfunctionen.}
Bei der Ausdehnung der Transformation \(n^{\text{ter}}\) Ordnung auf die höheren Stufen, sowie überhaupt auf algebraische Modulfunctionen und Modulformen ist die Gliederung der uns entgegentretenden Verhältnisse eine so mannigfaltige, dass das gegenwärtige Kapitel fast ganz allein einer allgemeinen Betrachtung derselben gewidmet ist. Die zu transformierenden algebraischen Moduln setzen wir vorerst als beliebige voraus und werden dann die durch ihre Transformation entspringenden Grössen und die für dieselben gültigen Relationen gruppentheoretisch und functionentheoretisch allgemein zu charakterisieren haben. Hierbei werden natürlich die von Bd. I her bekannten Congruenzmoduln vornehmlich Berücksichtigung finden müssen; aber wir verschieben die Einzelbetrachtung derselben, welche namentlich die Herstellung von Transformationsgleichungen für Congruenzmoduln höherer Stufe zum Ziel haben wird, bis in das folgende Kapitel. Das wesentlichste Fundament für die Entwicklungen dieses Kapitels, die übrigens in ihrer Gesamtheit erst neuerdings vom \Sp{Herausgeber} durchgeführt wurden, findet sich in der abstract gruppentheoretischen Erörterung der \Go{de-2-4-3-s3}{§§ 3} und 4, die wohl auch um ihrer allgemeinen Bedeutung willen einiges Interesse beanspruchen dürften. Zwei Untergruppen von endlichem Index in einer umfassenden Gruppe haben ihrerseits wieder eine Untergruppe von endlichem Index gemein, und es gilt in den beiden genannten Paragraphen, die hierbei eintretenden Verhältnisse allgemein und erschöpfend zu beschreiben, was unseres Wissens trotz der principiellen Bedeutung dieser Frage für die gesamte Gruppentheorie bislang noch nicht geschehen ist. Die Untersuchungen dieses Kapitels dürften aber auch deshalb ein besonderes Interesse für sich haben, weil durch dieselben ein allgemeines Schema geschaffen wird, in welches sich neben anderen, neuen Modulargleichungen, welche an die Theorie der regulären Körper anknüpfen, die seit \Name{Jacobi} in der \NFolio{II}{84}Theorie der elliptischen Functionen wiederholt und ausführlich betrachteten Modulargleichungen für die Wurzeln aus \(k\), \(k'\), sowie auch die von \Name{Schläfli} u. A. eingeführten Modulargleichungen für die Wurzeln aus \(kk'\) als specielle Fälle einordnen. Besondere Ausführungen hierüber folgen dann, wie schon bemerkt, erst im nächsten Kapitel.

\SecHead{\SecMark{2-4-3-s1}{§ 1. Allgemeiner Charakter einer transformierten Modulfunction}}{§ 1.}{Allgemeiner Charakter einer transformierten Modulfunction.}
Es sei \(z(\omega)\) eine willkürlich gewählte algebraische Modulfunction; die Untergruppe \(\Gamma_\mu\) des endlichen Index \(\mu\) umfasse alle Modulsubstitutionen, welche \(z(\omega)\) in sich überführen. Auf dem Polygon \(F_\mu\) sei \(z(\omega)\) eine \(\nu\)-wertige Function, und wir setzen noch ausdrücklich voraus, dass diese Function \(z(\omega)\) durch keine anderen linearen Substitutionen von \(\omega\) in sich transformierbar sein soll, als durch die Modulsubstitutionen, welche \(\Gamma_\mu\) bilden. Ein Repräsentantensystem dieser Untergruppe sei
\[1,\quad V_1,\quad V_2,\quad \ldots,\quad V_{\mu-1}, \tag{1}\]
und endlich sei die algebraische Relation zwischen \(z\) und \(J\) durch
\[z^\mu+R_1(J)\cdot z^{\mu-1}+\cdots+R_\mu(J)=0 \tag{2}\]
gegeben. Schaffen wir in (2) die Nenner der \(R(J)\) durch Multiplication mit einer geeigneten Grösse \(G(J)\) fort, so steigt \(J\) in der neuen Gestalt dieser Relation bis auf den \(\nu^{\text{ten}}\) Grad.

Indem wir vorab einzig von \emph{eigentlicher} Transformation \(n^{\text{ter}}\) Ordnung handeln, diese aber sogleich in allgemeinster Gestalt einführen wollen, schreiben wir:
\[R(\omega)=\frac{a\omega+b}{c\omega+d},\quad ad-bc=n, \tag{3}\]
\emph{wobei \(a\), \(b\), \(c\), \(d\) vier beliebige ganze Zahlen der Determinante \(n\), jedoch ohne einen allen gemeinsamen Teiler, sein sollen.} Aus \(z(\omega)\) entspringt vermöge der Substitution (3) der transformierte Modul:
\[z'(\omega)=z\left(\frac{a\omega+b}{c\omega+d}\right), \tag{4}\]
der im Bereich der positiven Halbebene, wie \(z(\omega)\) selbst, eine \emph{eindeutige} Function von \(\omega\) darstellt. Setzen wir jetzt aber \(J'(\omega)=J(R(\omega))\), so haben wir nach (2), sowie auf Grund des vorigen Kapitels (\Go{de-f-II-54}{p. 54}) die beiden Gleichungen:
\[\begin{gathered} z'^\mu+R_1(J')\cdot z'^{\mu-1}+\cdots+R_\mu(J')=0, \\ J'^\psi+G_1(J)\cdot J'^{\psi-1}+\cdots+G_\psi(J)=0, \end{gathered}\]
in deren letzter \(J\) wie \(J'\) bis auf den \(\psi^{\text{ten}}\) Grad steigt. Eliminieren wir jetzt aus diesen beiden Gleichungen \(J'\), so findet sich nach dem \NFolio{II}{85}Bézout'schen Theorem über den Grad der Resultante zweier algebraischen Gleichungen eine Relation:
\[z'^{\mu\psi}+r_1(J)\cdot z'^{\mu\psi-1}+\cdots+r_{\mu\psi}(J)=0, \tag{5}\]
deren linke Seite wir kurz \(f(z', J)\) nennen wollen. Setzen wir die linke Seite von (5) in eine ganze Function von \(z'\) und \(J\) um, so steigt \(J\) in derselben bis auf den Grad \(\nu\psi\).

Zufolge (5) ist \(z'\) eine algebraische Function von \(J\); da überdies \(z'\) eindeutig in \(\omega\) ist, \emph{so erkennen wir im transformierten Modul \(z'(\omega)\) sofort eine algebraische Modulfunction}, deren Gruppe \(\Gamma_{\mu'}\) heissen mag. \emph{Der Index \(\mu'\) derselben ist \(\leqq \mu\psi\), je nachdem die in} (5) \emph{gewonnene Relation irreducibel oder reducibel ist.} Diesen letzteren Gegenstand werden wir ausführlicher zu untersuchen haben; vorab noch folgende allgemeine Betrachtung:

Da \(z'\) in (5) auf den Grad \(\mu\psi\) steigt, so können wir durch Transformation \(n^{\text{ter}}\) Ordnung in der gekennzeichneten Weise von \(z(\omega)\) aus insgesamt \(\mu\psi\), und zwar (wie man gleich sehen wird) \(\mu\psi\) im allgemeinen verschiedene Modulfunctionen herstellen. Anders ausgedrückt lautet dies: \emph{Wenn man die Gesamtheit der Transformationen} (3) \emph{in Classen einteilt und in eine Classe immer solche \(R(\omega)\), \(R'(\omega)\), \(\ldots\) vereint, deren Zahlwerte bei beliebig gewähltem \(\omega\) bezüglich der \(\Gamma_\mu\) relativ äquivalent sind, so giebt es im ganzen \(\mu\psi\) Classen.} Indem aber die Wurzeln der schon vorhin gebrauchten Gleichung
\[z'^{\mu}+R_1(J')\cdot z'^{\mu-1}+\cdots=0\]
offenbar \(z(V_0R(\omega))\), \(z(V_1R(\omega))\), \(\ldots\), \(z(V_{\mu-1}R(\omega))\) sind, die \(V\) im Sinne von (1) gebraucht, so werden wir für die genannten \(\mu\psi\) Classen ein \emph{Repräsentantensystem} in
\[V_iR^{(k)}(\omega),\quad i=0, 1, \ldots, \mu-1;\quad k=0, 1, \ldots, \psi-1 \tag{6}\]
besitzen, wofern dabei die \(R\), \(R'\), \(\ldots\), \(R^{(\psi-1)}\) eines der im vorigen Kapitel für die Transformation \(n^{\text{ter}}\) Ordnung erster Stufe fixierten Repräsentantensysteme liefern.

Diese Betrachtungen übertragen sich auf die Modulformen ohne weiteres; wir schliessen hier zweckmässig so: Möge etwa die algebraische Modulform \(z(\omega_1, \omega_2)\) zu einer homogenen \(\Gamma_\mu\) gehören und dabei definiert sein durch:
\[z^{\mu}+R_1(g_2, g_3)\cdot z^{\mu-1}+\cdots+R_\mu(g_2, g_3)=0. \tag{7}\]
Durch Ausübung der Transformation \(R^{(k)}\) geht (7) über in:
\[z'^{\mu}+R_1(g_2^{(k)}, g_3^{(k)})\cdot z'^{\mu-1}+\cdots+R_\mu(g_2^{(k)}, g_3^{(k)})=0, \tag{8}\]
und solcher Gleichungen haben wir den \(\psi\) Werten von \(k\) entsprechend \NFolio{II}{86}insgesamt \(\psi\). Die Multiplication derselben führt auf eine Gleichung, die in den \(\psi\) Grössenpaaren \(g_2^{(k)}\), \(g_3^{(k)}\) symmetrisch ist; die Coefficienten dieser Gleichung sind somit Modulformen erster Stufe und als solche rationale Functionen von \(g_2\), \(g_3\). Es folgt also die (5) entsprechende Gleichung
\[z'^{\mu\psi}+r_1(g_2, g_3)\cdot z'^{\mu\psi-1}+\cdots+r_{\mu\psi}(g_2, g_3)=0, \tag{9}\]
die wir jetzt wieder \(f(z'; g_2, g_3)=0\) nennen, und an welche sich die bereits aus (5) gezogenen Folgerungen knüpfen. Sind übrigens die Coefficienten von (7) ganz, so gilt dasselbe für die Coefficienten von (9). Da ausserdem (5) aus (2) gerade so hätte hergestellt werden können, wie (9) aus (7), so bemerkt man sofort: \emph{Eine \Sp{ganze} Modulfunction oder -form giebt, transformiert, stets wieder eine \Sp{ganze} Modulfunction bez. -form.} Man sieht dies natürlich leicht auch vermöge einer directen Betrachtung der \(z'\) ein.

\SecHead{\SecMark{2-4-3-s2}{§ 2. Gruppe des transformierten Moduls z'. Reducibilität der Relation f(z', J)=0}}{§ 2.}{Gruppe des transformierten Moduls \(z'\). Reducibilität der Relation \(f(z', J)=0\).}
Die Relation \(f(z', J)=0\) des vorigen Paragraphen, oder auch allgemeiner gesagt, die Gleichung \(f(z'; g_2, g_3)=0\) ist unter Umständen reducibel, was wir jetzt näher zu untersuchen haben. Jedenfalls geht durch gewisse \(\psi\) Modulsubstitutionen die Relation (8) \Go{de-2-4-3-s1}{§ 1} in die \(\psi\) gleichberechtigten Relationen über, und solcherweise entspringen aus dem einzelnen \(z'\) sofort \(\psi\) gleichberechtigte. Natürlich können dann weiter diese \(\mu\) Systeme zu je \(\psi\) Moduln \(z'\) zu gewissen Abteilungen oder sogar insgesamt mit einander gleichberechtigt ausfallen, und wir haben als vorläufigen Satz: \emph{Ist die fragliche Relation nicht irreducibel, so zerfällt sie in solche irreducibele Bestandteile, deren Grade in \(z'\) durch \(\psi\) teilbare Zahlen sind.}

Zur näheren Untersuchung der in Rede stehenden Gleichung im Rationalitätsbereich \(g_2\), \(g_3\) bez. \(J\) betrachten wir insbesondere den Modul
\[z'(\omega)=z(R_0(\omega))=z(n\omega); \tag{1}\]
dadurch wird freilich unsere Betrachtung vorerst particularisiert, indes werden wir doch leicht von hier aus den allgemeinen Überblick gewinnen. Soll die Modulsubstitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) die Function (1) in sich transformieren, so muss zufolge der Gleichung
\[z\left(\frac{\alpha\cdot n\omega+\beta n}{\frac{\gamma}{n}\cdot n\omega+\delta}\right)=z(n\omega)\] \NFolio{II}{87}nach den über \(z\) gemachten Voraussetzungen \(\gamma\) eine durch \(n\) teilbare Zahl sein, worauf alsdann noch die weitere Bedingung hinzukommt, dass die Substitution:
\[v=\begin{pmatrix} \alpha, & \beta n \\ \gamma n^{-1}, & \delta \end{pmatrix} \tag{2}\]
der Gruppe \(\Gamma_\mu\) angehören soll. Ist auf der anderen Seite \(v'\) eine Operation der \(\Gamma_\mu\), die zugleich \(\beta\equiv 0\Mod{n}\) hat, so findet man durch Transformation mit \(R_0\) in \(R_0^{-1}v'R_0\) eine zu \(z'(\omega)\) gehörende Modulsubstitution.

Um also die gesamte zu \(z'(\omega)\) gehörende Gruppe zu gewinnen, werden wir auf diejenige Congruenzgruppe \(n^{\text{ter}}\) Stufe \(\Gamma_\psi'\) zurückgehen, welche durch \(\beta\equiv 0\) charakterisiert ist. Die gemeinsame Untergruppe von \(\Gamma_\psi'\) und \(\Gamma_\mu\) nennen wir \(\Gamma_\nu'\); ihr Index \(\nu\) wird offenbar ein gemeinsames Multiplum von \(\mu\) und \(\psi\) sein, etwa
\[\nu=\varkappa\cdot\frac{\mu\psi}{\tau}, \tag{3}\]
wo \(\tau\) der grösste gemeinsame Teiler von \(\mu\) und \(\psi\) ist, \(\varkappa\) aber eine nicht näher bestimmte ganze Zahl, für die man indes aufs leichteste die Bedingung \(0<\varkappa\leqq\tau\) feststellt. Ein zur gefundenen Gruppe gehörendes Polygon \(F_{\varkappa\cdot\frac{\mu\psi}{\tau}}'\) wird sich ersichtlich aus \(\frac{\varkappa\mu}{\tau}\) Polygonen \(F_\psi'\) oder auch aus \(\frac{\varkappa\psi}{\tau}\) Polygonen \(F_\mu\) aufbauen lassen.

Transformieren wir nunmehr durch \(R_0\), so geht jedes Polygon \(F_\psi'\), für sich genommen, in ein Polygon \(F_\psi\) der durch \(\gamma\equiv 0\Mod{n}\) definierten \(\Gamma_\psi\) über: \(F_\psi=R_0(F_\psi')\), das dann natürlich im allgemeinen noch keineswegs aus einer Anzahl \emph{ungeteilter} Moduldreiecke zusammengesetzt erscheint. \emph{Demgegenüber bemerke man für später, dass \(F_\mu'=R_0(F_\mu)\) keineswegs allgemein gleichfalls wieder das Polygon einer Untergruppe der Modulgruppe wird;} in der That haben ja nur die Operationen der \(\Gamma_\psi'\) die Eigenschaft, durch \(R_0\) wieder in Modulsubstitutionen transformiert zu werden. Transformieren wir jetzt \(F_{\varkappa\cdot\frac{\mu\psi}{\tau}}'\), so erhalten wir zufolge der entwickelten Überlegung ein aus \(\frac{\varkappa\mu}{\tau}\) Polygonen \(F_\psi\) bestehendes transformiertes Polygon \(F_{\varkappa\cdot\frac{\mu\psi}{\tau}}=R_0(F_{\varkappa\cdot\frac{\mu\psi}{\tau}}')\). \emph{Dieses aber ist nach unserer anfänglichen Entwicklung das Polygon der zu \(z'(\omega)\) gehörenden Gruppe, welch' letztere sich damit als eine Untergruppe}
\[\Gamma_{\varkappa\cdot\frac{\mu\psi}{\tau}}=R_0^{-1}\Gamma_{\varkappa\cdot\frac{\mu\psi}{\tau}}'R_0 \tag{4}\] \NFolio{II}{88}\emph{des Index \(\varkappa\cdot\frac{\mu\psi}{\tau}\) darstellt.} Dass diese \(\Gamma_{\varkappa\cdot\frac{\mu\psi}{\tau}}\) innerhalb der \(\Gamma_\psi\) eine Untergruppe des Index \(\frac{\varkappa\mu}{\tau}\) ist, erscheint unmittelbar klar. Aber, wie wir schon sagten, ist demgegenüber \(R_0^{-1}\Gamma_\mu R_0\) keine Untergruppe der Modulgruppe\Fn{Sofern nicht der particuläre Fall vorliegt, dass die Gruppe \(\Gamma_\mu\) in der \(\Gamma_\psi'\) enthalten ist.}; und es ist hier auch keineswegs stets die Existenz einer \(\Gamma_\mu'\) evident, die zur Gruppe (4) in demselben Verhältnis stände (d. h. sie als Untergruppe enthielte), wie die \(\Gamma_\mu\) zur \(\Gamma_{\varkappa\cdot\frac{\mu\psi}{\tau}}'\).

Als unmittelbare Folgerung unserer Überlegung enstspringt\Sic{k165}: \emph{\(z'(\omega)\) ist eine von \(\varkappa\cdot\frac{\mu\psi}{\tau}\) mit einander gleichberechtigten Modulfunctionen bez. Formen. Ist \(\varkappa=\tau\), so ist dieserhalb \(f(z', J)=0\) bez. \(f(z'; g_2, g_3)=0\) irreducibel; ist \(\varkappa<\tau\), so spaltet sich von \(f\) ein irreducibeler Factor des Grades \(\varkappa\cdot\frac{\mu\psi}{\tau}\) ab, der gleich Null gesetzt die Gleichung für \(z'\) liefert.}

Um aber genauer den Wert der hier auftretenden Zahl \(\varkappa\) (und zwar dann gleich allgemein für sämtliche irreducibele Factoren von \(f\)) zu untersuchen, müssen wir nunmehr den in Aussicht genommenen Excurs allgemein gruppentheoretischer Art einschalten.

\SecHead{\SecMark{2-4-3-s3}{§ 3. Excurs über ein allgemeines Princip der Gruppentheorie: Der Fall ausgezeichneter Untergruppen}}{§ 3.}{Excurs über ein allgemeines Princip der Gruppentheorie: Der Fall ausgezeichneter Untergruppen.}
Eine principielle Rolle spielte soeben, wie man gesehen hat, die gemeinsame Untergruppe der beiden Gruppen \(\Gamma_\mu\) und \(\Gamma_\psi'\). Um aber über diese Untergruppe das Genauere mitteilen zu können, wollen wir zunächst allgemein die Verhältnisse klarstellen, welche eintreten, sobald wir die gemeinsame Untergruppe zweier der Modulgruppe angehörender \(\Gamma_{\mu_1}\), \(\Gamma_{\mu_2}\) aufzusuchen haben. Die dazu nötige Überlegung hat übrigens, wie schon bemerkt, ganz allgemeine Bedeutung für die Theorie der unendlichen Gruppen.

Sehr einfach erledigt sich unsere Frage in dem Falle, dass \(\Gamma_{\mu_1}\) und \(\Gamma_{\mu_2}\) beide innerhalb der Gesamtgruppe \emph{ausgezeichnet} sind, wie wir jetzt zunächst annehmen wollen. Seien die Operationen von \(\Gamma_{\mu_1}\) durch 1, \(v_1\), \(v_2\), \(\ldots\), diejenigen der \(\Gamma_{\mu_2}\) durch 1, \(w_1\), \(w_2\), \(\ldots\) bezeichnet, so haben wir, da \(\Gamma_{\mu_i}\) ausgezeichnet ist, stets:
\[v_gw_h=w_hv_i,\quad w_kv_l=v_lw_m. \tag{1}\]
Unter Aufnahme des in I \Go{de-f-I-321}{p. 321} bezüglich einer ausgezeichneten Untergruppe eingeführten Aequivalenzzeichens folgt aus (1) für die \NFolio{II}{89}speciellen in diesen Formeln enthaltenen Substitutionen, indem wir die \(w\) resp. \(v\) mit 1 äquivalent setzen:
\[v_g\sim v_i, (\text{bez. }\Gamma_{\mu_2});\quad w_k\sim w_m, (\text{bez. }\Gamma_{\mu_1}).\FnM \tag{2}\]\FnT{Es gründet sich dieses Schlussverfahren auf den in I p. 320 (unten) ausgesprochenen Cursivsatz.}
Durch Combination von \(\Gamma_{\mu_1}\) und \(\Gamma_{\mu_2}\) entstehe die Gruppe \(\Gamma_\tau\), deren Index \(\tau\) jedenfalls ein gemeinsamer Teiler von \(\mu_1\), \(\mu_2\) ist. Vermöge (1) lässt sich jede Substitution dieser \(\Gamma_\tau\) auf die Form \(v_iw_k\) bringen, und da
\[V^{-1}v_iw_kV=V^{-1}v_iV\cdot V^{-1}w_kV=v_lw_m\]
ist, \emph{so besitzen wir auch in \(\Gamma_\tau\) eine in der Gesamtheit ausgezeichnete Untergruppe.} Sind die Classen\Fn{Cf. I \Go{de-f-I-360}{p. 360} u. f.} von \(\Gamma_{\mu_1}\), \(\Gamma_{\mu_2}\) bez. \(m_1\) und \(m_2\), so erkennt man die Classe \(t\) von \(\Gamma_\tau\) sofort als einen gemeinsamen Teiler von \(m_1\) und \(m_2\). Insbesondere folgt: \emph{Sind \(m_1\), \(m_2\) relative Primzahlen, so ist \(\Gamma_\tau\) die Gesamtgruppe;} und weiter: \emph{Ist \(\Gamma_{\mu_1}\) Congruenzgruppe, \(\Gamma_{\mu_2}\) aber durch Congruenzen nicht eingeschränkt, so ist \(\Gamma_\tau\) wieder die Gesamtgruppe.} Andernfalls müsste nämlich \(\Gamma_\tau\) Congruenzgruppe sein, insofern sie \(\Gamma_{\mu_1}\) in sich enthält, und müsste zugleich die Nichtcongruenzgruppe \(\Gamma_{\mu_2}\) umfassen.

Die Gruppe \(\Gamma_\tau\) reduciere sich, bezüglich \(\Gamma_{\mu_1}\) genommen, auf die endliche Gruppe \(G_{\frac{\mu_1}{\tau}}\), bezüglich \(\Gamma_{\mu_2}\) aber auf \(G_{\frac{\mu_2}{\tau}}\), was wir symbolisch ausdrücken durch:
\[\Gamma_\tau\sim G_{\frac{\mu_1}{\tau}}, (\text{bez. }\Gamma_{\mu_1});\quad \Gamma_\tau\sim G_{\frac{\mu_2}{\tau}}, (\text{bez. }\Gamma_{\mu_2}). \tag{3}\]
Ein Repräsentantensystem der \(\Gamma_\tau\) bezüglich \(\Gamma_{\mu_1}\) liefert die Substitutionen der \(G_{\frac{\mu_1}{\tau}}\); ist dabei als einzelne Substitution zunächst \(v_iw_k\) gewählt, so können wir hinterher an deren Stelle auf Grund von \(v_iw_k\sim w_k\), (bez. \(\Gamma_{\mu_1}\)) die Substitution \(w_k\) setzen. In entsprechender Weise können wir ein Repräsentantensystem der \(\Gamma_\tau\) bezüglich \(\Gamma_{\mu_2}\) durchgehends aus Operationen \(v\) zusammensetzen und mögen so insbesondere für unsere beiden Gruppen \(G\) die Operationen gewinnen:
\[\left\{\begin{aligned} &G_{\frac{\mu_1}{\tau}}: 1, w_1, w_2, \ldots, w_{\frac{\mu_1}{\tau}-1}, \\ &G_{\frac{\mu_2}{\tau}}: 1, v_1, v_2, \ldots, v_{\frac{\mu_2}{\tau}-1}. \end{aligned}\right. \tag{4}\]

Die gemeinsame Untergruppe von \(\Gamma_{\mu_1}\) und \(\Gamma_{\mu_2}\) sei \(\Gamma_\nu\); dieselbe ist gleichfalls ausgezeichnet, und ihre Classe ist das kleinste gemeinschaftliche \NFolio{II}{90}Vielfache von \(m_1\) und \(m_2\). \(\Gamma_\tau\) wird sich bezüglich der \(\Gamma_\nu\) auf eine endliche \(G_{\frac{\nu}{\tau}}\) reducieren, als deren Operationen wir ein Repräsentantensystem von \(\Gamma_\tau\) bezüglich \(\Gamma_\nu\) anzusetzen haben. Bemerke man in diesem Betracht, dass eine beliebige Operation \(w_gv_h\) der \(\Gamma_\tau\) folgenden Äquivalenzen genügt:
\[w_gv_h\sim w_iv_l\;(\text{bez. }\Gamma_{\mu_1}),\quad w_gv_h\sim w_mv_k\;(\text{bez. }\Gamma_{\mu_2});\]
in der ersten ist \(w_i\) eine bestimmte Operation aus der ersten Reihe (4), in der zweiten \(v_k\) eine bestimmte aus der zweiten Reihe (4); \(v_l\) und \(w_m\) dürfen dagegen willkürlich gewählt werden, und also nehmen wir \(v_l=v_k\) und \(w_m=w_i\). Dann ist
\[w_gv_h\sim w_iv_k\;(\text{bez. }\Gamma_{\mu_1}, \Gamma_{\mu_2}), 0\leqq i, k<\frac{\mu_1}{\tau}\text{ resp. }\frac{\mu_2}{\tau}, \tag{5}\]
und nun haben wir auf der andern Seite den Satz, dass
\[w_iv_k\sim w_rv_s\;(\text{bez. }\Gamma_{\mu_1}, \Gamma_{\mu_2})\]
für vier Substitutionen aus den Reihen (4) notwendig die Gleichungen \(i=r\) und \(k=s\) nach sich ziehen. Indem wir also alle \(\frac{\mu_1\mu_2}{\tau^2}\) Producte \(w_iv_k\) bilden, haben wir gerade ein Repräsentantensystem der \(\Gamma_\tau\) bezüglich \(\Gamma_\nu\) gebildet. Sonach erhalten wir den abschliessenden Satz: \emph{Die gemeinsame Untergruppe von \(\Gamma_{\mu_1}\) und \(\Gamma_{\mu_2}\) ist eine in der Gesamtheit ausgezeichnete \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) des Index \(\frac{\mu_1\mu_2}{\tau}\).}

Wir schliessen hier sogleich noch eine Reihe geometrischer Erläuterungen an, welche zur leichteren Erfassung unserer gruppentheoretischen Überlegungen wesentlich sind.

Die Gesamtgruppe reduciert sich bezüglich der ausgezeichneten \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) auf eine endliche Gruppe \(G_{\frac{\mu_1\mu_2}{\tau}}\), deren Operationen wir uns zweckmässig in einem parallelepipedischen Schema angeordnet denken können. Indem wir etwa, wie wir hierneben in \Go{de-fig-2-003}{Fig. 3} angedeutet haben, ein rechtwinkliges Coordinatensystem zu Grunde legen, mögen wir auf der positiven \(x\)-Axe im Ursprung \(w_0=1\) und sodann in gleichen Intervallen die weiteren \(\left(\frac{\mu_1}{\tau}-1\right)\) Operationen \(w_1\), \(w_2\), \(\ldots\), \(w_{\frac{\mu_1}{\tau}-1}\) auftragen, \NFolio{II}{91}hiernach aber in analoger Weise auf der positiven \(y\)-Axe die \(v_1\), \(v_2\), \(\ldots\), \(v_{\frac{\mu_2}{\tau}-1}\), worauf in der \(xy\)-Ebene die \(\frac{\mu_1\mu_2}{\tau^2}\) Operationen \(w_iv_k\) der \(G_{\frac{\mu_1\mu_2}{\tau^2}}\) Platz finden; dieselben genügen übrigens ersichtlich der Bedingung:
\[w_iv_k\sim v_kw_i, \left(\text{bez. }\Gamma_{\frac{\mu_1\mu_2}{\tau}}\right).\]
Ein Repräsentantensystem der Gesamtgruppe bezüglich \(\Gamma_\tau\) sei durch 1, \(u_1\), \(u_2\), \(\ldots\), \(u_{\tau-1}\) gegeben; diese \(\tau\) Operationen tragen wir dann entsprechend auf der \(z\)-Axe ab, um jetzt in der That die \(\frac{\mu_1\mu_2}{\tau}\) Operationen \(w_iv_ku_l\) der \(G_{\frac{\mu_1\mu_2}{\tau}}\) nach übersichtlichem Princip in der Gestalt eines Parallelepipedons angeordnet zu haben.

\Figure{2-003}{Fig.~3.}
Reducieren wir die Gesamtgruppe \(\Gamma\) bezüglich \(\Gamma_{\mu_1}\), so kommt die \(G_{\mu_1}\) der in der \(xz\)-Ebene des Schemas befindlichen Operationen \(w_iu_l\); reducieren wir \(\Gamma\) bezüglich \(\Gamma_{\mu_2}\), so kommt die \(G_{\mu_2}\) der in der \(yz\)-Ebene gelegenen \(v_ku_l\). Reducieren wir \(\Gamma\) bezüglich \(\Gamma_\tau\), so entspringt endlich die \(G_\tau\) der in der \(z\)-Axe stehenden Operation\Sic{k166} \(u_l\)\Fn{Alle diese Reductionen stellen sich jetzt im rechtwinkligen Coordinatensystem der \Go{de-fig-2-003}{Fig. 3} unter dem Bilde einfacher Projectionen auf Coordinatenebenen oder -axen dar.}. Demgegenüber bilden, wie schon vorhin angedeutet, die in der \(xy\)-Ebene, der \(x\)- und der \(y\)-Axe stehenden Operationen die Untergruppen \(G_{\frac{\mu_1\mu_2}{\tau^2}}\) bez. \(G_{\frac{\mu_1}{\tau}}\) und \(G_{\frac{\mu_2}{\tau}}\), welche den soeben in Betracht gekommenen Gruppen \(\Gamma_\tau\), \(\Gamma_{\mu_2}\), \(\Gamma_{\mu_1}\) bezüglich \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) zugeordnet sind.

Die hiermit zur Sprache gekommenen Anschauungen haben wir jetzt weiter zur vollen Erledigung unserer gruppentheoretischen Frage zu verwerten.

\SecHead{\SecMark{2-4-3-s4}{§ 4. Fortsetzung des gruppentheoretischen Excurses: Fall nicht-ausgezeichneter Untergruppen}}{§ 4.}{Fortsetzung des gruppentheoretischen Excurses: Fall nicht-ausgezeichneter Untergruppen.}
Sind uns zwei nicht-ausgezeichnete\Fn{Die nachfolgende Erörterung ist übrigens völlig allgemein und umfasst den Fall, dass eine oder gar beide vorgelegte Untergruppen ausgezeichnet sind, sogleich mit.} Untergruppen der Modulgruppe \(\Gamma\) gegeben, so gehen wir zur Erledigung unserer Frage nach dem gemeinsamen Bestandteile beider auf den Satz zurück, dass in jeder Untergruppe von endlichem Index eine in der Gesamtheit ausgezeichnete \NFolio{II}{92}Untergruppe von gleichfalls endlichem Index sich findet (cf. I \Go{de-f-I-327}{p. 327}). So nehmen wir unter voller Aufrechterhaltung der Bezeichnungen des vorigen Paragraphen als die beiden vorgelegten Gruppen \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) und \(\Gamma_{\frac{\mu_2}{\sigma_2}}\), während die beiden zugehörigen ausgezeichneten Untergruppen \(\Gamma_{\mu_1}\), \(\Gamma_{\mu_2}\) sein sollen. Selbstverständlich sind dabei \(\sigma_1\), \(\sigma_2\) Teiler von \(\mu_1\) bez. \(\mu_2\), und zwar wird man im allgemeinen die letzteren ausgezeichneten Untergruppen so wählen, dass ihr Index ein möglichst niedriger ist; für die folgenden Betrachtungen ist dies indes nicht wesentlich.

Der gemeinsame Bestandteil von \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) und \(\Gamma_{\frac{\mu_2}{\sigma_2}}\) enthält \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) in sich; statt nun sogleich die gesuchte Gruppe selbst in Betracht zu ziehen, wollen wir vorab diejenige endliche Gruppe aufsuchen, auf welche sie sich bez. \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) reduciert. Nun wird sich \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) bez. \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) auf eine \(G_{\frac{\sigma_1\mu_2}{\tau}}\) reducieren, und da müssen wir uns des genaueren die Lage der \(\frac{\sigma_1\mu_2}{\tau}\) Operationen dieser Gruppe im Schema des vorigen Paragraphen veranschaulichen. \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) enthält \(\Gamma_{\mu_1}\), und eben deshalb werden die \(\frac{\sigma_1\mu_2}{\tau}\) Operationen der \(G_{\frac{\sigma_1\mu_2}{\tau}}\) gerade \(\sigma_1\), zur \(y\)-Axe parallele, Transversalen unseres Schemas ganz erfüllen. Auf der anderen Seite bedeutet dies: \emph{\(\Gamma_{\frac{\mu_1}{\sigma_1}}\) reduciert sich bezüglich \(\Gamma_{\mu_1}\) auf eine \(G_{\sigma_1}\) von \(\sigma_1\) Operationen \(w_iu_k\), die also sämtlich in der \(xz\)-Ebene gelegen sind und eine Untergruppe der dortselbst gelagerten \(G_{\mu_1}\) bilden, auf welch' letztere sich die Gesamtheit \(\Gamma\) bez. \(\Gamma_{\mu_1}\) reduciert.} Als Untergruppe dieser \(G_{\mu_1}\) kennen wir bereits die \(G_{\frac{\mu_1}{\tau}}\sim\Gamma_{\mu_2}\) (bez. \(\Gamma_{\mu_1}\)) und benennen fortan als \(G_{\frac{\sigma_1}{s_1}}\) die gemeinsame Untergruppe von \(G_{\sigma_1}\) und \(G_{\frac{\mu_1}{\tau}}\); sie wird aus denjenigen Operationen \(w_iu_k\) von \(G_{\sigma_1}\) bestehen, in denen insbesondere \(u_k=1\) ist. Wir behaupten dann: \emph{\(G_{\sigma_1}\) giebt, nun auch noch bezüglich \(\Gamma_{\mu_2}\) reduciert, eine Untergruppe \(G_{s_1}\) von derjenigen \(G_\tau\), welche die \(z\)-Axe unseres Schemas erfüllt;} legen wir dabei durch die \(s_1\) von \(G_{s_1}\) auf der \(z\)-Axe eingenommenen Punkte Parallele zu\Sic{k167} \(x\)-Axe, so entfallen auf jede derselben \(\frac{\sigma_1}{s_1}\) Operationen der \(G_{\sigma_1}\).

Man wolle nämlich zum Belege dieser Behauptung die Aequivalenz:
\[w_gu_h\cdot w_iu_k\sim w_lu_m, (\text{bez. }\Gamma_{\mu_1})\]
mit Hülfe der jedenfalls bestehenden Gleichung \(u_hw_i=w_nu_h\) in
\NFolio{II}{93}\[u_hu_ku_m^{-1}\sim w_n^{-1}w_g^{-1}w_l, (\text{bez. }\Gamma_{\mu_1})\]
umsetzen, welche auch noch bez. \(\Gamma_\tau\) reduciert
\[u_hu_ku_m^{-1}\sim 1,\quad u_hu_k\sim u_m\;(\text{bez. }\Gamma_\tau)\]
liefert. Es liegt darin der Satz begründet: Beliebige zwei Operationen aus zwei bestimmten Horizontalreihen der \(xz\)-Ebene geben, in vorgeschriebener Folge combiniert, eine Operation aus einer bestimmten dritten Horizontalreihe\Fn{Man denke sich in der That, wie \Go{de-fig-2-003}{Fig. 3} andeutet, die \(z\)-Axe senkrecht gerichtet; übrigens drückt der gerade ausgesprochene Satz, wie man leicht bemerkt, nichts anderes aus, als dass \(G_{\frac{\mu_1}{\tau}}\) ausgezeichnete Untergruppe von \(G_{\mu_1}\) ist.}. Nunmehr folgt auf Grund einer schon öfter durchgeführten Überlegung: Beteiligt sich überhaupt eine Horizontalreihe der \(xz\)-Ebene an unserer \(G_{\sigma_1}\), so liefert sie für dieselbe gerade \(\frac{\sigma_1}{s_1}\) Operationen und nicht mehr; damit ist aber unsere obige Behauptung im vollen Umfange dargethan. Man wolle sich übrigens sogleich noch folgende, unmittelbar einleuchtende Definition der Gruppe \(G_{s_1}\) anmerken: \emph{Wenn man \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) bezüglich der ausgezeichneten \(\Gamma_\tau\) reduciert} (ohne dass natürlich \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) die \(\Gamma_\tau\) in sich zu enthalten brauchte), \emph{so entspringt die Untergruppe \(G_{s_1}\) von \(G_\tau\):}
\[\Gamma_{\frac{\mu_1}{\sigma_1}}\sim G_{s_1}, (\text{bez. }\Gamma_\tau). \tag{1}\]

Völlig analoge Betrachtungen gelten für die \(\Gamma_{\frac{\mu_2}{\sigma_2}}\), die sich bezüglich \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) auf die Gruppe \(G_{\frac{\sigma_2\mu_1}{\tau}}\) reduciere, während sie andrerseits bezüglich \(\Gamma_\tau\) auf \(G_{s_2}\) führen möge:
\[\Gamma_{\frac{\mu_2}{\sigma_2}}\sim G_{s_2}, (\text{bez. }\Gamma_\tau). \tag{2}\]
Die \(\frac{\sigma_2\mu_1}{\tau}\) Operationen der \(G_{\frac{\sigma_2\mu_1}{\tau}}\) füllen gewisse \(\sigma_2\) Transversalen des Schemas, die mit der \(x\)-Axe desselben parallel laufen, vollständig aus, und zwar werden sich diese Transversalen zu je \(\frac{\sigma_2}{s_2}\) in den \(s_2\) durch die Operationen \(u\) der \(G_{s_2}\) angezeigten Horizontalebenen finden.

Die gemeinsame Untergruppe von \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) und \(\Gamma_{\frac{\mu_2}{\sigma_2}}\), um welche es uns eigentlich zu thun ist, reduciert sich nun bezüglich \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) offenbar auf die gemeinsame Untergruppe der eben betrachteten \(G_{\frac{\sigma_1\mu_2}{\tau}}\) und \(G_{\frac{\sigma_2\mu_1}{\tau}}\). \NFolio{II}{94}Sei also \(G_t\) die gemeinsame Untergruppe von \(G_{s_1}\) und \(G_{s_2}\) (so dass \(t\) gemeinsamer Teiler von \(s_1\) und \(s_2\) sein wird); alsdann werden nur in den \(t\) durch die Operationen von \(G_t\) angezeigten Horizontalebenen zugleich Operationen von \(G_{\frac{\sigma_1\mu_2}{\tau}}\) und \(G_{\frac{\sigma_2\mu_1}{\tau}}\) sich finden, und zwar offenbar jedesmal \(\frac{\sigma_1\sigma_2}{s_1s_2}\). Insgesamt ist also den \(G_{\frac{\sigma_1\mu_2}{\tau}}\) und \(G_{\frac{\sigma_2\mu_1}{\tau}}\) eine \(G_{\frac{t\sigma_1\sigma_2}{s_1s_2}}\) gemein, und da \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) sowohl in \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) wie \(\Gamma_{\frac{\mu_2}{\sigma_2}}\) enthalten ist, so entspringt der Satz: \emph{Die gemeinsame Untergruppe der beiden vorgelegten Gruppen \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) und \(\Gamma_{\frac{\mu_2}{\sigma_2}}\) ist eine \(\Gamma_{\frac{\mu_1\mu_2s_1s_2}{\sigma_1\sigma_2\tau t}}\) des endlichen Index \(\frac{\mu_1\mu_2s_1s_2}{\sigma_1\sigma_2\tau t}\).}

Bei der Ableitung dieses Resultates setzten wir, wie schon bemerkt, keineswegs voraus, dass \(\Gamma_{\mu_1}\) und \(\Gamma_{\mu_2}\) die umfassendsten in der Gesamtheit ausgezeichneten Untergruppen sein sollten, die sich in den beiden vorgelegten Gruppen finden. Wenn es also zweckmässig ist, dürfen wir ohne Änderung der voraufgehenden Entwicklung und ihres Resultates unter \(\Gamma_{\mu_1}\), \(\Gamma_{\mu_2}\) auch andere als die umfassendsten Untergruppen ihrer Art verstehen. Sobald übrigens \(\Gamma_\tau\) die Gesamtgruppe ist, haben die Zahlen \(s_1\), \(s_2\), \(t\), \(\tau\) den Wert 1, und also haben wir z. B. die besonderen Sätze: \emph{Sind die Classen der beiden vorgelegten Untergruppen gegen einander relativ prim, oder auch, ist die eine unter ihnen eine Congruenzgruppe, die andere aber nicht, so ist der Index ihrer gemeinsamen Untergruppe gleich dem Producte der Indices der beiden gegebenen Gruppen.} Demgegenüber kommen die voraufgehend entwickelten Vorstellungen im vollen Umfange in den Fällen \(\tau>1\) zur Geltung.

\SecHead{\SecMark{2-4-3-s5}{§ 5. Erledigung der Frage nach der Gleichberechtigung der transformierten Moduln z'(ω)}}{§ 5.}{Erledigung der Frage nach der Gleichberechtigung der transformierten Moduln \(z'(\omega)\).}
Mit Hülfe der nun gewonnenen Sätze können wir jetzt die Untersuchung der \Go{de-2-4-3-s1}{§§ 1}, 2 leicht zum Abschluss bringen. Es handelte sich darum zu entscheiden, in welche irreducibelen Factoren die linke Seite der Gleichung \(f(z', J)=0\) für die \(\mu\psi\) transformierten Moduln \(z'\) zerfällt\Fn{Wir betrachten hier der Kürze halber nur Modulfunctionen, keine Formen.}. \(\Gamma_\mu\) war die Gruppe von \(z(\omega)\); wir müssen indes, um einen beliebigen unter den irreducibelen Factoren zu fassen, von irgend einer mit \(\Gamma_\mu\) gleichberechtigten \(\Gamma_\mu^{(i)}\) ausgehen, zu welcher der mit \(z(\omega)\) gleichberechtigte Modul \(z_i(\omega)\) gehöre. Die zur Modulfunction \(z_i(n\omega)\) gehörende Untergruppe hatte den nämlichen Index, wie die gemeinsame Untergruppe von \(\Gamma_\mu^{(i)}\) und \(\Gamma_\psi'\). Um denselben zu bestimmen, \NFolio{II}{95}benennen wir durch \(\Gamma_{\sigma\mu}\) die umfassendste in der Gesamtheit ausgezeichnete Untergruppe, die sich in \(\Gamma_\mu^{(i)}\) findet, und die offenbar dieselbe ist für alle \(\Gamma_\mu\), \(\Gamma_\mu'\), \(\ldots\). Wir nehmen ferner als in \(\Gamma_\psi'\) enthaltene ausgezeichnete Untergruppe die Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe und müssen dementsprechend die Gruppe \(\Gamma_\tau\) des vorigen Paragraphen hier als diejenige ausgezeichnete Congruenzgruppe \(n^{\text{ter}}\) Stufe von möglichst grossem Index erklären, die \(\Gamma_{\sigma\mu}\) enthält. Wir haben also, um es zusammenzufassen, für die Bezeichnungen des vorigen Paragraphen hier folgende specielle Bedeutung:
\[\sigma_1=\sigma,\quad \mu_1=\sigma\mu,\quad \sigma_2=\frac{1}{2}n\varphi(n),\quad \mu_2=\frac{1}{2}n\varphi\psi, \tag{1}\]
während im übrigen
\[\Gamma_\mu^{(i)}\sim G_{s_1^{(i)}},\quad \Gamma_\psi'\sim G_{s_2}\;(\text{bez. }\Gamma_\tau) \tag{2}\]
sein soll und die gemeinsame Untergruppe von \(G_{s_1^{(i)}}\) und \(G_{s_2}\) durch \(G_{t_i}\) bezeichnet werden möge. Es folgt dann als unmittelbare Anwendung vom Hauptsatz des vorigen Paragraphen: \emph{Derjenige irreducibele Bestandteil von \(f(z', J)=0\), welcher \(z_i'\) genügt, besitzt in \(z'\) den Grad:}
\[\frac{\mu\psi s_1^{(i)}s_2}{\tau t_i}. \tag{3}\]

So oft also die Gruppe \(\Gamma_\mu\) von \(z(\omega)\) in Bezug auf \(n\) keinerlei einschränkenden Congruenzbedingungen unterliegt, was insbesondere immer dann eintritt, wenn die Classe \(m\) von \(\Gamma_\mu\) relativ prim zum Transformationsgrad \(n\) ist, wird \(\tau=1\) und eben deshalb auch \(s_1^{(i)}=s_2=t_i=1\). \emph{In allen diesen Fällen ist die Relation \(\mu\psi^{\text{ten}}\) Grades \(f(z', J)=0\) irreducibel oder (anders ausgedrückt) alle \(\mu\psi\) transformierten Modulfunctionen \(z'(\omega)\) sind mit einander gleichberechtigt.}

Demgegenüber tritt eine grössere Reihe verschiedener Möglichkeiten ein, \emph{so oft \(\Gamma_\mu\) Untergruppe einer Congruenzgruppe \(n^{\text{ter}}\) Stufe ist.}

Als Beispiel für den letzteren Fall setzen wir etwa \(\Gamma_\mu\) mit der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe selbst identisch; alsdann haben wir
\[\mu=\tau, s_1^{(i)}=t_i=1, s_2=\frac{1}{2}n\varphi(n),\]
und demgemäss wird die Relation \(f(z', J)=0\) in \(\psi\) irreducibele Gleichungen des Grades \(\frac{1}{2}n\varphi\psi\) zerfallen. Im Specialfalle \(n=2\) (wo eine bekannte Modification der eben angegebenen Zahlen eintritt) haben wir drei Relationen sechsten Grades; wir werden dies später bestätigt finden.

Setze man ferner etwa \(z(\omega)=\sqrt[8m]{\lambda}(\omega)\), wobei \(m\) eine beliebige ganze Zahl ist. Wir haben drei gleichberechtigte \(\Gamma_{48m}^{(i)}\), die modulo 16 eingeschränkt sind, indem sie sich auf die drei in I \Go{de-f-I-666}{p. 666} (5) \NFolio{II}{96}genannten Congruenzgruppen modulo 16 reducieren. Als Transformationsgrad wählen wir \(n=8\) und können sonach \(\Gamma_\tau\) als Hauptcongruenzgruppe achter Stufe \(\Gamma_{192}\) ansetzen. Nun ist bezüglich \(\Gamma_{192}\) reduciert, d. h. modulo 8 genommen:
\[\left.\begin{aligned} \Gamma_{48m}&\sim G_8;\quad v\equiv\begin{pmatrix} a, & 0 \\ 2b, & a \end{pmatrix}, \\ \Gamma_{48m}'&\sim G_8';\quad v\equiv\begin{pmatrix} a, & 2b \\ 0, & a \end{pmatrix}, \\ \Gamma_{48m}''&\sim G_8'';\quad v\equiv\begin{pmatrix} a+2b, & -2b \\ 2b, & a-2b \end{pmatrix}, \end{aligned}\right\}\Mod{8},\]
wobei wir immer sogleich die in der einzelnen \(G_8^{(i)}\) enthaltenen Operationen angaben. Auf der anderen Seite ist
\[\Gamma_{\psi(8)}'\sim G_{16};\quad v\equiv\begin{pmatrix} a, & 0 \\ b, & a \end{pmatrix}, \Mod{8},\]
und also folgt \(t_0=8\), \(t_1=2\), \(t_2=2\). Durch leichte Zwischenrechnung ergiebt sich: Die Relation vom Grade \(576\cdot m\) für die transformierten \(\sqrt[8m]{\lambda}\) zerfällt in sechs irreducibele Bestandteile, von denen vier den Grad \(48\cdot m\), die zwei letzten aber \(192\cdot m\) zeigen.

\SecHead{\SecMark{2-4-3-s6}{§ 6. Allgemeines über die Beziehung zwischen z' und z. Ausschluss der Nichtcongruenzmoduln}}{§ 6.}{Allgemeines über die Beziehung zwischen \(z'\) und \(z\). Ausschluss der Nichtcongruenzmoduln.}
Bei der nächstfolgenden Betrachtung setzen wir die Classe \(m\) des zu transformierenden Moduls \(z(\omega)\) als relativ prim gegen den Transformationsgrad \(n\) voraus. Wir erreichen so, dass die Relation \(\mu\psi^{\text{ten}}\) Grades \(f(z', J)=0\) irreducibel ist. Die Irreducibilität bezieht sich aber, wie schon gesagt, auf den Rationalitätsbereich \(J\), und wir fragen nunmehr, \emph{in welche Factoren \(f(z', J)\) sich zerlegen lässt, sobald wir die ursprüngliche Modulfunction \(z\) (bez. auch Modulform \(z\), sofern wir mit \(f(z'; g_2, g_3)\) arbeiten) adjungieren.} Diese Frage kleidet man ohne Mühe in ein rein gruppentheoretisches Gewand ein, und zwar in folgender Weise: Als Gruppe von \(z(n\omega)\) haben wir vorhin eine gewisse \(\Gamma_{\mu\psi}\) bestimmt; zu einer beliebigen Wurzel \(z_i'\) von \(f(z', J)=0\) gehöre die mit ihr gleichberechtigte Gruppe \(\Gamma_{\mu\psi}^{(i)}\). Wir bestimmen nach den entwickelten Regeln die gemeinsame Untergruppe \(\Gamma_{\mu\varkappa}^{(i)}\) von \(\Gamma_\mu\) und \(\Gamma_{\mu\psi}^{(i)}\) und betonen, dass sich das zugehörige Polygon \(F_{\mu\varkappa}^{(i)}\) aus \(\varkappa\) Polygonen \(F_\mu\) zusammen setzen lässt; \(\varkappa\) aber ist hier eine ganze Zahl, die für die verschiedenen \(\Gamma_{\mu\varkappa}^{(i)}\) sehr wohl verschiedene Werte annehmen mag. Für \(\Gamma_\mu\) giebt \((z, J)\) ein volles Modulsystem, und also schliesst man sofort, dass \(z_i'\) einer irreducibelen Relation \(\varkappa^{\text{ten}}\) Grades
\NFolio{II}{97}\[z'^{\varkappa}+R_1(z, J)\cdot z'^{\varkappa-1}+\cdots+R_\varkappa(z, J)=0 \tag{1}\]
genügen wird, deren linke Seite einer der Factoren von \(f(z', J)\) ist. Die übrigen Factoren wird man in entsprechender Weise finden, indem man die durch (1) noch nicht erledigten Gruppen \(\Gamma_{\mu\psi}^{(i)}\) heranzieht. Adjungiert man an Stelle von \(z(\omega)\) eine damit gleichberechtigte Modulfunction \(z(V(\omega))\), so wird dadurch leicht ersichtlicher Weise in der Gestalt der Factoren von \(f(z', J)\) keinerlei Modification bewirkt; nur die Bedeutung der Wurzeln der einzelnen Gleichung (1) kann insofern eine andere werden, als sich die \(\mu\psi\) Moduln \(z'\) nun in anderer Weise zusammenordnen mögen.

Wie man sieht, gewinnen wir die Grundlage für die Lösung des aufgeworfenen Problems durch Aufstellung der gemeinsamen Untergruppe von \(\Gamma_{\mu\psi}^{(i)}\) und \(\Gamma_\mu\). Hiermit haben wir aber zugleich noch eine andere Fragestellung im Princip erledigt, welche letztere weiterhin eine besondere Bedeutung erlangen wird. Im voraufgehenden Kapitel erwiesen sich in theoretischer Hinsicht als besonders einfach diejenigen Transformationsgleichungen, welche ein transformiertes \(J'\) an das ursprüngliche \(J\) knüpften. Dem würde hier entsprechen, dass wir die algebraische Relation \(F(z', z)=0\) aufsuchen, durch welche \(z'\) an \(z\) geknüpft ist. In diesem Betracht erinnere man sich, dass \(J\) in der Relation (2) \Go{de-f-II-84}{p. 84} zwischen \(z\) und \(J\) auf den Grad \(\nu\), in \(f(z', J)=0\) aber auf den Grad \(\nu\psi\) steigt, sofern \(z\) auf dem Polygon \(F_\mu\) eine \(\nu\)-wertige Function ist. \emph{Durch Elimination des \(J\) aus beiden Gleichungen entspringt also eine Relation:}
\[z'^{\mu\nu\psi}+R_1(z)\cdot z'^{\mu\nu\psi-1}+\cdots+R_{\mu\nu\psi}(z)=0, \tag{2}\]
\emph{welcher jedes transformierte \(z'\) als algebraische Function des ursprünglichen genügt;} dabei wird, sofern wir auf der linken Seite von (2) durch Multiplication die Nenner der Functionen \(R(z)\) entfernt haben, auch \(z\) bis auf den Grad \(\mu\nu\psi\) steigen. Wir benennen die letztgedachte Gestalt für die linke Seite von (2) als \(F(z', z)\) und mögen \(F(z', z)=0\) wiederum als eine Transformationsgleichung bezeichnen.

Das schon erwähnte Problem aber, welches sich hier unmittelbar anschliesst, ist offenbar dieses: \emph{\(F(z', z)\) in seine irreducibelen Factoren zerlegen.} Ist wie vorhin \(\Gamma_{\varkappa\mu}\) die gemeinsame Untergruppe von \(\Gamma_\mu\) und \(\Gamma_{\mu\psi}^{(i)}\), so werden auf dem zugehörigen Polygon \(F_{\varkappa\mu}\) die beiden zur \(\Gamma_{\varkappa\mu}\) gehörenden Functionen \(z_i'(\omega)\) und \(z(\omega)\) je \(\varkappa\nu\)-wertig sein und solcherweise durch eine Relation verknüpft sein:
\[z'^{\varkappa\nu}+R_1^{(i)}(z)\cdot z'^{\varkappa\nu-1}+\cdots+R_{\varkappa\nu}^{(i)}=0,\text{\Sic{k168}} \tag{3}\]
welche im bekannten Sinne auch für \(z\) vom Grade \(\varkappa\nu\) ist; diese \NFolio{II}{98}ergiebt uns nun offenbar einen der irreducibeln Factoren von (2). Des Überblicks halber geben wir vorläufig sogleich die beiden äussersten Fälle an, welche bei der vorliegenden Untersuchung eintreten können. Offenbar ist der höchste Wert, den \(\varkappa\) annehmen kann, \(\varkappa=\mu\psi\); \emph{in diesem Fall ist} (2) \emph{selbst bereits irreducibel.} Der niederste Wert für \(\varkappa\) ist \(\psi\); derselbe tritt ein, falls \(\Gamma_{\mu\psi}^{(i)}\) in der \(\Gamma_\mu\) enthalten ist. Haben wir zudem in \(\Gamma_\mu\) eine Untergruppe des Geschlechtes \(p=0\), und ist \(z\) ein zugehöriger Hauptmodul, \emph{so ist} (3) \emph{eine Relation \(\psi^{\text{ten}}\) Grades sowohl in \(z'\) wie \(z\).} Hier haben wir also die gleiche Einfachheit wiedererlangt, die wir bereits von der ersten Stufe her kennen, und werden deshalb bei diesem Falle sehr bald ausführlich zu verweilen haben. Vorab mögen wir hier noch ein paar Sätze entwickeln, welche den Zweck haben, das Feld unserer Untersuchung durch Ausschluss der Nichtcongruenzmoduln zu glätten.

Bedeutet \(W\) im speciellen die Transformation \(\omega'=n\omega\), so können wir unsere Frage nach der Reducibilität von (2) auch in das Gewand kleiden, dass es sich um die gemeinsame Untergruppe von \(\Gamma_\mu\) und \(W^{-1}\Gamma_\mu W\) handeln soll; in der That ist ja \(\Gamma_{\mu\psi}\) nichts anderes, als der gemeinsame Bestandteil der Modulgruppe \(\Gamma\) und der Gruppe \(W^{-1}\Gamma_\mu W\). Ist aber \(\Gamma_{\mu\psi}\) Untergruppe von \(\Gamma_\mu\), so werden wir sagen: \emph{Der arithmetische Charakter der \(\Gamma_\mu\) hat sich gegenüber der Transformation durch \(W\) vollständig erhalten.} Sind \(\Gamma_\mu\) und \(\Gamma_{\mu\psi}\) gemeinsam nur erst in der Gesamtgruppe \(\Gamma\) enthalten, so ist der arithmetische Charakter der \(\Gamma_\mu\) bei der Transformation durch \(W\) vollständig verloren gegangen; für die dazwischen liegenden Fälle ist er endlich zum Teil erhalten geblieben. Indem wir nun hier in erster Linie allein auf die ausgezeichneten Untergruppen \(\Gamma_\mu\) Rücksicht nehmen, gilt der wichtige Satz: \emph{Für die der \(m^{\text{ten}}\) Classe angehörende Hauptcongruenzgruppe \(m^{\text{ter}}\) Stufe \(\Gamma_\mu\) bleibt der arithmetische Charakter bei Transformation durch \(W\) vollständig erhalten;} und wir müssen hinzusetzen: \emph{Man darf dies für eine besondere Eigenschaft allein jener Congruenzgruppe halten, welche für ausgezeichnete Nichtcongruenzgruppen \(m^{\text{ter}}\) Classe keineswegs zu bestehen scheint.}

Der erstere Satz ist unmittelbar evident: Ist nämlich
\[v=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\equiv 1, \Mod{m},\]
so besteht offenbar auch die Congruenz
\[v'=W^{-1}vW=\begin{pmatrix} \alpha, & n^{-1}\beta \\ n\gamma, & \delta \end{pmatrix}\equiv 1, \Mod{m}, \tag{4}\]
sofern \(v'\) überhaupt eine Modulsubstitution ist. Den letzteren, als \NFolio{II}{99}wahrscheinlich hingestellten Satz gab die ausführliche Betrachtung specieller Transformationsgleichungen an die Hand. Man kann auch gewisse Überlegungen an den Umstand knüpfen, dass die Nichtcongruenzgruppe \(\Gamma_\mu\) der \(m^{\text{ten}}\) Classe angehören soll. Dieselben würden den ausgesprochenen Satz dem Verständnis näher bringen; inzwischen scheint es, dass eine völlige Klarstellung der Verhältnisse dadurch erschwert ist, dass wir über den arithmetischen Charakter der Nichtcongruenzgruppen fast nur negative Eigenschaften aussagen können. Demgegenüber giebt uns die thatsächlich festgestellte Invarianz der Hauptcongruenzgruppe \(m^{\text{ter}}\) Stufe bei Transformation durch \(W\) die Grundlage für einen wichtigen Ausbau unserer Entwicklung, welch' letztere demgemäss fortan auf die Congruenzgruppen allein eingeschränkt bleibt.

\SecHead{\SecMark{2-4-3-s7}{§ 7. Untersuchung der Transformationsgleichung für einen Congruenzmodul z beliebiger Stufe}}{§ 7.}{Untersuchung der Transformationsgleichung für einen Congruenzmodul \(z\) beliebiger Stufe.}
Zufolge der soeben ausgesprochenen Einschränkung verstehen wir unter \(\Gamma_\mu\) fortan eine beliebige Congruenzgruppe \(m^{\text{ter}}\) Stufe und nehmen den Transformationsgrad \(n\) wie bisher relativ prim gegen \(m\). In diesem Falle ist \(\Gamma_{\mu\psi}\), wie jede mit ihr gleichberechtigte \(\Gamma_{\mu\psi}^{(i)}\), eine Congruenzgruppe der Stufe \(mn\). Es ist nämlich die Hauptcongruenzgruppe \(m^{\text{ter}}\) Stufe, deren Index wir zur leichteren Unterscheidung für den Augenblick mit \((m)\) bezeichnen, in \(\Gamma_\mu\) enthalten; \(\Gamma_{\mu\psi}\) enthält demnach diejenige Untergruppe in sich, welche der \(\Gamma_{(m)}\) mit der Congruenzgruppe \(n^{\text{ter}}\) Stufe \(\Gamma_{\psi(n)}\) gemeinsam ist. --- Wenn es sich also um den gemeinsamen Bestandteil der \(\Gamma_\mu\) und \(\Gamma_{\mu\psi}^{(i)}\) handelt, so werden wir die beiden in \Go{de-2-4-3-s4}{§ 4} mit \(\Gamma_{\mu_1}\) und \(\Gamma_{\mu_2}\) bezeichneten ausgezeichneten Untergruppen hier mit \(\Gamma_{(m)}\) und \(\Gamma_{(m\cdot n)}\) identificieren. Daraufhin wird \(\Gamma_\tau\) mit \(\Gamma_{(m)}\) coincidieren, und \(\Gamma_\mu\), \(\Gamma_{\mu\psi}^{(i)}\) bezüglich \(\Gamma_\tau\) reducieren heisst nun einfach, sie modulo \(m\) nehmen. Sei
\[\Gamma_\mu\equiv G_s, \Mod{m} \tag{1}\]
und \(v\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) irgend eine Operation der \(G_s\). Wir können dann eine mit \(v\) mod. \(m\) congruente Modulsubstitution bekanntlich immer noch so wählen, dass ihr zweiter Coefficient durch \(n\) teilbar ist. Transformieren wir diese Substitution durch \(W\), so entspringt eine Substitution der \(\Gamma_{\mu\psi}\), die sich modulo \(m\) auf
\[v'\equiv W^{-1}vW\equiv\begin{pmatrix} \alpha, & \beta n^{-1} \\ \gamma n, & \delta \end{pmatrix}, \Mod{m} \tag{2}\] \NFolio{II}{100}reduciert, das Symbol \(n^{-1}\Mod{m}\) in der üblichen Bedeutung gebraucht. Alle \(s\) mod. \(m\) verschiedenen Operationen \(v'\) werden sich sonach in derjenigen Untergruppe der \(G_{(m)}\) finden, auf welche sich \(\Gamma_{\mu\psi}\) modulo \(m\) reduciert, und man beweist leicht durch Transformation dieser letzteren Untergruppe von \(G_{(m)}\) vermöge \(W^{-1}\), dass man solcherweise ihre sämtlichen Operationen gewinnt. \emph{Wir haben also das Resultat:}
\[\Gamma_{\mu\psi}\equiv G_s'=W^{-1}G_sW, \Mod{m}, \tag{3}\]
\emph{und man erkennt in \(G_s'\) sehr leicht eine mit \(G_s\) holoedrisch isomorphe Untergruppe der \(G_{(m)}\).} Die mit \(G_s'\) gleichberechtigten Gruppen (innerhalb \(G_{(m)}\)) seien \(G_s''\), \(G_s'''\), \(\ldots\); auf diese werden sich alsdann die übrigen \(\Gamma_{\mu\psi}^{(i)}\) modulo \(m\) reducieren.

Mögen jetzt innerhalb der \(G_{(m)}\) die Gruppen \(G_s\) und \(G_s^{(i)}\) die Untergruppe \(G_{t_i}\) gemeinsam haben, so wird nach den Regeln des \Go{de-2-4-3-s4}{§ 4} die Gruppe \(\Gamma_\mu\) mit \(\Gamma_{\mu\psi}^{(i-1)}\) eine Untergruppe des endlichen Index
\[\frac{\mu^2\psi s^2}{(m)\cdot t_i}=\frac{\mu\psi s}{t_i} \tag{4}\]
gemeinsam haben. \emph{Von der Transformationsgleichung \(F(z', z)=0\) des Grades \(\mu\nu\psi\) wird sich daraufhin ein irreducibeler Factor des Grades \(\frac{\nu\psi s}{t_i}\) in Bezug auf \(z'\) abspalten,} und man sieht sofort, \emph{dass auch \(z\) in diesem Factor bis auf den Grad \(\frac{\nu\psi s}{t_i}\) ansteigt,} insofern ja \(z'\) auf dem Polygon der Gruppe \(\Gamma_{\mu\psi}^{(i-1)}\) die Wertigkeit \(\nu\psi\) hat. Hiermit sind dann zugleich \(\frac{s}{t_i}\) von den Untergruppen \(G_s'\), \(G_s''\), \(\ldots\) erledigt; die rückbleibenden werden wir nach demselben Princip weiter behandeln, um die gesamten irreducibeln Factoren von \(F(z', z)=0\) zu erlangen.

Für die Reducibilität einer zur \(m^{\text{ten}}\) Stufe gehörenden Transformationsgleichung \(F(z', z)=0\) sind hiernach, sobald \(m>1\) ist, eine grosse Reihe verschiedener Fälle denkbar und, wie man sieht, kommt es in erster Linie darauf an, welchen Rest der Transformationsgrad \(n\) modulo \(m\) hat; \emph{in der That sind Anzahl und Grad der irreducibeln Factoren von \(F(z', z)\) für alle modulo \(m\) congruenten Transformationsgrade \(n\) in Übereinstimmung.} Soll \(F(z', z)\) einen Factor des niedersten Grades \(\nu\psi\) besitzen, so muss die zugehörige Zahl \(t_i=s\) und also \(G_s^{(i)}=G_s\) sein. Dies tritt offenbar stets und nur dann ein, wenn \(G_s\) durch \(W\) in eine mit ihr gleichberechtigte Gruppe transformiert wird:
\[G_s'\equiv W^{-1}G_sW\equiv VG_sV^{-1}, \Mod{m}; \tag{5}\]
in diesem Falle wird also \(G_s\) durch eine gewisse Transformation \(n^{\text{ter}}\) \NFolio{II}{101}Ordnung, nämlich \(WV\), in sich übergeführt. Soll \(F(z', z)\) in lauter Factoren des Grades \(\nu\psi\) zerfallen, so müssen alle \(G_s^{(i)}\) unter einander und mit \(G_s\) identisch ausfallen: \emph{Reduction in lauter Factoren \(\nu\psi^{\text{ten}}\) Grades tritt also nur für diejenigen ausgezeichneten Untergruppen \(m^{\text{ter}}\) Stufe ein, welche mit \(W\) vertauschbar sind.}

So oft \(n\equiv 1\Mod{m}\) ist, ist die durch \(G_{(m)}=W^{-1}G_{(m)}W\) angedeutete isomorphe Beziehung der \(G_{(m)}\) auf sich selbst die identische, bei welcher jede Operation der \(G_{(m)}\) sich selbst entspricht. Ist \(m\equiv -1\)\Sic{k169}, so können wir die Wirkung der Transformation vermöge \(W\) auch dadurch erzielen, dass wir durch die Modulsubstitution zweiter Art \(A\) transformieren. Im ersten Falle ist sonach stets \(G_s\) mit den \(G_s^{(i)}\) gleichberechtigt; im letzteren Falle tritt Gleichberechtigung, wenn nicht schon innerhalb der \(G_{(m)}\), so doch jedenfalls innerhalb der erweiterten \(\overline{G}_{2(m)}\) ein. Für \(n\gtrless 1, \Mod{m}\) dürfen wir keineswegs allgemein erwarten, dass \(G_s\) mit \(G_s'\) innerhalb \(G_{(m)}\) gleichberechtigt ist. Da diese Verhältnisse indessen nicht nur von dem Reste \(n\) modulo \(m\), sondern durchaus auch von der Eigenart der gerade betrachteten \(G_s\) abhängen, so verlangt die allgemeine Behandlung unserer Fragen die Kenntnis der Structur der \(G_{(m)}\). Wir berücksichtigen hier demgemäss vor allen Dingen \emph{den Fall der Primzahlstufe \(m=q\),} wo wir Anschluss an die in I \Go{de-f-I-419}{p. 419} u. f. gegebenen Entwicklungen gewinnen.

Für \(m=q\) gestalten sich die Verhältnisse deshalb besonders einfach, weil innerhalb der \(G_{(q)}=G_{\frac{q(q^2-1)}{2}}\) zwei Untergruppen der gleichen Structur in den weitaus meisten Fällen zugleich mit einander gleichberechtigt sind. Hierbei wird sich unsere Untersuchung darauf zu beschränken haben, für die \(G_s\) die gemeinsamen Bestandteile aufzustellen, welche sie mit der einzelnen ihrer gleichberechtigten Untergruppen \(G_s\), \(G_s'\), \(G_s''\), \(\ldots\) gemein hat. Nehmen wir z. B. den Fall der cyclischen \(G_q\), die I \Go{de-f-I-427}{p. 427} aufgestellt wurden, so ist die umfassende Relation \(F(z', z)=0\) vom Grade \(\nu\psi\cdot\frac{q^2-1}{2}\). Die \(\frac{q^2-1}{2}\) gleichberechtigten \(G_q\) sind nun bekanntlich zu je \(\frac{q-1}{2}\) identisch, so dass wir für diese Gruppen \(s=t_i=q\) haben \emph{und von hieraus zunächst insgesamt \(\frac{q-1}{2}\) irreducibele Factoren \(\nu\psi^{\text{ten}}\) Grades erhalten.} Irgend eine \(G_q'\), \(G_q''\), \(\ldots\) hat aber mit \(G_q\) bekanntlich nur die Identität gemein, so dass nun für die übrigen Gruppen \(s=q\), \(t_i=1\) zu setzen ist. Der von \(F(z', z)\) noch rückbleibende Factor hat aber den Grad \(\frac{q(q-1)}{2}\cdot\nu\psi\); \emph{derselbe zerfällt sonach in \(\frac{q-1}{2}\) irreducibele Factoren vom Grade \(q\nu\psi\).} --- Sollen wir vielleicht \NFolio{II}{102}weiter der \((q+1)\) gleichberechtigten \(\Gamma_{q+1}\equiv G_{\frac{q(q-1)}{2}}, \Mod{q}\) gedenken, so beachte man, dass in jeder \(G_{\frac{q(q-1)}{2}}\) im ganzen \(q\) gleichberechtigte \(G_{\frac{q-1}{2}}\) enthalten sind, dass also umgekehrt die einzelne \(G_{\frac{q-1}{2}}\) sich immer an \emph{zwei} Gruppen \(G_{\frac{q(q-1)}{2}}\) beteiligt (cf. I \Go{de-f-I-431}{p. 431}). Man gewinnt demnach leicht das Resultat: \emph{Die Transformationsgleichung \(F(z', z)=0\), welche gegenwärtig in \(z'\) (und auch in \(z\)) den Grad \((q+1)\nu\psi\) aufweist, zerfällt in zwei irreducibele Teile der Grade \(\nu\psi\) bez. \(q\nu\psi\).}

Wollen wir Gleichungen \(F(z', z)=0\) haben, bei denen kein einziger irreducibeler Factor auf den niedersten Grad \(\nu\psi\) herabsinken soll, so müssen wir auf Untergruppen derartiger Structur zurückgehen, dass sich von ihnen mehrere, unter einander nicht gleichberechtigte Systeme innerhalb der \(G_{\frac{q(q^2-1)}{2}}\) vorfinden. So hatten wir z. B. für \(q=8h-1\) zwei Systeme von je \(\frac{q(q^2-1)}{48}\) Oktaedergruppen \(G_{24}\), die innerhalb der erweiterten \(\overline{G}_{2(q)}\) gleichberechtigt ausfielen, nicht aber schon innerhalb der \(G_{(q)}\) selbst. Da \((-1)\) quadratischer Nichtrest von \(q\) ist, so ziehen wir leicht den Schluss: \emph{Nur falls der Transformationsgrad \(n\) quadratischer Rest von \(q\) ist, wird ein (und, wie man leicht sieht, auch nur ein) irreducibeler Factor \(\nu\psi^{\text{ten}}\) Grades in \(F(z', z)\) auftreten; für Nichtreste \(n\) sinkt kein einziger Factor auf diesen Grad herab.} Genauere Angaben über die irreducibeln Factoren des betreffenden \(F(z', z)\) wird man auf Grund der in I \Go{de-f-I-476}{p. 476} u. f. entwickelten Sätze über die \(G_{24}\) leicht ableiten.

\SecHead{\SecMark{2-4-3-s8}{§ 8. Besondere Betrachtung des Falles ν=1. Die Modulargleichungen höherer Stufe}}{§ 8.}{Besondere Betrachtung des Falles \(\nu=1\). Die Modulargleichungen höherer Stufe.}
Die soeben entwickelten Sätze passen ohne weiteres auch für die im Anfang des \Go{de-2-4-3-s6}{§ 6} gemeinte Zerlegung der Relation \(f(z', J)=0\), welche nach Adjunction von \(z\) eintritt; nur ist dabei, sofern es sich um den Grad dieser Bestandteile in \(z'\) handelt, in den voraufgehenden Angaben allemal 1 statt \(\nu\) zu setzen, während sich über den Grad in \(z\) und \(J\) allgemeine Angaben nicht machen lassen. In dem besonders wichtigen Falle, \emph{dass von vornherein schon \(\nu=1\) ist,} coincidieren die beiden im Anfang des \Go{de-2-4-3-s6}{§ 6} entwickelten Problemstellungen. \emph{Hier ist in der That \(\Gamma_\mu\) eine Untergruppe des Geschlechtes \(p=0\), \(z(\omega)\) ein zugehöriger Hauptmodul und also \(J\) rational in \(z\).} Trifft es sich überdies, dass \(G_s(\equiv\Gamma_\mu, \text{mod. }m)\) durch \(W\) in eine mit ihr gleichberechtigte \NFolio{II}{103}\(G_s^{(i)}\) transformiert wird, so entspringt von \(F(z', z)\) aus eine der \(G_s^{(i)}\) zugeordnete Gleichung:
\[z'^{\psi}+r_1(z)\cdot z'^{\psi-1}+r_2(z)\cdot z'^{\psi-2}+\cdots+r_\psi(z)=0, \tag{1}\]
welche mit den Modulargleichungen der ersten Stufe (vgl. voriges Kap. \Go{de-f-II-54}{p. 54}) die grösste Analogie aufweist und eben deswegen als \emph{eine zur \(m^{\text{ten}}\) Stufe gehörende Modulargleichung} bezeichnet werden möge.

In der That besitzt die Gleichung (1) sowohl in \(z'\), wie auch in \(z\) (nach der erforderlichen Umgestaltung) den Grad \(\psi\). Was die Monodromiegruppe von (1) angeht, so hat dieselbe wieder genau die Ordnung und Structur der für die Transformationsgleichungen erster Stufe in \Go{de-2-4-2-s6}{§ 6} des vorigen Kapitels (\Go{de-f-II-53}{p. 53}) angegebenen Gruppe der Ordnung \(\frac{n\varphi(n)\psi(n)}{2^{\varkappa+\sigma}}\). Da nämlich \(m\) und \(n\) relative Primzahlen sind, so werden sich in der \(\Gamma_\mu\) noch alle modulo \(n\) unterschiedenen Typen von Modulsubstitutionen vorfinden. Wir können dieserhalb allein schon durch die Operationen der \(\Gamma_\mu\) alle jene Umstellungen der \(\psi\) Wurzeln \(z'\) von (1) hervorrufen, welche wir bei der ersten Stufe durch Ausübung der modulo \(n\) unterschiedenen Modulsubstitutionen auf die \(\psi\) Classen der Transformation bewirkten; eben jene Umstellungen der \(\psi\) Classen der Transformation \(n^{\text{ter}}\) Ordnung oder jetzt also der \(\psi\) Wurzeln von (1) bilden aber die gerade genannte Gruppe. Nun muss weiter jede rationale Function der \(\psi\) Wurzeln \(z'\), welche bei diesen Umstellungen unverändert bleibt, zur \(\Gamma_\mu\) gehören und ist also bei dem der Gleichung (1) zu Grunde liegenden Rationalitätsbereich \(z\) als bekannt anzusehen. Gleichung (1) hat also in der That dieselbe Monodromiegruppe, wie die Modulargleichung erster Stufe \(n^{\text{ter}}\) Ordnung. Zu den bestimmenden Eigenschaften der Modulargleichungen sollte aber neben ihrem Grade und ihrer Monodromiegruppe drittens auch noch die Vertauschbarkeit ihrer Argumente \(z'\), \(z\) gehören (cf. \Go{de-f-II-57}{p. 57}). Wie diese dritte Eigenschaft für die Modulargleichungen höherer Stufe etwas allgemeiner als bei denen der ersten Stufe zu fassen ist, werden wir weiter unten in den zu betrachtenden Specialfällen noch ausführlich kennen lernen.

Was die Existenz der Modulargleichungen höherer Stufe anlangt, so sprechen wir noch einmal den Satz aus: \emph{Modulargleichungen existieren jedenfalls nur für Hauptmoduln \(z(\omega)\).} Wir können sogleich hinzusetzen: \emph{Es existieren auch für jeden Hauptmodul Modulargleichungen, sofern der Transformationsgrad \(n\) durch die Stufe \(m\) geteilt den Rest \(1\) lässt.} Mehr kann man allgemein nicht aussagen; freilich kennen wir vom vorigen Paragraphen her Hauptmoduln, welche für \emph{alle} gegen \(m\) primen Transformationsgrade \(n\) Modulargleichungen besitzen; aber \NFolio{II}{104}andrerseits liefern uns für \(q=7\) die sieben gleichberechtigten \(G_{24}\) des einzelnen Systems Beispiele von Hauptmoduln (cf. I \Go{de-f-I-384}{p. 384}), welche nur für solche \(n\) Modulargleichungen besitzen, die quadratische Reste von 7 sind.

Existieren für eine vorliegende \(\Gamma_\mu\) des Geschlechtes \(p=0\) bei fest gegebenem \(n\) Modulargleichungen, so ist es weiter von Wichtigkeit, die Anzahl dieser Gleichungen d. h. die Anzahl der Factoren \(\psi^{\text{ten}}\) Grades von \(F(z', z)\) anzugeben. Auch diese Frage werden wir auf gruppentheoretischem Wege zu beantworten haben. Ist nämlich \(\Gamma_{\frac{\mu}{\varkappa}}\) die umfassendste Untergruppe, in welcher \(\Gamma_\mu\) ausgezeichnet enthalten ist, so fallen bei Transformation der \(\Gamma_\mu\) vermöge der Operationen eines zur \(\Gamma_\mu\) gehörenden Repräsentantensystems (der Gesamtgruppe) im ganzen \(\varkappa\) Gruppen mit \(\Gamma_\mu\) identisch aus. Entsprechend finden sich unter den mit \(W^{-1}G_sW\) gleichberechtigten Gruppen insgesamt \(\varkappa\) mit \(G_s\) identische, \emph{und also existieren für einen zur \(\Gamma_\mu\) gehörenden Hauptmodul \(z\) im ganzen \(\varkappa\) Modulargleichungen.} Aber dieselben stehen in einer äusserst nahen Beziehung zu einander. Sei nämlich
\[\Gamma_{\frac{\mu}{\varkappa}}\sim G_\varkappa\;(\text{bez. }\Gamma_\mu), \tag{2}\]
so lässt sich zufolge I \Go{de-f-I-603}{p. 603} diese \(G_\varkappa\) am zweckmässigsten als eine Gruppe von \(\varkappa\) linearen Substitutionen des Hauptmoduls \(z\) darstellen. Hier bemerkt man leicht: \emph{Aus einer einzelnen Modulargleichung entspringen alle \(\varkappa\), indem man bei unverändertem \(z'\) auf \(z\) jene \(\varkappa\) linearen Substitutionen der \(G_\varkappa\) ausübt.} Übrigens bedarf es nur einer kurzen Betrachtung, zu beweisen, dass jene \(\varkappa\) Modulargleichungen auch alle in ihrer äusseren Gestalt von einander verschieden sind. Inzwischen behalten wir uns doch alle in dieser Richtung liegenden Einzeluntersuchungen für das nächste Kapitel vor, in welchem wir Beispiele von Modulargleichungen ausführlich durchsprechen wollen.

Schliesslich mögen wir hier nebenher bemerken, dass die in den voraufgehenden Paragraphen entwickelten Grundlagen für die \emph{formentheoretischen} Transformationsgleichungen ihre Bedeutung behalten. Dabei würde uns z. B. die Existenz der zur ersten Stufe adjungierten Transformationsgleichungen der Wurzeln aus \(\Delta\) (vgl. das vorige Kap. \Go{de-f-II-74}{p. 74} u. f.) von gruppentheoretischer Seite her verständlich werden\Fn{Gerade mit diesen gruppentheoretischen Gesichtspunkten arbeitet Hr. \Name{Hurwitz} in seiner wiederholt genannten Abhandlung des 18\textsuperscript{ten} Annalenbandes.}. Es würde das einfach darauf hinauskommen, dass die zu \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\), \(\sqrt[12]{\Delta}\) gehörenden \(\Gamma_3\), \(\Gamma_4\), \(\Gamma_{12}\) \emph{ausgezeichnete} Gruppen ihrer Stufen \(m\) sind, \NFolio{II}{105}und dass dieselben, modulo \(m\) reduciert, zu lauter \emph{mit \(W\) vertauschbaren} Gruppen führen, sofern nur an der hier überall zu Grunde liegenden Voraussetzung relativ primer \(m\), \(n\) festgehalten wird\Fn{Betreffs der ausgedehnten Litteratur über die Modulargleichungen höherer Stufe vgl. man die Angaben des folgenden Kapitels. Zu den formentheoretischen Gleichungen höherer Stufe, auf welche wir weiterhin nicht mehr zurückkommen können, sind vor allem ihrem Wesen nach die \emph{Jacobi'schen Multiplicatorgleichungen} zu rechnen, welche wir der zweiten Stufe zu adjungieren haben, wie schon gelegentlich bemerkt wurde. Ausgedehnte Untersuchungen über die zu den Stufen \(m=2,\penalty300  3,\penalty300  4,\penalty300  5\) gehörenden Gleichungen dieser Art sind in neuerer Zeit von Hrn. \Name{Paul Biedermann} angestellt worden; man sehe dessen Leipziger Dissertation \emph{„Über Multiplicatorgleichungen höherer Stufe im Gebiete der elliptischen Functionen“} Grunert's Archiv, 2. Reihe Bd. 5 (1887). (Der Ausdruck „Multiplicatorgleichung“ ist hier in noch allgemeinerem Sinne genommen, wie in den Schlussbemerkungen des vorigen Kapitels und geradezu gleichbedeutend mit dem von uns gebrauchten Ausdruck einer „formentheoretischen Transformationsgleichung“.)}.

\SecHead{\SecMark{2-4-3-s9}{§ 9. Die zur mteⁿ Stufe gehörenden Repräsentantensysteme der Transformation nter Ordnung}}{§ 9.}{Die zur \(m^{\text{ten}}\) Stufe gehörenden Repräsentantensysteme der Transformation \(n^{\text{ter}}\) Ordnung.}
Bedeutet \(R_0\), \(R_1\), \(\ldots\), \(R_{\psi-1}\) ein beliebiges Repräsentantensystem erster Stufe \(n^{\text{ter}}\) Ordnung, so bildeten wir im vorigen Kapitel alle eigentlichen Transformationen \(n^{\text{ter}}\) Ordnung in der Gestalt \(V_iR_k\), wobei \(V_i\) die Modulgruppe \(\Gamma\) zu durchlaufen hat; alle Transformationen \(R_{k-1}\), \(V_1R_{k-1}\), \(V_2R_{k-1}\), \(\ldots\) setzten dabei die \(k^{\text{te}}\) Classe zusammen. Untersuchten wir demgegenüber die Zahlen \(V_iR_k(\omega)\) in Anbetracht ihrer Äquivalenz bezüglich der Congruenzgruppe \(m^{\text{ter}}\) Stufe \(\Gamma_\mu\), so zerfiel die einzelne jener \(\psi\) Classen nunmehr in \(\mu\) unterschiedene Classen, und wir hatten die letzteren durch \(R_k\), \(V_1R_k\), \(V_2R_k\), \(\ldots\), \(V_{\mu-1}R_k\) zu repräsentieren (\Go{de-f-II-85}{p. 85}), wo jetzt 1, \(V_1\), \(\ldots\), \(V_{\mu-1}\) ein Repräsentantensystem der \(\Gamma_\mu\) vorstellt; man mag sich die \(\mu\psi\) solcherweise entspringenden Repräsentanten für Transformation \(n^{\text{ter}}\) Ordnung \(m^{\text{ter}}\) Stufe schematisch in Gestalt eines Rechtecks angeordnet denken, dessen \((k+1)^{\text{te}}\) Horizontalreihe aus den Transformationen \(R_k\), \(V_1R_k\), \(\ldots\), \(V_{\mu-1}R_k\) besteht.

Die Anordnung der \(\mu\psi\) Classen in Horizontalreihen des Schemas haben wir also nach der Vorschrift getroffen, dass alle \(\mu\) Classen der einzelnen Horizontalreihe bezüglich der Gesamtgruppe \(\Gamma\) äquivalent ausfallen. Für die Anordnung in Vertikalreihen geben die voraufgehenden Entwicklungen über Modulargleichungen höherer Stufe eine entsprechende Vorschrift an die Hand, die wir offenbar durch geeignete Auswahl der \(R_k\) zu bewerkstelligen haben. Sei \(z(\omega)\) ein zur \(\Gamma_\mu\) gehörender Modul und \(z(R_0(\omega))\) algebraische Function \(\nu\psi^{\text{ten}}\) Grades \NFolio{II}{106}von \(z(\omega)\), die Zahl \(\nu\) dabei in der bisherigen Bedeutung gebraucht. Innerhalb der \(\Gamma_\mu\) gehören alsdann zu \(z'(\omega)=z(R_0(\omega))\) im ganzen \(\psi\) gleichberechtigte Moduln \(z(R_0v_k(\omega))\), die zugleich Wurzeln jener Relation \(\nu\psi^{\text{ten}}\) Grades sind. Dabei müssen die \(v_k\) der \(\Gamma_\mu\) angehören, \emph{und wir wollen nunmehr dieser Vorschrift dadurch genügen, dass wir allgemein die Congruenz fordern:}
\[v_k\equiv 1, \Mod{m}. \tag{1}\]
Ausserdem aber müssen die \(v_k\) ein Repräsentantensystem für eine gewisse unter den \(\psi\) Congruenzgruppen \(n^{\text{ter}}\) Stufe \(\Gamma_\psi\) bilden. Der Einfachheit wegen wählen wir als \(\Gamma_\psi\) insbesondere die durch \(\gamma\equiv 0\Mod{n}\) charakterisierte, die wir auch bislang immer unter \(\Gamma_\psi\) schlechtweg verstanden, wobei wir alsdann unter \(R_0\) insbesondere die Transformation \(R_0(\omega)=n\omega\) zu verstehen haben. Man setze jetzt endlich \(R_k=R_0v_k\), womit die gewollte Auswahl der \(R_k\) getroffen ist.

In dem somit bestimmten Schema bestehe nun die \((i+1)^{\text{te}}\) Verticalreihe aus den Transformationen \(R_0^{(i)}\), \(R_1^{(i)}\), \(\ldots\), \(R_{\psi-1}^{(i)}\), so dass wir für \(R_k^{(i)}\) die Darstellung haben:
\[R_k^{(i)}(\omega)=V_iR_0v_k(\omega). \tag{2}\]
Der Erfolg unserer Auswahl der \(R_k\) ist alsdann, dass die Congruenz
\[R_0^{(i)}(\omega)\equiv R_1^{(i)}(\omega)\equiv R_2^{(i)}(\omega)\equiv\cdots\equiv\frac{a_i\omega+b_i}{c_i\omega+d_i}, \Mod{m} \tag{3}\]
besteht, und zwar nennen wir dabei, wie gewohnt, zwei Repräsentanten
\[R(\omega)=\frac{a\omega+b}{c\omega+d},\quad R'(\omega)=\frac{a'\omega+b'}{c'\omega+d'}\]
einander modulo \(m\) congruent, wenn die Bedingung
\[a'\equiv\pm a,\quad b'\equiv\pm b,\quad c'\equiv\pm c,\quad d'\equiv\pm d, \Mod{m}\]
besteht, wo natürlich entweder nur die oberen oder nur die unteren Zeichen gelten. Gegenüber den Formeln (3) sind aber irgend zwei Repräsentanten aus verschiedenen Verticalreihen einander modulo \(m\) stets incongruent.

\emph{Irgend eine Verticalreihe unseres Schemas, z. B. die \((i+1)^{\text{te}}\):}
\[R_0^{(i)}, R_1^{(i)}, \ldots, R_{\psi-1}^{(i)} \tag{4}\]
\emph{liefert uns jetzt das, was wir als ein zur \(\Gamma_\mu\) gehörendes Repräsentantensystem für Transformation \(n^{\text{ter}}\) Ordnung bezeichnen.} Nach dieser Auffassung giebt es alsdann \(\mu\) verschiedene Repräsentantensysteme für die \(\Gamma_\mu\), \emph{und das einzelne unter ihnen werden wir durch das aus} (3) \emph{entnommene \NFolio{II}{107}Schema der vier Zahlen \(\begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix}\) charakterisieren.} Ist \(\Gamma_\mu\) insbesondere die Hauptcongruenzgruppe \(m^{\text{ter}}\) Stufe, so benennen wir (4) schlechtweg als ein zur \(m^{\text{ten}}\) Stufe gehörendes Repräsentantensystem für Transformation \(n^{\text{ter}}\) Ordnung. Ersetzen wir für den Fall der zuletzt gemeinten speciellen \(\Gamma_\mu\) den einzelnen Repräsentanten durch einen anderen seiner Classe angehörigen (d. h. hängen wir eine mit 1 modulo \(m\) congruente Modulsubstitution vorn an), so bestehen für das derart geänderte System die Congruenzen (3) nach wie vor. Man gestaltet diese zunächst allein für die Hauptcongruenzgruppe gedachte Überlegung leicht zu dem folgenden Satze aus: \emph{Haben wir irgend ein beliebiges Repräsentantensystem \(n^{\text{ter}}\) Ordnung erster Stufe, dessen Operationen einander durchgehends modulo \(m\) congruent sind, so bildet dasselbe zugleich ein Repräsentantensystem \(m^{\text{ter}}\) Stufe, indem durch dasselbe in der That die \(m\)\Sic{k170} Classen einer Verticalreihe unseres Schemas repräsentiert sind.} Dass dann dieses System auch für jede andere Gruppe \(\Gamma_\mu\) \(m^{\text{ter}}\) Stufe eines der zugehörigen \(\mu\) Repräsentantensysteme abgiebt, ist leicht ersichtlich.

Man hänge nun, \(\Gamma_\mu\) wieder als beliebige Gruppe \(m^{\text{ter}}\) Stufe gedacht, den Operationen der \((i+1)^{\text{ten}}\) Verticalreihe \(V_iR_0\), \(V_iR_1\), \(\ldots\) rechts die mit 1 mod. \(n\)\Sic{k171} congruente Substitution \(v\) an. Es bilden dann doch \(V_iR_0v\), \(V_iR_1v\), \(\ldots\) ein Repräsentantensystem erster Stufe, und also nach obigem Satze auch eines für die \(\Gamma_\mu\). Da zugleich
\[V_iR_kv\equiv V_iR_k\Mod{m},\]
ist, so dürfen wir zusammenfassend die Sätze aussprechen: \emph{Indem man den Repräsentanten \(R_k^{(i)}\) eine beliebige Modulsubstitution vorsetzt, wird eine Permutation der Verticalreihen des Schemas bei ungeänderten Horizontalreihen bewirkt; wenn man dagegen den \(R_k^{(i)}\) rechts eine Substitution \(v\equiv 1\Mod{m}\) anhängt, so bewirkt das eine Permutation der Horizontalreihen des Schemas bei ungeänderten Verticalreihen.} Dass die Gruppe dieser letzteren Permutationen mit der Monodromiegruppe der Modulargleichung holoedrisch isomorph ist, wird man leicht erkennen.

Eine weitere, hierher gehörende Überlegung hat zum Ziele, aus der Classe der Transformationen \(R_k^{(i)}\), \(v_1R_k^{(i)}\), \(v_2R_k^{(i)}\), \(\ldots\) einen Repräsentanten in einer für ausführliche Untersuchungen möglichst brauchbaren Gestalt auszuwählen. Wir berücksichtigen auch hier in erster Linie die Hauptcongruenzgruppe \(\Gamma_{\mu(m)}\) und wollen für dieselbe zuvörderst ein zum Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) gehörendes System herausgreifen. Die arithmetischen Repräsentanten erster Stufe waren:
\[R_k'(\omega)=\frac{A_k\omega+B_k}{D_k},\quad A_kD_k=n, 0\leqq B_k<D_k, \tag{5}\] \NFolio{II}{108}unter dem Zusatz, dass die Zahlen \(A\), \(B\), \(C\)\Sic{k172} einen gemeinsamen Teiler nicht aufweisen sollen. Hier setze man an Stelle der einzelnen Transformation (5) erstlich:
\[\omega'=\frac{A_k\omega+mB_k}{D_k}, \tag{6}\]
womit wir wieder ein Repräsentantensystem erster Stufe gewonnen haben, da ja infolge relativ primer \(m\), \(n\) die Zahlen \(mB_k\) zugleich mit \(B_k\) ein Restsystem modulo \(D_k\) durchlaufen. \emph{Jetzt schreibe man als zweckmässigste Gestalt des zu bildenden Repräsentantensystems einfach:}
\[R_k(\omega)=V_k\left(\frac{A_k\omega+mB_k}{D_k}\right),\quad V_k\equiv\begin{pmatrix} D_k, & 0 \\ 0, & D_k^{-1} \end{pmatrix}, \Mod{m}, \tag{7}\]
\emph{wo \(V_k\) eine der rechts angegebenen Congruenz modulo \(m\) genügende Modulsubstitution ist;} eine solche lässt sich in der That stets finden, da \(D_k\) als Teiler von \(n\) prim gegen \(m\) ist. Von der somit gewonnenen ersten Reihe unseres rechteckigen Schemas aus werden dann die übrigen in oben beschriebener Weise durch Vorsetzen geeigneter Substitutionen \(V_i\) hergestellt.

Handelt es sich nunmehr nicht um die Hauptcongruenzgruppe der \(m^{\text{ten}}\) Stufe \(\Gamma_{\mu(m)}\), sondern um eine andere zu dieser Stufe gehörende \(\Gamma_{\frac{\mu(m)}{\varkappa}}\), so wird deren rechteckiges Schema aus dem der \(\Gamma_{\mu(m)}\) dadurch entspringen, dass die Verticalreihen des letzteren immer zu je \(\varkappa\) äquivalent ausfallen; für die Fixierung des einzelnen \(R_k^{(i)}\) haben wir dabei stets unter \(\varkappa\) Repräsentanten des grossen Schemas eine zweckmässige Auswahl zu treffen.

Endlich haben wir hier gerade wie bei der ersten Stufe auch noch der erweiterten Transformation \(n^{\text{ter}}\) Ordnung zu gedenken, bei der die vier Coefficienten der einzelnen Transformation einen gemeinsamen Factor \(>1\) haben dürfen. Wenn wir in (7) die Zahl \(B_k\) bei stehenden \(A_k\), \(D_k\) uneingeschränkt ein Restsystem modulo \(D_k\) durchlaufen lassen, so gewinnen wir \emph{ein zum Schema \(\begin{pmatrix} n,\penalty300  & 0 \\ 0,\penalty300  & 1 \end{pmatrix},\penalty300  \Mod{n}\)\Sic{k173} gehörendes Repräsentantensystem für erweiterte Transformation \(n^{\text{ter}}\) Ordnung.} Die Anzahl der Repräsentanten letzterer Art ist wieder \(\Phi(n)\), wie denn überhaupt betreffs der in Rede stehenden Erweiterung alle bezüglichen, bei der ersten Stufe entwickelten Sätze sich ohne weiteres übertragen.

\SecHead{\SecMark{2-4-3-s10}{§ 10. Ein besonderer Satz über den Fall nicht relativ primer m, n. Beispiele}}{§ 10.}{Ein besonderer Satz über den Fall nicht relativ primer \(m\), \(n\). Beispiele.}
Für den Fall, dass der Transformationsgrad \(n\) mit der Stufenzahl \(m\) des zu transformierenden Moduls einen Teiler \(>1\) gemein \NFolio{II}{109}hat, lässt sich nicht so leicht, wie im voraufgehend betrachteten Falle relativ primer \(m\), \(n\), eine allgemeine Theorie entwerfen; jetzt nämlich sind die Verhältnisse um vieles mannigfaltiger und die Anzahl der notwendigen Fallunterscheidungen sehr viel grösser. Wir bringen dieserhalb auch nur eine einzige zum Falle nicht relativ primer \(m\), \(n\) gehörige Untersuchung, die wir übrigens hier sogleich bis ins einzelne durchführen.

Sei \((z, J)\) ein volles Modulsystem für die Hauptcongruenzgruppe \(q^{\text{ter}}\) Stufe \(\Gamma_{(q)}\), \(q\) wieder als Primzahl gedacht. Man gehe von \(z(\omega)\) über zu \(z(q\omega)\) und zeige, dass eine Operation der \(\Gamma_{(q)}\) stets und nur dann \(z'(\omega)=z(q\omega)\) in sich transformiert, wenn ihr dritter Coefficient \(\gamma\) durch \(q^2\) teilbar ist. Nun beweist man durch elementare Rechnung, dass die durch
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\equiv 1, \Mod{q};\quad \gamma\equiv 0, \Mod{q^2} \tag{1}\]
definierte Gruppe der Stufe \(q^2\) innerhalb der \(\Gamma_{(q)}\) eine \emph{ausgezeichnete Untergruppe des Index \(q\)} ist, die wir \(\Gamma_{q(q)}\) nennen\Fn{Man verwerte hier etwa die in I \Go{de-f-I-412}{p. 412} u. f. durchgeführte Überlegung.}. Dieserhalb wird sich \(\Gamma_{(q)}\) bezüglich \(\Gamma_{q(q)}\) auf eine endliche Gruppe \(G_q\) der Ordnung \(q\) reducieren, die infolge der Primzahleigenschaft von \(q\) nur eine \emph{cyclische} Gruppe sein kann. Die transformierte Function \(z'(\omega)=z(q\omega)\) genügt demgemäss einer Gleichung \(q^{\text{ten}}\) Grades:
\[z'^{q}+R_1(z, J)\cdot z'^{q-1}+\cdots+R_q(z, J)=0, \tag{2}\]
deren Coefficienten rationale Functionen von \(z\) und \(J\) sind, während ihre Monodromiegruppe mit der cyclischen Gruppe \(G_q\) holoedrisch isomorph ist. Aus letzterem Umstande ergiebt sich nach den Principien der Galois'schen Gleichungstheorie das Resultat, \emph{dass \(z'\) mit Hülfe einer \(q^{\text{ten}}\) Wurzel in \(z\) und \(J\) dargestellt werden kann.}

In den niedersten Fällen \(q=2,\penalty300  3,\penalty300  5,\penalty300  \ldots\), wo die Rechnung mit Hülfe der aus Bd. I bekannten Modulfunctionen leicht auf directem Wege durchführbar ist, finden wir dieses Resultat bestätigt.

Es ist \(\lambda(2\omega)\) eine Function vierter Stufe, die gegenüber \(S\) invariant ist und sich deshalb rational in \(\mu^4(\omega)\) darstellen lässt. Aber das Teilungspolygon vierter Stufe\Fn{Vergl. den vierten Teil der \Go{de-fig-1-082}{Figur 82} in I \Go{de-f-I-355}{p. 355}.} hat nur drei Spitzen \(\omega=i\infty, 0, \frac{1}{2}\), und in diesen nimmt \(\lambda(2\omega)\) die Werte bez. \(\infty\), 0, 1, dagegen \(\mu^4\) die Werte \(\infty\) bez. 1, 0 an. Da überdies in der ersten Spitze \(\lambda(2\omega)\), wie \(\mu^4(\omega)\) mit \(r^{-1}\) proportional werden, so gewinnen wir ohne weitere Rechnung als Beziehung zwischen den beiden in Rede stehenden Grössen:
\NFolio{II}{110}\[\lambda(2\omega)=1-\mu^4(\omega),\quad 1-\lambda(2\omega)=\mu^4(\omega).\FnM \tag{3}\]\FnT{Diese Relation wurde bereits in I p. 673 benutzt.}
Gehen wir von hier aus unter Benutzung der Formeln (3) in I \Go{de-f-I-665}{p. 665} zu den Bezeichnungen \(k\), \(k'\) über, so folgt:
\[k^2(2\omega)=\frac{1}{\mu^4(\omega)},\quad k'^2(2\omega)=\frac{\mu^4(\omega)-1}{\mu^4(\omega)}.\]
Wenn man endlich jetzt noch \(\mu\) auf Grund der Formeln I \Go{de-f-I-675}{p. 675} durch die Moduln \(k\), \(k'\) ersetzt, sowie die vierte bez. zweite Wurzel zieht, so entspringen die bekannten Formeln:
\[\sqrt{k(2\omega)}=\frac{k}{1+k'},\quad k'(2\omega)=\frac{2\sqrt{k'}}{1+k'}, \tag{4}\]
in welchen man rechter Hand \(\omega\) als Argument von \(k\), \(k'\) zu denken hat\Fn{Cf. \Name{Jacobi}, \emph{Fundamenta nova etc.}, Gesammelte Werke Bd. I p. 149.}. Hier drückt sich \(k^2(2\omega)\) thatsächlich rational in \(k^2(\omega)\) und \(k'(\omega)=\sqrt{1-k^2(\omega)}\) aus, womit unser allgemeiner Satz im Falle \(q=2\) seine Bestätigung gefunden hat.

Für \(q=3\) knüpfen wir am zweckmässigsten an \(\xi\left(\frac{\omega}{3}\right)\), welche Grösse zu der durch \(\beta\equiv 0, \Mod{9}\) definierten Congruenzgruppe neunter Stufe gehört. Da sich dieselbe aber bei Ausübung von \(S^3\) nur um eine multiplicative dritte Einheitswurzel ändert, so gehört \(\xi^3\left(\frac{\omega}{3}\right)\) zu der durch \(\beta\equiv 0, \Mod{3}\) definierten \(\Gamma_4\) der dritten Stufe, deren Polygon man leicht aus \Go{de-fig-1-081}{Fig. 81} in I \Go{de-f-I-354}{p. 354} ausschneidet. Nun wird \(\xi^3\left(\frac{\omega}{3}\right)\) in der Spitze \(\omega=i\infty\) dieses Polygons nur einfach unendlich. Wir schliessen daraus, dass \(\xi^3\left(\frac{-1}{3\omega}\right)\) als Hauptmodul zum dritten Transformationspolygon \(F_4\) gehört, wenn wir an der im vorigen Kapitel (\Go{de-f-II-40}{p. 40} u. f.) zu Grunde gelegten Fixierung desselben festhalten. Andrerseits gehört auch \(\xi^3(\omega)\) als Hauptmodul zum letzteren Polygon, und da ergiebt sich aus dem Verhalten der beiderlei Moduln in den Spitzen ohne weitere Rechnung die Relation:
\[\xi^3\left(\frac{-1}{3\omega}\right)-1=\frac{c}{\xi^3(\omega)-1}.\]
Die Constante \(c\) bestimmt man durch die Substitution \(\omega=\frac{-1}{\omega'}\) (wobei für die rechte Seite das bekannte Verhalten von \(\xi(\omega)\) in Betracht kommt) und nachherige Annäherung bei \(\omega=i\infty\). Man findet \(c=1\) und damit für \(\xi(3\omega)\) die Darstellung:
\NFolio{II}{111}\[\frac{\xi(3\omega)+2}{\xi(3\omega)-1}=\frac{\xi(\omega)}{\sqrt[3]{\xi^3(\omega)-1}}, \tag{5}\]
die unsern obigen Satz für \(q=3\) bestätigt.

Mit Hülfe einer bis ins einzelne analogen Überlegung finden wir für \(q=5\) die der Formel (5) entsprechende Relation:
\[\frac{(\varepsilon^2-\varepsilon^3)\zeta(5\omega)+(\varepsilon-\varepsilon^4)}{-(\varepsilon-\varepsilon^4)\zeta(5\omega)+(\varepsilon^2-\varepsilon^3)}=\sqrt[5]{\frac{11+5\sqrt{5}}{2}+125\cdot\Delta\zeta_1^6\zeta_2^6}. \tag{6}\]
Rechter Hand sind hier als Argumente der unter dem Wurzelzeichen stehenden Formen \(\omega_1\), \(\omega_2\) zu denken; der Radicand drückt sich übrigens mit Hülfe der Formeln in I \Go{de-f-I-640}{p. 640} leicht durch \(\zeta(\omega)\) aus.

\SecHead{\SecMark{2-4-3-s11}{§ 11. Berechnung von ω bei gegebenem Modul durch Transformationsketten}}{§ 11.}{Berechnung von \(\omega\) bei gegebenem Modul durch Transformationsketten.}
Die Formeln des vorigen Paragraphen geben uns die Mittel zu einer eigenartigen näherungsweisen Auflösung der fundamentalen Aufgabe, bei gegebenem Werte einer Modulfunction z. B. \(\lambda(\omega)\) oder \(\xi(\omega)\) den Wert des zugehörigen Argumentes \(\omega\) zu bestimmen. Es geschieht dies durch unendlich oft wiederholte Anwendung einer und derselben Transformation, und zwar einer solchen der zweiten Ordnung, wofern wir mit \(\lambda(\omega)\) als gegebener Grösse arbeiten wollen.

Um dies des näheren auszuführen, schreibe man zur Abkürzung:
\[\lambda_\nu(\omega)=\lambda(2^\nu\omega) \tag{1}\]
und entnehme aus den Formeln des vorigen Paragraphen die Relationen:
\[\left\{\begin{aligned} \lambda_{\nu+1}&=-4\left(2\lambda_\nu(\lambda_\nu-1)-(2\lambda_\nu-1)\sqrt{\lambda_\nu(\lambda_\nu-1)}\right), \\ \lambda_{\nu-1}&=\frac{1}{2}+\frac{\lambda_\nu-2}{4\sqrt{1-\lambda_\nu}}, \end{aligned}\right. \tag{2}\]
von denen die eine die Inversion der anderen darstellt. Damit diese Formeln für numerische Rechnung brauchbar oder überhaupt nur richtig sind, müssen die in ihnen enthaltenen Wurzeln eindeutig fixiert gedacht werden. In diesem Sinne wollen wir erstlich die Wurzel \(\sqrt{\lambda_\nu(\lambda_\nu-1)}\) dadurch zu einer wohldefinierten Modulfunction machen, dass wir sie auf der imaginären \(\omega\)-Axe als reell und positiv denken, während andrerseits \(\sqrt{1-\lambda_\nu}\) für \(\omega=0\) gleich 1 sein soll. Nur unter diesen Voraussetzungen sind die Formeln (2) correct, wovon man sich durch Veranschaulichung der Werteverteilung des \(\lambda\) auf dem Polygon der Hauptcongruenzgruppe zweiter Stufe zu überzeugen hat. Für ziemlich grosse \(\lambda_\nu\) können wir demgemäss \(\sqrt{\lambda_\nu(\lambda_\nu-1)}\) aus
\NFolio{II}{112}\[\sqrt{\lambda_\nu(\lambda_\nu-1)}=-\lambda_\nu+\frac{1}{2}+\frac{1}{8\lambda_\nu}+\frac{1}{16\lambda_\nu^2}+\cdots \tag{3}\]
berechnen und ebenso für hinreichend kleine \(\lambda_\nu\) die Wurzel \((1-\lambda_\nu)^{-\frac{1}{2}}\) aus
\[\frac{1}{\sqrt{1-\lambda_\nu}}=1+\frac{1}{2}\lambda_\nu+\frac{1\cdot 3}{2\cdot 4}\lambda_\nu^2+\cdots. \tag{4}\]

Nunmehr denke man den Zahlwert von \(\lambda_0=\lambda(\omega)\) gegeben, jedoch von 0, 1, \(\infty\) verschieden, da wir für letztere Fälle die zugehörigen \(\omega\) als reelle rationale Brüche sofort charakterisieren können. Irgend ein zu \(\lambda_0\) gehöriger Wert \(\omega\) wird also im Innern der Halbebene liegen, und demnach wird sich \(\omega_\nu=2^\nu\omega\) mit wachsendem \(\nu\) schneller und schneller von der reellen \(\omega\)-Axe entfernen. Um aber die erste Recursionsformel (2) zur Verwendung zu bringen, wollen wir unter \(\omega\) insbesondere dasjenige zu \(\lambda_0\) gehörende Argument verstehen, welches innerhalb unseres früher eingegrenzten Polygons \(F_6\) zweiter Stufe gelegen ist (cf. \Go{de-fig-1-068}{Fig. 68}, I \Go{de-f-I-279}{p. 279}), wobei betreffs der Randpunkte an der damals gegebenen Vorschrift festzuhalten ist.

Bei der Berechnung von \(\lambda_1\) aus \(\lambda_0\) vermöge obiger Formel (2) müssen wir nun einen ausgiebigen Gebrauch von den bezüglichen Figuren des Bd. I machen, um nämlich das Vorzeichen der Wurzel \(\sqrt{\lambda_0(\lambda_0-1)}\) richtig zu treffen. Durch die Beziehung der \(\lambda\)-Ebene auf das Polygon \(F_6\)\Fn{Vergl. die zugehörigen Zeichnungen in I \Go{de-f-I-294}{p. 294} u. f.} wolle man sich die Lage des Punktes \(\omega(\lambda_0)\) im \(F_6\) annähernd veranschaulichen. Liegt der reelle Teil von \(\omega\) zwischen \(+\frac{1}{2}\) und \(-\frac{1}{2}\), so ist der reelle Teil von \((2\lambda-1)\) negativ, der von \(\sqrt{\lambda(\lambda-1)}\) aber positiv. Die erste dieser beiden Behauptungen bestätigt man leicht durch Vergleich der beiden \Go{de-fig-1-075a}{Figuren 75a} und 76 in I \Go{de-f-I-294}{p. 294}; zum Beweise der letzteren beachte man, dass \(\lambda(\lambda-1)\) auf dem ganzen Rande des in I \Go{de-f-I-289}{p. 289} gezeichneten Polygons \(F_3\) reell und negativ ist. Man setzt diese elementare Betrachtung leicht fort und wolle überdies bemerken, dass jede einzelne der Zahlen \(\omega_1\), \(\omega_2\), \(\omega_3\), \(\ldots\), falls es nötig sein sollte, durch einmalige oder wiederholte Ausübung von \(S^{\pm 2}\) nach \(F_6\) zurückverlegt werden kann. Da aber bei \(S^{\pm 2}\) weder \(\lambda\) noch \(\sqrt{\lambda(\lambda-1)}\) eine Änderung erfährt, so leitet man ohne Mühe die folgende bei der recurrenten Berechnung der \(\lambda_1\), \(\lambda_2\), \(\ldots\) aus \(\lambda_0\) allgemein gültige Regel ab: \emph{Die Zahl \(\sqrt{\lambda_\nu(\lambda_\nu-1)}\) ist stets so zu wählen, dass das Vorzeichen ihres reellen Teiles dem des reellen Teiles von \((2\lambda_\nu-1)\) entgegengesetzt ist. Ist aber \(\sqrt{\lambda_\nu(\lambda_\nu-1)}\) rein imaginär, so gilt entweder das Gleiche von \((2\lambda_\nu-1)\), wo dann beide Zahlen entgegengesetztes \NFolio{II}{113}Zeichen haben sollen; oder es ist \((2\lambda_\nu-1)\) reell und absolut kleiner als \(1\), und in diesem Falle ist \(\sqrt{\lambda_\nu(\lambda_\nu-1)}\) als positiv imaginäre Zahl zu fixieren.}

Liegt \(\omega_\nu'=S^{\pm 2\varkappa}(\omega_\nu)\) im Polygon \(F_6\), so ist \(\lambda_\nu=\lambda(\omega_\nu)=\lambda(\omega_\nu')\); der Punkt \(\omega_\nu'\) wird aber mit wachsendem \(\nu\) mehr und mehr in die Spitze \(\omega=i\infty\) von \(F_6\) hineingetrieben. Nun aber ist sehr wichtig, dass sich von \(\omega_\nu'\) aus infolge der nicht näher bestimmten Zahl \(\varkappa\) das ursprüngliche \(\omega\) noch nicht vollständig berechnen lässt, sondern nur erst dessen imaginärer Bestandteil, der offenbar gleich dem durch \(2^\nu\) dividierten imaginären Bestandteil von \(\omega_\nu'\) ist. Inzwischen liegt es überhaupt schon im Princip der bisher eingeschlagenen Überlegung begründet, dass wir durch dieselbe vorab nicht mehr als den imaginären Bestandteil von \(\omega\) bestimmen können.

Man möge nämlich die Recursionsrechnung vermöge (2) bis zu einem solchen \(\lambda_\nu\) bez. \(\omega_\nu'\) getrieben haben, dass man in erster Annäherung die für \(\omega=i\infty\) gültige Formel
\[\lambda_\nu=-\frac{1}{16}e^{-\pi i\omega_\nu'} \tag{5}\]
in Anwendung bringen kann. Hier löse man nun nach \(\omega_\nu'\) auf und gehe dann sogleich zum ursprünglichen \(\omega\) zurück; es folgt
\[-\frac{\log(-16\lambda_\nu)}{2^\nu\pi i}=\omega+c,\]
unter \(c\) eine reelle Zahl verstanden, die hier in der That infolge des links auftretenden Logarithmus unbestimmt bleibt. Verstehen wir also unter \(|z|\) in üblicher Weise den absoluten Betrag der Zahl \(z\), so kommt endlich:
\[\omega=c_1+i\frac{\log|16\lambda_\nu|}{2^\nu\pi}, (\lim\nu=+\infty), \tag{6}\]
wo \(c_1\) eine nicht näher bestimmbare reelle Constante ist und der Logarithmus reell genommen werden mag. \emph{Unsere Kette von Transformationen zweiter Ordnung giebt uns also nicht bereits \(\omega\) selbst, sondern nur erst die zur Operation \(S\) gehörende Bahncurve\Fn{Cf. I \Go{de-f-I-163}{p. 163} u. f.}, auf welcher der Punkt \(\omega\) gelegen ist.}

Um \(\omega\) vollständig zu gewinnen, müssen wir auch noch die zweite Recursionsformel (2) verwerten und vermöge derselben von \(\lambda_0\) aus die Reihe der Werte \(\lambda_{-1}\), \(\lambda_{-2}\), \(\ldots\) berechnen. Die Überlegung gestaltet sich hier im einzelnen ganz ähnlich wie vorhin: Man wolle \NFolio{II}{114}z. B. bemerken, dass der einzelne der Punkte \(\omega_{-1}\), \(\omega_{-2}\), \(\ldots\) entweder selbst schon im \(F_6\) gelegen ist oder doch durch einmalige oder wiederholte Anwendung einer Operation \(TS^{\pm 2}T\) nach \(F_6\) zurückverlegt werden kann (vergl. \Go{de-fig-1-068}{Fig. 68} I \Go{de-f-I-279}{p. 279} oder auch \Go{de-fig-1-082}{Fig. 82} I \Go{de-f-I-355}{p. 355}). Diese letztere Operation ändert weder \(\lambda\) noch \(\sqrt{1-\lambda}\), und wir stellen für die Recursionsrechnung mit der zweiten Formel (2) leicht die Regel auf: Das Vorzeichen von \(\sqrt{1-\lambda_\nu}\) ist stets so zu wählen, \emph{dass der reelle Bestandteil von \(\sqrt{1-\lambda_\nu}\) positiv ist;} rein imaginär kann \(\sqrt{1-\lambda_\nu}\) für \(\nu<0\) nie werden; sollte aber \(\sqrt{1-\lambda_0}\) rein imaginär sein, so wähle man diese Grösse als solche \emph{positiv.}

Für negative Indices \(\nu\) können wir, wie schon bemerkt, jeder Grösse \(\omega_\nu\) ein \(\omega_\nu'\) durch
\[T(\omega_\nu')=S^{\pm 2\varkappa}T(\omega_\nu) \tag{7}\]
an die Seite stellen, so dass \(T(\omega_\nu')\) im \(F_6\) liegt. Man sieht, dass solcherweise \(\omega_\nu'\) mit wachsendem \(\nu\) mehr und mehr in die Spitze \(\omega=0\) des Polygons \(F_6\) hineingetrieben wird; hier aber können wir von \(\omega_\nu'\) aus bei unbekanntem \(\varkappa\) nicht direct auf \(\omega\) zurückschliessen, sondern vielmehr nur erst auf die zu \(TST\) gehörende Bahncurve, auf welcher \(\omega\) gelegen ist.

Für die Umgebung der Spitze \(\omega=0\) unseres Polygons \(F_6\) gilt nun in erster Annäherung:
\[\lambda(\omega)=-16e^{-\frac{\pi i}{\omega}},\]
woraus sich nach kurzer Zwischenrechnung für das gesuchte zu \(\lambda_0\) gehörende \(\omega\) die neue Darstellung gewinnen lässt:
\[\frac{1}{\omega}=c_2+i\frac{\log|16^{-1}\cdot\lambda_{-\nu}|}{2^\nu\pi}, (\lim\nu=+\infty). \tag{8}\]
Um Übereinstimmung mit Formel (6) zu erzielen, haben wir hier den Index \(\nu\) wieder als positive hinreichend gross gewählte Zahl gedacht. Den Logarithmus in (8) wolle man reell wählen; er wird alsdann negativ ausfallen (da \(\lambda_{-\nu}\) mit wachsendem \(\nu\) sich der Null nähert), und dies muss ja auch der Fall sein, damit der in (8) gegebene Wert \(\omega\) der positiven Halbebene angehört. Endlich ist \(c_2\) eine reelle Constante, die unbestimmt bleibt; (8) liefert uns also, wie schon bemerkt, nur erst die zu \(TST\) gehörende Bahncurve durch den gesuchten Punkt.

Um endlich zu \(\omega\) selbst zu gelangen, wird man die Gleichungen (6) und (8) mit einander multiplicieren, um alsdann durch Trennung des Reellen vom Imaginären zwei Gleichungen für \(c_1\) und \(c_2\) zu erhalten. Wenn wir im Verlauf der Rechnung zur Abkürzung
\NFolio{II}{115}\[\Lambda_\nu=-\frac{\log|16\lambda_\nu|\cdot\log|16^{-1}\lambda_{-\nu}|}{4^\nu\pi^2} \tag{9}\]
schreiben, so kommt für den gesuchten Wert \(\omega\) die Darstellung:
\[\omega=\pm\frac{2^\nu\pi\sqrt{\Lambda_\nu-\Lambda_\nu^2}}{\log|16^{-1}\lambda_{-\nu}|}-i\frac{2^\nu\pi\Lambda_\nu}{\log|16^{-1}\lambda_{-\nu}|}, (\lim\nu=+\infty). \tag{10}\]
Es erscheint hiernach denkbar, \emph{die Gleichung \(\lambda(\omega)=\lambda_0\) nach \(\omega\) durch eine doppelte Kette von unendlich vielen quadratischen Gleichungen vermittelst Logarithmen aufzulösen.} Welcher von den beiden Werten (10) übrigens der richtige ist, wird man aus der gegebenen Zahl \(\lambda_0\) mit Hinblick auf die Werteverteilung von \(\lambda(\omega)\) im Polygon \(F_6\) leicht entscheiden\Fn{Die Entwicklung des Textes in ihrer allgemeinen Form, welche den gleichzeitigen Gebrauch beider Formeln (2) als erforderlich erscheinen liess und die bei beliebigem complexen \(\lambda_0\) gültige Formel (10) ergab, ist erst in letzter Zeit vom \Sp{Herausgeber} geleistet.}.

Wenden wir auf \(\lambda(\omega)\) die dritte Transformation zweiter Ordnung \(\omega'=\frac{\omega+1}{2}\) wiederholt an, so erhalten wir Werte des \(\lambda\) für eine Kette von Punkten \(\omega\), \(\omega_1\), \(\omega_2\), \(\ldots\) des Polygons \(F_6\), die mehr und mehr in die dritte, bei \(\omega=1\) gelegene Spitze von \(F_6\) hineingetrieben werden. Die betreffenden Werte \(\lambda\) werden dabei gegen 1 convergieren, und es hat dies zur Folge, dass wir etwas Convergentes erhalten, wenn wir alle diese \(\lambda\)-Werte mit einander multiplicieren. In der That zeigt sich, dass das solcherweise zu gewinnende Product, mit einer geeigneten Potenz von \(\omega_2\) multipliciert, eine höchst einfache Modulform liefert. Statt übrigens \(\lambda(\omega)\) durch \(\omega'=\frac{\omega+1}{2}\) zu transformieren, kann man auch \(\frac{\lambda}{\lambda-1}\) d. i. \(k'^2(\omega)\) durch \(\omega'=2\omega\) transformieren und hat alsdann unter Gebrauch der Abkürzung \(k_\nu'=k'(2^\nu\omega)\) zufolge der Formel (4) des vorigen Paragraphen die Recursionsformel zu verwenden:
\[k_\nu'=\frac{2\sqrt{k_{\nu-1}'}}{1+k_{\nu-1}'}.\FnM \tag{11}\]\FnT{Dass mit wachsendem \(\nu\) die aus (11) zu berechnenden \(k_\nu'\) gegen 1 convergieren, folgt ganz unabhängig von der vorliegenden Bedeutung des \(k'\) aus der \emph{Gauss}'schen Theorie des \emph{arithmetisch-geometrischen Mittels} (cf. Gauss' Werke, Bd. 3 p. 352 u. f.)}
Die Bildung des unendlichen Productes \(k'k_1'k_2'\ldots\) und die Auswertung desselben führen uns direct auf die hier in Betracht kommenden Entwicklungen \emph{Jacobi's} im Artikel 38 der \emph{Fundamenta nova}, auf \NFolio{II}{116}welche wir uns hier der Kürze halber beziehen dürfen\Fn{Vergl. Jacobi's Werke, Bd. I \Go{de-f-I-149}{p. 149} u. f.}. Jacobi's Formeln, in die neuere Bezeichnungsweise umgesetzt, liefern die Relationen:
\[\left\{\begin{aligned} \frac{\omega_2}{\pi}&=\frac{\sqrt[3]{2kk'}}{\sqrt{k'}\sqrt[12]{\Delta}}\cdot\left\{\sqrt{k_1'}\sqrt{k_2'}\sqrt{k_3'}\ldots\right\}, \\ \frac{\omega_2}{\pi}&=\frac{\sqrt[3]{2kk'}}{\sqrt[12]{\Delta}}\cdot\left\{\frac{2}{1+k'}\cdot\frac{2}{1+k_1'}\cdot\frac{2}{1+k_2'}\cdots\right\}. \end{aligned}\right. \tag{12}\]
Die Formeln (11) und (12) ergeben eine sehr merkwürdige Darstellung des Argumentes \(\omega_2\) bei gegebenen Werten von \(\lambda\) und \(\Delta\)\Fn{Das genaue Analogon der Jacobi'schen Productbildung würde für die beiden zuerst betrachteten Repräsentanten der Transformation zweiter Ordnung darin bestehen, dass wir im Anschluss an die zweite Formel (2) \Go{de-f-II-111}{p. 111} die \emph{unendliche Reihe:} \[\lambda_0+\lambda_{-1}+\lambda_{-2}+\cdots\] herstellten, von der ersten Formel (2) \Go{de-f-II-111}{p. 111} aus aber die Reihe: \[\lambda_0^{-1}+\lambda_1^{-1}+\lambda_2^{-1}+\cdots.\] Jedoch müssen wir hier von einer eingehenden Untersuchung dieser Reihen absehen.}.

\ShortRule
Es unterliegt keinem Zweifel, dass Entwicklungen, wie wir sie hier für die zweite Stufe durchgeführt haben, sich auch an die Stufen 3, 4, \(\ldots\) knüpfen lassen, wo dann die Formeln (5) etc. des vorangehenden Paragraphen in Kraft treten. Inzwischen würden uns solche Entwicklungen zu weit abführen und doch qualitativ nichts Neues darbieten.

\clearpage
\UnitStart{2-4-4}{3}{IV, 4. Von der Aufstellung der Modulargleichungen höherer Stufe unter besonderer Berücksichtigung von m=5 und 16}{4}
\NFolio{II}{117}\ChapNo{Viertes Kapitel.}\ChapTitle{Von der Aufstellung der Modulargleichungen höherer Stufe unter besonderer Berücksichtigung von \(m=5\) und 16.}
Unter den Transformationsgleichungen höherer Stufe, für deren Existenz und Beschaffenheit im vorigen Kapitel die allgemeinen Grundlagen entwickelt wurden, zeichneten sich durch ihre eleganten Eigenschaften die \emph{Modulargleichungen} höherer Stufe aus; solche wollen wir im gegenwärtigen Kapitel wirklich bilden. Modulargleichungen gab es, wie wir fanden, nur für Hauptmoduln; aber es scheint im Gebiete der Congruenzgruppen nur eine beschränkte Anzahl solcher Moduln zu geben, so dass auch die Zahl verschiedenartiger Modulargleichungen eine begrenzte sein würde\Fn{Vgl. die für Primzahlstufen vollständige Aufzählung der Hauptmoduln in Hrn. \Name{Gierster}'s Arbeit: \emph{Über Congruenzgruppen von Primzahlstufe,} Math. Ann. Bd. 22 (1883).}. Unsere Betrachtung bleibt natürlich auf die von I her bekannten Hauptmoduln beschränkt, und zwar sollen in erster Linie die Galois'schen Hauptmoduln, sodann aber die bei der achten und sechzehnten Stufe auftretenden Wurzeln aus \(\lambda\) etc. zur Geltung kommen. Nur diese letzteren Gleichungen sind der überlieferten Theorie bekannt\Fn{Man vgl. die geschichtlichen Referate in dem \Go{de-f-II-2}{p. 2} genannten Werke von \Name{Enneper-Müller}.}, und sie gehören gewiss auch zu den einfachsten überhaupt existierenden Modulargleichungen. Dagegen gewannen wir erst vermöge unserer gruppentheoretischen Principien die naturgemässe Begriffsumgrenzung der Modulargleichungen, und dass hier die Modulargleichungen der Galois'schen Hauptmoduln eben, weil sie zu ausgezeichneten Untergruppen gehören, die erste und wichtigste Stelle einnehmen müssen, wird man leicht ermessen.

Wir nennen gleich die beiden Hülfsmittel, durch welche die Aufstellung der Modulargleichungen in den beiden für uns in Betracht kommenden Fällen von vornherein vereinfacht werden kann. Vor allen Dingen werden wir gewisse \emph{invariantentheoretische} Operationsweisen verwenden, \NFolio{II}{118}die uns der Art nach aus den Vorlesungen über das Ikosaeder bekannt sind, und deren Eingreifen in die hier vorliegende Fragestellung sich leicht aus den Entwicklungen des vorigen Kapitels ergiebt. Hierüber hinaus werden wir einen wenn auch beschränkten Gebrauch von der \emph{Verzweigung} der Modulargleichung zu machen haben. Insbesondere für niedere Transformationsgrade kann man mit Hülfe dieser Mittel die Gestalt der Modulargleichung so weit umgrenzen, dass nur noch wenige Zahlencoefficienten durch Einsetzung der nach Potenzen von \(r\) fortschreitenden Reihenentwicklungen unserer Moduln zu berechnen bleiben.

Bei allen diesen Darlegungen handelt es sich um jene Grundgedanken, welche Hr. \Name{Klein} zumal in seiner wiederholt genannten Arbeit vom Herbst 1879 entwickelt hat (\emph{Zur Theorie der elliptischen Modulfunctionen}, Sitzungsber. d. Münchener Akademie vom Dec. 1879, Math. Ann. Bd. 17). Die Ausführungen in ihrer hier vorliegenden Form sind, soweit nicht andere Citate angemerkt werden, erst vom \Sp{Herausgeber} gegeben worden, so insbesondere die unten folgenden Entwicklungen zur Theorie der \Name{Jacobi-Sohncke}'schen Modulargleichungen.

\SecHead{\SecMark{2-4-4-s1}{§ 1. Existenz und Anzahl der Modulargleichungen für die zu betrachtenden Hauptmoduln}}{§ 1.}{Existenz und Anzahl der Modulargleichungen für die zu betrachtenden Hauptmoduln.}
Für die Galois'schen Hauptmoduln \(\lambda(\omega)\), \(\xi(\omega)\), \(\mu(\omega)\) und \(\zeta(\omega)\) oder, anders ausgesprochen, für Doppelverhältnis, Tetraeder-, Oktaeder- und Ikosaederirrationalität ergeben sich aus den Entwicklungen des \Go{de-2-4-4-s8}{§ 8} Kap. 3 (\Go{de-f-II-102}{p. 102} u. f.) unmittelbar folgende Resultate:

\emph{Die einzelne der genannten vier Modulfunctionen besitzt für jeden gegen ihre Stufe \(m\) relativ primen Transformationsgrad \(n\) im ganzen \(\mu(m)\) verschiedene Modulargleichungen, die alle aus einer unter ihnen dadurch hervorgehen, dass wir bei ungeändertem ursprünglichen Modul auf den transformierten der Reihe nach die \(\mu(m)\) wohlbekannten linearen \(\lambda\)-, bez. \(\xi\)-, \(\ldots\) Substitutionen der endlichen \(G_{\mu(m)}\) ausüben.}

\emph{Eine erste unter diesen übrigens durchaus coordinierten Gleichungen ist z. B. diejenige, welche den betreffenden Hauptmodul, gebildet für die Argumente}
\[R(\omega)=V\left(\frac{A\omega+Bm}{D}\right) \tag{1}\]
\emph{zu Wurzeln hat, die Bezeichnungen von} (1) \emph{in der Bedeutung von} (7) \Go{de-f-II-108}{p. 108} \emph{gebraucht, so dass wir in} (1) \emph{ein zum Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) gehörendes Repräsentantensystem \(m^{\text{ter}}\) Stufe haben.}

\NFolio{II}{119}Bei der sechzehnten Stufe gebrauchen wir an Stelle der \(\sqrt[8]{\lambda}\) etc. sogleich die in I \Go{de-f-I-665}{p. 665} erklärten Bezeichnungen \(\varphi\), \(\psi\), \(\chi\). Die zu diesen Modulfunctionen gehörenden Gruppen \(\Gamma_{48}\) waren jeweils in einer gewissen zur zweiten Stufe gehörenden \(\Gamma_3\) ausgezeichnet enthalten\Fn{Vgl. hier überall die Angaben von I \Go{de-f-I-665}{p. 665} u. f.}, und die einzelne dieser \(\Gamma_3\) reducierte sich bezüglich ihrer \(\Gamma_{48}\) auf eine Diedergruppe \(G_{16}\); der betreffende Hauptmodul \(\varphi\), \(\psi\) oder \(\chi\) erfuhr bei dieser \(G_{16}\) die Diedersubstitutionen in der wohlbekannten Gestalt. Wir schliessen sofort:

\emph{Der Hauptmodul \(\varphi\) (ebenso wie auch \(\psi\) und \(\chi\)) besitzt für jeden ungeraden Transformationsgrad \(n\) sechzehn unterschiedene Modulargleichungen, welche alle aus einer unter ihnen dadurch entstehen, dass wir bei unverändertem ursprünglichen Modul auf den transformierten die sechzehn Diedersubstitutionen der \(G_{16}\) ausüben.} In der That werden ja die Gruppen \(\Gamma_{48}\), wie man sich überzeugen wolle, alle drei durch \(W(\omega)=n\omega\) in sich transformiert.

Unter den sechzehn Modulargleichungen ist eine diejenige, welche zu Wurzeln die betreffende Modulfunction, gebildet für die Argumente
\[R(\omega)=V\left(\frac{A\omega+16B}{D}\right),\quad V\equiv\begin{pmatrix} D, & 0 \\ 0, & D^{-1} \end{pmatrix}, \Mod{16}, \tag{2}\]
hat. Indessen wolle man bemerken, dass die drei gleichberechtigten \(\Gamma_{48}\) eine ausgezeichnete \(\Gamma_{384}\) gemeinsam haben, die sich modulo 16 auf die \(G_4\)
\[\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 5, & 8 \\ 8, & 13 \end{pmatrix},\quad \begin{pmatrix} 9, & 0 \\ 0, & 9 \end{pmatrix},\quad \begin{pmatrix} 13, & 8 \\ 8, & 5 \end{pmatrix}\]
reduciert. Wir dürfen also, unabhängig davon, welche von den drei Functionen \(\varphi\), \(\psi\), \(\chi\) gerade betrachtet wird, den in (2) gegebenen \(R\) eine beliebige Operation der \(\Gamma_{384}\) vorsetzen und wählen hierzu die besondere
\[\begin{pmatrix} D^{-1}, & 4-4\left(\frac{2}{D}\right) \\ 4-4\left(\frac{2}{D}\right), & D \end{pmatrix},\]
welche sich mit \(V\) zu der Modulsubstitution vereint:
\[\omega'=\frac{\omega+4-4\left(\frac{2}{D}\right)}{\omega\left(4-4\left(\frac{2}{D}\right)\right)+1+32\left(1-\left(\frac{2}{D}\right)\right)}.\]
\emph{Das in Rede stehende Repräsentantensystem nimmt daraufhin die Gestalt an:}
\NFolio{II}{120}\[R(\omega)=\frac{A\omega+16B+4D\left(1-\left(\frac{2}{D}\right)\right)}{4A\left(1-\left(\frac{2}{D}\right)\right)\omega+D+32(2B+D)\left(1-\left(\frac{2}{D}\right)\right)}, \tag{3}\]
\emph{wobei für \(A\), \(B\), \(D\) die bekannten Bedingungen bestehen, dass \(AD=n\), \(0\leqq B<D\) ist, und dass \(A\), \(B\), \(D\) einen gemeinsamen Factor nicht aufweisen.}

Von hier aus werden wir uns die 48 Repräsentantensysteme für den einzelnen unserer drei Hauptmoduln dadurch herstellen, dass wir 48 bezüglich der zugehörigen \(\Gamma_{48}\) inäquivalente Modulsubstitutionen auf (3) ausüben. Sechzehn unter diesen 48 Systemen (durch die betreffende \(\Gamma_3\) bestimmt) correspondieren den sechzehn Modulargleichungen; den übrigen \(2\cdot 16\) Repräsentantensystemen entsprechen ersichtlich zwei Systeme von je 16 Gleichungen, welche mit den Modulargleichungen an Grad und Gestalt in voller Übereinstimmung sind, nur dass (sofern es sich etwa um \(\varphi\) handelt) das transformierte \(\varphi\) durch diese Gleichungen nicht an das ursprüngliche \(\varphi\), sondern statt dessen an das ursprüngliche \(\psi\) bez. \(\chi\) gebunden erscheint. Wollen wir auch für diese Repräsentantensysteme die Relationen zwischen ursprünglichem und transformiertem \(\varphi\) haben, so werden wir eben nicht mehr mit Gleichungen des Grades \(\psi(n)\) zu thun haben; vielmehr werden nach den Regeln des vorigen Kapitels hier im ganzen vier irreducibele Relationen des Grades \(8\psi(n)\) eintreten.~---

Modulargleichungen für \(\sqrt[4]{\lambda}\) lassen sich aus den 16 Modulargleichungen von \(\sqrt[8]{\lambda}\) ohne weiteres dadurch herstellen, dass man dieselben in gewisser Reihe zu Paaren mit einander multipliciert. Fährt man in gleicher Weise fort, so gewinnt man Modulargleichungen für \(\sqrt{\lambda}\) und kann endlich dadurch, dass man die \(3\cdot 16\) \(\varphi\), \(\psi\), \(\chi\)-Modulargleichungen in richtiger Folge zu je acht multipliciert, die sechs \(\lambda\)-Modulargleichungen aus ihnen herstellen. Andrerseits könnte man versuchen, in einer einzelnen \(\varphi\)-Modulargleichung etwa \(\varphi=x^2\), \(\varphi'=y^2\) zu setzen, und die entspringende Relation \(2\psi(n)^{\text{ten}}\) Grades zwischen \(x\) und \(y\) auf ihre Reducibilität untersuchen. Ist unsere obige Angabe über die Nichtcongruenzmoduln (\Go{de-f-II-98}{p. 98}) begründet, so darf eine Reduction in zwei Relationen des Grades \(\psi(n)\) hier nicht mehr eintreten. Wir werden das weiter unten an einem einzelnen Beispiele wirklich durchführen.

Wenn man sich die Rechnungen vergegenwärtigt, welche die Modulargleichungen von \(\sqrt[8]{\lambda}\) in die für \(\sqrt[4]{\lambda}\) überführen, so ist evident, dass erstere Gleichungen einfachere Gestalt darbieten werden als letztere. \NFolio{II}{121}Auch bei den Wurzeln aus \(\Delta\) wurden die Transformationsgleichungen um so einfacher, je höher die Stufe der betreffenden Wurzel war. Von diesem Gesichtspunkt geleitet wird man es zweckmässig finden, auch noch den Hauptmodul \(\sqrt[24]{\lambda(\lambda-1)}\) zur Bildung von Modulargleichungen heranzuziehen\Fn{Vergl. hier und weiterhin I \Go{de-f-I-674}{p. 674}.}; denn die Stufe desselben war \(m=48\), und wir werden demgemäss nur den Transformationsgrad auf ungerade durch 3 nicht teilbare Zahlen \(n\) einzuschränken haben, sofern wir an den Voraussetzungen des vorigen Kapitels festhalten wollen. Thatsächlich sind auch diese Modulargleichungen verschiedentlich betrachtet worden (worüber wir noch weiter unten die Nachweise geben); entwickeln wir also hier noch kurz, welche Grundlage das vorige Kapitel für die Modulargleichungen von \(\sqrt[24]{\lambda(\lambda-1)}\) ergiebt!

Der Hauptmodul \(\sqrt[24]{\lambda(\lambda-1)}\) ändert sich bei einer beliebigen, nur der Bedingung \(\gamma\equiv 0\Mod{2}\) genügenden Modulsubstitution nach unseren früheren Untersuchungen um den Factor:
\[\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{8}3\alpha(2\beta+\gamma)+\frac{2\pi i}{3}(\alpha^2+\gamma^2)(\alpha\beta+\gamma\delta)} \tag{4}\]
und gehört sonach zu einer \(\Gamma_{72}\) der Stufe 48, welche sich vollständig durch die drei Congruenzen charakterisieren lässt:
\[\gamma\equiv 0, (\text{md. }2),\quad \alpha\beta+\gamma\delta\equiv 0, (\text{md. }3),\quad \beta+\frac{\gamma}{2}\equiv 0, (\text{md. }8). \tag{5}\]
In der durch die erste dieser Bedingungen definierten \(\Gamma_3\) der Stufe 2 ist \(\Gamma_{72}\) ausgezeichnet enthalten, und \(\Gamma_3\) reduciert sich bez. \(\Gamma_{72}\) auf eine \emph{cyclische} \(G_{24}\), als deren Erzeugende wir \(S\):
\[\sqrt[24]{\lambda(\lambda-1)'}=e^{-\frac{\pi i}{12}}\sqrt[24]{\lambda(\lambda-1)} \tag{6}\]
ansehen können. Da für jeden gegen 2 und 3 primen Transformationsgrad \(n\equiv n^{-1}\Mod{24}\) ist, so beweist man aufs leichteste an den Congruenzen (5), dass \(\Gamma_{72}\) durch \(W(\omega)=n\omega\), modulo 48 betrachtet, in sich transformiert wird. Es ergeben sich also unmittelbar die Sätze: \emph{Für unseren in Rede stehenden Hauptmodul existieren bei jedem gegen \(6\) relativ primen Transformationsgrad \(n\) im ganzen \(24\) verschiedene Modulargleichungen; dieselben entstehen alle aus einer unter ihnen, indem man den transformierten Modul (bei unverändertem ursprünglichen) der aus} (6) \emph{zu erzeugenden cyclischen \(G_{24}\) unterwirft.}~---

Die mit der \(\Gamma_{72}\) gleichberechtigten Untergruppen, sowie sonstige Hauptmoduln ziehen wir nicht mehr besonders in Betracht.

\NFolio{II}{122}\SecHead{\SecMark{2-4-4-s2}{§ 2. Von der Vertauschbarkeit der Argumente in den linken Seiten der Modulargleichungen}}{§ 2.}{Von der Vertauschbarkeit der Argumente in den linken Seiten der Modulargleichungen.}
Die linke Seite einer Modulargleichung erster Stufe \(f(J', J)=0\) war eine symmetrische Function ihrer beiden Argumente \(J'\) und \(J\); wir untersuchen nunmehr, welchen Verhältnissen wir in dieser Richtung bei den Modulargleichungen höherer Stufe begegnen. Sei demnach \(\tau\) ein Hauptmodul \(m^{\text{ter}}\) Stufe, für welchen bei Transformation \(n^{\text{ter}}\) Ordnung \(\varkappa\) Modulargleichungen existieren. Eine unter ihnen schreiben wir \(f(\tau', \tau)=0\) und denken die linke Seite derselben als ganze Function sowohl von \(\tau\), wie \(\tau'\), gestaltet, welche beide Argumente alsdann in \(f\) bis auf den Grad \(\psi(n)\) ansteigen. Ausführlicher geschrieben ist:
\[f\left(\tau\left(\frac{a\omega+b}{c\omega+d}\right), \tau(\omega)\right)=0, \tag{1}\]
und da diese Gleichung in \(\omega\) identisch besteht, so ziehen wir aus derselben sofort die weitere Gleichung:
\[f\left(\tau(\omega), \tau\left(\frac{+d\omega-b}{-c\omega+a}\right)\right)=0. \tag{2}\]
Wir schreiben in (2) für den ursprünglichen Modul \(\tau(\omega)\) wieder kurz \(\tau\), für den transformierten \(\tau'\), wodurch unsere Gleichung in \(f(\tau, \tau')=0\) übergeht. Sie ist offenbar selbst wieder eine der \(\varkappa\) Modulargleichungen und also folgern wir mühelos den Satz: \emph{Bei Vertauschung der Argumente \(\tau\), \(\tau'\) werden die linken Seiten unserer \(\varkappa\) Modulargleichungen teils zu Paaren vertauscht, teils vielleicht in sich selbst transformiert;} von etwa zutretenden constanten Factoren sehen wir dabei zunächst völlig ab.

Des genaueren können wir den erhaltenen Satz folgendermassen durchbilden: Die Gleichungen (2) schreiben wir unter Aufnahme einer sogleich näher zu bestimmenden Modulsubstitution \(V\):
\[f\left[\tau(\omega), \tau\left(V^{-1}V\left(\frac{+d\omega-b}{-c\omega+a}\right)\right)\right]=0.\]
Es soll aber \(V\) so gewählt werden, dass \(V\left(\frac{+d\omega-b}{-c\omega+a}\right)\) und \(\frac{a\omega+b}{c\omega+d}\) in dem nämlichen unter den \(\varkappa\) zu den \(\varkappa\) Modulargleichungen gehörenden Repräsentantensystemen enthalten sind; wir erreichen das stets und nur dadurch, dass wir \(V\) aus der Congruenz
\[V\left(\frac{+d\omega-b}{-c\omega+a}\right)\equiv\frac{a\omega+b}{c\omega+d}, \Mod{m} \tag{3}\]
bestimmen. Des weiteren nehmen wir die Formel:
\NFolio{II}{123}\[\tau(V^{-1}(\omega))=\frac{\mathsf{A}\tau(\omega)+\mathsf{B}}{\Gamma\tau(\omega)+\Delta} \tag{4}\]
zu Hülfe und führen solcherweise die Gleichung (2) über in
\[f\left(\tau, \frac{\mathsf{A}\tau'+\mathsf{B}}{\Gamma\tau'+\Delta}\right)=0, \tag{5}\]
welch' letzterer Gleichung \(\tau'=\tau\left(\frac{a\omega+b}{c\omega+d}\right)\) genügt. Also das Resultat: \emph{Wenn wir in der ursprünglich vorgelegten Gleichung die Argumente der linken Seite \(\tau'\) und \(\tau\) mit einander vertauschen, sodann aber auf \(\tau'\) noch eine gewisse, in der zugehörigen \(G_\varkappa\) enthaltene lineare Substitution ausüben, so kommen wir zur ursprünglichen Gleichung zurück.}

Die nähere Untersuchung wird sich bei dieser Sachlage vor allem auf die Substitution \(V\) beziehen, als deren Coefficienten wir aus (3) die folgenden berechnen:
\[\left\{\begin{aligned} \alpha&\equiv(a^2+bc)n^{-1}, &\quad \delta&\equiv(bc+d^2)n^{-1}, \\ \beta&\equiv(a+d)bn^{-1}, &\quad \gamma&\equiv(a+d)cn^{-1}, \end{aligned}\right\}\Mod{m}. \tag{6}\]
Man wird nun zweckmässig
\[\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}=\begin{pmatrix} n\alpha', & \beta' \\ n\gamma', & \delta' \end{pmatrix} \tag{7}\]
setzen und erhält solcherweise aus allen \(\varkappa\) in Betracht kommenden Repräsentantensystemen je eine einzelne Transformation \(n^{\text{ter}}\) Ordnung, wenn man in (7) die Modulsubstitution \(\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\) ein zur \(\Gamma_\mu\) von \(\tau(\omega)\) gehörendes Repräsentantensystem der \(\Gamma_{\frac{\mu}{\varkappa}}\) durchlaufen lässt. Vermöge (7) nehmen aber die Coefficienten (6) von \(V\) die Gestalt an:
\[\left\{\begin{aligned} \alpha&\equiv n\alpha'^2+\beta'\gamma', &\quad \delta&\equiv n^{-1}\delta'^2+\beta'\gamma', \\ \beta&\equiv\beta'(\alpha'+\delta'n^{-1}), &\quad \gamma&\equiv\gamma'(n\alpha'+\delta'), \end{aligned}\right\}\Mod{m}. \tag{8}\]
Der bemerkenswerteste Specialfall ist der, dass die so gewonnene Substitution \(V\) der \(\Gamma_\mu\) angehört: \emph{Stets und nur, wenn dies der Fall ist, wird die Modulargleichung, welche zum betreffenden Repräsentanten} (7) \emph{gehört, bei Vertauschung von \(\tau'\) und \(\tau\) in sich selbst übergehen.}

Wir erläutern diese Sätze jetzt dadurch, dass wir erstlich den Fall der Modulargleichungen fünfter Stufe \(m=5\) besonders betrachten; wir bezeichnen dabei die in (7) rechts zur Geltung kommende Operation der \(G_{60}\) durch \(V'\) und müssen übrigens die vierfache Fallunterscheidung \(n\equiv 1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  \Mod{5}\) treffen:

Ist erstlich \(n\equiv 1\), so folgt:
\[V^{-1}\equiv V'^2, \Mod{5}, \tag{9}\] \NFolio{II}{124}woraus ohne weiteres der Satz entspringt: \emph{Nur wenn \(V'\) die Identität oder eine der \(15\) in der \(G_{60}\) enthaltenen Operationen der Periode zwei ist, wird \(V\) der Hauptcongruenzgruppe \(\Gamma_{60}\) angehören; für \(n\equiv 1\Mod{5}\) werden sonach unter allen sechzig Modulargleichungen nur sechzehn bei Vertauschung der Argumente in sich selbst übergehen.}

Im Falle \(n\equiv -1\) folgt:
\[V^{-1}=V'AV'A, \Mod{5},\text{\Sic{k174}} \tag{10}\]
wobei wir unter \(A\) in gewohnter Weise die Spiegelung an der imaginären \(\omega\)-Axe verstehen. Soll \(V^{-1}\equiv 1\) sein, so muss \(V'A\) eine Operation der Periode zwei in der erweiterten \(\overline{G}_{60}\) sein; in dieser Gruppe aber gab es sechzehn Spiegelungen (fünfzehn mit reellem Symmetriekreise und eine ohne einen solchen): \emph{Auch für \(n\equiv -1\) giebt es somit sechzehn Modulargleichungen, welche bei Vertauschung der Argumente in sich übergehen.} Die zugehörigen sechzehn Repräsentantensysteme sind natürlich keineswegs durchgehends wieder jene, welche bei \(n=+1\)\Sic{k175} die Modulargleichungen mit vertauschungsfähigen Argumenten lieferten; jedoch wolle man bemerken, dass das zum Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) gehörende System, dem \(V'=1\) zukommt, in beiden Fällen \(V^{-1}\equiv 1\) liefert.

Um bei \(n\equiv\pm 2\) diejenigen \(V'\) zu finden, welche \(V\equiv 1\) liefern, müssen wir alle Lösungen von
\[\begin{gathered} \pm 2\alpha'^2+\beta'\gamma'\equiv\pm 3\delta'^2+\beta'\gamma'\equiv\pm 1, \\ (\pm 2\alpha'+\delta')\beta'\equiv(\pm 2\alpha'+\delta')\gamma'\equiv 0, \\ \alpha'\delta'-\beta'\gamma'\equiv 1 \end{gathered}\]
aufstellen. Die Anzahl ist in beiden Fällen zehn, \emph{und also giebt es für \(n\equiv +2\), wie für \(n\equiv -2\) unter den sechzig Modulargleichungen insgesamt zehn mit vertauschungsfähigen Argumenten.} Setzen wir \(V'=1\), so wird \(V\equiv\begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix}\); also der Satz: \emph{Bei \(n\equiv\pm 2\) geht die zum Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) gehörende Modulargleichung in sich über, wenn man \(\tau'\) durch \(\tau\), \(\tau\) aber durch \(-\frac{1}{\tau'}\) ersetzt.} Nebenher wolle man noch anmerken: \emph{Die zu den Schemata \(\begin{pmatrix} 0, & -1 \\ n, & 0 \end{pmatrix}\), \(\begin{pmatrix} 0, & 2 \\ 2n, & 0 \end{pmatrix}\) gehörenden Modulargleichungen gehen in allen vier Fällen bei Vertauschung der Argumente in sich über.}

Wir nehmen ferner \(m=16\), berücksichtigen dabei aber nur die \(\varphi\)-Modulargleichungen und bezeichnen die zum Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) gehörende \NFolio{II}{125}Gleichung durch \(f(\varphi', \varphi)=0\). Für dieses Schema folgt aus (8) \(V\equiv\begin{pmatrix} n, & 0 \\ 0, & n^{-1} \end{pmatrix}\Mod{16}\), und es ist nach I \Go{de-f-I-670}{p. 670}:
\[\varphi(V^{-1}(\omega))=(-1)^{\frac{n^2-1}{8}}\varphi(\omega),\]
welche Gleichung jetzt im speciellen an Stelle der obigen Gleichung (4) tritt. Der hiermit gewonnene Satz aber heisst: \emph{Die Modulargleichung \(f(\varphi', \varphi)=0\) geht in sich über, wenn man \(\varphi\) an Stelle von \(\varphi'\), und zugleich \((-1)^{\frac{n^2-1}{8}}\varphi'\) an Stelle von \(\varphi\) setzt;} hier haben wir also Vertauschbarkeit zunächst nur für \(n=8h\pm 1\). Um auch in den Fällen \(n=8h\pm 3\) Schemata anzugeben, bei denen die zugehörige Modulargleichung \(f'=0\) den ursprünglichen und transformierten Modul vertauschungsfähig enthält, specificieren wir (8) in folgender Weise:
\[\left\{\begin{aligned} n&=8h+3, V_3'(\omega)=\begin{pmatrix} 1, & 2 \\ 2, & 5 \end{pmatrix}, V_3\equiv\begin{pmatrix} 8h+7, & 0 \\ 0, & 8h+7 \end{pmatrix} \\ n&=8h+5, V_5'(\omega)=\begin{pmatrix} 1, & 4 \\ 4, & 17 \end{pmatrix}, V_5\equiv\begin{pmatrix} 8h+5, & 8 \\ 8, & 8h+13 \end{pmatrix} \end{aligned}\right\}(\text{md. }16). \tag{11}\]
Diese Substitutionen \(V_\varkappa\) lassen \(\varphi(\omega)\) unverändert, und also gehen die zugehörigen Modulargleichungen \(f'(\varphi(V_\varkappa'(n\omega)), \varphi(\omega))=0\) bei Vertauschung der beiden Argumente in sich über. Bei der Wirkung der \(V_\varkappa'\) auf \(\varphi\) folgt übrigens, dass \(f'\left(\frac{1+i}{\sqrt{2}}\varphi', \varphi\right)\) bez. \(f'(i\varphi', \varphi)\) direct die linke Seite der zum Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) gehörenden Gleichung \(f(\varphi', \varphi)\) ist:
\[f'\left(\frac{1+i}{\sqrt{2}}\varphi', \varphi\right)=f(\varphi', \varphi),\quad n=8h+3, \tag{12}\]
\[f'(i\varphi', \varphi)=f(\varphi', \varphi),\quad n=8h+5. \tag{13}\]
Einen dabei etwa noch auftretenden Factor denken wir mit in \(f\) hineingenommen.~---

Geht eine Modulargleichung bei Vertauschung der beiden Moduln in sich selbst über, so wird ihre linke Seite bei für unabhängig angesehenen Argumenten sich jedenfalls bis auf einen Factor reproducieren, wenn wir diese Argumente permutieren. Aber man folgert aus der Irreducibilität der Gleichung gerade wie bei der ersten Stufe, \emph{dass die linke Seite der Modulargleichung für diesen Fall direct eine symmetrische Function ihrer beiden Argumente sein muss.} Für die \(\varphi\)-Modulargleichungen \(f(\varphi', \varphi)=0\) können wir bei unabhängig gedachten \(\varphi'\), \(\varphi\) im Falle \(n=8h\pm 3\) nur erst die Gleichung:
\NFolio{II}{126}\[f(\varphi, -\varphi')=c\cdot f(\varphi', \varphi), \tag{14}\]
sowie weiter den Satz folgern: Die ganze Function \(f(\varphi', \varphi)\) der beiden Veränderlichen \(\varphi'\) und \(\varphi\) ist symmetrisch in \(\frac{1+i}{\sqrt{2}}\varphi'\), \(\varphi\) bez. in \(i\varphi'\), \(\varphi\), je nachdem \(n=8h+3\) oder \(8h+5\) ist. Um aber von hier aus \(c\) zu bestimmen, wolle man noch die folgende Überlegung anstellen:

Soll eine Wurzel \(\varphi'=\varphi(R(\omega))\) unserer Modulargleichung unendlich werden, so muss \(R(\omega)=\frac{\alpha}{\gamma}\) werden mit \(\alpha\equiv\gamma\equiv 1\Mod{2}\); denn es muss in diesem Falle nach I \Go{de-f-I-665}{p. 665} (2) das Argument von \(\varphi\) in eine \(\Mod{2}\) mit \(\omega=1\) äquivalente Polygonspitze hineinwandern. Nach der Gestalt des \(R\) (cf. (3) \Go{de-f-II-120}{p. 120}) folgt umgekehrt
\[\omega=\frac{\alpha'}{\gamma'}=R^{-1}\left(\frac{\alpha}{\gamma}\right),\quad \alpha'\equiv\gamma'\equiv 1\Mod{2}, \tag{15}\]
so dass das zu \(\varphi'=\infty\) gehörende \(\varphi\) gleichfalls \(\infty\) ist. Da man diese Überlegung leicht umkehrt, so folgt der auch anderweit nutzbringende Satz: \emph{Unter den beiden Grössen \(\varphi'\) und \(\varphi\) ist jede eine \Sp{ganze} algebraische Function der andern.} Die Gestalt von \(f(\varphi', \varphi)\) ist also:
\[f(\varphi', \varphi)=\varphi'^{\psi}+c\varphi^{\psi}+\cdots, \tag{16}\]
wobei in den ausgelassenen Gliedern die Exponenten von \(\varphi'\) und \(\varphi\) durchgehends \(<\psi\) sind.

In Formel (16) hat nun \(c\) offenbar dieselbe Bedeutung wie in (14), da \(\psi(n)\) für \(n>2\) stets eine gerade Zahl ist. Der Wert von \(c\) aber entspringt sofort aus dem Umstande, dass \(f(\varphi', \varphi)\) symmetrisch in \(\frac{1+i}{\sqrt{2}}\varphi'\), \(\varphi\) bez. \(i\varphi'\), \(\varphi\) ist; man hat offenbar
\[\left\{\begin{aligned} c&=i^{\frac{3}{2}\psi(n)} &&\text{ für }n=8h+3, \\ c&=(-1)^{\frac{1}{2}\psi(n)} &&\text{ für }n=8h+5. \end{aligned}\right. \tag{17}\]
Unter Rückgang auf die Bedeutung von \(\psi(n)\) ergiebt sich hieraus schliesslich der in beiden Fällen \(n=8h\pm 3\) gültige Satz: \emph{In der Gleichung \(f(\varphi, -\varphi')=\pm f(\varphi', \varphi)\) gilt nur in dem einen Falle einer Primzahlpotenz \(n\) das untere Zeichen; enthält aber \(n\) wenigstens zwei verschiedene Primfactoren, so gilt stets das obere Zeichen.}

\SecHead{\SecMark{2-4-4-s3}{§ 3. Grundlegung der invariantentheoretischen Methode für die Aufstellung der Modulargleichungen}}{§ 3.}{Grundlegung der invariantentheoretischen Methode für die Aufstellung der Modulargleichungen.}
Sei \(\tau(\omega)\) ein Hauptmodul, der für Transformation \(n^{\text{ter}}\) Ordnung im ganzen \(\varkappa\) Modulargleichungen besitzt. Jede beliebig vorgeschriebene \NFolio{II}{127}unter denselben \(f'(\tau', \tau) = 0\) können wir, wie bekannt, aus einer ersten \(f(\tau', \tau) = 0\) dadurch herstellen, dass wir bei unverändertem \(\tau\) auf \(\tau'\) eine bestimmte, der Gleichung \(f' = 0\) zugeordnete, lineare \(\tau'\)-Substitution der Gruppe \(G_\varkappa\) ausüben. Denken wir die linken Seiten der \(\varkappa\) Modulargleichungen als ganze Functionen von \(\tau'\) und \(\tau\) geschrieben, so haben wir in diesem Sinne auch bei unabhängig gedachten \(\tau'\), \(\tau\) die Identität:
\[f'(\tau', \tau) = \text{Const. } (c'\tau' + d')^\psi \cdot f\left(\frac{a'\tau' + b'}{c'\tau' + d'}, \tau\right). \tag{1}\]
Aber bei der soeben erkannten Reciprocität zwischen ursprünglichem und transformiertem Modul können wir z. B. von \(f'(\tau', \tau) = 0\) aus die übrigen Gleichungen auch dadurch herstellen, dass wir \(\tau'\) unverändert lassen und auf \(\tau\) die Operationen der \(G_\varkappa\) ausüben. Insbesondere wird es eine bestimmte Substitution \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) in der \(G_\varkappa\) geben, welche auf \(\tau\) angewandt zu \(f(\tau', \tau) = 0\) zurückführt; es wird in diesem Sinne die Gleichung identisch bestehen:
\[f(\tau', \tau) = \text{Const. } (c\tau + d)^\psi \cdot f'\left(\tau', \frac{a\tau + b}{c\tau + d}\right). \tag{2}\]
Durch Combination der Identitäten (1) und (2) folgt als neue Identität
\[f(\tau', \tau) = C \cdot (c'\tau' + d')^\psi (c\tau + d)^\psi \cdot f\left(\frac{a'\tau' + b'}{c'\tau' + d'}, \frac{a\tau + b}{c\tau + d}\right), \tag{3}\]
wobei \(C\) eine noch nicht näher bestimmte numerische Constante ist.

\emph{Diese Identität benutzen wir nun, um von ihr aus eine invariantentheoretische Methode zur Aufstellung der Modulargleichungen zu entwickeln.} Wir werden die betreffende Methode am Schlusse des vorliegenden Paragraphen noch ausführlicher bezeichnen; fürs erste geben wir eine Reihe von Vorbemerkungen. Man beachte vor allem, dass für die besondere Modulargleichung \(f = 0\) durch (3) eine eindeutige Beziehung der endlichen Gruppe \(G_\varkappa\) auf sich selbst begründet ist, welche wir durch die Nebeneinanderstellung der Substitutionen:
\[\begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix}, \begin{pmatrix} a, & b \\ c, & d \end{pmatrix} \tag{4}\]
andeuten können. Diese Beziehung der \(G_\varkappa\) auf sich ist uns sehr bekannt: Schreiben wir nämlich die in Rede stehende Modulargleichung ausführlich \(f[\tau(R(\omega)), \tau(\omega)] = 0\), so können wir, da dieselbe in \(\omega\) identisch besteht, auch
\[f[\tau(RV(\omega)), \tau(V(\omega))] = 0 \tag{5}\] \NFolio{II}{128}schreiben. Hier wählen wir nun \(V\) aus der \(\Gamma_{\frac{\mu}{\varkappa}}\) und denken diese Substitution überdies bezüglich \(\Gamma_\mu\) reduciert, so dass derselben eine bestimmte \(\tau\)-Substitution der \(G_\varkappa\), etwa die zweite Substitution (4) entspricht. Mit \(\Gamma_\mu\) wird, wie man sofort sieht, auch \(\Gamma_{\frac{\mu}{\varkappa}}\), modulo \(m\) reduciert, durch \(R\) in sich transformiert, so dass auch \(RVR^{-1}\) der \(\Gamma_{\frac{\mu}{\varkappa}}\) angehört und, bezüglich \(\Gamma_\mu\) reduciert, auf eine weitere Operation der \(G_\varkappa\) führt. Ein Blick auf (5) zeigt, dass diese Operation keine andere als die erste Substitution (4) sein kann. \emph{Die hier vorliegende Beziehung der \(G_\varkappa\) auf sich selbst ist gerade die, welche wir sonst durch Transformation vermöge \(R\) bewerkstelligten.}

Solche zwei Substitutionen (4), wie wir sie nun zusammengeordnet fanden, werden wir wir\Sic{k176} jetzt als \emph{eine simultane Substitution der beiden Variabelen \(\tau'\), \(\tau\)} bezeichnen; die \(\varkappa\) simultanen Substitutionen bilden dann natürlich, abstract genommen, wieder unsere Gruppe \(G_\varkappa\). Wollen wir also Gleichung (3) vorläufig dahin zum Ausdruck bringen, \emph{dass jede Modulargleichung eine Gruppe \(G_\varkappa\) von \(\varkappa\) unterschiedenen simultanen Substitutionen in sich zulässt.}

Aber zum vollen Wert gelangen dieser Satz und die Gleichung (3) erst dadurch, dass wir hier wiederum die \emph{homogene} Betrachtungsweise benutzen. Wir werden also etwa \(\tau(\omega)\) nach den in I \Go{de-f-I-616}{p. 616} u. f. entwickelten Regeln in den Quotienten zweier Modulformen \(\tau_1(\omega_1, \omega_2)\), \(\tau_2(\omega_1, \omega_2)\) spalten und setzen hierauf nach Anologie\Sic{k177} der bei der ersten Stufe getroffenen Massnahmen (cf. \Go{de-f-II-37}{p. 37}):
\[\tau_i'(\omega_1, \omega_2) = \tau_i\left(\alpha\omega_1 + \beta\omega_2, \frac{\gamma\omega_1 + \delta\omega_2}{n}\right). \tag{6}\]
Die Substitutionen (4) denken wir so gewählt, dass ihre Determinante 1 ist; jede Substitution (4) spaltet sich alsdann in \emph{zwei} homogene, über deren Zusammenordnung eben durch die Festsetzung (6) in eindeutiger Weise verfügt ist. \emph{Insgesamt entspringt eine homogene \(G_{2\varkappa}\) simultaner binärer Substitutionen der beiden Variabelenreihen \(\tau_1'\), \(\tau_2'\) und \(\tau_1\), \(\tau_2\).} Vor allem aber setzen wir nun:
\[\tau_2'^{\psi} \tau_2^\psi f(\tau', \tau) = f(\tau_1', \tau_2'; \tau_1, \tau_2), \tag{7}\]
\emph{wodurch die linke Seite unserer Modulargleichung zu einer doppelt-binären Form der Variabelenreihen \(\tau_1'\), \(\tau_2'\) und \(\tau_1\), \(\tau_2\) geworden ist, und zwar von der Dimension \(\psi\) in jeder dieser Reihen.} Die Gleichung (3) schreibt sich daraufhin in die geglättete Gestalt um:
\[f(a'\tau_1' + b'\tau_2', c'\tau_1' + d'\tau_2'; a\tau_1 + b\tau_2, c\tau_1 + d\tau_2) = C \cdot f(\tau_1', \tau_2'; \tau_1, \tau_2), \tag{8}\]
wo wir nur gegen (3) die Bedeutung des numerischen Factors \(C\) in \NFolio{II}{129}zweckmässiger Weise modificierten. \emph{Zufolge \((8)\) hat die doppelt-binäre Form \(f\) die fundamentale Eigenschaft, sich bei Ausübung der \(2\varkappa\) simultanen Substitutionen der \(G_{2\varkappa}\) jeweils bis auf einen Factor zu reproducieren.}

Die Constante \(C\) anlangend ist es besonders interessant, dass wir in den weitaus meisten Fällen den Wert derselben durch rein gruppentheoretische Schlussweisen von vornherein angeben können. Es liegt dies daran, dass wir die Structur der jeweils in Betracht kommenden Gruppe \(G_\varkappa\) von früher her kennen. Nehmen wir z. B. \(m = 5\), und also den Fall des Ikosaeders, so ist \(G_{2\varkappa}\) die homogene Ikosaedergruppe. Aber die letztere lässt sich bekanntlich aus zwei Substitutionen \(S\), \(T\) erzeugen, von denen die erste die Periode fünf, die zweite die Periode vier hat, während \((ST)^3 = 1\) ist. \(T^2\) besteht im Zeichenwechsel der vier Grössen \(\tau_i\), \(\tau_i'\), und hierbei bleibt \(f\) sicher unverändert. Bei Ausübung von \(T\) kann also \(f\) höchstens noch einen Zeichenwechsel erleiden: \(C_T = \pm 1\), während \(f\) bei Ausübung von \(S\), allgemein zu reden, eine multiplicative fünfte Einheitswurzel annimmt: \(C_S = \varepsilon^\nu\). Hier aber muss, da \(ST\) von der Periode drei ist, \(\pm \varepsilon^\nu\) eine dritte Einheitswurzel sein, und also ist \(C_S = C_T = +1\).\Fn{Es ist dies genau dieselbe Schlussweise, die bereits in Bd. I \Go{de-f-I-694}{p. 694} zur Verwendung kam.} \emph{Die linke Seite \(f(\zeta_1', \zeta_2'; \zeta_1, \zeta_2)\) einer Modulargleichung fünfter Stufe bleibt absolut invariant gegenüber allen \(120\) simultanen binären Substitutionen der \(G_{120}\).}

Das gleiche Resultat ergiebt sich für die bei \(m = 3\) auftretenden \(\xi\)-Modulargleichungen, während wir bei \(m = 2\) und 4 für die Modulargleichungen von \(\lambda\) und \(\mu\) durch Anwendung der gekennzeichneten gruppentheoretischen Schlussweise nur erst \(C = \pm 1\) folgern können. Um für \(m = 16\) die Modulargleichungen von \(\varphi(\omega)\) noch etwas ausführlicher zu betrachten, so ist hier die homogene Diedergruppe \(G_{32}\) zu Grunde zu legen. Dieselbe lässt sich aus einer Substitution \(S\) der Periode acht\Sic{k358} und einer zweiten \(T\) der Periode vier erzeugen, deren Product \(ST\) gleichfalls die Periode vier aufweist. Statt \(S\) und \(T\) können wir aber auch \(T\) und \(ST\) als Erzeugende dieser \(G_{32}\) ansehen, und nun bemerkt man leicht wieder, dass sowohl gegenüber \(T\) wie \(ST\) die Form \(f(\varphi_1', \varphi_2'; \varphi_1, \varphi_2)\) entweder unverändert bleibt oder Zeichenwechsel erfährt: \emph{Die linke Seite \(f(\varphi_1', \varphi_2'; \varphi_1, \varphi_2)\) einer \(\varphi\)-Modulargleichung bleibt gegenüber den \(32\) homogenen simultanen Substitutionen der \(G_{32}\) entweder durchaus unverändert oder wechselt doch nur ihr Zeichen.} Einzig für die bei der Stufe \(m = 48\) eintretenden Modulargleichungen von \(\sqrt[24]{\lambda(\lambda - 1)}\) gelingt die Bestimmung von \(C\) mit Hülfe solcher gruppentheoretischer Überlegungen allein noch nicht, weil nämlich \NFolio{II}{130}hier \(G_\varkappa\) eine \emph{cyclische} \(G_{24}\) wird. Doch betrachten wir diese Modulargleichungen an gegenwärtiger Stelle nicht besonders.

So oft \(C\) nicht mehr durchgängig \(+1\), sondern \(\pm 1\) ist, muss offenbar gerade der Hälfte der Substitutionen von \(G_{2\varkappa}\) der Wert \(C = +1\) zukommen, der andern Hälfte \(C = -1\). Jene \(\varkappa\) Substitutionen mit \(C = +1\) müssen alsdann eine innerhalb \(G_{2\varkappa}\) ausgezeichnete Untergruppe \(G_\varkappa\) bilden, die bei Fortgang zur nicht-homogenen Schreibweise eine innerhalb \(G_\varkappa\) ausgezeichnete \(G_{\frac{\varkappa}{2}}\) ergiebt\Fn{Die hier vollzogene Schlussweise wurde bereits in Bd. I \Go{de-f-I-624}{p. 624} bei den Wurzeln aus \(\Delta\) zur Anwendung gebracht.}. So ist, wofern für \(m = 4\) wirklich \(C = \pm 1\) auftritt, \(G_{\frac{\varkappa}{2}}\) die in der Oktaedergruppe ausgezeichnet enthaltene Tetraedergruppe, für \(m = 2\) die in der \(G_6\) enthaltene cyclische \(G_3\); für \(m = 16\) aber wäre \(G_{\frac{\varkappa}{2}}\) eine von den drei in der Dieder-\(G_{16}\) ausgezeichnet enthaltenen Untergruppen \(G_8\).\Fn{Cf. I \Go{de-f-I-466}{p. 466} u. f.}

Immer haben wir jetzt eine \(G_{2\varkappa}\) oder doch eine \(G_\varkappa\) homogener simultaner Substitutionen unserer doppelt-binären Formen \(f\) in sich nachgewiesen und gründen nun auf dieses Resultat die folgende Methode der Aufstellung der Formen \(f(\tau_1', \tau_2'; \tau_1', \tau_2)\)\Sic{k178}: \emph{Statt direct die Gestalt von \(f\) zu untersuchen, stellen wir uns vielmehr die Aufgabe, vorab allgemein die doppelt-binären Formen gleicher Dimension in \(\tau_1'\), \(\tau_2'\) und \(\tau_1\), \(\tau_2\) anzugeben, welche im Einzelfall gegenüber der Gruppe der simultanen Substitutionen den Charakter der (absoluten) Invarianz besitzen.} Wir gehen insbesondere darauf aus, \emph{immer die vollen Systeme solcher Formen zu gewinnen; denn hernach werden wir die linken Seiten der in Betracht kommenden Modulargleichungen (unter Rücksichtnahme auf deren Dimension \(\psi\)) als ganze rationale Functionen der Formen jenes vollen Systems mit Hülfe einiger unbekannten numerischen Coefficienten sofort hinschreiben können.} Wie wir diese letzteren bestimmen mögen, wird Gegenstand weiterer Überlegungen sein müssen; zunächst bringen wir den hiermit exponierten invariantentheoretischen Ansatz durch Betrachtung einiger Beispiele zur wirklichen Durchbildung.

\SecHead{\SecMark{2-4-4-s4}{§ 4. Von der Bildung der vollen Formensysteme durch Polarisation im Falle der Cogredienz}}{§ 4.}{Von der Bildung der vollen Formensysteme durch Polarisation im Falle der Cogredienz\Fn{Man vgl. zu diesem Paragraphen die Lehrbücher der Invariantentheorie, z. B. \Name{Clebsch}, \emph{Theorie der binären algebraischen Formen} (Leipzig, 1872), erster Abschn. § 7 oder \Name{Gordan}, \emph{Vorlesungen über Invariantentheorie} (herausgegeben von Kerschensteiner, Leipzig 1887), II, 1, § 7.}.}
Die Durchführung des soeben entwickelten Ansatzes hängt in erster Linie davon ab, welcher Art die öfter genannte Beziehung der \NFolio{II}{131}Gruppe \(G_{2\varkappa}\) auf sich selbst im Einzelfalle ist. In dieser Hinsicht ist offenbar der denkbar einfachste Fall der, dass jede Operation der \(G_{2\varkappa}\) sich selbst zugewiesen ist; in diesem Falle erfahren die binären Variabelen \(\tau_1'\), \(\tau_2'\) gleichzeitig immer dieselbe Substitution wie \(\tau_1\), \(\tau_2\), und es sind demnach beide Systeme als \emph{cogredient} zu bezeichnen\Fn{Cf. „Ikos.“ p. 232.}. Wollen wir sogleich entwickeln, welche Überlegung in diesem Falle der Cogredienz zur Gewinnung eines gewünschten vollen Formensystems hinführt! Es handelt sich dabei um einen in der Invariantentheorie wohlbekannten Ansatz, den wir hier in aller Kürze ableiten mögen.

Sei \(f(\tau_1', \tau_2'; \tau_1, \tau_2)\) oder kürzer \(f(\tau_i', \tau_i)\) irgend eine doppelt-binäre Form \(\nu^{\text{ter}}\) Dimension in jeder Variabelenreihe, welche gegenüber der \(G_{2\varkappa}\) Invarianz besitzt; durch Identischsetzen der beiden Variabelenreihen, \(\tau_i' = \tau_i\), entspringt aus \(f\) eine einfach-binäre Form:
\[f(\tau_1, \tau_2; \tau_1, \tau_2) = g(\tau_1, \tau_2) \tag{1}\]
der Dimension \(2\nu\), welche gleichfalls gegenüber den Operationen der \(G_{2\varkappa}\) unverändert bleibt. Von letzterer Form bilde man nun die \(\nu^{\text{te}}\) Polare nach \(\tau_1'\), \(\tau_2'\) und benutze für dieselbe die Bezeichnung:
\[g_\nu(\tau_1', \tau_2'; \tau_1, \tau_2) = \frac{\nu!}{(2\nu)!} \left(\tau_1' \frac{\partial g}{\partial \tau_1} + \tau_2' \frac{\partial g}{\partial \tau_2}\right)^\nu, \tag{2}\]
wobei rechts eine bekannte symbolische Schreibweise für die höheren Ableitungen von \(g\) gebraucht wurde. Es ist ein in den Elementen der Invariantentheorie zu beweisender Satz, dass eine Form \(g(\tau_1, \tau_2)\) jede ihrer Polaren als Covariante besitzt, sofern nur die neuen Variabelen mit den alten cogredient sind; es ist also auch \(g_\nu(\tau_i', \tau_i)\) eine zur \(G_{2\varkappa}\) gehörende Invariante.

Wolle man nun ferner vermöge des Euler'schen Satzes von den homogenen Functionen aus (2) den Schluss ziehen, dass
\[g_\nu(\tau_1, \tau_2; \tau_1, \tau_2) = g(\tau_1, \tau_2) \tag{3}\]
ist; eben deswegen muss mit Rücksicht auf (1) die Differenz
\[f(\tau_1', \tau_2'; \tau_1, \tau_2) - g_\nu(\tau_1', \tau_2'; \tau_1, \tau_2) \tag{4}\]
unter der Bedingung \(\tau_i' = \tau_i\) mit Null identisch werden. Aber dieser Umstand ergiebt wiederum als Folgerung, dass die Form (4) die Determinante:
\[(\tau', \tau) = \tau_1' \tau_2 - \tau_1 \tau_2' \tag{5}\]
als Factor besitzen muss, so dass wir die Identität gewinnen:
\NFolio{II}{132}\[f(\tau_1', \tau_2'; \tau_1, \tau_2) = g_\nu(\tau_i', \tau_i) + (\tau', \tau) \cdot f_{\nu-1}(\tau_i', \tau_i), \tag{6}\]
wobei \(f_{\nu-1}\) eine doppelt-binäre Form \((\nu - 1)^{\text{ter}}\) Dimension in jeder der beiden Variabelenreihen ist.

Die Determinante (5) ist durch die Eigenschaft ausgezeichnet, bei allen simultanen Substitutionen der cogredienten \(\tau_i'\), \(\tau_i\) unverändert zu bleiben, da wir ja diese Substitutionen als solche der Determinante \(+1\) fixierten; \((\tau', \tau)\) benennen wir dieserhalb als \emph{identische Invariante}. Mit Rücksicht hierauf folgt aus der Identität (6), dass auch \(f_{\nu-1}\) bei allen \(2\varkappa\) Operationen der \(G_{2\varkappa}\) unverändert bleiben muss. Jetzt aber wiederholt sich derselbe Gedankengang, den wir in der That auf \(f_{\nu-1}\) gerade so gut anwenden können, wie wir ihn soeben auf \(f\) selbst anwandten. Wir werden zu einer mit (6) gleichgebildeten Identität gelangen:
\[f_{\nu-1}(\tau_i', \tau_i) = g_{\nu-1}(\tau_i'; \tau_i) + (\tau', \tau) \cdot f_{\nu-2}(\tau_i'; \tau_i),\]
und indem wir dieselbe Schlussweise jetzt auf \(f_{\nu-2}\) und so fort im ganzen \(\nu\) Male hinter einander anwenden, alsdann aber aus allen diesen Gleichungen \(f_{\nu-1}\), \(f_{\nu-2}\) u. s. w. eliminieren, entspringt schliesslich die Identität:
\[f(\tau_i'; \tau_i) = g_\nu + (\tau', \tau) \cdot g_{\nu-1} + (\tau', \tau)^2 \cdot g_{\nu-2} + \cdots + (\tau', \tau)^\nu \cdot g_0. \tag{7}\]
\emph{Es bedeuten also hierin die \(g_\mu\) stets \(\mu^{\text{te}}\) Polaren einfach-binärer Formen \(2\mu^{\text{ter}}\) Dimension, die im oft genannten Sinne zur \(G_{2\varkappa}\) gehören; aus solchen Polaren und übrigens der identischen Invariante \((\tau', \tau)\) lässt sich jede oben charakterisierte Form \(f(\tau_i; \tau_i)\)\Sic{k179} rational und ganz zusammensetzen.}

Im Gebiete der einfach-binären Formen lassen sich alle für die einzelne \(G_{2\varkappa}\) in Betracht kommenden Formen bei den von uns zu untersuchenden Fällen stets aus \emph{drei} speciellen Formen ihrer Art \(F_1\), \(F_2\), \(F_3\) rational und ganz aufbauen, und zwar sind diese Formen selbstverständlich von gerader Dimension (weil sie doch auch bei gleichzeitigem Zeichenwechsel von \(\tau_1\), \(\tau_2\) unverändert bleiben). Da andrerseits die Polare einer Summe gleich der Summe der Polaren der einzelnen Glieder ist, so werden wir also, um alle Polaren \(g_\nu\) rational und ganz darstellen zu können, offenbar nur die Formen \(F_1^\alpha F_2^\beta F_3^\gamma\) mit beliebigen ganzen positiven Zahlen \(\alpha\), \(\beta\), \(\gamma\) in bezeichneter Weise polarisieren müssen. Diese Aufgabe aber reduciert sich durch folgenden Gedankengang: Sei die Gesamtdimension von \(F_1^\alpha F_2^\beta F_3^\gamma\) die \(2\nu^{\text{te}}\) und \(G_\nu(\tau_i', \tau_i)\) ihre \(\nu^{\text{te}}\) Polare, seien ferner \(G_1(\tau_i', \tau_i)\), \(G_2(\tau_i', \tau_i)\), \(G_3(\tau_i', \tau_i)\) die von \(F_1\), \(F_2\), \(F_3\) zu gewinnenden Polaren gleicher Dimension in den ursprünglichen wie neuen Veränderlichen. Es folgt dann durch die nämliche Überlegung, welche vorhin zur Formel (6) führte, jetzt die Identität:
\NFolio{II}{133}\[G_\nu(\tau_i', \tau_i) = G_1^\alpha G_2^\beta G_3^\gamma + (\tau', \tau) \cdot f_{\nu-1}(\tau_i', \tau_i), \tag{8}\]
wobei \(f_{\nu-1}\) eine invariante Form von der Dimension \((\nu - 1)\) in jeder Variabelenreihe ist. Hier müssen wir nun Formel (8) mit (7) zu einem recurrenten Process vereinigen: \(f_{\nu-1}\) stellen wir nach (7) durch \((\tau', \tau)\) und Polaren einfach-binärer Formen dar, deren Dimension \(\leqq 2\nu - 2\) ist. Diese letzteren Formen schreiben wir wieder als Summen von Gliedern \(F_1^\delta F_2^\varepsilon F_3^\zeta\) hin und haben nun ihre Polaren nach (8) aus \((\tau', \tau)\), \(G_1\), \(G_2\), \(G_3\) sowie solchen Formen \(f(\tau_i', \tau_i)\) ganz und rational zusammenzusetzen, deren Dimension in der einzelnen Variabelenreihe nunmehr \(\leqq \nu - 2\) ist. Man überblickt sofort, wie der hiermit eingeleitete Process nach einer endlichen Anzahl von Schritten zum Abschluss kommt, und gewinnt insbesondere als Hauptsatz: \emph{Jede gegenüber den \(2\varkappa\) simultanen Substitutionen der \(G_{2\varkappa}\) invariante doppelt-binäre Form gleicher Dimension in den beiden Variabelenreihen ist rational und ganz darstellbar in \((\tau', \tau)\), \(G_1(\tau_i', \tau_i)\), \(G_2(\tau_i', \tau_i)\), \(G_3(\tau_i', \tau_i)\).}

Hiermit ist die Frage nach dem vollen System doppelt-binärer Formen im Falle der Cogredienz zur vollen Erledigung gebracht.

\SecHead{\SecMark{2-4-4-s5}{§ 5. Von der Tragweite des Falles der Cogredienz}}{§ 5.}{Von der Tragweite des Falles der Cogredienz.}
Ehe wir nach den Regeln des vorigen Paragraphen volle Formensysteme wirklich herstellen, müssen wir uns über die Tragweite des bislang allein betrachteten Falles der Cogredienz unterrichten. Wir müssen zu dem Zweck die folgende gruppentheoretische Überlegung anstellen, bei der wir uns auf die nicht-homogene Gruppe \(G_\varkappa\) beschränken dürfen, und die speciell für \(n = 5\)\Sic{k359} bereits „Ikos.“ p. 232 u. f. besprochen wurde.

Wir können sogleich \(\varkappa\) Arten angeben, die Gruppe \(G_\varkappa\) auf sich selbst holoedrisch isomorph zu beziehen, indem wir nämlich \(G_\varkappa\) nach einander durch ihre \(\varkappa\) Substitutionen transformieren und dabei im Einzelfall immer die transformierte Substitution der ursprünglichen zuordnen. Soll eine dieser Zuordnungen die identische sein und also zu Cogredienz führen, so muss die zur Transformation benutzte Substitution der \(G_\varkappa\) innerhalb dieser Gruppe ausgezeichnet sein, und solches gilt bei den für uns in Betracht kommenden Gruppen in der Regel nur von der Identität; die einzige Ausnahme ist die Diedergruppe \(G_{2\nu}\) von \emph{geradem} \(\nu\), wo sich in der That neben 1 noch eine ausgezeichnete \(V_2\) vorfindet\Fn{Von den Modulargleichungen für \(\sqrt[24]{\lambda(\lambda - 1)}\), bei denen \(G_\varkappa\) cyclisch wird, sehen wir der Kürze halber ab, zumal da diese Gleichungen von anderer Seite ausgiebig betrachtet worden sind (cf. unten).}. Wir gelangen also in gekennzeichneter Weise \NFolio{II}{134}im ganzen zu \(\varkappa\), bez. beim Dieder mit geradem \(\nu\) zu \(\frac{\varkappa}{2}\) verschiedenen Beziehungen der \(G_\varkappa\) auf sich selbst.

Liege nunmehr irgend eine beliebige holoedrisch isomorphe Beziehung der \(G_\varkappa\) auf sich selbst vor, so werden wir von ihr aus gleich im ganzen \(\varkappa\) bez. \(\frac{1}{2}\varkappa\) solche Beziehungen herstellen können, wenn wir nämlich in der schon eben bezeichneten Weise hinterher noch durch die Operationen der \(G_\varkappa\) transformieren. Diese \(\varkappa\) bez. \(\frac{1}{2}\varkappa\) Beziehungen fassen wir zu einer \emph{Classe} zusammen; findet sich in derselben die identische Zuordnung, so kommen wir offenbar zu jener ersten Classe zurück, welche wir nun auch als die „Classe der Cogredienz“ bezeichnen können. Diese besondere Classe der Cogredienz existiert natürlich für jede Gruppe \(G_\varkappa\). Ob darüber hinaus noch weitere Classen vorkommen, hängt selbstverständlich von der Eigenart der Gruppe \(G_\varkappa\) ab; immer aber ist evident, \emph{dass die Anzahl aller möglichen Beziehungen der \(G_\varkappa\) auf sich selbst ein Multiplum von \(\varkappa\) bez. \(\frac{1}{2}\varkappa\) ist, und dass der Quotient aus dieser Anzahl und \(\varkappa\) bez. \(\frac{1}{2}\varkappa\) die Zahl der Classen giebt.}

Für unsere invariantentheoretischen Fragen nach doppelt-binären Formen, welche der einzelnen Zuordnung der \(G_\varkappa\) angehören, werden wir alle \(\varkappa\) bez. \(\frac{1}{2}\varkappa\) Zuordnungen der einzelnen Classe gleich miterledigt haben, wenn wir nur für eine unter ihnen das volle Formensystem berechnet haben. Offenbar treten hier ganz dieselben Verhältnisse ein, wie bei den Modulargleichungen selbst: \emph{In den Formen jenes vollen Systems werden wir nach einander etwa bei unveränderten \(\tau_1'\), \(\tau_2'\) auf \(\tau_1\), \(\tau_2\) alle Substitutionen der homogenen \(G_{2\varkappa}\) ausüben, um für alle \(\varkappa\) bez. \(\frac{1}{2}\varkappa\) in Rede stehenden Beziehungen der Gruppe auf sich selbst die vollen Formensysteme zu gewinnen.} Der blosse Zeichenwechsel von \(\tau_1\), \(\tau_2\) ergiebt dabei keine wesentlich neue Formen, und beim Dieder mit geradem \(\nu\) wird auch die ausgezeichnete \(V_2\) im wesentlichen auf dasselbe Formensystem zurückführen.

Jetzt ist es für den Fortgang der Betrachtung fundamental, dass wir für alle zu betrachtenden Gruppen von vornherein die Anzahl aller isomorphen Beziehungen der einzelnen \(G_\varkappa\) auf sich selbst angeben können, wie wir solches zunächst an der Ikosaedergruppe \(G_{60}\) in folgender Weise erläutern. Die \(G_{60}\) lässt sich aus zwei ihrer Substitutionen \(V_5\), \(V_2\) mit \((V_5 V_2)^3 = 1\) erzeugen. Bei einer Beziehung der \(G_{60}\) auf sich selbst entsprechen den \(V_5\), \(V_2\) wiederum zwei Substitutionen \(V_5'\), \(V_2'\) mit \((V_5' V_2')^3 = 1\), und andrerseits werden wir stets eine isomorphe Beziehung der \(G_{60}\) auf sich selbst dadurch definieren können, dass wir irgend zwei derartige Substitutionenpaare \(V_5\), \(V_2\) und \(V_5'\), \(V_2'\) \NFolio{II}{135}einander entsprechen lassen\Fn{Cf. I \Go{de-f-I-455}{p. 455} u. f.}. Nun fanden wir bereits in I \Go{de-f-I-481}{p. 481}, dass es 120 Paare \(V_5\), \(V_2\) fraglicher Art in jeder \(G_{60}\) giebt, \emph{und also lässt sich eine Ikosaedergruppe auf \(120\) Arten isomorph auf sich selbst beziehen; diese \(120\) Arten werden \Sp{zwei} Classen bilden, von denen die eine diejenige der Cogredienz ist}\Fn{Vgl. hierzu „Ikos.“ l. c.}.

Es fragt sich jetzt, ob bei der Transformation \(n^{\text{ter}}\) Ordnung fünfter Stufe thatsächlich beide Classen zur Geltung kommen; dem ist in der That so, wie wir leicht ins einzelne ausführen. Für den Transformationsgrad \(n\) haben wir nämlich die Fallunterscheidung \(n \equiv \pm 1, \pm 2, \Mod{5}\) zu treffen. \emph{Der erste Fall \(n \equiv 1\) gehört ersichtlich zur Classe der Cogredienz}, zu welcher das Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) unmittelbar hinführt. Beim zweiten Fall \(n \equiv -1\) entsprechen den homogenen Substitutionen \(S\), \(T\), sofern wir wieder das Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) zu Grunde legen, die neuen \(S^{-1}\), \(T^{-1}\). Aber diese Substitutionen genügen den Congruenzen:
\[S^{-1} \equiv U^{-1}SU, \quad T^{-1} \equiv U^{-1}TU, \Mod{5},\]
unter \(U\) die homogene Substitution \(\begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix}\) verstanden, gehen also aus \(S\) und \(T\) vermöge Transformation durch eine Operation der \(G_{60}\) selbst hervor. \emph{Demnach führt auch \(n \equiv -1\) zur Classe der Cogredienz, und wir werden, sofern wir immer beim Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) verbleiben wollen, ein volles Formensystem für \(n \equiv -1\) aus demjenigen der Cogredienz dadurch ableiten, dass wir im letzteren \(-\zeta_2\), \(\zeta_1\) an Stelle von \(\zeta_1\), \(\zeta_2\) setzen.} Die beiden rückständigen Fälle \(n \equiv \pm 2\) führen aber notwendig zur zweiten Classe, welche wir als die \emph{Classe der Digredienz} bezeichnen mögen\Fn{In den Vorlesungen über das Ikosaeder ist der eben gemeinte Fall als derjenige der \emph{Contragredienz} bezeichnet. Es erscheint aber zweckmässig statt dessen die im Texte befürwortete Bezeichnung zu gebrauchen, weil nämlich der Begriff der Contragredienz weiter unten in einer typischen, hier aber nicht vorliegenden Bedeutung gebraucht wird.}. In der That sind ja die Operationen \(S^{\pm 2}\), welche bei Gebrauch des Schemas \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) der Operation \(S\) zugeordnet sind, innerhalb der \(G_{120}\) wohl unter einander, aber nicht mit \(S\) gleichberechtigt. Die Fälle \(n \equiv \pm 2 \Mod{5}\) werden also durch die Regeln des vorigen Paragraphen noch nicht mit erschöpft; wir müssen ihnen vielmehr weiter unten eine besondere Betrachtung widmen.

\NFolio{II}{136}Jetzt beachte man gleich weiter: Die Oktaedergruppe \(G_{24}\) enthält sechs \(V_4\), und insofern von jeder Oktaederecke vier Kanten auslaufen, lassen sich jeder \(V_4\) vier \(V_2\) zuordnen, welche \((V_4 V_2)^3 = 1\) liefern. Die \(G_{24}\) lässt sich daher nur in 24 Arten isomorph auf sich selbst beziehen, so dass hier einzig die Classe der Cogredienz existiert. Für die Tetraedergruppe \(G_{12}\) weisen wir sofort 24 Paare \(V_3\), \(V_2\) mit \((V_3 V_2)^3 = 1\) nach. Hier entspringen also zuvörderst zwei Classen, die aber offenbar in eine zusammengehen, sobald wir zur Transformation der \(G_{12}\) auch noch die Substitutionen derjenigen Oktaedergruppe zulassen, in welcher \(G_{12}\) ausgezeichnet enthalten ist: \emph{Für die Modulargleichungen von \(\mu(\omega)\) und \(\xi(\omega)\) werden uns also die vollen Formensysteme bereits erschöpfend durch die Polarisationsprocesse des vorigen Paragraphen geliefert.}

Es bleibt endlich der Fall einer Diedergruppe \(G_{2\nu}\), welche wir aus zwei nicht-homogenen Substitutionen \(s\) und \(t\) erzeugen, die den Bedingungen genügen:
\[s^\nu = 1, \quad t^2 = 1, \quad (st)^2 = 1.\]
Unter den Substitutionen \(s^\nu\) haben \(\varphi(\nu)\) die Periode \(\nu\); irgend eine derselben, mit einer der \(\nu\) Substitutionen \(s^\nu t\) combiniert, ergiebt \(G_{2\nu}\). Letztere Gruppe lässt sich also in \(\nu\varphi(\nu)\) Arten isomorph auf sich selbst beziehen, und diese Arten bilden \(\frac{1}{2}\varphi(\nu)\) bez. \(\varphi(\nu)\) Classen, je nachdem \(\nu\) ungerade oder gerade ist. Für \(\nu = 3\) haben wir nur die eine Classe der Cogredienz, \emph{so dass für die bei \(m = 2\) eintretenden \(\lambda\)-Modulargleichungen die Polarisationsprocesse des vorigen Paragraphen eine erschöpfende Grundlage abgeben.} Für die bei \(m = 16\) eintretenden Modulargleichungen von \(\varphi(\omega) = \sqrt[4]{k(\omega)}\) entspringen zunächst vier Classen, von denen jedoch nur zwei bei Transformation \(n^{\text{ter}}\) Ordnung wirklich zur Geltung kommen. Als Operationen \(s\), \(t\) haben wir nämlich:
\[s(\varphi) = e^{\frac{\pi i}{4}}\varphi, \quad t(\varphi) = \frac{1}{\varphi}, \tag{1}\]
welche nach der Tabelle (5) in I \Go{de-f-I-670}{p. 670} bez. den Modulsubstitutionen \(\begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix}\), \(\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}\) entsprechen. Legen wir nun bei Transformation \(n^{\text{ter}}\) Ordnung das Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) zu Grunde, so werden offenbar den beiden Substitutionen (1) die nachfolgenden zuzuordnen sein:
\[s'(\varphi) = e^{\frac{\pi i n}{4}}\varphi, \quad t'(\varphi) = \frac{1}{\varphi}. \tag{2}\]
Hier liegt für \(n = 8h + 1\) direct Cogredienz vor; aber auch in dem Falle \(n = 8h - 1\) befinden wir uns in der Classe der Cogredienz, indem nämlich
\NFolio{II}{137}\[s' = t^{-1}st, \quad t' = t^{-1}tt\]
hier zutrifft. In eine zweite Classe gehören indessen die beiden Fälle \(n = 8h \pm 3\); aber man halte fest, dass auch hier wieder die für \(n = 8h - 3\) durch (1) und (2) festgelegte Beziehung der \(G_{16}\) auf sich selbst durch Transformation vermöge \(t\) in die für \(n = 8h + 3\) gültige übergeführt wird. Sollen wir die beiden hiermit zur Geltung gekommenen Classen wieder als diejenigen der Cogredienz und Digredienz unterscheiden, so wolle man anmerken: \emph{Für die bei \(n = 8h \pm 1\) eintretenden Fälle der Cogredienz geben die Entwicklungen des vorigen Paragraphen eine erschöpfende Grundlage; die Fälle der Digredienz, nämlich \(n = 8h \pm 3\), bleiben noch zu erledigen.}

\SecHead{\SecMark{2-4-4-s6}{§ 6. Aufstellung der vollen Formensysteme für die bei m = 5 auftretenden Modulargleichungen des Ikosaeders}}{§ 6.}{Aufstellung der vollen Formensysteme für die bei \(m = 5\) auftretenden Modulargleichungen des Ikosaeders.}
Aus dem gesamten Gebiete, welches unsere bisherige Betrachtung umspannt, wählen wir uns jetzt zur besonderen Discussion einerseits die Modulargleichungen fünfter Stufe, sodann aber die bei \(m = 16\) auftretenden Modulargleichungen von \(\varphi(\omega)\). Nur für diese werden wir demnach die vollen Formensysteme aufstellen und haben hierbei offenbar Gelegenheit, die beiden einzigen durch die Betrachtung der Cogredienz noch nicht miterledigten Fälle der Untersuchung zu unterziehen. Zunächst stellen wir die \(\zeta\)-Formen auf; es ist dabei im Interesse einer übersichtlichen Bezeichnungsweise wünschenswert, wenn wir die transformierten \(\zeta_1\), \(\zeta_2\) nicht wie bisher durch \(\zeta_1'\), \(\zeta_2'\), sondern durch eine specielle Benennung, etwa \(\eta_1\), \(\eta_2\) auszeichnen. Um übrigens in \(\zeta_1\), \(\zeta_2\) wirklich Modulformen fünfter Stufe zu besitzen, müssen wir jetzt unter \(\zeta_1\), \(\zeta_2\) diejenigen Grössen verstehen, welche wir früher mit \(\zeta_3\), \(\zeta_4\) bezeichneten (cf. I \Go{de-f-I-631}{p. 631} (9)). Als Erzeugende \(S\), \(T\) der homogenen Ikosaedergruppe haben wir demgemäss die l. c. unter (10) gegebenen Substitutionen in Ansatz zu bringen. Des näheren unterscheiden wir nun gleich zwischen Cogredienz und Digredienz.

Erstlich im Falle der Cogredienz sind die Erzeugenden der \(G_{120}\) der simultanen Substitutionen:
\[\begin{aligned} S:\quad & \eta_1' = \varepsilon^3 \eta_1, \quad \eta_2' = \varepsilon^2 \eta_2; \quad \zeta_1' = \varepsilon^3 \zeta_1, \quad \zeta_2' = \varepsilon^2 \zeta_2 \\ T:\quad & \left\{\begin{aligned} \sqrt{5}\, \eta_1' &= + (\varepsilon - \varepsilon^4)\eta_1 - (\varepsilon^2 - \varepsilon^3)\eta_2, \\ \sqrt{5}\, \eta_2' &= - (\varepsilon^2 - \varepsilon^3)\eta_1 - (\varepsilon - \varepsilon^4)\eta_2; \\ \sqrt{5}\, \zeta_1' &= + (\varepsilon - \varepsilon^4)\zeta_1 - (\varepsilon^2 - \varepsilon^3)\zeta_2, \\ \sqrt{5}\, \zeta_2' &= - (\varepsilon^2 - \varepsilon^3)\zeta_1 - (\varepsilon - \varepsilon^4)\zeta_2. \end{aligned}\right. \end{aligned} \tag{1}\] \NFolio{II}{138}Das volle Formensystem umfasst neben der identischen Invariante \(\mathsf{A}_1 = \eta_1\zeta_2 - \eta_2\zeta_1\) die sechste, bez. zehnte und fünfzehnte Polare der drei wohlbekannten Ikosaederformen \(f\), \(H\), \(T\). Die Berechnung dieser Polaren ist in den Vorlesungen über das Ikosaeder auf p. 215 durchgeführt; es sind nämlich die dort angegebenen Formen \(B'\), \(C'\), \(D\) geradezu die fraglichen Polaren, wenn wir nur statt der l. c. gebrauchten Grössen \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\) deren Bedeutung:
\[\mathsf{A}_0 = -\frac{1}{2}(\eta_1\zeta_2 + \eta_2\zeta_1), \quad \mathsf{A}_1 = \eta_2\zeta_2, \quad \mathsf{A}_2 = -\eta_1\zeta_1\]
eintragen (cf. „Ikos.“ p. 211). Unter Festhaltung am Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) der Transformation findet sich solcherweise erstlich für den Fall \(n = 5h + 1\) als

\Center{\emph{volles Formensystem der \(\eta_i\), \(\zeta_i\) für \(n \equiv 1 \Mod{5}\):}}
\noindent \[\left\{\begin{aligned} \mathsf{A}_1 &= \eta_1\zeta_2 - \eta_2\zeta_1, \\ \mathsf{A}_6 &= 42(\eta_1\zeta_2 + \eta_2\zeta_1)(\eta_1^5\zeta_1^5 - \eta_2^5\zeta_2^5) \\ &\quad + \{\eta_1^6\zeta_2^6 + \eta_2^6\zeta_1^6 + 6^2\eta_1\eta_2\zeta_1\zeta_2(\eta_1^4\zeta_2^4 + \eta_2^4\zeta_1^4) \\ &\quad + 15^2\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2(\eta_1^2\zeta_2^2 + \eta_2^2\zeta_1^2) + 20^2\eta_1^3\eta_2^3\zeta_1^3\zeta_2^3\}, \\ \mathsf{A}_{10} &= 17 \cdot 22(\eta_1^{10}\zeta_1^{10} + \eta_2^{10}\zeta_2^{10}) - 66(\eta_1^5\zeta_1^5 - \eta_2^5\zeta_2^5) \\ &\quad \cdot \{21(\eta_1^5\zeta_2^5 + \eta_2^5\zeta_1^5) + 175\eta_1\eta_2\zeta_1\zeta_2(\eta_1^3\zeta_2^3 + \eta_2^3\zeta_1^3) \\ &\quad + 450\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2(\eta_1\zeta_2 + \eta_2\zeta_1)\} \\ &\quad + \{(\eta_1^{10}\zeta_2^{10} + \eta_2^{10}\zeta_1^{10}) + 10^2\eta_1\eta_2\zeta_1\zeta_2(\eta_1^8\zeta_2^8 + \eta_2^8\zeta_1^8) \\ &\quad + 45^2\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2(\eta_1^6\zeta_2^6 + \eta_2^6\zeta_1^6) \\ &\quad + 120^2\eta_1^3\eta_2^3\zeta_1^3\zeta_2^3(\eta_1^4\zeta_2^4 + \eta_2^4\zeta_1^4) \\ &\quad + 210^2\eta_1^4\eta_2^4\zeta_1^4\zeta_2^4(\eta_1^2\zeta_2^2 + \eta_2^2\zeta_1^2) + 252^2\eta_1^5\eta_2^5\zeta_1^5\zeta_2^5\}, \\ \mathsf{A}_{15} &= (\eta_1^{15}\zeta_1^{15} + \eta_2^{15}\zeta_2^{15}) + (\eta_1^{10}\zeta_1^{10} - \eta_2^{10}\zeta_2^{10}) \\ &\quad \cdot \{11(\eta_1^5\zeta_2^5 + \eta_2^5\zeta_1^5) + 75\eta_1\eta_2\zeta_1\zeta_2(\eta_1^3\zeta_2^3 + \eta_2^3\zeta_1^3) \\ &\quad + 175\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2(\eta_1\zeta_2 + \eta_2\zeta_1)\} - (\eta_1^5\zeta_1^5 + \eta_2^5\zeta_2^5) \\ &\quad \cdot \{(\eta_1^{10}\zeta_2^{10} + \eta_2^{10}\zeta_1^{10}) + 25\eta_1\eta_2\zeta_1\zeta_2(\eta_1^8\zeta_2^8 + \eta_2^8\zeta_1^8) \\ &\quad + 225\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2(\eta_1^6\zeta_2^6 + \eta_2^6\zeta_1^6) \\ &\quad + 975\eta_1^3\eta_2^3\zeta_1^3\zeta_2^3(\eta_1^4\zeta_2^4 + \eta_2^4\zeta_1^4) \\ &\quad + 2275\eta_1^4\eta_2^4\zeta_1^4\zeta_2^4(\eta_1^2\zeta_2^2 + \eta_2^2\zeta_1^2) + 3003\eta_1^5\eta_2^5\zeta_1^5\zeta_2^5\}. \end{aligned}\right. \tag{2}\]

Wenn wir jetzt auch im Falle \(n = 5h - 1\) das Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) der Transformation beibehalten, so wird das bezügliche Formensystem nach den Regeln des vorigen Paragraphen dadurch entstehen, dass man bei unveränderten \(\eta_i\) an Stelle von \(\zeta_1\), \(\zeta_2\) einfach \(-\zeta_2\), \(\zeta_1\) schreibt. So entspringt als

\NFolio{II}{139}\Center{\emph{volles Formensystem der \(\eta_i\), \(\zeta_i\) für \(n \equiv -1 \Mod{5}\):}}
\noindent \[\left\{\begin{aligned} &\mathsf{B}_1(\eta_1, \eta_2; \zeta_1, \zeta_2) = \mathsf{A}_1(\eta_1, \eta_2; -\zeta_2, \zeta_1) = \eta_1\zeta_1 + \eta_2\zeta_2, \\ &\mathsf{B}_k(\eta_1, \eta_2; \zeta_1, \zeta_2) = \mathsf{A}_k(\eta_1, \eta_2; -\zeta_2, \zeta_1); \quad k = 6, 10, 15. \end{aligned}\right. \tag{3}\]

Auch für den Fall der Digredienz ist (auf Grund \emph{Gordan}'scher Untersuchungen) das volle System der doppelt-binären Formen in den Vorlesungen über das Ikosaeder aufgestellt, wo man dasselbe p. 196 oben vorfindet. Da es indessen schwer halten könnte, jene Entwicklungen ausser dem Zusammenhange zu überblicken, so mögen wir hier in Kürze einen Gedankengang skizzieren, der zu jenen Formen hinführt. Wir setzen \(n \equiv 2 \Mod{5}\) voraus und haben dann den homogenen Substitutionen \(S\), \(T\) die beiden folgenden Operationen zuzuordnen:
\[S' = S^2, \quad T' \equiv \begin{pmatrix} 0, & 3 \\ 3, & 0 \end{pmatrix} \equiv \begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix} \cdot \begin{pmatrix} 3, & 0 \\ 0, & 2 \end{pmatrix}, \Mod{5}.\]
Die Erzeugenden der \(G_{120}\) der 120 simultanen Substitutionen sind demgemäss:
\[\begin{aligned} S:\quad & \eta_1' = \varepsilon\eta_1, \quad \eta_2' = \varepsilon^4 \eta_2; \quad \zeta_1' = \varepsilon^3 \zeta_1, \quad \zeta_2' = \varepsilon^2 \zeta_2, \\ T:\quad & \left\{\begin{aligned} \sqrt{5}\eta_1' &= - (\varepsilon^2 - \varepsilon^3)\eta_1 - (\varepsilon - \varepsilon^4)\eta_2; \\ \sqrt{5}\eta_2' &= - (\varepsilon - \varepsilon^4)\eta_1 + (\varepsilon^2 - \varepsilon^3)\eta_2, \\ \sqrt{5}\zeta_1' &= + (\varepsilon - \varepsilon^4)\zeta_1 - (\varepsilon^2 - \varepsilon^3)\zeta_2; \\ \sqrt{5}\zeta_2' &= - (\varepsilon^2 - \varepsilon^3)\zeta_1 - (\varepsilon - \varepsilon^4)\zeta_2. \end{aligned}\right. \end{aligned} \tag{4}\]
Die einzelne \(\zeta\)-Substitution geht also dadurch in ihre entsprechende \(\eta\)-Substitution über, dass man \(\varepsilon^2\) an Stelle von \(\varepsilon\) setzt; bei dieser Ersetzung muss zugleich das Zeichen von \(\sqrt{5} = \varepsilon + \varepsilon^4 - \varepsilon^2 - \varepsilon^3\) gewechselt werden.

Die gesuchten Formen sind nun jedenfalls ganze homogene Functionen der vier Grössen:
\[y_1 = \eta_2\zeta_2, \quad y_2 = \eta_2\zeta_1, \quad y_3 = -\eta_1\zeta_2, \quad y_4 = \eta_1\zeta_1, \tag{5}\]
welch' letztere zufolge leichter Rechnung gegenüber den unter (4) gegebenen Operationen \(S\) und \(T\) das folgende Verhalten zeigen:
\[\begin{aligned} S:\quad & y_\nu' = \varepsilon^\nu y_\nu, \\ T:\quad & \left\{\begin{aligned} \sqrt{5}y_1' &= + y_1 - \frac{1 - \sqrt{5}}{2}y_2 + \frac{1 + \sqrt{5}}{2}y_3 - y_4, \\ \sqrt{5}y_2' &= - \frac{1 - \sqrt{5}}{2}y_1 - y_2 + y_3 + \frac{1 + \sqrt{5}}{2}y_4, \\ \sqrt{5}y_3' &= + \frac{1 + \sqrt{5}}{2}y_1 + y_2 - y_3 - \frac{1 - \sqrt{5}}{2}y_4, \\ \sqrt{5}y_4' &= - y_1 + \frac{1 + \sqrt{5}}{2}y_2 - \frac{1 - \sqrt{5}}{2}y_3 + y_4. \end{aligned}\right. \end{aligned} \tag{6}\] \NFolio{II}{140}Setzen wir aber weiter (\(\nu = 0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\)):
\[z_\nu = \varepsilon^\nu y_1 + \varepsilon^{2\nu} y_2 + \varepsilon^{3\nu} y_3 + \varepsilon^{4\nu} y_4, \tag{7}\]
fünf Formeln, aus denen sich die \(y\) sofort in der Gestalt berechnen:
\[5y_\nu = z_0 + \varepsilon^{-\nu} z_1 + \varepsilon^{-2\nu} z_2 + \varepsilon^{-3\nu} z_3 + \varepsilon^{-4\nu} z_4, \tag{8}\]
so werden die gesuchten Formen auch als ganze homogene Functionen der \(z_\nu\) angesprochen werden können. Aber für die \(z\) berechnen wir aus (6) das folgende Verhalten gegenüber \(S\) und \(T\):
\[\left\{\begin{aligned} S:\quad & z_\nu' = z_{\nu+1}, \\ T:\quad & z_0' = z_0, \quad z_1' = z_2, \quad z_2' = z_1, \quad z_3' = z_4, \quad z_4' = z_3. \end{aligned}\right. \tag{9}\]
Da der simultane Zeichenwechsel der \(\eta_i\), \(\zeta_i\) die \(y_\nu\) nicht ändert, so wird aus den erzeugenden Permutationen (9) eine Ikosaedergruppe \(G_{60}\), und es ist unmittelbar evident, dass dies die Gruppe der geraden Vertauschungen der fünf \(z_\nu\) ist.

Wenn wir jetzt die linke Seite der Modulargleichung als ganze homogene Function der \(z\) schreiben, so wird sie zufolge des eben erhaltenen Resultates die Gestalt annehmen
\[f(\eta_1, \eta_2; \zeta_1, \zeta_2) = s_1 + s_2\sqrt{D}, \tag{10}\]
wo \(s_1\), \(s_2\) irgend zwei symmetrische ganze Functionen der fünf \(z_\nu\), \(D\) aber deren Discriminante ist. Nun aber soll sich \(f(\eta_i, \zeta_i)\) nach den in \Go{de-2-4-4-s2}{§ 2} (\Go{de-f-II-124}{p. 124}) entwickelten Regeln bis auf einen Factor reproducieren, wenn wir an Stelle von \(\eta_1\), \(\eta_2\), \(\zeta_1\), \(\zeta_2\) bez. \(-\zeta_2\), \(\zeta_1\), \(\eta_1\), \(\eta_2\) schreiben. Diese Umänderung hat für die \(y\) die Permutation \(y_\nu' = y_{2\nu}\) zur Folge, und diese wieder ergiebt für die \(z\) die \emph{ungerade} Permutation \(z_\nu' = z_{3\nu}\), so dass \((s_1 - s_2\sqrt{D})\) bis auf einen Factor mit \((s_1 + s_2\sqrt{D})\) übereinstimmen muss. Ersichtlich ist dies nur dadurch möglich, dass entweder \(s_1\) oder \(s_2\) identisch verschwinden, und von beiden Fällen ist der erstere deshalb nicht möglich, weil alsdann die Modulargleichung reducibel sein würde. \emph{Die linke Seite der Modulargleichung ist dieserhalb eine ganze symmetrische Function der fünf \(z_\nu\) und als solche ganz und rational in den elementaren symmetrischen Functionen der Grössen \(z_\nu\).}

Ziehen wir zufolge dieses Resultats zur Gewinnung eines vollen Formensystems etwa die fünf Potenzsummen der \(z_\nu\) heran, so fällt dabei ins Gewicht, dass nach (7) sowohl die Summe der \(z\), wie auch die Summe der Quadrate der \(z\) mit Null identisch ist. Es bleibt nur noch die dritte, vierte und fünfte Potenzsumme, welche wir bei der Umrechnung auf \(\eta_i\), \(\zeta_i\) von den Factoren 15 bez. 20 und 5 befreien. So gewinnen wir als

\NFolio{II}{141}\Center{\emph{volles Formensystem für \(n \equiv 2 \Mod{5}\):}}
\noindent \[\left\{\begin{aligned} \mathsf{A}_3 &= \eta_1^3\zeta_1\zeta_2^2 + \eta_1^2\eta_2\zeta_1^3 - \eta_1\eta_2^2\zeta_2^3 + \eta_2^3\zeta_1^2\zeta_2, \\ \mathsf{A}_4 &= - \eta_1^4\zeta_1^3\zeta_2 - \eta_1^3\eta_2\zeta_2^4 - 3\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2 \\ &\quad + \eta_1\eta_2^3\zeta_1^4 + \eta_2^4\zeta_1\zeta_2^3, \\ \mathsf{A}_5 &= \eta_1^5(\zeta_1^5 - \zeta_2^5) + 10\eta_1^4\eta_2\zeta_1^2\zeta_2^3 - 10\eta_1^3\eta_2^2\zeta_1^4\zeta_2 \\ &\quad + 10\eta_1^2\eta_2^3\zeta_1\zeta_2^4 + 10\eta_1\eta_2^4\zeta_1^3\zeta_2^2 + \eta_2^5(\zeta_1^5 + \zeta_2^5). \end{aligned}\right. \tag{11}\]
Dem reiht sich nun ohne weiteres für das Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) an als

\Center{\emph{volles Formensystem für \(n \equiv 3 \Mod{5}\):}}
\noindent \[\mathsf{B}_k(\eta_1, \eta_2; \zeta_1, \zeta_2) = \mathsf{A}_k(\eta_1, \eta_2; -\zeta_2, \zeta_1). \tag{12}\]

\SecHead{\SecMark{2-4-4-s7}{§ 7. Aufstellung der vollen Formensysteme für die bei m = 16 auftretenden Modulargleichungen von φ(ω)}}{§ 7.}{Aufstellung der vollen Formensysteme für die bei \(m = 16\) auftretenden Modulargleichungen von \(\varphi(\omega)\).}
Letzten Endes wollen wir auch noch für die Modulargleichungen 16\textsuperscript{ter} Stufe von \(\varphi(\omega) = \sqrt[4]{k}\) die vollen Formensysteme angeben. Dabei ist es wieder zweckmässig, die bisher gebrauchte Bezeichnungsweise einer ähnlichen Modification zu unterwerfen, wie im vorigen Paragraphen, und wir gehen in diesem Sinne etwa auf die seit lange gebrauchte Bezeichnung \(\varphi = u\), \(\varphi' = v\) zurück, welche Modulfunctionen wir dann zum Zweck homogener Schreibweise durch die Quotienten \(u_1 : u_2\) beziehungsweise \(v_1 : v_2\) ersetzen. Wie man bemerken wird, ist es nicht erforderlich diese \(u_1\), \(u_2\) etc. noch ausdrücklicher als Modulformen zu definieren.

In \Go{de-2-4-4-s3}{§ 3} fand sich nur erst, dass die linke Seite einer (homogen geschriebenen) Modulargleichung von \(\varphi(\omega)\) sich vom Vorzeichen abgesehen bei den 32 Substitutionen der homogenen Diedergruppe \(G_{32}\) reproducierte. Hier ist des näheren zu entscheiden, ob thatsächlich bei der Hälfte jener 32 Substitutionen Zeichenwechsel eintritt oder nicht. Zu dem Zweck berechnen wir aus den Angaben von \Go{de-2-4-4-s2}{§ 2} und insbesondere aus den damaligen Formeln (16) und (17) folgende Anfangsglieder für die linke Seite der Modulargleichung\Fn{Durch diese Gestalten kommt eben der früher bereits erwähnte Satz zum Ausdruck, dass sowohl \(u\) und \(v\), wie aber auch \(u^{-1}\) und \(v^{-1}\), von einander \emph{ganze} algebraische Functionen sind.}:
\[\left\{\begin{aligned} &n = 8h \pm 1, \quad f(v_1, v_2; u_1, u_2) \\ &\qquad = v_1^\psi u_2^\psi + v_2^\psi u_1^\psi + v_1 v_2 u_1 u_2 (a v_1^{\psi-2} u_1^{\psi-2} + \cdots) = 0, \\ &n = 8h \pm 3, \quad f(v_1, v_2; u_1, u_2) \\ &\qquad = v_1^\psi u_2^\psi - v_2^\psi u_1^\psi + v_1 v_2 u_1 u_2 (b v_1^{\psi-2} u_1^{\psi-2} + \cdots) = 0 \end{aligned}\right. \tag{1}\] \NFolio{II}{142}Hinzuzusetzen ist, dass für \(n = 8h \pm 3\) der Transformationsgrad \(n\) als Primzahlpotenz vorausgesetzt wurde (andernfalls hätte das zweite Glied \(v_2^\psi u_1^\psi\) das positive Zeichen bekommen müssen); dieser Fall der Primzahlpotenz (für \(n = 8h \pm 3\)) soll aber, als in erster Linie wichtig, hier allein Berücksichtigung finden. Wir gehen nun zur Einzeldiscussion der verschiedenen Fälle.

Im Falle \(n = 8h + 1\) haben wir, immer unter Gebrauch des Schemas \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\), cogrediente \(v_i\), \(u_i\), und zwar sind die Erzeugenden der \(G_{32}\)\Fn{Cf. „Ikos.“ p. 37 Formel (20).}:
\[s: \left\{\begin{aligned} v_1' &= e^{\frac{\pi i}{8}} v_1, \quad v_2' = e^{-\frac{\pi i}{8}} v_2, \\ u_1' &= e^{\frac{\pi i}{8}} u_1, \quad u_2' = e^{-\frac{\pi i}{8}} u_2, \end{aligned}\right. \quad t: \left\{\begin{aligned} v_1' &= iv_2, \quad v_2' = iv_1, \\ u_1' &= iu_2, \quad u_2' = iu_1. \end{aligned}\right. \tag{2}\]
Da \(\psi\) stets eine gerade Zahl ist, so folgt: \emph{\(f(v_i, u_i)\) verhält sich gegenüber den \(32\) simultanen Substitutionen absolut invariant.} Jetzt ist im einfach-binären Gebiet das volle System der invarianten Formen gegeben durch:
\[u_1^2 u_2^2, \quad u_1^{16} + u_2^{16}, \quad u_1 u_2 (u_1^{16} - u_2^{16}).\FnM \tag{3}\]\FnT{Cf. „Ikos.“ p. 63 Formel (5\textsuperscript{a}).}
Wir bilden von diesen Formen bez. die zweite, achte und neunte Polare und setzen übrigens die identische Invariante hinzu. Die entspringenden Bildungen lassen sich, indem wir sie zweckmässig combinieren, noch mehr vereinfachen, \emph{und es kommt als volles System doppelt-binärer Formen für die aus \((2)\) entspringende \(G_{32}\)}:
\[\left\{\begin{gathered} \mathsf{A}_1 = v_1 u_2 - v_2 u_1, \quad \mathsf{A}_2 = v_1 v_2 u_1 u_2, \quad \mathsf{A}_8 = v_1^8 u_1^8 + v_2^8 u_2^8, \\ \mathsf{A}_9 = (v_1 u_2 + v_2 u_1)(v_1^8 u_1^8 - v_2^8 u_2^8). \end{gathered}\right. \tag{4}\]

Diesen für \(n = 8h + 1\) gültigen Formeln reihen sich ohne weiteres diejenigen für \(n = 8h - 1\) an; wir haben einzig \(u_1\) und \(u_2\) zu permutieren (\Go{de-f-II-136}{p. 136}) und gewinnen so als \emph{volles Formensystem für \(n = 8h - 1\)}:
\[\left\{\begin{gathered} \mathsf{B}_1 = v_1 u_1 - v_2 u_2, \quad \mathsf{B}_2 = v_1 v_2 u_1 u_2, \quad \mathsf{B}_8 = v_1^8 u_2^8 + v_2^8 u_1^8, \\ \mathsf{B}_9 = (v_1 u_1 + v_2 u_2)(v_1^8 u_2^8 - v_2^8 u_1^8). \end{gathered}\right. \tag{5}\]

Hieran reihen wir für \(n = 8h \pm 1\) noch die folgenden Sätze: Die Modulargleichung bleibt bei Permutation der beiden Variabelenreihen \(v_i\), \(u_i\) unverändert, und ein Gleiches gilt von den Formen \(f(v_i, u_i)\), wie ein Blick auf die erste Gleichung (1) lehrt. Demgemäss werden \(\mathsf{A}_1\) \NFolio{II}{143}und \(\mathsf{B}_9\) nur in \emph{geraden} Potenzen für die Formen \(f\) zur Geltung kommen. Eben deshalb aber werden, da doch \(\psi\) stets eine gerade Zahl ist, auch \(\mathsf{A}_9\) und \(\mathsf{B}_1\) in den bezüglichen \(f\) nur in geraden Potenzen enthalten sein. Wir können also für die linken Seiten der Modulargleichungen als volle Formensysteme direct diese angeben:
\[\left\{\begin{aligned} &n = 8h + 1:\quad \mathsf{A}_1^2, \mathsf{A}_2, \mathsf{A}_8, \mathsf{A}_9^2, \\ &n = 8h - 1:\quad \mathsf{B}_1^2, \mathsf{B}_2, \mathsf{B}_8, \mathsf{B}_9^2. \text{ --- } \end{aligned}\right. \tag{6}\]

Im Falle \(n = 8h + 5\) haben wir die nicht-homogene \(G_{16}\) derart auf sich selbst zu beziehen, dass den \(s\), \(t\) die Operationen \(s^5\), \(t\) entsprechend gesetzt werden. Beim Rückgang zu den homogenen Substitutionen \(s\), \(t\) entsteht die Frage, welche von den beiden \(s^5\) sowie auch \(t\) zugehörigen homogenen Substitutionen den beiden unter (2) geschriebenen \(u\)-Substitutionen \(s\), \(t\) zuzuordnen sind. Hierüber dürfen wir aber willkürlich entscheiden, weil nämlich (infolge des geraden \(\psi\)) ein Zeichenwechsel der einen Variabelenreihe die Form \(f\) unverändert lässt. Als Erzeugende der 32 simultanen Substitutionen setze man daraufhin etwa fest:
\[s: \left\{\begin{aligned} v_1' &= e^{\frac{5\pi i}{8}} v_1, \quad v_2' = e^{-\frac{5\pi i}{8}} v_2, \\ u_1' &= e^{\frac{\pi i}{8}} u_1, \quad u_2' = e^{-\frac{\pi i}{8}} u_2, \end{aligned}\right. \quad t: \left\{\begin{aligned} v_1' &= iv_2, \quad v_2' = iv_1, \\ u_1' &= iu_2, \quad u_2' = iu_1. \end{aligned}\right. \tag{7}\]
Gegenwärtig ist \(\psi\) das Doppelte einer ungeraden Zahl; es folgt, \emph{dass \(f\) sowohl gegenüber \(s\), wie \(t\) Zeichenwechsel erleidet und demzufolge erst bei derjenigen homogenen Dieder-\(G_{16}\) absolut invariant bleibt, welche die beiden Erzeugenden hat:}
\[\begin{aligned} s' = s^2: &\left\{\begin{aligned} u_1' &= e^{\frac{\pi i}{4}} u_1, & u_2' &= e^{-\frac{\pi i}{4}} u_2, \\ v_1' &= - e^{\frac{\pi i}{4}} v_1, & v_2' &= - e^{-\frac{\pi i}{4}} v_2, \end{aligned}\right. \\ t' = st: &\left\{\begin{aligned} u_1' &= e^{\frac{5\pi i}{8}} u_2, & u_2' &= e^{\frac{3\pi i}{8}} u_1, \\ v_1' &= - e^{\frac{\pi i}{8}} v_2, & v_2' &= e^{-\frac{\pi i}{8}} v_1. \end{aligned}\right. \end{aligned}\]
Hier ist es aber, da doch \(\psi\) eine gerade Zahl ist, erlaubt, in der \(v\)-Substitution \(s'\) rechter Hand das Zeichen von \(v_1\), \(v_2\) zu wechseln. Schreiben wir dann noch
\[x_1 = e^{-\frac{\pi i}{8}} u_1, \quad x_2 = u_2; \quad y_1 = e^{-\frac{5\pi i}{8}} v_1, \quad y_2 = v_2,\]
so haben wir in den so eingeführten neuen Variabelen als erzeugende Substitutionen der homogenen Gruppe \(G_{16}\):
\NFolio{II}{144}\[s': \left\{\begin{aligned} x_1' &= \frac{1 + i}{\sqrt{2}} x_1, \quad x_2' = \frac{1 - i}{\sqrt{2}} x_2, \\ y_1' &= \frac{1 + i}{\sqrt{2}} y_1, \quad y_2' = \frac{1 - i}{\sqrt{2}} y_2, \end{aligned}\right. \quad t': \left\{\begin{aligned} x_1' &= ix_2, \quad x_2' = ix_1, \\ y_1' &= iy_2, \quad y_2' = iy_1, \end{aligned}\right. \tag{8}\]
so dass wir vermöge dieser indirecten Operationsweise wieder \emph{cogrediente} Variabele \(x_i\), \(y_i\) erreicht haben. Als Formensystem berechnet sich daraufhin zuvörderst in den \(x_i\), \(y_i\):
\[\begin{gathered} x_1 y_2 - x_2 y_1, \quad x_1 x_2 y_1 y_2, \quad x_1^4 y_1^4 + x_2^4 y_2^4, \\ (x_1 y_2 + x_2 y_1)(x_1^4 y_1^4 - x_2^4 y_2^4), \end{gathered}\]
das man nun rückwärts für \(u\), \(v\) umrechnen wolle. Die entspringenden Formen darf man dann wieder mit Rücksicht auf den \emph{geraden} Grad der Modulargleichung einigen zweckmässigen Combinationen unterwerfen, und es findet sich schliesslich für unseren Zweck als \emph{volles Formensystem bei \(n = 8h + 5\)}:
\[\left\{\begin{gathered} \mathsf{A}_2 = v_1 v_2 u_1 u_2, \quad \mathsf{A}_2' = v_1^2 u_2^2 - v_2^2 u_1^2, \quad \mathsf{A}_4 = v_1^4 u_1^4 - v_2^4 u_2^4, \\ \mathsf{A}_6 = (v_1^2 u_2^2 + v_2^2 u_1^2)(v_1^4 u_1^4 + v_2^4 u_2^4). \end{gathered}\right. \tag{9}\]
Noch merke man an: \emph{Bei Ausübung der unter \((7)\) geschriebenen Substitutionen \(s\) und \(t\) bleiben \(\mathsf{A}_2\) und \(\mathsf{A}_6\) beide Male unverändert, während \(\mathsf{A}_2'\) und \(\mathsf{A}_4\) Zeichenwechsel erleiden.} Bei Aufstellung der Modulargleichungen gewinnt dieser Satz eine leicht ersichtliche Bedeutung.

Endlich wird man sich im Falle \(n = 8h + 3\) sofort die Erzeugenden \(s\) und \(t\) der simultanen Substitutionen bilden und zeigen, \emph{dass \(f(v_i, u_i)\) auch jetzt wieder bei \(s\) und bei \(t\) Zeichenwechsel erleidet.} Des näheren gestalten sich die Verhältnisse ganz ähnlich, wie in dem soeben erledigten Falle, \emph{und wir gewinnen insbesondere als ein für unsere Zwecke ausreichendes Formensystem bei \(n = 8h + 3\)}:
\[\left\{\begin{gathered} \mathsf{B}_2 = v_1 v_2 u_1 u_2, \quad \mathsf{B}_2' = v_1^2 u_1^2 - v_2^2 u_2^2, \quad \mathsf{B}_4 = v_1^4 u_2^4 - v_2^4 u_1^4, \\ \mathsf{B}_6 = (v_1^2 u_1^2 + v_2^2 u_2^2)(v_1^4 u_2^4 + v_2^4 u_1^4). \end{gathered}\right. \tag{10}\]
Auch hier gilt wieder der Satz, \emph{dass \(\mathsf{B}_2'\) und \(\mathsf{B}_4\) gegenüber \(s\) und \(t\) Zeichenwechsel erleiden, während \(\mathsf{B}_2\) und \(\mathsf{B}_6\) durchgängig unverändert bleiben.}~---

\SecHead{\SecMark{2-4-4-s8}{§ 8. Weitere Hülfsmittel zur endgültigen Bestimmung der Modulargleichungen. Geschichtliche Notizen}}{§ 8.}{Weitere Hülfsmittel zur endgültigen Bestimmung der Modulargleichungen. Geschichtliche Notizen.}
Bildet man im Einzelfalle aus dem gerade zur Geltung kommenden vollen Formensystem den Ansatz für die linke Seite der Modulargleichung, so werden in demselben im allgemeinen immer noch mehrere numerische Coefficienten unbekannt bleiben, und es handelt \NFolio{II}{145}sich weiter darum, wie man die letzteren zu bestimmen hat. Die beiden Hülfsmittel, welche in dieser Beziehung für die niedersten Transformationsgrade ohne besondere Mühe zur Kenntnis der fertigen Gestalt der Modulargleichungen führen, sind immer dieselben, welche wir auch im Voraufgehenden bei ähnlichen Gelegenheiten zur Verwendung brachten.

Man wird sich erstlich für die Formen des vollen Systems im Einzelfalle \emph{Reihenentwicklungen nach ansteigenden Potenzen von \(r\)} verschaffen können und daraufhin den für die linke Seite der Modulargleichung aufgeschriebenen Ansatz in eine Potenzreihe nach \(r\) entwickeln. Deren Coefficienten sind lineare Functionen der in jenem Ansatz noch unbekannten Zahlen, und nun muss offenbar jede dieser linearen Functionen mit Null identisch sein, da doch die Modulargleichung unabhängig von \(\omega\) erfüllt ist. Die so gewonnenen linearen Gleichungen für die fraglichen unbekannten Zahlen werden aber für die letzteren ein und nur ein Lösungssystem durch nicht sämtlich verschwindende Grössen ergeben, was man aus der Existenz und Irreducibilität der Modulargleichung ohne weiteres folgert.

Fürs zweite wolle man sich des bei der ersten Stufe ausgiebig benutzten Mittels erinnern, \emph{die Verzweigung der Modulargleichung} der näheren Untersuchung zu unterwerfen. Selbstverständlich können wir auch bei den höheren Stufen aus einer solchen, in das eigentliche Wesen der algebraischen Abhängigkeit von ursprünglichen\Sic{k180} und transformierten\Sic{k181} Modul einführenden Betrachtungsweise zweckmässige Sätze für die Aufstellung der Modulargleichungen abziehen. Wir gedenken in dieser Hinsicht z. B. kurz der Modulargleichungen von \(\varphi(\omega) = u(\omega)\) für Primzahltransformation \(n = q\).

An die Stelle der gewöhnlichen complexen \(u\)-Ebene setzen wir hierbei in üblicher Weise sogleich die diedrisch (\(\nu = 8\)) geteilte Kugel, deren beide Pole die Werte \(u = 0\) und \(u = \infty\) tragen, während auf dem Aequator die acht Werte \(u = 1,\penalty300  \frac{1 + i}{\sqrt{2}},\penalty300  i,\penalty300  \frac{-1 + i}{\sqrt{2}},\penalty300  -1,\penalty300  \ldots\) in gleichen Intervallen aufgetragen sind. Um die Verzweigung der Modulargleichung zu versinnlichen, werden wir diese Kugel mit \((q + 1)\) Blättern überdecken, und nun erkennt man sofort, dass nur an den zehn Stellen:
\[u = 0, \infty, \frac{1 + i}{\sqrt{2}}, i, \frac{-1 + i}{\sqrt{2}}, -1, \frac{-1 - i}{\sqrt{2}}, -i, \frac{1 - i}{\sqrt{2}}, 1 \tag{1}\]
Verzweigungspunkte auftreten können; eben diese Werte \(u\) sind es nämlich, welche von den Spitzen des zugehörigen Fundamentalpolygons der \(\omega\)-Halbebene geliefert werden. Die in Rede stehende Fläche \(F_{q+1}\) \NFolio{II}{146}hat weiter die wichtige Eigenschaft, \emph{durch sechzehn eindeutige Transformationen in sich überzugehen}, die wir ja vorhin durch die sechzehn simultanen \(u\)-\(v\)-Substitutionen darstellten\Fn{Hierzu tritt natürlich auch noch diejenige Substitution der Periode zwei bez. vier, welche durch \(u' = v\), \(v' = \left(\frac{2}{n}\right)u\) gegeben ist.}. Als besonderes Ergebnis entspringt daraus: Die Verzweigung von \(F_{q+1}\) ist bei \(u = \infty\) gerade so beschaffen, wie an der Stelle \(u = 0\), und desgleichen in den acht Punkten \(u = 1, \frac{1 + i}{\sqrt{2}}, \ldots\) gerade so wie im ersten unter ihnen, \(u = 1\). Indem wir die nähere Besprechung demnach auf die Stellen \(u = 0, 1\) einschränken können, merken wir noch an, dass diese Werte den Spitzen \(\omega = i\infty\) und \(\omega = 0\) angehören. Als Wurzeln der von uns stets bevorzugten Modulargleichung des Schemas \(\begin{pmatrix} q, & 0 \\ 0, & 1 \end{pmatrix}\) schreiben wir uns jetzt für gegenwärtigen Fall \(n = q\) aus (3) \Go{de-f-II-120}{p. 120} die folgenden ab:
\[\begin{gathered} \left\{\begin{aligned} &q = 8h \pm 1, \quad v_\infty = u(q\omega), \quad v_s = u\left(\frac{\omega + 16s}{q}\right), \\ &q = 8h \pm 3, \quad v_\infty = u(q\omega), \quad v_s = u\left(\frac{\omega + 8q + 16s}{8\omega + 65q + 128s}\right), \end{aligned}\right. \\ (s = 0, 1, \ldots, q - 1). \end{gathered} \tag{2}\]
Durch bekannte Rechnungen findet man von hier aus leicht das Resultat: \emph{In allen zehn Verzweigungspunkten ist die Verzweigung eine solche, dass stets ein Blatt isoliert verläuft, während die \(q\) anderen im Cyclus zusammenhängen.} Wir setzen hinzu, dass bei \(u = 1\) das dortselbst isoliert verlaufende Blatt den Zweig \(v_0\) unserer algebraischen Function \(v(u)\) trägt.

Weiter kann man fragen, welche Werte von \(v\) an den einzelnen Verzweigungsstellen eintreten. Die beiden Pole unserer diedrisch geteilten Kugel haben wir in diesem Betracht schon früher erledigt, indem wir nämlich fanden, dass \(u = 0, \infty\) stets auch \(v = 0\) bez. \(\infty\) nach sich zog. Von den übrigen Verzweigungsstellen berücksichtigen wir nur noch \(u = 1\). In dem dort liegenden Windungspunkte findet der Wert:
\[v_\infty(0) = u(0) = 1 \tag{3}\]
statt, im isoliert verlaufenden Blatte dagegen
\[v_0(0) = \left\{\begin{aligned} &u(0) = 1 & &\text{ für } q = 8h \pm 1, \\ &u\left(\frac{8}{65}\right) = -1 & &\text{ für } q = 8h \pm 3. \end{aligned}\right.\FnM \tag{4}\]\FnT{Man gelangt zu diesen Resultaten einfach dadurch, dass man in den betreffenden Formeln (2) den Wert \(\omega = 0\) einsetzt und bei der Auswertung des zugehörigen \(u\) von der Tabelle (5) in I p. 670 Gebrauch macht.} \NFolio{II}{147}Man kann dieses Resultat auch in die Gestalt kleiden: \emph{Setzt man in der homogen geschriebenen linken Seite der Modulargleichung (cf. Formeln} (1) \Go{de-f-II-141}{p. 141}) \(u_1 = u_2 = 1\), \emph{so entspringen folgende Identitäten:}
\[\left\{\begin{aligned} &q = 8h \pm 1, \quad f(v_1, v_2; 1, 1) = (v_1 - v_2)^{q+1}, \\ &q = 8h \pm 3, \quad f(v_1, v_2; 1, 1) = (v_1 + v_2)(v_1 - v_2)^q. \text{ --- } \end{aligned}\right. \tag{5}\]

Bevor wir alle nun zur Verfügung stehenden Hülfsmittel zur wirklichen Herstellung einiger Modulargleichungen in Anwendung bringen, ist hier der geeignete Ort, mit ein paar Worten auf die älteren Untersuchungen über unseren Gegenstand hinzudeuten.

Die oft genannten Modulargleichungen für \(\varphi(\omega) = u(\omega)\) mögen wir fortan als die \Name{Jacobi}'schen bezeichnen, da in der That Jacobi zuerst zu ihnen geführt wurde\Fn{Man vgl. die ersten Artikel der \emph{Fundamenta nova} (Königsberg 1829).}, und zwar bei der algebraischen Transformation des Legendre'schen Normaldifferentials erster Gattung. Aus Jacobi's ursprünglichen Entwicklungen ergaben sich die Modulargleichungen für die Grade \(n = 3\) und 5 in fertiger Gestalt; weiterhin aber gelang die Herstellung dieser Gleichungen direct noch nicht, und hier ist es die durch \Name{Abel} und \Name{Jacobi} geschaffene und durchgebildete transcendente Theorie der elliptischen Functionen, welche zur Überwindung der sich entgegenstellenden Schwierigkeiten herangezogen werden musste. Dieses geschah in den auf Jacobi's Anregung einige Jahre nach Erscheinen der „Fundamenta“ ausgeführten Untersuchungen \Name{Sohnke}'s\Fn{Vgl. dessen Abhandlung: \emph{Aequationes modulares pro transformatione functionum ellipticarum}, Crelle's Journal Bd. 16 (1836).}. Es sind dort aus den Reihenentwicklungen der ursprünglichen und transformierten Moduln \(\sqrt[4]{k}\) nach Potenzen der Entwicklungsgrösse \(q\) (die in der von uns gebrauchten Bezeichnungsweise mit \(r^{\frac{1}{2}}\) identisch ist) Eigenschaften der Modulargleichung entwickelt worden, welche sich sowohl auf Vertauschbarkeit der Argumente, als auf die simultanen Substitutionen der Modulargleichung in sich, wie endlich auf die Gestalt der Modulargleichung für den speciellen Wert \(u = 1\) beziehen. Daraufhin gelangt Sohnke zu Ansätzen für die linke Seite der Modulargleichungen, in denen die noch bleibenden unbestimmten Coefficienten hernach durch die im Anfang des gegenwärtigen Paragraphen geschilderte Methode der Reihenentwicklungen bestimmt werden. Solcherweise sind von Sohnke die Modulargleichungen für die Transformationsgrade 7, 11, 13, 17, 19 wirklich berechnet worden.

Wie man sieht, gebietet Sohnke bereits über alle diejenigen Gesichtspunkte, \NFolio{II}{148}welche wir im Laufe der letzten Paragraphen für die Aufstellung der Jacobi'schen Modulargleichungen in Bereitschaft gestellt haben. Es liegt demnach hier ein ganz besonders günstiges Beispiel für die Erörterung der Frage vor, inwieweit die überkommene Theorie durch diejenigen Principien eine Förderung erfahren hat, deren Gebrauch im Laufe unserer Untersuchungen überall befürwortet wurde. Man hat bemerkt, wie in Sohnke's Sätzen über \(u = 1\) der Keim zur Untersuchung der Verzweigung der Modulargleichung enthalten ist. Was aber thatsächlich der zielbewusste Gebrauch Riemann'scher Vorstellungsweisen für die Probleme der Transformationstheorie bedeutet, brauchen wir nach den Erörterungen der voraufgehenden Kapitel nicht noch besonders zu erklären\Fn{Übrigens darf nicht unerwähnt bleiben, dass auch bereits vor der planmässigen Verwertung Riemann'scher Methoden die Verzweigung der Jacobi'schen Modulargleichungen gelegentlich der Betrachtung unterzogen worden ist. Wir finden in dieser Beziehung besonders bemerkenswert die Darstellung in \Name{Briot-Bouquet}, \emph{Théorie des fonctions elliptiques}, Buch 8, Kap. 2 (Paris 1875).}. Indem wir hieran nur im Vorbeigehen erinnern, verweilen wir etwas ausführlicher bei dem anderen Gesichtspunkte, der hier zu nennen ist: \emph{Es handelt sich um den consequenten Gebrauch der aus Galois' Ideen entsprungenen gruppentheoretischen Betrachtungsweise.} Dass im Falle der Jacobi'schen Modulargleichungen die Sätze über Transformation derselben in sich von der \(G_{16}\) aus und zugleich unter Gebrauch der homogenen Schreibweise vollständiger und glatter herauskommen, als bei Sohnke, ist freilich für das nächste Ziel der Untersuchung, nämlich für die Aufstellung der Modulargleichungen, von geringerer Bedeutung, und in der That wird man auch über die von Sohnke berechneten Gleichungen hinaus weitere nicht mehr berechnen wollen. Aber man möge doch bemerken, dass im Verlauf der letzten Kapitel nur durch steten Gebrauch der Modulgruppe und ihrer Untergruppen alle die Fragen in einer erschöpfenden Weise beantwortet werden konnten, welche sich auf die Existenz der Transformationsgleichungen, auf ihre Reducibilität, auf den Umfang des Begriffs der Modulargleichungen u. s. w. bezogen. Vom Standpunkt der überlieferten Lehre wird man sagen dürfen: Der Gebrauch Galois'scher und Riemann'scher Gesichtspunkte hat im Gebiete der elliptischen Functionen nicht erst eine Theorie zu erschaffen brauchen; aber für die überlieferte Transformations- und Teilungstheorie giebt er uns die Mittel an die Hand, sowohl die natürliche Begrenzung dieser Theorie zu überblicken (die sich denn als sehr viel weiter reichend erwies als man bis dahin angenommen hatte), als auch innerhalb dieser Begrenzung \NFolio{II}{149}eine nach Principien geordnete und erschöpfende Darstellung zu ermöglichen.

Indem wir die geschichtlichen Bemerkungen fortsetzen, bemerken wir, dass es, wie wir oben bewiesen haben, für alle Congruenz-Hauptmoduln (unter gewissen Beschränkungen für den Transformationsgrad) Modulargleichungen giebt. Im Gegensatze dazu hatte man früher ausser den Modulargleichungen für \(\varphi\) nur noch solche für das Product \(\varphi\psi\) beziehungsweise \(\sqrt[3]{\varphi\psi}\) betrachtet. Auf die Gleichungen für die \(\varphi\psi\) ist wohl zuerst \Name{Joubert} aufmerksam geworden\Fn{\emph{Sur diverses équations analogues aux équations modulaires.} Comptes Rendus 47, 1858.}, und es hat dann \Name{Königsberger} dieselben einer näheren Untersuchung unterworfen\Fn{\emph{Algebraische Untersuchungen aus der Theorie der elliptischen Functionen}, Crelle's Journ. Bd. 72, 1869.}; die Gleichungen für \(\sqrt[3]{\varphi\psi}\) treten zuerst bei \Name{Schläfli} auf\Fn{Im Verlauf der Abhandlung: \emph{Beweis der Hermite'schen Verwandlungstafeln für die elliptischen Modularfunctionen}, Crelle's Journal Bd. 72 (1870).}. Wir haben, wie wir schon andeuteten, eine ausführliche Untersuchung dieser Gleichungen um so eher unterlassen können, als dieselben in dem bereits \Go{de-f-II-2}{p. 2} genannten Werke von Hrn. H. \Name{Weber} ausgedehnte Berücksichtigung gefunden haben.

Die Modulargleichungen der Galois'schen Hauptmoduln können wir aus naheliegendem Grunde auch als die \emph{Modulargleichungen der regulären Körper} bezeichnen und also insbesondere die \(\zeta\)-Modulargleichungen als diejenigen des Ikosaeders. Über die Existenz und Aufstellung dieser Gleichungen entwickelte Hr. \Name{Klein} zuerst in den Math. Ann. Bd. 14 (1878) die grundlegenden Sätze; der ausführlichen Durchbildung des invariantentheoretischen Ansatzes für die Modulargleichungen der regulären Körper hat sich dann in den Jahren 1884/85 auf Anregung von Klein Hr. G. \Name{Friedrich} unterzogen. Die Resultate sind in der Leipziger Dissertation desselben „\emph{Die Modulargleichungen der Galois'schen Moduln der \(2^{\text{ten}}\) bis \(5^{\text{ten}}\) Stufe}“ zusammengestellt\Fn{Vergl. auch \Name{Grunert}'s Archiv, zweite Reihe Bd. 3 (1886).}, und wir teilen aus derselben im folgenden Paragraphen insbesondere einige Modulargleichungen des Ikosaeders mit. Die bei der zweiten Stufe eintretenden Modulargleichungen waren bereits früher von \Name{Cayley}\Fn{Philosophical Transactions Bd. 164 p. 450 (1874). Wir verweisen bei dieser Gelegenheit auf die bemerkenswerten \emph{geometrischen} Untersuchungen, welche \Name{Stephen Smith} über die in Rede stehenden Modulargleichungen angestellt hat (\emph{On the Singularities of the Modular Equations and Curves}, Proc. of the London Math. Soc. vol. 9, 1878).} durch zweckmässige Zusammenfügung coordinierter Jacobi'scher \NFolio{II}{150}Modulargleichungen gewonnen (vergl. oben \Go{de-f-II-120}{p. 120}). Endlich finden wir noch für die Oktaedermodulargleichungen zu bemerken, dass dieselben infolge der Relation (3) \Go{de-f-II-110}{p. 110} durchaus mit den zur achten Stufe gehörenden Modulargleichungen von \(\varphi^2\), \(\psi^2\), \(\chi^2\) übereinstimmen müssen.

\SecHead{\SecMark{2-4-4-s9}{§ 9. Zusammenstellung einiger Modulargleichungen 5ter und 16ter Stufe. Bemerkung über Nichtcongruenzmoduln}}{§ 9.}{Zusammenstellung einiger Modulargleichungen 5\textsuperscript{ter} und 16\textsuperscript{ter} Stufe. Bemerkung über Nichtcongruenzmoduln.}
Reihenentwicklungen nach Potenzen von \(r\) für die letzthin durch \(\zeta_1\), \(\zeta_2\) bezeichneten Modulformen fünfter Stufe können wir aus der Darstellung dieser Moduln durch die zu \(n = 5\) gehörenden Teilwerte \(\sigma_{\lambda,\mu}\) entnehmen (cf. Formel (4) \Go{de-f-II-32}{p. 32}), wenn wir für die letzteren Teilwerte ihre Potenzreihen nach \(r\) heranziehen. Unter \(\eta_i(\omega_1, \omega_2)\) wird man dann zweckmässig \(\zeta_i\left(\omega_1, \frac{\omega_2}{n}\right)\) verstehen, worauf die Reihenentwicklungen für die \(\eta_i\) unmittelbar aus denen der \(\zeta_i\) gebildet werden können. Jedenfalls kann man sich auf diesem Wege einige Anfangsglieder der bezüglichen Entwicklungen für die in \Go{de-2-4-4-s6}{§ 6} zusammengestellten vollen Formensysteme der \(\eta_i\), \(\zeta_i\) verschaffen\Fn{Wir bemerken übrigens, dass im folgenden Abschnitt Potenzreihen für \(\zeta_1\), \(\zeta_2\) explicite mitgeteilt werden.}. Mit Hülfe dieser Reihenentwicklungen lassen sich dann nach der im Anfang des vorigen Paragraphen entwickelten Regel die numerischen Coefficienten bestimmen, welche im Ausdruck der linken Seite der Modulargleichung zunächst noch unbekannt sind.

Es ist hier natürlich keineswegs der Ort, Rechnungen dieser Art ausführlich zu entwickeln; möge es vielmehr genügen, wenn wir für einige niedere Transformationsgrade die fertig berechneten Gleichungen in den Bezeichnungen des \Go{de-2-4-4-s6}{§ 6} gleich mitteilen. Besonders einfach gestalten sich die Ikosaedermodulargleichungen für die Fälle der Digredienz; wir haben hier z. B.
\[\left\{\begin{aligned} n &= 2: & &\mathsf{A}_3 = 0, \\ n &= 3: & &\mathsf{B}_4 = 0, \\ n &= 7: & &\mathsf{A}_4^2 - \mathsf{A}_3\mathsf{A}_5 = 0, \\ n &= 8: & &\mathsf{B}_3^4 + \mathsf{B}_4^3 - \mathsf{B}_3\mathsf{B}_4\mathsf{B}_5 = 0, \\ n &= 13: & &\mathsf{B}_3^3\mathsf{B}_5 - \mathsf{B}_3^2\mathsf{B}_4^2 - \mathsf{B}_4\mathsf{B}_5^2 = 0. \end{aligned}\right. \tag{1}\]
Daran reihen wir in den Fällen der Cogredienz noch folgende Beispiele:
\NFolio{II}{151}\[\left\{\begin{aligned} n &= 4: & &\mathsf{B}_1^6 - \mathsf{B}_6 = 0, \\ n &= 6: & &11 \cdot 17\mathsf{A}_6^2 - 18 \cdot 49\mathsf{A}_1^2\mathsf{A}_{10} + 16 \cdot 121\mathsf{A}_1^6\mathsf{A}_6 \\ & & &\qquad - 17 \cdot 73\mathsf{A}_1^{12} = 0, \\ n &= 9: & &11 \cdot 17\mathsf{B}_6^2 + 6 \cdot 49\mathsf{B}_1^2\mathsf{B}_{10} + 11 \cdot 16 \cdot 53\mathsf{B}_1^6\mathsf{B}_6 \\ & & &\qquad - 17 \cdot 577\mathsf{B}_1^{12} = 0, \\ n &= 11: & &11 \cdot 17\mathsf{A}_6^2 - 18 \cdot 49\mathsf{A}_1^2\mathsf{A}_{10} - 8 \cdot 11 \cdot 335\mathsf{A}_1^6\mathsf{A}_6 \\ & & &\qquad - 17 \cdot 75841\mathsf{A}_1^{12} = 0. \text{ --- } \end{aligned}\right. \tag{2}\]

Um für die Jacobi'schen Modulargleichungen etwa erstlich den niedersten Falle\Sic{k182} \(n = 3\) zu erledigen, so haben wir aus dem Formensystem (10) \Go{de-f-II-144}{p. 144} solche Verbindungen herzustellen, welche in den \(v_i\) (und \(u_i\)) von vierter Dimension sind und zugleich bei Ausübung der Operation \(s\) das Zeichen wechseln. Die einzigen Verbindungen dieser Art sind \(\mathsf{B}_4\) und \(\mathsf{B}_2\mathsf{B}_2'\), und da \(\mathsf{B}_4\) jedenfalls als besonderes Glied in der linken Seite der Modulargleichung enthalten sein wird (zufolge (1) \Go{de-f-II-141}{p. 141}), so lautet der Ansatz:
\[f(v_1, v_2; u_1, u_2) = \mathsf{B}_4 + a\mathsf{B}_2\mathsf{B}_2'.\]
Die Formel (5) des vorigen Paragraphen liefert jetzt:
\[f(v_1, v_2; 1, 1) = v_1^4 - v_2^4 + av_1v_2(v_1^2 - v_2^2) = (v_1 + v_2)(v_1 - v_2)^3, \tag{3}\]
woraus sich \(a = -2\) ergiebt. Für \(n = 5\) gelangen wir in analoger Weise durch Benutzung der Sätze von \Go{de-2-4-4-s7}{§ 7} zum Ansatze:
\[f(v_1, v_2; u_1, u_2) = \mathsf{A}_2'^3 + a\mathsf{A}_2\mathsf{A}_4 + b\mathsf{A}_2^2\mathsf{A}_2',\]
woraus wir durch Benutzung der Identität (5) \Go{de-f-II-147}{p. 147} mühelos \(a = -4\), \(b = 8\) bestimmen. In entsprechender Weise verfahre man auch in den nächstfolgenden Fällen. Wir stellen etwa die fertigen Formeln für \(n = 3, 5, 7\) hier zusammen:
\[\left\{\begin{aligned} &n = 3:\quad \mathsf{B}_4 - 2\mathsf{B}_2\mathsf{B}_2' = 0, \\ &n = 5:\quad \mathsf{A}_2'^3 - 4\mathsf{A}_2\mathsf{A}_4 + 8\mathsf{A}_2^2\mathsf{A}_2' = 0, \\ &n = 7:\quad \mathsf{B}_8 - 2\mathsf{B}_2(\mathsf{B}_2^3 + 8\mathsf{B}_2^2\mathsf{B}_1^2 + 10\mathsf{B}_2\mathsf{B}_1^4 + 4\mathsf{B}_1^6) = 0, \end{aligned}\right. \tag{4}\]
oder in ausführlicher Gestalt, und zwar nicht homogen:
\[\left\{\begin{aligned} &n = 3:\quad v^4 - u^4 - 2vu(v^2u^2 - 1) = 0, \\ &n = 5:\quad (v^2 - u^2)^3 - 4vu(v^4u^4 - 1) + 8v^2u^2(v^2 - u^2) = 0, \\ &n = 7:\quad v^8 + u^8 - 2v^4u^4 - 16v^3u^3(vu - 1)^2 - 20v^2u^2(vu - 1)^4 \\ &\qquad\qquad - 8vu(vu - 1)^6 = 0. \end{aligned}\right. \tag{5}\]
Die für \(n = 3\) und \(n = 5\) mitgeteilten Formeln gehen in die sonst bekannten Gestalten dieser Modulargleichungen erst durch Zeichenwechsel des \(u\) über. Dies muss aber auch so sein; denn man hat \NFolio{II}{152}sonst immer die transformierten \(u = v_s\), wie wir sie in der ersten Reihe (2) \Go{de-f-II-146}{p. 146} definierten, ohne weiteres auch in den Fällen \(n = 8h \pm 3\) gebraucht. Es würde das für uns, wie man leicht berechnen wird, darauf hinauskommen, dass wir den Fällen \(n = 8h \pm 3\) das Transformations-Schema \(\begin{pmatrix} n, & 8 \\ 8, & 1 \end{pmatrix}\) zu Grunde legen.~---

Wir knüpfen hieran noch eine ergänzende Bemerkung betreffs unserer früheren Behauptung über die Transformation von Nichtcongruenzmoduln. Der Transformation dritter Ordnung der Function zweiter Stufe \(\varphi^8\) gehört eine Modulargleichung vierten Grades zu, die wir uns durch eine vierblättrige Riemann'sche Fläche versinnlichen. Zur Trägerin der complexen Werte \(\varphi^8\) wählen wir wieder eine Kugel, deren Pole die Punkte \(0, \infty\) tragen, während sich auf dem Aequator die Werte vom absoluten Betrage 1 vorfinden. Die fragliche Riemann'sche Fläche ist bei \(\varphi^8 = 0, 1, \infty\) derart verzweigt, dass stets ein Blatt isoliert verläuft, während die drei anderen cyclisch zusammenhängen. Für diese Fläche aber ist \(\varphi^8\) und \(\varphi'^8\) ein volles Functionensystem. Jetzt bilde man unsere Fläche auf die Kugel der complexen Werte von \(\varphi^4 = \sqrt{\varphi^8}\) ab; es wird über jener Kugel eine ganz ähnliche Fläche \(F_4\) entspringen, die nur einen Verzweigungspunkt beschriebener Art mehr aufweist, nämlich bei \(\varphi^4 = -1\). Für diese Fläche ist \(\varphi^4\), \(\varphi'^8\) ein volles Functionssystem, verbunden durch eine irreducibele Relation, in der \(\varphi'^8\) auf den vierten, \(\varphi^4\) aber auf den achten Grad steigt. Auf der neuen \(F_4\) ist \(\varphi'^4 = \sqrt{\varphi'^8}\) jedenfalls unverzweigt, ob aber auch eindeutig, ist die Frage. Ist letzteres der Fall, so wird die eben gemeinte Relation im Bereiche \(\varphi^4\), \(\varphi'^4\) reducibel, und nun wissen wir aus dem Congruenzcharakter der Function \(\varphi^4\), dass die Reducibilität in der That eintritt. Den gekennzeichneten Schritt können wir nun noch zweimal in völlig analoger Weise mit demselben Erfolge wiederholen, um derart zur ersten Gleichung (5) zu gelangen. Wollen wir nun aber weiter \(u = x^2\), \(v = y^2\) setzen, \emph{so muss die entspringende Relation:}
\[y^8 - 2y^6x^6 + 2y^2x^2 - x^8 = 0 \tag{6}\]
\emph{im Bereiche \(x\), \(y\) irreducibel sein, wenn anders unsere Behauptung gegründet ist, dass für Nichtcongruenzmoduln Modulargleichungen allgemein nicht existieren.} Die Irreducibilität von (6) lässt sich nun aber wirklich leicht aufweisen, wie wir im folgenden zeigen:

Jedenfalls ist nämlich die linke Seite von (6) irreducibel im Rationalitätsbereiche \(y^2\), \(x\), und also auch in \(y\), \(x^2\). Man kann sich dies etwa functionentheoretisch deutlich machen, indem man davon ausgeht, \NFolio{II}{153}dass z. B. bei der Substitution \(S^{16}\) die Function \(\sqrt{v}(\omega) = \sqrt{u}(3\omega)\) bei unverändertem \(u(\omega)\) das Zeichen wechselt, und dass sich also bei gegebenem \(u\) \emph{acht} zugehörige Werte von \(\sqrt{v}\) durch Monodromie des \(u\) erreichen lassen. Sollte unsere Gleichung also im Bereiche \(x\), \(y\) in zwei Factoren zerfallen, so muss der einzelne derselben ungerade Potenzen sowohl von \(y\), wie \(x\) aufweisen. Daraufhin schreiben wir den ersten Factor in der Gestalt:
\[f = y - \frac{ax + b}{cx + d}, \tag{7}\]
wo \(a\), \(b\), \(c\), \(d\) ganze Functionen von \(x\) und \(y\) sind, die nur noch gerade Potenzen dieser Grössen enthalten. Da aber im Product beider Factoren \(y\) nur noch in gerader Potenz enthalten ist, so wird der zweite Factor aus (7) einfach durch Zeichenwechsel des zweiten Gliedes entspringen. Der Ausdruck der linken Seite von (6) würde damit:
\[c^2x^2y^2 + d^2y^2 - a^2x^2 - b^2 + 2cdxy^2 - 2abx, \tag{8}\]
und da ungerade Potenzen von \(x\) doch nicht mehr auftreten dürfen, so trifft einer der folgenden vier Fälle zu:
\[\begin{aligned} &\text{1) } a = c = 0, & &\text{3) } b = c = 0, \\ &\text{2) } a = d = 0, & &\text{4) } b = d = 0. \end{aligned}\]
Der erste und letzte Fall sind hier sofort auszuschalten; träfe einer von ihnen zu, so würde \(f\) nur noch gerade Potenzen von \(x\) enthalten. Auch \(b = c = 0\) kann nicht zutreffen; hier würde nämlich (8) in \((d^2y^2 - a^2x^2)\) übergehen, und das Glied \(y^8\) müsste von \(d^2y^2\) geliefert werden, entgegen dem Umstande, dass \(y\) in \(d\) doch nur in zweiter Potenz enthalten sein kann. Es bleibt der Fall (2), der die Identität mit sich bringt:
\[y^8 - x^8 - 2y^6x^6 + 2y^2x^2 = b^2 - c^2x^2y^2.\]
Da in \(c\) die \(x\), \(y\) nur auf den zweiten Grad steigen, so setze man \(c = \alpha x^2y^2 + \beta x^2 + \gamma y^2 + \delta\), und es müsste hierauf
\[(\alpha x^2y^2 + \beta x^2 + \gamma y^2 + \delta)^2 x^2y^2 + y^8 - x^8 - 2y^6x^6 + 2y^2x^2\]
mit dem Quadrat einer ganzen Function von \(x^2\), \(y^2\) identisch werden. Man berechnet leicht ins einzelne, dass dies durch keine Wahl der numerischen Grössen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) erreichbar ist. Die linke Seite von (6) ist demnach thatsächlich irreducibel.

\NFolio{II}{154}\SecHead{\SecMark{2-4-4-s10}{§ 10. Von den irrationalen Gestalten der Jacobi'schen Modulargleichungen, den Modularcorrespondenzen und den Relationen zwischen transformierten ϑ-Nullwerten}}{§ 10.}{Von den irrationalen Gestalten der Jacobi'schen Modulargleichungen, den Modularcorrespondenzen und den Relationen zwischen transformierten \(\vartheta\)-Nullwerten.}
Es ist eine seit lange bekannte Thatsache, dass die Jacobi'schen Modulargleichungen für einige Transformationsgrade eine überraschend einfache Gleichungsform annehmen, wenn man in deren Ausdruck neben den Wurzeln aus dem Legendre'schen Integralmodul immer auch noch die Wurzeln aus dem complementären Modul \(k'^2 = 1 - k^2\) zulässt. Wir wollen diese „irrationalen Gestalten der Modulargleichung“ für die Transformationsgrade 3 und 7 wirklich ableiten, wo wir zu besonders einfachen Formeln geführt werden; wir verstehen hierbei unter \(l^2\) und \(l'^2\) die entsprechenden transformierten Moduln.

Bei dem Transformationsgrade \(n = 3\) ist es nicht direct die Jacobi'sche Modulargleichung (5) \Go{de-2-4-4-s9}{§ 9}, welche man in die irrationale Gestalt umsetzt, sondern vielmehr die entsprechende Modulargleichung achter Stufe. Nach früheren Regeln werden wir diese gewinnen, wenn wir in der ersten Gleichung (5) \Go{de-f-II-151}{p. 151} bei unverändertem \(v\) das Vorzeichen von \(u\) wechseln und die so entspringende Gleichung mit der ursprünglichen multiplicieren. Es folgt solcherweise:
\[(v^4 - u^4)^2 = 4v^2u^2(v^2u^2 - 1)^2,\]
was man sofort in die Gestalt umsetzt:
\[(1 - u^8)(1 - v^8) = (1 - u^2v^2)^4.\]
Setzt man hier \(u^8 = k^2\), \(1 - u^8 = k'^2\), \(v^8 = l^2\), \(1 - v^8 = l'^2\), so kommt:
\[k'^2l'^2 = (1 - \sqrt{k}\sqrt{l})^4\]
und durch Ausziehen der vierten Wurzel endlich die gewünschte Gleichung:
\[\sqrt{k}\sqrt{l} + \sqrt{k'}\sqrt{l'} = 1.\FnM \tag{1}\]\FnT{Diese Entwicklung ist von \Name{Jacobi} in Art. 30 der Fundamenta nova gegeben worden; Gleichung (1) ist übrigens bereits \Name{Legendre} bekannt gewesen und führt nach ihm den Namen der Legendre'schen Modulargleichung.}

Für die Transformation siebenten Grades bleiben wir direct bei der dritten Gleichung (5) \Go{de-f-II-151}{p. 151}, die wir explicite
\[v^8 + u^8 - 8v^7u^7 + 28v^6u^6 - 56v^5u^5 + 70v^4u^4 - 56v^3u^3 + 28v^2u^2 - 8vu = 0 \tag{2}\]
schreiben. Man sieht, dass sich (2) sofort in die einfache Gestalt:
\[(1 - u^8)(1 - v^8) = (1 - uv)^8\] \NFolio{II}{155}zusammenziehen lässt, welche nach Ausziehen der achten Wurzel und Einführung der \(k\), \(k'\), \(l\), \(l'\) die beabsichtigte Relation ergiebt:
\[\sqrt[4]{k}\sqrt[4]{l} + \sqrt[4]{k'}\sqrt[4]{l'} = 1.\FnM\text{\Sic{k183}} \tag{3}\]\FnT{Diese Gleichung ist von \Name{Gützlaff} entwickelt in der Abhandlung: \emph{Aequatio modularis pro transformatione functionum ellipticarum septimi ordinis}, Crelle's Journal, Bd. 12 (1832).}

Indem wir hier unterlassen, auch noch für \(n = 5\) eine entsprechende Relation zu entwickeln (die übrigens etwas weniger einfach ausfallen würde\Fn{Cf. \emph{Fundamenta nova} Artikel 30.}), wollen wir vielmehr die interessanten Aufschlüsse andeuten, welche unsere in Bd. I entwickelte Theorie vom Wesen dieser merkwürdigen Relationen an die Hand giebt. Wir sagen gleich ganz allgemein so: Es sei \(\Gamma_\mu\) eine Congruenzgruppe \(m^{\text{ter}}\) Stufe und \(z\), \(J\) ein volles Modulsystem derselben; es sei ferner der Transformationsgrad \(n\) relativ prim zu \(m\), und \(\Gamma_\mu\) werde, modulo \(m\) genommen, durch \(\omega' = n\omega\) in sich selbst transformiert. Dann lehren die Principien des vorigen Kapitels, dass \(z' = z(n\omega)\) einer irreducibelen Gleichung \(\psi^{\text{ten}}\) Grades genügt, deren Coefficienten rational in \(z\) und \(J\) sind. Man denke sich nun das Polygon \(F_\mu\) zu einer im Raume geschlossenen Fläche \(F_\mu\) umgestaltet; auf dieser werden dann dem einzelnen Punkte immer \(\psi\) Werte \(z'\) zugewiesen sein, und es sind das ersichtlich die Werte \(z(R_i(\omega))\), wo die \(R_i\) ein zum Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) gehörendes Repräsentantensystem durchlaufen. Jetzt liegt aller Nachdruck darauf, dass wir jedem dieser \(\psi\) Zahlwerte \(z(R_i(\omega))\) jeweils auch noch den zugehörigen Wert \(J(R_i(\omega))\) hinzugesellen können. Solcherweise entspringen als dem ursprünglichen Wertsystem \(z\), \(J\) zugewiesen \(\psi\) Wertsysteme \(z'\), \(J'\), und durch diese letzteren kann man offenbar \(\psi\) Punkte der Fläche \(F_\mu\) als definiert ansehen. \emph{Der Transformation \(n^{\text{ter}}\) Ordnung von bestimmtem Schema entspricht in diesem Sinne eine gewisse Punktcorrespondenz}\Fn{Diese zuerst in der Geometrie gebrauchte Benennung (man sehe die gleich folgende Entwicklung) rührt von \Name{Chasles} her.} \emph{auf der Riemann'schen Fläche \(F_\mu\), bei welcher jedem Punkte der \(F_\mu\) bestimmte \(\psi\) Punkte derselben zugewiesen sind, eine Correspondenz, die als solche natürlich vom gerade gewählten Modulsystem \(z\), \(J\) unabhängig ist}\Fn{In der That lässt sich das nämliche Resultat aufs leichteste mit Hülfe der Sätze des vorigen Kapitels unter directem Gebrauch der Repräsentanten \(R_i(\omega)\) und der Fundamentalpolygone der \(\omega\)-Halbebene zur Ableitung bringen, ohne dass dabei irgend wie von bestimmt gewählten zum Polygon gehörigen Modulfunctionen die Rede wäre. Auf die hiermit gemeinte Auffassung werden wir weiter unten (im letzten Abschnitt) noch ausführlicher zurückkommen.}.

\NFolio{II}{156}Die so gewonnene Auffassung der Transformation ist ganz unabhängig davon, ob das Geschlecht der Fläche \(F_\mu\) \(p = 0\) oder \(p > 0\) ist. Trifft ersteres zu, so sei \(z\) ein zugehöriger Hauptmodul; wir werden in diesem Falle die fragliche Correspondenz durch eine algebraische Gleichung \(f(z', z) = 0\) in Bezug auf \(z'\) vom Grade \(\psi\) ausdrücken, welche offenbar die zugehörige Modulargleichung ist. Ist aber \(p > 0\), so kann eine einzelne Grösse \(z\) zum Ausdruck der Correspondenz nicht mehr hinreichen; da würde die Relation \(f(z', z) = 0\), wie wir wissen den \(\psi^{\text{ten}}\) Grad überschreiten. \emph{Vielmehr werden wir hier die Moduln \(z_0,\penalty300  z_1,\penalty300  \ldots,\penalty300  z_{\nu-1}\) eines vollen Systems immer zugleich der einzelnen Transformation \(n^{\text{ter}}\) Ordnung unterwerfen müssen; wie wir aber diese Moduln \(z\) übrigens wählen, ist durchaus gleichgültig.} Wenn wir jetzt vermöge der \(z\) die Fläche \(F_\mu\) nach den in I \Go{de-f-I-557}{p. 557} u. f. auseinandergesetzten Anschauungsweisen auf eine Curve \(C\) des Raumes \(R_\nu\) von \(\nu\) Dimensionen abbilden, so werden wir den vorhin ausgesprochenen Grundsatz auch folgendermassen formulieren können: \emph{Auf der Curve \(C\) des Geschlechtes \(p\) begründet die Transformation \(n^{\text{ter}}\) Ordnung von bestimmtem Schema eine gewisse, übrigens algebraische, Correspondenz, bei der jedem Punkte der \(C\) bestimmte \(\psi\) weitere Punkte derselben zugeordnet sind.} Diese Correspondenz, die wir hinfort als eine \emph{Modularcorrespondenz} bezeichnen wollen, wird durch die algebraischen Relationen zwischen den ursprünglichen und transformierten Moduln \(z_0,\penalty300  z_1,\penalty300  \ldots,\penalty300  z_{\nu-1}\) zum Ausdruck gebracht.

So hat sich, indem wir der Transformation der Hauptmoduln diejenige der Modulsysteme anreihen, die Lehre von den Modulargleichungen als erstes Glied in \emph{der allgemeinen Theorie der Modularcorrespondenzen} erwiesen, welch' letztere in allen wesentlichen Punkten die Einfachheit der Modulargleichungen teilen, in Anbetracht des Grades \(\psi\), der Vertauschbarkeit der Argumente und der Galois'schen Gruppe\Fn{Diese zu den Modularcorrespondenzen führende Gedankenentwicklung wurde von Hrn. \Name{Klein} zum ersten Male in der zu Anfang des Kapitels genannten Arbeit skizziert; auf die hierher gehörigen Arbeiten der Herren \Name{Hurwitz} und E. \Name{Fiedler} kommen wir unten ausführlich zurück.}. An die ausführliche Betrachtung der Modularcorrespondenzen wollen wir mit allen Mitteln der modernen Functionentheorie herantreten; um dieselben aber herbeizuschaffen, müssen wir diese Untersuchung bis in den übernächsten Abschnitt verschieben. Hier nur noch die Deutung, welche die Gleichungen (1) und (3) mit Hülfe der jetzt gewonnenen Gesichtspunkte erlangen.

Die beiden Modulfunctionen \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1 - \lambda}\) oder, wie wir hier zweckmässiger sagen, \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\) bilden das volle Modulsystem einer zur \NFolio{II}{157}16\textsuperscript{ten} Stufe gehörenden ausgezeichneten \(\Gamma_{384}\), welche man in Bd. I \Go{de-f-I-679}{p. 679} (oben) definiert findet. Das Polygon derselben wird vermöge dieses Modulsystems eindeutig auf die Curve achter Ordnung:
\[(\sqrt[4]{k})^8 + (\sqrt[4]{k'})^8 = 1 \tag{4}\]
bezogen, welche wir unter Aufnahme der homogenen Coordinaten
\[x_1 : x_2 : x_3 = \sqrt[4]{k} : \sqrt[4]{k'} : 1 \tag{5}\]
in der homogenen Gleichungsform anschreiben:
\[x_1^8 + x_2^8 - x_3^8 = 0. \tag{6}\]
Ist nun der Transformationsgrad \(n\) eine beliebige ungerade Zahl, so wird ganz offenbar die \(\Gamma_{384}\), modulo 16 reduciert, durch \(\omega' = n\omega\) in sich transformiert, so dass z. B. für \(n = 7\) auf der durch (6) dargestellten \(C_8\) eine algebraische Correspondenz entspringt, die jedem Punkte der \(C_8\) acht weitere Punkte zuweist. Hier werden wir nun die Gleichung (3) dahin interpretieren, \emph{dass die in Rede stehende Correspondenz in einfachster Weise durch gerade Linien zum Ausschnitt gebracht wird.} Führen wir nämlich der Gleichung (5) entsprechend für die transformierten Moduln die Bezeichnung ein:
\[y_1 : y_2 : y_3 = \sqrt[4]{l} : \sqrt[4]{l'} : 1,\]
so schreibt sich Gleichung (3) in die neue Gestalt um:
\[y_1x_1 + y_2x_2 - y_3x_3 = 0. \tag{7}\]
Jedem festen Punkte \((x_1, x_2, x_3)\) der \(C_8\) entsprechen solcherweise bei unserer Correspondenz diejenigen acht weiteren Punkte, welche durch die Gerade (7) ausgeschnitten werden; natürlich sind dabei die \(y_i\) als die laufenden Coordinaten der \(C_8\) anzusehen. In ganz analoger Weise wird man die Interpretation der Legendre'schen Modulargleichung (1) an die ausgezeichnete \(\Gamma_{96}\) der achten Stufe resp. an die zugehörige Curve vierter Ordnung anknüpfen.

Gehen wir beiläufig durch Adjunction von \(\sqrt[3]{kk'}\) zu den Stufen 12 bez. 24 und 48, so sind z. B. auch die folgenden Relationen:
\[\left\{\begin{aligned} kl + k'l' &+ 2 & &\sqrt[3]{klk'l'} = 1, \\ \sqrt{kl} + \sqrt{k'l'} &+ 2 & &\sqrt[6]{klk'l'} = 1, \\ \sqrt[4]{kl} + \sqrt[4]{k'l'} &+ \sqrt{2} & &\sqrt[12]{klk'l'} = 1, \end{aligned}\right.\text{\Sic{k184}\Sic{k185}\Sic{k186}} \tag{8}\]
die der Reihe nach den Transformationsgraden \(n = 5, 11, 23\) entsprechen, auf Grund der skizzierten Theorie der Modularcorrespondenzen unmittelbar verständlich; es handelt sich dabei um Correspondenzen 6\textsuperscript{ten}, 12\textsuperscript{ten} und 24\textsuperscript{ten} Grades auf den zugehörigen Raumcurven. Wir \NFolio{II}{158}kommen, wie schon gesagt, auf diese Gegenstände im letzten Abschnitt noch ausführlich zurück, wo wir dann auch die näheren litterarischen Angaben über die Gleichungen (8) zu machen haben.

Die hiermit gekennzeichnete functionentheoretische Auffassung der irrationalen Modulargleichungen ist, wie wir bemerkten, durchaus neueren Datums; die früheren Untersuchungen anderer Mathematiker zielten mehr auf directe Herstellung einzelner für besondere Fälle geltender eleganter Formeln ab. Dies ist beispielsweise die Tendenz, welche die Dissertation von Hrn. \emph{Schröter}\Fn{\emph{De aequationibus modularibus}, Regiomonti 1854; vergl. auch die Mitteilung in Bd. V der Acta Mathematica, p. 208 (1884).} beherrscht. Was die dort verwandte Methode angeht, so bemerke man, dass die soeben mitgeteilten irrationalen Modulargleichungen vermöge der auf \Go{de-f-II-30}{p. 30} angegebenen Formeln (5) in Relationen zwischen den ursprünglichen und transformierten \(\vartheta\)-Nullwerten \(\vartheta_0\), \(\vartheta_2\), \(\vartheta_3\) übergehen. Das Problem war also, entsprechende Relationen zwischen \(\vartheta\)-Teilwerten für die einzelnen Transformationsgrade direct herzustellen, und die Operationsbasis lieferten hierfür die Reihen- und Productentwicklungen der \(\vartheta\).

Die Betrachtung derartiger \(\vartheta\)-Relationen gewann dadurch ein historisches Interesse, dass man im \Name{Gauss}'schen Nachlass hierher gehörige Entwicklungen vorfand\Fn{Man sehe die Abhandlungen „\emph{Zur Theorie der neuen Transcendenten}“ im dritten Bande der gesammelten Werke p. 465.}. Gauss' „neue Transcendenten“ \(P(x)\), \(Q(x)\), \(R(x)\) sind geradezu mit den Nullwerten \(\vartheta_0\), \(\vartheta_2\), \(\vartheta_3\) identisch, und die Gauss'schen Entwicklungen ergeben bei dieser Sachlage \(\vartheta\)-Relationen für die Transformationsgrade 3 und 5. Untersuchungen über derartige Relationen für \(n = 3, 5, 7 \ldots\) sind sehr zahlreich angestellt worden und setzen sich bis in die neueste Zeit fort\Fn{Wir machen etwa die folgenden Abhandlungen namhaft: \Name{Schering}, \emph{Mitteilungen über den dritten Band von} \Name{Gauss}' \emph{Werken} (Math. Ann. Bd. 1, 1868); \Name{Göring}, \emph{Untersuchung über die Teilwerte der Jacobi'schen Thetafunctionen und die im Gauss'schen Nachlasse mitgeteilten Beziehungen derselben} (Math. Ann. Bd. 7, 1874); \Name{Herstowski}, \emph{Zur Theorie der Jacobi'schen Thetafunctionen} (Math. Ann., Bd. 11, 1876); \Name{Krause}, \emph{Sur la transformation des fonctions elliptiques} (Acta Math. Bd. 3, 1883); F. \Name{Müller}, \emph{Zur Transformation der \(\vartheta\)-Functionen} (Grunert's Archiv, 2\textsuperscript{te} Reihe Bd. 1, 1884); \Name{Rohde}, \emph{Zur Transformation der \(\vartheta\)-Functionen} (ebenda Bd. 3, 1885); \Name{Russel\Sic{k409}}, \emph{On \(kl - k'l'\) modular equations}, (Lond. Math. Soc. Proc. Bd. 19, 1888).}. Man hat sich dabei im allgemeinen keineswegs nur auf eine einzelne Relation für jeden Transformationsgrad beschränkt, welche geeignet wäre, die betreffende Jacobi'sche Modulargleichung zu ersetzen. Vielmehr ergaben die Methoden zumeist gleich eine grosse Menge verschiedener \NFolio{II}{159}Relationen, von denen man die eleganteren fertig berechnete, ohne indessen des genaueren die zwischen ihnen bestehenden algebraischen Beziehungen zu verfolgen. Wie diese Beziehungen aus der Theorie der Modulfunctionen entspringen, und wie daraufhin die Gesamtheit der beim einzelnen Transformationsgrad eintretenden \(\vartheta\)-Relationen auf Grund einheitlicher algebraischer Principien leicht überblickt werden kann, ist vom \Sp{Herausgeber} gelegentlich erörtert und für die Transformationsgrade \(n = 3, 5\) vollständig durchgeführt worden\Fn{Vgl. die Leipziger Dissertation: \emph{Über Systeme elliptischer Modulfunctionen} (Braunschweig, 1886) sowie die Abhandlung: \emph{Die Congruenzgruppen der sechsten Stufe} (Math. Ann. Bd. 28\Sic{k187}, 1886).}.

\clearpage
\UnitStart{2-4-5}{3}{IV, 5. Anwendung der Modulargleichungen erster Stufe auf die Theorie der ganzzahligen binären quadratischen Formen}{4}
\NFolio{II}{160}\ChapNo{Fünftes Kapitel.}\ChapTitle{Anwendung der Modulargleichungen erster Stufe auf die Theorie der ganzzahligen binären quadratischen Formen.}
Im Abschnitt II Kap. 3 (Bd. I \Go{de-f-I-243}{p. 243} u. f.) ist die Anwendung auseinandergesetzt, welche die Modulteilung der \(\omega\)-Halbebene auf die Lehre von den ganzzahligen binären quadratischen Formen der elementaren Zahlentheorie zulässt. Vermöge zweckmässiger geometrischer Repräsentation der Formen gelang es, die Aequivalenz und Reduction der Formen mit den rein anschaulichen Mitteln der Modulteilung zur Darstellung zu bringen, und zugleich wurde die Endlichkeit der Classenanzahl bei gegebener positiver wie negativer Determinante \(D\) durch ein paar hinzukommende arithmetische Schlüsse festgestellt. Man weiss, dass die Bestimmung dieser Classenanzahl bei gegebener Determinante \(D\) den Hauptgegenstand in der eingehenderen Theorie jener quadratischen Formen ausmacht; und hier ist es nun, wo uns die in den voraufgehenden Kapiteln entworfene Transformationstheorie und insbesondere die Theorie der Modulargleichungen eine Reihe schöner Anwendungen zu Gebote stellt. Die Arbeiten von \Name{Kronecker} und \Name{Stephen Smith}, an die wir dabei anzuknüpfen haben (die genaueren Citate folgen weiterhin im Text) gehen von den Modulargleichungen zweiter Stufe, bez. den Jacobi'schen Modulargleichungen aus. Wollen wir indes die allgemein verbreitete Gestalt der Theorie der quadratischen Formen benutzen und so der Überlegung die ganze bei ihr erreichbare Einfachheit und Übersichtlichkeit erteilen, so müssen wir zunächst die Transformation \emph{erster} Stufe und also die Modulargleichungen \emph{erster} Stufe zu Grunde legen; und in der That finden wir hier einen neuen Beleg für die Richtigkeit der überall von uns festgehaltenen Anschauungsweise, dass man die erste Stufe \emph{vor} den übrigen in Betracht ziehen soll. Selbstverständlich ist hiermit gemeint, dass die höheren Stufen späterhin in entsprechender Weise untersucht werden sollen, wie dies im folgenden Kapitel und in dem sechsten weiter unten folgenden Abschnitt noch geschehen wird. --- Über die sich \NFolio{II}{161}unmittelbar an die Auseinandersetzungen des gegenwärtigen Kapitels anschliessende Theorie der complexen Multiplication der elliptischen Functionen können wir leider nur einen kurzen Bericht anfügen und müssen im übrigen auf die sonstigen Bearbeitungen dieses Gegenstandes verweisen.

\SecHead{\SecMark{2-4-5-s1}{§ 1. Ergänzende Sätze über die binären quadratischen Formen und ihre geometrische Repräsentation}}{§ 1.}{Ergänzende Sätze über die binären quadratischen Formen und ihre geometrische Repräsentation.}
Bevor wir zum eigentlichen Gegenstande unserer neuen Untersuchung übergehen, müssen wir vorab eine Reihe von allgemeinen Sätzen über die ganzzahligen binären quadratischen Formen zusammenstellen, welche die in Bd. I l. c. entworfene Theorie dieser Formen in verschiedenen Punkten ergänzen.

Eine vorliegende Form \((a, b, c)\) geht durch die ganzzahlige Substitution \(x' = -x\), \(y' = y\) der Determinante \(-1\) in \((a, -b, c)\) über. Hat sie die negative Determinante \(D = -\Delta\), so geht dabei der repräsentierende Punkt \(\frac{b + i\sqrt{\Delta}}{a}\) der neuen Form aus dem der ursprünglichen, \(\frac{-b + i\sqrt{\Delta}}{a}\), durch Ausübung der Modulsubstitution \emph{zweiter} Art \(A\) hervor. Das Gleiche gilt im Falle einer positiven Determinante \(D\) von den beiden repräsentierenden Halbkreisen der fraglichen Formen:
\[a(x^2 + y^2) \pm 2bx + c = 0.\]
Nun ist jede mit \((a, b, c)\) im Sinne des zahlentheoretischen Sprachgebrauchs „uneigentlich“ äquivalente Form mit \((a, -b, c)\) eigentlich äquivalent, und also folgt ohne weiteres der Satz: \emph{Sind zwei Formen \((a, b, c)\), \((a', b', c')\) uneigentlich äquivalent, so gehen die repräsentierenden Punkte bez. Halbkreise durch Modulsubstitutionen zweiter Art auseinander hervor, und umgekehrt}\Fn{Man vergl. die vorläufige Mitteilung unter dem Texte von I \Go{de-f-I-249}{p. 249}.}.

Vor allem mögen nun hier unter Berücksichtigung der uneigentlichen Äquivalenz und also der Substitutionen zweiter Art die Sätze über die Transformationen der einzelnen Form in sich eine umfassende Zusammenstellung finden, und zwar erstlich für \emph{negative} Determinanten. Wir nehmen bei \(D < 0\) übrigens die Formen sogleich in der Gestalt \((P, Q, R)\) d. i. \(Px^2 + Qxy + Ry^2\) an, die wir in I \Go{de-f-I-250}{p. 250} unter dem Texte einführten. Als Determinante haben wir dann
\[D = -\Delta = Q^2 - 4PR, \tag{1}\] \NFolio{II}{162}und der repräsentierende Punkt wird:
\[\omega = \frac{-Q + i\sqrt{\Delta}}{2P}. \tag{2}\]
Es liegt dieser Formel offenbar die Annahme zu Grunde, dass wir hier nur mit positiven Formen \((P, Q, R)\) arbeiten wollen, da anderenfalls der in (2) gegebene Punkt \(\omega\) der negativen Halbebene angehören würde.

Liegt der repräsentierende Punkt (2) im Innern seines Elementardreiecks, so wissen wir, dass \((P, Q, R)\) \emph{nur} durch die Identität in sich übergeführt wird.

Die nächste Besonderheit, welche nunmehr eintreten kann, ist diejenige, dass der Punkt (2) auf einem Symmetriekreise, jedoch nicht gerade in einer Ecke der Modulteilung liegt. Alsdann geht \((P, Q, R)\) ausser durch 1 noch durch die zu jenem Symmetriekreise gehörende Spiegelung, insgesamt also durch die Operationen einer in der erweiterten \(\overline{\Gamma}\) enthaltenen \(\overline{G}_2\) in sich über und ist also sich selbst zugleich eigentlich und uneigentlich äquivalent. Trifft dies zu, so können wir sofort zu \((P, Q, R)\) äquivalente Formen in unendlicher Zahl angeben, deren repräsentierende Punkte auf den verticalen Geraden der Modulteilung liegen. Formen \((P, Q, R)\) der letzteren Art sind durch die Eigenschaft charakterisiert, dass ihr mittlerer Coefficient \(Q\) durch den ersten \(P\) teilbar ist. Das sind aber die ambigen Formen\Fn{Cf. \Name{Dirichlet-Dedekind}, \emph{Zahlentheorie} p. 138.}, und wir formulieren sofort den Satz: \emph{Ist eine Form sich selbst uneigentlich äquivalent, so gehört sie einer ambigen Formclasse an.} Wir könnten drei Arten von ambigen Formclassen unterscheiden, je nach der Seite des schraffierten Ausgangsdreiecks, auf der der repräsentierende Punkt gelegen ist; die reducierten Formen dieser drei Arten von Formclassen haben bez. die Gestalt \((P, 0, R)\), \((P, Q, P)\) und \((P, P, R)\).

Der Fall, dass der repräsentierende Punkt (2) einer vorgelegten Form in einer mit \(\omega = i\) oder \(\varrho\) äquivalenten Ecke der Modulteilung gelegen ist, wurde bereits I \Go{de-f-I-247}{p. 247} ausführlich betrachtet. Wir können hinzusetzen, dass die hierher gehörenden Formen stets ambig sind und als reducierte Formen die Gestalt \((P, 0, P)\) bez. \((P, P, P)\) haben. Die gesamten Substitutionen, welche eine Form \((P, Q, R)\) fraglicher Art in sich überführen, bilden eine \(\overline{G}_4\) bez. eine \(\overline{G}_6\).

Sei jetzt \((a, b, c)\) in der gewohnten Bezeichnung für eine Form der \emph{positiven} Determinante \(D\) gebraucht, so wissen wir zuvörderst, dass zu dieser Form eine cyclische Gruppe \(G_\infty\) von hyperbolischen \NFolio{II}{163}Substitutionen gehört, welche \((a, b, c)\) in sich transformieren; die erzeugende Substitution dieser \(G_\infty\) war
\[v = \begin{pmatrix} \frac{T - bU}{\sigma}, & -\frac{cU}{\sigma} \\ \frac{aU}{\sigma}, & \frac{T + bU}{\sigma} \end{pmatrix}, \tag{3}\]
wo \(T\), \(U\) die kleinste positive Lösung der Pell'schen Gleichung \(t^2 - Du^2 = \sigma^2\) darstellte und \(\sigma\) der Teiler der Form \((a, b, c)\) war.

Als Specialfall betrachten wir zunächst wieder den, dass \((a, b, c)\) sich selbst uneigentlich äquivalent ist. Es muss alsdann der repräsentierende Halbkreis von \((a, b, c)\) durch die betreffende Modulsubstitution zweiter Art in sich übergeführt werden. Hierbei aber ist sogleich noch eine wichtige Bemerkung einzuschalten: Sind \((a, b, c)\) und \((a', b', c')\) äquivalent, so geht durch die betreffende Modulsubstitution erster Art die erste Wurzel von \(a\omega^2 + 2b\omega + c = 0\) wieder in die \emph{erste} von \(a'\omega^2 + 2b'\omega + c' = 0\) über (cf. I \Go{de-f-I-251}{p. 251}); gehen wir aber durch die Substitution \(\omega' = -\omega\) von \((a, b, c)\) zur uneigentlich äquivalenten Form \((a, -b, c)\), so wird aus der ersten Wurzel der einen Form die zweite der andern. Nun wollten wir die Operation \(\omega' = -\omega\) (um in der positiven \(\omega\)-Halbebene zu bleiben) durch die Modulsubstitution \(A\) ersetzen. Da ist denn also (was geometrisch sofort evident ist) der Pfeil, mit dem wir in I \Go{de-f-I-251}{p. 251} den Halbkreis von \((a, b, c)\) ausgestattet dachten, bei Ausübung von \(A\) gerade umzukehren, damit er die richtige Lage des zu \((a, -b, c)\) gehörenden Pfeiles auf dem zugehörigen Halbkreise angiebt. Das ist natürlich, wie man sofort bemerken wird, eine allgemeine Regel für uneigentlich äquivalente Formen (da doch bei eigentlicher Äquivalenz die erste Wurzel der einen Form immer wieder die erste der anderen Form ergiebt, und somit Umkehrung des Pfeiles hier nicht eintritt). Wenn wir also jetzt zur obigen Form \((a, b, c)\) zurückkehren, die durch \(\overline{V}\) in sich selbst übergeführt wird, so werden wir gleich des genaueren sagen: der zugehörige Halbkreis wird durch \(\overline{V}\) derart in sich transformiert, dass dabei seine beiden auf der reellen Axe stehenden Fusspunkte permutiert werden. \(\overline{V}\) hat demzufolge auf dem Halbkreise, und zwar im Innern der Halbebene, einen Fixpunkt und ist somit nach I \Go{de-f-I-226}{p. 226} eine Spiegelung; also das Resultat: \emph{Ist \((a, b, c)\) sich selbst uneigentlich äquivalent, so schneidet der repräsentierende Halbkreis einen und damit unendlich viele Symmetriekreise der Modulteilung orthogonal; die zugehörigen Spiegelungen erweitern die aus \((3)\) zu erzeugende \(G_\infty\) auf eine \(\overline{G}_{2\infty}\), welche nun die gesamten, \((a, b, c)\) in sich überführenden Substitutionen giebt.} --- Indem man einen \NFolio{II}{164}einzelnen der orthogonal getroffenen Symmetriekreise der Modulteilung in eine senkrechte Gerade derselben transformiert, geht \((a, b, c)\) in eine solche äquivalente Form \((a', b', c')\) über, deren doppelter mittlerer Coefficient \(2b'\) durch \(a'\) teilbar ist. \emph{Die mit sich selbst uneigentlich äquivalenten Formen liefern uns also auch bei \(D > 0\) wieder die ambigen Classen der Determinante \(D\).} Unter den zugehörigen reducierten Formen lassen sich solche auffinden, die eine der drei Gestalten \((a, 0, c)\), \((a, b, a)\), \((2b, b, c)\) besitzen.

Soll zweitens \((a, b, c)\) ausser durch die Operationen der \(G_\infty\) noch durch eine weitere Modulsubstitution \emph{erster} Art in sich übergehen, so könnte dies nur eine \(V_2\) sein, deren Fixpunkt auf dem Halbkreise von \((a, b, c)\) liegt. Inzwischen wird \((a, b, c)\) durch \(V_2\) doch nicht in sich, sondern vielmehr, wie man aus der obigen Betrachtung über die Pfeilrichtungen der Halbkreise ersieht, in \((-a, -b, -c)\) transformiert, welch' letztere Form wir als zu \((a, b, c)\) \emph{invers} bezeichnen mögen. Wir merken demnach als ersten Satz an: \emph{Eine Formclasse ist stets und nur dann sich selbst invers, wenn auf dem Halbkreise einer in ihr enthaltenen Form ein und damit gleich unendlich viele mit \(\omega = i\) äquivalente Punkte liegen.} Die unendlich vielen zu den durchzogenen Ecken der Modulteilung gehörenden elliptischen \(V_2\) ergänzen die aus (3) entspringende \(G_\infty\) zu einer \(G_{2\infty}\), deren Structur den endlichen Gruppen des Diedertypus analog ist (vgl. die Note in I \Go{de-f-I-269}{p. 269}).

Im letzteren Falle einer sich selbst inversen Classe erfährt die in I \Go{de-f-I-257}{p. 257} gegebene Erörterung eine wesentliche Ergänzung\Fn{Dies ist zugleich die einzige hier nötige Ergänzung; insbesondere wird man leicht bemerken, dass der Punkt \(\omega = \varrho\) keineswegs eine ähnliche Ausnahmerolle spielt, wie \(\omega = i\).}. Man hatte dort den repräsentierenden Kreis von \((a, b, c)\) in eine geschlossene Kette von das Ausgangsdreieck durchsetzenden Kreissegmenten transformiert, die (in gewisser Richtung durchlaufen) ein Bild für die Periode der reducierten Formen abgaben (cf. \Go{de-fig-1-064}{Fig. 64}, I \Go{de-f-I-257}{p. 257}). Gelangen wir nun beim Durchlaufen der Kette zu \(\omega = i\), so wird uns die demnächst anzuwendende Operation \(T\) zu dem gerade voraufgehenden Segment zurückführen, das wir jetzt nur in entgegengesetzter Richtung durchlaufen. \emph{So wird sich also die ganze Kette in diesem Specialfalle aus zwei coincidierenden Hälften zusammensetzen, deren einzelne wir erst in der einen, hernach sogleich in umgekehrter Richtung durchlaufen.}

Nun aber folgende, für unsere weiteren Entwicklungen wichtige Massnahme: Wir durchlaufen von \(\omega = i\) beginnend nur die Hälfte unserer Kette und kommen so zu \(\omega = i\) zurück. Das letzte dabei durchlaufene \NFolio{II}{165}Kreissegment repräsentiert eine Form \((a, b, -a)\), und nun beschreibe man das zu diesem Segment im Punkte \(\omega = i\) orthogonale; letzteres repräsentiert die Form \((-b, a, b)\) der Determinante \(D\), welche aus \((a, b, -a)\) vermöge der irrationalen Substitution der Determinante 1:
\[x' = \frac{1}{\sqrt{2}}x + \frac{1}{\sqrt{2}}y, \quad y' = -\frac{1}{\sqrt{2}}x + \frac{1}{\sqrt{2}}y\]
hervorgeht. Es schliesst sich solcherweise an die erste Kette eine zweite, welche wir jedoch wieder nur zur Hälfte durchlaufen, um jetzt in gleicher Weise eine dritte Kette anzureihen. Es ist selbstverständlich, dass dieses System an einander gereihter Ketten sich nach einer endlichen Anzahl von Schritten schliesst. Ob aber dabei alle bei der Determinante \(D\) eintretenden, sich selbst inversen Classen in \emph{ein} geschlossenes System aufgereiht sind oder nicht, wollen wir hier allgemein nicht mehr entscheiden.

Endlich noch die erläuternden Zusätze: \emph{Nicht jede ambige Classe ist sich selbst invers;} so z. B. wird die Hauptform \((1, 0, -D)\) der Determinante \(D\), welche ja stets ambig ist, höchstens dann mit ihrer inversen äquivalent sein können, wenn \(D\) nur Primteiler der Form \((4h + 1)\) besitzt. \emph{Nicht jede sich selbst inverse Classe ist ambig;} solches zeigt z. B. die Form \((14, -5, -14)\) der Determinante \(D = 221\), auf deren repräsentierendem Kreise \(\omega = i\) und \(\omega = \frac{7 + i}{5}\) zwei consecutive Ecken der Modulteilung sind. Man liest aus \Go{de-fig-1-036}{Fig. 36} (I \Go{de-f-I-113}{p. 113}) ohne weiteres ab, dass die Hälfte der zugehörigen Formenperiode fünf Reducierte hat, dass aber zwischen den beiden Punkten \(\omega = i, \frac{7 + i}{5}\) kein Modulkreis orthogonal zum repräsentierenden Kreise von \((14, -5, -14)\) verläuft. Natürlich giebt es auch Classen, \emph{die gleichzeitig ambig und sich selbst invers sind} (vgl. z. B. die unten zu betrachtenden Formclassen der Determinante \(D = 5\)); eine hierher gehörende Form wird, vom Zeichenwechsel ihrer Coefficienten abgesehen, insgesamt durch die Operationen einer in der erweiterten Modulgruppe enthaltenen \(\overline{G}_{4\infty}\) in sich übergeführt.

\SecHead{\SecMark{2-4-5-s2}{§ 2. Beziehung der Modulargleichungen erster Stufe zu den quadratischen Formen positiver Determinante. Die Smith'sche Curve}}{§ 2.}{Beziehung der Modulargleichungen erster Stufe zu den quadratischen Formen positiver Determinante. Die Smith'sche Curve.}
Für die eigentliche Transformation \(n^{\text{ter}}\) Ordnung hatten wir oben (\Go{de-f-II-54}{p. 54} u. f.) eine Modulargleichung erster Stufe \(f(J', J) = 0\) als existierend nachgewiesen und der näheren Untersuchung unterworfen. Ihre linke Seite war eine ganze rationale und symmetrische Function \NFolio{II}{166}der beiden Argumente \(J'\) und \(J\), und zwar stiegen beide bis auf den Grad \(\psi(n)\) in derselben an; die numerischen Coefficienten in \(f(J', J)\) waren durchgehends reell und rational. --- Man zerlege nun \(J\) in seinen reellen und imaginären Bestandteil: \(J = X + iY\) und suche nach denjenigen Punkten \(J\) der \(XY\)-Ebene, für welche mindestens einer von den \(\psi(n)\) zugehörigen Werten \(J'\) den zu \(J\) conjugiert complexen Wert \(J' = X - iY\) annimmt. Zu dem Ende wird man \(J' = X - iY\), \(J = X + iY\) in die linke Seite der Modulargleichung substituieren, welche daraufhin in eine ganze rationale Function der beiden reellen Variabelen \(X\), \(Y\) übergeht; dieselbe wird offenbar wieder durchgehends reelle rationale Coefficienten besitzen und von \(Y\) ausschliesslich Potenzen mit geraden Exponenten aufweisen. Indem wir die so gewonnene Function mit Null identisch setzen:
\[f(X - iY, X + iY) = h(X, Y) = 0, \tag{1}\]
entspringt die Gleichung einer in der \(J\)-Ebene gelegenen algebraischen Curve, von der uns vorab einzig die \emph{reellen} Punkte interessieren; in der That liefern uns diese gerade alle hier gesuchten Werte \(J\) (für welche wenigstens eines der zugehörigen \(J'\) mit \(J\) conjugiert complex ist). Man bemerke übrigens sogleich, dass die Curve \(h = 0\) Symmetrie in Bezug auf die \(X\)-Axe aufweisen wird.

Die fragliche algebraische Curve \(h = 0\) steht nun in innigster Beziehung zu den quadratischen Formen der \emph{positiven} Determinante \(D = n\). Um dies klar zu legen, möge man nachsehen, wie sich \(h = 0\) vermöge der Function \(\omega(J)\) auf das Ausgangsdreieck der Modulteilung überträgt. Damit wir hier gleich vollen Anschluss an die übliche Bezeichnungsweise der quadratischen Formen erreichen, schreiben wir eine Transformation \(n^{\text{ter}}\) Ordnung:
\[R(\omega) = \frac{b\omega + c}{a\omega + d}, \quad bd - ac = n, \tag{2}\]
so dass gegenüber der sonst gebräuchlichen Bezeichnung die Buchstaben \(a\), \(b\), \(c\) für den Augenblick cyclisch permutiert sind. Ist jetzt \(\omega\) im Ausgangsdreieck gelegen, und ist \(J(nV(\omega))\) zu \(J(\omega)\) conjugiert, so sind offenbar \(nV(\omega)\) und \(-\overline{\omega}\) äquivalente Punkte: \(V'nV(\omega) = -\overline{\omega}\). Da aber \(V'nV\) in der Gestalt (2) enthalten ist, so werden wir schreiben
\[\frac{b\omega + c}{a\omega + d} + \overline{\omega} = 0.\]
Substituiert man hier ausführlicher für \(\omega\) den Wert \((x + iy)\), so folgt:
\[a(x^2 + y^2) + (b + d)x + (b - d)iy + c = 0.\]
Offenbar kann diese Gleichung nur bestehen, wenn \(b = d\) ist, wo sie \NFolio{II}{167}dann für den fraglichen Punkt des Ausgangsdreiecks die Bedingung liefert:
\[a(x^2 + y^2) + 2bx + c = 0, \tag{3}\]
während zugleich die zweite Gleichung (2) übergeht in:
\[b^2 - ac = n. \tag{4}\]
So oft andrerseits für einen Punkt \(\omega\) des Ausgangsdreiecks eine Gleichung (3) erfüllt ist, in welcher \(a\), \(b\), \(c\) drei ganze, der Bedingung \(b^2 - ac = n\) genügende Zahlen ohne einen allen gemeinsamen Factor sind, ebenso oft finden wir umgekehrt in \(J'(\omega) = J\left(\frac{b\omega + c}{a\omega + b}\right)\) eine zu \(J(\omega)\) conjugiert complexe Zahl.

Die dem Ausgangsdreieck angehörenden Kreissegmente (3) liefern uns nun gerade die gesamten reducierten Formen \((a, b, c)\) der Determinante \(D = n\), sofern wir uns hier auf ursprüngliche Formen der ersten und zweiten Art, d. i. Formen vom Teiler \(\tau = 1\) beschränken\Fn{Cf. \Name{Dirichlet-Dedekind}, \emph{Zahlentheorie}, 3. Aufl. p. 148.}. Aufs leichteste wird man dabei erkennen, \emph{dass sich die Segmente der einzelnen geschlossenen Kette beim Übergang zur \(J\)-Ebene in einen allenthalben stetig gekrümmten, geschlossenen, reellen Zug der Curve \(h = 0\) übertragen.} Dabei \emph{erschöpfen} sie diesen Zug, so dass wir letzteren als Repräsentanten der zugehörigen Classe ansehen können. Nur machen hier wieder die sich selbst inversen Classen eine leicht erkennbare Ausnahme: Da nämlich die von \(\omega = i\) ausstrahlenden Winkel beim Fortgang zur \(J\)-Ebene verdoppelt erscheinen, so wird sich offenbar der von \((a, b, -a)\) herrührende Teil der Curve \(h = 0\) über \(J = 1\) weg stetig gekrümmt in den zu \((-b, a, b)\) gehörenden Teil fortsetzen. \emph{Bei den sich selbst inversen Classen werden demnach nur erst alle diejenigen Ketten einen geschlossenen reellen Zug von \(h = 0\) liefern, die wir im vorigen Paragraphen in ein geschlossenes System angereiht haben.}

Die hiermit zu Tage getretene merkwürdige Beziehung der Modulargleichungen zu den Formclassen positiver Determinante wurde zuerst von \Name{Stephen Smith} aufgewiesen\Fn{In der I \Go{de-f-I-251}{p. 251} genannten Arbeit „\emph{Sur les équations modulaires}“ (1873, bez. 1877), welche die Modulargleichung zwischen \(\lambda\) und \(\lambda'\) zu Grunde legt. Die im Texte entwickelte Theorie „erster Stufe“, sowie die Untersuchung des voraufgehenden Paragraphen wurden vom \Sp{Herausgeber} durchgeführt. Übrigens ist interessant, die Angaben zu vergleichen, welche Stephen Smith selbst über die Entstehung seiner bezüglichen Untersuchungen gemacht hat (Proceedings of the London Math. Soc., vol. 9, 1878, p. 245); ihnen zufolge war Stephen Smith frühzeitig darauf aufmerksam geworden, dass sich für die erste Stufe manche Verhältnisse einfacher gestalten als für die zweite, hat sich dann aber doch nicht entschliessen können, von der herkömmlichen Benutzung des Moduls \(\lambda\) abzugehen.}; wir benennen dieserhalb \NFolio{II}{168}die Curve \(h = 0\) fortan als die \Name{Smith}'sche Curve, und zwar des genaueren als diejenige \emph{erster Stufe der Determinante \(D\)}. Unter Vorbehalt sogleich hinzuzusetzender Ergänzungen haben wir den Satz auszusprechen: \emph{Die Smith'sche Curve erster Stufe der Determinante \(D\) hat gerade so viele reelle Züge, als es Classen ursprünglicher Formen der Determinante \(D\) giebt.} Die Zusätze aber sind: \emph{Kommen unter den reellen Zügen der Smith'schen Curve auch solche vor, die durch \(J = 1\) ziehen, so wird der einzelne unter ihnen gleich soviel sich selbst inverse Classen ergeben, als die Anzahl der Teile beträgt, in die der fragliche Curvenzug durch den Punkt \(J = 1\) zerlegt wird.} Und ferner: \emph{Unter zwei inversen Classen ist in den ausgesprochenen Sätzen immer nur die eine gerechnet, so dass insbesondere von den Formenperioden der sich selbst inversen Classen immer nur die Hälfte zur Geltung kommt.} Es müsste nämlich andernfalls die Smith'sche Curve doppelt zählende Curvenzüge aufweisen, und dies erweist sich im Anschluss an Formel (1) auf Grund der Irreducibilität der Modulargleichung \(f(J', J) = 0\) als unmöglich.

Zerschneiden wir die reelle \(J\)-Axe von \(J = 1\) über 0 bis \(-\infty\), so wird der einzelne reelle Zug der Smith'schen Curve in eine Anzahl von Curvenstücken zerschnitten, welche den Formen der zugehörigen Formenperiode eindeutig zugeordnet sind. Was die Gestalt dieser einzelnen Curvenstücke angeht, so können wir mehrere Typen unterscheiden, die in \Go{de-fig-2-004}{Fig. 4} schematisch zu\Sic{k188} Anschauung gebracht sind (vgl. übrigens \Go{de-fig-1-065}{Fig. 65} in I \Go{de-f-I-258}{p. 258}). Im ersten Falle, wo wir einen Umgang um das Punktepaar \(J = 0, 1\) haben, ist die zugehörige Form eine Nebenreducierte. Liegt eine Hauptreducierte vor, so wird auch die nach der einen oder andern Seite benachbarte Form eine solche sein. Da tritt die Fallunterscheidung ein, ob von den beiden zugehörigen Kreisbogen des Ausgangsdreiecks keiner oder einer die imaginäre \(\omega\)-Axe überkreuzt; ersteren Fall stellt Fig. \(4_2\) vor, letzteren, wo ein Wendepunkt der Smith'schen Curve eintritt, Fig. \(4_3\). Es ist natürlich keineswegs ausgeschlossen, dass Hauptreducierte auch in grösserer Anzahl auf einander folgen. --- Übrigens gehören den ambigen Classen offenbar solche reelle Züge von \(h = 0\) zu, die bezüglich der reellen \(J\)-Axe sich selbst symmetrisch sind. Ein einzelner solcher Curvenzug wird, wo er auch die reelle \(J\)-Axe trifft, dieselbe entweder orthogonal schneiden oder dortselbst einen Doppelpunkt aufweisen.

\Figure{2-004}{Fig.~4.}
\NFolio{II}{169}Endlich haben wir in dem hier vorliegenden Zusammenhange noch der erweiterten Transformation \(n^{\text{ter}}\) Ordnung zu gedenken. Dieselbe kann, wie wir wissen, nur dann eintreten, wenn \(n=D\) quadratische Teiler \(\tau^2\) enthält und besteht aus dem Inbegriff aller eigentlichen Transformationen der Grade \(\frac{n}{\tau^2}\cdot\) Wir bemerken aber sofort: \emph{Indem wir erweiterte Transformation \(n^{\text{ter}}\) Ordnung zu Grunde legen, wird die Gesamtheit der ursprünglichen und abgeleiteten}\Fn{Cf. \Name{Dirichlet-Dedekind}, \emph{Zahlentheorie}. l. c.} \emph{Formen der Determinante \(D\) gerade in der Art zur Geltung kommen, wie in unseren voraufgehenden Erörterungen allein die ursprünglichen Formen.} Weiter unten wird übrigens diese erweiterte Auffassung noch sehr wichtig werden.

\SecHead{\SecMark{2-4-5-s3}{§ 3. Übertragung der Smith'schen Curve auf das nte Transformationspolygon}}{§ 3.}{Übertragung der Smith'schen Curve auf das \(n^{\text{te}}\) Transformationspolygon\Fn{[Neuere Untersuchung des \Sp{Herausgebers}.]}.}
Betrachten wir \(J'\) und \(J\) als Cartesische Coordinaten (ohne darum complexe Werte dieser Grössen auszuschliessen), so bedeutet \(f(J', J)=0\) eine ebene algebraische Curve, die man gelegentlich als Modularcurve bezeichnet hat. Ist insbesondere \(J'\) die Wurzel \(J'=J(n\omega)\), so ist die Modularcurve wechselweise eindeutig auf dasjenige Transformationspolygon \(F_{\psi(n)}\) bezogen, welches wir oben (\Go{de-f-II-40}{p. 40} u. f.) ausführlich untersuchten. Führen wir jetzt wieder:
\[X=\frac{J+J'}{2},\quad Y=\frac{J-J'}{2i}\tag{1}\]
ein und denken dementsprechend für den Augenblick auch \(X\) und \(Y\) als complexer Werte fähig, so entspringt aus der Modularcurve durch die einfache Collineation (1) die Smith'sche Curve \(h=0\). Letztere ist also nicht nur irreducibel, sondern besitzt auch denselben Grad und dasselbe Geschlecht, wie die Modularcurve, welches letztere übrigens in Formel (12) \Go{de-f-II-51}{p. 51} allgemein bestimmt ist. Nun aber zeigte sich früher, dass es überall nicht das zweckmässigste ist, das Transformationspolygon auf das Modulsystem \(J'\), \(J\) zu beziehen; immer gab es vielmehr einfachere Moduln, in denen wir dann sowohl \(J\) wie \(J'\) rational darstellten. Die Frage, die sich hier von selbst aufdrängt, ist diese: Wie werden sich unsere auf die reellen Teile der Curve \(h=0\) bezüglichen Betrachtungen ausgestalten, wofern wir statt \(J\), \(J'\) anderweitige Modulfunctionen des Transformationspolygons zum Gebrauche heranziehen? Indem wir aber unsere Betrachtung dementsprechend \NFolio{II}{170}vom Ausgangsdreieck der \(\omega\)-Halbebene in das Transformationspolygon verlegen und dabei vorab von speciellen Moduln desselben ganz absehen, werden wir über die Bedeutung und die Gestalt der Smith'schen Curve mehrere neue und elegante Gesichtspunkte gewinnen.

Vorhin hatten wir die oft genannten Kreissegmente des Ausgangsdreiecks dadurch erzielt, dass wir nach einander alle \(\psi(n)\) Wurzeln \(J(nV(\omega))\) neben \(J(\omega)\) stellten und für jedes Paar diejenigen Punkte \(\omega\) des Doppeldreiecks 1 aufsuchten, welche conjugiert complexe \(J(nV(\omega))\), \(J(\omega)\) lieferten; dass dabei jedes Kreissegment nur von \emph{einem} bestimmten Paare geliefert wird, entnimmt man leicht aus der Eigenart der Modulargleichung. Offenbar werden wir ebensowohl zur Kenntnis aller Kreissegmente gelangen, wenn wir nur das Functionenpaar \(J(n\omega)\), \(J(\omega)\) nebeneinander stellen, selbige nun aber durch alle Punkte \(\omega\) der \(\psi(n)\) Doppeldreiecke \(V\) von \(F_{\psi(n)}\) der in Rede stehenden Vergleichung unterwerfen. Hiermit ist eine merkwürdige Vereinfachung erzielt: Die Kreissegmente sind nicht mehr alle über dem einen Ausgangsdreieck gelagert; sie sind vielmehr verteilt, und zwar jedes auf ein ganz bestimmtes der \(\psi(n)\) Doppeldreiecke \(V\), wobei sie sich offenbar zu grösseren, das Transformationspolygon \(F_{\psi(n)}\) durchsetzenden Kreisbogen zusammenfügen. Wir können das System dieser Kreisbogen als \emph{die auf das Polygon \(F_\psi\) übertragene Smith'sche Curve} bezeichnen und werden sogleich in demselben Sinne von einer \emph{auf die geschlossene Fläche \(F_\psi\) übertragenen} Smith'schen Curve sprechen.

Hier bietet sich uns eine schöne Verwendung jener doppelt überlagerten Dreiecksfiguren dar, welche wir schon oben (\Go{de-f-II-42}{p. 42} u. f.) ausführlich beschrieben haben. Das Transformationspolygon wurde durch die Substitution der Periode zwei:
\[W(\omega)=\frac{-1}{n\omega}\tag{2}\]
in sich transformiert (cf. (5) \Go{de-f-II-42}{p. 42}), und nun dachten wir uns das Polygon \(F_\psi\) in seiner ursprünglichen Gestalt, sowie in der neuen \(W(F_\psi)\) zur Coincidenz gebracht; die Dreiecke der einen Art (entweder die von \(\omega\) oder von \(\omega'=W(\omega)\)) erschienen dabei freilich im allgemeinen an der Berandung von \(F_\psi\) zerstückt. Die solcherweise entspringende Einteilung von \(F_\psi\) weist im allgemeinen Kreisbogenvierecke auf; es können aber auch Dreiecke oder Fünfecke oder endlich Sechsecke auftreten, was wir hier des näheren nicht untersuchen wollen (vgl. übrigens \Go{de-fig-2-001}{Fig. 1}, 2 \Go{de-f-II-42}{p. 42}). Dabei sind dann die in Rede stehenden Bereiche des doppelt-geteilten Polygons \(F_\psi\) entweder frei oder einfach oder endlich doppelt schraffiert. In dieser Figur treten nun jene oben besprochenen, zur \NFolio{II}{171}reellen Axe orthogonalen Kreisbogen unmittelbar in Evidenz. In der That wird der einzelne solche Kreis stets nur einfach schraffierte Bereiche von \(F_\psi\) durchziehen; wo er einen Kreis der \(\omega\)-Teilung überschreitet, wird er immer zugleich einen Kreis der \(\omega'\)-Teilung kreuzen; jener Kreisbogen wird also stets die Rolle einer Diagonale des einzelnen, von ihm durchsetzten, einfach schraffierten Bereichs spielen, sofern er nicht zwei coincidierende Kreise der \(\omega\)- und \(\omega'\)-Teilung kreuzt, die vereinzelt immer auftreten\Fn{Man vgl. die weiter unten für \(n=5\) gezeichnete Figur; auch wird man leicht in der zum Falle \(n=6\) gehörenden \Go{de-fig-2-001}{Fig. 1} \Go{de-f-II-42}{p. 42} die Lage des einen hier die Smith'sche Curve wiedergebenden Kreises wahrnehmen.}.

In einem ganz neuen Lichte erscheinen aber die soeben im Transformationspolygon gezeichneten Kreisbogen, wenn wir dasselbe zur geschlossenen Fläche \(F_\psi\) zusammenlegen. Wie wir schon \Go{de-f-II-44}{p. 44} bemerkten, kommt dieser Fläche insgesamt eine \(\overline{G}_4\) von Transformationen in sich zu, die aus den Operationen 1, \(A\), \(W\), \(WA\) besteht. Diese letztere \(WA\) ist eine Operation zweiter Art der Fläche in sich und findet unter Zugrundelegung des Functionssystems \(J\), \(J'\) bekanntlich ihren analytischen Ausdruck im Übergang von \(J\), \(J'\) bez. zu \(\overline{J'}\), \(\overline{J}\). Eben als symmetrische Umformung der Fläche in sich besitzt nun \(WA\) auf derselben eine gewisse Anzahl von Symmetrielinien, und offenbar werden dieselben von denjenigen Punkten der Fläche geliefert, in welchen \(J'=\overline{J}\) und also auch \(J=\overline{J'}\) ist. Letzteres aber war gerade die Definition der Smith'schen Curve: \emph{die auf die Fläche \(F_\psi\) übertragene Smith'sche Curve ist also schlechtweg das Aggregat der in Rede stehenden Symmetrielinien}\Fn{Man könnte hierbei den Einwurf machen, dass ja auch zwei \emph{verschiedene} durch \(WA\) einander zugewiesene Punkte von \(F_\psi\) ein und dasselbe Wertsystem \(J\), \(J'\) tragen möchten. Punkte dieser Art kommen aber (wenn überhaupt) auf der Fläche nur vereinzelt vor. Die Schlussweise des Textes führt also sicher nicht zu ihnen, da wir doch durch Identischsetzen von \(J'\) und \(\overline{J}\) ganze Linienzüge der \(F_\psi\) gewinnen.}. Wollen wir dementsprechend das Resultat des vorigen Paragraphen in prägnanter Weise aussprechen, so werden wir sagen: \emph{Die Anzahl der Symmetrielinien, welche der Transformation \(WA\) der Fläche \(F_\psi\) in sich zukommen, ist gleich der Classenanzahl der ursprünglichen Formen positiver Determinante \(n\).} Natürlich ist auch hier wieder ein ergänzender Zusatz betreffs der sich selbst inversen Classen nötig: \emph{Eine Symmetrielinie, die durch Ecken \(J=1\) der auf \(F_\psi\) gezeichneten \(\omega\)-Teilung geht, ergiebt mehrere sich selbst inverse Classen; und zwar ist die Zahl dieser Formclassen gleich der Anzahl der Teile, in} \NFolio{II}{172}\emph{welche die Symmetrielinie durch die auf ihr gelegenen Ecken bezeichneter Art zerlegt wird.}

Übrigens wird man sogleich sehen: Wo auch immer die auf die Fläche \(F_\psi\) übertragene Smith'sche Curve eine Ecke \(a\), \(b\) der \(\omega\)-Teilung trifft, wird sie durch eine gleichartige Ecke der \(\omega'\)-Teilung durchziehen. Verlegen wir einen solchen Punkt in die \(\omega\)-Halbebene zurück, so wird \(J(\omega)\), \(J'(\omega)\) in dessen Umgebung ein zwei- bez. dreideutiges Functionssystem sein. Der fragliche Punkt wird also auf dem Rande des Polygons \(F_\psi\) liegen, und ihm wird eine in der \(\Gamma_\psi\) enthaltene elliptische Substitution der Periode zwei bez. drei zugehören. Indem man leicht auch die Umkehrung dieses Satzes beweisen wird, entspringt unter Rücksicht auf \Go{de-f-II-50}{p. 50} z. B. das bemerkenswerte Resultat: \emph{Die Anzahl sich selbst inverser Classen ursprünglicher Formen der Determinante \(n\) ist identisch mit der Anzahl incongruenter Lösungen der Congruenz \(x^2\equiv -1, \Mod{n}\).} Auch über die Gestalt der auf \(F_\psi\) übertragenen Smith'schen Curve gewinnen wir aus ihrer erkannten Beziehung zur Operation \(WA\) einige Angaben. So z. B. folgt, \emph{dass keine zwei Züge dieser Curve einander überkreuzen oder berühren können}\Fn{Übrigens wolle man noch beachten, dass sich von hier aus der Rückgang zur ursprünglichen Smith'schen Curve der \(J\)-Ebene äussert\Sic{k189} einfach gestaltet. Wir brauchen nur die im Raume gelegene Fläche \(F_\psi\) mit der auf ihr gelegenen Curve zur \(\psi\)-blättrigen Riemann'schen Fläche über der \(J\)-Ebene zusammenzufalten, worauf dann die Smith'sche Curve durch die verschiedenen Blätter dieser Fläche hindurchziehen wird. Hernach lasse man alle Blätter mit ihren verschiedenen Zügen der Curve auf das unterste unter ihnen zurücksinken und kommt so offenbar zur anfänglichen Figur zurück.}.

Ist nunmehr \(z(\omega)\) eine möglichst einfache Function der \(\Gamma_\psi\), die jedoch auf der imaginären \(\omega\)-Axe reell sein soll, und die überdies nicht durch die Operation \(W\) in sich transformiert werden darf. Die „in der \(z\)-Ebene gelegene Smith'sche Curve“ entspringt dann einfach durch Abbildung der Fläche \(F_\psi\) auf die \(z\)-Ebene, wobei natürlich im allgemeinen dem einzelnen Punkte der letzteren immer mehrere Punkte von \(F_\psi\) zugehören. Indem wir jetzt \(z(\omega)\) und \(z'(\omega)=z\left(\frac{-1}{n\omega}\right)\) als volles Modulsystem der \(\Gamma_\psi\) einführen, gelingt es ganz wie früher, den analytischen Ausdruck für die in der \(z=(\xi+i\eta)\)-Ebene gelegene Smith'sche Curve zu gewinnen. Ist nämlich \(g(z', z)=0\) die zwischen \(z'\) und \(z\) bestehende algebraische Relation (mit reellen Coefficienten), so ist die fragliche Curve einfach durch:
\[g(\xi-i\eta,\quad \xi+i\eta)=k(\xi, \eta)=0\tag{3}\]
gegeben, da sich doch die Operation \(WA\) wieder als Übergang von \(z\), \(z'\) zu \(\bar{z}'\), \(\bar{z}\) darstellt.

\NFolio{II}{173}Die eindeutige Beziehung der Curven \(k(\xi, \eta)=0\) und \(h(X, Y)=0\) auf einander stellt man übrigens leicht durch explicite Formeln dar. In der That ist:
\[z=R(J', J),\quad z'=R(J, J')\tag{4}\]
und umgekehrt
\[J=R'(z', z),\quad J'=R'(z, z').\tag{5}\]
Spalten wir also überall für die Punkte der Smith'schen Curve reelle und imaginäre Bestandteile aus einander:
\[z=\xi+i\eta=R(X-iY, X+iY)=R_1(X, Y)+iR_2(X, Y)\text{ etc.},\]
so kommen einerseits die Formeln:
\[\xi=R_1(X, Y),\quad \eta=R_2(X, Y),\tag{6}\]
sowie aus (5) als Umkehrungen von (6):
\[X=R_1'(\xi, \eta),\quad Y=R_2'(\xi, \eta). \text{---}\tag{7}\]

Besonders einfach gestalten sich natürlich diese Verhältnisse in den 14 Fällen des Geschlechtes \(p=0\), die wir oben (\Go{de-f-II-52}{p. 52}) zusammenstellten. Da nehmen wir \(z\) jeweils als Hauptmodul, und es wird alsdann (3) in einfachster Weise einen \emph{Kreis} darstellen (indem doch zwischen \(z\) und \(z'\) eine lineare Gleichung besteht). Es folgt: \emph{Bei den zum Geschlechte \(p=0\) gehörenden Determinanten \(D=n\) giebt es entweder (falls nämlich \(x^2\equiv -1\Mod{n}\) keine Lösungen besitzt) nur zwei einander inverse Classen, oder aber es giebt soviel sich selbst inverse Classen, als \(x^2\equiv -1\) incongruente Lösungen besitzt.} Zum letzteren Falle gehören die vier Determinanten \(D=5\), 10, 13, 25, wo wir immer \emph{zwei} sich selbst inverse Classen haben; die übrigen zehn Determinanten gehören zum ersteren Falle.

Man überblickt, welch' reiche Ausbeute für die Formen positiver Determinante hier aus den Modulargleichungen erster Stufe gewonnen werden kann, und die wirkliche Ausführung dieser Entwicklungen in zahlreichen Einzelfällen dürfte sich um so müheloser gestalten, als namentlich in den Arbeiten von Hrn. \Name{Kiepert} über die Transformation von \(J(\omega)\) ein sehr reichhaltiges numerisches Material vorliegt, das wohl zum unmittelbaren Gebrauche geeignet ist. Wir werden jedoch aus diesem Gebiete nur einige wenige Beispiele betrachten können; bevor dies indessen geschieht, müssen wir aufweisen, wie sich die Formen negativer Determinante in unsere bisherige Theorie einordnen.

\NFolio{II}{174}\SecHead{\SecMark{2-4-5-s4}{§ 4. Einführung der singulären Moduln erster Stufe nter Ordnung und der Modulfunction erster Stufe Hₙ(ω)}}{§ 4.}{Einführung der singulären Moduln erster Stufe \(n^{\text{ter}}\) Ordnung und der Modulfunction erster Stufe \(H_n(\omega)\).}
Um vieles schöner noch oder doch weitertragend ist die Anwendung, welche die Modulargleichungen auf die Theorie der quadratischen Formen \emph{negativer} Determinante gestatten. Wir kommen hiermit zu denjenigen Untersuchungsgebieten, welche im Anschluss an einige Bemerkungen \Name{Abel}'s (cf. weiter unten \Go{de-2-4-5-s8}{§ 8}) allererst von Hrn. \Name{Kronecker}, und zwar unter Benutzung der Modulargleichungen für den Modul \(k^2\), aufgedeckt worden sind\Fn{Die ersten bezüglichen Arbeiten von Hrn. \Name{Kronecker} sind: „\emph{Über elliptische Functionen, für welche complexe Multiplication stattfindet}“ Berliner Monatsberichte von 1857, „\emph{Über die Anzahl der verschiedenen Classen quadratischer Formen von negativer Determinante}“ Crelle's Journal Bd. 57 (1860). Es reiht sich daran eine Anzahl weiterer Arbeiten \Name{Kronecker}'s, die zumeist in den Monatsberichten der Berliner Academie veröffentlicht wurden; z. T. werden wir dieselben noch weiter unten namhaft zu machen haben.}. Indem wir aber, wie schon einleitend bemerkt wurde, unsere Problemstellungen hier zuerst auf die erste Stufe beziehen, wollen wir von einer schon gelegentlich (am Schlusse des vorigen Kapitels) gegebenen Deutung der Modulargleichung \(f(J', J)=0\) für Transformation \(n^{\text{ter}}\) Ordnung ausgehen. Wir interpretieren die complexen Werte von \(J\) sowie \(J'\) in einer und derselben Ebene; es sind dann offenbar jedem Punkte \(J\) insgesamt immer \(\psi(n)\) Punkte \(J'\) der Ebene durch \(f(J', J)=0\) zugeordnet, wie auch umgekehrt jedem Punkte \(J'\) der Ebene ebenso viele \(J\) entsprechen. Was wir so in der \(J\)-Ebene erhalten, nannten wir a. a. O. eine Modularcorrespondenz; und zwar ist die hier vorliegende \(\psi\)-\(\psi\)-deutig, und das Entsprechen der Punkte \(J\), \(J'\) ist ein vertauschbares. \emph{Unser Problem sei nun, dass wir diejenigen Punkte \(J\) ausfindig machen, für welche wenigstens einer der zugehörigen Punkte \(J'\) mit \(J\) coincidiert, und dass wir die Bedeutung dieser Punkte aufweisen}\Fn{Offenbar könnten wir auch sagen, dass es sich um den Durchschnitt der Modularcurve \(f(J', J)=0\) mit der Geraden \(J'-J=0\) handeln solle.}.

Die fraglichen Punkte werden uns offenbar insgesamt gerade durch die volle Auflösung der algebraischen Gleichung:
\[f(J, J)=0\tag{1}\]
geliefert; wir finden also nicht mehr (wie oben bei der Smith'schen Curve) in der \(J\)-Ebene ganze Linienzüge, sondern wir gewinnen nur eine endliche Anzahl vereinzelt liegender Punkte. Die zugehörigen Werte \(J\) wollen wir unter Aufnahme der von \Name{Kronecker} eingeführten Bezeichnungsweise als \emph{singuläre Moduln} benennen, des genaueren \NFolio{II}{175}aber als \emph{singuläre Moduln erster Stufe \(n^{\text{ter}}\) Ordnung.} Die algebraische Gleichung (1) heisse die Gleichung der singulären Moduln erster Stufe \(n^{\text{ter}}\) Ordnung; ihr Grad ist \(\geqq\psi(n)\), und sie weist durchgehends reelle, rationale numerische Coefficienten auf. Die Wurzeln von (1) mögen zum Teil conjugiert complex ausfallen; was aber die reellen Wurzeln angeht, so werden dieselben, wie man sofort sieht, als Coordinaten \(X\) vom Durchschnitt der \(X\)-Axe mit den reellen Zügen der Smith'schen Curve \(h(X, Y)=0\) geliefert, und es kommt dabei jeder dieser Werte \(J=X\) als Wurzel von (1) in der nämlichen Multiplicität zur Geltung, wie beim Schnitt von \(h=0\) mit \(Y=0\).

Die linke Seite von (1), in Abhängigkeit von \(\omega\) betrachtet, ist eine sehr merkwürdige Modulfunction erster Stufe, die wir durch \(G(\omega)\) oder genauer \(G_n(\omega)\) bezeichnen wollen. Dieselbe ist eine ganze rationale Function von \(J\) und wird also im Ausgangsdreieck nur bei \(\omega=i\infty\) in gewisser Multiplicität unendlich, während die in jenem Dreieck zerstreut liegenden Nullpunkte von \(G(\omega)\) diejenigen Stellen markieren, deren zugehörige \(J\) die singulären Moduln sind. Wir sagen aber infolge der conformen Beziehung des Ausgangsdreiecks auf die \(J\)-Ebene sogleich genauer: \emph{Ist \(J_0=J(\omega_0)\) eine \(\nu\)-fache Wurzel von \((1)\), so verschwindet \(G(\omega)\) in \(\omega_0\) gerade \(\nu\)-fach, gemessen im Ausgangsdreieck} (cf. I \Go{de-f-I-586}{p. 586} u. f.). Dieser letztere Zusatz wird für etwaige Punkte \(\omega_0=i\), \(\varrho\) von Wichtigkeit: messen wir für sie das Verschwinden von \(G(\omega)\) direct in der \(\omega\)-Halbebene, so wird der Grad desselben gleich der doppelten resp. dreifachen Multiplicität der bezüglichen Wurzel von (1) sein.

Bilden die \(\psi\) Substitutionen \(\omega'=R_i(\omega)\) ein Repräsentantensystem eigentlicher Transformation \(n^{\text{ter}}\) Ordnung, so können wir die linke Seite der Modulargleichung offenbar in der Gestalt schreiben:
\[f(J', J)=\prod_{i=0}^{\psi-1}\{J'-J(R_i(\omega))\}.\tag{2}\]
Für die Modulfunction erster Stufe \(G(\omega)\) ergiebt sich daraufhin die Darstellung:
\[G(\omega)=\prod_{i=0}^{\psi-1}\{J(\omega)-J(R_i(\omega))\}.\tag{3}\]
Hieran knüpft sich sofort folgende wichtige Überlegung: Soll \(G\) im Punkte \(\omega_0\) verschwinden, so wird \(\omega_0\) mit einer der \(\psi\) Zahlen \(R_i(\omega_0)\) äquivalent sein: \(\omega_0=VR_i(\omega_0)\). Fassen wir \(VR_i\) in die Substitution
\[R(\omega)=\frac{a\omega+b}{c\omega+d},\quad ad-bc=n\tag{4}\] \NFolio{II}{176}zusammen und gebrauchen zugleich für die hier in Rede stehenden \(\omega_0\) eine naheliegende besondere Benennung, so können wir sagen: \emph{Ein einzelnes zur \(n^{\text{ten}}\) Ordnung gehörendes singuläres \(\omega_0\) ist stets Fixpunkt einer in der Gestalt \((4)\) enthaltenen elliptischen \(\omega\)-Substitution.} Dabei kann dieser Punkt \(\omega_0\) natürlich stets im Ausgangsdreieck angenommen werden.

In der nächsten Umgebung des Fixpunktes \(\omega_0\) gestattet die Substitution \(\omega'=R(\omega)\) die Darstellung (cf. I \Go{de-f-I-164}{p. 164}):
\[\omega'-\omega_0=k(\omega-\omega_0),\quad \sqrt{k}=\frac{a+d-\sqrt{(a+d)^2-4n}}{2\sqrt{n}},\tag{5}\]
und hier ist unter allen Umständen \(k\) von 1, für \(\omega_0=i\) oder \(\varrho\) aber auch von \(-1\) bez. \(\varrho^{\pm 1}\) verschieden, weil wir nämlich letzten Falls in \(R\) die Modulsubstitution \(T\) bez. \(U\) hätten. Daraufhin lässt sich leicht bestimmen, in welchem Grade der hier in Rede stehende Factor von (3):
\[J(\omega)-J(\omega')=J(\omega)-J(R(\omega))\tag{6}\]
bei \(\omega_0\) verschwindet. Es ist nämlich für die Umgebung von \(\omega_0\) (nach I \Go{de-f-I-586}{p. 586}) \(J(\omega)-J_0=\alpha(\omega-\omega_0)^\nu\) annähernd gültig, wobei \(\alpha\) eine von Null verschiedene Constante, \(\nu\) aber die ganze Zahl 3, 2 oder 1 bedeutet, je nachdem \(\omega_0=\varrho\), \(i\) oder endlich ein anderer Punkt des Ausgangsdreiecks ist. Ein Blick auf (5) und (6) ergiebt hierauf mit der gleichen Annäherung:
\[J(\omega)-J(R(\omega))=\alpha(1-k^\nu)(\omega-\omega_0)^\nu=\alpha'(\omega-\omega_0)^\nu,\]
wo offenbar wieder \(\alpha'\) endlich und von Null verschieden ist. Wir haben das Resultat: \emph{An der singulären Stelle \(\omega_0\) verschwindet \(G(\omega)\), im Ausgangsdreieck gemessen, im Grade \(\mu\), wenn dortselbst \(\mu\) Factoren der rechten Seite von \((3)\) Null werden, während die übrigen endlich bleiben.}

Bevor wir diese Resultate für die arithmetische Betrachtung der zur Ordnung \(n\) gehörenden singulären Stellen \(\omega_0\) verwenden, müssen wir noch eine Bemerkung vorausschicken. Im Verfolg eines Teils unserer Untersuchung erweist es sich nämlich als zweckmässig, bei Ordnungen \(n\) mit quadratischen Teilern \(\tau^2\) immer gleich alle zu den gesamten Ordnungen \(\frac{n}{\tau^2}\) eigentlich gehörenden singulären Moduln zusammen zu betrachten. Alle diese Moduln bezeichnen wir dann schlechtweg als zur Ordnung \(n\) gehörig, so oft der Zusammenhang der Darstellung eine schärfere Fassung des Ausdrucks nicht erfordert. Natürlich kommt dies darauf hinaus, dass wir erweiterte Transformation \(n^{\text{ter}}\) Ordnung zu Grunde legen, wo wir dann an Stelle der bisherigen \NFolio{II}{177}Modulargleichung \(f_n(J', J)=0\) die im allgemeinen reducibele Gleichung treten lassen:
\[\sideset{}{'}\prod_{\tau}f_{\frac{n}{\tau^2}}(J', J)=0.\tag{7}\]
Doch wollen wir dabei, sofern \(n\) ein reines Quadrat ist, von \(\tau=\sqrt{n}\) d. i. von Transformation erster Ordnung absehen, weil die zugehörige Modulargleichung \(J'-J=0\) für \(J'=J\) identisch verschwindet; wir deuten diesen Ausfall von \(\tau=\sqrt{n}\) im gekennzeichneten Falle hier und in der Folge durch einen oberen Index am Productzeichen an, von welchem wir in Formel (7) bereits Gebrauch machten. Durch die Substitution \(J'=J\) gehe (7) in die algebraische Gleichung
\[g_n(J)=0\tag{8}\]
über, welches nun die Gleichung der singulären Moduln \(n^{\text{ter}}\) Ordnung ist. In Abhängigkeit von \(\omega\) werde die linke Seite von (8) als \(H_n(\omega)\) bezeichnet, welche Modulfunction erster Stufe auch als Product aller Functionen \(G_{\frac{n}{\tau^2}}\) definiert werden kann:
\[H_n(\omega)=\sideset{}{'}\prod_{\tau}G_{\frac{n}{\tau^2}}(\omega).\tag{9}\]
Durchläuft \(R_i(\omega)\) ein System von \(\Phi(n)\) Repräsentanten für erweiterte Transformation, so können wir auch \(H_n(\omega)\) durch:
\[H_n(\omega)=\sideset{}{'}\prod_{i=0}^{\Phi-1}\{J(\omega)-J(R_i(\omega))\}\tag{10}\]
definieren, wo, wie schon angedeutet, für rein quadratische \(n\) der eine Repräsentant
\[R(\omega)=\frac{\sqrt{n}\omega}{\sqrt{n}}\tag{11}\]
auszulassen ist. Die oben entwickelten Sätze über die Beziehung der Wurzeln von \(f_n(J, J)=0\) zu den Nullstellen von \(G_n(\omega)\), sowie über den Grad des Verschwindens dieser letztern Modulfunction übertragen sich jetzt ohne weiteres auf gleichlautende Sätze für \(g_n(J)=0\) und \(H_n(\omega)\).

\SecHead{\SecMark{2-4-5-s5}{§ 5. Die Beziehung der singulären Moduln zu den quadratischen Formen negativer Determinante. Arithmetische Gradbestimmung der Gleichung gₙ(J)=0}}{§ 5.}{Die Beziehung der singulären Moduln zu den quadratischen Formen negativer Determinante. Arithmetische Gradbestimmung der Gleichung \(g_n(J)=0\).}
Ist \(R_i\) einer der \(\Phi'(n)\) Repräsentanten, so wird derselbe stets dann eine der fraglichen singulären Stellen \(\omega\) des Ausgangsdreiecks liefern, so oft \(\omega\) und \(R_i(\omega)\) äquivalente Zahlen sind. Tritt dies ein, \NFolio{II}{178}so giebt es eine bez. zwei oder drei Modulsubstitutionen \(V\), welche der Gleichung \(VR_i(\omega)=\omega\) genügen, je nachdem \(\omega\) ein beliebiger Punkt des Ausgangsdreiecks ist oder aber \(\omega=i\) oder endlich \(\omega=\varrho\) zutrifft. Schieben wir die Besprechung der beiden letzten speciellen Lagen von \(\omega\) zunächst hinaus und schreiben nunmehr:
\[VR_i=\begin{pmatrix} a, & b \\ c, & d \end{pmatrix},\quad c\omega^2+(d-a)\omega-b=0.\tag{1}\]
Dabei sind durch Angabe der fraglichen singulären Stelle \(\omega\) und des zugehörigen Repräsentanten \(R_i\) die vier ganzen Zahlen \(a\), \(b\), \(c\), \(d\) der Determinante \(n\) und des Teilers \(\tau\) bis aufs Vorzeichen fest bestimmt. Über letzteres verfügen wir so, dass \(c\) positiv wird.

Im Anschluss an Gleichung (1) schreiben wir jetzt:
\[c=P,\quad d-a=Q,\quad d+a=\varkappa,\quad -b=R\tag{2}\]
und finden unter Gebrauch der hiermit eingeführten Bezeichnungen die fragliche singuläre Stelle des Ausgangsdreiecks bestimmt durch die quadratische Gleichung mit ganzzahligen Coefficienten:
\[P\omega^2+Q\omega+R=0.\tag{3}\]
Hier haben wir nun in \((P, Q, R)\) eine reducierte quadratische Form, deren Teiler \(\sigma\) ein Multiplum von \(\tau\) ist, und deren negative Determinante:
\[D=-\Delta=Q^2-4PR\]
sich sofort aus
\[\Delta=-4bc-(a-d)^2=4n-\varkappa^2\tag{4}\]
bestimmt; der absolute Wert \(|\varkappa|\) der Zahl \(\varkappa\) genügt hiernach der Ungleichung \(|\varkappa|<2\sqrt{n}\).\Fn{Für die im vorigen Paragraphen unter (5) mit \(k\) bezeichnete Zahl finden wir hier \(\sqrt{k}=\frac{\varkappa-i\sqrt{\Delta}}{2\sqrt{n}}\). Dreht also jene elliptische Substitution, wie wir kurz sagen, um den Winkel \(\vartheta\), so ist derselbe durch die Gleichungen bestimmt: \[\cos\frac{\vartheta}{2}=\frac{\varkappa}{2\sqrt{n}},\quad \sin\frac{\vartheta}{2}=-\frac{\sqrt{\Delta}}{2\sqrt{n}}\cdot\]} Als fragliches \(\omega_0\) und zugehörigen singulären Modul finden wir:
\[\omega_0=\frac{-Q+i\sqrt{\Delta}}{2P},\quad J\left(\frac{-Q+i\sqrt{\Delta}}{2P}\right);\tag{5}\]
wir benennen letzteren jetzt auch wohl als \emph{einen zur Determinante \(-\Delta\) gehörenden singulären Modul \(n^{\text{ter}}\) Ordnung.} Inzwischen ist, was man namentlich für später festhalten wolle, bei dieser Art der Benennung der singulären Moduln gar nicht ausgeschlossen, dass eine \NFolio{II}{179}und dieselbe Zahl als singulärer Modul \(n^{\text{ter}}\) Ordnung ausser zu \(-\Delta\) noch zu einer Determinante \(-t^2\Delta\) gehört. Solches wird für den Modul (5) eintreten, falls zwei ganze Zahlen \(t\), \(\varkappa'\) aus
\[t^2(4n-\varkappa^2)=4n-\varkappa'^2\]
bestimmbar sind. Bei dieser Sachlage müssen wir genauer sagen: \emph{Dem einzelnen (durch Mitangabe des zugehörigen Repräsentanten \(R_i\)) wohlcharakterisierten Nullpunkte von \(H_n(\omega)\) im Ausgangsdreieck finden wir, sofern derselbe nicht gerade \(\omega=i\) oder \(\varrho\) ist, eindeutig eine gewisse positive reducierte Form \((P, Q, R)\) einer Determinante \(-\Delta=-(4n-\varkappa^2)\) zugeordnet, und es ist zugleich das Vorzeichen der Zahl \(\varkappa\) aus den vorliegenden Verhältnissen, nämlich durch \(R_i\), eindeutig bestimmt; die fragliche Nullstelle ist der repräsentierende Punkt von \((P, Q, R)\) und der singuläre Modul der dort stattfindende Wert von \(J\).}

Liegt jetzt zweitens der fragliche Nullpunkt von \(H_n(\omega)\) bei \(\omega=i\), so können wir an Stelle der in (1) gebrauchten Substitution \(V\) ausserdem noch \(TV\) gebrauchen. Wir erhalten an Stelle des einzelnen Paars von Gleichungen (1) jetzt die zwei Gleichungssysteme:
\[\left\{\begin{aligned} R&=\begin{pmatrix} a, & -c \\ c, & a \end{pmatrix}, & c\omega^2+c&=0, \\ R'&=\begin{pmatrix} c, & a \\ -a, & c \end{pmatrix}, & -a\omega^2-a&=0, \end{aligned}\right.\tag{6}\]
und demnach die beiden Formen:
\[\left\{\begin{aligned} &(P, 0, P), & P&=c, & \varkappa&=2a, \\ &(P', 0, P'), & P'&=-a=-\frac{\varkappa}{2}, & \varkappa'&=2c=2P, \end{aligned}\right.\tag{7}\]
wobei wir nur im zweiten Falle \(P'\) und \(\varkappa'\) zugleich im Zeichen wechseln wollen, falls \(a\) und \(c\) dasselbe Vorzeichen haben. Sollen die beiden Formen (7) identisch werden, so muss \(c=\mp a\) und also \(n=2a^2\) sein; aber es unterscheiden sich dann offenbar \(\varkappa\) und \(\varkappa'\) zufolge der gerade getroffenen Verabredung im Zeichen. Also das Resultat: \emph{Dem einzelnen bei \(\omega=i\) gelegenen Nullpunkte von \(H_n(\omega)\) sind stets zwei im allgemeinen von einander verschiedene Formen \((P, 0, P)\), \((P', 0, P')\) mit bestimmten zwei zugehörigen Zahlen \(\varkappa\), \(\varkappa'\) eindeutig zugeordnet; nur falls \(n\) das Doppelte eines Quadrates ist, werden für den (eigentliche Transformation zweiter Ordnung darstellenden) Repräsentanten}
\[R=\begin{pmatrix} \sqrt{\frac{n}{2}}, & -\sqrt{\frac{n}{2}} \\ \sqrt{\frac{n}{2}}, & \sqrt{\frac{n}{2}} \end{pmatrix}\tag{8}\] \NFolio{II}{180}\emph{beide Formen identisch, während \(\varkappa\), \(\varkappa'\) zwei von Null verschiedene entgegengesetzte Zahlen sind.}

Soll endlich der von \(R(\omega)\) gelieferte Nullpunkt der Function \(H_n(\omega)\) nach \(\omega=\varrho\) fallen, so gelten für \(R\) die Bedingungen:
\[c=-b=d-a,\quad n=a^2+ac+c^2,\tag{9}\]
und an Stelle des einen Gleichungspaars (1) treten die drei Paare:
\[\left\{\begin{aligned} R&=\begin{pmatrix} a, & -c \\ c, & a+c \end{pmatrix}, & c\omega^2+c\omega+c&=0, \\ UR&=\begin{pmatrix} a+c, & a \\ -a, & c \end{pmatrix}, & -a\omega^2-a\omega-a&=0, \\ U^2R&=\begin{pmatrix} c, & a+c \\ -a-c, & -a \end{pmatrix}, & -(a+c)\omega^2-(a+c)\omega-(a+c)&=0, \end{aligned}\right.\tag{10}\]
während wir als entsprechende Formen und Zahlen \(\varkappa\):
\[\left\{\begin{aligned} &(P, P, P), & P&=c, & \varkappa&=2a+c, \\ &(P', P', P'), & \pm P'&=-a, & \pm\varkappa'&=a+2c, \\ &(P'', P'', P''), & \pm P''&=-(a+c), & \pm\varkappa''&=-a+c \end{aligned}\right.\tag{11}\]
haben; in der zweiten Reihe gelten entweder die obern oder untern Zeichen und ebenso in der dritten Reihe; die Entscheidung hierüber werden wir so treffen, dass \(P'\) und \(P''\) positiv werden. Die Discussion, wann zwei oder alle drei Formen (11) identisch werden, ist wieder leicht zu Ende geführt. Soll \(P=P'\) sein, so erfordert dies \(c=a\), da für \(c=-a\) in \(R\) eine Transformation \emph{erster} Ordnung vorläge; \(a=c\) liefert aber:
\[n=3a^2,\quad R=\begin{pmatrix} \sqrt{\frac{n}{3}}, & -\sqrt{\frac{n}{3}} \\ \sqrt{\frac{n}{3}}, & \sqrt{\frac{n}{3}} \end{pmatrix},\quad \varkappa=-\varkappa'=\sqrt{3n},\text{\Sic{k190}}\tag{12}\]
wo nun in \(R\) eine eigentliche Transformation \emph{dritter} Ordnung vorliegt. Man zeigt weiter, dass \(P=P''\) sowie \(P'=P''\) auf die nämliche Transformation zurückführt. Wir haben also zusammenfassend: \emph{Jedem wohlbestimmten, nach \(\omega=\varrho\) entfallenden Nullpunkte von \(H_n(\omega)\) sind drei gewisse reducierte Formen der Gestalt \((P, P, P)\) nebst eindeutig zugehörigen Zahlen \(\varkappa\) zugeordnet. Diese Formen sind im allgemeinen von einander verschieden; nur falls \(n\) ein dreifaches Quadrat ist, werden für die eine unter \((12)\) geschriebene Transformation zwei unter den Formen \((11)\) identisch, aber von der dritten verschieden; die zu den gleichen Formen gehörenden Zahlen \(\varkappa\) sind \(\gtrless 0\) und einander entgegengesetzt.}

\NFolio{II}{181}Jetzt ist wesentlich, dass wir die hiermit gegebene Entwicklung umkehren können: wir wählen irgend eine ganze Zahl \(\varkappa\) aus dem Bereich \(-2\sqrt{n}<\varkappa<2\sqrt{n}\), schreiben \(\Delta=4n-\varkappa^2\) und greifen eine beliebige \emph{reducierte} Form \((P, Q, R)\) der Determinante \(-\Delta\) auf. Durch Auflösung der Gleichungen (2) nach \(a\), \(b\), \(c\), \(d\) folgt alsdann:
\[R=\begin{pmatrix} \frac{-Q+\varkappa}{2}, & -R \\ P, & \frac{Q+\varkappa}{2} \end{pmatrix},\tag{13}\]
welches eine ganzzahlige Substitution der Determinante \(n\) ist. Gehört nun \(R\) nicht gerade zum Repräsentanten \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\), der bei rein quadratischem \(n\) doch fortgelassen werden sollte, so giebt (13) eine ganz bestimmte, unter den Factoren von (10) \Go{de-2-4-5-s4}{§ 4} auftretende Transformation. Indem wir jenen speciellen Fall sogleich noch besonders betrachten wollen, haben wir das Resultat: \emph{Jedes „System“ \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) liefert einen Nullpunkt von \(H_n\); zwei verschiedene Systeme liefern im allgemeinen zwei verschiedene Nullpunkte, die aber sehr wohl coincidieren können; nur liefern die Systeme \((P,\penalty300  0,\penalty300  P,\penalty300  \varkappa)\) zu je \Sp{zwei}, endlich die Systeme \((P,\penalty300  P,\penalty300  P,\penalty300  \varkappa)\) zu je \Sp{drei} denselben Nullpunkt.}

Nennen wir die Anzahl aller reducierten Formen, d. i. die \emph{Classenanzahl} für die negative Determinante \(D=-\Delta\) kurz \(\mathsf{H}(\Delta)\) und entschliessen uns, diejenigen Classen, welche reducierte Formen der Gestalten \((P, 0, P)\), \((P, P, P)\) haben, \(\frac{1}{2}\)-fach bez. \(\frac{1}{3}\)-fach zu rechnen, \emph{so haben wir als Gesamtzahl \(\nu\) der Nullstellen von \(H_n(\omega)\) im Ausgangsdreieck und damit als \Sp{Grad \(\nu\) der Gleichung \(g_n(J)=0\) der singulären Moduln \(n^{\text{ter}}\) Ordnung:}}
\[\nu=\sum_{\varkappa=0,\pm 1,\ldots}\mathsf{H}(4n-\varkappa^2),\quad -2\sqrt{n}<\varkappa<2\sqrt{n},\tag{14}\]
\emph{die Summe ausgedehnt über alle positiven und negativen ganzen Zahlen \(\varkappa\) des bezeichneten Intervalls.}

Nun die Ergänzung, welche die Formel (14) im Falle eines rein quadratischen \(n\) erfordert: Soll in diesem Falle (13) eine eigentliche Transformation erster Ordnung vorstellen, so müssen offenbar alle vier Zahlen \(P\), \(Q\), \(R\), \(\varkappa\) durch \(\sqrt{n}\) teilbar sein:
\[P=P'\sqrt{n},\quad Q=Q'\sqrt{n},\quad R=R'\sqrt{n},\quad \varkappa=0, \pm\sqrt{n}.\tag{15}\]
Für \(\varkappa=0\) ist \(\Delta=4n\) und also \((P', Q', R')\) eine reducierte Form der Determinante \(-4\). Da \(Q'\) gerade sein muss, so haben wir nach \NFolio{II}{182}I \Go{de-f-I-250}{p. 250} (Anmerkung) nur die eine Möglichkeit \(Q'=0\), was \(P'=R'=1\) zur Folge hat. Ist \(\varkappa=\pm\sqrt{n}\), so wird \((P', Q', R')\) eine reducierte Form der Determinante \(-3\); als solche findet sich einzig \((1, 1, 1)\). Wollte man also (14) ohne weiteres auf quadratisches \(n\) ausdehnen, so wären die drei Systeme
\[\left\{\begin{aligned} &(\sqrt{n}, 0, \sqrt{n}), & \varkappa&=0, \\ &(\sqrt{n}, \sqrt{n}, \sqrt{n}), & \varkappa&=\pm\sqrt{n}, \end{aligned}\right.\tag{16}\]
welche insgesamt den Betrag \(\frac{7}{6}\) für die rechte Seite von (14) liefern, zu viel gezählt. Man kann nun Formel (14) einer leichten Modification unterwerfen, durch welche diese Beschränkung ihrer Gültigkeit aufgehoben wird. Wir dehnen nämlich das Intervall für \(\varkappa\) auf \(-2\sqrt{n}\leqq\varkappa\leqq 2\sqrt{n}\) aus (was natürlich nur für quadratische \(n\) eine Neuerung ergiebt) und verstehen zugleich unter \(\mathsf{H}(0)\) den Bruch \(-\frac{1}{12}\cdot\) Es entspringt dann als allgemein gültiger Satz: \emph{Der Grad \(\nu\) der Gleichung \(g_n(J)=0\) ist:}
\[\nu=\sum_{\varkappa=0,\pm 1,\ldots}\mathsf{H}(4n-\varkappa^2)-\varepsilon^n,\quad -2\sqrt{n}\leqq\varkappa\leqq 2\sqrt{n},\text{\Sic{k191}}\tag{17}\]
\emph{wobei \(\varepsilon_n\) für quadratische \(n\) die Einheit, sonst immer die Null bedeutet.}

\SecHead{\SecMark{2-4-5-s6}{§ 6. Functionentheoretische Gradbestimmung der Gleichung gₙ(J)=0. Die Classenzahlrelationen erster Stufe}}{§ 6.}{Functionentheoretische Gradbestimmung der Gleichung \(g_n(J)=0\). Die Classenzahlrelationen erster Stufe.}
Wir können nun aber den Grad \(\nu\) der algebraischen Gleichung \(g_n(J)=0\) noch in einer anderen Art bestimmen, und diese Gradbestimmung wollen wir als eine functionentheoretische bezeichnen, insofern der Überlegung eine functionentheoretische Schlussweise zu Grunde zu legen ist. Jener Grad \(\nu\) war gleich der Anzahl einfacher Nullpunkte der Modulfunction erster Stufe \(H_n(\omega)\) im Ausgangsdreieck. Im letzteren wird aber \(H_n(\omega)\) ebenso oft unendlich als Null, und es liegen die Unendlichkeitspunkte, wie wir wissen, insgesamt bei \(\omega=i\infty\) vereint. Wir haben also annähernd
\[\lim_{\omega=i\infty}H_n(\omega)=c\cdot r^{-\nu},\tag{1}\]
wo \(c\) eine von Null verschiedene Constante ist. Den hier auftretenden Exponenten \(-\nu\) können wir nun aber durch directe Rechnung bestimmen, wie wir jetzt zeigen wollen.

Indem wir die früher (\Go{de-f-II-45}{p. 45}) für die Repräsentanten \(R_i\) zu Grunde gelegte Gestalt gebrauchen, haben wir für \(H_n(\omega)\) die Darstellung:
\NFolio{II}{183}\[H_n(\omega)=\sideset{}{'}\prod\left\{J(\omega)-J\left(\frac{A\omega+B}{D}\right)\right\},\quad AD=n,\quad 0\leqq B<D.\tag{2}\]
Die Zahlen \(A\), \(B\), \(D\) haben hier alle \(\Phi(n)\) den angegebenen Bedingungen genügenden Systeme zu durchlaufen mit der bereits in (2) angedeuteten Ausnahme, dass für rein quadratisches \(n\) das System \(A=D=\sqrt{n}\), \(B=0\) fortbleiben soll. Für den einzelnen Factor der rechten Seite von (2) gilt bei \(\omega=i\infty\) die angenäherte Darstellung:
\[12^3\left\{J(\omega)-J\left(\frac{A\omega+B}{D}\right)\right\}=r^{-1}+\cdots-e^{-\frac{2\pi iB}{D}}\cdot r^{-\frac{A}{D}}\cdots.\tag{3}\]
Derselbe wird also im Ausgangsdreieck bei \(\omega=i\infty\) \emph{einfach} unendlich, so oft \(A\leqq D\) ist (denn im Falle der Gleichheit \(A=D=\sqrt{n}\) ist ja \(e^{-\frac{2\pi iB}{D}}\) stets von 1 verschieden); für \(A>D\) wird dagegen der Factor (3) an bezeichneter Stelle unendlich im Grade \(\frac{A}{D}\cdot\) Für stehendes \(A\), \(D\) haben wir, den \(D\) zugehörigen Werten \(B\) entsprechend, jedesmal \(D\) Factoren (3) zu berücksichtigen, von denen nur im Falle \(A=D=\sqrt{n}\) ein einzelner auszulassen ist.

Aus diesen Angaben lässt sich \(\nu\) jetzt in der That leicht berechnen. Um eine bequeme Ausdrucksweise zu haben, verstehen wir unter \(\delta\) einen beliebigen Teiler von \(n\), und zwar zunächst \(\delta\leqq\sqrt{n}\); man setze dann \(A=\delta\), \(D=\frac{n}{\delta}\). Die auf diese Combination bezüglichen Factoren (3) werden insgesamt im Grade \(D=\frac{n}{\delta}\) unendlich, bez. im Grade \(\left(\frac{n}{\delta}-1\right)\) für \(\delta=\sqrt{n}\). Im ganzen werden also die Factoren (2) mit \(A\leqq D\) unendlich im Grade:
\[-\varepsilon_n+\sum_{\delta\leqq\sqrt{n}}\frac{n}{\delta},\]
wo die Summe über alle der angegebenen Bedingung genügenden Divisoren \(\delta\) von \(n\) zu führen ist und \(\varepsilon_n\) genau die nämliche Bedeutung hat wie am Schluss des vorigen Paragraphen. Ist zweitens \(\delta>\sqrt{n}\), so schreibe man wieder \(A=\delta\), \(D=\frac{n}{\delta}\); da jetzt jeder Factor (3) in\Sic{k192} Grade \(\frac{A}{D}\) unendlich wird, so kommt den Factoren der einzelnen Combination \(A\), \(D\) insgesamt der Grad \(\delta\) zu. \emph{Mithin gestattet die gesuchte Zahl \(\nu\) die Darstellung:}
\[\nu=\sum_{\delta\leqq\sqrt{n}}\left(\frac{n}{\delta}\right)+\sum_{\delta<\sqrt{n}}\delta-\varepsilon_n.\text{\Sic{k193}}\tag{4}\]

\NFolio{II}{184}Mit der rechten Seite von (4) nehmen wir nun noch eine kleine Modification vor. Selbstverständlich ist:
\[\sum_{\delta>\sqrt{n}}\frac{n}{\delta}=\sum_{\delta<\sqrt{n}}\delta,\tag{5}\]
und andererseits:
\[\sum_{\delta\leqq\sqrt{n}}\frac{n}{\delta}+\sum_{\delta>\sqrt{n}}\frac{n}{\delta}=\sum\delta=\Phi(n),\tag{6}\]
wo unter \(\Phi(n)\), wie bisher, die Summe aller Teiler der Zahl \(n\) verstanden ist. Die Formel (4) können wir also in die neuen Gestalten setzen:
\[\begin{gathered} \nu=\sum_{\delta\leqq\sqrt{n}}\frac{n}{\delta}+\sum_{\delta>\sqrt{n}}\frac{n}{\delta}+\sum_{\delta>\sqrt{n}}\delta-\sum_{\delta<\sqrt{n}}\delta-\varepsilon_n, \\ \nu=\Phi(n)+\left(\sum_{\delta>\sqrt{n}}\delta-\sum_{\delta<\sqrt{n}}\delta\right)-\varepsilon_n. \end{gathered}\]
Die in der Klammer eingeschlossene Zahl bedeutet den Überschuss der Summe derjenigen Divisoren von \(n\), die \(>\sqrt{n}\) sind, über die Summe aller derjenigen, die \(<\sqrt{n}\) sind; wir bezeichnen diesen Überschuss hinfort durch das Symbol \(\Psi(n)\):
\[\Psi(n)=\sum_{\delta>\sqrt{n}}\delta-\sum_{\delta<\sqrt{n}}\delta.\tag{7}\]
\emph{Als Grad \(\nu\) der Gleichung \(g_n(J)=0\) finden wir so endlich:}
\[\nu=\Phi(n)+\Psi(n)-\varepsilon_n.\tag{8}\]

Die ganze Zahl \(\nu\) erscheint in dieser Formel aus wesentlich anderen Elementen zusammengesetzt als am Schlusse des vorigen Paragraphen; dort war \(\nu\) eine Summe von Classenzahlen quadratischer Formen, hier ist \(\nu\) durch Teilersummen dargestellt. Daher bietet sich jetzt der Gedanke dar, \emph{durch Elimination von \(\nu\) aus beiden Formeln eine Zahlenrelation herstellen\Sic{k194}, welche die Classenzahlen an die Teilersummen knüpft.} Die entspringende Gleichung lautet:
\[\sum_{\varkappa=0,\pm 1,\ldots}\mathsf{H}(4n-\varkappa^2)=\Phi(n)+\Psi(n),\quad -2\sqrt{n}\leqq\varkappa\leqq 2\sqrt{n};\tag{9}\]
wir bezeichnen sie als \emph{Classenzahlrelation erster Stufe \(n^{\text{ter}}\) Ordnung.} Mit ihr haben wir eines derjenigen Resultate gewonnen, welche Herr \Name{Kronecker}, wie wir andeuteten, durch Betrachtung der Jacobi'schen Modulargleichungen abgeleitet hat. Das Ausführlichere hierüber werden wir erst im folgenden Kapitel auseinandersetzen, wo allgemein von Classenzahlrelationen höherer Stufe die Rede sein soll.

\NFolio{II}{185}\SecHead{\SecMark{2-4-5-s7}{§ 7. Die bei eigentlicher Transformation nter Ordnung auftretenden singulären Moduln. Betrachtung derselben im Transformationspolygon Fψ₍ₙ₎}}{§. 7.}{Die bei eigentlicher Transformation \(n^{\text{ter}}\) Ordnung auftretenden singulären Moduln. Betrachtung derselben im Transformationspolygon \(F_{\psi(n)}\).}
Wir kehren zur eigentlichen Transformation \(n^{\text{ter}}\) Ordnung und damit zur Gleichung \(f_n(J, J)=0\) zurück, deren Wurzeln die eigentlich zur \(n^{\text{ten}}\) Ordnung gehörenden singulären Moduln sind. Für das Studium derselben können wir gerade wie oben bei der Smith'schen Curve mit besonderem Vorteil das Transformationspolygon \(n^{\text{ter}}\) Ordnung verwenden. Ehe wir indessen hierauf eingehen, sind ein paar Vorfragen zu entscheiden.

Fürs erste werden wir die Frage zu untersuchen haben, welche unter den gesamten soeben bei der \(n^{\text{ten}}\) Ordnung betrachteten singulären Moduln dieser Ordnung im genaueren Sinne „eigentlich“ zuzurechnen sind. Die Formeln des vorletzten Paragraphen geben uns darüber leicht Aufschluss. Ist für ein einzelnes System \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) der grösste gemeinsame Teiler der vier Zahlen \(P\), \(Q\), \(R\), \(\varkappa\) durch \(\sigma_0\) bezeichnet, so wird \(\sigma_0\) zufolge (13) \Go{de-f-II-181}{p. 181} die vier Zahlen \(2a\), \(2d\), \(b\), \(c\) zugleich teilen. Wir haben demnach nur die beiden Möglichkeiten \(\sigma_0=1\), \(\sigma_0=2\). Da im Falle \(\sigma_0=2\) sowohl \(Q\) und \(\varkappa\), wie andrerseits \(b\) und \(c\) gerade sind, so sind notwendig \(a\) und \(d\) ungerade Zahlen, und eben deshalb dürfen \(Q\) und \(\varkappa\) nicht modulo 4 einander congruent sein. Weitere Bedingungen sind aber nicht zu erfüllen, und also haben wir die Regel: \emph{Unter allen im vorletzten Paragraphen angegebenen Systemen \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) haben wir, sofern wir uns auf eigentliche Transformation beschränken wollen, nur diejenigen mit \(\sigma_0=1\) und \(\sigma_0=2\) heranzuziehen, dabei aber unter denen mit \(\sigma_0=2\) nur solche, für welche \(Q\equiv\varkappa+2, \Mod{4}\) ist.}

Eine zweite Untersuchung beantwortet die Frage nach der Multiplicität der einzelnen Wurzeln von \(f_n(J, J)=0\). Hierbei wolle man bedenken, dass zwei Systeme \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) und \((P,\penalty300  Q,\penalty300  R,\penalty300  -\varkappa)\) mit nicht verschwindenden \(\varkappa\) zwei mit einander coincidierende Nullpunkte von \(H_n(\omega)\) liefern, und dass die beiden zugehörigen Repräsentanten gleichen Teiler \(\tau\) haben. Solche zwei Systeme liefern also, wofern sie überhaupt für \(f_n(J, J)=0\) in Betracht kommen, stets eine Doppelwurzel dieser Gleichung. Indessen sind hierbei die beiden Repräsentanten (8) und (12) \Go{de-2-4-5-s5}{§ 5} auszuschliessen, bei denen der Zeichenwechsel von \(\varkappa\) allein nicht immer auf einen neuen Nullpunkt von \(H_n\) führte. Sollen aber diese Repräsentanten „eigentliche“ Transformationen \(n^{\text{ter}}\) Ordnung vorstellen, so ist offenbar \(n=2\) bez. \(n=3\). Diese Fälle aber können wir leicht direct erledigen und schliessen sie \NFolio{II}{186}als particulär von gegenwärtiger allgemeiner Besprechung aus. Einfache Wurzeln werden wir demnach nur von den Systemen mit \(\varkappa=0\) erhalten können, und da in diesem Falle die vorhin mit \(\sigma_0\) bezeichnete Zahl direct den Teiler \(\sigma\) der Form \((P, Q, R)\) darstellt, so entspringt der Satz: \emph{Die einfachen Wurzeln von \(f_n(J, J)=0\) können höchstens von den ursprünglichen Formen der Determinante \(-\Delta=-4n\) und von den Formen des Teilers \(2\) dieser Determinante geliefert werden.}

Aber die letzteren Formen geben, durch 2 gehoben, ursprüngliche Formen der Determinante \(-n\). Sie werden also im weiteren Verfolg der Zahlen \(\Delta=4n-1\), \(=4n-4, \ldots\) (vom Factor 2 abgesehen) dann nochmals auftreten, wenn \(n=4n-\varkappa^2\) durch \emph{ganze} Zahlen \(\varkappa\) gelöst werden kann. Dies ist der Fall, wenn \(n\) ein dreifaches Quadrat ist, und wir haben dann \(\varkappa=\pm\sqrt{3n}\). Sollen aber überhaupt Formen vom Teiler 2 bei \(\Delta=4n\) für \(f_n(J, J)=0\) zur Geltung kommen, so muss, wie wir sahen, \(Q\) bei denselben das Doppelte einer ungeraden Zahl sein. Es ist also:
\[\Delta=4n=4PR-Q^2\equiv -4, \Mod{16}\text{ d. i. }n\equiv -1, \Mod{4}\]
überhaupt eine notwendige Bedingung für das Auftreten der in Rede stehenden Formen des Teilers \(\sigma=2\). Zusammenfassend wollen wir diese Resultate so aussprechen: \emph{Die einfachen Wurzeln von \(f_n(J, J)=0\) werden im allgemeinen nur von den ursprünglichen Formen der Determinante \(-4n\) geliefert. Für \(n\equiv -1\Mod{4}\) liefern auch noch die ursprünglichen Formen der Determinante \(-n\) einfache Wurzeln; ist jedoch \(n\) das Dreifache eines reinen Quadrats, so sind die zu diesen letzteren Formen gehörenden singulären Moduln dreifache Wurzeln der Gleichung \(f_n(J, J)=0\).}

Indem wir jetzt die voraufgehenden arithmetischen Entwicklungen mit unseren anschaulichen Hülfsmitteln in Beziehung setzen, verweilen wir zuvörderst einen Augenblick bei der in der \(J\)-Ebene gelegenen Smith'schen Curve \(h_n(X, Y)=0\), bez. bei der mit jener collinearen Modularcurve \(f_n(J', J)=0\)\Fn{[Der Abschluss dieses Paragraphen bringt eine neuere Untersuchung des \Sp{Herausgebers}.]}. Wir recapitulieren hier den Satz: \emph{Die zu den ambigen Classen gehörenden singulären Moduln \(J\), und nur diese, haben reelle Werte; die im Bereiche eigentlicher Transformation \(n^{\text{ter}}\) Ordnung eintretenden singulären \(J\) dieser Art werden von den reellen Zügen der Curve \(h_n=0\) ausgeschnitten.} Hierbei ist das Auftreten von Doppelwurzeln der Gleichung \(h_n(X, 0)=0\), d. i. \(f_n(J, J)=0\) aus der Gestalt der Curve \(h_n=0\) sofort verständlich. In der That \NFolio{II}{187}wurde letztere ja von der reellen \(J\)-Axe im allgemeinen in Doppelpunkten geschnitten, und nur da in einfachen, wo die Curve gegen die reelle Axe orthogonal verlief; diese letzteren Punkte liefern uns offenbar die ambigen Classen vom Teiler \(\sigma=1\) bez. 2 und der Determinante \(D=-4n\).

Der Übergang zum Transformationspolygon \(F_{\psi(n)}\) findet hier durch genau dieselbe Überlegung statt, wie vorhin in \Go{de-2-4-5-s3}{§ 3} bei den Formen positiver Determinante. Statt nämlich im Ausgangsdreieck nach einander alle \(\psi(n)\) Repräsentanten \(J'\) in Bezug auf ihr Identischwerden mit \(J\) zu untersuchen, betrachten wir einzig den Repräsentanten \(J'(\omega)=J(n\omega)\), diesen aber im gesamten Transformationspolygon \(F_\psi\). Ist an einer Stelle von \(F_\psi\) die Differenz \((J(\omega)-Jn(\omega))\)\Sic{k195} Null, so verschwindet sie „im Polygon \(F_\psi\) gemessen“ dortselbst gerade einfach; denn wäre der fragliche Nullpunkt eine mit \(\omega=i\) äquivalente Ecke, so wäre doch ersichtlich die betreffende Stelle der geschlossenen Fläche \(F_\psi\) nur von \emph{zwei} Elementardreiecken umlagert. \emph{Die Nullstellen von \(f_n(J, J)\) haben sich solcherweise im Polygon \(F_\psi\) oder auf der Fläche \(F_\psi\) dermassen verteilt, dass dortselbst keine zwei einfachen Nullstellen mehr zur Coincidenz kommen.}

Dieses Resultat ist für die ambigen Classen in Übereinstimmung mit unseren früheren Sätzen über die auf \(F_\psi\) übertragene Smith'sche Curve; die reellen Züge derselben wiesen in der That auf \(F_\psi\) keine Doppelpunkte mehr auf (cf. \Go{de-f-II-172}{p. 172}). Überhaupt aber werden wir die ambigen Classen jetzt aus den doppelt eingeteilten Polygonen \(F_\psi\) des \Go{de-2-4-5-s3}{§ 3} für jedes \(n\) sofort ablesen; ihre singulären \(\omega\) sind ja offenbar die Kreuzpunkte, in welchen die Halbkreise der Formen positiver Determinante \(n\) die Kreisbogen der beiderlei Einteilungen von \(F_\psi\) durchsetzen.

Die zu nicht-ambigen Classen gehörenden singulären \(\omega\) kommen im doppelt-geteilten Polygon \(F_\psi\) nicht mit derselben Leichtigkeit zur Evidenz. Solche Punkte werden im Innern freier oder doppelt-schraffierter Bereiche liegen und müssen natürlich immer zu vier\Sic{k196}en aus einander vermöge der Substitutionen 1, \(A\), \(W\), \(AW\) hervorgehen. Um aber diese Stellen unmittelbar aus den Figuren abzulesen, muss man sich in etwas ausgiebigerer Weise die Werteverteilung von \(J\) und \(J'\) auf \(F_\psi\) veranschaulichen, was wir hier indessen nicht ausführen können.

Jetzt sei \(z(\omega)\) eine ganz beliebige zur \(\Gamma_{\psi(n)}\) gehörende Modulfunction, die jedoch nicht bei Ausübung der Substitution \(W\) in sich übergehen soll. Dieselbe wird rational, und zwar unsymmetrisch, durch \(J'\), \(J\) darstellbar sein:
\NFolio{II}{188}\[z=R(J', J)=\frac{G_1(J', J)}{G_2(J', J)},\tag{1}\]
wobei wir rechts die rationale Function \(R\) in zwei durch einander dividierte ganze Functionen gespalten denken. Nach bekannten Grundsätzen der Theorie der algebraischen Functionen verschwinden in allen mehrfachen Punkten der Modularcurve \(f(J', J)=0\) die beiden ganzen Functionen \(G_1\), \(G_2\) zugleich. Wir können die \(G_1\), \(G_2\) aber immer so gewählt denken, dass sie in einer gewissen endlichen Reihe \emph{einfacher} Punkte der Curve \(f(J', J)=0\) nicht zugleich verschwinden. Man richte es hiernach insbesondere so ein, dass gleichzeitiges Verschwinden von \(G_1\) und \(G_2\) jedenfalls nicht in jenen Punkten der Modularcurve oder des auf dieselbe eindeutig bezogenen Polygons \(F_\psi\) eintritt, die von den oben charakterisierten einfachen Nullpunkten von \(f(J, J)=0\) herrühren. Indem wir gleich noch aus (1):
\[z'(\omega)=z\left(\frac{-1}{n\omega}\right)=R(J, J')\tag{2}\]
ableiten, ziehen wir die im Polygon \(F_\psi\) verteilten, zur \(n^{\text{ten}}\) Ordnung gehörenden singulären \(\omega\) heran. In allen solchen \(\omega\), deren zugehörige \(J\) mehrfache Wurzeln von \(f(J, J)=0\) sind, muss \(R(J', J)\) unter der Form \(\frac{0}{0}\) erscheinen, so dass wir über die zugehörigen Werte \(z\), \(z'\) aus (1) und (2) noch nichts weiter aussagen können. In allen solchen \(\omega\), deren singuläre Moduln \(J\) \emph{einfache} Wurzeln von \(f(J, J)=0\) sind, haben zufolge (1) und (2) die beiden Modulfunctionen \(z(\omega)\) und \(z'(\omega)\) einen und denselben Wert, und zwar ganz unabhängig davon, wie wir \(z(\omega)\) gewählt denken mögen. Ist \(\omega_0\) ein specieller unter diesen letzteren Punkten, und sind \(\omega_0\) und \(W(\omega_0)\) auf der geschlossenen \(F_\psi\) \emph{verschiedene} Stellen, so können wir doch offenbar \(z(\omega)\) derart gewählt denken, dass diese Function in den fraglichen beiden Stellen verschiedene Werte aufweist. Das widerspricht aber direct unserem soeben erhaltenen Resultat, dass stets \(z'(\omega_0)=z(W(\omega_0))=z(\omega_0)\) sein soll, und also folgt der Satz: \emph{Diejenigen singulären \(\omega_0\), welche zu den einfachen Wurzeln von \(f(J, J)=0\) gehören, sind, auf die geschlossene Fläche \(F_\psi\) in beschriebener Weise übertragen, dortselbst Fixpunkte für die durch \(W\) dargestellte Transformation der Fläche \(F_\psi\) in sich.}

Diese Überlegung lässt sich nun auch leicht umkehren. Ist \(\omega_0\) einer jener Fixpunkte, so ist \(W(\omega_0)\) bezüglich \(\Gamma_\psi\) mit \(\omega_0\) äquivalent:
\[-\frac{1}{n\omega_0}=\frac{\alpha\omega_0+\beta}{n\gamma_0\omega_0+\delta}\cdot\]
Der Zahlwert \(\omega_0\) berechnet sich also aus der Gleichung:
\[n\alpha\cdot\omega_0^2+n(\beta+\gamma_0)\cdot\omega_0+\delta=0,\] \NFolio{II}{189}und die zugehörigen Werte von \(\Delta\) und \(\varkappa\) sind:
\[\Delta=4n-n^2(\beta-\gamma_0)^2,\quad \varkappa=\pm n(\beta-\gamma_0).\]
Schliessen wir wieder die particulären Fälle \(n=2\), 3 aus, so folgt aus der Bedingung \(-2\sqrt{n}<\varkappa<2\sqrt{n}\) notwendig \(\beta=\gamma_0\) und also \(\Delta=4n\). Damit ist der Satz bewiesen: \emph{Ist \(n\equiv 0, 1, 2\Mod{4}\), (mit Ausnahme der particulären Fälle \(n=1\), \(2\)), so ist die Classenanzahl der ursprünglichen Formen der Determinante \(D=-4n\) gleich der Anzahl der Fixpunkte, welche die Transformation \(W\) der Fläche \(F_\psi\) in sich aufweist. Ist \(n\equiv 3, \Mod{4}\), wo wir jedoch der Kürze halber vom Falle absehen, dass \(n\) ein dreifaches Quadrat ist, so ist die Anzahl jener Fixpunkte identisch mit der Classenanzahl ursprünglicher Formen der Determinante \(D=-4n\), vermehrt um die Classenanzahl ursprünglicher Formen der Determinante \(D=-n\).} Dieser Satz schliesst sich augenscheinlich aufs directeste dem \Go{de-f-II-171}{p. 171} für die positive Determinante \(D=n\) gewonnenen Ergebnis an\Fn{Indem solcherweise zwei unter den Transformationen \(W\), \(A\), \(WA\) der Fläche \(F_\psi\) in sich eine interessante zahlentheoretische Bedeutung gewonnen haben, könnte man sich nun auch versucht fühlen, für die symmetrische Umformung \(A\) der \(F_\psi\) in sich entsprechende Überlegungen durchzuführen. Die festbleibenden Elemente dieser letzteren Transformation lassen sich durch eine naheliegende geometrische Interpretation mit den reellen Zügen der Modularcurve \(f(J', J)=0\) in Beziehung setzen; inzwischen müssen wir unterlassen, auf die arithmetische Bedeutung der hiermit gemeinten Betrachtungen näher einzugehen.}.

Die Anzahl der zu \(W\) gehörenden Fixpunkte auf \(F_\psi\) ist übrigens in niederen Fällen ohne weiteres angebbar. So oft das Geschlecht unserer Fläche \(p=0\) ist, haben wir \emph{zwei} Fixpunkte; hierher gehörige Anwendungen unseres Satzes haben wir für
\[n=4, 5, 6, 7, 8, 9, 10, 13, 16, 18, 25.\tag{3}\]
In den Fällen \(p=1\) haben wir stets \emph{vier} Fixpunkte\Fn{Man stellt nämlich \(W\) unter Gebrauch des zugehörigen Integrals erster Gattung bei zweckmässiger Wahl desselben in der transcendenten Gestalt \(u'=-u\) dar, so dass als Fixpunkte im Parallelogramm der Perioden die vier: \(u=0\), \(\frac{\omega_1}{2}\), \(\frac{\omega_2}{2}\), \(\frac{\omega_1+\omega_2}{2}\) auftreten.}; hierher gehören:
\[n=11, 14, 15, 17, 19, 20, 21, 24, 32, 36, 49.\tag{4}\]

Übrigens mögen wir zum Schlusse noch betonen, dass wir für die praktische Berechnung der in Rede stehenden singulären Moduln natürlich stets auf eine möglichst einfache Function der \(\Gamma_{\psi(n)}\) zurückgreifen. Nennen wir dieselbe gleich wieder \(z(\omega)\), so ist
\NFolio{II}{190}\[J=R'(z', z)=\frac{G_1'(z', z)}{G_2'(z', z)},\quad J'=R'(z, z')=\frac{G_1'(z, z')}{G_2'(z, z')},\tag{5}\]
und es liefert die Lösung der Gleichungen
\[G_1'(z', z)G_2'(z, z')-G_1'(z, z')G_2'(z', z)=0,\tag{6}\]
\[f'(z', z)=0,\tag{7}\]
von welchen die letztere die zwischen \(z'\) und \(z\) bestehende algebraische Relation ist, jedenfalls alle gewünschten Wertsysteme \(z'\), \(z\). Dabei werden freilich im allgemeinen auch noch weitere, unserem Probleme fremde Lösungen \(z'\), \(z\) auftreten; jedoch ist in diesem Betracht das Nähere jeweils durch eine besondere Untersuchung festzustellen.

\SecHead{\SecMark{2-4-5-s8}{§ 8. Geschichtliches über die Gleichung der eigentlich zur Determinante -Δ gehörenden singulären Moduln. Die complexe Multiplication der elliptischen Functionen}}{§ 8.}{Geschichtliches über die Gleichung der eigentlich zur Determinante \(-\Delta\) gehörenden singulären Moduln. Die complexe Multiplication der elliptischen Functionen.}
Bevor wir die Entwicklungen der voraufgehenden Paragraphen durch Beispiele illustrieren, möge an dieser Stelle noch ein kurzer Bericht erstattet werden über eine Reihe weiterer Fragen und Untersuchungen, die sich auf die singulären Moduln beziehen. Wir knüpfen etwa daran, dass für \(n\equiv 0, 1, 2\Mod{4}\) die einfachen Wurzeln von \(f_n(J, J)=0\) von den ursprünglichen Formen der Determinante \(D=-\Delta=-4n\) geliefert werden, deren Classenanzahl wir durch \(\eta(\Delta)\) bezeichnen mögen. Ist aber \((P, Q, R)\) eine \emph{ursprüngliche} Form einer beliebigen negativen Determinante \(-\Delta\), so wollen wir den zugehörigen singulären Modul \(J\left(\frac{-Q+i\sqrt{\Delta}}{2P}\right)\) als \emph{„eigentlich“ zur Determinante \(-\Delta\) gehörig} benennen. Haben wir also eine Determinante \(-\Delta\), welche einer der Bedingungen \(\Delta\equiv 0, 4, 8\Mod{16}\) genügt, so werden wir zufolge der gerade vorausgeschickten Bemerkung aus \(f_{\frac{\Delta}{4}}(J, J)\) nach bekannten Regeln das Product der \emph{einfachen} Linearfactoren absondern. Es wird eine ganze rationale Function \(g_\Delta'(J)\) vom Grade \(\eta(\Delta)\) entspringen, die gleich Null gesetzt gerade die \(\eta(\Delta)\) eigentlich zur Determinante \(\Delta\)\Sic{k197} gehörenden singulären Moduln zu Wurzeln hat. Die Zahl \(\Delta\) ist nun weiter infolge ihrer Gestalt \((4PR-Q^2)\) entweder durch 4 teilbar oder \(\equiv 1, \Mod{4}\)\Sic{k198}. In allen diesen Fällen mögen wir \(g_\Delta'(J)\) in derselben Bedeutung brauchen, wie soeben in den Fällen \(\Delta\equiv 0,\penalty300  4,\penalty300  8,\penalty300  \Mod{16}\), \emph{dass nämlich die Gleichung \(g_\Delta'=0\) die eigentlich zur Determinante \(-\Delta\) gehörenden singulären Moduln liefert.} Für die Gewinnung von \(g_\Delta'(J)\) in den noch nicht erledigten Fällen gelten alsdann folgende Regeln:

\NFolio{II}{191}Im Falle \(\Delta\equiv 12, \Mod{16}\) liefert die Absonderung der einfachen Linearfactoren aus \(f_{\frac{\Delta}{4}}(J, J)\) zunächst \(g_\Delta'(J)\cdot g_{\frac{\Delta}{4}}'(J)\); aber die Function \(f_{\frac{\Delta+4}{16}}(J, J)\) enthält offenbar \(g_{\frac{\Delta}{4}}'(J)\) und ist teilerfremd gegen \(g_\Delta'(J)\). Durch Abscheidung des gemeinsamen Bestandteils aus jenen beiden Functionen erhalten wir also \(g_\Delta'(J)\) und \(g_{\frac{\Delta}{4}}'(J)\) jedes für sich. --- Ist \(\Delta\equiv -1\Mod{4}\), so brauchen wir nur in den letzten Zeilen für das dort gemeinte \(\Delta\) jetzt \(\Delta'=4\Delta\) einzusetzen, und finden in jenem \(g_{\frac{\Delta'}{4}}'\) das jetzt gesuchte \(g_\Delta'(J)\). --- Eine Ausnahme dieser letzten Regeln findet nur statt, sobald \(\Delta\) das Dreifache eines reinen Quadrats ist: Da ist erstlich für \(\Delta\equiv 12, \Mod{16}\) \(g_\Delta'(J)\) direct das Product der einfachen Linearfactoren von \(f_{\frac{\Delta}{4}}(J, J)\); ist aber \(\Delta\equiv -1, \Mod{4}\), so ist offenbar \(g_\Delta'(J)\) das Product der \emph{dreifach} in \(f_\Delta(J, J)\) enthaltenen Linearfactoren.~---

Fassen wir zusammen, so sind es in allen Fällen \emph{rationale} Rechnungen gewesen, welche zur Kenntnis von \(g_\Delta'(J)\) führen, und also schliessen wir: \emph{Die Gleichung \(g_\Delta'(J)=0\) des Grades \(\eta(\Delta)\) weist durchgehends rationale numerische Coefficienten auf.}

Die hiermit begründete Anordnung der singulären Moduln nach den Zahlen \(\Delta\) ist wohl die am meisten naturgemässe; und es ist darum auch die Gleichung \(g_\Delta'(J)=0\) (bez. die entsprechend für den Jacobi'schen Integralmodul \(k^2\) gebildete Gleichung), welche das Interesse der Mathematiker seit lange im hohen Grade in Anspruch genommen hat. Um dies im vollen Umfange würdigen zu können, wollen wir noch kurz historisch skizzieren, in welch' interessanter Beziehung einerseits die singulären Moduln zur \emph{Multiplication der doppeltperiodischen Functionen}, andrerseits aber im speciellen die Gleichung \(g_\Delta'(J)=0\) zur \emph{Composition der quadratischen Formen} steht.

Ist \(n\) eine rationale ganze Zahl, so besitzt \(\wp(nu\,|\,\omega_1,\penalty300  \omega_2)\) als Function von \(u\) jedenfalls die Perioden \(\omega_1\), \(\omega_2\) und stellt sich deshalb als rationale Function von \(\wp(u\,|\,\omega_1,\penalty300  \omega_2)\) und \(\wp'(u\,|\,\omega_1,\penalty300  \omega_2)\) dar. Man nennt den Übergang von \(\wp(u)\) zu \(\wp(nu)\) \emph{Multiplication} von \(\wp(u)\) und bezeichnet \(n\) als den zugehörigen Multiplicator. Daran schliesst sich die Frage: Giebt es ausser den ganzen rationalen Zahlen \(n\) vielleicht noch weitere Zahlen \(\mu\), die gleichfalls in \Sp{dem} Sinne als Multiplicatoren fungieren können, dass \(\wp(\mu u)\) eine rationale Function von \(\wp(u)\) und und\Sic{k199} \(\wp'(u)\) ist? Offenbar wird dies stets und nur dann der Fall sein, wenn sowohl \(\mu\omega_1\) wie \(\mu\omega_2\) eine ganzzahlige Verbindung von \(\omega_1\), \(\omega_2\) darstellt:
\NFolio{II}{192}\[\mu\omega_1=a\omega_1+b\omega_2,\quad \mu\omega_2=c\omega_1+d\omega_2;\tag{1}\]
diese Gleichungen haben wir also zu discutieren, und zwar unter der Voraussetzung, dass \(a\), \(b\), \(c\), \(d\) in denselben ganze rationale Zahlen sind. Schreiben wir (1) in der Form
\[\left\{\begin{aligned} &(a-\mu)\omega_1+b\omega_2=0, \\ &c\omega_1+(d-\mu)\omega_2=0, \end{aligned}\right.\tag{2}\]
so ist zunächst evident, dass bei \emph{beliebig} veränderlichen \(\omega_1\), \(\omega_2\) notwendig \(b=c=0\), \(a=d=\mu\) sein muss; hier also werden wir zum elementaren, soeben erledigten Fall \(\mu=n\) zurückgeführt. Dies schliesst aber nicht aus, dass für specificierte \(\omega\) auch noch andere Lösungen von (2) eintreten können. Man mag geradezu die vier ganzen Zahlen \(a\), \(b\), \(c\), \(d\) willkürlich auswählen (wo sie dann eine Determinante \((ad-bc)\) bilden, die wir gleich wieder \(n\) nennen wollen) und es wird immer möglich sein, zwei specielle \(\mu\) nebst zugehörigen \(\omega_1:\omega_2\) anzugeben, welche (2) befriedigen. Wir haben offenbar \(\mu\) aus
\[\begin{vmatrix} a-\mu, & b \\ c, & d-\mu \end{vmatrix}=0,\quad \mu^2-\mu(a+d)+n=0\tag{3}\]
zu berechnen und finden dementsprechend unter Aufnahme unserer bisherigen Bezeichnungen \(a+d=\varkappa\), \(\Delta=4n-\varkappa^2\) u. s. w. für \(\mu\) die Werte:
\[\mu=\frac{\varkappa\pm i\sqrt{\Delta}}{2},\tag{4}\]
während sich für den zugehörigen Periodenquotienten:
\[\omega=\frac{a-d\pm i\sqrt{\Delta}}{2c}=\frac{-Q\pm i\sqrt{\Delta}}{2P}\tag{5}\]
ergiebt. Damit \(\omega\) in der positiven Halbebene liegt, müssen wir (\(c\) als positiv vorausgesetzt) \(\sqrt{\Delta}\) positiv nehmen:
\[\mu=\frac{\varkappa+i\sqrt{\Delta}}{2},\quad \omega=\frac{-Q+i\sqrt{\Delta}}{2P};\tag{6}\]
vor allem aber sieht man, dass \(n\) eine positive Zahl sein muss, während für \(\varkappa\) die Bedingung \(-2\sqrt{n}<\varkappa<2\sqrt{n}\) gültig ist. Hiermit ist voller Anschluss an die voraufgehenden Entwicklungen erreicht, und wir formulieren den Satz: \emph{Neben der gewöhnlichen Multiplication der doppeltperiodischen Functionen giebt es noch eine sogenannte complexe Multiplication derselben, deren Multiplicatoren \(\mu\) complexe Zahlen der Gestalt \((6)\) sind; aber die Multiplication vermöge des einzelnen solchen \(\mu\) tritt nicht für jeden beliebigen Wert der absoluten Invariante \(J\) ein, sie findet vielmehr einzig für die dem gerade vorliegenden \(\mu\) zugehörigen singulären Moduln \(J\left(\frac{-Q+i\sqrt{\Delta}}{2P}\right)\) statt.}

\NFolio{II}{193}Die Existenz der complexen Multiplication ist von \Name{Abel} entdeckt\Fn{Man vgl. die „\emph{Recherches sur les fonctions elliptiques}“ (§ 10), Crelle's Journal Bd. 2 und 3 (1827, 28) oder auch neue Auflage der „\emph{Gesammelten Werke}“ (Christiania 1881) p. 377.}, und was besonders bewunderungswürdig ist, Abel spricht in der genannten Abhandlung (l. c. p. 426) auch bereits die wichtigste arithmetische Eigenschaft der singulären Moduln aus, \emph{nämlich dass ihre Zahlwerte durch Wurzelziehungen aus rationalen Zahlen berechnet werden können.} Nach Abel's Entdeckung haben \Name{Jacobi}, \Name{Hermite}, \Name{Eisenstein} u. a. wiederholt das Problem der complexen Multiplication und der zugehörigen singulären Moduln berührt, inzwischen ist erst durch Hrn. \Name{Kronecker} eine vollständige Theorie dieser Moduln durchgebildet worden. Die Resultate Kronecker's sind in einer längeren Reihe kleinerer Aufsätze in den Monatsberichten der Berliner Akademie (seit 1857) veröffentlicht worden. Da es sich hier aber mehr um kurze Mitteilungen als um ausführliche Darlegung der Theorie handelt, so machte sich das Bedürfnis nach einer solchen wiederholt geltend; überdies kam noch hinzu, dass sich auch Kronecker's Untersuchungen auf den Modul \(k^2\) allein bezogen, so dass eine Umarbeitung derselben unter Zugrundelegung der absoluten rationalen Invariante \(J\) an Stelle des \(k^2\) wünschenswert erschien. Diesen Bedürfnissen sind neuerdings etwa zu gleicher Zeit die auf den in Rede stehenden Gegenstand bezüglichen Arbeiten der Herren \Name{Pick}\Fn{„\emph{Über die complexe Multiplication der elliptischen Functionen}“, Math. Ann. Bd. 25 (1885), sowie ebenda Bd. 26 (1886).} und \Name{Weber}\Fn{„\emph{Zur Theorie der elliptischen Functionen}“, Acta Math. Bd. 6 (1885) und Bd. 11 (1888).} gerecht geworden, etwas später auch die hierher gehörige Abhandlung von Hrn. \Name{Sylow}\Fn{„\emph{Sur la multiplication complexe des fonctions elliptiques}“, Liouville's Journal, 4\textsuperscript{te} Reihe Bd. 3 (1887); in den Untersuchungen Sylow's ist indessen wieder einzig der Modul \(k^2\) zu Grunde gelegt.}.

Trotzdem die in Rede stehenden Gegenstände zu den schönsten gehören, zu denen die Wechselbeziehung zwischen Modulfunctionen und Zahlentheorie bisher geführt hat, ist es doch ganz ausgeschlossen, dass wir dieselben hier in erschöpfender Weise behandeln; wir würden sonst zu weit auf rein zahlentheoretische Betrachtungen eingehen müssen. Übrigens liegt hierzu heutzutage auch um so weniger äusserer Anlass vor, als Hr. \Name{Weber} in seinem wiederholt genannten Werke über „\emph{Elliptische Functionen und algebraische Zahlen}“ unter Heranziehung ausgedehnter Entwicklungen über Arithmetik und Algebra die fragliche Seite unseres Problems allgemein zugänglich dargestellt \NFolio{II}{194}hat\Fn{Übrigens beziehen sich die Untersuchungen des Hrn. Weber l. c. keineswegs gleichmässig auf die erste Stufe, wo sich ihm bei der Berechnung der singulären Moduln \(J\) alsbald erhebliche Schwierigkeiten entgegenstellten. Das zur Überwindung derselben herangeholte Hülfsmittel ist aber nicht das oben von uns befürwortete (dass man nämlich an Stelle des Modulsystems \(J\), \(J'\) des Polygons \(F_\psi\) das denkbar einfachste System desselben stellt); vielmehr berechnet Hr. Weber vielfach die singulären Werte der Wurzeln aus \(k\), \(k'\), insbesondere aber des Moduls \(\sqrt[12]{kk'}\) (indem er von den für diese Grösse geltenden Modulargleichungen ausgeht). Auf die complexe Multiplication in ihrer Bedeutung speciell für die Moduln erster Stufe geht übrigens in allerneuester Zeit Hr. \Name{Kiepert} ein (Math. Ann. Bd. 39). --- Selbstverständlich wird für uns eine \emph{systematische Ausdehnung der Sätze des Textes auf die höheren Stufen} ein anzustrebendes Ziel sein; unter dies müssen sich dann alle jene particulären Entwicklungen über \(k^2\), \(\sqrt[12]{kk'}\) etc. unterbegreifen. Einen ersten Ansatz in dieser Richtung liefern die Entwicklungen des folgenden Kapitels über Classenzahlrelationen höherer Stufe.}. Mag es also hinreichen, wenn wir auf einige Hauptresultate aufmerksam machen:

Die \(\eta(\Delta)\) eigentlich zur Determinante \(-\Delta\) gehörenden singulären Moduln waren die Wurzeln einer algebraischen Gleichung \(g_\Delta'(J)=0\) des Grades \(\eta(\Delta)\), deren Coefficienten durchgehends rationale Zahlen sind. \emph{Diese Gleichung ist im Rationalitätsbereich der rationalen Zahlen irreducibel und bleibt irreducibel, wenn wir die Quadratwurzel aus der zugehörigen Determinante \(\sqrt{-\Delta}\) als bekannt ansehen.} Indem wir aber diese Quadratwurzel adjungieren, bekommt die Gleichung \(g_\Delta'(J)=0\) eine Galois'sche Gruppe, die in wesentlich anderer Gestalt in der Zahlentheorie seit lange bekannt ist. Wir müssen, um dies deutlich zu machen, etwas weiter ausholen.

In der von \Name{Gauss} begründeten \emph{Composition der quadratischen Formen} wird vermöge eines einfachen Algorithmus aus zwei vorgelegten binären quadratischen Formen eine dritte durch „Composition jener beiden“ erzeugt\Fn{\emph{Disquisitiones arithmeticae}, Artikel 234 oder \Name{Dirichlet-Dedekind}, \emph{Zahlentheorie} (3\textsuperscript{te} Aufl.) p. 387 u. f. Man bemerke übrigens, dass bei Gauss und Dirichlet die quadratischen Formen in der Gestalt \((a, b, c)\) und nicht in der im Texte zu Grunde liegenden Gestalt \((P, Q, R)\) zur Geltung kommen.}. Nach den Grundsätzen dieser Operation entspringt aus der Composition zweier ursprünglichen Formen \((P, Q, R)\), \((P', Q', R')\) der Determinante \(-\Delta\) wiederum eine ursprüngliche Form eben dieser Determinante, und (was besonders wichtig ist) sofern wir zwei \emph{beliebige} Formen aus \emph{bestimmten} zwei Classen componieren, erhalten wir stets eine Form aus einer \emph{bestimmten} dritten Classe. Man kann demnach von der Composition der \(\eta(\Delta)\) Classen reden; irgend zwei unter ihnen werden jedesmal durch Composition eine bestimmte dritte erzeugen, \NFolio{II}{195}und es zeigt sich insbesondere, dass diese dritte Classe unabhängig von der Reihenfolge ist, in welcher wir jene beiden ersten componieren. Hier haben wir offenbar einen längst gewohnten Begriff wiedergewonnen: \emph{Die \(\eta(\Delta)\) Classen bilden gegenüber der Composition eine Gruppe, die wir kurz als „die Gruppe der Composition“ bezeichnen; sie ist von der Ordnung \(\eta(\Delta)\) und hat die besondere Eigenschaft, dass je zwei ihrer Operationen mit einander vertauschbar sind}\Fn{Für kleine Werte der Determinante ist übrigens die Gruppe der Composition schlechtweg von cyclischer Structur; die niederste Determinante, bei welcher die Gruppe complicierteren Charakter aufweist, ist \(\Delta=243\), vergl. die in Bd. II der \Name{Gauss}'schen Werke p. 450 ff. mitgeteilte Tabelle.}.

Die Gruppe der Composition lässt sich jetzt leicht in eine Permutationsgruppe der Wurzeln von \(g_\Delta'(J)=0\) umsetzen. Man denke sich die \(\eta(\Delta)\) Classen in eine erste Anordnung gebracht, dann aber nach einander die Elemente dieser Reihe mit den \(\eta(\Delta)\) Classen componiert. So entspringen insgesamt \(\eta(\Delta)\) Permutationen jener ersten Reihe der \(\eta\) Classen oder (was auf dasselbe hinauskommt) der \(\eta(\Delta)\) Wurzeln von \(g_\Delta'=0\), und diese Permutationen bilden offenbar eine mit der Gruppe der Composition holoedrisch isomorphe Gruppe, die übrigens, wie man sieht, genau einfach transitiv ist.

Es lässt sich nun der Beweis führen, dass die Galois'sche Gruppe der Gleichung \(g_\Delta'(J)=0\) in der so gewonnenen Gruppe enthalten sein muss, sobald man \(\sqrt{-\Delta}\) als bekannt ansieht. Da aber jede nicht mit der Gesamtheit zusammenfallende Untergruppe dieser Gruppe notwendig intransitiv ist, andrerseits jedoch \(g_\Delta'=0\) auch nach Adjunction von \(\sqrt{-\Delta}\) irreducibel ist, so folgt aus bekannten Sätzen der Algebra: \emph{Die Galois'sche Gruppe der Gleichung \(g_\Delta'=0\) wird nach Adjunction von \(\sqrt{-\Delta}\) identisch mit der Gruppe der Composition.} Weiter aber hat sich so ergeben: Die Galois'sche Gruppe von \(g_\Delta'=0\) besteht aus lauter mit einander vertauschbaren Substitutionen; \(g_\Delta'(J)=0\) \emph{gehört also zu derjenigen Classe von Gleichungen, die man als Abel'sche bezeichnet.} Von den letzteren aber weiss man, dass sie durch Wurzelziehungen lösbar sind, und also entspringt bei der Natur der Coefficienten von \(g_\Delta'=0\) der Satz: \emph{Die Wurzeln von \(g_\Delta'=0\), d. i. die singulären Moduln der Determinante \(-\Delta\) lassen sich durch Wurzelziehungen aus rationalen Zahlen berechnen.} Hiermit ist jener fundamentale Satz Abel's wieder gewonnen, den wir denn auch in den nachfolgenden Beispielen bestätigt finden werden. --- Mögen die hiermit gegebenen Andeutungen die beziehungsreiche Theorie der Gleichung \(g_\Delta'=0\) für uns erledigen.

\NFolio{II}{196}\SecHead{\SecMark{2-4-5-s9}{§ 9. Specificierung der bisherigen Resultate für n=5 und n=7}}{§ 9.}{Specificierung der bisherigen Resultate für \(n=5\) und \(n=7\).}
Die Gesamtentwicklungen des gegenwärtigen Kapitels sollen hier am Schlusse desselben durch ein paar ausgeführte Beispiele verdeutlicht werden. Wir betrachten etwa zunächst den Fall \(n=5\); die ganz einfachen Fälle \(n=2\), 3, 4, von denen die beiden ersten in den voraufgehenden Paragraphen wiederholt zum Ausschluss kamen, wird man nach dem Muster der zu gebenden Darstellung leicht direct erledigen können.

Das Transformationspolygon \(F_{\psi(5)}=F_6\) ist in \Go{de-fig-1-096}{Fig. 96} (I \Go{de-f-I-635}{p. 635}) dargestellt, und das doppelt-geteilte Polygon \(F_6\) findet man hierneben in \Go{de-fig-2-005}{Fig. 5}. Es erscheint zweckmässig, die Variabele \(\omega'=W(\omega)\) gleich wieder durch \(\omega\) selbst zu bezeichnen d. h. als \(\omega\)-Teilung der \Go{de-fig-2-005}{Figur 5} diejenige mit den Doppeldreiecken 1, \(S^{\pm 1}\), \(S^{\pm 2}\), \(T\) zu verstehen; eine wesentliche Modification wird hierdurch nicht herbeigeführt, und wir gewinnen den Vorteil, dass weiterhin die reducierten Formen immer durch blosse Anwendung der Operation \(S\) gewonnen werden können.

\Figure{2-005}{Fig.~5.}
Wir fragen jetzt erstlich nach den Formen der \emph{positiven} Determinante \(D=5\). In \Go{de-fig-2-005}{Fig. 5} erblickt man erstlich den zur Hauptclasse führenden Kreis:
\NFolio{II}{197}\[x^2+y^2-5=0,\tag{1}\]
welcher links und rechts in den beiden mit \(\omega=i\) äquivalenten Stellen \((\pm 2+i)\) die Berandung des Polygons \(F_6\) erreicht. Dort wird sich unter rechtem Winkel ein zweiter Kreisbogen ansetzen, der zur rechten und linken Seite der Figur in zwei Teile zerlegt erscheint. Als Gleichung des rechter Hand liegenden Kreisbogens ergiebt eine kurze Rechnung:
\[x^2+y^2-5x+5=0.\tag{2}\]
Die bislang genannten Kreisbogen setzen sich zu einem geschlossenen System zusammen; weitere Kreisbogen aber kommen für unsere Figur nicht in Betracht, was nach den Regeln des \Go{de-2-4-5-s3}{§ 3} (\Go{de-f-II-173}{p. 173}) aus dem Umstande folgt, dass das Polygon \(F_6\) zum Geschlechte \(p=0\) gehört.

Es giebt hiernach für die positive Determinante \(D=5\) im ganzen \emph{zwei} Classen von (ursprünglichen) Formen; die eine Classe umfasst \emph{zehn} reducierte Formen, und darunter vier Hauptreducierte, die andere enthält \emph{vier} reducierte Formen, die alle Hauptreducierte sind; beide Classen sind ambig und sich selbst invers. Durch Zurückwerfung der einzelnen Kreissegmente in das Ausgangsdreieck vermöge \(S^{\pm 1}\) berechnen wir als die Hälfte der Formenperiode der Hauptclasse:
\[\begin{gathered} (1, 2, -1),\quad (1, 1, -4),\quad (1, 0, -5) \\ (1, -1, -4),\quad (1, -2, -1) \end{gathered}\]
und entsprechend für die andere Classe:
\[(2, -1, -2),\quad (2, 1, -2);\]
dort haben wir ursprüngliche Formen der \emph{ersten}, hier solche der \emph{zweiten} Art.

Um die hierher gehörigen Formen \emph{negativer} Determinanten zu erledigen, werden wir zuvörderst die Schnittpunkte der beiden Kreise (1), (2) mit den Kreisbogen der \Go{de-fig-2-005}{Figur 5} feststellen. In das Ausgangsdreieck zurückgeworfen liefern dieselben folgende sechs Punkte:
\[\begin{gathered} \omega_0=i\sqrt{5},\quad \omega_1=\frac{-1+i\sqrt{19}}{2},\quad \omega_2=2i,\quad \omega_3=\frac{-1+i\sqrt{11}}{2}, \\ \omega_4=i,\quad \omega_5=\frac{-1+i\sqrt{5}}{2}\cdot \end{gathered}\tag{3}\]
Hier haben wir die repräsentierenden Punkte für die sämtlichen reducierten ambigen Formen der Determinanten \(-20\), \(-19\), \(-16\), \(-11\), \(-4\). Für \(\Delta=20\) können nur \(\omega_0\) und \(\omega_5\) in Betracht kommen und liefern ersichtlich die Formen:
\[(1, 0, 5),\quad (2, 2, 3);\tag{4}\] \NFolio{II}{198}für \(\Delta=19\) liefert einzig der Punkt \(\omega_1\) eine Form nämlich:
\[(1, 1, 5);\tag{5}\]
weiter kommen für \(\Delta=16\) die Punkte \(\omega_2\), \(\omega_4\), für \(\Delta=11\) der Punkt \(\omega_3\) und endlich für \(\Delta=4\) allein \(\omega_4\) in Betracht; wir finden dementsprechend die Formen:
\[\left\{\begin{aligned} &(1, 0, 4),\quad (2, 0, 2), \\ &(1, 1, 3), \\ &(1, 0, 1). \end{aligned}\right.\tag{6}\]

Sollte es nun im Bereiche der in Rede stehenden Determinanten nur ambige Formen geben, so kämen für die Zahlen \(\mathsf{H}(20-\varkappa^2)\) die Werte:
\[\begin{gathered} \mathsf{H}(20)=2,\quad \mathsf{H}(19)=1,\quad \mathsf{H}(16)=1+\frac{1}{2}, \\ \mathsf{H}(11)=1,\quad \mathsf{H}(4)=\frac{1}{2}. \end{gathered}\tag{7}\]
Unter diesen Umständen hätten wir \(\sum\mathsf{H}(20-\varkappa^2)=10\) für die linke Seite der Classenzahlrelation fünfter Ordnung. In der That aber ist auch \(\Phi(5)+\Psi(5)=10\), so dass wir voraufgehend bereits alle Formclassen der in Rede stehenden negativen Determinanten charakterisiert haben.

Endlich berechnen wir die \emph{singulären Moduln}, welche zu den Classen (4), (5), (6) gehören; und zwar genügt es hier natürlich, die singulären Werte des Hauptmoduls \(\tau(\omega)\) zu berechnen\Fn{Gemeint ist hier selbstverständlich der zum Polygon der Dreiecke 1, \(T\), \(S^{\pm 1}\), \(S^{\pm 2}\) gehörende Hauptmodul \(\tau(\omega)\).}, von wo aus die zugehörigen singulären \(J\) auf Grund von Formel (11) \Go{de-f-II-61}{p. 61} hergestellt werden können. Setzen wir abgekürzt:
\[\Psi(\tau)=(\tau^2+22\tau+125)(\tau^2+4\tau-1)^2,\]
so ist nach der eben citierten Formel:
\[12^3J=\frac{\Psi(\tau)}{\tau},\quad 12^3J'=\frac{\tau}{125}\Psi\left(\frac{125}{\tau}\right).\]
Die fraglichen Werte von \(\tau\) sind also die Wurzeln von
\[125\Psi(\tau)-\tau^2\Psi\left(\frac{125}{\tau}\right)=0.\tag{8}\]
Hier spaltet sich der Factor \((\tau^2+22\tau+125)\) ab, der gleich Null gesetzt die beiden Werte \(\tau=-11\pm 2i\) liefert; offenbar finden dieselben in den beiden Punkten \(\omega=\pm 2+i\) des Polygons \(F_6\) statt. Der zurückbleibende Bestandteil von (8) ist:
\[(\tau^2+4\tau-1)^2=\left(\frac{5^6}{\tau^2}+\frac{4\cdot 5^3}{\tau}-1\right)^2.\] \NFolio{II}{199}Diese Gleichung spalten wir nunmehr unter Ausführung der Substitution \(\tau=5\sqrt{5}z\) in die beiden folgenden:
\[\begin{gathered} 5\sqrt{5}\left(z^2-\frac{1}{z^2}\right)+4\left(z-\frac{1}{z}\right)=0, \\ 125\left(z^2+\frac{1}{z^2}\right)+20\sqrt{5}\left(z+\frac{1}{z}\right)-2=0, \end{gathered}\]
welche uns die rückständigen acht Werte \(\tau\) sogleich ergeben. Bei der Frage, wie sich diese Werte \(\tau\) auf die Kreuzungspunkte der Kreise in \Go{de-fig-2-005}{Fig. 5} verteilen, wolle man bemerken, dass die beiden Kreise (1) und (2) in dem zur \(\tau\)-Ebene zusammengebogenen Polygon \(F_6\) den Kreis \(\xi^2+\eta^2=125\) liefern. Auf diesem Kreise hat man also alle fraglichen Punkte \(\tau\) zu suchen, wobei eben aus den Zahlwerten dieser \(\tau\) ihre Abfolge auf dem Kreise und damit ihre Reihenfolge auf den Kreisbogen der \(\omega\)-Halbebene sofort evident wird. Wir stellen das Resultat gleich in Gestalt der nachfolgenden Tabelle zusammen:
\[\left\{\begin{aligned} &\tau(i\sqrt{5})=5\sqrt{5}, & &\tau\left(\frac{5+i\sqrt{5}}{2}\right)=-5\sqrt{5}, \\ &\tau(\pm 1+2i)=-2\mp 11i, & &\tau(\pm 2+i)=-11\mp 2i, \\ &\tau\left(\frac{\pm 1+i\sqrt{19}}{2}\right)=7\mp 2i\sqrt{19}, & &\tau\left(\frac{\pm 3+i\sqrt{11}}{2}\right)=-9\mp 2i\sqrt{11}. \end{aligned}\right.\tag{9}\]

Im Falle \(n=7\) haben wir die Gleichungen (12) \Go{de-f-II-61}{p. 61} zu Grunde zu legen und benutzen übrigens wieder statt der gewohnten Gestalt des Polygons \(F_8\) (cf. \Go{de-fig-1-104}{Fig. 104}, I \Go{de-f-I-742}{p. 742}) diejenige, die aus ihr durch Anwendung der Modulsubstitution \(T\) hervorgeht. Ohne die doppelt-geteilte Figur hier explicite heranzuziehen, schliessen wir vielmehr wie folgt. Da auch \(n=7\) zum Geschlechte \(p=0\) gehört, so ist die in der Ebene des Hauptmoduls \(\tau\) gelegene Smith'sche Curve wieder ein Kreis, der sich hier insbesondere (nach (12) \Go{de-f-II-61}{p. 61}) zu \(\xi^2+\eta^2=49\) berechnet. Da überdies \((-1)\) quadratischer Nichtrest von 7 ist, so liefert dieser Kreis nur eine (sich selbst nicht inverse) Classe von Formen positiver Determinante (bez. zwei, wenn wir die inverse Classe besonders rechnen wollen), welche als Hauptclasse der Determinante \(D=7\) ambig sein wird. Das Polygon \(F_8\) hat zwei mit \(\omega=\varrho\) äquivalente Stellen, wo nur zwei Elementardreiecke zusammenhängen. Dort wird also der zur Hauptform \((1, 0, -7)\) gehörende Kreis die Berandung von \(F_8\) erreichen, und es schliessen sich beiderseits unter dem Winkel \(\frac{\pi}{3}\) zwei weitere Kreisbogen an, die durch die Gleichungen
\[2(x^2+y^2)\pm 14x+21=0\tag{10}\]
gegeben sind. Insgesamt liefern diese Kreisbogen für die allein \NFolio{II}{200}existierende Classe eine Periode von sieben reducierten Formen, als welche wir finden:
\[(1, 0, -7),\quad (1, \pm 1, -6),\quad (1, \pm 2, -3),\quad (2, \pm 1, -3).\tag{11}\]

Die Schnittpunkte der gekennzeichneten Kreisbogen mit den Symmetriekreisen der Teilung von \(F_8\) sind folgende vierzehn:
\[\left\{\begin{aligned} &\omega_0=i\sqrt{7},\quad \omega_\infty=\frac{7+i\sqrt{7}}{2},\quad \omega_{\pm 1}=\frac{\pm 1+3i\sqrt{3}}{2}, \\ &\omega_{\pm 2}=\pm 1+i\sqrt{6},\quad \omega_{\pm 3}=\frac{\pm 3+i\sqrt{19}}{2},\quad \omega_{\pm 4}=\pm 2+i\sqrt{3}, \\ &\omega_{\pm 5}=\frac{\pm 5+i\sqrt{3}}{2},\quad \omega_{\pm 6}=\frac{\pm 6+i\sqrt{6}}{2}\cdot \end{aligned}\right.\tag{12}\]
Auf Grund dieser Zahlwerte finden sich für die negativen Determinanten \(-\Delta=-28+\varkappa^2\) folgende reducierte ambige Formen:
\[\left\{\begin{aligned} &\Delta=28;\quad \omega_0, \omega_\infty;\quad (1, 0, 7),\quad (2, 2, 4), \\ &\Delta=27;\quad \omega_1, \omega_5;\quad (1, 1, 7),\quad (3, 3, 3), \\ &\Delta=24;\quad \omega_2, \omega_6;\quad (1, 0, 6),\quad (2, 0, 3), \\ &\Delta=12;\quad \omega_4, \omega_5;\quad (1, 0, 3),\quad (2, 2, 2), \\ &\Delta=19;\quad \omega_3;\quad (1, 1, 5);\quad \Delta=3;\quad \omega_5;\quad (1, 1, 1). \end{aligned}\right.\tag{13}\]
Auch hier giebt es nur ambige Classen, und wir lesen aus (13) ab:
\[\begin{gathered} \mathsf{H}(28)=2,\quad \mathsf{H}(27)=1+\frac{1}{3};\quad \mathsf{H}(24)=2,\quad \mathsf{H}(19)=1, \\ \mathsf{H}(12)=1+\frac{1}{3},\quad \mathsf{H}(3)=\frac{1}{3}; \end{gathered}\tag{14}\]
in der That erhalten wir so für die linke Seite der Classenzahlrelation siebenter Ordnung 14, welches auch der Wert der rechten Seite ist.

Die zu den Argumenten (12) gehörenden singulären Moduln berechnet man genau in der nämlichen Weise, wie vorhin bei \(n=5\). Unter Rücksichtnahme auf die conforme Abbildung des Polygons \(F_8\) auf die \(\tau\)-Ebene ergiebt sich:
\[\left\{\begin{aligned} &\tau(\omega_0)=7,\quad \tau(\omega_\infty)=-7,\quad \tau(\omega_{\pm 1})=\frac{11\mp 5i\sqrt{3}}{2}, \\ &\tau(\omega_{\pm 2})=\frac{-5+6\sqrt{2}\mp i\sqrt{3}(5+2\sqrt{2})}{2},\quad \tau(\omega_{\pm 3})=\frac{-5\mp 3i\sqrt{19}}{2}, \\ &\tau(\omega_{\pm 4})=\frac{-11\mp 5i\sqrt{3}}{2},\quad \tau(\omega_{\pm 5})=\frac{-13\mp 3i\sqrt{3}}{2}, \\ &\tau(\omega_{\pm 6})=\frac{-5-6\sqrt{2}\mp i\sqrt{3}(5-2\sqrt{2})}{2}\cdot\text{ ---} \end{aligned}\right.\tag{15}\]

\NFolio{II}{201}Hier, wie in (9), findet man die obigen Angaben über die arithmetische Natur der singulären Moduln bestätigt.~---

Übrigens würde eine weitere Fortsetzung dieser Einzeluntersuchungen, die wir hier abbrechen, auch bei den nächsten Werten von \(n\) keinen besonderen Schwierigkeiten begegnen. Besonders leicht möchte sich vermöge der \Go{de-fig-2-001}{Fig. 1} \Go{de-f-II-42}{p. 42}, sowie der bezüglichen Entwicklungen von \Go{de-f-II-61}{p. 61} der Fall \(n=6\) erledigen; wir überlassen indessen die Durchführung dieser Untersuchung dem Leser.

\clearpage
\UnitStart{2-4-6}{3}{IV, 6. Anwendung der Ikosaedermodulargleichungen auf die Theorie der ganzzahligen binären quadratischen Formen}{4}
\NFolio{II}{202}\ChapNo{Sechstes Kapitel.}\ChapTitle{Anwendung der Ikosaedermodulargleichungen auf die Theorie der ganzzahligen binären quadratischen Formen.}
Genau so, wie vorstehend die Modulargleichungen zwischen \(J\) und \(J'\), können wir jetzt irgendwelche Modulargleichungen höherer Stufe mit der Theorie der quadratischen binären Formen in Verbindung setzen, und insbesondere versuchen, aus ihnen \emph{Classenzahlrelationen} nach Art der im vorigen Kapitel gewonnenen Relation erster Stufe abzuleiten. Einige historische Angaben über letzteren Gegenstand mögen nunmehr am Platze sein. Wir deuteten bereits an, dass Herr \Name{Kronecker} bei seinen bezüglichen Untersuchungen die Jacobi'schen Modulargleichungen zu Grunde legte. Hierbei gewann er neben jener Relation, die wir als Relation erster Stufe bezeichneten, im Ganzen noch sieben weitere Classenzahlrelationen, welche eine entsprechende Bauart besassen, nämlich linker Hand eine Summe von Classenzahlen und rechter Hand ein Aggregat von Teilersummen aufwiesen\Fn{Vgl. die erste ausführliche Mitteilung in Crelle's Journ. Bd. 57 (1857\Sic{k200}), sowie Berliner Monatsberichte von 1857, 1862, 1875. Die ersten Mitteilungen enthalten nur Resultate, keine Beweise; wie man die letzteren zu führen hat, wurde wohl zuerst von \Name{Stephen Smith} im Teil VI seines „\emph{Report on the theory of Numbers}“ in Bd. 35 der Reports of the Britisch\Sic{k201} Association (1865) entwickelt.}. Die Versuche, durch entsprechenden Ansatz noch weitere Classenzahlrelationen zu gewinnen, blieben zunächst erfolglos\Fn{Indem wir \(J'=J\) in \(f(J', J)=0\) setzen, bilden wir so zu sagen die Resultante der Modulargleichung \(f=0\) (die dem \(n^{\text{ten}}\) Transformationsgrad entspricht) und der zur Transformation erster Ordnung gehörigen Gleichung \(J-J'=0\). Man kann entsprechend die Resultante zweier Modulargleichungen \(f=0\), \(f'=0\) betrachten, die irgendwelchen Transformationsgraden \(n\), \(n'\) zugehören; man kann auch die Discriminante der Gleichung \(f=0\) untersuchen. Letzteres ist insbesondere (für den Fall der Jacobi'schen Modulargleichungen) von \Name{Hermite} geschehen (Comptes Rendus. Bd. 49, 1859: \emph{Sur la Théorie de\Sic{k202} équations modulaires}). Inzwischen zeigte Hr. \Name{Kronecker} 1875 in den Berliner Monatsberichten (l. c.), dass die betreffende, von Hermite gefundene Relation in der That eine lineare Verbindung seiner fundamentalen acht Relationen sei.}, und es lag die \NFolio{II}{203}Auffassung nahe, dass mit den von Hrn. Kronecker gegebenen acht Gleichungen das hier zugängliche Gebiet zunächst überhaupt abgeschlossen sei\Fn{Vergl. hierzu die arithmetischen Betrachtungen, welche Hr. \Name{Kronecker} 1884 in seiner Arbeit „\emph{Über bilineare Formen mit vier Variabelen}“ (Abhandlungen der Berliner Akademie) entwickelt.}. Die allgemeine Theorie der elliptischen Modulfunctionen, wie wir sie hier vertreten, und die aus ihr fliessende Kenntnis zahlreicher neuer Formen der Modulargleichungen höherer Stufe hat diese Auffassung wesentlich erweitert. Es ist das grosse Verdienst von Hrn. \Name{Gierster}, in dieser Hinsicht die bahnbrechenden Untersuchungen geführt zu haben. In einer ersten Mitteilung in den Göttinger Nachrichten von 1879\Fn{\emph{Über Relationen zwischen Classenzahlen binärer quadratischer Formen von negativer Determinante} (später abgedruckt in Bd. 17 der Math. Annalen p. 71--73).} behandelt derselbe unter den hier in Betracht kommenden Gesichtspunkten \emph{die Modulargleichungen der regulären Körper} und erhält so neben der Classenzahlrelation erster Stufe (die hier zum ersten Male als solche explicit auftritt) je eine Reihe von Relationen zweiter, dritter, vierter, fünfter Stufe, die in arithmetischer Hinsicht durchaus coordiniert erscheinen. Bald darauf dehnte Hr. \Name{Gierster} seine Untersuchungen auf beliebige Modulargleichungen von Primzahlstufe, wie auch auf Modularcorrespondenzen aus\Fn{Vgl. die Mitteilung an die Münchener Akademie vom Febr. 1880 (abgedruckt in Math. Annalen 17), sowie die ausführlicheren Arbeiten in den Bänden 21 und 22 der Math. Annalen (1882, 83), die alle unter dem gleichen Titel (\emph{Über Relationen zwischen Classenzahlen etc.}) erschienen sind.}. Bei letzteren aber zeigte sich eine Complication. Es war nicht schwer, die in den zugehörigen Classenzahlrelationen linker Hand auftretenden Summen von Classenzahlen allgemein hinzuschreiben, dagegen fehlten die Mittel, um die auf der rechten Seite auftretenden zahlentheoretischen Functionen zu definieren. Es hängt dies mit der Schwierigkeit der allgemeinen algebraischen Darstellung der Modularcorrespondenzen zusammen, auf die wir schon hinwiesen, und deren Erledigung durch Hrn. \Name{Hurwitz} uns weiter unten im sechsten Abschnitt ausführlich beschäftigen wird. Hr. \Name{Hurwitz} ist es denn auch gewesen, wie wir später noch ausführen werden, der die in Rede stehende arithmetische Schwierigkeit zuerst principiell überwunden hat und dadurch den Ausblick auf eine unendliche Reihe von Classenzahlrelationen geöffnet hat, deren rechte Seiten freilich zahlentheoretische Functionen von steigender Compliciertheit enthalten\Fn{Vgl. die Mitteilung in den Göttinger Nachrichten vom Nov. 1883 „\emph{Zur Theorie der Modulargleichungen}“, die Arbeit „\emph{Über Relationen zwischen Classenzahlen binärer quadratischer Formen von negativer Determinante}“ in Bd. 25 der Math. Ann. (1884), endlich den Aufsatz: „\emph{Über die Classenzahlrelationen und Modularcorrespondenzen primzahliger Stufe}“ in den Sitzungsberichten der Sächsischen Ges. d. W. von 1885.}. Hr. \Name{Kronecker} hatte bereits 1875 \NFolio{II}{204}auf anderem Wege ein specielles hierher gehöriges Resultat erhalten\Fn{In den Berliner Monatsberichten.}, bei welchem rechter Hand eine Summe complexer Teiler von der Form \(a+bi\) auftritt; dasselbe rubriciert sich jetzt unter die sechzehnte Stufe; ebenso findet eine Formel ihre Bestätigung, welche Hr. \Name{Gierster} für \(n=7\), 11 auf inductivem Wege gewonnen hatte\Fn{In der bereits genannten Arbeit in Bd. 22 der Math. Annalen.}, und in der complexe Teiler von der Form \(a+b\sqrt{-7}\) resp. \(a+b\sqrt{-11}\) auftreten. --- Weitere hierher gehörige Arbeiten werden wir weiter unten anführen.

Von den ausgedehnten hiermit berührten Untersuchungen können uns hier selbstverständlich nur diejenigen beschäftigen, welche sich auf eigentliche Modulargleichungen beziehen. Und unter diesen werden wir der Kürze halber nur einen einzigen Fall herausgreifen, der uns besonders interessiert, \emph{die Modulargleichungen des Ikosaeders.} Wir haben uns oben, beim algebraischen Studium dieser Gleichungen, auf den Fall eines zu 5 relativ primen Transformationsgrades beschränkt. Die gleiche Beschränkung soll hier eingehalten werden, trotzdem Herr Gierster bereits auch den Fall der durch 5 teilbaren Transformationsgrade erledigt hat; wir werden über seine bez. Resultate noch am Schlusse des Kapitels einige Angaben machen. Übrigens übertragen wir vorab die Theorie der \Name{Smith}'schen Curve auf den vorliegenden Fall der Ikosaedermodulargleichungen.

\SecHead{\SecMark{2-4-6-s1}{§ 1. Beziehung der Modulargleichungen fünfter Stufe auf die binären quadratischen Formen positiver Determinante}}{§ 1.}{Beziehung der Modulargleichungen fünfter Stufe auf die binären quadratischen Formen positiver Determinante.}
Wenn wir die complexe \(J\)-Ebene durch die algebraische Function sechzigsten Grades \(\zeta\) auf die ikosaedrisch geteilte Kugel der Variabelen \(\zeta\) conform abbilden, so wird die Curve \(h(X, Y)=0\) der \(J\)-Ebene (\Go{de-f-II-166}{p. 166}), um mit dieser hier wieder zu beginnen, sich in eine algebraische, auf der \(\zeta\)-Kugel gelegene Curve übertragen. Jene erstere Curve war (sofern wir ihren imaginären Bestandteil mit in Betracht ziehen) collinear mit der Modularcurve, und die Modulargleichung erster Stufe für eigentliche Transformation \(n^{\text{ter}}\) Ordnung\Fn{Wir setzen hier \(n\) sogleich relativ prim gegen 5 voraus; nichts würde hindern, auch für durch 5 teilbare \(n\) entsprechende Entwicklungen anzustellen, die nur noch weniger einförmig ausfallen würden, als die Untersuchungen des Textes; auf die bez. Resultate des Hrn. \Name{Gierster} kommen wir unten zurück.} zerfällt beim gekennzeichneten \NFolio{II}{205}Übergang in 60 irreducibele Gleichungen fünfter Stufe \(f_0(\zeta',\penalty300  \zeta)=0,\penalty300  \ldots,\penalty300  f_{59}(\zeta',\penalty300  \zeta)=0\), welche alle aus einer unter ihnen dadurch entstehen, dass wir bei unverändertem \(\zeta\) auf \(\zeta'\) die Ikosaedersubstitutionen ausüben. Entsprechend muss also die auf der \(\zeta\)-Kugel gewonnene algebraische Curve reducibel werden, indem sie in die sechzig irreducibelen Curven:
\[f_0(\xi-i\eta,\quad \xi+i\eta)=0, \ldots,\quad f_{59}(\xi-i\eta,\quad \xi+i\eta)=0\tag{1}\]
zerfällt.

Von diesen Curven kommen für die Formen positiver Determinante \(D=n\) einzig die reellen Züge in Betracht; wir werden dieselben sehr leicht auf dem Ikosaeder (\Go{de-fig-1-030}{Fig. 30}, I \Go{de-f-I-105}{p. 105}) angeben können. In der That brauchen wir nur die im Ausgangsdreieck der Modulteilung gelegenen Kreissegmente der ursprünglichen Formen der Determinante \(D=n\) auf alle sechzig Doppeldreiecke des Ikosaeders abzubilden; dort werden sie sich zu lauter stetig gekrümmten Curvenzügen an einander reihen, welche die reellen Teile der Curve (1) abgeben.

Nicht jede Curve (1) weist reelle Züge auf; man möchte vielmehr sofort als Bedingung angeben, dass die linke Seite der zugehörigen Modulargleichung \(f_i(\zeta, \zeta')=0\) symmetrisch in \(\zeta'\), \(\zeta\) sein muss, und solches gilt, wie wir früher fanden, für \(n\equiv\pm 1\Mod{5}\) von fünfzehn, für \(n\equiv\pm 2\) nur von zehn unter den sechzig Modulargleichungen (cf. \Go{de-f-II-123}{p. 123} u. f.). Dies ist wirklich in Übereinstimmung mit der arithmetischen Abzählung, die wir nun für die einzelnen Fälle \(n\equiv\pm 1\), \(\pm 2\) durchführen.

Soll überhaupt eine vorgelegte eigentliche Transformation \(n^{\text{ter}}\) Ordnung einen Beitrag liefern für einen reellen Teil einer Curve (1), so muss der erste Coefficient der Transformation mit dem vierten übereinstimmen. Nun sind die sechzig zu den Gleichungen (1) gehörenden Schemata der Transformation \(n^{\text{ter}}\) Ordnung
\[R^{(i)}=\begin{pmatrix} n\alpha_i, & n\beta_i \\ \gamma_i, & \delta_i \end{pmatrix},\quad \alpha_i\delta_i-\beta_i\gamma_i\equiv 1, \Mod{5}.\tag{2}\]
Für \(n\equiv 1\) haben wir in (2) die sechzig modulo 5 incongruenten Substitutionen, und unter denselben giebt es bekanntlich fünfzehn mit \(\alpha_i\equiv\delta_i\), die den fünfzehn Symmetriekreisen der Ikosaederteilung eindeutig entsprechen. Für \(n\equiv -1\) kommen die \(R^{(i)}\) mit \(\alpha_i+\delta_i\equiv 0\) in Betracht; das sind die fünfzehn Drehungen um die Kantenhalbierungspunkte des Ikosaeders, die ihrerseits wieder auf die fünfzehn Symmetriekreise durch die Gegenüberstellung der Substitutionen:
\[\begin{pmatrix} \alpha_i, & \beta_i \\ \gamma_i, & -\alpha_i \end{pmatrix}\text{ und }\begin{pmatrix} 2\alpha_i, & -2\beta_i \\ 2\gamma_i, & 2\alpha_i \end{pmatrix}\tag{3}\] \NFolio{II}{206}in bekannter Weise eindeutig bezogen sind. Für \(n\equiv\pm 2\) kommen die Operationen mit \(\pm 2\alpha_i\equiv\delta_i\) in Betracht, und man bestimmt deren Zahl in beiden Fällen leicht zu zehn. Indessen stehen dieselben in keiner anschaulichen Beziehung zur Ikosaederteilung\Fn{In „Ikos.“ Kap. II, 2 finden übrigens beide Fälle \(n\equiv\pm 1\), \(\pm 2\) eine im Raume entwickelte geometrische Interpretation. Um diese Verhältnisse für den im Texte ausgeschlossenen Fall \(n\equiv\pm 2\) noch etwas näher anzudeuten, so werden die fünf in (7) \Go{de-f-II-140}{p. 140} gegebenen Grössen \(z_0,\penalty300  z_1,\penalty300  \ldots,\penalty300  z_4\) zu Pentaedercoordinaten des gewöhnlichen Raumes \(R_3\) gesetzt; dies ist deshalb zulässig, weil die Summe der \(z_\nu\) identisch Null ist. Man findet alsdann die zehn für \(n\equiv\pm 2\) im Texte charakterisierten Fälle durch eine Überlegung, die wir hier nicht näher ausführen können, \emph{den zehn Kanten des Coordinatenpentaeders} zugeordnet.}.

Diese Sätze gestatten unmittelbare Anwendung, wenn wir jetzt die ursprünglichen Formen einer durch 5 nicht teilbaren positiven Determinante \(D=n\) betreffs ihrer Äquivalenz bezüglich der Hauptcongruenzgruppe fünfter Stufe \(\Gamma_{60}\) untersuchen. Für zwei relativ äquivalente Formen \((a, b, c)\), \((a', b', c')\) ist dabei stets \(a'\equiv a\), \(b'\equiv b\), \(c'\equiv c\Mod{5}\) und wir werden demzufolge nicht nur von modulo 5 congruenten Formen, sondern gleich von congruenten Formclassen sprechen können. Vereinen wir alle für das einzelne \(n\) congruente Classen in eine Abteilung, so giebt es deren offenbar zehn oder fünfzehn verschiedene, je nachdem \(n\) quadratischer Nichtrest bez. Rest von 5 ist.

Im letzteren Falle können wir natürlich wieder die Beziehung zu den 15 Ikosaederkreisen herausarbeiten: Die Kreise der Modulteilung mod. 5 reduciert geben fünfzehn Typen:
\[\gamma(x^2+y^2)-2\alpha x+\beta=0,\]
und eben auf diese kommen auch die repräsentierenden Halbkreise der Formen \((a, b, c)\) mod. 5 zurück, und zwar direct bei \(n\equiv 1\), während wir bei \(n\equiv -1\) die Coefficienten der letzten Gleichung erst noch mit dem Factor 2 versehen müssen.

Wir schliessen hier etwa für \(n\equiv 1\) gleich noch folgende Besprechung an: Zeichnet man die reelle \(\zeta\)-Axe, die in \Go{de-fig-1-030}{Fig. 30} (I \Go{de-f-I-105}{p. 105}) horizontal durch die Mitte zieht, vor den übrigen Symmetriekreisen aus, so ist dadurch eine unsymmetrische Anordnung aller Kreise in vier Systeme zu bez. 1, 2, 4, 8 bedingt. Das erste System besteht einzig aus der reellen \(\zeta\)-Axe, und ihr gehört diejenige Abteilung von Formen zu, welche \(a\equiv c\equiv 0\) haben. Weiter findet man in \Go{de-fig-1-030}{Fig. 30} zwei Kreise, welche die reelle \(\zeta\)-Axe orthogonal kreuzen, und zu ihnen gehören die beiden Formabteilungen mit \(b\equiv 0\). Es folgen vier Kreise, welche die reelle Axe unter den Winkeln \(\pm\frac{\pi}{3}\) kreuzen, \NFolio{II}{207}und ihnen zugehörig vier Formabteilungen mit \(\left(\frac{b}{5}\right)=-1\). Den Schluss bilden acht Kreise, welche die reelle Axe unter den Winkeln \(\pm\frac{\pi}{5}\), \(\pm\frac{2\pi}{5}\) schneiden, und denen die acht Formabteilungen mit \(\left(\frac{b}{5}\right)=+1\) entsprechen. Es hat deshalb Interesse, auf diese Verhältnisse hingewiesen zu haben, weil wir später für \(n\equiv 1\) (sowie auch für \(n\equiv -1\)) insgesamt vier verschiedene Classenzahlrelationen fünfter Stufe kennen lernen werden, welche den gekennzeichneten vier Systemen von Ikosaederkreisen genau parallel gehen\Fn{Eine ganz entsprechende Betrachtung gilt für \(n\equiv\pm 2\) im Raume \(R_3\) des in der vorigen Note genannten Coordinatenpentaeders der \(z_\nu\). Alle zehn Kanten des Pentaeders zerfallen mit Rücksicht auf eine unter ihnen in \emph{drei} Abteilungen; die erste Abteilung wird allein von der einen gerade ausgezeichneten Kante gebildet; es reihen sich weiter sechs Kanten an, welche jene erstere schneiden; und endlich bleiben für die dritte Abteilung noch drei Kanten, welche die erste nicht treffen. Dem entspricht es, wenn wir späterhin für die fraglichen Fälle \(n\equiv\pm 2\Mod{5}\) \emph{drei} unterschiedene Classenzahlrelationen finden werden.}.

Jeder Formabteilung werden wir jetzt beim einzelnen \(n\) eine der 10 bez. 15 Curven \(f_k(\xi-i\eta, \xi+i\eta)=0\) zuweisen und übrigens die Formen der Abteilung in Classen teilen, je nachdem sie relativ äquivalent sind oder nicht. Wir haben dann ohne weiteres den Satz: \emph{Jede Abteilung enthält soviel Formclassen der positiven Determinante \(D=n\), als die zugehörige Curve \(f_k(\xi-i\eta, \xi+i\eta)=0\) reelle Züge aufweist.} Unter zwei einander inversen Classen ist hierbei natürlich immer nur eine gezählt; sich selbst inverse Classen aber treten deshalb nicht auf, weil innerhalb der \(\Gamma_{60}\) elliptische Substitutionen der Periode zwei sich nicht finden. Es würde übrigens keine Schwierigkeit haben, auf Grund des in der \(\omega\)-Halbebene gelegenen Polygons \(F_{60}\) eine Theorie der reducierten Formen und der Formenperioden zu entwickeln.

Man sieht, dass sich solcherweise die bei der ersten Stufe für die positiven Determinanten entwickelten Sätze ohne Mühe übertragen. Wichtige Ergebnisse erzielen wir indes bei dieser Übertragung erst für die Formen negativer Determinante.

\SecHead{\SecMark{2-4-6-s2}{§ 2. Überleitung zu den Classenzahlrelationen fünfter Stufe und Ansätze für ihre Berechnung}}{§ 2.}{Überleitung zu den Classenzahlrelationen fünfter Stufe und Ansätze für ihre Berechnung.}
Wie wir schon in der Einleitung zum gegenwärtigen Kapitel bemerkten, ist die wichtigste Anwendung der Modulargleichungen fünfter Stufe diejenige zur Aufstellung der Classenzahlrelationen fünfter Stufe. Was wir unter diesen Relationen zu verstehen haben werden, ist nach \NFolio{II}{208}\Go{de-2-4-6-s6}{§ 6} des vor. Kap. (\Go{de-f-II-182}{p. 182}) fast unmittelbar evident. Damals betrachteten wir die Function erster Stufe
\[H(\omega)=\sideset{}{'}\prod\left\{J(\omega)-J\left(\frac{A\omega+B}{D}\right)\right\}\tag{1}\]
und fanden durch Vergleichung ihrer Null- und Unstetigkeitspunkte im Ausgangsdreieck die Gleichung:
\[\sum_{\varkappa=0, \pm 1, \ldots}\mathsf{H}(4n-\varkappa^2)=\Phi(n)+\Psi(n),\quad -2\sqrt{n}\leqq\varkappa\leqq 2\sqrt{n},\tag{2}\]
d. i. \emph{die Classenzahlrelation erster Stufe.} Indem wir, wie soeben, auch weiterhin \(n\) als prim gegen 5 voraussetzen, führen wir in die Modulargleichung erster Stufe für \emph{erweiterte} Transformation \(n^{\text{ter}}\) Ordnung \(f(J', J)=0\) für \(J'\) und \(J\) ihre rationalen Ausdrücke in \(\zeta'\) und \(\zeta\) ein. Dabei zerfällt diese Gleichung in sechzig neue Gleichungen
\[f_0(\zeta', \zeta)=0, \ldots, f_{59}(\zeta', \zeta)=0,\]
deren linke Seiten wir uns wieder als \emph{ganze} Functionen von \(\zeta'\), \(\zeta\) geschrieben denken. Dabei ist denn zwar nicht direct \(\prod_k f_k(\zeta', \zeta)\) mit \(f(J', J)\) identisch, aber es ist nicht schwer, die hier bestehende Beziehung explicite aufzustellen. Übt man nämlich in \(f_0(\zeta', \zeta)\) auf \(\zeta'\) die 60 Ikosaedersubstitutionen aus, so entspringt durch Multiplication der sechzig Bildungen offenbar der Quotient von
\[\prod_k f_k(\zeta', \zeta)\text{ und }\{\zeta'(\zeta'^{10}+11\zeta'^5-1)\}^{5\Phi};\]
und dieser Quotient ist von \(\zeta'\) nur in der Weise abhängig, dass er bereits rational in \(J'\) ist. Durch leichte Fortsetzung dieser Schlussweise findet man:
\[f(J', J)=\frac{c\cdot\prod_k f_k(\zeta', \zeta)}{\{\zeta'(\zeta'^{10}+11\zeta'^5-1)\cdot\zeta(\zeta^{10}+11\zeta^5-1)\}^{5\Phi}},\tag{3}\]
woraus sich durch Identischsetzen von \(\zeta\) und \(\zeta'\) die Relation ergiebt:
\[c\cdot\prod_k f_k(\zeta, \zeta)=\{\zeta(\zeta^{10}+11\zeta^5-1)\}^{10\Phi}\cdot f(J, J).\tag{4}\]
Statt nun \(f(J, J)\) auf dem Polygon \(F_{60}\) in Bezug auf Verschwinden und Unendlichwerden zu untersuchen, können wir auch zu gleichem Zwecke die rechte Seite von (4) vorlegen; immer wird dabei durch bekannte Überlegung die Relation (2) entspringen, nur mit 60 multipliciert. Jetzt aber können wir auf \(F_{60}\) für jeden in (4) linker Hand auftretenden Factor \(f_k(\zeta, \zeta)\) ins einzelne die Anzahl der Nullpunkte und andrerseits diejenige der Unstetigkeitspunkte abzählen und gewinnen durch Gleichsetzung beider Anzahlen insgesamt sechzig Relationen, \NFolio{II}{209}deren Summe dann nach dem, was wir gerade vorausschickten, notwendig (2) ergeben wird. \emph{Die so entspringenden Relationen sind es nun, welche wir als Classenzahlrelationen fünfter Stufe bezeichnen.}

Keineswegs brauchen alle sechzig Relationen von einander verschieden zu sein; aber man bemerke doch, dass sie nicht alle mit einander identisch sein können. Es wird nämlich die in den Argumenten von \(\mathsf{H}\) auftretende Zahl \(\varkappa^2=(a+d)^2\) für die einzelne Relation modulo 5 reduciert einen durch das Schema von \(f_k(\zeta, \zeta)\) fest bestimmten Rest lassen. Stets also werden wir wenigstens drei Relationen zu erwarten haben, den Werten \(\varkappa^2\equiv 0\), 1, 4 entsprechend. Wir setzen sogleich hinzu, dass wir für \(\left(\frac{n}{5}\right)=-1\) auch nur drei Relationen erhalten werden, für \(\left(\frac{n}{5}\right)=+1\) dagegen vier; hier geben nämlich bei \(\varkappa^2\equiv 4n\) die für diesen Fall zur Geltung kommenden Formen \((P, Q, R)\) vom Teiler 5 zu einer besonderen Relation Anlass\Fn{Man vgl. die in geometrischer Gedankenverbindung gebrachten Angaben des vorigen Paragraphen über die Anzahl unterschiedener Classenzahlrelationen.}. Die verschiedenen bei der einzelnen Ordnung \(n\) auftretenden Relationen ergeben dann natürlich, mit geeigneten Factoren multipliciert und addiert, die Classenzahlrelation erster Stufe. \emph{Der Charakter der Classenzahlrelationen fünfter Stufe wird hiernach sein, dass \((2)\) in eine Reihe von Gleichungen dadurch gespalten wird, dass wir die \(\mathsf{H}(\Delta)\) mit modulo \(5\) congruenten \(\Delta\) immer für sich zusammenfassen.}

Indem wir auch bei allen übrigen Stufen zu analogen Ergebnissen geführt werden, wird man bemerken, dass jeder Stufenzahl \(m\) eine besondere und charakteristische Spaltung der durch (2) gegebenen Relation erster Stufe in eine Reihe von Classenzahlrelationen \(m^{\text{ter}}\) Stufe zukommt. Keineswegs wird behauptet, dass die Relationen der einen Stufe nicht aus denen anderer Stufen durch solche Zwischenentwicklungen ableitbar seien, welche tiefer auf das Wesen der Classenanzahlen eingehen. Aber man sieht, dass es undenkbar ist, durch einfache lineare Combinationen oder Vervielfachungen der Classenzahlrelationen einer einzelnen Stufe \(m\) die entsprechenden Relationen irgend einer solchen Stufe \(m'\) zu gewinnen, die nicht ein Teiler von \(m\) wäre.

Die Ansätze zur Aufstellung der Classenzahlrelationen fünfter Stufe gewinnen wir nun auf folgendem Wege: Eine einzelne unter den Modulfunctionen fünfter Stufe \(f_k(\zeta, \zeta)\) wird jedenfalls nur in den Spitzen des Polygons \(F_{60}\) unendlich werden können. Von diesen abgesehen, wir wollen dafür kurz sagen \emph{„im Innern“ des Polygons \(F_{60}\)}, \NFolio{II}{210}werden nur Nullpunkte von \(f_k(\zeta, \zeta)\) in Betracht kommen: \emph{Unsere erste Aufgabe ist, die Anzahl dieser Nullpunkte vermöge einer arithmetischen Untersuchung durch eine Classenzahlsumme darzustellen.} Wir schliessen hierbei auf Grund der Gleichung (4) wie folgt: Im vorigen Kapitel (\Go{de-f-II-181}{p. 181}) wurden uns alle einfachen Nullpunkte von \(f(J, J)\) durch die Systeme \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) geliefert, wobei die Systeme mit reducierten Formen \((P, P, P)\) zu dreien, die mit reducierten Formen \((P, 0, P)\) zu zweien denselben Nullpunkt lieferten, während im übrigen \emph{ein} Nullpunkt immer auch nur von \emph{einem} Systeme \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) herrührte. Bei der Betrachtung auf \(F_{60}\) ist die Zahl dieser Nullstellen \(\omega_0\) den 60 Doppeldreiecken von \(F_{60}\) gemäss zu versechzigfachen, und es tritt in Übereinstimmung hiermit für dieselben an Stelle der einen Gleichung
\[\omega_0=\frac{\frac{-Q+\varkappa}{2}\cdot\omega_0-R}{P\omega_0+\frac{Q+\varkappa}{2}}\]
gleich das System der sechzig Gleichungen:
\[\omega_0=V_i^{-1}\left(\frac{\frac{-Q+\varkappa}{2}\cdot V_i(\omega_0)-R}{P\cdot V_i(\omega_0)+\frac{Q+\varkappa}{2}}\right),\tag{5}\]
wo \(V_i\) ein System modulo 5 incongruenter Modulsubstitutionen durchlaufen muss. Jetzt aber ist zu untersuchen, \emph{wie wir die gesamten aus dem Ansatze \((5)\) sich ergebenden Nullpunkte der linken Seite von \((4)\) auf die \(60\) Factoren \(f_k\) verteilen müssen.} In diesem Betracht bemerke man, dass dem einzelnen Factor \(f_k\) ein gewisses Schema \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) zugehört; und in (5) liegt nun stets und nur dann ein Nullpunkt für diesen speciellen Factor \(f_k(\zeta, \zeta)\) vor, falls die auf der rechten Seite von (5) stehende Transformation \(n^{\text{ter}}\) Ordnung eben zu jenem Schema \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) gehört, d. h. falls die Congruenz besteht:
\[V_i^{-1}\begin{pmatrix} \frac{-Q+\varkappa}{2}, & -R \\ P, & \frac{Q+\varkappa}{2} \end{pmatrix}V_i\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}, \Mod{5}.\tag{6}\]
Wir haben also die Regel: \emph{Das einzelne System \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) liefert für den Factor \(f_k(\zeta, \zeta)\) vom Schema \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) gerade so viel einfache (bez. \(\frac{1}{2}\)-, \(\frac{1}{3}\)-fache) Nullpunkte, als es modulo \(5\) incongruente Substitutionen \(V_i\) giebt, welche \((6)\) befriedigen.} --- Übrigens ist infolge der Gleichberechtigung \NFolio{II}{211}der sechzig Doppeldreiecke von \(F_{60}\) gar nicht erforderlich, dass \((P, Q, R)\) hier reduciert genommen wird; vielmehr dürfen wir zur Repräsentation der betreffenden Formclasse auch eine beliebige andere Form heranziehen, deren repräsentierender Punkt in irgend einem von 1 verschiedenen Doppeldreieck des Polygons \(F_{60}\) liegt. Wir werden von diesem Umstande gelegentlich Gebrauch machen. Eine Specialbetrachtung erfordern diejenigen Fälle (6), bei denen Transformation \emph{erster} Ordnung vorliegt; wir werden dieselbe weiter unten zu erledigen haben. Für die Untersuchung der Nullpunkte der Factoren \(f_k\) im „Innern“ des Polygons ist im Vorstehenden der Ansatz vollständig gewonnen.~---

Die Untersuchung der \(f_k(\zeta, \zeta)\) \emph{in den zwölf inäquivalenten Spitzen} von \(F_{60}\) geschieht durch \emph{functionentheoretische} Überlegungen, und wir werden uns zu deren Durchführung vorab mit einer geeigneten Darstellung der \(f_k(\zeta, \zeta)\) versehen müssen. Nach Analogie von (2) \Go{de-f-II-183}{p. 183} können wir die einzelne der sechzig Modulargleichungen fünfter Stufe in die Gestalt setzen:
\[\sideset{}{'}\prod_{A, B, D}\left\{\zeta' - \zeta\left(V_k v_D\left(\frac{A\omega + 5B}{D}\right)\right)\right\} = 0; \tag{7}\]
dabei durchlaufen \(A\), \(B\), \(D\) der erweiterten Transformation gemäss alle den Bedingungen \(AD = n\), \(0 \leqq B < D\) genügenden Tripel ganzer Zahlen; \(v_D\) ist eine der Congruenz \(v_D \equiv \begin{pmatrix} D, & 0 \\ 0, & D^{-1} \end{pmatrix}\) modulo 5 genügende Modulsubstitution, und die Modulsubstitution \(V_k\) bestimmt das zur Gleichung (7) gehörende Schema der Transformation. Die linke Seite von (7) ist nun nicht direct \(f_k(\zeta', \zeta)\), sondern vielmehr der Quotient von \(f_k(\zeta', \zeta)\) und derjenigen rationalen ganzen Function von \(\zeta\), welche im Ausdruck von \(f_k(\zeta', \zeta)\) der Coefficient der höchsten Potenz von \(\zeta'\) ist. Aber diese Function von \(\zeta\) kann offenbar nur in den Spitzen verschwinden oder unendlich werden; also wird der Überschuss der Anzahl der Unstetigkeitspunkte über die Nullpunkte in den Spitzen für \(f_k(\zeta, \zeta)\) genau derselbe sein, wie für
\[\sideset{}{'}\prod_{A, B, D}\left\{\zeta(\omega) - \zeta\left(V_k v_D\left(\frac{A\omega + 5B}{D}\right)\right)\right\}, \tag{8}\]
und um diesen Überschuss ist es ja uns einzig zu thun. Es wird also gestattet sein, \emph{unsere Abzählung an dem Producte} (8) \emph{vorzunehmen.}

Aber auch diese Functionen (8) benutzen wir direct nur in dem einen Falle \(V_k = V_0 = 1\). Aus \(f_0(\zeta', \zeta) = 0\) konnten wir die 59 anderen Gleichungen doch dadurch herstellen, dass wir allein auf \(\zeta'\) die Ikosaedersubstitutionen \NFolio{II}{212}ausübten. Wir setzen demnach jetzt an Stelle der Grössen (8) die sechzig Functionen fünfter Stufe:
\[h_k(\omega) = \sideset{}{'}\prod_{A, B, D}\left\{\zeta(V_k(\omega)) - \zeta\left(v_D\left(\frac{A\omega + 5B}{D}\right)\right)\right\} \tag{9}\]
und merken uns übrigens sogleich als das zu (9) gehörige Schema der Transformation \(nV_k^{-1}\) an. Indem wir nun aber die Producte (9) der Untersuchung in den Spitzen unterwerfen, wird dadurch, wie man wieder leicht überblickt, im schliesslichen Resultat unserer Abzählung keinerlei Modification bewirkt. Zur grösseren Deutlichkeit schreiben wir noch \(V_k\) ausführlich und benutzen die wohlbekannte Wirkung von \(v_D\) auf \(\zeta\). \emph{So gewinnen wir endlich als explicite Gestalt der in den Spitzen zu untersuchenden Modulfunctionen fünfter Stufe:}
\[\begin{gathered} h_k(\omega) = \sideset{}{'}\prod_{A, B, D}\left\{\zeta\left(\frac{\alpha_k\omega + \beta_k}{\gamma_k\omega + \delta_k}\right) - \left(\frac{D}{5}\right) \cdot \zeta^{\left(\frac{D}{5}\right)}\left(\frac{A\omega + 5B}{D}\right)\right\}, \\ R^{(k)} \equiv \begin{pmatrix} n\delta_k, & -n\beta_k \\ -\gamma_k, & \alpha_k \end{pmatrix}. \end{gathered} \tag{10}\]

Endlich sind noch ein paar specielle Bemerkungen hinzuzusetzen: Bei \emph{rein quadratischen \(n\)} rechnen wir hier im Gegensatz zu der bei der ersten Stufe befolgten Massnahme den Factor
\[\left\{\zeta(V_k(\omega)) - \zeta\left(\frac{\sqrt{n}\,\omega}{\sqrt{n^{-1}}}\right)\right\} \tag{11}\]
im allgemeinen mit; derselbe wird in der That nur für
\[V_k \equiv \begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n^{-1}} \end{pmatrix}, \quad R^{(k)} \equiv \begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix} \tag{12}\]
identisch verschwinden. Demgemäss sehen wir einzig für dieses Schema vom Factor (11) ab, was wir in den Productzeichen der voraufgehenden Formeln durch den oberen Index andeuteten. Zufolge dieser Sachlage müssen wir nun auch bei der an (6) anknüpfenden arithmetischen Abzählung alle diejenigen Fälle mitzählen, bei denen \emph{eigentliche Transformation erster Ordnung} vorliegt. Es ist nämlich hierbei zu betonen, dass für das besondere Schema \(\begin{pmatrix} a,\penalty300  & b \\ c,\penalty300  & d \end{pmatrix} \equiv \begin{pmatrix} \sqrt{n},\penalty300  & 0 \\ 0,\penalty300  & \sqrt{n} \end{pmatrix}\) überhaupt keine Lösungen \(V_i\) von (6) eintreten. Denn wir wissen schon aus den Entwicklungen von \Go{de-2-4-5-s5}{§ 5} des vorigen Kapitels, dass für den in Rede stehenden Fall die linke Seite von (6), durch \(\sqrt{n}\) gehoben, eine der beiden Gestalten \(V_i^{-1}TV_i\), \(V_i^{-1}UV_i\) aufweist; aber keine von beiden kann \(\equiv 1\), mod. 5 sein. Dass übrigens die zur Geltung kommenden \NFolio{II}{213}Ordnungen 1 von (6) aus die zwei möglicherweise in das Innere von \(F_{60}\) entfallenden Nullpunkte von (11) in richtiger Multiplicität geben, verfolgt man leicht ins einzelne\Fn{Man muss dabei benutzen, dass die Operation \(T\) innerhalb der \(G_{60}\) im ganzen mit vier Substitutionen vertauschbar ist, \(U\) aber mit dreien.}. Merken wir uns also, \emph{dass auf Grund unserer Verabredung nach Durchführung der arithmetischen Abzählung der Nullpunkte auch für rein quadratische \(n\) keinerlei Abzug anzubringen ist.}

Die solcherweise begründeten Ansätze bringen wir nun im Laufe der nächsten Paragraphen zur Erledigung.

\SecHead{\SecMark{2-4-6-s3}{§ 3. Arithmetische Abzählung der im Innern von F₆₀ gelegenen Nullpunkte der h(ω)}}{§ 3.}{Arithmetische Abzählung der im Innern von \(F_{60}\) gelegenen Nullpunkte der \(h(\omega)\).\Fn{Für §§ 3 und 5 sind dem Herausgeber neben der \Name{Gierster}'scher\Sic{k203} Arbeit in Bd. 20\Sic{k204} der Math. Annalen insbesondere die einleitenden Paragraphen der bereits auf p. 203 genannten \Name{Hurwitz}'schen Arbeit in Bd. 25 der Math. Annalen massgeblich gewesen.}}
Um im Anschluss an Formel (6) des vorigen Paragraphen die Abzählung der im Innern des Polygons gelegenen Nullpunkte durchzuführen, schreiben wir ausführlich \(V_i^{-1} = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\), sowie
\[\frac{-Q + \varkappa}{2} = a_1, \quad -R = b_1, \quad P = c_1, \quad \frac{Q + \varkappa}{2} = d_1, \tag{1}\]
so dass die citierte Formel die Gestalt annimmt:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} a_1, & b_1 \\ c_1, & d_1 \end{pmatrix} \equiv \begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \Mod{5}. \tag{2}\]
Hierbei haben wir uns das Schema \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) als fest gegeben zu denken, während nach einander alle Systeme \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) mit \(\Delta = 4n - \varkappa^2 > 0\) einzusetzen sind, wobei dann jedesmal die Anzahl incongruenter Substitutionen \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) aus (2) zu bestimmen ist. Man schreibe jetzt erstlich, indem man unter \(e\) entweder \(+1\) oder \(-1\) versteht, an Stelle von (2) ausführlich:
\[\left\{\begin{aligned} \alpha a_1 + \beta c_1 &\equiv e(\alpha a + \gamma b), \\ \alpha b_1 + \beta d_1 &\equiv e(\beta a + \delta b), \\ \gamma a_1 + \delta c_1 &\equiv e(\alpha c + \gamma d), \\ \gamma b_1 + \delta d_1 &\equiv e(\beta c + \delta d), \\ \alpha\delta - \beta\gamma &\equiv 1, \end{aligned}\right\} \Mod{5}. \tag{3}\]

\NFolio{II}{214}Jetzt unterscheide man die beiden Fälle, dass der Teiler \(\sigma\) von \((P, Q, R)\) \emph{prim gegen} 5 oder \emph{durch} 5 \emph{teilbar} ist.

Im ersteren Falle, den wir zunächst behandeln, dürfen wir \((P, Q, R)\) als repräsentierende Form ihrer Classe so gewählt denken, dass \(P = c_1\) selbst prim gegen 5 ist. Alsdann folgt für \(\beta\) und \(\delta\) aus der ersten und dritten Formel (3):
\[\left\{\begin{aligned} \beta &\equiv e(\alpha a + \gamma b) \cdot c_1^{-1} - \alpha a_1 \cdot c_1^{-1}, \\ \delta &\equiv e(\alpha c + \gamma d) \cdot c_1^{-1} - \gamma a_1 \cdot c_1^{-1}, \end{aligned}\right. \tag{4}\]
und durch Einsetzung dieser Werte in die drei andern Congruenzen (3):
\[\left\{\begin{aligned} \{(a_1 + d_1) - e(a + d)\}(a\alpha + b\gamma) &\equiv 0, \\ \{(a_1 + d_1) - e(a + d)\}(c\alpha + d\gamma) &\equiv 0, \\ c\alpha^2 + (d - a)\alpha\gamma - b\gamma^2 &\equiv ec_1. \end{aligned}\right. \tag{5}\]
Da \(n\) prim gegen 5 ist, so erfordern die ersten beiden Congruenzen (5) notwendig \(a_1 + d_1 \equiv e(a + d)\) und kommen damit beide zur Erledigung. Insgesamt ersetzen wir also die fünf Congruenzen (3) durch die vier mit ihnen gleichwertigen:
\[\left\{\begin{aligned} &a_1 + d_1 \equiv e(a + d), \\ &c\alpha^2 + (d - a)\alpha\gamma - b\gamma^2 \equiv ec_1, \\ &\beta \equiv e(\alpha a + \gamma b) \cdot c_1^{-1} - \alpha a_1 \cdot c_1^{-1}, \\ &\delta \equiv e(\alpha c + \gamma d) \cdot c_1^{-1} - \gamma a_1 \cdot c_1^{-1}, \end{aligned}\right\}, \Mod{5}, \tag{6}\]
die wir weiter unten des näheren zu discutieren haben.

Ist nun zweitens \((P, Q, R)\) vom Teiler 5, so ist \(a_1 \equiv d_1\), \(b_1 \equiv c_1 \equiv 0\), und da zugleich \(\Delta = 4n - (a_1 + d_1)^2 \equiv 0\) ist, so ist in diesem Falle notwendig:
\[a_1 \equiv d_1 \equiv \pm\sqrt{n}, \quad b_1 \equiv c_1 \equiv 0, \Mod{5}. \tag{7}\]
Die Congruenzen (3) liefern demgemäss für diesen Fall:
\[\left\{\begin{aligned} \alpha a + \gamma b &\equiv e\alpha\sqrt{n}, \\ \beta a + \delta b &\equiv e\beta\sqrt{n}, \\ \alpha c + \gamma d &\equiv e\gamma\sqrt{n}, \\ \beta c + \delta d &\equiv e\delta\sqrt{n}, \\ \alpha\delta - \beta\gamma &\equiv 1 \end{aligned}\right\}, \Mod{5}.\text{\Sic{k205}\Sic{k206}\Sic{k207}\Sic{k208}} \tag{8}\]

Bei der Discussion der Congruenzen (6) und (8) unterscheiden wir die nachfolgenden \emph{drei} Fälle:

\NFolio{II}{215}I. \(\Delta\) \emph{relativ prim gegen} 5,

II. \(\Delta \equiv 0\), \emph{aber wenigstens eine der Zahlen \(b\), \(c\) prim gegen} 5,

III. \(\Delta \equiv 0\), \(b \equiv c \equiv 0\), \(a \equiv d \equiv \pm\sqrt{n}\). Im dritten Fall haben wir gleich noch die Congruenz \(a \equiv d \equiv \pm\sqrt{n}\) hinzugesetzt, deren Gültigkeit man leicht bestätigt; in der That liest man sie aus (8) unmittelbar ab, während sie sich aus (6) unter Rücksicht auf \(\Delta \equiv 4n - (a + d)^2 \equiv 0\), \(ad \equiv n\) ergiebt. Übrigens sieht man leicht, dass die Congruenzen (8) nur im Falle III bestehen können, und umgekehrt folgert man für den Fall III sofort aus (3) die Congruenzen (7). \emph{Zum Falle III gehören also die Formen \((P, Q, R)\) des Teilers \(5\) und nur diese}\Fn{Natürlich tritt III nur für \(\left(\frac{n}{5}\right) = +1\) ein und wird uns da die besondere Classenzahlrelation liefern, welche wir vorhin (\Go{de-f-II-206}{p. 206}) der reellen \(\zeta\)-Axe zugeordnet dachten.}.

\Sp{Discussion des Falles} I. Hier hat man das Schema \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) von \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) verschieden und zwar dergestalt zu wählen, dass nicht \((a + d)^2 \equiv 4n\) wird. Alsdann ist nach \((6_1)\) die Zahl \(\varkappa \equiv e(a + d)\) auszuwählen; sie ist also auf eine bez. zwei Zahlclassen modulo 5 eingeschränkt, je nachdem \(a + d \equiv 0\) ist oder nicht. Im letzteren Falle ist \(e\) durch \(\varkappa\) mitbestimmt, im ersteren wolle man sich die nachfolgende Betrachtung sowohl für \(e = +1\) wie für \(e = -1\) durchgeführt denken. Nach Bestimmung von \(\varkappa\), \(e\) wähle man nunmehr aus der einzelnen Classe der Determinante \(-\Delta = -(4n - \varkappa^2)\) eine geeignete Form \((P, Q, R)\) und löse die Congruenz \((6_2)\) d. i.
\[c\alpha^2 + (d - a)\alpha\gamma - b\gamma^2 \equiv eP, \Mod{5}. \tag{9}\]
Wir werden sogleich noch zeigen, dass die Gesamtheit incongruenter Lösungen \(\alpha\), \(\gamma\) (sofern wir \(-\alpha\), \(-\gamma\) und \(\alpha\), \(\gamma\) nicht als verschieden ansehen)
\[\frac{1}{2}\left[5 - \left(\frac{\Delta}{5}\right)\right] \tag{10}\]
ist. Vorab folgere man weiter, dass für jede Lösung \(\alpha\), \(\gamma\) die beiden letzten Congruenzen (6) eindeutig ein zugehöriges Paar \(\beta\), \(\delta\) liefern. \emph{Im Falle I finden wir also als Gesamtzahl \(\nu\) aller gesuchten Nullpunkte:}
\[\nu = \frac{1}{2}\left[5 - \left(\frac{\Delta}{5}\right)\right] \cdot \sum_{\varkappa \equiv \pm(a + d)} \mathsf{H}(4n - \varkappa^2), \tag{11}\]
\emph{wobei die ganze Zahl \(\varkappa\) ausser durch die bereits in} (11) \emph{angedeutete Congruenz noch auf das Intervall eingeschränkt ist:}
\NFolio{II}{216}\[-2\sqrt{n} < \varkappa < 2\sqrt{n}.\]
Wir betonen noch, dass auch für \(a + d \equiv 0\) beide Vorzeichen \(\varkappa \equiv \pm(a + d)\) besonders zu zählen sind, weil doch hier neben \(e = +1\) noch \(e = -1\) zur Geltung kommen muss.

Nachträglich ist noch zu zeigen, dass die Anzahl der verschiedenen Lösungen von (9) wirklich durch (10) gegeben ist. Haben wir aber \(b \equiv c \equiv 0\), so ist \(\Delta \equiv -(a - d)^2\) quadratischer Rest, und in der That liefert \((d - a)\alpha\gamma \equiv eP\) in Übereinstimmung mit (10) zwei verschiedene Lösungen \(\alpha\), \(\gamma\). Sind nicht beide Zahlen \(b\), \(c\) durch 5 teilbar, so sei etwa \(c\) prim gegen 5 (falls nur \(b\) prim gegen 5 ist, gestaltet sich die Überlegung ganz analog). Wir finden dann:
\[c\alpha \equiv \frac{a - d}{2} \cdot \gamma \pm \sqrt{ecP\left(1 + \frac{e\Delta}{cP} \cdot \gamma^2\right)}, \tag{12}\]
und hier ist \(\gamma\) stets nur so zu wählen, dass \(\left(1 + \frac{e\Delta}{cP} \cdot \gamma^2\right)\) im quadratischen Charakter mit \(cP\) übereinstimmt oder durch 5 teilbar wird. Die Einzeldiscussion dieser Forderung führt für \(\Delta \equiv \pm 1\) auf zwei, für \(\Delta \equiv \pm 2\) aber auf drei wesentlich verschiedene Lösungen \(\alpha\), \(\gamma\), abermals in Übereinstimmung mit (10).

\Sp{Discussion des Falles} II. Haben wir ein Schema, für welches \((a + d)^2 \equiv 4n\) ist, während nicht beide Zahlen \(b\), \(c\) durch 5 teilbar sind, so liegen der Fall II und damit die Congruenzen (6) vor. Es folgt erstlich \(\varkappa \equiv e(a + d) \equiv \pm 2\sqrt{n}\), so dass mit richtig gewähltem \(\varkappa\) stets auch \(e\) bestimmt ist. Die zweite Congruenz (6) nimmt, je nachdem \(b\) oder \(c\) prim gegen 5 ist, die erste oder zweite der Gestalten
\[\left\{\begin{aligned} \left(b\gamma - \frac{d - a}{2}\alpha\right)^2 &\equiv ebP \\ \left(c\alpha + \frac{d - a}{2}\gamma\right)^2 &\equiv ecP \end{aligned}\right\} \Mod{5}\text{\Sic{k360}} \tag{13}\]
an, und man zieht daraus als notwendige Bedingung:
\[\left(\frac{P}{5}\right) = \left(\frac{b}{5}\right), \text{ bez. } \left(\frac{P}{5}\right) = \left(\frac{c}{5}\right). \tag{14}\]
Sind übrigens \(b\) und \(c\) prim gegen 5, so folgt aus \((a + d)^2 \equiv 4(ad - bc)\) sehr leicht, dass \(b\) und \(c\) im quadratischen Charakter mod. 5 übereinstimmen.

Nun zeigt man bei Gelegenheit der Einteilung der quadratischen Formen in Geschlechter\Fn{Cf. \Name{Dirichlet-Dedekind}, \emph{Zahlentheorie} p. 313 (3. Aufl.).}, dass in der einzelnen Classe für \emph{alle} Formen \NFolio{II}{217}mit nicht durch 5 teilbaren ersten Coefficienten \(P\) die Werte der Legendre'schen Zeichen \(\left(\frac{P}{5}\right)\) übereinstimmend ausfallen. Sind alle \(\left(\frac{P}{5}\right) = +1\), so mögen wir die betreffende Classe als eine solche vom Charakter \(+1\) bezeichnen, im anderen Falle als eine vom Charakter \(-1\). Je nachdem \(b\) bez. \(c\) Rest oder Nichtrest ist, dürfen wir nur Formen vom Charakter \(+1\) resp. \(-1\) zulassen. Für jede brauchbare Form liefert aber (13), wie man sofort abzählt, im ganzen \emph{fünf} verschiedene Lösungen \(\alpha\), \(\gamma\). \emph{Ist also bei einem durch \(5\) teilbaren \(\Delta\) \(\mathsf{H}_{+1}(\Delta)\) die Anzahl der Classen vom Charakter \(+1\), \(\mathsf{H}_{-1}(\Delta)\) dagegen die Anzahl der Classen vom Charakter \(-1\), so findet sich im Falle II als Gesamtzahl \(\nu\) der abzuzählenden Nullpunkte bez.}
\[\left\{\begin{aligned} \nu &= 5\sum_{\varkappa \equiv \pm 2\sqrt{n}} \mathsf{H}_{+1}(4n - \varkappa^2) \\ \nu &= 5\sum_{\varkappa \equiv \pm 2\sqrt{n}} \mathsf{H}_{-1}(4n - \varkappa^2) \end{aligned}\right\}, \quad -2\sqrt{n} < \varkappa < 2\sqrt{n}, \tag{15}\]
\emph{je nachdem \(b\) bez. \(c\) Rest oder Nichtrest von \(5\) ist.}

\Sp{Discussion des Falles} III. Bei dem nun allein noch bleibenden Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) liefern die Congruenzen (8) für \(e\) den Wert 1 und sind damit von selbst für alle sechzig incongruenten Substitutionen erfüllt. Die Zahl \(\varkappa\) ist wieder \(\equiv \pm 2\sqrt{n}\) zu wählen, und es kommen hier gerade die gesamten Formen der Determinante \(-\frac{4n - \varkappa^2}{25}\) (so oft dies eine ganze Zahl ist) zur Geltung, falls wir diese Formen erst noch mit dem Factor 5 multipliciert denken. Wir sehen sofort: \emph{Die Gesamtzahl der im Falle III im Innern des Polygons abzuzählenden Nullpunkte ist:}
\[\nu = 60\sum_{\varkappa \equiv \pm 2\sqrt{n}} \mathsf{H}\left(\frac{4n - \varkappa^2}{25}\right), \quad -2\sqrt{n} < \varkappa < 2\sqrt{n}, \tag{16}\]
\emph{wobei noch hinzuzusetzen ist, dass alle \(\mathsf{H}\) mit nicht ganzzahligen Argumenten den Wert Null haben sollen.}

Hiermit ist die arithmetische Abzählung zur vollen Erledigung gebracht.

\NFolio{II}{218}\SecHead{\SecMark{2-4-6-s4}{§ 4. Erster Teil der functionentheoretischen Untersuchung der hi(ω) in den Polygonspitzen}}{§ 4.}{Erster Teil der functionentheoretischen Untersuchung der \(h_i(\omega)\) in den Polygonspitzen.}
Auch bei der functionentheoretischen Untersuchung der Grössen:
\[\begin{gathered} h_i(\omega) = \sideset{}{'}\prod_{A, B, D}\left\{\zeta\left(\frac{\alpha_i\omega + \beta_i}{\gamma_i\omega + \delta_i}\right) - \left(\frac{D}{5}\right) \cdot \zeta^{\left(\frac{D}{5}\right)}\left(\frac{A\omega + 5B}{D}\right)\right\}, \\ \begin{pmatrix} a, & b \\ c, & d \end{pmatrix} \equiv \begin{pmatrix} n\delta_i, & -n\beta_i \\ -\gamma_i, & \alpha_i \end{pmatrix} \end{gathered} \tag{1}\]
in den zwölf inäquivalenten Polygonspitzen \(\omega = \frac{\alpha}{\gamma}\) haben wir eine Reihe von Fallunterscheidungen zu treffen.

Wir betrachten in diesem Paragraphen nur erst die Spitzen:
\[\frac{\alpha}{\gamma} \equiv i\infty, \quad \frac{2}{5}, \quad -\frac{\delta_i}{\gamma_i}, \quad -\frac{2\delta_i}{2\gamma_i}; \tag{2}\]
sie allein sind es, in denen das erste oder zweite Glied im einzelnen Factor von (1) zu verschwinden oder unendlich zu werden vermag, und zwar liefern die ersten beiden Spitzen (2) jeweils für die zweiten Glieder der Factoren (1) die Null- und Unstetigkeitspunkte, die dritte und vierte Spitze (2) aber entsprechend für die ersten Glieder. Die Multiplicität des Unendlichwerdens von \(h_i\) in der einzelnen Spitze (2) ist natürlich immer im Polygon \(F_{60}\) zu messen; Unstetigkeitspunkte negativer Ordnung sind selbstverständlich Nullpunkte. --- Des weiteren sondern wir hier die Fälle \(c \equiv -\gamma_i \equiv 0 \Mod{5}\), wo die vier Spitzen (2) zu Paaren coincidieren, von den anderen \(c \gtrless 0 \Mod{5}\). Mit den letzteren Fällen, bei denen in (2) vier unterschiedene Spitzen vorliegen, beginnen wir.

Für \(c \equiv -\gamma_i \gtrless 0\) nimmt (1) bei \(\omega = i\infty\) angenähert die Form an:
\[h_i = \prod\left\{\zeta\left(\frac{\alpha_i}{\gamma_i}\right) - \left(\frac{D}{5}\right)e^{\frac{2i\pi B}{D} \cdot \left(\frac{D}{5}\right)} \cdot r^{\left(\frac{D}{5}\right)\frac{A}{5D}}\right\}; \tag{3}\]
alle Factoren mit \(\left(\frac{D}{5}\right) = +1\) sind endlich und von Null verschieden, diejenigen mit \(\left(\frac{D}{5}\right) = -1\) dagegen unendlich wie \(r^{-\frac{A}{5D}}\). Verstehen wir also unter \(C\) bis auf weiteres immer irgend welche endliche, nicht-verschwindende Constante und erinnern uns übrigens, dass bei stehendem \(A\), \(D\) die Zahl \(B\) über ein Restsystem modulo \(D\) auszudehnen ist, so folgt:
\[h_i = C \cdot \prod_{A, B, D} r^{\frac{A}{5D} \cdot \frac{1}{2}\left\{\left(\frac{D}{5}\right) - 1\right\}} = C \cdot r^{-\frac{1}{10}\sum\limits_A\left\{A - \left(\frac{D}{5}\right)A\right\}}. \tag{4}\] \NFolio{II}{219}In Worten: \emph{Bei \(\omega = i\infty\) wird \(h_i\) für \(c \gtrless 0\) unendlich im Grade:}
\[\frac{1}{2}\sum_A\left\{A - \left(\frac{D}{5}\right)A\right\}, \tag{5}\]
\emph{summiert über alle Teiler \(A\) von \(n\).}

Statt \(h_i(\omega)\) jetzt ferner bei \(\omega = \frac{2}{5}\) zu untersuchen, betrachte man \(h_i(v_2(\omega))\) bei \(\omega = i\infty\)\Fn{Die Substitution \(v_2\) ist hier natürlich gerade in jener Bedeutung gebraucht, wie in \Go{de-2-4-6-s2}{§ 2} allgemein \(v_D\).}. Dabei kommen jeweils als zweite Glieder der Producte (1) die Grössen \(\zeta\left(v_D\left(\frac{Av_2(\omega) + 5B}{D}\right)\right)\) zum Vorschein; und man bemerke, dass hier in den Argumenten ein Repräsentantensystem fünfter Stufe vom Schema \(\begin{pmatrix} 2n, & 0 \\ 0, & 3 \end{pmatrix}\) sich einfindet. Dieses stellten wir aber sonst\Fn{Man vgl. die oben \Go{de-f-II-107}{p. 107} u. f. entwickelten Sätze über Repräsentantensysteme.} in der Form \(v_2v_D\left(\frac{A\omega + 5B}{D}\right) \equiv v_{2D}\left(\frac{A\omega + 5B}{D}\right)\) dar, und es werden demgemäss die Grössen
\[\zeta\left(v_D\left(\frac{Av_2(\omega) + 5B}{D}\right)\right) \text{ und } \zeta\left(v_{2D}\left(\frac{A\omega + 5B}{D}\right)\right)\]
von der Reihenfolge abgesehen identisch ausfallen. Wir haben also zufolge der Wirkung von \(v_2\) auf \(\zeta\) bei \(\omega = i\infty\) gegenwärtig
\[\prod\left\{C_k + \left(\frac{D}{5}\right) \cdot \zeta^{-\left(\frac{D}{5}\right)}\left(\frac{A\omega + 5B}{D}\right)\right\} = C \cdot r^{-\frac{1}{10}\sum\limits_A\left\{A + \left(\frac{D}{5}\right)A\right\}} \tag{6}\]
abzuschätzen. Somit folgt: \emph{Bei \(\omega = \frac{2}{5}\) wird \(h_i\) für \(c \gtrless 0\) im Grade}
\[\frac{1}{2}\sum_A\left\{A + \left(\frac{D}{5}\right)A\right\} \tag{7}\]
\emph{unendlich.}

Im dritten und vierten Punkte (2) ist das zweite Glied im einzelnen Factor (1) stets endlich und von Null verschieden, während das erste Glied in der dritten Spitze (2) verschwindet, in der vierten aber einfach unendlich wird. Es folgt: \emph{\(h_i\) bleibt in der dritten Spitze} (2) \emph{endlich und von Null verschieden, in der vierten liegt ein Unstetigkeitspunkt der Ordnung \(\Phi(n)\).}

Fassen wir jetzt zusammen, so entspringt das Resultat: \emph{Für \(c \gtrless 0\) modulo \(5\) wird \(h_i(\omega)\) in den vier Spitzen} (2) \emph{im ganzen im Grade}
\[\Phi(n) + \frac{1}{2}\sum_A\left\{A - \left(\frac{D}{5}\right)A\right\} + \frac{1}{2}\sum_A\left\{A + \left(\frac{D}{5}\right)A\right\} = 2\Phi(n) \tag{8}\]
\emph{unendlich.}

\NFolio{II}{220}Für \(c \equiv -\gamma_i \equiv 0 \Mod{5}\) brauchen wir nur in den beiden Spitzen \(\omega = i\infty\), \(\frac{2}{5}\) zu untersuchen. Hier benutzen wir für die ersten Glieder in den Factoren von (1) (nach I \Go{de-f-I-615}{p. 615} (8)) die Gleichung:
\[\zeta\left(\frac{\alpha_i\omega + \beta_i}{\delta_i}\right) = \left(\frac{\delta_i}{5}\right) \cdot \zeta^{\left(\frac{\delta_i}{5}\right)}(\omega + \beta_i\delta_i) = \varepsilon^{\left(\frac{\delta_i}{5}\right)\beta_i\delta_i} \cdot \left(\frac{\delta_i}{5}\right) \cdot \zeta^{\left(\frac{\delta_i}{5}\right)}(\omega),\]
wofür wir auf Grund der in der zweiten Formel (1) angedeuteten Bezeichnungsweise auch
\[\zeta\left(\frac{\alpha_i\omega + \beta_i}{\delta_i}\right) = \varepsilon^{-\left(\frac{d}{5}\right)n^2ab} \cdot \left(\frac{d}{5}\right) \cdot \zeta^{\left(\frac{d}{5}\right)}(\omega)\]
schreiben können. Für \(h_i(\omega)\) entspringt also die Gestalt:
\[h_i(\omega) = \sideset{}{'}\prod\left\{\varepsilon^{-\frac{b}{a}} \cdot \left(\frac{d}{5}\right) \cdot \zeta^{\left(\frac{d}{5}\right)}(\omega) - \left(\frac{D}{5}\right) \cdot \zeta^{\left(\frac{D}{5}\right)}\left(\frac{A\omega + 5B}{D}\right)\right\}. \tag{9}\]

Untersuchen wir den hiermit gewonnenen Ausdruck zunächst bei \(\omega = i\infty\), so haben wir die Annäherungen:
\[\left\{\begin{aligned} &\text{für } \left(\frac{d}{5}\right) = +1, \quad \sideset{}{'}\prod\left\{+\varepsilon^{-\frac{b}{a}}r^{+\frac{1}{5}} - \left(\frac{D}{5}\right)e^{\frac{2i\pi B}{D}\left(\frac{D}{5}\right)}r^{\left(\frac{D}{5}\right)\frac{A}{5D}}\right\}, \\ &\text{für } \left(\frac{d}{5}\right) = -1, \quad \sideset{}{'}\prod\left\{-\varepsilon^{-\frac{b}{a}}r^{-\frac{1}{5}} - \left(\frac{D}{5}\right)e^{\frac{2i\pi B}{D}\left(\frac{D}{5}\right)}r^{\left(\frac{D}{5}\right)\frac{A}{5D}}\right\}. \end{aligned}\right. \tag{10}\]

Hier bemerke man vorab, dass in keinem Factor die beiden Glieder mit einander identisch ausfallen können. Solches würde nur möglich sein, falls
\[A = D = \sqrt{n}, \quad \left(\frac{\sqrt{n}}{5}\right) = \left(\frac{d}{5}\right), \quad d \equiv \pm\sqrt{n}, \quad e^{\frac{2i\pi B}{\sqrt{n}}\left(\frac{\sqrt{n}}{5}\right)} = e^{-\frac{2i\pi}{5}ba^3}\]
wäre. Dann hätten wir, da \(n\) prim gegen 5, auch \(B = 0\), \(b \equiv 0\), \(a \equiv d \equiv \pm\sqrt{n} \Mod{5}\); es würde also gerade der bei rein quadratischen \(n\) und beim Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) ausgeschlossene Factor vorliegen. Zählen wir übrigens bei der Abschätzung des Unendlichwerdens von (10) die Combination \(A = D = \sqrt{n}\), \(B = 0\) im gekennzeichneten Falle mit, so ist offenbar im fertigen Resultat bei \(\left(\frac{d}{5}\right) = 1\) noch eine Einheit zu addieren, bei \(\left(\frac{d}{5}\right) = -1\) aber zu subtrahieren. Hiervon rührt in den unten stehenden Formeln der Bestandteil \(\eta_n\) her, der im \NFolio{II}{221}allgemeinen gleich Null, jedoch für rein quadratisches \(n\) beim Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) der Einheit gleich sein soll.

Im einzelnen Factor von \((10_1)\) giebt für \(\left(\frac{D}{5}\right) = -1\), sowie für \(\left(\frac{D}{5}\right) = +1\), \(A \leqq D\) das zweite Glied den Ausschlag für das Verhalten des ganzen Factors, für \(\left(\frac{D}{5}\right) = +1\), \(A > D\) aber das erste. Einen entsprechenden Satz stellt man für \((10_2)\) ohne Schwierigkeit auf. Indem aber immer \(D\) Factoren beim einzelnen Paare \(A\), \(D\) auftreten, ist offenbar die Multiplicität des Unendlichwerdens von (10)
\[\left\{\begin{aligned} \text{für } \left(\frac{d}{5}\right) = +1, \quad \frac{1}{2}\sum_A\left\{1 - \left(\frac{D}{5}\right)\right\}A &- \frac{1}{2}\sum_{A \leqq D}\left\{1 + \left(\frac{D}{5}\right)\right\}A \\ &- \frac{1}{2}\sum_{A > D}\left\{1 + \left(\frac{D}{5}\right)\right\}D + \eta_n, \\ \text{für } \left(\frac{d}{5}\right) = -1, \quad \frac{1}{2}\sum_D\left\{1 + \left(\frac{D}{5}\right)\right\}D &+ \frac{1}{2}\sum_{A \leqq D}\left\{1 - \left(\frac{D}{5}\right)\right\}D \\ &+ \frac{1}{2}\sum_{A > D}\left\{1 - \left(\frac{D}{5}\right)\right\}A - \eta_n. \end{aligned}\right. \tag{11}\]

Statt \(h_i(\omega)\) bei \(\omega = \frac{2}{5}\) zu untersuchen, werden wir wieder \(h_i(v_2(\omega))\) bei \(\omega = i\infty\) untersuchen. Hierbei wähle man \(v_2 \equiv 1 \Mod{n}\), wodurch der Vorteil erreicht wird, dass die Transformation \(\frac{Av_2(\omega) + 5B}{D}\) direct auf \(v_2\left(\frac{A\omega + 5B}{D}\right)\) mit denselben \(A\), \(B\), \(D\) zurückkommt. Es tritt demnach jetzt an Stelle von (9) offenbar die Formel:
\[h_i'(\omega) = \pm\sideset{}{'}\prod\left\{\varepsilon^{-a^3b} \cdot \left(\frac{d}{5}\right) \cdot \zeta^{-\left(\frac{d}{5}\right)}(\omega) - \left(\frac{D}{5}\right) \cdot \zeta^{-\left(\frac{D}{5}\right)}\left(\frac{A\omega + 5B}{D}\right)\right\}. \tag{12}\]
Als Annäherungen bei \(\omega = i\infty\) finden wir demgemäss:
\[\left\{\begin{aligned} &\left(\frac{d}{5}\right) = +1, \quad h_i' = \pm\sideset{}{'}\prod\left\{\varepsilon^{-a^3b}r^{-\frac{1}{5}} - \left(\frac{D}{5}\right)e^{-\frac{2i\pi B}{D}\left(\frac{D}{5}\right)}r^{-\left(\frac{D}{5}\right)\frac{A}{5D}}\right\}, \\ &\left(\frac{d}{5}\right) = -1, \quad h_i' = \pm\sideset{}{'}\prod\left\{\varepsilon^{-a^3b}r^{+\frac{1}{5}} - \left(\frac{D}{5}\right)e^{-\frac{2i\pi B}{D}\left(\frac{D}{5}\right)}r^{-\left(\frac{D}{5}\right)\frac{A}{5D}}\right\}, \end{aligned}\right. \tag{13}\]
deren Discussion sich im einzelnen wieder gerade so gestaltet wie diejenige der Formeln (10). Wir finden als Ordnungen des Unendlichwerdens:
\NFolio{II}{222}\[\left\{\begin{aligned} \left(\frac{d}{5}\right) = +1, \quad \frac{1}{2}\sum_D\left\{1 - \left(\frac{D}{5}\right)\right\}D &+ \frac{1}{2}\sum_{A \leqq D}\left\{1 + \left(\frac{D}{5}\right)\right\}D \\ &+ \frac{1}{2}\sum_{A > D}\left\{1 + \left(\frac{D}{5}\right)\right\}A - \eta_n, \\ \left(\frac{d}{5}\right) = -1, \quad \frac{1}{2}\sum_A\left\{1 + \left(\frac{D}{5}\right)\right\}A &- \frac{1}{2}\sum_{A \leqq D}\left\{1 - \left(\frac{D}{5}\right)\right\}A \\ &- \frac{1}{2}\sum_{A > D}\left\{1 - \left(\frac{D}{5}\right)\right\}D + \eta_n. \end{aligned}\right. \tag{14}\]

Wie in Formel (8) werden wir auch hier wieder die Multiplicitäten des Unendlichwerdens vom einzelnen \(h_i\) bei \(\omega = i\infty\) und \(\omega = \frac{2}{5}\) zusammenfügen. Es empfiehlt sich dabei, neben den bisherigen \(\Phi(n)\), \(\Psi(n)\) von \emph{zwei neuen zahlentheoretischen Functionen} Gebrauch zu machen, die wir durch die Formeln:
\[\Psi_{\pm 1}(n) = \sum_{D > A}\left\{D \pm \left(\frac{A}{5}\right)A\right\} + \frac{1}{2}\varepsilon_n\sqrt{n}\left\{1 \pm \left(\frac{\sqrt{n}}{5}\right)\right\} \tag{15}\]
definieren. Im zweiten Gliede des einzelnen Summanden hat natürlich, wie bislang immer, \(A\) die Bedeutung von \(\frac{n}{D}\), und wir brauchen im übrigen \(\varepsilon_n\) in demselben Sinne wie im vorigen Kapitel (\Go{de-f-II-182}{p. 182} u. f.), wonach \(\varepsilon_n\) für rein quadratische \(n\) gleich 1, sonst stets gleich Null ist.

Jetzt setze man \(n\) zuvörderst als \emph{quadratischen Rest von} 5 voraus, so dass \(A\) und \(D\) im quadratischen Charakter übereinstimmen, und addiere erstlich für \(\left(\frac{d}{5}\right) = 1\) die beiden Zahlen (11) und (14). Wir finden als Summe nach einigen leichten Umgestaltungen:
\[\sum_{D \geqq A}\left\{D - \left(\frac{A}{5}\right)A\right\} + \sum_{D > A}\left\{D - \left(\frac{A}{5}\right)A\right\} = 2\Psi_{-1}(n). \tag{16}\]
Ist zweitens \(\left(\frac{d}{5}\right) = -1\), so ergiebt sich entsprechend:
\[\sum_{D \geqq A}\left\{D + \left(\frac{A}{5}\right)A\right\} + \sum_{D > A}\left\{D + \left(\frac{A}{5}\right)A\right\} = 2\Psi_{+1}(n). \tag{17}\]
Noch einfacher wird das Resultat bei \emph{quadratischen Nichtresten \(n\).} Indem wir hier das schon oben erklärte Zeichen \(\Psi(n)\) wieder benutzen (cf. (7) \Go{de-f-II-184}{p. 184}), kommt unabhängig vom quadratischen Charakter von \(d\) durch Addition von (11) und (14):
\[\Phi(n) + \Psi(n). \tag{18}\] \NFolio{II}{223}Fassen wir also zusammen: \emph{Die zu \(c \equiv 0\) gehörenden Functionen \(h_i(\omega)\) werden in den Spitzen} (2) \emph{zusammengenommen in den nachfolgenden Graden unendlich:}
\[\left\{\begin{aligned} &\text{\emph{für} } \left(\frac{n}{5}\right) = +1, \quad 2\Psi_{-\left(\frac{d}{5}\right)}(n), \\ &\text{\emph{für} } \left(\frac{n}{5}\right) = -1, \quad \Phi(n) + \Psi(n). \end{aligned}\right. \tag{19}\]

\SecHead{\SecMark{2-4-6-s5}{§ 5. Zweiter Teil der Untersuchung der hi(ω) in den Polygonspitzen}}{§ 5.}{Zweiter Teil der Untersuchung der \(h_i(\omega)\) in den Polygonspitzen.}
In den rückständigen acht bez. zehn Polygonspitzen können jedenfalls für das einzelne \(h_i(\omega)\) keine Unstetigkeitspunkte mehr vorkommen; dagegen mögen sehr wohl noch Nullpunkte auftreten. Solche würden davon herrühren müssen, dass in einer Spitze die beiden Glieder \(\zeta(V_i(\omega))\) und \(\zeta\left(v_D\left(\frac{A\omega + 5B}{D}\right)\right)\) des einzelnen Factors unseres Productes \(h_i(\omega)\) zwar endlich und von Null verschieden, jedoch mit einander übereinstimmend ausfielen; die Anzahl derartiger Nullpunkte von \(h_i\) haben wir jetzt noch festzustellen.

Die Durchführung dieser Aufgabe erleichtern wir uns nun bedeutend durch die folgenden Massnahmen. Erstlich ziehen wir nicht direct die Gestalt (9) \Go{de-f-II-212}{p. 212} von \(h(\omega)\) zur Untersuchung heran; wir betrachten vielmehr:
\[h_i'(\omega) = h_i(V_i^{-1}(\omega)) = \prod_k^{'}\{\zeta(\omega) - \zeta(R_k(\omega))\}, \quad R_k \equiv \begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix} \tag{1}\]
und lassen, wie bisher, auch wohl kurz die unteren Indices \(i\) in der Bezeichnung des gerade vorliegenden Schemas sowie bei \(h_i'\) fort. Die Function \(h_i'\) ist alsdann nur in den Spitzen \(\frac{\alpha}{\gamma}\) mit \(\gamma \gtrless 0 \Mod{5}\) zu untersuchen. Solche Spitzen, von\Sic{k209} denen das zweite Glied eines Factors (1) unendlich wird\Fn{Wir wissen aus vorigem Paragraphen, dass in zwei gewissen Spitzen für die in Rede stehenden zweiten Glieder lauter Null- bez. Unstetigkeitspunkte liegen, indem \emph{keines} dort endlich und von Null verschieden ist.}, bleiben dann schon von selbst ausser Betracht, insofern wir nur nach denjenigen Spitzen suchen, in welchen \(\zeta\left(R_k\left(\frac{\alpha}{\gamma}\right)\right)\) mit \(\zeta\left(\frac{\alpha}{\gamma}\right)\) identisch ausfällt.

Im weiteren werden wir uns das Repräsentantensystem \(R_k\) möglichst zweckmässig wählen. Die Brauchbarkeit der Repräsentanten \(\begin{pmatrix} A, & B \\ 0, & D \end{pmatrix}\) beruht auf deren naher Beziehung zur Spitze \(\omega = i\infty\). \NFolio{II}{224}Wollen wir also Untersuchungen am Punkte \(\frac{\alpha}{\gamma}\) durchführen, so wählen wir uns erstlich eine zugehörige Modulsubstitution:
\[\omega' = v(\omega) = \frac{+\delta\omega - \beta}{-\gamma\omega + \alpha} \tag{2}\]
und haben dann als zweckmässigstes Repräsentantensystem für erweiterte Transformation \emph{erster} Stufe:
\[\frac{Av(\omega) + B}{D} = \frac{A\omega' + B}{D}, \quad AD = n, \quad 0 \leqq B < D. \tag{3}\]
Um daraus ein System fünfter Stufe vom richtigen Schema zu gewinnen, müssen wir vor jede Transformation (3) noch eine speciell gewählte Modulsubstitution \(V_k\) derart vorsetzen, dass:
\[R_k(\omega) = \frac{a_k\omega + b_k}{c_k\omega + d_k} = V_k\left(\frac{Av(\omega) + B}{D}\right) \equiv \frac{a\omega + b}{c\omega + d}, \Mod{5} \tag{4}\]
erfüllt ist. Demgemäss haben wir an Stelle von (1) ausführlicher:
\[h'(\omega) = \sideset{}{'}\prod\left\{\zeta(\omega) - \zeta\left(V_k\left(\frac{Av(\omega) + B}{D}\right)\right)\right\}, \quad AD = n, \quad 0 \leqq B < D; \tag{5}\]
man überzeugt sich übrigens leicht, dass der im Falle eines quadratischen \(n\) beim Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) auszuschliessende Repräsentant wieder durch \(A = D = \sqrt{n}\), \(B = 0\) gegeben ist.

Wir nehmen jetzt vorab an, ein einzelner Factor von (5) verschwinde in der Spitze \(\frac{\alpha}{\gamma}\), und wollen dann gleich erst feststellen, welche Multiplicität dieser Nullpunkt aufweist. Zu dem Ende schreiben wir unter Rückgang auf (2) den fraglichen Factor in der Gestalt:
\[\zeta\left(\frac{\alpha\omega' + \beta}{\gamma\omega' + \delta}\right) - \zeta\left(V_k\left(\frac{A\omega' + B}{D}\right)\right) \tag{6}\]
und haben offenbar sein Verschwinden bei \(\omega' = i\infty\) im Polygon \(F_{60}'\) zu bestimmen. In der Spitze \(\omega' = i\infty\) wird übereinstimmend der Wert für das erste und zweite Glied von (6) der endlichen Zahl \(\zeta_0 = \zeta\left(\frac{\alpha}{\gamma}\right)\) gleichkommen. Zufolge der Eigenart des \(\zeta\), sich gegenüber den Modulsubstitutionen selbst linear zu substituieren, ergiebt sich aber:
\[\begin{gathered} \zeta\left(\frac{\alpha\omega' + \beta}{\gamma\omega' + \delta}\right) - \zeta_0 = \frac{\mathsf{A}\zeta(\omega')}{\mathsf{A}'\zeta(\omega') + 1}, \\ \zeta\left(V_k\left(\frac{A\omega' + B}{D}\right)\right) - \zeta_0 = \frac{\mathsf{B}\zeta\left(\frac{A\omega' + B}{D}\right)}{\mathsf{B}'\zeta\left(\frac{A\omega' + B}{D}\right) + 1}, \end{gathered} \tag{7}\] \NFolio{II}{225}und hier bedeuten die Coefficienten \(\mathsf{A}\), \(\mathsf{B}\), wie auch \(\zeta_0\), gewisse rationale Combinationen fünfter Einheitswurzeln, wie aus der Structur der Ikosaedersubstitutionen hervorgeht. Wir gewinnen aus (7) sofort
\[\begin{gathered} \lim_{\omega' = i\infty}\left\{\zeta\left(\frac{\alpha\omega' + \beta}{\gamma\omega' + \delta}\right) - \zeta\left(V_k\left(\frac{A\omega' + B}{D}\right)\right)\right\} \\ = \mathsf{A}r'^{\frac{1}{5}} - \mathsf{B} \cdot e^{\frac{2i\pi B}{5D}}r'^{\frac{A}{5D}}. \end{gathered} \tag{8}\]

Man setze nun den Fall, auf der rechten Seite von (8) sei der Minuend mit dem Subtrahenden identisch. Dann ist \(A = D = \sqrt{n}\) und also \(n\) ein reines Quadrat; da aber \(n\) prim gegen 5 ist, so würde weiter bei der Bedeutung der \(\mathsf{A}\), \(\mathsf{B}\) für \(B\) der Wert 0 entspringen. Aus \(\mathsf{A} = \mathsf{B}\) würde sich endlich vermöge (7) die Congruenz \(V_k \equiv v^{-1} \Mod{5}\) ergeben\Fn{Mit Rücksicht auf die Gestalt der Ikosaedersubstitutionen („Ikos.“ p. 43) folgert man nämlich aus \(\mathsf{A} = \mathsf{B}\) sofort auch \(\mathsf{A}' = \mathsf{B}'\).}, so dass nach (4) das Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) vorliegen würde; bei diesem aber haben wir gerade von \(A = D = \sqrt{n}\), \(B = 0\) Abstand genommen. Hiernach ergiebt ein Blick auf (8) das Resultat: \emph{Verschwindet ein Factor von} (5) \emph{in der Spitze \(\omega = \frac{\alpha}{\gamma}\), so ist die Multiplicität dieses Nullpunktes gleich \(1\), so oft \(A \geqq D\) ist, jedoch gleich \(\frac{A}{D}\), falls \(A < D\) zutrifft.}

Bei Abzählung der jetzt in Rede stehenden Nullpunkte werden wir ein neues zahlentheoretisches Symbol brauchen, welches wir hier gleich vorher erklären, um weiterhin die Entwicklung nicht zu unterbrechen. Wir definieren dasselbe durch:
\[\mathsf{X}_\nu(n) = \sum_{A < D,\ A \equiv \pm\nu} A + \Theta_n^{(\nu)} \cdot \frac{1}{2}\sqrt{n}; \tag{9}\]
dabei ist \(\nu\) als eine ganze gegen 5 prime Zahl gedacht, und es ist \(\Theta_n^{(\nu)} = 1\) für rein quadratische \(n\), falls zugleich \(\nu \equiv \pm\sqrt{n}\) ist, sonst soll jedoch stets \(\Theta_n^{(\nu)} = 0\) sein. Setzen wir übrigens sogleich hinzu, dass es uns späterhin gelingen wird, die in (9) definierte zahlentheoretische Function durch die bisherigen \(\Phi\), \(\Psi\), \(\Psi_{\pm 1}\) auszudrücken.

Soll nun ein Factor von (5) bei \(\omega = \frac{\alpha}{\gamma}\) verschwinden, so müssen \(\frac{\alpha}{\gamma}\) und \(R_k\left(\frac{\alpha}{\gamma}\right) = \frac{a_k\alpha + b_k\gamma}{c_k\alpha + d_k\gamma}\) relativ äquivalente Spitzen sein. Für Zähler und Nenner des letzten Bruches berechnet man übrigens aus (4) die Zahlen \(\alpha_kA\) bez. \(\gamma_kA\), und deren grösster gemeinsamer Teiler \NFolio{II}{226}ist offenbar \(A\). Die relative Äquivalenz jener rationalen reellen Punkte kleidet sich also explicite in die beiden Congruenzen:
\[a_k\alpha + b_k\gamma \equiv eA\alpha, \quad c_k\alpha + d_k\gamma \equiv eA\gamma, \Mod{5}, \tag{10}\]
in denen \(e\) entweder gleich \(+1\) oder \(-1\) ist. Hier können wir die Zahlen \(a_k\), \(b_k\), \(c_k\), \(d_k\) direct durch die vier Zahlen \(a\), \(b\), \(c\), \(d\) des vorliegenden Schemas ersetzen und haben also an Stelle von (10) das System der Congruenzen:
\[\left.\begin{aligned} (a - eA)\alpha + b\gamma &\equiv 0 \\ c\alpha + (d - eA)\gamma &\equiv 0 \end{aligned}\right\} \Mod{5} \tag{11}\]
zu discutieren. Bemerkenswert an (11) ist, dass die Zahl \(B\) ganz ausser Betracht bleibt; mit \Sp{einem} verschwindenden Factor von (5) finden wir deren also gleich \(D\), indem \(B\) bei stehenden \(A\), \(D\) ein volles Restsystem modulo \(D\) zu durchlaufen hat. Nehmen wir obiges Resultat über die Multiplicität der Nullpunkte hinzu, so folgt offenbar: \emph{Bei gegebenem Schema wird jeder möglichen Lösung von} (11) \emph{in ganzen Zahlen \(A\), \(\alpha\), \(\gamma\), von denen die erste Teiler von \(n\) und die letzte prim gegen \(5\) ist, ein \(D\)-facher resp. \(A\)-facher Nullpunkt in der Spitze \(\frac{\alpha}{\gamma}\) entsprechen, je nachdem \(A \geqq D\) oder \(A < D\) ist.}

Sollen die Congruenzen (11) zusammenbestehen, so muss
\[(a - eA)(d - eA) - bc \equiv n - eA(a + d) + A^2 \equiv 0\]
erfüllt sein. Hier heben wir einerseits durch \(A\) und folgern:
\[A + D \equiv e(a + d), \Mod{5}, \tag{12}\]
andrerseits entspringen unter Gebrauch der früheren Bezeichnung \(\Delta \equiv 4n - (a + d)^2\) für \(A\) und \(D\) die Congruenzen:
\[\left\{\begin{aligned} eA &\equiv 3(a + d) \pm \sqrt{\Delta} \\ eD &\equiv 3(a + d) \mp \sqrt{\Delta} \end{aligned}\right\} \Mod{5}. \tag{13}\]
Durch Einsetzung des für \(eA\) gefundenen Wertes nehmen die für \(\alpha\), \(\gamma\) vorliegenden Congruenzen (11) die neue Gestalt an:
\[\left.\begin{aligned} \{3(a - d) \mp \sqrt{\Delta}\}\alpha + b\gamma &\equiv 0 \\ c\alpha + \{2(a - d) \mp \sqrt{\Delta}\}\gamma &\equiv 0 \end{aligned}\right\} \Mod{5}. \tag{14}\]
In (13) und (14) gelten zugleich entweder die oberen oder die unteren Zeichen. Vor allem ist hiermit evident geworden: \emph{Nur solche Schemata, bei denen \(\Delta\) durch \(5\) teilbar oder quadratischer Rest von \(5\) ist, liefern Nullpunkte fraglicher Art; die übrigen bleiben hier ganz ausser Betracht.}

Zur näheren Discussion der Congruenzen (13), (14) sind wieder mehrere Fallunterscheidungen nötig. Wir setzen

\NFolio{II}{227}I. \(\Delta \equiv \pm 1\), \(c \gtrless 0, \Mod{5}\).

In diesem Falle haben wir für die oberen Zeichen in (13) und (14) im ganzen zwei Punkte \(\frac{\alpha}{\gamma}\), nämlich:
\[\frac{\alpha}{\gamma} \equiv \frac{2(d - a) + \sqrt{\Delta}}{c}, \quad \equiv \frac{a - d + 2\sqrt{\Delta}}{2c} \tag{15}\]
und als zugehörige Werte von \(A\) und \(D\):
\[eA \equiv 3(a + d) + \sqrt{\Delta}, \quad eD \equiv 3(a + d) - \sqrt{\Delta}, \Mod{5}; \tag{16}\]
für die unteren Zeichen erhalten wir entsprechend:
\[\frac{\alpha}{\gamma} \equiv \frac{2(d - a) - \sqrt{\Delta}}{c}, \quad \equiv \frac{a - d - 2\sqrt{\Delta}}{2c}; \tag{17}\]
\[eA \equiv 3(a + d) - \sqrt{\Delta}, \quad eD \equiv 3(a + d) + \sqrt{\Delta}, \Mod{5}. \tag{18}\]
Unter den vier in (15) und (17) gefundenen Spitzen \(\frac{\alpha}{\gamma}\) sind zufolge (I) keine zwei einander relativ äquivalent. Für die einzelne Spitze (15) sind nun alle Teiler \(A\) von \(n\) heranzuziehen, welche der Bedingung (16) genügen, und zwar muss nach einander \(e = +1\) und \(e = -1\) genommen werden. Dabei ist über diese Teiler \(A\) die Summe
\[\sum_{A \leqq \sqrt{n}} A + \sum_{A > \sqrt{n}} D = \sum_{A \leqq \sqrt{n}} A + \sum_{D < \sqrt{n}} D\]
zu bilden und selbige doppelt zu nehmen, da wir in (15) zwei verschiedene Spitzen haben. Einen völlig gleichen Ausdruck, bei dem jedoch \(A\) und \(D\) den Congruenzen (18) genügen müssen, finden wir für die Spitzen (17). Indem wir zusammenziehen und die in (9) vorbereitete Bezeichnungsweise einführen, entspringt das Resultat: \emph{Im Falle I finden sich in den Polygonspitzen insgesamt noch}
\[4\mathsf{X}_{3(a + d) + \sqrt{\Delta}}(n) + 4\mathsf{X}_{3(a + d) - \sqrt{\Delta}}(n) \tag{19}\]
\emph{einfache Nullpunkte von \(h_i(\omega)\).}

II. \(\Delta \equiv \pm 1\), \(c \equiv 0, \Mod{5}\).

Man gehe auf die Congruenzen (11) zurück, aus deren zweiter sich \(Ae \equiv d\) ergiebt, da doch \(\gamma\) prim gegen 5 sein soll. Die erste Congruenz (11) giebt damit \((a - d)\alpha + b\gamma \equiv 0\), und es ist \((a - d)\) sicher prim gegen 5, weil sonst \(\Delta \equiv 0\) sein müsste. Wir gewinnen nur zwei Punkte:
\[\frac{\alpha}{\gamma} \equiv \frac{b}{d - a}, \quad \equiv \frac{2b}{2d - 2a} \text{ mit } eA \equiv d, \quad eD \equiv a. \tag{20}\] \NFolio{II}{228}Man zählt daraufhin leicht ab, \emph{dass im Falle II an Nullpunkten fraglicher Art von \(h_i(\omega)\) insgesamt}
\[2\mathsf{X}_a(n) + 2\mathsf{X}_d(n) \tag{21}\]
\emph{auftreten.}

III. \(\Delta \equiv 0\), und wenigstens eine der Zahlen \(b\), \(c \gtrless 0 \Mod{5}\).

Ist erstlich \(c \equiv 0\), so folgt wie vorhin \(eA \equiv d\), und die erste Congruenz (14) erfordert \((a - d) \gtrless 0 \Mod{5}\). Andrerseits ergiebt
\[-\Delta \equiv (a + d)^2 - 4ad \equiv 0\]
offenbar \(a \equiv d\), \emph{so dass im Falle III keine Lösungen eintreten, wofern \(c \equiv 0\) ist.} Für \(c \gtrless 0\) geben aber die Congruenzen (14) die beiden Lösungen:
\[\frac{\alpha}{\gamma} \equiv \frac{2(d - a)}{c}, \quad \equiv \frac{a - d}{2c} \text{ mit } eA \equiv \sqrt{n}. \tag{22}\]
\emph{Für \(\Delta \equiv 0\), \(c \gtrless 0, \Mod{5}\) finden sich hiernach im ganzen}
\[4\mathsf{X}_{\sqrt{n}}(n) \tag{23}\]
\emph{Nullpunkte gesuchter Art.}

Endlich bleibt noch:

IV. \(\Delta \equiv 0\), \(b \equiv c \equiv 0\), \(a \equiv d \equiv \sqrt{n}, \Mod{5}\).

Durch \(eA \equiv \sqrt{n}\) sind die Congruenzen (11) sofort für alle zehn jetzt in Betracht kommenden Spitzen \(\frac{\alpha}{\gamma}\) erfüllt. Indem wir noch auf den Fall eines rein quadratischen \(n\) Rücksicht nehmen, \emph{ergiebt sich hier als gesuchte Zahl der Nullstellen:}
\[20\mathsf{X}_{\sqrt{n}}(n) - 10\varepsilon_n. \tag{24}\]

\SecHead{\SecMark{2-4-6-s6}{§ 6. Zusammenstellung der Resultate der auf die Polygonspitzen bezüglichen Untersuchungen}}{§ 6.}{Zusammenstellung der Resultate der auf die Polygonspitzen bezüglichen Untersuchungen.}
Die beiden im vorigen Paragraphen gebrauchten Teilersummen \(\mathsf{X}_1(n)\) und \(\mathsf{X}_2(n)\) lassen sich, wie schon angedeutet, durch die \(\Phi\), \(\Psi\), \(\Psi_{\pm 1}\) darstellen, und von diesen Formeln werden wir Kenntnis nehmen, ehe wir die Resultate der beiden voraufgehenden Paragraphen in übersichtlicher Form zusammenstellen. Etwas ausführlicher wie oben ist die Definition der beiden \(\mathsf{X}_\nu\) gegeben durch:
\[\left\{\begin{aligned} \mathsf{X}_1(n) &= \sum_{A < \sqrt{n},\ A \equiv \pm 1} A + \frac{1}{4}\varepsilon_n\sqrt{n}\left\{1 + \left(\frac{\sqrt{n}}{5}\right)\right\}, \\ \mathsf{X}_2(n) &= \sum_{A < \sqrt{n},\ A \equiv \pm 2} A + \frac{1}{4}\varepsilon_n\sqrt{n}\left\{1 - \left(\frac{\sqrt{n}}{4}\right)\right\}. \end{aligned}\right.\text{\Sic{k210}} \tag{1}\] \NFolio{II}{229}Nun folgen aus der Definition der Symbole \(\Phi\), \(\Psi\) einerseits und \(\Psi_{\pm 1}\) andrerseits ohne weiteres die Formeln:
\[\Phi(n) - \Psi(n) = 2\sum_{A < \sqrt{n}} A + \varepsilon_n\sqrt{n}, \tag{2}\]
\[\Psi_{+1}(n) - \Psi_{-1}(n) = 2\sum_{A < \sqrt{n}}\left(\frac{A}{5}\right)A + \varepsilon_n\sqrt{n} \cdot \left(\frac{\sqrt{n}}{5}\right), \tag{3}\]
und hier entspringen durch Addition und Subtraction offenbar direct die Anzahlen \(4\mathsf{X}_1(n)\) bez. \(4\mathsf{X}_2(n)\). Es ist demgemäss
\[4\mathsf{X}_\nu(n) = \Phi(n) - \Psi(n) + \Psi_{\left(\frac{\nu}{5}\right)} - \Psi_{\left(\frac{\nu}{5}\right)},\text{\Sic{k211}} \tag{4}\]
womit die gewünschte Darstellung geliefert ist; wir werden vermöge derselben die \(\mathsf{X}_\nu\) aus den Endresultaten ganz entfernen. Noch bemerke man, dass auch zwischen \(\Phi\), \(\Psi\), \(\Psi_{\pm 1}\) eine Relation besteht, die man aufs leichteste zu
\[\Phi(n) + \Psi(n) = \Psi_{+1}(n) + \Psi_{-1}(n) \tag{5}\]
bestimmt; dieselbe ist weiterhin immer dazu benutzt, den Resultaten die denkbar einfachste Form zu geben.

Wir wollen jetzt die Anzahl der im vorigen Paragraphen betrachteten Nullpunkte tabellarisch zusammenstellen und reihen im einzelnen Falle rechts immer auch gleich die Zahl einfacher Unstetigkeitspunkte daneben, wie sie \Go{de-2-4-6-s4}{§ 4} ergiebt. Wir sondern noch die beiden Fälle \(\left(\frac{n}{5}\right) = -1\) und \(\left(\frac{n}{5}\right) = +1\) und bemerken, dass zufolge \(\Delta \equiv 4n - (a + d)^2\) im ersteren Falle notwendig \(\Delta \gtrless 0\) ist. Es ergiebt sich nach leichten Zwischenrechnungen:
\[\text{I.}\quad \left(\frac{n}{5}\right) = -1, \quad \Delta \equiv \pm 1, \Mod{5}\]
\[c \gtrless 0, \quad 2\Phi - 2\Psi, \quad 2\Phi, \tag{6}\]
\[c \equiv 0, \quad \Phi - \Psi, \quad \Phi + \Psi. \tag{7}\]

\ShortRule
\noindent \[\text{II.}\quad \left(\frac{n}{5}\right) = +1, \quad \Delta \equiv \pm 1, \Mod{5}\]
\[c \gtrless 0, \quad 2\Phi - 2\Psi + 2\Psi_{-\left(\frac{\sqrt{n}}{5}\right)} - 2\Psi_{\left(\frac{\sqrt{n}}{5}\right)}, \quad 2\Phi, \tag{8}\]
\[c \equiv 0, \quad \Phi - \Psi + \Psi_{-\left(\frac{\sqrt{n}}{5}\right)} - \Psi_{\left(\frac{\sqrt{n}}{5}\right)}, \quad 2\Psi_{\left(\frac{\sqrt{n}}{5}\right)}. \tag{9}\]

\ShortRule
\noindent \NFolio{II}{230}\[\text{III.}\quad \left(\frac{n}{5}\right) = +1, \quad \Delta \equiv 0, \Mod{5}\]
\[b \gtrless 0, \quad c \equiv 0, \quad \text{keine Nullpunkte}, \quad 2\Psi_{-\left(\frac{\sqrt{n}}{5}\right)}, \tag{10}\]
\[c \gtrless 0, \quad \Phi - \Psi + \Psi_{\left(\frac{\sqrt{n}}{5}\right)} - \Psi_{-\left(\frac{\sqrt{n}}{5}\right)}, \quad 2\Phi, \tag{11}\]
\[\begin{gathered} b \equiv c \equiv 0, \quad 5\Phi - 5\Psi + 5\Psi_{\left(\frac{\sqrt{n}}{5}\right)} - 5\Psi_{-\left(\frac{\sqrt{n}}{5}\right)} - 10\varepsilon_n, \\ 2\Psi_{-\left(\frac{\sqrt{n}}{5}\right)}. \end{gathered} \tag{12}\]

Was die Beweise dieser Formeln anlangt, so werden einige Bemerkungen genügen. Ist \(n\) Nichtrest, so sind \(A\) und \(D\) von verschiedenem quadratischen Charakter, so dass Formel (19) \Go{de-f-II-227}{p. 227} in diesem Falle \(4\mathsf{X}_1 + 4\mathsf{X}_2\) liefert; das ist aber gleich \(2\Phi - 2\Psi\). Ebenso erledigt sich (7). Ist sowohl \(\Delta\) wie \(n\) quadratischer Rest, so ist zufolge \(-(a + d)^2 \equiv \Delta + n\) notwendig \(a + d \equiv 0\) und also \(\sqrt{\Delta} \equiv +2\sqrt{n}\)\Sic{k212}; es folgt also (8) vermöge (4) aus (19) \Go{de-f-II-227}{p. 227}. Ist überdies noch \(c \equiv 0\), so ergiebt \(ad \equiv n\) für \(a\) und \(d\) die Werte \(a \equiv -d \equiv \pm 2\sqrt{n}\); hiernach folgt (9) aus (21) \Go{de-f-II-228}{p. 228} und (19) \Go{de-f-II-223}{p. 223}. Für die drei rückständigen Formeln (10) bis (12) bemerke man etwa noch, dass bei \(\Delta \equiv c \equiv 0\) notwendig \(a \equiv d \equiv \pm\sqrt{n}\) sein muss.

Man bezeichne weiter den Überschuss der Anzahl einfacher Unstetigkeitspunkte über diejenige einfacher Nullpunkte in den zwölf Polygonspitzen durch \(\nu\). Für die Fälle \(\Delta \equiv \pm 2\) ist alsdann diese Zahl \(\nu\) direct durch die in \Go{de-2-4-6-s4}{§ 4} berechnete Anzahl der Unstetigkeitspunkte gegeben; für \(\Delta \equiv 0\), \(\pm 1\) müssen wir jeweils die in obigen Formeln (6) bis (12) neben einander stehenden Zahlen von einander abziehen. Hierbei reduciert sich die Zahl der unterschiedenen Fälle sehr bedeutend; in der That finden wir unter Rücksicht auf (5):
\[\Delta \equiv \pm 2; \quad \nu = 2\Phi(n), \tag{13}\]
\[\left(\frac{n}{5}\right) = -1, \quad \Delta \equiv \pm 1; \quad \nu = 2\Psi(n), \tag{14}\]
\[\left(\frac{n}{5}\right) = +1, \quad \Delta \equiv \pm 1; \quad \nu = -2\Phi(n) + 4\Phi_{\left(\frac{\sqrt{n}}{5}\right)}(n),\text{\Sic{k213}} \tag{15}\]
\[\Delta \equiv 0, \quad b \text{ oder } c \gtrless 0; \quad \nu = 2\Psi_{-\left(\frac{\sqrt{n}}{5}\right)}(n), \tag{16}\]
\[\Delta \equiv 0, \quad b \equiv c \equiv 0; \quad \nu = -10\Phi(n) + 12\Psi_{-\left(\frac{\sqrt{n}}{5}\right)}(n) + 10\varepsilon_n. \tag{17}\]
Hierbei möge vielleicht noch die eine Bemerkung Platz finden, dass \NFolio{II}{231}bei \(\Delta \equiv \pm 2\) notwendig \(c\) prim gegen 5 ist. --- Die Untersuchung der Functionen \(h_i(\omega)\) in den zwölf inäquivalenten Polygonspitzen ist solcherweise zum gewünschten Abschluss gebracht.

\SecHead{\SecMark{2-4-6-s7}{§ 7. Das System der Classenzahlrelationen fünfter Stufe. Die Classenzahlrelationen dritter Stufe}}{§ 7.}{Das System der Classenzahlrelationen fünfter Stufe. Die Classenzahlrelationen dritter Stufe.}
Die ganze Zahl \(\nu\), die wir soeben als Überschuss der Zahl der in den Polygonspitzen gelegenen Unstetigkeitspunkte über die Anzahl der ebenda gelegenen Nullpunkte des einzelnen \(h_i(\omega)\) definierten, muss identisch sein mit der in \Go{de-2-4-6-s3}{§ 3} ausgedrückten Zahl \(\nu\) einfacher Nullpunkte von \(h_i(\omega)\) im Innern des Polygons, insofern wir doch in den \(h_i(\omega)\) Modulfunctionen fünfter Stufe haben. Indem wir die beiden für dieselbe Zahl \(\nu\) auf verschiedenen Wegen gefundenen Ausdrücke einander identisch setzen, entspringen nunmehr \emph{die Classenzahlrelationen fünfter Stufe}, deren Ableitung der Gegenstand unserer Untersuchung war.

Am einfachsten fallen diese Relationen für quadratische Nichtreste \(n\) aus, wobei wir übrigens auch noch \(n \equiv 2\) und \(n \equiv 3\) sondern wollen. Wie wir schon gelegentlich bemerkten, entspringen in beiden Fällen nur \emph{drei} Relationen, bei deren Aufstellung man jetzt nur noch zu beachten hat, wann \(\Delta\) Rest und wann Nichtrest wird. \emph{Wir finden für \(n \equiv 2\):}
\[\left\{\begin{aligned} 3\sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n), \\ 3\sum_{\varkappa \equiv \pm 1} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n), \\ 2\sum_{\varkappa \equiv \pm 2} \mathsf{H}(4n - \varkappa^2) &= 2\Psi(n), \end{aligned}\right. \tag{1}\]
\emph{woran sich für \(n \equiv 3\) die folgenden drei Relationen reihen:}
\[\left\{\begin{aligned} 3\sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n), \\ 2\sum_{\varkappa \equiv \pm 1} \mathsf{H}(4n - \varkappa^2) &= 2\Psi(n), \\ 3\sum_{\varkappa \equiv \pm 2} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n). \end{aligned}\right. \tag{2}\]

Sollen durch Combination der Relationen (1) oder (2) die Classenzahlrelationen erster Stufe hergestellt werden, so muss berücksichtigt werden, dass wir in \Go{de-2-4-6-s3}{§ 3} alle durch 5 teilbare \(\varkappa\) doppelt zählten. Will man sie nur einfach zählen, so ist in den ersten Gleichungen (1), (2) die linke Seite noch mit dem Factor 2 zu behaften. Addieren wir \NFolio{II}{232}nun z. B. im Falle (1) die zweite und dritte Gleichung mit 2 bez. 3 multipliciert zur ersten hinzu, so entspringt in der That auf der linken Seite \(6\sum \mathsf{H}(4n - \varkappa^2)\) und rechts \(6\Phi + 6\Psi\), wie es nach der Classenzahlrelation erster Stufe sein muss.

Für Nichtreste \(n\) ist es folgenlos, wenn wir statt der bisher gültigen Ungleichungen \(-2\sqrt{n} < \varkappa < 2\sqrt{n}\) jetzt wieder, wie im vorigen Kapitel,
\[-2\sqrt{n} \leqq \varkappa \leqq +2\sqrt{n} \tag{3}\]
als Intervall für die ganze Zahl \(\varkappa\) vorschreiben. Dagegen wird dies bei rein quadratischen \(n\) in den Fällen \(\Delta \equiv 0\), d. i. für die Formeln (15) und (16) \Go{de-f-II-217}{p. 217} von Belang. Wir wollen hierbei in Übereinstimmung mit \Go{de-f-II-182}{p. 182} die Erklärungen abgeben:
\[\mathsf{H}(0) = -\frac{1}{12}, \quad \mathsf{H}_{+1}(0) = 0, \quad \mathsf{H}_{-1}(0) = 0. \tag{4}\]
Alsdann bleiben auch jetzt noch die Formeln (15) \Go{de-f-II-217}{p. 217} unverändert erhalten; Formel (16) \Go{de-f-II-217}{p. 217} muss aber, auf das Intervall (3) bezogen, offenbar rechter Hand das Zusatzglied \(10\varepsilon_n\) erhalten; selbiges wird sich gegen \(10\varepsilon_n\) auf der rechten Seite von (17) \Go{de-f-II-230}{p. 230} gerade fortheben. \emph{Wir finden so erstlich im Falle \(n \equiv +1\) im ganzen die folgenden vier unterschiedenen Classenzahlrelationen:}
\[\left\{\begin{aligned} &60\sum_{\varkappa \equiv \pm 2} \mathsf{H}\left(\frac{4n - \varkappa^2}{25}\right) = -10\Phi(n) + 12\Psi_{-1}(n), \\ &5\sum_{\varkappa \equiv \pm 2} \mathsf{H}_{+1}(4n - \varkappa^2) = 5\sum_{\varkappa \equiv \pm 2} \mathsf{H}_{-1}(4n - \varkappa^2) = 2\Psi_{-1}(n), \\ &3\sum_{\varkappa \equiv \pm 1} \mathsf{H}(4n - \varkappa^2) = 2\Phi(n), \\ &2\sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) = -2\Phi(n) + 4\Psi_{+1}(n). \end{aligned}\right. \tag{5}\]
\emph{Daran reihen sich für den Fall \(n \equiv 4 \Mod{5}\) die Relationen:}
\[\left\{\begin{aligned} &60\sum_{\varkappa \equiv \pm 1} \mathsf{H}\left(\frac{4n - \varkappa^2}{25}\right) = -10\Phi(n) + 12\Psi_{+1}(n), \\ &5\sum_{\varkappa \equiv \pm 1} \mathsf{H}_{+1}(4n - \varkappa^2) = 5\sum_{\varkappa \equiv \pm 1} \mathsf{H}_{-1}(4n - \varkappa^2) = 2\Psi_{+1}(n), \\ &3\sum_{\varkappa \equiv \pm 2} \mathsf{H}(4n - \varkappa^2) = 2\Phi(n), \\ &2\sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) = -2\Phi(n) + 4\Psi_{-1}(n). \end{aligned}\right. \tag{6}\]

\NFolio{II}{233}Auf ein interessantes zahlentheoretisches Gesetz hat dabei die zweite Formel (5) bez. (6) geführt. Wir mussten für diesen Fall bei der arithmetischen Berechnung von \(\nu\) unterscheiden, ob \(b\) (bez. \(c\)) Rest oder Nichtrest von 5 war (cf. Formel (15) \Go{de-f-II-217}{p. 217}). Die functionentheoretische Bestimmung von \(\nu\) ergab in beiden Fällen den nämlichen Zahlwert. So ergiebt sich der Satz: \emph{Sondern wir unter allen \(\mathsf{H}(\Delta)\) Classen einer durch \(5\) teilbaren Determinante \(-\Delta\) die Classen eines durch \(5\) teilbaren Teilers vorab aus, so zeigen die zurückbleibenden Classen zur Hälfte den Charakter \(\left(\frac{P}{5}\right) = +1\), zur andern Hälfte \(\left(\frac{P}{5}\right) = -1\).}

Übrigens werden wir unter diesen Umständen das 60-fache der linken Seite der Classenzahlrelation erster Stufe von (5) (oder (6)) aus dadurch erhalten, dass wir zur ersten Gleichung die zweite, dritte und vierte, bez. mit 24, 20 und 15 multipliciert, hinzuaddieren. In der That findet sich so, wie es sein muss, rechter Hand (unter Benutzung von (5) \Go{de-f-II-229}{p. 229}):
\[-10\Phi + 12\Psi_{-1} + 48\Psi_{-1} + 40\Phi - 30\Phi + 60\Psi_{+1} = 60(\Phi + \Psi).\]

In den ursprünglichen Formeln des Hrn. \Name{Gierster} (Math. Ann. Bd. 17) ist der Summationsbuchstabe \(\varkappa\) in den Classenzahlsummen, wie wir des Vergleichs halber anmerken wollen, auf positive Zahlwerte eingeschränkt. Es fallen dadurch die Summen immer gerade halb so gross aus, als auf den linken Seiten der Relationen (1), (2) und (5), (6). Daher rührt es, dass diese Formeln nur erst dann mit den Gierster'schen Relationen in voller Übereinstimmung sind, wenn wir rechter Hand allenthalben durch 2 heben. Mögen wir die Gierster'schen Resultate für die durch 5 teilbaren \(n\) (die wir nicht noch eingehend betrachten) so umschreiben, dass \(\varkappa\), wie in den bisherigen Formeln, gleichmässig die positiven und negativen Zahlenwerte zu durchlaufen hat. \emph{Es sind dann die beiden folgenden Relationen:}
\[\left\{\begin{aligned} &\sum_{\varkappa \equiv \pm 0} \mathsf{H}_{+1}(4n - \varkappa^2) = 2\Phi(m) + 4\Phi\left(\frac{n}{25}\right) + 4\Psi\left(\frac{n}{25}\right), \\ &\sum\left(\frac{\varkappa}{5}\right)\mathsf{H}(4n - \varkappa^2) = 4\sigma(n), \end{aligned}\right.\text{\Sic{k361}} \tag{7}\]
\emph{welche Hr. \Name{Gierster} für die durch \(5\) teilbaren \(n\) gewonnen hat.} Hierbei ist \(n = 5^\mu m\), \(m \gtrless 0 \Mod{5}\) gesetzt, und \(\Phi(\nu)\), \(\Psi(\nu)\) sollen immer dann die Null bedeuten, wenn \(\nu\) keine ganze Zahl ist. In der zweiten Relation hat \(\varkappa\) alle positiven und negativen ganzen Zahlen zu durchlaufen, für welche das Argument von \(\mathsf{H}\) positiv ausfällt, und endlich definiert Hr. \Name{Gierster} das Symbol \(\sigma(n)\) durch:
\NFolio{II}{234}\[\sigma(n) = -\sum\left\{\left(\frac{A}{5}\right) + \left(\frac{D}{5}\right)\right\}A, \quad AD = n, \quad A < D.\]

Unter den übrigen von Hrn. Gierster für die niedersten Stufen berechneten Relationen schliessen sich denen der fünften am unmittelbarsten diejenigen der \emph{dritten} Stufe an; sie sind unter Gebrauch unserer Bezeichnungsweise die folgenden:
\[\text{I.}\quad n \equiv -1, \Mod{3}\]
\[\left\{\begin{aligned} \sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) &= 2\Psi(n), \\ 2\sum_{\varkappa \equiv \pm 1} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n). \end{aligned}\right. \tag{8}\]
\[\text{II.}\quad n \equiv 1, \Mod{3}\]
\[\left\{\begin{aligned} 12\sum_{\varkappa \equiv \pm 1} \mathsf{H}\left(\frac{4n - \varkappa^2}{9}\right) &= 4\Psi(n) - 2\Phi(n), \\ 4\sum_{\varkappa \equiv \pm 1} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n) + 4\Psi(n), \\ 2\sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n). \end{aligned}\right. \tag{9}\]

Gegenüber der ersten Stufe ist endlich noch sehr bemerkenswert, dass sich die Zahlen \(\mathsf{H}(\Delta)\) auf recurrentem Wege aus den Relationen einer einzelnen höheren Stufe berechnen lassen; \emph{so werden z. B. bereits die fünf Formeln} (8) \emph{und} (9) \emph{eine vollständige Definition der Symbole \(\mathsf{H}(\Delta)\) einschliessen.} Die Rechnung hat dabei den Weg zu gehen, dass jedesmal der höchste Term auf der linken Seite der einzelnen Formel (8) und (9) (d. i. derjenige mit möglichst niedrigem \(\varkappa\)) durch die übrigen Glieder und die rechte Seite ausgedrückt wird. Man hat dabei die Zahl \(\Delta\) modulo 12 zu unterscheiden und muss bei \(\Delta \equiv 0\), 11 die dritte Relation (8), (9), bei \(\Delta \equiv 3\), 4, 7, 8 hingegen bez. die vierte, fünfte, zweite und erste Relation zur Verwendung bringen. Man kann auf die Weise eine grosse Reihe von Anfangswerten \(\mathsf{H}(\Delta)\) leicht berechnen und die gefundenen Zahlen zu neuen Bestätigungen aller mitgeteilten Classenzahlrelationen benutzen.

\ShortRule
Die Transformationstheorie der elliptischen Functionen und ihre Anwendung auf die Arithmetik bringen wir hiermit zum vorläufigen Abschluss. Wie sich die künftige Fortsetzung zu gestalten hat, liegt \NFolio{II}{235}auf der Hand. Wir werden für die allgemeine Theorie der Modularcorrespondenzen (cf. \Go{de-f-II-154}{p. 154}) neue Gesichtspunkte und Hülfsmittel heranbringen müssen, um auch über das Gebiet der Hauptmoduln hinaus eine derart einfache Anschauung unserer Gegenstände zu gewinnen, wie wir sie jetzt in der Theorie der Modulargleichungen erhalten haben. Aber hierzu sind, wie wir bereits andeuteten, neue allgemeine functionentheoretische Entwicklungen erforderlich, welche über den Ansatz des Abschnitts III hinausgreifen. Indem wir uns vorbehalten, hierauf in Abschnitt VI zurückzukommen, bringen wir mit Hülfe der inzwischen gewonnenen Transformations- und Teilungsgrössen jetzt zunächst das in Bd. I noch nicht völlig erledigte functionentheoretische Grundproblem für das Gebiet der Congruenzgruppen auf allerdings indirectem Wege zum Abschluss.

\clearpage
\Drop{\Here-2-5-0}{2}{V. Analytische Behandlung des functionentheoretischen Grundproblems für die Congruenzgruppen}
\UnitStart{2-5-1}{3}{V, 1. Einführung in die Theorie der elliptischen Normalcurven nter Ordnung Cₙ}{4}
\NFolio{II}{236}\PartHead{Fünfter Abschnitt.}{Analytische Behandlung des functionentheoretischen Grundproblems für die Congruenzgruppen.}
\ChapNo{Erstes Kapitel.}\ChapTitle{Einführung in die Theorie der elliptischen Normalcurven \(n^{\text{ter}}\) Ordnung \(C_n\).}
Bei der Auflösung des functionentheoretischen Grundproblems im dritten Abschnitt hatten wir selbst nach der Einschränkung auf die Congruenzgruppen in den Resultaten noch keineswegs denselben Grad der Allgemeinheit erreicht wie bei unseren gruppentheoretischen Untersuchungen am Abschluss des zweiten Abschnitts. Die directen Schlüsse der reinen Riemann'schen Theorie der algebraischen Functionen gaben uns bei den höheren Stufenzahlen noch nicht die hinreichend eindringenden Hülfsmittel; und wir versprachen, erst vermöge der voraufgehend entwickelten Theorie der Teilung und Transformation unser gewünschtes Ziel erreichen zu können. In der That sind uns ja nun diese beiden letzteren Massnahmen zu einer ergiebigen Quelle für die Bildung von Modulfunctionen höherer Stufe aus solchen niederer Stufe sowie aus doppeltperiodischen Functionen geworden, und wir werden, um das rückständige Ziel zu erreichen, aus der Gesamtheit so entspringender Grössen geradezu nur einen ganz geringen Teil herauszugreifen brauchen.

Bei der in dieser Hinsicht zu treffenden Auswahl sowie auch betreffs des einzuschlagenden Weges lassen wir uns durch den Plan leiten, dass wir in einem ersten Teile unserer neuen Entwicklungen die Betrachtung der \emph{elliptischen Normalcurven \(n^{\text{ter}}\) Ordnung}\Fn{Cf. I \Go{de-f-I-567}{p. 567}; man vergleiche ausserdem nochmals das Citat auf Seite 23 des vorliegenden Bandes.} in den Mittelpunkt stellen wollen. Das ist einer unter mehreren möglichen \NFolio{II}{237}Wegen, und es wird uns obliegen, seine Zweckmässigkeit durch den Erfolg zu belegen. Immerhin wolle man für den Gebrauch der elliptischen Normalcurven schon jetzt folgende zwei Gesichtspunkte als massgeblich erachten: Die Betrachtung der Normalcurven setzt voraus, dass wir neben den Grössen \(\omega_1\), \(\omega_2\) vorerst auch noch mit der Variabelen \(u\) (d. i. mit dem Integral erster Gattung) arbeiten wollen; und man wird in der That noch erkennen, wie erfolgreich der Gebrauch des \(u\) selbst für Fragen der reinen Theorie der Modulfunctionen ist, falls wir dieselben auf analytischem Wege beantworten wollen. Zweitens aber: Wenn wir die durchzuführende Betrachtung gewisser doppeltperiodischer Functionen erster oder höherer Stufen (cf. \Go{de-f-II-5}{p. 5}) in das Gewand einer Theorie der elliptischen Normalcurven kleiden, so hat das in erster Linie den bekannten Zweck, dass wir vermöge der geometrischen Redeweise einer Reihe von Vorstellungen ein organisches Gefüge geben, auf welches wir Wert legen.

Es handelt sich für uns übrigens nur mehr um eine \emph{Einführung} in die Lehre von den elliptischen Normalcurven. Sowohl der durchgebildeten geometrischen Theorie dieser Curven können wir nicht ausführlich nachgehen, wie auch namentlich die Verwendung der Normalcurven für einen systematischen Ausbau der Theorie der doppeltperiodischen Functionen ausser Betracht bleibt; gleichwohl wollen wir doch am Schlusse des Kapitels kurz skizzieren, in welchem Sinne die Betrachtung der Teilung und Transformation \(n^{\text{ter}}\) Ordnung an die elliptische Normalcurve \(n^{\text{ter}}\) Ordnung geknüpft werden könnte.

\SecHead{\SecMark{2-5-1-s1}{§ 1. Die Definition der elliptischen Normalcurve nter Ordnung und die eindeutigen Transformationen derselben in sich}}{§ 1.}{Die Definition der elliptischen Normalcurve \(n^{\text{ter}}\) Ordnung und die eindeutigen Transformationen derselben in sich.}
In Band I \Go{de-f-I-568}{p. 568} hatten wir bereits vorläufig die elliptische Normalcurve \(n^{\text{ter}}\) Ordnung von der ebenen Curve dritter Ordnung des Geschlechtes \(p = 1\) aus mit Hülfe der Brill-Noether'schen Begriffsbestimmungen definiert; indessen wird es gut sein, wenn wir hier noch um einen Schritt weiter zurückgehen. Wir knüpfen etwa an die drei Veränderlichen \(u\), \(\omega_1\), \(\omega_2\), denken \emph{bei stehenden Werten von \(\omega_1\), \(\omega_2\)} die Ebene der complexen Grösse \(u\) mit der zu \(\omega_1\), \(\omega_2\) gehörenden Parallelogrammteilung versehen und bilden vorläufig ein einzelnes unter diesen Parallelogrammen durch irgend eine zugehörige doppeltperiodische Function \(m^{\text{ten}}\) Grades erster Stufe auf eine \(m\)-blättrige Riemann'sche Fläche des Geschlechtes \(p = 1\) ab, die wir in üblicher Weise \(F_m\) nennen (cf. I \Go{de-f-I-536}{p. 536} u. f.).

Man wähle nun auf der Fläche \(F_m\) irgend ein System von \(n\) Punkten aus, so giebt es nach I \Go{de-f-I-551}{p. 551} insgesamt gerade \((n - 1)\) linear-unabhängige \NFolio{II}{238}\(n\)-wertige algebraische Functionen der Fläche, welche an den bezeichneten \(n\) Stellen je einfach unendlich werden. Etwas genauer ausgedrückt heisst dies: Jede algebraische Function der \(F_m\), die an der einzelnen jener \(n\) Stellen entweder einfach unendlich wird oder endlich bleibt, im übrigen aber auf der \(F_m\) allenthalben endlich ist, lässt sich linear in \((n - 1)\) speciellen Functionen dieser Art darstellen. Diese letzteren sind dabei linear-unabhängig zu wählen; und indem wir sie nun als Cartesische Coordinaten eines Raumes \(R_{n-1}\) von \((n - 1)\) Dimensionen ansehen (cf. I \Go{de-f-I-556}{p. 556} u. f.), wird durch sie die Fläche \(F_m\) wechselweise eindeutig auf eine eigentlich im \(R_{n-1}\) gelegene Curve \(n^{\text{ter}}\) Ordnung \(C_n\) bezogen, welche eben unsere elliptische Normalcurve ist.

Um hier aber sogleich das Hülfsmittel der homogenen Coordinaten heranzuholen, gehen wir auf die Variabele \(u\) zurück und stellen unsere gerade gewählten \((n - 1)\) linear-unabhängigen Functionen der \(F_m\) nach I \Go{de-f-I-157}{p. 157} als ebenso viele Quotienten \(n\)-gliedriger \(\sigma\)-Producte dar, wobei in den Nennern überall das gleiche Product auftritt. Hier werden wir alsdann den \((n - 1)\) Producten der Zähler als \(n^{\text{tes}}\) das eine Product der Nenner coordiniert anreihen, \emph{um in den Formeln:}
\[x_i = C_i\prod_{k=1}^n \sigma(u - a_{ik}), \quad i = 1, 2, \ldots, n \tag{1}\]
\emph{die gewünschten homogenen Coordinaten des Raumes \(R_{n-1}\) zu besitzen.} Dabei sind die \(C_i\) von \(u\) unabhängige Grössen, und es hat die Summe:
\[s = \sum_{k=1}^n a_{ik}, \tag{2}\]
welche man als Residuensumme des Productes \(x_i\) bezeichnet, einen von \(i\) unabhängigen Wert, der übrigens bis auf ganzzahlige Vielfache der Perioden durch Auswahl jener \(n\) Stellen der Fläche \(F_m\) gegeben ist. \emph{Indem wir jetzt \(u\) ein einzelnes Periodenparallelogramm überstreichen lassen, wird der durch} (1) \emph{definierte Punkt \(x_i\) des Raumes \(R_{n-1}\) die geschlossene Normalcurve \(C_n\) gerade vollständig beschreiben}\Fn{Es ist dies der Ansatz, von welchem Hr. \Name{Klein} in seiner der Münchener Akademie am 3. Juli 1880 vorgelegten Note \emph{„Über unendlich viele Normalformen des elliptischen Integrals erster Gattung“} (abgedruckt Math. Ann. Bd. 17) allererst ausging; eine ausführlichere Entwicklung dieses Ansatzes ist gegeben in der im vorigen Abschnitt unter dem gekürzten Titel „Normalcurven“ häufig genannte\Sic{k214} Abhandlung Klein's, welche den hier und weiter folgenden Darlegungen des Textes zu Grunde liegt.}.

Beim Gebrauch der homogenen Coordinaten kleidet sich der \Name{Riemann-Roch}'sche \NFolio{II}{239}Satz über die Anzahl linear-unabhängiger Functionen mit jenen anfänglich gewählten \(n\) Unstetigkeitspunkten in folgende merkwürdige Form: \emph{Jedes \(n\)-gliedrige \(\sigma\)-Product von der Residuensumme \(s\), das wir etwa \(x'\) nennen mögen, ist linear und homogen in den \(n\) linear-unabhängigen \(\sigma\)-Producten \(x_i\) darstellbar:}
\[x' = \alpha_1x_1 + \alpha_2x_2 + \cdots + \alpha_nx_n, \tag{3}\]
\emph{wobei die Coefficienten \(\alpha_i\) von \(u\) unabhängig sind}\Fn{Stimmt die Residuensumme von \(x'\) mit \(s\) nur bis auf ganze Vielfache der Perioden überein, so werden nach I \Go{de-f-I-157}{p. 157} erst die Producte der \(x'\) mit einem gewissen Exponentialfactor lineare Functionen der \(x_i\) von der Gestalt (3).}. Der somit formulierte Satz, der im folgenden immer wieder zur Verwendung kommt, ist bereits lange, bevor durch Riemann und Roch das allgemeine Theorem gewonnen wurde, von Hrn. \Name{Hermite} aufgestellt worden\Fn{Man sehe \Name{Hermite}'s Brief an Jacobi vom August 1844 in Crelle's Journal Bd. 32 oder auch Jacobi's gesammelte Werke Bd. II p. 102.} und soll dieserhalb als \Name{Hermite}'scher Satz bezeichnet werden. Der Beweis des in Rede stehenden Satzes wurde natürlich ursprünglich in rein analytischer Weise erbracht, und zwar ergab er sich einfach aus dem Umstande, dass in der Reihenentwicklung der allgemeinsten \(\vartheta\)-Function \(n^{\text{ter}}\) Ordnung von gegebener Residuensumme die \(n\) ersten Coefficienten völlig unbestimmt bleiben, während mit ihnen alle folgenden eindeutig bestimmt waren.~---

Den Zahlwert der Residuensumme \(s\) hat man offenbar nur bis auf ganzzahlige Vielfache der, wie schon bemerkt, fest gegebenen Perioden \(\omega_1\), \(\omega_2\) zu nehmen. Indem man aber \(s\) auf ein Periodenparallelogramm eingeschränkt denkt, giebt es eben den wechselnden Werten des \(s\) entsprechend immer noch unendlich viele Normalcurven \(C_n\), über deren gegenseitige Beziehung wir uns des näheren zu unterrichten haben.

Zu dem Ende gehe man von der \emph{allgemeinsten rationalen Transformation der Riemann'schen Fläche \(F_m\) in sich} aus und bemerke, dass dabei das Integral erster Gattung \(u\) notwendig eine ganze lineare Substitution:
\[u' = bu + c\]
erfährt. Über die hier auftretenden Coefficienten \(b\), \(c\) lassen sich leicht erschöpfende Angaben machen, und dies ist eine wichtige, jetzt vorab von uns zu lösende Aufgabe.

Lässt man \(u\) eine Periodenbahn auf der \(F_m\) beschreiben, so muss ein Gleiches von \(u'\) gelten, d. h. es müssen die Gleichungen bestehen:
\[b\omega_1 = -\delta\omega_1 + \beta\omega_2, \quad b\omega_2 = \gamma\omega_1 - \alpha\omega_2,\]
wo wir unter \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) vier vorerst noch gar nicht näher bestimmte \NFolio{II}{240}ganze Zahlen zu verstehen haben. Das Zusammenbestehen dieser zwei Gleichungen erfordert aber als notwendige Bedingung:
\[b^2 + \varkappa b + (\alpha\delta - \beta\gamma) = 0, \quad (\varkappa = \alpha + \delta), \tag{4}\]
so dass \(b\) Wurzel einer ganzzahligen quadratischen Gleichung mit dem höchsten Coefficienten 1 ist. Eben diese nämliche Forderung ist aber an \(b^{-1}\) zu stellen, da auch umgekehrt \(u\) mit \(u'\) Periodenwege beschreiben wird; es ist demgemäss:
\[\alpha\delta - \beta\gamma = 1, \quad b = \frac{-\varkappa \pm \sqrt{\varkappa^2 - 4}}{2}. \tag{5}\]
Man setze hier zunächst den Fall, dass \(\gamma = 0\) ist; alsdann ist
\[\varkappa = \mp 2, \quad b = \pm 1, \quad u' = \pm u + c, \tag{6}\]
während \(\omega\) keiner Einschränkung unterliegt. Ist demgegenüber \(\gamma \gtrless 0\), so erhalten wir für den Periodenquotienten den particulären Wert:
\[\omega = \frac{\alpha + b}{\gamma}.\]
Soll aber der hierdurch angezeigte Punkt \(\omega\) der positiven \(\omega\)-Halbebene angehören, so darf \(b\) nicht reell sein, und also werden wir für diesen zweiten Fall \(\gamma \gtrless 0\) nur die beiden Möglichkeiten \(\varkappa = 0\) und \(\varkappa = \pm 1\) zu verfolgen haben. Ihnen entsprechen die beiden particulären Formelgruppen:
\[\varkappa = 0, \quad b = \pm i, \quad u' = \pm iu + c, \quad \omega = \frac{\alpha \pm i}{\gamma}, \tag{7}\]
\[\begin{gathered} \varkappa = \pm 1, \quad b = \pm\varrho, \quad \pm\varrho^2, \quad u' = \pm\varrho u + c, \quad \pm\varrho^2u + c, \\ \omega = \frac{\alpha \pm \varrho^{\pm 1}}{\gamma}. \end{gathered} \tag{8}\]
Diese beiden letzteren Fälle treten also nur ein, falls die Invariante \(g_3\) bez. \(g_2\) den Wert Null hat, d. i. nur im harmonischen bez. äquianharmonischen Falle (cf. I \Go{de-f-I-12}{p. 12}).

Auf der anderen Seite überzeuge man sich, dass alle bis jetzt gefundenen Formeln \(u' = bu + c\), und zwar bei ganz willkürlich bleibendem \(c\), auch wirklich Transformationen der Fläche \(F_m\) in sich darstellen. Zu diesem Zwecke wolle man die betreffende Substitution des \(u\) auf ein einzelnes Periodenparallelogramm ausüben und wird finden, dass dasselbe von „erlaubter Abänderung“\Fn{Diese Ausdrucksweise besitzt hier denselben Sinn und die gleiche functionentheoretische Bedeutung wie im zweiten Abschnitt (vgl. z. B. I \Go{de-f-I-280}{p. 280}).} abgesehen gerade in sich transformiert wird; dabei wählt man in den beiden particulären Fällen der Formeln (7) und (8) das primitive Periodenpaar zweckmässiger Weise \NFolio{II}{241}so aus, dass das Periodenparallelogramm gleichseitig wird und die Winkel \(\frac{\pi}{2}\) bez. \(\frac{\pi}{3}\), \(\frac{2\pi}{3}\) aufweist.

Gehen wir nun gleich wieder vom Periodenparallelogramm bez. der Fläche \(F_m\) zur Normalcurve zurück, so entspringt der Satz: \emph{Die elliptische Normalcurve \(C_n\) gestattet unendlich viele eindeutige Transformationen in sich; im allgemeinen sind dies diejenigen Transformationen, welche sich in der transcendenten Gestalt:}
\[u' = \pm u + c \tag{9}\]
\emph{darstellen; im harmonischen und äquianharmonischen Falle aber kommen zu} (9) \emph{noch die Substitutionen:}
\[u' = \pm iu + c \text{ \emph{bez.} } u' = \pm\varrho^{\pm 1}u + c \tag{10}\]
\emph{hinzu; die Constante \(c\) bleibt hier allenthalben unbestimmt.}

Durch vorstehende Betrachtung wird nun gerade die Frage nach der gegenseitigen Beziehung der Normalcurven getroffen, welche bei einem und demselben Periodenverhältnis \(\omega_1 : \omega_2\) den wechselnden Werten der Residuensumme \(s\) entsprechen. Führen wir nämlich unter Beibehaltung der in den Formeln (1) und (2) gebrauchten Bezeichnungsweise die Transformation \(u' = u + c\) aus, indem wir dabei \(c\) im speciellen aus \(nc = s\) berechnen und \(a_{ik} - c = a_{ik}'\) setzen, so sind die
\[x_i' = C_i\prod_{k=1}^n \sigma(u' - a_{ik}) = C_i\prod_{k=1}^n \sigma(u - a_{ik}') \tag{11}\]
nach den allgemeinen Sätzen über die Functionen der Fläche \(F_m\) mit rationalen ganzen homogenen Functionen \(G_i(x_1, x_2, \ldots)\) der ursprünglichen \(x_i\) proportional; und andrerseits stellen die \(x_i'\), wie man sieht, \(\sigma\)-Producte mit der Residuensumme Null, \(\sum_{k=1}^n a_{ik}' = 0\), vor. Indem wir also das Coordinatensystem fest denken, \emph{wird die durch \(u' = u + c\) angezeigte Transformation der Normalcurve in sich durch}
\[x_1' : x_2' : \cdots : x_n' = G_1(x_i) : G_2(x_i) : \cdots : G_n(x_i)\]
\emph{dargestellt, und auf diese Transformation kommt also der vollzogene Wechsel der Residuensumme zurück.}

Zugleich geht hieraus hervor, dass wir unsere Betrachtung nicht im Wesen beschränken, wenn wir über die Residuensumme (2) von vornherein in particulärer Weise verfügen; \emph{wir schreiben in diesem Sinne fortan für dieselbe etwa den Wert Null vor.}

Unter den Transformationen der Normalcurve \(C_n\) in sich giebt es immer einige, die in einfachster Weise \emph{Collineationen} sind. Um sie zu finden, üben wir \(u' = \pm u + c\) aus und erhalten als Residuensumme \NFolio{II}{242}für die entspringenden \(x_i'\) zunächst \(\mp nc\), indem ja \(\sigma(-u) = -\sigma(u)\) ist und die Residuensumme der \(x_i\) Null sein sollte. Ist jetzt \(\mp nc\) ein ganzzahliges Vielfaches der Perioden, so lassen sich die \(x_i'\), indem wir sie mit einem gemeinsamen Exponentialfactor versehen (cf. I \Go{de-f-I-157}{p. 157}), wieder als \(\sigma\)-Producte mit \(s = 0\) darstellen; nur in diesem Falle, dann aber auch stets, lassen sich die \(x_i'\) mit \(n\) linearen homogenen Verbindungen der ursprünglichen \(x_i\) proportional setzen. Schreiben wir also \(nc = \lambda\omega_1 + \mu\omega_2\) (wobei wir offenbar die ganzen Zahlen \(\lambda\), \(\mu\) auf das Intervall \(0,\penalty300  1,\penalty300  \ldots,\penalty300  (n - 1)\) einschränken können), so entspringt der Satz: \emph{Die elliptische Normalcurve \(n^{\text{ter}}\) Ordnung geht, den \(2n^2\) Substitutionen:}
\[u' = \pm u + \frac{\lambda\omega_1 + \mu\omega_2}{n} \tag{12}\]
\emph{entsprechend, durch \(2n^2\) Collineationen des Raumes \(R_{n-1}\) in sich selbst über, und es sind dies die einzigen derartigen Collineationen, falls weder \(g_2\) noch \(g_3\) verschwindet}\Fn{Im Falle des Verschwindens von \(g_3\) oder \(g_2\) wächst die Zahl der Collineationen der \(C_n\) in sich ersichtlich auf \(4n^2\) bez. \(6n^2\). Vom letzteren Falle haben wir bei \(n = 3\) bereits in I \Go{de-f-I-686}{p. 686} u. f. eine Anwendung zu machen gehabt.}. Diese Collineationen bilden eine Gruppe \(G_{2n^2}\), in welcher die oben (\Go{de-f-II-3}{p. 3} u. f.) betrachtete \(G_{n^2}\) eine ausgezeichnete Untergruppe des Index zwei ist\Fn{Weitere Untersuchungen über die eindeutigen Transformationen (9) der \(C_n\) in sich hat nach der geometrischen Seite hin insbesondere Hr. \Name{Segre} angestellt; z. B. zieht derselbe diejenigen im \(R_{n-1}\) gelegenen Regelflächen \((n - 2)^{\text{ter}}\) Ordnung zur näheren Betrachtung heran, deren Erzeugende jeweils die geraden Verbindungslinien zweier einander durch die grade vorliegende Transformation zugewiesenen Punkte der \(C_n\) sind. Im Falle \(n = 4\) gewinnen wir für jede Transformation eine Regelfläche 2\textsuperscript{ten} Grades, auf welcher die \(C_n\) gelegen ist. Doch vgl. man das Nähere in der I \Go{de-f-I-568}{p. 568} citierten Arbeit Segre's. Zahlreiche in gleicher Richtung liegende Untersuchungen anderer Geometer können wir nicht besonders verfolgen. Übrigens darf wohl noch bemerkt werden, dass die Collineationen der Curve 3\textsuperscript{ter} Ordnung in sich zuerst auftreten in der Arbeit von \Name{Klein}, \emph{„Über eine geometrische Interpretation\Sic{k215} der Resolventen algebraischer Gleichungen“}, Math. Ann. Bd. 4 (1872\Sic{k216}); vgl. insbesondere p. 353 u. f. daselbst. Hieran reiht sich zunächst weiter der Aufsatz von \Name{Harnack}, \emph{Über die Darstellung der Raumcurve vierter Ordnung erster Species durch doppeltperiodische Functionen}, Math. Ann. Bd. 12 (1877).}.

\SecHead{\SecMark{2-5-1-s2}{§ 2. Geometrische Folgerungen über die Normalcurven Cₙ vermöge der Methode des Projicierens}}{§ 2.}{Geometrische Folgerungen über die Normalcurven \(C_n\) vermöge der Methode des Projicierens.}
In Bd. I \Go{de-f-I-560}{p. 560} u. f. haben wir bei den Normalcurven beliebiger Geschlechter \(p\) eine Art geometrischer Deduction erwähnt, die man als Methode des Projicierens und Schneidens bezeichnet, und die insbesondere \NFolio{II}{243}von den modernen italienischen Geometern zur Anwendung gebracht ist. Wir werden hier durch Überlegungen dieser Art ohne Mühe eine Reihe von Aufschlüssen über die elliptischen Normalcurven ableiten können.

Bei fest gegebenen Werten \(\omega_1\), \(\omega_2\) (oder, noch besser gesagt, bei gegebenen \(g_2\), \(g_3\)) giebt es im Sinne des vorigen Paragraphen für die projective Auffassung im wesentlichen nur eine einzige Normalcurve \(C_n\), die eigentlich im \(R_{n-1}\) gelegen ist. Man projiciere jetzt die \(C_n\) von einem Punkte des \(R_{n-1}\) auf eine durch diesen Punkt nicht hindurchgehende Ebene des \(R_{n-1}\), d. i. genauer gesprochen: auf einen im \(R_{n-1}\) gelegenen linearen Raum \(R_{n-2}\) von \((n - 2)\) Dimensionen, der das Projectionscentrum nicht enthält. Zwei Fälle haben wir hierbei zu unterscheiden, je nachdem nämlich das Projectionscentrum auf der \(C_n\) selbst gelegen ist oder nicht. \emph{Als Projection finden wir im ersten Fall die Normalcurve \(C_{n-1}\) des \(R_{n-2}\), im zweiten Fall aber eine elliptische Curve \(C_n\) der \(n^{\text{ten}}\) Ordnung des Raumes \(R_{n-2}\).}

Der fraglichen Massnahme werden wir leicht eine analytische Grundlage verleihen und damit den eben ausgesprochenen Satz belegen. Wir wählen zu dem Ende das Coordinatenpolyeder der \(x_i\) derart, dass das Projectionscentrum in die Ecke
\[x_1 = x_2 = \cdots = x_{n-1} = 0\]
zu liegen kommt, während die gegenüberliegende Seite \(x_n = 0\) die Projectionsbasis \(R_{n-2}\) sein soll. Die fragliche Projection besteht dann einfach in der Abstreifung der \(n^{\text{ten}}\) Variabelen \(x_n\) und Deutung der übrigen als homogener Coordinaten des \(R_{n-2}\). Liegt dabei die zum Projectionscentrum gewählte Ecke auf der \(C_n\) und kommt ihr der Wert \(u = a\) des Integrals zu, so haben die \((n - 1)\) ersten \(\sigma\)-Producte \(x_i\) den Factor \(\sigma(u - a)\) gemeinsam. Indem wir also ihre Verhältnisse als homogene Coordinaten des \(R_{n-2}\) deuten, können wir den gemeinsamen Factor \(\sigma(u - a)\) fortheben und haben dann thatsächlich nur noch mit \((n - 1)\)-gliedrigen \(\sigma\)-Producten zu thun. Im anderen Falle (dass nämlich das Projectionscentrum nicht auf der \(C_n\) gelegen ist) bleiben die \(x_1, \ldots, x_{n-1}\) \(n\)-gliedrige \(\sigma\)-Producte und werden also auch im \(R_{n-2}\) das Periodenparallelogramm der \(u\)-Ebene auf eine \(C_n\) der Ordnung \(n\) abbilden.

Bei der soeben vollzogenen Projection von einem Curvenpunkte aus haben wir übrigens stillschweigend die Voraussetzung gemacht, dass derselbe kein mehrfacher Punkt der \(C_n\) sei. Indem wir auch weiter an einer dementsprechenden Wahl des Projectionscentrums auf der \(C_n\) festhalten, mögen wir die \(C_{n-1}\) in die \(C_{n-2}\) des \(R_{n-3}\), diese \NFolio{II}{244}in die \(C_{n-3}\) des \(R_{n-4}\) u. s. w. projicieren\Fn{Diese auf einander folgenden Massnahmen lassen sich übrigens auch in einen Schritt zusammenziehen; so z. B. werden wir die beiden ersten Projectionen zusammengenommen auch als \emph{eine} Projection der \(C_n\) von der Polyederkante \(x_1 = x_2 = \cdots = x_{n-2} = 0\) auf den durch \(x_{n-1} = x_n = 0\) dargestellten linearen \(R_{n-3}\) auffassen. Man mache sich diese Verhältnisse am Beispiele der \(C_4\) deutlich; die Tetraederkante, von der aus wir projicieren, muss dabei eine Secante der \(C_4\) sein, um als Projection der \(C_4\) auf die gegenüberliegende Tetraederkante die letztere in doppelter Überdeckung zu erhalten.}. Letzten Endes kommen wir solcherweise zur \(C_4\) des \(R_3\), zur \(C_3\) des \(R_2\) und endlich zur doppelt überdeckten Geraden mit vier Verzweigungspunkten (cf. I \Go{de-f-I-568}{p. 568}). Hier haben wir nun folgende geometrisch evidente Überlegung: Da die ebene \(C_3\) des Geschlechtes \(p = 1\) weder doppelt zählende Curvenzüge noch auch mehrfache Punkte aufweist, so können solche auch bei der \(C_4\) des \(R_3\), bei der \(C_5\) des \(R_4\) u. s. w. nicht eintreten: \emph{Die elliptische Normalcurve \(C_n\) des \(R_{n-1}\) weist also weder doppelt zählende Züge noch überhaupt mehrfache Punkte auf;} einen Satz, den man natürlich auch analytisch als eine Eigenschaft der \(n\)-gliedrigen \(\sigma\)-Producte \(x_i\) aussprechen kann.

Einen Augenblick verweilen wir noch bei dem Falle, dass auch Projectionen von Punkten, die nicht auf der Curve liegen, mit zur Ausführung kommen. Da werden wir, allgemein zu reden, elliptische Curven \(n^{\text{ter}}\) Ordnung im Raume \(R_\nu\) von \(\nu < n - 1\) Dimensionen erhalten. Umgekehrt bemerkt man aber auch aufs leichteste (durch Betrachtung der zugehörigen \(\sigma\)-Producte), dass jede in einem \(R_\nu\) gelegene elliptische Curve \(C_n\) einer Ordnung \(n > \nu + 1\) als Projection der einen \(C_n\) des \(R_{n-1}\) angesehen werden kann. Diese allgemeinen elliptischen Curven des \(R_\nu\) mit einer Ordnung \(> \nu + 1\) treten nun an Einfachheit in mehrfacher Rücksicht hinter der einen diesem Raume \(R_\nu\) angehörenden Normal-\(C_{\nu+1}\) zurück. Erstlich ist gar nicht ausgeschlossen, dass jene Curven mehrfache Punkte aufweisen mögen, ein Umstand, der für \(\nu = 2\) sogar notwendig auftritt. Auf der anderen Seite aber bemerke man, dass es auch für den projectiven Standpunkt selbst schon bei \(n = \nu + 2\) nicht mehr nur eine, sondern unendlich viele wesentlich verschiedene elliptische Curven im \(R_\nu\) giebt, was man vermöge einer kleinen Zwischenbetrachtung durch die Willkür des frei im \(R_{\nu+1}\) zu wählenden Projectionscentrums zu begründen hat.~---

Endlich verwenden wir die Methode des Projicierens mit Vorteil bei der Discussion einer algebraischen Darstellung der Normalcurve \(n^{\text{ter}}\) Ordnung. Um eine solche zu Wege zu bringen, bilden wir uns die \(\frac{n(n + 1)}{2}\) quadratischen Verbindungen der \(x_i\) und bemerken, dass \NFolio{II}{245}dieselben \(2n\)-gliedrige \(\sigma\)-Producte der Residuensumme Null vorstellen. Nach dem Hermite'schen Satze können also unter ihnen höchstens \(2n\) linear-unabhängige Grössen vorkommen, während sich durch diese die übrigen \(\frac{n(n - 3)}{2}\) Producte \(x_ix_k\) linear darstellen lassen. \emph{So entspringen \(\frac{n(n - 3)}{2}\) linear-unabhängige homogene Relationen zweiten Grades zwischen den \(x_i\); wir werden dieselben als ebenso viele Flächen zweiten Grades des \(R_{n-1}\) deuten, auf deren jeder die \(C_n\) ganz gelegen ist.} Thatsächlich werden wir weiter unten \(2n\) linear-unabhängige \(2n\)-gliedrige \(\sigma\)-Producte auf dem gekennzeichneten Wege gewinnen und können daraufhin die \(\frac{n(n - 3)}{2}\) quadratischen Relationen unmittelbar hinschreiben. Es ist interessant schon hier zu bemerken, dass diese Relationen nicht nur, wie wir schon andeuteten, von einander linear-unabhängig sind, \emph{sondern dass auch umgekehrt jede neue quadratische Relation nur eine lineare Combination jener \(\frac{n(n - 3)}{2}\) Gleichungen ist.} Auch letzteren Umstand folgert man leicht aus der linearen Unabhängigkeit jener zunächst gebildeten \(2n\) \(\sigma\)-Producte\Fn{In derselben Weise liessen sich auch die cubischen, biquadratischen etc. Relationen zwischen den \(x\) behandeln.}.

Man kann nun vermöge der Methode des Projicierens den Beweis erbringen, \emph{dass die eben genannten \(\frac{n(n - 3)}{2}\) Flächen zweiten Grades die Normalcurve \(n^{\text{ter}}\) Ordnung rein zum Ausschnitt bringen.} Man setze nämlich, die Flächen hätten ausser der \(C_n\) noch einen weiteren Bestandteil \(C^{(n)}\) gemein, und wende nun Projection von einem Punkte der \(C_n\) aus an. Um zu beschreiben, was hierbei aus den Flächen zweiten Grades wird, kleiden wir die leicht zu bewerkstelligende analytische Deduction sogleich in ein geometrisches Gewand. Wir fassen die \(\frac{n(n - 3)}{2}\) Flächen als Individuen eines \(\frac{n^2 - 3n - 2}{2}\)-fach unendlichen linearen Systems solcher Flächen auf und finden in diesem insbesondere ein \(\frac{n^2 - 5n + 2}{2}\)-fach unendliches lineares System von Kegeln, deren gemeinsame Spitze das Projectionscentrum ist. Nur diese Kegel liefern nach Ausführung der Projection im \(R_{n-2}\) ein System von \(\frac{(n - 1)(n - 4)}{2}\) linear-unabhängigen Flächen zweiten Grades, welche nun ihrerseits im Sinne unserer Annahme die Curve \(C_{n-1} + C^{(n-1)}\) ausschneiden werden. Hier wolle man beachten, dass diese letztere Curve jedenfalls die gesamte Projection des Durchschnitts \(C_n + C^{(n)}\) der \NFolio{II}{246}Flächen 2\textsuperscript{ten} Grades im \(R_{n-1}\) aufweisen muss, und dass eben deshalb, wofern ein Teil \(C^{(n)}\) wirklich vorkommt, jedenfalls auch ein Curvenzug \(C^{(n-1)}\) auftreten muss. Die nämliche Überlegung wiederhole man bis zum Raume \(R_3\) herab, wo jetzt offenbar zwei Flächen zweiten Grades mehr als eine \(C_4\) gemeinsam haben müssten, sofern ein Zug \(C^{(4)}\) wirklich auftreten sollte. Indem man aber weiss, dass die elliptische Normal-\(C_4\) des \(R_3\) der vollständige Durchschnitt zweier Flächen zweiten Grades ist, ergiebt sich jetzt umgekehrt unsere obige Behauptung betreffs des reinen Ausschnitts der \(C_n\).

\SecHead{\SecMark{2-5-1-s3}{§ 3. Das kanonische Coordinatensystem der C₃ und seine Verallgemeinerung für die Cₙ}}{§ 3.}{Das kanonische Coordinatensystem der \(C_3\) und seine Verallgemeinerung für die \(C_n\).}
Die Bedeutung, welche den elliptischen Normalcurven für die Probleme der Teilung und Transformation zukommt, wird dadurch begründet, dass wir besonders charakteristische Coordinatensysteme für die Darstellung der \(C_n\) zu Grunde legen können. Wir werden in diesem Sinne gut thun, hier zunächst einige der gebräuchlichen Coordinatensysteme der ebenen \(C_3\) in die Discussion zu ziehen und beginnen mit der Betrachtung der wohlbekannten Gleichungsform
\[\wp'^2 = 4\wp^3 - g_2\wp - g_3,\]
die wir aber sogleich unter Einführung der homogenen Coordinaten:
\[x_1 : x_2 : x_3 = \wp' : \wp : 1 \tag{1}\]
in die homogene Gestalt umsetzen:
\[x_1^2x_3 - 4x_2^3 + g_2x_2x_3^2 + g_3x_3^3 = 0.\FnM \tag{2}\]\FnT{Indem man übrigens auf die Formeln (3) in I p. 157 zurückgeht, stellen sich die hier auftretenden \(x_i\) mit gewissen dreigliedrigen \(\sigma\)-Producten proportional dar, womit formeller Anschluss an das Gleichungssystem (1) des vorletzten Paragraphen gewonnen ist.}

Die hiermit geschriebene Gleichungsform der \(C_3\) heisse die \emph{kanonische}, einen Namen, den wir zugleich auf das ihr zu Grunde liegende Coordinatensystem übertragen. Indem wir sogleich den geometrischen Sinn des kanonischen Coordinatensystems beschreiben wollen, möge man vorerst noch bemerken, in welch' naher Beziehung die kanonische Gestalt (2) zur linearen Invariantentheorie der ternären cubischen Formen steht. Eine Form dieser Art besitzt bekanntermassen zwei Invarianten, die man nach \Name{Aronhold}, welcher sie auffand, durch \(S\) und \(T\) bezeichnet. Die erste unter ihnen ist von vierter, die andere von sechster Dimension in den Coefficienten, und man findet ihre vollständigen Ausdrücke z. B. in den Salmon'schen Vorlesungen über \NFolio{II}{247}höhere ebene Curven. Berechnet man nun für die Form (2) die beiden fraglichen Invarianten, so kommt:
\[S = -\frac{4}{27}g_2, \quad T = \frac{64}{27}g_3; \tag{3}\]
\emph{es sind also von numerischen Bestandteilen abgesehen unmittelbar die beiden Aronhold'schen Invarianten, welche die Coefficienten unserer kanonischen Gleichungsform abgeben.} Will man Gleichung (2) noch so umformen, dass nur noch die absolute rationale Invariante \(J\) allein in den Coefficienten auftritt, so wende man zu dem Zweck die Transformation an:
\[x_1 : x_2 : x_3 = (g_3^{\frac{3}{2}} \cdot y_1) : (g_3g_2^{\frac{1}{2}} \cdot y_2) : (g_2^{\frac{3}{2}} \cdot y_3). \tag{4}\]
Die Gleichung (2) nimmt daraufhin die Gestalt an:
\[y_1^2y_3 - 4y_2^3 + \frac{27J}{1 - J}(y_2y_3^2 + y_3^3) = 0.\text{\Sic{k362}} \tag{5}\]

Überall sind es hier nur die \emph{rationalen} Invarianten (cf. I. \Go{de-f-I-3}{p. 3} u. f.), welche in den Coefficienten unserer Gleichungen (2) und (5) auftreten. Man halte hieran im Gegensatz zu späteren Entwicklungen fest, wo wir auch wieder \emph{irrationale} Invarianten als Gleichungscoefficienten antreffen werden. Vor allem ziehe man aber aus der Rationalität der Coefficienten von (2) sogleich den nachfolgenden Schluss: \emph{Eine beliebig vorgelegte elliptische \(C_3\) lässt sich nur durch eine einzige Gleichung der kanonischen Gestalt darstellen;} denn es sind eben die Coefficienten der letzteren rational in denjenigen der ursprünglichen Gleichung. Man wird im Anschluss hieran gleich fragen, durch wieviele unterschiedene lineare Transformationen eine vorgelegte allgemeine Gleichungsform der \(C_3\) in die kanonische Gestalt übergeführt wird: \emph{Offenbar giebt es insgesamt achtzehn derartige Transformationen}\Fn{Im Falle \(g_3 = 0\) und \(g_2 = 0\) wird es in analoger Weise ersichtlich 36 bez. 54 lineare Transformationen einer allgemeinen Gleichungsform in die kanonische Gestalt geben.}, dem Umstande entsprechend, dass die \(C_3\) durch achtzehn Collineationen in sich übergeht.

Bei dieser Sachlage muss es für die Normalcurve dritter Ordnung immer achtzehn verschiedene kanonische Coordinatensysteme geben, die insofern mit einander gleichberechtigt sind, als sie alle aus einem unter ihnen durch die Collineationen der \(G_{18}\) entstehen. Es ist hiermit noch keineswegs behauptet, dass es nun auch achtzehn unterschiedene kanonische Coordinaten\emph{dreiecke} giebt; vielmehr kann das einzelne unter ihnen sehr wohl bei einer in der \(G_{18}\) enthaltenen \(G_\nu\) mit \(\nu > 1\) in sich übergehen. Wir könnten in diesem Betracht sehr leicht analytisch das Nähere feststellen; inzwischen gelangen wir durch eine \NFolio{II}{248}geometrische Betrachtung des kanonischen Systems noch zu einem besseren Überblick. Dabei ist nun sofort zu sehen, dass \(x_3 = 0\) eine \emph{Wendetangente} unserer Curve ist, deren Berührungspunkt in der Ecke \(x_2 = x_3 = 0\) liegt, und dass die zu diesem Wendepunkte gehörende \emph{harmonische Polare} durch \(x_1 = 0\) dargestellt ist. Um die Bedeutung der dritten Dreiecksseite zu finden, schneide man die \(C_3\) mit dem vom fraglichen Wendepunkte ausgehenden Geradenbüschel \(\varkappa_3x_2 - \varkappa_2x_3 = 0\). Unter diesen Geraden giebt es vier Tangenten der \(C_3\), deren Parameter \(\varkappa_2\), \(\varkappa_3\) sich, wie man leicht berechnet, aus
\[\varkappa_3(4\varkappa_2^3 - g_2\varkappa_2\varkappa_3^2 - g_3\varkappa_3^3) = 0 \tag{6}\]
bestimmen. Mit Rücksicht auf I \Go{de-f-I-17}{p. 17} u. f. ergiebt sich also, dass durch \(x_2 = 0\) \emph{die lineare Polare der Wendetangente \((\varkappa_3 = 0)\) in Bezug auf die drei anderen Tangenten} (6) dargestellt ist. Da eine ebene \(C_3\) des Geschlechtes \(p = 1\) neun Wendepunkte hat, \emph{so giebt es auf Grund unserer geometrischen Analyse insgesamt neun kanonische Coordinatendreiecke.} Ein jedes unter ihnen muss demnach bei einer \(G_2\) unverändert bleiben. Diese \(G_2\) ist auch wieder geometrisch von vornherein zu erkennen, denn die zum Wendepunkt \(x_2 = x_3 = 0\) als Centrum und zur harmonischen Polare \(x_1 = 0\) als Axe gehörende harmonische Perspectivität (cf. I \Go{de-f-I-709}{p. 709}) muss offenbar die \(C_3\) wie das Coordinatendreieck der \(x_i\) in sich überführen.

Die neun harmonischen Perspectivitäten der \(C_3\) in sich sind offenbar diejenigen Operationen der \(G_{18}\), welche sich in der transcendenten Gestalt \(u' = -u + c\) darstellen. Insbesondere gehört \(u' = -u\) zum Coordinatendreieck (1), und es stellt sich diese Transformation algebraisch in einfachster Weise durch Zeichenwechsel des \(x_1\) bei unveränderten \(x_2\), \(x_3\) dar. Die übrigen neun Transformationen:
\[u' = u + \frac{\lambda\omega_1 + \mu\omega_2}{3} \tag{7}\]
der \(C_3\) in sich, welche für sich eine Untergruppe \(G_9\) der \(G_{18}\) bilden, werden sich in den \(x_i\) durch solche lineare Substitutionen darstellen, deren neun Coefficienten (abgesehen freilich von der Identität \(u' = u\)) durchgehends von Null verschieden sind. Es ist ein Leichtes, über diese Coefficienten nähere Angaben zu machen. Wir bezeichnen dabei die \(\wp\)- und \(\wp'\)-Function des besonderen Argumentes (7) durch \(\wp_{\lambda, \mu}(u)\) und \(\wp_{\lambda, \mu}'(u)\) und haben nun offenbar die beiden Ansätze:
\[\wp_{\lambda, \mu}'(u) = \frac{a_1\wp'(u) + a_2\wp(u) + a_3}{c_1\wp'(u) + c_2\wp(u) + c_3}, \quad \wp_{\lambda, \mu}(u) = \frac{b_1\wp'(u) + b_2\wp(u) + b_3}{c_1\wp'(u) + c_2\wp(u) + c_3}, \tag{8}\]
wo die \(a_i\), \(b_i\), \(c_i\) von \(u\) unabhängige Coefficienten sind. Um z. B. die \(b_i\), \(c_i\) zu bestimmen, bemerke man, dass
\NFolio{II}{249}\[\wp_{\lambda, \mu}(u) \cdot \{c_1\wp'(u) + c_2\wp(u) + c_3\} - b_1\wp'(u) - b_2\wp(u) - b_3 = 0 \tag{9}\]
unabhängig von \(u\) erfüllt sein muss. Entwickelt man also die linke Seite von (9) in eine Reihe nach ansteigenden Potenzen von \(u\), wobei für \(\wp(u)\), \(\wp'(u)\) die Formeln I \Go{de-f-I-149}{p. 149} (1), für \(\wp_{\lambda, \mu}(u)\) aber die Taylor'sche Entwicklung:
\[\wp_{\lambda, \mu}(u) = \wp_{\lambda, \mu} + u \cdot \wp_{\lambda, \mu}' + \frac{u^2}{2}\wp_{\lambda, \mu}'' + \frac{u^3}{6}\wp_{\lambda, \mu}''' + \cdots \tag{10}\]
Anwendung findet\Fn{Man vergl. die im vorigen Abschnitt \Go{de-f-II-12}{p. 12} eingeführte Bezeichnungsweise der Teilwerte.}, so muss der Coefficient jeder einzelnen Potenz von \(u\) in der für (9) entspringenden Reihe identisch verschwinden; so erhält man lineare Gleichungen zur Bestimmung von \(b_i\), \(c_i\). Überdies beachte man, dass nicht nur das Quadrat von \(\wp'(u)\) ganz und rational in \(\wp(u)\), \(g_2\), \(g_3\) ist, sondern dass vor allem die sämtlichen höheren Ableitungen \(\wp''(u), \cdots\) ganz und rational in \(\wp(u)\), \(\wp'(u)\), \(g_2\), \(g_3\) dargestellt werden können. Indem ein analoger Gedankengang offenbar auf die erste Gleichung (8) Anwendung findet, lassen sich die Coefficienten \(a\), \(b\), \(c\) als rationale ganze Functionen von \(g_2\), \(g_3\) und den beiden besonderen Teilwerten \(\wp_{\lambda, \mu}\), \(\wp_{\lambda, \mu}'\) darstellen. Von \(\wp_{\lambda, \mu}'\) lassen sich alle höheren Potenzen als die erste, von \(\wp_{\lambda, \mu}\) alle höheren als die dritte entfernen (cf. Formel (3) \Go{de-f-II-16}{p. 16}); hat man diese Rechnung durchgeführt, so sind die Coefficienten jeder der Gleichungen (8) bis auf einen allen gemeinsamen Factor eindeutig bestimmt.

Die elementare Durchführung der hiermit skizzierten Rechnung führt auf die nachfolgende, sogleich wieder homogen geschriebene Substitution:
\[\left\{\begin{aligned} \pi x_1' &= 8\wp_{\lambda\mu}'^2 \cdot x_1 - 4\wp_{\lambda\mu}'(12\wp_{\lambda\mu}^2 - g_2) \cdot x_2 \\ &\quad - 4\wp_{\lambda\mu}'(\wp_{\lambda\mu}^3 - 5g_2\wp_{\lambda\mu} - 6g_3) \cdot x_3, \\ \pi x_2' &= 8\wp_{\lambda\mu}\wp_{\lambda\mu}' \cdot x_1 - 4(4\wp_{\lambda\mu}^3 - 3g_2\wp_{\lambda\mu} + 4g_3) \cdot x_2 \\ &\quad + (4g_2\wp_{\lambda\mu}^2 + 24g_3\wp_{\lambda\mu} + g_2^2) \cdot x_3, \\ \pi x_3' &= 8\wp_{\lambda\mu}' \cdot x_1 + 4(12\wp_{\lambda\mu}^2 - g_2) \cdot x_2 \\ &\quad - 4(4\wp_{\lambda\mu}^3 - g_2\wp_{\lambda\mu} + 2g_3) \cdot x_3, \end{aligned}\right.\text{\Sic{k363}\Sic{k364}\Sic{k365}} \tag{11}\]
wobei unter \(\pi\) der Proportionalitätsfactor verstanden ist. Indem wir nun noch der Combination \(\lambda = \mu = 0\) in (7) die identische Substitution der \(x_i\) zuordnen, liefern uns die verschiedenen Werte \(\lambda\), \(\mu\) insgesamt neun Substitutionen, welche eine Gruppe bilden. Natürlich wird, falls wir durch Combination zweier solchen Substitutionen eine dritte Operation der \(G_9\) wirklich herstellen wollen, ein ausgedehnter Gebrauch \NFolio{II}{250}von denjenigen algebraischen Relationen zu machen sein, welche für die \(\wp_{\lambda, \mu}\), \(\wp_{\lambda, \mu}'\), als für ganze Modulformen dritter Stufe, in Gültigkeit sind. In entsprechender Weise kommen die speciellen Teilungsgleichungen selbst zur Anwendung, falls wir die Gleichung (2) thatsächlich durch die Substitution (11) in sich selbst überführen wollen.

Die Verallgemeinerung des kanonischen Coordinatensystems für die Normalcurven \(C_4\), \(C_5\) u. s. w. lässt sich in mehrfacher Art erreichen. Immer liegt nur der Nachdruck darauf, dass wir ausschliesslich mit den \emph{rationalen} Invarianten oder, um es gleich anders zu sagen, mit Grössen \emph{erster} Stufe zu thun haben wollen. Dies erreichen wir z. B., wenn wir für die \(C_n\) des \(R_{n-1}\) als Cartesische Coordinaten \(\wp(u),\penalty300  \wp'(u),\penalty300  \wp''(u),\penalty300  \ldots,\penalty300  \wp^{(n-1)}(u)\)\Sic{k366} zu Grunde legen\Fn{Etwas anders ist die Verallgemeinerung des kanonischen Coordinatensystems in „Normalcurven“ § 7 durchgeführt.}; dass diese Grössen auch wirklich linear-unabhängig sind, erkennt man leicht aus den Anfangsgliedern der Reihenentwicklungen nach \(u\). Es werden dann z. B. die beiden linear-unabhängigen Flächen zweiten Grades, welche die Raumcurve vierter Ordnung als Durchschnitt haben, durch die beiden Gleichungen
\[\left\{\begin{gathered} 2\wp'' - 12\wp^2 + g_2 = 0, \\ 3\wp'^2 - 2\wp\wp'' + 2g_2\wp + 3g_3 = 0 \end{gathered}\right. \tag{12}\]
gegeben sein, in deren Coefficienten ausser numerischen Bestandteilen nur die Invarianten \(g_2\), \(g_3\) enthalten sind. An Stelle von (8) treten jetzt die Gleichungen:
\[\wp_{\lambda, \mu}(u) = \frac{a_1\wp''(u) + a_2\wp'(u) + a_3\wp(u) + a_4}{b_1\wp''(u) + b_2\wp'(u) + b_3\wp(u) + b_4}, \text{ etc.} \tag{13}\]
Die Bemerkungen über die Coefficienten der Gleichungen (13) übertragen sich vom Falle \(n = 3\) her ohne weiteres, wie man denn offenbar auch ganz allgemein bei der elliptischen Normalcurve \(n^{\text{ter}}\) Ordnung wiederum entsprechende Verhältnisse antrifft. Wir haben übrigens um so weniger Veranlassung, hierbei noch ausführlicher zu verweilen, als das kanonische Coordinatensystem für unsere späteren Zwecke der engeren Modultheorie nicht entfernt eine gleich wichtige Bedeutung besitzt, wie das nun zu besprechende „singuläre“ System.

\SecHead{\SecMark{2-5-1-s4}{§ 4. Das singuläre Coordinatensystem für die Normalcurve C₃. Erste Einführung der Grössen Xα}}{§ 4.}{Das singuläre Coordinatensystem für die Normalcurve \(C_3\).\Fn{Man vergl. hier die noch mehrfach zu nennende Arbeit von Hrn. \Name{Bianchi}, \emph{Über die Normalformen dritter und fünfter Stufe des elliptischen Integrals erster Gattung}, Math. Ann. Bd. 17 (1880).} Erste Einführung der Grössen \(X_\alpha\).}
Mit Rücksicht auf sein Verhalten gegenüber der Modulgruppe könnten wir das kanonische Coordinatensystem der Normalcurve \(n^{\text{ter}}\) \NFolio{II}{251}Ordnung auch als dasjenige der \emph{ersten} Stufe bezeichnen. Es hat sich aber des weiteren gezeigt, dass man in übersichtlicher Weise ein anderes Coordinatensystem für die \(C_n\) aufbauen kann, welches eine gleich innige Beziehung zur \(n^{\text{ten}}\) Stufe aufweist; wir werden dieses neue Coordinatensystem als das \emph{singuläre} benennen. Im Falle \(n = 3\), den wir wieder zunächst besonders betrachten, handelt es sich einfach um die sogenannte \Name{Hesse}'sche Normalform der Curvengleichung. Die letztere lautet bekanntlich:
\[X_0^3 + X_1^3 + X_2^3 + 6aX_0X_1X_2 = 0; \tag{1}\]
wir haben dabei die Coordinaten, wie es hinfort allgemein bei Zugrundelegung des singulären Coordinatensystems geschehen mag, durch den Buchstaben \(X\) bezeichnet.

Um an dieser Gleichung die allgemeinen Überlegungen von \Go{de-2-5-1-s1}{§ 1} und \Go{de-2-5-1-s2}{§ 2} zu specialisieren, so bemerke man zunächst, dass sich die \(G_{18}\) aller Collineationen der \(C_3\) in sich unter Zugrundelegung der \(X_\alpha\) äusserst einfach darstellt. Es wird nämlich (1) erstlich bei den sechs Permutationen der \(X_\alpha\), welche eine Untergruppe \(G_6\) bilden, in sich übergehen, ausserdem aber bei der aus \(X_\alpha' = \varrho^\alpha X_\alpha\) entspringenden \(G_3\), welche mit der \(G_6\) zusammen die \(G_{18}\) bilden wird\Fn{Die Specialfälle \(g_2 = 0\) und \(g_3 = 0\) lassen wir hier der Kürze halber ausser Betracht.}. Man sieht, \emph{dass das Coordinatendreieck der \(X_\alpha\) durch alle achtzehn Collineationen der \(G_{18}\) in sich transformiert wird}, und eben deshalb müssen die neun Schnittpunkte desselben mit der \(C_3\), von denen übrigens zufolge leichter Rechnung keine zwei coincidieren, ein System von neun Punkten der \(C_3\) bilden, das durch alle in Rede stehenden achtzehn Collineationen in sich übergeführt wird. Man wird sofort vermuten, dass wir hier mit dem System der neun Wendepunkte der \(C_3\) zu thun haben, und beweist solches in der That auf Grund bekannter Sätze über Curven 3\textsuperscript{ter} Ordnung durch Berechnung der Hesse'schen Curve von (1), für welche wir die Gleichungsform gewinnen:
\[X_0^3 + X_1^3 + X_2^3 - \frac{1 + 2a^3}{a^2} \cdot X_0X_1X_2 = 0.\]

Es ist nun ein bekannter Satz aus der Theorie der ebenen Curven dritter Ordnung, dass sich die neun Wendepunkte auf vier Weisen durch je drei gerade Linien ausschneiden lassen, und man benennt diese vier Tripel von Geraden als die vier \emph{Wendedreiecke} der \(C_3\). Indem das Dreieck der \(X_\alpha\) zu ihnen gehört, finden wir vor allen Dingen das \NFolio{II}{252}Resultat, \emph{dass unser singuläres Coordinatendreieck der \(C_3\) eines unter vier coordinierten ist.} Wir können daraufhin leicht die Anzahl aller singulären Coordinatensysteme selbst bestimmen, indem wir abzählen, wieviel Substitutionen \(X_\alpha' = c_\alpha X_\beta\) aus (1) wieder eine Gleichung derselben Gestalt herstellen. Offenbar aber darf man zu solchem Zwecke erstlich jedes \(X_\alpha\) mit einer beliebigen multiplicativen dritten Einheitswurzel versehen, was für die Quotienten der \(X_\alpha\) neun Möglichkeiten giebt. Combinieren wir dieselben mit den sechs Permutationen der \(X_\alpha\), so entspringen bei festliegendem Dreieck noch 54 verschiedene Systeme, \emph{so dass die Gesamtzahl aller singulären Coordinatensysteme für die Normalcurve dritter Ordnung sich zu \(216\) berechnet.}

Statt hier übrigens von 216 Coordinatentransformationen zu reden, können wir ein erstes System auch festhalten und nun die entspringenden 216 Substitutionen als eine Gruppe \(G_{216}\) von Collineationen der Ebene auffassen. Indem dann (1) bei einer Untergruppe \(G_{18}\) in sich selbst übergeht, entspringen insgesamt zwölf unterschiedene Gleichungen (1), \emph{d. h. der Coefficient \(a\) ist eine zwölfwertige Grösse}\Fn{Die bei dieser Auffassung eintretenden zwölf Curven \(C_3\) gehören übrigens alle dem sog. syzygetischen Büschel an, das sich aus Grundcurve und Hesse'scher Curve linear zusammensetzt (vgl. \Name{Clebsch-Lindemann}, \emph{Vorlesungen über Geometrie} I p. 505); im harmonischen Falle werden jene zwölf Curven zu je zwei, im äquianharmonischen zu je dreien identisch.}. Um die nähere Bedeutung derselben aufzudecken, stellen wir die nachfolgende Betrachtung an.

Wenn wir von einer vorgelegten allgemeinen Gleichungsform der \(C_3\) durch eine der 216 Substitutionen zur Hesse'schen Normalform gehen, so wird dabei \(a\) jedenfalls eine homogene Function nullter Dimension der ursprünglichen Coefficienten werden. Stellen wir also gleich fest, \emph{dass \(a\) als zwölfwertige Function der absoluten Invariante \(J\) allein betrachtet werden kann.} Des näheren gelingt es leicht, alle zwölf Werte \(a\) in einem unter ihnen auszudrücken. Erstlich werden bei der \(G_{54}\), welche das Coordinatendreieck der \(X_\alpha\) in sich transformiert, offenbar neben \(a\) selbst noch die beiden Werte \(a' = \varrho a\), \(a' = \varrho^2a\) treten. Weiter aber müssen wir vom Dreieck der \(X_\alpha\) den Übergang zu einem zweiten Wendedreieck finden und merken zu dem Ende als die Coordinaten \(X_\alpha\) der neun Wendepunkte an:
\[(0, -1, \varrho^\nu), \quad (-1, \varrho^\nu, 0), \quad (\varrho^\nu, 0, -1); \quad \nu = 0, 1, 2. \tag{2}\]
Schreiben wir also z. B.
\[\pi \cdot X_\alpha' = X_0 + \varrho^{2\alpha}X_1 + \varrho^\alpha X_2, \tag{3}\] \NFolio{II}{253}so haben wir offenbar im Dreieck der \(X_\alpha'\) wieder ein Wendedreieck. Aber die Collineation (3) führt von (1) zur neuen Gleichung:
\[X_0^3+X_1^3+X_2^3+6\frac{1-a}{1+2a}X_0X_1X_2=0,\]
und da die letztere wieder die Hesse'sche Normalform hat, so gehört die Operation (3) der \(G_{216}\) an. Eine neue Gestalt des in Rede stehenden Coefficienten lese man aus der letzten Gleichung ab und gewinnt nun sofort als dessen sämtliche zwölf Gestalten:
\[a'=\varrho^ia,\quad a'=\varrho^i\cdot\frac{1-a\varrho^k}{1+2a\varrho^k}.\tag{4}\]

Da haben wir nun die zwölf \emph{Tetraedersubstitutionen} wieder gewonnen, wenn auch noch nicht direct in der Gestalt von I \Go{de-f-I-615}{p. 615}. Um die letztere zu erhalten, kann man entweder
\[a=\frac{1}{\xi}\text{ oder }a=-\frac{\xi}{2}\tag{5}\]
setzen, welche doppelte Möglichkeit offenbar in dem Umstande begründet ist, dass die Tetraedergruppe nicht nur in sich, sondern auch in der Oktaedergruppe ausgezeichnet enthalten ist. Wir behaupten nun, dass für uns die zweite Formel (5) die zutreffende ist, \emph{dass also der Coefficient \(a\), mit dem Factor \(-2\) versehen, als Function der rationalen Invariante \(J\), direct die Tetraederirrationalität \(\xi\) in der von uns seinerzeit gewählten Fixierung vorstellt.} Man findet nämlich als Ausdrücke der Invarianten \(S\), \(T\) im Anschluss an die Form (1) (cf. \Name{Salmon} l. c.):
\[S=a-a^4,\quad T=1-20a^3-8a^6.\]
Rechnen wir dies vermöge der zweiten Gleichung (5) auf \(\xi\) um und recurrieren auf (3) \Go{de-f-II-247}{p. 247}, so ergiebt sich:
\[\frac{J}{J-1}=-\frac{64S^3}{T^2}=\frac{\xi^3(\xi^3+8)^3}{(\xi^6-20\xi^3-8)^2},\]
womit in der That die Tetraedergleichung (I \Go{de-f-I-104}{p. 104} (1)) wiedergewonnen ist.

Die \(G_{216}\), welche wir soeben als Collineationsgruppe der \(X_\alpha\) gewannen, entsteht zufolge des gerade erhaltenen Ergebnisses, abstract genommen, durch Combination der \(G_{18}\) der Collineationen von \(C_3\) in sich mit der nicht-homogenen Tetraedergruppe \(G_{12}\). Man wolle bemerken, dass solcherweise gerade diejenige \(G_{216}\) erzeugt wird, die wir oben (\Go{de-f-II-2}{p. 2} u. f.) für die Betrachtung der elliptischen Functionen dritter Stufe zu Grunde legten. Indem wir nämlich die \(G_{12}\) mit der einzelnen Substitution der Periode zwei: \(u'=-u\) combinieren, entspringt \NFolio{II}{254}eine mit der homogenen Tetraedergruppe \(G_{24}\) holoedrisch isomorphe Gruppe. Hierzu hat dann noch die \(G_9\) der Operationen
\[u'=u+\frac{\lambda\omega_1+\mu\omega_2}{3}\]
zu kommen, und das ist im wesentlichen gerade diejenige Gruppe \(G_9\), um welche es sich a. a. O. auch handelte\Fn{Unter Gebrauch der \(X_0\), \(X_1\), \(X_2\) lernen wir in der \(G_{216}\) eine neue ternäre Gruppe linearer Substitutionen kennen, wie wir eine solche ternäre \(G_{168}\) am Schlusse von 1\Sic{k367} bei der 7\textsuperscript{ten} Stufe erhalten hatten. Diese \(G_{216}\) ist explicite wohl zuerst von Hrn. \Name{Camille Jordan} aufgestellt worden in der Abhandlung über endliche Gruppen ternärer linearer Substitutionen im 84\textsuperscript{ten} Bande des Crelle'schen Journals (1878).}.

\SecHead{\SecMark{2-5-1-s5}{§ 5. Darstellung der bei der C₃ auftretenden Xα durch σ-Producte und transformierte σ}}{§ 5.}{Darstellung der bei der \(C_3\) auftretenden \(X_\alpha\) durch \(\sigma\)-Producte und transformierte \(\sigma\).}
Die am Schlusse des vorigen Paragraphen hervorgetretene Bedeutung der Tetraedergruppe für das singuläre Coordinatensystem der \(C_3\) soll jetzt auch äusserlich dadurch zur Evidenz gebracht werden, dass wir für die \(X_\alpha\) Darstellungen in der Gestalt (1) \Go{de-f-II-238}{p. 238} wirklich herstellen. Da wir mit \(\sigma\)-Producten der Residuensumme Null arbeiten wollen, so bekommen die neun Wendepunkte der \(C_3\) die transcendenten Argumente \(u=\frac{\lambda\omega_1+\mu\omega_2}{3}\), und man kann den einzelnen Wendepunkt durch das Symbol \((\lambda, \mu)\) charakterisieren. Immer solche drei Wendepunkte werden dann auf einer geraden Linie liegen, für welche die Summe der drei \(\lambda\), wie auch die der \(\mu\) durch 3 teilbar ist, und es lassen sich daraufhin leicht die vier Wendedreiecke der \(C_3\) durch eine eigenartige schematische Zusammenstellung der Symbole \((\lambda, \mu)\) charakterisieren\Fn{Cf. \Name{Clebsch-Lindemann}, \emph{Vorlesungen über Geometrie} I p. 507.}. Sofern wir nun an der üblichen Fixierung des Hauptmoduls \(\xi(\omega)\) festhalten wollen, ist durch die zweite Formel (5) \Go{de-2-5-1-s4}{§ 4} bereits ein ganz bestimmtes unter den vier Wendedreiecken zum Coordinatendreieck der \(X_\alpha\) herangezogen; und wir behaupten, dass wir das richtige treffen, indem wir:
\[X_\alpha(u)=c_\alpha\sigma_{\alpha0}(u)\sigma_{\alpha1}(u)\sigma_{\alpha2}(u)\tag{1}\]
schreiben, wo die \(\sigma_{\lambda,\mu}(u)\) die im vorigen Abschnitt Kap. 1 (\Go{de-f-II-23}{p. 23}) zu Grunde gelegte Bedeutung haben.

Man bemerke nämlich, dass das hiermit eingeführte \(X_\alpha(u)\) als Function von \(u\) im Periodenparallelogramm nur an den drei Stellen \((\alpha, 0)\), \((\alpha, 1)\), \((\alpha, 2)\) verschwindet. Indem wir aber statt der einfachen \(\sigma\)-Function gleich die \(\sigma_{\lambda,\mu}(u)\) gebrauchen, sind in (1) gegenüber dem \NFolio{II}{255}früheren Ansatze (1) \Go{de-f-II-238}{p. 238} noch gewisse Exponentialfactoren hinzugekommen. Solches ist ja ohnedies erforderlich, da in (1) die Residuensumme nur erst bis auf Vielfache von \(\omega_1\), \(\omega_2\) mit Null identisch ist. Dass aber die Quotienten der durch (1) definierten \(X_\alpha\) thatsächlich um \(\omega_1\) wie \(\omega_2\) periodisch sind, belegt man sofort auf Grund der Formel (7) \Go{de-f-II-24}{p. 24}. Endlich beweisen wir auf gruppentheoretischem Wege, dass die durch (1) begründete Auswahl unter den vier Wendedreiecken gerade mit der früheren Fixierung der Grösse \(\xi\) übereinkommt. Es sind nämlich die vier innerhalb der \(G_{12}\) gleichberechtigten Untergruppen \(G_3\) eindeutig den vier Wendedreiecken zugeordnet, und zwar in dem Sinne, dass bei der einzelnen \(G_3\) das zugehörige Wendedreieck in sich übergeht, während die drei anderen cyclisch permutiert werden. Dies ist so gemeint, dass z. B. durch die Substitution \(S\) der Wendepunkt \((\lambda, \mu)=\frac{\lambda\omega_1+\mu\omega_2}{3}\) in \((\lambda, \lambda+\mu)\) übergeht; und nun überzeuge man sich, dass gerade das Dreieck der durch (1) gegebenen \(X_\alpha\) der aus \(S\) entspringenden \(G_3\) zugehört. Dieses aber musste auch der Fall sein; denn es ist \(\xi(\omega+1)=\varrho^2\xi(\omega)\), und der Übergang von \(\xi\) zu \(\varrho^2\xi\) erfolgte vorhin gerade durch eine solche Collineation, bei der das Coordinatendreieck in sich überging.

An die Formel (1) reihen wir jetzt eine neue wichtige Darstellung von \(X_\alpha\). Die Nullstellen des einzelnen \(X_\alpha\) liegen an den drei Stellen \(\frac{\alpha\omega_1}{3}\), \(\frac{\alpha\omega_1+\omega_2}{3}\), \(\frac{\alpha\omega_1+2\omega_2}{3}\) des Periodenparallelogramms; eben dieselben Nullpunkte weist aber auch die Function:
\[\sigma\left(u-\frac{\alpha\omega_1}{3}\,\middle|\,\omega_1, \frac{\omega_2}{3}\right)\text{ oder auch }\sigma_{\alpha0}\left(u\,\middle|\,\omega_1, \frac{\omega_2}{3}\right)\]
auf, wo wir rechter Hand mit den \(\sigma\)-Teilwerten, gebildet für die transformierten Perioden \(\omega_1\), \(\frac{\omega_2}{3}\), zu thun haben. Auf Grund bekannter Sätze schliessen wir, dass dieselben von den \(X_\alpha\) jeweils nur um Exponentialfactoren abweichen; und damit entspringt für die \(X_\alpha\) die neue Darstellung:
\[X_\alpha(u)=c_\alpha'e^{G_\alpha(u)}\sigma_{\alpha0}\left(u\,|\,\omega_1, \frac{\omega_2}{3}\right),\tag{2}\]
wobei die \(c_\alpha'\) von \(u\) unabhängig, die \(G_\alpha(u)\) aber ganze rationale Functionen von \(u\) sind.

Die \(G_\alpha(u)\) haben wir so zu bestimmen, dass der Quotient der rechten Seiten von (2) und (1) doppeltperiodisch ist; er ist dann sogar constant, d. i. von \(u\) unabhängig, da er im Periodenparallelogramm allenthalben endlich ist. Des weiteren sind die Constanten \(c_\alpha'\) und damit auch die \(c_\alpha\) der Formel (1) so zu wählen, dass die Quotienten \NFolio{II}{256}der \(X_\alpha\) auch wirklich gegenüber den Operationen \(u'=u+\frac{\lambda\omega_1+\mu\omega_2}{3}\) diejenigen linearen Substitutionen erfahren, welche wir im vorigen Paragraphen aus der Hesse'schen Normalform der Curvengleichung direct ablasen. Hierdurch sind dann natürlich nur erst die Quotienten der \(c_\alpha\) bestimmt, und nun wird sich zeigen, \emph{dass wir über diese Coefficienten \(c_\alpha\) in Abhängigkeit von \(\omega_1\), \(\omega_2\) absolut derart verfügen können, dass das einzelne \(X_\alpha\) als Function von \(\omega_1\), \(\omega_2\) die Rolle einer Modulform dritter Stufe spielt.} Indem wir die \(c_\alpha\) so fixieren, dass die \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) \emph{gerade} Functionen ihrer drei Argumente sind, werden die \(X_\alpha\) gegenüber den Operationen der homogenen Hauptcongruenzgruppe dritter Stufe \emph{absolut} unveränderlich sein. Sie werden aber gegenüber den 24 modulo 3 incongruenten Substitutionen selbst eine ternäre Gruppe von 24 Substitutionen erfahren, welche ebendeshalb \emph{lineare-homogene} Gestalt haben, weil sie geometrisch nichts anderes bedeuten, als den Übergang von einem singulären System zu den übrigen. Durch die Auswahl der \(c_\alpha\) lassen sich demgemäss die \(X_\alpha\) zu solchen Functionen ihrer \emph{drei} Argumente \(u\), \(\omega_1\), \(\omega_2\) gestalten, deren Verhältnisse bei Ausübung der 216 Substitutionen:
\[\left\{\begin{aligned}&u'\equiv u+\frac{\lambda\omega_1+\mu\omega_2}{3},\Mod{\omega_1, \omega_2}\\&\omega_1'\equiv\alpha\omega_1+\beta\omega_2,\quad\omega_2'\equiv\gamma\omega_1+\delta\omega_2,\Mod{3}\end{aligned}\right.\tag{3}\]
direct jene ternäre Gruppe \(G_{216}\) zur Darstellung bringen, welche wir vorhin als die Gruppe der 216 Collineationen der Ebene der \(X_\alpha\) deuteten.

Alle diese Aufgaben werden wir deshalb nicht speciell ausführen, weil wir sie ohne viel Mehraufwand von Rechnung sogleich ganz allgemein für beliebige \(n\) erledigen können; aus den entspringenden allgemeinen Resultaten lassen sich dann durch einfache Specialisation \(n=3\) die im vorigen Absatz aufgeworfenen Fragestellungen beantworten. Merke man übrigens gleich jetzt an, dass aus der singulären Gleichungsform der \(C_3\) eine eigenartige Darstellung des Hauptmoduls \(\xi\) durch die drei \(X_\alpha\) entspringt; wir gewinnen da ersichtlich:
\[\xi-1=\frac{(X_0+X_1+X_2)(X_0+\varrho X_1+\varrho^2X_2)(X_0+\varrho^2X_1+\varrho X_2)}{3X_0X_1X_2}\tag{4}\]
und können von hier aus nach Einführung der endgültigen Ausdrücke (1) vermöge eines leichten Grenzübergangs die früher schon auf anderem Wege gewonnenen Formeln (7) \Go{de-f-II-30}{p. 30} wiedererhalten\Fn{Wegen dieser Formel für \(\xi\) sehe man das Nähere bei \Name{Bianchi} l. c.}.

\NFolio{II}{257}\SecHead{\SecMark{2-5-1-s6}{§ 6. Einführung des singulären Coordinatenpolyeders der Xα für die elliptische Normalcurve Cₙ beliebiger Ordnung}}{§ 6.}{Einführung des singulären Coordinatenpolyeders der \(X_\alpha\) für die elliptische Normalcurve \(C_n\) beliebiger Ordnung.}
Die Formeln des vorigen Paragraphen sollen uns jetzt zur Richtschnur dienen, um auch bei den höheren \(n\) singuläre Coordinatensysteme für die Normalcurve \(C_n\) festzulegen. In zweckmässiger Verallgemeinerung reihen wir den neun Punkten \((\lambda, \mu)\) der \(C_3\) auf der \(C_n\) diejenige einfach unendliche Schaar von Systemen zu je \(n^2\) Punkten dieser letzten Curve an, welche durch die Argumente:
\[u=u_0+\frac{\lambda\omega_1+\mu\omega_2}{n}\]
mit beliebigem, aber fest gewählten Parameter \(u_0\) markiert sind. Im Anschluss an Formel (1) \Go{de-f-II-254}{p. 254} denken wir uns die eben angegebenen \(n^2\) Argumente \(u\) bei stehendem \(u_0\) in ein quadratisches Schema gebracht, in dessen Horizontalreihen gleiche \(\lambda\) und in dessen Verticalreihen gleiche \(\mu\) stehen. Indem wir dann die Argumente der einzelnen Horizontalreihe als die Residuen für \(n\) zu bildende \(\sigma\)-Producte ansetzen, werden die Residuensummen übereinstimmend bis auf Vielfache der Perioden den Wert \(\left(nu_0+\frac{n-1}{2}\omega_2\right)\) aufweisen. Immer wollten wir aber mit \(\sigma\)-Producten arbeiten, deren Residuensummen ganzzahlige Verbindungen der Perioden vorstellen. \emph{Dieser Anforderung genügen wir nun in der Weise, dass wir für ungerades \(n\) einfach \(u_0=0\), für gerades \(n\) aber \(u_0=\frac{\omega_1}{2}+\frac{\omega_2}{2n}\) schreiben,} wobei im letzteren Falle für die Wahl des \(u_0\) die Glättung weiterhin auftretender Formeln mit massgeblich war. Indem wir noch statt der kürzeren Schreibweise \(\sigma_{\lambda,\mu}\) die ausführlichere \(\sigma_{\frac{\lambda}{n},\frac{\mu}{n}}\) benutzen, bei welcher der Teilungsgrad \(n\) immer gleich mit in die Bezeichnung der Indices hineingenommen ist, erscheint uns schliesslich die folgende Verallgemeinerung der Formeln (1) des vorigen Paragraphen als eine zweckmässige:
\[\left\{\begin{aligned}&X_\alpha(u)=c_\alpha\prod_{\mu=0}^{n-1}\sigma_{\frac{\alpha}{n},\frac{\mu}{n}}(u\,|\,\omega_1, \omega_2),&&n\equiv 1\Mod{2},\\&X_\alpha(u)=c_\alpha\prod_{\mu=0}^{n-1}\sigma_{\frac{\alpha}{n}+\frac{1}{2},\frac{\mu}{n}+\frac{1}{2n}}(u\,|\,\omega_1, \omega_2),&&n\equiv 0\Mod{2}.\end{aligned}\right.\tag{1}\]

Die Quotienten dieser für allgemeines \(n\) definierten \(n\) Grössen \(X_\alpha\) sind wirklich doppeltperiodische Functionen von \(u\) mit den Perioden \(\omega_1\), \(\omega_2\). Indem wir aber weiter unten nachweisen wollen, dass die \(X_\alpha\) des einzelnen \(n\) ein System von linear-unabhängigen Functionen von \NFolio{II}{258}\(u\), \(\omega_1\), \(\omega_2\) darstellen, werden wir sie in der That zu einer Coordinatenbestimmung im \(R_{n-1}\) für die Normalcurve \(C_n\) verwerten können. Um das Coordinatensystem völlig auszugestalten, müssen wir, wie schon angedeutet, die Quotienten der von \(u\) unabhängigen Grössen \(c_\alpha\) fixieren; es soll das im folgenden Paragraphen geschehen, wo es sich darum handeln wird, die Collineationsgruppe \(G_{2n^2}\) der Normalcurve in sich mit Hülfe der \(X_\alpha\) analytisch darzustellen. Die absolute Fixierung der \(c_\alpha\), die wir gleichfalls in Aussicht nahmen, leisten wir erst im folgenden Kapitel, welches die Wirkung der Modulsubstitutionen auf die \(X_\alpha\) zum Gegenstande der Untersuchung hat. Vorab noch eine Reihe geometrischer Bemerkungen über das durch (1) festgelegte Coordinatenpolyeder.

Die unmittelbarste Analogie zum Falle \(n=3\) liegt offenbar für die ungeraden \(n\) vor. Hier wird die Normalcurve von den \(n\) Ebenen des Coordinatenpolyeders in denjenigen \(n^2\) Punkten geschnitten, welchen die Argumente \(u=\frac{\lambda\omega_1+\mu\omega_2}{n}\) zukommen. Sie entsprechen genau den neun Wendepunkten der \(C_3\) und mögen als die \(n^2\) \emph{„singulären“} Punkte \((\lambda, \mu)\) der \(C_n\) benannt werden (die wir natürlich ebensowohl auch bei den Curven \(C_n\) gerader Ordnungen \(n\) besitzen). Die geometrische Bedeutung der \(n^2\) singulären Punkte erhellt aus dem Abel'schen Theorem oder (was hier auf dasselbe hinauskommt) aus dem Hermite'schen Satze, wonach immer \(n\) solche Punkte der \(C_n\) in einer „Ebene“ des \(R_{n-1}\) liegen, für welche die \(n\) Argumente \(u\) in Summa eine ganzzahlige Verbindung der Perioden liefern. \emph{Die \(n^2\) singulären Punkte der \(C_n\) bestehen demgemäss aus jenen Stellen, in welchen eine Ebene mit der Curve \(n\) consecutive Punkte gemein hat, d. i. die \(C_n\) \((n-1)\)-fach berührt.}

Wie sich bei einem einzelnen Wendedreieck der \(C_3\) auf den drei Seiten \emph{alle} neun Wendepunkte fanden, so werden durch die Ebenen \(X_\alpha=0\) im \(R_{n-1}\) auf der \(C_n\) wieder die \emph{gesamten} singulären Punkte ausgeschnitten. Für \(n=3\) gab es nur vier solche Dreiecke, und dieselben waren alle insofern miteinander gleichberechtigt, als sie bei Ausübung von Modulsubstitutionen auf die in den \(X_\alpha\) enthaltenen Argumente \(\omega_1\), \(\omega_2\) in einander überführbar waren. Höher hinauf werden aber die in dieser Hinsicht vorliegenden Verhältnisse sehr viel mannigfaltiger. Durch je \((n-1)\) Punkte der \(C_n\) lässt sich eine „Ebene“ des \(R_{n-1}\) legen, und waren jene \((n-1)\) Punkte der \(C_n\) ausschliesslich singuläre, so wird dies ersichtlich auch vom \(n^{\text{ten}}\) Schnittpunkt gelten. Nun könnte man als allgemeinstes Problem stellen, dass wir aus \(n\) Ebenen dieser Art Coordinatenpolyeder aufstellen sollen, wobei dann aber jeder singuläre Punkt auf einer und nur einer Ebene liegen müsste. \NFolio{II}{259}So lässt sich das Problem offenbar auch für gerade \(n\) fassen, und da hat sich (wie wir hier noch nebenbei anführen) für den nächsten Fall \(n=4\) gezeigt, dass die Gesamtzahl möglicher Tetraeder dieser Art 745 ist, die nun aber bezüglich ihres Verhaltens gegenüber der Modulgruppe keineswegs mehr alle mit einander gleichberechtigt sind\Fn{Die 16 „singulären“ Punkte der \(C_4\) tragen auch den Namen der „Wendeberührungspunkte“. Die bei ihnen eintretenden Verhältnisse sind gerade in dem im Texte gemeinten Sinne ausführlich dargestellt in der Leipziger Dissertation (1881) von Hrn. \Name{Lange} \emph{„Über die \(16\) Wendeberührungspunkte der Raumcurve vierter Ordnung erster Species“} (abgedruckt im 28. Bande der Schlömilch'schen Zeitschrift).}.

Einen noch höheren Grad der Allgemeinheit würden wir erreichen, wenn wir auch solche Ebenen zu\Sic{k218} Aufbau des Coordinatenpolyeders zuliessen, die in einzelnen singulären Punkten die \(C_n\) berühren dürften, aber auch übrigens nur singuläre Punkte auf der \(C_n\) ausschneiden; dabei würden dann im Gegensatz zum Voraufgehenden nicht mehr alle singulären Punkte der \(C_n\) von den Ebenen des einzelnen Polyeders ausgeschnitten. Ein solches Coordinatensystem liegt z. B. für \(n=3\) der bekannten Gleichungsform:
\[(x_1+x_2+x_3)^3-6kx_1x_2x_3=0\tag{2}\]
zu Grunde; es sind hier die drei Seiten des Dreiecks solche Wendetangenten der Curve, deren drei Berührungspunkte in \emph{einer} Geraden (nämlich in der durch \(x_1+x_2+x_3=0\) dargestellten) liegen. Die Verallgemeinerung eines solchen Systems für die \(C_n\) wird man sofort in mannigfaltiger Weise durchführen können\Fn{Vgl. hierzu die Untersuchung von Hrn. \Name{Schönflies} in Bd. 35 der Math. Ann. (1888\Sic{k217}); es werden dort besondere Configurationen betrachtet, die sich in Anlehnung an die Normalcurve \(C_n\) definieren lassen.}.

Es ist nun an sich ein Problem von grossem Interesse, den weiten hier vorliegenden Spielraum der Einzeluntersuchung einer ausführlichen Discussion zu unterziehen. Auch für die Theorie der irrationalen Invarianten der Normalcurven, d. i. für die Modulfunctionen höherer Stufen, möchte man auf diesem Wege aufs neue eigenartige Resultate erzielen können, indem man z. B. auf die Substitutionscoefficienten Acht giebt, die beim Übergang von einem zum anderen System eintreten, des ferneren auf die Coefficienten in den Gleichungen, welche geeignet sind, die \(C_n\) algebraisch darzustellen u. s. w. Gleichwohl werden wir uns doch damit begnügen müssen, in (1) ein erstes, und zwar besonders brauchbares Coordinatenpolyeder fixiert zu haben, dem nun vorab allein unsere Besprechung gewidmet ist.

Anschliessend fügen wir auch noch einige Bemerkungen über die \NFolio{II}{260}für gerades \(n\) gegebene Formel (1) hinzu. Hier sind es gar nicht die singulären Punkte der \(C_n\), welche wir durch die Ebenen des Coordinatenpolyeders ausschneiden; vielmehr treten an ihre Stelle diejenigen \(n^2\) Punkte der \(C_n\), deren Argumente \(u\) aus denjenigen der singulären Punkte jeweils durch Zufügung des \(2n^{\text{ten}}\) Teiles \(\frac{\omega_2}{2n}\) der Periode \(\omega_2\) entspringen. Dass man aber durch diese Abänderung des bei ungeradem \(n\) befolgten Gedankengangs für die geraden \(n\) den denkbar besten Anschluss an die bei ungeraden Ordnungen \(n\) entstehenden Resultate gewinnt, wurde allererst von Hrn. \Name{Hurwitz} in einer noch öfter zu nennenden Arbeit durchgeführt\Fn{Man sehe Math. Ann. Bd. 27 p. 183 \emph{„Über endliche Gruppen linearer Substitutionen, welche in der Theorie der elliptischen Transcendenten auftreten“} (1885).}.

Sollen wir einen Augenblick beim Falle \(n=4\) verweilen, so knüpfen wir daran die folgende geometrische Überlegung: Ein einzelner singulärer Punkt der \(C_4\) habe das Argument \(u_0\); wir ziehen von ihm aus die zwölf Transversalen der \(C_4\) nach denjenigen singulären Punkten, deren Argumente von \(u_0\) um keinen der vier Beträge
\[0,\quad\frac{\omega_1}{2},\quad\frac{\omega_2}{2},\quad\frac{\omega_1+\omega_2}{2}\]
verschieden sind. Insgesamt entspringen so 96 Transversalen, die wir zu Trägern von ebensovielen Ebenenbüscheln machen. Jedes derselben enthält vier Tangentialebenen, und die \(4\cdot 96\) Berührungspunkte coincidieren zu je acht in 48 Punkte der \(C_4\), welche die „eigentlichen“ Periodenachtel zu Argumenten \(u\) haben. Die fraglichen 48 Punkte zerlegen sich nun in drei Systeme zu je sechzehn Punkten, und die Argumente des einzelnen Systems entstehen aus denen der singulären Punkte einfach durch Zufügung der Beträge \(\frac{\omega_1}{8}\) bez. \(\frac{\omega_2}{8}\), \(\frac{\omega_1+\omega_2}{8}\). Wie wir schon allgemein bemerkten, liegt das zweite von diesen Systemen dem Coordinatenpolyeder (1) zu Grunde, und man könnte hier höchstens noch fragen, warum nicht das erste oder dritte jener doch coordiniert stehenden Punktsysteme zur Verwendung kam. Man überblickt aber sofort, dass wir zum ersten System geführt wären, wofern wir von \(\sigma\)-Producten der Bauart \(\sigma_{0,\alpha}\sigma_{1,\alpha}\sigma_{2,\alpha}\ldots\) ausgegangen wären, zum dritten endlich bei Verwendung von Producten der Art \(\sigma_{\alpha,0}\sigma_{\alpha+1,1}\sigma_{\alpha+2,2}\ldots\). Die solchergestalt bei Einführung der \(X_\alpha\) begangene Unsymmetrie wird aber später durch Ausübung der Modulsubstitutionen auf die \(X_\alpha\) von selbst zum Fortfall kommen; eben diese Operationen werden nämlich den Übergang vom Coordinatenpolyeder (1) zu jenen gleichberechtigten vermitteln.

\NFolio{II}{261}Wir unterlassen, die gleichen Ausführungen noch besonders für beliebiges gerades \(n\) zu wiederholen, da sie sich in der That aufs leichteste übertragen lassen. Übrigens ist es bei dieser Sachlage eine nicht völlig folgerechte Bezeichnungsweise, wenn wir nicht nur für ungerade, sondern auch bei den geraden \(n\) von einem durch (1) fixierten \emph{singulären Coordinatenpolyeder} sprechen; jedoch wollen wir diese Ausdrucksweise der Gleichmässigkeit zuliebe ungeändert beibehalten.

\SecHead{\SecMark{2-5-1-s7}{§ 7. Vorläufige Normierung der Xα. Ausdruck der Collineationsgruppe G₂ₙ₂ durch die Xα}}{§ 7.}{Vorläufige Normierung der \(X_\alpha\). Ausdruck der Collineationsgruppe \(G_{2n^2}\) durch die \(X_\alpha\).}
Unsere nächste Aufgabe ist, die Quotienten der von \(u\) unabhängigen Grössen \(c_\alpha\) in (1) \Go{de-2-5-1-s6}{§ 6} zu bestimmen, und wir leisten dieselbe gleich im Verein mit der Darstellung der \(G_{2n^2}\) der Collineationen der Curve \(C_n\) in sich. Es ist zweckmässig, hierbei von einer neuen Ausdrucksweise der \(X_\alpha\) auszugehen, derjenigen nämlich, welche wir für \(n=3\) in der Formel (2) \Go{de-f-II-255}{p. 255} angaben. Wir ziehen, um diese Formel zu verallgemeinern, zuvörderst die beiden Formeln (1) des vorigen Paragraphen in die eine zusammen:
\[X_\alpha(u)=c_\alpha\prod_{\mu=0}^{n-1}\sigma_{\frac{\alpha}{n}+\varepsilon,\frac{\mu+\varepsilon}{n}}(u\,|\,\omega_1, \omega_2),\tag{1}\]
in welcher wir
\[\varepsilon=0\text{ oder }=\frac{1}{2}\tag{2}\]
gesetzt denken, je nachdem \(n\) ungerade oder gerade ist. Des weiteren merken wir uns sogleich für die durchzuführenden Rechnungen, welche Veränderung die \(X_\alpha(u)\) bei Vermehrung des \(u\) um Perioden erfahren. Der Quotient von \(X_\alpha(u)\) und der \(n^{\text{ten}}\) Potenz der ursprünglichen \(\sigma\)-Function ist periodisch um \(\omega_1\), \(\omega_2\) (man vgl. auch die Formeln (2), (3) in I \Go{de-f-I-158}{p. 158}), und ebendeshalb wird \(X_\alpha(u)\) sich bei Vermehrung des \(u\) um Perioden ebenso verhalten wie \(\sigma^n(u)\), worüber man I \Go{de-f-I-156}{p. 156} (9) nachsehe:
\[\begin{aligned}&X_\alpha(u+m_1\omega_1+m_2\omega_2)\\&=(-1)^{n(m_1m_2+m_1+m_2)}e^{n(m_1\eta_1+m_2\eta_2)\left(u+\frac{m_1\omega_1+m_2\omega_2}{2}\right)}\cdot X_\alpha(u).\end{aligned}\tag{3}\]

Weiter sind die Nullpunkte von \(X_\alpha(u)\) in dem zu \(\omega_1\), \(\omega_2\) gehörenden Periodenparallelogramm der \(u\)-Ebene an den Stellen
\[u=\left(\frac{\alpha}{n}+\varepsilon\right)\omega_1+\frac{\mu+\varepsilon}{n}\omega_2,\quad\mu=0, 1, \cdots,\quad n-1\tag{4}\]
gelegen. Eben dieselben Nullpunkte weist aber auch die durch Transformation \(n^{\text{ter}}\) Ordnung entspringende Function:
\NFolio{II}{262}\[\sigma_{\frac{\alpha}{n}+\varepsilon,\varepsilon}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right)\tag{5}\]
auf, und da Unstetigkeitspunkte im Periodenparallelogramm weder bei ihr noch bei \(X_\alpha\) auftreten, so ist der Quotient von (1) und (5) in Abhängigkeit von \(u\) eine Exponentialgrösse. So gewinnen wir allgemein den schon bei \(n=3\) formulierten Ansatz:
\[X_\alpha(u)=a_\alpha e^{G(u)}\cdot\sigma_{\frac{\alpha}{n}+\varepsilon,\varepsilon}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right).\tag{6}\]

Wie wir schon damals andeuteten, haben wir \(G(u)\) jetzt so zu bestimmen, dass die rechte Seite von (6) bei Vermehrung des \(u\) um Perioden das durch (3) gekennzeichnete Verhalten zeigt, eine Bestimmung des \(G\), die sich bis auf eine additive Constante nur in einer einzigen Weise treffen lässt. Das Verhalten des auf der rechten Seite von (6) enthaltenen \(\sigma\)-Factors berechnet man ohne Mühe aus den bezüglichen früheren Formeln; um die Bezeichnungsweisen auseinander zu halten, benenne man dabei nötigenfalls die transformierten Perioden \(\omega_1\), \(\frac{\omega_2}{n}\) besonders als \(\overline{\omega}_1\), \(\overline{\omega}_2\) und bezeichne die ihnen zugehörigen und mit ihnen cogredienten Perioden des Integrals zweiter Gattung entsprechend durch \(\overline{\eta}_1\), \(\overline{\eta}_2\). Indem wir \(u\) einerseits um \(\omega_1\), sodann um \(\omega_2\) vermehren, erhalten wir als die beiden von \(G(u)\) zu fordernden Bedingungen nach kurzer Zwischenrechnung:
\[\left\{\begin{aligned}&G(u+\omega_1)-G(u)=\left(u+\frac{\omega_1}{2}\right)(n\eta_1-\overline{\eta}_1),\\&G(u+\omega_2)-G(u)=\left(u+\frac{\omega_2}{2}\right)(n\eta_2-n\overline{\eta}_2).\end{aligned}\right.\tag{7}\]
Zufolge der Legendre'schen Relation für die transformierten Perioden besteht
\[\frac{\overline{\eta}_1-n\eta_1}{2\omega_1}=\frac{n\overline{\eta}_2-n\eta_2}{2\omega_2}\tag{8}\]
identisch, und wir wollen den gemeinsamen Wert der rechten und linken Seite von (8) in einer auch sonst\Fn{Man sehe z. B. die Dissertation von \Name{Felix Müller}, \emph{De transformatione functionum ellipticarum,} Berlin 1867.} gebräuchlichen Bezeichnungsweise durch \(G_1\) benennen. Daraufhin nehmen die Formeln (7) die neue Gestalt an:
\[\begin{aligned}&G(u+\omega_1)-G(u)=-G_1\cdot(2u\omega_1+\omega_1^2),\\&G(u+\omega_2)-G(u)=-G_1\cdot(2u\omega_2+\omega_2^2),\end{aligned}\]
und man sieht, dass dem Exponenten in (6) einfach die Bedeutung \(-G_1\cdot u^2\) zukommt. \emph{Als neue Darstellung der \(X_\alpha\) gewinnt man so:}
\NFolio{II}{263}\[X_\alpha(u\,|\,\omega_1, \omega_2)=a_\alpha e^{-G_1\cdot u^2}\cdot\sigma_{\frac{\alpha}{n}+\varepsilon,\varepsilon}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right)\tag{9}\]
\emph{oder auch ausführlich unter Rückgang auf die ursprüngliche \(\sigma\)-Function selbst:}
\[\begin{aligned}&X_\alpha(u)=a_\alpha\cdot e^{-\frac{\overline{\eta}_1-n\eta_1}{2\omega_1}u^2+\left(\frac{\alpha+\varepsilon n}{n}\overline{\eta}_1+\varepsilon\overline{\eta}_2\right)u-\left(\frac{\alpha+\varepsilon n}{n}\overline{\eta}_1+\varepsilon\overline{\eta}_2\right)\left(\frac{\alpha+\varepsilon n}{2n}\omega_1+\frac{\varepsilon\omega_2}{2n}\right)}\\&\cdot\sigma\left(u-\frac{\alpha+\varepsilon n}{n}\omega_1-\frac{\varepsilon\omega_2}{n}\,\middle|\,\omega_1, \frac{\omega_2}{n}\right).\end{aligned}\tag{10}\]
Wir denken übrigens durch diese Formel die \(X_\alpha\) zugleich für solche ganzzahlige \(\alpha\) definiert, die nicht im Intervall \(0,\penalty300  1,\penalty300  \ldots,\penalty300  n-1\) gelegen sind.

Um jetzt die Veränderung der \(X_\alpha\) gegenüber den \(2n^2\) Operationen
\[u'=\pm u+\frac{\lambda\omega_1+\mu\omega_2}{n}\]
in Erfahrung zu bringen, bemerke man erstlich, dass \(X_\alpha\left(u+\frac{\lambda\omega_1}{n}\right)\) offenbar die nämlichen Nullstellen im Periodenparallelogramm aufweist, wie \(X_{\alpha-\lambda}(u)\). Der Quotient beider Functionen wird also als Function von \(u\) eine Exponentialgrösse sein, und wir gewinnen von (10) aus nach kurzer Zwischenrechnung als Ausdruck derselben:
\[\frac{a_\alpha}{a_{\alpha-\lambda}}\cdot e^{\varepsilon\cdot\frac{\pi i\lambda}{n}}\cdot e^{\lambda\eta_1\left(u+\frac{\lambda\omega_1}{2n}\right)}.\]
\emph{Hier erscheint es im Hinblick auf weiter folgende Formeln zweckmässig, über die Quotienten der \(a_\alpha\) folgende endgültige Festsetzung zu treffen:}
\[a_\alpha=(-1)^{\alpha n}e^{-\varepsilon\left(\frac{\pi i\alpha}{n}+\frac{5i\pi}{2}\right)}\cdot\varkappa,\tag{11}\]
\emph{wobei \(\varkappa\) eine von \(u\) unabhängige Function der Perioden bedeutet, deren Bestimmung Gegenstand einer späteren Untersuchung ist.} Nach dieser Festsetzung erhalten wir als die gesuchte Veränderung des \(X_\alpha\) bei Ausführung der Operation \(u'=u+\frac{\lambda\omega_1}{n}\):
\[X_\alpha\left(u+\frac{\lambda\omega_1}{n}\right)=(-1)^{n\lambda}e^{\lambda\eta_1\left(u+\frac{\lambda\omega_1}{2n}\right)}X_{\alpha-\lambda}(u).\tag{12}\]

Des weiteren hat \(X_\alpha\left(u+\frac{\omega_2}{n}\right)\) offenbar dieselben Nullpunkte wie \(X_\alpha(u)\), so dass wiederum der Quotient dieser beiden Grössen eine Exponentialfunction von \(u\) ist. Die Einzelrechnung weicht kaum wesentlich von der soeben durchgeführten ab und ergiebt das Resultat:
\[X_\alpha\left(u+\frac{\omega_2}{n}\right)=(-1)^ne^{-\frac{2i\pi\alpha}{n}}e^{\eta_2\left(u+\frac{\omega_2}{2n}\right)}X_\alpha(u).\] \NFolio{II}{264}Durch Wiederholung dieser Formel entspringt die etwas allgemeinere:
\[X_\alpha\left(u+\frac{\mu\omega_2}{n}\right)=(-1)^{\mu n}e^{-\frac{2i\pi}{n}\mu\alpha}e^{\mu\eta_2\left(u+\frac{\mu\omega_2}{2n}\right)}X_\alpha(u).\tag{13}\]

Besonders einfach erledigt sich endlich die Operation \(u'=-u\); \(X_\alpha(-u)\) hat die Nullstellen mit \(X_{n-\alpha}(u)\) gemeinsam, und der Quotient beider Functionen ist sogar constant, nämlich gleich \((-1)^n\).

Wir stellen die Resultate, wie sie aus den berechneten Formeln fast unmittelbar entspringen, tabellarisch zusammen und numerieren die mitzuteilenden Gleichungen besonders, um sie weiterhin leicht citieren zu können:
\[X_{\alpha+n}(u)=X_\alpha(u),\tag{I}\]
\[X_\alpha(-u)=(-1)^nX_{n-\alpha}(u),\tag{II}\]
\[\begin{aligned}&X_\alpha\left(u+\frac{\lambda\omega_1+\mu\omega_2}{n}\right)\\&=(-1)^{n(\lambda+\mu)}e^{\frac{\mu\pi i}{n}(\lambda-2\alpha)}e^{(\lambda\eta_1+\mu\eta_2)\left(u+\frac{\lambda\omega_1+\mu\omega_2}{2n}\right)}X_{\alpha-\lambda}(u),\end{aligned}\tag{III}\]
\[X_\alpha(u)=(-1)^{n\alpha}e^{\alpha\eta_1\left(u-\frac{\alpha\omega_1}{2n}\right)}X_0\left(u-\frac{\alpha\omega_1}{n}\right).\tag{IV}\]
Die erste dieser Formeln entspringt aus dem Vergleich von (3) und (12), wenn wir einerseits \(m_1=-1\), \(m_2=0\) und andrerseits \(\lambda=-n\) setzen. Die dritte Formel ist das Resultat der Combination von (13) und (12), und endlich folgt die letzte aus (12), wenn wir dort erstlich \(\alpha=0\), sodann aber \(\lambda=-\alpha\) schreiben.

Die \emph{Collineationsgruppe \(G_{2n^2}\) der Normalcurve \(C_n\) in sich} lässt sich daraufhin aus den folgenden drei Operationen erzeugen:
\[\pi_1\cdot X_\alpha'=X_{n-\alpha},\quad\pi_2\cdot X_\alpha'=X_{\alpha+1},\quad\pi_3\cdot X_\alpha'=e^{\frac{2i\pi\alpha}{n}}X_\alpha.\tag{14}\]
Hierbei sind die \(\pi_1\), \(\pi_2\), \(\pi_3\) drei Proportionalitätsfactoren, und die unteren Indices der \(X\) dürfen zufolge (I) beliebig modulo \(n\) reduciert werden.

\emph{Jetzt gelingt auch leicht nachträglich der Beweis, dass die \(n\) Grössen \(X_\alpha(u)\) unmöglich unabhängig von \(u\) einer linearen Identität:}
\[c_0X_0(u)+c_1X_1(u)+\cdots+c_{n-1}X_{n-1}(u)=0\tag{15}\]
\emph{mit nicht durchgehends verschwindenden Coefficienten \(c\) genügen können.}

Bestände nämlich eine Identität (15), so würde dieselbe auch richtig bleiben, wenn wir auf die \(X\) irgend eine der Operationen (14) ausüben. Man wende nun \((n-\lambda)\) Male die zweite Substitution (14) an, \NFolio{II}{265}wo \(\lambda\) irgend eine ganze Zahl aus dem Intervall \(1,\penalty300  2,\penalty300  \ldots,\penalty300  n\) ist, und erhält:
\[c_\lambda X_0+c_{\lambda+1}X_1+c_{\lambda+2}X_2+\cdots=0.\tag{16}\]
Übt man auf diese Gleichung nach einander \((n-1)\) Male die dritte Operation (14) aus und addiert alle \((n-1)\) entspringenden Gleichungen zu (16) hinzu, so kommt offenbar die Identität \(nc_\lambda X_0(u)=0\), was \(c_\lambda=0\) erfordert. In (15) sind also notwendig alle Coefficienten mit Null identisch.

\SecHead{\SecMark{2-5-1-s8}{§ 8. Reihenentwicklungen für die Functionen Xα(u|ω₁, ω₂) bei beliebigem n}}{§ 8.}{Reihenentwicklungen für die Functionen \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) bei beliebigem \(n\).}
Zur Vorbereitung für später anzustellende Rechnungen schliessen wir an die Formel (9) des vorigen Paragraphen analytische Darstellungen der Functionen \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) in Gestalt von Potenzreihen und führen zu dem Ende in der soeben citierten Formel zunächst die Functionen \(\vartheta\) ein. Indem wir die ungeraden \(n\) von den geraden sondern und mit den ersteren beginnen, schreiben wir uns die erste Formel (4) in I \Go{de-f-I-161}{p. 161} für die transformierten Perioden \(\omega_1\), \(\frac{\omega_2}{n}\) auf:
\[\sigma\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right)=\frac{e^{\frac{n\overline{\eta}_2}{2\omega_2}\cdot u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\vartheta_1\left(\frac{nu\pi}{\omega_2}, r^n\right),\tag{1}\]
wobei wir die weiterhin noch oft vorkommende Bezeichnung \(\overline{\Delta}\) durch
\[\overline{\Delta}(\omega_1, \omega_2)=\Delta\left(\omega_1, \frac{\omega_2}{n}\right)\tag{2}\]
erklären. Bei der Bedeutung von \(G_1\) kommt jetzt erstlich für \(X_0\):
\[X_0(u\,|\,\omega_1, \omega_2)=\varkappa\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\vartheta_1\left(\frac{nu\pi}{\omega_2}, r^n\right).\tag{3}\]
Die Formel (IV) führt von hier aus zu einer entsprechenden Darstellung der übrigen \(X_\alpha\), wobei wir auch die Bezeichnung \(z\) von I \Go{de-f-I-156}{p. 156} wieder aufnehmen:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=(-1)^\alpha\varkappa\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}\cdot u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot z^{-\alpha}r^{\frac{\alpha^2}{2n}}\cdot\vartheta_1\left(\frac{nu-\alpha\omega_1}{\omega_2}\cdot\pi, r^n\right).\tag{4}\]

Die in I \Go{de-f-I-160}{p. 160} für die \(\vartheta_1\)-Function gegebene Reihenentwicklung schreibt sich unter Gebrauch der Bezeichnungen \(z\) und \(r\) in
\NFolio{II}{266}\[\vartheta_1\left(\frac{\pi u}{\omega_2}, r\right)=\frac{1}{i}\sum_{m=-\infty}(-1)^mr^{\frac{(2m+1)^2}{8}}z^{\frac{2m+1}{2}}\text{\Sic{k219}}\tag{5}\]
um. Setzen wir diese Entwicklung in (4) ein, so kommt nach kurzer Zwischenrechnung als \emph{Reihendarstellung der \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) im Falle eines \Sp{ungeraden} \(n\):}
\[\begin{aligned}&X_\alpha(u\,|\,\omega_1, \omega_2)=\frac{(-1)^\alpha\varkappa}{i}\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\\&\cdot\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{((2m+1)n-2\alpha)^2}{8n}}z^{\frac{(2m+1)n-2\alpha}{2}}.\end{aligned}\tag{6}\]

Für die geraden \(n\) knüpfen wir in entsprechender Weise an die vierte unter den Formeln (4) I \Go{de-f-I-161}{p. 161}, welche für die transformierten Perioden die Gestalt annimmt:
\[\sigma_{\frac{1}{2},\frac{1}{2}}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right)=e^{\frac{5i\pi}{4}}\cdot\frac{e^{\frac{n\overline{\eta}_2u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\vartheta_3\left(\frac{nu\pi}{\omega_2}, r^n\right).\tag{7}\]
Für \(X_0\) kommt nun einfach:
\[X_0(u\,|\,\omega_1, \omega_2)=\varkappa\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\vartheta_3\left(\frac{nu\pi}{\omega_2}, r^n\right),\tag{8}\]
und von da aus vermöge (IV) allgemein:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=\varkappa\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot z^{-\alpha}r^{\frac{\alpha^2}{2n}}\cdot\vartheta_3\left(\frac{nu-\alpha\omega_1}{\omega_2}\cdot\pi, r^n\right).\tag{9}\]
Benutzt man endlich für \(\vartheta_3\) die Reihenentwicklung:
\[\vartheta_3\left(\frac{\pi u}{\omega_2}, r\right)=\sum_{m=-\infty}^{\infty}r^{\frac{m^2}{2}}z^m,\tag{10}\]
\emph{so entspringen für die \(X_\alpha\) im Falle eines \Sp{geraden} \(n\) die Darstellungen:}
\[X_\alpha(u\,|\,\omega_1, \omega_2)=\varkappa\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\sum_{m=-\infty}^{\infty}r^{\frac{(mn-\alpha)^2}{2n}}z^{mn-\alpha}.\tag{11}\]
Man wird hier zugleich den Grund bemerkt haben, warum in Formel \NFolio{II}{267}(11) des vorigen Paragraphen rechter Hand der Factor \(e^{-\varepsilon\frac{5i\pi}{2}}\) aufgenommen wurde\Fn{Hätten wir übrigens an Stelle des bei geraden \(n\) wirklich zur Verwendung gebrachten \(\sigma\)-Productes (1) \Go{de-f-II-257}{p. 257} eines der beiden \Go{de-f-II-260}{p. 260} erwähnten Producte gebraucht, so wäre hier an Stelle der Function \(\vartheta_3\) entweder \(\vartheta_0\) oder \(\vartheta_2\) aufgetreten.}.

Auch Potenzentwicklungen nach \(u\) werden wir für die \(X_\alpha\) mehrfach zu gebrauchen haben. Wir schreiben dieselben allgemein in der folgenden, weiterhin immer wieder zu benutzenden Gestalt:
\[X_\alpha(u)=z_\alpha+y_\alpha\cdot u+x_\alpha\frac{u^2}{2}+w_\alpha\frac{u^3}{6}+v_\alpha\frac{u^4}{24}+\cdots\tag{12}\]
und haben in den hier auftretenden Coefficienten \(z_\alpha\), \(y_\alpha\) etc. Functionen der Perioden allein, deren nähere Untersuchung eine unserer Hauptaufgaben sein wird. Einige Bemerkungen über dieselben entspringen aus der Formel (II) \Go{de-2-5-1-s7}{§ 7}, nach welcher \(X_\alpha(-u)\) mit \((-1)^nX_{n-\alpha}(u)\) identisch ist. In der That folgen für \emph{ungerade \(n\)} die Identitäten:
\[z_{n-\alpha}=-z_\alpha,\quad y_{n-\alpha}=y_\alpha,\quad x_{n-\alpha}=-x_\alpha,\quad w_{n-\alpha}=w_\alpha\text{ etc.}\tag{13}\]
und also insbesondere:
\[z_0=0,\quad x_0=0,\quad v_0=0\text{ etc.},\tag{14}\]
wogegen wir für \emph{gerade \(n\)} die folgenden Identitäten gewinnen:
\[z_{n-\alpha}=z_\alpha,\quad y_{n-\alpha}=-y_\alpha,\quad x_{n-\alpha}=x_\alpha\text{ etc.},\tag{15}\]
sowie daraus im speciellen
\[y_0=0,\quad y_{\frac{n}{2}}=0,\quad w_0=0,\quad w_{\frac{n}{2}}=0\text{ etc.},\tag{16}\]
Gleichungen, auf die wir noch häufig zurückkommen werden.

\SecHead{\SecMark{2-5-1-s9}{§ 9. Aufstellung der n(n-3)2 linear-unabhängigen, zwischen den allgemeinen Xα bestehenden quadratischen Relationen}}{§ 9.}{Aufstellung der \(\frac{n(n-3)}{2}\) linear-unabhängigen, zwischen den allgemeinen \(X_\alpha\) bestehenden quadratischen Relationen.}
Bereits in \Go{de-2-5-1-s2}{§ 2} des gegenwärtigen Kapitels (\Go{de-f-II-245}{p. 245}) haben wir von \(\frac{n(n-3)}{2}\) linear-unabhängigen Flächen zweiten Grades im Raume \(R_{n-1}\) gehandelt, welche ausreichend waren, die Normalcurve \(n^{\text{ter}}\) Ordnung \(C_n\) rein darzustellen. Unter Zugrundelegung des singulären Coordinatensystems der \(X_\alpha\) können wir leicht die Gleichungen dieser Flächen angeben, indem wir an die wohlbekannte \(\sigma\)-Relation:
\NFolio{II}{268}\[\begin{aligned}&\sigma(u_1+u_2)\sigma(u_1-u_2)\sigma(u_3+u_4)\sigma(u_3-u_4)\\&+\sigma(u_1+u_3)\sigma(u_1-u_3)\sigma(u_4+u_2)\sigma(u_4-u_2)\\&+\sigma(u_1+u_4)\sigma(u_1-u_4)\sigma(u_2+u_3)\sigma(u_2-u_3)=0\end{aligned}\tag{1}\]
anknüpfen\Fn{Man sehe \Name{Schwarz}, \emph{Formeln und Lehrsätze zum Gebrauche der elliptischen Functionen} (Artikel 38) sowie \Name{Weierstrass} in den Berliner Berichten von 1882.}.

Man denke sich diese Formel (1) für die transformierten Perioden \(\omega_1\), \(\frac{\omega_2}{n}\) gebildet und setze für die Argumente \(u_i\) die nachfolgenden speciellen Werte ein:
\[u_i=\frac{u}{2}-\frac{\alpha_i\omega_1}{n}-\varepsilon\left(\frac{\omega_1}{2}+\frac{\omega_2}{2n}\right),\tag{2}\]
\(\varepsilon\) in der Bedeutung des vorletzten Paragraphen (cf. Formel (2) daselbst) gebraucht. Durch Zusatz gewisser Exponentialfactoren führe man demnächst an Stelle der einfachen \(\sigma\)-Functionen die \(\sigma_{\lambda,\mu}\) bez. die \(X_\alpha\) ein; und es trifft sich, dass die drei Glieder der Relation (1) gerade übereinstimmend den nämlichen Zusatzfactor erfordern. Indem wir übrigens von der abkürzenden Schreibweise:
\[\sigma_{\lambda,\mu}\left(\omega_1, \frac{\omega_2}{n}\right)=\overline{\sigma}_{\lambda,\mu}(\omega_1, \omega_2)=\overline{\sigma}_{\lambda,\mu}\tag{3}\]
Gebrauch machen, entspringt durch die gekennzeichnete Umformung aus (1) die gewünschte Relation zwischen den \(X_\alpha\) in der allgemeinen Gestalt:
\[\begin{aligned}&X_{\alpha_1+\alpha_2}X_{\alpha_3+\alpha_4}\cdot\overline{\sigma}_{\frac{\alpha_2-\alpha_1}{n},0}\overline{\sigma}_{\frac{\alpha_4-\alpha_3}{n},0}+X_{\alpha_1+\alpha_3}X_{\alpha_4+\alpha_2}\cdot\overline{\sigma}_{\frac{\alpha_3-\alpha_1}{n},0}\overline{\sigma}_{\frac{\alpha_2-\alpha_4}{n},0}\\&+X_{\alpha_1+\alpha_4}X_{\alpha_2+\alpha_3}\cdot\overline{\sigma}_{\frac{\alpha_4-\alpha_1}{n},0}\overline{\sigma}_{\frac{\alpha_3-\alpha_2}{n},0}=0.\end{aligned}\tag{4}\]
Falls \(n\) eine ungerade Zahl ist, wird \(\overline{\sigma}_{\frac{\alpha}{n},0}\) mit \((-1)^\alpha X_\alpha(0)\) d. i. im Sinne von (12) \Go{de-2-5-1-s8}{§ 8} mit \((-1)^\alpha z_\alpha\) proportional; hier können wir also (4) noch in die Gestalt umschreiben:
\[\begin{aligned}&X_{\alpha_1+\alpha_2}X_{\alpha_3+\alpha_4}\cdot z_{\alpha_2-\alpha_1}z_{\alpha_4-\alpha_3}+X_{\alpha_1+\alpha_3}X_{\alpha_4+\alpha_2}\cdot z_{\alpha_3-\alpha_1}z_{\alpha_2-\alpha_4}\\&+X_{\alpha_1+\alpha_4}X_{\alpha_2+\alpha_3}\cdot z_{\alpha_4-\alpha_1}z_{\alpha_3-\alpha_2}=0.\end{aligned}\tag{5}\]
\emph{Dies sind nun die quadratischen Relationen zwischen den \(X_\alpha\), soweit sie sich unmittelbar aus (1) ergeben.}

Wir haben nun zu untersuchen, wie viele linear-unabhängige Relationen in der allgemeinen Gestalt (4) enthalten sind. Die Summe \(s=\alpha+\beta\) der in (4) enthaltenen quadratischen Verbindungen \(X_\alpha X_\beta\) ist für alle drei Glieder der in Rede stehenden Gleichung die nämliche. \NFolio{II}{269}In der That werden ja auch infolge der dritten Operation (14) \Go{de-f-II-264}{p. 264} in der einzelnen quadratischen Relation immer nur Glieder mit gleichem \(s\) enthalten sein, wie auch auf der anderen Seite eine einzelne unserer Relationen als lineare Combination jedenfalls nur solcher Relationen darstellbar ist, die alle das nämliche \(s\) wie jene haben. Die quadratischen Verbindungen der \(X\) von gegebenem \(s\) sind nun
\[X_0X_s,\quad X_1X_{s-1}, \ldots,\quad X_iX_{s-i}, \ldots,\]
und deren Anzahl ist, sofern wir \(n\) vorerst als eine \emph{ungerade} Zahl annehmen, offenbar \(\frac{n+1}{2}\). Da lassen sich vermöge (4) durch die beiden ersten Verbindungen alle \(\frac{n-3}{2}\) übrigen in der Gestalt:
\[X_iX_{s-i}=a_iX_0X_s+b_iX_1X_{s-1}\tag{6}\]
darstellen; in der That wähle man zu diesem Zwecke die \(\alpha_i\) den Congruenzen:
\[2\alpha_1\equiv 1+i-s,\quad\alpha_2\equiv-\alpha_1,\quad\alpha_3\equiv-\alpha_1+1,\quad\alpha_4\equiv-\alpha_1+i,\Mod{n}\tag{7}\]
gemäss. Für stehendes \(s\) erhalten wir solcherweise \(\frac{n-3}{2}\) offenbar linear-unabhängige Relationen, und also den verschiedenen Werten \(s\) entsprechend deren im ganzen \(\frac{n(n-3)}{2}\).

Bei \emph{geradem \(n\)} haben wir zu unterscheiden, ob \(s\) ungerade oder gerade ist. Im ersteren Falle haben wir die \(\frac{n}{2}\) verschiedenen Verbindungen \(X_0X_s\), \(X_2X_{s-2}\), \(\ldots\), \(X_{n-2}X_{s-n+2}\); und wir drücken auf Grund von (4) und (7) in \(X_0X_s\), \(X_{s-1}X_1\) die übrigen \(\frac{n-4}{2}\) Verbindungen in der Gestalt (6) aus, was den \(\frac{n}{2}\) Werten \(s\) entsprechend \(\frac{n(n-4)}{4}\) linear-unabhängige Relationen giebt. Bei geradem \(s\) wenden wir für die ungeraden \(i\) die bisherige Wahl (7) wieder an; für die geraden Werte von \(i\) aber setzen wir:
\[2\alpha_1\equiv 2+i-s,\quad\alpha_2\equiv-\alpha_1,\quad\alpha_3\equiv-\alpha_1+2,\quad\alpha_4\equiv-\alpha_1+i,\Mod{n},\tag{8}\]
und lassen an Stelle von (6) Relationen der Gestalt:
\[X_iX_{s-i}=c_iX_0X_s+d_iX_2X_{s-2}\tag{9}\]
aus (4) entspringen. Da man aber für die geraden \(s\) leicht je \(\frac{n+2}{2}\) verschiedene quadratische Verbindungen \(X_iX_{s-i}\) abzählt, so haben wir für \(n\equiv s\equiv 0\Mod{2}\) insgesamt \(\frac{n(n-2)}{4}\) linear-unabhängige quadratische \NFolio{II}{270}Relationen in (4) nachgewiesen; deren Gesamtzahl für gerades \(n\) ist also:
\[\frac{n(n-4)}{4}+\frac{n(n-2)}{4}=\frac{n(n-3)}{2}.\]
Wir haben somit als Resultat unserer letzten Überlegungen: \emph{Das volle System der quadratischen Relationen zwischen den \(X_\alpha\) ist durch die unterschiedenen Formeln (4) bez. (5) gegeben}\Fn{Für \(n=5\) sind die quadratischen Relationen des Textes von Hrn. \Name{Bianchi} in der mehrfach genannten Arbeit (Math. Ann. Bd. 17) auf directerem analytisch-geometrischen Wege abgeleitet. Eben diese Relationen für \(n=5\) sind übrigens auch von \Name{Halphen} behandelt worden; man sehe dessen Abhandlung \emph{„Sur la réduction des équations différentielles linéaires aux formes intégrables“}, in der überhaupt die \(X_\alpha\) für ungerade \(n\) auftreten (Bd. 18\Sic{k221} p. 289 der \emph{„Mémoires présentés à l'Académie des Sciences de Paris“}, 1883).}.

\SecHead{\SecMark{2-5-1-s10}{§ 10. Deutung von Problemen aus der Teilungs- und Transformationstheorie vermittelst der Normalcurven}}{§ 10.}{Deutung von Problemen aus der Teilungs- und Transformationstheorie vermittelst der Normalcurven.}
Im Voraufgehenden sind die Grundlagen der Theorie der elliptischen Normalcurven insoweit entwickelt, als wir dieselben weiterhin für die Zwecke der Modulfunctionen brauchen werden. Ehe wir indessen diese letzteren Zwecke weiter verfolgen, verweilen wir noch einen Augenblick bei einigen Problemen der Teilungs- und Transformationstheorie, welche mit Hülfe der elliptischen Normalcurven \(C_n\) eine zwanglose geometrische Interpretation finden. Man könnte überhaupt den Versuch machen, auf Grundlage der Normalcurve \(n^{\text{ter}}\) Ordnung eine planmässige Darstellung der Theorie der doppeltperiodischen Functionen zu entwerfen\Fn{Man vgl. namentlich die Tendenz des schon mehrfach genannten Aufsatzes von \Name{Klein}, \emph{Über unendlich viele Normalformen des elliptischen Integrals erster Stufe\Sic{k220},} Berichte der Münchener Akad. vom Juli 1880, abgedr. Annalen Bd. 17.}, wo wir dann freilich nur erst in den niedersten Fällen \(n\) das Material in etwas ausgedehnterer Weise explicite durchgebildet finden würden\Fn{Für \(n=3\) entsprechen der im Texte ausgesprochenen Idee ganz besonders die Entwicklungen von Hrn. \Name{Pick}, \emph{Zur Theorie der elliptischen Functionen,} Math. Ann. Bd. 28 (1886). Es werden dort die elliptischen Functionen als \emph{Covarianten zweier Punkte der Normal-\(C_3\)} betrachtet und speciell für \(\wp(u)\), \(\wp'(u)\) dementsprechende Darstellungen explicite angegeben. Hieran reihen sich Untersuchungen für \(n=4\), die \Name{Halphen} im zweiten Bande seines oft genannten Werkes, sowie Hr. \Name{Pick} in den Wiener Berichten von 1888 gegeben haben. Vgl. übrigens das Citat in I \Go{de-f-I-2}{p. 2}.}. Inzwischen ziehen wir die Grenze für unsere Betrachtung sehr viel enger, indem wir nur die Bedeutung der oben besprochenen beiden Arten der Coordinatensysteme der \(C_n\) für \NFolio{II}{271}gewisse Fragen der Teilungs- und Transformationstheorie aufweisen wollen.

Vor allen Dingen steht das \emph{kanonische} Coordinatensystem der \(C_n\) in engster Beziehung zur \emph{Teilung \(n^{\text{ter}}\) Ordnung erster Stufe}, wie wir sie im Kap. 1 des vorigen Abschnitts fassten. Wir werden dabei angeleitet, nicht nur \(\wp(u)\) und \(\wp'(u)\), sondern simultan immer gleich alle \((n-1)\) Grössen \(\wp(u)\), \(\wp'(u)\), \(\wp''(u)\), \(\ldots\), die wir zu Coordinaten der \(C_n\) setzten, der Teilung \(n^{\text{ter}}\) Ordnung zu unterwerfen; es hat dieser Umstand seine wichtigen, sogleich noch hervortretenden Folgen. Handelt es sich jetzt um das \emph{allgemeine} Teilungsproblem, so sind bei demselben die Coordinaten irgend eines Curvenpunktes mit dem transcendenten Argumente \(u\) gegeben, und wir haben die Aufgabe, \emph{von hier aus die Coordinaten der \(n^2\) Curvenpunkte mit den Argumenten}
\[u'=\frac{u}{n}+\frac{\lambda\omega_1+\mu\omega_2}{n}\tag{1}\]
\emph{zu berechnen.} Hier ist denn die gleichzeitige Betrachtung aller \((n-1)\) Grössen \(\wp(u)\), \(\wp'(u)\), \(\wp''(u)\), \(\ldots\) besonders vorteilhaft; es entspringen nämlich die \(n^2\) Punkte (1) aus einem unter ihnen durch die in der Collineationsgruppe \(G_{2n^2}\) enthaltene Untergruppe \(G_{n^2}\). Dementsprechend können wir alle \(n^2\) Lösungssysteme des allgemeinen Teilungsproblems in einem unter ihnen \emph{linear} darstellen, wobei freilich neben \(g_2\) und \(g_3\) auch noch die speciellen Teilwerte \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) adjungiert zu denken sind. Zu diesen letzteren und damit zum \emph{speciellen Teilungsproblem \(n^{\text{ter}}\) Ordnung} gelangen wir durch die Substitution \(u=0\); dieses Problem kleidet sich jetzt sofort in die Aufgabe, \emph{die Coordinaten der \(n^2\) singulären Punkte im kanonischen System anzugeben.} Die specielle Dreiteilung kommt also auf die Bestimmung der 9 Wendepunkte der in kanonischer Gestalt gegebenen \(C_3\) hinaus\Fn{Wenn die \(C_3\) nicht in kanonischer Form, sondern in ganz beliebiger Gestalt gegeben wird, so entspricht die Aufsuchung der Wendepunkte dem allgemeinen Teilungsprobleme, vgl. \Name{Clebsch-Lindemann}, \emph{Vorles. über Geometrie} I, 5. Abteilung.}, die specielle Vierteilung aber auf die Bestimmung der 16 Wendeberührungspunkte der entsprechend gegebenen Raumcurve vierter Ordnung vom Geschlechte 1.

Eine ähnliche Analogie besteht weiter zwischen dem \emph{Transformationsproblem \(n^{\text{ter}}\) Ordnung} und der Aufsuchung der \emph{singulären} Coordinatensysteme der \(C_n\). Es zeigte sich oben, dass es insgesamt vier unterschiedene Wendedreiecke der \(C_3\) giebt; dieselben fanden wir in \Go{de-2-5-1-s5}{§ 5} den vier gleichberechtigten Congruenzgruppen \(\Gamma_4\) der dritten Stufe in dem damals erörterten Sinne eindeutig zugeordnet. Aus den Formeln \NFolio{II}{272}des nächsten Kapitels folgt aber ganz allgemein, \emph{dass das singuläre Coordinatenpolyeder der \(C_n\), wie wir dasselbe fixierten, eines ist unter \(\psi(n)\) gleichberechtigten, welche dann wieder den \(\psi(n)\) Gruppen \(\Gamma_{\psi(n)}\) der \(n^{\text{ten}}\) Stufe zugeordnet sind.} Das sind nun gerade die Untergruppen, welche der Transformation \(n^{\text{ter}}\) Ordnung zu Grunde liegen; und also werden wir sagen können: \emph{Der Übergang vom kanonischen Coordinatensystem (d. i. dem System erster Stufe) zu einem einzelnen singulären Polyeder liefert ein Bild für die Auffindung einer einzelnen Wurzel einer Transformationsgleichung.} Bei diesem Satze wird das Polyeder als Ganzes gedacht; spalten wir dasselbe in seine einzelnen Ebenen, \emph{so entspricht dem}, behaupten wir, \emph{eine vollständige Auflösung der Transformationsgleichung.} Es beruht dies auf dem Umstande, den wir bald kennen lernen werden, dass sich die verschiedenen gleichberechtigten Systeme der \(X_\alpha\), die es bei der Normalcurve giebt, aus einem derselben \emph{linear mit numerischen Coefficienten} berechnen lassen. Von der anderen Seite gesehen liegt in diesen linearen Formeln ein neuer Ansatz zur Behandlung des Transformationsproblems selbst, und es verlohnte sich wohl um so mehr, demselben gelegentlich nachzugehen, als dabei eine Reihe auf das Transformationsproblem bezüglicher Entwicklungen \Name{Jacobi}'s, die sonst isoliert zu stehen scheinen, in ein allgemeines Beziehungssystem eingeordnet werden. Wir kommen hierauf im nächsten Kapitel gelegentlich zurück.

\clearpage
\UnitStart{2-5-2}{3}{V, 2. Die Grössen Xα betrachtet als Functionen der Perioden ω₁, ω₂}{4}
\NFolio{II}{273}\ChapNo{Zweites Kapitel.}\ChapTitle{Die Grössen \(X_\alpha\) betrachtet als Functionen der Perioden \(\omega_1\), \(\omega_2\).}
Unserem eigentlichen Zwecke, nämlich Beiträge zur Theorie der Congruenzmoduln zu gewinnen, soll jetzt dadurch explicite Rechnung getragen werden, dass wir die im vorigen Kapitel eingeführten Grössen in ihrer Abhängigkeit von den Argumenten \(\omega_1\), \(\omega_2\) in Betracht ziehen. Dabei erledigen sich diejenigen Functionen ohne weiteres, welche beim Aufbau des \emph{kanonischen} Coordinatensystems für die Normalcurve \(C_n\) Verwendung fanden; sie bleiben als Grössen der ersten Stufe bei der Ausübung irgend welcher Modulsubstitutionen direct unverändert. Ganz anders verhalten sich die Grössen \(X_\alpha\), auf welche wir das singuläre Coordinatensystem gründeten; bei \(n=3\) führten dieselben unmittelbar zur dritten Stufe hin, und wir werden ganz allgemein für beliebiges \(n\) zu analogen Resultaten gelangen, wie wir schon im vorigen Kapitel gelegentlich andeuteten. Hierbei ist es vor allem erforderlich, den in den bisherigen Definitionsformeln der \(X_\alpha\) noch unbestimmt gelassenen Factor \(\varkappa\) endgültig zu fixieren; und indem wir dies am Beginn des gegenwärtigen Kapitels erstlich für ungerade \(n\) und sodann für gerade in eigenartiger Weise leisten, erzielen wir dadurch für die späterhin festzustellende Wirkung der Modulsubstitution \(T\) auf die \(X_\alpha\) besonders einfache Resultate.

Die Mehrzahl der anzustellenden Betrachtungen hat für die Theorie der elliptischen Normalcurven ihren geometrischen Sinn. Schon bei \(n=3\) fanden wir, dass die Ausübung gewisser Modulsubstitutionen den Übergang von einem ersten singulären Coordinatensystem zu den übrigen, mit jenem gleichberechtigten bedeutete. Man wird bei beliebigen \(n\) analoge Verhältnisse antreffen; aber während dieselben für \(n=3\) von der rein geometrischen Seite her direct übersehbar waren, werden wir auf eine ähnliche Deductionsweise bei allgemeinem \(n\) wegen der Vielseitigkeit der uns entgegentretenden geometrischen Verhältnisse von vornherein verzichten müssen. Es schien dieserhalb rätlich, \NFolio{II}{274}von einer Einführung der vorzunehmenden Untersuchungen unter einem der Theorie der elliptischen Normalcurven entlehnten geometrischen Bilde ganz abzusehen (vgl. indes weiter unten \Go{de-2-5-2-s9}{§ 9}).

\SecHead{\SecMark{2-5-2-s1}{§ 1. Endgültige Auswahl und Darstellungen für den Zusatzfactor ϰ der Xα(u|ω₁, ω₂) im Falle eines ungeraden n}}{§ 1.}{Endgültige Auswahl und Darstellungen für den Zusatzfactor \(\varkappa\) der \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) im Falle eines ungeraden \(n\).}
In \Go{de-2-5-1-s7}{§ 7} des vorigen Kapitels waren die \(X_\alpha\) der einzelnen Ordnung \(n\) erst bis auf einen gemeinsamen von \(u\) unabhängigen Factor \(\varkappa\) bestimmt, den wir nunmehr im Falle eines \emph{ungeraden \(n\)} als Function der Perioden in der folgenden Weise festlegen wollen\Fn{Cf. \Name{Klein}, „Normalcurven“ p. 34 u. f.}:
\[\varkappa=\sqrt[8]{\frac{\overline{\Delta}}{\Delta^n}}=\sqrt[8]{\frac{\overline{\Delta}}{\Delta}}\cdot(\sqrt[4]{\Delta})^{-\frac{n-1}{2}}.\tag{1}\]
Auf Grund bezüglicher früherer Sätze erkennt man vermöge der zweiten Gestalt des \(\varkappa\) in dieser Grösse eine eindeutige Modulform; ihre Dimension ist \(\frac{3}{2}(n-1)\), und sie wird zufolge der in (2) \Go{de-f-II-265}{p. 265} angegebenen Bedeutung von \(\overline{\Delta}\) der \(n^{\text{ten}}\) Stufe entweder absolut oder adjungiert zugehören.

Um über den letzteren Punkt sogleich näher zu entscheiden, wollen wir jene Formelsysteme verallgemeinern, welche uns oben (\Go{de-f-II-68}{p. 68}) den Zusammenhang der Grösse (1) mit den Teilwerten der \(\wp'\)- und der \(\sigma\)-Function im Falle einer Primzahlstufe angaben. An Stelle der damaligen functionentheoretischen Schlussweise ist es zweckmässig hier eine analytische Ableitung treten zu lassen, und wir knüpfen zu diesem Ende etwa an die von (8) \Go{de-f-II-28}{p. 28} her bekannte Formel:
\[\sigma_{0,\mu}=-\frac{\omega_2}{\pi}\sin\frac{\mu\pi}{n}\cdot\prod_{m=1}^{\infty}\left(\frac{1-r^m\varepsilon^\mu}{1-r^m}\right)\cdot\left(\frac{1-r^m\varepsilon^{-\mu}}{1-r^m}\right).\tag{2}\]
Wir betonen dabei ausdrücklich, dass der Teilungsgrad für die in diesem und den beiden folgenden Paragraphen eintretenden Teilwerte die beliebige ungerade Zahl \(n\) sein soll, und brauchen im übrigen \(\varepsilon\) bis auf weiteres in der Bedeutung der \(n^{\text{ten}}\) Einheitswurzel:
\[\varepsilon=e^{\frac{2i\pi}{n}},\tag{3}\]
da in der That die im vorigen Kapitel unter (2) \Go{de-f-II-261}{p. 261} erklärte Bezeichnung \(\varepsilon\) weiterhin nicht mehr zur Verwendung kommt. Man bilde jetzt die Formel (2) für die Zahlwerte \(\mu=1,\penalty300  2,\penalty300  \ldots,\penalty300  \frac{n-1}{2}\) und multipliciere \NFolio{II}{275}die \(\frac{n-1}{2}\) Gleichungen mit einander. Dabei fassen sich die rechts auftretenden Factoren in leicht ersichtlicher Weise zusammen, und man gewinnt die Gleichung:
\[c\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}=\frac{\sqrt{\frac{2n\pi}{\omega_2}}r^{\frac{n}{24}}\prod_{m=1}^{\infty}(1-r^{mn})}{\left(\sqrt{\frac{2\pi}{\omega_2}}\right)^n\left(r^{\frac{1}{24}}\prod_{m=1}^{\infty}(1-r^m)\right)^n}.\tag{4}\]
Was hier auf der rechten Seite steht, ist zufolge I \Go{de-f-I-154}{p. 154} (1) nichts anderes als die eindeutige Modulform:
\[\sqrt[24]{\frac{\overline{\Delta}}{\Delta^n}}=\sqrt[24]{\frac{\overline{\Delta}}{\Delta}}\cdot(\sqrt[12]{\Delta})^{-\frac{n-1}{2}},\]
und also kommt (unter \(c\) in (4) und (5) eine numerische Constante verstanden) die Identität:
\[c\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}=\sqrt[24]{\frac{\overline{\Delta}}{\Delta^n}}.\tag{5}\]
Die hier rechts auftretende Modulform soll nunmehr dadurch eindeutig fixiert werden, dass wir für dieselbe bei \(\omega=i\infty\) den Näherungswert \(\left(\frac{\omega_2}{2\pi}\right)^{\frac{n-1}{2}}\cdot\sqrt{n}\) mit positiv gerechneter Wurzel \(\sqrt{n}\) vorschreiben, worauf man die numerische Constante ersichtlich aus der Gleichung
\[c\cdot 2^{\frac{n-1}{2}}\cdot\prod_{n=1}^{\frac{n-1}{2}}\sin\frac{\mu\pi}{n}=(-1)^{\frac{n-1}{2}}\sqrt{n}\text{\Sic{k222}}\]
bestimmen wird. Das Quadrat des links auftretenden Productes hat, wie man leicht aus der zu \(n\) gehörenden Kreisteilungsgleichung abliest, den Wert \(n:2^{n-1}\); dieses Product selbst wird also, insofern es nur aus positiven Gliedern besteht, den Wert \(\sqrt{n}:2^{\frac{n-1}{2}}\) haben. Solcherweise ergiebt sich als \emph{Beziehung der \(\sigma\)-Teilwerte zu der dritten Wurzel aus der in (1) gegebenen Modulform:}
\[\sqrt[24]{\frac{\overline{\Delta}}{\Delta^n}}=(-1)^{\frac{n-1}{2}}\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}.\FnM\tag{6}\]\FnT{Diese Formel findet sich zuerst bei \Name{Kiepert}, \emph{Zur Transformationstheorie der elliptischen Functionen,} Crelle's Journal Bd. 87 p. 199 u. f. (1879).}

\NFolio{II}{276}Andererseits haben wir wichtige Beziehungen der Grösse (1) zu den Teilwerten von \(\wp(u)\) und \(\wp'(u)\), welche wir aber nicht direct, sondern von Formel (6) aus ableiten wollen. Zu dem Ende gehen wir auf die beiden folgenden Formeln zurück:
\[\wp(u)-\wp(v)=-\frac{\sigma(u-v)\cdot\sigma(u+v)}{\sigma^2(u)\cdot\sigma^2(v)},\quad\wp'(u)=-\frac{\sigma(2u)}{\sigma^4(u)};\tag{7}\]
die erste unter ihnen wurde schon in I \Go{de-f-I-158}{p. 158} (4) namhaft gemacht; zur Verification der zweiten bemerke man, dass der rechts stehende Quotient doppelt-periodisch ist, im Periodenparallelogramm die richtigen Null- und Unstetigkeitspunkte, sowie bei \(u=0\) das richtige Anfangsglied der Potenzentwicklung nach \(u\) aufweist. Indem man für \(u\) bez. \(v\) gewisse \(n^{\text{te}}\) Teile der Periode \(\omega_2\) einsetzt und hernach Zähler und Nenner der einzelnen entspringenden Formel mit einem geeigneten gemeinsamen Exponentialfactor versieht, erhält man die Darstellungen:
\[\wp_{0,2\mu}-\wp_{0,\mu}=-\frac{\sigma_{0,3\mu}}{\sigma_{0,\mu}\sigma_{0,2\mu}^2},\quad\wp_{0,\mu}'=-\frac{\sigma_{0,2\mu}}{\sigma_{0,\mu}^4}.\text{\Sic{k368}}\tag{8}\]
Man bilde die zweite dieser beiden Gleichungen für \(\mu=1,\penalty300  2,\penalty300  \cdots,\penalty300  \frac{n-1}{2}\) und multipliciere alle entspringenden Formeln mit einander. Dabei kommt man infolge des als ungerade vorausgesetzten \(n\) im Zähler bis auf einen numerischen Factor wieder auf das in (6) rechter Hand geschriebene Product zurück. Den numerischen Factor aber bestimmen wir etwa durch Näherungsrechnung bei \(\omega=i\infty\) (cf. die Formel (4) \Go{de-f-II-13}{p. 13}) oder auch unter Benutzung von \(\sigma_{0,n-\mu}=\sigma_{0,\mu}\) und finden solchergestalt die Resultate:
\[\prod_{\mu=1}^{\frac{n-1}{2}}\wp_{0,\mu}'=\frac{1}{\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}^3},\quad\sqrt[8]{\frac{\overline{\Delta}}{\Delta^n}}=\frac{(-1)^{\frac{n-1}{2}}}{\prod_{\mu=1}^{\frac{n-1}{2}}\wp_{0,\mu}'}.\tag{9}\]

Will man mit der ersten Formel (8) ähnlich verfahren, so muss man doch bemerken, dass das im Zähler der rechten Seite auftretende Product nur dann auf das Product (6) zurückkommt, \emph{wenn \(n\) relativ prim gegen \(3\) ist.} Indem wir für den Augenblick an dieser Voraussetzung festhalten, reihen wir den Formeln (9) nach kurzer Zwischenrechnung noch die folgenden an:
\[\prod_{\mu=1}^{\frac{n-1}{2}}(\wp_{0,2\mu}-\wp_{0,\mu})=\frac{1}{\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}^2},\quad\sqrt[12]{\frac{\overline{\Delta}}{\Delta^n}}=\frac{1}{\prod_{\mu=1}^{\frac{n-1}{2}}(\wp_{0,2\mu}-\wp_{0,\mu})}.\text{\Sic{k369}\Sic{k370}}\tag{10}\]

\NFolio{II}{277}Als besonders wichtiges Ergebnis, mit dem zugleich die eingangs aufgeworfene Frage ihre Erledigung findet, ziehen wir aus den gewonnenen Formeln: \emph{Die Modulform (1) gehört für alle ungeraden \(n\) absolut zur \(n^{\text{ten}}\) Stufe; ein Gleiches gilt auch noch von der dritten Wurzel aus derselben, sobald die ungerade Zahl \(n\) prim gegen \(3\) ist.} Dass dieser letztere Zusatz auch notwendig ist, beweist man durch Anwendung der Formel (4) \Go{de-f-II-25}{p. 25} auf die rechte Seite der Gleichung (6).

\SecHead{\SecMark{2-5-2-s2}{§ 2. Darstellungen der normierten Xα(u|ω₁, ω₂) und Bestimmung ihrer Stufe im Falle eines ungeraden n}}{§ 2.}{Darstellungen der normierten \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) und Bestimmung ihrer Stufe im Falle eines ungeraden \(n\).}
Nach diesen einleitenden Bemerkungen über den Zusatzfactor \(\varkappa\), durch welchen wir die \(X_\alpha\) endgültig normieren wollen, schreiben wir uns nunmehr aus (9) und (11) \Go{de-f-II-263}{p. 263} für unsere ungeraden \(n\) die fertige Gestalt der \(X_\alpha\) ab. Wir finden:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=(-1)^\alpha\sqrt[8]{\frac{\overline{\Delta}}{\Delta^n}}\cdot e^{-G_1u^2}\cdot\sigma_{\frac{\alpha}{n},0}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right).\tag{1}\]
Daran reiht sich als Darstellung durch die Function \(\vartheta_1\):
\[X_\alpha(u\,|\,\omega_1, \omega_2)=(-1)^\alpha\cdot\frac{e^{\frac{n\eta_2u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\Delta^n}}\cdot z^{-\alpha}r^{\frac{\alpha^2}{2n}}\cdot\vartheta_1\left(\frac{nu-\alpha\omega_1}{\omega_2}\pi, r^n\right),\tag{2}\]
sowie endlich die Reihenentwicklung:
\[X_\alpha=\frac{(-1)^\alpha}{i}\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\Delta^n}}\cdot\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{((2m+1)n-2\alpha)^2}{8n}}z^{\frac{(2m+1)n-2\alpha}{2}}\tag{3}\]
\emph{Die solchergestalt normierten \(X_\alpha\) gehören als homogene Functionen ihrer drei Argumente \(u\), \(\omega_1\), \(\omega_2\) zu der Dimension \(\frac{3n-1}{2}\)}\Fn{Die Betrachtung der in (2) enthaltenen transformierten \(\vartheta_1\)-Function ist natürlich keineswegs neu. Dagegen ist wohl die durchgeführte formentheoretische Normierung zuerst von Hrn. \Name{Klein} gegeben worden; man sehe ausser den „Normalcurven“ übrigens auch die Note \emph{„Über gewisse Teilwerte der \(\vartheta_1\)-Function“} Math. Ann. Bd. 17 (1881). Der wesentliche Vorteil der Normierung kommt erst weiter unten durch das einfache gruppentheoretische Verhalten der \(X_\alpha\) zur Evidenz.}. Um aber die Stufe dieser \(X_\alpha\) zu bestimmen, bringen wir noch einige weitere Darstellungen für dieselben durch die Functionen \(\sigma\), \(\wp\), \(\wp'\) zur Ableitung, Darstellungen, welche auch für die Entwickungen\Sic{k223} des folgenden Paragraphen von Bedeutung sind.

\NFolio{II}{278}Man weiss bereits aus dem vorigen Kapitel, dass der Quotient \(X_0(u):\sigma^n(u)\) eine doppeltperiodische Funtion\Sic{k224}, und zwar \((n-1)^{\text{ten}}\) Grades, ist. Da sie übrigens eine gerade Function von \(u\) ist und nur in den Eckpunkten der Parallelogrammteilung unstetig wird, so wird sie eine ganze Function \(\left(\frac{n-1}{2}\right)^{\text{ten}}\) Grades von \(\wp(u)\) sein. Wir haben aber direct die Darstellung:
\[e^{-G_1u^2}\cdot\frac{\sigma\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right)}{\sigma^n(u\,|\,\omega_1, \omega_2)}=\prod_{\mu=1}^{\frac{n-1}{2}}(\wp(u)-\wp_{0,\mu}),\tag{4}\]
denn man bemerke, dass auch die Nullpunkte der linken Seite von (4) mit denen der rechten coincidieren, und dass überdies wiederum die Anfangsglieder der beiderseitigen Reihenentwicklungen nach \(u\) übereinstimmen. Aus (1) und (4) folgt nun mit Rücksicht auf Formel (9) des vorigen Paragraphen:
\[X_0(u\,|\,\omega_1, \omega_2)=(-1)^{\frac{n-1}{2}}\sigma^n(u)\cdot\prod_{\mu=1}^{\frac{n-1}{2}}\left(\frac{\wp(u)-\wp_{0,\mu}}{\wp_{0,\mu}'}\right),\FnM\tag{5}\]\FnT{Dass sich von hier aus Formeln über die Beziehung des singulären Coordinatensystems der \(C_n\) zum kanonischen entwickeln liessen, wird man leicht bemerken; doch würde man dann das letztere Coordinatensystem mit den höheren Potenzen von \(\wp(u)\) und nicht mit den höheren Ableitungen dieser Function aufbauen müssen. Auch hätten wir, um diesen Ansatz ohne Mühe zur vollen Durchbildung zu bringen, allgemein auf die erst später festzustellende Wirkung der Modulsubstitutionen auf die \(X_\alpha\) Bezug zu nehmen.}
und also gewinnen wir unter Gebrauch von (IV) \Go{de-f-II-264}{p. 264} allgemein:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=(-1)^{\alpha+\frac{n-1}{2}}\sigma_{\alpha,0}^n(u)\cdot\prod_{\mu=1}^{\frac{n-1}{2}}\left(\frac{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{0,\mu}}{\wp_{0,\mu}'}\right).\tag{6}\]

Weiter folgt aus (7) \Go{de-f-II-276}{p. 276} nach kurzer Rechnung:
\[\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{0,\mu}=-\frac{\sigma_{\alpha,\mu}(u)\cdot\sigma_{\alpha,-\mu}(u)}{\sigma_{\alpha,0}^2(u)\cdot\sigma_{0,\mu}^2}.\]
Setzt man dies in (6) ein und benutzt zur Entfernung der \(\wp'\)-Teilwerte die erste Formel (9) des vorigen Paragraphen, so entspringt folgende Darstellung der \(X_\alpha\):
\[X_\alpha(u\,|\,\omega_1, \omega_2)=(-1)^\alpha\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}\prod_{\mu=-\frac{n-1}{2}}^{\frac{n-1}{2}}\sigma_{\alpha,\mu}(u),\tag{7}\] \NFolio{II}{279}welche die erste Formel (1) \Go{de-f-II-257}{p. 257} in definitiver Gestalt giebt. Um endlich noch eine letzte geringe Modification mit Formel (6) vorzunehmen, betrachte man vorerst das Product
\[\prod_{\lambda=1}^{\frac{n-1}{2}}\left(\frac{\wp(u)-\wp_{\lambda,0}}{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{\lambda,0}}\right),\tag{8}\]
in dem \(\alpha\) nicht gerade gleich 0 sein möge. Bei \(u=0\) wird der Zähler desselben \((n-1)\)-fach unendlich, einer der Factoren des Nenners aber einfach zu Null, so dass wir dortselbst einen \(n\)-fachen Unstetigkeitspunkt des ganzen Productes (8) vorfinden. In gleicher Weise ergiebt sich bei \(\frac{\alpha\omega_1}{n}\) ein \(n\)-facher Nullpunkt, während sich (8) übrigens allenthalben im Periodenparallelogramm endlich und nicht verschwindend erweist. Dieserhalb ist (8) bis auf einen von \(u\) unabhängigen Factor mit der \(n^{\text{ten}}\) Potenz des Quotienten \(\sigma_{\alpha,0}(u):\sigma(u)\) identisch, welche letztere ja gleichfalls doppeltperiodisch ist (cf. (4) \Go{de-f-II-25}{p. 25}). In der That kann man denn auch die hier gemeinte Formel leicht direct dadurch herstellen, dass man die in (8) auftretenden \(\wp\)-Differenzen vermöge (7) \Go{de-f-II-276}{p. 276} einzeln durch die \(\sigma\) ausdrückt; man findet so endgültig:
\[(-1)^\alpha\left(\frac{\sigma_{\alpha,0}(u)}{\sigma(u)}\right)^n=\prod_{\lambda=1}^{\frac{n-1}{2}}\left(\frac{\wp(u)-\wp_{\lambda,0}}{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{\lambda,0}}\right).\tag{9}\]
Multiplicieren wir diese Formel mit (6), so kommt als letzte Darstellung der \(X_\alpha\) die folgende:
\[\begin{aligned}&\frac{X_\alpha(u\,|\,\omega_1, \omega_2)}{\sigma^n(u)}=\\&=(-1)^{\frac{n-1}{2}}\prod_{\mu=1}^{\frac{n-1}{2}}\left(\frac{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{0,\mu}}{\wp_{0,\mu}'}\right)\prod_{\lambda=1}^{\frac{n-1}{2}}\left(\frac{\wp(u)-\wp_{\lambda,0}}{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{\lambda,0}}\right),\end{aligned}\tag{10}\]
an welche sich für den Specialfall \(\alpha=0\) die Formel (5) direct anschliesst.~---

Die Frage nach der Stufe der Grössen \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) beantwortet sich jetzt mühelos. Da auf der rechten Seite von (10) nur Grössen erster und \(n^{\text{ter}}\) Stufe stehen, so ergiebt sich, \emph{dass die \(X_\alpha\) im Falle eines ungeraden \(n\) absolut zur \(n^{\text{ten}}\) Stufe gehören.} Dieser Satz ist aber nur erst ein vorläufiger und wir werden bestimmen wollen, welches die Congruenzgruppe \(n^{\text{ter}}\) Stufe derjenigen Substitutionen ist, die zugleich alle \(n\) Functionen \(X_\alpha\) in sich überführen. Es ist aber das \NFolio{II}{280}System der Nullpunkte von \(X_\lambda\) im Periodenparallelogramm gegeben durch
\[\frac{\lambda\omega_1}{n}+\mu\cdot\frac{\omega_2}{n},\quad\mu=0, 1, \ldots, n-1.\FnM\tag{11}\]\FnT{Um hier Verwechslungen mit dem Substitutionscoefficienten \(\alpha\) zu vermeiden, haben wir für den Augenblick den unteren Index der Functionen \(X\) durch \(\lambda\) bezeichnet.}
Soll also \(X_\lambda(u | \alpha\omega_1+\beta\omega_2,\penalty300  \gamma\omega_1+\delta\omega_2)=X_\lambda(u\,|\,\omega_1,\penalty300  \omega_2)\) sein, so muss das Punktsystem:
\[\frac{\lambda(\alpha\omega_1+\beta\omega_2)}{n}+\mu\cdot\frac{\gamma\omega_1+\delta\omega_2}{n}=\frac{(\lambda\alpha+\mu\gamma)\omega_1}{n}+\frac{(\lambda\beta+\mu\delta)\omega_2}{n},\tag{12}\]
bei beliebigem stehenden Werte \(\lambda\) für \(\mu=0,\penalty300  1,\penalty300  \ldots,\penalty300  n-1\) gebildet, von ganzzahligen Verbindungen der Perioden abgesehen auf das System (11) zurückführen. Dies ist offenbar immer und nur dann der Fall, wenn \(\alpha\equiv 1\), \(\gamma\equiv 0, \Mod{n}\) ist, woraus \(\delta\equiv 1\) eine unmittelbare Folge ist. Aus einer später hervortretenden Thatsache (dass sich nämlich die \(X_\alpha\) gegenüber einer beliebigen Modulsubstitution linear reproducieren) ist aber der Schluss zu ziehen, dass die hier gesuchte Congruenzgruppe, deren Substitutionen zugleich alle \(n\) \(X_\alpha\) unverändert lassen, eine ausgezeichnete ist. Wir folgern somit \(\beta\equiv 0\) und daher das Resultat: \emph{Bei ungeradem \(n\) bleiben die \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) insgesamt erst gegenüber den Substitutionen der homogenen Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe des Index \(n\varphi(n)\psi(n)\) unverändert (cf. I p. \(460\)).}

\SecHead{\SecMark{2-5-2-s3}{§ 3. Die Modulformen nter Stufe zα, yα, etc. und ihre Beziehung zu den Teilwerten im Falle eines ungeraden n}}{§ 3.}{Die Modulformen \(n^{\text{ter}}\) Stufe \(z_\alpha\), \(y_\alpha\), etc. und ihre Beziehung zu den Teilwerten im Falle eines ungeraden \(n\).}
Gehören die \(X_\alpha(u)\) zur \(n^{\text{ten}}\) Stufe, so muss ein Gleiches von \(X_\alpha(0)\), d. i. von ihren Nullwerten, sowie auch von den Nullwerten ihrer Ableitungen nach \(u\) gelten. Diese Nullwerte sind aber gerade die Coefficienten \(z_\alpha\), \(y_\alpha\) etc. der Reihenentwicklung:
\[X_\alpha(u)=z_\alpha+y_\alpha u+x_\alpha\frac{u^2}{2}+w_\alpha\frac{u^3}{6}+v_\alpha\frac{u^4}{24}+\cdots,\]
welche wir bereits unter (12) \Go{de-f-II-267}{p. 267} angaben; \emph{in den \(z_\alpha\), \(y_\alpha\), \(x_\alpha\) u. s. w. besitzen wir also Modulformen der \(n^{\text{ten}}\) Stufe, und zwar ersichtlich der Reihe nach von den Dimensionen \(\frac{3n-1}{2}\), \(\frac{3n-3}{2}\), \(\frac{3n-5}{2}\) u. s. w. Zufolge der bereits p. \(267\) entwickelten Relationen (13) und (14) haben wir \(\frac{n-1}{2}\) wesentlich verschiedene Grössen \(z_\alpha\), ebenso viele \(x_\alpha\) etc.; dagegen giebt es \(\frac{n+1}{2}\) Moduln \(y_\alpha\), \(w_\alpha\) etc.} Die hiermit gewonnenen Modulformen, \NFolio{II}{281}und insbesondere die \(z_\alpha\), gehören zu den einfachsten, deren wir überhaupt habhaft werden können, und wir ziehen betreffs derselben dieserhalb sogleich eine Reihe von Folgerungen, welche sich aus den Formeln der voraufgehenden Paragraphen unmittelbar ergeben.

Erstlich haben wir für die \(z_\alpha\) aus Formel (1) des vorigen Paragraphen die Darstellung:
\[z_\alpha(\omega_1, \omega_2)=(-1)^\alpha\sqrt[8]{\frac{\overline{\Delta}}{\Delta^n}}\sigma_{\frac{\alpha}{n},0}\left(\omega_1, \frac{\omega_2}{n}\right),\tag{1}\]
oder auch aus Formel (2) ebendaselbst:
\[z_\alpha(\omega_1, \omega_2)=\frac{(-1)^{\alpha+1}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\Delta^n}}r^{\frac{\alpha^2}{2n}}\vartheta_1(\alpha\omega\pi, r^n),\tag{2}\]
woran sich die Reihenentwicklung schliesst:
\[z_\alpha(\omega_1, \omega_2)=\frac{(-1)^{\alpha+1}i}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\Delta^n}}\cdot\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{((2m+1)n-2\alpha)^2}{8n}}.\tag{3}\]
Auch für die \(y_\alpha\) lassen sich aus (3) \Go{de-f-II-277}{p. 277} fast unmittelbar Reihenentwicklungen nach \(r\) hernehmen, nämlich:
\[\begin{aligned}&y_\alpha(\omega_1, \omega_2)=\\&=\frac{(-1)^\alpha\sqrt{2n}}{\left(\sqrt{\frac{\omega_2}{\pi}}\sqrt[24]{\Delta^n}\right)^3}\sum_{m=-\infty}^{\infty}(-1)^m((2m+1)n-2\alpha)r^{\frac{((2m+1)n-2\alpha)^2}{8n}},\end{aligned}\tag{4}\]
während entsprechende Entwicklungen für die \(x_\alpha\) etc. ein wenig complicierter ausfallen wegen des Exponentialfactors, der sich in Formel (3) \Go{de-f-II-277}{p. 277} vor dem Summenzeichen findet.

Die Formeln des vorigen Paragraphen geben uns weiter einige \emph{Ausdrücke für \(z_\alpha\) und \(y_0\) durch die Teilwerte des \(n^{\text{ten}}\) Teilungsgrades.} Wir ziehen erstlich aus (7) \Go{de-f-II-278}{p. 278}:
\[z_\alpha=(-1)^\alpha\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}\prod_{\mu=-\frac{n-1}{2}}^{\frac{n-1}{2}}\sigma_{\alpha,\mu}.\tag{5}\]
Weiter folgt für \(\alpha=0\) wiederum aus (7) \Go{de-f-II-278}{p. 278} unter Benutzung von (9) \Go{de-f-II-276}{p. 276}:
\[y_0=(-1)^{\frac{n-1}{2}}\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}^3=(-1)^{\frac{n-1}{2}}\prod_{\mu=1}^{\frac{n-1}{2}}\frac{1}{\wp_{0,\mu}'}.\tag{6}\] \NFolio{II}{282}Formel (6) \Go{de-f-II-278}{p. 278} ergiebt als zweite hierher gehörige Darstellung der \(z_\alpha\)
\[z_\alpha=(-1)^{\alpha+\frac{n-1}{2}}\sigma_{\alpha,0}^n\prod_{\mu=1}^{\frac{n-1}{2}}\left(\frac{\wp_{\alpha,0}-\wp_{0,\mu}}{\wp_{0,\mu}'}\right).\tag{7}\]
Wenn man will, kann man hier noch den Factor \(\sigma_{\alpha,0}^n\) auf Grund von (9) \Go{de-f-II-279}{p. 279} entfernen. Diese Formel heisst nämlich für \(u=0\):
\[(-1)^\alpha\sigma_{\alpha,0}^n=\left(\frac{u}{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{\alpha,0}}\right)_{\lim u=0}\cdot\sideset{}{'}\prod_{\lambda=1}^{\frac{n-1}{2}}\frac{1}{\wp_{\alpha,0}-\wp_{\lambda,0}},\]
wo jedoch im Producte rechter Hand der Wert \(\lambda\equiv\pm\alpha\) auszulassen ist; in üblicher Weise haben wir diesen Umstand durch einen oberen Index am Productzeichen angedeutet. Durch Ausführung des angedeuteten Grenzübergangs kommt:
\[\wp_{\alpha,0}'\prod_{\lambda=1}^{\frac{n-1}{2}}(\wp_{\alpha,0}-\wp_{\lambda,0})=\frac{(-1)^{\alpha+1}}{\sigma_{\alpha,0}^n};\text{\Sic{k225}}\tag{8}\]
wir unterlassen jedoch, den hiermit gewonnenen Wert von \(\sigma_{\alpha,0}^n\) in in\Sic{k226} Formel (7) noch ausführlich zu substituieren.

\emph{Auf der anderen Seite kann man die Teilwerte durch die Modulformen \(z_\alpha\) etc. ausdrücken.} Um dieses zu leisten, betrachte man die Summe:
\[\sum_{\mu=0}^{n-1}\varepsilon^{-\mu\alpha}Z\left(u-\frac{\mu\omega_2}{n}\right),\tag{9}\]
wobei \(\alpha\) eine der Zahlen \(1,\penalty300  2,\penalty300  \ldots,\penalty300  n-1\) sein soll, \(Z(u)\) aber das elliptische Integral zweiter Gattung (1) I \Go{de-f-I-155}{p. 155} bedeutet. Zufolge der Formeln (2) ebenda stellt (9) eine doppeltperiodische Function dar, und zwar, wie man sieht eine solche \(n^{\text{ten}}\) Grades, deren \(n\) Unstetigkeitspunkte im Parallelogramm mit den Nullpunkten von \(X_0(u)\) coincidieren. Nach dem Hermite'schen Satze muss also eine Darstellung existieren:
\[\sum_{\mu=0}^{n-1}\varepsilon^{-\mu\alpha}Z\left(u-\frac{\mu\omega_2}{n}\right)=\frac{\sum_{\lambda=0}^{n-1}c_\lambda X_\lambda(u)}{X_0(u)}.\tag{10}\]
Zur Bestimmung der Coefficienten \(c\) setze man \(u-\frac{\omega_2}{n}\) an Stelle von \(u\) in (10) ein, benutze für die rechte Seite Formel (13) \Go{de-f-II-264}{p. 264} und multipliciere die entspringende Relation mit \(\varepsilon^{-\alpha}\); es ergiebt sich:
\NFolio{II}{283}\[\begin{aligned}&\sum_{\mu=0}^{n-1}\varepsilon^{-(\mu+1)\alpha}Z\left(u-\frac{(\mu+1)\omega_2}{n}\right)\\&=\sum_{\mu=0}^{n-1}\varepsilon^{-\mu\alpha}Z\left(u-\frac{\mu\omega_2}{n}\right)+\{Z(u-\omega_2)-Z(u)\}\\&=\frac{\sum_{\lambda=0}^{n-1}c_\lambda\varepsilon^{\lambda-\alpha}X_\lambda(u)}{X_0(u)}.\end{aligned}\tag{11}\]
Zieht man (10) von (11) ab und benutzt I \Go{de-f-I-155}{p. 155} (2), so folgt:
\[\{c_0(\varepsilon^{-\alpha}-1)-\eta_2\}X_0+\sum_{\lambda=1}^{n-1}c_\lambda(\varepsilon^{\lambda-\alpha}-1)X_\lambda=0\tag{12}\]
als lineare Identität zwischen den \(X\). Da alle Coefficienten derselben verschwinden müssen, so ergiebt sich \(c_0\) aus \(c_0(\varepsilon^{-\alpha}-1)=\eta_2\), während unter den übrigen \(c_\lambda\) einzig \(c_\alpha\) von Null verschieden ist. Zur Bestimmung von \(c_\alpha\) entwickle man (10) rechts und links nach Potenzen von \(u\). Das Anfangsglied der linken Seite ist \(-u^{-1}\), rechts aber \(\frac{c_\alpha z_\alpha}{y_0}u^{-1}\). Um die endgültige Formel noch etwas allgemeiner zu gestalten, schreibe man \(\left(u-\frac{\lambda\omega_1}{n}\right)\) an Stelle von \(u\) und findet solchergestalt:
\[\sum_{\mu=0}^{n-1}\varepsilon^{-\mu\alpha}Z\left(u-\frac{\lambda\omega_1+\mu\omega_2}{n}\right)=\frac{\eta_2}{\varepsilon^{-\alpha}-1}-\frac{y_0X_{\alpha+\lambda}(u)}{z_\alpha X_\lambda(u)}.\FnM\tag{13}\]\FnT{Die hier gewonnene Formel ist (natürlich in ganz anderer Bezeichnungsweise) schon von \Name{Jacobi} aufgestellt und der sogen. umgekehrten Transformation zu Grunde gelegt; cf. \emph{„Suite des notices sur les fonctions elliptiques“} IV, Crelle's Journal Bd. 4 (1829) oder Ges. Werke I p. 271 u. f. Die Umsetzung der Jacobi'schen Formel in die entsprechende für die von Weierstrass eingeführten Functionen ist von Hrn. \Name{Kiepert} in einer schon bei Gelegenheit genannten Arbeit geleistet, cf. \emph{„Transformationsgleichungen und Division der elliptischen Functionen“}, Crelle's Journal Bd. 76 p. 34 u. f. (1873). Man sehe übrigens auch \Name{Frobenius} und \Name{Stickelberger}, \emph{Über Addition und Multiplication der elliptischen Functionen,} Crelle's Journal Bd. 88 p. 146 u. f. (1879).}

Die Formel (13) differentiiere man nun für \(\lambda=0\) nach \(u\) und erhält so:
\[\sum_{\mu=0}^{n-1}\varepsilon^{-\mu\alpha}\wp\left(u-\frac{\mu\omega_2}{n}\right)=\frac{y_0\left(X_\alpha\frac{dX_0}{du}-X_0\frac{dX_\alpha}{du}\right)}{z_\alpha X_0^2}.\tag{14}\]
Hier entwickele man rechts und links nach ansteigenden Potenzen von \(u\). Linker Hand treten als Coefficienten gewisse Summen über Teilwerte auf, rechts aber rationale Verbindungen der \(z_\alpha\), \(y_\alpha\) etc. \NFolio{II}{284}Durch Identischsetzen der Absolutglieder, sowie andrerseits der Coefficienten von \(u\) entspringen die beiden folgenden Relationen:
\[\sum_{\mu=1}^{n-1}\varepsilon^{-\mu\alpha}\wp_{0,\mu}=\frac{z_\alpha w_0-3x_\alpha y_0}{6y_0z_\alpha},\quad\sum_{\mu=1}^{n-1}\varepsilon^{-\mu\alpha}\wp_{0,\mu}'=\frac{w_\alpha y_0-w_0y_\alpha}{3z_\alpha y_0},\tag{15}\]
die aber, wie wir wiederholen, nur für die Werte \(\alpha=1,\penalty300  2,\penalty300  \ldots,\penalty300  n-1\) gültig sind. Um entsprechende Formeln für \(\alpha=0\) zu gewinnen, knüpfen wir für die \(\wp\)-Teilwerte an Formel (5) \Go{de-f-II-278}{p. 278}, die wir wieder links und rechts nach Potenzen von \(u\) entwickeln. Der Vergleich der Coefficienten von \(u\) und \(u^3\) rechter und linker Hand ergiebt nach kurzer Rechnung:
\[\sum_{\mu=1}^{n-1}\wp_{0,\mu}=-\frac{w_0}{3y_0}.\tag{16}\]
Da endlich \(\wp_{0,-\mu}'=-\wp_{0,\mu}'\) ist, so ist für die \(\wp'\)-Function einfach:
\[\sum_{\mu=1}^{n-1}\wp_{0,\mu}'=0.\tag{17}\]
Nun führt eine einfache Combination der zuletzt erhaltenen Relationen auf die gesuchten Ausdrücke der Teilwerte von \(\wp\), \(\wp'\) in den \(z_\alpha\), \(y_\alpha\) etc.; wir finden nämlich:
\[\left\{\begin{aligned}&\wp_{0,\mu}=-\frac{w_0}{2ny_0}-\sum_{\alpha=1}^{\frac{n-1}{2}}\frac{\varepsilon^{\mu\alpha}+\varepsilon^{-\mu\alpha}}{2n}\cdot\frac{x_\alpha}{z_\alpha},\\&\wp_{0,\mu}'=\sum_{\alpha=1}^{\frac{n-1}{2}}\frac{\varepsilon^{\mu\alpha}-\varepsilon^{-\mu\alpha}}{3n}\cdot\left(\frac{w_\alpha}{z_\alpha}-\frac{w_0y_\alpha}{y_0z_\alpha}\right).\end{aligned}\right.\FnM\tag{18}\]\FnT{Es schliessen sich diese Relationen denjenigen Formeln an, durch welche Hr. \Name{Kronecker} die Teilwerte der Functionen \(\sin^2\) am \(u\) vermöge der Wurzeln der Jacobi'schen Modular- und Multiplicatorgleichungen ausdrückt; siehe die Berliner Monatsberichte von 1875 p. 498 u. f.}

Entsprechende Darstellungen der Teilwerte \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) mit nicht-verschwindendem \(\lambda\) wird man aus (18) durch Ausübung geeigneter Modulsubstitutionen herstellen. Wie dieselben auf die Modulformen \(z_\alpha\) etc. wirken, wird bald der Hauptgegenstand unserer Untersuchung sein\Fn{Betreffs der sogenannten \Sp{Abel'schen Relationen} zwischen den Teilwerten von \(\wp\), \(\wp'\), welche aus der Formel (13) des Textes abgeleitet werden können, verweisen wir auf die bezügliche Note von Hrn. F. \Name{Engel} in den Berichten der Kgl. Sächs. Gesell. der Wiss. vom Jahre 1884; man sehe auch „Normalcurven“ p. 43 (Note).}.

\NFolio{II}{285}\SecHead{\SecMark{2-5-2-s4}{§ 4. Endgültige Auswahl und Darstellung für den Zusatzfactor ϰ der Xα(u|ω₁, ω₂) im Falle eines geraden n}}{§ 4.}{Endgültige Auswahl und Darstellung für den Zusatzfactor \(\varkappa\) der \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) im Falle eines geraden \(n\).}
Indem wir uns anschicken, die Untersuchungen der letzten Paragraphen auch für \emph{gerade \(n\)} durchzuführen, legen wir mit Hrn. \Name{Hurwitz}\Fn{Math. Ann. Bd. 27 p. 195.} der in (11) \Go{de-f-II-266}{p. 266} noch unbestimmt gelassenen Grösse \(\varkappa\) bei den geraden Ordnungen \(n\) die nachfolgende Bedeutung unter:
\[\varkappa=\sqrt[8]{\overline{\Delta}\cdot\Delta}=\sqrt[4]{\Delta}\cdot\sqrt[8]{\frac{\overline{\Delta}}{\Delta}}.\tag{1}\]
Dass diese Auswahl des \(\varkappa\) eine zweckmässige, in gewissem Sinne sogar die einzig zweckmässige ist, soll weiter unten auseinandergesetzt werden. Zunächst bemerke man, dass die so für \(\varkappa\) gesetzte Modulform \((-3)^{\text{ter}}\) Dimension der \(n^{\text{ten}}\) Stufe adjungiert ist, indem sie bei Anwendung einer modulo \(n\) mit der Identität congruenten Modulsubstitution, allgemein gesagt, eine multiplicative 8\textsuperscript{te} Einheitswurzel annimmt. Welches der Wert dieser Einheitswurzel ist, werden wir vor allen Dingen bestimmen wollen und führen zu dem Zweck für \(\varkappa\) eine solche Darstellung ein, die den Hülfsmitteln unserer früheren Untersuchungen ohne weiteres zugänglich ist, was von \(\sqrt[8]{\overline{\Delta}\cdot\Delta}\) nicht gilt.

Die Formel (2) \Go{de-f-II-274}{p. 274}, welche sowohl für ungerade wie gerade \(n\) gilt, bilde man für \(\mu=1,\penalty300  2,\penalty300  \ldots,\penalty300  n-1\), multipliciere alle \((n-1)\) Gleichungen mit einander und ziehe die rechts auftretenden Producte wieder nach demselben Principe wie oben (\Go{de-f-II-274}{p. 274}) zusammen. Es folgt\Fn{Bei den Teilwerten müssen wir hier überall ausdrücklich den Teilungsgrad mit in die Bezeichnung aufnehmen.}:
\[\prod_{\mu=1}^{n-1}\sigma_{0,\frac{\mu}{n}}=\sigma_{0,\frac{1}{2}}\cdot\prod_{\mu=1}^{\frac{n-2}{2}}\sigma_{0,\frac{\mu}{n}}^2=-\sqrt[12]{\frac{\overline{\Delta}}{\Delta^n}},\tag{2}\]
wobei der numerische Factor wieder vermöge der Kreisteilungsgleichung bestimmt wurde. Aus (2) ergiebt sich weiter:
\[\sqrt[4]{\overline{\Delta}\cdot\Delta}=-\sqrt[4]{\Delta^n}\cdot\left(\sqrt[4]{\Delta}\cdot\sigma_{0,\frac{1}{2}}^3\right)\cdot\prod_{\mu=1}^{\frac{n-2}{2}}\sigma_{0,\frac{\mu}{n}}^6,\tag{3}\]
und hier ist der rechts in Klammern gesetzte Ausdruck von einem numerischen Factor abgesehen mit dem reciproken Werte von \(\sqrt[4]{\lambda(\lambda-1)}\) identisch\Fn{Man vergl. die Formeln \Go{de-f-II-29}{p. 29} u. f.}. Indem wir diesen reciproken Wert in (3) einsetzen, \NFolio{II}{286}rechts und links die Quadratwurzel ziehen und den numerischen Factor alsdann durch Annäherung an \(\omega=i\infty\) bestimmen, entspringt als gewünschte Darstellung von \(\varkappa\):
\[\varkappa=\sqrt[8]{\overline{\Delta}\cdot\Delta}=(-1)^{\frac{n-2}{2}}\sqrt{2}\cdot\frac{(\sqrt[4]{\Delta})^{\frac{n}{2}}}{\sqrt[8]{\lambda(\lambda-1)}}\cdot\prod_{\mu=1}^{\frac{n-2}{2}}\sigma_{0,\frac{\mu}{n}}^3.\tag{4}\]

Um eine nunmehr auszuübende Substitution der homogenen Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe als solche gleich kenntlich zu machen, schreiben wir ihre Coefficienten in der Gestalt:
\[\alpha=an+1,\quad\beta=bn,\quad\gamma=cn,\quad\delta=dn+1.\tag{5}\]
Die Veränderungen, welche alsdann die einzelnen Bestandteile der rechten Seite von (4) erleiden, wird man nach Formel (16) in I \Go{de-f-I-627}{p. 627} bez. (11) I \Go{de-f-I-674}{p. 674}, sowie endlich nach (2) \Go{de-f-II-24}{p. 24} berechnen. Wir finden die nachfolgenden Resultate:
\[\left\{\begin{aligned}\sqrt[4]{\Delta'}&=i^{n(b+c+d)}\sqrt[4]{\Delta},\\\sqrt[8]{\lambda'(\lambda'-1)}&=e^{-\frac{n\pi i}{8}(d^2n+2d+(2b+c)(nd+1))}\sqrt[8]{\lambda(\lambda-1)},\\\prod_{\mu=1}^{\frac{n-2}{2}}\sigma_{0,\frac{\mu}{n}}'^3&=(-1)^{\frac{n(n-2)}{8}(cd+c+d)}e^{-\frac{c\pi i}{4}\cdot\frac{(n-1)(n-2)}{2}}\prod_{\mu=1}^{\frac{n-2}{2}}\sigma_{0,\frac{\mu}{n}}^3.\end{aligned}\right.\tag{6}\]

Fasst man diese Formeln nach Massgabe der rechten Seite der Gleichung (4) zusammen, so ist es für die auszuführende Zwischenrechnung zweckmässig, zu unterscheiden, ob \(n\) durch 4 teilbar ist oder durch 4 geteilt den Rest 2 lässt. Im Schlussresultat ziehen wir beide Fälle gleich wieder in eins zusammen und finden so als Veränderung von \(\sqrt[8]{\overline{\Delta}\cdot\Delta}\) bei Ausübung der durch (5) gegebenen Substitution:
\[\sqrt[8]{\overline{\Delta}'\cdot\Delta'}=(-1)^{\frac{n}{2}\left\{(b+c)(d+1)+\frac{d(d-1)}{2}\right\}}\cdot e^{\frac{\pi i}{4}(nb+nc-ncd-c)}\sqrt[8]{\overline{\Delta}\cdot\Delta}.\tag{7}\]

Im Gegensatz zu den bei ungeraden \(n\) gefundenen Verhältnissen ist sonach hier der Zusatzfactor \(\varkappa\) keineswegs absolut zur \(n^{\text{ten}}\) Stufe gehörig, sondern vielmehr zur Stufe \(8n\), wie man leicht bemerkt. Deshalb sind auch Darstellungen des jetzigen \(\varkappa\) durch \(n^{\text{te}}\) \(\wp\)- oder \(\wp'\)-Teilwerte, die etwa den Formeln (9) und (10) \Go{de-f-II-276}{p. 276} analog gebildet wären, nicht möglich. Man möchte zwar versuchen, vermöge der aus (8) \Go{de-f-II-276}{p. 276} zu gewinnenden Gleichung:
\[\wp_{0,\mu}'^2(\wp_{0,2\mu}-\wp_{0,\mu})=-\frac{\sigma_{0,3\mu}}{\sigma_{0,\mu}^9}\tag{8}\]
für alle durch 3 nicht teilbaren Zahlen \(n\) die Formel:
\NFolio{II}{287}\[\prod_{\mu=1}^{\frac{n-2}{2}}\wp_{0,\mu}'^2(\wp_{0,2\mu}-\wp_{0,\mu})=\pm\prod_{\mu=1}^{\frac{n-2}{2}}\frac{1}{\sigma_{0,\mu}^8}\tag{9}\]
zu benutzen; inzwischen kommen wir doch von hier aus vermöge (4) nur zu \(\sqrt[3]{\overline{\Delta}\cdot\Delta}\), nicht aber zu \(\sqrt[8]{\overline{\Delta}\cdot\Delta}\).

\SecHead{\SecMark{2-5-2-s5}{§ 5. Darstellungen der normierten Xα(u|ω₁, ω₂) und Bestimmung ihrer Stufe im Falle eines geraden n}}{§ 5.}{Darstellungen der normierten \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) und Bestimmung ihrer Stufe im Falle eines geraden \(n\).}
Durch die geschehene Auswahl des \(\varkappa\) sind die \(X_\alpha\) in den Fällen \emph{gerader} Zahlen \(n\) zu \emph{homogenen Functionen \((-2)^{\text{ter}}\) Dimension} der drei Argumente \(u\), \(\omega_1\), \(\omega_2\) geworden. Als ausführliche Darstellungen für dieselben haben wir erstlich die beiden folgenden:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=e^{-\frac{\pi i\alpha}{2n}+\frac{3\pi i}{4}}\cdot\sqrt[8]{\overline{\Delta}\cdot\Delta}\cdot e^{-G_1u^2}\cdot\sigma_{\frac{\alpha}{n}+\frac{1}{2},\frac{1}{2}}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right),\tag{1}\]
\[X_\alpha(u\,|\,\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot e^{\frac{n\eta_2}{2\omega_2}u^2}\cdot z^{-\alpha}r^{\frac{\alpha^2}{2n}}\cdot\vartheta_3\left(\frac{nu-\alpha\omega_1}{\omega_2}\pi, r^n\right),\tag{2}\]
woran sich die Reihenentwicklung schliessen möge:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot e^{\frac{n\eta_2}{2\omega_2}u^2}\cdot\sum_{m=-\infty}^{\infty}r^{\frac{(mn-\alpha)^2}{2n}}z^{mn-\alpha}.\tag{3}\]
Eine Darstellung der \(X_\alpha\) durch die \(\wp\)-Function, wie wir sie für die ungeraden \(n\) in (6) \Go{de-f-II-278}{p. 278} leisteten, lässt sich auch jetzt ohne Mühe durchführen. Wir finden erstlich für \(X_0(u)\), wie man leicht bestätigt:
\[\frac{X_0(u)}{\sigma^n(u)}=z_0\cdot\prod_{\mu=0}^{\frac{n-2}{2}}\left(\wp(u)-\wp_{\frac{1}{2},\frac{2\mu+1}{2n}}\right),\tag{4}\]
und sodann durch Anwendung von Formel (IV) \Go{de-f-II-264}{p. 264} allgemein:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=z_0\sigma_{\frac{\alpha}{n},0}^n(u)\prod_{\mu=0}^{\frac{n-2}{2}}\left(\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{\frac{1}{2},\frac{2\mu+1}{2n}}\right).\tag{5}\]
Durch Benutzung der ersten Formel (7) \Go{de-f-II-276}{p. 276} gelangt man von hier aus wieder zum ursprünglichen \(\sigma\)-Product (1) \Go{de-f-II-257}{p. 257} für die Function \(X_\alpha\) zurück. Doch unterlassen wir diese und sonstige Umsetzungen der \(X_\alpha\) und knüpfen unsere weitere Besprechung an die bislang gewonnenen Formeln.

Um die Stufe der Functionen \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) zu bestimmen, müssen wir gegenwärtig eine etwas ausführlichere Betrachtung anstellen \NFolio{II}{288}und benennen, um Collisionen der Bezeichnungen zu meiden, für den Augenblick den Index der Functionen \(X\) durch \(\lambda\). Indem wir dann noch die Abkürzung \(\lambda'=\lambda+\frac{n}{2}\) benutzen, haben wir als Verschwindungspunkte von \(X_\lambda(u)\) im Periodenparallelogramm die nachfolgenden anzumerken:
\[\frac{\lambda'\omega_1}{n}+\frac{2\mu+1}{2n}\cdot\omega_2,\quad\mu=0, 1, \cdots, n-1.\tag{6}\]
Soll jetzt \(X_\lambda(u | \alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=X_\lambda(u)\) sein, so schliessen wir gerade wie vorhin bei den ungeraden \(n\) (\Go{de-f-II-280}{p. 280}), dass das System der Punkte:
\[\left(\frac{\alpha\lambda'}{n}+\frac{\gamma(2\mu+1)}{2n}\right)\omega_1+\left(\frac{\beta\lambda+\delta\mu}{n}+\frac{\beta n+\delta}{2n}\right)\omega_2,\tag{7}\]
von ganzzahligen Verbindungen der Perioden abgesehen, wieder auf das Punktsystem (6) zurückkommen muss. Indem also insbesondere
\[\frac{(\alpha-1)\lambda'}{n}+\frac{\gamma(2\mu+1)}{2n}\]
für beliebige ganzzahlige \(\lambda'\), \(\mu\) eine ganze Zahl vorstellen muss, haben wir als notwendige Bedingungen \(\alpha\equiv 1\Mod{n}\) und \(\gamma\equiv 0\Mod{2n}\). Eine weitere unmittelbare Folgerung ist \(\delta\equiv 1\Mod{n}\), und es folgt endlich \(\beta\equiv 0\Mod{2n}\) vermöge der schon wiederholt genannten Thatsache, dass diejenigen Modulsubstitutionen, welche zugleich alle \(X_\alpha\) in sich transformieren, eine ausgezeichnete Untergruppe bilden. Um diese ausgezeichnete Untergruppe aber soll es sich hier allererst handeln.

Indem die gefundenen Bedingungen:
\[\alpha\equiv\delta\equiv 1\Mod{n},\quad\beta\equiv\gamma\equiv 0\Mod{2n}\tag{8}\]
augenscheinlich dafür hinreichend sind, dass das Punktsystem (7) mit dem in (6) gegebenen identisch ausfällt, wird bei einer hierher gehörigen Modulsubstitution das Product auf der rechten Seite von (5) absolut unverändert bleiben. Ein Gleiches beweist man für den Bestandteil \(\sigma_{\alpha,0}^n(u)\) sofort vermöge (2) \Go{de-f-II-24}{p. 24}, so dass die Wirkung der in Rede stehenden Modulsubstitution auf \(X_\alpha\) dieselbe ist, wie auf:
\[z_0(\omega_1, \omega_2)=\frac{-1+i}{\sqrt{2}}\cdot\sqrt[8]{\overline{\Delta}\cdot\Delta}\cdot\sigma_{\frac{1}{2},\frac{1}{2}}\left(\omega_1, \frac{\omega_2}{n}\right).\tag{9}\]

Um aber die Veränderung der Grösse \(z_0\) zu bestimmen, benutzen wir die schon in (5) \Go{de-f-II-286}{p. 286} eingeführte Schreibweise unserer Modulsubstitution und setzen des genaueren:
\[\beta=nb=2nb_0,\quad\gamma=nc=2nc_0;\tag{10}\] \NFolio{II}{289}die hier gebrauchten Zahlen \(a\), \(b_0\), \(c_0\), \(d\) genügen alsdann der Bedingung
\[n\cdot ad+a+d=4b_0c_0,\quad a+d\equiv 0, \Mod{2}.\text{\Sic{k371}}\tag{11}\]
Den \(\sigma\)-Factor auf der rechten Seite von (9) bezeichnen wir, als zu den transformierten Perioden gehörig, durch \(\overline{\sigma}_{\frac{1}{2},\frac{1}{2}}\) und finden aus (2) \Go{de-f-II-24}{p. 24} als Wirkung der auszuübenden Substitution:
\[\overline{\sigma}_{\frac{1}{2},\frac{1}{2}}'=(-1)^{c_0+c_0d\cdot\frac{n}{2}+ad\cdot\left(\frac{n}{2}\right)^2+\frac{d-a}{2}\cdot\frac{n}{2}}\cdot i^{-c_0}\overline{\sigma}_{\frac{1}{2},\frac{1}{2}}.\tag{12}\]
Indem wir nun auch noch die Formel (7) \Go{de-f-II-286}{p. 286} heranziehen, kommt als Veränderung von \(z_0\) nach leichter Zwischenrechnung:
\[z_0'=(-1)^{\frac{n}{2}\left(b_0+c_0-\frac{a(a+1)}{2}\right)}z_0.\tag{13}\]
Hieraus liest man die Schlussresultate ab, und zwar erstlich:

\emph{Ist \(n\) durch \(4\) teilbar, so sind die \(X_\alpha\), als Functionen der Perioden betrachtet, Moduln der \(2n^{\text{ten}}\) Stufe, indem sie insgesamt erst bei der durch (8) charakterisierten Untergruppe unverändert bleiben, welche sich sofort als eine Congruenzgruppe \(2n^{\text{ter}}\) Stufe des Index \(n\varphi(2n)\psi(2n)\) erweist.}

Ist dagegen \(n\) das Doppelte einer ungeraden Zahl, so folgt aus (11) leicht \(a\equiv d\Mod{4}\). Bedeutet also jetzt \(k\) eine beliebige ganze Zahl, so haben wir ausser (8) als Bedingung für völlig unveränderte \(X_\alpha\):
\[a\equiv d\equiv k\Mod{4},\quad b_0+c_0\equiv\frac{k(k+1)}{2}\Mod{2},\tag{14}\]
die man noch in die andere Gestalt überführen wolle:
\[\alpha\equiv\delta\equiv 1+kn,\quad\beta+\gamma\equiv nk(k+1)\Mod{4n}.\tag{15}\]
Daher das weitere Ergebnis:

\emph{Lässt \(n\), durch \(4\) geteilt, den Rest \(2\), so sind die \(X_\alpha\) als Functionen der Perioden nur erst Moduln der Stufe \(4n\) und gehören als solche insgesamt zu einer ausgezeichneten Untergruppe des Index}
\[\frac{n}{2}\varphi(4n)\psi(4n).\]
In der That zählt man sofort acht modulo \(4n\) incongruente Substitutionen ab, welche die Bedingungen (8) und (15) erfüllen.

\SecHead{\SecMark{2-5-2-s6}{§ 6. Einführung der Modulformen zα, yα etc. 2nter bez. 4nter Stufe bei geraden Werten von n}}{§ 6.}{Einführung der Modulformen \(z_\alpha\), \(y_\alpha\) etc. \(2n^{\text{ter}}\) bez. \(4n^{\text{ter}}\) Stufe bei geraden Werten von \(n\).}
Die Nullwerte der \(X_\alpha\), sowie dann weiter die Nullwerte der Ableitungen von \(X_\alpha\) nach \(u\) liefern jene Modulformen \((-2)^{\text{ter}}\), \((-3)^{\text{ter}}\) u. s. w. Dimension, die wir mit \(z_\alpha\), \(y_\alpha\) etc. bezeichneten, und deren \NFolio{II}{290}Stufenzahl natürlich selbst wieder \(2n\) bez. \(4n\) ist, je nachdem \(n\) durch 4 teilbar oder \(\equiv 2\Mod{4}\) ist. Zu bemerken dürfte etwa nur dieses sein, dass die \emph{Quotienten} der \(z_\alpha\), sowie auch die der \(y_\alpha\) etc., als Modulfunctionen jedenfalls immer schon zu der durch (8) \Go{de-f-II-288}{p. 288} charakterisierten Congruenzgruppe \(2n^{\text{ter}}\) Stufe gehören; es ist dies eine Folge des im vorigen Paragraphen hervorgetretenen Umstandes, dass die \(z_\alpha\) bei Anwendung einer Substitution dieser Untergruppe alle zugleich entweder das Zeichen wechseln oder unverändert bleiben.

\emph{Die Anzahl der verschiedenen Moduln \(z_\alpha\) ist \(\frac{n+2}{2}\), und wir können als solche \(z_0\), \(z_1\), \(z_2\), \(\ldots z_{\frac{n}{2}}\) wählen; demgegenüber haben wir \(\frac{n-2}{2}\) wesentlich verschiedene Moduln \(y_\alpha\), nämlich etwa \(y_1\), \(y_2\), \(\ldots\), \(y_{\frac{n-2}{2}}\)} (cf. (15) \Go{de-f-II-267}{p. 267}). \emph{Bei den \(x_\alpha\), \(w_\alpha\) etc. finden wir in dieser Hinsicht immer wieder dieselben Verhältnisse wie bei den \(z_\alpha\) und \(y_\alpha\).}

Vornehmlich aber soll es hier gelten, die analytischen Darstellungen zusammenzustellen, welche für unsere Modulformen aus den Gleichungen des vorigen Paragraphen hervorgehen. Wir haben da zuvörderst für die \(\frac{n+2}{2}\) Modulformen \(z_\alpha(\omega_1, \omega_2)\) die beiden Ausdrücke durch die \(\sigma\)- und \(\vartheta_3\)-Function:
\[z_\alpha(\omega_1, \omega_2)=e^{-\frac{\pi i\alpha}{2n}+\frac{3\pi i}{4}}\cdot\sqrt[8]{\overline{\Delta}\cdot\Delta}\cdot\sigma_{\frac{\alpha}{n}+\frac{1}{2},\frac{1}{2}}\left(\omega_1, \frac{\omega_2}{n}\right),\tag{1}\]
\[z_\alpha(\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot r^{\frac{\alpha^2}{2n}}\vartheta_3(\alpha\omega\pi, r^n).\tag{2}\]
Des weiteren aber ergiebt sich aus (3) \Go{de-f-II-287}{p. 287} für die \(z_\alpha\) die Reihenentwicklung:
\[z_\alpha(\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot\sum_{m=-\infty}^{\infty}r^{\frac{(mn-\alpha)^2}{2n}}.\tag{3}\]
Als Reihendarstellungen der Grössen \(y_\alpha\) schliessen sich an:
\[y_\alpha(\omega_1, \omega_2)=i\sqrt{n}\cdot\left(\sqrt{\frac{2\pi}{\omega_2}}\sqrt[24]{\Delta}\right)^3\cdot\sum_{m=-\infty}^{\infty}(mn-\alpha)r^{\frac{(mn-\alpha)^2}{2n}},\tag{4}\]
während die für \(x_\alpha\) etc. wieder ein wenig umständlicher ausfallen würden.

Als eine einzelne Beziehung der eingeführten Modulformen \(z_\alpha\) zu den Teilwerten der \(\sigma\)- und \(\wp\)-Function ziehen wir aus (5) \Go{de-f-II-287}{p. 287} für \(\alpha>0\) die folgende:
\[\frac{z_\alpha}{z_0}=\sigma_{\frac{\alpha}{n},0}^n\cdot\prod_{\mu=0}^{\frac{n-2}{2}}\left(\wp_{\frac{\alpha}{n},0}-\wp_{\frac{1}{2},\frac{2\mu+1}{2n}}\right).\tag{5}\] \NFolio{II}{291}Inzwischen sind für die geraden \(n\) weitergehende Untersuchungen über diesen Gegenstand (wie solche uns oben in \Go{de-2-5-2-s3}{§ 3} \Go{de-f-II-281}{p. 281} u. f. für die ungeraden \(n\) beschäftigten) zur Zeit noch nicht ausgeführt. Auch hat es den Anschein, als ob die hier vorliegenden Verhältnisse nicht zu so einfachen Resultaten führen möchten wie in den Fällen ungerader \(n\). Wir lassen demnach den in Rede stehenden Gegenstand ausser Acht und wenden uns zu neuen wichtigen Entwicklungen über die \(X_\alpha\).

\SecHead{\SecMark{2-5-2-s7}{§ 7. Transformation der Xα durch Modulsubstitutionen, insbesondere durch S und T, im Falle eines ungeraden n}}{§ 7.}{Transformation der \(X_\alpha\) durch Modulsubstitutionen, insbesondere durch \(S\) und \(T\), im Falle eines ungeraden \(n\).}
Die bisherigen analytischen Entwicklungen gaben uns die Mittel zu entscheiden, bei welchen Modulsubstitutionen die \(X_\alpha\) unverändert bleiben. Daran reiht sich jetzt die principielle Fragestellung, wie sich die \(X_\alpha\) bei Ausübung der übrigen Modulsubstitutionen verhalten mögen, und die Beantwortung dieser Frage ist es, welche von den weittragendsten Folgen für den Fortgang unserer Untersuchungen begleitet ist. Wenden wir eine beliebige homogene Modulsubstitution an und nennen das für die transformierten Perioden gebildete \(X_\alpha\) kurz \(X_\alpha'\), so ist offenbar auch \(X_\alpha':\sigma^n(u)\) eine doppeltperiodische Function \(n^{\text{ten}}\) Grades, und daher ist \(X_\alpha'\) nach dem Hermite'schen Satze eine lineare homogene Function der ursprünglichen \(X\):
\[X_\alpha'=\sum_{\beta=0}^{n-1}c_{\alpha\beta}X_\beta\tag{1}\]
mit von \(u\) unabhängigen Coefficienten \(c_{\alpha\beta}\). Also der fundamentale Satz: \emph{Gleichgültig ob \(n\) gerade oder ungerade sein mag, erfährt das System der \(n\) Grössen \(X_\alpha\) bei Ausübung einer beliebigen homogenen Modulsubstitution selbst eine homogene lineare Substitution.} Eben hierin ist der schon wiederholt benutzte Umstand begründet, dass diejenigen Modulsubstitutionen, welche alle \(X_\alpha\) zugleich unverändert lassen, eine ausgezeichnete Untergruppe bilden. Mit Rücksicht auf die vorhin erhaltenen Resultate aber ziehen wir hier sogleich den weiteren Schluss: \emph{Bei Ausübung von Modulsubstitutionen werden die \(n\) Functionen \(X_\alpha\) selbst eine Gruppe linearer homogener Substitutionen bilden, welche auf die homogene Modulgruppe isomorph bezogen ist; diese Beziehung ist von unendlich hoher Meroedrie, denn die \(X_\alpha\)-Gruppe ist, wie wir gesehen haben, eine endliche Gruppe, nämlich eine \(G_{n\varphi(n)\psi(n)}\) bez. \(G_{n\varphi(2n)\psi(2n)}\) oder \(G_{\frac{n}{2}\varphi(4n)\psi(4n)}\), je nachdem \(n\) ungerade oder durch \(4\) teilbar oder endlich das Doppelte einer ungeraden Zahl ist.} Zur näheren Erforschung dieser \(X_\alpha\)-Gruppen werden wir festzustellen haben, welches das Verhalten der \(X_\alpha\) bei Ausübung \NFolio{II}{292}der homogenen Substitutionen \(S\) und \(T\) ist; wir leisten diese Aufgabe vorab für ungerade \(n\).

Die Substitution \(S\) hatte die Gestalt \(\omega_1'=\omega_1+\omega_2\), \(\omega_2'=\omega_2\). Bei ihrer Anwendung wird das System der Nullpunkte von \(X_\alpha\) in sich transformiert (cf. (11) \Go{de-f-II-280}{p. 280}), so dass \(X_\alpha':X_\alpha\) von \(u\) unabhängig ist. Für die Wirkung von \(S\) auf \(X_\alpha\) haben wir damit den Ansatz: \(X_\alpha'=c_\alpha X_\alpha\), und es kann \(c_\alpha\) nur eine \(n^{\text{te}}\) Einheitswurzel sein, da \(S^n\equiv 1\Mod{n}\) ist. Dieses bestätigt auch eine kurze, bei \(\omega=i\infty\) durchzuführende Näherungsrechnung; setzen wir \(u=0\), so ist \(z_\alpha'=c_\alpha z_\alpha\), und nun wird \(z_\alpha\) an bezeichneter Stelle in erster Annäherung mit \(\omega_2^{\frac{3n-1}{2}}r^{-\frac{\alpha(n-\alpha)}{2}}\)\Sic{k227} proportional, wie man aus (3) \Go{de-f-II-281}{p. 281} abliest. \emph{Bei Ausübung von \(S\) zeigen die \(X_\alpha\) sonach das durch}
\[X_\alpha'=\varepsilon^{-\frac{\alpha(n-\alpha)}{2}}X_\alpha\tag{2}\]
\emph{angegebene Verhalten.} Die Ableitung der Formel (2) bezieht sich freilich nur erst auf die Fälle \(\alpha>0\). Es bleibt aber (2) auch für \(\alpha=0\) unverändert in Kraft, wie man etwa aus der Darstellung (5) \Go{de-f-II-278}{p. 278} für \(X_0\) ersehen mag.

Weit länger wird uns die Erledigung der Substitution \(T\) beschäftigen, und wir werden hierbei zuvörderst von den Formeln (I) bis (IV) \Go{de-f-II-264}{p. 264} einen ausgiebigen Gebrauch zu machen haben. In der Formel:
\[X_0(u | -\omega_2, \omega_1)=\sum_{\beta=0}^{n-1}c_\beta X_\beta(u\,|\,\omega_1, \omega_2)\]
setzen wir zunächst \(\left(u+\frac{\omega_1}{n}\right)\) an Stelle von \(u\) und finden nach (III) und (I)
\[X_0(u | -\omega_2, \omega_1)=\sum_{\beta=0}^{n-1}c_\beta X_{\beta-1}=\sum_{\beta=0}^{n-1}c_{\beta+1}X_\beta(u\,|\,\omega_1, \omega_2),\]
wobei übrigens für die linke Seite die speciellere Formel (13) \Go{de-f-II-264}{p. 264} zur Verwendung gekommen ist. Der Vergleich der beiden letzten Gleichungen liefert \(c_0=c_1=\cdots=c_{n-1}\), und also wollen wir den gemeinsamen Wert dieser Coefficienten durch \(c\) bezeichnen. Übt man dann weiter in
\[X_0(u | -\omega_2, \omega_1)=c\sum_{\beta=0}^{n-1}X_\beta(u\,|\,\omega_1, \omega_2)\]
die Substitution \(u+\frac{\alpha\omega_2}{n}\) für \(u\) aus, so kommt unter Gebrauch von \NFolio{II}{293}(IV) und (13) \Go{de-f-II-264}{p. 264} als \emph{Ansatz für die Wirkung der Substitution \(T\) auf \(X_\alpha\):}
\[X_\alpha'(u)=c\sum_{\beta=0}^{n-1}\varepsilon^{-\alpha\beta}X_\beta(u).\tag{3}\]

Die Grösse \(c\), welche wir nunmehr zu bestimmen haben, ist unabhängig von \(u\); sie ist aber auch, wie wir sogleich zum voraus bemerken, \emph{unabhängig von \(\omega\) und also numerisch}, und hierin hat man den wichtigen Erfolg zu sehen, welcher sich mit den\Sic{k228} in (1) \Go{de-f-II-274}{p. 274} getroffenen Auswahl des Factors \(\varkappa\) verbindet. Um diese Thatsache zu erhärten und zugleich den numerischen Wert von \(c\) in Erfahrung zu bringen, entwickeln wir die Formel (3) für \(\alpha=0\) rechts und links nach Potenzen von \(u\), setzen die beiden Coefficienten von \(u\) selbst identisch und berechnen daraus für \(c\) den Wert:
\[c=\frac{y_0(-\omega_2, \omega_1)}{\sum_{\alpha=0}^{n-1}y_\alpha(\omega_1, \omega_2)}.\tag{4}\]

Für den hier auftretenden Nenner finden wir nach (4) \Go{de-f-II-281}{p. 281}
\[\begin{aligned}&\sum_{\alpha=0}^{n-1}y_\alpha(\omega_1, \omega_2)=\\&=\frac{\sqrt{2n}}{\frac{\omega_2}{\pi}\sqrt{\frac{\omega_2}{\pi}}\sqrt[8]{\Delta^n}}\sum_{m=-\infty}^{\infty}\sum_{\alpha=0}^{n-1}(-1)^{m+\alpha}((2m+1)n-2\alpha)r^{\frac{((2m+1)n-2\alpha)^2}{8n}},\end{aligned}\]
\[\sum_{\alpha=0}^{n-1}y_\alpha(\omega_1, \omega_2)=\frac{(-1)^{\frac{n-1}{2}}\sqrt{2n}}{\frac{\omega_2}{\pi}\sqrt{\frac{\omega_2}{\pi}}\sqrt[8]{\Delta^n}}\sum_{m=-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8n}}.\tag{5}\]
Vor der weiteren Entwicklung der rechten Seite von (4) müssen wir jetzt eine eigenartige Reihendarstellung für \(\sqrt[8]{\Delta}\) namhaft machen, welche auch späterhin noch häufig zur Verwendung kommen wird. Differentiiert man die erste Formel (4) in I \Go{de-f-I-161}{p. 161} nach \(u\) und setzt hernach \(u=0\), so kommt die in Aussicht genommene Entwicklung:
\[\frac{\omega_2}{\pi}\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}(\omega_1, \omega_2)=\vartheta_1'(0, r)=\sum_{m=-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}.\tag{6}\]
Hierbei ist unter \(\vartheta_1'\left(\frac{\pi u}{\omega_2}, r\right)\) die Ableitung der \(\vartheta_1\)-Function nach \(u\) zu verstehen, und übrigens wurde die Reihenentwicklung I \Go{de-f-I-160}{p. 160} (2) \NFolio{II}{294}für diese Function herangezogen. Für \(y_0\) folgt jetzt aus (4) \Go{de-f-II-281}{p. 281} mit Hülfe von (6) die Darstellung:
\[y_0(\omega_1, \omega_2)=\frac{n\sqrt{n}}{(\sqrt[4]{\Delta})^{\frac{n-1}{2}}}\cdot\frac{\sum_{-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2n}{8}}}{\sum_{-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}},\tag{7}\]
während sich Formel (5) in die nachfolgende Gestalt umsetzt:
\[\sum_{\alpha=0}^{n-1}y_\alpha(\omega_1, \omega_2)=\frac{(-1)^{\frac{n-1}{2}}\sqrt{n}}{(\sqrt[4]{\Delta})^{\frac{n-1}{2}}}\cdot\frac{\sum_{-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8n}}}{\sum_{-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}}.\tag{8}\]
Die Summation bezieht sich hier überall auf \(m\), welches alle positiven und negativen ganzen Zahlen zu durchlaufen hat.

Um nunmehr die rechte Seite der Formel (4) zu bilden, wird man (7) durch \(T\) transformieren und sodann durch (8) dividieren. Das Verhalten von \(\sqrt[4]{\Delta}\) gegenüber \(T\) ist in I \Go{de-f-I-624}{p. 624} (4) aufgezeichnet; die Grösse \(r\) wird aber in \(e^{-\frac{2i\pi}{\omega}}\) übergehen, welch' letztere wir \(s\) nennen mögen. Es ergiebt sich dann für \(c\) die Darstellung:
\[\frac{c}{i^{\frac{n-1}{2}}\cdot n}=\frac{\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}}{\sum(-1)^m(2m+1)s^{\frac{(2m+1)^2}{8}}}\cdot\frac{\sum(-1)^m(2m+1)s^{\frac{(2m+1)^2n}{8}}}{\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8n}}}.\tag{9}\]

Vermöge der nun beendeten Zwischenentwicklung haben wir \(c\) in eine durchaus eindeutige, der näheren Betrachtung leicht zugängliche Gestalt (9) setzen können. Man benenne jetzt den ersten auf der rechten Seite von (9) auftretenden Reihenquotienten abgekürzt durch \(Q(\omega)\). Es ist alsdann \(Q(\omega)\) eben durch Formel (9) als eine in der positiven Halbebene allenthalben eindeutige Function ihres Argumentes erklärt, deren Bedeutung wir sofort explicite angeben werden. Vorab bemerke man gleich, dass \(Q(i)\) notwendig gleich 1 ist, da für \(\omega=i\) die beiden Grössen \(r\) und \(s\) identisch werden, während doch andererseits die Reihen im Zähler und Nenner von \(Q\) im Innern der Halbebene allenthalben gegen einen endlichen von Null verschiedenen Wert convergieren (cf. Formel (6)). Aus der eben citierten Formel ergiebt sich nun aber weiter:
\NFolio{II}{295}\[\frac{\omega_1}{\pi}\sqrt{\frac{\omega_1}{2\pi}}\sqrt[8]{\Delta}(-\omega_2, \omega_1)=\sum_{m=-\infty}^{\infty}(-1)^m(2m+1)s^{\frac{(2m+1)^2}{8}},\tag{10}\]
und also hat die achte Potenz von \(Q\) in einfachster Weise die Bedeutung \(\omega^{-12}\); für \(Q(\omega)\) selbst ergiebt sich daraus:
\[Q(\omega)=\frac{-1+i}{\sqrt{2}}\cdot\frac{1}{\omega\sqrt{\omega}}\tag{11}\]
mit dem Zusatz, dass die „innerhalb der positiven Halbebene“ eindeutige Grösse \(\sqrt{\omega}\) offenbar dadurch des näheren zu erklären ist, dass sie für \(\omega=i\) den Wert \(\frac{1+i}{\sqrt{2}}\) annehmen soll; solchergestalt genügen wir in der That der vorhin schon festgestellten Gleichung \(Q(i)=1\). Der zweite Factor auf der rechten Seite von (9) ist jetzt, wie man sofort überblickt, mit dem reciproken Werte von:
\[Q\left(\frac{\omega}{n}\right)=\frac{-1+i}{\sqrt{2}}\cdot\frac{n\sqrt{n}}{\omega\sqrt{\omega}}\tag{12}\]
identisch, \emph{wo wir den Zahlwert der Wurzel \(\sqrt{n}\) \Sp{positiv} zu nehmen haben,} falls wir die soeben über \(\sqrt{\omega}\) getroffene Bestimmung auch in (12) aufrecht erhalten wollen. \emph{Nun ergiebt sich aus \((9)\), \((11)\) und \((12)\) sofort:}
\[c=n\cdot i^{\frac{n-1}{2}}\cdot\frac{Q(\omega)}{Q\left(\frac{\omega}{n}\right)}=\frac{i^{\frac{n-1}{2}}}{\sqrt{n}},\tag{13}\]
\emph{womit der Zahlwert von \(c\) bestimmt ist und zugleich unsere obige Behauptung, dass \(c\) von \(\omega\) unabhängig sei, ihre Bestätigung gefunden hat.}

Den Wert der Constanten \(c\) hätten wir auch noch in anderer Weise in Erfahrung bringen können. Man setze z. B. die rechte Seite von (9) mit Hülfe von (6) und (10) in die Gestalt:
\[c=\frac{i^{\frac{n-1}{2}}}{\sqrt{n}}\cdot\frac{\sqrt[8]{\Delta}(\omega_1, \omega_2)}{\sqrt[8]{\Delta}(-\omega_2, \omega_1)}\cdot\frac{\sqrt[8]{\Delta}\left(-\omega_2, \frac{\omega_1}{n}\right)}{\sqrt{\Delta}\left(\frac{\omega_1}{n}, \omega_2\right)}.\text{\Sic{k229}}\tag{14}\]
Um hier die achte Wurzel der Discriminante zu einer eindeutigen Function von \(\omega_1\), \(\omega_2\) zu machen, würden für die \(\omega_1\), \(\omega_2\) diejenigen Einschränkungen vorzuschreiben sein, welche wir oben (\Go{de-f-II-68}{p. 68}) ausführlich besprachen. Dabei würden, wie man sich leicht überzeugt, diese Vorschriften zur Folge haben, dass in (14) die Quadratwurzel \(\sqrt{n}\) positiv zu nehmen ist. Gegenüber der Operation \(T\) nimmt dann \(\sqrt[8]{\Delta}\) \NFolio{II}{296}eine eindeutig bestimmte 8\textsuperscript{te} Einheitswurzel an\Fn{Es ist dies diejenige 8\textsuperscript{te} Einheitswurzel, welche in der Theorie der linearen Transformation der \(\vartheta\)-Functionen eine fundamentale Rolle spielt.}; aber wir brauchen zur Bestimmung von \(c\) nur diese Thatsache, nicht die Einheitswurzel selbst zu kennen; denn, wie man sieht, fällt sie aus (14) von selbst heraus, und wir kommen zum Werte (13) zurück.

Geht man andererseits von der Voraussetzung aus, dass \(c\) von \(\omega\) unabhängig ist, so kann man vom Ansatz (3) aus auch folgendermassen verfahren. Durch Wiederholung der Transformation (3) erhält man für \(X_0\) ersichtlich:
\[X_0(u | -\omega_1, -\omega_2)=nc^2X_0(u\,|\,\omega_1, \omega_2).\]
Bei der Dimension der \(X_\alpha\) in ihren drei Argumenten, sowie andererseits unter Gebrauch von (II) \Go{de-f-II-264}{p. 264} folgt weiter:
\[\begin{aligned} X_0(u | -\omega_1, -\omega_2)&=(-1)^{\frac{3n-1}{2}}X_0(-u\,|\,\omega_1, \omega_2)=\\ &=(-1)^{\frac{n-1}{2}}X_0(u\,|\,\omega_1, \omega_2), \end{aligned}\]
so dass der Vergleich mit der vorigen Formel \(\pm c\sqrt{n}=i^{\frac{n-1}{2}}\) liefert. Das Zeichen ist hier so zu bestimmen, dass durch Combination von (2) und (3) in \(ST\) eine Substitution der Periode drei entspringt. Bei dieser Rechnung hat man übrigens von den sogenannten Gauss'schen Summen Gebrauch zu machen. Umgekehrt aber liegt hier, wo wir den Wert der Grösse \(c\) durch functionentheoretische Betrachtung bestimmt haben, eine neue Quelle für die Berechnung der Gauss'schen Summen vor. Wir kommen weiter unten (nämlich in \Go{de-2-5-2-s10}{§ 10}, \Go{de-f-II-304}{p. 304}) auf diesen Gesichtspunkt nochmals zurück.

Nach diesen Zwischenbemerkungen fassen wir hier endlich die Formeln (2) und (3) nochmals zusammen, indem wir in der letzteren für \(c\) seinen Wert eintragen. \emph{Wir haben als Wirkungen der erzeugenden Modulsubstitutionen \(S\) und \(T\) auf die \(X_\alpha\) die folgenden:}
\[(S)\quad X_\alpha'=\varepsilon^{-\frac{\alpha(n-\alpha)}{2}}\cdot X_\alpha,\tag{15}\]
\[(T)\quad X_\alpha'=\frac{i^{\frac{n-1}{2}}}{\sqrt{n}}\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-\alpha\beta}X_\beta;\tag{16}\]
\emph{durch Iteration und Combination dieser Operationen würde man alle \(n\varphi(n)\psi(n)\) verschiedenen Substitutionen der endlichen \(X_\alpha\)-Gruppe \(G_{n\varphi(n)\psi(n)}\) herstellen können}\Fn{Trägt man in Formel (16) für die \(X\) ihre Ausdrücke in \(\vartheta_1\) ein, so kommt eine Formel, welcher man bereits in zahlreichen älteren Arbeiten über die Transformation \(n^{\text{ter}}\) Ordnung der \(\vartheta\)-Functionen begegnet. Vgl. die bez. Angaben in „Normalcurven“ p. 54.}.

\NFolio{II}{297}\SecHead{\SecMark{2-5-2-s8}{§ 8. Wirkung der Substitutionen S, T auf die Xα bei geradem n. Allgemeine Bemerkung über die Zusatzfactoren ϰ}}{§ 8.}{Wirkung der Substitutionen \(S\), \(T\) auf die \(X_\alpha\) bei geradem \(n\). Allgemeine Bemerkung über die Zusatzfactoren \(\varkappa\).}
Wir haben jetzt weiter die Fälle der geraden \(n\) in entsprechendem Sinne zu behandeln und also vor allem festzustellen, welche lineare Substitutionen der \(X_\alpha\) nunmehr durch Ausübung der Operationen \(S\) und \(T\) auf die \(\omega_1\), \(\omega_2\) hervorgerufen werden. Da auch jetzt die Nullpunkte von \(X_\alpha\) durch die Substitution \(S\) in sich übergeführt werden (vgl. (6) \Go{de-f-II-288}{p. 288}), so haben wir wieder den Ansatz
\[X_\alpha(\omega_1+\omega_2, \omega_2)=c_\alpha\cdot X_\alpha(\omega_1, \omega_2)\]
und verfahren zur Bestimmung von \(c_\alpha\) wie vorhin. Man setze also \(u=0\) und bemerke, dass \(z_\alpha\) bei \(\omega=i\infty\) zufolge (3) \Go{de-f-II-290}{p. 290} in erster Annäherung mit \(\omega_2^{-2}r^{\frac{1}{8}+\frac{\alpha^2}{2n}}\) proportional wird. \emph{Als Wirkung der Operation \(S\) auf \(X_\alpha\) finden wir demgemäss:}
\[(S)\quad X_\alpha'=\varepsilon^{\frac{n}{8}+\frac{\alpha^2}{2}}\cdot X_\alpha.\tag{1}\]
Der auftretende Factor ist eine \(2n^{\text{te}}\) bez. \(4n^{\text{te}}\) Einheitswurzel, je nachdem \(n\) durch 4 teilbar oder das Doppelte einer ungeraden Zahl ist. An diesen Umstand knüpft sich die folgende Nebenbemerkung: Da sich die \(X_\alpha\) bei allen Modulsubstitutionen linear reproducieren, so werden überhaupt erst die parabolischen Substitutionen der Amplitude \(2n\) bez. \(4n\) das gesamte System der \(X_\alpha\) unverändert reproducieren. Mit Rücksicht auf unsere früheren Sätze über die Verzweigungsschemata der ausgezeichneten Congruenzgruppen (I \Go{de-f-I-412}{p. 412} u. f.) entspringen damit aus Formel (1) unsere obigen Angaben über die Stufe der \(X_\alpha\) aufs neue.

Auch bei der Substitution \(T\) kommen wir hier wieder durch einen ähnlichen Gedankengang zum Ziele, wie im vorigen Paragraphen. Wir schliessen zunächst genau wie vorhin auf den Ansatz:
\[X_\alpha(u | -\omega_2, \omega_1)=c(\omega)\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-\alpha\beta}X_\beta(u\,|\,\omega_1, \omega_2),\tag{2}\]
wo wir, um die Möglichkeit der Abhängigkeit des \(c\) von \(\omega\) zu betonen, gleich genauer \(c(\omega)\) für \(c\) geschrieben haben. Um \(c\) zu berechnen, können wir jetzt bereits die Absolutglieder der Reihenentwicklungen \NFolio{II}{298}von (2) gebrauchen und finden solcherweise \(c\) ausgedrückt durch:
\[c(\omega)=\frac{z_0(-\omega_2, \omega_1)}{\sum_{\alpha=0}^{n-1}z_\alpha(\omega_1, \omega_2)}.\tag{3}\]

Den hier auftretenden Nenner entwickeln wir nach (3) \Go{de-f-II-290}{p. 290} in der folgenden Weise:
\[\sum_{\alpha=0}^{n-1}z_\alpha(\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\sum_{m=-\infty}^{\infty}\sum_{\alpha=0}^{n-1}r^{\frac{(mn-\alpha)^2}{2n}},\]
\[\sum_{\alpha=0}^{n-1}z_\alpha(\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\sum_{-\infty}^{\infty}r^{\frac{m^2}{2n}},\tag{4}\]
während andererseits \(z_0\) gegeben ist durch:
\[z_0(\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\sum_{-\infty}^{\infty}r^{\frac{m^2n}{2}}.\tag{5}\]
Führt man für die achte Wurzel der Discriminante die im vorigen Paragraphen unter (6) aufgeschriebene Reihenentwicklung ein, so setzen sich die beiden letzten Gleichungen in umgekehrter Reihenfolge in die beiden nachfolgenden um:
\[z_0(\omega_1, \omega_2)=2\sqrt{n}\left(\frac{\pi}{\omega_2}\right)^2\cdot\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}\cdot\sum r^{\frac{m^2n}{2}},\tag{6}\]
\[\sum_{\alpha=0}^{n-1}z_\alpha(\omega_1, \omega_2)=2\sqrt{n}\left(\frac{\pi}{\omega_2}\right)^2\cdot\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}\cdot\sum r^{\frac{m^2}{2n}}.\tag{7}\]
In beiden Formeln ist \(\sqrt{n}\) mit dem gleichen Vorzeichen behaftet zu denken; welches dasselbe ist, bleibt Sache der Übereinkunft bei Einführung der normierten \(X_\alpha\). Auf Formel (6) übe man jetzt \(T\) aus und dividiere hernach durch Formel (7). Das Resultat ist:
\[\omega^2\cdot c(\omega)=\frac{\sum(-1)^m(2m+1)s^{\frac{(2m+1)^2}{8}}\cdot\sum s^{\frac{m^2n}{2}}}{\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}\cdot\sum r^{\frac{m^2}{2n}}},\tag{8}\]
wo \(s\) dieselbe Bedeutung hat wie im vorigen Paragraphen. Die letzte Gleichung multipliciere man mit der Formel (9) des vorigen Paragraphen, in welch' letzterer Gleichung wir für das dort vorkommende \(c\) den damals bestimmten Wert \(i^{\frac{n-1}{2}}:\sqrt{n}\) eingetragen denken. \NFolio{II}{299}Im entspringenden Product schreibe man überdies noch \(n\cdot\omega\) an Stelle der Variabelen \(\omega\); es folgt solchergestalt:
\[\omega^2\sqrt{n}\cdot c(n\omega)=\frac{\sum(-1)^m(2m+1)s^{\frac{(2m+1)^2}{8}}\cdot\sum s^{\frac{m^2}{2}}}{\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}\cdot\sum r^{\frac{m^2}{2}}}.\tag{9}\]

Nun ergiebt weiter die vierte Formel (4) in I \Go{de-f-I-161}{p. 161}:
\[2\left(\frac{\omega_2}{2\pi}\right)^2\sqrt[4]{\Delta}\sigma_{\frac{1}{2}, \frac{1}{2}}=-\frac{1+i}{\sqrt{2}}\cdot\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}\cdot\sum r^{\frac{m^2}{2}},\tag{10}\]
vermöge deren (9) die neue Gestalt annimmt:
\[\sqrt{n}\cdot c(n\omega)=\frac{\sqrt[4]{\Delta}(-\omega_2, \omega_1)\cdot\sigma_{\frac{1}{2}, \frac{1}{2}}(-\omega_2, \omega_1)}{\sqrt[4]{\Delta}(\omega_1, \omega_2)\cdot\sigma_{\frac{1}{2}, \frac{1}{2}}(\omega_1, \omega_2)}.\tag{11}\]
Das Verhalten der Modulform \(\sigma_{\frac{1}{2}, \frac{1}{2}}\) bei Ausübung der Substitution \(T\) berechnet man aus der Definition dieser Modulform vermittelst der Legendre'schen Relation sofort zu \(\sigma_{\frac{1}{2}, \frac{1}{2}}'=i\sigma_{\frac{1}{2}, \frac{1}{2}}\), während, wie bekannt, \(\sqrt[4]{\Delta'}=i\sqrt[4]{\Delta}\) ist; \(c\) ist demnach mit der von \(\omega\) unabhängigen numerischen Grösse \(\frac{-1}{\sqrt{n}}\) identisch.

Indem wir zusammenfassen, \emph{sind für gerade \(n\) die erzeugenden Substitutionen der endlichen Gruppe \(G_{n\varphi(2n)\psi(2n)}\)} bez. \emph{\(G_{\frac{n}{2}\varphi(4n)\psi(4n)}\) der \(X_\alpha\)-Substitutionen die beiden folgenden:}
\[(S)\quad X_\alpha'=\varepsilon^{\frac{n}{8}+\frac{\alpha^2}{8}}\cdot X_\alpha,\text{\Sic{k230}}\tag{12}\]
\[(T)\quad X_\alpha'=\frac{-1}{\sqrt{n}}\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-\alpha\beta}X_\beta.\text{ ---}\tag{13}\]

Man gehe nun nochmals auf die Zusatzfactoren \(\varkappa\) der \(X_\alpha\) zurück, um vermöge der gewonnenen Resultate die getroffene Auswahl der \(\varkappa\) in ihrer vollen Bedeutung zu ermessen. Sowohl für gerades wie ungerades \(n\) sind die Substitutionscoefficienten der \(X_\alpha\)-Gruppen vermöge dieser Auswahl der \(\varkappa\) durchgehends numerische Grössen geworden. Wollten wir aber jetzt hinterher die \(X_\alpha\) noch mit einem gemeinsamen Factor behaften, der als Function der \(\omega_1\), \(\omega_2\) natürlich eine algebraische Modulform sein müsste, und verlangen wir von den so modificierten \(X_\alpha\) dasselbe einfache Verhalten (der rein numerischen Substitutionscoefficienten), so würde die zugesetzte Modulform sich bei allen Modulsubstitutionen bis auf numerische Factoren wiedererzeugen müssen. Dass \NFolio{II}{300}diese Factoren Einheitswurzeln sein müssen, folgert man leicht aus dem Begriff der algebraischen Modulformen. Im übrigen aber bemerke man, dass die \(X_\alpha\), wie wir sie früher normierten, für keinen im „Innern“ der Halbebene gelegenen Quotienten \(\omega_1:\omega_2\) identisch, d. i. unabhängig von \(u\), verschwinden. Um also Complicationen zu meiden, werden wir von der soeben hinzugesetzten Modulform gleichfalls verlangen, dass sie im Innern der Halbebene allenthalben von Null verschieden und selbstverständlich auch endlich ist. Die einzigen Modulformen, welche unseren Forderungen genügen, sind nun bekanntermassen \(\sqrt[12]{\Delta}\) und deren ganze Potenzen. Der Zusatz einer ganzen Potenz von \(\Delta\) selbst dürfte für die uns beschäftigenden Fragen zunächst als folgenlos bezeichnet werden. Der Zusatz einer nicht durch 12 teilbaren Potenz von \(\sqrt[12]{\Delta}\) würde aber im Falle eines ungeraden \(n\) eine Erhöhung der Stufe nach sich ziehen\Fn{Sofern nicht gerade \(n\) durch 3 teilbar ist und \(\sqrt[3]{\Delta}\) zugesetzt wird.}, was wir zunächst jedenfalls vermeiden wollen. Bei geraden \(n\) mag man ohne Erhöhung oder Erniedrigung der Stufe der \(X_\alpha\) eine Potenz von \(\sqrt[4]{\Delta}\) hinzusetzen; doch scheint es auch hier (späterer Anwendungen wegen) zweckmässig, bei der einmal getroffenen Normierung der \(X_\alpha\) zu bleiben.

\SecHead{\SecMark{2-5-2-s9}{§ 9. Rückbeziehung auf das vorige Kapitel. Fertige Gestalt der Xα-Gruppe für den Fall einer Primzahl n=q}}{§ 9.}{Rückbeziehung auf das vorige Kapitel. Fertige Gestalt der \(X_\alpha\)-Gruppe für den Fall einer Primzahl \(n=q\).}
Ist \(n\) eine ungerade Zahl, so musste eine Modulsubstitution, welche \(X_\lambda\) bis auf einen Factor in sich transformiert, die Bedingung \(\alpha\equiv 1\), \(\gamma\equiv 0\Mod{n}\) befriedigen, sofern nur \(\lambda>0\) war (cf. \Go{de-f-II-280}{p. 280}). Verlangen wir aber, dass \(X_\lambda\) bis auf einen Factor nicht gerade in sich, sondern überhaupt nur in eines der \(n\) \(X\) transformiert werden soll, so ist \(\gamma\equiv 0\Mod{n}\) die hinreichende und notwendige Bedingung (cf. (11) und (12) \Go{de-f-II-280}{p. 280}). In entsprechender Weise findet man bei den geraden \(n\) die Congruenz \(\gamma\equiv 0\Mod{2n}\) als notwendige und hinreichende Bedingung dafür, dass die \(X\) von Factoren abgesehen permutiert werden.

Diese Resultate lassen sich in prägnanter Weise aussprechen, wenn wir auf die geometrischen Vorstellungen der\Sic{k231} vorigen Kapitels zurückgreifen. \emph{Im Sinne derselben können wir die einzelne \(X_\alpha\)-Substitution:}
\[X_\alpha'=\sum_{\beta=0}^{n-1}c_{\alpha\beta}X_\beta,\text{\Sic{k232}}\] \NFolio{II}{301}\emph{wie wir sie in den voraufgehenden Paragraphen gewannen, als eine Transformation des singulären Coordinatensystems der Normalcurve \(C_n\) auffassen, wobei wir dann offenbar \(n\varphi(n)\psi(n)\) bez. \(n\varphi(2n)\psi(2n)\) oder endlich \(\frac{n}{2}\varphi(4n)\psi(4n)\) mit einander gleichberechtigte singuläre Coordinatensysteme gewinnen.} Die oben ausgesprochenen Sätze aber besagen alsdann: \emph{Alle diese Coordinatensysteme bauen sich aus nur \(\psi(n)\) bez. \(\psi(2n)\) unterschiedenen Coordinatenpolyedern auf, je nachdem \(n\) ungerade oder gerade ist,} womit der oben (\Go{de-f-II-252}{p. 252}) für \(n=3\) direct gewonnene Satz verallgemeinert ist.

Andererseits könnten wir die Substitutionen (1) als eine Gruppe von Collineationen desjenigen Raumes \(R_{n-1}\) in sich interpretieren, in dem wir uns früher die Normalcurve \(C_n\) gelegen dachten. Hierbei würde man sagen müssen, \emph{dass das einzelne Coordinatenpolyeder immer durch die \(n\varphi(n)\) bez. \(n\varphi(2n)\) oder \(n\varphi(4n)\) Operationen einer gewissen in der Gesamtgruppe enthaltenen Untergruppe in sich übergeführt wird.} Die in Rede stehende Collineationsgruppe könnte man nun weiter mit den \(2n^2\) Collineationen der Normalcurve \(C_n\) in sich zu einer umfassenderen Gruppe combinieren und würde solcherweise allgemein zu Verhältnissen gelangen, wie wir sie oben (\Go{de-f-II-252}{p. 252} u. f.) für \(n=3\) ausführlich beschrieben haben\Fn{Dabei wäre es wohl zweckmässig, der geometrischen Betrachtung nicht die elliptische \emph{Curve} zu Grunde zu legen, welche durch die Verhältnisse der \(X_\alpha\) vorgestellt wird, insofern man allein das \(u\) als einen Parameter betrachtet, sondern gleich das \emph{zweifach ausgedehnte Gebilde}, welches durch die Verhältnisse der \(X_\alpha\) definiert wird, insofern wir in ihnen alle drei (homogen vorkommende) Grössen \(u\), \(\omega_1\), \(\omega_2\) als Parameter ansehen. Dieses Gebilde geht dann durch die sämtlichen Operationen der im Texte genannten Gruppe in sich über. --- Im Falle \(n=3\) fällt das in Rede stehende Gebilde schlechtweg mit der Ebene der \(X_\alpha\) zusammen.}. Wir gehen auf dieselben hier nicht noch einmal besonders ein und verweisen auch betreffs der Beziehung dieser Gegenstände auf die früher (\Go{de-f-II-2}{p. 2} u. f.) allgemein den elliptischen Functionen zu Grunde gelegten gruppentheoretischen Principien auf unsere Auseinandersetzungen über \(n=3\). Vielmehr bleiben wir hier einzig bei den Modulsubstitutionen und damit bei den in den voraufgegangenen Paragraphen gewonnenen Gruppen \(G_{n\varphi(n)\psi(n)}\).

Für einige unter den mod. \(n\) bez. mod. \(2n\) incongruenten Modulsubstitutionen können wir die Wirkung auf die \(X_\alpha\) besonders leicht angeben. Es sind dies die Substitutionen:
\[\omega'\equiv\alpha\omega_1+\beta\omega_2, \quad \omega_2'\equiv\alpha^{-1}\omega_2\Mod{n\text{ bez. }2n},\text{\Sic{k233}}\]
bei denen, um es nochmals geometrisch auszusprechen, das Coordinatenpolyeder der \(X_\alpha\) in sich selbst transformiert wird. Bei der bekannten \NFolio{II}{302}Wirkung der Substitution \(S\) (cf. Formel (15) \Go{de-f-II-296}{p. 296} und (12) \Go{de-f-II-299}{p. 299}) werden wir nämlich alle diese \(X_\alpha\)-Substitutionen leicht hinschreiben können, wenn wir angegeben haben, wie sich \(X_\alpha\) bei Ausübung von
\[\omega_1'\equiv a\omega_1, \quad \omega_2'\equiv a^{-1}\omega_2, \Mod{n\text{ bez. }2n}\tag{2}\]
verhält, eine Operation, die wir für den Augenblick \(U\) nennen mögen\Fn{Man wird die jetzige Substitution \(U\) kaum mit der im ersten Bande \Go{de-f-I-58}{p. 58} u. f. so benannten Modulsubstitution verwechseln.}. Die Fälle ungerader \(n\) behandeln wir nun auf Grund der Darstellung (10) \Go{de-f-II-279}{p. 279} für die \(X_\alpha\); wir sehen unmittelbar, dass der Substitution \(U\) die \(X_\alpha\)-Substitution
\[X_\alpha'=\pm X_{a\alpha}\tag{3}\]
entsprechen muss, wobei der möglicherweise eintretende Zeichenwechsel von den \(\wp'\)-Teilwerten in (10) \Go{de-f-II-279}{p. 279} herrührt. In der That ist das noch unentschieden gelassene Vorzeichen in (3) identisch mit dem fraglichen Vorzeichen in der Formel:
\[\prod_{\mu=1}^{\frac{n-1}{2}}\wp_{0, a\mu}'=\pm\prod_{\mu=1}^{\frac{n-1}{2}}\wp_{0, \mu}'.\tag{4}\]
Für gerades \(n\) gelangt man vermöge einiger Zwischenrechnungen auf Grund der Formeln von \Go{de-f-II-287}{p. 287} gleichfalls wieder zur Gestalt (3) der \(X_\alpha\)-Substitution \(U\). Dass übrigens für die vorgelegte Modulsubstitution das Vorzeichen der rechten Seite von (3) unabhängig von \(\alpha\) für alle \(n\) Grössen \(X_\alpha\) dasselbe ist, schliesst man leicht aus früheren Formeln. Setzt man nämlich in \(X_\alpha'(u)=k\cdot X_{a\alpha}(u)\) für \(u\) den Wert \(u+\frac{a\omega_1}{n}\), so kommt unter Benutzung von (12) und (III) \Go{de-f-II-263}{p. 263} u. f. nach kurzer Rechnung \(X_{\alpha-1}'=kX_{a(\alpha-1)}\); man halte diesen Umstand für später fest.

Das fragliche Vorzeichen in (3) bez. (4) wollen wir jetzt nicht mehr allgemein, sondern nur in demjenigen Falle bestimmen, der von jeher unsere besondere Berücksichtigung verdient hat, nämlich für ungerade Primzahlen \(n=q\). Für diesen Fall bemerke man, dass mit \(\mu=1,\penalty300  2,\penalty300  \cdots,\penalty300  \frac{q-1}{2}\) auch \(a\mu\) ein System von \(\frac{q-1}{2}\) Zahlen durchläuft, von denen keine einer anderen, sowie auch keine einer negativ genommenen anderen modulo \(q\) congruent ist. Ist daher \(e_\mu=+1\) oder \(=-1\), je nachdem der absolut kleinste Rest von \(a\mu\) modulo \(q\) positiv oder negativ ist, so werden die \(\frac{q-1}{2}\) Zahlen \(a\mu e_\mu\), modulo \(q\) reduciert, \NFolio{II}{303}von der Reihenfolge abgesehen auf \(1,\penalty300  2,\penalty300  \cdots,\penalty300  \frac{q-1}{2}\) zurückkommen. Da überdies
\[\wp_{0, a\mu}'=e_\mu\wp_{0, a\mu e_\mu}'\]
ist, so ergiebt Formel (4):
\[\prod_{\mu=1}^{\frac{q-1}{2}}e_\mu\cdot\wp_{0, a\mu e_\mu}'=\prod_{\mu=1}^{\frac{q-1}{2}}e_\mu\cdot\prod_{\mu=1}^{\frac{q-1}{2}}\wp_{0, \mu}'=\pm\prod_{\mu=1}^{\frac{q-1}{2}}\wp_{0, \mu}',\tag{5}\]
während andrerseits, wie wir eben sahen,
\[\begin{gathered} \prod_{\mu=1}^{\frac{q-1}{2}}a\mu e_\mu=a^{\frac{q-1}{2}}\prod_{\mu=1}^{\frac{q-1}{2}}\mu\cdot\prod_{\mu=1}^{\frac{q-1}{2}}e_\mu\equiv\prod_{\mu=1}^{\frac{q-1}{2}}\mu, \Mod{q},\\ \prod_{\mu=1}^{\frac{q-1}{2}}e_\mu\equiv a^{\frac{q-1}{2}}\equiv\left(\frac{a}{q}\right), \Mod{q} \end{gathered}\]
ist, unter \(\left(\frac{a}{q}\right)\) das Legendre'sche Zeichen verstanden. \emph{Im Falle einer ungeraden Primzahl \(n=q\) ist daher die Wirkung der Modulsubstitution \(U\) auf die \(X_\alpha\) angegeben durch die Formel:}
\[X_\alpha'=\left(\frac{a}{q}\right)X_{a\alpha}.\tag{6}\]
Wählen wir also, was zweckmässig ist, \(a\) als Primitivwurzel von \(q\), so gilt in (3) für diesen Fall das untere Zeichen.

Bei der wohlbekannten Structur der zur homogenen Hauptcongruenzgruppe \(q^{\text{ter}}\) Stufe gehörenden endlichen \(G_{q(q^2-1)}\) lässt sich jetzt die gesamte \(G_{q(q^2-1)}\) der \(X_\alpha\)-Substitutionen übersichtlich aufschreiben. Bereits in I \Go{de-f-I-705}{p. 705} haben wir für \(q=7\) die gesamten incongruenten Substitutionen aus \(S\), \(T\), \(U\) in der hier in Betracht kommenden Weise hergestellt. Genau wie damals bilden wir jetzt:
\[S^\mu U^\nu, \quad S^\lambda TS^\mu U^\nu; \quad \lambda, \mu=0, 1, \cdots, q-1; \quad \nu=0, 1, \cdots, q-2\tag{7}\]
oder explicite geschrieben:
\[S^\mu U^\nu\equiv\begin{pmatrix} a^\nu, & \mu a^{-\nu} \\ 0, & a^{-\nu} \end{pmatrix}, \quad S^\lambda TS^\mu U^\nu\equiv\begin{pmatrix} a^\nu\lambda, & a^{-\nu}(\lambda\mu-1) \\ a^\nu, & a^{-\nu}\mu \end{pmatrix}, \Mod{q}\tag{8}\]
und haben damit die gesamte Gruppe der mod. \(q\) incongruenten Substitutionen angegeben. \emph{Dieser Aufzählung entsprechend findet man als fertige Gestalt der \(X_\alpha\)-Gruppe für ein primzahliges \(n=q\):}
\[(S^\mu U^\nu)\quad X_\alpha'=(-1)^\nu\varepsilon^{-\mu\frac{\alpha(q-\alpha)}{2}}X_{a^\nu\alpha},\tag{9}\]
\NFolio{II}{304}\[(S^\lambda TS^\mu U^\nu)\quad X_\alpha'=(-1)^\nu\cdot\frac{i^{\frac{q-1}{2}}}{\sqrt{q}}\sum_{\beta=0}^{q-1}\varepsilon^{-\alpha\beta-\lambda\frac{\alpha(q-\alpha)}{2}-\mu\frac{\beta(q-\beta)}{2}}X_{a^\nu\beta}.\tag{10}\]
Hierbei sind die unter (9) aufgeführten Substitutionen diejenigen, welche das singuläre Coordinatenpolyeder der \(X_\alpha\) in sich transformieren.

\SecHead{\SecMark{2-5-2-s10}{§ 10. Excurs über die Summen von Gauss}}{§ 10.}{Excurs über die Summen von Gauss.}
Aus den Überlegungen am Anfang des Kapitels wussten wir, dass die \(X_\alpha\)-Substitutionen \(S\) und \(T\) durch Combination und Wiederholung nur zu einer endlichen Zahl unterschiedener neuer Substitutionen führen können. Mittlerweile haben wir die Coefficienten der \(X_\alpha\)-Substitutionen \(S\), \(T\) aus der Irrationalität \(\sqrt{n}\) und Einheitswurzeln aufgebaut und müssten daraufhin auch äusserlich die \Sp{Endlichkeit} der \(X_\alpha\)-Gruppe aus Eigenschaften dieser Substitutionscoefficienten einsehen können. Statt dessen dürfen wir aber auch die Sache gerade umkehren und aus der Endlichkeit der \(X_\alpha\)-Gruppe Eigenschaften der Substitutionscoefficienten der \(X_\alpha\)-Substitutionen folgern. Thatsächlich hat dieser Standpunkt Interesse; denn wir erhalten solchergestalt jene Relationen wieder, welche \Name{Gauss} in der Theorie der Kreisteilung aufstellte, und die sich auf die sogenannten \Sp{Gauss'schen Summen} beziehen\Fn{Man sehe die Originalschrift: \emph{Summatio quarumdam serierum singularium,} Ges. Werke, Bd. 2 p. 9, sowie weiter \Name{Dirichlet-Dedekind}, \emph{Zahlentheorie,} Supplement 1.}. Die Kenntnis dieser Summen ist ohnedies für uns wünschenswert, und wir benutzen dieserhalb die vorliegende Gelegenheit, dieselben abzuleiten\Fn{Die im Texte zu gebende Entwicklung der Gauss'schen Summen rührt vom \Sp{Herausgeber} her.}.

Indem wir zuvörderst \(n\) als eine beliebige \emph{ungerade} Zahl voraussetzen, berechnen wir uns aus (15) und (16) \Go{de-f-II-296}{p. 296} durch Combination die Wirkung der Substitution \((ST)\) auf \(X_\alpha\). Die entspringende Formel wiederholen wir einmal und finden insbesondere für \(X_0\):
\[(STST)\quad X_0'=\frac{(-1)^{\frac{n-1}{2}}}{n}\sum_{\beta=0}^{n-1}\left\{X_\beta\cdot\sum_{\alpha=0}^{n-1}\varepsilon^{-\alpha\beta-\frac{\alpha(n-\alpha)}{2}}\right\}.\tag{1}\]
Nun ist \(STST=TS^{-1}\), und also muss die Substitution (1) identisch sein mit der nachfolgenden:
\[(TS^{-1})\quad X_0'=\frac{i^{\frac{n-1}{2}}}{\sqrt{n}}\sum_{\beta=0}^{n-1}X_\beta\cdot\varepsilon^{\frac{\beta(n-\beta)}{2}}.\tag{2}\] \NFolio{II}{305}Setzen wir also z. B. die in (1) und (2) rechter Hand als Coefficienten von \(X_0\) eintretenden Ausdrücke einander gleich, so folgt:
\[(-i)^{\frac{n-1}{2}}\sqrt{n}=\sum_{\alpha=0}^{n-1}\varepsilon^{-\frac{\alpha(n-\alpha)}{2}}.\tag{3}\]
Das einzelne Glied dieser Reihe ändert sich nicht, wenn wir \(\alpha\) um ein Vielfaches von \(n\) ändern. Hiervon machen wir Gebrauch, indem wir \(\alpha\equiv 2\alpha'\) substituieren und nun \(\alpha'\) ein Restsystem mod. \(n\) durchlaufen lassen. Unterdrücken wir dann gleich wieder den oberen Index bei \(\alpha'\) und schreiben statt des \(\varepsilon\) ausführlich seine Bedeutung, \emph{so kommt als Gauss'sche Summenformel im Falle eines ungeraden \(n\):}
\[(-i)^{\frac{n-1}{2}}\sqrt{n}=\sum_{\alpha=0}^{n-1}e^{\frac{2i\pi}{n}\cdot 2\alpha^2},\tag{4}\]
wobei \(\sqrt{n}\) natürlich gerade wie in den \(X_\alpha\)-Substitutionen \emph{positiv} zu nehmen ist.

Ganz ähnlich verfahren wir im Falle einer beliebigen \emph{geraden} Zahl \(n\). Aus (12) und (13) \Go{de-f-II-299}{p. 299} entspringt durch Combination als Substitution \((ST)^2\) für \(X_0\):
\[(STST)\quad X_0'=\frac{1}{n}\varepsilon^{\frac{n}{4}}\sum_{\beta=0}^{n-1}\left(X_\beta\cdot\sum_{\alpha=0}^{n-1}\varepsilon^{-\alpha\beta+\frac{1}{2}\alpha^2}\right),\]
während man andrerseits für \(TS^{-1}\) die Gestalt findet:
\[(TS^{-1})\quad X_0'=\frac{-1}{\sqrt{n}}\varepsilon^{-\frac{n}{8}}\sum_{\beta=0}^{n-1}X_\beta\varepsilon^{-\frac{1}{2}\beta^2}.\]
Indem man hier wieder die beiden Coefficienten von \(X_0\) rechter Hand identisch setzt, \emph{entspringt als eine Gauss'sche Summenformel für gerades \(n\) die nachfolgende:}
\[\frac{1+i}{\sqrt{2}}\sqrt{n}=\sum_{\alpha=0}^{n-1}e^{\frac{\pi i}{n}\alpha^2}\tag{5}\]
\emph{oder in etwas anderer Gestalt:}
\[\sqrt{n}=e^{-\frac{\pi i}{4}}\sum_{\alpha=0}^{n-1}e^{\frac{\pi i}{n}\alpha^2}.\tag{6}\]
Offenbar können wir Formel (5) auch in die Form setzen:
\[\frac{1+i}{2}\sqrt{2n}=\frac{1}{2}\sum_{\alpha=0}^{2n-1}e^{\frac{2\pi i}{2n}\cdot\alpha^2}.\]
Schreiben wir hier statt \(2n\) gleich wieder \(n\), \emph{so wird \(n\) eine beliebige durch \(4\) teilbare Zahl sein; für alle diese \(n\) gilt die Formel:}
\NFolio{II}{306}\[(1+i)\sqrt{n}=\sum_{\alpha=0}^{n-1}e^{\frac{2i\pi}{n}\alpha^2}.\tag{7}\]

Die Formel (4) pflegt man zunächst in einer etwas anderen Gestalt anzugeben. Schreiben wir im Anschluss an Dirichlet-Dedekind l. c.
\[\varphi(p, n)=\sum_{\alpha=0}^{n-1}e^{p\cdot\frac{2i\pi}{n}\cdot\alpha^2},\tag{8}\]
so ist es der Wert von \(\varphi(2, n)\), welchen Formel (4) angiebt, wogegen man für gewöhnlich zunächst \(\varphi(1, n)\) zu bestimmen pflegt. Wir wollen hier aber im Anschluss an diese Bemerkung unsere Entwicklung für die \emph{ungeraden \(n\)} dahingehend etwas weiter ausdehnen, dass wir überhaupt den Wert von \(\varphi(p, n)\) für irgend welches gegen \(n\) relativ prime \(p\) angeben wollen; in der That werden wir später die entstehenden Formeln nötig haben. Wir müssen dabei schrittweise verfahren, indem wir \(n\) erstlich als ungerade Primzahl \(q\), sodann als Potenz \(q^\nu\) einer ungeraden Primzahl \(q\), endlich als beliebige ungerade Zahl annehmen. Zugleich müssen wir bei dieser Entwicklung noch neben dem gewöhnlichen Legendre'schen Zeichen das gleichfalls in der Theorie der quadratischen Reste gebrauchte \Name{Jacobi}'sche Zeichen benutzen, an dessen Definition wir hier kurz erinnern. Ist die Zerlegung der ungeraden Zahl \(n\) in ihre Primfactoren durch
\[n=q\cdot q'\cdot q''\cdots\]
gegeben, wo natürlich die \(q, q', \ldots\) in beliebigen Reihen identisch sein dürfen, so schreiben wir mit Jacobi\Fn{Man sehe die Monatsberichte der Berliner Akademie von 1837.}:
\[\left(\frac{p}{n}\right)=\left(\frac{p}{q}\right)\left(\frac{p}{q'}\right)\left(\frac{p}{q''}\right)\cdots,\tag{9}\]
\(p\) dabei in der bisherigen Bedeutung einer beliebigen gegen \(n\) primen Zahl gebraucht. Die Gesetze, welche für das Jacobi'sche Zeichen (9) gelten, sehe man in \Name{Dirichlet-Dedekind} p. 104 u. f. der 3. Aufl. nach; wir merken insbesondere an:
\[\left(\frac{-1}{n}\right)=(-1)^{\frac{n-1}{2}}, \quad \left(\frac{2}{n}\right)=(-1)^{\frac{n^2-1}{8}},\tag{10}\]
des weiteren aber die für \emph{ungerades \(p\)} gültige Formel:
\[\left(\frac{p}{n}\right)\left(\frac{n}{p}\right)=(-1)^{\frac{n-1}{2}\cdot\frac{p-1}{2}},\tag{11}\]
welche das verallgemeinerte Reciprocitätsgesetz zum Ausdruck bringt.

Nach dieser Zwischenbemerkung kehren wir zu unserer vorhin \NFolio{II}{307}aufgeworfenen Frage nach dem Werte von \(\varphi(p, n)\) zurück und wählen \(n\) zuvörderst als ungerade \emph{Primzahl} \(n=q\). Hier besteht die Gleichung:
\[\sum_{\alpha=0}^{q-1}e^{p\cdot\frac{2i\pi}{q}\alpha^2}=\left(\frac{p}{q}\right)\sum_{\alpha=0}^{q-1}e^{\frac{2i\pi}{q}\alpha^2},\tag{12}\]
wie man im Falle eines quadratischen Restes \(p\) von \(q\) unmittelbar sieht, während man bei einem Nichtreste \(p\) nur auf die Identität \(1+\varepsilon+\varepsilon^2+\cdots+\varepsilon^{q-1}=0\) zu recurrieren braucht. Setzen wir \(p=2\), so folgt aus (12) und (4):
\[\varphi(2, q)=i^{\frac{q^2-1}{4}}\cdot\varphi(1, q)=(-i)^{\frac{q-1}{2}}\sqrt{q}.\]
Indem wir hieraus \(\varphi(1, q)\) berechnen, dann aber gleich aufs neue (12) anwenden, entspringt das Resultat:
\[\varphi(p, q)=\left(\frac{p}{q}\right)i^{\left(\frac{q-1}{2}\right)^2}\sqrt{q}.\tag{13}\]

Ist zweitens \(n\) \emph{Primzahlpotenz} \(q^\nu\) mit \(\nu>1\), so zerlegen wir die Reihe \(\varphi(p, q^\nu)\) in zwei Teile, wie folgt:
\[\varphi(p, q^\nu)=\sum_{\alpha}e^{p\cdot\frac{2i\pi}{q^\nu}\alpha^2}+q\sum_{\beta=0}^{q^{\nu-2}-1}e^{p\cdot\frac{2i\pi}{q^{\nu-2}}\cdot\beta^2}.\]
Hierbei bezieht sich die Summe über \(\alpha\) auf alle \(q^{\nu-1}(q-1)\) modulo \(q^\nu\) incongruenten und gegen \(q\) relativ primen Zahlen \(\alpha\). Die Zahlen \(p\alpha^2\) durchlaufen dabei mod. \(q^\nu\) zweimal das System derjenigen
\[\frac{1}{2}q^{\nu-1}(q-1)\]
Zahlen, die in Bezug auf \(q\) im quadratischen Charakter mit \(p\) übereinstimmen\Fn{Cf. \Name{Dirichlet-Dedekind}, p. 81 u. f. der 3. Aufl.}. Eben dieserhalb kann die fragliche Summe bei wechselndem \(p\) nur zwei verschiedene Werte annehmen, deren einen wir erhalten, wenn wir für \(p\) einen Rest \(R\) von \(q\) einsetzen, während der andere für einen Nichtrest \(p=N\) entspringt; überdies sieht man leicht, dass die beiden in Rede stehenden Werte nur im Zeichen unterschieden sind, ein Umstand, auf welchen wir sogleich zurückkommen. Vorab setzen wir die letzte Gleichung in die Gestalt:
\[\varphi(p, q^\nu)=\sum_{\alpha}e^{p\cdot\frac{2i\pi}{q^\nu}\alpha^2}+q\cdot\varphi(p, q^{\nu-2})\tag{14}\]
und ziehen aus (13) den Schluss, dass \(\varphi(p, q)\) bei wechselnden \(p\) auch nur die beiden Werte \(\varphi(R, q)\) und \(\varphi(N, q)\) annimmt, während \(\varphi(p, 1)\) direct gleich 1 ist. Durch Recursion folgt jetzt aus (14): \emph{Auch \(\varphi(p, q^\nu)\)} \NFolio{II}{308}\emph{nimmt bei jedem beliebigen \(\nu\) den wechselnden Werten \(p\) gegenüber nur die zwei Werte \(\varphi(R, q^\nu)\) und \(\varphi(N, q^\nu)\) an.}

Um diese Werte zu bestimmen, folgern wir aus (14) die neue Recursionsformel:
\[\varphi(R, q^\nu)+\varphi(N, q^\nu)=q\{\varphi(R, q^{\nu-2})+\varphi(N, q^{\nu-2})\}\tag{15}\]
und erinnern zugleich an:
\[\varphi(R, q)+\varphi(N, q)=0, \quad \varphi(R, 1)+\varphi(N, 1)=2.\]
Hier ist also zu unterscheiden, ob \(\nu\) gerade oder ungerade ist; schreiben wir demnach \(\nu=2\mu\) bez. \(=2\mu+1\), so liefert (15):
\[\varphi(R, q^{2\mu})+\varphi(N, q^{2\mu})=2q^\mu,\tag{16}\]
\[\varphi(R, q^{2\mu+1})+\varphi(N, q^{2\mu+1})=0.\tag{17}\]
Da das Quadrat einer ungeraden Zahl mod. 8 mit 1 congruent ist, so folgt aus (4) als Wert von \(\varphi(2, q^{2\mu})\) einfach \(q^\mu\), d. i. gerade die Hälfte der rechten Seite von (16). Man hat also aus (16) und (17) den Schluss zu ziehen:
\[\varphi(N, q^\nu)=(-1)^\nu\varphi(R, q^\nu),\]
wofür wir auch schreiben können:
\[\varphi(p, q^\nu)=\left(\frac{p}{q}\right)^\nu\varphi(1, q^\nu).\]
Kehren wir zur Bezeichnung \(q^\nu=n\) zurück, so tritt jetzt rechter Hand das Jacobi'sche Zeichen ein:
\[\varphi(p, n)=\left(\frac{p}{n}\right)\varphi(1, n).\tag{18}\]
Hier setze man endlich \(p=2\), benutze den aus (4) hervorgehenden Wert von \(\varphi(2, n)\), sowie andrerseits die Formel (10). Es ergiebt sich daraufhin der Wert \(\varphi(1, n)\), sowie dann weiter durch nochmalige Benutzung von (18) \emph{die für Primzahlpotenzen \(n\) allgemein gültige Formel:}
\[\varphi(p, n)=\left(\frac{p}{n}\right)i^{\left(\frac{n-1}{2}\right)^2}\sqrt{n};\tag{19}\]
dieselbe begreift die Gleichung (13) als Specialfall in sich.

Die Sachlage ist nun die, \emph{dass die Formel \((19)\) überhaupt für beliebige ungerade Zahlen \(n\) in Gültigkeit bleibt.} Sind nämlich \(m\) und \(n\) ungerade, relative Primzahlen und \(p\) prim gegen \(mn\), so wird die ganze Zahl \(\gamma\) gerade ein volles Restsystem mod. \(mn\) durchlaufen, wenn wir
\[\gamma=m\alpha+n\beta\]
setzen und \(\alpha\) ein volles Restsystem mod. \(n\), \(\beta\) aber ein solches mod. \(m\) durchlaufen lassen. Daraus folgt:
\NFolio{II}{309}\[\varphi(p, mn)=\sum_{\alpha, \beta}e^{p\cdot\frac{2i\pi}{mn}(m^2\alpha^2+n^2\beta^2)}=\sum_{\alpha}e^{mp\cdot\frac{2i\pi}{n}\alpha^2}\cdot\sum_{\beta}e^{np\cdot\frac{2i\pi}{m}\beta^2},\tag{20}\]
wofür wir auch schreiben können:
\[\varphi(p, mn)=\varphi(mp, n)\cdot\varphi(np, m).\tag{21}\]
Man setze nun, dass (19) für unsere jetzigen \(m\), \(n\) gültig sei; alsdann ist offenbar Formel (21) in anderer Gestalt geschrieben:
\[\varphi(p, mn)=\left(\frac{m}{n}\right)\left(\frac{n}{m}\right)i^{\left(\frac{n-1}{2}\right)^2+\left(\frac{m-1}{2}\right)^2}\left(\frac{p}{mn}\right)\sqrt{mn}.\]
Wendet man hier endlich noch Formel (11) an, so folgt:
\[\varphi(p, mn)=\left(\frac{p}{mn}\right)i^{\left(\frac{mn-1}{2}\right)^2}\sqrt{mn},\]
womit unsere Behauptung der allgemeinen Gültigkeit von (19) für ungerade Zahlen \(n\) sich bestätigt hat.

Analoge Entwicklungen könnte man an die für gerade \(n\) gültigen Formeln (6) und (7) knüpfen; wir haben dies aber für unsere ferneren Zwecke nicht unbedingt nötig.

\SecHead{\SecMark{2-5-2-s11}{§ 11. Isomorphe Beziehung der Xα-Gruppe auf sich selbst bei Ersatz von ε durch εp}}{§ 11.}{Isomorphe Beziehung der \(X_\alpha\)-Gruppe auf sich selbst bei Ersatz von \(\varepsilon\) durch \(\varepsilon^p\).}
Als eine erste Anwendung des eben beendeten Excurses über die Gauss'schen Summen entwickeln wir hier eine bemerkenswerte Art, die \(X_\alpha\)-Gruppe holoedrisch isomorph auf sich selbst zu beziehen. Wir müssen zu dem Zweck wieder eine kleine arithmetische Betrachtung vorausschicken.

Die Coefficienten der \(X_\alpha\)-Substitutionen enthielten an irrationalen Bestandteilen neben den \(n^{\text{ten}}\) Einheitswurzeln im Falle eines ungeraden \(n\) auch noch die Irrationalität \((-i)^{\frac{n-1}{2}}\sqrt{n}\), bei geradem \(n\) jedoch einfach \(\sqrt{n}\). \emph{Wir können diese beiden Irrationalitäten selbst wieder durch Einheitswurzeln ausdrücken.} Bei ungeradem \(n\) geschieht dies einfach durch Formel (4) des vorigen Paragraphen; bei geradem \(n\) könnten wir die Formel (6) brauchen, ziehen indessen einen indirecten Weg vor. Man nenne nämlich \(m\) den grössten ungeraden Teiler von \(n\) und schreibe \(n=2^\nu\cdot m\); man setze alsdann im Falle einer geraden Zahl \(\nu\):
\[\sqrt{n}=2^{\frac{\nu}{2}}\cdot i^{\frac{m-1}{2}}\cdot\left(i^{-\frac{m-1}{2}}\sqrt{m}\right),\tag{1}\]
dagegen für einen ungeraden Exponenten \(\nu\):
\[\sqrt{n}=2^{\frac{\nu-1}{2}}\cdot\left(e^{\frac{\pi i}{4}}+e^{-\frac{\pi i}{4}}\right)\cdot i^{\frac{m-1}{2}}\cdot\left(i^{-\frac{m-1}{2}}\sqrt{m}\right).\tag{2}\] \NFolio{II}{310}Da \(m\) ungerade ist, so können wir jedesmal die letzte Klammer in (1) und (2) durch \(m^{\text{te}}\) Einheitswurzeln ausdrücken; insgesamt ist also in (1) bez. (2) ein Ausdruck von \(\sqrt{n}\) in \(n^{\text{ten}}\) bez. \(4n^{\text{ten}}\) Einheitswurzeln gewonnen, je nachdem \(n\) durch 4 teilbar oder das Doppelte einer ungeraden Zahl ist.

Führt man nun die für \((-i)^{\frac{n-1}{2}}\sqrt{n}\) bez. \(\sqrt{n}\) angegebenen Ausdrücke in die \(X_\alpha\)-Substitutionen ein, \emph{so sind die Coefficienten dieser Substitutionen numerisch rational aus der Einheitswurzel \(e^{\frac{2i\pi}{n}}\) oder \(e^{\frac{2i\pi}{2n}}\) oder \(e^{\frac{2i\pi}{4n}}\) aufgebaut, je nachdem \(n\) ungerade oder durch \(4\) teilbar oder endlich das Doppelte einer ungeraden Zahl ist.} Man wolle jetzt für den Augenblick von der Bedeutung der \(X_\alpha\) als Functionen von \(u\), \(\omega_1\), \(\omega_2\) ganz absehen, fasse diese Grössen vielmehr nur als \(n\) Variabele auf, welche die charakteristischen, eine Gruppe bildenden Substitutionen mit numerischen Coefficienten erfahren. In diesen Substitutionen denken wir uns dann die gerade zu Grunde liegende Einheitswurzel \(e^{\frac{2i\pi}{n}}\) bez. \(e^{\frac{2i\pi}{2n}}\), \(e^{\frac{2i\pi}{4n}}\) durch irgend eine andere primitive Einheitswurzel \(e^{p\cdot\frac{2i\pi}{n}}\) bez. \(e^{p\cdot\frac{2i\pi}{2n}}\) etc. des gleichen Grades ersetzt, und man wird alsdann ohne weiteres aus der Irreducibilität der Kreisteilungsgleichung den Schluss ziehen, \emph{dass die so entspringenden neuen \(X_\alpha\)-Substitutionen wiederum eine Gruppe bilden, welche mit der ursprünglichen \(X_\alpha\)-Gruppe holoedrisch isomorph ist}\Fn{Dieser Ersatz der Einheitswurzel in den Substitutionscoefficienten durch eine primitive Einheitswurzel desselben Grades wurde zuerst von Hrn. \Name{Kronecker} verwandt, und zwar in der Theorie der Jacobi'schen Gleichungen; man sehe Kronecker's Mitteilungen über algebraische Arbeiten in den Berliner Monatsberichten von 1861.}.

Um wenigstens die Erzeugenden dieser neuen \(X_\alpha\)-Gruppe ausführlich anzugeben, werden wir die Irrationalität \((-i)^{\frac{n-1}{2}}\sqrt{n}\) bez. \(\sqrt{n}\) doch nicht explicit durch ihren Ausdruck in Einheitswurzeln ersetzen wollen; wir untersuchen vielmehr gleich, wie sich die fragliche Irrationalität bei dem vorzunehmenden Ersatze der Einheitswurzel verhält. Für ungerades \(n\) geben die Entwicklungen des vorigen Paragraphen hier unmittelbar die Antwort, dass \((-i)^{\frac{n-1}{2}}\sqrt{n}\) bei Ersatz von \(e^{\frac{2i\pi}{n}}\) durch \(e^{p\cdot\frac{2i\pi}{n}}\) den Factor \(\left(\frac{p}{n}\right)\) bekommen muss; die Erzeugenden \(S\), \(T\) der neuen Gruppe sind also für \emph{ungerades \(n\)}:
\NFolio{II}{311}\[\left\{\begin{aligned} (S)\quad X_\alpha'&=\varepsilon^{-p\cdot\frac{\alpha(n-\alpha)}{2}}X_\alpha,\\ (T)\quad X_\alpha'&=\frac{i^{\frac{n-1}{2}}}{\left(\frac{p}{n}\right)\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-p\cdot\alpha\beta}X_\beta. \end{aligned}\right.\tag{3}\]
Im Falle eines \emph{geraden \(n\)} ist natürlich \(p\) ungerade, und hier müssen wir vorerst auf die Formeln (1) und (2) zurückgreifen. Um auf (1) einzugehen, so wird beim Ersatz von \(e^{\frac{2i\pi}{2n}}\) durch \(e^{p\cdot\frac{2i\pi}{2n}}\) offenbar \(i^{\frac{m-1}{2}}\) den Factor \((-1)^{\frac{p-1}{2}\cdot\frac{m-1}{2}}\) bekommen, \((-i)^{\frac{m-1}{2}}\sqrt{m}\) aber den Factor \(\left(\frac{p}{m}\right)\). Die Irrationalität \(\sqrt{n}\) geht also in sich selbst, multipliciert mit
\[(-1)^{\frac{p-1}{2}\cdot\frac{m-1}{2}}\left(\frac{p}{m}\right)=\left(\frac{m}{p}\right)=\left(\frac{n}{p}\right)\tag{4}\]
über, wobei man die in (4) vollzogene Umgestaltung dieses Factors sofort vermöge (11) \Go{de-f-II-306}{p. 306} verificiert. Von (2) aus kommt man durch eine analoge Überlegung leicht zu dem gleichen Resultat und hat also als Erzeugende der neuen \(X_\alpha\)-Gruppe im Falle eines geraden \(n\):
\[\left\{\begin{aligned} (S)\quad X_\alpha'&=\varepsilon^{p\cdot\left(\frac{n}{8}+\frac{\alpha^2}{2}\right)}X_\alpha,\\ (T)\quad X_\alpha'&=\frac{-1}{\left(\frac{n}{p}\right)\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-p\cdot\alpha\beta}X_\beta. \end{aligned}\right.\tag{5}\]

Es ist nun sehr bemerkenswert, dass die Substitutionen der neuen aus (3) bez. (5) entspringenden \(X_\alpha\)-Gruppe in ihrer Gesamtheit von den Substitutionen der ursprünglichen Gruppe gar nicht verschieden sind; einzig die Anordnung ist eine andere geworden, \emph{so dass wir hier gerade so viele isomorphe Beziehungen der \(X_\alpha\)-Gruppe auf sich selbst kennen gelernt haben, als es mod. \(n\) bez. \(2n\) oder \(4n\) incongruente, gegen den Zahlmodul \(n\) bez. \(2n\), \(4n\) relativ prime Zahlen \(p\) giebt.} Die hierbei eintretende Frage aber ist, ob diese isomorphen Beziehungen der \(X_\alpha\)-Gruppe auf sich selbst von der Art sind, wie wir sie in I (cf. \Go{de-f-I-261}{p. 261}) durch Transformation vermöge der Modulsubstitutionen herstellten; wir werden für diesen Fall hernach offenbar auch sagen können, dass die fragliche Beziehung der \(X_\alpha\)-Gruppe auf sich selbst durch Transformation mit einer in dieser Gruppe selbst enthaltenen Substitution darstellbar ist. Um hierüber zu entscheiden, bemerke man, dass beim einzelnen \(p\) der Substitution \(S\) ihre \(p^{\text{te}}\) Potenz \(S^p\) zugeordnet ist. Die Transformation könnte also nur durch eine solche Modulsubstitution \(V\) geschehen sein, \NFolio{II}{312}die derselben Untergruppe \(\Gamma_{\psi(n)}\) angehört, wie \(S\)\Fn{Man sehe die Entwicklungen in I \Go{de-f-I-460}{p. 460} u. f.}. Da überdies \(S\) natürlich mit sich selbst gleichberechtigt ist, so werden wir \(V\) als eine Modulsubstitution annehmen dürfen, die mod. \(n\) bez. (im Falle eines geraden \(n\)) mod. \(2n\) mit
\[\omega_1'\equiv a\omega_1, \quad \omega_2'\equiv d\omega_2\]
congruent ist. Transformiert man jetzt die ursprüngliche Gruppe durch dieses \(V\), so folgen aus (3) \Go{de-f-II-302}{p. 302} nach leichter Zwischenrechnung als Erzeugende der transformierten Gruppe die Substitutionen (3) bez. (5), wenn wir uns in denselben \(d^2\) an Stelle von \(p\) geschrieben denken. So haben wir das Resultat erhalten: \emph{Nur wenn \(p\) mod. \(n\) mit einem Quadrate congruent ist, lässt sich die dem \(p\) zugehörige isomorphe Beziehung der \(X_\alpha\)-Gruppe auf sich selbst durch Transformation vermöge einer ihrer eigenen Substitutionen herstellen.} Ist also im speciellen \(n\) eine Primzahl, so kann die Hälfte aller \((n-1)\) isomorphen Beziehungen in der hiermit gekennzeichneten Weise bewirkt werden. Erwähnen wir endlich noch als besonders einfache Eigenschaft der Primzahlen \(n\) der Form \(4h+3\), dass für sie die noch rückständigen \(\frac{n-1}{2}\) Beziehungen durch Transformation vermöge gewisser Modulsubstitutionen \emph{zweiter} Art erzielt werden können\Fn{Man vgl. hierüber I \Go{de-f-I-445}{p. 445}.}.

\SecHead{\SecMark{2-5-2-s12}{§ 12. Die Substitutionsgruppen der Modulformen zα, yα und die bei ungeradem n auftretenden biquadratischen Relationen der zα}}{§ 12.}{Die Substitutionsgruppen der Modulformen \(z_\alpha\), \(y_\alpha\) und die bei ungeradem \(n\) auftretenden biquadratischen Relationen der \(z_\alpha\).}
Die einfachen gruppentheoretischen Eigenschaften der Functionen \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\), welche wir mittlerweile aufgefunden haben, liefern uns nun auch für die Modulsysteme \(z_\alpha\), \(y_\alpha\), \(x_\alpha\) etc., die wir aus den \(X_\alpha\) ableiteten, wichtige Eigenschaften. In der That entspringt ohne weiteres der für alles Folgende fundamentale Satz: \emph{Jedes der fraglichen Systeme von Modulformen substituiert sich bei Ausübung einer beliebigen Modulsubstitution geschlossen linear mit numerischen Coefficienten.} Wir wollen diesen Satz für die einzelnen Modulsysteme specificieren, indem wir dabei insbesondere jedesmal die erzeugenden Substitutionen \(S\) und \(T\) der entspringenden Substitutionsgruppe namhaft machen.

Um wieder mit den \emph{ungeraden \(n\)} zu beginnen, so hatten wir hier erstlich \emph{das System der \(\frac{n-1}{2}\) Modulformen \(n^{\text{ter}}\) Stufe \(z_\alpha(\omega_1, \omega_2)\) von der Dimension \(\frac{3n-1}{2}\).} Die Wirkung der Substitutionen \(S\) und \(T\) giebt \NFolio{II}{313}man vermöge der Gleichungen (13) \Go{de-f-II-267}{p. 267} aus (15) und (16) \Go{de-f-II-296}{p. 296} leicht an; wir finden:
\[(S)\quad z_\alpha'=\varepsilon^{-\frac{\alpha(n-\alpha)}{2}}z_\alpha,\tag{1}\]
\[(T)\quad -\sqrt{n}\cdot z_\alpha'=i^{\frac{n-1}{2}}\sum_{\beta=1}^{\frac{n-1}{2}}(\varepsilon^{\alpha\beta}-\varepsilon^{-\alpha\beta})z_\beta.\tag{2}\]
Daran reiht sich \emph{das System der \(\frac{n+1}{2}\) Modulformen \(y_0,\penalty300  y_1,\penalty300  \ldots,\penalty300  y_{\frac{n-1}{2}}\) von der Dimension \(\frac{3n-3}{2}\).} Ihr Verhalten gegenüber \(S\) und \(T\) ist gegeben durch:
\[(S)\quad y_\alpha'=\varepsilon^{-\frac{\alpha(n-\alpha)}{2}}y_\alpha,\tag{3}\]
\[(T)\quad \sqrt{n}\cdot y_\alpha'=i^{\frac{n-1}{2}}\left(y_0+\sum_{\beta=1}^{\frac{n-1}{2}}(\varepsilon^{\alpha\beta}+\varepsilon^{-\alpha\beta})y_\beta\right).\tag{4}\]

Es ist hier weiter die Frage, ob die aus (1), (2) bez. (3), (4) entspringende Gruppe linearer \(z_\alpha\)- bez. \(y_\alpha\)-Substitutionen auf die \(X_\alpha\)-Gruppe holoedrisch oder meroedrisch isomorph bezogen ist. Soll letzteres der Fall sein, so muss in der \(G_{n\varphi\psi}\) der modulo \(n\) incongruenten homogenen Modulsubstitutionen eine ausgezeichnete Untergruppe enthalten sein, deren Substitutionen sämtliche \(z_\alpha\) bez. \(y_\alpha\) unverändert lassen. Es folgt aber aus der Eigenart der \(X_\alpha\) (vgl. insbesondere (II) \Go{de-f-II-264}{p. 264} und (3) p. 267\Sic{k234}) leicht, dass diese ausgezeichnete Untergruppe nur aus den Substitutionen \(T^2\) und 1 bestehen kann, und gegenüber \(T^2\) zeigen die \(z_\alpha\), \(y_\alpha\) das nachfolgende Verhalten:
\[(T^2)\quad z_\alpha'=(-1)^{\frac{n+1}{2}}z_\alpha, \quad y_\alpha'=(-1)^{\frac{n-1}{2}}y_\alpha,\]
wie aus ihrer Dimension ohne weiteres folgt. Darin liegt das Resultat: \emph{Ist \(n\) eine ungerade Zahl der Form \(n=4h+1\), so ist die \(z_\alpha\)-Gruppe von der Ordnung \(n\varphi(n)\psi(n)\), die \(y_\alpha\)-Gruppe aber von der Ordnung \(\frac{1}{2}n\varphi(n)\psi(n)\); ist \(n=4h-1\), so haben wir umgekehrt eine \(G_{\frac{1}{2}n\varphi\psi}\) von \(z_\alpha\)-Substitutionen und eine \(G_{n\varphi\psi}\) von \(y_\alpha\)-Substitutionen.} Dass die hier wiederholt auftretende \(G_{\frac{1}{2}n\varphi\psi}\) mit der Gruppe modulo \(n\) unterschiedener nicht-homogener Modulsubstitutionen holoedrisch isomorph ist, brauchen wir kaum noch zu betonen.

Für die Modulformen \(x_\alpha\), \(w_\alpha\) etc. kommen abwechselnd immer wieder dieselben Verhältnisse zu Tage, wie bei \(z_\alpha\) und \(y_\alpha\). Wir brauchen demnach hier, sowie auch sogleich bei geradem \(n\), die soeben ausgesprochenen \NFolio{II}{314}Sätze nicht nochmals für die \(x_\alpha\) etc. besonders zu formulieren.~---

Bei \emph{geradem \(n\)} kennen wir erstlich \emph{das System der \(\frac{n+2}{2}\) Modulformen \((-2)^{\text{ter}}\) Dimension \(z_0,\penalty300  z_1,\penalty300  \ldots,\penalty300  z_{\frac{n}{2}}\) der Stufe \(2n\) bez. \(4n\)} und schreiben aus (12) und (13) \Go{de-f-II-299}{p. 299} unter Rücksichtnahme auf (15) \Go{de-f-II-267}{p. 267} als Wirkung der Substitutionen \(S\), \(T\) auf dieselben ab:
\[(S)\quad z_\alpha'=\varepsilon^{\frac{n}{8}+\frac{\alpha^2}{2}}z_\alpha,\tag{5}\]
\[(T)\quad -\sqrt{n}\cdot z_\alpha'=z_0+(-1)^\alpha z_{\frac{n}{2}}+\sum_{\beta=1}^{\frac{n-2}{2}}(\varepsilon^{\alpha\beta}+\varepsilon^{-\alpha\beta})z_\beta.\tag{6}\]
Daran reiht sich \emph{das System der \(\frac{n-2}{2}\) Grössen \(y_1,\penalty300  y_2,\penalty300  \ldots,\penalty300  y_{\frac{n-2}{2}}\) der Dimension \(-3\) und der Stufe \(2n\) bez. \(4n\),} für welche wir entsprechend das Verhalten finden:
\[(S)\quad y_\alpha'=\varepsilon^{\frac{n}{8}+\frac{\alpha^2}{2}}y_\alpha,\tag{7}\]
\[(T)\quad \sqrt{n}\cdot y_\alpha'=\sum_{\beta=1}^{\frac{n-2}{2}}(\varepsilon^{\alpha\beta}-\varepsilon^{-\alpha\beta})y_\beta.\tag{8}\]
\emph{Hier ist die \(z_\alpha\)-Gruppe stets hemiedrisch, die \(y_\alpha\)-Gruppe aber holoedrisch isomorph auf die Gruppe der \(X_\alpha\)-Substitutionen bezogen.}~---

Unter unseren beiden Arten von Modulsystemen \(z_\alpha\), \(y_\alpha\) sind es namentlich die \(z_\alpha\)-Systeme, welche sich durch ausserordentlich einfache Eigenschaften auszeichnen; wir werden das bei unseren späteren Untersuchungen noch wiederholt erfahren. Dieser Umstand ist wohl namentlich darin begründet, \emph{dass die \(z_\alpha\) im Innern des Polygons \(n^{\text{ter}}\) Stufe nicht nur allenthalben endlich sondern auch von Null verschieden sind,} wie aus ihrer Darstellung durch die \(\vartheta\)-Functionen (cf. Formel (2) \Go{de-f-II-281}{p. 281} und (2) \Go{de-f-II-290}{p. 290}) ohne weiteres hervorgeht. Hierüber hinaus ziehen wir gleich noch für die zu den \emph{ungeraden \(n\)} gehörenden \(z_\alpha\) ein wichtiges Ergebnis aus den in (5) \Go{de-f-II-268}{p. 268} aufgestellten quadratischen Relationen zwischen den \(X_\alpha(u)\). \emph{Indem wir nämlich in den hiermit citierten Formeln \(u=0\) schreiben, ergeben sich biquadratische Relationen, durch welche die \(z_\alpha\) der ungeraden \(n\) an einander geknüpft sind; die allgemeine Gestalt dieser Relationen ist:}
\[\begin{aligned} &z_{\alpha_1+\alpha_2}z_{\alpha_3+\alpha_4}z_{\alpha_2-\alpha_1}z_{\alpha_4-\alpha_3}+z_{\alpha_1+\alpha_3}z_{\alpha_2+\alpha_4}z_{\alpha_3-\alpha_1}z_{\alpha_2-\alpha_4}+\\ &\quad+z_{\alpha_1+\alpha_4}z_{\alpha_2+\alpha_3}z_{\alpha_4-\alpha_1}z_{\alpha_3-\alpha_2}=0. \end{aligned}\tag{9}\] \NFolio{II}{315}Wir werden später wiederholt auf diese Formel zurückkommen und werden in ihr insbesondere für \(n=7\) eben jene biquadratische Gleichung wiedererhalten, durch welche wir in I die bei der siebenten Stufe ausführlich untersuchte Curve 4\textsuperscript{ter} Ordnung der \(z_\alpha\) darstellten (cf. I \Go{de-f-I-701}{p. 701}).

Man könnte nunmehr wieder ganz unabhängig von der functionentheoretischen Bedeutung der \(z_\alpha\), \(y_\alpha\) an die Gestalt der Substitutionen, welche die einzelnen Grössensysteme erleiden, ein\Sic{k235} Reihe von Betrachtungen knüpfen; wir könnten z. B. das in obigen Formeln auftretende \(\varepsilon\) wieder durch \(\varepsilon^p\) ersetzen etc. Wir unterlassen das hier und fügen nur noch ein paar historische Bemerkungen hinzu. Natürlich tritt keine einzige dieser Gruppen als solche in expliciter Gestalt in den älteren Arbeiten auf, da früher der Gruppenbegriff nicht herrschte. Gleichwohl ist zu betonen, dass für die Gruppe der \(\frac{n+1}{2}\) Grössen bei ungeradem \(n\) bereits in \Name{Jacobi}'schen Entwicklungen alle Ansätze beisammen sind; man sehe die „\emph{suite des notices sur les fonctions elliptiques}“ von 1828\Fn{Werke Bd. 1 p. 255 u. f.}, wo Jacobi \(\frac{n+1}{2}\) Grössen \(A_0,\penalty300  A_1,\penalty300  \ldots,\penalty300  A_{\frac{n-1}{2}}\) angiebt, aus denen sich die Wurzeln der Multiplicatorgleichung in einfachster Weise zusammensetzen\Fn{Man sehe für \(n=5\) die Entwicklungen in I \Go{de-f-I-645}{p. 645}, für \(n=7\) aber I \Go{de-f-I-723}{p. 723}.}; aus den bezüglichen Formeln Jacobi's würde man unsere \(y_\alpha\)-Substitutionen der Gestalt nach ohne weiteres entwickeln können\Fn{Vgl. auch die verschiedenen Ausführungen über „Jacobi'sche Gleichungen“ in Ikos. p. 147, 149, 212.}. Dem gegenüber ist die \(z_\alpha\)-Gruppe, in welcher die \emph{Differenzen} \((\varepsilon^\nu-\varepsilon^{-\nu})\) den Typus für die Substitutionscoefficienten abgeben, erst durch Hrn. \Name{Klein} aufgefunden worden. Man bemerke in der That, \emph{dass wir hier für \(n=5\) einfach mit den Ikosaedersubstitutionen zu thun haben} (cf. I \Go{de-f-I-631}{p. 631} (10)), \emph{dass wir andrerseits für \(n=7\) direct auf jene ternären Substitutionen zurückkommen, welche die in} I \emph{untersuchten drei Moduln \(z_\alpha\) der \(7^{\text{ten}}\) Stufe erfahren} (cf. I \Go{de-f-I-705}{p. 705}). Es sind dies die beiden Fälle der in Rede stehenden Substitutionsgruppe der \(z_\alpha\), die sich zuerst dargeboten haben. Dass es aber möglich sei, die Formeln der \(z_\alpha\)-Substitutionen, wie sie von diesen beiden particulären Fällen her bekannt waren, für beliebige ungerade \(n\) zu verallgemeinern (wo alsdann die Gruppe (1), (2) entsprang) wurde von Hrn. \Name{Klein} im Verlaufe der Abhandlung „\emph{Über die Auflösung gewisser Gleichungen vom \(7^{\text{ten}}\) und \(8^{\text{ten}}\) Grade}“ Math. Ann. Bd. 15 (1879) angegeben. Das Substitutionssystem \NFolio{II}{316}der \(X_\alpha\) und damit die Zusammengehörigkeit der Substitutionsgruppen der \(\frac{n+1}{2}\) und \(\frac{n-1}{2}\) Grössen ergab sich alsdann aus der Theorie der Normalcurven. Endlich konnten die bei geradem \(n\) eintretenden \(z_\alpha\)- und \(y_\alpha\)-Gruppen aus den bezüglichen Entwicklungen von Hrn. \Name{Hurwitz}\Fn{Man sehe die \Go{de-f-II-260}{p. 260} genannte Abhandlung.} unmittelbar abgeleitet werden.

\ShortRule
Die Frage, welche sich an die durchlaufenen Entwicklungen unmittelbar anschliesst, ist nun, wie sich die jetzt auf analytischem Wege (nämlich aus ihren Reihenentwicklungen) definierten Moduln \(z_\alpha\), \(y_\alpha\), sowie dann auch weiter die \(x_\alpha\) etc. in den niedersten Fällen \(n\) zu den in I Abschnitt 3 studierten Modulformen dieser Stufenzahlen \(n\) verhalten mögen. Inzwischen schieben wir diese Untersuchung hinaus; denn, obschon namentlich die \(z_\alpha\) überall Modulformen von besonderer Einfachheit sind, so giebt es doch noch andere sehr einfache und demnach besonders wichtige Moduln \(n^{\text{ter}}\) Stufe, deren Kenntnis wir uns jetzt vorab verschaffen wollen.

\clearpage
\UnitStart{2-5-3}{3}{V, 3. Bildung neuer Functionen nter Stufe durch bilineare Verbindungen der Xα}{4}
\NFolio{II}{317}\ChapNo{Drittes Kapitel.}\ChapTitle{Bildung neuer Functionen \(n^{\text{ter}}\) Stufe durch bilineare Verbindungen der \(X_\alpha\).}
Die von den elliptischen Normalcurven gelieferten Functionen \(X_\alpha\) haben wir in erster Linie deshalb betrachtet, um aus ihnen Modulformen \(z_\alpha\), \(y_\alpha\) etc. von einfachem gruppentheoretischen Verhalten abzuleiten. Wir werden jetzt neue Functionen \(n^{\text{ter}}\) Stufe von \(u\), \(\omega_1\), \(\omega_2\) bilden, aus denen wir dann hernach in genau entsprechender Weise Modulformen \(n^{\text{ter}}\) Stufe herstellen. Diese neuen Functionen und Modulformen \(n^{\text{ter}}\) Stufe werden sich in gruppentheoretischer Beziehung aufs directeste an die Grössen des vorigen Kapitels anschliessen, wie denn überhaupt betont sein mag, dass die \(X_\alpha\)-Gruppe in ihrer allgemeinen Gestalt von \Go{de-2-5-2-s11}{§ 11} des vorigen Kapitels, sowie im Anschluss daran die viererlei verschiedenen Gruppengestalten von \Go{de-2-5-2-s12}{§ 12} ebenda hinfort die fundamentalste Rolle spielen werden.

Was die Herstellungsart unserer neuen Functionen angeht, so werden wir dabei nicht etwa aufs neue fremde Hülfsmittel heranholen: die Functionen \(X_\alpha\) sind es vielmehr selbst, welche in eigenartigen \emph{bilinearen} Verbindungen die fraglichen Functionen liefern. Wir werden diese bilinearen Ausdrücke sogleich (in \Go{de-2-5-3-s1}{§ 1}) an ein paar einfachsten Beispielen erläutern, um danach die allgemeine Bildungsweise derselben vorzubringen. Die für diese Entwicklungen in Betracht kommenden Litteraturnachweise werden wir zwischendurch namhaft machen. Wir bemerken jedoch gleich zum voraus, dass die bisherigen \(X_\alpha\) und deshalb auch die \(z_\alpha\), \(y_\alpha\) etc. sich ungezwungen selbst wieder in den Kreis der neuen Grössen einordnen; es handelt sich also im Grunde nur um eine Erweiterung der bisherigen Resultate.

Ein anderer Gesichtspunkt kommt hinzu: Die \emph{analytischen Darstellungen} der \(X_\alpha\), \(z_\alpha\), \(y_\alpha\) etc., wie sie durch die Formeln des vorigen Kapitels gegeben werden, sind noch nicht in solchem Grade durchgebildet, dass sie die einfachste erreichbare Structur aufwiesen. Es ist vielmehr erst in diesem Kapitel, wo wir für die gesamten zu betrachtenden \NFolio{II}{318}Grössen \(n^{\text{ter}}\) Stufe äusserst durchsichtige analytische Bildungsgesetze angeben werden, welche in einer merkwürdigen Beziehung zu den \emph{ganzzahligen binären quadratischen Formen} stehen. Es muss jedoch sogleich gesagt werden, dass diese Beziehung zu den binären quadratischen Formen wesentlich mitbegründet ist durch den particulären Entwicklungsgang, den unsere Darstellung nimmt. In der That würden uns \emph{trilineare} \(X_\alpha\)-Verbindungen in ganz gleicher Weise zu \emph{ternären} quadratischen Formen hinführen u. s. w., wie wir denn auch eine einzelne \(\vartheta\)-Reihe mit den „\emph{unären}“ quadratischen Formen in Beziehung setzen können.

Die allgemeine Frage nach analytischen Bildungsgesetzen der Modulformen ist übrigens noch in mehreren anderen Arten der Behandlung zugänglich, und wir mögen hier die Gelegenheit benutzen, einige historische Bemerkungen in dieser Richtung einzuschalten.

Vor allen Dingen: Während wir hier stets mit Potenzreihen nach \(r\) arbeiten, könnte man auch für die Moduln höherer Stufen solche Entwicklungen nach Teilbruchreihen anstreben, wie wir sie in I \Go{de-f-I-151}{p. 151} für \(g_2\) und \(g_3\) angaben. Wir würden uns so denjenigen Massnahmen annähern, welche Hr. \Name{Poincaré}\Fn{Man sehe die bez. Nachweise in I \Go{de-f-I-762}{p. 762}.} ganz allgemein in der Theorie der automorphen Functionen zur Verwendung bringt. Der Grundgedanke dieser Entwicklungen, etwa für unsere Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe \(\Gamma_{\mu(n)}\) ausgesprochen, ist der folgende: Man wähle eine rationale Form \(F(\omega_1, \omega_2)\) und bilde, allen unendlich vielen Substitutionen \(1,\penalty300  v_1,\penalty300  v_2,\penalty300  \ldots\) der \(\Gamma_{\mu(n)}\) entsprechend, die Ausdrücke \(F(\omega_1, \omega_2)\), \(F(v_1(\omega_1, \omega_2))\), \(F(v_2(\omega_1, \omega_2))\), \(\ldots\). Haben wir \(F(\omega_1, \omega_2)\) so auswählen können, dass die Summe aller dieser Ausdrücke eine absolut convergente Reihe darstellt, die überdies als Function von \(\omega_1\), \(\omega_2\) nicht identisch verschwindet, so wird uns diese Reihe eine Modulform \(n^{\text{ter}}\) Stufe darstellen. --- Diesen Ansatz, der für die allgemeine Theorie der automorphen Functionen von grösster Bedeutung ist, insofern man noch kein anderes durchgreifendes Bildungsgesetz für dieselben besitzt, konnten wir in unserem Falle umgehen, da uns die Theorie der doppeltperiodischen Functionen durchgebildete Hülfsmittel ohne weiteres zur Verfügung stellte. Wir würden eben, um Formeln zu haben, mit denen man bequem rechnen kann, bei allgemeinen Stufenzahlen mit den Poincaré'schen Reihen immer erst noch diejenige Umwandlung in Potenzreihen nach \(r\) vornehmen müssen, welche Hr. \Name{Hurwitz} für die erste Stufe an den speciellen Eisenstein'schen Reihen wirklich vollzogen hat\Fn{Man vgl. den ersten Teil der in I wiederholt genannten Arbeit von Hrn. \Name{Hurwitz} in Bd. 18 der Mathem. Ann. (1881).}.

\NFolio{II}{319}Ferner aber: ist es uns auf irgend welche Weise gelungen, Modulformen \(n^{\text{ter}}\) Stufe zu bilden, so gelingt es leicht, aus ihnen solche Grössen zusammenzusetzen, welche bei den Substitutionen der \(\omega_1\), \(\omega_2\) ihrerseits die Substitutionen der \(X_\alpha\) (oder verwandte Substitutionen) erleiden. Es geschieht dies durch ein einfaches combinatorisches Princip, welches Hr. \Name{Klein} in Bd. 15 der Math. Ann. (1879) aufstellt\Fn{\emph{Ueber die Auflösung gewisser Gleichungen siebenten und achten Grades.}}, und von dem dann auch Hr. \Name{Poincaré} bei seinen allgemeineren Untersuchungen Gebrauch macht\Fn{Acta Mathematica. Bd. 5.}; man hat bei Anwendung desselben nur zuzusehen, dass die entstehenden Ausdrücke nicht identisch verschwinden. Den hiermit bezeichneten Ansatz hat bezüglich der \(X_\alpha\) und verwandter Grössensysteme Hr. \Name{Morera} in Bd. 25 der Math. Ann. verfolgt (1884), indem er als Ausgangsformen \(n^{\text{ter}}\) Stufe die Teilwerte irgendwelcher doppeltperiodischer Functionen wählt\Fn{\emph{Über einige Bildungsgesetze in der Theorie der Teilung und Transformation der elliptischen Functionen.}}. Inzwischen scheint es, dass einige der von ihm aufgebauten Ausdrücke identisch verschwinden; jedenfalls ist die Sache noch nicht so weit entwickelt, dass von hier aus der directe Übergang zu unseren \(X_\alpha\) etc. möglich wäre.

Die mannigfachen Entwicklungen endlich, durch welche Hr. \Name{Kronecker} neuerdings\Fn{Man sehe insbesondere die neueren Bände der Monatsberichte der Berliner Akademie (seit 1885), in welchen Hr. Kronecker die gemeinten Untersuchungen in einer grossen Reihe kleinerer Mitteilungen entwickelt hat, die immer den gleichen Titel „\emph{Zur Theorie der elliptischen Functionen}“ tragen.} die Theorie der Modulfunctionen bereichert hat, können wir leider nur nennen. Dieselben stehen allerdings in unmittelbarster Beziehung zu unserer Gesamtauffassung; indessen würde eine ausführliche Besprechung zu weit von unseren zunächst vorliegenden Zielen ablenken.

\SecHead{\SecMark{2-5-3-s1}{§ 1. Die zwei- und drei-gliedrigen Bilinearverbindungen Bα der Xα}}{§ 1.}{Die zwei- und drei-gliedrigen Bilinearverbindungen \(B_\alpha\) der \(X_\alpha\).}
Da wir weiterhin immer mit den \(X_\alpha\) verschiedener Ordnungen \(n\) zu thun haben, so ist es notwendig, das \(n\) mit in die Bezeichnung der Function \(X_\alpha\) aufzunehmen; wir wollen in diesem Sinne des genaueren \(X_\alpha^{(n)}\) schreiben, so oft es zur Unterscheidung wünschenswert ist.

Wir verstehen jetzt zunächst unter \(n\) eine beliebige \emph{ungerade} Zahl und ziehen die zwei Grössen \(X^{(2)}\), sowie andrerseits die \(2n\) Functionen \(X^{(2n)}\) heran. Wir bilden uns dann den folgenden zweigliedrigen Ausdruck, \NFolio{II}{320}der in jeder dieser beiden Grössenreihen linear und homogen ist:
\[X_0^{(2)}X_{2\alpha}^{(2n)}+X_1^{(2)}X_{2\alpha+n}^{(2n)}.\tag{1}\]
Um an das Wort Bilinearverbindung zu erinnern, bezeichnen wir diesen Ausdruck kurz durch \(B_\alpha\), des genaueren aber (und zum Unterschiede von weiterhin eintretenden Bildungen ähnlicher Art) durch \(B_\alpha^{(2, n)}\). Als Argumente \(\omega_1\), \(\omega_2\) der Grössenreihe \(X^{(2n)}\) denken wir die nämlichen, wie in \(X^{(2)}\). Dagegen ist wünschenswert, das Argument \(u\) in der einen unserer beiden \(X_\alpha\)-Reihen nicht sogleich mit dem Argumente \(u\) in den Grössen des anderen Systems identisch zu setzen. Indem \(B_\alpha\) solchergestalt eine Function der \emph{vier} Grössen \(u_1\), \(u_2\), \(\omega_1\), \(\omega_2\) wird, behalten wir uns eine etwas grössere Beweglichkeit für unsere analytischen Massnahmen vor. Wir können jetzt z. B. gleich \(u_1\) für sich gleich Null setzen und legen also für die nähere Untersuchung die Grössen vor:
\[B_\alpha=z_0X_{2\alpha}^{(2n)}+z_1X_{2\alpha+n}^{(2n)},\tag{2}\]
wo \(z_0\) und \(z_1\) die beiden zu \(n=2\) gehörenden Moduln des vorigen Kapitels sind.

Man überzeuge sich erstlich, \emph{dass es gerade \(n\) unterschiedene Grössen \(B_\alpha\) giebt;} denn indem wir den unteren Index in (2) um \(n\) vermehren, wird nach Formel (I) \Go{de-f-II-264}{p. 264} die Grösse \(B_\alpha\) unverändert bleiben.

Wir untersuchen demnächst, welches Verhalten die \(n\) Grössen \(B_\alpha\) bei der Ausübung der Modulsubstitution \(T\) zeigen. Die Grössen \(z_0\), \(z_1\) substituieren sich hierbei in der folgenden Art:
\[-\sqrt{2}z_0'=z_0+z_1, \quad -\sqrt{2}z_1'=z_0-z_1,\]
während man das Verhalten der \(X^{(2n)}\) aus der Formel (13) \Go{de-f-II-299}{p. 299} abzuschreiben hat, indem man in derselben \(2n\) an Stelle von \(n\) setzt. Es geht demgemäss \(B_\alpha\) durch \(T\) über in
\[B_\alpha'=\frac{1}{2\sqrt{n}}\left\{(z_0+z_1)\sum_{\beta=0}^{2n-1}\varepsilon^{-\alpha\beta}X_\beta^{(2n)}+(z_0-z_1)\sum_{\beta=0}^{2n-1}(-1)^\beta\varepsilon^{-\alpha\beta}X_\beta^{(2n)}\right\},\]
wobei \(\varepsilon\) die gewohnte Bedeutung von \(e^{\frac{2i\pi}{n}}\) hat. Da aber \(n\) ungerade ist, so zieht sich die rechte Seite der letzten Gleichung sofort zusammen in
\[\frac{1}{\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-2\alpha\beta}(z_0X_{2\beta}^{(2n)}+z_1X_{2\beta+n}^{(2n)}),\]
und damit folgt das Ergebnis:
\[(T)\quad B_\alpha'=\frac{1}{\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-2\alpha\beta}B_\beta.\tag{3}\]

\NFolio{II}{321}Bei Ausübung von \(S\) zeigen unsere Grössen \(z\), \(X\) das Verhalten:
\[z_0'=e^{\frac{\pi i}{4}}z_0, \quad z_1'=e^{\frac{3\pi i}{4}}z_1, \quad X_\alpha'^{(2n)}=e^{\frac{\pi i}{4}+\frac{\pi i\alpha^2}{2n}}\cdot X_\alpha^{(2n)}.\]
Man findet also als Wirkung von \(S\) auf die \(B_\alpha\):
\[B_\alpha'=i\varepsilon^{\alpha^2}\cdot z_0X_{2\alpha}^{(2n)}+i^{-n}\varepsilon^{\alpha^2}z_1X_{2\alpha+n}^{(2n)}.\tag{4}\]
\emph{Es wird sich demgemäss \(B_\alpha\) bis auf einen Factor reproducieren, wenn wir über die ungerade Zahl \(n\) jetzt noch die fernere Voraussetzung machen, dass sie von der Form \((4h+3)\) ist;} in der That wird nun
\[(S)\quad B_\alpha'=i\varepsilon^{\alpha^2}B_\alpha.\tag{5}\]

Schon jetzt ist deutlich, dass sich das System der \(B_\alpha\) gegenüber allen Modulsubstitutionen geschlossen linear substituiert. \emph{Wir kommen aber geradezu zur \(X_\alpha\)-Gruppe aus § \(11\) des vorigen Kap., und zwar zur Gruppe mit \(p=2\) zurück, wenn wir die \(B_\alpha\) noch mit dem Factor \(\Delta^{-\frac{1}{4}}\) normieren;} Potenzen der zwölften Wurzel aus \(\Delta\) werden wir ja den Moduln eines einzelnen Systems immer zusetzen dürfen, ohne die wesentliche Eigenschaft eines solchen Systems (sich geschlossen linear zu substituieren) dadurch zu stören. Zum Beleg der ausgesprochenen Behauptung nenne man die normierten \(B_\alpha\) etwa \(\overline{B}_\alpha\), eine Bezeichnung, die wir in der Folge bei ähnlichen Gelegenheiten immer wieder verwenden wollen. Es findet sich alsdann mit Rücksicht auf I \Go{de-f-I-624}{p. 624} (4):
\[\left\{\begin{aligned} (S)\quad \overline{B}_\alpha'&=\varepsilon^{\alpha^2}\overline{B}_\alpha.\\ (T)\quad \overline{B}_\alpha'&=-\frac{i}{\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-2\alpha\beta}\overline{B}_\beta; \end{aligned}\right.\tag{6}\]
das sind aber in der That die Substitutionen (3) \Go{de-f-II-311}{p. 311} für \(n=4h+3\) und \(p=2\). Fassen wir demnach zusammen: \emph{Für alle ungeraden Zahlen \(n\) der Gestalt \(n=4h+3\) erfahren die mit \(\Delta^{-\frac{1}{4}}\) normierten Bilinearverbindungen:}
\[\overline{B}_\alpha^{(2, n)}=B_\alpha^{(2, n)}\cdot\Delta^{-\frac{1}{4}}\tag{7}\]
\emph{die \(X_\alpha\)-Substitutionen mit \(p=2\).}

Wir versuchen nun, ähnliche Entwicklungen mit \emph{drei}gliedrigen \(X_\alpha\)-Verbindungen anzustellen. Zu diesem Ende nehmen wir \(n\) \emph{prim gegen \(3\)} an und bilden uns genau nach Analogie von (1) den Ausdruck:
\[X_0^{(3)}X_{3\alpha}^{(3n)}+X_1^{(3)}X_{3\alpha+n}^{(3n)}+X_2^{(3)}X_{3\alpha+2n}^{(3n)},\tag{8}\]
wobei wir jedoch gleich wieder das Argument \(u_1\) der ersten Grössenreihe \(X_\alpha^{(3)}\) gleich Null setzen. Dann werden, wie wir wissen (\Go{de-f-II-267}{p. 267}), \(X_1^{(3)}\) und \(-X_2^{(3)}\) einander gleich, und zwar gleich der einen, für \(n=3\) \NFolio{II}{322}auftretenden Grösse \(z_1\), während \(X_0\) einfach verschwindet. Es gilt also, die Ausdrücke:
\[B_\alpha=z_1(X_{3\alpha+n}^{(3n)}-X_{3\alpha-n}^{(3n)})\tag{9}\]
der näheren Untersuchung zu unterziehen, \emph{als deren Anzahl man sogleich wieder \(n\) abzählt.}

Die Formeln (1), (2) \Go{de-f-II-313}{p. 313} nehmen für den vorliegenden Fall die einfache Gestalt an:
\[(S)\quad z_1'=\varrho^2z_1, \quad (T)\quad z_1'=z_1,\tag{10}\]
woran wir weiter unten noch ausführlicher zu knüpfen haben. Einstweilen benutzen wir diese Formeln, um das Verhalten der \(n\) Grössen (9) bei \(S\) und \(T\) festzustellen und beginnen wieder mit der letzteren Substitution. Wir mögen zur Abkürzung den numerischen Factor, welcher in den \(X_\alpha\)-Substitutionen \(T\), nämlich in (16) \Go{de-f-II-296}{p. 296} und (13) \Go{de-f-II-299}{p. 299}, rechter Hand vor dem Summenzeichen steht, durch \((n)\) bezeichnen; dann findet man für \(T\):
\[B_\alpha'=(3n)\cdot z_1\cdot\sum_{\beta=0}^{3n-1}\left(e^{-\frac{2i\pi}{3n}(3\alpha+n)\beta}X_\beta^{(3n)}-e^{-\frac{2i\pi}{3n}(3\alpha-n)\beta}X_\beta^{(3n)}\right),\]
was sich sofort zusammenziehen lässt in:
\[B_\alpha'=-(3n)z_1\cdot\sum_{\beta=0}^{3n-1}(\varrho^\beta-\varrho^{-\beta})\cdot\varepsilon^{-\alpha\beta}X_\beta^{(3n)}.\]
Alle Glieder mit durch 3 teilbarem \(\beta\) werden hier verschwinden; die zurückbleibenden \(2n\) Glieder teilen wir in zwei Classen, je nachdem \(\beta\equiv+1\) oder \(\equiv-1\Mod{3}\) ist. Wir bewirken dies dadurch, dass wir einmal \(3\beta+n\), dann aber \(3\beta-n\) an Stelle von \(\beta\) setzen und \(\beta\) hierbei immer ein Restsystem mod. \(n\) durchlaufen lassen. Nehmen wir endlich noch auf die offenbar gültige Gleichung:
\[\varrho^n-\varrho^{-n}=\left(\frac{n}{3}\right)\cdot i\sqrt{3}\tag{11}\]
Rücksicht, so wird die letzte Gleichung übergehen in:
\[B_\alpha'=-\left(\frac{n}{3}\right)i\sqrt{3}\cdot(3n)\sum_{\beta=0}^{n-1}\varepsilon^{-3\alpha\beta}\cdot z_1(X_{3\beta+n}^{(3n)}-X_{3\beta-n}^{(3n)}).\tag{12}\]
Damit ist das Ergebnis gewonnen, dass die in (9) definierten \(B_\alpha\) bei Ausübung von \(T\) die Substitution erfahren:
\[B_\alpha'=-\left(\frac{n}{3}\right)i\sqrt{3}\cdot(3n)\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-3\alpha\beta}B_\beta.\tag{13}\]

Weiter setze man nun erstlich \(n\) als eine \emph{ungerade} Zahl voraus; dann ist:
\NFolio{II}{323}\[(3n)=\frac{i^{\frac{3n-1}{2}}}{\sqrt{3n}}\text{ und also }-\left(\frac{n}{3}\right)i\sqrt{3}\cdot(3n)=(-1)^{\frac{n-1}{2}}\left(\frac{n}{3}\right)\cdot\frac{i^{\frac{n-1}{2}}}{\sqrt{n}},\]
so dass wir mit Rücksicht auf die Formel (11) \Go{de-f-II-306}{p. 306} die Substitution (13) in die fertige Gestalt umzusetzen haben:
\[(T)\quad B_\alpha'=\frac{i^{\frac{n-1}{2}}}{\left(\frac{3}{n}\right)\sqrt{n}}\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-3\alpha\beta}B_\beta.\tag{14}\]
Um gleich die Wirkung der Substitution \(S\) auf die \(B_\alpha\) im Falle eines ungeraden \(n\) festzustellen, haben wir obige Formel (10) sowie andrerseits Formel (15) \Go{de-f-II-296}{p. 296} zu benutzen. Eine leichte Zwischenrechnung ergiebt alsdann:
\[B_\alpha'=\varrho^{2-n}\cdot\varepsilon^{-3\cdot\frac{\alpha(n-\alpha)}{2}}B_\alpha.\]
Um zu den \(X_\alpha\)-Substitutionen und damit zu Grössen \(n^{\text{ter}}\) Stufe zurück zu gelangen, werden wir hier nötigenfalls mit \(\sqrt[3]{\Delta}\) normieren; wir schreiben mit Rücksicht auf I \Go{de-f-I-624}{p. 624} (3):
\[\left.\begin{aligned} \overline{B}_\alpha&=B_\alpha\Delta^{-\frac{1}{3}}&&\text{ für }n\equiv 1\\ \overline{B}_\alpha&=B_\alpha&&\text{ für }n\equiv 2 \end{aligned}\right\}\Mod{3}.\tag{15}\]
\emph{Die somit normierten dreigliedrigen Bilinearverbindungen \(\overline{B}_\alpha^{(3, n)}\) erfahren die \(X_\alpha\)-Substitutionen mit \(p=3\) und bilden als solche ein System von \(n\) Functionen \(n^{\text{ter}}\) Stufe.}

Man specificiere zweitens Formel (13) für \emph{gerade \(n\)}. Da wird
\[-\left(\frac{n}{3}\right)\cdot i\sqrt{3}\cdot(3n)=-i\cdot\frac{-1}{\left(\frac{n}{3}\right)\sqrt{n}},\]
während man andrerseits für die Wirkung von \(S\) auf \(B_\alpha\) leicht berechnet:
\[(S)\quad B_\alpha'=-i\cdot\varrho^{2-n}\cdot\varepsilon^{3\left(\frac{n}{8}+\frac{\alpha^2}{2}\right)}B_\alpha.\]
Zu den Formeln (5) \Go{de-f-II-311}{p. 311} wird man somit zurückgelangen, wenn man folgende Normierungen vornimmt:
\[\left.\begin{aligned} \overline{B}_\alpha&=B_\alpha\Delta^{-\frac{1}{12}}&&\text{ für }n\equiv 1\\ \overline{B}_\alpha&=B_\alpha\Delta^{\frac{1}{4}}&&\text{ für }n\equiv 2 \end{aligned}\right\}\Mod{3}.\tag{16}\]
\emph{Die \(n\) solchergestalt gebildeten Grössen \(\overline{B}_\alpha\) erfahren dann wieder gegenüber den Modulsubstitutionen die \(X_\alpha\)-Substitutionen ihres \(n\) mit \(p=3\).}

Das Grössensystem (15), welches sich auf die ungeraden, durch \NFolio{II}{324}3 nicht teilbaren Zahlen \(n\) bezieht, wurde wesentlich in der hier vorliegenden Gestalt von Hrn. \Name{Klein} in den „Normalcurven“ (man sehe Formel (126) in § 15) eingeführt. Es gelang durch diese \(n\) Grössen die Verallgemeinerung jener Modulsysteme, welche wir in I bei \(n=5\) und \(n=7\) durch \(\mathsf{A}\) bezeichneten, und welche uns seinerzeit die gestaltlich sehr einfachen Resolventen der \(\mathsf{A}\) lieferten. Wir kommen sogleich weiter unten auf diese Gegenstände nochmals zurück. Vorab haben wir auseinander zu setzen, in welcher Weise durch Hrn. \Name{Hurwitz} die in diesem Paragraphen skizzierten Entwicklungen verallgemeinert sind\Fn{Man kann übrigens die bilinearen Verbindungen der \(X_\alpha\), um die es sich hier handelt, auch aus dem allgemeinen combinatorischen Ansatz des Hrn. Klein erhalten, von welchem in der Einleitung zum vorliegenden Kapitel kurz die Rede war. So thut es Hr. \Name{Hurwitz} in seiner ursprünglichen Darstellung, indem er von der Thatsache ausgeht, dass die Substitutionsgruppen der \(X_\alpha^{(3)}\), \(X_\alpha^{(n)}\), \(X_\alpha^{(3n)}\) durch ihre Beziehung auf die Modulgruppe isomorph auf einander bezogen sind. Inzwischen wird hierdurch die wirkliche Berechnung der in Betracht kommenden Bilinearformen in keiner Weise vereinfacht, und wir lassen es also im Texte bei der directen Aufsuchung von Bilinearformen bewenden.}.

\SecHead{\SecMark{2-5-3-s2}{§ 2. Die drei Arten I, II, III von p-gliedrigen Bilinearverbindungen Bα⁽p, ⁿ⁾ der Xα}}{§ 2.}{Die drei Arten I, II, III von \(p\)-gliedrigen Bilinearverbindungen \(B_\alpha^{(p, n)}\) der \(X_\alpha\).}
Bei der Verallgemeinerung der bisherigen Überlegung schlagen wir ein Analogieverfahren ein. Wir verstehen unter \(p\) \emph{irgend eine gegen die Ordnung \(n\) relativ prime Zahl} und schliessen die im vorigen Paragraphen behandelten Werte \(p=2, 3\), sowie endlich auch den Wert \(p=1\) gar nicht aus. Wir holen uns dann die beiden Grössensysteme:
\[X_\alpha^{(p)}(u_1\,|\,\omega_1, \omega_2), \quad X_\beta^{(np)}(u_2\,|\,\omega_1, \omega_2)\tag{1}\]
heran und bilden aus ihnen mit Hrn. \Name{Hurwitz}\Fn{„\emph{Über endliche Gruppen linearer Substitutionen, welche in der Theorie der elliptischen Transcendenten auftreten}“, Math. Ann. Bd. 27 (1885).} den bilinearen Ausdruck:
\[B_\alpha^{(p, n)}=\sum_{\lambda=0}^{p-1}X_\lambda^{(p)}X_{p\alpha+nq\lambda}^{(np)}.\tag{2}\]
Derselbe geht für \(p=2\), \(q=1\), sowie für \(p=3\), \(q=1\) in die Ausdrücke (1) und (8) des vorigen Paragraphen über; im allgemeinen Falle behalten wir uns noch vor, über die ganze Zahl \(q\) zweckmässig zu verfügen. Da man aus (I) \Go{de-f-II-264}{p. 264} sofort \(B_{n+\alpha}=B_\alpha\) folgert, \emph{so ist die Gesamtzahl unterschiedener Grössen \((2)\) gerade wieder \(n\).}

\NFolio{II}{325}Wir gehen nun gleich zur gruppentheoretischen Untersuchung der Grössen (2), und es erledigt sich hier die Substitution \(T\) fast ebenso leicht, wie in den particulären Betrachtungen des \Go{de-2-5-3-s1}{§ 1}. Man hat nach (16) \Go{de-f-II-296}{p. 296} bez. (13) \Go{de-f-II-299}{p. 299}:
\[B_\alpha'=(p)(np)\sum_{\lambda=0}^{p-1}\sum_{\nu=0}^{p-1}\sum_{\mu=0}^{np-1}e^{-\frac{2i\pi}{p}\lambda\nu-\frac{2i\pi}{np}(p\alpha+nq\lambda)\mu}X_\nu^{(p)}X_\mu^{(np)},\]
eine Formel, die man bei etwas anderer Anordnung ihrer rechten Seite sofort in die Gestalt setzt:
\[B_\alpha'=(p)(np)\sum_{\mu, \nu}\left\{\varepsilon^{-\alpha\mu}X_\nu^{(p)}X_\mu^{(np)}\cdot\sum_{\lambda=0}^{p-1}e^{-\frac{2i\pi}{p}(\mu q+\nu)\lambda}\right\}.\]
Alle diejenigen Glieder der Summe über \(\mu\), \(\nu\), für welche \(\mu q+\nu\) nicht \(\equiv 0\Mod{p}\) ist, werden infolge der in diesem Falle verschwindenden Summe über \(\lambda\) zum Ausfall kommen; ist jedoch \(\mu q+\nu\equiv 0\Mod{p}\), so ist die Summe über \(\lambda\) einfach gleich \(p\). Also das Resultat:
\[B_\alpha'=p\cdot(p)(np)\sum_{\mu=0}^{np-1}\varepsilon^{-\alpha\mu}X_{-\mu q}^{(p)}X_\mu^{(np)}.\tag{3}\]
Nun wird offenbar \(\mu\) ein volles Restsystem mod. \(np\) durchlaufen, falls wir \(\mu=p\beta+n\gamma\) schreiben und \(\beta\) ein Restsystem mod. \(n\), \(\gamma\) aber ein solches mod. \(p\) durchlaufen lassen. Substituieren wir aber den so gemeinten Wert von \(\mu\) in (3), so kommt:
\[B_\alpha'=p\cdot(p)(np)\sum_{\beta=0}^{n-1}\left(\varepsilon^{-p\cdot\alpha\beta}\sum_{\gamma=0}^{p-1}X_{-nq\gamma}^{(p)}X_{p\beta+n\gamma}^{(np)}\right).\]
Nun ist es zweckmässig, die ganze Zahl \(q\) prim gegen \(p\) anzunehmen; dann nämlich wird mit \(\gamma\) auch \(\lambda=-nq\gamma\) ein Restsystem mod. \(p\) durchlaufen. Hierbei ist die mod. \(p\) zu \(\lambda\) gehörende Zahl \(\gamma\)
\[\gamma\equiv-\lambda\cdot(nq)^{-1}\Mod{p},\tag{4}\]
so dass sich die letzte Gleichung in die neue Gestalt setzt:
\[B_\alpha'=p\cdot(p)(np)\sum_{\beta=0}^{n-1}\left(\varepsilon^{-p\cdot\alpha\beta}\cdot\sum_{\lambda=0}^{p-1}X_\lambda^{(p)}X_{p\beta-n\lambda\cdot(nq)^{-1}}^{(np)}\right).\]
Der Vergleich mit (2) zeigt, dass die Summe über \(\lambda\) in der letzten Formel direct \(B_\beta^{(p, n)}\) darstellt, \emph{sofern wir uns jetzt entschliessen, für \(q\) eine der Congruenz:}
\[nq^2+1\equiv 0\Mod{p}\tag{5}\] \NFolio{II}{326}\emph{genügende ganze Zahl zu wählen.} Daraufhin liefert in der That die letzte Formel das vorläufige Resultat:
\[(T)\quad B_\alpha'=p\cdot(p)(np)\sum_{\beta=0}^{n-1}\varepsilon^{-p\alpha\beta}B_\beta.\tag{6}\]

Die Bedingung (5), an welche wir fortan die Zahl \(q\) gebunden denken, hat zur Folge, dass unsere allgemeine Erörterung den Fall \(p=3\), wie wir ihn im vorigen Paragraphen behandelten, noch nicht im vollen Umfange umfasst; es ist nämlich für \(q=1\), \(p=3\) zufolge (5) \(n\) als eine Zahl der Gestalt \(n=3h+2\) vorausgesetzt, eine Annahme, die dem vorigen Paragraphen nicht zu Grunde lag. Man bemerkt leicht als Ursache für die grössere Tragweite unserer damaligen Entwicklung, dass wir das Argument \(u_1\) der \(X^{(3)}\) von vornherein mit Null identisch setzten. Dagegen sind die für den Fall \(p=2\) im vorigen Paragraphen erzielten Resultate im vollen Umfange in den jetzigen allgemeinen Entwicklungen einbegriffen; man halte diese Sachlage für die späteren Anwendungen fest.

Sollen wir jetzt gleich in der Discussion des allgemeinen Ansatzes (2) weitergehen, so haben wir hierbei drei Fälle zu unterscheiden, welche genau den drei verschiedenartigen Bilinearverbindungen (9\Sic{k236}), (15), (16) des vorigen Paragraphen entsprechen. Als Verallgemeinerung von (9\Sic{k237}) \Go{de-2-5-3-s1}{§ 1} betrachten wir die \(B_\alpha^{(p, n)}\) von \emph{gerader Gliederanzahl} und als Verallgemeinerungen von (15), (16) \Go{de-2-5-3-s1}{§ 1} die \(B_\alpha^{(p, n)}\) von \emph{ungerader Gliederzahl}, bei denen \(n\) \emph{bez. ungerade oder gerade} ist; wir bezeichnen diese Fälle in der Folge mit I, II, III.

Sei jetzt zunächst:
\[\text{I.}\quad p\equiv 0\Mod{2}, \quad n\equiv 1\Mod{2}.\]

Unter dieser Voraussetzung ist für die Wirkung von \(S\) auf die einzelnen Glieder von \(B_\alpha\) die Formel (12) \Go{de-f-II-299}{p. 299} zu benutzen. Ihrzufolge geht das einzelne dieser Glieder in sich selbst multipliciert mit:
\[e^{\frac{2\pi i}{p}\left(\frac{p}{8}+\frac{\lambda^2}{2}\right)+\frac{2i\pi}{np}\left(\frac{np}{8}+\frac{(p\alpha+nq\lambda)^2}{2}\right)}=i\cdot\varepsilon^{p\cdot\frac{\alpha^2}{2}}\cdot e^{\frac{\lambda^2\pi i}{p}(1+nq^2)}\tag{7}\]
über. Dieser Factor wird aber nur dann von \(\lambda\) unabhängig sein, wenn wir an Stelle von (5) noch genauer schreiben:
\[nq^2+1\equiv 0\Mod{2p}.\tag{8}\]
Setzen wir also voraus, \emph{dass im Falle eines geraden \(p\) die Zahl \(q\) dieser Bedingung gemäss gewählt ist}, was insbesondere zur Folge hat, \emph{dass \(n\) eine ungerade Zahl der Gestalt \(n=4h+3\) sein muss.} Indem weiter der numerische Factor auf der rechten Seite von (6) für unseren vorliegenden \NFolio{II}{327}Fall einfach \(\frac{1}{\sqrt{n}}\) giebt, haben wir zusammenfassend:
\[\left\{\begin{aligned} (S)\quad B_\alpha'&=i\cdot\varepsilon^{-p\cdot\frac{\alpha(n-\alpha)}{2}}B_\alpha,\\ (T)\quad B_\alpha'&=i\cdot\frac{i^{\frac{n-1}{2}}}{\left(\frac{p}{n}\right)\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-p\cdot\alpha\beta}B_\beta. \end{aligned}\right.\tag{9}\]
Den Factor auf der rechten Seite der ersten Gleichung wird man unmittelbar bestätigt finden; für den Factor auf der rechten Seite der Substitution \(T\) müssen wir offenbar zeigen, dass
\[\left(\frac{p}{n}\right)=i^{\frac{n+1}{2}}\tag{10}\]
ist, und dies geschieht in folgender Art: Man verstehe unter \(t\) den grössten ungeraden Teiler von \(p\) und schreibe \(p=2^\nu t\). Da nach (8) offenbar \(-n\) quadratischer Rest von \(t\) ist, so folgt unter Benutzung von (11) \Go{de-f-II-306}{p. 306}:
\[1=\left(\frac{-n}{t}\right)=(-1)^{\frac{t-1}{2}\cdot\frac{n+1}{2}}\left(\frac{t}{n}\right)=\left(\frac{t}{n}\right);\]
daraus ergiebt sich weiter unter Rücksicht auf (10) \Go{de-f-II-306}{p. 306}
\[\left(\frac{p}{n}\right)=\left(\frac{2}{n}\right)^\nu=(-1)^{\nu\cdot\frac{n^2-1}{8}}.\tag{11}\]
Ist jetzt \(\nu>1\), so folgt aus (8) \(n=8h+7\), so dass sich (10) unmittelbar aus (11) bestätigt; zu dem gleichen Resultat gelangt man leicht auch im Falle \(\nu=1\).

Zur Fortschaffung der Factoren \(i\) auf den rechten Seiten von (9) normiere man jetzt noch mit dem reciproken Werte von \(\sqrt[4]{\Delta}\); man findet so das Endergebnis: \emph{Für eine ungerade Zahl \(n\) der Gestalt \(n=4h+3\) bilden die normierten Bilinearverbindungen:}
\[\overline{B}_\alpha=B_\alpha\cdot\Delta^{-\frac{1}{4}}\tag{12}\]
\emph{der geraden Gliederanzahl \(p\) ein System von \(n\) Grössen, das bei Ausübung der Modulsubstitutionen die \(X_\alpha\)-Substitutionen \((3)\) p. \(311\) für \(p=p\) erfährt.}

\ShortRule
\noindent \[\text{II.}\quad p\equiv 1\Mod{2}, \quad n\equiv 1\Mod{2}.\]

Für das Verhalten der einzelnen Glieder von \(B_\alpha\) hat man im vorliegenden Falle II aus (15) \Go{de-f-II-296}{p. 296} das Ergebnis, dass \(X_\lambda^{(p)}X_{p\alpha+nq\lambda}^{(np)}\) bei Ausübung von \(S\) den Factor annimmt:
\[e^{\frac{\pi i}{p}(\lambda^2-\lambda p)+\frac{\pi i}{np}((p\alpha+n\lambda q)^2-np(p\alpha+n\lambda q))}=\varepsilon^{-p\cdot\frac{\alpha(n-\alpha)}{2}},\] \NFolio{II}{328}wie man unter Rücksicht auf (5) leicht feststellt; der auftretende Factor ist also, wie man sieht, von \(\lambda\) unabhängig. Andrerseits liefert der numerische Factor vor dem Summenzeichen (6) den Wert:
\[p\cdot(p)(np)=p\cdot\frac{i^{\frac{p-1}{2}}}{\sqrt{p}}\cdot\frac{i^{\frac{np-1}{2}}}{\sqrt{np}}=(-1)^{\frac{p-1}{2}\cdot\frac{n+1}{2}}\cdot\frac{i^{\frac{n-1}{2}}}{\sqrt{n}}.\]
Aus (5) folgt aber unter Rücksicht auf das verallgemeinerte Reciprocitätsgesetz (11) \Go{de-f-II-306}{p. 306}:
\[1=\left(\frac{-n}{p}\right)=(-1)^{\frac{p-1}{2}}\cdot(-1)^{\frac{p-1}{2}\cdot\frac{n-1}{2}}\left(\frac{p}{n}\right).\]
Benutzen wir dies, \emph{so folgt als Verhalten der \(B_\alpha\) bei \(S\) und \(T\):}
\[\left\{\begin{aligned} (S)\quad B_\alpha'&=\varepsilon^{-p\cdot\frac{\alpha(n-\alpha)}{2}}B_\alpha,\\ (T)\quad B_\alpha'&=\frac{i^{\frac{n-1}{2}}}{\left(\frac{p}{n}\right)\sqrt{n}}\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-p\cdot\alpha\beta}B_\beta. \end{aligned}\right.\tag{13}\]
\emph{Die zum Falle} II \emph{gehörenden \(B_\alpha\) erfahren demnach ohne weitere Normierung die \(X_\alpha\)-Substitutionen \((3)\) p. \(311\) für \(p=p\).}

\ShortRule
\noindent \[\text{III.}\quad p\equiv 1\Mod{2}, \quad n\equiv 0\Mod{2}.\]

Nun sind beide Formeln (15) \Go{de-f-II-296}{p. 296} und (12) \Go{de-f-II-299}{p. 299} bei Untersuchung der Substitution \(S\) zu berücksichtigen. Man wird die Rechnung, deren Resultat wir in Formel (14) angeben, leicht nach dem Muster der voraufgehenden Entwicklungen erledigen. Der Specialwert von \(p\cdot(p)(np)\) im gegenwärtigen Falle ist:
\[p\cdot(p)(np)=-p\cdot\frac{i^{\frac{p-1}{2}}}{\sqrt{p}}\cdot\frac{1}{\sqrt{np}}=i^{\frac{p-1}{2}}\cdot\frac{-1}{\sqrt{n}},\]
und weiter bestätigt man leicht:
\[1=\left(\frac{-n}{p}\right)=(-1)^{\frac{p-1}{2}}\left(\frac{n}{p}\right), \quad (-1)^{\frac{p-1}{2}}=\left(\frac{n}{p}\right).\]
\emph{Als Verhalten der \(B_\alpha\) bei \(S\) und \(T\) ergiebt sich solchergestalt:}
\[\left\{\begin{aligned} (S)\quad B_\alpha'&=(-i)^{\frac{p-1}{2}}\cdot\varepsilon^{p\left(\frac{n}{8}+\frac{\alpha^2}{2}\right)}B_\alpha,\\ (T)\quad B_\alpha'&=(-i)^{\frac{p-1}{2}}\frac{-1}{\left(\frac{n}{p}\right)\sqrt{n}}\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-p\cdot\alpha\beta}B_\beta. \end{aligned}\right.\tag{14}\]
Um zu Grössen \(n^{\text{ter}}\) Stufe zurückzugelangen, ist demnach Normierung mit \(\sqrt{\Delta}\)\Sic{k238} am Platze; \emph{wir werden hier schreiben:}
\NFolio{II}{329}\[\overline{B}_\alpha=B_\alpha\cdot\Delta^{\frac{p-1}{8}};\tag{15}\]
\emph{die so normierten \(\overline{B}_\alpha\) erfahren in der That wieder genau die \(X_\alpha\)-Substitutionen \((5)\) p. \(311\)} mit \(p=p\).~---

Es sind hiermit alle die Grössen, um welche es sich im vorliegenden Kapitel überhaupt handelt, in ihrem gruppentheoretischen Verhalten vollständig charakterisiert. Wir werden nun analytische Darstellungen unserer Grössensysteme studieren, und zwar beginnen wir dabei mit den dreigliedrigen Verbindungen des vorigen Paragraphen, um hernach in gleicher Weise die allgemeinen, jetzt gebildeten Systeme der \(B_\alpha^{(p, n)}\) zu behandeln. Führen wir hier gleich vorläufig ein Hauptergebnis dieser neuen Untersuchungen an: Zuvörderst haben wir (den wechselnden Werten von \(p\) entsprechend) bei jedem einzelnen \(n\) unendlich viele Grössensysteme \(B_\alpha^{(p, n)}\) gebildet: \emph{es wird sich zeigen, dass alle diese, beim Einzelwert \(n\) eintretenden Systeme nur auf eine \Sp{endliche}, mit arithmetischen Mitteln wohlzuumgrenzende Anzahl unterschiedener Functionensysteme zurückkommen.}~---

\SecHead{\SecMark{2-5-3-s3}{§ 3. Analytische Entwicklungen für die Modulformen Aα bei ungeradem gegen 3 primen n}}{§ 3.}{Analytische Entwicklungen für die Modulformen \(\mathsf{A}_\alpha\) bei ungeradem gegen 3 primen \(n\).}
Des leichteren Überblicks wegen beschreiben wir die weiterhin im Laufe dieses Kapitels immer wieder zur Verwendung kommenden Massnahmen zuvörderst an einem speciellen Beispiel und wählen hierzu die bei \emph{ungeradem \(n\) und \(p=3\)} eintretenden \(B_\alpha\), weil dieses Grössensystem besonders wichtig ist. Dabei mögen wir hier die Entwicklung von vornherein insofern particularisieren, dass wir auch \(u_2\), das erste Argument in den \(X^{(3n)}\), mit Null identisch setzen\Fn{Nebenher merken wir uns wenigstens für \(n=1\) die Darstellung der einen hier eintretenden Function \(B(u\,|\,\omega_1,\penalty300  \omega_2)\) an; abgesehen von numerischen Factoren, sowie Wurzeln aus \(\Delta\), erhalten wir aus (3) \Go{de-f-II-277}{p. 277} leicht die Reihenentwicklung: \[\sqrt{\frac{6\pi}{\omega_2}}\cdot e^{\frac{3\eta_2}{2\omega_2}u^2}\cdot\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{(6m+1)^2}{24}}\cos(6m+1)\frac{\pi u}{\omega_2}.\] Hr. \Name{Kiepert} hat diese Reihe zuerst aufgestellt und wiederholt zum Ausgangspunkt ausgedehnter Untersuchungen gemacht; man vergl. \Sp{Crelle's Journal} Bd. 87 p. 213 (1879) oder auch Math. Ann. Bd. 26 p. 408 (1885), man sehe auch „Normalcurven“ § 19.}. Die für \(u_2=0\) aus den normierten Bilinearverbindungen \(B_\alpha^{(3, n)}\) entspringenden Modulfunctionen \(n^{\text{ter}}\) Stufe mögen wir durch \(\mathsf{A}_\alpha\) bezeichnen, wobei wir uns natürlich vorbehalten, die \(\mathsf{A}_\alpha\) des einzelnen Systems, falls es \NFolio{II}{330}zweckmässig erscheint, noch mit einer numerischen Grösse oder auch mit einer Potenz von \(\Delta\) als Factor zu normieren.

Die Werte der noch nicht normierten \(B_\alpha^{(3, n)}\) für \(u_2=0\) sind:
\[z_1^{(3)}(z_{n+3\alpha}^{(3n)}+z_{n-3\alpha}^{(3n)});\tag{1}\]
es ist demgemäss \(\mathsf{A}_{-\alpha}=\mathsf{A}_\alpha\), \emph{und die \(\mathsf{A}_\alpha\) bilden ein System von \(\frac{n+1}{2}\) Moduln \(n^{\text{ter}}\) Stufe.} Die \(\mathsf{A}_\alpha\)-Substitutionen werden somit die Gestalt der unter (3) und (4) \Go{de-f-II-313}{p. 313} mitgeteilten \(y_\alpha\)-Substitutionen haben, nur dass wir hier natürlich den Wert 3 der Zahl \(p\) zu berücksichtigen haben. Um also die Erzeugenden der \(\mathsf{A}_\alpha\)-Gruppe nochmals ausführlich anzugeben, so ist:
\[\left\{\begin{aligned} (S)\quad \mathsf{A}_\alpha'&=\varepsilon^{-3\cdot\frac{\alpha(n-\alpha)}{2}}\mathsf{A}_\alpha,\\ (T)\quad \left(\frac{3}{n}\right)\mathsf{A}_\alpha'&=\frac{i^{\frac{n-1}{2}}}{\sqrt{n}}\left(\mathsf{A}_0+\sum_{\beta=1}^{\frac{n-1}{2}}(\varepsilon^{3\alpha\beta}+\varepsilon^{-3\alpha\beta})\mathsf{A}_\beta\right). \end{aligned}\right.\tag{2}\]
Vorläufig sei bemerkt, dass wir hier für \(n=5\) und \(n=7\) gerade zu den Substitutionen (4) in I \Go{de-f-I-644}{p. 644} bez. (10) in I \Go{de-f-I-725}{p. 725} zurückkommen, wenn wir nur \(2\mathsf{A}_0\) für \(\mathsf{A}_0\) in (2) eintragen; mag diese Bemerkung einstweilen den Gebrauch der Bezeichnung \(\mathsf{A}_\alpha\) rechtfertigen.

Wir gehen nun zu unserem eigentlichen Ziele, analytische Darstellungen für die \(\mathsf{A}_\alpha\) zu entwickeln, müssen jedoch gleich eine allgemeine Bemerkung zur Regelung der Bezeichnungsweise vorausschicken. Die wesentlichsten Bestandteile in den Darstellungen (2) \Go{de-f-II-277}{p. 277} und \Go{de-f-II-287}{p. 287} der \(X_\alpha\) sind eine \(\vartheta\)-Reihe und eine ungerade Potenz von \(\sqrt[8]{\Delta}\), Bestandteile, die nur erst in ihrem Producte \(X_\alpha\) Grössen \(n^{\text{ter}}\) Stufe geben, während jeder einzelne für sich genommen überhaupt nicht eindeutig in den Perioden \(\omega_1\), \(\omega_2\) ist. Nun handelt sich's aber bei unseren \(B_\alpha^{(p, n)}\) immer um quadratische Verbindungen der \(X_\alpha\), in deren analytischem Ausdruck somit nur noch Potenzen von \(\sqrt[4]{\Delta}\) vorkommen. Diese können wir aber, ohne aus dem Bereich \emph{eindeutiger} Modulformen hinauszugehen, fortlassen und erhalten dann infolge des Ausdrucks der rechten Seite von (2) \Go{de-f-II-277}{p. 277} bez. 287, von unwesentlichen Bestandteilen abgesehen, \emph{für \((1)\) das Product zweier \(\vartheta\)-Reihen mit \(\omega_2^{-1}\) multipliciert. Auf diese Grössen \((-1)^{\text{ter}}\) Dimension sollen unsere analytischen Darstellungen immer abzielen}, was sich als zweckmässig erweisen wird. Dieselben sind dann allerdings der \(n^{\text{ten}}\) Stufe, allgemein zu reden, nur erst adjungiert, indem sie erst wieder durch Normierung mit einer ganzen Potenz von \(\sqrt[4]{\Delta}\), gelegentlich auch von \(\sqrt[12]{\Delta}\), in Grössen der \(n^{\text{ten}}\) Stufe \NFolio{II}{331}selbst übergehen; welches aber diese Potenz ist, wird im Einzelfalle unmittelbar evident, wenn wir nur ein einzelnes Glied einer zugehörigen Reihenentwicklung in Bezug auf den Exponenten von \(r\) betrachten.

Für den ersten Factor des Ausdrucks (1) liefert (3) \Go{de-f-II-281}{p. 281} die Reihe:
\[z_1^{(3)}=i\Delta^{-\frac{3}{8}}\cdot\sqrt{\frac{6\pi}{\omega_2}}\sum_{-\infty}^{\infty}(-1)^mr^{\frac{(6m+1)^2}{24}}.\]
Hier können wir aber offenbar auch \((6m-1)\) im Zähler des Exponenten von \(r\) schreiben. Lässt man also \(\eta\) alle ganzen Zahlen der Gestalt \((6m\pm 1)\) durchlaufen, worauf alsdann
\[6m=\eta-\left(\frac{\eta}{3}\right), \quad (-1)^m=(-1)^{\frac{1}{2}\left[\eta-\left(\frac{\eta}{3}\right)\right]}\]
wird, so entspringt für \(z_1^{(3)}\) die Darstellung:
\[z_1^{(3)}\Delta^{\frac{3}{8}}=\frac{i\sqrt{3}}{2}\sqrt{\frac{2\pi}{\omega_2}}\sum(-1)^{\frac{1}{2}\left[\eta-\left(\frac{\eta}{3}\right)\right]}\cdot r^{\frac{\eta^2}{24}}, \quad \eta\equiv\pm 1\Mod{6},\tag{3}\]
wobei \(\eta\) alle ganzen (positiven und negativen) Zahlen zu durchlaufen hat, die mod. 6 der schon in (3) angemerkten Bedingungen\Sic{k239} genügen.

Für das in der Klammer von (1) stehende Binom liefert (3) \Go{de-f-II-281}{p. 281} die Darstellung:
\[\begin{gathered} i\Delta^{\frac{3n}{8}}\cdot(z_{n+3\alpha}^{(3n)}+z_{n-3\alpha}^{(3n)})=\\ =\sqrt{\frac{6n\pi}{\omega_2}}\sum_{m=-\infty}^{\infty}(-1)^{m+\alpha}\left\{r^{\frac{((6m+1)n-6\alpha)^2}{24n}}+r^{\frac{((6m-1)n-6\alpha)^2}{24n}}\right\}. \end{gathered}\]
In ähnlicher Weise wie vorhin schreiben wir nun zur Abkürzung \(\xi\) für \((6m\pm 1)n-6\alpha\), so dass \(\xi\) alle ganzen, den Bedingungen
\[\xi\equiv\pm 1\Mod{6}, \quad \xi\equiv-6\alpha\Mod{n}\tag{4}\]
genügenden Zahlen zu durchlaufen hat. Es wird aber
\[m+\alpha\equiv\frac{\xi\mp n}{2}\equiv\frac{\xi-n\left(\frac{\xi}{3}\right)}{2}, \Mod{2},\]
was man leicht noch überführt in die Gestalt:
\[m+\alpha\equiv\frac{1}{2}\left[\xi-\left(\frac{\xi}{3}\right)\right]+\frac{n-1}{2}, \Mod{2}.\]
Die letzte Gleichung nimmt daraufhin die übersichtliche Gestalt an:
\[\left(\frac{-1}{n}\right)\cdot\frac{i}{\sqrt{3n}}\Delta^{\frac{3n}{8}}\cdot(z_{n+3\alpha}^{(3n)}+z_{n-3\alpha}^{(3n)})=\sqrt{\frac{2\pi}{\omega_2}}\sum(-1)^{\frac{1}{2}\left[\xi-\left(\frac{\xi}{3}\right)\right]}\cdot r^{\frac{\xi^2}{24n}},\tag{5}\]
wobei \(\xi\) den Congruenzen (4) unterworfen ist.

\NFolio{II}{332}Bei der Gestalt von (3) und (5) multiplicieren wir, um Grössen \((-1)^{\text{ter}}\) Dimension zu erhalten, die \(\frac{n+1}{2}\) Ausdrücke (1) mit dem Factor:
\[-\left(\frac{-1}{n}\right)\frac{1}{3\sqrt{n}}(\sqrt[4]{\Delta})^{3\cdot\frac{n+1}{2}}.\]
Die so entspringenden \(\frac{n+1}{2}\) Moduln \((-1)^{\text{ter}}\) Dimension mögen gleich selbst wieder \(\mathsf{A}_\alpha\) heissen, wobei wir ihnen gegenüber die zu Moduln \(n^{\text{ter}}\) Stufe normierten Grössen (1) auch wohl durch \(\overline{\mathsf{A}}_\alpha\) bezeichnen. Mit Rücksicht auf
\[(-1)^{\frac{1}{2}\left[\left(\frac{\xi}{3}\right)+\left(\frac{\eta}{3}\right)\right]}=-\left(\frac{\xi\eta}{3}\right)\]
folgt aus (3) und (5):
\[\mathsf{A}_\alpha=\frac{\pi}{\omega_2}\sum_{\xi, \eta}(-1)^{\frac{\xi+\eta}{2}}\left(\frac{\xi\eta}{3}\right)r^{\frac{\xi^2+n\eta^2}{24n}}.\tag{6}\]
Hier kommt bei der Summation neben \(\xi\), \(\eta\) immer auch noch das Zahlenpaar \(\xi\), \(-\eta\) zur Geltung, die doch beide ein und denselben Betrag für die rechte Seite von (6) liefern; man ziehe deshalb unter beiden Paaren etwa nur dasjenige heran, für welches \(\xi\) mit \(\eta\) mod. 3 congruent ist. Dann wird das Legendre'sche Zeichen unter der Summe (6) einfach gleich 1, es ist aber die rechte Seite dieser Gleichung dann noch mit dem Factor 2 zu versehen. \emph{Als endgültige Darstellungen der \(\mathsf{A}_\alpha\) und also mittelbar auch der in \((1)\) und \((2)\) gemeinten normierten \(\overline{\mathsf{A}}_\alpha\) haben wir so erreicht:}
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi, \eta}(-1)^{\frac{\xi+\eta}{2}}r^{\frac{\xi^2+n\eta^2}{24n}},\tag{7}\]
\emph{wobei \(\xi\) und \(\eta\) alle den Congruenzen:}
\[\xi\equiv-6\alpha\Mod{n}, \quad \xi\equiv\eta\equiv\pm 1\Mod{6}\tag{8}\]
\emph{genügenden Paare ganzer Zahlen durchlaufen sollen.}

In (7) haben wir ein einfachstes Beispiel für eine Art von Reihenentwicklungen vor uns, wie sie in der Folge immer wieder auftreten werden. Als charakteristisches Merkmal dieser Entwicklung sehen wir an, \emph{dass im Zähler des Exponenten von \(r\) eine ganzzahlige binäre quadratische Form (hier die Hauptform) der negativen Determinante \(D=-4n\) steht}\Fn{Über das Auftreten gerade der \emph{binären} quadratischen Formen vgl. man die bereits in der Einleitung zum vorliegenden Kapitel (\Go{de-f-II-318}{p. 318}) gegebenen Bemerkungen.}. Als quadratische Verbindungen von \(\vartheta\)-Reihen werden die in Rede stehenden Potenzentwicklungen \emph{im Bereiche der ganzen} \NFolio{II}{333}\emph{positiven \(\omega\)-Halbebene unbedingt convergent} sein, ein Umstand, den man für die Folge festhalten wolle.

Will man die einzelne Reihe (7) \emph{nach ansteigenden Potenzen} von \(r\) umordnen, so schreibe man:
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{m}\chi(m)r^{\frac{m}{24n}}.\tag{9}\]
Die Summe rechter Hand bezieht sich dabei auf alle diejenigen ganzen Zahlen \(m\), \emph{welche Darstellungen in der Gestalt \(\xi^2+n\eta^2\) durch ganze den Bedingungen \((8)\) genügende Zahlen \(\xi\), \(\eta\) zulassen;} diese Zahlen \(m\) werden offenbar alle gerade und (für die einzelne Reihe) alle unter einander mod. \(24n\) congruent. \emph{Der Entwicklungscoefficient \(\chi(m)\) aber ist eine eindeutig von \(m\) abhängende ganze Zahl, welche durch die Summe}
\[\chi(m)=\sum(-1)^{\frac{\xi+\eta}{2}}, \quad m=\xi^2+n\eta^2\tag{10}\]
\emph{zu definieren ist.} Man hat also folgende arithmetische Erklärung dieser Entwicklungscoefficienten: \emph{Es giebt \(\chi(m)\) den Überschuss der Anzahl derjenigen unter den gekennzeichneten Darstellungen von \(m\), bei welchen \(\xi\) und \(\eta\) mod. \(4\) incongruent sind, über die Anzahl der anderen Darstellungen an}\Fn{Potenzentwicklungen vom Charakter der Reihe (9) bez. (7) hat Hr. \Name{Hurwitz} in die Theorie der Modulfunctionen eingeführt, und zwar zunächst zur Darstellung der Integrale erster Gattung (worauf wir im folgenden Abschnitte eingehen); man vergl. die Note „\emph{Zur Theorie der Modulargleichungen}“ in den Göttinger Nachrichten von 1883. Diese „Potenzreihen mit arithmetischen Coefficienten“ sind hier und in der Folge ganz allgemein vom Herausgeber zur Darstellung ganzer algebraischer Modulformen zur Verwendung gebracht.}.

\SecHead{\SecMark{2-5-3-s4}{§ 4. Analytische Darstellung und Mannigfaltigkeit der im Falle I eintretenden Bα⁽p, ⁿ⁾. Einführung der Xα(u, v)}}{§ 4.}{Analytische Darstellung und Mannigfaltigkeit der im Falle I eintretenden \(B_\alpha^{(p, n)}\). Einführung der \(\mathsf{X}_\alpha(u, v)\)\Fn{Cf. \Name{Hurwitz} l. c. § 12.}.}
Wir unternehmen jetzt, die Untersuchungen des vorigen Paragraphen ganz allgemein für die Bilinearverbindungen des \Go{de-2-5-3-s2}{§ 2} durchzuführen, und beginnen wieder mit dem Falle einer \emph{geraden} Gliederanzahl \(p\). Die in (2) \Go{de-f-II-324}{p. 324} gegebenen \(B_\alpha\) hatten wir für diesen Fall durch Zusatz des reciproken Wertes von \(\sqrt[4]{\Delta}\) zu \(\overline{B}_\alpha\) normiert, und wir erinnern zugleich noch an die Congruenz (8) \Go{de-f-II-326}{p. 326}, welche wir in die Gleichung mit ganzzahligem \(s\) umsetzen mögen:
\[nq^2+1=2ps.\tag{1}\]

Beide \(X_\alpha\)-Systeme, welche die vorliegenden \(B_\alpha\) zusammensetzen, \NFolio{II}{334}gehören geraden Ordnungen an, so dass wir für dieselben die Formel (3) \Go{de-f-II-287}{p. 287} heranzuziehen haben. Die Zähler in den Exponenten von \(r\), welche bei \(X_\lambda^{(p)}\) und \(X_{p\alpha+nq\lambda}^{(np)}\) auftreten, mögen wir gleich abgekürzt bezeichnen; wir schreiben etwa:
\[m_1p-\lambda=M_1, \quad m_2np-p\alpha-nq\lambda=M_2,\tag{2}\]
wobei sich der Summationsbuchstabe \(m_1\) auf die \(X^{(p)}\), \(m_2\) dagegen auf die \(X^{(np)}\) bezieht. Indem wir in entsprechender Schreibweise:
\[e^{\frac{2\pi iu_1}{\omega_2}}=z_1, \quad e^{\frac{2\pi iu_2}{\omega_2}}=z_2\tag{3}\]
setzen, kommt nun durch einfache Ausmultiplication als erster Ausdruck für die normierten \(\overline{B}_\alpha\) der folgende:
\[\frac{1}{p\sqrt{n}}\overline{B}_\alpha=\frac{2\pi}{\omega_2}e^{\frac{p\eta_2}{2\omega_2}(u_1^2+nu_2^2)}\sum_{\lambda, m_1, m_2}r^{\frac{M_1^2n+M_2^2}{2np}}z_1^{M_1}z_2^{M_2};\]
derselbe lässt sich durch einfache Umgestaltung in eine sehr elegante Form überführen.

Zu diesem Ende bemerke man, dass \(M_1\) gerade einfach das System aller (positiven und negativen) ganzen Zahlen \(\eta\) durchläuft; für bestimmtes \(\eta\) ist dann \(\lambda\) (als kleinster, nicht negativer Rest von \(-\eta\) mod. \(p\)), sowie damit auch \(m_1\) eindeutig bestimmt. Andrerseits hat \(M_2\) folgenden Wert:
\[M_2=nq\eta+p(m_2n-\alpha-m_1qn),\]
wobei wir das in die Klammer eingeschlossene Trinom jetzt abgekürzt \(\xi\) nennen; offenbar hat dann \(\xi\) beim einzelnen \(\eta\) noch einfach alle ganzen Zahlen zu durchlaufen, die mod. \(n\) mit \(-\alpha\) congruent sind. Mit Hülfe der neuen Summationsbuchstaben \(\xi\), \(\eta\) hat man:
\[\begin{aligned} M_1^2n+M_2^2&=(p\xi+nq\eta)^2+n\eta^2,\\ M_1^2n+M_2^2&=2p\left(\frac{p}{2}\xi^2+nq\xi\eta+ns\eta^2\right). \end{aligned}\]
Was hier in der letzten Klammer steht, \emph{ist eine ganzzahlige binäre quadratische Form \((P, Q, R)\) der Determinante \(D=-n\);} zufolge (1) ist diese Form \emph{ursprünglich}, und sie hat übrigens einen ungeraden mittleren Coefficienten; wir mögen die fragliche Form fortan abgekürzt durch:
\[f(\xi, \eta)=\frac{p}{2}\xi^2+nq\xi\eta+ns\eta^2\tag{4}\]
bezeichnen.

Zur Erzielung einer weiteren Vereinfachung unterziehen wir jetzt die \(u_1\), \(u_2\) einer linearen Transformation, indem wir setzen:
\NFolio{II}{335}\[u_1=u+\frac{nq}{p}v, \quad u_2=-\frac{v}{p}.\tag{5}\]
Dann wird offenbar:
\[\frac{p}{2}(u_1^2+nu_2^2)=f(u, v), \quad M_1u_1+M_2u_2=\eta u-\xi v.\]
Indem wir die gewonnenen Ausdrücke in obige vorläufige Darstellung von \(\overline{B}_\alpha\) eintragen, kommt eine Gestalt dieser Darstellung, welche an die bilineare Verbindung der \(X_\alpha\) gar nicht mehr erinnert. Um dem zu entsprechen, führe man die neue Bezeichnung ein:
\[B_\alpha^{(p, n)}(u_1, u_2\,|\,\omega_1, \omega_2)=p\sqrt{n}\cdot\mathsf{X}_\alpha^{(p, n)}(u, v\,|\,\omega_1, \omega_2).\text{\Sic{k240}}\tag{6}\]
\emph{Als endgültige analytische Darstellung unserer Grössensysteme mit geradem \(p\) erhalten wir solcherweise:}
\[\mathsf{X}_\alpha(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{\omega_2}f(u, v)}\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}e^{\frac{2\pi i}{\omega_2}(\eta u-\xi v)},\tag{7}\]
\emph{wobei sich die Summation auf alle ganzzahligen, allein der Bedingung:}
\[\xi\equiv-\alpha\Mod{n}\tag{8}\]
\emph{genügenden Combinationen \(\xi\), \(\eta\) bezieht.}

In (7) haben wir ein Resultat erreicht, das sich der Qualität nach unmittelbar an die Formel (7) des vorigen Paragraphen anschliesst. Indessen haben wir hier doch sehr viel allgemeinere Verhältnisse, insofern die drei ganzen Zahlen \(p\), \(q\), \(s\), abgesehen davon, dass die erste gerade sein muss, einzig der Bedingung (1) zu genügen haben. Es kann geradezu \emph{jeder} Classe ursprünglicher Formen
\[(P, Q, R)\text{ mit }D=Q^2-4PR=-n\tag{9}\]
eine Form \(f(\xi, \eta)\) unserer Gestalt (4) entnommen werden. In der That hat es nach bekannten Sätzen der Arithmetik\Fn{Cf. \Name{Dirichlet-Dedekind}, 3. Aufl. p. 232.} keine Schwierigkeit, der einzelnen Classe eine Form (9) zu entnehmen, deren erster Coefficient relativ prim gegen \(n\) ist. Von ihr gehe man dann durch Ausübung von \(S^\nu\) zur äquivalenten Form:
\[(P', Q', R')=(P, 2\nu P+Q, \nu^2P+\nu Q+R)\tag{10}\]
und bestimme \(\nu\) derart, dass \(Q'\) durch \(n\) teilbar wird, worauf dann auch \(R'\) ein Multiplum von \(n\) ist. Daraufhin schreibe man:
\[2P'=p, \quad \frac{Q'}{n}=q, \quad \frac{R'}{n}=s\]
und hat in der That eine für (7) brauchbare Form \(f(\xi, \eta)\) erreicht.

Um bei dieser Sachlage die Gesamtmannigfaltigkeit der bei vorliegendem \(n=4h+3\) eintretenden Functionensysteme (7) zu begreifen, \NFolio{II}{336}haben wir das gegenseitige Verhältnis solcher zwei Systeme zu betrachten, die zu äquivalenten Formen \(f\) und \(f'\) gehören. Hierbei müssen wir vorab die Äquivalenz dieser beiden Formen \(f\) und \(f'\) gesondert untersuchen; denn es handelt sich hier nicht um eine Äquivalenz schlechtweg, sondern (infolge der particulären Gestalt (4) unserer Formen) um eine relative Äquivalenz bezüglich einer gewissen Congruenzgruppe \(n^{\text{ter}}\) Stufe. Um nicht mit der Bezeichnung des unteren Index \(\alpha\) in (7) zu collidieren, benennen wir die vier Coefficienten einer Modulsubstitution \(V\) durch lateinische Buchstaben, was natürlich nur vorübergehend der Fall sein soll. Die Äquivalenz der Form \(f'=(\frac{1}{2}p', nq', ns')\) mit \(f\) wird alsdann zum Ausdruck gebracht durch die Formeln:
\[\left\{\begin{aligned} \tfrac{1}{2}p' &= \tfrac{1}{2}pa^2+nqac+nsc^2, \\ nq' &= pab+nq(ad+bc)+2nscd, \\ ns' &= \tfrac{1}{2}pb^2+nqbd+nsd^2. \end{aligned}\right. \tag{11}\]
Für die Substitution \(V\) folgert man hieraus sofort, dass \(b\equiv 0\Mod{n}\) die hinreichende und notwendige Bedingung zum Bestehen der Gleichungen (11) ist; also das Resultat: \emph{Die relative Äquivalenz unserer Formen \(f\) wird durch die Substitutionen \(V\) der durch \(b\equiv 0\Mod{n}\) definierten Congruenzgruppe \(\Gamma_{\psi(n)}\) der \(n^{\text{ten}}\) Stufe vermittelt.}

Man wähle nun eine beliebige Substitution \(V\) mit \(b\equiv 0\Mod{n}\) wirklich aus und setze daraufhin, indem man vor allem die \(u\), \(v\) mit \(\xi\), \(\eta\) cogredient annimmt:
\[\left\{\begin{aligned} \xi' &= a\xi+b\eta, \quad \eta'=c\xi+d\eta, \\ u' &= au+bv, \quad v'=cu+dv. \end{aligned}\right. \tag{12}\]
Wir schreiben in Anlehnung an (11) sodann \(f(\xi', \eta')=f'(\xi, \eta)\) und merken an:
\[\eta'u'-\xi'v'=\eta u-\xi v. \tag{13}\]
Unter Benutzung der Summationsbuchstaben \(\xi'\), \(\eta'\) bilde man genau nach der Vorschrift (7) bez. (8)
\[\mathsf{X}_{a\alpha}(u', v')=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{\omega_2}f(u', v')}\sum_{\xi', \eta'}e^{\frac{f(\xi', \eta')}{n}}e^{\frac{2\pi i}{\omega_2}(\eta'u'-\xi'v')}\text{\Sic{k241}} \tag{14}\]
mit der Summationsbedingung:
\[\xi'\equiv -a\alpha\Mod{n} \tag{15}\]
und benenne übrigens das zur quadratischen Form \(f'\) gehörende Functionssystem (7) durch \(X_\alpha'\)\Sic{k242}. Formel (14) schreibt sich unter Rücksicht auf (12) und (13) um in:
\NFolio{II}{337}\[\mathsf{X}_{a\alpha}(u', v')=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{\omega_2}f'(u, v)}\sum_{\xi, \eta}r^{\frac{f'(\xi, \eta)}{n}}e^{\frac{2\pi i}{\omega_2}(\eta u-\xi v)}, \tag{16}\]
während entsprechend die Congruenz (15) zu transformieren ist in:
\[\xi'=a\xi+b\eta\equiv a\xi\equiv -a\alpha, \quad \xi\equiv -\alpha\Mod{n}. \tag{17}\]
\emph{Der Vergleich mit} (7) \emph{und} (8) \emph{giebt somit das wichtige Resultat:}
\[\mathsf{X}_\alpha'(u, v)=\mathsf{X}_{a\alpha}(au+bv, cu+dv). \tag{18}\]

Der wesentliche Zweck, zu welchem wir die \(\mathsf{X}_\alpha(u, v)\) späterhin brauchen werden, ist der, dass wir (gerade wie oben bei den \(X_\alpha\) selbst) \(\mathsf{X}_\alpha\) in eine Reihe nach ansteigenden Potenzen von \(u\) und \(v\) entwickeln und die dabei auftretenden Entwicklungscoefficienten als Modulformen \(n^{\text{ter}}\) Stufe einführen wollen. Die Glieder \(\varkappa^{\text{ter}}\) Dimension liefern beim einzelnen \(\alpha\), wie man sieht, \(\varkappa+1\) Moduln, und nun ist sofort evident, dass dieselben eine lineare homogene Substitution erfahren, wenn wir \(u\) und \(v\) linear transformieren. Auf eine derartige Substitution kommt also, abgesehen von einer Permutation der unteren Indices \(\alpha\), der Übergang von den \(\mathsf{X}_\alpha\) zu \(\mathsf{X}_\alpha'\) hinaus; wir werden im Sinne unserer späteren Entwicklungen den so charakterisierten Übergang als irrelevant und demgemäss die \(\mathsf{X}_\alpha'\) von den \(\mathsf{X}_\alpha\) nur als unwesentlich verschieden ansehen. Indem aber weiter ein gleichzeitiger Zeichenwechsel von \(\eta\) und \(u\) von (7) aus gleichfalls auf kein wesentlich neues \(\mathsf{X}_\alpha\) führt, haben wir als wichtiges Resultat erhalten: \emph{Die Gesamtzahl wesentlich verschiedener bei \(n=4h+3\) auftretender Grössensysteme \(\mathsf{X}_\alpha\) ist sicher nicht grösser als die Anzahl ambiger Classen ursprünglicher Formen \((P, Q, R)\) der Determinante \(D=-n\), vermehrt um die halbe Anzahl der nicht-ambigen Classen dieser Art.}

Wir haben diesen Satz indirect formuliert, weil wir hier ja noch keineswegs haben beweisen können, dass die zu verschiedenen Formclassen gehörenden Grössensysteme \(\mathsf{X}_\alpha\) nun auch thatsächlich wesentlich verschieden sind. Jedenfalls aber hat der bilineare Process des \Go{de-2-5-3-s2}{§ 2} für die geraden \(p\) wirklich zu einem endlichen, für die Einzelwerte \(n\) leicht zu erschöpfenden Kreise von Systemen \(\mathsf{X}_\alpha\) hingeführt. Untersuchen wir nun, ob ähnliche Verhältnisse auch in den beiden Fällen ungerader \(p\) vorliegen!

\SecHead{\SecMark{2-5-3-s5}{§ 5. Analytische Darstellungen der in den Fällen II, III auftretenden Bα bez. Xα(u, v)}}{§ 5.}{Analytische Darstellungen der in den Fällen II, III auftretenden \(B_\alpha\) bez. \(\mathsf{X}_\alpha(u, v)\)\Fn{Cf. \Name{Hurwitz} l. c. § 10 und 14.}.}
Der analytische Teil der eben beschriebenen Untersuchungen überträgt sich auf die beiden Fälle II und III des \Go{de-2-5-3-s2}{§ 2} ohne Mühe. Man \NFolio{II}{338}kleide hier gleich die in Kraft tretende Congruenz (5) \Go{de-f-II-325}{p. 325} in die Gestalt:
\[nq^2+1=ps \tag{1}\]
und bemerke übrigens vorab, dass die Vermehrung von \(q\) um \(p\) die Functionen \(B_\alpha\) in keiner Weise modificiert, was man mit Hülfe von (I) \Go{de-f-II-264}{p. 264} am Ausdruck (2) \Go{de-f-II-324}{p. 324} der \(B_\alpha\) sofort verificiert. Wir machen hiervon dahingehend Gebrauch, dass wir \(q\) stets mod. 2 mit \(n\) congruent wählen: \emph{es ist also \(q\) im Falle II eine ungerade, im Falle III aber eine gerade Zahl.} Wir behandeln nun beide Fälle gesondert und beginnen mit:
\[\text{II.}\quad p\equiv 1\Mod{2}, \quad n\equiv q\equiv 1\Mod{2}.\]

Hier tritt sowohl für \(X^{(p)}\) wie \(X^{(np)}\) die Formel (3) \Go{de-f-II-277}{p. 277} in Kraft; wir gebrauchen als bezügliche Summationsbuchstaben \(m_1\) und \(m_2\) und benutzen \(z_1\) und \(z_2\) wieder in der Bedeutung (3) \Go{de-2-5-3-s4}{§ 4}. Die Zähler in den Exponenten von \(r\) in den Reihen für \(X_\lambda^{(p)}\), \(X_{p\alpha+qn\lambda}^{(np)}\) werden jetzt:
\[M_1=(2m_1+1)p-2\lambda, \quad M_2=(2m_2+1)pn-2p\alpha-2nq\lambda, \tag{2}\]
und wir erhalten durch leichte Rechnung:
\[\begin{aligned} &\frac{1}{p\sqrt{n}}(\sqrt[4]{\Delta})^{p\cdot\frac{n+1}{2}}B_\alpha= \\ &=\frac{2\pi}{\omega_2}e^{\frac{p\eta_2}{2\omega_2}(u_1^2+nu_2^2)}\sum_{\lambda, m_1, m_2}(-1)^{\alpha+m_1+m_2}r^{\frac{nM_1^2+M_2^2}{8np}}z_1^{\frac{M_1}{2}}z_2^{\frac{M_2}{2}}, \end{aligned} \tag{3}\]
wobei sich die Summe über \(\lambda\) auf die Zahlen \(0,\penalty300  1,\penalty300  \cdots,\penalty300  p-1\) bezieht, während \(m_1\) und \(m_2\) unabhängig von einander alle ganzen Zahlen durchlaufen.

Wir gehen nun genau wie vorhin weiter und bemerken zunächst, dass \(M_1\) offenbar gerade einfach das System aller \emph{ungeraden} ganzen Zahlen \(\eta\) durchläuft. Mit gegebenem \(\eta\) sind dann wieder \(\lambda\) und \(m_1\) fest bestimmt, während
\[M_2=nq\eta+2p\left(m_2n-m_1nq+n\frac{1-q}{2}-\alpha\right)\]
wird; die hier in der Klammer eingeschlossene ganze Zahl, die wir wieder \(\xi\) nennen, hat dann bei stehendem \(\eta\) noch alle ganzen, der Bedingung \(\xi\equiv -\alpha\Mod{n}\) genügenden Zahlwerte anzunehmen. Wir wollen also in (3), um es nochmals zusammenzufassen, eintragen:
\[M_1=\eta, \quad M_2=nq\eta+2p\xi, \tag{4}\]
wobei die den \(\eta\), \(\xi\) aufzuerlegenden Bedingungen sind:
\[\eta\equiv 1\Mod{2}, \quad \xi\equiv -\alpha\Mod{n}. \tag{5}\]

\NFolio{II}{339}Der erste Schritt bei der daraufhin an der Formel (3) zu vollziehenden Umgestaltung ist, dass wir mit Rücksicht auf (1):
\[nM_1^2+M_2^2=2p\cdot f(\xi, \eta) \tag{6}\]
setzen, wo \(f(\xi, \eta)\) eine abgekürzte Bezeichnung ist für die binäre quadratische Form:
\[f(\xi, \eta)=2p\xi^2+2nq\xi\eta+\frac{ns}{2}\eta^2. \tag{7}\]

Auf der anderen Seite unterziehen wir wieder \(u_1\), \(u_2\) einer linearen Transformation, nämlich:
\[u_1=u+\frac{nq}{2p}v, \quad u_2=-\frac{v}{2p}, \tag{8}\]
und finden daraufhin:
\[M_1u_1+M_2u_2=\eta u-\xi v. \tag{9}\]

Endlich ist aber hier noch auf das Vorzeichen des einzelnen Gliedes der Summe (3) Rücksicht zu nehmen. In diesem Betracht folgern wir aus (2) unter Rücksicht auf die Bedingungen II leicht:
\[pM_1+npM_2\equiv 2(\alpha+m_1+m_2)+2, \Mod{4},\]
während man aus (4) berechnet:
\[pM_1+npM_2\equiv p\eta+pq\eta+2n\xi\equiv 2\xi+q+1, \Mod{4}.\]
Durch Combination dieser beiden Congruenzen folgt also:
\[\alpha+m_1+m_2\equiv\xi+\frac{q-1}{2}, \Mod{2}. \tag{10}\]

Um die \(B_\alpha\) wieder zu Functionen \((-1)^{\text{ter}}\) Dimension von \(u\), \(v\), \(\omega_1\), \(\omega_2\) zu normieren, schreiben wir jetzt:
\[\left(\frac{-1}{q}\right)\frac{1}{p\sqrt{n}}B_\alpha\cdot(\sqrt[4]{\Delta})^{p\cdot\frac{n+1}{2}}=\mathsf{X}_\alpha(u, v\,|\,\omega_1, \omega_2). \tag{11}\]
Indem wir dann die in (6), (9) und (10) vorbereitete Rechnung zusammenfassen, \emph{kommt als endgültige analytische Darstellung der \(\mathsf{X}_\alpha\) und also mittelbar auch der \(B_\alpha\) im Falle} II \emph{die folgende:}
\[\mathsf{X}_\alpha(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u, v)}\sum_{\xi, \eta}(-1)^\xi r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}, \tag{12}\]
\emph{wobei die Congruenzen} (5) \emph{als Summationsbedingungen in Kraft treten.} Diese Formel schliesst sich gestaltlich offenbar genau an die Formel (7) des vorigen Paragraphen an.

Wir erledigen endlich den Fall:
\[\text{III.}\quad p\equiv 1\Mod{2}, \quad n\equiv q\equiv 0\Mod{2},\]
wo die Formeln (3) \Go{de-f-II-277}{p. 277} und (3) \Go{de-f-II-287}{p. 287} neben einander zu verwenden sind. Hier ist zu setzen:
\NFolio{II}{340}\[M_1=(2m_1+1)p-2\lambda, \quad M_2=m_2np-p\alpha-nq\lambda, \tag{13}\]
worauf wir alsdann in üblicher Weise den Ansatz erhalten:
\[\begin{aligned} &\frac{i}{p\sqrt{n}}B_\alpha\cdot(\sqrt[4]{\Delta})^{\frac{p-1}{2}}= \\ &=\frac{2\pi}{\omega_2}e^{\frac{p\eta_2}{2\omega_2}(u_1^2+nu_2^2)}\sum_{\lambda, m_1, m_2}(-1)^{\lambda+m_1}r^{\frac{nM_1^2+4M_2^2}{8np}}z_1^{\frac{M_1}{2}}z_2^{M_2}. \end{aligned} \tag{14}\]
Man schreibe weiter:
\[M_1=\eta, \quad 2M_2=nq\eta+2p\xi \tag{15}\]
und zeigt wie vorhin ohne Mühe, dass wir gerade alle Glieder der Reihe (14) erhalten, wenn wir für \(\xi\), \(\eta\) alle, den Bedingungen (5) genügenden ganzzahligen Combinationen nehmen. Aus den beiden Gestalten (13) und (15) von \(M_1\) zieht man leicht noch die Folgerung:
\[\lambda+m_1\equiv\frac{\eta-1}{2}+\frac{p-1}{2}, \Mod{2},\]
während die Gleichungen (7) und (8) zur Definition der Form \(f\) und der Variabelen \(u\), \(v\) für den vorliegenden Fall unverändert bestehen bleiben sollen. Wenn wir endlich noch:
\[\left(\frac{-1}{p}\right)\frac{i}{p\sqrt{n}}B_\alpha\cdot(\sqrt[4]{\Delta})^{\frac{p-1}{2}}=\mathsf{X}_\alpha(u, v\,|\,\omega_1, \omega_2) \tag{16}\]
setzen, so ist folgendes das Resultat unserer Rechnung: \emph{Im Falle} III \emph{ist die endgültige Darstellung der \(\mathsf{X}_\alpha\) und somit auch der \(B_\alpha\) gegeben durch:}
\[\mathsf{X}_\alpha(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}\cdot f(u, v)}\sum_{\xi, \eta}(-1)^{\frac{\eta-1}{2}}r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}, \tag{17}\]
\emph{wobei sich die Summation auf alle, den Bedingungen} (5) \emph{genügenden ganzzahligen Combinationen \(\xi\), \(\eta\) bezieht.}

An die jetzt beendete analytische Untersuchung schliessen sich nun wieder, wie in \Go{de-2-5-3-s4}{§ 4}, arithmetische Betrachtungen, welche zum Ziele haben, die Gesamtheit der beim einzelnen \(\varkappa\)\Sic{k243} eintretenden Functionensysteme unserer Art zu umgrenzen. Diese Untersuchung gestaltet sich hier etwas umständlicher, insofern sich nämlich für die Fälle II und III im Grunde die nämlichen arithmetischen Complicationen einstellen, denen wir seinerzeit beim Übergang von der Transformation erster Stufe zu derjenigen höherer Stufen begegneten. Wir müssen dieserhalb schrittweise vorwärtsgehen und handeln zuvörderst von den im Falle II und III eintretenden quadratischen Formen \(f(\xi, \eta)\) und ihrer relativen Äquivalenz.

\NFolio{II}{341}\SecHead{\SecMark{2-5-3-s6}{§ 6. Untersuchung der in den Fällen II und III eintretenden quadratischen Formen f(ξ, η) und ihrer relativen Äquivalenz}}{§ 6.}{Untersuchung der in den Fällen II und III eintretenden quadratischen Formen \(f(\xi, \eta)\) und ihrer relativen Äquivalenz.}
In den beiden Fällen II und III wurde die Geichung\Sic{k244}
\[nq^2+1=ps \tag{1}\]
zu Grunde gelegt, so dass die binäre quadratische Form:
\[f(\xi, \eta)=2p\xi^2+2nq\xi\eta+\frac{ns}{2}\eta^2 \tag{2}\]
vor allen Dingen stets \emph{ganzzahlig} ist; denn für II, wo \(n\) ungerade ist, wurde ja auch \(q\) ungerade gewählt, so dass \(s\) durch 2 teilbar ist. Der mittlere Coefficient von \(f\) ist gegenwärtig eine gerade Zahl; man könnte demnach die Theorie der quadratischen Formen \((a, b, c)\) in der Gauss'schen Gestalt in Anwendung bringen, wo dann \(f\) die Determinante \(D=-n\) aufweisen würde. Inzwischen ist es der Gleichmässigkeit halber erwünscht, bei den Formen \((P, Q, R)\) zu verbleiben, \emph{so dass die Form \(f(\xi, \eta)\) eine solche der Determinante \(D=-4n\) wird.}

Da \(p\) ungerade und zufolge (1) relativ prim gegen \(n\) und \(q\) ist, so ist die Form (2) entweder ursprünglich oder sie hat den Teiler 2, je nachdem \(ns\) das Doppelte einer ungeraden Zahl oder durch 4 teilbar ist. Im Falle II ist \(s\) mod. 4 mit \((n+1)\) congruent; es folgt also im speciellen: \emph{Im Falle der ungeraden \(n\) ist \(f(\xi, \eta)\) ursprünglich oder vom Teiler \(2\), je nachdem \(n\) mod. \(4\) mit \(1\) oder \(3\) congruent ist.} Da weiter \(s\) für III ungerade ist, \emph{so wird im Falle der geraden \(n\) die Form} (2) \emph{ursprünglich oder vom Teiler \(2\) sein, je nachdem \(n\) mod. \(4\) mit \(2\) oder \(0\) congruent ist.} Natürlich geben die Formen vom Teiler 2 durch 2 gehoben allemal ursprüngliche Formen der Determinante \(D=-n\).

Hiernächst handeln wir von der relativen Äquivalenz der Formen (2) und gehen etwa durch Ausübung der Substitution:
\[(V)\quad \xi'=a\xi+b\eta, \quad \eta'=c\xi+d\eta \tag{3}\]
zur äquivalenten Form \(f'\) mit den Zahlen \(p'\), \(q'\), \(s'\) und übrigens von der Gestalt (2) über. Es ist alsdann, ausführlich geschrieben:
\[\left\{\begin{aligned} 2p' &= 2pa^2+2nqac+\frac{ns}{2}c^2, \\ nq' &= 2pab+nq(ad+bc)+\frac{ns}{2}cd, \\ \frac{ns'}{2} &= 2pb^2+2nqbd+\frac{ns}{2}d^2, \end{aligned}\right. \tag{4}\]
und es gilt jetzt, gerade wie im Falle I des \Go{de-2-5-3-s4}{§ 4} (\Go{de-f-II-336}{p. 336}), die zum Bestehen dieser drei Gleichungen notwendigen Bedingungen für die Substitution \NFolio{II}{342}\(V\) zu entwickeln. Hierbei müssen wir auf unsere Fallunterscheidung zurückkommen und setzen erstlich wieder:
\[\text{II.}\quad p\equiv 1\Mod{2}, \quad n\equiv q\equiv 1\Mod{2}.\]

Da \(p'\) prim gegen \(n\) sein soll, so muss das Gleiche von der Zahl \(a\) gelten, und somit verlangt die zweite Gleichung (4), dass \(b\equiv 0\Mod{n}\) sei. Dies ist aber im allgemeinen noch nicht hinreichend. Damit nämlich \(p'\) ungerade wird, ist mit Rücksicht auf die offenbar bestehende Congruenz \(s\equiv p(n+1)\Mod{8}\), erforderlich und hinreichend, dass
\[2a^2+2ac+\frac{n+1}{2}c^2\equiv 2, \Mod{4} \tag{5}\]
erfüllt ist. Ist nun \(n=8h+3\), so besteht (5) für den ersten und dritten Coefficienten \(a\), \(c\) jeder Substitution \(V\); ist jedoch \(n=4h+1\) oder \(8h+7\), so muss, wie man leicht sieht, \(c\) eine gerade Zahl sein. Hiermit werden dann zugleich auch die zweite und dritte Gleichung (4) in richtiger Weise erfüllt. Durch \(c\equiv 0\Mod{2}\) ist aber eine wohlbekannte Congruenzgruppe \(\Gamma_3\) zweiter Stufe charakterisiert, welche mit der durch \(b\equiv 0\Mod{n}\) bestimmten \(\Gamma_{\psi(n)}\) eine Untergruppe \(\Gamma_{3\psi(n)}\) gemein hat. Wir haben demnach das Resultat: \emph{Für \(n=8h+3\) bilden die Substitutionen \(V\), welche die relative Äquivalenz von \(f\) und \(f'\) vermitteln, die durch \(b\equiv 0\Mod{n}\) definierte \(\Gamma_{\psi(n)}\) der \(n^{\text{ten}}\) Stufe; für \(n=4h+1\) oder \(n=8h+7\) dagegen bilden diese Substitutionen \(V\) die durch \(b\equiv 0\Mod{n}\), \(c\equiv 0\Mod{2}\) bezeichnete \(\Gamma_{3\psi(n)}\) der \(2n^{\text{ten}}\) Stufe.}

Ein wenig umständlicher gestaltet sich die Erledigung des Falles
\[\text{III.}\quad p\equiv 1\Mod{2}, \quad n\equiv q\equiv 0\Mod{2}.\]
Man benenne hier durch \(v\) diejenigen unter den Substitutionen \(V\), welche \emph{gerades} \(c\) haben und bestimme zuvörderst die von den \(v\) gebildete Untergruppe. Wir sagen gleich, dass diese Untergruppe durch:
\[2b\equiv 0\Mod{n}, \quad c\equiv\frac{4b}{n}\Mod{4} \tag{6}\]
vollständig definiert sei. Da nämlich zufolge der beiden letzten Congruenzen \(c\) gerade und \(2b\) Vielfaches von \(n\) ist, so ist \(a\) als erster Coefficient der Modulsubstitution \(V\) prim gegen \(n\); eben deshalb wird alsdann zufolge der ersten Gleichung (4) mit \(p\) auch \(p'\) prim gegen \(n\) sein. Überdies hat noch die zweite Congruenz (6) zur Folge, dass \(q'\) eine gerade Zahl ist; unsere Congruenzen sind also jedenfalls ausreichend. Umgekehrt zeigt man aber auch leicht die Notwendigkeit der Congruenzen (6) für die gesuchten \(v\). --- Durch (6) ist nun, allgemein \NFolio{II}{343}zu reden, eine Congruenzgruppe \(2n^{\text{ter}}\) Stufe definiert, und es reducieren sich die Substitutionen \(v\) mod. \(2n\) auf die Typen:
\[v\equiv\begin{pmatrix} a, & e\cdot\frac{n}{2} \\ 2e+4f, & a^{-1}+a^{-1}ne^2 \end{pmatrix}\Mod{2n}; \tag{7}\]
hierbei hat \(a\) ein System incongruenter, gegen \(2n\) primer Zahlen zu durchlaufen, \(e\) aber ein volles Restsystem mod. 4 und \(f\) ein ebensolches mod. \(\frac{n}{2}\). Die Gesamtzahl mod. \(2n\) unterschiedener (homogener) Substitutionen \(v\) ist dieserhalb \(2n\varphi(2n)\), so dass der Index der Untergruppe der \(v\):
\[2n\varphi(2n)\psi(2n) : 2n\varphi(2n)=\psi(2n)=2\psi(n)\]
wird: \emph{Die Untergruppe der jetzt in Betracht kommenden Sustitutionen\Sic{k245}} (3) \emph{mit \(c\equiv 0\Mod{2}\) ist demgemäss eine \(\Gamma_{2\psi(n)}\).}

Giebt es noch weitere Substitutionen \(V\), welche unserem Probleme genügen, so mögen wir erstlich diejenigen unter ihnen herausgreifen, welche \emph{gerades \(d\)} und also ungerade \(b\), \(c\) haben; diese Substitutionen nennen wir \(v_1\). Da \(b\) und übrigens \(p\), \(s\) und \(s'\) ungerade sind, so liefert die dritte Gleichung (4), mod. 4 reduciert, \(\frac{n}{2}\equiv 2p\). \emph{Substitutionen \(v_1\) können demnach nur eintreten, wenn \(n\) von der Gestalt \(n=8h+4\) ist.} Als notwendige und ausreichende Bedingungen für \(v_1\) folgert man dann weiter:
\[a\equiv 0\Mod{2}, \quad a+d\equiv 0\Mod{4}, \quad b\equiv 0\Mod{\frac{n}{4}}, \tag{8}\]
was man im einzelnen leicht bestätigen wird. Die Substitutionen \(v_1\) haben also die Gestalt:
\[v_1\equiv\begin{pmatrix} 2e, & f\cdot\frac{n}{4} \\ c, & 4g-2e \end{pmatrix}\Mod{n}, \tag{9}\]
womit auch evident ist, dass thatsächlich für \(n=8h+4\) Substitutionen dieser Art vorkommen. Die Anzahl der \(v_1\) brauchen wir gar nicht abzuzählen; da nämlich im gegenwärtigen Falle \(n=8h+4\) offenbar \(v_1\equiv T\), \(v\equiv 1\Mod{2}\) ist, so werden irgend zwei Substitutionen \(v_1\) combiniert ein \(v\), irgend ein \(v_1\) mit einem \(v\) zusammen aber wieder eine Substitution \(v_1\) geben. Dieses aber heisst: \emph{Die \(v_1\) und \(v\) zusammen bilden eine Untergruppe \(\Gamma_{\psi(n)}\), in welcher die \(\Gamma_{2\psi(n)}\) der Substitutionen \(v\) eine ausgezeichnete Untergruppe des Index \(2\) ist.}

Nun könnten letzten Endes noch Substitutionen \(V\) vorkommen, für welche \emph{sowohl \(c\) als \(d\) ungerade} Zahlen sind; diese Substitutionen wollen wir \(v_2\) nennen. Dividiert man die mit 2 multiplicierte zweite \NFolio{II}{344}Gleichung (4) durch \(n\), so wird evident, dass \((4ab : n)\) eine ungerade Zahl ist. Da nun eine der Zahlen \(a\), \(b\) im vorliegenden Falle gerade sein muss, \emph{so können Substitutionen \(v_2\) nur für die durch \(8\) teilbaren \(n\) eintreten.} Nehmen wir aber diese Bedingung erfüllt an, so liefert die erste Gleichung (4) die Bedingung \(a\equiv 1\Mod{2}\), und wir finden durch mühelose Fortsetzung der Betrachtung als notwendige und zureichende Bedingungen für \(v_2\):
\[a\equiv 1\Mod{2}, \quad 2b\equiv\frac{n}{2}\Mod{n}, \quad c\equiv b-\frac{4b}{n}\Mod{4}. \tag{10}\]
Wir unterlassen, die ausführliche Gestalt von \(v_2\) hinzuschreiben, bemerken aber, dass gegenwärtig:
\[v_2\equiv\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}, \quad v\equiv\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \Mod{2} \tag{11}\]
ist. Das hier für die \(v_2\), \(v\) zu Tage tretende Resultat stimmt also auf Grund bekannter Sätze über die Congruenzgruppen zweiter Stufe mit dem im vorigen Falle gewonnenen Satze genau überein. Wir formulieren dasselbe demnach nicht besonders, geben vielmehr gleich folgenden zusammenfassenden Schlusssatz:

\emph{Die Substitutionen \(V\), welche im Falle} III \emph{eines geraden \(n\) die relative Äquivalenz der Formen \(f(\xi, \eta)\) herstellen, bilden die durch} (6) \emph{definierte \(\Gamma_{2\psi(n)}\), falls \(n\) das Doppelte einer ungeraden Zahl ist; sie bilden die \(\Gamma_{\psi(n)}\) der durch} (6) \emph{definierten \(v\) und der durch} (8) \emph{definierten \(v_1\), falls \(n\) durch \(4\), aber nicht durch \(8\) teilbar ist; sie bilden endlich die \(\Gamma_{\psi(n)}\) der durch} (6) \emph{definierten \(v\) im Verein mit den durch} (10) \emph{definierten \(v_2\), falls \(n\) durch \(8\) teilbar ist. In den beiden letzten Fällen bilden die in \(\Gamma_{\psi(n)}\) enthaltenen Substitutionen \(v\) eine \(\Gamma_{2\psi(n)}\), welche innerhalb ihrer \(\Gamma_{\psi(n)}\) eine ausgezeichnete Untergruppe des Index \(2\) ist.}~---

Schliesslich bleibt uns in der vorliegenden arithmetischen Zwischenbetrachtung nur noch nachzuweisen übrig, \emph{dass auch in jeder Formclasse, die nach den im Anfang des Paragraphen formulierten Sätzen in Betracht kommt, Formen \(f(\xi, \eta)\) der Gestalt} (2) \emph{sich finden.} Auch diese Untersuchung gestaltet sich hier etwas umständlicher, als die entsprechende des \Go{de-2-5-3-s4}{§ 4}, da bei den eben bestimmten Gruppen neben dem Zahlmodul \(n\) immer noch der Zahlmodul 2 bez. 4 besonders auftritt. Stets gelingt es übrigens, mit Hülfe des auch im Falle I benutzten Satzes zum Ziele zu kommen, dass sich nämlich aus einer ursprünglichen Classe immer eine solche Form auswählen lässt, deren erster Coefficient prim gegen \(2n\) ist.

Zunächst erledigen sich leicht die Fälle \(n\equiv 0, 3\Mod{4}\), da hier die Formclassen vom Teiler 2 in Betracht kommen, welche durch \NFolio{II}{345}2 gehoben ursprüngliche Formen der Determinante \(-n\) geben. Aus der einzelnen Classe derartiger Formen wähle man sich zunächst eine solche specielle Form, deren erster Coefficient \(P=p\) prim gegen \(2n\) ist. Der zweite Coefficient \(Q\) ist alsdann mod. 2 offenbar mit \(n\) congruent; wendet man also \(S^\nu\) an, so lässt sich \(\nu\) so bestimmen, dass
\[Q'=2\nu p+Q\equiv 0\Mod{2n}\text{ oder }\Mod{n}\]
zutrifft, je nachdem \(n\) gerade oder ungerade ist. Schreiben wir daraufhin \(Q'=nq\), so wird \(q\equiv n\Mod{2}\). Nun hat doch unsere so erhaltene Form \((p, nq, R)\) die Determinante \(n\)\Sic{k246}, so dass
\[n^2q^2-4pR=-n\]
ist und also \(n\) in \(4R\) aufgeht. Benennen wir den Quotienten von \(4R\) und \(n\) durch \(s\), so ist in \(\left(p, nq, \frac{ns}{4}\right)\) thatsächlich eine Form erreicht, die mit 2 multipliciert die Gestalt (2) ergiebt.

Ist \(n\equiv 1\Mod{4}\), so haben wir mit den ursprünglichen Classen der Determinante \(-4n\) zu thun. Der einzelnen solchen entnehmen wir zuvörderst eine Form \((P, Q, R)\), deren dritter Coefficient \(R\) prim gegen \(2n\) ist. Es lässt sich dann eine äquivalente Form finden, mit demselben \(R\), deren mittlerer Coefficient \(Q'=Q+2\nu R\) durch geeignete Wahl des \(\nu\) offenbar prim gegen \(n\) gemacht werden kann. \(Q'\) wird gerade sein; sollte diese Zahl aber durch 4 teilbar sein, so nehmen wir die eben gemeinte Zahl \(\nu\) um \(n\) grösser, worauf \(Q'\) das Doppelte einer ungeraden gegen \(n\) primen Zahl ist. Zufolge der Gleichung
\[Q'^2-4P'R=-4n \tag{12}\]
ist mit \(Q'\) auch \(P'\) prim gegen \(n\); reducieren wir aber diese Gleichung mod. 16, so kommt:
\[\begin{gathered} 4-4P'R\equiv -4\Mod{16}, \\ P'R\equiv 2\equiv P'\Mod{4}, \end{gathered}\]
so dass \(P'\) das Doppelte einer ungeraden, gegen \(n\) primen Zahl \(p\) ist. Jetzt gehe man noch von \((2p, Q', R)\) zur Form:
\[(2p, 4\nu p+Q', R')\]
über und wird durch geeignete Bestimmung des \(\nu\) sofort eine Form der Gestalt (2) erreicht haben.

Es bleibt allein noch der Fall \(n=4h+2\) mit den ursprünglichen Classen der Determinante \(-4n\). Indem wir genau wie soeben verfahren, wählen wir aus der einzelnen Classe zuvörderst eine Form mit einem gegen \(2n\) primen \(R\). Es giebt alsdann eine äquivalente Form mit dem gleichen \(R\) und \(Q'=Q+2\nu R\), wobei wir mühelos \NFolio{II}{346}\(\nu\) so bestimmen können, dass \(Q'\) prim gegen \(\frac{n}{2}\) aber durch 4 teilbar ist. Die jetzt wieder gültige Gleichung (12) reduciere man mod. 16 und wird finden, dass \(P'\) das Doppelte einer ungeraden gegen \(\frac{n}{2}\) primen Zahl \(p\) ist. Von hier aus gelangt man nun ohne weiteres in gewohnter Art zum Schlusse.~---

\SecHead{\SecMark{2-5-3-s7}{§ 7. Von der Mannigfaltigkeit der im Falle II auftretenden Functionssysteme Xα(u, v)}}{§. 7.}{Von der Mannigfaltigkeit der im Falle II auftretenden Functionssysteme \(\mathsf{X}_\alpha(u, v)\).}
Die Sätze des vorigen Paragraphen werden wir jetzt benutzen, um in den Fällen II und III beim einzelnen \(n\) die Gesamtmannigfaltigkeit der Functionssysteme \(\mathsf{X}_\alpha\) in ähnlicher Weise zu charakterisieren, wie dies schon oben für den Fall I geschah. Wir verfahren dabei genau so, wie in \Go{de-2-5-3-s4}{§ 4} beim Falle I, d. h. wir transformieren simultan die Summationsbuchstaben und die Variabeln \(u\), \(v\) in einem ersten \(\mathsf{X}_\alpha\)-System vermöge einer jetzt in Betracht kommenden Substitution \(V\) (für welche wir die bisherige Bezeichnungsweise beibehalten); indem wir die \(\xi\), \(\eta\) in den Summationsbedingungen mit transformieren, wird wieder am Werte des \(\mathsf{X}_\alpha\) nichts geändert; daraufhin sehen wir nach, ob die neue Gestalt der \(\mathsf{X}_\alpha\) vielleicht wieder unmittelbar zu den \(\mathsf{X}_\alpha'\) der transformierten Form \(f'(\xi, \eta)=f(\xi', \eta')\) hinführt oder nicht.

Um zuvörderst vom Falle II zu handeln, so bildeten da die Substitutionen \(V\) im allgemeinen die durch \(b\equiv 0\Mod{n}\), \(c\equiv 0\Mod{2}\) definierte \(\Gamma_{3\psi}\). Nur im Falle \(n=8h+3\) stellte die \(\Gamma_{3\psi}\) erst den dritten Teil aller \(V\), da die \(V\) jetzt mod. 2 keinen Einschränkungen unterliegen. Die \(\Gamma_3\) der zweiten Stufe mit \(c\equiv 0\Mod{2}\) besitzt nun ein Polygon \(F_3\), welches in \Go{de-fig-1-071}{Fig. 71}, I \Go{de-f-I-289}{p. 289}, dargestellt ist; ein zugehöriges Repräsentantensystem besteht aus den Substitutionen:
\[v_0\equiv 1, \quad v_1\equiv\begin{pmatrix} 0, & 1 \\ 1, & 0 \end{pmatrix}, \quad v_2\equiv\begin{pmatrix} 0, & 1 \\ 1, & 1 \end{pmatrix}\Mod{2}.\]
Ist \(n=8h+3\), so haben wir dieserhalb neben den Substitutionen \(V\) der \(\Gamma_{3\psi}\) noch zwei weitere Classen von Substitutionen \(V_1\), \(V_2\) auszuüben, die durch die Bedingungen definiert sind:
\[\left\{\begin{aligned} &(V_1)\quad b\equiv 0\Mod{n}, \quad c\equiv 1, \quad d\equiv 0\Mod{2}, \\ &(V_2)\quad b\equiv 0\Mod{n}, \quad c\equiv 1, \quad d\equiv 1\Mod{2}. \end{aligned}\right. \tag{1}\]

Man schreibe nun gerade wie in (14) \Go{de-f-II-336}{p. 336}:
\[\begin{gathered} \mathsf{X}_{a\alpha}(u', v')=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u', v')}\sum_{\xi', \eta'}(-1)^{\xi'}r^{\frac{f(\xi', \eta')}{4n}}e^{\frac{\pi i}{\omega_2}(\eta'u'-\xi'v')}, \\ \xi'\equiv -a\alpha\Mod{n}, \quad \eta'\equiv 1\Mod{2}. \end{gathered}\] \NFolio{II}{347}Geht man zu den ursprünglichen \(\xi\), \(\eta\) zurück und beachtet, dass \(b\) durch \(n\) teilbar, \(a\) also prim gegen \(n\) ist, so folgt:
\[\mathsf{X}_{a\alpha}(u', v')=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f'(u, v)}\sum(-1)^{a\xi+b\eta}r^{\frac{f'(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}, \tag{2}\]
\[\xi\equiv -\alpha\Mod{n}, \quad c\xi+d\eta\equiv 1\Mod{2}. \tag{3}\]

Ist nunmehr \(V\) erstlich eine Substitution der \(\Gamma_{3\psi}\), so ist:
\[c\xi+d\eta\equiv d\eta\equiv\eta\equiv 1, \quad a\xi+b\eta\equiv\xi+b\Mod{2},\]
und also führt der Vergleich mit (12) und (5) \Go{de-2-5-3-s5}{§ 5} hier direct auf:
\[\mathsf{X}_\alpha'(u, v)=(-1)^b\mathsf{X}_{a\alpha}(au+bv, cu+dv),\]
\emph{so dass die zu den beiden Formen \(f\), \(f'\) gehörigen \(\mathsf{X}_\alpha\)-Systeme wieder nur unwesentlich verschieden sind}\Fn{Vgl. die bezügliche Überlegung \Go{de-f-II-337}{p. 337}.}.

Es bleibt uns jetzt zweitens allein noch die Discussion der im Falle \(n=8h+3\) zur Geltung kommenden Substitutionen \(V_1\), \(V_2\) der \(\Gamma_{\psi(n)}\). Wenden wir aber eine dieser Substitutionen an, so zeigt die rechte Seite von (2) unter Rücksicht auf die zugehörigen Summationsbedingungen \emph{nicht} die Gestalt der \(\mathsf{X}_\alpha\), so dass nunmehr die \(\mathsf{X}_\alpha\) der Form \(f'\) nicht auf diejenigen der Form \(f\) zurückkommen. Wir werden hier vielmehr (den Bedingungen (1) der Substitution \(V_1\) entsprechend) noch die Functionen \(\mathsf{X}_\alpha^{(1)}\) der Form \(f\) durch:
\[\left\{\begin{gathered} \mathsf{X}_\alpha^{(1)}(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u, v)}\sum_{\xi, \eta}(-1)^\eta r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}, \\ \xi\equiv -\alpha\Mod{n}, \quad \xi\equiv 1\Mod{2} \end{gathered}\right. \tag{5}\]
definieren, andrerseits aber die Functionen \(\mathsf{X}_\alpha^{(2)}\) (den Bedingungen (1) der Substitution \(V_2\) entsprechend) durch:
\[\left\{\begin{gathered} \mathsf{X}_\alpha^{(2)}(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u, v)}\sum_{\xi, \eta}(-1)^\xi r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}, \\ \xi\equiv -\alpha\Mod{n}, \quad \xi+\eta\equiv 1\Mod{2}. \end{gathered}\right. \tag{6}\]
Dann aber ist es eine ganz einfache Betrachtung, welche uns für \(V_1\) zu der Formel:
\[\mathsf{X}_{a\alpha}(u', v')=(-1)^a\mathsf{X}_\alpha'^{(1)}(u, v) \tag{7}\]
führt, für \(V_2\) aber zu:
\[\mathsf{X}_{a\alpha}(u', v')=(-1)^b\mathsf{X}_\alpha'^{(2)}(u, v). \tag{8}\]

Die beiden durch (5) und (6) definierten Grössenreihen stellen natürlich keineswegs neue Functionssysteme dar; sie sind vielmehr, \NFolio{II}{348}was oben durch (7) und (8) zum Ausdruck kommt, Functionen \(\mathsf{X}_\alpha\), gebildet für gewisse mit \(f\) äquivalente Formen, und werden demnach selbstverständlich auch als Functionen von \(\omega_1\), \(\omega_2\) das gruppentheoretische Verhalten der \(\mathsf{X}_\alpha\) teilen. Aber um im Falle \(n=8h+3\) alle wesentlich unterschiedenen \(\mathsf{X}_\alpha\)-Systeme zu erlangen, genügt es jetzt nicht mehr, jeder Classe eine \emph{einzelne} Form zu entnehmen und für sie die \(\mathsf{X}_\alpha\) zu bilden: \emph{vielmehr werden wir entweder die \(\mathsf{X}_\alpha\) für drei Formen \(f\), \(f'\), \(f''\) zu bilden haben, die wohl bezüglich \(\Gamma_{\psi(n)}\), nicht aber schon bezüglich \(\Gamma_{3\psi(n)}\) äquivalent sein sollen, oder aber wir bilden für die eine Form \(f\) neben den \(\mathsf{X}_\alpha\) auch noch die beiden Functionssysteme \(\mathsf{X}_\alpha^{(1)}\), \(\mathsf{X}_\alpha^{(2)}\), wie sie in} (5) \emph{und} (6) \emph{definiert sind.}

Einzig der Fall \(n=3\) spielt hier eine leicht erkennbare Ausnahmerolle. Es giebt nämlich nur eine Classe von Formen \(2^{-1}f(\xi, \eta)\) der Determinante \(D=-3\) und die zugehörigen repräsentierenden Punkte der positiven \(\omega\)-Halbebene sind die mit \(\omega=\varrho\) äquivalenten Ecken (cf. I \Go{de-f-I-250}{p. 250}). Jetzt wird \(f(\xi, \eta)\) durch drei Substitutionen \(V_1\), \(V_1^2\), \(V_1^3=1\) in sich transformiert, die mod. 2 reduciert auf
\[V_1\equiv\begin{pmatrix} 1, & 1 \\ 1, & 0 \end{pmatrix}, \quad V_1^2\equiv\begin{pmatrix} 0, & 1 \\ 1, & 1 \end{pmatrix}, \quad V_1^3\equiv 1\]
führen (cf. I \Go{de-f-I-281}{p. 281}). Von diesen drei Substitutionen gehört nur \emph{eine}, nämlich \(V_1^3=1\), der \(\Gamma_{3\psi}\) an, so dass der Zusatz von \(V_1\) und \(V_1^2\) zu \(\Gamma_{3\psi}\) die \(\Gamma_\psi\) herstellen wird. \emph{Die drei quadratischen Formen \(f\), \(f'\), \(f''\) des im vorigen Absatze formulierten Resultates und also auch die drei zugehörigen \(\mathsf{X}_\alpha\)-Systeme werden demnach für \(n=3\) identisch ausfallen.}

Da im analytischen Ausdruck eines einzelnen jetzt in Rede stehenden \(\mathsf{X}_\alpha\) neben \(\xi\), \(\eta\) immer auch die Combination \(\xi\), \(-\eta\) zu nehmen ist, so erledigt sich die \emph{uneigentliche} Äquivalenz der Formen \(f\) sofort. Setzen wir nämlich
\[f'=\left(2p, -2nq, \frac{ns}{2}\right)\]
und nennen die zugehörige Grösse (12) \Go{de-f-II-339}{p. 339} wieder \(\mathsf{X}_\alpha'\), so ist offenbar:
\[\mathsf{X}_\alpha'(u, v)=\mathsf{X}_\alpha(-u, v). \tag{9}\]

Wenn wir hiernach alles Bisherige zusammenfassen, so entspringt das folgende, wiederum indirect zu formulierende Schlussresultat: \emph{Die Anzahl wesentlich unterschiedener \(\mathsf{X}_\alpha\)-Systeme bei ungeraden \(n\) und \(p\) ist nicht grösser als die Anzahl ambiger vermehrt um die halbe Anzahl nicht-ambiger ursprünglicher Formclassen der Determinante \(D=-4n\) oder \(D=-n\), je nachdem \(n=4h+1\) oder \(4h+3\) ist; allein im Falle \(n=8h+3\) mit \(h>0\) ist diese Zahl zu verdreifachen, um die obere Grenze für die Anzahl der unterschiedenen \(\mathsf{X}_\alpha\)-Systeme zu gewinnen.}

\NFolio{II}{349}\SecHead{\SecMark{2-5-3-s8}{§ 8. Von der Mannigfaltigkeit der im Falle III auftretenden Functionssysteme Xα(u, v)}}{§ 8.}{Von der Mannigfaltigkeit der im Falle III auftretenden Functionssysteme \(\mathsf{X}_\alpha(u, v)\).}
In ganz analoger Weise erledigen wir endlich den allein noch rückständigen Fall der zu den \emph{geraden} Zahlen \(n\) gehörenden \(\mathsf{X}_\alpha\)-Systeme. Wir bilden uns wieder die zu der Form \(f(\xi, \eta)\) gehörenden \(\mathsf{X}_\alpha\), sowie andrerseits die \(\mathsf{X}_\alpha'\), welche zu der mit \(f\) äquivalenten Form \(f'\) gehören. Durch eine den früheren Fällen analoge Rechnung, die wir wohl nicht ins einzelne vorzuführen brauchen, gewinnen wir von (17) \Go{de-f-II-340}{p. 340} aus:
\[\mathsf{X}_\alpha(u', v')=\frac{2\pi}{\omega_2}\cdot e^{\frac{\eta_2}{4\omega_2}f'(u, v)}\sum_{\xi, \eta}(-1)^{\frac{c\xi+d\eta-1}{2}}r^{\frac{f'(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)} \tag{1}\]
mit den Summationsbedingungen:
\[a\xi+b\eta\equiv -\alpha\Mod{n}, \quad c\xi+d\eta\equiv 1\Mod{2}. \tag{2}\]

Nun gehöre erstlich die Substitution \(V\) der in \Go{de-2-5-3-s6}{§ 6} bestimmten \(\Gamma_{2\psi}\) an, so ist vor allen Dingen \(c\) eine gerade Zahl, und man stellt daraufhin mit Rücksicht auf (6) \Go{de-f-II-342}{p. 342} mühelos die Congruenzen fest:
\[\begin{aligned} c\xi+d\eta\equiv\eta &\equiv 1\Mod{2}, \\ \xi &\equiv -d\alpha-b\Mod{n}, \end{aligned}\]
sowie demnächst die weiteren Congruenzen:
\[\begin{gathered} 2\xi\equiv 2d\alpha+2b\equiv 2(\alpha+b)\Mod{4}, \\ \left.\begin{aligned} c\xi+d\eta-1 &\equiv\frac{c}{2}\cdot 2\xi+(d-1)+\eta-1 \\ c\xi+d\eta-1 &\equiv c(\alpha+b)+(d-1)+\eta-1 \end{aligned}\right\}\Mod{4}. \end{gathered}\]
\emph{Für den Fall, dass \(V\) in \(\Gamma_{2\psi}\) enthalten ist, besteht demnach einfach die Relation:}
\[\mathsf{X}_\alpha(u', v')=(-1)^{\frac{c}{2}(b+\alpha)+\frac{d-1}{2}}\mathsf{X}_{d\alpha+b}'(u, v). \tag{3}\]

Ist \(n\) das \emph{Vierfache einer ungeraden Zahl}, so enthält die \(\Gamma_{2\psi}\) erst die Hälfte aller Substitutionen \(V\), und hier haben wir weiter noch diejenigen \(V\) zu prüfen, welche durch die Bedingung (8) \Go{de-f-II-343}{p. 343} definiert sind. Nunmehr liefert die zweite Congruenz (2)
\[\xi\equiv 1\Mod{2},\]
die erste Congruenz (2) dagegen ist, da \(a\) nur noch prim gegen \(\frac{n}{4}\) ist, in die zwei Congruenzen zu zerlegen
\[\xi\equiv -d\alpha\Mod{\frac{n}{4}}, \quad \eta\equiv c(a+\alpha)\Mod{4}.\]
Mit ihrer Hülfe ergiebt sich gleich weiter:
\NFolio{II}{350}\[\left.\begin{aligned} c\xi+d\eta-1 &\equiv\xi(c-1)+(\xi-1)+dc(a+\alpha) \\ c\xi+d\eta-1 &\equiv(c-1)+(\xi-1)+cd\alpha \end{aligned}\right\}\Mod{4}.\]
Bei dieser Sachlage sind wir genötigt, die nachfolgende neue Reihenentwicklung einzuführen:
\[\left\{\begin{aligned} &\mathsf{X}_\alpha^{(1)}(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u, v)}\sum_{\xi, \eta}(-1)^{\frac{\xi-1}{2}}r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}, \\ &\xi\equiv -\alpha\Mod{\frac{n}{4}}, \quad \xi\equiv 1\Mod{2}, \quad \eta\equiv\alpha\Mod{4}. \end{aligned}\right. \tag{4}\]
Alsdann wird nämlich zufolge der vorausgeschickten Rechnungen:
\[\mathsf{X}_\alpha(u', v')=(-1)^{\frac{c-1}{2}+\alpha\cdot\frac{d}{2}}\mathsf{X}_\beta'^{(1)}(u, v), \tag{5}\]
wobei der mod. \(n\) zu nehmende Index \(\beta\) sich aus den Congruenzen bestimmt:
\[\beta\equiv d\alpha\Mod{\frac{n}{4}}, \quad \beta\equiv c(a+\alpha)\Mod{4}. \tag{6}\]
Merken wir uns also das Resultat: \emph{Um für \(n=8h+4\) alle unterschiedenen \(\mathsf{X}_\alpha\)-Systeme zu erhalten, entnehme man entweder der einzelnen Formclasse zwei bezüglich der \(\Gamma_{\psi(n)}\), aber nicht schon bezüglich \(\Gamma_{2\psi(n)}\) äquivalente Formen \(f\), \(f'\) und bilde die beiden zugehörigen \(\mathsf{X}_\alpha\)-Systeme oder man bilde für die einzelne Form, etwa \(f\), neben den \(\mathsf{X}_\alpha\) auch noch die Functionen \(\mathsf{X}_\alpha^{(1)}\).}

Endlich umfasst bei allen \emph{durch \(8\) teilbaren \(n\)} die \(\Gamma_{2\psi}\) wieder nur die Hälfte aller Substitutionen \(V\), und es gilt hier noch, die Wirkung der durch (10) \Go{de-f-II-344}{p. 344} definierten \(V\) zu prüfen. Hier ist unter den vier Zahlen \(a\), \(b\), \(c\), \(d\) nur die zweite gerade, so dass die Bedingungen (2) nunmehr:
\[\xi\equiv\alpha, \quad \eta\equiv 1-\alpha\Mod{2}\]
liefern. Wir schreiben daraufhin vor allen Dingen die zweite Congruenz (10) \Go{de-f-II-344}{p. 344} genauer in der Gestalt:
\[b\equiv\varepsilon\frac{n}{4}\Mod{n},\]
wo also \(\varepsilon\) entweder \(+1\) oder \(-1\) ist. Die erste Bedingung (2) giebt nun:
\[a\xi+\varepsilon\frac{n}{4}\eta\equiv -\alpha\Mod{n},\]
während man andrerseits mod. 4 leicht die nachfolgenden Congruenzen bestätigen wird:
\[\begin{aligned} c\xi+d\eta-1 &\equiv ac(b\eta-\alpha)+(d-1)\eta+\eta-1 \\ &\equiv -ac\alpha+abc(1-\alpha)+(d-1)(1-\alpha)+\eta-1 \\ &\equiv -\alpha(ac+1)+(2d-a-1)(1-\alpha)+(\eta-1+\alpha). \end{aligned}\] \NFolio{II}{351}Man führe jetzt für den vorliegenden Fall die neue Reihenentwicklung ein:
\[\left\{\begin{gathered} \mathsf{X}_\alpha^{(\varepsilon)}(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u, v)}\sum_{\xi, \eta}(-1)^{\frac{\eta-1+\alpha}{2}}r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)} \\ \xi+\varepsilon\cdot\frac{n}{4}\eta\equiv -\alpha\Mod{n}, \quad \eta\equiv 1-\alpha\Mod{2}. \end{gathered}\right. \tag{7}\]
Es könnte scheinen, dass hiermit zwei verschiedene Grössensysteme eingeführt sind, den beiden Werten \(\varepsilon=+1\) und \(\varepsilon=-1\) entsprechend. Dies ist aber keineswegs der Fall; denn man bestätigt sofort:
\[\mathsf{X}_\alpha^{(-1)}(u, v)=\mathsf{X}_\beta^{(+1)}(u, v), \quad \beta\equiv(\alpha-1)\frac{n}{2}+\alpha\Mod{n}. \tag{8}\]
Von (1) und (2) aus erhält man nunmehr mit Hülfe der vorausgehend entwickelten Congruenzen:
\[\mathsf{X}_\alpha(u', v')=(-1)^{\alpha\frac{ac+1}{2}+\left(d-\frac{a+1}{2}\right)(1-\alpha)}\mathsf{X}_\beta'^{(\varepsilon)}(u, v), \tag{9}\]
wobei sich der mod. \(n\) zu nehmende untere Index \(\beta\), sowie der Zahlwert von \(\varepsilon\) aus den Congruenzen bestimmt:
\[a\beta\equiv\alpha\Mod{n}, \quad a\varepsilon\equiv\frac{4b}{n}\Mod{4}. \tag{10}\]
\emph{Bezüglich der Erlangung aller \(\mathsf{X}_\alpha\)-Systeme bei \(n=8h\) gilt demnach Wort für Wort dieselbe Vorschrift wie bei \(n=8h+4\).}

Die Betrachtung der uneigentlichen Äquivalenz der Formen \(f\) führt uns zu ganz analogen Verhältnissen, wie in den Fällen I und II. Wir brauchen hierauf demnach nicht ausführlich einzugehen, formulieren vielmehr gleich folgendes abschliessende Resultat: \emph{Ist \(n\) das Doppelte einer ungeraden Zahl, so ist die Anzahl wesentlich unterschiedener \(\mathsf{X}_\alpha\)-Systeme höchstens gleich der Anzahl ambiger ursprünglicher Formclassen der Determinante \(D=-4n\), vermehrt um die halbe Anzahl nicht-ambiger Classen dieser Art; haben wir dagegen ein durch \(4\) teilbares \(n\), so ist die Zahl der \(\mathsf{X}_\alpha\)-Systeme höchstens gleich der Anzahl nicht-ambiger ursprünglicher Classen der Determinante \(D=-n\), vermehrt um die doppelte Anzahl der ambigen Classen dieser Art.}~---

Hiermit haben wir für alle Fälle die Leistungsfähigkeit der Bilinearprocesse des \Go{de-2-5-3-s2}{§ 2} erschöpfend charakterisiert.

\SecHead{\SecMark{2-5-3-s9}{§ 9. Von den Modulformen nter Stufe Aα, zα, yα, xα, …, die aus den allgemeinen Xα(u, v) entspringen}}{§ 9.}{Von den Modulformen \(n^{\text{ter}}\) Stufe \(\mathsf{A}_\alpha\), \(z_\alpha\), \(y_\alpha\), \(x_\alpha\), \(\ldots\), die aus den allgemeinen \(\mathsf{X}_\alpha(u, v)\) entspringen\Fn{Die nachfolgenden Entwicklungen rühren vom \Sp{Herausgeber} her; das Gleiche gilt übrigens von den arithmetischen Untersuchungen des § 6, welche sich für eine erschöpfende Ableitung der Sätze in § 7 und 8 als erforderlich erwiesen.}.}
Es lassen sich die Functionen \(\mathsf{X}_\alpha(u, v)\), wie wir schon andeuteten, für die Zwecke der engeren Theorie der Modulformen in derselben \NFolio{II}{352}Weise verwenden, wie die \(X_\alpha(u)\) im vorigen Kapitel. Man entwickele \(\mathsf{X}_\alpha(u, v)\) in eine Reihe nach ansteigenden Potenzen von \(u\) und \(v\) und greife aus allen \(n\), den wechselnden Werten von \(\alpha\) entsprechenden, Reihen die Coefficienten eines einzelnen Gliedes, etwa \(u^\lambda v^\mu\), auf. Diese werden ein System von Modulformen der Dimension
\[\nu=-1-\lambda-\mu \tag{1}\]
bilden, deren gruppentheoretisches Verhalten sich wieder unmittelbar aus demjenigen der \(\mathsf{X}_\alpha\) ableiten lässt.

Um dies näher zu untersuchen, verabreden wir für die Potenzentwicklung von \(\mathsf{X}_\alpha\) die nachfolgende Bezeichnungsweise:
\[\begin{aligned} \mathsf{X}_\alpha(u, v)=\mathsf{A}_\alpha &+z_\alpha^{(1)}u+z_\alpha^{(2)}v+\frac{1}{2}y_\alpha^{(1)}u^2+y_\alpha^{(2)}uv+ \\ &+\frac{1}{2}y_\alpha^{(3)}v^2+\frac{1}{6}x_\alpha^{(1)}u^3+\cdots. \end{aligned} \tag{2}\]

Man bemerke vor allem, dass wir hierbei in voller Übereinstimmung mit der im vorangegangenen Kapitel gebrauchten Bezeichnungsweise geblieben sind. Erstlich ist nämlich \(X^{(1)}\) nichts anderes als die ursprüngliche \(\sigma\)-Function, so dass \(\mathsf{X}_\alpha^{(1, n)}\), abgesehen von etwaigen Normierungsfactoren, das Product:
\[\sigma(u_1)X_\alpha^{(n)}(u_2)=\left(u_1-\frac{g_2}{2^4\cdot 3\cdot 5}u_1^5+\cdots\right)(z_\alpha+y_\alpha u_2+\frac{1}{2}x_\alpha u_2^2+\cdots)\]
vorstellt, dessen Entwicklung unter Gebrauch der im vorigen Kapitel gemeinten \(z_\alpha\), \(y_\alpha\), \(\ldots\) zu:
\[\mathsf{X}^{(1, n)}=z_\alpha u_1+y_\alpha u_1u_2+\frac{1}{2}x_\alpha u_1u_2^2+\cdots \tag{3}\]
führt. Wir unterlassen, hier auch noch die Substitution (8) \Go{de-f-II-339}{p. 339} durchzuführen, vermöge deren wir oben die \(u\), \(v\) einführten; denn es ist schon jetzt deutlich, dass in (3) wie in (2) die Coefficienten der linearen Glieder durch \(z\), diejenigen der quadratischen Glieder durch \(y\) etc. bezeichnet sind. Ein von \(u\), \(v\) unabhängiges Glied tritt in (3) nicht auf; jedoch fällt es, wie wir noch sehen werden, keineswegs bei allen \(\mathsf{X}^{(p, n)}\) fort. So oft aber ein Absolutglied auftritt, stellt dasselbe eine Modulform \((-1)^{\text{ter}}\) Dimension vor; wir haben dieserhalb in (2) für dieses Glied dieselbe Bezeichnung \(\mathsf{A}_\alpha\) gebraucht, die wir auch schon in \Go{de-2-5-3-s3}{§ 3}, \Go{de-f-II-329}{p. 329}, für Moduln der Dimension \(-1\) anwendeten.

Die Grössen \(X_\alpha\) rubricieren sich, insofern sie im wesentlichen die zu \(p=1\) gehörenden Functionen \(\mathsf{X}^{(p, n)}\) sind, unter die Fälle II und \NFolio{II}{353}III der voraufgehenden Entwicklungen. Als zugehörige binäre quadratische Form \(f\) hat man nach (2) \Go{de-2-5-3-s6}{§ 6} zunächst bei \emph{ungeradem \(n\)}:
\[f(\xi, \eta)=2\xi^2+2nq\xi\eta+\frac{ns}{2}\eta^2,\]
wo \(q\) ungerade ist. Hier kann man aber sogleich zu einer äquivalenten Form mit \(q=1\) übergehen, \emph{so dass sich als die für die Moduln \(z_\alpha\), \(y_\alpha\), etc. des vorigen Kapitels im Sinne der jetzigen Auffassung charakteristische quadratische Form:}
\[f(\xi, \eta)=2\xi^2+2n\xi\eta+\frac{n(n+1)}{2}\eta^2 \tag{4}\]
\emph{ergiebt; für gerade \(n\) reiht sich in derselben Bedeutung die Form an:}
\[f(\xi, \eta)=2\xi^2+\frac{n}{2}\eta^2. \tag{5}\]

Bezüglich der Anzahl unterschiedener Moduln des einzelnen Systems treffen wir allgemein gerade die nämlichen Verhältnisse an, die für die speciellen \(\mathsf{X}^{(1, n)}\) aus dem vorigen Kapitel bekannt sind. Durch einen Blick auf die analytischen Darstellungen der \(\mathsf{X}_\alpha\) in den drei immer unterschiedenen Fällen bestätigt man nämlich:
\[\mathsf{X}_\alpha(-u, -v)=(-1)^{n+1}\mathsf{X}_{n-\alpha}(u, v).\]
Es treten demgemäss hier gerade wieder jene Reductionen ein, welche wir seinerzeit durch die Formeln (13) etc. \Go{de-f-II-267}{p. 267} charakterisierten. \emph{Ist also \(n\) ungerade, so haben wir Systeme zu je \(\frac{n+1}{2}\) Moduln \(\mathsf{A}_\alpha\), zu je \(\frac{n+1}{2}\) Moduln \(y_\alpha\) etc., dagegen Systeme von \(\frac{n-1}{2}\) Grössen \(z_\alpha\), \(x_\alpha\) etc.;} dabei sind jene Moduln immer von ungerader, diese von gerader Dimension. \emph{Ist \(n\) gerade, so haben wir Systeme von \(\frac{n-2}{2}\) Moduln \(\mathsf{A}_\alpha\), \(y_\alpha\) etc., dagegen Systeme von \(\frac{n+2}{2}\) Grössen \(z_\alpha\) etc.}

Die lineare Substitutionsgruppe, zu welcher ein einzelnes unserer Modulsysteme Anlass giebt, wird bei dieser Sachlage immer wieder eine der vier Gestalten darbieten, welche wir im Schlussparagraphen des vorigen Kapitels kennen lernten (\Go{de-f-II-313}{p. 313}); dabei werden freilich die Substitutionen \(S\) und \(T\) aus den damals angegebenen Gleichungen jetzt dadurch herzustellen sein, dass wir, allgemein zu reden, \(\varepsilon\) durch \(\varepsilon^p\) ersetzen. Im Falle II sind die Moduln des einzelnen Systems übrigens vorher erst noch durch eine geeignete Potenz von \(\sqrt[4]{\Delta}\) zu Grössen \(n^{\text{ter}}\) Stufe zu normieren, worüber im nächsten\Sic{k372} Paragraphen das Nähere angegeben wird.

Wir fügen hier endlich über den algebraischen Charakter der gewonnenen Modulformen noch folgende, für spätere Untersuchungen fundamentale Überlegung an: Die Reihenentwicklung, welche ein einzelnes \NFolio{II}{354}\(\mathsf{X}_\alpha\) darstellt, war bis auf multiplicative Constante eine ganze binäre Verbindung von \(\vartheta\)-Reihen; als solche wird die einzelne \(\mathsf{X}_\alpha\)-Entwicklung für alle im „Innern“ der Halbebene gelegenen Periodenquotienten \(\omega_1 : \omega_2\) unbedingt convergent sein. Die einzelne unserer Modulformen kann hiernach im „Innern“ des Polygons \(n^{\text{ter}}\) Stufe nicht unstetig werden. Andrerseits werden wir gleich sehen, dass die Reihenentwicklungen unserer Moduln nach \(r\) Potenzen mit negativen Exponenten überall nicht aufweisen. Demgemäss wird auch in der Polygonspitze \(\omega=i\infty\) ein Unstetigkeitspunkt für keine der in Rede stehenden Modulformen sich finden können, ein Satz, den man sofort auch für die übrigen Polygonspitzen formuliert, da sich ja die Moduln des einzelnen Systems bei Ausübung irgend welcher Modulsubstitutionen stets linear reproducieren. Wir treffen hier also auf die gleichen Verhältnisse, wie seinerzeit bei den Teilwerten \(\wp_{\lambda, \mu}\) und \(\wp_{\lambda, \mu}'\), und da übrigens der Charakter der \(\mathsf{A}_\alpha\), \(z_\alpha\) etc. als \emph{algebraischer} Modulformen aus dem Bisherigen unmittelbar evident ist, so gewinnen wir das Resultat: \emph{Die Moduln \(\mathsf{A}_\alpha\), \(z_\alpha\), \(y_\alpha\) etc. sind ohne Ausnahme \Sp{ganze} algebraische Modulformen.} Die grosse Tragweite dieses Satzes bei unseren späteren ausführlichen Untersuchungen der Grössen \(\mathsf{A}_\alpha\), \(z_\alpha\), \(\ldots\) wird man sofort ermessen.

\SecHead{\SecMark{2-5-3-s10}{§ 10. Reihenentwicklungen für die Modulformen Aα, zα, yα etc. im Falle I}}{§ 10.}{Reihenentwicklungen für die Modulformen \(\mathsf{A}_\alpha\), \(z_\alpha\), \(y_\alpha\) etc. im Falle I.}
Um ausführliche analytische Darstellungen der Modulformen \(\mathsf{A}_\alpha\) etc. zu erhalten, wird man die Entwicklungen der \(\mathsf{X}_\alpha(u, v)\) nach ansteigenden Potenzen von \(u\) und \(v\) wirklich herstellen müssen. Dabei ist die Exponentialreihe zweimal anzuwenden, so z. B. bei (7) \Go{de-f-II-335}{p. 335} erstlich für den Exponentialfactor vor dem Summenzeichen, sodann aber für die von \(u\) und \(v\) abhängende Exponentialgrösse unter dem Summenzeichen. Wir illustrieren diese Rechnungen etwa am Falle I, auf den sich die eben bereits citierte Formel (7) \Go{de-f-II-335}{p. 335} bezieht.

Durch elementare Betrachtung erhalten wir zunächst:
\[\begin{aligned} &\mathsf{X}_\alpha(u, v)=\frac{2\pi}{\omega_2}\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}\left\{1+i\frac{2\pi}{\omega_2}(\eta u-\xi v)\right. \\ &+\frac{1}{2}\left(\frac{2\pi}{\omega_2}\right)^2\left[\left(\frac{\eta_2\omega_2}{4\pi^2}p-\eta^2\right)u^2+\left(\frac{\eta_2\omega_2}{2\pi^2}nq+2\xi\eta\right)uv+\left(\frac{\eta_2\omega_2}{2\pi^2}ns-\xi^2\right)v^2\right] \\ &+\frac{i}{6}\left(\frac{2\pi}{\omega_2}\right)^3\left[\left(\frac{3\eta_2\omega_2}{4\pi^2}p-\eta^2\right)\eta u^3+\left(\frac{3\eta_2\omega_2}{4\pi^2}(2nq\eta-p\xi)+3\xi\eta^2\right)u^2v\right. \\ &\left.\left.+\left(\frac{3\eta_2\omega_2}{2\pi^2}(ns\eta-nq\xi)-3\xi^2\eta\right)uv^2-\left(\frac{3\eta_2\omega_2}{2\pi^2}ns-\xi^2\right)\xi v^3\right]+\cdots\right\}. \end{aligned} \tag{1}\] \NFolio{II}{355}Wenn wir uns dann noch ein paar ganz unwesentliche Änderungen in der Bezeichnungsweise erlauben wollen, \emph{so werden im Falle} I \emph{folgende Darstellungen der in Rede stehenden Modulformen entspringen:}

1) \emph{für das System \((-1)^{\text{ter}}\) Dimension:}
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}} \tag{2}\]
\emph{mit der Bedingung: \(\xi\equiv -\alpha\Mod{n}\), die auch in den folgenden Nummern immer dieselbe bleibt;}

2) \emph{für die beiden Systeme \((-2)^{\text{ter}}\) Dimension:}
\[z_\alpha^{(1)}=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}\xi\cdot r^{\frac{f(\xi, \eta)}{n}}, \quad z_\alpha^{(2)}=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}\eta\cdot r^{\frac{f(\xi, \eta)}{n}}; \tag{3}\]

3) \emph{für die drei Systeme \((-2)^{\text{ter}}\)\Sic{k247} Dimension:}
\[\left\{\begin{aligned} y_\alpha^{(1)} &= \left(\frac{2\pi}{\omega_2}\right)^3\left\{\sum_{\xi, \eta}\xi^2\cdot r^{\frac{f(\xi, \eta)}{n}}-ns\cdot\frac{\omega_2\eta_2}{2\pi^2}\cdot\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}\right\}, \\ y_\alpha^{(2)} &= \left(\frac{2\pi}{\omega_2}\right)^3\left\{2\sum_{\xi, \eta}\xi\eta\cdot r^{\frac{f(\xi, \eta)}{n}}+nq\cdot\frac{\omega_2\eta_2}{2\pi^2}\cdot\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}\right\}, \\ y_\alpha^{(3)} &= \left(\frac{2\pi}{\omega_2}\right)^3\left\{\sum_{\xi, \eta}\eta^2\cdot r^{\frac{f(\xi, \eta)}{n}}-\frac{1}{2}p\cdot\frac{\omega_2\eta_2}{2\pi^2}\cdot\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}\right\}; \end{aligned}\right. \tag{4}\]

4) \emph{für die vier Systeme \((-4)^{\text{ter}}\) Dimension:}
\[\left\{\begin{aligned} x_\alpha^{(1)} &= \left(\frac{2\pi}{\omega_2}\right)^4\left\{\sum_{\xi, \eta}\xi^3\cdot r^{\frac{f(\xi, \eta)}{n}}-\frac{3\eta_2\omega_2}{2\pi^2}\cdot\sum_{\xi, \eta}ns\xi\cdot r^{\frac{f(\xi, \eta)}{n}}\right\}, \\ x_\alpha^{(2)} &= \left(\frac{2\pi}{\omega_2}\right)^4\left\{\sum_{\xi, \eta}3\xi^2\eta\cdot r^{\frac{f(\xi, \eta)}{n}}+\frac{3\eta_2\omega_2}{2\pi^2}\cdot\sum_{\xi, \eta}(nq\xi-ns\eta)\cdot r^{\frac{f(\xi, \eta)}{n}}\right\}, \\ x_\alpha^{(3)} &= \left(\frac{2\pi}{\omega_2}\right)^4\left\{\sum_{\xi, \eta}3\xi\eta^2\cdot r^{\frac{f(\xi, \eta)}{n}}-\frac{3\eta_2\omega_2}{4\pi^2}\cdot\sum_{\xi, \eta}(p\xi-2nq\eta)\cdot r^{\frac{f(\xi, \eta)}{n}}\right\}, \\ x_\alpha^{(4)} &= \left(\frac{2\pi}{\omega_2}\right)^4\left\{\sum_{\xi, \eta}\eta^3\cdot r^{\frac{f(\xi, \eta)}{n}}-\frac{3\eta_2\omega_2}{4\pi^2}\cdot\sum_{\xi, \eta}p\eta\cdot r^{\frac{f(\xi, \eta)}{n}}\right\}. \end{aligned}\right. \tag{5}\]
Mag es genügen, hier bis zur Dimension \(-4\) gegangen zu sein.

Auf den rechten Seiten der mitgeteilten Formeln tritt innerhalb der Klammern ausser Potenzreihen nach \(r\) noch der Bestandteil \(\frac{3\omega_2\eta_2}{\pi^2}\) in erster, weiterhin aber auch in höheren Potenzen auf. Wenn man will, kann man für denselben noch die Potenzentwicklung:
\NFolio{II}{356}\[\frac{3\omega_2\eta_2}{\pi^2}=1-24\sum_{m=1}^\infty\Phi(m)\cdot r^m \tag{6}\]
eintragen, wo \(\Phi(m)\) in gewohnter Weise die Summe aller Divisoren von \(m\) bedeutet; es ist diese Gleichung eine unmittelbare Folge aus der ersten Formel (2) in I \Go{de-f-I-153}{p. 153}.

Vor allem einfach haben sich die analytischen Ausdrücke für \(\mathsf{A}_\alpha\) und \(z_\alpha\) gestaltet. Bereits das einzelne \(y_\alpha^{(i)}\) ist aber in (4) immer durch zwei Reihen dargestellt; von beiden ist die zweite (bis auf numerische Bestandteile) für alle drei \(y_\alpha\) die gleiche, und man sieht, dass dieselbe das Product der Grösse (6) und \(\frac{\omega_2}{2\pi}\mathsf{A}_\alpha\) vorstellt. Es bietet sich nun hier der folgende Gedankengang dar: Die drei Systeme der \(y_\alpha^{(i)}\) sind von gleicher Dimension und substituieren sich vor allem \emph{cogredient}; bilden wir also die \(\frac{n+1}{2}\) Grössen:
\[y_\alpha=c_1y_\alpha^{(1)}+c_2y_\alpha^{(2)}+c_3y_\alpha^{(3)}, \tag{7}\]
wo die \(c\) drei (von \(\alpha\) unabhängige) Constante sind, \emph{so wird in} (7) \emph{ein System von \(\frac{n+1}{2}\) Moduln \(y_\alpha\) der Dimension \(-3\) definiert sein, die wiederum mit den \(y_\alpha^{(i)}\) cogredient sind.} Jetzt lassen sich offenbar die \(c\) in \emph{zwei} wesentlich verschiedenen Weisen so bestimmen, dass in den Darstellungen der zugehörigen \(y_\alpha\) der Bestandteil:
\[\frac{\omega_2\eta_2}{2\pi^2}\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}} \tag{8}\]
verschwunden ist. \emph{Die beiden so gemeinten \(y_\alpha\)-Systeme „von einfacher analytischer Darstellung“ sind:}
\[\left\{\begin{aligned} y_\alpha &= \left(\frac{2\pi}{\omega_2}\right)^3\sum_{\xi, \eta}(q\xi^2+2s\xi\eta)r^{\frac{f(\xi, \eta)}{n}}, \\ y_\alpha &= \left(\frac{2\pi}{\omega_2}\right)^3\sum_{\xi, \eta}(p\xi\eta+nq\eta^2)r^{\frac{f(\xi, \eta)}{n}}. \end{aligned}\right. \tag{9}\]

Eine ganz analoge Überlegung knüpft sich an die Formelgruppe (5); hier sind jedoch die \emph{zwei} Grössen zu eliminieren, welche aus Multiplication von (6) mit der einzelnen der in (3) enthaltenen Reihen hervorgehen. \emph{Es finden sich so wieder zwei \(x_\alpha\)-Systeme „von einfacher Darstellung“, nämlich etwa:}
\[\left\{\begin{aligned} &pqx_\alpha^{(1)}+psx_\alpha^{(2)}-2ns^2x_\alpha^{(4)}, \\ &p^2x_\alpha^{(1)}-2npsx_\alpha^{(3)}-4n^2qsx_\alpha^{(4)}; \end{aligned}\right. \tag{10}\] \NFolio{II}{357}im einzelnen Gliede der ausgeführten Reihenentwicklung findet sich demnach als Factor der betreffenden Potenz von \(r\) bez.
\[\left\{\begin{aligned} &pq\cdot\xi^3+3ps\cdot\xi^2\eta-2ns^2\cdot\eta^3, \\ &p^2\cdot\xi^3-6nps\cdot\xi\eta^2-4n^2qs\cdot\eta^3.\text{ ---} \end{aligned}\right. \tag{11}\]

An die weiterhin folgenden Modulsysteme der Dimensionen \(-5, \ldots\) lassen sich entsprechende Betrachtungen nicht mehr knüpfen. Freilich ist noch bei \(-5\) die Anzahl der zu eliminierenden Bestandteile (nämlich 4) um eins geringer als die Zahl der Modulsysteme. Das Eliminationsresultat verschwindet indessen, wie die Rechnung zeigt, identisch. Höher hinauf wird aber die Anzahl der zu eliminierenden Grössen stets grösser als die Zahl unterschiedener Modulsysteme.

\SecHead{\SecMark{2-5-3-s11}{§ 11. Reihenentwicklungen der Moduln Aα etc. in den Fällen II und III. Umordnung nach ansteigenden Potenzen von r}}{§ 11.}{Reihenentwicklungen der Moduln \(\mathsf{A}_\alpha\) etc. in den Fällen II und III. Umordnung nach ansteigenden Potenzen von \(r\).}
In den beiden Fällen der ungeraden \(p\) treffen wir ganz ähnliche Verhältnisse an, wie in dem soeben erledigten Falle. Es mag erlaubt sein, bei den Dimensionen \(-3\) und \(-4\) hier nur diejenigen Modulsysteme namhaft zu machen, welche sich in Ansehung der Einfachheit ihrer analytischen Darstellung an die Systeme (9) und (11) des vorigen Paragraphen anschliessen. \emph{Wir finden dann durch elementare Rechnung als Modulsysteme des Falles} II \emph{die nachfolgenden:}

1) \emph{das eine System \((-1)^{\text{ter}}\) Dimension:}
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi, \eta}(-1)^\xi r^{\frac{f(\xi, \eta)}{4n}}; \tag{1}\]

2) \emph{die beiden Systeme \((-2)^{\text{ter}}\) Dimension:}
\[z_\alpha^{(1)}=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}(-1)^\xi\xi\cdot r^{\frac{f(\xi, \eta)}{4n}}, \quad z_\alpha^{(2)}=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}(-1)^\xi\eta\cdot r^{\frac{f(\xi, \eta)}{4n}}; \tag{2}\]

3) \emph{die beiden Systeme \((-3)^{\text{ter}}\) Dimension:}
\[\left\{\begin{aligned} y_\alpha^{(1)} &= \left(\frac{2\pi}{\omega_2}\right)^3\sum_{\xi, \eta}(-1)^\xi(2q\xi^2+s\xi\eta)\cdot r^{\frac{f(\xi, \eta)}{4n}}, \\ y_\alpha^{(2)} &= \left(\frac{2\pi}{\omega_2}\right)^3\sum_{\xi, \eta}(-1)^\xi(2p\xi\eta+nq\eta^2)\cdot r^{\frac{f(\xi, \eta)}{4n}}; \end{aligned}\right. \tag{3}\]

4) \emph{endlich die beiden Systeme \((-4)^{\text{ter}}\) Dimension, für welche wir der Kürze halber nur wieder den Factor der Potenz von \(r\) im einzelnen Summengliede anführen:}
\[\left\{\begin{aligned} &(-1)^\xi(16pq\cdot\xi^3+12ps\cdot\xi^2\eta-ns^2\cdot\eta^3), \\ &(-1)^\xi(4p^2\cdot\xi^3-3nps\cdot\xi\eta^2-n^2qs\cdot\eta^3). \end{aligned}\right. \tag{4}\] \NFolio{II}{358}Als Summationsbedingung gilt in allen vier Fällen:
\[\xi\equiv -\alpha\Mod{n}, \quad \eta\equiv 1\Mod{2}. \tag{5}\]

Für die Anzahl unterschiedener Modulsysteme der einzelnen Art gelten natürlich die Angaben, welche wir seinerzeit bei den \(\mathsf{X}_\alpha\)-Systemen ausführlich formulierten. Wie wir schon dort erörterten, wird dann beim Übergang zu einer bezüglich \(\Gamma_{3\psi}\) oder \(\Gamma_\psi\) äquivalenten Form \(f'\) das Modulsystem \(\mathsf{A}_\alpha\) direct in sich übergehen, während sich die beiden Systeme der \(z_\alpha\), wie auch die der \(y_\alpha\), der \(x_\alpha\), u. s. w. linear reproducieren. Diese Bemerkungen übertragen sich natürlich ohne weiteres auf die Modulsysteme der beiden Fälle I und III.

Während übrigens die Modulsysteme des vorigen Paragraphen ohne weiteres zur \(n^{\text{ten}}\) Stufe gehörten und als solche direct zu den bekannten Gestalten der Substitutionsgruppen (\Go{de-f-II-313}{p. 313}) hinführten, müssen die jetzt in Rede stehenden Systeme des Falles II zu diesem Ende erst einer Normierung mit einer geeigneten Potenz von \(\sqrt[4]{\Delta}\) unterzogen werden. Wir werden etwa \(\Delta^{\frac{\nu}{4}}\) hinzusetzen, wo \(\nu\) eine möglichst kleine, aber nicht negative ganze Zahl ist; solchergestalt erreichen wir offenbar, dass auch die normierten Grössen \emph{ganze} algebraische Modulformen \(n^{\text{ter}}\) Stufe sind. Den Zahlwert von \(\nu\) stellen wir aus den Reihenentwicklungen (1) etc. leicht durch die Forderung fest, dass offenbar \(f(\xi, \eta)+n\nu\) durch 4 teilbar sein muss; man hat also \(\nu\) aus der Congruenz:
\[2p\xi^2+2nq\xi\eta+n\frac{s}{2}\eta^2+n\nu\equiv 0, \Mod{4}\]
zu bestimmen. Dieselbe liefert, da \(p\), \(n\), \(q\) und \(\eta\) ungerade sind,
\[\begin{gathered} n\nu\equiv 2\xi^2+2\xi+3n\cdot\frac{s}{2}\equiv -n\cdot\frac{s}{2}, \\ \nu\equiv -\frac{1}{2}s, \Mod{4}. \end{gathered}\]
Nun folgt aber andrerseits aus (1) \Go{de-f-II-341}{p. 341}
\[s\equiv p(nq^2+1)\equiv p(n+1), \Mod{8},\]
so dass wir erhalten:
\[\nu\equiv -p\cdot\frac{n+1}{2}, \Mod{4}.\]
\emph{Der Wert der ganzen Zahl \(\nu\) ergiebt sich demgemäss aus der Tabelle:}
\[\left\{\begin{array}{llll} n=8h+1, & +3, & +5, & +7, \\ \nu=2+\left(\frac{-1}{p}\right), & 2, & 2-\left(\frac{-1}{p}\right), & 0. \end{array}\right. \tag{6}\]

\NFolio{II}{359}\emph{Letzten Endes haben wir für den Fall} III \emph{die nachfolgenden Modulsysteme:}

1) \emph{das eine System \((-1)^{\text{ter}}\) Dimension:}
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi, \eta}(-1)^{\frac{\eta-1}{2}}r^{\frac{f(\xi, \eta)}{4n}}; \tag{7}\]

2) \emph{die beiden Systeme der \((-2)^{\text{ten}}\) Dimension:}
\[\left\{\begin{aligned} z_\alpha^{(1)} &= \left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}(-1)^{\frac{\eta-1}{2}}\xi\cdot r^{\frac{f(\xi, \eta)}{4n}}, \\ z_\alpha^{(2)} &= \left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}(-1)^{\frac{\eta-1}{2}}\eta\cdot r^{\frac{f(\xi, \eta)}{4n}}. \end{aligned}\right. \tag{8}\]
Auch weiterhin ist gegenüber den Formeln (1) bis (4), äusserlich genommen, der einzige Unterschied der, dass an Stelle des Factors \((-1)^\xi\) unter den Summenzeichen überall \((-1)^{\frac{\eta-1}{2}}\) tritt; die Summationsbedingung (5) bleibt gleichfalls in unveränderter Gestalt bestehen.~---

Um die Entwicklungen des \Go{de-2-5-3-s3}{§ 3} allseitig verallgemeinert zu haben, werden wir mit den bislang mitgeteilten Reihenentwicklungen für unsere Moduln noch \emph{Umordnungen nach ansteigenden Potenzen von \(r\)} vornehmen. Die dabei eintretenden ganzzahligen Entwicklungscoefficienten mögen wir als Functionen des jeweiligen Exponenten \(m\) wie oben jetzt allgemein durch \(\chi(m)\) bezeichnen und wollen, um wenigstens eine erste nähere Unterscheidung zu besitzen, dem \(\chi\) als unteren Index die Dimensionzahl\Sic{k248} der betreffenden Modulform anhängen. So erhalten wir z. B. im Falle I:
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_m\chi_1(m)\cdot r^{\frac{m}{n}}, \quad m\equiv 2^{-1}p\alpha^2\Mod{n}, \tag{9}\]
wo \(\chi_1(m)\) die Anzahl derjenigen Darstellungen von \(m\) in der Gestalt:
\[m=\frac{1}{2}p\xi^2+nq\xi\eta+ns\eta^2\]
ist, für welche \(\xi\equiv -\alpha\Mod{n}\) ist. Oder um ein anderes Beispiel zu gebrauchen, so erhalten wir für das zweite System der \(z_\alpha\) im Falle II:
\[z_\alpha=\left(\frac{2\pi}{\omega_2}\right)^2\sum_m\chi_2(m)\cdot r^{\frac{m}{4n}}, \quad m\equiv 2p\alpha^2+2n\alpha+p\frac{n(n+1)}{2}, \Mod{4n}, \tag{10}\]
wobei \(\chi_2(m)\) definiert ist durch die Summe:
\[\chi_2(m)=\sum(-1)^\xi\eta, \tag{11}\] \NFolio{II}{360}ausgedehnt über alle, den Bedingungen (5) genügenden Darstellungen von \(m\) in der Gestalt:
\[m=2p\xi^2+2nq\xi\eta+\frac{ns}{2}\eta^2.\]
Man wird leicht in entsprechender Weise für die übrigen Modulsysteme Reihen nach ansteigenden Potenzen von \(r\) entwickeln und die Eigenart der dabei eintretenden Entwicklungscoefficienten, als arithmetischer Functionen der zugehörigen Exponenten \(m\), formulieren.

\ShortRule
Die hiermit gegebene Betrachtung der oft genannten Modulsysteme bietet übrigens noch nichts Abgeschlossenes dar. Vor allen Dingen haben wir überall nicht die Frage berührt, ob nicht das einzelne Modulsystem dadurch zum Fortfall kommt, dass die betreffenden Terme in den Potenzentwicklungen der bezüglichen \(\mathsf{X}_\alpha(u, v)\) überhaupt nicht auftreten. So fehlen im Falle \(p=1\), wie man in (3) \Go{de-f-II-352}{p. 352} nachsehen wolle, die Systeme der \(\mathsf{A}_\alpha\); auch werden in diesem Falle die beiden Systeme der \(z_\alpha\) und ebenfalls diejenigen der \(y_\alpha\) nicht wesentlich von einander verschieden sein, wie man leicht feststellt. Untersuchungen über etwaiges identisches Verschwinden der einzelnen Systeme oder über Identischwerden verschiedener Systeme lassen sich wohl zumeist nicht schwer durchführen; so z. B. beweist man leicht, dass die bei \(n=4h+3\) eintretenden Systeme (9) der \(\mathsf{A}_\alpha\) niemals identisch verschwinden können, insofern die zugehörigen Entwicklungscoefficienten \(\chi_1(m)\) immer wesentlich positive Zahlen sind. Inzwischen wollen wir derartige ergänzende Betrachtungen hier nicht ausführen. In der That soll es sich auch im folgenden nicht so sehr um einen systematischen Ausbau der hier besprochenen, analytischen Ergebnisse handeln; es sollen vielmehr wieder die principiellen \emph{algebraischen} Überlegungen unserer früheren Modullehre in Kraft treten, wobei wir die Wendung auf eine \emph{systematische Theorie der \Sp{ganzen} Modulformen} nehmen. Hierbei werden uns dann alle bis nun aus der Theorie der doppeltperiodischen Functionen gezogenen Ergebnisse als wertvolle Hülfsmittel der Rechnung willkommen sein.

\clearpage
\UnitStart{2-5-4}{3}{V, 4. Formentheoretisch-analytische Ausführungen im Gebiete der niedersten Stufenzahlen}{4}
\NFolio{II}{361}\ChapNo{Viertes Kapitel.}\ChapTitle{Formentheoretisch-analytische Ausführungen im Gebiete der niedersten Stufenzahlen\Fn{Die Entwicklungen des vorliegenden Kapitels rühren, soweit andere Angaben nicht ausdrücklich gemacht sind, vom \Sp{Herausgeber} her.}.}
Im Voraufgehenden haben wir alle Vorbereitungen getroffen, um den am Schlusse des dritten Abschnitts in Bd. I unterbrochenen Gedankengang wieder aufzunehmen und mit Erfolg weiterzuführen. Die auf directen Riemann'schen Schlussweisen basierenden functionentheoretisch-algebraischen Ausführungen dehnten wir damals nur bis zur Stufe \(n=7\) aus. Bei den höheren Stufen konnten wir nämlich die zugehörigen Functionen nicht ohne weiteres in einer derart durchgebildeten Gestalt erkennen, dass daraufhin die endgültige Auflösung des functionentheoretischen Grundproblems für diese Stufen ausführbar gewesen wäre. Jetzt besitzen wir aber in den Teilwerten, den transformierten Moduln, endlich aber in den Grössensystemen \(\mathsf{A}_\alpha\), \(z_\alpha\) etc. des vorigen Kapitels durchaus specificierte Functionen einer beliebigen Stufenzahl, deren Werte aus den Reihenentwicklungen stets berechnet werden können; ausgerüstet mit diesen Mitteln, \emph{werden wir der Behandlung des functionentheoretischen Grundproblems im Gebiete der Congruenzgruppen jetzt denjenigen Ausbau verleihen, der uns zur Zeit erreichbar scheint.}

Das erste in dieser Hinsicht anzustrebende Ziel wird offenbar sein müssen, dass wir für die Stufenzahlen \(n\leqq 7\) die Vermittlung herstellen zwischen den mit analytischer Rechnung geführten Entwicklungen der voraufgehenden Kapitel und den bezüglichen Resultaten von Bd. I. Indem wir aber hierbei überall die engste Beziehung der analytisch definierten Moduln zu jenen Grössensystemen gewahr werden, die in I jeweils als die einfachsten Modulfunctionen ihrer Stufen erkannt wurden, gewinnen unsere in dem vorliegenden Kapitel durchzuführenden Entwicklungen über die ersten sieben Stufenzahlen noch in anderer Hinsicht Bedeutung. Dadurch nämlich, dass wir die Moduln des Bd. I in den \(\mathsf{A}_\alpha\), \(z_\alpha\) etc. ausdrücken lernen, entspringen für erstere \NFolio{II}{362}Grössen \emph{analytische Bildungsgesetze} in Gestalt von Potenzreihenentwicklungen nach \(r\). Die Aufstellung derartiger expliciter Darstellungen für die Congruenzmoduln bezeichneten wir aber bereits in I \Go{de-f-I-762}{p. 762} als eine auch für die niederen Stufen noch zu lösende Aufgabe der Modultheorie.

Allenthalben sind es übrigens \emph{ganze} algebraische Modul\emph{formen}, mit denen wir in der Folge beschäftigt sind. Wir bringen bei ihrer Betrachtung ein formentheoretisches Schlussverfahren zur Durchbildung, für welches wir in dem gleich folgenden \Go{de-2-5-4-s1}{§ 1} die Grundlinien ziehen, und das, wie wir an zahlreichen Beispielen sehen werden, von ausserordentlicher Brauchbarkeit ist. Auch schon früher hatten wir wiederholt Gelegenheit, uns der Modul\emph{formen} zu bedienen; wir können aber im Hinblick auf die künftigen Entwicklungen geradezu sagen, \emph{dass die Durchführung der analytischen Ansätze am zweckmässigsten überall an die formentheoretischen Principien anknüpft.} Wir befinden uns in Ansehung dieser Auffassung in voller Übereinstimmung mit derjenigen Tendenz, welche zu Beginn des nächsten Abschnitts zur durchgreifenden Geltung kommen soll; wir werden dort ganz allgemein auf beliebigen Riemann'schen Flächen nicht mit algebraischen Functionen, sondern mit den zugehörigen \emph{algebraischen Formen} operieren.

Erwähnen wir endlich noch, dass wir zwischendurch verschiedentlich Gelegenheit nehmen, arithmetische Anwendungen unserer Untersuchungen einzuschalten. Dieselben werden die Darstellung ganzer Zahlen durch quadratische Formen betreffen und basieren, wie man leicht ermessen wird, auf der zahlentheoretischen Natur der Entwicklungscoefficienten in den Potenzreihen des vorigen Kapitels.

\SecHead{\SecMark{2-5-4-s1}{§ 1. Principien für die Betrachtung ganzer algebraischer Modulformen}}{§ 1.}{Principien für die Betrachtung ganzer algebraischer Modulformen.}
Die Betrachtung der Modulformen war bereits in Bd. I wiederholt neben diejenige der Functionen getreten; für die erste Stufe kommen die Entwicklungen \Go{de-f-II-117}{p. 117} ff. in Betracht, für die Stufen 2 bis 5 \Go{de-f-II-615}{p. 615} ff. und endlich für die siebente Stufe \Go{de-f-II-692}{p. 692} ff.\Fn{An letzter Stelle sehe man insbesondere die Note unter der Seite 694, deren allgemein gültige Gesichtspunkte wir hier nicht nochmals wiederholen.}. War es dort der Differentiationsprocess, vermöge dessen wir aus den Modulfunctionen mittelbarer Weise Formen herstellen konnten, so treten uns die voraufgehend aus der Theorie der doppeltperiodischen Functionen entnommenen Grössen unmittelbar als Modulformen entgegen. Wenn es sich jetzt weiterhin darum handeln soll, Betrachtungen auf den Fundamentalpolygonen \NFolio{II}{363}oder den zugehörigen Riemann'schen Flächen anzustellen, so würden wir von den Formen sogleich durch Quotientenbildung zu den Functionen zurückgehen können. Inzwischen ist es, wie man noch sehen wird, von grösster Wichtigkeit, \emph{die Formen unmittelbar als auf dem Polygon bez. der Fläche existierende Grössen anzusehen und in diesem Sinne mit ihnen zu arbeiten.} Einige principielle Gesichtspunkte für diese Art der Betrachtung sollen hier vorab zusammengestellt werden.

Es sollen hier einzig diejenigen Modulformen \(z(\omega_1, \omega_2)\) einer Untergruppe \(\Gamma_\mu\) in Betracht gezogen werden, welche im Innern des zugehörigen Polygons nirgends unendlich werden, Grössen, die wir, wie bislang, so auch fernerhin, als \emph{ganze} Modulformen der \(\Gamma_\mu\) bezeichnen. Dabei soll nicht ausgeschlossen sein, dass \(z\) sich bei den Substitutionen der \(\Gamma_\mu\) nur erst bis auf einen Factor reproduciert; wir nannten in diesem Falle \(z(\omega_1, \omega_2)\) der Untergruppe \(\Gamma_\mu\) „adjungiert“ und behalten diese Ausdrucksweise bei. Der bei Ausübung von Substitutionen der \(\Gamma_\mu\) auftretende Factor ist übrigens stets eine Einheitswurzel, so dass insbesondere eine gewisse Potenz von \(z\) „absolut“ zur \(\Gamma_\mu\) gehört.

Eine ganze Modulform ist ferner, wie wir wissen, die Wurzel einer algebraischen Gleichung, deren Coefficienten \emph{ganze} rationale Functionen von \(g_2\), \(g_3\) sind, während insbesondere der Coefficient des höchsten Gliedes die Einheit ist. Es folgt daraus, dass ganze algebraische Modulformen stets eine ganzzahlige \emph{negative} Dimension in \(\omega_1\), \(\omega_2\) aufweisen. Die einfachsten ganzen Modulformen sind natürlich \(g_2\), \(g_3\) und \(\Delta\); sie gehören zur ersten Stufe, während \(\sqrt[12]{\Delta}\) dieser Stufe adjungiert ist.

In einem beliebigen Punkte des Polygons \(F_\mu\) ist der Wert der zugehörigen Modulform \(z\) nur bis auf eine Potenz von \(\omega_2\) fixiert, sofern an der betreffenden Stelle \(z\) nicht gerade verschwindet. Dieses letztere wird natürlich stets an vereinzelten Stellen des Polygons \(F_\mu\) eintreten, und wir wollen jetzt insbesondere die Anzahl einfacher Nullpunkte von \(z\), gemessen im Polygon \(F_\mu\), als \emph{Wertigkeit} der ganzen Modulform \(z\) bezeichnen. Das Interessante ist, dass diese Wertigkeit ganz allein von der Dimension der Form und dem Index der Untergruppe abhängt, nicht aber von der besonderen gerade vorliegenden Modulform. Es gilt nämlich der Satz: \emph{Eine ganze algebraische Modulform \(z\) der Dimension \(-\nu\), die der Untergruppe \(\Gamma_\mu\) vom Index \(\mu\) adjungiert ist, hat auf dem Polygon \(F_\mu\) die Wertigkeit \(\frac{\mu\nu}{12}\).}

Gehöre nämlich die \(k^{\text{te}}\) Potenz von \(z\) der \(\Gamma_\mu\) absolut an, so werden \NFolio{II}{364}\(z^{12k}\) und \(\Delta^{k\nu}\) zwei zur \(\Gamma_\mu\) gehörende ganze Modulformen gleicher Dimension sein, deren Quotient somit eine Modulfunction der \(\Gamma_\mu\) ist. Es hat nun \(\Delta\) in jedem einzelnen Doppeldreieck von \(F_\mu\) einen einfachen Nullpunkt (nämlich in der Spitze mit dem Winkel Null desselben, cf. I \Go{de-f-I-128}{p. 128}) und ist sonach auf \(F_\mu\) von der Wertigkeit \(k\mu\nu\). Von derselben Wertigkeit muss somit auch \(z^{12k}\) sein, so dass wir von hier aus für die Modulform \(z\) die im oben formulierten Satze angegebene Wertigkeit finden.

So oft \(\mu\nu\) nicht durch 12 teilbar ist, wird die Wertigkeit von \(z\) auf \(F_\mu\) eine \emph{gebrochene} Zahl sein. Dieses der Theorie der Modul\emph{functionen} eines Polygons \(F_\mu\) fremde Vorkommnis ist uns demgegenüber bei den \emph{Formen} selbst der ersten Stufe bereits seit lange bekannt. Die Modulform \(g_2\) hatte, wie wir in I \Go{de-f-I-128}{p. 128} direct nachwiesen, im einzelnen Doppeldreieck oder anders ausgesprochen in der \(J\)-Ebene bei \(J=0\) einen Nullpunkt der Ordnung \(\frac{1}{3}\), die Form \(g_3\) einen Nullpunkt der Ordnung \(\frac{1}{2}\) bei \(J=1\); beides ist jetzt in Übereinstimmung mit unserem allgemeinen Satze.

Nullpunkte gebrochener Ordnung können nicht an jeder beliebigen Stelle der Fläche \(F_\mu\) auftreten: \emph{sie bleiben vielmehr eingeschränkt auf solche Ecken \(a\), \(b\), \(c\) der Einteilung von \(F_\mu\), für welche die Beziehung von \(F_\mu\) auf die \(\omega\)-Halbebene aufhört, eine conforme zu sein.} Des näheren werden an den Stellen \(a\), die auf \(F_\mu\) nur von zwei Elementardreiecken umgeben sind, --- wir wollen dafür kurz sagen in den „Ausnahmepunkten \(a\)“ --- jedenfalls nur Nullpunkte der gebrochenen Ordnung \(\frac{m}{2}\) auftreten können, desgleichen in den Ausnahmepunkten \(b\) Nullpunkte der Ordnung \(\frac{n}{3}\), wo \(m\) und \(n\) ganze Zahlen sind. Ist nämlich \(z\) von der Dimension \(-\nu\), so wird \(\omega_2^\nu z\) eine eindeutige Function von \(\omega\) allein sein, die sich als solche in der Umgebung einer im „Innern“ der Halbebene gelegenen Stelle \(\omega_0\) nach \emph{ganzen} Potenzen von \((\omega-\omega_0)\) entwickeln lässt. Aus diesem Umstande ergeben sich die mitgeteilten Sätze unmittelbar.

Betrachtungen der letzteren Art sind von folgendem, weiterhin oft zur Verwendung kommenden allgemeinen Princip beherrscht: \emph{Sind \(z\) und \(z'\) zwei zu der gleichen Dimension gehörende, der \(\Gamma_\mu\) adjungierte Modulformen, welche gegenüber den Erzeugenden der \(\Gamma_\mu\) das gleiche multiplicative Verhalten zeigen, und verschwindet \(z\) in einem Ausnahmepunkte \(a\), \(b\) oder \(c\) der Fläche \(F_\mu\) in gebrochener Ordnung, so muss \(z'\) an eben dieser Stelle gleichfalls in gebrochener Ordnung verschwinden, und zwar so, dass die Differenz der beiderlei Ordnungen eine \Sp{ganze} Zahl wird.} Der Beweis dieses Satzes wird unmittelbar aus dem Umstande evident, \NFolio{II}{365}dass der Quotient von \(z\) und \(z'\) eine algebraische Function der Fläche \(F_\mu\) ist. Beispiele für die ausgesprochene Regel werden wir weiter unten in grosser Zahl kennen lernen. Es verdient übrigens sogleich bemerkt zu werden, dass in einer Ecke \(c\) von \(F_\mu\) eine \emph{absolut} zur \(\Gamma_\mu\) gehörende Form \(z\) immer nur in \emph{ganzzahliger} Ordnung zu Null werden kann, im Gegensatz zu jenen Verhältnissen, die wir schon bei \(g_2\) und \(g_3\) für die Ausnahmepunkte \(a\) und \(b\) kennen lernten; man wird die fragliche Behauptung betreffs der Punkte \(c\) leicht aus der analytischen Darstellung der gedachten Modulform \(z\) in \(r\) schliessen.

Man mag noch die Frage aufwerfen, wie viele linear-unabhängige ganze Modulformen einer vorgeschriebenen Dimension \(-\nu\) auf \(F_\mu\) existieren mögen. In diesem Betracht giebt der Riemann-Roch'sche Satz (I \Go{de-f-I-549}{p. 549}) das nachfolgende, leicht zu bestätigende Resultat: \emph{Eine einzelne, der \(\Gamma_\mu\) adjungierte Modulform \(z\) der Dimension \(-\nu\) gehört immer einem System von:}
\[\frac{\mu\nu}{12}-p+\tau+1 \tag{1}\]
\emph{linear-unabhängigen ganzen Modulformen \((-\nu)^{\text{ter}}\) Dimension an, welche gegenüber den Erzeugenden der \(\Gamma_\mu\) dasselbe multiplicative Verhalten zeigen, wie \(z\)}; hierbei ist in bekannter Weise \(\tau\) die Anzahl linear-unabhängiger Functionen \(\varphi\) der Fläche \(F_\mu\), welche zugleich in den Nullpunkten von \(z\) verschwinden. Diese Regel werden wir sogleich in einigen Fällen des Geschlechtes \(p=0\) anzuwenden haben.

\SecHead{\SecMark{2-5-4-s2}{§ 2. Von den ganzen Modulformen zweiter Stufe und ihren Bildungsgesetzen}}{§ 2.}{Von den ganzen Modulformen zweiter Stufe und ihren Bildungsgesetzen.}
Die Betrachtung der ganzen Modulformen \emph{erster} Stufe dürfte durch die Entwicklungen in I \Go{de-f-I-117}{p. 117} u. f., sowie durch die analytischen Darstellungen, ebenda \Go{de-f-I-151}{p. 151} u. f., zu vollem Abschluss gebracht sein. Man gehe demnach gleich zur Hauptcongruenzgruppe \emph{zweiter} Stufe \(\Gamma_6\) und bemerke, dass eine zugehörige ganze Modulform der Dimension \(-\nu\) auf \(F_6\) die Wertigkeit \(\frac{\nu}{2}\) besitzt. Indem wir hier nur von solchen Modulformen \(z\) handeln, die „absolut“ der \(\Gamma_6\) zugehören, wird \(\nu\) gerade sein müssen, und also ist der kleinste Wert von \(\nu\), der hier überhaupt eintreten kann, \(\nu=2\). Die zu \(\nu=2\) gehörenden \(z\) sind aber einwertig, \emph{so dass es nach der eben abgeleiteten Regel} (1) \Go{de-2-5-4-s1}{§ 1} \emph{nur \Sp{zwei} von einander linear-unabhängige Grössen dieser Art geben kann}, da für die \(\Gamma_6\) das Geschlecht \(p=0\) ist. Besitzen wir solche zwei Grössen in \(z_0\) und \(z_1\), so ist weiter sofort evident, \emph{dass jede ganze Modulform} \NFolio{II}{366}\emph{zweiter Stufe der Dimension \(-2\nu\) eine ganze homogene Function \(\nu^{\text{ten}}\) Grades von \(z_0\) und \(z_1\) ist.}

Es ist nun ein Leichtes, die beiden postulierten Moduln \(z_0\), \(z_1\) thatsächlich herzustellen. Zufolge \Go{de-f-II-29}{p. 29} ff. waren nämlich die vierten Potenzen der drei zweiten \(\sigma\)-Teilwerte gegenüber den Substitutionen der homogenen \(\Gamma_6\) absolut invariant; ein Gleiches gilt demnach auch von den drei Producten \(\sigma_{\lambda\mu}^4\sqrt{\Delta}\), die zufolge (4) \Go{de-f-II-30}{p. 30} von constanten Factoren abgesehen mit den drei Grössen:
\[\left(\frac{2\pi}{\omega_2}\right)^2\vartheta_0^4, \quad \left(\frac{2\pi}{\omega_2}\right)^2\vartheta_2^4, \quad \left(\frac{2\pi}{\omega_2}\right)^2\vartheta_3^4 \tag{1}\]
identisch waren. Dass aber diese Grössen \emph{ganze} Modulformen sind, ist aus ihren Reihenentwicklungen unmittelbar evident; es besteht denn auch (in Übereinstimmung mit unserem vorhin formulierten Satze) zwischen ihnen eine bekannte lineare Relation, die man in (5) \Go{de-f-II-30}{p. 30} aufgezeichnet findet.

Man könnte nun \(z_0\) und \(z_1\) direct mit zweien unter den drei Grössen (1) identisch nehmen; indessen ist es zweckmässig, zu setzen:
\[z_0=\tfrac{1}{2}\left(\frac{2\pi}{\omega_2}\right)^2(\vartheta_0^4+\vartheta_3^4), \quad z_1=\left(\frac{2\pi}{\omega_2}\right)^2\vartheta_2^4, \tag{2}\]
wobei man bemerken wolle, dass bei der Gestalt der Relation (5) \Go{de-f-II-30}{p. 30} auch wirklich \(z_0\) und \(z_1\) von einander linear-unabhängig sind.

Die Reihenentwicklungen, welche wir für diese beiden Grössen aus den \(\vartheta\)-Reihen abzuleiten haben, schliessen sich in ihrem Bildungsgesetze unmittelbar an die Reihen des vorigen Kapitels an; nur sind es nicht, wie dort, \emph{binäre} quadratische Formen, sondern \emph{quaternäre}, welche in den Exponenten von \(r\) auftreten. In der That können wir ja z. B. die \(\vartheta_2\)-Reihe in die Gestalt setzen:
\[\vartheta_2=\sum r^{\frac{\xi^2}{8}},\]
wo \(\xi\) alle positiven und negativen ungeraden Zahlen zu durchlaufen hat (cf. I \Go{de-f-I-160}{p. 160}). Indem also \(\xi_1\), \(\xi_2\), \(\xi_3\), \(\xi_4\) unabhängig von einander alle eben diese Zahlreihe durchlaufen, wird
\[\vartheta_2^4=\sum r^{\frac{\xi_1^2+\xi_2^2+\xi_3^2+\xi_4^2}{8}} \tag{3}\]
sein. Ebenso findet man:
\[\vartheta_3^4=\sum r^{\frac{\xi_1^2+\xi_2^2+\xi_3^2+\xi_4^2}{2}}, \tag{4}\]
wo jetzt die \(\xi\) unabhängig von einander ohne Unterschied alle ganzen Zahlen durchlaufen sollen; den entsprechenden Ausdruck für \(\vartheta_0^4\) wird man leicht bilden. Indem wir die in Rede stehenden Reihen jetzt nach ansteigenden Potenzen von \(r\) anordnen, \emph{kommen nach leichter} \NFolio{II}{367}\emph{Zwischenrechnung für unsere beiden Modulformen \((-2)^{\text{ter}}\) Dimension \(z_\alpha\) die nachfolgenden Reihenentwicklungen:}
\[\left\{\begin{aligned} z_0 &= \left(\frac{2\pi}{\omega_2}\right)^2\sum\chi(m)r^m, \\ z_1 &= \left(\frac{2\pi}{\omega_2}\right)^2\sum_{m\equiv 1\,(\text{md. }2)}\chi'(m)r^{\frac{m}{2}}; \end{aligned}\right. \tag{5}\]
\emph{dabei bedeutet \(\chi(m)\) die Anzahl unterschiedener Darstellungen von \(2m\) in der Gestalt:}
\[2m=\xi_1^2+\xi_2^2+\xi_3^2+\xi_4^2 \tag{6}\]
\emph{durch beliebige ganze Zahlen, während \(\chi'(m)\) die Anzahl der Darstellungen von \(4m\) in der Gestalt:}
\[4m=\xi_1^2+\xi_2^2+\xi_3^2+\xi_4^2 \tag{7}\]
\emph{durch beliebige ungerade Zahlen ist.} Zwei Darstellungen, bei denen die gleichen Zahlwerte \(\xi_i\), jedoch in verschiedenen Anordnungen auftreten, müssen hierbei, wie man leicht überblickt, als verschieden angesehen werden. Natürlich kommen hierbei für \(z_0\) beliebige ganze positive Zahlen \(m\) zur Verwendung, für \(z_1\) hingegen nur die ungeraden Zahlen \(m\).

Die in I \Go{de-f-I-628}{p. 628} durch den Differentiationsprocess hergeleiteten Moduln \(\lambda_3\), \(\lambda_4\) der zweiten Stufe können als Grössen der Dimension \(+4\) noch keine ganze Modulformen sein. Dass aber die Producte \(\lambda_3\sqrt{\Delta}\), \(\lambda_4\sqrt{\Delta}\) solche sind und direct zu den Grössen (1) zurückführen, zeigten wir auf etwas anderem Wege bereits oben \Go{de-f-II-29}{p. 29} u. f.

Ganze Modulformen \((-2)^{\text{ter}}\) Dimension der \(\Gamma_6\) sind nun auch \emph{die drei zweiten \(\wp\)-Teilwerte \(\wp_{\lambda\mu}\)}; sie werden demnach direct lineare Combinationen der \(z_0\), \(z_1\) sein, und zwar schliessen wir insbesondere ohne weitere Rechnung auf die Relation:
\[\wp_{01}=cz_0 \tag{8}\]
aus dem Verhalten unserer Grössen gegenüber der Substitution \(S\). Diese Beziehungen zwischen den Teilwerten \(\wp_{\lambda\mu}\) und den \(z_0\), \(z_1\) haben deshalb einiges Interesse, weil wir für die \(\wp_{\lambda\mu}\) oben (\Go{de-f-II-12}{p. 12} u. f.) Reihen kennen lernten, die ein ganz anderes Bildungsgesetz befolgen, als die Reihen (5) der \(z_\alpha\). Wenn wir z. B. den Fall der Gleichung (8) noch etwas näher verfolgen sollen, so kommt hier die Reihenentwicklung (3) \Go{de-f-II-12}{p. 12} in Betracht, und zwar für \(n=2\), \(\mu=1\); \(h_1(m)\) hat hier, wie man in (5) \Go{de-f-II-13}{p. 13} nachsehen wolle, die Bedeutung der vierfachen Summe aller ungeraden Teiler von \(m\). Ist also, einfach genommen, \(\Phi_2(m)\) \emph{die Summe aller gegen \(2\) primen Teiler von \(m\)}, so kommt:
\[6\wp_{01}=\left(\frac{2\pi}{\omega_2}\right)^2\left\{1+24\sum_{m=1}^\infty\Phi_2(m)r^m\right\}. \tag{9}\] \NFolio{II}{368}Da nun \(\chi(m)\) für \(m=0\) offenbar 1 ist, so wird \(c\) in Formel (6\Sic{k249}) mit \(\frac{1}{6}\) identisch sein, und also muss die erste Reihe (5) mit (9) direct identisch sein. Es folgt daraus das arithmetische Ergebnis: \emph{Ist \(m\) irgend eine positive ganze Zahl, so ist die Anzahl unterschiedener Darstellungen von \(2m\) in der Gestalt} (6) \emph{gleich der \(24\)-fachen Summe aller ungeraden Teiler von \(m\).} Nehmen wir z. B. \(m=10\), so kommen, wenn wir von der Folge der \(\xi\) absehen und sie alle positiv nehmen, nur die beiden Quadrupel \((4,\penalty300  2,\penalty300  0,\penalty300  0)\), \((3,\penalty300  3,\penalty300  1,\penalty300  1)\) in Betracht. Das erste Quadrupel giebt nun, wenn wir alle möglichen Permutationen anwenden, \emph{zwölf} Darstellungen, das zweite aber \emph{sechs} solche durch lauter positive Zahlen \(\xi\). Nehmen wir jetzt auch noch alle verschiedenen Zeichencombinationen, so giebt offenbar die einzelne der zwölf Folgen des ersten Quadrupels stets \emph{vier}, die einzelne Folge des zweiten Quadrupels stets 16 Darstellungen von 20. Die Gesamtanzahl der letzteren ist somit \(4\cdot 12+16\cdot 6=144\). Auf der anderen Seite ist \(\Phi_2(10)=6\) und also in der That \(24\cdot\Phi_2(10)=144\).

Es schliesst sich dieses arithmetische Ergebnis unmittelbar an den bekannten Satz von \Name{Jacobi} an, welcher das Zeichen \(\chi'(m)\), wie wir es vorhin definierten, betrifft\Fn{\emph{Note sur la décomposition d'un nombre donné en quatre carrés}, Crelle's Journal Bd. 3 (1828) oder Werke Bd. I p. 247.}. Wir wären direct zu diesem Resultat gelangt, wenn wir die Identität:
\[\wp_{10}-\wp_{11}=cz_1\]
an Stelle von (8) behandelt hätten und die linke Seite von \Go{de-f-II-12}{p. 12} oder auch von I \Go{de-f-I-150}{p. 150} (4) aus in eine Potenzreihe nach \(r\) entwickelt hätten. Man bemerke übrigens, dass unserer Ableitung des arithmetischen Satzes der functionentheoretische Schluss auf die Identität von \(6\wp_{01}\) und \(z_0\) zu Grunde liegt, während bei Jacobi die förmliche Transformation der Reihen an dessen Stelle tritt\Fn{Man vgl. insbesondere die eleganten Entwicklungen in den letzten Artikeln der Fundamenta nova, sowie die Schlussbemerkung ebenda.}. Dieser Umstand wird wesentlich, wenn wir weiterhin bei den höheren Stufen ähnliche Ergebnisse erzielen wollen. Da wird wiederum der functionentheoretische Schluss auf die Identität gewisser Reihen ohne weiteres vollziehbar sein; aber eine wirkliche Transformation der verschiedenen Reihen in einander würde hier deshalb umständlicher ausfallen, weil man bei den höheren Stufen nicht eine ebenso durchgebildete analytische Theorie vorfindet, wie sie für \(n=2\) durch Jacobi geliefert ist\Fn{Arithmetische Anwendungen der \(\vartheta\)-Functionen, in Jacobi's Sinne entwickelt, hat neuerdings insbesondere \Name{Hermite} wiederholt entwickelt; dabei treten neben den Teilersummen auch die Classenanzahlen quadratischer Formen von negativer Determinante als Entwicklungscoefficienten von Potenzreihen auf. Vgl. z. B. \emph{„Remarques sur les formes quadratiques de déterminant négatif“}, Bulletin des sciences mathem. (2) Bd. 10 (1886), sowie vornehmlich die Abhandlung \emph{„Sur quelques conséquences arithmétiques des formules de la théorie des fonctions elliptiques“}, Acta mathem. Bd. 5 (1884). In der letzteren Arbeit werden für gewisse cubische Verbindungen der \(\vartheta\) eigenartige Darstellungen entwickelt, welche auf anderem Wege bereits früher von \Name{Kronecker} gefunden waren (cf. Berl. Ber. von 1875). Man sehe endlich die Note von \Name{Lipschitz}, \emph{Sur une formule de M. Hermite}, Crelle's Journ. Bd. 100 (1886).}.

\NFolio{II}{369}\SecHead{\SecMark{2-5-4-s3}{§ 3. Die ganzen Modulformen dritter Stufe ξ₃, ξ₄ und √[3]Δ. Beziehung derselben zu den Teilwerten ℘λ, μ, ℘λ, μ'}}{§ 3.}{Die ganzen Modulformen dritter Stufe \(\xi_3\), \(\xi_4\) und \(\sqrt[3]{\Delta}\). Beziehung derselben zu den Teilwerten \(\wp_{\lambda, \mu}\), \(\wp_{\lambda, \mu}'\).}
Auch bei \(n=3\) führen uns die Principien des \Go{de-2-5-4-s1}{§ 1}, wenigstens für das Gebiet der absolut zur dritten Stufe gehörenden Modulformen, zu abgeschlossenen Resultaten. Da das hierher gehörende Polygon zwölf Doppeldreiecke hat, so kann es auf demselben ganze Modulformen der Dimension \(-1\) geben, welche einwertig ausfallen würden. Das Polygon \(F_{12}\) hat jedenfalls keine Ausnahmepunkte \(a\), \(b\), so dass der eine Nullpunkt einer Form fraglicher Art eine noch nicht näher fixierte Lage auf \(F_{12}\) haben würde. \emph{Eben dieserhalb kann es nur \Sp{zwei} linear-unabhängige ganze Modulformen dritter Stufe \((-1)^{\text{ter}}\) Dimension geben, in welchen dann jede ganze Modulform dritter Stufe \((-\nu)^{\text{ter}}\) Dimension als ganze homogene Function \(\nu^{\text{ten}}\) Grades darstellbar ist.}

Zwei Grössen der postulierten Art besitzen wir nun in dem binären Modulsystem \(\mathsf{A}_0\), \(\mathsf{A}_1\), welches für \(n=3\) von der Formel (2) \Go{de-f-II-355}{p. 355} geliefert wird. Die analytischen Darstellungen dieser Grössen sind zufolge einer leichten Zwischenentwicklung:
\[\mathsf{A}_0=\frac{2\pi}{\omega_2}\sum r^{\xi^2+3\xi\eta+3\eta^2}, \tag{1}\]
wo \(\xi\), \(\eta\) alle Combinationen ganzer Zahlen durchlaufen sollen, und:
\[\mathsf{A}_1=\frac{2\pi}{\omega_2}\sum r^{\frac{\xi^2+3\xi\eta+3\eta^2}{3}} \tag{2}\]
mit der hinzukommenden Bedingung \(\xi\equiv 2\Mod{3}\). Die Anordnungen nach ansteigenden Potenzen von \(r\) führen auf folgende Bildungsgesetze unserer Moduln:
\[\mathsf{A}_0=\frac{2\pi}{\omega_2}\sum\chi(m)r^m, \tag{3}\]
\emph{wo \(\chi(m)\) die Anzahl unterschiedener Darstellungen von \(m\) durch die Form \(\xi^2+3\xi\eta+3\eta^2\) oder durch die mit ihr äquivalente Form \(\xi^2+\xi\eta+\eta^2\) ist}, während sich für \(\mathsf{A}_1\) die Entwicklung anschliesst:
\[\mathsf{A}_1=\frac{2\pi}{\omega_2}\sum\chi'(m)r^{\frac{m}{3}}, \quad m\equiv 1\Mod{3}, \tag{4}\] \NFolio{II}{370}\emph{wo \(\chi'(m)\) die halbe Anzahl aller Darstellungen der mit \(1\Mod{3}\) congruenten Zahl \(m\) durch die Form \(\xi^2+\xi\eta+\eta^2\) ist.} Die Anfangsglieder der Potenzentwicklungen (3) und (4) sind:
\[\left\{\begin{aligned} \mathsf{A}_0 &= \frac{2\pi}{\omega_2}(1+6r+6r^3+6r^4+\cdots), \\ \mathsf{A}_1 &= \frac{2\pi}{\omega_2}\cdot 3r^{\frac{1}{3}}(1+r+2r^2+2r^4+\cdots). \end{aligned}\right. \tag{5}\]

Die Wirkung der Substitutionen \(S\) und \(T\) auf \(\mathsf{A}_0\), \(\mathsf{A}_1\) berechnet man nach den Formeln (3) und (4) \Go{de-f-II-313}{p. 313} zu:
\[\left\{\begin{array}{lrlrl} (S) & \mathsf{A}_0' &= \mathsf{A}_0, & \mathsf{A}_1' &= \varrho\mathsf{A}_1, \\ (T) & i\sqrt{3}\mathsf{A}_0' &= \mathsf{A}_0+2\mathsf{A}_1, & i\sqrt{3}\mathsf{A}_1' &= \mathsf{A}_0-\mathsf{A}_1, \end{array}\right. \tag{6}\]
wobei man nur berücksichtigen wolle, dass in den genannten Formeln \Go{de-f-II-313}{p. 313} die Einheitswurzel \(\varepsilon\) für unseren Fall durch \(\varepsilon^2\) zu ersetzen ist. Unsere Moduln \(\mathsf{A}_\alpha\) sind also \emph{cogredient} mit den beiden Grössen \(\xi_3\), \(\xi_4\), welche wir in I \Go{de-f-I-630}{p. 630} vom Differentiationsprocess aus gewonnen hatten. \emph{Es bestehen nun aber sogar direct die Identitäten:}
\[\mathsf{A}_0=\xi_3, \quad \mathsf{A}_1=\xi_4, \tag{7}\]
\emph{so dass wir voraufgehend das Bildungsgesetz für das Modulsystem \(\xi_3\), \(\xi_4\) gewonnen haben.} Man könnte dies dadurch zeigen, dass man in den \(\xi_3\), \(\xi_4\) \emph{ganze} Modulformen nachwiese. Zweckmässiger noch ist es, wenn wir bemerken, dass nach I \Go{de-f-I-630}{p. 630} die beiden Ausdrücke:
\[\mathsf{A}_0^4+8\mathsf{A}_0\mathsf{A}_1^3, \quad \mathsf{A}_0^6-20\mathsf{A}_0^3\mathsf{A}_1^3-8\mathsf{A}_1^6 \tag{8}\]
bei allen beiden Substitutionen (6) sich invariant verhalten und als solche ganze Modulformen \emph{erster} Stufe vorstellen. Zufolge ihrer Dimension in den \(\omega_1\), \(\omega_2\) können aber die beiden Ausdrücke (8) von \(g_2\) und \(g_3\) nur noch um constante Factoren abweichen, und indem wir die letzteren durch Einsetzung des speciellen Wertes \(\omega=i\infty\) bestimmen, kommt mit Rücksicht auf (5)
\[\begin{gathered} \mathsf{A}_0^4+8\mathsf{A}_0\mathsf{A}_1^3=12g_2, \\ \mathsf{A}_0^6-20\mathsf{A}_0^3\mathsf{A}_1^3-8\mathsf{A}_1^6=216g_3, \end{gathered}\]
in voller Übereinstimmung mit I \Go{de-f-I-630}{p. 630} (7). Insbesondere ist also der Quotient von \(\mathsf{A}_0\) und \(\mathsf{A}_1\) mit dem von \(\xi_3\) und \(\xi_4\) identisch, \emph{so dass wir für den Hauptmodul dritter Stufe \(\xi(\omega)\) ein Bildungsgesetz gewinnen, indem wir ihn als Quotienten der Reihen} (1), (2) \emph{oder auch} (3), (4) \emph{darstellen.} Weiter ergiebt sich nun:
\[\frac{12g_2}{\xi^4+8\xi}=\xi_4^4=\mathsf{A}_1^4,\]
so dass \(\xi_4\) und \(\mathsf{A}_1\) jedenfalls nur um eine multiplicative 4\textsuperscript{te} Einheitswurzel von einander abweichen können. Diese muss aber direct der \NFolio{II}{371}Einheit gleich sein, da die Anfangsglieder der Reihenentwicklungen von \(\xi_4\) und \(\mathsf{A}_1\) übereinstimmen\Fn{Wegen \(\xi_4\) sehe man I \Go{de-f-I-618}{p. 618} (2) und 630 (5).}. Hiermit ist die genaue Identität unserer beiden Modulsysteme erwiesen; wir werden demnach statt \(\mathsf{A}_0\), \(\mathsf{A}_1\) die typische Bezeichnung \(\xi_3\), \(\xi_4\) für das in Rede stehende binäre System wieder aufnehmen.

Wir schliessen hier gleich einige Betrachtungen für die nächst niederen Dimensionen \(-\nu\) an.

Für \(\nu=2\) existieren auf \(F_{12}\) \emph{drei} linear-unabhängige ganze Modulformen. Man kann dieselben erstlich in der Gestalt \(\xi_3^2\), \(\xi_3\xi_4\), \(\xi_4^2\) fixieren; andererseits liefern uns aber auch \emph{die vier zu \(n=3\) gehörenden Teilwerte} \(\wp_{\lambda\mu}\) Grössen der gewünschten Art, für welche dann die Identität:
\[\wp_{01}+\wp_{10}+\wp_{11}+\wp_{12}=0 \tag{9}\]
gilt. Zwischen beiden Grössenreihen wird demgemäss lineare Abhängigkeit bestehen, und wir schliessen insbesondere aus dem Verhalten gegenüber der Substitution \(S\) leicht auf die Relationen:
\[\left\{\begin{aligned} \wp_{01} &= c_0\xi_3^2, \\ \wp_{10}+\varrho^2\wp_{11}+\varrho\wp_{12} &= c_1\xi_3\xi_4, \\ \wp_{10}+\varrho\wp_{11}+\varrho^2\wp_{12} &= c_2\xi_4^2. \end{aligned}\right. \tag{10}\]
Die Werte der rechter Hand auftretenden numerischen Factoren bestimmt man leicht zu
\[c_0=\tfrac{1}{4}, \quad c_1=c_2=-1;\]
den Wert \(c_0\) bestätige man aus den Reihenentwicklungen, \(c_1\) und \(c_2\) ergeben sich dann leicht, indem man auf \(4\wp_{01}=\xi_3^2\) in zweckmässiger Folge Operationen \(S\) und \(T\) ausübt.

An die Identitäten (10) lassen sich wieder \emph{arithmetische Folgerungen} knüpfen, die am einfachsten für die erste Relation (10) ausfallen. Erstlich lehrt \Go{de-f-II-12}{p. 12} Formel (3):
\[4\wp_{01}=\left(\frac{2\pi}{\omega_2}\right)^2\left\{1+12\sum_{m=1}^\infty\Phi_3(m)r^m\right\}, \tag{11}\]
wo \(\Phi_3(m)\) die Summe aller gegen 3 primen Divisoren von \(m\) ist. Andrerseits wolle man \(\xi_3\) von Formel (1) aus durch eine leichte Zwischenrechnung in die Gestalt setzen:
\[\xi_3=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+3y^2}{4}}, \quad x\equiv y\Mod{2}, \tag{12}\]
wobei, wie schon angedeutet, für \(x\), \(y\) alle Combinationen ganzer, mod. 2 congruenter Zahlen zu nehmen sind. Indem wir quadrieren \NFolio{II}{372}und nach ansteigenden Potenzen anordnen, entspringt der Satz: \emph{Ist \(m\) eine positive ganze Zahl, so ist die Anzahl der Darstellungen von \(4m\) in der Gestalt:}
\[4m=x_1^2+x_2^2+3y_1^2+3y_2^2 \tag{13}\]
\emph{durch ganze, den Bedingungen \(x_i\equiv y_i\Mod{2}\) genügende, Zahlen identisch mit der zwölffachen Summe aller gegen \(3\) primen Teiler von \(m\)}\Fn{Die Bedingungen \(x_i\equiv y_i\Mod{2}\) lassen sich übrigens für jedes der Relation (13) genügende Quadrupel \(x_1\), \(x_2\), \(\ldots\) eventuell dadurch befriedigen, dass man \(x_1\) und \(x_2\) permutiert.}.

Für \(\nu=3\) giebt es auf \(F_{12}\) im ganzen vier linear-unabhängige ganze Modulformen, die wir einerseits als Teilwerte \(\wp_{\lambda\mu}'\) oder aber als cubische Verbindungen der \(\xi_3\), \(\xi_4\) bilden können. Die lineare Abhängigkeit dieser beiden Grössenreihen von einander lässt sich aus Formel (8) \Go{de-f-II-20}{p. 20} unter Rücksicht auf I \Go{de-f-I-630}{p. 630} (7) leicht folgern. Wir verweilen hierbei nicht länger, sondern wenden uns sogleich zu \(\nu=4\), wo es eine ganze Modulform giebt, deren vier Nullpunkte sich gerade auf die vier Tetraederecken von \(F_{12}\) verteilen. Man wird sofort bemerken, dass dies die Modulform \(\sqrt[3]{\Delta}\) ist, deren Darstellung in \(\xi_3\), \(\xi_4\) bereits in I \Go{de-f-I-630}{p. 630} geleistet ist. Das Wichtige ist, dass wir jetzt aus den Formen des vorigen Kapitels \emph{für \(\sqrt[3]{\Delta}\) ein einfaches Bildungsgesetz} ableiten können; wir holen bei dieser Gelegenheit etwas weiter aus.

Für die bei \(n=4h+3\) in \Go{de-2-5-3-s9}{§ 9} des vorigen Kapitels (\Go{de-f-II-351}{p. 351} ff.) im damaligen Falle I aufgestellten Systeme zu \(\frac{n+1}{2}\) und \(\frac{n-1}{2}\) Moduln kommt bei \(n=3\) nur die \emph{eine} quadratische Form \(\xi^2+3\xi\eta+3\eta^2\) in Betracht. Alle Systeme ungerader Dimension werden hier binär und sind cogredient mit dem ersten unter ihnen, nämlich dem voraufgehend betrachteten System der \(\mathsf{A}_\alpha\). \emph{Die Systeme gerader Dimension bestehen jeweils nur aus einer einzelnen Grösse, und sie sind alle mit der ersten unter ihnen \(z_1\) cogredient, welche letztere zufolge} (1) \emph{und} (2) \Go{de-f-II-313}{p. 313} \emph{die Substitutionen erfährt}\Fn{Man erinnere sich, dass in der cit. Formel \(\varepsilon^2\) für \(\varepsilon\) zu nehmen ist.}:
\[(S)\quad z_1'=\varrho z_1, \quad (T)\quad z_1'=z_1. \tag{14}\]
Das sind nun auch gerade die Substitutionen von \(\sqrt[3]{\Delta}\), so dass irgend einer unserer einzelnen Moduln \(z_1\), \(x_1\), \(\ldots\), durch \(\sqrt[3]{\Delta}\) dividiert, zur \emph{ersten} Stufe gehört, und zwar, wie man sofort beweisen wird, als \emph{ganze} Modulform. Die fraglichen Grössen \(z_1\), \(x_1\), \(v_1\), \(\ldots\) sind demnach in der Gestalt darstellbar:
\NFolio{II}{373}\[\sqrt[3]{\Delta}\cdot G(g_2, g_3), \tag{15}\]
wo \(G(g_2, g_3)\) eine ganze rationale Function ihrer Argumente ist, deren Dimension in \(\omega_1\), \(\omega_2\) aus der Dimension der \(z_1\), \(x_1\) etc. sofort angegeben werden kann. Die Formeln (3) \Go{de-f-II-355}{p. 355} geben nun zwei Reihen \(z_1\); beide aber müssen identisch verschwinden, da \(G\) in diesem Falle die Dimension \(+2\) hätte. Wir haben ferner vier Reihen \(x_1\) aus (5) \Go{de-f-II-355}{p. 355}; jede derselben, die nicht identisch verschwindet, muss bis auf einen numerischen Factor \(\sqrt[3]{\Delta}\) darstellen. Nehmen wir z. B. die erste Formel (5) \Go{de-f-II-355}{p. 355})\Sic{k250}, deren rechte Seite sich infolge des identischen Verschwindens von \(z_1\) wesentlich vereinfacht, \emph{so entspringt thatsächlich als analytische Darstellung von \(\sqrt[3]{\Delta}\):}
\[6\sqrt[3]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^4\sum\xi^3r^{\frac{\xi^2+3\xi\eta+3\eta^2}{3}}, \quad \xi\equiv 1\Mod{3}.\text{\Sic{k373}} \tag{16}\]
Ordnet man nämlich die rechte Seite von (16) nach ansteigenden Potenzen von \(r\) um, so zeigen sich die Anfangsglieder:
\[\sqrt[3]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^4r^{\frac{1}{3}}(1-8r+20r^2+*-70r^4+\cdots); \tag{17}\]
hiermit ist erstlich bewiesen, dass die Reihe (16) nicht identisch Null ist, dass aber andrerseits der numerische Factor auf der linken Seite von (16) in richtiger Weise fixiert wurde.

Man könnte nun weiter die binären Systeme \(y_\alpha\), \(w_\alpha\) etc. in Betracht ziehen und insbesondere die Frage aufwerfen, wie sich die rationalen ganzen Ausdrücke derselben in \(\xi_3\), \(\xi_4\) in invariantentheoretischer Hinsicht näher charakterisieren lassen, insofern nämlich alle diese Systeme mit den \(\xi_3\), \(\xi_4\) cogredient sind; inzwischen gehen wir auf diese Gegenstände hier nicht näher ein.

\SecHead{\SecMark{2-5-4-s4}{§ 4. Die der dritten Stufe adjungierten Modulformen √[6]Δ, yα. Zweite Darstellung des Hauptmoduls ξ(ω)}}{§ 4.}{Die der dritten Stufe adjungierten Modulformen \(\sqrt[6]{\Delta}\), \(y_\alpha\). Zweite Darstellung des Hauptmoduls \(\xi(\omega)\).}
Für \(n=3\) kommen nun auch noch die Formeln (1) ff. \Go{de-f-II-357}{p. 357} in Betracht, bei denen wiederum nur eine einzelne quadratische Form, nämlich \(2\xi^2+6\xi\eta+6\eta^2\) zu Grunde zu legen ist. Diese Grössensysteme \(\mathsf{A}_\alpha\), \(z_\alpha\) etc. sind aber der dritten Stufe nur erst adjungiert, und zwar werden sie durch Normierung mit \(\sqrt{\Delta}\) absolut zu dieser Stufe zurückzuführen sein. Wir bekommen wieder wechselweise binäre Systeme und einzeln stehende Moduln; beginnen wir mit der Betrachtung der letztern.

Die für sich stehende ganze Modulform \(z_1\) gehört als solche zur \NFolio{II}{374}sechsten Stufe und ist von der Dimension \(-2\); die Substitutionen \(S\) und \(T\) wirken auf dieselbe in der folgenden Weise:
\[(S)\quad z_1'=-\varrho^2z_1, \quad (T)\quad z_1'=-z_1. \tag{1}\]
Sofern dieses \(z_1\) nun wirklich existiert, wird \(z_1^6\) eine ganze Modulform erster Stufe sein, die bei \(\omega=i\infty\) verschwindet; denn zufolge (1) wird die Reihenentwicklung von \(z_1\) mit einer Potenz \(r^{m+\frac{1}{6}}\) beginnen, wo \(m\) eine ganze Zahl \(\geqq 0\) ist. Aber es ist \(z_1^6\) von der Dimension \(-12\) und deshalb bis auf einen constanten Factor mit \(\Delta\) identisch, da nach \Go{de-f-II-77}{p. 77} eine ganze Modulform erster Stufe, die bei \(\omega=i\infty\) verschwindet, stets den Factor \(\Delta\) hat. Nun haben wir in der That unter Einhaltung der Summationsbedingungen:
\[\xi\equiv 2\Mod{3}, \quad \eta\equiv 1\Mod{2} \tag{2}\]
die Identität:
\[\sum(-1)^\xi\xi\cdot r^{\frac{\xi^2+3\xi\eta+3\eta^2}{6}}=3r^{\frac{1}{6}}(1-4r+2r^2+\cdots),\]
so dass ein identisches Verschwinden dieser Reihe ausgeschlossen ist: \emph{\(z_1\) ist demgemäss bis auf einen numerischen Factor mit \(\sqrt[6]{\Delta}\) identisch, und wir erhalten des genaueren für \(\sqrt[6]{\Delta}\) die Entwicklung:}
\[3\sqrt[6]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^2\sum(-1)^\xi\xi\cdot r^{\frac{\xi^2+3\xi\eta+3\eta^2}{6}} \tag{3}\]
\emph{mit den Anfangstermen:}
\[\sqrt[6]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{6}}(1-4r+2r^2+8r^3-5r^4+\ldots). \tag{4}\]

An dieses Ergebnis knüpft sich eine wichtige Entwicklung über \(\sqrt[24]{\Delta}\), auf die wir weiterhin mehrfach zurückgreifen werden. Man bemerke, dass unser jetziges \(z_1\) oder also \(\sqrt[6]{\Delta}\) erst durch Division mit \(\sqrt{\Delta}\) in diejenige Grösse \(z_1\) übergeführt wird, welche durch die Formel (3) \Go{de-f-II-281}{p. 281} geliefert wird. Setzt man also in dieser Formel \(n=3\), so kommt die Relation:
\[\frac{\sqrt[6]{\Delta}}{\sqrt{\Delta}}=\sqrt{\frac{2\pi}{\omega_2}}\frac{1}{\sqrt[8]{\Delta^3}}\sum_{m=-\infty}^\infty(-1)^mr^{\frac{(6m+1)^2}{24}}.\]
Nach leichter Zusammenziehung entspringt hieraus als \emph{Reihenentwicklung der} 24\textsuperscript{sten} \emph{Wurzel der Discriminante \(\Delta\):}
\[\sqrt[24]{\Delta}=\sqrt{\frac{2\pi}{\omega_2}}\sum_{m=-\infty}^\infty(-1)^mr^{\frac{(6m+1)^2}{24}}; \tag{5}\]
die Anfangsterme dieser Entwicklung sind:
\NFolio{II}{375}\[\sqrt[24]{\Delta}=\sqrt{\frac{2\pi}{\omega_2}}r^{\frac{1}{24}}(1-r-r^2+r^5+r^7-r^{12}-r^{15}+\cdots)\FnM. \tag{6}\]\FnT{Die übrigens schon in \Name{Jacobi}'s Fundamenten (Artikel 66) abgeleitete Reihe (6) für \(\sqrt[24]{\Delta}\) entspringt aus der p. 329 mitgeteilten \Name{Kiepert}'schen Reihe einfach für den Specialwert \(u=0\).}

Da unsere in Rede stehenden Reihenentwicklungen im Sinne des vorigen Kapitels zur Zahl \(p=1\) und also zu den ursprünglichen \(X_\alpha(u)\) gehören, so werden, wie wir schon früher mitteilten (cf. (3) \Go{de-f-II-352}{p. 352}), Moduln \(\mathsf{A}_\alpha\) hier nicht eintreten und die drei Systeme der \(y_\alpha\) sind im wesentlichen mit einander identisch. Greifen wir also etwa das durch die zweite Reihe (3) \Go{de-f-II-357}{p. 357} für \(n=3\) gegebene System \(y_0\), \(y_1\) auf, um wenigstens dieses noch näher zu untersuchen. Als Anfangsterme berechnen wir:
\[y_0=-6\left(\frac{2\pi}{\omega_2}\right)^3r^{\frac{1}{2}}, \quad y_1=\left(\frac{2\pi}{\omega_2}\right)^3r^{\frac{1}{6}}, \tag{7}\]
so dass auch noch die beiden Quotienten:
\[\frac{y_1}{\sqrt[6]{\Delta}}, \quad -\frac{y_0}{2\sqrt[6]{\Delta}} \tag{8}\]
\emph{ganze} Modulformen sind; es genügt hierbei zu bemerken, dass die beiden Grössen (8) bei \(\omega=i\infty\) nicht unendlich werden und sich bei Ausübung von \(S\) und \(T\) linear reproducieren. Die beiden Quotienten (8) gehören nun absolut zur dritten Stufe, und da sie überdies die Dimension \(-1\) aufweisen, so sind sie lineare ganze Functionen von \(\xi_3\), \(\xi_4\). \emph{Es bestehen aber direct die Identitäten:}
\[\frac{y_1}{\sqrt[6]{\Delta}}=\xi_3, \quad -\frac{y_0}{2\sqrt[6]{\Delta}}=\xi_4, \tag{9}\]
wie aus den Anfangstermen der Reihenentwicklungen hervorgeht.

Die hier vorliegenden \(y_\alpha\) sind nun bis auf Normierungsfactoren mit den durch die Formeln (4) \Go{de-f-II-281}{p. 281} gegebenen Moduln identisch. Tragen wir also in diese Formel \(n=3\) ein und gehen dann zum Quotienten der beiden \(y_\alpha\), so ergiebt sich unter Rücksicht auf (9) als \emph{neue Darstellung für den Galois'schen Hauptmodul \(\xi(\omega)\)} die folgende\Fn{Es ist dies diejenige Darstellung des \(\xi(\omega)\), welche Hr. \Name{Klein} im Anschluss an die „Normalcurven“ in seinen Vorlesungen gab. Vgl. auch „Ikos.“ p. 133 (21\textsuperscript{b}); nur ist das dort gebrauchte \(\xi\) mit unserem \(-2\xi^{-1}\) identisch.}:
\[\xi(\omega)=\frac{2\sum\limits_{-\infty}^\infty(-1)^m(6m+1)r^{\frac{(6m+1)^2}{24}}}{3\sum\limits_{-\infty}^\infty(-1)^m(2m+1)r^{\frac{3(2m+1)^2}{8}}}. \tag{10}\]

\NFolio{II}{376}\SecHead{\SecMark{2-5-4-s5}{§ 5. Die ganzen Modulformen vierter Stufe. Darstellungen für √[4]Δ und den Galois'schen Hauptmodul μ(ω)}}{§ 5.}{Die ganzen Modulformen vierter Stufe. Darstellungen für \(\sqrt[4]{\Delta}\) und den Galois'schen Hauptmodul \(\mu(\omega)\).}
Um auch bei der vierten Stufe mit den im absoluten Sinne zugehörigen Modulformen zu beginnen, so werden ganze Modulformen \((-1)^{\text{ster}}\) Dimension auf dem Polygon \(F_{24}\) \emph{zweiwertig} sein; man erkennt auch sogleich in
\[\frac{2\pi}{\omega_2}\vartheta_0^2, \quad \frac{2\pi}{\omega_2}\vartheta_2^2, \quad \frac{2\pi}{\omega_2}\vartheta_3^2 \tag{1}\]
drei linear-unabhängige ganze Modulformen und daraufhin in
\[\frac{2\pi}{\omega_2}(\alpha_0\vartheta_0^2+\alpha_2\vartheta_2^2+\alpha_3\vartheta_3^2) \tag{2}\]
die allgemeinste ganze Modulform \((-1)^{\text{ster}}\) Dimension des Polygons \(F_{24}\). Im Sinne unserer allgemeinen Erörterungen in I \Go{de-f-I-558}{p. 558} u. f. werden die drei Formen (1) das Polygon \(F_{24}\) auf eine ebene Curve zweiter Ordnung \(C_2\) abbilden, als deren Gleichung wir (5) \Go{de-f-II-30}{p. 30} anzusehen haben. Die beiden Nullpunkte der Form (2) entsprechen dann jenen zwei Punkten, in welchen die durch Nullsetzen von (2) in der Ebene der \(C_2\) dargestellte gerade Linie die Curve schneidet. \emph{Vor allem ist nun aber jede ganze im absoluten Sinne zur vierten Stufe gehörende Modulform eine rationale ganze homogene Function der drei Grössen} (1); aus dem Ausdruck dieser Function lassen sich vermöge der Relation (5) \Go{de-f-II-30}{p. 30} von einer einzelnen unter den Grössen (1) alle Potenzen mit einem Exponenten \(>2\) entfernen.

Die quadratischen Verbindungen der Moduln (1) könnte man nun wieder in lineare Beziehung zu den vierten \(\wp\)-Teilwerten setzen, und namentlich auch liessen sich aus den entspringenden Relationen aufs neue arithmetische Ergebnisse ziehen. Wir gehen hierauf nicht näher ein und betrachten auch unter allen \(\infty^7\) ganzen Modulformen \((-3)^{\text{ter}}\) Dimension nur die eine, deren sechs Nullpunkte sich auf die sechs Oktaederecken von \(F_{24}\) verteilen. Diese Modulform muss durch \(S\) und \(T\) bis auf einen constanten Factor in sich transformiert werden, und wir haben hier, wie man sogleich überblickt, mit \(\sqrt[4]{\Delta}\) zu thun. Es soll nämlich gelten, der Gleichmässigkeit wegen nun auch für diese Wurzel der Discriminante ein einfaches Bildungsgesetz mitzuteilen.

Um letzteres zu leisten bemerke man, dass die im vorigen Kapitel \Go{de-f-II-357}{p. 357} für ungerade \(n\) aufgestellten Systeme zu \(\frac{n+1}{2}\) Moduln für \(n=1\) jeweils auch wieder nur einzeln stehende Grössen liefern, die entweder mit \(\sqrt[4]{\Delta}\) oder \(\sqrt[4]{\Delta^3}\) normiert ganze Modulformen erster Stufe liefern. Nehmen wir insbesondere die Form \((-3)^{\text{ter}}\) Dimension \(y_0\), \NFolio{II}{377}so giebt sie normiert eine Form erster Stufe der Dimension \(-6\) oder \(-12\). Von beiden Fällen muss aber der letztere zutreffen, da die in Rede stehende Form erster Stufe bei \(\omega=i\infty\) verschwindet und somit den Factor \(\Delta\) aufweist. Zufolge ihrer Dimension \(-12\) ist sie dann direct mit \(\Delta\) proportional, so dass \(y_0\) selbst bis auf einen constanten Factor mit \(\sqrt[4]{\Delta}\) identisch ist. Indem wir den letzteren in gewohnter Weise bestimmen und mit der Gestalt der Reihenentwicklung von \(y_0\) noch eine leichte, vereinfachende Modification vornehmen, \emph{kommt als analytisches Bildungsgesetz für die vierte Wurzel der Discriminante:}
\[\sqrt[4]{\Delta}=-\frac{1}{2}\left(\frac{2\pi}{\omega_2}\right)^3\sum_{\xi,\eta}(-1)^{\xi}\xi^2\cdot r^{\frac{\xi^2+\eta^2}{4}},\quad \xi+\eta\equiv 1\Mod{2}, \tag{3}\]
\emph{wo \(\xi\), \(\eta\) alle Combinationen ganzer, mod. \(2\) incongruenter Zahlen durchlaufen sollen.} Hierbei haben wir stillschweigend vorausgesetzt, dass die Reihe (3) nicht identisch verschwinde; dass dies aber wirklich nicht der Fall ist, beweist man durch Umordnung dieser Reihe nach ansteigenden Potenzen von \(r\).

Auf der anderen Seite hätte man die Formel (3) auch aus der nachfolgenden \emph{Darstellung der achten Wurzel der Discriminante} herleiten können:
\[\sqrt[8]{\Delta}=\frac{\pi}{\omega_2}\sqrt{\frac{2\pi}{\omega_2}}\sum(-1)^{\frac{\eta-1}{2}}\eta\cdot r^{\frac{\eta^2}{8}}, \tag{4}\]
\emph{wobei \(\eta\) alle ungeraden Zahlen durchlaufen soll.} Diese Formel (4) ist ein unmittelbares Ergebnis aus der ersten Formel (4) in I \Go{de-f-I-161}{p. 161}; sie entspringt, indem wir diese Gleichung nach \(u\) differenzieren, hernach \(u=0\) setzen und die zweite Gleichung (2) in I \Go{de-f-I-160}{p. 160} benutzen.

Es ist aber nun hier vor allen Dingen der Ort, analytische Darstellungen für den \emph{Hauptmodul vierter Stufe} \(\mu(\omega)\) und die in I aus ihm vermöge des Differentiationsprocesses abgeleiteten Formen \(\mu_3\), \(\mu_4\) (cf. I \Go{de-f-I-632}{p. 632}) zu bringen. Solche Darstellungen werden uns von den Modulsystemen (8) \Go{de-f-II-359}{p. 359} geliefert, wenn wir \(n=2\) nehmen. Diese Modulsysteme gehören zur \((-2)^{\text{ten}}\) Dimension, und insbesondere ist das zweite unter ihnen gegeben durch:
\[z_\alpha=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi,\eta}(-1)^{\frac{\eta-1}{2}}\eta\cdot r^{\frac{2\xi^2+\eta^2}{8}} \tag{5}\]
mit den Summationsbedingungen:
\[\xi\equiv-\alpha,\quad \eta\equiv 1\Mod{2}. \tag{6}\]
Dass dieses Modulsystem \(z_0\), \(z_1\) aber nicht etwa durch identisches Verschwinden der Reihen (5) ausfällt, beweise man durch Entwicklung \NFolio{II}{378}der Anfangsterme der nach ansteigenden Potenzen angeordneten Reihen (5); wir finden hier:
\[\left\{\begin{aligned} z_0&=2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{8}}(1-r-6r^2+5r^3+\cdots),\\ z_1&=4\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{3}{8}}(1-3r+r^2+2r^3+\cdots). \end{aligned}\right. \tag{7}\]

Als Verhalten der \(z_0\), \(z_1\) gegenüber \(S\) und \(T\) schreiben wir aus (5) und (6) \Go{de-f-II-314}{p. 314} ab:
\[\left\{\begin{array}{lrr} (S) & z_0'=\frac{1+i}{\sqrt{2}}z_0, & z_1'=\frac{-1+i}{\sqrt{2}}z_1, \\ (T) & -\sqrt{2}z_0'=z_0+z_1, & -\sqrt{2}z_1'=z_0-z_1. \end{array}\right. \tag{8}\]
Durch Vergleich mit I \Go{de-f-I-632}{p. 632} (14) ergiebt sich, \emph{dass die \(z_0\), \(z_1\) mit den damaligen Moduln \(\mu_3\), \(\mu_4\) cogredient sind.} Es gelingt nun aber wieder leicht, die Identität beider Systeme durch eine kurze formentheoretische Betrachtung festzustellen. Wir argumentieren hier etwa einmal in der folgenden Art:

Da sich die \(z_0\), \(z_1\) gegenüber \(S\) und \(T\) linear reproducieren, so wird die der vierten Stufe adjungierte Modulform:
\[a_0z_0+a_1z_1, \tag{9}\]
die wir vermöge zweier Parameter \(a\) aus \(z_0\), \(z_1\) zusammensetzen, in \emph{allen} sechs Octaederecken der geschlossenen Fläche \(F_{24}\) je im Grade \(\frac{1}{2}\) verschwinden; denn sie ist zufolge (7) bei \(\omega=i\infty\) mit \(r^{\frac{1}{8}}\) proportional. Drei von den vier Nullpunkten von (9) liegen also in den fraglichen Octaederecken, so dass nur noch \emph{einer} mit \(a_0\), \(a_1\) beweglich ist. Sonach ist der Quotient zweier unterschiedenen Verbindungen (9) ein Hauptmodul vierter Stufe, und es muss im speciellen eine Darstellung von \(\mu(\omega)\) der folgenden Gestalt existieren:
\[\mu(\omega)=\frac{a_0z_0+a_1z_1}{b_0z_0+b_1z_1}. \tag{10}\]
Zur Bestimmung der \(a\), \(b\) bemerke man, dass der Quotient \(\frac{z_0}{z_1}\) bei \(\omega=i\infty\) zugleich mit \(\mu\) unendlich wird und zwar genau in derselben Weise wie \(\mu\) (cf. I \Go{de-f-I-614}{p. 614} Formel (6)); es ist demnach \(b_0=0\), \(a_0=b_1\). Da aber weiter die Wirkung von \(S\) auf den \(z\)-Quotienten dieselbe ist, wie auf \(\mu\), so muss \(a_1=0\) sein. \emph{Es ist demgemäss der Hauptmodul \(\mu(\omega)\) mit dem Quotienten \(z_0:z_1\) identisch, so dass wir uns von \((5)\) aus ein erstes Bildungsgesetz für \(\mu(\omega)\) verschaffen können.}

Weiter bemerke man nun, dass nach I \Go{de-f-I-633}{p. 633} (15) der Ausdruck \(z_0z_1(z_0^4-z_1^4)\) eine ganze Modulform \emph{erster} Stufe vorstellen wird, da die \(z_\alpha\) mit \(\mu_3\), \(\mu_4\) cogredient sind. Da überdies \(z_0z_1(z_0^4-z_1^4)\) bei \NFolio{II}{379}\(\omega=i\infty\) verschwindet, so ist dieser Ausdruck mit \(\Delta\) bis auf einen numerischen Factor identisch; letzteren bestimmen wir aus (7) leicht zu \(2^7\). Aus der so bewiesenen Formel ziehen wir zugleich unter Benutzung der dritten Formel (15) in I \Go{de-f-I-633}{p. 633} die Identität:
\[\frac{2^7\Delta}{\mu(\mu^4-1)}=z_1^6=(2\mu_4)^6,\]
so dass \(z_1\) bis auf eine sechste Einheitswurzel mit \(2\mu_4\) identisch ist. Diese Einheitswurzel ist aber direct gleich 1, da die Anfangsglieder der Reihenentwicklungen von \(z_1\) und \(2\mu_4\) übereinstimmen. \emph{Die ganzen Modulformen \(z_0\), \(z_1\) sind also direct identisch mit den Moduln \(2\mu_3\), \(2\mu_4\) unserer früheren Theorie.}

Noch bemerke man, dass die beiden \(z\), mit denen wir hier arbeiten, bis auf einen gemeinsamen numerischen Factor eben jene sind, denen die Darstellung (2) \Go{de-f-II-290}{p. 290} galt. \emph{Wir ziehen hieraus als zweite Darstellung des Galois'schen Hauptmoduls vierter Stufe \(\mu\)}\Fn{Cf. „Ikos.“ p. 132 (19).}:
\[\mu(\omega)=r^{-\frac{1}{4}}\cdot\frac{\vartheta_3(0,r^2)}{\vartheta_3(\omega\pi,r^2)}=\frac{\sum_{m=-\infty}^{+\infty}r^{m^2}}{\sum_{m=-\infty}^{+\infty}r^{\frac{(2m-1)^2}{4}}}. \tag{11}\]

Infolge des \emph{einen} beweglichen Nullpunktes der Verbindung (9) liesse sich von den \(z_0\), \(z_1\) ein eigenartiger Gebrauch für die rationale ganze Darstellung der ganzen Modulformen vierter Stufe überhaupt machen. Wir gehen indessen hierauf nicht näher ein und unterlassen auch die Discussion weiterer mit \(z_0\), \(z_1\) cogredienter Modulsysteme vierter Stufe, die von den allgemeinen Ansätzen des vorigen Kapitels geliefert werden.

\SecHead{\SecMark{2-5-4-s6}{§ 6. Die beiden digredienten binären Systeme zα der Dimension -2 bei n=5}}{§ 6.}{Die beiden digredienten binären Systeme \(z_\alpha\) der Dimension \(-2\) bei \(n=5\).}
Indem wir zu \(n=5\) weitergehen, unterlassen wir hier zum ersten Male eine allgemeine Betrachtung über die im absoluten Sinne hierher gehörenden Formen \((-1)^{\text{ster}}\) Dimension. Der Grund ist, dass unter den uns unmittelbar zur Verfügung stehenden, analytisch definierten Moduln sich Grössen der gemeinten Art nicht finden. Es möchte freilich nicht schwer halten, von den \(\wp\)-Teilwerten aus die fraglichen Moduln zu bilden; inzwischen wenden wir uns sogleich zur Specialisation der allgemeinen Ansätze (1) ff. \Go{de-f-II-357}{p. 357} für \(n=5\) und werden im Bereich \NFolio{II}{380}dieser Modulsysteme in der That alle Grössen gewinnen, welche uns in I bei der fünften Stufe beschäftigten.

Bei \(n=5\) kommen für die cit. Reihenentwicklungen zum ersten Male \emph{zwei} unterschiedene Formclassen zur Geltung, als deren reducierte Formen \((2,2,3)\) und \((1,0,5)\) zu nennen sind. An Stelle derselben werden wir aber für unsere Reihenentwicklungen die mit ihnen äquivalenten Formen:
\[\left\{\begin{aligned} f(\xi,\eta)&=2\xi^2+10\xi\eta+15\eta^2,\\ f'(\xi,\eta)&=6\xi^2+10\xi\eta+5\eta^2 \end{aligned}\right. \tag{1}\]
zu gebrauchen haben. Die durch 2 geteilten ersten Coefficienten dieser Formen sind \(p=1\) und \(p=3\); nach der bezüglichen Regel (6) von \Go{de-f-II-358}{p. 358} folgt hieraus: \emph{Die zur Form \(f\) gehörenden Systeme sind durch den Zusatzfactor \(\sqrt[4]{\Delta}\) zu Moduln fünfter Stufe zu normieren, die Modulsysteme der quadratischen Form \(f'\) aber durch \(\sqrt[4]{\Delta^3}\).}

Die Ansätze (1), (2) \Go{de-f-II-357}{p. 357} liefern nun für die quadratischen Formen (1) insgesamt zwei ternäre Systeme der \(\mathsf{A}_\alpha\) und vier binäre Systeme der \(z_\alpha\) (sofern wir nur die beiden niedersten Dimensionen behandeln wollen). Die nähere Betrachtung zeigt aber, dass sich die zunächst aufgezählten sechs Systeme auf nur \emph{drei} unterschiedene reducieren. Es werden nämlich die \(\mathsf{A}_\alpha\) Entwicklungen nach Potenzen von \(r\) mit den Exponenten \(\frac{\varkappa}{20}\) aufweisen, und es mögen insbesondere \(\varkappa_1\) und \(\varkappa_2\) die kleinsten beim ersten bez. zweiten \(\mathsf{A}_\alpha\)-System auftretenden Zahlen \(\varkappa\) sein. Alsdann müssen
\[\frac{\varkappa_1}{20}+\frac{1}{4}=\frac{\varkappa_1+5}{20},\quad \frac{\varkappa_2}{20}+\frac{3}{4}=\frac{\varkappa_2+15}{20}\]
Brüche mit dem Nenner 5 sein; die denkbar kleinsten Zahlwerte sind also \(\varkappa_1=3\), \(\varkappa_2=1\), da diese Zahlen doch positiv sein müssen. In den zwölf Ikosaederecken der geschlossenen Fläche \(F_{60}\) werden deshalb für das erste System der \(\mathsf{A}_\alpha\) Nullpunkte jeweils der Ordnung \(\frac{3}{4}\), für das zweite System aber solche der Ordnung \(\frac{1}{4}\) liegen. Da nun eine Form
\[c_0\mathsf{A}_0+c_1\mathsf{A}_1+c_2\mathsf{A}_2 \tag{2}\]
auf \(F_{60}\) insgesamt 5 Nullpunkte aufweist, so würden für den Ausdruck (2), gebildet im ersten System, \(5-9=-4\) Nullpunkte als beweglich übrig bleiben, beim zweiten System aber \(5-3=2\). Die Rechnung zeigt denn auch, dass die Reihen \(\mathsf{A}_\alpha\) der Form \(f\) identisch verschwinden, \emph{während wir von \(f'\) aus ein ternäres System mit zwei beweglichen Nullpunkten gewinnen;} dieses System wird weiter unten näher zu untersuchen sein.

\NFolio{II}{381}Indem wir für die \(z_\alpha\) die Überlegung bis zur Bestimmung von \(\varkappa_1=3\) bez. \(\varkappa_2=1\) genau wie eben durchführen, kommt nunmehr in Betracht, dass die Zahl der Nullpunkte einer Modulform \((-2)^{\text{ter}}\) Dimension auf \(F_{60}\) zehn ist. Das einzelne von \(f(\xi,\eta)\) gelieferte System \(z_1\), \(z_2\) würde dann offenbar in
\[c_1z_1+c_2z_2 \tag{3}\]
eine Modulform mit \emph{einem} beweglichen Nullpunkte liefern, ein zu \(f'(\xi,\eta)\) gehörendes System \(z_\alpha\) aber eine Form (3) mit \emph{sieben} Nullpunkten, sofern Glieder mit \(\varkappa_1=3\) und \(\varkappa_2=1\) in den Reihenentwicklungen wirklich auftreten. Modulsysteme \(z_\alpha\), bei denen diese Glieder fehlen, können aber überhaupt nicht vorkommen; denn z. B. bei \(f'\) würde die nächst kleinste Zahl \(\varkappa_2=5\) sein, und eine zugehörige Modulform (3) müsste in den 12 Ikosaederecken je in der Ordnung \(\frac{5}{4}\) verschwinden, was mit ihrer Wertigkeit 10 im Widerspruch steht. Gäbe es aber endlich \emph{zwei} unterschiedene cogrediente \(z_\alpha\)-Systeme bei \(f(\xi,\eta)\) [oder auch bei \(f'(\xi,\eta)\)], so liessen sich beide zu einem neuen \(z_\alpha\)-System combinieren, in welchem das Glied mit \(\varkappa_1=3\) fehlte; ein solches System aber kann, wie wir gerade sehen, nicht existieren. \emph{So bleiben uns nur zwei binäre Systeme \((-2)^{\text{ter}}\) Dimension, eines, \(z_\alpha\), für die quadratische Form \(f(\xi,\eta)\), ein zweites, das wir durch die Bezeichnung \(z_\alpha'\) unterscheiden mögen, der Form \(f'(\xi,\eta)\) entsprechend.}

Das erste System können wir durch die beiden Reihen geben:
\[z_\alpha=\left(\frac{2\pi}{\omega_2}\right)^2\sum(-1)^{\xi}\eta\cdot r^{\frac{2\xi^2+10\xi\eta+15\eta^2}{20}} \tag{4}\]
mit den Summationsbedingungen:
\[\xi\equiv-\alpha\Mod{5},\quad \eta\equiv 1\Mod{2}\]
und entnehmen aus den Anfangstermen:
\[\left\{\begin{aligned} z_1&=-2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{7}{20}}(1-4r+3r^2+\cdots),\\ z_2&=+2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{3}{20}}(1-3r-r^2+\cdots) \end{aligned}\right. \tag{5}\]
die Thatsache, dass die Reihen (4) thatsächlich nicht identisch verschwinden. Das Gleiche hätten wir aber auch schon aus der Gestalt:
\[z_\alpha=(-1)^{\alpha+1}\cdot 2i\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot r^{\frac{\alpha^2}{10}}\vartheta_1(\alpha\omega\pi,r^5) \tag{6}\]
oder entwickelt:
\[z_\alpha=(-1)^{\alpha}2\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{(10m+5-2\alpha)^2}{40}} \tag{7}\] \NFolio{II}{382}schliessen können, Darstellungen, welche aus den allgemeinen Formeln (2), (3) \Go{de-f-II-281}{p. 281} für unser Modulsystem entspringen.

Bei der quadratischen Form \(f'\) gehen wir durch Ausübung der Substitution \(\xi=\xi'\), \(\eta=-\xi'+\eta'\) zur Hauptform \((1,0,5)\) und können dann das Modulsystem \(z_\alpha'\) in einfachster Weise durch:
\[z_\alpha'=\left(\frac{2\pi}{\omega_2}\right)^2\sum(-1)^{\xi}\xi\cdot r^{\frac{\xi^2+5\eta^2}{20}} \tag{8}\]
mit den Summationsbedingungen:
\[\xi\equiv-\alpha\Mod{5},\quad \xi+\eta\equiv 1\Mod{2}\]
definieren. Dass auch diese Reihen nicht identisch verschwinden, ersehen wir wieder aus den Anfangsgliedern der nach ansteigenden Potenzen von \(r\) geordneten Entwicklungen:
\[\left\{\begin{aligned} z_1'&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{20}}(1+10r-12r^2+8r^3+\cdots),\\ z_2'&=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{9}{20}}(7+6r-3r^2-30r^3+\cdots). \end{aligned}\right. \tag{9}\]

Um unsere \(z_\alpha\), \(z_\alpha'\) zu Modulformen fünfter Stufe zu normieren, schreiben wir:
\[2\zeta_1=-z_1\sqrt[4]{\Delta},\quad 2\zeta_2=+z_2\sqrt[4]{\Delta}, \tag{10}\]
\[\eta_1=z_2'(\sqrt[4]{\Delta})^3,\quad \eta_2=z_1'(\sqrt[4]{\Delta})^3, \tag{11}\]
wobei gerade diese Auswahl der Bezeichnungsweise sogleich ihre Vorteile mit sich bringen wird. Indem wir die Wirkung von \(S\) und \(T\) auf die \(\zeta_\alpha\), \(\eta_\alpha\) aus den allgemeinen Formeln (1), (2) \Go{de-f-II-313}{p. 313} ableiten wollen, sind die Zahlwerte \(p=1\) bez. \(p=3\) in bekannter Weise zu berücksichtigen. \emph{Wir finden nach kurzer Zwischenrechnung als Wirkung von \(S\) und \(T\) auf die \(\zeta_\alpha\):}
\[(S)\quad \zeta_1'=\varepsilon^3\zeta_1,\quad \zeta_2'=\varepsilon^2\zeta_2, \tag{12}\]
\[(T)\quad \left\{\begin{aligned} \sqrt{5}\zeta_1'&=+(\varepsilon-\varepsilon^4)\zeta_1-(\varepsilon^2-\varepsilon^3)\zeta_2,\\ \sqrt{5}\zeta_2'&=-(\varepsilon^2-\varepsilon^3)\zeta_1-(\varepsilon-\varepsilon^4)\zeta_2, \end{aligned}\right. \tag{13}\]
\emph{während sich für das System der \(\eta_\alpha\) die beiden Substitutionen anschliessen:}
\[(S)\quad \eta_1'=\varepsilon\eta_1,\quad \eta_2'=\varepsilon^4\eta_2, \tag{14}\]
\[(T)\quad \left\{\begin{aligned} \sqrt{5}\eta_1'&=-(\varepsilon^2-\varepsilon^3)\eta_1-(\varepsilon-\varepsilon^4)\eta_2,\\ \sqrt{5}\eta_2'&=-(\varepsilon-\varepsilon^4)\eta_1+(\varepsilon^2-\varepsilon^3)\eta_2. \end{aligned}\right. \tag{15}\]
Wir haben also hier wieder den Fall zweier \emph{digredienten} Systeme fünfter Stufe, der uns im vorigen Abschnitt (\Go{de-f-II-139}{p. 139} ff.) beschäftigte. Dank der in (10) und (11) gewählten Bezeichnungsweise stimmen die jetzigen Formeln mit den damaligen (4) \Go{de-f-II-139}{p. 139} genau überein.

\NFolio{II}{383}Fassen wir endlich noch zusammen, was aus den voraufgehenden Entwicklungen unmittelbar hervorgeht: \emph{Die \(\zeta_\alpha\) sind von der Dimension \(-5\), die \(\eta_\alpha\) von der Dimension \(-11\); von den 25 Nullpunkten einer beliebigen Form \((c_1\zeta_1+c_2\zeta_2)\) ist nur einer beweglich, die übrigen 24 verteilen sich zu zwei auf die zwölf Ikosaederecken von \(F_{60}\); von den 55 Nullpunkten der Form \((c_1\eta_1+c_2\eta_2)\) sind insgesamt sieben beweglich, während sich die übrigen 48 zu je vier auf die zwölf Ikosaederecken verteilen.} Diese Sätze werden das Fundament unserer weiteren Überlegung ausmachen.

\SecHead{\SecMark{2-5-4-s7}{§ 7. Analytische Bildungsgesetze für den Galois'schen Hauptmodul ζ(ω). Zurückführung der ηα auf die ζα}}{§ 7.}{Analytische Bildungsgesetze für den Galois'schen Hauptmodul \(\zeta(\omega)\). Zurückführung der \(\eta_\alpha\) auf die \(\zeta_\alpha\).}
Die im vorigen Paragraphen definierten Moduln \(\zeta_1\), \(\zeta_2\) sind mit den \(\zeta_3\), \(\zeta_4\) aus I \Go{de-f-I-631}{p. 631} \emph{cogredient}; es gelingt aber auch hier wieder leicht, die Identität der beiderlei Systeme in der bisher üblichen Art zu beweisen. Da nämlich \(c_1\zeta_1+c_2\zeta_2\) nur \emph{einen} beweglichen Nullpunkt auf \(F_{60}\) hat, so gilt für den Hauptmodul fünfter Stufe \(\zeta(\omega)\) die Darstellung:
\[\zeta(\omega)=\frac{c_1\zeta_1+c_2\zeta_2}{d_1\zeta_1+d_2\zeta_2}. \tag{1}\]
Nun verschwindet bei \(\omega=i\infty\) der Quotient \(\zeta_1:\zeta_2\) wie \(r^{\frac{1}{5}}\); eben dies ist aber auch nach I \Go{de-f-I-614}{p. 614} (6) der Näherungswert von \(\zeta\) bei \(\omega=i\infty\), so dass in (1) \(c_2=0\) und \(c_1=d_2\) ist. Da ferner \(\zeta\) wie auch \(\zeta_1:\zeta_2\) bei Ausübung von \(S\) übereinstimmend den Factor \(\varepsilon\) annehmen, so muss \(d_1=0\) sein. \emph{Es ist demnach \(\zeta(\omega)\) der Quotient von \(\zeta_1\) und \(\zeta_2\), so dass wir für den Galois'schen Hauptmodul \(\zeta(\omega)\) die analytischen Darstellungen besitzen}\Fn{Die hiermit gelieferte Darstellung von \(\zeta(\omega)\) durch die \(\vartheta_1\)-Function wurde von Hrn. \Name{Klein} zuerst in der Note: \emph{Über gewisse Teilwerte der \(\vartheta_1\)\Sic{k410}-Function,} Math. Ann. Bd. 17 (1881), angegeben.}:
\[\zeta(\omega)=r^{-\frac{3}{10}}\cdot\frac{\vartheta_1(\omega\pi,r^5)}{\vartheta_1(2\omega\pi,r^5)}, \tag{2}\]
\[\zeta(\omega)=r^{\frac{1}{5}}\cdot\frac{\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{5m^2+3m}{2}}}{\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{5m^2+m}{2}}}. \tag{3}\]

Jetzt rechne man ferner aus, dass die neuen \(\zeta_1\), \(\zeta_2\) bei \(\omega=i\infty\) dieselben Anfangsterme der Entwicklung nach \(r\) aufweisen, wie die in I gebildeten \(\zeta_3\), \(\zeta_4\), nämlich:
\NFolio{II}{384}\[\zeta_1=\left(\frac{2\pi}{\omega_2}\right)^5r^{\frac{3}{5}},\quad \zeta_2=\left(\frac{2\pi}{\omega_2}\right)^5r^{\frac{2}{5}}. \tag{4}\]
\emph{Die genaue Identität beider Systeme} ist damit durch die Bemerkung bewiesen, dass die Ikosaederform \(f\), gebildet für \(\zeta_1\), \(\zeta_2\), zufolge einer bekannten Zwischenbetrachtung mit \(-\Delta^5\) identisch sein muss, und dass eben dies auch der Wert von \(f(\zeta_3,\zeta_4)\) ist.

Die beiden Formen \((-5)^{\text{ter}}\) Dimension \(\zeta_1\), \(\zeta_2\) sind besonders geeignet, mit Zuhülfenahme der Discriminante \(\Delta\) eine rationale ganze Darstellung für alle ganzen Modulformen fünfter Stufe überhaupt zu leisten. Ist etwa \(Z(\omega_1,\omega_2)\) eine ganze Modulform fünfter Stufe der Dimension \(-\nu\), so wird dieselbe auf \(F_{60}\) im ganzen \(5\nu\) einfache Nullpunkte besitzen. Nun hatte der Ausdruck \((a\zeta_1+b\zeta_2)\) nur noch \emph{einen} beweglichen Nullpunkt, und man bilde sich daraufhin die \(5\nu\) Ausdrücke \((a_i\zeta_1+b_i\zeta_2)\), welche in den \(5\nu\) Nullpunkten von \(Z(\omega_1,\omega_2)\) verschwinden. Alsdann wird offenbar der Quotient von
\[\prod_{i=1}^{5\nu}(a_i\zeta_1+b_i\zeta_2)\text{ und }Z(\omega_1,\omega_2) \tag{5}\]
eine \emph{ganze} Modulform fünfter Stufe darstellen, insofern sie auf \(F_{60}\) nicht unendlich wird; zudem ist diese Modulform von der Dimension \(-24\nu\), und ihre \(120\nu\) Nullpunkte verteilen sich zu je \(10\nu\) auf die zwölf Ikosaederecken. Es giebt nur \emph{eine} Modulform dieser Art, nämlich \(\Delta^{2\nu}\); \emph{also entspringt für \(Z\) die Darstellung:}
\[Z(\omega_1,\omega_2)=\frac{\prod_{i=1}^{5\nu}(a_i\zeta_1+b_i\zeta_2)}{\Delta^{2\nu}}. \tag{6}\]

Verschwindet \(Z\) selbst in allen 12 Ikosaederecken in gewisser Ordnung, so werden sich im Zähler von (6) einige Factoren in eine Potenz von \(\Delta\) zusammenziehen lassen, die man dann gegen den Nenner heben mag. Dieser Umstand tritt ein, wenn wir jetzt unsere beiden \(\eta_1\), \(\eta_2\) nach der Regel (6) durch \(\zeta_\alpha\) ausdrücken wollen. Den sieben freien Nullpunkten der \(\eta_\alpha\) entsprechend werden wir für das einzelne \(\eta_\alpha\) ein Product von sieben Factoren \((a\zeta_1+b\zeta_2)\) bilden müssen, welches der Dimension \(-35\) angehört und in den zwölf Ikosaederecken je 14-fach verschwindet. Dividieren wir also das gebildete Product noch durch \(\Delta^2\), so kommt ein Quotient der Dimension \(-11\) mit je 4 festen Nullpunkten in den Ecken. Sind demgemäss \(f_1\) und \(f_2\) gewisse ganze homogene Verbindungen 7\textsuperscript{ten} Grades der \(\zeta_1\), \(\zeta_2\), so muss es für \(\eta_1\), \(\eta_2\) die Darstellungen geben:
\[\eta_1=\frac{f_1(\zeta_1,\zeta_2)}{\Delta^2},\quad \eta_2=\frac{f_2(\zeta_1,\zeta_2)}{\Delta^2}. \tag{7}\]

\NFolio{II}{385}Die Bestimmung der \(f_\alpha\) ist äusserst leicht. Erstlich kann nämlich \(f_1\) nur solche Glieder \(\zeta_1^{\varkappa}\zeta_2^{7-\varkappa}\) enthalten, welche sich bei der Substitution \(S\) um den Factor \(\varepsilon\) ändern. Beim Verhalten von \(\zeta_1\), \(\zeta_2\) gegenüber \(S\) würde also \(\varkappa\) der Congruenz:
\[3\varkappa+2(7-\varkappa)\equiv 1\Mod{5}\]
genügen müssen, so dass \(\varkappa\equiv 2\Mod{5}\) ist und also nur die zwei Glieder \(\zeta_1^7\), \(\zeta_1^2\zeta_2^5\) auftreten. Indem man ihn\Sic{k251} ähnlicher Weise bei \(\eta_2\) verfährt, kommen die Ansätze:
\[\Delta^2\eta_1=a\zeta_1^7+b\zeta_1^2\zeta_2^5,\quad \Delta^2\eta_2=c\zeta_1^5\zeta_2^2+d\zeta_2^7,\]
die sich für die ursprünglichen \(z_\alpha'\), \(z_\alpha\) umschreiben in:
\[2^7\Delta z_2'=-az_1^7+bz_1^2z_2^5,\quad 2^7\Delta z_1'=-cz_1^5z_2^2+dz_2^7.\]
Zur Bestimmung der Constanten \(a\), \(b\), \(c\), \(d\) benutzen wir die Reihenentwicklungen. Um dies etwa für \(a\), \(b\) auszuführen, so ergiebt die Substitution der betreffenden Reihen in den aufgeschriebenen Ansatz:
\[-r^{\frac{29}{20}}(7-162r)=ar^{\frac{49}{20}}+br^{\frac{29}{20}}(1-23r).\]
Wir lesen daraus ab: \(b=-7\), \(a=1\). Durch eine analoge Rechnung findet man \(c=7\), \(d=1\), \emph{so dass die Darstellung der \(\eta_1\), \(\eta_2\) vermöge der \(\zeta_1\), \(\zeta_2\) geleistet ist durch:}
\[\Delta^2\eta_1=\zeta_1^7-7\zeta_1^2\zeta_2^5,\quad \Delta^2\eta_2=7\zeta_1^5\zeta_2^2+\zeta_2^7. \tag{8}\]

An die somit gewonnenen Formeln knüpft sich eine interessante historische Bemerkung. Indem wir die \(\zeta_\alpha\)-Substitutionen ausüben, werden sich die beiden Ausdrücke auf den rechten Seiten von (8) linear substituieren, und zwar cogredient mit \(\eta_1\), \(\eta_2\), oder auch, was wir nun betonen, contragredient mit \(\eta_2\), \(-\eta_1\)\Fn{Wir erinnern hier kurz an den allgemeinen Begriff der Contragredienz: zwei Systeme von gleichviel Variabelen \(x_1,x_2\ldots,x_m\); \(y_1,y_2\ldots,y_m\) heissen contragredient, wenn sie gleichzeitig solchen Substitutionen unterworfen werden, dass die ursprünglichen und transformierten Werte der Variabelen durch die Identität \[x_1'y_1'+x_2'y_2'+\cdots+x_m'y_m'=x_1y_1+x_2y_2+\cdots+x_my_m\] verbunden sind.}. Dieserhalb wird der doppelt-binäre Ausdruck:
\[\eta_1(7\zeta_1^5\zeta_2^2+\zeta_2^7)+\eta_2(7\zeta_1^2\zeta_2^5-\zeta_1^7) \tag{9}\]
\emph{formell} in sich selbst übergehen müssen, falls man auf ihn simultan die digredienten \(\eta\), \(\zeta\)-Substitutionen ausübt. Dass der \emph{Wert} des Ausdrucks (9) unverändert bleibt, ist selbstverständlich; er ist ja einfach mit Null identisch zufolge der für uns vorliegenden functionentheoretischen Beziehungen zwischen \(\eta_\alpha\) und \(\zeta_\alpha\). Es war also Nachdruck darauf zu legen, dass sich auch die \emph{Gestalt} von (9) unverändert reproduciert, \NFolio{II}{386}dass also die Invarianz bei beliebigen Werten der digredienten Variabelen \(\eta_\alpha\), \(\zeta_\alpha\) besteht.

Es hat nun Hr. \Name{Gordan} schon vor längerer Zeit das vollständige System der doppelt-binären Formen aufgestellt, welche, wie die Form (9), gegenüber den simultanen digredienten Substitutionen (gestaltlich) absolut invariant sind\Fn{Im Verlaufe der Abh. \emph{„Über die Auflösung der Gleichungen vom \(5^{\text{ten}}\) Grade“}, Math. Ann. Bd. 13 (1878).}. Neben einer grösseren Reihe anderer Formen\Fn{Man sehe insbesondere die l. c. gegebene tabellarische Zusammenstellung \Name{Gordan}'s. Die Diagonalglieder der Tabelle enthalten die Formen gleich hoher Dimension in \(\eta_\alpha\), \(\zeta_\alpha\); es sind dies die drei oben \Go{de-f-II-141}{p. 141} unter (11) aufgezählten Bildungen. Vgl. auch Ikos. p. 194 ff.} finden sich insgesamt \emph{vier} Formen, welche in \(\eta_1\), \(\eta_2\) linear sind; die erste ist die Form (9), die übrigen drei zeigen in den \(\zeta_\alpha\) bez. die Grade 13, 17 und 23. Jede fernere invariante Form, die in den \(\eta_\alpha\) linear ist, wird sich linear und homogen aus jenen vier Formen aufbauen, wobei die Coefficienten solche rationale ganze Verbindungen der Ikosaederformen \(f(\zeta_1,\zeta_2)\), \(H(\zeta_1,\zeta_2)\), \(T(\zeta_1,\zeta_2)\) sind, dass der Gesamtausdruck in den \(\zeta_\alpha\) Homogeneität zeigt. Eine Anwendung dieses Satzes könnte man insbesondere auf diejenigen binären, mit den \(\eta_\alpha\) cogredienten Modulsysteme machen, welche für die höheren Dimensionen \(-4\), \(-6\) etc. von den allgemeinen Ansätzen des vorigen Kapitels geliefert werden: Alle diese Modulsysteme würden lineare Combinationen von vieren unter ihnen sein müssen, wobei die Coefficienten dieser linearen Verbindungen ganze Modulformen erster Stufe wären. Inzwischen würde es zu weit führen, wollten wir ausführlicher auf diese Gegenstände eingehen\Fn{Die vier im Texte genannten doppelt-binären Formen der Art (9) sind übrigens bei Gordan wenigstens z. T. nur in symbolischer Gestalt angegeben. Die fertigen Ausdrücke findet man vollständig zusammengestellt in der Dissertation von Hrn. O. \Name{Fischer} \emph{„Conforme Abbildung sphärischer Dreiecke auf einander mittels algebraischer Functionen“} (Leipzig, 1885) p. 63. Es werden dortselbst die Abbildungen untersucht, wie sie unter andern durch Gleichungen der Art (9) von einem Ikosaederdreieck der \(\zeta\)-Ebene auf die Ebene der complexen Variabelen \(\eta=\eta_1:\eta_2\) vermittelt werden.}. Analoge Untersuchungen hätten wir übrigens schon bei den vorangehenden Stufen ausführen können.

\SecHead{\SecMark{2-5-4-s8}{§ 8. Formentheoretische Gestalt der Resolvente fünften Grades der Ikosaedergleichung. Beziehung zum Hauptmodul τ der Untergruppe Γ₅}}{§ 8.}{Formentheoretische Gestalt der Resolvente fünften Grades der Ikosaedergleichung. Beziehung zum Hauptmodul \(\tau\) der Untergruppe \(\Gamma_5\).}
Im Anschluss an die Formen \(\zeta_\alpha\), \(\eta_\alpha\) finden wir Gelegenheit, hier nochmals auf die Resolvente fünften Grades fünfter Stufe zurückzukommen, \NFolio{II}{387}für welche wir eine erste, functionentheoretische Gestalt in I \Go{de-f-I-649}{p. 649} (4) kennen lernten. Es gilt eine formentheoretische Gestalt für die Resolvente fünften Grades abzuleiten, welche die Gestalt einer \emph{Hauptgleichung} fünften Grades hat, d. h. einer Gleichung, in welcher ausser der vierten Potenz der Unbekannten auch noch deren \emph{dritte} fehlt\Fn{Vgl. hierzu insbesondere „Ikos.“ p. 105--107; man hat in der dort construierten „Hauptresolvente“ der Ikosaedergleichung nur \(m=-g_2\), \(n=0\) zu setzen, um die nunmehr im Texte abzuleitende Gleichung zu gewinnen.}.

Wir knüpfen hier zweckmässig an die Entwicklungen im vorigen Abschnitt \Go{de-f-II-139}{p. 139} u. f., wo wir in den fünf, den Werten \(\nu=0,\penalty300 1,\penalty300 \ldots,\penalty300 4\) entsprechend zu bildenden Ausdrücken
\[\varepsilon^{4\nu}\zeta_1\eta_1-\varepsilon^{3\nu}\zeta_2\eta_1+\varepsilon^{2\nu}\zeta_1\eta_2+\varepsilon^{\nu}\zeta_2\eta_2 \tag{1}\]
Grössen erkannten, welche gegenüber \(S\) und \(T\) das l. c. unter (9) angegebene Verhalten zeigen. Indem wir jetzt unter \(\zeta_\alpha\), \(\eta_\alpha\) unsere voraufgehend betrachteten Moduln verstehen, haben wir in (1) fünf Modulformen fünfter Stufe definiert, die sich bei Ausübung von \(S\) und \(T\) einfach permutieren, und die demnach ein System gleichberechtigter Moduln vorstellen. Dieselben sind von der Dimension \(-16\) und verschwinden in den zwölf Ikosaederecken je im Grade 6; eben dieserhalb werden auch noch die Quotienten der Ausdrücke (1) und \(\Delta\) \emph{ganze} Modulformen fünfter Stufe, und zwar der Dimension \(-4\) vorstellen. Die so erhaltenen fünf gleichberechtigten Quotienten nennen wir \(y_\nu\) und finden insbesondere für \(y_0\) die Anfangsglieder der Potenzentwicklung:
\[y_0=\left(\frac{2\pi}{\omega_2}\right)^4\left\{r^{\frac{1}{5}}+r^{\frac{2}{5}}+7r^{\frac{3}{5}}-7r^{\frac{4}{5}}+\cdots\right\}. \tag{2}\]

Als eine unter fünf gleichberechtigten ganzen Modulformen genügt \(y_0\) einer Gleichung fünften Grades, deren Coefficienten ganze Modulformen erster Stufe sind, während der Coefficient des höchsten Gliedes gleich 1 ist. Da die \(y_\nu\) bei \(\omega=i\infty\) verschwinden, so werden die Coefficienten in der fraglichen Gleichung fünften Grades nach einem oft benutzten Satze durchgehends den Factor \(\Delta\) aufweisen. Diese Gleichung hat also notwendig die Gestalt:
\[y^5+a\Delta y^2+bg_2\Delta y+cg_2^2\Delta=0, \tag{3}\]
indem ganze Modulformen erster Stufe mit dem Factor \(\Delta\) eben erst von der Dimension \(-12\) an auftreten. Zur Bestimmung von \(a\), \(b\), \(c\) setze man in (3) für \(y\) die Entwicklung (2) ein und benutze die Anfangsterme für \(\Delta\) und \(g_2\); \emph{man findet so nach kurzer Rechnung als formentheoretische Gestalt der Resolvente fünften Grades:}
\[y^5-40\Delta\cdot y^2-60g_2\Delta\cdot y-144g_2^2\Delta=0. \tag{4}\]

\NFolio{II}{388}Bei der Zurückführung der Gleichung (4) auf die functionentheoretische Resolvente 5\textsuperscript{ten} Grades wolle man zuerst überlegen, welcher von den fünf Moduln \(y_\nu\) zu dem in I \Go{de-f-I-647}{p. 647} in \Go{de-fig-1-098}{Fig. 98} gezeichneten Polygon \(F_5\) gehört; es wird einfach \(y_0\) sein, was wir aus der Symmetrie dieses Polygons bezüglich der imaginären \(\omega\)-Axe mit Rücksicht auf die \emph{reellen} Entwicklungscoefficienten in (2) beweisen. Auf dem Polygon \(F_5\) ist nun \(y_0\) als Form der Dimension \(-4\) von der Wertigkeit \(\frac{5}{3}\); ein Nullpunkt entfällt, wie man in (2) sieht, nach der Spitze \(\omega=i\infty\); die beiden anderen, je in der Ordnung \(\frac{1}{3}\), finden sich nach den Regeln des \Go{de-2-5-4-s1}{§ 1} (\Go{de-f-II-364}{p. 364}) in den beiden Ausnahmepunkten \(b\), welche \(F_5\) aufweist. In diesen beiden Punkten \(b\) wird demnach der Quotient \(g_2:y_0\) endlich und von Null verschieden sein; dagegen wird dieser Quotient im dritten Punkte \(b\) von \(F_5\) offenbar einfach verschwinden müssen und übrigens in der Spitze \(\omega=i\infty\) in der Ordnung eins unendlich werden; sonstige Null- und Unstetigkeitspunkte treten aber für \(g_2:y_0\) nicht auf. Es ist dieserhalb der in Rede stehende Quotient mit dem in I für \(F_5\) definierten Hauptmodul \(\tau\) durch eine beiderseits lineare Gleichung verknüpft, und wir schliessen aus der Werteverteilung von \(\tau\) auf den Ansatz:
\[(\tau-3)y_0=c\cdot g_2.\]
Durch Näherungsrechnung bei \(\omega=i\infty\) findet man sofort \(c=-12\), \emph{so dass die zwischen \(y_0\) und \(\tau\) bestehende Relation die Gestalt hat:}
\[y_0=\frac{12g_2}{3-\tau}. \tag{5}\]

Zur Prüfung unserer Entwicklung führe man den hiermit gewonnenen Ausdruck von \(y_0\) in (4) ein und findet:
\[(\tau-3)^3\{(\tau-3)^2-5(\tau-3)+40\}+1728J=0,\]
oder etwas weiter entwickelt:
\[(\tau-3)^3(\tau^2-11\tau+64)+1728J=0,\]
womit die functionentheoretische Resolvente wiedergewonnen ist.

\SecHead{\SecMark{2-5-4-s9}{§ 9. Das ternäre Modulsystem fünfter Stufe der Aα}}{§ 9.}{Das ternäre Modulsystem fünfter Stufe der \(\mathsf{A}_\alpha\).}
Es bleibt jetzt noch die Discussion des in \Go{de-2-5-4-s6}{§ 6} (\Go{de-f-II-380}{p. 380}) aufgefundenen ternären Systems der \(\mathsf{A}_\alpha\), welches wir durch die Reihen:
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}(-1)^{\xi}r^{\frac{\xi^2+5\eta^2}{20}} \tag{1}\]
mit den Bedingungen:
\[\xi\equiv-\alpha\Mod{5},\quad \xi+\eta\equiv 1\Mod{2}\] \NFolio{II}{389}zu definieren haben\Fn{Auch das im vorigen Kap. \Go{de-f-II-329}{p. 329} ff. allgemein eingeführte System der \(\mathsf{A}_\alpha\) führt für \(n=5\) zum hier vorliegenden Modulsystem zurück. Man sehe darüber „Normalcurven“ § 20.}. Die Anfangsterme der Reihenentwicklungen sind:
\[\left\{\begin{aligned} \mathsf{A}_0&=2\left(\frac{2\pi}{\omega_2}\right)r^{\frac{1}{4}}\left\{1-r-r^2+r^6+2r^7+\cdots\right\},\\ \mathsf{A}_1&=-\left(\frac{2\pi}{\omega_2}\right)r^{\frac{1}{20}}\left\{1-2r^2-2r^3+2r^5+r^6+\cdots\right\},\\ \mathsf{A}_2&=+\left(\frac{2\pi}{\omega_2}\right)r^{\frac{9}{20}}\left\{1-2r+r^2-2r^4+2r^5+\cdots\right\}. \end{aligned}\right.\text{\Sic{k374}} \tag{2}\]

Um die \(\mathsf{A}_\alpha\) zu Moduln fünfter Stufe zu normieren, schreiben wir:
\[\mathsf{A}_0=-2\overline{\mathsf{A}}_0\sqrt[4]{\Delta},\quad \mathsf{A}_1=-\overline{\mathsf{A}}_1\sqrt[4]{\Delta},\quad \mathsf{A}_2=-\overline{\mathsf{A}}_2\sqrt[4]{\Delta}, \tag{3}\]
so dass nur erst die Producte \(\overline{\mathsf{A}}_\alpha\Delta\) \emph{ganze} Modulformen fünfter Stufe werden; wir wollen übrigens diese, für die normierten Moduln bereits \Go{de-f-II-332}{p. 332} in Aussicht genommene, genauere Bezeichnung \(\overline{\mathsf{A}}\) nur dann anwenden, wenn es zur Unterscheidung notwendig ist. Die Anfangsterme der Entwicklungen für die normierten \(\mathsf{A}_\alpha\) sind:
\[\mathsf{A}_0=-\left(\frac{\omega_2}{2\pi}\right)^2,\quad \mathsf{A}_1=+\left(\frac{\omega_2}{2\pi}\right)^2r^{-\frac{1}{5}},\quad \mathsf{A}_2=-\left(\frac{\omega_2}{2\pi}\right)^2r^{\frac{1}{5}}; \tag{4}\]
ihr Verhalten bei \(S\) und \(T\) ist:
\[\begin{array}{ll} (S) & \mathsf{A}_0'=\mathsf{A}_0,\quad \mathsf{A}_1'=\varepsilon^4\mathsf{A}_1,\quad \mathsf{A}_2'=\varepsilon\mathsf{A}_2, \\ (T) & \left\{\begin{aligned} \sqrt{5}\mathsf{A}_0'&=\mathsf{A}_0+\mathsf{A}_1+\mathsf{A}_2,\\ \sqrt{5}\mathsf{A}_1'&=2\mathsf{A}_0+(\varepsilon^2+\varepsilon^3)\mathsf{A}_1+(\varepsilon+\varepsilon^4)\mathsf{A}_2,\\ \sqrt{5}\mathsf{A}_2'&=2\mathsf{A}_0+(\varepsilon+\varepsilon^4)\mathsf{A}_1+(\varepsilon^2+\varepsilon^3)\mathsf{A}_2, \end{aligned}\right. \end{array}\]
wie man unter Rücksicht auf den in der ersten Formel (3) rechter Hand aufgenommenen Factor 2 aus den früheren Regeln leicht ableitet. Der Vergleich mit I \Go{de-f-I-644}{p. 644} (4) liefert nunmehr das Resultat: \emph{Die jetzt auf analytischem Wege definierten normierten Moduln \(\mathsf{A}_\alpha\) sind mit den in} I \emph{bei \(n=5\) gebildeten Grössen \(\mathsf{A}_\alpha\) cogredient.} Die beiderlei Systeme sind überdies von gleicher Dimension und stimmen in den Anfangstermen (4) überein\Fn{In letzterem Betracht vgl. man in I die Formeln (1) \Go{de-f-I-643}{p. 643} und (2) \Go{de-f-I-619}{p. 619}.}.

Wie wir schon in \Go{de-2-5-4-s6}{§ 6} feststellten, besitzt die ganze Modulform 5\textsuperscript{ter} Stufe \((-10)^{\text{ter}}\) Dimension
\[\Delta(c_0\mathsf{A}_0+c_1\mathsf{A}_1+c_2\mathsf{A}_2) \tag{5}\]
auf \(F_{60}\) nur \emph{zwei} bewegliche Nullpunkte, so dass in den 12 Ikosaederecken je vier Nullpunkte festliegen. Eben deshalb ist der Ausdruck \NFolio{II}{390}(5) als ganze homogene Function zweiten Grades von \(\zeta_1\), \(\zeta_2\) darstellbar, ohne dass noch irgend eine Potenz von \(\Delta\) multiplicativ hinzuträte. In den drei Ausdrücken \(\Delta\mathsf{A}_\alpha\) haben wir somit solche quadratische Verbindungen von \(\zeta_1\), \(\zeta_2\), die gegenüber \(S\) das Verhalten der \(\mathsf{A}_\alpha\) teilen. Man entnimmt daraufhin aus (12) \Go{de-f-II-382}{p. 382} unmittelbar das Ergebnis, dass die drei Producte \(\Delta\mathsf{A}_\alpha\) bis auf numerische Factoren mit \(\zeta_1\cdot\zeta_2\) bez. \(\zeta_2^2\) und \(\zeta_1^2\) identisch sind. Wie diese Factoren heissen müssen, ergiebt sich aus den Anfangsgliedern der bezüglichen Reihenentwicklungen; wir finden die Ergebnisse:
\[\mathsf{A}_0=-\frac{\zeta_1\zeta_2}{\Delta},\quad \mathsf{A}_1=+\frac{\zeta_2^2}{\Delta},\quad \mathsf{A}_2=-\frac{\zeta_1^2}{\Delta}. \tag{6}\]
Erinnert man sich, dass die jetzigen Moduln \(\zeta_1\), \(\zeta_2\) aus dem in Bd. I mit dieser Bezeichnung belegten System durch Normierung mit \(\sqrt{\Delta}\) hervorgehen (cf. I \Go{de-f-I-631}{p. 631} (9)), so ergiebt der Vergleich der eben gebildeten Formeln (6) mit denen in I \Go{de-f-I-643}{p. 643} (1) \emph{die Identität der damaligen \(\mathsf{A}_\alpha\) mit den neuen Moduln \(\mathsf{A}_\alpha\) fünfter Stufe.}

Hiermit haben wir in der That für die gesamten in Bd. I bei \(n=5\) untersuchten Moduln analytische Darstellungen mitteilen können.

\SecHead{\SecMark{2-5-4-s10}{§ 10. Analytische Darstellungen für die einfachsten Modulfunctionen sechster Stufe y(ω) und x(ω)}}{§ 10.}{Analytische Darstellungen für die einfachsten Modulfunctionen sechster Stufe \(y(\omega)\) und \(x(\omega)\)\Fn{Man vgl. hier die Arbeit des \Sp{Herausgebers} \emph{„Die Congruenzgruppen der sechsten Stufe“}, Math. Ann. Bd. 29 p. 97 (1886), insbesondere § 10.}.}
Den Modulfunctionen sechster Stufe galten die Entwicklungen in I \Go{de-f-I-683}{p. 683} ff. Es erschien damals zweckmässig, als ein volles Modulsystem für \(n=6\) eine auf dem Polygon \(F_{72}\) dreiwertige Function \(y(\omega)\) mit einer zweiwertigen \(x(\omega)\) zusammenzustellen. Jene wechselte bei Ausübung von \(S\) ihr Zeichen, diese nahm den Factor \(\varrho^2\) an, und sie waren an einander gebunden durch die Relation \(x^3+y^2=1\); merken wir endlich auch noch die Anfangsglieder der Entwicklungen nach \(r\) an:
\[y=+r^{-\frac{1}{2}},\quad x=-r^{-\frac{1}{3}}. \tag{1}\]

Es lassen sich nun für \(y\) und \(x\) äusserst einfache analytische Darstellungen vermöge der Function \(\vartheta_2\) angeben. Dieselben sollen hier, übrigens unter Beiseitelassung mancher Einzelheiten der Zwischenentwicklung, angegeben werden; man wird diese überall leicht ergänzen.

Um mit \(y(\omega)\) zu beginnen, so ist \(y^2(\omega)\) ein Hauptmodul für das Transformationspolygon sechster Ordnung \(F_{12}\)\Fn{Cf. \Go{de-fig-2-001}{Fig. 1} \Go{de-f-II-42}{p. 42} oder auch I \Go{de-f-I-367}{p. 367} \Go{de-fig-1-085}{Fig. 85}.}, auf welchem derselbe in der Spitze \(\omega=i\infty\) unstetig und bei \(\omega=\frac{1}{2}\) zu Null wird. Nach \Go{de-f-II-366}{p. 366} \NFolio{II}{391}ist nun die Modulform \(\left(\frac{2\pi}{\omega_2}\right)^2\vartheta_2^4(r)\) diesem Polygon \(F_{12}\) adjungiert und wird auf demselben zwei Nullpunkte aufweisen, die nur in den Spitzen desselben gelegen sein können. Ein Nullpunkt der Ordnung \(\frac{1}{2}\) findet sich bei \(\omega=i\infty\), der andere von der Ordnung \(\frac{3}{2}\) bei \(\omega=\frac{1}{2}\); man beachte hierbei, dass die fragliche Modulform nur in solchen Spitzen \(\frac{\alpha}{\gamma}\) verschwindet, welche gerades \(\gamma\) aufweisen. Da unsere Modulform zur 2\textsuperscript{ten} Stufe gehört, so wird sie durch Transformation dritter Ordnung eine absolut zur 6\textsuperscript{ten} Stufe gehörende Form ergeben. Insbesondere ist wieder die Form \(\left(\frac{2\pi}{\omega_2}\right)^2\vartheta_2^4(r^3)\) dem Polygon \(F_{12}\) adjungiert; sie verschwindet bei \(\omega=i\infty\) in der Ordnung \(\frac{3}{2}\), bei \(\omega=\frac{1}{2}\) in der Ordnung \(\frac{1}{2}\). Hieraus ist mit Rücksicht auf (1) ohne weiteres evident, \emph{dass sich \(y(\omega)\) durch \(\vartheta_2\) in der nachfolgenden Weise darstellen lässt:}
\[y(\omega)=\frac{\vartheta_2^2(r)}{\vartheta_2^2(r^3)}. \tag{2}\]
Tragen wir die Reihenentwicklungen ein, \emph{so setzt sich der explicite Ausdruck für \(y\) zweckmässig in die Gestalt:}
\[\sqrt{y(\omega)}=r^{-\frac{1}{4}}\cdot\frac{\sum_{m=0}^{\infty}r^{\frac{m(m+1)}{2}}}{\sum_{m=0}^{\infty}r^{\frac{3m(m+1)}{2}}}. \tag{3}\]

Um eine entsprechende Darstellung für \(x(\omega)\) zu gewinnen, wenden wir Transformation dritter Ordnung auf \(y\) an und untersuchen den Ausdruck \(y^2\left(\frac{\omega}{3}\right)\). Diese Grösse gehört, wie man leicht feststellt, als Hauptmodul zu der durch \(\beta\equiv 0\Mod{3}\), \(\gamma\equiv 0\Mod{2}\) definierten Congruenzgruppe \(\Gamma_{12}\) der sechsten Stufe. Das zugehörige Polygon gewinnt die übersichtlichste Gestalt durch Einlagerung in \Go{de-fig-1-084}{Fig. 84} I \Go{de-f-I-365}{p. 365}; es besteht daselbst einfach aus jenem gleichschenkligen Dreieck, dessen Eckpunkte \(c\) die Bezeichnungen 2, 5 und \(c_1\) tragen. Hierbei sind die beiden kleineren Dreiecksseiten einander zugewiesen, während von der grössten Seite die linke Hälfte der rechten zugehört. Die Beziehung dieses Polygons zu dem von \(x\) wird man jetzt leicht feststellen und kleidet die Ergebnisse dieser geometrischen Überlegung ohne weiteres in die Formel:
\[\frac{y^2\left(\frac{\omega}{3}\right)}{y^2\left(\frac{\omega}{3}\right)-9}=\left(\frac{x(\omega)-1}{x(\omega)+2}\right)^3.\] \NFolio{II}{392}Unter Benutzung der zwischen \(x\) und \(y\) bestehenden Relation ergiebt sich von hier aus leicht:
\[y(\omega)\cdot y\left(\frac{\omega}{3}\right)=(1-x)^2,\]
\emph{so dass wir mit Rücksicht auf \((2)\) und \((1)\) für \(x(\omega)\) die Darstellung durch \(\vartheta_2\) gewinnen:}
\[x(\omega)=\frac{\vartheta_2(r^3)-\vartheta_2\left(r^{\frac{1}{3}}\right)}{\vartheta_2(r^3)}. \tag{4}\]
\emph{Weiter folgt durch Eintragung der Reihen:}
\[x(\omega)=-\frac{\sum_{-\infty}^{\infty}r^{\frac{(6m+1)^2}{24}}}{\sum_{0}^{\infty}r^{\frac{3(2m+1)^2}{8}}}=-r^{-\frac{1}{3}}\cdot\frac{\sum_{-\infty}^{\infty}r^{\frac{3m^2+m}{2}}}{\sum_{0}^{\infty}r^{\frac{3m^2+3m}{2}}}, \tag{5}\]
ein Resultat, das sich an Einfachheit des Ausdrucks durchaus mit Formel (3) auf gleiche Stufe stellt.

\SecHead{\SecMark{2-5-4-s11}{§ 11. Analytische Darstellungen für die in Bd. I betrachteten Systeme der zα und Aα von siebenter Stufe}}{§ 11.}{Analytische Darstellungen für die in Bd. I betrachteten Systeme der \(z_\alpha\) und \(\mathsf{A}_\alpha\) von siebenter Stufe.}
Die allgemein angesetzten Modulsysteme in den beiden Schlussparagraphen des vorigen Kapitels gehören für \(n=7\) ohne weitere Normierung absolut der siebenten Stufe an; mögen wir uns vorab daraufhin allgemein orientieren, wie viele unterschiedene \emph{ternäre \(z_\alpha\)-Systeme} hier eintreten können. Sei eines unter ihnen \(z_1\), \(z_2\), \(z_4\), so wird die Modulform:
\[c_1z_1+c_2z_2+c_4z_4 \tag{1}\]
auf \(F_{168}\) im ganzen 28 einfache Nullpunkte haben. Nun verschwinden die \(z_\alpha\) in den Spitzen sämtlich, und es sei \(r^{\frac{\sigma}{7}}\) die niederste in den Entwicklungen der \(z_\alpha\) auftretende Potenz von \(r\). Alsdann ist \(\sigma\) jedenfalls \(>0\), und es liegen von den 28 Nullpunkten des Ausdrucks (1) in den 24 Punkten \(c\) je \(\sigma\) fest. Man sieht, dass notwendig \(\sigma=1\) ist, so dass der Ausdruck (1) noch \emph{vier} bewegliche Nullpunkte hat. Indem aber eines unter den \(z_\alpha\) gegenüber \(S\) die Einheitswurzel \(\varepsilon\) als Factor annimmt, sind die \(z_\alpha\), wie man mit Hülfe von (1), (2) \Go{de-f-II-313}{p. 313} feststellen wolle, entweder direct oder nach einer Permutation der unteren Indices \(\alpha\) \emph{mit den in} I \Go{de-f-I-705}{p. 705} \emph{untersuchten \(z_\alpha\) cogredient.} Da demzufolge alle vom vorigen Kapitel gelieferten \(z_\alpha\)-Systeme auch unter sich cogredient sind, \emph{so müssen sie alle im wesentlichen mit einander übereinstimmen;} denn gäbe es zwei unterschiedene, so würden wir aus beiden \NFolio{II}{393}linear ein neues \(z_\alpha\)-System zusammensetzen können, bei dem die eben mit \(\sigma\) bezeichnete ganze Zahl im Widerspruch mit unserer Überlegung \(>1\) sein würde. \emph{Dass wir aber hier direct zu dem \(z_\alpha\)-System aus Bd. I zurückkommen}, folgt aus dem Umstande, dass eben jene Grössen \(z_\alpha\) gleichfalls \emph{ganze} Modulformen 7\textsuperscript{ter} Stufe waren. Wir hatten sie nämlich vermöge der Formeln:
\[z_\alpha=\frac{dj_\alpha}{\omega_1d\omega_2-\omega_2d\omega_1}\]
aus den Integralen erster Gattung \(j_\alpha(\omega)\) der 7\textsuperscript{ten} Stufe abgeleitet, und auf diesem Wege gewinnt man stets ganze algebraische Modulformen \((-2)^{\text{ter}}\) Dimension. Man könnte hierbei höchstens noch in den Polygonspitzen das Eintreten von Unstetigkeitspunkten vermuten; inzwischen weist die Umgestaltung des Differentials:
\[\frac{2\pi i}{\omega_1d\omega_2-\omega_2d\omega_1}=\left(\frac{2\pi}{\omega_2}\right)^2\frac{r}{dr}\]
diese Möglichkeit ab.

Um Potenzentwicklungen für unser ternäres Modulsystem zu gewinnen, dürfen wir hiernach unter den Ansätzen des vorigen Kapitels eine beliebige Auswahl treffen; setzen wir etwa:
\[z_\alpha=\left(\frac{2\pi}{\omega_2}\right)^2\sum\xi\cdot r^{\frac{\xi^2+7\xi\eta+14\eta^2}{7}}, \tag{2}\]
wobei wir (unter unwesentlicher Modification der früheren Festsetzung) die Summationsbedingung so vorschreiben wollen, dass \(\xi\), \(\eta\) alle der Bedingung:
\[\xi\equiv 2\alpha^2\Mod{7} \tag{3}\]
genügenden Combinationen ganzer Zahlen durchlaufen soll. \emph{Diese \(z_\alpha\) sind ohne weiteres mit den in Bd. I unter dieser Bezeichnung gedachten Modulformen identisch;} indem wir nämlich die Reihen (2) nach ansteigenden Potenzen ordnen, kommt:
\[\left\{\begin{aligned} z_1&=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}(1-4r+3r^2+5r^3+\cdots),\\ z_2&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{7}}(1-3r+*+4r^3+\cdots),\\ z_4&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{2}{7}}(1-3r-r^2+8r^3+\cdots), \end{aligned}\right. \tag{4}\]
und hier stimmen in der That die Anfangsterme mit den Angaben (5) in I \Go{de-f-I-736}{p. 736} genau überein.

Als \emph{Darstellungen unserer Grössen \(z_\alpha\) durch die \(\vartheta_1\)-Function} leiten wir aus (2) \Go{de-f-II-281}{p. 281} die folgenden ab:
\NFolio{II}{394}\[z_\alpha=\frac{(-1)^{\beta}}{i}\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot r^{\frac{\beta^2}{14}}\vartheta_1(\beta\omega\pi,r^7); \tag{5}\]
dabei soll \(\beta\) die Zahlwerte 1, 2, 3\Sic{k375} durchlaufen, und es ist:
\[\alpha\equiv\beta^2\Mod{7}. \tag{6}\]
Trägt man für die \(\vartheta_1\) ihre Reihenentwicklungen ein, so ergeben sich \emph{für die \(z_\alpha\)-Quotienten folgende Darstellungen}\Fn{Die Darstellung der \(z_\alpha\) durch die Function \(\vartheta_1\) in der Gestalt (5) und (7) wurde von Hrn. \Name{Klein} in der wiederholt genannten Arbeit \emph{„Über gewisse Teilwerte der \(\vartheta\)-Function“}, Math. Ann. Bd. 17, gegeben.}:
\[\begin{gathered} z_1:z_2:z_4=\\ -\sum_{-\infty}^{\infty}(-1)^mr^{\frac{(14m+5)^2}{56}}:\sum_{-\infty}^{\infty}(-1)^mr^{\frac{(14m-1)^2}{56}}:\sum_{-\infty}^{\infty}(-1)^mr^{\frac{(14m+3)^2}{56}}. \end{gathered} \tag{7}\]

Zwischen den hier vorliegenden \(z_\alpha\) stellten wir oben (\Go{de-f-II-314}{p. 314}) ganz allgemein für beliebige ungerade \(n\) die damals unter (9) gegebene biquadratische Relation auf. Es ist interessant zu bemerken, dass im vorliegenden Falle \(n=7\) jene Relation direct die aus I wohlbekannte Gleichung der Curve \(C_4\) der \(z_\alpha\) ergiebt; wir haben die Zahlen \(\alpha_i\) des allgemeinen Ansatzes zu dem Ende in der folgenden Weise zu wählen:
\[\alpha_1=0,\quad \alpha_2=1,\quad \alpha_3=2,\quad \alpha_4=3\]
und müssen übrigens berücksichtigen, dass in Formel (5) des Textes die beiden Moduln \(z_2\) und \(z_4\) gegenüber der bei allgemeinem \(n\) in (9) \Go{de-f-II-314}{p. 314} befolgten Anordnung vertauscht sind.

Neben den \(z_\alpha\) spielte in I bei \(n=7\) das quaternäre System der \(\mathsf{A}_\alpha\) eine wichtige Rolle; auch für dieses werden wir jetzt analytische Darstellungen angeben können. Zu diesem Ende knüpfen wir an das in \Go{de-2-5-3-s3}{§ 3} des vorigen Kapitels (\Go{de-f-II-329}{p. 329} ff.) allgemein definierte System von \(\frac{n+1}{2}\) Modulformen \((-1)^{\text{ter}}\) Dimension \(\mathsf{A}_\alpha\), die für \(n=7\) die specielle Gestalt annehmen:
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}(-1)^{\frac{\xi+\eta}{2}}r^{\frac{\xi^2+7\eta^2}{168}} \tag{8}\]
mit den Summationsbedingungen:
\[\xi\equiv-6\alpha\Mod{7},\quad \xi\equiv\eta\equiv\pm 1\Mod{6}.\]
Die Anfangsglieder der Entwicklungen nach ansteigenden Potenzen für diese vier Moduln \(\mathsf{A}_\alpha\) berechnet man leicht zu:
\[\mathsf{A}_0=\frac{2\pi}{\omega_2}\cdot 2r^{\frac{1}{3}},\quad \mathsf{A}_1=-\frac{2\pi}{\omega_2}r^{\frac{1}{21}},\quad \mathsf{A}_2=\frac{2\pi}{\omega_2}r^{\frac{4}{21}},\quad \mathsf{A}_4=-\frac{2\pi}{\omega_2}r^{\frac{16}{21}}. \tag{9}\] \NFolio{II}{395}Die hiermit gegebenen \(\mathsf{A}_\alpha\) werden durch Normierung mit \(\sqrt[3]{\Delta^2}\) zu Moduln \(\overline{\mathsf{A}}_\alpha\) der siebenten Stufe ausgestaltet, und wir wollen hierbei des genaueren schreiben:
\[\mathsf{A}_0\Delta^{\frac{2}{3}}=2\overline{\mathsf{A}}_0,\quad \mathsf{A}_\alpha\Delta^{\frac{2}{3}}=\overline{\mathsf{A}}_{2\alpha^2}, \tag{10}\]
so dass die Anfangsterme für die solchergestalt definierten Moduln siebenter Stufe \(\overline{\mathsf{A}}_\alpha\) die folgenden sind:
\[\overline{\mathsf{A}}_0=\left(\frac{2\pi}{\omega_2}\right)^9r,\quad \overline{\mathsf{A}}_1=\left(\frac{2\pi}{\omega_2}\right)^9r^{\frac{6}{7}},\quad \overline{\mathsf{A}}_2=-\left(\frac{2\pi}{\omega_2}\right)^9r^{\frac{5}{7}},\quad \overline{\mathsf{A}}_4=-\left(\frac{2\pi}{\omega_2}\right)^9r^{\frac{10}{7}}. \tag{11}\]

Bereits oben deuteten wir an (cf. \Go{de-f-II-330}{p. 330}), dass das damals allgemein formulierte Modulsystem der \(\mathsf{A}_\alpha\) für \(n=7\) mit den vier Moduln \(\mathsf{A}_\alpha\) von Bd. I cogredient wird, sofern wir nur eine ganz einfache Änderung in der Bezeichnungsweise vornehmen. Eben dieser Modification in der Schreibweise sind wir aber, was man leicht nachrechnen wird, durch die Festsetzung (10) bereits gerecht geworden, \emph{so dass die in \((11)\) gemeinten ganzen Modulformen \(\overline{\mathsf{A}}_\alpha\) mit dem quaternären Modulsystem \(\mathsf{A}_\alpha\) aus I genau cogredient sind.}

Die in I gebildeten \(\mathsf{A}_\alpha\) sind nun an sich noch keine ganze Modulformen; sie werden es jedoch nach Normierung mit \(\Delta\) (cf. I \Go{de-f-I-720}{p. 720} (2) und (3)). Zudem werden die so normierten \(\Delta\cdot\mathsf{A}_\alpha\) von der \((-9)^{\text{ten}}\) Dimension und besitzen genau wieder die Anfangsterme (11), was man aus I \Go{de-f-I-739}{p. 739} (5) ersehen wird. \emph{Die Identität der beiderlei quaternären Systeme oder (noch etwas genauer gesprochen) das Bestehen der Relationen \(\overline{\mathsf{A}}_\alpha=\Delta\mathsf{A}_\alpha\) ist damit offenbar.} Denn wären die Systeme \(\overline{\mathsf{A}}_\alpha\) und \(\Delta\mathsf{A}_\alpha\) nicht identisch, so würde man aus ihnen ein neues quaternäres \(\mathsf{A}_\alpha\)-System linear combinieren können, welches in jedem der 24 Punkte \(c\) von \(F_{168}\) mehr als fünf Nullpunkte haben würde; das würde aber mit der Dimension \(-9\) dieser \(\mathsf{A}_\alpha\) bekannter Weise im Widerspruch stehen.

\SecHead{\SecMark{2-5-4-s12}{§ 12. Das quaternäre Modulsystem der Bα bei n=7}}{§ 12.}{Das quaternäre Modulsystem der \(\mathsf{B}_\alpha\) bei \(n=7\).}
Neben den betrachteten Systemen der \(z_\alpha\) und \(\mathsf{A}_\alpha\) liefern die Ansätze des vorigen Kapitels für die Dimension \(-1\) noch ein \emph{zweites quaternäres Modulsystem}, das wir in Bd. I noch nicht zu betrachten Gelegenheit hatten. Die Existenz dieses Systems werden wir am besten vom Transformationspolygon 7\textsuperscript{ter} Ordnung \(F_8\) aus verstehen, dessen Gestalt die \Go{de-fig-1-104}{Figur 104} in I \Go{de-f-I-742}{p. 742} angiebt. Unter den \(\frac{n+1}{2}\) Moduln eines einzelnen Systems ist ja stets der erste (derjenige mit dem Index 0) eine zum Transformationspolygon \(F_{\psi(n)}\) gehörende Grösse; \NFolio{II}{396}man wolle also vorab für unseren Fall \(F_8\) discutieren, welche Modulformen \((-1)^{\text{ster}}\) Dimension diesem Polygon zugehören mögen.

Das Polygon \(F_8\) hat \emph{zwei} Ausnahmepunkte \(b\), dagegen keinen Ausnahmepunkt \(a\). Eine Form \((-1)^{\text{ter}}\) Dimension hat auf \(F_8\) die Wertigkeit \(\frac{2}{3}\) und muss nach den Regeln von \Go{de-f-II-364}{p. 364} in jedem der beiden genannten Punkte \(b\) in der Ordnung \(\frac{1}{3}\) verschwinden. Übrigens kann also kein Nullpunkt mehr eintreten, so dass es nur eine einzige ganze Modulform der Dimension \((-1)\) auf \(F_8\) giebt (selbstverständlich bis auf einen numerischen Factor). Mit der ersten Form des quaternären Systems sind aber auch die drei übrigen fixiert, insofern sie sich aus den acht gleichberechtigten Gestalten jener ersten Modulform zusammensetzen lassen: \emph{Es giebt demgemäss höchstens \Sp{ein} absolut zur \(7^{\text{ten}}\) Stufe gehörendes quaternäres Modulsystem der Dimension \(-1\), und dieses wird uns nun thatsächlich durch die Entwicklungen \((2)\) p. \(355\) geliefert, wenn wir die quadratische Form \((1,7,14)\) zu Grunde legen.} Die l. c. gebrauchte Bezeichnungsweise mögen wir zur besseren Unterscheidung jetzt so modificieren, dass wir \(\mathsf{B}_{\alpha^2}\) für \(\mathsf{A}_\alpha\) schreiben; für diese Moduln \(\mathsf{B}\) haben wir dann die Darstellungen:
\[\mathsf{B}_{\alpha^2}=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}r^{\frac{\xi^2+7\xi\eta+14\eta^2}{7}},\quad \xi\equiv-\alpha\Mod{7}. \tag{1}\]
Die Anfangsglieder der Entwicklungen nach ansteigenden Potenzen sind:
\[\left\{\begin{aligned} \mathsf{B}_0&=\frac{2\pi}{\omega_2}(1+2r+4r^2+\cdots),\\ \mathsf{B}_1&=\frac{2\pi}{\omega_2}r^{\frac{1}{7}}(1+4r+*+\cdots),\\ \mathsf{B}_2&=\frac{2\pi}{\omega_2}r^{\frac{2}{7}}(2+r+5r^2+\cdots),\\ \mathsf{B}_4&=\frac{2\pi}{\omega_2}r^{\frac{4}{7}}(3+2r+2r^2+\cdots). \end{aligned}\right. \tag{2}\]

Das Verhalten der \(\mathsf{B}_\alpha\) gegenüber den Substitutionen \(S\) und \(T\) berechnet man mühelos aus den allgemeinen Ansätzen; wir finden:
\[(S)\quad \mathsf{B}_0'=\mathsf{B}_0,\quad \mathsf{B}_1'=\varepsilon\mathsf{B}_1,\quad \mathsf{B}_2'=\varepsilon^2\mathsf{B}_2,\quad \mathsf{B}_4'=\varepsilon^4\mathsf{B}_4. \tag{3}\]
\[(T)\quad \left\{\begin{aligned} i\sqrt{7}\mathsf{B}_0'&=\mathsf{B}_0+2\mathsf{B}_1+2\mathsf{B}_2+2\mathsf{B}_4,\\ i\sqrt{7}\mathsf{B}_1'&=\mathsf{B}_0+(\varepsilon^2+\varepsilon^5)\mathsf{B}_1+(\varepsilon+\varepsilon^6)\mathsf{B}_2+(\varepsilon^4+\varepsilon^3)\mathsf{B}_4,\\ i\sqrt{7}\mathsf{B}_2'&=\mathsf{B}_0+(\varepsilon+\varepsilon^6)\mathsf{B}_1+(\varepsilon^4+\varepsilon^3)\mathsf{B}_2+(\varepsilon^2+\varepsilon^5)\mathsf{B}_4,\\ i\sqrt{7}\mathsf{B}_4'&=\mathsf{B}_0+(\varepsilon^4+\varepsilon^3)\mathsf{B}_1+(\varepsilon^2+\varepsilon^5)\mathsf{B}_2+(\varepsilon+\varepsilon^6)\mathsf{B}_4. \end{aligned}\right. \tag{4}\]
Der Vergleich mit I \Go{de-f-I-724}{p. 724} (4) und (10) ergiebt, \emph{dass die \(\mathsf{B}_\alpha\) mit den \(\mathsf{A}_\alpha\) contragredient sind.} Die bilineare Combination
\NFolio{II}{397}\[\mathsf{B}_0\mathsf{A}_0+\mathsf{B}_1\mathsf{A}_1+\mathsf{B}_2\mathsf{A}_2+\mathsf{B}_4\mathsf{A}_4 \tag{5}\]
unserer beiden Systeme wird also eine ganze Modulform \((-10)^{\text{ter}}\) Dimension \emph{erster} Stufe abgeben, sofern wir die \(\mathsf{A}_\alpha\) im Sinne des vorigen Paragraphen als Formen der Dimension \(-9\) fixieren. \emph{Der Ausdruck \((5)\) wird aber geradezu mit Null identisch sein}, denn er verschwindet bei \(\omega=i\infty\).

Da \(\mathsf{B}_0\) bei \(\omega=i\infty\) von Null verschieden ist, so besitzt die Modulform:
\[c_0\mathsf{B}_0+c_1\mathsf{B}_1+c_2\mathsf{B}_2+c_4\mathsf{B}_4 \tag{6}\]
auf \(F_{168}\) insgesamt \emph{vierzehn mit den \(c\) bewegliche} Nullpunkte. Setzt man demnach die \(\mathsf{B}_\alpha\) zu homogenen Coordinaten des Raumes \(R_3\) von drei Dimensionen\Fn{Gemäss der gerade erkannten Contragredienz zu den \(\mathsf{A}_\alpha\) könnte man die \(\mathsf{B}_\alpha\) auch als Ebenencoordinaten im Raume der \(\mathsf{A}_\alpha\) interpretieren.}, so werden wir als Abbild des Polygons \(F_{168}\) \emph{eine Curve vierzehnter Ordnung \(C_{14}\)} dieses Raumes erhalten, die durch 168 aus (3) und (4) zu erzeugende Collineationen in sich selbst übergeht.

An die \(C_{14}\) des \(R_3\) könnten wir natürlich die Formulierung eines Galois'schen Problems der \(\mathsf{B}_\alpha\) knüpfen und demselben (gerade wie in I beim Problem der \(\mathsf{A}_\alpha\)) insbesondere eine \emph{Resolvente achten Grades} an die Seite stellen. Auf diese letztere mögen wir hier noch ein wenig ausführlicher zurückkommen. Die Form \(\mathsf{B}_0\) wird sich, als von ungerader Dimension, bei den homogenen Substitutionen der zum Transformationspolygon \(F_8\) gehörenden \(\Gamma_8\), allgemein zu reden, nur erst bis auf's Vorzeichen reproducieren; dagegen gehört \(\mathsf{B}_0^2\) der homogenen \(\Gamma_8\) im absoluten Sinne an. Indem wir das Quadrat von \(\mathsf{B}_0\) noch mit dem Factor \(-7\) versehen, werden die acht gleichberechtigten Gestalten dieser Modulform die folgenden sein:
\[\left\{\begin{aligned} y_\infty&=-7\mathsf{B}_0^2,\\ y_\nu&=(\mathsf{B}_0+2\varepsilon^{\nu}\mathsf{B}_1+2\varepsilon^{2\nu}\mathsf{B}_2+2\varepsilon^{4\nu}\mathsf{B}_4)^2. \end{aligned}\right. \tag{7}\]

Da die \(y\) der Dimension \((-2)\) angehören und ganze Modulformen sind, so wird die Gleichung achten Grades, der dieselben genügen, die Gestalt aufweisen:
\[\begin{gathered} y^8+\alpha g_2\cdot y^6+\beta g_3\cdot y^5+\gamma g_2^2\cdot y^4+\delta g_2g_3\cdot y^3+(\varepsilon g_2^3+\zeta\Delta)\cdot y^2\\ +\eta g_2^2g_3\cdot y+\vartheta g_2^4=0. \end{gathered} \tag{8}\]
Im letzten Gliede durften wir sofort particulär \(\vartheta g_2^4\) ansetzen und nicht \((\vartheta g_2^4+\iota g_2\Delta)\), welches die allgemeinste ganze Modulform erster Stufe der Dimension \(-16\) ist; denn wir wissen vom Eingang des Paragraphen her, dass die Nullpunkte des Products der \(y\) im Ausgangsdreieck in der Ecke \(b\) vereint liegen.

\NFolio{II}{398}Die Bestimmung der numerischen Factoren \(\alpha\), \(\beta\) etc. in (8) ist äusserst einfach. Bei \(\omega=i\infty\) wird zufolge (2) und (7):
\[\left\{y+7\left(\frac{2\pi}{\omega_2}\right)^2\right\}\left\{y-\left(\frac{2\pi}{\omega_2}\right)^2\right\}^7=0 \tag{9}\]
der Ausdruck unserer Resolvente. Substituiert man demnach in (8):
\[g_2=\frac{1}{12}\left(\frac{2\pi}{\omega_2}\right)^4,\quad g_3=\frac{1}{216}\left(\frac{2\pi}{\omega_2}\right)^6,\quad \Delta=0,\]
so muss die entspringende Gleichung mit (9) identisch sein; dadurch bestimmen sich mit einem Schlage alle in (8) unbekannten Coefficienten bis auf \(\zeta\). Den Zahlwert von \(\zeta\) aber berechnen wir leicht durch Zuhülfenahme eines weiteren Gliedes der Reihenentwicklungen. \emph{Als fertige Gestalt der Resolvente achten Grades der \(\mathsf{B}_\alpha\) erhalten wir solcherweise:}
\[\begin{gathered} y^8-2^4\cdot 3\cdot 7g_2\cdot y^6+2^7\cdot 3^3\cdot 7g_3\cdot y^5-2^5\cdot 3^3\cdot 5\cdot 7g_2^2\cdot y^4+2^{10}\cdot 3^4\cdot 7g_2g_3\cdot y^3\\ -(2^8\cdot 3^3\cdot 5\cdot 7g_2^3-2^{12}\cdot 7^2\Delta)\cdot y^2+2^{11}\cdot 3^6g_2^2g_3\cdot y-2^8\cdot 3^4\cdot 7g_2^4=0. \end{gathered} \tag{10}\]

Man kann fragen, wie sich die Beziehung zwischen der Resolvente (10) und der in I \Go{de-f-I-749}{p. 749} unter (6) angegebenen Resolvente der \(\mathsf{A}\) gestalten mag. Um dies anzugeben, wollen wir die Modulform \(\mathsf{B}_0\) durch \(\mathsf{A}_0\) und \(g_2\), \(g_3\), \(\Delta\) ausdrücken und halten hierbei zweckmässiger Weise an der Fixierung von \(\mathsf{A}_0\) als einer Form \((+3)^{\text{ter}}\) Dimension fest, da eben diese Voraussetzung der citierten Formel (6) in I \Go{de-f-I-749}{p. 749} zu Grunde liegt. Die Beziehung von \(\mathsf{A}_0\) zum Hauptmodul \(\tau\) der \(\Gamma_8\), wie wir ihn in I \Go{de-f-I-744}{p. 744} fixierten, ist alsdann:
\[\tau=49\Delta\mathsf{A}_0^4. \tag{11}\]
Man bemerke nun, dass \(g_2\mathsf{A}_0:\mathsf{B}_0\) eine zur \(\Gamma_8\) gehörende \emph{Function} ist, deren Null- und Unstetigkeitspunkte leicht angegeben werden können. Es liegt nämlich ein Unstetigkeitspunkt der Ordnung zwei (von \(\mathsf{A}_0\) herrührend) bei \(\omega=0\), wo \(\tau=\infty\) ist; zwei Nullpunkte je von der Ordnung 1 liegen in jenen beiden Punkten \(b\) von \(F_8\), die auf der geschlossenen \(F_8\) von sechs Elementardreiecken umlagert sind. Die beiden zugehörigen Werte \(\tau\) bestimmen sich nach I \Go{de-f-I-745}{p. 745} (3) aus \(\tau^2+5\tau+1=0\). Durch leichte Fortsetzung der Rechnung findet man unter Benutzung von (11) \emph{den Ausdruck von \(\mathsf{B}_0\) durch \(\mathsf{A}_0\), \(g_2\) und} \(\Delta\) in der folgenden Gestalt:
\[\mathsf{B}_0=\frac{2^2\cdot 3g_2\mathsf{A}_0}{7^4\Delta^2\mathsf{A}_0^8+5\cdot 7^2\Delta\mathsf{A}_0^4+1}. \tag{12}\]

Endlich knüpft sich an die Gleichung (10) und die Modulform \(\mathsf{B}_0\) noch die folgende Betrachtung. Aus der am Anfang des Paragraphen gegebenen formentheoretischen Überlegung geht hervor, dass es bis \NFolio{II}{399}auf eine multiplicative Constante nur \emph{eine} ganze Modulform \((-2)^{\text{ter}}\) Dimension auf \(F_8\) giebt, nämlich \(\mathsf{B}_0^2\). Verstehen wir nun unter \(\wp_{\lambda,\mu}\) die 7\textsuperscript{ten} Teilwerte, so gehört auch die Summe \((\wp_{01}+\wp_{02}+\wp_{04})\) im absoluten Sinne zu \(F_8\)\Fn{Die Summe der unterschiedenen Teilwerte \(\wp_{0\mu}\), wie sie im Texte für \(n=7\) vorliegt, ist übrigens bereits vor langer Zeit von \Name{Weierstrass} in der Transformationstheorie gebraucht worden; man sehe namentlich die oben bereits wiederholt genannte Dissertation von Hrn. F. \Name{Müller}, \emph{De transformatione functionum ellipticarum,} Berlin (1867). Es ist dortselbst die in Rede stehende Summe mit \(G_1\) bezeichnet, und es werden für eine Reihe niederer Werte \(n\) die Gleichungen \((n+1)^{\text{ten}}\) Grades, denen \(G_1\) genügt, wirklich angegeben.}. Dass diese Summe nun nicht identisch verschwinden kann, beweisen wir z. B. durch Hinweis auf ihre Potenzentwicklung nach \(r\); dieselbe stellt sich nämlich aus (3) und (5) \Go{de-f-II-12}{p. 12} nach leichter Zwischenrechnung in der Gestalt dar:
\[\left(\frac{\omega_2}{2\pi}\right)^2(\wp_{01}+\wp_{02}+\wp_{04})=7\left(\frac{1}{4}+\sum_{m=1}^{\infty}\Phi_7(m)\cdot r^m\right), \tag{13}\]
\emph{wobei \(\Phi_7(m)\) die Summe aller gegen \(7\) primen Teiler der Zahl \(m\) bedeutet.} Wir schliessen demnach ohne weiteres auf die nachfolgende \emph{zwischen den \(\wp\)-Teilwerten und dem Modul \(\mathsf{B}_0\) bestehende Identität}\Fn{In dem dritten jüngst erschienenen (fragmentarischen) Bande von \Name{Halphen}'s \emph{„Traité des fonctions elliptiques“} ist der Behandlung der 7\textsuperscript{ten} Stufe geradezu die Gleichung achten Grades für die auf der linken Seite von (14) stehende Form zu Grunde gelegt. Nennen wir diese Form (mit Halphen) \(x\), so müsste durch die Substitution \(y=-4x\) die Gleichung (10) des Textes in die Halphen'sche Relation (15) l. c. p. 51 übergehen; die Rechnung bestätigt diese Behauptung.}:
\[\wp_{01}+\wp_{02}+\wp_{04}=\frac{7}{4}\mathsf{B}_0^2. \tag{14}\]

Mögen wir die sich hier bietende Gelegenheit noch einmal zur Ableitung eines \emph{arithmetischen} Resultates benutzen. Man schreibe zu dem Ende die Reihenentwicklung (1) von \(\mathsf{B}_0\) in die Gestalt um:
\[\mathsf{B}_0=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}r^{\xi^2+\xi\eta+2\eta^2}, \tag{15}\]
wo die Paare ganzer Zahlen \(\xi\), \(\eta\) keiner einschränkenden Bedingung zu unterwerfen sind. Statt (15) können wir auch schreiben:
\[\mathsf{B}_0=\frac{2\pi}{\omega_2}\sum_{x,y}r^{\frac{x^2+7y^2}{4}},\quad x\equiv y\Mod{2}, \tag{16}\]
wobei jedoch jetzt die ganzen Zahlen \(x\), \(y\) modulo 2 einander congruent sein sollen. Die Darstellung von \(\mathsf{B}_0^2\) nach ansteigenden Potenzen von \(r\) würde daraufhin die nachfolgende sein:
\NFolio{II}{400}\[\mathsf{B}_0^2=\frac{2\pi}{\omega_2}\sum_{m=0}^{\infty}\chi(m)r^m;\text{\Sic{k252}} \tag{17}\]
\emph{und hier bedeutet \(\chi(m)\) die Anzahl unterschiedener solcher Darstellungen von \(4m\) in der Gestalt:}
\[4m=x_1^2+x_2^2+7y_1^2+7y_2^2 \tag{18}\]
\emph{durch ganze positive oder negative Zahlen \(x\), \(y\), bei denen \(x_1\equiv y_1\) und also auch \(x_2\equiv y_2\) mod. \(2\) erfüllt ist}\Fn{Dieser mod. 2 hinzukommenden Bedingung werden wir bei \emph{jedem} der Gleichung (18) genügenden Quadrupel ganzer Zahlen \(x\), \(y\) nötigenfalls dadurch genügen können, dass wir \(x_1\) und \(x_2\) vertauschen.}. Der Satz aber, der sich aus der Identität (14) hier ergiebt, ist offenbar der, \emph{dass die so gemeinte Anzahl \((18)\) der Darstellungen \(\chi(m)\) immer viermal so gross ist, als die Summe der gegen \(7\) primen Divisoren der Zahl \(m\).} Man wird diese Regel leicht an Einzelbeispielen bestätigt finden.

\ShortRule
Es ist uns im jetzt beendeten Kapitel gelungen, für die gesamten in Bd. I studierten Modulfunctionen und Modulformen analytische Darstellungen zu gewinnen. Dabei erwiesen sich in den Fällen \(n=3,\penalty300 4,\penalty300 5,\penalty300 7\) gerade jene Grössen als besonders brauchbar, die wir im voraufgehenden Kapitel ganz allgemein für beliebige Stufenzahlen definiert haben. Indem sich also diese Grössen im Bereiche der niedersten Stufen als zweckmässig bewährt haben, werden wir mit ihnen auch weiterhin die Aufgaben des functionentheoretischen Grundproblems zu lösen versuchen.

\clearpage
\UnitStart{2-5-5}{3}{V, 5. Die Modulsysteme elfter Stufe und die zugehörigen Resolventen elften und zwölften Grades}{4}
\NFolio{II}{401}\ChapNo{Fünftes Kapitel.}\ChapTitle{Die Modulsysteme elfter Stufe und die zugehörigen Resolventen elften und zwölften Grades.}
An die eben beendete Betrachtung würde sich der Reihenfolge nach die entsprechende Behandlung der achten und neunten Stufe schliessen; wir gehen auf die letzteren indessen nicht besonders ein, da die Verhältnisse bei diesen Stufen zufolge der Entwicklungen in I leicht von den Stufen \(n=2,3,4\) aus beherrscht werden können, und weil andrerseits bereits bei Gelegenheit der \(\sigma\)-Teilwerte (cf. \Go{de-f-II-30}{p. 30}) die wichtigsten Moduln für \(n=8\) und 9 ihre analytische Darstellung fanden. Auch die zehnte Stufe lassen wir ausser Betracht; dieselbe lässt nämlich eine ganz ähnliche Behandlung zu, wie wir sie der Stufe \(n=6\) zur Hälfte in I, zur Hälfte in \Go{de-2-5-4-s10}{§ 10} des vorigen Kapitels angedeihen liessen. Die Stelle der Tetraederirrationalität bei \(n=6\) vertritt dann natürlich für \(n=10\) die Irrationalität des Ikosaeders\Fn{Vgl. übrigens, was die analytischen Darstellungen der Modulfunctionen zehnter Stufe angeht, das 7\textsuperscript{te} Kapitel in der bereits \Go{de-f-II-159}{p. 159} genannten Dissertation des \Sp{Herausgebers}.}.

Dagegen können wir bei \(n=11\) infolge der „Einfachheit“ der Gruppe \(G_{660}\) nicht wieder an voraufgegangene Entwicklungen niederer Stufen anknüpfen. Hier müssen wir vielmehr aufs neue einsetzen und wollen nunmehr auf Grundlage der Modulsysteme des dritten Kapitels eine ausführliche Theorie der elften Stufe entwickeln. Im Grossen und Ganzen wird sich dieselbe an die Theorie der 7\textsuperscript{ten} Stufe anschliessen, insofern ja die Gruppen \(G_{168}\) und \(G_{660}\) ganz ähnliche Structuren darbieten. Aber wir werden nicht \emph{ein} System der \(z_\alpha\) zu discutieren haben, wie bei \(n=7\), sondern deren \emph{drei}; und der fundamentalste Unterschied gegen \(n=7\) wird der sein, dass bei \(n=11\) die Gruppen \(\Gamma_{12}\), welche von den halbmetacyclischen \(G_{55}\) herrühren, nicht mehr zum Geschlechte Null gehören, sondern \(p=1\) haben.

Was die früheren Arbeiten betrifft, auf welche unsere Darstellung zurückgeht, so sind hier wieder die Abhandlungen von \Name{Klein} über \NFolio{II}{402}die elfte Stufe voranzustellen\Fn{Vgl. namentlich Math. Ann. Bd. 15 \emph{„Über die Transformation elfter Ordnung der elliptischen Functionen“} (1879); für die formentheoretische Resolvente 12\textsuperscript{ten} Grades kommt ausserdem der bereits \Go{de-f-II-81}{p. 81} erwähnte Brief von \Name{Klein} an Brioschi, \emph{„Über Multiplicatorgleichungen“}, in Betracht.}, ausserdem aber ist für die Resolvente zwölften Grades die in Bd. 32 der Math. Ann. veröffentlichte Arbeit von \Name{Kiepert} über die Transformationstheorie zu nennen\Fn{\emph{Über die Transformation der elliptischen Functionen bei zusammengesetztem Transformationsgrade} (1887).}. Hr. \Name{Kiepert} hat daselbst mit Hülfe transformierter Moduln die Resolvente zwölften Grades zum ersten Male in functionentheoretischer Gestalt vollständig entwickelt. Die Resultate der Herren Klein und Kiepert werden nun hier durch den \Sp{Herausgeber} in einer nicht unwesentlich durchgebildeten Gestalt gegeben. Es war erstlich der grössere Reichtum der von Kap. 3 zur Verfügung stehenden analytischen Hülfsmittel, der die Theorie der \(z_\alpha\)-Systeme ausgiebiger gestaltete: an Stelle des einen von der Function \(\vartheta_1\) gelieferten Systemes \(z_\alpha\) treten, wie schon erwähnt, \emph{drei} \(z_\alpha\)-Systeme, wobei die gegenseitigen Beziehungen zwischen denselben insbesondere die geometrischen Sätze über die zugehörigen Curven schärfer hervortreten lassen. --- Indessen ist zu betonen, dass die Aufstellung der Resolvente 11\textsuperscript{ten} Grades, welche den wichtigsten Zielpunkt der citierten Untersuchungen von Klein ausmachte, durch das von den \(\vartheta_1\) gelieferte System der \(z_\alpha\) in erschöpfender und einfachster Weise gelingt. Übrigens erwähnten wir schon in I \Go{de-f-I-761}{p. 761}, dass Hr. Klein sich das eben erwähnte, zu \(n=11\) gehörende System der \(z_\alpha\) durch ein directes functionentheoretisch-geometrisches Schlussverfahren herstellte, worauf erst später die einfache analytische Ausdrucksform dieser \(z_\alpha\) durch \(\vartheta_1\) hervortrat. --- Des ferneren ist es die consequente \emph{formentheoretische Schlussweise}, die im Verlaufe des Kapitels überall vom \Sp{Herausgeber} zur Verwendung gebracht wurde. Was hierdurch zu gewinnen ist, hat sich in hervorragender Weise bei Ableitung der functionentheoretischen Gestalt der Resolvente zwölften Grades gezeigt. Während nämlich ohne die Zuhülfenahme formentheoretischer Überlegung die endgültige Gestalt jener Resolvente nur unter einem sehr bedeutenden Aufwande numerischer Rechnungen festgestellt werden kann, schränkt man solche Rechnungen bei zweckmässig geleiteten formentheoretischen Schlüssen auf ein sehr geringes Maass ein.~---

\SecHead{\SecMark{2-5-5-s1}{§ 1. Einführung der drei Modulsysteme zα von (-2)ter Dimension}}{§ 1.}{Einführung der drei Modulsysteme \(z_\alpha\) von \((-2)^{\text{ter}}\) Dimension.}
Da 11 mod. 4 mit 3 congruent ist, so kommen für die Modulsysteme \((-2)^{\text{ter}}\) Dimension, mit denen wir hier beginnen, sowohl die \NFolio{II}{403}Ansätze (3) \Go{de-f-II-355}{p. 355} wie auch (2) \Go{de-f-II-357}{p. 357} zur Geltung. Jene liefern Systeme zu je fünf Moduln \(z_\alpha\), welche direct zur elften Stufe gehören; die vom anderen Ansatze gelieferten \(z_\alpha\) sind erst durch den Factor \(\sqrt{\Delta}\) zu Moduln elfter Stufe zu normieren. Wollen wir uns nun gleich durch eine schon oft benutzte Überlegung die Gesamtheit der hier möglichen \(z_\alpha\)-Systeme \((-2)^{\text{ter}}\) Dimension veranschaulichen.

Sollen die \(z_\alpha\) absolut zur elften Stufe gehören, so schreiten ihre Entwicklungen nach ganzen Potenzen von \(r^{\frac{1}{11}}\) fort; und es sei \(r^{\frac{\sigma}{11}}\) die niederste hierbei eintretende Potenz. Alsdann hat das einzelne \(z_\alpha\) in den 60 Punkten \(c\) von \(F_{660}\) je \(\sigma\) Nullpunkte, so dass zufolge der Dimension der \(z_\alpha\) noch \((110-60\sigma)\) freie Nullpunkte bleiben. Man sieht hier sofort: \emph{Es ist notwendig \(\sigma=1\), so dass es nur \Sp{ein} System dieser Art geben kann, welches alsdann noch \Sp{fünfzig} bewegliche Nullpunkte auf \(F_{660}\) aufweist.} Wir wollen die Moduln dieses Systems zum Unterschiede von zwei anderen sogleich zur Sprache kommenden Systemen durch \(z_\alpha^{(3)}\) bezeichnen; \emph{dieselben werden uns thatsächlich geliefert, wenn wir die Ansätze \((3)\) p. \(355\) für die quadratische Form \((1,11,33)\) specialisieren.} Wir geben hier einige Anfangsglieder der Potenzentwicklungen an, wobei wir als untere Indices \(\alpha\) der \(z_\alpha^{(3)}\), gerade wie bei \(n=7\), die fünf quadratischen Reste von 11 gebrauchen:
\[\left\{\begin{aligned} z_1&=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{11}}(1+2r-9r^2+\cdots),\\ z_3&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{9}{11}}(2-6r+5r^2+\cdots),\\ z_9&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{11}}(2-3r+*+\cdots),\\ z_5&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{3}{11}}(1+*-4r^2+\cdots),\\ z_4&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{5}{11}}(3-4r-5r^2+\cdots). \end{aligned}\right. \tag{1}\]

Die Moduln \(z_\alpha\) eines zur elften Stufe nur erst adjungierten Systems werden Potenzentwicklungen nach \(r^{\frac{1}{22}}\) zulassen, und indem wir jetzt wieder \(r^{\frac{\sigma}{22}}\) die niederste wirklich auftretende Potenz nennen, wird \(\sigma\) eine ungerade Zahl \(\geqq 1\) sein. Hier liegen dann insgesamt \(30\sigma\) Nullpunkte in den Punkten \(c\) von \(F_{660}\) fest, so dass deren noch \((110-30\sigma)\) frei bleiben. Die einzigen zulässigen Werte sind hiernach \(\sigma=1\) und \(\sigma=3\). In gewohnter Überlegung ziehen wir hieraus den Schluss, \emph{dass es nur ein System mit \(\sigma=3\) geben kann;} wir nennen es \(z_\alpha^{(1)}\) und merken gleich an, \emph{dass eine lineare Verbindung dieser \(z_\alpha^{(1)}\) noch \Sp{zwanzig}} \NFolio{II}{404}\emph{bewegliche Nullpunkte auf \(F_{660}\) aufweisen wird.} Dem gegenüber mag es unendlich viele \(z_\alpha\)-Systeme mit \(\sigma=1\) geben; aber dieselben müssen doch, was man leicht erkennt, in dem einfachen Zusammenhange stehen, \emph{dass sie alle aus einem unter ihnen und dem System der \(z_\alpha^{(1)}\) linear combiniert werden können.} In diesem Sinne werden wir behaupten, \emph{dass es nur \Sp{ein} wesentlich neues System der \(z_\alpha\) mit \(\sigma=1\) geben kann, welchem übrigens \(80\) freie Nullpunkte auf \(F_{660}\) eigen sein werden;} das hiermit gemeinte System nennen wir \(z_\alpha^{(2)}\) und werden jetzt \(z_\alpha^{(1)}\) und \(z_\alpha^{(2)}\) thatsächlich herstellen.

Indem wir die Reihen (2) \Go{de-f-II-357}{p. 357} für die quadratische Form \((2,22,66)\) bilden, kommen wir zum System der \(z_\alpha^{(1)}\); wir berechnen für diese Moduln \(z_\alpha^{(1)}\) folgende Anfangsglieder:
\[\left\{\begin{aligned} z_1&=-2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{23}{22}}(1-4r+3r^2+5r^3-5r^4+\cdots),\\ z_3&=-2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{9}{22}}(1-3r+*+4r^3+3r^4+\cdots),\\ z_9&=-2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{15}{22}}(1-3r-r^2+8r^3+*+\cdots),\\ z_5&=-2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{3}{22}}(1-3r+*+5r^3+*+\cdots),\\ z_4&=+2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{5}{22}}(1-3r+*+5r^3-r^4+\cdots). \end{aligned}\right. \tag{2}\]
Nach den bezüglichen Bemerkungen von \Go{de-f-II-353}{p. 353} haben wir hier mit dem durch \(\vartheta_1\) darstellbaren \(z_\alpha\)-System zu thun. Der Vollständigkeit halber mögen wir die betreffenden Ausdrücke hier herstellen, wobei wir jedoch den unteren Index \(\alpha\) ausnahmsweise die Zahlenreihe \(1,\penalty300 2,\penalty300 \ldots,\penalty300 5\) durchlaufen lassen; es ist alsdann:
\[z_\alpha=(-1)^{\alpha+1}\cdot 2i\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot r^{\frac{\alpha^2}{22}}\vartheta_1(\alpha\omega\pi,r^{11}). \tag{3}\]

Um jetzt letzten Endes noch das in Aussicht genommene System \(z_\alpha^{(2)}\) zu bilden, erinnern wir uns, dass wir für \(n=8h+3\) bei den auf die Fälle ungerader \(p\) bezüglichen Untersuchungen des Kapitels 3 (cf. \Go{de-f-II-347}{p. 347}) jeder einzelnen in Betracht kommenden Classe quadratischer Formen \emph{drei} unterschiedene Individuen zu entnehmen hatten. Andrerseits konnten wir auch bei einer einzelnen Form bleiben, mussten dann aber immer noch jene beiden besonderen Arten von Reihen bilden, welche durch die Formeln (5) und (6) \Go{de-f-II-347}{p. 347} gegeben sind. In dieser letzteren Weise verfahren wir jetzt, bilden uns also die in (2) \Go{de-f-II-357}{p. 357} allgemein definierten Reihen wieder für die eben bereits benutzte quadratische Form \((2,22,66)\), nun jedoch unter Obacht auf die Summationsbedingungen:
\NFolio{II}{405}\[\xi\equiv-\alpha\Mod{11},\quad \xi+\eta\equiv 1\Mod{2}. \tag{4}\]
Dann treffen wir, was wir hier natürlich nicht ins einzelne durchrechnen, gerade auf ein Modulsystem, wie wir es oben \(z_\alpha^{(2)}\) nannten; merken wir uns vor allem für dasselbe noch die Anfangsterme an:
\[\left\{\begin{aligned} z_1&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{22}}(1+10r+\cdots),\\ z_3&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{9}{22}}(11-14r+\cdots),\\ z_9&=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{15}{22}}(2+20r+\cdots),\\ z_5&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{3}{22}}(6-11r+\cdots),\\ z_4&=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{5}{22}}(4-26r+\cdots). \end{aligned}\right. \tag{5}\]

Endlich leiten wir auch gleich das Verhalten unserer drei Modulsysteme bei Ausübung von \(S\) und \(T\) ab, wie es sich aus den früheren Regeln unmittelbar ergiebt. Mögen wir für die beiden ersten Systeme \(z^{(1)}\), \(z^{(2)}\), nachdem wir sie normiert haben, die Bezeichnung brauchen:
\[\zeta_\alpha=z_\alpha\sqrt{\Delta}, \tag{6}\]
\emph{so sind jedenfalls die beiden Systeme der \(\zeta_\alpha\) von der Dimension \(-8\) mit einander cogredient.} Da nämlich für sie beide die in Kap. 3 mit \(p\) bezeichnete Zahl einfach gleich 1 ist, so schreiben wir aus (1) und (2) \Go{de-f-II-313}{p. 313} ab:
\[\left\{\begin{array}{ll} (S) & \zeta_1'=\varepsilon^6\zeta_1,\quad \zeta_3'=\varepsilon^{10}\zeta_3,\quad \zeta_9'=\varepsilon^2\zeta_9,\quad \zeta_5'=\varepsilon^7\zeta_5,\quad \zeta_4'=\varepsilon^8\zeta_4, \\ (T) & \begin{aligned} i\sqrt{11}\zeta_\alpha'=(\varepsilon^{\alpha}-\varepsilon^{-\alpha})\zeta_1&+(\varepsilon^{3\alpha}-\varepsilon^{-3\alpha})\zeta_3+(\varepsilon^{9\alpha}-\varepsilon^{-9\alpha})\zeta_9\\ &+(\varepsilon^{5\alpha}-\varepsilon^{-5\alpha})\zeta_5+(\varepsilon^{4\alpha}-\varepsilon^{-4\alpha})\zeta_4, \end{aligned} \\ (U) & \zeta_1'=\zeta_3,\quad \zeta_3'=\zeta_9,\quad \zeta_9'=\zeta_5,\quad \zeta_5'=\zeta_4,\quad \zeta_4'=\zeta_1. \end{array}\right. \tag{7}\]
Wir haben hierbei als dritte Substitution \(U\) gleich eine solche hinzugesetzt, die mod. 11 mit \(\begin{pmatrix} 3, & 0 \\ 0, & 4 \end{pmatrix}\) congruent ist; dieselbe wird bei späteren Rechnungen vielfach zur Benutzung kommen. Das System der \(z_\alpha^{(3)}\) steht für sich; für dieses nämlich ist die Zahl \(p=2\), und 2 ist quadratischer Nichtrest von 11. Um die \(z_\alpha^{(3)}\)-Substitutionen zu erhalten, haben wir demzufolge in (7) \(\varepsilon\) durch \(\varepsilon^2\) zu ersetzen; wir finden so für \(S\) und \(T\):
\[\left\{\begin{array}{ll} (S) & z_1'=\varepsilon z_1,\quad z_3'=\varepsilon^9z_3,\quad z_9'=\varepsilon^4z_9,\quad z_5'=\varepsilon^3z_5,\quad z_4'=\varepsilon^5z_4, \\ (T) & \begin{aligned} -i\sqrt{11}z_\alpha'=(\varepsilon^{2\alpha}-\varepsilon^{-2\alpha})z_1&+(\varepsilon^{6\alpha}-\varepsilon^{-6\alpha})z_3+(\varepsilon^{7\alpha}-\varepsilon^{-7\alpha})z_9\\ &+(\varepsilon^{10\alpha}-\varepsilon^{-10\alpha})z_5+(\varepsilon^{8\alpha}-\varepsilon^{-8\alpha})z_4. \end{aligned} \end{array}\right. \tag{8}\] \NFolio{II}{406}Hier ergiebt der Vergleich mit (7), \emph{dass unser drittes Modulsystem in der Reihenfolge \(z_4\), \(z_1\), \(z_3\), \(z_9\), \(z_5\) mit den \(\zeta_\alpha\) in ihrer ursprünglichen Anordnung contragredient ist.} Die bilineare Verbindung:
\[z_1\zeta_3+z_3\zeta_9+z_9\zeta_5+z_5\zeta_4+z_4\zeta_1,\]
wobei die \(\zeta_\alpha\) eines der beiden Systeme vorstellen, die \(z_\alpha\) aber das dritte System \(z_\alpha^{(3)}\), wird demgemäss eine ganze Modulform \emph{erster} Stufe abgeben; dieselbe muss aber identisch Null sein, da sie bei \(\omega=i\infty\) verschwindet und zur Dimension \(-10\) gehört. \emph{Es ist also jedes der beiden Systeme der \(\zeta_\alpha\) an das System der \(z_\alpha=z_\alpha^{(3)}\) durch die Identität gebunden:}
\[z_1\zeta_3+z_3\zeta_9+z_9\zeta_5+z_5\zeta_4+z_4\zeta_1=0. \tag{9}\]
Wollten wir übrigens in (9) die Reihenentwicklungen (1) und (2) bez. (5) eintragen, demnächst aber wieder nach ansteigenden Potenzen von \(r\) anordnen, so müssten alle Coefficienten der so entspringenden Reihe identisch Null sein. Indem wir diese Rechnung thatsächlich durchführen, erhalten wir Bestätigungen für die Richtigkeit der in (1), (2) und (5) angegebenen Entwicklungscoefficienten.

\SecHead{\SecMark{2-5-5-s2}{§ 2. Von der Aufstellung der algebraischen Relationen zwischen den zα. Specialbetrachtung der zα⁽¹⁾}}{§ 2.}{Von der Aufstellung der algebraischen Relationen zwischen den \(z_\alpha\). Specialbetrachtung der \(z_\alpha^{(1)}\).}
Die Frage nach den algebraischen Relationen, welche für die Moduln eines einzelnen Systems gelten, ist bei \(n=11\), wie auch sonst stets, einer systematischen Auflösung fähig. Man wird bei der Problemstellung vorab die Dimension \(\nu\) angeben, welche die gewünschten, in den \(z_\alpha\) selbstverständlich homogenen Relationen aufweisen sollen. \emph{Man wird dann in erschöpfender Weise gleich nach den gesamten linear-unabhängigen Relationen \(\nu^{\text{ten}}\) Grades zwischen den \(z_\alpha\) fragen, die wir alsdann späterhin geometrisch als ebenso viele linear-unabhängige Flächen deuten mögen, auf deren jeder die zugehörige Curve der \(z_\alpha\) ganz gelegen sein würde.} Die linke Seite einer solchen Relation \(f(z_\alpha)=0\) kann man aber immer derart gebildet annehmen, dass sich dieselbe bei der Operation \(S\) bis auf eine bestimmte Einheitswurzel reproduciert. Würde nämlich \(f(z_\alpha)\) in mehrere Bestandteile zerfallen, die bei \(S\) verschiedene 11\textsuperscript{te} Einheitswurzeln annehmen, so hätte man offenbar jeden dieser Bestandteile für sich gleich Null zu setzen. Bei dieser Sachlage schlagen wir zur Auflösung unserer Frage den nachfolgenden Weg ein:

Wir bilden uns erstlich alle \(\nu\)-gliedrigen Producte der \(z_\alpha\) und ordnen sie in \emph{elf Classen} an, je nach der 11\textsuperscript{ten} Einheitswurzel, die sie bei Ausübung von \(S\) als Factor annehmen. Die Classe vom Factor \NFolio{II}{407}\(\varepsilon^0=1\) steht für sich; die übrigen zehn Classen zerfallen in zwei Abteilungen zu je fünf, wobei die Classen der einzelnen Abteilung durch die Operation \(U\) in einander übergeführt werden. Man bilde jetzt aus den \(z_\alpha\)-Producten der einzelnen Classe eine lineare homogene Function mit numerischen Coefficienten. Diese Function, die wir gleich wieder \(f(z_\alpha)\) nennen mögen, stellt eine der 11\textsuperscript{ten} Stufe, allgemein zu reden, adjungierte ganze Modulform \((-2\nu)^{\text{ter}}\) Dimension vor und besitzt als solche auf dem Hauptpolygon \(F_{660}\) die Wertigkeit \(110\nu\). Von den \(110\nu\) Nullpunkten liegt aber eine grössere Reihe in den Punkten \(c\) des Polygons und zwar unabhängig davon, wie wir die Coefficienten in \(f(z_\alpha)\) gewählt haben mögen. Man wird hierbei zweckmässig diejenigen fünf Punkte \(c\) für sich betrachten, welche von den Polygonspitzen \(\omega=i\infty\), \(U(i\infty)\), \(U^2(i\infty)\), \(\ldots\) herrühren, und von ihnen die 55 übrigen Punkte \(c\) sondern. In den letzteren Punkten zeigt \(f(z_\alpha)\) ein gleichmässiges Verhalten; so z. B. wird \(f(z_\alpha^{(1)})\) in jedem der in Rede stehenden 55 Punkte im Grade \(\frac{3\nu}{2}\) verschwinden, so dass nur noch \(\frac{55\nu}{2}\) Nullpunkte übrig bleiben. In jenen fünf vorausgenommenen Punkten \(c\) wird aber im allgemeinen noch ein höheres Verschwinden von \(f(z_\alpha)\) eintreten, wie man solches im Einzelfalle immer leicht von den Formelgruppen (1) bez. (2), (5) \Go{de-2-5-5-s1}{§ 1} aus überblicken kann.

Die bisherige Überlegung galt, wie schon bemerkt, für jede beliebige Wahl der Coefficienten von \(f(z_\alpha)\). Nun mag man versuchen, diese Coefficienten derart zu particularisieren, dass möglichst viele von den rückständigen Nullpunkten in die genannten fünf besonderen Stellen \(c\) des Polygons zu liegen kommen. Dies ist durch eine solche Wahl jener Coefficienten anzustreben, dass in den Potenzentwicklungen von \(f(z_\alpha)\), \(f(z_{3\alpha})\), \(f(z_{9\alpha})\), \(\ldots\) nach \(r\) die Anfangsglieder möglichst zahlreich zum Ausfall gebracht werden. \emph{Gelingt eine solche Wahl der Coefficienten, dass die Gesamtanzahl der Nullpunkte von \(f(z_\alpha)\) in den Stellen \(c\) den Betrag \(110\nu\) übersteigt, so wird dieses \(f(z_\alpha)\) auf dem Polygon offenbar mit Null identisch sein müssen;} dabei wird \(f(z_\alpha)=0\) gleich \(\varkappa\) linear-unabhängige Relationen in sich vereinen, wenn bei der gedachten Rechnung \(\varkappa\) Coefficienten von \(f(z_\alpha)\) unbestimmt bleiben. --- Dass wir auf diesem Wege aber auch zu den gesamten Relationen \(\nu^{\text{ten}}\) Grades geführt werden müssen, wird man leicht überblicken.

Jetzt bemerken wir weiter: Die Wertigkeit von \(f(z_\alpha)\) wächst proportional mit der Zahl \(\nu\), die Zahl der \(z_\alpha\)-Producte der einzelnen Classe, d. i. die Anzahl der in \(f(z_\alpha)\) zur Verfügung stehenden Coefficienten wächst aber sehr viel schneller. Man wird also annehmen dürfen, dass Relationen \(f(z_\alpha)=0\) stets angegeben werden können, sobald \NFolio{II}{408}\(\nu\) eine gewisse Grenze übersteigt, und es entspringt hier insbesondere die Frage, \emph{welches der niederste Wert von \(\nu\) ist, für den es Relationen \(f(z_\alpha)=0\) giebt.} Haben wir dann einmal Relationen \(\nu^{\text{ten}}\) Grades \(f(z_\alpha)=0\), \(f'(z_\alpha)=0\), \(\ldots\) gewonnen, so wird man Gleichungen der Grade \((\nu+1)\) etc. zwischen den \(z_\alpha\) ja auch schon dadurch ableiten können, dass man z. B. Verbindungen
\[z_\beta f(z_\alpha)+z_\gamma f'(z_\alpha)+\cdots=0\]
und ähnliche höheren Grades herstellt\Fn{Dass es übrigens immer eine \emph{endliche} Zahl von unabhängigen Relationen \(f(z_\alpha)=0\), \(f'(z_\alpha)=0\), \(\ldots\) (unterschiedener Dimensionen \(\nu\)) giebt, vermöge deren \emph{alle} übrigen Relationen nach Art des Textes mit Hülfe rationaler ganzer Verbindungen \(g\), \(g'\), \(\ldots\) in der Gestalt \[g(z_\alpha)f(z_\alpha)+g'(z_\alpha)f'(z_\alpha)+\cdots=0\] darstellbar sind, hat Hr. \Name{Hilbert} bewiesen; man sehe dessen bez. Abhandlung in den Mathem. Annalen Bd. 36 (1889).}.

Diese allgemein gültige Überlegung erläutern wir jetzt am Modulsystem \(z_\alpha^{(1)}\). Da diese fünf Grössen linear-unabhängig sind, so sei erstlich \(\nu=2\). Die 15 \emph{quadratischen} Verbindungen der \(z_\alpha\) verteilen sich aber in der Art auf zehn Classen, dass die Classen der einen Abteilung immer zwei \(z_\alpha\)-Producte enthalten, nämlich \(z_\alpha^2\) und \(z_{3\alpha}z_{9\alpha}\), während die Classen der anderen Abteilung nur je \emph{ein} Product aufweisen. Giebt es also überhaupt quadratische Identitäten zwischen den Moduln \(z_\alpha\), so werden dies die fünf mit einander gleichberechtigten sein:
\[az_\alpha^2+bz_{3\alpha}z_{9\alpha}=0.\FnM \tag{1}\]\FnT{Wir schreiben hier statt \(\zeta_\alpha\) überall kurz \(z_\alpha\), damit man die Reihenentwicklungen (2) § 1 unmittelbar einsetzen kann.}
Nimmt man aber hier \(\alpha=1\), so ergiebt sich aus den Reihen (2) \Go{de-2-5-5-s1}{§ 1}, dass die beiden Glieder von (1) bei \(\omega=i\infty\) in verschiedenen Graden verschwinden; die Gleichung (1) kann demnach bei nicht-verschwindenden \(a\), \(b\) nicht identisch bestehen, und also folgt: \emph{Zwischen den fünf Moduln \(z_\alpha^{(1)}\) giebt es keine algebraische Relationen zweiten Grades.}

Die 35 \emph{cubischen} Verbindungen der \(z_\alpha\) liefern erstlich die fünf Producte \(z_\alpha^2z_{3\alpha}\) für die Classe vom Factor \(\varepsilon^0=1\), und wir haben also die Existenz von Relationen der Gestalt:
\[c_1z_1^2z_3+c_3z_3^2z_9+c_9z_9^2z_5+c_5z_5^2z_4+c_4z_4^2z_1=0 \tag{2}\]
zu discutieren. Bei \(\omega=i\infty\) verschwindet aber das vierte Glied von (2) in geringerem Grade als alle übrigen Glieder, so dass in der Identität (2) notwendig \(c_5=0\) ist. Man wende nun auf (2) die Substitution \(U\) an und findet durch die nämliche Überlegung \(c_9=0\) u. s. w. Es \NFolio{II}{409}giebt also keine Relation (2) mit nicht-verschwindenden \(c_\alpha\). Die übrigen 30 cubischen Verbindungen der \(z_\alpha\) verteilen sich zu je drei auf die zehn Classen der beiden Abteilungen, und wir finden von ihnen aus, dass etwa noch bestehende cubische Identitäten eine der Gestalten:
\[\begin{gathered} a_1z_\alpha^3+b_1z_{4\alpha}^2z_{9\alpha}+c_1z_\alpha z_{3\alpha}z_{9\alpha}=0,\\ a_2z_\alpha z_{3\alpha}^2+b_2z_{3\alpha}z_{4\alpha}^2+c_2z_\alpha z_{5\alpha}z_{9\alpha}=0 \end{gathered}\]
aufweisen müssten. Aber es zeigt sich wieder leicht durch Untersuchung bei \(\omega=i\infty\), dass keine dieser Gleichungen mit nicht-verschwindenden \(a\), \(b\), \(c\) identisch erfüllt sein kann. Also der Satz: \emph{Es giebt für die \(z_\alpha^{(1)}\) auch keine algebraische Relationen dritten Grades.}

\emph{Biquadratische} Relationen zwischen den \(z_\alpha\) existieren nun aber wirklich; wir brauchen dieselben gar nicht in der bisherigen systematischen Weise abzuleiten, sondern können sie aus der Gleichung (9) \Go{de-f-II-314}{p. 314} abschreiben, welche wir seinerzeit ganz allgemein für die durch die \(\vartheta_1\)-Function darstellbaren \(z_\alpha\) bewiesen haben. Wir setzen in der cit. Relation die vier Zahlen \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) erstlich der Reihe nach mit 0, \(\alpha\), \(2\alpha\), \(3\alpha\) identisch, indem wir unter \(\alpha\), wie immer, einen beliebigen quadratischen Rest von 11 verstehen. \emph{Man erhält so ein erstes System von fünf gleichberechtigten biquadratischen Identitäten der \(z_\alpha\):}
\[z_\alpha^3z_{5\alpha}+z_{9\alpha}^3z_{4\alpha}+z_{3\alpha}^3z_\alpha=0. \tag{3}\]
Man setze zweitens die \(\alpha_i\) der Formel (9) \Go{de-f-II-314}{p. 314} mit 0, 1, 2, 4 der Reihe nach identisch, \emph{und erhält ein zweites System von fünf gleichberechtigten biquadratischen Relationen:}
\[z_\alpha^2z_{5\alpha}z_{9\alpha}+z_\alpha z_{3\alpha}z_{4\alpha}^2-z_{3\alpha}z_{5\alpha}z_{9\alpha}^2=0. \tag{4}\]
Ferner knüpfen wir an die Relationen (4) die folgende Rechnung. Die linke Seite von (4) nennen wir \(h(z_\alpha)\) und bemerken, dass \(h(z_\alpha)\) zur Classe vom Factor \(\varepsilon^{10\alpha^2}\) gehört. Man definiere nun \(f(z_\alpha)\) durch:
\[z_{3\alpha}h(z_\alpha)+z_{9\alpha}h(z_{9\alpha})=z_\alpha f(z_\alpha). \tag{5}\]
Da zufolge leichter Rechnung die linke Seite von (5) den Factor \(z_\alpha\) besitzt, so wird \(f(z_\alpha)\) wieder eine ganze homogene Function vierten Grades der \(z_\alpha\) vorstellen, und zwar nimmt dieselbe bei Ausübung der Substitution \(S\) den Factor \(\varepsilon^{3\alpha^2}\) an. Da aber die linke Seite von (5) identisch verschwindet, so gilt dasselbe von \(f(z_\alpha)\), \emph{so dass wir die ferneren fünf gleichberechtigten biquadratischen Relationen erhalten:}
\[z_{3\alpha}^2z_{4\alpha}^2+z_{4\alpha}z_{9\alpha}^3-z_{4\alpha}^2z_{5\alpha}z_{9\alpha}+z_\alpha z_{3\alpha}z_{5\alpha}z_{9\alpha}=0. \tag{6}\]

Die fünfzehn Relationen (3), (4), (6) verteilen sich so auf die zehn Classen, dass immer nur die einzelne Relation (3) mit der zu dem gleichen \(\alpha\) gehörenden Relation (6) einer und derselben Classe angehört. Diese \NFolio{II}{410}zwei Relationen sind aber sicher von einander linear-unabhängig, und da linear-abhängige Relationen offenbar derselben Classe angehören müssen, so folgt als Resultat: \emph{Die fünfzehn Gleichungen \((3)\), \((4)\), \((6)\) stellen ein System linear-unabhängiger Relationen vierten Grades dar, die zwischen den Moduln \(z_\alpha\) des ersten Systems bestehen}\Fn{Die fünfzehn biquadratischen Relationen zwischen den Moduln des ersten Systems der \(z_\alpha\) wurden von Hrn. \Name{Klein} in Bd. 15 l. c. durch directe Betrachtungen zur Ableitung gebracht.}.

Fernere Relationen für die \(z_\alpha^{(1)}\) betrachten wir nicht mehr besonders.

\SecHead{\SecMark{2-5-5-s3}{§ 3. Die zur G₆₆₀ gehörenden invarianten Verbindungen der zα und deren Beziehung zu den Modulformen erster Stufe g₂, g₃, Δ}}{§ 3.}{Die zur \(G_{660}\) gehörenden invarianten Verbindungen der \(z_\alpha\) und deren Beziehung zu den Modulformen erster Stufe \(g_2\), \(g_3\), \(\Delta\).}
In der Theorie der 7\textsuperscript{ten} Stufe (I \Go{de-f-I-733}{p. 733}) wurden mehrere ganze homogene Functionen der damaligen \(z_\alpha\) gebildet, welche die Eigenschaft hatten, bei den 168 Substitutionen jener \(z_\alpha\) nicht nur dem Werte, sondern auch der \emph{Gestalt} nach unverändert in sich überzugehen. Es ist die Frage, ob wir auch bei der 11\textsuperscript{ten} Stufe aus den 5 „Variabelen“ \(z_\alpha\) oder \(\zeta_\alpha\) analoge Verbindungen herstellen können, die wir als \emph{Invarianten der Gruppe \(G_{660}\)} zu bezeichnen hätten. Setzen wir späterhin in einer einzelnen solchen Invariante für die Variabelen entweder die \(\zeta_\alpha\) eines der beiden Systeme oder die \(z_\alpha^{(3)}\) ein, so müssen die derart gebildeten Ausdrücke (als Functionen von \(\omega_1\), \(\omega_2\)) entweder identisch verschwinden oder ganze Modulformen erster Stufe darstellen.

Für eine systematische Ableitung der in Rede stehenden Invarianten der \(G_{660}\) können die Gesichtspunkte des vorigen Paragraphen verwertet werden. Soll die Invariante homogen von der Dimension \(\nu\) in den \(z_\alpha\) sein, so wird man immer nur die \(\nu\)-gliedrigen \(z_\alpha\)-Producte jener einen für sich stehenden Classe heranziehen, die gegenüber \(S\) invariant sind. Die fraglichen Producte bringe man alsdann in eine solche lineare Verbindung, dass immer in fünf durch \(U\) auseinander hervorgehenden Producten Symmetrie stattfindet. Die weitere Entwicklung wird man dann zweckmässig durch formentheoretische Betrachtungen im Anschluss an das Transformationspolygon \(F_{12}\) kürzen. Wie diese anzustellen sind, zeigen wir sogleich an einem Beispiele.

Gegenüber \(S\) invariante \(z_\alpha\)-Producte traten zuerst bei \(\nu=3\) auf, und zwar gab es dort die fünf Producte \(z_\alpha^2z_{3\alpha}\). Es kann demnach höchstens die eine Invariante dritten Grades:
\[\Phi(z_\alpha)=z_1^2z_3+z_3^2z_9+z_9^2z_5+z_5^2z_4+z_4^2z_1 \tag{1}\]
existieren. Statt nun unmittelbar zu untersuchen, ob \(\Phi(z_\alpha)\) wirklich \NFolio{II}{411}auch gegenüber \(T\) invariant ist, was eine etwas umständliche Rechnung erfordern würde, gehen wir den folgenden indirecten Weg. Man setze in (1) insbesondere die \(z_\alpha^{(1)}\) ein und hat alsdann in \(\Phi\left(z_\alpha^{(1)}\right)\) eine dem Polygon \(F_{12}\) adjungierte Modulform \((-6)^{\text{ter}}\) Dimension. Da aber die \(z_\alpha^{(1)}\) durch Multiplication mit \(\sqrt{\Delta}\) zu Moduln 11\textsuperscript{ter} Stufe werden, so ist der Quotient \(\Phi\left(z_\alpha^{(1)}\right):\sqrt{\Delta}\) eine zum Polygon \(F_{12}\) gehörende Function. Man rechnet nun vermöge (2) \Go{de-f-II-404}{p. 404} sofort aus, dass dieselbe bei \(\omega=i\infty\) den Wert 8 annimmt, so dass sie nur noch in der anderen Spitze \(\omega=0\) von \(F_{12}\) unendlich werden kann. Hier aber liegt für jedes einzelne \(z_\alpha^{(1)}\) ein Nullpunkt der Ordnung \(\frac{3}{2}\), für \(\Phi\left(z_\alpha^{(1)}\right)\) also entweder ein solcher der Ordnung \(\frac{9}{2}\) oder \(\frac{11}{2}\), was aus der Wertigkeit 6 von \(\Phi\) sofort folgt. Da aber \(\sqrt{\Delta}\) an jener Stelle einen Nullpunkt der Ordnung \(\frac{11}{2}\) hat, so folgt: entweder bleibt der Quotient \(\Phi\left(z_\alpha^{(1)}\right):\sqrt{\Delta}\) auf \(F_{12}\) überall endlich, oder er stellt eine einwertige Function von \(F_{12}\) dar. Letzteres aber widerspricht dem Umstande, dass \(F_{12}\) das Geschlecht \(p=1\) hat, \emph{und also entspringen die Relationen:}
\[\Phi\left(z_\alpha^{(1)}\right)=8\sqrt{\Delta},\quad \Phi\left(\zeta_\alpha^{(1)}\right)=8\Delta^2. \tag{2}\]
Werde nun \(\Phi(z_\alpha)\) durch \(T\) in \(\Phi'(z_\alpha)\) übergeführt, so besteht die Gleichung \(\Phi(\zeta_\alpha)-\Phi'(\zeta_\alpha)=0\) unabhängig von den besonderen Werten der \(\omega_1\), \(\omega_2\); aber diese Gleichung muss bereits in den \(\zeta_\alpha\) identisch bestehen, da wir im vorigen Paragraphen sahen, dass es keine cubische Relationen zwischen den \(z_\alpha^{(1)}\) giebt. \emph{Die Form \(\Phi(z_\alpha)\) ist also wirklich eine Invariante der \(G_{660}\)}\Fn{Mag erlaubt sein, bei diesen Sätzen unter der allgemeinen Bezeichnung \(z_\alpha\) auch die normierten Moduln der beiden ersten Systeme mit einzubegreifen.}.

Durch ähnliche Betrachtungen kann man zeigen, dass es keine Invariante vierten Grades der \(G_{660}\) giebt. Aber wir haben jetzt ein einfaches Mittel, \emph{eine Invariante fünften Grades} von \(\Phi(z_\alpha)\) zu bilden. Wir rechnen uns, wie auch schon bei früheren Stufen, z. B. bei \(n=7\), einfach \emph{die zu \(\Phi\) gehörende Hesse'sche Determinante:}
\[\Psi(z_\alpha)=\begin{vmatrix} z_1 & z_4 & 0 & 0 & z_5 \\ z_4 & z_3 & z_1 & 0 & 0 \\ 0 & z_1 & z_9 & z_3 & 0 \\ 0 & 0 & z_3 & z_5 & z_9 \\ z_5 & 0 & 0 & z_9 & z_4 \end{vmatrix} \tag{3}\]
\emph{aus und finden als expliciten Ausdruck der somit gewonnenen Invariante fünften Grades:}
\[\Psi(z_\alpha)=\sum_{\alpha}z_\alpha z_{9\alpha}^2(z_\alpha^2-z_{3\alpha}z_{9\alpha})+3z_1z_3z_9z_5z_4. \tag{4}\]

\NFolio{II}{412}Unter Umgehung der nächstfolgenden Werte \(\nu\) betrachten wir jetzt sofort \(\nu=11\). Wir können hier ähnlich verfahren, wie in I \Go{de-f-I-739}{p. 739} (4) bei Gelegenheit des zu \(n=7\) gehörenden Problems der \(\mathsf{A}_\alpha\). Man bemerke nämlich, dass \(z_\alpha^{11}\) oder auch \((i\sqrt{11}z_\alpha)^{11}\) zum 11\textsuperscript{ten} Teilungspolygon gehört (insofern diese Modulform gegenüber \(S\) invariant ist) und somit durch die Modulsubstitutionen insgesamt in 60 verschiedene gleichberechtigte Moduln transformiert wird. Wir werden uns aus der Gestalt der \(z_\alpha\)-Substitutionen diese 60 gleichberechtigten Grössen leicht herleiten und finden nun in ihrer Summe als \emph{eine zur \(G_{660}\) gehörende Invariante \(11^{\text{ten}}\) Grades:}
\[\begin{gathered} \mathsf{X}(z_\alpha)=(i\sqrt{11})^{-11}\cdot\sum_{\alpha}\{(i\sqrt{11}\cdot z_\alpha)^{11}\\ +\sum_{\beta=0}^{10}[(\varepsilon^{\alpha}-\varepsilon^{-\alpha})\varepsilon^{6\beta}z_1+(\varepsilon^{3\alpha}-\varepsilon^{-3\alpha})\varepsilon^{10\beta}z_3+(\varepsilon^{9\alpha}-\varepsilon^{-9\alpha})\varepsilon^{2\beta}z_9\\ +(\varepsilon^{5\alpha}-\varepsilon^{-5\alpha})\varepsilon^{7\beta}z_5+(\varepsilon^{4\alpha}-\varepsilon^{-4\alpha})\varepsilon^{8\beta}z_4]^{11}\}. \end{gathered} \tag{5}\]
Man hat hier freilich noch durch eine kurze Rechnung zu zeigen, dass der Ausdruck auf der rechten Seite von (5) jedenfalls in den \(z_\alpha\) nicht identisch verschwindet; inwieweit identisches Verschwinden in \(\omega_1\), \(\omega_2\) eintritt, falls wir die \(z_\alpha\) mit den Moduln eines unserer drei Systeme \(\zeta_\alpha\), \(z_\alpha^{(3)}\) identificieren, werden wir gleich untersuchen.~---

Wir setzen nunmehr in die drei gewonnenen Invarianten nach einander die Moduln der drei Systeme ein und bringen die so entstehenden Ausdrücke mit den Moduln erster Stufe in Beziehung. Die Bedeutung von \(\Phi\left(\zeta_\alpha^{(1)}\right)\) ist bereits in (2) angegeben. In \(\Psi\left(z_\alpha^{(1)}\right)\) ist ein Ausdruck definiert, der durch Multiplication mit \(\sqrt{\Delta}\) zu einer ganzen Modulform erster Stufe \((-16)^{\text{ter}}\) Dimension wird; wir schliessen daraus in gewohnter Weise auf den Ansatz:
\[\Psi\left(z_\alpha^{(1)}\right)=ag_2\sqrt{\Delta}. \tag{6}\]
Aber die Reihenentwicklung der linken Seite von (6) weist kein Glied mit der Potenz \(r^{\frac{1}{2}}\) auf, so dass \(a=0\) sein muss. Da ferner bei \(\omega=i\infty\) gegen \(z_5^{(1)}\) alle übrigen \(z_\alpha^{(1)}\) verschwinden, so ist für die dritte Invariante:
\[\lim_{\omega=i\infty}\mathsf{X}\left(z_\alpha^{(1)}\right)=z_5^{11}=-2^{11}\left(\frac{2\pi}{\omega_2}\right)^{22}r^{\frac{3}{2}}, \tag{7}\]
wie man leicht nachweisen wird. Andrerseits ist \(\mathsf{X}\left(z_\alpha^{(1)}\right)\) eine ganze Modulform, die durch Multiplication mit \(\sqrt{\Delta}\) zur ersten Stufe zurückgebracht wird, so dass sie infolge ihrer Dimension und der Annäherung (7) mit \(g_2\Delta\sqrt{\Delta}\) proportional sein muss. Indem wir die Rechnung \NFolio{II}{413}leicht zu Ende führen, fassen wir die für die \(z_\alpha^{(1)}\) gewonnenen Resultate in den Satz zusammen: \emph{Die drei Invarianten \((1)\), \((3)\), \((5)\) der \(G_{660}\), gebildet für die Moduln \(\zeta_\alpha^{(1)}\) unseres ersten Systems, geben die identischen Relationen:}
\[\Phi(\zeta_\alpha)=8\Delta^2,\quad \Psi(\zeta_\alpha)=0,\quad \mathsf{X}(\zeta_\alpha)=-2^{13}\cdot 3g_2\Delta^7. \tag{8}\]
\emph{Die Beziehung des \Sp{ersten} Modulsystems \(\zeta_\alpha\) zum Hauptmodul erster Stufe \(J\) gestaltet sich also wie folgt:}
\[\frac{\mathsf{X}^3(\zeta_\alpha)}{\Phi^{11}(\zeta_\alpha)}=-1728J(\omega). \tag{9}\]

Bei dem den Formeln (5) \Go{de-f-II-405}{p. 405} zugehörigen zweiten Modulsystem der \(\zeta_\alpha^{(2)}\) fällt der Ausdruck von \(\mathsf{X}(\zeta_\alpha)\) durch \(g_2\) und \(g_3\) ein wenig complicierter aus; wir schliessen hier leicht auf den Ansatz:
\[\mathsf{X}(\zeta_\alpha)=(ag_2^3+bg_3^2)g_2\Delta^6, \tag{10}\]
wo sich die beiden Zahlen \(a\), \(b\) jedenfalls nicht wie \(4:27\)\Sic{k376} verhalten, so dass auf der rechten Seite von (10) eine höhere Potenz von \(\Delta\) als die 6\textsuperscript{te} nicht auftritt. Zur endgültigen Bestimmung der Formel (10), die wir indessen nicht leisten, würden wir also zwei Glieder der Reihenentwicklung von \(\mathsf{X}(\zeta_\alpha)\) nötig haben. Einfacher werden die Ausdrücke für \(\Phi\) und \(\Psi\); \emph{wir finden für diese beiden Invarianten, gebildet in unserem zweiten Modulsystem \(\zeta_\alpha^{(2)}\), die nachfolgenden Darstellungen durch \(g_2\), \(g_3\):}
\[\Phi(\zeta_\alpha)=-3^2\cdot 13\Delta^2,\quad \Psi(\zeta_\alpha)=2^6\cdot 3^2\cdot 5g_2\Delta^3, \tag{11}\]
\emph{woraus sich für \(J(\omega)\) der Ausdruck im \Sp{zweiten} Modulsystem \(\zeta_\alpha\) ergiebt:}
\[3^4\cdot 13^5\cdot\frac{\Psi^3(\zeta_\alpha)}{\Phi^5(\zeta_\alpha)}=-2^{18}\cdot 5^3\cdot J. \tag{12}\]

Endlich verschwinden beim Modulsystem \(z_\alpha^{(3)}\) die beiden Invarianten \(\Phi\) und \(\Psi\) notwendig identisch; denn sie würden sonst ganze, bei \(\omega=i\infty\) verschwindende, Modulformen erster Stufe der Dimension \(-6\) und \(-10\) vorstellen; \emph{insgesamt aber finden wir für das \Sp{dritte} Modulsystem der \(z_\alpha^{(3)}\) die Relationen:}
\[\Phi(z_\alpha)=0,\quad \Psi(z_\alpha)=0,\quad \mathsf{X}(z_\alpha)=-2^5\cdot 3^4g_2g_3\Delta. \tag{13}\]
Zur Darstellung von \(J\) durch die \(z_\alpha^{(3)}\) würden wir also noch neue Invarianten der \(G_{660}\) heranziehen müssen\Fn{Die invarianten Formen \(\Phi\), \(\Psi\), \(\mathsf{X}\), sowie die specielle Betrachtung derselben für das erste Modulsystem \(z_\alpha^{(1)}\) (Formeln (8) und (9) des Textes) wurden von Hrn. \Name{Klein} bereits a. a. O. vollständig entwickelt.}.~---

\NFolio{II}{414}\SecHead{\SecMark{2-5-5-s4}{§ 4. Von den geometrischen Gebilden 20sten, 80sten und 50sten Grades im Raume R₄, welche den drei zα-Systemen entsprechen}}{§ 4.}{Von den geometrischen Gebilden 20\textsuperscript{sten}, 80\textsuperscript{sten} und 50\textsuperscript{sten} Grades im Raume \(R_4\), welche den drei \(z_\alpha\)-Systemen entsprechen\Fn{Die hier und im folgenden Paragraphen gegebenen geometrischen Entwicklungen wolle man nur mehr als beiläufige ansehen. Diese Betrachtungen verfolgen den Zweck, die Wechselbeziehung zwischen den drei Modulsystemen der \(z_\alpha\) der Anschauung näher zu legen, kommen indessen weiterhin bei der Theorie der Resolventen 11\textsuperscript{ten} und 12\textsuperscript{ten} Grades nur beiläufig zur Verwendung.}.}
Die Formeln des vorigen Paragraphen werden in neuer Weise verständlich, wenn wir nun in gewohnter Art die geometrische Deutung der \(\zeta_\alpha\) \emph{als homogener Coordinaten eines Raumes \(R_4\) von vier Dimensionen} einführen. Im \(R_4\) legen wir ein beliebiges aus fünf linearen, nicht durch einen Punkt gehenden „Räumen“ gebildetes Coordinatenpentaeder zu Grunde\Fn{Wir bezeichnen hier consequenter Weise die durch eine \emph{einzelne} Gleichung zwischen den Coordinaten \(\zeta_\alpha\) dargestellten \emph{drei}-dimensionalen Gebilde des \(R_4\) schlechtweg als „Räume“. Es ist diese Terminologie hier durchführbar, weil wir eben im \(R_4\) des Textes nur mit ein-, zwei- oder drei-dimensionalen Gebilden zu thun haben.} und beziehen auf dasselbe erstlich die Punktcoordinaten \(\zeta_1\), \(\zeta_3\), \(\ldots\). Ihnen reihen wir aber im Anschluss an die Contragredienz des dritten Modulsystems zu den beiden ersten „Raum“-coordinaten an (welch' letztere den Liniencoordinaten der ebenen Geometrie und den Ebenencoordinaten der gewöhnlichen Raumgeometrie analog gebildet sind). Diese neuen Coordinaten, welche particulär gewählt immer einen im \(R_4\) gelegenen linearen Raum fixieren, sollen \(z_\alpha\) genannt werden und so bestimmt sein, dass durch die Gleichung:
\[z_1\zeta_3+z_3\zeta_9+z_9\zeta_5+z_5\zeta_4+z_4\zeta_1=0 \tag{1}\]
die vereinigte Lage von Punkt \((\zeta_\alpha)\) und Raum \((z_\alpha)\) angezeigt ist. Üben wir jetzt eine Collineation des \(R_4\) aus, so werden sich in der That die \(z_\alpha\) in richtiger Weise zu den \(\zeta_\alpha\) contragredient substituieren.

Im so vorgerichteten \(R_4\) sind nun zahlreiche geometrische Gebilde zu betrachten. \emph{Die Punkte \(\zeta_\alpha=\zeta_\alpha^{(1)}\) beschreiben nach § \(1\) eine eigentlich im \(R_4\) gelegene Curve \(C_{20}\) der zwanzigsten Ordnung, während in entsprechender Weise die Punkte \(\zeta_\alpha=\zeta_\alpha^{(2)}\) eine \(C_{80}\) der achtzigsten Ordnung beschreiben.} Beide Curven sind \emph{einfach} bedeckt (wie man leicht beweist\Fn{nämlich aus der \emph{Verschiedenheit} der 660 \(\zeta_\alpha\)-Substitutionen und der \emph{eindeutigen} Abhängigkeit des \(J\) vom einzelnen System der \(\zeta_\alpha\); cf. (9) und (12) \Go{de-2-5-5-s3}{§ 3}.}) und also gegenseitig auf einander \emph{eindeutig} bezogen. Nun aber wird die Beziehung der \(C_{20}\) auf die \(C_{80}\) bei Ausübung der 660 Collineationen der \(G_{660}\) nicht gestört. Wenn wir demnach je zwei zugeordnete Punkte beider Curven durch eine Gerade verbinden, \emph{so entspringt \NFolio{II}{415}aus all' diesen Geraden eine im \(R_4\) gelegene Regelfläche, die durch die \(660\) Collineationen der \(G_{660}\) in sich selbst transformiert wird.}

Man kann diese Regelfläche auch noch in anderer Weise entstanden denken. Wählen wir nämlich \(\varkappa_1\), \(\varkappa_2\) als Parameter und bilden die fünf Moduln 11\textsuperscript{ter} Stufe:
\[\zeta_\alpha=\varkappa_1\zeta_\alpha^{(1)}+\varkappa_2\zeta_\alpha^{(2)}, \tag{2}\]
so werden dieselben selbstverständlich mit den \(\zeta_\alpha^{(1)}\), \(\zeta_\alpha^{(2)}\) cogredient sein, andrerseits aber bei \(\omega=i\infty\) das Verhalten der \(\zeta_\alpha^{(2)}\) zeigen, wie man durch Vergleich der Formeln (2) und (5) \Go{de-2-5-5-s1}{§ 1} findet. Aus letzterem Umstande schliesst man: \emph{Bei beliebig fixierten \(\varkappa_i\) werden die in \((2)\) definierten \(\zeta_\alpha\) eine \(C_{80}\) des \(R_4\) beschreiben, wenn \(\omega\) das Polygon \(F_{660}\) überstreicht; nur für \(\varkappa_2=0\) tritt an Stelle der \(C_{80}\) eine \(C_{20}\).} Aber man sieht nun sofort, \emph{dass die gesamten so erreichbaren Curven \(C_{80}\) gerade die oben beschriebene Regelfläche wieder erzeugen werden.} Es entspringt hier die Frage, wie man sich geometrisch das plötzliche Zurücksinken der Curvenordnung von 80 auf 20 bei \(\varkappa_2=0\) zu erklären hat. Die Antwort ergiebt sich fast unmittelbar aus dem Umstande, dass von den 80 beweglichen Nullpunkten der aus den Moduln (2) zu bildenden linearen Verbindung \(\sum c_\alpha\zeta_\alpha\) im Specialfall \(\varkappa_2=0\) sechzig in den Punkten \(c\) vom Polygon \(F_{660}\) fixiert werden. Diesen 60 Punkten \(c\) entsprechen auf der Regelfläche ebenso viele Gerade, und da haben wir nun den Satz auszusprechen: \emph{Die dem Modulsystem \((2)\) zugeordnete \(C_{80}\) zerfällt für \(\varkappa_2=0\) in jene \(60\) Gerade und die Curve \(C_{20}\) des Systems \(\zeta_\alpha^{(1)}\).}

Man veranschauliche sich daraufhin den Verlauf der Curven \(C_{80}\) auf der Regelfläche. Eine jener 60 geraden Linien ist diejenige Pentaederkante, welche der durch \(\zeta_1=0\), \(\zeta_5=0\) dargestellten „Ebene“ des Coordinatenpentaeders gegenüberliegt. In der Nähe dieser Linie convergieren alle Curven \(C_{80}\) auf der Regelfläche nach der Pentaederecke \(\zeta_1\gtrless 0\), \(\zeta_3=\zeta_9=\cdots=0\). Aber hierbei schmiegen sich die \(C_{80}\) mit kleiner werdendem \(\varkappa_2\) mehr und mehr an die in Rede stehende Gerade und die \(C_{20}\) an. Bei den übrigen 59 Geraden, die aus der ersteren durch eine in der \(G_{660}\) enthaltene Ikosaeder-\(G_{60}\) hervorgehen, gestalten sich die Dinge ebenso.

Schliesslich entspricht dem \emph{dritten} Modulsystem \(z_\alpha\) \emph{ein aus \(\infty^1\) linearen Räumen bestehendes Gebilde des \(R_4\), welches den developpabeln Flächen der gewöhnlichen Raumgeometrie parallel gehen wird;} wir haben diesem Gebilde die \emph{Classe} 50 zu erteilen, insofern durch jeden Punkt des \(R_4\) 50 jenem Gebilde angehörende lineare Räume hindurchgehen. Unser neues Gebilde wird natürlich gleichfalls durch die 660 Collineationen in sich selbst übergeführt. \emph{Der einzelne lineare Raum des} \NFolio{II}{416}\emph{in Rede stehenden Gebildes schneidet zufolge der Gleichung \((9)\) § \(1\) die Regelfläche (neben weiteren Bestandteilen) in derjenigen geraden Linie, welche vermöge der gemeinsamen Beziehung zum Polygon \(F_{660}\) der betreffenden Stelle des Gebildes der \(50^{\text{sten}}\) Classe eindeutig zugeordnet ist.} Letzteres Gebilde liegt also geradezu \emph{perspectiv} zur Regelfläche, auf die es eindeutig bezogen ist.

\SecHead{\SecMark{2-5-5-s5}{§ 5. Durchschnitt der Curven C₂₀, C₈₀ und der Regelfläche mit den Räumen Φ(ζ)=0 und Ψ(ζ)=0}}{§ 5.}{Durchschnitt der Curven \(C_{20}\), \(C_{80}\) und der Regelfläche mit den Räumen \(\Phi(\zeta)=0\) und \(\Psi(\zeta)=0\).}
Den im vorigen Paragraphen betrachteten Gebilden des \(R_4\) gesellen wir jetzt \emph{den durch:}
\[\Phi(\zeta_\alpha)=0 \tag{1}\]
\emph{dargestellten cubischen Raum} hinzu, der gleichfalls die wichtige Eigenschaft hat, durch die 660 Collineationen des \(R_4\) in sich selbst übergeführt zu werden. Beim Durchschnitt des Raumes (1) mit einer der Curven \(C_{80}\) oder \(C_{20}\) treten nun Überlegungen in Kraft, wie wir sie in Bd. I wiederholt, z. B. bei \(n=7\) (\Go{de-f-II-696}{p. 696}), verwendeten. Soll eine einzelne unserer Curven nicht ganz im Raume \(\Phi=0\) gelegen sein, so wird letzterer auf der Curve ein System von Punkten ausschneiden, das gegenüber der \(G_{660}\) invariant ist. Eben deshalb muss die Anzahl dieser Schnittpunkte sich vermöge ganzer, nicht-negativer Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) in der Gestalt schreiben lassen:
\[660\alpha+330\beta+220\gamma+60\delta, \tag{2}\]
wobei diejenigen Punkte der Curve, welche in den drei letzten Gliedern von (2) gezählt sind, die wohlbekannte specielle Lage auf der Curve haben werden. Es wird nun die \(C_{20}\) der \(\zeta_\alpha^{(1)}\) von \(\Phi=0\) in 60 Punkten geschnitten, und es ist somit in (2) \(\alpha=\beta=\gamma=0\), \(\delta=1\) zu nehmen, da doch \(\Phi(\zeta_\alpha^{(1)})\) nicht identisch Null ist. \emph{Der Raum \((1)\) schneidet also auf der \(C_{20}\) der \(\zeta_\alpha^{(1)}\) das System der \(60\) Punkte \(c\) aus}, was ein Blick auf die erste Formel (8) \Go{de-f-II-413}{p. 413} sofort bestätigt; denn eben an diesen Stellen der \(C_{20}\) verschwindet \(\Delta\). Durch dieselbe Überlegung finden wir, \emph{dass die \(C_{80}\) der \(\zeta_\alpha^{(2)}\) vom Raume \((1)\) im vierfach gerechneten \((\delta=4)\) System der sechzig Punkte \(c\) geschnitten wird.}

Jetzt aber wolle man zur gründlicheren Erfassung der vorliegenden Verhältnisse den Raum \(\Phi=0\) gleich mit der Regelfläche der \(\zeta_\alpha\)-Curven zum Durchschnitt bringen, und hierbei tritt folgende interessante Betrachtung ein: Im allgemeinen ist der Ausdruck \(\Phi\), gebildet für das in (2) \Go{de-2-5-5-s4}{§ 4} gegebene Modulsystem \(\zeta_\alpha\), als Modulform der ersten Stufe mit \(\Delta^2\) proportional. Da aber \(\Phi\) vom dritten Grade ist, so wird es \NFolio{II}{417}drei Specialwerte für den Quotienten \(\varkappa_1:\varkappa_2\) geben, für welche das in der Regel eintretende Anfangsglied mit der Potenz \(r^2\) in der Entwicklung von \(\Phi(\zeta_\alpha)\) ausfällt. Wir berechnen für diese Specialwerte \(\varkappa\) die cubische Gleichung:
\[8\varkappa_1^3-60\varkappa_1^2\varkappa_2+150\varkappa_1\varkappa_2^2-117\varkappa_2^3=0, \tag{3}\]
welche aufgelöst die drei \emph{verschiedenen} Wurzeln giebt:
\[\frac{\varkappa_1}{\varkappa_2}=\frac{3}{2},\quad =\frac{6+i\sqrt{3}}{2},\quad =\frac{6-i\sqrt{3}}{2}. \tag{4}\]
Man wird nun schon bemerkt haben, dass diese drei Modulsysteme \(\zeta_\alpha\) drei identisch verschwindende \(\Phi(\zeta_\alpha)\) geben müssen, und dieses Resultat kleiden wir wiederum in den geometrischen Satz: \emph{Der Raum \((1)\) schneidet auf der Regelfläche \Sp{drei} unterschiedene von den Curven \(C_{80}\) aus.} Irgend eine andere \(\mathrm{C}_{80}\) (sowie auch \(C_{20}\)) hat mit dem Raume (1) nur ihre Punkte \(c\) gemeinsam. Eine einzelne der 60 Geraden \(c\) (der Regelfläche) hat aber mit (1) zufolge des eben cursiv gedruckten Satzes an der betreffenden Stelle \(c\) der \(C_{80}\) \emph{drei} consecutive Punkte gemeinsam, während sie doch andrerseits den Raum \(\Phi=0\) noch in dem zugehörigen Punkte \(c\) der \(C_{20}\) schneidet. Die fragliche Gerade liegt demnach ganz im Raume \(\Phi=0\), da dieser doch von einer nicht in ihr gelegenen Geraden nur in \emph{drei} Punkten geschnitten wird. Fassen wir also zusammen, so ergiebt sich bei der Art, wie die Curven \(C_{80}\) die Regelfläche überlagern, das Resultat: \emph{Der vollständige Durchschnitt des Raumes \(\Phi=0\) mit der Regelfläche besteht aus drei verschiedenen, durch \((4)\) festgelegten, Curven \(C_{80}\) im Verein mit den sechzig geraden Linien \(c\).} Weiter aber folgt hieraus: \emph{Die Regelfläche besitzt die Ordnung \(100\)}\Fn{Zur Sicherstellung des eben befolgten Schlussverfahrens beachte man, dass keines der gefundenen Schnittgebilde von Regelfläche und Raum \(\Phi=0\) mehrfach zählt. Dies ist für die drei Curven \(C_{80}\) aus der obigen Deduction leicht ersichtlich und kommt übrigens zum unmittelbaren Ausdruck durch den Umstand, dass die Gleichung (3) des Textes keine Doppelwurzel hat (man vgl. dem gegenüber die sogleich unter (5) folgende Gleichung). Sollte aber eine der Geraden \(c\) als Schnitt der Regelfläche mit dem Raume \(\Phi=0\) mehrfach zählen, so müsste offenbar der Raum \(\Phi=0\) die ganz auf der Regelfläche gelegene \(C_{20}\) an jener Stelle \(c\) mehrfach schneiden; das aber widerspricht, wie wir schon fanden, der Thatsache.}.

Der \emph{Raum fünfter Ordnung} \(\Psi=0\) wird die \(C_{20}\) der \(\zeta_\alpha^{(1)}\) ganz enthalten müssen, da es auf dieser Curve kein invariantes System von 100 Punkten giebt. Andrerseits lässt sich 400 in der Gestalt (2) nur durch \(\alpha=\beta=0\), \(\gamma=1\), \(\delta=3\) darstellen. Soll also der Raum \(\Psi=0\) die einzelne Curve \(C_{80}\) nicht ganz enthalten, so wird er auf der \(C_{80}\) das System der 220 Punkte \(b\) einfach, die 60 Punkte \(c\) aber dreifach \NFolio{II}{418}gezählt ausschneiden. Die betreffenden Formeln (8) und (11) \Go{de-2-5-5-s3}{§ 3} werden diese letzteren Angaben als richtig bestätigen.

Um den Schnitt von \(\Psi=0\) mit der Regelfläche zu untersuchen, bemerke man, dass es jetzt fünf Werte \(\varkappa_1:\varkappa_2\) giebt, für welche \(\Psi\), gebildet für die betreffenden \(\zeta_\alpha\), identisch verschwinden muss. Wir finden als Gleichung für diese speciellen Parameter:
\[(\varkappa_1-3\varkappa_2)(2\varkappa_1^2-13\varkappa_1\varkappa_2+20\varkappa_2^2)\varkappa_2^2=0, \tag{5}\]
deren Wurzeln:
\[\varkappa_2^2=0,\quad \frac{\varkappa_1}{\varkappa_2}=3,\quad \frac{5}{2},\quad \frac{8}{2} \tag{6}\]
sind. \emph{Der Raum \(\Psi=0\) schneidet auf der Regelfläche sonach neben der \(C_{20}\) noch drei verschiedene Curven \(C_{80}\) aus.} Da aber \(\Psi(\zeta_\alpha)\) im allgemeinen mit \(g_2\Delta^3\) proportional ist, \emph{so wird überdies der Complex der \(220\) auf der Regelfläche gelegenen Geraden \(b\) im Durchschnitt der Fläche mit \(\Psi=0\) enthalten sein.} Würden alle bislang aufgezählten Bestandteile des Durchschnitts nur einfach in Betracht kommen, so würden sie insgesamt eine Curve der Ordnung \(220+20+3\cdot 80=480\) zusammensetzen. Aber \(\Psi=0\) schneidet die Regelfläche in einer \(C_{500}\), so dass noch eine \(C_{20}\) fehlt. Da aber, wie man übersehen haben wird, \emph{neue} Schnittgebilde nicht mehr in Betracht kommen können, so ist die fehlende \(C_{20}\) unsere Curve der \(\zeta_\alpha^{(1)}\), was in der That durch die Doppelwurzel \(\varkappa_2=0\) von (5) bestätigt wird. \emph{Die \(C_{20}\) der \(\zeta_\alpha^{(1)}\) zählt demnach in dem fraglichen Durchschnitt doppelt}, und dies ist nur dadurch möglich, dass entweder die Regelfläche von \(\Psi=0\) längs der \(C_{20}\) berührt wird, oder aber dass diese \(C_{20}\) eine Doppelcurve des Raumes \(\Psi=0\) ist.

Und nun tritt von diesen beiden Möglichkeiten thatsächlich die letztere ein. Leiten wir nämlich den expliciten Ausdruck \(\Psi(z_\alpha)\) nach einer der fünf Grössen \(z_\alpha\) ab, so erhalten wir jedesmal einen biquadratischen Ausdruck der \(z_\alpha\), der sich aus den linken Seiten bestimmter zwei Relationen (3) und (4\Sic{k377}) \Go{de-f-II-409}{p. 409} linear zusammensetzt. Für die Punkte der \(C_{20}\) verschwinden also alle fünf ersten Ableitungen von \(\Psi(\zeta_\alpha)\) identisch, \emph{so dass in der That die Curve \(C_{20}\) eine Doppelcurve des Raumes \(\Psi=0\) fünfter Ordnung ist.} Das hiermit erreichte Resultat bildet im Raume \(R_4\) das genaue Analogon einer von \Name{Sylvester} und \Name{Clebsch} herrührenden Entwicklung aus der Theorie der Flächen dritter Ordnung im gewöhnlichen Raume \(R_3\)\Fn{Man sehe den ausführlichen Bericht über diese Theorie in der \Name{Salmon}'schen Raumgeometrie (deutsche Ausgabe, 3. Aufl., 1880) Artikel 296 u. f.}, was noch evidenter wird durch die Bemerkung, \emph{dass die fünfzehn unterschiedenen viergliedrigen Unterdeterminanten von \((3)\) p. \(411\), mit Null identisch gesetzt, die fünfzehn} \NFolio{II}{419}\emph{Relationen des § \(2\) wieder ergeben.} Wenn man in entsprechender Weise im \(R_3\) die Hesse'sche Fläche einer Fläche dritter Ordnung durch Nullsetzen einer viergliedrigen Determinante darstellt, so werden durch Nullsetzen der zehn ersten Unterdeterminanten (zufolge der eben citierten Theorie) die zehn Knotenpunkte jener Hesse'schen Fläche dargestellt. Mit dem System dieser Knotenpunkte würde also in unserem Raume \(R_4\) die \(C_{20}\) der \(z_\alpha\) als Doppelcurve der Hesse'schen Fläche \(\Psi=0\) in Parallele zu setzen sein\Fn{Es ist hiermit der Gedankengang skizziert, vermöge dessen Hr. \Name{Klein} l. c. die Curve \(C_{20}\) der \(z_\alpha\) zuerst ableitete.}.

Wir brechen diese Betrachtungen ab, obwohl sie leicht noch weiter fortgesetzt werden könnten. Man würde nun auch noch die Gleichung \(\mathsf{X}(\zeta_\alpha)=0\), sowie weiter die durch \(\Phi(z_\alpha)=0\) und \(\Psi(z_\alpha)=0\) dargestellten Raumgebilde verfolgen können. Vor allem würde man auch umgekehrt die den particulären Parameterwerten (4) und (6) zugehörigen \(\zeta_\alpha\)-Systeme einer weiteren functionentheoretischen Discussion unterziehen, sowie weiter alle geschehenen Entwicklungen in ausgedehnter Weise für die nun darzustellende Theorie der Resolventen verwerten können. Um indessen nicht zu viel Raum mit der Theorie der 11\textsuperscript{ten} Stufe einzunehmen, knüpfen wir nur noch die Untersuchung der Resolvente 11\textsuperscript{ten} Grades an das System der \(z_\alpha^{(1)}\), während wir späterhin für die Resolvente 12\textsuperscript{ten} Grades andere, gerade für diese Resolvente besonders taugliche, Moduln heranziehen werden.

\SecHead{\SecMark{2-5-5-s6}{§ 6. Auswahl einer speciellen Untergruppe G₆₀ von G₆₆₀ und Untersuchung des zur G₆₀ gehörenden Polygons F₁₁}}{§ 6.}{Auswahl einer speciellen Untergruppe \(G_{60}\) von \(G_{660}\) und Untersuchung des zur \(G_{60}\) gehörenden Polygons \(F_{11}\).}
Hat man einmal die Gesamtheit der algebraischen Relationen zwischen den fünf Moduln des einzelnen Systems unter einander sowie zwischen ihnen und den Moduln erster Stufe \(g_2\), \(g_3\), \(\Delta\) gewonnen, so mag man nun in bekannter Weise wieder umgekehrt dieses Gleichungssystem bei gegebenen \(g_2\), \(g_3\) als Definition der fünf Moduln \(\zeta_\alpha\) bez. \(z_\alpha\) ansprechen. Wir verweilen aber nicht bei der ausführlichen Formulierung des so gemeinten Galois'schen Problems, wenden uns vielmehr gleich zu dessen niedersten Resolventen; und hier sind es die beiden Resolventen 11\textsuperscript{ten} Grades, welche ihrer ausnahmsweisen Stellung wegen (cf. I \Go{de-f-I-490}{p. 490}) das Hauptinteresse in Anspruch nehmen. Untersuchen wir also vor allem diese Resolventen!

Es fanden sich in Bd. I \Go{de-f-I-479}{p. 479} ff. innerhalb der \(G_{660}\) zwei Systeme von je 11 gleichberechtigten \(G_{60}\) vom Ikosaedertypus, die erst dann in einander transformierbar waren, wenn wir von \(G_{660}\) zu der durch \NFolio{II}{420}Spiegelungen erweiterten Gruppe \(\overline{G}_{660}\) fortgingen. In der Absicht, die Polygone \(F_{11}\) für die beiden entsprechenden Congruenzgruppen \(\Gamma_{11}\) vom Index 11 zu untersuchen, greifen wir etwa diejenige unter den 22 Gruppen \(G_{60}\) auf, welche wir aus den Substitutionen:
\[s\equiv U\equiv\begin{pmatrix} 3, & 0 \\ 0, & 4 \end{pmatrix},\quad t\equiv S^{-1}TS\equiv\begin{pmatrix} 1, & 2 \\ -1, & -1 \end{pmatrix}\Mod{11} \tag{1}\]
erzeugen können. Dass diese Substitutionen wirklich eine Ikosaedergruppe \(G_{60}\) innerhalb der \(G_{660}\) bilden, folgt aus dem Dyck'schen Satze (I \Go{de-f-I-456}{p. 456}); denn man beweist sofort, dass die Bedingungen dieses Satzes:
\[s^5\equiv 1,\quad t^2\equiv 1,\quad (st)^3\equiv 1\Mod{11}\]
von den Substitutionen (1) erfüllt werden. In dieser \(G_{60}\) wird sich übrigens auch die Operation finden:
\[u=s^2ts^2ts^3t\equiv T\equiv\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}\Mod{11}. \tag{2}\]

Wir merken uns auch gleich, welche Gestalt die \(G_{60}\) annimmt, wenn wir sie durch die \(\zeta_\alpha\)-Substitutionen darstellen; es ergiebt sich aus den bezüglichen Angaben des \Go{de-2-5-5-s1}{§ 1} für die Substitutionen \(s\), \(t\), \(u\):
\[\left\{\begin{aligned} &(s) & \zeta_\alpha'&=\zeta_{3\alpha}, \\ &(t) & i\sqrt{11}\,\zeta_\alpha'&=\sum_\beta\varepsilon^{6(\beta^2-\alpha^2)}(\varepsilon^{\alpha\beta}-\varepsilon^{-\alpha\beta})\zeta_\beta, \\ &(u) & i\sqrt{11}\,\zeta_\alpha'&=\sum_\beta(\varepsilon^{\alpha\beta}-\varepsilon^{-\alpha\beta})\zeta_\beta. \end{aligned}\right. \tag{3}\]

\Figure{2-006}{Fig.~6.}
Das Polygon der ausgewählten Congruenzgruppe \(\Gamma_{11}\) hat die in \Go{de-fig-2-006}{Figur 6} aufgezeichnete Gestalt. Wir wollen diese Figur nicht ausführlich analysieren, sondern ihre Richtigkeit einfach dadurch bewähren, dass wir die erzeugenden Substitutionen \(v_1\) bis \(v_5\), von denen schon in der Zeichnung Vermerk genommen wurde, jetzt hinterher aus den in (1) und (2) gemeinten Substitutionen \(s\), \(t\), \(u\) der \(G_{60}\) erzeugen. Wir \NFolio{II}{421}rechnen aber in der That leicht aus, dass mod. 11 die fünf Congruenzen erfüllt sind:
\[\begin{gathered} v_1\equiv s^2ts^3u,\quad v_4\equiv sts^4u, \\ v_2\equiv s^4ts^4,\quad v_5\equiv s^2ts^2,\quad v_3\equiv tu. \end{gathered}\]

Man nimmt bereits in \Go{de-fig-2-006}{Fig. 6} wahr, \emph{dass die Gruppe \(\Gamma_{11}\) zum Geschlechte \(p=0\) gehört.} Indem man also in bekannter Weise die auf einander bezogenen Randcurven von \Go{de-fig-2-006}{Fig. 6} zusammenbiegt, geht dieses Polygon in eine einfach und vollständig bedeckte Ebene über, deren Einteilung in \(2\cdot 11\) Elementarbereiche \Go{de-fig-2-007}{Fig. 7} schematisch darstellt. Die Verzweigung der 11-blättrigen Riemann'schen Fläche \(F_{11}\) über der \(J\)-Ebene, wie sie der \(\Gamma_{11}\) zugehört, ist in \Go{de-fig-2-007}{Fig. 7} unmittelbar ersichtlich; wir finden: \emph{Bei \(J=\infty\) hängen die \(11\) Blätter in \Sp{einem} Verzweigungspunkte cyclisch zusammen; bei \(J=1\) verlaufen \Sp{drei} Blätter isoliert, während die übrigen acht zu Paaren mit einander verzweigt sind; bei \(J=0\) verlaufen \Sp{zwei} Blätter isoliert, während die neun übrigen zu je drei in drei Verzweigungspunkten zusammenhängen. Weitere Verzweigungspunkte treten nicht auf.}

\Figure{2-007}{Fig.~7.}
Die Polygone der mit \(\Gamma_{11}\) innerhalb \(\Gamma\) gleichberechtigten Untergruppen entstehen aus der \Go{de-fig-2-006}{Fig. 6} einfach durch Transformation mit \(S\), \(S^2\ldots\). Die Riemann'schen Flächen \(F_{11}\), welche ihnen zugehören, sind bekanntlich von der eben beschriebenen \(F_{11}\) in keiner Weise verschieden; geändert wird ja bei Fortgang zu den übrigen \(\Gamma_{11}\) allein die Beziehung der Fläche \(F_{11}\) zur \(\omega\)-Halbebene. Zu den Polygonen des anderen Systems der 11 Gruppen \(\Gamma_{11}\) gelangen wir nun einfach, indem wir die eben genannten Polygone an der imaginären \(\omega\)-Axe spiegeln. Ihnen entspricht dann eine zweite Riemann'sche Fläche \(F_{11}\), die natürlich aus jener ersten Fläche über der \(J\)-Ebene einfach durch Spiegelung derselben an der reellen \(J\)-Axe hervorgeht. --- Übrigens giebt es, sofern wir auf die Verzweigung der \(F_{11}\) nur insoweit Acht geben, als sie im eben formulierten Cursivsatz durch Zahl und Art der Verzweigungspunkte, \NFolio{II}{422}sowie die zugehörigen Werte \(J\) charakterisiert wird, nicht nur zwei, sondern insgesamt zehn unterschiedene elfblättrige Riemann'sche Flächen, welche alle diese Verzweigung aufweisen\Fn{Es ist dies von Hrn. \Name{Klein} in der schon im Anfang des Kapitels genannten Abhandlung \emph{„Über Transformation elfter Ordnung der elliptischen Functionen“} (Math. Ann. Bd. 15) abgeleitet worden. Neuerdings hat Hr. \Name{Hurwitz} das fundamentale Problem, alle unterschiedenen \(n\)-blättrigen Riemann'schen Flächen mit gegebenen Verzweigungspunkten aufzuzählen, mit grossem Erfolg behandelt; man vgl. die Abhandlung \emph{„Über Riemann'sche Flächen mit gegebenen Verzweigungspunkten“}, Math. Ann. Bd. 39 p. 1 (1891).}. Eben diese Sachlage hat denn auch zur Folge, dass von den geschehenen Verzweigungsangaben allein aus die Resolventen 11\textsuperscript{ten} Grades noch nicht gefunden werden können, was doch bei \(n=5\) für die eine und \(n=7\) für die beiden Resolventen \(n^{\text{ten}}\) Grades der Fall war\Fn{Man sehe die hier in Betracht kommende Abhandlung \Name{Klein}'s \emph{„Über die Erniedrigung der Modulargleichungen“}, Math. Ann. Bd. 14 (1878).}. Es war hier bei \(n=11\) vielmehr durchaus nötig, behufs Gewinnung der Resolvente 11\textsuperscript{ten} Grades auf das Modulsystem der \(z_\alpha\) zu recurrieren. --- Zufolge des Verzweigungssatzes (I \Go{de-f-I-346}{p. 346}) definieren natürlich auch die übrigen elfblättrigen Flächen \(F_{11}\), welche wir eben erwähnten, Untergruppen \(\Gamma_{11}\) der Modulgruppe; die ihnen zugehörigen Resolventen führen uns also zu einer Reihe merkwürdiger Nichtcongruenzmoduln 11\textsuperscript{ter} Classe, die übrigens zur Zeit noch nicht näher untersucht sind.

\SecHead{\SecMark{2-5-5-s7}{§ 7. Die einfachsten Modulformen und der Hauptmodul der ausgewählten Γ₁₁}}{§ 7.}{Die einfachsten Modulformen und der Hauptmodul der ausgewählten \(\Gamma_{11}\).}
Indem wir zur speciellen \(\Gamma_{11}\) des vorigen Paragraphen zurückkehren, auf welche sich die \Go{de-fig-2-006}{Fig. 6} bezog, fragen wir nach den einfachsten ihr zugehörenden ganzen Modulformen. Hier würden wir gewisse allgemeine Betrachtungen an die Sätze über die Wertigkeit der Modulformen knüpfen können; indessen thun wir gut, unsere Betrachtung gleich auf jene Modulformen der \(\Gamma_{11}\) einzuschränken, die sich ganz und rational in den \(\zeta_\alpha\) darstellen lassen. Dabei ist es wieder eine geometrische Betrachtung im Raume \(R_4\), von welcher wir zweckmässiger Weise ausgehen.

Durch Nullsetzen des Ausdrucks
\[y_\infty=\zeta_1+\zeta_3+\zeta_9+\zeta_5+\zeta_4 \tag{1}\]
wird der zum Coordinatenpentaeder des \(R_4\) gehörige lineare „Einheitsraum“ dargestellt. Derselbe wird durch die Substitution \(s\), andrerseits aber auch durch \(u\) in sich transformiert, da, wie wir aus (3) \Go{de-2-5-5-s6}{§ 6} leicht ausrechnen, die Form \(y_\infty\) sowohl durch \(s\) wie \(u\) in sich transformiert \NFolio{II}{423}wird. Bei Ausübung der 60 Collineationen der Untergruppe \(G_{60}\) nimmt also der fragliche Raum insgesamt sechs unterschiedene Lagen an, wie denn in der That \(y_\infty\) durch die fünf Operationen \(ts^\nu\) in die fünf unterschiedenen Ausdrücke \(y_\nu\):
\[i\sqrt{11}\,y_\nu=\sum_{\beta=1,3,\ldots}\zeta_{3^\nu\beta}(\varepsilon^{\beta^2}+2\varepsilon^{2\beta^2}-2\varepsilon^{5\beta^2}-\varepsilon^{6\beta^2}) \tag{2}\]
übergeführt wird.

Um jetzt Grössen zu erhalten, die zur \(G_{60}\) gehören, werden wir symmetrische Verbindungen der sechs \(y\) herstellen. Freilich können wir zu diesem Zwecke noch nicht die Summe der \(y\) brauchen; denn diese verschwindet nach (1) und (2) identisch. Man führe demgemäss sogleich die \emph{Summe der Quadrate der \(y\)} ein und schreibe den Ausdruck dieser Summe durch die \(\zeta_\alpha\) in der Gestalt:
\[y_\infty^2+y_0^2+y_1^2+\cdots+y_4^2=-(1+i\sqrt{11})\cdot f(\zeta_\alpha); \tag{3}\]
man findet dann nach kurzer Rechnung für \(f(\zeta_\alpha)\) die explicite Darstellung:
\[f(\zeta_\alpha)=\sum_{\alpha=1,3,\ldots}\left(\zeta_\alpha^2-\zeta_\alpha\zeta_{4\alpha}-\frac{1-i\sqrt{11}}{2}\zeta_\alpha\zeta_{5\alpha}\right). \tag{4}\]
Hieraus ist in der That ersichtlich, \emph{dass die Summe der Quadrate der \(y\) nicht identisch verschwindet.}

Durch \(f(\zeta_\alpha)=0\) wird ein Raum zweiten Grades des \(R_4\) dargestellt, welcher durch alle 60 Collineationen der \(G_{60}\) in sich transformiert wird. Die Untersuchung der Beziehung dieses Raumes zu den gesamten oben (\Go{de-2-5-5-s4}{§ 4}) im \(R_4\) construierten Gebilden würde gewiss zu interessanten Resultaten hinführen; wir verfolgen indessen einzig den Schnitt von \(f(\zeta_\alpha)=0\) mit der \(C_{20}\) der \(\zeta_\alpha\). Da zwischen den Moduln \(\zeta_\alpha^{(1)}\) keine quadratische Relation besteht, so schneidet der fragliche Raum die \(C_{20}\) in 40 Punkten, die durch die \(G_{60}\) immer nur in Punkte aus derselben Reihe übergeführt werden. Dieserhalb werden die 40 fraglichen Schnittpunkte auf der \(C_{20}\) notwendig jenen 20 Paaren von Ausnahmepunkten \(b\) des Polygons entsprechen, deren zugehörige Substitutionen der Periode 3 sich in \(G_{60}\) finden (man sehe daraufhin das Polygon \(F_{11}\) in \Go{de-fig-2-006}{Fig. 6} nach). Indem wir neben die specielle \(\Gamma_{11}\) unserer bisherigen Deduction sogleich die \(2\cdot 11\) mit ihr innerhalb der erweiterten Modulgruppe gleichberechtigten Gruppen stellen, ergiebt sich hiernach das Resultat: \emph{Es giebt im \(R_4\) zweimal elf gleichberechtigte Räume zweiten Grades durch je \(40\) Punkte \(b\) der \(C_{20}\) der \(\zeta_\alpha\)}\Fn{Man beachte die Analogie zu den zweimal sieben Kegelschnitten durch je 8 Punkte \(b\) der \(C_4\) bei \(n=7\) (cf. I \Go{de-f-I-715}{p. 715}).}.

\NFolio{II}{424}Das Verschwinden von \(f\) in jenen 40 Punkten \(b\) folgt auch leicht aus dem Satze von der Wertigkeit ganzer Modulformen. Es ist nämlich:
\[f(z_\alpha)=\Delta^{-1}f(\zeta_\alpha) \tag{5}\]
eine zu \(F_{11}\) gehörende ganze Modulform \((-4)^{\text{ter}}\) Dimension, die eben deshalb auf diesem Polygon die Wertigkeit \(\frac{11}{3}\) besitzt und in den beiden fraglichen Punkten \(b\) je im Grade \(\frac{1}{3}\) verschwinden muss (\Go{de-f-II-364}{p. 364}). Die drei rückständigen Nullpunkte von \(f(z_\alpha)\) liegen zufolge unserer geometrischen Deduction notwendig in der Spitze \(\omega=i\infty\) des Polygons, und dieses wieder wird durch die Reihenentwicklung von \(f(\zeta_\alpha)\)\Sic{k378}, von welcher wir einige Glieder hier hersetzen:
\[f(z_\alpha)=4\left(\frac{2\pi}{\omega_2}\right)^4\left\{r^{\frac{3}{11}}+r^{\frac{4}{11}}+r^{\frac{5}{11}}-\frac{1-i\sqrt{11}}{2}r^{\frac{6}{11}}+\frac{1-i\sqrt{11}}{2}r^{\frac{7}{11}}+\cdots\right\}, \tag{6}\]
unmittelbar bestätigt. Bei dieser günstigen Lage der Nullpunkte von \(f\) dürfen wir übrigens erwarten, dass die Gleichung elften Grades, durch welche \(f(z_\alpha)\) an \(g_2\), \(g_3\) gebunden ist, hervorragend einfach ausfällt; wir werden das weiter unten in der That bestätigt finden.~---

An die zweite Potenzsumme der \(y\) reihen wir jetzt die \emph{dritte} und schreiben des näheren:
\[-i\sqrt{11}(y_\infty^3+y_0^3+y_1^3+\cdots+y_4^3)=g(\zeta_\alpha). \tag{7}\]
Es ist dann im \(R_4\) durch \(g=0\) ein Raum dritten Grades dargestellt, der, da er die \(C_{20}\) der \(\zeta_\alpha\) nicht enthalten kann, die Curve in 60, bezüglich der \(G_{60}\) äquivalenten, Punkten schneidet. Mit dem in Rede stehenden Raum \(g=0\) combinieren wir jetzt den durch (1) \Go{de-f-II-416}{p. 416} gelieferten cubischen Raum und haben dann in:
\[\varkappa_1g(\zeta_\alpha)+\varkappa_2\Phi(\zeta_\alpha)=0 \tag{8}\]
gleich ein ganzes Büschel von Räumen derselben Art. Dabei kommt dann in Betracht, dass \(\Phi\) und \(g\), wie man leicht beweist, auf dem Polygon nicht identisch sind; eben deshalb wird das Büschel (8) auf der \(C_{20}\) ein System von 60 Punkten ausschneiden, dem den wechselnden Werten des Parameters \(\varkappa_1:\varkappa_2\) entsprechend gerade eine einfache Beweglichkeit zukommt. Zur Vereinfachung des Ausdrucks von \(g\) in \(\zeta_\alpha\) ersetzen wir \(g=0\) durch denjenigen Raum \(h=0\) aus der Reihe (8), in dessen Gleichungsform die Glieder \(\zeta_\alpha^2\zeta_{3\alpha}\) von \(\Phi\) gerade ausgefallen sind. Man findet für das so gemeinte \(h(\zeta\ )\)\Sic{k253} den expliciten Ausdruck:
\[\begin{aligned} h(\zeta_\alpha)=\sum_\alpha\Bigl\{&\zeta_\alpha^3+3\zeta_\alpha\zeta_{5\alpha}(\zeta_\alpha-\zeta_{4\alpha}) \\ &+\frac{1+i\sqrt{11}}{2}\zeta_\alpha(\zeta_\alpha\zeta_{4\alpha}-\zeta_{4\alpha}\zeta_{9\alpha}-2\zeta_{9\alpha}\zeta_\alpha)\Bigr\}. \end{aligned} \tag{9}\] \NFolio{II}{425}Hiermit wird zugleich evident, was bislang noch nicht gezeigt war, \emph{dass die dritte Potenzsumme \((7)\) in den \(\zeta_\alpha\) nicht identisch verschwindet.}

Nach Einführung von \(h\) setzen wir nun die Gleichung für das Büschel (8) von Räumen dritter Ordnung in die Gestalt:
\[h(\zeta_\alpha)+\tau\Phi(\zeta_\alpha)=0. \tag{10}\]
Da aber von den Schnittpunkten der \(C_{20}\) der \(\zeta_\alpha\) mit dem Raume (10) bei jedem stehenden Wert \(\tau\) nur ein \emph{einzelner} auf denjenigen Teil der Curve \(C_{20}\) entfällt, welcher als Abbildung des Polygons \(F_{11}\) anzusehen ist, \emph{so haben wir umgekehrt in der zur \(\Gamma_{11}\) gehörenden Modulfunction:}
\[\tau(\omega)=-\frac{h(\zeta_\alpha)}{\Phi(\zeta_\alpha)}=-\frac{h(z_\alpha)}{\Phi(z_\alpha)} \tag{11}\]
\emph{oder anders geschrieben in:}
\[\tau(\omega)=-\frac{h(\zeta_\alpha)}{8\Delta^2}=-\frac{h(z_\alpha)}{8\sqrt{\Delta}} \tag{12}\]
\emph{einen Hauptmodul für diese Gruppe \(\Gamma_{11}\) des Geschlechtes \(p=0\).}

Dieses Ergebnis wird durch die formentheoretische Betrachtung unmittelbar bestätigt. Man hat als Anfangsglieder der Reihenentwicklung für \(h(z_\alpha)\):
\[\begin{aligned} h(z_\alpha)=-8\left(\frac{2\pi}{\omega_2}\right)^6r^{\frac{9}{22}}\Bigl\{&1+*+\frac{1+i\sqrt{11}}{2}r^{\frac{2}{11}}+2r^{\frac{3}{11}} \\ &+\frac{1+i\sqrt{11}}{2}r^{\frac{4}{11}}+\cdots\Bigr\}, \end{aligned} \tag{13}\]
so dass die \(\frac{11}{2}\)-wertige Modulform \(h(z_\alpha)\) im Innern des Polygons \(F_{11}\) nur noch \emph{einen einfachen} Nullpunkt haben kann. Bei \(\omega=i\infty\) berechnet man übrigens für \(\tau(\omega)\) die Annäherung:
\[\lim_{\omega=i\infty}\tau(\omega)=r^{\frac{1}{11}},\text{\Sic{k254}} \tag{14}\]
so dass der Unstetigkeitspunkt von \(\tau(\omega)\) in der Spitze \(\omega=i\infty\) des Polygons gelegen ist.

Zwischen den Modulformen \(f(\zeta_\alpha)\), \(h(\zeta_\alpha)\) und der Function \(\tau\) der \(\Gamma_{11}\) bestehen zwei bemerkenswerte algebraische Relationen, deren erste wir in der folgenden Art ableiten: Es ist der Quotient von \(f^3(z_\alpha)\) und \(\Delta\) offenbar eine zweiwertige Modulfunction der \(\Gamma_{11}\), deren Nullpunkte die beiden Ausnahmepunkte \(b\) von \(F_{11}\) sind, während der fragliche Quotient bei \(\omega=i\infty\) gleich \(64\tau^2\) wird. Also folgt der Ansatz:
\[\frac{f^3(z_\alpha)}{\Delta}=64\tau^2+8a\tau+b,\]
den wir sofort auch in die homogene Form umrechnen:
\[f^3(z_\alpha)=h^2(z_\alpha)-a\cdot\sqrt{\Delta}\cdot h(z_\alpha)+b\cdot\Delta.\] \NFolio{II}{426}Die Bestimmung der beiden Zahlen \(a\), \(b\) geschieht durch Einsetzen der Entwicklungen (6) und (13) in der üblichen Weise, wobei man für \(\sqrt{\Delta}\) nur das Anfangsglied \(\left(\frac{2\pi}{\omega_2}\right)^6r^{\frac{1}{2}}\) braucht. \emph{Wir finden dergestalt die nachfolgende explicite Form der fraglichen Relation:}
\[\left\{\begin{aligned} f^3(z_\alpha)&=h^2(z_\alpha)+24\sqrt{\Delta}\,h(z_\alpha)+64(5-i\sqrt{11})\Delta, \\ \frac{f^3(z_\alpha)}{64\Delta}&=\tau^2+3\tau+(5-i\sqrt{11}). \end{aligned}\right.\text{\Sic{k379}} \tag{15}\]
\emph{Durch Nullsetzen der rechten Seite letzterer Gleichung entspringen vermittelst Auflösung die Werte \(\tau\) in den beiden Ausnahmepunkten \(b\) von \(F_{11}\).}

Auf der anderen Seite besitzen wir im Quotienten von \(g_2\) und \(f(z_\alpha)\) eine dreiwertige Modulfunction der \(\Gamma_{11}\), deren Nullpunkte die drei rückständigen Punkte \(b\) von \(F_{11}\) sind, während die Unstetigkeitspunkte bei \(\omega=i\infty\) vereint liegen. Man hat hier die Ansätze:
\[\begin{gathered} \frac{48g_2}{f(z_\alpha)}=\tau^3+\frac{\alpha}{8}\tau^2+\frac{\beta}{64}\tau+\frac{\gamma}{512}, \\ -3\cdot 2^{13}g_2\Delta\sqrt{\Delta}=f\{h^3-\alpha\cdot\sqrt{\Delta}\,h^2+\beta\cdot\Delta h-\gamma\cdot\Delta\sqrt{\Delta}\}. \end{gathered}\]
Die Zahlen \(\alpha\), \(\beta\), \(\gamma\) bestimmen wir wieder vermittelst der Reihenentwicklungen \emph{und finden solcherweise als explicite Gestalt der neuen Relation:}
\[\left\{\begin{aligned} -3\cdot 2^{13}g_2\Delta\sqrt{\Delta}&=f\{h^3+8\sqrt{\Delta}\,h^2-96(1+i\sqrt{11})\Delta h \\ &\quad-256(7-i\sqrt{11})\Delta\sqrt{\Delta}\}, \\ \frac{48g_2}{f(z_\alpha)}&=\tau^3-\tau^2-\frac{3+3i\sqrt{11}}{2}\tau-\frac{7-i\sqrt{11}}{2}. \end{aligned}\right.\text{\Sic{k380}} \tag{16}\]
Dabei sind auch in der ersten dieser beiden Gleichungen als Argumente von \(f\) und \(h\) die \(z_\alpha\) gedacht; \emph{durch Nullsetzen der rechten Seite der letzteren Gleichung entspringen vermittelst Auflösung die numerischen Werte von \(\tau\) in jenen drei Punkten \(b\) von \(F_{11}\), welche durch die rechte Seite von \((15)\) noch nicht mit erledigt waren.}

\SecHead{\SecMark{2-5-5-s8}{§ 8. Die beiden Resolventen elften Grades in functionentheoretischer und formentheoretischer Gestalt}}{§ 8.}{Die beiden Resolventen elften Grades in functionentheoretischer und formentheoretischer Gestalt.}
Durch die eben ausgeführten Rechnungen ist die Aufstellung der beiden Resolventen elften Grades bereits implicite mit erledigt. Aus der Verzweigung der Riemann'schen Fläche \(F_{11}\) setzen wir nämlich unter Rücksicht auf (14) \Go{de-2-5-5-s7}{§ 7} für die Relation zwischen dem Hauptmodul \(\tau\) und \(J\) die Gestalt an:
\NFolio{II}{427}\[\begin{aligned} J:J-1:1&=(\tau^2+a\tau+b)(\tau^3+c\tau^2+d\tau+e)^3 \\ &:(\tau^3+\alpha\tau^2+\beta\tau+\gamma)(\tau^4+\delta\tau^3+\varepsilon\tau^2+\zeta\tau+\eta)^2 \\ &:1728. \end{aligned}\FnM\]\FnT{Eben dieser Ansatz würde natürlich auch bei allen jenen Nichtcongruenzmoduln zur Geltung kommen, welche den am Schlusse von § 6 gemeinten Untergruppen \(\Gamma_{11}\) zugehören.}
Hier aber ist der quadratische Factor des ersten Gliedes rechter Hand nichts anderes als die rechte Seite der Gleichung (15) \Go{de-2-5-5-s7}{§ 7}, während der dreifach zählende cubische Factor dieses Gliedes direct mit der rechten Seite der Gleichung (16) identisch ist. Das Mittelglied auf der rechten Seite des eben aufgeschriebenen Ansatzes ergiebt sich nun aus den beiden anderen Gliedern vermöge einer elementaren Rechnung: \emph{Man erhält so als fertige functionentheoretische Gestalt der einen Resolvente elften Grades:}
\[\begin{aligned} J:J-1:1&=(\tau^2+3\tau+5-i\sqrt{11})\left(\tau^3-\tau^2-\frac{3+3i\sqrt{11}}{2}\tau-\frac{7-i\sqrt{11}}{2}\right)^3 \\ &:\left(\tau^3-4\tau^2+\frac{7-5i\sqrt{11}}{2}\tau-4+6i\sqrt{11}\right)\Bigl(\tau^4+2\tau^3 \\ &\quad+\frac{3-3i\sqrt{11}}{2}\tau^2-(5+i\sqrt{11})\tau-\frac{15+3i\sqrt{11}}{2}\Bigr)^2 \\ &:1728. \end{aligned} \tag{1}\]

Von hier aus gewinnen wir die andere Resolvente elften Grades einfach dadurch, \emph{dass wir allenthalben das Vorzeichen der Quadratwurzel \(\sqrt{11}\) umkehren.} Da nämlich \(-1\) quadratischer Nichtrest von 11 ist, so wird beim Ersatz von \(\varepsilon\) durch \(\varepsilon^\nu\) mit einem Nichtrest \(\nu\) die \(G_{660}\) der \(\zeta_\alpha\)-Substitutionen derart isomorph auf sich selbst bezogen, dass das eine System der Untergruppen \(G_{60}\) in das andere übergeht\Fn{Es kommen hierbei die in I \Go{de-f-I-427}{p. 427} ff. begründeten Sätze über die Gleichberechtigung der Substitutionen \(S\), \(S^2\), \(S^3\), \(\ldots\) in Anwendung.}. Da aber bei diesem Ersatz des \(\varepsilon\) die Irrationalität \(i\sqrt{11}\) das Zeichen wechselt, so ergiebt sich die ausgesprochene Behauptung unmittelbar.

Als Wurzel einer \emph{formentheoretischen Resolvente} 11\textsuperscript{ten} Grades ist, wie wir schon bemerkten, die Modulform \((-4)^{\text{ter}}\) Dimension \(f(z_\alpha)\) besonders geeignet. Zur Vereinfachung der Zahlencoefficienten setze man \(f(z_\alpha)\) mit \(4x(\omega_1, \omega_2)\) identisch und folgere für diese ganze Modulform \(x\) aus (15) und (16) \Go{de-2-5-5-s7}{§ 7} die beiden Gleichungen:
\[\begin{aligned} x^3&=\Delta(\tau^2+3\tau+5-i\sqrt{11}), \\ 12g_2&=x\left(\tau^3-\tau^2-\frac{3+3i\sqrt{11}}{2}\tau-\frac{7-i\sqrt{11}}{2}\right). \end{aligned}\] \NFolio{II}{428}\emph{Durch Elimination des \(\tau\) aus diesen beiden Gleichungen entspringt als einfachste formentheoretische Gestalt der einen Resolvente elften Grades:}
\[\begin{aligned} &x^{11}-22\Delta\cdot x^8+11(9+2i\sqrt{11})\Delta^2\cdot x^5-11\cdot 12g_2\Delta^2\cdot x^4 \\ &\quad+88i\sqrt{11}\,\Delta^3\cdot x^2+11(3-i\sqrt{11})\cdot 6g_2\Delta^3\cdot x-144g_2^2\Delta^3=0. \end{aligned} \tag{2}\]
Die andere formentheoretische Resolvente entsteht aus (2) einfach wieder durch Zeichenwechsel der Wurzel \(\sqrt{11}\). Natürlich hätte man die Gleichung (2) auch nach formentheoretischem Ansatz vermittelst der Reihenentwicklung (6) \Go{de-2-5-5-s7}{§ 7} ableiten können.

Wir haben hier erneut eine lehrreiche Gelegenheit, die von uns häufig betonte Prävalenz der ersten Stufe in der Transformationstheorie vor den übrigen zu beobachten. Es war ja natürlich dem Herkommen gemäss, dass man früher die von Galois entdeckten besonderen Resolventen fünften, siebenten und elften Grades im Anschluss an die \Name{Jacobi}'schen Modulargleichungen der betreffenden Grade zu realisieren suchte, welch' letztere in der That dieselbe Monodromiegruppe besitzen, wie die Gleichungen \(f(J', J)=0\). Eben dieses war der Zielpunkt der eingehenden Untersuchungen \Name{Hermite}'s\Fn{\emph{Sur la théorie des équations modulaires}, Paris 1859 (Comptes Rendus t. 49).}, dessen Ansatz jedoch viel zu umfänglich war, als dass die volle Durchbildung desselben im Bereich der „wirklichen Durchführbarkeit“ gelegen hätte\Fn{In der That sind denn auch in der Hermite'schen Gleichung noch 27 numerische Constanten unberechnet geblieben.}. Auch hier gelang es erst dadurch, dass Hr. \Name{Klein} die Transformationstheorie systematisch an die \emph{erste} Stufe knüpfte und zugleich vermöge der Riemann'schen Principien sich stets die einfachsten Functionen eines gerade vorliegenden algebraischen Gebildes verschaffte, die Resolvente elften Grades in ihren einfachsten Gestalten (1) und (2) wirklich herzustellen.~---

Für das gegenseitige Verhältnis der beiden formentheoretischen Resolventen elften Grades (2) gelten übrigens dieselben Sätze, die wir an analoger Stelle bei den Resolventen 7\textsuperscript{ten} Grades 7\textsuperscript{ter} Stufe entwickelten: \emph{Die Wurzeln der einen Resolvente sind lineare Functionen der Wurzeln der anderen Resolvente.} Unterscheiden wir nämlich die verschiedenen Wurzeln von (2) durch untere Indices \(\nu\) und benennen ihnen gegenüber die Wurzeln der anderen Resolvente \(y_\nu\), so ist nach (4) \Go{de-f-II-423}{p. 423}:
\[4x_\nu=\sum_\alpha\varepsilon^{\nu\alpha^2}(z_\alpha^2-z_{3\alpha}z_{9\alpha})-\frac{1-i\sqrt{11}}{2}\sum_\alpha\varepsilon^{-\nu\alpha^2}z_{4\alpha}z_{9\alpha}, \tag{3}\]
\[4y_\nu=\sum_\alpha\varepsilon^{\nu\alpha^2}(z_\alpha^2-z_{3\alpha}z_{9\alpha})-\frac{1+i\sqrt{11}}{2}\sum_\alpha\varepsilon^{-\nu\alpha^2}z_{4\alpha}z_{9\alpha}. \tag{4}\] \NFolio{II}{429}Durch Inversion der elf Gleichungen (3) folgt:
\[z_\alpha^2-z_{3\alpha}z_{9\alpha}=\frac{4}{11}\cdot\sum_{\nu=0}^{10}\varepsilon^{-\nu\alpha^2}x_\nu,\quad \frac{-1+i\sqrt{11}}{2}\cdot z_{4\alpha}z_{9\alpha}=\frac{4}{11}\cdot\sum_{\nu=0}^{10}\varepsilon^{\nu\alpha^2}x_\nu; \tag{5}\]
durch Substitution dieser Ausdrücke für die zweigliedrigen \(z_\alpha\)-Verbindungen in (4) entspringen die Darstellungen von \(y_\nu\) durch die \(x\). Da die Summe der elf \(x_\nu\) identisch verschwindet, so lässt sich die Darstellung des einzelnen \(y_\nu\) in der beabsichtigten Gestalt noch in \(\infty^1\) Weise treffen. Besonders einfach sind die Formeln:
\[-\frac{1-i\sqrt{11}}{2}y_\nu=x_{\nu+1}+x_{\nu+3}+x_{\nu+9}+x_{\nu+5}+x_{\nu+4}, \tag{6}\]
welche offenbar den Formeln (8) in I \Go{de-f-I-759}{p. 759} völlig gleichgebildet sind; es reihen sich ihnen die nachfolgenden Darstellungen der \(x\) durch die \(y\) an:
\[-\frac{1+i\sqrt{11}}{2}x_\nu=y_{\nu+2}+y_{\nu+6}+y_{\nu+7}+y_{\nu+8}+y_{\nu+10}, \tag{7}\]
so dass auch betreffs des\Sic{k255} unteren Indices in (6) und (7) dieselbe Gesetzmässigkeit herrscht, die wir l. c. bei \(n=7\) vorfanden.

\SecHead{\SecMark{2-5-5-s9}{§ 9. Das Transformationspolygon elfter Ordnung vom Geschlechte p=1}}{§ 9.}{Das Transformationspolygon elfter Ordnung vom Geschlechte \(p=1\).}
Eine erschöpfende Behandlung der elften Stufe würde an gegenwärtiger Stelle die Untersuchung der zu \(n=11\) gehörenden Modulsysteme \((-1)^{\text{ter}}\) Dimension \(\mathsf{A}_\alpha\) anzureihen haben. Solcher Systeme aber werden uns von Kap. 3 (\Go{de-f-II-354}{p. 354} ff.) im ganzen \emph{zwei} geliefert, und ihnen würde sich die Untersuchung der Resolvente 12\textsuperscript{ten} Grades dann wieder naturgemäss anschliessen lassen, gerade wie wir voraufgehend die Resolventen 11\textsuperscript{ten} Grades an die \(z_\alpha\) knüpften. Inzwischen sei es erlaubt, hier unmittelbar zur Betrachtung der Resolvente 12\textsuperscript{ten} Grades bez. zur Betrachtung der ihr zugehörigen Riemann'schen Fläche \(F_{12}\) vorzugehen; wir werden dann weiter unten noch bei passender Gelegenheit, wenn auch nur ganz beiläufig, auf die beiden Systeme der \(\mathsf{A}_\alpha\) kurz zu sprechen kommen.

Die eben gemeinte Riemann'sche Fläche \(F_{12}\) wird uns durch die zwölf gleichberechtigten Untergruppen \(\Gamma_{12}\) des Index 12 geliefert, welche von den halbmetacyclischen Untergruppen der \(G_{660}\) herrühren. Eine unter ihnen ist arithmetisch durch die Congruenz \(\gamma\equiv 0\Mod{11}\) definiert, und das ihr zugehörige Polygon \(F_{12}\) nennen wir, wie gewohnt, \emph{Transformationspolygon elfter Ordnung}. Dasselbe ist bezüglich seiner Gestalt oben (Kap. 2 des vor. Abschn.) ausführlich charakterisiert und \NFolio{II}{430}hat bekanntlich (cf. \Go{de-f-II-52}{p. 52}) das Geschlecht \(p=1\); demzufolge muss sich dieses Polygon durch teilweises Zusammenfügen seiner auf einander bezogenen Kanten zu einem einfach bedeckten Parallelogramm umgestalten lassen, dessen je zwei gegenüberliegende Seiten einander zuzuordnen sind. Wir brauchen diese Operation hier nicht explicite durchzuführen, da wir ohnedies schon über die Verzweigung der Fläche \(F_{12}\) orientiert sind (cf. \Go{de-f-II-50}{p. 50} u. f.); übrigens sehe man die \Go{de-f-II-43}{p. 43} genannte Abhandlung von Hrn. \Name{Papperitz}, wo man auf der ersten der beigegebenen Tafeln das fragliche Periodenparallelogramm dargestellt findet.

Das Transformationspolygon wird nun durch die Substitution:
\[W(\omega)=-\frac{1}{11\omega} \tag{1}\]
in sich übergeführt, wie solches oben bereits ausführlich erläutert wurde. Durch Zusatz der Operation (1) wird demnach die \(\Gamma_{12}\) auf eine Gruppe \(\Gamma_6'\) erweitert, in welcher \(\Gamma_{12}\) eine ausgezeichnete Untergruppe des Index zwei ist; natürlich ist diese \(\Gamma_6'\) nicht mehr Untergruppe der Modulgruppe, und wir wollen an diesen Umstand immer durch den oberen Index bei \(\Gamma_6'\) erinnern. Das zu \(\Gamma_6'\) gehörende Polygon \(F_6'\) entsteht durch Hälftung aus \(F_{12}\), und unsere ganze Entwicklung gründet sich nun auf die wichtige Thatsache, \emph{dass das Polygon \(F_6'\) zum Geschlechte \(p=0\) gehört.}

Es stellt sich nämlich die Transformation \(W\) vermöge des Integrals erster Gattung \(u\) der \(\Gamma_{12}\) notwendig in der Gestalt:
\[u'=-u+c \tag{2}\]
dar, da die Substitution \(\omega'=W(\omega)\) die Periode \emph{zwei} aufweist und andrerseits auf der imaginären \(\omega\)-Axe, wie man leicht überblickt, einen Fixpunkt besitzt. Man wolle aber \(u\) gleich so wählen, dass die Constante \(c\) in (2) mit Null identisch ist, worauf sich die Fixpunkte der Substitution \(W\) in der \(u\)-Ebene mit Hülfe ganzzahliger \(\lambda\), \(\mu\) einfach in der Gestalt:
\[u_0=\frac{\lambda\omega_1+\mu\omega_2}{2} \tag{3}\]
darstellen; hier sind in (3) und sogleich in (4) mit \(\omega_1\), \(\omega_2\) vorübergehend die beiden Perioden gemeint, welche das vorliegende elliptische Gebilde besitzt. \Go{de-fig-2-008}{Figur 8} soll uns schematisch die Abbilder der Polygone \(F_{12}\) und \(F_6'\) andeuten; ersteres überträgt sich in das grosse, um den Nullpunkt der \(u\)-Ebene symmetrisch angeordnete Parallelogramm (dessen gegenüberliegende Seiten einander zuzuordnen sind), \(F_6'\) liefert die obere \NFolio{II}{431}(schraffierte) Hälfte. Die Grenzlinien dieses schraffierten Bereiches sind dabei durch die Substitutionen:
\[v_1(u)=-u,\quad v_2(u)=-u+\omega_1,\quad v_3(u)=u+\omega_2 \tag{4}\]
einander zugeordnet, deren Wirkung z. T. in \Go{de-fig-2-008}{Fig. 8} angedeutet ist. Da ist nun unmittelbar evident, dass wir es mit einem Fundamentalbereich des Geschlechtes \(p=0\) zu thun haben, und das Gleiche muss dann natürlich auch zufolge der conformen Abbildung vom ursprünglichen Polygon \(F_6'\) der \(\omega\)-Halbebene gelten.

\Figure{2-008}{Fig.~8.}
Bildet man jetzt \(F_6'\) durch eine zugehörige einwertige Function auf eine complexe Ebene ab, so wird sich über derselben \(F_{12}\) \emph{als zweiblättrige Riemann'sche Fläche} anordnen lassen. Die \emph{vier} dabei auftretenden Verzweigungspunkte entsprechen natürlich den Fixpunkten (3) der Substitution \(W\) und haben als solche nach \Go{de-f-II-189}{p. 189} eine interessante zahlentheoretische Bedeutung: sie werden nämlich in der \(\omega\)-Helbebene\Sic{k256} die repräsentierenden Punkte für die ursprünglichen Formclassen der negativen Determinanten \(D=-11\) und \(D=-44\) liefern. Thatsächlich finden wir denn auch nach I \Go{de-f-I-250}{p. 250} an reducierten ursprünglichen Formen \((P, Q, R)\) für \(D=-11\) nur die \emph{eine:}
\[(1, 1, 3)\text{ mit }\omega=\frac{-1+i\sqrt{11}}{2}\]
als repräsentierenden Punkt, sowie für \(D=-44\) die \emph{drei:}
\[\begin{gathered} (1, 0, 11)\text{ mit }\omega=i\sqrt{11}, \\ (3, \pm 2, 4)\text{ mit }\omega=\frac{\mp 1+i\sqrt{11}}{3} \end{gathered}\]
als repräsentierenden Punkten.

\SecHead{\SecMark{2-5-5-s10}{§ 10. Die beiden zum Polygon F₁₂ adjungierten einwertigen Modulformen A, B und die zweiwertige Function τ(ω)}}{§ 10.}{Die beiden zum Polygon \(F_{12}\) adjungierten einwertigen Modulformen \(\mathsf{A}\), \(\mathsf{B}\) und die zweiwertige Function \(\tau(\omega)\).}
Eine dem Polygon \(F_{12}\) \emph{adjungierte Modulform \((-1)^{\text{ster}}\) Dimension} wird auf demselben die Wertigkeit 1 haben. Die beiden im Anfang des vorigen Paragraphen erwähnten Systeme der \(\mathsf{A}_\alpha\) liefern uns nun in ihren beiden ersten Gliedern \(\mathsf{A}_0\) \emph{zwei} derartige Modulformen, die wir hier gleich durch die besonderen Bezeichnungen \(\mathsf{A}\), \(\mathsf{B}\) von einander unterscheiden wollen. Die Modulform \(\mathsf{A}(\omega_1, \omega_2)\) sei jene, welche uns von dem System (7) \Go{de-f-II-332}{p. 332} für \(n=11\) und \(\alpha=0\) geliefert wird; wir haben also nach leichter Umsetzung der damaligen Formel:
\[\mathsf{A}=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}(-1)^{\frac{\xi+\eta}{2}}r^{\frac{\xi^2+11\eta^2}{24}},\quad \xi\equiv\eta\equiv\pm 1\Mod{6}, \tag{1}\]
summiert über alle der beigefügten Congruenz genügenden Zahlenpaare. \NFolio{II}{432}Die Modulform \(\mathsf{B}(\omega_1, \omega_2)\) wird uns von (2) \Go{de-f-II-355}{p. 355} geliefert, und wir haben als einfachste Darstellung derselben:
\[\mathsf{B}=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}r^{\xi^2+\xi\eta+3\eta^2}, \tag{2}\]
summiert über alle Paare ganzer Zahlen \(\xi\), \(\eta\). Als Anfangsglieder für die nach ansteigenden Potenzen angeordneten Reihen (1) und (2) finden wir:
\[\mathsf{A}=\frac{2\pi}{\omega_2}r^{\frac{1}{2}}(1-r-r^2+r^5+r^7-r^{11}\cdots), \tag{3}\]
\[\mathsf{B}=\frac{2\pi}{\omega_2}(1+2r+4r^3+2r^4+4r^5\cdots). \tag{4}\]

Da das Polygon \(F_{12}\) Ausnahmepunkte \(a\), \(b\) nicht aufweist (cf. \Go{de-f-II-52}{p. 52}), so wird \(\mathsf{B}\) in einem im Innern von \(F_{12}\) gelegenen Punkte in der Ordnung 1 verschwinden. \(\mathsf{A}\) verschwindet demgegenüber in der Spitze \(\omega=i\infty\) von der Ordnung \(\frac{1}{2}\) und muss somit in der anderen Polygonspitze \(\omega=0\) in eben dieser Ordnung zu Null werden. Sonstige Nullpunkte treten für unsere beiden Moduln aber nicht auf. \(\mathsf{A}\) und \(\mathsf{B}\) werden nun durch die homogenen Operationen der \(\Gamma_{12}\) nur bis aufs Zeichen in sich transformiert, \emph{so dass erst ihre Quadrate im absoluten Sinne zu \(F_{12}\) gehören;} merken wir uns für die letzteren gleich die Anfangsterme:
\[\mathsf{A}^2=\left(\frac{2\pi}{\omega_2}\right)^2\{*+r-2r^2-r^3+2r^4+r^5-\cdots\}, \tag{5}\]
\[\mathsf{B}^2=\left(\frac{2\pi}{\omega_2}\right)^2\{1+4r+4r^2+8r^3+20r^4+16r^5+\cdots\}. \tag{6}\]

Bei dieser Sachlage gewinnen wir \emph{eine zum Polygon \(F_{12}\) des Geschlechtes \(p=1\) gehörende zweiwertige Modulfunction} in dem Quotienten:
\[\tau(\omega)=\frac{\mathsf{A}^2}{\mathsf{B}^2}; \tag{7}\]
\emph{dieselbe wird in den beiden Polygonspitzen je einfach verschwinden, dagegen in einem gewissen Punkte im Innern des Polygons doppelt unendlich.}

Die Lage dieses letzteren Punktes (nämlich des Nullpunktes von \(\mathsf{B}\)) lässt sich nun auf \(F_{12}\) leicht noch näher umgrenzen. Die Nullpunkte von \(\tau\) werden durch die Substitution \(W\), wie wir wissen, permutiert. Der Zähler von \(\tau\), als Function des oben fixierten Integrals \(u\) aufgefasst, weist also die Residuensumme Null auf (cf. I \Go{de-f-I-157}{p. 157}). Da ein Gleiches von der Residuensumme des Nenners gelten muss, \emph{so ist der Nullpunkt von \(\mathsf{B}\) offenbar einer der vier Fixpunkte der Operation \(W\).} Um jetzt weiter zu entscheiden, in welchem unter diesen vier Fixpunkten \(\mathsf{B}\) verschwindet, bemerken wir erstlich, dass er jedenfalls nicht \NFolio{II}{433}der auf der imaginären \(\omega\)-Axe gelegene sein kann. Benennen wir nämlich die in der Klammer von (6\Sic{k381}) stehende Potenzreihe, die übrigens auf der imaginären \(\omega\)-Axe überall reelle Werte besitzt, der Kürze halber durch \(\mathsf{B}_0\), so lässt sich zeigen, dass \(\mathsf{B}_0\) auf dieser Axe einen Zeichenwechsel nicht erleidet und also auch nicht verschwinden kann. Es gilt nämlich für hinreichend kleine \(\omega_2\) (d. i. in der Nähe der Spitze \(\omega=i\infty\)) näherungsweise die Formel\Fn{Dieselbe ist eine unmittelbare Folge aus dem Verhalten des hier in Betracht kommenden Modulsystems \(\mathsf{B}_\alpha\) bei Ausübung der Substitution \(T\); man wolle nur bemerken, dass die Zahl \(p\) in unserem Falle gleich 2, d. h. gleich einem Nichtrest von 11 ist, und dass unter den sechs Moduln \(\mathsf{B}_\alpha\) nur der erste \(\mathsf{B}_0=\mathsf{B}\) in den Polygonspitzen endlich bleibt.}:
\[i\sqrt{11}\,\mathsf{B}(-\omega_2, \omega_1)=\mathsf{B}(\omega_1, \omega_2), \tag{8}\]
aus welcher wir sofort
\[\sqrt{11}\,\mathsf{B}_0\left(\frac{-1}{\omega}\right)=\left(\frac{\omega}{i}\right)\mathsf{B}_0(\omega)\]
als Näherungsformel für einen auf der imaginären Axe in der Nähe von \(\omega=i\infty\) gelegenen Punkt \(\omega\) ziehen. Mit der letzten Gleichung ist aber unsere Behauptung bestätigt, wenn man noch beachten will, dass \(\mathsf{B}\) als \emph{ein}wertige Modulform der \(\Gamma_{12}\) doch höchstens einen einzigen Zeichenwechsel auf der imaginären \(\omega\)-Axe erfahren kann. --- Da weiter \(\tau\) in den beiden von den Formclassen \((3, \pm 2, 4)\) herrührenden Fixpunkten conjugiert complexe Werte haben wird, so bleibt nur noch übrig, \emph{dass der Nullpunkt von \(\mathsf{B}\) auf dem Polygon \(F_{12}\) mit dem repräsentierenden Punkte der einen zu \(D=-11\) gehörenden Formclasse zusammenfällt.}

Für unsere weiterhin durchzuführenden Rechnungen müssen wir die Substitution \(W\) in die homogene Gestalt setzen:
\[(W)\quad \omega_1'=\frac{i\omega_2}{\sqrt{11}},\quad \omega_2'=\frac{\omega_1\sqrt{11}}{i} \tag{9}\]
und werden wiederholt von dem Umstande Gebrauch machen, \emph{dass auch die so definierte homogene Substitution \(W\) die Periode zwei besitzt.} Man wolle daraufhin gleich feststellen, wie die homogene Operation \(W\) auf die Formen \(\mathsf{A}\) und \(\mathsf{B}\) wirkt. Es werden sich jedenfalls \(\mathsf{A}\) wie \(\mathsf{B}\) nur um constante Factoren ändern können, da beide Male die Nullpunkte durch \(W\) in sich selbst übergeführt werden. Diese constanten Factoren können aber nur \(+1\) oder \(-1\) sein, da die Operation (9) die Periode zwei besitzt. Schreiben wir also den Ansatz:
\[\mathsf{A}\left(\frac{i\omega_2}{\sqrt{11}}, \frac{\omega_1\sqrt{11}}{i}\right)=\pm\mathsf{A}(\omega_1, \omega_2)\]
und entsprechend für \(\mathsf{B}\). Hier setze man nun die Specialwerte ein \NFolio{II}{434}\(\omega_1=i\), \(\omega_2=\sqrt{11}\), welche einen in der positiven Halbebene, und zwar auf der imaginären Axe, gelegenen Quotienten \(\omega\) liefern; wir gewinnen solchergestalt:
\[\mathsf{A}(i, \sqrt{11})=\pm\mathsf{A}(i, \sqrt{11}),\quad \mathsf{B}(i, \sqrt{11})=\pm\mathsf{B}(i, \sqrt{11}). \tag{10}\]
Nun erinnere man sich, dass auf der imaginären \(\omega\)-Axe im Innern der Halbebene weder \(\mathsf{A}\) noch \(\mathsf{B}\) einen Nullpunkt aufweist; in Formel (10) muss demnach beide Male das obere Zeichen gelten. Wir haben so das Resultat erzielt: \emph{Bei Ausübung der homogenen Substitution \(W\) geht jede der Formen \(\mathsf{A}\), \(\mathsf{B}\) unverändert in sich selbst über:}
\[\left\{\begin{aligned} \mathsf{A}\left(\frac{i\omega_2}{\sqrt{11}}, \frac{\omega_1\sqrt{11}}{i}\right)&=\mathsf{A}(\omega_1, \omega_2), \\ \mathsf{B}\left(\frac{i\omega_2}{\sqrt{11}}, \frac{\omega_1\sqrt{11}}{i}\right)&=\mathsf{B}(\omega_1, \omega_2). \end{aligned}\right. \tag{11}\]

Hieraus ergiebt sich endlich als eine unmittelbare Folgerung für die zweiwertige Function \(\tau(\omega)\), \emph{dass dieselbe gleichfalls durch \(W\) unverändert in sich transformiert wird:}
\[\tau\left(\frac{-1}{11\omega}\right)=\tau(\omega). \tag{12}\]
Man kann dieses Ergebnis auch dahin aussprechen, \emph{dass \(\tau(\omega)\) ein Hauptmodul der Gruppe \(\Gamma_6'\) des Geschlechtes \(p=0\) ist.} Hieran werden wir gleich weiter anzuknüpfen haben.

\SecHead{\SecMark{2-5-5-s11}{§ 11. Die zum Polygon F₁₂ gehörenden dreiwertigen Grössen E(ω₁, ω₂) und τ'(ω). Relation zwischen τ(ω) und τ'(ω)}}{§ 11.}{Die zum Polygon \(F_{12}\) gehörenden dreiwertigen Grössen \(\mathsf{E}(\omega_1, \omega_2)\) und \(\tau'(\omega)\). Relation zwischen \(\tau(\omega)\) und \(\tau'(\omega)\).}
Wenn wir den Nullpunkt von \(\mathsf{B}\) für das Integral erster Gattung \(u\) der \(F_{12}\) als untere Grenze wählen, so wird \(\tau(\omega)\), als Function von \(u\) betrachtet, entweder direct mit der Function \(\wp(u)\) identisch werden oder aber doch eine lineare ganze Function von \(\wp(u)\) sein. Wir wollen uns jetzt weiter eine Function \(\tau'(\omega)\) verschaffen, welche, in Abhängigkeit von \(u\) gedeutet, bis auf einen constanten Factor mit \(\wp'(u)\) identisch wird. Diese Function \(\tau'(\omega)\) wird auf \(F_{12}\) \emph{dreiwertig} sein, und die drei Nullpunkte werden in jenen drei Fixpunkten von \(W\) liegen, für welche \(\mathsf{B}\) von Null verschieden ist; ferner wird \(\tau'(\omega)\) im Nullpunkte von \(\mathsf{B}\) dreifach unendlich. Bei dieser Sachlage wird:
\[\mathsf{E}(\omega_1, \omega_2)=\tau'(\omega)\cdot\mathsf{B}^3(\omega_1, \omega_2) \tag{1}\]
eine zum Polygon \(F_{12}\) gehörende \emph{ganze} Modulform \((-3)^{\text{ter}}\) Dimension vorstellen, welche wir hernach mit \(\mathsf{A}\) und \(\mathsf{B}\) zu einem vollen Modulsystem der Gruppe \(\Gamma_{12}\) vereinen.

\NFolio{II}{435}Die explicite Gewinnung von \(\mathsf{E}\) und damit von \(\tau'\) basieren wir auf \emph{zwei unterschiedene Darstellungen des Integrals \(u\).} Wir wissen nämlich erstlich aus der \emph{algebraischen} Theorie der Gebilde des Geschlechtes 1, dass \(u\) darstellbar ist in der Gestalt:
\[u=\int\frac{d\tau}{\tau'}. \tag{2}\]
Andrerseits aber folgt auf \emph{transcendentem} Wege, dass auch:
\[u'=\int\mathsf{A}^2\cdot(\omega_1d\omega_2-\omega_2d\omega_1) \tag{3}\]
ein überall endliches Integral unserer Fläche \(F_{12}\) ergiebt; denn die in (3) dargestellte Grösse ist nur noch von \(\omega\) allein abhängig und besitzt, wie man in üblicher Weise zeigt, auf dem Polygon (dessen beide Spitzen eingeschlossen) keinerlei Unstetigkeitspunkte. Wir schliessen demnach auf die Identität:
\[\frac{d\tau}{\tau'}=-c\mathsf{A}^2\cdot(\omega_1d\omega_2-\omega_2d\omega_1)\]
und finden von hier aus unter Benutzung von (1) für \(\mathsf{E}\) den Ausdruck:
\[c\cdot\mathsf{E}(\omega_1, \omega_2)=\frac{\mathsf{B}^3\cdot d\tau}{\mathsf{A}^2\omega_2^2d\omega}. \tag{4}\]
In Anschluss an eine schon im vorigen Paragraphen gebrauchte Abkürzung sei
\[\mathsf{A}_0=\frac{\omega_2}{2\pi}\mathsf{A},\quad \mathsf{B}_0=\frac{\omega_2}{2\pi}\mathsf{B},\]
so dass \(\mathsf{A}_0\) und \(\mathsf{B}_0\) nur noch von \(r\) allein abhängen. Indem wir alsdann in (4) für \(\tau\) seinen Ausdruck in \(\mathsf{A}_0\) und \(\mathsf{B}_0\) eintragen, zugleich aber die numerische Constante \(c\) in zweckmässiger Weise wählen, entspringt durch Entwicklung der Gleichung (4) \emph{für die ganze Modulform \(\mathsf{E}(\omega_1, \omega_2)\) der Ausdruck, den wir als Definition von \(\mathsf{E}\) betrachten:}
\[\mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^32r\mathsf{A}_0^{-1}\cdot\left(\mathsf{B}_0\frac{d\mathsf{A}_0}{dr}-\mathsf{A}_0\frac{d\mathsf{B}_0}{dr}\right). \tag{5}\]

Es ist ein Leichtes, von hier aus einige \emph{Anfangsglieder der Potenzentwicklung von \(\mathsf{E}\) nach \(r\)} zu berechnen; wir finden in der That:
\[\mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^3\{1-4r-10r^2-40r^3-52r^4-104r^5\cdots\}. \tag{6}\]
Es genügt für unsere ferneren Zwecke, diese Anfangsterme von \(\mathsf{E}\) mitgeteilt zu haben, ohne dass wir allgemein ein analytisches Bildungsgesetz für diese Modulform entwickeln. Ob die Ansätze von \Go{de-f-II-355}{p. 355} ff., für die Dimension \((-3)\) specialisiert, auf unser \(\mathsf{E}\) führen oder nicht, wird man ja nachträglich, wenn man will, leicht entscheiden können.

\NFolio{II}{436}Nun wird das Quadrat der Modulfunction \(\tau'(\omega)\) eine ganze Function dritten Grades von \(\tau(\omega)\), wobei das Absolutglied im Ausdruck dieser ganzen Function gleich 1 ist, da bei \(\omega=i\infty\) \(\tau\) verschwindet, \(\tau'\) dagegen gleich 1 wird. Man hat also den Ansatz:
\[\tau'^2=1+a\tau+b\tau^2+c\tau^3. \tag{7}\]
Zur Berechnung der numerischen Factoren \(a\), \(b\), \(c\) tragen wir in (7) die Modulformen \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) ein, wodurch diese Gleichung übergeht in:
\[\mathsf{E}^2=\mathsf{B}^6+a\mathsf{B}^4\mathsf{A}^2+b\mathsf{B}^2\mathsf{A}^4+c\mathsf{A}^6. \tag{8}\]
Durch Einsetzung der Reihenentwicklungen (6), sowie (5) und (6) \Go{de-2-5-5-s10}{§ 10} bestimmt man leicht:
\[a=-20,\quad b=56,\quad c=-44.\FnM\]\FnT{Bei Rechnungen dieser Art wird man immer noch eine überzählige lineare Gleichung für die unbekannten Coefficienten entwickeln, vermöge deren man die berechneten Zahlwerte einer Controlle unterziehen kann.}
Also das Resultat: \emph{Zwischen den beiden Modulfunctionen \(\tau(\omega)\) und \(\tau'(\omega)\) besteht die cubische Relation des Geschlechtes \(p=1\):}
\[\tau'^2=1-20\tau+56\tau^2-44\tau^3, \tag{9}\]
\emph{die man auch in die homogene Gestalt setzen mag:}
\[\mathsf{E}^2-\mathsf{B}^6+20\mathsf{B}^4\mathsf{A}^2-56\mathsf{B}^2\mathsf{A}^4+44\mathsf{A}^6=0, \tag{10}\]
\emph{eine Gleichung, die für unser Gebilde \(p=1\) charakteristisch ist.}

Wir können dem erhaltenen Resultate auch die Wendung geben: \emph{Die beiden Grössen \(\tau(\omega)\), \(\tau'(\omega)\) liefern uns ein volles System von Modulfunctionen für die Untergruppe \(\Gamma_{12}\); dabei stellt sich die Transformation \(W\) der Fläche \(F_{12}\) in sich einfach durch Zeichenwechsel des \(\tau'\) bei unverändertem \(\tau\) dar.} Daraus folgt noch für \(\mathsf{E}\) unter Rücksicht auf (11) \Go{de-2-5-5-s10}{§ 10}:
\[\mathsf{E}\left(\frac{i\omega_2}{\sqrt{11}}, \frac{\omega_1\sqrt{11}}{i}\right)=-\mathsf{E}(\omega_1, \omega_2), \tag{11}\]
was man auch leicht am Ausdruck (4) von \(\mathsf{E}\) verificiert.

Man führe auch gleich noch die nachfolgende \emph{formentheoretische} Überlegung durch: Die quadratische Verbindung \((\varkappa_1\mathsf{A}^2+\varkappa_2\mathsf{B}^2)\) ist eine zum Polygon \(F_6'\) im absoluten Sinne gehörende Modulform der Dimension \(-2\), welche auf diesem Polygon nur einen einzigen, mit den \(\varkappa_i\) willkürlich beweglichen, Nullpunkt aufweist. Daraus folgt unmittelbar: \emph{Jede zu \(F_6'\) im absoluten Sinne gehörende ganze Modulform, die als solche eine gerade Dimension \(-2\nu\) aufweisen wird, ist eine rationale ganze homogene Function \(\nu^{\text{ten}}\) Grades von \(\mathsf{A}^2\) und \(\mathsf{B}^2\).} Dem gegenüber sind, um es zu wiederholen, \(\mathsf{A}\), \(\mathsf{B}\) und \(\mathsf{E}\) dem Polygon \(F_6'\) nur erst adjungiert. Sie besitzen auf \(F_6'\) die Wertigkeit \(\frac{1}{2}\), bez. \(\frac{1}{2}\), \(\frac{3}{2}\), und zwar \NFolio{II}{437}wird \(\mathsf{A}\) in der Polygonspitze \(\omega=i\infty\) in der Ordnung \(\frac{1}{2}\) zu Null, \(\mathsf{E}\) verschwindet je in der Ordnung \(\frac{1}{2}\) in jenen drei Polygonecken, welche den Formclassen \(D=-44\) zugehören, und \(\mathsf{B}\) endlich verschwindet von der Ordnung \(\frac{1}{2}\) in derjenigen Polygonecke von \(F_6'\), welche wir der einen Formclasse der Determinante \(D=-11\) zuzuweisen hatten. Diese Überlegungen gewinnen nun gleich eine fundamentale Bedeutung für unsere weiter folgenden Betrachtungen.

\SecHead{\SecMark{2-5-5-s12}{§ 12. Darstellung von g₂, g₃, √Δ und ihrer transformierten Werte g₂', g₃', √Δ' in E, A, B. Ausdruck für die functionentheoretische Resolvente 12ten Grades}}{§ 12.}{Darstellung von \(g_2\), \(g_3\), \(\sqrt{\Delta}\) und ihrer transformierten Werte \(g_2'\), \(g_3'\), \(\sqrt{\Delta'}\) in \(\mathsf{E}\), \(\mathsf{A}\), \(\mathsf{B}\). Ausdruck für die functionentheoretische Resolvente 12\textsuperscript{ten} Grades.}
Nachdem wir voraufgehend gelernt haben, die zur Untergruppe \(\Gamma_{12}\) gehörenden Functionen und Formen durch die einfachsten unter ihnen enthaltenen Grössen zu beherrschen, wenden wir uns unserem eigentlichen Ziele zu, nämlich einen functionentheoretischen Ausdruck für die \emph{Resolvente zwölften Grades} zu gewinnen. Unserer oft verwendeten Massnahme getreu werden wir diesen Ausdruck dadurch herstellen, dass wir \(J(\omega)\) im Modulsystem \(\tau\), \(\tau'\) rational darstellen. Indessen gehen wir auch hier wieder, wie schon in der Einleitung angedeutet, vorab einen formentheoretischen Weg, indem wir nämlich zuerst die Modulformen erster Stufe \(g_2\), \(g_3\) mit den Formen \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) der \(\Gamma_{12}\) in Beziehung setzen.

Sei \(g_k(\omega_1, \omega_2)\) eine der beiden Formen erster Stufe \(g_2\), \(g_3\), so wird \(g_k\) natürlich der \(\Gamma_{12}\) angehören; ein Gleiches gilt demnach auch von der Form:
\[g_k'(\omega_1, \omega_2)=g_k\left(\frac{i\omega_2}{\sqrt{11}}, \frac{\omega_1\sqrt{11}}{i}\right), \tag{1}\]
welche aus \(g_k\) durch Ausübung der Substitution \(W\) der Periode zwei entsteht. Diese Form \(g_k'\) ist, wie man bemerken wolle, nur ganz unwesentlich von der Form \(g_k(11\omega_1, \omega_2)\) verschieden, wie wir sie früher durch Transformation 11\textsuperscript{ter} Ordnung aus \(g_k\) herstellten. Wir haben nämlich, was man leicht bestätigt:
\[g_k'(\omega_1, \omega_2)=11^kg_k(11\omega_1, \omega_2).\text{\Sic{k382}}\]
Da \(W\) die Periode zwei hat, so wird eine erneute Anwendung der Operation \(W\) auf \(g_k'\) wiederum zu \(g_k\) zurückführen; daraus folgt sofort: \emph{Die Ausdrücke \((g_k'\pm g_k)\) sind ganze Modulformen der \(\Gamma_{12}\), welche bei Ausübung von \(W\) unverändert bleiben oder das Vorzeichen wechseln, je nachdem bei \((g_k'\pm g_k)\) das obere oder untere Zeichen genommen wird.} Hierauf gründen wir die Darstellung der \(g_2\), \(g_3\) in \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\), indem wir \NFolio{II}{438}die am Schlusse des vorigen Paragraphen entwickelten Sätze zur Anwendung bringen.

Da \(\tau'\) und \(\mathsf{B}^2\) absolut zur \(\Gamma_{12}\) gehören, so folgt aus (1) \Go{de-2-5-5-s11}{§ 11} das Gleiche für \(\mathsf{B}\mathsf{E}\), ein Product, welches gegenüber \(W\) Zeichenwechsel erfährt. Demnach sind:
\[\frac{g_2'-g_2}{\mathsf{B}\mathsf{E}}\text{ und }\frac{g_3'-g_3}{\mathsf{B}\mathsf{E}(\alpha\mathsf{A}^2+\beta\mathsf{B}^2)} \tag{2}\]
Modul\emph{functionen} der \(\Gamma_6'\), und als solche sind diese Grössen auch in der Umgebung der Nullpunkte von \(\mathsf{B}\) und \(\mathsf{E}\) \emph{auf der „Ebene“ \(F_6'\)} eindeutig. In jedem dieser vier Punkte muss also mit dem Nenner auch der einzelne Zähler (2) wenigstens in der Ordnung \(\frac{1}{2}\) verschwinden, so dass auch noch der Quotient von \(g_k'-g_k\) und \(\mathsf{B}\mathsf{E}\) eine \emph{ganze} Modulform der \(\Gamma_{12}\) vorstellt, welche aber nun gegenüber \(W\) absolut invariant ist und eben deshalb sich als ganze homogene Function von \(\mathsf{A}^2\) und \(\mathsf{B}^2\) darstellen lässt. Aus der Dimension in den \(\omega_1\), \(\omega_2\) ergiebt sich daraufhin unmittelbar der Ansatz:
\[g_2'-g_2=a\mathsf{B}\mathsf{E},\quad g_3'-g_3=\mathsf{B}\mathsf{E}(\alpha\mathsf{A}^2+\beta\mathsf{B}^2). \tag{3}\]

Noch directer erledigen sich die beiden Ausdrücke \(g_k'+g_k\); denn hier gilt offenbar der Ansatz:
\[\left\{\begin{aligned} g_2'+g_2&=b\mathsf{A}^4+c\mathsf{A}^2\mathsf{B}^2+d\mathsf{B}^4, \\ g_3'+g_3&=\gamma\mathsf{A}^6+\delta\mathsf{A}^4\mathsf{B}^2+\varepsilon\mathsf{A}^2\mathsf{B}^4+\zeta\mathsf{B}^6. \end{aligned}\right. \tag{4}\]

Zur Bestimmung der noch unbekannten numerischen Coefficienten trage man die Reihenentwicklungen ein; dabei genügen für \(g_2\) und \(g_3\) selbst unter Einschluss der überschüssigen (zur Controlle der Rechnung hinzugezogenen) Glieder folgende Anfangsterme:
\[\left\{\begin{aligned} 12\left(\frac{\omega_2}{2\pi}\right)^4g_2&=1+12\cdot 20(r+9r^2+28r^3+\cdots), \\ 216\left(\frac{\omega_2}{2\pi}\right)^6g_3&=1-14\cdot 36(r+33r^2+244r^3+1057r^4+\cdots). \end{aligned}\right. \tag{5}\]
Nachdem wir die Rechnung zu Ende geführt haben, bestimmen wir durch Combination der entspringenden Gleichungen \(g_k\) und \(g_k'\) einzeln. \emph{Als Ausdrücke für die Modulformen \(g_2\), \(g_3\) und ihre transformierten Werte \(g_2'\), \(g_3'\) in den Modulformen \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) der \(\Gamma_{12}\) ergeben sich solcherweise:}
\[12g_2,\ 12g_2'=2^5\cdot 11\mathsf{A}^4-2^4\cdot 23\mathsf{A}^2\mathsf{B}^2+61\mathsf{B}^4\mp 2^2\cdot 3\cdot 5\cdot\mathsf{B}\mathsf{E}, \tag{6}\]
\[\begin{aligned} 216g_3,\ 216g_3'&=7(2^3\cdot 11^2\mathsf{A}^6-2^6\cdot 3\cdot 11\mathsf{A}^4\mathsf{B}^2+2^4\cdot 3\cdot 23\mathsf{A}^2\mathsf{B}^4-5\cdot 19\mathsf{B}^6) \\ &\quad\mp 2\cdot 3^2\mathsf{B}\mathsf{E}(2^3\cdot 11\mathsf{A}^2-37\mathsf{B}^2). \end{aligned} \tag{7}\]
Dabei beziehen sich die oberen Zeichen immer auf die ursprünglichen Moduln, die unteren aber auf die transformierten.

\NFolio{II}{439}Um entsprechende Ausdrücke für \(\Delta\) und \(\Delta'\) zu gewinnen, betrachten wir \(\sqrt{\Delta}\) auf \(F_{12}\). Hierbei liegt der Nachdruck auf dem Umstande, \emph{dass \(\sqrt[12]{\Delta\Delta'}\) bis auf einen numerischen Factor mit \(\mathsf{A}^2\) übereinstimmt;} die betreffende Formel findet man weiter unten angegeben. Es folgt die Identität dieser beiden Modulformen einfach aus der gleichen Lage und Art ihrer Verschwindungspunkte auf \(F_{12}\), wie man leicht ins einzelne verfolgen wird\Fn{Man vgl. auch die nächstfolgenden Paragraphen sowie oben \Go{de-f-II-67}{p. 67} u. f.}. Demzufolge gehört \(\sqrt{\Delta\Delta'}\) im absoluten Sinne zu \(F_6'\), und es werden die beiden Formen \((\sqrt{\Delta'}\pm\sqrt{\Delta})\) diesem Polygon \(F_6'\) adjungiert sein. Man bilde nunmehr die beiden nachfolgenden Quotienten:
\[\frac{\sqrt{\Delta'}+\sqrt{\Delta}}{\mathsf{A}\mathsf{B}(a\mathsf{A}^4+b\mathsf{A}^2\mathsf{B}^2+c\mathsf{B}^4)},\quad \frac{\sqrt{\Delta'}-\sqrt{\Delta}}{\mathsf{A}\mathsf{E}(\alpha\mathsf{A}^2+\beta\mathsf{B}^2)}, \tag{8}\]
wobei die Coefficienten \(a\), \(b\), \(c\) und \(\alpha\), \(\beta\) vorab ganz beliebig gewählt sein mögen. Die Ausdrücke (8) stellen, wie man sieht, Modul\emph{functionen} dar, deren Quadrate absolut zur \(\Gamma_6'\) gehören, während sie als solche zufolge der früheren Formeln sowohl gegenüber \(S\) als \(W\) absolut invariant sind. Demnach muss z. B. \((\sqrt{\Delta'}-\sqrt{\Delta})\) bei der Lage und Art der Nullpunkte von \(\mathsf{A}\) und \(\mathsf{E}\) in der Spitze \(\omega=i\infty\) von \(F_6'\), sowie in den drei zu \(D=-44\) gehörenden Ecken von \(F_6'\) jeweils in einer der Ordnungen \(\frac{1}{2}\), \(\frac{3}{2}\), \(\frac{5}{2}\), \(\ldots\) (gemessen auf \(F_6'\)) verschwinden; dagegen wird \((\sqrt{\Delta'}-\sqrt{\Delta})\) in der zu \(D=-11\) gehörenden Polygonecke entweder endlich bleiben oder in ganzzahliger Ordnung auf \(F_6'\) verschwinden, da hier \(\mathsf{A}\) und \(\mathsf{E}\) selbst endlich und von Null verschieden sind. In sonstigen (gewöhnlichen) Punkten von \(F_6'\) wird der zweite Ausdruck (8) selbstverständlich nur in ganzzahliger Ordnung Null oder \(\infty\) werden können, da er doch eine Modulfunction darstellt. Indem wir also daran erinnern, dass \(F_6'\) zum Geschlechte \(p=0\) gehört, wird auf der geschlossenen Fläche \(F_6'\) nicht nur das Quadrat des zweiten Ausdrucks (8), sondern dieser selbst, als nirgends von gebrochener Ordnung 0 oder \(\infty\), eine \emph{eindeutige} Function vorstellen. --- Ebenso verfahren wir beim ersten Ausdruck (8) und erkennen so endlich, dass die Quotienten \((\sqrt{\Delta'}+\sqrt{\Delta}):\mathsf{A}\mathsf{B}\) und \((\sqrt{\Delta'}-\sqrt{\Delta}):\mathsf{A}\mathsf{E}\) als \emph{ganze} Modulformen \emph{absolut} zur \(\Gamma_6'\) gehören. Damit aber haben wir die Ansätze erreicht:
\[\sqrt{\Delta'}+\sqrt{\Delta}=\mathsf{A}\mathsf{B}(a\mathsf{A}^4+b\mathsf{A}^2\mathsf{B}^2+c\mathsf{B}^4),\quad \sqrt{\Delta'}-\sqrt{\Delta}=\mathsf{A}\mathsf{E}(\alpha\mathsf{A}^2+\beta\mathsf{B}^2),\]
von denen aus wir nun in gewohnter Weise leicht die gewünschten \NFolio{II}{440}Resultate ableiten. \emph{Als endgültige Darstellungen der Moduln \(\sqrt{\Delta}\) und \(\sqrt{\Delta'}\) in den Modulformen \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) der \(\Gamma_{12}\) ergeben sich:}
\[2\sqrt{\Delta},\ 2\sqrt{\Delta'}=\mathsf{A}\mathsf{B}(2^3\cdot 11\mathsf{A}^4-3\cdot 7\mathsf{A}^2\mathsf{B}^2+\mathsf{B}^4)\mp\mathsf{A}\mathsf{E}(11\mathsf{A}^2-\mathsf{B}^2). \tag{9}\]

Dieses letzte Ergebnis ist übrigens einer interessanten Bestätigung fähig. Es wurde nämlich bereits angedeutet, dass \(\sqrt[24]{\Delta'\Delta}\) bis auf einen numerischen Factor mit \(\mathsf{A}\) identisch ist. Aus (9) folgt aber:
\[4\sqrt{\Delta'\Delta}=\mathsf{A}^2\mathsf{B}^2(88\mathsf{A}^4-21\mathsf{A}^2\mathsf{B}^2+\mathsf{B}^4)^2-\mathsf{A}^2\mathsf{E}^2(11\mathsf{A}^2-\mathsf{B}^2)^2.\]
Wenn man also hier \(\mathsf{E}^2\) durch seinen aus (10) \Go{de-f-II-436}{p. 436} entspringenden Ausdruck in \(\mathsf{A}\), \(\mathsf{B}\) ersetzt, so muss sich die rechte Seite der letzten Gleichung auf das einzelne Glied mit \(\mathsf{A}^{12}\) zusammenziehen. Die Rechnung bestätigt dies, indem sie auf die Relation führt:
\[\sqrt{\Delta'\Delta}=121\mathsf{A}^{12}.\text{\Sic{k383}} \tag{10}\]

Die Aufstellung der \emph{functionentheoretischen Resolvente zwölften Grades} ist mit dem Bisherigen bereits implicite geleistet. Wir brauchen nur noch auf die Proportion:
\[J:J-1:1=g_2^3:27g_3^2:\Delta\]
zurückzugehen, um auf der rechten Seite derselben \(g_2\), \(g_3\), \(\Delta\) durch ihre Ausdrücke (6), (7) und (9) zu ersetzen. Indem wir dann noch zur nicht-homogenen Bezeichnungsweise, d. i. zu den Modulfunctionen \(\tau\), \(\tau'\) der \(\Gamma_{12}\) zurückgehen, erhalten wir das Resultat\Fn{Man vgl. nun hier die schon in der Einleitung zum vorliegenden Kapitel namhaft gemachten Untersuchungen von Hrn. \Name{Kiepert}. Die Formel (325 b) \Go{de-f-II-98}{p. 98} l. c. ist in anderer Gestalt geradezu die Gleichung (11) des Textes, während unsere Gleichung (12) bei Hrn. Kiepert mit der Gleichung (320) \Go{de-f-II-96}{p. 96} übereinstimmt; die Überführung dieser beiden letzten Gleichungen in einander lässt sich in der That mühelos vollziehen.}:
\[\begin{aligned} J:J-1:1&=[2^5\cdot 11\cdot\tau^2-2^4\cdot 23\cdot\tau+61-2^2\cdot 3\cdot 5\cdot\tau']^3 \\ &:[7(2^3\cdot 11^2\tau^3-2^6\cdot 3\cdot 11\cdot\tau^2+2^4\cdot 3\cdot 23\cdot\tau-5\cdot 19) \\ &\quad-2\cdot 3^2\cdot\tau'(2^3\cdot 11\cdot\tau-37)]^2 \\ &:2^4\cdot 3^3\cdot\tau[2^3\cdot 11\cdot\tau^2-3\cdot 7\cdot\tau+1-\tau'(11\tau-1)]^2. \end{aligned} \tag{11}\]
\emph{Diese Gleichung im Verein mit der zwischen \(\tau\) und \(\tau'\) bestehenden algebraischen Relation:}
\[\tau'^2-1+20\tau-56\tau^2+44\tau^3=0 \tag{12}\]
\emph{ergiebt uns im gewohnten Sinne den Ausdruck für die functionentheoretische Resolvente zwölften Grades.} Auf der anderen Seite besitzen wir hier ein interessantes Ergebnis für jene Darstellungsweise der Modulargleichungen erster Stufe, wie wir sie oben \Go{de-f-II-58}{p. 58} ff. allgemein postulierten \NFolio{II}{441}und für die Fälle des Geschlechtes \(p=0\) vollständig durchführten. In der That wird ja für \(J'(\omega)=J(11\omega)\) eine der Relation (11) völlig gleich gebaute Proportion gelten, deren rechte Seite aus derjenigen von (11) einfach durch Zeichenwechsel von \(\tau'\) entspringt. \emph{Die so gemeinte Gleichung im Verein mit \((11)\) und \((12)\) bildet alsdann den Ersatz für die Modulargleichung erster Stufe elfter Ordnung.} Der einzige Unterschied gegen die früheren Entwicklungen ist, wie man sieht, der, dass wir (dem Geschlechte \(p=1\) zufolge) nicht mehr mit einer einzelnen Grösse \(\tau\) reichen, sondern deren \emph{zwei} neben einander stellen müssen, die dann durch die algebraische Relation (12) an einander gebunden sind.

\SecHead{\SecMark{2-5-5-s13}{§ 13. Von den formentheoretischen Resolventen zwölften Grades}}{§ 13.}{Von den formentheoretischen Resolventen zwölften Grades.}
Die Ableitung formentheoretischer Resolventen aus den functionentheoretischen gelang bei den niederen Stufen \(n=5\), 7 ohne weiteres; hier bei \(n=11\) liegen die Verhältnisse anders, und zwar infolge der Eigenart der zu Grunde gelegten Modulfunction\Sic{k257} \(\tau\), \(\tau'\): Diese einfachsten Functionen der \(\Gamma_{12}\) sind eben Quotienten von Formen, die durchgehends nur erst der Stufe \emph{elf} angehören, während bei \(n=5\) oder 7 der Hauptmodul \(\tau\) Quotient zweier Formen war, von denen die eine der \emph{ersten} Stufe adjungiert war (cf. Formeln (5) \Go{de-f-II-64}{p. 64}).

Bei dieser Sachlage werden wir zur Gewinnung formentheoretischer Resolventen zwölften Grades aufs neue ansetzen müssen. Da eine Modulform, die absolut zur homogenen \(\Gamma_{12}\) gehören soll, von gerader Dimension sein muss (insofern sie anderenfalls gegenüber \(T^2\) das Zeichen wechselt), so werden wir offenbar eine möglichst einfache formentheoretische Resolvente erhalten, wenn wir als Wurzel derselben \emph{eine ganze Modulform \((-2)^{\text{ter}}\) Dimension} der \(\Gamma_{12}\) wählen. Die allgemeinste Form dieser Art ist aber bekanntlich:
\[y_\infty=11(\varkappa_1\mathsf{A}^2-\varkappa_2\mathsf{B}^2), \tag{1}\]
um sie gleich (vermittelst eines willkürlich bleibenden Parameters \(\varkappa_1:\varkappa_2\)) in diese typische Form zu setzen. \emph{Auf dem bezeichneten Wege erhalten wir also gleich einfach unendlich viele wesentlich verschiedene Resolventen zwölften Grades.}

Was die Gestalt aller dieser Gleichungen angeht, so haben wir hier die wesentliche Fallunterscheidung, ob \(\varkappa_2\) von Null verschieden oder Null ist. Im ersteren Falle, den wir vorwegnehmen, setzen wir einfach \(\varkappa_2=1\) und erinnern daran, dass \(\mathsf{B}=\mathsf{B}_0\) unter allen zwölf Grössen der beiden zu Grunde liegenden Modulsysteme \(\mathsf{A}_\alpha\), \(\mathsf{B}_\alpha\) die einzige ist, welche bei \(\omega=i\infty\) gegen einen von Null verschiedenen Wert convergiert. \NFolio{II}{442}Genau in derselben Weise, wie wir bei \(n=7\) im vorigen Kapitel (\Go{de-f-II-398}{p. 398}) ausführlich zeigten, hat dies zur Folge, dass die fragliche Resolvente in grosser Nähe von \(\omega=i\infty\) annähernd die Gestalt annimmt:
\[\left\{y+11\left(\frac{2\pi}{\omega_2}\right)^2\right\}\left\{y-\left(\frac{2\pi}{\omega_2}\right)^2\right\}^{11}=0.\]
Die Coefficienten der Resolvente sind damit bis auf Bestandteile, die mit \(r\) verschwinden, ohne weiteres zu bestimmen; \emph{in der That finden wir als Ausdruck der formentheoretischen Resolvente für \(\varkappa_2=1\) nach kurzer Rechnung:}
\[\left\{\begin{aligned} &y^{12}-6\cdot 11\cdot 12g_2y^{10}+11\cdot 40\cdot 216g_3y^9-11\cdot 135\cdot 12^2g_2^2y^8 \\ &\quad+11\cdot 288\cdot 12g_2\cdot 216g_3y^7-(11\cdot 420\cdot 12^3g_2^3+\alpha\Delta)y^6 \\ &\quad+11\cdot 432\cdot 12^2g_2^2\cdot 216g_3y^5-(11\cdot 315\cdot 12^4g_2^4+\beta g_2\Delta)y^4 \\ &\quad+(11\cdot 160\cdot 12^3g_2^3\cdot 216g_3+\gamma\cdot g_3\Delta)y^3-(11\cdot 54\cdot 12^5g_2^5+\delta g_2^2\Delta)y^2 \\ &\quad+(120\cdot 14^4g_2^4\cdot 216g_3+\varepsilon g_2g_3\Delta)y-(11\cdot 12^6g_2^6+\zeta g_2^3\Delta+\vartheta\Delta^2)=0. \end{aligned}\right.\text{\Sic{k258}} \tag{2}\]
Die sieben numerischen Coefficienten \(\alpha\), \(\beta\), \(\ldots\), \(\vartheta\) bleiben mit \(\varkappa_1\) unbestimmt, indem sie offenbar rationale ganze Functionen dieses Parameters werden; die Ausdrücke derselben würde man vermöge einer allerdings etwas umständlichen Rechnung aus den Reihenentwicklungen nach \(r\) feststellen können.

Gegenüber der umfänglichen Gleichung (2) wolle man nun die besondere Einfachheit jener speciellen unter unseren Resolventen bemerken, welche dem Falle \(\varkappa_1=1\), \(\varkappa_2=0\) in (1) zugehört. In diesem Falle werden alle Coefficienten der Resolvente solche ganze Modulformen erster Stufe sein müssen, die mit \(r\) verschwinden; nun also kommen alle Glieder, welche wir in (2) explicite bestimmen konnten, gerade zum Fortfall, und unter den übrig bleibenden Gliedern wird auch noch \(\zeta\cdot g_2^3\Delta\) ausfallen müssen, da offenbar das Product der zwölf gleichberechtigten \(y\) bei \(\omega=i\infty\) mit einer höheren als der ersten Potenz von \(r\) proportional wird. Die sechs noch unbekannten Coefficienten bestimmt man endlich aus den Reihenentwicklungen. \emph{Auf solche Weise findet man als fertige Form der Resolvente zwölften Grades für \(y_\infty=+11\mathsf{A}^2\) die nachfolgende:}
\[\begin{aligned} &y^{12}-11\cdot 90\Delta\cdot y^6+11\cdot 40\cdot 12g_2\Delta\cdot y^4-11\cdot 15\cdot 216g_3\Delta y^3 \\ &\quad+11\cdot 2\cdot 12^2g_2^2\Delta y^2-12g_2\cdot 216g_3\Delta y-11\Delta^2=0. \end{aligned} \tag{3}\]
Hier haben wir zufolge der Identität (10) \Go{de-2-5-5-s12}{§ 12}, die wir nun auch in die Gestalt:
\[y_\infty=\sqrt[2]{\Delta\left(\omega_1, \frac{\omega_2}{11}\right)\Delta(\omega_1, \omega_2)}\text{\Sic{k259}} \tag{4}\]
setzen mögen, keine andere als \emph{die formentheoretische Transformationsgleichung \NFolio{II}{443}für \(n=11\) vor uns, die wir im vorigen Abschnitt (p. \(72\)) der ersten Stufen\Sic{k260} adjungiert nannten}\Fn{Unter diesem Gesichtspunkt hat Hr. \Name{Klein} seiner Zeit die Gleichung (3) des Textes aufgestellt und in seinem \Go{de-f-II-402}{p. 402} genannten Brief an Brioschi mitgeteilt.}.

Der jetzt erreichte Fortschritt gegenüber den eben genannten Entwicklungen im vorigen Abschnitt besteht nun aber nicht nur darin, dass wir die fertige Gestalt der Resolvente (3) kennen gelernt haben: wir werden vielmehr vor allen Dingen \(\mathsf{A}=\mathsf{A}_0\) jetzt wieder als erste Modulform im System der sechs Formen \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\ldots\), \(\mathsf{A}_5\) elfter Stufe betrachten und könnten eine Theorie dieses Modulsystems durchbilden, welche in den entsprechenden Entwicklungen über das quaternäre Modulsystem der \(\mathsf{A}_\alpha\) bei \(n=7\) ihr genaues Vorbild finden würde. Da würden wir denn \emph{ein Galois'sches Problem der \(\mathsf{A}_\alpha\) zu formulieren haben, dessen einfachste Resolvente die Gleichung \((3)\) ist;} wir würden die Quadratwurzeln aus den zwölf Grössen \(y\) durch die sechs \(\mathsf{A}_\alpha\) in der Gestalt eines \emph{Jacobi'schen Schemas} darstellen können und also in (3) eine \emph{Jacobi'sche Gleichung} erkennen u. s. w.

Auf die hiermit bezeichneten Verhältnisse treffen wir nun aber nicht nur bei der Resolvente (3), sondern, was sofort evident ist, auch bei jener Resolvente (2), welche den Werten \(\varkappa_1=0\), \(\varkappa_2=1\) in (1) zugehört. Hier kommen wir zum Modulsystem der \(\mathsf{B}_\alpha\), welches sich (bei richtiger Anordnung) \emph{contragredient} zu den normierten \(\mathsf{A}_\alpha\) substituiert. Nichts würde hindern, nun auch ein \emph{Problem der} \(\mathsf{B}_\alpha\) zu formulieren, für welches dann die in Rede stehende Gleichung (2) die einfachste Resolvente liefern würde.

Die Thatsache, dass auch noch \(\sqrt{y_\infty}\) eine eindeutige Modulform ist, tritt übrigens (wie hier noch anschliessend bemerkt sein mag) ausser für die beiden Werte 0 und \(\infty\) des Parameters \(\varkappa_1:\varkappa_2\) auch noch für jene drei Werte ein, welche aus der Gleichung:
\[\varkappa_1^3-20\varkappa_1^2\varkappa_2+56\varkappa_1\varkappa_2^2-44\varkappa_2^3=0 \tag{5}\]
zu berechnen sind. Nur für diese drei \(y_\infty\) werden nämlich die beiden Nullpunkte auf dem Polygon \(F_{12}\) coincidieren, so dass die Quadratwurzel \(\sqrt{y_\infty}\) im Innern der \(\omega\)-Halbebene keine Nullpunkte gebrochener Ordnung darbietet. Auf diese drei Modulformen \((-1)^{\text{ter}}\) Dimension, deren nähere Betrachtung sich gewiss verlohnte, wurden wir übrigens durch unsere anfänglichen Entwicklungen schon deshalb nicht geführt, weil wir hier in Betreff sowohl der Entwicklungscoefficienten der Potenzreihen nach \(r\), wie auch der numerischen Bestandteile in den bezüglichen Resolventen (2) in ein \emph{irrationales numerisches Gebiet} hineingelangen, dasjenige nämlich, welches durch die cubische Gleichung \NFolio{II}{444}(5) charakterisiert ist. Dass übrigens die fraglichen drei Quotienten \(\varkappa_1:\varkappa_2\) die reciproken Werte der drei \emph{singulären Moduln \(\tau\)} sind, welche den drei ursprünglichen Formclassen \emph{der Determinante \(D=-44\)} zugehören, wird man bereits bemerkt haben.

Die beschriebenen Verhältnisse sind übrigens auch von der allgemeinen Stufentheorie aus verständlich, wenn wir dieselbe auf das durch die Fläche \(F_{12}\) gegebene elliptische Gebilde in Anwendung bringen\Fn{Man sehe z. B. die Theorie der elliptischen Normalcurven der verschiedenen Ordnungen \(n\) und deren Beziehung zu den Modulfunctionen \(n^{\text{ter}}\) Stufe in den beiden ersten Kapiteln des vorliegenden Abschnitts; vgl. insbesondere auch das zu Anfang des vierten Abschnitts (\Go{de-f-II-2}{p. 2} bis 8) entwickelte allgemeine Stufenschema für die Theorie der elliptischen Functionen.}. Da geht offenbar die Form \(\mathsf{B}\) der \(\sigma\)-Function \emph{erster} Stufe parallel, jene drei Modulformen \(\sqrt{y_\infty}\) aber, welche der Gleichung (5) entsprechen, würden wir mit den drei zur \emph{zweiten} Stufe gehörenden Functionen \(\sigma_{10}(u)\), \(\sigma_{01}(u)\), \(\sigma_{11}(u)\) zu identificieren haben. Der Fortschritt von der ersten zur zweiten Stufe bei unserer \(F_{12}\) würde also in \emph{arithmetischer} Hinsicht den Charakter haben, \emph{dass wir den Bereich der numerischen Zahlen durch Hinzunahme der drei zu \(D=-44\) gehörenden singulären Moduln \(\tau\) erweitern.}

Es mag in dieser Hinsicht noch interessant sein, zu erfahren, welche \emph{numerischen} Zahlwerte die rationalen Invarianten und unter ihnen insbesondere die absolute für unser elliptisches Gebilde annehmen. Um Verwechslungen zu vermeiden, wollen wir alle in Betracht kommenden elliptischen Functionen erster Stufe durch die betreffenden deutschen Buchstaben bezeichnen. Die Gleichung (12) \Go{de-2-5-5-s12}{§ 12} rechnet sich alsdann in die Weierstrass'sche Normalform um:
\[\mathfrak{p}'^2=4\mathfrak{p}^3-\frac{2^2\cdot 31}{3}\mathfrak{p}-\frac{41\cdot 61}{3^3},\]
und es ergeben sich von hier aus als Werte der Invarianten:
\[\mathfrak{g}_2=\frac{2^2\cdot 31}{3},\quad \mathfrak{g}_3=\frac{41\cdot 61}{3^3},\quad \mathfrak{D}=-11^5,\quad \mathfrak{J}=-\frac{2^6\cdot 31^3}{3^3\cdot 11^5}.\]

\ShortRule
Mit den vorstehenden Entwicklungen müssen wir die Theorie der elften Stufe abschliessen. Wir haben die letztere Theorie vermöge der Modulsysteme des Kap. 3 bis zu dem gleichen Grade durchbilden können, wie die Theorie der siebenten Stufe in Bd. I, und haben so aufs neue einen Beleg für die Brauchbarkeit der allgemeinen analytischen Ansätze des vorletzten Kapitels gewonnen.

\clearpage
\UnitStart{2-5-6}{3}{V, 6. Von den durch die Modulargleichungen erster Stufe definierten algebraischen Gebilden bei n>11}{4}
\NFolio{II}{445}\ChapNo{Sechstes Kapitel.}\ChapTitle{Von den durch die Modulargleichungen erster Stufe definierten algebraischen Gebilden bei \(n>11\).}
Bei der Fortsetzung unserer functionentheoretischen Einzeluntersuchungen über den Fall \(n=11\) hinaus könnte es sich für die weiter folgenden Stufenzahlen zunächst wieder um die Modulsysteme der \(\mathsf{A}_\alpha\), der \(z_\alpha\) etc. handeln, die von den allgemeinen Ansätzen des dritten Kapitels geliefert werden. Mag \(n\) prim oder zusammengesetzt, gerade oder ungerade sein, immer wird man dem einzelnen der vorgelegten Modulsysteme in bekannter Überlegung die ihm zugehörige Curve zuerteilen, für welche alsdann Ordnung und Geschlecht leicht angebbar sind. Jede solche Curve wird auf das Polygon der Hauptcongruenzgruppe der gerade vorliegenden Stufe eindeutig bezogen sein, und sie wird gegenüber den Transformationen dieses Polygons in sich selbst die gleiche Anzahl von Collineationen in sich erfahren.

Nun war aber bei \(n=11\) der eigentliche Beweggrund für die ausführliche Betrachtung der Moduln \(z_\alpha\), dass wir die Resolventen 11\textsuperscript{ten} Grades bilden wollten. Höher hinauf sind die niedersten Resolventen immer diejenigen vom Grade \(\psi(n)\); und diese sind functionentheoretisch zugänglich, auch ohne dass wir jene Galois'schen Modulsysteme vorher einer eingehenden Discussion unterzogen hätten. Es ist dies darin begründet, dass uns Moduln des Transformationspolygons \(F_{\psi(n)}\) von den Systemen der \(\frac{n+1}{2}\) bez. \(\frac{n+2}{2}\) Grössen immer leicht geliefert werden; im Falle ungerader \(n\) sind es sogar direct die Grössen \(\mathsf{A}_0\), \(y_0\) etc.

Bei dieser Sachlage wollen wir jetzt den Zielpunkt für die Entwicklungen des gegenwärtigen Kapitels folgendermassen festlegen: \emph{Es soll sich darum handeln, für eine Reihe weiterer Stufenzahlen \(n\) die Resolvente \(\psi(n)^{\text{ten}}\) Grades und das durch sie definierte algebraische Gebilde mit Hülfe der uns zur Verfügung stehenden Moduln \(\mathsf{A}_0\) etc. zu untersuchen.} Hier treffen wir in der That noch auf eine ganze Reihe leicht zugänglicher Einzeluntersuchungen, während sich die auf die regulären \NFolio{II}{446}Flächen \(F_{\mu(n)}\) der gleichen Ordnungen \(n\) bezogenen Modulsysteme der \(z_\alpha\), \(\mathsf{A}_\alpha\) etc. einer erschöpfenden Betrachtung nicht mehr in dem Masse leicht zugänglich erweisen, wie bei \(n\leqq 11\).

Die folgenden Entwicklungen erstrecken sich mit Ausnahme des Falles \(n=35\) nur auf Primzahlstufen; es geschah dies namentlich wegen der einfachen Gestalt, die das Transformationspolygon \(F_{\psi(n)}\) für primzahliges \(n\) aufweist. Dabei haben wir nach Bequemlichkeit eine Reihe von Stufen \(n\) zur Untersuchung herausgegriffen, und zwar war für die Auswahl der Umstand massgeblich, dass unsere analytischen Ansätze sich vornehmlich in jenen Fällen als brauchbar erweisen, welche zu elliptischen oder hyperelliptischen Gebilden hinführen.

Die Untersuchungen des vorliegenden Kapitels sind erst letzthin vom \Sp{Herausgeber} ausgeführt worden\Fn{Vgl. auch Math. Ann. Bd. 40.}; sie gründen sich durchaus auf den Gebrauch der Riemann'schen Flächen \(F_{\psi(n)}\) und der zu denselben gehörenden Modul\emph{formen}, und stellen sich auch in diesem Sinne den bezüglichen Entwicklungen bei \(n=11\) im vorigen Kapitel (\Go{de-2-5-5-s10}{§ 10} u. f.) unmittelbar an die Seite. Im übrigen liegt die engste Beziehung zu der schon häufig genannten Arbeit von Hrn. \Name{Kiepert} in Bd. 32 der Mathem. Ann. vor; doch kommen in letzterer Arbeit mit einziger Ausnahme des Falles \(n=11\) nur zusammengesetzte Stufenzahlen zur Geltung.

\SecHead{\SecMark{2-5-6-s1}{§ 1. Das zur Ordnung n=31 gehörende Transformationspolygon und seine Modulformen der Dimensionen -1 und -2}}{§ 1.}{Das zur Ordnung \(n=31\) gehörende Transformationspolygon und seine Modulformen der Dimensionen \(-1\) und \(-2\).}
Als Prototyp für diejenigen Fälle \(n\), die zu einem algebraischen Gebilde des Geschlechtes \(p=1\) hinführen, kann die im vorigen Kapitel behandelte Ordnung \(n=11\) gelten. Für die Fälle \(p=2\) bringen wir hiermit die Ordnung \(n=31\) in Vorschlag\Fn{Die zu \(p=1\) bez. \(p=2\) gehörenden Ordnungen \(n=19\) und 23 sind in der eben genannten Arbeit des \Sp{Herausgebers} behandelt.}. Das zugehörige Transformationspolygon \(F_{32}\) hat nach früheren Regeln, als 32-blättrige Fläche über der \(J\)-Ebene angeordnet, die nachfolgende Verzweigung: \emph{Bei \(J=0\) verlaufen zwei Blätter isoliert, während die übrigen dreissig zu je drei in zehn Verzweigungspunkten zusammenhängen; bei \(J=1\) hängen die Blätter zu je zwei in sechzehn Verzweigungspunkten zusammen; schliesslich verläuft bei \(J=\infty\) ein Blatt isoliert, während die übrigen \(31\) im Cyclus zusammenhängen.} Die beiden bei \(J=0\) isoliert verlaufenden Blätter liefern im ursprünglichen Polygon \(F_{32}\) zwei Ecken \(b\), die als Fixpunkte zu zweien in der \(\Gamma_{32}\) enthaltenen elliptischen Substitutionen \NFolio{II}{447}der Periode drei gehören. Wir wollen, die frühere Benennung beibehaltend, diese beiden Ecken kurz als „Ausnahmepunkte \(b\)“ des Polygons \(F_{32}\) bezeichnen.

Die wichtigste Eigenschaft des Polygons \(F_{32}\) besteht darin, \emph{dass dasselbe die früher (p. \(42\)) mit \(W\) bezeichnete Transformation der Periode zwei in sich zulässt.} Diese Transformation \(W\) hatte nun für unsere Fläche \(F_{32}\) eine sehr merkwürdige arithmetische Bedeutung; in der That repräsentieren, wie wir früher (\Go{de-f-II-189}{p. 189}) fanden, die Fixpunkte von \(W\) im Polygon \(F_{32}\) gerade die gesamten Classen ursprünglicher quadratischer Formen \((P, Q, R)\) der beiden Determinanten \(D=-31\) und \(D=-124\). Nun aber bestimmen wir nach I \Go{de-f-I-250}{p. 250} sofort \emph{drei} reducierte ursprüngliche Formen für \(D=-31\) und ebensoviele für \(D=-124\); es sind dies die Formen:
\[\left\{\begin{aligned} D&=-31, & &(1, 1, 8), & &(2, \pm 1, 4), \\ D&=-124, & &(1, 0, 31), & &(5, \pm 4, 7). \end{aligned}\right. \tag{1}\]
Nennen wir die aus \(\Gamma_{32}\) durch Zusatz von \(W\) entspringende Gruppe \(\Gamma_{(31)}\) und ihr Polygon \(F_{(31)}\), so ergiebt sich aus den eben dargelegten Verhältnissen der wichtige Satz, \emph{dass dieses Polygon \(F_{(31)}\) zum Geschlechte \(p=0\) gehört.} Wenn wir nämlich \(F_{(31)}\) zu einer geschlossenen Fläche zusammenfalten, so werden wir nun umgekehrt \(F_{32}\) durch doppelte Überlagerung jener Fläche wiedererhalten, indem wir nur Sorge tragen, dass beide Blätter an den sechs durch (1) charakterisierten Stellen mit einander verzweigt sind. Nun bemerke man, dass wirklich eine doppelt-überdeckte \emph{Ebene} mit sechs Verzweigungspunkten zum Geschlechte \(p=2\) hinführt, während eine elliptische Fläche, in dieser charakteristischen Weise doppelt überdeckt, bereits das Geschlecht 4 bekommt. Offenbar können wir übrigens das erhaltene Resultat auch in der Weise aussprechen, \emph{dass die Substitution \(W\) es ist, welche die zweiwertigen Functionen unserer hyperelliptischen Fläche in sich transformiert.}

Um in die analytische Behandlung unserer Fläche \(F_{32}\) den Eingang zu gewinnen, sind die in (2) \Go{de-f-II-355}{p. 355} angesetzten Reihen \(\mathsf{A}_0\) weitaus die geeignetsten. Wir haben dieselben zu bilden für die beiden quadratischen Formen \((1, 1, 8)\), \((2, 1, 4)\) bez. für zwei mit ihnen äquivalente Formen, welche den Gestaltanforderungen entsprechen, wie sie l. c. formuliert wurden. Setzen wir dann gleich \(31\xi\) statt \(\xi\), um der Summationsbedingung \(\xi\equiv 0\Mod{31}\) zu genügen, so erhalten wir die beiden Reihen:
\[\frac{2\pi}{\omega_2}\sum r^{\xi^2+\xi\eta+8\eta^2},\quad \frac{2\pi}{\omega_2}\sum r^{2\xi^2+\xi\eta+4\eta^2}, \tag{2}\] \NFolio{II}{448}wo beide Male \(\xi\) und \(\eta\) alle Combinationen ganzer Zahlen durchlaufen sollen. Indem wir noch eine weitere naheliegende Vereinfachung in der Schreibweise der Exponenten einführen und zugleich auf die schon bei \(n=11\) gebrauchte Bezeichnung \(\mathsf{B}(\omega_1, \omega_2)\) zurückgreifen, haben wir
\[\begin{aligned} \mathsf{B}&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+31y^2}{4}},\quad x\equiv y\Mod{2}, \\ \mathsf{B}'&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+31y^2}{8}},\quad x\equiv y\Mod{4} \end{aligned}\]
als die beiden zu Grunde zu legenden Modulformen. Doch ist es noch zweckmässiger statt \(\mathsf{B}'\) die Form \(\mathsf{A}\) durch \(2\mathsf{A}=\mathsf{B}-\mathsf{B}'\) einzuführen, um nun das Modulsystem \(\mathsf{A}\), \(\mathsf{B}\) zu benutzen. Als die Anfangsterme der Entwicklungen von \(\mathsf{A}\) und \(\mathsf{B}\) nach Potenzen von \(r\) merke man gleich an:
\[\mathsf{A}=\frac{2\pi}{\omega_2}(r-r^2-r^5-r^7+r^8+r^9+\cdots), \tag{3}\]
\[\mathsf{B}=\frac{2\pi}{\omega_2}(1+2r+2r^4+4r^8+2r^9+\cdots). \tag{4}\]

Eine Modulform \((-1)^{\text{ter}}\) Dimension hat auf dem Polygon \(F_{32}\) die Wertigkeit \(\frac{8}{3}\); sie wird in den Ausnahmepunkten \(b\) des Polygons jeweils im Grade \(\frac{1}{3}\) verschwinden, ausserdem aber \emph{zwei}, allgemein nicht näher angebbare, einfache Nullpunkte auf \(F_{32}\) aufweisen. In der That sind diese beiden Nullpunkte für die lineare Verbindung:
\[\alpha\mathsf{A}+\beta\mathsf{B} \tag{5}\]
mit den Quotienten \(\alpha:\beta\) selbst beweglich. \emph{Der Quotient irgend zweier linear-unabhängiger Verbindungen \((5)\) wird demgemäss eine zweiwertige Function der Fläche \(F_{32}\) liefern, und zugleich erhalten wir auf diesem Wege offenbar ihre gesamten zweiwertigen Functionen;} wir werden im nächsten Paragraphen eine besondere unter ihnen zum speciellen Gebrauche auswählen.

Die Nullpunkte einer einzelnen Modulform (5) werden, wie wir eben fanden, durch die Transformation \(W\) in sich übergeführt. Es müssen demnach \(\mathsf{A}\) und \(\mathsf{B}\) gegenüber der \emph{homogenen} Substitution \(W\):
\[(W)\quad \omega_1'=\frac{i\omega_2}{\sqrt{31}},\quad \omega_2'=\frac{\omega_1\sqrt{31}}{i} \tag{6}\]
bis aufs Zeichen in sich selbst übergehen; denn auch in dieser homogenen Gestalt ist \(W\) von der Periode zwei. Aber aus dem Verhalten der Formen \(\mathsf{B}\) gegenüber der Modulsubstitution \(T\) folgern wir hier genau, wie bei \(n=11\), dass direct die Gleichungen bestehen:
\[\mathsf{A}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)=\mathsf{A}(\omega_1, \omega_2),\quad \mathsf{B}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)=\mathsf{B}(\omega_1, \omega_2). \tag{7}\]

\NFolio{II}{449}Die allgemeinste ganze Modulform \((-2)^{\text{ter}}\) Dimension, welche absolut zur \(\Gamma_{32}\) gehört, ist
\[\varkappa\mathsf{A}^2+\lambda\mathsf{A}\mathsf{B}+\mu\mathsf{B}^2; \tag{8}\]
die beweglichen Nullstellen dieser Formen bilden, wie man sieht, eine \(\infty^2\)-fache Schaar äquivalenter Systeme zu je vier Punkten auf unserer hyperelliptischen Fläche \(F_{32}\). Die gleichfalls zur \(\Gamma_{32}\) gehörende ganze Modulform \((-2)^{\text{ter}}\) Dimension:
\[\mathsf{P}(\omega_1, \omega_2)=\sum_{\mu=0}^{15}\wp_{0,\mu}(\omega_1, \omega_2)\text{\Sic{k384}} \tag{9}\]
wird sich demnach in der Gestalt (8) darstellen lassen. Um diese Darstellung hier wirklich noch zu leisten, werden wir auf die charakteristische Reihenentwicklung der Form (9) zurückgreifen:
\[\mathsf{P}(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^2\left\{\frac{5}{4}+\sum_{m=1}^{\infty}\Phi_{31}(m)r^m\right\}, \tag{10}\]
in welcher \(\Phi_{31}(m)\) die Summe aller gegen 31 primen Divisoren von \(m\) ist. Indem wir andrerseits die Entwicklungen für die quadratischen Verbindungen der \(\mathsf{A}\), \(\mathsf{B}\) heranziehen, findet sich durch bekannte numerische Rechnungen als Darstellung der Modulform (9):
\[4\mathsf{P}=8\mathsf{A}^2-16\mathsf{A}\mathsf{B}+5\mathsf{B}^2. \tag{11}\]

\SecHead{\SecMark{2-5-6-s2}{§ 2. Das volle Modulsystem der Γ₃₂. Die singulären Moduln und die Smith'sche Curve des Transformationspolygons F₃₂}}{§ 2.}{Das volle Modulsystem der \(\Gamma_{32}\). Die singulären Moduln und die Smith'sche Curve des Transformationspolygons \(F_{32}\).}
Unter den homogenen Verbindungen sechsten Grades von \(\mathsf{A}\) und \(\mathsf{B}\) muss es eine bestimmte geben, deren zwölf „bewegliche“ Nullpunkte auf \(F_{32}\) zu Paaren in den sechs Fixpunkten der Substitution \(W\) coincidieren. Auch noch die Quadratwurzel aus dieser Verbindung der \(\mathsf{A}\), \(\mathsf{B}\) ist eine Modulform, die wir \(\mathsf{E}(\omega_1, \omega_2)\) nennen wollen, und die natürlich zunächst nur bis auf einen numerischen Factor bestimmt ist. \emph{\(\mathsf{E}\) ist alsdann eine ganze Modulform \((-3)^{\text{ter}}\) Dimension, die ausser in den sechs eben genannten Fixpunkten von \(W\) noch in den beiden Ausnahmepunkten \(b\) von \(F_{32}\) je einfach verschwindet.}

Um diese Modulform \(\mathsf{E}\) der näheren Betrachtung zugänglich zu machen, gehen wir gerade wie bei \(n=11\) auf die überall endlichen Integrale der Fläche \(F_{32}\) zurück. Soll die unter (8) des vorigen Paragraphen angegebene Modulform in den beiden Spitzen des Polygons \(F_{32}\) verschwinden, so muss \(\mu=0\) gesetzt werden. Von hier aus finden wir auf \emph{transcendentem} Wege (d. h. von den \(\omega_1\), \(\omega_2\) aus) als allgemeinstes Integral erster Gattung der \(F_{32}\):
\[\int(\varkappa\mathsf{A}^2+\lambda\mathsf{A}\mathsf{B})(\omega_1d\omega_2-\omega_2d\omega_1). \tag{1}\] \NFolio{II}{450}Andrerseits können wir uns diese Integrale aber auch wieder auf \emph{algebraischem} Wege bilden und bedienen uns dabei der abkürzenden Bezeichnungen:
\[\mathsf{A}_0=\frac{\omega_2}{2\pi}\mathsf{A},\quad \mathsf{B}_0=\frac{\omega_2}{2\pi}\mathsf{B},\quad \mathsf{E}_0=\left(\frac{\omega_2}{2\pi}\right)^3\mathsf{E}.\]
An Stelle von (1) treten nun die Formeln:
\[\int\frac{\varkappa'\mathsf{A}_0+\lambda'\mathsf{B}_0}{\mathsf{E}_0}\cdot(\mathsf{B}_0d\mathsf{A}_0-\mathsf{A}_0d\mathsf{B}_0) \tag{2}\]
mit willkürlich zu wählenden \(\varkappa'\), \(\lambda'\). Wie hierbei die Zahlenpaare \(\varkappa\), \(\lambda\) und \(\varkappa'\), \(\lambda'\) einander eindeutig zugewiesen sind, brauchen wir nicht in voller Allgemeinheit festzustellen; jedenfalls aber ist sicher, dass \(\lambda=0\) auch den Wert \(\lambda'=0\) nach sich zieht. Indem wir jetzt die beiden Integrale (1) und (2), gebildet für \(\lambda=0\) und \(\lambda'=0\) einander gleich setzen, \emph{gewinnen wir nach kurzer Rechnung für die Modulform \(\mathsf{E}\) die Darstellung:}
\[\mathsf{E}_0=\frac{r\mathsf{B}_0}{\mathsf{A}_0}\cdot\frac{d\mathsf{A}_0}{dr}-r\frac{d\mathsf{B}_0}{dr} \tag{3}\]
\emph{und berechnen von hier aus die nachfolgenden Anfangsglieder ihrer Potenzreihenentwicklung:}
\[\mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^3\{1-r-3r^2-3r^3-13r^4-18r^5-27r^6-36r^7-59r^8-\cdots\}. \tag{4}\]

Der Ausdruck von \(\mathsf{E}^2\) in \(\mathsf{A}\) und \(\mathsf{B}\) enthält sieben numerische Coefficienten. Die Entwicklung (4) im Verein mit den Potenzreihen des vorigen Paragraphen wird uns also nicht nur die Bestimmung dieser Coefficienten ermöglichen, sondern liefert uns zugleich auch noch in bekannter Weise die Mittel zur Controlle der berechneten Werte. Es ergiebt sich auf diesem Wege \emph{als algebraische Relation zwischen den drei Modulformen \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) der Fläche \(F_{32}\):}
\[\mathsf{E}^2=-3\mathsf{A}^6-2^3\mathsf{A}^5\mathsf{B}+2\cdot 3\cdot 11\mathsf{A}^4\mathsf{B}^2-2\cdot 53\mathsf{A}^3\mathsf{B}^3+61\mathsf{A}^2\mathsf{B}^4-2\cdot 7\mathsf{A}\mathsf{B}^5+\mathsf{B}^6. \tag{5}\]

Um ein volles System von Modul\emph{functionen} der Gruppe \(\Gamma_{32}\) zu bilden, werden wir nun einfach die beiden Quotienten:
\[\tau(\omega)=\frac{\mathsf{A}}{\mathsf{B}},\quad \sigma(\omega)=\frac{\mathsf{E}}{\mathsf{B}^3} \tag{6}\]
neben einander stellen. Der erste von ihnen ergiebt eine \emph{zweiwertige}, der andere eine \emph{sechswertige} Function der Fläche \(F_{32}\); beide sind mit einander verknüpft durch die aus (5) unmittelbar hervorgehende Relation:
\[\sigma^2+3\tau^6+8\tau^5-66\tau^4+106\tau^3-61\tau^2+14\tau-1=0. \tag{7}\]
Gegenüber der Transformation \(W\) wird \(\tau(\omega)\) unverändert bleiben, während \(\sigma(\omega)\) Zeichenwechsel erleidet:
\[\tau\left(\frac{-1}{31\omega}\right)=\tau(\omega),\quad \sigma\left(\frac{-1}{31\omega}\right)=-\sigma(\omega). \tag{8}\] \NFolio{II}{451}Eben deshalb wird bei Ausübung der homogenen Operation \(W\) die Modulform \(\mathsf{E}\) gleichfalls einen Zeichenwechsel erfahren:
\[\mathsf{E}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)=-\mathsf{E}(\omega_1, \omega_2). \tag{9}\]

Setzen wir in (7) für \(\sigma\) den Wert 0, so sind die sechs zugehörigen Werte \(\tau\) diejenigen „singulären Moduln \(\tau\)“, welche im Sinne von \Go{de-f-II-185}{p. 185} u. f. zu den zweimal drei ursprünglichen Formclassen der Determinanten \(D=-31\) und \(D=-124\) gehören. Dieserhalb muss sich nach den früher mitgeteilten Sätzen über die complexe Multiplication der elliptischen Functionen die in Rede stehende ganze Function sechsten Grades von \(\tau\) in zwei cubische Factoren spalten lassen, deren Coefficienten gleichfalls \emph{rationale} Zahlen sind. Es bestätigt sich dies in der That; denn wir können die Relation (7) in die Gestalt setzen:
\[\sigma^2+(\tau^3+6\tau^2-5\tau+1)(3\tau^3-10\tau^2+9\tau-1)=0. \tag{10}\]
Welcher unter den beiden cubischen Factoren der Determinante \(D=-31\) und welcher der Determinante \(D=-124\) zugehört, ist leicht entschieden; wir haben in der That die Zuordnung:
\[D=-31,\quad \tau^3+6\tau^2-5\tau+1=0, \tag{11}\]
\[D=-124,\quad 3\tau^3-10\tau^2+9\tau-1=0. \tag{12}\]
Jede dieser Gleichungen hat nämlich \emph{eine} reelle Wurzel, den beiden ambigen Formclassen \((1, 1, 8)\) und \((1, 0, 31)\) entsprechend. Dabei liegt der repräsentierende Punkt dieser letzten Form auf der imaginären \(\omega\)-Axe, woselbst \(\tau\), wie man leicht feststellt, reelle positive Werte hat; unter den beiden Gleichungen (11) und (12) hat aber offenbar nur die letztere eine reelle positive Wurzel.

Auch auf die quadratischen Formen der \emph{positiven} Determinante \(D=31\) haben wir hier zufolge der allgemeinen Entwicklungen von \Go{de-f-II-169}{p. 169} ff. eine interessante Anwendung. Da müssen wir jene symmetrische Umformung der Fläche \(F_{32}\) in sich heranziehen, welche durch Combination der Substitution \(\omega'=W(\omega)\) mit der Spiegelung an der imaginären \(\omega\)-Axe entspringt. Durch \(\sigma\) und \(\tau\) stellt sich die so gemeinte Operation in der Gestalt dar:
\[\sigma'=-\overline{\sigma},\quad \tau'=\overline{\tau}, \tag{13}\]
wobei \(\overline{\sigma}\) und \(\overline{\tau}\) die zu \(\sigma\) und \(\tau\) conjugiert complexen Werte sind. Nach den l. c. gewonnenen Resultaten besteht also „die auf die Fläche \(F_{32}\) übertragene Smith'sche Curve“ aus denjenigen Linienzügen dieser Fläche, \emph{welche reelle Werte von \(\tau\) mit reellen negativen Werten von \(\sigma^2\) tragen.} Wenn wir \(F_{32}\) als zweiblättrige Fläche über der \(\tau\)-Ebene anordnen, so wird die Lage der Smith'schen Curve besonders übersichtlich. Zwei \NFolio{II}{452}unter den sechs Verzweigungspunkten dieser \(F_2\) --- wir wollen sie \(P_1\) und \(P_2\) nennen --- liegen auf der reellen \(\tau\)-Axe und teilen dieselbe in zwei Teile, von welchen wir jenen herausgreifen, der den Nullpunkt \(\tau=0\) \emph{nicht} enthält. Etwa von \(P_1\) beginnend durchlaufen wir diese Strecke bis \(P_2\) im oberen Blatte der \(F_2\) und kehren im unteren längs derselben Strecke nach \(P_1\) zurück, um solchergestalt gerade die ganze Smith'sche Curve beschrieben zu haben.

Es ergiebt sich hieraus, dass nur \emph{eine} Classe quadratischer Formen \((a, b, c)\) der Determinante \(D=31\) existiert\Fn{oder aber, wenn man sich so ausdrücken will, zwei mit einander inverse Classen; vgl. oben \Go{de-f-II-164}{p. 164}.}. Um die zugehörige Formenperiode aufzustellen, wird man die Smith'sche Curve jetzt rückwärts in das Transformationspolygon \(F_{32}\) übertragen. Dabei zerfällt diese Curve in diejenigen sieben das Polygon durchziehenden Kreissegmente, welche durch die Gleichungen:
\[\left\{\begin{aligned} 31(x^2+y^2)-1&=0, \\ 6\cdot 31(x^2+y^2)\pm 2\cdot 31x+5&=0, \\ 10\cdot 31(x^2+y^2)\pm 2\cdot 31x+3&=0, \\ 15\cdot 31(x^2+y^2)\pm 2\cdot 31x+2&=0 \end{aligned}\right. \tag{14}\]
dargestellt sind. Durch die Zuordnung der Randcurven des Polygons \(F_{32}\) werden natürlich diese sieben Kreissegmente zu einer geschlossenen Kette vereint. Indem man die fraglichen sieben Kreisbogen in das Polygon wirklich einzeichnet, wird man übrigens gewahr, dass die Formenperiode der einen zu \(D=31\) gehörenden Classe insgesamt 29 reducierte Formen umfasst. Zufolge der Bedeutung der Transformation (13) können wir natürlich die sieben Kreisbogen (14) auch als diejenigen Linienzüge des Polygons \(F_{32}\) ansprechen, welche reelle \(\tau\) und rein imaginäre \(\sigma\) tragen. Dem gegenüber sind dann die Punkte mit reellem \(\tau\) und \emph{reellem} \(\sigma\) durch die Symmetrielinien der von \(\omega'=-\overline{\omega}\) herrührenden Transformation der Fläche \(F_{32}\) in sich geliefert.

\SecHead{\SecMark{2-5-6-s3}{§ 3. Die Modulformen Z, H der Γ₃₂. Darstellung von Δ, g₂ und J in den Moduln der Γ₃₂}}{§ 3.}{Die Modulformen \(\mathsf{Z}\), \(\mathsf{H}\) der \(\Gamma_{32}\). Darstellung von \(\Delta\), \(g_2\) und \(J\) in den Moduln der \(\Gamma_{32}\).}
Die in Formel (10) des vorigen Paragraphen angegebene Zerlegung des Ausdrucks sechsten Grades von \(\tau\) ist auch in functionentheoretischer Hinsicht von Wichtigkeit. Wir lernen nämlich auf diesem Wege die Modulform \((-4)^{\text{ter}}\) Dimension \(\mathsf{A}\mathsf{E}\) in das Product \emph{der beiden ganzen Modulformen \((-2)^{\text{ter}}\) Dimension \(\mathsf{Z}\) und \(\mathsf{H}\):}
\NFolio{II}{453}\[\left\{\begin{aligned} \mathsf{Z}(\omega_1, \omega_2)&=\sqrt{\mathsf{A}\mathsf{B}^3-5\mathsf{A}^2\mathsf{B}^2+6\mathsf{A}^3\mathsf{B}+\mathsf{A}^4}, \\ \mathsf{H}(\omega_1, \omega_2)&=\sqrt{\mathsf{A}\mathsf{B}^3-9\mathsf{A}^2\mathsf{B}^2+10\mathsf{A}^3\mathsf{B}-3\mathsf{A}^4} \end{aligned}\right. \tag{1}\]
spalten, deren einzelne dem Polygon \(F_{32}\) freilich nur erst adjungiert ist. Die Nullpunkte dieser neuen Formen haben im Polygon \(F_{32}\) eine sehr charakteristische Lage: Erstlich verschwindet jede von ihnen in den beiden Polygonspitzen je im Grade \(\frac{1}{2}\), in den beiden Ausnahmepunkten \(b\) aber je im Grade \(\frac{2}{3}\); alsdann bleiben sowohl für \(\mathsf{Z}\) wie \(\mathsf{H}\) noch drei Nullpunkte über, und dies sind für \(\mathsf{Z}\) die repräsentierenden Punkte der drei Formclassen \(D=-31\), für \(\mathsf{H}\) diejenigen der drei Formclassen der Determinante \(D=-124\).

Als die Anfangsglieder der Potenzreihen für \(\mathsf{Z}\) und \(\mathsf{H}\) berechnen wir leicht:
\[\left\{\begin{aligned} \mathsf{Z}&=\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{2}}(1+*+r^2+3r^3-3r^4+6r^5+\cdots), \\ \mathsf{H}&=\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{2}}(1-2r-3r^2-r^3+r^4-6r^5+\cdots). \end{aligned}\right. \tag{2}\]
Andrerseits aber handelt es sich darum, festzustellen, wie sich \(\mathsf{Z}\) und \(\mathsf{H}\) bei Ausübung der homogenen Operation \(W\) verhalten. Jedenfalls muss dabei eine der beiden Modulformen \(\mathsf{Z}\), \(\mathsf{H}\) das Zeichen wechseln, die andere unverändert bleiben, da ihr Product Zeichenwechsel erleidet, ihre Quadrate aber sich nicht ändern. Dass aber \(\mathsf{H}\) die Form ist, welche gegenüber \(W\) Zeichenwechsel erfährt, folgt einfach aus dem Umstande, dass \(\mathsf{H}\) auf der imaginären \(\omega\)-Axe einen einfachen Nullpunkt besitzt, und dass demzufolge die auf der rechten Seite von (2) für \(\mathsf{H}\) angegebene Potenzreihe \((1-2r-\ldots)\) bei Durchlaufung der imaginären \(\omega\)-Axe einen Zeichenwechsel erfährt; merken wir uns dem gemäss\Sic{k261} die Formeln:
\[\mathsf{Z}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)=\mathsf{Z}(\omega_1, \omega_2),\quad \mathsf{H}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)=-\mathsf{H}(\omega_1, \omega_2). \tag{3}\]

Die beiden Grössen \(\mathsf{H}\), \(\mathsf{Z}\) werden nun besonders wichtig, wenn wir die Modulform \emph{erster} Stufe \(\Delta\) durch die Moduln der \(\Gamma_{32}\) ausdrücken wollen. Man knüpfe hierbei an die sechste Wurzel \(\sqrt[6]{\Delta}\) der Discriminante, welche durch die homogene Operation \(W\) in
\[\sqrt[6]{\Delta'}(\omega_1, \omega_2)=\sqrt[6]{\Delta}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)\]
übergehen möge. Da 31 mod. 6 mit 1 congruent ist, so ändert sich \(\sqrt[6]{\Delta'}\) bei Ausübung einer Substitution der \(\Gamma_{32}\) um die gleiche Einheitswurzel, wie \(\sqrt[6]{\Delta}\); man zeigt dies in der That durch eine elementare Zwischenrechnung, welche an Formel (14) und (17) in I \Go{de-f-I-627}{p. 627} anzuknüpfen \NFolio{II}{454}hat. Daraufhin erweisen sich die beiden zweigliedrigen Verbindungen \((\sqrt[6]{\Delta}\pm\sqrt[6]{\Delta'})\) als dem Polygon \(F_{(31)}\) adjungierte Modulformen der Dimension \(-2\), und wir wollen nunmehr die Modul\emph{functionen:}
\[\frac{\sqrt[6]{\Delta}+\sqrt[6]{\Delta'}}{\mathsf{Z}},\quad \frac{\sqrt[6]{\Delta}-\sqrt[6]{\Delta'}}{\mathsf{H}} \tag{4}\]
auf dem Polygon in Discussion ziehen.

Auf \(F_{(31)}\) betrachtet, ist jeder der beiden Zähler (4) von der Wertigkeit \(\frac{8}{3}\) und verschwindet in der einen jetzt noch allein in Betracht kommenden Spitze bei \(\omega=i\infty\) im Grade \(\frac{1}{6}\), so dass noch Nullpunkte in der Gesamtordnung \(\frac{5}{2}\) übrig bleiben. Notwendigerweise treten also noch Nullpunkte der Ordnung \(\frac{1}{2}\) auf, und diese können offenbar nur in jenen Ecken des Polygons \(F_{(31)}\) gelegen sein, welche die Formclassen der Determinanten \(D=-31\) und \(D=-124\) repräsentieren. Nun aber bemerke man, dass im Ausdruck der Functionen (4) durch \(\tau\) unmöglich jene irrationalen numerischen Grössen explicite als Coefficienten auftreten können, welche wir im vorigen Paragraphen als singuläre Moduln \(\tau\) den Determinanten \(D=-31\) und \(-124\) zugewiesen haben; denn die Entwicklungscoefficienten in den Potenzreihen nach \(r\) sind für \emph{alle} hier in Betracht kommenden Modulformen \emph{rationale} Zahlen, und aus diesen letzteren bestimmen sich die Constanten in den Ausdrücken von (4) durch \(\tau\) auf \emph{rationalem} Wege. Da nun der erste Zähler (4) bei \(W\) unverändert bleibt, während der zweite das Zeichen wechselt, so ist evident, dass \(\sqrt[6]{\Delta}+\sqrt[6]{\Delta'}\) in den drei zu \(D=-31\) gehörenden Ecken von \(F_{(31)}\) je im Grade \(\frac{1}{2}\) verschwindet, \(\sqrt[6]{\Delta}-\sqrt[6]{\Delta'}\) aber in den drei zu \(D=-124\) gehörenden Ecken. Für jede der Functionen (4) bleibt jetzt nur noch \emph{ein} im Innern von \(F_{(31)}\) gelegener Nullpunkt, und diesem müssen beide Male Unstetigkeitspunkte in der Gesamtordnung 1 gegenübertreten. Ein solcher von der Ordnung \(\frac{1}{3}\) liegt aber bei \(\omega=i\infty\), und der rückständige, als von der Ordnung \(\frac{2}{3}\), kann jetzt nur noch in dem \emph{einen} Ausnahmepunkte \(b\) liegen, welcher für \(F_{(31)}\) noch in Betracht kommt.

Nehmen wir auf die Werteverteilung von \(\tau\) Bezug, so kleidet sich die nun beendete Überlegung ein in den Ansatz:
\[\frac{\sqrt[6]{\Delta}+\sqrt[6]{\Delta'}}{\mathsf{Z}}=\frac{1+a\tau}{\sqrt[3]{\tau(1+c\tau)^2}},\quad \frac{\sqrt[6]{\Delta}-\sqrt[6]{\Delta'}}{\mathsf{H}}=\frac{1+b\tau}{\sqrt[3]{\tau(1+c\tau)^2}},\]
wobei insbesondere \(\tau=-c^{-1}\) der Wert dieser Modulfunction im Ausnahmepunkte \(b\) sein würde. Tragen wir hier statt \(\tau\) die Formen \(\mathsf{A}\), \(\mathsf{B}\) ein und ziehen ein paar Anfangsterme der Reihenentwicklungen heran, so ergeben sich die numerischen Werte von \(a\), \(b\), \(c\). Wir combinieren \NFolio{II}{455}die entspringenden Formeln sogleich und finden als \emph{Ausdrücke für die sechsten Wurzeln aus der ursprünglichen und transformierten Discriminante:}
\[\sqrt[6]{\Delta},\ \sqrt[6]{\Delta'}=\frac{\mathsf{Z}(\mathsf{B}-7\mathsf{A})\pm\mathsf{H}(\mathsf{B}-5\mathsf{A})}{2\sqrt[3]{\mathsf{A}(3\mathsf{A}-\mathsf{B})^2}}, \tag{5}\]
wobei sich das obere Zeichen auf \(\sqrt[6]{\Delta}\), das untere auf \(\sqrt[6]{\Delta'}\) bezieht.

Das gefundene Resultat (5) ist jetzt hinterher noch in anderer Weise einer Bestätigung fähig. Indem wir nämlich die beiden Formeln (5) mit einander multiplicieren, zieht sich das Product der Zähler auf ein einzelnes Glied, nämlich eine Potenz von \(\mathsf{A}\) zusammen. Wir erhalten nämlich:
\[\sqrt[24]{\Delta\Delta'}=\frac{\sqrt[4]{31}\cdot\sqrt[3]{\mathsf{A}^4}}{\sqrt[3]{3\mathsf{A}-\mathsf{B}}}, \tag{6}\]
und diese Formel ist es, welche wir auch leicht auf directem Wege hätten ableiten können.

Wir setzen nun auch die Modulform \(g_2\) mit den bisher betrachteten \(\mathsf{A}\), \(\mathsf{B}\) etc. in Verbindung. Die Summe \((g_2'+g_2)\) besitzt auf \(F_{(31)}\), wie man aus ihrer Wertigkeit schliesst, fünf einfache Nullpunkte und verschwindet überdies im Ausnahmepunkte \(b\) im Grade \(\frac{1}{3}\). Aber an dieser Stelle verschwindet jede \emph{ganze} Function fünften Grades von \(\mathsf{A}\) und \(\mathsf{B}\) in der Ordnung \(\frac{5}{3}\) und andererseits \((3\mathsf{A}-\mathsf{B})\) in der Ordnung \(\frac{4}{3}\); demgemäss wird \((g_2'+g_2)(3\mathsf{A}-\mathsf{B})\) mit einer ganzen homogenen Function fünften Grades von \(\mathsf{A}\) und \(\mathsf{B}\) identisch sein. Durch eine ähnliche Überlegung ergiebt sich \((g_2'-g_2)(3\mathsf{A}-\mathsf{B})\) als Product von \(\mathsf{E}\) in eine ganze homogene Verbindung zweiten Grades von \(\mathsf{A}\) und \(\mathsf{B}\). Aus den Reihenentwicklungen berechnen wir die Constanten in diesen Ausdrücken 5\textsuperscript{ten} und 2\textsuperscript{ten} Grades von \(\mathsf{A}\), \(\mathsf{B}\) \emph{und finden solcherweise als die gewünschten Darstellungen von \(g_2'\pm g_2\) die nachfolgenden:}
\[\left\{\begin{gathered} 6(g_2'+g_2)(\mathsf{B}-3\mathsf{A})= \\ 13\cdot 37\mathsf{B}^5-5171\mathsf{B}^4\mathsf{A}+2^5\cdot 5\cdot 11^2\mathsf{B}^3\mathsf{A}^2-2^4\cdot 23\cdot 83\mathsf{B}^2\mathsf{A}^3 \\ +2^4\cdot 3^2\cdot 131\mathsf{B}\mathsf{A}^4-2^5\cdot 5\cdot 23\mathsf{A}^5, \\ (g_2'-g_2)(\mathsf{B}-3\mathsf{A})=2^2\cdot 5\cdot\mathsf{E}(2^2\mathsf{B}^2-17\mathsf{A}\mathsf{B}+2^4\mathsf{A}^2), \end{gathered}\right. \tag{7}\]
aus denen sich nun wieder ohne weiteres die Formeln für \(g_2\) und \(g_2'\), einzeln genommen, ergeben.

Die bisher gewonnenen Resultate genügen bereits, um \(J\) im Modulsystem der \(\Gamma_{32}\) darzustellen. \emph{Wir finden in der That nach elementarer Zwischenrechnung als Ausdruck von \(J\) in den beiden für die \(\Gamma_{32}\) zu Grunde gelegten Functionen \(\sigma\) und \(\tau\):}
\NFolio{II}{456}\[\left\{\begin{aligned} 6^3J\tau\{(13\tau^5-280\tau^4+328\tau^3-125\tau^2+19\tau-1)-\sigma(35\tau^2-12\tau+1)\}^3& \\ =\{(3680\tau^5-18864\tau^4+30588\tau^3-19360\tau^2+5171\tau-481)& \\ -120\cdot\sigma\cdot(16\tau^2-17\tau+4)\}^3(1-3\tau).& \end{aligned}\right.\text{\Sic{k385}\Sic{k386}} \tag{8}\]
Der Ausdruck für die transformierte Grösse \(J(31\omega)\) entspringt aus (8) einfach dadurch, dass wir bei unverändertem \(\tau\) das Zeichen von \(\sigma\) wechseln; beide Gleichungen im Verein mit (7) \Go{de-f-II-450}{p. 450} bilden uns dann im bekannten Sinne ein Äquivalent für die zu \(n=31\) gehörende Modulargleichung erster Stufe.

Bei einer vollständigen Behandlung der Transformation 31\textsuperscript{ter} Ordnung würde sich nunmehr die Discussion der einfachsten \emph{formentheoretischen Resolventen \(32^{\text{sten}}\) Grades} anschliessen. Hier gewinnen wir offenbar die denkbar einfachste Gleichung, wenn wir das Quadrat der Modulform \(\mathsf{A}\) zur Unbekannten \(x\) setzen. Da nämlich \(\mathsf{A}\) und also auch die mit \(\mathsf{A}\) gleichberechtigten Moduln in den Polygonspitzen durchgehends verschwinden, so werden die Coefficienten der zugehörigen Resolvente solche ganze Modulformen erster Stufe sein, die alle den Factor \(\Delta\) aufweisen. Die fragliche Resolvente hat demnach die Gestalt:
\[x^{32}+a\cdot\Delta x^{26}+b\cdot g_2\Delta x^{24}+c\cdot g_3\Delta x^{23}+d\cdot g_2^2\Delta x^{22}+\cdots=0. \tag{9}\]
Die vollständige Berechnung dieser Gleichung bietet natürlich keine principielle Schwierigkeit; doch müssen wir davon absehen, da die zu diesem Ende durchzuführenden numerischen Rechnungen zu umfänglich sind.

Immerhin ist es wichtig, auf die Gleichung (9) hingewiesen zu haben, weil wir hier \emph{nicht} mit jener formentheoretischen Transformationsgleichung zu thun haben, deren allgemeine Theorie wir oben (\Go{de-f-II-72}{p. 72} u. f.) entwarfen. Diese letztere Gleichung hat vielmehr hier bei \(n=31\) das Quadrat der Modulform:
\[\sqrt[24]{\overline{\Delta}\Delta^5}=\frac{\mathsf{A}\mathsf{Z}(\mathsf{B}-7\mathsf{A})-\mathsf{A}\mathsf{H}(\mathsf{B}-5\mathsf{A})}{2(3\mathsf{A}-\mathsf{B})}\text{\Sic{k387}} \tag{10}\]
zur Wurzel, und dieses Quadrat gehört bereits zur Dimension \(-6\), ist also weniger einfach, als die Wurzel von (9). Die gleichen Verhältnisse treffen wir übrigens bei allen Primzahlordnungen \(n\) an, die nicht mit \(11\Mod{12}\) congruent sind. In all' diesen Fällen weist eben das Polygon \(F_{n+1}\) Ausnahmepunkte \(a\) bez. \(b\) auf, und die zugehörigen Modulformen \((-1)^{\text{ter}}\) und \((-2)^{\text{ter}}\) Dimension, welche sich doch allererst zur Bildung formentheoretischer Resolventen empfehlen, müssen in diesen Ausnahmepunkten feste Nullpunkte aufweisen. Von den Wurzeln der Multiplicatorgleichungen des vorigen Abschnitts gilt dies aber nicht, dieselben sind vielmehr innerhalb der \(\omega\)-Halbebene allenthalben von Null verschieden. Hierin haben wir denn auch den \NFolio{II}{457}Grund zu sehen, warum wir l. c. bei den Multiplicatorgleichungen erster Stufe eine vierfache Fallunterscheidung für die Primzahlordnung \(n\) nach dem Zahlmodul 12 zu treffen hatten.

\SecHead{\SecMark{2-5-6-s4}{§ 4. Die zu n=35 gehörende Fläche F₄₈ und ihr einfachstes Modulsystem}}{§ 4.}{Die zu \(n=35\) gehörende Fläche \(F_{48}\) und ihr einfachstes Modulsystem.}
Um wenigstens an einem Beispiele den Charakter zusammengesetzter \(n\) zu erläutern, besprechen wir jetzt weiter die Ordnung \(n=35\). Da \(\psi(35)=48\) ist, so wird das Transformationspolygon 48 Doppeldreiecke umfassen, deren Anordnung nach den allgemeinen Sätzen von \Go{de-f-II-50}{p. 50} ff. in Erfahrung zu bringen ist. Wir haben insbesondere als Verzweigung der über der \(J\)-Ebene gelagerten Riemann'schen Fläche \(F_{48}\): \emph{Bei \(J=0\) hängen die \(48\) Blätter zu je drei in \(16\) Verzweigungspunkten zusammen; bei \(J=1\) hängen sie zu je zwei in \(24\) Verzweigungspunkten zusammen; endlich haben wir vier Punkte der Fläche mit \(J=\infty\), die wir als \(c_1\), \(c_2\), \(c_3\) und \(c_4\) bezeichnen mögen: im Verzweigungspunkt \(c_1\) hängen \(35\) Blätter der Fläche cyclisch zusammen, bei \(c_2\) deren sieben, bei \(c_3\) fünf, während endlich ein letztes Blatt, welches \(c_4\) trägt, bei \(J=\infty\) isoliert verläuft.} Man bestimmt hieraus leicht \(p=3\) als das Geschlecht der Fläche \(F_{48}\).

Es ist nun \(\Gamma_{48}\) als Untergruppe vom Index 6 in der zu \(n=7\) gehörenden Gruppe \(\Gamma_8\) enthalten, deren Fundamentalpolygon in I \Go{de-f-I-742}{p. 742} dargestellt ist. Auch die aus diesem Polygon durch Deformation entspringende einfach bedeckte Ebene mit ihren sechzehn Bereichen ist l. c. in \Go{de-fig-1-105}{Fig. 105} graphisch dargestellt, und es muss nun möglich sein, durch sechsfache Überlagerung dieser Ebene \(F_8\) unter charakteristischer Verzweigung unsere Riemann'sche Fläche \(F_{48}\) herzustellen. Wie diese Verzweigung beschaffen ist, wird man leicht feststellen. In der That werden Verzweigungspunkte nur eintreten erstlich in den beiden Punkten \(c\) der Ebene \(F_8\), wo der seinerzeit zu Grunde gelegte Hauptmodul \(\tau\) die Werte 0 und \(\infty\) annimmt, zweitens aber in den beiden Ausnahmepunkten \(b\) von \(F_8\), woselbst \(\tau\) die beiden Werte \(\frac{-13\pm 3i\sqrt{3}}{2}\) annimmt (cf. (12) \Go{de-f-II-61}{p. 61}). \emph{Sowohl bei \(\tau=0\) wie bei \(\tau=\infty\) verläuft je ein Blatt der sechsblättrigen Fläche isoliert, während jeweils die fünf übrigen cyclisch zusammenhängen; an den beiden Stellen \(\tau=\frac{-13\pm 3i\sqrt{3}}{2}\) hängen endlich die Blätter zu dreien in zweimal zwei Verzweigungspunkten zusammen.} Die Angabe \(p=3\) findet man von hier aus bestätigt.

Endlich ist \(\Gamma_{48}\) als Untergruppe des Index 8 in der zu \(n=5\) gehörenden Gruppe \(\Gamma_6\) enthalten, deren Polygon man in den beiden \NFolio{II}{458}charakteristischen Gestalten in I \Go{de-f-I-635}{p. 635} vorfindet. Durch achtfache Überdeckung der Ebene \(F_6\) wird man demnach \(F_{48}\) herstellen können, und dabei finden sich Verzweigungen wieder nur in den beiden Punkten \(c\), sowie in den beiden Ausnahmepunkten \(a\), welche das Polygon \(F_6\) aufweist; in jenen Punkten nimmt der zugehörende Hauptmodul \(\tau\) die Werte 0, \(\infty\) an, in diesen aber zufolge (11) \Go{de-f-II-61}{p. 61} die Werte \(-11\pm 2i\). Man findet nun durch eine leichte Betrachtung: \emph{Bei \(\tau=0\) und \(\tau=\infty\) verläuft je ein Blatt der achtblättrigen Fläche isoliert, während die sieben andern jeweils cyclisch zusammenhängen; an den beiden Stellen \(\tau=-11\pm 2i\) ordnen sich die Blätter zu Paaren in zweimal vier Verzweigungspunkte zusammen.} Diese Angaben bestätigen das Geschlecht \(p=3\) der \(F_{48}\) aufs neue.

Man wolle nunmehr der Gruppe \(\Gamma_{48}\) die zu \(n=35\) gehörende Operation \(W\) zusetzen und benenne die solchergestalt erweiterte Gruppe nach Analogie der früheren Bezeichnungsweise durch \(\Gamma_{(35)}\). Die vier Punkte \(c\) des Polygon\Sic{k262} \(F_{48}\) werden durch \(W\) zu Paaren permutiert, und zwar vertauschen sich \(c_1\) und \(c_4\) einerseits und \(c_2\) und \(c_3\) andrerseits. \emph{Das durch Hälftung von \(F_{48}\) entspringende Polygon \(F_{(35)}\) wird demgemäss noch zwei Spitzen \(c\) aufweisen}, ein Umstand, auf welchen wir sogleich zurückkommen. Die Fixpunkte von \(W\) auf \(F_{48}\), d. h. die im Innern der \(\omega\)-Halbebene gelegenen Ecken des Polygons \(F_{(35)}\), entsprechen natürlich wieder den Formclassen der Determinanten \(D=-35\) und \(D=-140\). In diesem Betracht haben wir uns folgende reducierte Formen anzumerken:
\[\begin{aligned} D&=-35, & &(1, 1, 9), & &(3, \pm 1, 3), \\ D&=-140, & &(1, 0, 35), & &(3, \pm 2, 12), & &(4, \pm 2, 9). \end{aligned}\]
Hierbei haben wir die beiden Formen \((3, \pm 1, 3)\) besonders zu zählen, obwohl sie einander äquivalent sind und im Sinne von I \Go{de-f-I-250}{p. 250} nur die erste reduciert sein würde. Indessen müssen wir die bez. Untersuchungen von \Go{de-f-II-189}{p. 189} dahingehend ergänzen, dass bei jenen Abzählungen die ambigen Classen in der Regel doppelt zu zählen sind\Fn{Man wolle bei der fraglichen Abzählung eine ambige Classe stets und nur dann einfach zählen, wenn ihr in das Transformationspolygon übertragener repräsentierender Punkt auf einer Symmetrielinie der Operation \(A\) gelegen ist. In allen übrigen Fällen liefert die auf \(F_\psi\) übertragene Smith'sche Curve \emph{zwei} zu jener ambigen Classe gehörende Schnittpunkte mit Dreiecksseiten der Einteilung von \(F_\psi\); vgl. hier überall die ausführlichen Darlegungen \Go{de-f-II-187}{p. 187} ff.}; im vorliegenden Falle ist in der That jede der beiden Formen \((3, \pm 1, 3)\) als reduciert zu zählen. Indem hiernach \(W\) im Polygon \(F_{48}\) acht Fixpunkte aufweist, wird \(F_{48}\) als zweiblättrig überdeckte Fläche \(F_{(35)}\) mit \NFolio{II}{459}acht Verzweigungspunkten vorgestellt werden können. Umgekehrt folgt hieraus sofort, \emph{dass das Polygon \(F_{(35)}\) zum Geschlechte \(p=0\) gehört, und dass demgemäss die Fläche \(F_{(48)}\)\Sic{k264} eine hyperelliptische ist.} Hiermit ist für die functionentheoretische Behandlung des Falles \(n=35\) der Weg gewiesen.

Die besonders leichte Zugänglichkeit zusammengesetzter Ordnungen \(n\) bewährt sich im vorliegenden Falle \(n=35\) dadurch, dass wir hier gar nicht auf die allgemeinen Ansätze von Kap. 3 zurückzugreifen brauchen, vielmehr mit den transformierten Werten der Discriminante bereits zum Ziele kommen. Man bilde sich nämlich den Ausdruck:
\[\frac{\Delta\left(\sqrt{5}\,\omega_1, \frac{\omega_2}{\sqrt{5}}\right)\cdot\Delta\left(\sqrt{7}\,\omega_1, \frac{\omega_2}{\sqrt{7}}\right)}{\Delta\left(\sqrt{35}\,\omega_1, \frac{\omega_2}{\sqrt{35}}\right)\cdot\Delta(\omega_1, \omega_2)}; \tag{1}\]
derselbe gehört nicht nur zur \(\Gamma_{48}\), sondern geht auch bei der Operation:
\[(W)\quad \omega_1'=\frac{i\omega_2}{\sqrt{35}}, \quad \omega_2'=\frac{\omega_1\sqrt{35}}{i} \tag{2}\]
in sich selbst über, stellt also eine zur \(\Gamma_{(35)}\) gehörende Modulfunction dar. Aber diese letztere kann höchstens in den beiden Polygonspitzen \(c\) verschwinden oder unendlich werden, und thatsächlich wird (1) bei \(\omega=i\infty\) zufolge leichter Rechnung mit \(r^{-24}\) proportional. \emph{Demzufolge stellt die \(24^{\text{ste}}\) Wurzel des Ausdrucks \((1)\) einen Hauptmodul der Gruppe \(\Gamma_{(35)}\) dar, welcher bei \(\omega=i\infty\) seinen Unstetigkeitspunkt, in der anderen Polygonspitze aber seinen Nullpunkt aufweist}\Fn{Ausdrücke der Art (1) sind es, von denen Hr. \Name{Kiepert} in seinen wiederholt genannten Arbeiten einen ausgedehnten Gebrauch macht; über den vorliegenden Fall \(n=35\) vgl. man insbesondere Math. Ann. Bd. 37 p. 395.}.

Um mit leicht zugänglichen Modulformen zu thun zu haben, schreiben wir etwa:
\[\left\{\begin{aligned} \mathsf{A}(\omega_1, \omega_2)&=\sqrt[24]{\Delta}(5\omega_1, \omega_2)\cdot\sqrt[24]{\Delta}\,7\omega_1, \omega_2), \\ \mathsf{B}(\omega_1, \omega_2)&=\sqrt[24]{\Delta}(35\omega_1, \omega_2)\cdot\sqrt[24]{\Delta}(\omega_1, \omega_2) \end{aligned}\right.\text{\Sic{k263}} \tag{3}\]
und fixieren den Hauptmodul \(\tau(\omega)\) der Gruppe \(\Gamma_{(35)}\) in der Gestalt:
\[\tau(\omega)=\frac{\mathsf{A}}{\mathsf{B}}. \tag{4}\]
Als Anfangsglieder der Reihenentwicklungen für \(\mathsf{A}\) und \(\mathsf{B}\) berechnet man von (6) \Go{de-f-II-375}{p. 375} aus ohne Mühe:
\[\left\{\begin{aligned} \mathsf{A}&=\frac{2\pi}{\omega_2}r^{\frac{1}{2}}(1-r^5-r^7-r^{10}+r^{12}+\cdots), \\ \mathsf{B}&=\frac{2\pi}{\omega_2}r^{\frac{3}{2}}(1-r-r^2+r^5+r^7-r^{12}+\cdots). \end{aligned}\right. \tag{5}\] \NFolio{II}{460}Jede dieser Modulformen ist auf \(F_{(35)}\) von der Wertigkeit \emph{zwei}; \(\mathsf{A}\) weist in der Spitze bei \(\omega=i\infty\) einen Nullpunkt der Ordnung \(\frac{1}{2}\) auf, in der anderen Spitze aber einen solchen der Ordnung \(\frac{3}{2}\); \(\mathsf{B}\) verhält sich gerade umgekehrt. Wie man leicht bestätigt, bleiben beide Formen gegenüber der homogenen Operation \(W\) unverändert.

Die Ergänzung der \(\mathsf{A}\), \(\mathsf{B}\) zu einem vollen Modulsystem der \(\Gamma_{48}\) geschehe nun in gewohnter Weise durch Verwertung der überall endlichen Integrale der \(\Gamma_{48}\). Es sei \(f(\mathsf{A}, \mathsf{B})\) diejenige homogene Verbindung achten Grades von \(\mathsf{A}\) und \(\mathsf{B}\), welche auf \(F_{48}\) in den acht Fixpunkten von \(W\) je doppelt zu Null wird. Dann schreibe man:
\[\mathsf{E}(\omega_1, \omega_2)=\sqrt{f(\mathsf{A}, \mathsf{B})} \tag{6}\]
und beweise, dass die beiden Integrale:
\[\int \mathsf{A}^2\cdot(\omega_1 d\omega_2-\omega_2 d\omega_1), \quad \int\frac{\mathsf{A}_0 d\mathsf{B}_0-\mathsf{B}_0 d\mathsf{A}_0}{\mathsf{E}_0}\cdot{\mathsf{A}_0}^2\]
bis auf einen Factor mit einander übereinstimmen müssen; im zweiten Integrale sind die Benennungen \(\mathsf{A}_0\) etc. im früheren Sinne (\Go{de-f-II-450}{p. 450}) gebraucht. Es ergiebt sich für \(\mathsf{E}\) die Darstellung:
\[\left(\frac{\omega_2}{2\pi}\right)^4\mathsf{E}=c\cdot\frac{\mathsf{A}_0 d\mathsf{B}_0-\mathsf{B}_0 d\mathsf{A}_0}{d\omega},\]
und wir berechnen insbesondere als Anfangsglieder für die Potenzentwicklung der so gewonnenen Modulform:
\[\mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^4 r^2(1-2r-3r^2+10r^5-3r^6+12r^7-5r^8-4r^9+8r^{10}+\cdots). \tag{7}\]
Die Modulform \(\mathsf{E}\) wechselt gegenüber der Operation \(W\) das Vorzeichen und besitzt, auf dem Polygon \(F_{(35)}\) gemessen, die Wertigkeit 8; es finden sich in der That acht Nullpunkte, je von der Ordnung \(\frac{1}{2}\), auf \(F_{(35)}\) in den acht im Innern der \(\omega\)-Halbebene gelegenen Ecken dieses Polygons, ausserdem aber in den beiden Spitzen von \(F_{(35)}\) je ein Nullpunkt der Ordnung 2.

Die ausführliche Berechnung des Ausdrucks \(f(\mathsf{A}, \mathsf{B})\) geschieht jetzt in der gewöhnlichen Art durch Einsetzen der Reihenentwicklungen (5) und (7). \emph{Man findet solchergestalt als hyperelliptische Relation des Geschlechtes \(p=3\) zwischen \(\mathsf{A}\), \(\mathsf{B}\) und \(\mathsf{E}\)}:
\[\begin{aligned} \mathsf{E}^2=\mathsf{A}^8&-4\mathsf{A}^7\mathsf{B}-6\mathsf{A}^6\mathsf{B}^2-4\mathsf{A}^5\mathsf{B}^3-9\mathsf{A}^4\mathsf{B}^4+4\mathsf{A}^3\mathsf{B}^5-6\mathsf{A}^2\mathsf{B}^6 \\ &+4\mathsf{A}\mathsf{B}^7+\mathsf{B}^8. \end{aligned} \tag{8}\]
Für die nicht-homogene Schreibweise benutzen wir wie früher die Bezeichnungen:
\[\frac{\mathsf{E}}{\mathsf{B}^4}=\sigma(\omega), \quad \frac{\mathsf{A}}{\mathsf{B}}=\tau(\omega). \tag{9}\] \NFolio{II}{461}\emph{Das in \(\sigma\) und \(\tau\) gegebene volle System von Modulfunctionen der \(\Gamma_{48}\) ist alsdann der folgenden algebraischen Relation unterworfen:}
\[\sigma^2=\tau^8-4\tau^7-6\tau^6-4\tau^5-9\tau^4+4\tau^3-6\tau^2+4\tau+1. \tag{10}\]

\SecHead{\SecMark{2-5-6-s5}{§ 5. Darstellung der Hauptmoduln der zu n=7 und n=5 gehörenden Gruppen Γ₈ und Γ₆ durch die Moduln der zu n=35 gehörigen Γ₄₈}}{§ 5.}{Darstellung der Hauptmoduln der zu \(n=7\) und \(n=5\) gehörenden Gruppen \(\Gamma_8\) und \(\Gamma_6\) durch die Moduln der zu \(n=35\) gehörigen \(\Gamma_{48}\).}
Das Transformationspolygon \(F_{48}\) hatten wir zu Beginn des vorigen Paragraphen in zwei Riemann'sche Flächen verwandelt, von denen die eine \emph{sechsblättrig}, die andere \emph{achtblättrig} über einer Ebene gelagert war; beide Male wurden auch die Verzweigungspunkte nach Art und Lage angegeben. Wir werden jetzt hinterher die algebraischen Functionen kennen lernen wollen, welche gerade diese beiden charakteristischen Abbildungen des Polygons \(F_{48}\) leisten, und haben zu diesem Ende die rationalen Ausdrücke der fraglichen Functionen in \(\sigma\) und \(\tau\) abzuleiten.

Als Functionen von \(\omega\) betrachtet sind natürlich diese beiden Grössen die Hauptmoduln jener beiden Untergruppen \(\Gamma_8\) und \(\Gamma_6\), welche der Transformation der Ordnung \(n=7\) bez. \(n=5\) zu Grunde liegen. Um Verwechslungen mit dem im vorigen Paragraphen unter (4) eingeführten Modul \(\tau(\omega)\) zu meiden, nennen wir die Hauptmoduln der \(\Gamma_8\) bez. \(\Gamma_6\) etwa \(x(\omega)\) und \(z(\omega)\) und lesen vorab von \Go{de-f-II-61}{p. 61} als Beziehungen von \(x\) und \(z\) zu \(J\) die folgenden ab:
\[\left\{\begin{aligned} J:J-1:1&=(x^2+13x+49)(x^2+5x+1)^3 \\ &\quad:(x^4+14x^3+63x^2+70x-7)^2:1728x, \\ J:J-1:1&=(z^2+10z+5)^3:(z^2+22z+125)(z^2+4z-1)^2:1728z. \end{aligned}\right. \tag{1}\]
Wenn man will, kann man die hiermit eingeführten \(x\), \(z\) als volles Modulsystem der \(\Gamma_{48}\) annehmen, wobei alsdann zwischen beiden Grössen die Relation des Geschlechtes \(p=3\) besteht:
\[z(x^2+13x+49)(x^2+5x+1)^3-x(z^2+10z+5)^3=0. \tag{2}\]
Im Anschluss hieran können wir es geradezu als die von uns zu lösende Aufgabe angeben, dass wir die rationale Transformation:
\[x=R_1(\sigma, \tau), \quad z=R_2(\sigma, \tau) \tag{3}\]
aufstellen sollen, durch welche die Relation (2) in die hyperelliptische Normalform (10) des vorigen Paragraphen übergeht.

Das eben bezeichnete Problem lösen wir nun wieder durch formentheoretische Betrachtungen, bei denen wir die Darstellungen (5) \Go{de-f-II-64}{p. 64} von \(x\) und \(z\) verwerten.

\NFolio{II}{462}Gehen \(x\) und \(z\) durch Ausübung der Operation \(W\) in \(x'\) und \(z'\) über, so haben wir erstlich für \(x\):
\[x=7\sqrt[6]{\frac{\Delta\left(\sqrt{7}\,\omega_1, \frac{\omega_2}{\sqrt{7}}\right)}{\Delta(\omega_1, \omega_2)}}, \quad x'=7\sqrt[6]{\frac{\Delta\left(\sqrt{5}\,\omega_1, \frac{\omega_2}{\sqrt{5}}\right)}{\Delta\left(\sqrt{35}\,\omega_1, \frac{\omega_2}{\sqrt{35}}\right)}}. \tag{4}\]
Das Product dieser beiden Ausdrücke führt nach den Formeln des vorigen Paragraphen direct auf:
\[xx'=49\tau^4(\omega). \tag{5}\]
Andrerseits berechne man für die Differenz der \(x\), \(x'\) den Ausdruck:
\[\begin{gathered} \frac{(x'-x)\mathsf{B}^4}{\mathsf{E}}=\frac{x'-x}{\sigma}= \\ -\frac{\sqrt[6]{\Delta}\left(\sqrt{7}\,\omega_1, \frac{\omega_2}{\sqrt{7}}\right)\cdot\sqrt[6]{\Delta}\left(\sqrt{35}\,\omega_1, \frac{\omega_2}{\sqrt{35}}\right)-\sqrt[6]{\Delta}\left(\sqrt{5}\,\omega_1, \frac{\omega_2}{\sqrt{5}}\right)\cdot\sqrt[6]{\Delta}(\omega_1, \omega_2)}{5\mathsf{E}(\omega_1, \omega_2)} \end{gathered} \tag{6}\]
und unterziehe nun den hier rechter Hand stehenden Quotienten auf dem Polygon \(F_{(35)}\) einer formentheoretischen Discussion. Dieser Quotient gehört nicht nur zur \(\Gamma_{48}\), sondern bleibt auch gegenüber \(W\) unverändert und stellt demgemäss eine rationale Function von \(\tau(\omega)\) dar. Der Zähler des fraglichen Quotienten (wie auch der Nenner) hat auf \(F_{(35)}\) die Wertigkeit 8, und zwar liegen zwei Nullpunkte der Ordnung 1 in den beiden Spitzen, acht weitere Nullpunkte jeweils von der Ordnung \(\frac{1}{2}\) in den acht im Innern der Halbebene gelegenen Ecken von \(F_{(35)}\). Unter Rücksicht auf das Verhalten von \(\mathsf{E}\) schliesst man von hier aus auf den Ansatz:
\[\frac{x'-x}{\sigma}=\frac{a\tau^2+b\tau+c}{\tau}\]
und findet bei Gelegenheit der üblichen Bestimmung von \(a\), \(b\), \(c\) eine Bestätigung der vollzogenen Schlussweise; es ergiebt sich
\[x'-x=\frac{\sigma(\tau^2-3\tau-1)}{\tau}. \tag{7}\]
Wenn wir jetzt (5) und (7) zur Berechnung von \(x\) und \(x'\) vereinen, so muss sich die dabei auftretende Quadratwurzel durch \(\sigma\) und \(\tau\) rational darstellen lassen. Dem ist in der That so, und wir erhalten nach elementarer Zwischenrechnung als \emph{rationale Ausdrücke von \(x\) und \(x'\) in \(\sigma\) und \(\tau\)}:
\[x, x'=\frac{\tau^6-5\tau^5+5\tau^3-5\tau-1\mp\sigma(\tau^2-3\tau-1)}{2\tau}. \tag{8}\]

Die Behandlung des Hauptmoduls \(z\) geschieht nach einer durchaus analogen Methode. Man knüpfe hier an die Darstellungen an:
\NFolio{II}{463}\[z=5\sqrt{5}\sqrt[4]{\frac{\Delta\left(\sqrt{5}\,\omega_1, \frac{\omega_2}{\sqrt{5}}\right)}{\Delta(\omega_1, \omega_2)}}, \quad z'=5\sqrt{5}\sqrt[4]{\frac{\Delta\left(\sqrt{7}\,\omega_1, \frac{\omega_2}{\sqrt{7}}\right)}{\Delta\left(\sqrt{35}\,\omega_1, \frac{\omega_2}{\sqrt{35}}\right)}}, \tag{9}\]
aus denen sich einerseits unmittelbar die Formel:
\[z'z=125\tau^6 \tag{10}\]
ergiebt, sowie andrerseits vermöge einer kurzen formentheoretischen Discussion der Ansatz:
\[\frac{z'-z}{\sigma}=\frac{\mathsf{A}^5+a\mathsf{A}^4\mathsf{B}+b\mathsf{A}^3\mathsf{B}^2+c\mathsf{A}^2\mathsf{B}^3+d\mathsf{A}\mathsf{B}^4+e\mathsf{B}^5}{\mathsf{A}^2\mathsf{B}^3}.\]
Die in der letzten Gleichung rechter Hand enthaltenen numerischen Coefficienten werden in der bekannten Weise ausgewertet und führen \emph{für \(z\) und \(z'\) auf die Darstellungen:}
\[z, z'=\frac{(\tau^8-7\tau^7+7\tau^6+14\tau^5+14\tau^3-7\tau^2-7\tau-1)\mp\sigma(\tau^4-5\tau^3+2\tau^2+5\tau+1)}{2\tau}. \tag{11}\]

Durch (8) und (11) ist nun in der That die rationale Transformation angegeben, durch welche die hyperelliptische Relation (2) in die Normalgestalt \(f(\sigma, \tau)=0\) übergeführt wird. Auf der andern Seite kann man jetzt auf zweierlei Weise \emph{den rationalen Ausdruck von \(J\) (und \(J'\)) durch das Modulsystem \(\sigma\), \(\tau\)} bilden; man wird zu diesem Ende entweder den Ausdruck (8) von \(x\) in die erste Gleichung (1) einsetzen, oder aber den Ausdruck (11) von \(z\) in die zweite Gleichung (1). Beide so entspringenden Darstellungen von \(J\) sind alsdann vermöge der zwischen \(\sigma\) und \(\tau\) bestehenden Relation in einander überführbar. Doch sehen wir von der Durchführung dieser Rechnung hier ab.

\SecHead{\SecMark{2-5-6-s6}{§ 6. Das zu n=47 gehörende Transformationspolygon F₄₈ und seine Modulformen (-1)ter und (-2)ter Dimension}}{§ 6.}{Das zu \(n=47\) gehörende Transformationspolygon \(F_{48}\) und seine Modulformen \((-1)^{\text{ter}}\) und \((-2)^{\text{ter}}\) Dimension.}
Über \(n=35\) hinaus berücksichtigen wir nur noch die Primzahlordnungen \(n\) und unter ihnen einzig diejenigen der Form \(n=4h+3\), weil uns für diese Fälle die analytischen Ansätze von Kapitel 3 im reichhaltigeren Maasse Hülfsmittel zur Verfügung stellen, als für \(n=4h+1\). Der nächste zu discutierende Fall würde hiernach \(n=43\) sein, dessen Riemann'sche Fläche \(F_{44}\) zum Geschlechte \(p=3\) gehört. Die Classenanzahl der Formen für \(D=-43\) und \(D=-172\) aber ist vier, und eben dieserhalb wird die Riemann'sche Fläche \(F_{(43)}\), welche durch die bekannte Hälftung des Polygons \(F_{44}\) entspringt, zum Geschlechte \(p=1\) gehören müssen. Die Fläche \(p=3\) ist also nicht mehr hyperelliptisch. Es liegt in diesen Verhältnissen eine doppelte \NFolio{II}{464}Complication begründet: erstlich sind selbstverständlich die Modulfunctionen einer Fläche \(p=1\) einer directen functionentheoretischen Betrachtung schwieriger zugänglich als diejenigen einer Fläche \(p=0\); andrerseits gewinnen wir, da es nur \emph{eine} Formclasse für \(D=-43\) giebt, vom Ansatz (2) \Go{de-f-II-355}{p. 355} auch nur eine einzige Modulform \((-1)^{\text{ter}}\) Dimension \(\mathsf{A}_0\). Nun könnte man freilich auch noch die übrigen Ansätze des Kap. 3 für \(n=43\) specialisieren, sowie namentlich auch die beiden Formen:
\[\sqrt[4]{\Delta}\left(\sqrt{43}\,\omega_1, \frac{\omega_2}{\sqrt{43}}\right)\pm\sqrt[6]{\Delta}(\omega_1, \omega_2)\text{\Sic{k265}}\]
heranholen. Aber man kann doch, um von hier aus \emph{alle drei} Functionen \(\varphi\) der Fläche \(F_{44}\) des Geschlechtes \(p=3\) zu gewinnen, wie es scheint, umständlichen formentheoretischen Betrachtungen nicht aus dem Wege gehen. Wir wenden uns bei dieser Sachlage sofort zum Falle \(n=47\), dessen Behandlung sich derjenigen von \(n=31\) ganz analog gestalten lässt.

Die zu \(n=47\) gehörende Fläche \(F_{48}\) weist die für Primzahlen \(n\) der Gestalt \(n=12h-1\) überhaupt charakteristische Verzweigung auf: \emph{Bei \(J=\infty\) verläuft ein Blatt isoliert, die \(47\) übrigen hängen im Cyclus zusammen, bei \(J=0\) hängen die \(48\) Blätter zu dreien in \(16\), bei \(J=1\) zu zweien in \(24\) Verzweigungspunkten zusammen. Die Fläche \(F_{48}\) weist daraufhin das Geschlecht \(p=4\) auf.}

Ferner haben wir die Ergebnisse: Die reducierten Formen der Determinanten \(D=-47\) und \(D=-188\) sind:
\[\left\{\begin{array}{llll} D=-47, & (1, 1, 12), & (2, \pm 1, 6), & (3, \pm 1, 4), \\ D=-4\cdot 47, & (1, 0, 47), & (3, \pm 2, 16), & (7, \pm 6, 8). \end{array}\right. \tag{1}\]
Die Transformation \(W\) der Fläche \(F_{48}\) in sich besitzt auf derselben hiernach zehn Fixpunkte\Fn{Wie man leicht nachweist, sind die ambigen Classen (1) hier je einfach zu zählen.}, und also ist wiederum eine unmittelbare Folge: \emph{Die Gruppe \(\Gamma_{(47)}\), welche aus \(\Gamma_{48}\) durch Zusatz von \(W\) entspringt, gehört zum Geschlechte \(p=0\), so dass \(F_{48}\) eine hyperelliptische Fläche ist.} Wir werden dieses Resultat sogleich auf functionentheoretischem Wege bestätigt sehen.

Da sich unter den fünf Formclassen der Determinante \(D=-47\) eine ambige findet, so liefert der allgemeine Ansatz (2) \Go{de-f-II-355}{p. 355} für gegenwärtigen Fall \(n=47\) im ganzen \emph{drei} Modulformen \((-1)^{\text{ter}}\) Dimension, die wir der Gewohnheit halber durch \(\mathsf{B}\), \(\mathsf{B}'\), \(\mathsf{B}''\) bezeichnen. Ihr analytisches Bildungsgesetz spricht sich am einfachsten in der nachfolgenden Gestalt aus:
\NFolio{II}{465}\[\left\{\begin{aligned} \mathsf{B}(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+47y^2}{4}}, \quad x\equiv y\Mod{2}, \\ \mathsf{B}'(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+47y^2}{8}}, \quad x\equiv y\Mod{4}, \\ \mathsf{B}''(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+47y^2}{12}}, \quad x\equiv y\Mod{6}. \end{aligned}\right. \tag{2}\]
Indessen eignet es sich für die Rechnungen noch mehr, statt dieser drei Formen die nachfolgenden drei Combinationen derselben zu gebrauchen:
\[\mathsf{B}_0=\frac{\mathsf{B}+\mathsf{B}''}{2}, \quad \mathsf{B}_1=\frac{\mathsf{B}-\mathsf{B}''}{2}, \quad \mathsf{B}_2=\frac{\mathsf{B}'-\mathsf{B}''}{2}; \tag{3}\]
die Anfangsglieder der Potenzentwicklungen der so eingeführten Modulformen sind:
\[\left\{\begin{aligned} \mathsf{B}_0&=\frac{2\pi}{\omega_2}(1+r+r^3+2r^6+r^7+r^8+r^9+r^{12}+3r^{14}+\cdots), \\ \mathsf{B}_1&=\frac{2\pi}{\omega_2}(r-r^3-r^6-r^8+r^9+r^{12}+r^{14}+\cdots), \\ \mathsf{B}_2&=\frac{2\pi}{\omega_2}(r^2-r^3-r^4+r^7+r^9-r^{14}+\cdots). \end{aligned}\right.\text{\Sic{k388}} \tag{4}\]

Eine Modulform der Dimension \(-1\) hat auf \(F_{48}\) die Wertigkeit 4. Da die drei Formen \(\mathsf{B}\) aber offenbar von einander linear-unabhängig sind und andrerseits, wie man aus (4) leicht ins einzelne nachweist, gemeinsame Nullpunkte auf \(F_{48}\) nicht aufweisen, so wird die Verbindung:
\[\varkappa\mathsf{B}_0+\lambda\mathsf{B}_1+\mu\mathsf{B}_2 \tag{5}\]
auf \(F_{48}\) zweifach unendlich viele Systeme von je vier beweglichen Nullpunkten festlegen. Durch Anwendung der in I \Go{de-f-I-559}{p. 559} ff. entwickelten allgemeinen Principien folgt hieraus unmittelbar: \emph{Setzt man die \(\mathsf{B}\) zu homogenen Coordinaten der Ebene, so erscheint in dieser letzteren das Polygon \(F_{48}\) eindeutig bezogen auf eine Curve vierter Ordnung.} Aber eine eigentliche ebene Curve vierter Ordnung kann höchstens das Geschlecht \(p=3\) aufweisen, nämlich in dem Falle, dass sie keine singulären Punkte besitzt. Unsere \(C_4\) der \(\mathsf{B}\) hat jedoch das Geschlecht \(p=4\); \emph{sie muss demnach notwendig eine doppelt-überdeckte \(C_2\) sein und wird, um als solche dem Geschlechte \(p=4\) anzugehören, zehn Verzweigungspunkte aufweisen müssen.} Der hyperelliptische Charakter der Fläche \(F_{48}\) ist solchergestalt aufs neue zur Evidenz gebracht.

Man kann übrigens ganz direct den Beweis führen, dass zwischen den drei Moduln \(\mathsf{B}\) eine quadratische Relation identisch besteht. Unter den sechs quadratischen Verbindungen der \(\mathsf{B}\) verschwinden nämlich die fünf:
\NFolio{II}{466}\[\mathsf{B}_0\mathsf{B}_1, \quad \mathsf{B}_0\mathsf{B}_2, \quad {\mathsf{B}_1}^2, \quad \mathsf{B}_1\mathsf{B}_2, \quad {\mathsf{B}_2}^2 \tag{6}\]
in den Polygonspitzen; diese also liefern, mit dem Differential \((\omega_1 d\omega_2-\omega_2 d\omega_1)\) multipliciert und integriert, fünf überall endliche Integrale der Fläche \(F_{48}\). Aber die letztere ist vom Geschlechte \(p=4\), und also besteht zwischen den Grössen (6) eine lineare Identität. Um die Gestalt der letzteren zu erfahren, addieren wir die fünf Verbindungen (6), mit unbestimmten Coefficienten versehen, zu einander und entwickeln den solchergestalt gewonnenen Ausdruck nach ansteigenden Potenzen von \(r\). Jene unbestimmten Coefficienten lassen sich alsdann nur in einer Weise so wählen, dass die Coefficienten dieser letzteren Potenzentwicklung nach \(r\) insgesamt mit Null identisch werden. \emph{Die hiermit skizzierte Rechnung liefert als Gestalt der in Rede stehenden quadratischen Relation zwischen den drei Moduln \(\mathsf{B}\):}
\[{\mathsf{B}_1}^2-\mathsf{B}_0\mathsf{B}_2=0; \tag{7}\]
wir werden dieselbe geometrisch als einen Kegelschnitt deuten, der auf das Polygon \(F_{(48)}\)\Sic{k266} der Gruppe \(\Gamma_{(48)}\)\Sic{k267} eindeutig bezogen ist. Die Gestalt der Relation (7) wird nun gleich weiter bei der Bildung eines vollen Modulsystems der Gruppe \(\Gamma_{48}\) massgeblich werden.

\SecHead{\SecMark{2-5-6-s7}{§ 7. Das volle Modulsystem der Γ₄₈ und die zugehörige hyperelliptische Relation zehnten Grades}}{§ 7.}{Das volle Modulsystem der \(\Gamma_{48}\) und die zugehörige hyperelliptische Relation zehnten Grades.}
Da die Riemann'sche Fläche \(F_{48}\) hyperelliptisch ist, so giebt es auf derselben \emph{zweiwertige} Functionen, und wir wählen unter ihnen insbesondere die nachfolgende:
\[\tau(\omega)=\frac{\mathsf{B}_2}{\mathsf{B}_1}=\frac{\mathsf{B}_1}{\mathsf{B}_0} \tag{1}\]
zum Gebrauch aus, deren Gestalt in den \(\mathsf{B}\) sich aus der eben gewonnenen Relation (7) zwischen den drei \(\mathsf{B}\) ergiebt.

Man bilde alsdann weiter (analog wie bei \(n=31\)) etwa aus \(\mathsf{B}_1\) und \(\mathsf{B}_2\) den Ausdruck zehnten Grades \(f(\mathsf{B}_1, \mathsf{B}_2)\), welcher neben je zehn einfachen Nullpunkten in den Polygonspitzen von \(F_{48}\) je in der Ordnung zwei in den zehn Fixpunkten der Operation \(W\) verschwindet. Im Anschluss an diesen Ausdruck \(f(\mathsf{B}_1, \mathsf{B}_2)\) definieren wir die ganze Modulform \((-5)^{\text{ter}}\) Dimension:
\[\mathsf{E}(\omega_1, \omega_2)=\sqrt{f(\mathsf{B}_1, \mathsf{B}_2)} \tag{2}\]
und führen wiederum eine zweite Darstellung von \(\mathsf{E}\) mit Hülfe der Integrale erster Gattung ein. Schreibt man hierbei zur Abkürzung
\[\beta_i=\frac{\omega_2}{2\pi}\mathsf{B}_i, \tag{3}\] \NFolio{II}{467}so ergeben sich unter Rücksicht auf die Überlegung des vorigen Paragraphen auf transcendentem Wege als Integrale erster Gattung:
\[\int\beta_0\beta_1 d\omega, \quad \int\beta_0\beta_2 d\omega, \quad \int\beta_1\beta_2 d\omega, \quad \int{\beta_2}^2 d\omega, \tag{4}\]
während wir andrerseits durch algebraische Betrachtung auf folgende Ausdrucksformen für diese Integrale der \(\Gamma_{48}\) kommen:
\[\int\frac{\beta_1 d\beta_2-\beta_2 d\beta_1}{\sqrt{f(\beta_1, \beta_2)}}\cdot{\beta_1}^{\nu}{\beta_2}^{3-\nu}, \quad \nu=0, 1, 2, 3. \tag{5}\]
Wie sich die lineare Abhängigkeit der Grössen (4) von den vier Grössen (5) gestaltet, brauchen wir nicht allgemein zu untersuchen; es genügt festzustellen, dass die beiden Integrale
\[\int{\beta_2}^2 d\omega, \quad \int\frac{\beta_1 d\beta_2-\beta_2 d\beta_1}{\sqrt{f(\beta_1, \beta_2)}}\cdot{\beta_2}^3\]
bei gemeinsamer unterer Grenze bis auf einen constanten Factor mit einander übereinstimmen, um von hier aus für die Modulform \(\mathsf{E}\) die unmittelbare Definition zu gewinnen:
\[\left(\frac{\omega_2}{2\pi}\right)^5\mathsf{E}(\omega_1, \omega_2)=r\beta_2\cdot\frac{\beta_1 d\beta_2-\beta_2 d\beta_1}{dr}. \tag{6}\]
Als Anfangsglieder der Potenzentwicklung der Modulform \(\mathsf{E}\) finden wir daraufhin:
\[\begin{aligned} \mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^5 r^5(1&-3r-r^2+4r^3+3r^4+10r^5-16r^6-19r^8-r^9 \\ &+30r^{10}-12r^{11}+\cdots). \end{aligned} \tag{7}\]

Als ein \emph{volles System von Modulformen} der \(\Gamma_{48}\) bringen wir \(\mathsf{E}\), \(\mathsf{B}_1\), \(\mathsf{B}_2\) in Vorschlag, was den Vorteil für sich hat, dass gemeinsame Nullpunkte dieser drei Formen einzig in den Polygonspitzen gelegen sind. Vermöge der mittlerweile gewonnenen Reihenentwicklungen können wir nun auch die ausführliche Gestalt des Ausdrucks \(f(\mathsf{B}_1, \mathsf{B}_2)\) berechnen und finden auf diesem Wege als \emph{algebraische Relation zwischen den Moduln \(\mathsf{E}\), \(\mathsf{B}_1\), \(\mathsf{B}_2\):}
\[\begin{aligned} \mathsf{E}^2={\mathsf{B}_1}^{10}&-6{\mathsf{B}_1}^9\mathsf{B}_2+11{\mathsf{B}_1}^8{\mathsf{B}_2}^2-24{\mathsf{B}_1}^7{\mathsf{B}_2}^3+19{\mathsf{B}_1}^6{\mathsf{B}_2}^4-16{\mathsf{B}_1}^5{\mathsf{B}_2}^5 \\ &-13{\mathsf{B}_1}^4{\mathsf{B}_2}^6+30{\mathsf{B}_1}^3{\mathsf{B}_2}^7-38{\mathsf{B}_1}^2{\mathsf{B}_2}^8+28\mathsf{B}_1{\mathsf{B}_2}^9-11{\mathsf{B}_2}^{10}. \end{aligned} \tag{8}\]

Um zur nicht-homogenen Schreibweise überzugehen, gestalten wir die bereits in (1) eingeführte zweiwertige Function \(\tau\) durch die folgende Bestimmung:
\[\sigma(\omega)=\frac{\mathsf{E}}{{\mathsf{B}_1}^5}, \quad \tau(\omega)=\frac{\mathsf{B}_2}{\mathsf{B}_1} \tag{9}\]
zu einem \emph{vollen System von Modulfunctionen der \(\Gamma_{48}\)} aus. Die zwischen \(\sigma\) und \(\tau\) bestehende hyperelliptische Relation weist alsdann die Gestalt auf:
\NFolio{II}{468}\[\begin{aligned} \sigma^2=1&-6\tau+11\tau^2-24\tau^3+19\tau^4-16\tau^5-13\tau^6+30\tau^7-38\tau^8 \\ &+28\tau^9-11\tau^{10}. \end{aligned} \tag{10}\]

Die Anwendung der erhaltenen Resultate auf die ganzzahligen quadratischen Formen der Determinanten \(D=\pm 47\) und \(-4\cdot 47\) gestaltet sich hier ganz ähnlich wie bei \(n=31\).

Nehmen wir zunächst \(D=+47\): Die Symmetrielinien, welche die durch:
\[\sigma'=-\overline{\sigma}, \quad \tau'=\overline{\tau} \tag{11}\]
dargestellte symmetrische Umformung der Fläche \(F_{48}\) in sich aufweist, liefern die zu \(n=47\) gehörende Smith'sche Curve. Am leichtesten lässt sich der Verlauf derselben verfolgen, wenn wir \(F_{48}\) als zweiblättrige Fläche über der \(\tau\)-Ebene anordnen. Da werden nach (1) \Go{de-2-5-6-s6}{§ 6} nur jene \emph{zwei} Verzweigungspunkte auf der reellen \(\tau\)-Axe liegen, welche den beiden damals genannten ambigen Formclassen zugewiesen sind. Demnach folgt aus (11) sofort: Auf der „im Raume geschlossenen \(F_{48}\)“ erfüllen die Punkte mit reellen Werten \(\tau\) zwei geschlossene einander in zwei Punkten überkreuzende Linien. Auf der einen sind die zugehörigen Werte \(\sigma\) reell, und dies ist die Symmetrielinie der durch \(\omega'=-\overline{\omega}\) definierten Transformation der \(F_{48}\) in sich; auf der anderen jener beiden Linien ist \(\sigma\) rein imaginär, und sie liefert die Smith'sche Curve der Determinante \(D=47\). Da \(F_{48}\) Ausnahmepunkte mit \(J=1\) nicht aufweist, so folgt vor allem, \emph{dass es nur \Sp{eine} sich selbst nicht inverse Classe von Formen der positiven Determinante \(D=47\) giebt.} Solches bestätigt man denn auch nach den Regeln von I \Go{de-f-I-250}{p. 250} sofort durch die Rechnung; es ergeben sich 23 reducierte Formen, welche sich zu einer einzigen Formenperiode zusammengliedern. Dabei treten nur an zwei Stellen dieser Periode Hauptreducierte auf, und eben deshalb wird sich die im ursprünglichen Polygon \(F_{48}\) gezeichnete Smith'sche Curve aus \emph{drei} Kreisbogensegmenten aufbauen; wir finden als deren Gleichungen:
\[\begin{gathered} 47(x^2+y^2)-1=0, \\ 23\cdot 47(x^2+y^2)\pm 2\cdot 47x+2=0. \text{ ---} \end{gathered}\]

Andrerseits steht die rechte Seite von (10) in interessanter Beziehung zu den Formen der \emph{negativen} Determinanten \(D=-47\) und \(-4\cdot 47\). Setzen wir nämlich in (10) für \(\sigma\) den Wert Null, so sind die zugehörigen zehn Werte \(\tau\) die singulären Moduln \(\tau\) der zweimal fünf Formclassen der Determinanten \(D=-47\), \(D=-4\cdot 47\). Demnach wird sich, eben diesen beiden Determinanten entsprechend, die ganze Function zehnten Grades auf der rechten Seite von (10) in zwei ebensolche Functionen fünften Grades spalten lassen, die gleichfalls \emph{ganzzahlige} \NFolio{II}{469}Coefficienten haben. Diese beiden Ausdrücke fünften Grades sind dank des Umstandes, dass die rechte Seite von (10) für \(\tau=0\), \(\pm 1\), \(\infty\) lauter primzahlige Werte annimmt, leicht aufgefunden, und wir erhalten so mit Rücksicht auf die Werteverteilung von \(\tau\) als \emph{Gleichungen der singulären Moduln \(\tau\) für \(D=-47\) und \(D=-4\cdot 47\):}
\[\left\{\begin{array}{ll} D=-47, & \tau^5-2\tau^4+\tau^3+\tau^2-\tau+1=0, \\ D=-4\cdot 47, & 11\tau^5-6\tau^4+15\tau^3-5\tau^2+5\tau-1=0. \end{array}\right. \tag{12}\]

Die hiermit geleistete Zerlegung des oft genannten Ausdrucks 10\textsuperscript{ten} Grades hat weiter für den functionentheoretischen Ausbau der Transformation 47\textsuperscript{ster} Ordnung ihre wichtige Bedeutung. Wir werden hier nämlich, ähnlich wie bei \(n=31\), im Anschluss an (12) die beiden Modulformen definieren:
\[\left\{\begin{aligned} \mathsf{Z}&=\sqrt{{\mathsf{B}_1}^5{\mathsf{B}_2}^{-1}-{\mathsf{B}_1}^4+{\mathsf{B}_1}^3\mathsf{B}_2+{\mathsf{B}_1}^2{\mathsf{B}_2}^2-2\mathsf{B}_1{\mathsf{B}_2}^3+{\mathsf{B}_2}^4}, \\ \mathsf{H}&=\sqrt{{\mathsf{B}_1}^5{\mathsf{B}_2}^{-1}-5{\mathsf{B}_1}^4+5{\mathsf{B}_1}^3\mathsf{B}_2-15{\mathsf{B}_1}^2{\mathsf{B}_2}^2+6\mathsf{B}_1{\mathsf{B}_2}^3-11{\mathsf{B}_2}^4}, \end{aligned}\right. \tag{13}\]
welche vermöge ihrer Nullpunkte den beiden Determinanten \(D=-47\) und \(D=-4\cdot 47\) in charakteristischer Weise zugeordnet sind. Als die Anfangsglieder der Potenzentwicklungen für diese Formen gewinnen wir nach kurzer Rechnung:
\[\left\{\begin{aligned} \mathsf{Z}&=\left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{3}{2}}(1-r^2+r^3-2r^4-r^7-2r^8+2r^9+2r^{10}+\cdots), \\ \mathsf{H}&=\left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{3}{2}}(1-2r-r^2-3r^3+4r^4+4r^5+2r^6+3r^7-8r^8 \\ &\qquad -6r^9-14r^{10}+\cdots). \end{aligned}\right. \tag{14}\]

Die beiden hiermit eingeführten Modulformen benutzt man mit Vorteil, wenn es gilt, die Discriminante \(\Delta\) durch die Moduln der \(\Gamma_{48}\) darzustellen. Man knüpft hier natürlich wieder an die beiden Ausdrücke \((\sqrt{\Delta}\pm\sqrt{\Delta'})\), welche einer formentheoretischen Discussion auf dem Polygon \(F_{(47)}\) zu unterwerfen sind. Dabei zeigt sich, dass die beiden Ausdrücke:
\[{\mathsf{B}_2}^5(\sqrt{\Delta}+\sqrt{\Delta'}), \quad {\mathsf{B}_2}^5(\sqrt{\Delta}-\sqrt{\Delta'})\]
als Producte von \(\mathsf{Z}\) bez. \(\mathsf{H}\) in ganze homogene Verbindungen 9\textsuperscript{ten} Grades der \(\mathsf{B}_1\), \(\mathsf{B}_2\) darstellbar sein müssen. Wir haben die so gemeinten Formeln wenigstens z. T. berechnet und finden:
\[\left\{\begin{aligned} {\mathsf{B}_2}^5\cdot(\sqrt{\Delta}+\sqrt{\Delta'})&=\mathsf{Z}\cdot({\mathsf{B}_1}^9-17{\mathsf{B}_1}^8\mathsf{B}_2+2^4\cdot 7{\mathsf{B}_1}^7{\mathsf{B}_2}^2-5\cdot 71{\mathsf{B}_1}^6{\mathsf{B}_2}^3 \\ &\qquad +2\cdot 3\cdot 7\cdot 13{\mathsf{B}_1}^5{\mathsf{B}_2}^4+\cdots), \\ {\mathsf{B}_2}^5\cdot(\sqrt{\Delta}-\sqrt{\Delta'})&=\mathsf{H}\cdot({\mathsf{B}_1}^9-3\cdot 5{\mathsf{B}_1}^8\mathsf{B}_2+2^2\cdot 3\cdot 7{\mathsf{B}_1}^7{\mathsf{B}_2}^2 \\ &\qquad -3^2\cdot 23{\mathsf{B}_1}^6{\mathsf{B}_2}^3+2^2\cdot 43{\mathsf{B}_1}^5{\mathsf{B}_2}^4+\cdots). \end{aligned}\right. \tag{15}\] \NFolio{II}{470}Die weitere Berechnung dieser Formeln hat natürlich keinerlei Schwierigkeit; es reichen hierfür sogar bereits die in den voraufgehenden Potenzentwicklungen angegebenen Anfangsglieder von \(\mathsf{B}\), \(\mathsf{Z}\), \(\mathsf{H}\) aus.

Bei der Darstellung von \(g_2\) hat man nur die beiden Formen \(\mathsf{B}_1\), \(\mathsf{B}_2\) und \(\mathsf{E}\) nötig; hier erhalten wir als Gestalt und Anfangsglieder der betreffenden Formeln:
\[\left\{\begin{aligned} 6{\mathsf{B}_2}^4(g_2'+g_2)&=5(13\cdot 17{\mathsf{B}_1}^8-2^2\cdot 5\cdot 43{\mathsf{B}_1}^7\mathsf{B}_2+2\cdot 3\cdot 5\cdot 7^2{\mathsf{B}_1}^6{\mathsf{B}_2}^2 \\ &\qquad -2^2\cdot 3\cdot 193{\mathsf{B}_1}^5{\mathsf{B}_2}^3+\cdots), \\ 3{\mathsf{B}_2}^4(g_2'-g_2)&=4\mathsf{E}(2\cdot 3\cdot 23{\mathsf{B}_1}^3-3^2\cdot 17{\mathsf{B}_1}^2\mathsf{B}_2+3\cdot 47\mathsf{B}_1{\mathsf{B}_2}^2 \\ &\qquad -2^4\cdot 3{\mathsf{B}_2}^3). \end{aligned}\right. \tag{16}\]
Die erste dieser beiden Formeln wird man ohne besondere Schwierigkeit vervollständigen können, worauf sich alsdann der rationale Ausdruck von \(J\) in \(\sigma\) und \(\tau\) aus den Formeln (15) und (16) unmittelbar abschreiben lässt.~---

\SecHead{\SecMark{2-5-6-s8}{§ 8. Grundlagen für die Transformation der Ordnung n=71}}{§ 8.}{Grundlagen für die Transformation der Ordnung \(n=71\).}
Nach den bisher gewonnenen Erfahrungen gestaltet sich die Untersuchung für diejenigen Ordnungen \(n\) besonders zugänglich, bei denen die Classenanzahl quadratischer Formen der \emph{negativen} Determinanten \(D=-n\) und \(D=-4n\) eine möglichst \emph{grosse}, diejenige der \emph{positiven} Determinante \(D=n\) aber eine möglichst \emph{geringe} ist. Unter den Primzahlordnungen \(n=4h+3\) tritt dies in ganz hervorragender Weise noch bei \(n=71\) ein, so dass sich dieser Fall geradezu wieder in ganz analoger Weise behandeln lässt wie voraufgehend \(n=47\), \(n=31\) etc. Die Verzweigung der zugehörigen Riemann'schen Fläche \(F_{72}\) ist natürlich die bekannte, und es treten insbesondere Ausnahmepunkte mit \(J=0\) oder \(J=1\) nicht auf; als das Geschlecht der fraglichen Fläche \(F_{72}\) berechnet man \(p=6\).

Die reducierten ursprünglichen Formen der beiden Determinanten \(-71\) und \(-4\cdot 71\) haben wir hier tabellarisch zusammengestellt:
\[\left\{\begin{array}{lllll} D=-71, & (1, 1, 18), & (2, \pm 1, 9), & (3, \pm 1, 6), & (4, \pm 3, 5), \\ D=-4\cdot 71, & (1, 0, 71), & (3, \pm 2, 24), & (8, \pm 2, 9), & (5, \pm 4, 15). \end{array}\right. \tag{1}\]
Die zu \(n=71\) gehörende Transformation \(W\) der Fläche \(F_{72}\) in sich besitzt hiernach auf derselben \emph{vierzehn}\Fn{Es sind nämlich die beiden ambigen Classen (1) jeweils wieder nur einfach zu zählen, da die betreffenden repräsentierenden Punkte im Polygon \(F_{72}\) auf der Symmetrielinie der Operation \(A\) gelegen sind.} Fixpunkte, und daraus schliessen wir in gewohnter Überlegung, \emph{dass die Fläche \(F_{(71)}\), welche durch bekannte \NFolio{II}{471}Hälftung aus \(F_{72}\) entspringt, dem Geschlechte \(p=0\) zugehört; die Fläche \(F_{72}\) ist dieserhalb wieder hyperelliptisch.}

Zu eben diesem Ergebnis gelangen wir auch auf analytischem Wege. Da unter den Formen (1) der Determinante \(D=-71\) nur eine ambig ist, so liefert der Ansatz (2) \Go{de-f-II-355}{p. 355} vier unterschiedene Modulformen \((-1)^{\text{ter}}\) Dimension, die wir dem bisherigen Brauche folgend durch \(\mathsf{B}\) bezeichnen. Das einfachste analytische Bildungsgesetz für diese Modulformen ist gegeben durch:
\[\left\{\begin{aligned} \mathsf{B}&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+71y^2}{4}}, \quad x\equiv y\Mod{2}, \\ \mathsf{B}'&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+71y^2}{8}}, \quad x\equiv y\Mod{4}, \\ \mathsf{B}''&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+71y^2}{12}}, \quad x\equiv y\Mod{6}, \\ \mathsf{B}'''&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+71y^2}{16}}, \quad x\equiv 3y\Mod{8}. \end{aligned}\right. \tag{2}\]
Für die Rechnung eignen sich aber noch besser die nachfolgenden Combinationen der Modulformen (2):
\[\mathsf{B}_1=\mathsf{B}, \quad \mathsf{B}_2=\frac{\mathsf{B}-\mathsf{B}'}{2}, \quad \mathsf{B}_3=\frac{\mathsf{B}'-\mathsf{B}''}{2}, \quad \mathsf{B}_4=\frac{\mathsf{B}''-\mathsf{B}'''}{2}.\]
Die Anfangsterme der hiermit definierten Modulformen sind:
\[\left\{\begin{aligned} \mathsf{B}_1&=\frac{2\pi}{\omega_2}(1+2r+2r^4+2r^9+2r^{16}+\cdots), \\ \mathsf{B}_2&=\frac{2\pi}{\omega_2}(r-r^2+r^4-r^8-r^{10}-r^{12}-r^{15}+\cdots), \\ \mathsf{B}_3&=\frac{2\pi}{\omega_2}(r^2-r^3-r^6+r^9+r^{15}-r^{16}+r^{18}+\cdots), \\ \mathsf{B}_4&=\frac{2\pi}{\omega_2}(r^3-r^4-r^5+r^8+r^{10}-r^{15}-r^{18}+\cdots), \end{aligned}\right. \tag{3}\]
und der Vorteil beim Gebrauch dieser Formen ist der, dass bei der 2\textsuperscript{ten}, 3\textsuperscript{ten} und 4\textsuperscript{ten} unter ihnen Anfangsglieder der Entwicklung ausfallen.

Die einzelne Form \(\mathsf{B}\) ist auf \(F_{72}\) \emph{sechswertig}; wählt man also die \(\mathsf{B}\) zu homogenen Coordinaten des gewöhnlichen Raumes, so erscheint dabei die Fläche \(F_{72}\) eindeutig bezogen auf eine in diesem Raume gelegene Curve sechster Ordnung \(C_6\). \emph{Aber diese \(C_6\) ist notwendig eine doppelt-überdeckte Raumcurve dritter Ordnung \(C_3\), welch' letztere alsdann, einfach genommen, auf das Polygon \(F_{(71)}\) eindeutig bezogen ist.} Um solches zu zeigen bemerke man, dass die neun quadratischen Verbindungen:
\[\mathsf{B}_1\mathsf{B}_2, \mathsf{B}_1\mathsf{B}_3, \mathsf{B}_1\mathsf{B}_4, {\mathsf{B}_2}^2, {\mathsf{B}_3}^2, {\mathsf{B}_4}^2, \mathsf{B}_2\mathsf{B}_3, \mathsf{B}_2\mathsf{B}_4, \mathsf{B}_3\mathsf{B}_4 \tag{4}\] \NFolio{II}{472}nicht nur bei \(\omega=i\infty\), sondern auch in der andern Polygonspitze, bei \(\omega=0\), verschwinden, welches letztere aus dem von früher her bekannten Verhalten der Formen \(\mathsf{B}\) gegenüber der Modulsubstitution \(T\) sich leicht folgern lässt. Die Verbindungen (4) werden also, mit \({\omega_2}^2 d\omega\) multipliciert und integriert, neun überall endliche Integrale der Fläche \(F_{72}\) des Geschlechtes \(p=6\) liefern; zwischen den fraglichen neun quadratischen Verbindungen bestehen also drei lineare Relationen identisch. \emph{Die so gemeinten, in den \(\mathsf{B}\) quadratischen Identitäten haben die Gestalt:}
\[\left\{\begin{gathered} {\mathsf{B}_3}^2-{\mathsf{B}_4}^2-\mathsf{B}_2\mathsf{B}_4=0, \\ {\mathsf{B}_2}^2-\mathsf{B}_1\mathsf{B}_3+2{\mathsf{B}_4}^2+3\mathsf{B}_2\mathsf{B}_3+3\mathsf{B}_2\mathsf{B}_4+\mathsf{B}_3\mathsf{B}_4=0, \\ {\mathsf{B}_4}^2-\mathsf{B}_1\mathsf{B}_4+\mathsf{B}_2\mathsf{B}_3+3\mathsf{B}_2\mathsf{B}_4+2\mathsf{B}_3\mathsf{B}_4=0, \end{gathered}\right. \tag{5}\]
\emph{drei Gleichungen, die augenscheinlich von einander linear-unabhängig sind.} Deuten wir jetzt die Relationen (5) geometrisch, so stellen dieselben drei linear-unabhängige Flächen zweiten Grades vor, \emph{deren gemeinsamer Bestandteil in der That eine Raumcurve dritter Ordnung ist.} Hier haben wir also direct die \(C_3\) nachgewiesen, welche, doppelt überdeckt und mit 14 Verzweigungspunkten versehen, zur oben gemeinten Curve sechster Ordnung \(C_6\) hinführt.

Was übrigens den Beweis für die Richtigkeit der Relationen (5) angeht, so entwickele man die linken Seiten dieser Gleichungen auf Grund von (3) nach ansteigenden Potenzen von \(r\); man wird finden, dass jedenfalls alle Glieder ausfallen, bei denen der Potenzexponent von \(r\) kleiner als 12 ist. Wäre also eine der quadratischen Verbindungen (5) nicht identisch Null, so würde sie eine Modulform \((-2)^{\text{ter}}\) Dimension der \(\Gamma_{72}\) vorstellen, deren zwölf Nullpunkte auf \(F_{72}\) alle in der Spitze bei \(\omega=i\infty\) vereint liegen; inzwischen verschwindet diese Form auch noch in der Spitze bei \(\omega=0\), und also würde die Zahl der Nullpunkte, die \(\geqq 13\) wäre, nicht mit der Wertigkeit unserer Modulform übereinstimmen.

Eine Folge der eben gewonnenen Ergebnisse ist, dass die Modulformen \(\mathsf{B}\) sich gegenüber der Substitution \(W\) einzeln bis auf einen Factor reproducieren; dass aber dieser Factor in einfachster Weise für alle vier \(\mathsf{B}\) gleich 1 ist, schliessen wir in der bei den früheren Beispielen entwickelten Art. Weiter gelingt es nun auch sofort, die \emph{zweiwertigen Functionen} der hyperelliptischen Fläche \(F_{72}\) anzugeben. In der That liegen von den sechs Nullpunkten von \(\varkappa\mathsf{B}_3+\lambda\mathsf{B}_4\) zweimal zwei in den Polygonspitzen fest, so dass nur noch zwei beweglich bleiben: \emph{die Quotienten linear-unabhängiger Verbindungen \(\varkappa\mathsf{B}_3+\lambda\mathsf{B}_4\) liefern also die zweiwertigen Functionen der \(\Gamma_{72}\).}

\NFolio{II}{473}Wie früher ergänzen wir endlich die Formen \(\mathsf{B}_3\), \(\mathsf{B}_4\) durch Zusatz einer Form \(\mathsf{E}\) zu einem vollen Modulsystem der \(\Gamma_{72}\). Diese ganze Modulform \(\mathsf{E}\) wird zur \((-7)^{\text{ten}}\) Dimension gehören müssen, und von ihren 42 Nullpunkten auf \(F_{72}\) sollen in den Spitzen je 14 liegen, während die rückständigen 14 Nullpunkte mit den 14 Verzweigungsstellen der doppelt-überdeckten Fläche \(F_{(71)}\) zusammenfallen müssen. Setzen wir abgekürzt \(\beta_i=\frac{\omega_2}{2\pi}\mathsf{B}_i\), so gewinnen wir in üblicher Art durch Vermittlung der überall endlichen Integrale der \(F_{72}\) für \(\mathsf{E}\) die Darstellung:
\[\left(\frac{\omega_2}{2\pi}\right)^7\mathsf{E}=r{\beta_4}^3\cdot\frac{\beta_3 d\beta_4-\beta_4 d\beta_3}{dr}. \tag{6}\]
\emph{Als Anfangsterme der Reihenentwicklung für die ganze Modulform \(\mathsf{E}\) berechnen wir von hier aus:}
\[\begin{aligned} \mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^7 r^{14}(1&-5r+4r^2+13r^3-13r^4-15r^5-15r^6+49r^7 \\ &+26r^8-36r^9-8r^{10}-60r^{11}+32r^{12}+46r^{13} \\ &+46r^{14}-152r^{15}+\cdots). \end{aligned} \tag{7}\]

Hiermit sind nun auch alle Mittel beisammen, um den mit \(\mathsf{E}^2\) identischen Ausdruck 14\textsuperscript{ten} Grades in \(\mathsf{B}_3\), \(\mathsf{B}_4\) explicite zu berechnen; setzen wir um der bequemeren Schreibweise willen \(\mathsf{B}_3=\mathsf{A}\), \(\mathsf{B}_4=\mathsf{B}\), \emph{so lautet die algebraische Relation zwischen \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) wie folgt:}
\[\begin{aligned} \mathsf{E}^2=\mathsf{A}^{14}&+4\mathsf{A}^{13}\mathsf{B}-2\mathsf{A}^{12}\mathsf{B}^2-38\mathsf{A}^{11}\mathsf{B}^3-77\mathsf{A}^{10}\mathsf{B}^4-26\mathsf{A}^9\mathsf{B}^5+111\mathsf{A}^8\mathsf{B}^6 \\ &+148\mathsf{A}^7\mathsf{B}^7+\mathsf{A}^6\mathsf{B}^8-122\mathsf{A}^5\mathsf{B}^9-70\mathsf{A}^4\mathsf{B}^{10}+30\mathsf{A}^3\mathsf{B}^{11}+40\mathsf{A}^2\mathsf{B}^{12} \\ &+4\mathsf{A}\mathsf{B}^{13}-11\mathsf{B}^{14}. \end{aligned} \tag{8}\]

Sollen wir letzten Endes nicht-homogene Schreibweise anwenden, so schlagen wir
\[\sigma(\omega)=\frac{\mathsf{E}}{\mathsf{B}^7}, \quad \tau(\omega)=\frac{\mathsf{A}}{\mathsf{B}} \tag{9}\]
als ein \emph{volles System von Modulfunctionen der} \(\Gamma_{72}\) vor; diese beiden Functionen sind alsdann zufolge (8) mit einander verknüpft durch die \emph{hyperelliptische Relation \(14^{\text{ten}}\) Grades:}
\[\begin{aligned} \sigma^2=\tau^{14}&+4\tau^{13}-2\tau^{12}-38\tau^{11}-77\tau^{10}-26\tau^9+111\tau^8+148\tau^7 \\ &+\tau^6-122\tau^5-70\tau^4+30\tau^3+40\tau^2+4\tau-11. \end{aligned} \tag{10}\]

Auf eine Discussion über die Beziehung von \(g_2\), \(g_3\), \(\Delta\) und \(J\) zu den untersuchten Functionen der \(\Gamma_{72}\) gehen wir hier nicht mehr ein.

\ShortRule
In den Entwicklungen der vorangegangenen Kapitel haben wir dank der analytischen Hülfsmittel, die der Theorie der doppeltperiodischen \NFolio{II}{474}Functionen entstammen, die Behandlung des functionentheoretischen Grundproblems weit über die in Bd. I innegehaltenen Grenzen ausdehnen können. Eine Fortsetzung der Ausbeute der gedachten analytischen Ansätze für unsere functionentheoretischen Modulprobleme würde zwar nicht schwierig sein; inzwischen würden wir uns dabei immer nur wieder in jenen Gedankengängen bewegen, die wir voraufgehend bereits ausgiebig kennen lernten. Indem wir dieserhalb die in Rede stehenden Entwicklungen hiermit abschliessen, wenden wir uns weiterhin neuen und wichtigen Untersuchungen zu.

\clearpage
\Drop{\Here-2-6-0}{2}{VI. Theorie der Modularcorrespondenzen und der aus ihnen hervorgehenden Classenzahlrelationen}
\UnitStart{2-6-1}{3}{VI, 1. Neue Ausführungen zu Riemann's Theorie der algebraischen Functionen}{4}
\NFolio{II}{475}\PartHead{Sechster Abschnitt.}{Theorie der Modularcorrespondenzen und der aus ihnen hervorgehenden Classenzahlrelationen.}
\ChapNo{Erstes Kapitel.}\ChapTitle{Neue Ausführungen zu Riemann's Theorie der algebraischen Functionen.}
Die Aufgabe, welche uns nun noch zu lösen übrig bleibt, ist bereits am Schlusse des vierten Abschnittes (\Go{de-f-II-235}{p. 235}) vorgezeichnet: Wir sollen die \emph{allgemeine Theorie der Modularcorrespondenzen} entwickeln, deren erstes Glied die oben behandelte Lehre von den Modular\emph{gleichungen} ausmachte. Wie wir dann von den letzteren Gleichungen in Kapitel 5 und 6 des vierten Abschnitts eine ausgedehnte Verwendung \emph{arithmetischen} Inhalts gaben, so sollen uns nun auch die Modularcorrespondenzen ganz allgemein zu einer Quelle für die Gewinnung \emph{neuer Classenzahlrelationen allgemeinerer Stufenzahlen} werden, die sich an die Relationen erster und fünfter Stufe des Abschnitt 4 anschliessen.

Aber wir können auch jetzt wieder nicht unmittelbar zu unserem neuen Gegenstande übergehen, müssen vielmehr eine Reihe vorbereitender Kapitel voraussenden. Es ist vor allem die in den beiden Anfangskapiteln des dritten Abschnitts (I \Go{de-f-I-493}{p. 493} ff.) nur erst begründete Riemann'sche Theorie der algebraischen Functionen, welcher wir hier eine weiter ausbauende allgemeine Behandlung widmen müssen. Einmal sollen über die Integrale einer Riemann'schen Fläche, namentlich diejenigen dritter Gattung, einige ergänzende Entwicklungen gegeben werden. Namentlich aber sollen \emph{formentheoretische} Betrachtungsweisen, deren Brauchbarkeit im engeren Gebiete der Congruenzmoduln soeben an zahlreichen Beispielen evident wurde, jetzt ganz allgemein zur Grundlage für die Untersuchung der Functionen einer Riemann'schen \NFolio{II}{476}Fläche gemacht werden. Indem wir in der That den allgemeinen Begriff einer „Form auf der Riemann'schen Fläche“ einführen und sachgemäss durchbilden, werden wir uns durch Verwertung gleich zu nennender \Name{Weierstrass}'scher Gedanken die Hülfsmittel verschaffen, mit denen wir hernach auf den speciellen Flächen \(F_\mu\) der Modultheorie die zugehörigen Modularcorrespondenzen in der einfachsten Weise zum Ausdruck bringen können.

Unsere Darstellung ist eine mit Rücksicht auf die ferneren Zwecke eng umgrenzte. Aber es liegt für das weitergehende Studium insbesondere der formentheoretischen Principien eine grosse Reihe von Specialuntersuchungen vor, welche man in der Arbeit von \Name{Klein} „\emph{Zur Theorie der Abel'schen Functionen}“ genannt findet\Fn{Math. Ann. Bd. 36 (1889).}. In dieser letzteren Abhandlung sind die formentheoretischen Principien zuerst in Allgemeinheit entwickelt und werden insbesondere mit der \Name{Weierstrass}'schen Theorie der Primfunction in Verbindung gesetzt. Diese Function, welche von Weierstrass für die Darstellung der übrigen Grössen eines algebraischen Gebildes zu Grunde gelegt wird, erscheint in der formentheoretischen Behandlungsweise Klein's als \emph{Primform} in einer wesentlich abgeklärteren Gestalt wieder\Fn{Man vergl. übrigens, was die Weierstrass'sche Primfunction angeht, die Arbeit \Name{Schottky}'s in Crelle's Journal Bd. 101 (1887); Weierstrass selbst hat seine bezügliche Theorie direct nur in seinen Vorlesungen bekannt gegeben.}.

\SecHead{\SecMark{2-6-1-s1}{§ 1. Einführung der Integrale dritter Gattung Qξ, ηx, y und insbesondere der Normalintegrale ξ, ηx, y}}{§ 1.}{Einführung der Integrale dritter Gattung \(Q_{\xi, \eta}^{x, y}\) und insbesondere der Normalintegrale \(\Pi_{\xi, \eta}^{x, y}\).}
Bei unserer nächstfolgenden Untersuchung knüpfen wir, was deren Voraussetzungen und Bezeichnungsweisen angeht, unmittelbar an den Abschluss des ersten Kapitels im dritten Abschnitt (I \Go{de-f-I-492}{p. 492} bis 532) wieder an. Wir haben daselbst die Theorie der Integrale \emph{dritter} Gattung auf einer beliebigen Riemann'schen Fläche \(F_n\) nur erst soweit durchgebildet, dass wir die ihnen zugehörigen Potentiale hergestellt hatten; es waren dies die Grössen \(u_{a, b}\) (cf. \Go{de-f-II-520}{p. 520}), welche wir durch \emph{axiale} Aneinanderreihung der Elementarpotentiale zweiter Gattung bildeten. Es wird weiterhin zweckmässig sein, die beiden bei \(z=a\) und \(z=b\) auf der Fläche \(F_n\) gelegenen Unstetigkeitspunkte von \(u_{a, b}\) selbst als variabel zu denken; wir wollen dem schon jetzt Rechnung tragen, indem wir statt \(a\), \(b\) fortan die Symbole \(\xi\) und \(\eta\) brauchen. Natürlich sind \(\xi\) und \(\eta\) zugleich Werte der Variabelen \(z\), über deren \NFolio{II}{477}Ebene die Fläche \(F_n\) construiert ist, aber darum soll doch der „Punkt \(\xi\) bez. \(\eta\) der \(F_n\)“ immer nur \emph{ein} bestimmter unter den \(n\) bei \(z=\xi\) bez. \(z=\eta\) über einander liegenden Punkten der Fläche sein.

Nach dieser Verabredung bilden wir das zu \(u_{\xi\eta}\) conjugierte Potential \(v_{\xi\eta}\) und von hier aus das \emph{Integral dritter Gattung:}
\[Q_{\xi\eta}=u_{\xi\eta}+iv_{\xi\eta}. \tag{1}\]
Insofern dieses Integral nur \emph{zwei} (logarithmische) Unstetigkeitspunkte auf \(F_n\) besitzt, nennt man es auch wohl ein \emph{elementares} Integral dritter Gattung; doch lassen wir diese genauere Benennung weiterhin ausser Betracht. Jedenfalls aber sollen \(\xi\) und \(\eta\) fortan als die \emph{Parameter des Integrals \(Q\)} bezeichnet werden.

Um (1) zu einem bestimmten Integrale auszugestalten, integrieren wir \(dQ_{\xi\eta}\) von der Stelle \(y\) der Fläche \(F_n\) bis zur Stelle \(x\), wobei wir die Symbole \(x\) und \(y\) in genau demselben Sinne brauchen wollen, den wir soeben für \(\xi\) und \(\eta\) auf der \(F_n\) festlegten; wir führen daraufhin die ausführliche Schreibweise:
\[Q_{\xi\eta}^{xy}=\int\limits_y^x dQ_{\xi\eta} \tag{2}\]
ein. Als Function der Stelle \(x\) wird sich alsdann das Integral (2) nach I \Go{de-f-I-520}{p. 520} in den Umgebungen der beiden Stellen \(\xi\) und \(\eta\) verhalten wie:
\[+\log(x-\xi) \text{ bez. } -\log(x-\eta).\]
Wollen wir aber das Integral (2) als Function der unteren Grenze \(y\) auffassen, so wird sich diese Function an den beiden fraglichen Stellen \(\xi\), \(\eta\) der Fläche verhalten wie:
\[-\log(y-\xi) \text{ bez. } +\log(y-\eta).\]

Um die \emph{Periodeneigenschaften} des Integrals \(Q_{\xi\eta}^{xy}\) zu charakterisieren, denken wir auf \(F_n\) ein kanonisches Querschnittsystem gezogen, wie es in I \Go{de-f-I-495}{p. 495} beschrieben wurde. Ausserdem aber ziehen wir noch eine weder sich selbst, noch die Schnitte \(a_i\), \(b_i\), \(c_i\) des kanonischen Systems überkreuzende Linie \(l\) vom Punkte \(\eta\) nach \(\xi\) und denken auch längs \(l\) die Fläche \(F_n\) zerschnitten. Die so vorgerichtete Fläche heisse etwa \(F_n'\), und die auf \(F_n'\) eingeschränkte Function (2) werde \(\overline{Q}_{\xi\eta}^{xy}\) genannt, so oft diese genauere Bezeichnungsweise wünschenswert erscheint. Es gelten hiernach die folgenden Sätze: \emph{Die Function \(\overline{Q}_{\xi\eta}^{xy}\), abhängig von der oberen Grenze \(x\) betrachtet, weist längs jeder der \(2p\) geschlossenen Linien \(a_i\), \(b_i\) eine constante (rein imaginäre) Wertdifferenz auf, längs der Linien \(c_i\) tritt jedoch eine von Null verschiedene Wertdifferenz} \NFolio{II}{478}\emph{nicht auf; endlich findet längs der Linie \(l\) die Wertdifferenz \(-2i\pi\) statt}\Fn{Es ist hier an der in I getroffenen Verabredung festgehalten, dass längs des einzelnen Schnittes die Wertdifferenz durch einen Wert der Function auf der \emph{rechten} Seite, vermindert um den Wert im gegenüberliegenden Punkte des linken Ufers gegeben sein soll.}.

Zur Einführung von \emph{Normalintegralen} dritter Gattung benutzen wir denselben Gedankengang, wie in I \Go{de-f-I-531}{p. 531} bei den Integralen zweiter Gattung. Seien gerade wie in I \Go{de-f-I-529}{p. 529} \(j_1, j_2\cdots jp\)\Sic{k268} die zum ausgewählten Querschnittsystem gehörenden Normalintegrale erster Gattung, so wollen wir, gerade wie in (2), unter Aufnahme der Grenzen \(x\), \(y\) in die Bezeichnung schreiben:
\[j_k^{xy}=\int\limits_y^x dj_k. \tag{3}\]
Man bilde daraufhin aus dem particulären Integral \(Q_{\xi\eta}^{xy}\) das \emph{allgemeine Integral dritter Gattung mit den Parametern \(\xi\), \(\eta\):}
\[Q_{\xi\eta}^{xy}+\sum_{k=1}^p c_k j_k^{xy}, \tag{4}\]
wo die \(c_k\) irgendwie gewählte Constante sind. Das Integral (4) teilt offenbar mit \(Q_{\xi\eta}^{xy}\) alle bisher namhaft gemachten Eigenschaften dieses letzteren Integrals, abgesehen nur von dem einen Umstande, dass die Wertdifferenzen des Integrals (4) längs \(a_i\), \(b_i\) nicht mehr ausschliesslich imaginäre Werte zu haben brauchen. Wie in I \Go{de-f-I-531}{p. 531} bei den Integralen zweiter Gattung werden wir jetzt die constanten Coefficienten \(c_k\) in (4) so auswählen, \emph{dass die Wertdifferenzen des Integrales \((4)\) längs aller \(p\) Linien \(a_i\) mit Null identisch sind.} Das so gewonnene Integral werde durch:
\[\Pi_{\xi\eta}^{xy}=Q_{\xi\eta}^{xy}+\sum_k c_k j_k^{xy} \tag{5}\]
bezeichnet und heisse fortan das \emph{Normalintegral dritter Gattung mit den Parametern \(\xi\), \(\eta\)}; wie man leicht bemerkt, ist dasselbe durch das gezogene kanonische Querschnittsystem, sowie übrigens durch seine Parameter \(\xi\), \(\eta\) eindeutig bestimmt.

Nebenher bemerken wir gleich noch, wie sich die Integrale \emph{zweiter} Gattung hier anschliessen. In der That erhalten wir das Integral \(Z_\xi^{x, y}\) im Sinne der in I \Go{de-f-I-531}{p. 531} gebrauchten Bezeichnung jetzt ganz einfach durch Differentiation von \(Q_{\xi\eta}^{xy}\) nach \(\xi\), und insbesondere liefert \(\Pi_{\xi\eta}^{xy}\) bei diesem Übergange das Normalintegral zweiter Gattung; wir \NFolio{II}{479}kommen bei Gelegenheit auf diese Ableitung der Integrale zweiter Gattung nochmals zurück\Fn{Man vergl. übrigens zu den Entwicklungen des vorliegenden und der nächstfolgenden Paragraphen \Name{Riemann}'s Abhandlung „\emph{Theorie der Abel'schen Functionen}“, Crelle's Journ. Bd. 54 (1857), sowie \emph{Clebsch-Gordan, Theorie der Abel'schen Functionen}, Leipzig (1866).}.

\SecHead{\SecMark{2-6-1-s2}{§ 2. Perioden des Normalintegrals ξηxy. Satz von der Vertauschbarkeit von Parameter und Argument bei ξηxy}}{§ 2.}{Perioden des Normalintegrals \(\Pi_{\xi\eta}^{xy}\). Satz von der Vertauschbarkeit von Parameter und Argument bei \(\Pi_{\xi\eta}^{xy}\).}
Die Perioden des Normalintegrals \(\Pi_{\xi\eta}^{xy}\) auf der Fläche \(F_n\) sind z. T. bereits im vorigen Paragraphen bestimmt worden. In der That hat längs der Linie \(l\) das Normalintegral dieselbe Wertdifferenz wie jedes andere Integral \(Q_{\xi\eta}^{xy}\), nämlich \(-2i\pi\). An den \(p\) Schnitten \(a_i\) findet eine von Null verschiedene Wertdifferenz für \(\Pi_{\xi\eta}^{xy}\) nicht statt; eben dies war die Definition unseres Normalintegrals. Es bleiben hiernach nur noch die \(p\) Linien \(b_k\).

Sei nun längs der einzelnen Linie \(b_k\) die Wertdifferenz von \(\Pi_{\xi\eta}^{xy}\) durch \(\tau_k\) bezeichnet, so berechnen wir die Werte \(\tau_k\) durch genau dieselbe Überlegung wie seinerzeit die Perioden der Integrale zweiter Gattung in I \Go{de-f-I-531}{p. 531}. Wir bilden uns das Integral:
\[\int\Pi_{\xi\eta}\,dj_k \tag{1}\]
und leiten dasselbe zuvörderst im positiven Sinne über die geschlossene Berandung der durch \(a_i\), \(b_i\), \(c_i\) zerschnittenen Fläche \(F_n\). Dank des einfachen Verhaltens der Normalintegrale \(j_k\) (cf. I \Go{de-f-I-530}{p. 530}) gewinnen wir durch leichte Zwischenbetrachtung als Wert des fraglichen Integrals einfach die eben gemeinte Wertdifferenz \(-\tau_k\) von \(\Pi_{\xi\eta}^{xy}\). Nun aber dürfen wir die für (1) vorgeschriebene Integrationsbahn unbeschadet des Integralwertes \(-\tau_k\) auf eine geschlossene Linie \(L\) zusammenziehen, welche den Schnitt \(l\) allenthalben eng umschliesst; und als Wert des Integrals (1), erstreckt über diese Linie \(L\), findet sich leicht \(-2i\pi j_k^{\xi\eta}\). Formulieren wir demgemäss das Resultat: \emph{Die Perioden des Normalintegrals \(\Pi_{\xi\eta}^{xy}\) sind gegeben durch das Schema:}
\[-2i\pi\,|\,0, 0, \ldots, 0\,|\,2i\pi j_1^{\xi\eta}, \ldots, 2i\pi j_p^{\xi\eta}\,|\,, \tag{2}\]
\emph{wo \(j_k\) die Normalintegrale erster Gattung sind.} Der Sinn der Anordnung (2) ist wohl ohne weiteres verständlich.

Ein viel benutzter Satz ist der über die \emph{Vertauschbarkeit von Parameter und Argument bei den Normalintegralen dritter Gattung \(\Pi_{\xi\eta}^{xy}\):}
\[\Pi_{\xi\eta}^{xy}=\Pi_{xy}^{\xi\eta}. \tag{3}\]

\NFolio{II}{480}Um die Gleichung (3) zu beweisen, bilde man die beiden unbestimmten Integrale \(\Pi_{\xi\eta}\), \(\Pi_{xy}\) und denke jetzt auch die Stellen \(y\), \(x\) durch eine Linie \(\lambda\) verbunden, welche weder \(a_i\), \(b_i\), \(c_i\) noch \(l\) überkreuzt. Man leite nunmehr das Integral
\[\int\Pi_{\xi\eta}\,d\Pi_{xy} \tag{4}\]
über den Rand der durch \(a_i\), \(b_i\), \(c_i\) zerschnittenen Fläche und lese aus (2) durch gewohnte Überlegung leicht ab, dass man solchergestalt den Wert Null für (4) erhält. Nun lässt sich aber die durchlaufene Bahn auf zwei Linien zusammenziehen, deren eine die vorhin schon gebrauchte Linie \(L\) ist, während die andere Linie, \(\Lambda\), in entsprechender Weise den Schnitt \(\lambda\) eng umschliesst. Fassen wir zusammen, so ergiebt sich aus der bisherigen Überlegung die Identität:
\[\int\limits_L\Pi_{\xi\eta}\,d\Pi_{xy}+\int\limits_{\Lambda}\Pi_{\xi\eta}\,d\Pi_{xy}=0. \tag{5}\]

Das zweite unter den Integralen der Gleichung (5) ist jetzt einer einfachen Umgestaltung zu unterziehen. Offenbar ist nämlich:
\[\int\limits_{\Lambda}d(\Pi_{\xi\eta}\cdot\Pi_{xy})=0;\]
aber andrerseits ist identisch:
\[d(\Pi_{\xi\eta}\cdot\Pi_{xy})=\Pi_{\xi\eta}\,d\Pi_{xy}+\Pi_{xy}\,d\Pi_{\xi\eta},\]
und also folgt:
\[\int\limits_{\Lambda}\Pi_{\xi\eta}\,d\Pi_{xy}=-\int\limits_{\Lambda}\Pi_{xy}\,d\Pi_{\xi\eta}.\]
Gestalten wir daraufhin die Gleichung (5) in die folgende um:
\[\int\limits_L\Pi_{\xi\eta}\,d\Pi_{xy}=\int\limits_{\Lambda}\Pi_{xy}\,d\Pi_{\xi\eta}, \tag{6}\]
so folgt nun Gleichung (3) ganz einfach dadurch, dass wir in (6) die Integration rechter und linker Hand in gewohnter Weise ausführen.

Bei dieser Sachlage wird es die naturgemässe Auffassung sein, wenn wir das Integral \(\Pi_{\xi\eta}^{xy}\) nicht als Function von \(x\) allein, sondern vielmehr als \emph{Function der beiden unabhängig veränderlichen Stellen \(x\) und \(\xi\) der Fläche} ansehen oder, wenn man so will, sogar als \emph{Function der vier Stellen \(x\), \(y\), \(\xi\), \(\eta\)}. Dieser Auffassung werden wir insbesondere dann gerecht werden müssen, wenn wir aus \(\Pi_{\xi\eta}^{xy}\) ein allgemeines Integral \(Q_{\xi\eta}^{xy}\) herstellen wollen. Hier werden wir an Stelle der vorläufigen Gleichung (5) \Go{de-2-6-1-s1}{§ 1} die genauere:
\[Q_{\xi\eta}^{xy}=\Pi_{\xi\eta}^{xy}+\sum_{i, k}c_{ik}j_i^{\xi\eta}j_k^{xy} \tag{7}\] \NFolio{II}{481}setzen müssen, wo jetzt rechter Hand eine \emph{bilineare Combination der beiden Grössenreihen \(j_i^{\xi\eta}\), \(j_k^{xy}\)} hinzugesetzt ist. Das solchergestalt aufgebaute allgemeine Integral (7) schliesst also noch \(p^2\) willkürliche Constante \(c_{ik}\) ein. Soll insbesondere das in (7) gebildete Integral Vertauschbarkeit von Parameter und Argument gestatten, wie \(\Pi_{\xi\eta}^{xy}\), so ist dazu die Bedingung \(c_{ik}=c_{ki}\), wie man leicht sieht, hinreichend und notwendig.

\SecHead{\SecMark{2-6-1-s3}{§ 3. Das Abel'sche Theorem, insbesondere für die Integrale erster und dritter Gattung}}{§ 3.}{Das Abel'sche Theorem, insbesondere für die Integrale erster und dritter Gattung.}
Der weiter folgenden Entwicklungen halber müssen wir auch auf das Abel'sche Theorem für unsere Integrale zu sprechen kommen\Fn{Man vergl. die Abel'sche Originalarbeit „\emph{Mémoire sur une propriété générale d'une classe très-étendue de fonctions transcendantes}“, présenté à l'académie des sciences de Paris (1826), p. 145 der neuen Ausgabe von Abel's Werken. Wegen des im Texte eingehaltenen Verfahrens sehe man Riemann's schon genannte Abhandlung über Abel'sche Functionen Abteilung I, Art. 14.}.

Es seien \(x_1, x_2, \ldots x_m\) und \(y_1, y_2, \ldots y_m\) zwei im Sinne von I \Go{de-f-I-562}{p. 562} mit einander äquivalente Systeme zu je \(m\) Punkten unserer Fläche \(F_n\), und es liege in \(w\) eine \(m\)-wertige algebraische Function des Gebildes vor, welche in den \(m\) Punkten \(y\) übereinstimmend den Wert \(w_0\) annehme, während sie in den \(m\) Punkten \(x\) den Wert \(w_1\) besitzt. Durch \(w\) wird die \(F_n\) auf eine Fläche \(F_m\) abgebildet, in welcher die \(m\) Stellen \(y\) gerade über einander zu liegen kommen und desgleichen auch die \(m\) Stellen \(x\). Wir wollen jetzt eine bestimmte Zuordnung zwischen den \(m\) Stellen \(y\) und den Stellen \(x\) verabreden, und zwar in der folgenden Weise: Von \(y_1\) aus mögen wir zu einer Stelle \(x\) --- eben derjenigen, welche wir nun \(x_1\) nennen --- in der über der Ebene \(w\) gelegenen Fläche \(F_m\) eine Bahn ziehen, welche alle diejenigen Werte \(w\) meiden soll, bei denen Verzweigungen der Fläche \(F_m\) eintreten. Ziehen wir dann von irgend einem anderen Punkte \(y_k\) aus im \(k^{\text{ten}}\) Blatte der \(F_m\) wieder genau dieselbe Bahn, so wird diese durch keinen Verzweigungspunkt der \(F_m\) hindurchlaufen und wird demgemäss in einem \emph{eindeutig} bestimmten Punkte \(x\) endigen, den wir nun \(x_k\) nennen. Indem wir zur ursprünglichen Fläche \(F_n\) über der \(z\)-Ebene zurückkehren, werden wir die gezeichneten \(m\) Bahnen von \(y_1\) nach \(x_1\), von \(y_2\) nach \(x_2\) u. s. w. mit übertragen denken; eben hierdurch ist dann die eindeutige Zuordnung unserer beiden Punktreihen \(y\) und \(x\) festgelegt, die wir verabreden wollten. Dass die beschriebene Zuordnung übrigens in mehrfacher Weise getroffen werden kann, ist leicht evident; inzwischen \NFolio{II}{482}dürfen wir dieselbe weiterhin beliebig particulär ausgewählt denken.

Sei jetzt \(J\) irgend ein Integral unseres Gebildes, so wollen wir die folgende Summe von \(m\) Integralen:
\[\int\limits_{y_1}^{x_1}dJ+\int\limits_{y_2}^{x_2}dJ+\cdots+\int\limits_{y_m}^{x_m}dJ \tag{1}\]
betrachten, wo die Integrationsbahnen die \(m\) soeben in der \(F_n\) festgelegten Linien sind. Das \emph{Abel'sche Theorem} behauptet dann, \emph{dass sich die Integralsumme \((1)\) in \(w\) bez. in \(w_0\) und \(w_1\) durch eine rationale Function und den Logarithmus einer solchen ausdrücken lässt.}

Um solches zu zeigen, ziehen wir wieder die Fläche \(F_m\) über der \(w\)-Ebene heran und schreiben die Integralsumme (1) dementsprechend um in:
\[\sum_{k=1}^m\int\limits_{y_k}^{x_k}dJ=\int\limits_{w_0}^{w_1}dw\cdot\sum_{k=1}^m\left(\frac{dJ}{dw}\right)_k. \tag{2}\]
Dabei ist unter \(\left(\frac{dJ}{dw}\right)_k\) der Wert der Ableitung von \(J\) nach \(w\) im \(k^{\text{ten}}\) Blatte der \(F_m\) oder (besser gesagt) auf der Bahn von \(y_k\) nach \(x_k\) verstanden. Die in (2) rechter Hand unter dem Integralzeichen stehende Summe ist nun offenbar mit einer \emph{rationalen} Function \(r(w)\) identisch, so dass wir von (2) aus:
\[\sum_{k=1}^m\int\limits_{y_k}^{x_k}dJ=\int\limits_{w_0}^{w_1}r(w)\,dw \tag{3}\]
erhalten. Durch unbestimmte Integration folgt in bekannter Weise:
\[\int r(w)\,dw=\text{const.}+R_1(w)+\log R_2(w),\]
wo \(R_1\) und \(R_2\) zwei gewisse rationale Functionen von \(w\) vorstellen; aus (3) ergiebt sich demgemäss:
\[\sum_{k=1}^m\int\limits_{y_k}^{x_k}dJ=R_1(w_1)-R_1(w_0)+\log\frac{R_2(w_1)}{R_2(w_0)}, \tag{4}\]
und hiermit ist in der That die Behauptung des Abel'schen Theorems bewiesen.

Wir specificieren jetzt die Formel (4) erstlich für die \emph{überall endlichen Integrale} der Fläche \(F_n\). In diesem Falle wird die linke Seite von (4) bei einmal gegebenen \(y_k\) für \emph{keine} Auswahl des äquivalenten Punktsystems \(x_k\) unendlich werden können, und es wird also auch die \NFolio{II}{483}rechte Seite von (4) für \emph{keinen} Wert von \(w_1\) unendlich werden dürfen. Eben dieserhalb sind die \(R_1(w)\), \(R_2(w)\) mit Constanten identisch, so dass die Integralsumme (4) einen Wert hat, der unabhängig von der Auswahl des zu den \(y\) äquivalenten Punktsystems der \(x\) ist. Aber dieser Wert der Integralsumme (4) muss direct mit Null identisch sein; denn er verschwindet, wenn wir sämtliche \(x_k\) mit ihren zugeordneten Punkten \(y_k\) bez. identisch nehmen und die Verbindungsbahnen verschwinden lassen. \emph{Als Ausdruck des Abel'schen Theorems für irgend ein Integral \Sp{erster} Gattung \(j\) unseres Gebildes haben wir somit:}
\[\sum_{k=1}^m j^{x_k y_k}=0. \tag{5}\]

Bei den Integralen \emph{dritter} Gattung, zu welchen wir jetzt übergehen, betrachten wir nur den (späterhin allein zu gebrauchenden) Specialfall, dass \(w\) mit unserer anfänglich ausgewählten \(n\)-wertigen Function \(z\) selbst identisch ist. Dann also ist \(m=n\) und die \(n\) Stellen \(x_k\) liegen ebenso wie die \(n\) Stellen \(y_k\) in der \(F_n\) über einander. Ist \(Q_{\xi\eta}\) ein irgendwie particulär gewähltes Integral dritter Gattung mit den fest gegebenen Parametern \(\xi\), \(\eta\), so wird die nach Vorschrift von (4) gebildete Integralsumme
\[\sum_{k=1}^n Q_{\xi\eta}^{x_k y_k} \tag{6}\]
auf \(F_n\) jedenfalls \emph{nur} logarithmische Unstetigkeitspunkte aufweisen können. Unendlichwerden kann überdies nur eintreten, falls eine der Stellen \(x_k\), \(y_k\) nach \(\xi\) oder \(\eta\) rückt. Aber aus dem in \Go{de-2-6-1-s1}{§ 1} angegebenen Verhalten von \(Q\) in der Umgebung der Punkte \(\xi\) und \(\eta\) auf \(F_n\) ist dann leicht ersichtlich, \emph{dass der Ausdruck der Integralsumme \((6)\) der nachfolgende sein muss:}
\[\sum_{k=1}^n Q_{\xi\eta}^{x_k y_k}=\log\frac{(x-\xi)(y-\eta)}{(x-\eta)(y-\xi)}, \tag{7}\]
und hiermit haben wir unter Voraussetzung unserer speciellen Grenzen das \emph{Abel'sche Theorem für den Specialfall der Integrale \Sp{dritter} Gattung} vor uns. Dass in der That auf der rechten Seite von (7) nicht noch eine additive Constante hinzutritt, sieht man durch Substitution der Specialwerte \(y_k=x_k\), wobei wir natürlich wieder die Integrationsbahnen auf Null zusammenziehen; dann nämlich bietet Formel (7) links und rechts übereinstimmend den Wert Null dar.

Für die Integrale zweiter Gattung können wir zufolge der Schlussbemerkung in \Go{de-2-6-1-s1}{§ 1} aus (7) durch Differentiation nach \(\xi\) eine entsprechende \NFolio{II}{484}Gleichung ableiten; doch gehen wir an der vorliegenden Stelle darauf nicht mehr besonders ein.

\SecHead{\SecMark{2-6-1-s4}{§ 4. Grundlagen der formentheoretischen Betrachtungsweise. Historisches}}{§ 4.}{Grundlagen der formentheoretischen Betrachtungsweise. Historisches.}
Nach den Entwicklungen der vorangegangenen Paragraphen gehen wir nunmehr zu unserer eigentlichen neuen Aufgabe über, nämlich zur \emph{formentheoretischen} Darstellungsweise unseres algebraischen Gebildes. Es bieten sich hier verschiedene Ansätze, und wir knüpfen etwa zuvörderst an die Riemann'schen Flächen \(F_\mu\), welche der Modultheorie entspringen. Für diese Flächen haben wir ja in den Modulformen und in den sie betreffenden Rechnungsregeln seit lange einen durchgebildeten formentheoretischen Apparat im Gebrauch gehabt. Dabei waren \(\omega_1\) und \(\omega_2\) die unabhängigen Variabelen; aber es war zumal in den letztvoraufgehenden Kapiteln durchaus die herrschende Anschauung, dass wir die Modulformen als \emph{auf den geschlossenen Flächen existierende Grössen} ansahen. Immerhin bemerke man, dass die \(F_\mu\) doch nur particuläre Riemann'sche Flächen sind, während wir hier eine für alle algebraischen Gebilde gleichmässig gültige Formentheorie anstreben müssen.

Um in diesem Sinne allgemeinere Ansätze zu erhalten, gehen wir auf die in I \Go{de-f-I-559}{p. 559} ff. entwickelten Grundsätze zurück. Wir bezogen dort die Riemann'sche Fläche eindeutig auf eine Curve \(C_m\) \(m^{\text{ter}}\) Ordnung im Raum \(R_\nu\) von \(\nu\) Dimensionen \((\nu\geqq 1)\) und führten zu diesem Zwecke a. a. O. auch bereits das Hülfsmittel der \emph{homogenen Coordinaten} \(x_0,\penalty300  x_1,\penalty300  \ldots,\penalty300  x_\nu\) ein. Dieser letztere Schritt --- die Einführung der homogenen Coordinaten --- soll uns jetzt ganz allgemein die Grundlage der formentheoretischen Betrachtung liefern: \emph{Statt die Grössen unseres algebraischen Gebildes durch die \(w_0,\penalty300  w_1,\penalty300  \ldots,\penalty300  w_{\nu-1}\) darzustellen, vermöge deren wir anfänglich die \(C_m\) einführten, betrachten wir sie jetzt als homogene Functionen nullter Dimension in den \(x_0,\penalty300  x_1,\penalty300  \ldots,\penalty300  x_\nu\).} Aber dann ist es nur noch ein Schritt, wenn wir weiter auch eigentliche \emph{Formen} des Gebildes betrachten, d. i. \emph{homogene Functionen der \(x_0,\penalty300  x_1,\penalty300  \ldots,\penalty300  x_\nu\) von nicht-verschwindender Dimension.}

Wie sich die hiermit begründete Betrachtungsweise ausgestaltet, werden wir weiterhin wenigstens in einigen Fällen zu untersuchen haben; zunächst nur folgende vorläufige Mitteilungen:

Der Fall \(\nu=2\), d. i. derjenige einer \emph{ebenen} Curve \(C_m\) hat bereits vor längerer Zeit die ausführlichste Untersuchung gefunden und ist auch neuerdings wiederholt in Betracht gezogen. Die Behandlung der \NFolio{II}{485}Abel'schen Functionen, wie sie von \Name{Clebsch} und \Name{Gordan} geliefert wurde\Fn{In ihrem schon genannten Werke „\emph{Theorie der Abel'schen Functionen}“, Leipzig, 1866.}, ist gerade auf dieser Grundlage aufgebaut, und man vergleiche wegen der Fortentwicklung dieser Richtung namentlich auch die Vorlesungen über Geometrie von \Name{Clebsch}\Fn{Bearbeitet und herausgegeben von \Name{Lindemann}, Bd. I, Leipzig 1876.}. Auch die in Bd. I l. c. oft genannten Arbeiten von \Name{Brill} und \Name{Nöther} legen fast durchweg die ebenen Curven \(C_m\) der Betrachtung zu Grunde, und nur ganz vorübergehend wird gelegentlich (wie schon bei Clebsch) von den \(C_m\) des Raumes \(R_3\) von drei Dimensionen gehandelt.

Für höhere Zahlwerte des \(\nu\) ist bislang in dem hier in Betracht kommenden Sinne wohl nur diejenige Curve ausführlicher benutzt worden, welche wir in I \Go{de-f-I-569}{p. 569} als „\emph{Normalcurve der \(\varphi\)}“ benannten. Wir haben in diesem Betracht die Abhandlung von \Name{Weber}, \emph{Über gewisse in der Theorie der Abel'schen Functionen auftretende Ausnahmefälle}\Fn{Mathem. Ann. Bd. 13 (1878).}, sowie diejenige von \Name{Nöther}, \emph{Über die invariante Darstellung algebraischer Functionen}\Fn{Mathem. Ann. Bd. 17 (1880).}, zu nennen. Späterhin wurden durch \Name{Klein} in der bereits wiederholt genannten Abhandlung „\emph{Zur Theorie der Abel'schen Functionen}“\Fn{Mathem. Ann. Bd. 36 (1889).} die dort entwickelten allgemeinen formentheoretischen Ansätze aufs engste an die Normalcurve der \(\varphi\) angeschlossen.

Jetzt aber wolle man sich erinnern, dass wir \(\nu=2\) gar nicht als den niedersten für uns in Betracht kommenden Fall anzusehen haben (cf. I \Go{de-f-I-558}{p. 558}). Dieser ist vielmehr durch \(\nu=1\) gegeben, und damit kommen wir auf die gewohnte Gestalt der Riemann'schen Theorie zurück, wie sie auf die Betrachtung einer mehrblättrigen Fläche über der Ebene einer zugehörigen algebraischen Function \(z\) gegründet wird. Hier hindert uns dann nichts, statt \(z=z_1:z_2\) die homogenen Variabelen \(z_1\) und \(z_2\) zu gebrauchen und auf sie die Darstellung der übrigen Grössen des Gebildes zu gründen, insbesondere auch solcher homogener Functionen der \(z_1\), \(z_2\), deren Dimension nicht Null ist. Wir werden dabei nur der allgemeinen Anschauungsweise der homogenen Coordinaten \(x_0, \ldots\) getreu bleiben, wenn wir für die \(z_1\), \(z_2\) vorschreiben, \emph{dass sie weder unendlich werden noch zugleich verschwinden sollen}; an dieser Bestimmung aber soll in der That für die Folge festgehalten werden.

Die auf die \(z_1\), \(z_2\) gegründete Formentheorie wollen wir nun in den nächstfolgenden Paragraphen ausführlicher behandeln, und es soll \NFolio{II}{486}dabei über die Auswahl der algebraischen Function \(z\) keinerlei beschränkende Bestimmung getroffen werden. Die auf \(z_1\), \(z_2\) basierten formentheoretischen Entwicklungen sind es in erster Linie gewesen, welche Hr. \Name{Klein} a. a. O. und in einer Reihe voraufgehender Arbeiten (die namentlich die hyperelliptischen Gebilde betreffen) durchgebildet hat. Doch sind daselbst betreffs der Auswahl der algebraischen Function \(z\) gewisse Beschränkungen vorgeschrieben, und die speciellen Riemann'schen Flächen, welche solchergestalt zu Stande kommen, fanden den Namen der „kanonischen“ Riemann'schen Flächen\Fn{Man sehe die weiter unten (\Go{de-2-6-1-s7}{§ 7}) gegebenen bezüglichen Bemerkungen.}. Inzwischen hat es für die folgende Darstellung keinen Zweck, an der hierin liegenden Einschränkung betreffend die Auswahl des \(z\) festzuhalten\Fn{Für die Einschränkung massgebend ist nämlich die Bezugnahme auf die Normalcurve der \(\varphi\), welche im Folgenden zurücktritt.}; wir werden vielmehr unter \(z=z_1:z_2\) eine ganz beliebige algebraische Function der Fläche verstehen. Es ist dies der Standpunkt, welchen Hr. \Name{Hensel} in Bd. 109 des Journals für Mathematik\Fn{\emph{Theorie der algebraischen Functionen einer Veränderlichen und der algebraischen Integrale} (1891).}, sowie die Vorlesung von \Name{Klein} über „Riemann'sche Flächen“ aus dem Wintersemester 1891/92 vertritt. Die enge Beziehung dieses Standpunktes zu den Arbeiten von \Name{Kronecker}, bez. der Herren \Name{Dedekind} und \Name{Weber} wird sogleich hervortreten. Bei dieser Besprechung bleibt zunächst überall die zu \(z\) gehörende Riemann'sche Fläche \(F_n\) das eigentliche Fundament unserer Überlegung.

Wie sich übrigens die am Anfang des vorliegenden Paragraphen berührte Theorie der Modulformen der hiermit besprochenen allgemeinen auf \(z_1\), \(z_2\) gegründeten Formentheorie anschliesst, werden wir bei einer späteren Gelegenheit (zu Beginn des übernächsten Kapitels) noch kurz zu betrachten haben.

\SecHead{\SecMark{2-6-1-s5}{§ 5. Von den algebraischen Formen, insbesondere den ganzen algebraischen Formen G(z₁, z₂) der Fläche Fₙ}}{§ 5.}{Von den algebraischen Formen, insbesondere den ganzen algebraischen Formen \(G(z_1, z_2)\) der Fläche \(F_n\).}
Ist \(w\) irgend eine algebraische Function unseres Gebildes, so werden wir \(w\cdot z_2^\nu\) als \emph{eine zur Fläche \(F_n\) gehörende algebraische Form der Dimension \(\nu\)} benennen, wobei \(\nu\) irgend eine positive oder negative ganze Zahl sein soll. Falls nicht gerade \(\nu=0\) ist, existiert die Form \(w\cdot z_2^\nu\) natürlich zunächst nur auf unserer particulär gewählten Fläche \(F_n\), sowie auf jeder Fläche, die aus \(F_n\) durch \emph{lineare} Transformation der \(z\) hervorgeht (insofern wir diese durch eine \emph{homogene} \NFolio{II}{487}lineare Transformation der \(z_1\), \(z_2\) ersetzt denken können); dagegen existieren unsere Formen noch keineswegs auf einer Fläche \(F_m\), welche aus \(F_n\) durch höhere Transformation entsteht. Man wolle hieran festhalten, um die Tragweite unserer formentheoretischen Betrachtungen von vornherein richtig zu bemessen.

Der Einfachheit halber denken wir die Anordnung so getroffen, dass bei \(z_2=0\) d. i. bei \(z=\infty\) kein Verzweigungspunkt der Fläche \(F_n\) gelegen ist, was ja nötigenfalls durch \emph{lineare} Transformation des \(z\) leicht erreichbar ist. Dann ist unmittelbar evident, dass die „Form“ \(z_2\) der Fläche \(F_n\) auf derselben insgesamt \(n\) einfache Nullpunkte hat, und man folgert daraus ohne weiteres den allgemeinen Satz: \emph{Für eine zur Fläche gehörende algebraische Form \(\nu^{\text{ter}}\) Dimension übertrifft die Gesamtzahl einfacher Nullpunkte auf \(F_n\) um den Betrag \(n\nu\) die Gesamtzahl einfacher Unstetigkeitspunkte.}

Diejenigen unter unseren Formen, welche überhaupt nicht unendlich werden, bezeichnen wir jetzt als \emph{ganze algebraische Formen der Fläche \(F_n\)}. Infolge des eben abgeleiteten Satzes \emph{wird eine ganze algebraische Form \(\nu^{\text{ter}}\) Dimension insgesamt \(n\nu\) einfache Nullpunkte auf \(F_n\) besitzen}, einen Betrag, den wir in üblicher Weise als \emph{Wertigkeit} der fraglichen Form bezeichnen. Zu den ganzen algebraischen Formen der \(F_n\) gehören insbesondere die ganzen rationalen homogenen Verbindungen der \(z_1\), \(z_2\); wir wollen diese Ausdrücke hinfort durch \(g(z_1, z_2)\) bezeichnen. Aber hiermit sind die fraglichen Formen noch keineswegs erschöpft. Erforderlich ist nur, dass eine derartige Form, mit \(z_2^{-\nu}\) multipliciert, eine \emph{ganze algebraische Function \(w\)} von \(z\) giebt, welche unserem Gebilde angehört, d. i. eine solche algebraische Function \(w\), deren Unstetigkeitspunkte ausschliesslich auf die \(n\) bei \(z=\infty\) gelegenen Punkte der \(F_n\) eingeschränkt sind. Solcher \emph{ganzer} algebraischer \emph{Functionen}, die sich zumal nicht durch \(z\) rational darstellen lassen sollen, können wir aber auf Grund des Riemann-Roch'schen Satzes gleich beliebig viele nachweisen. Diesem Umstande Rechnung tragend, mögen wir die ganzen algebraischen Formen der \(F_n\) allgemein durch \(G(z_1, z_2)\) bezeichnen; dabei soll die Dimension \(\nu\) in den \(z_1\), \(z_2\) gelegentlich als oberer Index am \(G\) vermerkt werden, während wir untere Indices zur Unterscheidung verschiedener Formen unserer Art bereit stellen: \(G_0^{(\nu)}(z_1, z_2)\), \(G_1^{(\nu)}(z_1, z_2), \cdots\). Die \(g(z_1, z_2)\) gehören natürlich alle den \(G(z_1, z_2)\) an, aber sie stellen nicht die Gesamtheit der letzteren vor\Fn{Abgesehen von dem sehr speciellen Falle, dass wir mit einer \emph{ein}blättrigen Fläche zu thun haben.}. Für die Dimension \(\nu=0\) haben wir natürlich nur die \emph{eine} Form \(G^{(0)}=1\) \NFolio{II}{488}oder etwas allgemeiner \(G^{(0)}=\text{const.}\); negative Dimensionen kommen für die \emph{ganzen} Formen, wie man bemerkt haben wird, nicht vor.

Um die Bedeutung der ganzen Formen \(G(z_1, z_2)\) richtig zu überblicken, wählen wir unter den unserem Gebilde angehörenden ganzen algebraischen Functionen von \(z\) eine einzelne, \(w\), aus, welche im Verein mit \(z\) einen einzelnen Punkt der Fläche \(F_n\) zu fixieren gestattet. Die Function \(w\) wird nur bei \(z=\infty\) unendlich, und zwar möge der höchste hierselbst in einem einzelnen Blatte vorkommende Unstetigkeitspunkt die Ordnung \(\nu\) aufweisen. Alsdann wird \(w\cdot z_2^\nu\) eine ganze algebraische Form der \(F_n\). Nun ist nach Voraussetzung jede algebraische Function des Gebildes als rationale Function \(R(w, z)\) von \(w\) und \(z\) darstellbar. Indem man aber \(R(w, z)\) in Zähler und Nenner spaltet, die in \(w\) und \(z\) ganz sind, und indem man hernach oben und unten mit einer geeigneten Potenz von \(z_2\) multipliciert, ist evident, \emph{dass jede algebraische Function des Gebildes und demnach auch jede algebraische Form der Fläche \(F_n\) als Quotient zweier \Sp{ganzer} Formen \(G(z_1, z_2)\) darstellbar ist.} Mit den \(G(z_1, z_2)\) beherrschen wir also das Gesamtgebiet der algebraischen Formen unserer \(F_n\).

Dass übrigens, wie behauptet, unsere eigentlich formentheoretischen Überlegungen durchaus der particulären Fläche \(F_n\) anhaften, wird man zwischendurch bereits bemerkt haben. So ist z. B. die Wertigkeit unserer ganzen Formen \(G(z_1, z_2)\) stets ein Multiplum von \(n\), und \(n\) bedeutet doch die Blätteranzahl der zu Grunde liegenden Riemann'schen Fläche. Ist \(F_m\) eine andere Fläche unseres Gebildes, errichtet über der \(z'\)-Ebene, so könnte man freilich durch Abänderung der \Go{de-f-II-485}{p. 485} getroffenen Festsetzungen über die Variabilität der \(z_1\), \(z_2\) oder der \(z_1'\), \(z_2'\) der anderen Fläche den Connex zwischen den beiden Formen theorien\Sic{k269} der Flächen \(F_n\) und \(F_m\) ohne besondere Mühe herstellen. Indessen liegen derlei Betrachtungen gar nicht in der Absicht, welche man bei der Einführung der Formentheorie überhaupt bezweckt; dieselben sollen demgemäss auch hier ganz ausser Betracht bleiben.

Bei der eingehenderen Untersuchung der ganzen Formen \(G(z_1, z_2)\) wird vor allem die Frage aufzuwerfen sein, \emph{wieviel linear-unabhängige Formen \(G(z_1, z_2)\) bei der einzelnen Dimension \(\nu\) auftreten.} Dass bei \(\nu=0\) nur die eine Form \(G^{(0)}=\text{const.}\) auftritt, wurde vorhin bereits bemerkt. Für \(\nu>0\) aber ergiebt der \Name{Riemann-Roch}'sche Satz das nachfolgende Resultat: \emph{Es giebt auf der Fläche \(F_n\) genau:}
\[n\nu-p+\tau+1 \tag{1}\]
\emph{linear-unabhängige ganze algebraische Formen \(G^{(\nu)}(z_1, z_2)\) der \(\nu^{\text{ten}}\) Dimension;} \NFolio{II}{489}dabei bedeutet \(\tau\) die Gesamtzahl linear-unabhängiger „Formen“ \(\varphi\)\Fn{Es sei gestattet, hier die Bezeichnung der \emph{Formen \(\varphi\)}, welche wir erst im übernächsten Paragraphen einführen, vorwegzunehmen.}, welche in den \(n\) bei \(z_2=0\) über einander liegenden Punkten der \(F_n\) je im Grade \(\nu\) verschwinden. In der That ist ja der Quotient von \(G^{(\nu)}(z_1, z_2)\) und \({z_2}^\nu\) eine algebraische \emph{Function} der Fläche, welche in den \(n\) Punkten \(z_2=0\) der Fläche je in Ordnungen \(\leqq\nu\) unendlich wird, sonst aber endlich bleibt. Die Mannigfaltigkeit dieser Functionen ist aber zufolge des Riemann-Roch'schen Satzes gerade durch die Anzahl (1) gegeben.

Für die Darstellung aller ganzen algebraischen Formen \(G(z_1, z_2)\) unserer Fläche durch einige unter ihnen liefert nun die Arbeit von \Name{Dedekind} und \Name{Weber}, \emph{Theorie der algebraischen Functionen einer Veränderlichen}\Fn{Crelle's Journ. Bd. 92 (datiert 1880).}, sehr wichtige Principien; und andrerseits berühren wir uns hier mit Entwicklungen, die in den hierher gehörigen Arbeiten von \Name{Kronecker}, \emph{Über die Discriminante algebraischer Functionen einer Variabeln}, und: \emph{Grundzüge einer arithmetischen Theorie der algebraischen Grössen}\Fn{Crelle's Journ. Bd. 91 (1881) und Bd. 92 (1881).} eine durchgreifende Rolle spielen. Die in Rede stehenden Gegenstände kommen freilich bei unseren ferneren Untersuchungen explicite nicht weiter vor; immerhin aber werden wir bald analoge Überlegungen gebrauchen, und es erscheint daher zweckmässig, im nächstfolgenden Paragraphen mit einigen Worten auf dieselben einzugehen. Wir schliessen uns dabei an die Terminologie der Herren Dedekind und Weber an.

\SecHead{\SecMark{2-6-1-s6}{§ 6. Darstellung aller ganzen Formen G(z₁, z₂) durch einige unter ihnen. Satz von der Minimalbasis}}{§ 6.}{Darstellung aller ganzen Formen \(G(z_1, z_2)\) durch einige unter ihnen. Satz von der Minimalbasis.}
Weiterhin verstehen wir unter den \(n\) \emph{conjugierten} Werten einer algebraischen Function oder Form der Fläche diejenigen \(n\) Werte derselben, welche in \(n\) über einander liegenden Punkten der \(F_n\) stattfinden. Sei alsdann \(w\) eine \emph{ganze} algebraische Function der Fläche, welche definiert ist durch:
\[f(w, z)=0, \tag{1}\]
und welche im Verein mit \(z\) den einzelnen Punkt der Fläche zu bestimmen gestattet; die Gleichung (1), welche in \(w\) vom \(n^{\text{ten}}\) Grade ist, wird alsdann \emph{irreducibel} sein. Die \(n\) conjugierten Werte von \(w\) seien \(w_1,\penalty300  w_2,\penalty300  \ldots,\penalty300  w_n\); aus ihnen bilde man die Determinante:
\NFolio{II}{490}\[\begin{vmatrix} 1, & w_1, & {w_1}^2, & \ldots, & {w_1}^{n-1} \\ \hdotsfor{5} \\ 1, & w_n, & {w_n}^2, & \ldots, & {w_n}^{n-1} \end{vmatrix}, \tag{2}\]
deren Quadrat die \emph{Discriminante} \(\Delta\) der Gleichung (1) ist. Da diese Gleichung irreducibel ist, so haben wir in \(\Delta\) eine nicht identisch verschwindende rationale ganze Function von \(z\).

Sei jetzt \(w'\) irgend eine andere algebraische Function der Fläche, deren conjugierte Werte wir wieder \(w_1', \ldots, w_n'\) nennen. Es gelten dann die \(n\) Gleichungen:
\[\left\{\begin{array}{l} w_1'+w_2'+\cdots+w_n'=r_0(z), \\ w_1w_1'+w_2w_2'+\cdots+w_nw_n'=r_1(z), \\ \hdotsfor{1} \\ {w_1}^{n-1}w_1'+{w_2}^{n-1}w_2'+\cdots+{w_n}^{n-1}w_n'=r_n(z). \end{array}\right.\text{\Sic{k270}} \tag{3}\]
Man bemerke zum Beweise dieser Gleichungen, dass linker Hand stets eine symmetrische Verbindung von \(n\) conjugierten Werten gebildet ist; eine solche ist aber in \(z\) immer rational. Durch Auflösung des Gleichungssystems (3) nach \(w_1', \ldots\) ergiebt sich nun leicht: \emph{Jede algebraische Function \(w'\) der Fläche lässt sich in der Gestalt:}
\[w'=r_0(z)+r_1(z)\cdot w+\cdots+r_{n-1}(z)\cdot w^{n-1} \tag{4}\]
\emph{darstellen, wo die \(r(z)\) rationale Functionen von \(z\) sind}\Fn{Jedoch sind mit den \(r(z)\) in (4) keineswegs dieselben Functionen gemeint wie im Gleichungssystem (3).}. Dabei ist diese Darstellung von \(w'\) zufolge der Irreducibilität von (1) \emph{nur in einer einzigen Weise} zu leisten.

Unter \(\nu\) verstehen wir jetzt die kleinste positive Zahl, für welche \(w\cdot{z_2}^\nu\) eine \emph{ganze} Form der \(F_n\) wird; diese Form \(w\cdot{z_2}^\nu\) heisse \(G(z_1, z_2)\). Indem man hierauf in (2\Sic{k271}) rechts und links eine geeignete Potenz von \(z_2\) als Factor hinzusetzt, entspringt leicht der Satz: \emph{Jede algebraische Form und also insbesondere jede ganze algebraische Form der \(F_n\) lässt sich auf eine einzige Weise in der Gestalt:}
\[r_0(z_1, z_2)+r_1(z_1, z_2)\cdot G+\cdots+r_{n-1}(z_1, z_2)\cdot G^{n-1} \tag{5}\]
\emph{darstellen, wo die \(r\) rationale homogene Verbindungen der \(z_1\), \(z_2\) sind.} Wir benennen in diesem Sinne die \(n\) Formen \(1,\penalty300  G,\penalty300  G^2,\penalty300  \ldots,\penalty300  G^{n-1}\) als eine \emph{Basis} für die algebraischen Formen der \(F_n\) und bezeichnen diese Basis symbolisch durch \([1,\penalty300  G,\penalty300  G^2,\penalty300  \ldots,\penalty300  G^{n-1}]\).

Den hiermit gewonnenen Begriff der Basis fassen wir gleich noch etwas allgemeiner. In der That wählen wir unter den \emph{ganzen} Formen (5) beliebige \(n\) aus, jedoch so, dass die \(n\)-gliedrige Determinante der \NFolio{II}{491}dabei zur Geltung kommenden \(n^2\) Formen \(r(z_1, z_2)\) nicht mit Null identisch ist. \emph{Unter dieser Bedingung lassen sich offenbar in den ausgewählten Formen \(G_1,\penalty300  G_2,\penalty300  \ldots,\penalty300  G_n\) alle übrigen Formen der \(F_n\) wieder in der charakteristischen Gestalt:}
\[r_1(z_1, z_2)\cdot G_1+r_2(z_1, z_2)\cdot G_2+\cdots+r_n(z_1, z_2)\cdot G_n \tag{6}\]
\emph{darstellen;} wir haben also auch in \([G_1,\penalty300  G_2,\penalty300  \ldots,\penalty300  G_n]\) eine \emph{Basis} für die Formen der \(F_n\).

Sind die \(n\) conjugierten Werte der \(G_k\) für den Augenblick mit Hülfe doppelter Indices durch \(G_{k,1},\penalty300  G_{k,2},\penalty300  \ldots,\penalty300  G_{k,n}\) bezeichnet, so bilde man die Determinante:
\[\begin{vmatrix} G_{11}, & G_{21}, & \ldots, & G_{n1} \\ G_{12}, & G_{22}, & \ldots, & G_{n2} \\ \hdotsfor{4} \\ G_{1n}, & G_{2n}, & \ldots, & G_{nn} \end{vmatrix} \tag{7}\]
und benenne deren Quadrat als \emph{Discriminante \(\Delta(G_1, \ldots, G_n)\) der Basis \([G_1, \ldots, G_n]\)}; \emph{dieselbe ist,} wie man aus der bisherigen Entwicklung leicht entnimmt, \emph{eine nicht identisch verschwindende rationale ganze homogene Verbindung der \(z_1\), \(z_2\):}
\[\Delta(G_1, G_2, \cdots, G_n)=g(z_1, z_2), \tag{8}\]
\emph{die eine Dimension \(>0\) aufweist.}

Behalten wir die Bezeichnung \(g(z_1, z_2)\) für die \emph{ganzen} rationalen homogenen Verbindungen der \(z_1\), \(z_2\) bei, so wird, sofern wir gleich die eben eingeführte Basis \([G_1, \ldots, G_n]\) weiter benutzen wollen, jedenfalls jeder Ausdruck:
\[g_1G_1+g_2G_2+\cdots+g_nG_n, \tag{9}\]
wenn derselbe nur Homogeneität in \(z_1\), \(z_2\) zeigt, eine \emph{ganze} algebraische Form der \(F_n\) vorstellen. Dieser Satz ist jedoch keineswegs umkehrbar; in der That überzeugt man sich leicht, dass es Basen \([G_1,\penalty300  G_2,\penalty300  \ldots,\penalty300  G_n]\) giebt, in denen die ganzen Formen der \(F_n\) zum Teil nur erst mit nicht ganzen Cofficienten\Sic{k272} \(r\) in der Gestalt (6) darstellbar sind. Die hiermit angeregte Frage nach der Darstellung der \emph{ganzen} Formen wird nun von dem folgenden im Centrum dieser ganzen Theorie stehenden Satze beantwortet: \emph{Es giebt jedenfalls besondere Basen, in denen sich \Sp{alle} ganzen Formen \(G\) der \(F_n\) in der Gestalt \((9)\) darstellen lassen.} Eine Basis dieser Art benennt Hr. \Name{Klein} in seiner vorhin genannten Vorlesung als eine \emph{Minimalbasis}, eine Bezeichnung, die wir durch Bezugnahme auf die zur Minimalbasis gehörende Discriminante rechfertigen\Sic{k273} werden.

\NFolio{II}{492}Auf den von \Name{Dedekind} und \Name{Weber} geführten Beweis der Existenz einer Minimalbasis gehen wir hier um so lieber in Kürze ein, weil uns weiter unten, wie wir schon andeuteten, die gleichen Gesichtspunkte unter etwas veränderten Verhältnissen noch öfter begegnen. Nehmen wir an, es seien noch nicht alle \(G\) in der Gestalt (9) darstellbar, so giebt es wenigstens \emph{eine} ganze Form der Gestalt:
\[\frac{g_1G_1+g_2G_2+\cdots+g_nG_n}{z_1a_2-z_2a_1}, \tag{10}\]
wobei nicht alle \(g_k\) zugleich den Factor \((z_1a_2-z_2a_1)\) aufweisen. Zur Erleichterung der Überlegung denken wir die \(G_1, G_2, \ldots\) nach ansteigender Dimensionenzahl angeordnet und nehmen übrigens \(a_2\gtrless 0\) an; sollte aber \(a_2=0\) sein, so wird jedenfalls \(a_1\gtrless 0\) sein, worauf man nach einfacher Permutation der Indices von \(z_1\), \(z_2\) die nun zu skizzierende Überlegung durchführen wird.

Ist die Dimension von \(g_k\) durch \(\nu_k\) bezeichnet, so können wir vermöge elementarer Division \(g_k\) in die Gestalt setzen:
\[g_k=(z_1a_2-z_2a_1)\cdot g_k'+c_k{z_2}^{\nu_k}; \tag{11}\]
dabei ist \(g_k'\) eine Form \(g(z_1, z_2)\) der Dimension \((\nu_k-1)\), und es verschwinden die \(n\) Constanten \(c_k\) zufolge der über (10) gemachten Voraussetzung offenbar nicht alle. Tragen wir jetzt den in (11) gelieferten Ausdruck von \(g_k\) in (10) ein, so ist mit (10) offenbar auch
\[\frac{c_1{z_2}^{\nu_1}G_1+c_2{z_2}^{\nu_2}G_2+\cdots+c_n{z_2}^{\nu_n}G_n}{z_1a_2-z_2a_1} \tag{12}\]
eine \emph{ganze} Form der \(F_n\); die \(\nu_1, \nu_2, \ldots\) aber sind positive ganze Zahlen, welche die Bedingung \(\nu_1\geqq\nu_2\geqq\nu_3\ldots\) befriedigen. Indem man die constanten Coefficienten \(c\) in der Reihenfolge \(c_n, c_{n-1}, \ldots\) durchläuft, sei \(c_k\) der erste, der einen von Null verschiedenen Wert aufweist; alsdann ist auch noch:
\[G_k'=\frac{G_k}{z_1a_2-z_2a_1}+\frac{c_k^{-1}c_{k-1}z_2^{\nu_{k-1}}G_{k-1}+\cdots}{{z_2}^{\nu_k}(z_1a_2-z_2a_1)} \tag{13}\]
eine \emph{ganze} Form der \(F_n\).

Indem wir jetzt vom Formensystem \(G_1, \ldots, G_n\) zum System \(G_1', \ldots, G_n'\) fortgehen, welches gegen das erste nur insofern geändert sein soll, dass \(G_k\) durch \(G_k'\) ersetzt ist, so werden wir zufolge (13) auch in \([G_1',\penalty300  G_2',\penalty300  \ldots,\penalty300  G_n']\) eine Basis besitzen. Für die beiderseitigen Discriminanten haben wir aber nach (7) und (13) offenbar die Relation
\[\Delta(G_1, G_2, \cdots, G_n)=(z_1a_2-z_2a_1)^2\cdot\Delta(G_1', \cdots, G_n'). \tag{14}\]
Die Discriminante \(\Delta(G_1', \ldots, G_n')\) ist, wie überhaupt jede Discriminante einer Basis ganzer Formen, selbst wieder eine Form \(g(z_1, z_2)\), und also \NFolio{II}{493}war notwendig \((z_1a_2-z_2a_1)\) quadratischer Factor der Discriminante \(\Delta(G_1, \ldots, G_n)\). Da nun diese letztere Discriminante zufolge ihrer Gestalt (8) jedenfalls nur eine begrenzte Anzahl quadratischer Factoren aufweisen kann, so wird man den gekennzeichneten Reductionsprocess auch nur eine \emph{endliche} Anzahl von Malen ausüben können. Am Schlusse müssen wir offenbar eine Basis erhalten, bei welcher keine einzige ganze Form mehr die Gestalt (10) aufweisen kann; diese Basis aber ist dann gerade eine Minimalbasis\Fn{In der \Name{Kronecker}'schen Terminologie drückt sich das Sachverhältnis so aus, dass die Discriminante einer Minimalbasis nur noch \emph{wesentliche} Factoren aufweist; dieselben liefern nämlich, einzeln gleich Null gesetzt, diejenigen Stellen der \(z\)-Ebene, über welchen Verzweigungen der Fläche \(F_n\) gelegen sind, jede dieser Stellen mit der durch die Verzweigungsart bedingten Multiplicität.}, d. h. eine Basis von kleinster Discriminante.

\SecHead{\SecMark{2-6-1-s7}{§ 7. Formentheoretische Darstellungen der Integrale der Fläche Fₙ}}{§ 7.}{Formentheoretische Darstellungen der Integrale der Fläche \(F_n\).}
Um für die Integrale der \(F_n\) den vollen Anschluss an die soeben entwickelten formentheoretischen Principien zu gewinnen, bilden wir uns zunächst auf der Fläche \(F_n\) einen homogenen Differentialausdruck, den wir genau nach Art des in der Theorie der Modulformen oft gebrauchten Differentials \(\omega_1 d\omega_2-\omega_2 d\omega_1\) construieren.

Wir schreiben nämlich:
\[d\zeta=z_1 dz_2-z_2 dz_1=-{z_2}^2 dz. \tag{1}\]
Um mit diesem \(d\zeta\) bequem rechnen zu können, verabreden wir folgende auf beliebige Differentiale der Fläche \(F_n\) bezügliche Sprechweise:

Es werde die Umgebung eines Punktes \(z_0\) der \(F_n\) vermöge der Function \(w\) der Fläche conform auf die \emph{einfach} bedeckte Umgebung des Punktes \(w_0\) der \(w\)-Ebene abgebildet. In diesem Falle sagen wir, \emph{das Differential \(dw\) sei im Punkte \(z_0\) der \(F_n\) endlich und von Null verschieden.} Ist aber \(dw'\) irgend ein anderes zur \(F_n\) gehörendes Differential, so sagen wir, \emph{es verschwinde \(dw'\) im Punkte \(z_0\) der \(F_n\) \(\mu\)-fach, falls in erster Annäherung die Gleichung besteht:}
\[\frac{dw'}{dw}=\text{const. }(w-w_0)^\mu, \tag{2}\]
wo die Constante endlich und von Null verschieden ist. Aus der Angabe des Verhaltens zweier Differentiale auf der Fläche ist dann unmittelbar das Verschwinden und Unendlichwerden der durch ihren Quotienten dargestellten Function oder Form abzulesen.

Stellen wir nun gleich in Übereinstimmung mit dieser Verabredung das Verhalten des homogenen Differentialausdrucks \(d\zeta\) auf der \NFolio{II}{494}\(F_n\) fest! Bei \(z=\infty\) hat man \(w\) etwa \(=z^{-1}\) zu setzen und findet \(d\zeta={z_1}^2 dw\), hier also bleibt \(d\zeta\) endlich und von Null verschieden. In einem bei \(z=z_0\) gelegenen Verzweigungspunkte, in welchem \(\varkappa\) Blätter zusammenhängen, wird man \(w-w_0\) mit \(\sqrt[\varkappa]{z-z_0}\) identificieren können und findet:
\[\frac{d\zeta}{dw}=-\varkappa{z_2}^2(w-w_0)^{\varkappa-1}.\]
Indem wir zwischendurch gleich auch noch die gewöhnlichen Punkte der Fläche ohne Mühe erledigen, ergiebt sich das Resultat: \emph{Das homogene Differential zweiter Dimension \(d\zeta\) ist auf der Fläche überall endlich, dasselbe verschwindet allein in den Verzweigungspunkten, und zwar im einzelnen von der Ordnung \((\varkappa-1)\), wenn in demselben \(\varkappa\) Blätter zusammenhängen.}

Im Anschluss hieran lässt sich, wie wir beiläufig erwähnen wollen, der Begriff der in \Go{de-2-6-1-s4}{§ 4} erwähnten \emph{kanonischen Flächen \(F_n\)} leicht angeben. Man frage nach der Existenz einer ganzen algebraischen Form \(\gamma(z_1, z_2)\), welche auf der Fläche genau in derselben Weise verschwindet wie \(d\zeta\). Es giebt natürlich höchstens \emph{eine} Form \(\gamma(z_1, z_2)\) dieser Art (von einer multiplicativen Constanten abgesehen); existiert sie aber wirklich, so nennen wir die Fläche \(F_n\) eine kanonische. Der Charakter einer kanonischen Fläche kann hiernach dahin angegeben werden, \emph{dass auf derselben ein homogener Differentialausdruck \(\frac{d\zeta}{\gamma}\) existiert, der allenthalben endlich und von Null verschieden ist.} Die Gesamtordnung des Verschwindens von \(\gamma(z_1, z_2)\) auf \(F_n\) ist:
\[\sum(\varkappa-1)=2p-2+2n, \tag{3}\]
wo man den hier rechter Hand gegebenen Ausdruck der linksstehenden Summe aus Formel (2) in I \Go{de-f-I-494}{p. 494} verificieren wolle. Nach dem Satze von der Wertigkeit der Formen auf \(F_n\) wird also die Dimension \(\nu\) von \(\gamma\) in den \(z_i\) die folgende sein:
\[\nu=2+\frac{2p-2}{n}.\]
Die Blätteranzahl \(n\) einer kanonischen Fläche \(F_n\) ist hiernach ein Teiler von \(2p-2\). --- Inzwischen verweisen wir wegen der weiteren Theorie dieser interessanten Flächen auf die genannte Abhandlung von \Name{Klein} in Bd. 36 der Math. Annalen\Fn{Vergl. ebenda (\Go{de-f-II-23}{pag. 23}) die allgemeine Begriffsbestimmung der \emph{kanonischen Curven} eines beliebig ausgedehnten Raumes.}.

Zur allgemeinen Fläche \(F_n\) zurückkehrend, stellen wir jetzt leicht fest, dass das Differential \(dj\) eines Integrals erster Gattung \(j\) auf \NFolio{II}{495}der Fläche überall endlich ist. Benennt man also im Anschluss an I \Go{de-f-I-543}{p. 543}:
\[\frac{dj}{d\zeta}=\varphi(z_1, z_2) \tag{4}\]
als eine „\emph{Form \(\varphi\)}“ oder auch als eine \emph{Form erster Gattung der \(F_n\)}, so wird eine derartige Form auf der \(F_n\) jedenfalls nur in den Verzweigungspunkten unendlich werden, und zwar im einzelnen, allgemein zu reden, von der Ordnung \((\varkappa-1)\). Zufolge (3) ist demnach die Gesamtordnung des Unendlichwerdens einer Form \(\varphi\) auf der Fläche \(2p-2+2n\). Mit Rücksicht auf die Dimension \((-2)\) von \(\varphi\) ergeben sich daraufhin aus dem Wertigkeitssatze \((2p-2)\) Nullpunkte für \(\varphi\) auf der \(F_n\); dies ist mit dem bezüglichen Resultate von I \Go{de-f-I-545}{p. 545} in Übereinstimmung.

Natürlich kann man die Formen erster Gattung auch auf independentem Wege definieren. \emph{Jede algebraische Form \((-2)^{\text{ter}}\) Dimension der \(F_n\), welche nur in den Verzweigungspunkten unstetig wird, und zwar im einzelnen in einer Ordnung \(<\varkappa\), ist eine Form erster Gattung.} Solcher Formen giebt es dann auf \(F_n\) notwendig gerade \(p\) linear-unabhängige, und in ihnen stellen sich die Integrale erster Gattung vermöge der Gestalt dar:
\[j=\int\varphi(z_1, z_2)\cdot d\zeta. \tag{5}\]

Bei den Integralen \emph{dritter} Gattung \(Q_{\xi\eta}^{xy}\) müssen wir an der oben begründeten Auffassung festhalten, dass wir das einzelne Integral als Function der \emph{beiden} unabhängig veränderlichen Stellen \(x\), \(\xi\) ansehen. Indem wir also das Differential \(d\zeta\), gebildet für einen besonderen Wert \(z\) der unabhängigen Variabelen, durch \(d\zeta_z\) bezeichnen, haben wir zumal für unsere Integrale dritter Gattung die beiden „partiellen“ Differentiale \(\partial\zeta_x\), \(\partial\zeta_\xi\) zu unterscheiden. Um von \(Q_{\xi\eta}^{xy}\) zu einem Ausdruck zu gelangen, der sowohl von der Stelle \(x\) wie \(\xi\) der Fläche algebraisch abhängt, müssen wir \emph{zweimal} differenzieren \emph{und haben in}
\[\frac{\partial^2 Q_{\xi\eta}^{xy}}{\partial\zeta_x\partial\zeta_\xi} \tag{6}\]
\emph{eine von den beiden Stellen \(x\) und \(\xi\) der Fläche abhängende algebraische Form \((-2)^{\text{ter}}\) Dimension.}

Untersuchen wir jetzt gleich den Charakter dieser Form (6) näher! Bei stehendem Werte der einen Variabeln wird die Form (6), in Abhängigkeit von der anderen Stelle gedeutet, \((\varkappa-1)\)-fach \(\infty\) in jedem Verzweigungspunkte. Ausserdem aber kann Unendlichwerden \emph{nur} bei Coincidenz der beiden Stellen \(x\) und \(\xi\) eintreten, und zwar verhält sich dann die Form (6) zufolge \Go{de-2-6-1-s1}{§ 1} wie:
\NFolio{II}{496}\[\frac{\partial^2 Q_{\xi\eta}^{xy}}{\partial\zeta_x\partial\zeta_\xi}=\frac{1}{(x_1\xi_2-x_2\xi_1)^2}+\cdots,\]
wo die ausgelassenen Glieder bei Coincidenz von \(x\) und \(\xi\) endlich bleiben. Es wird hiermit evident, dass wir in
\[(x_1\xi_2-x_2\xi_1)^2\frac{\partial^2 Q_{\xi\eta}^{xy}}{\partial\zeta_x\partial\zeta_\xi}=\Psi(x, \xi) \tag{7}\]
eine von zwei Stellen der Fläche algebraisch abhängende \emph{Function} von folgenden Eigenschaften haben: \emph{sie wird als Function jeder der beiden Stellen im einzelnen Verzweigungspunkt \((\varkappa-1)\)-fach unendlich, und sie verschwindet bei Coincidenz der „Argumente“ \(x\) und \(\xi\) in allen \(n\) Blättern der \(F_n\) je zweifach, mit Ausnahme eines einzelnen Blattes, wo sie endlich bleibt.} Da sonstige Unstetigkeitspunkte nicht auftreten, so bleiben nach dem Wertigkeitssatze noch \(2p\) Nullpunkte von \(\Psi\) unbekannt. Hierbei wolle man bemerken, dass zufolge (7) \Go{de-2-6-1-s2}{§ 2} die Function \(\Psi\) noch \(p^2\) unbestimmte Constante enthält. Jener Formel entspricht es in der That genau, wenn wir die allgemeinste Function \(\Psi'(x, \xi)\) aus irgend einer particulären \(\Psi(x, \xi)\) in der Gestalt zusammensetzen:
\[\Psi'(x, \xi)=\Psi(x, \xi)+(x_1\xi_2-x_2\xi_1)^2\sum_{i, k}c_{ik}\varphi_i(\xi_1, \xi_2)\cdot\varphi_k(x_1, x_2), \tag{8}\]
was ja aus (7) \Go{de-2-6-1-s2}{§ 2} vermöge unserer jetzigen Formel (7) unmittelbar hervorgeht.

Jede der hiermit erhaltenen Functionen \(\Psi(z, z')\) zweier Punkte \(z\), \(z'\) der \(F_n\) soll jetzt als \emph{eine zur \(F_n\) gehörende Function dritter Gattung} benannt werden. Es ist leicht ersichtlich, \emph{dass dieselbe durch die angegebenen Eigenschaften völlig charakterisiert ist.} In der That weist man umgekehrt leicht nach, dass:
\[Q_{\xi\eta}^{xy}=\int\limits_\eta^\xi\int\limits_y^x\frac{\Psi(z, z')}{(z_1z_2'-z_2z_1')^2}\cdot d\zeta_z\,d\zeta_{z'} \tag{9}\]
ein Integral dritter Gattung der \(F_n\) ist. Diese Formel nun liefert uns also \emph{das formentheoretische Bildungsgesetz für die Integrale dritter Gattung der Fläche \(F_n\).}

Die Integrale \emph{zweiter} Gattung ordnen sich, wie schon im \Go{de-2-6-1-s1}{§ 1} am Schlusse bemerkt wurde, in den jetzigen Gedankengang einfach dadurch ein, dass wir die \(Q_{\xi\eta}^{xy}\) allein nach der Stelle \(\xi\) differenzieren. In der That ist:
\[Z_\xi=\frac{\partial Q_{\xi\eta}^{xy}}{\partial\zeta_\xi} \tag{10}\]
ein Integral der \(F_n\) mit nur \emph{einem} bei \(\xi\) gelegenen algebraischen Unstetigkeitspunkt \NFolio{II}{497}erster Ordnung. Sollen wir zur besseren Unterscheidung statt durch \(\xi\) den „Parameter“ des Integrals zweiter Gattung durch \(t\) bezeichnen, \emph{so wird sich aus \((9)\) als formentheoretisches Bildungsgesetz des Integrals zweiter Gattung \(Z_t\) das folgende ergeben:}
\[Z_t^{xy}=\int\limits_y^x\frac{\Psi(z, t)}{(z_1t_2-z_2t_1)^2}\,d\zeta_z. \tag{11}\]
Dieses Integral ist in \(z_1\), \(z_2\) von \emph{nullter} Dimension, dagegen weist es \emph{in \(t_1\), \(t_2\) die Dimension \((-2)\) auf;} es ist also nicht eine Function, sondern eine \emph{Form} der Unstetigkeitsstelle \(t\).

Ist (1\Sic{k274}) insbesondere das Normalintegral zweiter Gattung mit dem Parameter \(t\), so ergiebt sich aus (2) \Go{de-2-6-1-s2}{§ 2} als Periodenschema desselben
\[0, 0, \ldots, 0\,|\,2i\pi\varphi_1(t_1, t_2), \ldots, 2i\pi\varphi_p(t_1, t_2),\]
wobei die \(\varphi\) die „\emph{normalen}“ Formen erster Gattung sind. Hier also haben wir nun in homogener Gestalt die Resultate von I \Go{de-f-I-532}{p. 532} wiedergewonnen.

\SecHead{\SecMark{2-6-1-s8}{§ 8. Notizen über die auf eine ebene Curve zu gründende Formentheorie}}{§ 8.}{Notizen über die auf eine ebene Curve zu gründende Formentheorie.}
Unter den allgemeinen Ansätzen des \Go{de-2-6-1-s4}{§ 4} folgte auf den eben behandelten Fall der \(F_n\) derjenige, welcher eine \emph{ebene} Curve zur Grundlage für die Einführung der Formentheorie machte. Es ist interessant zu vergleichen, in wie weit sich bei der Durchführung des hiermit gemeinten Ansatzes die soeben auf der \(F_n\) entwickelten formentheoretischen Gesichtspunkte wieder vorfinden. Dabei betrachten wir aber nur den allereinfachsten Fall, \emph{dass nämlich die ebene Curve \(C_n\) singuläre Punkte überhaupt nicht aufweist.} Einzig dieser Fall wird nämlich bei unseren späteren Untersuchungen (im sechsten Kapitel) zur Geltung kommen; im übrigen verweisen wir auf die in \Go{de-2-6-1-s4}{§ 4} genannten Arbeiten über den fraglichen Gegenstand. Wir betonen hier von vornherein, dass der Charakter unserer nachfolgenden Überlegungen ein etwas allgemeinerer ist, als er den hier in Betracht kommenden Entwicklungen der Geometer innewohnt. Dies kommt sogleich bei der Definition der \emph{ganzen} Formen zur Geltung; und es ist, wie man leicht sehen wird, die fragliche Abweichung von der herkömmlichen Darstellung der Geometer in dem engeren Anschluss an Riemann bedingt, den unsere Überlegung nimmt.

Es sei die zu Grunde liegende Curve \(n^{\text{ter}}\) Ordnung \(C_n\) dargestellt durch die Gleichung:
\[f(x_1, x_2, x_3)=0. \tag{1}\] \NFolio{II}{498}Jede algebraische \emph{Function} des Gebildes ist alsdann eine rationale homogene Function \emph{nullter} Dimension der \(x_i\), und wir definieren dementsprechend \emph{als die algebraischen Formen unseres Gebildes die homogenen rationalen Verbindungen der \(x_i\) von beliebiger Dimension \(\nu\)}. Ist eine solche Form auf der Curve \(C_n\) überall endlich, so heisse sie eine \emph{ganze} algebraische Form auf der \(C_n\) und werde speciell durch \(G(x_1, x_2, x_3)\) bezeichnet. Hierher gehören insbesondere die homogenen ganzen rationalen Verbindungen der \(x\), die wir \(g(x_1, x_2, x_3)\) nennen; aber es ist zunächst eine offene Frage, ob neben diesen \(g\) auch noch weitere Formen \(G\) existieren mögen oder nicht.

Um den Sinn dieser Frage an einem Beispiel zu ermessen, nehme man für den Augenblick an, die Curve \(C_n\) habe einen Doppelpunkt. Auf einer Riemann'schen Fläche \(F_m\), auf welche wir die \(C_n\) abbilden mögen, wird jener Doppelpunkt \emph{zwei getrennt liegende} Punkte \(z_0\), \(z_0'\) liefern; und nun bemerke man, dass in den beiden unterschiedenen, im Doppelpunkt coincidierenden, Stellen unseres Gebildes \(C_n\) jede Form \(g(x_1, x_2, x_3)\) \emph{gleiche} Werte aufweist. Es lassen sich aber ohne Mühe Formen \(G(x_i)\) nachweisen, welche an den beiden fraglichen Stellen \emph{keine} gleichen Werte aufweisen, und welche eben deshalb \emph{nicht} als Formen \(g(x_i)\) darstellbar sind.

Im Gegensatz zu diesen Verhältnissen gilt nun für unsere \emph{singularitätenfreie} ebene Curve \(C_n\) der Satz, \emph{dass ihre sämtlichen ganzen Formen \(G(x_i)\) bereits von den \(g(x_i)\) geliefert werden.} Indessen werden wir diesen Satz erst nach Erledigung einiger Zwischenbetrachtungen beweisen können, welche letztere übrigens auch an sich wichtig sind.

Wir werden vor allem das \emph{Geschlecht \(p\)} unseres Gebildes bestimmen wollen und wählen uns zu dem Ende in der Ebene der \(C_n\) einen Punkt mit den Coordinaten \(c_1\), \(c_2\), \(c_3\) aus, der den beiden folgenden Bedingungen zu genügen hat: es soll der Punkt \((c_i)\) nicht auf der Curve \(C_n\) liegen, und überdies sollen unter den \(n(n-1)\) Tangenten von \((c_i)\) an die Curve keine zwei coincidieren, eine Bedingung, der leicht Genüge geschieht. Ist \((a_i)\) irgend ein zweiter Punkt, so soll eine dreigliedrige Determinante wie:
\[\begin{vmatrix} x_1, & a_1, & c_1 \\ x_2, & a_2, & c_2 \\ x_3, & a_3, & c_3 \end{vmatrix}\]
stets abgekürzt durch \((x_1, a_2, c_3)\) bezeichnet werden. Man wird daraufhin das Geradenbüschel mit dem Centrum \((c_i)\) durch:
\[(x_1, a_2, c_3)-z\cdot(x_1, b_2, c_3)=0 \tag{2}\]
darstellen können, wo die beiden Punkte \((a_i)\), \((b_i)\) der Coordinatenebene \NFolio{II}{499}einzig der Bedingung zu genügen haben, mit \((c_i)\) nicht auf einer Geraden zu liegen. Umgekehrt stellt:
\[z=\frac{(x_1, a_2, c_3)}{(x_1, b_2, c_3)}\]
auf der \(C_n\) eine \(n\)-wertige Function dar, welche die \(C_n\) auf eine \(n\)-blättrige Fläche \(F_n\) abbildet. Die Verzweigungspunkte dieser \(F_n\) werden von den \(n(n-1)\) Berührungspunkten der von \((c_i)\) an die \(C_n\) gehenden Tangenten geliefert, und im einzelnen dieser Punkte hängen zufolge unserer Annahme stets \emph{zwei} Blätter zusammen. \emph{Nach bekannten Regeln ergiebt sich daraus als Geschlecht unserer Riemann'schen Fläche:}
\[p=\frac{(n-1)(n-2)}{2}. \tag{3}\]
Auf Grund dieser Formel nehmen wir \(n>2\) an, um nicht mit einem Gebilde des Geschlechtes \(p=0\) zu thun zu haben.~---

Das merkwürdigste Element der auf die \(C_n\) gegründeten Formentheorie ist der nachfolgende bereits von \Name{Aronhold}\Fn{Berliner Monatsberichte von 1861.} angegebene \emph{Differentialausdruck \(-(n-3)^{\text{ter}}\) Dimension:}
\[d\xi=\frac{(c_1, x_2, dx_3)}{c_1\frac{\partial f}{\partial x_1}+c_2\frac{\partial f}{\partial x_2}+c_3\frac{\partial f}{\partial x_3}}, \tag{4}\]
in welchem die \(c\) die Coordinaten irgend eines Punktes in der Ebene der \(C_n\) sind. Man kann leicht zeigen\Fn{Siehe z. B. \Name{Clebsch-Gordan}, l. c. pag. 1.}, \emph{dass der Wert des Differentials \(d\xi\) auf der \(C_n\) unabhängig von der Auswahl des Punktes \((c_i)\) ist.} Der Nenner von \(d\xi\) wird offenbar auf der \(C_n\) \emph{nur} in den Berührungspunkten der Tangenten von \((c_i)\) aus verschwinden. Diese Stellen liefern aber gerade auch die Verschwindungspunkte des Zählers von \(d\xi\), insofern \emph{nur} für diese Stellen die drei Punkte \((c_i)\), \((x_i)\), \((x_i+dx_i)\) in einer geraden Linie liegen. Man findet durch solche Überlegung, \emph{dass das Differential \(-(n-3)^{\text{ter}}\) Dimension \(d\xi\) auf der ganzen \(C_n\) „endlich und von Null verschieden“ ist}\Fn{Hiernach liefert die ebene \(C_n\) ein einfaches Beispiel einer „kanonischen“ Curve.}.

Sei jetzt \(G^{(n-3)}(x_i)\) irgend eine ganze algebraische Form \((n-3)^{\text{ter}}\) Dimension der \(C_n\), so wird offenbar \(G^{(n-3)}\cdot d\xi\) ein überall endliches Differential \emph{nullter} Dimension auf der \(C_n\) vorstellen; wir schliessen, \emph{dass:}
\[j=\int G^{(n-3)}(x_i)\cdot d\xi, \tag{5}\]
\emph{längs der Curve \(C_n\) erstreckt, ein überall endliches Integral liefert und finden umgekehrt leicht, dass sich jedes Integral erster Gattung in der Gestalt \((5)\) darstellen lässt.} Insbesondere bilde man nun die zu den \NFolio{II}{500}rationalen ganzen Formen \(g^{(n-3)}\) gehörenden Integrale \(j\) und bestimme die Anzahl linear-unabhängiger Integrale \(j\) dieser Art. Da der allgemeine Ausdruck \(g^{(n-3)}\) im ganzen gerade \(\frac{(n-1)(n-2)}{2}=p\) Glieder hat, so finden wir, als zu den \(g^{(n-3)}\) gehörig, bereits \(p\) unabhängige Integrale \(j\); dieses aber heisst: \emph{Die ganzen Formen \(G^{(n-3)}\) der Dimension \((n-3)\) auf der \(C_n\) sind bereits durch die in den \(x_i\) rationalen ganzen \(g^{(n-3)}\) erschöpft}\Fn{Wegen der Bildung der Integrale 2\textsuperscript{ter} und 3\textsuperscript{ter} Gattung sehe man \Name{Clebsch-Gordan}, l. c. p. 1 ff. sowie auch \Name{Clebsch-Lindemann}, \emph{Vorles. über Geometrie}, Bd. I p. 789 ff.}.

Eine einzelne Gleichung \(g^{(n-3)}=0\) hat man in der Ebene als eine Curve \((n-3)^{\text{ter}}\) Ordnung \(C_{n-3}\) zu deuten. Der Sinn der ganzen Zahl \(\tau\), welche im Riemann-Roch'schen Satze irgend einem System von \(m\) Punkten der Grundcurve \(C_n\) zuerteilt wird, ist hiernach der, \emph{dass \(\tau\) die Anzahl linear-unabhängiger Curven \(C_{n-3}\) ist, welche alle zugleich durch jene \(m\) Punkte der Grundcurve hindurchgehen.} Wir wollen daraufhin gleich abzählen, wie gross die Zahl \(\tau\) für den Schnitt der \(C_n\) mit \(x_3^{\nu}=0\), d. i. für das \(\nu\)-fach gezählte Schnittsystem der \(C_n\) mit der Coordinatenaxe \(x_3=0\) ist. \emph{Für \(\nu>n-3\) haben wir natürlich \(\tau=0\).} Soll aber eine Curve einer Ordnung \(<n\) durch die \(n\) Schnittpunkte der \(C_n\) mit der \emph{Geraden} \(x_3=0\) gehen, so muss sie diese Gerade vollständig enthalten. Man folgert daraus, dass eine \(C_{n-3}\), welche durch die \(n\nu\) Schnittpunkte von \(C_n\) und \(x_3^{\nu}=0\) geht, in die \(\nu\)-fach zählende Gerade \(x_3=0\) und eine \(C_{n-\nu-3}\) zerfällt. \emph{Daraufhin ergiebt sich als die gesuchte Zahl \(\tau\) im Falle \(\nu\leqq n-3\):}
\[\tau=\frac{(n-\nu-2)(n-\nu-1)}{2}.\tag{6}\]

Wir kehren nun zur allgemeinen Betrachtung unserer ganzen Formen \(G^{(\nu)}\) zurück und bestimmen aus dem \Name{Riemann-Roch}'schen Satze die Anzahl \(\sigma_\nu\) der linear-unabhängigen \(G^{(\nu)}\) für die einzelne Dimension \(\nu\) zu \(n\nu-p+\tau+1\). Trägt man für \(p\) und \(\tau\) die berechneten Werte ein, so folgt für \(\nu>n-3\):
\[\sigma_\nu=n\nu-\frac{(n-1)(n-2)}{2}+1,\]
wogegen für \(\nu\leqq n-3\):
\[\sigma_\nu=n\nu-\frac{(n-1)(n-2)}{2}+\frac{(n-\nu-1)(n-\nu-2)}{2}+1\]
ist. Nach kurzer Rechnung setzen sich die so gewonnenen Ausdrücke von \(\sigma_\nu\) um in die Gestalten:
\NFolio{II}{501}\[\sigma_\nu=\frac{(\nu+1)(\nu+2)}{2}-\frac{(\nu-n+1)(\nu-n+2)}{2}\text{ für }\nu>n-3,\tag{7}\]
\[\sigma_\nu=\frac{(\nu+1)(\nu+2)}{2}\text{ für }\nu\leqq n-3.\tag{8}\]
Für \(\nu=n-1\) und \(n-2\) liefern beide Formeln (7) und (8) den gleichen Betrag; man kann also auch die Formel (8) auf alle \(\nu<n\) beziehen, worauf dann (7) allein noch für \(\nu\geqq n\) gilt.

Auf der anderen Seite bilde man bei vorgegebenem \(\nu\) die Formen \(g^{(\nu)}\). Im allgemeinen Ausdruck \(g^{(\nu)}\) sind \(\frac{(\nu+1)(\nu+2)}{2}\) unabhängige Coefficienten enthalten. Aber man bemerke, dass für \(\nu\geqq n\) der einzelne Ausdruck \(g^{(\nu)}\) auf der \(C_n\) stets die nämliche Form liefert wie
\[g_1^{(\nu)}=g^{(\nu)}+f\cdot g^{(\nu-n)},\tag{9}\]
wobei \(f\) die linke Seite der Curvengleichung (1) ist, während \(g^{(\nu-n)}\) ein völlig willkürlich bleibender Ausdruck \((\nu-n)^{\text{ter}}\) Dimension ist. Da aber \(g^{(\nu-n)}\) noch \(\frac{(\nu-n+1)(\nu-n+2)}{2}\) Coefficienten enthält, so können wir ohne Änderung der \emph{Form} \(g^{(\nu)}\) im Ausdruck des \(g^{(\nu)}\) durch \(x_i\) \(\frac{(\nu-n+1)(\nu-n+2)}{2}\) Coefficienten mit beliebig zu wählenden Werten identificieren. Indem wir zusammenfassen, folgt, \emph{dass die Gesamtzahl linear-unabhängiger \(g^{(\nu)}\) bei der einzelnen Dimension \(\nu\) genau die in \((7)\) bez. \((8)\) angegebene Anzahl \(\sigma_\nu\) ist,} falls wir nur noch nachweisen können, dass für zwei Ausdrücke \(g^{(\nu)}\) und \(g_1^{(\nu)}\), welche auf der Grundcurve \(f=0\) die gleiche Form darstellen, notwendig die Identität (9) besteht.

Diese letztere Behauptung wird aber selbstverständlich durch Hinweis auf den Umstand, dass die Gleichung \(g_1^{(\nu)}-g^{(\nu)}=0\) entweder identisch erfüllt sein muss oder eine \(C_\nu\) darstellt, welche die \(C_\nu\)\Sic{k275} als Bestandteil enthält. Es ist auf diesem Wege unser obiger Satz, \emph{dass auf der singularitätenfreien Curve \(C_n\) die \(G^{(\nu)}\) bereits vollständig durch die \(g^{(\nu)}\) geliefert werden,} zur Evidenz gebracht.

Wir haben die vorstehende Entwicklung so ausführlich gegeben, weil dieselbe bei den sonst üblichen Darstellungen der Geometer nicht in der hier vorliegenden Gestalt zur Geltung gelangt. Die Geometer beginnen gar nicht, wie wir hier, mit dem Begriff der allgemeinsten algebraischen Function, die zu einem Gebilde gehört, oder des allgemeinsten zugehörigen überall endlichen Integrals; vielmehr beginnen sie mit den rationalen ganzen Verbindungen der \(x_i\), die wir \(g\) nannten, und bilden von ihnen aus die Integrale:
\[\int g^{(n-3)}(x_i).d\xi,\tag{10}\]
deren Anzahl sie \(p\) nennen. Dann aber haben sie hinterher die Invarianz \NFolio{II}{502}der so definierten Zahl \(p\), bez. diejenige der Integrale (10), gegenüber rationaler Transformation noch besonders nachzuweisen. So nehmen überhaupt die sämtlichen Sätze der Theorie bei der Darstellung der Geometer eine ganz andere Anordnung an, und insbesondere ist die Folge, dass einige Sätze, deren Beweise bei ihnen schwer sind, für uns hier leicht werden und umgekehrt.

Um ein Beispiel anzuführen, so wird für unsere \(C_n\) der sog. \emph{Restsatz}\Fn{Cf. die für die geometrische Grundlegung der fraglichen Sätze fundamentale, in I oft genannte Arbeit von \Name{Brill} und \Name{Nöther}, \emph{Über algebraische\Sic{k411} Functionen und ihre Anwendung in der Geometrie}, Math. Ann. Bd. 7 (1873).} äusserst selbstverständlich; wir wollen denselben, wie folgt, formulieren: \emph{Liegen irgend zwei (im Sinne von \(\text{I}\) \(\text{p. }562\)) äquivalente Systeme zu je \(m\) Punkten der Curve vor, und wird das \Sp{erste} unter ihnen durch weitere \(\mu\) Punkte der \(C_n\) zu dem Nullpunktsystem einer Form \(g_1^{(\nu)}(x_i)\) ergänzt, so ergänzen eben jene \(\mu\) Zusatzpunkte auch das \Sp{zweite} jener beiden äquivalenten Systeme zu dem Nullpunktsystem einer Form \(g_2^{(\nu)}(x_i)\) der Dimension \(\nu\).} Zum Beweise brauchen wir nur auf die \(m\)-wertige algebraische Function \(w\) zurückzugehen, deren \(m\) Nullpunkte in den \(m\) Punkten des zweiten Systems gelegen sind, während die Unstetigkeitspunkte die \(m\) Punkte des ersten Systems bilden. Das Product \(g_1^{(\nu)}\cdot w\) ist dann sicher eine \emph{ganze} Form \(\nu^{\text{ter}}\) Dimension \(G^{(\nu)}\) und, da alle diese Formen bereits durch die rationalen ganzen \(g^{(\nu)}\) geliefert werden, so ist auch \(g_1^{(\nu)}\cdot w\) eine solche. Diese Form \(g_1^{(\nu)}\cdot w\), die wir nun \(g_2^{(\nu)}\) nennen, ist es aber gerade, deren Existenz der Restsatz behauptet.

\SecHead{\SecMark{2-6-1-s9}{§ 9. Die Primform P(x, y) und ihre Fundamentaleigenschaften}}{§ 9.}{Die Primform \(P(x, y)\) und ihre Fundamentaleigenschaften.}
Nach dem Excurse über die Formentheorie auf ternärer Basis \(x_1\), \(x_2\), \(x_3\) kehren wir zur Fläche \(F_n\) und damit zur Formentheorie \(z_1\), \(z_2\) zurück. Es gilt jetzt, die Ableitung des wichtigsten Hülfsmittels unserer künftigen Untersuchungen zu bringen, nämlich der zur Fläche \(F_n\) gehörenden \Name{Weierstrass}'schen Primfunction, die wir jedoch gleich in der von \Name{Klein} angegebenen Weise zur \emph{Primform} \(P(x, y)\) ausgestalten\Fn{Eine sehr gründliche Untersuchung der Primform im Falle der hyperelliptischen Gebilde hat Hr. \Name{Burkhardt} in seinen \emph{„Beiträgen zur Theorie der hyperelliptischen Sigmafunctionen“} geliefert, Math. Ann. Bd. 32 (1888).}.

Zu diesem Ende bilden wir das zur \(F_n\) gehörende Integral 3\textsuperscript{ter} Gattung mit den Parametern \(x\), \(y\), wobei wir über die Normierung dieses Integrals \(Q_{x, y}\) vorab noch gar keine nähere Bestimmung treffen wollen. Das Besondere soll nun sein, dass wir die Grenzen des Integrals \NFolio{II}{503}in unmittelbarer Nähe der Punkte \(y\) bez. \(x\) auf der \(F_n\) wählen, so dass es sich um den Ausdruck \(Q_{x, y}^{x+dx, y+dy}\) handelt, wo \(dx\) und \(dy\) sowie die bezüglichen Integrationswege gegen Null convergieren sollen. Von hier aus gehen wir endlich noch zur Exponentialgrösse:
\[E(x, y)=\left[e^{Q_{x, y}^{x+dx, y+dy}}\right]_{\lim dx=0, dy=0}\tag{1}\]
über, und die merkwürdigen Eigenschaften dieser letzteren zu zeigen, ist unsere nächste Aufgabe.

Indem wir vorab z. B. aus (9) \Go{de-f-II-496}{p. 496} mühelos die Regel
\[E(y, x)=E(x, y)\tag{2}\]
entnehmen, bemerken wir vor allem, dass die Eigenschaften von \(E(x, y)\) gegenüber eindeutiger Transformation der Riemann'schen Fläche \(F_n\) \emph{invariant} sind, wie denn überhaupt die Integrale \(Q_{\xi\eta}^{xy}\) unseres Gebildes mit ihren sämtlichen Eigenschaften von der besonderen Fläche \(F_n\), die wir zu Grunde legen mögen, völlig unabhängig sind. Wenn wir demnach bei der Untersuchung von \(E(x, y)\) für einzelne Punktepaare \(x\), \(y\) annehmen, dass weder \(x\) noch \(y\) ein Verzweigungspunkt der \(F_n\) sei, so hat dies gleichwohl für das entspringende Resultat unserer Überlegung keinerlei Einschränkung im Gefolge.

Um jetzt die Grösse \(E(x, y)\) in eine der Untersuchung zugängliche Form zu bringen, gehen wir auf die in \Go{de-f-II-483}{p. 483} bewiesene Formel:
\[\sum_{k=0}^{n-1}Q_{\xi, \eta}^{x^{(k)}, y^{(k)}}=\log\frac{(x^{(0)}-\xi)(y^{(0)}-\eta)}{(x^{(0)}-\eta)(y^{(0)}-\xi)}\tag{3}\]
zurück, wo einerseits die \(n\) Punkte \(x^{(0)}\), \(x^{(1)}\), \ldots, \(x^{(n-1)}\) in der \(F_n\) über einander liegen, andrerseits aber auch die \(n\) Punkte \(y^{(0)}\), \ldots, \(y^{(n-1)}\), während über die Integrationsbahnen die l. c. gegebenen Bestimmungen gelten. In (3) schreibe man nun \(\xi=x\), \(\eta=y\) und lasse sodann auf \(F_n\) die Stellen \(x^{(0)}\), \(y^{(0)}\) in unmittelbare Nähe von \(x\) bez. \(y\) rücken, indem man insbesondere \(x^{(0)}=x+dx\), \(y^{(0)}=y+dy\) einträgt; die Stellen \(x^{(1)}\), \ldots, \(x^{(n-1)}\) sind alsdann die \((n-1)\) über \(x\) gelegenen Punkte der \(F_n\), während die \((n-1)\) Punkte \(y^{(1)}\), \ldots, \(y^{(n-1)}\) über \(y\) liegen. Formel (3) liefert daraufhin unmittelbar:
\[Q_{x, y}^{x+dx, y+dy}+\sum_{k=1}^{n-1}Q_{x, y}^{x^{(k)}, y^{(k)}}=\log\left[\frac{-d\zeta_xd\zeta_y}{(x_1y_2-x_2y_1)^2}\right],\tag{4}\]
wobei wir rechter Hand sogleich die homogene Schreibweise eingeführt haben. Weiter aber gewinnen wir für \(E(x, y)\) die nachfolgende Darstellung:
\NFolio{II}{504}\[E(x, y)=-\frac{d\zeta_xd\zeta_y}{(x_1y_2-x_2y_1)^2}\cdot e^{-\sum_{k=1}^{n-1}Q_{x, y}^{x^{(k)}, y^{(k)}}},\tag{5}\]
wo wir nun die einzelnen Bestandteile rechter Hand näher zu untersuchen haben.

Erstlich haben wir im Zähler der rechten Seite (5) das Product der beiden Differentiale \(d\zeta_x\), \(d\zeta_y\), die für sämtliche in Betracht kommende Punktepaare \(x\), \(y\) im obigen Sinne endlich und nicht-verschwindend sind. Hierbei ist nur angenommen, dass die Stellen \(x\) und \(y\) nicht gerade Verzweigungspunkte der \(F_n\) sind; aber, wie wir schon vorhin auseinandersetzten, involviert diese Annahme zufolge der Invarianz der Grösse \(E(x, y)\) gegenüber rationaler Transformation keinerlei Beschränkung für die abzuleitenden Resultate. --- Der Nenner in (5) und der Exponentialfactor sind stets endlich und von Null verschieden, wenn der Punkt \(x\) nicht mit \(y\) coincidiert und auch zugleich in der \(F_n\) nicht über \(y\) gelegen ist. Tritt nun letzterer Fall ein, d. h. liegen die Punkte \(x\) und \(y\) in verschiedenen Blättern der \(F_n\) genau über einander, so fällt einer der Punkte \(x^{(k)}\) mit \(y\) zusammen und einer der Punkte \(y^{(k)}\) mit \(x\). Unter den \((n-1)\) Integralen \(Q\) im Exponenten (5) bleiben also \((n-3)\) endlich, während jedes der beiden übrigen zufolge \Go{de-2-6-1-s1}{§ 1} unendlich wird wie \(-\log(x-y)\). Der Exponentialfactor selbst wird daraufhin wie \((x-y)^2\) verschwinden, d. i. genau in demselben Grade wie der Nenner (5), so dass \(E(x, y)\) selbst \emph{endlich und von Null verschieden} bleibt. Der Fall der Coincidenz der Stellen \(x\) und \(y\) auf der \(F_n\) ist jetzt allein noch rückständig; tritt derselbe ein, so werden alle Integrale im Exponenten (5) einzeln Null, so dass
\[E(x, y)=\frac{-d\zeta_x^2}{(x_1y_2-x_2y_1)^2}\tag{6}\]
wird, wo also der Nenner algebraisch von der Ordnung \emph{zwei} verschwindet.

Indem wir die oben für die Differentiale erster Ordnung betreffs ihres Verschwindens und Unendlichwerdens verabredete Sprechweise sofort auch auf Differentiale zweiter Ordnung übertragen können, haben wir das Resultat: \emph{\(E(x, y)\) ist ein von zwei Stellen \(x\), \(y\) der \(F_n\) abhängendes Differential zweiter Ordnung, welches allenthalben von Null verschieden ist; zugleich ist dasselbe stets endlich, ausser im Falle der Coincidenz der beiden Stellen \(x\), \(y\), wo \(E(x, y)\) in der Ordnung zwei unendlich wird.} Dass wirklich diese Regel auch für die Verzweigungspunkte der \(F_n\) gilt, wird man jetzt hinterher, wenn man will, am Ausdruck (5) leicht direct bestätigen. In der That wird der Exponentialfactor (5) im einzelnen Verzweigungspunkt \((\varkappa-1)\)-fach \(\infty\) und compensiert \NFolio{II}{505}solcherweise das \((\varkappa-1)\)-fache Nullwerden von \(d\zeta_x\) bez. \(d\zeta_y\) gerade vollständig, u. s. w.

Um wieder zu einer endlichen Grösse der Fläche \(F_n\) zu gelangen, multiplicieren wir das Product \(-d\zeta_xd\zeta_y\) mit dem reciproken Werte von \(E\). Dann aber wollen wir der Einfachheit halber gleich noch das Normalintegral \(\Pi\) dritter Gattung an Stelle des allgemeinen \(Q\) gebrauchen\Fn{In den genannten Arbeiten der Herren \Name{Klein} und \Name{Burkhardt} wird von der hierin liegenden Specificierung der Primform kein Gebrauch gemacht. Die in diesen Arbeiten gebräuchliche Bezeichnung \(\Omega(x, y)\) stellt demgemäss die allgemeine Primform vor, der gegenüber das im Texte sogleich einzuführende \(P(x, y)\) die „transcendent normierten\Sic{k277}“ Primform liefert.}, und bilden somit den Ausdruck:
\[-d\zeta_xd\zeta_ye^{-\Pi_{x, y}^{x+dx, y+dy}},\quad\lim dx=0, dy=0,\text{\Sic{k276}}\tag{7}\]
Von den Eigenschaften dieses Ausdrucks, die aus denen der drei zusammensetzenden Factoren unmittelbar hervorgehen, betonen wir zunächst nur, dass derselbe bei Coincidenz der beiden Stellen \(x\), \(y\) algebraisch von der Ordnung \emph{zwei} verschwindet, dass er \emph{nirgends unstetig} wird, und dass sonstige Nullpunkte nur noch durch die von der einzelnen Stelle \(x\) bez. \(y\) allein abhängenden Factoren \(d\zeta_x\), \(d\zeta_y\) in bekannter Weise geliefert werden. Bei dieser Sachlage entschliessen wir uns, aus dem Ausdruck (7) auch noch die Quadratwurzel zu ziehen und gelangen solcherweise zu derjenigen Form \(P(x_1, x_2 | y_1, y_2)\) oder kurz \(P(x, y)\), welche wir weiterhin als \emph{die zur Fläche \(F_n\) gehörende Primform} benennen; die Definition derselben ist somit gegeben durch:
\[P(x, y)=\sqrt{-d\zeta_xd\zeta_y\cdot e^{-\Pi_{x, y}^{x+dx, y+dy}}},\quad\lim dx=0, dy=0,\tag{8}\]
und wir mögen aus (5) nebenher auch noch die Darstellung:
\[P(x, y)=(x_1y_2-x_2y_1)e^{\frac{1}{2}\sum_{k=1}^{n-1}\Pi_{x, y}^{x^{(k)}, y^{(k)}}}\tag{9}\]
anmerken.

Die Fundamentaleigenschaften der Primform sind aber zufolge der bisherigen Entwicklungen diese:

1) \emph{Sie ist eine von zwei Stellen der \(F_n\) abhängende analytische, aber nicht mehr algebraische, Form der Fläche von der Dimension \(+1\) in jeder Variabelenreihe.}

2) \emph{Sie ist auf der Fläche allenthalben endlich und stetig.}

3) \emph{Sie verschwindet auf der \(F_n\) algebraisch in \Sp{erster} Ordnung falls \(x\) und \(y\) coincidieren; ausserdem verschwindet sie im Grade \(\frac{1}{2}(\varkappa-1)\) als Function ihres einen Argumentes \(x\) oder \(y\) im einzelnen Verzweigungspunkt, \NFolio{II}{506}ganz unabhängig von der besonderen Lage des anderen Argumentes \(y\) bez. \(x\)}\Fn{Im letzteren Falle summieren sich natürlich die Ordnungen des Verschwindens, falls \(x\) und \(y\) zugleich Verzweigungspunkte der Fläche \(F_n\) sein sollten.}. \emph{Sonstige Nullpunkte aber treten nicht auf.}

4) \emph{Sind unter den \(\varkappa\) auch \Sp{gerade} Zahlen enthalten, so wird die einzelne Primform \(P(x, y)\) an den bezüglichen Verzweigungsstellen auf \(F_n\) verzweigt sein. Aber es wird evident, dass sowohl das Product als der Quotient zweier Primformen \(P(x, y^{(1)})\) und \(P(x, y^{(2)})\), mit specificierten Stellen \(y^{(1)}\), \(y^{(2)}\), auf der \(F_n\) wieder allenthalben unverzweigt ist.} Um derartige Verbindungen von Primformen wird es sich aber später in erster Linie handeln.

\SecHead{\SecMark{2-6-1-s10}{§ 10. Fortsetzung: Periodicitätseigenschaften der Primform. Beziehung derselben zu den ϑ-Functionen}}{§ 10.}{Fortsetzung: Periodicitätseigenschaften der Primform. Beziehung derselben zu den \(\vartheta\)-Functionen.}
Um die Periodicitätseigenschaften der Primform \(P(x, y)\) festzustellen, denken wir erstlich \(y\) auf der Fläche irgendwie specificiert und lassen \(x\) die \(2p\) elementaren Periodenbahnen \(a_i\), \(b_i\) des kanonischen Systems nach einander beschreiben, um in jedem Falle das Verhalten von \(P(x, y)\) zu beobachten. Letzteres hängt offenbar wesentlich nur von dem Exponentialfactor:
\[E(x, y)=e^{\Pi_{x, y}^{x+dx, y+dy}}\tag{1}\]
ab, und hier müssen wir nun das „Argument“ \(x+dx\) sowie den „Parameter“ \(x\) dicht hinter einander über eine gerade vorgelegte Periodenbahn hinbewegen.

Aber wir werden, wie man aus den Eigenschaften der Integrale dritter Gattung leicht schliesst, zu genau demselben Endresultat gelangen, wenn wir vorab bei unverändertem Parameter \(x\) das Argument \(x\) über die Periodenbahn hinbewegen und hernach bei festliegendem Argument den Parameter \(x\) dieselbe Bahn beschreiben lassen. Diese Massnahme ermöglicht die Anwendung der in \Go{de-2-6-1-s1}{§§ 1}, 2 entwickelten Formeln, wobei insbesondere der Satz über Vertauschbarkeit von Parameter und Argument folgenreich wird.

Beschreibt das \emph{Argument} \(x\) die Bahn \(a_i\), so geht nach (2) \Go{de-f-II-479}{p. 479} das im Exponenten (1) stehende Integral \(\Pi\) über in:
\[\Pi'=\Pi+2i\pi j_i^{xy},\tag{2}\]
sofern wir bei der Durchlaufung von \(a_i\) die Richtung in der richtigen Weise gewählt haben. Statt nun in \(\Pi'\) den \emph{Parameter} \(x\) die Bahn \(a_i\) beschreiben zu lassen, benutzen wir den Umstand, dass \(\Pi'\) Vertauschbarkeit \NFolio{II}{507}von Parameter und Argument erlaubt. Eben deshalb gelangen wir zu dem richtigen Schlusswerte \(\Pi''\), wenn wir in \(\Pi'\), d. i. in \(\Pi+2i\pi j_i^{xy}\), noch einmal das Argument \(x\) über die Bahn \(a_i\) führen; aber hierfür stellen uns (2) \Go{de-f-II-479}{p. 479} und I \Go{de-f-I-530}{p. 530} die nötigen Formeln zur Verfügung, und wir gewinnen offenbar:
\[\Pi''=\Pi+4i\pi\left(j_i^{xy}+\frac{\tau_{ii}}{2}\right).\tag{3}\]
Indem man die einzelne Periodenbahn \(b_i\) einer analogen Discussion unterzieht, findet man, dass \(\Pi\) bei Durchlaufung derselben am Schluss seinen Anfangswert wiederannimmt. Durch Rückkehr zur Exponentialgrösse (1) ergiebt sich die Formel:
\[E'(x, y)=e^{4i\pi\left(j_i^{xy}+\frac{\tau_{ii}}{2}\right)}\cdot E(x, y),\tag{4}\]
falls der Punkt \(x\) den Weg \(a_i\) beschreibt, während \(E\) direct in sich übergeht, falls \(x\) über die Bahn \(b_i\) läuft.

Wenn wir von \(E(x, y)\) aus zur Primform selbst zurückgehen, so ist die zusätzliche Bestimmung zu treffen, dass nicht nur der Punkt \(x\) nach Durchlaufung der Periodenbahn wieder seine Anfangslage annehmen soll, sondern dass auch die homogenen Variabelen \(x_1\), \(x_2\) wieder ihre ursprünglichen Werte annehmen mögen. Dann aber gewinnen wir von (4) aus unter Rücksicht auf (8) \Go{de-2-6-1-s9}{§ 9} das Resultat: \emph{Durchläuft \(x\) die Periodenbahn \(a_i\), so geht \(P(x, y)\) über in:}
\[P'(x, y)=\pm e^{-2i\pi\left(j_i^{xy}+\frac{\tau_{ii}}{2}\right)}P(x, y);\tag{5}\]
\emph{durchläuft \(x\) die Bahn \(b_i\), so reproduciert sich \(P\) bis auf einen etwaigen Zeichenwechsel:}
\[P'(x, y)=\pm P(x, y).\tag{6}\]
Hiermit ist der Periodencharakter der Primform, soweit wir denselben gebrauchen werden, angegeben.

Den Wert des Vorzeichens der rechten Seite mussten wir in (5) und (6) unentschieden lassen. Aber nach den im vorigen Paragraphen abgeleiteten Eigenschaften der Primform ist das Vorzeichen doch in jedem Einzelfalle eindeutig bestimmt, wenn wir nur neben dem Periodenwege von \(x\) noch angeben wollen, welche geschlossene Wertänderung dabei die eine der homogenen Variabelen, etwa \(x_1\), erfahren soll. Dabei merken wir uns vor allem für später, \emph{dass der Wert des fraglichen Vorzeichens offenbar ganz unabhängig von der besonderen Lage des \(y\) ist.} Eben deshalb wird dieses Vorzeichen für zwei Primformen \(P(x, y^{(1)})\) und \(P(x, y^{(2)})\) immer das gleiche sein, wenn nur \(x\) (bez. \(x_1\), \(x_2\)) in beiden Primformen denselben Weg beschreibt.

\NFolio{II}{508}Welche Änderung \(P(x, y)\) erleidet, falls \(y\) bei festem \(x\) eine Periodenbahn beschreibt, ist jetzt sofort anzugeben. Es ergiebt sich nämlich aus den Formeln (2) und (9) des vorigen Paragraphen leicht:
\[P(y, x)=-P(x, y).\tag{7}\]
Durchläuft also \(y\) bei stehendem \(x\) die Bahn \(a_i\), so folgt aus (5):
\[P'(x, y)=\pm e^{2i\pi\left(j_i^{xy}-\frac{\tau_{ii}}{2}\right)}P(x, y),\tag{8}\]
während bei Durchlaufung einer Bahn \(b_i\) die Form \(P\), von einem etwa eintretenden Zeichenwechsel abgesehen, in sich selbst übergeht.~---

Es ist interessant zu überlegen, was aus der Primform in dem Falle wird, \emph{dass das Geschlecht der Riemann'schen Fläche \(p=0\) ist.} Doch wollen wir hier gleich im speciellen \(z\) als zugehörige Hauptfunction wählen und gewinnen dann aus Formel (9) \Go{de-f-II-505}{p. 505} \emph{als Bedeutung der zugehörigen Primform:}
\[P(x, y)=x_1y_2-x_2y_1,\tag{9}\]
ein Ausdruck, an dem die Eigenschaften der Primform ja in der That unmittelbar in Evidenz treten.

Auch im Falle der Gebilde \emph{des Geschlechtes} \(p=1\) wollen wir vom allgemeinen Ansatze etwas abweichen. Wir werden nämlich hier an Stelle des in den Verzweigungspunkten verschwindenden Differentials \(d\zeta_z\) lieber das auf der Fläche überall endliche und nicht verschwindende Differential \(dj_z\) verwenden, wo \(j\) das zugehörige Integral erster Gattung ist. Das hat zur Folge, dass wir auf einer Fläche \(p=1\) mit der \emph{Primfunction:}
\[P(x, y)=\sqrt{-dj_xdj_ye^{-\Pi_{x, y}^{x+dx, y+dy}}}\tag{10}\]
arbeiten wollen. Setzen wir, um Anschluss an unsere früheren Bezeichnungen für \(p=1\) zu gewinnen, bei stehendem \(y\):
\[j^{xy}=\frac{u}{\omega_2},\quad\tau=\omega,\]
so liefern die Formeln (5) und (6) das Resultat:
\[P'=\pm e^{-\left(\frac{2u}{\omega_2}+\omega\right)\pi i}P,\quad P'=\pm P,\]
und das sind, bis auf das sich unserer Beurteilung zunächt\Sic{k278} entziehende Vorzeichen, dieselben Formeln, welche das Verhalten der Function \(\vartheta_1\left(\frac{\pi u}{\omega_2}, r\right)\) gegenüber Periodenwegen charakterisieren (cf. I \Go{de-f-I-161}{p. 161}). Überdies ist hier, bei \(p=1\), \(P(x, y)\) eine \emph{Function} der \(F_n\), \NFolio{II}{509}die auf dieser Fläche nur einen einzigen, bei \(u=0\) gelegenen Nullpunkt erster Ordnung aufweist. \emph{Es ergiebt sich daraus die Identität:}
\[P(x, y)=c\cdot\vartheta_1\left(\frac{\pi u}{\omega_2}, r\right),\tag{11}\]
\emph{wo \(c\) eine von \(u\) unabhängige Zahl ist, die wir unbestimmt lassen.}

Der hiermit erkannte Zusammenhang der Primform mit der Function \(\vartheta_1\) im Falle \(p=1\) liefert einen interessanten Ansatz auch für \(p>1\). Im Falle \(p>1\) geschieht der Übergang vom Differential \(d\zeta\) zum Differential eines Integrals erster Gattung, ebenso wie bei \(p=1\), durch Multiplication von \(d\zeta\) mit der bezüglichen Form \(\varphi\). Aber man bedenke, dass das einzelne \(\varphi\) auf \(F_n\) \((2p-2)\) bewegliche Nullpunkte hat. Falls wir also, dem Ausdruck (8) \Go{de-f-II-505}{p. 505} der Primform gemäss, irgend einen Factor \(\sqrt{\varphi_x}\) anbringen würden, müsste das Product an gewissen \(2p-2\) Stellen von \(F_n\) verzweigt sein. Wir entschliessen uns bei dieser Sachlage, nur solche Formen \(\varphi\) heranzuziehen, \emph{deren \(2p-2\) bewegliche Nullpunkte zu Paaren an \((p-1)\) Stellen der Fläche coincidieren.} Aus der Theorie der \emph{Zweiteilung} der zu unserem Gebilde gehörenden Abel'schen Functionen\Fn{Cf. \Name{Clebsch-Gordan}, l. c. p. 264.} folgt, dass es \(2^{p-1}(2^p-1)\) particuläre Formen \(\varphi\) dieser Art giebt. Im Raume \(R_{p-1}\) der Normalcurve der \(\varphi\) (cf. I \Go{de-f-I-569}{p. 569}) würden diese speciellen Formen \(\varphi\) solche Ebenen liefern, welche die Normalcurve überall da, wo sie dieselbe treffen, gleich berühren; für \(p=3\) erhalten wir z. B. die 28 Doppeltangenten der ebenen Curve vierter Ordnung. Eben dieserhalb bezeichnet man jene \(2^{p-1}(2^p-1)\) verschiedenen Formen \(\varphi\) auch wohl als \emph{Berührungsformen} \(\varphi\) der Fläche \(F_n\).

Man wähle jetzt aus den \(2^{p-1}(2^p-1)\) Formen \(\varphi_z\) eine einzelne aus und bilde den Ausdruck \(\sqrt{\varphi_x\varphi_y}\cdot P(x, y)\). Derselbe ist vor allem von nullter Dimension sowohl in \(x_1\), \(x_2\) wie \(y_1\), \(y_2\); er stellt also eine von zwei Stellen der Fläche abhängende \emph{Function} derselben dar, welche das Periodenverhalten der Primform teilt. In den Verzweigungspunkten bleibt unsere Verbindung \(\sqrt{\varphi_x\varphi_y}\cdot P(x, y)\) endlich und nicht-verschwindend, wie dieselbe denn auch auf der ganzen Fläche stetig ist. Aber neben dem Nullpunkte \(x=y\) treten bei stehendem einen Argumente \(x\) oder \(y\) für das variabel gedachte andere Argument noch gewisse \((p-1)\) auf der \(F_n\) festliegende Nullpunkte erster Ordnung ein, eben die Nullpunkte unserer Berührungsform \(\varphi\), die vorhin ausgewählt wurde. --- Und nun ist das Interessante, dass wir in dem Ausdruck nullter Dimension \(\sqrt{\varphi_x\varphi_y}\cdot P(x, y)\), bis auf einen von \(x\) und \(y\) unabhängigen \NFolio{II}{510}Factor \(c\) (der wieder unbestimmt bleibe), \emph{direct eine jener \(2^{p-1}(2^p-1)\) Thetafunctionen von ungerader Charakteristik vor uns sehen:}
\[\vartheta\left(\int\limits_y^xdj_1, \cdots, \int\limits_y^xdj_p\right)=c\cdot\sqrt{\varphi_x\varphi_y}\cdot P(x, y).\FnM\tag{12}\]\FnT{Über die Thetafunctionen und ihre Beziehung zu den algebraischen Functionen vergl. man ausser \Name{Riemann}'s Abhandlung über die Theorie der Abel'schen Functionen auch noch diejenige über das Verschwinden der \(\vartheta\)-Functionen in Crelle's Journal Bd. 65 (1865) oder gesammelte Werke p. 198 ff. Ausserdem kommen hier wieder \Name{Clebsch-Gordan}, \emph{Abel'sche Functionen}, und im Anschluss daran die bezüglichen Teile von \Name{Clebsch-Lindemann}, \emph{Vorlesungen über Geometrie}, in Betracht, sowie für den Fall des Geschlechtes \(p=3\) \Name{Weber} \emph{„Theorie der Abel'schen Functionen vom Geschlechte \(p=3\)“}, Berlin (1876). Als einführendes Buch nennen wir etwa das in Bd. I häufig citierte Werk \Name{Neumann}'s über Riemann's Theorie der Abel'schen Integrale p. 322 ff.}

Wir haben diese Entwicklung nur soweit gegeben, um Anschluss an das sonst gebräuchliche Hülfsmittel der Thetafunctionen zu gewinnen. Bei unseren eigenen weiteren Entwicklungen wollen wir aber immer nur von der Primform selbst Gebrauch machen. Es stellt uns die Primform \(P(x, y)\) den Bestandteil vor, welcher den \(2^{p-1}(2^p-1)\) ungeraden Thetafunctionen der \(F_n\) gemeinsam ist, und dieser allein ist fernerhin wesentlich. In der That sind die \((p-1)\) „festen“ Nullpunkte, welche \(\vartheta\left(\int\limits_y^x\right)\) als Function von \(x\) auf der Fläche aufweist, für alle weiterhin in Betracht kommenden Zwecke der Verwendung der Thetafunctionen durchaus gleichgültig; sie hemmen vielmehr nur gelegentlich die Durchsichtigkeit der Deduction.

\SecHead{\SecMark{2-6-1-s11}{§ 11. Darstellung der algebraischen Functionen und Integrale der Fₙ durch die Primform}}{§ 11.}{Darstellung der algebraischen Functionen und Integrale der \(F_n\) durch die Primform.}
Die centrale Stellung, welche die Weierstrass'sche Primfunction in der Theorie der algebraischen Gebilde einnimmt, ist darin begründet, dass sich vermöge derselben die übrigen Functionen des einzelnen Gebildes in einer besonders übersichtlichen Gestalt darstellen lassen. Indem wir bei dem Bericht über diese Gegenstände sofort wieder formentheoretisch verfahren, bringen wir als eine erste Verwendung der Prim\emph{form} die \emph{Darstellung der algebraischen Functionen} der Fläche durch dieselbe. Sei also \(w\) eine \(m\)-wertige algebraische Function der \(F_n\), deren Nullpunkte bei \(z=x_1\), \(x_2\), \ldots, \(x_m\) und deren Unstetigkeitspunkte bei \(z=y_1\), \(y_2\), \ldots, \(y_m\) liegen (wobei natürlich unter \(x_1\), \(x_2\), \(y_1\), \(y_2\) \NFolio{II}{511}im Augenblick nicht die homogenen Variabelen gemeint sind). Man bilde nun den Primformquotienten:
\[\frac{P(z, x_1)P(z, x_2)\cdots P(z, x_m)}{P(z, y_1)P(z, y_2)\cdots P(z, y_m)}\tag{1}\]
und untersuche denselben als Function von \(z\) auf der \(F_n\). Da im Zähler und Nenner die gleiche Anzahl von Factoren steht, so haben wir vor allem mit einer \emph{Function} der \(F_n\) zu thun, welche überdies augenscheinlich gerade in derselben Weise verschwindet und unstetig wird wie \(w\). Bei Durchlaufung der Periodenbahn \(b_i\) geht der Quotient (1) in seinen ursprünglichen Wert wieder über; bei Durchlaufung der Bahn \(a_i\) aber reproduciert er sich bis auf den Factor:
\[e^{-2i\pi\left(\sum\limits_kj_i^{z, x_k}-\sum\limits_kj_i^{z, y_k}\right)}=e^{2i\pi\sum\limits_kj_i^{x_ky_k}},\]
und dieser Factor ist zufolge des Abel'schen Theorems (5) \Go{de-f-II-483}{p. 483} gleichfalls mit 1 identisch. Da mithin der Quotient (1) auf \(F_n\) eindeutig ist, so wird derselbe die Function \(w\) bis auf einen constanten Factor darstellen. \emph{Eine \(m\)-wertige algebraische Function \(w\) der \(F_n\) mit den Nullpunkten \(x_1\), \ldots, \(x_m\) und den Unstetigkeitspunkten \(y_1\), \ldots, \(y_m\) lässt sich vermöge der Primform in der Gestalt:}
\[w=c\cdot\frac{P(z, x_1)\cdots P(z, x_m)}{P(z, y_1)\cdots P(z, y_m)}\tag{2}\]
\emph{darstellen, wo \(c\) eine von \(z\) unabhängige Zahl ist.}

Zufolge (11) \Go{de-2-6-1-s10}{§ 10} begreift diese Formel (2) jene Darstellung der doppelt-periodischen Functionen \(m^{\text{ten}}\) Grades durch die Function \(\sigma(u)\) oder \(\vartheta_1\left(\frac{\pi u}{\omega_2}\right)\) unter sich, von welcher wir in I \Go{de-f-I-157}{p. 157} handelten. Als niedersten Fall aber haben wir nach (9) \Go{de-2-6-1-s10}{§ 10} in (2) für \(p=0\) die rationale Darstellung irgend einer algebraischen Function einer Fläche \(p=0\) durch eine zugehörige Hauptfunction. Zugleich ist Formel (2) als Verallgemeinerung dieser für die Flächen \(p=0\) und \(p=1\) sehr bekannten Darstellungen auf die Fälle \(p>1\) anzusehen, wie denn auch aus (2) der Grund für die Benennung „Primform“ ersichtlich ist\Fn{Wegen der Darstellung algebraischer \emph{Formen} der Fläche durch die Primform sehe man \Name{Klein}, Math. Annalen Bd. 36 pag. 14 ff.}.

Vor allem ist es noch interessant, die nachfolgende \emph{Darstellung des Normalintegrals dritter Gattung durch die Primform:}
\[\Pi_{\xi, \eta}^{x, y}=\log\frac{P(x, \xi)P(y, \eta)}{P(x, \eta)P(y, \xi)}\tag{3}\]
anzumerken. Der Beweis für die Richtigkeit dieser Formel entspringt \NFolio{II}{512}aus dem Umstande, dass man an dem auf der rechten Seite (3) stehenden Ausdruck sofort alle charakteristischen Eigenschaften des Integrals \(\Pi_{\xi, \eta}^{x, y}\) nachweisen kann, wie man leicht ins einzelne zeigt. Die Formel (3) ist deshalb wichtig, \emph{weil man die Definitionsgleichung \((8)\) p. \(505\) der Primform gewissermassen als Umkehrung von \((3)\) ansehen kann.} Nimmt man nämlich \(\xi\) und \(\eta\) in unmittelbarer Nähe von \(x\) bez. \(y\) an, so wird \(\xi=x+dx\), \(\eta=y+dy\) und daraufhin \(P(x, \xi)=d\zeta_x\), \(P(y, \eta)=d\zeta_y\). Mit Rücksicht auf (7) \Go{de-f-II-508}{p. 508} ergiebt sich also aus (3):
\[\Pi_{x, y}^{x+dx, y+dy}=\log\left[\frac{-d\zeta_xd\zeta_y}{P^2(x, y)}\right],\]
von wo aus die Definitionsgleichung der Primform sofort aufs neue entspringt.

Aus (3) kann man auch noch für das Normalintegral \emph{zweiter} Gattung die Darstellung gewinnen:
\[Z_t^{x, y}=\frac{d}{dt}\log\frac{P(x, t)}{P(y, t)};\tag{4}\]
doch verweilen wir hierbei nicht mehr länger\Fn{Endlich lassen sich auch noch die Integrale \emph{erster} Gattung auf die Primform beziehen, indem man die Periodeneigenschaften der letzteren nach dieser Richtung hin ausbeutet. Die Primform erscheint so als gemeinsame Quelle aller auf der Riemann'schen Fläche gewöhnlich betrachteten Functionen; wir gehen aber auf diese Auffassung, die \Name{Weierstrass} verschiedentlich in seinen Vorlesungen entwickelt hat, nicht weiter ein.}.

\SecHead{\SecMark{2-6-1-s12}{§ 12. Vom Umkehrproblem und seiner Auflösung}}{§ 12.}{Vom Umkehrproblem und seiner Auflösung.}
Eine zweite Verwendung der Primform haben wir bei der Besprechung des \emph{Umkehrproblems} zu machen, auf dessen Discussion wir hier soweit eingehen wollen, dass seine allgemeine Auflösbarkeit hervortritt\Fn{Man vgl. betreffs des Umkehrproblems die \Name{Jacobi}'sche Originalschrift in Bd. 13 von Crelle's Journ. (1835), sodann weiter die schon \Go{de-f-II-510}{p. 510} bei Gelegenheit der Thetafunctionen genannten Werke von \Name{Clebsch-Gordan}, \Name{Clebsch-Lindemann}, \Name{Weber} und \Name{Neumann}. Auf die bezüglichen Entwicklungen von \Name{Weierstrass} (in seinen Vorlesungen, sowie in Crelle's Journ. Bd. 47 (1854)) kommen wir im Texte zurück.}. Dieses Problem, welches im Falle des Geschlechtes \(p=1\) in bekannter Weise zur Einführung der doppeltperiodischen Functionen führt, formulieren wir für unsere beliebige Riemann'sche Fläche \(F_n\) vom Geschlechte \(p\) vermöge der \(p\) Gleichungen:
\[\int\limits_{c_1}^{x_1}dj_i+\int\limits_{c_2}^{x_2}dj_i+\cdots+\int\limits_{c_m}^{x_m}dj_i=C_i,\quad i=1, 2, \cdots, p.\tag{1}\]
Dabei sollen die \(j_1\), \ldots, \(j_p\) ein System unabhängiger Integrale erster \NFolio{II}{513}Gattung, also etwa unsere Normalintegrale bilden; es sollen \(c_1\), \ldots, \(c_m\) gewisse \(m\) auf der Fläche \(F_n\) willkürlich ausgewählte Punkte sein, und endlich verstehe man unter \(C_1\), \ldots, \(C_p\) irgendwie gewählte \(p\) endliche Grössen. Unser Problem sei dann, \emph{aus den \(p\) Gleichungen \((1)\) ein System von \(m\) Punkten \(x_1\), \ldots, \(x_m\) auf der Fläche \(F_n\) zu bestimmen, so dass den Gleichungen \((1)\) dadurch Genüge geschieht.}

Nehmen wir zuvörderst die Existenz einer Lösung \(x_1\), \ldots, \(x_m\) an, so ist sogleich evident, \emph{dass jedes mit \(x_1\), \ldots, \(x_m\) äquivalente Punktsystem \(x_1'\), \ldots, \(x_m'\) der \(F_n\) gleichfalls eine Lösung von \((1)\) liefert.} In der That folgt ja aus dem Abel'schen Theorem:
\[\int\limits_{x_1}^{x_1'}dj_i+\int\limits_{x_2}^{x_2'}dj_i+\cdots+\int\limits_{x_m}^{x_m'}dj_i=0,\tag{2}\]
so dass die \(p\) Gleichungen (1) für das System \(x_1'\), \ldots, \(x_m'\) erfüllt sind, falls sie für \(x_1\), \ldots, \(x_m\) gelten.

Der gewonnene Satz ist aber auch umkehrbar: \emph{Haben wir in \(x_1\), \ldots, \(x_m\) und \(x_1'\), \ldots, \(x_m'\) zwei Lösungen von \((1)\), so sind diese beiden Punktsysteme der \(F_n\) äquivalent.} Dies zeigt man nun mit der Primform durch die sogenannte Umkehrung des Abel'schen Theorems (2). Es ergeben sich nämlich durch Subtraction der auf die beiden vorgelegten Lösungen bezogenen Gleichungen (1) für unsere beiden Punktsysteme die \(p\) Gleichungen (2) des Abel'schen Theorems, und eben dieserhalb ist
\[\frac{P(z, x_1)\cdots P(z, x_m)}{P(z, x_1')\cdots P(z, x_m')}\tag{3}\]
auf der \(F_n\) eindeutig, insofern bei Periodenwegen des \(z\) Zähler und Nenner in (3) zufolge der bestehenden Gleichungen (2) jeweils den gleichen Exponentialfactor annehmen. In (3) haben wir somit (da wesentlich singuläre Punkte nicht vorkommen) eine \(m\)-wertige algebraische Function mit den Nullpunkten \(x_1\), \ldots, \(x_m\) und den Unstetigkeitspunkten \(x_1'\), \ldots, \(x_m'\) vor uns, so dass diese beiden Punktsysteme thatsächlich äquivalent sind.

Bei dieser Sachlage giebt uns, sofern überhaupt \emph{eine} Lösung von (1) existiert, der Riemann-Roch'sche Satz sogleich die Gesamtheit aller Lösungen an: \emph{sie wird einfach von den \(\infty^{m-p+\tau}\) Punktsystemen geliefert, die mit jenem ersten System äquivalent sind.}

Unsere weitere Besprechung bezieht sich sonach auf die Frage, ob überhaupt \emph{eine} Lösung von (1) existiert. Hier aber ist zu bemerken, dass für \(m<p\) zwischen den \(C_i\) jedenfalls Bedingungen bestehen müssen, falls eine Lösung existieren soll. Wie die Verhältnisse in diesem Betracht liegen mögen, entzieht sich indessen unserer augenblicklichen \NFolio{II}{514}Betrachtung, und wir nehmen dieserhalb \(m\geqq p\) an. \emph{Für \(m=p\) werden wir sogleich die Existenz einer Lösung des Umkehrproblems nachweisen können. Damit ist aber zugleich für alle Fälle \(m>p\) die Lösbarkeit bewiesen;} denn wir brauchen für \(m>p\) nur etwa
\[x_{p+1}=c_{p+1}, \cdots, x_m=c_m\]
zu nehmen und die \(x_1\), \ldots, \(x_p\) nach den Regeln des Falles \(m=p\) zu bestimmen.

Die Existenz einer Lösung \(x_1\), \ldots, \(x_m\) des Umkehrproblems (1) für \(m=p\) werden wir jetzt vermöge eines von \Name{Weierstrass} herrührenden Gedankenganges beweisen, den wir sogleich im Anschluss an die unter (4) zu gebende Potenzentwicklung darlegen. Bei dieser Deduction werden wir die Vorraussetzung\Sic{k279} machen müssen, dass die \(p\) Punkte \(c_1\), \ldots, \(c_p\) der \(F_n\) kein Specialpunktsystem im Sinne von I \Go{de-f-I-552}{p. 552} bilden, d. h. dass keine Form \(\varphi\) in diesen \(p\) Punkten zugleich verschwindet. Sollte dies aber zufällig bei den in (1) vorgelegten Stellen \(c_1\), \ldots, \(c_p\) zutreffen, so ersetze man sie durch ein System \(c_1'\), \ldots, \(c_p'\), welches kein Specialpunktsystem vorstellt und schreibe dementsprechend:
\[C_i'=C_i+\int\limits_{c_1'}^{c_1}dj_i+\cdots+\int\limits_{c_p'}^{c_p}dj_i.\]
Jede Lösung des damit formulierten Umkehrproblems:
\[\sum_{k=1}^p\int\limits_{c_k'}^{x_k}dj_i=C_i',\quad i=1, 2, \cdots, p\]
wird dann ohne weiteres auch eine Lösung des Problems (1) liefern. Dass aber überhaupt Systeme zu \(p\) Punkten \(c\) existieren, die keine Specialpunktsysteme sind, sieht man sofort von der Normalcurve der \(\varphi\) im Raume \(R_{p-1}\) aus: eine „Ebene“ dieses Raumes ist nämlich durch \((p-1)\) Punkte bestimmbar, und \(p\) Punkte der Curve liegen im allgemeinen nicht in einer Ebene, weil sonst die Normalcurve der \(\varphi\) nicht „eigentlich“ im \(R_{p-1}\) gelegen sein würde.

Man denke nunmehr um die \(p\) Stellen \(c_1\), \ldots, \(c_p\) der Fläche \(p\) \emph{endliche} Bereiche abgegrenzt und benenne auf dem \(k^{\text{ten}}\) unter ihnen durch \(\xi_k\) einen veränderlichen Punkt. Das Integral \(j_i^{\xi_k, c_k}\) gestattet in der Umgebung von \(c_k\) die Potenzentwicklung:
\[j_i^{\xi_k, c_k}=a_1^{(i, k)}(\xi_k-c_k)+a_2^{(i, k)}(\xi_k-c_k)^2+\cdots,\tag{4}\]
und wir können jenen \emph{endlichen} Bereich so klein wählen, dass innerhalb desselben die \(p\) für \(i=1\), 2, \(\cdots\), \(p\) eintretenden Potenzentwicklungen \NFolio{II}{515}(4) allenthalben convergieren\Fn{Betreffs der Bedeutung der Entwicklungsgrössen \((\xi-c)\) müssen wir an der Bestimmung von I \Go{de-f-I-497}{p. 497} u. f. festhalten.}. Hier ist nun --- und das ist ein wesentlicher Punkt unserer Deduction --- die \(p\)-gliedrige Determinante \(|a_1^{(i, k)}|\) von Null verschieden; eben diesen Umstand danken wir unserer Verabredung, dass die \(c_1\), \ldots, \(c_p\) kein Specialpunktsystem bilden sollen, wie man solches leicht ins einzelne überlegen wird.

Bilden wir jetzt die \(p\) Integralsummen (1) für \(m=p\) und \(x_k=\xi_k\), so werden jedenfalls die Werte dieser Summen gewisse endliche Beträge, dem absoluten Werte nach, nicht überschreiten können. Von diesem Umstande geleitet, formulieren wir die Gleichungen:
\[\int\limits_{c_1}^{\xi_1}dj_i+\cdots+\int\limits_{c_p}^{\xi_p}dj_i=D_i,\quad i=1, 2, \cdots, p\tag{5}\]
mit der Bedeutung:
\[D_i=-\frac{C_i}{m},\tag{6}\]
wo \(m\) eine hinreichend gross zu wählende ganze positive Zahl sein soll; solchergestalt kann man für jedes \(D_i\) einen absoluten Betrag erreichen, der innerhalb des gerade bezeichneten Wertbereichs für unsere auf die \(\xi_k\) bezogenen Integralsummen liegt.

Um jetzt zunächst das besondere Umkehrproblem (5) zu lösen, tragen wir die Entwicklungen (4) ein und erhalten die \(p\) Gleichungen:
\[\sum_{k=1}^p[a_1^{(i, k)}(\xi_k-c_k)+a_2^{(i, k)}(\xi_k-c_k)^2+\cdots]=D_i\tag{7}\]
für \(i=1\), 2, \ldots, \(p\). Da die Determinante \(|a_1^{(i, k)}|\gtrless 0\) ist, so können wir nach Sätzen der Reihentheorie durch Inversion dieses Gleichungssystems die \(p\) Grössen \((\xi_k-c_k)\) in Potenzreihen:
\[\xi_k-c_k=\mathfrak{P}_k(D_1, D_2, \cdots, D_p)\tag{8}\]
entwickeln, von denen sich zeigen lässt, dass sie convergieren, \emph{falls die Beträge von \(D_1\), \(D_2\), \ldots, \(D_p\) gewisse \(p\) endliche von \(0\) verschiedene Zahlen nicht übersteigen.} Ungeachtet der besonderen Werte, die für die \(C_i\) gegeben sein mögen, haben wir so, falls nur \(m\) als ganze positive endliche Zahl hinreichend gross gewählt wurde, in
\[\xi_k=c_k+\mathfrak{P}_k(D_1, D_2, \cdots, D_p)\tag{9}\]
hatsächlich\Sic{k280} ein \emph{Lösungssystem des besonderen Umkehrproblems} (5) gewonnen.

Nach Gewinnung dieses Resultates gelingt der Abschluss unserer Untersuchung vermöge einer auch sonst mehrfach gebrauchten Überlegung\Fn{Siehe z. B. \Name{Clebsch-Gordan}, l. c. pag. 137.}, \NFolio{II}{516}die auf der Construction einer algebraischen Function mit fest gegebenen Unstetigkeitspunkten und mit teilweise fixierten Nullpunkten beruht. Um für die hier gemeinte Function die in I \Go{de-f-I-540}{p. 540} abgeleitete Darstellung durch Integrale 2\textsuperscript{ter} Gattung zu benutzen, verstehen wir unter \(d_1\), \(d_2\), \ldots, \(d_{p(m+1)}\) irgend ein Punktsystem, welches mit dem \((m+1)\)-fach gezählten System der Punkte \(c_1\), \ldots, \(c_p\) äquivalent ist; und zwar mögen von den Punkten \(d\) keine zwei coincidieren. Die allgemeinste \(p(m+1)\)-wertige algebraische Function \(w\) der \(F_n\), welche an den Stellen \(d\) der Fläche je einfach unendlich wird, ist alsdann nach I l. c. in der Gestalt:
\[w=\alpha_0+\alpha_1Z_{d_1}+\alpha_2Z_{d_2}+\cdots+\alpha_{p(m+1)}Z_{d_{p(m+1)}}\tag{10}\]
darstellbar, und hier bestehen zufolge des Riemann-Roch'schen Satzes für die Coefficienten \(\alpha\) gerade \(p\) lineare Bedingungen, so dass noch \((mp+1)\) Coefficienten unbestimmt bleiben. Schreiben wir jetzt vor, dass \(mp\) Nullpunkte von \(w\) auf \(F_n\) particuläre Lagen haben sollen, so hat dies \(mp\) weitere lineare Bedingungen für die \(\alpha\) im Gefolge. Dabei ist es gleichgültig, ob diese Nullpunkte durchgehends getrennt liegen oder in irgend welchen Anzahlen coincidieren mögen; nur hat man leicht ersichtlicher Weise im letzteren Falle von den Reihenentwicklungen der \(Z\) neben den Absolutgliedern auch noch höhere Potenzen bei der Rechnung mit in Betracht zu ziehen.

Die vorzuschreibenden \(mp\) Nullpunkte identificieren wir nun mit dem \(m\)-fach genommenen System der in (9) berechneten Punkte \(\xi_k\). Es kann sein, dass die Verhältnisse der Coefficienten \(\alpha\) dadurch gerade eindeutig bestimmt sind; es kann aber auch sein, dass die \(mp\) linearen Bedingungen nicht von einander unabhängig sind, und in diesem Falle wähle man \(w\) unter den verschiedenen Möglichkeiten particulär aus. Die so gewonnene Function \(w\) wird dann aber noch weitere \(p\) Nullpunkte auf \(F_n\) besitzen, und diese Punkte nennen wir \(x_1\), \(x_2\), \ldots, \(x_p\). Alsdann haben wir nach dem \emph{Abel'schen Theorem} die \(p\) Gleichungen:
\[\sum_{k=1}^pm\int\limits_{c_k}^{\xi_k}dj_i+\sum_{k=1}^p\int\limits_{c_k}^{x_k}dj_i=0.\tag{11}\]
Denn in der That bilden zufolge der Existenz jener Function \(w\) die \(p(m+1)\) oberen Grenzen in (11) ein mit dem \((m+1)\)-fach gezählten System \(c_1\), \ldots, \(c_p\) äquivalentes Punktsystem. Hierbei haben wir in (11) sogleich von einer sehr speciellen Zuordnung der Punkte beider Systeme Gebrauch gemacht; aber man bemerke, dass eine Abänderung \NFolio{II}{517}dieser Zuordnung die \(p\) Integralsummen (11) nur um ein System simultaner Perioden modificiert, welches man durch geeignete Ausgestaltung etwa des Integrationsweges von \(c_1\) nach \(x_1\) wieder zum Wegfall bringen kann.

Letzten Endes trage man in (11) für die an erster Stelle stehende Summe ihren Wert aus (5) und (6) ein und findet:
\[\sum_{k=1}^p\int\limits_{c_k}^{x_k}dj_i=C_i,\quad i=1, 2, \cdots, p,\tag{12}\]
\emph{so dass thatsächlich im System der Punkte \(x_1\), \(x_2\), \ldots, \(x_p\) die gesuchte Lösung des Umkehrproblems \((1)\) für \(m=p\) gewonnen ist.} Damit ist also das in Rede stehende Problem in dem oben in Aussicht genommenen Umfange wirklich gelöst.

\ShortRule
Eine Frage, die sich für uns jetzt an die mannigfachen Gesichtspunkte des vorliegenden Kapitels unmittelbar anschliesst, ist die, wie sich dieselben im Gebiete der Theorie der Modulformen anwenden und ausgestalten mögen. Wir können indessen auf die hiermit gegebene Problemstellung, wie wir schon gelegentlich andeuteten, erst im übernächsten Kapitel eingehen, da wir vorab unsere allgemeinen functionentheoretischen Entwicklungen erst noch nach einer anderen Richtung auszubauen haben.

\clearpage
\UnitStart{2-6-2}{3}{VI, 2. Allgemeine Theorie der algebraischen Correspondenzen und des Correspondenzprincips}{4}
\NFolio{II}{518}\ChapNo{Zweites Kapitel.}\ChapTitle{Allgemeine Theorie der algebraischen Correspondenzen und des Correspondenzprincips.}
Um späterhin innerhalb der Modullehre die besonderen Correspondenzen der Transformationstheorie mit Erfolg behandeln zu können, gehen wir hier zunächst auf die allgemeine Theorie der algebraischen Correspondenzen näher ein, wie sich dieselbe zumal in neuerer Zeit herausgebildet hat.

Die Theorie der Correspondenzen untersucht das auf Grund analytischer Gesetze geregelte Entsprechen von Punkten auf algebraischen Curven, wie wir es in unseren schon früher (\Go{de-f-II-156}{p. 156}) besprochenen speciellen Beispielen von Modularcorrespondenzen zu betrachten hatten. Es verdankt die Theorie der Correspondenzen ihre Entstehung den Gedankenentwicklungen der Geometer; in der That ist es \Name{Chasles}\Fn{Siehe die Comptes rendus der Pariser Akademie vom 27. Juni 1864.} gewesen, welcher um 1864 zuerst besondere Untersuchungen über derartige Correspondenzen auf algebraischen Curven anstellte, und welcher für den in unserem Sinne sehr beschränkten Bereich seiner Betrachtung dasjenige Theorem formulierte, welches wir weiterhin als „Correspondenzprincip“ kennen lernen werden. Die Beschränkung der Chasles'schen Untersuchung aber bestand darin, dass das Geschlecht \(p\) der Grundcurve, auf welcher Correspondenzen betrachtet werden, gleich Null ist. Die Erweiterung des fraglichen Correspondenzprincips auf Curven eines höheren Geschlechtes wurde dann von Hrn. \Name{Cayley}\Fn{\emph{On the correspondence of two points on a curve}, Proceedings of the London mathematical society (1866); \emph{Second memoir on the curves, which satisfy given conditions}, Philosophical transactions (1868).} ohne Beweis gegeben und späterhin durch Hrn. \Name{Brill}\Fn{\emph{Über Entsprechen von Punktsystemen auf einer Curve}, Math. Ann. Bd. 6 (1873); \emph{Über die Correspondenzformel}, Math. Ann. Bd. 7 (1874). Hr. \Name{Brill} ist späterhin in zwei Arbeiten Math. Ann. Bd. 31 (1887) und Bd. 36 (1890) auf die Correspondenztheorie zurückgekommen. Vergl. auch die neuerdings erschienene Arbeit von \Name{Zeuthen} in Bd. 40 der Mathem. Annalen (1892), wo man mannigfache sonstige Citate findet.} zum Nachweis gebracht.

\NFolio{II}{519}Indessen war bei dem hiermit erreichten Entwicklungsstadium der Correspondenztheorie\Fn{Von welchem insonderheit die oft genannten Vorlesungen über Geometrie von \Name{Clebsch-Lindemann} ein vielseitiges Bild entwickeln.} eine specielle Classe von algebraischen Correspondenzen auf besonderen algebraischen Curven dem Verständnis noch unzugänglich geblieben, und hier war es erst den \Name{Riemann}'schen Methoden vorbehalten, die für das Gesamtgebiet der algebraischen Correspondenzen erschöpfende Aufklärung zu geben. Diesen entscheidenden Schritt in der Correspondenztheorie gethan zu haben, ist das Verdienst des Hrn. \Name{Hurwitz}\Fn{\emph{Über algebraische Correspondenzen und das verallgemeinerte Correspondenzprincip}, Berichte der Kgl. Sächs. Gesell. d. W. vom 11. Januar 1886, wieder abgedruckt in den Mathem. Ann. Bd. 28 p. 561 ff.}. Durch Verwertung der zur Grundcurve gehörenden \emph{Integrale erster Gattung}, welche in \Name{Hurwitz}' Hand bereits vorher bei den Modularcorrespondenzen zu überraschenden Erfolgen geführt hatten, gelang es ihm, für die allgemeine Correspondenztheorie immer gültige Grundlagen zu gewinnen. Insbesondere wurden dabei jene bis dahin unzugänglich gebliebenen Correspondenzen ihrem Wesen nach völlig aufgeklärt; wir werden dieselben weiterhin als \emph{singuläre} Correspondenzen kennen lernen.

Für uns kommt es ganz wesentlich nur auf die Hurwitz'sche Theorie an. Diese allein soll also weiterhin entwickelt werden; freilich werden wir uns dabei mehrfache Abweichungen von der ursprünglichen Hurwitz'schen Darstellung erlauben, die aber nur methodische sind. Vor allem mag sogleich hervorgehoben sein, dass wir an Stelle der von Hrn. Hurwitz verwendeten \(\vartheta\)-Function allenthalben die Primform gebrauchen werden, was nach den bezüglichen Bemerkungen im vorigen Kapitel unmittelbar gerechtfertigt erscheint. Ehe wir übrigens Hurwitz' allgemeinen Ansatz formulieren (in \Go{de-2-6-2-s2}{§ 2}) und dann weiter entwickeln, sollen in \Go{de-2-6-2-s1}{§ 1} einige vorbereitende und einleitende Betrachtungen gegeben werden.

\SecHead{\SecMark{2-6-2-s1}{§ 1. Von den Correspondenzen und dem Correspondenzprincip der Geometer}}{§ 1.}{Von den Correspondenzen und dem Correspondenzprincip der Geometer.}
Die Fragestellung der Geometrie, welche zum Ausgangspunkt der Correspondenztheorie wurde, können wir in der folgenden Art angeben: Auf einer ebenen Grundcurve \(C_n\) der \(n^{\text{ten}}\) Ordnung seien \(x_1\), \(x_2\), \(x_3\) und \(y_1\), \(y_2\), \(y_3\) die Coordinaten irgend zweier Punkte. Dieselben sollen an die Bedingung:
\NFolio{II}{520}\[g(x_1, x_2, x_3 | y_1, y_2, y_3)=0\tag{1}\]
gebunden sein, wo \(g(x | y)\) eine ganze rationale Function der \(x_i\) und \(y_i\) ist, die Homogeneität in jeder der beiden Variabelenreihen zeigt. Für stehenden Punkt \(x\) wird alsdann (1), in den laufenden Coordinaten \(y\) gedeutet, eine neue Curve darstellen, und die Schnittpunkte \(y\) dieser letzteren mit der Grundcurve \(C_n\) sind es, welche dem Punkte \(x\) correspondieren sollen. Die so begründete Correspondenz auf der \(C_n\) lässt sich sofort auch invertieren, eben dadurch, dass wir den Punkt \(y\) als stehend annehmen und die Schnittpunkte der in den \(x\) gedeuteten Curve (1) mit der Grundcurve aufsuchen.

Zur Erläuterung betrachten wir ein einfaches Beispiel aus der Theorie der Curven dritter Ordnung, das uns zugleich mit einer in der Theorie der Correspondenzen sehr früh bemerkten wichtigen Erscheinung vertraut machen soll: Durch \(f=0\) sei eine ebene Curve dritter Ordnung \(C_3\) des Geschlechtes \(p=1\) dargestellt. In einem beliebigen Punkte \(x_i\) derselben ziehen wir die Tangente, welche noch einen weiteren Punkt, nämlich \(y_i\), auf der \(C_3\) ausschneidet. Für die hiermit begründete Correspondenz lautet die Gleichung (1):
\[y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2}+y_3\frac{\partial f}{\partial x_3}=0.\tag{2}\]
Betrachtet man nun die linke Seite von (2) als Form auf der \(C_3\), so wird bei stehendem \(x\) diese Form offenbar drei Nullpunkte haben, \emph{von denen aber stets zwei mit dem gewählten Punkte \(x\) coincidieren.} Aber wir wollen doch, wie schon angedeutet, nur jenen dritten, von \(x_i\) verschiedenen, Schnittpunkt der Tangente (2) mit der \(C_3\) dem Punkte \(x_i\) correspondieren lassen.

Wir lernten an diesem Beispiel die bereits erwähnte, auch schon der älteren Correspondenztheorie sehr bekannte Erscheinung kennen. In diesem Sinne werden wir unter Rückgang zur Gleichung (1) jetzt gleich annehmen, \emph{dass bei stehendem \(x\) unter den einfachen Nullpunkten der in \(y\) gedeuteten Form \(g(x | y)\) stets eine gewisse Anzahl --- sagen wir \(w\) --- mit \(x\) coincidieren; nur die übrigen Nullpunkte, deren Zahl \(\alpha\) sei, setzen wir als dem \(x\) correspondierend.} Diese Zahl \(w\) aber, die, wie wir noch sehen werden, einen wesentlichen Charakter der gerade betrachteten Correspondenz angiebt, bezeichnen wir mit Hrn. \Name{Brill} als \emph{Wertigkeit} derselben. Indem wir gleich auch die inverse Correspondenz betrachten, bei welcher der Punkt \(y\) gegeben ist, wird offenbar \(g(x | y)\) als Form der Stelle \(x\) im Punkte \(y\) auch einen \(w\)-fachen Nullpunkt haben; \emph{aber wieder nur die übrig bleibenden \(\beta\) Nullpunkte seien diejenigen, welche wir der Stelle \(y\) correspondieren lassen.} So oft es nicht gerade erforderlich ist, die Inversion der Correspondenz zu betonen, mögen wir auch beide \NFolio{II}{521}eben betrachtete Correspondenzen in eins fassen und erhalten dann, was wir hinfort als \emph{eine \(\alpha\)-\(\beta\)-deutige algebraische Correspondenz der Wertigkeit \(w\)} auf \(F_n\) bezeichnen.

In keiner Weise ist ausgeschlossen, dass für \emph{specielle} Lagen \(x\) auch unter den \(\alpha\) correspondierenden Punkten \(y\) einer oder mehrere mit \(x\) coincidieren; es wird vielmehr für uns weiterhin geradezu das wesentlichste Problem sein, diese speciellen Stellen \(x\) anzugeben, was man durch vollständige Discussion der Gleichung \(g(x | x)=0\) wird thun wollen. Ohne diese Frage schon hier näher zu verfolgen, benennen wir durch \(\nu\) die Anzahl derjenigen Punkte \(x\), für welche in der bezeichneten Art wenigstens einer der correspondierenden Punkte \(y\) mit \(x\) coincidiert. Das bereits in der Einleitung erwähnte \emph{Correspondenzprincip} von Cayley und Brill sagt dann aus, \emph{dass die Anzahl \(\nu\) der Coincidenzen unserer \(\alpha\)-\(\beta\)-deutigen Correspondenz der Wertigkeit \(w\) gegeben sei durch:}
\[\nu=\alpha+\beta+2pw,\tag{3}\]
\emph{wo \(p\) das Geschlecht der \(F_n\) ist;} wir werden diese Formel weiter unten zu beweisen haben.

Den hiermit entwickelten Ansatz wollen wir nun allgemeiner einkleiden. An Stelle der Grundcurve \(C_n\) setzen wir vor allem eine Riemann'sche Fläche \(F_n\), wo dann zwecks Darstellung der auf der \(F_n\) zu betrachtenden Correspondenzen an Stelle der rationalen ternären Formentheorie \(x_1\), \(x_2\), \(x_3\) irgend eine andere treten darf, z. B. die im vorigen Kapitel begründete algebraische binäre Formentheorie \(z_1\), \(z_2\). Wir legen dann den allgemeinen Begriff einer \emph{ganzen algebraischen Form zweier Flächenpunkte} vor, die wir nach Analogie des früheren Brauches im Gegensatz zu den rationalen Verbindungen \(g\) durch \(G(x, y)\) bezeichnen. Es soll \(G(x, y)\) eine solche Grösse sein, die für stehenden Wert des einen Argumentes, in Abhängigkeit vom anderen gedeutet, eine ganze algebraische Form im früheren Sinne bildet, wofür man ein specielles Beispiel in der linken Seite der Gleichung (1) vor Augen hat. Es kann zwar in keiner Weise unsere Absicht sein, für die Darstellung solcher Formen \(G(x, y)\) schon jetzt die von dem vorigen Kapitel zu diesem Zwecke gelieferten Hülfsmittel wirklich in Anwendung zu bringen; das wird eine Aufgabe sein, die wir weiterhin auf verschiedene Weisen zu behandeln haben. Hier aber soll uns der Begriff der von zwei Punkten \(x\), \(y\) der \(F_n\) abhängenden Form nur erst dazu dienen, um vermittelst desselben die eben entwickelten Grundzüge der Correspondenztheorie einer ersten Verallgemeinerung zu unterziehen.

Vorab bemerke man noch, dass die Form \(G(x, y)\) sehr leicht zu einer \emph{Function} der \(F_n\) ausgestaltet werden kann, welche algebraisch \NFolio{II}{522}von zwei Punkten der Fläche abhängt. Seien nämlich \(\xi\) und \(\eta\) zwei particuläre Lagen von \(x\) und \(y\), so bilde man folgenden Quotienten:
\[F(x, y | \xi, \eta)=\frac{G(x, y)G(\xi, \eta)}{G(x, \eta)G(\xi, y)};\tag{4}\]
derselbe stellt, wie man sieht, eine Function der gewünschten Art dar; wir werden Quotienten von der Gestalt (4) in der Folge oft wiederholt zu betrachten haben. Um aber die Function (4) in derselben Weise für die Definition einer algebraischen Correspondenz auf \(F_n\) gebrauchen zu können, wie die Form \(G(x, y)\), muss man natürlich derartige particuläre Punktepaare \(\xi\), \(\eta\) meiden, für welche \(G(\xi, \eta)\) mit Null identisch ist. Wenn man will, kann man übrigens (4) auch als eine von \emph{vier} Punkten der \(F_n\) algebraisch abhängende Function auffassen, indem man auch \(\xi\) und \(\eta\) als beweglich ansieht; dabei wird dann die Identität bestehen:
\[F(\xi, \eta | x, y)=F(x, y | \xi, \eta).\tag{5}\]

Die Einführung der Correspondenz zwischen Punkten \(x\), \(y\) der Fläche \(F_n\) vermöge der Gleichung \(F(x, y | \xi, \eta)=0\) oder \(G(x, y)=0\) geschieht nun genau mit denselben Worten wie vorhin im Anschluss an die specielle Gleichung (1). Auch die Wertigkeit \(w\) unserer Correspondenz werden wir genau wie oben definieren, nämlich etwa als Anzahl der Nullpunkte \(x\) von \(F\) oder \(G\), welche sich bei stehendem \(y\) immer eben an dieser Stelle \(y\) vereint finden. Endlich kommt wieder das Problem der Bestimmung der Coincidenzenanzahl in Betracht, und wir werden zeigen können, dass für alle jetzt in Rede stehenden Correspondenzen das Princip (3) seine Gültigkeit bewahrt.

Nun aber müssen wir auf den auch jetzt noch sehr beschränkten Charakter unseres bisherigen Ansatzes hinweisen. Zunächst ist ja, wie wir eben die Function \(F(x, y)\) bildeten, nur erst angenommen, dass \(F\) bei stehendem \(y\) an der Stelle \(x=y\) endlich bleiben oder in gewisser Ordnung \emph{verschwinden} sollte. Wenn wir aber mit den Functionen \(F(x, y)\) arbeiten wollen, so hindert doch nichts, auch solche \(F(x, y)\) zu bilden, die etwa für stehendes \(y\) in \(x\) gedeutet, an der Stelle \(x=y\) immer in gewisser Ordnung \emph{unendlich} werden. Ist \(w\) die Ordnung dieses Unendlichwerdens, so wird man sofort gutheissen, wenn wir der durch Nullsetzen eines solchen \(F(x, y)\) zu definierenden Correspondenz die \emph{negative} Wertigkeit \(-w\) zuerteilen. Mit den \emph{ganzen} Formen \(G(x, y)\) der \(F_n\) beherrschen wir freilich, wie selbstverständlich, nur erst die null- und positiv-wertigen Correspondenzen; die Aufnahme der Functionen oder aber, wenn man so will, die Aufnahme der Formen von \emph{gebrochener} Ordnung ermöglicht indes den Fortschritt zu den negativwertigen \NFolio{II}{523}Correspondenzen, welch' letztere übrigens auch bereits von \Name{Cayley} und \Name{Brill} in zahlreichen Beispielen betrachtet wurden. Auch auf diese negativ-wertigen Correspondenzen bezieht sich dann das durch Formel (3) zum Ausdruck gebrachte Cayley-Brill'sche Correspondenzprincip.

Aber auch die so umgrenzten Wertigkeitscorrespondenzen bilden nur erst \emph{eine} Classe aller denkbaren algebraischen Correspondenzen; ihnen reiht sich nun die andere schon in der Einleitung erwähnte Classe der \emph{singulären} Correspondenzen an, denen gegenüber wir jene auch wohl kurz als die \emph{gewöhnlichen} Correspondenzen bezeichnen. Indem wir aber eine singuläre Correspondenz nicht mehr, wie eben, durch Nullsetzen einer algebraischen Function \(F(x, y)\) zweier Flächenpunkte darstellen bez. definieren können, werden wir uns bei ihrer Einführung von sehr viel allgemeineren und abstracteren Gesichtspunkten leiten lassen müssen. Letzteres ist um so mehr geboten, als die später zu betrachtenden Modularcorrespondenzen in der Mehrzahl der Fälle singuläre Correspondenzen sind, wobei überdies die seinerzeit zu gebende Einführung der Modularcorrespondenzen vermöge des \(\omega\) in eine transcendente Gestalt gekleidet ist. Wir werden demnach jetzt mit Hrn. \Name{Hurwitz} die Voraussetzungen unserer weiteren Besprechung gleich so formulieren, dass davon alle denkbaren algebraischen Correspondenzen, die gewöhnlichen und die singulären, gleichmässig umfasst sind. Dies wird dadurch ermöglicht, dass Hr. \Name{Hurwitz} unter vorläufiger Beiseitelassung irgend welcher Ausdrucksformen \(F(x, y)\) oder \(G(x, y)\) die principielle Frage nach der \emph{allgemeinsten} algebraischen Abhängigkeit aufwirft, die zwischen zwei Punkten \(x\), \(y\) einer Fläche \(F_n\) bestehen mag.~---

\SecHead{\SecMark{2-6-2-s2}{§ 2. Der allgemeine Ansatz. Die fundamentalen Relationen zwischen den Integralen j, sowie zwischen den Perioden τik}}{§ 2.}{Der allgemeine Ansatz. Die fundamentalen Relationen zwischen den Integralen \(j\), sowie zwischen den Perioden \(\tau_{ik}\).}
Von der Riemann'schen Fläche \(F_n\) über der \(z\)-Ebene nehmen wir des weiteren an, dass sie ein Geschlecht \(p>0\) aufweise. Den Fall \(p=0\) wird man übrigens zwischendurch leicht mit erledigen können; im Gebiete der Modularcorrespondenzen würden wir für \(p=0\) nur wieder auf die im vierten Abschnitt bereits behandelten Modulargleichungen zurückkommen. --- Einzelne Punkte auf der Fläche \(F_n\) sollen nach wie vor in dem bisher üblichen Sinne durch \(x\) und \(y\) bezeichnet werden. Wir formulieren dann folgende allgemeine Annahmen:

\emph{Zwischen zwei Stellen der \(F_n\), \(x\) und \(y\), soll eine analytische Abhängigkeit bestehen, derzufolge jedem Punkte \(x\) der \(F_n\) bestimmte \(\alpha\) Punkte} \NFolio{II}{524}\emph{\(y\), die wir \(y_1\), \(y_2\), \ldots, \(y_\alpha\) nennen, correspondieren; die \(\alpha\) Punkte \(y_r\)}\Fn{Wir brauchen im vorliegenden Kapitel \(r\) stets als Summationsbuchstaben im hier gemeinten Sinne \(r=1\), 2, \(\cdots\), \(\alpha\).} \emph{sollen im allgemeinen von \(x\) verschieden sein und sollen sich mit \(x\) sämtlich stetig auf der \(F_n\) bewegen}\Fn{Wir denken uns die \(F_n\) selbstverständlich als Riemann'sche Kugelfläche, damit die Stellen \(x=\infty\), \(y=\infty\) für den Wortlaut dieses Satzes keine Ausnahme nötig machen.}. Durch diese Festsetzungen ist das Auftreten wesentlich singulärer Punkte \(x\) für die analytischen Functionen \(y_r\) von \(x\) bereits ausgeschlossen. Indem wir also sagen, es sei auf der \(F_n\) durch die geschehenen Bestimmungen \emph{eine \(\alpha\)-deutige Correspondenz} definiert, werden wir dieselbe gleich auch als eine \emph{algebraische} zu bezeichnen haben.

Wir invertieren die vorgelegte Correspondenz, indem wir die einzelne Stelle der \(F_n\) als Punkt \(y\) fixieren und alle Punkte \(x\) suchen, denen im Sinne der ersten Correspondenz jener Punkt \(y\) entspricht. Die somit vollzogene Inversion der analytischen Gesetzmässigkeit \(y(x)\) kann für einen einzelnen Punkt \(y\) nur zu einer \emph{endlichen} Zahl \(\beta\) von Punkten \(x_1\), \(x_2\), \ldots, \(x_\beta\) führen; fänden sich nämlich unendlich viele Punkte \(x\), so müssten sich dieselben wenigstens an einer Stelle der \(F_n\) häufen und hier wäre, der Annahme zuwider, eine wesentlich singuläre Stelle für die \(y(x)\). Fanden wir aber einmal einem \(y\) insgesamt \(\beta\) Punkte \(x\) zugeordnet, so zeigt nun die analytische Fortsetzung der \(x(y)\), \emph{dass jedem \(y\) genau \(\beta\) und nur \(\beta\) Punkte \(x\) correspondieren.}

Indem wir so den Bereich unserer Untersuchung eingrenzen, sollen nun weitere Beschränkungen für die gewonnene \emph{\(\alpha\)-\(\beta\)-deutige Correspondenz} in keiner Weise eingeführt werden. Insbesondere bleibt ganz unentschieden, ob die Correspondenz im bekannten functionentheoretischen Sinne eine reducibele oder irreducibele ist, eine Unterscheidung, auf die wir nur erst späterhin bei Specialuntersuchungen wieder zurückkommen.

Unsere Hauptaufgaben aber sind, \emph{für die vorgelegte Correspondenz analytische Darstellungen zu erbringen, sowie für die Abzählung ihrer Coincidenzen Regeln zu entwickeln.} Bei der Lösung dieser Aufgaben werden wir nicht nur klaren Einblick in das Wesen der bereits im vorigen Paragraphen vorläufig getroffenen Fallunterscheidung in gewöhnliche und singuläre Correspondenzen gewinnen, sondern wir werden zumal auch die gesamten im vorigen Paragraphen nur erst historisch gemachten Angaben beweisen können.

Um diese Ziele zu erreichen, ziehen wir mit Hrn. \Name{Hurwitz} die Integrale erster Gattung der Fläche \(F_n\) heran, und zwar der Einfachheit \NFolio{II}{525}halber die zu einem ausgewählten kanonischen Querschnittsystem gehörenden Normalintegrale \(j_1\), \(j_2\), \ldots, \(j_p\). Bei der nächstfolgenden Untersuchung spielen die unteren Grenzen der Integrale eine völlig nebensächliche Rolle; mögen wir dieserhalb nur die oberen Grenzen explicite in die Bezeichnung aufnehmen, indem wir z. B. unter \(j_i(z)\) das Integral \(j_i\), geführt von einer beliebig zu wählenden Stelle der \(F_n\) auf irgend einem Wege bis zur Stelle \(z\), verstehen.

Indem wir zur vorgelegten Correspondenz zurückgehen, bilden wir uns die \(p\) Integralsummen:
\[j_i(y_1)+j_i(y_2)+\cdots+j_i(y_\alpha)\tag{1}\]
und wollen dieselben als Functionen der Stelle \(x\) interpretieren. Offenbar werden wir da \(p\) \emph{auf der ganzen Fläche endliche} Functionen der Stelle \(x\) haben. Um dieselben aber näher zu untersuchen, lassen wir \(x\) irgend einen geschlossenen Weg auf der \(F_n\) durchlaufen. Am Schlusse des Weges werden auch die \(\alpha\) Stellen \(y_r\) insgesamt ihre Anfangslage wieder angenommen haben, nur dass ihre Reihenfolge im allgemeinen eine andere geworden ist. Wenn man aber die dergestalt vollzogene Permutation der \(y_r\) in ihre Cyclen auflöst, so wird man leicht gewahr, dass beim geschlossenen Wege des \(x\) die einzelne Summe (1) in sich selbst vermehrt um eine Periode von \(j_i\) übergegangen ist. Die dieser letzteren Periode zu Grunde liegende Bahn, welche sich aus einzelnen, den Cyclen der fraglichen Permutation entsprechenden, Zügen zusammensetzt, ist offenbar von dem Index \(i\) der besonderen Summe (1) ganz unabhängig. Demgemäss haben wir als Resultat: \emph{Die \(p\) Integralsummen \((1)\), betrachtet als Functionen der Stelle \(x\), vermehren sich bei einem geschlossenen Wege des \(x\) um ein „System simultaner Perioden“ der \(j_1\), \ldots, \(j_p\).}

Die fraglichen \(p\) Integralsummen werden hiernach, in Abhängigkeit von \(x\), \(p\) Integrale erster Gattung der \(F_n\) vorstellen; denn wir haben mit überall endlichen Functionen zu thun, die bei Periodenwegen des Argumentes \(x\) additive Constante annehmen. Stellen wir die gewonnenen \(p\) Integrale durch \(j_1(x)\), \ldots, \(j_p(x)\) explicite dar, \emph{so ergeben sich damit die \(p\) für die vorgelegte Correspondenz charakteristischen Integralrelationen:}
\[\sum_{r=1}^{\alpha}j_i(y_r)=\sum_{k=1}^p\pi_{ik}j_k(x)+\pi_i.\tag{2}\]
Die \(\pi_{ik}\) sind hierbei \(p^2\) constante Grössen, welche als die massgebenden Bestandteile innerhalb der Relation (2) anzusehen sind. Demgegenüber sind die \(p\) Zahlen \(\pi_i\) ganz unwesentlich; sie hängen einzig \NFolio{II}{526}von den unteren Grenzen der \(j\) ab, welche wir uns übrigens für jedes einzelne in (2) enthaltene Integral particulär ausgewählt denken können.

Um nähere Angaben über die Constanten \(\pi_{ik}\) abzuleiten, gehen wir auf das kanonische Querschnittsystem der \(F_n\) zurück und lassen \(x\) erstlich den Schnitt \(b_l\) in geeigneter Richtung\Fn{Es ist stets diejenige Richtung zu nehmen, welche vom linken zum rechten Ufer des conjugierten Schnittes führt.} durchlaufen. Das Integral \(j_l(x)\) wächst dabei um den Betrag 1 (cf. I \Go{de-f-I-530}{p. 530}), während die \(p-1\) anderen Integrale \(j_k(x)\) unverändert bleiben. Die linken Seiten der \(p\) Gleichungen (2) erhalten (wie wir im vorletzten Absatze bewiesen) \(p\) simultane Perioden als Zuwüchse, und die letzteren haben die Gestalt:
\[h_{il}+\sum_{m=1}^pg_{ml}\tau_{im},\tag{3}\]
wo die \(h\) und \(g\) ganze Zahlen sind, von denen die letzteren, \(g\), von \(i\) unabhängig sind. Indem wir die Änderung der rechten Seite von (2) mit derjenigen der linken Seite identisch setzen, \emph{entspringen für die \(p^2\) Coefficienten \(\pi_{il}\) der Relationen \((2)\) die Darstellungen:}
\[\pi_{il}=h_{il}+\sum_{m=1}^pg_{ml}\tau_{im},\quad(i, l=1, 2, \cdots, p),\tag{4}\]
\emph{in denen die \(g\), \(h\), um es zu wiederholen, gewisse \(2p^2\) \Sp{ganze} Zahlen sind.}

Ein zweites System von \(p^2\) ähnlich gebauten Relationen verschaffen wir uns dadurch, dass wir in (2) den Punkt \(x\) nunmehr die Periodenbahn \(a_l\) des kanonischen Schnittsystems im bestimmten Sinne durchlaufen lassen. Rechter Hand tritt bei der \(i^{\text{ten}}\) Relation (2) der Betrag \(\sum\limits_{k=1}^p\pi_{ik}\tau_{kl}\) hinzu, während in den linken Seiten dieser Relationen wieder ein System simultaner Perioden additiv hinzukommt. \emph{Sind also \(H_{il}\) und \(G_{kl}\) gewisse \(2p^2\) neue ganze Zahlen, so haben wir den Gleichungen \((4)\) die weiteren \(p^2\) Relationen anzureihen:}
\[\sum_{k=1}^p\pi_{ik}\tau_{kl}=H_{il}+\sum_{k=1}^pG_{kl}\tau_{ik},\quad(i, l=1, 2, \cdots, p).\tag{5}\]

Endlich bietet sich die Möglichkeit, die Grössen \(\pi_{ik}\) aus den Relationen (4) und (5) dadurch gänzlich zu eliminieren, dass man die aus (4) entspringenden Werte von \(\pi_{ik}\) in (5) einträgt. \emph{Diese Rechnung führt auf die \(p^2\) Gleichungen:}
\NFolio{II}{527}\[\begin{gathered}\sum_{k=1}^ph_{ik}\tau_{kl}+\sum_{k=1}^p\sum_{m=1}^pg_{mk}\tau_{im}\tau_{kl}=H_{il}+\sum_{k=1}^pG_{kl}\tau_{ik}, \\ (i, l=1, 2, \cdots, p);\end{gathered}\tag{6}\]
\emph{dieselben stellen \(p^2\), unserer Correspondenz eigentümliche, ganzzahlige Identitäten zweiten Grades zwischen den Perioden \(\tau\) der von uns ausgewählten Normalintegrale erster Gattung \(j\) vor.}

Die Gleichungssysteme (2), (4) und (6) bilden das wesentliche Fundament der weiteren Untersuchung. Dabei muss man freilich nicht annehmen, dass allein durch die letzten Gleichungssysteme (4) bis (6), in denen die \(y_\alpha\) nicht mehr vorkommen, die vorgelegte Correspondenz bereits eindeutig definiert sei. Wir werden vielmehr späterhin sehen, dass zu dem gleichen Coefficientensystem \(\pi_{ik}\) immer unendlich viele verschiedene Correspondenzen gehören.

\SecHead{\SecMark{2-6-2-s3}{§ 3. Von der Gesamtheit der algebraischen Gebilde des Geschlechtes p}}{§ 3.}{Von der Gesamtheit der algebraischen Gebilde des Geschlechtes \(p\).}
Um die Verwendung der Gleichungssysteme des vorigen Paragraphen für eine allgemeine Theorie der algebraischen Correspondenzen durchzuführen, müssen wir vorher einen neuen Excurs einschieben, der zum Ziele hat, die Gesamtmannigfaltigkeit aller algebraischen Gebilde eines einzelnen Geschlechtes \(p\) zu überblicken und insbesondere die Rolle aufzuweisen, welche für \(p>0\) die \(\frac{p(p+1)}{2}\) Grössen \(\tau_{ik}\) hierbei spielen.

Für \(p=0\) und \(p=1\) kommen wir auf sehr bekannte Verhältnisse zurück. Je zwei Flächen des Geschlechtes \(p=0\) sind rational in einander transformierbar; aber bei \(p=1\) ist zu diesem Zwecke notwendig und hinreichend, dass beiden Flächen der gleiche Wert der absoluten Invariante \(J\) zukommt. \emph{Während wir also überhaupt nur ein einziges Gebilde \(p=0\) haben, existieren gerade \(\infty^1\) Gebilde \(p=1\),} allen unterschiedenen Werten des \emph{einen} Parameters \(J\) entsprechend. Man drückt dies nach Riemann in der Regel dahin aus, \emph{dass die Gebilde \(p=1\) \Sp{einen} „Modul“ haben.}

Es ist uns nun sehr geläufig, dass man als Modul der Gebilde \(p=1\) nicht nur die \emph{rationale} Invariante \(J\) gebrauchen kann. In der That können wir an Stelle von \(J\) auch eine \emph{irrationale} Invariante setzen, wie z. B. \(\lambda\) oder \(\mu\) im ersten Kapitel des ersten Abschnittes; aber namentlich sei hier noch besonders betont, dass wir endlich auch eine \emph{transcendente} Invariante, nämlich den Periodenquotienten \(\omega\) gebrauchen können. Da kommen dann betreffs der für das einzelne Gebilde \NFolio{II}{528}charakteristischen Werte des \(\omega\) die uns seit lange bekannten Verhältnisse der Modulteilung zur Geltung, insofern alle äquivalenten \(\omega\) nun das gleiche Gebilde geben. Man beachte übrigens sogleich, dass \(\omega\) nur eine andere Bezeichnung für die eine bei \(p=1\) eintretende Periode \(\tau_{11}\) ist.

Merken wir uns aber vor allem noch, \emph{dass die Gesamtheit der Gebilde \(p=1\) eine durchaus continuierliche Mannigfaltigkeit bildet, die wir ein-dimensional nennen wollen,} insofern die einzelne Stelle dieser Mannigfaltigkeit durch den Wert der einen Variabelen \(J\) bez. \(\omega\) fixiert werden kann.

Der Fall des Geschlechtes \(p=1\) wird als Prototyp dienen müssen für die Gebilde eines beliebigen Geschlechtes \(p>1\). Den Übergang zwischen den verschiedenen Gebilden \(p\) vermittelt man hier wohl am zweckmässigsten dadurch, dass man bei einer ersten Fläche \(F_n\) des Geschlechtes \(p\) stetige Lagenänderungen der Verzweigungspunkte vornimmt. Die hierbei eintretende Überlegung, der wir nicht ins einzelne nachgehen können, sehe man in der in I häufig genannten Schrift \Name{Kleins}, \emph{Über Riemann's Theorie der algebraischen Functionen und ihrer Integrale}, (\Go{de-f-II-64}{p. 64} ff.) nach. Es wird dortselbst unter Benutzung der bezeichneten Massnahme der bereits von Riemann aufgestellte Satz entwickelt, \emph{dass alle algebraischen Gebilde eines bestimmten Geschlechtes \(p>1\) eine einzige zusammenhängende Mannigfaltigkeit von \((3p-3)\) Dimensionen bilden.} Der hiermit formulierte Satz gehört zu den wichtigsten Fundamenten der ganzen Theorie der algebraischen Functionen. Übrigens ist die Thatsache, dass auch bei einem Geschlechte \(p>1\) alle zugehörigen Gebilde nur eine \emph{einzige zusammenhängende} Mannigfaltigkeit bilden, von Riemann selbst nie ausdrücklich betont. Dieser Umstand wurde vielmehr erst von \Name{Klein} a. a. O. auf Grund vorangehender geometrischer Entwicklungen von \Name{Lüroth}\Fn{\emph{Note über Verzweigungsschnitte und Querschnitte in einer Riemann'schen Fläche}, Mathem. Ann. Bd. 3\Sic{k281} (1871).} und \Name{Clebsch}\Fn{\emph{Zur Theorie der Riemann'schen Flächen}, Mathem. Ann. Bd. 6 (1873).} hervorgehoben.

Zufolge der Dimensionenzahl \((3p-3)\) der Gesamtmannigfaltigkeit algebraischer Gebilde des Geschlechtes \(p\) postulierte \Name{Riemann} (in Artikel 12 seiner \emph{Theorie der „Abel'schen Functionen“}) die Existenz gewisser \((3p-3)\) unabhängiger Parameter, vermöge deren man das einzelne Gebilde \(p\) zu definieren vermag. Die so gemeinten \((3p-3)\) Grössen, die \emph{„Moduln“} einer Riemann'schen Fläche, werden dann bei beliebiger eindeutiger Transformation derselben, ähnlich wie das \NFolio{II}{529}\(J\) oder das \(\omega\) des elliptischen Falles, den Charakter der Invarianz darbieten.

Eine directe Definition der \((3p-3)\) Moduln kann man dadurch geben, dass man in ihnen \emph{die absoluten Invarianten der Normalcurve der Formen \(\varphi\)} erblickt, den Begriff der Invarianten dabei im bekannten Sinne der linearen Invariantentheorie gefasst. Für niedere Geschlechter \(p=2\), 3 kann man den hiermit gegebenen Ansatz noch leicht durchbilden; man kann dabei neben rationalen Invarianten, wie bei \(p=1\), natürlich auch irrationale gebrauchen\Fn{Über \(p=3\) insbesondere vergl. man neben der \Go{de-f-II-510}{p. 510} genannten Monographie von \Name{Weber} auch noch den zweiten Abschnitt in der gleichfalls häufig genannten Abhandlung von \Name{Klein} \emph{„Zur Theorie der Abel'schen Functionen“} Math. Ann. Bd. 36. Wegen sonstiger algebraischer Definitionsweisen der Moduln vergl. man \Name{Brill-Noether} in Bd. 7 der Mathem. Ann. p. 300--307 (1873); eine neue transcendente Definition der Moduln giebt \Name{Klein} in der Theorie der automorphen Functionen; vergl. Math. Ann., Bd. 19 p. 566 u. f. und Bd. 21 p. 216 u. f. (1882).}. Und nun ist es für uns ganz besonders wichtig, \emph{dass wir, dem \(\omega\) des Falles \(p=1\) entsprechend, auch die Perioden \(\tau_{ik}\) der Integrale erster Gattung als transcendente Invarianten zu Moduln der Gebilde des Geschlechtes \(p\) heranziehen können;} dieser Ansatz kann dann gleich ganz allgemein für beliebiges \(p\) verwendet werden\Fn{Doch bemerke man, dass speciell die \emph{hyperelliptischen} Gebilde eines beliebigen Geschlechtes \(p\) auch von \emph{algebraischer} Seite besonders leicht zugänglich sind. Das einzelne unter ihnen wird man auf eine zweiblättrige Fläche mit \((2p+2)\) Verzweigungspunkten beziehen, und die Moduln sind dann die absoluten Invarianten jener binären Form \((2p+2)^{\text{ten}}\) Grades, durch deren Nullsetzen die Verzweigungspunkte gegeben sind. Indem man durch lineare Transformation \emph{drei} Verzweigungspunkte stets an vorgeschriebene Lage bringen kann, bleiben die \((2p-1)\) übrigen willkürlich beweglich; es giebt also noch \(2p-1\) „Moduln“. Man kann auch sagen, die \((3p-3)\) Moduln der hyperelliptischen Gebilde seien bis auf \((2p-1)\) unter ihnen specificiert, oder endlich, die hyperelliptischen Gebilde des Geschlechtes \(p\) bilden innerhalb der \((3p-3)\)-fach ausgedehnten Gesamtmannigfaltigkeit der Gebilde vom Geschlechte \(p\) ein Continuum von \((2p-1)\) Dimensionen.}.

Es findet der fragliche Ansatz aber seine unmittelbarste Verwendung in der Massnahme, dass man insbesondere die algebraischen Grössen des einzelnen Gebildes vermöge einer zugehörigen \(\vartheta\)-Function darstellt; in den Reihenentwicklungen der \(\vartheta\), vermöge deren man diese Functionen in der Regel einführt, sind nämlich die \(\tau_{ik}\) gerade allein die ausschlaggebenden Bestandteile.

Im näheren Verfolg der letzten Überlegung treffen wir nun auf ein sehr merkwürdiges Sachverhältnis. Die Anzahl unterschiedener \NFolio{II}{530}\(\tau_{ik}\) ist nach I \Go{de-f-I-530}{p. 530} durch \(\frac{p(p+1)}{2}\) gegeben; hierbei müssen, damit die \(\vartheta\)-Reihen convergieren, die imaginären Bestandteile der \(\tau_{ik}\), welche wir \(i\sigma_{ik}\) nennen, der Bedingung genügen, dass
\[\Psi(\sigma_{ik})=\sigma_{11}x_1^2+\sigma_{22}x_2^2+\cdots+2\sigma_{12}x_1x_2+\cdots+2\sigma_{p-1, p}x_{p-1}x_p\tag{1}\]
eine \emph{definite}, und zwar \emph{positive} quadratische Form abgiebt (was im Falle \(p=1\) einfach auf die Forderung eines der \emph{positiven} Halbebene angehörenden \(\omega\) hinausläuft). Aber die Einschränkung \(\Psi>0\) lässt dem System der \(\tau_{ik}\) noch seine \(\frac{p(p+1)}{2}\)-fache Beweglichkeit und diese Zahl stimmt doch nur für \(p=2\) und \(p=3\) mit der Anzahl \((3p-3)\) der Moduln der Gebilde \(p\). \emph{Wir postulieren somit bei \(p>3\) für die \(\tau_{ik}\) neben der Forderung \(\Psi>0\) noch weitere \(\frac{(p-2)(p-3)}{2}\) unabhängige Bedingungen:}
\[\Phi_1(\tau_{ik})=0, \cdots, \Phi_{\frac{(p-2)(p-3)}{2}}(\tau_{ik})=0,\tag{2}\]
\emph{welche erfüllt sein müssen, damit die \(\tau_{ik}\) vermöge ihrer dann noch bleibenden \((3p-3)\)-fachen Variabilität als Moduln für das Geschlecht \(p\) fungieren können.}

Was diese Bedingungen (2) angeht, so hat man nur erst den niedersten Fall \(p=4\) erledigen können, wo \emph{eine} Relation zwischen den zehn \(\tau_{ik}\) in Betracht kommt. Es ist in der That Hrn. \Name{Schottky}\Fn{Siehe die Abhandlung \emph{„Zur Theorie der Abel'schen Functionen von vier Variabelen“}, Crelle's Journal Bd. 102 (1888).} gelungen, eine erste Gestalt für diese Relation wirklich anzugeben; und zwar handelt es sich dabei um eine Gleichung zwischen den Nullwerten der geraden \(\vartheta\)-Functionen, die für die \(\tau_{ik}\) einer Fläche \(p=4\) stets erfüllt ist. Im übrigen aber ist die Frage nach der Eigenart der Relationen (2) zur Zeit noch durchaus eine offene.

\SecHead{\SecMark{2-6-2-s4}{§ 4. Von den singulären Riemann'schen Flächen. Einteilung der Correspondenzen in singuläre und gewöhnliche}}{§ 4.}{Von den singulären Riemann'schen Flächen. Einteilung der Correspondenzen in singuläre und gewöhnliche.}
Wir mussten die allgemeine Besprechung des vorigen Paragraphen einschalten, um die Bedeutung der Perioden \(\tau_{ik}\) für die algebraischen Gebilde des Geschlechtes \(p\) in ihrem vollen Umfange zu ermessen; denn die Grössen \(\tau_{ik}\) sind nach den Formeln von \Go{de-2-6-2-s2}{§ 2} für die Correspondenztheorie insbesondere von grundlegender Bedeutung. Um dies einzusehen, gehen wir wieder einen inductiven Weg und specialisieren \NFolio{II}{531}die \(p^2\) Gleichungen (6) \Go{de-2-6-2-s2}{§ 2} für den niedersten Fall \(p=1\). Wir erhalten da, indem wir \(\tau_{11}=\omega\) setzen, die \emph{eine} Gleichung:
\[g\omega^2+(h-G)\omega-H=0\tag{1}\]
und sind mit ihr zu genau demselben Ansatze zurückgeführt, den wir im vierten Abschnitt (Kap. 5) der Einführung jener \emph{singulären Moduln} \(\omega\) zu Grunde legen konnten, für welche complexe Multiplication stattfindet.

So haben wir auch hier wieder die damalige grundlegende Fallunterscheidung:

\emph{Erstlich kann die Gleichung \((1)\) identisch erfüllt sein, und dies tritt stets und nur dann ein, wenn die vier ganzen Zahlen \(g\), \(h\), \(G\), \(H\) die drei Bedingungen:}
\[g=0, H=0,\quad h=G\tag{2}\]
\emph{erfüllen.} Für den Modul \(\omega\) oder \(J\) des Gebildes \(p=1\) liegt dann keinerlei besondere Beschränkung vor.

Wenn aber \emph{zweitens} die ganzen Zahlen \(g\), \(h\), \(\cdots\) der Bedingung (2) nicht genügen, so müssen sie, wenn anders wir in (2\Sic{k282}) einen für uns brauchbaren Ansatz haben sollen, in \((g, h-G, -H)\) eine quadratische Form negativer Determinante bilden. Das Gebilde \(p=1\), welches wir nun als ein \emph{singuläres} zu bezeichnen haben, ist durch die Formclasse \((g, h-G, -H)\) eindeutig bestimmt, und umgekehrt gehört zu jeder Formclasse negativer Determinante \emph{ein} bestimmtes singuläres Gebilde des Geschlechtes \(p=1\). Aus den früheren Sätzen aber ergiebt sich unmittelbar: \emph{Innerhalb der continuierlichen Gesamtmannigfaltigkeit aller Gebilde \(p=1\) liefern die singulären Gebilde dieses Geschlechtes eine \Sp{überall} dichte, aber durchaus \Sp{discrete} Mannigfaltigkeit.}

Für \(p>1\) treffen wir nun analoge, aber weit compliciertere Verhältnisse an.

Als einfachsten Fall haben wir wieder den voranzustellen, \emph{dass die \(p^2\) Relationen \((6)\) § \(2\) unabhängig von den Werten der \(\tau_{ik}\) erfüllt sind.} Es ist eine leichte Betrachtung, welche zu dem Resultate führt, \emph{dass dieser Fall stets und nur dann eintritt, wenn die \(2p\) ganzen Zahlen \(h_{ii}\), \(G_{ii}\) einander gleich sind:}
\[h_{11}=h_{22}=\cdots=h_{pp}=G_{11}=G_{22}=\cdots=G_{pp},\tag{3}\]
\emph{während alle \(p(p-2)\)\Sic{k283} übrigen ganzen Zahlen \(g\), \(h\), \(\cdots\) verschwinden.} Das Gebilde ist hier wieder in keiner Weise specificiert, d. i. die \(\tau_{ik}\) haben nur erst den immer bestehenden Bedingungen:
\[\Psi>0,\quad\Phi_1=0, \cdots,\quad\Phi_{\frac{(p-2)(p-3)}{2}}=0\tag{4}\]
zu genügen.

\NFolio{II}{532}Aber indem wir jetzt auch bei allgemeinem \(p\) jede Fläche \(F_n\) und damit jedes Gebilde \(p\) als ein \emph{singuläres} bezeichnen, dessen Moduln \(\tau_{ik}\) eine \emph{nicht} identisch verschwindende ganzzahlige quadratische Relation (6) \Go{de-2-6-2-s2}{§ 2} oder mehrere solche befriedigen, haben wir offenbar für diese singulären Gebilde des Geschlechtes \(p\) eine grössere Reihe möglicher Fälle zu unterscheiden.

Es kann sein, dass die Relationen (6) \Go{de-2-6-2-s2}{§ 2} im Verein mit den eben angegebenen Relationen (4) eine Reihe sich nicht widersprechender Bedingungen vorstellen, denen man nur durch eine \emph{endliche} Zahl unterschiedener Systeme von Werten \(\tau_{ik}\) genügen kann. Die so gemeinten Zahlsysteme \(\tau_{ik}\) werden alsdann, insofern sie Lösungen des \emph{ganzzahligen} Gleichungsystems (6) \Go{de-2-6-2-s2}{§ 2} sind, einen leicht zu umgrenzenden arithmetischen Charakter haben, während wir freilich bei \(p\geqq 4\) infolge der Gleichungen (4) den numerischen Charakter dieser speciellen Systeme \(\tau_{ik}\) nicht erschöpfend anzugeben vermögen, da sich eben die Gleichungen (4) in diesem Betracht zur Zeit jeder Vermutung entziehen.

Aber das ist wieder nur ein Grenzfall, der dem unter (3) gemeinten Falle genau gegenüberliegt. Dazwischen liegt (wenn \(p>1\) ist) eine Reihe neuer Möglichkeiten: In der That mag ja ein einzelnes vorgelegtes Gleichungssystem (6) \Go{de-2-6-2-s2}{§ 2} im Verein mit (4) die Beweglichkeit der \(\tau_{ik}\) auf eine \((3p-3-\varrho)\)-fache einschränken, wo jetzt \(\varrho\) irgend eine ganze Zahl aus der Reihe 1, 2, \(\cdots\), \(3p-2\)\Sic{k284} ist. Die Gleichungen (6) \Go{de-2-6-2-s2}{§ 2} repräsentieren in diesem Falle \(\varrho\) unabhängige Bedingungen, so dass sich die \(\tau_{ik}\) in \(\frac{p(p+1)}{2}-\varrho\) zunächst willkürlich bleibenden Grössen mit Hülfe von Coefficienten darstellen, die einem numerisch wohlbestimmten Gebiete angehören. Mit den Bedingungen (4) aber treten dann wieder weitere Einschränkungen für die \(\tau_{ik}\) hinzu, deren genauer Charakter uns nicht weiter bekannt ist.

Die durch ein einzelnes System nicht durchgängig identisch verschwindender Gleichungen (6) \Go{de-2-6-2-s2}{§ 2} definierten singulären Gebilde werden bei dieser Sachlage, allgemein zu reden, eine Mannigfaltigkeit bilden, die aus einem oder aus mehreren Continuen besteht; nur im äussersten Falle (\(\varrho=3p-3\)) schrumpfen diese Continua auf einzelne Gebilde zusammen. Wir müssen dieserhalb von einer ganzen \emph{Classe singulärer Gebilde des Geschlechtes \(p\)} sprechen, in welche alle aus der Gesamtmannigfaltigkeit \(p\) durch ein einzelnes Gleichungssystem (6) \Go{de-2-6-2-s2}{§ 2} ausgeschiedenen Gebilde zusammengefasst sind. Im Gegensatz zu den übersichtlichen Verhältnissen des Falles \(p=1\) muss man sich dabei vorstellen, \emph{dass sich die verschiedenen Classen singulärer Gebilde in der Gesamtmannigfaltigkeit der Gebilde \(p\) aufs vielfältigste durchdringen.} \NFolio{II}{533}Wir werden späterhin geradezu die Frage aufzuwerfen haben, wieviel verschiedene Classen singulärer Gebilde sich in einem particulär gewählten Gebilde überkreuzen mögen.

Die Theorie der singulären Riemann'schen Flächen steht in enger Beziehung zu älteren Untersuchungen \Name{Kroneckers}\Fn{In den Berliner Monatberichten\Sic{k285} vom 15. October 1866, abgedruckt in Crelle's Journal Bd. 68.} über Transformation der \(\vartheta\)-Reihen, ein Gegenstand, der späterhin ausführlicher von den Herren H. \Name{Weber}\Fn{\emph{Über die Transformationstheorie der \(\vartheta\)-Functionen, insbesondere derer von drei Veränderlichen}, Annali di Matematica, 2\textsuperscript{te} Reihe Bd. 9 (1878).} und \Name{Frobenius}\Fn{\emph{Über die principalen Transformationen der \(\vartheta\)-Functionen mehrerer Variabelen}, Crelle's Journ. Bd. 95 (1883).} durchgeführt worden ist. Der Ausgangspunkt dieser Untersuchungen ist, wie bereits eben angedeutet wurde, die Transformation beliebiger Ordnungen einer einzelnen \(\vartheta\)-Reihe von \(p\) Variabelen, und man fragt, um es durch eine uns geläufige Benennung auszudrücken, nach den Fixpunkten der dabei auftretenden linearen Substitutionen der Perioden. Das ist also genau die Verallgemeinerung jener Fragestellung, wie wir für \(p=1\) oben \Go{de-f-II-176}{pag. 176} (in den ersten Zeilen) formulierten. Die Fortbildung dieser zunächst rein analytischen Ansätze muss, sofern man auch noch die Relationen (4) in die Untersuchung einführt, auf singuläre algebraische Gebilde unserer Art hinführen. Inzwischen ist eine weitergehende functionentheoretische Durchforschung unseres Gegenstandes nur erst für \(p=2\) in Angriff genommen, und zwar durch Hrn. \Name{Wiltheiss}\Fn{\emph{Bestimmung Abel'scher Functionen mit zwei Argumenten, bei denen complexe Multiplicationen stattfinden}, Habilitationsschrift (Halle 1881), abgedruckt in Bd. 26\Sic{k286} der Mathem. Annalen.}; aber man kann nicht zweifeln, dass auch in den weiter folgenden niederen Fällen \(p=3\), 4, \(\cdots\) in dieser Richtung noch interessante Resultate zu finden sind, die dann zumal auch geometrische Bedeutung für die zugehörigen Normalcurven gewinnen.

Die Anwendung der entwickelten Principien auf die Correspondenztheorie ist jetzt leicht gegeben. In \Go{de-2-6-2-s2}{§ 2} ordneten wir jeder Correspondenz auf einer Fläche \(F_n\) des Geschlechtes \(p\) ein System von \(4p^2\) ganzen Zahlen \(g_{ik}\), \(h_{ik}\), \(G_{ik}\), \(H_{ik}\) eindeutig zu. Es kann erstlich sein, dass diese ganzen Zahlen gerade den unter (3) gemeinten Bedingungen genügen, welche identisches Bestehen aller Gleichungen (6) \Go{de-2-6-2-s2}{§ 2} nach sich ziehen. Den gemeinsamen Wert der \(2p\) möglicherweise noch von Null verschiedenen Zahlen \(h_{ii}\), \(G_{ii}\) nennen wir \(-w\). Diese ganze Zahl \(w\), deren besonderer Wert irgend welcher sein mag, heisse alsdann \NFolio{II}{534}\emph{Wertigkeit} der vorgelegten Correspondenz; letztere selbst aber soll, indem wir die Benennungen des \Go{de-2-6-2-s1}{§ 1} nun im vollen Umfange wieder aufnehmen, als eine \emph{gewöhnliche} oder auch als eine \emph{Wertigkeitscorrespondenz} bezeichnet werden. \emph{Die grundlegenden Gleichungen \((2)\), \((4)\), \((5)\) § \(2\) einer solchergestalt definierten Wertigkeitscorrespondenz haben für die Moduln der zu Grunde liegenden Fläche \(F_n\) keinerlei Beschränkung im Gefolge.} Es wird uns aber gleich im folgenden Paragraphen obliegen, zu zeigen, dass die hiermit aufs neue gegebene Definition der gewöhnlichen oder Wertigkeitscorrespondenzen genau mit dem bereits in \Go{de-2-6-2-s1}{§ 1} eingeführten Sprachgebrauch in Übereinstimmung ist.

Genügen jetzt zweitens die \(4p^2\) ganzen Zahlen \(g\), \(h\), \(G\), \(H\) den eben gemeinten Bedingungen nicht, so haben wir ein System nicht durchgängig identisch erfüllter Gleichungen (6) \Go{de-2-6-2-s2}{§ 2}. Alle Correspondenzen, welche auf eben dieses Gleichungssystem führen, mögen wir dann (und zwar wieder in Übereinstimmung mit dem Sprachgebrauch des ersten Paragraphen) in \emph{eine Classe singulärer Correspondenzen} vereinigen. \emph{Die Correspondenzen der einzelnen solchen Classe werden dann nur auf jenen singulären Flächen vorkommen können, welche eben der zugehörigen Classe singulärer algebraischer Gebilde \(p\) angehören.}

Es wird Gegenstand einer weiterhin anzustellenden Untersuchung sein müssen, inwieweit innerhalb der hiermit gegebenen Grenzen die verschiedenartigen Correspondenzen auch wirklich vorkommen. Geben wir nur vorläufig an, \emph{dass auf einer singulären Fläche neben gewöhnlichen Correspondenzen in der That stets auch singuläre Correspondenzen der gerade in Betracht kommenden Classen sich finden.}

Durch Vorstehendes ist nun gezeigt, worin im Grunde der Fortschritt der Hurwitz'schen Correspondenztheorie gegenüber den früheren Betrachtungen der Geometer besteht. Eben erst dadurch, dass neben den Eigenschaften, die \emph{allen} Gebilden des Geschlechtes \(p\) gemeinsam sind, vermöge der schärferen Begriffsbestimmungen der \emph{Arithmetik} die \emph{singulären} Gebilde volle Würdigung und Aufklärung fanden, konnte die Correspondenztheorie ihren principiellen Abschluss gewinnen.

\SecHead{\SecMark{2-6-2-s5}{§ 5. Darstellung der Wertigkeitscorrespondenzen durch die Primform. Ableitung der Cayley-Brill'schen Correspondenzformel}}{§ 5.}{Darstellung der Wertigkeitscorrespondenzen durch die Primform. Ableitung der Cayley-Brill'schen Correspondenzformel.}
Als erstes Ergebnis der Hurwitz'schen Betrachtungen entwickeln wir eine besonders einfache Theorie der \emph{Wertigkeitscorrespondenzen}, die wir der allgemeinen Theorie vorweg nehmen wollen, um solchergestalt alle in \Go{de-2-6-2-s1}{§ 1} betreffs der gewöhnlichen Correspondenzen aufgestellten Behauptungen einzulösen. Sei also auf der zu Grunde liegenden Fläche \NFolio{II}{535}\(F_n\) irgend ein analytisches Gesetz von der in \Go{de-2-6-2-s2}{§ 2} angegebenen Art vorgelegt, nach welchem jedem Punkte \(x\) der \(F_n\) \(\alpha\) mit \(x\) stetig sich ändernde Punkte \(y_1\), \ldots, \(y_\alpha\) eindeutig zugeordnet sind, und mögen die Integralrelationen (2) \Go{de-2-6-2-s2}{§ 2} dieser \(\alpha\)-deutigen Correspondenz solche Coefficienten \(\pi_{ik}\) besitzen, dass die Gleichungen (6) \Go{de-2-6-2-s2}{§ 2} sämtlich unabhängig von den Werten der \(\tau_{ik}\) erfüllt sind. Nach den voraufgehenden Entwicklungen ist alsdann \(G_{ii}=h_{ii}=-w\), während alle übrigen \(g\), \(h\), \(G\), \(H\) verschwinden. Indem wir aus (4) \Go{de-2-6-2-s2}{§ 2} die zugehörigen \(\pi_{ik}\) berechnen, kommt das Resultat: \emph{Die Integralrelationen unserer gewöhnlichen Correspondenz der Wertigkeit \(w\) lauten:}
\[\sum_{r=1}^{\alpha}j_i(y_r)+wj_i(x)=\pi_i.\tag{1}\]

Wir gehen nun zu dem in \Go{de-2-6-2-s2}{§ 2} formulierten Plane, unsere Correspondenz in irgend einer Weise analytisch darzustellen. Die ganzen algebraischen Formen \(G(x, y)\) des \Go{de-2-6-2-s1}{§ 1} müssen uns hierbei zur Richtschnur dienen; wir stellen in diesem Sinne die beiden Stellen \(x\), \(y\) der Fläche zunächst als von einander unabhängig neben einander und suchen nach einer von den beiden Stellen \(x\), \(y\) abhängenden Function oder Form \(f(x, y)\) der \(F_n\), welche bei stehendem \(x\) eine \(\alpha\)-wertige Function oder Form der Stelle \(y\) wird, die gerade in den \(\alpha\) Punkten \(y=y_1\), \(\cdots\), \(y_\alpha\) je einfach verschwindet. Natürlich werden wir bei den allgemeinen jetzt vorliegenden Voraussetzungen von vornherein nicht verlangen dürfen, dass \(f(x, y)\) eine algebraische Form der \(F_n\) ist; in der That können wir nur erst unter Gebrauch \emph{der zur \(F_n\) gehörenden Primform} der gestellten Anforderung genügen. Es geschieht dies in einfachster Weise durch das Product:
\[f(x, y)=P(y, y_1)P(y, y_2)\cdots P(y, y_\alpha),\tag{2}\]
\emph{wobei freilich die Abhängigkeit des \(f(x, y)\) von \(x\) sich in das in \((2)\) nicht in Evidenz tretende analytische Grundgesetz unserer Correspondenz birgt.}

Die Gleichung \(f(x, y)=0\) stellt nun unsere \(\alpha\)-deutige Correspondenz rein dar, insofern sie nämlich bei stehendem \(x\) nur durch die \(\alpha\) Stellen \(y_1\), \(\cdots\) \(y_\alpha\) befriedigt wird\Fn{Hierbei sind freilich die festen Nullpunkte der Primform in den Verzweigungspunkten nicht mitgerechnet. Dieselben lassen sich, wenn man will, nach \Go{de-f-II-494}{p. 494} immer dadurch eliminieren, dass man von einer kanonischen Fläche \(F_n\) ausgeht und bei der Construction der Primform mit dem auf dieser \(F_n\) existierenden überall endlichen und nicht-verschwindenden Differential \(d\zeta\) operiert.}. Aber es ist sehr zu betonen, \emph{dass auch die inverse Correspondenz, welche \(\beta\)-deutig sei, durch \(f=0\) \Sp{rein} dargestellt wird.} Soll nämlich \(f(x, y)\) bei stehendem Punkte \(y\) für die \NFolio{II}{536}Stelle \(x=x_0\) verschwinden, so muss wenigstens einer der Primfactoren (2), etwa der \(r^{\text{te}}\), verschwinden. Dieser Factor verhält sich dann in der Umgebung der Stelle \(x_0\) wie \((y-y_r)\), und es gilt dortselbst zufolge unserer Voraussetzungen (Anfang von \Go{de-2-6-2-s2}{§ 2}) eine Darstellung:
\[y_r-y=c_\nu(x-x_0)^\nu+c_{\nu+1}(x-x_0)^{\nu+1}+\cdots,\]
wo \(\nu\) eine ganze Zahl \(>0\) und \(c_\nu\gtrless 0\) ist\Fn{Betreffs der Bedeutung von \((x-x_0)\) für \(x_0=\infty\) oder für Verzweigungspunkte sehe man I \Go{de-f-I-497}{p. 497}.}. Durch Inversion dieser Entwicklung wird in der That evident, dass von den \(\beta\) jener Stelle \(y\) correspondierenden Punkten \(x_1\), \ldots, \(x_\beta\) im ganzen \(\nu\) bei \(x_0\) coincidieren, falls \(f(x, y)\) bei \(x_0\) im Grade \(\nu\) verschwindet. --- Hierbei ist freilich, damit die Entwicklung von \((y_r-y)\) die eben gebrauchte Gestalt hat, vorausgesetzt, dass \(y_r\) bei \(x_0\) nicht auf der \(F_n\) verzweigt sei; aber wir brauchen den hiermit ausgeschlossenen Fall gar nicht besonders zu untersuchen, da er nur in vereinzelten Punkten \(x\) der \(F_n\) auftreten kann (cf. \Go{de-2-6-2-s2}{§ 2}).

Leistet hiernach für die \emph{reine} Darstellung unserer „\(\alpha\)-\(\beta\)-deutigen“ Correspondenz die Form \(f(x, y)\) alles Wünschenswerte, so kann es doch für manche Betrachtungen unzweckmässig sein, dass \(f(x, y)\) auf der Fläche \(F_n\) zwar unverzweigt, aber \emph{nicht eindeutig} ist. Dieserhalb wollen wir \(f(x, y)\) in der folgenden Art zu einer \emph{eindeutigen Function} der \(F_n\) ausgestalten: Wie in \Go{de-2-6-2-s1}{§ 1} seien \(\xi\) und \(\eta\) zwei particuläre Lagen der unabhängig veränderlichen Stellen \(x\), \(y\), und es mögen der Stelle \(\xi\) die \(\alpha\) Punkte \(\eta_1\), \ldots \(\eta_\alpha\) correspondieren; die Anordnung sei so getroffen, dass \(\eta\) weder mit \(\xi\) noch mit einer der Stellen \(\eta_r\) coincidiere. Vermöge der Primform bilden wir uns dann unter Beibehaltung der Bezeichnung (2) den nachfolgenden Ausdruck:
\[F(x, y | \xi, \eta)=\left[\frac{P(x, y)P(\xi, \eta)}{P(x, \eta)P(\xi, y)}\right]^w\cdot\frac{f(x, y)f(\xi, \eta)}{f(x, \eta)f(\xi, y)},\tag{3}\]
wo der ganzzahlige Exponent \(w\) die Wertigkeit unserer \(\alpha\)-deutigen Correspondenz ist. Wir behaupten zunächst: \emph{Der Ausdruck \(F(x, y | \xi, \eta)\) stellt eine von den vier unabhängig veränderlichen Punkten \(x\), \(y\), \(\xi\), \(\eta\) abhängende \Sp{Function} der \(F_n\) vor, welche auf dieser Fläche durchaus \Sp{eindeutig} ist.}

Dass erstlich \(F\) in den homogenen Variabelen jeder der vier Stellen von nullter Dimension ist, zeigt der Ausdruck (3) ohne weiteres. Man untersuche also gleich weiter \(F\) als Function von \(y\) für stehende Werte der \(x\), \(\xi\), \(\eta\); damit hierbei aber nicht identisches Verschwinden oder Unendlichwerden von \(F\) eintritt, möge wie bisher \(\eta\) weder mit \(\xi\) \NFolio{II}{537}noch mit einer der Stellen \(\eta_r\) coincidieren, desgleichen aber soll \(\eta\) auch von \(x\) und den Stellen \(y_r\) verschieden sein. Das Periodenverhalten der Primform ist aus vorigem Kapitel bekannt: durchläuft \(y\) eine Periodenbahn \(b_i\), so geht \(F\) wieder in seinen Anfangswert über; leiten wir aber \(y\) über die Bahn \(a_i\), so geht \(F\) in sich selbst, multipliciert mit:
\[e^{2i\pi\left\{\sum\limits_rj_i^{y_r, \eta_r}+wj_i^{x, \xi}\right\}}\tag{4}\]
über. Aber wenn man \(x\) in \(\xi\) überführt, so gehen die Stellen \(y_r\) nach \(\eta_r\), und also ist zufolge (1) der Exponent des Ausdrucks (4) mit Null identisch. Auf der anderen Seite bemerke man, dass unsere Function \(F\) von \(y\) auf der ganzen Fläche wesentliche Singularitäten überall nicht aufweisen kann: \emph{Es ist demnach \(F\) eine \Sp{eindeutige} und zugleich eine \Sp{algebraische} Function der Stelle \(y\) der Fläche.}

Man betrachte jetzt \(F(x, y | \xi, \eta)\) als Function der Stelle \(x\). Dabei wird die schon in \Go{de-2-6-2-s2}{§ 2} ausführlich betrachtete Art, wie bei Periodenwegen des \(x\) die \(\alpha\) Punkte \(y_r\) in ihre Anfangslage zurückkehren, von Bedeutung. Ohne hier noch einmal die Überlegung ausführlich zu wiederholen, sagen wir gleich, dass \(F\) bei einem Periodenwege des \(x\) in sich selbst, multipliciert mit einem Factor:
\[e^{\sum\limits_{i=1}^pC_ij_i^{y, \eta}},\tag{5}\]
übergehen wird. Dabei sind die \(C\) constante, nur vom Periodenwege abhängende Zahlen; aber dieselben müssen sämtlich verschwinden, weil anderenfalls \(F\) nach Durchlaufung der Periodenbahn des \(x\) augenscheinlich nicht mehr eine \emph{algebraische} Function von \(y\) vorstellen könnte: \emph{also auch vom Punkte \(x\) ist \(F\) eindeutig und damit algebraisch abhängig.}

Endlich ist die eindeutige, und natürlich wiederum algebraische Abhängigkeit des \(F\) von \(\xi\) und \(\eta\) eine einfache Folge der Identität:
\[F(\xi, \eta | x, y)=F(x, y | \xi, \eta).\]

Vermöge der Gleichung:
\[F(x, y | \xi, \eta)=0\tag{6}\]
ist nun zufolge der erhaltenen Resultate die \emph{algebraische Darstellung unserer \(\alpha\)-\(\beta\)-deutigen Correspondenz der Wertigkeit \(w\) zwischen Punkten \(x\), \(y\) der \(F_n\)} in einer ersten Gestalt geleistet. Aber diese Darstellung ist im Gegensatz zu der durch Nullsetzen des Productes (2) entspringenden in allen Fällen einer nicht verschwindenden Wertigkeit nicht eine reine. \emph{Vielmehr wird bei stehendem Punkte \(x\) (bez. \(y\)) neben den \(\alpha\)} \NFolio{II}{538}\emph{(bez. \(\beta\)) correspondierenden Punkten \(y\) (bez. \(x\)) durch \(F=0\) immer noch der Punkt \(x\) (bez. \(y\)) selbst, \(w\)-fach gezählt, mitgeliefert.} Hier also sind wir zur Brill'schen Fassung des Begriffs der Wertigkeit einer Correspondenz unmittelbar zurückgeführt (cf. \Go{de-2-6-2-s1}{§ 1}), wie denn vor allen Dingen aus der Darstellung (6) evident geworden ist, dass die im vorigen Paragraphen gegebene Definition der Wertigkeitscorrespondenzen sich mit derjenigen des \Go{de-2-6-2-s1}{§ 1} im Wesen deckt. In der That braucht man hierbei nur etwa noch zu bemerken, dass umgekehrt auch \emph{jede} durch Nullsetzen einer algebraischen Function zweier Flächenpunkte im Sinne des \Go{de-2-6-2-s1}{§ 1} zu definierende Correspondenz vermöge des Abel'schen Theorems auf die für die Wertigkeitscorrespondenzen charakteristischen Integralrelationen führt.

Es würde sich hieran die Discussion schliessen müssen, wie man die Function \(F(x, y | \xi, \eta)\), vielleicht für particulär gewählte \(\xi\), \(\eta\), vermöge einer bi-ternären Form \(G(x_1,\penalty300  x_2,\penalty300  x_3 | y_1,\penalty300  y_2,\penalty300  y_3)\) nach Art von (1) \Go{de-f-II-520}{p. 520} darzustellen vermag, wenn man nicht etwa für eine derartige explicite Darstellung eine andere Formentheorie der Fläche gebrauchen will. Solchergestalt würde zumal das analytische Grundgesetz der Correspondenz, welches in dem Ausdrucke (3) von \(F\) doch nur implicite enthalten ist, äusserlich in algebraischer Gestalt unmittelbar evident werden. Inzwischen müssen wir die hiermit gemeinte Untersuchung bis später (Kap. 6) verschieben und leiten vorab nur noch aus der Gleichung (3) das Cayley-Brill'sche Correspondenzprincip ab, welches wir gleichfalls schon im \Go{de-2-6-2-s1}{§ 1} vorläufig namhaft machten.

Es sei \(\nu\) im Sinne von \Go{de-f-II-521}{p. 521} die Anzahl der Coincidenzen, welche unsere \(\alpha\)-\(\beta\)-deutige Correspondenz auf der Fläche \(F_n\) aufweist. Zur Berechnung dieser Anzahl \(\nu\) werden wir die beiden Punkte \(x\) und \(y\) zur Coincidenz bringen, worauf zufolge unserer obigen Bemerkungen über \(f(x, y)\) die Zahl \(\nu\) gleich der Anzahl einfacher Nullpunkte der Form \(f(x, x)\) auf der \(F_n\) wird, falls wir von den in den Verzweigungspunkten festliegenden Nullpunkten dieses Primform-Productes absehen. Zur Berechnung der Anzahl der so gemeinten Nullpunkte von \(f(x, x)\) haben wir nun mehrere Wege, und es schliesst sich an die voraufgehende Entwicklung am engsten die nachfolgende \emph{algebraische} Deduction an:

Setzen wir in der algebraischen Function \(F(x, y | \xi, \eta)\) nach geeigneter particulärer Auswahl von \(\xi\), \(\eta\) die beiden Stellen \(x\) und \(y\) identisch, so tritt zufolge der rechten Seite von (3) in \(F\) der identisch verschwindende Factor \(P(x, x)\) auf. Aber die Primform \(P(x, y)\) wird bei unendlich nahe liegenden Stellen \(x\), \(y\) bekanntlich \emph{algebraisch}, indem \NFolio{II}{539}sie in das Differential \(d\zeta_x\) übergehrt\Sic{k287}; nach Auslösung dieses störenden Factors bleibt uns demnach in:
\[\Phi(x_1, x_2)=\left[\frac{P(\xi, \eta)}{P(x, \eta)P(\xi, x)}\right]^w\cdot\frac{f(x, x)f(\xi, \eta)}{f(x, \eta)f(\xi, x)}\tag{7}\]
eine gleichfalls \emph{algebraische} Form der \(F_n\), welche nur noch von der Stelle \(x\) abhängt und in den homogenen Variabelen \emph{die Dimension} \(-2w\) aufweist.

Auf \(\Phi(x_1, x_2)\) wende man nun den \Go{de-f-II-487}{p. 487} entwickelten Wertigkeitssatz für algebraische Formen der \(F_n\) an, und hierbei ist es eine besondere Erleichterung, dass die in Verzweigungspunkten festliegenden Nullstellen für den \emph{zweiten} Bruch auf der rechten Seite von (7) gar nicht zu berücksichtigen sind. Diese Nullpunkte rühren ja von den Differentialen \(d\zeta_x\), \(d\zeta_y\) in der Definitionsgleichung der Primform her, wobei offenbar die zum zweiten Argument in \(f(x, x)\) gehörenden Differentiale \(d\zeta_x\) sich gerade gegen die Differentiale \(d\zeta_x\) des im Nenner (7) stehenden Factors \(f(\xi, x)\) fortheben, während in gleicher Weise die vom ersten Argument \(x\) in \(f(x, x)\) herrührenden Differentiale \(d\zeta_{y_r}\) gegen die gleichen Differentialfactoren in \(f(x, \eta)\) sich heben. Bei dieser Sachlage ist die Anzahl einfacher Nullpunkte von \(\Phi\) direct mit der Coincidenzenzahl \(\nu\) identisch, und indem wir jetzt die Anzahl einfacher Unstetigkeitspunkte \(\mu\) nennen, wird nach der bezüglichen Regel \Go{de-f-II-487}{p. 487}:
\[\nu-\mu=-2nw\tag{8}\]
sein. Die Bestimmung von \(\mu\) ist aus den Nullpunkten des Nenners (7) leicht geleistet: \(f(\xi, x)\) liefert deren noch \(\alpha\) einfache, \(f(x, \eta)\) aber \(\beta\); jede der Primformen \(P(x, \eta)\), \(P(\xi, x)\) aber verschwindet einfach an einer gewissen Stelle der \(F_n\) (nämlich \(\eta\) bez. \(\xi\)) und je \(\frac{\varkappa-1}{2}\)-fach in einem Verzweigungspunkte mit \(\varkappa\) Blättern. Somit ist:
\[\mu=\alpha+\beta+w[2+\sum(\varkappa-1)],\]
wo sich die Summe auf die gesamten Verzweigungspunkte von \(F_n\) bezieht. Mit Hülfe der Formel (2) in I \Go{de-f-I-340}{p. 340} setzt sich der gewonnene Ausdruck \(\mu\) in:
\[\mu=\alpha+\beta+2w(p+n)\]
um, und also folgt durch Einsetzen in (8) für \(\nu\) der Wert:
\[\nu=\alpha+\beta+2wp,\tag{9}\]
\emph{womit die Cayley-Brill'sche Correspondenzformel thatsächlich gewonnen ist.}

Hiermit sind nunmehr alle in \Go{de-2-6-2-s1}{§ 1} betreffs der gewöhnlichen \Sic{k288}aufgestellten Behauptungen eingelöst.

\NFolio{II}{540}\SecHead{\SecMark{2-6-2-s6}{§ 6. Die arithmetische Grundlegung der allgemeinen Correspondenztheorie}}{§ 6.}{Die arithmetische Grundlegung der allgemeinen Correspondenztheorie.}
Um später nicht unterbrechen zu müssen, senden wir einen Hülfssatz über die Perioden \(\tau_{ik}\) der Normalintegrale erster Gattung voraus:

\emph{Sollen wir durch \(2p\) \Sp{ganze} Zahlen \(A_i\), \(B_k\) die \(p\) Gleichungen:}
\[A_i+\sum_{k=1}^pB_k\tau_{ik}=0\quad(i=1, 2, \cdots, p)\tag{1}\]
\emph{befriedigen, so kann das für ein Wertsystem \(\tau_{ik}\) einer beliebig herausgegriffenen Riemann'schen Fläche des Geschlechtes \(p\) \Sp{nur} dadurch geschehen, dass wir alle \(2p\) Zahlen \(A\), \(B\) mit Null identisch nehmen.} Man bilde nämlich das Integral erster Gattung:
\[j=B_1j_1+B_2j_2+\cdots+B_pj_p;\tag{2}\]
dasselbe hat unter Voraussetzung von (1) lauter \emph{reelle} Periodicitätsmoduln, indem längs des Schnittes \(a_i\) die Wertdifferenz \(B_i\), längs \(b_i\) aber zufolge (1) die Differenz \(-A_i\) eintritt. Schreibt man hiernach \(j=u+iv\), so ist \(v\) ein auf der \(F_n\) überall endliches und eindeutiges Potential. Also ist \(v\) nach den bezüglichen in I \Go{de-f-I-523}{p. 523} ff. entwickelten Sätzen auf der ganzen Fläche constant und damit ist dann auch \(j\) mit einer Constanten identisch. Da nun die \(j_1\), \ldots, \(j_p\) linear-unabhängig sind, so folgt \(B_1=0\), \ldots, \(B_p=0\) und damit aus (1) \(A_i=0\).

Wir wollen nunmehr die Fragen der Theorie der algebraischen Correspondenzen auf der \(F_n\) in voller Allgemeinheit behandeln, indem wir von unserer Fläche \(F_n\) nichts weiter annehmen, \emph{als dass sie \((3p-3)\) specificierte Moduln haben\Sic{k290};} denn in der That wird die Correspondenztheorie der \(F_n\), als eine \emph{arithmetische} Theorie, nicht invariant bei Abänderung der Moduln sein können. Wir müssen nun die allgemeinen Entwicklungen des \Go{de-2-6-2-s4}{§ 4} über singuläre Flächen heranziehen und erinnern zunächt\Sic{k289} daran, dass sich die damals besprochenen Classen singulärer Gebilde des Geschlechtes \(p\) in der Gesamtmannigfaltigkeit algebraischer Gebilde dieses Geschlechtes in der vielfältigsten Weise durchdringen. Die damaligen Entwicklungen haben wir gegenwärtig noch weiter fortzusetzen, indem wir geradezu fragen: \emph{Wieviel Classen singulärer Gebilde schneiden einander in unserem vorgelegten Gebilde \(F_n\), und wie vermögen wir uns über alle jene Classen den Überblick zu verschaffen?}

Wir kleiden diese Aufgabe des näheren so ein, \emph{dass wir bei gegebenen \(\tau_{ik}\) die \(p^2\) Gleichungen:}
\NFolio{II}{541}\[\sum_{k=1}^{p} h_{ik}\tau_{kl} + \sum_{k=1}^{p}\sum_{m=1}^{p} g_{mk}\tau_{km}\tau_{kl} = H_{il} + \sum_{k=1}^{p} G_{kl}\tau_{ik}\text{\Sic{k291}} \tag{3}\]
\emph{auf alle Weisen durch \(4p^2\) ganze Zahlen \(g\), \(h\), \(G\), \(H\) lösen sollen.} Dabei ist freilich noch keineswegs gesagt, dass zwei unterschiedene Lösungen \((g,\penalty300  h,\penalty300  G,\penalty300  H)\) stets auch zwei verschiedene Classen singulärer Gebilde liefern; es mag vielmehr das System der \(p^2\) definierenden Gleichungen der einzelnen Classe sehr verschiedener Gestalten fähig sein. Aber wir werden doch solchergestalt durch Aufzählung aller Lösungen von (3) alle Classen, an denen \(F_n\) Teil hat, sicher je einmal gewinnen.

Man bemerke nun gleich, dass das einzelne Lösungssystem von (3) bereits durch seine \(2p^2\) Zahlen \(g\), \(h\) eindeutig bestimmt ist. Haben wir nämlich zwei Lösungen, die in den \(g\), \(h\) übereinstimmen, so gelten nach (3) bei jedem stehenden Wert \(l\) die \(p\) Gleichungen:
\[(H_{il}' - H_{il}) + \sum_{k=1}^{p} (G_{kl}' - G_{kl})\tau_{ik} = 0\]
mit \(i = 1,\penalty300  2,\penalty300  \cdots,\penalty300  p\); nach dem Hülfssatze (1) sind also auch die Zahlen \(G\), \(H\) beider Systeme bez. einander gleich. Bei dieser Sachlage ist jedem Lösungssysteme von (3) \emph{eindeutig} ein System von \(p^2\) Zahlen \(\pi_{ik}\) durch:
\[\pi_{ik} = h_{ik} + \sum_{m=1}^{p} g_{mk}\tau_{im}, \quad (i, k = 1, 2, \cdots, p) \tag{4}\]
zugeordnet, und wir beweisen wiederum vermöge des Hülfsatzes\Sic{k292} (1) den Satz, \emph{dass das einzelne Lösungssystem \((3)\) durch seine \(p^2\) Zahlwerte \(\pi_{ik}\) (die natürlich im allgemeinen nicht ganzzahlig sind) bereits eindeutig bestimmt ist.} Es wird demgemäss erlaubt sein, auch von den Lösungen \((g, h)\) oder den Lösungen \((\pi)\) unseres Problems (3) zu sprechen.

Zum Fundament unserer ferneren Überlegung wird nun das folgende Sachverhältnis: Haben wir \(t\) Lösungen des Problems (3) gefunden, so mögen wir sie durch obere Indices unterscheiden:
\[(g^{(\varepsilon)}, h^{(\varepsilon)}, G^{(\varepsilon)}, H^{(\varepsilon)}) \text{ für } \varepsilon = 1, 2, \cdots, t. \tag{5}\]
Sind dann \(\varkappa_1\), \(\varkappa_2, \ldots, \varkappa_t\) irgend welche \(t\) ganze positive oder negative Zahlen und definieren wir die \(4p^2\) ganzen Zahlen \(g\), \(h\), \(G\), \(H\) durch:
\[\left\{\begin{aligned} g_{ik} &= \varkappa_1 g_{ik}^{(1)} + \varkappa_2 g_{ik}^{(2)} + \cdots + \varkappa_t g_{ik}^{(t)}, \\ h_{ik} &= \varkappa_1 h_{ik}^{(1)} + \varkappa_2 h_{ik}^{(2)} + \cdots + \varkappa_t h_{ik}^{(t)}, \\ G_{ik} &= \varkappa_1 G_{ik}^{(1)} + \varkappa_2 G_{ik}^{(2)} + \cdots + \varkappa_t G_{ik}^{(t)}, \\ H_{ik} &= \varkappa_1 H_{ik}^{(1)} + \varkappa_2 H_{ik}^{(2)} + \cdots + \varkappa_t H_{ik}^{(t)}, \end{aligned}\right. \tag{6}\]
mit \(i,\penalty300  k = 1,\penalty300  2,\penalty300  \cdots,\penalty300  p\), \emph{so haben wir bei der Natur unseres Problems} \NFolio{II}{542}\emph{\((3)\) offenbar auch in \((g,\penalty300  h,\penalty300  G,\penalty300  H)\) eine Lösung desselben gewonnen.} Diese \(4p^2\) Gleichungen (6) sind aber, wie aus den vorangegangenen Überlegungen unmittelbar folgt, völlig äquivalent mit den \(p^2\) Gleichungen:
\[\pi_{ik} = \varkappa_1 \pi_{ik}^{(1)} + \varkappa_2 \pi_{ik}^{(2)} + \cdots + \varkappa_t \pi_{ik}^{(t)}, \tag{7}\]
welch' letztere wir gebrauchen werden, wenn wir lieber mit den Lösungen \((\pi)\) unseres Problems (3) arbeiten.

Einem gewohnten Brauche folgend, nennen wir die \(t\) Lösungssysteme \((g^{(\varepsilon)},\penalty300  h^{(\varepsilon)},\penalty300  G^{(\varepsilon)},\penalty300  H^{(\varepsilon)})\) oder \((\pi^{(\varepsilon)})\) von einander \emph{linear-abhängig} oder kurz \emph{abhängig,} wenn man \(t\) nicht durchgehends verschwindende ganze Zahlen \(\varkappa_1\), \(\varkappa_2, \ldots, \varkappa_t\) finden kann, welche den \(p^2\) Gleichungen:
\[\varkappa_1 \pi_{ik}^{(1)} + \varkappa_2 \pi_{ik}^{(2)} + \cdots + \varkappa_t \pi_{ik}^{(t)} = 0 \tag{8}\]
genügen; giebt es aber ein solches System ganzer Zahlen \(\varkappa_1, \ldots, \varkappa_t\) nicht, so heissen die \(t\) Lösungen (5) \emph{linear-unabhängig} oder schlechthin \emph{unabhängig.}

Dann gilt als erstes Resultat: \emph{Wie wir auch \(t\) Lösungen unseres Problems aussuchen mögen, dieselben sind stets linear abhängig, falls \(t > 2p^2\) ist.} Es lassen sich nämlich die \(p^2\) Gleichungen (8) durch die \(2p^2\) Gleichungen:
\[\left\{\begin{aligned} \varkappa_1 g_{ik}^{(1)} + \varkappa_2 g_{ik}^{(2)} + \cdots + \varkappa_t g_{ik}^{(t)} &= 0, \\ \varkappa_1 h_{ik}^{(1)} + \varkappa_2 h_{ik}^{(2)} + \cdots + \varkappa_t h_{ik}^{(t)} &= 0 \end{aligned}\right. \tag{9}\]
vollständig ersetzen, welche wir als \(2p^2\) lineare Gleichungen für die \(t\) Unbekannten \(\varkappa\) mit \emph{ganzzahligen} Coefficienten \(g\), \(h\) anzusehen haben. Sobald hier die Anzahl \(t\) der Unbekannten \(\varkappa\) die Zahl \(2p^2\) der Gleichungen übersteigt, können wir nach den Elementen der Determinantentheorie --- zufolge der ganzzahligen \(g\), \(h\) --- Systeme \emph{ganzer, nicht durchgängig verschwindender} Zahlen \(\varkappa\) aus (9) wirklich berechnen, die dann die \(p^2\) Gleichungen (8) befriedigen.

Mögen wir jetzt insbesondere \(t\) Lösungen \((\pi^{(\varepsilon)})\) gefunden haben, die zwar selbst \emph{unabhängig} von einander sind, die aber mit jedem neuen System \((\pi)\) eine Reihe von \((t + 1)\) \emph{abhängigen} Lösungssystemen von (3) abgeben. Es besteht dann also für jede fernere Lösung das System der \(p^2\) Gleichungen:
\[\varkappa \pi_{ik} + \varkappa_1 \pi_{ik}^{(1)} + \cdots + \varkappa_t \pi_{ik}^{(t)} = 0 \tag{10}\]
mit \((t + 1)\) \emph{ganzen} Zahlen \(\varkappa\), \(\varkappa_1, \ldots, \varkappa_t\), die nicht sämtlich verschwinden; insbesondere wird \(\varkappa \gtrless 0\) sein, weil anderenfalls die \(t\) ausgewählten Systeme \((\pi^{(\varepsilon)})\) abhängig wären\Fn{Die \(t\) Zahlen \(\varkappa_1, \ldots, \varkappa_t\) können aber sehr wohl alle verschwinden, wodurch eine Wertigkeitscorrespondenz von der besonderen Wertigkeit \(w = 0\) angezeigt ist.}. Natürlich können wir an Stelle der \NFolio{II}{543}\((\pi^{(1)}), \ldots, (\pi^{(t)})\) auch irgend eine andere Reihe linear-unabhängiger Lösungssysteme des Problems (3) zu Grunde legen. Aber aus den Gleichungen (10) entnimmt man vermöge einer sehr gebräuchlichen Schlussweise der Arithmetik\Fn{Siehe z. B. \Name{Dirichlet-Dedekind}, \emph{Zahlentheorie} p. 489 der 3. Aufl.}, \emph{dass man auf jedem neuen Wege immer wieder gerade zu \(t\), und nicht mehr oder weniger, linear-unabhängigen Lösungssystemen von \((3)\) gelangt.}

Die ganze Zahl \(t\) giebt in Ansehung der am Anfang des Paragraphen aufgeworfenen Fragestellung ein äusserst wichtiges Charakteristikum für unser vorgelegtes algebraisches Gebilde \(F_n\) an. Wir dürfen als sofort verständlich ansehen, was wir unter einer Reihe linear-abhängiger bez. unabhängiger Classen singulärer Gebilde, die einander im Gebilde \(F_n\) durchdringen, zu verstehen haben; dann aber ist ohne weiteres evident, \emph{dass sich in unserem vorgelegten Gebilde \(F_n\) gerade \((t - 1)\) unabhängige Classen singulärer Gebilde durchdringen, wo \(t \geqq 1\) aber \(\leqq 2p^2\) ist.}

Der Fall \(t = 1\) zeigt eine nicht-singuläre Fläche an; hier kommt als linear-unabhängig nur das \emph{eine} Lösungssystem (3) \Go{de-2-6-2-s4}{§ 4} in Betracht, wobei wir den gemeinsamen Wert der Zahlen \(h_{ii}\), \(G_{ii}\) irgendwie von Null verschieden zu wählen haben und also in einfachster Weise mit 1 identificieren mögen. Das hiermit gemeinte Lösungssystem kann natürlich auch in allen Fällen \(t > 1\) als \emph{eines} in der Reihe der \(t\) unabhängigen Systeme \((\pi^{(\varepsilon)})\) fungieren. Wir merken aber gleich an, dass wir bei der Auswahl einer solchen Reihe bei \(t > 1\) jene zu den Wertigkeitscorrespondenzen führende Lösung offenbar auch leicht meiden können.

Ob wirklich bei einem einzelnen \(p > 1\) Gebilde vorkommen, welche die Maximalzahl \(t = 2p^2\) aufweisen, ob alle die Zwischenstufen, von \(t = 1\) an gerechnet, vertreten sein mögen, und welches in allen diesen Fällen die Werte der Moduln der Fläche sind, das alles sind wichtige Fragen, denen wir aber an vorliegender Stelle in keiner Weise näher nachgehen können.

\SecHead{\SecMark{2-6-2-s7}{§ 7. Bildung einer Minimalbasis für alle Lösungssysteme (π) der Fläche Fₙ}}{§ 7.}{Bildung einer Minimalbasis für alle Lösungssysteme \((\pi)\) der Fläche \(F_n\).}
Wir haben die Beantwortung der Frage nach den gesamten Lösungssystemen \((\pi)\) des Problems (3) \Go{de-2-6-2-s6}{§ 6} noch nicht bis zu ihrer denkbar einfachsten Gestalt entwickelt. Um die letztere zu erreichen, müssen wir unsere Überlegung in der folgenden Art fortsetzen:

Vor allem führen wir für die ausgewählten \(t\) unabhängigen Lösungssysteme \NFolio{II}{544}\((g^{(\varepsilon)}, h^{(\varepsilon)})\) die auch im vorigen Kapitel bei analoger Gelegenheit (\Go{de-f-II-490}{p. 490}) gebrauchte Benennung einer „\emph{Basis}“ ein und bezeichnen dieselbe symbolisch durch:
\[[(\pi^{(1)}), (\pi^{(2)}), \ldots, (\pi^{(t)})]. \tag{1}\]
Sind \(\varkappa_1, \ldots, \varkappa_t\) irgend welche ganze Zahlen, so haben wir in:
\[\pi_{ik} = \varkappa_1 \pi_{ik}^{(1)} + \varkappa_2 \pi_{ik}^{(2)} + \cdots + \varkappa_t \pi_{ik}^{(t)} \tag{2}\]
sicher wieder ein Lösungssystem \((\pi)\); umgekehrt aber lässt sich irgend ein Lösungssystem \((\pi)\) in der Basis (1), allgemein zu reden, nur erst in der Gestalt:
\[\pi_{ik} = \frac{\varkappa_1 \pi_{ik}^{(1)} + \varkappa_2 \pi_{ik}^{(2)} + \cdots + \varkappa_t \pi_{ik}^{(t)}}{\varkappa} \tag{3}\]
darstellen, wo \(\varkappa\), \(\varkappa_1, \ldots, \varkappa_t\) ganze Zahlen sind, deren erste von Null verschieden ist. Der Zielpunkt unserer neuen Überlegung aber soll der Existenzbeweis einer \emph{Minimalbasis} (im Sinne des vorigen Kapitels, \Go{de-f-II-491}{p. 491}) sein; wir wollen also zeigen, \emph{dass man die Basis \((1)\) im besonderen so wählen kann, dass bereits \Sp{alle} Lösungssysteme \((\pi)\) in der Gestalt \((2)\) mit Hülfe \Sp{ganzer} Zahlen \(\varkappa\) darstellbar sind.}

Zu diesem Ende gehen wir auf die \(t\) Systeme zu je \(2p^2\) ganzen Zahlen \(g\), \(h\) zurück, die zu der zunächst ausgewählten Basis (1) gehören. Ist dann \((g, h)\) irgend ein neues Lösungssystem, so gelten \(2p^2\) Gleichungen:
\[\left\{\begin{aligned} - \varkappa g_{ik} + \varkappa_1 g_{ik}^{(1)} + \varkappa_2 g_{ik}^{(2)} + \cdots + \varkappa_t g_{ik}^{(t)} &= 0, \\ - \varkappa h_{ik} + \varkappa_1 h_{ik}^{(1)} + \varkappa_2 h_{ik}^{(2)} + \cdots + \varkappa_t h_{ik}^{(t)} &= 0, \end{aligned}\right. \tag{4}\]
wo \(\varkappa\), \(\varkappa_1\), \(\varkappa_2, \ldots\) ganze Zahlen sind, deren erste von Null verschieden ist. Unter diesen \(2p^2\) Gleichungen für die \((t + 1)\) \emph{homogen} vorkommenden unbekannten ganzen Zahlen \(\varkappa\) sind genau \(t\) linear-unabhängige. Wir wählen uns \(t\) solche Gleichungen (4) aus und schreiben sie der grösseren Gleichmässigkeit wegen in der Gestalt:
\[- \varkappa l_\vartheta + \varkappa_1 l_\vartheta^{(1)} + \varkappa_2 l_\vartheta^{(2)} + \cdots + \varkappa_t l_\vartheta^{(t)} = 0, \tag{5}\]
wobei sich also der Index \(\vartheta\) (gerade wie auch \(\varepsilon\)) auf das Intervall \(\vartheta = 1,\penalty300  2,\penalty300  \cdots,\penalty300  t\) beziehen soll. Indem aber diese \(t\) Reihen ganzer Zahlen \(l\) nichts anderes vorstellen sollen, als gewisse \(t\) Reihen ganzzahliger Coefficienten (4), wird für die Auswahl der fraglichen \(t\) Reihen (4) nur dies erforderlich sein müssen, \emph{dass die Determinante:}
\[D(l_\vartheta^{(\varepsilon)}) = \begin{vmatrix} l_1^{(1)}, & l_1^{(2)}, & \cdots, & l_1^{(t)} \\ l_2^{(1)}, & l_2^{(2)}, & \cdots, & l_2^{(t)} \\ \hdotsfor{4} \\ l_t^{(1)}, & l_t^{(2)}, & \cdots, & l_t^{(t)} \end{vmatrix}. \tag{6}\] \NFolio{II}{545}\emph{einen von Null verschiedenen Wert hat;} andrenfalls sind nämlich zufolge \(\varkappa \gtrless 0\) die ausgewählten \(t\) Gleichungen (5) nicht linear-unabhängig. Man merke insbesondere an, dass diese Bedingung \(D(l_\vartheta^{(\varepsilon)}) \gtrless 0\) mit der vorliegenden \((t + 1)^{\text{ten}}\) Lösung \((g, h)\) nichts zu thun hat.

Der Rückgang von den Gleichungen (5) zum Systeme (4) gestaltet sich nun so, dass wir offenbar die Darstellungen haben:
\[g_{ik}^{(\varepsilon)} = \sum_{\vartheta=1}^{t} \alpha_\vartheta^{(i,k)} l_\vartheta^{(\varepsilon)}, \quad h_{ik}^{(\varepsilon)} = \sum_{\vartheta=1}^{t} \beta_\vartheta^{(i,k)} l_\vartheta^{(\varepsilon)}, \tag{7}\]
\emph{wo die \(\alpha\), \(\beta\) bestimmte, ganz allein von der in \((5)\) getroffenen Auswahl von Gleichungen \((4)\) abhängende Coefficienten sind.} Insbesondere sind die \(\alpha\), \(\beta\) von \(\varepsilon\) unabhängig, und wir finden für die in (5) gegebenen ganzen Zahlen \(l_1, \ldots, l_t\) der \((t + 1)^{\text{ten}}\) Lösung \((g, h)\) die Darstellungen:
\[g_{ik} = \sum_{\vartheta=1}^{t} \alpha_\vartheta^{(i,k)} l_\vartheta, \quad h_{ik} = \sum_{\vartheta=1}^{t} \beta_\vartheta^{(i,k)} l_\vartheta. \tag{8}\]

Durch Vorstehendes ist das Fundament unserer Überlegung wesentlich geglättet: \emph{Wir haben jeder Lösung \((g, h)\) ein System ganzer Zahlen \(l_1\), \(l_2, \ldots, l_t\) zugeordnet, welches durch die einmal getroffene Auswahl \((5)\), an der wir festhalten, eindeutig bestimmt ist.} Wir können dieserhalb von einem Lösungssystem \((l_\vartheta)\) unseres Problems (3) \Go{de-2-6-2-s6}{§ 6} reden, und es werden sich umgekehrt die \(g\), \(h\) aus dem System \((l_\vartheta)\) vermöge (8) \emph{eindeutig} ergeben. Unsere Basis (1) geht jetzt in die Basis:
\[[(l_\vartheta^{(1)}), (l_\vartheta^{(2)}), \ldots, (l_\vartheta^{(t)})] \tag{9}\]
über, und wir bezeichnen die in (6) gegebene Determinante \(D(l_\vartheta^{(\varepsilon)})\) als \emph{Discriminante der Basis \((9)\); diese Discriminante hat einen von Null verschiedenen ganzzahligen Wert.} Sind \(\varkappa_1, \ldots, \varkappa_t\) irgend welche \(t\) \emph{ganze} Zahlen, so stellen auch die \(t\) ganzen Zahlen:
\[l_\vartheta = \varkappa_1 l_\vartheta^{(1)} + \varkappa_2 l_\vartheta^{(2)} + \cdots + \varkappa_t l_\vartheta^{(t)}, \tag{10}\]
gebildet für \(\vartheta = 1, \ldots, t\), ein Lösungssystem unseres Problems vor; aber ein beliebiges dieser Lösungssysteme \((l_\vartheta)\) lässt sich vermöge der Basis (9), allgemein zu reden, erst in der Gestalt:
\[l_\vartheta = \frac{\varkappa_1 l_\vartheta^{(1)} + \varkappa_2 l_\vartheta^{(2)} + \cdots + \varkappa_t l_\vartheta^{(t)}}{\varkappa} \tag{11}\]
darstellen, wo die \(\varkappa\), \(\varkappa_1\), \(\varkappa_2, \ldots\) ganze Zahlen sind, deren erste, \(\varkappa\), von Null verschieden ist.

Nun aber ist alles bereit gestellt, um ohne weiteres jene Deduction wieder zu ermöglichen, welche uns auch oben (\Go{de-f-II-492}{p. 492}) bei der Besprechung der ganzen Formen einer Fläche \(F_n\) von der Existenz einer \NFolio{II}{546}Minimalbasis überzeugte. Giebt es eine Lösung (11), die sich noch nicht auf die Gestalt (10) bringen lässt, so giebt es auch eine solche Lösung (11), bei welcher \(\varkappa\) eine Primzahl ist, die alsdann nicht in allen Zahlen \(\varkappa_1, \ldots \varkappa_t\) zugleich aufgeht. Ist etwa \(\varkappa_\zeta\) prim gegen \(\varkappa\), so seien \(\alpha\) und \(\beta\) ganze, der Gleichung \(\alpha\varkappa_\zeta + \beta\varkappa = 1\) genügende, Zahlen. Wir werden alsdann auch in:
\[\overline{l}_\vartheta^{(\zeta)} = \alpha l_\vartheta + \beta l_\vartheta^{(\zeta)} \tag{12}\]
ein Lösungssystem haben; dasselbe wird sich wieder in der Gestalt (11) darstellen, nur dass die ganzzahligen Coefficienten des Zählers geändert sind und \(\varkappa_\zeta\) insbesondere durch 1 ersetzt erscheint. Ändern wir jetzt die Basis (9) insofern ab, dass wir das System der \(t\) ganzen Zahlen \(l_1^{(\zeta)}, \ldots, l_t^{(\zeta)}\) durch die \(t\) in (12) gegebenen Zahlen \(\overline{l}_1^{(\zeta)}, \ldots, \overline{l}_t^{(\zeta)}\) ersetzen, so entspringt wiederum eine Basis; denn die zugehörige Discriminante \(D'\) ist, wie man vermöge der voraufgegangenen Entwicklung aus Formel (6) schliesst, gleich \(\frac{D}{\varkappa}\) und also \(\gtrless 0\). Da aber \(D'\) als Determinante gewisser \(p^2\)\Sic{k293} Zahlen selbst eine ganze Zahl ist, so war \(\varkappa\) Teiler von \(D\). Hier sieht man nun wieder, dass sich der somit eingeleitete Reductionsprocess nur eine \emph{endliche} Anzahl von Malen vollziehen lässt; die Existenz der gewünschten Minimalbasis ist damit evident.

Übrigens wird man sich vermöge einer sehr bekannten Überlegung nun auch noch überzeugen, dass nach einmal ausgewählter Minimalbasis die \(t\) ganzen Zahlen \(\varkappa_1, \ldots, \varkappa_t\), welche bei der Darstellung irgend einer Lösung \((g, h)\) unseres Problems eintreten, stets auch \emph{eindeutig} bestimmt sind. Im entgegengesetzten Falle könnten in der That die \(t\) Lösungen der Minimalbasis nicht unabhängig sein.

Indem wir nun fortan unter (1) stets eine Minimalbasis verstehen, lässt sich natürlich auch diese in der mannigfachsten Art auswählen. In der That werden wir in
\[[(\overline{\pi}^{(1)}), (\overline{\pi}^{(2)}), \ldots (\overline{\pi}^{(t)})]\]
stets wieder eine solche haben, wenn wir
\[\overline{\pi}_{ik}^{(\zeta)} = \varkappa_1^{(\zeta)} \pi_{ik}^{(1)} + \varkappa_2^{(\zeta)} \pi_{ik}^{(2)} + \cdots + \varkappa_t^{(\zeta)} \pi_{ik}^{(t)}\]
schreiben und nur Sorge tragen, dass die Determinante \(| \varkappa_\varepsilon^{(\zeta)} |\) der \(t^2\) ganzen Zahlen \(\varkappa\) der Einheit gleich ist. Eine besondere Auswahl hier von vornherein zu treffen, ist aber für unsere ferneren Zwecke nicht erforderlich. Bemerken wir nur, dass wir offenbar irgend eine specielle Lösung bei der Auswahl der Minimalbasis immer leicht umgehen können, sobald uns dies wünschenswert ist.

\NFolio{II}{547}\SecHead{\SecMark{2-6-2-s8}{§ 8. Wirkliche Existenz sämtlicher arithmetisch möglicher Correspondenzen. Auswahl einer Minimalbasis [Kε] von t Correspondenzen der Fₙ}}{§ 8.}{Wirkliche Existenz sämtlicher arithmetisch möglicher Correspondenzen. Auswahl einer Minimalbasis \([K_\varepsilon]\) von \(t\) Correspondenzen der \(F_n\).}
Für irgend eine gegebene Correspondenz der \(F_n\) von der in \Go{de-2-6-2-s2}{§ 2} umgrenzten Art stellten wir l. c. die \(p\) Integralrelationen auf:
\[\sum_{r=1}^{\alpha} j_i(y_r) = \sum_{k=1}^{p} \pi_{ik} j_k(x) + \pi_i, \tag{1}\]
und wir betonen jetzt nochmals, \emph{dass die \(p^2\) Coefficienten \(\pi_{ik}\) durch die vorgelegte Correspondenz auch eindeutig bestimmt sind.} Die gegenteilige Annahme würde nämlich sofort lineare Identitäten zwischen den \(p\) Integralen \(j_1(x), \ldots, j_p(x)\) zur Folge haben, die doch nicht bestehen können. Die \(\pi_{ik}\) der Relationen (1) werden sich jetzt in der Minimalbasis des vorigen Paragraphen in einer eindeutig bestimmten Art darstellen, und damit ist für die eben gemeinte Correspondenz der Anschluss an die allgemeinen Betrachtungen des vorigen Paragraphen vermittelt, den wir im nächsten Paragraphen weiter verfolgen.

Jetzt aber ist die Fragestellung geradezu umzukehren: \emph{Wird auch \Sp{jedem} Lösungssystem \((\pi)\), welches wir in § \(7\) auf der \(F_n\) gewannen, eine Correspondenz zugehören?} Und hier ist die Antwort zu geben, \emph{dass jeder einzelnen Lösung \((\pi)\) nicht nur eine, sondern sogar unbegrenzt viele Correspondenzen zugehören.} Die Mannigfaltigkeit der, einer einzelnen Lösung \((\pi)\) zugehörenden, Correspondenzen völlig zu umgrenzen, kann freilich an dieser Stelle nicht unsere Absicht sein. Hierzu fehlen uns gegenwärtig noch die Mittel; denn während bei gegebener Correspondenz die Integralrelationen (1) eindeutig bestimmt sind, ist durch blosse Angabe dieser Relationen, d. i. bei Festsetzung der Werte \(\pi_{ik}\), \(\pi_i\) und der Gliederanzahl \(\alpha\) auf der linken Seite (1), die Correspondenz im allgemeinen noch in keiner Weise eindeutig bestimmt. In der That kennen wir (aus dem Umkehrproblem (\Go{de-f-II-512}{p. 512} ff.)) nur einen einzigen Fall, bei dem vermöge der Relationen (1) sich die \(\alpha\) Stellen \(y_r\) aus der Stelle \(x\) \emph{eindeutig} bestimmen: \emph{dies tritt ein, wenn wir \(\alpha = p\) nehmen und betreffs der Constanten \(\pi_i\) eine gleich zu bezeichnende Voraussetzung machen.} Bei \(\alpha > p\) ist es die Regel, dass eine mehrfach unendliche Mannigfaltigkeit von Lösungssystemen \(y_r\) des Umkehrproblems (1) eintritt, und wie sich aus dieser Mannigfaltigkeit die zugehörigen Correspondenzen ausschalten, ist zunächst nicht sichtbar. Das Gleiche kann für \(\alpha \leqq p\) bei besonderen Werten der \(\pi_i\) der Fall sein.

Bei dieser Sachlage schreiben wir nunmehr für irgend ein vorgelegtes \NFolio{II}{548}Lösungssystem \((\pi)\) unter der Annahme von \(\alpha = p\) an Stelle von (1) die Relationen:
\[\sum_{r=1}^{p} j_i(y_r) = \sum_{k=1}^{p} \pi_{ik} j_k(x) + \pi_i, \tag{2}\]
indem wir uns dabei die Constanten \(\pi_i\) in irgend einer Weise gewählt denken. Bei gegebenem \(x\) lässt sich, nach dem allgemeinen Umkehrtheorem, \emph{ein} Punktsystem \(y_r\) in Übereinstimmung mit (2) stets angeben, wie wir \Go{de-f-II-514}{p. 514} u. f. bewiesen haben. Sollen aber noch weitere Lösungssysteme vorkommen, so müssen dieselben mit dem System der schon gefundenen Punkte \(y_r\) „äquivalent“ sein. Da indes eine \(p\)-wertige algebraische Function stets eine Specialfunction ist (I \Go{de-f-I-554}{p. 554}), so hätten wir für diesen Fall in \(y_1, \ldots, y_p\) ein Specialpunktsystem, d. i. die \(p\) Punkte \(y_r\) würden auf der Normalcurve \(C_{2p-2}\) der Formen \(\varphi\) in \emph{einer} Ebene liegen. Dem hiermit gemeinten Ausnahmefalle, den man in der Theorie der Abel'schen Functionen als den Fall der Unbestimmtheit des Umkehrproblems bezeichnet, kann man aber, wie man leicht zeigt, durch Abänderung der unteren Grenzen der in (2) linker Hand enthaltenen Integrale oder (was auf dasselbe hinauskommt) durch Änderung der Werte \(\pi_i\) stets aus dem Wege gehen. Bei einem ersten gewählten Punkte \(x\) giebt es daraufhin nach zweckmässiger Auswahl der \(\pi_i\) nur ein eindeutig bestimmtes Punktsystem \(y_1, \ldots, y_p\), welches die Gleichungen (2) befriedigt. Dass dann aber für alle übrigen Punkte \(x\) der Fläche \(F_n\) das Gleiche gilt, wird man vermöge analytischer Fortsetzung von jenem ersten Punkte \(x\) aus leicht wahrnehmen.

Man bemerkt sofort, \emph{dass wir solchergestalt eine \(p\)-deutige Correspondenz gewonnen haben, für welche alle Voraussetzungen des § \(2\) erfüllt sind.} Aber selbst innerhalb dieses beschränkten Bereiches \(\alpha = p\) haben wir, eben allen passenden Wertsystemen \(\pi_i\) entsprechend, unbegrenzt viele, der \emph{einen} Lösung \((g, h)\) zugehörige Correspondenzen als existierend nachgewiesen.

Sei jetzt irgend eine \(\alpha\)-\(\beta\)-deutige Correspondenz der \(F_n\) vorgelegt, die wir etwa kurz \(K\) nennen mögen. Um alsdann eine analytische Darstellung dieser Correspondenz \(K\) zu ermöglichen, benutzen wir denselben Ansatz, wie oben (\Go{de-f-II-535}{p. 535}) bei den gewöhnlichen Correspondenzen im speciellen, d. h. wir bilden uns das Primproduct:
\[f(x, y) = P(y, y_1) P(y, y_2) \cdots P(y, y_\alpha). \tag{3}\]
Die Gleichung \(f(x, y) = 0\) stellt alsdann in dem schon \Go{de-f-II-535}{p. 535} erläuterten Sinne unsere Correspondenz \(K\) rein dar. Um aber die Form \NFolio{II}{549}\(f(x, y)\) zu einer freilich transcendenten \emph{Function}\Fn{Nur im Falle einer \emph{null}wertigen Correspondenz wird die in Formel (4) zu gebende Function algebraisch.} der Fläche \(F_n\) auszugestalten, schreiben wir unter Aufnahme zweier neuen Punkte \(\xi\), \(\eta\) gerade wie auch schon in (4) \Go{de-f-II-522}{p. 522}
\[\Omega(x, y | \xi, \eta) = \frac{f(x, y) f(\xi, \eta)}{f(x, \eta) f(\xi, y)}. \tag{4}\]
\emph{Bei zweckmässig particularisierten \(\xi\), \(\eta\) wird alsdann die Gleichung \(\Omega(x, y | \xi, \eta) = 0\) mit den allein noch veränderlichen \(x\), \(y\) nicht nur unsere \(\alpha\)-deutige Correspondenz \(K\), sondern auch deren inverse Correspondenz rein darstellen.} Aber wie wir schon andeuteten, ist \(\Omega\) hier im allgemeinen nur erst eine solche transcendente Function von vier Flächenpunkten, die sich um eine multiplicative Exponentialgrösse ändert, falls einer der vier Punkte \(x\), \(y\), \(\xi\), \(\eta\) eine Periodenbahn beschreibt.

Endlich gehe man jetzt auf die im vorigen Paragraphen ausgewählte Minimalbasis von \(t\) Lösungssystemen \((\pi^{(\varepsilon)})\) zurück. Für jedes derselben sind wir, wie oben nachgewiesen, jedenfalls der Existenz von \(p\)-deutigen Correspondenzen sicher, und wir mögen uns nun beim einzelnen Lösungssystem \((\pi^{(\varepsilon)})\) jeweils eine Correspondenz auswählen. Die dem System \((\pi^{(\varepsilon)})\) zugehörige Correspondenz heisse etwa \(K_\varepsilon\), und alle \(t\) Correspondenzen \(K_1, \ldots, K_t\) mögen das bilden, was wir nun als eine \emph{Minimalbasis von Correspondenzen der Fläche \(F_n\)} benennen wollen. Für jede Correspondenz \(K_\varepsilon\) verschaffe man sich schliesslich genau nach Vorschrift von (3) und (4) die von den vier Punkten \(x\), \(y\), \(\xi\), \(\eta\) der Fläche \(F_n\) abhängende analytische Function\Fn{Nebenher merken wir an, dass sich die Form \(f(x, y)\) auch noch in der folgenden Weise zu einer \emph{Function} der Fläche ausgestalten lässt: \[\psi(x, y) = \prod_{r=1}^{p} \sqrt{\varphi_y \varphi_{y_r}} P(y, y_r), \tag{5}\] wobei \(\varphi\) irgend eine Berührungsform erster Gattung der \(F_n\) ist, ein Ausdruck, der sich natürlich sofort auch bei jeder anderen \(\alpha\)-deutigen Correspondenz bilden lässt. \NPar Wir knüpfen an diesen Ausdruck eine Regel zur Bestimmung der Zahl \(\beta\) unserer \(p\)-\(\beta\)-deutigen Correspondenz. Vermöge der rechten Seite von (5) zählt man nämlich leicht ab, dass bei stehendem Punkt \(y = y_0\) die Function \(\psi(x, y_0)\) von \(x\) auf \(F_n\) gerade \(p \cdot \beta\) einfache Nullpunkte aufweist, falls sich \(K\) in eine \(\beta\)-deutige Correspondenz invertiert. Da \(\psi(x, y_0)\) eine \emph{Function} der Fläche ist, die überdies an keiner Stelle der \(F_n\) unstetig wird, so hat man nach einer bekannten Regel (cf. \Name{Neumann}, \emph{Riemann's Theorie der Abel'schen Integrale}, \Go{de-f-II-43}{p. 43} der 2. Aufl.) für \(\beta\) die Formel: \[\beta = \frac{1}{2i\pi p} \int d \log \psi(x, y_0), \tag{6}\] integriert über den geschlossenen Rand der durch die Schnitte \(a_i\), \(b_i\), \(c_i\) in einen einfach zusammenhängenden Bereich verwandelten Fläche \(F_n\). Hr. \Name{Hurwitz} hat diese Integration wirklich ausgeführt (cf. Math. Ann. Bd. 28 p. 579), wobei unsere früheren Formeln (4), (5) \Go{de-f-II-526}{p. 526} zur Verwendung kommen; es ergab sich dabei für \(\beta\) der symmetrische Ausdruck: \[\beta = \sum_{i,k} (G_{ik} h_{ik} - g_{ik} H_{ik}), \tag{7}\] den hier anzugeben wir doch nicht unterlassen wollten.}:
\NFolio{II}{550}\[\Omega_\varepsilon(x, y | \xi, \eta) = \frac{f_\varepsilon(x, y) f_\varepsilon(\xi, \eta)}{f_\varepsilon(x, \eta) f_\varepsilon(\xi, y)}. \tag{8}\]
Vermöge dieser \(t\) zur Minimalbasis \([K_1,\penalty300  K_2,\penalty300  \ldots,\penalty300  K_t]\) gehörenden Functionen \(\Omega_1, \ldots, \Omega_t\) werden wir jetzt gleich eine eigenartige algebraische Darstellung der Function (4) irgend einer weiteren Correspondenz \(K\) der \(F_n\) durchführen können.

\SecHead{\SecMark{2-6-2-s9}{§ 9. Darstellung aller Correspondenzen der Fₙ vermöge der Minimalbasis [Kε]. Die allgemeine Correspondenzformel}}{§ 9.}{Darstellung aller Correspondenzen der \(F_n\) vermöge der Minimalbasis \([K_\varepsilon]\). Die allgemeine Correspondenzformel.}
Wenn wir die Correspondenzen der Minimalbasis \([K_1, \ldots, K_t]\) bez. ihre Functionen \(\Omega_\varepsilon\) festgegeben denken, so können wir (immer der Entwicklung der Hurwitz'schen Theorie folgend) vermöge jener Functionen \(\Omega_\varepsilon\) und übrigens nur algebraischer Functionen die Darstellung jeder weiteren Correspondenz \(K\) der Fläche in der folgenden Weise leisten:

Wir stellen zuvörderst die \(\pi_{ik}\) der Correspondenz \(K\) in der Gestalt (2) \Go{de-f-II-544}{p. 544} durch die \(\pi_{ik}^{(\varepsilon)}\) der Minimalbasis dar. Die dabei als Coefficienten fungierenden, eindeutig bestimmten, ganzen Zahlen \(\varkappa_1, \ldots, \varkappa_t\) sollen als die „\emph{Charaktere}“ der Correspondenz \(K\) in Bezug auf die Minimalbasis \([K_\varepsilon]\) bezeichnet werden. Wie schon angedeutet, nehmen wir hierbei an, dass \(K\) keine Correspondenz aus der Reihe \(K_\varepsilon\) sei; im gegenteiligen Falle würde zwar die nachfolgende Betrachtung bestehen bleiben, aber doch ihre wesentliche Bedeutung verlieren.

Demnächst bilde man aus der Function \(\Omega(x, y | \xi, \eta)\) von \(K\) und den Functionen \(\Omega_\varepsilon\) der \(K_\varepsilon\) den nachfolgenden Quotienten:
\[F(x, y | \xi, \eta) = \frac{\Omega(x, y | \xi, \eta)}{\prod_{\varepsilon=1}^{t} [\Omega_\varepsilon(x, y | \xi, \eta)]^{\varkappa_\varepsilon}}, \tag{1}\]
unter \(\varkappa_\varepsilon\) die Charaktere von \(K\) verstanden. Es gilt dann wieder der Satz: \emph{\(F(x, y | \xi, \eta)\) ist eine von vier Punkten \(x\), \(y\), \(\xi\), \(\eta\) abhängende Grösse, welche als Function jedes dieser Punkte auf der Fläche \(F_n\) algebraisch ist.}

\NFolio{II}{551}Der Beweis gelingt durch dieselbe Überlegung, wie wir sie bereits in \Go{de-2-6-2-s5}{§ 5} bei den Wertigkeitscorrespondenzen im besonderen gaben: Man sehe \(F\) erstlich bei stehenden \(x\), \(\xi\), \(\eta\) als Function von \(y\) an. Beschreibt \(y\) den Weg \(b_i\), so geht jedes einzelne \(\Omega\) sicher in sich selbst über; beschreibt aber \(y\) den Weg \(a_i\), so nimmt das einzelne \(\Omega\) den Factor:
\[e^{2i\pi \sum\limits_{r} j_i^{y_r, \eta_r}} = e^{2i\pi \sum\limits_{k=1}^{p} \pi_{ik} [j_k(x) - j_k(\xi)]}\]
an. Da aber ist es eine einfache Folge der Gleichung (2) \Go{de-f-II-544}{p. 544}, dass der Quotient \(F\) selbst unverändert bleibt; derselbe hängt demnach von \(y\) sicher eindeutig und also (da wesentlich singuläre Stellen nicht auftreten) algebraisch ab. Man lasse weiter bei stehendem \(y\), \(\xi\), \(\eta\) den Punkt \(x\) eine Periodenbahn beschreiben; wie oben folgt, dass \(F\) in sich selbst, multipliciert mit einem Exponentialfactor der Gestalt:
\[e^{\sum\limits_{k=1}^{p} C_k j_k^{y, \eta}}\]
übergeht. Aber hier müssen wieder alle Constanten \(C\) verschwinden, weil sonst \(F\) nach beschriebener Bahn \(x\) nicht mehr algebraisch von \(y\) abhängen würde: somit ist \(F\) auch in \(x\) eindeutig und also algebraisch. Die Punkte \(\xi\), \(\eta\) erledigen sich endlich durch die Bemerkung, dass offenbar:
\[F(\xi, \eta | x, y) = F(x, y | \xi, \eta) \tag{2}\]
zutrifft.

Indem wir die Gleichung (1) nach \(\Omega\) auflösen, entspringt der nachfolgende Hauptsatz: \emph{Die Function \(\Omega(x, y | \xi, \eta)\), durch deren Nullsetzen wir die beliebig, aber von \(K_\varepsilon\) verschieden\Fn{Für \(K = K_\varepsilon\) giebt die Formel (3) einfach die Identität \(\Omega_\varepsilon = \Omega_\varepsilon\), indem dabei \(F\) constant, nämlich \(= 1\), wird.}, gewählte Correspondenz \(K\) der \(F_n\) rein darstellen können, gestattet vermöge der Minimalbasis \([K_\varepsilon]\) die Darstellung:}
\[\Omega(x, y | \xi, \eta) = F(x, y | \xi, \eta) \prod_{\varepsilon=1}^{t} [\Omega_\varepsilon(x, y | \xi, \eta)]^{\varkappa_\varepsilon}, \tag{3}\]
\emph{wo \(\varkappa_\varepsilon\) die Charaktere von \(K\) sind, während \(F\) eine, \(K\) eindeutig zugeordnete, algebraische Function der vier Flächenpunkte \(x\), \(y\), \(\xi\), \(\eta\) ist.}

Es ist interessant, zu beachten, wie sich die in \Go{de-2-6-2-s5}{§ 5} gegebene Behandlung der Wertigkeitscorrespondenzen in das jetzige allgemein gültige Schema einordnet. Denken wir etwa gleich \(F_n\) als eine nicht-singuläre Fläche, so haben wir \(t = 1\), und eine Minimalbasis \NFolio{II}{552}wird in einfachster Weise von jener ein-ein-deutigen Correspondenz gebildet, bei welcher jeder Flächenpunkt sich selbst entspricht\Fn{Wir können dieselbe als die „identische“ Correspondenz bezeichnen.}. Die Wertigkeit dieser Correspondenz ist \(-1\), und offenbar wird \(\Omega_1\) hier im speciellen:
\[\Omega_1(x, y | \xi, \eta) = \frac{P(x, y) P(\xi, \eta)}{P(x, \eta) P(\xi, y)}. \tag{4}\]
Indem dann weiter \(-w\) der Charakter einer \(w\)-wertigen Correspondenz der \(F_n\) wird, geht ersichtlich die Formel (1) in die in \Go{de-2-6-2-s5}{§ 5} unter (3) aufgeschriebene Gleichung über.

Aber auf der anderen Seite haben wir jetzt den vollen Überblick über die \emph{Gesamtheit algebraischer Correspondenzen auf unserer Fläche} \(F_n\) thatsächlich gewonnen. Denn wir mögen in (3) für \(\varkappa_1, \ldots, \varkappa_t\) irgend ein System ganzer positiver oder negativer Zahlen wählen, für \(F\) aber irgend eine der Bedingung (2) genügende algebraische Function der vier Flächenpunkte \(x\), \(y\), \(\xi\), \(\eta\), so werden wir durch Nullsetzen des so gewonnenen Ausdrucks (3) auch \emph{stets} eine unserer Correspondenzen definieren, wie man sich leicht überzeugen wird. Indem aber bei einmal gewählter Minimalbasis jede Correspondenz der \(F_n\) nur zu \emph{einem} Ausdruck (3) führt, überblicken wir zugleich die Gesamtheit der Correspondenzen von gleichen Charakteren, d. i. vom gleichen Lösungssysteme \((\pi)\); hier bleibt eben nur noch die algebraische Function \(F\) der willkürlichen Wahl überlassen.

Als eine für unsere späteren Zwecke besonders wichtige Anwendung der eben gewonnenen Resultate soll endlich noch eine Formel entwickelt werden, welche die Anzahl \(\nu\) der Coincidenzen einer beliebigen Correspondenz in einer eigenartigen Weise ausdrückt. Bei den Wertigkeitscorrespondenzen war der Berechnung der Coincidenzenanzahl \(\nu\) der Umstand einigermassen hinderlich, dass die zur Minimalbasis gewählte Correspondenz, welche durch Nullsetzen der Function (4) entspringt, für die Coincidenz der Stellen \(x\), \(y\) identisch verschwindet. Nun könnte es ja auch bei den im vorigen Paragraphen für beliebiges \(t\) ausgewählten Correspondenzen \(K_1, \ldots, K_t\) eintreten, dass mit dem Punkte \(x\) regelmässig eine gewisse Anzahl der correspondierenden Punkte \(y_1, \ldots, y_p\) coincidieren. Dann aber werden wir nur die Constanten \(\pi_i\) in den definierenden Gleichungen (2) \Go{de-f-II-548}{p. 548} abzuändern brauchen, um die betreffende Correspondenz \(K_\varepsilon\) durch eine andere zu ersetzen, bei der die \(p\) correspondierenden Punkte \(y_r\) mit \(x\) im allgemeinen nicht zusammenfallen.

Sei jetzt \(K\) eine beliebige \(\alpha\)-\(\beta\)-deutige Correspondenz der \(F_n\), so \NFolio{II}{553}nehme man auch von dieser an, dass die \(\alpha\) zugeordneten Punkte \(y_r\) im allgemeinen nicht mit \(x\) zusammenfallen\Fn{Sollte dies nämlich vorkommen, so enthält \(K\) die identische Correspondenz in gewisser Multiplicität. Man entferne diese und beziehe die nachfolgende Überlegung auf die übrigbleibende Correspondenz.}. Schreiben wir dann im zugehörigen \(\Omega(x, y | \xi, \eta)\) unter geeigneter Auswahl \(\xi\), \(\eta\) sogleich \(x = y\), so entspringt in:
\[\Psi(x) = \Omega(x, x | \xi, \eta) = \frac{f(x, x) f(\xi, \eta)}{f(x, \eta) f(\xi, x)} \tag{5}\]
eine (transcendente) Function, deren Nullstellen auf \(F_n\) die Coincidenzstellen unserer \(\alpha\)-\(\beta\)-deutigen Correspondenz sind. Nennen wir also die Coincidenzenanzahl, wie bisher, \(\nu\), so wird zufolge (5) die Differenz \((\nu - \alpha - \beta)\) den Überschuss der Anzahl der Nullpunkte von \(\Psi(x)\) auf \(F_n\) über die Anzahl der Unstetigkeitspunkte bedeuten\Fn{Hierauf gründet sich eine ganz directe Berechnung der Anzahl \(\nu\), nämlich durch die Formel \[\nu - \alpha - \beta = \frac{1}{2i\pi} \int d \log \Psi(x),\] wieder in positivem Sinne über den gesamten Rand der zerschnittenen \(F_n\) integriert. Hr. \Name{Hurwitz} findet (l. c. p. 576) durch Ausführung dieser Integration für \(\nu\) die Formel: \[\nu = \alpha + \beta - (h_{11} + h_{22} + \cdots + h_{pp} + G_{11} + G_{22} + \cdots + G_{pp}), \tag{6}\] welche indessen im Texte nicht weiter zur Verwendung kommt. Man beachte insbesondere, wie sich unter diese ganz allgemeine Formel das Cayley-Brill'sche Correspondenzprincip (9) \Go{de-f-II-539}{p. 539} subsumiert.}.

Man bilde nunmehr diesen Überschuss \((\nu - \alpha - \beta)\) insbesondere für die \(t\) Correspondenzen \(K_\varepsilon\) der Minimalbasis und benenne denselben für die Correspondenz \(K_\varepsilon\) durch \(e_\varepsilon\). Es sind dann \(e_1\), \(e_2, \ldots, e_t\) gewisse \(t\) \emph{ganze} Zahlen, \emph{die mit der Auswahl der Minimalbasis eindeutig gegeben sind}\Fn{Zufolge der Formel (6) haben wir ganz einfach: \[- e = h_{11} + h_{22} + \cdots + h_{pp} + G_{11} + G_{22} + \cdots + G_{pp}. \tag{7}\]}. Um für die Correspondenz \(K\) die Anzahl \(\nu\) zu berechnen, gehe man auf die Darstellung (3) des zugehörigen \(\Omega(x, y | \xi, \eta)\) zurück. Zufolge ihrer Definition (1) kann auch die algebraische Function \(F\) für \(x = y\) nicht identisch verschwinden oder unendlich werden. Für die bei \(K\) eintretende Differenz \((\nu - \alpha - \beta)\) ergiebt sich daraufhin aus dem rechtsseitigen Ausdruck (3) der Betrag:
\[\varkappa_1 e_1 + \varkappa_2 e_2 + \cdots + \varkappa_t e_t.\]
Wir kommen damit zu dem nachfolgenden Gesetz: \emph{Die Coincidenzenanzahl \(\nu\) irgend einer beliebigen \(\alpha\)-\(\beta\)-deutigen algebraischen Correspondenz \(K\) auf der Fläche \(F_n\) ist durch die Formel:}
\NFolio{II}{554}\[\nu = \alpha + \beta + \varkappa_1 e_1 + \varkappa_2 e_2 + \cdots + \varkappa_t e_t \tag{8}\]
\emph{gegeben, wo \(\varkappa_1, \ldots, \varkappa_t\) die Charaktere von \(K\) in Bezug auf die Minimalbasis \([K_\varepsilon]\) sind, während \(e_1, \ldots, e_t\) gewisse \(t\) mit dieser Basis eindeutig bestimmte ganze Zahlen sind.} Wir haben die Gleichung (8), die wir hinfort als die \emph{Hurwitz'sche Correspondenzformel} citieren wollen, um so lieber abgeleitet, als wir späterhin bei den Classenzahlrelationen höherer Stufen immer wieder mit ihr zu thun haben werden: \emph{Es werden geradezu die rechten Seiten der Classenzahlrelationen die speciellen Erscheinungsformen des allgemeinen Ausdrucks \((8)\) im Gebiete der Modularcorrespondenzen vorstellen.}

Endlich bemerke man noch, wie sich die Formel (8) bei Übergang zu irgend einer anderen Minimalbasis \([K_\varepsilon]\) verhält (cf. \Go{de-f-II-546}{p. 546}). Dabei erfahren die \(e_1, \ldots, e_t\) eine gewisse ganzzahlige lineare homogene Substitution der Determinante 1: die Zahlen \(\varkappa_1, \ldots, \varkappa_t\) aber erfahren gerade genau die \emph{contragrediente} Substitution. Eben deshalb bleibt der Wert von \(\nu\) unverändert derselbe, wie es sein muss. Dass übrigens die Formel (8) auf Grund der früheren Ergebnisse eine Folge der unter dem Texte mitgeteilten Formeln (6) und (7) ist, wird man leicht überblicken.

\SecHead{\SecMark{2-6-2-s10}{§ 10. Bemerkungen über Riemann'sche Flächen mit eindeutigen Transformationen in sich}}{§ 10.}{Bemerkungen über Riemann'sche Flächen mit eindeutigen Transformationen in sich.}
Aus der Theorie der Modulfunctionen kennen wir zahlreiche Beispiele von Riemann'schen Flächen, welche eindeutige (rationale) Transformation\Sic{k294} in sich zulassen. Es ist sehr interessant, dass sich die Theorie solcher Flächen unter die allgemeine jetzt entworfene Correspondenztheorie subsumieren lässt: \emph{in der That ist ja die einzelne derartige Transformation einer Fläche in sich offenbar nichts anderes, als eine auf dieser \(F_n\) definierte \(1\)-\(1\)-deutige algebraische Correspondenz.} Einige auf diese Auffassung bezügliche Bemerkungen sollen hier noch angefügt werden\Fn{Übrigens verweisen wir wegen dieser besonderen Riemann'schen Flächen auf die inhaltreiche Arbeit von Hrn. \Name{Hurwitz}, \emph{Über diejenigen algebraischen Gebilde, welche eindeutige Transformationen in sich zulassen}, Göttinger Nachrichten vom 5. Febr. 1887 (abgedruckt in Bd. 32 der Math. Ann.), eine Abhandlung, in welcher auch für die allgemeine Correspondenztheorie neue wertvolle Ergebnisse gewonnen sind.}.

Für den Fall, dass die Fläche \(F_n\) \emph{das Geschlecht} \(p = 1\) hat, wurden bereits früher (\Go{de-f-II-240}{p. 240}) alle ihre eindeutigen Transformationen in sich selbst angegeben. War nicht gerade der Periodenquotient \NFolio{II}{555}\(\omega = i\) oder \(\omega = \varrho\), so stellte sich vermöge des Integrals \(u\) eine beliebige eindeutige Transformation der \(F_n\) in der Gestalt \(u' = \pm u + c\) dar; für \(\omega = i\) aber kamen noch die Transformationen \(u' = \pm iu + c\) hinzu, für \(\omega = \varrho\) aber \(u' = \varrho^{\pm 1} u + c\). Liegt somit weder der harmonische noch der äquianharmonische Fall (d. i. \(\omega = i\) bez. \(\varrho\)) vor, so stellt eine Transformation der \(F_n\) in sich offenbar eine 1-1-deutige Wertigkeitscorrespondenz mit der besonderen Wertigkeit \(w = -1\) bez. \(w = +1\) vor; die Cayley-Brill'sche Correspondenzformel liefert dann für die Anzahl der Fixpunkte \(\nu = 0\) bez. \(\nu = 4\), in Übereinstimmung mit früher bereits erhaltenen Resultaten. Sollen wir eine \emph{singuläre} 1-1-deutige Correspondenz haben, so kann dies nur für \(\omega = \varrho\) oder \(\omega = i\) der Fall sein; dass die hierher gehörenden Flächen im Sinne unserer früheren Untersuchungen (cf. \Go{de-f-II-177}{p. 177} ff.) als \emph{singuläre} Gebilde zu den Determinanten \(D = -3\) und \(D = -4\) gehören, ist uns seit lange bekannt\Fn{Wir haben hier mit dem niedersten Specialfall (\(p = 1\)) eines von Hrn. \Name{Hurwitz} für beliebiges \(p\) aufgestellten Satzes zu thun; siehe die Schlussresultate in Artikel 4 der eben genannten Hurwitz'schen Abhandlung.}.

Für beliebiges \(p\) verweilen wir einen Augenblick bei den \(p\) Integralrelationen (2) \Go{de-f-II-525}{p. 525}, welche wir der einzelnen Correspondenz, also hier der einzelnen Transformation der \(F_n\) in sich zugeordnet fanden. Das Besondere ist, dass sich jetzt die linksseitigen Summen je nur auf ein einzelnes Glied reducieren. Gehen wir noch durch Differentiation zu den Formen \(\varphi\) unseres Gebildes \(F_n\) über, so liefern die Integralrelationen:
\[\varphi_i' = \pi_{i1}\varphi_1 + \pi_{i2}\varphi_2 + \cdots + \pi_{ip}\varphi_p, \quad (i = 1, 2, \cdots, p). \tag{1}\]
Wir sind also genau zu dem schon in Bd. I \Go{de-f-I-604}{p. 604} formulierten Ansatze zurückgekommen.

Eine erste Angabe über das Auftreten von Gebilden mit eindeutigen Transformationen in sich gewinnen wir durch nachfolgende Überlegung: Sei \(p > 2\) und lasse die Fläche \(F_n\) wenigstens eine von der Identität verschiedene Transformation in sich zu. Man nehme hierbei an, dass \(F_n\) \emph{nicht} eine singuläre Fläche sei; die fragliche Transformation liefert dann also eine 1-1-deutige Wertigkeitscorrespondenz. Die Formeln (1) liefern jetzt zufolge (1) \Go{de-f-II-535}{p. 535} im speciellen \(\varphi_i' = - w\varphi_i\), und da auch die inverse Correspondenz die Wertigkeit \(w\) aufweist, so ist \(w = +1\) oder \(w = -1\). Man untersuche nun die zugehörige algebraische Function (3) \Go{de-f-II-536}{p. 536} etwa in Abhängigkeit von \(y\); in beiden Fällen \(w = \pm 1\) erweist sie sich sofort als eine \emph{zweiwertige} algebraische Function der Fläche. Daher das gleichfalls von \Name{Hurwitz} aufgefundene \NFolio{II}{556}Resultat: \emph{Ein Gebilde \(F_n\), welches eine von der Identität verschiedene eindeutige Transformation in sich zulässt, ist entweder hyperelliptisch oder (im Sinne der oben verabredeten Terminologie) singulär.}

Von den regulären Flächen \(F_n\) der Modultheorie waren nur zwei hyperelliptisch, und nur diejenigen der sechsten Classe, d. i. die von der Verzweigung (2, 3, 6) lieferten Gebilde \(p = 1\), während \(p = 0\) nur in den niederen Fällen \(n = 2,\penalty300  3,\penalty300  4,\penalty300  5\) eintrat. In der übrigbleibenden unbegrenzten Mannigfaltigkeit unserer früheren regulären Flächen \(F_n\), die stets eine grosse Reihe eindeutiger Transformationen in sich zuliessen, haben wir somit lauter Beispiele singulärer Gebilde vor uns --- diese Benennung genau in dem Sinne verstanden, welchen wir \Go{de-f-II-532}{p. 532} dafür verabredeten.

\clearpage
\UnitStart{2-6-3}{3}{VI, 3. Theorie der Integrale erster Gattung bei den Congruenzgruppen von Primzahlstufe}{4}
\NFolio{II}{557}\ChapNo{Drittes Kapitel.}\ChapTitle{Theorie der Integrale erster Gattung bei den Congruenzgruppen von Primzahlstufe.}
Die allgemeine Hurwitz'sche Correspondenztheorie gründete sich in erster Linie auf den Gebrauch der Integrale erster Gattung. Indem wir also diese Theorie ins einzelne für die Flächen \(F_\mu\) der Congruenzgruppen und die auf ihnen existierenden Modularcorrespondenzen durchführen wollen, werden wir hier vorab \emph{den zu den Congruenzgruppen gehörenden Integralen erster Gattung} ein besonderes Kapitel widmen müssen. Dabei ist unser wesentlichster Zielpunkt, möglichst übersichtliche \emph{Reihenentwicklungen nach Potenzen von \(r\)} für diese Integrale zu gewinnen. Unsere Betrachtungen sollen auf Primzahlstufen eingeschränkt bleiben, abgesehen freilich von den allerniedersten zusammengesetzten Stufenzahlen 6, 8, 9, 10. Wir benutzen übrigens zu Beginn des Kapitels die Gelegenheit zu einigen allgemeineren Betrachtungen darüber, wie sich die Theorie der Modulformen in das allgemeine formentheoretische Schema des vorletzten Kapitels einordnet. Hierbei wird vor allen Dingen eine \emph{Basis des Teilungspolygons} aufzustellen sein, von welcher wir späterhin einen wichtigen Gebrauch zu machen haben.

Bereits in I \Go{de-f-I-583}{p. 583} haben wir die Integrale erster Gattung \(j\) einer Fläche \(F_\mu\) in das ursprüngliche Polygon \(F_\mu\) übertragen; wir erhielten da \emph{eindeutige} Functionen \(j(\omega)\) von \(\omega\), die wir „transcendente“ Modulfunctionen nannten. Auch führten wir a. a. O. (unter dem Texte) bereits an, dass Hurwitz und Poincaré ungefähr gleichzeitig die Untersuchung der Functionen \(j(\omega)\) unternommen hatten; aber während Poincaré's bezügliche Betrachtungen sogleich die Wendung auf die allgemeinen automorphen Functionen genommen haben, gebührt das Verdienst, eine sehr weit durchgebildete Theorie der Integrale erster Gattung für die Congruenzgruppen geschaffen zu haben, durchaus Hrn. \Name{Hurwitz} allein. Wir werden weiter unter\Sic{k295} die einzelnen hier in Betracht kommenden Abhandlungen namhaft machen; indessen muss sogleich noch angeführt werden, dass der Herausgeber ausser diesen \NFolio{II}{558}Abhandlungen Hrn. \Name{Hurwitz} noch eine ausführliche briefliche Darlegung verdankt, welche einige Eigenschaften der Integrale \(j(\omega)\) von Primzahlstufe \(q\) betrifft. Die dieser Quelle entstammenden Entwicklungen sollen im folgenden noch genauer als solche gekennzeichnet werden. Die ausführliche Durchbildung der Hurwitz'schen Gedanken in der Form, wie sie das vorliegende Kapitel darstellt, rührt vom \Sp{Herausgeber} her.

\SecHead{\SecMark{2-6-3-s1}{§ 1. Die Formentheorie einer Fläche Fμ auf Grundlage der ω₁, ω₂}}{§ 1.}{Die Formentheorie einer Fläche \(F_\mu\) auf Grundlage der \(\omega_1\), \(\omega_2\).}
Im vorletzten Kapitel brachten wir schon gelegentlich (\Go{de-f-II-484}{p. 484}) für die speciellen Flächen \(F_\mu\) unserer früheren Untersuchungen diejenige Formentheorie in Vorschlag, welche sich auf \(\omega_1\), \(\omega_2\) als unabhängige Variabelen gründet. Der wesentliche Unterschied der hiermit gemeinten Formentheorie gegen die im vorletzten Kapitel auf \(z_1\), \(z_2\) basierte ist der, dass \(\omega_1\), \(\omega_2\) bei geschlossenen Wegen auf \(F_\mu\), allgemein zu reden, nicht in ihre Anfangswerte übergehen, sondern vielmehr in Werte \(\omega_1'\), \(\omega_2'\), die aus \(\omega_1\), \(\omega_2\) vermöge einer homogenen Modulsubstitution hervorgehen; die \(\omega_1\), \(\omega_2\) sind also \emph{vieldeutige} Formen auf der Riemann'schen Fläche \(F_\mu\)\Fn{Es steht gar nichts im Wege, gerade so gut wie \(z\) oder \(\omega\) jede andere Function der Fläche in der Art des Textes zur Grundlage einer Formentheorie zu wählen; nur wird man im allgemeinen nicht so einfache Verhältnisse antreffen, wie bei \(z\) oder \(\omega\).}.

Wenn wir vorhin, für den Zweck der Formentheorie \(z_1\), \(z_2\), das algebraische Gebilde auf eine über die Ebene von \(z = z_1 : z_2\) gelagerte Riemann'sche Fläche bezogen, so würde der letzteren hier die zugehörige Riemann'sche Fläche über der Ebene der Variabelen \(\omega = \omega_1 : \omega_2\) entsprechen. Man bemerke, \emph{dass wir die so gemeinte Riemann'sche Fläche direct im ursprünglichen Polygon \(F_\mu\) der \(\omega\)-Halbebene vor Augen haben.} Inzwischen ist es doch weiterhin für die Ausdrucksweise zumeist bequemer, an die im Raume geschlossene Fläche \(F_\mu\) mit ihrer Einteilung in \(2\mu\) Dreiecke zu knüpfen.

Die auf \(\omega_1\), \(\omega_2\) gegründete Formentheorie der \(F_\mu\) ist nun bereits in einer Reihe zerstreuter Entwicklungen der früheren Kapitel enthalten, und wir brauchen hier kaum mehr als zu recapitulieren, um den vollen Zusammenschluss mit den allgemeinen Gesichtspunkten des vorletzten Kapitels zu gewinnen.

Um etwa mit dem in Bd. I häufig verwendeten \emph{Differentiationsprocess} zu beginnen, so haben wir in:
\[d\widetilde{\omega} = \omega_1 d\omega_2 - \omega_2 d\omega_1 \tag{1}\] \NFolio{II}{559}\emph{ein Differential der Fläche \(F_\mu\),} welches an Stelle des in der allgemeinen Theorie (\Go{de-f-II-493}{p. 493}) gebrauchten Differentials \(d\zeta\) tritt; \(d\widetilde{\omega}\) bleibt, wie man sofort bestätigt, gegenüber den homogenen Modulsubstitutionen unverändert, \emph{so dass wir es hier mit einem auf der Fläche eindeutigen Differential zu thun haben.} Dieses Differential \(d\widetilde{\omega}\) ist zufolge seiner Gestalt \(-\omega_2^2 d\omega\) auf der \(F_\mu\), abgesehen vielleicht von den Punkten \(a\), \(b\), \(c\), allenthalben endlich und von Null verschieden (in dem \Go{de-f-II-493}{p. 493} erläuterten Sinne). Das gleiche Verhalten zeigt \(d\widetilde{\omega}\) in solchen Punkten \(a\), \(b\), die von vier bez. sechs Dreiecken umlagert sind; dagegen wird \(d\widetilde{\omega}\) in Ausnahmepunkten \(a\) und \(b\) im Grade \(\frac{1}{2}\) bez. \(\frac{2}{3}\) unendlich. Um schliesslich \(d\widetilde{\omega}\) in einem Punkte \(c\) zu untersuchen, so beziehen wir \(F_\mu\) derart auf die \(\omega\)-Halbebene, dass der betreffende Punkt \(c\) die Spitze \(\omega = i\infty\) liefert. Man hat alsdann:
\[d\widetilde{\omega} = \frac{i\omega_2^2}{2\pi} \cdot \frac{dr}{r}, \tag{2}\]
während die Umgebung der fraglichen Stelle \(c\) von \(F_\mu\) vermöge \(r^{\frac{1}{n}}\) auf ein \emph{einfach} bedecktes Stück der Ebene von \(r^{\frac{1}{n}}\) abgebildet wird. Nach den früheren Sätzen ergiebt sich daraus das besonders wichtige Resultat, \emph{dass \(d\widetilde{\omega}\) in jedem Punkte \(c\) von \(F_\mu\) einfach unendlich wird;} doch ist bei dieser Aussage in dem schon in I \Go{de-f-I-694}{p. 694} angegebenen Sinne von jenem Nullpunkt abgesehen, der durch das Verschwinden von \(\omega_2\) an der fraglichen Stelle von \(F_\mu\) involviert ist\Fn{Nebenher gedenken wir jener besonderen Flächen \(F_\mu\), die keine Ausnahmepunkte \(a\), \(b\) aufweisen, und bei denen in allen Punkten \(c\) die gleiche Anzahl von, sagen wir, \(2n\) Dreiecken zusammenhängen. Auf einer solchen \(F_\mu\) ist \(\sqrt[n]{\Delta}\) eine \emph{ganze} Form, die auf \(F_n\)\Sic{k296} gerade genau in derselben Weise verschwindet, wie \(d\widetilde{\omega}\) unendlich wird. Man hat demnach in: \[d\widetilde{\omega} = (\omega_1 d\omega_2 - \omega_2 d\omega_1) \sqrt[n]{\Delta} \tag{3}\] ein Differential der \(F_\mu\), freilich von der gebrochenen Ordnung \(\frac{2n - 12}{n}\), das auf der ganzen Fläche endlich und von Null verschieden ist.}.

An das Differential \(d\widetilde{\omega}\) knüpfen wir sogleich die Betrachtung der zur \(F_\mu\) (resp. zu \(\omega_1\), \(\omega_2\)) gehörenden \emph{Primform, als einer von zwei Stellen, \(\omega\) und \(\omega'\), abhängenden transcendenten eindeutigen Modulform jeweils erster Dimension in beiden Variabelenreihen.} Der Übergang von der unter (8) \Go{de-f-II-505}{p. 505} gegebenen Gestalt zu der hiermit gemeinten Primform ist leicht zu bewerkstelligen; es erscheint ganz einfach das damalige Differential \(d\zeta\) durch \(d\widetilde{\omega}\) ersetzt, und wir schreiben des genaueren:
\[P(\omega, \omega') = \sqrt{- d\widetilde{\omega} \cdot d\widetilde{\omega}' \cdot e^{-\Pi_{\omega, \omega'}^{\omega + d\omega, \omega' + d\omega'}}}, \text{ lim. } d\omega = 0, d\omega' = 0. \tag{4}\] \NFolio{II}{560}Ohne weiteres aber folgen die Ergebnisse: Die Form \(P(\omega, \omega')\) verschwindet auf \(F_\mu\) einfach, falls die beiden Stellen \(\omega\), \(\omega'\) auf der Fläche coincidieren; sie wird auf \(F_\mu\) unendlich in den Ordnungen \(\frac{1}{2}\), \(\frac{1}{3}\), \(\frac{1}{4}\) in den Punkten \(c\) bez. den Ausnahmepunkten \(b\) und \(a\). Das Periodenverhalten von \(P(\omega, \omega')\) ist aber dasselbe geblieben, wie für die ursprüngliche Gestalt \(P(x, y)\) der Primform.

Was wir unter den \emph{algebraischen Formen} der \(F_\mu\) zu verstehen haben, und insbesondere unter den \emph{ganzen} algebraischen Formen, brauchen wir hier nicht nochmals zu erörtern; speciell über die letzteren vergl. man die Betrachtungen \Go{de-f-II-362}{p. 362} ff. Für die Congruenzgruppen insbesondere kennen wir eine grosse Menge ganzer Formen vom vorigen Abschnitt her; die Teilwerte \(\wp_{\lambda\mu}\), \(\wp_{\lambda\mu}'\), sowie die Moduln \(\mathsf{A}\), \(\mathsf{B}\), \(z_\alpha\), \(y_\alpha\) gehören hierher. Bei der allgemeinen Untersuchung \Go{de-f-II-362}{p. 362} u. f. hatten wir übrigens neben \emph{absolut} zur \(F_\mu\) gehörenden Modulformen auch solche in Betracht zu ziehen, welche bei geschlossenen Wegen constante Factoren (Einheitswurzeln) annehmen; wir wollen gleich festsetzen, dass sich unsere zunächst folgenden Betrachtungen ganz allein mit solchen Formen befassen sollen, welche im absoluten Sinne zur \(F_\mu\) gehören.

Diejenigen Gedankenentwicklungen, welche auf die Gewinnung einer \emph{Basis} für die ganzen Modulformen einer \(\Gamma_\mu\) abzielen, haben wir bei unseren früheren Untersuchungen niemals verfolgt. Wir müssten dabei, zumal wenn es sich um eine Minimalbasis handeln soll, \(\mu\) ganze Modulformen \(G_1(\omega_1, \omega_2)\), \(G_2(\omega_1, \omega_2), \ldots\) der \(\Gamma_\mu\) ausfindig machen, in denen sich jede ganze Modulform der \(\Gamma_\mu\) in der Gestalt:
\[g_1 G_1 + g_2 G_2 + \cdots + g_\mu G_\mu\]
mit Hülfe ganzer Formen \emph{erster} Stufe \(g_1\), \(g_2 \ldots\) darstellen lässt. Aber es sollen hier nur für eine specielle Gattung von Flächen \(F_\mu\) zugehörige Basen construiert werden, wobei wir übrigens gar keinen Nachdruck darauf legen, auch wirklich Minimalbasen zu erhalten. Wir wollen nämlich eine \emph{Basis des Teilungspolygons \(F_{\frac{1}{2}\varphi\psi}\)} bilden, und zwar der Einfachheit halber gleich für den Fall einer \emph{Primzahlstufe \(q\).} Wenn wir uns hierbei noch auf die Darstellung ganzer Modulformen von \emph{gerader} Dimension beschränken wollen, so haben wir die specielle Teilungsgleichung der \(\wp\)-Function:
\[\wp^{\frac{q^2 - 1}{2}} + a g_2 \wp^{\frac{q^2 - 5}{2}} + b g_3 \wp^{\frac{q^2 - 7}{2}} + c g_2^2 \wp^{\frac{q^2 - 9}{2}} + \cdots = 0 \tag{5}\]
zum unmittelbaren Gebrauch zur Hand. Unter den Wurzeln von (5) gehören aber im ganzen die \(\frac{q - 1}{2}\) Teilwerte \(\wp_{0,1}\), \(\wp_{0,2}\), \(\wp_{0,3}, \ldots\) zum \NFolio{II}{561}Teilungspolygon \(F_{\frac{q^2 - 1}{2}}\), wenn wir an der früher verabredeten Einlagerung desselben in die Dreiecksteilung der \(\omega\)-Halbebene festhalten sollen (\Go{de-f-II-20}{p. 20}). Dass hier übrigens nicht nur eine, sondern gleich \(\frac{1}{2}(q - 1)\) Wurzeln von (5) zum Teilungspolygone gehören, entspricht dem Umstande, dass das fragliche Polygon durch \(\frac{1}{2}(q - 1)\) eine cyclische Gruppe bildende Transformationen in sich übergeht.

Indem man jetzt die Zahl \(\mu\) unter \(1,\penalty300  2,\penalty300  \ldots,\penalty300  \frac{1}{2}(q - 1)\) beliebig auswählt, hat man nach den allgemeinen Erörterungen von \Go{de-f-II-490}{p. 490} ff. in
\[\left[ 1, \wp_{0,\mu}, \wp_{0,\mu}^2, \cdots, \wp_{0,\mu}^{\frac{q^2 - 3}{2}} \right] \tag{6}\]
eine Basis des Teilungspolygons. Die Discriminante dieser Basis, die wir in der Folge stets durch \(D_\wp\) bezeichnen wollen, ist gegeben durch:
\[D_\wp = \left\{ \prod (\wp_{\varkappa,\lambda} - \wp_{\varkappa',\lambda'}) \right\}^2, \tag{7}\]
wobei sich in bekannter Weise das Product auf alle Differenzen zweier verschiedener Wurzeln von (5) bezieht. Die Discriminante (7) ist eine ganze Modulform erster Stufe. Aber dieselbe kann nur in der Spitze \(\omega = i\infty\) des Ausgangsdreiecks verschwinden; denn wir berechnen aus (7) \Go{de-f-II-276}{p. 276} sofort:
\[\wp_{\varkappa,\lambda} - \wp_{\varkappa',\lambda'} = - \frac{\sigma_{\varkappa - \varkappa', \lambda - \lambda'} \sigma_{\varkappa + \varkappa', \lambda + \lambda'}}{\sigma_{\varkappa,\lambda}^2 \sigma_{\varkappa',\lambda'}^2},\]
und die \(\sigma\)-Teilwerte sind abgesehen von den Polygonspitzen allenthalben endlich und von Null verschieden. Bei dieser Sachlage ist \(D_\wp\) bis auf einen numerischen Factor, den wir vernachlässigen, nach einer früher oft vollzogenen Schlussweise \emph{mit einer Potenz der Discriminante erster Stufe \(\Delta(\omega_1, \omega_2)\) identisch,} und zwar lesen wir aus der Dimension der rechten Seite von (7) ab:
\[D_\wp = \Delta^{\frac{(q^2 - 1)(q^2 - 3)}{24}}. \tag{8}\]

In dem Zutreffen der Gleichung (8) hat man einen besonders einfachen Zug der Teilungsgleichung (5) zu sehen. Aber es sei sogleich bemerkt, dass die Basis (6) noch keineswegs eine Minimalbasis des Teilungspolygons ist, insofern wir z. B. jeden anderen Teilwert \(\wp_{0,\mu'}\) noch keineswegs in der Basis (6) mit Hülfe \emph{ganzer} Coefficienten erster Stufe darstellen können. Wir unterlassen jedoch, die zur Bildung einer Minimalbasis führende Recursionsrechnung hier wirklich zu entwickeln, begnügen uns vielmehr mit dem bisher erreichten Resultat: \emph{Jede ganze Modulform \(-2\nu^{\text{ter}}\) Dimension des Teilungspolygons ist in der Gestalt darstellbar:}
\NFolio{II}{562}\[\frac{g_k + g_{k-2} \wp_{0\mu} + g_{k-4} \wp_{0\mu}^2 + \cdots + g_{k-q^2+3} \wp_{0\mu}^{\frac{q^2 - 3}{2}}}{D_\wp}, \tag{9}\]
\emph{wobei \(g_l\) eine ganze Modulform erster Stufe der Dimension \(-l\) ist, während \(k\) durch die Gleichung gegeben ist:}
\[k = 2\nu + \frac{(q^2 - 1)(q^2 - 3)}{2}. \tag{10}\]

Umgekehrt ist natürlich keineswegs jede Form (9) eine ganze Modulform des Teilungspolygons; wir werden uns vielmehr späterhin mit der Aufgabe zu beschäftigen haben, aus allen Ausdrücken (9) die ganzen Modulformen auszusondern.

\SecHead{\SecMark{2-6-3-s2}{§ 2. Von den Modulformen erster und dritter Gattung insbesondere. Vorläufige Auswahl der Integrale j bei einer Primzahlstufe q}}{§ 2.}{Von den Modulformen erster und dritter Gattung insbesondere. Vorläufige Auswahl der Integrale \(j\) bei einer Primzahlstufe \(q\).}
Von den Integralen einer Fläche \(F_\mu\) werden diejenigen der ersten und zweiten Gattung beim Rückgang zur \(\omega\)-Halbebene \emph{eindeutige} Functionen von \(\omega\) (cf. I \Go{de-f-I-582}{p. 582} ff.); bei einem Integrale dritter Gattung aber gilt das Gleiche nur dann, wenn seine logarithmischen Unstetigkeitspunkte nur in den Spitzen des Polygons \(F_\mu\) gelegen sind. Das Differential irgend eines Integrals der \(F_\mu\), durch \(d\widetilde{\omega}\) dividiert, liefert eine algebraische Form \((-2)^{\text{ter}}\) Dimension in \(\omega_1\), \(\omega_2\), und wir haben jetzt vor allem zu untersuchen, wann diese Modulform eine \emph{ganze} wird. Man überblickt leicht, \emph{dass dies stets der Fall ist, wenn wir ein Integral erster Gattung \(j\) oder ein solches Integral dritter Gattung \(Q\) differenzierten, das nur logarithmische, in den Polygonspitzen gelegene, Unstetigkeitspunkte aufweist.} Für die Integrale \(j\) ist dies sofort evident; ist aber \(Q\) ein Integral dritter Gattung von der bezeichneten Art, so beziehe man die Fläche \(F_\mu\) derart auf die \(\omega\)-Halbebene, dass ein gerade betrachteter Unstetigkeitspunkt \(c\) nach der Spitze \(\omega = i\infty\) zu liegen kommt. Da wird alsdann:
\[\frac{dQ}{d\widetilde{\omega}} = \frac{d}{d\widetilde{\omega}} (c \log r) = \frac{2c\pi}{i\omega_2^2},\]
und also bleibt die Ableitung von \(Q\) an der Stelle \(c\) im Sinne des \Go{de-f-II-559}{p. 559} verabredeten Sprachgebrauches endlich. \emph{Hiermit sind zugleich die Integrale der geforderten Eigenschaft erschöpft.}

Man führe jetzt die Bezeichnung ein:
\[\varphi(\omega_1, \omega_2) = \frac{dj}{d\widetilde{\omega}}, \quad \Psi(\omega_1, \omega_2) = \frac{dQ}{d\widetilde{\omega}} \tag{1}\]
und benenne \(\varphi\) und \(\Psi\) kurz als \emph{Formen erster und dritter Gattung der} \NFolio{II}{563}\emph{Fläche \(F_\mu\).} Dieselben sind ganze Formen \((-2)^{\text{ter}}\) Dimension der \(F_\mu\), \emph{und es wird insbesondere eine Form erster Gattung in jedem Punkte \(c\) mindestens in der Ordnung \(1\) verschwinden,} da \(d\widetilde{\omega}\) nach \Go{de-f-II-559}{p. 559} an einer solchen Stelle der Fläche in dieser Ordnung unendlich wird.

Diese Sätze sind sofort auch der Umkehrung fähig: \emph{Jede ganze Form der \(F_\mu\) von der Dimension \(-2\), die wenigstens in einer Spitze \(c\) von Null verschieden ist, ist eine Form dritter Gattung \(\Psi(\omega_1, \omega_2)\);} sie wird dann aber wenigstens noch in \emph{einer} weiteren Spitze \(c\) von Null verschieden sein, wie man aus der Grundeigenschaft der Integrale dritter Gattung folgert, mindestens zwei logarithmische Unstetigkeitspunkte zu besitzen. \emph{Ist aber eine ganze Form \((-2)^{\text{ter}}\) Dimension in allen Punkten \(c\) gleich Null, so stellt sie eine Form erster Gattung \(\varphi(\omega_1, \omega_2)\) vor.} Die Beweise dieser Behauptungen ergeben sich einfach dadurch, dass man in:
\[j = \int \varphi(\omega_1, \omega_2) d\widetilde{\omega}, \quad Q = \int \Psi(\omega_1, \omega_2) d\widetilde{\omega} \tag{2}\]
Integrale erster und dritter Gattung der \(F_\mu\) erkennt.

Zu den Formen dritter Gattung gehören vor allem die \emph{Teilwerte \(\wp_{\lambda\mu}\) der \(\wp\)-Function,} so dass wir in:
\[Q = \int \wp_{\lambda\mu} d\widetilde{\omega} \tag{3}\]
eine ganze Reihe von Integralen dritter Gattung von der oben bezeichneten speciellen Art haben; ist \(n\) der Teilungsgrad der \(\wp_{\lambda\mu}\), so wird natürlich die zugehörige Fläche \(F_\mu\) der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe entsprechen. --- Für ungerade \(n\) liefern die \(\frac{n - 1}{2}\) \emph{Moduln \(z_\alpha\)} eines einzelnen Systems in:
\[j = \int z_\alpha d\widetilde{\omega} \tag{4}\]
ebenso viele Integrale erster Gattung; aber für die Stufe dieser Integrale und also für die Bestimmung der zugehörigen Fläche \(F_\mu\) sind hier immer die zahlreichen Fallunterscheidungen massgeblich, welche seinerzeit (im zweiten und dritten Kap. des vorigen Abschn.) betreffs der Stufe der \(z_\alpha\) zu treffen waren. Bei geradem \(n\) liefert jedes einzelne \(z_\alpha\)-System \(\frac{n + 2}{2}\) Integrale erster Gattung \(j\) der Gestalt (4), die entweder der \(2n^{\text{ten}}\) oder \(4n^{\text{ten}}\) Stufe angehören. --- Letzten Endes haben wir zur Bildung von Integralen dritter und erster Gattung auch noch \emph{die ganzen Formen \((-1)^{\text{ter}}\) Dimension} \(\mathsf{A}_\alpha\), \(\mathsf{B}_\alpha\) zur Hand. Zweigliedrige Verbindungen irgend welcher Moduln dieser Art liefern in:
\[\int \mathsf{A}_\alpha \mathsf{A}_\beta d\widetilde{\omega}, \quad \int \mathsf{A}_\alpha \mathsf{B}_\beta d\widetilde{\omega}, \cdots \tag{5}\]
stets Integrale dritter oder erster Gattung. Was im Einzelfalle vorliegt, \NFolio{II}{564}wird man nach den entwickelten Regeln immer leicht entscheiden können.~---

Wir wenden uns nun gleich zu den Integralen \(j\) einer beliebigen \emph{Primzahlstufe \(q\),} deren Anzahl gleich dem Geschlechte:
\[p = \frac{(q + 2)(q - 3)(q - 5)}{24} \tag{6}\]
der Hauptcongruenzgruppe \(q^{\text{ter}}\) Stufe ist. Für die Anordnung dieser \(p\) Integrale \(j\) soll hier zuvörderst ein zweckmässiges Schema verabredet werden. Zu diesem Ende sei \(j(\omega)\) irgend ein Integral erster Gattung \(q^{\text{ter}}\) Stufe; man bilde alsdann vermöge der \(q^{\text{ten}}\) Einheitswurzel \(\varepsilon = e^{\frac{2i\pi}{q}}\) das neue Integral erster Gattung \(q^{\text{ter}}\) Stufe:
\[j(\omega | k) = \sum_{\nu=0}^{q-1} \varepsilon^{-k\nu} j(\omega + \nu), \tag{7}\]
wobei \(k\) irgend eine ganze Zahl aus der Reihe \(0,\penalty300  1,\penalty300  \ldots,\penalty300  q - 1\) sein soll. Indem wir \(k\) der Reihe nach mit diesen \(q\) Zahlen identificieren, ergiebt sich durch Inversion von (7) für das ursprünglich vorgelegte Integral \(j(\omega)\) der Ausdruck:
\[j(\omega) = q^{-1} [j(\omega | 0) + j(\omega | 1) + \cdots + j(\omega | q - 1)]. \tag{8}\]
Das Integral \(j(\omega | k)\) zeigt aber bei Ausübung der Substitution \(S\) das Verhalten:
\[j(\omega + 1 | k) = \varepsilon^k j(\omega | k). \tag{9}\]
\emph{Es lassen sich demgemäss alle \(p\) linear-unabhängigen Integrale \(j\) der \(q^{\text{ten}}\) Stufe so auswählen, dass das einzelne unter ihnen sich gegenüber der Operation \(S\) bis auf eine multiplicative \(n^{\text{te}}\)\Sic{k297} Einheitswurzel reproduciert.}

Man nehme nun diejenigen Integrale \(j\) vorweg, welche sich gegenüber \(S\) überhaupt nicht mehr ändern. Es werden dies die \emph{Integrale erster Gattung des Teilungspolygons \(F_{\frac{q^2 - 1}{2}}\)} sein, und da sich das Geschlecht des letzteren nach den früheren Regeln leicht zu:
\[\varkappa = \frac{(q - 5)(q - 7)}{24} \tag{10}\]
bestimmt, \emph{so haben wir an erster Stelle im ganzen \(\varkappa\) Integrale:}
\[j_1(\omega | 0), j_2(\omega | 0), \cdots, j_\varkappa(\omega | 0), \tag{11}\]
\emph{die gegenüber der Substitution \(S\) unveränderlich sind.} Hierher gehören natürlich auch die im letzten Kapitel des vorigen Abschnitts (\Go{de-f-II-449}{p. 449} ff.) häufig benutzten Integrale \(j\) des Transformationspolygons \(F_{q+1}\).

Für die noch übrig bleibenden \((q - 1)\) Zahlwerte \(k = 1, \cdots, q - 1\) unterscheiden wir, ob in \(k\) ein quadratischer Rest oder Nichtrest von \(q\) \NFolio{II}{565}vorliegt; dabei mögen wir die \(\frac{q - 1}{2}\) Reste generell durch \(\alpha\), die Nichtreste ebenso durch \(\beta\) bezeichnen. Bei einem gerade ausgewählten System von \(p\) Integralen der Art (9) mögen nun zu einem besonderen Reste \(k = \alpha\) insgesamt die \(\lambda\) linear-unabhängigen Integrale:
\[j_1(\omega | \alpha), j_2(\omega | \alpha), \cdots, j_\lambda(\omega | \alpha) \tag{12}\]
gehören. Wir verstehen dann unter \(g\) eine primitive Wurzel der Primzahl \(q\) und wählen eine der Bedingung:
\[U \equiv \frac{g\omega}{g^{-1}} \equiv g^2 \omega, \Mod{q} \tag{13}\]
genügende Modulsubstitution aus, um vermöge derselben die \(\lambda\) Integrale (12) zu transformieren. Da \(USU^{-1} \equiv S^{g^2} (\text{mod } q)\) zutrifft, so wird das einzelne Integral \(j_i(U(\omega) | \alpha)\) gegenüber der Substitution \(S\) die Einheitswurzel \(\varepsilon^{g^2 \alpha}\) annehmen; im Sinne der in (7) und (9) eingeführten Bezeichnung wird also zu setzen sein:
\[j_i(U^\nu(\omega) | \alpha) = j_i(\omega | g^{2\nu} \alpha). \tag{14}\]
Die Substitution \(U\) ist aber, mod. \(q\) genommen, von der Periode \(\frac{q - 1}{2}\); indem man somit in (14) für \(\nu\) der Reihe nach die Werte \(0,\penalty300  1,\penalty300  \cdots,\penalty300  \frac{q - 3}{2}\) nimmt, entspringen von (12) aus \(\frac{q - 1}{2}\) Reihen zu je \(\lambda\) Integralen, deren einzelne je einem der \(\frac{q - 1}{2}\) Reste \(\alpha\) zugehört. Da hierbei hinsichtlich des anfänglich ausgewählten \(\alpha\) keinerlei beschränkende Voraussetzung gemacht wurde, so ist zugleich evident, \emph{dass für jeden Rest \(\alpha\) gerade \(\lambda\) und nur \(\lambda\) linear-unabhängige Integrale \(j(\omega | \alpha)\) eintreten.}

Für die Nichtreste \(k = \beta\) gestaltet sich die Überlegung genau so. Haben wir für einen ersten Nichtrest insgesamt die \(\mu\) linear-unabhängigen Integrale:
\[j_1(\omega | \beta), j_2(\omega | \beta), \ldots, j_\mu(\omega | \beta), \tag{15}\]
\emph{so werden wir überhaupt für jeden Nichtrest \(\beta\) genau \(\mu\) unabhängige Integrale \(j\) finden und nicht mehr.} In diesem Sinne haben wir nur noch der Gleichung (14) die nachfolgende anzureihen:
\[j_i(U^\nu(\omega) | \beta) = j_i(\omega) | g^{2\nu} \beta).\text{\Sic{k298}} \tag{16}\]

Über die jetzt betrachteten
\[\varkappa + (\lambda + \mu) \cdot \frac{q - 1}{2}\]
Integrale \(j\) hinaus werden weitere unabhängige Integrale \(j\) der \(q^{\text{ten}}\) Stufe nicht mehr existieren können. Aber man beachte umgekehrt, \NFolio{II}{566}\emph{dass eine lineare Relation zwischen jenen aufgezählten Integralen nicht bestehen kann.} Eine derartige Relation würde sich nämlich sogleich in eine Anzahl weiterer Relationen spalten lassen, in deren einzelner nur solche Integrale \(j\) vorkommen, welche gegenüber \(S\) das gleiche Verhalten zeigen. Derartige Relationen kommen aber sicher nicht vor; denn die \(\lambda\) Integrale der einzelnen Reihe (12), sowie die \(\mu\) Integrale der einzelnen Reihe (15) sind linear-unabhängig, und ein Gleiches gilt endlich auch von den \(\varkappa\) Integralen \(j(\omega | 0)\) des Teilungspolygons. Bei dieser Sachlage gelten also die Formeln:
\[p = \varkappa + (\lambda + \mu) \frac{q - 1}{2} = \frac{(q + 2)(q - 3)(q - 5)}{24}, \quad \varkappa = \frac{(q - 5)(q - 7)}{24};\]
wir berechnen von hier aus noch für \((\lambda + \mu)\) den Wert:
\[\lambda + \mu = \frac{(q - 1)(q - 5)}{12}, \tag{17}\]
indessen lässt sich nicht ohne weiteres bestimmen, welche Zahlwerte \(\lambda\) und \(\mu\) einzeln genommen haben mögen.

\SecHead{\SecMark{2-6-3-s3}{§ 3. Specielles über die Integrale j(ω| 0) des Teilungspolygons. Darstellung derselben durch die j(ω| α), j(ω| β)}}{§ 3.}{Specielles über die Integrale \(j(\omega | 0)\) des Teilungspolygons. Darstellung derselben durch die \(j(\omega | \alpha)\), \(j(\omega | \beta)\)\Fn{Den Paragraphen 3, 4, 5 liegt die schon in der Einleitung erwähnte briefliche Mitteilung von Hrn. \Name{Hurwitz} zu Grunde.}.}
Auch nach Festlegung des im vorigen Paragraphen verabredeten Schemas ist die Auswahl der einzelnen Integrale \(j\) noch in sehr mannigfaltiger Weise zu treffen. In der That mögen wir die \(\varkappa\) Integrale \(j(\omega | 0)\) des Teilungspolygons noch beliebig linear substituieren, und ein Gleiches dürfen wir mit den Integralen der ersten Reihe (12) bez. (15) \Go{de-2-6-3-s2}{§ 2} vornehmen; aber man bemerke, dass alsdann auf Grund von (14) bez. (16) die \(\frac{q - 3}{2}\) übrigen Reihen mit der ersten vollständig bestimmt sind. Wie wir in diesem Betracht bei den Integralen \(j(\omega | \alpha)\), \(j(\omega | \beta)\) zweckmässige specielle Auswahlen treffen mögen, werden wir weiterhin noch zu betrachten haben. Unsere nächste Untersuchung gilt allein den \(\varkappa\) Integralen \(j(\omega | 0)\) des Teilungspolygons \(F_{\frac{q^2 - 1}{2}}\). Wir haben dabei insbesondere eine eigenartige Ausdrucksweise dieser Integrale \(j(\omega | 0)\) durch die \(j(\omega | \alpha)\), \(j(\omega | \beta)\) abzuleiten, bez. durch gewisse lineare Verbindungen der \(j(\omega | \alpha)\), \(j(\omega | \beta)\), die wir unter der Benennung \(J_s\) und \(J_{s,s'}\) einführen wollen. Von den so zu entwickelnden Darstellungen der \(j(\omega | 0)\) wird später ein wichtiger Gebrauch zu machen sein.

\NFolio{II}{567}Die Substitution \(U\) behalten wir in der Bedeutung (13) des vorigen Paragraphen bei und verstehen unter \(\zeta\) eine primitive \(\left(\frac{q - 1}{2}\right)^{\text{te}}\) Einheitswurzel. Ist nun \(j(\omega)\) ein beliebiges Integral erster Gattung des Teilungspolygons, so haben wir in:
\[j(\omega), j(U(\omega)), \cdots, j(U^{\frac{q - 3}{2}}(\omega)) \tag{1}\]
gleich \(\frac{q - 1}{2}\) Integrale dieses Polygons, insofern dasselbe doch durch die Substitution \(U\) in sich selbst transformiert wird. Wir bilden uns nun ähnlich wie in (7) \Go{de-2-6-3-s2}{§ 2} mit Hülfe der Einheitswurzel \(\zeta\) die \(\frac{q - 1}{2}\) linearen Verbindungen:
\[j(\omega) + \zeta^{-s} j(U(\omega)) + \zeta^{-2s} j(U^2(\omega)) + \cdots \zeta^{-\frac{q - 3}{2} \cdot s} j(U^{\frac{q - 3}{2}}(\omega)),\text{\Sic{k299}} \tag{2}\]
indem wir hierbei die Zahl \(s\) der Reihe nach mit \(0,\penalty300  1,\penalty300  \ldots,\penalty300  \frac{q - 3}{2}\) identisch nehmen. In (2) haben wir dann \(\frac{q - 1}{2}\) Integrale des Polygons \(F_{\frac{q^2 - 1}{2}}\), aus denen sich umgekehrt das anfänglich gewählte \(j(\omega)\) linear aufbauen lässt. Gegenüber \(U\) aber ändert sich das Integral (2) um die \(\left(\frac{q - 1}{2}\right)^{\text{te}}\) Einheitswurzel \(\eta = \zeta^s\) als Factor. Daher das Resultat: \emph{Die \(\varkappa\) linear-unabhängigen Integrale \(j\) des Polygons \(F_{\frac{q^2 - 1}{2}}\) lassen sich so auswählen, dass das einzelne unter ihnen gegenüber \(S\) und \(U\) das Verhalten zeigt:}
\[j(S(\omega)) = j(\omega), \quad j(U(\omega)) = \eta j(\omega). \tag{3}\]

Die zweite unter diesen beiden Formeln erfordert indes noch eine zusätzliche Bemerkung. Um dieselbe nämlich aus (2) zu entwickeln, haben wir \(j(U^{\frac{q - 3}{2}}(\omega))\)\Sic{k300} direct mit \(j(\omega)\) identisch gesetzt. Dabei wurde jedoch eine additive Constante vernachlässigt; denn man bemerke, dass \(U^{\frac{q - 1}{2}}\) (übrigens im Gegensatz zu \(S^q\)) auf unserer Riemann'schen Fläche einen solchen geschlossenen Weg bedeutet, der sich nicht auf einen Punkt zusammenziehen lässt. Strenge genommen sollten wir demgemäss in der zweiten Formel (3) rechter Hand noch eine additive Constante hinzusetzen. Inzwischen ist diese Constante bei den gerade vorliegenden Überlegungen ganz bedeutungslos; wir haben sie demnach in (3), sowie in den analogen weiterhin folgenden Formeln einfach fortgelassen.

Denken wir fortan die \(\varkappa\) Integrale \(j(\omega)\) des Teilungspolygons in \NFolio{II}{568}Übereinstimmung mit den Relationen (3) ausgewählt, so zeigt das einzelne unter ihnen ein besonders einfaches Verhalten bei Ausübung einer beliebigen Modulsubstitution \(V = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). Wir nennen bei dieser Entwicklung, einem gewohnten Brauche folgend, die in der Congruenz
\[g^\nu \equiv a \Mod{q}\]
zu irgend einer gegen \(q\) primen Zahl \(a\) gehörende ganze Zahl \(\nu\) den Index von \(a\) bezüglich der Primitivwurzel \(g\) und schreiben abgekürzt \(\nu = \text{ind. } a\). Es wird alsdann:
\[V^{\text{ind. } a} \equiv \begin{pmatrix} a, & 0 \\ 0, & a^{-1} \end{pmatrix}, \Mod{q},\text{\Sic{k301}} \tag{4}\]
und wir finden für die genannte beliebige Modulsubstitution \(V\) nach leichter Zwischenrechnung die Congruenzen:
\[\left\{\begin{aligned} U^{-\text{ind. } \alpha} V &= \begin{pmatrix} 1, & \beta\alpha^{-1} \\ 0, & 1 \end{pmatrix}, \text{ wenn } \gamma \equiv 0 \Mod{q}, \\ U^{\text{ind. } \gamma} S^{-\alpha\gamma^{-1}} V &\equiv \begin{pmatrix} 0, & -1 \\ 1, & \delta\gamma^{-1} \end{pmatrix}, \text{ wenn } \gamma \text{ prim gegen } q \end{aligned}\right.\text{\Sic{k302}} \tag{5}\]
ist. \emph{Für das einzelne Integral \(j\) ergiebt sich daraufhin vermöge \((3)\) gegenüber \(V\) das Verhalten:}
\[\left\{\begin{aligned} j\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) &= \eta^{\text{ind. } \alpha} j(\omega), \text{ \emph{falls} } \gamma \text{ \emph{durch} } q \text{ \emph{teilbar}}, \\ j\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) &= \eta^{-\text{ind. } \gamma} j\left(\frac{-1}{\omega + \delta\gamma^{-1}}\right), \text{ \emph{falls} } \gamma \text{ \emph{prim gegen} } q. \end{aligned}\right. \tag{6}\]

Besonders einfach werden diese Formeln für \(\eta = 1\), d. i. für ein \emph{Integral \(j\) des Transformationspolygons \(F_{q+1}\);} die Anzahl dieser besonderen Integrale ist nach Formel (13) \Go{de-f-II-52}{p. 52} bez. gleich:
\[\frac{q - 13}{12}, \frac{q - 5}{12}, \frac{q - 7}{12}, \frac{q + 1}{12}, \tag{7}\]
je nachdem \(q \equiv 1,\penalty300  5,\penalty300  7,\penalty300  11 \Mod{12}\) ist. Hier ist \(j(\omega)\) bekanntlich eines unter \((q + 1)\) gleichberechtigten Integralen, die einfach durch:
\[j(\omega), j\left(\frac{-1}{\omega}\right), j\left(\frac{-1}{\omega + 1}\right), \cdots, j\left(\frac{-1}{\omega + q - 1}\right) \tag{8}\]
gegeben sind. Die Summe dieser \((q + 1)\) Integrale ist dabei als ein überall endliches Integral \emph{erster} Stufe mit einer Constanten identisch:
\[j(\omega) + j\left(\frac{-1}{\omega}\right) + \cdots + j\left(\frac{-1}{\omega + q - 1}\right) = \text{const.} \tag{9}\]

Hieran knüpft sich nun die nachfolgende Überlegung: Einmal sind die Integrale (8) gerade diejenigen, welche auf den rechten Seiten \NFolio{II}{569}der linearen Transformationen (6) auftreten; für's zweite aber bemerke man, dass sich vermöge der Formel (9) \(j(\omega)\) durch die \(q\) übrigen Integrale (8) darstellen lässt. Indem wir zusammenfassen, folgt vermöge einer leichten Zwischenbetrachtung, \emph{dass sich die \(q\) letzten Integrale \((8)\) gegenüber beliebiger\Sic{k303} Modulsubstitutionen linear substituieren.} Auf die so entspringenden \(q\)-gliedrigen Substitutionen müssen wir aber deshalb eingehen, weil wir gerade durch ihre weitere Discussion diejenige Darstellung für das Integral \(j(\omega | 0)\) des Transformationspolygons gewinnen werden, auf die wir schon im Anfang des Paragraphen Bezug nahmen.

Bei dieser Entwicklung führen wir zur Vereinfachung des Ausdrucks der in Rede stehenden \(q\)-gliedrigen Substitutionen an Stelle der \(q\) Integrale \(j\left(\frac{-1}{\omega + \nu}\right)\) die \(q\) neuen Integrale \(J_0(\omega)\), \(J_1(\omega), \ldots, J_{q-1}(\omega)\) durch die lineare Transformation ein:
\[J_s(\omega) = j\left(\frac{-1}{\omega}\right) + \varepsilon^{-s} j\left(\frac{-1}{\omega + 1}\right) + \cdots + \varepsilon^{-s(q-1)} j\left(\frac{-1}{\omega + q - 1}\right), \tag{10}\]
deren Determinante von Null verschieden ist, wie es für die Umkehrbarkeit der Substitution (10) erforderlich ist. Für \(s = 0\) haben wir in \(J_0(\omega)\) einfach das ursprüngliche Integral \(-j(\omega)\), immer von einer additiven Constanten abgesehen. Indem man die Transformation (10) leicht invertiert, \emph{ergiebt sich als Wirkung der Substitutionen \(S\) und \(T\) auf das System der Integrale \(J_0\), \(J_1, \ldots, J_{q-1}\) nach leichter Zwischenrechnung:}
\[J_s' = \varepsilon^s J_s, \tag{\(S\)}\]
\[\left\{\begin{aligned} - q J_0' &= \sum_{t=0}^{q-1} J_t, \\ - q J_s' &= (q + 1) J_0 + \sum_{t=1}^{q-1} c_{st} J_t, \end{aligned}\right. \tag{\(T\)}\]
wobei sich in der letzten Formel der Summationsbuchstabe\Sic{k304} \(s\) nur auf \(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\) bezieht; die Abkürzung \(c_{st}\) ist gebraucht in der Bedeutung:
\[c_{st} = - \sum_{\nu=1}^{q-1} \varepsilon^{s\nu + t\nu^{-1}}.\]

Hiervon nun die nachfolgende Anwendung: Wie man sieht, ist das einzelne der \((q - 1)\) Integrale \(J_1\), \(J_2, \ldots J_{q-1}\) eine \emph{lineare Combination gewisser \(\lambda\) Integrale \(j(\omega | \alpha)\) bez. \(\mu\) Integrale \(j(\omega | \beta)\),} je nachdem \(s\) ein Rest \(s = \alpha\) oder ein Nichtrest \(s = \beta\) von \(q\) ist. Wenn man nun nach ganz beliebiger Auswahl von \(s\) unter den Zahlen \NFolio{II}{570}\(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\) auf die betreffende unter (\(T\)) stehende Formel:
\[- q J_s\left(\frac{-1}{\omega}\right) = (q + 1) J_0(\omega) + \sum_{t=1}^{q-1} c_{st} J_t(\omega)\]
der Reihe nach die \(q\) Substitutionen \(1,\penalty300  S,\penalty300  \ldots,\penalty300  S^{q-1}\) ausübt und alle entspringenden \(q\) Formeln addiert, \emph{so folgt vermöge \(J_0 = -j\) für das beliebig ausgewählte Integral \(j(\omega)\) des Transformationspolygons die Darstellung:}
\[(q + 1) j(\omega) = J_s\left(\frac{-1}{\omega}\right) + J_s\left(\frac{-1}{\omega + 1}\right) + \cdots + J_s\left(\frac{-1}{\omega + q - 1}\right), \tag{11}\]
und gerade um diese Formel war es uns zwecks späterer Anwendung zu thun. Natürlich können wir die hiermit geleistete Darstellung des fraglichen Integrals \(j(\omega)\) vermöge der Integrale \(j(\omega | \alpha)\), \(j(\omega | \beta)\) den wechselnden Werten \(s = 1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\) entsprechend noch in \((q - 1)\) unterschiedenen Arten ausführen.

Analoge Entwicklungen haben wir jetzt noch für jedes beliebige Integral \(j(\omega)\) des Teilungspolygons durchzuführen, welches nicht bereits zum Transformationspolygon gehört. Hier besteht dann die Relation (9) nicht; zufolge der Formeln (6) werden demnach die Integrale (8) gegenüber beliebigen Modulsubstitutionen \((q + 1)\)-\emph{gliedrige lineare Substitutionen} erleiden. Um für die letzteren eine möglichst einfache Gestalt zu gewinnen, führen wir statt der \((q + 1)\) Integrale (8) die nachfolgenden \((q + 1)\) neuen Integrale ein:
\[\left\{\begin{aligned} J_\infty(\omega) &= j(\omega), \\ q J_0(\omega) &= j\left(\frac{-1}{\omega}\right) + j\left(\frac{-1}{\omega + 1}\right) + \cdots + j\left(\frac{-1}{\omega + q - 1}\right), \\ q J_s(\omega) &= \eta^{-\text{ind. } s} \left[ j\left(\frac{-1}{\omega}\right) + \varepsilon^{-s} j\left(\frac{-1}{\omega + 1}\right) + \cdots \right. \\ &\quad \left. + \varepsilon^{-s(q-1)} j\left(\frac{-1}{\omega + q - 1}\right) \right], \end{aligned}\right. \tag{12}\]
wobei in der letzten Formel sich \(s\) nur wieder auf die \((q - 1)\) Werte \(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\) bezieht, während \(\eta\) die im Sinne von (3) zu \(j(\omega)\) gehörende Einheitswurzel ist. Die Inversion der Formeln (12) liefert offenbar:
\[j\left(\frac{-1}{\omega + t}\right) = J_0(\omega) + \sum_{s=1}^{q-1} \varepsilon^{st} \eta^{\text{ind. } s} J_s(\omega). \tag{13}\]

Als \emph{Wirkung der Substitutionen \(S\) und \(T\) auf die jetzt gemeinten \((q + 1)\) Integrale \(J(\omega)\)} berechnen wir ohne Mühe:
\[J_\infty' = J_\infty, \quad J_0' = J_0, \quad J_s' = \varepsilon^s J,\text{\Sic{k305}} \tag{\(S\)}\]
\NFolio{II}{571}\[\left\{\begin{aligned} J_\infty' &= J_0 + \sum_{t=1}^{q-1} \eta^{\text{ind. } t} J_t, \\ q J_0' &= J_\infty + (\eta, \varepsilon) \sum_{t=1}^{q-1} J_t, \\ q J_s' &= \eta^{-\text{ind. } s} J_\infty + (\eta^{-1}, \varepsilon) J_0 + \sum_{t=1}^{q-1} c_{st} J_t, \end{aligned}\right. \tag{\(T\)}\]
wobei in der letzten Formel \(s = 1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\) zu nehmen ist. Hierbei hat das auch in der Kreisteilungstheorie gebräuchliche Symbol \((\eta, \varepsilon)\) die Bedeutung:
\[(\eta, \varepsilon) = \sum_{\mu=1}^{q-1} \varepsilon^\mu \eta^{\text{ind. } \mu}, \tag{14}\]
während der Coefficient \(c_{st}\) gegeben ist durch:
\[c_{st} = \sum_{\nu=1}^{q-1} \varepsilon^{t\nu + s\nu^{-1}} \eta^{\text{ind. } t\nu}.\text{\Sic{k389}} \tag{15}\]

Hieran knüpft sich nun wieder die nachfolgende Rechnung: Nach beliebiger Auswahl von \(s\) aus dem Intervall \(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\) übe man auf die zu \(s\) gehörende Gleichung (\(T\)) der Reihe nach die Substitutionen \(1,\penalty300  S,\penalty300  \cdots,\penalty300  S^{q-1}\) aus und addiere die gesamten so entspringenden \(q\) Formeln zusammen. Gehen wir dabei von \(J_\infty\) gleich wieder zur ursprünglichen Bezeichnung \(j(\omega)\) zurück, so folgt:
\[j(\omega) = - \eta^{\text{ind. } s} (\eta^{-1}, \varepsilon) J_0(\omega) + \eta^{\text{ind. } s} \sum_{t=0}^{q-1} J_s\left(\frac{-1}{\omega + t}\right). \tag{16}\]

Unter den rechts stehenden Integralen gehört auch noch \(J_0\) zum Teilungspolygon. Um dasselbe zu eliminieren, wählen wir an Stelle von \(s\) ein zweites Mal die Zahl \(s'\) so aus, dass \((\eta^{\text{ind. } s'} - \eta^{\text{ind. } s})\) von Null verschieden ist; dies hat keine Schwierigkeit, da \(\eta\) nicht gleich 1 ist. Ohne die der Gleichung (16) analoge Relation für \(s'\) hinzuschreiben, führen wir zum Zwecke der Elimination von \(J_0\) jetzt endlich das Integral ein:
\[J_{s,s'} = \frac{\eta^{\text{ind. } ss'}}{\eta^{\text{ind. } s'} - \eta^{\text{ind. } s}} \cdot [J_s - J_{s'}]; \tag{17}\]
wie man sieht, setzt sich dasselbe wieder \emph{ausschliesslich aus Integralen \(j(\omega | \alpha)\), \(j(\omega | \beta)\)} zusammen, nämlich aus den Integralen \(j(\omega | s)\) und \(j(\omega | s')\). \emph{Mit Hülfe des Integrals \((17)\) aber folgern wir aus \((16)\) für das ursprünglich vorgelegte Integral \(j(\omega)\) des Teilungspolygons die Darstellung:}
\[j(\omega) = J_{s,s'}\left(\frac{-1}{\omega}\right) + J_{s,s'}\left(\frac{-1}{\omega + 1}\right) + \cdots + J_{s,s'}\left(\frac{-1}{\omega + q - 1}\right), \tag{18}\] \NFolio{II}{572}eine Formel, die sich der oben entwickelten Gleichung (11) unmittelbar anschliesst; doch ist sie infolge der \emph{zwei} Indices \(s\), \(s'\) noch mannigfaltiger wählbar, als (11). \emph{Hierdurch haben nun auch die in \((11)\) noch nicht miterledigten Integrale \(j(\omega | 0)\) ihre in Aussicht genommene Darstellung durch die \(j(\omega | \alpha)\), \(j(\omega | \beta)\) gefunden.}

Wir haben mit dem Vorstehenden diejenigen gruppentheoretischen Entwicklungen über die Integrale \(q^{\text{ter}}\) Stufe gegeben, welche sich an die halbmetacyclischen Untergruppen \(G_{\frac{q(q - 1)}{2}}\) anschliessen. Es wäre jetzt möglich, auch noch die übrigen Untergruppen der Gesamtgruppe \(G_{\frac{q(q^2 - 1)}{2}}\) der \(q^{\text{ten}}\) Stufe in entsprechender Weise heranziehen\Sic{k306}. Jedoch haben wir in dieser Richtung liegende Entwicklungen im folgenden nicht nötig.

\SecHead{\SecMark{2-6-3-s4}{§ 4. Ein allgemeines Bildungsgesetz für die Integrale j(ω| α), j(ω| β) der qteⁿ Stufe}}{§ 4.}{Ein allgemeines Bildungsgesetz für die Integrale \(j(\omega | \alpha)\), \(j(\omega | \beta)\) der \(q^{\text{ten}}\) Stufe.}
Um ein allgemeines Bildungsgesetz für die Integrale \(j\) zu gewinnen, bringen wir die in Paragraph 1 gegebene Basis des Teilungspolygons \(\left[ 1,\penalty300  \wp_{0,\mu},\penalty300  \ldots,\penalty300  \wp_{0,\mu}^{\frac{q^2 - 3}{2}} \right]\) in Anwendung. Dies lässt sich ohne weiteres zunächst nur für Integrale \(j(\omega | 0)\) durchführen; indessen ist es gerade unser Ziel, die fragliche Darstellung für die Integrale \(j(\omega | \alpha)\), \(j(\omega | \beta)\) unter Beiseitelassung der \(j(\omega | 0)\) durchzubilden, und dieserhalb müssen wir noch einen Umweg gehen, um die Formen des Teilungspolygons mit den Integralen \(j(\omega | \alpha)\), \(j(\omega | \beta)\) in Verbindung zu bringen.

Indem wir zuvörderst unentschieden lassen, ob wir mit einem Reste \(\alpha\) oder Nichtreste \(\beta\) zu thun haben, schreiben wir \(j(\omega | \nu)\), wo also \(\nu\) irgend eine Zahl aus der Reihe \(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\) ist. Man gehe dann gleich zur entsprechenden Form erster Gattung:
\[\varphi(\omega_1, \omega_2) = \frac{dj(\omega | \nu)}{d\widetilde{\omega}} \tag{1}\]
und suche dieselbe mit einem solchen Factor zu versehen, dass das Product eine ganze Form des Teilungspolygons wird. Unter unwesentlicher Abweichung von der \Go{de-f-II-281}{p. 281} befolgten Schreibweise setze man:
\[z_\alpha = \sqrt{\frac{2\pi}{\omega_2}} \sum_{m=-\infty}^{\infty} (-1)^m r^{\frac{[(2m + 1)q - 2\alpha]^2}{8q}} \tag{2}\]
und verstehe weiter unter \((q)\) den kleinsten positiven Rest von \(q\) modulo 4:
\NFolio{II}{573}\[(q) = 2 - \left(\frac{-1}{q}\right).\]
Nach den seinerzeit entwickelten Sätzen ist \(z_\alpha z_\beta (\sqrt[4]{\Delta})^{(q)}\) eine \emph{ganze} Modulform \(q^{\text{ter}}\) Stufe, deren Verhalten gegenüber \(S\) aus (1) \Go{de-f-II-313}{p. 313} leicht berechnet werden kann. Im Anschluss daran zeigt man leicht, dass die Congruenz \(\alpha^2 + \beta^2 \equiv -2\nu \Mod{q}\) bei beliebig gewähltem \(\nu = 1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\) stets durch zwei ganze durch \(q\) nicht teilbare Zahlen \(\alpha\), \(\beta\) befriedigt werden kann. Wählen wir aber zwei solche Zahlen \(\alpha\), \(\beta\) gerade als Indices in \(z_\alpha z_\beta (\sqrt[4]{\Delta})^{(q)}\), so wird dieser Ausdruck gegenüber \(S\) die Einheitswurzel \(\varepsilon^{-\nu}\) annehmen.

Bei dieser Sachlage besitzen wir in \(z_\alpha z_\beta (\sqrt[4]{\Delta})^{(q)} \cdot \varphi(\omega_1, \omega_2)\) eine \emph{ganze} Form des Teilungspolygons, und zwar von der Dimension \(-3\left[ 3 - \left(\frac{-1}{q}\right) \right]\). Auf diese Form bringen wir jetzt die in (9) \Go{de-2-6-3-s1}{§ 1} gegebene Darstellung vermöge der Basis \([1,\penalty300  \wp_{0,\mu},\penalty300  \ldots]\) in Anwendung, indem wir dabei \(\mu\) aus der Zahlreihe \(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\) beliebig auswählen. Es ergiebt sich die Darstellung:
\[D_\wp z_\alpha z_\beta (\sqrt[4]{\Delta})^{(q)} \cdot \varphi(\omega_1, \omega_2) = g_k + g_{k-2} \wp_{0\mu} + \cdots + g_{k-q^2+3} \wp_{0\mu}^{\frac{q^2 - 3}{2}}, \tag{3}\]
wobei unter \(-k\) die Gesamtdimension der linken Seite verstanden ist.

Die hier auftretenden ganzen Formen erster Stufe \(g_k\), \(g_{k-2}, \ldots\) denken wir nun durch \(g_2\), \(g_3\) dargestellt und wollen übrigens, was weiterhin sehr wichtig wird, statt \(g_2\), \(g_3\), \(\wp_{0,\mu}\) die drei Formen:
\[\mathfrak{g}_2 = 12 g_2, \quad \mathfrak{g}_3 = 216 g_3, \quad \mathfrak{p}_{0\mu} = 3(2 - \varepsilon^\mu - \varepsilon^{-\mu}) \wp_{0\mu} \tag{4}\]
gebrauchen. \emph{Es sind nämlich die Entwicklungscoefficienten in den Potenzreihen für \(\mathfrak{g}_2\), \(\mathfrak{g}_3\) nach \(r\) durchgehends ganze Zahlen, während die Entwicklungscoefficienten von \(\mathfrak{p}_{0\mu}\) ganzzahlige Verbindungen der Potenzen von \(\varepsilon^\mu\) sind.} Im letzteren Falle wolle man vor allem gleich noch anmerken, \emph{dass die Potenzentwicklung von \(\mathfrak{p}_{0\mu'}\) aus der von \(\mathfrak{p}_{0\mu}\) einfach dadurch hergestellt wird, dass man \(\varepsilon^\mu\) durch \(\varepsilon^{\mu'}\) ersetzt;} es ist dies eine einfache Folge der \Go{de-f-II-12}{p. 12} unter (3) gegebenen Formel. Unter Gebrauch der in (4) eingeführten Bezeichnungen schreiben wir jetzt die in (3) gelieferte Darstellung von \(\varphi(\omega_1, \omega_2)\) explicite in der Gestalt:
\[\varphi(\omega_1, \omega_2) = \frac{(\sqrt[4]{\Delta})^{-(q)}}{z_\alpha z_\beta D_\wp} \sum_{a,b} C_{a,b} \mathfrak{g}_2^a \mathfrak{g}_3^b \mathfrak{p}_{0\mu}^c. \tag{5}\]
Dabei bezieht sich die Summe auf alle ganzen, nicht negativen Zahlen \(a\), \(b\), \(c\), welche der Bedingung genügen:
\[4a + 6b + 2c = k, \quad c < \frac{q^2 - 1}{2},\]
unter \(k\) die schon in (3) gebrauchte ganze Zahl verstanden.

\NFolio{II}{574}Die hiermit gegebene Entwicklung kehre man nun um und frage, wann überhaupt die auf der rechten Seite von (5) stehende Verbindung eine Form erster Gattung \(q^{\text{ter}}\) Stufe darstellt. Hierzu ist einzig erforderlich, dass sie in den Spitzen \(c\) des Polygons wenigstens je in erster Ordnung verschwindet, und dass wir übrigens mit einer ganzen Form zu thun haben; die überdies noch zu fordernde Dimension \(-2\) liegt in (5) unabhängig von den besonderen Zahlwerten \(C_{a,b}\) stets vor. Da aber \(D_\wp\) eine Potenz von \(\Delta\) ist, während die \(z_\alpha\), \(z_\beta\) zufolge ihrer bekannten Productdarstellungen als transformierte \(\vartheta\)-Nullwerte jedenfalls nur in den Spitzen \(c\) verschwinden können, so wird der Ausdruck (5), wie auch die \(C_{a,b}\) gewählt sein mögen, im Innern des Polygons, d. i. abgesehen von den Punkten \(c\), jedenfalls endlich sein. Wir haben also nur noch die Punkte \(c\) zu untersuchen und hier dürfen wir uns auf das Teilungspolygon beschränken, da sich der Ausdruck (5) gegenüber \(S\) nur um den Factor \(\varepsilon^\nu\) ändert.

Das Teilungspolygon \(F_{\frac{q^2 - 1}{2}}\) hat zweimal \(\frac{q - 1}{2}\) Punkte \(c\), deren Lage wir uns am leichtesten vom Transformationspolygon \(F_{q+1}\) aus deutlich machen. Letzteres hat zwei Spitzen \(c\) und \(c'\), welche den Punkten \(\omega = i\infty\) und \(\omega = 0\) entsprechen. Indem wir alsdann auf diese Punkte die Substitution \(U\) des vorigen Paragraphen wiederholt ausüben, gewinnen wir die übrigen Punkte \(c_1\), \(c_1'\), \(c_2\), \(c_2', \ldots, c_{\frac{q - 3}{2}}\), \(c_{\frac{q - 3}{2}}'\) des Teilungspolygons. Die Werte von \(\omega\) in diesen gesamten Punkten sind offenbar:
\[\omega = i\infty, T(i\infty), U(i\infty), UT(i\infty), \ldots, U^{\frac{q - 3}{2}}(i\infty), U^{\frac{q - 3}{2}}T(i\infty). \tag{6}\]

Um jetzt den Ausdruck (5) in einem einzelnen dieser Punkte \(c\) näher zu untersuchen, werfe man denselben in üblicher Weise vermöge der gerade in Betracht kommenden Substitution (6) nach \(\omega = i\infty\), entwickele die rechte Seite von (5) nach Potenzen von \(r\) und verlange, dass diese Entwicklung mit einem von Null verschiedenen positiven Exponenten beginnt. Handelt es sich um einen der Punkte \(c\), \(c_1\), \(c_2, \ldots, c_{\frac{q - 3}{2}}\), so ist eine Substitution der Gestalt \(\omega' \equiv \frac{a\omega}{a^{-1}}\) auszuüben, wobei man zur leichteren Ausführung dieser Substitution für den Augenblick wieder \(\wp_{0\mu}\) an Stelle von \(\mathfrak{p}_{0\mu}\) in (5) substituiert denke. Es gehen alsdann \(z_\alpha\), \(z_\beta\), \(\wp_{0\mu}\) bez. über in \(z_{a^2\alpha}\)\Sic{k390}, \(z_{a^2\beta}\)\Sic{k391}, \(\wp_{0,a^{-1}\mu}\), während die übrigen Bestandteile des Ausdrucks (5) unverändert bleiben. Setzen wir nun die Reihenentwicklungen ein, so haben wir die \(C_{a,b}\) so zu bestimmen, dass eine gewisse Anzahl von Anfangsgliedern für die \NFolio{II}{575}Entwicklung der Summe \(\sum\limits_{a,b}\) ausfällt, damit eine von dem Nenner in (5) etwa herrührende Potenz mit negativem Exponenten in richtiger Weise compensiert wird. Wir folgern aus der Natur der Entwicklungscoefficienten von \(\mathfrak{g}_2\), \(\mathfrak{g}_3\), \(\wp_{0,\mu a^{-1}}\), sowie aus der Gestalt des von \(\wp_{0\mu}\) zu \(\mathfrak{p}_{0\mu}\) führenden Zusatzfactors leicht, \emph{dass jeder Punkt \(c\) der Reihe \(c\), \(c_1, \ldots, c_{\frac{q - 3}{2}}\) für die Zahlen \(C_{a,b}\) eine gewisse Anzahl linearer homogener Bedingungen liefert, deren Coefficienten in die Gestalt ganzer ganzzahliger Functionen der \(q^{\text{ten}}\) Einheitswurzel \(\varepsilon^\mu\) gebracht werden können.} Die einzelnen Punkte \(c\), \(c_1, \ldots\) liefern dabei ganz verschiedene Anzahlen solcher Relationen, da die \(z_\alpha\), \(z_\beta\) in diesen Punkten in verschiedener Art verschwinden.

Jetzt ist zweitens noch in den Punkten \(c'\), \(c_1'\), \(c_2', \ldots\) das Verhalten des unter (5) gegebenen Ausdrucks \(\varphi(\omega_1, \omega_2)\) zu untersuchen, wobei wir wieder fordern müssen, dass in jedem dieser Punkte die Summe auf der rechten Seite von (5) wenigstens in einer um 1 höheren Ordnung verschwindet als \(D_\wp z_\alpha z_\beta (\sqrt[4]{\Delta})^{(q)}\). Hier kommen denn für die in Rede stehende Summe neben \(\mathfrak{g}_2\), \(\mathfrak{g}_3\) die Entwicklungsglieder von \(\wp_{a^{-1}\mu,0}\) zur Geltung, und diese sind auschliesslich\Sic{k307} rationale Zahlen. Es ergeben sich also, damit wir in (5) eine Form erster Gattung haben, weitere lineare homogene Gleichungen für die \(C_{a,b}\). Man bemerke hierbei wieder, dass in (4) der Übergang von \(\wp_{0,\mu}\) zu \(\mathfrak{p}_{0,\mu}\) durch Zusatz eines Factors bewerkstelligt wurde, der eine ganzzahlige ganze Function von \(\varepsilon^\mu\) ist. Indem wir ja bei Ausübung von Modulsubstitutionen auf \(\wp_{0,\mu}\) zurückgehen wollten, werden Potenzen jenes Zusatzfactors \(3(2 - \varepsilon^\mu - \varepsilon^{-\mu})\) vortreten, die nun mit in die Coefficienten unserer neuen linearen Bedingungen für die \(C_{a,b}\) übergehen. \emph{Also auch hier sind die Coefficienten dieser linearen Gleichungen ganzzahlige ganze Functionen von \(\varepsilon^\mu\).} Übrigens bemerke man noch, dass der Ausdruck (8) in allen jetzt fraglichen Punkten \(c'\) das gleiche Verhalten zeigt; die Anfangsglieder der Summe im Ausdruck (5) müssen also für alle Punkte \(c'\), \(c_1', \ldots\) bis zu gleicher Höhe verschwinden.

Wenn wir nun die \(C_{a,b}\) den gesamten, jetzt gewonnenen Bedingungen gemäss wählen, so wird \(\varphi(\omega_1, \omega_2)\) sicher eine Form erster Gattung sein, \emph{und wir gelangen so zugleich zur allgemeinsten Form erster Gattung \(q^{\text{ter}}\) Stufe, die gegenüber \(S\) den Factor \(\varepsilon^\nu\) annimmt.} Die \(C_{a,b}\) werden demnach noch \(\lambda\) bez. \(\mu\) linear und homogen vorkommende Parameter aufweisen (die willkürlich bleiben), je nachdem \(\nu\) quadratischer Rest oder Nichtrest von \(q\) ist. Durch \(\lambda\) bez. \(\mu\) linear-unabhängige \NFolio{II}{576}willkürliche Auswahlen jener Parameter werden wir dann ein System von \(\lambda\) bez. \(\mu\) Integralen \(j(\omega | \nu)\) gewinnen können. Dass wir in ähnlicher Weise auch \(\varkappa\) Integrale des Teilungspolygons ableiten könnten, ist leicht evident; doch gehen wir hierauf nicht näher ein.

\SecHead{\SecMark{2-6-3-s5}{§ 5. Das Princip der ganzzahligen Entwicklungscoefficienten bei den Integralen j(ω| α), j(ω| β)}}{§ 5.}{Das Princip der ganzzahligen Entwicklungscoefficienten bei den Integralen \(j(\omega | \alpha)\), \(j(\omega | \beta)\).}
Wenn auch die Herstellung der Integrale \(j\) nach der im vorigen Paragraphen beschriebenen Methode selbst schon in niederen Fällen \(q\) sehr umständlich ausfallen dürfte, so werden wir doch durch Fortsetzung der begonnenen Entwicklung zu einem in der Folge äusserst wichtigen Satze geführt. Es gilt nämlich das Folgende: \emph{Das System der \((\lambda + \mu) \cdot \frac{q - 1}{2}\) Integrale \(j(\omega | \alpha)\), \(j(\omega | \beta)\) lässt sich bei beliebigem \(q\) stets so wählen, dass die Entwicklung jedes einzelnen dieser Integrale nach Potenzen von \(r\) durchgehends nur \Sp{ganzzahlige} Coefficienten aufweist.} Um dies zu zeigen, nehmen wir etwa an, \(\nu\) sei ein Rest \(\alpha\); für die Nichtreste \(\beta\) ist die Entwicklung genau so. Unsere Überlegung besteht dann aus folgenden Schritten:

Die Coefficienten \(C_{a,b}\) des vorigen Paragraphen berechnen sich aus den gewonnenen linearen Relationen bis auf \(\lambda\) unter ihnen, welche willkürlich bleiben. Der grösseren Gleichmässigkeit halber schreiben wir die letzteren \(e_1\), \(e_2, \ldots, e_\lambda\); in ihnen stellen sich dann alle \(C_{a,b}\) linear und homogen dar mit Coefficienten, \emph{die ganze ganzzahlige Functionen der \(q^{\text{ten}}\) Einheitswurzel \(\varepsilon^\mu\) sind.} Wählten wir aber statt des anfänglichen \(\wp_{0,\mu}\) den Teilwert \(\wp_{0,\mu'}\), so erscheinen die Verhältnisse nur insofern geändert, dass in den eben gemeinten ganzen ganzzahligen Functionen \(\varepsilon^\mu\) durch \(\varepsilon^{\mu'}\) ersetzt worden ist. Man kann dies aus der Natur der Potenzentwicklungen für die \(\wp\)-Teilwerte (cf. \Go{de-f-II-12}{p. 12}), sowie andrerseits aus dem Entwicklungsgange des vorigen Paragraphen ohne besondere Mühe beweisen.

Wir entwickeln jetzt \(\varphi\) selbst nach Potenzen von \(r\), und hier liegt aller Nachdruck auf dem, was wir schon vorhin über die Entwicklungscoefficienten von \(\mathfrak{g}_2\), \(\mathfrak{g}_3\), \(\mathfrak{p}_{0\mu}\) sagten. Andrerseits bemerke man, dass \(z_\alpha\), \(z_\beta\) und \(\Delta\) lauter \emph{ganzzahlige} Entwicklungscoefficienten aufweisen, wobei insbesondere als Anfangscoefficient stets 1 auftritt; es folgt daraus, dass auch die reciproken Werte \(z_\alpha^{-1}\), \(z_\beta^{-1}\), \(\Delta^{-1}\), nach \(r\) entwickelt, ausschliesslich ganzzahlige Coefficienten aufweisen werden. Indem wir zusammenfassen und nun die eben schon eingeführte Benennung \(e_1, \ldots, e_\lambda\) für die unbestimmt bleibenden \(C_{a,b}\) brauchen, kommt für \NFolio{II}{577}das allgemeinste zum quadratischen Reste \(\nu = \alpha\) gehörende \(\varphi(\omega_1, \omega_2)\) die Potenzentwicklung:
\[\varphi(\omega_1, \omega_2) = \left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} [e_1 \mathfrak{P}_1(r | \varepsilon^\mu) + \cdots + e_\lambda \mathfrak{P}_\lambda(r | \varepsilon^\mu)]; \tag{1}\]
dabei bedeutet \(\mathfrak{P}_k(r | \varepsilon^\mu)\) eine Entwicklung nach ganzen positiven Potenzen von \(r\), deren Coefficienten ganze ganzzahlige Functionen von \(\varepsilon^\mu\) sind. Als die \(\lambda\) zu \(\nu = \alpha\) gehörenden Formen \(\varphi\) können wir somit diese:
\[\varphi_k(\omega_1, \omega_2) = \left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} \mathfrak{P}_k(r | \varepsilon^\mu), \quad k = 1, 2, \ldots, \lambda \tag{2}\]
auswählen, Entwicklungen, die übrigens innerhalb der ganzen positiven \(\omega\)-Halbebene convergent sind.

Jetzt aber denke man sich in der anfänglichen Entwicklung \(\wp_{0,\mu}\)\Sic{k308} an Stelle von \(\wp_{0,\mu}\) gewählt, wobei natürlich auch in den \(C_{a,b}\) an Stelle von \(\varepsilon^\mu\) die Wurzel \(\varepsilon^{\mu'}\) treten wird. Wir erhalten dann alle zu \(\nu = \alpha\) gehörenden \(\varphi\) genau wieder in der Gestalt (1), nur dass \(\varepsilon^\mu\) durch \(\varepsilon^{\mu'}\) ersetzt ist; dabei wird übrigens keineswegs ein und dasselbe System \(e_1, \ldots, e_\lambda\) beide Male die gleiche Form \(\varphi\) darstellen. Man ordne nun die einzelnen Coefficienten in \(\mathfrak{P}_k(r | \varepsilon^\mu)\) nach Potenzen von \(\varepsilon^\mu\) an und spalte daraufhin \(\mathfrak{P}_k(r | \varepsilon^\mu)\) in die Summe:
\[\mathfrak{P}_k(r | \varepsilon^\mu) = \mathfrak{P}_{k,0}(r) + \varepsilon^\mu \mathfrak{P}_{k,1}(r) + \cdots + \varepsilon^{\mu(q-1)} \mathfrak{P}_{k,q-1}(r),\]
wo alsdann die einzelne dieser \(q\) Entwicklungen \(\mathfrak{P}_{k,i}(r)\) durchgängig \emph{ganzzahlige} Entwicklungscoefficienten aufweisen wird. Die rechte Seite von (2) stellte für alle Zahlen \(\mu = 1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\) eine Form erster Gattung dar; eine Form erster Gattung haben wir also insbesondere auch in:
\[\left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} \mathfrak{P}_{k,i}'(r) = \left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} \sum_{\mu=1}^{q-1} \varepsilon^{-\mu i} \mathfrak{P}_k(r | \varepsilon^\mu), \tag{3}\]
\emph{und hier hat die Entwicklung \(\mathfrak{P}_{k,i}'\), da sie sich folgendermassen schreibt:}
\[\mathfrak{P}_{k,i}'(r) = q \mathfrak{P}_{k,i}(r) - \sum_{l=0}^{q-1} \mathfrak{P}_{k,l}(r),\]
\emph{offenbar selbst wieder lauter ganzzahlige Coefficienten.} Durch Inversion der \(q\) für \(i = 0,\penalty300  1,\penalty300  \cdots,\penalty300  q - 1\) zu bildenden Gleichungen:
\[\mathfrak{P}_{k,i}' = \varepsilon^{-i} \mathfrak{P}_k(r | \varepsilon) + \varepsilon^{-2i} \mathfrak{P}_k(r | \varepsilon^2) + \cdots + \varepsilon^{-(q-1)i} \mathfrak{P}_k(r | \varepsilon^{q-1})\]
lässt sich aber \(\mathfrak{P}_k(r | \varepsilon^\mu)\) selbst wieder in der Gestalt:
\[\mathfrak{P}_k(r | \varepsilon^\mu) = \sum_{i=0}^{q-1} \varepsilon^{\mu i} \mathfrak{P}_{k,i}'(r)\text{\Sic{k309}}\] \NFolio{II}{578}darstellen, so dass wir die anfänglich ausgewählten \(\lambda\) Formen (2) durch die \(\lambda q\) Formen:
\[\left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} \mathfrak{P}_{k,i}'(r), \quad k = 1, 2, \cdots, \lambda; \quad i = 0, 1, \cdots, q - 1 \tag{4}\]
ausdrücken können. Unter den letzteren Formen werden somit \(\lambda\) linear-unabhängige enthalten sein; ein solches System denken wir jetzt in \(\varphi^{(1)}\), \(\varphi^{(2)}, \ldots, \varphi^{(\lambda)}\) ausgewählt, setzen weiter:
\[\varphi^{(k)}(\omega_1, \omega_2) = \left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} \mathfrak{P}^{(k)}(r) \tag{5}\]
und haben den Satz, \emph{dass die Entwicklungscoefficienten dieser \(\lambda\) linear-unabhängigen Formen erster Gattung lauter ganze Zahlen sind.} Hiermit ist unsere obige Behauptung zu einem ersten Teile thatsächlich bewiesen.

Aber indem wir jetzt des ausführlicheren \(\varphi^{(k)}(\omega_1, \omega_2 | \alpha)\) schreiben, ist weiter zu zeigen, dass auch die durch irgend eine Potenz der in (13) \Go{de-f-II-565}{p. 565} gewählten Modulsubstitution \(U\) aus \(\varphi^{(k)}(\omega_1, \omega_2 | \alpha)\) entspringende Form \(\varphi^{(k)}(\omega_1, \omega_2 | \alpha')\) stets ganzzahlige Entwicklungscoefficienten aufweist. Zu diesem Ende brauchen wir nur noch einmal auf die gegebene Herleitung der Formen (5) zurückzugreifen, indem wir insbesondere die Formel aufschreiben:
\[\varphi(\omega_1, \omega_2 | \alpha) = \frac{\sum\limits_{a,b} \left[ \mathfrak{g}_2^a \mathfrak{g}_3^b \sum\limits_{\mu=1}^{q-1} G_{a,b}(\varepsilon^\mu) \mathfrak{p}_{0,\mu}^c \right]}{z_\alpha z_\beta D_\wp \cdot (\sqrt[4]{\Delta})^{(q)}}, \tag{6}\]
welche die obige Formel (3) mit (5) \Go{de-2-6-3-s4}{§ 4} zusammenfasst; hierbei ist \(G_{a,b}(\varepsilon^\mu)\) eine ganze ganzzahlige Function des zugefügten Argumentes, wie aus der früheren Entwicklung ohne weiteres folgt. Übt man nun die Substitution \(\omega' \equiv \frac{\varkappa\omega}{\varkappa^{-1}}\) aus, so kann man durch leichte Umsetzung:
\[\sum_{\mu=1}^{q-1} G_{a,b}(\varepsilon^\mu) \mathfrak{p}_{0,\mu\varkappa^{-1}}^c = \sum_{\mu=1}^{q-1} H_{a,b}(\varepsilon^\mu) \mathfrak{p}_{0,\mu}^c \tag{7}\]
machen, und dabei ist \(H_{a,b}(\varepsilon^\mu)\) diejenige ganzzahlige Function von \(\varepsilon^\mu\), welche aus \(G_{a,b}(\varepsilon^\mu)\) bei Ersatz von \(\varepsilon^\mu\) durch \(\varepsilon^{\mu\varkappa^{-1}}\)\Sic{k392} hervorgeht. Da aber rechter Hand in (7) wieder die Summe über \(\mu = 1, \cdots, q - 1\) zu nehmen ist, so wird die Potenzentwicklung dieser Summe nach \(r\) offenbar wieder ganzzahlige Coefficienten aufweisen. \emph{Also hat endlich auch:}
\NFolio{II}{579}\[\varphi(\omega_1, \omega_2 | \varkappa^2 \alpha) = \frac{\sum\limits_{a,b} \left[ \mathfrak{g}_2^a \mathfrak{g}_3^b \sum\limits_{\mu=1}^{q-1} H_{a,b}(\varepsilon^\mu) \mathfrak{p}_{0,\mu}^c \right]}{z_{\varkappa^2\alpha} z_{\varkappa^2\beta} D_\wp \cdot (\sqrt[4]{\Delta})^{(q)}}\text{\Sic{k393}\Sic{k394}} \tag{8}\]
\emph{durchgehends ganzzahlige Entwicklungscoefficienten.}

Hiermit ist nun unsere obige Behauptung im vollen Umfange eingelöst, wenn man noch bemerken will, dass für die Integrale \(j(\omega | \beta)\) mit Nichtresten \(\beta\) bez. für die entsprechenden Formen erster Gattung offenbar ein ganz analoger Beweisgang eingeschlagen werden kann.

Natürlich können auch die Integrale \(j(\omega)\) des Teilungspolygons so ausgewählt werden, dass lauter ganzzahlige Entwicklungscoefficienten auftreten. Der Beweis ist hier sogar noch kürzer, da für die Darstellung der betreffenden Formen \(\varphi\) die Basis des Teilungspolygons ohne weiteres in Anwendung gebracht werden kann. Wir brauchen aber in der Folge diese Eigenschaft der Ganzzahligkeit bei den fraglichen Integralen des Teilungspolygons nicht in Anwendung zu bringen und gehen hier also auf keine Einzelheiten ein.

\SecHead{\SecMark{2-6-3-s6}{§ 6. Einführung der Entwicklungsfunctionen ψ(m) und χ(m). Minimalbasen von Integralen j(ω| α), j(ω| β)}}{§ 6.}{Einführung der Entwicklungsfunctionen \(\psi(m)\) und \(\chi(m)\). Minimalbasen von Integralen \(j(\omega | \alpha)\), \(j(\omega | \beta)\).\Fn{Vergl. hierzu die Note von \Name{Hurwitz}: „\emph{Über die Classenzahlrelationen und Modularcorrespondenzen primzahliger Stufe}“, Leipz. Berichte vom 4. Mai 1885.}}
Von den \((\lambda + \mu) \cdot \frac{q - 1}{2}\) Formen erster Gattung \(\varphi\), die wir im vorigen Paragraphen auswählten, gehen wir jetzt durch Integration zu den Integralen selbst zurück, und zwar schreiben wir dabei:
\[2i\pi q j(\omega) = \int \varphi d\widetilde{\omega}. \tag{1}\]
Für die Entwicklungen der \(j(\omega | \alpha)\) und \(j(\omega | \beta)\) nach Potenzen von \(r\) benutzen wir alsdann die nachfolgende Bezeichnungsweise:
\[\left\{\begin{aligned} j_i(\omega | \alpha) &= \sum \frac{\psi_i(m)}{m} r^{\frac{m}{q}}, \quad m \equiv \alpha \Mod{q}, \\ j_k(\omega | \beta) &= \sum \frac{\chi_k(m)}{m} r^{\frac{m}{q}}, \quad m \equiv \beta \Mod{q}, \end{aligned}\right. \tag{2}\]
wobei \(m\) jedesmal alle ganzen positiven, der hinzugesetzten Congruenz genügenden Zahlen zu durchlaufen hat; der Index \(i\) bezieht sich dabei auf die Zahlen \(1,\penalty300  2,\penalty300  \ldots,\penalty300  \lambda\) und entsprechend \(k\) auf \(1,\penalty300  2,\penalty300  \ldots,\penalty300  \mu\).

Zufolge der Festsetzung (1) und der Entwicklungen des vorigen Paragraphen sind die \(\psi_i(m)\) ganze Zahlen, und wir haben, wie man \NFolio{II}{580}sieht, die Entwicklungscoefficienten der \(\frac{q - 1}{2}\) Integrale \(j_i(\omega | \alpha)\), \(j_i(\omega | \alpha'), \ldots\) mit dem gleichen \(i\) durch das gemeinsame Symbol \(\psi_i(m)\) zusammengefasst. \emph{Für alle positiven quadratischen Reste \(m\) von \(q\) haben wir damit \(\lambda\) zahlentheoretische Functionen \(\psi_1(m)\), \(\psi_2(m), \ldots, \psi_\lambda(m)\) definiert, die für alle genannten Werte \(m\) \Sp{ganzzahlige} Werte bekommen.} Ganz Entsprechendes gilt bei den Integralen \(j(\omega | \beta)\). Hier haben wir wieder die Coefficienten der \(\frac{q - 1}{2}\) Integrale \(j_k(\omega | \beta)\), \(j_k(\omega | \beta'), \ldots\) mit dem gleichen Index \(k\) in eins zusammengefasst und haben so \(\mu\) \emph{zahlentheoretische Functionen \(\chi_1(m), \ldots, \chi_\mu(m)\), die für alle quadratischen Nichtreste \(m > 0\) definiert sind, und die für alle diese Argumente durchgängig ganzzahlige Werte haben.}

Man schreibe jetzt:
\[j_i'(\omega | \alpha) = \sum_{k=1}^{\lambda} e_{ik} j_k(\omega | \alpha), \tag{3}\]
indem man unter den \(e_{ik}\) \(\lambda^2\) ganze Zahlen einer von Null verschiedenen Determinante versteht. Die neuen Integrale \(j_i'(\omega | \alpha)\) werden dann alle bisher namhaft gemachten Eigenschaften der ursprünglichen teilen. Indem wir aber, einem früheren Brauche folgend, das System \(j_1(\omega | \alpha), \ldots, j_\lambda(\omega | \alpha)\) als eine \emph{Basis} bezeichnen, fragt es sich, ob \emph{jedes} System von Integralen \(j_1'(\omega | \alpha), \ldots, j_\lambda'(\omega | \alpha)\), welches alle bis jetzt aufgezählten Eigenschaften und also insbesondere \emph{ganzzahlige} Entwicklungsfunctionen \(\psi_i'(m)\) aufweist, durch unsere Basis in der Gestalt (3) vermöge \emph{ganzer} Zahlen \(e_{ik}\) darstellbar ist.

Hierüber entscheiden wir vermöge der bei solcher Gelegenheit stets eintretenden Überlegung und weisen zu diesem Zwecke der Basis
\[[j_1(\omega | \alpha), j_2(\omega | \alpha), \ldots, j_\lambda(\omega | \alpha)] \tag{4}\]
zuvörderst eine gewisse Discriminante zu. Man verstehe nämlich unter 1, \(\alpha_1\), \(\alpha_2, \ldots\) der Reihe nach alle positiven quadratischen Reste von \(q\) und bilde die Matrix mit unendlich vielen Verticalreihen:
\[\begin{vmatrix} \psi_1(1), & \psi_1(\alpha_1), & \psi_1(\alpha_2), & \ldots \\ \hdotsfor{4} \\ \psi_\lambda(1), & \psi_\lambda(\alpha_1), & \psi_\lambda(\alpha_2), & \ldots \end{vmatrix}. \tag{5}\]
Nach den Elementen der Determinantentheorie ist leicht evident, dass jedenfalls nicht alle unendlich vielen \(\lambda\)-gliedrigen Unterdeterminanten der Matrix (5) verschwinden können; in diesem Falle wären nämlich die Integrale der Basis (4) von einander linear-abhängig. \emph{Den grössten gemeinsamen Teiler aller \(\lambda\)-gliedrigen Unterdeterminanten der Matrix \((5)\)} \NFolio{II}{581}\emph{benennen wir nun als Discriminante der Basis \((4)\) und bezeichnen sie für den Augenblick durch \(D_\psi\).}

Es ist nun jedenfalls \(D_\psi\) eine von Null verschiedene ganze Zahl, die wir als positiv annehmen können. Man setze dann den Fall, es sei \(D_\psi > 1\), und benenne mit \(p\) einen von 1 verschiedenen Primteiler von \(D_\psi\). Man wird annehmen dürfen, dass die Elemente der ersten Horizontalreihe in (5) nicht sämtlich durch \(p\) teilbar sind; man würde sonst \(j_1(\omega | \alpha)\) durch \(p^{-1} j_1(\omega | \alpha)\) ersetzen können. Andrerseits aber sind alle \(\lambda\)-gliedrigen Unterdeterminanten von (5) durch \(p\) teilbar; denn \(p\) teilt die Discriminante \(D_\psi\). Indem man \(1 \leqq \nu < \lambda\) nimmt, setze man, es seien bereits alle \((\nu + 1)\)-gliedrigen Unterdeterminanten der Matrix:
\[\begin{vmatrix} \psi_1(1), & \psi_1(\alpha_1), & \psi_1(\alpha_2), & \ldots \\ \hdotsfor{4} \\ \psi_{\nu+1}(1), & \psi_{\nu+1}(\alpha_1), & \psi_{\nu+1}(\alpha_2), & \ldots \end{vmatrix} \tag{6}\]
durch \(p\) teilbar, während sich doch eine \(\nu\)-gliedrige Determinante, aus den \(\nu\) ersten Reihen (5) entnommen, vorfinden mag, die prim gegen \(p\) ist. Die letztere Determinante mag die Verticalreihen mit den Argumenten \(\alpha_{i_1}\), \(\alpha_{i_2}, \ldots, \alpha_{i_\nu}\) aufweisen; nach den voraufgehenden Sätzen ist übrigens \(\nu\) wenigstens gleich 1 und höchstens gleich \((\lambda - 1)\), wie wir schon angaben.

Man bilde jetzt endlich die Matrix:
\[\begin{vmatrix} \psi_1(\alpha_{i_1}), & \psi_1(\alpha_{i_2}), & \ldots, & \psi_1(\alpha_{i_\nu}) \\ \psi_2(\alpha_{i_1}), & \psi_2(\alpha_{i_2}), & \ldots, & \psi_2(\alpha_{i_\nu}) \\ \hdotsfor{4} \\ \psi_{\nu+1}(\alpha_{i_1}), & \psi_{\nu+1}(\alpha_{i_2}), & \ldots, & \psi_{\nu+1}(\alpha_{i_\nu}) \end{vmatrix} \tag{7}\]
und benenne die \(\nu\)-gliedrigen Unterdeterminanten derselben, immer abwechselnd mit positivem und negativem Zeichen versehen, durch \(e_1\), \(e_2, \ldots, e_{\nu+1}\); dabei soll \(e_l\) aus (7) durch Auslassung der \(l^{\text{ten}}\) Horizontalreihe hervorgehen. \emph{Hier ist denn nach dem, was voraufgeht, \(e_{\nu+1}\) sicher eine gegen \(p\) prime ganze Zahl.}

Da zufolge unserer Annahme alle \((\nu + 1)\)-gliedrigen Unterdeterminanten von (6) durch \(p\) teilbar sind, so wird, wie man leicht überblickt, für alle positiven quadratischen Reste \(m\) von \(q\) die Congruenz bestehen:
\[e_1 \psi_1(m) + e_2 \psi_2(m) + \cdots + e_{\nu+1} \psi_{\nu+1}(m) \equiv 0, \Mod{p}. \tag{8}\]
Weil hier nun \(e_{\nu+1}\) prim gegen \(p\) ist, so können wir eine ganze Zahl \(e_0\) finden, welche die Congruenz \(e_0 e_{\nu+1} \equiv 1 \Mod{p}\) befriedigt. Schreibt man alsdann endlich \(e_0 e_i = e_i'\), so ergiebt sich die Congruenz:
\NFolio{II}{582}\[e_1'\psi_1(m)+e_2'\psi_2(m)+\cdots+e_\nu'\psi_\nu(m)+\psi_{\nu+1}(m)\equiv 0\Mod{p}\tag{9}\]
für \emph{alle} positiven Reste \(m\) von \(q\). Also wird auch noch das Integral:
\[j_{\nu+1}'(\omega | \alpha)=\frac{e_1'j_1(\omega | \alpha)+\cdots+e_\nu'j_\nu(\omega | \alpha)+j_{\nu+1}(\omega | \alpha)}{p}\]
eine für alle \(m\) \emph{ganzzahlige} Entwicklungsfunction \(\psi_{\nu+1}'\) aufweisen. Indem wir aber \(j_{\nu+1}'\) an Stelle von \(j_{\nu+1}\) in unsere Basis (4) einführen, wird die so geänderte Basis die Discriminante \(D_\psi:p\) besitzen. \emph{Durch wiederholte Anwendung dieses Schlussverfahrens wird man schliesslich zu einer Basis \((4)\) von der Discriminante \(1\), d. i. zu einer Minimalbasis gelangen können.}

Liegt eine Minimalbasis von Integralen \(j(\omega | \alpha)\) vor, so können wir offenbar stets eine endliche Reihe von Null verschiedener \(\lambda\)-gliedriger Unterdeterminanten der Matrix (5) auswählen, die einen gemeinsamen Teiler \(>1\) nicht mehr aufweisen. Man halte diesen Satz für eine spätere Anwendung fest.

Die Minimalbasis (4) ist jetzt insoweit bestimmt, \emph{dass wir nur noch eine Substitution \((3)\) mit ganzzahligen \(e_{ik}\) der Determinante eins, \(|e_{ik}|=1\), ausüben dürfen.} Indessen sehen wir davon ab, hier noch eine besondere Auswahl zu treffen.

Dass übrigens im Falle der Integrale \(j(\omega | \beta)\) völlig analoge Entwicklungen gelten, brauchen wir kaum noch hinzuzusetzen.

\SecHead{\SecMark{2-6-3-s7}{§ 7. Arithmetische Definition der ψ₁(m) bei q=7 und q=11. Das allgemeine binäre Entwicklungsprincip}}{§ 7.}{Arithmetische Definition der \(\psi_1(m)\) bei \(q=7\) und \(q=11\). Das allgemeine binäre Entwicklungsprincip.}
Im Bisherigen haben wir auf functionentheoretischem Wege für die Primzahlstufe \(q\) gewisse \((\lambda+\mu)\) Entwicklungsfunctionen \(\psi_i(\alpha)\), \(\chi_k(\beta)\) als existierend erkannt. Wir werden jetzt der Frage näher treten, ob es möglich ist, diese zahlentheoretischen Functionen \(\psi_i(\alpha)\), \(\chi_k(\beta)\) auch in einer directen und also \emph{arithmetischen} Art zu definieren. Hier geben uns nun in der That die Entwicklungen im Kap. 3 des vorigen Abschnittes eine Reihe allgemeiner Ansätze. Aber wir werden vermöge derselben doch nur für die niedersten Stufenzahlen die \((\lambda+\mu)\) arithmetischen Functionen \(\psi_i\), \(\chi_k\) erschöpfend erklären können, während bei den höheren Stufen die genannten Ansätze des vorigen Abschnitts ohne weiteres nicht ausreichen.

Indem wir einen inductiven Weg gehen, handeln wir zuvörderst von der \emph{siebenten} Stufe, wo wir auf sehr bekannte Verhältnisse zurückkommen. Integrale des Teilungspolygons existieren hier noch nicht, da letzteres für \(q=7\) das Geschlecht Null hat; vielmehr kommen hier nach \Go{de-f-II-393}{p. 393} nur die drei Integrale \(j_1(\omega | 1)\), \(j_1(\omega | 2)\), \(j_1(\omega | 4)\) in \NFolio{II}{583}Betracht. Wir haben also nur \emph{eine} zahlentheoretische Function \(\psi_1(m)\), wobei wir den unteren Index 1 beibehalten, um Verwechslungen mit dem Symbol \(\psi(m)\) im sonst gebräuchlichen Sinne von I \Go{de-f-I-460}{p. 460} Formel (2) zu meiden.

Wenn wir uns direct an die Bezeichnungen von \Go{de-f-II-393}{p. 393} anschliessen sollen, so werden wir die fraglichen drei Integrale \(j(\omega | \alpha)\) in der Gestalt geben:
\[14i\pi j(\omega | \alpha)=\int z_{2\alpha}\,d\widetilde{\omega}.\tag{1}\]
Als Anfangsterme der Reihenentwicklungen haben wir dann:
\[\left\{\begin{aligned} j(\omega | 1)&=r^{\frac{1}{7}}-\frac{3}{8}r^{\frac{8}{7}}+*+\frac{4}{22}r^{\frac{22}{7}}+\cdots,\\ j(\omega | 2)&=\frac{1}{2}r^{\frac{2}{7}}-\frac{3}{9}r^{\frac{9}{7}}-\frac{1}{16}r^{\frac{16}{7}}+\frac{8}{23}r^{\frac{23}{7}}+\cdots,\\ j(\omega | 4)&=-\frac{1}{4}r^{\frac{4}{7}}+\frac{4}{11}r^{\frac{11}{7}}-\frac{3}{18}r^{\frac{18}{7}}-\frac{5}{25}r^{\frac{25}{7}}+\cdots. \end{aligned}\right.\tag{2}\]
Natürlich handelt es sich hier um eine Minimalbasis; denn die Matrix (5) \Go{de-2-6-3-s6}{§ 6} wird für den gegenwärtigen Fall nur eine Horizontalreihe aufweisen und, wie man aus (2) sieht, wird \(\psi_1(m)\) z. B. für \(m=1\) oder 2 direct gleich 1.

Hier wird nun unsere Aufgabe sein, das \emph{allgemeine arithmetische Bildungsgesetz von \(\psi_1(m)\)} aufzudecken, und zu diesem Ende müssen wir auf die Formel (2) \Go{de-f-II-393}{p. 393} zurückgehen. Indem wir in dieselbe:
\[\xi=\frac{x-7y}{2},\quad \eta=y\]
substituieren, kommt nach leichter Zwischenrechnung:
\[z_\alpha=\frac{1}{2}\sum x\,r^{\frac{x^2+7y^2}{28}},\quad \begin{aligned} x&\equiv y\Mod{2}\\ x&\equiv 4\alpha^2\Mod{7}. \end{aligned}\tag{3}\]
Ordnen wir jetzt nach ansteigenden Potenzen von \(r\) um und schreiben in gewohnter Weise:
\[j(\omega | \alpha)=\sum\frac{\psi_1(m)}{m}r^{\frac{m}{7}},\quad m\equiv\alpha\Mod{7},\tag{4}\]
so ergiebt eine kurze Zwischenbetrachtung die folgende einfache Definition der zahlentheoretischen Function \(\psi_1(m)\): \emph{Es ist \(\psi_1(m)\) gegeben durch die Summe:}
\[\psi_1(m)=\frac{1}{4}\sum\left(\frac{x}{7}\right)x,\tag{5}\]
\emph{bezogen auf alle Darstellungen von \(4m\) durch die ganzzahlige binäre quadratische Form:}
\[4m=x^2+7y^2.\tag{6}\]
Weitere Bedingungen treten hier nicht hinzu; denn die erste Congruenz (3) ist bei (6), wie man sieht, ohne weiteres erfüllt. Von der \NFolio{II}{584}anderen Congruenz (3), nämlich \(x\equiv 4\alpha^2\Mod{7}\), aber haben wir abgesehen, nehmen vielmehr in (6) neben \(x\equiv+4\alpha^2\) immer auch \(x\equiv-4\alpha^2\); dies ist dann in (5) durch Aufnahme des Legendre'schen Zeichens \(\left(\frac{x}{7}\right)\) und durch Zusatz des Factors \(\frac{1}{2}\) (gegenüber (3)) compensiert. --- Hiermit ist die siebente Stufe bereits erledigt\Fn{Siehe übrigens wegen \(q=7\) die Arbeit von \Name{Hurwitz}: „\emph{Über Relationen zwischen Classenanzahlen binärer quadratischer Formen u. s. w.}“ Math. Ann. Bd. 25 p. 183 ff. (1884).}.

Das Geschlecht der Hauptcongruenzgruppe \emph{elfter} Stufe war 26, und das Teilungspolygon dieser Stufe hat \(p=1\); \emph{hier also haben wir fünf Functionen \(\psi_i(\alpha)\), \(\chi_k(\beta)\).} Aber der eben bei \(n=7\) benutzte Ansatz (4) \Go{de-f-II-563}{p. 563} liefert uns nur erst eine einzige dieser Functionen: Es gehört nämlich unter den drei zu \(q=11\) gehörenden \(z_\alpha\)-Systemen nur das in (1) \Go{de-f-II-403}{p. 403} gegebene im absoluten Sinne zur elften Stufe; wir gewinnen also auf dem bezeichneten Wege nur erst \emph{eine} Reihe von fünf Integralen \(j_1(\omega | 1)\), \(j_1(\omega | 3)\), \(\ldots\), \(j_1(\omega | 4)\), während die übrigen vier Reihen noch unbekannt bleiben. Indem wir die Betrachtung der 21 übrigen Integrale auf den folgenden Paragraphen verschieben, machen wir hier nur erst folgende Angaben: Das Bildungsgesetz der fraglichen fünf Integrale
\[j_1(\omega | \alpha)=\sum\frac{\psi_1(m)}{m}r^{\frac{m}{11}},\quad m\equiv\alpha\Mod{11},\tag{7}\]
ist demjenigen der drei Integrale 7\textsuperscript{ter} Stufe (4) genau analog. Ohne die Rechnung noch einmal auführlich\Sic{k310} abzuleiten, geben wir gleich an: \emph{Es ist für \(q=11\):}
\[\psi_1(m)=\frac{1}{4}\sum\left(\frac{x}{11}\right)x,\tag{8}\]
\emph{summiert über alle Darstellungen von \(4m\) durch die ganzzahlige binäre quadratische Form:}
\[4m=x^2+11y^2\tag{9}\]
\emph{vermöge ganzer positiver oder negativer Zahlen \(x\), \(y\)}\Fn{Vergl. die Note von \Name{Hurwitz} „\emph{Über Relationen u. s. w.}“ in den Leipziger Berichten vom 15. December 1884.}.

Die in den beiden Fällen \(q=7, 11\) damit erhaltenen Resultate können wir sogleich für beliebige Stufenzahlen \(q\) der Gestalt \((4h+3)\) verallgemeinern. Indem wir z. B. an die unter (3) \Go{de-f-II-355}{p. 355} gegebenen Systeme der \(z_\alpha^{(1)}\) anknüpfen, werden wir für die Primzahlstufe \(q\) gleich eine Reihe zahlentheoretischer Functionen \(\psi\), \(\chi\) in der Gestalt \(\sum\left(\frac{\xi}{q}\right)\xi\) gewinnen, summiert über alle Darstellungen von \(m\) in der Gestalt \NFolio{II}{585}\(m=f(\xi, \eta)\), wo \(f(\xi, \eta)\) eine ganzzahlige binäre quadratische Form der Determinante \(-q\) ist. Die Anzahl der auf diesem Wege für die \(q^{\text{te}}\) Stufe zu gewinnenden Functionen \(\psi_i(m)\), \(\chi_k(m)\) ist nach früheren Sätzen gleich der Anzahl ambiger Classen der Determinante \(D=-q\) vermehrt um die halbe Anzahl der übrigen Formclassen dieser Determinante. Hierbei ist übrigens, wie auch früher, die Möglichkeit nicht ausgeschlossen, dass einige dieser Formclassen durch identisches Verschwinden der zugehörigen Functionen \(\psi\), \(\chi\) ausfallen, oder dass zwei verschiedene Formclassen das nämliche \(\psi\) bez. \(\chi\) liefern. Die einzelne Formclasse liefert natürlich ein \(\psi\) oder \(\chi\), je nachdem im Sinne der Einteilung der Formen in Geschlechter jene Classe bezüglich \(q\) den Charakter \(+1\) oder \(-1\) bekommt.

Indem hier dem Bildungsgesetz der zahlentheoretischen Functionen jedesmal eine \emph{binäre} quadratische Form zu Grunde liegt, wollen wir von einem \emph{binären Entwicklungsprincip} der Integrale erster Gattung sprechen. Offenbar führt der Ansatz:
\[j=\int z_\alpha d\widetilde{\omega}\]
stets zu diesem Bildungsgesetz, mögen wir eine Primzahlstufe haben oder eine zusammengesetzte. Wir führen gleich an, dass das binäre Entwicklungsprincip ausser bei \(q=7\) auch noch für die Stufen 6 und 8 zu den gesamten Integralen erster Gattung führt, worüber wir weiter unten noch kurz Bericht erstatten. Höher hinauf aber gewinnen wir aus dem binären Princip die Integrale \(j\) immer nur erst teilweise, wie wir eben bereits bei \(q=11\) kennen lernten. Wir werden jetzt nachsehen, welches das Bildungsgesetz für die rückständigen Integrale elfter Stufe ist.

\SecHead{\SecMark{2-6-3-s8}{§ 8. Die rückständigen Entwicklungsfunctionen ψi, χk der elften Stufe. Das allgemeine quaternäre Entwicklungsprincip}}{§ 8.}{Die rückständigen Entwicklungsfunctionen \(\psi_i\), \(\chi_k\) der elften Stufe. Das allgemeine quaternäre Entwicklungsprincip.}
Neben dem im vorigen Paragraphen benutzten Ansatze zur Bildung von Integralen \(j\) hatten wir in \Go{de-2-6-3-s2}{§ 2} unter (5) noch einen zweiten Ansatz in Vorschlag gebracht, der sich auf die Integration quadratischer Verbindungen von ganzen Modulformen erster Stufe gründete. Hier bei \(q=11\) können wir zu diesem Ende das aus (7) \Go{de-f-II-332}{p. 332} entspringende Modulsystem der
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum(-1)^{\frac{\xi+\eta}{2}}r^{\frac{\xi^2+11\eta^2}{264}}\tag{1}\]
brauchen, wobei wir als Summationsbedingungen die nachfolgenden anzumerken haben:
\NFolio{II}{586}\[\xi\equiv 5\alpha\Mod{11},\quad \xi\equiv\eta\equiv\pm 1\Mod{6}.\tag{2}\]
Diese sechs Moduln \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_3\), \(\ldots\) werden freilich erst durch Multiplication mit \(\sqrt{\Delta}\) zu Moduln \emph{elfter} Stufe normiert; aber man sieht, dass die quadratischen Verbindungen \(\mathsf{A}_\alpha\mathsf{A}_{\alpha'}\), auf die allein es hier ankommt, ohne weiteres absolut zur elften Stufe gehören. Zum Zwecke der weiterhin folgenden Rechnungen schreiben wir hier gleich einige Anfangsglieder der nach ansteigenden Potenzen von \(r\) angeordneten Reihen auf:
\[\left\{\begin{aligned} \frac{1}{2}\mathsf{A}_0&=\frac{2\pi}{\omega_2}r^{\frac{1}{2}}(1-r-r^2+r^5+r^7+\cdots),\\ \mathsf{A}_1&=\frac{2\pi}{\omega_2}r^{\frac{1}{22}}(1-r+*-r^3+\cdots),\\ \mathsf{A}_3&=\frac{2\pi}{\omega_2}r^{\frac{9}{22}}(*-r+2r^2+*\cdots),\\ \mathsf{A}_9&=\frac{2\pi}{\omega_2}r^{\frac{15}{22}}(1-r-r^2-r^3+\cdots),\\ \mathsf{A}_5&=\frac{2\pi}{\omega_2}r^{\frac{3}{22}}(-1+*+2r^2+r^3+\cdots),\\ \mathsf{A}_4&=\frac{2\pi}{\omega_2}r^{\frac{5}{22}}(-1+r+r^2-r^3+\cdots). \end{aligned}\right.\tag{3}\]
Unsere sechs Moduln \(\mathsf{A}_\alpha\) liefern 21 quadratische Verbindungen \(\mathsf{A}_\alpha\mathsf{A}_\alpha\)\Sic{k395}, und indem aus den weiter folgenden Entwicklungen leicht hervorgehen wird, dass diese 21 Verbindungen von einander linear-unabhängig sind, \emph{finden wir alle \(21\) noch fehlenden Integrale elfter Stufe in der Gestalt:}
\[\int\mathsf{A}_\alpha\mathsf{A}_{\alpha'}d\widetilde{\omega}.\tag{4}\]

Unter den damit gewonnenen 21 Integralen steht zunächst dasjenige des Teilungspolygons, nämlich:
\[88i\pi j(\omega | 0)=\int\mathsf{A}_0^2\,d\widetilde{\omega},\tag{5}\]
für sich. Es lässt sich dieses Integral auch als das elliptische Integral des Transformationspolygons auffassen, und in dieser Eigenschaft hatten wir es bereits oben (\Go{de-f-II-435}{p. 435}) zu benutzen gehabt. Natürlich ist es eines unter zwölf gleichberechtigten Integralen, welch' letztere wir sämtlich aus den 21 Integralen (4) zusammensetzen können.

Indem man nur die Anfangsterme in (3) zu Paaren mit einander multipliciert, wird evident, dass die 20 noch fehlenden Integrale zur Hälfte Integrale \(j(\omega | \alpha)\) sind, zur andern Hälfte Integrale \(j(\omega | \beta)\). Da aber die Integrale (7) des vorigen Paragraphen zu den \(j(\omega | \alpha)\) gehörten, \emph{so haben wir für \(q=11\) drei zahlentheoretische Functionen \(\psi_i(m)\) und zwei Functionen \(\chi_k(m)\).}

\NFolio{II}{587}Wir wenden uns nun zuvörderst zur Betrachtung der beiden Functionen \(\psi_2\) und \(\psi_3\) und haben zu diesem Zwecke zu schreiben:
\[\left\{\begin{aligned} 22i\pi j_2(\omega | \alpha)&=\int\mathsf{A}_{\alpha^3}^2\,d\widetilde{\omega},\\ 22i\pi j_3(\omega | \alpha)&=\int\mathsf{A}_{3\alpha^3}\mathsf{A}_{9\alpha^3}d\widetilde{\omega}, \end{aligned}\right.\tag{6}\]
während wir natürlich andrerseits für diese beiden Reihen zu je fünf Integralen die Bezeichnungen:
\[\left\{\begin{aligned} j_2(\omega | \alpha)&=\sum\frac{\psi_2(m)}{m}r^{\frac{m}{11}},\quad m\equiv\alpha\Mod{11},\\ j_3(\omega | \alpha)&=\sum\frac{\psi_3(m)}{m}r^{\frac{m}{11}},\quad m\equiv\alpha\Mod{11}, \end{aligned}\right.\tag{7}\]
beibehalten.

Zur arithmetischen Definition unserer neuen zahlentheoretischen Functionen \(\psi_2\), \(\psi_3\) müssen wir auf
\[\mathsf{A}_\alpha\mathsf{A}_{\alpha'}=\left(\frac{2\pi}{\omega_2}\right)^2\sum(-1)^{\frac{\xi+\eta+\zeta+\vartheta}{2}}r^{\frac{\xi^2+\zeta^2+11\eta^2+11\vartheta^2}{264}}\tag{8}\]
zurückgehen und unter Obacht auf die im Einzelfall stattfindenden Summationsbedingungen nach ansteigenden Potenzen von \(r\) umordnen. \emph{Dabei werden wir \(\psi_2(m)\) und \(\psi_3(m)\) augenscheinlich im Anschluss an alle Darstellungen von \(24m\) in der \Sp{quaternären} Form:}
\[24m=\xi^2+\zeta^2+11\eta^2+11\vartheta^2\tag{9}\]
\emph{durch ungerade, gegen \(3\) prime Zahlen \(\xi\), \(\zeta\), \(\eta\), \(\vartheta\) zu definieren haben.}

Durch Zeichenwechsel der darstellenden Zahlen gewinnen wir von einem Quadrupel \(\xi\), \(\zeta\), \(\eta\), \(\vartheta\) aus deren gleich \emph{sechzehn}; aber wir wollen unter den sechzehn so gemeinten Darstellungen jeweils nur eine einzelne durch die nachfolgende Vorschrift fixieren: Da es sich in (9) für \(\psi_2\) und \(\psi_3\) um quadratische Reste \(m\) handelt, so kann keine der Zahlen \(\xi\), \(\zeta\) durch 11 teilbar sein; \emph{wählen wir also die Vorzeichen von \(\xi\) und \(\zeta\) so, dass sie selbst quadratische Reste von \(11\) sind!} Die Vorzeichen von \(\eta\) und \(\vartheta\) sollen dann so bestimmt werden, \emph{dass einmal \(\xi\) und \(\eta\), andrerseits \(\zeta\) und \(\vartheta\) mod. \(3\) einander congruent sind.} Dadurch bleiben wir zugleich mit den ursprünglichen Summationsbedingungen (2) in Übereinstimmung.

Hiernach gelten nun die Erklärungen: \emph{Für \(\psi_2(m)\) nehme man nur diejenigen Darstellungen \((9)\), bei welchen \(\xi\) und \(\zeta\) \Sp{modulo} \(11\) \Sp{congruent} ausfallen; \(\psi_2(m)\) bedeutet die Anzahl solcher Darstellungen, bei denen die Summe der vier darstellenden Zahlen durch \(4\) teilbar ist, vermindert um die Anzahl der übrigen Darstellungen \((9)\) dieser Art.} Andrerseits nehme man alle Darstellungen (9), \emph{bei denen \(\xi\) und \(\zeta\) \Sp{modulo} \(11\) \Sp{incon-}} \NFolio{II}{588}\emph{\Sp{gruent} sind; da ist dann \(2\psi_3(m)\) wieder die Anzahl aller Darstellungen dieser Art mit \(\xi+\zeta+\eta+\vartheta\equiv 0\Mod{4}\), vermindert um die Anzahl der übrigen Darstellungen.} Wir mussten hier aber \(2\psi_3\) statt \(\psi_3\) schreiben, weil nämlich jede der beiden Darstellungen \((\xi,\penalty300  \zeta,\penalty300  \eta,\penalty300  \vartheta)\) und \((\zeta,\penalty300  \xi,\penalty300  \vartheta,\penalty300  \eta)\) bei der eben bezeichneten Abzählung besonders gezählt wurde, während doch bei (6) nur \emph{eine} von ihnen zur Geltung kommt.~---

Es erübrigt, in entsprechender Weise die beiden Entwicklungsfunctionen \(\chi_1(m)\) und \(\chi_2(m)\) zu discutieren. Hier haben wir zu setzen:
\[\left\{\begin{aligned} 44i\pi j_1(\omega | \beta)&=\int\mathsf{A}_0\mathsf{A}_{-3\beta^3}d\widetilde{\omega},\\ 22i\pi j_2(\omega | \beta)&=\int\mathsf{A}_{-4\beta^3}\mathsf{A}_{-9\beta^3}d\widetilde{\omega}, \end{aligned}\right.\tag{10}\]
sowie andrerseits:
\[\left\{\begin{aligned} j_1(\omega | \beta)&=\sum\frac{\chi_1(m)}{m}r^{\frac{m}{11}},\\ j_2(\omega | \beta)&=\sum\frac{\chi_2(m)}{m}r^{\frac{m}{11}}, \end{aligned}\right\} m\equiv\beta\Mod{11}.\tag{11}\]

Die arithmetische Definition von \(\chi_2(m)\) schliesst sich sehr eng an die über die \(\psi_i\) gemachten Angaben an. Da jetzt \(m\) Nichtrest ist, so werden sich unter den Darstellungen (9) auch solche finden, bei denen eine der Zahlen \(\xi\), \(\zeta\) durch 11 teilbar ist. \emph{Doch schliessen wir zunächst solche Darstellungen von \(24m\) in der quaternären Form \((9)\), bei denen \(\xi\) oder \(\zeta\) Multiplum von \(11\) ist, aus und fixieren die Vorzeichen der \(\xi\), \(\zeta\), \(\eta\), \(\vartheta\) bei den übrig bleibenden Darstellungen genau nach der vorhin gegebenen Vorschrift.} Wie man dann leicht ins einzelne verfolgt, \emph{wird \(2\chi_2(m)\) gleich der Anzahl derjenigen unter den fraglichen Darstellungen, bei denen \(\xi+\zeta+\eta+\vartheta\equiv 0\Mod{4}\) wird, vermindert um die Anzahl der übrigen Darstellungen.}

Es bleibt endlich nur noch die arithmetische Definition von \(\chi_1(m)\) zu geben übrig, und hier handelt es sich um alle diejenigen Darstellungen eines Nichtrestes \(m\) in der Gestalt (9), \emph{bei denen eine der Zahlen \(\xi\), \(\zeta\) ein Vielfaches von \(11\) ist.} Jetzt passen die obigen Festsetzungen über die Vorzeichen nicht mehr vollständig: wir setzen etwa fest, \emph{dass die durch \(11\) teilbare unter den Zahlen \(\xi\), \(\zeta\) positiv genommen werden soll, während wir im übrigen an den obigen Bestimmungen festhalten.} Die Function \(2\chi_1(m)\) ist demnächst wieder genau wie bisher als \emph{Differenz zweier Anzahlen von Darstellungen} zu definieren.~---

Im Anschluss hieran liesse sich übrigens leicht auch die Entwicklungsfunction des elliptischen Integrals \(j(\omega | 0)\) --- und zwar in besonders einfacher Weise --- definieren. Wir gehen hierauf indessen nicht mehr besonders ein und gedenken nur noch kurz der Verallgemeinerung \NFolio{II}{589}der gefundenen Gesetze. Zu ähnlichen Verhältnissen gelangen wir offenbar stets von den Ansätzen (5) \Go{de-f-II-563}{p. 563} aus und gewinnen solchergestalt im Anschluss an das binäre des vorigen Paragraphen \emph{ein quaternäres Entwicklungsprincip} für die Integrale der Congruenzgruppen. Dasselbe basiert im Einzelfalle auf Darstellungen des Reihenexponenten \(m\) in Gestalt einer quaternären quadratischen Form, und zwar entsprechend einer Gleichung:
\[\sigma m=f(\xi, \eta)+f'(\zeta, \vartheta),\tag{12}\]
wo \(f\) und \(f'\) zwei binäre Formen sind. Die ganze Zahl \(\sigma\) war vorhin gleich 24; sie kann aber je nach den gebrauchten Modulsystemen auch noch einige andere Werte bedeuten und wird insbesondere gleich 1, wenn wir von den Modulsystemen (2) \Go{de-f-II-355}{p. 355} ausgehen.

\SecHead{\SecMark{2-6-3-s9}{§ 9. Angabe einiger Resultate über die Integrale niederer zusammengesetzter Stufenzahlen}}{§ 9.}{Angabe einiger Resultate über die Integrale niederer zusammengesetzter Stufenzahlen.}
Das binäre und das quaternäre Entwicklungsprincip, wie wir dieselben vorstehend kennen lernten, reichen auch noch für die überall endlichen Integrale der Stufen 6, 8, 9 aus. Wir nehmen aber auf die Integrale dieser Stufen hier um so lieber gleich Bezug, als wir einige von ihnen weiterhin gelegentlich zu gebrauchen haben.

Die Hauptcongruenzgruppe \emph{sechster} Stufe \(\Gamma_{72}\) hat \(p=1\), und das zugehörige elliptische Integral erster Gattung haben wir in Bd. I \Go{de-f-I-690}{p. 690} bereits angegeben; es hatte die Gestalt:
\[j(\omega)=\int\sqrt[6]{\Delta}\,d\widetilde{\omega}.\tag{1}\]
Indem wir andrerseits explicite entwickeln:
\[j(\omega)=\sum\frac{\chi(m)}{m}r^{\frac{m}{6}},\quad m\equiv 1\Mod{6},\tag{2}\]
werden wir die Bedeutung der arithmetischen Function sechster Stufe \(\chi(m)\) entweder aus (3) \Go{de-f-II-374}{p. 374} oder aber vermöge der Darstellung \(\sqrt[6]{\Delta}=\sqrt[8]{\Delta}\sqrt[24]{\Delta}\) aus (5) \Go{de-f-II-374}{p. 374} und (4) \Go{de-f-II-377}{p. 377} durch Multiplication ableiten. Wir finden, was wir hier natürlich nicht noch eingehend ausrechnen, die nachfolgende Definition: \emph{Es ist:}
\[\chi(m)=\frac{1}{2}\sum\left(\frac{\xi}{3}\right)\xi,\tag{3}\]
\emph{summiert über alle Darstellungen von \(m\) in der Gestalt:}
\[m=\xi^2+3\eta^2\tag{4}\]
\emph{vermöge irgend welcher ganzer Zahlen \(\xi\), \(\eta\).} Als Anfangsglieder berechnet man daraufhin:
\NFolio{II}{590}\[j(\omega)=r^{\frac{1}{6}}-\frac{4}{7}r^{\frac{7}{6}}+\frac{2}{13}r^{\frac{13}{6}}+\cdots.\tag{5}\]

Bei der \emph{achten} Stufe hat man erstlich die ausgezeichnete hyperelliptische \(\Gamma_{48}\) vom Geschlechte \(p=2\), die wir in I \Go{de-f-I-652}{p. 652} auffanden. Die beiden zugehörigen überall endlichen Integrale finden wir durch Integration der in (7) \Go{de-f-II-378}{p. 378} gegebenen Moduln \(z_0\), \(z_1\) und schreiben, wie gewohnt:
\[j_k(\omega)=\sum\frac{\chi(m)}{m}r^{\frac{m}{8}},\quad m\equiv 2k-1\Mod{8}.\tag{6}\]
\emph{Die eine bei der Gruppe \(\Gamma_{48}\) achter Stufe auftretende zahlentheoretische Function \(\chi(m)\) ist zu definieren durch:}
\[\chi(m)=\frac{1}{2}\sum\left(\frac{-1}{\xi}\right)\xi,\tag{7}\]
\emph{summiert über alle ganzzahligen Darstellungen von \(m\) in der binären Form:}
\[m=\xi^2+2\eta^2.\tag{8}\]
Die Anfangsglieder der Reihenentwicklungen für unsere beiden Integrale sind dabei nach (7) \Go{de-f-II-378}{p. 378}:
\[\left\{\begin{aligned} j_1&=r^{\frac{1}{8}}-\frac{1}{9}r^{\frac{9}{8}}-\frac{6}{17}r^{\frac{17}{8}}+\cdots,\\ j_2&=\frac{2}{3}r^{\frac{3}{8}}-\frac{6}{11}r^{\frac{11}{8}}+\frac{2}{19}r^{\frac{19}{8}}+\cdots. \end{aligned}\right.\tag{9}\]

Aber wir haben bei der \emph{achten} Stufe noch eine zweite zahlentheoretische Function, und bei dieser tritt, an Stelle der eben zur Geltung gekommenen quadratischen Form \((1, 0, 2)\), die Form \((1, 0, 4)\) in Kraft. In der That haben wir ja noch die drei Integrale \(j\) der \emph{ausgezeichneten \(\Gamma_{96}\) achter Stufe} zu betrachten, denen wir auf Grund der Angaben von \Go{de-f-II-30}{p. 30} die Gestalt verleihen:
\[\left\{\begin{aligned} 8i\pi j_1(\omega)&=\int\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\,\vartheta_2\,d\widetilde{\omega},\\ 8i\pi j_2(\omega)&=\int\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\,\vartheta_0\,d\widetilde{\omega},\\ 8i\pi j_3(\omega)&=\int\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\,\vartheta_3\,d\widetilde{\omega}\FnM. \end{aligned}\right.\tag{10}\]\FnT{Es sind diese Integrale in historischer Beziehung insofern interessant, als sie die ersten Beispiele sind, an denen Hr. \Name{Hurwitz} seine neuen Principien der Theorie der Modularcorrespondenzen durchführte; siehe die Note „\emph{Zur Theorie der Modulargleichungen}“ in den Göttinger Nachrichten vom 3. November 1883.}
Bei der Entwicklung dieser Integrale nach ansteigenden Potenzen von \(r\) werden wir auf die eine zur \(\Gamma_{96}\) gehörende Entwicklungsfunction geführt:
\NFolio{II}{591}\[\chi(m)=\frac{1}{2}\sum\left(\frac{-1}{\xi}\right)\xi,\tag{11}\]
\emph{summiert über alle Darstellungen von \(m\) in der Gestalt:}
\[m=\xi^2+4\eta^2\tag{12}\]
\emph{durch ganze Zahlen \(\xi\), \(\eta\).} Man hat dann für die drei in Rede stehenden Integrale die Darstellungen:
\[\left\{\begin{aligned} j_1(\omega)&=\sum(-1)^{\frac{m-1}{4}}\frac{\chi(m)}{m}r^{\frac{m}{4}},\\ j_2(\omega)&=2\sum(-1)^{\frac{m-1}{4}}\frac{\chi(m)}{m}r^{\frac{m}{8}},\\ j_3(\omega)&=2\sum\frac{\chi(m)}{m}r^{\frac{m}{8}}, \end{aligned}\right\} m\equiv 1\Mod{4}.\text{\Sic{k396}}\tag{13}\]

Bei den gesamten Integralen \(j\) der \emph{neunten} Stufe, sowie bei einigen Integralen \(j\) der \emph{zehnten} Stufe kommt ausschliesslich das quaternäre Entwicklungsprincip in Betracht.

Die Hauptcongruenzgruppe neunter Stufe gehörte zum Geschlechte \(p=10\), und ein volles Modulsystem hatten wir nach \Go{de-f-II-31}{pag. 31} in den vier dritten Teilwerten \(\sigma_{\lambda, \mu}\). Die zehn quadratischen Verbindungen derselben liefern, mit \(\sqrt[3]{\Delta}\) multipliciert, die zehn Formen erster Gattung, \emph{und also gewinnen wir die fraglichen Integrale in der Gestalt:}
\[j(\omega)=\int\sigma_{\lambda\mu}\sigma_{\lambda'\mu'}\sqrt[3]{\Delta}\,d\widetilde{\omega}.\tag{14}\]
Von hier aus zeigt man leicht, dass dem quaternären Entwicklungsprincip im vorliegenden Falle Darstellungen der Exponenten \(m\) in der Gestalt:
\[8m=\xi^2+\zeta^2+3\eta^2+3\vartheta^2\tag{15}\]
zu Grunde liegen. Wir gehen indessen auf das Nähere hier nicht ein.

Bei der zehnten Stufe gedenken wir nur kurz der ausgezeichneten \(\Gamma_{120}\), welche zu einer hyperelliptischen \(F_{120}\) hinführte, und zwar vom Geschlecht \(p=5\). Die fünf Integrale \(j\) dieser \(\Gamma_{120}\) stellten wir bereits einmal in I \Go{de-f-I-655}{p. 655} dar. Aber wir gewinnen einen directeren Einblick in das Bildungsgesetz dieser Integrale, wenn wir an das \Go{de-f-II-389}{p. 389} studierte System der \(\mathsf{A}_\alpha\) anknüpfen. \emph{Die sechs quadratischen Verbindungen dieser drei Moduln liefern zunächst sechs Integrale:}
\[j=\int\mathsf{A}_\alpha\mathsf{A}_{\alpha'}\,d\widetilde{\omega},\tag{16}\]
zwischen denen aber infolge der Identität \(\mathsf{A}_0^2+\mathsf{A}_1\mathsf{A}_2=0\) eine lineare Relation besteht. Nach (1) \Go{de-f-II-388}{p. 388} wird die eine hier in Betracht kommende zahlentheoretische Function \(\chi(m)\) durch Anzahlen von Darstellungen des Exponenten \(m\) vermöge der Gleichung:
\NFolio{II}{592}\[2m=\xi^2+\zeta^2+5\eta^2+5\vartheta^2\tag{17}\]
zu definieren sein. Doch gehen wir darauf wieder nicht näher ein und schliessen hier überhaupt unsere Untersuchung über die Bildungsgesetze der Integrale erster Gattung \(j\) ab.

\SecHead{\SecMark{2-6-3-s10}{§ 10. Weitere Fragestellungen über die Integrale erster Gattung}}{§ 10.}{Weitere Fragestellungen über die Integrale erster Gattung.}
Zum Schlusse des vorliegenden Kapitels berichten wir noch kurz über ein paar weitere Problemstellungen, die man an die betrachteten Integrale erster Gattung anschliessen wird.

Im Voraufgehenden haben wir allenthalben von \emph{additiven Constanten} abgesehen, welche bei Ausübung einer Modulsubstitution zu einem Integrale \(j(\omega)\) hinzutreten. Es ist natürlich, dass man der Untersuchung gerade auch die Wendung auf diese additiven Constanten geben kann, was dann zu der Betrachtung der \emph{Periodeneigenschaften} unserer Integrale \(j(\omega)\) hinführt. Einige Beispiele müssen hinreichen, um den Charakter der in dieser Richtung liegenden Entwicklungen zu kennzeichnen.

Indem wir jetzt für die sechste Stufe des genaueren schreiben:
\[j(\omega)=\int\limits_{i\infty}^{\omega}\sqrt[6]{\Delta}\,d\widetilde{\omega},\tag{1}\]
haben wir, wie man leicht bemerkt, für dieses Integral gegenüber \(S\) und \(T\) das Verhalten anzumerken:
\[j(\omega+1)=-\varrho^2j(\omega),\quad j\left(\frac{-1}{\omega}\right)=-j(\omega)+\int\limits_{i\infty}^{0}dj(\omega),\]
\(\varrho\) in sehr gewohnter Weise als 3\textsuperscript{te} Einheitswurzel \(e^{\frac{2i\pi}{3}}\) gebraucht. Der Wert der Integrationsconstanten in der zweiten unter diesen Formeln ist nicht ohne weiteres angebbar. Wir werden demnach, um unsere Formeln zu vereinfachen, statt \(j(\omega)\) das Integral \(u(\omega)\) vermöge der Gleichung:
\[j(\omega)=u(\omega)\cdot\int\limits_{i\infty}^{0}dj(\omega)\tag{2}\]
einführen. \emph{Dieses Integral sechster Stufe \(u(\omega)\) zeigt dann gegenüber \(S\) und \(T\) das Verhalten:}
\[u(\omega+1)=-\varrho^2u(\omega),\quad u\left(\frac{-1}{\omega}\right)=-u(\omega)+1.\tag{3}\]
Durch Combination lernt man das Verhalten von \(u\) gegenüber einer beliebigen Modulsubstitution kennen; offenbar hat man:
\NFolio{II}{593}\[u\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\pm\varrho^\nu u(\omega)+a+b\varrho,\tag{4}\]
wo \(a\) und \(b\) ganze Zahlen sind. Als additive Constante treten hier also \emph{aus dritten Einheitswurzeln gebildete ganze complexe Zahlen hinzu.}

Ein Paar primitiver Perioden für das elliptische Gebilde sechster Stufe wird hiernach durch \(\varrho\), 1 geliefert. Es liegt also der \emph{äquianharmonische Fall} vor, was wir auch schon aus I \Go{de-f-I-686}{p. 686} wissen. Wie übrigens die arithmetische Abhängigkeit der ganzen Zahl \((a+b\varrho)\) von der gerade ausgeübten Modulsubstitution direct zu definieren sein mag, ist zur Zeit durchaus eine offene Frage\Fn{Die bezüglichen Entwicklungen des \Sp{Herausgebers} in den Mathem. Ann. Bd. 30 p. 348 führen die hier vorliegende Frage nur auf ihre einfachste Gestalt zurück. Vergl. übrigens wegen der Abbildung der Modulteilung vermöge der Function \(u(\omega)\) die l. c. pag. 364 ff. gegebene ausführliche Untersuchung des Herausgebers.}.

Für die \emph{achte} Stufe scheint erwähnenswert, dass die drei Integrale \(j(\omega)\) der \(\Gamma_{96}\) einzeln genommen \emph{elliptisch} sind. Man findet nämlich, wie wir nicht näher ausführen, dass das einzelne dieser Integrale zu einer Untergruppe \(\Gamma_{24}\) des Geschlechtes \(p=1\) gehört. Gegenüber einer beliebigen Substitution dieser \(\Gamma_{24}\) zeigt dann \(j(\omega)\) das Verhalten:
\[j'=j+a+ib,\tag{5}\]
wo \(a\) und \(b\) wieder ganze Zahlen sind. Es entspringt daraus das Resultat: \emph{Die Fläche \(F_{96}\) lässt sich durch vierfache Überlagerung einer elliptischen Fläche von harmonischem Doppelverhältnis herstellen.}

Auch die hyperelliptische \(\Gamma_{48}\) lässt sich leicht erledigen. Wir merken betreffs derselben nur an, \emph{dass die Moduln der \(F_{48}\) im Sinne von} \Go{de-f-II-528}{p. 528} \emph{arithmetisch dem Zahlgebiete der achten Einheitswurzeln angehören.}

Verweilen wir etwa noch einen Augenblick bei den drei Integralen \(j_1\), \(j_2\), \(j_4\) der siebenten Stufe, um insbesondere das in I \Go{de-f-I-706}{p. 706} vorläufig angegebene Periodenschema der Normalintegrale abzuleiten. Die \(\Gamma_{168}\) hat zufolge ihres Polygons \Go{de-fig-1-086}{Fig. 86} in I \Go{de-f-I-370}{p. 370} sieben erzeugende Substitutionen \(v_0\), \(v_1\), \(\ldots\) \(v_6\), wobei sich eine, z. B. \(v_0\), durch die übrigen ausdrücken lässt. Den sechs Substitutionen \(v_1\), \(v_2\), \(\ldots\), \(v_6\) entsprechen nun sechs primitive Periodenwege auf der geschlossenen Fläche \(F_{168}\) des Geschlechtes \(p=3\). Versehen wir die drei \(j_\alpha\) mit einem solchen gemeinsamen Factor, dass \(j_1(v_0(\omega))\) gleich \(j_1(\omega)+1\) wird, so ändert sich das einzelne \(j_\alpha\) bei Ausübung von \(v_1\), \(\ldots\), \(v_6\) um die Beträge \(\varepsilon\), \(\varepsilon^2\), \(\ldots\), \(\varepsilon^6\) in irgend einer bestimmten Reihenfolge; \(\varepsilon\) ist dabei im gewohnten Sinne für \(e^{\frac{2i\pi}{7}}\) gebraucht. Es ist dieses Verhalten \NFolio{II}{594}der in Rede stehenden Integrale eine einfache Folge des Umstandes, dass einmal \(j_\alpha\) gegenüber \(S\) den Factor \(\varepsilon^\alpha\) annimmt (cf. \Go{de-f-II-583}{p. 583}), während andrerseits die Substitutionen \(v_1\), \(\ldots\), \(v_6\) aus \(v_0\) durch wiederholte Transformation vermöge \(S\) hervorgehen. Nehmen wir noch hinzu, wie die letzthin immer durch \(U\) bezeichnete Modulsubstitution (13) \Go{de-f-II-565}{p. 565} auf die \(j_\alpha\) wirkt, so kommt nach leichter Zwischenbetrachtung das Resultat: \emph{Gegenüber einer beliebigen Substitution der \(\Gamma_{168}\) nehmen die drei Integrale \(j_\alpha\) als simultane Perioden die drei conjugierten ganzen complexen Zahlen aus siebenten Einheitswurzeln:}
\[h_1\varepsilon^\alpha+h_2\varepsilon^{2\alpha}+\cdots+h_6\varepsilon^{6\alpha}\tag{6}\]
\emph{an;} die \(h\) sind hier als von \(\alpha\) unabhängige ganze rationale Zahlen zu denken.

Man findet solchergestalt jeder modulo 7 mit 1 congruenten Modulsubstitution drei conjugierte Zahlen (6) eindeutig zugeordnet, und wir können auf Grund dieses Ergebnisses eine Beziehung herstellen zwischen den gruppentheoretischen Fragen der Modultheorie und jener allgemeinen Zahlentheorie, wie sie insbesondere durch Hrn. \Name{Dedekind} im letzten Supplement seines oft genannten Werkes durchgeführt ist. Hier im speciellen kommt der Kreisteilungskörper siebenten Grades zur Geltung. Dabei ist das Fundament aller sich hier anschliessenden Untersuchungen der Umstand, \emph{dass der Combination zweier Operationen der \(\Gamma_{168}\) die \Sp{Addition} der zu beiden Substitutionen gehörenden Zahlen \((6)\) gegenübertritt. Dieserhalb entspricht jedem System ganzer Zahlen \((6)\), das sich bei Addition und Subtraction seiner Zahlen reproduciert, insbesondere also jedem Ideale des fraglichen Kreisteilungskörpers eine Untergruppe der \(\Gamma_{168}\), welche wir durch Rückgang von den bezüglichen Zahlen \((6)\) zu den zugehörigen Modulsubstitutionen gewinnen.} Alle so zu gewinnenden Gruppen sind natürlich Untergruppen der \(\Gamma_{168}\) und gehören im Sinne von I \Go{de-f-I-362}{p. 362} der siebenten Classe an; aber wir gewinnen auf diesem Wege noch keineswegs die gesamten Untergruppen der bezeichneten Art. Denn alle diese Untergruppen enthalten gemeinsam jene ausgezeichnete Untergruppe vom Index \(\infty\), deren sämtliche Substitutionen die \(j_\alpha\) völlig unverändert lassen, d. i. ohne dass noch additive Constante zutreten; die hiermit gewonnene Gruppe ist aber noch keineswegs mit der in I \Go{de-f-I-359}{p. 359} durch \(\Gamma_{\{7\}}\) bezeichneten Gruppe identisch, vielmehr ist letztere in jener selbst erst wieder eine Untergruppe vom Index \(\infty\)\Fn{Vergl. bezüglich der im Texte angeregten Frage auch die Arbeit des \Sp{Herausgebers} „\emph{Über ausgezeichnete Untergruppen in der Gruppe der elliptischen Modulfunctionen}“ Math. Ann. Bd. 31 (1887).}.

\NFolio{II}{595}Das in I \Go{de-f-I-706}{p. 706} angegebene Periodenschema der Normalintegrale siebenter Stufe entspringt nun einfach so: Die eben betrachteten Integrale haben, insofern wir den erzeugenden Substitutionen \(v_1\), \(\ldots\), \(v_6\) sechs primitive Periodenwege zuordnen, zunächst das Schema:
\[\begin{array}{c|ccc|ccc} & a_1, & a_2, & a_3 & b_1, & b_2, & b_3 \\ \hline j_1 & \varepsilon, & \varepsilon^2, & \varepsilon^4 & \varepsilon^3, & \varepsilon^6, & \varepsilon^5 \\ j_2 & \varepsilon^2, & \varepsilon^4, & \varepsilon & \varepsilon^6, & \varepsilon^5, & \varepsilon^3 \\ j_4 & \varepsilon^4, & \varepsilon, & \varepsilon^2 & \varepsilon^5, & \varepsilon^3, & \varepsilon^6 \end{array}\]
Um von hier aus drei Normalintegrale für die gerade ausgewählte Zerschneidung der \(F_{168}\) zu gewinnen, haben wir zu schreiben:
\[u_\alpha=\frac{7-i\sqrt{7}}{28}\left\{(\varepsilon^{6\alpha}-\varepsilon^{2\alpha})j_1+(\varepsilon^{5\alpha}-\varepsilon^{4\alpha})j_2+(\varepsilon^{3\alpha}-\varepsilon^\alpha)j_4\right\}.\tag{7}\]
Die leichte Umrechnung des eben angeführten Schemas vermöge dieser Gleichungen (7) ergiebt dann gerade das in I \Go{de-f-I-706}{p. 706} angeführte Periodenschema. Wir haben insbesondere im Anschluss an den damals schon angeführten Zahlwert der Periode \(\tau\) etwa das Schlussresultat: \emph{Das zu \(q=7\) gehörende Gebilde des Geschlechtes \(p=3\) lässt sich durch mehrfache Überdeckung einer solchen elliptischen Fläche herstellen, deren „reducierter“ Periodenquotient \(\frac{-1+i\sqrt{7}}{2}\) ist, deren absolute Invariante \(J\) also nach den p. \(200\) unter \((15)\) gewonnenen Resultaten:}
\[J\left(\frac{-1+i\sqrt{7}}{2}\right)=-\frac{5^3}{2^6}\]
\emph{ist.}

\ShortRule
Man kann hoffen, dass die hiermit entwickelten Ansätze bei späterer Durchführung zu beziehungsreichen Ergebnissen führen werden. Indessen weisen diese Gegenstände über unsere hier vorliegenden Ziele weit hinaus. Es muss genügen, dass wir für die Theorie der Integrale \(j\) von Primzahlstufe ein allgemeines Schema gewonnen haben, und dass wir wenigstens in den niederen Fällen die directe arithmetische Definition der zahlentheoretischen Functionen \(\psi\) und \(\chi\) erschöpfend haben geben können. Dies ist zumal alles, was wir bei der nun folgenden Theorie der Modularcorrespondenzen gebrauchen werden.

\clearpage
\UnitStart{2-6-4}{3}{VI, 4. Specielle Theorie der Modularcorrespondenzen nter Ordnung einer beliebigen Stufe}{4}
\NFolio{II}{596}\ChapNo{Viertes Kapitel.}\ChapTitle{Specielle Theorie der Modularcorrespondenzen \(n^{\text{ter}}\) Ordnung einer beliebigen Stufe.}
Es sind nun alle Vorbereitungen getroffen, um unsere eigentliche Aufgabe, nämlich die Darstellung der Theorie der Modularcorrespondenzen, zu behandeln. Wir besprachen oben (\Go{de-f-II-154}{p. 154} ff.) die sogenannten \emph{Modulargleichungen in irrationaler Form} und hatten damals bereits auf die allgemeinen Auffassungsweisen einer Theorie der Modularcorrespondenzen Bezug genommen, innerhalb welcher jene Modulargleichungen ihre naturgemässe Erklärung fanden. Hier ist es indes einfacher, die damaligen functionentheoretischen Gesichtspunkte vorerst zu meiden und statt dessen an die allgemeinen Grundlagen der Transformationstheorie anzuknüpfen, wie sie im 3\textsuperscript{ten} Kapitel des 4\textsuperscript{ten} Abschnittes (\Go{de-f-II-84}{p. 84} ff.) entworfen wurden. Indem dies sogleich in \Go{de-2-6-4-s1}{§ 1} geschehen soll, gewinnen wir auf diesem Wege eine völlig allgemeine Grundlage für die weiteren Betrachtungen.

Unsere wesentliche Aufgabe wird natürlich die sein, dass wir die Modularcorrespondenzen in die allgemeine Correspondenztheorie des vorletzten Kapitels einordnen. Wir treffen hier geradezu auf das interessanteste Beispiel zur Erläuterung jener allgemeinen Theorie und werden jetzt dem Gange der damaligen allgemeinen Entwicklung genau folgen. In diesem Sinne haben wir erstlich die \emph{Integralrelationen} klarzustellen, wie sie für die Integrale \(j\) den Modularcorrespondenzen entsprechen, und diesem Zwecke dienten die Vorbereitungen des vorigen Kapitels. Wir haben andrerseits die Modularcorrespondenzen \emph{vermöge der Primform darzustellen}, sowie endlich aus diesen Darstellungen die \emph{Anzahl der Coincidenzen} der einzelnen Correspondenz abzuzählen.

Die allgemeine Idee der Modularcorrespondenzen wurde von Hrn. \Name{Klein} in der Programmnote „\emph{Zur Theorie der elliptischen Modulfunctionen}“ (Math. Ann. Bd. 17, 1879) entwickelt. Die Durchführung, insbesondere auf Grundlage der Integrale \(j\), wurde dann von Hrn. \Name{Hurwitz} gegeben. Wie wir schon \Go{de-f-II-590}{p. 590} anführten, waren es die Modularcorrespondenzen der \(\Gamma_{96}\) \emph{achter} Stufe, bei denen Hurwitz seine Methoden \NFolio{II}{597}zuerst anwandte. Bald darauf zog derselbe auch die Correspondenzen der \emph{siebenten} Stufe in Betracht\Fn{\emph{Über Relationen zwischen Classenanzahlen binärer quadratischer Formen von negativer Determinante,} Math. Ann. Bd. 25 (1884).} und gab sodann in den Leipziger Berichten vom 4. Mai 1885 einen ersten Entwurf für eine allgemeine Theorie der Modularcorrespondenzen einer \emph{beliebigen Primzahlstufe.} Bis zu diesem Punkte sollen denn auch die Überlegungen des vorliegenden Kapitels geführt werden, wobei uns zur Erläuterung der bei beliebiger Primzahlstufe \(q\) eintretenden Verhältnisse immer der Fall \(q=11\) dienen mag.

Hr. \Name{Hurwitz} trug sich gelegentlich mit der Idee, selbst eine ausführliche Darstellung seiner Theorie der Modularcorrespondenzen zu veröffentlichen; jedoch wurde er hiervon durch seine weitergehenden Untersuchungen über algebraische Functionen abgelenkt. Möchte die vorliegende Behandlung der Modularcorrespondenzen, welche vom \Sp{Herausgeber} herrührt, in etwas jenem nicht zur Durchführung gelangten Plane entsprechen.

\SecHead{\SecMark{2-6-4-s1}{§ 1. Definition der Modularcorrespondenzen nter Ordnung. Irreducibilität, Inversibilität und Monodromiegruppe derselben}}{§ 1.}{Definition der Modularcorrespondenzen \(n^{\text{ter}}\) Ordnung. Irreducibilität, Inversibilität und Monodromiegruppe derselben.}
Es sei \(n\) irgend eine ganze positive Zahl \(>1\) und \(\omega\) ein beliebiger Punkt der positiven Halbebene. \emph{Diesem Punkte \(\omega\) soll alsdann der Punkt \(\omega'=n\omega\) correspondieren,} der als solcher natürlich wieder der positiven Halbebene angehört. Die so begründete ein-eindeutige Correspondenz zwischen zwei Punkten \(\omega\) und \(\omega'\) der positiven Halbebene setzen wir nun gleich in Beziehung \emph{mit dem regulären Polygon \(F_\mu\) irgend einer ausgezeichneten Congruenzgruppe \(\Gamma_\mu\), deren Stufe gegen die Ordnung \(n\) relativ prim ist.}

Man übertrage nämlich die Correspondenz \(\omega'=n\omega\) auf Grund der bekannten 1-\(\infty\)-deutigen Beziehung zwischen der Halbebene und der geschlossenen \emph{Fläche} \(F_\mu\) auf die letztere. Einem ersten Punkte \(\omega\) entspricht dabei ein gewisser Punkt \(x\) der Fläche \(F_\mu\), und diesem correspondiert zunächst der durch \(n\omega\) eindeutig bestimmte Punkt \(y\) der Fläche. Aber wir werden sogleich fragen, welche Lagen der Punkt \(y\) anzunehmen vermag, falls \(x\) geschlossene Wege auf der Fläche \(F_\mu\) beschreibt. Solchen Wegen entsprechen in der \(\omega\)-Halbebene die Übergänge von \(\omega\) zu den bezüglich \(\Gamma_\mu\) äquivalenten Punkten \(v_1(\omega)\), \(v_2(\omega)\), \(\cdots\). Unter allen zugeordneten Punkten \(nv_1(\omega)\), \(nv_2(\omega)\), \(\cdots\) sind aber zufolge \Go{de-f-II-105}{p. 105} ff. im ganzen \(\psi(n)\) bezüglich der \(\Gamma_\mu\) inäquivalente, wo wir dieses Symbol \(\psi(n)\) im Augenblick wieder in der \NFolio{II}{598}früheren Bedeutung von I \Go{de-f-I-460}{p. 460} Formel (2) gebrauchen. Diese \(\psi\) Punkte können wir wie früher durch die \(\psi(n)\) Repräsentanten:
\[R_0(\omega), R_1(\omega), \ldots, R_{\psi-1}(\omega)\tag{1}\]
eines zum Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) gehörenden Repräsentantensystems der \(\Gamma_\mu\) charakterisieren. Lassen wir jetzt dem Punkte \(x\) der geschlossenen \(F_\mu\) nicht nur die eine Stelle \(y\), welche \(R_0(\omega)=n\omega\) zugehört, sondern gleich alle \(\psi\) Stellen \(y_0\), \(y_1\), \(\ldots\), \(y_{\psi-1}\), wie sie den Argumenten (1) zugeordnet sind, correspondieren, so werden bei geschlossenen Wegen des \(x\) diese \(\psi\) Stellen \(y\) in einander übergehen. \emph{Die hiermit gewonnene \(\psi\)-deutige Correspondenz auf der Fläche \(F_\mu\) soll nun fortan als eine Modularcorrespondenz \(n^{\text{ter}}\) Ordnung der \(\Gamma_\mu\) benannt werden.}

Es ist vor allen Dingen evident, \emph{dass unsere Modularcorrespondenz allen Anforderungen genügt, die wir seinerzeit (p. \(523\) u. f.) an eine \Sp{algebraische} Correspondenz auf einer Riemann'schen Fläche stellten.} Die Abhängigkeit zwischen den Stellen \(x\), \(y\) ist durch ein analytisches Gesetz begründet, nämlich durch \(\omega'=n\omega\), und es entsprechen allen Punkten \(x\) ausnahmslos je \(\psi(n)\) mit \(x\) bewegliche Punkte \(y\). Es ist demnach gestattet, alle Resultate des vorletzten Kapitels auf die Modularcorrespondenzen in Anwendung zu bringen.~---

Nach den früheren Regeln über die \(\mu\) unterschiedenen Repräsentantensysteme einer ausgezeichneten Congruenzgruppe \(\Gamma_\mu\) ist übrigens evident, \emph{dass wir mit einer ersten gleich \(\mu\) Modularcorrespondenzen der fraglichen Art auf der Fläche \(F_\mu\) neben einander zu betrachten haben.} Der Übergang zu diesen \((\mu-1)\) neuen Correspondenzen von jener ersten aus ist in bekannter Weise dadurch zu bewerkstelligen, dass wir die Punkte \(y_0\), \(y_1\), \(\ldots\), \(y_{\psi-1}\) nicht wie eben dem Punkte \(x\), sondern einem der \((\mu-1)\) auf \(F_\mu\) mit \(x\) äquivalenten Punkte zuordnen. \emph{Andrerseits aber erreichen wir genau dasselbe, wenn wir den Punkt \(x\) festhalten und diesem nach einander alle \(\mu\) Systeme zu je \(\psi\) Punkten \(y\) zuordnen, wie sie den \(\mu\) unterschiedenen Repräsentantensystemen \(n^{\text{ter}}\) Ordnung der \(\Gamma_\mu\):}
\[R_0^{(i)}(\omega), R_1^{(i)}(\omega), \ldots, R_{\psi-1}^{(i)}(\omega),\quad (i=1, 2, \ldots, \mu)\tag{2}\]
\emph{zugehören.} Die einzelne unter diesen \(\mu\), durch die Transformationen der endlichen Gruppe \(G_\mu\) in einander überführbaren, Correspondenzen ist dann durch das Schema \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) des zugehörigen Repräsentantensystems eindeutig festzulegen.

Wenn man die einzelne unserer \(\mu\) Correspondenzen im Sinne der \NFolio{II}{599}Gleichungstheorie discutieren will, so liegt das Problem vor, bei gegebener Stelle \(x\) die \(\psi\) correspondierenden Stellen \(y\) zu berechnen. Bei der Behandlung dieser Aufgabe tritt nun die bereits oben (\Go{de-f-II-156}{p. 156}) erwähnte Übereinstimmung der Modularcorrespondenzen mit den Modulargleichungen in allen wesentlichen Punkten in Evidenz:

Es ist nämlich erstlich der \emph{Grad} unseres Problems, nämlich \(\psi(n)\), derselbe wie bei der Modulargleichung von der gleichen Ordnung \(n\).

Um zweitens die \emph{Monodromiegruppe} des aufgeworfenen Problems festzustellen, müssen wir die Permutationen der \(\psi\) Stellen \(y\) sammeln, welche durch geschlossene Wege der Stelle \(x\) auf der \(F_\mu\) erzielt werden können. Der letzte Cursivsatz \Go{de-f-II-107}{p. 107} ergiebt hier unmittelbar das Resultat, \emph{dass die Gruppe dieser Permutationen mit der Gruppe der Modulargleichung (cf. p. \(53\)) holoedrisch isomorph ist.} Wir werden die Correspondenz insbesondere als eine \emph{irreducibele} bezeichnen, da jene Permutationsgruppe bekanntlich transitiv ist.

Endlich müssen wir die einzelne Modularcorrespondenz \emph{invertieren.} Indem wir aber die Inversion an einem der \(\mu\) Repräsentantensysteme (2) ausführen, wird in \(R_0^{-1}\), \(R_1^{-1}\), \(\ldots\), \(R_{\psi-1}^{-1}\) wieder ein Repräsentantensystem \(n^{\text{ter}}\) Ordnung der \(\Gamma_\mu\) entspringen, nur nicht notwendig eben jenes System, von dem wir gerade ausgingen. Hier treten vielmehr jene Betrachtungen ein, denen wir mit Ausführlichkeit bei den Modulargleichungen höherer Stufe (\Go{de-f-II-122}{p. 122} ff.) nachgingen. Es ergiebt sich demgemäss: \emph{Die \(\mu\) Modularcorrespondenzen \(n^{\text{ter}}\) Ordnung der \(\Gamma_\mu\) sind \(\psi\)-\(\psi\)-deutig und gehen bei Inversion teils in sich selbst über, teils permutieren sie sich zu Paaren.}

In \emph{Grad, Monodromiegruppe} und \emph{Inversibilität} sahen wir aber seinerzeit die drei wesentlichen Eigenschaften der Modulargleichungen; und also stimmen in der That die Modularcorrespondenzen mit jenen in allen wesentlichen Punkten überein.

Es ist hier endlich besonders wichtig, für den Fall, dass \(n\) quadratische Teiler besitzt, auch noch \emph{die erweiterte Transformation} heranzuziehen, diese Ausdrucksweise im Sinne von \Go{de-f-II-48}{p. 48} gebraucht. Ihr entsprechend vereinen wir alle diejenigen Correspondenzen der \(\Gamma_\mu\) von gleichem Schema, welche sich auf die Ordnungen \(\frac{n}{\tau^2}\) beziehen, wo \(\tau\)\Sic{k397} der Reihe nach alle quadratischen Teiler von \(n\) zu durchlaufen hat. Der Grad der so entspringenden Correspondenz ist nach \Go{de-f-II-47}{p. 47} gleich \(\Phi(n)\), d. i. gleich der Teilersumme von \(n\); wir werden sie fortan schlechtweg als eine \emph{reducibele} Modularcorrespondenz \(n^{\text{ter}}\) Ordnung der \(\Gamma_\mu\) bezeichnen. Für die ausführlichen Rechnungen bietet die Betrachtung der reducibelen Correspondenzen an Stelle der irreducibelen alle jene Vorteile, \NFolio{II}{600}die wir bei entsprechender Gelegenheit im vorletzten Abschnitt, nämlich bei den Modulargleichungen und ihren Classenzahlrelationen kennen lernten. Wir werden demgemäss auch hier zumeist nur mit den reducibelen Correspondenzen der erweiterten Transformation \(n^{\text{ter}}\) Ordnung arbeiten.

\SecHead{\SecMark{2-6-4-s2}{§ 2. Der Integralansatz für die Modularcorrespondenzen sechster Stufe}}{§ 2.}{Der Integralansatz für die Modularcorrespondenzen sechster Stufe.}
Ist das Geschlecht der \(\Gamma_\mu\) Null, so führt der allgemeine Ansatz des vorigen Paragraphen zu den Modulargleichungen des vierten Abschnittes zurück, wie wir schon früher \Go{de-f-II-156}{p. 156} angaben. Der niederste, hier bei den Modularcorrespondenzen specifisch in Betracht kommende, Fall ist also derjenige der Hauptcongruenzgruppe \emph{sechster} Stufe \(\Gamma_{72}\), welche zum Geschlechte \(p=1\) gehört.

Jeder Correspondenz ordneten wir im vorletzten Kapitel ein System von \(p\) Integralrelationen:
\[\sum_{r=1}^{\alpha}j_i(y_r)=\sum_{k=1}^{p}\pi_{ik}j_k(x)+\pi_i\tag{1}\]
zu, wobei die \(j\) als Normalintegrale gedacht waren. Es wird unsere wesentlichste Aufgabe sein, diese Relationen für die einzelne Modularcorrespondenz thatsächlich zu berechnen. Dabei wollen wir übrigens kein besonderes Gewicht darauf legen, dass die \(j\) auch wirklich immer als ein System von Normalintegralen gewählt sind; wir nehmen diese Integrale vielmehr immer gleich so an, wie sie vom vorigen Kapitel geliefert werden. Die Folge ist natürlich, dass wir die Integralrelationen nicht unmittelbar in der in (1) gedachten Gestalt erreichen, sondern dass wir vielmehr im allgemeinen nur \(p\) linear-unabhängige Verbindungen der Relationen (1) gewinnen. Für unsere späteren Zwecke ist dies indessen gleichgültig, wie wir noch sehen werden.

Die Methode, welche in den niederen Fällen zur Kenntnis der Relationen (1) führt, illustrieren wir nun am Beispiele der \(\Gamma_{72}\) wie folgt. Man nehme gleich die reducibele Correspondenz der \(n^{\text{ten}}\) Ordnung vor und zwar diejenige vom Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\), wobei natürlich die Ordnung \(n\) als ungerade und relativ prim gegen 3 gewählt sein soll. Indem wir die Betrachtung von der Fläche \(F_{72}\) in das Polygon zurückverlegen, liefere der Punkt \(x\) die Stelle \(\omega\), die \(\Phi(n)\) durch die reducibele Correspondenz zugewiesenen Punkte \(y\) aber gehen über in die \(\Phi(n)\) Stellen:
\NFolio{II}{601}\[R_k(\omega)=V_k\left(\frac{A_k\omega+6B_k}{D_k}\right),\quad V_k\equiv\begin{pmatrix} D_k, & 0 \\ 0, & D_k^{-1} \end{pmatrix}\tag{2}\]
des Fundamentalpolygons, die letzteren Bezeichnungen dabei im Sinne der \Go{de-f-II-108}{p. 108} getroffenen Verabredung gebraucht. Da \(p=1\) ist, so kommt nur eine einzige Integralrelation (1) zur Geltung, wobei man gleich noch beachten wolle, dass zufolge der Congruenz \(n\equiv\pm 1\Mod{6}\) die Substitution \(V_k\) stets der \(\Gamma_{72}\) angehört. Es gilt demgemäss der Ansatz:
\[\sum_{k=0}^{\Phi(n)-1}j\left(\frac{A_k\omega+6B_k}{D_k}\right)=aj(\omega)+b,\tag{3}\]
und unsere Aufgabe ist, die Constanten \(a\) und \(b\) zu bestimmen, was durch Einsetzung der Potenzentwicklung (2) \Go{de-f-II-589}{p. 589} in den Ansatz (3) zu geschehen hat.

Zufolge der eben citierten Formel (2) \Go{de-f-II-589}{p. 589} wird \(j(i\infty)=0\). Indem wir also \(\omega=i\infty\) in (3) eintragen, \emph{entspringt erstlich} \(b=0\).

Aber weit wesentlicher ist es, dass wir die Constante \(a\) berechnen, und zu diesem Ende tragen wir erstlich in die linke Seite von (3) die eben wiederholt genannte Potenzentwicklung ein; wir finden dabei:
\[\sum_k j\left(\frac{A_k\omega+6B_k}{D_k}\right)=\sum_k\sum_{m'\equiv\pm 1}\frac{\chi(m')}{m'}e^{\frac{2m'\pi iB_k}{D_k}}r^{\frac{m'A_k}{6D_k}}.\tag{4}\]
Es sei hierbei erlaubt, in (2) \Go{de-f-II-589}{p. 589} den Summationsbuchstaben \(m\) nicht nur die Zahlen \(m=6h+1\), sondern auch \(m=6h-1\) durchlaufen zu lassen; diese Änderung gegenüber der ursprünglichen Summationsbedingung ist nur eine äusserliche, da zufolge (3) \Go{de-f-II-589}{p. 589} \(\chi(m)\) für alle Zahlen \(6h-1\) mit Null identisch ist. In (4) haben wir übrigens \(m'\) statt \(m\) gebraucht, um den Buchstaben \(m\) sogleich disponibel zu haben.

Die rechte Seite von (4) wolle man nun nach ansteigenden Potenzen von \(r\) umordnen und setze zu diesem Zwecke:
\[\frac{m'A_k}{D_k}=m.\tag{5}\]
Zufolge der rechten Seite der Identität (3) wird \(m\) in der fertig umgeordneten Reihe (4) nur noch \emph{ganzzahlige} Werte darbieten. Dieses ist auch aus der rechten Seite von (4) leicht zur Evidenz zu bringen, wenn man beachten will, dass bei stehenden \(m'\), \(A_k\), \(D_k\) die Zahl \(B_k\) jedesmal die Werte 0, 1, \(\ldots\), \(D_k-1\) anzunehmen hat. \(A_k\) als Teiler von \(n\) werde durch \(\delta\) bezeichnet, worauf:
\NFolio{II}{602}\[m'=\frac{mD_k}{A_k}=\frac{mn}{\delta^2},\quad \frac{m'B_k}{D_k}=\frac{mB_k}{\delta}\tag{6}\]
wird. Die rechte Seite der Formel (4) aber liefert jetzt:
\[\sum_m\sum_\delta\sum_B\frac{\delta^2}{mn}\chi\left(\frac{mn}{\delta^2}\right)e^{\frac{2m\pi i}{\delta}B}r^{\frac{m}{6}};\tag{7}\]
\(m\) soll hier alle positiven, gegen 6 primen Zahlen durchlaufen; bei stehendem \(m\) muss \(\delta\) alle Teiler von \(n\) durchlaufen, für welche \(m'\) ganzzahlig ausfällt; endlich ist bei stehenden \(m\), \(\delta\) die Zahl \(B\) über das Intervall 0, 1, \(\ldots\), \(n\delta^{-1}-1\) zu summieren.

Aber diese letzte Summe, nämlich die über \(B\), ist leicht auszuführen. Sei nämlich \(\delta_0\) der grösste Teiler von \(\delta\), der prim gegen \(m\) ist, so wird, da doch \(m'\) ganzzahlig ist, \(n\delta^{-1}\) durch \(\delta_0\) teilbar sein. Man hat demnach:
\[\sum_B e^{\frac{2m\pi i}{\delta}B}=0\text{ oder }=\frac{n}{\delta},\]
je nachdem \(\delta_0>1\) oder \(\delta_0=1\) ist. Damit gewinnen wir aus (7):
\[\sum_k j\left(\frac{A_k\omega+6B_k}{D_k}\right)=\sum_{m\equiv\pm 1}\left\{\frac{1}{m}r^{\frac{m}{6}}\sum_\delta\delta\chi\left(\frac{mn}{\delta^2}\right)\right\},\tag{8}\]
\emph{wo sich bei stehendem \(m\) die Summe über \(\delta\) auf alle gemeinsamen Teiler der beiden Zahlen \(m\) und \(n\) bezieht.}

Die Formel (3) liefert nun, wenn wir auch noch rechts die Reihenentwicklung eintragen:
\[\sum_m\left\{\frac{1}{m}r^{\frac{m}{6}}\sum_\delta\delta\chi\left(\frac{mn}{\delta^2}\right)\right\}=a\sum_m\frac{\chi(m)}{m}r^{\frac{m}{6}}\tag{9}\]
als eine identisch bestehende Gleichung; eben dieserhalb entspringt durch Vergleich der Coefficienten gleich hoher Potenzen das Ergebnis:
\[a\chi(m)=\sum_\delta\delta\chi\left(\frac{mn}{\delta^2}\right),\]
wo wir jetzt zur Bestimmung von \(a\) den Wert \(m=1\) eintragen wollen. Es folgt dabei einfach \(a=\chi(n)\) und übrigens nebenbei das bemerkenswerte \emph{zahlentheoretische Resultat:}
\[\chi(m)\chi(n)=\sum_\delta\delta\chi\left(\frac{mn}{\delta^2}\right);\tag{10}\]
\emph{summiert über alle gemeinsamen Teiler der beiden positiven Zahlen \(m\) und \(n\), die gegen \(6\) prim sind.}

Indem wir nun aber den durch die vorstehende Entwicklung in \NFolio{II}{603}Erfahrung gebrachten Wert \(a=\chi(n)\) in den Integralansatz sechster Stufe (3) eintragen, entspringt das nachfolgende Ergebnis: \emph{Die für die Modularcorrespondenz sechster Stufe \(n^{\text{ter}}\) Ordnung vom Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) charakteristische Integralrelation lautet:}
\[\sum_k j(R_k(\omega))=\chi(n)j(\omega),\tag{11}\]
\emph{wo die ganze Zahl \(\chi(n)\) die in \((3)\) p. \(589\) angegebene Bedeutung hat.} Wir haben hier also \emph{„gewöhnliche“ Correspondenzen von der Wertigkeit \(\chi(n)\)\Sic{k398}.} Die letztere ist insbesondere stets dann gleich Null, wenn \(n=6h-1\) ist; aber auch unter den Fällen \(n=6h+1\) sind viele, welche \(\chi(n)=0\) aufweisen. Indessen untersuchen wir dies hier nicht näher, begnügen uns vielmehr mit der nachfolgenden, unmittelbar zu ziehenden, Folgerung: \emph{Ist \(\chi(n)=0\), so sind offenbar alle \(72\) zu diesem \(n\) gehörende Correspondenzen Wertigkeitscorrespondenzen; dagegen gilt dies bei solchen Ordnungen \(n\), welche \(\chi(n)\gtrless 0\) haben, nur vom dritten Teil, d. i. von \(24\) unter jenen \(72\) Correspondenzen.} Bei den übrigen \(2\cdot 24\) Relationen (11) tritt rechter Hand eine complexe dritte Einheitswurzel als Factor hinzu, was mit den bezüglichen allgemeinen Angaben des vorletzten Kapitels bei Rücksicht auf das äquianharmonische Doppelverhältnis unserer Fläche \(F_{72}\) des Geschlechtes \(p=1\) in Übereinstimmung ist.

\SecHead{\SecMark{2-6-4-s3}{§ 3. Die Integralrelationen für die Modularcorrespondenzen siebenter Stufe}}{§ 3.}{Die Integralrelationen für die Modularcorrespondenzen siebenter Stufe\Fn{Siehe hierzu die in der Einleitung genannte Arbeit von \Name{Hurwitz} im 25\textsuperscript{ten} Annalenbande.}.}
Die eben zur sechsten Stufe gegebenen Entwicklungen sind typisch für alle jene ausgezeichneten Congruenzgruppen \(\Gamma_\mu\), bei denen nur eine einzelne arithmetische Entwicklungsfunction \(\chi(m)\) oder \(\psi(m)\) auftritt. Dies gilt abgesehen von der Stufe 6 auch noch von den Stufen 7 und 9, dagegen nicht mehr von der Hauptcongruenzgruppe der Stufen 8 und 10. Bei der achten Stufe haben wir zwei Entwicklungsfunctionen, die zu den ausgezeichneten Gruppen \(\Gamma_{48}\) und \(\Gamma_{96}\) gehören; wir werden also erst wieder analoge Verhältnisse wie bei \(n=6\)\Sic{k399} erhalten, wenn wir die \(\Gamma_{48}\) oder \(\Gamma_{96}\) einzeln behandeln. Bei der zehnten Stufe fanden wir bis jetzt überhaupt nur erst die Entwicklungsfunction \(\chi(m)\) der von der Hauptcongruenzgruppe verschiedenen \(\Gamma_{120}\); die Bildungsgesetze der übrigen Integrale dieser Stufe blieben im vorigen Kapitel unbekannt.

\NFolio{II}{604}Aus dem gesamten hiermit bezeichneten Bereich derjenigen Fälle, die sich nach Art des vorigen Paragraphen behandeln lassen, sollen hier nur \emph{die zu \(q=7\) gehörende \(\Gamma_{168}\) und die \(\Gamma_{96}\) achter Stufe} untersucht werden; wir werden nämlich nur an diese Gruppen bei unseren ferneren Überlegungen ausführlicher anknüpfen.

Indem wir mit \(q=7\) beginnen, wählen wir \(n\) prim gegen 7 und nehmen die erweiterte Transformation \(n^{\text{ter}}\) Ordnung mit dem Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\); es ist dann in gewohnter Weise zu setzen:
\[R_k(\omega)=V_k\left(\frac{A_k\omega+7B_k}{D_k}\right),\quad V_k\equiv\begin{pmatrix} D_k, & 0 \\ 0, & D_k^{-1} \end{pmatrix}\Mod{7}.\tag{1}\]
Für die drei Integrale siebenter Stufe benutzen wir die in (1) und (2) \Go{de-f-II-583}{p. 583} getroffene particuläre Auswahl und haben alsdann die \(\pi_{\alpha\gamma}\) in den Relationen:
\[\sum_k j(R_k(\omega) | \alpha)=\pi_\alpha+\sum_\gamma\pi_{\alpha\gamma}j(\omega | \gamma)\tag{2}\]
explicite zu berechnen.

Zu diesem Ende lasse man vorab eine vereinfachende Massregel eintreten. Man trage nämlich die Ausdrücke (1) für \(R_k\) in (2) ein und benutze das Verhalten der \(j\) gegenüber \(V_k\); man hat dann:
\[\sum_k j\left(\frac{A_k\omega+7B_k}{D_k} | D_k^2\alpha\right)=\pi_\alpha+\sum_\gamma\pi_{\alpha\gamma}j(\omega | \gamma).\tag{3}\]
Jetzt übe man die Substitution \(S\) aus, wodurch die linke Seite der letzten Gleichung, unter Aufnahme gleich näher zu bestimmender ganzer Zahlen \(e_k\) übergeht in:
\[\sum_k\varepsilon^{e_kD_k^2\alpha}j\left(\frac{A_k\omega+7B_k+(A_k-e_kD_k)}{D_k} | D_k^2\alpha\right).\]
Damit wir wieder zum Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) zurückgelangen, muss \(e_k\) im einzelnen Gliede dieser Summe so bestimmt werden, dass \(A_k-e_kD_k\) durch 7 teilbar wird; dies liefert:
\[e_kD_k\equiv A_k,\quad e_kD_k^2\equiv n\Mod{7},\]
so dass die linke Seite von (3) gegenüber \(S\) den Factor \(\varepsilon^{n\alpha}\) annimmt.

Indem aber die rechte Seite von (3) gegenüber \(S\) das gleiche Verhalten zeigen, d. h. auch den Factor \(\varepsilon^{n\alpha}\) annehmen muss, werden erstlich für einen quadratischen \emph{Nichtrest} \(n\) von 7 alle Coefficienten \(\pi_{\alpha\gamma}\) in (3) jedenfalls mit Null identisch sein müssen. Merken wir \NFolio{II}{605}uns demnach als erstes Resultat: \emph{Ist die Ordnung \(n\) quadratischer Nichtrest von \(7\), so lauten die drei Integralrelationen unserer Correspondenz:}
\[\sum_{k=0}^{\Phi(n)-1}j(R_k(\omega) | \alpha)=\pi_\alpha,\tag{4}\]
(wo die \(\pi_\alpha\) unbestimmt bleiben mögen). \emph{Hier haben wir also mit einer gewöhnlichen Correspondenz der Wertigkeit Null zu thun, und es zeigen dann,} wie man aus den früheren Sätzen leicht schliesst, \emph{immer gleich alle \(168\) Correspondenzen dieser Ordnung die gleiche Eigenart.}

Ist hingegen \(n\) \emph{quadratischer Rest} von 7, so wird unter den drei Coefficienten \(\pi_{\alpha, 1}\), \(\pi_{\alpha, 2}\), \(\pi_{\alpha, 4}\) auf der rechten Seite von (3) möglicherweise derjenige von Null verschieden sein, deren\Sic{k311} zweiter Index \(\gamma\equiv n\alpha\Mod{7}\) ist; die beiden anderen werden jedoch sicher verschwinden. Indem wir die additive Constante im Augenblick ganz bei Seite lassen, haben wir sonach den Ansatz:
\[\sum_k j\left(\frac{A_k\omega+7B_k}{D_k} | D_k^2\alpha\right)=c_\alpha j(\omega | n\alpha).\tag{5}\]

Es ist nunmehr dieser Ansatz (5) näher zu discutieren, und solches geschieht in der früheren Weise durch Eintragung der Reihenentwicklungen (4) \Go{de-f-II-583}{p. 583} für unsere Integrale; wir treffen hierbei auf eine Entwicklung, die derjenigen des vorigen Paragraphen genau analog ist.

Erstlich liefert die linke Seite von (5) den Ausdruck:
\[\sum_k\sum_{m'\equiv D_k^2\alpha}\frac{\psi(m')}{m'}e^{\frac{2m'\pi iB_k}{D_k}}r^{\frac{m'A_k}{7D_k}}.\tag{6}\]
Hier schreiben wir nun wieder:
\[\frac{m'A_k}{D_k}=m,\quad A_k=\delta,\]
so dass wir umgekehrt erhalten:
\[m'=\frac{mD_k}{A_k}=\frac{mn}{\delta^2},\quad \frac{m'B_k}{D_k}=\frac{mB_k}{\delta}.\]
Durch Eintragung in (6) nimmt dieser Ausdruck die Gestalt an:
\[\sum_m\sum_\delta\sum_B\frac{\delta^2}{mn}\psi\left(\frac{mn}{\delta^2}\right)e^{\frac{2m\pi iB_k}{\delta}}r^{\frac{m}{7}},\text{\Sic{k400}}\]
wobei betreffs der Summationsbedingungen Wort für Wort dasselbe gilt, wie in Formel (7) \Go{de-2-6-4-s2}{§ 2}. Die Summation über \(B\) lässt sich denn \NFolio{II}{606}auch hier wieder leicht ausführen, und wir gewinnen als explicite Gestalt der Formel (5) die nachfolgende:
\[\sum_{m\equiv n\alpha}\left\{\frac{1}{m}r^{\frac{m}{7}}\sum_\delta\delta\psi\left(\frac{mn}{\delta^2}\right)\right\}=c_\alpha\sum_{m\equiv n\alpha}\frac{\chi(m)}{m}r^{\frac{m}{7}}.\text{\Sic{k312}}\tag{7}\]
Die Coefficientenvergleichung ergiebt gerade wie im vorigen Paragraphen so auch jetzt für die eine arithmetische Function \(\psi_1\) siebenter Stufe das Gesetz:
\[\psi(m)\psi(n)=\sum_\delta\delta\psi\left(\frac{mn}{\delta^2}\right),\tag{8}\]
summiert über alle gemeinsamen Teiler \(\delta\) von \(m\) und \(n\), und wir finden somit im speciellen für den Fall relativ primer \(m\), \(n\) die Regel:
\[\psi(m)\psi(n)=\psi(mn).\]

Vor allem aber ergiebt die gerade beendete Rechnung für die in (5) mit \(c_\alpha\) bezeichnete Constante den Wert \(\psi(n)\), und damit entspringt das Resultat: \emph{Ist der Transformationsgrad \(n\) quadratischer Rest von \(7\), so lauten die zum ausgewählten Schema gehörenden Integralrelationen:}
\[\sum_{k=0}^{\Phi(n)-1}j(R_k(\omega) | \alpha)=\pi_\alpha+\psi(n)\cdot j(\omega | n\alpha).\tag{9}\]

Bei einer späteren Gelegenheit werden wir zu untersuchen haben, für welche Reste \(n\) die Zahl \(\psi(n)\) mit Null identisch ist. Heben wir gleich jetzt hervor, \emph{dass in diesen Fällen verschwindender \(\psi(n)\) alle \(168\) Correspondenzen gewöhnliche sind, und zwar von der Wertigkeit Null.} Ist \(\psi(n)\) nicht gleich Null, so wählen wir eine der Bedingung:
\[V(\omega)\equiv\frac{n^{-\frac{1}{2}}\omega}{n^{\frac{1}{2}}}, \Mod{7}\]
genügende Substitution aus und üben dieselbe auf die drei Relationen (9) aus. Solchergestalt werden wir linker Hand vom Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) zu
\[R'=RV\equiv\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\Mod{7},\tag{10}\]
geführt, und diesem besonderen Schema entspricht dann bei der Wirkung von \(V\) auf \(j(\omega | n\alpha)\) das System der Integralrelationen:
\[\sum_k j(R_k'(\omega) | \alpha)=\pi_\alpha+\psi(n)\cdot j(\omega | \alpha).\tag{11}\]
\emph{Nur zum Schema \((10)\) gehört somit bei \(\psi(n)\gtrless 0\) eine gewöhnliche Correspondenz, und zwar von der Wertigkeit \(-\psi(n)\); alle \(167\) anderen Correspondenzen \NFolio{II}{607}sind nun singuläre, was mit der schon} \Go{de-f-II-556}{p. 556} \emph{erkannten singulären Natur unserer Fläche \(F_{168}\) vereinbar ist.} Zum Beweise hat man nur zu beachten, dass einzig die mod. 7 mit 1 congruenten Substitutionen alle drei Integrale \(j(\omega | \alpha)\) bis auf additive Constante in sich überführen.

\SecHead{\SecMark{2-6-4-s4}{§ 4. Mitteilung der Integralrelationen für die zur Γ₉₆ achter Stufe gehörenden Correspondenzen}}{§ 4.}{Mitteilung der Integralrelationen für die zur \(\Gamma_{96}\) achter Stufe gehörenden Correspondenzen.}
Unter den ausgezeichneten Congruenzgruppen \emph{achter} Stufe berücksichtigen wir, wie schon gesagt, nur die Gruppe \(\Gamma_{96}\), welche alle mit \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\) und \(\begin{pmatrix} 3, & 0 \\ 0, & 3 \end{pmatrix}\) mod. 8 congruenten Modulsubstitutionen enthält. Diese Gruppe ist vom Geschlechte \(p=3\), und es gehört zu ihr als Normalcurve der \(\varphi\) die durch (2) \Go{de-f-II-29}{p. 29} gegebene Curve vierter Ordnung. Die spätere Betrachtung der Modularcorrespondenzen auf dieser \(C_4\) veranlasst uns, schon hier die Integralrelationen zusammenzustellen, welche zu den Correspondenzen der \(\Gamma_{96}\) gehören. Es wird gestattet sein, die Beweise dieser Relationen der Kürze halber zu überspringen; in der That gestalten sich dieselben durchaus gerade so, wie eben bei \(q=7\).

Die drei Integrale \(j_1\), \(j_2\), \(j_3\) der \(\Gamma_{96}\) sind \Go{de-f-II-591}{p. 591} angegeben worden, und ihre eine Entwicklungsfunction \(\chi(n)\) wurde dortselbst unter (13) im Anschluss an die binäre quadratische Form \((1, 0, 4)\) definiert. Der Transformationsgrad \(n\) hat hier nur der einen Bedingung zu genügen, eine \emph{ungerade} Zahl vorzustellen, und die einfachste Gestalt des zum Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) gehörenden Repräsentantensystems ist nach den bezüglichen allgemeinen Regeln gegeben durch:
\[R(\omega)=\frac{A\omega+8B}{D},\tag{1}\]
wo die Zahlen \(A\), \(B\), \(D\) immer wieder den bekannten Bedingungen:
\[AD=n,\quad 0\leqq B<D\tag{2}\]
zu genügen haben. Natürlich benutzen wir nach wie vor die erweiterte Transformation \(n^{\text{ter}}\) Ordnung. Ähnlich wie bei \(n=6\)\Sic{k401} beziehen wir hier übrigens die Entwicklungsfunction \(\chi(n)\) auf \emph{alle} ungeraden positiven Zahlen \(n\). Für die Zahlen \(n=4h-1\) wird dann \(\chi(n)\) stets mit Null identisch sein, da Zahlen dieser Gestalt durch die ganzzählige\Sic{k313} binäre Form \((1, 0, 4)\) nicht darstellbar sind.

\emph{Die Integralrelationen für die \(n^{\text{te}}\) Ordnung unter Benutzung des Repräsentantensystems \((1)\) lauten nun einfach:}
\NFolio{II}{608}\[\left\{\begin{aligned} \sum j_1\left(\frac{A\omega+8B}{D}\right)&=(-1)^{\frac{n-1}{4}}\chi(n)\cdot j_1(\omega),\\ \sum j_2\left(\frac{A\omega+8B}{D}\right)&=(-1)^{\frac{n-1}{4}}\chi(n)\cdot j_2(\omega),\\ \sum j_3\left(\frac{A\omega+8B}{D}\right)&=\chi(n)\cdot j_3(\omega). \end{aligned}\right.\tag{3}\]
Additive Constante treten bei der hiermit gewählten Gestalt unserer Relationen nicht auf, da für \(\omega=i\infty\) immer beide Seiten der Gleichungen zugleich verschwinden. Wann gewöhnliche und wann singuläre Correspondenzen vorliegen, wird man nun aus (3) leicht ablesen können, wenn man noch das Verhalten der \(j_1\), \(j_2\), \(j_3\) gegenüber den 96 inäquivalenten Substitutionen berücksichtigt. Merken wir etwa insbesondere gleich an, \emph{dass für \(n=4h+3\) stets gewöhnliche Correspondenzen der Wertigkeit Null vorliegen.}

\SecHead{\SecMark{2-6-4-s5}{§ 5. Primformdarstellung und Coincidenzenanzahl der Modularcorrespondenzen im Falle einer einzelnen Entwicklungsfunction, bei q=7 erläutert}}{§ 5.}{Primformdarstellung und Coincidenzenanzahl der Modularcorrespondenzen im Falle einer einzelnen Entwicklungsfunction, bei \(q=7\) erläutert.}
Die Darstellung der Modularcorrespondenzen sechster, siebenter und achter Stufe durch die Primform soll hier nicht im vollen Umfange geleistet werden. Da es sich vielmehr in allen drei Fällen um ganz ähnliche Betrachtungen handelt, so genüge die Besprechung des Falles \(q=7\).

Man setze erstlich voraus, dass die Ordnung \(n\) der Transformation \emph{quadratischer Rest von} 7 sei, und wähle übrigens für die erweiterte Transformation ein der Bedingung:
\[R_0\equiv R_1\equiv\cdots\equiv R_{\Phi-1}\equiv\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\Mod{7}\tag{1}\]
genügendes Repräsentantensystem. Die zugehörigen Integralrelationen lauten dann, wie wir im vorletzten Paragraphen fanden:
\[\sum_k j(R_k(\omega) | \alpha)=\pi_\alpha+\psi_1(n)\cdot j(\omega | \alpha),\tag{2}\]
wo \(\psi_1\) die eine bei \(q=7\) auftretende Entwicklungsfunction ist. Die \emph{Primformdarstellung} der vorliegenden Modularcorrespondenz lässt sich hier nach der allgemeinen Vorschrift \Go{de-f-II-535}{p. 535} ff. ohne weiteres leisten\Fn{Man bemerke dabei vielleicht noch, dass die Formeln (2) unmittelbar für die Normalintegrale in Gültigkeit bleiben, wenn wir nur \(\pi_\alpha\) entsprechend modificiert denken. Es ist dies eine einfache Folge des Umstandes, dass auf der rechten Seite von (2) der Coefficient des Integrals \(j(\omega | \alpha)\) von \(\alpha\) unabhängig ist.}. \NFolio{II}{609}Sind \(\omega\) und \(\omega'\) zwei variabele Punkte des Polygons \(F_{168}\), während man unter \(\omega_0\) und \(\omega_0'\) zwei specielle Lagen dieser Punkte versteht, so bilde man den Primformquotienten:
\[F(\omega, \omega'\,|\,\omega_0, \omega_0')=\left[\frac{P(\omega', \omega)P(\omega_0', \omega_0)}{P(\omega_0', \omega)P(\omega', \omega_0)}\right]^{-\psi_1(n)}\prod_k\frac{P(\omega', R_k(\omega))P(\omega_0', R_k(\omega_0))}{P(\omega_0', R_k(\omega))P(\omega', R_k(\omega_0))}.\tag{3}\]
\emph{Es liefert alsdann nach den citierten allgemeinen Erörterungen} (\Go{de-f-II-536}{p. 536}) \emph{\(F(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\) in Abhängigkeit jedes der vier Punkte \(\omega\), \(\omega'\), \(\omega_0\), \(\omega_0'\) eine algebraische Modulfunction siebenter Stufe, und es wird insbesondere durch die Gleichung:}
\[F(\omega, \omega'\,|\,\omega_0, \omega_0')=0\tag{4}\]
\emph{unsere Correspondenz in der früher ausführlich charakterisierten Weise dargestellt.}

Die übrigen 167 für die vorliegende Ordnung bestehenden Correspondenzen sind nun von den Formeln (3), (4) aus nach den früheren Sätzen leicht mit zu erledigen. Indem wir \(V_i\) ein System mod. 7 incongruenter Modulsubstitutionen durchlaufen lassen, haben wir für das einzelne \(V_i\) zu schreiben:
\[F(V_i(\omega), \omega' | V_i(\omega_0), \omega_0')=F_i(\omega, \omega'\,|\,\omega_0, \omega_0'),\]
\emph{um die zugehörige Correspondenz durch Nullsetzen von \(F_i(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\) darzustellen.} Explicite haben wir also, indem wir
\[R_kV_i=R_k^{(i)}\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\Mod{7}\tag{5}\]
setzen, für die Modulfunction \(F_i\) die Primformdarstellung:
\[\left\{\begin{gathered} F_i(\omega, \omega'\,|\,\omega_0, \omega_0')=\\ =\left[\frac{P(\omega', V_i(\omega))P(\omega_0', V_i(\omega_0))}{P(\omega_0', V_i(\omega))P(\omega', V_i(\omega_0))}\right]^{-\psi_1(n)}\prod_k\frac{P(\omega', R_k^{(i)}(\omega))P(\omega_0', R_k^{(i)}(\omega_0))}{P(\omega_0', R_k^{(i)}(\omega))P(\omega', R_k^{(i)}(\omega_0))}. \end{gathered}\right.\tag{6}\]
Man bemerke, wie sich die hiermit gegebene Darstellung der Correspondenzen siebenter Stufe in die allgemeinen Ansätze von \Go{de-f-II-550}{p. 550} ff. subsumiert. Für jedes der 168 Schemata (5) haben wir eine besondere Correspondenz zur „Minimalbasis“ im Sinne von \Go{de-f-II-549}{p. 549} ausgewählt, und zwar nur eine, dem Umstande entsprechend, dass wir bei \(q=7\) nur \emph{eine} arithmetische Function \(\psi_1\) haben. \emph{Die ausgewählte Correspondenz ist aber einfach die zum Schema \((5)\) gehörende Correspondenz erster Ordnung: \(\omega'=V_i(\omega)\), d. h. die zu \(V_i\) gehörende Transformation der Fläche \(F_{168}\) in sich.}

Der Fall eines \emph{quadratischen Nichtrestes} \(n\) subsumiert sich unmittelbar unter den allgemeinen Ansatz (6), indem jetzt stets \(\psi_1(n)=0\) \NFolio{II}{610}ist. Die Function \(F_i(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\) hat demnach jetzt einfach die Gestalt:
\[F_i(\omega, \omega'\,|\,\omega_0, \omega_0')=\prod_k\frac{P(\omega', R_k^{(i)}(\omega))P(\omega_0', R_k^{(i)}(\omega_0))}{P(\omega_0', R_k^{(i)}(\omega))P(\omega', R_k^{(i)}(\omega_0))}.\tag{7}\]

Die \emph{Coincidenzenanzahl} bei den Modularcorrespondenzen 7\textsuperscript{ter} Stufe ist in allen Fällen „gewöhnlicher“ Correspondenzen einfach nach der \Name{Cayley-Brill}'schen Formel (9) \Go{de-f-II-539}{p. 539} anzugeben; letztere Formel findet also unmittelbare Anwendung für alle Nichtreste \(n\) und unter den Resten \(n\) stets beim Schema (1). Wir können sagen, dass es sich in allen diesen Fällen um die Wertigkeit \(-\psi_1(n)\) handelt, insofern ja für die Nichtreste \(n\) die Function \(\psi_1\) verschwindet. Da die \(\Gamma_{168}\) das Geschlecht \(p=3\) besitzt, so specificiert sich die Angabe \(\alpha+\beta+2pw\) für die Coincidenzenanzahl \(\nu\) hier zu:
\[\nu=2\Phi(n)-6\psi_1(n).\tag{8}\]
Indessen erfordert diese Formel in dem speciellen Falle einer rein quadratischen Ordnung \(n\) eine Ergänzung. Hier wollen wir nämlich bei der erweiterten Transformation, gerade wie auch früher in der Theorie der Modulargleichungen, den Repräsentanten der Transformation \emph{erster} Ordnung ausschalten. \emph{Indem wir an dieser Massnahme auch in der Folge wieder festhalten, wird es sich im fraglichen Ausnahmefalle um eine \((\Phi-1)\)-\((\Phi-1)\)-deutige Correspondenz der Wertigkeit \(-\psi_1(n)+1\) handeln;} in der That fällt jetzt auf der rechten und linken Seite jeder Relation (2) ein einzelnes Glied \(j(\omega | \alpha)\) aus. Die \Name{Cayley-Brill}'sche Formel liefert demnach jetzt:
\[\nu=2\Phi(n)-2-6[\psi_1(n)-1]=2\Phi(n)-6\psi_1(n)+4.\tag{9}\]
Um beide Formeln (8) und (9) in eins zusammenzuziehen, verstehen wir unter \(\varepsilon_n\) nach früherem Brauche die 1, falls \(n\) ein reines Quadrat ist, anderenfalls aber die Null. Als Resultat kommt alsdann: \emph{Die Coincidenzenanzahl \(\nu\) ist im Falle eines Nichtrestes \(n\), sowie im Falle eines Restes beim Schema \((1)\) gegeben durch:}
\[\nu=2\Phi(n)-6\psi_1(n)+4\varepsilon_n.\tag{10}\]

Jetzt sind noch die 167 Correspondenzen (6) im Falle eines Restes \(n\) rückständig, und hier können wir einfach in der zugehörigen Function \(F_i(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\) die beiden Punkte \(\omega\), \(\omega'\) zur Coincidenz bringen, um (bei constant gedachten \(\omega_0\), \(\omega_0'\)) in \(F_i(\omega,\penalty300  \omega\,|\,\omega_0,\penalty300  \omega_0')\) eine algebraische Modulfunction von \(\omega\) zu gewinnen. Durch Abzählung der Null- und Unstetigkeitspunkte gewinnt man dann in bekannter Überlegung (\Go{de-f-II-539}{p. 539}) die jetzt gesuchte Zahl \(\nu\). Man wird gegenüber \NFolio{II}{611}der eben citierten Entwicklung hier nur die eine Änderung bemerken, dass die Anzahl der Nullpunkte von \(P(\omega, V_i(\omega))\) auf dem Polygon \(F_{168}\) nicht unmittelbar angegeben werden kann. Nennen wir diese im Augenblick noch unbekannte Zahl \(k\), \emph{so folgt im Falle eines Restes \(n\) für ein von \((1)\) verschiedenes Schema \((5)\) als Coincidenzenanzahl:}
\[\nu=2\Phi(n)-2\psi_1(n)+k\psi_1(n).\tag{11}\]

Die Anzahl \(k\) aber ist, wie man jetzt endlich bemerken wolle, als Zahl der Nullpunkte von \(P(\omega, V_i(\omega))\) nichts anderes als die Coincidenzenanzahl der Correspondenz \(\omega'=V_i(\omega)\) oder (um es mit der früheren Bezeichnung zu belegen) nichts anderes als die \emph{Anzahl der Fixpunkte der Transformation \(V_i\) der \(F_{168}\) in sich.} Nach bekannten Sätzen aus Bd. I hat man also ohne weiteres die Resultate: \emph{Es ist:}
\[k=4, 2, 3, 0,\tag{12}\]
\emph{je nachdem die Summe von \(\alpha\) und \(\delta\) bei der Substitution \(V_i\) bez. der Bedingung:}
\[\alpha+\delta\equiv 0, \pm 1, \pm 2, \pm 3, \Mod{7}\]
\emph{genügt.}

An die hiermit für \(q=7\) vollständig geleistete Bestimmung der Anzahl \(\nu\) knüpfen wir im nächstfolgenden Kapitel wieder an.

\SecHead{\SecMark{2-6-4-s6}{§ 6. Ansatz für die Integralrelationen der j(ω| α), j(ω| β) bei den Modularcorrespondenzen einer beliebigen Primzahlstufe q}}{§ 6.}{Ansatz für die Integralrelationen der \(j(\omega | \alpha)\), \(j(\omega | \beta)\) bei den Modularcorrespondenzen einer beliebigen Primzahlstufe \(q\)\Fn{Man vergl. hier die Note von \Name{Hurwitz} in den Leipziger Berichten vom 4. Mai 1885, auf welche wir schon wiederholt Bezug nahmen.}.}
Der elementare Charakter der voraufgehenden Betrachtungen beruhte auf dem Umstande, dass in den bisher erledigten Fällen jeweils nur \emph{eine} zahlentheoretische Entwicklungsfunction in Betracht kam. Wird die Anzahl dieser Functionen \(>1\), wie schon bei \(q=11\), wo wir deren fünf haben, so müssen wir bei der Aufstellung der Integralrelationen indirect verfahren. Indem wir das hiermit gemeinte Verfahren sogleich im allgemeinen Falle \(q\) (den wir im vorigen Kapitel vorbereiteten) skizzieren wollen, genügt es, wenn wir dabei allein die Integrale \(j(\omega | \alpha)\) und \(j(\omega | \beta)\) in Betracht ziehen. In der That werden wir bei den späteren Anwendungen (\Go{de-2-6-4-s9}{§ 9}) die Integrale \(j(\omega | 0)\) des Teilungspolygons durch ein indirectes Schlussverfahren gleich selbst mit erledigen, wobei uns die bezüglichen Entwicklungen des vorigen Kapitels (\Go{de-f-II-566}{p. 566} ff.) zu statten kommen sollen.

Des besseren Überblicks halber senden wir voraus, dass in den \NFolio{II}{612}nächstfolgenden Formeln \(e\), \(f\), \(g\), \(h\) als Summationsbuchstaben gebraucht werden sollen, und zwar sollen sich dieselben auf die Bereiche beziehen:
\[e, f=1, 2, \cdots, \lambda;\quad g, h=1, 2, \cdots, \mu.\]
Die Zahlen \(\lambda\), \(\mu\) haben wir dabei im Sinne des vorigen Kapitels beibehalten, wo für jeden quadratischen Rest \(\alpha\) insgesamt \(\lambda\) Integrale \(j_e(\omega | \alpha)\) ausgewählt wurden und für jeden Nichtrest \(\beta\) \(\mu\) Integrale \(j_g(\omega | \beta)\).

Indem wir jetzt bei vorgegebener Ordnung \(n\) der erweiterten Transformation am Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) wie bisher festhalten und dann in \(R_0\), \(R_1\), \(\ldots\) ein zugehöriges Repräsentantensystem bilden, ist unsere Aufgabe, \emph{die Integralsummen:}
\[\sum_{k=0}^{\Phi-1}j_e(R_k(\omega) | \alpha),\quad \sum_{k=0}^{\Phi-1}j_g(R_k(\omega) | \beta)\tag{1}\]
\emph{durch die ursprünglichen \(p\) Integrale \(q^{\text{ter}}\) Stufe linear auszudrücken.} Hierbei haben wir zur Abkürzung \(\Phi\) statt \(\Phi(n)\) geschrieben, und es ist für jede in Betracht kommende Combination \(e\), \(\alpha\), sowie für jede Combination \(g\), \(\beta\) eine Summe (1) zu bilden.

Um die gedachten Integralrelationen wirklich zu gewinnen, übe man erstlich auf \(\omega\) in (1) die Substitution \(S\) aus und berücksichtige dabei die offenbar zutreffende Congruenz:
\[S^{-n}\cdot\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\cdot S\equiv\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\Mod{q}.\]
Es ergiebt sich hieraus leicht, dass die erste Summe (1) gegenüber \(S\) den Factor \(\varepsilon^{n\alpha}\) annimmt, die zweite aber den Factor \(\varepsilon^{n\beta}\); jene erste Summe ist also in denjenigen \(\lambda\) bez. \(\mu\) Integralen linear darstellbar, welche eben diesen Factor \(\varepsilon^{n\alpha}\) gegenüber \(S\) aufnehmen, und die zweite Summe (1) entsprechend in den \(\mu\) bez. \(\lambda\) Integralen vom Factor \(\varepsilon^{n\beta}\). Wie man sieht, tritt hier die Fallunterscheidung ein, ob \(n\) quadratischer Rest oder Nichtrest von \(q\) ist. In der That werden wir gleich explicite sondern und haben als die zu discutierenden Ansätze:

\emph{I. im Falle eines quadratischen Restes \(n\) von \(q\):}
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi-1}j_e(R_k(\omega) | \alpha)&=\sum_{f=1}^{\lambda}a_{ef}(n)j_f(\omega | n\alpha),\\ \sum_{k=0}^{\Phi-1}j_g(R_k(\omega) | \beta)&=\sum_{h=1}^{\mu}b_{gh}(n)j_h(\omega | n\beta), \end{aligned}\right.\tag{2}\]

\NFolio{II}{613}\emph{II. im Falle eines quadratischen Nichtrestes \(n\) von \(q\):}
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi-1}j_e(R_k(\omega) | \alpha)&=\sum_{h=1}^{\mu}c_{eh}(n)j_h(\omega | n\alpha),\\ \sum_{k=0}^{\Phi-1}j_g(R_k(\omega) | \beta)&=\sum_{f=1}^{\lambda}d_{gf}(n)j_f(\omega | n\beta). \end{aligned}\right.\tag{3}\]

Hierzu gleich die nachfolgenden Erläuterungen: Erstlich sollten wir bei diesen Ansätzen strenge genommen allenthalben rechter Hand additive Constante hinzunehmen; aber dieselben sind, wie früher, als unwesentlich um der einfachen Schreibweise der Formeln willen stets ausgelassen. Ferner: Die Coefficienten \(a\), \(b\), \(c\), \(d\) auf den rechten Seiten von (2) und (3) werden natürlich mit wechselndem \(n\) andere und andere Werte darbieten; in diesem Sinne haben wir sie in (2) und (3) gleich als Functionen der Ordnung \(n\) geschrieben, wobei dann natürlich Functionen \(a(n)\) und \(b(n)\) nur für Reste, Functionen \(c(n)\) und \(d(n)\) nur für Nichtreste \(n\) in Betracht kommen. Es ist aber sehr zu betonen, \emph{dass in der einzelnen unserer Formeln \((2)\), \((3)\) die Zahlwerte \(a\) bez. \(b\), \(c\), \(d\) unabhängig sind von dem besonderen Reste \(\alpha\) bez. dem besonderen Nichtreste \(\beta\).} Dies sieht man leicht ein, wenn man auf das \(\omega\) der einzelnen Formel (2), (3) die schon \Go{de-f-II-565}{p. 565} eingeführte Substitution \(U\) ausübt und dabei die leicht zu verificierende Congruenz:
\[U^{-1}\cdot\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\cdot U\equiv\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}, \Mod{q}\]
in Betracht zieht. Man hat also (immer unter Gebrauch des einmal ausgewählten Schemas) beim einzelnen Reste \(n\) insgesamt \(\lambda^2\) Coefficienten \(a_{ef}\) und \(\mu^2\) Coefficienten \(b_{gh}\), dagegen bei einem Nichtreste \(n\) im ganzen \(\lambda\mu\) Coefficienten \(c_{eh}\) und ebenso viele \(d_{gf}\).

Zur näheren Untersuchung der in Rede stehenden Coefficienten schreibe man jetzt explicite:
\[R_k(\omega)=V_k\left(\frac{A_k\omega+qB_k}{D_k}\right),\quad V_k\equiv\begin{pmatrix} D_k, & 0 \\ 0, & D_k^{-1} \end{pmatrix}\]
und trage demnächst die im vorigen Kapitel \Go{de-f-II-579}{p. 579} gegebenen Potenzentwicklungen für unsere Integrale ein. Indem wir dann immer nach ansteigenden Potenzen linker Hand umordnen, tritt eine Rechnung ein, wie wir sie in den voraufgehenden Paragraphen öfter durchgeführt haben; z. B. für die erste Reihe (2) finden wir linker Hand in der nach ansteigenden Potenzen von \(r\) geordneten Entwicklung den Coefficienten der Potenz \(r^{\frac{m}{q}}\) in der typischen Gestalt:
\NFolio{II}{614}\[\sum_\delta\delta\psi_e\left(\frac{mn}{\delta^2}\right),\text{\Sic{k402}}\]
wo sich die Summe auf die gemeinsamen Teiler \(\delta\) von \(m\) und \(n\) bezieht. Der Vergleich der Coefficienten gleicher Potenzen rechts und links ergiebt alsdann in unseren vier Fällen (2), (3) die Resultate:
\[\left\{\begin{aligned} \sum_\delta\delta\psi_e\left(\frac{mn}{\delta^2}\right)&=\sum_{f=1}^{\lambda}a_{ef}(n)\psi_f(m),\quad \left(\frac{n}{q}\right)=+1, \left(\frac{m}{q}\right)=+1,\\ \sum_\delta\delta\chi_g\left(\frac{mn}{\delta^2}\right)&=\sum_{h=1}^{\mu}b_{gh}(n)\chi_h(m),\quad \left(\frac{n}{q}\right)=+1, \left(\frac{m}{q}\right)=-1,\\ \sum_\delta\delta\psi_e\left(\frac{mn}{\delta^2}\right)&=\sum_{h=1}^{\mu}c_{eh}(n)\chi_h(m),\quad \left(\frac{n}{q}\right)=-1, \left(\frac{m}{q}\right)=-1,\\ \sum_\delta\delta\chi_g\left(\frac{mn}{\delta^2}\right)&=\sum_{f=1}^{\lambda}d_{gf}(n)\psi_f(m),\quad \left(\frac{n}{q}\right)=-1, \left(\frac{m}{q}\right)=+1, \end{aligned}\right.\tag{4}\]
wobei die für den einzelnen dieser Fälle charakteristischen Legendre'schen Zeichen immer gleich rechter Hand angefügt sind. Diese Formeln sollen uns nun zur Bestimmung der \(a\), \(b\), \(c\), \(d\) das Fundament abgeben.

Zuvörderst folgert man aus (2) und (3) vermöge der linearen Unabhängigkeit der Integrale \(j(\omega | \alpha)\), \(j(\omega | \beta)\) leicht, \emph{dass die \(a_{ef}(n)\) etc. eindeutige arithmetische Functionen von \(n\) sind.} Um aber über diese Functionen Genaueres anzugeben, benutzen wir nun den Umstand, dass die linken Seiten der Gleichungen (4) durchgehends symmetrisch von \(m\) und \(n\) abhängen. Also wird auch z. B. in der ersten Formel (4), wo \(m\) und \(n\) zugleich quadratische Reste von \(q\) sind, die rechter Hand stehende Summe ihren Wert bei Vertauschung von \(m\) und \(n\) nicht ändern. Ein Gleiches gilt auch für die dritte Formel (4), in welcher \(m\) und \(n\) gleichfalls im quadratischen Charakter modulo \(q\) übereinstimmen; wir haben also die Ergebnisse:
\[\left\{\begin{aligned} \sum_{f=1}^{\lambda}a_{ef}(n)\psi_f(m)&=\sum_{f=1}^{\lambda}a_{ef}(m)\psi_f(n),\text{ für }\left(\frac{n}{q}\right)=+1, \left(\frac{m}{q}\right)=+1,\\ \sum_{h=1}^{\mu}c_{eh}(n)\chi_h(m)&=\sum_{h=1}^{\mu}c_{eh}(m)\chi_h(n),\text{ für }\left(\frac{n}{q}\right)=-1, \left(\frac{m}{q}\right)=-1. \end{aligned}\right.\tag{5}\]
Stimmen aber \(m\) und \(n\) in ihren quadratischen Charakteren mod. \(q\) nicht überein, so liefern in analoger Art die zweite und vierte Relation (4), mit einander combiniert, das Resultat:
\NFolio{II}{615}\[\sum_{h=1}^{\mu}b_{gh}(n)\chi_h(m)=\sum_{f=1}^{\lambda}d_{gf}(m)\psi_f(n),\text{ für }\left(\frac{n}{q}\right)=1, \left(\frac{m}{q}\right)=-1.\tag{6}\]

Jetzt bilde man die erste Relation (5) bei einem einzelnen vorgelegten Reste \(n\) und bei stehend gedachtem \(e\), indem man für \(m\) der Reihe nach \(\lambda\) specielle Reste \(m_1\), \(m_2\), \(\ldots\), \(m_\lambda\) einträgt. Die letzteren können wir nach \Go{de-f-II-580}{p. 580} so gewählt denken, dass die \(\lambda\)-gliedrige Determinante \(|\psi_f(m_{f'})|\) einen von Null verschiedenen Wert hat. Die damit bei stehendem \(e\) für jeden Rest \(n\) gewonnenen \(\lambda\) Gleichungen fassen wir als solche für die \(\lambda\) unbekannten Grössen \(a_{e1}(n)\), \(\ldots\), \(a_{e\lambda}(n)\) auf. Unser Gleichungssystem hat eine von Null verschiedene Determinante, und die rechten Seiten sind ersichtlich lineare homogene Verbindungen der \(\lambda\) von \(n\) abhängenden Functionen \(\psi_1(n)\), \(\ldots\), \(\psi_\lambda(n)\) mit von \(n\) unabhängigen, durch die Auswahl der \(m_1\), \(m_2\), \(\ldots\), \(m_\lambda\) fest bestimmten, Coefficienten. Durch Auflösung des fraglichen Gleichungssystems finden wir das sehr wichtige Ergebnis: \emph{Es ist \(a_{ef}(n)\) eine lineare homogene Function der \(\lambda\) Werte \(\psi_1(n)\), \(\ldots\), \(\psi_\lambda(n)\):}
\[a_{ef}(n)=\alpha_{ef}^{(1)}\psi_1(n)+\alpha_{ef}^{(2)}\psi_2(n)+\cdots+\alpha_{ef}^{(\lambda)}\psi_\lambda(n)\tag{7}\]
\emph{mit Coefficienten \(\alpha_{ef}\), die von \(n\) unabhängig sind.}

Es könnte scheinen, dass die \(\lambda\) Coefficienten \(a_{ef}\)\Sic{k314} vielleicht noch von den particulär ausgewählten \(\lambda\) Resten \(m_f\) abhängig sein möchten. \emph{Es sind indessen die \(\alpha_{ef}^{(1)}\), \(\ldots\), \(\alpha_{ef}^{(\lambda)}\) gewisse \(\lambda\) bei der \(q^{\text{ten}}\) Stufe für stehende Combination \((ef)\) eindeutig bestimmte Grössen.} Könnten wir nämlich die Function \(a_{ef}(n)\) für alle positiven Reste \(n\) noch durch ein zweites Zahlsystem \(\overline{\alpha}_{ef}^{(1)}\), \(\ldots\), \(\overline{\alpha}_{ef}^{(\lambda)}\) ebenfalls in der Gestalt (7) darstellen, so gäbe es augenscheinlich ein System nicht durchgehends verschwindender Zahlen \(\alpha_1\), \(\ldots\), \(\alpha_\lambda\), welches der Gleichung
\[\alpha_1\psi_1(n)+\alpha_2\psi_2(n)+\cdots+\alpha_\lambda\psi_\lambda(n)=0\]
für jeden Rest \(n\) genügte. Damit aber wären offenbar die \(\lambda\) Integrale \(j_1(\omega | \alpha)\), \(\ldots\), \(j_\lambda(\omega | \alpha)\) linear-abhängig.

Die übrigen Relationen (5), (6) ziehen wir nun zu völlig analogem Gebrauche heran. \emph{Indem wir zusammenfassen, ergeben sich die Darstellungen:}
\[\left\{\begin{aligned} a_{ef}(n)&=\alpha_{ef}^{(1)}\psi_1(n)+\alpha_{ef}^{(2)}\psi_2(n)+\cdots+\alpha_{ef}^{(\lambda)}\psi_\lambda(n),\\ b_{gh}(n)&=\beta_{gh}^{(1)}\psi_1(n)+\beta_{gh}^{(2)}\psi_2(n)+\cdots+\beta_{gh}^{(\lambda)}\psi_\lambda(n), \end{aligned}\right.\tag{8}\]
\emph{sowie entsprechend für die \(c\), \(d\):}
\[\left\{\begin{aligned} c_{eh}(n)&=\gamma_{eh}^{(1)}\chi_1(n)+\gamma_{eh}^{(2)}\chi_2(n)+\cdots+\gamma_{eh}^{(\mu)}\chi_\mu(n),\\ d_{gf}(n)&=\delta_{gf}^{(1)}\chi_1(n)+\delta_{gf}^{(2)}\chi_2(n)+\cdots+\delta_{gf}^{(\mu)}\chi_\mu(n). \end{aligned}\right.\tag{9}\] \NFolio{II}{616}Dabei beziehen sich natürlich die Formeln (8) auf die Reste \(n\), die Formeln (9) auf die Nichtreste. \emph{Überall aber sind die Coefficientensysteme \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) von \(n\) unabhängig und eindeutig bestimmt.} Wie man sie zu bestimmen vermag, werden wir im nächsten Paragraphen am Beispiele \(q=11\) betrachten.

\SecHead{\SecMark{2-6-4-s7}{§ 7. Wirkliche Aufstellung der Integralrelationen für q=11}}{§ 7.}{Wirkliche Aufstellung der Integralrelationen für \(q=11\).}
Bei der Hauptcongruenzgruppe elfter Stufe fanden wir im vorigen Kapitel im ganzen \emph{fünf} Entwicklungsfunctionen, drei für die Reste \(n\), nämlich \(\psi_1(n)\), \(\psi_2(n)\), \(\psi_3(n)\), und zwei, \(\chi_1(n)\), \(\chi_2(n)\), für die Nichtreste. Die arithmetische Definition dieser Functionen wurde im vorigen Kapitel vollständig geleistet. Wir wollen von den dort gegebenen Regeln aus zum Zwecke der weiter folgenden Rechnungen für niedere Argumente \(n\) eine Tabelle für die zugehörigen Werte der \(\psi\), \(\chi\) anlegen:
\[\begin{array}{r|rrr||r|rr} n & \psi_1 & \psi_2 & \psi_3 & n & \chi_1 & \chi_2 \\ \hline\hline 1 & -1 & 1 & 0 & 2 & 0 & -1 \\ 3 & 1 & 1 & -1 & 6 & 1 & 0 \\ 4 & 2 & 0 & 1 & 7 & -1 & 0 \\ 5 & 3 & 1 & 0 & 8 & -1 & 1 \\ 9 & 2 & 0 & -1 & 10 & 0 & -1 \\ 12 & -2 & -2 & 0 & 13 & 1 & 1 \\ 14 & 0 & 0 & 2 & 17 & -2 & 1 \\ 15 & -3 & 1 & -1 & 18 & 1 & 1 \\ 16 & -4 & -2 & -1 & 19 & 2 & -2 \\ 20 & -6 & 0 & 1 & 21 & -1 & 2 \\ 23 & 9 & 1 & -1 & 24 & -2 & 2 \\ 25 & -4 & -4 & 0 & 28 & 0 & -2 \\ 26 & 0 & -2 & -3 & 29 & 3 & -3 \\ 27 & -5 & -1 & 3 & 30 & 1 & 0 \\ 31 & 5 & 1 & 3 & 32 & 3 & 1 \\ 34 & 0 & -2 & 3 & 35 & -1 & 0 \\ 36 & -4 & -2 & -1 & 39 & 0 & -2 \\ 37 & -7 & -1 & 2 & 40 & -1 & 1 \\ 38 & 0 & 4 & -2 & 41 & -3 & -1 \\ 42 & 0 & -4 & 0 & 43 & -1 & -2 \end{array}\]

Unsere Aufgabe ist nun, für den Fall \(q=11\) die Relationen (8), (9) \Go{de-2-6-4-s6}{§ 6} explicite zu berechnen. Zu diesem Ende specialisieren wir \NFolio{II}{617}zuvörderst die erste Relation (4) \Go{de-2-6-4-s6}{§ 6} für \(q=11\); es ergiebt sich:
\[a_{e1}(n)\psi_1(m)+a_{e2}(n)\psi_2(m)+a_{e3}(n)\psi_3(m)=\sum_\delta\delta\psi_e\left(\frac{mn}{\delta^2}\right).\tag{1}\]
Hier substituiere man der Reihe nach die drei quadratischen Reste \(m=1, 3, 5\) und findet unter Benutzung der vorstehenden Tabelle das Gleichungssystem:
\[\begin{aligned} -a_{e1}(n)+a_{e2}(n)&=\psi_e(n),\\ a_{e1}(n)+a_{e2}(n)-a_{e3}(n)&=\sum\delta\psi_e\left(\frac{3n}{\delta^2}\right),\\ 3a_{e1}(n)+a_{e2}(n)&=\sum\delta\psi_e\left(\frac{5n}{\delta^2}\right). \end{aligned}\]
Durch Auflösung dieses Gleichungssystems findet man Ausdrücke der \(a_{ef}(n)\) durch die \(\psi\), aber freilich noch nicht diejenigen Darstellungen (8) \Go{de-2-6-4-s6}{§ 6}, um welche es sich eigentlich handeln soll. Immerhin benutzen wir doch die zunächst für die \(a_{ef}(n)\) erhaltenen Formeln, um für die drei ersten in Betracht kommenden Zahlen \(n=1, 3, 4\) die zugehörigen Werte der neun Functionen \(a_{ef}(n)\) zu berechnen; man findet:
\[\begin{aligned} \text{für }n=1&\left\{\begin{array}{lll} a_{11}=1, & a_{12}=0, & a_{13}=0, \\ a_{21}=0, & a_{22}=1, & a_{23}=0, \\ a_{31}=0, & a_{32}=0, & a_{33}=1, \end{array}\right.\\ \text{für }n=3&\left\{\begin{array}{lll} a_{11}=-1, & a_{12}=0, & a_{13}=0, \\ a_{21}=0, & a_{22}=1, & a_{23}=-2, \\ a_{31}=0, & a_{32}=-1, & a_{33}=0, \end{array}\right.\\ \text{für }n=4&\left\{\begin{array}{lll} a_{11}=-2, & a_{12}=0, & a_{13}=0, \\ a_{21}=0, & a_{22}=0, & a_{23}=2, \\ a_{31}=0, & a_{32}=1, & a_{33}=1. \end{array}\right. \end{aligned}\]

Nunmehr ziehe man auch die erste Formel (5) \Go{de-2-6-4-s6}{§ 6} heran und setze in derselben, indem wir sie vielleicht zunächst für \(e=1\) specialisieren, für \(m\) nach einander die Werte 1, 3, 4 ein. Wenn wir die eben gefundenen Zahlwerte der \(a_{ef}\) sowie die Werte der \(\psi_e\) berücksichtigen, entspringen solchergestalt die drei Gleichungen:
\[\left\{\begin{array}{rrrl} -a_{11}(n) & +a_{12}(n) & & =+\psi_1(n), \\ +a_{11}(n) & +a_{12}(n) & -a_{13}(n) & =-\psi_1(n), \\ 2a_{11}(n) & & +a_{13}(n) & =-2\psi_1(n). \end{array}\right.\tag{2}\]
Die Auflösung derselben ergiebt die gewünschten Ausdrücke für die drei Functionen \(a_{1f}(n)\). Die übrigen sechs \(a_{ef}(n)\) erledigen sich in \NFolio{II}{618}derselben Art, \emph{und wir gewinnen so als die linearen homogenen Ausdrücke der neun arithmetischen Functionen \(a_{ef}(n)\) in den drei \(\psi_e(n)\):}
\[\left\{\begin{array}{lll} a_{11}(n)=-\psi_1(n), & a_{12}(n)=0, & a_{13}(n)=0, \\ a_{21}(n)=0, & a_{22}(n)=\psi_2(n), & a_{23}(n)=2\psi_3(n), \\ a_{31}(n)=0, & a_{32}(n)=\psi_3(n), & a_{33}(n)=\psi_2(n)+\psi_3(n). \end{array}\right.\tag{3}\]

Für die quadratischen Reste \(n\) kommen ausserdem noch, wie wir wissen, \emph{vier} arithmetische Functionen \(b_{gh}(n)\) in Betracht, die wir jetzt noch in \(\psi_e(n)\) darzustellen haben. Die Rechnung gestaltet sich infolge der Minderzahl der \(b\) noch einfacher, als soeben bei den \(a\), \emph{und man erhält als die linearen Ausdrücke der vier \(b_{gh}(n)\) durch die \(\psi_e(n)\):}
\[\left\{\begin{array}{ll} b_{11}(n)=\psi_2(n), & b_{12}(n)=\psi_3(n) \\ b_{21}(n)=2\psi_3(n), & b_{22}(n)=\psi_2(n)+\psi_3(n). \end{array}\right.\tag{4}\]

\emph{Die Integralrelationen selbst werden daraufhin unter Beibehaltung des Schemas \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) im Falle eines quadratischen Restes \(n\) die Gestalt darbieten:}
\[\left\{\begin{aligned} \sum_k j_1(R_k(\omega) | \alpha)&=-\psi_1\cdot j_1(\omega | n\alpha),\\ \sum_k j_2(R_k(\omega) | \alpha)&=\psi_2\cdot j_2(\omega | n\alpha)+2\psi_3\cdot j_3(\omega | n\alpha),\\ \sum_k j_3(R_k(\omega) | \alpha)&=\psi_3\cdot j_2(\omega | n\alpha)+(\psi_2+\psi_3)\cdot j_3(\omega | n\alpha),\\ \sum_k j_1(R_k(\omega) | \beta)&=\psi_2\cdot j_1(\omega | n\beta)+\psi_3\cdot j_2(\omega | n\beta),\\ \sum_k j_2(R_k(\omega) | \beta)&=2\psi_3\cdot j_1(\omega | n\beta)+(\psi_2+\psi_3)\cdot j_2(\omega | n\beta). \end{aligned}\right.\tag{5}\]
Wollen wir aber lieber unter \(R_k\) ein Repräsentantensystem 11\textsuperscript{ter} Stufe vom Schema \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) verstehen, so hat man hier nach bekannten Sätzen nichts weiter zu thun, als in (5) rechter Hand auf \(\omega\) eine Modulsubstitution \(V\) auszuüben, welche mod. 11 der Bedingung
\[\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\]
genügt. --- Das Argument \(n\) der \(\psi_e\) haben wir in (5) der Kürze halber allenthalben fortgelassen.

Im Falle eines quadratischen \emph{Nichtrestes} \(n\) treffen wir auf ganz ähnliche Verhältnisse, und wir führen hier die Rechnungen nicht noch \NFolio{II}{619}einmal ausführlich durch. Vielmehr genüge die Angabe des fertigen Resultates: \emph{Die Integralrelationen elfter Stufe haben im Falle eines quadratischen Nichtrestes \(n\) von \(11\) unter Beibehaltung des Schemas \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) die Gestalt:}
\[\left\{\begin{aligned} \sum_k j_1(R_k(\omega) | \alpha)&=0,\\ \sum_k j_2(R_k(\omega) | \alpha)&=4\chi_1\cdot j_1(\omega | n\alpha)+2\chi_2\cdot j_2(\omega | n\alpha),\\ \sum_k j_3(R_k(\omega) | \alpha)&=2\chi_2\cdot j_1(\omega | n\alpha)+(2\chi_1+\chi_2)\cdot j_2(\omega | n\alpha),\\ \sum_k j_1(R_k(\omega) | \beta)&=\chi_1\cdot j_2(\omega | n\beta)+\chi_2\cdot j_3(\omega | n\beta),\\ \sum_k j_2(R_k(\omega) | \beta)&=\chi_2\cdot j_2(\omega | n\beta)+(2\chi_1+\chi_2)\cdot j_3(\omega | n\beta). \end{aligned}\right.\tag{6}\]
Natürlich repräsentiert hier infolge der wechselnden Werte \(\alpha\), \(\beta\) jedes Gleichungsystem (5), (6) im ganzen 25 Integralrelationen.

\SecHead{\SecMark{2-6-4-s8}{§ 8. Vorbemerkungen zur Auswahl einer Basis von Correspondenzen für eine beliebige Primzahlstufe q}}{§ 8.}{Vorbemerkungen zur Auswahl einer Basis von Correspondenzen für eine beliebige Primzahlstufe \(q\).}
Indem wir zu den Correspondenzen einer beliebigen Stufenzahl \(q\) zurückkehren, gilt es, auf Grundlage des vorletzten Paragraphen die Primformdarstellung jener Correspondenzen zu ermöglichen. Wir haben hierbei einfach die Principien der Hurwitz'schen Correspondenztheorie in Anwendung zu bringen. Um genau nach den bezüglichen Vorschriften zu verfahren, hätten wir uns für die Fläche \(F_{\frac{q(q^2-1)}{2}}\) eine Minimalbasis von Correspondenzen zu bilden, in welcher wir hernach jede etwa vorzulegende Modularcorrespondenz nach der allgemeinen Formel (3) \Go{de-f-II-551}{p. 551} würden darstellen können. Jedoch wollen wir hier, den particulären für uns vorliegenden Verhältnissen Rechnung tragend, in etwas von jenem allgemeinen Programm abweichen.

Erstlich wollen wir der zu Grunde zu legenden Basis von Correspondenzen nicht irgend welche auf der \(F_{\frac{q(q^2-1)}{2}}\) existierende Correspondenzen einreihen (über die wir ja doch nichts wissen), \emph{sondern wählen zu diesem Zweck einzig Modularcorrespondenzen \(q^{\text{ter}}\) Stufe verschiedener Ordnungen \(n\) aus.} Dies hat dann freilich, wie wir noch sehen werden, den Nachteil, dass wir solchergestalt im allgemeinen nicht auf eine \emph{Minimal}basis treffen; doch ist dieser Umstand weiterhin nicht \NFolio{II}{620}von Belang. (In der That hätten wir auch bei der allgemeinen Theorie nicht durchaus eine Minimalbasis gebrauchen müssen.)

Des weiteren trennen wir auch hier die Fälle quadratischer Reste \(n\) von den Nichtresten; \emph{wir werden nämlich zwei Basen auswählen, deren erste für die Reste, deren andere für die Nichtreste \(n\) in Kraft treten soll.} Es trifft sich hierbei, dass wir in jenem Falle gerade \(\lambda\) Correspondenzen, in diesem aber \(\mu\) zu einer Basis vereinen müssen, \(\lambda\) und \(\mu\) in der bisher immer gebräuchlichen Bedeutung gemeint. Dies widerstreitet nur scheinbar dem Umstande, dass die sonst immer mit \(t\) bezeichnete Anzahl linear-unabhängiger Correspondenzen auf der Fläche \(F_{\frac{q(q^2-1)}{2}}\), eine festbestimmte ist. Die Sachlage ist einfach die, dass für die Darstellung der Modularcorrespondenzen mit quadratischem Rest \(n\) bereits eine Basis von \(\lambda\) unabhängigen Correspondenzen ausreicht. Dabei ist also sicher \(\lambda\leqq t\); aber es wird gar nicht behauptet, dass \(\lambda\) (oder entsprechend \(\mu\) im Falle der Nichtreste \(n\)) den Maximalbetrag \(t\) etwa wirklich erreicht.

Indem wir hier übrigens Correspondenzen verschiedenener\Sic{k315} Ordnungen \(n\) zu einer Basis zusammenstellen wollen, müssen wir vorab noch eine \emph{Bemerkung über die Auswahl der Repräsentantensysteme \(q^{\text{ter}}\)} Stufe voraussenden. Mögen die beiden Ordnungen \(n\) und \(n'\) im quadratischen Charakter mod. \(q\) übereinstimmen, so sollen die beiden zugehörigen Schemata \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) und \(\begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix}\) einander mod. \(q\) congruent heissen, falls die Bedingung:
\[a':b':c':d'\equiv a:b:c:d, \Mod{q}\tag{1}\]
erfüllt ist. Natürlich können wir diese Proportion auch in vier einzelne Congruenzen spalten, indem wir die ganze Zahl:
\[\pi\equiv\pm\sqrt{\frac{n'}{n}}, \Mod{q}\tag{2}\]
einführen; dann nämlich haben wir zufolge der Congruenzen:
\[ad-bc\equiv n,\quad a'd'-b'c'\equiv n', \Mod{q}\]
an Stelle von (1) offenbar die vier Congruenzen:
\[a'\equiv\pi a, b'\equiv\pi b, c'\equiv\pi c, d'\equiv\pi d, \Mod{q}\tag{3}\]
zu setzen. Unsere Verabredung erlaubt uns ersichtlich, \emph{die \(\frac{q(q^2-1)}{2}\) Schemata der Ordnung \(n'\) auf die Schemata der Ordnung \(n\) wechselweise eindeutig zu beziehen,} indem wir eben immer congruente Schemata einander zuordnen. Und nun wird es hernach unsere Massnahme sein, dass wir für die Reste \(n\) gewisse \(\lambda\) Correspondenzen \emph{von mod. \(q\) congruenten \NFolio{II}{621}Schemen} zur Basis zusammenstellen, wie wir dann ein Gleiches weiterhin auch für die Nichtreste \(n\) ausführen werden.

Zum Vorstehenden sei etwa noch bemerkt, dass im Falle zweier quadratischen Reste \(n\), \(n'\) insbesondere \(n'\equiv 1\Mod{q}\) genommen werden mag. Als die unterschiedenen Schemata für die Ordnung \(n'\) können wir dann einfach die mod. \(q\) incongruenten Modulsubstitutionen ansprechen; auf diese letzteren also werden wir für jeden Rest \(n\) vermöge (1) oder (3) die zugehörigen Schemata eindeutig beziehen.

\SecHead{\SecMark{2-6-4-s9}{§ 9. Bildung einer Basis von Correspondenzen für den Fall eines quadratischen Restes n}}{§ 9.}{Bildung einer Basis von Correspondenzen für den Fall eines quadratischen Restes \(n\)\Fn{Vergl. hier und für die nächstfolgenden Paragraphen allenthalben die wiederholt genannte Note von \Name{Hurwitz} in den Leipz. Berichten vom 4. Mai 1885.}.}
Um auf Grund der vorstehend entwickelten Verabredungen zuvörderst für die \emph{quadratischen Reste \(n\)} eine Basis von Correspondenzen zusammenzusetzen, verstehen wir unter \(n\) und \(n'\) zwei unterschiedene Reste von \(q\). Für \(n\) gelten unter Zugrundelegung des Schemas \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) die \((\lambda+\mu)\cdot\frac{q-1}{2}\) Integralrelationen:
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi-1}j_e(R_k(\omega) | \alpha)&=\sum_{f=1}^{\lambda}a_{ef}(n)j_f(\omega | n\alpha)+\text{const.},\\ \sum_{k=0}^{\Phi-1}j_g(R_k(\omega) | \beta)&=\sum_{h=1}^{\mu}b_{gh}(n)j_h(\omega | n\beta)+\text{const.}, \end{aligned}\right.\tag{1}\]
wo wir rechter Hand des ausführlichen die additiven Constanten hinzugesetzt haben. In ganz entsprechender Weise finden wir für die Ordnung \(n'\) unter Gebrauch des Schemas \(\begin{pmatrix} n', & 0 \\ 0, & 1 \end{pmatrix}\) die Relationen:
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi'-1}j_e(R_k'(\omega) | \alpha)&=\sum_{f=1}^{\lambda}a_{ef}(n')j_f(\omega | n'\alpha)+\text{const.},\\ \sum_{k=0}^{\Phi'-1}j_g(R_k'(\omega) | \beta)&=\sum_{h=1}^{\mu}b_{gh}(n')j_h(\omega | n'\beta)+\text{const.}, \end{aligned}\right.\tag{2}\]
wobei zur Abkürzung \(\Phi'\) für \(\Phi(n')\) geschrieben ist.

Vermöge der Verabredung des vorigen Paragraphen wolle man demnächst von \(R_k'\) zu einem neuen Repräsentantensystem \(\overline{R}_k'\) gehen, dessen Schema eben im Sinne jener Verabredung mit dem in (1) vorliegenden \NFolio{II}{622}Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) mod. \(q\) congruent ist. Zu diesem Ende haben wir zu setzen:
\[\varkappa\equiv\sqrt{\frac{n}{n'}},\quad U(\omega)\equiv\frac{\varkappa\omega}{\varkappa^{-1}}\equiv\varkappa^2\omega, \Mod{q}.\tag{3}\]
Schreiben wir nämlich nun \(\overline{R}_k'=R_k'U\), so wird offenbar:
\[\overline{R}_k'\equiv\begin{pmatrix} \sqrt{nn'}, & 0 \\ 0, & \sqrt{\frac{n'}{n}} \end{pmatrix}\equiv\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}, \Mod{q}.\]
Bei der bekannten Wirkung der soeben eingeführten Substitution \(U\) auf unsere Integrale \(j(\omega | \alpha)\), \(j(\omega | \beta)\) ergiebt sich aus (2):
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi'-1}j_e(\overline{R}_k'(\omega) | \alpha)&=\sum_{f=1}^{\lambda}a_{ef}(n')j_f(\omega | n\alpha)+\text{const.},\\ \sum_{k=0}^{\Phi'-1}j_g(\overline{R}_k'(\omega) | \beta)&=\sum_{h=1}^{\mu}b_{gh}(n')j_h(\omega | n\beta)+\text{const.} \end{aligned}\right.\tag{4}\]
Der Erfolg ist ersichtlich der, \emph{dass in je zwei einander entsprechenden Relationen \((1)\) und \((4)\) rechter Hand Integrale stehen, die gegenüber \(S\) das gleiche Verhalten zeigen.}

Zur Fortsetzung unserer Entwicklung nehmen wir nunmehr für \(n'\) der Reihe nach die \(\lambda\) unterschiedenen quadratischen Reste \(n_1\), \(n_2\), \(\cdots\), \(n_\lambda\) und bilden für sie alle jedesmal das System der Integralrelationen (4); die \(\lambda\) Repräsentantensysteme schreiben wir dabei kurz \(R_k^{(1)}\), \(\cdots\), \(R_k^{(\lambda)}\), während \(\Phi_1\), \(\cdots\), \(\Phi_\lambda\) die bezüglichen Teilersummen sein sollen. Für jede Combination \(e\), \(\alpha\) bez. \(g\), \(\beta\) haben wir somit \(\lambda\) Integralrelationen, denen wir die zugehörige Relation (1) als \((\lambda+1)^{\text{te}}\) anreihen. Es ist dann unser Ziel, die zu den Ordnungen \(n_1\), \(n_2\), \(\ldots\), \(n_\lambda\) gehörenden Correspondenzen zur Basis ein für alle Mal fest auszuwählen, um in ihr die Correspondenz des beliebigen, anfänglich ausgewählten Restes \(n\) darzustellen.

Zu diesem Ende seien \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_\lambda\) gewisse \(\lambda\), noch nicht näher bestimmte, Constante; wir wollen dann zur einzelnen Relation (1) die \(\lambda\) zugeordneten Relationen der Ordnungen \(n_1\), \(\cdots\), \(n_\lambda\), bez. mit \(\sigma_1\), \(\cdots\), \(\sigma_\lambda\) multipliciert, hinzuaddieren. Linker Hand werden wir solchergestalt die Ausdrücke erhalten:
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi-1}j_e(R_k(\omega) | \alpha)+\sigma_1\sum_{k=0}^{\Phi_1-1}j_e(R_k^{(1)}(\omega) | \alpha)+\cdots+\sigma_\lambda\sum_{k=0}^{\Phi_\lambda-1}j_e(R_k^{(\lambda)}(\omega) | \alpha),\\ \sum_{k=0}^{\Phi-1}j_g(R_k(\omega) | \beta)+\sigma_1\sum_{k=0}^{\Phi_1-1}j_g(R_k^{(1)}(\omega) | \beta)+\cdots+\sigma_\lambda\sum_{k=0}^{\Phi_\lambda-1}j_g(R_k^{(\lambda)}(\omega) | \beta), \end{aligned}\right.\tag{5}\] \NFolio{II}{623}während sich aus den rechten Seiten der Relationen (1) und (4) als Werte dieser \((\lambda + \mu)\cdot\frac{q-1}{2}\) Ausdrücke die folgenden ergeben:
\[\left\{\begin{aligned} &\text{const.} + \sum_{f=1}^{\lambda} j_f(\omega | n\alpha)\cdot\left[a_{ef}(n) + \sum_{i=1}^{\lambda}\sigma_i a_{ef}(n_i)\right], \\ &\text{const.} + \sum_{h=1}^{\mu} j_h(\omega | n\beta)\cdot\left[b_{gh}(n) + \sum_{i=1}^{\lambda}\sigma_i b_{gh}(n_i)\right]. \end{aligned}\right. \tag{6}\]

Nunmehr war das wesentlichste Resultat des \Go{de-2-6-4-s6}{§ 6}, dass die \(a_{ef}(n)\), \(b_{gh}(n)\) homogene lineare Combinationen der \(\psi_1(n), \cdots, \psi_\lambda(n)\) mit von \(n\) unabhängigen Coefficienten sind. Tragen wir daraufhin in (6) die unter (8) \Go{de-f-II-615}{p. 615} gegebenen Ausdrücke für \(a_{ef}\), \(b_{gh}\) ein, so kommt ersichtlich:
\[\left\{\begin{aligned} a_{ef}(n) + \sum_{i=1}^{\lambda}\sigma_i a_{ef}(n_i) &= \sum_{k=1}^{\lambda}\alpha_{ef}^{(k)}\left\{\psi_k(n) + \sum_{i=1}^{\lambda}\sigma_i\psi_k(n_i)\right\}, \\ b_{gh}(n) + \sum_{i=1}^{\lambda}\sigma_i b_{gh}(n_i) &= \sum_{h=1}^{\lambda}\beta_{gh}^{(k)}\left\{\psi_k(n) + \sum_{i=1}^{\lambda}\sigma_i\psi_k(n_i)\right\}. \end{aligned}\right.\text{\Sic{k316}} \tag{7}\]
Wenn man hiernach die Constanten \(\sigma_1, \cdots, \sigma_\lambda\) so bestimmen kann, dass die \(\lambda\) Gleichungen:
\[\left\{\begin{array}{l} \sigma_1\psi_1(n_1) + \sigma_2\psi_1(n_2) + \cdots + \sigma_\lambda\psi_1(n_\lambda) = -\psi_1(n), \\ \sigma_1\psi_2(n_1) + \sigma_2\psi_2(n_2) + \cdots + \sigma_\lambda\psi_2(n_\lambda) = -\psi_2(n), \\ \hdotsfor{1} \\ \sigma_1\psi_\lambda(n_1) + \sigma_2\psi_\lambda(n_2) + \cdots + \sigma_\lambda\psi_\lambda(n_\lambda) = -\psi_\lambda(n) \end{array}\right. \tag{8}\]
erfüllt sind, so werden sich die \((\lambda + \mu)\frac{q-1}{2}\) Ausdrücke (6) durchweg auf ihre ersten constanten Glieder zusammenziehen.

Die Zahlen \(\sigma_1, \cdots, \sigma_\lambda\) sind nun durch das Gleichungssystem (8) gerade eindeutig bestimmt, falls wir nur die \(\lambda\) Reste \(n_1, \cdots, n_\lambda\) so auswählten, dass die \(\lambda\)-gliedrige Determinante:
\[D = | \psi_k(n_i) | \tag{9}\]
einen von Null verschiedenen Wert hat. Nach \Go{de-f-II-580}{p. 580} hat eine derartige Auswahl der \(n_1, \cdots, n_\lambda\) keinerlei Schwierigkeit, \emph{und wir finden daraufhin bei jedem Reste \(n\) für die \(\sigma\) gewisse \(\lambda\) lineare Functionen von \(\psi_1(n),\penalty300  \psi_2(n),\penalty300  \ldots,\penalty300  \psi_\lambda(n)\), wobei die Coefficienten dieser Functionen von \(n\) unabhängige rationale Zahlen mit dem Generalnenner \(D\) sind}, insofern doch bei der früher getroffenen Auswahl der \(j(\omega | \alpha)\) die \(\psi_k\) durchgehends ganze Zahlen darstellen. Für die somit bestimmten \(\sigma_1, \ldots, \sigma_\lambda\), \emph{die also bei jedem particulären \(n\) selbst rationale Brüche mit dem Nenner} \NFolio{II}{624}\emph{\(D\) vorstellen}, werden die Ausdrücke (5) mit Constanten identisch; \emph{versteht man demgemäss unter \(j(\omega)\) eine beliebige lineare Combination aus den \((\lambda + \mu)\frac{q-1}{2}\) Integralen \(j(\omega | \alpha)\), \(j(\omega | \beta)\), so wird für dieses Integral \(j(\omega)\) und für unsere rationalen Zahlen \(\sigma\) die Relation gelten:}
\[\sum_{k=0}^{\Phi-1} j(R_k(\omega)) + \sigma_1\sum_{k=0}^{\Phi_1-1} j(R_k^{(1)}(\omega)) + \cdots + \sigma_\lambda\sum_{k=0}^{\Phi_\lambda-1} j(R_k^{(\lambda)}(\omega)) = \text{const.} \tag{10}\]

Die \((n+1)\)\Sic{k317} hier zur Geltung kommenden Repräsentantensysteme waren hier zunächst so ausgewählt, dass sie alle mod. \(q\) mit \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) congruent waren. Indem wir aber jetzt in (10) auf \(\omega\) eine beliebige Modulsubstitution ausüben, wird evident, \emph{dass diese Relation auch für}
\[R\equiv R^{(1)}\equiv R^{(2)}\equiv\cdots\equiv R^{(\lambda)}\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\Mod{q} \tag{11}\]
\emph{bestehen bleibt, wobei \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) irgend eines der \(\frac{q(q^2-1)}{2}\) unterschiedenen Schemata \(q^{\text{ter}}\) Stufe ist.}

Es bleibt uns endlich noch zu beweisen übrig, dass die Relation (10) unter der Bedingung (11) auch für die sämtlichen \emph{Integrale des Teilungspolygons} gültig bleibt; und um diese Aufgabe jetzt leicht erledigen zu können, hatten wir seinerzeit diese Integrale \(j(\omega | 0)\) in der charakteristischen Gestalt (11) \Go{de-f-II-570}{p. 570} bez. (18) \Go{de-f-II-571}{p. 571} durch Combinationen von Integralen \(j(\omega | \alpha)\), \(j(\omega | \beta)\) dargestellt. Unter Aufnahme einer ganzen Zahl \(\nu\) bilden wir uns von den Repräsentantensystemen (11) aus die neuen Systeme:
\[\overline{R}(\omega) = \frac{-1}{R(\omega)+\nu},\quad \overline{R}^{(i)}(\omega) = \frac{-1}{R^{(i)}(\omega)+\nu}, \tag{12}\]
wobei zufolge (11) offenbar für jede ganze Zahl \(\nu\) die Bedingung
\[\overline{R}\equiv\overline{R}^{(1)}\equiv\cdots\equiv\overline{R}^{(\lambda)}, \Mod{q}\]
erfüllt ist. Dann gilt nach dem gerade erhaltenen Resultate:
\[\sum_{k=0}^{\Phi-1} j\left(\frac{-1}{R_k(\omega)+\nu}\right) + \sum_{i=1}^{\lambda}\left\{\sigma_i\sum_{k=0}^{\Phi_i-1} j\left(\frac{-1}{R_k^{(i)}(\omega)+\nu}\right)\right\} = \text{const.} \tag{13}\]
für \emph{jedes} aus \(j(\omega | \alpha)\), \(j(\omega | \beta)\) combinierte Integral \(j(\omega)\). Indem wir aber dieses \(j(\omega)\) zweckmässig wählen, können wir das einzelne Integral \(j(\omega | 0)\) des Teilungspolygons zufolge der citierten Entwicklungen in der Gestalt:
\[j(\omega | 0) = j\left(\frac{-1}{\omega}\right) + j\left(\frac{-1}{\omega+1}\right) + \cdots + j\left(\frac{-1}{\omega+q-1}\right)\] \NFolio{II}{625}darstellen. Der rechten Seite dieser Gleichung folgend, nehme man nunmehr in (13) der Reihe nach \(\nu = 0,\penalty300  1,\penalty300  \ldots,\penalty300  q-1\) und addiere alle so entspringenden \(q\) Relationen zu einander. Das Resultat zeigt, dass die Gleichung (10) auch für das in Rede stehende Integral \(j(\omega | 0)\) gültig bleibt. \emph{Mit den aus \((8)\) zu berechnenden rationalen Zahlen \(\sigma_1, \ldots, \sigma_\lambda\) ist also unter der Voraussetzung von \((11)\) die Relation \((10)\) unterschiedslos für jedes Integral erster Gattung \(q^{\text{ter}}\) Stufe gültig.}

Durch die Relationen (10) ist für die nach den allgemeinen Vorschriften von \Go{de-f-II-550}{p. 550} u. f. zu leistende Darstellung der anfänglich herausgegriffenen Modularcorrespondenz \(n^{\text{ter}}\) Ordnung in der festgewählten Basis \(n_1,\penalty300  n_2,\penalty300  \ldots,\penalty300  n_\lambda\) der Grund gelegt. Nur besteht, wie wir schon im vorigen Paragraphen andeuteten, gegen jenen allgemeinen Ansatz hier die Abweichung, dass die \emph{Charaktere der Modularcorrespondenz \(n^{\text{ter}}\) Ordnung}, nämlich die Zahlen \(\sigma_1, \ldots, \sigma_\lambda\), nicht ganzzahlig sind, sondern allgemein zu reden nur erst rationale Brüche mit dem gemeinsamen Nenner \(D\) vorstellen. Aber wenn wir hier etwa nach Art von \Go{de-f-II-545}{p. 545} ff. den Reductionsprocess der Correspondenzen-Basis \(n_1, \ldots, n_\lambda\) auf eine Minimalbasis zur Ausübung bringen wollten, so würden wir dabei den ausschliesslichen Gebrauch von Modularcorrespondenzen aufgeben müssen. Andrerseits liegt im Gebrauch nicht-ganzzahliger Charaktere für die weiterhin beabsichtigte Abzählung der Coincidenzen gar kein Hindernis.

Sollen wir die vorstehenden Entwicklungen am Beispiel \(q = 11\) illustrieren, so wird es sich wesentlich um die hier eintretende specielle Gestalt des Gleichungssystems (8) drehen. Indem \(\lambda = 3\) wird, nehmen wir etwa \(n_1 = 3\), \(n_2 = 31\), \(n_3 = 5\) und haben damit auf Grund der Tabelle \Go{de-f-II-616}{p. 616} für \(\sigma_1\), \(\sigma_2\), \(\sigma_3\) die Gleichungen:
\[\left\{\begin{array}{rrrl} \sigma_1 & + 5\sigma_2 & + 3\sigma_3 & = -\psi_1(n), \\ \sigma_1 & + \sigma_2 & + \sigma_3 & = -\psi_2(n), \\ -\sigma_1 & + 3\sigma_2 & & = -\psi_3(n). \end{array}\right. \tag{14}\]
Die Determinante dieses Systems berechnet sich zu \(D = 4\), und man gewinnt durch Auflösung von (14) die nachfolgenden Werte:
\[\left\{\begin{array}{lrrr} 4\sigma_1 = & + 3\psi_1 & - 9\psi_2 & - 2\psi_3, \\ 4\sigma_2 = & + \psi_1 & - 3\psi_2 & - 2\psi_3, \\ 4\sigma_3 = & - 4\psi_1 & + 8\psi_2 & + 4\psi_3. \end{array}\right. \tag{15}\]

Die Argumente \(n\) der \(\psi_1\), \(\psi_2\), \(\psi_3\) haben wir hier der Kürze halber nicht mit aufgeschrieben.

\NFolio{II}{626}\SecHead{\SecMark{2-6-4-s10}{§ 10. Bildung einer Basis von Correspondenzen für den Fall eines Nichtrestes n von q}}{§ 10.}{Bildung einer Basis von Correspondenzen für den Fall eines Nichtrestes \(n\) von \(q\).}
Ist \(n\) \emph{quadratischer Nichtrest von \(q\)}, so verfahren wir Schritt für Schritt genau so wie im vorigen Paragraphen. Es wird genügen, wenn wir hier das Resultat zusammenfassen: Man wähle irgend welche \(\mu\) unterschiedene Nichtreste von \(q\) aus, nämlich \(n_1, \ldots, n_\mu\), die jedoch der Bedingung genügen sollen, dass die \(\mu\)-gliedrige Determinante:
\[E = | \chi_g(n_h) | \tag{1}\]
einen von Null verschiedenen Wert hat. Mit Hülfe dieser \(\mu\) Nichtreste bilde man die \(\mu\) linearen Gleichungen:
\[\left\{\begin{array}{l} \tau_1\chi_1(n_1) + \tau_2\chi_1(n_2) + \cdots + \tau_\mu\chi_1(n_\mu) = -\chi_1(n), \\ \hdotsfor{1} \\ \tau_1\chi_\mu(n_1) + \tau_2\chi_\mu(n_2) + \cdots + \tau_\mu\chi_\mu(n_\mu) = -\chi_\mu(n). \end{array}\right. \tag{2}\]
Hier sind natürlich immer \(\chi_1, \ldots, \chi_\mu\) die \(\mu\) Entwicklungsfunctionen der Integrale \(q^{\text{ter}}\) Stufe \(j(\omega | \beta)\), und wir verstehen unter \(n\) irgend eine beliebige Ordnung, die einen Nichtrest von \(q\) darstellt.

Die \(\mu\) so eingeführten Zahlen \(\tau_1, \ldots, \tau_\mu\) lassen sich infolge der Bedingung \(E\gtrless 0\) aus (2) eindeutig berechnen, \emph{und zwar findet man für die \(\tau\) lineare homogene Verbindungen von \(\chi_1(n), \ldots, \chi_\mu(n)\) mit numerischen, von \(n\) unabhängigen, Coefficienten, die rationale Zahlen mit dem gemeinsamen Nenner \(E\) vorstellen.} Für jeden Wert \(n\), der Nichtrest von \(q\) und natürlich positiv ist, stellen also die \(\tau_1, \ldots, \tau_\mu\) selbst \emph{rationale Brüche mit dem gemeinsamen Nenner \(E\) vor}; alles das folgert man unmittelbar aus dem Umstande, dass die zahlentheoretischen Functionen \(\chi(n)\) für alle in Betracht kommenden Werte \(n\) selbst ganzzahlige Werte aufweisen.

Wir setzen nun für das Repräsentantensystem \(n^{\text{ter}}\) Ordnung \(q^{\text{ter}}\) Stufe das beliebig auszuwählende Schema \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) und mögen (immer unter Benutzung der erweiterten Transformation) die \(\Phi(n)\) Repräsentanten \(R_0, \ldots, R_{\Phi-1}\) haben. Die Systeme \(R_k^{(1)},\penalty300  R_k^{(2)},\penalty300  \ldots,\penalty300  R_k^{(\mu)}\) für die Ordnungen \(n_1, \ldots, n_\mu\) sollen dann so gewählt sein, dass im Sinne des vorletzten Paragraphen die Congruenz:
\[R\equiv R^{(1)}\equiv\cdots\equiv R^{(\mu)}\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}, \Mod{q} \tag{3}\]
besteht. \emph{Für jedes Integral \(j(\omega)\) erster Gattung \(q^{\text{ter}}\) Stufe ist alsdann} \NFolio{II}{627}\emph{unter Gebrauch der vorbestimmten rationalen Brüche \(\tau_1, \ldots, \tau_\mu\) die Gleichung:}
\[\sum_{k=0}^{\Phi-1} j(R_k(\omega)) + \tau_1\sum_{k=0}^{\Phi_1-1} j(R_k^{(1)}(\omega)) + \cdots + \tau_\mu\sum_{k=0}^{\Phi_\mu-1} j(R_k^{(\mu)}(\omega)) = \text{const.} \tag{4}\]
\emph{unabhängig von \(\omega\) in Gültigkeit.} In den durch \(R_k^{(1)}, \ldots, R_k^{(\mu)}\) dargestellten \(\mu\) Modularcorrespondenzen der Ordnungen \(n_1, \ldots, n_\mu\) haben wir damit eine \emph{Basis} gewonnen, welche zur Darstellung der Correspondenzen aller übrigen Nichtrest-Ordnungen \(n\) geeignet erscheint.~---

Um Vorstehendes wieder speciell für \(q = 11\) durchzuführen, setzen wir etwa \(n_1 = 6\), \(n_2 = 2\). Man findet dann mit Hülfe der Tabelle \Go{de-f-II-616}{p. 616} ohne weiteres:
\[\tau_1 = -\chi_1(n),\quad \tau_2 = +\chi_2(n), \tag{5}\]
so dass hier im speciellen die Determinante \(E = 1\) wird.

\SecHead{\SecMark{2-6-4-s11}{§ 11. Darstellung aller Modularcorrespondenzen qter Stufe vermöge der Primform in den λ bez. μ Correspondenzen der Basis}}{§ 11.}{Darstellung aller Modularcorrespondenzen \(q^{\text{ter}}\) Stufe vermöge der Primform in den \(\lambda\) bez. \(\mu\) Correspondenzen der Basis.}
Auf Grund der Ergebnisse der voraufgehenden Paragraphen ist jetzt die Darstellung der Modularcorrespondenzen im Sinne der \Go{de-f-II-550}{p. 550} ff. entwickelten Regeln sofort zu leisten.

Indem wieder erstlich die Ordnung \(n\) \emph{quadratischer Rest} von \(q\) sei, bilden wir uns gerade wie in (4) \Go{de-f-II-549}{p. 549} für diese Ordnung \(n\) den Primformquotienten:
\[\Omega(\omega, \omega'\,|\,\omega_0, \omega_0') = \prod_{k=0}^{\Phi-1}\frac{P(\omega', R_k(\omega))P(\omega_0', R_k(\omega_0))}{P(\omega_0', R_k(\omega))P(\omega', R_k(\omega_0))}. \tag{1}\]
Hierbei sind \(\omega\), \(\omega'\) zwei variabele Punkte der Fläche \(F_{\frac{q(q^2-1)}{2}}\), und \(\omega_0\), \(\omega_0'\) sind specielle Lagen dieser Punkte \(\omega\), \(\omega'\); wegen der Auswahl der Repräsentantensysteme aber behalten wir hier und in der Folge alle Bestimmungen der beiden vorigen Paragraphen bei. Die Modularcorrespondenz \(n^{\text{ter}}\) Ordnung von dem in (1) zu Grunde gelegten Schema \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) können wir jetzt durch die Gleichung:
\[\Omega(\omega, \omega'\,|\,\omega_0, \omega_0') = 0 \tag{2}\]
rein darstellen.

Um indessen unsere Correspondenz in der früheren Weise mit Hülfe der \(\lambda\) Correspondenzen der ausgesuchten Basis und einer hinzutretenden algebraischen Function darzustellen, führen wir nach Art der Formel (1) die \(\lambda\) speciellen Primformquotienten ein:
\NFolio{II}{628}\[\Omega_i(\omega, \omega'\,|\,\omega_0, \omega_0') = \prod_{k=0}^{\Phi_i-1}\frac{P(\omega', R_k^{(i)}(\omega))P(\omega_0', R_k^{(i)}(\omega_0))}{P(\omega_0', R_k^{(i)}(\omega))P(\omega', R_k^{(i)}(\omega_0))}, (i = 1, \ldots, \lambda). \tag{3}\]
Dann ist es eine Folge der für \emph{jedes} Integral \(j\) der \(q^{\text{ten}}\) Stufe gültigen Relation (10) \Go{de-f-II-624}{p. 624}, \emph{dass die durch:}
\[F(\omega, \omega'\,|\,\omega_0, \omega_0') = \Omega^D\Omega_1^{D\sigma_1}\Omega_2^{D\sigma_2}\cdots\Omega_\lambda^{D\sigma_\lambda} \tag{4}\]
\emph{definierte Function, in Abhängigkeit jedes ihrer vier Argumente \(\omega\), \(\omega'\), \(\omega_0\), \(\omega_0'\) gedeutet, eine \Sp{algebraische} Modulfunction vorstellt.} Hierbei sind die Exponenten \(D, D\sigma_1, \ldots\) zufolge des vorletzten Paragraphen durchgehends \emph{ganze} Zahlen. Durch Auflösung der Gleichung (4) nach \(\Omega\) ergiebt sich:
\[\Omega^D(\omega, \omega'\,|\,\omega_0, \omega_0') = \frac{F(\omega, \omega'\,|\,\omega_0, \omega_0')}{\Omega_1^{D\sigma_1}\Omega_2^{D\sigma_2}\cdots\Omega_\lambda^{D\sigma_\lambda}}. \tag{5}\]
Wir können demnach (durch Nullsetzen der rechten Seite von (5)) die vorgelegte Correspondenz \(n^{\text{ter}}\) Ordnung, \emph{nur erst \(D\)-fach gezählt}, durch algebraische Functionen und die \(\Omega_1, \ldots, \Omega_\lambda\) darstellen, sofern wir doch hier überall bei \emph{ganzzahligen} Exponenten der \(\Omega_1, \ldots, \Omega_\lambda\) bleiben wollen. Um indessen unter Beibehaltung ausschliesslich \emph{ganzzahliger} Exponenten für die \emph{erste} Potenz von \(\Omega\) eine Darstellung zu bringen, werden wir etwa die zu Grunde zu legende Basis von fest gewählten Correspondenzen erweitern. Indem wir \(j_1(\omega | \alpha), \ldots, j_\lambda(\omega | \alpha)\) im Sinne von \Go{de-f-II-582}{p. 582} als \emph{Minimal}basis gewählt denken, können wir eine endliche Anzahl von, sagen wir, \(\nu\) Systemen zu je \(\lambda\) quadratischen Resten \(n_1, \ldots, n_\lambda\) derart bestimmen, dass die zugehörigen Determinanten \(| \psi_k(n_i) |\), die wir \(D,\penalty300  D',\penalty300  \ldots,\penalty300  D^{(\nu-1)}\) nennen mögen, lauter nicht-verschwindende ganze Zahlen \emph{ohne einen von \(1\) verschiedenen gemeinsamen Teiler} sind. Lag bisher in Formel (5) das erste System \(n_1, \ldots, n_\lambda\) der Basis \([\Omega_1, \ldots, \Omega_\lambda]\) zu Grunde, so mögen wir dasselbe nun der Reihe nach durch die übrigen \((\nu-1)\) Systeme mit den Determinanten \(D', \ldots, D^{(\nu-1)}\) ersetzen. Vom Primformquotienten \(\Omega\) der vorgelegten Correspondenz \(n^{\text{ter}}\) Ordnung werden wir dann der Reihe nach die Potenzen:
\[\Omega^D, \Omega^{D'}, \Omega^{D''}, \cdots, \Omega^{D^{(\nu-1)}} \tag{6}\]
darstellen, und zwar immer in der Gestalt (5) mit Hülfe \emph{ganzzahliger} Exponenten \(D\sigma_i, D'\sigma_i', \cdots\). Jetzt giebt es nach den Elementen der Zahlentheorie ein System von \(\nu\) \emph{ganzen} Zahlen \(t,\penalty300  t',\penalty300  \ldots,\penalty300  t^{(\nu-1)}\), welche der Bedingung:
\[tD + t'D' + \cdots + t^{(\nu-1)}D^{(\nu-1)} = 1\]
genügen. Wenn man daraufhin die auf die Potenzen (6) von \(\Omega\) führenden Formeln (5), bez. \(t\)-mal, \(t'\)-mal, \(\ldots\) genommen, mit einander \NFolio{II}{629}multipliciert, \emph{so wird offenbar am Schlusse \(\Omega\) selbst vermittelst ausschliesslich \Sp{ganzzahliger} Exponenten durch gewisse \(\lambda\nu\) specielle Primformquotienten \(\Omega_1,\penalty300  \ldots,\penalty300  \Omega_\lambda,\penalty300  \Omega_1',\penalty300  \ldots\) und übrigens eine algebraische Function darstellbar sein.}

Nicht anders verfahren wir im Falle eines \emph{quadratischen Nichtrestes \(n\).} Wir bilden uns hier wieder die Primformquotienten (1) und (3), nennen dieselben jedoch zur bessern Unterscheidung nun \(\mathsf{H}(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\), \(\mathsf{H}_1(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0'),\penalty300  \cdots\). Dabei soll \(\mathsf{H}\) zu der beliebig vorgelegten Nichtrest-Ordnung \(n\) gehören, \(\mathsf{H}_1, \ldots, \mathsf{H}_\mu\) jedoch zu den speciellen Ordnungen \(n_1, \ldots, n_\mu\) der ausgewählten Basis. Unter Aufnahme der Bezeichnungen des vorigen Paragraphen haben wir alsdann in
\[F(\omega, \omega'\,|\,\omega_0, \omega_0') = \mathsf{H}^E\mathsf{H}_1^{E\tau_1}\mathsf{H}_2^{E\tau_2}\cdots\mathsf{H}_\mu^{E\tau_\mu} \tag{7}\]
eine von vier Punkten der Fläche abhängende \emph{algebraische} Function, worauf wir nun wieder umgekehrt für den unsere Correspondenz darstellenden Ausdruck \(\mathsf{H}\) in \(F\) und \(\mathsf{H}_1, \ldots, \mathsf{H}_\mu\) die Gestalt:
\[\mathsf{H}^E(\omega, \omega'\,|\,\omega_0, \omega_0') = \frac{F(\omega, \omega'\,|\,\omega_0, \omega_0')}{\mathsf{H}_1^{E\tau_1}\mathsf{H}_2^{E\tau_2}\ldots\mathsf{H}_\mu^{E\tau_\mu}} \tag{8}\]
gewinnen. --- Auf eine (übrigens genau wie soeben bei den Resten \(n\) zu vollziehende) Erweiterung der Basis behufs Darstellung der \emph{ersten} Potenz von \(\mathsf{H}\) gehen wir hier nicht mehr ein, wie wir denn auch weiterhin stets an die Formeln (5) und (8) anknüpfen werden.

Zum Schluss mögen die Formeln (5) und (8) für den Fall \(q = 11\) hier fertig hergesetzt werden, was nach den bezüglichen Ergebnissen der beiden vorangehenden Paragraphen unmittelbar geschehen kann. Man findet im Falle eines \emph{Restes \(n\):}
\[\Omega^4(\omega, \omega'\,|\,\omega_0, \omega_0') = \frac{F_{+1}(\omega, \omega'\,|\,\omega_0, \omega_0')}{\Omega_1^{4\sigma_1(n)}\Omega_2^{4\sigma_2(n)}\Omega_3^{4\sigma_3(n)}} \tag{9}\]
und für einen \emph{Nichtrest \(n\):}
\[\mathsf{H}(\omega, \omega'\,|\,\omega_0, \omega_0') = \frac{F_{-1}(\omega, \omega'\,|\,\omega_0, \omega_0')}{\mathsf{H}_1^{-\chi_1(n)}\mathsf{H}_2^{\chi_2(n)}}, \tag{10}\]
wobei wir die beiden in Betracht kommenden algebraischen Functionen \(F\) noch durch untere Indices \(\pm 1\) ausdrücklich als verschieden charakterisierten. Auf der rechten Seite der Formel (9) wolle man an Stelle von \(4\sigma_1\), \(4\sigma_2\), \(4\sigma_3\) die expliciten Werte dieser Ausdrücke durch \(\psi_1(n)\), \(\psi_2(n)\), \(\psi_3(n)\) gesetzt denken, wie sie in den Formeln (15) \Go{de-f-II-625}{p. 625} gegeben sind.~---

Wie in der allgemeinen Correspondenztheorie, so werden auch hier die Formeln (5) und (8) natürlich ihre wesentliche Bedeutung verlieren, falls \(n\) eine der speciellen Zahlen \(n_1, \ldots, n_\lambda\) bez. \(n_1, \ldots, n_\mu\) wird. Hier nämlich wird, falls z. B. \(n = n_1\) sein sollte, das Gleichungssystem \NFolio{II}{630}(8) \Go{de-f-II-623}{p. 623} die Lösungen \(\sigma_1 = -1\), \(\sigma_2 = \sigma_3 = \cdots\sigma_\lambda = 0\)\Sic{k403} liefern; damit zieht sich die Gleichung (5) auf die Gestalt \(\Omega = \Omega_1\) zusammen. Diese Gleichung ist aber als eine Identität anzusehen, insofern die ursprünglichen Definitionen von \(\Omega\) und \(\Omega_1\) durch die Primform (Formeln (1) und (3)) einfach identisch sind.

\SecHead{\SecMark{2-6-4-s12}{§ 12. Abzählung der Coincidenzen bei den Modularcorrespondenzen qter Stufe}}{§ 12.}{Abzählung der Coincidenzen bei den Modularcorrespondenzen \(q^{\text{ter}}\) Stufe.}
Die hauptsächliche Anwendung der Formeln des vorigen Paragraphen soll nun darin bestehen, dass wir aus ihnen die \emph{Coincidenzenanzahlen} \(\nu_i(n)\) der Modularcorrespondenzen bestimmen wollen. Der untere Index \(i\) bei \(\nu_i(n)\) soll sich auf das Schema beziehen, welches ausgewählt wurde; \(i\) hat also das Intervall \(1,\penalty300  2,\penalty300  \cdots,\penalty300  \frac{q(q^2-1)}{2}\) zu durchlaufen. Unsere vorgelegte Aufgabe ist übrigens direct durch Specialisation der allgemeinen Überlegung von \Go{de-f-II-550}{p. 550} ff. für die hier vorliegenden Verhältnisse zu leisten, und der endgültige Ausdruck, den wir für \(\nu_i(n)\) ableiten wollen, wird sich unter die allgemeine Hurwitz'sche Correspondenzformel (8) \Go{de-f-II-554}{p. 554} subsumieren.

Wenn wir in den Formeln (1), (3), (4) etc. des vorigen Paragraphen \(\omega'\) mit \(\omega\) identisch setzen, so ist immer auf den Ausnahmefall achtzugeben, dass ein einzelner, gerade vorliegender Ausdruck nach der Substitution \(\omega' = \omega\) vielleicht identisch verschwindet. Dies tritt für die in Betracht kommenden Primformproducte aber \emph{nur} dann ein, \emph{wenn die Ordnung \(n\) ein reines Quadrat ist, und wenn zu gleicher Zeit das Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) vorliegt;} hier liefert in der That die mit zur Geltung kommende Transformation \emph{erster} Ordnung immer einen und nur einen Factor \(P(\omega', \omega)\).

Bei dieser Sachlage ist es zwar nicht unbedingt notwendig, aber es bringt doch eine wesentliche Erleichterung der Überlegung mit sich, wenn wir unter die \(\lambda\) quadratischen Reste \(n_1, \ldots, n_\lambda\) unserer Basis ein reines Quadrat \emph{nicht} aufgenommen denken. Die Substitution \(\omega' = \omega\) liefert dann von dem für das \(e^{\text{te}}\) Glied der Basis gebildeten Primformquotienten \(\Omega_e(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\) aus eine nicht identisch verschwindende Function von \(\omega\), welche sich natürlich bei Beschreibung von Periodenwegen auf der Fläche \(F_{\frac{q(q^2-1)}{2}}\) um Exponentialfactoren ändert. Für diese Function ergiebt sich als Anzahl einfacher Nullpunkte auf der Fläche, vermindert um die Anzahl einfacher Unstetigkeitspunkte, der Betrag:
\NFolio{II}{631}\[\nu_i(e) - 2\Phi(n_e),\text{\Sic{k318}}\]
insofern wir ja hier in der That mit einer \(\Phi\)-\(\Phi\)-deutigen Correspondenz zu thun haben. --- Diese zuvörderst für die quadratischen Reste \(n\) gedachte Überlegung wird man auf die Nichtreste ohne weiteres übertragen; hier tritt übrigens der Annahmefall\Sic{k319} eines nach der Substitution \(\omega' = \omega\) identisch verschwindenden Primfactors gar nicht auf.

Sei jetzt erstlich \(n\) \emph{quadratischer Rest} und liege, sofern \(n\) ein reines Quadrat ist, doch das Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) \emph{nicht} vor. Dann liefert die in (4) \Go{de-2-6-4-s11}{§ 11} gebildete Function \(F\) nach der Substitution \(\omega' = \omega\) eine eindeutige Modulfunction \(q^{\text{ter}}\) Stufe von \(\omega\), und für diese ist die Anzahl der Nullpunkte auf der Fläche gleich derjenigen der Unstetigkeitspunkte. Dieses letztere Resultat kleidet sich bei der Gestalt der rechten Seite der Formel (4) \Go{de-f-II-628}{p. 628} in die Formel:
\[D[\nu_i(n) - 2\Phi(n)] + D\sum_{e=1}^{\lambda}\sigma_e(n)[\nu_i(n_e) - 2\Phi(n_e)] = 0. \tag{1}\]

Hat man aber zweitens mit dem Ausnahmefalle eines \emph{rein quadratischen \(n\) beim Schema} \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) zu thun, so beziehe man \(\nu(n)\) auf diejenige \((\Phi-1)\)-deutige Correspondenz, welche nach Ausschaltung der Transformation erster Ordnung übrig bleibt. Im Ausdruck (1) \Go{de-2-6-4-s11}{§ 11} nehme man jetzt den betreffenden Factor des Zähler\Sic{k320}, \(P(\omega', \omega)\), heraus, der nach der Substitution \(\omega' = \omega + d\omega\) mit dem Differential \(d\widetilde{\omega}\) identisch wird. Dagegen darf man im Nenner die beiden auf die erste Ordnung bezüglichen Primfactoren beibehalten, da diese in der That nicht identisch verschwinden. Für den solchergestalt vorgerichteten Ausdruck wird dann auf der Fläche:
\[\nu(n) - 2\Phi(n) + \frac{q^2-1}{2} \tag{2}\]
der Überschuss der Anzahl einfacher Nullpunkte über diejenige einfacher Unstetigkeitspunkte sein. Man wolle bei der Berechnung des Betrages (2) nur beachten, dass jetzt die in den Punkten \(c\) der Fläche festliegenden Unstetigkeitspunkte der beiden auf die Ordnung 1 bezüglichen Primfactoren des Nenners nicht mehr durch entsprechende Unstetigkeiten des Zählers compensiert werden; von diesem Umstande rührt das dritte Glied im Ausdruck (2) her. Auf der anderen Seite bemerke man, dass die Function \(F(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\) nach Substitution \(\omega' = \omega + d\omega\) und Division mit \(d\widetilde{\omega}^D\) eine (im allgemeinen von Null und \(\infty\) verschiedene) \emph{algebraische} Modulform \(q^{\text{ter}}\) Stufe liefert, für welche nach dem Wertigkeitssatze (\Go{de-f-II-363}{p. 363}) die Differenz der Anzahl einfacher \NFolio{II}{632}Null- und Unstetigkeitspunkte auf der Fläche \(\frac{1}{12}Dq(q^2-1)\) ist, da wir nämlich mit der Dimension \(-2D\) in den \(\omega_1\), \(\omega_2\) zu thun haben. Indem wir also zusammenfassen, haben wir im vorliegenden Ausnahmefalle die Relation:
\[D[\nu(n) - 2\Phi(n)] + D\sum_{e=1}^{\lambda}\sigma_e(n)[\nu(n_e) - 2\Phi(n)] = D\cdot\frac{(q-6)(q^2-1)}{12}.\text{\Sic{k321}} \tag{3}\]
Unter Benutzung der Formel für das Geschlecht \(p\) der Hauptcongruenzgruppe \(q^{\text{ter}}\) Stufe (cf. Formel (6) \Go{de-f-II-564}{p. 564}) schreibt sich übrigens die rechte Seite der letzten Gleichung in die noch etwas einfachere Gestalt \(D\cdot(2p-2)\) um.

Die Formeln (1) und (3) lassen sich durch \(D\) heben, und wir wollen sie übrigens durch Aufnahme des schon häufig gebrauchten Symbols \(\varepsilon_n\) in einen einzigen Ausdruck zusammenziehen. Dabei soll \(\varepsilon_n = 1\) sein, falls das Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) und ein rein quadratisches \(n\) vorliegt; in allen übrigen Fällen sei \(\varepsilon_n = 0\). \emph{Man hat alsdann im Falle eines quadratischen Restes \(n\) für die beim \(i^{\text{ten}}\) Schema eintretende Coincidenzenanzahl \(\nu_i(n)\) den Ausdruck:}
\[\nu_i(n) = 2\Phi(n) - \sum_{e=1}^{\lambda}\sigma_e(n)[\nu_i(n_e) - 2\Phi(n_e)] + \varepsilon_n\cdot(2p-2). \tag{4}\]

Für die \emph{Nichtreste \(n\)} geben wir die Rechnung nicht noch einmal ausführlich; es genügt hier vielmehr die Angabe des Resultates:
\[\nu_i(n) = 2\Phi(n) - \sum_{g=1}^{\mu}\tau_g(n)[\nu_i(n_g) - 2\Phi(n_g)], \tag{5}\]
welches sich in der That dem Ergebnisse (4) aufs unmittelbarste anschliesst.

Zwecks weiterer Entwicklung der Formeln (4), (5) bemerke man erstlich, dass sich die \(\sigma_1(n), \ldots, \sigma_\lambda(n)\) als homogene lineare Functionen von \(\psi_1(n), \ldots, \psi_\lambda(n)\) mit von \(n\) unabhängigen Coefficienten aus (8) \Go{de-f-II-623}{p. 623} bestimmten; zudem waren die numerischen Werte dieser letzteren Coefficienten \emph{rationale Brüche mit dem gemeinsamen Nenner \(D\).} Diese Ausdrücke für die \(\sigma_e(n)\) substituiere man nun in (4), wodurch diese Gleichung offenbar die neue Gestalt annimmt:
\[\nu_i(n) = 2\Phi(n) + s_{i1}\psi_1(n) + \cdots + s_{i\lambda}\psi_\lambda(n) + (2p-2)\varepsilon_n. \tag{6}\]
Dabei sind die \(\lambda\) beim \(i^{\text{ten}}\) Schema auftretenden Coefficienten \(s_{i1}, \ldots, s_{i\lambda}\), wie man sieht, rationale Brüche, deren Generalnenner höchstens gleich \(D\) ist. In ganz entsprechender Weise gewinnen wir von (5) aus für die Nichtreste \(n\) die Formel:
\NFolio{II}{633}\[\nu_i(n) = 2\Phi(n) + t_{i1}\chi_1(n) + t_{i2}\chi_2(n) + \cdots + t_{i\mu}\chi_\mu(n), \tag{7}\]
und hier sind die Coefficienten \(t\) wieder rationale Brüche, deren Generalnenner gleich \(E\) oder gleich einem Teiler dieser ganzen Zahl ist.

Auf Grund früherer Resultate können wir nun über die hier aufgetretenen Coefficienten \(s\), \(t\) mehr aussagen, als aus der zunächst voraufgehenden Überlegung hervorgeht. \emph{Sie sind erstlich bei gegebenen \(q\) und \(i\) eindeutig bestimmt.} Es gilt nämlich z. B. die Formel (6) für \emph{alle} quadratischen Reste \(n > 0\), und zwar, wie man sich leicht überzeugt, unter Einschluss der \(\lambda\) Reste \(n_1, \ldots, n_\lambda\), welche wir der Basis zu Grunde legten. Sollten wir nun gleichfalls für \emph{alle} Reste \(n\) neben (6) auch noch die Gleichung:
\[\nu_i(n) = 2\Phi(n) + s_{i1}'\psi_1(n) + \cdots + s_{i\lambda}'\psi_\lambda(n) + (2p-2)\varepsilon_n\]
für das \(i^{\text{te}}\) Schema haben mit einem Coefficientensystem \(s_{i1}', \ldots\), welches nicht durchweg mit demjenigen der Gleichung (6) übereinstimmt, so würde die für alle Reste \(n\) bestehende Gleichung:
\[(s_{i1}' - s_{i1})\psi_1(n) + (s_{i2}' - s_{i2})\psi_2(n) + \cdots + (s_{i\lambda}' - s_{i\lambda})\psi_\lambda(n)\text{\Sic{k322}}\]
offenbar eine lineare Abhängigkeit zwischen den \(\lambda\) Integralen \(j_e(\omega | \alpha)\) im Gefolge haben. --- In derselben Weise zeigt man die eindeutige Bestimmtheit der Coefficienten \(t_{ig}\).

Bei dieser Sachlage werden wir zu genau denselben Coefficienten \(s_{ie}\), \(t_{ig}\) gelangen, wenn wir an Stelle der in \Go{de-2-6-4-s9}{§§ 9}, 10 ausgesuchten Basen von irgend welchen anderen ausgingen, die sich vielleicht auf die Reste \(n_1', \ldots, n_\lambda'\) und die Nichtreste \(n_1', \ldots, n_\mu'\) beziehen. Mögen dabei die Determinanten \(D\), \(E\) der bisherigen Entwicklung durch \(D'\) und \(E'\) ersetzt erscheinen, so werden die Nenner der rationalen Brüche \(s_{ie}\) und \(t_{ig}\) offenbar auch Teiler von \(D'\) und \(E'\) sein. Nun konnten wir aber z. B. die Integrale \(j_e(\omega | \alpha)\) so gewählt denken, dass eine begrenzte Anzahl solcher Determinanten \(D,\penalty300  D',\penalty300  \ldots,\penalty300  D^{(\nu-1)}\) angebbar war, welche einen allen gemeinsamen Teiler \(> 1\) nicht mehr aufweisen (cf. \Go{de-f-II-582}{p. 582}). Halten wir an der damit gemeinten Auswahl der \(j(\omega | \alpha)\), sowie dann auch der \(j(\omega | \beta)\), fest, so kommt, wenn wir alles zusammenfassen sollen, das Resultat: \emph{Die Coincidenzenanzahlen \(\nu_i(n)\) der Modularcorrespondenzen \(q^{\text{ter}}\) Stufe gestatten für die quadratischen Reste \(n\) die Darstellung:}
\[\nu_i(n) = 2\Phi(n) + s_{i1}\psi_1(n) + \cdots + s_{i\lambda}\psi_\lambda(n) + (2p-2)\varepsilon_n, \tag{8}\]
\emph{sowie andrerseits für die quadratischen Nichtreste:}
\[\nu_i(n) = 2\Phi(n) + t_{i1}\chi_1(n) + \cdots + t_{i\mu}\chi_\mu(n); \tag{9}\]
\emph{dabei sind die \(s\) und \(t\) \Sp{ganze} Zahlen, die von \(q\) und \(i\) eindeutig abhängen, aber von \(n\) unabhängig sind.}

\NFolio{II}{634}Man sieht, wie sich die Gleichungen (8) und (9) unter die allgemeine Hurwitz'sche Correspondenzformel (8) \Go{de-f-II-554}{p. 554} subsumieren; dabei spielen nun insbesondere die ganzen Zahlen \(\psi_1(n), \ldots, \psi_\lambda(n)\) bez. die \(\chi_1(n), \ldots, \chi_\mu(n)\) die Rolle der \emph{Charaktere} der Modularcorrespondenz \(n^{\text{ter}}\) Ordnung, die wir in der citierten allgemeinen Formel durch \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \ldots,\penalty300  \varkappa_t\) bezeichnet hatten.

\ShortRule
Die numerischen Werte der ganzen Zahlen \(s\), \(t\) könnte man auf dem Wege der bisherigen Entwicklung, nämlich von den Correspondenzen der speciell gewählten Ordnungen \(n_1, \ldots, n_\lambda\) bez. \(n_1, \ldots, n_\mu\) aus, bestimmen wollen. Solches würde aber eine explicite Betrachtung jener speciellen Correspondenzen nötig machen. Wir ziehen demnach vor, die explicite Bestimmung der ganzen Zahlen \(s\), \(t\) hier unerledigt zu lassen, indem wir nämlich im nächsten Kapitel ein indirectes Verfahren zur Bestimmung der \(s\), \(t\) kennen lernen werden. Dasselbe soll insbesondere am Specialfall \(q = 11\) durchgeführt werden, der auch bisher immer schon zur Erläuterung der allgemeinen Überlegungen diente.

\clearpage
\UnitStart{2-6-5}{3}{VI, 5. Die Classenzahlrelationen einer beliebigen Primzahlstufe, mit besonderen Ausführungen für q = 7 und 11}{4}
\NFolio{II}{635}\ChapNo{Fünftes Kapitel.}\ChapTitle{Die Classenzahlrelationen einer beliebigen Primzahlstufe, mit besonderen Ausführungen für \(q = 7\) und 11.}
Als interessanteste Anwendung der Theorie der Modularcorrespondenzen geben wir hier die Ableitung der Classenzahlrelationen höherer Stufe, denen das vorliegende fünfte Kapitel gewidmet ist. Was die Geschichte dieser Relationen angeht, so haben wir uns einfach auf die Angaben zu beziehen, welche in diesem Betracht oben (\Go{de-f-II-202}{p. 202} u. f.) gemacht wurden. Wir bemerkten dort insbesondere, dass die \emph{arithmetische} Bestimmung der Coincidenzenanzahl \(\nu(n)\) von Hrn. \Name{Gierster} bereits im Falle einer beliebigen Primzahlstufe \(q\) geleistet war. Aber die functionentheoretische Abzählung war Hrn. Gierster endgültig nur erst in jenen Fällen gelungen, wo eine Correspondenz auf einer Fläche des Geschlechtes \(p = 0\), d. i. eine Modular\emph{gleichung} vorlag. In den Fällen \(p > 0\) kommen eben jene arithmetischen Functionen \(\psi_e(n)\), \(\chi_g(n)\) ins Spiel, von denen Hr. Gierster nur erst zwei Einzelbeispiele (cf. \Go{de-f-II-204}{p. 204}) auf inductivem Wege hatte gewinnen können. Hier war es gerade die Theorie der Integrale erster Gattung, durch welche Hr. \Name{Hurwitz} die wahre Quelle und die allgemeine Definitionsweise jener Functionen aufdeckte, während er andrerseits durch seine Correspondenztheorie den natürlichen Gedankengang aufwies, Kraft dessen die \(\psi_e(n)\), \(\chi_g(n)\) als notwendige Glieder in die Classenzahlrelationen eingehen müssen.

Man wird sagen dürfen, dass die Theorie der Classenzahlrelationen in Richtung des ursprünglichen, von Kronecker gegebenen Ansatzes durch die Entwicklungen von Hrn. \Name{Hurwitz} im wesentlichen zum Abschluss gebracht ist. Kronecker's Art, aus den Jacobi'schen Modulargleichungen Classenzahlrelationen abzuleiten, erschien ja der Verallgemeinerung auf Modulargleichungen höherer Stufen und auf Modularcorrespondenzen ohne weiteres fähig. Indem aber Hr. Hurwitz die Mittel gab, \emph{alle} Modularcorrespondenzen, welche bei der Hauptcongruenzgruppe irgend einer Stufe auftreten, systematisch zu behandeln, lässt sich die Transformationstheorie als Quelle von Classenzahlrelationen \NFolio{II}{636}auch völlig erschöpfen. Insbesondere werden z. B. bei den Stufen \(q = 7, 11, 13\), wo noch Hauptmoduln existieren, alle vermöge der letzteren gewonnenen Gierster'schen Relationen (cf. \Go{de-f-II-203}{p. 203}) durch lineare Combination jener Classenzahlrelationen herstellbar sein, welche man von den Correspondenzen der bezüglichen Hauptcongruenzgruppen aus gewinnen kann. Denn indem wir die durch eine einzelne solche Modulargleichung gegebene Punktcorrespondenz gleich auf der Fläche der zugehörigen Hauptcongruenzgruppe interpretieren, haben wir ersichtlich das Aggregat einer Reihe zugehöriger Modularcorrespondenzen, wenn wir an der Formulierung der letzteren genau im Sinne des vorigen Kapitels festhalten sollen.

Diese allgemeinen Bemerkungen beziehen sich natürlich auf die Gesamtheit aller Stufen, und also auch auf die zusammengesetzten; aber wir müssen bei den folgenden Ausführungen durchaus die durch die voraufgehenden Kapitel gegebene Beschränkung auf Primzahlstufen \(q\) innehalten. Überdies setzt die endgültige Aufstellung der Classenzahlrelationen zumal voraus, dass wir für die Functionen \(\psi(n)\), \(\chi(n)\) auch eine unmittelbar zugängliche \emph{arithmetische} Definition besitzen; und solches haben wir erschöpfend nur bei \(q = 7\) und \(q = 11\) leisten können. Die Bestimmung der am Schluss des vorigen Kapitels mit \(s_{ie}\) und \(t_{ig}\) bezeichneten ganzen Zahlen werden wir somit, wie schon damals in Aussicht genommen, nur bei \(q = 11\) durchführen.

Wir wollen vorab gleich angeben, dass die arithmetische Bestimmung der Coincidenzenanzahl \(\nu(n)\), welches die wesentliche Aufgabe des vorliegenden Kapitels ist, sich im allgemeinen Falle \(q\) Schritt für Schritt in derselben Art erledigen lässt, wie im Falle \(q = 5\), den wir bereits früher (\Go{de-f-II-205}{p. 205} ff.) behandelten.

Endlich sei noch ausdrücklich bemerkt, dass die Theorie der Classenzahlrelationen für uns nur als eine „Anwendung“ der Modularcorrespondenzen in Betracht kommt. Wir können demnach die in Rede stehende Theorie in keiner Weise erschöpfend behandeln und müssen insbesondere jene rein arithmetischen Beweismethoden einzelner niederer Classenzahlrelationen unbesprochen lassen, welche von \Name{Liouville}\Fn{Vergl. Liouville's Journal, sér. II, Bd. 12 p. 98, Bd. 13 p. 1 ff., Bd. 14 p. 2, 7, 8, 262, sowie die allgemeineren Auseinandersetzungen in Bd. 3 bis 8 ebenda, insbesondere die Bemerkungen in Bd. 7, p. 44.} und andrerseits von \Name{Kronecker}\Fn{Siehe die schon \Go{de-f-II-203}{p. 203} genannte Abhandlung \emph{„Über bilineare Formen mit vier Variabelen“} Abhandlungen der Berliner Akademie von 1884.} herrühren. Nur sei noch betont, dass die Entwicklungen des Textes in ihrer Richtung viel weitertragend sind als zumal der eben erwähnte Ansatz Kronecker's, welch' letzterer \NFolio{II}{637}in der That a. a. O. die Theorie der Classenzahlrelationen auf solche Stufenzahlen eingeschränkt wissen will, welche Potenzen von 2 sind.~---

\SecHead{\SecMark{2-6-5-s1}{§ 1. Vorbereitende Sätze für die arithmetische Bestimmung der Coincidenzenanzahlen νi(n)}}{§ 1.}{Vorbereitende Sätze für die arithmetische Bestimmung der Coincidenzenanzahlen \(\nu_i(n)\).}
Für die Modularcorrespondenz \(n^{\text{ter}}\) Ordnung \(q^{\text{ter}}\) Stufe vom \(i^{\text{ten}}\) Schema sollte \(\nu_i(n)\) die Anzahl der Coincidenzen sein. Wir können diesen Betrag \(\nu_i(n)\) als Gesamtzahl einfacher Nullpunkte von
\[h(\omega) = \sideset{}{'}\prod_{k=0}^{\Phi-1} P(\omega, R_k^{(i)}(\omega)) \tag{1}\]
auf der Fläche \(F_{\frac{1}{2}q(q^2-1)}\) definieren; doch haben wir dabei nur jene Nullpunkte zu zählen, welche durch Coincidenz der beiden Argumente im einzelnen Primfactor (1) entstehen, während die in den Punkten \(c\) der Fläche ein für alle Mal festliegenden Nullpunkte der einzelnen Primform (1) ausser Betracht bleiben. In (1) bedeutet natürlich \(R_0^{(i)}\), \(R_1^{(i)}, \ldots,\) ein Repräsentantensystem vom \(i^{\text{ten}}\) Schema:
\[R_k^{(i)}(\omega)\equiv\begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix}\Mod{q}, \tag{2}\]
welches wieder für erweiterte Transformation zu bilden ist. Nur soll, wie wir schon festsetzten, bei einem rein quadratischen \(n\) im Falle des Schemas \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) der eine, Transformation erster Ordnung darstellende, Repräsentant ausgeschlossen bleiben; wir deuteten dies in (1) durch einen oberen Index am Productzeichen an.

Soll nun im Polygon bei \(\omega = \omega_0\) ein für uns in Betracht kommender Nullpunkt von \(h(\omega)\) liegen, so wird wenigstens für einen Primfactor von (1), etwa für den \((k+1)^{\text{ten}}\), das erste Argument \(\omega\) mit dem zweiten \(R_k^{(i)}(\omega)\) bei \(\omega = \omega_0\) relativ äquivalent sein müssen. Indem \(V\) eine mod. \(q\) mit 1 congruente Modulsubstitution vorstellen soll, werden wir hiermit die Gleichung haben:
\[V(\omega_0) = R_k^{(i)}(\omega_0),\quad V\equiv 1\Mod{q}. \tag{3}\]
Im Anschluss daran wollen wir die Bezeichnungsweise einführen:
\[V^{-1}R_k^{(i)}(\omega) = R(\omega) = \frac{a\omega+b}{c\omega+d}, \tag{4}\]
worauf wir für unseren Punkt \(\omega_0\) die Gleichung:
\[\omega_0 = \frac{a\omega_0+b}{c\omega_0+d},\quad ad-bc = n \tag{5}\]
mit der Nebenbedingung:
\NFolio{II}{638}\[\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\equiv\begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix}\Mod{q} \tag{6}\]
gewinnen.

Ehe wir den hiermit gewonnenen Ansatz weiter discutieren, sei sogleich festgestellt, in welcher Ordnung der fragliche Factor von \(h(\omega)\) bei \(\omega = \omega_0\) auf dem Polygon verschwindet. Nach den früheren Sätzen über das Verschwinden der Primform haben wir zu diesem Ende für jeden einzelnen Nullpunkt eine Function \(z(\omega)\) zu benutzen, welche die auf dem Polygon oder auch auf der geschlossenen Fläche genommene Umgebung von \(\omega_0\) auf einen \emph{einfach bedeckten} Bereich der \(z\)-Ebene abbildet. Jener Primfactor verschwindet dann bei \(\omega = \omega_0\) gerade so wie:
\[z(\omega) - z(V^{-1}R_k^{(i)}(\omega))\text{ oder wie }z(\omega) - z(R(\omega)), \tag{7}\]
wenn wir die in (4) eingeführte Bezeichnung brauchen sollen. Wir haben nun etwa zu setzen:
\[z(\omega) = e^{\frac{2\pi i}{q}\cdot\frac{+\delta\omega-\beta}{-\gamma\omega+\alpha}}\text{ resp. }z(\omega) = \omega, \tag{8}\]
je nachdem \(\omega_0\) eine rationale Spitze \(\omega = \frac{\alpha}{\gamma}\) des Polygons ist oder aber ein Punkt im „Innern“ desselben. Für den letzteren Fall insbesondere haben wir nach elementarer Rechnung:
\[\omega - R(\omega) = (\omega-\omega_0)[1 - R'(\omega_0)] - \frac{(\omega-\omega_0)^2}{1\cdot 2}R''(\omega_0) + \cdots\]
und beweisen übrigens leicht, dass \(R'(\omega)\) für \(\omega = \omega_0\) nicht gleich 1 sein kann. Man hat also das Resultat: \emph{Liegt der Punkt \(\omega_0\) im „Innern“ des Polygons, so verschwindet der in Rede stehende Primfactor dortselbst schlechtweg in erster Ordnung; ist \(\omega_0\) die Spitze \(\omega_0 = \frac{\alpha}{\gamma}\), so liegt, auf dem Polygon gemessen, ein Nullpunkt der gleichen Ordnung vor, wie bei:}
\[e^{\frac{2i\pi}{q}\frac{+\delta\omega-\beta}{-\gamma\omega+\alpha}} - e^{\frac{2i\pi}{q}\frac{+\delta R(\omega)-\beta}{-\gamma R(\omega)+\alpha}}. \tag{9}\]

Man betrachte nun zunächst allein die im „Innern“ des Polygons gelegenen Nullpunkte \(\omega_0\). Wir wiesen dem bei \(\omega_0\) gelegenen (einfachen) Nullpunkte von \(P(\omega, R_k(\omega))\) den der Bedingung (6) genügenden Ansatz (5) zu; wir werden jetzt genauer sagen können, dass dieser Ansatz jenem Nullpunkte von \(P(\omega, R_k(\omega))\) auch \emph{eindeutig} zugeordnet ist, \emph{d. h. dass wir nicht noch einen zweiten Ansatz gleicher Art haben, dem wieder eben jener Nullpunkt zugehört.} Letzteres wäre in der That nur dann möglich, wenn wir neben \(V\) noch eine zweite mod. \(q\) mit 1 congruente Substitution \(V'\) hätten, welche, an Stelle von \(V\) in (3) eingesetzt, dieser Gleichung ebenfalls genügt. Dann aber wäre:
\NFolio{II}{639}\[V^{-1}V'(\omega_0) = \omega_0,\]
so dass \(\omega_0\) Fixpunkt der mod. \(q\) mit 1 congruenten Substitution \(V^{-1}V'\) wäre. Elliptische Substitutionen sind aber niemals mod. \(q\) mit 1 congruent, und also hat man, wie behauptet \(V' = V\).

Mag nun umgekehrt für irgend ein Quadrupel ganzer Zahlen \(a\), \(b\), \(c\), \(d\) der Determinante \(n\) der Ansatz:
\[\omega_0 = \frac{a\omega_0+b}{c\omega_0+d},\quad \begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\equiv\begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix}\Mod{q} \tag{10}\]
mit einem Punkte \(\omega_0\) im „Innern“ des Polygons bestehen, so wird demselben ein einfacher Nullpunkt von \(h(\omega)\) entsprechen. Denn wir haben hier mit einer Transformation \(n^{\text{ter}}\) Ordnung vom \(i^{\text{ten}}\) Schema zu thun, und zu dieser gehört einer unserer Repräsentanten \(R_k^{(i)}\). Man wird alsdann mit Hülfe einer Substitution \(V\equiv 1\Mod{q}\) die fragliche Transformation \((a,\penalty300  b,\penalty300  c,\penalty300  d)\) in der Gestalt \(VR_k^{(i)}\) darstellen können, womit der volle Anschluss an die Formeln (3) u. f. gewonnen ist. Als erstes Resultat haben wir demnach: \emph{Die Gesamtzahl einfacher im „Innern“ des Polygons gelegener Nullpunkte von \(h(\omega)\) ist gleich der Anzahl aller unterschiedenen Ansätze \((10)\) für Punkte \(\omega_0\) des Polygoninnern.}

Irgend welcher Abzug ist hier übrigens auch im Ausnahmefalle eines rein quadratischen \(n\) beim Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) \emph{nicht} mehr anzubringen. Die im letzteren Falle in Betracht kommende Transformation erster Ordnung kann nämlich keine im „Innern“ gelegene Nullpunkte \(\omega_0\) liefern, da sie doch eine mod. \(q\) mit 1 congruente Modulsubstitution vorstellt.

Wie wir nun alle Ansätze (10) von den ganzzahligen quadratischen Formen \((P, Q, R)\) aus erhalten können, sahen wir für \(q = 1\) und \(q = 5\) bereits ausführlich im vierten Abschnitt; wir werden jetzt die damaligen Massnahmen ohne weiteres auf den Fall eines beliebigen \(q\) übertragen können. Wir sagen sofort folgendermassen:

Erstlich gewinnen wir alle Ansätze (10) mit Punkten \(\omega_0\) des Ausgangsdreiecks in der Gestalt:
\[\omega_0 = \frac{\frac{-Q+\varkappa}{2}\omega_0 - R}{P\omega_0 + \frac{Q+\varkappa}{2}},\quad \Delta = 4PR - Q^2 = 4n - \varkappa^2, \tag{11}\]
wobei \(\varkappa\) alle ganzen Zahlen des Intervalls \(-2\sqrt{n} < \varkappa < 2\sqrt{n}\) durchlaufen soll, während für \((P, Q, R)\) jedesmal die gesamten reducierten Formen der einzelnen Determinante \(D = -\Delta\) zu nehmen sind. Bestehe \NFolio{II}{640}nun das Fundamentalpolygon aus den \(\frac{q(q^2-1)}{2}\) Doppeldreiecken \(1,\penalty300  V_1,\penalty300  V_2,\penalty300  \ldots\), so werden wir von (11) aus in:
\[\omega_0 = V_i\left(\frac{\frac{-Q+\varkappa}{2}V_i^{-1}(\omega_0) - R}{PV_i^{-1}(\omega_0) + \frac{Q+\varkappa}{2}}\right) \tag{12}\]
alle für uns in Betracht kommenden Ansätze (10) gewinnen, die wir dann aber noch durch Aufnahme der Congruenzbedingung (10) auf die verschiedenen Schemata zu verteilen haben.

Sollten nun die Ansätze:
\[\left\{\begin{aligned} \omega_0 &= V_i\left(\frac{\frac{-Q+\varkappa}{2}V_i^{-1}(\omega_0) - R}{PV_i^{-1}(\omega_0) + \frac{Q+\varkappa}{2}}\right), \\ \omega_0 &= V_k\left(\frac{\frac{-Q'+\varkappa'}{2}V_k^{-1}(\omega_0) - R'}{P'V_k^{-1}(\omega_0) + \frac{Q'+\varkappa'}{2}}\right) \end{aligned}\right. \tag{13}\]
nach Entwicklung ihrer rechten Seiten auf \emph{dieselbe} Gleichung (10) führen, so müsste jedenfalls \(\omega_0\) in beiden Gleichungen (13) dieselbe Bedeutung haben. Aber die beiden mit \(\omega_0\) äquivalenten Punkte \(V_i^{-1}(\omega_0)\), \(V_k^{-1}(\omega_0)\) liegen zugleich innerhalb des Ausgangsdreiecks; schliessen wir also vorab ein mit \(i\) oder \(\varrho\) äquivalentes \(\omega_0\) aus, so ist notwendig \(V_i = V_k\) und damit, wie man leicht sieht, \(P' = P\), \(Q' = Q, \ldots\) --- Liegt andrerseits eine Form \((P, 0, P)\) und also ein mit \(i\) äquivalenter Punkt \(\omega_0\) vor, so hat man stets die beiden Möglichkeiten \(V_k = V_i\) und \(V_k = V_iT\), und jetzt führen die \emph{zwei} Ansätze:
\[\omega_0 = V_i\left(\frac{\frac{\varkappa}{2}V_i^{-1}(\omega_0) - P}{PV_i^{-1}(\omega_0) + \frac{\varkappa}{2}}\right),\quad \omega_0 = V_iT\left(\frac{P\cdot TV_i^{-1}(\omega_0) + \frac{\varkappa}{2}}{-\frac{\varkappa}{2}\cdot TV_i^{-1}(\omega_0) + P}\right) \tag{14}\]
zu derselben Gleichung (10). Dass aber die beiden in (14) zur Geltung kommenden Systeme \((P, Q, R; \varkappa)\) stets von einander verschieden sind, zeigten wir schon früher (\Go{de-f-II-179}{p. 179}) ausführlich. Analoges trifft man bei den Formen \((P, P, P)\), d. i. bei den mit \(\varrho\) äquivalenten \(\omega_0\), an und hat als Resultat: \emph{Um die Gesamtzahl der im „Innern“ des Polygons gelegenen Nullpunkte von \(h(\omega)\) zu gewinnen, hat man jede einzelne Formclasse der Determinante \(D = -(4n-\varkappa^2)\) so oft zu zählen, als es mod. \(q\) incongruente Substitutionen \(V\) giebt, welche der Bedingung:}
\NFolio{II}{641}\[V\cdot\begin{pmatrix} \frac{-Q+\varkappa}{2}, & -R \\ +P, & \frac{Q+\varkappa}{2} \end{pmatrix}\cdot V^{-1}\equiv\begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix}\Mod{q} \tag{15}\]
\emph{genügen, und die solchergestalt beim einzelnen \(\varkappa\) entspringende Anzahl ist über das Intervall \(-2\sqrt{n} < \varkappa < +2\sqrt{n}\) zu summieren. Dabei sollen die Classen mit reducierten Formen \((P, 0, P)\) nur \(\frac{1}{2}\)-fach, diejenigen mit reducierten Formen \((P, P, P)\) nur \(\frac{1}{3}\)-fach zählen.}

Der Fortgang von der Gleichung (12) zur Congruenz (15) bedingt eine grosse Erleichterung unserer weiteren Betrachtung. Man bemerke insbesondere, dass in (15) der Ersatz der reducierten Form \((P, Q, R)\) durch irgend eine äquivalente Form wohl die Reihenfolge, aber nicht die Anzahl der (15) befriedigenden Substitutionen \(V\) zu verändern vermag. Es wird also gestattet sein, in (15) bei der nun folgenden Abzählung der Substitutionen \(V\) unter \((P, Q, R)\) irgend eine beliebige Form der gerade in Betracht kommenden Classe zu verstehen.

\SecHead{\SecMark{2-6-5-s2}{§ 2. Abzählung der Nullpunkte von h(ω) im Polygoninnern. Zu treffende Fallunterscheidungen I, II, III}}{§ 2.}{Abzählung der Nullpunkte von \(h(\omega)\) im Polygoninnern. Zu treffende Fallunterscheidungen I, II, III.}
Auf der nun gewonnenen Grundlage gestaltet sich die Abzählung der Nullpunkte von \(h(\omega)\) im Polygoninnern, wie wir schon andeuteten, genau so wie seinerzeit (\Go{de-f-II-213}{p. 213}) im Specialfall \(q = 5\). Indem wir demnach auch die damaligen Bezeichnungen wieder aufnehmen, schreiben wir das vorzulegende Schema mit Unterdrückung des unteren Index \(i\) einfach \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\), während wir übrigens \(V = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) setzen. Für das einzelne \(\varkappa\) entnehmen wir dann der einzelnen Formclasse der Determinante \(-(4n-\varkappa^2)\) nach Belieben \((P, Q, R)\) als repräsentierende Form und schreiben weiter (gerade wie \Go{de-f-II-213}{p. 213}):
\[\frac{-Q+\varkappa}{2} = a_1,\quad -R = b_1,\quad P = c_1,\quad \frac{Q+\varkappa}{2} = d_1. \tag{1}\]
Die Congruenz (10\Sic{k323}) \Go{de-2-6-5-s1}{§ 1} kleidet sich nun in die Gestalt:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} a_1, & b_1 \\ c_1, & d_1 \end{pmatrix}\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \Mod{q}, \tag{2}\]
und unsere Aufgabe ist, nachzusehen, \emph{wie viele modulo \(q\) incongruente Substitutionen \(V\) dieser Forderung genügen.}

Zu diesem Ende schreibe man unter Aufnahme der Zahl \(e\), die entweder \(+1\) oder \(-1\) bedeutet, die Congruenz (2) vor allem explicite:
\NFolio{II}{642}\[\left\{\begin{aligned} \alpha a_1 + \beta c_1 &\equiv e(\alpha a + \gamma b), \\ \alpha b_1 + \beta d_1 &\equiv e(\beta a + \delta b), \\ \gamma a_1 + \delta c_1 &\equiv e(\alpha c + \gamma d), \\ \gamma b_1 + \delta d_1 &\equiv e(\beta c + \delta d), \\ \alpha\delta - \beta\gamma &\equiv 1 \end{aligned}\right\}\Mod{q}. \tag{3}\]
Sodann führe man die Fallunterscheidung ein, ob der Teiler \(\sigma\) der gerade vorliegenden Formclasse relativ prim gegen \(q\) oder durch \(q\) teilbar ist.

Liegt der erste Fall \emph{eines gegen \(q\) relativ primen Teilers \(\sigma\)} vor, so können wir die Form \((P, Q, R)\) aus ihrer Classe so auswählen, dass \(P = c_1\) selbst relativ prim gegen \(q\) ist\Fn{Cf. \Name{Dirichlet-Dedekind}, \emph{Vorles. über Zahlentheorie}, p. 233 der 3. Aufl.}. Alsdann ergeben sich für \(\beta\) und \(\delta\) aus der ersten und dritten Formel (3) die beiden Werte:
\[\left.\begin{aligned} \beta &\equiv e(\alpha a + \gamma b)c_1^{-1} - \alpha a_1c_1^{-1} \\ \delta &\equiv e(\alpha c + \gamma d)c_1^{-1} - \gamma a_1c_1^{-1} \end{aligned}\right\}\Mod{q}, \tag{4}\]
und durch Einsetzung dieser Werte in die drei anderen Congruenzen folgt weiter:
\[\left\{\begin{gathered} [(a_1+d_1) - e(a+d)](a\alpha + b\gamma)\equiv 0, \\ [(a_1+d_1) - e(a+d)](c\alpha + d\gamma)\equiv 0, \\ c\alpha^2 + (d-a)\alpha\gamma - b\gamma^2\equiv ec_1. \end{gathered}\right. \tag{5}\]
Da \(n\) prim gegen \(q\) ist, \(\alpha\) und \(\gamma\) aber jedenfalls nicht zugleich den Factor \(q\) besitzen, so folgt aus den beiden ersten Congruenzen (5) notwendig \(a_1 + d_1\equiv e(a+d)\); und damit kommen diese Congruenzen zugleich zur Erledigung. Insgesamt werden wir also die fünf Congruenzen (3) für den vorliegenden Fall eines gegen \(q\) primen Teilers \(\sigma\) durch die vier mit ihnen gleichwertigen:
\[\left\{\begin{aligned} &a_1 + d_1\equiv e(a+d), \\ &c\alpha^2 + (d-a)\alpha\gamma - b\gamma^2\equiv ec_1, \\ &\beta\equiv e(\alpha a + \gamma b)\cdot c_1^{-1} - \alpha a_1\cdot c_1^{-1}, \\ &\delta\equiv e(\alpha c + \gamma d)\cdot c_1^{-1} - \gamma a_1\cdot c_1^{-1}, \end{aligned}\right\}\Mod{q} \tag{6}\]
zu ersetzen haben und gehen auf deren Discussion baldigst ein.

Haben wir mit dem zweiten Falle zu thun, dass nämlich die vorgelegte Formclasse \emph{einen durch \(q\) teilbaren Teiler \(\sigma\)} besitzt, so wird offenbar zufolge (1) \(a_1\equiv d_1\), \(b_1\equiv c_1\equiv 0\) sein. Da überdies \(\Delta\equiv 4n - (a_1+d_1)^2\) durch \(q\) teilbar ist, so gelten die Congruenzen:
\[a_1\equiv d_1\equiv\pm\sqrt{n},\quad b_1\equiv c_1\equiv 0, \Mod{q}. \tag{7}\] \NFolio{II}{643}Die Congruenzen (3) nehmen somit für diesen Fall die Gestalt an:
\[\left\{\begin{aligned} \alpha a + \gamma b &\equiv\pm e\alpha\sqrt{n}, \\ \beta a + \delta b &\equiv\pm e\beta\sqrt{n}, \\ \alpha c + \gamma d &\equiv\pm e\gamma\sqrt{n}, \\ \beta c + \delta d &\equiv\pm e\delta\sqrt{n}, \\ \alpha\delta - \beta\gamma &\equiv 1 \end{aligned}\right\}\Mod{q}. \tag{8}\]

Bei der Discussion der Congruenzen (6) und (8) unterscheiden wir nun die nachfolgenden drei Fälle:

I. \emph{\(\Delta\) relativ prim gegen \(q\),}

II. \emph{\(\Delta\equiv 0\), aber wenigstens eine der Zahlen \(b\), \(c\) prim gegen \(q\),}

III. \emph{\(\Delta\equiv 0\), sowohl \(b\) wie \(c\) durch \(q\) teilbar.} Man setze, dass im Falle III eine Form \((P, Q, R)\) mit einem gegen \(q\) primen Teiler und damit die Congruenzen (6) Anwendung finden, so würde sich aus:
\[\Delta = 4n - (a_1+d_1)^2\equiv 4n - (a+d)^2\equiv 0,\quad ad\equiv n,\quad b\equiv c\equiv 0\]
offenbar \(a\equiv d\equiv\pm\sqrt{n}\), \(b\equiv c\equiv 0\) ergeben, und also würde aus (6) der Voraussetzung entgegen \(c_1\equiv 0\) folgen; die Congruenzen (6) können also in dem in Rede stehenden Falle keine Anwendung finden. Umgekehrt folgt aus den Congruenzen (8) durch Auflösung nach \(a\), \(b\), \(c\), \(d\) sofort \(a\equiv d\equiv\pm\sqrt{n}\), \(b\equiv c\equiv 0\), und da ausserdem \(\Delta\equiv 0\) ist, so liegt III vor. \emph{Der Fall} III, \emph{der hiernach auch als der Fall des Schemas \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) bezeichnet werden kann, kommt gerade für alle Formen \((P, Q, R)\) vom Teiler \(q\) und nur für diese in Betracht.}

\SecHead{\SecMark{2-6-5-s3}{§ 3. Fortsetzung: Discussion der Fälle I, II, III}}{§ 3.}{Fortsetzung: Discussion der Fälle I, II, III.}
\emph{Discussion des Falles} I. Es ist gegenwärtig das Schema \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) von \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) verschieden und übrigens so zu wählen, dass \((a+d)^2\) nicht mit \(4n\) congruent wird. Zufolge (6) \Go{de-2-6-5-s2}{§ 2} ist demnächst die Zahl \(\varkappa\equiv e(a+d)\) auszuwählen; dieselbe ist also auf zwei bez. eine Zahlclasse mod. \(q\) eingeschränkt, je nachdem \((a+d)\) prim gegen \(q\) oder durch \(q\) teilbar ist. \emph{Im ersteren dieser beiden Fälle ist \(e\) mit \(\varkappa\) bestimmt; im letzteren Falle ist jede Zahl \(\varkappa\) zweimal zu nehmen, nämlich einmal für \(e = +1\), sodann für \(e = -1\).} Des weiteren haben wir die incongruenten Lösungen \((\alpha, \gamma)\) der Congruenz:
\NFolio{II}{644}\[c\alpha^2 + (d-a)\alpha\gamma - b\gamma^2\equiv ec_1, \Mod{q} \tag{1}\]
abzuzählen; es giebt deren aber, sofern \((\alpha, \gamma)\) und \((-\alpha, -\gamma)\) als nicht verschieden angesehen werden, insgesamt:
\[\frac{1}{2}\left[q - \left(\frac{-\Delta}{q}\right)\right]. \tag{2}\]
Indem wir den Beweis dieser Behauptung hinausschieben, schliessen wir aus (6) \Go{de-2-6-5-s2}{§ 2} gleich weiter, dass mit \(\varkappa\), \(\alpha\), \(\gamma\), \(e\) auch \(\beta\) und \(\delta\) eindeutig bestimmt sind. \emph{Es ist sonach im Falle} I \emph{die etwa mit \(\nu'(n)\) zu bezeichnende Anzahl der im Innern des Polygons gelegenen Nullpunkte von \(h(\omega)\) gegeben durch:}
\[\nu'(n) = \frac{1}{2}\left[q - \left(\frac{-\Delta}{q}\right)\right]\sum_{n\equiv\pm(a+d)}\mathsf{H}(4n-\varkappa^2),\text{\Sic{k324}} \tag{3}\]
\emph{wobei die schon soeben genannte Summationsbedingung des \(\varkappa\) in Formel \((3)\) am Summenzeichen angedeutet wurde, während übrigens, wie auch stets in der Folge, die Bedingung}
\[-2\sqrt{n} < \varkappa < 2\sqrt{n}\]
\emph{besteht.}~---

Ehe wir den eben benutzten Hülfssatz über die Anzahl (2) von Lösungen der Congruenz (1) beweisen, mögen gleich die noch ausstehenden Discussionen der Fälle II und III erledigt werden:

\emph{Discussion des Falles} II. Haben wir ein Schema, für welches \((a+d)^2\equiv 4n\) ist, ohne dass indessen beide Zahlen \(b\) und \(c\) durch \(q\) teilbar sind, so liegt der Fall II und damit derjenige der Congruenzen (6) \Go{de-2-6-5-s2}{§ 2} vor. Aus der ersten dieser Congruenzen folgt:
\[\varkappa\equiv e(a+d)\equiv\pm 2\sqrt{n}, \Mod{q}, \tag{4}\]
wie denn natürlich der Fall II \emph{nur für quadratische Reste \(n\)} von \(q\) eintreten kann. Die zweite Congruenz (6) \Go{de-2-6-5-s2}{§ 2} liefert, je nachdem \(b\) oder \(c\) prim gegen \(q\) ist, die erste oder zweite der nachfolgenden Bedingungen:
\[\left\{\begin{aligned} \left(b\gamma - \frac{d-a}{2}\alpha\right)^2 &\equiv ebP \\ \left(c\alpha + \frac{d-a}{2}\gamma\right)^2 &\equiv ecP \end{aligned}\right\}\Mod{q}, \tag{5}\]
und bei ihrer ferneren Discussion haben wir zwei Fälle zu unterscheiden.

Sei erstlich \(q\) eine \emph{Primzahl der Gestalt \(q = 4h+1\)}, so werden \(b\) und \(P\) bez. \(c\) und \(P\) im quadratischen Charakter übereinstimmen müssen; sollten übrigens \(b\) und \(c\) zugleich prim gegen \(q\) sein, so würde man aus \((a+d)^2\equiv 4(ad-bc)\) folgern, dass beide Zahlen \(b\) und \(c\) im quadratischen Charakter mod. \(q\) übereinstimmen. Aus der Einteilung \NFolio{II}{645}der quadratischen Formen in Geschlechter\Fn{\Name{Dirichlet-Dedekind}, p. 313 ff. der dritten Aufl.} ist bekannt, dass für die einzelne Formclasse die ersten Coefficienten \(P\), sofern sie nicht durch \(q\) teilbar sind, im quadratischen Charakter mod. \(q\) übereinstimmen. Je nachdem aber \(\left(\frac{P}{q}\right) = +1\) oder \(-1\) ist, erteilen wir der Classe den Charakter \(+1\) oder \(-1\). \emph{Wir nennen alsdann \(\mathsf{H}_e(\Delta)\) die Anzahl der Formclassen der Determinante \(-\Delta\) vom Charakter \(e\), so dass}
\[\mathsf{H}_{+1}(\Delta) + \mathsf{H}_{-1}(\Delta),\]
vermehrt um die Anzahl der Formclassen der Determinante \(-\Delta\) mit dem Teiler \(q\), die gesamte Anzahl \(\mathsf{H}(\Delta)\) liefern wird. Liegt nun aber in \((P, Q, R)\) eine Form von vorschriftsmässigem Charakter vor, so wird (5), wie man leicht abzählt, gerade \(q\) unterschiedene Lösungen \((\alpha, \gamma)\) liefern. Für \(e\) ist übrigens in (5) und (4) stets sowohl \(+1\) wie \(-1\) zu nehmen, so dass \(\varkappa\) aus zwei unterschiedenen, durch \(\pm 2\sqrt{n}\) angedeuteten Zahlclassen mod. \(q\) zu wählen ist. Indem wir also zusammenfassen, \emph{wird die Anzahl \(\nu'(n)\) der im Innern des Polygons gelegenen Nullpunkte im Falle II bez. durch:}
\[\left\{\begin{aligned} \nu'(n) &= q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}_{+1}(4n-\varkappa^2), \\ \nu'(n) &= q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}_{-1}(4n-\varkappa^2) \end{aligned}\right. \tag{6}\]
\emph{gegeben sein, je nachdem \(b\) bez. \(c\) Rest oder Nichtrest von \(q\) ist.}

Es bleibt für II der Fall zu besprechen, dass \(q\) eine \emph{Primzahl der Gestalt \(q = 4h+3\)} ist. Hier lässt sich \(e\) stets und nur in \emph{einer} Weise so auswählen, dass
\[\left(\frac{ebP}{q}\right) = +1,\quad\text{ bez. }\left(\frac{ecP}{q}\right) = +1\]
wird; sollten \(b\) und \(c\) übrigens zugleich prim gegen \(q\) sein, so würden sie wieder im quadratischen Charakter übereinstimmen. Nach richtiger Bestimmung von \(e\) giebt (5) genau \(q\) incongruente Lösungen. Da gegenwärtig in (4) entweder nur das obere oder nur das untere Zeichen gilt, so würde ein Gleiches auch als Summationsbedingung für:
\[\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}(4n-\varkappa^2)\]
auszusprechen sein. Inzwischen hat \(\mathsf{H}(4n-\varkappa^2)\) für zwei nur im Zeichen unterschiedene \(\varkappa\) gleichen Wert; wir werden also zweckmässiger Weise an der bisherigen Verabredung festhalten, dass \(\varkappa\equiv 2\sqrt{n}\) und \NFolio{II}{646}\(\varkappa\equiv -2\sqrt{n}\) zugleich berücksichtigt werden sollen, und müssen dann den Factor \(\frac{1}{2}\) vor das Summenzeichen setzen. Indem wir so die Anzahl
\[\frac{1}{2}q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}(4n-\varkappa^2)\]
erhalten, müssen wir noch bemerken, dass hier zunächst auch die Formclassen vom Teiler \(q\) mitgezählt sind, da \(\Delta\equiv 0\Mod{q}\) ist. Die Classenanzahl der Formen von der Determinante \(-\Delta\) und vom Teiler \(q\) ist aber offenbar durch \(\mathsf{H}\left(\frac{\Delta}{q^2}\right)\) angegeben, sofern wir nur festsetzen, \emph{dass hier und in der Folge \(\mathsf{H}(m)\) stets \(= 0\) sein soll, sobald das Argument von \(\mathsf{H}\) keine ganze Zahl ist.} Von der zuletzt angegebenen Summe wird daraufhin den\Sic{k325} Betrag:
\[\frac{1}{2}q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right)\]
in Abzug zu bringen sein. \emph{Die Anzahl \(\nu'(n)\) der im Innern des Polygons gelegenen Nullstellen ist bei \(q = 4h+3\) im Falle II hiernach gegeben durch:}
\[\nu'(n) = \frac{1}{2}q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\left[\mathsf{H}(4n-\varkappa^2) - \mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right)\right]. \tag{7}\]

\emph{Discussion des Falles} III. In dem noch bleibenden Falle III des Schemas \(a\equiv d\equiv\sqrt{n}\), \(b\equiv c\equiv 0\) kommen die Congruenzen (7) und (8) \Go{de-2-6-5-s2}{§ 2} zur Verwendung. Hier also wird \(\varkappa = a_1 + d_1\equiv\pm 2\sqrt{n}\), und es ist dann \(e\) mit \(+1\) oder \(-1\) zu identificieren, je nachdem in \(\varkappa\equiv\pm 2\sqrt{n}\) das obere oder untere Zeichen gewählt ist. Da hiernach in (8) \Go{de-2-6-5-s2}{§ 2} rechter Hand \(\pm e = 1\) wird, so sind diese Congruenzen zufolge \(a\equiv d\equiv\sqrt{n}\), \(b\equiv c\equiv 0\) für alle \(\frac{1}{2}q(q^2-1)\) incongruenten Substitutionen \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) erfüllt. Da wir nun hier gerade mit den Formen des Teilers \(q\) zu thun haben, \emph{so wird im Falle} III \emph{die Anzahl \(\nu'(n)\) der im Innern des Polygons gelegenen Nullpunkte von \(h(\omega)\) gegeben sein durch:}
\[\nu'(n) = \frac{q(q^2-1)}{2}\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right). \tag{8}\]

Hiermit ist die Anzahl der in das Polygoninnere entfallenden Nullpunkte von \(h_i(\omega)\) in allen Fällen gegeben.

\NFolio{II}{647}\SecHead{\SecMark{2-6-5-s4}{§ 4. Beweis des Hülfssatzes über die Anzahl incongruenter Lösungen einer Congruenz zweiten Grades}}{§ 4.}{Beweis des Hülfssatzes über die Anzahl incongruenter Lösungen einer Congruenz zweiten Grades.}
Es bleibt noch übrig, die in (2) \Go{de-2-6-5-s3}{§ 3} gemachte Angabe über die Gesamtzahl incongruenter Auflösungen der Congruenz (1) daselbst zu beweisen. Wir betrachten zu dem Ende allgemein die Anzahl incongruenter Lösungen \((x, z)\) der Congruenz:
\[Ax^2 + Bxz + Cz^2\equiv m, \Mod{q}, \tag{1}\]
wobei wir nur das Eine voraussetzen wollen, dass die Determinante \(D = B^2 - 4AC\) der in (1) linker Hand stehenden Form prim gegen \(q\) sei\Fn{Diese Bedingung ist für die in der Congruenz (1) \Go{de-2-6-5-s3}{§ 3} vorliegende Determinante \(D = -\Delta\) thatsächlich erfüllt.}.

Man mache nun erstlich die Annahme, dass wenigstens eine der Zahlen \(A\), \(C\) prim gegen \(q\) ist; man darf dann voraussetzen, \(A\) sei diese gegen \(q\) prime Zahl, und substituiere daraufhin:
\[2Ax + Bz\equiv y,\quad 4Am\equiv M, \Mod{q}.\]
Die Congruenz (1) geht alsdann offenbar über in die transformierte Gestalt:
\[y^2 - Dz^2\equiv M\Mod{q}, \tag{2}\]
und es entsprechen einander die Lösungen von (1) und (2) eindeutig.

Die Anzahlen der Lösungen für zwei verschiedene Zahlen \(M\), die jedoch im quadratischen Charakter mod. \(q\) übereinstimmen, sind nun offenbar mit einander identisch. Nennt man demnach \(\sigma_0\) die Zahl der Lösungen von (2) für \(M\equiv 0\), \(\sigma_{+1}\) diejenige für einen Rest \(M\) und \(\sigma_{-1}\) die für einen Nichtrest, so hat man die Gleichung:
\[\sigma_0 + \frac{q-1}{2}\cdot(\sigma_{+1} + \sigma_{-1}) = q^2. \tag{3}\]

Die Zahl \(\sigma_0\) als Anzahl incongruenter Lösungen von \(y^2\equiv Dz^2\) ist nun leicht zu bestimmen. Ist \(D\) Nichtrest, so giebt's nur die eine Lösung \(y\equiv z\equiv 0\); ist \(D\) Rest, so kommen noch weitere \(2q-2\) Lösungen hinzu. Man hat demnach:
\[\sigma_0 = 1 + (q-1)\left[1 + \left(\frac{D}{q}\right)\right],\]
und also folgt aus Gleichung (3):
\[\sigma_{+1} + \sigma_{-1} = 2\left[q - \left(\frac{D}{q}\right)\right]. \tag{4}\]

Um weiter \(\sigma_{+1}\) zu bestimmen, wählen wir \(M = 1\) und haben die Congruenz zu discutieren:
\NFolio{II}{648}\[y^2 - 1\equiv Dz^2\Mod{q}. \tag{5}\]
Hier kommen erstlich die beiden Lösungen \((1, 0)\), \((-1, 0)\) in Betracht, sodann für \(\left(\frac{-D}{q}\right) = 1\) noch die beiden Lösungen \((0, \pm\sqrt{-D^{-1}})\). Nennt man demnach \(\tau_{+1}\) die Anzahl derjenigen Lösungen von (5), bei denen weder \(y\) noch \(z\) durch \(q\) teilbar ist, so wird:
\[\sigma_{+1} = 3 + \left(\frac{-D}{q}\right) + \tau_1. \tag{6}\]
Zur Bestimmung von \(\tau_1\) aber stellen wir den Satz auf: \emph{Unter den \(\frac{q-3}{2}\) von \(1\) verschiedenen Resten \(y^2\) giebt es}
\[\frac{1}{4}\left[q - 4 - \left(\frac{-1}{q}\right)\right], \tag{7}\]
\emph{denen wieder ein Rest voraufgeht, so dass den übrigen}
\[\frac{q-3}{2} - \frac{1}{4}\left[q - 4 - \left(\frac{-1}{q}\right)\right] = \frac{1}{4}\left[q - 2 + \left(\frac{-1}{q}\right)\right] \tag{8}\]
\emph{ein Nichtrest vorangeht.} Man bemerke nämlich, dass die Reste jener ersteren Art gerade die in der Gestalt:
\[y^2\equiv\left(\frac{\zeta+\zeta^{-1}}{2}\right)^2, \Mod{q} \tag{9}\]
darstellbaren Zahlen sind, wie man leicht zeigt. Hier wird das gleiche \(y^2\) nun immer durch die vier Zahlen:
\[\zeta, -\zeta, \zeta^{-1}, -\zeta^{-1} \tag{10}\]
geliefert, und auszuschliessen sind \(\zeta\equiv 0\), \(\equiv\pm 1\), sowie eventuell \(\zeta\equiv\pm\sqrt{-1}\), d. i. im ganzen \(4 + \left(\frac{-1}{q}\right)\) Werte; für die übrigen \(\zeta\) ist alsdann ein Identischwerden zweier Zahlen (10) ausgeschlossen, womit sich die soeben angegebenen Anzahlen (7) und (8) ergeben. Die Anwendung auf Formel (5) liefert den Zahlwert von \(\tau_1\) und damit
\[\begin{aligned} &\text{für }\left(\frac{D}{q}\right) = +1,\quad \sigma_{+1} = 3 + \left(\frac{-D}{q}\right) + q - 4 - \left(\frac{-1}{q}\right), \\ &\text{für }\left(\frac{D}{q}\right) = -1,\quad \sigma_{+1} = 3 + \left(\frac{-D}{q}\right) + q - 2 + \left(\frac{-1}{q}\right). \end{aligned}\]
Nimmt man hier endlich noch auf die Identität:
\[\left(\frac{-D}{q}\right) - \left(\frac{-1}{q}\right)\left(\frac{D}{q}\right) = 0\]
sowie auf die Formel (4) Rücksicht, \emph{so ergiebt sich als Anzahl incongruenter Lösungen von \((1)\) für ein gegen \(q\) primes \(m\):}
\[\sigma_{+1} = \sigma_{-1} = q - \left(\frac{D}{q}\right). \tag{11}\]

\NFolio{II}{649}Nachträglich bestätigt man noch leicht direct, dass dieses Resultat uneingeschränkt auch im zunächst ausgeschlossenen Falle \(A\equiv C\equiv 0\) bestehen bleibt.

Bei der Anwendung auf die Congruenz (1) \Go{de-2-6-5-s3}{§ 3} hat man jetzt nur noch zu beachten, dass \(D = -\Delta\) zu setzen ist, dass daselbst \(c_1\) prim gegen \(q\) ist, und dass endlich je zwei Lösungen \((\alpha, \gamma)\) und \((-\alpha, -\gamma)\) nicht als verschieden gelten sollen. Die in (2) \Go{de-2-6-5-s3}{§ 3} angegebene Anzahl incongruenter Lösungen ergiebt sich daraufhin in der That aus der eben bewiesenen allgemeinen Regel (11).

\SecHead{\SecMark{2-6-5-s5}{§ 5. Abzählung der in den Polygonspitzen gelegenen Nullpunkte von h(ω)}}{§ 5.}{Abzählung der in den Polygonspitzen gelegenen Nullpunkte von \(h(\omega)\).}
Nach Erledigung der inneren Punkte des Polygons bleibt uns nun die zweite Aufgabe zu lösen, die Anzahl der Nullpunkte unseres Primformproductes \(h(\omega)\) in den Polygonspitzen zu bestimmen; diese Anzahl mögen wir etwa durch \(\nu''(n)\) bezeichnen. Wir unterziehen etwa die Spitze \(\omega_0 = \frac{\alpha}{\gamma}\) der Untersuchung und gehen dabei wieder genau denselben Weg, wie seinerzeit bei \(q = 5\) (cf. \Go{de-f-II-224}{p. 224}).

Das Wichtigste ist wie damals so auch hier, dass wir das Repräsentantensystem \(R_0, R_1, \ldots\) des Schemas \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) in einer für die Untersuchung am Punkte \(\frac{\alpha}{\gamma}\) besonders geeigneten Gestalt aussuchen können. Zu diesem Ende wählen wir erstlich eine Modulsubstitution:
\[\omega' = v(\omega) = \frac{+\delta\omega-\beta}{-\gamma\omega+\alpha}, \tag{1}\]
deren \(\alpha\) und \(\gamma\) eben mit dem Zähler resp. Nenner des vorgelegten rationalen Wertes \(\omega_0\) identisch sind. Es wird dann jedenfalls:
\[\frac{A_kv(\omega)+B_k}{D_k},\quad\text{ mit }A_kD_k = n,\quad 0\leqq B_k < D_k \tag{2}\]
ein Repräsentantensystem erster Stufe für erweiterte Transformation sein. Man hat demnächst nur noch für den einzelnen Ausdruck (2) eine Modulsubstitution \(V_k\) in solcher Weise herauszugreifen, dass
\[R_k(\omega) = \frac{a_k\omega+b_k}{c_k\omega+d_k} = V_k\left(\frac{A_kv(\omega)+B_k}{D_k}\right)\equiv\frac{a\omega+b}{c\omega+d}, \Mod{q} \tag{3}\]
zutrifft; erst dann haben wir ein Repräsentantensystem \(n^{\text{ter}}\) Ordnung \(q^{\text{ter}}\) Stufe vom richtigen Schema. Natürlich ist damit die Substitution \(V_k\) nur erst mod. \(q\) bestimmt. Übrigens wird es hier nun ausdrücklich zu beachten sein, dass in dem Producte:
\NFolio{II}{650}\[h(\omega) = \sideset{}{'}\prod_{k} P(\omega, R_k(\omega)) \tag{4}\]
für rein quadratisches \(n\) beim Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) der eine auf die erste Ordnung bezügliche Repräsentant ausgelassen werden sollte.

Mag jetzt der \((k+1)^{\text{te}}\) Repräsentant \(R_k(\omega)\) für \(\omega_0 = \frac{\alpha}{\gamma}\) mit \(\frac{\alpha}{\gamma}\) selbst relativ äquivalent sein, so können wir die in (3) aufgenommene Modulsubstitution \(V_k\) gleich so gewählt denken, dass \(\frac{\alpha}{\gamma} = R_k\left(\frac{\alpha}{\gamma}\right)\) ist. Der betreffende Primfactor (4) --- nennen wir ihn \(P_k\) --- wird dann auf dem Polygon gerade in derselben Art verschwinden wie:
\[e^{\frac{2\pi i}{q}v(\omega)} - e^{\frac{2\pi i}{q}vV_k\left(\frac{Av(\omega)+B}{D}\right)}, \tag{5}\]
was aus (9) \Go{de-f-II-638}{p. 638} unmittelbar folgt. Man kann offenbar sagen, \(P_k\) werde gerade so zu Null wie:
\[e^{\frac{2\pi i}{q}\omega'} - e^{\frac{2\pi i}{q}vV_k\left(\frac{A\omega'+B}{D}\right)} \tag{6}\]
bei \(\omega' = i\infty\) auf dem Polygon. Da nun \(vV_k\left(\frac{A\omega'+B}{D}\right)\) zufolge der Voraussetzung für \(\omega' = i\infty\) selbst \(= i\infty\) wird, so ist die Modulsubstitution \(vV_k\) notwendig eine Potenz von \(S\):
\[vV_k = S^\nu. \tag{7}\]
Der Ausdruck (6) geht daraufhin über in:
\[e^{\frac{2\pi i}{q}\omega'} - e^{\frac{2\pi i}{q}\left(\frac{A\omega}{D}+\frac{B}{D}+\nu\right)}\text{\Sic{k326}} \tag{8}\]
und liefert hiernach die Regel: \emph{\(P_k\) wird bei \(\omega = \frac{\alpha}{\gamma}\) im Polygon in der Ordnung \(1\) oder \(\frac{A}{D}\) verschwinden, je nachdem \(A\geqq D\) oder \(A < D\) ist.}

Ein Bedenken an der Allgemeingültigkeit dieses Satzes könnte höchstens für \(A = D = \sqrt{n}\), also bei rein quadratischem \(n\) entstehen, insofern hier durch Identischwerden der beiden Glieder (8) ein Verschwinden höherer als erster Ordnung involviert sein könnte. Inzwischen werden die beiden Glieder (8) stets und nur dann einander gleich, wenn neben \(A = D = \sqrt{n}\) noch die beiden Bedingungen \(B = 0\) und \(\nu\equiv 0\Mod{q}\) erfüllt sind. In diesem Falle aber ist offenbar:
\[V_k\equiv v^{-1},\quad v^{-1}\left(\frac{\sqrt{n}v(\omega)}{\sqrt{n}}\right) = R_k(\omega) = \frac{\sqrt{n}\omega}{\sqrt{n}},\]
so dass es sich gerade um den vorhin bereits ausgeschlossenen Repräsentanten \NFolio{II}{651}erster Ordnung handeln würde. Unser Bedenken ist also gegenstandslos.~---

Wir schliessen nun folgendermassen weiter: Damit \(P_k\) im Punkte \(\omega = \frac{\alpha}{\gamma}\) verschwindet, war erforderlich, dass
\[\frac{\alpha}{\gamma}\text{ und }R_k\left(\frac{\alpha}{\gamma}\right) = \frac{a_k\alpha+b_k\gamma}{c_k\alpha+d_k\gamma} \tag{9}\]
relativ äquivalente Spitzen sind. Rechnet man aber (unter ausführlicher Schreibweise der Modulsubstitutionen \(V_k\) und \(v\)) die Gleichung (3) d. i.
\[\begin{pmatrix} a_k, & b_k \\ c_k, & d_k \end{pmatrix} = \begin{pmatrix} \alpha_k, & \beta_k \\ \gamma_k, & \delta_k \end{pmatrix}\begin{pmatrix} A, & B \\ 0, & D \end{pmatrix}\begin{pmatrix} +\delta, & -\beta \\ -\gamma, & +\alpha \end{pmatrix}\]
aus, so ergiebt sich:
\[a_k\alpha + b_k\gamma = \alpha_kA,\quad c_k\alpha + d_k\gamma = \gamma_kA,\]
woraus zu schliessen ist, dass die auf den linken Seiten dieser beiden Gleichungen stehenden Zahlen den grössten gemeinsamen Teiler \(A\) haben. Die Forderung der relativen Äquivalenz der Spitzen (9) kleidet sich also in die Gestalt:
\[a_k\alpha + b_k\gamma\equiv eA\alpha,\quad c_k\alpha + d_k\gamma\equiv eA\gamma, \Mod{q}, \tag{10}\]
wo \(e\) entweder \(= +1\) oder gleich \(-1\) ist. Hier darf man \(a_k, b_k, \ldots\) zufolge der Congruenz (3) offenbar direct durch die Zahlen \(a, b, \ldots\) des vorgelegten Schemas ersetzen, so dass die Bedingungen (10) die neue Form annehmen:
\[\left.\begin{aligned} (a-eA)\alpha + b\gamma &\equiv 0 \\ c\alpha + (d-eA)\gamma &\equiv 0 \end{aligned}\right\}\Mod{q}. \tag{11}\]

Es bleibt hierbei die Zahl \(B\) ganz ausser Betracht; mit einem verschwindenden Factor \(P_k\) finden wir deren also immer gleich \(D\), indem ja \(B\) bei stehenden \(A\), \(D\) ein volles Restsystem mod. \(D\) zu durchlaufen hat. Mit Rücksicht auf den obigen Satz über die Multiplicität der Nullpunkte in den Spitzen folgt sonach: \emph{Bei gegebenem Schema wird jeder möglichen Lösung von \((11)\) in ganzen Zahlen \(A\), \(\alpha\), \(\gamma\), von denen die erste ein Teiler von \(n\) ist, während die letzteren auf das Intervall \(0,\penalty300  1,\penalty300  \ldots,\penalty300  q-1\) einzuschränken sind und nicht zugleich durch \(q\) teilbar sein sollen, in der Spitze \(\frac{\alpha}{\gamma}\) ein \(D\)-facher oder \(A\)-facher Nullpunkt entsprechen, je nachdem \(A\geqq D\) oder \(A < D\) ist.}

Bevor wir zur Discussion der Congruenzen (11) schreiten, definieren wir ein weiterhin zur Verwendung kommendes zahlentheoretisches Symbol. Gerade wie bei \(q = 5\) (cf. \Go{de-f-II-225}{p. 225}) schreiben wir:
\NFolio{II}{652}\[\mathsf{X}_\nu(n) = \sum_{A<D, A\equiv\pm\nu} A + \varepsilon_n^{(\nu)}\cdot\frac{1}{2}\sqrt{n}, \tag{12}\]
wobei sich die Summe, wie in der Formel selbst angedeutet, auf alle Teiler \(A\) von \(n\) bezieht, die kleiner als \(\sqrt{n}\) sind und der Congruenz \(A\equiv\pm\nu\Mod{q}\) genügen; \(\varepsilon_n^{(\nu)}\) soll \(= 1\) sein für rein quadratisches \(n\), falls zugleich \(\nu\equiv\pm\sqrt{n}\) ist; sonst soll stets \(\varepsilon_n^{(\nu)} = 0\) gesetzt werden\Fn{In den Arbeiten der Herren \Name{Gierster} und \Name{Hurwitz} ist das in (12) eingeführte Symbol stets \(U\) genannt. Da aber voraufgehend mit \(U\) in der Regel Modulsubstitutionen gemeint sind, so schien im vorliegenden Texte die Bezeichnung (12) rätlicher, welche sich auch gleichmässig an die verwandten Teilersummen \(\Phi(n)\), \(\Psi(n)\) anschliesst.}.

Wir wenden uns jetzt zur Discussion der Congruenzen (11). Für das Zusammenbestehen dieser beiden Congruenzen ist hinreichend und notwendig:
\[(a-eA)(d-eA) - bc\equiv n - eA(a+d) + A^2\equiv 0, \Mod{q}. \tag{13}\]
Indem wir hier einerseits durch \(A\) heben, kommt:
\[A + D\equiv e(a+d), \Mod{q}; \tag{14}\]
andererseits finden wir durch Auflösung von (13) für \(A\) und \(D\):
\[2eA\equiv a+d\pm\sqrt{-\Delta},\quad 2eD\equiv a+d\mp\sqrt{-\Delta}, \Mod{q}, \tag{15}\]
wo entweder nur die oberen oder nur die unteren Zeichen gelten; \(\Delta\) ist dabei in der gewohnten Bedeutung \(\Delta\equiv 4n - (a+d)^2\) gebraucht. Durch Einsetzung des Wertes (15) von \(A\) in (11) gewinnen endlich die für \(\alpha\) und \(\gamma\) zu discutierenden Congruenzen die Gestalt:
\[\left.\begin{aligned} (a-d\mp\sqrt{-\Delta})\alpha + 2b\gamma &\equiv 0 \\ 2c\alpha + (d-a\mp\sqrt{-\Delta})\gamma &\equiv 0 \end{aligned}\right\}\Mod{q}. \tag{16}\]
Die oberen und unteren Zeichen in (15) und (16) entsprechen einander dabei überall.

Man unterscheide nun wieder die drei Fälle des \Go{de-2-6-5-s2}{§ 2} (\Go{de-f-II-643}{p. 643}) und setze demnach erstlich voraus:

I. \emph{\(\Delta\) relativ prim gegen \(q\).}

Notwendige Bedingung dafür, dass in diesem Falle überhaupt Lösungen \(A\), \(\alpha\), \(\gamma\) eintreten, ist, dass \(-\Delta\) quadratischer Rest von \(q\) ist. Trifft dies zu, so wird (16) für jede der beiden Zeichencombinationen genau \(\frac{1}{2}(q-1)\) incongruente Lösungen \((\alpha, \gamma)\) haben, da wir die Lösungen \((\alpha, \gamma)\) und \((-\alpha, -\gamma)\) als nicht verschieden anzusehen haben, und da für keine der beiden Vorzeichencombinationen die vier \NFolio{II}{653}Coefficienten der für \(\alpha\), \(\gamma\) vorgeschriebenen Congruenzen (16) zugleich verschwinden. Für die erste Zeichencombination ist
\[eA\equiv\frac{a+d+\sqrt{-\Delta}}{2},\quad eD\equiv\frac{a+d-\sqrt{-\Delta}}{2}, \Mod{q}, \tag{17}\]
für die zweite dagegen gilt
\[eA\equiv\frac{a+d-\sqrt{-\Delta}}{2},\quad eD\equiv\frac{a+d+\sqrt{-\Delta}}{2}, \Mod{q}. \tag{18}\]
Wenden wir nun die vorhin aus (11) abgeleitete Regel über die Multiplicität der Nullpunkte von \(h(\omega)\) an, so ergiebt sich für jede der gefundenen \(\frac{1}{2}(q-1)\) Spitzen \(\frac{\alpha}{\gamma}\) ein Nullpunkt der Ordnung:
\[\sum_{A\leqq\sqrt{n}}A + \sum_{A>\sqrt{n}}D = \sum_{A\leqq\sqrt{n}}A + \sum_{D<\sqrt{n}}D, \tag{19}\]
wo \(A\) und \(D\) einmal die Congruenzen (17) sodann aber (18) befriedigen müssen. Der Wert dieses Betrages (19) drückt sich mit Hülfe des Zeichens (12) offenbar gerade in der Gestalt aus:
\[2\mathsf{X}_{\frac{a+d+\sqrt{-\Delta}}{2}}(n)\text{ bez. }2\mathsf{X}_{\frac{a+d-\sqrt{-\Delta}}{2}}(n),\]
je nachdem (17) oder (18) vorliegt. Da wir nun im ganzen \(\frac{1}{2}(q-1)\) Spitzen zu berücksichtigen haben, so entspringt für den Fall I als Resultat: \emph{Ist \(\Delta\)\Sic{k327} Nichtrest von \(q\), so besitzt \(h(\omega)\) in den Polygonspitzen gar keine Nullpunkte. Ist hingegen \(\Delta\)\Sic{k328} Rest, so verschwindet \(h(\omega)\) in den Polygonspitzen in der Gesamtordnung:}
\[\nu'' = (q-1)\mathsf{X}_{\frac{a+d+\sqrt{-\Delta}}{2}}(n) + (q-1)\mathsf{X}_{\frac{a+d-\sqrt{-\Delta}}{2}}(n). \tag{20}\]

II. \emph{\(\Delta\equiv 0\Mod{q}\), aber wenigstens eine der Zahlen \(b\), \(c\) prim gegen \(q\).}

Die Congruenzen (16) werden jetzt insgesamt durch \(\frac{1}{2}(q-1)\) verschiedene Zahlenpaare \(\alpha\), \(\gamma\) befriedigt, und es sind, da \(a+d\equiv 2\sqrt{n}\) wird, die der Bedingung \(A\equiv\pm\sqrt{n}\) genügenden Teiler \(A\) von \(n\) heranzuziehen. Indem wir wieder die Summen (19) zu bilden haben, \emph{wird im Falle} II, \emph{der jedenfalls nur für quadratische Reste \(n\) von \(q\) eintritt, die Gesamtzahl der Nullpunkte von \(h(\omega)\) in den Spitzen:}
\[\nu'' = (q-1)\mathsf{X}_{\sqrt{n}}(n). \tag{21}\]

III. \(\Delta\equiv 0\), \(b\equiv c\equiv 0, \Mod{q}\).

Da bei den Congruenzen (III) zugleich \(a\equiv d\equiv\sqrt{n}\) zutrifft, so werden jetzt die Congruenzen (16) von den gesamten \(\frac{1}{2}(q^2-1)\) incongruenten Zahlenpaaren \(\alpha\), \(\gamma\) erfüllt. Zu bemerken ist nur noch, dass im Falle des hier vorliegenden Schemas bei rein quadratischen \(n\) \NFolio{II}{654}der eine der \(\Phi(n)\) Factoren von \(h(\omega)\) auszulassen ist. Indem man hierauf Rücksicht nimmt und \(\varepsilon_n\) in der früheren Bedeutung (\Go{de-f-II-632}{p. 632}) gebraucht, \emph{ergiebt sich als Gesamtzahl der in den Spitzen gelegenen Nullpunkte von \(h(\omega)\) im Falle} III:
\[\nu'' = (q^2-1)\left[\mathsf{X}_{\sqrt{n}}(n) - \frac{1}{2}\varepsilon_n\right].\FnM \tag{22}\]\FnT{Dass sich die Formel (24) p. 228, welche für \(q = 5\) gilt, nicht direct unter Formel (22) des Textes subsumiert, hat seinen Grund in dem Umstande, dass seinerzeit bei \(q = 5\) vermöge der damals gewählten Entwicklung immer zwei bez. vier Spitzen in besonderer Untersuchung vorweggenommen waren.}

\SecHead{\SecMark{2-6-5-s6}{§ 6. Zusammenstellung der Resultate über die Anzahl ν(n). Der Specialfall n = 1}}{§ 6.}{Zusammenstellung der Resultate über die Anzahl \(\nu(n)\). Der Specialfall \(n = 1\).}
Durch Zusammenfügung der in \Go{de-2-6-5-s2}{§ 2} und 3 bestimmten Anzahlen \(\nu'(n)\) mit den eben gefundenen Zahlen \(\nu''(n)\) hat man die Gesamtzahl \(\nu(n)\) einfacher Nullpunkte von \(h(\omega)\) auf dem Polygon herzustellen.

Es erscheint hierbei für die auf das Schema \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) bezogenen Formeln zweckmässig, an Stelle der für die Formeln des \Go{de-2-6-5-s2}{§ 2} und 3 bisher festgehaltenen Summationsbedingung \(-2\sqrt{n} < \varkappa < 2\sqrt{n}\) die nachfolgende zu setzen:
\[-2\sqrt{n}\leqq\varkappa\leqq +2\sqrt{n}. \tag{1}\]
Daraufhin ist natürlich zu definieren, was man unter den Symbolen \(\mathsf{H}\) mit dem Argumente 0 verstehen will; und in diesem Betracht wollen wir festsetzen, dass:
\[\mathsf{H}(0) = -\frac{1}{12},\quad \mathsf{H}_{+1}(0) = \mathsf{H}_{-1}(0) = 0 \tag{2}\]
sein soll.

Für die Formeln (3), (6) und 7\Sic{k329} in \Go{de-2-6-5-s3}{§ 3} hat die Neuerung (1) eine Änderung nicht im Gefolge; nur an Stelle der Formel (8) des genannten Paragraphen wird
\[\nu'(n) = \frac{q(q^2-1)}{2}\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right) + \varepsilon_n\cdot\frac{q(q^2-1)}{12}\]
treten. Fügen wir hier, um \(\nu(n)\) zu berechnen, gleich den bezüglichen Betrag (22) \Go{de-2-6-5-s5}{§ 5} hinzu, so kommt unter Rücksicht auf die für das Geschlecht der Hauptcongruenzgruppe \(q^{\text{ter}}\) Stufe geltende Formel:
\[p = \frac{(q+2)(q-3)(q-5)}{24}\]
als Zusatzglied für die rein quadratischen \(n\):
\NFolio{II}{655}\[\varepsilon_n\cdot\left(\frac{q(q^2-1)}{12} - \frac{q^2-1}{2}\right) = \varepsilon_n\cdot\frac{(q^2-1)(q-6)}{12} = \varepsilon_n\cdot(2p-2). \tag{3}\]

Wir stellen nun die Werte für die Coincidenzenanzahl \(\nu(n)\) der Modularcorrespondenz, wie sie sich jeweils durch Zusammenfügen der beiden Zahlen \(\nu'\) und \(\nu''\) ergeben, tabellarisch zusammen:

I. \emph{\(\Delta\) relativ prim gegen \(q\).}

1) \(\left(\frac{-\Delta}{q}\right) = +1\),
\[\nu(n) = \frac{q-1}{2}\sum_{\varkappa\equiv\pm(a+d)}\mathsf{H}(4n-\varkappa^2) + (q-1)\left[\mathsf{X}_{\frac{a+d+\sqrt{-\Delta}}{2}} + \mathsf{X}_{\frac{a+d-\sqrt{-\Delta}}{2}}\right],\]

2) \(\left(\frac{-\Delta}{q}\right) = -1\),
\[\nu(n) = \frac{q+1}{2}\sum_{\varkappa\equiv\pm(a+d)}\mathsf{H}(4n-\varkappa^2).\]

\ShortRule
II. \emph{\(\Delta\equiv 0\), \(b\) oder \(c\) relativ prim gegen \(q\).}

1) \(q = 4h+1\), \(\left(\frac{b}{q}\right)\) oder \(\left(\frac{c}{q}\right) = +1\),
\[\nu(n) = q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}_{+1}(4n-\varkappa^2) + (q-1)\mathsf{X}_{\sqrt{n}},\]

2) \(q = 4h+1\), \(\left(\frac{b}{q}\right)\) oder \(\left(\frac{c}{q}\right) = -1\),
\[\nu(n) = q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}_{-1}(4n-\varkappa^2) + (q-1)\mathsf{X}_{\sqrt{n}},\]

3) \(q = 4h+3\),
\[\nu(n) = \frac{1}{2}q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\left[\mathsf{H}(4n-\varkappa^2) - \mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right)\right] + (q-1)\mathsf{X}_{\sqrt{n}}.\]

\ShortRule
III. \emph{\(\Delta\equiv 0\), \(b\) und \(c\) durch \(q\) teilbar.}
\[\nu(n) = \frac{q(q^2-1)}{2}\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right) + (q^2-1)\mathsf{X}_{\sqrt{n}} + \varepsilon_n\cdot(2p-2).\]

Nebenbei bemerke man, dass die bisherigen Entwicklungen des vorliegenden Kapitels nirgends von der Voraussetzung Gebrauch machen, dass notwendig \(n > 1\) ist. Setzt man aber \(n = 1\), so wird:
\[h(\omega) = P\left(\omega, \frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right), \tag{4}\]
und es ist die hier als zweites Argument von \(P\) auftretende Modulsubstitution \NFolio{II}{656}irgendwie, nur nicht gerade \(\equiv 1\Mod{q}\) anzunehmen. \emph{Die Zahl \(\nu(1)\) wird dann angeben, wieviele Fixpunkte die dieser Modulsubstitution zugehörige Transformation der Fläche \(F_{\frac{q(q^2-1)}{2}}\) in sich besitzt.} Um aber \(\nu(1)\) vermöge der vorstehenden Betrachtungen zu bestimmen, merke man für die hierbei in Betracht kommenden Werte der zahlentheoretischen Functionen \(\mathsf{X}\), \(\mathsf{H}\) an:
\[\mathsf{X}_1 = \frac{1}{2},\quad \mathsf{H}(3) = \frac{1}{3},\quad \mathsf{H}(4) = \frac{1}{2}; \tag{5}\]
weitere Zahlen \(\mathsf{X}_\nu\) oder \(\mathsf{H}\) werden nicht benötigt. Wie man übrigens leicht nachweist, wird in vorstehender Tabelle für \(n = 1\) nur im Falle II der Wert \(\mathsf{X}_{\sqrt{n}} = \frac{1}{2}\) zur Geltung kommen, während die Glieder \(\mathsf{X}\) unter I verschwinden. Der Summationsbuchstabe \(\varkappa\) ist auf die Werte \(0, \pm 1, \pm 2\) eingeschränkt, und es ist \(-\Delta\equiv(\alpha+\delta)^2 - 4\).

Ist nun \(\Delta\equiv 0\), so ist \(\alpha+\delta\equiv\pm 2\), und es liegt eine Operation der Periode \(q\) vor. Für \(\nu\) erhalten wir darauf übereinstimmend bei allen drei in II unterschiedenen Bedingungen:
\[\nu = \frac{q-1}{2},\quad(\alpha+\delta\equiv\pm 2). \tag{6}\]

Ist hingegen \((\alpha+\delta)^2 - 4\) nicht durch \(q\) teilbar, so liefert I:
\[\nu(1) = \frac{1}{2}\left[q - \left(\frac{-\Delta}{q}\right)\right]\sum_{\varkappa\equiv\pm(\alpha+\delta)}\mathsf{H}(4-\varkappa^2). \tag{7}\]
Ein von Null verschiedenes \(\nu\) erhalten wir somit nur noch, falls entweder \(\alpha+\delta\equiv 0\), \(-\Delta\equiv -4\) oder \(\alpha+\delta\equiv\pm 1\), \(-\Delta\equiv -3\) ist; und zwar ergiebt sich:
\[\nu = \frac{1}{2}\left[q - \left(\frac{-\Delta}{q}\right)\right]2\mathsf{H}(4) = \frac{1}{2}\left[q - \left(\frac{-1}{q}\right)\right]\text{ für }\alpha+\delta\equiv 0, \tag{8}\]
\[\nu = \frac{1}{2}\left[q - \left(\frac{-\Delta}{q}\right)\right]2\mathsf{H}(3) = \frac{1}{3}\left[q - \left(\frac{-3}{q}\right)\right]\text{ für }\alpha+\delta\equiv\pm 1. \tag{9}\]
In (8) haben wir mit den Substitutionen der Periode zwei in (9) mit denjenigen der Periode drei zu thun.

Alle diese für \(\nu\) erhaltenen Werte sind in der That mit den aus I \Go{de-f-I-437}{p. 437} u. f. bekannten Anzahlen der Fixpunkte in voller Übereinstimmung.

\SecHead{\SecMark{2-6-5-s7}{§ 7. Die beiden Systeme der Classenzahlrelationen 7ter Stufe}}{§ 7.}{Die beiden Systeme der Classenzahlrelationen 7\textsuperscript{ter} Stufe.}
Durch Gleichsetzung der auf zweifachem Wege (functionentheoretisch und arithmetisch) ausgedrückten Zahlen \(\nu(n)\) entspringen nunmehr \NFolio{II}{657}diejenigen Zahlengleichungen, welche wir als \emph{Classenzahlrelationen \(q^{\text{ter}}\) Stufe} zu bezeichnen haben. Wir wollen bei ihrer Aufstellung wieder den inductiven Weg gehen und vorab den niedersten hier überhaupt in Betracht kommenden Fall, nämlich \(q = 7\), erledigen. Zu diesem Ende werden wir die Tabelle des vorigen Paragraphen mit den Resultaten aus \Go{de-2-6-4-s5}{§ 5} des vorigen Kapitels (\Go{de-f-II-610}{p. 610} u. f.) zu combinieren haben.

Die einfachste Gestalt zeigen die Classenzahlrelationen 7\textsuperscript{ter} Stufe im Falle der \emph{Nichtreste \(n\)} von 7, da wir nämlich dann nur mit gewöhnlichen Correspondenzen der speciellen Wertigkeit 0 zu thun haben; die functionentheoretische Abzählung der Coincidenzen liefert hier also stets \(\nu = 2\Phi(n)\). Für die arithmetische Abzählung kommt entweder Formel (I, 1) oder (I, 2) der Tabelle des vorigen Paragraphen zur Verwendung, je nach dem Werte von \((a+d)\). Man wird aber alle Werte \((a+d)\), welche mod. 7 zu unterscheiden sind, dadurch gewinnen können, dass man:
\[a+d\equiv\sqrt{-\pi n}\Mod{7} \tag{1}\]
setzt und für \(\pi\) nach einander die Werte 0, 1, 2, 4 einträgt. Es wird alsdann \(-\Delta\equiv -n(\pi+4)\), so dass für \(\pi\equiv 1, 2\) die Formel (I, 2), für \(\pi\equiv 0, 4\) aber die Formel (I, 1) zur Verwendung zu bringen ist.

Bevor wir die Classenzahlrelationen wirklich hinschreiben, leiten wir noch eine Gleichung ab, welche die jetzt in Betracht kommenden Zahlsymbole \(\mathsf{X}(n)\) betrifft. Wir haben deren hier drei, nämlich \(\mathsf{X}_1\), \(\mathsf{X}_2\), \(\mathsf{X}_4\), und es bestehen zufolge der Definition der \(\mathsf{X}\) die Gleichungen:
\[\begin{aligned} \mathsf{X}_1 + \mathsf{X}_2 + \mathsf{X}_4 &= \sum_{A<\sqrt{n}}A, \\ \Phi - (\mathsf{X}_1 + \mathsf{X}_2 + \mathsf{X}_4) &= \sum_{A<\sqrt{n}}D. \end{aligned}\]
Nehmen wir also das Symbol \(\Psi(n)\) in der früheren Bedeutung (\Go{de-f-II-184}{p. 184}):
\[\Psi(n) = \sum_{A<\sqrt{n}}(D-A) \tag{2}\]
wieder auf, so ergiebt sich als Identität:
\[\Phi - \Psi = 2(\mathsf{X}_1 + \mathsf{X}_2 + \mathsf{X}_4), \tag{3}\]
und diese werden wir gleich benutzen. --- Bei der Schreibweise der Summen in den nachfolgenden Relationen gestatten wir uns übrigens noch die unwesentliche Abkürzung:
\NFolio{II}{658}\[\sum_{n\equiv\pm\sqrt{-\pi n}} = \sum_{\sqrt{-\pi n}} = \sum_{\sqrt{\pi}\cdot\sqrt{-n}}.\text{\Sic{k330}} \tag{4}\]

\emph{Als System der Classenzahlrelationen siebenter Stufe für die quadratischen Nichtreste \(n\) von \(7\) ergiebt sich nun:}
\[\left\{\begin{aligned} 2\sum_{\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n), \\ 2\sum_{4\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n), \\ 3\sum_{0}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) - 12\mathsf{X}_{\sqrt{-n}}(n), \\ 3\sum_{2\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) - 6\mathsf{X}_{2\sqrt{-n}}(n) - 6\mathsf{X}_{4\sqrt{-n}}(n). \end{aligned}\right. \tag{5}\]
Die letzte Relation lässt sich vermöge der Gleichung (3) noch in die neue Gestalt umsetzen:
\[3\sum_{2\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) = 3\Psi(n) - \Phi(n) + 6\mathsf{X}_{\sqrt{-n}}(n). \tag{6}\]

Diesen vier Relationen siebenter Stufe reihen sich weitere \emph{fünf} für die \emph{quadratischen Reste \(n\)} von 7 an. Man schreibe hier:
\[a+d\equiv\sqrt{\pi n}, \Mod{7} \tag{7}\]
und nehme wieder für \(\pi\) die Werte 0, 1, 2, 4. Die Formel (I, 1) der Tabelle kommt dann nur für \(\pi = 1\) zur Verwendung, die Formel (I, 2) aber für \(\pi = 0, 2\); für \(\pi = 4\) endlich hat man nach einander die beiden Formeln (II, 3) und (III) zu verwenden. Dieses letzteren Umstandes halber haben wir jetzt eine Relation mehr als bei den Nichtresten \(n\). Auf der anderen Seite haben wir für \(\pi = 0, 1, 2\) die Formel (11) \Go{de-f-II-611}{p. 611} der functionentheoretischen Abzählung zu verwenden, und zwar entsprechen den Werten \(\pi = 0, 1, 2\) die Werte \(k = 4, 2, 0\) der citierten Formel, wie man nach den damals gegebenen Regeln leicht feststellt. Für \(\pi = 4\) ist Formel (II, 3) gleichfalls mit (11) \Go{de-f-II-611}{p. 611} zu combinieren, wobei \(k = 3\) zu nehmen ist; dagegen kommt bei \(\pi = 4\) und Formel (III) der unter (10) \Go{de-f-II-610}{p. 610} gegebene Wert für \(\nu\) in Betracht.

Nach Abschluss der hiermit skizzierten Zwischenrechnung gewinnt man als \emph{System der Classenzahlrelationen siebenter Stufe für den Fall der quadratischen Reste \(n\) von} 7 die nachfolgenden fünf Gleichungen:
\NFolio{II}{659}\[\left\{\begin{aligned} 2\sum_{0}\mathsf{H}(4n-\varkappa^2) &= \Phi(n) + \psi(n), \\ 2\sum_{4\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n) - \psi(n), \\ 3\sum_{\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= 3\Psi(n) - \Phi(n) + 6\mathsf{X}_{\sqrt{n}}(n), \\ 7\sum_{2\sqrt{n}}\left[\mathsf{H}(4n-\varkappa^2) - \mathsf{H}\left(\frac{4n-\varkappa^2}{49}\right)\right] &= 4\Phi(n) - 12\mathsf{X}_{\sqrt{n}}(n) + 2\psi(n), \\ 84\sum_{2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{49}\right) &= \Phi(n) - 24\mathsf{X}_{\sqrt{n}}(n) - 3\psi(n). \end{aligned}\right. \tag{8}\]
Bei der dritten unter diesen Gleichungen wurde übrigens von der Identität (3) Gebrauch gemacht. Das Glied \(\psi(n)\) ist hier überall die von den Integralen erster Gattung gelieferte Entwicklungsfunction siebenter Stufe.~---

Um die Relationen (5), (8) an einem Beispiele zu verificieren, stellen wir folgende Tabelle der Anfangswerte von \(\mathsf{H}(m)\) zusammen, die auch späterhin noch zur Verwendung kommen soll:
\[\left\{\begin{array}{c|ccccccccc} m & 3 & 4 & 7 & 8 & 11 & 12 & 15 & 16 & 19 \\ \hline \mathsf{H} & \frac{1}{3} & \frac{1}{2} & 1 & 1 & 1 & \frac{4}{3} & 2 & \frac{3}{2} & 1 \\ m & 20 & 23 & 24 & 27 & 28 & 31 & 32 & 35 & 36 \\ \hline \mathsf{H} & 2 & 3 & 2 & \frac{4}{3} & 2 & 3 & 3 & 2 & \frac{5}{2} \end{array}\right. \tag{9}\]
Nehmen wir nun beispielsweise \(n = 9\), so kommen die Relationen (8) in Betracht, und es ist:
\[\Phi(9) = 13,\quad \Psi(9) = 8,\quad \mathsf{X}_{\sqrt{9}}(9) = \frac{3}{2},\quad \psi(9) = -3.\]
Die erste Formel (8) giebt daraufhin \(4\mathsf{H}(36) = \Phi(9) + \psi(9) = 10\), was mit der Tabelle (9) übereinstimmt.~---

Die Gleichungen (5) und (8) konnten, wie schon in der Einleitung zum vorliegenden Kapitel gesagt wurde, in dem Sinne als die beiden „Systeme“ der Classenzahlrelationen siebenter Stufe bezeichnet werden, als sich \emph{jede} überhaupt bei Transformation 7\textsuperscript{ter} Stufe erreichbare Classenzahlrelation als lineare Combination der Relationen (5) bez. (8) darstellen lassen muss. Hier subsumiert sich zumal auch die Classenzahlrelation erster Stufe, und wir wollen sie z. B. im Falle eines Restes \(n\) aus den fünf Relationen (8) durch Combination herstellen. Bezeichnen wir die linken Seiten dieser Relationen kurz durch \(G_1, \ldots, G_5\), so wird die Combination:
\NFolio{II}{660}\[42G_1 + 84G_2 + 56G_3 + 24G_4 + 2G_5\]
zufolge leichter Rechnung \(168\sum\mathsf{H}(4n-\varkappa^2)\), d. i. das 168-fache der linken Seite der Classenzahlrelation erster Stufe (9) \Go{de-f-II-184}{p. 184} ergeben. Als Bestätigung unserer Behauptung erhalten wir aber aus der entsprechenden Combination der rechten Seiten (8):
\[\begin{aligned} 42(\Phi+\psi) + 84(\Phi-\psi) + 56(3\Psi-\Phi+6\mathsf{X}_{\sqrt{n}}) &+ 24(4\Phi-12\mathsf{X}_{\sqrt{n}}+2\psi) \\ &+ 2(\Phi-24\mathsf{X}_{\sqrt{n}}-3\psi) = 168(\Phi+\Psi), \end{aligned}\]
d. i. in der That die 168-fache rechte Seite der Classenzahlrelation erster Stufe\Fn{Die beiden Systeme der Classenzahlrelationen 7\textsuperscript{ter} Stufe wurden (in etwas anderer Bezeichnungsweise) bereits vollständig von Hrn. \Name{Gierster} angegeben (in den Mathem. Annalen Bd. 22 p. 198, 1883); es war dies der erste Fall, bei welchem Hr. Gierster die im Texte mit \(\psi(n)\) bezeichnete zahlentheoretische Function, wie wiederholt bemerkt wurde, erfahrungsweise in der richtigen Art definierte. Die im Texte befolgte Ableitung der Relationen 7\textsuperscript{ter} Stufe wurde von Hrn. \Name{Hurwitz} in Bd. 25 der Mathem. Annalen (1884) entwickelt.}.

\SecHead{\SecMark{2-6-5-s8}{§ 8. Allgemeiner Ansatz für die Classenzahlrelationen qter Stufe}}{§ 8.}{Allgemeiner Ansatz für die Classenzahlrelationen \(q^{\text{ter}}\) Stufe.}
Um bei der allgemeine\Sic{k331} Primzahlstufe \(q\) wenigstens den Ansatz für die zugehörigen Classenzahlrelationen zu gewinnen, müssen wir auf die \Go{de-f-II-620}{p. 620} gegebene Verabredung betreffs der Congruenz der Repräsentantensysteme \(q^{\text{ter}}\) Stufe zurückgreifen. Sind \(n\) und \(n'\) zwei Transformationsgrade, die im quadratischen Charakter mod. \(q\) übereinstimmen, so sollen die beiden für die Repräsentantensysteme zu Grunde zu legenden Schemata \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\), \(\begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix}\) im Sinne der damaligen Verabredung einander congruent sein. Es findet dann insbesondere die Congruenz statt:
\[\frac{(a'+d')^2}{n'}\equiv\frac{(a+d)^2}{n}, \Mod{q}, \tag{1}\]
und indem wir den gemeinsamen Wert der linken und rechten Seite dieser Congruenz etwa wieder \(\pi\) nennen, löst sich (1) auf in:
\[a+d\equiv\sqrt{n\pi},\quad a'+d'\equiv\sqrt{n'\pi}, \Mod{q}. \tag{2}\]

Man nehme nun zuvörderst wieder den einfacheren Fall der quadratischen \emph{Nichtreste \(n\).} Da werden wir die Zahl \(\pi\) der Reihe nach mit 0 und mit den \(\frac{1}{2}(q-1)\) Nichtresten von \(q\) identificieren müssen, so dass insgesamt \(\frac{1}{2}(q+1)\) Werte \(\pi\) in Betracht kommen. Der Wert \(\pi\equiv 4\) ist nicht darunter, und eben dieserhalb wird \(-\Delta\equiv n(\pi-4)\) \NFolio{II}{661}gegen \(q\) relativ prim sein, so dass nur der Fall I der Tabelle \Go{de-2-6-5-s6}{§ 6} zur Geltung kommt. Mögen jetzt des näheren durch \(\pi_1\) allgemein diejenigen Zahlen \(\pi\) bezeichnet werden, für welche \(\pi-4\) quadratischer Rest von \(q\) wird, und durch \(\pi_2\) diejenigen mit einem Nichtrest \((\pi-4)\). Für den arithmetischen Ausdruck von \(\nu(n)\) kommt alsdann bei einer Zahl \(\pi_1\) die Formel (I, 2) der Tabelle des \Go{de-2-6-5-s6}{§ 6} zur Verwendung, bei einer Zahl \(\pi_2\) aber Formel (I, 1).

Durch Angabe der Zahl \(\pi\) ist das Schema des Repräsentantensystems nur erst beschränkt, aber noch nicht eindeutig bestimmt. Um also die functionentheoretische Abzählung von \Go{de-f-II-633}{p. 633} in Anwendung zu bringen, müssen wir unter den verschiedenen, zu diesem \(\pi\) gehörenden Schemen ein einzelnes auswählen; und indem wir ja für alle Nichtreste \(n\) die Repräsentantensysteme mit diesem Schema congruent wählen, liefert Formel (9) \Go{de-f-II-633}{p. 633} ein Resultat der functionentheoretischen Bestimmung von \(\nu(n)\), das wir in die Gestalt setzen:
\[\nu(n) = 2\Phi(n) + t_{\pi,1}\chi_1(n) + \cdots + t_{\pi,\mu}\chi_\mu(n).\]
Das Wichtige ist nun, dass jede andere Auswahl unter den zu \(\pi\) gehörenden Schemen wiederum zu eben diesem System ganzer Zahlen \(t_{\pi,i}\) zurückführen muss; denn es ist der arithmetische Ausdruck von \(\nu(n)\) von dieser Auswahl unabhängig, und zwischen den \(\chi_1(n), \ldots, \chi_\mu(n)\) kann keine für \emph{alle} Nichtreste \(n\) gültige lineare Identität bestehen. \emph{Wir haben also für die Nichtreste \(n\) insgesamt nur \(\frac{q+1}{2}\) verschiedene Zahlsysteme \(t_{\pi,i}\)}, und nicht etwa \(\frac{q(q^2-1)}{2}\), wie wir im vorigen Kapitel zuvörderst annehmen mussten.

\emph{Die fertigen Ansätze der \(\frac{q+1}{2}\) Classenzahlrelationen \(q^{\text{ter}}\) Stufe für die quadratischen Nichtreste \(n\) sind nun, wie man leicht combiniert:}
\[\left\{\begin{aligned} \frac{q+1}{2}\sum_{\sqrt{\pi_1n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) + t_{\pi_1,1}\chi_1(n) + \cdots + t_{\pi_1,\mu}\chi_\mu(n), \\ \frac{q-1}{2}\sum_{\sqrt{\pi_2n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) + t_{\pi_2,1}\chi_1(n) + \cdots + t_{\pi_2,\mu}\chi_\mu(n) \\ &-(q-1)[\mathsf{X}_{\frac{1}{2}\sqrt{\pi_2n}+\frac{1}{2}\sqrt{n(\pi_2-4)}}(n) + \mathsf{X}_{\frac{1}{2}\sqrt{\pi_2n}-\frac{1}{2}\sqrt{n(\pi_2-4)}}(n)]. \end{aligned}\right. \tag{3}\]
Auf den linken Seiten dieser Gleichungen haben wir von der in (4) \Go{de-2-6-5-s7}{§ 7} eingeführten abkürzenden Schreibweise der Summationsbedingungen Gebrauch gemacht.

Etwas mannigfaltiger gestaltet sich das System der Classenzahlrelationen \(q^{\text{ter}}\) Stufe für die quadratischen \emph{Reste \(n\)} von \(q\). Wir setzen \NFolio{II}{662}hier zunächst gerade wie vorhin an:
\[a+d\equiv\sqrt{\pi n},\quad -\Delta\equiv n(\pi-4), \Mod{q}\]
und müssen nun \(\pi\) nach einander mit 0 und den \(\frac{1}{2}(q-1)\) Resten von \(q\) identisch nehmen. Indem wir den Wert \(\pi\equiv 4\) vorab ausschliessen, mögen wir die \(\frac{1}{2}(q-1)\) übrigen \(\pi\) durch \(\pi_1\) oder \(\pi_2\) bezeichnen, je nachdem \((\pi-4)\) Nichtrest bez. Rest von \(q\) ist. Von diesen Zahlen \(\pi\) aus erhalten wir dann \(\frac{1}{2}(q-1)\) Classenzahlrelationen der beiden ersten unter (4) anzugebenden Typen. Für \(\pi\equiv 4\) wird \(\Delta\) durch \(q\) teilbar, und nun kommen die Fälle (II) und (III) der Tabelle des \Go{de-2-6-5-s6}{§ 6} zur Geltung. Erstlich der Fall (III) liefert für alle \(n\) eine Relation, die man an dritter Stelle unter (4) angegeben findet. Dagegen erfordert der Fall (II) die Unterscheidung, ob \(q = 4h+1\) oder \(4h+3\) ist, und hierauf beziehen sich die Angaben, welche sogleich unter (5) und (6) folgen. Bezüglich der ganzzahligen Coefficienten \(s\) gelten ganz analoge Bemerkungen, wie über die \(t\) bei den Nichtresten \(n\); \emph{man hat \(\frac{q+5}{2}\) bez. \(\frac{q+3}{2}\) unterschiedene Zahlsysteme \(s\), je nachdem \(q = 4h+1\) oder \(= 4h+3\) ist.}

\emph{Das System der Classenzahlrelationen \(q^{\text{ter}}\) Stufe für die quadratischen Reste \(n\) ist hiernach das folgende:}

I. \emph{\(\frac{q+1}{2}\) Relationen, die für alle \(n\) existieren:}
\[\left\{\begin{aligned} \frac{q+1}{2}\cdot\sum_{\sqrt{\pi_1n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) + s_{\pi_1,1}\psi_1(n) + \cdots + s_{\pi_1,\lambda}\psi_\lambda(n), \\ \frac{q-1}{2}\cdot\sum_{\sqrt{\pi_2n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) + s_{\pi_2,1}\psi_1(n) + \cdots + s_{\pi_2,\lambda}\psi_\lambda(n) \\ &-(q-1)[\mathsf{X}_{\frac{1}{2}\sqrt{\pi_2n}+\frac{1}{2}\sqrt{n(\pi_2-4)}}(n) + \mathsf{X}_{\frac{1}{2}\sqrt{\pi_2n}-\frac{1}{2}\sqrt{n(\pi_2-4)}}(n)], \\ \frac{q(q^2-1)}{2}\cdot\sum_{2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right) &= 2\Phi(n) - (q^2-1)\mathsf{X}_{\sqrt{n}}(n) \\ &+ s_1\psi_1(n) + \cdots + s_\lambda\psi_\lambda(n). \end{aligned}\right. \tag{4}\]

II. \emph{Zwei nur bei \(q = 4h+1\) eintretende Relationen:}
\[\left\{\begin{aligned} q\cdot\sum_{2\sqrt{n}}\mathsf{H}_{+1}(4n-\varkappa^2) &= 2\Phi(n) - (q-1)\mathsf{X}_{\sqrt{n}}(n) \\ &+ s_1^{(+1)}\psi_1(n) + \cdots + s_\lambda^{(+1)}\psi_\lambda(n), \\ q\cdot\sum_{2\sqrt{n}}\mathsf{H}_{-1}(4n-\varkappa^2) &= 2\Phi(n) - (q-1)\mathsf{X}_{\sqrt{n}}(n) \\ &+ s_1^{(-1)}\psi_1(n) + \cdots + s_\lambda^{(-1)}\psi_\lambda(n). \end{aligned}\right. \tag{5}\]

\NFolio{II}{663}III. \emph{Eine nur für \(q = 4h-1\) eintretende Relation:}
\[\begin{aligned} \frac{1}{2}q\cdot\sum_{2\sqrt{n}}\left[\mathsf{H}(4n-\varkappa^2) - \mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right)\right] &= 2\Phi(n) - (q-1)\mathsf{X}_{\sqrt{n}}(n) \\ &+ s_1^{(0)}\psi_1(n) + \cdots + s_\lambda^{(0)}\psi_\lambda(n). \end{aligned} \tag{6}\]
Die unterschiedenen Coefficientensysteme \(s\) haben wir hier stets durch untere oder obere Indices auseinander gehalten.

Die wirkliche Bestimmung der Coefficienten \(s\) oder \(t\) der einzelnen Classenzahlrelation wird man jetzt dadurch ausführen können, dass man in die betreffende Relation \(\lambda\) bez. \(\mu\) particuläre Werte \(n\) einträgt und das solcherweise entspringende Gleichungssystem nach den \(s\) bez. \(t\) auflöst. Es soll dies jetzt noch am Beispiele \(q = 11\) durchgeführt werden.

\SecHead{\SecMark{2-6-5-s9}{§ 9. Fertige Gestalt der beiden Systeme der Classenzahlrelationen elfter Stufe}}{§ 9.}{Fertige Gestalt der beiden Systeme der Classenzahlrelationen elfter Stufe.}
Nach den Regeln des vorigen Paragraphen haben wir bei \(q = 11\) \emph{sechs} Classenzahlrelationen für die Nichtreste \(n\) und \emph{sieben} für die Reste; in jenen Relationen werden die zwei Entwicklungsfunctionen elfter Stufe \(\chi_1(n)\), \(\chi_2(n)\) zur Geltung kommen, in diesen die drei Functionen \(\psi_1(n)\), \(\psi_2(n)\), \(\psi_3(n)\).

Um wieder mit den \emph{Nichtresten \(n\)} zu beginnen, so haben wir bei ihnen die im vorigen Paragraphen durch \(\pi\) bezeichnete Zahl der Reihe nach mit 0, 2, 6, 7, 8, 10 zu identificieren, und zwar kommt insbesondere für \(\pi_1\) und \(\pi_2\):
\[\pi_1\equiv 2, 7, 8\text{ und }\pi_2\equiv 0, 6, 10, \Mod{11}. \tag{1}\]
Nehmen wir z. B. \(\pi_1\equiv 2\), so wird aus (3) \Go{de-2-6-5-s8}{§ 8} folgen:
\[6\sum_{3\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) = 2\Phi(n) + t_1\chi_1(n) + t_2\chi_2(n). \tag{2}\]
Man trage in diese Gleichung nach einander \(n = 2\) und \(n = 6\) ein, wodurch mit Hülfe der Tabelle von \Go{de-f-II-616}{p. 616} die beiden Gleichungen entspringen:
\[12\mathsf{H}(4) = 6 = 6 - t_2,\quad 12\mathsf{H}(23) = 36 = 24 + t_1\FnM;\]\FnT{Wegen der Werte \(\mathsf{H}\) sehe man die Angaben (9) p. 659.}
dieselben liefern \(t_1 = 12\), \(t_2 = 0\). Damit ist der Ansatz (2) fertig bestimmt, und man wird die erhaltene Relation jetzt leicht durch Eintragung der weiteren Specialwerte \(n = 7, 8, \cdots\) bestätigen. --- Controlrechnungen, \NFolio{II}{664}wie die hiermit angedeutete, wird man selbstverständlich auch bei der Bestimmung der übrigen Relationen immer wieder anbringen können.

Ohne noch weitere Zwischenrechnungen durchzuführen, möge jetzt sogleich \emph{das System der Classenzahlrelationen elfter Stufe für irgend einen Nichtrest \(n\)} angegeben werden; \emph{man findet:}
\[\left\{\begin{aligned} 3\sum_{3\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)+6\chi_1(n), \\ 3\sum_{5\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)+3\chi_2(n), \\ 3\sum_{9\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)+3\chi_2(n), \\ 5\sum_{0}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n)-20\mathsf{X}_{\sqrt{-n}}(n)-4\chi_1(n)-4\chi_2(n), \\ 5\sum_{\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n)-10\mathsf{X}_{3\sqrt{-n}}(n)-10\mathsf{X}_{4\sqrt{-n}}(n) \\ &\quad -4\chi_1(n)-4\chi_2(n), \\ 5\sum_{4\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n)-10\mathsf{X}_{5\sqrt{-n}}(n)-10\mathsf{X}_{9\sqrt{-n}}(n) \\ &\quad -4\chi_1(n)-4\chi_2(n). \end{aligned}\right. \tag{3}\]
Will man durch Combination dieser Gleichungen die Classenzahlrelation erster Stufe gewinnen, so ist noch die Identität zu benutzen:
\[2(\mathsf{X}_1+\mathsf{X}_3+\mathsf{X}_9+\mathsf{X}_5+\mathsf{X}_4)=\Phi-\Psi, \tag{4}\]
welche der bei der siebenten Stufe geltenden Relation (3) \Go{de-f-II-657}{p. 657} genau analog ist. Übrigens führt dann die Combination:
\[10G_1+10G_2+10G_3+3G_4+6G_5+6G_6,\]
wie man leicht ausrechnet, zur Classenzahlrelation erster Stufe hin; dabei sind unter \(G_1\), \(G_2\), \(\ldots\) die Gleichungen (3) der Reihe nach verstanden.

Zur Ableitung der sieben bei den \emph{Resten \(n\)} eintretenden Relationen hat man \(\pi\) der Reihe nach gleich 0, 1, 3, 9, 5, 4 zu setzen, und zwar ist des näheren:
\[\pi_1\equiv 0, 1, 3, \text{ sowie } \pi_2\equiv 9, 5, \Mod{11}. \tag{5}\]
Zu den \(\pi_1\) gehören drei Relationen vom ersten Typus (4) \Go{de-2-6-5-s8}{§ 8}, zu den \(\pi_2\) aber zwei vom zweiten Typus (4) \Go{de-2-6-5-s8}{§ 8}. Weiter ist sodann noch \(\pi=4\) zu nehmen, und für diesen Wert tritt die einzelne Relation \NFolio{II}{665}(6) \Go{de-2-6-5-s8}{§ 8} sowie die dritte Relation (4) \Go{de-2-6-5-s8}{§ 8} ein. Ohne uns jetzt noch weiter bei den Zwischenrechnungen aufzuhalten, \emph{geben wir hier sogleich das fertige System der Classenzahlrelationen elfter Stufe für die Reste \(n\) von \(11\) an:}
\[\left\{\begin{aligned} 3\sum_{0}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)+\psi_1(n)+3\psi_2(n), \\ 3\sum_{\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)-\psi_1(n)+3\psi_3(n), \\ 3\sum_{5\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)+\psi_1(n)+3\psi_3(n), \\ \frac{5}{2}\sum_{3\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)-5\mathsf{X}_{5\sqrt{n}}(n)-5\mathsf{X}_{9\sqrt{n}}(n) \\ &\quad -\psi_2(n)-2\psi_3(n), \\ \frac{5}{2}\sum_{4\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)-5\mathsf{X}_{3\sqrt{n}}(n)-5\mathsf{X}_{4\sqrt{n}}(n) \\ &\quad -\psi_2(n)-2\psi_3(n), \\ 330\sum_{9\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)-60\mathsf{X}_{\sqrt{n}}(n)+5\psi_1(n) \\ &\quad -21\psi_2(n)-12\psi_3(n), \\ \frac{11}{2}\sum_{9\sqrt{n}}\left[\mathsf{H}(4n-\varkappa^2)-\mathsf{H}\left(\frac{4n-\varkappa^2}{121}\right)\right] &= 2\Phi(n)-10\mathsf{X}_{\sqrt{n}}(n) \\ &\quad -\psi_1(n)+2\psi_2(n)-2\psi_3(n). \end{aligned}\right.\text{\Sic{k404}} \tag{6}\]

Die Combination, welche hier auf die Classenzahlrelation erster Stufe führt, wird durch:
\[55G_1+110G_2+110G_3+132G_4+132G_5+G_6+60G_7\]
gegeben\Fn{An Classenzahlrelationen 11\textsuperscript{ter} Stufe hat Hr. \Name{Gierster} (Math. Ann. Bd. 22) \emph{eine} für die Reste \(n\) und gleichfalls \emph{eine} für die Nichtreste vermöge seiner Betrachtung der Hauptmoduln ableiten können. Dieselben stellen solche Verbindungen der Relationen des Textes vor, in denen Symbole \(\psi\) oder \(\chi\) nicht vorkommen. Ausserdem giebt Hr. Gierster als wahrscheinlich bestehend eine solche Relation 11\textsuperscript{ter} Stufe an, in der die Function \(\psi_1\) auftritt. Das vollständige System unserer Relationen ist von Hrn. \Name{Hurwitz} in den Leipziger Berichten vom 15. Dec. 1884 ohne Beweis mitgeteilt. Die Bezeichnungen des Textes sind gegenüber den dortigen ein wenig modificiert.}.

\ShortRule
Betreffs der zusammengesetzten Stufenzahlen, die wir nicht mehr behandeln, mögen wir hier etwa noch die auf \(n=8\)\Sic{k405} bezüglichen \NFolio{II}{666}Entwicklungen von \Name{Hurwitz} (in Crelle's Journ. Bd. 99, 1885) erwähnen, welche sich an eine schon gelegentlich genannte Untersuchung Kronecker's (in den Berliner Monatsber. vom 19. April 1875) anschliessen. Die Classenzahlrelationen der achten Stufe werden dort indessen auf ganz anderem Wege, nämlich durch analytische Umformung der Reihenentwicklungen für gewisse cubische Verbindungen der \(\vartheta\)-Nullwerte \(\vartheta_0\), \(\vartheta_2\), \(\vartheta_3\), gewonnen. Diese Entwicklungen bleiben ihrer Natur nach ausserhalb unserer vorliegenden Darstellung.

\clearpage
\UnitStart{2-6-6}{3}{VI, 6. Von der algebraischen Darstellung der Modularcorrespondenzen}{4}
\NFolio{II}{667}\ChapNo{Sechstes Kapitel.}\ChapTitle{Von der algebraischen Darstellung der Modularcorrespondenzen.}
Im zweiten Kapitel des vorigen\Sic{k406} Abschnitts haben wir die Aufgabe, algebraische Correspondenzen auf einer Riemann'schen Fläche \(F_n\) auch wirklich mit \emph{algebraischen} Hülfsmitteln darzustellen, immerfort hinausgeschoben. Algebraische Functionen \(F(x, y | \xi, \eta)\) von vier Flächenpunkten, mit denen wir damals stets arbeiteten, wurden dort in der That nur erst vermöge der transcendenten Primform definiert. Aber bei diesen transcendenten Darstellungen kam das eigentliche algebraische Gesetz, das der einzelnen Correspondenz zu Grunde liegt, noch nicht explicite zur Evidenz. Wir werden demnach jetzt den einzelnen Flächenpunkt mit Hülfe eines bestimmt gewählten Systems algebraischer Functionen oder Formen fixieren und dann nach den \emph{algebraischen Relationen zwischen diesen bestimmten Functionen je zweier correspondierenden Flächenpunkte} suchen.

Nachdem wir in den ersten Paragraphen einige allgemeine hierauf bezügliche Erörterungen vorausgeschickt haben, gehen wir dann sogleich zur algebraischen Darstellung der Modularcorrespondenzen über. Doch beschränken wir hierbei unser Untersuchungsgebiet von vornherein, indem wir nur einige besonders naheliegende Classen von Modularcorrespondenzen besprechen wollen. In der That werden wir explicite nur die \(\Gamma_{168}\) der siebenten Stufe, sowie die ausgezeichneten Gruppen \(\Gamma_{96}\) und \(\Gamma_{384}\) der Stufen 8 und 16 betrachten.

Bei der \(\Gamma_{168}\) werden zufolge der „Einfachheit“ der Gruppe \(G_{168}\) alle Verhältnisse die durchsichtigste Gestalt annehmen, so dass zur Erläuterung der bei der algebraischen Darstellung der Modularcorrespondenzen eintretenden Gesichtspunkte die \(\Gamma_{168}\) das zweckmässigste Beispiel abgiebt. Indem wir dasselbe etwas ausführlicher besprechen wollen, werden wir hier am Ende des zweiten Bandes zu eben jenem algebraischen Gebilde \(F_{168}\) des Geschlechtes \(p=3\) zurückgeführt, dessen ausführliche Theorie den Abschluss von Bd. I bildete.

Die beiden Gruppen \(\Gamma_{96}\) und \(\Gamma_{384}\) sind in historischer Hinsicht für \NFolio{II}{668}unsere neuen Fragen die interessantesten. Indem wir nämlich behufs algebraischer Fixierung des einzelnen Flächenpunktes die Modulsysteme \(\sqrt{k}\), \(\sqrt{k'}\) bez. \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\) zur Benutzung heranziehen, werden die Relationen zwischen je zwei correspondierenden Flächenpunkten gerade diejenigen \emph{irrationalen Modulargleichungen} liefern, bei denen wir schon oben \Go{de-f-II-154}{p. 154} ff. ausführlich verweilten. Wie wir schon damals angaben, beziehen sich auf diese Relationen der Transformationstheorie neben den früheren Entwicklungen von \Name{Legendre}, \Name{Jacobi}, \Name{Gützlaff} namentlich auch die neueren von \Name{Schröter}, \Name{Krause} u. A. Indem wir hier also mit einem viel behandelten Gegenstande zu thun haben, muss es von allgemeinem Interesse sein, \emph{dass von unserer Theorie der Modularcorrespondenzen aus jene irrationalen Gestalten der Jacobi'schen Modulargleichungen die naturgemässe Aufklärung ihres eigentlichen Wesens fanden,} wie wir dies schon \Go{de-f-II-156}{p. 156} erörterten\Fn{Vergl. hierzu die oft genannte Programmnote von \Name{Klein}, \emph{Zur Theorie der elliptischen Modulfunctionen,} Math. Ann. Bd. 17 (1879), sowie die gleichfalls schon gelegentlich genannte Notiz von \Name{Hurwitz}, \emph{Zur Theorie der Modulargleichungen,} Göttinger Nachrichten von 1883.}. --- Aber auch umgekehrt können wir vermöge der algebraischen Hülfsmittel, welche uns zur Hand sein werden, von den ausgezeichneten Gruppen \(\Gamma_{96}\), \(\Gamma_{384}\) aus eine \emph{systematische Behandlung der irrationalen Jacobi'schen Modulargleichungen} anbahnen. Die hiermit bezeichnete Aufgabe hat für die \(\Gamma_{384}\) Hr. E. \Name{Fiedler}\Fn{\emph{Über eine besondere Classe irrationaler Modulargleichungen der elliptischen Functionen,} abgedruckt in der Vierteljahrsschrift der Züricher Naturforschenden Gesellschaft Band 30.} in seiner inhaltreichen Leipziger Dissertation (von 1885) behandelt. Aus der letzteren werden wir weiterhin zahlreiche Einzelresultate anführen, während wir zum Zwecke aller principiellen Überlegungen, wie schon bemerkt, lieber an die Gruppe \(\Gamma_{168}\) anknüpfen.~---

\SecHead{\SecMark{2-6-6-s1}{§ 1. Darstellung einer algebraischen Function zweier Flächenpunkte x, y durch algebraische Functionen von x oder y allein}}{§ 1.}{Darstellung einer algebraischen Function zweier Flächenpunkte \(x\), \(y\) durch algebraische Functionen von \(x\) oder \(y\) allein.}
Die beiden Punkte \(\xi\) und \(\eta\) dachten wir bei der einzelnen Function \(F(x, y | \xi, \eta)\) beliebig, aber fest gewählt, so dass \(F\) nur noch als Function der beiden Stellen \(x\), \(y\) zu betrachten ist. Wir bezeichnen sie in diesem Sinne durch \(F(x, y)\) und mögen in \(F(x, y)\) bei stehendem \(y\) eine \(m\)-wertige algebraische Function von \(x\) besitzen, bei stehendem \(x\) aber eine \(\mu\)-wertige algebraische Function von \(y\). Mit Rücksicht auf die Verwendung, welche wir von \(F(x, y)\) zu machen \NFolio{II}{669}haben, führen wir jetzt die sehr beschränkende Annahme ein, dass die Unstetigkeitspunkte von \(F\), als Function von \(x\), unabhängig von der besonderen Lage des \(y\) sein mögen, und zwar sollen sie etwa bei \(\xi_1, \ldots, \xi_m\) liegen; entsprechend sollen die Unstetigkeitspunkte von \(F\), als Function von \(y\) gedeutet, unabhängig vom besonderen Werte des \(x\) bei \(\eta_1, \ldots, \eta_\mu\) liegen. Weitere Voraussetzungen machen wir über \(F\) nicht und werden uns übrigens hernach thatsächlich überzeugen, dass die über \(F(x, y)\) getroffenen Festsetzungen bei den Functionen \(F\) der Correspondenztheorie wenigstens in einigen, weiterhin zu bezeichnenden, Fällen zutreffen.

Um eine algebraische Darstellung der von \(x\) und \(y\) algebraisch abhängenden Function \(F\) der Fläche anzubahnen, gehen wir auf den Riemann-Roch'schen Satz zurück. Zufolge desselben wird bei stehendem \(y\) die Function \(F(x, y)\) homogen und linear mit von \(x\) unabhängigen Coefficienten in \((m-p+\tau+1)\) speciellen Functionen darstellbar sein, deren einzelne \(m\)-wertig ist und an den \(m\) Stellen \(\xi_1, \ldots, \xi_m\) unstetig wird. Es ist aber möglich, dass für die Darstellung unserer besonderen Function \(F(x, y)\) gar nicht alle
\[m-p+\tau+1\]
linear unabhängigen algebraischen Functionen mit den Unstetigkeitspunkten \(\xi_1, \ldots, \xi_m\) erforderlich sind. Im letzteren Falle werden wir die Anzahl der wirklich zu brauchenden Functionen möglichst gering nehmen und mögen etwa mit den \(s\) Functionen \(\psi_1(x), \ldots, \psi_s(x)\) gerade ausreichen, wobei also:
\[s\leqq m-p+\tau+1 \tag{1}\]
ist. Dank unserer Annahme, dass die Lage der Unstetigkeitspunkte \(\xi_1, \ldots, \xi_m\) von dem besonderen Werte \(y\) unabhängig sein soll, haben wir so für jedes \(y\) eine Darstellung:
\[F(x, y)=c_1\psi_1(x)+c_2\psi_2(x)+\cdots+c_s\psi_s(x) \tag{2}\]
unserer Function \(F\) von \(x\), \emph{wobei die \(\psi_i(x)\) die schon genannten Functionen von \(x\) allein sind, während die \(c_1, \ldots, c_s\) nur noch allein von \(y\) abhängig sein werden.}

Man bemerkt nun sofort, dass \(c_1, \ldots, c_s\) algebraische Functionen der Stelle \(y\) sein müssen. Um die \(c\) aber als solche aus (2) explicite zu berechnen, tragen wir in diese Gleichung nach einander für \(x\) die \(s\) speciellen Stellen \(x_1, \ldots, x_s\) ein, die nur so ausgewählt sein mögen, dass die \(s\)-gliedrige Determinante \(|\psi_k(s_i)|\)\Sic{k332} von Null verschieden ist. Letztere Forderung wird leicht erfüllbar sein, da die \NFolio{II}{670}\(\psi_1(x), \ldots, \psi_s(x)\) ein System linear-unabhängiger Functionen der Fläche sind. Die \(s\) Gleichungen:
\[F(x_i, y)=c_1\psi_1(x_i)+c_2\psi_2(x_i)+\cdots+c_s\psi_s(x_i)\]
werden wir nun nach den Unbekannten \(c_1, \ldots, c_s\) auflösen können und finden letztere solchergestalt explicite als Functionen von \(y\) allein dargestellt, wobei als Unstetigkeitspunkte derselben offenbar \(\eta_1,\penalty300  \eta_2,\penalty300  \ldots,\penalty300  \eta_\mu\) fungieren. Setzt man daraufhin \(c_k=\chi_k(y)\), \emph{so ergiebt sich für \(F(x, y)\) die Darstellung:}
\[F(x, y)=\psi_1(x)\chi_1(y)+\psi_2(x)\chi_2(y)+\cdots+\psi_s(x)\chi_s(y) \tag{3}\]
\emph{durch die Functionen \(\psi_k(x)\) und \(\chi_k(y)\) von \(x\) bez. \(y\) allein.}

Man bemerke, dass in Formel (3) auch die \(s\) Functionen \(\chi(y)\) von einander linear-unabhängig sein müssen. Wäre nämlich etwa \(\chi_s\) eine lineare Verbindung der voraufgehenden \((s-1)\) Functionen, so hätten wir leicht ersichtlich auch in Formel (2) bereits mit \((s-1)\) Functionen \(\psi\) reichen müssen, unserer Annahme zuwider. Bei dieser Sachlage wären wir zur ganzen Zahl \(s\) notwendig auch dann geführt worden, wenn wir die Betrachtung nicht mit den \(\psi_k(x)\), sondern mit den \(\chi_k(y)\) begonnen hätten. \emph{Die ganze Zahl \(s\) ist somit unserer Function \(F(x, y)\) eindeutig zugeordnet und giebt einen eigentümlichen Charakter dieser Function zweier Flächenpunkte an;} natürlich bestehen nun zugleich die beiden Bedingungen:
\[\left\{\begin{aligned} s &\leqq m-p+\tau+1, \\ s &\leqq \mu-p+\tau'+1, \end{aligned}\right. \tag{4}\]
wo \(\tau\) die Anzahl linear-unabhängiger Formen \(\varphi\) ist, die zugleich in den \(m\) Punkten \(\xi_1, \ldots, \xi_m\) verschwinden, während \(\tau'\) die gleiche Bedeutung für \(\eta_1, \ldots, \eta_\mu\) besitzt\Fn{Vergl. für die bisherige Entwicklung \Name{Clebsch-Lindemann}, \emph{Vorlesungen über Geometrie,} Bd. I vierte Abteilung, Kap. VIII.}.~---

Die Darstellung der \(\psi_k(x)\), \(\chi_k(y)\) durch speciell gewählte algebraische Functionen oder auch algebraische Formen der Fläche werden wir jetzt nach den bezüglichen Regeln im ersten Kapitel des vorliegenden Abschnittes leisten. Nach \Go{de-f-II-488}{p. 488} können wir erstlich \(\psi_1(x)\) als Quotient:
\[\psi_1(x)=\frac{G_1^{(\nu)}(x_1, x_2)}{G_0^{(\nu)}(x_1, x_2)} \tag{5}\]
zweier ganzen algebraischen Formen der gleichen Dimension \(\nu\) darstellen; dabei werden sich unter den \(n\nu\) Nullpunkten von \(G_0\) auf der \(F_n\) insbesondere die \(m\) Punkte \(\xi_1, \ldots, \xi_m\) finden, so dass \(n\nu\geqq m\) ist. \NFolio{II}{671}Trifft hierbei das Ungleichheitszeichen zu, so mögen die \((n\nu-m)\) ferneren Nullpunkte von \(G_0\) etwa \(\xi_{m+1}, \ldots, \xi_{n\nu}\) genannt werden. Neben \(G_0\) und \(G_1\) führen wir alsdann noch die \((s-1)\) weiteren ganzen Formen:
\[G_i^{(\nu)}(x_1, x_2)=\psi_i(x)\cdot G_0^{(\nu)}(x_1, x_2) \tag{6}\]
für \(i=2, \cdots, s\) ein. --- Ein entsprechender Ansatz knüpft sich an die \(\chi(y)\), wo wir zu ganzen Formen der Dimension \(\nu'\) geführt werden mögen; zum Unterschiede gegen (6) bezeichnen wir letztere Formen durch \(H_0(y_1,\penalty300  y_2),\penalty300  \ldots,\penalty300  H_s(y_1,\penalty300  y_2)\).~---

Nunmehr führe man \emph{die von zwei Stellen \(x\) und \(y\) der \(F_n\) abhängende ganze algebraische Form:}
\[\Phi(x_1, x_2 | y_1, y_2)=F(x, y)\cdot G_0(x_1, x_2)\cdot H_0(y_1, y_2) \tag{7}\]
ein. Dieselbe wird in den beiden Variabelenreihen die Dimensionen \(\nu\) bez. \(\nu'\) zeigen; sie wird auf der Fläche nirgends unendlich werden und in Anbetracht des Verschwindens zunächst das Verhalten von \(F(x, y)\) zeigen; ausserdem aber kommen als Function von \(x\) die \((n\nu-m)\) festen (d. i. von \(y\) unabhängigen) Nullpunkte \(\xi_{m+1}, \ldots, \xi_{n\nu}\) hinzu und als Function von \(y\) gewisse \((n\nu'-\mu)\) feste Nullpunkte \(\eta_{\mu+1}, \ldots, \eta_{n\nu'}\). \emph{Für die somit construierte Form \(\Phi\) aber ergiebt die vorangehende Deduction unmittelbar die Darstellung:}
\[\Phi(x_i | y_i)=G_1H_1+G_2H_2+\cdots+G_sH_s. \tag{8}\]
Für die Darstellung der einzelnen Formen \(G\), \(H\) könnten wir nun weiter jene Regeln in Anwendung bringen, die früher (\Go{de-f-II-489}{p. 489}) allgemein in dieser Hinsicht entwickelt wurden. Wir würden also vorab eine Minimalbasis ganzer Formen der Fläche \(F_n\) auszuwählen haben, um in dieser jede einzelne Form \(G\), \(H\) in der bekannten Gestalt darzustellen.

Ganz analoge Betrachtungen knüpfen sich an die Darstellung von \(F(x, y)\), falls wir die ternäre Formentheorie auf Grundlage einer ebenen Curve \(C_n\) gebrauchen wollen. Doch setzen wir hierbei der Einfachheit halber gleich voraus, dass die Grundcurve \(C_n\) singularitätenfrei sei, eine Annahme, die auch den allgemeinen Entwicklungen \Go{de-f-II-497}{p. 497} ff. zu Grunde liegt; einzig dieser specielle Fall wird späterhin Verwendung finden.

Wir verfahren nun folgendermassen: Auf der \(C_n\) stellen wir erstlich wieder \(\psi_1(x)\) als Quotienten zweier ganzen Formen:
\[\psi_1(x)=\frac{g_1^{(\nu)}(x_1, x_2, x_3)}{g_0^{(\nu)}(x_1, x_2, x_3)} \tag{9}\]
der Dimension \(\nu\) dar, wobei wir natürlich diese ganze Zahl \(\nu\) möglichst \NFolio{II}{672}niedrig gewählt denken. Die „Curve“ \(g_0(x_i)=0\) wird alsdann auf der \(C_n\) erstlich die \(m\) Punkte \(\xi_1, \ldots, \xi_m\) ausschneiden, ausserdem aber \((\nu n-m)\) weitere Punkte \(\xi_{m+1}, \ldots, \xi_{n\nu}\); natürlich kann auch der besonders einfache Fall eintreten, dass \(n\nu=m\) wird, wo alsdann ausser den \(\xi_1, \ldots, \xi_m\) neue Schnittpunkte der \(C_n\) mit \(g_0=0\) nicht eintreten. Neben \(g_0\), \(g_1\) haben wir jetzt noch die weiteren ganzen Formen \(g_0\psi_2, \ldots, g_0\psi_s\) auf der \(C_n\), welche nach \Go{de-f-II-501}{p. 501} wieder ganze homogene Verbindungen \(\nu^{\text{ter}}\) Dimension von \(x_1\), \(x_2\), \(x_3\) sind; wir bezeichnen dieselben mit \(g_2, \ldots, g_s\). Die Behandlung der \(\chi(y)\) geht denselben Weg, und hier möge insbesondere die „Curve“ der \(\nu'^{\text{ten}}\) Ordnung \(h_0(y_i)=0\) auf der \(C_n\) neben den \(\mu\) Punkten \(\eta_1, \ldots, \eta_\mu\) noch die \((n\nu'-\mu)\) weiteren \(\eta_{\mu+1}, \ldots, \eta_{n\nu'}\) ausschneiden. Nach Analogie von (7) wird man demnächst \emph{die ganze, doppeltternäre Form der Dimensionen \(\nu\) bez. \(\nu'\) in den beiden Variabelenreihen:}
\[\Phi(x_1, x_2, x_3 | y_1, y_2, y_3)=F(x, y)\cdot g_0(x_i)h_0(y_i) \tag{10}\]
\emph{herstellen und hat alsdann für diese Form die explicite Darstellung:}
\[\Phi(x_i | y_i)=g_1(x_i)h_1(y_i)+g_2(x_i)h_2(y_i)+\cdots+g_s(x_i)h_s(y_i) \tag{11}\]
\emph{in rationaler ganzer Gestalt durch die \(x_i\) und \(y_i\).} Natürlich haben wir bei stehendem Punkte \(y\) bez. \(x\) der \(C_n\) in \(\Phi=0\) die Gleichung einer algebraischen Curve der Ordnung \(\nu\) bez. \(\nu'\), wobei das eine Mal die \(x_i\), das andere Mal die \(y_i\) die laufenden Coordinaten sind, und wir gewinnen betreffs des Durchschnitts dieser Curve mit der Grundcurve \(C_n\) das Resultat: \emph{Bei stehendem \(y\) schneidet die Curve \(\Phi=0\) auf der \(C_n\) erstlich die Nullpunkte von \(F(x, y)\), für diesen Punkt \(y\) als Function von \(x\) betrachtet, aus, überdies aber werden noch \((n\nu-m)\) feste, d. i. von \(y\) unabhängige Punkte ausgeschnitten.} (Zufolge unserer Annahme, dass \(\nu\) möglichst niedrig gewählt sein soll, lassen sich übrigens diese hinzukommenden Nullpunkte nicht etwa dadurch verringern, dass man bei den \(g_k(x_i)\) einen gemeinsamen, in den \(x_i\) rationalen Factor absondern könnte.) \emph{Entsprechend wird \(\Phi=0\), bei stehendem \(x\) in den \(y_i\) gedeutet, erstlich wieder die betreffenden Nullpunkte von \(F\) ausschneiden, ausserdem aber noch die \((n\nu'-\mu)\) Punkte \(\eta_{\mu+1}, \ldots,\) deren Lage von \(x\) unabhängig ist.}

Natürlich könnten wir nun auch die auf eine Raumcurve des \(R_3\), des \(R_4\) u. s. w. gegründete Formentheorie zur expliciten Darstellung der rechten Seite von (3) benutzen. Indessen finden derlei Entwicklungen weiterhin doch keine Anwendung und brauchen demnach hier nicht weiter besprochen zu werden.

\NFolio{II}{673}\SecHead{\SecMark{2-6-6-s2}{§ 2. Von der Darstellung der algebraischen Correspondenzen durch algebraische Gleichungen}}{§ 2.}{Von der Darstellung der algebraischen Correspondenzen durch algebraische Gleichungen\Fn{Siehe hierzu § 9 der auch in Kap. 2 zu Grunde gelegten Arbeit von \Name{Hurwitz} über algebraische Correspondenzen und das Correspondenzprincip.}.}
Unter den Functionen \(F(x, y | \xi, \eta)\) der Correspondenztheorie sind es nur die \emph{bei den gewöhnlichen Correspondenzen einer positiven Wertigkeit} auftretenden \(F\), bei denen die im vorigen Paragraphen über \(F\) gemachten Voraussetzungen zutreffen; dabei sind die nullwertigen Correspondenzen denjenigen von positiver Wertigkeit zuzurechnen. Man wolle sich nämlich vermöge der transcendenten Darstellung des \(F\) überzeugen, dass die Unstetigkeitspunkte von \(F\), als Function von \(x\) angesehen, sowohl bei singulären, wie bei negativ-wertigen Correspondenzen keineswegs von \(y\) unabhängig sind; hier also trifft die wesentliche Voraussetzung der Entwicklung des vorigen Paragraphen nicht ein. Wir werden demnach zuvörderst einzig von den Correspondenzen einer Wertigkeit \(w\geqq 0\) handeln und für deren Darstellung übrigens gleich die ternäre auf eine singularitätenfreie ebene \(C_n\) gegründete Formentheorie benutzen, da nur dieser Fall weiterhin zur Geltung kommt.

Nach den Regeln (10), (11) des vorigen Paragraphen lässt sich eine \emph{null- oder positiv-wertige \(\alpha\)-\(\beta\)-deutige Correspondenz} stets durch Nullsetzen einer bi-ternären rationalen ganzen Form \(\Phi(x_1,\penalty300  x_2,\penalty300  x_3 | y_1,\penalty300  y_2,\penalty300  y_3)\) darstellen, welche homogen von den Dimensionen \(\nu\) bez. \(\nu'\) in den beiden Variabelenreihen sei. Dabei ergiebt sich mit Rücksicht auf die betreffenden Entwicklungen von \Go{de-f-II-537}{p. 537} für den Durchschnitt der Grundcurve mit dem durch Nullsetzen von \(\Phi\) entspringenden Gebilde das Resultat: \emph{Bei stehendem Punkte \(x\) der Grundcurve werden auf derselben durch die in den \(y\) gedeutete Curve \(\Phi(x, y)=0\) ausgeschnitten:}

1) \emph{die \(\alpha\) dem \(x\) correspondierenden Punkte \(y\),}

2) \emph{\(w\)-fach gezählt der Punkt \(x\) selbst, wenn \(w\) die Wertigkeit bedeutet,}

3) \emph{gewisse \(\delta'\) feste, von \(x\) unabhängige, Punkte.} Dabei wird man die letztere Anzahl \(\delta'\) aus der Gleichung:
\[n\nu'=\alpha+w+\delta' \tag{1}\]
berechnen können. Andererseits aber folgt: \emph{Bei stehendem Punkte \(y\) der Grundcurve \(C_n\) werden durch die in \(x\) gedeutete Curve \(\Phi(x, y)=0\) auf \(C_n\) ausgeschnitten:}

1) \emph{die \(\beta\) dem Punkte \(y\) correspondierenden Punkte \(x\),}

2) \emph{\(w\)-fach gezählt jener Punkt \(y\) selbst,}

3) \emph{gewisse \(\delta\) feste, d. i. von \(y\) unabhängige, Punkte.} \NFolio{II}{674}Für die Anzahl \(\delta\) kann man dann entsprechend der Formel (1) die nachfolgende Gleichung bilden:
\[n\nu=\beta+w+\delta. \tag{2}\]

Die Auswahl der \(\delta\) bez. \(\delta'\) festen Schnittpunkte ist, nach Zahl und Lage, bis zum gewissen Grade der Willkür anheimgestellt. Aus den Überlegungen des vorigen Paragraphen ergiebt sich in diesem Betracht folgendes: Für irgend einen \emph{speciellen} Punkt \(y\) der \(C_n\) lege man durch die \(\beta\) correspondierenden Punkte \(x\) eine Curve, welche die \(C_n\) zugleich in \(y\) selbst \(w\)-fach trifft. Eine derartige Curve \(C_\nu\) wird sich, bei hinreichend hoch gewählter Ordnung \(\nu\), stets auf mannigfaltige Art auswählen lassen. Irgend eine particulär gewählte \(C_\nu\) wird dann noch fernere \(\delta\) Punkte auf \(C_n\) ausschneiden, wobei ja im speciellen auch \(\delta=0\) sein kann. Jedenfalls aber werden diese \(\delta\) Punkte auch für \emph{alle übrigen \(y\)} als feste Zusatzpunkte fungieren können; denn im vorigen Paragraphen waren mit der Fixierung einer einzelnen unter den Formen \(g_0,\penalty300  g_1,\penalty300  \ldots,\penalty300  g_s\) offenbar alle übrigen eindeutig bestimmt. --- Ganz unabhängig davon, wie wir die soeben genannten \(\delta\) Punkte fixiert haben mögen, werden wir nunmehr die zweite Reihe der \(\delta'\) Zusatzpunkte dadurch nach Zahl und Lage auswählen, dass wir bei speciellem \(x\) irgend eine \(C_{\nu'}\) beliebig herausgreifen, welche die \(\alpha\) zugeordneten Punkte auf der \(C_n\) ausschneidet, ausserdem aber im Punkte \(x\) selbst die Grundcurve \(w\)-fach trifft. Wir werden diese Überlegung weiter unten an Beispielen ins einzelne durchzuführen haben.

Um die algebraische Darstellung negativ-wertiger und singulärer Correspondenzen zu ermöglichen, werden wir, wie wir hier beiläufig ausführen, die Auflösung des \emph{Umkehrproblems} benutzen können. Sei eine ganz beliebige Correspondenz auf unserer Riemann'schen Fläche vorgelegt, und seien die zugehörigen \(p\) Integralrelationen gegeben durch:
\[\sum_{r=1}^{\alpha}j_i(y_r)=\sum_{k=1}^{p}\pi_{ik}j_k(x)+c_i, \tag{3}\]
wobei also nähere Angaben über die \(\pi_{ik}\), \(c_i\) gar nicht vorliegen sollen. Man setze alsdann ein erstes System von \(p\) Gleichungen an:
\[\sum_{l=1}^{p}j_i(y_l^{(1)})=-\sum_{k=1}^{p}\pi_{ik}j_k(x)-w_1j_i(x)+d_i, \tag{4}\]
wo \(w_1\) eine ganze positive Zahl oder Null sein soll, die \(d_1, \ldots, d_p\) aber Constante bedeuten. Auf Grund der Lösbarkeit des Umkehrproblems kann man für jeden Punkt \(x\) aus (4) ein System von \(p\) zugehörigen Punkten \(y_1^{(1)}, \ldots, y_p^{(1)}\) angeben und wolle insbesondere die \NFolio{II}{675}Constanten \(d_i\) so gewählt denken, dass nicht gerade der unbestimmte Fall des Umkehrproblems vorliegt. In ganz analoger Weise setzen wir jetzt ein zweites System zu \(p\) Gleichungen:
\[\sum_{l=1}^{p}j_i(y_l^{(2)})=-\sum_{k=1}^{p}\pi_{ik}j_k(x)-w_2j_i(x)+e_i \tag{5}\]
an, wo \(w_2\) wieder eine ganze Zahl \(\geqq 0\) ist und für die Constanten \(e_i\) die gleiche Bemerkung gilt wie für die \(d_i\). Zudem mögen wir diese Constanten so ausgewählt denken, dass nicht für alle \(x\) ein Punkt aus der Reihe \(y_1^{(1)}, \ldots, y_p^{(1)}\) auch in der anderen Reihe \(y_1^{(2)}, \ldots, y_p^{(2)}\) sich findet.

Die Anwendung der hiermit durchgeführten Massnahme auf unser Problem, die zu (3) gehörende Correspondenz durch algebraische Gleichungen darzustellen, ergiebt sich nun so: Indem man einmal die Gleichungen (3) und (4), sodann aber (3) und (5) combiniert, ergeben sich die beiden neuen Relationen:
\[\sum_{r=1}^{\alpha}j_i(y_r)+\sum_{l=1}^{p}j_i(y_l^{(1)})=-w_1j_i(x)+c_i+d_i, \tag{6}\]
\[\sum_{r=1}^{\alpha}j_i(y_r)+\sum_{l=1}^{p}j_i(y_l^{(2)})=-w_2j_i(x)+c_i+e_i, \tag{7}\]
deren jede infolge der wechselnden Werte \(i=1,\penalty300  2,\penalty300  \cdots,\penalty300  p\) insgesamt \(p\) Integralrelationen vertritt. Lassen wir nun dem Punkte \(x\) der Fläche die \((\alpha+p)\) Punkte \(y_1,\penalty300  \ldots,\penalty300  y_\alpha,\penalty300  y_1^{(1)},\penalty300  \ldots,\penalty300  y_p^{(1)}\) correspondieren, so lehrt (6), dass wir damit eine gewöhnliche \(\alpha_1\)-\(\beta_1\)-deutige Correspondenz der Wertigkeit \(w_1\geqq 0\) gewonnen haben, wobei insbesondere \(\alpha_1=\alpha+p\) ist. Diese Correspondenz können wir nach den im Anfang des Paragraphen entwickelten Regeln durch eine Gleichung \(\Phi_1=0\) darstellen. Aber indem wir jetzt zweitens dem Punkte \(x\) die \((\alpha+p)\) Stellen \(y_1,\penalty300  \ldots,\penalty300  y_\alpha,\penalty300  y_1^{(2)},\penalty300  \ldots,\penalty300  y_p^{(2)}\) entsprechen lassen, gewinnen wir eine neue gewöhnliche Correspondenz von der Wertigkeit \(w_2\geqq 0\), die wir durch \(\Phi_2=0\) darstellen mögen.

Hier wird nun von Vorteil, dass zufolge unserer obigen Verabredung betreffs der \(d_i\), \(e_i\) die beiden Punktreihen \(y_1^{(1)}, \ldots, y_p^{(1)}\) und \(y_1^{(2)}, \ldots, y_p^{(2)}\) gemeinsame Punkte im allgemeinen nicht aufweisen. Wollen wir überdies, was uns ja freisteht, eine der beiden Zahlen \(w_1\), \(w_2\) mit Null identisch nehmen sowie bei der Bildung der Formen \(\Phi_1\), \(\Phi_2\) Sorge tragen, dass die \(\delta_1\) Zusatzpunkte bei \(\Phi_1\) von den \(\delta_2\) Zusatzpunkten von \(\Phi_2\) durchgehends verschieden sind und ebenso die \(\delta_1'\) Punkte von den \(\delta_2'\), so ergiebt sich offenbar das Resultat: \emph{Die ganz} \NFolio{II}{676}\emph{beliebig aufgegriffene Correspondenz \((3)\) der \(F_n\) lässt sich stets in dem Sinne rein durch \Sp{zwei} algebraische Gleichungen:}
\[\left\{\begin{aligned} \Phi_1(x_1, x_2, x_3 | y_1, y_2, y_3) &= 0, \\ \Phi_2(x_1, x_2, x_3 | y_1, y_2, y_3) &= 0 \end{aligned}\right. \tag{8}\]
\emph{darstellen, dass bei stehendem Punkte \(x\) (bez. \(y\)) die gemeinsamen Schnittpunkte der beiden Curven \((8)\) mit der Grundcure\Sic{k333} \(C_n\) genau die \(\alpha\) (bez. \(\beta\)) zugeordneten Punkte sind.}

Unsere weiter folgenden Betrachtungen sollen sich übrigens nicht mehr auf den hiermit formulierten allgemeinsten Fall beziehen; sie sollen vielmehr allein noch die null- und positiv-wertigen Correspondenzen betreffen, zu deren Darstellung eine einzelne Gleichung \(\Phi=0\) genügt.

\SecHead{\SecMark{2-6-6-s3}{§ 3. Von der Willkür der im Falle einer nicht-negativen Wertigkeit eintretenden Gleichung Φ(xi | yi)=0}}{§ 3.}{Von der Willkür der im Falle einer nicht-negativen Wertigkeit eintretenden Gleichung \(\Phi(x_i | y_i)=0\).}
Die unter (11) \Go{de-2-6-6-s1}{§ 1} geleistete formentheoretische Darstellung von \(F(x, y)\) auf ternärer Grundlage müssen wir jetzt noch weiter durchbilden. Doch nehmen wir dabei gleich die speciellen Voraussetzungen der null- oder positiv-wertigen Correspondenzen wieder auf; wird doch dieser Fall künftig allein zur Anwendung gelangen.

Es sei also eine Correspondenz einer Wertigkeit \(w\geqq 0\) gegeben, die \(\alpha\)-\(\beta\)-deutig sei. Wir werden dann in der vorhin beschriebenen Weise durch Benutzung zweier speciellen Punkte \(x=\xi\) und \(y=\eta\) zwei Reihen von \(\delta\) bez. \(\delta'\) Zusatzpunkten ausfindig machen, um daraufhin unsere Correspondenz in gleichfalls schon bezeichneter Art durch eine algebraische Gleichung:
\[\Phi(x_1, x_2, x_3 | y_1, y_2, y_3)=0 \tag{1}\]
darzustellen. Hier bemerke man nun, dass der rationale Ausdruck \(\Phi(x_i | y_i)\) selbst nach Festlegung der \(\delta+\delta'\) Zusatzpunkte im allgemeinen noch keineswegs eindeutig bestimmt ist. Man bilde nämlich, wenn \(f(x_1, x_2, x_3)=0\) die Gleichung der Grundcurve \(C_n\) ist, von \(\Phi\) aus die neue Form:
\[\Phi'(x_i | y_i)=c\cdot\Phi(x_i | y_i)+f(x_i)\cdot\gamma_1(x_i | y_i)+f(y_i)\cdot\gamma_2(x_i | y_i), \tag{2}\]
wo \(c\) eine von Null verschiedene Constante ist, die \(\gamma_1\), \(\gamma_2\) aber solche in jeder Variabelenreihe homogene ganze Ausdrücke sind, dass die rechte Seite von (2) Homogeneität in den \(x_i\) sowie in den \(y_i\) zeigt. Derartige mit \(f\) verschwindende Zusatzglieder werden wir ja stets anbringen können, sobald \(\nu>n\) oder auch nur \(\nu'>n\) ist. Offenbar \NFolio{II}{677}aber wird durch \(\Phi'=0\) unsere Correspondenz in genau derselben Weise dargestellt wie durch \(\Phi=0\).

Sollen wir nun --- immer bei festgehaltenen \(\delta+\delta'\) Zusatzpunkten --- die Gleichung (1) als eine zugehörige \emph{Correspondenzgleichung} benennen, so lässt sich diese Gleichung, wie wir gerade sahen, in den genannten Fällen \(\nu>n\) bez. \(\nu'>n\) in sehr verschiedener Weise auswählen. Wir müssen aber geradezu fragen, welches die allgemeinste Gestalt der Correspondenzgleichung bei Gebrauch jener einmal gewählten Zusatzpunkte ist. In diesem Betracht gilt nun der wichtige Satz: \emph{Die linke Seite der allgemeinsten zugehörigen Correspondenzgleichung ist in dem particulär gewählten Ausdruck \(\Phi\) stets in der Gestalt \((2)\) darstellbar.}

Zum Beweise dieses Satzes dürfen wir uns nicht darauf berufen, dass die Regeln des \Go{de-2-6-6-s1}{§ 1} zur Bildung der Correspondenzgleichung immer nur auf ein in der Gestalt (2) darstellbares \(\Phi'\) zu führen vermögen. Es könnte ja vielmehr sein, dass wir auf ganz anderem Wege für unsere Correspondenz samt jenen \(\delta+\delta'\) Zusatzpunkten eine Darstellung vermöge einer Form \(\Phi'(x_i | y_i)\) erhalten könnten, welche eben nicht die Ausdrucksweise (2) gestattet. Wir müssen demnach hier etwas weiter ausholen und wählen zuvörderst, einer sehr gewöhnlichen Operationsweise der Theorie der ternären Formen auf algebraischen Curven folgend, unter allen von \(\Phi\) aus in der Gestalt (2) erreichbaren Formen eine ganz bestimmte aus\Fn{Siehe wegen des Folgenden die bezügliche Entwicklung in der \Go{de-f-II-668}{p. 668} genannten Dissertation von \Name{Fiedler}. Die betreffenden Überlegungen sind übrigens genau der Deductionsweise nachgebildet, welche Hr. \Name{Nöther} beim Beweise seines bekannten Fundamentalsatzes der ternären Algebra angewandt hat (cf. Math. Ann. Bd. 7).}.

Bei dieser Untersuchung bemerken wir vorab, dass unser vorhin formulierter Satz ganz unabhängig von der Auswahl des Coordinatendreiecks \(x_i\) ist. Dieserhalb dürfen wir annehmen, dass die Ecke \(x_2=x_3=0\) \emph{nicht} auf der \(C_n\) gelegen ist. Dann aber wird sich die Gleichung der \(C_n\) in die Gestalt bringen lassen:
\[x_1^n=g(x_1, x_2, x_3), \tag{3}\]
wo rechter Hand \(x_1\) nicht mehr in \(n^{\text{ter}}\) Potenz vorkommt. Indem wir nun im Ausdruck \(\Phi\), sofern überhaupt \(\nu\geqq n\) ist, \(x_1^n\) irgendwo durch \(g(x_i)\) ersetzen, haben wir offenbar nach Art von (2) dem \(\Phi\) ein additives Glied angehängt, welches \(f\) als Factor enthält. Diese Operation des Ersatzes von \(x_1^n\) durch \(g(x_i)\) lässt sich nun öfter wiederholen, und wir können solcherweise von \(x_1\) alle höheren als \((n-1)^{\text{ten}}\) Potenzen zum Ausfall bringen. In gleicher Weise können wir auch von \(y_1\) alle \NFolio{II}{678}Potenzen mit einem Exponenten \(\geqq n\) entfernen. Wenn wir also vorübergehend (1) dann als \emph{Normalgestalt der Correspondenzgleichung} bezeichnen sollen, \emph{falls sich in \(\Phi\) von \(x_1\) und \(y_1\) höchstens die \((n-1)\) ersten Potenzen finden,} so ist evident, \emph{dass die beliebig aufgegriffene Correspondenzgleichung \(\Phi(x_i | y_i)=0\) entweder selbst schon die Normalgestalt besitzt\Fn{Dies tritt insonderheit stets dann ein, wenn zugleich \(\nu<n\) und \(\nu'<n\) ist.} oder doch vermöge der Regel \((2)\) in diese Gestalt überführbar ist.}

Jetzt aber gilt zweitens der Satz: \emph{Die linke Seite der Normalgestalt unserer Correspondenzgleichung ist bis auf einen constanten Factor eindeutig bestimmt.} Um diesen neuen Punkt unserer Deduction darzuthun, wollen wir der Bequemlichkeit halber nicht-homogene Schreibweise anwenden, indem wir setzen:
\[\frac{x_1}{x_3}=w, \quad \frac{x_2}{x_3}=z, \quad \frac{y_1}{y_3}=w', \quad \frac{y_2}{y_3}=z'. \tag{4}\]
Die Form \(\Phi\), welche die Normalgestalt darbiete, liefere dann die Function:
\[\Psi(w, z | w', z')=x_3^{-\nu}y_3^{-\nu'}\Phi(x_i | y_i), \tag{5}\]
welche letztere von zwei Stellen \((w, z)\) und \((w', z')\) der Fläche algebraisch abhängt. Für diese Function aber gilt die Entwicklung:
\[\Psi(w, z | w', z')=\sum_{\sigma, \tau}w^\sigma z^\tau g_{\sigma, \tau}(w', z'), \tag{6}\]
wobei für den ersten der Summationsbuchstaben, \(\sigma\), die Ungleichung \(0\leqq\sigma<n\) besteht; \(w\) und \(z\) sind endlich durch die irreducibele Relation \(f(w, z)=0\) verbunden, in welcher \(w\) bis auf die \(n^{\text{te}}\) Potenz ansteigt.

Man setze nun, es gäbe noch eine zweite Normalgestalt \(\Phi'\) für unsere Correspondenzgleichung, so wird die zugehörige Function:
\[\Psi'(w, z | w', z')=\sum_{\sigma, \tau}w^\sigma z^\tau g_{\sigma, \tau}'(w', z') \tag{7}\]
für \emph{jedes} besondere, in Übereinstimmung mit \(f=0\) gewählte, Wertsystem \(w'=w_0'\), \(z'=z_0'\) eine nur noch von dem einen Punkte \((w, z)\) abhängende algebraische Function der \(F_n\) darstellen, welche mit \(\Psi(w, z | w_0', z_0')\) in Bezug auf alle Null- und Unstetigkeitspunkte genau übereinstimmt. Die beiden Functionen:
\[\Psi(w, z | w_0', z_0'), \quad \Psi'(w, z | w_0', z_0')\]
sind demnach bis auf einen constanten Factor \(c\) mit einander identisch. Aber eine algebraische Function des durch \(f(w, z)=0\) definierten Gebildes \NFolio{II}{679}lässt sich als lineare ganze Function von \(w,\penalty300  w^2,\penalty300  \ldots,\penalty300  w^{n-1}\), mit rationalen Functionen von \(z\) als Coefficienten, bekanntlich nur in \emph{einer einzigen} Weise darstellen (cf. \Go{de-f-II-490}{p. 490}). Es folgt somit, dass für jede einzelne Combination \(\sigma\), \(\tau\) der \emph{Zahlwert} \(g_{\sigma, \tau}'(w_0', z_0')\) gleich dem mit jener Constanten \(c\) multiplicierten \emph{Zahlwerte} \(g_{\sigma, \tau}(w_0', z_0')\) ist. Da aber \(w_0'\), \(z_0'\) eine beliebige Lösung von \(f=0\) darstellten, so ist die Identität der algebraischen Function \(g_{\sigma, \tau}'(w, z)\) mit \(cg_{\sigma, \tau}(w, z)\) erwiesen. Nun finden sich in den Ausdrücken \(g'\), \(g\) (zufolge der Normalgestalt) von \(w\) nur die Potenzen \(w, \ldots, w^{n-1}\); es wird also geradezu der rationale \emph{Ausdruck} \(g_{\sigma, \tau}\) durch Multiplication mit \(c\) in den Ausdruck \(g_{\sigma, \tau}'\) übergehen.

Indem wir zur homogenen Schreibweise zurückgehen, ergiebt sich in der That der Ausdruck \(\Phi(x_i | y_i)\) in der Normalgestalt als bis auf einen Factor \(c\) eindeutig bestimmt. Da aber jede unserer Correspondenzgleichungen durch die Massnahme (2) in die Normalgestalt übergeführt werden konnte, so ist endlich erwiesen, \emph{dass nach einmal ausgewählten \(\delta+\delta'\) Zusatzpunkten jede mögliche Correspondenzgleichung aus einer unter ihnen nach der Regel \((2)\) ableitbar ist.} Speciell aber ergiebt sich: \emph{Ist \(\nu<n\) und zugleich \(\nu'<n\), so giebt es bis auf einen constanten Factor nur eine Form \(\Phi(x_i | y_i)\), welche, mit Null identisch gesetzt, unsere Correspondenz in bezeichneter Weise darstellt.}

\SecHead{\SecMark{2-6-6-s4}{§ 4. Auswahl der drei speciellen im folgenden zu behandelnden Classen von Modularcorrespondenzen}}{§ 4.}{Auswahl der drei speciellen im folgenden zu behandelnden Classen von Modularcorrespondenzen.}
Nach den voraufgehenden allgemeinen Entwicklungen wenden wir uns nunmehr zur algebraischen Darstellung einiger besonderen Modularcorrespondenzen. Dabei werden wir sogleich eine sehr weit gehende Beschränkung unserer Untersuchung eintreten lassen, indem wir erstlich behufs wirklicher Bildung der Correspondenzgleichungen immer die \emph{ternäre,} auf eine ebene \(C_n\) gegründete, Formentheorie benutzen wollen, während wir andererseits nur sogenannte \emph{Schnittsystem-Correspondenzen} aufnehmen mögen. Wir bezeichnen aber eine \(\alpha\)-\(\beta\)-deutige algebraische Correspondenz als eine Schnittsystem-Correspondenz, \emph{falls dieselbe durch eine einzelne Gleichung \(\Phi(x_i | y_i)=0\) der Dimensionen \(\frac{\alpha}{n}\) bez. \(\frac{\beta}{n}\) in den Variabelenreihen rein dargestellt werden kann.} Hierin liegt eine doppelte Beschränkung unseres Untersuchungsgebietes: Einmal nämlich muss \(w=0\) sein, \emph{d. h. wir haben unsere Beispiele unter den nullwertigen Correspondenzen auszusuchen;} sodann muss es möglich sein, \emph{ohne Zuhülfenahme irgend welcher \(\delta\) bez. \(\delta'\) Zusatzpunkte die Gleichung \(\Phi=0\)} \NFolio{II}{680}\emph{zu bilden.} Über diese beiden Gesichtspunkte haben wir sogleich ausführliche Discussionen anzustellen.

Wie man weiss, lässt sich das Polygon jeder Untergruppe \(\Gamma_\mu\) durch zweckmässige Auswahl zugehöriger Moduln auf eine ebene \(C_n\) eindeutig beziehen. Aber wir wissen, dass in keiner Weise bei allen Gruppen die erweiterte Transformation \(n^{\text{ter}}\) Ordnung zu \(\Phi(n)\)-\(\Phi(n)\)-deutigen Correspondenzen führt (unter \(\Phi(n)\) stets die Teilersumme von \(n\) verstanden). Indem wir vielmehr selbstverständlich sofort \(\Gamma_\mu\) als \emph{Congruenzgruppe} annehmen, möge sie überdies in der gesamten Modulgruppe \emph{ausgezeichnet} sein, damit wir von vornherein jenen mühsamen Untersuchungen über Reducibilität der Transformationsgleichungen aus dem Wege gehen, die uns früher (\Go{de-f-II-86}{p. 86} ff.) ausführlich beschäftigten.

Endlich aber wolle man bemerken, dass wir seiner Zeit bei den Modulargleichungen der Ikosaederirrationalität \(\zeta\) guten Vorteil aus gewissen \emph{invariantentheoretischen} Schlussweisen zogen, welche letztere auf dem Umstande basierten, dass \(\zeta\) sich gegenüber allen Modulsubstitutionen linear reproducierte. Wollen wir auch hier im ternären Gebiete derartige Hülfsmittel der Invariantentheorie in möglichst weitem Umfange zur Verwendung bringen, so müssen wir die Curve \(C_n\) so auswählen können, dass sie den \(\mu\) bezüglich \(\Gamma_\mu\) inäquivalenten Modulsubstitutionen gegenüber \(\mu\) \emph{Collineationen} in sich erfährt.

Und nun kennen wir überhaupt nur \emph{drei} Gruppen \(\Gamma_\mu\), welche die bis jetzt geforderten Eigenschaften in sich vereinen; es sind:

1) \emph{die Hauptcongruenzgruppe siebenter Stufe \(\Gamma_{168}\) mit dem Modulsystem der \(z_\alpha\),}

2) \emph{die ausgezeichnete \(\Gamma_{96}\) achter Stufe mit dem (nicht-homogen geschriebenen) System \(\sqrt[4]{\lambda}\), \(\sqrt[4]{1-\lambda}\),}

3) \emph{die ausgezeichnete \(\Gamma_{384}\) der sechzehnten Stufe mit dem Modulsystem \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1-\lambda}\).}

Auf diese drei Gruppen soll unsere Untersuchung somit eingeschränkt bleiben, wie wir ja schon in der Einleitung zum vorliegenden Kapitel andeuteten. Die zugehörigen Curven gehören für die Fälle 1), 2) der vierten, im Falle 3) der achten Ordnung an; ihre Gleichungen sind:

1) Für die \(\Gamma_{168}\):
\[z_1^3z_4+z_4^3z_2+z_2^3z_1=0; \tag{1}\]

2) für die \(\Gamma_{96}\):
\[z_1^4+z_2^4+z_3^4=0, \tag{2}\]
wo:
\[\sqrt[4]{\lambda}:\sqrt[4]{1-\lambda}:\frac{1+i}{\sqrt{2}}=z_1:z_2:z_3; \tag{3}\]

\NFolio{II}{681}3) für die \(\Gamma_{384}\):
\[z_1^8+z_2^8+z_3^8=0, \tag{4}\]
wobei gesetzt ist:
\[\sqrt[8]{\lambda}:\sqrt[8]{1-\lambda}:e^{\frac{\pi i}{8}}=z_1:z_2:z_3. \tag{5}\]
Die Gestalt der Collineationsgruppe der Curve (1) ist uns von früher her sehr bekannt (vergl. z. B. I \Go{de-f-I-705}{p. 705}); die Collineationsgruppen \(G_{96}\) und \(G_{384}\) sind aus den Gleichungsformen (2) und (4) unmittelbar ableitbar und die Zuordnung der ternären Substitutionen zu den Modulsubstitutionen entspringt leicht aus dem Verhalten von \(\lambda\) gegenüber den Erzeugenden \(S\) und \(T\)\Fn{Cf. \Name{Fiedler}, l. c. pag. 20 u. f.}. Die Entwicklungen der vorangehenden Paragraphen aber finden auf unsere Curven \(C_4\), \(C_4\), \(C_8\) deshalb ohne weiteres Anwendung, \emph{weil letztere sämtlich singularitätenfrei sind.} Dass dies aber der Fall ist, ergiebt sich aus dem Umstande, dass in allen drei Fällen die Gleichungen:
\[\frac{\partial f}{\partial z_1}=0, \quad \frac{\partial f}{\partial z_2}=0, \quad \frac{\partial f}{\partial z_3}=0\]
durch keinen Punkt \((z_i)\) zugleich erfüllt sein können.

Für alle principiellen Überlegungen benutzen wir, wie gleichfalls bereits in der Einleitung erwähnt, fortan die Curve \(C_4\) der \(\Gamma_{168}\) und geben die parallel gehenden Resultate für die \(\Gamma_{96}\) und \(\Gamma_{384}\) meist nur ohne Beweis an. Die ausführliche Behandlung der zur \(\Gamma_{96}\) und zur \(\Gamma_{384}\) gehörenden Correspondenzen findet man in der \Go{de-f-II-668}{p. 668} ausführlich genannten Arbeit von E. \Name{Fiedler}, die Untersuchung der Modularcorrespondenzen siebenter Stufe ist erst letzthin vom \Sp{Herausgeber} durchgeführt worden\Fn{Siehe darüber auch die vorläufige Notiz \emph{„Zur Theorie der Modularcorrespondenzen“} in den Göttinger Nachrichten vom 5. März 1892.}.

\SecHead{\SecMark{2-6-6-s5}{§ 5. Aussonderung der nullwertigen Correspondenzen bei den Gruppen Γ₁₆₈, Γ₉₆ und Γ₃₈₄}}{§ 5.}{Aussonderung der nullwertigen Correspondenzen bei den Gruppen \(\Gamma_{168}\), \(\Gamma_{96}\) und \(\Gamma_{384}\).}
Wir haben den Begriff der Schnittsystem-Correspondenzen vorhin so gefasst, dass dieselben stets nullwertig sein sollten. Es ist sonach unsere erste Aufgabe, für die einzelne der drei ausgewählten Gruppen \(\Gamma_\mu\) diejenigen Ordnungen \(n\) anzugeben, deren zugehörige Modularcorrespondenzen thatsächlich die Wertigkeit \(w=0\) aufweisen.

Indem wir mit der \(\Gamma_{168}\) siebenter Stufe beginnen, werden wir nach \Go{de-f-II-606}{p. 606} jedenfalls \emph{für alle quadratischen Nichtreste \(n\)} von 7 mit nullwertigen Modularcorrespondenzen zu thun haben. Bei den quadratischen \NFolio{II}{682}\emph{Resten \(n\)} ist aber die Bedingung für nullwertige Correspondenzen die, dass die ganze Zahl \(\psi_1(n)\), die wir \Go{de-f-II-583}{p. 583} durch die Formeln (5) und (6) definierten, mit Null identisch ist. Dies wird insbesondere stets dann der Fall sein, wenn für das vorgelegte \(n\) eine Darstellung:
\[4n=\xi^2+7\eta^2 \tag{1}\]
in ganzen Zahlen \(\xi\), \(\eta\) überhaupt nicht existiert, und wir wollen die Untersuchung soweit führen, dass wir die Reste \(n\) \emph{ohne} eine Darstellung (1) wirklich erschöpfend charakterisieren. Die hierzu nötige Überlegung, welche wir nur kurz angeben, ist übrigens ihren wesentlichen Punkten nach in den Elementen der Zahlentheorie wohlbekannt\Fn{Man vergl. z. B. \Name{Dirichlet-Dedekind}, \emph{Zahlentheorie} (3\textsuperscript{te} Aufl.) p. 143.}.

Man nehme erstlich an, dass für das vorgelegte \(n\) eine Darstellung (1) thatsächlich existiere, und benenne den grössten gemeinsamen Teiler der darstellenden Zahlen \(\xi\), \(\eta\) durch \(\tau\). Es wird dann \(4n\) offenbar durch \(\tau^2\) teilbar sein, und indem wir schreiben:
\[\xi=\xi_0\tau, \quad \eta=\eta_0\tau, \quad \text{folgt: } \frac{4n}{\tau^2}=\xi_0^2+7\eta_0^2. \tag{2}\]
Die Zahl \(\eta_0\) ist relativ prim gegen \(\frac{4n}{\tau^2}\) (weil sonst \(\tau\) nicht der grösste gemeinsame Teiler von \(\xi\), \(\eta\) wäre), und infolge dessen können wir schreiben:
\[-7\equiv\left(\frac{\xi_0}{\eta_0}\right)^2, \Mod{\frac{4n}{\tau^2}}, \tag{3}\]
so dass sich als erstes Resultat ergiebt: \emph{Soll eine Darstellung von \(4n\) in der Gestalt \((1)\) möglich sein, so muss wenigstens ein quadratischer Teiler \(\tau^2\) von \(4n\) existieren, für welchen \(-7\) quadratischer Rest von \(\frac{4n}{\tau^2}\) ist.}

Man nehme jetzt umgekehrt die hiermit formulierte Forderung als erfüllt an und wird dann eine ganze Zahl \(m\) angeben können, welche der Congruenz:
\[-7\equiv m^2, \Mod{\frac{4n}{\tau^2}} \tag{4}\]
genügt. Diese Zahl \(m\) wird man zudem als \emph{ungerade} annehmen dürfen; denn falls \(\frac{4n}{\tau^2}\) gerade ist, wird ja zufolge (4) sicher \(m\equiv 1\Mod{2}\) sein; ist hingegen \(\frac{4n}{\tau^2}\) ungerade, so darf man \(m\) mod. 2 beliebig wählen. Demnächst schreibe man die Congruenz (4) in die Gleichung um:
\[-7=m^2-l\cdot\frac{4n}{\tau^2}=m^2-4\frac{l}{\sigma^2}\cdot\frac{\sigma^2n}{\tau^2}, \tag{5}\]
wobei wir \(\sigma=1\) setzen, falls bereits \(n\) durch \(\tau^2\) teilbar ist, während \NFolio{II}{683}sonst \(\sigma=2\) sein soll. Im letzteren Falle ist \(\tau\) notwendig gerade, und \(\frac{4n}{\tau^2}\) ist entweder ungerade oder das Doppelte einer ungeraden Zahl; eben deshalb wird für \(\sigma=2\) zufolge \(m\equiv 1\Mod{2}\) die Zahl \(l\) durch 4 teilbar sein. In jedem Falle haben wir sonach in:
\[(P, Q, R)=\left(\frac{l}{\sigma^2}, m, \frac{\sigma^2n}{\tau^2}\right) \tag{6}\]
eine \emph{ganzzahlige binäre quadratische Form der Determinante \(D=-7\)} gewonnen.

Von hier aus ist es nun leicht einzusehen, dass die Bedingung, \(-7\) sei Rest von \(4n\tau^{-2}\), auch hinreichend für die Existenz einer Darstellung (1) ist. Man erinnere sich nämlich, dass es nur \emph{eine} Classe von Formen \((P, Q, R)\) der Determinante \(D=-7\) giebt. Dieserhalb wird die in Gleichung (6) vorliegende Form mit der reducierten Form \((1, 1, 2)\) äquivalent sein, und es giebt insbesondere zwei ganze Zahlen \(x\), \(y\), welche der Bedingung genügen:
\[\frac{\sigma^2n}{\tau^2}=x^2+xy+2y^2. \tag{7}\]
Setzt man daraufhin:
\[2x+y=\xi_0, \quad y=\eta_0, \quad \frac{\xi_0\tau}{\sigma}=\xi, \quad \frac{\eta_0\tau}{\sigma}=\eta,\]
so genügen die beiden ganzen Zahlen \(\xi\), \(\eta\) thatsächlich der Bedingung (1). Wir haben somit das Resultat gewonnen: \emph{Stets und nur dann wird es wenigstens eine Darstellung \((1)\) geben, wenn ein solcher quadratischer Teiler \(\tau^2\) von \(4n\) existiert, dass \(-7\) quadratischer Rest von \(4n\tau^{-2}\) ist.}

Der letzteren Bedingung können wir aber noch einen einfacheren arithmetischen Ausdruck verleihen. Wir zerlegen zu diesem Ende \(n\) in seine Primfactoren \(n=q_1^{\nu_1}q_2^{\nu_2}\ldots\) und bringen dann ein paar Sätze aus der Theorie der quadratischen Reste in Anwendung. Verstehen wir unter \(q\) einen Primfactor von \(n\) der Gestalt:
\[q=7h+3\text{ oder }=7h+5\text{ oder }=7h+6, \tag{8}\]
so wird erstlich zufolge des Reciprocitätsgesetzes:
\[\left(\frac{-7}{q}\right)=\left(\frac{q}{7}\right)=-1\]
sein. Die höchste in \(n\) eingehende Potenz \(q^\nu\) von \(q\) wird demnach im quadratischen Teiler \(\tau^2\) von \(4n\) enthalten sein müssen, weil sonst \(q\) noch in \(4n\tau^{-2}\) enthalten wäre, worauf alsdann \(-7\) nicht quadratischer Rest von \(4n\tau^{-2}\) sein könnte. Der Exponent \(\nu\) von \(q\) muss demgemäss eine gerade Zahl sein. Trifft die somit formulierte Bedingung \NFolio{II}{684}für alle jene Primfactoren von \(n\) ein, die eine der Gestalten (8) haben, so wird man \(\tau^2\) so wählen können, dass die ganze Zahl \(4n\tau^{-2}\) nur noch quadratische \emph{Reste \(q\)} von 7 zu Primteilern hat. Dann aber wird wiederum nach bekannten Sätzen aus der Theorie der quadratischen Reste \(-7\) Rest von \(4n\tau^{-2}\) sein\Fn{Siehe \Name{Dirichlet-Dedekind}, l. c. pag. 87.}.

Indem wir dieses Ergebnis benutzen bez. umkehren, erhalten wir als Antwort auf die eingangs aufgeworfene Frage: \emph{Wir haben nullwertige Modularcorrespondenzen siebenter Stufe \(n^{\text{ter}}\) Ordnung}

1) \emph{für alle quadratischen Nichtreste \(n\),}

2) \emph{für alle diejenigen quadratischen Reste \(n\), in denen wenigstens \Sp{eine} mod. \(7\) mit \(3\) oder \(5\) oder \(6\) congruente Primzahl \(q\) in \Sp{ungerader} (höchster) Potenz enthalten ist.}

Analog, aber noch einfacher gestaltet sich die gleiche Untersuchung für den Fall der \(\Gamma_{96}\), wo die in Betracht kommende Entwicklungsfunction \(\chi(n)\) durch die Formeln (11) und (12) \Go{de-f-II-591}{p. 591} definiert ist. Die Ordnung \(n\) ist jetzt ungerade, und es gilt zu entscheiden wann Darstellungen \(n=\xi^2+4\eta^2\) nicht möglich sind. Dabei kommt uns wieder zu statten, dass es für die Determinante \(D=-4\) nur \emph{eine} Formclasse giebt (cf. I \Go{de-f-I-249}{p. 249}), und wir finden leicht das Resultat: \emph{Die zur \(n^{\text{ten}}\) Ordnung gehörenden Modularcorrespondenzen der \(\Gamma_{96}\) sind nullwertig, falls wenigstens eine Primzahl der Gestalt \((4h+3)\) existiert, deren höchste in \(n\) aufgehende Potenz einen ungeraden Exponenten aufweist.}

Es soll auch noch das Resultat angeführt werden, welches Hr. Fiedler im dritten Kapitel seiner gen. Abhandlung für die Gruppe \(\Gamma_{384}\) durch ausführliche Darlegung bewiesen hat. Reduciert man in
\[n=q_1^{\nu_1}\cdot q_2^{\nu_2}\cdot q_3^{\nu_3}\cdots\]
alle Exponenten \(\nu\) modulo 2 auf ihre kleinsten, nicht negativen Reste, so möge dabei \(n\) in \(n_0\) übergehen, eine Zahl, die dann quadratische Teiler \(>1\) nicht mehr aufweist. Da \(n\) ungerade ist, so werden sich die Primfactoren von \(n\) oder \(n_0\) mod. 8 auf die vier Zahlclassen 1, 3, 5, 7 verteilen, und es mögen die in diese vier Classen entfallenden Anzahlen von Primfactoren der Zahl \(n_0\) bez. durch \(a\), \(b\), \(c\), \(d\) bezeichnet sein. \emph{Man hat alsdann nullwertige Correspondenzen:}
\[\begin{aligned} &\text{\emph{bei} }n=8h+1, \text{ \emph{falls} }c+d>0, b+d>0, \\ &\text{\emph{bei} }n=8h+3, \text{ \emph{falls} }c+d>0, \\ &\text{\emph{bei} }n=8h+5, \text{ \emph{falls} }b+d>0, \end{aligned}\]
\emph{während bei \(n=8h+7\) stets nullwertige Correspondenzen vorliegen.}

\NFolio{II}{685}Die vorstehenden Erörterungen bezogen sich durchweg auf \emph{erweiterte} Transformation \(n^{\text{ter}}\) Ordnung; die Correspondenzen, für welche unsere Angaben gelten, sind sonach stets dann reducibel, wenn \(n\) quadratische Teiler \(>1\) aufweist. Man kann fragen, was sich über die Wertigkeit der \emph{irreducibelen} Correspondenzen \(n^{\text{ter}}\) Ordnung aussagen lässt, wenn jene reducibele Correspondenz zufolge der voraufgehend entwickelten Regeln nullwertig ist. Aber es waren die für das Auftreten nullwertiger Correspondenzen an die Zahl \(n\) zu stellenden Bedingungen ganz unabhängig von etwaigen quadratischen Factoren des \(n\). War demnach die reducibele Correspondenz \(n^{\text{ter}}\) Ordnung nullwertig, so muss das gleiche von den „reducibelen“ Correspondenzen \emph{aller} Ordnungen \(\frac{n}{\tau^2}\) gelten, wo \(\tau^2\) die quadratischen Teiler von \(n\) durchläuft. Es folgt hieraus leicht, \emph{dass beim einzelnen \(n\) mit den reducibelen Modularcorrespondenzen immer auch die irreducibelen nullwertig sind.}

\SecHead{\SecMark{2-6-6-s6}{§ 6. Allgemeines über Schnittsystem-Correspondenzen. Aussonderung derselben bei den Curven C₄ und C₈ der Gruppen Γ₉₆, Γ₃₈₄}}{§ 6.}{Allgemeines über Schnittsystem-Correspondenzen. Aussonderung derselben bei den Curven \(C_4\) und \(C_8\) der Gruppen \(\Gamma_{96}\), \(\Gamma_{384}\).}
Unter den nullwertigen Correspondenzen haben wir jetzt zweitens diejenigen auszusondern, welche auf den drei Curven des \Go{de-2-6-6-s4}{§ 4} im Sinne von \Go{de-f-II-679}{p. 679} Schnittsystem-Correspondenzen sind. Hierbei ist eine wichtige Bemerkung vorauszuschicken: \emph{Während die Wertigkeit eine von rationaler Transformation ganz unabhängige Eigenschaft einer Correspondenz ist, hängt es selbstverständlich durchaus von der particulären Auswahl der Curve \(C_m\) ab, ob auf derselben die einzelne nullwertige Correspondenz eine Schnittsystem-Correspondenz wird oder nicht.} Das Beispiel der \(\Gamma_{168}\) bestätige dies, indem wir einmal \(n=3\) sodann \(n=5\) nehmen; im ersten Falle haben wir eine 4-4-deutige, im letzteren eine 6-6-deutige Correspondenz, und beide Male liegt die Wertigkeit \(w=0\) vor. Bei der \(\Gamma_{168}\) hatten wir nun neben der \(C_4\) der \(z_\alpha\) noch die Curve \(C_6\) der \(\mathsf{A}_\alpha\) kennen gelernt; es wird aber die Correspondenz für \(n=3\) nur dann eine Schnittsystem-Correspondenz, falls wir die ebene \(C_4\) zu Grunde legen, und entsprechend liefert der fünfte Grad für die Raumcurve \(C_6\) eine Schnittsystem-Correspondenz. Die betreffenden Gleichungen nehmen unter zweckmässiger Auswahl der Schemata die folgenden besonders einfachen Formen an:
\[\begin{aligned} n&=3, \quad y_1z_1+y_2z_2+y_4z_4=0, \\ n&=5, \quad \mathsf{B}_0\mathsf{A}_0+\mathsf{B}_1\mathsf{A}_1+\mathsf{B}_2\mathsf{A}_2+\mathsf{B}_4\mathsf{A}_4=0, \end{aligned}\]
wie wir hier ohne Beweis anführen. Dass aber die 4-4-deutige Correspondenz auf der \(C_6\) keine Schnittsystem-Correspondenz sein kann, \NFolio{II}{686}und ebenfalls nicht die 6-6-deutige Correspondenz auf der \(C_4\), versteht sich von selbst. Aus den eben mitgeteilten Formeln kann man übrigens nach I \Go{de-f-I-731}{p. 731} schliessen, dass die Correspondenzgleichung für \(n=3\) auf der \(C_6\) die Dimensionen \(\nu=\nu'=2\) in den \(\mathsf{A}_i\) und \(\mathsf{B}_i\) darbieten wird, während andrerseits die einfachste Correspondenzgleichung für \(n=5\) auf der \(C_4\) nach den nämlichen Formeln die Dimension 3 in den \(z\) wie den \(y\) besitzt.

Nach diesen vorläufigen Bemerkungen kehren wir zu den drei Curven \(C_4\), \(C_4\), \(C_8\) unserer drei Gruppen \(\Gamma_\mu\) zurück und haben hier den Satz: \emph{Ist beim einzelnen \(n\) auf der \(C_m\) eine unter den \(\mu\) zugehörigen Modularcorrespondenzen eine Schnittsystem-Correspondenz, so sind es gleich alle \(\mu\);} denn sie alle entstehen aus einer unter ihnen dadurch, dass man bei unveränderter einen Variabelenreihe auf die andere alle \(\mu\) ternären Substitutionen der zugehörigen \(G_\mu\) ausübt. Bei Inversion geht aber die einzelne unserer Correspondenzen stets in eine der \(\mu\) gleichberechtigten über: \emph{Haben wir also eine Schnittsystem-Correspondenz für laufende Coordinaten \(x\), so auch für \(y\).} Nehmen wir Beides zusammen, so folgt aus den Regeln der \Go{de-2-6-6-s2}{§§ 2} und 3: \emph{Bei einer nullwertigen Ordnung \(n\) haben wir auf der \(C_m\) stets und nur dann mit Schnittsystem-Correspondenzen zu thun, falls es für \Sp{einen} Punkt \(z\) der \(C_m\) gelingt, die \(\Phi(n)\) correspondierenden Punkte durch eine Curve der Ordnung \(\frac{1}{m}\Phi(n)\) auf der \(C_m\) auszuschneiden.} Bei diesen \(\Phi(n)\) der particulären Stelle \(z_i\) correspondierenden Punkten der \(C_m\) dürfen wir aber nach dem, was voraufgeht, das Schema der Transformation \(n^{\text{ter}}\) Ordnung beliebig auswählen.

Wir führen nun die Untersuchung zuvörderst für die Curven \(C_4\) und \(C_8\) der \(\Gamma_{96}\) und \(\Gamma_{384}\) zu Ende und wählen hier als particuläre Punkte \(z\) unter Rückgang auf die ursprünglichen Polygone deren Spitzen \(\omega=i\infty\). Die \(\Phi(n)\) zugeordneten Punkte sind für beliebiges \(\omega\), wenn wir das schon \Go{de-f-II-607}{p. 607} gebrauchte Schema benutzen sollen, bei unseren Gruppen \(\Gamma_{96}\), \(\Gamma_{384}\) bez. gegeben durch:
\[\omega'=\frac{A\omega+8B}{D}, \quad \omega'=\frac{A\omega+16B}{D}. \tag{1}\]
\emph{Für \(\omega=i\infty\) kommen somit sowohl bei der \(C_4\) wie bei der \(C_8\) sämtliche \(\Phi(n)\) zugeordnete Punkte an eben jener Stelle \(\omega=i\infty\) zur Coincidenz.}

Nun sind bei der Werteverteilung von \(\sqrt[4]{\lambda}\), \(\sqrt[4]{1-\lambda}\) auf der \(C_4\) der \(\Gamma_{96}\) der Spitze \(\omega=i\infty\) die Coordinaten zugeordnet:
\[z_1:z_2:z_3=\frac{1+i}{\sqrt{2}}:1:0,\] \NFolio{II}{687}und die in diesem Punkte an die \(C_4\) zu legende Tangente ist durch
\[z_1-\frac{1+i}{\sqrt{2}}z_2=0\]
gegeben. Dieselbe schneidet die \(C_4\), wie man leicht feststellen wird, in \emph{vier} zusammenfallenden Punkten. Man bemerke auf der anderen Seite, dass die Teilersumme \(\Phi(n)\) für die Ordnungen \(n\) mit nullwertigen Correspondenzen stets durch 4 teilbar ist. Man braucht, um dies zu sehen, nur auf die Formel (6) \Go{de-f-II-47}{p. 47} zurückzugehen, wobei in Betracht kommt, dass alle Zahlen \(\frac{n}{\tau^2}\) wenigstens \emph{einen} Primfactor der Gestalt \(q=4h+3\) aufweisen. --- Indem wir zusammenfassen, werden in allen bei uns vorliegenden Fällen die \(\Phi(n)\) der Stelle \(\omega=i\infty\) auf der \(C_4\) correspondierenden Punkte \(y\) thatsächlich rein ausgeschnitten, nämlich durch die Curve \(\left(y_1-\frac{1+i}{\sqrt{2}}y_2\right)^{\frac{1}{4}\Phi(n)}\) der Ordnung \(\frac{1}{4}\Phi(n)\).

Bei der zur Gruppe \(\Gamma_{384}\) gehörenden Curve \(C_8\) treffen wir auf ganz ähnliche Verhältnisse. Hier entspricht der Spitze \(\omega=i\infty\) ein Punkt \(z\) unserer Curve achter Ordnung, dessen Tangente, \(z_1-e^{\frac{\pi i}{8}}z_2=0\), die Curve in acht consecutiven Punkten schneidet. Auf der anderen Seite geht aus den am Schlusse des vorigen Paragraphen gewonnenen Bedingungen der Wertigkeit \(w=0\) hervor, dass bei den für uns in Betracht kommenden \(n\) stets \(\Phi(n)\) durch 8 teilbar ist (cf. \Name{Fiedler} l. c. p. 66). Fassen wir also gleich als Schlussresultat zusammen: \emph{Alle im vorigen Paragraphen für die Gruppen \(\Gamma_{96}\) und \(\Gamma_{384}\) angegebenen nullwertigen Modularcorrespondenzen erweisen sich auf den Curven \(C_4\) bez. \(C_8\) als Schnittsystem-Correspondenzen.}

\SecHead{\SecMark{2-6-6-s7}{§ 7. Aussonderung der Schnittsystem-Correspondenzen bei der C₄ der Gruppe Γ₁₆₈}}{§ 7.}{Aussonderung der Schnittsystem-Correspondenzen bei der \(C_4\) der Gruppe \(\Gamma_{168}\).}
Etwas umständlicher gestaltet sich die Behandlung der Frage, wann sich eine nullwertige Correspondenz siebenter Stufe auf der \(C_4\) der \(z_\alpha\) als Schnittsystem-Correspondenz darstellen lässt. Als Repräsentantensystem werden wir, wie sonst stets, dasjenige vom Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) bevorzugen, welches hier gegeben ist durch:
\[\omega'=V_D\left(\frac{A\omega+7B}{D}\right), \quad V_D\equiv\begin{pmatrix} D, & 0 \\ 0, & D^{-1} \end{pmatrix}\Mod{7}. \tag{1}\]
Nehmen wir nun wieder als particulären Punkt \(z\) die Spitze \(\omega=i\infty\), so werden sich ersichtlich die \(\Phi(n)\) correspondierenden Punkte auf jene \NFolio{II}{688}drei Stellen \(c\) der Curve vierter Ordnung verteilen, welche in dem Bilde des reellen Curvenzuges (I \Go{de-f-I-702}{p. 702}, \Go{de-fig-1-103}{Fig. 103}) die drei Ecken des Coordinatendreiecks der \(z_\alpha\) abgeben. Diese drei Punkte wurden in der citierten Figur \(c_1\), \(c_3\), \(c_5\) genannt, und es wird \(V_D(i\infty)\) den ersten, zweiten oder dritten dieser Punkte ergeben, je nachdem
\[D\equiv\pm 1, \quad \equiv\pm 2\quad\text{ oder endlich }\equiv\pm 4\Mod{7}\]
ist. Verstehen wir hiernach unter \(\varphi_\nu(n)\) die Summe aller Teiler von \(n\), welche \(\equiv\pm\nu\) modulo 7 sind, so ergiebt sich: \emph{Die \(\Phi(n)=\varphi_1+\varphi_2+\varphi_4\) der Stelle \(c_1\) correspondierenden Punkte der Curve vierter Ordnung verteilen sich auf die Stellen \(c_1\), \(c_3\), \(c_5\); und zwar entfallen auf \(c_1\) im ganzen \(\varphi_1\), auf \(c_3\) ebenso \(\varphi_2\), auf \(c_5\) endlich \(\varphi_4\) Punkte.}

Als erste Bedingung für das Eintreten einer Schnittsystem-Correspondenz haben wir jedenfalls anzugeben:
\[\Phi(n)\equiv 0\Mod{4}, \tag{2}\]
worauf wir
\[\Phi(n)=4\sigma \tag{3}\]
setzen. Nun aber ist weiter die Frage nach der Existenz einer ganzen Form \(g(z_\alpha)\) der \(\sigma^{\text{ten}}\) Dimension zu discutieren, die, gleich Null gesetzt, auf der \(C_4\) die drei Punkte \(c_1\), \(c_3\), \(c_5\) bez. in den richtigen Multiplicitäten \(\varphi_1\), \(\varphi_2\), \(\varphi_4\) ausschneidet.

Man nehme eine derartige ganze Form \(g(z_\alpha)\) zuvörderst als existierend an und bilde, unter Aufnahme einer gleich näher zu bestimmenden ganzen Zahl \(\varkappa\), von \(g(z_\alpha)\) aus die algebraische \emph{Function:}
\[F(z_\alpha)=z_1^{\varphi_4-2\varkappa-\sigma}z_2^{3\varkappa-\varphi_4}z_4^{-\varkappa}\cdot g(z_\alpha). \tag{4}\]
Da die Coordinatenaxen \(z_\alpha=0\) die Curve vierter Ordnung ausschliesslich in den Punkten \(c_1\), \(c_3\), \(c_5\) treffen, so wird auch die Function \(F\) höchstens an diesen Stellen verschwinden oder unendlich werden können. Aber man zählt sofort ab, dass \(F\) im Punkte \(c_5\) endlich und von Null verschieden ist, während bei \(c_3\) ein Nullpunkt der Ordnung:
\[k=\varphi_2-2\varphi_4-\sigma+7\varkappa, \tag{5}\]
bei \(c_1\) endlich ein Unstetigkeitspunkt eben dieser Ordnung liegt\Fn{Dabei ist natürlich unter einem Nullpunkte der negativen Ordnung \(-\nu\) ein Unstetigkeitspunkt der \(\nu^{\text{ten}}\) Ordnung gemeint.}.

Man verfüge jetzt über die ganze Zahl \(\varkappa\) in der Art, dass \(k\) eine Zahl aus der Reihe \(k=0,\penalty300  \pm 1,\penalty300  \pm 2,\penalty300  \pm 3\) wird, und bemerke übrigens, dass \(F\) eine \(|k|\)-wertige algebraische Function unseres Gebildes vom Geschlechte \(p=3\) ist, unter \(|k|\) den absoluten Betrag von \(k\) verstanden. \NFolio{II}{689}Da aber unser Gebilde \(p=3\) nicht hyperelliptisch ist, so kann \(k=\pm 1, \pm 2\) nicht vorkommen. \emph{Drei}wertige algebraische Functionen giebt es freilich; dieselben sind aber nach I \Go{de-f-I-554}{p. 554} Specialfunctionen und werden durch solche \(z_\alpha\)-Quotienten darzustellen sein, dass Zähler und Nenner, für sich gleich Null gesetzt, in der Ebene der \(C_4\) zwei Gerade darstellen, die sich auf der \(C_4\) schneiden. Da ist nun bei der charakterisierten Lage der Null- und Unstetigkeitspunkte von \(F\) geometrisch evident, dass wir diese Function nicht als Quotient zweier linearen Verbindungen der \(z\) darstellen können; es bleibt somit nur noch die eine Möglichkeit \(k=0\). Setzen wir aber in (5) das hiermit erhaltene Resultat \(k=0\) ein und benutzen für \(\sigma\) zugleich seinen Ausdruck (3), so kommt, wenn wir auch die Congruenz (2) nochmals aufnehmen sollen, \emph{als notwendige Bedingungen für die Existenz der Form \(g(z_\alpha)\) und damit als notwendige Bedingungen für den Eintritt einer Schnittsystem-Correspondenz bei der Ordnung \(n\):}
\[\begin{gathered} \varphi_1(n)+\varphi_2(n)+\varphi_4(n)\equiv 0, \Mod{4}, \\ \varphi_1(n)+4\varphi_2(n)+2\varphi_4(n)\equiv 0, \Mod{7}. \end{gathered} \tag{6}\]

Aber die hiermit aufgeschriebenen Bedingungen sind für das Auftreten der Schnittsystem-Correspondenzen auch bereits hinreichend. Wir werden nämlich, wenn die Congruenzen (6) bestehen, \(\varkappa\) aus:
\[28\varkappa=\varphi_1-3\varphi_2+9\varphi_4 \tag{7}\]
als \emph{ganze} Zahl berechnen und mögen daraufhin:
\[g(z_\alpha)=z_1^{2\varkappa+\sigma+\varphi_4}z_2^{\varphi_4-3\varkappa}z_4^{\varkappa}\text{\Sic{k334}} \tag{8}\]
nach Massgabe von (4) ansetzen. Damit haben wir eine (vielleicht noch nicht ganze) rationale Verbindung \(\sigma^{\text{ter}}\) Dimension der \(z_\alpha\) gebildet, welche auf der \(C_4\) nirgends unendlich wird und nur an den drei Stellen \(c_1\), \(c_3\), \(c_5\) jeweils in der richtigen Multiplicität verschwindet. Als \emph{ganze Form} auf der singularitätenfreien \(C_4\) muss sich aber der in (8) gegebene rationale Ausdruck \(g(z_\alpha)\) nötigenfalls mit Hülfe der Curvengleichung \(f(z_\alpha)=0\) auch als \emph{ganze rationale} Verbindung der \(z_\alpha\) schreiben lassen (cf. pg. 501). Also das Resultat: \emph{Eine nullwertige Modularcorrespondenz siebenter Stufe ist auf der \(C_4\) stets und nur dann als Schnittsystem-Correspondenz darstellbar, wenn ihre Ordnung \(n\) die beiden Bedingungen \((6)\) befriedigt.} Die niedersten Ordnungen \(n\), bei denen wir mit Schnittsystem-Correspondenzen zu thun haben, sind daraufhin die folgenden:
\[n=3, 6, 12, 15, 19, 24, 27, 30, 31, 33, 38, \cdots \tag{9}\]
Insbesondere für Primzahltransformation \(n=q\) haben wir stets und \NFolio{II}{690}nur dann Schnittsystem-Correspondenzen, wenn \(q\) eine der Gestalten:
\[q=28h+3, \quad 28h+19, \quad 28h+27\]
aufweist.

Häufig tritt in dem durch (8) gegebenen Ausdrucke \(g(z_\alpha)\) bei einer der Grössen \(z_\alpha\) noch ein negativer Exponent auf; die Ordnungen \(n=19\) oder \(n=31\) liefern hierzu Beispiele. Mit Hülfe der Gleichung \(f(z_\alpha)=0\) lassen sich diese Ausdrücke dann aber, wie wir bereits andeuteten, stets vermöge elementarer Rechnung in \emph{ganze} rationale Gestalt überführen; z. B. für die beiden genannten Ordnungen findet man so:
\[\begin{aligned} n&=19, \quad g(z_\alpha)=z_1^5+z_1^2z_2z_4^2-z_2^4z_4, \\ n&=31, \quad g(z_\alpha)=z_1^2z_2^4z_4^2-z_1z_2^2z_4^5+z_2^7z_4+z_4^8. \end{aligned} \tag{10}\]

\SecHead{\SecMark{2-6-6-s8}{§ 8. Invariantentheoretische Hülfsmittel zur Bildung der Correspondenzgleichungen}}{§ 8.}{Invariantentheoretische Hülfsmittel zur Bildung der Correspondenzgleichungen.}
Endlich noch eine letzte Vorbereitung für die Aufstellung der algebraischen Correspondenzgleichungen bei den drei oft genannten Curven:

Bei der Aufstellung der Modulargleichungen des Ikosaeders im vierten Kapitel des vierten Abschnitts erzielten wir durch Heranholung invariantentheoretischer Hülfsmittel eine nicht unwesentliche Abkürzung der Rechnung. Ähnlich liegen die Verhältnisse hier bei den von uns ausgesonderten Modularcorrespondenzen, nur dass natürlich gegen früher diejenigen Complicationen eintreten, welche im Fortgang von der binären zur ternären Invariantentheorie begründet sind.

Dass sich die allgemeinen Erörterungen von \Go{de-f-II-127}{p. 127} ff. hier sofort übertragen, wird man leicht überblicken. Haben wir bei einer unserer drei Gruppen \(\Gamma_\mu\) für die Ordnung \(n\) eine Schnittsystem-Correspondenz, die durch \(\Phi(z_i | y_i)=0\) auf der zugehörigen ebenen Curve dargestellt ist, so werden wir zu allen \(\mu\) Correspondenzen dieser Ordnung etwa dadurch gelangen, dass wir bei stehendem \(y_i\) die \(z_i\) allen \(\mu\) inäquivalenten Substitutionen \(V\) unterwerfen. War aber \(R=\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) das gerade zu Grunde gelegte Schema und wendet man auf die \(z_i\) und \(y_i\) bez. simultan die Substitutionen \(V\) und \(V'\equiv RVR^{-1}\) an, so wird dadurch unsere anfänglich ausgewählte Correspondenz in sich selbst transformiert. Wollen wir demnach, wie früher, die Vereinigung von \(V\) und \(V'\) als eine \emph{Simultan-Substitution} bezeichnen, so existiert \emph{eine ganze Gruppe \(G_\mu\) von \(\mu\) Simultan-Substitutionen der durch \(\Phi(z_i | y_i)=0\) dargestellten Modularcorrespondenz in sich.}

\NFolio{II}{691}Aber die Verwendung dieses Ergebnisses erfordert hier im Gebiete der ternären Invariantentheorie noch eine Zwischenbetrachtung. Indem wir nämlich auf \(\Phi(z_i | y_i)\) die biternäre Substitution \((V, V')\) ausüben, wird im allgemeinen \(\Phi(z_i | y_i)\) nicht direct in sich selbst übergehen, vielmehr eine andere Gestalt \(\Phi'(z_i | y_i)\) annehmen (die natürlich gleichfalls geeignet ist, gleich Null gesetzt unsere Schnittsystem-Correspondenz darzustellen). Hier werden nun die Entwicklungen aus \Go{de-2-6-6-s3}{§ 3} fundamental; denn es ergiebt sich aus denselben, dass die Identität bestehen muss:
\[\Phi'(z_i | y_i)=c\cdot\Phi(z_i | y_i)+f(z_i)\cdot\gamma_1(z_i | y_i)+f(y_i)\cdot\gamma_2(z_i | y_i). \tag{1}\]

Wie wir dieselbe für unsere Zwecke verwenden wollen, zeigen wir am Beispiele der \(\Gamma_{168}\). Die \(G_{168}\) der Simultan-Substitutionen lässt sich aus zwei Operationen \(S\), \(T\) bez. der Perioden 7 und 2 erzeugen, die zudem bekanntermassen die Bedingung \((ST)^3=1\) befriedigen. Bei der Substitution \(S\) ist der in (2\Sic{k335}) gemeinte Factor \(c\) notwendig eine 7\textsuperscript{te} Einheitswurzel, für \(T\) aber eine 2\textsuperscript{te}. Das Product beider Einheitswurzeln muss aber eine ebensolche \emph{dritten} Grades vorstellen, und darum sind die zu \(S\) und \(T\) gehörenden Coefficienten \(c\) einfach \(=1\); demgemäss sind für die gesamte \(G_{168}\) die Coefficienten \(c\) mit 1 identisch. Wenn wir demnach jetzt alle 168 aus \(\Phi\) durch die Substitutionen \((V, V')\) hervorgehenden Ausdrücke zusammenaddieren, so wird eine Summe der Gestalt:
\[168\Phi(z_i | y_i)+f(z_i)\cdot\gamma_1'(z_i | y_i)+f(y_i)\cdot\gamma_2'(z_i | y_i) \tag{2}\]
entspringen, die, gleich Null gesetzt, unsere Schnittsystem-Correspondenz ebenso gut darstellt wie \(\Phi(z_i | y_i)=0\). Nennen wir aber den Ausdruck (2) jetzt gleich selbst wieder \(\Phi(z_i | y_i)\), \emph{so haben wir damit eine biternäre Form erreicht, welche bei \Sp{allen} \(168\) Substitutionen \((V, V')\) genau in sich selbst übergeht, die also eine absolute Invariante der Gruppe \(G_{168}\) der Simultan-Substitutionen vorstellt.}~---

Indem wir auch weiter noch bei der \(\Gamma_{168}\) verweilen, werden wir zur Verwertung dieses Resultates eine besondere Untersuchung darüber anstellen müssen, auf wieviel wesentlich verschiedene Arten die Gruppe \(G_{168}\) isomorph auf sich selbst bezogen werden kann, um solchergestalt alle möglichen Zuordnungen \(V\), \(V'\) zu Simultan-Substitutionen zu gewinnen. Hier gestalten sich nun die Verhältnisse aufs neue gerade so wie bei \(n=5\)\Sic{k407} (cf. \Go{de-f-II-135}{p. 135}), so dass es genügen wird, kurz das Resultat anzugeben: \emph{Es giebt überhaupt nur zwei im Sinne von p. \(134\)} ff. \emph{wesentlich verschiedene Arten, die \(G_{168}\) isomorph auf sich selbst zu beziehen.} An erster Stelle nennen wir den Fall der \emph{Cogredienz,} wo \NFolio{II}{692}jede Substitution \(V\) sich selbst zugeordnet ist; er liegt für die quadratischen \emph{Reste \(n\)} von 7 vor, wenn wir uns des Schemas \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) bedienen wollen. Zweitens folgt der Fall der \emph{Contragredienz,} bei welchem den Substitutionen \(S\) und \(T\) bez. \(S^{-1}\) und \(T\) zugeordnet sind; dieser Fall kommt für die quadratischen \emph{Nichtreste \(n\)} von 7 beim Gebrauche des Schemas \(\begin{pmatrix} \sqrt{-n}, & 0 \\ 0, & -\sqrt{-n} \end{pmatrix}\) in Betracht. In beiden Fällen ist übrigens, wie man sofort bestätigt, die Correspondenz mit sich selbst invers. --- Von den particulären hierbei zu Grunde liegenden Schemen gelangt man dann zu den jedesmaligen 167 übrigen Correspondenzen durch Ausübung der ternären Substitutionen auf die eine Variabelenreihe.

Für die Gewinnung der biternären Formen \(\Phi(z_i | y_i)\) im Falle der Schnittsystem-Correspondenzen ist hiermit ein invariantentheoretischer Ansatz aufgestellt. Man hat, um völlig systematisch zu verfahren, sowohl im Falle der Cogredienz, wie in dem der Contragredienz vorab nach dem \emph{„vollen System“} biternärer Formen zu suchen, die den Charakter absoluter Invarianten gegenüber der \(G_{168}\) besitzen. In den Formen dieses Systems ist alsdann \(\Phi(z_i | y_i)\) als ganze rationale Verbindung derselben anzusetzen. Wir werden dies indessen nur an einer sehr beschränkten Zahl von Beispielen \(n\) thatsächlich durchführen; man vergleiche den folgenden Paragraphen.~---

Für die zu den Gruppen \(\Gamma_{96}\) und \(\Gamma_{384}\) gehörenden Curven \(C_4\) und \(C_8\) hat Hr. Fiedler (l. c., p. 74 ff.) bewiesen, dass auch dort die einzelne Schnittsystem-Correspondenz durch Nullsetzen einer Simultan-Invariante rein dargestellt werden kann. Die Anzahl der wesentlich verschiedenen isomorphen Beziehungen der Gruppe \(G_{384}\) auf sich selbst ist dabei \emph{vier} je nach dem Reste, welchen die ungerade Zahl \(n\) mod. 8 besitzt; insbesondere liegt für \(n=8h+1\) die Cogredienz, für \(n=8h+7\) die Contragredienz vor, während man die beiden übrigen Möglichkeiten \(n=8h\pm 5\) etwa als Fälle der Digredienz bezeichnen wird. Bei der \(G_{96}\) hat man wieder nur die \emph{zwei} Fälle der Cogredienz und Contragredienz zu unterscheiden, und zwar je nachdem \(n=4h+1\) oder \(n=4h+3\) ist.~---

Hinzuzusetzen haben wir noch, dass die invariantentheoretischen Principien einmal bei grösserer Variabelenzahl, andrerseits aber auch für die Correspondenzen von nicht-verschwindender Wertigkeit ihre Bedeutung keineswegs völlig verlieren. Mögen wir im letzteren Betracht hier ein Beispiel anführen, welches wir wieder der siebenten \NFolio{II}{693}Stufe entnehmen. Die bei \(n=4\) zum Schema \(\begin{pmatrix} 2, & 0 \\ 0, & 2 \end{pmatrix}\) gehörende Correspondenz besitzt die Wertigkeit 2, und sie ist 6-6-deutig. Die Ausdehnung der Überlegungen der \Go{de-2-6-6-s2}{§§ 2}, 3 auf diesen Fall ergiebt leicht, dass wir die fragliche Correspondenz auf der \(C_4\) durch eine Relation \emph{zweiten} Grades in jeder der beiden Variabelenreihen darstellen können. In der That hat man, wie wir ohne Beweis anführen, als fertige Correspondenzgleichung:
\[y_1^2z_1z_4+z_1^2y_1y_4+y_4^2z_4z_2+z_4^2y_4y_2+y_2^2z_2z_1+z_2^2y_2y_1=0. \tag{3}\]
Dass wir aber hier linker Hand eine Simultan-Invariante der \(G_{168}\) vor uns haben, ist unmittelbar evident; sie ist einfach die \emph{quadratische Polare} eines Punktes \(y_\alpha\) in Bezug auf \(f(z_\alpha)=0\) oder auch umgekehrt eines Punktes \(z_\alpha\) in Bezug auf \(f(y_\alpha)=0\). Damit ist übrigens auch direct geometrisch offenbar, dass für einen Punkt \(z_\alpha\) der \(C_4\) die in \(y\) gedeutete Gleichung (3) auf der \(C_4\) jenen Punkt \(z_\alpha\) immer selbst, doppelt gezählt, ausschneidet; denn der Polarkegelschnitt eines Punktes einer Curve berührt letztere in diesem Punkte.

\SecHead{\SecMark{2-6-6-s9}{§ 9. Aufstellung einiger biternärer Invarianten für die G₁₆₈ siebenter Stufe}}{§ 9.}{Aufstellung einiger biternärer Invarianten für die \(G_{168}\) siebenter Stufe.}
Vorstehende Entwicklungen mögen nun an ein paar Beispielen erläutert werden. Indem wir dabei wieder mit der \(\Gamma_{168}\) beginnen, sind nach (9) \Go{de-f-II-689}{p. 689} die niedersten Fälle \(n\), bei denen Schnittsystem-Correspondenzen eintreten, \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\). Wir haben diese Ordnungen \(n\) gleich in eine solche Anordnung gebracht, dass die Dimensionen \(\sigma\) der zugehörigen biternären Formen \(\Phi\) ansteigen; man hat nämlich bei \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\) bez. die Dimensionen \(\sigma=1,\penalty300  3,\penalty300  5,\penalty300  6\), (sofern wir uns bei \(n=12\) auf die irreducibele Correspondenz beschränken wollen).

Wir haben die Betrachtung von vornherein um so lieber auf diese vier Ordnungen eingeschränkt, als dieselben ausnahmslos zum Falle der Contragredienz gehören. Das volle Formensystem der Simultan-Invarianten der \(G_{168}\) im Falle der Contragredienz ist aber bereits seit lange durch Hrn. \Name{Gordan} angegeben worden\Fn{Man sehe die beiden bezüglichen Arbeiten \Name{Gordan}'s in Bd. 17 der Math. Ann. (1880), sowie namentlich die der ersten Arbeit beigegebene tabellarische Zusammenstellung des vollen Formensystems.}. Wir brauchen übrigens unter den zahlreichen Gliedern des fraglichen vollen Systems für unsere Zwecke nur jene Formen herauszugreifen, welche \NFolio{II}{694}in keiner der beiden Variabelenreihen eine Dimension \(>6\) aufweisen; dadurch verringert sich die Zahl der wirklich zur Geltung kommenden Formen sehr erheblich. Überdies bemerke man, dass \(\Phi(z_\alpha | y_\alpha)\) bei Vertauschung der beiden Variabelenreihen direct in sich selbst übergehen muss. Denn, wie wir die Vorbereitungen getroffen haben, geht die einzelne Correspondenz durch Inversion in sich selbst über; dass dann aber auch \(\Phi(z_\alpha | y_\alpha)\) als symmetrische Function beider Variabelenreihen angenommen werden darf, folgert man mit Hülfe eines Gedankenganges, wie wir ihn seinerzeit (\Go{de-f-II-56}{p. 56}) bei den Modulargleichungen \(f(J', J)=0\) ausführlich gaben.

Um jetzt die für \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\) zu benutzenden Formen wirklich zu bilden, bemerke man erstlich, dass im fertigen Ausdruck von \(\Phi(z_\alpha | y_\alpha)\) in diesen Formen Glieder mit dem Factor
\[f(z_\alpha)=z_1^3z_4+z_4^3z_2+z_2^3z_1,\]
oder auch mit \(f(y_\alpha)\) fortbleiben können; denn diese Factoren sind auf der Curve \(C_4\) mit Null identisch, und andrerseits beeinträchtigen wir, indem wir die fraglichen Glieder fortlassen, die Invarianteneigenschaft von \(\Phi(z_\alpha | y_\alpha)\) in keiner Weise.

Nächst \(f(z_\alpha)\) ist die niederste einfach-ternäre Form \(\mathsf{X}(z_\alpha)\), wenn wir diese Bezeichnung im Sinne von I \Go{de-f-I-733}{p. 733} brauchen sollen; die Dimension von \(\mathsf{X}(z_\alpha)\) ist 6, und als fertige Gestalt dieser Form haben wir:
\[\mathsf{X}(z_\alpha)=5z_1^2z_2^2z_4^2-z_1^5z_2-z_2^5z_4-z_4^5z_1.\]
Aus den vorausgehenden Bemerkungen kann man übrigens mit Hülfe der Gordan'schen Tabelle leicht folgern, das\Sic{k336} \(\mathsf{X}(z_\alpha)\) in den Correspondenzgleichungen immer nur mit \(\mathsf{X}(y_\alpha)\) multipliciert vorkommt. \emph{Als erste bei den ausgewählten Ordnungen \(n\) zu benutzende Form merken wir uns somit für die Dimension \(\sigma=6\) an:}
\[\mathsf{H}(z_\alpha | y_\alpha)=\mathsf{X}(z_\alpha)\cdot\mathsf{X}(y_\alpha). \tag{1}\]

Demnächst entnehmen wir der Gordan'schen Tabelle eine Form der vierten Dimension in den \(z_\alpha\) und der zweiten in den \(y_\alpha\), welche wir durch die viergliedrige Determinante definieren:
\[\Theta(z_\alpha | y_\alpha)=16\begin{vmatrix} f_{11}, & f_{12}, & f_{14}, & y_1 \\ f_{21}, & f_{22}, & f_{24}, & y_2 \\ f_{41}, & f_{42}, & f_{44}, & y_4 \\ y_1, & y_2, & y_4, & 0 \end{vmatrix};\]
\(f_{\alpha, \beta}\) soll dabei die zweite Ableitung von \(f(z_\alpha)\) nach \(z_\alpha\) und \(z_\beta\) sein. Die ausführliche Gestalt dieser Form \(\Theta(z_\alpha | y_\alpha)\) ist die folgende:
\NFolio{II}{695}\[\begin{aligned} \Theta(z_\alpha | y_\alpha) &= (z_1^4-4z_1z_2z_4^2)y_2^2+(z_2^4-4z_2z_4z_1^2)y_4^2 \\ &+(z_4^2-4z_4z_1z_2^2)y_1^2+(2z_1z_4^3-z_1^2z_2^2)2y_2y_4 \\ &+(2z_4z_2^3-z_4^2z_1^2)2y_2y_1+(2z_2z_1^3-z_2^2z_4^2)2y_4y_1. \end{aligned}\text{\Sic{k337}} \tag{2}\]
Auch hier folgert man (mit Hülfe der Tabelle) wieder leicht, dass nur das Product \(\Theta(z_\alpha | y_\alpha)\Theta(y_\alpha | z_\alpha)\) für uns zur Geltung kommt, und \emph{wir merken uns damit als zweite Form wieder für die Dimension \(\sigma=6\):}
\[\mathsf{Z}(z_\alpha | y_\alpha)=\Theta(z_\alpha | y_\alpha)\cdot\Theta(y_\alpha | z_\alpha). \tag{3}\]

Hierüber hinaus kommen nur noch die drei Diagonalglieder der Gordan'schen Tabelle in Betracht, welche l. c. in der symbolischen Schreibweise \(u_x\), \(f_\varphi\), \(\Theta_H\) heissen; die Dimensionen dieser drei Formen sind bez. \(\sigma=1, 3, 5\) in jeder der beiden Variabelenreihen.

Indem wir zu unserer Schreibweise \(z_\alpha\), \(y_\alpha\) zurückgehen, haben wir erstlich an Stelle von \(u_x\) in einfachster Weise die \emph{bilineare} Verbindung:
\[(z, y)=z_1y_1+z_2y_2+z_4y_4, \tag{4}\]
die wir den Formen (1) und (3) ohne weiteres anreihen. Dagegen würde die Umrechnung der Formen \(f_\varphi\), \(\Theta_H\) aus der von Hrn. Gordan gegebenen symbolischen Gestalt in die explicite einen unverhältnissmässigen Aufwand von Rechnung erfordern. Wir wollen der Gordan'schen Tabelle also nur die Angabe entnehmen, dass zwei äquidimensionale Formen der Grade 3 und 5 existieren, und schlagen übrigens für deren Bildung ein directes Verfahren ein. Wir sagen:

\emph{Ist \(g(z_\alpha)\) eine einfach-ternäre Invariante unserer \(G_{168}\) von der Dimension \((\sigma+1)\), so gewinnen wir in:}
\[\frac{\partial g(z_\alpha)}{\partial z_1}\frac{\partial g(y_\alpha)}{\partial y_1}+\frac{\partial g(z_\alpha)}{\partial z_2}\frac{\partial g(y_\alpha)}{\partial y_2}+\frac{\partial g(z_\alpha)}{\partial z_4}\frac{\partial g(y_\alpha)}{\partial y_4} \tag{5}\]
\emph{eine doppelt-ternäre Simultan-Invariante, welche in jeder Variabelenreihe die Dimension \(\sigma\) aufweist und übrigens bei Vertauschung von \(y\) und \(z\) unverändert bleibt.} Ersteres wird sofort offenbar, wenn man nur aus der Formel des Euler'schen Satzes:
\[(\sigma+1)\cdot g(z_\alpha)=z_1\frac{\partial g(z_\alpha)}{\partial z_1}+z_2\frac{\partial g(z_\alpha)}{\partial z_2}+z_4\frac{\partial g(z_\alpha)}{\partial z_4}\]
den (in der Invariantentheorie wohlbekannten) Schluss ziehen will, dass sich die drei Ableitungen \(\frac{\partial g}{\partial z_1}\), \(\frac{\partial g}{\partial z_2}\), \(\frac{\partial g}{\partial z_4}\) \emph{contragredient} zu den \(z_\alpha\) substituieren. Man nehme nun \(g(z_\alpha)\) in (5) einmal mit \(f(z_\alpha)\), sodann mit der schon oben benutzten Form \(\mathsf{X}(z_\alpha)\) identisch und findet solchergestalt zwei Simultan-Invarianten, welche gerade die Dimensionen \NFolio{II}{696}\(\sigma=3\) und 5 in der einzelnen Variabelenreihe aufweisen und die zudem bei Vertauschung beider Reihen in sich selbst übergehen. Wir bezeichnen diese beiden Invarianten durch \(\mathsf{A}(z_\alpha | y_\alpha)\) und \(\mathsf{B}(z_\alpha | y_\alpha)\) und finden ihre explicite Gestalt zu:
\[\mathsf{A}=\sum_{\alpha}(z_\alpha^3+3z_{2\alpha}z_{4\alpha}^2)(y_\alpha^3+3y_{2\alpha}y_{4\alpha}^2), \tag{6}\]
\[\mathsf{B}=\sum_{\alpha}(5z_\alpha^4z_{2\alpha}+z_{4\alpha}^5-10z_\alpha z_{2\alpha}^2z_{4\alpha}^2)(5y_\alpha^4y_{2\alpha}+y_{4\alpha}^5-10y_\alpha y_{2\alpha}^2y_{4\alpha}^2). \tag{7}\]

Es ist nun die Sachlage die, dass uns die beiden Invarianten \(\mathsf{A}\), \(\mathsf{B}\) die Gordan'schen Formen \(f_\varphi\) und \(\Theta_H\) vollständig ersetzen. Es müssen nämlich nach den Gordan'schen Entwicklungen \(\mathsf{A}\) und \(\mathsf{B}\) in den bisherigen Formen \((z, y)\), \(f\), \(f_\varphi\), \(\Theta_H\) mit Hülfe constanter Coefficienten \(a\), \(b\), \(\alpha\), \(\ldots\) in der Gestalt:
\[\begin{aligned} \mathsf{A} &= af_\varphi+b\cdot(z, y)^3, \\ \mathsf{B} &= \alpha\Theta_H+\beta f(z_\alpha)f(y_\alpha)(z, y)+\gamma f_\varphi\cdot(z, y)^2+\delta\cdot(z, y)^5 \end{aligned}\]
darstellbar sein, wie man aus den Dimensionen der hier in Betracht kommenden Formen leicht bestätigt. Wären nun die beiden Coefficienten \(a\), \(\alpha\) nicht beide von Null verschieden, so enthielte \(\mathsf{A}\) bez. \(\mathsf{B}\) den Factor \((z, y)\) und müsste mit Null identisch sein, falls wir
\[y_1=z_2=z_4=0\]
nehmen. Letzteres ist aber weder für \(\mathsf{A}\) noch \(\mathsf{B}\) der Fall, und also ist \(a\gtrless 0\) und \(\alpha\gtrless 0\); dann aber lassen sich \(f_\varphi\) und \(\Theta_H\) auch ihrerseits durch \(\mathsf{A}\), \(\mathsf{B}\), \(f(y_\alpha)\), \(f(z_\alpha)\), \((z, y)\) ausdrücken.

Sonstige Formen kommen zufolge der Gordan'schen Tabelle für die vier ausgewählten Transformationsgrade nicht in Betracht, und wir haben demgemäss das Resultat: \emph{Die linke Seite der Correspondenzgleichung ist bei den Ordnungen \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\) in den fünf Formen \((z, y)\), \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{Z}\), \(\mathsf{H}\) rational und ganz darstellbar.}

\SecHead{\SecMark{2-6-6-s10}{§ 10. Endgültige Berechnung der Correspondenzgleichungen siebenter Stufe für n=3, 6, 19, 12}}{§ 10.}{Endgültige Berechnung der Correspondenzgleichungen siebenter Stufe für \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\).}
Indem wir jetzt für die vier Ordnungen \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\) die Gleichungen \(\Phi(z_\alpha | y_\alpha)=0\) in den fünf Formen \((z, y)\), \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{Z}\), \(\mathsf{H}\) mit numerischen Coefficienten \(\alpha, \beta, \gamma\ldots\) ansetzen wollen, benutzen wir den Umstand, dass in den drei Fällen \(n=3, 6, 19\) die betreffenden Gleichungen irreducibel sein müssen; auch bei \(n=12\) behalten wir die Beschränkung auf die irreducibele Correspondenz bei, so dass wir hier mit einer Correspondenzgleichung sechsten Grades zu thun haben. \NFolio{II}{697}Wir bekommen nun die nachfolgenden Ansätze:
\[\begin{aligned} n&=3, \quad (z, y)=0, \\ n&=6, \quad \mathsf{A}+\alpha\cdot(z, y)^3=0, \\ n&=19, \quad \mathsf{B}+\alpha\cdot\mathsf{A}\cdot(z, y)^2+\beta\cdot(z, y)^5=0, \\ n&=12, \quad \alpha\cdot\mathsf{Z}+\beta\cdot\mathsf{H}+\gamma\cdot\mathsf{B}\cdot(z, y)+\delta\cdot\mathsf{A}^2+\varepsilon\cdot\mathsf{A}\cdot(z, y)^3+\zeta\cdot(z, y)^6=0, \end{aligned}\]
und hier konnten wir im zweiten und dritten Ansatze die Coefficienten der ersten Glieder direct gleich 1 setzen; denn wären diese Coefficienten etwa gleich Null, so würden die betreffenden Gleichungen ersichtlich nicht irreducibel sein.

Für \(n=3\) hat die Gleichung bereits fertige Gestalt gewonnen und stimmt in der That mit der bezüglichen vorläufigen Angabe in \Go{de-2-6-6-s6}{§ 6} überein. Für die drei übrigen Gleichungen werden wir jetzt weiter überlegen müssen, wie wir die unbestimmt gebliebenen Coefficienten \(\alpha\), \(\beta\), \(\ldots\) berechnen mögen.

In diesem Betracht gehe man erstlich auf die Entwicklungen in \Go{de-2-6-6-s7}{§ 7} zurück, wo wir durch \(g(z_\alpha)\) diejenigen \(\Phi(n)\) Punkte der \(C_4\) ausschnitten, welche dem Eckpunkt \(z_1=z_4=0\) des Coordinatendreiecks zugeordnet waren. Inzwischen wolle man hierbei nicht übersehen, dass die eben angesetzten Gleichungen sich auf das Schema
\[\begin{pmatrix} \sqrt{-n}, & 0 \\ 0, & -\sqrt{-n} \end{pmatrix}\]
beziehen, während der Berechnung von \(g(z_\alpha)\) in \Go{de-2-6-6-s7}{§ 7} das Schema \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) zu Grunde lag. Die Folge ist, dass \(\Phi(z_1,\penalty300  z_2,\penalty300  z_4 | 0,\penalty300  1,\penalty300  0)\) nicht notwendig auf \(g(z_\alpha)\) direct zurückführt, sondern möglicherweise auf einen jener beiden Ausdrücke, welche aus \(g(z_\alpha)\) durch cyclische Permutation der \(z_\alpha\) entspringen. Welcher unter diesen Fällen vorliegt, wird man immer in kürzester Weise dadurch entscheiden, dass man verlangt, die rechte Seite der gleich folgenden Identität (1) solle gegenüber \(S\) dasselbe multiplicative Verhalten zeigen, wie die linke. --- Indem wir \(g(z_\alpha)\) in diesem Sinne richtig gewählt denken, besteht eine Identität:
\[\Phi(z_1, z_2, z_4 | 0, 1, 0)=c\cdot g(z_\alpha)+h(z_\alpha)\cdot f(z_\alpha), \tag{1}\]
wo \(h(z_\alpha)\) eine homogene ganze Verbindung \((\sigma-4)^{\text{ter}}\) Dimension ist, die natürlich nur in den Fällen \(\sigma\geqq 4\) eintritt.

Diese Identität liefert uns nun in folgender Art eine Anzahl von Gleichungen zur Bestimmung der numerischen Coefficienten \(\alpha\), \(\beta\), \(\ldots\) in den am Eingang des Paragraphen aufgeschriebenen Ansätzen: Die \NFolio{II}{698}Formen \((z, y)\), \(\mathsf{A}\), \(\ldots\) nehmen für den Fall \(y_1=y_4=0\), \(y_2=1\) die besonderen Gestalten an:
\[\begin{gathered} (z, y)=z_2, \quad \mathsf{A}=z_2^3+3z_1^2z_4, \quad \mathsf{B}=z_2^5+5z_1z_4^4-10z_1^2z_2^2z_4, \\ \mathsf{Z}=z_1^4z_4^2-4z_1z_2z_4^4, \quad \mathsf{H}=0. \end{gathered}\]
Tragen wir dies in die obigen Ansätze ein, so kommt z. B. für \(n=19\):
\[\begin{gathered} z_2^5+5z_1z_4^4-10z_1^2z_2^2z_4+\alpha(z_2^5+3z_1^2z_2^2z_4)+\beta z_2^5 \\ =c(z_2^5+z_1^2z_2^2z_4-z_1z_4^4). \end{gathered} \tag{2}\]
Es tritt nämlich hier eine lineare Form \(h(z_\alpha)\), mit \(f(z_\alpha)\) multipliciert, nicht auf; denn alle Terme der Gleichung (2) nehmen gegenüber \(S\) den Factor \(\varepsilon^5\) an, ein Verhalten, welches von keinem der drei Producte \(z_\alpha f(z)\) gilt. Aus der Identität (2) folgt nun sofort:
\[\alpha+\beta+1=c, \quad 3\alpha-10=c, \quad 5=-c,\]
womit sich die endgültigen Werte \(\alpha=\frac{5}{3}\), \(\beta=-\frac{23}{3}\) ergeben. Auch im Falle \(n=6\) kommen wir auf dem hiermit skizzierten Wege zum Ziele und finden \(\alpha=-1\). Dagegen erhalten wir bei \(n=12\) nur erst zwei Gleichungen für die sechs unbekannten Zahlen; hier also werden wir auf unser altes Mittel zurückgreifen, dass wir den Ansatz \(\Phi(z_i | y_i)=0\) nach ansteigenden Potenzen von \(r\) entwickeln und dann den Coefficienten jeder Potenz mit Null identisch setzen. Auf diesem Wege können wir dann auch in den höheren Fällen stets zum Ziele kommen. Freilich wird es dabei vorkommen können, dass ein oder mehrere Coefficienten fortgesetzt unbestimmt bleiben, wie viele Glieder der Potenzentwicklung nach \(r\) wir auch heranziehen mögen. Dann werden zwischen den Simultan-Invarianten, aus denen wir in jenen höheren Fällen die Form \(\Phi(z_\alpha | y_\alpha)\) aufbauten, algebraische Relationen bestehen. Natürlich wird man, um beim einzelnen \(\Phi(z_\alpha | y_\alpha)\) derartige unbestimmt bleibende Coefficienten als solche thatsächlich zu erkennen, doch immer nur eine begrenzte Anzahl von Gliedern der betreffenden Potenzentwicklung nach \(r\) zu untersuchen haben, worüber man das Nähere aus den Sätzen über die Wertigkeit ganzer Modulformen im Einzelfalle ohne Schwierigkeit feststellen wird.

Die hiermit bezeichnete Complication durch das Auftreten algebraischer Relationen zwischen den Formen des vollen Systems tritt aber in unserem Falle \(n=12\) noch keineswegs auf. Wir berechnen hier also die Coefficienten \(\alpha\), \(\beta\), \(\ldots\) ohne weiteres in der angedeuteten Art und \emph{finden überhaupt als fertige Gestalten der Correspondenzgleichungen in unseren vier Fällen:}
\NFolio{II}{699}\[\begin{aligned} n&=3, \quad (z, y)=0, \\ n&=6, \quad \mathsf{A}-(z, y)^3=0, \\ n&=19, \quad 3\mathsf{B}+5\mathsf{A}\cdot(z, y)^2-23(z, y)^5=0, \\ n&=12, \quad 45\mathsf{H}-9\mathsf{B}\cdot(z, y)-5\mathsf{A}^2-35\mathsf{A}\cdot(z, y)^3+49(z, y)^6=0. \end{aligned}\]

\SecHead{\SecMark{2-6-6-s11}{§ 11. Mitteilung einiger Correspondenzgleichungen für die Gruppen Γ₉₆ und Γ₃₈₄}}{§ 11.}{Mitteilung einiger Correspondengleichungen\Sic{k338} für die Gruppen \(\Gamma_{96}\) und \(\Gamma_{384}\).}
Für die beiden Gruppen 8\textsuperscript{ter} und 16\textsuperscript{ter} Stufe sind die vollen Systeme der Simultan-Invarianten in den sämtlichen dabei zu unterscheidenden Fällen durch Hrn. \Name{Fiedler} l. c. abgeleitet worden. Die weitaus grösste Anzahl der wirklich berechneten Correspondenzgleichungen gehört aber auch hier zum Falle der Contragredienz, d. i. bei der \(\Gamma_{96}\) zu den Ordnungen \(n=4h+3\), bei der \(\Gamma_{384}\) zu \(n=8h+7\). Mag es also genügen, wenn sich unser Referat nur auf den hiermit gekennzeichneten Bereich erstreckt, zumal da wir bei ihm durchaus die einfachsten Verhältnisse antreffen.

Bei der \(\Gamma_{96}\) besteht das volle Formensystem im Falle der Contragredienz aus den drei Verbindungen:
\[\left\{\begin{aligned} \mathsf{A}_1 &= z_1y_1+z_2y_2+z_3y_3, \\ \mathsf{A}_2' &= z_2z_3y_2y_3+z_3z_1y_3y_1+z_1z_2y_1y_2, \\ \mathsf{A}_3 &= z_1z_2z_3y_1y_2y_3 \end{aligned}\right. \tag{1}\]
der Dimensionen \(\sigma=1, 2, 3\). Wir erzielen indessen eine Vereinfachung der entspringenden Gleichungen, wenn wir die zweite Form, \(\mathsf{A}_2'\), durch
\[\mathsf{A}_2=\mathsf{A}_1^2-4\mathsf{A}_2' \tag{2}\]
ersetzen. Hierher gehörige Beispiele fertiger Modularcorrespondenzgleichungen sind:
\[\begin{aligned} n&=3, \quad \mathsf{A}_1=0, \\ n&=11, \quad \mathsf{A}_1^3-16\mathsf{A}_3=0, \\ n&=19, \quad \mathsf{A}_1^5-16\mathsf{A}_3(4\mathsf{A}_2+3\mathsf{A}_1^2)=0, \end{aligned}\]
bei deren Ableitung durchaus die Gesichtspunkte des vorigen Paragraphen ihre Geltung bewahren.

Bei der Gruppe \(\Gamma_{384}\) gelangt Hr. \Name{Fiedler} im Falle \(n=8h+7\) gleichfalls zu einem vollen System von \emph{drei} Formen, die überdies gestaltlich mit den drei Formen (1) genau übereinstimmen. Sie mögen \NFolio{II}{700}indessen, der veränderten Bedeutung der \(z_i\), \(y_i\) entsprechend, jetzt \(\mathsf{B}_1\), \(\mathsf{B}_2'\), \(\mathsf{B}_3\) heissen, und wir führen genau wie in (2) die Form \(\mathsf{B}_2\) durch die Gleichung \(\mathsf{B}_2=\mathsf{B}_1^2-4\mathsf{B}_2'\) ein. Hier hat nun Hr. \Name{Fiedler} die Berechnung der fertigen Correspondenzgleichungen bis zu sehr beträchtlichen Ordnungen \(n\) getrieben; wir reproducieren seine Ergebnisse nachfolgend im vollen Umfange:
\[\begin{aligned} n&=7, & &\mathsf{B}_1=0, \\ n&=15, & &\mathsf{B}_1\mathsf{B}_2+4\mathsf{B}_3=0, \\ n&=23, & &\mathsf{B}_1^3-4\mathsf{B}_3=0, \\ n&=31, & &\mathsf{B}_2^2-4\mathsf{B}_1\mathsf{B}_3=0, \\ n&=39, & &\mathsf{B}_1^5\mathsf{B}_2+8\mathsf{B}_1^4\mathsf{B}_3-20\mathsf{B}_1^2\mathsf{B}_2\mathsf{B}_3-144\mathsf{B}_1\mathsf{B}_3^2-4\mathsf{B}_2^2\mathsf{B}_3=0, \\ n&=47, & &\mathsf{B}_2^3-4\mathsf{B}_1^3\mathsf{B}_3-24\mathsf{B}_1\mathsf{B}_2\mathsf{B}_3-128\mathsf{B}_3^2=0, \\ n&=55, & &\mathsf{B}_1^7\mathsf{B}_2+8\mathsf{B}_1^6\mathsf{B}_3-40\mathsf{B}_1^4\mathsf{B}_2\mathsf{B}_3-16\cdot 19\mathsf{B}_1^3\mathsf{B}_3^2-28\mathsf{B}_1^2\mathsf{B}_2^2\mathsf{B}_3 \\ & & &-96\mathsf{B}_1\mathsf{B}_2\mathsf{B}_3^2-4\mathsf{B}_2^3\mathsf{B}_3+512\mathsf{B}_3^3=0, \\ n&=71, & &\mathsf{B}_1^9-84\mathsf{B}_1^4\mathsf{B}_2\mathsf{B}_3-36\mathsf{B}_1^2\mathsf{B}_2^2\mathsf{B}_3-112\mathsf{B}_1^3\mathsf{B}_3^2-48\mathsf{B}_1^6\mathsf{B}_3 \\ & & &-4\mathsf{B}_2^3\mathsf{B}_3-96\mathsf{B}_1\mathsf{B}_2\mathsf{B}_3^2-64\mathsf{B}_3^3=0, \\ n&=79, & &\mathsf{B}_2^5-4\mathsf{B}_1^7\mathsf{B}_3-40\mathsf{B}_1^5\mathsf{B}_2\mathsf{B}_3-112\mathsf{B}_1^4\mathsf{B}_3^2-112\mathsf{B}_1^3\mathsf{B}_2^2\mathsf{B}_3 \\ & & &-13\cdot 32\mathsf{B}_1^2\mathsf{B}_2\mathsf{B}_3^2-84\mathsf{B}_1\mathsf{B}_2^3\mathsf{B}_3-3\cdot 128\mathsf{B}_2^2\mathsf{B}_3^2+512\mathsf{B}_1\mathsf{B}_3^3=0. \end{aligned}\]

Von den mod. 8 nicht mit 7 congruenten Ordnungen hat Herr Fiedler noch \(n=21\) und \(n=35\) behandelt; doch wolle man die betreffenden Gleichungen a. a. O. nachsehen.~---

In den mitgeteilten Correspondenzgleichungen haben wir nun eine grosse Reihe jener \emph{irrationalen Modulargleichungen} vor uns, wie wir sie oben (\Go{de-f-II-154}{p. 154} ff.) bereits ausführlich betrachteten. Um dies an unseren jetzigen Gleichungen äusserlich zur Evidenz zu bringen, müssen wir dieselben unter Einführung von \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1-\lambda}\) etc. in die nicht-homogene Gestalt umsetzen; indessen gebrauchen wir zum besseren Anschluss an die überlieferten Formeln hierbei statt \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1-\lambda}\) lieber die Bezeichnung \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\), die wir nach I \Go{de-f-I-665}{p. 665} durch:
\[\sqrt[4]{k'}:1:\sqrt[4]{k}=z_1:e^{-\frac{\pi i}{8}}z_2:e^{-\frac{\pi i}{4}}z_3 \tag{3}\]
definieren. Die transformierten Moduln nennen wir, wie schon früher (\Go{de-f-II-157}{p. 157}), \(\sqrt[4]{l}\), \(\sqrt[4]{l'}\), setzen jedoch im Gegensatze zu (3):
\[\sqrt[4]{l'}:1:\sqrt[4]{l}=y_1:e^{\frac{9\pi i}{8}}y_2:e^{\frac{\pi i}{4}}y_3. \tag{4}\]
An Stelle der zunächst bei der Transformation entspringenden \(y_1\), \(y_2\), \(y_3\) \NFolio{II}{701}haben wir solchergestalt \(y_1\), \(-\frac{1+i}{\sqrt{2}}y_2\), \(iy_3\) gesetzt. Der hiermit vollzogene Wechsel stellt aber eine Operation der \(G_{384}\) vor, und also kommt unsere Massnahme einfach auf einen Wechsel des Schemas der Transformation zurück. Der Vorteil aber ist, dass die Producte \(\mathsf{B}_1z_2^{-1}y_2^{-1}\), \(\mathsf{B}_2'z_2^{-2}y_2^{-2}\) und \(\mathsf{B}_3z_2^{-3}y_2^{-3}\), die wir übrigens gleich selbst wieder \(\mathsf{B}_1\), \(\mathsf{B}_2'\), \(\mathsf{B}_3\) nennen, die einfachen Gestalten annehmen:
\[\left\{\begin{aligned} \mathsf{B}_1 &= \sqrt[4]{kl}+\sqrt[4]{k'l'}-1, \\ \mathsf{B}_2' &= \sqrt[4]{klk'l'}-\sqrt[4]{kl}-\sqrt[4]{k'l'}, \\ \mathsf{B}_3 &= -\sqrt[4]{klk'l'}. \end{aligned}\right. \tag{5}\]
Den Ausdruck \(\mathsf{B}_2\) definieren wir natürlich nach wie vor durch die Gleichung \(\mathsf{B}_2=\mathsf{B}_2'-4\mathsf{B}_1^2\)\Sic{k339}. Die expliciten Gestalten der zur \(\Gamma_{384}\) gehörenden irrationalen Modulargleichungen entspringen nun einfach durch Eintragung der Ausdrücke (5) in die oben mitgeteilten Gleichungen.

Entsprechend hat man bei der \(\Gamma_{96}\) die nachfolgenden nicht-homogenen Gestalten der drei Formen \(\mathsf{A}\):
\[\left\{\begin{aligned} \mathsf{A}_1 &= \sqrt{kl}+\sqrt{k'l'}-1, \\ \mathsf{A}_2' &= \sqrt{klk'l'}-\sqrt{kl}-\sqrt{k'l'}, \\ \mathsf{A}_3 &= -\sqrt{klk'l'}. \end{aligned}\right. \tag{6}\]

Hier liefert nun in der That die bei \(n=3\) eintretende Gleichung \(\mathsf{A}_1=0\) die \emph{Legendre'sche Modulargleichung} aufs neue, die wir auf anderem Wege bereits \Go{de-f-II-154}{p. 154} gewonnen hatten. Die bei \(n=7\) eintretende Gleichung \(\mathsf{B}_1=0\) liefert die \emph{Gützlaff'sche Modulargleichung} von (3) \Go{de-f-II-155}{p. 155}.

Die bei \(n=11\) für die \(\Gamma_{96}\) gefundene Gleichung \(\mathsf{A}_1^3=16\mathsf{A}_3\) wollen wir noch durch Ausziehen der dritten Wurzel umgestalten; sie liefert alsdann die irrationale Modulargleichung:
\[\sqrt{kl}+\sqrt{k'l'}+2\sqrt[3]{2}\sqrt[6]{klk'l'}=1, \tag{7}\]
die wir als Correspondenzgleichung derjenigen ausgezeichneten Untergruppe \(\Gamma_{3\cdot 96}\) der Stufe 24 anzusprechen haben, welche aus der \(\Gamma_{96}\) durch Zusatz von \(\sqrt[3]{kk'}\) entspringt. Man findet weiter in entsprechender Weise für den Transformationsgrad \(n=23\) von \(\mathsf{B}_1^3=4\mathsf{B}_3\) aus die Gleichung:
\NFolio{II}{702}\[\sqrt[4]{kl}+\sqrt[4]{k'l'}+\sqrt[3]{4}\sqrt[12]{klk'l'}=1\FnM, \tag{8}\]\FnT{Die Gleichungen (8) und (9) sind bereits oben (p. 157) vorläufig mitgeteilt; doch sind damals die numerischen Coefficienten der dritten Glieder linker Hand unrichtig angegeben worden.}
die wir offenbar als Correspondenzgleichung 48\textsuperscript{ter} Stufe zu rubricieren haben.

Die Gleichung (7) lässt sich aus Formeln entwickeln, welche \Name{Schröter} in seiner \Go{de-f-II-158}{p. 158} genannten Schrift \emph{„De aequationibus modularibus“} abgeleitet hat, während die Gleichung (8) zuerst von Hrn. \Name{Hurwitz} angegeben worden ist\Fn{Siehe die betreffende Mitteilung in den Mathem. Annalen Bd. 17 p. 69 (1879). Vergl. auch \Name{Schröter} in Bd. V der Acta Math., p. 208 (1884).}.

Zu der genannten Gruppe \(\Gamma_{3\cdot 384}\) der Stufe 48 bez. zu ihrem Modulsystem \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\), \(\sqrt[12]{kk'}\) gehört auch noch eine Relation, welche Hr. \Name{Hurwitz} l. c. für \(n=47\) berechnet hat; dieselbe lautet:
\[\begin{gathered} [2(\sqrt[4]{kl}+\sqrt[4]{k'l'}-1)-\sqrt[3]{4}\sqrt[12]{klk'l'}]^2 \\ =8(\sqrt{kl}+\sqrt{k'l'}+1)-7\sqrt[3]{16}\sqrt[6]{klk'l'}. \end{gathered} \tag{9}\]
Aus der oben für \(n=47\) mitgeteilten Gleichung lässt sich nach Eintragung der Werte (5) die eben mitgeteilte Formel vermöge einer kurzen Zwischenentwicklung ableiten. --- Natürlich stellen die Relationen (7), (8), (9) Correspondenzen auf den Raumcurven des \(R_3\) vor, welche den Modulsystemen \(\sqrt{k}\), \(\sqrt{k'}\), \(\sqrt[6]{kk'}\) bez. \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\), \(\sqrt[12]{kk'}\) entsprechen.~---

Mit den hier behandelten Beispielen ist der Bereich der in Rede stehenden Untersuchungen übrigens in keiner Weise abgeschlossen. Wir würden zumal durch Ausdehnung unserer Betrachtungen auf Correspondenzen mit einer nicht verschwindenden Wertigkeit zahlreiche neue Gestalten irrationaler Modulargleichungen gewinnen. Doch müssen wir in diesem Betracht auf die oft genannten Entwicklungen von \Name{Schröter}, \Name{Krause} u. A. verweisen.

\ShortRule
Indem wir hiermit nun auch diese letzte Anwendung der Theorie der Modulfunctionen abschliessen, sei es gestattet, noch einmal die wesentliche Absicht anzugeben, welche dem Ganzen der jetzt beendeten Darstellung zum Grunde liegt. Trotz aller der vielen Einzeluntersuchungen, die wir durchzumachen hatten, war es doch überall nicht \NFolio{II}{703}das einzige und wesentliche Ziel für uns, in Richtung der Specialforschung möglichst weit vorzudringen. Vielmehr sei sofort zugegeben, dass Geometrie und Zahlentheorie sowie einigermassen auch Functionentheorie und Gruppentheorie zumeist nur in ihren elementaren Teilen zur Verwendung kamen. Aber dass sich alle jene verschiedenen Disciplinen in der Theorie der Modulfunctionen, wie wir sie entwickelten, zu einem von lebendiger Anschauung getragenen Ganzen organisch verbinden, darin vor allem scheint der Wert dieser Theorie zu bestehen.

Dass übrigens diese Art mathematischer Betrachtungsweise, wie sie nun auf die elliptischen Modulfunctionen Anwendung fand, noch sehr viel weitertragend ist, deuteten wir schon einmal am Schlusse von Bd. I an. In der That ist es die dort bezeichnete Theorie der automorphen Functionen allgemeinster Art, in welche die Fortsetzung unserer bisherigen Entwicklungen unmittelbar hineinführt. So soll uns denn das jetzt Erreichte zur Grundlage für die Behandlung der allgemeinen automorphen Functionen werden!

Freilich erscheint unsere jetzige Darstellung nicht in allen Punkten der Verallgemeinerung fähig. Bei den automorphen Functionen allgemeinerer Art fehlen uns alle jene Hülfsmittel, die wir für die Modultheorie aus dem Anschluss an die doppelt-periodischen Functionen gewannen. Diese letzteren aber zogen wir (zumal im vorliegenden zweiten Bande) gern heran, um beziehungsreiche Eigenschaften der Modulfunctionen hervortreten zu lassen sowie auch um concrete Formeln zur Hand zu haben. Damit aber entsprangen (wenn es erlaubt ist, noch einmal ein paar Einzelheiten zu berühren) zwei wesentliche Erleichterungen für unsere Deduction: Einmal hatten wir nicht nötig, den Existenzbeweis der Function \(J(\omega)\) von der Abbildung aus vermöge Riemann'scher Principien zu erbringen, indem wir ja seinerzeit vielmehr von der bereits bekannten Function \(J(\omega)\) aus deren Abbildung auf die \(\omega\)-Ebene aufsuchten. Fürs zweite brauchten wir keine principielle Untersuchungen über die analytischen Bildungsgesetze der Modulformen anzustellen, da uns die Darstellungen für \(g_2\), \(g_3\), \(\Delta\) in Bd. I sowie späterhin die Darstellungen der Moduln höherer Stufen durch die \(\vartheta\)-Reihen etc. ja unmittelbar von der Theorie der doppeltperiodischen Functionen geliefert wurden. Die allgemeine Theorie der automorphen Functionen entbehrt ein entsprechendes Hülfsmittel in beiden Hinsichten. Aber man braucht dies nicht als einen Nachteil der in Rede stehenden Theorie ansehen: vielmehr gewinnt ihre Darstellung eben dadurch, dass sie keine Anleihe bei einer ihr an sich fremden Disciplin macht, einen mehr einheitlichen Charakter.

\NFolio{II}{704}Die grosse Breite der bisherigen Darstellung wird übrigens erlauben, bei der Behandlung der automorphen Functionen weit kürzer und abstracter vorzugehen. In der That sollten ja die Modulfunctionen die Einführung in die allgemeine Theorie vermitteln, und wir wollen sie künftighin zur Erläuterung der allgemeinen Verhältnisse immer zur Hand halten. So mag durch die Ausführlichkeit des vorliegenden Werkes hoffentlich Dieses erreicht sein, dass Jeder, der in die in Rede stehenden Theorieen eindringen will, hier alle dazu nötigen Prämissen beisammen findet.

\clearpage
\UnitStart{Z}{1}{Register. Sachregister und Verbesserungen}{4}
\NFolio{II}{705}\ChapTitle{\SecMark{Z-h5}{Sachregister}Sachregister.}

\IdxBegin
\IdxItem{Abel'sche Relationen zwischen den Teilwerten \(\wp_{\lambda\mu}\), \(\wp_{\lambda\mu}'\) II, \Go{de-f-II-284}{284}\Fn{II, \Go{de-f-II-284}{284} soll bedeuten: Zweiter Band, Seite 284.}.}
\IdxItem{Abel'sches Theorem für die Integrale einer Riemann'schen Fläche II, \Go{de-f-II-481}{481}.}
\IdxItem{Äquivalenz der binären quadratischen Formen I, \Go{de-f-I-244}{244}, \Go{de-f-I-259}{259}.}
\IdxItem{--- der Punkte einer Ebene gegenüber linearen Substitutionen oder Substitutionsgruppen I, \Go{de-f-I-184}{184}, \Go{de-f-I-217}{217}.}
\IdxItem{---, relative bezüglich einer Untergruppe der Modulgruppe I, \Go{de-f-I-310}{310}.}
\IdxItem{--- von Punktsystemen auf Riemann'schen Flächen I, \Go{de-f-I-562}{562}.}
\IdxItem{Algebraische Darstellung positiv-wertiger Correspondenzen II, \Go{de-f-II-673}{673}.}
\IdxItem{--- --- negativ-wertiger und singulärer Correspondenzen II, \Go{de-f-II-676}{676}.}
\IdxItem{--- Formen auf einer Riemann'schen Fläche II, \Go{de-f-II-486}{486}.}
\IdxItem{--- --- auf einer ebenen Curve II, \Go{de-f-II-498}{498}.}
\IdxItem{--- Functionen auf einer Riemann'schen Fläche I, \Go{de-f-I-496}{496}.}
\IdxItem{--- ---, Darstellung derselben durch die Integrale zweiter Gattung I, \Go{de-f-I-540}{540}.}
\IdxItem{--- --- zweier Punkte einer Riemann'schen Fläche II, \Go{de-f-II-668}{668} ff.}
\IdxItem{--- Gebilde I, \Go{de-f-I-543}{543}, Gesamtheit derselben bei beliebigem Geschlechte \(p\) II, \Go{de-f-II-527}{527}.}
\IdxItem{Ambige quadratische Formen II, \Go{de-f-II-162}{162}, \Go{de-f-II-164}{164}.}
\IdxItem{Automorphe Functionen, Begriffsbestimmung I, \Go{de-f-I-763}{763}, man vergl. auch II, \Go{de-f-II-703}{703}.}
\IdxItem{Bahncurve einer linearen Substitution I, \Go{de-f-I-166}{166}.}
\IdxItem{Basis ganzer algebraischer Formen einer Riemann'schen Fläche II, \Go{de-f-II-490}{490}.}
\IdxItem{--- von Correspondenzen einer beliebigen Riemann'schen Fläche II, \Go{de-f-II-549}{549}.}
\IdxItem{Berührungscurven 3\textsuperscript{ter} Ordnung einer ebenen Curve 4\textsuperscript{ter} Ordnung I, \Go{de-f-I-716}{716}.}
\IdxItem{Berührungsformen auf beliebiger Riemann'scher Fläche II, \Go{de-f-II-509}{509}.}
\IdxItem{Bildungsgesetze, für elliptische Functionen I, \Go{de-f-I-149}{149} ff., II, \Go{de-f-II-277}{277} ff., 337 ff.}
\IdxItem{---, für Modulformen erster Stufe I, \Go{de-f-I-151}{151} ff.}
\IdxItem{---, für Modulformen höherer Stufe II, \Go{de-f-II-280}{280}, \Go{de-f-II-289}{289}, \Go{de-f-II-351}{351} ff., 319.}
\IdxItem{---, für die Integrale erster Gattung von Primzahlstufe II, \Go{de-f-II-572}{572} ff.}
\IdxItem{Bilinearprocesse zur Bildung von Moduln höherer Stufe II, \Go{de-f-II-320}{320} ff.}
\IdxItem{Charaktere einer algebraischen Correspondenz II, \Go{de-f-II-550}{550}, \Go{de-f-II-625}{625}, \Go{de-f-II-634}{634}.}
\IdxItem{Classenanzahlen quadratischer Formen I, \Go{de-f-I-250}{250}, \Go{de-f-I-260}{260}, Beziehung derselben zum Transformationspolygon II, \Go{de-f-II-171}{171}, \Go{de-f-II-189}{189}.}
\IdxItem{Classeneinteilung der Untergruppen der Modulgruppe I, \Go{de-f-I-362}{362}.}
\IdxItem{Classenzahlrelationen, Geschichte derselben II, \Go{de-f-II-202}{202}, \Go{de-f-II-635}{635}.}
\IdxItem{---, erster Stufe II, \Go{de-f-II-184}{184}.}
\NFolio{II}{706}\IdxItem{Classenzahlrelationen, dritter und fünfter Stufe II, \Go{de-f-II-234}{234}, \Go{de-f-II-232}{232}.}
\IdxItem{---, siebenter und elfter Stufe II, \Go{de-f-II-658}{658}, \Go{de-f-II-664}{664}.}
\IdxItem{---, einer beliebigen Primzahlstufe II, \Go{de-f-II-661}{661} ff.}
\IdxItem{Cogrediente Systeme binärer Variabelen II, \Go{de-f-II-131}{131}.}
\IdxItem{Coincidenzen bei den Modulargleichungen II, \Go{de-f-II-174}{174}.}
\IdxItem{--- bei den algebraischen Correspondenzen II, \Go{de-f-II-538}{538}, \Go{de-f-II-552}{552}.}
\IdxItem{--- bei den Modularcorrespondenzen II, \Go{de-f-II-610}{610}, \Go{de-f-II-630}{630}.}
\IdxItem{Collineationen der elliptischen Normalcurve in sich II, \Go{de-f-II-242}{242}, \Go{de-f-II-264}{264}.}
\IdxItem{Collineationsgruppe \(G_{168}\) der ebenen Curve 4\textsuperscript{ter} Ordnung 7\textsuperscript{ter} Stufe I, \Go{de-f-I-705}{705} ff.}
\IdxItem{Combinationsmethode von Schwarz und Neumann I, \Go{de-f-I-514}{514}.}
\IdxItem{Combination zweier Gruppen, zugehörige allgemeine Gesichtspunkte I, \Go{de-f-I-402}{402}.}
\IdxItem{Congruenzcharakter der Untergruppen \(n^{\text{ter}}\) Classe I, \Go{de-f-I-417}{417}.}
\IdxItem{Congruenzgruppen \(n^{\text{ter}}\) Stufe I, \Go{de-f-I-388}{388}, \Go{de-f-I-400}{400}.}
\IdxItem{Congruenzmodul \(n^{\text{ter}}\) Stufe, Begriffsbestimmung I, \Go{de-f-I-614}{614}.}
\IdxItem{Contragredienz zweier Variabelensysteme II, \Go{de-f-II-385}{385}.}
\IdxItem{---, insbesondere bei der ternären Gruppe \(G_{168}\) II, \Go{de-f-II-693}{693} ff.}
\IdxItem{Correspondenzen auf einer Riemann'schen Fläche II, \Go{de-f-II-520}{520} ff.}
\IdxItem{---, Einteilung in singuläre und gewöhnliche II, \Go{de-f-II-534}{534}.}
\IdxItem{Correspondenzprincip II, \Go{de-f-II-521}{521}, \Go{de-f-II-539}{539}, \Go{de-f-II-553}{553}.}
\IdxItem{Correspondenztheorie, Geschichte derselben II, \Go{de-f-II-518}{518}.}
\IdxItem{Covariante Processe zur Bildung von Modulformen I, \Go{de-f-I-119}{119}, \Go{de-f-I-733}{733}, II, \Go{de-f-II-411}{411}.}
\IdxItem{Curven in mehrdimensionalen Räumen, Methode des Projicierens und Schneidens I, \Go{de-f-I-560}{560} ff., II, \Go{de-f-II-243}{243}.}
\IdxItem{Curventheoretische Behandlung der algebraischen Functionen I, \Go{de-f-I-557}{557} ff., II, \Go{de-f-II-497}{497}.}
\IdxItem{Cyclische Gruppen, zugehörige Fundamentalbereiche I, \Go{de-f-I-186}{186} ff.}
\IdxItem{--- innerhalb der Primzahlgruppe \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{de-f-I-427}{427} ff.}
\IdxItem{Deformation ebener oder räumlicher Figuren zur Erläuterung gruppentheoretischer oder functionentheoretischer Verhältnisse I, \Go{de-f-I-77}{77} ff., 81, 294, 299, 328.}
\IdxItem{Diedergruppen innerhalb der Primzahlgruppe \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{de-f-I-465}{465} ff.}
\IdxItem{Differentialgleichungen, lineare homogene der 2\textsuperscript{ten} Ordnung I, \Go{de-f-I-35}{35}.}
\IdxItem{Differentialgleichung der \(s\)-Function I, \Go{de-f-I-63}{63}, \Go{de-f-I-97}{97}.}
\IdxItem{--- für den Periodenquotienten \(\omega\) I, \Go{de-f-I-63}{63}.}
\IdxItem{--- für die Perioden \(\omega_1\), \(\omega_2\) I, \Go{de-f-I-34}{34}.}
\IdxItem{Differentiationsprocess zur Bildung von Modulformen I, \Go{de-f-I-117}{117}, \Go{de-f-I-616}{616}, II, \Go{de-f-II-559}{559}.}
\IdxItem{Digredienz, bei der Ikosaedergruppe II, \Go{de-f-II-139}{139}.}
\IdxItem{Discriminante \(\Delta\), I, \Go{de-f-I-13}{13}, \Go{de-f-I-15}{15}, Productentwicklung derselben I, \Go{de-f-I-154}{154}.}
\IdxItem{Doppeltperiodische Functionen I, \Go{de-f-I-147}{147}, insbesondere \(\wp(u)\), \(\wp'(u)\) I, \Go{de-f-I-149}{149}.}
\IdxItem{--- ---, gruppentheoretische Auffassung ihrer Theorie II, \Go{de-f-II-3}{3}.}
\IdxItem{Doppelverhältnis \(\lambda\), als Function von \(J\) I, \Go{de-f-I-15}{15}, \Go{de-f-I-69}{69}.}
\IdxItem{---, als Modulfunction I, \Go{de-f-I-305}{305}, \Go{de-f-I-613}{613} ff.}
\IdxItem{Dreiecksfunctionen, allgemeine Begriffsbestimmung I, \Go{de-f-I-93}{93}.}
\IdxItem{---, Arteinteilung I, \Go{de-f-I-102}{102}.}
\IdxItem{Dyck's Satz über Gruppenerzeugung I, \Go{de-f-I-455}{455}.}
\IdxItem{Ebenenteilungen, als Ersatz Riemann'scher Flächen vom Geschlechte \(p=0\) I, \Go{de-f-I-66}{66}.}
\IdxItem{---, regulär-symmetrische durch Gerade I, \Go{de-f-I-107}{107}.}
\IdxItem{Einheitswurzeln, achte in der Transformationstheorie der \(\vartheta\)-Functionen II, \Go{de-f-II-296}{296}.}
\NFolio{II}{707}\IdxItem{Einheitswurzeln, bei Transformation von \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\), \(\sqrt[12]{\Delta}\) I, \Go{de-f-I-623}{623} ff.}
\IdxItem{---, bei Transformation von \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\) etc. I, \Go{de-f-I-670}{670} ff.}
\IdxItem{Eisenstein'sche Reihen für \(g_2\) und \(g_3\) I, \Go{de-f-I-151}{151}.}
\IdxItem{Elliptische Functionen, Grundprobleme ihrer Theorie II, \Go{de-f-II-5}{5}.}
\IdxItem{--- Integrale, Normalformen für die erste Gattung I, \Go{de-f-I-22}{22}.}
\IdxItem{--- Normalcurven, I, \Go{de-f-I-568}{568}, II, \Go{de-f-II-237}{237} ff.}
\IdxItem{Entwicklungsfunctionen, arithmetische, als Coefficienten der Potenzreihen für Modulformen und Integrale II, \Go{de-f-II-359}{359}, \Go{de-f-II-579}{579} ff.}
\IdxItem{Erlaubte Abänderung eines Fundamentalbereichs I, \Go{de-f-I-280}{280}, \Go{de-f-I-313}{313}.}
\IdxItem{Erniedrigung der Modulargleichungen I, \Go{de-f-I-490}{490}, \Go{de-f-I-649}{649}, \Go{de-f-I-752}{752}, II, \Go{de-f-II-427}{427}.}
\IdxItem{Erweiterung einer Gruppe durch Spiegelungen I, \Go{de-f-I-200}{200} ff.}
\IdxItem{--- der Modulgruppe I, \Go{de-f-I-223}{223}.}
\IdxItem{--- der Transformation \(n^{\text{ter}}\) Ordnung II, \Go{de-f-II-48}{48}.}
\IdxItem{--- Galois'scher Modulprobleme I, \Go{de-f-I-740}{740}.}
\IdxItem{Erzeugende Substitutionen \(S\), \(T\) der Modulgruppe I, \Go{de-f-I-218}{218}.}
\IdxItem{--- --- \(A\), \(B\), \(C\) der erweiterten Modulgruppe I, \Go{de-f-I-232}{232}.}
\IdxItem{--- --- von Untergruppen der Modulgruppe I, \Go{de-f-I-315}{315}.}
\IdxItem{Erzeugung von Gruppen aus gegebenen Substitutionen, allgemeine Gesichtspunkte I, \Go{de-f-I-452}{452}.}
\IdxItem{Existenztheorem, für beliebige Riemann'sche Flächen I, \Go{de-f-I-508}{508}.}
\IdxItem{--- der Modulfunctionen I, \Go{de-f-I-588}{588}.}
\IdxItem{Fixpunkte einer linearen Substitution I, \Go{de-f-I-164}{164}.}
\IdxItem{Flächeneinteilungen für gruppentheoretische oder functionentheoretische Zwecke I, \Go{de-f-I-68}{68}, \Go{de-f-I-329}{329}.}
\IdxItem{---, reguläre und symmetrische I, \Go{de-f-I-296}{296}, \Go{de-f-I-300}{300}, \Go{de-f-I-334}{334} ff.}
\IdxItem{Formen, ganze algebraische auf beliebiger Riemann'scher Fläche II, \Go{de-f-II-487}{487}.}
\IdxItem{---, ganzzahlige binäre quadratische I, \Go{de-f-I-243}{243} ff.}
\IdxItem{Formenperiode bei binären quadratischen Formen positiver Determ. I, \Go{de-f-I-259}{259}.}
\IdxItem{Formenprobleme der ausgezeichneten Untergruppen I, \Go{de-f-I-620}{620} ff.}
\IdxItem{Formentheoretische Behandlung algebraischer Functionen II, \Go{de-f-II-484}{484} ff.,}
\IdxItem{--- --- der Integrale der drei Gattungen II, \Go{de-f-II-495}{495} ff.}
\IdxItem{--- ---, auf ternärer Basis II, \Go{de-f-II-497}{497} ff.}
\IdxItem{Formentheoretischer Ansatz für Resolventen I, \Go{de-f-I-757}{757}, II, \Go{de-f-II-54}{54}.}
\IdxItem{Fourier'sche Reihen für doppeltperiodische Functionen I, \Go{de-f-I-150}{150}.}
\IdxItem{Functionaldeterminantenmethode zur Aufstellung von Resolventen I, \Go{de-f-I-638}{638}.}
\IdxItem{Functionen \(\varphi\) auf beliebiger Riemann'scher Fläche I, \Go{de-f-I-543}{543}.}
\IdxItem{Fundamentalbereich einer Gruppe linearer Substitutionen I, \Go{de-f-I-185}{185}.}
\IdxItem{--- der Modulgruppe I, \Go{de-f-I-210}{210}, \Go{de-f-I-227}{227}.}
\IdxItem{--- einer Untergruppe der Modulgruppe I, \Go{de-f-I-310}{310} ff.}
\IdxItem{Galois'sche Hauptmoduln I, \Go{de-f-I-602}{602}, \Go{de-f-I-612}{612} ff.}
\IdxItem{--- imaginäre Zahlen I, \Go{de-f-I-420}{420}.}
\IdxItem{--- Modulsysteme I, \Go{de-f-I-604}{604}.}
\IdxItem{--- Probleme \(n^{\text{ter}}\) Stufe I, \Go{de-f-I-607}{607}.}
\IdxItem{Galois'scher Satz über die niedersten Resolventen 5\textsuperscript{ter}, 7\textsuperscript{ter} und 11\textsuperscript{ter} Stufe I, \Go{de-f-I-490}{490}.}
\IdxItem{Gauss'sche Summen II, \Go{de-f-II-304}{304}.}
\IdxItem{Geschlecht einer Riemann'schen Fläche I, \Go{de-f-I-494}{494}.}
\NFolio{II}{708}\IdxItem{Geschlecht einer Untergruppe der Modulgruppe I, \Go{de-f-I-340}{340}.}
\IdxItem{Gleichberechtigung der Modulsubstitutionen I, \Go{de-f-I-263}{263} ff.}
\IdxItem{Gleichberechtigte und ausgezeichnete Untergruppen I, \Go{de-f-I-268}{268}, \Go{de-f-I-288}{288}, \Go{de-f-I-316}{316}, \Go{de-f-I-599}{599} ff.}
\IdxItem{Gleichungen mit einem Parameter, allgemeine Gesichtspunkte I, \Go{de-f-I-131}{131}.}
\IdxItem{Graphische Darstellung linearer Substitutionen I, \Go{de-f-I-165}{165}.}
\IdxItem{Green's Satz I, \Go{de-f-I-523}{523}.}
\IdxItem{Grenze, natürliche einer analytischen Function I, \Go{de-f-I-110}{110}.}
\IdxItem{Grundprobleme der Modullehre I, \Go{de-f-I-139}{139}, das gruppentheoretische I, \Go{de-f-I-140}{140}, das functionentheoretische I, \Go{de-f-I-142}{142}.}
\IdxItem{Gruppen der \(X_\alpha\)-Substitutionen II, \Go{de-f-II-291}{291} ff., 303.}
\IdxItem{--- der Moduln \(y_\alpha\), \(z_\alpha\) II, \Go{de-f-II-313}{313}.}
\IdxItem{Gützlaff'sche Modulargleichung II, \Go{de-f-II-155}{155}.}
\IdxItem{Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe I, \Go{de-f-I-388}{388}.}
\IdxItem{Hauptmodul, allgemeine Begriffsbestimmung I, \Go{de-f-I-591}{591}.}
\IdxItem{Hermite'sche Tabelle für \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\) I, \Go{de-f-I-670}{670}.}
\IdxItem{Hermite's Satz über die \(n\)-gliedrigen \(\vartheta\)-Producte II, \Go{de-f-II-239}{239}.}
\IdxItem{Homogene Modulsubstitutionen und Gruppen I, \Go{de-f-I-392}{392} ff.}
\IdxItem{Hyperelliptische Gebilde, Allgemeines I, \Go{de-f-I-571}{571}, II, \Go{de-f-II-529}{529}.}
\IdxItem{---, besondere I, \Go{de-f-I-652}{652}, II, \Go{de-f-II-447}{447} ff.}
\IdxItem{Hypergeometrische Reihen für \(\omega_1\), \(\omega_2\) I, \Go{de-f-I-56}{56}.}
\IdxItem{Jacobi'sche Modulargleichungen II, \Go{de-f-II-151}{151}.}
\IdxItem{--- Sätze über Darstellung ganzer Zahlen durch quaternäre Formen II, \Go{de-f-II-368}{368} ff.}
\IdxItem{Idealtheorie, Zusammenhang mit dem gruppentheoretischen Problem II, \Go{de-f-II-594}{594}.}
\IdxItem{Ikosaeder-Gruppen innerhalb der Primzahlgruppe \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{de-f-I-479}{479} ff.}
\IdxItem{--- -Modulargleichungen II, \Go{de-f-II-150}{150}.}
\IdxItem{--- -Irrationalität und -Gleichung I, \Go{de-f-I-105}{105}.}
\IdxItem{--- -Problem und Modulproblem, Vergleich derselben I, \Go{de-f-I-124}{124} ff.}
\IdxItem{--- -Teilung I, \Go{de-f-I-106}{106}.}
\IdxItem{Imaginäre Gestalt der Primzahlgruppe \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{de-f-I-424}{424}.}
\IdxItem{Index einer Untergruppe der Modulgruppe I, \Go{de-f-I-310}{310}.}
\IdxItem{--- der Hauptcongruenzgruppe \(n^{\text{ter}}\) Stufe I, \Go{de-f-I-397}{397}.}
\IdxItem{Integralansatz für algebraische Correspondenzen II, \Go{de-f-II-525}{525}.}
\IdxItem{--- für die Modularcorrespondenzen II, \Go{de-f-II-600}{600} ff., 611.}
\IdxItem{Integrale einer Riemann'schen Fläche I, \Go{de-f-I-501}{501} ff.}
\IdxItem{--- der verschiedenen Gattungen I, \Go{de-f-I-527}{527}, \Go{de-f-I-531}{531}, II, \Go{de-f-II-476}{476}.}
\IdxItem{--- erster Gattung der Congruenzgruppen II, \Go{de-f-II-572}{572} ff.}
\IdxItem{Invarianten der binären biquadratischen Form I, \Go{de-f-I-3}{3} ff.}
\IdxItem{---, rationale I, \Go{de-f-I-12}{12}, irrationale und transcendente I, \Go{de-f-I-4}{4}, \Go{de-f-I-30}{30}.}
\IdxItem{Invariantentheoretische Behandlung doppeltperiodischer Functionen I, \Go{de-f-I-2}{2}, II, \Go{de-f-II-270}{270}.}
\IdxItem{--- Methode bei den Modulargleichungen II, \Go{de-f-II-127}{127} ff.}
\IdxItem{--- --- bei den Modularcorrespondenzen II, \Go{de-f-II-690}{690}.}
\IdxItem{Inversibilität der Modulargleichungen II, \Go{de-f-II-56}{56}, \Go{de-f-II-122}{122}, \Go{de-f-II-599}{599}.}
\IdxItem{Inversion der Classenzahlrelationen II, \Go{de-f-II-234}{234}.}
\IdxItem{Irrationalitäten der regulären Körper als \(s\)-Functionen I, \Go{de-f-I-99}{99}, als Modulfunctionen I, \Go{de-f-I-353}{353}, \Go{de-f-I-612}{612}.}
\NFolio{II}{709}\IdxItem{Irreducibilität der Modulargleichungen und Correspondenzen II, \Go{de-f-II-56}{56}, \Go{de-f-II-599}{599}.}
\IdxItem{Isomorphismus der \(X_\alpha\)-Gruppe mit sich selbst II, \Go{de-f-II-309}{309}.}
\IdxItem{Kanonisches Querschnittsystem einer Riemann'schen Fläche I, \Go{de-f-I-495}{495}.}
\IdxItem{Kegelspitzencurve in einem Bündel von Flächen 2\textsuperscript{ter} Ordnung I, \Go{de-f-I-729}{729}.}
\IdxItem{Kettenbruchentwicklung der Modulsubstitutionen I, \Go{de-f-I-220}{220}.}
\IdxItem{Kreisbogendreiecke, geometrische Sätze I, \Go{de-f-I-83}{83}.}
\IdxItem{Kreisverwandtschaft, directe I, \Go{de-f-I-82}{82}, indirecte I, \Go{de-f-I-89}{89}.}
\IdxItem{Kugelteilungen, reguläre I, \Go{de-f-I-72}{72}, \Go{de-f-I-76}{76}, \Go{de-f-I-104}{104}, \Go{de-f-I-106}{106}, Ausbreitung in der \(\omega\)-Halbebene I, \Go{de-f-I-354}{354} ff.}
\IdxItem{Legendre'sche Modulargleichung II, \Go{de-f-II-154}{154}.}
\IdxItem{--- Normalform des elliptischen Integrals erster Gattung I, \Go{de-f-I-25}{25}.}
\IdxItem{--- Relation I, \Go{de-f-I-117}{117}.}
\IdxItem{Metacyclische und halbmetacyclische Untergruppen \(n^{\text{ter}}\) Stufe I, \Go{de-f-I-460}{460}.}
\IdxItem{Minimalbasis ganzer algebraischer Formen einer Riemann'schen Fläche II, \Go{de-f-II-491}{491}.}
\IdxItem{--- von Correspondenzen einer Riemann'schen Fläche II, \Go{de-f-II-544}{544}, \Go{de-f-II-549}{549}.}
\IdxItem{Modulargleichungen der ersten Stufe II, \Go{de-f-II-54}{54} ff.}
\IdxItem{--- höherer Stufe, II, \Go{de-f-II-103}{103}, \Go{de-f-II-118}{118}, \Go{de-f-II-147}{147} ff.}
\IdxItem{--- in irrationaler Form II, \Go{de-f-II-154}{154}.}
\IdxItem{Modularcorrespondenzen II, \Go{de-f-II-156}{156}, allgemeine Theorie II, \Go{de-f-II-598}{598} ff.}
\IdxItem{Modulfigur, gewöhnliche I, \Go{de-f-I-113}{113}, \Go{de-f-I-234}{234} ff., geradlinige I, \Go{de-f-I-239}{239}.}
\IdxItem{Modulformen I, \Go{de-f-I-128}{128}, allgemeine Definition I, \Go{de-f-I-143}{143}, \Go{de-f-I-617}{617}.}
\IdxItem{---, ganze algebraische II, \Go{de-f-II-363}{363} ff.}
\IdxItem{Modulfunctionen, Begriffsdefinition und allgemeine Eigenschaften I, \Go{de-f-I-142}{142}, \Go{de-f-I-585}{585} ff.}
\IdxItem{Modulgleichung I, \Go{de-f-I-125}{125}, explicite Gestalt derselben I, \Go{de-f-I-154}{154}.}
\IdxItem{Modulgruppe I, \Go{de-f-I-137}{137}, homogene I, \Go{de-f-I-143}{143}.}
\IdxItem{Moduln einer Riemann'schen Fläche II, \Go{de-f-II-528}{528}.}
\IdxItem{Modulsysteme, volle einer Untergruppe I, \Go{de-f-I-589}{589}.}
\IdxItem{Modulsubstitutionen I, \Go{de-f-I-58}{58}, \Go{de-f-I-114}{114}, \Go{de-f-I-137}{137}, homogene I, \Go{de-f-I-143}{143}, \Go{de-f-I-392}{392}.}
\IdxItem{Modulteilung I, \Go{de-f-I-113}{113}, \Go{de-f-I-222}{222}, \Go{de-f-I-234}{234}.}
\IdxItem{Monodromiegruppe einer Transformationsgleichung II, \Go{de-f-II-53}{53}.}
\IdxItem{--- der Modularcorrespondenzen II, \Go{de-f-II-599}{599}.}
\IdxItem{Multiplication, complexe der elliptischen Functionen II, \Go{de-f-II-192}{192}.}
\IdxItem{--- --- der Abel'schen Functionen II, \Go{de-f-II-533}{533}.}
\IdxItem{Multiplicatorgleichungen erster Stufe II, \Go{de-f-II-72}{72} ff.}
\IdxItem{--- höherer Stufen II, \Go{de-f-II-105}{105}.}
\IdxItem{Nichtcongruenzmoduln I, \Go{de-f-I-418}{418}, \Go{de-f-I-663}{663}.}
\IdxItem{---, Bemerkung über ihre Transformationsgleichungen II, \Go{de-f-II-98}{98}, \Go{de-f-II-152}{152}.}
\IdxItem{Niveaulinien einer linearen Substitution I, \Go{de-f-I-166}{166}.}
\IdxItem{Normalcurven, allgemeiner Begriff I, \Go{de-f-I-564}{564}.}
\IdxItem{---, rationale, elliptische I, \Go{de-f-I-567}{567} ff., II, \Go{de-f-II-237}{237} ff.}
\IdxItem{Normalcurve der Functionen \(\varphi\) I, \Go{de-f-I-569}{569}.}
\IdxItem{Normalintegrale der drei Gattungen auf beliebiger Riemann'scher Fläche I, \Go{de-f-I-528}{528}, \Go{de-f-I-531}{531}, II, \Go{de-f-II-478}{478}.}
\IdxItem{Octaeder-Gruppen innerhalb der Primzahlgruppe \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{de-f-I-478}{478}.}
\IdxItem{--- -Irrationalität und -Gleichung I, \Go{de-f-I-20}{20}, \Go{de-f-I-75}{75} ff.}
\IdxItem{Orthogonalkreis bei den \(s\)-Functionen dritter Art I, \Go{de-f-I-109}{109} ff.}
\NFolio{II}{710}\IdxItem{Pell'sche Gleichung I, \Go{de-f-I-253}{253}, \Go{de-f-I-260}{260}.}
\IdxItem{Perioden \(\omega_1\), \(\omega_2\) I, \Go{de-f-I-28}{28} ff., \(\eta_1\), \(\eta_2\) als Modulformen I, \Go{de-f-I-122}{122}.}
\IdxItem{--- Abel'scher Integrale I, \Go{de-f-I-530}{530}, \Go{de-f-I-532}{532}, II, \Go{de-f-II-479}{479}, \Go{de-f-II-497}{497}.}
\IdxItem{--- erster Gattung \(\tau_{ik}\) als Moduln des algebraischen Gebildes II, \Go{de-f-II-529}{529}.}
\IdxItem{Perspectivitäten, harmonische einer Ebene I, \Go{de-f-I-709}{709}.}
\IdxItem{Potentiale einer Riemann'schen Fläche I, \Go{de-f-I-504}{504}, \Go{de-f-I-518}{518} ff.}
\IdxItem{Potenzreihen für die Perioden \(\omega_1\), \(\omega_2\) als Function von \(J\) I, \Go{de-f-I-43}{43} ff.}
\IdxItem{--- für \(\wp(u)\), \(\wp'(u)\) I, \Go{de-f-I-149}{149}.}
\IdxItem{--- für ganze Modulformen höherer Stufe II, \Go{de-f-II-281}{281}, \Go{de-f-II-290}{290}, \Go{de-f-II-354}{354} ff.}
\IdxItem{--- für die Integrale erster Gattung \(q^{\text{ter}}\) Stufe II, \Go{de-f-II-579}{579}.}
\IdxItem{Primform, allgemeine Theorie II, \Go{de-f-II-502}{502} ff.}
\IdxItem{Primformdarstellung algebraischer Functionen und Integrale II, \Go{de-f-II-511}{511}.}
\IdxItem{--- der Correspondenzen II, \Go{de-f-II-536}{536}, \Go{de-f-II-550}{550}.}
\IdxItem{Primitive Periodenpaare, Begriffsbestimmung I, \Go{de-f-I-29}{29}, \Go{de-f-I-58}{58}.}
\IdxItem{Punktsysteme, äquivalente auf Riemann'schen Flächen I, \Go{de-f-I-562}{562}.}
\IdxItem{Querschnittsystem, kanonisches einer Riemann'schen Fäche\Sic{k340} I, \Go{de-f-I-495}{495}.}
\IdxItem{Randwertaufgabe I, \Go{de-f-I-510}{510}, für kreisförmigen Bereich I, \Go{de-f-I-512}{512}.}
\IdxItem{Reciprocitätssatz von Brill und Nöther I, \Go{de-f-I-553}{553}.}
\IdxItem{Reduction ganzzahliger binärer quadratischer Formen I, \Go{de-f-I-249}{249}, \Go{de-f-I-258}{258}.}
\IdxItem{Regularität und Irregularität der Polygone und Flächen \(F_\mu\) I, \Go{de-f-I-319}{319}, \Go{de-f-I-333}{333}.}
\IdxItem{---, einzelne Beispiele I, \Go{de-f-I-298}{298} ff., 365, 370.}
\IdxItem{Reguläre Körper I, \Go{de-f-I-76}{76}, \Go{de-f-I-104}{104}, \Go{de-f-I-106}{106}.}
\IdxItem{Repräsentantensystem einer Untergruppe I, \Go{de-f-I-283}{283}, \Go{de-f-I-310}{310}.}
\IdxItem{--- für Transformation \(n^{\text{ter}}\) Ordnung II, \Go{de-f-II-39}{39}, \Go{de-f-II-45}{45} ff., 105 ff.}
\IdxItem{Repräsentation binärer quadratischer Formen I, \Go{de-f-I-246}{246}, \Go{de-f-I-251}{251}, \Go{de-f-I-257}{257}.}
\IdxItem{Resolventen der Modulgleichung, Allgemeines I, \Go{de-f-I-139}{139}, \Go{de-f-I-592}{592}.}
\IdxItem{---, specielle Resolventen I, \Go{de-f-I-639}{639}, \Go{de-f-I-649}{649}, \Go{de-f-I-745}{745} ff., 752 ff., II, \Go{de-f-II-427}{427}, \Go{de-f-II-440}{440} ff.}
\IdxItem{Riemann-Roch'scher Satz I, \Go{de-f-I-549}{549}.}
\IdxItem{Riemann'sche Flächen, Allgemeines I, \Go{de-f-I-493}{493}, \(p=0\) I, \Go{de-f-I-533}{533}, \(p=1\) I, \Go{de-f-I-536}{536}.}
\IdxItem{--- Normalform des elliptischen Integrals erster Gattung I, \Go{de-f-I-25}{25}.}
\IdxItem{Schaaren äquivalenter Punktsysteme I, \Go{de-f-I-562}{562}.}
\IdxItem{Schläfli'sche Modulargleichungen II, \Go{de-f-II-149}{149}.}
\IdxItem{\(s\)-Functionen, allgemein I, \Go{de-f-I-93}{93} ff., als Modulfunctionen I, \Go{de-f-I-584}{584}.}
\IdxItem{Sigma-Function I, \Go{de-f-I-155}{155} ff., -Teilwerte II, \Go{de-f-II-22}{22} ff.}
\IdxItem{Singuläre Coordinatenpolyeder bei elliptischen Normalcurven II, \Go{de-f-II-251}{251}, \Go{de-f-II-257}{257}.}
\IdxItem{--- Correspondenzen II, \Go{de-f-II-533}{533}.}
\IdxItem{--- Moduln II, \Go{de-f-II-174}{174} ff., Gleichung derselben II, \Go{de-f-II-190}{190}.}
\IdxItem{--- Riemann'sche Flächen II, \Go{de-f-II-530}{530}.}
\IdxItem{Smith'sche Curve II, \Go{de-f-II-167}{167} ff., fünfter Stufe II, \Go{de-f-II-205}{205}.}
\IdxItem{Specialfunctionen auf einer Riemann'schen Fläche I, \Go{de-f-I-552}{552}.}
\IdxItem{Spiegelung einer Ebene an einem Kreise I, \Go{de-f-I-85}{85}.}
\IdxItem{Stufeneinteilung der Untergruppen I, \Go{de-f-I-388}{388} ff.}
\IdxItem{Substitutionen, lineare einer Variabeln, allgemeine Untersuchung I, \Go{de-f-I-164}{164} ff.}
\IdxItem{Symmetrieprincip I, \Go{de-f-I-88}{88}, functionentheoretische Bedeutung I, \Go{de-f-I-92}{92}.}
\IdxItem{Symmetrische Polygone und Flächen I, \Go{de-f-I-300}{300} ff., 336, 338, 446, functionentheoretische Erörterung I, \Go{de-f-I-595}{595} ff.}
\NFolio{II}{711}\IdxItem{Teilung doppeltperiodischer Functionen II, \Go{de-f-II-7}{7}.}
\IdxItem{Teilungsgleichung, specielle II, \Go{de-f-II-11}{11}, \Go{de-f-II-14}{14} ff.}
\IdxItem{Teilungspolygon II, \Go{de-f-II-20}{20}, Basis desselben II, \Go{de-f-II-560}{560}.}
\IdxItem{Teilweise Regularität der Fundamentalpolygone I, \Go{de-f-I-337}{337}, Beispiele I, \Go{de-f-I-680}{680}, \Go{de-f-I-682}{682}.}
\IdxItem{Teilwerte doppeltperiodischer Functionen II, \Go{de-f-II-8}{8}, der \(\sigma\)-Function II, \Go{de-f-II-22}{22}.}
\IdxItem{Tetraeder-Gruppen innerhalb der Primzahlgruppe \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{de-f-I-476}{476}.}
\IdxItem{--- -Irrationalität und -Gleichung I, \Go{de-f-I-104}{104}.}
\IdxItem{Thetafunctionen, elliptische I, \Go{de-f-I-159}{159}, allgemeine II, \Go{de-f-II-510}{510}.}
\IdxItem{Thetarelationen II, \Go{de-f-II-158}{158}.}
\IdxItem{Transformation, eindeutige einer Riemann'schen Fläche in sich I, \Go{de-f-I-298}{298}, \Go{de-f-I-334}{334}, \Go{de-f-I-603}{603} ff., II, \Go{de-f-II-554}{554}, der elliptischen Normalcurven in sich II, \Go{de-f-II-239}{239} ff.}
\IdxItem{--- der Modulsubstitutionen I, \Go{de-f-I-261}{261}, der Untergruppen I, \Go{de-f-I-315}{315}.}
\IdxItem{--- \(n^{\text{ter}}\) Ordnung der elliptischen Functionen II, \Go{de-f-II-37}{37}, \Go{de-f-II-44}{44}, \Go{de-f-II-84}{84} ff.}
\IdxItem{Transformationsgleichungen II, \Go{de-f-II-52}{52} ff., 99 ff.}
\IdxItem{Transformationsketten, Jacobi'sche II, \Go{de-f-II-111}{111}.}
\IdxItem{Transformationspolygon II, \Go{de-f-II-40}{40}, \Go{de-f-II-71}{71}.}
\IdxItem{Umkehrtheorem, für beliebige Riemann'sche Fläche\Sic{k341} II, \Go{de-f-II-512}{512}.}
\IdxItem{Vertauschbarkeit von Parameter und Argument bei den Integralen dritter Gattung II, \Go{de-f-II-479}{479}.}
\IdxItem{Verzweigungssatz I, \Go{de-f-I-346}{346}.}
\IdxItem{Verzweigungsschema ausgezeichneter Congruenzgruppen II, \Go{de-f-II-416}{416}.}
\IdxItem{Weierstrass'sche Normalform des elliptischen Integrals erster Gattung I, \Go{de-f-I-24}{24}.}
\IdxItem{Wertigkeit einer algebraischen Function I, \Go{de-f-I-497}{497}, einer Modulfunction oder Form I, \Go{de-f-I-588}{588}, II, \Go{de-f-II-363}{363}.}
\IdxItem{--- einer algebraischen Correspondenz II, \Go{de-f-II-521}{521}.}
\IdxItem{Wertigkeitssatz der Modulformen II, \Go{de-f-II-363}{363}.}
\IdxItem{Wiederholte Transformation, Gruppe derselben II, \Go{de-f-II-109}{109}.}
\IdxEnd

\ChapTitle{\SecMark{Z-h6}{Zusätze und Verbesserungen}Zusätze und Verbesserungen.}
\Center{\Sp{Erster Band.}}
\Go{de-f-II-155}{p. 155}, in Formel (4) ist im letzten Gliede \(g_3\) statt \(g_4\) zu setzen.

\Go{de-f-II-158}{p. 158}, in Formel (2) ist im Exponentialfactor \(\lambda\) statt \(\lambda_1\) zu setzen.

\Go{de-f-II-161}{p. 161}, in Formel (5) linker Hand überall \(\pi\omega\) an Stelle von \(\omega\) im Argument der \(\vartheta\)-Functionen zu setzen.

\Go{de-f-II-162}{p. 162}, in Formel (6) linker Hand überall \(\pi\) an Stelle von 1 im Argument der \(\vartheta\)-Functionen zu setzen.

\Go{de-f-II-251}{p. 251}, der nach Stephen Smith durchgeführte Ersatz einer quadratischen Form positiver Determinante durch den zugehörigen Halbkreis der \(\omega\)-Halbebene \NFolio{II}{712}ist dem Wesen nach bereits früher durch Hrn. Hermite aufgestellt und zu vielfachen Anwendungen benutzt worden. Hermite weist nämlich der einzelnen Form positiver Determinante unendlich viele Formen der gleichen negativen Determinante als harmonisch zu, und zwar sind die letzteren Formen (um es in unserer geometrischen Ausdrucksweise zu sagen) alle jene, deren repräsentierende Punkte auf dem in Smith's Sinne zur vorgelegten Form \(D>0\) gehörenden Halbkreise liegen. Wegen der Hermite'schen Behandlungsweise vergl. man z. B. die bezüglichen Ausführungen im Verlaufe der Abhandlung „\emph{Sur l'introduction des variables continues dans la théorie des nombres}“ Crelle's Journal Bd. 41.

\Go{de-f-II-621}{p. 621}, Zeile 6, das Komma auf der rechten Seite der Formel ist durch ein Multiplicationszeichen zu ersetzen.

\Go{de-f-II-630}{p. 630}, in der zweiten Formel (7) muss das zweite Glied \(-20\xi_3^3\xi_4^3\) lauten.

\Center{\Sp{Zweiter Band.}}
\Go{de-f-II-157}{p. 157} sind die numerischen Coefficienten der Formeln (8) mehrfach falsch angegeben, was nach den bezüglichen Formeln von \Go{de-f-II-701}{p. 701} u. f. zu corrigieren ist.

\Go{de-f-II-187}{p. 187}, vorletzter Absatz: die singulären Stellen \(\omega\) der nicht-ambigen Classen gehen nicht zu \emph{vier}, sondern zu \emph{zwei} bei den Transformationen 1, \(A\), \(W\), \(AW\) des Polygons \(F_\psi\) in einander über, insofern jene Stellen Fixpunkte der Transformation \(W\) sind.

\Go{de-f-II-189}{p. 189}, damit die Anzahl der Fixpunkte der Substitution \(W\) auf dem Transformationspolygon \(F_\psi\) gleich der a. a. O. angegebenen Classenanzahl ist, müssen die ambigen Formclassen stets und nur dann \emph{doppelt} gezählt werden, wenn ihre repräsentierenden Punkte \(\omega\) im Polygon \(F_\psi\) \emph{nicht} auf der Symmetrielinie der Transformation \(A\) von \(F_\psi\) in sich gelegen sind; vergl. auch \Go{de-f-II-458}{p. 458}.

\Go{de-f-II-213}{p. 213}, die in der Note namhaft gemachte Arbeit von Gierster ist im 17\textsuperscript{ten} und nicht im 20\textsuperscript{ten} Bande der Mathem. Annalen abgedruckt.

\Go{de-f-II-214}{p. 214}, in den vier ersten Congruenzen (8) ist rechter Hand das doppelte Vorzeichen \(\pm\) zu nehmen.

\Go{de-f-II-233}{p. 233}, um den im ersten Absatz mitgeteilten Satz ausführlich zu beweisen, muss man die Classenanzahlen \(\mathsf{H}_{+1}(\Delta)\), \(\mathsf{H}_{-1}(\Delta)\) auf recurrentem Wege durch Inversion der Classenzahlrelationen berechnen.

\Go{de-f-II-299}{p. 299}, im \emph{zweiten} Gliede des Exponenten der Formel (12) muss der Nenner 2 statt 8 stehen; cf. (1) \Go{de-f-II-297}{p. 297}.

\clearpage\endgroup
\begingroup\EnterLanguage{en}{de}{English}{German}
\bookmark[dest=KF-en-1,level=0]{English AI translation}
% Felix Klein and Robert Fricke, Lectures on the Theory of Elliptic Modular Functions. English translation of both volumes.
% AI translation from the German text of this edition by OpenAI GPT-6.2 Sol at reasoning effort max, read beside the original and corrected by Claude Opus 5.6.
% The formulas are carried over from the original by program. CC0 1.0.
\selectlanguage{english}\frenchspacing
\clearpage
\AtKey{\Here-1}
\Drop{\Here-vol1}{1}{Volume I}
\UnitStart{R1}{2}{Band I. Title, preface and contents}{4}
\NFolio{I}{I}\Center{Felix Klein,}
\Center{Lectures}
\Center{On the}
\Center{Theory of elliptic modular functions}
\Center{Worked out and completed}
\Center{By}
\Center{\textbf{\textsc{Dr.} Robert Fricke.}}
\ShortRule
\Center{First volume.}
\Center{Foundations of the theory.}
\ShortRule
\Center{With numerous figures printed in the text.}
\Center{Leipzig,}
\Center{Printed and published by B. G. Teubner.}
\Center{1890.}
\clearpage\NFolio{I}{III}\ChapTitle{\SecMark{R1-h1}{Preface}Preface.}
The work whose first volume I now present to the mathematical public aims to give a systematic account of the theory of elliptic modular functions that has taken shape over the last 13 years, chiefly through the creative work of my revered teacher, Professor Felix Klein, but also through his teaching at the Technical College in Munich and at the universities of Leipzig and Göttingen. For the relation of this work to Mr. Klein's earlier publications, I may refer to the preface to his “Vorlesungen über das Ikosaeder,” which appeared six years ago from the same publisher. There, after the theory of the icosahedron, the theory of elliptic modular functions is named as the second in the projected series of larger publications. If the whole plan succeeds, it is to be followed in due course by an account of the general investigations into single-valued functions with linear transformations into themselves, investigations that include both modular functions and the theory of the regular solids as special cases.

As for the place of modular functions in the development of modern mathematics as a whole, for a long time they were seen merely as a by-product of elliptic functions, where they mattered chiefly for the purposes of transformation theory. Today, by contrast, thanks to the epoch-making work of Riemann and Galois, the theory of elliptic modular functions has, as we shall see, become independent of doubly periodic functions and developed into a theory in its own right. It now appears in turn to offer the most natural way into the transformation theory of elliptic functions. But this relation to the transformation theory of elliptic functions is by no means the only reason why modular functions now stand at the forefront of function-theoretic \NFolio{I}{IV}interest. Much of the importance we attach to the theory of elliptic modular functions to be set out here also lies in the fact that it gives us the first examples of transcendental single-valued functions with linear transformations into themselves that can be studied in detail. These are examples in which all the methods and points of view that seem important for the more general theory of these latter functions already come into play. Further investigation of these functions, whose theory the work of Poincaré and Klein on the subject has only just begun, is likely to be one of the most important tasks in the next stage of mathematics; in this the fully developed theory of modular functions will have to serve as the prototype.

If we take the theory of modular functions on its own, we have a mathematical discipline distinguished by the wealth of its connections with other branches of mathematics: number theory, algebra, and even synthetic geometry. For all further details, however, I must refer to the account that follows. Nor can I possibly mention in these opening remarks all the authors whose investigations have directly or indirectly influenced the development of the theory of modular functions. Here too I must refer to the account below, where I have tried throughout to cite as fully as possible not only Klein's papers but all the original papers that bear on the matter at hand. I will confine myself here to describing how this work, now before the reader in its first volume, came to be, and so I need name only the papers that the course of events brought into direct connection with it.

Elliptic modular functions first became the subject of Mr. Klein's lectures in the years 1877–79, while he was teaching in Munich. The results of those investigations were published chiefly in Klein's papers of 1878 listed on \Go{en-f-I-142}{p. 142} of the text, and then in particular in the note “\emph{Zur Theorie der elliptischen Modulfunctionen}” (1879), cited in full on \Go{en-f-I-186}{p. 186}. This last paper already sketches, in a very brief compass, all the important points of view that have become the foundation of the present first volume.

\NFolio{I}{V}At that time Mr. Klein was greatly helped in carrying out his investigations by his students Messrs. Dyck, Gierster, and Hurwitz, whose work on the subject I shall cite below (some of it not until the second volume). Of these, Mr. Dyck turned chiefly to the group-theoretic problems, which he investigated with the aid of geometric intuition and methods. Mr. Gierster's first substantial papers, on the other hand, dealt with the arithmetic side of these group-theoretic problems; later he turned to the difficult investigations in number theory concerning class number relations, to which I hope to return in the second volume. Mr. Hurwitz's investigations took a broader point of view from the outset, giving equal consideration to group theory and the theory of functions. Mr. Hurwitz went on, however, to extend his work to those applications of modular functions to number theory to which Mr. Gierster had already devoted himself with great success. I should stress that it was in this very field that the ideas Mr. Hurwitz drew from Mr. Klein's lectures and from his personal contact with him gave rise to a brilliant series of publications of an entirely original character.

Among Klein's Leipzig lectures, his course on elliptic functions in the winter semester of 1883/84 and the following summer semester drew extensively on the theory of modular functions. The lectures dealt less with the foundations of the theory of modular functions, which are set out in this volume, than with the applications that modular functions make possible in the transformation theory of elliptic functions. This comes out in Klein's paper on elliptic normal curves from that period (cited in full on \Go{en-f-I-568}{p. 568}); the same emphasis also dominates the many papers by Klein's students of the time (to be named in the second volume), of whom I was one.

Soon after this Leipzig period ended, Mr. Klein thought he could begin to carry out his plan of following the “Vorlesungen über das Ikosaeder” with the “Vorlesungen über die Theorie der Modulfunctionen” already announced in its preface. With this in mind he returned to modular functions several times in the course of \NFolio{I}{VI}his first Göttingen lectures in 1886 and 1887. But for the time being the wealth of material was still far too little worked out and sifted, and turning it into an orderly whole called for far too single-minded a concentration for Mr. Klein, with his extensive teaching and his tireless efforts to push his research forward, to spare the time for it.

So in the fall of 1887 Mr. Klein turned to me and asked me to make the plan a reality. In the summer of 1887 I had already thought more than once of making a proposal to Mr. Klein along these lines, and I now accepted his invitation all the more readily because I could count on the strongest support from my revered teacher. If I dwell at some length on this next stage in the making of the work, I feel all the more entitled to do so because it cost me nearly three years of uninterrupted work to put this first volume together from the resources at my disposal.

My first task was to arrive at an orderly outline of the material as a whole. Here again I must refer to the account itself, and I will add at once that in the next-to-last section of the present volume I have set out my plan for the second volume, which is to present the “continuation and application of the theory.” — I must say a little more about the method I followed in developing the ideas within the individual chapters. Let me repeat at the outset that all the basic points of view and methods were given to me by Klein's lectures and papers; but they seemed to me very unevenly suited to direct exposition, and often did little more than give me a direction for my own account. To make this clear, let me take an example. Take, say, the second chapter of the first part, which deals with the periods of the elliptic integral of the first kind, a subject that has been treated in a whole variety of ways in the older literature too. That I would have to use Riemann's methods throughout was clear from the outset. But even so there were several ways I could go. First, I could base the whole chapter on purely intuitive considerations of the two-sheeted \NFolio{I}{VII}Riemann surface with four branch points and make the invariant \(J\) vary by moving the branch points. But this way of presenting the chapter, which I tried at first, did not satisfy me later on; and if it was to get at what mattered, it would also have grown too long. Or I could start from the second-order differential equation and proceed using Riemann's \(P\)-function alone. But I soon found this way too one-sidedly analytic, and for that very reason too hard to picture. And so in the end I thought I should take a middle course, for which the third chapter of the first part of the Vorlesungen über das Ikosaeder served throughout as my model. I would only tire you if I went on with more details of this kind. It is enough to say that throughout I tried to bring the results of the various papers relevant at each point together into a single picture, and then to present that picture in the way that seemed right to me. Only in this way did I think I could make my work a unified whole. — I need only mention in passing that as I went along I had to fill numerous gaps by investigations of my own, and that finally I must take sole responsibility for the purely editorial work. On the first of these points, I have always identified investigations of my own as such with explicit references.

In presenting the details I have tried throughout to keep to the same aim that guided the Vorlesungen über das Ikosaeder: to assume no specific prior knowledge on the reader's part. Of course, this brought difficulties of its own. Often I had to begin farther back, letting the real aim of the investigation recede into the background; more than once I had to forgo the simplest picture of a subject when another seemed more elementary, and so on. It was also to make the account easier to understand that I kept, almost everywhere, to a very detailed treatment and to an inductive progression from the particular to the general.

Professor Klein gave me the most active support in all my work. He went over all my plans and drafts with the greatest care, discussed them with me, and drew my attention to places where they fell short. Finally, he corrected all the proof sheets with me. Without such \NFolio{I}{VIII}support I could not even have written, for example, the opening chapters of the third part, but my repeated trips to Göttingen proved far more valuable still for what they gave me intellectually: every time, the brilliant conversation and the lectures of my revered teacher sent me home with new strength and new enthusiasm for going on with the work. — Having had the benefit of Mr. Klein's full involvement in this way, I may also say here on his behalf, in turn, that he recognizes in this work the successful realization of the plan he has long cherished.

I am especially grateful to the publisher, both for the readiness with which he met every request concerning the printing while it was under way, and for the handsome form he has given the book. — As for the second volume, finally, I hope to have it follow in \(1^1/_2\) to 2 years.

\Sp{Braunschweig}, August 12\textsuperscript{th}, 1890.

\Right{\textbf{Robert Fricke.}}
\clearpage\NFolio{I}{IX}\ChapTitle{\SecMark{R1-h2}{Table of contents}Table of contents.}
\TocPart{Part I.}{Introduction to the study of elliptic modular functions.}{1-1-0}
\TocChap{Chapter 1.}{On the invariants of the biquadratic binary form.}{1-1-1}
\TocSec{§ 1.}{The form \(f(z_1, z_2)\) and its irrational invariants}{3}{1-1-1-s1}
\TocSec{§ 2.}{Irrational invariants \(A\), \(B\), \(C\)}{4}{1-1-1-s2}
\TocSec{§ 3.}{How \(A\), \(B\), \(C\) behave when the factors of \(f\) are reordered}{6}{1-1-1-s3}
\TocSec{§ 4.}{Equivalence of two forms with the order of the factors unchanged. First canonical form of \(f\)}{7}{1-1-1-s4}
\TocSec{§ 5.}{On the equivalence of a form \(f\) to itself}{9}{1-1-1-s5}
\TocSec{§ 6.}{On the equivalence of two forms with the factors in any order}{11}{1-1-1-s6}
\TocSec{§ 7.}{The rational invariants of the form \(f\)}{12}{1-1-1-s7}
\TocSec{§ 8.}{The rational invariants in explicit form}{13}{1-1-1-s8}
\TocSec{§ 9.}{The invariants \(g_2\), \(g_3\) and the absolute invariant \(J\)}{15}{1-1-1-s9}
\TocSec{§ 10.}{The second canonical form of \(f\)}{16}{1-1-1-s10}
\TocSec{§ 11.}{Some geometry of the second canonical form}{17}{1-1-1-s11}
\TocSec{§ 12.}{Third canonical form of \(f\)}{18}{1-1-1-s12}
\TocSec{§ 13.}{More on the third canonical form. Connection with the theory of the regular solids}{20}{1-1-1-s13}
\TocSec{§ 14.}{Normal forms of the elliptic integral of the first kind}{22}{1-1-1-s14}
\TocSec{§ 15.}{Names of the normal forms. Historical remarks}{24}{1-1-1-s15}
\TocChap{Chapter 2.}{On the periods of the elliptic integral of the first kind.}{1-1-2}
\TocSec{§ 1.}{Primitive pairs of periods of the integral of the first kind}{27}{1-1-2-s1}
\TocSec{§ 2.}{The periods as invariants. Dependence on the rational invariants. Normalization of the periods}{30}{1-1-2-s2}
\TocSec{§ 3.}{Setting up the differential equation for the normalized periods}{33}{1-1-2-s3}
\TocSec{§ 4.}{Fundamental theorems on the dependence of the normalized periods on \(J\)}{35}{1-1-2-s4}
\TocSec{§ 5.}{Choice of a particular primitive pair of periods}{37}{1-1-2-s5}
\TocSec{§ 6.}{Dissection of the \(J\)-plane. Meaning of the conventions of the preceding section}{39}{1-1-2-s6}
\NFolio{I}{X}\TocSec{§ 7.}{The setup near a singular point}{41}{1-1-2-s7}
\TocSec{§ 8.}{Preliminary determination of the numbers \(k_1\), \(k_2\)}{43}{1-1-2-s8}
\TocSec{§ 9.}{Carrying out the investigation at the singular point \(J=0\)}{45}{1-1-2-s9}
\TocSec{§ 10.}{Carrying out the investigation at the singular point \(J=1\)}{48}{1-1-2-s10}
\TocSec{§ 11.}{Results near \(J=\infty\) and the corresponding calculation of \(\Omega_2\)}{50}{1-1-2-s11}
\TocSec{§ 12.}{Calculation of the limiting value of \(\Omega_1\) for \(J=\infty\)}{51}{1-1-2-s12}
\TocSec{§ 13.}{Settling the singular point \(J=\infty\). Historical remarks}{55}{1-1-2-s13}
\TocSec{§ 14.}{Branching of the periods \(\omega_1\), \(\omega_2\) over the \(J\)-plane}{57}{1-1-2-s14}
\TocSec{§ 15.}{The period ratio \(\omega\) as a function of \(J\)}{59}{1-1-2-s15}
\TocSec{§ 16.}{Third-order differential equation for \(\omega(J)\). The \(s\)-functions}{62}{1-1-2-s16}
\TocChap{Chapter 3.}{On certain conformal maps and the triangle functions that arise from them.}{1-1-3}
\TocSec{§ 1.}{Replacing the Riemann surfaces that arise with simpler figures}{65}{1-1-3-s1}
\TocSec{§ 2.}{A figure showing the relation between \(\lambda\) and \(J\)}{69}{1-1-3-s2}
\TocSec{§ 3.}{Transferring the \(\lambda\)-plane onto the surface of the sphere}{71}{1-1-3-s3}
\TocSec{§ 4.}{Looking back at the second chapter}{73}{1-1-3-s4}
\TocSec{§ 5.}{Figures illustrating the relation between \(\mu\) and \(J\)}{74}{1-1-3-s5}
\TocSec{§ 6.}{On the relation of a circular-arc triangle to the half-plane of \(J\)}{76}{1-1-3-s6}
\TocSec{§ 7.}{Figures illustrating the relation of \(\lambda\) to \(\mu\)}{80}{1-1-3-s7}
\TocSec{§ 8.}{Circular transformation. Theorems on circular-arc triangles}{82}{1-1-3-s8}
\TocSec{§ 9.}{On symmetry with respect to a circle}{85}{1-1-3-s9}
\TocSec{§ 10.}{The law of symmetry. Direct and indirect circular transformations}{88}{1-1-3-s10}
\TocSec{§ 11.}{The significance of the law of symmetry for the function \(\mu(J)\)}{90}{1-1-3-s11}
\TocSec{§ 12.}{A general discussion of the significance of the law of symmetry in function theory}{92}{1-1-3-s12}
\TocSec{§ 13.}{Definition and fundamental properties of the triangle functions, or \(s\)-functions}{93}{1-1-3-s13}
\TocSec{§ 14.}{Series expansions for a branch of the \(s\)-function}{94}{1-1-3-s14}
\TocSec{§ 15.}{Third-order differential equation for the \(s\)-function}{96}{1-1-3-s15}
\TocSec{§ 16.}{List of \(s\)-functions already encountered}{98}{1-1-3-s16}
\TocSec{§ 17.}{Classification of the triangle functions}{102}{1-1-3-s17}
\TocSec{§ 18.}{The \(s\)-functions of the first kind}{103}{1-1-3-s18}
\TocSec{§ 19.}{The \(s\)-functions of the second kind}{106}{1-1-3-s19}
\TocSec{§ 20.}{The \(s\)-functions of the third kind}{108}{1-1-3-s20}
\TocSec{§ 21.}{The triangle figures for \(\omega(\lambda)\) and \(\omega(J)\)}{110}{1-1-3-s21}
\TocChap{Chapter 4.}{Developing the definitions and fundamental problems of a theory of elliptic modular functions.}{1-1-4}
\TocSec{§ 1.}{Legendre's relation}{116}{1-1-4-s1}
\TocSec{§ 2.}{The rational invariants \(g_2\), \(g_3\), \(\Delta\) as functions of the periods \(\omega_1\), \(\omega_2\)}{117}{1-1-4-s2}
\TocSec{§ 3.}{Functional determinants of the forms \(g_2\), \(g_3\), \(\Delta\)}{118}{1-1-4-s3}
\TocSec{§ 4.}{The periods of the integral of the second kind as functions of \(\omega_1\), \(\omega_2\)}{121}{1-1-4-s4}
\TocSec{§ 5.}{Calculation of the Hessian determinant \(H(\log \Delta)\)}{122}{1-1-4-s5}
\NFolio{I}{XI}\TocSec{§ 6.}{Maps given by \(\omega(J)\) and \(\zeta(J)\). The icosahedral and modulus equations}{124}{1-1-4-s6}
\TocSec{§ 7.}{Form-theoretic comparison of the icosahedral equation and the modulus equation}{125}{1-1-4-s7}
\TocSec{§ 8.}{Further comparison of the icosahedral and modular forms}{127}{1-1-4-s8}
\TocSec{§ 9.}{Analogy in the function-theoretic treatment of the two form problems}{130}{1-1-4-s9}
\TocSec{§ 10.}{On algebraic equations with a variable parameter}{131}{1-1-4-s10}
\TocSec{§ 11.}{Extending algebraic concepts to transcendental equations}{133}{1-1-4-s11}
\TocSec{§ 12.}{Group-theoretic comparison of the icosahedral equation and the modulus equation}{135}{1-1-4-s12}
\TocSec{§ 13.}{Formulating the general fundamental problem}{137}{1-1-4-s13}
\TocSec{§ 14.}{The group-theoretic fundamental problem}{139}{1-1-4-s14}
\TocSec{§ 15.}{The function-theoretic fundamental problem}{141}{1-1-4-s15}
\TocSec{§ 16.}{Elliptic modular forms}{143}{1-1-4-s16}
\TocChap{Chapter 5.}{Analytic representations of doubly periodic functions and modular forms.}{1-1-5}
\TocSec{§ 1.}{Differences in notation}{145}{1-1-5-s1}
\TocSec{§ 2.}{The functions \(\wp(u)\) and \(\wp'(u)\); doubly periodic functions}{147}{1-1-5-s2}
\TocSec{§ 3.}{Analytic representations of the functions \(\wp(u)\), \(\wp'(u)\)}{149}{1-1-5-s3}
\TocSec{§ 4.}{Doubly infinite series for \(g_2\) and \(g_3\)}{151}{1-1-5-s4}
\TocSec{§ 5.}{Singly infinite series for \(g_2\), \(g_3\) and the periods \(\eta_1\), \(\eta_2\)}{152}{1-1-5-s5}
\TocSec{§ 6.}{Product representation of the discriminant \(\Delta\); the modulus equation in explicit form}{153}{1-1-5-s6}
\TocSec{§ 7.}{The function \(\sigma(u\,|\,\omega_1, \omega_2)\)}{155}{1-1-5-s7}
\TocSec{§ 8.}{Product representation of the \(\sigma\)-function}{156}{1-1-5-s8}
\TocSec{§ 9.}{Representation of doubly periodic functions in terms of \(\sigma(u)\)}{157}{1-1-5-s9}
\TocSec{§ 10.}{The functions \(\sigma_{\lambda, \mu}(u\,|\,\omega_1, \omega_2)\)}{158}{1-1-5-s10}
\TocSec{§ 11.}{Transition to the \(\vartheta\)-functions}{159}{1-1-5-s11}

\TocPart{Part II.}{Treatment of the fundamental problem in group theory.}{1-2-0}
\TocChap{Chapter 1.}{On linear substitutions of one variable and their geometric interpretation.}{1-2-1}
\TocSec{§ 1.}{Classification of linear substitutions of one variable}{163}{1-2-1-s1}
\TocSec{§ 2.}{Geometric interpretation of substitutions with distinct fixed points in special positions}{165}{1-2-1-s2}
\TocSec{§ 3.}{Projection of the resulting figures onto the surface of the sphere}{169}{1-2-1-s3}
\TocSec{§ 4.}{Path curves and level lines for general positions of the fixed points}{170}{1-2-1-s4}
\NFolio{I}{XII}\TocSec{§ 5.}{Treatment of parabolic substitutions}{172}{1-2-1-s5}
\TocSec{§ 6.}{On the substitutions that occur in the \(s\)-functions of the first and second kinds}{175}{1-2-1-s6}
\TocSec{§ 7.}{Substitutions of the \(s\)-function \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{7}; J\right)\)}{177}{1-2-1-s7}
\TocSec{§ 8.}{The kinds of modular substitutions, as seen from the modular tessellation}{179}{1-2-1-s8}
\TocSec{§ 9.}{A preliminary arithmetic study of the modular substitutions}{181}{1-2-1-s9}
\TocSec{§ 10.}{The notions of equivalence and fundamental domain for a group of linear substitutions}{183}{1-2-1-s10}
\TocSec{§ 11.}{Shape of the fundamental domain of a cyclic group in the hyperbolic and parabolic cases}{186}{1-2-1-s11}
\TocSec{§ 12.}{Continued: the case of an elliptic substitution \(V\). Freedom in the shape of the fundamental domain of a cyclic group}{189}{1-2-1-s12}
\TocSec{§ 13.}{Special considerations for elliptic modular substitutions}{192}{1-2-1-s13}
\TocSec{§ 14.}{Conventions for parabolic and hyperbolic modular substitutions}{194}{1-2-1-s14}
\TocSec{§ 15.}{Substitutions of a variable \(z\) that represent indirect circular transformations}{196}{1-2-1-s15}
\TocSec{§ 16.}{Extension of a cyclic group of non-loxodromic substitutions of the first kind by associated reflections}{200}{1-2-1-s16}
\TocSec{§ 17.}{Fundamental domains for the extended groups just considered}{203}{1-2-1-s17}
\TocChap{Chapter 2.}{On the modular group and the corresponding tessellation of the \(\omega\) half-plane.}{1-2-2}
\TocSec{§ 1.}{Preliminary remarks on the fundamental domain of the modular group}{208}{1-2-2-s1}
\TocSec{§ 2.}{Closer look at the fundamental domain. Negative part of the proof}{211}{1-2-2-s2}
\TocSec{§ 3.}{Continued: positive part of the proof}{212}{1-2-2-s3}
\TocSec{§ 4.}{Singly and multiply equivalent points}{216}{1-2-2-s4}
\TocSec{§ 5.}{The substitutions \(S\) and \(T\) as generators of the modular group}{218}{1-2-2-s5}
\TocSec{§ 6.}{Covering the \(\omega\) half-plane by equivalent circular-arc triangles with angles \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), 0}{220}{1-2-2-s6}
\TocSec{§ 7.}{Extension of the modular group by reflections}{223}{1-2-2-s7}
\TocSec{§ 8.}{The fundamental domain of the extended modular group}{227}{1-2-2-s8}
\TocSec{§ 9.}{Comparison of the fundamental domains of the original and extended modular groups}{230}{1-2-2-s9}
\TocSec{§ 10.}{Generating operations of the extended modular group}{232}{1-2-2-s10}
\TocSec{§ 11.}{Transformation of the modular tessellation into itself. Rational real points}{234}{1-2-2-s11}
\TocSec{§ 12.}{Projection of the modular tessellation into a figure of straight-sided triangles}{239}{1-2-2-s12}
\NFolio{I}{XIII}\TocChap{Chapter 3.}{On integral binary quadratic forms and the conjugacy of modular substitutions.}{1-2-3}
\TocSec{§ 1.}{Terminology for quadratic forms}{243}{1-2-3-s1}
\TocSec{§ 2.}{On the equivalence of quadratic forms}{244}{1-2-3-s2}
\TocSec{§ 3.}{Representation and reduction of forms of negative determinant}{246}{1-2-3-s3}
\TocSec{§ 4.}{Number of substitutions giving the equivalence of two forms of negative determinant}{247}{1-2-3-s4}
\TocSec{§ 5.}{Criteria for reduced forms. Finiteness of the number of classes}{248}{1-2-3-s5}
\TocSec{§ 6.}{Representation of forms of positive determinant}{250}{1-2-3-s6}
\TocSec{§ 7.}{Setup for transforming a form of positive determinant into itself}{252}{1-2-3-s7}
\TocSec{§ 8.}{Account of Pell's equation}{253}{1-2-3-s8}
\TocSec{§ 9.}{Construction of all substitutions that transform a form of positive determinant into itself}{255}{1-2-3-s9}
\TocSec{§ 10.}{Position in the \(\omega\) half-plane of the semicircle representing a form of positive determinant}{256}{1-2-3-s10}
\TocSec{§ 11.}{On reduced forms and their periods; solution of the equivalence problem}{258}{1-2-3-s11}
\TocSec{§ 12.}{Criteria for reduced forms. Finiteness of the number of classes}{259}{1-2-3-s12}
\TocSec{§ 13.}{Existence proof for the least positive solution of Pell's equation}{260}{1-2-3-s13}
\TocSec{§ 14.}{Transformation of modular substitutions}{261}{1-2-3-s14}
\TocSec{§ 15.}{Conjugacy in the elliptic and parabolic cases}{263}{1-2-3-s15}
\TocSec{§ 16.}{Conjugacy of hyperbolic substitutions}{265}{1-2-3-s16}
\TocSec{§ 17.}{Conjugacy of the cyclic subgroups of the modular group}{268}{1-2-3-s17}
\TocChap{Chapter 4.}{A discussion of a particular subgroup of the modular group.}{1-2-4}
\TocSec{§ 1.}{Definition of the subgroups \(\Gamma'\) and \(\overline{\Gamma}'\)}{270}{1-2-4-s1}
\TocSec{§ 2.}{The fundamental domain for \(\overline{\Gamma}'\)}{272}{1-2-4-s2}
\TocSec{§ 3.}{The generators of \(\overline{\Gamma}'\) and \(\Gamma'\)}{275}{1-2-4-s3}
\TocSec{§ 4.}{The simplest fundamental domain for \(\Gamma'\)}{276}{1-2-4-s4}
\TocSec{§ 5.}{An approach to relating the subgroup \(\Gamma'\) to the whole group \(\Gamma\)}{278}{1-2-4-s5}
\TocSec{§ 6.}{System of representatives and index for the subgroup \(\Gamma'\). The notation \(\Gamma_6\) in place of \(\Gamma'\)}{282}{1-2-4-s6}
\TocSec{§ 7.}{\(\Gamma_6\) as a normal subgroup}{284}{1-2-4-s7}
\TocSec{§ 8.}{The finite group \(G_6\) corresponding to \(\Gamma_6\). The subgroup \(\Gamma_2\) and the three conjugate subgroups \(\Gamma_3\)}{285}{1-2-4-s8}
\TocSec{§ 9.}{The fundamental domains \(F_3\) of the conjugate \(\Gamma_3\)}{289}{1-2-4-s9}
\TocSec{§ 10.}{A further look at the fundamental domain \(F_6\) of the subgroup \(\Gamma_6\)}{292}{1-2-4-s10}
\TocSec{§ 11.}{Folding the fundamental domain \(F_6\) into the dihedrally divided sphere. Relation of the dihedral tessellation to the modular tessellation}{294}{1-2-4-s11}
\TocSec{§ 12.}{Interpretation of the group \(G_6\) on the dihedrally divided sphere. Regularity of the fundamental domain \(F_6\)}{297}{1-2-4-s12}
\NFolio{I}{XIV}\TocSec{§ 13.}{Bending the fundamental domains \(F_3\) together into simply covered planes. Irregularity of the \(F_3\)}{299}{1-2-4-s13}
\TocSec{§ 14.}{The symmetry of the domains \(F_3\). The regular-symmetric domain \(F_6\)}{303}{1-2-4-s14}
\TocSec{§ 15.}{Preliminary remarks on the function-theoretic significance of the subgroup \(\Gamma_6\)}{305}{1-2-4-s15}
\TocChap{Chapter 5.}{General approach to treating the subgroups of the modular group.}{1-2-5}
\TocSec{§ 1.}{Index and system of representatives of a given subgroup \(\Gamma_\mu\)}{308}{1-2-5-s1}
\TocSec{§ 2.}{Fundamental domain \(F_\mu\) for the given subgroup \(\Gamma_\mu\)}{310}{1-2-5-s2}
\TocSec{§ 3.}{Covering the \(\omega\) half-plane with polygons corresponding to the subgroup \(\Gamma_\mu\). Generating \(\Gamma_\mu\)}{314}{1-2-5-s3}
\TocSec{§ 4.}{Transformation of subgroups. Conjugate and normal subgroups}{315}{1-2-5-s4}
\TocSec{§ 5.}{On the fundamental polygons of conjugate and normal subgroups}{318}{1-2-5-s5}
\TocSec{§ 6.}{On the finite groups \(G_\mu\) and \(G_{2\mu}\) corresponding to a normal subgroup \(\Gamma_\mu\)}{320}{1-2-5-s6}
\TocSec{§ 7.}{General considerations for breaking down the groups \(G_\mu\) into their subgroups}{322}{1-2-5-s7}
\TocSec{§ 8.}{Significance of the preceding section for the fundamental group-theoretic problem. Systematic solution of the problem}{325}{1-2-5-s8}
\TocSec{§ 9.}{Bending the fundamental domain of a subgroup \(\Gamma_\mu\) together to form a closed surface. Genus \(p\) of a subgroup \(\Gamma_\mu\)}{328}{1-2-5-s9}
\TocSec{§ 10.}{Special considerations for the normal subgroups \(\Gamma_\mu\). Regularity and symmetry of the corresponding surfaces \(F_\mu\)}{333}{1-2-5-s10}
\TocSec{§ 11.}{Partial regularity or symmetry of the surfaces \(F_\mu\) for relatively normal subgroups \(\Gamma_\mu\)}{337}{1-2-5-s11}
\TocSec{§ 12.}{Calculation of the genus \(p\) of a subgroup. Diophantine equation for normal subgroups}{339}{1-2-5-s12}
\TocChap{Chapter 6.}{Defining all subgroups of the modular group by means of the surfaces \(F_\mu\).}{1-2-6}
\TocSec{§ 1.}{Method of defining subgroups by means of surfaces \(F_\mu\): the branching theorem}{344}{1-2-6-s1}
\TocSec{§ 2.}{Relation between the divided surface \(F_\mu\) and the \(\omega\) half-plane}{346}{1-2-6-s2}
\TocSec{§ 3.}{Spreading the surface \(F_\mu\) out in the \(\omega\) half-plane. Proof of the branching theorem}{349}{1-2-6-s3}
\TocSec{§ 4.}{Spherical nets of the regular solids and the normal subgroups \(\Gamma_\mu\) of genus \(p=0\)}{353}{1-2-6-s4}
\NFolio{I}{XV}\TocSec{§ 5.}{Subgroups \(\Gamma_{\{n\}}\) corresponding to the functions \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right)\)}{356}{1-2-6-s5}
\TocSec{§ 6.}{Role of the \(\Gamma_{\{n\}}\). Division of the subgroups into classes}{360}{1-2-6-s6}
\TocSec{§ 7.}{Discussion of a normal subgroup \(\Gamma_{72}\) of class six}{364}{1-2-6-s7}
\TocSec{§ 8.}{Definition of a normal subgroup \(\Gamma_{168}\) of class seven}{369}{1-2-6-s8}
\TocSec{§ 9.}{Finite group \(G_{168}\). Subgroups \(G_7\) and \(G_{21}\) of \(G_{168}\)}{374}{1-2-6-s9}
\TocSec{§ 10.}{28 symmetry lines of \(F_{168}\). Subgroups \(G_3\) and \(G_6\) of \(G_{168}\)}{376}{1-2-6-s10}
\TocSec{§ 11.}{21 shortest lines of \(F_{168}\). Subgroups \(G_8\), \(G_4\), \(G_2\) of \(G_{168}\)}{379}{1-2-6-s11}
\TocSec{§ 12.}{Four-groups \(G_4\) and octahedral groups \(G_{24}\) in \(G_{168}\)}{382}{1-2-6-s12}
\TocChap{Chapter 7.}{On the congruence groups of level \(n\) contained in the modular group.}{1-2-7}
\TocSec{§ 1.}{The principal congruence group of level \(n\)}{387}{1-2-7-s1}
\TocSec{§ 2.}{Modular substitutions considered modulo \(n\). Group \(G_{\mu(n)}\) corresponding to \(\Gamma_{\mu(n)}\)}{389}{1-2-7-s2}
\TocSec{§ 3.}{Homogeneous substitutions and their groups}{392}{1-2-7-s3}
\TocSec{§ 4.}{Calculation of the index \(\mu(n)\) of the principal congruence group of level \(n\)}{395}{1-2-7-s4}
\TocSec{§ 5.}{Principal congruence groups of the preceding chapter}{397}{1-2-7-s5}
\TocSec{§ 6.}{General remarks on congruence groups of level \(n\)}{399}{1-2-7-s6}
\TocSec{§ 7.}{On an important principle of group theory}{402}{1-2-7-s7}
\TocSec{§ 8.}{Illustration of this principle with the \(G_{72}\) of level 6}{406}{1-2-7-s8}
\TocSec{§ 9.}{Reduction of the problem of classifying the subgroups of \(G_{\mu(n)}\). Historical remarks}{409}{1-2-7-s9}
\TocSec{§ 10.}{The branching scheme of normal congruence groups}{412}{1-2-7-s10}
\TocSec{§ 11.}{Congruence character of subgroups of class \(n\). Scope of congruence groups}{416}{1-2-7-s11}
\TocChap{Chapter 8.}{The cyclic subgroups of the groups \(G_{\frac{q(q^2-1)}{2}}\), \(G_{q(q^2-1)}\) and \(\overline{G}_{q(q^2-1)}\) belonging to prime level \(q\).}{1-2-8}
\TocSec{§ 1.}{Galois’s imaginary numbers}{420}{1-2-8-s1}
\TocSec{§ 2.}{Imaginary form of the group \(G_{\frac{q(q^2-1)}{2}}\)}{424}{1-2-8-s2}
\TocSec{§ 3.}{The cyclic subgroups \(G_q\) of order \(q\)}{427}{1-2-8-s3}
\TocSec{§ 4.}{The cyclic subgroups \(G_{\frac{q-1}{2}}\) of order \(\frac{q-1}{2}\)}{428}{1-2-8-s4}
\TocSec{§ 5.}{The cyclic subgroups \(G_{\frac{q+1}{2}}\) of order \(\frac{q+1}{2}\)}{432}{1-2-8-s5}
\TocSec{§ 6.}{Set of all cyclic subgroups. Reference to the surface \(F_{\frac{q(q^2-1)}{2}}\)}{434}{1-2-8-s6}
\TocSec{§ 7.}{The cyclic subgroups of the homogeneous \(G_{q(q^2-1)}\)}{438}{1-2-8-s7}
\TocSec{§ 8.}{Cyclic subgroups of the \(\overline{G}_{q(q^2-1)}\) in the case \(q=4h+1\)}{440}{1-2-8-s8}
\NFolio{I}{XVI}\TocSec{§ 9.}{Cyclic subgroups of the \(\overline{G}_{q(q^2-1)}\) in the case \(q=4h-1\)}{445}{1-2-8-s9}
\TocSec{§ 10.}{Symmetric transformations of the surface \(F_{\frac{q(q^2-1)}{2}}\) into itself}{446}{1-2-8-s10}
\TocChap{Chapter 9.}{Enumeration of all non-cyclic subgroups of the group \(G_{\frac{q(q^2-1)}{2}}\) belonging to prime level \(q\).}{1-2-9}
\TocSec{§ 1.}{On the generating substitutions of the group \(G_{\{n\}}\) belonging to an arbitrary number \(n\)}{452}{1-2-9-s1}
\TocSec{§ 2.}{Dyck's theorem on the generation of groups holohedrically isomorphic to \(G_{\{n\}}\)}{455}{1-2-9-s2}
\TocSec{§ 3.}{Subgroups that contain a cyclic \(G_q\)}{457}{1-2-9-s3}
\TocSec{§ 4.}{The half-metacyclic subgroups at an arbitrary level \(n\)}{460}{1-2-9-s4}
\TocSec{§ 5.}{Decomposition of the surface \(F_{\frac{q(q^2-1)}{2}}\) into \(\frac{q-1}{2}\) rings of polygons}{462}{1-2-9-s5}
\TocSec{§ 6.}{Subgroups of dihedral type}{465}{1-2-9-s6}
\TocSec{§ 7.}{Putting the rings of polygons together to form the surface}{468}{1-2-9-s7}
\TocSec{§ 8.}{Subgroups of four-group type}{471}{1-2-9-s8}
\TocSec{§ 9.}{Subgroups of tetrahedral and octahedral type}{476}{1-2-9-s9}
\TocSec{§ 10.}{Construction and enumeration of the subgroups of icosahedral type}{479}{1-2-9-s10}
\TocSec{§ 11.}{Conditions on the order of a subgroup of \(G_{\frac{q(q^2-1)}{2}}\)}{483}{1-2-9-s11}
\TocSec{§ 12.}{Proof that the given decomposition of \(G_{\frac{q(q^2-1)}{2}}\) is complete}{485}{1-2-9-s12}
\TocSec{§ 13.}{Simplicity of \(G_{\frac{q(q^2-1)}{2}}\). Galois's theorem. Concluding remarks}{488}{1-2-9-s13}

\TocPart{Part III.}{Treatment of the fundamental problem in function theory.}{1-3-0}
\TocChap{Chapter 1.}{Foundations of Riemann's theory of algebraic functions and their integrals.}{1-3-1}
\TocSec{§ 1.}{The many-sheeted Riemann surface \(F_n\) over a plane}{493}{1-3-1-s1}
\TocSec{§ 2.}{Algebraic functions belonging to the surface \(F_n\) under consideration}{496}{1-3-1-s2}
\TocSec{§ 3.}{Integrals of the surface \(F_n\)}{500}{1-3-1-s3}
\TocSec{§ 4.}{Potentials of the surface \(F_n\)}{504}{1-3-1-s4}
\TocSec{§ 5.}{Statement of the existence theorem for any given surface \(F_n\). Plan of the proof}{508}{1-3-1-s5}
\TocSec{§ 6.}{Solution of the boundary value problem for circular regions}{512}{1-3-1-s6}
\TocSec{§ 7.}{Description of the method of combination in a special case}{514}{1-3-1-s7}
\TocSec{§ 8.}{Construction of potentials of the third and first kinds}{518}{1-3-1-s8}
\NFolio{I}{XVII}\TocSec{§ 9.}{Lemmas on potentials and integrals of the first kind}{523}{1-3-1-s9}
\TocSec{§ 10.}{The \(2p\) potentials and the \(p\) integrals of the first kind on \(F_n\)}{525}{1-3-1-s10}
\TocSec{§ 11.}{The \(p\) normal integrals of the first kind on \(F_n\)}{528}{1-3-1-s11}
\TocSec{§ 12.}{Integrals, in particular the normal integrals, of the second kind on \(F_n\)}{530}{1-3-1-s12}
\TocChap{Chapter 2.}{Continuation of Riemann's theory of algebraic functions.}{1-3-2}
\TocSec{§ 1.}{Algebraic functions on a surface \(F_n\) of genus \(p=0\)}{533}{1-3-2-s1}
\TocSec{§ 2.}{Algebraic functions on a surface \(F_n\) of genus \(p=1\)}{536}{1-3-2-s2}
\TocSec{§ 3.}{Algebraic functions on a surface \(F_n\) of arbitrary genus}{540}{1-3-2-s3}
\TocSec{§ 4.}{Functions \(\varphi\) on a surface \(F_n\) of higher genus}{543}{1-3-2-s4}
\TocSec{§ 5.}{The Riemann–Roch theorem}{546}{1-3-2-s5}
\TocSec{§ 6.}{Extension of the Riemann–Roch theorem to \(p=0\) and \(p=1\). A particular application of it for \(p>1\)}{549}{1-3-2-s6}
\TocSec{§ 7.}{The Brill–Noether reciprocity theorem. Special functions}{551}{1-3-2-s7}
\TocSec{§ 8.}{Introducing the language of analytic geometry}{556}{1-3-2-s8}
\TocSec{§ 9.}{Curves in the space \(R_\nu\) of \(\nu\) dimensions}{558}{1-3-2-s9}
\TocSec{§ 10.}{Equivalent systems of points. Homogeneous coordinates. The projective point of view}{561}{1-3-2-s10}
\TocSec{§ 11.}{On the normal curves \(C_m\)}{564}{1-3-2-s11}
\TocSec{§ 12.}{Rational and elliptic normal curves in particular}{566}{1-3-2-s12}
\TocSec{§ 13.}{The cases \(p>1\): the normal curve of the \(\varphi\)}{569}{1-3-2-s13}
\TocSec{§ 14.}{The cases \(p>1\): the hyperelliptic case}{571}{1-3-2-s14}
\TocChap{Chapter 3.}{General solution of the fundamental problem in function theory.}{1-3-3}
\TocSec{§ 1.}{Conversion of the polygons or closed surfaces \(F_\mu\) into Riemann surfaces}{574}{1-3-3-s1}
\TocSec{§ 2.}{Functions \(\omega(J)\) and \(s(J)\) on the Riemann surface \(F_\mu\)}{577}{1-3-3-s2}
\TocSec{§ 3.}{The functions on \(F_\mu^{(J)}\) viewed as functions of \(\omega\)}{582}{1-3-3-s3}
\TocSec{§ 4.}{Character of \(z(\omega)\) and \(j(\omega)\) as the modular functions sought for the \(\Gamma_\mu\)}{585}{1-3-3-s4}
\TocSec{§ 5.}{Full systems of moduli of the \(\Gamma_\mu\) and the corresponding resolvents of the modulus equation}{589}{1-3-3-s5}
\TocSec{§ 6.}{General discussion of symmetric subgroups}{593}{1-3-3-s6}
\TocSec{§ 7.}{Hauptmoduln and systems of moduli of symmetric subgroups}{595}{1-3-3-s7}
\TocSec{§ 8.}{Moduli of conjugate and normal subgroups}{599}{1-3-3-s8}
\TocSec{§ 9.}{Details on normal subgroups}{602}{1-3-3-s9}
\TocSec{§ 10.}{Galois problems and their resolvents}{607}{1-3-3-s10}
\TocChap{Chapter 4.}{The modular functions belonging to the normal subgroups of genus \(p=0\).}{1-3-4}
\TocSec{§ 1.}{Solution for levels 1--5. Fixing the Galois Hauptmoduln}{612}{1-3-4-s1}
\TocSec{§ 2.}{Introducing the modular forms belonging to the Galois Hauptmoduln}{615}{1-3-4-s2}
\NFolio{I}{XVIII}\TocSec{§ 3.}{Final specification of the modular forms \(\lambda_1\), \(\lambda_2\), and so on.}{618}{1-3-4-s3}
\TocSec{§ 4.}{Relations of \(g_2\), \(g_3\) to the \(\lambda_1\), \(\lambda_2\) etc. Form problems}{620}{1-3-4-s4}
\TocSec{§ 5.}{The single-valued modular forms \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\), and \(\sqrt[12]{\Delta}\)}{623}{1-3-4-s5}
\TocSec{§ 6.}{Homogeneous groups belonging to the \(\lambda_1\), \(\lambda_2\) etc.}{628}{1-3-4-s6}
\TocSec{§ 7.}{Six groups \(\Gamma_6\) of level five and the corresponding \(F_6\)}{634}{1-3-4-s7}
\TocSec{§ 8.}{Setting up the resolvent of degree six}{636}{1-3-4-s8}
\TocSec{§ 9.}{More on the resolvent of degree six}{641}{1-3-4-s9}
\TocSec{§ 10.}{System of moduli of the \(\mathsf{A}_\gamma\). Affect of the resolvent of degree six}{643}{1-3-4-s10}
\TocSec{§ 11.}{Five groups \(\Gamma_5\) of level five and the corresponding \(F_5\)}{646}{1-3-4-s11}
\TocSec{§ 12.}{Setting up the resolvent of degree five}{648}{1-3-4-s12}
\TocChap{Chapter 5.}{On modular functions that can be constructed from the Galois Hauptmoduln.}{1-3-5}
\TocSec{§ 1.}{Hyperelliptic cases \(\Gamma_{48}\) and \(\Gamma_{120}\)}{651}{1-3-5-s1}
\TocSec{§ 2.}{Single-valued modular functions \(\sqrt[n]{\lambda}\), \(\sqrt[n]{1-\lambda}\), and so on.}{656}{1-3-5-s2}
\TocSec{§ 3.}{Congruence moduli among the quantities \(\sqrt[n]{\lambda}\) and so on.}{659}{1-3-5-s3}
\TocSec{§ 4.}{A closer study of the congruence moduli \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1-\lambda}\)}{663}{1-3-5-s4}
\TocSec{§ 5.}{Behavior of \(\varphi\), \(\psi\), \(\chi\) under arbitrary modular substitutions}{667}{1-3-5-s5}
\TocSec{§ 6.}{A list of further congruence moduli}{670}{1-3-5-s6}
\TocSec{§ 7.}{Galois systems of levels 6, 8, 9, 16}{676}{1-3-5-s7}
\TocSec{§ 8.}{A list of some congruence groups of level six}{679}{1-3-5-s8}
\TocSec{§ 9.}{Congruence moduli \(x(\omega)\) and \(y(\omega)\) of level six}{682}{1-3-5-s9}
\TocSec{§ 10.}{The 72 transformations of the \(C_3\) into itself. Geometric theorems}{686}{1-3-5-s10}
\TocSec{§ 11.}{The moduli \(\sqrt[3]{\lambda(\lambda-1)}\), \(\sqrt{\xi^3-1}\). The normal \(\Gamma_6\)}{688}{1-3-5-s11}
\TocChap{Chapter 6.}{Systems of moduli \(z_\alpha\) and \(\mathsf{A}_\gamma\) of level seven.}{1-3-6}
\TocSec{§ 1.}{Introduction of the modular forms \(z_\alpha\) and the curve \(C_4\)}{692}{1-3-6-s1}
\TocSec{§ 2.}{Geometric meaning of the points \(a\), \(b\), \(c\) on \(C_4\)}{695}{1-3-6-s2}
\TocSec{§ 3.}{The eight inflection triangles and the eight \(G_{21}\). Choice of particular \(z_\alpha\)}{697}{1-3-6-s3}
\TocSec{§ 4.}{Deriving the equation of the \(C_4\). The real branch}{701}{1-3-6-s4}
\TocSec{§ 5.}{168 ternary substitutions. Additional remarks}{703}{1-3-6-s5}
\TocSec{§ 6.}{Collineations of periods 2 and 3 in \(G_{168}\)}{706}{1-3-6-s6}
\TocSec{§ 7.}{Collineation groups \(G_6\), \(G_4\), and \(G_{24}\) in \(G_{168}\)}{710}{1-3-6-s7}
\TocSec{§ 8.}{The three kinds of conics through eight points \(b\)}{713}{1-3-6-s8}
\TocSec{§ 9.}{Cubic contact curves of \(C_4\) and their distinguished system}{716}{1-3-6-s9}
\TocSec{§ 10.}{Introduction of the system of moduli \(\mathsf{A}_\gamma\)}{719}{1-3-6-s10}
\TocSec{§ 11.}{Relations between \(\sqrt{\delta_\nu}\) and \(\mathsf{A}_\gamma\). System of substitutions of the \(\mathsf{A}_\gamma\)}{722}{1-3-6-s11}
\TocSec{§ 12.}{The sextic space curve of the \(\mathsf{A}_\gamma\)}{726}{1-3-6-s12}
\TocSec{§ 13.}{\(C_6\) of the \(\mathsf{A}_\gamma\) as the curve of cone vertices for a net of quadrics}{728}{1-3-6-s13}
\NFolio{I}{XIX}\TocChap{Chapter 7.}{The Galois problem of degree 168 and its resolvents of degrees 8 and 7. --- Closing remarks.}{1-3-7}
\TocSec{§ 1.}{The three covariants of the biquadratic ternary form \(f(z_\alpha)\)}{732}{1-3-7-s1}
\TocSec{§ 2.}{\(\Phi\), \(\Psi\), \(\mathsf{X}\) as modular forms of level one. Problem of degree 168}{735}{1-3-7-s2}
\TocSec{§ 3.}{The problem of the \(\mathsf{A}_\gamma\). A word on the extended problems}{737}{1-3-7-s3}
\TocSec{§ 4.}{Function-theoretic construction of the resolvents of degree eight}{741}{1-3-7-s4}
\TocSec{§ 5.}{Form-theoretic resolvents of degree eight}{746}{1-3-7-s5}
\TocSec{§ 6.}{Two function-theoretic resolvents of degree seven}{749}{1-3-7-s6}
\TocSec{§ 7.}{Expressions for the moduli \(\tau\) belonging to the \(\Gamma_7\) in terms of the \(z_\alpha\)}{754}{1-3-7-s7}
\TocSec{§ 8.}{Form-theoretic resolvents of degree seven}{756}{1-3-7-s8}
\TocSec{§ 9.}{Comparison of levels 5 and 7. Plan for what follows}{759}{1-3-7-s9}
\TocSec{§ 10.}{Significance of modular functions for the theory of general linear-automorphic functions}{762}{1-3-7-s10}

\clearpage
\UnitStart{1-1-0}{2}{I. Introduction to the study of elliptic modular functions}{4}
\NFolio{I}{1}\PartHead{Part I.}{Introduction to the study of elliptic modular functions.}
The account of the properties of elliptic modular functions that follows is an extended continuation of the theory of the icosahedron. Let us use this name here, in the narrower sense, for the work that makes up the first part of the “Vorlesungen über das Ikosaeder”\Fn{F. Klein, \emph{Vorlesungen über das Ikosaeder und die Auflösung der Gleichungen vom fünften Grade} (Leipzig 1884). We cite this book for short as “Ikos.”}. For the purposes of these introductory remarks we need not yet go into the nature of this continuation; we wish to stress here only that it is an \emph{extended} continuation. The very name “elliptic” modular functions will suggest that what follows is closely bound up with elliptic functions in general. For that reason it is very desirable to be able to assume that the reader knows the basic properties of these functions\Fn{Since it is primarily the form Weierstrass gave to the theory of elliptic functions that concerns us here, the only aids to its study we can name are: Schwarz, \emph{Formeln und Lehrsätze zum Gebrauche der elliptischen Functionen} (Göttingen, since 1885); Halphen, \emph{Traité des fonctions elliptiques et de leurs applications} vols. I, II (Paris, 1886, 1888).}. Even so, several considerations require us to go into parts of the theory of elliptic functions in more detail here in the first, second, and fifth chapters that follow. In part this seemed necessary so that we could easily refer back to them in the later parts of the book; but the available textbooks on elliptic functions also do not set out some important lines of reasoning in the form we need here. This applies chiefly to the points of view from invariant theory that \NFolio{I}{2}chapter 1 presents\Fn{In recent years invariant theory has gained considerable ground in the field of elliptic functions, notably through the inclusion of \emph{covariants}; cf. Klein: \emph{Über hyperelliptische Sigmafunctionen} (Math. Ann. vol. 27, 1886), and Pick: \emph{Zur Theorie der elliptischen Functionen} (vol. 28 of the Annalen, 1886), works to which Halphen also refers in the second volume of his work just cited. We leave this work on covariants out of the text.}. We could far more readily have referred the reader, for the second chapter, which deals with the periods of the elliptic integral of the first kind, to the relevant account in Halphen's work. But it seemed necessary to include this chapter if only to preserve the continuity of our account. To carry this brief survey of the first part a little further, chapter 3 brings in a certain class of conformal maps and so gives a view that draws together all we have done up to that point and brings it to a provisional close. On this basis we can set out in chapter 4 the two main problems to be dealt with in our study of elliptic modular functions. Ch. 5 is essentially a collection of formulas for doubly periodic functions.

\clearpage
\UnitStart{1-1-1}{3}{I, 1. On the invariants of the biquadratic binary form}{4}
\NFolio{I}{3}\ChapNo{Chapter 1.}\ChapTitle{On the invariants of the biquadratic binary form.}
\SecHead{\SecMark{1-1-1-s1}{§ 1. The form f(z₁, z₂) and its irrational invariants}}{§ 1.}{The form \(f(z_1, z_2)\) and its irrational invariants.}
For the biquadratic binary form we will use the usual notation
\[f(z_1, z_2) = az_1^4 + 4bz_1^3z_2 + 6cz_1^2z_2^2 + 4dz_1z_2^3 + ez_2^4,\tag{1}\]
which we turn into inhomogeneous form, where convenient, by the substitution \(z_1 = z\), \(z_2 = 1\). Ordinarily the only expressions defined as invariants of this form are those expressed \emph{rationally} in the coefficients and having the property of invariance. But we shall very soon see examples showing that \emph{algebraic} functions of the coefficients can also have the character of invariants. We shall call these \emph{irrational invariants}, as opposed to the rational ones. In the next section we intend to start from the simplest irrational quantities of this kind, and later to go on from there, for example, to study the rational invariants as well.

The following line of reasoning leads to some irrational invariants, and in particular to the simplest ones. Rational functions of the roots of the equation \(f = 0\) are also rational in the coefficients \(a\), \(b \ldots\) only if they involve the roots symmetrically. So if we can form \emph{rational but nonsymmetric combinations of the roots} that have the property of invariance, they will certainly be quantities of the kind we have described.

To look at this more closely, we split \(f(z_1, z_2)\) into its linear factors, using homogeneous notation:
\[\begin{gathered} f(z_1, z_2) \\ = (z_2^{(1)}z_1 - z_1^{(1)}z_2)(z_2^{(2)}z_1 - z_1^{(2)}z_2)(z_2^{(3)}z_1 - z_1^{(3)}z_2)(z_2^{(4)}z_1 - z_1^{(4)}z_2). \end{gathered} \tag{2}\]
The five coefficients \(a\), \(b \ldots\) are formed from the eight quantities \(z_k^{(i)}\) in a way that is easy to see. The \(z_k^{(i)}\) do, however, remain \NFolio{I}{4}arbitrary to this extent: we may still multiply \(z_1^{(i)}\), \(z_2^{(i)}\) by a common factor \(\nu_i\), and the four \(\nu_i\) need only satisfy the single condition that their product be one.

Rather than ask about invariants at once, let us first ask when a rational function of the \(z_k^{(i)}\) that is homogeneous in the quantities \(z_1^{(i)}\), \(z_2^{(i)}\) in each pair depends \emph{only} on the five coefficients \(a\), \(b \ldots\) of the form \(f\). Because of the freedom in choosing the factors \(\nu_i\) just discussed, our function of the \(z_k^{(i)}\) must be of the same order in each of the subsequent pairs of quantities \(z_1^{(i)}\), \(z_2^{(i)}\) as in the first, \(z_1^{(1)}\), \(z_2^{(1)}\); otherwise a different choice of the \(\nu_i\) would change the value of the function. If the order in each pair \(z_1^{(i)}\), \(z_2^{(i)}\) is \(m\), the relation of the \(z_k^{(i)}\) to the coefficients shows that the function of the \(z_k^{(i)}\) in question \emph{can be interpreted as a function of the coefficients alone and is homogeneous in them of dimension \(m\).}

As special cases we mention first the rational functions in which the four pairs \(z_1^{(i)}\), \(z_2^{(i)}\) enter symmetrically. These give us the rational functions of the coefficients. Alongside them, the \emph{integral} rational functions of the \(z_k^{(i)}\) are especially important. They give algebraic functions of the coefficients that are always finite for finite values of the coefficients, and so can be called \emph{integral algebraic functions of the five coefficients \(a\), \(b\), \(c\), \(d\), \(e\).}

\SecHead{\SecMark{1-1-1-s2}{§ 2. The irrational invariants A, B, C of the form f}}{§ 2.}{The irrational invariants \(A\), \(B\), \(C\) of the form \(f\).}
We now seek invariants of the form \(f\) by forming simultaneous invariants of its linear factors. We know from the outset that the following determinants are such invariants:
\[(i, k) = z_1^{(i)}z_2^{(k)} - z_2^{(i)}z_1^{(k)}. \tag{1}\]

Under a linear substitution of \(z_1\), \(z_2\) they acquire the determinant \(r\) of the substitution as a factor. Thus if \((i, k)'\) is the corresponding determinant formed for the transformed form, we have
\[(i, k)' = r \cdot (i, k);\]
that is, \((i, k)\) is of weight 1. There are six determinants of this kind in all, provided we do not count a change of sign in a single determinant as a substantial change.

We choose the six expressions
\[(1, 2), \quad (1, 3), \quad (1, 4), \quad (3, 4), \quad (4, 2), \quad (2, 3),\]
and then have the following identity relating them:
\[(1, 2)(3, 4) + (1, 3)(4, 2) + (1, 4)(2, 3) = 0. \tag{2}\]

\NFolio{I}{5}By the results of the preceding section, no single one of these determinants is yet an irrational invariant of \(f\), since it contains only two of the four pairs \(z_1^{(i)}\), \(z_2^{(i)}\). But it is clear at once that we need only multiply two determinants that have no upper index in common to get functions of \(a\), \(b\), \(c\), \(d\), \(e\) of the kind we want. In all we thus get three products as invariants of \(f\), precisely the terms of identity (2) above. We denote them for short by \(A\), \(B\), and \(C\):
\[A = (1, 2)(3, 4), \quad B = (1, 3)(4, 2), \quad C = (1, 4)(2, 3). \tag{3}\]
\emph{These three invariants are linked by the relation}
\[A + B + C = 0\tag{4}\]
\emph{and, when a linear substitution is applied to \(z_1\), \(z_2\), give rise to the equations}
\[A' = r^2A, \quad B' = r^2B, \quad C' = r^2C, \tag{5}\]
where \(r\) again denotes the determinant of the substitution.

The ratios of \(A\), \(B\), \(C\) are the simplest \emph{absolute invariants} of \(f\). If we put a minus sign in front of them, we get what are usually called in geometry the \emph{cross-ratios} of the four points on a line represented by \(f = 0\). If, for example, we write
\[-\frac{A}{B} = \lambda,\]
then from (4) we find the following expressions for the six possible ratios of \(A\), \(B\), \(C\):
\[\begin{array}{lll} -\frac{A}{B} = \lambda, & -\frac{B}{A} = \frac{1}{\lambda}, & -\frac{C}{A} = \frac{\lambda - 1}{\lambda}, \\ -\frac{A}{C} = \frac{\lambda}{\lambda - 1}, & -\frac{B}{C} = \frac{1}{1 - \lambda}, & -\frac{C}{B} = 1 - \lambda. \end{array} \tag{6}\]
In these we recognize the familiar set of six values that belong together as the cross-ratios of four points\Fn{Cf. the textbooks of modern geometry or of invariant theory, for example Clebsch, \emph{Theorie der binären Formen} \Go{en-f-I-169}{p. 169} f.}.

Let us also consider the case in which any two of the four linear factors of \(f\) coincide. Clearly one of the invariants \(A\), \(B\), \(C\) then vanishes, while the other two become equal and opposite. Of the six values of the cross-ratio, two become 0, two become 1, and two become \(\infty\).

\NFolio{I}{6}\SecHead{\SecMark{1-1-1-s3}{§ 3. How A, B, C behave when the factors of f are reordered}}{§ 3.}{How \(A\), \(B\), \(C\) behave when the factors of \(f\) are reordered.}
The first thing to see here is how \(A\), \(B\), \(C\) change if we change the order of the linear factors of \(f\). Following the notation for the determinants, we label these four factors 1, 2, 3, 4. They admit 24 different permutations, which form a \emph{group}\Fn{Here we immediately use what was done in “Ikos.” I, ch. 1, especially \Go{en-1-1-1-s5}{§§ 5}, 7.}. As is well known, this group is holohedrically isomorphic to the group of rotations of the octahedron and, like that group, has a normal subgroup of order four, the four-group. It is simply the following four even permutations
\[\begin{array}{llll} 1, & 2, & 3, & 4 \\ 2, & 1, & 4, & 3 \\ 3, & 4, & 1, & 2 \\ 4, & 3, & 2, & 1, \end{array}\]
counting the identity permutation as one of them, that form this four-group. \emph{Under the four permutations of this four-group our three invariants \(A\), \(B\), \(C\) remain completely unchanged}, as we see at once from their definition (3) \Go{en-1-1-1-s2}{§ 2}.

The substitutions of the four-group can replace a given linear factor, say 1, by any other, and for each specified replacement of 1 there is just one of the four substitutions that makes it. It follows that we shall see all the changes in \(A\), \(B\), \(C\) if we leave the index 1 in place and make the six permutations still possible among the other three. Let us put the result straight into a table, whose arrangement should need no further explanation:
\[\begin{array}{r|llll|rrr} \hline\hline \text{I} & 1, & 2, & 3, & 4 & A, & B, & C \\ \text{II} & 1, & 3, & 4, & 2 & B, & C, & A \\ \text{III} & 1, & 4, & 2, & 3 & C, & A, & B \\ \text{IV} & 1, & 2, & 4, & 3 & -A, & -C, & -B \\ \text{V} & 1, & 4, & 3, & 2 & -C, & -B, & -A \\ \text{VI} & 1, & 3, & 2, & 4 & -B, & -A, & -C\end{array} \tag{1}\]

\NFolio{I}{7}Thus under the six permutations of the last three linear factors, \(A\), \(B\), \(C\) are themselves rearranged in ways that would be exactly analogous to those permutations were it not for the minus sign in the last three rows. But even this small inconvenience is easily overcome if we introduce as three new invariants \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) the \emph{differences} of \(A\), \(B\), \(C\), as follows:
\[\mathsf{A} = B - C, \quad \mathsf{B} = C - A, \quad \Gamma = A - B. \tag{2}\]
They then satisfy the obvious relation
\[\mathsf{A} + \mathsf{B} + \Gamma = 0\tag{3}\]
and express \(A\), \(B\), \(C\) in the form
\[3A = -\mathsf{B} + \Gamma, \quad 3B = -\Gamma + \mathsf{A}, \quad 3C = -\mathsf{A} + \mathsf{B}.\]
Indeed, our table above now turns into this one:
\[\begin{array}{r|llll|lll} \hline\hline \text{I} & 1, & 2, & 3, & 4 & \mathsf{A}, & \mathsf{B}, & \Gamma \\ \text{II} & 1, & 3, & 4, & 2 & \mathsf{B}, & \Gamma, & \mathsf{A} \\ \text{III} & 1, & 4, & 2, & 3 & \Gamma, & \mathsf{A}, & \mathsf{B} \\ \text{IV} & 1, & 2, & 4, & 3 & \mathsf{A}, & \Gamma, & \mathsf{B} \\ \text{V} & 1, & 4, & 3, & 2 & \Gamma, & \mathsf{B}, & \mathsf{A} \\ \text{VI} & 1, & 3, & 2, & 4 & \mathsf{B}, & \mathsf{A}, & \Gamma\end{array} \tag{4}\]
\emph{Thus the permutations of the linear factors that leave \(1\) (or any other factor) fixed give exactly all the possible permutations of the invariants \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\).}

\SecHead{\SecMark{1-1-1-s4}{§ 4. Equivalence of two forms with the order of the factors unchanged. First canonical form of f}}{§ 4.}{Equivalence of two forms with the order of the factors unchanged. First canonical form of \(f\).}
A convenient way to explain the significance of the invariants \(A\), \(B\), \(C\) is to discuss a problem that is one of the main objects of all invariant theory. If we call two forms equivalent when they can be obtained from one another by a linear transformation of the variables, the problem is to decide whether two given forms \(f\) and \(f'\) are equivalent and, if they are, to give all the linear substitutions that take \(f\) into \(f'\). This last task reduces to the other task of finding the linear substitutions of the variables that take \(f\) into itself.

Now let \(f\) again be our biquadratic binary form and let it be split into linear factors as in (2) \Go{en-1-1-1-s1}{§ 1}. The \NFolio{I}{8}questions we have just raised are then answered precisely by the invariants \(A\), \(B\), \(C\), \emph{provided we take the order of the linear factors as fixed once and for all.} The reason, as we shall see at once, is that we can use a linear substitution of determinant 1 to put \(f\) into a canonical form in which the invariants \(A\), \(B\), \(C\), or two of them, which by (4) \Go{en-1-1-1-s2}{§ 2} comes to the same thing, give the coefficients in the simplest possible way.

We begin with the obvious remark that every biquadratic binary form is taken into itself, with the order of its factors unchanged, by any of the four substitutions
\[z_1' = i^\alpha z_1, \quad z_2' = i^\alpha z_2 \quad (\alpha = 0, 1, 2, 3).\]
The determinant of such a substitution is \((-1)^\alpha\), hence \(+1\) or \(-1\) according as \(\alpha\) is even or odd. Now if we have any substitution of determinant \(r\) taking \(f\) into a canonical form, then by multiplying the right sides of its formulas by \(i^\alpha\) we can get from that one substitution a total of four different substitutions taking \(f\) into the canonical form in question. Clearly two of these substitutions have determinant \(+r\) and the other two \(-r\). From now on we will always refer to four such substitutions together as “\emph{four substitutions of determinant \(\pm r\)}.”

Let us now consider the four special substitutions of determinant \(\pm 1\):
\[\begin{aligned} y_1 &= \frac{i^\alpha\sqrt{(4, 2)}}{\sqrt{(1, 4)}\sqrt{(1, 2)}}(z_2^{(1)}z_1 - z_1^{(1)}z_2), \\ y_2 &= \frac{i^\alpha\sqrt{(1, 2)}}{\sqrt{(1, 4)}\sqrt{(4, 2)}}(z_2^{(4)}z_1 - z_1^{(4)}z_2). \end{aligned} \tag{1}\]
Here \((i, k)\) again denotes the two-by-two determinant of \Go{en-1-1-1-s2}{§ 2}, and for each of the three determinants that occur in (1) we may choose the sign of the square root \(\sqrt{(i, k)}\) at will. A short calculation then gives the transformed form \(f\), split into its factors:
\[f = y_1(y_2 - y_1)(Ay_1 + By_2)y_2. \tag{2}\]
We have thus reached what we will henceforth call the \emph{first canonical form of \(f\)}.

Starting from (2), we now solve the problem of the equivalence of \(f\) to a second form \(f'\), keeping the order of the factors. Suppose we have put \(f'\), by a substitution entirely analogous to (1), into the form \NFolio{I}{9}\[f' = y_1'(y_2' - y_1')(A'y_1' + B'y_2')y_2',\]
and let us examine \(f\) and \(f'\) in this first canonical form. If there is to be a linear substitution of \(y_1\), \(y_2\) of determinant \(r\) that transforms \(f\) into \(f'\) so that the first factor of \(f\) goes into the first of \(f'\) and so on, then, first of all, since \(A\), \(B\), \(C\) are invariants, the following conditions must hold:
\[A' = r^2A, \quad B' = r^2B, \quad C' = r^2C,\]
any one of which, of course, follows from the other two. \emph{Whenever these conditions hold, \(f\) and \(f'\) are indeed equivalent with the order of the factors preserved}, for one form is taken into the other by the four substitutions of determinant \(\pm r\):
\[y_1' = i^\alpha\sqrt{r}y_1, \quad y_2' = i^\alpha\sqrt{r}y_2.\]

The invariants \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) serve the present purpose just as well as \(A\), \(B\), \(C\). We can therefore put our result this way too: \emph{two given forms are equivalent factor by factor if their corresponding invariants \(\mathsf{A}'\), \(\mathsf{B}'\), \(\Gamma'\) and \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) are proportional:}
\[\mathsf{A}' = r^2\mathsf{A}, \quad \mathsf{B}' = r^2\mathsf{B}, \quad \Gamma' = r^2\Gamma. \tag{3}\]

If this condition is met, there are four substitutions of determinant \(\pm r\) that take \(f\) into \(f'\) in the required way.

\SecHead{\SecMark{1-1-1-s5}{§ 5. On the equivalence of a form f to itself}}{§ 5.}{On the equivalence of a form \(f\) to itself.}
With the results of the preceding section in hand, we can now easily settle the question of the equivalence of a form to itself. The number of substitutions that take a form into itself without changing the order of the factors was four, but it increases considerably once we stop attending to the order of the linear factors. Applying any of the 24 permutations to these factors gives us a new arrangement of the form \(f\), which we call \(f'\) to distinguish it from the original. We then have to decide whether \(f\) and \(f'\) are equivalent in the sense of the preceding section.

But by (4) \Go{en-1-1-1-s3}{§ 3} the invariants of \(f'\), which we denote by \(\mathsf{A}'\), \(\mathsf{B}'\), \(\Gamma'\), are nothing other than a permutation of \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) themselves. If the permutation of the linear factors belonged to the four-group named above, then we have at once
\[\mathsf{A}' = \mathsf{A}, \quad \mathsf{B}' = \mathsf{B}, \quad \Gamma' = \Gamma.\]
Since this meets the requirement (3) \Go{en-1-1-1-s4}{§ 4}, we can give, for \NFolio{I}{10}every biquadratic binary form, without attaching any further importance to the order of the linear factors, \emph{sixteen substitutions of determinant \(\pm 1\), all of which transform the form into itself.}

If we interpret \(f\) geometrically by the four points of a line corresponding to \(f = 0\), the four substitutions
\[z_1' = i^\alpha z_1, \quad z_2' = i^\alpha z_2\]
leave this quadruple of points completely unchanged. Thus the sixteen transformations of the form into itself amount to only \emph{four} geometrically distinct ones. This agrees with the familiar theorem of geometry \emph{that four points on a line can always be mapped projectively onto themselves in four ways.}

In general there are no substitutions beyond those sixteen that take \(f\) into itself. For if a permutation of the linear factors of \(f\) not belonging to the four-group were also to lead to an \(f'\) equivalent to \(f\) in the special sense of the preceding section, then by (4) \Go{en-1-1-1-s3}{§ 3} the \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) would have to be proportional to a permutation of themselves other than the identity. We assume here that no two of the four linear factors of \(f\) coincide. Then the invariants \(A\), \(B\), \(C\) are all nonzero, or, what amounts to the same thing, no two of the invariants \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) coincide.

With this assumption let us try making the invariants \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) in arrangement II of (4) \Go{en-1-1-1-s3}{§ 3} proportional to their original arrangement:
\[\mathsf{B} : \Gamma : \mathsf{A} = \mathsf{A} : \mathsf{B} : \Gamma.\]
It is plain that in that case, in keeping with arrangement III,
\[\Gamma : \mathsf{A} : \mathsf{B} = \mathsf{A} : \mathsf{B} : \Gamma\]
also holds. The invariants then take special values such that
\[\mathsf{A} : \mathsf{B} : \Gamma = 1 : \varrho : \varrho^2,\]
where \(\varrho\) denotes a complex cube root of unity. We call the case of these special values of the invariants the \emph{equianharmonic case. Besides the \(16\) substitutions of determinant \(\pm 1\) that transform the form \(f\) into itself in the general case too, there are now, corresponding to arrangements II and III, another \(2 \cdot 16\) substitutions of determinants \(\pm\varrho\) and \(\pm\varrho^2\), respectively, which also take \(f\) into itself.}

Finally, if \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) in their original order turn out to be proportional to one of the arrangements IV, V, VI, then one of the invariants vanishes and the other two become equal and \NFolio{I}{11}opposite. We speak then of the \emph{harmonic case} and have, for arrangement IV, for example,
\[\mathsf{A} = -\mathsf{A}, \quad \mathsf{B} = -\Gamma, \quad \Gamma = -\mathsf{B}.\]
It follows easily: \emph{In the harmonic case, besides the \(16\) substitutions of determinant \(\pm 1\) of the general case, there are a further \(16\) substitutions of determinant \(\pm i\) that transform the form \(f\) into itself.}

\SecHead{\SecMark{1-1-1-s6}{§ 6. On the equivalence of two forms with the factors in any order}}{§ 6.}{On the equivalence of two forms with the factors in any order.}
When we take up the problem posed at the beginning of the fourth section in its general form, we shall see at once that this takes us beyond the point we have reached in invariant theory. For if a form \(f\) with invariants \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) is to be equivalent to a second form \(f'\) with invariants \(\mathsf{A}'\), \(\mathsf{B}'\), \(\Gamma'\), without requiring in particular that the first factor of \(f\) correspond to the first of \(f'\) and so on, we can first rearrange the factors of \(f\) so that the two forms again have precisely this special equivalence. In rearranging \(f\) we permute our invariants \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) in one of the six possible ways. By bringing in the results above we arrive at this theorem: The forms \(f\) and \(f'\) are always equivalent if a factor of proportionality \(r^2\) can be found that makes the three quantities \(\mathsf{A}'\), \(\mathsf{B}'\), \(\Gamma'\) proportional to the other three \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\), with the latter taken in some order. One form then goes into the other by 16 substitutions of determinant \(\pm r\).

If we were to express this result in formulas, we would obviously have to write down six proportions side by side between \(\mathsf{A}'\), \(\mathsf{B}'\), and so on, one of which would hold in each particular case. To avoid this inconvenience, we are led to consider symmetric combinations of \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\). This brings us to the \emph{rational invariants} of the biquadratic binary form \(f\), which let us solve the general equivalence problem at hand in the simplest way.

\NFolio{I}{12}\SecHead{\SecMark{1-1-1-s7}{§ 7. The rational invariants of the form f}}{§ 7.}{The rational invariants of the form \(f\).}
If we think of \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) as the roots of a cubic equation, they are completely determined by their symmetric combinations:
\[\begin{aligned} G_1 &= \mathsf{A} + \mathsf{B} + \Gamma, \\ G_2 &= \mathsf{B}\Gamma + \Gamma\mathsf{A} + \mathsf{A}\mathsf{B}, \\ G_3 &= \mathsf{A}\mathsf{B}\Gamma.\end{aligned} \tag{1}\]
Of these the first vanishes identically by (3) \Go{en-1-1-1-s3}{§ 3}, while for \(G_2\) and \(G_3\) we find that linear substitutions applied to \(f\) give the equations
\[G_2' = r^4G_2, \quad G_3' = r^6G_3.\tag{2}\]

If we also recall how the irrational invariants are expressed in terms of the quantities \(z_1^{(i)}\), \(z_2^{(i)}\) in (3) \Go{en-1-1-1-s2}{§ 2}, it follows that \(G_2\) is homogeneous of dimension two, and \(G_3\) of dimension three, in each pair \(z_1^{(i)}\), \(z_2^{(i)}\). Since in both cases we are also dealing with integral rational combinations of the \(z_k^{(i)}\), what we said in section 1 gives: \emph{\(G_2\) and \(G_3\) are integral rational functions of the coefficients of \(f\), and are homogeneous in those coefficients of the second and third degrees, respectively.} We defer expressing them explicitly in the coefficients until the next section, and for now sum up what we have found in the theorem: \emph{Every biquadratic binary form has two rational invariants \(G_2\), \(G_3\) of weights four and six, which are integral functions homogeneous in the coefficients of degrees two and three, respectively.}

Since \(G_2\) and \(G_3\) completely determine the three invariants \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) up to their order, we fill the gap left in the last section with the theorem: Two forms \(f\) and \(f'\) are equivalent if and only if their corresponding invariants \(G_2\), \(G_3\) and \(G_2'\), \(G_3'\) allow us to find a quantity \(r\) satisfying the conditions
\[G_2' = r^4G_2, \quad G_3' = r^6G_3.\]
Clearly this amounts to saying \emph{that equivalent forms must have the same \Sp{absolute invariant}}
\[\frac{G_2^3}{G_3^2}.\]

We return here once more to the special cases of \Go{en-1-1-1-s5}{§ 5}, since the rational invariants characterize them in the simplest \NFolio{I}{13}way. We can calculate at once from (1): \emph{The condition for the equianharmonic case is}
\[G_2 = 0,\]
\emph{and that for the harmonic case is}
\[G_3 = 0.\]

If \(f = 0\) has a double root, the product \(A \cdot B \cdot C\) vanishes; apart from a numerical factor, this product is the same as
\[(\mathsf{B} - \Gamma)(\Gamma - \mathsf{A})(\mathsf{A} - \mathsf{B}).\]
But the square of this quantity is an integral symmetric function of \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) and therefore, since \(G_1 = 0\), an integral rational function of \(G_2\) and \(G_3\). We set it equal to \(4 \cdot 36^3 \cdot \Delta\) and call \(\Delta\) the \emph{discriminant of the biquadratic binary form \(f\).} A simple calculation gives:
\[-4 \cdot 36^3 \cdot \Delta = 4G_2^3 + 27G_3^2. \tag{3}\]

\SecHead{\SecMark{1-1-1-s8}{§ 8. The rational invariants in explicit form}}{§ 8.}{The rational invariants in explicit form.}
In \(G_2\), \(G_3\) we have found two invariants that will be very important later on, and we shall now express them in terms of the coefficients of the form \(f\). It would take a very long calculation if, following the course we have taken so far, we were actually to write \(G_2\), \(G_3\) out first as symmetric functions of \(z_1^{(i)}\), \(z_2^{(i)}\) and then deduce their expressions in the coefficients of the binary form. Instead we will proceed indirectly, using not only the fact that \(G_2\), \(G_3\) are invariants but also what we already know, that these quantities are integral functions homogeneous of the second and third degrees in the coefficients of \(f\). We are justified in doing this because we no longer have to prove the existence of the invariants \(G_2\), \(G_3\). We divide the argument into three steps.

Written out in full, our form was
\[f(z_1, z_2) = az_1^4 + 4bz_1^3z_2 + 6cz_1^2z_2^2 + 4dz_1z_2^3 + ez_2^4.\]
First make the linear substitution of determinant 1
\[z_1 = \sigma y_1, \quad z_2 = \frac{1}{\sigma} \cdot y_2,\]
with \(\sigma\) an arbitrary constant. Clearly the coefficients of the transformed form become
\[\sigma^4a, \quad \sigma^2b, \quad c, \quad \frac{1}{\sigma^2}d, \quad \frac{1}{\sigma^4}e,\]
while \(G_2\) and \(G_3\) must remain entirely unchanged. Now \NFolio{I}{14}the latter are integral combinations of the coefficients, homogeneous of the second and third degrees, respectively. It follows \emph{that \(G_2\) must be a linear combination of the following expressions:}
\[ae, \quad bd, \quad c^2,\]
\emph{and \(G_3\) the same kind of combination of the quantities:}
\[ace, \quad bcd, \quad ad^2, \quad b^2e, \quad c^3.\]

Second, suppose we have written \(G_2\) and \(G_3\) as homogeneous linear combinations of the quantities just named, with undetermined coefficients. We seek to determine those coefficients by a second linear transformation of determinant 1, under which \(G_2\), \(G_3\) must again remain unchanged. The following substitution is convenient:
\[z_1 = y_1, \quad z_2 = y_1 + y_2.\]
The coefficients of the new form are, in order,
\[a + 4b + 6c + 4d + e, \quad b + 3c + 3d + e, \quad c + 2d + e, \quad d + e, \quad e.\]
Substituting the new coefficients into the expressions written down for \(G_2\) and \(G_3\) and equating the new values that result with the corresponding original values of \(G_2\), \(G_3\), we find \emph{that these quantities, as functions of the coefficients, must be defined as follows:}
\[\begin{aligned} G_2 &= k(ae - 4bd + 3c^2), \\ G_3 &= k'(ace + 2bcd - ad^2 - eb^2 - c^3). \end{aligned} \tag{1}\]

Here \(k\) and \(k'\) are numerical factors that we still have to determine, as our third step. For this we go back to the canonical form
\[f = y_1(y_2 - y_1)(Ay_1 + By_2)y_2\]
and calculate for it the expressions on the right of the two equations (1). We find:
\[\begin{aligned} G_2 &= k \cdot \frac{A^2 + AB + B^2}{12}, \\ G_3 &= -k' \cdot \frac{(A - B)(2A^2 + 2B^2 + 5AB)}{432}. \end{aligned} \tag{2}\]
Comparing these with the original definition of \(G_2\) and \(G_3\) in (1) \Go{en-1-1-1-s7}{§ 7} and using the relation of \(A\), \(B\), \(C\) to \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) readily gives \emph{the following numerical values for \(k\), \(k'\):}
\[k = -36, \quad k' = 432. \tag{3}\]
This gives us the explicit expressions for \(G_2\), \(G_3\).

\NFolio{I}{15}\SecHead{\SecMark{1-1-1-s9}{§ 9. The invariants g₂, g₃ and the absolute invariant J}}{§ 9.}{The invariants \(g_2\), \(g_3\) and the absolute invariant \(J\).}
What matters in the invariants \(G_2\), \(G_3\) is clearly not the factors \(k\), \(k'\) but the integral functions of the coefficients \(a\), \(b \ldots\) that they multiply. So from now on, in place of \(G_2\), \(G_3\), we will \emph{introduce these integral functions themselves, which we will call \(g_2\), \(g_3\), as invariants of \(f\)}\Fn{The invariants \(g_2\), \(g_3\), which we will often need later, are historically among the first examples of the general notion of invariants conceived by Cayley. See Cayley's first paper in the “Cambridge Mathem. Journal” vol. 4, p. 193 (1845), where the invariant we call \(g_2\) here does in fact appear. Boole, too, took a direct part in these early investigations; we owe to him the discovery of the invariant \(g_3\), as well as the expression of the discriminant in terms of \(g_2\), \(g_3\). See \Go{en-f-I-209}{p. 209} of the volume just cited. Cayley's paper in question is reprinted in his \emph{Collected Mathematical Papers} vol. I, \Go{en-f-I-80}{p. 80}–94 (Cambridge 1888).}. So we set:
\[\begin{aligned} g_2 &= ae - 4bd + 3c^2, \\ g_3 &= ace + 2bcd - ad^2 - b^2e - c^3. \end{aligned} \tag{1}\]

The \emph{discriminant} \(\Delta\), defined by (3) \Go{en-1-1-1-s7}{§ 7}, now takes the following form:
\[\Delta = g_2^3 - 27g_3^2. \tag{2}\]

We have already formed, in passing, an \emph{absolute invariant} from \(G_2\) and \(G_3\). From now on we shall \emph{choose the ratio \(g_2^3 : \Delta\) for this invariant and denote it by \(J\).} We then have
\[J = \frac{g_2^3}{\Delta}, \quad J - 1 = \frac{27g_3^2}{\Delta}, \tag{3}\]
two equations that we write together as a single continued proportion:
\[J : J - 1 : 1 = g_2^3 : 27g_3^2 : \Delta. \tag{4}\]

We can easily read off from formulas (2) of the preceding section the relation of this rational absolute invariant \(J\) to the irrational absolute invariant \(\lambda = -\frac{A}{B}\) that we found earlier. We again write the resulting equation as a proportion:
\[J : J - 1 : 1 = 4(\lambda^2 - \lambda + 1)^3 : (2\lambda^3 - 3\lambda^2 - 3\lambda + 2)^2 : 27\lambda^2(1 - \lambda)^2. \tag{5}\]

This equation is a very familiar one in the theory of the regular solids. See “Ikos.” p. 44, where the six forms of the cross-ratio
\[\lambda, \quad \frac{1}{\lambda}, \quad 1 - \lambda, \quad \frac{1}{1 - \lambda}, \quad \frac{\lambda}{\lambda - 1}, \quad \frac{\lambda - 1}{\lambda}\]
\NFolio{I}{16}also appear in their role as the \emph{six substitutions of a dihedral group}. And indeed the substitutions
\[Z = \frac{1}{J}, \quad z_1 : z_2 = \frac{2\lambda - 1 - i\sqrt{3}}{2\lambda - 1 + i\sqrt{3}}\]
take equation (5) into the form
\[Z : Z - 1 : 1 = \left(\frac{z_1^3 - z_2^3}{2}\right)^2 : \left(\frac{z_1^3 + z_2^3}{2}\right)^2 : -(z_1z_2)^3,\]
which we now recognize as the more familiar form of the \emph{dihedral equation} for \(n = 3\) (“Ikos.” p. 60).

\SecHead{\SecMark{1-1-1-s10}{§ 10. The second canonical form of f}}{§ 10.}{The second canonical form of \(f\).}
We can get a direct picture of what the invariants \(g_2\) and \(g_3\) mean for the equivalence of two forms by discussing a second canonical form for biquadratic binary forms, whose coefficients are expressed in terms of \(g_2\) and \(g_3\) in the simplest way. For brevity, let us leave out of the statement of the following theorem the special cases in which one of these invariants vanishes. We can then prove: \emph{A biquadratic binary form \(f\) with invariants \(g_2\) and \(g_3\) can be put in \(16\) ways, by linear substitutions of determinant \(\pm 1\), into the form we call the second canonical form:}
\[f = y_2(4y_1^3 - g_2y_1y_2^2 - g_3y_2^3). \tag{1}\]
In it \(y_2\) is a simple linear factor, so only forms \(f\) with at least \emph{one simple} linear factor can be put into the form (1).

Here too it is not our intention to give, by lengthy calculations, the actual form of the substitutions that can take a general form into this special one. Instead we will satisfy ourselves that the theorem just stated is correct by a short indirect argument.

Suppose that a general form \(f\) with invariants \(g_2\) and \(g_3\) is equivalent to a special form \(f'\) the first three of whose five coefficients are to meet these requirements: \(a' = 0\), \(b' = 1\), \(c' = 0\). Suppose, in addition, that the equivalence is realized by 16 substitutions of determinant \(\pm 1\).

By the theorems we have proved, the only condition for this is that \(g_2\) and \(g_3\) are also the invariants of \(f'\); for forms with the same invariants \(g_2\), \(g_3\) are taken into \NFolio{I}{17}one another by 16 linear substitutions of determinant \(\pm 1\). But when we substitute in the required equations
\[\begin{aligned} g_2 &= a'e' - 4b'd' + 3c'^2, \\ g_3 &= a'c'e' + 2b'c'd' - a'd'^2 - b'^2e' - c'^3\end{aligned}\]
the special values of the first three coefficients, we find
\[g_2 = -4d', \quad g_3 = -e'.\]
Thus for the form \(f'\) equivalent to \(f\) we have arrived at exactly the right side of (1)\Fn{The harmonic and equianharmonic cases are like the general case, except that the reduction to the canonical form (1) is effected by \(2 \cdot 16\) and \(3 \cdot 16\) substitutions, respectively.}.

Following Weierstrass's notation, we now split the cubic factor of \(f\) in (1) into its linear factors\Fn{Cf. Schwarz, \emph{Formeln und Lehrsätze zum Gebrauche der elliptischen Functionen} \Go{en-f-I-12}{p. 12}.}:
\[y_2(4y_1^3 - g_2y_1y_2^2 - g_3y_2^3) = 4y_2(y_1 - e_1y_2)(y_1 - e_2y_2)(y_1 - e_3y_2). \tag{2}\]
If we now calculate the invariants \(A\), \(B\), \(C\) as in \Go{en-1-1-1-s2}{§ 2}, we get
\[A = -4(e_2 - e_3), \quad B = -4(e_3 - e_1), \quad C = -4(e_1 - e_2), \tag{3}\]
and passing to \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\) gives
\[\mathsf{A} = 12e_1, \quad \mathsf{B} = 12e_2, \quad \Gamma = 12e_3. \tag{4}\]
So introducing \(e_1\), \(e_2\), \(e_3\) comes to essentially the same thing as introducing \(\mathsf{A}\), \(\mathsf{B}\), \(\Gamma\), a point to keep in mind for later.

\SecHead{\SecMark{1-1-1-s11}{§ 11. Some geometry of the second canonical form}}{§ 11.}{Some geometry of the second canonical form.}
Let us spend another moment on the geometric meaning of our new canonical form. Of the four roots of \(f = 0\), one has a very special position in the new coordinate system \(y_1 : y_2\): it is sent to its point of infinity (\(y_2 = 0\)). At the same time the other three roots are given by
\[4y_1^3 - g_2y_1y_2^2 - g_3y_2^3 = 0,\tag{1}\]
that is, by a cubic equation for \(y_1 : y_2\) with its second term missing\Fn{Since the coefficient of \(y_1^3\) here is numerical, none of the three values of \(y_1 : y_2\) that satisfy (1) can become infinite (a point that matters when we use the canonical form).}. As a result, the derivative of the left side of (1) with respect to \(y_2\) vanishes for \(y_2 = 0\), \NFolio{I}{18}\emph{so that the linear polar of the point \(y_2 = 0\) with respect to the triple of points given by \((1)\) coincides with \(y_1 = 0\).} This gives us the geometric interpretation of the origin of our coordinate system as well.

By singling out one root of \(f = 0\) from the other three when we set up the coordinate system of the \(y\) variables, as we have just done, we can choose the system in four different ways. It is therefore essentially irrational. It may seem surprising that the irrationality does not already show up in the coefficients of our normal form, which after all are rational functions of \(a\), \(b\), \(c\), \(d\), \(e\). But remember that any form is transformed into itself by 16 substitutions of determinant \(\pm 1\), of which only four have geometrically distinct effects, while the others, which differ from those four analytically only by the factors \(i^\alpha\) in the coefficients of the substitutions, have the same effects geometrically. Now under our 16 substitutions that reproduce the canonical form (1) unchanged, the coordinate system takes exactly the four different positions we spoke of above.

We could have made similar remarks when discussing the first canonical form. Indeed, in the substitution leading to it, each of the four linear factors of \(f\) was assigned a special role. Together with the several possible values of the factor \(i^\alpha\), this gives a total of 96 transformations of a given form \(f\) into that normal form. Yet as functions of the original coefficients, those of the first canonical form are only six-valued. The same explanation as above leads us to the general theorem, whatever normal form of \(f\) we choose: \emph{The number of transformations that take \(f\) into a normal form is always \(16\) times the number of possible values of the resulting coefficients.}

\SecHead{\SecMark{1-1-1-s12}{§ 12. Third canonical form of f}}{§ 12.}{Third canonical form of \(f\).}
We shall discuss one more canonical form of \(f\), a third, which we introduce here by using some geometric theorems and the properties of the four-group. We start with the familiar theorem that two pairs of points given on a line uniquely determine two other points that separate the points of each given pair harmonically. But we can split the quadruple of points corresponding to \(f(z_1, z_2) = 0\) into two pairs in \emph{three} \NFolio{I}{19}ways, and to each of these divisions a new pair of points on the line is assigned in just the way described.

In the four geometrically distinct transformations of the quadruple \(f = 0\) into itself, its four points undergo the permutations of the four-group named above. It is clear at once that, once we choose one of the three divisions of the quadruple into two pairs of points, it must be carried back into itself under every one of these four transformations (cf. \Go{en-1-1-1-s3}{§ 3}). Hence the pair of harmonically separating points corresponding to each division also stays fixed under the four transformations in question, except perhaps for an interchange of the two points of the pair. \emph{Thus we find on the line a total of three such fixed pairs of points.}

Now, on the other hand, those four linear substitutions of the ratio \(z_1 : z_2\) form a four-group of linear substitutions of one variable, to whose familiar properties we now return. Since of course we have to allow complex values of the ratio \(z_1 : z_2\) here, for the moment we will speak not of a line with the binary coordinate system \(z_1\), \(z_2\), but, in terms that fit the situation more closely, of the complex plane \(z_1 : z_2\). We then know from “Ikos.” p. 12, 13 that in the complex plane of \(z_1 : z_2\) there is exactly \emph{one} triple of pairs of points that stays fixed under the four substitutions of the four-group in the same way that we have just seen for those three pairs of harmonically separating points.

We now know how our three pairs of points lie relative to one another. The simplest thing is to choose the coordinate system \(z_1\), \(z_2\) so that when we project the plane \(z_1 : z_2\) onto the sphere in the usual way, we get exactly the figure on which the discussion in “Ikos.” p. 12, 13 is based. \emph{Our three pairs of points then become the endpoints of the three axes of a regular octahedron concentric with the sphere, and so, with the most convenient arrangement of the values of \(z = z_1 : z_2\), they have the arguments}
\[z = 0, \quad \infty; \quad 1, \quad -1; \quad i, \quad -i.\]

We now base our new normal form for \(f\) on the coordinate system \(z_1\), \(z_2\) we have just found. If we first write down the 16 substitutions that will take it into itself, we can easily calculate them from “Ikos.” p. 37, formula (21), as \NFolio{I}{20}\[\begin{aligned} z_1' &= \pm i^\alpha z_1, & z_2' &= i^\alpha z_2, \\ z_1' &= \pm i^\alpha z_2, & z_2' &= i^\alpha z_1. \end{aligned} \tag{1}\]
Accordingly, all odd powers of the variables drop out of our third canonical form of \(f\), and the coefficients of \(z_1^4\) and \(z_2^4\) must also be equal. \emph{So we have:}
\[f = M(z_1^4 + z_2^4) + 6Nz_1^2z_2^2, \tag{2}\]
\emph{a form we can plainly split into two factors as follows:}
\[f = (\mu_2^2z_1^2 - \mu_1^2z_2^2)(\mu_1^2z_1^2 - \mu_2^2z_2^2). \tag{3}\]
\emph{This is the canonical form of \(f\) we were after.}

\SecHead{\SecMark{1-1-1-s13}{§ 13. More on the third canonical form. Connection with the theory of the regular solids}}{§ 13.}{More on the third canonical form. Connection with the theory of the regular solids.}
It is easy to relate the coefficients \(M\), \(N\), or alternatively \(\mu_1\), \(\mu_2\), in the third canonical form to the rational invariants \(g_2\), \(g_3\). Applying formulas (1) \Go{en-1-1-1-s9}{§ 9} gives
\[g_2 = M^2 + 3N^2, \quad g_3 = (M^2 - N^2)N, \tag{1}\]
and from this it follows that
\[\begin{aligned} 12g_2 &= \mu_1^8 + 14\mu_1^4\mu_2^4 + \mu_2^8, \\ 216g_3 &= \mu_1^{12} - 33\mu_1^8\mu_2^4 - 33\mu_1^4\mu_2^8 + \mu_2^{12}. \end{aligned} \tag{2}\]
For the discriminant we then find:
\[16\Delta = \mu_1^4\mu_2^4(\mu_1^4 - \mu_2^4)^4. \tag{3}\]

As a \emph{new absolute irrational invariant} to set alongside \(\lambda\), we take the ratio of \(\mu_1\) and \(\mu_2\):
\[\mu = \frac{\mu_1}{\mu_2}.\]

By (2) and (3), together with (4) \Go{en-1-1-1-s9}{§ 9}, we find that this \(\mu\) is related to \(J\) by the equation
\[\begin{aligned} J : J - 1 : 1 = (\mu^8 + 14\mu^4 + 1)^3 &: (\mu^{12} - 33\mu^8 - 33\mu^4 + 1)^2 \\ &: 108\mu^4(\mu^4 - 1)^4. \end{aligned} \tag{4}\]
But this is the \emph{octahedral equation}\Fn{Cf. “Ikos.” p. 60, formula (62\textsuperscript{a}).}, so that \(\mu\), as an algebraic function of \(J\) of degree 24, is the octahedral irrationality.

We find the connection between \(\mu\) and \(\lambda\) by splitting (3) \Go{en-1-1-1-s12}{§ 12} into its linear factors:
\[f = (\mu_1z_1 - \mu_2z_2)(\mu_2z_1 - \mu_1z_2)(\mu_1z_1 + \mu_2z_2)(\mu_2z_1 + \mu_1z_2). \tag{5}\]
\NFolio{I}{21}Keeping this order of the factors gives, for the invariants \(A\), \(B\), \(C\),
\[A = -(\mu_1^2 - \mu_2^2)^2, \quad B = -4\mu_1^2\mu_2^2, \quad C = (\mu_1^2 + \mu_2^2)^2,\]
and hence, for the relation between \(\lambda\) and \(\mu\),
\[\lambda : \lambda - 1 : 1 = \left(\frac{\mu^2 - 1}{2}\right)^2 : \left(\frac{\mu^2 + 1}{2}\right)^2 : -\mu^2. \tag{6}\]
\emph{Once again we have found a dihedral equation}\Fn{“Ikos.” p. 60, formula (60).}, \emph{this time the one for \(n = 2\).} Thus the relations we have found among the three absolute invariants \(J\), \(\lambda\), \(\mu\) fall \emph{without exception under the equations of the regular solids.}

Finally, let us discuss the different choices for the coordinate system underlying the third canonical form. Each of the three diagonals of the octahedron was given a special role in setting it up, \emph{so that we can choose the coordinate system \(z_1\), \(z_2\) underlying form \((2)\) § \(12\) in six ways}, corresponding to the six permutations of three things. This agrees with the fact that, when the form and therefore \(g_2\), \(g_3\) are given, solving equations (1) for \(M\), \(N\) gives six sets of solutions. It follows from the last theorem of \Go{en-1-1-1-s11}{§ 11} \emph{that any form \(f\) can be put into the third canonical form by \(96\) linear substitutions of determinant \(\pm 1\).}

We can take this a little further with the form (5), now split completely into linear factors. There must be 96 linear substitutions of determinant \(\pm 1\) for \(z_1\), \(z_2\) that take (5) back into a form of the same shape. We can express the 96 transformations from one form (5) to another by holding \(z_1\), \(z_2\) fixed and writing down the 96 corresponding linear substitutions of determinant \(\pm 1\) for \(\mu_1\), \(\mu_2\). It is easy to check that they are of the following form:
\[\begin{gathered} \mu_1' = e^{\frac{\pi i\alpha}{4}}\mu_k, \quad \mu_2' = \pm e^{-\frac{\pi i\alpha}{4}}\mu_l, \\ \sqrt{2}\mu_1' = e^{\frac{\pi i\alpha}{4}}(\mu_1 + i^\beta\mu_2), \quad \sqrt{2}\mu_2' = \pm e^{-\frac{\pi i\alpha}{4}}(i^{-\beta}\mu_1 - \mu_2), \\ (\alpha = 1, 2, 3, \cdots, 8; \quad \beta = 1, 2, 3, 4; \quad k, l = 1, 2). \end{gathered} \tag{7}\]
In each set of four these substitutions differ only in the power of \(i\) common to the coefficients of the substitutions. So when we pass to the ratio \(\mu\), the 96 substitutions reduce to just 24 distinct ones. \emph{The \(24\) octahedral substitutions}\Fn{“Ikos.” p. 43, formula (31\textsuperscript{a}).} \emph{now come into view:}
\[\mu' = i^\alpha\mu, \quad \frac{i^\alpha}{\mu}, \quad i^\alpha \cdot \frac{\mu + 1}{\mu - 1}, \quad i^\alpha \cdot \frac{\mu - 1}{\mu + 1}, \quad i^\alpha \cdot \frac{\mu + i}{\mu - i}, \quad i^\alpha \cdot \frac{\mu - i}{\mu + i}. \tag{8}\]

\NFolio{I}{22}Of course we could go further along the path we have started on and find more irrational invariants of \(f\). For now, though, we will be content with what we have done and turn to its application to the elliptic integral of the first kind.

\SecHead{\SecMark{1-1-1-s14}{§ 14. Normal forms of the elliptic integral of the first kind}}{§ 14.}{Normal forms of the elliptic integral of the first kind.}
Instead of working with the elliptic integral of the first kind, we find it more convenient here to work with its differential, which we write in the form
\[du = \frac{dz}{\sqrt{az^4 + 4bz^3 + 6cz^2 + 4dz + e}}.\]
Passing to the integral requires no more than specifying the path of integration on the two-sheeted Riemann surface to be constructed for the square root in the denominator of the differential. But since for the moment all we are concerned with is the law of formation of the differential, we leave the path of integration that would lead to the integral \(u\) entirely out of account, and simply stay with \(du\).

As in the preceding discussion, we will keep the homogeneous notation \(z_1\), \(z_2\) here as well, instead of \(z = \frac{z_1}{z_2}\), so that we have to set
\[dz = \frac{z_2dz_1 - z_1dz_2}{z_2^2},\]
while the radicand in the denominator of the differential passes directly into our biquadratic binary form \(f(z_1, z_2)\):
\[du = \frac{z_2dz_1 - z_1dz_2}{\sqrt{f(z_1, z_2)}}. \tag{1}\]

This notation gives us, first of all, a way to find out how \(du\) behaves under linear transformations of \(z\). If we apply the substitution of determinant \(r\)
\[z_1 = az_1' + bz_2', \quad z_2 = cz_1' + dz_2',\]
we have, first,
\[z_2dz_1 - z_1dz_2 = r(z_2'dz_1' - z_1'dz_2'),\]
and let \(f\) be transformed into
\[f'(z_1', z_2') = f(z_1, z_2).\]
Accordingly we find for the differential
\[\frac{z_2'dz_1' - z_1'dz_2'}{\sqrt{f'(z_1', z_2')}} = r^{-1} \cdot \frac{z_2dz_1 - z_1dz_2}{\sqrt{f(z_1, z_2)}}. \tag{2}\]
\NFolio{I}{23}\emph{The elliptic differential of the first kind therefore behaves under linear transformation like a covariant of the ground form \(f\), specifically one of weight \(-1\)} (cf. Math. Ann. vol. XIV (1878) p. 112).

Each canonical form of \(f\) now gives us a normal form for the differential \(du\). Since we have always derived the canonical forms from the most general form \(f\) by substitutions of determinant 1, \(du\) passes directly into the corresponding normal form without picking up a factor. Let us put together the normal forms that correspond to the first, second, and third canonical forms of \(f\):
\[\begin{aligned} \text{I.}\quad du &= \frac{z_2dz_1 - z_1dz_2}{\sqrt{z_1(z_2 - z_1)(Az_1 + Bz_2)z_2}}, \\ \text{II.}\quad du &= \frac{z_2dz_1 - z_1dz_2}{\sqrt{z_2(4z_1^3 - g_2z_1z_2^2 - g_3z_2^3)}}, \\ \text{III.}\quad du &= \frac{z_2dz_1 - z_1dz_2}{\sqrt{(\mu_2^2z_1^2 - \mu_1^2z_2^2)(\mu_1^2z_1^2 - \mu_2^2z_2^2)}}. \end{aligned}\]
We must stress, however, that the variables \(z_1\), \(z_2\) have a different meaning in each of these formulas: in each case they come from the variables \(z_1\), \(z_2\) in (1) by a different substitution of determinant 1.

If we now want to follow the usual notation, we must first return to the inhomogeneous notation \(z\). But for forms I and III this is not yet enough. For I and III lead to normal integrals already known to the older theory. What matters here is that in the past the only quantities used in the normal forms were those that agree with our \emph{absolute} invariants. We must therefore recast the right sides of I and III so that they involve only the cross-ratio \(\lambda\) and the octahedral irrationality \(\mu\), respectively. This gives us the forms:
\[\begin{aligned} \text{I\textsuperscript{a}.}\quad \sqrt{B} \cdot du &= \frac{dz}{\sqrt{z(1 - z)(1 - \lambda z)}}, \\ \text{II\textsuperscript{a}.}\quad du &= \frac{dz}{\sqrt{4z^3 - g_2z - g_3}}, \\ \text{III\textsuperscript{a}.}\quad \mu_2^2 \cdot du &= \frac{dz}{\sqrt{(\mu^2 - z^2)(1 - \mu^2z^2)}}. \end{aligned}\]
In the last formula we also make the substitution
\[z = \mu y,\]
which finally gives
\[\text{III\textsuperscript{b}.}\quad \mu_2^2du = \frac{dy}{\sqrt{(1 - y^2)(1 - \mu^4y^2)}}.\]

\NFolio{I}{24}\SecHead{\SecMark{1-1-1-s15}{§ 15. Names of the normal forms. Historical remarks}}{§ 15.}{Names of the normal forms. Historical remarks.}
In the theory of elliptic functions as it now stands, the most important forms of the differential of the first kind are I\textsuperscript{a}, II\textsuperscript{a}, and III\textsuperscript{b}. The corresponding integrals have names of their own, which we now want to discuss. Integrating II\textsuperscript{a} gives a normal form of the integral of the first kind, which, following common usage, we call the Weierstrass form. Indeed, Mr. Weierstrass was the first to develop the theory of elliptic functions systematically from this form of the integral\Fn{In his Berlin lectures.}.

This does not mean that no one had noticed the same form of the integral before. Thus a long paper by Eisenstein\Fn{\emph{Genaue Untersuchung der unendlichen Doppelproducte, aus welchen die elliptischen Functionen als Quotienten zusammengesetzt sind}, Crelle's Journal vol. 35 (1847) or Eisenstein's Mathem. Abhandl. (Berlin, 1847) p. 213.} contains formulas relating to this normal form of the integral, only of course Eisenstein did not know that the quantities denoted here by \(g_2\) and \(g_3\) were invariants. Rather, Eisenstein's paper is based on double periodicity, a principle that was also central to Mr. Weierstrass's later derivation of the fundamental function \(\sigma(u)\). We will return later to these interesting connections between Eisenstein's paper and Weierstrass's theory.

On the other hand, Mr. Hermite arrived at the normal form II\textsuperscript{a} from invariant theory long ago, the invariants \(g_2\) and \(g_3\) having already been discovered in 1845 by Cayley and Boole. Hermite communicated his results on the transformation of the integral to Mr. Cayley, who then made them available to a wider audience in two papers\Fn{See Cr. J. vol. 50 (1855) p. 287, and then especially “\emph{sur quelques formules pour la transformation des intégrales elliptiques},” Cr. J. vol. 55 (1858) p. 23 ff.}. The reduction to normal form there uses, incidentally, not linear substitutions but a remarkable transformation of degree four. The details can be found in the second of the two papers by Cayley just mentioned.

Form I\textsuperscript{a} of the differential \(du\) leads to Riemann's \emph{normal integral:} \NFolio{I}{25}\[\int\frac{dz}{\sqrt{z(1 - z)(1 - \lambda z)}}. \tag{1}\]
The reason for this name is that the arguments found in Jacobi and others must always be referred to I\textsuperscript{a} as the normal form if we are to do justice to the general definitions Riemann gave in the theory of Abelian functions. This form (1) of the integral is by no means foreign to Jacobi either. But he has obscured the matter by repeatedly applying, on coming to an integral (1), the quadratic transformation given just below in (3), in order to connect with Legendre's older notation. Incidentally, (1) is the normal form of the integral closest to the way modern synthetic geometry looks at things, since \(\lambda\) represents the cross-ratio of the four points where \(f\) vanishes.

Finally, form III\textsuperscript{b} gives Legendre's \emph{normal integral:}
\[\int\frac{dz}{\sqrt{(1 - z^2)(1 - \mu^4z^2)}}. \tag{2}\]
Abel\Fn{Cf., for example, the new edition of Abel's works by Sylow and Lie, p. 459, formula (9).} repeatedly pointed out that it can be reached by a \emph{linear} transformation of \(z\) and that the different values of the constant we call \(\mu\) here are related to one another by very simple linear transformations. But again it was Mr. Cayley who accounted for this normal form (2) from the standpoint of invariant theory by showing how it is related to the rational invariants\Fn{Part III of the paper already cited in Cr. J. vol. 55, p. 21 ff., where one finds the elements from which the octahedral equation could be built.}.

Of course, to agree with the usual notation we would still have to write \(k^2\) in (1) and (2) in place of \(\lambda\) and \(\mu^4\), respectively. The quantity \(k\), then, has two meanings as it appears in the literature. In one case \(k\) is the square root of the cross-ratio \(\lambda\); in the other it is the square of the octahedral irrationality \(\mu\). It was possible to use the same notation for both quantities because the integral we call Riemann's here goes over, by the simple substitution
\[z = y^2,\tag{3}\]
into a Legendre integral multiplied by 2:
\[\int\frac{dz}{\sqrt{z(1 - z)(1 - \lambda z)}} = 2\int\frac{dy}{\sqrt{(1 - y^2)(1 - \lambda y^2)}}. \tag{4}\]

\NFolio{I}{26}Since, however, we have allowed only \emph{linear substitutions} throughout for transforming the integral, we cannot take account, at least here, of the Legendre normal form reached in this way, with the cross-ratio \(\lambda\) appearing in its denominator. To avoid misunderstandings, then, we will leave aside the notation \(k\) wherever we can and continue to distinguish the cross-ratio \(\lambda\) from the octahedral irrationality \(\mu\). But the name “\emph{modulus},” which is usually reserved for \(k\) alone, \emph{we apply equally to the absolute invariants \(J\), \(\lambda\), \(\mu\)}, as well as to a long series of other quantities that we will come to know later.

\clearpage
\UnitStart{1-1-2}{3}{I, 2. On the periods of the elliptic integral of the first kind}{4}
\NFolio{I}{27}\ChapNo{Chapter 2.}\ChapTitle{On the periods of the elliptic integral of the first kind.}
In the preceding chapter we introduced several invariants of the biquadratic binary form and examined their relations to one another. As we said earlier, it would not be hard to add still more invariants by algebraic means; but that would only anticipate part of the work ahead. We shall therefore break off our investigation of algebraic invariants here, pass over them, and turn instead to certain other quantities that deserve the name \emph{transcendental invariants of the biquadratic binary form}. They are simply the periods of the elliptic integral of the first kind whose integrand contains the form just mentioned under the square root.

\SecHead{\SecMark{1-1-2-s1}{§ 1. Primitive pairs of periods of the integral of the first kind}}{§ 1.}{Primitive pairs of periods of the integral of the first kind.}
For the discussion that follows, we write the elliptic integral of the first kind in inhomogeneous form:
\[u = \int\frac{dz}{y}, \quad y = \sqrt{az^4 + 4bz^3 + 6cz^2 + 4dz + e}. \tag{1}\]
To the irrationality \(y\) on the right there corresponds a Riemann surface that covers the \(z\)-plane twice. The four branch points at which the two sheets of this surface are joined are the four points \(z\) where \(y^2\) vanishes. We label these four points in any order with the numbers 1, 2, 3, 4, and suppose, say, that the two sheets pass into one another along branch cuts between 1 and 2 and again between 3 and 4. (Cf. the figure just below.)

\emph{Every closed path on the Riemann surface then gives a value of the integral \(u\) if we start at a point on the path and integrate all the way around it. This value we} \NFolio{I}{28}\emph{call a period of the integral \(u\).} Of course, if the closed path can be contracted to a point without tearing, the corresponding value of the integral vanishes. We therefore leave such paths out of what we call period paths.

In particular, let us now draw on the surface a period path subject to just one condition: \emph{it must not cross itself.} One example is the path marked with crosses in \Go{en-fig-1-001}{Fig. 1}, dotted where it runs on the lower sheet; let the integral \(u\) along it in the direction of the arrow give the period \(\omega_1\).

\Figure{1-001}{Fig.~1.}
Now look at the period path just described as a \emph{cross-cut} of the surface. It is still always possible to go along a closed path from one bank of this cross-cut to the opposite bank without crossing the cut\Fn{For a fuller explanation, consult, in addition to Riemann's original writings, especially C. Neumann's \emph{Vorlesungen über Riemann's Theorie der Abelschen Integrale} (second edition, 1884). The primitive pairs of periods we are about to introduce, however, are not introduced there in Riemann's original generality, which we have kept in the text.}. Clearly, we can also choose this new closed path so that it never crosses itself. In the figure above, for example, the second path, marked with circles to distinguish it from the first, does just what is needed. Let the integral along it in the direction of the arrow give the period \(\omega_2\).

If we also make the new path giving \(\omega_2\) a cross-cut of the Riemann surface, the surface is now \NFolio{I}{29}cut open in such a way that any third cross-cut, drawn however we please, divides it into separate pieces. Thus the two cross-cuts have left us with a \emph{simply connected} surface.

On this simply connected surface, however, the integral \(u\) is a \emph{single-valued} function of its upper limit. In the familiar way, the values of this single-valued function at corresponding points on opposite banks of each cross-cut differ by an amount that is constant along the whole cut. In \Go{en-fig-1-001}{Figure 1} this difference is \(\omega_2\) along the first cross-cut and \(\omega_1\) along the other.

Now integrate from a fixed lower limit to a prescribed upper limit, taking the path between them first to be any path at all on the uncut surface and then restricting it to the cut surface. Let \(u'\) be the value of the integral in the first case and \(u\) in the second. It is then a familiar consequence of what we have just described \emph{that}
\[u' = u + m_1\omega_1 + m_2\omega_2\tag{2}\]
\emph{holds, with integers \(m_1\), \(m_2\).} Moreover, \(u'\) on the uncut surface is many-valued in just such a way \emph{that in \((2)\) any desired combination of positive or negative integers \(m_1\), \(m_2\) can be reached by suitable paths of integration, and in the greatest variety of ways.}

By the theorem we have just proved, every period of the integral \(u\) can be expressed in terms of \(\omega_1\), \(\omega_2\) in the form \(m_1\omega_1 + m_2\omega_2\). And if \(m_1\), \(m_2\) run through all combinations of integers, we get precisely all the periods of \(u\). In this sense \(\omega_1\), \(\omega_2\) are called \emph{a primitive pair of periods.} Our two period paths described above, which in \Go{en-fig-1-001}{Fig. 1}, for example, gave the particular periods \(\omega_1\), \(\omega_2\), can plainly be chosen in a great variety of ways, so we can get primitive pairs of periods in a great variety of ways as well. We want to establish a relation between these primitive pairs. Let \(\omega_1'\), \(\omega_2'\) be a new primitive pair of periods. The set of all periods of \(u\) can now be expressed by \((m_1'\omega_1' + m_2'\omega_2')\), where \(m_1'\), \(m_2'\) run through all combinations of integers. The set of values \((m_1'\omega_1' + m_2'\omega_2')\) must therefore coincide in full with the other set \((m_1\omega_1 + m_2\omega_2)\). In particular, both \(\omega_1'\) and \(\omega_2'\) must be integral combinations of \(\omega_1\), \(\omega_2\):
\[\omega_1' = \alpha\omega_1 + \beta\omega_2, \quad \omega_2' = \gamma\omega_1 + \delta\omega_2. \tag{3}\]
\NFolio{I}{30}But conversely, \(\omega_1\), \(\omega_2\) must also be expressible as integral combinations of \(\omega_1'\), \(\omega_2'\). Equations (3) can therefore be inverted over the integers, and we have the theorem: \emph{If \(\omega_1'\), \(\omega_2'\), like \(\omega_1\), \(\omega_2\), form a primitive pair of periods, then in the equations \((3)\) relating them, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are integers with determinant \(\pm 1\):}
\[\alpha\delta - \beta\gamma = \pm 1. \tag{4}\]

\SecHead{\SecMark{1-1-2-s2}{§ 2. The periods as invariants. Dependence on the rational invariants. Normalization of the periods}}{§ 2.}{The periods as invariants. Dependence on the rational invariants. Normalization of the periods.}
In \Go{en-1-1-1-s14}{§ 14} of the preceding chapter we discussed in detail the sense in which the differential of the integral \(u\) was to be called a \emph{covariant of the ground form \(f(z_1, z_2)\)}. It was an interpretation of the equation:
\[\frac{z_2'dz_1' - z_1'dz_2'}{\sqrt{f'(z_1', z_2')}} = r^{-1}\frac{z_2dz_1 - z_1dz_2}{\sqrt{f(z_1, z_2)}}. \tag{1}\]
We now integrate this equation over an arbitrary period path, drawing it first on the Riemann surface constructed over the \(z\)-plane and then drawing the corresponding path on the surface for \(\sqrt{f'(z_1', z_2')}\). Suppose this gives
\[\omega = \int\frac{z_2dz_1 - z_1dz_2}{\sqrt{f(z_1, z_2)}}\]
and, correspondingly, \(\omega'\) on the transformed surface. Then by equation (1),
\[\omega' = r^{-1}\omega. \tag{2}\]
\emph{Under the linear transformation we are considering, each period of the integral of the first kind thus goes over into itself multiplied by the determinant of the substitution raised to the power \((-1)\).} We can therefore call it a \emph{transcendental invariant of the ground form \(f\)} of weight \((-1)\). By definition it is homogeneous of dimension \(\left(-\frac{1}{2}\right)\) in the coefficients of the ground form.

As an invariant, \(\omega\) depends on the five coefficients of \(f\) only to the extent that it can also be viewed as a function of \(g_2\) and \(g_3\) alone. Indeed, we were able to put the integral in Weierstrass normal form by a linear transformation of determinant 1, under which, as we saw, every period \(\omega\) stays exactly the same. But then
\[\omega = \int\frac{dy}{\sqrt{4y^3 - g_2y - g_3}}, \tag{3}\]
so \(\omega\) does in fact depend only on \(g_2\) and \(g_3\). The \NFolio{I}{31}problem we shall be working on next is \emph{to examine more closely how the periods depend on the rational invariants \(g_2\), \(g_3\).}

We can make a first simplification in this undertaking by making the substitution
\[y = \frac{g_3}{g_2}z,\]
which puts equation (3) in the new form:
\[\omega\sqrt{\frac{g_3}{g_2}} = \int\frac{dz}{\sqrt{4z^3 - \frac{27J}{J - 1}(z + 1)}}. \tag{4}\]
If we now take the periods as functions of the two independent variables
\[X = \frac{g_2}{g_3}, \quad J\tag{5}\]
instead of referring them to \(g_2\), \(g_3\), we find that the dependence on \(X\) is so very simple that we need not say another word about it; only the dependence on \(J\) is left to consider.

Clearly, this comes down to “normalizing” each period \(\omega\) by the extra factor \(\sqrt{\frac{g_3}{g_2}}\), making it an \emph{absolute invariant:}
\[\Omega = \omega\sqrt{\frac{g_3}{g_2}}.\tag{6}\]
As such, the normalized period \(\Omega\) depends only on the \emph{one} independent variable \(J\), and it is the nature of this dependence that we now have to examine. We could work directly with the integral expressions for the periods and the closed paths on which they are based. To carry this method through rigorously, however, we would need certain other tools that we shall not develop until the next chapter.

Instead, we can make good use here of the fact \emph{that the periods, as functions of \(J\), satisfy a second-order linear differential equation.} The very fact that each period \(\Omega\) can be expressed as an integral linear combination of two primitive periods \(\Omega_1\), \(\Omega_2\) already points to this:
\[\Omega = m_1\Omega_1 + m_2\Omega_2.\]
\NFolio{I}{32}For differentiation gives
\[\begin{aligned} \frac{d\Omega}{dJ} &= m_1\frac{d\Omega_1}{dJ} + m_2\frac{d\Omega_2}{dJ}, \\ \frac{d^2\Omega}{dJ^2} &= m_1\frac{d^2\Omega_1}{dJ^2} + m_2\frac{d^2\Omega_2}{dJ^2}, \end{aligned}\]
and then eliminating \(m_1\), \(m_2\) gives:
\[\begin{gathered} \frac{d^2\Omega}{dJ^2} + \frac{d\Omega}{dJ} \cdot \left\{\frac{\Omega_1\frac{d^2\Omega_2}{dJ^2} - \Omega_2\frac{d^2\Omega_1}{dJ^2}}{\Omega_2\frac{d\Omega_1}{dJ} - \Omega_1\frac{d\Omega_2}{dJ}}\right\} \\ + \Omega \cdot \left\{\frac{\frac{d^2\Omega_1}{dJ^2} \cdot \frac{d\Omega_2}{dJ} - \frac{d^2\Omega_2}{dJ^2} \cdot \frac{d\Omega_1}{dJ}}{\Omega_2\frac{d\Omega_1}{dJ} - \Omega_1\frac{d\Omega_2}{dJ}}\right\} = 0. \end{gathered}\]
Now notice that because the numerators and denominators of the two coefficients here are determinants, the coefficients no longer depend on our particular choice of periods \(\Omega_1\), \(\Omega_2\). They stay the same if we take any other pair \(\Omega_1'\), \(\Omega_2'\) in terms of which to express the rest. So they must be \emph{single-valued} functions of \(J\). In fact, we shall show in a moment that these coefficients are \emph{rational} functions of \(J\).

Now that we see that any period \(\Omega\) satisfies the differential equation
\[\frac{d^2\Omega}{dJ^2} + \frac{d\Omega}{dJ} \cdot r_1(J) + \Omega \cdot r_2(J) = 0,\]
we have made contact with the well-developed theory of these equations, and shall use it to answer our question. Our next task, then, is to find the actual form of the two rational coefficients \(r_1\), \(r_2\)\Fn{Instead of making the periods \(\omega\) absolute invariants by the extra factor \(\sqrt{\frac{g_3}{g_2}}\), as we did in the text, we can use other factors formed in a similar way that are of dimension \(\frac{1}{2}\) in the coefficients of the ground form \(f\). In a paper by Bruns that we shall cite again later, \emph{Über die Perioden der elliptischen Integrale erster und zweiter Gattung} (Dorpat 1875, reprinted in Math. Ann. XXVII), for example, the factor \(\frac{\sqrt[6]{g_3^5}}{g_2}\) is used for this purpose. The quantity \(\sqrt[12]{\Delta}\) is also of dimension \(\frac{1}{2}\) in the coefficients of \(f\), so we could take \(\sqrt[12]{\Delta} \cdot \omega\) as the normalized periods. Klein does this in his paper: \emph{Über die Transformation der elliptischen Functionen und die Auflösung der Gleichungen \(5^{\text{ten}}\) Grades}, Math. Ann. vol. XIV p. 111 (1878). The normalization used in the text is also, by the way, the one on which Nimsch's dissertation is based: \emph{Über die Perioden der elliptischen Integrale \(1^{\text{ster}}\) und \(2^{\text{ter}}\) Gattung}, Leipzig (1886). Finally, in ch. X of Halphen's book we find the normalized periods \(\sqrt[12]{\Delta} \cdot \omega\), as well as the other ones \(\sqrt[6]{g_3} \cdot \omega\) and \(\sqrt[4]{g_2} \cdot \omega\).}.

\NFolio{I}{33}\SecHead{\SecMark{1-1-2-s3}{§ 3. Setting up the differential equation for the normalized periods}}{§ 3.}{Setting up the differential equation for the normalized periods.}
For a moment we shall also need the integral of the second kind, which we likewise write in Weierstrass normal form:
\[\int\frac{ydy}{\sqrt{4y^3 - g_2y - g_3}}.\]
Here too we make the substitution \(y = \frac{g_3}{g_2}z\), and let the two integrals of the first and second kinds, taken over the same period path, otherwise arbitrary, give the values:
\[\Omega = \int\frac{dz}{\sqrt{4z^3 + g(z + 1)}}, \quad -\mathsf{H} = \int\frac{zdz}{\sqrt{4z^3 + g(z + 1)}}. \tag{1}\]
We have set, for short,
\[\frac{27J}{1 - J} = g.\tag{2}\]

We call the square root in the denominator of both integrands simply \(R\), and by differentiating with respect to \(g\) we get:
\[\begin{aligned} \frac{d\Omega}{dg} &= -\int\frac{dz}{2R^3} - \int\frac{zdz}{2R^3}, \\ \frac{d\mathsf{H}}{dg} &= \int\frac{zdz}{2R^3} + \int\frac{z^2dz}{2R^3}. \end{aligned} \tag{3}\]
To evaluate the three integrals that turn up here,
\[\int\frac{dz}{2R^3}, \quad \int\frac{zdz}{2R^3}, \quad \int\frac{z^2dz}{2R^3},\]
we note that the quotient \(\frac{z^\alpha}{R}\) is single-valued on the Riemann surface for all three values \(\alpha = 0, 1, 2\), so that
\[\int d\left(\frac{z^\alpha}{R}\right) = 0\]
if we again take the integral along the period path on which all the integration here is based. But if we first work out the differential under the last integral sign and then integrate, we find, in order for \(\alpha = 0, 1, 2\), the relations: \NFolio{I}{34}\[\begin{aligned} 12\int\frac{z^2dz}{2R^3} + g\int\frac{dz}{2R^3} &= 0, \\ 2g\int\frac{zdz}{2R^3} + 3g\int\frac{dz}{2R^3} &= \frac{1}{2}\Omega, \\ 2g\int\frac{z^2dz}{2R^3} + 3g\int\frac{zdz}{2R^3} &= \frac{1}{2}\mathsf{H}. \end{aligned}\]
Solving these equations for the three integrals in question gives:
\[\begin{gathered} \int\frac{z^2dz}{2R^3} = \frac{2\mathsf{H} - 3\Omega}{8(g + 27)}, \quad \int\frac{zdz}{2R^3} = \frac{g\Omega + 18\mathsf{H}}{4g(g + 27)}, \\ \int\frac{dz}{2R^3} = \frac{9\Omega - 6\mathsf{H}}{2g(g + 27)}. \end{gathered}\]

With these expressions, equations (3) become the following two equations:
\[\begin{gathered} 4g(g + 27)\frac{d\Omega}{dg} + (18 + g)\Omega + 6\mathsf{H} = 0, \\ 4g(g + 27)\frac{d\mathsf{H}}{dg} + \frac{1}{2}g\Omega - (g + 18)\mathsf{H} = 0. \end{gathered}\]
Using the formulas
\[g = \frac{27J}{1 - J}, \quad \frac{dg}{dJ} = \frac{27}{(1 - J)^2},\]
we now bring back \(J\) itself as the independent variable, and can readily put the last two equations into the form:
\[\begin{aligned} 36 \cdot J(J - 1)\frac{d\Omega}{dJ} &= 3(J + 2)\Omega - 2(J - 1)\mathsf{H}, \\ 24 \cdot J(J - 1)\frac{d\mathsf{H}}{dJ} &= 3J\Omega - 2(J + 2)\mathsf{H}. \end{aligned} \tag{4}\]
Differentiating the first of these two equations once more gives:
\[36J(J - 1)\frac{d^2\Omega}{dJ^2} + (69J - 42)\frac{d\Omega}{dJ} + 2(J - 1)\frac{d\mathsf{H}}{dJ} - 3\Omega + 2\mathsf{H} = 0.\]
We combine this equation with the two preceding ones to eliminate \(\mathsf{H}\) and \(\frac{d\mathsf{H}}{dJ}\). \emph{This finally gives us the differential equation we set out to find}\Fn{If we choose a different normalization for the periods, the coefficients of the differential equation change accordingly. Thus, for example, in the papers by Bruns and Klein just mentioned, hypergeometric differential equations appear at the corresponding point. All these equations, incidentally, fall as special cases under the differential equation of \emph{Riemann's \(P\)-function.} But to keep the discussion from becoming too abstract, we shall make no further use of this fact. On this point we refer instead to “Ikos.” p. 80 ff., where the questions taken up are in fact very closely related to ours, as will become clear later. — Legendre already knew a second-order differential equation for the periods as functions of the modulus \(k^2\). It was Mr. Bruns who set up the differential equation in terms of the rational invariants.} \emph{in the form:}
\[\frac{d^2\Omega}{dJ^2} + \frac{1}{J} \cdot \frac{d\Omega}{dJ} + \frac{\frac{31}{144}J - \frac{1}{36}}{J^2(J - 1)^2} \cdot \Omega = 0. \tag{5}\]

\NFolio{I}{35}\SecHead{\SecMark{1-1-2-s4}{§ 4. Fundamental theorems on the dependence of the normalized periods on J}}{§ 4.}{Fundamental theorems on the dependence of the normalized periods on \(J\).}
To make the best use of differential equation (5), we now turn to Mr. Fuchs's paper\Fn{Crelle's Journ. vol. 66 p. 121 (1866).} “Zur Theorie der linearen Differentialgleichungen,” whose main ideas we assume the reader knows. We shall give a brief account of the few theorems we need at first, stating them directly for the differential equation of the \emph{second} order
\[\frac{d^2y}{dx^2} + r_1(x)\frac{dy}{dx} + r_2(x)y = 0. \tag{1}\]

The task, then, is to follow the solutions \(y\) as they run through the complex \(x\)-plane. The \emph{singular points} of this plane are the points at which one of the rational functions \(r\) is discontinuous, and in some circumstances the point \(x = \infty\) must be counted among them as well. To decide that, we make the substitution \(x' = \frac{1}{x}\) and examine the neighborhood of \(x' = 0\). The behavior of the solutions \(y\) of (1) at any of these singular points calls for separate consideration, which we put off for now.

For now, then, let \(x_0\) be an ordinary point of the \(x\)-plane. Above all we have the main theorem: In a neighborhood of \(x_0\) the general solution \(y\) can be expanded in a series proceeding in positive integral powers of \((x - x_0)\)\Fn{Let us say once and for all that in such series expansions, if \(x_0 = \infty\), \((x - x_0)\) means nothing other than \(\left(\frac{1}{x}\right)\).}, converging in a circle about \(x_0\) that extends just as far as the nearest singular point. What makes the solution expanded in this way general is that its own value and that of its first derivative with respect to \(x\) at \(x_0\) can be chosen quite arbitrarily. Elementary considerations put this freedom in another form: \NFolio{I}{36}with two arbitrary constants \(c_1\), \(c_2\), the general solution \(y\) of (1) can be written in terms of two particular solutions \(y_1\), \(y_2\) in the form
\[y = c_1y_1 + c_2y_2.\]
At least one of these two solutions has a series expansion with a constant term; if the constant term is missing from the expansion of the other, the term of dimension one is certainly present. With these two particular solutions we have arrived at the important notion of a \emph{fundamental system.}

We are now ready to draw some particular theorems from this brief account about how the periods \(\Omega\) depend on \(J\).

The first thing to establish here is this: \emph{The singular points of the \(J\)-plane are \(J = 0\) and \(J = 1\), and to these we must add \(J = \infty\) as a third.} Indeed, after the substitution \(J' = \frac{1}{J}\) it is easy to see that the point \(J' = 0\) is singular. Any normalized period \(\Omega(J)\) we choose is therefore, as a solution of differential equation (5) of \Go{en-1-1-2-s3}{§ 3}, an \emph{analytic function} of its argument \(J\), and is \emph{single-valued and continuous in a neighborhood of each point \(J\), except at the singular points \(J = 0, 1, \infty\).}

Next, to speak precisely, we mark out a simply connected domain in the complex \(J\)-plane containing none of the singular points, and restrict \(J\) to that domain. We now bring back the primitive pairs of periods from \Go{en-1-1-2-s2}{§ 2} and select a particular pair \(\Omega_1\), \(\Omega_2\). These two quantities give us exactly a fundamental system for the domain we have marked out. The most general solution of our differential equation in this domain can then be written as
\[c_1\Omega_1 + c_2\Omega_2\]
\emph{with arbitrary constants \(c_1\), \(c_2\).} The “periods” \(\Omega\) themselves form a part of the set of all these solutions:
\[\Omega = m_1\Omega_1 + m_2\Omega_2, \tag{2}\]
where \(m_1\), \(m_2\) are now \emph{positive or negative integers.}

All that remains once these theorems are in place is to see \emph{how a period \(\Omega(J)\) changes when we let its argument \(J\) trace a closed path around one of the singular points.} The question, then, is whether \(\Omega(J)\) is a many-valued \NFolio{I}{37}function, and if so, what kind of many-valuedness it has. We shall in effect have dealt with every period once we carry out this investigation for the particular primitive pair \(\Omega_1\), \(\Omega_2\), since each \(\Omega\) can be expressed in terms of \(\Omega_1\), \(\Omega_2\) in the form (2). But we must then always keep these two particular periods \(\Omega_1\), \(\Omega_2\) side by side.

\SecHead{\SecMark{1-1-2-s5}{§ 5. Choice of a particular primitive pair of periods}}{§ 5.}{Choice of a particular primitive pair of periods.}
The discussion of the many-valuedness of the periods that we are about to undertake requires us to choose the primitive pair \(\Omega_1\), \(\Omega_2\) in a perfectly definite way from among the infinitely many possibilities. To that end we go back to the following integral expression for the periods:
\[\omega = \int\frac{dy}{2\sqrt{(y - e_1)(y - e_2)(y - e_3)}}.\]
Three branch points of the doubly covered \(y\)-plane then lie at finite points \(e_1\), \(e_2\), \(e_3\) and surround the origin \(y = 0\), by the relation we know from the preceding chapter:
\[e_1 + e_2 + e_3 = 0.\]
The fourth branch point has been sent to \(y = \infty\). Unlike in \Go{en-fig-1-001}{Fig. 1}, we join this fourth branch point to each of the three just named by a branch cut. See the figure farther down, where the period paths have already been drawn in.

Let us first suppose that the triangle formed by \(e_1\), \(e_2\), \(e_3\) is scalene. We then assign the three names \(e_1\), \(e_2\), \(e_3\) to the branch points in such a way \emph{that \(e_3\) is opposite the longest side of this triangle and \(e_2\) the shortest.}

Next we distinguish two cases, according as the sequence \(e_1\), \(e_2\), \(e_3\) goes around the point \(y = 0\) in the positive or negative sense of rotation\Fn{A positive circuit about \(y = 0\) is understood, as usual, to be one in which we keep the point \(y = 0\) on our left.}. We shall call the latter arrangement case I for short and fix the periods for it as shown in \Go{en-fig-1-002}{Figure 2} (next page). In the other case, which we refer to as II, the choice of period paths shown in \Go{en-fig-1-003}{Fig. 3} is the convenient one.

Apart from a few limiting positions of the triangle of the points \(e\) that we are about to discuss, everything would now be settled if we had also decided which sign the root \(\sqrt{4y^3 - g_2y - g_3}\) \NFolio{I}{38}should have at, say, a point of the upper sheet. Clearly, changing this choice changes the signs of \(\omega_1\), \(\omega_2\) together. We leave ourselves free to settle this in whatever way is convenient when the occasion arises.

\Figure{1-002}{Fig.~2.}
The three points \(e\) are in a special position, first of all, when they lie on \emph{one} straight line. The point \(e_3\) will then lie between \(e_1\) and \(e_2\), either halfway between them or nearer to \(e_1\). We see \emph{that under these circumstances there is no longer any difference between cases I and II.}

\Figure{1-003}{Fig.~3.}
The triangle of the points \(e\) may also be isosceles or even equilateral. In that case, by assigning the labels \(e_i\) suitably, we can always get either arrangement I or arrangement II. But it is easy to see \emph{that the periods found in case I are different from those in case II.} So to fix a perfectly definite pair of periods \(\omega_1\), \(\omega_2\) in every case, we decide \emph{always to give preference to arrangement I when the triangle is isosceles (or equilateral).}

\NFolio{I}{39}\SecHead{\SecMark{1-1-2-s6}{§ 6. Dissection of the J-plane. Meaning of the conventions of the preceding section}}{§ 6.}{Dissection of the \(J\)-plane. Meaning of the conventions of the preceding section.}
If a single pair of periods, which we now put back in normalized form \(\Omega_1(J)\), \(\Omega_2(J)\), does in fact represent a pair of many-valued functions of \(J\), then to study this pair of functions we shall construct a many-sheeted surface over the \(J\)-plane on which both functions are single-valued. However things may turn out, the pair of periods \(\Omega_1(J)\), \(\Omega_2(J)\) that we get by normalizing the uniquely determined periods \(\omega_1\), \(\omega_2\) of the preceding section gives us a first pair of branches of two associated analytic functions of \(J\) of the kind we are considering here.

Whenever we want to look at a single branch of a many-valued function, the corresponding picture is that we detach a single sheet from its Riemann surface, the very sheet we had made to carry that branch. But it follows from \Go{en-1-1-2-s4}{§ 4} \emph{that in the case of our functions \(\Omega(J)\) the surface over \(J\) can have branch points only at the singular points \(J = 0, 1, \infty\).} So we must be able to detach one sheet from this surface if, for example, we cut it away from the other sheets \emph{along the part of the real \(J\)-axis that runs from \(J = -\infty\) through \(J = 0\) to \(J = 1\).} This gives us \Go{en-fig-1-004}{Fig. 4}, in which the real axis also divides the whole \(J\)-plane into two \emph{half-planes}. We distinguish these half-planes as positive and negative according to the sign of the imaginary part of \(J\) in them.

\Figure{1-004}{Fig.~4.}
The dissection of the \(J\)-plane we have just made fits the conventions of the preceding section exactly, so that it seems possible \emph{to let the detached sheet carry the two branches \(\Omega_1(J)\), \(\Omega_2(J)\) defined there.} We want to explain this a little further, using the cross-ratio of the branch points
\[\lambda = \frac{e_3 - e_2}{e_3 - e_1}\tag{1}\]
as an intermediate step in the calculation.

\NFolio{I}{40}It is clear from the geometry that the value of \(\lambda\), and hence that of \(J\), depends \emph{only} on the relative positions of the three branch points \(e_i\). Thus for any similar triangle with points \(e_1'\), \(e_2'\), \(e_3'\) the corresponding expression (1) gives the same value \(\lambda\), without our having to keep the condition \(e_1' + e_2' + e_3' = 0\). We use this to replace any given triangle with vertices \(e_i\) by a similar triangle with vertices \(e_i'\) such that, in particular, \(e_2' = 0\) and \(e_1' = 1\). The third vertex of this new triangle is then completely fixed as well; say it lies at \(y = e\). At once the conventions of the preceding section can be read as saying \emph{that \(e\) is confined to the circular segment shown in Fig. \(5\).} The real \(y\)-axis divides this circular segment into two symmetric halves, which, as the figure shows, correspond to cases I and II. Moreover, it follows from the conventions at the end of the last section that the only boundary points of this circular segment that can serve as vertices of a triangle are those on the part of the boundary drawn with the heavier line.

\Figure{1-005}{Fig.~5.}
Now we claim: \emph{Case I gives a \(J\) in the upper half-plane, and case II one in the lower half-plane}, so that the dissection in \Go{en-fig-1-004}{Fig. 4} would indeed match the separation of our two cases I and II. In fact, we now have \(\lambda = \frac{e}{e - 1}\), and for that very reason, by formula (5) \Go{en-f-I-15}{p. 15},
\[J = \frac{4(e^2 - e + 1)^3}{27e^2(1 - e)^2}. \tag{2}\]
An elementary calculation now shows that an \(e\) in the \emph{interior} of region I in \Go{en-fig-1-005}{Fig. 5} always gives a \(J\) in the \emph{interior} of the upper half-plane, and that region II and the lower half-plane correspond in the same way\Fn{This proof will be given in detail in \Go{en-1-1-3-s2}{§ 2} of the next chapter.}. In the limiting case of an isosceles triangle, \(e\) lies on the heavy boundary in \Go{en-fig-1-005}{Fig. 5}. By (2), \(J\) is then indeed real and less than 1. On the boundary between I and II in \Go{en-fig-1-005}{Fig. 5}, \(J\) is real and greater than 1, in exact agreement with the fact \NFolio{I}{41}that in \Go{en-fig-1-004}{Fig. 4} the two half-planes join along the part of the real \(J\)-axis between \(J = +1\) and \(J = +\infty\).

We shall explain the full meaning of \Go{en-fig-1-005}{Figure 5} only in the next chapter. For now its sole purpose was to help us see the point of the rules in \Go{en-1-1-2-s5}{§ 5}. If, for a single \(J\) in the upper half-plane, say \(J_0\), we pick one of the corresponding triangles of \(e_1\), \(e_2\), \(e_3\), the rules of \Go{en-1-1-2-s5}{§ 5} also give us a unique corresponding pair of values \(\Omega_1(J_0)\), \(\Omega_2(J_0)\). Now let the vertices \(e_1\), \(e_2\), \(e_3\) vary continuously, but in such a way that the relative positions of case I or II \emph{always} hold. Correspondingly, from \(\Omega_1(J_0)\) and \(\Omega_2(J_0)\) we get two sets of values \(\Omega_1(J)\), \(\Omega_2(J)\). The point of these sets of values is then \emph{that they give us precisely a pair of branches of the two analytic functions \(\Omega_1(J)\), \(\Omega_2(J)\) when we continue them analytically from \(\Omega_1(J_0)\) and \(\Omega_2(J_0)\) using the dissection shown in Fig. \(4\).} That is what this section set out to show.

\SecHead{\SecMark{1-1-2-s7}{§ 7. The setup near a singular point}}{§ 7.}{The setup near a singular point\Fn{Cf. article 3 of Fuchs's paper cited in § 4.}.}
From now on we call the two branches \(\Omega_1(J)\), \(\Omega_2(J)\) established by the preceding considerations the initial branches, and we want to see how they continue when we let \(J\) make circuits about the singular points. Let \(J_0\) be one of these, and suppose \(\Omega_1(J)\), \(\Omega_2(J)\) continue to \(\Omega_1'(J)\), \(\Omega_2'(J)\) after one positive circuit about \(J_0\). We then certainly have the expressions:
\[\Omega_1' = \alpha\Omega_1 + \beta\Omega_2, \quad \Omega_2' = \gamma\Omega_1 + \delta\Omega_2, \tag{1}\]
since \(\Omega_1'\), \(\Omega_2'\), as solutions of differential equation (5) of \Go{en-1-1-2-s3}{§ 3}, can be expressed in the form (1) in terms of the fundamental system \(\Omega_1\), \(\Omega_2\) with constant coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). The question is what values these coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) take for the individual singular points \(J = 0, 1, \infty\).

To this end, let us reason as follows to arrive at an expression for the initial branches in a neighborhood of the singular point \(J_0\). By choosing suitable constants \(a\), \(b\), we seek to construct a solution of the differential equation
\[\Omega = a\Omega_1 + b\Omega_2\]
\NFolio{I}{42}\Fn{We keep the notation \(\Omega\) here simply for the solution in question; this is not to say that \(\Omega\) is a “period” of the integral \(u\).} that goes over into itself multiplied by a constant \(\varkappa\) after a circuit about \(J_0\):
\[\Omega'=\varkappa\Omega. \tag{2}\]

For this equation to hold, by (1) \(a\) and \(b\) must be solutions of the equations:
\[\begin{aligned} a\alpha+b\gamma&=\varkappa a, \\ a\beta+b\delta&=\varkappa b,\end{aligned}\]
so \(\varkappa\) is subject to the condition:
\[\begin{vmatrix} \alpha-\varkappa, & \gamma \\ \beta\ , & \delta-\varkappa \end{vmatrix}=\varkappa^2-(\alpha+\delta)\varkappa+(\alpha\delta-\beta\gamma)=0. \tag{3}\]
If we start with a different fundamental system instead of \(\Omega_1\), \(\Omega_2\), it still leads us to the same equation for \(\varkappa\), as we can readily see by expressing the initial branches in terms of the new fundamental system. Equation (3) thus belongs to the singular point \(J_0\) independently of the fundamental system we choose.

It is important to distinguish the case in which equation (3) has coinciding roots from the one in which it has distinct roots. We take up only the latter case to begin with, call the two roots \(\varkappa_1\), \(\varkappa_2\), and define two new numbers \(k_1\) and \(k_2\) by
\[\varkappa_1=e^{2k_1\pi i}, \quad \varkappa_2=e^{2k_2\pi i}. \tag{4}\]
At first these two quantities \(k_1\), \(k_2\) are determined only up to integers, which we shall choose suitably in a moment.

Let \(\Omega^{(1)}\) now be the particular solution that corresponds to \(\varkappa_1\) by way of the associated system \(a\), \(b\) and satisfies condition (2). Then \((J-J_0)^{-k_1}\Omega^{(1)}(J)\) no longer changes its value at all on a circuit about \(J_0\); it is single-valued in a neighborhood of \(J_0\) and can therefore be expanded in a series in ascending integral powers of \((J-J_0)\), which we call \(\mathfrak{P}_1(J-J_0)\). This gives the expression for \(\Omega^{(1)}\):
\[\Omega^{(1)}(J)=(J-J_0)^{k_1}\mathfrak{P}_1(J-J_0). \tag{5}\]
If \((J-J_0)^{-k_1}\cdot\Omega^{(1)}\) is infinite or zero at \(J=J_0\), our power series expansion starts with an exponent \(\lessgtr 0\). But we can absorb that exponent into \(k_1\) and so, by making a final choice of \(k_1\), ensure\Fn{In \Go{en-1-1-2-s9}{§ 9} and the following sections we meet the objection that the number \(k_1\) so specified, or the number \(k_2\) we are about to introduce, might perhaps become infinite: there we determine these numbers directly.} that the power series expansion in (5) is finite and nonzero at \(J=J_0\).

\NFolio{I}{43}In just the same way, let \(\varkappa_2\) lead to the particular solution \(\Omega^{(2)}\), with the corresponding expression:
\[\Omega^{(2)}=(J-J_0)^{k_2}\mathfrak{P}_2(J-J_0).\]
Since \(\varkappa_1\) and \(\varkappa_2\) are distinct, or equivalently since \((k_1-k_2)\) is not an integer, \(\Omega^{(2)}\) cannot coincide with \(\Omega^{(1)}\) up to a constant factor either, \emph{and so \(\Omega^{(1)}\) and \(\Omega^{(2)}\) form a fundamental system near \(J_0\). In terms of this system we must have expressions for the initial branches}\Fn{Riemann includes the possibility of such expressions near a singular point from the outset in the definition of his \(P\)-function; cf. Riemann's Werke p. 63 and 64.} \emph{of the form:}
\[\begin{aligned} \Omega_1&=a(J-J_0)^{k_1}\mathfrak{P}_1(J-J_0)+b(J-J_0)^{k_2}\mathfrak{P}_2(J-J_0), \\ \Omega_2&=c(J-J_0)^{k_1}\mathfrak{P}_1(J-J_0)+d(J-J_0)^{k_2}\mathfrak{P}_2(J-J_0), \end{aligned} \tag{6}\]
which we must now make precise.

\SecHead{\SecMark{1-1-2-s8}{§ 8. Preliminary determination of the numbers k₁, k₂}}{§ 8.}{Preliminary determination of the numbers \(k_1\), \(k_2\).}
With a simple trick we can now calculate the values of \(k_1\), \(k_2\) from differential equation (5) of \Go{en-1-1-2-s3}{§ 3}. Let us first turn to the singular point \(J=0\) and reduce the coefficients of the differential equation on the assumption that \(J\) is very small. The equation then takes the form:
\[\frac{d^2\Omega}{dJ^2}+\frac{1}{J}\frac{d\Omega}{dJ}-\frac{\Omega}{36J^2}=0, \tag{1}\]
whose solutions agree with those of (5) of \Go{en-1-1-2-s3}{§ 3} very close to \(J=0\). Using \(k\) again to stand for both \(k_1\) and \(k_2\), we try to satisfy (1) by a solution
\[\Omega=J^k+\cdots.\]
Here \(J^k\) is to be the lowest power of \(J\) in the series expansion of \(\Omega\), and for very small \(J\) the other terms vanish in comparison with it.

Let us now expand the left side of (1) in ascending powers of \(J\). If \(\Omega\) is really a solution of (1), this power series must vanish identically, that is, term by term. In particular, the leading term is:
\[\left(k(k-1)+k-\frac{1}{36}\right)J^{k-2}+\cdots.\]
Setting its coefficient identically equal to zero, \emph{we get \(k^2-\frac{1}{36}=0\) and thus find the following two values for \(k\):} \NFolio{I}{44}\[k_1=\frac{1}{6}, \quad k_2=-\frac{1}{6}. \tag{2}\]
Indeed, we can see at once that \(aJ^{\frac{1}{6}}+bJ^{-\frac{1}{6}}\) is the most general solution of (1).

For \(J=1\), or rather its immediate neighborhood, we reduce (5) of \Go{en-1-1-2-s3}{§ 3} to
\[\frac{d^2\Omega}{dJ^2}+\frac{d\Omega}{dJ}+\frac{3\Omega}{16(J-1)^2}=0,\]
which we again try to satisfy by a solution
\[\Omega=(J-1)^k+\cdots.\]
Expanding the left side of the reduced differential equation in ascending powers of \((J-1)\) and setting the coefficient of the leading term identically equal to zero gives
\[k(k-1)+\frac{3}{16}=0,\]
\emph{so the values of \(k\) are:}
\[k_1=\frac{3}{4}, \quad k_2=\frac{1}{4}, \tag{3}\]
which we shall indeed confirm directly. For the two singular points \(J=0\), 1 we shall therefore actually be able to put the expressions for \(\Omega_1\), \(\Omega_2\) in the form (6) of \Go{en-1-1-2-s7}{§ 7}.

Things are different for the third singular point \(J=\infty\). If here too we reduce the equation for the immediate neighborhood of this point, we get the differential equation:
\[\frac{d^2\Omega}{dJ^2}+\frac{1}{J}\frac{d\Omega}{dJ}+\frac{31\Omega}{144J^3}=0.\]
If we now try to integrate it by setting
\[\Omega=J^k+\cdots,\]
where \(\Omega\) is now arranged in descending powers of \(J\), setting the coefficient of the highest term equal to zero gives \(k^2=0\), and hence coinciding roots \(k_1=k_2=0\). \emph{The considerations of the preceding section give only one solution for \(J=\infty\), and so they do not fully settle this singular point.} Rather than fill this gap by going further into the theory of linear differential equations, although the full theory is of course available in the literature\Fn{What is at issue is the occurrence of solutions of (5) of \Go{en-1-1-2-s3}{§ 3} in logarithmic form. For more on this, see, besides Fuchs's paper already cited and another study by the same author in Cr. J. vol. 68 p. 354 (1868), an earlier paper by Borchardt in Cr. J. vol. 57 p. 81 (1860); see also Hamburger's paper in Cr. J. vol. 76 p. 113 (1873).}, we shall instead, after \NFolio{I}{45}dealing with \(J=0\) and \(J=1\), turn to a direct examination of the third singular point \(J=\infty\), which will then also give us expressions for the initial branches in its neighborhood.

\SecHead{\SecMark{1-1-2-s9}{§ 9. Carrying out the investigation at the singular point J=0}}{§ 9.}{Carrying out the investigation at the singular point \(J=0\).}
To pin down the expressions (6) of \Go{en-1-1-2-s7}{§ 7} as far as we need them, we use a particular triangle with vertices \(e_1\), \(e_2\), \(e_3\) that gives a nearly vanishing value of \(J\). As in ch. 1, we write \(\varrho\) for the cube root of unity \(e^{\frac{2i\pi}{3}}\) and set
\[e_1=1+\frac{1}{3}\delta, \quad e_2=\varrho^2+\frac{\varrho}{3}\delta, \quad e_3=\varrho+\frac{\varrho^2}{3}\delta,\]
where \(\delta\) is to be very small. Using the formulas we know from ch. 1,
\[e_2e_3+e_3e_1+e_1e_2=-\frac{1}{4}g_2\]
and so on, we calculate for the rational invariants:
\[\begin{gathered} g_2=4\delta, \quad g_3=4+\frac{4}{27}\delta^3, \quad \Delta=-432+32\delta^3, \\ J=-\frac{4}{27}\delta^3, \quad \frac{g_2}{g_3}=\delta. \end{gathered} \tag{1}\]

Writing \(\varepsilon\) for the absolute value of \(\delta\) and putting \(\delta=\varepsilon e^{\vartheta i}\), we get case I, or a \(J\) in the upper half-plane (\Go{en-fig-1-004}{Fig. 4}), if we choose \(\frac{\pi}{3}<\vartheta<\frac{2\pi}{3}\). Accordingly, we must use \Go{en-fig-1-002}{Fig. 2} to lay out the period paths. In particular, we want to find the limiting values of the initial branches as we let \(\delta\) tend to zero, that is, \emph{as we approach \(J=0\) from the upper half-plane.} For the above values of the \(e_i\) with \(\delta=0\), \Go{en-fig-1-002}{Fig. 2} becomes \Go{en-fig-1-006}{Fig. 6} alongside. The second period \(\omega_2\) then tends to the finite, nonzero value of the integral \NFolio{I}{46}\[\int\frac{dy}{2\sqrt{y^3-1}}\]
taken along the period path drawn for \(\omega_2\) in the figure.

\Figure{1-006}{Fig.~6.}
From the form of the integral we have just written and the positions of the period paths relative to each other in \Go{en-fig-1-006}{Fig. 6}, it is also immediately clear that the first period \(\omega_1\) is the product of the second and \(\varrho\):
\[\omega_1=\varrho\cdot\omega_2. \tag{2}\]
To pass from here to the normalized periods, we multiply the \(\omega_i\) by the common factor
\[\sqrt{\frac{g_3}{g_2}}=\frac{1}{\sqrt{\delta}}=J^{-\frac{1}{6}}\cdot\sqrt[6]{\frac{-4}{27}}.\]
Thus, if \(\mathfrak{P}_2(0)\) denotes a certain finite, nonzero constant, we have
\[\Omega_1=\varrho J^{-\frac{1}{6}}\mathfrak{P}_2(0), \quad \Omega_2=J^{-\frac{1}{6}}\mathfrak{P}_2(0). \tag{3}\]
We see how these formulas fit into (6) of \Go{en-1-1-2-s7}{§ 7} and at the same time confirm (2) of \Go{en-1-1-2-s8}{§ 8}.

To account for the other terms in the expressions (6) of \Go{en-1-1-2-s7}{§ 7} as well, let us calculate approximate values for \(\frac{d(\Omega_iJ^{\frac{1}{6}})}{dJ}\) as \(J\) vanishes. From the expressions we have used so often, we first have:
\[\begin{aligned} \frac{d(\Omega_1J^{\frac{1}{6}})}{dJ}&=a\left(k_1+\frac{1}{6}\right)J^{k_1-\frac{5}{6}}\cdot\mathfrak{P}_1(0), \\ \frac{d(\Omega_2J^{\frac{1}{6}})}{dJ}&=c\left(k_1+\frac{1}{6}\right)J^{k_1-\frac{5}{6}}\cdot\mathfrak{P}_1(0). \end{aligned} \tag{4}\]
On the other hand,
\[\frac{d(\Omega_iJ^{\frac{1}{6}})}{dJ}=\sqrt[6]{\frac{-4}{27}}\cdot\frac{d\omega_i}{d\delta}\cdot\frac{d\delta}{dJ},\]
and by the approximate expression
\[\omega_i=\int\frac{dy}{\sqrt{4y^3-4\delta y-4}}\]
we have, at vanishing \(\delta\):
\[\left(\frac{d\omega_i}{d\delta}\right)_{\delta=0}=\frac{1}{4}\int\frac{y\,dy}{(\sqrt{y^3-1})^3}.\]
\NFolio{I}{47}The form of this integral and the position of the period paths show that \(\left(\frac{d\omega_2}{d\delta}\right)_{\delta=0}\) is a finite, nonzero number, while at the same time
\[\left(\frac{d\omega_1}{d\delta}\right)_{\delta=0}=\varrho^2\left(\frac{d\omega_2}{d\delta}\right)_{\delta=0}\]
holds. Moreover, \(\frac{d\delta}{dJ}\) is proportional to \(J^{-\frac{2}{3}}\), so that we find \(k_1\) to be identical with \(\frac{1}{6}\), confirming (2) of \Go{en-1-1-2-s8}{§ 8}. Finally, by absorbing the constant \(c\) into the power series expansion \(\mathfrak{P}_1(J)\), \emph{we get the following definitive expressions for the initial branches near the point \(J=0\) in question:}
\[\begin{aligned} \Omega_1(J)&=\varrho^2J^{\frac{1}{6}}\mathfrak{P}_1(J)+\varrho J^{-\frac{1}{6}}\mathfrak{P}_2(J), \\ \Omega_2(J)&=J^{\frac{1}{6}}\mathfrak{P}_1(J)+J^{-\frac{1}{6}}\mathfrak{P}_2(J). \end{aligned} \tag{5}\]

From these expressions it is now easy to give formulas (1) of \Go{en-1-1-2-s7}{§ 7} explicitly for the present case, that is, to find the branches \(\Omega_1'\), \(\Omega_2'\) that we reach by making one positive circuit about \(J=0\), starting from the initial branches in the upper half-plane. For after this one circuit \(J^{\frac{1}{6}}\) and \(J^{-\frac{1}{6}}\) have picked up the factors \(-\varrho^2\) and \(-\varrho\), respectively, so that
\[\begin{aligned} \Omega_1'&=-\varrho J^{\frac{1}{6}}\mathfrak{P}_1(J)-\varrho^2J^{-\frac{1}{6}}\mathfrak{P}_2(J), \\ \Omega_2'&=-\varrho^2J^{\frac{1}{6}}\mathfrak{P}_1(J)-\varrho J^{-\frac{1}{6}}\mathfrak{P}_2(J).\end{aligned}\]
\emph{Comparison with \((5)\) gives the following expressions for the branches reached by this path:}
\[\Omega_1'=\Omega_1+\Omega_2, \quad \Omega_2'=-\Omega_1. \tag{6}\]

We could discuss in much the same way what happens if we approach the point \(J=0\) from the lower half-plane of the detached sheet (\Go{en-fig-1-004}{Fig. 4}). But with the dissection of the \(J\)-plane that we are using, we reach this new point \(J=0\) from the one we have just discussed by making a single negative circuit about \(J=1\). If we know how the initial branches change in this circuit—and we will work this out in a moment—we can at once use (5) to write down expressions for the initial branches near the point \(J=0\) reached from \NFolio{I}{48}the lower half-plane. In view of this we can skip the further discussion of \(J=0\) and turn straight to \(J=1\).

\SecHead{\SecMark{1-1-2-s10}{§ 10. Carrying out the investigation at the singular point J=1}}{§ 10.}{Carrying out the investigation at the singular point \(J=1\).}
We shall now deal with \(J=1\) in just the same way as we dealt with \(J=0\) a moment ago. Here we use the following positions of the branch points:
\[e_1=1+\frac{1}{2}\delta, \quad e_2=-1+\frac{1}{2}\delta, \quad e_3=-\delta,\]
which give the following values of the rational invariants:
\[g_2=4+3\delta^2, \quad g_3=4\delta, \quad \Delta=64-288\delta^2, \quad J-1=\frac{27}{4}\delta^2. \tag{1}\]
\Go{en-fig-1-007}{Fig. 7} shows the positions of the period paths for vanishing \(\delta\).

\Figure{1-007}{Fig.~7.}
Here \(\omega_2\) clearly equals the finite, nonzero value of the integral
\[\omega_2=\int\frac{dy}{2\sqrt{y}\sqrt{y^2-1}} \tag{2}\]
taken along the corresponding period path. The two paths of integration in \Go{en-fig-1-007}{Fig. 7} are related in such a way that we get the one for \(\omega_1\) by rotating the other about \(y=0\) by 180° in the direction of the arrow in \Go{en-fig-1-007}{Fig. 7}, except that the direction of integration is then just the reverse. But the most elementary use of the Riemann surface before us shows that we can also effect this rotation by changing the sign of \(y\), giving \(\sqrt{y}\) the factor \(-i\), and leaving \(\sqrt{y^2-1}\) unchanged. Accordingly,
\[-\omega_1=\int\frac{-dy}{-2i\sqrt{y}\sqrt{y^2-1}},\]
where the path of integration is now the one in (2) again, so that we get \(\frac{\omega_2}{i}\). Hence, for the limiting values of the normalized periods as well, we have the relation:
\[\Omega_1=i\Omega_2. \tag{3}\]

\NFolio{I}{49}But the normalized periods are no longer finite; instead, they vanish with \(\delta\), since they are proportional to \(\sqrt{\frac{g_3}{g_2}}\), or in other words to \((J-1)^{\frac{1}{4}}\). Putting suitable constant factors into the power series expansions \(\mathfrak{P}(J-1)\) of (6) of \Go{en-1-1-2-s7}{§ 7}, we sum up what we have just done by giving the approximate values:
\[\Omega_1=i(J-1)^{\frac{1}{4}}\mathfrak{P}_2(0), \quad \Omega_2=(J-1)^{\frac{1}{4}}\mathfrak{P}_2(0). \tag{4}\]

The argument goes on as in the preceding section, too. Using the setup (6) of \Go{en-1-1-2-s7}{§ 7} as well, we write down the equation:
\[\frac{d\Omega_i(J-1)^{-\frac{1}{4}}}{dJ}=\sqrt[4]{\frac{4}{27}}\cdot\frac{d\omega_i}{d\delta}\cdot\frac{d\delta}{dJ},\]
along with
\[\begin{aligned} \frac{d\Omega_1(J-1)^{-\frac{1}{4}}}{dJ}&=a\left(k_1-\frac{1}{4}\right)(J-1)^{k_1-\frac{5}{4}}\mathfrak{P}_1(0), \\ \frac{d\Omega_2(J-1)^{-\frac{1}{4}}}{dJ}&=c\left(k_1-\frac{1}{4}\right)(J-1)^{k_1-\frac{5}{4}}\mathfrak{P}_1(0). \end{aligned}\]

But \(\frac{d\omega_i}{d\delta}\) is a finite, nonzero constant at \(\delta=0\), namely
\[\left(\frac{d\omega_i}{d\delta}\right)_{\delta=0}=\left(\frac{d}{d\delta}\int\frac{dy}{\sqrt{4y^3-4y-4\delta}}\right)_{\delta=0}=\frac{1}{4}\int\frac{dy}{y\sqrt{y}(\sqrt{y^2-1})^3},\]
integrated along the corresponding path. From the form of the integral that has appeared here and the positions of the period paths we accordingly have
\[\left(\frac{d\omega_1}{d\delta}\right)_{\delta=0}=-i\left(\frac{d\omega_2}{d\delta}\right)_{\delta=0}. \tag{5}\]
Moreover, \(\frac{d\delta}{dJ}\) is proportional to \((J-1)^{-\frac{1}{2}}\), so \(k_1\) comes out to be \(\frac{3}{4}\), in full agreement with (3) of \Go{en-1-1-2-s8}{§ 8}. From (5) we find the relation \(a=-ic\) between the coefficients \(a\) and \(c\), and absorbing \(c\) into the power series expansion \(\mathfrak{P}_1(J-1)\) then gives \emph{the following expressions for the initial branches in a neighborhood of \(J=1\):}
\[\begin{aligned} \Omega_1&=-i(J-1)^{\frac{3}{4}}\mathfrak{P}_1(J-1)+i(J-1)^{\frac{1}{4}}\mathfrak{P}_2(J-1), \\ \Omega_2&=(J-1)^{\frac{3}{4}}\mathfrak{P}_1(J-1)+(J-1)^{\frac{1}{4}}\mathfrak{P}_2(J-1). \end{aligned} \tag{6}\]

\NFolio{I}{50}Suppose that a single positive circuit about \(J=1\) now brings us to the branches \(\Omega_1'\), \(\Omega_2'\). Their expressions come from (6) by giving \((J-1)^{\frac{1}{4}}\) the factor \(i\) and \((J-1)^{\frac{3}{4}}\) the factor \(-i\). It is immediately clear that
\[\Omega_1'=-\Omega_2, \quad \Omega_2'=\Omega_1,\tag{7}\]
\emph{which gives the explicit form of the setup \((1)\) of § \(7\) for \(J=1\).}

\SecHead{\SecMark{1-1-2-s11}{§ 11. Results near J=∞ and the corresponding calculation of Ω₂}}{§ 11.}{Results near \(J=\infty\) and the corresponding calculation of \(\Omega_2\).}
For later use we want to work out the limiting values of the initial branches at \(J=\infty\) in full numerical detail as well. We cannot use a setup like (6) of \Go{en-1-1-2-s7}{§ 7} here. Still, it is enough to use a quantity \(\delta\) tending to zero to position the points \(e_i\) so that \(J\) becomes infinite as \(\delta\) vanishes. If we then choose the period paths as in \Go{en-1-1-2-s5}{§ 5}, we arrive at the right limiting values of \(\Omega_1\), \(\Omega_2\) without having to restrict \(\delta\) any further. A convenient choice is:
\[e_1=-\frac{3}{2}-\delta, \quad e_2=3, \quad e_3=-\frac{3}{2}+\delta,\]
from which the rational invariants take the values
\[\begin{gathered} g_2=27+4\delta^2, \quad g_3=27-12\delta^2, \quad \Delta=4\cdot 3^8\cdot\delta^2, \\ J=\frac{3}{4\delta^2}, \quad \delta=\frac{\sqrt{3}}{2\sqrt{J}}. \end{gathered} \tag{1}\]

Next we allow ourselves one quite immaterial departure from \Go{en-fig-1-002}{Fig. 2}: we draw together the two branch cuts that run from \(e_1\) and \(e_3\) to \(y=\infty\) into a single cut joining \(e_1\) to \(e_3\). \Go{en-fig-1-008}{Fig. 8} then shows the positions of the period paths for our particular \(e_i\). If we want the limiting values of \(\Omega_i\) to be numerically exact as well, the very first thing we must settle is which sign of the root \(\sqrt{4y^3-g_2y-g_3}\) to take at a point, say on the upper sheet, of the two-sheeted \(y\)-surface. For this purpose let us stipulate that \(\sqrt{y-e_1}\) and \(\sqrt{y-e_3}\), on the \NFolio{I}{51}real axis of the upper sheet to the right of \(e_3\), are themselves real and \emph{positive}, while \(\sqrt{y-e_2}\) is imaginary with \emph{negative} imaginary part on the same axis to the left of \(e_2\).

\Figure{1-008}{Fig.~8.}
First note that at \(\delta=0\) we have \(\frac{g_2}{g_3}=1\), so that \(\Omega_i=\omega_i\) holds as \(\delta\) vanishes. With this in mind we go straight to finding the limiting value of \(\Omega_2\) or \(\omega_2\). Since the corresponding period path nowhere comes infinitely close to either branch point \(e_1\) or \(e_3\), even at \(\delta=0\), that is, when \(e_1\) and \(e_3\) coincide, the value of the integral will still be finite. So we simply set \(\delta=0\) in our integral and get
\[\omega_2=\int\frac{dy}{2\left(y+\frac{3}{2}\right)\sqrt{y-3}},\]
where, in keeping with the figure, we may conveniently integrate in the negative sense around an arbitrarily small circle about \(y=-\frac{3}{2}\) on the upper sheet. By our conventions the value of \(2\sqrt{y-3}\) at the center of this circle is \(-3i\sqrt{2}\), and so by elementary rules we have:
\[\omega_2=\frac{1}{-3i\sqrt{2}}\int\frac{dy}{y+\frac{3}{2}}=\frac{2i\pi}{3i\sqrt{2}}=\frac{\pi\sqrt{2}}{3}, \tag{2}\]
\emph{which also gives the limiting value of \(\Omega_2\).}

\SecHead{\SecMark{1-1-2-s12}{§ 12. Calculation of the limiting value of Ω₁ for J=∞}}{§ 12.}{Calculation of the limiting value of \(\Omega_1\) for \(J=\infty\).}
Finding \(\Omega_1\) is much more involved, and to make the calculation easier it matters a great deal how we choose the period path. \Go{en-fig-1-009}{Fig. 9} has proved particularly useful: the path of integration is put together from two circles and two straight segments. The familiar behavior of an elliptic integral as its upper limit approaches a branch point then lets us make the radius of the circle about \(e_2\) vanish at once, so that we can carry the integration along both straight segments right up to \(e_2=3\).

\Figure{1-009}{Fig.~9.}
We have to be much more careful at \(e_3\), since the two branch points \(e_1\) and \(e_3\) are eventually to coincide here. We \NFolio{I}{52}have therefore chosen \(\delta\) itself as the radius of the circle about \(e_3\), and now split \(\omega_1\) into the sum of \(K\) and \(L\), where \(K\) is the integral around the circle and \(L\) is twice the integral along the straight segment of the upper sheet from \(e_3+\delta\) to \(e_2\):
\[\begin{aligned} K&=\int\limits_{Kreis}\frac{dy}{2\sqrt{(y-3)\left(y+\frac{3}{2}+\delta\right)\left(y+\frac{3}{2}-\delta\right)}}, \\ L&=\int\limits_{-\frac{3}{2}+2\delta}^{3}\frac{dy}{\sqrt{(y-3)\left(y+\frac{3}{2}+\delta\right)\left(y+\frac{3}{2}-\delta\right)}}. \end{aligned}\]

To calculate \(K\), we take \(2\sqrt{y-3}\) at its value at the center, which we know from the preceding section, and put it in front of the integral sign, as the form of the circular path of integration allows us to do. We then get an integral we can evaluate:
\[K=\frac{1}{-3i\sqrt{2}}\int\frac{dy}{\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}}.\]
The indefinite integral is
\[\int\frac{dy}{\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}}=\text{Const.}+\log\left(y+\frac{3}{2}+\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}\right),\]
where we must now put in, as lower and upper limits, two points of the surface lying one over the other, namely those at
\[y=-\frac{3}{2}+2\delta.\]
The circle of integration encloses \emph{one} of the two branch points \(e_1\), \(e_3\); and since the lower limit of integration is on the lower sheet, by our convention
\[\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}\]
is to be taken negative there but positive at the upper limit. It follows, then, that
\[\int\frac{dy}{\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}}=\log\left(\frac{2\delta+\sqrt{4\delta^2-\delta^2}}{2\delta-\sqrt{4\delta^2-\delta^2}}\right)=\log\left(\frac{2+\sqrt{3}}{2-\sqrt{3}}\right),\]
\emph{and so the value of the integral \(K\) is:} \NFolio{I}{53}\[K=\frac{i\sqrt{2}}{6}\log\left(\frac{2+\sqrt{3}}{2-\sqrt{3}}\right). \tag{1}\]

The evaluation of
\[L=i\int\limits_{-\frac{3}{2}+2\delta}^{3}\frac{dy}{\sqrt{3-y}\sqrt{\left(y+\frac{3}{2}\right)^2-\delta^2}}\]
is more involved. True to our convention above, we must now take \(\sqrt{3-y}\) positive along the straight path of integration. The substitution \(y+\frac{3}{2}=z\) puts \(L\) into the new form:
\[L=i\int\limits_{2\delta}^{\frac{9}{2}}\frac{dz}{z\sqrt{\frac{9}{2}-z}}\left\{1-\left(\frac{\delta}{z}\right)^2\right\}^{-\frac{1}{2}}.\]
The largest value \(\left(\frac{\delta}{z}\right)^2\) takes in the interval of integration is at the lower limit \(2\delta\). Throughout the interval we therefore have
\[0<\left(\frac{\delta}{z}\right)^2\leqq\frac{1}{4},\]
so that the expression in braces under the last integral sign can be expanded in a uniformly convergent power series. We write:
\[a_0=1, \quad a_n=\frac{1\cdot 3\cdot 5\cdots(2n-1)}{2\cdot 4\cdot 6\cdots 2n}, \quad n>0,\]
and \(L\) then takes the form:
\[L=i\int\limits_{2\delta}^{\frac{9}{2}}\frac{dz}{z\sqrt{\frac{9}{2}-z}}\cdot\left\{1+\frac{1}{2}\left(\frac{\delta}{z}\right)^2+\cdots+a_n\left(\frac{\delta}{z}\right)^{2n}+\cdots\right\}.\]
If we further write \(A_n\) for the integral
\[A_n=\int\limits_{2\delta}^{\frac{9}{2}}\frac{dz}{z^n\sqrt{\frac{9}{2}-z}},\]
integrating our series term by term gives:
\[L=i\sum_{n=0}^{\infty}a_nA_{2n+1}\delta^{2n}, \tag{2}\]
where the quantities \(A_n\) are to be calculated first.

\NFolio{I}{54}First we have
\[\begin{gathered} A_1=\int\limits_{2\delta}^{\frac{9}{2}}\frac{dz}{z\sqrt{\frac{9}{2}-z}}=-\frac{\sqrt{2}}{3}\left\{\log\frac{\sqrt{\frac{9}{2}}+\sqrt{\frac{9}{2}-z}}{\sqrt{\frac{9}{2}}-\sqrt{\frac{9}{2}-z}}\right\}_{2\delta}^{\frac{9}{2}}, \\ A_1=\frac{\sqrt{2}}{3}\log\left(\frac{9}{\delta}\right). \end{gathered}\]
Next, integration by parts gives:
\[\frac{\sqrt{\frac{9}{2}-z}}{z^n}=-\frac{9n}{2}\int\frac{dz}{z^{n+1}\sqrt{\frac{9}{2}-z}}+\frac{2n-1}{2}\int\frac{dz}{z^n\sqrt{\frac{9}{2}-z}},\]
and hence, on inserting \(2\delta\) and \(\frac{9}{2}\) as limits:
\[\frac{3}{\sqrt{2}\cdot(2\delta)^n}=\frac{9n}{2}A_{n+1}-\frac{2n-1}{2}A_n.\]
This recurrence lets us express \(A_{n+1}\) in terms of the \(A\) with lower indices. But it is easy to see at a glance that the left side of the last equation gives the term of highest order for \(A_{n+1}\), since the following terms \(A_n\), \(A_{n-1}\), and so on give only lower powers of \(\frac{1}{\delta}\), and even \(A_1\) contributes only with \(\log\delta\). For very small \(\delta\) we can therefore write
\[\begin{gathered} A_{n+1}=\frac{\sqrt{2}}{3n(2\delta)^n}, \\ A_{2n+1}\delta^{2n}=\frac{\sqrt{2}}{6}\cdot\frac{1}{n\cdot 4^n}. \end{gathered}\]

Substituting the values of \(A\) we have found into (2) gives:
\[L=\frac{i\sqrt{2}}{3}\log\left(\frac{9}{\delta}\right)+\frac{i\sqrt{2}}{6}\sum_{n=1}^{\infty}\frac{a_n}{n}\left(\frac{1}{4}\right)^n,\]
and now we still have to find the value of the infinite series. If \(x\) is a proper fraction, we have
\[\frac{1}{\sqrt{1-x}}=1+\sum_{n=1}^{\infty}a_nx^n.\]
Dividing by \(x\) and then integrating gives, first, \NFolio{I}{55}\[\frac{1}{x\sqrt{1-x}}-\frac{1}{x}=\sum_{n=1}^{\infty}a_nx^{n-1},\]
and then
\[\text{Const.}-2\log(1+\sqrt{1-x})=\sum_{n=1}^{\infty}\frac{a_n}{n}\cdot x^n.\]
The special value \(x=0\) determines the constant of integration as \(2\log 2\), so that
\[\sum_{n=1}^{\infty}\frac{a_n}{n}\cdot x^n=2\log 2-2\log(1+\sqrt{1-x}).\]
Now setting \(x=\frac{1}{4}\) gives the value of the series in our last expression for \(L\):
\[\sum_{n=1}^{\infty}\frac{a_n}{n}\left(\frac{1}{4}\right)^n=4\log 2-2\log(2+\sqrt{3}).\]

If we put this into \(L\), finally replace \(\frac{1}{\delta^2}\) by its value \(\frac{4J}{3}\), and add \(K\) and \(L\), we get \emph{the required limiting value of the period \(\omega_1\), or of the initial branch \(\Omega_1\), for \(J=\infty\):}
\[\omega_1=\Omega_1=\frac{i\sqrt{2}}{6}(\log 1728+\log J). \tag{3}\]

\SecHead{\SecMark{1-1-2-s13}{§ 13. Settling the singular point J=∞. Historical remarks}}{§ 13.}{Settling the singular point \(J=\infty\). Historical remarks.}
We have now found the following approximate values for the initial branches at \(J=\infty\):
\[\Omega_1=\frac{i\sqrt{2}}{6}(3\log 12+\log J), \quad \Omega_2=\frac{\pi\sqrt{2}}{3}.\]
Accordingly, \(\Omega_2\) is \emph{single-valued} near \(J=\infty\), while after one positive circuit about \(J=\infty\), \(\Omega_1\) goes over into:
\[\Omega_1'=\frac{i\sqrt{2}}{6}\left(3\log 12+\log J-2i\pi\right)=\Omega_1+\frac{\pi\sqrt{2}}{3}.\]
\emph{This gives the explicit form of the setup \((1)\) of § \(7\) for a circuit about \(J=\infty\) as well, namely}
\[\Omega_1'=\Omega_1+\Omega_2, \quad \Omega_2'=\Omega_2.\tag{1}\]
On the other hand, we can now use these formulas and what we already know about the analytic dependence of the periods \NFolio{I}{56}on \(J\) to give power series expansions for the initial branches valid near \(J=\infty\):
\[\begin{aligned} \Omega_1&=\frac{i\log 12}{\sqrt{2}}\cdot\mathfrak{P}_1\left(\frac{1}{J}\right)+\frac{i\sqrt{2}}{6}\log J\ \mathfrak{P}_2\left(\frac{1}{J}\right), \\ \Omega_2&=\frac{\pi\sqrt{2}}{3}\mathfrak{P}_2\left(\frac{1}{J}\right). \end{aligned} \tag{2}\]
The expansions \(\mathfrak{P}_i\) proceed in positive integral powers of \(\frac{1}{J}\), and at the same time \(\mathfrak{P}_1(0)=\mathfrak{P}_2(0)=1\).

By way of historical note, all the power series expansions that have appeared in the expressions for the initial branches can be expressed in the simplest way by hypergeometric series\Fn{On this, see the works already cited in \Go{en-1-1-2-s2}{§ 2}, especially Nimsch's dissertation, since its notation agrees with ours here.}, with the sole exception of the expansion \(\mathfrak{P}_1\left(\frac{1}{J}\right)\) that has just appeared in formula (2). It is represented not by the hypergeometric series, but by a related series found by passing to a limit from it\Fn{Borchardt introduced this series in the paper cited under \Go{en-1-1-2-s8}{§ 8}.}. If we take the periods as functions of \(\lambda\) or \(k^2\), as all the older works do following Legendre, who had already calculated the differential equation for this case\Fn{One investigation along these lines is Fuchs's in Crelle's Journ. vol. 71, p. 121 (1870), which is based essentially on the normal form for the elliptic integral of the first kind that we called Riemann's in the preceding chapter.}, the resulting power series expansions can in general also be expressed by hypergeometric series. In that case, however, the expressions for the periods take on at \emph{all} the singular points of the \(\lambda\)-plane the more complicated character we found here at \(J=\infty\) when a logarithmic term appeared.

To use these older expressions for the periods of an integral of the first kind given in general form, one always had to split the fourth-degree expression under its square root into linear factors before doing anything else, in order to get the independent variable \(k^2\) of those expressions. By contrast, an advantage of the newer expressions is that we can find their independent variable from the coefficients of the biquadratic expression by \emph{rational} calculations.

\NFolio{I}{57}\SecHead{\SecMark{1-1-2-s14}{§ 14. Branching of the periods ω₁, ω₂ over the J-plane}}{§ 14.}{Branching of the periods \(\omega_1\), \(\omega_2\) over the \(J\)-plane.}
If we form all the analytic continuations of our initial branches \(\Omega_1\), \(\Omega_2\), we may picture this as constructing a Riemann surface over the \(J\)-plane on which the two analytic functions \(\Omega_1(J)\), \(\Omega_2(J)\) are single-valued functions of position. In \Go{en-1-1-2-s6}{§ 6} we detached one sheet from this surface, which was branched only at \(J=0\), 1, \(\infty\), and followed \(\Omega_1\), \(\Omega_2\) on that sheet. We now want to see at what branch points this one sheet is joined to the others. In doing so, we at once return from the normalized periods to the original ones, with the understanding that as \(J\) changes, we keep the quotient \(X=\frac{g_2}{g_3}\) constant.

After one positive circuit about \(J=\infty\), we pass from the initial branches, by (1) of \Go{en-1-1-2-s13}{§ 13}, to
\[\omega_1'=\omega_1+\omega_2, \quad \omega_2'=\omega_2,\tag{1}\]
so that after \(n\) circuits we reach the branches:
\[\omega_1'=\omega_1+n\omega_2, \quad \omega_2'=\omega_2.\]
Thus we never get back to the first pair of branches, \emph{so our surface has infinitely many sheets, since already at the one branch point found at \(J=\infty\) infinitely many sheets are joined cyclically.} A positive circuit about \(J=1\), by (7) of \Go{en-1-1-2-s10}{§ 10}, takes us from the initial branches to
\[\omega_1'=-\omega_2, \quad \omega_2'=\omega_1, \tag{2}\]
so that two, three, and four circuits lead in turn to the pairs of branches \((-\omega_1, -\omega_2)\), \((\omega_2, -\omega_1)\), \((\omega_1, \omega_2)\). \emph{Four circuits about \(J=1\) thus take us back to the initial sheet.} Finally, on a positive circuit about \(J=0\), provided we begin in the upper half-plane of the first sheet, we reach by (6) of \Go{en-1-1-2-s9}{§ 9}
\[\omega_1'=\omega_1+\omega_2, \quad \omega_2'=-\omega_1.\tag{3}\]
Repeating this circuit now takes us to the further pairs of branches \((\omega_2, -\omega_1-\omega_2)\), \((-\omega_1, -\omega_2)\), \((-\omega_1-\omega_2, \omega_1)\), \((-\omega_2, \omega_1+\omega_2)\), \((\omega_1, \omega_2)\). \emph{Six circuits about \(J=0\) starting from the first positive half-sheet take us back to it.}

It is also here that we should consider the point \(J=0\) of the first negative half-sheet. Now that we know how the initial branches \(\Omega_i\) change on a negative circuit about \(J=1\), \NFolio{I}{58}we get from (5) of \Go{en-1-1-2-s9}{§ 9} the following expressions for these branches near that point:
\[\begin{aligned} \Omega_1&=J^{\frac{1}{6}}\mathfrak{P}_1(J)+J^{-\frac{1}{6}}\mathfrak{P}_2(J), \\ \Omega_2&=-\varrho^2J^{\frac{1}{6}}\mathfrak{P}_1(J)-\varrho J^{-\frac{1}{6}}\mathfrak{P}_2(J), \end{aligned} \tag{4}\]
where the power series expansions have the same meaning as in (5) of \Go{en-1-1-2-s9}{§ 9}. A circuit about \(J=0\) starting from the first negative half-sheet thus leads, as is easy to calculate, to
\[\omega_1'=\omega_2, \quad \omega_2'=-\omega_1+\omega_2, \tag{5}\]
\emph{so that here, just as on the positive half-sheet, six circuits about \(J=0\) take us back to the first sheet.}

To check our calculation, take a closed path from a point of the first positive half-sheet that makes positive circuits in turn about \(J=0\), \(J=1\), and \(J=\infty\). Since no branch points occur anywhere else, it does in fact end back on the first half-sheet. Now according to (1), (2), (3), the three circuits take us from the initial branches \((\omega_1, \omega_2)\) in turn to the branches \((\omega_1+\omega_2, -\omega_1)\), \((\omega_1-\omega_2, \omega_2)\), \((\omega_1, \omega_2)\), so at the end of the path we do indeed return to the initial pair of branches \((\omega_1, \omega_2)\). If we start this operation from the negative half-sheet, we must go around the branch points in the order 0, \(\infty\), 1, and again find confirmation of formulas (1) through (5).

As we see, formulas (1), (2), (3), (5) are \emph{special cases of integral linear substitutions of determinant \(1\):}
\[\begin{gathered} \omega_1'=\alpha\omega_1+\beta\omega_2, \quad \omega_2'=\gamma\omega_1+\delta\omega_2, \\ \alpha\delta-\beta\gamma=1. \end{gathered} \tag{6}\]
Since these four particular substitutions (1), (2), (3), (5) occur very often in what follows, we introduce special abbreviations for them by calling them, in order, the substitutions \(S\), \(T\), \(U\), \(U'\). A general substitution (6), in contrast, is usually called \(V\), and we distinguish different such substitutions by superscripts or subscripts.

If we now apply another substitution \(V'\) to \(\omega_1'\), \(\omega_2'\) in formula (6), we get \(\omega_1''\), \(\omega_2''\), which, as is easy to calculate, are themselves directly related to \(\omega_1\), \(\omega_2\) by just one substitution of the form (6). We express this far-reaching property of the operations (6) by saying \emph{that two of them applied one after the other \NFolio{I}{59}give a third, or that all of them together form a group}\Fn{“Ikos.” p. 5 ff.}. It is also very important \emph{that by repeating and composing the operations \(S\) and \(T\) we can produce every substitution \(V\),} a theorem we will not prove until the second chapter of the next part.

Let us now return to the question of how the periods depend on \(J\). The substitutions (1), (2), (3), (5) are without exception of the same kind as the \(V\), and on the other hand these four include the very substitutions \(S\) and \(T\). It follows, if we are willing to use the theorem just mentioned now, \emph{that all the branches \(\omega_1'\), \(\omega_2'\) to which we can continue the initial pair by paths on the Riemann surface have the form \((6)\), and that we can also get every such pair \((6)\) by a suitable path.}

Now formulas (3), (4) of \Go{en-1-1-2-s1}{§ 1} differ from formulas (6) we are considering here in that in the former we put
\[\alpha\delta-\beta\gamma=\pm 1,\]
whereas now \((\alpha\delta-\beta\gamma)\) must always be taken \(=+1\). \emph{The primitive pairs of periods of § \(1\) thus fall into two classes, according as the upper or lower sign holds in equation \((4)\) of § \(1\). All the pairs in one class are the corresponding branches of a pair of analytic functions of \(J\) taken side by side. But it is not possible to pass from one pair of analytic functions to the other by analytic continuation.}

These theorems give us a view of the essential character of the analytic dependence between \(\omega_1\), \(\omega_2\) and \(J\).

\SecHead{\SecMark{1-1-2-s15}{§ 15. The period ratio ω as a function of J}}{§ 15.}{The period ratio \(\omega\) as a function of \(J\).}
Clearly, we could reach the conclusions of the last section only by keeping the two quantities \(\omega_1\), \(\omega_2\) inseparably side by side. Things become much clearer if we bring this out directly by passing from the individual \(\omega_1\), \(\omega_2\) to their quotient
\[\omega=\frac{\omega_1}{\omega_2}.\tag{1}\]
\NFolio{I}{60}\emph{As an absolute invariant, this “period ratio” \(\omega\) is now a function of \(J\) alone.} The character of this function of \(J\) follows at once from the theorems we have just proved. We are dealing with an \emph{infinitely many-valued analytic function} of \(J\), \emph{whose branches are all given by}
\[\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta},\tag{2}\]
\emph{where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) run through all possible quadruples of numbers of determinant \(1\)}
\[\alpha\delta-\beta\gamma=1.\]
The branch points lie at \(J=0\), 1, \(\infty\), and on a circuit about each one the \emph{“initial branch”} \(\omega\) corresponding to the \(\omega_1\), \(\omega_2\) of the preceding section continues as follows:
\[\begin{array}{lc} J=\infty: & \omega'=\omega+1, \\ J=1: & \omega'=-\frac{1}{\omega}, \\ J=0: & \omega'=\frac{\omega+1}{-\omega}, \text{ or } \omega'=\frac{1}{-\omega+1}. \end{array}\]
We call these substitutions \(S\), \(T\), \(U\) and \(U'\) in the present inhomogeneous form as well. For the initial branch \(\omega\) we still keep to the dissection of the \(J\)-plane in \Go{en-fig-1-004}{Fig. 4} throughout, so for \(J=0\) we have the two possibilities \(U\) and \(U'\).

The passage from \(\omega_1\), \(\omega_2\) to the absolute invariant \(\omega\) corresponds exactly to the passage from \(A\), \(B\) to \(\lambda\), and from \(\mu_1\), \(\mu_2\) to \(\mu\), in the preceding chapter. And the analogy between the three quantities \(\lambda\), \(\mu\), \(\omega\) reaches very far indeed. To be sure, \(\lambda(J)\) is six-valued and \(\mu(J)\) is 24-valued, whereas \(\omega(J)\) is infinitely many-valued. But as far as the relation between the different values of \(\omega\) goes, this function belongs in just the same company as \(\lambda\) and \(\mu\). The six values of \(\lambda\) were linear functions of any one of them, and the same held for the 24 values of \(\mu(J)\). \emph{So here too every other branch \(\omega'\) of \(\omega(J)\) is a linear function \((2)\) of the initial branch, and hence of any branch.} To the dihedral group of the \(\lambda\)-substitutions and the octahedral group of the \(\mu\)-substitutions corresponds \emph{the group of integral \(\omega\)-substitutions of determinant \(1\).}

We shall see the deeper reason why these functions \(\lambda\), \(\mu\), \(\omega\) of \(J\) belong together only in the next chapter, when we bring in some new tools. Let us also make a note, \NFolio{I}{61}to ease the work ahead, of the values that the initial branch \(\omega\) takes at the branch points. We can read them without trouble from the expressions for the periods near the singular points 0, 1, \(\infty\). Using formulas (5) of \Go{en-1-1-2-s9}{§ 9}, (6) of \Go{en-1-1-2-s10}{§ 10}, (2) of \Go{en-1-1-2-s13}{§ 13}, and (4) of \Go{en-1-1-2-s14}{§ 14} gives these expressions for the initial branch \(\omega\) in the neighborhoods of the branch points:
\[\left\{\begin{array}{ll} J=0: & \left\{\begin{aligned} \omega&=\varrho\cdot\frac{1+\varrho\sqrt[3]{J}\mathfrak{P}^{(0)}(J)}{1+\sqrt[3]{J}\mathfrak{P}^{(0)}(J)}, \quad \text{(upper half-plane)} \\ \omega&=-\varrho^2\cdot\frac{1+\sqrt[3]{J}\mathfrak{P}^{(0)}(J)}{1+\varrho\sqrt[3]{J}\mathfrak{P}^{(0)}(J)}, \quad \text{(lower half-plane)} \end{aligned}\right. \\ J=1: & \omega=i\cdot\frac{1-\sqrt{J-1}\mathfrak{P}^{(1)}(J-1)}{1+\sqrt{J-1}\mathfrak{P}^{(1)}(J-1)}, \\ J=\infty: & 2\pi i\omega=-\log J-3\log 12\cdot\mathfrak{P}^{(\infty)}\left(\frac{1}{J}\right). \end{array}\right. \tag{3}\]
In each case the quotients of the corresponding earlier expansions, that is, \(\mathfrak{P}_1:\mathfrak{P}_2\), are understood to be expanded in series in positive integral powers of the indicated arguments, so that \(\mathfrak{P}^{(0)}(0)\) and \(\mathfrak{P}^{(1)}(0)\) are finite and nonzero, and \(\mathfrak{P}^{(\infty)}(0)\) is even equal to one. \emph{From the expansions we have written down, we read off that}
\[\omega(0)=\varrho \text{ or } =-\varrho^2, \quad \omega(1)=i\tag{4}\]
\emph{holds, while \(\omega(\infty)\) becomes logarithmically infinite as}
\[-\frac{1}{2\pi i}\cdot\log(1728\cdot J). \tag{5}\]

If we want to construct the Riemann surface over the \(J\)-plane belonging to \(\omega(J)\), we can read straight off from expressions (3) how the initial sheet is attached to the others. At \(J=0\) we find the first sheet as one of \emph{three} joined cyclically, and at \(J=1\), in the same way, it is one of \emph{two.} Finally, at \(J=\infty\) there are \emph{infinitely many others joined with the first sheet in the cycle.} Since every branch of \(\omega\) is a linear function of \(\omega\), we conclude at once that every further sheet is joined to the others in exactly the same way as the initial sheet we have just been considering.

We have worked out these last theorems here only in passing. This way, after all, does not give us a clear picture of how the sheets of this Riemann surface follow one another. To get that picture, we shall instead put new tools \NFolio{I}{62}to use in the next chapter. First, though, we still have to add something to the present chapter, which at the same time prepares the way for the next in a very important respect.

\SecHead{\SecMark{1-1-2-s16}{§ 16. Third-order differential equation for ω(J). The s-functions}}{§ 16.}{Third-order differential equation for \(\omega(J)\). The \(s\)-functions.}
The function \(\omega(J)\) satisfies a very remarkable third-order differential equation, which we will now derive from the second-order differential equation (5) of \Go{en-1-1-2-s3}{§ 3}. The two periods \(\Omega_1\), \(\Omega_2\) that we chose in a definite way were two particular solutions of the latter differential equation forming a fundamental system. We can therefore write:
\[\begin{aligned} \Omega_1''+p\Omega_1'+q\Omega_1&=0, \\ \Omega_2''+p\Omega_2'+q\Omega_2&=0, \end{aligned} \tag{1}\]
where by \(\Omega_i'\) and \(\Omega_i''\) we mean the first and second derivatives of \(\Omega_i\) with respect to \(J\), and by the abbreviations \(p\) and \(q\) we mean the rational expressions:
\[p=\frac{1}{J}, \quad q=\frac{\frac{31}{144}J-\frac{1}{36}}{J^2(J-1)^2}.\]

To calculate the differential equation for \(\omega\), we first eliminate \(q\) from the two equations (1) and get:
\[(\Omega_2\Omega_1''-\Omega_1\Omega_2'')+p(\Omega_2\Omega_1'-\Omega_1\Omega_2')=0. \tag{2}\]
On the other hand, let \(\omega'\), \(\omega''\) and so on denote the derivatives of \(\omega\) with respect to \(J\). Then logarithmic differentiation of
\[\omega'=\frac{\Omega_2\Omega_1'-\Omega_1\Omega_2'}{\Omega_2^2}\]
gives
\[\frac{\omega''}{\omega'}=\frac{\Omega_2\Omega_1''-\Omega_1\Omega_2''}{\Omega_2\Omega_1'-\Omega_1\Omega_2'}-2\frac{\Omega_2'}{\Omega_2},\]
which, using (2), becomes:
\[-\frac{\omega''}{\omega'}=p+2\frac{\Omega_2'}{\Omega_2}. \tag{3}\]

We now differentiate formula (3) on the one hand, and square it and divide by \(-2\) on the other. This gives the two new equations:
\[\begin{aligned} \frac{\omega'''}{\omega'}-\left(\frac{\omega''}{\omega'}\right)^2&=-p'-2\frac{\Omega_2''}{\Omega_2}+2\left(\frac{\Omega_2'}{\Omega_2}\right)^2, \\ -\frac{1}{2}\left(\frac{\omega''}{\omega'}\right)^2&=-\frac{1}{2}p^2-2p\frac{\Omega_2'}{\Omega_2}-2\left(\frac{\Omega_2'}{\Omega_2}\right)^2. \end{aligned}\]
Adding them and using (1) leads to: \NFolio{I}{63}\[\frac{\omega'''}{\omega'}-\frac{3}{2}\left(\frac{\omega''}{\omega'}\right)^2=-p'-\frac{1}{2}p^2-\frac{2}{\Omega_2}(\Omega_2''+p\Omega_2')=2q-p'-\frac{1}{2}p^2.\]
Now put back the values of \(p\) and \(q\) and calculate \(p'\) as well. \emph{The differential equation we set out to find then takes the form:}
\[\frac{\omega'''}{\omega'}-\frac{3}{2}\left(\frac{\omega''}{\omega'}\right)^2=\frac{4}{9J^2}+\frac{3}{8(1-J)^2}+\frac{23}{72J(1-J)}. \tag{4}\]

According to “Ikos.” p. 74, the differential expression on the left, which we denote as there by \([\omega]_J\), has the property of reproducing itself unchanged if we replace \(\omega\) by an arbitrary linear function \(\frac{a\omega+b}{c\omega+d}\). Since the constants \(a\), \(b\), \(c\), \(d\) are arbitrary and of course enter only through their ratios, \emph{the general solution of differential equation \((4)\) is \(\frac{a\omega+b}{c\omega+d}\).} This form must therefore include every branch we can reach from \(\omega(J)\) by analytic continuation.

With (4) we have made contact with the third-order differential equation set up in “Ikos.” p. 78, formula (34), which we reproduce here in the form:
\[[s]_J=\frac{\nu_1^2-1}{2\nu_1^2(J-1)^2}+\frac{\nu_2^2-1}{2\nu_2^2J^2}+\frac{\frac{1}{\nu_1^2}+\frac{1}{\nu_2^2}-\frac{1}{\nu_3^2}-1}{2J(J-1)}. \tag{5}\]
This is the differential equation that occupies a fundamental place in Mr. Schwarz's paper\Fn{In full: \emph{Über diejenigen Fälle, in welchen die Gaussische hypergeometrische Reihe eine algebraische Function ihres vierten Argumentes darstellt.} Crelle's Journ. vol. 75 (1872).} “Zur Theorie der hypergeometrischen Reihen.” We shall therefore call its solutions Schwarz's \emph{\(s\)-functions}, and give them a very thorough treatment in the next chapter. But already we can point out what the three functions \(\lambda(J)\), \(\mu(J)\), \(\omega(J)\) have in common at heart: \emph{All three are special cases of \(s\)-functions, the first two by chapter \(3\) of the Vorlesungen über das Ikosaeder, and the third because equation \((5)\) does in fact become \((4)\) when we substitute the particular values \(\nu_1=2\), \(\nu_2=3\), \(\nu_3=\infty\).}

To sum up, let us put in a table the particular values of the \(\nu_i\) that apply to our three special \(s\)-functions: \NFolio{I}{64}\[\begin{array}{c|ccc} & \nu_1 & \nu_2 & \nu_3 \\ \hline \lambda & 2 & 3 & 2 \\ \hline \mu & 2 & 3 & 4 \\ \hline \omega & 2 & 3 & \infty\end{array}\]

For further points that arise here, and in particular for the relation of the \(s\)-functions in general to Riemann's \(P\)-functions, we refer to “Ikos.” I ch. 3 and to the paper by Schwarz just mentioned\Fn{We also refer here to “Ikos.” p. 132 ff., which already discuss where the function \(\omega(J)\) belongs in the chain of \(s\)-functions.}.

\clearpage
\UnitStart{1-1-3}{3}{I, 3. On certain conformal maps and the triangle functions that arise from them}{4}
\NFolio{I}{65}\ChapNo{Chapter 3.}\ChapTitle{On certain conformal maps and the triangle functions that arise from them.}
We have just seen the close kinship of the three functions \(\lambda(J)\), \(\mu(J)\), \(\omega(J)\) come out in many ways. The purpose of this third chapter is to bring out this very kinship among the three functions much more fully by drawing on the methods of conformal mapping. But the conformal maps we are about to make have another significance for us, one that will have far-reaching consequences later. We found that \(\lambda(J)\), \(\mu(J)\), \(\omega(J)\) are single-valued functions of position on certain Riemann surfaces which cover the \(J\)-plane in 6, 24, and \(\infty\) sheets, respectively. Clear as the branching of these surfaces may be, the sheer number of sheets makes them awkward to use. Here the conformal maps we have in view give us convenient substitutes for those surfaces. In their great simplicity, these substitutes lead almost of themselves to new ideas and theorems in function theory, and setting these out will be the main business of this chapter. In particular, we will gain a full understanding of the nature of the functions \(J(\omega)\), \(\lambda(\omega)\).

\SecHead{\SecMark{1-1-3-s1}{§ 1. Replacing the Riemann surfaces that arise with simpler figures}}{§ 1.}{Replacing the Riemann surfaces that arise with simpler figures.}
Out of habit, let us once again take \(J\) as the independent variable, without for the moment attaching its usual meaning to the symbol. Let there be given an algebraic function \(z(J)\) of degree \(n\), chosen, however, in such a special way that in the defining equation
\[f(z, J)=0\tag{1}\]
\NFolio{I}{66}\emph{\(J\) itself occurs only linearly,} so that \(J\) is a rational function of degree \(n\) in \(z\).

The usual way to show how the function \(z(J)\) behaves is to cover the \(J\)-plane \(n\) times over and join the \(n\) sheets along certain branch cuts connecting the branch points that occur. As an alternative to this familiar picture, let us try the following procedure and see how well it works: \emph{instead of carrying out our auxiliary geometric constructions over the \(J\)-plane, we will carry them out in the plane of the function \(z(J)\) itself.} Here is how we pass to the \(z\)-plane:

Draw a smooth closed curve \(C\) in the \(J\)-plane that is to pass through all the branch points \(p_1, p_2 \ldots p_l\), \(l\) in number (cf. \Go{en-fig-1-010}{Fig. 10}). Along this line, which divides the \(J\)-plane into two simply connected parts \(T\) and \(T'\), imagine making a cut through all \(n\) sheets of the surface. Next we choose the branch cuts of the surface so that they coincide everywhere with pieces of this curve. We thus build our Riemann surface out of \(n\) simply connected regions \(T\) lying one above another, say \(T_1, T_2 \ldots T_n\), and just as many other regions \(T_1', T_2' \ldots T_n'\), joined in a suitable way along their boundary curves. To make the picture clearer, let us imagine the parts \(T\) distinguished from the \(T'\) by shading.

\Figure{1-010}{Fig.~10.}
Within each of these regions \(T\), \(T'\), the function \(z(J)\) is now single-valued, and we will pass to the \(z\)-plane by finding the conformal images there, under \(z(J)\), of the various regions \(T\), \(T'\). Let us begin, say, with the region \(T_1\). Its image, which we will call \(\mathsf{T}_1\), is again simply connected and covers a piece of the \(z\)-plane just once, since \(J\) is rational in \(z\). But the boundary of \(\mathsf{T}_1\) is no longer smooth everywhere. Instead it has a number of corners, which can occur only at the points \(\pi_1, \pi_2, \ldots \pi_l\) whose originals are the boundary points of \(T_1\) lying at \(J=p_1, p_2 \ldots p_l\).

First, suppose \(p\) is an arbitrary point, distinct from all the branch points, on the \NFolio{I}{67}boundary of \(T_1\), and \(\pi\) is its image. Then at \(\pi\) the rational function \(J(z)\) has the expansion
\[J-p=a_1(z-\pi)+a_2(z-\pi)^2+\cdots\]
with \(a_1\) nonzero. To a first approximation, then,
\[J-p=a_1(z-\pi);\]
that is, the boundary of \(T_1\), which we accordingly denote by \(C_1\), goes over near the point \(p\) into the boundary of \(\mathsf{T}_1\), which we similarly denote by \(\Gamma_1\), as a smooth piece of \(\Gamma_1\) on both sides of \(\pi\).

It is different near a branch point on the piece of curve \(C_1\). For example, near the branch point on \(C_1\) at \(J=p_i\) we have the expansion
\[J-p_i=a_{m_i}(z-\pi_i)^{m_i}+a_{m_i+1}(z-\pi_i)^{m_i+1}+\cdots, \tag{2}\]
whose first coefficient \(a_{m_i}\) is nonzero. Here in general\Fn{The case \(m_i=1\), which we do not exclude, clearly means that the sheet in question passes through \(p_i\) on its own, that is, \(J=p_i\) marks a branch point of our Riemann surface at which the region \(T_1\) takes no part in the branching.} we will have \(m_i>1\). The first sheet, which carries \(T_1\), is then joined cyclically at \(p_i\) to another \((m_i-1)\) sheets, and \(J\) must make \(m_i\) circuits around \(p_i\) before \(z\) makes a single one in its own plane around \(\pi_i\). The map from the \(J\)-plane to the \(z\)-plane thus ceases to be conformal at \(\pi_i\) in the sense that angles with vertex at \(p_i\) shrink in their images in the \(z\)-plane to the \(m_i\)th part of their original size. So we have: \emph{The smooth curve \(C_1\) maps onto a curvilinear polygon \(\Gamma_1\) in the \(z\)-plane, whose \(l\) vertices lie at \(z=\pi_1, \pi_2 \ldots \pi_l\). At the vertex \(\pi_i\), the sides of \(\Gamma_1\) that meet there make an angle of \(\frac{\pi}{m_i}\)} (so that \(\Gamma_1\) appears smooth at \(\pi_i\) as well if the sheet carrying \(T_1\) passes through \(p_i\) on its own). \emph{\(\Gamma_1\) bounds the conformal image of \(T_1\) in the \(z\)-plane.}

Let us now leave the region \(T_1\), crossing its boundary, say, between the two points \(p_i\) and \(p_{i+1}\). This brings us into a region \(T'\), which we may call \(T_k'\) and which nothing prevents us from considering in exactly the same way as before. We will find that \(T_k'\) maps onto a region \NFolio{I}{68}\(\mathsf{T}_k'\) bounded by a curvilinear polygon \(\Gamma_k'\) that has one of its sides, namely the one between \(\pi_i\) and \(\pi_{i+1}\), in common with \(\Gamma_1\). The sides of \(\Gamma_k'\) next to that one make with it the angles \(\frac{\pi}{m_i}\) and \(\frac{\pi}{m_{i+1}}\) at \(\pi_i\) and \(\pi_{i+1}\), respectively.

We may now leave \(T_k'\) too across a branch cut and continue along our path in the same way. The corresponding paths in the \(z\)-plane will always lead to new polygons, joined to the ones immediately preceding them along one of their smooth sides. Two things make the final outcome of our considerations especially simple. \emph{First, the \(2n\) images \(\mathsf{T}\), \(\mathsf{T}'\) of the regions \(T\), \(T'\) cannot overlap anywhere;} for on the \(n\)-sheeted \(J\)-surface \(z\) takes each value only \emph{once}. But \emph{every} value \(z\) occurs once as well, so \emph{second, these \(2n\) images \(\mathsf{T}\), \(\mathsf{T}'\) cover the \(z\)-plane completely, without gaps.}

In place of the \emph{sheets lying one \Sp{above} another and covering the \(J\)-plane} we thus have a \emph{division of the \(z\)-plane into regions lying \Sp{beside} one another,} which gives us the substitute for the Riemann surface that we set out to find\Fn{Riemann himself was by no means unfamiliar with this way of picturing things. It appears, for example, in Riemann's posthumous paper \emph{“Über die Fläche vom kleinsten Inhalt bei gegebener Begrenzung”} (Riemann's Werke p. 283, first published by Hattendorf in volume 13 of the Göttinger Abhandlungen [1867]), a paper that indeed in several respects contains the seeds of what we will be setting out in the course of this chapter. Cf. also Klein, Math. Ann. vol. XIV, p. 459 (1878), and the papers by Schwarz that we will have repeated occasion to mention below.}. We can make the picture clearer still by shading the \(\mathsf{T}\) corresponding to the \(T\), in contrast to the \(\mathsf{T}'\) corresponding to the \(T'\). \emph{Shaded and unshaded polygons then alternate in the \(z\)-plane.} Let us also draw particular attention to the images of the branch points. These are points of the \(z\)-plane around which \(2m\) of the regions cluster in a ring, each reaching the point at an angle of \(\frac{\pi}{m}\) (where \(m\) is the number of sheets joined cyclically at the original point). The evident advantage, though, is that we can actually \emph{show in a figure} \emph{the whole pattern of branching} of the algebraic function \(z\) of \(J\), not just its behavior in the neighborhood of an individual branch point. We no longer have to do what we otherwise would, and add numerous remarks on the order \NFolio{I}{69}of the sheets to fill out the initially indefinite picture of a many-sheeted Riemann surface with certain branch points\Fn{Our procedure appears at first to apply only to algebraic functions \(z(J)\) whose inverse functions \(J(z)\) are rational, as is indeed the case for the functions \(\lambda(J)\) and \(\mu(J)\) considered in the text. This is not yet the place to discuss whether it can be extended to other algebraic functions as well.}.

\SecHead{\SecMark{1-1-3-s2}{§ 2. A figure showing the relation between λ and J}}{§ 2.}{A figure showing the relation between \(\lambda\) and \(J\).}
Let us now apply the general discussion we have just given to the algebraic function \(\lambda(J)\), which we found to be linked to \(J\) by the equation
\[J:J-1:1=4(\lambda^2-\lambda+1)^3:(2\lambda^3-3\lambda^2-3\lambda+2)^2:27\lambda^2(1-\lambda)^2. \tag{1}\]
We locate the branch points of the corresponding six-sheeted surface over the \(J\)-plane by the rule given in “Ikos.” p. 69 and find that they lie only at \(J=0\), 1, \(\infty\). We did not consider separately in the preceding section the case that arises here of a branch point at \(J=\infty\). But mapping a neighborhood of such a point onto the \(\lambda\)-plane presents no particular difficulty. We need only keep to our earlier convention (\Go{en-f-I-35}{p. 35}) that for \(p_i=\infty\), \(J-p_i\) is simply to mean \(\frac{1}{J}\). The expansion (2) \Go{en-1-1-3-s1}{§ 1} then holds without qualification, and all the conclusions we drew there hold just the same. We can likewise keep our description of the figures in the \(z\)-plane when one of the points \(\pi\) falls at \(z=\infty\).

With the branch points in these particular positions, the simplest choice for the curve \(C\) of \Go{en-1-1-3-s1}{§ 1} is surely the real \(J\)-axis (cf. \Go{en-fig-1-011}{Fig. 11}), so that the twelve regions to be drawn in the \(\lambda\)-plane are alternately images of the upper and lower \(J\) half-planes (we have shaded the former in the figure). The boundaries of these regions will accordingly correspond throughout to real values of \(J\), and we \NFolio{I}{70}can find them directly by looking for the images of the real \(J\)-axis in the \(\lambda\)-plane.

\Figure{1-011}{Fig.~11.}
To do this, first note that \(J\) is real whenever \(\lambda(1-\lambda)\) is real. So if we write \(\lambda=x+iy\), it follows from
\[\lambda(1-\lambda)=x-x^2+y^2-iy(2x-1)\]
that \(J\) takes real values on the two lines \(y(2x-1)=0\). One is the real \(\lambda\)-axis, and the other is the line through \(\lambda=\frac{1}{2}\) parallel to the imaginary axis. If we now write
\[\frac{27}{4}\cdot J=\frac{(\lambda+\lambda^{-1}-1)^3}{\lambda+\lambda^{-1}-2}=\frac{((1-\lambda)+(1-\lambda)^{-1}-1)^3}{(1-\lambda)+(1-\lambda)^{-1}-2},\]
we see that \(J\) is real whenever either \((\lambda+\lambda^{-1})\) or \(((1-\lambda)+(1-\lambda)^{-1})\) is real. A simple calculation shows that this happens on the two circles
\[\begin{aligned} x^2+y^2-1&=0, \\ (x-1)^2+y^2-1&=0, \end{aligned}\]
with centers \(\lambda=0\) and \(\lambda=1\), respectively, and radius 1.

Now draw the two lines and the two circles in the \(\lambda\)-plane. As our general approach calls for, the plane is indeed divided into twelve regions (\Go{en-fig-1-012}{Fig. 12}), and we can read off at once from the drawing that the images of the branch points fall at the real points \(\lambda=0\), 1, \(\infty\), and \(\lambda=-1\), \(\frac{1}{2}\), 2, \NFolio{I}{71}and finally at the two nonreal points \(\lambda=\frac{1\pm i\sqrt{3}}{2}\). The first three points carry the value \(J=\infty\), the next three \(J=1\), and at the last pair of points \(J\) vanishes. Each pair of neighboring regions in \Go{en-fig-1-012}{Fig. 12} takes the place of a sheet of the sixfold-covered \(J\)-plane. There we can see plainly \emph{how at \(J=0\) the six sheets join cyclically in threes at two branch points, while at \(J=1\), and likewise at \(J=\infty\), they join in pairs, in each case at three branch points.}

\Figure{1-012}{Fig.~12.}
If we think of the straight lines in our figure as circles of infinitely large radius, we arrive at the important result \emph{that a branch of the function \(\lambda(J)\) maps a half-plane of \(J\) onto a triangle bounded by circular arcs.} All twelve circular-arc triangles, which correspond alternately to the upper and lower \(J\) half-planes, \emph{have the same angles \(\frac{\pi}{3}\), \(\frac{\pi}{2}\), \(\frac{\pi}{2}\).} In \Go{en-fig-1-012}{Fig. 12} we have already added the shading called for by our general conventions. As agreed, the shaded regions correspond to the upper half-plane of \(J\). It is easy to check this if we notice that the points \(J=0\), 1, \(\infty\) follow one another on the boundary of that half-plane in an order that marks a positive circuit of the half-plane. Indeed, the corresponding points that form the vertices of a shaded region in \Go{en-fig-1-012}{Figure 12} likewise mark a positive circuit of that shaded region.

\SecHead{\SecMark{1-1-3-s3}{§ 3. Transferring the λ-plane onto the surface of the sphere}}{§ 3.}{Transferring the \(\lambda\)-plane onto the surface of the sphere.}
As we saw, \(\lambda=\infty\) was also among the images in the \(\lambda\)-plane of the branch points of the \(J\)-surface. The drawback is that we cannot really see what \Go{en-fig-1-012}{Fig. 12} looks like in the neighborhood of this point. It makes sense, then, to use stereographic projection of the \(\lambda\)-plane onto the surface of a sphere, for the point \(\lambda=\infty\) will then lose in the picture the special status that, after all, we do not give it in principle. Besides, this way of picturing things was already used very extensively in “Ikos.” I ch. 2, so there is no need for us to go into general considerations in introducing it.

Let the sphere have radius \(\frac{\sqrt{3}}{4}\) and touch the \(\lambda\)-plane at the point \NFolio{I}{72}\(\lambda=\frac{1}{2}\). With this choice the two points \(\lambda=\frac{1\pm i\sqrt{3}}{2}\) become diametrically opposite on the sphere, while the real \(\lambda\)-axis maps onto a great circle whose plane is perpendicular to the diameter joining the two points \(\lambda=\frac{1\pm i\sqrt{3}}{2}\). What is remarkable about the resulting tessellation of the sphere is \emph{that the twelve spherical triangles corresponding to the half-planes of \(J\) all become congruent to one another.} This brings us fully back to the figure of the dihedron for \(n=3\), which of course had to turn up here after our discussion in ch. 1 \Go{en-1-1-1-s9}{§ 9}.

\Figure{1-013}{Fig.~13.}
In \Go{en-fig-1-013}{Fig. 13} we have drawn two views of our tessellation of the sphere and marked them, at least in part, with the corresponding distribution of the values of \(\lambda\) and \(J\). In the first figure we look straight at the point \(\lambda=\frac{1+i\sqrt{3}}{2}\), and the image of the real \(\lambda\)-axis is the great circle bounding the visible hemisphere. On it the six points \(\lambda=0\), \(\frac{1}{2}\), 1, 2, \(\infty\), \(-1\) follow one another at equal intervals. In the second figure the great circle carrying the real values of \(\lambda\) is seen projected as a straight line, and now the two points \(\frac{1\pm i\sqrt{3}}{2}\) lie on the edge of the visible hemisphere\Fn{Cf. Klein, Math. Ann. vol. XIV, p. 115 (1878).}.

If we pause a moment longer over the elementary derivation of the new figure, we have first of all the general theorem \emph{that under stereographic projection circles in the plane always go over into circles on the surface of the sphere.} The vertex of the cone projecting the circle in the plane lies on the surface of the sphere, so \NFolio{I}{73}that apart from the vertex the cone cuts the surface only in a plane curve, that is, a circle. Besides the circle carrying the real values of \(\lambda\), the three circles in \Go{en-fig-1-012}{Figure 12} carrying complex values of \(\lambda\) also become great circles on the sphere, since they pass through the two points carrying the values \(\lambda=\frac{1\pm i\sqrt{3}}{2}\). Finally, it takes only quite elementary calculations to show that the six real points
\[\lambda=-1, 0, \frac{1}{2}\cdots\]
are equally spaced.

\SecHead{\SecMark{1-1-3-s4}{§ 4. Looking back at the second chapter}}{§ 4.}{Looking back at the second chapter.}
The results we have now reached put the discussion in \Go{en-1-1-2-s5}{§§ 5} and 6 of the preceding chapter in a new light. It rested on the theorem that every triangle in the \(y\)-plane with vertices \(e_1\), \(e_2\), \(e_3\) was similar to one and only one triangle whose first two vertices lay at \(y=0\), 1, while the third vertex, called \(e\) there, was confined to the space marked off in \Go{en-fig-1-005}{Fig. 5} (\Go{en-f-I-40}{p. 40}). Of course this was a geometrically evident theorem, but with the aid of \Go{en-fig-1-012}{Figure 12} we can now understand its relation to the absolute invariant in a new way. As you can see, triangles I, II in \Go{en-fig-1-005}{Fig. 5} are just two triangles taken out of \Go{en-fig-1-012}{Fig. 12}. Indeed, equation (2) used in \Go{en-1-1-3-s6}{§ 6} there is none other than the equation between \(J\) and \(\lambda\) themselves. So this is the new property we now recognize in the region drawn in \Go{en-fig-1-005}{Fig. 5}: \emph{it is the conformal image of the \(J\)-plane, traced by a single branch of the function \(\lambda(J)\).}

With this picture in mind, we can sum up what we did on this subject in the preceding chapter as follows. In the region of \Go{en-fig-1-005}{Fig. 5}, as a conformal image of the \(J\)-plane, a value of \(J\) determines one and only one point \(\lambda=e\), and thus one and only one triangle with vertices 0, 1, \(e\). There is an infinite variety of triangles that are similar to this one and also have the point \(y=0\) as their centroid. If we write
\[u=\int\frac{dy}{2\sqrt{(y-e_1)(y-e_2)(y-e_3)}},\]
then \(e_1\), \(e_2\), \(e_3\) will always form one of these triangles. We can choose any one of them and, by laying out as prescribed the period paths specified more fully in ch. 2 \Go{en-1-1-2-s5}{§ 5}, always arrive at the correct values \(\Omega_1(J)\), \(\Omega_2(J)\), regardless of which triangle we chose.

\NFolio{I}{74}What we gain from this addition to the preceding chapter is that we have now made it much easier to see why any prescribed value of \(J\) has \emph{one} corresponding point \(e\) in the region (\Go{en-fig-1-005}{Fig. 5}) and hence \emph{one} family of similar triangles with centroid \(y=0\). Indeed, once the relation of the \(J\) half-plane to a circular-arc triangle has been made vivid in one of the following sections, we will even be able to point out roughly, without any calculation, where in \Go{en-fig-1-005}{Fig. 5} the \(e\) corresponding to a given \(J\) lies.

\SecHead{\SecMark{1-1-3-s5}{§ 5. Figures illustrating the relation between μ and J}}{§ 5.}{Figures illustrating the relation between \(\mu\) and \(J\).}
To apply the argument of \Go{en-1-1-3-s1}{§ 1} now to the algebraic function \(\mu(J)\) of degree 24 as well, we write the relation between \(J\) and \(\mu\) in the form
\[J=\frac{(\mu^4+\mu^{-4}+14)^3}{108(\mu^4+\mu^{-4}-2)^2}. \tag{1}\]
Here again the branch points of the 24-sheeted surface over the \(J\)-plane lie without exception at \(J=0\), 1, \(\infty\), so that the real \(J\)-axis can again serve as the curve \(C\). Our task, then, is to draw in the \(\mu\)-plane the curves that correspond by (1) to real values of \(J\).

At any rate, \(J\) is real when \((\mu^4+\mu^{-4})\) is real. So put \(\mu=x+iy\), calculate \((\mu^4+\mu^{-4})\), and set the imaginary part of the resulting expression equal to zero. After removing an irrelevant factor, we get
\[xy(x+y)(x-y)(x^2+y^2-1)=0.\]
Among the curves to be constructed in the \(\mu\)-plane, then, are the real and imaginary axes, the two lines that bisect the angles between these axes, and the circle of radius 1 about \(\mu=0\), which we call the unit circle for short.

If we actually draw the lines we have found, we get only 16 regions so far, instead of \(2\cdot 24\). There must therefore be some more curves that are also images of the real \(J\)-axis. To find them, we go back to the relation between \(\mu\) and \(\lambda\) given by
\[\lambda=-\left(\frac{\mu^2-1}{2\mu}\right)^2\]
and use the fact that \(J\) has real values on the unit circle of the \(\lambda\)-plane. Accordingly, to find the curves still missing, we require that \NFolio{I}{75}\[\frac{\mu^2-1}{2\mu}=\frac{(x+iy)^2-1}{2(x+iy)}\]
have absolute value 1, or in other words that the numerator and denominator of the last fraction have the same absolute value. We get the condition
\[(x^2+y^2+2x-1)(x^2+y^2-2x-1)=0,\]
so that \(J\) is also real on the two circles
\[(x\pm 1)^2+y^2=2,\]
which have radius \(\sqrt{2}\) and centers \(\mu=\mp 1\), respectively. Starting in the same way from
\[1-\lambda=\left(\frac{\mu^2+1}{2\mu}\right)^2,\]
we can add to these the two circles
\[x^2+(y\pm 1)^2=2,\]
which are congruent to the first two and have centers \(\mu=\pm i\).

When we draw all the curves we have found, we do indeed see 48 regions marked off in the \(\mu\)-plane, completely covering it. We have done this in \Go{en-fig-1-014}{Figure 14}, \NFolio{I}{76}and have again picked out the images of the upper \(J\) half-plane by shading them. The branching of the algebraic function \(\mu(J)\) is again clear in \Go{en-fig-1-014}{Fig. 14}. \emph{At \(J=0\) the \(24\) branches join in eight groups of three, at \(J=1\) in twelve groups of two, and at \(J=\infty\) in six groups of four.} The main result to remember, though, is \emph{that any branch of the function \(\mu(J)\) maps a half-plane of \(J\) onto a circular-arc triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\).}

\Figure{1-014}{Fig.~14.}
By transferring the figure to the surface of the sphere, we not only see more clearly what happens at \(\mu=\infty\), but can also make the 48 regions of the \(\mu\)-plane go over into as many spherical triangles, now alternately symmetric and congruent to one another. To do this, we let the sphere of diameter 1 touch our plane at \(\mu=0\) and use stereographic projection. This brings us straight back to the figure of the \emph{octahedral tessellation of the sphere} (cf. \Go{en-fig-1-015}{Fig. 15}), which was used as a basis in the theory of the regular solids (“Ikos.” p. 15 ff.). In fact, as we already pointed out, equation (1) is simply identical with the octahedral equation.

\Figure{1-015}{Fig.~15.}
\SecHead{\SecMark{1-1-3-s6}{§ 6. On the relation of a circular-arc triangle to the half-plane of J}}{§ 6.}{On the relation of a circular-arc triangle to the half-plane of \(J\).}
The importance that figures will have for us later makes us linger a moment longer over the conformal map of the preceding section. Any two neighboring circular-arc triangles among the 48 in the \(\mu\)-plane, for example the two drawn in \Go{en-fig-1-016}{Figure 16}, give us a complete picture of the \(J\)-plane. We have written the three real points \(J=0\), 1, \(\infty\) at their corresponding places in the \(\mu\)-plane. Now imagine that all points \(J\) with positive imaginary part have been transplanted \NFolio{I}{77}into the interior of the upper shaded triangle, which they fill completely, while the points of the lower \(J\) half-plane are found in the lower triangle.

\Figure{1-016}{Fig.~16.}
The two triangles, as chosen in \Go{en-fig-1-016}{Figure 16}, form a larger triangle, which from now on we can call a \emph{double triangle}. We want to see as vividly as possible how the double triangle and the \(J\)-plane correspond. To help us do this, let us draw a number of lines in the \(J\)-plane and then follow their images in the double triangle of the \(\mu\)-plane. \Go{en-fig-1-017a}{Figure 17}, which like \Go{en-fig-1-018a}{Figures 18}, 19, and 20 is meant only as a schematic drawing, shows a number of equally spaced lines parallel to the real \(J\)-axis and traces their images in the double triangle. The parallel lines in the upper \(J\) half-plane are carried over into the triangle \(ABC\) as a system of smooth curves. They curve most sharply near the points \(A\) and \(B\), and at their common beginning and end \(C\) they all touch the circular arcs \(AC\) and \(BC\), respectively. The closer they come to \(C\), then, the closer they come to one another, but otherwise they run nearly parallel along their entire length. The parallel lines in the lower \(J\) half-plane map in symmetric fashion onto the circular-arc triangle \(ABD\).

\Figure{1-017a}{Fig.~17a.}
\Figure{1-017b}{Fig.~17b.}
Take a system of parallel lines in the \(J\)-plane perpendicular to the real axis and imagine following them from the upper to the lower half-plane (\Go{en-fig-1-018a}{Fig. 18a}). Their images in the double triangle then start at \(C\), bisecting the angle of the triangle there (cf. \Go{en-fig-1-018b}{Fig. 18b}). But it is now clear that the images of these parallel lines can reach their common endpoint \(D\) without interruption only if the original line crosses the real axis in the \(J\)-plane between \(J=0\) and \NFolio{I}{78}\(J=1\). The image of every other one of the parallel lines we are considering must end its course in the upper triangle at a point \(P\) on the bounding circular arc, while its course in the lower triangle is evidently entirely symmetric and so ends at the point \(P'\) (\Go{en-fig-1-018b}{Fig. 18b}). Thus the points \(P\) and \(P'\) represent the same point of the \(J\)-plane, and if we at once consider this more generally, we must modify our assertion that the double triangle and the \(J\)-plane correspond one-to-one as follows. Every value \(J=x+iy\) certainly has just \emph{one} corresponding point in the double triangle if \(y\gtrless 0\); it also has one if \(J\) is real, positive, and less than 1. But if \(J\) is real and negative, we clearly have \emph{two} image points, one on the arc \(AC\) and one on \(AD\), and if \(J\) is real and greater than 1, there are again \emph{two} image points, one on \(BC\) and the other on \(BD\).

\Figure{1-018a}{Fig.~18a.}
\Figure{1-018b}{Fig.~18b.}
But we can easily remove the obstacle that this puts in the way of our conformal correspondence being one-to-one. We need only stipulate, for instance, that the only parts of the boundary of the circular-arc triangle to count as belonging to it are those drawn with heavier lines in \Go{en-fig-1-019}{Fig. 19}\Fn{This is evidently the same procedure we used earlier in \Go{en-fig-1-005}{Fig. 5}.}. Or we can stipulate that any two corresponding points of \(BC\) and \(BD\), on the one hand, and of \(AC\) and \(AD\), on the other, are to be treated as identical, which pairs off the circular arcs that bound our figure. The arrows in the last figure show the order of this correspondence. Pursuing this last idea, we can even picture \emph{our circular-arc figure being turned mechanically into the \(J\)-plane through successive changes of shape} (though \NFolio{I}{79}we do not mean to give this operation any analytic foundation). Indeed, by bringing the circular arcs that belong together closer to one another and stretching them at the same time, we go through the intermediate stages, a few of which we have recorded in \Go{en-fig-1-020}{Figure 20}, and finally reach the shape of the \(J\)-plane. The two circular-arc triangles have now stretched far enough to fill the \(J\)-plane completely. At the very last moment, we have to imagine fastening together the two banks of the real \(J\)-axis between \(-\infty\) and 0, and likewise those between 1 and \(+\infty\), so as to cover the plane completely.

\Figure{1-019}{Fig.~19.}
\Figure{1-020}{Fig.~20.}
Clearly, we could use just the same sort of continuous deformations to see how the \(J\)-plane is related to the double triangles in the \(\lambda\)-plane. The following section gives another instructive example of how to use this method. Later we will make extensive use of this way of picturing things. For not only does it give us an extremely vivid picture \NFolio{I}{80}of how regions that correspond one-to-one depend on one another, it can actually be put to good use as a means of \emph{investigating} algebraic relations.

\SecHead{\SecMark{1-1-3-s7}{§ 7. Figures illustrating the relation of λ to μ}}{§ 7.}{Figures illustrating the relation of \(\lambda\) to \(\mu\).}
In ch. 1 we found that the two irrational invariants \(\lambda\) and \(\mu\) were linked by the relation
\[\lambda:\lambda-1:1=\left(\frac{\mu^2-1}{2}\right)^2:\left(\frac{\mu^2+1}{2}\right)^2:-\mu^2, \tag{1}\]
and now we want to illustrate their connection with a figure as well. The branch points of the function \(\mu(\lambda)\) lie at \(\lambda=0\), 1, \(\infty\); so once again we will construct in the \(\mu\)-plane the curves that by (1) represent real values of \(\lambda\). These must be curves that already occur in the tessellation of the \(\mu\)-plane shown in \Go{en-fig-1-014}{Fig. 14}, since real values of \(\lambda\) in turn give real values of \(J\).

Indeed, it is not at all hard to see that \(\lambda\) is real on the real and imaginary \(\mu\)-axes as well as on the unit circle of the \(\mu\)-plane, and these three curves already divide the \(\mu\)-plane into \(2\cdot 4\) regions, just as we need here. They again have the shape of \emph{circular-arc triangles, all eight of which now have the same angles \(\frac{\pi}{2}\), \(\frac{\pi}{2}\), \(\frac{\pi}{2}\).} In \Go{en-fig-1-021}{Fig. 21} we have again shaded the images of the upper \(\lambda\) half-plane and marked a number of values of \(\lambda\), \(\mu\).

\Figure{1-021}{Fig.~21.}
For the stereographic projection onto the surface of the sphere, let us take the diameter of the sphere to be 1 and let it touch the \(\mu\)-plane at its origin. This is the same sphere we used in \Go{en-1-1-3-s5}{§ 5}. The familiar figure of the \emph{four-group tessellation} now comes into view (\Go{en-fig-1-022}{Fig. 22}, cf. “Ikos.” p. 13), for the three boundary curves of the regions in \Go{en-fig-1-021}{Fig. 21} become three mutually perpendicular great circles.

\Figure{1-022}{Fig.~22.}
Two neighboring triangles, which on the sphere form a \NFolio{I}{81}lune, now give us a complete picture of the \(\lambda\)-plane. For this purpose we can choose, for example, the part of the \(\mu\)-plane to the left of the imaginary axis and outside the unit circle (\Go{en-fig-1-023}{Fig. 23}). The two quadrants of the unit circle from \(\mu=-1\) to \(\mu=i\) and from \(\mu=-1\) to \(\mu=-i\) then carry the same sequence of values of \(\lambda\), so they belong together in the sense of the preceding section. The same is true of the two parts of the imaginary axis that run out from \(\mu=i\) and \(\mu=-i\), as we have tried to show with the arrows in both cases.

\Figure{1-023}{Fig.~23.}
If we deform the region drawn in \Go{en-fig-1-023}{Fig. 23} by bringing the boundaries that belong together closer to one another, and imagine that the values of \(\lambda\) planted at the individual points of the region are carried along, then we can bend the region together to make the whole \(\lambda\)-plane. This operation becomes particularly instructive if we also take the rational invariant \(J\) itself into account. The invariant \(\lambda\) was a six-valued function of \(J\), so in the region of \Go{en-fig-1-023}{Fig. 23}, whose points carry the complex values of \(\lambda\), there must always be six points with the same \(J\). But the region in \Go{en-fig-1-023}{Fig. 23} was cut out of the \(\mu\)-plane, and the relation of \(\mu\) to \(J\) was pictured in \NFolio{I}{82}\Go{en-fig-1-014}{Fig. 14}. So if we first give the \(\mu\)-plane the tessellation of that figure and only then cut out the region we are now considering, it does indeed have, as \Go{en-fig-1-024}{Fig. 24} shows, a subdivision into twelve regions that correspond alternately to the upper and lower \(J\) half-planes. Now let us subject this figure to our continuous deformation by bringing the boundary curves that belong together closer to one another, following the arrows. In \Go{en-fig-1-025a}{Fig. 25a} and b we have drawn a few intermediate shapes (which are meant only schematically), and when the reshaping is done, we do in fact come back to the familiar \Go{en-fig-1-026}{Figure 26}, which, as \Go{en-fig-1-012}{Figure 12}, \Go{en-f-I-70}{p. 70}, illustrated the relation between \(\lambda\) and \(J\) for us above.

\Figure{1-024}{Fig.~24.}
\Figure{1-025a}{Fig.~25a.}
\Figure{1-025b}{Fig.~25b.}
\Figure{1-026}{Fig.~26.}
\SecHead{\SecMark{1-1-3-s8}{§ 8. Circular transformation. Theorems on circular-arc triangles}}{§ 8.}{Circular transformation. Theorems on circular-arc triangles.}
We now want to make the figures that illustrated the connection between the quantities \(J\), \(\lambda\), \(\mu\) in the preceding sections the subject of study in their own right. We need to look at them from several points of view that give them still more significance and so give us a starting point for the more general considerations in the second half of this chapter. We take the octahedral figure (cf. \Go{en-fig-1-014}{Fig. 14}, \Go{en-f-I-75}{p. 75}, above) as particularly convenient, but what we have to say applies just as well to the figures for the relation of \(J\) to \(\lambda\) and of \(\lambda\) to \(\mu\).

When we projected the octahedral figure onto the surface of the sphere in \Go{en-fig-1-015}{Fig. 15}, \Go{en-f-I-76}{p. 76}, the images of the upper \(J\) half-plane (and likewise the images of the lower \(J\) half-plane) appeared as 24 mutually congruent spherical triangles. Consequently, by rotating the sphere about its center we could carry any one of these 24 spherical triangles into all the others. Analytically\Fn{As was worked out in detail in “Ikos.” I ch. 2.} these rotations take the form of fractional linear substitutions \NFolio{I}{83}\[\mu' = \frac{a\mu + b}{c\mu + d},\tag{1}\]
whose explicit form we reproduced in ch. 1 \Go{en-1-1-1-s13}{§ 13}.

Let us put these facts to use by going straight back to the \(\mu\)-plane. Whatever the constant coefficients \(a\), \(b\), \(c\), \(d\) may be in a particular case, we interpret (1) as a one-to-one correspondence of this plane with itself, which assigns to each point \(\mu\) the point \(\mu'\). We also say that a substitution (1) transforms the \(\mu\)-plane into itself. If we always count here the operation \(\mu' = \mu\), which leaves the \(\mu\)-plane unchanged, as the \emph{identity substitution}, we can put what we just described in the form of a theorem: \emph{A single circular-arc triangle of Fig. \(14\) is transformed by a certain set of \(24\) fractional linear substitutions \((1)\) into the triangles of its own kind in the figure.} Here the shaded triangles are taken to be of one kind and the unshaded triangles of the other.

Two properties of these 24 substitutions are apparent at once. First, the \emph{circular} boundaries of one triangle are always transformed into the \emph{circular} boundaries of another, that is, \emph{certain circles in the \(\mu\)-plane go over into circles.} Second, the angles of that first triangle, \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\), are equal to the corresponding angles of the other triangle, that is, \emph{the angles at the vertices of the triangles remain unchanged under our transformations.}

We have thus found two properties that belong not only to the particular octahedral substitutions but to substitutions (1) in general, and that hold not only for the circles and angles of the octahedral figure, but for any circles and angles whatever in the \(\mu\)-plane.

For the moment, let \(\mu\) be any complex variable and represent \(\mu'\) separately in a plane of its own. Then (1) gives a \emph{conformal} map of the plane of \(\mu\) onto that of \(\mu'\). By the familiar principles of the theory\Fn{A useful introduction to the theory of conformal maps is Holzmüller, \emph{Einführung in die Theorie der isogonalen Verwandtschaften etc.} (Leipzig 1882). Cf. in particular chapter 4 there.} of conformal maps, any angle in the image is equal to the corresponding angle in the original, possibly except at certain singular positions of the vertex of the angle. But in the case of the linear relation we are dealing with here, no such positions occur at all.

\NFolio{I}{84}To show the other property we named for substitution (1), separate \(\mu\) and \(\mu'\) and the coefficients \(a\), \(b\), \(c\), \(d\) of (1) into their real and imaginary parts, writing \(\mu = x + iy\), \(\mu' = x' + iy'\) and so on. If \(x\) and \(y\) satisfy the equation of a circle, a completely elementary calculation shows that \(x'\) and \(y'\) also satisfy the equation of a circle. We must add, of course, that straight lines in the \(\mu\)-plane as well as in the \(\mu'\)-plane are to count as circles, namely circles of infinitely large radius.

The transformation given by substitution (1), from the plane of \(\mu\) to that of \(\mu'\) or from the \(\mu\)-plane to itself, is thus such \emph{that angles remain unchanged and circles go over into circles.} It is this latter property that sets the conformal maps given by substitutions (1) apart from others, and for that reason the planes of \(\mu\) and \(\mu'\), or regions of the two planes put in correspondence by (1), are said to be \emph{related by a circular transformation}\Fn{The name comes from Möbius, who was the first to study circular transformations in detail; see “\emph{Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung},” Abhdl. d. Kgl. Sächs. Ges. d. W. vol. II, p. 529 (1855), or Möbius' Ges. Werke vol. II, p. 243. There the term “circular transformation” does, to be sure, have a somewhat broader meaning; we will come back to this in the section after next.}. We will have more to say later about circular transformations between two planes, which we will then always imagine placed so that they coincide\Fn{That is, in the first chapter of the following part. So it would not be a bad idea to consult that chapter as well for further clarification of the discussion in the text.}.

When we now say that in our triangle figures, for example \Go{en-fig-1-014}{Fig. 14}, any two triangles of the same kind are related by a circular transformation, we see in this once again the special case of a much more general theorem. For it is easy to show \emph{that any two circular-arc triangles with the same angles in the same order are always related by a circular transformation.} We must pay attention to the order of the angles: as we have already noted, when we go around the boundary of triangles of the same kind in the octahedral tessellation, the angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) always follow one another in the same order.

The general theorem we have just stated is easy to prove. Suppose we have two triangles with angles \(\alpha\), \(\beta\), \(\gamma\) in the same order. Let us begin by transforming the first by a substitution (1) so that the vertex of the \NFolio{I}{85}angle \(\alpha\) falls at the origin of the complex plane and the second intersection of the arms of \(\alpha\) at its point of infinity\Fn{In this argument we have tacitly assumed that \(\alpha > 0\); the special case of a circular-arc triangle whose angles all vanish is discussed at length below.}. It is easy to see that this does not yet completely determine the substitution (1), but let us suppose it specified in some way. The new triangle now has two straight sides. If we apply the same kind of transformation to the second triangle, we have two new triangles that are clearly similar and thus are related by a circular transformation through a substitution \(\mu' = a\mu\). A suitable composition of the three substitutions (1) we have used now gives us a substitution that carries one of the given triangles into the other.

It follows at the same time from this argument that there is only \emph{one} substitution (1) that carries one of two circular-arc triangles related by a circular transformation into the other. For the triangle with two straight sides plainly goes over into itself only under the identity substitution \(\mu' = \mu\).

\SecHead{\SecMark{1-1-3-s9}{§ 9. On symmetry with respect to a circle}}{§ 9.}{On symmetry with respect to a circle.}
The octahedral tessellation of the sphere was made by nine great circles, which we can picture as cut out of the sphere by nine diametral planes. These nine planes were planes of symmetry of the octahedral tessellation, for it went exactly into itself when reflected, in the elementary sense, in any one of the nine planes\Fn{Cf. the discussion of the extended groups in “Ikos.” I ch. 1 § 11.}. The only qualification, of course, is that each time a shaded triangle corresponded to an unshaded one, and vice versa. The idea of two points, or two regions, lying symmetrically with respect to a diametral plane of the sphere thus has an immediately clear, elementary meaning. Let us see what geometric relations will hold between the circle cut out by the plane of symmetry and any two points that are reflections of one another when we have projected the surface of the sphere stereographically onto the plane.

Let \(K\) be any symmetry circle and let \(P_1\), \(P_2\) be two points of the sphere lying symmetrically to one another with respect to \(K\). Then the straight line joining them is perpendicular to the diametral plane that cuts out \(K\). For this reason \NFolio{I}{86}the pencil of planes through the line \(\overline{P_1 P_2}\) must cut the surface of the sphere in a system of circles, all of which, without exception, are orthogonal to the circle \(K\). It is also easy to see that every circle through \(P_1\) that meets \(K\) at right angles passes through \(P_2\) as well.

To transfer the configuration we have just pictured on the surface of the sphere to the plane by stereographic projection, we must take as known the two fundamental properties of stereographic projection: it takes circles on the sphere to circles in the plane and leaves angles unchanged. We then get the following result. The projection of the circle \(K\) gives a circle in the plane, which we again call \(K\). Through any point \(P_1\), say inside the circle \(K\) --- for of course we could choose the point \(P_1\) on the sphere quite arbitrarily too --- passes a whole system of circles that meet \(K\) at right angles. All these circles pass through \emph{one} other particular point \(P_2\) outside \(K\), \emph{and this is the point \(P_2\) that we will now also call symmetric to \(P_1\) in the plane with respect to the circle \(K\).} It hardly needs saying that the relation between the two points \(P_1\), \(P_2\) is mutual; if we had started from \(P_2\), the construction just described would have led us to \(P_1\).

We saw earlier that the two chief properties of the substitutions (1) \Go{en-1-1-3-s8}{§ 8} that give circular transformations are that they always transform circles into circles and leave angles unchanged. It is immediately clear, then, that the construction that just took us from \(P_1\) to the point \(P_2\) symmetric to it with respect to \(K\) keeps its character entirely when we pass to a plane related by a circular transformation. If we find \(K\), \(P_1\), and \(P_2\) there as \(K'\), \(P_1'\), and \(P_2'\), respectively, then \(P_1'\) and \(P_2'\) will lie symmetrically to one another with respect to \(K'\). \emph{Symmetry of pairs of points with respect to a circle thus turns out to be invariant under circular transformations.} This theorem gives our argument just the generality it needs. Up to now it applied, after all, only to the circles \(K\) that arose from great circles of the sphere under stereographic projection; \emph{now it applies to every circle in the plane}, since it is indeed easy to see that a substitution (1) \Go{en-1-1-3-s8}{§ 8} can always take any circle into any other prescribed circle\Fn{This is easy to see, for example, with the help of the geometric constructions developed in the first chapter of the following part.}.

If we actually want to construct, for a first point \(P_1\), the point symmetric to it with respect to \NFolio{I}{87}a circle \(K\), we need only draw two circles through \(P_1\) orthogonal to \(K\); their other point of intersection is then \(P_2\). For example, first draw the straight line through \(P_1\) and the center \(C\) of \(K\), which as a circle of infinitely large radius belongs to the system of circles through \(P_1\) we are considering. Then take as the second circle the one whose center lies on this straight line \(\overline{CP_1}\). \Go{en-fig-1-027}{Fig. 27} shows these relations in more detail. From it we see by elementary geometry that the two triangles \(CAP_1\) and \(CP_2A\) are similar, which in turn gives the equation
\[\overline{CP_1} \cdot \overline{CP_2} = r^2,\]
where \(r\) is the radius of \(K\). So we have the theorem \emph{that the point \(P_2\) comes from \(P_1\) under the transformation by reciprocal radii in the circle \(K\).} Symmetry with respect to \(K\) is thus a transformation we already know well from elsewhere.

\Figure{1-027}{Fig.~27.}
If \(K\) is a circle of infinitely large radius, that is, a straight line, then \(P_2\) is the mirror image of \(P_1\) in this line in the elementary sense. Our transformation by reciprocal radii then becomes a turning over of the plane about this line, or, as we can also say, a \emph{reflection in} this line. Let us keep this brief expression \emph{reflection in \(K\)} for the transformation by reciprocal radii also in the general case of a circle \(K\) of finite radius. We will then call each of two geometric figures the mirror image of the other in \(K\) if the transformation in \(K\) we have so often spoken of interchanges them.

We now recognize a very important property of reflection by going back over the argument we have followed. When the surface of the sphere is reflected in a diametral plane (using the term “reflection” here in its elementary sense), circles on the surface of the sphere clearly go over into circles, while angles remain unchanged. By stereographic projection together with a substitution (1) \Go{en-1-1-3-s8}{§ 8} we can transform the circle cut out by that diametral plane into any circle \(K\) in the plane, and in the process that elementary reflection of the surface of the sphere \NFolio{I}{88}in the diametral plane becomes the operation we now also call reflection of the plane in the circle \(K\). We see, then, \emph{that under this last reflection too circles always go over into circles and all angles remain unchanged.} In this sense, reflection of a plane in one of its circles stands on just the same footing as the transformation of a plane defined by a substitution (1) \Go{en-1-1-3-s8}{§ 8} that we discussed in the preceding section. There is a difference, however, \emph{in that a reflection reverses the arms of the angles,} which does not happen when we apply a substitution (1) \Go{en-1-1-3-s8}{§ 8}. By following this up we come straight to the more general view of circular transformations that we already mentioned in a footnote to the preceding section. But here too let us prepare for the general theorems by looking in particular at \Go{en-fig-1-014}{Fig. 14}, \Go{en-f-I-75}{p. 75}.

\SecHead{\SecMark{1-1-3-s10}{§ 10. The law of symmetry. Direct and indirect circular transformations}}{§ 10.}{The law of symmetry. Direct and indirect circular transformations.}
Given the way we proceeded in the preceding section, it is clear from the outset that our plane \Go{en-fig-1-012}{Figures 12}, 14, and 21 are governed by the rule of symmetry with respect to the circles that occur in them, or, as we will call it for short, by the \emph{law of symmetry}. For in the corresponding configurations on the sphere, all the circles in these figures came from cutting the sphere by planes of symmetry. Let us, then, first of all take \Go{en-fig-1-014}{Fig. 14} and picture how, by reflection or, as we also say, by \emph{inversion according to the law of symmetry} in any one of the nine circles, the figure is brought into coincidence with itself, with the shading reversed.

What matters first is to follow out what we have just seen for any two neighboring circular-arc triangles in \Go{en-fig-1-014}{Fig. 14}. One of them will be the mirror image of the other in their common circular side. The law of symmetry thus clearly gives us a way \emph{to generate the whole of Figure \(14\) from one of its circular-arc triangles.} We will reflect the one triangle we are given in each of its three sides, then repeat the same operation of reflection on the newly formed triangles, over and over, in the sides that are still exposed. This is bound to lead us to the division of the plane that \Go{en-fig-1-014}{Fig. 14} shows.

Here we can generalize our point of view in an important way. \NFolio{I}{89}Suppose we are given any circular-arc triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\). \emph{Replicating this triangle by the law of symmetry in the way described will always lead to a division of the plane into 48 circular-arc triangles that is related to Fig. \(14\) by a circular transformation.} In fact, however we choose the given triangle, it is of course related by a circular transformation, in the sense of \Go{en-1-1-3-s8}{§ 8}, either to the shaded or to the unshaded triangles of \Go{en-fig-1-014}{Fig. 14}. Triangles related by a circular transformation, when replicated symmetrically in corresponding ways, give figures related by a circular transformation. We have thus arrived at the most general view we can take of our plane circular-arc figures: \emph{they are figures that arise by repeatedly applying the law of symmetry to a circular-arc triangle with particular angles but otherwise subject to no restriction.}

The discussion in \Go{en-1-1-3-s8}{§ 8} characterized how two triangles of the same kind in \Go{en-fig-1-014}{Fig. 14} are related; now we also see how two triangles of different kinds in that figure are related. One goes over into the other when we combine reflection in a circle of the figure with a certain operation (1) \Go{en-1-1-3-s8}{§ 8}. Applying these two operations in succession still carries circles into circles and leaves angles unchanged, except that their arms are reversed. Let us now also say in general that two figures put in correspondence in this way are related by a circular transformation, distinguishing then between \emph{circular transformation with reversal of the angles and circular transformation without reversal of the angles}. We call the latter simply a \emph{direct circular transformation}, and it was this kind in particular that we were concerned with in \Go{en-1-1-3-s8}{§ 8}. In contrast, we call the former an \emph{indirect circular transformation}, and we have the general theorem that it is the result of \emph{a direct circular transformation combined with reflection in any circle in the plane}. Reflection in a circle in the complex plane thus counts as a special case of an indirect circular transformation.

Let us note these immediate consequences as well: \emph{Two circular-arc triangles with the same angles in reverse order are related by an indirect circular transformation. Two circular-arc triangles that are both related to a third by indirect circular transformations are related to one another by a direct circular transformation}\Fn{Symmetric transformations of geometric figures with respect to planes or spherical surfaces, in exactly the sense just described extended to space, have long been used as a tool in mathematical physics. For example, symmetry with respect to planes plays a fundamental role in Lamé's \emph{Leçons sur la théorie analytique de la chaleur} (1861), and as early as 1845 Will. Thomson used symmetry with respect to spherical surfaces in electrostatics (cf. Liouville's Journ. vol. 10). The credit for putting the law of symmetry to very successful use in function theory goes to Mr. Schwarz, whose papers on the subject we will name in a moment.}.

\NFolio{I}{90}\SecHead{\SecMark{1-1-3-s11}{§ 11. The significance of the law of symmetry for the function μ(J)}}{§ 11.}{The significance of the law of symmetry for the function \(\mu(J)\).}
Any two adjacent circular-arc triangles of the \(\mu\)-plane form a double triangle or circular-arc quadrilateral that is in conformal correspondence with the whole \(J\)-plane, as we described in detail in \Go{en-1-1-3-s6}{§ 6}. We now fix two points in the triangles we have picked out, lying symmetrically with respect to their common side, and ask where their two images in the \(J\)-plane lie. From the discussion in \Go{en-1-1-3-s6}{§ 6} one will suspect at once \emph{that these two points of the \(J\)-plane are complex conjugates.} In fact, this can be proved analytically at once if the common side \(K\) of the two triangles we have chosen is part of the real \(\mu\)-axis. The two symmetric points of the triangles we are considering are then complex conjugates, and so are the values of \(J\) they give, since the octahedral equation has real coefficients throughout.

If \(K\) is not in this simple position, we can still always use
\[\mu' = \frac{a\mu + b}{c\mu + d}\]
to pass to a plane \(\mu'\) related by a circular transformation, in which the image of \(K\) has become a segment \(K'\) of the real axis. \(J\) can then be represented in terms of \(\mu'\) as well by an equation with real coefficients, since the infinitely many real values \(\mu'\) on \(K'\) are paired with real values of \(J\). Thus points of the new triangles symmetric with respect to the straight line \(K'\) correspond to complex-conjugate values of \(J\), and the same therefore holds for points of the two original triangles symmetric with respect to \(K\).

Now, after this brief addition, let us interpret in terms of function theory the way \Go{en-fig-1-014}{Fig. 14}, \Go{en-f-I-75}{p. 75}, arises from one of its triangles, as we described in the preceding section. A single initial triangle, a shaded one say, gives us the set of values of \Sp{one} branch of \(\mu(J)\) in the upper half-plane. With this as our starting point, we set out to study the function \(\mu(J)\) by analytic continuation. This is a task that \NFolio{I}{91}the law of symmetry settles completely. Suppose we cross the real \(J\)-axis between 0 and 1 and so turn our attention to the side \(K\) of the initial triangle that corresponds to the segment 0–1 of the real \(J\)-axis. \emph{Then the conformal image of the lower \(J\) half-plane will be the triangle produced from the initial triangle by inversion in \(K\).} Once we point out that points in the original and the inverted triangles symmetric with respect to \(K\) correspond to complex-conjugate values of \(J\), \emph{the law of symmetry has indeed completely determined the continuation of \(\mu(J)\) into the lower half-plane.}

We would now go on in the same way, crossing the real \(J\)-axis this time, say, between 0 and \(-\infty\) or between 1 and \(\infty\). Clearly, by repeating the same reasoning we would eventually reach all the circular-arc triangles in the figure, and with them all the branches of \(\mu(J)\). We can say \emph{that the formation of the whole tessellation from a single triangle not only corresponds to carrying out analytic continuations from one branch of \(\mu(J)\), but that the geometric procedure actually takes the place of the analytic process.} Every new shaded triangle gives a new branch for the upper \(J\) half-plane, and every new unshaded triangle gives one for the lower.

Let us show just how convenient this geometric substitute for the abstract process of analytic continuation is by looking at one further feature that it brings to light. The 48 triangles of \Go{en-fig-1-014}{Figure 14} fit neatly together and, taken as a whole, cover the \(\mu\)-plane, and cover it \emph{simply.} Any individual value \(\mu_0\) therefore belongs to a definite triangle, so that \emph{one} definite value of \(J\) corresponds to it. \emph{From the \Sp{simple} covering of the \(\mu\)-plane by circular-arc triangles it follows that the function \(J(\mu)\) inverse to \(\mu(J)\) is \Sp{single-valued} in its argument.} The simple covering itself, though, follows by the law of symmetry from the choice of the first circular-arc triangle; and in that choice, by the theorem given in \Go{en-1-1-3-s8}{§ 8}, nothing matters but the sizes of the angles of the circular-arc triangle.

\NFolio{I}{92}\SecHead{\SecMark{1-1-3-s12}{§ 12. A general discussion of the significance of the law of symmetry in function theory}}{§ 12.}{A general discussion of the significance of the law of symmetry in function theory\Fn{See here Schwarz's original paper, \emph{Über einige Abbildungsaufgaben}, Cr. J. vol. 70, p. 105 (1869).}.}
The conclusions of the preceding section will be of general significance for us only when we have freed its principles from the particular assumptions made there. Here is how we do that. Let a single-valued analytic function \(f(J)\) be defined on the upper \(J\) half-plane, mapping it conformally onto a region \(B\) of the \(f\)-plane in such a way that a segment of the real \(J\)-axis, say the one between \(J_0\) and \(J_1\), is carried to a \emph{circular arc \(K\) in the boundary of \(B\)}. Let us reflect \(B\) across this arc by the law of symmetry, giving us the neighboring region \(\overline{B}\). The claim in full generality is then \emph{that \(f(J)\) admits analytic continuation into the lower \(J\) half-plane when we cross the \(J\)-axis between \(J_0\) and \(J_1\), and that this continuation maps the lower half-plane onto \(\overline{B}\); in particular, points of \(B\) and \(\overline{B}\) symmetric with respect to \(K\) are the images of complex-conjugate values of \(J\).}

Indeed, just as we did above in the special case, let us apply a substitution
\[f' = \frac{af + b}{cf + d}\tag{1}\]
to pass to a figure related by a circular transformation so that \(K\) is carried to a segment \(K'\) of the real \(f'\)-axis. From \(B\) and \(\overline{B}\) we get \(B'\) and \(\overline{B'}\), symmetric with respect to \(K'\) in the elementary sense. It is enough to prove our theorem for \(f'\) using the new figure, for the familiar properties of circular transformations then carry it straight over to the original situation. We take an indirect route. The function \(f'\) is defined, along with \(f\), for the upper \(J\) half-plane. Now let us assign function values \(\overline{f'}\) independently at points of the lower half-plane, in such a way that at complex-conjugate points \(J\) the values \(f'\) and \(\overline{f'}\) are themselves complex conjugates, and then prove, the other way around, that \(\overline{f'}\) is precisely the analytic continuation of \(f'\)!

By the principles of function theory, the set of values \(\overline{f'}\) represents an analytic function of \(J\) on the lower \(J\) half-plane, just as \(f'\) does on the upper one. Now, since \(f'\) is real at every real point \(J\) between \(J_0\) and \(J_1\), first, the sets of values \(f'\) and \(\overline{f'}\) pass continuously into each other across this segment of the real \(J\)-axis. \NFolio{I}{93}Second, note that in this situation \(f'\) admits a Taylor expansion with \emph{real} coefficients in a neighborhood of a real point \(J\) between \(J_0\) and \(J_1\). The region of convergence of this series extends equally into both half-planes, and in it complex-conjugate values of \(J\) are therefore matched by complex-conjugate values of the function the series represents. So when we cross the real axis between \(J_0\) and \(J_1\), \(\overline{f'}\) does indeed turn out to be the analytic continuation of \(f'\), as we wanted to prove.

\SecHead{\SecMark{1-1-3-s13}{§ 13. Definition and fundamental properties of the triangle functions, or s-functions}}{§ 13.}{Definition and fundamental properties of the triangle functions, or \(s\)-functions.}
We have now reached the most important turning point in the chapter. We have made the most of the function \(\mu(J)\) and the tessellation of the \(\mu\)-plane, using them to become familiar with a number of important concepts and procedures. \emph{We are now to apply the same processes under more general assumptions. In place of the circular-arc triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) we will take, in general, the circular-arc triangle with angles \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\), and then try to draw from it all the conclusions we have just been able to draw from the particular octahedral triangle.}

Suppose the three angles in the sequence \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) follow one another as do the angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) in a shaded triangle of \Go{en-fig-1-014}{Figure 14}. \emph{Then in any case there is just one single-valued function of \(J\) in the upper \(J\) half-plane that maps it conformally onto the triangle so that at the vertices of the angles \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) the values are \(J = 1\), \(0\), \(\infty\), respectively.} From its definition we call this function a triangle function and, following Mr. Schwarz\Fn{Here \(s\) is meant as an abbreviation of “sphaera,”\Qm{1} suggesting that the simplest picture of how our function behaves comes from thinking of the circular-arc triangles in question as transferred to the sphere by stereographic projection.}\Qt{1}{“sphere”}, denote it by
\[s(\alpha, \beta, \gamma; J).\]
For its existence and uniqueness we could appeal to the familiar principle of Riemann's function theory that two simply connected regions can be put in conformal correspondence with one another. But in one of the next few sections we will give a direct proof of existence.

\NFolio{I}{94}First let us put together the fundamental properties of the \(s\)-function that now follow at once from the law of symmetry. We will have done essentially everything once we have carried out the geometric task of replicating the given triangle by the law of symmetry and taken in the figure that comes out at the end. Let us suppose this has already been done. To make the picture clearer, we will again shade the first triangle and all those produced from it by an even number of inversions, leaving the others unshaded. We then have the theorem: \emph{Every shaded triangle of the resulting figure gives the set of values, for the upper half-plane of \(J\), of a branch of our function that can be reached by analytic continuation from \(s\); every unshaded triangle does the same for the lower half-plane of \(J\). Our analytic function \(s(\alpha, \beta, \gamma; J)\) has as many branches as there are triangles of each kind making up the resulting figure.} But since all triangles of each kind are related to one another by direct circular transformations, \emph{every branch of \(s(\alpha, \beta, \gamma; J)\) is a linear function of every other.} If it happens that the triangles of the figure \emph{do not overlap} but fit neatly together like those of \Go{en-fig-1-014}{Figure 14}, \emph{the inverse function \(J(s)\) will be single-valued in its argument}\Fn{All these conclusions were first drawn by Mr. Schwarz, following Riemann, by means of the law of symmetry; cf. his paper already mentioned, \emph{Über diejenigen Fälle, in welchen die Gauss'sche hypergeometrische Reihe eine algebraische Function ihres \(4^{\text{ten}}\) Argumentes ist}, Crelle's Journ. vol. 75 (1872). Everything we do in the remaining sections of this chapter goes back to this paper.}.

\SecHead{\SecMark{1-1-3-s14}{§ 14. Series expansions for a branch of the s-function}}{§ 14.}{Series expansions for a branch of the \(s\)-function.}
To prepare for some calculations we will shortly carry out, let us look at the form of the series expansions of the \(s\)-function in powers of \(J\). Most of the time, though, we will need only the form of their initial terms. In doing this we cannot avoid making more extensive use of the principles of the theory of conformal maps.

Let \(J_0\) be an arbitrary point of the \(J\)-plane, apart for now from the three points \(J = 0\), 1, \(\infty\), and let \(s\) be any particular branch of our function whose value at \(J_0\) is \(s_0\). Then \(s\) maps the neighborhood of \(J_0\) conformally onto that of \(s_0\), so that \((s - s_0)\) admits an expansion \emph{in positive integral powers of \((J - J_0)\):} \NFolio{I}{95}\[s - s_0 = c_1(J - J_0) + c_2(J - J_0)^2 + \cdots, \tag{1}\]
\emph{in which the coefficient \(c_1\) of the first term is a finite nonzero number.}

The expansions have a different character in a neighborhood of one of the points \(J = 1\), 0, \(\infty\), which are indeed singular points of the map of the \(J\)-plane given by the branch \(s\). Here we must go back to the three angles \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) of our circular-arc triangles. Let us first note that, as introduced, the three numbers \(\alpha\), \(\beta\), \(\gamma\) are to be taken as real and positive, and in fact \(< 2\)\Fn{This last restriction is by no means necessary in itself, but we have no need to make a more general assumption in the text.}. \emph{We by no means rule out the lower limit \(0\) for these numbers, however.}

Let us first look at the upper \(J\) half-plane, and so at the shaded one of the two triangles belonging to the branch \(s\). Let \(J_0\) be one of the three singular points, \(\nu\) the corresponding number in the sequence \(\alpha\), \(\beta\), \(\gamma\), which for now we take to be \(> 0\), and \(s_0\) the corresponding vertex of the triangle in question. Draw a circle of very small radius about \(J_0\), cutting out a small semicircular region in the upper half-plane around \(J_0\). In the conformal image this semicircle is distorted into something close to a small circular sector with central angle \(\nu\pi\) and vertex \(s_0\)\Fn{Recall the mechanical transformation of the circular-arc triangle into the half-plane described in \Go{en-1-1-3-s6}{§ 6}.}. But the function \(s_0 + c(J - J_0)^{\nu}\) maps the semicircle onto the circular sector exactly if we choose the constant \(c\) properly. \emph{This gives us the following approximate representation of \(s\) in a neighborhood of \(J_0\):}
\[s - s_0 = c(J - J_0)^{\nu}. \tag{2}\]

But this reasoning holds only if \(\nu > 0\), and we must now look separately at the case \(\nu = 0\). The little semicircle about \(J_0\) is now mapped approximately onto a small isosceles circular-arc triangle whose base angles are right angles, while the angle at its cusp \(s_0\) vanishes. If we apply the substitution \(s' = \frac{1}{s - s_0}\) to pass to the \(s'\)-plane related by a circular transformation, this very small isosceles triangle takes the form of a strip stretching to infinity, bounded by two parallel straight lines and a third straight line perpendicular to them. But the function \NFolio{I}{96}\[a \log b(J - J_0) = a \log (J - J_0) + c\]
maps the semicircular region marked out around \(J_0\) onto exactly such a strip, if we choose its constants \(a\), \(b\) or, instead, \(a\), \(c\) properly. \emph{Thus for \(\nu = 0\) we find the following approximate representation of our branch \(s\) in the immediate neighborhood of \(J_0\):}
\[s - s_0 = \frac{1}{a \log b(J - J_0)}. \tag{3}\]

\SecHead{\SecMark{1-1-3-s15}{§ 15. Third-order differential equation for the s-function}}{§ 15.}{Third-order differential equation for the \(s\)-function.}
With the theorems we have established, it is easy to give a third-order differential equation that has the \(s\)-function as an integral. In “Ikos.” p. 74 it is proved that the third-order differential expression
\[[s]_J = \frac{\frac{d^3 s}{dJ^3}}{\frac{ds}{dJ}} - \frac{3}{2}\left(\frac{\frac{d^2 s}{dJ^2}}{\frac{ds}{dJ}}\right)^2\tag{1}\]
(the same as the one we arrived at in \Go{en-1-1-2-s16}{§ 16} of the preceding chapter) remains unchanged when \(s\) is replaced by an arbitrary fractional linear function of itself. Now, by our geometric construction, all branches to which a first branch of our function \(s(\alpha, \beta, \gamma; J)\) can be continued are such linear functions of the first branch. The expression \([s]_J\) therefore has the same value for all branches of \(s\) and is thus \emph{a single-valued function of \(J\)}, which we will now calculate.

To do this, let us locate the points of discontinuity of \([s]_J\) in the \(J\)-plane. From what we have just said, we may take \(s\) to be any branch of our function. If \(J_0\) is any point of the \(J\)-plane except for the three singular points, we use expansion (1) \Go{en-1-1-3-s14}{§ 14} to calculate our third-order differential expression. We see that none of the first three derivatives of \(s\) with respect to \(J\) is discontinuous at \(J_0\), and that the first derivative, moreover, takes the nonzero value \(c_1\). \emph{The single-valued function \([s]_J\) of \(J\) therefore has a finite value at \(J_0\).} Its only possible points of discontinuity are thus the singular points \(J = 1\), 0, \(\infty\).

If at \(J = 1\), 0, \(\infty\) we use the approximate representations from (2) \Go{en-1-1-3-s14}{§ 14},
\[s - s_1 = c_1(J - 1)^{\alpha}, \quad s - s_0 = c_2 J^{\beta}, \quad s - s_\infty = c_3 \left(\frac{1}{J}\right)^{\gamma},\]
taking \(\alpha\), \(\beta\), \(\gamma\) to be \(> 0\) for now, we find at once for our \NFolio{I}{97}single-valued function \([s]_J\) \emph{the following initial terms in neighborhoods of \(J = 1\), \(0\), \(\infty\), respectively:}
\[\frac{1 - \alpha^2}{2(J - 1)^2}, \quad \frac{1 - \beta^2}{2J^2}, \quad \frac{1 - \gamma^2}{2J^2}. \tag{2}\]

\emph{These expressions still hold when one or more of the numbers \(\alpha\), \(\beta\), \(\gamma\) are equal to zero.} For then we must start from representation (3) \Go{en-1-1-3-s14}{§ 14} for \(s\), but since \([s]_J\) remains unchanged when we replace \(s\) by a linear function of itself, we can also identify \(s\) directly with \(\log (J - J_0)\) for the purpose of calculating \([s]_J\). For finite \(J_0\) this gives approximately \([s]_J = \frac{1}{2(J - J_0)^2}\), which for \(J_0 = 1\) or 0 does indeed fall under (2) by taking the special values \(\alpha = 0\) or \(\beta = 0\), respectively. But for \(J_0 = \infty\), so that \((J - J_0) = \frac{1}{J}\), we get \([s]_J = \frac{1}{2J^2}\), which does indeed follow from the third approximation (2) when \(\gamma = 0\).

From the properties we have now found for our function \([s]_J\), we conclude that it is \emph{a rational function of degree \(4\) in \(J\), with the two points of discontinuity \(J = 0\) and \(J = 1\).} Taking (2) into account, we therefore write
\[[s]_J = \frac{1 - \alpha^2}{2(J - 1)^2} + \frac{A}{J - 1} + \frac{1 - \beta^2}{2J^2} + \frac{B}{J} + C,\]
with constants \(A\), \(B\), \(C\) still to be determined. To determine them, we expand this expression for \([s]_J\) at \(J = \infty\) in a series in descending powers of \(J\):
\[[s]_J = C + \frac{A + B}{J} + \frac{2 - \alpha^2 - \beta^2 + 2A}{2} \cdot \frac{1}{J^2} + \cdots.\]
Thus, to satisfy the third formula in (2), we have for \(A\), \(B\), \(C\) the equations
\[\begin{gathered} C = 0, \quad A + B = 0, \\ 2 - \alpha^2 - \beta^2 + 2A = 1 - \gamma^2, \end{gathered}\]
which suffice to determine them. \emph{We find in this way that the \(s\)-function \(s(\alpha, \beta, \gamma; J)\) is an integral of the differential equation}\Fn{The derivation given here is modeled exactly on that of equation (34) in “Ikos.” p. 78, which, incidentally, is a special case of equation (3) in the text.} \emph{of order three:}
\[[s]_J = \frac{1 - \alpha^2}{2(J - 1)^2} + \frac{1 - \beta^2}{2J^2} + \frac{\alpha^2 + \beta^2 - \gamma^2 - 1}{2J(J - 1)}. \tag{3}\]

If \(s\) is any particular integral of this differential equation, then every other integral \(s'\) can be written in the form \NFolio{I}{98}\[s' = \frac{as + b}{cs + d}; \tag{4}\]
for the ratios of the constants of integration \(a\), \(b \cdots\) give just the right degree of generality here. But for us (4) means a circular transformation, and we now note that all the properties of the \(s\)-function from which we started in defining it are invariant under circular transformations. It follows: \emph{Every integral of differential equation \((3)\) has the character of the \(s\)-function.} In particular, each branch of the \(s\)-function reached by analytic continuation from the one first chosen has the same character as that one.

Now that we have set up differential equation (3), the existence of the \(s\)-function, for which we appealed above to general principles of Riemann's theory, has also been proved on the basis of familiar theorems from the theory of differential equations\Fn{Let us also note that \(s\) can be written as the quotient of two linearly independent solutions of the second-order differential equation
\[\frac{d^2 y}{dJ^2} + \frac{1 - \beta + (\alpha + \beta - 2)J}{J(1 - J)} \cdot \frac{dy}{dJ} + \frac{\gamma^2 - (1 - \alpha - \beta)^2}{4J(1 - J)} \cdot y = 0.\]
For a proof of this assertion, consult the third chapter in part I of “Ikos.” and there, in particular, see also how what we have done above relates to Riemann's \(P\)-function. See also the paper by Schwarz cited on \Go{en-f-I-94}{p. 94}.}. Conversely, we could have taken the differential equation itself as our starting point and derived the definition and properties of the \(s\)-function from it. This is in fact the route Mr. Schwarz took in the paper cited in \Go{en-1-1-3-s13}{§ 13}.

\SecHead{\SecMark{1-1-3-s16}{§ 16. A list of triangle functions already encountered}}{§ 16.}{A list of triangle functions already encountered.}
We have already met examples of triangle functions in several places. First, to recall a result from the Vorlesungen über das Ikosaeder: \emph{all the irrationalities of the regular solids are triangle functions;} for they all map a half-plane conformally onto circular-arc triangles with definite angles. (If we keep to what was done in “Ikos.,” it is true that the positions of these triangles on the sphere are not entirely arbitrary, so that we are dealing with particular \(s\)-functions.) Thus we can denote the \emph{dihedral irrationality} by \NFolio{I}{99}\[s\left(\frac{1}{2}, \frac{1}{2}, \frac{1}{n}; J\right),\]
and we already had occasion in the preceding chapter to consider the two special cases
\[\lambda(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{2}; J\right), \quad \mu(\lambda) = s\left(\frac{1}{2}, \frac{1}{2}, \frac{1}{2}; \lambda\right).\]
From now on we call the \emph{tetrahedral irrationality}\Fn{Cf. \Go{en-1-1-3-s18}{§ 18} below.} \(\xi(J)\). The values for this particular \(s\)-function are \(\alpha = \frac{1}{2}\), \(\beta = \frac{1}{3}\), \(\gamma = \frac{1}{3}\), so we can write:
\[\xi(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{3}; J\right).\]
The \emph{octahedral irrationality} occurred repeatedly as \(\mu(J)\) in the preceding two chapters, so it will be enough to recall the equation
\[\mu(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{4}; J\right),\]
which we already mentioned at the end of the last chapter. Finally, let us henceforth denote the \emph{icosahedral irrationality} by \(\zeta(J)\); as a particular \(s\)-function it is then defined by
\[\zeta(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{5}; J\right).\]

But the most important result that emerges here is \emph{that \(\omega(J)\) too is a triangle function;} for, as we already said in anticipation at the end of the preceding chapter, the differential equation for \(\omega(J)\) (formula (4) \Go{en-f-I-63}{p. 63}) is a special case of the differential equation for the \(s\)-function, and indeed we get the former by putting into the latter the particular values
\[\alpha = \frac{1}{2}, \quad \beta = \frac{1}{3}, \quad \gamma = 0.\]
We thus have to define \(\omega(J)\) as a particular \(s\)-function by
\[\omega(J) = s\left(\frac{1}{2}, \frac{1}{3}, 0; J\right),\]
and we now get the fundamental theorem: \emph{A branch of the function \(\omega(J)\), for example the initial branch, maps one \(J\) half-plane onto a circular-arc triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(0\)}\Fn{Cf. \Go{en-1-1-3-s21}{§ 21} below.}. All the theorems about \(\omega(J)\) that we established in the preceding chapter are now covered by the properties we have found for the \(s\)-functions in general. Thus, \NFolio{I}{100}for example, every branch of \(\omega(J)\) was a linear function of an arbitrary branch, say the initial branch. We also found\Fn{See formulas (3) and (5) p. 61.} the following approximate representations for the initial branch in the upper \(J\) half-plane at \(J = 0\), 1, \(\infty\), respectively:
\[\omega - \varrho = c_0 J^{\frac{1}{3}}, \quad \omega - i = c_1(J - 1)^{\frac{1}{2}}, \quad \omega = \frac{i}{2\pi} \log (1728 \cdot J). \tag{1}\]
These clearly fall under the formulas in \Go{en-1-1-3-s14}{§ 14}. The arguments at the vertices of the initial triangle are thus the definite values \(\varrho\), \(i\), and \(\infty\).

Finally, there is another \(s\)-function to mention, one by no means new to our discussion: the function \(\omega(\lambda)\). Though the fact that \(\omega(\lambda)\) is an \(s\)-function will come out directly later, let us prove it here, in particular to determine the values of \(\alpha\), \(\beta\), \(\gamma\) that belong to this \(s\)-function. The function \(\omega(\lambda)\) is certainly analytic through its dependence on \(J\), and it is also plain at once \emph{that all branches of this function \(\omega(\lambda)\) can be expressed linearly in terms of a single one.} For if \(\lambda\) traces a closed path in its plane, then at the end \(J(\lambda)\) returns to its first value, and so \(\omega\) must either have returned to its initial value as well or have gone over into a linear function of that initial value. It follows that \([\omega]_\lambda\) is a single-valued function of \(\lambda\), which we will now calculate. We repeat the reasoning in \Go{en-1-1-3-s15}{§ 15} throughout, working with a branch \(\omega\) of \(\omega(\lambda)\) and basing our discussion on the tessellation of the \(\lambda\)-plane shown in \Go{en-fig-1-012}{Fig. 12}, \Go{en-f-I-70}{p. 70}.

First let \(\lambda_0\) be any point that does not happen to be a vertex of any triangle of \Go{en-fig-1-012}{Fig. 12}, and let \(J = J_0\) and \(\omega = \omega_0\) there. The neighborhood of \(\lambda_0\) is mapped conformally onto that of \(J_0\), and that in turn in the same way onto that of \(\omega_0\), \emph{so that \([\omega]_\lambda\) cannot be discontinuous at \(\lambda_0\).} Next, let \(\lambda_0\) be one of the two values for which \(J\) vanishes; for \(\omega(J)\) this is a singular value of \(J\). But then, with \(\omega_0\) understood as the corresponding value of \(\omega\), we have the two approximations side by side:
\[\lambda - \lambda_0 = c_0 J^{\frac{1}{3}}, \quad \omega - \omega_0 = c_1 J^{\frac{1}{3}},\]
so that \(\omega - \omega_0 = c(\lambda - \lambda_0)\) and \([\omega]_\lambda\) cannot be discontinuous at \(\lambda_0\). We get just the same result for each of the three values \(\lambda\) for which \(J = 1\). So there are \NFolio{I}{101}only the three points \(\lambda = 0\), 1, \(\infty\) left to examine, at which \(J = \infty\). Let \(\lambda_0\) be one of these and \(\omega_0\) the corresponding value of the branch \(\omega\). We then have at the same time:
\[\lambda - \lambda_0 = c : J^{\frac{1}{2}}, \quad \omega - \omega_0 = \frac{1}{a \log bJ}.\]
If we eliminate \(J\), we get, with two new constants \(A\), \(B\):
\[\omega - \omega_0 = \frac{1}{A \log B(\lambda - \lambda_0)}\FnM\]\FnT{This explains our earlier remark (p. 56) that when the periods \(\omega_1\), \(\omega_2\) are expressed as functions of \(\lambda\), logarithms occur in a neighborhood of \emph{each} of the singular points \(\lambda = 0\), 1, \(\infty\).}

With these facts in hand, the result is immediately clear by analogy with \Go{en-1-1-3-s15}{§ 15}. \emph{The differential equation turns out to be:}
\[[\omega]_\lambda = \frac{1}{2(\lambda - 1)^2} + \frac{1}{2\lambda^2} - \frac{1}{2\lambda(\lambda - 1)},\]
\emph{and so we have:}
\[\omega(\lambda) = s(0, 0, 0; \lambda).\]
From this we conclude at once: \emph{Any branch of the function \(\omega(\lambda)\) maps a \(\lambda\)-half-plane onto a circular-arc triangle with angles that are all zero.}

Looking back once more at the triangle functions named in this section, we cannot help noticing \emph{that all the values of \(\alpha\), \(\beta\), \(\gamma\) that occur here are rational fractions with numerator \(1\).} All these triangle functions are therefore included in the general form
\[s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right),\]
where the \(\nu_i\) are to be \emph{integers} or else \(\infty\). We collect the numerical values of \(\nu\) that occur for the functions in question in the table
\[\begin{array}{l|c|c|c} & \nu_1 & \nu_2 & \nu_3 \\ \hline\hline \mu(\lambda) & 2 & 2 & 2 \\ \lambda(J) & 2 & 3 & 2 \\ \xi(J) & 2 & 3 & 3 \\ \mu(J) & 2 & 3 & 4 \\ \zeta(J) & 2 & 3 & 5 \\ \omega(J) & 2 & 3 & \infty \\ \omega(\lambda) & \infty & \infty & \infty\end{array}\]

\NFolio{I}{102}\SecHead{\SecMark{1-1-3-s17}{§ 17. Classification of the triangle functions}}{§ 17.}{Classification of the triangle functions.}
In the final part of this chapter we now bring our study of the triangle functions to a provisional close by actually putting the law of symmetry to work. We start from a given initial triangle with angles \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) and replicate it to produce the figure that lets us see all the essential properties of \(s(\alpha, \beta, \gamma; J)\). We will not, of course, allow every possible system of values for \(\alpha\), \(\beta\), \(\gamma\) here. Instead, we pick out for closer study only those \(s\)-functions \emph{whose inverse functions \(J(s)\) are single-valued.} The first condition we must require, then, is that when we replicate the triangles they fit neatly around their vertices. They must therefore cover the neighborhoods of such vertices simply and without overlap, as we are used to seeing in the octahedral tessellation. Let us turn this requirement at once into a condition on the numbers \(\alpha\), \(\beta\), \(\gamma\), which for now we assume to be nonzero.

First consider a neighborhood of the vertex of, say, the angle \(\alpha\pi\). For simplicity we may assume that the sides of the angle are straight, for it is clear at once that the properties of the triangles we are concerned with are unchanged when we pass to figures related by a circular transformation. Now if we are to start with the initial triangle in this position and replicate it around the vertex of the angle \(\alpha\pi\), so as actually to return to the very same triangle after \emph{one} circuit, then clearly there is only one condition for this: \emph{the number \(\alpha\) must be a rational fraction with numerator \(1\):}
\[\alpha = \frac{1}{\nu_1}.\]
Indeed, for such a value of \(\alpha\) the vertex of the angle \(\alpha\pi\) lies at the center of a ring of \(2\nu_1\) circular-arc triangles, alternately symmetric and congruent, which cover a neighborhood of this center completely and simply. As we have already indicated, the resulting figure is exactly analogous when the circular-arc triangle is in a more general position, except that the elementary symmetry and congruence of the \(2\nu_1\) triangles are replaced, in general, by indirect and direct circular transformations\Fn{The figures used above and those we are about to give illustrate the relationships just described.}.

Extending the same reasoning at once to \(\beta\) \NFolio{I}{103}and \(\gamma\), we arrive at the theorem: \emph{An \(s\)-function whose inverse function \(J(s)\) is single-valued necessarily has the form given in the preceding section:}
\[s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right). \tag{1}\]
But that every \(s\)-function of this form also has a single-valued inverse function \(J(s)\) is something we will see in the next few sections. The same theorem still holds, as we will not show until later, when we allow infinite values of \(\nu\). This will put the phenomenon discussed at the end of the preceding section in its proper light.

We now restrict the rest of our discussion to the \(s\)-functions (1), that is, to the particular solutions of (5) \Go{en-f-I-63}{p. 63}, and divide them into \emph{three kinds} as follows. \emph{We count as of the first kind the \(s\)-functions \((1)\) for which}
\[\frac{1}{\nu_1} + \frac{1}{\nu_2} + \frac{1}{\nu_3} > 1;\]
\emph{for the second kind this sum is to equal \(1\), and for the third it is to be less than \(1\).} It is convenient always to picture the first triangle in a position in which it has two straight sides. Then we can characterize our classification very easily by looking at this triangle. In the first case the third side of the triangle turns its \emph{concave} side toward the interior of the triangle, while in the third case it turns its \emph{convex} side toward it. A triangle of the second kind in this position is \emph{rectilinear.}

\SecHead{\SecMark{1-1-3-s18}{§ 18. The s-functions of the first kind}}{§ 18.}{The \(s\)-functions of the first kind.}
It is easy to see, or one can read in “Ikos.” p. 117 ff., that the only solutions of
\[\frac{1}{\nu_1} + \frac{1}{\nu_2} + \frac{1}{\nu_3} > 1\]
in integers \(\nu\) are the ones listed in the following table:
\[\begin{array}{c|c|c} \nu_1 & \nu_2 & \nu_3 \\ \hline\hline 2 & 2 & n \\ 2 & 3 & 3 \\ 2 & 3 & 4 \\ 2 & 3 & 5 \end{array}\]
We therefore have the theorem: \emph{The \(s\)-functions of the first kind are identical with the irrationalities of the regular solids}\Fn{If we keep to the particular forms of the equations given in “Ikos.” as definitions of these irrationalities, then the theorem in the text takes the more precise form: \emph{The \(s\)-functions of the first kind are arbitrary linear functions of the irrationalities of the regular solids.}}. Of the four \NFolio{I}{104}possibilities listed, we already had two examples of the first at the beginning of the chapter\Fn{On the meaning of the limiting case \(n = \infty\), cf. “Ikos.” p. 128.} (\(n = 2\), 3), and there we also dealt with the third case \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{4}; J\right)\). It remains to illustrate the second and fourth cases with figures, always taking the initial triangle to have two straight sides.

Starting from the triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), we arrive at the covering shown in \Go{en-fig-1-028}{Fig. 28} of a complex plane whose variable we call \(\xi\). A suitable projection onto the surface of the sphere gives the \emph{tetrahedral tessellation} of the sphere shown in \Go{en-fig-1-029}{Fig. 29}. The \(\xi\)-plane, as we can see, is simply covered by a set of \(2 \cdot 12\) triangles. It follows that \emph{the function}
\[\xi(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{3}; J\right)\]
\emph{is an algebraic function of degree \(12\) whose inverse function \(J(\xi)\) is single-valued and hence rational.} With the triangle tessellation oriented in the \(\xi\)-plane as in \Go{en-fig-1-028}{Fig. 28}, we have
\[J : J - 1 : 1 = \xi^3(\xi^3 + 8)^3 : (\xi^6 - 20\xi^3 - 8)^2 : 64(\xi^3 - 1)^3. \tag{1}\]
This form of the \emph{tetrahedral equation} follows by the substitution
\[\frac{z_1}{z_2\sqrt{2 + \sqrt{3}}} = \frac{\xi - 1 + \sqrt{3}}{\xi - 1 - \sqrt{3}}, \quad Z = \frac{1}{J}\tag{2}\]
from formula (61\textsuperscript{b}) in “Ikos.” p. 60: \NFolio{I}{105}\[\begin{aligned} Z : Z - 1 : 1 = \left(z_1^4 - 2\sqrt{3}z_1^2z_2^2 - z_2^4\right)^3 &: -12\sqrt{3}\left(z_1z_2(z_1^4 + z_2^4)\right)^2 \\ &: \left(z_1^4 + 2\sqrt{3}z_1^2z_2^2 - z_2^4\right)^3.\end{aligned}\]

\Figure{1-028}{Fig.~28.}
\Figure{1-029}{Fig.~29.}
Finally, replicating the triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{5}\) gives the covering in \Go{en-fig-1-030}{Fig. 30} of the \(\zeta\)-plane by \(2 \cdot 60\) circular-arc triangles, which, projected onto the sphere, produce the \emph{icosahedral tessellation} in \Go{en-fig-1-031}{Fig. 31}. \emph{Thus \(\zeta(J)\) is an algebraic function of degree \(60\) in \(J\), with rational inverse function \(J(\zeta)\).} The relation between them is the \emph{icosahedral equation}\Fn{Cf. “Ikos.” I, ch. 2, §§ 13, 14.}, in the form:
\[\begin{aligned} J : J - 1 : 1 = {}& (-\zeta^{20} - 1 + 228(\zeta^{15} - \zeta^5) - 494\zeta^{10})^3 \\ &: -(\zeta^{30} + 1 + 522(\zeta^{25} - \zeta^5) - 10005(\zeta^{20} + \zeta^{10}))^2 \\ &: 1728\,\zeta^5(\zeta^{10} + 11\zeta^5 - 1)^5. \end{aligned}\]

\Figure{1-030}{Fig.~30.}
\NFolio{I}{106}Let us note in advance that replicating the triangles of the second and third kinds always produces infinitely many new triangles. We can then state the theorem: \emph{The \(s\)-functions of the first kind, or the irrationalities of the regular solids, are the only \(s\)-functions that are \Sp{algebraic} functions of \(J\) with \Sp{rational} inverse functions.}

\Figure{1-031}{Fig.~31.}
\SecHead{\SecMark{1-1-3-s19}{§ 19. The s-functions of the second kind}}{§ 19.}{The \(s\)-functions of the second kind.}
There are only three solutions of the equation
\[\frac{1}{\nu_1} + \frac{1}{\nu_2} + \frac{1}{\nu_3} = 1\]
in integers \(\nu_1\), \(\nu_2\), \(\nu_3\), which we again list in a table:
\[\begin{array}{c|c|c} \nu_1 & \nu_2 & \nu_3 \\ \hline\hline 2 & 3 & 6 \\ 2 & 4 & 4 \\ 3 & 3 & 3 \end{array}\]
As we have said, the corresponding initial triangles can be taken to have straight sides, and so we arrive at the three coverings of the plane shown in \Go{en-fig-1-032}{Fig. 32}.

These cases resemble the ones we have just discussed in that here too the triangles cover \emph{the \Sp{whole} \(s\)-plane simply and completely}. What is new is that an \emph{infinite} number of triangles is needed for this. The point at infinity of the \(s\)-plane plays a very special part. To make it easier to picture, we can pass to \NFolio{I}{107}a figure related by a circular transformation in which it moves to the point \(P\) in a finite position. In this case the given initial triangle is bounded by actual circles, \emph{all three of which pass through the point \(P\).} No matter how we produce new boundary circles by reflection as we go on covering the \(s\)-plane with circular-arc triangles, the new circles still all pass through the point \(P\). What happens as the figure grows is that it gradually approaches that point from all sides. But after any finite number of reflections there will always be a finite region around the point \(P\) still free of triangles. \emph{Only through an infinite succession of triangles can we reach \(P\) on all sides and cover its neighborhood completely and simply.} As they approach the point \(P\), the triangles must become infinitely small in size if the point is finite, \emph{for every neighborhood of \(P\), however small, contains infinitely many of them.}

\Figure{1-032}{Fig.~32.}
An \(s\)-function of the second kind is thus an \emph{infinitely many-valued} function of \(J\), and its inverse function \(J(s)\) \emph{is single-valued, to be sure, but transcendental.} The point \(P\) is \emph{an essential singular point} of \(J(s)\); for \(J(s)\) takes every complex value infinitely often in every neighborhood of \(P\), however small\Fn{The functions \(s(J)\) under discussion here and their inverse functions \(J(s)\) are well known when the triangles are taken to have straight sides. For then \(J(s)\) is a single-valued doubly periodic function of its argument, as one sees by building the corresponding period parallelograms directly from the triangles in \Go{en-fig-1-032}{Figures 32}. The shape of these parallelograms is characteristic in each case. The function \(s(J)\) thus appears in these cases as an elliptic integral of the first kind with upper limit \(J\), while its absolute invariant is a fixed number in each case. For this invariant we calculate 0, 1, and 0 in the three cases, respectively.}.

\NFolio{I}{108}\SecHead{\SecMark{1-1-3-s20}{§ 20. The s-functions of the third kind}}{§ 20.}{The \(s\)-functions of the third kind.}
All the infinitely many triples of integers \(\nu_1\), \(\nu_2\), \(\nu_3\) not yet named in the preceding two sections define \(s\)-functions of the third kind. The law of symmetry leads us to entirely new results for them, which must be all the more interesting since the two \(s\)-functions \(\omega(J)\), \(\omega(\lambda)\) that we will be especially concerned with later are both of the third kind.

If we arrange for a given triangle of the third kind to have two straight sides for the moment, still assuming that the \(\nu_i\) are finite, then the third side, as we have already noted, curves convexly toward the triangle. Because of this there is a definite real circle in the plane that cuts all three boundary lines of the triangle at right angles. This circle, which will at once take on the greatest importance, we will call the \emph{orthogonal circle}. The situation clearly remains unchanged when we pass from this initial triangle to any figure related to it by a circular transformation, and so we can say: \emph{Every circular-arc triangle of the third kind has a single real orthogonal circle}\Fn{For a triangle of the first kind the orthogonal circle is imaginary; for one of the second kind it shrinks, as an infinitely small real circle, to the point \(P\) at which the sides of such a triangle cross.}.

Now take the triangle to lie inside its orthogonal circle. Each of its boundary circles divides the interior of the orthogonal circle into two crescent-shaped regions, which are interchanged by reflection in that boundary circle. From this we get two results of the greatest importance: Inverting the first triangle by the law of symmetry gives us a second triangle, which shares its orthogonal circle and likewise lies inside it. We conclude at once: \emph{However far we carry on the process of replication, all the resulting triangles have the same orthogonal circle as the first, and all of them, like the first, lie inside that circle.}

For a later application we have particular reason to consider the \(s\)-function \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{7}; J\right)\), and the corresponding figure has been started in \Go{en-fig-1-033}{Fig. 33}. The outer circle is the orthogonal circle, and now we see a remarkable thing: whichever way we continue inverting triangles from the figure we already have, we will certainly keep getting new triangles, yet we will never cross the orthogonal circle. Instead, the closer we come to the orthogonal circle, the more \NFolio{I}{109}the new triangles shrink, so that there is room for all of them inside it. Here it is of the greatest importance \emph{that every triangle at a finite distance from the orthogonal circle also has a finite size.} Thus we see: \emph{At any finite distance from the orthogonal circle, however small, the pattern of the triangles that arise is exactly the same as what we see in the larger triangles in the middle of the orthogonal circle. Again and again the triangles fit neatly together, and as their numbers grow they cover the interior of the orthogonal circle more and more completely and simply. Only on coming infinitesimally close to each point of the orthogonal circle do the triangles, which crowd in there in infinite numbers from every direction inside the circle, become infinitely small in size.}

\Figure{1-033}{Fig.~33.}
We now take the very remarkable triangle figure we have found, in the \NFolio{I}{110}sense of \Go{en-1-1-3-s1}{§ 1}, (\Go{en-f-I-65}{p. 65}), as a substitute for the Riemann surface of \(s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right)\), and will read off from it the fundamental properties of this function and its inverse. We see at once that \(s(J)\) is an infinitely many-valued function of \(J\). Its inverse, the function \(J(s)\), by the \emph{simple} covering of the interior of the orthogonal circle, is \emph{a single-valued function of its argument in that very interior}. In every region inside the circle we have so often referred to that nowhere comes infinitesimally close to its circumference, it has the character of a \emph{rational} function, since it becomes infinite only at the finitely many triangle vertices of the third kind that lie in that region, and at each of these it does so algebraically to order \(\nu_3\). But since any two adjacent triangles of the tessellation give a conformal image of the \(J\)-plane, \(J(s)\) takes every value infinitely often in every neighborhood of a point on the orthogonal circle itself, however small: \emph{The orthogonal circle forms an everywhere dense collection of essential singular points of \(J(s)\).}

If we define \(J(s)\) by a power series for a region inside the orthogonal circle, then, as we know, its circle of convergence about the chosen center extends just as far as the nearest point of discontinuity. If we now carry out analytic continuations, we can wind our way, with the circles of convergence of the successive series expansions, between the points of discontinuity of \(J(s)\) lying in their regular pattern inside the orthogonal circle. But these points lie closer and closer together the nearer we come to the orthogonal circle, and in its immediate vicinity they follow one another infinitely closely. We conclude that the radii of convergence of our expansions grow smaller and smaller as we approach the orthogonal circle, and finally become vanishingly small in its immediate vicinity. \emph{Thus while analytic continuation of \(J(s)\) can take us arbitrarily close to the orthogonal circle, it appears impossible to cross it;} in this sense it is called \emph{the natural boundary of the function \(J(s)\).}\Fn{The results we have just established are probably the most interesting that Mr. Schwarz obtained by means of the law of symmetry. The existence of natural boundaries of analytic functions, previously noticed only in isolated cases (cf. the relevant references in Schwarz's paper cited on \Go{en-f-I-94}{p. 94}), has now become a fact that can be grasped intuitively in all its details.}

\SecHead{\SecMark{1-1-3-s21}{§ 21. The triangle figures for ω(λ) and ω(J)}}{§ 21.}{The triangle figures for \(\omega(\lambda)\) and \(\omega(J)\).}
The two \(s\)-functions we already know, \(\omega(\lambda)\) and \(\omega(J)\), are not yet \NFolio{I}{111}formally covered by the discussion in the preceding section, since to keep the wording simple we assumed for the time being that the integers \(\nu_i\) were finite. But for infinite \(\nu\), and in particular for the two \(s\)-functions of the third kind that will interest us most later, all the essential features of the picture we have just gained still hold. We will show this first for \(\omega(\lambda) = s(0, 0, 0; \lambda)\).

If, for simplicity, we take the initial triangle with its three angles 0 to be equilateral, it is clear at once that its circumscribed circle is the orthogonal circle. So here the cusps of the triangle reach out to the orthogonal circle, and if we now let the replication proceed, every new triangle will plainly send its three cusps out to the orthogonal circle. The growth of the collection of triangles is, in fact, much easier to follow here than in the cases of finite \(\nu\), as \Go{en-fig-1-034}{Fig. 34} alongside will show. If we stop the process after producing a finite number of triangles, we have covered the interior of a circular-arc polygon completely and simply with triangles. In the chain of boundary circles of the polygon, any two neighbors touch at a point of the orthogonal circle, and they all meet the common orthogonal circle at right angles. Each further reflection adds a new triangle to the figure already formed, between the reflecting circle and the orthogonal circle. Gradually the orthogonal circle appears more and more thickly strewn with cusps of triangles, and in the finished figure a fan of infinitely many triangles fitted side by side radiates from each such point of the orthogonal circle into the interior of the figure.

\Figure{1-034}{Fig.~34.}
We will not linger over the proof of the elementary theorem that every circular-arc triangle whose angles all vanish is \NFolio{I}{112}related by a circular transformation to the equilateral triangle we have just chosen as the initial triangle. By this theorem, in particular, the figure for \(\omega(\lambda)\) is related by a circular transformation to the one given in \Go{en-fig-1-034}{Fig. 34}. For the inverse function \(\lambda(\omega)\), then, the first thing we have is this: \(\lambda(\omega)\) \emph{is a single-valued function of \(\omega\), but it has a circular natural boundary}\Fn{This is, in fact, the real \(\omega\)-axis, as we will see in a moment.} \emph{across which we cannot continue the function.} In every region inside the natural boundary that nowhere comes infinitesimally close to it, \(\lambda(\omega)\) \emph{has the character of an entire function}; for all its points of discontinuity, crowded infinitely close together, lie on the orthogonal circle.

Finally, there is a very convenient way to go from \Go{en-fig-1-034}{Fig. 34} to the circular-arc triangle\Fn{Cf. Klein, Amtlicher Bericht der Naturforscherversammlung zu München, 1877 (\Go{en-f-I-104}{p. 104}), where this transition was described for the first time.} with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0. We draw the three altitudes in the first equilateral triangle of \Go{en-fig-1-034}{Fig. 34}, and so divide it into six circular-arc triangles with just the intended angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0. These \NFolio{I}{113}can in fact be thought of as having arisen by the law of symmetry from a single one of them, since any two neighbors are plainly symmetric with respect to their common side. Applying the replication process to the new triangles will plainly subdivide each triangle of \Go{en-fig-1-034}{Fig. 34} in the same way into six triangles. This brings us to \Go{en-fig-1-035}{Fig. 35}, whose further features will probably be clear at once after the preceding discussion.

\Figure{1-035}{Fig.~35.}
The figure for \(\omega(J)\) is now certainly related to the one drawn by a circular transformation. To get that figure itself we need only go back to the theorem established in \Go{en-1-1-3-s16}{§ 16} that the initial branch \(\omega(J)\) maps the upper \(J\) half-plane onto a circular-arc triangle whose vertices corresponding to \(J = 0\), 1, \(\infty\) fall at \(\omega = \varrho\), \(i\), \(\infty\), respectively. So if we pass from \Go{en-fig-1-035}{Fig. 35} to a figure related to it by a circular transformation, in which the initial triangle is in the position just specified, we get \Go{en-fig-1-036}{Fig. 36}, \emph{where now}\Fn{In agreement with the remark just made for \(\lambda(\omega)\).} \emph{the orthogonal circle has become the real \(\omega\)-axis, while the upper \(\omega\) half-plane is covered without gaps and simply by circular-arc triangles.} Here, then, before our eyes is the substitute for the Riemann surface of \(\omega(J)\) that we had in view at the beginning of this chapter, and we see how the theorems given for this function at the end of the preceding chapter \NFolio{I}{114}can be made visible. In particular, though, we now have these results beyond those of the preceding chapter: \emph{The inverse function \(J(\omega)\) is a single-valued transcendental function of \(\omega\) that exists throughout the upper \(\omega\) half-plane but nowhere else. The real axis is the natural boundary of \(J(\omega)\).} Any two adjacent triangles of \Go{en-fig-1-036}{Fig. 36}, as we know, give a complete image of the \(J\)-plane. If we now recall from the preceding chapter the theorem that it must in particular be \emph{the integral substitutions of determinant \(1\)}
\[\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}, \quad \alpha\delta - \beta\gamma = 1\tag{1}\]
that give the circular transformations between triangles of the same kind in \Go{en-fig-1-036}{Fig. 36}, and that it is precisely this whole set of substitutions that must occur in the figure, we arrive at the fundamental results: \emph{\(J(\omega)\) does not change its value when we apply substitutions \((1)\), and two values of \(\omega\) that give the same value of \(J\) are connected by a substitution \((1)\).} We will return to these theorems several times.

\Figure{1-036}{Fig.~36.}
The questions left over from the second chapter about the nature of the function \(\omega(J)\) and its inverse function \(J(\omega)\) have now been resolved. By recognizing that all the quantities we have considered at any stage so far are triangle functions of a special kind, and giving them a thorough description in this chapter, we have brought our investigation to its first stopping point. What we must do now is build on what we have gained and formulate the problems whose solution will occupy us throughout the rest of our discussion\Fn{Let us add here a few remarks on viewing the \(s\)-functions on the surface of the sphere (cf. footnote \Go{en-f-I-93}{p. 93}), since this gives a particularly simple way to characterize our classification of these functions. After stereographic projection of the tessellation for a single \(s\)-function onto the surface of the sphere, the surface appears covered, in whole or in part, by a tessellation into circular-arc triangles. Let us think of their sides as cut out by planes. The three planes belonging to each individual triangle form a trihedral angle, and the angles corresponding to two adjacent triangles share a face and their vertex. The very same point then evidently serves as the vertex of all the other trihedral angles corresponding to triangles of the tessellation, and we have the simple theorem: \emph{For the \(s\)-functions of the first kind this common vertex lies inside the sphere, for the second kind on it, and finally for the third kind outside it.} In the last case the circle of contact of the tangent cone from the point in question is the natural boundary. We will return to this situation later for \(\omega(J)\).}.

\clearpage
\UnitStart{1-1-4}{3}{I, 4. Developing the definitions and fundamental problems of a theory of elliptic modular functions}{4}
\NFolio{I}{115}\ChapNo{Chapter 4.}\ChapTitle{Developing the definitions and fundamental problems of a theory of elliptic modular functions.}
Of the special triangle functions considered in the preceding chapter, those of the first kind were treated in detail in “Ikos.” as the irrationalities of the regular solids, while those of the second kind, being special elliptic integrals of the first kind, fit into the general theory of those integrals. The triangle functions of the third kind, by contrast, still offer a wide field for detailed investigation, in which we can again make good use of the ideas that guided us in treating the first kind. Among the triangle functions of the third kind, however, \(\omega(J)\) offers the most varied and readily accessible points of contact with other well-developed parts of mathematics. In these circumstances, the task we set ourselves is \emph{to try to treat the function}
\[\omega(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{\infty}; J\right)\]
\emph{in a way that takes as its model, in every fundamental respect, the theory given in “Ikos.” for the irrationalities of the regular solids.} As the prototype of these irrationalities we take that of the \emph{icosahedron}:
\[\zeta(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{5}; J\right).\]
The purpose of this chapter is to draw out, from the points of comparison between the two functions \(\omega(J)\) and \(\zeta(J)\), the fundamental questions our undertaking will have to address\Fn{Indeed, it was this comparison of \(\omega\) and \(\zeta\) that guided Klein in his first investigations of modular functions.}.

But we must first do a series of analytic calculations to gather enough material on the side of the function \(\omega(J)\) for the comparison we have in mind to proceed without \NFolio{I}{116}interruption. These calculations will also give us important information about the relations among the quantities \(g_2\), \(g_3\), \(\omega_1\), \(\omega_2\), and others.

\SecHead{\SecMark{1-1-4-s1}{§ 1. Legendre's relation}}{§ 1.}{Legendre's relation.}
First we must derive what is known as Legendre's relation, which we need to have on hand for a great many analytic arguments. Let \(\Omega_1\), \(\Omega_2\) denote any primitive pair of periods in normalized form, and let \(-\mathsf{H}_1\), \(-\mathsf{H}_2\) again be, just as on \Go{en-f-I-33}{p. 33}, the periods of the integral of the second kind calculated for the same period paths. Then we know from (4) \Go{en-f-I-34}{p. 34} that these quantities satisfy the relations
\[\begin{aligned} 36J(J - 1)\frac{d\Omega_i}{dJ} &= 3(J + 2)\Omega_i - 2(J - 1)\mathsf{H}_i, \\ 24J(J - 1)\frac{d\mathsf{H}_k}{dJ} &= 3J\Omega_k - 2(J + 2)\mathsf{H}_k, \end{aligned} \tag{1}\]
in which \(i\), \(k\) are the numbers 1 and 2 in either order. Multiply the equations (1) by \(2\mathsf{H}_k\) and \(3\Omega_i\), respectively, and add them. We get
\[72J(J - 1)\left(\Omega_i \frac{d\mathsf{H}_k}{dJ} + \mathsf{H}_k \frac{d\Omega_i}{dJ}\right) = 9J\Omega_1\Omega_2 - 4(J - 1)\mathsf{H}_1\mathsf{H}_2.\]
From the form of the right-hand side we see that interchanging \(i\) and \(k\) leaves the left-hand side unchanged as well, so that
\[\frac{d\,\Omega_1\mathsf{H}_2}{dJ} = \frac{d\,\Omega_2\mathsf{H}_1}{dJ}\]
and hence, by integration,
\[\Omega_1\mathsf{H}_2 - \Omega_2\mathsf{H}_1 = \omega_1\eta_2 - \omega_2\eta_1 = c,\tag{2}\]
where \(c\) is a quantity independent of \(J\), and therefore numerical, and by \(\eta_i\) we mean the unnormalized periods corresponding to the \(\mathsf{H}_i\).

To find \(c\), we return once more to the first of equations (1) and write it out for both \(i = 1\) and \(i = 2\). We combine these two equations to eliminate the first terms on their right-hand sides and, using (2), get
\[\Omega_2 \frac{d\Omega_1}{dJ} - \Omega_1 \frac{d\Omega_2}{dJ} = \frac{c}{18J}.\]
Here the left-hand side can be replaced by \(\Omega_2^2 \frac{d\omega}{dJ}\), which gives the equation \NFolio{I}{117}\[18\Omega_2^2 d\omega = c \cdot \frac{dJ}{J} = c\,d \log J,\tag{3}\]
to which we will return in the next section as well.

To determine \(c\), we may use any primitive pair of periods and any value of \(J\). Take the initial pair and set \(J = \infty\). Then by (2) \Go{en-f-I-51}{p. 51} and (5) \Go{en-f-I-61}{p. 61} we have
\[\Omega_2 = \frac{\pi\sqrt{2}}{3}, \quad 2\pi i\omega = -3 \log 12 - \log J,\]
and calculating \(18\Omega_2^2 d\omega\) directly gives
\[18\Omega_2^2 d\omega = 2\pi i d \log J.\]
Comparing this with (3) gives \(c = 2i\pi\), and thus
\[\omega_1\eta_2 - \omega_2\eta_1 = 2i\pi, \tag{4}\]
\emph{which is Legendre's relation}\Fn{This relation is usually proved by evaluating a certain definite integral; cf. the standard textbooks on the theory of elliptic functions. The derivation given here probably first appeared in Kummer's paper on the hypergeometric series in vol. 15 of Crelle's Journal.}.

\SecHead{\SecMark{1-1-4-s2}{§ 2. The rational invariants g₂, g₃, Δ as functions of the periods ω₁, ω₂}}{§ 2.}{The rational invariants \(g_2\), \(g_3\), \(\Delta\) as functions of the periods \(\omega_1\), \(\omega_2\).}
To see how the rational invariants depend on \(\omega_1\), \(\omega_2\), we go back to the fundamental properties of \(J(\omega)\) that we found in the last section of the preceding chapter. Keeping the notation used there, we differentiate the equation \(J\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) = J(\omega)\) with respect to \(\omega\) and write \(J'\) for the derivative of \(J\) with respect to its argument. This gives
\[J'\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) \frac{d}{d\omega}\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) = \frac{1}{(\gamma\omega + \delta)^2} J'\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) = J'(\omega).\]
Dividing by \(\omega_2^2\) gives the important equation
\[\frac{1}{(\gamma\omega_1 + \delta\omega_2)^2} J'\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) = \frac{1}{\omega_2^2} J'(\omega). \tag{1}\]

\emph{From now on, we will call single-valued homogeneous functions of the two variables \(\omega_1\), \(\omega_2\) forms}, simply adopting the terminology of algebra. Thus \(\frac{dJ}{\omega_2^2 d\omega}\) is a form of dimension \((-2)\). \emph{By \((1)\) it remains unchanged under all integral substitutions} \NFolio{I}{118}\[\omega_1' = \alpha\omega_1 + \beta\omega_2, \quad \omega_2' = \gamma\omega_1 + \delta\omega_2\tag{2}\]
\emph{of determinant \(\alpha\delta - \beta\gamma = 1\)}\Fn{The distinctive process of differentiation that led us here from \(J(\omega)\) to a form, and that we will later use quite generally in similar transitions, was given by Mr. Hurwitz; cf. his paper, which we will have occasion to cite often: “\emph{Grundlagen einer independenten Theorie der elliptischen Modulfunctionen und Theorie der Multiplicatorgleichungen erster Stufe},” Math. Annalen vol. XVIII p. 559 (1881).}.

Now in (3) of \Go{en-1-1-4-s1}{§ 1} replace the normalized period \(\Omega_2\) by its value \(\omega_2\sqrt{\frac{g_3}{g_2}}\), \(J\) by the quotient \(\frac{g_2^3}{\Delta}\), and finally \(c\) by the value we have now found for it. That equation then reads
\[\frac{dJ}{\omega_2^2 d\omega} = \frac{9g_2^2 g_3}{\pi i\Delta}. \tag{3}\]
If we also recall the relation known from (4) \Go{en-f-I-15}{p. 15},
\[J : J - 1 : 1 = g_2^3 : 27g_3^2 : \Delta, \tag{4}\]
then by suitably combining (3) and (4) we find the following expressions for the rational invariants \(g_2\), \(g_3\), \(\Delta\):
\[\begin{aligned} g_2 &= \left(\frac{dJ}{\omega_2^2 d\omega}\right)^2 \frac{\pi^2}{3J(1 - J)}, \\ g_3 &= \left(\frac{dJ}{\omega_2^2 d\omega}\right)^3 \frac{\pi^3 i}{27J^2(1 - J)}, \\ \Delta &= \left(\frac{dJ}{\omega_2^2 d\omega}\right)^6 \frac{\pi^6}{27J^4(1 - J)^3}. \end{aligned} \tag{5}\]

\emph{The quantities \(g_2\), \(g_3\), \(\Delta\) are therefore single-valued homogeneous functions, or forms for short, in \(\omega_1\), \(\omega_2\) of dimensions \((-4)\), \((-6)\), and \((-12)\), respectively. They remain unchanged when we subject \(\omega_1\), \(\omega_2\) to an integral linear substitution \((2)\) of determinant \(1\):}
\[\begin{aligned} g_2(\alpha\omega_1 + \beta\omega_2, \gamma\omega_1 + \delta\omega_2) &= g_2(\omega_1, \omega_2), \\ g_3(\alpha\omega_1 + \beta\omega_2, \gamma\omega_1 + \delta\omega_2) &= g_3(\omega_1, \omega_2), \\ \Delta(\alpha\omega_1 + \beta\omega_2, \gamma\omega_1 + \delta\omega_2) &= \Delta(\omega_1, \omega_2). \end{aligned} \tag{6}\]

\SecHead{\SecMark{1-1-4-s3}{§ 3. Functional determinants of the forms g₂, g₃, Δ}}{§ 3.}{Functional determinants of the forms \(g_2\), \(g_3\), \(\Delta\).}
Given the way \(g_2\), \(g_3\), \(\Delta\) behave under the \(\omega\)-substitutions (2), we can call these quantities \emph{invariants} even when we take them as transcendental functions of \(\omega_1\), \(\omega_2\). Let us put this fact \NFolio{I}{119}directly to use by applying to our forms \(g_2\), \(g_3\), \(\Delta\) the processes that invariant theory supplies for forming covariants of given forms. We will either reach new forms that are likewise invariant under the \(\omega\)-substitutions, or, if we are led back to \(g_2\), \(g_3\), \(\Delta\), at least find new relations among these quantities. With this in mind, let us first examine the \emph{functional determinants} of any two of our three forms.

For the next calculations, let us first note the three equations that follow from Euler's theorem on homogeneous functions:
\[\begin{aligned} \omega_1 \frac{\partial g_2}{\partial\omega_1} + \omega_2 \frac{\partial g_2}{\partial\omega_2} &= -4g_2, \\ \omega_1 \frac{\partial g_3}{\partial\omega_1} + \omega_2 \frac{\partial g_3}{\partial\omega_2} &= -6g_3, \\ \omega_1 \frac{\partial \log \Delta}{\partial\omega_1} + \omega_2 \frac{\partial \log \Delta}{\partial\omega_2} &= -12. \end{aligned} \tag{1}\]
The different way of writing the last equation (using \(\log \Delta\) in place of \(\Delta\)) will prove convenient later. By logarithmically differentiating \(J = \frac{g_2^3}{\Delta}\) with respect to \(\omega_1\) and \(\omega_2\) in turn, we get
\[\begin{aligned} \frac{1}{J} \frac{dJ}{\omega_2^2 d\omega} \cdot \omega_2 &= \frac{3}{g_2} \frac{\partial g_2}{\partial\omega_1} - \frac{\partial \log \Delta}{\partial\omega_1}, \\ -\frac{1}{J} \frac{dJ}{\omega_2^2 d\omega} \cdot \omega_1 &= \frac{3}{g_2} \frac{\partial g_2}{\partial\omega_2} - \frac{\partial \log \Delta}{\partial\omega_2}. \end{aligned}\]
We combine these equations to eliminate the first terms on the right. Write the functional determinant of \(g_2\) and \(\log \Delta\),
\[\begin{vmatrix} \frac{\partial g_2}{\partial\omega_1}, & \frac{\partial \log \Delta}{\partial\omega_1} \\ \frac{\partial g_2}{\partial\omega_2}, & \frac{\partial \log \Delta}{\partial\omega_2} \end{vmatrix},\]
as \(T(g_2, \log \Delta)\). Then by (1) we have
\[-\frac{4g_2}{J} \cdot \frac{dJ}{\omega_2^2 d\omega} = T(g_2, \log \Delta).\]
Now replace the left-hand side using (3) of \Go{en-1-1-4-s2}{§ 2} to get the following \emph{expression for \(g_3\) in terms of \(g_2\) and \(\log \Delta\):} \NFolio{I}{120}\[g_3(\omega_1, \omega_2) = -\frac{\pi i}{36} \cdot \begin{vmatrix} \frac{\partial g_2}{\partial\omega_1}, & \frac{\partial \log \Delta}{\partial\omega_1} \\ \frac{\partial g_2}{\partial\omega_2}, & \frac{\partial \log \Delta}{\partial\omega_2} \end{vmatrix}. \tag{2}\]
So it has indeed proved useful to introduce \(\log \Delta\) in place of \(\Delta\).

We could have said from the outset that the dimension of \(T(g_2, \log \Delta)\) is \((-6)\), just as we see at once that \(T(g_3, \log \Delta)\) and \(T(g_2, g_3)\) are invariants of dimensions \((-8)\) and \((-12)\), respectively. Formula (2) suggests that these invariants, too, are not new, but may come down to \(g_2^2\) and \(\Delta\), which do indeed have just the right dimensions. That is in fact the case, as the following calculation shows.

Logarithmically differentiating \(J - 1 = \frac{27g_3^2}{\Delta}\) gives
\[\begin{aligned} \frac{1}{J - 1} \frac{dJ}{\omega_2^2 d\omega} \cdot \omega_2 &= \frac{2}{g_3} \frac{\partial g_3}{\partial\omega_1} - \frac{\partial \log \Delta}{\partial\omega_1}, \\ -\frac{1}{J - 1} \frac{dJ}{\omega_2^2 d\omega} \cdot \omega_1 &= \frac{2}{g_3} \frac{\partial g_3}{\partial\omega_2} - \frac{\partial \log \Delta}{\partial\omega_2}. \end{aligned}\]
First we combine these equations to eliminate the first term on the right of each. We get
\[-\frac{6g_3}{J - 1} \frac{dJ}{\omega_2^2 d\omega} = -\frac{2}{\pi i} g_2^2 = T(g_3, \log \Delta),\]
or
\[g_2^2 = -\frac{\pi i}{2} \begin{vmatrix} \frac{\partial g_3}{\partial\omega_1}, & \frac{\partial \log \Delta}{\partial\omega_1} \\ \frac{\partial g_3}{\partial\omega_2}, & \frac{\partial \log \Delta}{\partial\omega_2} \end{vmatrix}. \tag{3}\]
In much the same way, the two equations we have just found by logarithmically differentiating \(J - 1 = \frac{27g_3^2}{\Delta}\) also give
\[\frac{4g_2}{J - 1} \frac{dJ}{\omega_2^2 d\omega} = \frac{2}{g_3} T(g_2, g_3) - T(g_2, \log \Delta),\]
and from this, after a short calculation,
\[\Delta = \frac{3\pi i}{2} \begin{vmatrix} \frac{\partial g_2}{\partial\omega_1}, & \frac{\partial g_3}{\partial\omega_1} \\ \frac{\partial g_2}{\partial\omega_2}, & \frac{\partial g_3}{\partial\omega_2} \end{vmatrix}, \tag{4}\]
\emph{so that all three functional determinants do indeed lead back to our forms themselves.}

\NFolio{I}{121}\SecHead{\SecMark{1-1-4-s4}{§ 4. The periods of the integral of the second kind as functions of ω₁, ω₂}}{§ 4.}{The periods of the integral of the second kind as functions of \(\omega_1\), \(\omega_2\).}
Before we go on with the discussion of the preceding section by bringing in other processes for forming covariants, we insert here a calculation of equal importance, which tells us how the periods \(\eta_1\), \(\eta_2\) depend on \(\omega_1\), \(\omega_2\). We divide the first of the differential equations (1) of \Go{en-1-1-4-s1}{§ 1} by \(\Omega_1\) and at the same time take \(\omega\) as the independent variable:
\[36J(J - 1)\frac{d \log \Omega_1}{d\omega} = \frac{dJ}{d\omega} \left\{3(J + 2) - 2(J - 1)\frac{\mathsf{H}_1}{\Omega_1}\right\}.\]

We want to find \(\eta_1\) from this. To that end we replace the normalized periods by the original ones in the familiar way, and at the same time replace \(J\) and \(\frac{dJ}{d\omega}\) by their expressions in \(g_2\) and \(g_3\):
\[12\pi i \frac{d \log \Omega_1}{\omega_2^2 d\omega} = \frac{g_2^2}{g_3} - 18\frac{g_3}{g_2} - 6\frac{\eta_1}{\omega_1}.\]

Now we can produce the change \(d\omega\) in \(\omega\) by varying \(\omega_2\) alone and holding \(\omega_1\) fixed. We then have
\[\frac{d \log \Omega_1}{d\omega} = -\frac{\omega_2^2}{\omega_1} \frac{\partial}{\partial\omega_2} \log \left(\omega_1 \sqrt{\frac{g_3}{g_2}}\right) = \frac{\omega_2^2}{2\omega_1} \left(\frac{1}{g_2} \frac{\partial g_2}{\partial\omega_2} - \frac{1}{g_3} \frac{\partial g_3}{\partial\omega_2}\right),\]
so that we get
\[6\pi i \left(\frac{1}{g_2} \frac{\partial g_2}{\partial\omega_2} - \frac{1}{g_3} \frac{\partial g_3}{\partial\omega_2}\right) = \omega_1 \frac{g_2^2}{g_3} - 18\omega_1 \frac{g_3}{g_2} - 6\eta_1.\tag{1}\]

To express the left-hand side of this equation in another way, we solve equations (1) of \Go{en-1-1-4-s3}{§ 3} in pairs for \(\omega_1\):
\[\begin{aligned} \omega_1 T(g_2, \log \Delta) = -\frac{36}{\pi i} \omega_1 g_3 &= 12\frac{\partial g_2}{\partial\omega_2} - 4g_2 \frac{\partial \log \Delta}{\partial\omega_2}, \\ \omega_1 T(g_3, \log \Delta) = -\frac{2}{\pi i} \omega_1 g_2^2 &= 12\frac{\partial g_3}{\partial\omega_2} - 6g_3 \frac{\partial \log \Delta}{\partial\omega_2}, \end{aligned}\]
or, written differently,
\[\begin{aligned} 6\pi i \frac{\partial g_2}{\partial\omega_2} &= -18g_3\omega_1 + 2\pi i g_2 \frac{\partial \log \Delta}{\partial\omega_2}, \\ 6\pi i \frac{\partial g_3}{\partial\omega_2} &= -g_2^2\omega_1 + 3\pi i g_3 \frac{\partial \log \Delta}{\partial\omega_2}. \end{aligned}\]

It follows at once that
\[6\pi i \left(\frac{1}{g_2} \frac{\partial g_2}{\partial\omega_2} - \frac{1}{g_3} \frac{\partial g_3}{\partial\omega_2}\right) = \omega_1 \frac{g_2^2}{g_3} - 18\omega_1 \frac{g_3}{g_2} - \pi i \frac{\partial \log \Delta}{\partial\omega_2},\]
so that comparison with (1) gives
\[6\eta_1 = \pi i \frac{\partial \log \Delta}{\partial\omega_2}.\]
\NFolio{I}{122}In exactly the same way we find the expression for \(\eta_2\) and \emph{so have the following expressions for \(\eta_1\), \(\eta_2\) in terms of \(\omega_1\), \(\omega_2\):}
\[6\eta_1 = \pi i \frac{\partial \log \Delta}{\partial\omega_2}, \quad 6\eta_2 = -\pi i \frac{\partial \log \Delta}{\partial\omega_1}\FnM \tag{2}\]\FnT{From here, (1) of § 3 at once gives us Legendre's relation again.}

With this result in hand, let us see how \(\eta_1\), \(\eta_2\) change when we subject \(\omega_1\), \(\omega_2\) to one of their integral substitutions
\[\omega_1' = \alpha\omega_1 + \beta\omega_2, \quad \omega_2' = \gamma\omega_1 + \delta\omega_2.\tag{3}\]
Suppose \(\eta_1\), \(\eta_2\) go over into \(\eta_1'\), \(\eta_2'\). Since \(\Delta\) is, after all, unchanged by (3), we have
\[6\eta_1' = \pi i \frac{\partial \log \Delta}{\partial\omega_2'}, \quad 6\eta_2' = -\pi i \frac{\partial \log \Delta}{\partial\omega_1'}.\]
If we now take \(\omega_1'\), \(\omega_2'\) as independent variables, then
\[\omega_1 = \delta\omega_1' - \beta\omega_2', \quad \omega_2 = -\gamma\omega_1' + \alpha\omega_2',\]
and we have
\[6\eta_1' = \pi i \left(\frac{\partial \log \Delta}{\partial\omega_1} \frac{\partial\omega_1}{\partial\omega_2'} + \frac{\partial \log \Delta}{\partial\omega_2} \frac{\partial\omega_2}{\partial\omega_2'}\right),\]
that is,
\[\eta_1' = \alpha\eta_1 + \beta\eta_2.\]
We find \(\eta_2'\) in the same way. In summary,
\[\eta_1' = \alpha\eta_1 + \beta\eta_2, \quad \eta_2' = \gamma\eta_1 + \delta\eta_2. \tag{4}\]
\emph{The periods \(\eta_1\), \(\eta_2\) undergo exactly the same substitution as \(\omega_1\), \(\omega_2\) when we apply \((3)\). We express this by saying that they are cogredient with \(\omega_1\), \(\omega_2\)}\Fn{Cf. also the definition of cogredience in “Ikos.” p. 211. By the way, it would have been obvious from the start that the two pairs of periods are cogredient if, in ch. 2, we had worked directly with the period paths instead of proceeding analytically. The substitutions of \(\omega_1\), \(\omega_2\) would then have expressed properties not so much of \(\omega_1\), \(\omega_2\) as of the period paths. And these were exactly the same for the \(\eta_i\) as for the \(\omega_i\).}.

\SecHead{\SecMark{1-1-4-s5}{§ 5. Calculation of the Hessian determinant H(Δ)}}{§ 5.}{Calculation of the Hessian determinant \(H(\log \Delta)\).}
To continue the discussion of \Go{en-1-1-4-s4}{§ 4}, let us now calculate the Hessian determinant
\[H(\log \Delta) = \begin{vmatrix} \frac{\partial^2 \log \Delta}{\partial\omega_1^2}, & \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2} \\ \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2}, & \frac{\partial^2 \log \Delta}{\partial\omega_2^2} \end{vmatrix}.\]
For this purpose we go back to (1) of \Go{en-1-1-4-s1}{§ 1}: \NFolio{I}{123}\[\begin{aligned} 24J(J - 1)\frac{d\mathsf{H}_1}{dJ} &= 3J\Omega_1 - 2(J + 2)\mathsf{H}_1, \\ 24J(J - 1)\frac{d\mathsf{H}_2}{dJ} &= 3J\Omega_2 - 2(J + 2)\mathsf{H}_2. \end{aligned}\]
We eliminate the second terms on the right from these equations and, using Legendre's relation, get
\[4(J - 1)\frac{d}{dJ}\left(\frac{\mathsf{H}_1}{\mathsf{H}_2}\right) = \frac{\pi i}{\mathsf{H}_2^2}.\]
If we make \(\omega\) the independent variable here and replace \(J\) and the \(\mathsf{H}_i\) using the formulas already found, the last equation gives
\[\frac{3g_2}{\pi^2} = \left(\frac{\partial \log \Delta}{\omega_2 \partial\omega_1}\right)^2 \frac{d}{d\omega} \left(\frac{\frac{\partial \log \Delta}{\partial\omega_2}}{\frac{\partial \log \Delta}{\partial\omega_1}}\right).\]

Now let the change \(d\omega\) be brought about first by varying \(\omega_1\) alone, and then by varying \(\omega_2\) alone in the same way. The last equation then splits into the two equations
\[\begin{aligned} \frac{3g_2\omega_2}{\pi^2} &= -\frac{\partial \log \Delta}{\partial\omega_2} \frac{\partial^2 \log \Delta}{\partial\omega_1^2} + \frac{\partial \log \Delta}{\partial\omega_1} \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2}, \\ \frac{3g_2\omega_1}{\pi^2} &= +\frac{\partial \log \Delta}{\partial\omega_2} \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2} - \frac{\partial \log \Delta}{\partial\omega_1} \frac{\partial^2 \log \Delta}{\partial\omega_2^2}. \end{aligned}\]
Solving these, say, for \(\frac{\partial \log \Delta}{\partial\omega_2}\) now gives
\[-\frac{\partial \log \Delta}{\partial\omega_2} \cdot H(\log \Delta) = \frac{3g_2}{\pi^2} \left(\omega_1 \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2} + \omega_2 \frac{\partial^2 \log \Delta}{\partial\omega_2^2}\right).\]
But \(\frac{\partial \log \Delta}{\partial\omega_2}\) is homogeneous of dimension \((-1)\) in \(\omega_1\), \(\omega_2\), so by Euler's theorem the parenthesis on the right is just the factor \(-\frac{\partial \log \Delta}{\partial\omega_2}\) on the left. Canceling this factor gives
\[g_2 = \frac{\pi^2}{3} \begin{vmatrix} \frac{\partial^2 \log \Delta}{\partial\omega_1^2}, & \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2} \\ \frac{\partial^2 \log \Delta}{\partial\omega_1 \partial\omega_2}, & \frac{\partial^2 \log \Delta}{\partial\omega_2^2} \end{vmatrix},\]
so that \(H(\log \Delta)\), too, is a form we already know.

Let us sum up once more the most important result of the calculations we have just been through: \emph{Apart from numerical factors, \(g_2\) is the Hessian determinant of \(\log \Delta\), while \(g_3\) is the functional determinant of \(g_2\) and \(\log \Delta\)}\Fn{Klein first stated this theorem in a letter to Brioschi on multiplier equations (Dec. 30, 1878); the letter was printed in the Rendiconti del Istituto Lombardo (Jan. 2, 1879) and later in Math. Ann. vol. 15 p. 86 (Über Multiplicatorgleichungen). The analytic calculations of the last three sections were first carried out by the editor.}.

\NFolio{I}{124}\SecHead{\SecMark{1-1-4-s6}{§ 6. Maps given by ω(J) and ζ(J). The icosahedral and modulus equations}}{§ 6.}{Maps given by \(\omega(J)\) and \(\zeta(J)\). The icosahedral and modulus equations.}
As we begin to compare the two functions \(\omega(J)\) and \(\zeta(J)\), let us first go back once more to the conformal maps of the preceding chapter, for in this respect the two functions already showed the closest analogy. \emph{In both cases, in the \(\omega\)-plane as in the \(\zeta\)-plane, a triangle bounded by circular arcs was the conformal image of a single half-plane of \(J\), say the upper one.} In both cases the vertices of the triangles were the images of \(J = 1\), 0, \(\infty\); the only difference was that in the triangle of the \(\zeta\)-plane the angles at these points were \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), and \(\frac{\pi}{5}\), respectively, while at the corresponding points of the triangle in the \(\omega\)-plane the angles were \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), and 0, so that the third angle has changed.

But the maps we have just described used only one branch each of the many-valued functions \(\zeta(J)\), \(\omega(J)\). In both cases the law of symmetry took us to the images given by the other branches. This brought out the tessellation of the \(\zeta\)-plane by 120 triangles, while in the \(\omega\)-plane the real axis, the natural boundary of \(J(\omega)\), prevented the reflections from going any farther. The upper \(\omega\) half-plane, however, was now covered by infinitely many triangles. Thus, where \(\zeta(J)\) was a 60-valued algebraic function of its argument, \emph{\(\omega(J)\), by contrast, has infinitely many values}, and this makes its theory much richer in connections than the theory of \(\zeta(J)\).

But in both cases the many-valued functions are such that \emph{their inverse functions are single-valued}. Now \(J(\zeta)\) is a rational function of degree sixty, while \(J(\omega)\) is a single-valued transcendental function of \(\omega\) and, under the conventions we have chosen, exists only in the upper \(\omega\) half-plane. Let \(R(\zeta)\) denote the expression for that rational function of degree sixty in \(\zeta\). Then the equation of degree sixty for \(\zeta\) with the parameter \(J\) is the \emph{icosahedral equation}:
\[R(\zeta) - J = 0.\]
\NFolio{I}{125}Similarly, let \(F(\omega)\) denote the expression for the transcendental function of \(\omega\) in question (which we will actually construct in the next chapter). \emph{We then form the transcendental equation for \(\omega\) with the parameter \(J\):}
\[F(\omega) - J = 0,\]
and set it alongside the icosahedral equation as the \emph{“modulus equation”}. We now take these two equations as the starting point for the rest of our comparison.

\SecHead{\SecMark{1-1-4-s7}{§ 7. Form-theoretic comparison of the icosahedral equation and the modulus equation}}{§ 7.}{Form-theoretic comparison of the icosahedral equation and the modulus equation.}
In “Ikos.” I, ch. 2, the icosahedral equation took the form
\[J : J - 1 : 1 = H^3(\zeta_1, \zeta_2) : - T^2(\zeta_1, \zeta_2) : 1728 f^5(\zeta_1, \zeta_2). \tag{1}\]
Here \(f\), \(H\), \(T\) were the three \emph{icosahedral forms} that we reproduced in inhomogeneous form on \Go{en-f-I-105}{p. 105}. These forms are integral rational homogeneous functions of the variables \(\zeta_1\), \(\zeta_2\) into which we split \(\zeta = \frac{\zeta_1}{\zeta_2}\). The icosahedral forms had the property of remaining unchanged when \(\zeta_1\), \(\zeta_2\) underwent any of the 120 homogeneous icosahedral substitutions of determinant 1. Besides the self-evident relation
\[1728 f^5 = T^2 + H^3,\tag{2}\]
there were also the following two relations among the three icosahedral forms:
\[\begin{gathered} H(\zeta_1, \zeta_2) = \frac{1}{121} \begin{vmatrix} \frac{\partial^2 f}{\partial \zeta_1^2}, & \frac{\partial^2 f}{\partial \zeta_1 \partial \zeta_2} \\ \frac{\partial^2 f}{\partial \zeta_1 \partial \zeta_2}, & \frac{\partial^2 f}{\partial \zeta_2^2} \end{vmatrix}, \\ T(\zeta_1, \zeta_2) = - \frac{1}{20} \begin{vmatrix} \frac{\partial f}{\partial \zeta_1}, & \frac{\partial f}{\partial \zeta_2} \\ \frac{\partial H}{\partial \zeta_1}, & \frac{\partial H}{\partial \zeta_2} \end{vmatrix}. \end{gathered} \tag{3}\]
All of this can be found in ch. 2 of “Ikos.” I.

On the other side, we know the form of the modulus equation corresponding to (1):
\[J : J - 1 : 1 = g_2^3(\omega_1, \omega_2) : 27 g_3^2(\omega_1, \omega_2) : \Delta(\omega_1, \omega_2). \tag{4}\]
Here \(g_2\), \(g_3\), \(\Delta\) are the single-valued homogeneous functions of \(\omega_1\), \(\omega_2\) discussed in \Go{en-1-1-4-s2}{§ 2}, which we will now set alongside the icosahedral forms as \emph{“modular forms”}. The fundamental property \NFolio{I}{126}of these modular forms, then, is that they do not change their values under integral linear substitutions of determinant 1 on the variables \(\omega_1\), \(\omega_2\). To match the icosahedral substitutions, we will call these the \emph{homogeneous modular substitutions}.

Besides the self-evident relation
\[g_2^3 - 27 g_3^2 = \Delta,\]
which corresponds to (2), the modular forms satisfy a number of others that we found in the preceding sections. In particular, we pick out from among them these, formed in analogy with (3):
\[\begin{gathered} g_2(\omega_1, \omega_2) = \frac{\pi^2}{3} \begin{vmatrix} \frac{\partial^2 \log \Delta}{\partial \omega_1^2}, & \frac{\partial^2 \log \Delta}{\partial \omega_1 \partial \omega_2} \\ \frac{\partial^2 \log \Delta}{\partial \omega_1 \partial \omega_2}, & \frac{\partial^2 \log \Delta}{\partial \omega_2^2} \end{vmatrix}, \\ g_3(\omega_1, \omega_2) = - \frac{\pi i}{36} \begin{vmatrix} \frac{\partial g_2}{\partial \omega_1}, & \frac{\partial g_2}{\partial \omega_2} \\ \frac{\partial \log \Delta}{\partial \omega_1}, & \frac{\partial \log \Delta}{\partial \omega_2} \end{vmatrix}. \end{gathered} \tag{5}\]

As we see, the analogy would be complete here, were it not for the discrepancy in the third term on the right of the modulus equation. But even this is only apparent, as the following consideration shows. In (1) the exponents of the icosahedral forms agree, in each case, with half the number of triangles surrounding their zeros or, in short, are identical with the numbers \(\nu\) in
\[\zeta(J) = s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right).\]
In the case of the modulus equation, for which we will look into these matters further in a moment, we would expect by analogy from
\[\omega(J) = s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{\infty}; J\right)\]
to see the exponents 3, 2, \(\infty\) on the right of (4), though this holds only for the first two terms of the proportion. But nothing prevents us from writing the modulus equation in the form
\[J : J - 1 : 1 = g_2^3 : 27 g_3^2 : \left(1 + \frac{\log \Delta}{n}\right)^n_{(\lim n = \infty)}, \tag{6}\]
and then we do indeed have a complete correspondence with the icosahedral equation. \emph{Indeed, if we compare \((3)\) and} \NFolio{I}{127}\emph{\((5)\), it is not \(\Delta\) at all that corresponds to the icosahedral form \(f\), but \(\log \Delta\).} This also explains what we already saw in \Go{en-1-1-4-s3}{§ 3}: our formulas came out simpler when we used \(\log \Delta\) in place of \(\Delta\).

\SecHead{\SecMark{1-1-4-s8}{§ 8. Further comparison of the icosahedral and modular forms}}{§ 8.}{Further comparison of the icosahedral and modular forms.}
We carry the comparison of the two sets of forms a few steps further, looking in particular at how the icosahedral forms vanish\Fn{The details are given in “Ikos.” I, ch. 2 § 13.}. The form \(H(\zeta_1, \zeta_2)\) had a \emph{simple} zero at each of the twenty face centers of the icosahedron, each of which was surrounded by six triangles of the tessellation. The counterpart of \(H\) is now the modular form \(g_2(\omega_1, \omega_2)\), for which we know the expression
\[\omega_2^4 g_2 = \left(\frac{dJ}{d\omega}\right)^2 \frac{\pi^2}{3J(1 - J)}. \tag{1}\]
We want to use this to find the zeros of \(g_2\) in the \(\omega\) half-plane.

Expression (1) shows that if we take \(\omega_2\) finite and nonzero, then the form \(g_2\) is certainly finite and nonzero at every point of the upper \(\omega\) half-plane that is not a vertex of a triangle of the “modular tessellation” (\Go{en-fig-1-036}{Fig. 36}). But \(g_2\) needs to be examined separately at each of the three kinds of vertex.

The vertices whose angles vanish give us some trouble here, because each triangle of the tessellation reaches down to the real axis at just such a cusp (cf. \Go{en-fig-1-036}{Fig. 36}), and this axis is an unbroken succession of essential singular points for the modular forms just as it is for \(J\). \emph{Even at such a point, however, we can still speak of a definite value of \(g_2\), provided that we fix, once and for all, a definite path along which to approach the point} (assuming, of course, that \(g_2\) tends to a definite limit along that path). For example, if we approach the essential singular point \(\omega = \infty\) along the imaginary axis of the upper \(\omega\) half-plane, then by the last section of the preceding chapter we have approximately
\[\log J + 3 \log 12 = - 2\pi i \omega.\]
Accordingly, in the limit we have
\[\omega_2^4 g_2 = - \left(\frac{d \log J}{d\omega}\right)^2 \frac{\pi^2 J}{3(J - 1)} = \frac{4\pi^4}{3}, \tag{2}\]
\NFolio{I}{128}\emph{so that in this limit \(\omega_2^4 g_2\) remains finite and nonzero.}

In approaching it just now, we moved along the side of a triangle of the tessellation of the \(\omega\) half-plane. But all the triangles of this tessellation are related by circular transformations, so we can reach any cusp of a triangle on the real axis along a path related by a circular transformation to the one just considered. We then find, \emph{from the invariance of \(g_2\) under the modular substitutions, that this form behaves at the cusp we reach just as it does at \(\omega = i\infty\).}

The argument is much simpler for the other two kinds of vertex. If four triangles of the tessellation meet at \(\omega_0\), then there, for a finite nonzero constant \(a\), we have to a first approximation\Fn{Inverting (1) \Go{en-f-I-100}{p. 100}.}
\[J - 1 = a(\omega - \omega_0)^2 + \cdots.\]
From (1) we then calculate
\[\omega_2^4 g_2 = - \frac{4a\pi^2}{3} + \cdots.\tag{3}\]
Finally, if six triangles meet at \(\omega_0'\), then we have
\[J = a'(\omega - \omega_0')^3 + \cdots\]
there, and so
\[\omega_2^4 g_2 = 3a'\pi^2(\omega - \omega_0') + \cdots.\tag{4}\]

This gives us the theorem: \emph{The modular form \(g_2\) is finite throughout the interior of the upper \(\omega\) half-plane for finite values of \(\omega_1\), \(\omega_2\), and has infinitely many simple algebraic zeros there, namely all the points surrounded by six triangles each in the tessellation.}

By the equation
\[27 g_3^2 = g_2^3 \cdot \frac{J - 1}{J},\]
\emph{we at once extend this theorem to \(g_3\)}, except that the \emph{simple} zeros of this form lie at the vertices of the tessellation surrounded by \emph{four} triangles each.

Finally, it is precisely the expression \(\Delta = \frac{g_2^3}{J}\) that shows that \(\Delta\) is \emph{finite and nonzero everywhere in the interior of the upper \(\omega\) half-plane for finite values of \(\omega_1\), \(\omega_2\)}. Moreover, when we approach a cusp of the tessellation in the way described above, \(\omega_2^{12}\Delta\) turns out to be proportional to \(J^{-1}\): \NFolio{I}{129}\[\left(\frac{\omega_2}{2\pi}\right)^{12} \Delta = \frac{1}{1728 \cdot J} = e^{2\pi i \omega}, \tag{5}\]
\emph{so that \(\Delta\) vanishes there to the same order as \(J\) becomes infinite.}

In each of these results we recognize the corresponding theorem about how the icosahedral forms \(H\), \(T\), \(f\) vanish, though of course the analogy is clouded by the fact that the triangles of the modular tessellation reach the natural boundary at their cusps. This complication disappears for the \(s\)-functions
\[s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right)\]
when all the \(\nu\) are finite, and we note in passing that what we have just done can be extended, without exception, to any such \(s\)-function. Halphen\Fn{Cf. Comptes Rendus t. 92 (1881, I) p. 856.} has in fact constructed three functions for each case that parallel the triples of forms discussed here, in that each has simple zeros just at the vertices of one kind in the corresponding tessellation.

These investigations go most smoothly if, to match the homogeneous variables \(\omega_1\), \(\omega_2\), we take \(s\) to be the quotient of two quantities \(s_1\), \(s_2\) and work with the variables \(s_1\), \(s_2\). The process of differentiation in \Go{en-1-1-4-s2}{§ 2} then gives \(\frac{dJ}{s_2^2 ds}\) as a form of dimension \((-2)\), which plays exactly the role played above by \(\frac{dJ}{\omega_2^2 d\omega}\). In this connection, let us also mention the general theorem \emph{that \(J\) can be expressed as the quotient of two forms of dimension}
\[\frac{2}{\frac{1}{\nu_1} + \frac{1}{\nu_2} + \frac{1}{\nu_3} - 1},\]
and indeed for \(\zeta\) and \(\omega\), respectively, we have
\[\frac{2}{\frac{1}{2} + \frac{1}{3} + \frac{1}{5} - 1} = 60, \quad \frac{2}{\frac{1}{2} + \frac{1}{3} + \frac{1}{\infty} - 1} = - 12,\]
in agreement with the familiar forms of the icosahedral and modulus equations.

Unfortunately, we cannot pursue these interesting points of comparison any further.

\NFolio{I}{130}\SecHead{\SecMark{1-1-4-s9}{§ 9. Analogy in the function-theoretic treatment of the two form problems}}{§ 9.}{Analogy in the function-theoretic treatment of the two form problems.}
In “Ikos.” I, ch. 3, the fundamental problem for the rest of the theory was posed as follows: \emph{Given the numerical value of \(J\), find the corresponding solutions \(\zeta\) from the icosahedral equation.} This problem could then also be put into form-theoretic terms, as a \emph{form problem} stated as follows: \emph{Given the numerical values of the icosahedral forms, satisfying their relation \((2)\) § \(7\), find the corresponding solution pairs \(\zeta_1\), \(\zeta_2\).}

Let us at once pose this problem for the modulus equation as well. \emph{In the first case \(J\) is given and we seek the corresponding solutions \(\omega\) of the modulus equation. In the corresponding form problem, we take the modular forms \(g_2\), \(g_3\), \(\Delta\) as given, subject to their relation \(g_2^3 - 27 g_3^2 = \Delta\), and seek the corresponding solution pairs \(\omega_1\), \(\omega_2\).}

As the chapter just cited went on, the icosahedral problem was discussed by means of function theory. The first step was to \emph{reduce the form problem}: rather than study \(\zeta_1\), \(\zeta_2\) directly as functions of the icosahedral \(f\), \(H\), \(T\), we replaced those three quantities by two others. One was the form of dimension two
\[X(\zeta_1, \zeta_2) = \frac{H \cdot f}{T},\]
and the other was \(J\) itself. In fact \(f\), \(H\), \(T\) could be expressed rationally in \(X\) and \(J\)\Fn{“Ikos.” p. 66, formula (16).}, and the dependence of \(\zeta_1\), \(\zeta_2\) on \(X\) was now so simple that they turned out to be directly proportional to \(\sqrt{X}\). Accordingly, \(\zeta_1 X^{-\frac{1}{2}}\), \(\zeta_2 X^{-\frac{1}{2}}\) were functions of \(J\) alone. The decisive fact for studying them further was that they were solutions of a second-order homogeneous linear differential equation, from which we could get convergent power series and so on.

This brief sketch will at once recall all the analogous results from the chapter before last, which in fact gives the function-theoretic discussion of our “modulus problem” in a form that agrees in all essentials with the corresponding discussion of the icosahedron. Thus, to single out \NFolio{I}{131}just one point, we too reduced the form problem for the \(\omega_i\) above by taking \(\omega_1\), \(\omega_2\) to depend not on \(g_2\), \(g_3\), \(\Delta\), but on \(J\) and
\[X = \frac{g_2}{g_3}\]
as independent variables. We can now see, looking back, that this \(X\), just like the \(X\) of the icosahedron, is single-valued and homogeneous of dimension two in \(\omega_1\), \(\omega_2\). The modular forms themselves, in turn, are expressed in terms of \(X\) and \(J\) in the rational form
\[g_2 = \frac{3^3 J}{X^2(J - 1)}, \quad g_3 = \frac{3^3 J}{X^3(J - 1)}, \quad \Delta = \frac{3^9 J^2}{X^6(J - 1)^3}.\]
Besides, we already referred repeatedly in ch. 2 above to the corresponding discussions in “Ikos.”

\SecHead{\SecMark{1-1-4-s10}{§ 10. On algebraic equations with a variable parameter}}{§ 10.}{On algebraic equations with a variable parameter.}
It will have far-reaching consequences to extend the comparison of the two equations we have so often named to Galois theory as well\Fn{Here we must assume that the basic discussion in “Ikos.” I, ch. 4 is familiar.}. First, however, we must examine in what sense the definitions of that theory can be carried over from the algebraic equations it deals with in the first place to the transcendental modulus equation. Here we are concerned above all with the ideas of \emph{being rationally known} and of the \emph{group of the equation}. We must first draw attention to the two meanings of these ideas for equations that contain \emph{variable parameters} in addition to constant coefficients. Let us restrict ourselves to the case of just one such parameter. In fact, both our equations have only one variable parameter, the quantity \(J\).

Besides any numerical quantities it may contain, the domain of rationality of a given “algebraic” equation of this kind will in any case contain the parameter. Accordingly, unless a rationally known quantity is constant, it must involve the variable parameter rationally. Now the parameter, precisely because it can vary freely, stands apart from the constant quantities, and this is what makes it possible to define the domain of rationality in two ways. We can either be content to require that the quantity involve the parameter rationally \NFolio{I}{132}and declare \emph{every rational function of the parameter in the function-theoretic sense to be rationally known, whether its expression contains numerical irrationalities or not}; or else we call a rational function of the parameter rationally known only if its coefficients \emph{are formed arithmetically, by rational operations, from a quite definite set of numbers given numerically}, which then together with the parameter make up the \emph{domain of rationality}. From its nature we call the first standpoint \emph{function-theoretic}, and the second, which is the more comprehensive, \emph{arithmetic}.

This distinction is fundamental in setting up the group of the equation. In the first case we stay entirely within the domain of algebraic \emph{functions}. If our equation is of degree \(n\), we construct the corresponding \(n\)-sheeted Riemann surface over the complex plane of the parameter. A value of the parameter then corresponds in general to \(n\) distinct points of this surface lying one over the other, which carry the \(n\) corresponding roots of our equation. We can say quite simply what the group of the equation will be from the function-theoretic standpoint.

For this purpose, let us put the roots for that value of the parameter in an initial order. Then let the parameter trace a closed path \emph{in its complex plane}, starting at the fixed point and returning to it, but avoiding the branch points of the surface in question. As we go around this path, the \(n\) roots change in a completely determinate way, and apart from their order they will again give the same system of values as at the start. But it is precisely the resulting permutation of the roots from the first order to the second that interests us, and we now collect all the permutations that can be achieved by such closed paths of the parameter. \emph{They must form a permutation group, and this is the group of the equation we are looking for in the function-theoretic sense intended here}\Fn{Following Camille Jordan, we call this group the \Sp{monodromy group} of the given equation (cf. C. Jordan's Traité des substitutions et des équations algébriques, Paris 1870, p. 277). Hermite and others, by the way, had already considered this group on occasion much earlier.}. Indeed, every rational function of the roots whose value does not change as the parameter describes any closed path of the kind just described will be a rational function of the parameter.

\NFolio{I}{133}Now if we take the arithmetic standpoint, the first thing, of course, is to consider only those rational combinations of the roots that are also numerically rational. Suppose such a function, after the necessary manipulations, depends rationally on the parameter. We must still allow for the possibility that in the form it has now taken it may contain \emph{numerical irrationalities}, whose nature in each case will be determined by the nature of the equation. If these irrationalities have not yet been adjoined, then from the arithmetic standpoint the group described above is not yet the Galois group of the equation. \emph{The latter will instead be larger and will contain the former as a subgroup.}

If, on the other hand, these irrationalities have been adjoined, then the arithmetic standpoint reduces to the function-theoretic one to the extent \emph{that the groups in the two cases are then identical}\Fn{Follow this out in particular for the icosahedral equation (cf. especially “Ikos.” I, ch. 4 § 5), where the two groups are of orders 60 and 240, the latter reducing to the former after the adjunction of \(e^{\frac{2i\pi}{5}}\).}. But when we take only the function-theoretic standpoint, we are always free to include numerical irrationalities of any kind as we form the rational functions from the roots.

\SecHead{\SecMark{1-1-4-s11}{§ 11. Extending algebraic concepts to transcendental equations}}{§ 11.}{Extending algebraic concepts to transcendental equations.}
Let us now try to carry out what we have outlined for a transcendental equation containing a parameter, such as our modulus equation. First, we find that the function-theoretic standpoint extends to this case quite naturally. Nothing prevents us from imagining the corresponding Riemann surface constructed over the complex plane of the parameter, though of course it is now \(\infty\)-sheeted\Fn{Cf. ch. 2 \Go{en-1-1-2-s15}{§ 15} above.}. Just as before, we let the parameter describe closed paths in its plane, and from each path we get a completely definite permutation of the roots, though of course the number of distinct permutations we can get in this way must now grow beyond all bounds, as is easy to see. \NFolio{I}{134}\emph{Even so, they form a perfectly definite permutation group of infinite order, and this will be the group of our equation}\Fn{We will soon find this group again, in the case of the modulus equation, in a form that is quite easy to work with.}.

Let us now combine the infinitely many roots of our equation by convergent processes, bringing in each individual root rationally in the function-theoretic sense\Fn{We note that combinations of infinitely many roots of this kind play a fundamental role in Poincaré's treatment of functions with infinite groups of linear transformations into themselves.}. Suppose further that the value of such a combination of the roots is unchanged by the permutations of the group we have just defined. \emph{Clearly, this function of the roots is a single-valued function of the parameter if and only if that is so.} As such it will count as known, for here, to suit the circumstances, we no longer restrict ourselves to rational functions and \emph{call single-valued functions of the parameter in general rationally known or, better, known.}

Now if we try to impose the stricter arithmetic requirement as well, we will from the start bring each root into the convergent processes in a numerically rational way too. But we must bear in mind that allowing “infinite” processes nevertheless blurs, in principle, the distinction between what is numerically rational and what is irrational. Indeed, to look at this a little more closely, suppose we have formed, in \(f = r_0 + r_1 + r_2 + \cdots\), a function of the roots of the required kind. Each term of this expansion of \(f\), which we assume is absolutely convergent, is thus a function formed rationally, both in the function-theoretic and in the arithmetic sense, from one or several roots of our transcendental equation. Suppose, moreover, that this function \(f\) of the roots is formed so as to remain unchanged by all the permutations of the roots that make up a certain group \(G\), not yet defined more precisely. The function \(f\) we have formed will then count as known. If, further, \(\alpha\) is any numerical irrationality chosen at will, we can, as we know, expand it in an absolutely convergent series \(\alpha = a_0 + a_1 + a_2 + \cdots\) of rational numbers \(a_0\), \(a_1 \cdots\). If the series denoted above by \(f\) is multiply infinite, let us put first terms \(r_0\), \(r_1\), \(r_2 \cdots\) that by themselves form a singly infinite series. Then, to make things \NFolio{I}{135}quite concrete, let us add to those terms the corresponding terms of the expansion given for \(\alpha\). We now have in
\[f' = (a_0 + r_0) + (a_1 + r_1) + (a_2 + r_2) + \cdots\]
a new function of the roots that also has all the properties of \(f\) that matter here. But now, once \(f\) and \(f'\) count as known, the difference \(f' - f = \alpha\) eo ipso\Qm{2}\Qt{2}{“by that very fact”} counts as known too. Thus every arbitrary numerical irrationality \(\alpha\) must count as known from the start, and for that reason the only group \(G\) we can form for our equation is one that corresponds to the function-theoretic standpoint. We thus reach the result: \emph{For transcendental equations with one parameter, the function-theoretic standpoint remains essentially unchanged, while the arithmetic standpoint falls away in principle.}

Finally, keeping only to the function-theoretic standpoint, we come to another very important idea of algebra, \emph{irreducibility}. The icosahedral equation is function-theoretically irreducible in that its left-hand side, when written as an integral rational function of \(\zeta\) and \(J\),
\[G_1(\zeta) - JG_2(\zeta) = 0,\]
cannot be split into the product of two such functions. But that is only the outward sign of the fact that the corresponding 60-sheeted surface over the \(J\)-plane is connected and does not break up into separate pieces. This is the same as saying that we can carry any root \(\zeta\) continuously into any other by closed paths of \(J\) in its plane, or, to put it one more way, that the monodromy group of the icosahedral equation is transitive. We will say at once: \emph{The modulus equation, too, is irreducible}. Indeed, by the definitions we introduced from the outset, its infinite-sheeted surface over the \(J\)-plane and the corresponding division of the half-plane \(\omega\) into regions must each form an inseparable whole.

\SecHead{\SecMark{1-1-4-s12}{§ 12. Group-theoretic comparison of the icosahedral equation and the modulus equation}}{§ 12.}{Group-theoretic comparison of the icosahedral equation and the modulus equation.}
In the treatment of the icosahedral equation given in the “Vorlesungen,” the arithmetic side of the problem is considered only once and quite in passing\Fn{At the end of \Go{en-1-1-4-s5}{§ 5} in I, ch. 4.}. The prevailing \NFolio{I}{136}standpoint is entirely function-theoretic, which is just the one we can take for the modulus equation as well. In fact, here again the two equations are completely analogous. Let us first recall briefly how things stand for the icosahedron.

The icosahedral equation had a group of order sixty, and we found its most concise form in the group of the sixty icosahedral substitutions\Fn{For the time being, we leave the form problems out of the discussion.}. Let us write these simply as \(S_0(\zeta) = \zeta\), \(S_1(\zeta) \cdots S_{59}(\zeta)\). The group property of these sixty substitutions is expressed by
\[S_k(S_i(\zeta)) = S_l(\zeta),\]
which we will write in the shorter symbolic form
\[S_k S_i = S_l.\]
In this group of substitutions, of course, we did not yet have the usual expression for the group of an equation, which is generally set up as a permutation group. But it was easy to pass to this latter form. If \(\zeta\) denotes one root, then all the roots are given by
\[\zeta, \quad S_1(\zeta), \quad S_2(\zeta), \cdots S_{59}(\zeta),\tag{1}\]
which also fixes a definite order for them. Let us now rearrange the sequence (1) as
\[S_i(\zeta), \quad S_1 S_i(\zeta), \cdots S_{59} S_i(\zeta),\tag{2}\]
where \(S_i\) is one of the sixty substitutions. In this way we have sixty distinct permutations taking (1) to (2), and they represent the group in its usual form.

The two groups could indeed be put into holohedrically isomorphic correspondence by matching the permutation from (1) to (2) with the substitution inverse to \(S_i\), namely \(S_i^{-1}\). For if, after \(S_i\), we now apply \(S_k\) to (2), the result of applying the two operations in that definite order is the permutation taking (1) to
\[S_i S_k(\zeta), \quad S_1(S_i S_k(\zeta)), \cdots S_{59}(S_i S_k(\zeta)). \tag{3}\]
On the other hand, if we apply first \(S_i^{-1}\) and then \(S_k^{-1}\) to \(\zeta\), we get the substitution
\[S_k^{-1}(S_i^{-1}(\zeta)) = (S_i S_k)^{-1}(\zeta),\]
which is assigned to the permutation given by (3) in the same sense in which \(S_i^{-1}\) is assigned to the one given by (2).

\NFolio{I}{137}All these considerations carry over at once to the modulus equation. We have already shown by calculation in ch. 2 that all the modular substitutions
\[V(\omega) = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}, \quad \alpha\delta - \beta\gamma = 1\tag{4}\]
form a group, which we will now call simply the “modular group.” \emph{It is holohedrically isomorphic to the permutation group of the modulus equation.}

For if we put the roots of the modulus equation in the order
\[\omega, \quad V_1(\omega), \quad V_2(\omega) \cdots\tag{5}\]
and let \(V_i\) run through all the modular substitutions in turn, then the set of all permutations from (5) into
\[V_i(\omega), \quad V_1 V_i(\omega), \quad V_2 V_i(\omega) \cdots\tag{6}\]
forms the group of the modulus equation, by our earlier discussion. Indeed, since the equation is irreducible, a suitably chosen closed path of \(J\) in its plane carries the first root \(\omega\) continuously into any other prescribed root \(V_i(\omega)\). On the other hand, specifying this \(V_i(\omega)\) must already determine how the other roots change, since all the others are linear functions of a single first root \(\omega\). As in the case of the icosahedron, the permutation group just described can be put into holohedrically isomorphic correspondence with the modular group by assigning the particular permutation represented by the passage from (5) to (6) to the substitution \(V_i^{-1}\). \emph{Thus, by extension, we can call the modular group, that is, the group of substitutions}
\[\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}, \quad \alpha\delta - \beta\gamma = 1\]
\emph{the group of the modulus equation itself.}

\SecHead{\SecMark{1-1-4-s13}{§ 13. Formulating the general fundamental problem}}{§ 13.}{Formulating the general fundamental problem.}
One of the chief gains of Galois's theory of equations is that we no longer study a given equation \(F(x) = 0\) in isolation, but see it as \emph{a link in the chain of its resolvents.} Let us recall briefly the ideas that come into play here\Fn{These are developed more fully in “Ikos.” I, ch. 4 §§ 3, 4.}. The given equation \(F(x) = 0\) has a group, which we will call \(G\) for short, and let \(g\) be a subgroup of it. To this subgroup \(g\) there belongs, in a way \NFolio{I}{138}that we will not go into here, a resolvent \(f(y) = 0\) of \(F(x) = 0\), and just \emph{one} such resolvent, provided that we do not count equations that can be transformed rationally into one another as essentially different. One main point is that the group of this resolvent is isomorphic to the group \(G\) of the equation \(F(x)\), and here we have to make the important distinction between a holohedral and a merohedral isomorphism.

The roots \(y\) of the resolvent are always rational functions of the roots \(x\) of the original equation. Now if the first of the two cases just distinguished holds, that is, if the groups of \(F(x) = 0\) and \(f(y) = 0\) are holohedrically isomorphic, then conversely every root \(x\) of the original equation can also be expressed rationally in terms of the roots \(y\) of the resolvent and the known quantities. Solving \(F(x) = 0\) and solving \(f(y) = 0\) are then, as we say, \emph{equivalent problems.}

The other case, that of a merohedral isomorphism between the two groups, is quite different. The group \(G\) is now the one of higher order. Each root \(y\) is still rational in the \(x\) and the known quantities—after all, that is how we introduced the resolvent \(f(y) = 0\) in the first place—but it is by no means true now that each root \(x\) can be expressed rationally in the \(y\) with the help of the known quantities. \emph{Solving \(f(y) = 0\) is therefore now a problem of a simpler kind than solving \(F(x) = 0\)}, and solving \(f(y) = 0\) will only simplify the problem of solving \(F(x) = 0\), not exhaust it.

Let us go on to single out, among the resolvents that in a given case present “equivalent problems,” the one that goes by the name of the corresponding \emph{Galois resolvent}. Taken abstractly, all these resolvents have the same group. What is special, however, is precisely that this group is simply transitive when we set it up as a permutation group on the roots of the Galois resolvent in question. Consequently, with \emph{one} root of this resolvent all the others are known as well, since they are all rational functions of that one root, another feature characteristic of the Galois resolvent. The degree of the Galois resolvent is, to be sure, greater than that of any resolvent belonging to it, and it might therefore seem the most complicated of all the resolvents. On the other hand, it governs them all in that every root of a lower resolvent is a rational function of a single root of the Galois resolvent.

\NFolio{I}{139}We had to recall these last results so as to draw the conclusion at once: \emph{Like the icosahedral equation, the modulus equation is its own Galois resolvent.} Its permutation group did indeed turn out to be simply transitive, and each of its roots can be expressed as a rational function, in fact a linear function, of a single one of them, \(\omega\).

If we go on to say that the theory of the icosahedron was built up by setting up and studying the resolvents of the icosahedral equation, especially those of lowest degree, then our corresponding fundamental problem for all that follows is bound to be this: \emph{We want to name the resolvents of the modulus equation and study them.} But we do not want to single out just those that define problems equivalent to the modulus equation and therefore are likewise transcendental. \emph{Rather, we want to deal as far as possible with all such resolvents.} What must be of particular interest, as we can announce at once, is \emph{that these resolvents include some of \Sp{finite} degree.} They are \emph{algebraic equations with the parameter \(J\)}, and their group, which of course has finite order, must in any case be \emph{isomorphic to the modular group with infinite merohedry}. It hardly needs saying that if there really are such resolvents of finite degree, we will give them first place in our discussion.

The modulus equation governs all these resolvents, whether of finite or infinite degree, in the sense that every root of any of them is, as we must now say, a “single-valued” function of any one root \(\omega\) of the modulus equation. In this sense we can also formulate our fundamental problem as follows: \emph{We want to learn which equations with a variable parameter \(J\) can be solved by single-valued functions of the root \(\omega\) of the modulus equation.} Indeed, we can see at once that every such equation will belong to our system of resolvents.

\SecHead{\SecMark{1-1-4-s14}{§ 14. The group-theoretic fundamental problem}}{§ 14.}{The group-theoretic fundamental problem.}
Galois theory finds all the resolvents of a given equation by breaking up its group into subgroups. Let us therefore set as the aim of what follows a first \NFolio{I}{140}fundamental problem, which we will call the \emph{group-theoretic} problem: \emph{Given the group of modular substitutions}
\[V(\omega) = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}, \quad \alpha\delta - \beta\gamma = 1,\]
\emph{list its subgroups and classify them according to suitable principles.}

But while the corresponding problem in the theory of the icosahedron, breaking up the finite group of order 60 into its subgroups, was easily solved, here we face a problem of extraordinary depth, and for that very reason, of course, of far greater interest. When we look into it later, we will find such a variety of subgroups of the modular group that we will be quite unable to survey them individually. Before long we will find ourselves obliged to single out for close study a very special kind of subgroup, which even by itself is varied enough.

All subgroups of the modular group, as we may say in advance, fall into \emph{two} classes in the following way. Write the substitutions of any given subgroup as 1, \(v_1\), \(v_2 \cdots\)\Fn{In this abbreviated notation, the identity substitution is, as usual, denoted by 1.}. Their number can likewise be infinite. Then, by elementary group theory, we can arrange the whole group in the table
\[\begin{array}{llll} 1, & v_1, & v_2, & v_3 \cdots \\ V_1, & v_1 V_1, & v_2 V_1, & v_3 V_1 \cdots \\ V_2, & v_1 V_2, & v_2 V_2, & v_3 V_2 \cdots \\ \hdotsfor{4} \\ \hdotsfor{4}.\end{array}\]
It is set up so that the first row contains the substitutions of the subgroup, while the substitution \(V\) added in each new row must not occur in any previous row. Now we distinguish the case in which our table needs an \emph{infinite} number of rows before it can exhaust the entire group of modular substitutions from the case in which a finite number of rows suffices. As we can easily see, the number does not depend on the particular choice of substitutions \(V_i\) and thus \emph{is a property of the subgroup}. We call it the subgroup's \emph{index with respect to the whole group of modular substitutions.} The index thus indicates, so to speak, what fraction of all the substitutions belongs to the subgroup. Later we will deal mostly \NFolio{I}{141}with subgroups of finite index. These are just the subgroups that lead to the algebraic resolvents of the modulus equation that we spoke of in the preceding section.

\SecHead{\SecMark{1-1-4-s15}{§ 15. The function-theoretic fundamental problem}}{§ 15.}{The function-theoretic fundamental problem.}
To each system of conjugate subgroups of the kind specified in the problem of the preceding section belongs a resolvent of the modulus equation\Fn{For the point of view behind this, cf. “Ikos.” I, ch. 4 § 3.}. To set up such a resolvent of our transcendental modulus equation, we proceed in principle just as the corresponding rules prescribe for algebraic equations. By a convergent process we will find a single-valued function of the roots of the modulus equation whose value remains unchanged when we subject those roots to the permutations of a given subgroup, but changes under every other permutation. This function is a root of the resolvent.

Here we return in detail to the situation already touched on at the end of \Go{en-1-1-4-s13}{§ 13}, which arose from the fact that the modulus equation is its own Galois resolvent. As we know, every root of the modulus equation is a linear function of a single root \(\omega\). The vague idea of a single-valued function of infinitely many roots, to be found by a convergent process, becomes the idea of a \emph{single-valued (analytic) function of the single quantity \(\omega\)}. And if the former kept its value unchanged under the permutations of a given subgroup, and only under those, \emph{then the latter will remain unchanged when we apply to its argument \(\omega\) a modular substitution \(\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}\), \(\alpha\delta - \beta\gamma = 1\) of the subgroup that is holohedrically isomorphic, in the way we know, to that permutation subgroup. It will change, however, whenever we apply to \(\omega\) any other modular substitution.}

From now on we call such a \emph{single-valued} function of \(\omega\) a \emph{modular function}, or, for an obvious reason, an \emph{elliptic modular function}\Fn{Mr. Dedekind first used this term in the fundamental paper in Cr. J. vol. 83 that we will mention in a moment.}, and say of the modular function just described \emph{that it belongs to the subgroup of modular substitutions in question.} It will then satisfy an equation with the variable parameter \(J\) that gives a resolvent of the modulus equation \NFolio{I}{142}for that subgroup. But without speaking yet of the resolvents themselves, let us formulate our \emph{second, function-theoretic fundamental problem} as follows: \emph{We are to find modular functions belonging to subgroups of modular substitutions.} In the course of solving this problem, \(\omega\) for the time being sheds its character as a root of the modulus equation altogether \emph{and itself becomes an independently varying quantity.} Once we have found a modular function belonging to a given subgroup, we add a second task to the function-theoretic fundamental problem: \emph{We are to find explicitly how this modular function is related to the parameter \(J\).} In this way we will actually learn the outward form of the resolvent in question as well.

The means at our disposal for solving the problem are of various kinds. As we have already indicated, we will be interested especially in modular functions that are algebraic functions of \(J\). And what is particularly important here is that \emph{by making proper use of the modular tessellation of the \(\omega\) half-plane}, we can find by geometric means what we need and where to begin if we are to apply \emph{Riemann's theory of algebraic functions} successfully\Fn{We must, of course, put off explaining this theorem in more detail and merely cite the following pioneering papers on this point: Dedekind, \emph{Schreiben an Hrn. Borchardt über die Theorie der elliptischen Modulfunctionen}, Crelle's Journ. vol. 83 (1877); Klein, \emph{Über die Transformation der elliptischen Functionen und die Auflösung der Gleichungen \(5^{\text{ten}}\) Grades, Über die Erniedrigung der Modulgleichungen, Über die Transformation siebenter Ordnung der elliptischen Functionen}, Math. Ann. vol. 14 (1878).}. Beyond the theory of algebraic functions, we will later draw in particular on the theory of \emph{doubly periodic} functions to help solve our function-theoretic problem. The material in the next chapter, taken from the ordinary theory of elliptic functions, was chosen mainly with this in mind.

We have already met some modular functions in the preceding chapters. Indeed, we will learn to prove the theorem\Fn{“Ikos.” p. 132 ff.} that all \(s\)-functions with \(\nu_1 = 2\), \(\nu_2 = 3\), and arbitrary \(\nu_3 = n\) become elliptic modular functions when we write them in the form
\[s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J(\omega)\right). \tag{1}\]
\NFolio{I}{143}In particular, the irrationalities of the regular solids then give the modular functions
\[\lambda(J(\omega)), \quad \xi(J(\omega)), \quad \mu(J(\omega)), \quad \zeta(J(\omega)), \tag{2}\]
which we will later denote for short by \(\lambda(\omega)\), \(\xi(\omega)\), \(\mu(\omega)\), \(\zeta(\omega)\). Thus the equations of the regular solids represent resolvents of finite degree of the modulus equation and accordingly define subgroups of finite index in the modular group. In contrast, all functions (1) for \(n > 5\) give examples of modular functions belonging to subgroups of infinite index. Above all, however, \emph{the function \(J(\omega)\) itself must stand as the prototype of the elliptic modular functions}; but for this function all the general group-theoretic and algebraic considerations of the last few sections become meaningless, since it belongs, of course, to the whole group of modular substitutions. \(J(\omega)\) is rationally known from the start, and it would indeed be trivial to call \(x - J = 0\) a resolvent of the modulus equation as well.

\SecHead{\SecMark{1-1-4-s16}{§ 16. Elliptic modular forms}}{§ 16.}{Elliptic modular forms.}
We originally met the modular substitutions in the homogeneous form
\[\omega_1' = \alpha\omega_1 + \beta\omega_2, \quad \omega_2' = \gamma\omega_1 + \delta\omega_2\tag{1}\]
and only later went on to the inhomogeneous form
\[\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}.\tag{2}\]
Now notice that it is not only substitution (1) but also the other substitution
\[\omega_1' = - \alpha\omega_1 - \beta\omega_2, \quad \omega_2' = - \gamma\omega_1 - \delta\omega_2\]
that gives (2) when we pass to inhomogeneous notation. In (2), after all, changing the signs of the four coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) at once makes no difference. We must therefore say that there are always \emph{two} homogeneous modular substitutions for each inhomogeneous one. And if we call the group of the former simply the \emph{“homogeneous modular group”}, \emph{there is a hemihedral isomorphism between it and the inhomogeneous modular group.}

The homogeneous substitutions came to the fore at the start of this chapter, when we used differentiation to construct the modular forms \(g_2(\omega_1, \omega_2)\), \(g_3(\omega_1, \omega_2)\), \(\Delta(\omega_1, \omega_2)\) from the modular function \(J(\omega)\). But now \(J(\omega)\) is only a first member of an infinite sequence of \NFolio{I}{144}modular functions corresponding to the infinitely many subgroups of modular substitutions. We will now see that by differentiation we can pass from all of them to homogeneous functions of \(\omega_1\), \(\omega_2\) that belong to subgroups of homogeneous substitutions just as the modular functions belong to inhomogeneous subgroups. But it is better to define these homogeneous functions of \(\omega_1\), \(\omega_2\), which we now call “modular forms” in general, independently: \emph{An elliptic modular form is to be a single-valued homogeneous function of positive or negative integral dimension in \(\omega_1\), \(\omega_2\) that remains unchanged when we apply the substitutions of a subgroup of the homogeneous modular group to its arguments.} Here again, we say that \emph{the modular form belongs to this subgroup.}

When later on, especially in the fourth part, we work primarily with modular forms, this is certainly the more comprehensive approach, since it gives us the simplest way back to modular functions. Indeed, two modular forms of the same dimension belonging to one and the same subgroup have a quotient that is a modular function belonging to the corresponding inhomogeneous subgroup. We have already seen, for the whole group, that \(g_2^3\) and \(\Delta\) are modular forms of the same dimension, namely \((-12)\), and we represented the modular function \(J\) as their quotient. To begin with, though (in the third part), we will construct modular functions first and only then go up to modular forms. This way of proceeding will fit the geometric methods that come into play in the second and third parts.

\ShortRule
We have now defined all the important concepts for what follows, as far as we could on the basis of the preceding chapters. The next chapter, as we have already said, begins with parts of the theory of doubly periodic functions that we will need to have on hand later. In the succeeding parts, we will then set about solving the two fundamental problems we have formulated, one after the other.

\clearpage
\UnitStart{1-1-5}{3}{I, 5. Analytic representations of doubly periodic functions and modular forms}{4}
\NFolio{I}{145}\ChapNo{Chapter 5.}\ChapTitle{Analytic representations of doubly periodic functions and modular forms.}
Now that the fundamental properties of the functions \(J(\omega)\), \(g_2(\omega_1, \omega_2)\) and so on have been derived in the preceding chapters, we will want analytic representations for them as well, valid throughout their domain of definition. The simplest way to get these is from the analytic representations of doubly periodic functions, to which we meant to return here in any case. We will use these functions repeatedly in the last two parts of this work, so it seems desirable to bring together here a number of formulas for doubly periodic functions, to make it easy to refer back to them. They will also suffice to give the promised representations for \(J\), \(g_2\) and so on.

For almost all of what follows we must do without a systematic development; it must suffice on that score to refer, in each case, to the relevant discussions in the works of Schwarz and Halphen already mentioned in the introduction, \Go{en-f-I-1}{p. 1}. We cite them simply as S. and H., giving the page number.

\SecHead{\SecMark{1-1-5-s1}{§ 1. Differences in notation}}{§ 1.}{Differences in notation.}
To make the works just mentioned easy to use, let us first point out a few differences between our own notation and the one Weierstrass used in the theory of elliptic functions. A first difference concerns the notation for the \emph{periods}. If \(u\) is the integral of the first kind, Weierstrass gets the two quantities he calls \(\omega\) and \(\omega'\) by integrating \(du\) in two different ways from one branch point to another, a procedure quite customary in the older theory \NFolio{I}{146}as well. But this gives us only \emph{half}-periods, as we learned above in the second chapter. A closer comparison shows that the precise relation between the two notations is this:
\[\omega_1 = 2\omega', \quad \omega_2 = 2\omega. \tag{1}\]

The notation for the periods of the integral of the second kind differs in just the same way. Here we have the relation
\[\eta_1 = 2\eta', \quad \eta_2 = 2\eta, \tag{2}\]
where \(\eta_1\), \(\eta_2\) are the symbols already used in the preceding chapter (\Go{en-f-I-116}{p. 116} ff.), while \(\eta\), \(\eta'\) are Weierstrass’s symbols for the periods of the integral of the second kind.

For the \emph{ratio of the periods} \(\omega_1\), \(\omega_2\), Hermite’s notation
\[\omega = \frac{\omega_1}{\omega_2}\tag{3}\]
became established in the older work on modular functions. We are all the more glad to keep it since it is modeled exactly on the corresponding notation for the icosahedral irrationality. In Weierstrass’s theory we have
\[\frac{\omega'}{\omega} = \tau,\]
so that our \(\omega\) and Weierstrass’s \(\tau\) denote exactly the same quantity.

Next, the exponential quantity
\[r = e^{2\pi i \omega}\tag{4}\]
plays an important role as the \emph{expansion variable}. It too does not occur in this form in Weierstrass; instead, he writes
\[e^{\pi i \tau} = h,\]
a quantity otherwise usually denoted by \(q\), following Jacobi. So we simply have
\[r = h^2 = q^2, \tag{5}\]
and a third notation is thus introduced alongside Jacobi’s and Weierstrass’s. But we shall soon see that for precisely those quantities that Weierstrass added to Jacobi’s theory, the analytic representations are in \emph{integral} powers of \(r\) throughout. There is therefore no need in the first place to introduce, say, the square root of \(r\) in its place for these expansions. On the contrary, we shall see later that in a certain sense \(r\) is the only consistent choice of expansion variable for a part of Weierstrass’s \NFolio{I}{147}theory, just as for Jacobi’s theory the quantity \(q\) will turn out to be the best suited to the circumstances.

Apart from the points just named, we have been able to keep all the notation and assumptions of Schwarz’s work.

\SecHead{\SecMark{1-1-5-s2}{§ 2. The functions ℘(u) and ℘'(u); doubly periodic functions}}{§ 2.}{The functions \(\wp(u)\) and \(\wp'(u)\); doubly periodic functions.}
On the two-sheeted Riemann surface of ch. 2, let us specify Weierstrass’s normal integral of the first kind (I, 1, \Go{en-1-1-1-s15}{§ 15}) more precisely by taking \(y = \infty\) as the lower limit:
\[u = \int_{\infty}^{y} \frac{dy}{\sqrt{4y^3 - g_2 y - g_3}}. \tag{1}\]
If the path from \(\infty\) to a given upper limit \(y\) is changed, then by the results of ch. 2 the value of the integral can change by any sum of integral multiples of the periods, say \(m_1\omega_1 + m_2\omega_2\).

The algebraic functions on the two-sheeted surface are rational in \(y\) and \(\sqrt{4y^3 - g_2 y - g_3}\), that is, they can be written in the form
\[R\left(y, \sqrt{4y^3 - g_2 y - g_3}\right). \tag{2}\]
The theory of doubly periodic functions now arises from the problem of studying how the functions (2) depend on \(u\). To interpret this problem in Riemann’s sense is to take the complex \(u\)-plane in place of the two-sheeted \(y\)-surface as the basis for studying the functions (2), and then the very first thing to determine is how (1) maps that surface conformally onto the \(u\)-plane.

To see how, we cut the surface open with two cross-cuts, which we may take to follow the period paths of our initial branches \(\omega_1\), \(\omega_2\). The cut surface is simply connected and then maps onto an equally simply connected region lying entirely in the finite part of the \(u\)-plane. By choosing the “shape” of the cross-cuts suitably, we can arrange \emph{for this region to be the interior of a straight-sided parallelogram with vertices at \(u_0\), \(u_0 + \omega_1\), \(u_0 + \omega_2\), \(u_0 + \omega_1 + \omega_2\)}\Fn{This map is worked out in detail in Thomae, \emph{Abriss einer Theorie der complexen Functionen und der Thetafunctionen einer Veränderlichen} (Halle 1873), p. 104 ff., or in Königsberger, \emph{Vorlesungen über die Theorie der elliptischen Functionen} (Sixteenth lecture) (Leipzig 1874).}.

\NFolio{I}{148}On the uncut Riemann surface the integral \(u\), as a function of position, is infinitely many-valued, and every “branch” \(u'\) of this function, as we have already remarked, can be expressed in terms of a first branch \(u\) in the form
\[u' = u + m_1\omega_1 + m_2\omega_2.\tag{3}\]
We arrive at the theorem: \emph{The infinitely many branches of \(u(y, \sqrt{4y^3 - g_2 y - g_3})\) map the Riemann surface onto infinitely many congruent parallelograms which together cover the \(u\)-plane completely and without gaps.} Let us now shift this tessellation of the \(u\)-plane into parallelograms so that \(u_0\) in particular is the origin \(u = 0\) (cf. \Go{en-fig-1-037}{Fig. 37}). Even then we can say: \emph{Each of these parallelograms, which from now on we shall call period parallelograms, is in one-to-one correspondence with the Riemann surface.} In each parallelogram, however, we must always count only one of each pair of opposite sides as belonging to it\Fn{Consider how the tessellations of the plane for the \(s\)-functions of the second kind fit in here (\Go{en-f-I-106}{p. 106}, 107). In general, it is a very useful exercise to compare the conformal map we are discussing here with those discussed in ch. 3.}.

\Figure{1-037}{Fig.~37.}
Because the period parallelograms cover the \(u\)-plane \emph{just once}, an argument we have already used in ch. 3 now gives us the theorem that the functions (2), viewed as depending on \(u\), \emph{become single-valued functions of this argument.} They remain unchanged if we increase \(u\) by arbitrary integral multiples of \(\omega_1\) and \(\omega_2\); that is just why these quantities are called \emph{doubly periodic functions of \(u\).} In any one period parallelogram, a doubly periodic function \emph{takes every complex value the same number of times, because \((2)\) does so on the Riemann \NFolio{I}{149}surface.} If this number is \(n\), we speak of a \emph{doubly periodic function of degree \(n\).}

There is no doubly periodic function of degree one; one of degree two is, for example, \(y\), and one of degree three, finally, is \(\sqrt{4y^3 - g_2 y - g_3}\). As functions of \(u\) we write these two functions as follows:
\[\begin{gathered} y = \wp(u), \\ \sqrt{4y^3 - g_2 y - g_3} = \wp'(u). \end{gathered} \tag{4}\]
The relations between \(\wp\) and \(\wp'\) are then
\[\frac{d\wp(u)}{du} = \wp'(u), \quad \wp'^2(u) = 4\wp^3(u) - g_2\wp(u) - g_3. \tag{5}\]
\emph{By \((2)\) every doubly periodic function is rational in \(\wp(u)\) and \(\wp'(u)\).}

\SecHead{\SecMark{1-1-5-s3}{§ 3. Analytic representations of the functions ℘(u), ℘'(u)}}{§ 3.}{Analytic representations of the functions \(\wp(u)\), \(\wp'(u)\).}
There are a number of analytic representations of the doubly periodic functions \(\wp(u)\), \(\wp'(u)\), and we shall give them here. We begin with the expansions in ascending powers of \(u\)\Fn{Cf. S. p. 10 and 11, H. \Go{en-f-I-93}{p. 93}.}:
\[\begin{aligned} \wp(u) &= \frac{1}{u^2} + \frac{g_2}{2^2 \cdot 5} u^2 + \frac{g_3}{2^2 \cdot 7} u^4 + \frac{g_2^2}{2^4 \cdot 3 \cdot 5^2} u^6 + \frac{3 g_2 g_3}{2^4 \cdot 5 \cdot 7 \cdot 11} u^8 + \cdots \\ \wp'(u) &= - \frac{2}{u^3} + \frac{g_2}{2 \cdot 5} u + \frac{g_3}{7} u^3 + \frac{g_2^2}{2^3 \cdot 5^2} \cdot u^5 + \frac{3 g_2 g_3}{2 \cdot 5 \cdot 7 \cdot 11} u^7 + \cdots. \end{aligned} \tag{1}\]
Their coefficients are all \emph{integral rational functions of \(g_2\) and \(g_3\)}. From (1), using the theorems of \Go{en-1-1-5-s2}{§ 2}, we conclude that \(\wp(u)\) becomes algebraically infinite to order two at \(u = 0\) and hence at all points \(u = m_1\omega_1 + m_2\omega_2\), which we shall call the lattice points of the tessellation into parallelograms. At these same points \(\wp'(u)\) becomes algebraically infinite to order three. These are all the points of discontinuity of \(\wp(u)\) and \(\wp'(u)\). The circle of convergence of (1) is centered at \(u = 0\) and extends just as far as the nearest point of discontinuity. Let us note in particular \emph{that \(\wp(u)\) is even and \(\wp'(u)\) is odd as functions of \(u\).}

The properties of \(\wp(u)\) and \(\wp'(u)\) stand out still more clearly in their partial fraction expansions\Fn{Cf. S. p. 10 and 11, H. \Go{en-f-I-378}{p. 378}.}:
\[\begin{aligned} \wp(u) &= \frac{1}{u^2} + \sideset{}{'}\sum \left\{\frac{1}{(u - m_1\omega_1 - m_2\omega_2)^2} - \frac{1}{(m_1\omega_1 + m_2\omega_2)^2}\right\}, \\ \wp'(u) &= - 2 \sum \frac{1}{(u - m_1\omega_1 - m_2\omega_2)^3}. \end{aligned} \tag{2}\]
\NFolio{I}{150}Here the sums run over all pairs of integers \(m_1\), \(m_2\), except that the pair \(m_1 = m_2 = 0\) is to be left out of the first sum, as the superscript on the summation sign is meant to indicate. These series converge absolutely for every finite value of \(u\)\Fn{On this point, cf. Eisenstein’s paper already mentioned on \Go{en-f-I-24}{p. 24}, which is fundamental to the introduction of doubly periodic functions by means of their partial fraction expansions. In fact, that paper already defines the quantities \(\wp\), \(\wp'\), \(g_2\), \(g_3\), \(e_1\), \(e_2\), \(e_3\) of Weierstrass’s theory by their doubly infinite series. Formula (5) \Go{en-f-I-285}{p. 285} in Eisenstein’s Mathematische Abhandlungen is indeed identical with the algebraic relation (5) \Go{en-1-1-5-s2}{§ 2} of the text.}, though at a lattice point we must of course set aside the one term in each expansion (2) that becomes infinite there. We further conclude from (2) \emph{that \(\wp\) and \(\wp'\) are homogeneous functions of dimensions \((-2)\) and \((-3)\), respectively, in the three arguments \(u\), \(\omega_1\), \(\omega_2\)}, as of course we could just as well have read off from the original definition of our functions. If, to bring out their dependence on \(\omega_1\), \(\omega_2\) as well, we write them in full as
\[\wp(u\,|\,\omega_1, \omega_2), \quad \wp'(u\,|\,\omega_1, \omega_2),\]
these quantities can still depend on the periods only through the modular forms \(g_2\), \(g_3\), which by (1) already determine them completely. Thus they behave like these modular forms in that \emph{they too remain unchanged if a homogeneous modular substitution is applied to the periods.} Thus, with \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) any four integers with determinant 1, we have
\[\wp(u | \alpha\omega_1 + \beta\omega_2, \gamma\omega_1 + \delta\omega_2) = \wp(u\,|\,\omega_1, \omega_2),\tag{3}\]
and the corresponding formula for \(\wp'\). These formulas also follow from (2).

Finally, we give the trigonometric series\Fn{Cf. H. \Go{en-f-I-426}{p. 426}.}
\[\begin{aligned} \wp(u) &= - \frac{\eta_2}{\omega_2} + \left(\frac{\pi}{\omega_2}\right)^2 \cdot \frac{1}{\sin^2 \frac{\pi u}{\omega_2}} - \frac{8\pi^2}{\omega_2^2} \cdot \sum_{m=1}^{\infty} \frac{m r^m}{1 - r^m} \cos \frac{2m\pi u}{\omega_2}, \\ \wp'(u) &= - 2 \left(\frac{\pi}{\omega_2}\right)^3 \cdot \frac{\operatorname{cotg} \frac{\pi u}{\omega_2}}{\sin^2 \frac{\pi u}{\omega_2}} + \frac{16\pi^3}{\omega_2^3} \cdot \sum_{m=1}^{\infty} \frac{m^2 r^m}{1 - r^m} \sin \frac{2m\pi u}{\omega_2}, \end{aligned} \tag{4}\]
in which the periods no longer enter symmetrically.

\NFolio{I}{151}\SecHead{\SecMark{1-1-5-s4}{§ 4. Doubly infinite series for g₂ and g₃}}{§ 4.}{Doubly infinite series for \(g_2\) and \(g_3\).}
An elementary calculation turns the expansion (2) of \(\wp(u)\) just given into a series in ascending powers of \(u\)\Fn{Cf. H. \Go{en-f-I-366}{p. 366}.}. It reads:
\[\begin{aligned} \wp(u) = \frac{1}{u^2} &+ 2u \sideset{}{'}\sum \frac{1}{(m_1\omega_1 + m_2\omega_2)^3} + 3u^2 \sideset{}{'}\sum \frac{1}{(m_1\omega_1 + m_2\omega_2)^4} + \cdots \\ &+ (n + 1)u^n \sideset{}{'}\sum \frac{1}{(m_1\omega_1 + m_2\omega_2)^{n+2}} + \cdots. \end{aligned}\]
Comparing the coefficients of \(u^2\) and \(u^4\) with the corresponding coefficients in (1) \Go{en-1-1-5-s3}{§ 3} now gives \emph{the following doubly infinite series for the modular forms \(g_2\), \(g_3\):}
\[\begin{aligned} \frac{1}{60} g_2(\omega_1, \omega_2) &= \sideset{}{'}\sum \frac{1}{(m_1\omega_1 + m_2\omega_2)^4}, \\ \frac{1}{140} g_3(\omega_1, \omega_2) &= \sideset{}{'}\sum \frac{1}{(m_1\omega_1 + m_2\omega_2)^6}, \end{aligned} \tag{1}\]
where the summation signs have the same meaning as in (2) \Go{en-1-1-5-s3}{§ 3}. As Eisenstein showed, these expansions converge absolutely for all values of the periods \(\omega_1\), \(\omega_2\) whose ratio \(\omega\) is not real. In particular, then, they converge for values of \(\omega_1\), \(\omega_2\) that give a ratio \(\omega\) in the interior of the upper half-plane, and of course it is only for this region that we want representations of the modular forms \(g_2\), \(g_3\).

Some of the main properties of \(g_2\) and \(g_3\) are immediately apparent in (1): for example, that they are homogeneous of dimensions \((-4)\) and \((-6)\), respectively, in \(\omega_1\), \(\omega_2\), and that they are invariant under all homogeneous modular substitutions. Indeed, applying such a substitution only rearranges the terms in (1).

Given how readily the series (1) and expansions of the same kind show that they are modular forms, it was natural to take them as the starting point for studying \(g_2\) and \(g_3\), simply defining these quantities by (1). This gives us the beginnings of a theory of modular forms independent of the theory of doubly periodic functions, an approach that Mr. Hurwitz has in fact carried through\Fn{See Hurwitz, \emph{Grundlagen einer independenten Theorie der elliptischen Modulfunctionen und Theorie der Multiplicatorgleichungen erster Stufe}, Math. Ann. vol. 18, p. 528 (1881).}. On this basis the paper \NFolio{I}{152}begins by developing a theory of the modular forms that belong to the whole group of modular substitutions. But it also seems possible to construct modular forms directly for subgroups made up of modular substitutions, as suggested on \Go{en-f-I-560}{p. 560} of Hurwitz’s paper\Fn{Mr. Poincaré used this “method of direct construction” in a still more general way, and went on to make it the very foundation of his treatment of functions with linear transformations into themselves. See Poincaré’s many papers published since 1881 in the Comptes Rendus, Math. Ann. vol. 19, and the Acta mathematica.}. We must content ourselves here with this suggestion; unfortunately, what we do later does not bring us back to this idea either.

\SecHead{\SecMark{1-1-5-s5}{§ 5. Singly infinite series for g₂, g₃ and the periods η₁, η₂}}{§ 5.}{Singly infinite series for \(g_2\), \(g_3\) and the periods \(\eta_1\), \(\eta_2\).}
Other representations of \(g_2\) and \(g_3\) follow from (4) \Go{en-1-1-5-s3}{§ 3}, along with expansions for the periods \(\eta_1\), \(\eta_2\). If we expand the term \(\left(\frac{\pi}{\omega_2}\right)^2 \cdot \frac{1}{\sin^2 \frac{\pi u}{\omega_2}}\) that appears in the cited representation of \(\wp(u)\) in a series of powers of \(u\), we get the following representation of \(\wp(u)\):
\[\begin{aligned} \wp(u) - \frac{1}{u^2} = - \frac{\eta_2}{\omega_2} &+ \frac{1}{3}\left(\frac{\pi}{\omega_2}\right)^2 + \frac{1}{3 \cdot 5}\left(\frac{\pi}{\omega_2}\right)^4 u^2 + \frac{2}{3 \cdot 7 \cdot 9}\left(\frac{\pi}{\omega_2}\right)^6 u^4 + \cdots \\ &- 8\left(\frac{\pi}{\omega_2}\right)^2 \cdot \sum_{m=1}^{\infty} \frac{m r^m}{1 - r^m} \cos \frac{2m\pi u}{\omega_2}. \end{aligned}\]
Now take the second and fourth derivatives as well, and set \(u = 0\) in the three formulas that result. We then have:
\[\begin{aligned} \left\{\wp(u) - \frac{1}{u^2}\right\}_{u=0} &= - \frac{\eta_2}{\omega_2} + \frac{1}{3}\left(\frac{\pi}{\omega_2}\right)^2 - 8\left(\frac{\pi}{\omega_2}\right)^2 \cdot \sum_{m=1}^{\infty} \frac{m r^m}{1 - r^m}, \\ \left\{\wp''(u) - \frac{6}{u^4}\right\}_{u=0} &= \frac{2}{15}\left(\frac{\pi}{\omega_2}\right)^4 + 32\left(\frac{\pi}{\omega_2}\right)^4 \cdot \sum_{m=1}^{\infty} \frac{m^3 r^m}{1 - r^m}, \\ \left\{\wp''''(u) - \frac{120}{u^6}\right\}_{u=0} &= \frac{16}{7 \cdot 9}\left(\frac{\pi}{\omega_2}\right)^6 - 128\left(\frac{\pi}{\omega_2}\right)^6 \cdot \sum_{m=1}^{\infty} \frac{m^5 r^m}{1 - r^m}. \end{aligned}\]
Now calculate the same values at zero the other way, from the representations (1) \Go{en-1-1-5-s3}{§ 3}, which give 0, \(\frac{g_2}{10}\), \(\frac{6g_3}{7}\) in that order. Equating the values found in the two ways gives us first \emph{the new expansions for \(g_2\) and \(g_3\)}\Fn{Cf. H. \Go{en-f-I-446}{p. 446}. In the paper just mentioned, Mr. Hurwitz passed from formulas (1) \Go{en-1-1-5-s4}{§ 4} to the representations of \(g_2\), \(g_3\) above without using doubly periodic functions.}: \NFolio{I}{153}\[\begin{aligned} \left(\frac{\omega_2}{2\pi}\right)^4 g_2 &= \frac{1}{12} + 20 \sum_{m=1}^{\infty} \frac{m^3 r^m}{1 - r^m}, \\ \left(\frac{\omega_2}{2\pi}\right)^6 g_3 &= \frac{1}{216} - \frac{7}{3} \sum_{m=1}^{\infty} \frac{m^5 r^m}{1 - r^m}. \end{aligned} \tag{1}\]
Next, comparing the two values for \(\left\{\wp(u) - \frac{1}{u^2}\right\}_{u=0}\) gives a representation of the period \(\eta_2\) of the integral of the second kind. From this, using Legendre’s relation, we then get a representation of the same kind for \(\eta_1\). We arrive at:
\[\begin{aligned} \frac{3\eta_2\omega_2}{\pi^2} &= 1 - 24 \sum_{m=1}^{\infty} \frac{m r^m}{1 - r^m}, \\ \frac{3\eta_1\omega_1}{\pi^2} &= - \frac{6i\omega}{\pi} + \omega^2 - 24\omega^2 \sum_{m=1}^{\infty} \frac{m r^m}{1 - r^m}. \end{aligned} \tag{2}\]

The domain of convergence of all these expansions (1), (2) is the unit disk in the \(r\)-plane. In fact, for every \(\omega\) in the upper half-plane the absolute value of \(r = e^{2\pi i \omega}\) is less than 1, while for real \(\omega\) it is equal to 1. Thus the expansions (1), (2) can be used directly throughout the upper \(\omega\) half-plane, the only region that concerns us. In the lower \(\omega\) half-plane the series expansions (1), (2) no longer converge.

The point at infinity on the imaginary \(\omega\)-axis gives \(r = 0\) and so corresponds to the origin of the \(r\)-plane. Here (1) gives as the limiting value of \(g_2\) the expression
\[g_2 = \frac{4}{3} \cdot \left(\frac{\pi}{\omega_2}\right)^4,\]
which indeed agrees with (2) \Go{en-f-I-127}{p. 127}.

\SecHead{\SecMark{1-1-5-s6}{§ 6. Product representation of the discriminant Δ; the modulus equation in explicit form}}{§ 6.}{Product representation of the discriminant \(\Delta\); the modulus equation in explicit form.}
With the aid of relations (2) \Go{en-f-I-122}{p. 122}, we can pass from the representations of \(\eta_1\), \(\eta_2\) just given to a very important product representation of the discriminant \(\Delta\). Formulas (2) of the preceding section allow us to write:
\[\begin{aligned} \frac{6i}{\pi} \eta_2 &= \frac{\partial \log \Delta}{\partial \omega_1} = \frac{\partial}{\partial \omega_1} \left\{2i\pi\omega + 24 \sum_{m=1}^{\infty} \log (1 - r^m)\right\}, \\ - \frac{6i}{\pi} \eta_1 &= \frac{\partial \log \Delta}{\partial \omega_2} = \frac{\partial}{\partial \omega_2} \left\{\log \omega_2^{-12} + 2\pi i \omega + 24 \sum_{m=1}^{\infty} \log (1 - r^m)\right\}. \end{aligned}\]
\NFolio{I}{154}If we integrate both equations and combine them to find the constants of integration, we get:
\[\log \Delta = \text{const.} + \log \omega_2^{-12} + 2\pi i \omega + \sum_{m=1}^{\infty} \log (1 - r^m)^{24}.\]
Writing \(c\) for a numerical factor, we thus have:
\[\Delta = \frac{c}{\omega_2^{12}} r \prod_{m=1}^{\infty} (1 - r^m)^{24}.\]
To find the factor \(c\), we go back to (5) \Go{en-f-I-129}{p. 129}, which at \(r = 0\) gives \(\left(\frac{2\pi}{\omega_2}\right)^{12} \cdot r\) as the value of \(\Delta\) to a first approximation. Hence \(c = (2\pi)^{12}\), and \emph{we get the product representation of the discriminant}\Fn{For the derivation of (1), see in particular Hurwitz in Math. Ann. vol. 18, p. 551, 552. The fundamental function \(\eta(\omega)\) in Dedekind’s work on elliptic modular functions (besides the paper already mentioned in Crelle’s Journ. vol. 83, see also the \emph{Erläuterungen zu Riemann's Fragmenten über die Grenzfälle der elliptischen Modulfunctionen} in Riemann’s Werke, p. 438) is identical with \(\sqrt{\frac{\omega_2}{2\pi}} \cdot \sqrt[24]{\Delta}\).}:
\[\Delta(\omega_1, \omega_2) = \left(\frac{2\pi}{\omega_2}\right)^{12} r \prod_{m=1}^{\infty} (1 - r^m)^{24}. \tag{1}\]

This product gives the value of \(\Delta\) at every point \(\omega\) in the interior of the upper \(\omega\) half-plane. That \(\Delta\) vanishes at every rational point of the real \(\omega\)-axis, that is, at the cusps of the modular triangles, is just as plain to see from (1) as that no further zero of \(\Delta\) can lie in the interior of the upper half-plane.

The representations we have found for \(g_2\), \(g_3\), \(\Delta\) now give us, finally, \emph{the explicit representation of the modulus equation}, in the form:
\[\begin{aligned} J : J - 1 : 1 = &\left(\frac{1}{12} + 20 \sum_{m=1}^{\infty} \frac{m^3 e^{2m\pi i \omega}}{1 - e^{2m\pi i \omega}}\right)^3 \\ &: 27 \left(\frac{1}{216} - \frac{7}{3} \sum_{m=1}^{\infty} \frac{m^5 e^{2m\pi i \omega}}{1 - e^{2m\pi i \omega}}\right)^2 \\ &: e^{2\pi i \omega} \prod_{m=1}^{\infty} (1 - e^{2m\pi i \omega})^{24}. \end{aligned} \tag{2}\]

\NFolio{I}{155}\SecHead{\SecMark{1-1-5-s7}{§ 7. The function σ(u|ω₁, ω₂)}}{§ 7.}{The function \(\sigma(u\,|\,\omega_1,\penalty300  \omega_2)\).}
What we have just given completes our discussion in the fourth chapter. The theorems about the \(\sigma\)- and \(\vartheta\)-functions that now follow will not be used until we come to the fourth part below. We nevertheless add them here so that we need not make another digression later.

We first form the integral\Fn{Notice that the series expansion appended here, as in (3) just below, determines the constant of integration in each case as well.}
\[Z(u) = \int \wp(u) du = - \frac{1}{u} + \frac{g_2}{2^2 \cdot 3 \cdot 5} \cdot u^3 + \frac{g_3}{2^2 \cdot 5 \cdot 7} u^5 + \cdots, \tag{1}\]
which the substitution
\[\wp(u) = y, \quad du = \frac{dy}{\sqrt{4y^3 - g_2 y - g_3}}\]
shows at once to be an \emph{integral of the second kind} (cf. \Go{en-f-I-33}{p. 33}). Accordingly we have the formulas
\[Z(u + \omega_1) = Z(u) - \eta_1, \quad Z(u + \omega_2) = Z(u) - \eta_2, \tag{2}\]
as well as the theorem that \(Z(u)\) becomes infinite at the lattice points \(m_1\omega_1 + m_2\omega_2\) like
\[- \frac{1}{u - m_1\omega_1 - m_2\omega_2}.\]
If we integrate once more,
\[\int Z(u) du = - \log u + \frac{g_2}{2^4 \cdot 3 \cdot 5} \cdot u^4 + \frac{g_3}{2^3 \cdot 3 \cdot 5 \cdot 7} u^6 + \cdots,\tag{3}\]
and then pass to
\[\sigma(u\,|\,\omega_1, \omega_2) = e^{-\int Z(u) du} = u - \frac{g_2}{2^4 \cdot 3 \cdot 5} u^5 - \frac{g_3}{2^3 \cdot 3 \cdot 5 \cdot 7} u^7 - \cdots, \tag{4}\]
we have a function \emph{that has a simple zero at each lattice point and is finite and nonzero everywhere else in the finite \(u\)-plane.}

The Weierstrass \(\sigma\)-function we have found in this way turns out to be fundamental to the whole theory of doubly periodic functions. Its most essential properties are the following. It is an \emph{odd function of its first argument}:
\[\sigma(-u) = - \sigma(u). \tag{5}\]
In its \emph{three} arguments \(u\), \(\omega_1\), \(\omega_2\) it is \emph{homogeneous of dimension one}:
\[\sigma(\nu u | \nu\omega_1, \nu\omega_2) = \nu\sigma(u\,|\,\omega_1, \omega_2). \tag{6}\]
\NFolio{I}{156}Under modular substitutions it behaves like a \emph{modular form belonging to the whole group}:
\[\sigma(u | \alpha\omega_1 + \beta\omega_2, \gamma\omega_1 + \delta\omega_2) = \sigma(u\,|\,\omega_1, \omega_2). \tag{7}\]
Finally, when \(u\) is increased by periods it acquires \emph{an exponential quantity as a factor}. Indeed, (2) readily gives the formulas
\[\sigma(u + \omega_1) = - e^{\eta_1\left(u + \frac{\omega_1}{2}\right)} \cdot \sigma(u), \quad \sigma(u + \omega_2) = - e^{\eta_2\left(u + \frac{\omega_2}{2}\right)} \cdot \sigma(u), \tag{8}\]
from which we can use Legendre’s relation to pass to the more general one\Fn{For all of this, cf. S. p. 5 ff., H. ch. 6.}:
\[\begin{gathered} \sigma(u + m_1\omega_1 + m_2\omega_2) = \\ (-1)^{m_1 m_2 + m_1 + m_2} \cdot e^{(m_1\eta_1 + m_2\eta_2)\left(u + \frac{m_1\omega_1 + m_2\omega_2}{2}\right)} \cdot \sigma(u). \end{gathered} \tag{9}\]

\SecHead{\SecMark{1-1-5-s8}{§ 8. Product representation of the σ-function}}{§ 8.}{Product representation of the \(\sigma\)-function.}
Of the analytic representations of the \(\sigma\)-function, we have already met the series in positive powers of \(u\) just above, in (4) \Go{en-1-1-5-s7}{§ 7}. It converges for all finite values of \(u\), provided the period ratio \(\omega\) is not real. For a fundamental representation in the form of a doubly infinite product, see S. p. 5, formula (1). We skip it, since we shall not use it later. What matters to us, on the other hand, is the following product representation\Fn{Cf. S. p. 8, H. \Go{en-f-I-400}{p. 400}.}:
\[\begin{aligned} \sigma(u\,|\,\omega_1, \omega_2) = &\frac{\omega_2}{\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \sin \frac{\pi u}{\omega_2} \cdot \\ &\prod_{m=1}^{\infty} \frac{\sin \left(m\omega - \frac{u}{\omega_2}\right)\pi \cdot \sin \left(m\omega + \frac{u}{\omega_2}\right)\pi}{\sin^2 m\omega\pi}. \end{aligned} \tag{1}\]

With the notation
\[e^{2\pi i \omega} = r, \quad e^{\frac{2\pi i u}{\omega_2}} = z,\]
this expansion also takes the following forms:
\[\sigma(u) = \frac{\omega_2}{\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \sin \frac{\pi u}{\omega_2} \cdot \prod_{m=1}^{\infty} \frac{1 - 2r^m \cos \frac{2\pi u}{\omega_2} + r^{2m}}{(1 - r^m)^2}, \tag{2}\]
\[\sigma(u) = \frac{\omega_2}{\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \frac{z^{\frac{1}{2}} - z^{-\frac{1}{2}}}{2i} \cdot \prod_{m=1}^{\infty} \frac{1 - r^m z^{-1}}{1 - r^m} \cdot \prod_{m=1}^{\infty} \frac{1 - r^m z}{1 - r^m}. \tag{3}\]

\NFolio{I}{157}\SecHead{\SecMark{1-1-5-s9}{§ 9. Representation of doubly periodic functions in terms of σ(u)}}{§ 9.}{Representation of doubly periodic functions in terms of \(\sigma(u)\).}
An important use of the \(\sigma\)-function is to represent doubly periodic functions of degree \(n\)\Fn{Cf. S. p. 15, H. \Go{en-f-I-209}{p. 209} ff.}. Let \(\varphi(u)\) be such a function, with its \(n\) zeros in a first period parallelogram at \(u = a_1\), \(a_2, \cdots a_n\), while its \(n\) points of discontinuity in the same parallelogram are at \(u = b_1\), \(b_2, \cdots b_n\). By Abel’s theorem\Fn{See, for example, H. \Go{en-f-I-215}{p. 215}.}, these values of \(u\) then satisfy the relation
\[\sum_{i=1}^{n} (b_i - a_i) = m_1\omega_1 + m_2\omega_2, \tag{1}\]
where \(m_1\), \(m_2\) are two fixed integers. Now to represent \(\varphi(u)\) in terms of the \(\sigma\)-function, form the quotient
\[\frac{\sigma(u - a_1) \sigma(u - a_2) \cdots \sigma(u - a_n)}{\sigma(u - b_1) \sigma(u - b_2) \cdots \sigma(u - b_n)}.\]
It is a single-valued function of \(u\) with exactly the same zeros and points of discontinuity as \(\varphi(u)\). When \(u\) is increased by periods, the quotient behaves just like the exponential quantity
\[e^{(m_1\eta_1 + m_2\eta_2)u},\]
as we see from (8) \Go{en-1-1-5-s7}{§ 7}. But in the whole finite \(u\)-plane this exponential quantity is nowhere zero or infinite. \emph{So the combination}
\[e^{-(m_1\eta_1 + m_2\eta_2)u} \cdot \frac{\sigma(u - a_1) \sigma(u - a_2) \cdots \sigma(u - a_n)}{\sigma(u - b_1) \sigma(u - b_2) \cdots \sigma(u - b_n)}\]
\emph{represents a doubly periodic function with the zeros and points of discontinuity of \(\varphi(u)\).} By familiar theorems, it can differ from \(\varphi(u)\) only by a factor independent of \(u\), so that we get the following representation of \(\varphi(u)\):
\[\varphi(u) = C \cdot e^{-(m_1\eta_1 + m_2\eta_2)u} \cdot \frac{\sigma(u - a_1) \sigma(u - a_2) \cdots \sigma(u - a_n)}{\sigma(u - b_1) \sigma(u - b_2) \cdots \sigma(u - b_n)}. \tag{2}\]

Examples of this general formula are the representations\Fn{Cf. H. \Go{en-f-I-196}{p. 196}.} of \(\wp(u)\) and \(\wp'(u)\). If \(\wp(u)\) vanishes at \(u = a\), we have
\[\begin{aligned} \wp(u) &= - \frac{\sigma(u - a) \cdot \sigma(u + a)}{\sigma^2(a) \cdot \sigma^2(u)}, \\ \wp'(u) &= - \frac{2\sigma\left(u - \frac{\omega_1}{2}\right) \cdot \sigma\left(u - \frac{\omega_2}{2}\right) \cdot \sigma\left(u + \frac{\omega_1 + \omega_2}{2}\right)}{\sigma\left(\frac{\omega_1}{2}\right) \cdot \sigma\left(\frac{\omega_2}{2}\right) \cdot \sigma\left(\frac{\omega_1 + \omega_2}{2}\right) \cdot \sigma^3(u)}. \end{aligned} \tag{3}\]
\NFolio{I}{158}The same line of reasoning also makes it easy to prove
\[\wp(u) - \wp(v) = - \frac{\sigma(u - v) \cdot \sigma(u + v)}{\sigma^2(u) \cdot \sigma^2(v)}\tag{4}\]
\Fn{From (3) one easily infers \(e_1 = \wp\left(\frac{\omega_1}{2}\right)\), \(e_2 = \wp\left(\frac{\omega_2}{2}\right)\), \(e_3 = \wp\left(\frac{\omega_1 + \omega_2}{2}\right)\).}.

\SecHead{\SecMark{1-1-5-s10}{§ 10. The functions σλ, μ(u|ω₁, ω₂)}}{§ 10.}{The functions \(\sigma_{\lambda, \mu}(u\,|\,\omega_1,\penalty300  \omega_2)\).}
It will be particularly fruitful for us to consider the case of formula (2) \Go{en-1-1-5-s9}{§ 9} in which all \(n\) zeros of \(\varphi(u)\) coincide at a single point \(u = a\), and likewise all \(n\) points of discontinuity at a single point \(u = b\). Let us further assume, in particular, that \(u = b\) is the origin of the \(u\)-plane, so that by (1) \Go{en-1-1-5-s9}{§ 9} we have
\[a = \frac{\lambda\omega_1 + \mu\omega_2}{n},\tag{1}\]
with \emph{integers} \(\lambda\), \(\mu\). Here we may restrict \(\lambda\) and \(\mu\) to the values \(\lambda\), \(\mu = 0,\penalty300  1,\penalty300  2,\penalty300  \cdots (n - 1)\). Since, in addition, the combination \(\lambda = \mu = 0\) makes \(\varphi(u)\) a constant independent of \(u\) and so need not be considered any further, there are \((n^2 - 1)\) usable combinations \(\lambda\), \(\mu\) left. There are just as many corresponding functions, which we write as
\[\varphi_{\lambda, \mu}(u) = C_{\lambda, \mu} e^{(\lambda\eta_1 + \mu\eta_2)u} \cdot \frac{\sigma^n\left(u - \frac{\lambda\omega_1 + \mu\omega_2}{n}\right)}{\sigma^n(u)}.\]

Now a very important point here is \emph{that the \(n\)th root of any one of these quantities is still a single-valued function of \(u\):}
\[\tau_{\lambda, \mu}(u) = \sqrt[n]{\varphi_{\lambda, \mu}(u)} = c_{\lambda, \mu} \cdot e^{\frac{\lambda\eta_1 + \mu\eta_2}{n} \cdot u} \cdot \frac{\sigma\left(u - \frac{\lambda\omega_1 + \mu\omega_2}{n}\right)}{\sigma(u)}. \tag{2}\]
This function vanishes just once in the parallelogram and becomes infinite just once, but in general, increasing \(u\) by periods multiplies it by an \(n\)th root of unity. \emph{Indeed, from \((9)\) § \(7\) we readily find:}
\[\tau_{\lambda, \mu}(u + m_1\omega_1 + m_2\omega_2) = e^{\frac{2i\pi}{n}(m_1\mu - m_2\lambda)} \cdot \tau_{\lambda, \mu}(u). \tag{3}\]

The constant \(c_{\lambda, \mu}\), which can be chosen separately for each of our \((n^2 - 1)\) functions, need not concern us at all here. We do want to mention in passing, though, that it will be determined in a distinctive way in a later part. It need only be independent of \(u\); it may perfectly well still be a function of the periods. To make our functions \NFolio{I}{159}behave as simply as possible under modular substitutions later on, we shall find it convenient to introduce the following quantity\Fn{Klein gave the \(\sigma_{\lambda, \mu}(u)\) in this form in the first part of the paper \emph{Über die elliptischen Normalcurven der \(n^{\text{ten}}\) Ordnung und zugehörige Modulfunctionen der \(n^{\text{ten}}\) Stufe} (Abh. der Kgl. Sächs. Ges. d. W. vol. 13, no. 4, 1885).}:
\[\sigma_{\lambda, \mu}(u\,|\,\omega_1, \omega_2) = e^{\frac{\lambda\eta_1 + \mu\eta_2}{n}\left(u - \frac{\lambda\omega_1 + \mu\omega_2}{2n}\right)} \sigma\left(u - \frac{\lambda\omega_1 + \mu\omega_2}{n}\right). \tag{4}\]
In particular, then, \(\sigma_{0, 0}(u) = \sigma(u)\), and we have:
\[\tau_{\lambda, \mu}(u\,|\,\omega_1, \omega_2) = \frac{\sigma_{\lambda, \mu}(u\,|\,\omega_1, \omega_2)}{\sigma(u\,|\,\omega_1, \omega_2)}. \tag{5}\]
Without going into the significance of this choice for \(c_{\lambda, \mu}\) here, let us nevertheless take a closer look at the quantities defined by (4) in the special case \(n = 2\), and so find our way to Jacobi’s \(\vartheta\)-functions.

\SecHead{\SecMark{1-1-5-s11}{§ 11. Transition to the ϑ-functions}}{§ 11.}{Transition to the \(\vartheta\)-functions.}
For \(n = 2\) we have, including \(\sigma_{0, 0}(u) = \sigma(u)\), four functions \(\sigma_{\lambda, \mu}(u)\) in all. From (2) \Go{en-1-1-5-s8}{§ 8} we get the following product representations for them\Fn{The functions \(\sigma_1(u)\), \(\sigma_2(u)\), \(\sigma_3(u)\) introduced by Weierstrass are
\[\sigma_1(u) = \frac{\sigma_{01}(u)}{\sigma_{01}}, \quad \sigma_2(u) = \frac{\sigma_{11}(u)}{\sigma_{11}}, \quad \sigma_3(u) = \frac{\sigma_{10}(u)}{\sigma_{10}},\]
if we use \(\sigma_{\lambda, \mu}\) in general to mean the value of \(\sigma_{\lambda, \mu}(u)\) at \(u = 0\). Cf. also S. p. 36 and H. \Go{en-f-I-188}{p. 188}.}:
\[\begin{aligned} \sigma(u) &= \frac{\omega_2}{\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \sin \frac{\pi u}{\omega_2} \cdot \frac{\prod\limits_{m=1}^{\infty} \left(1 - 2r^m \cos \frac{2\pi u}{\omega_2} + r^{2m}\right)}{\prod\limits_{m=1}^{\infty} (1 - r^m)^2}, \\ \sigma_{10}(u) &= \frac{\omega_2}{2i\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \frac{\prod\limits_{m=1}^{\infty} \left(1 - 2r^{\frac{2m-1}{2}} \cos \frac{2\pi u}{\omega_2} + r^{2m-1}\right)}{r^{\frac{1}{8}} \prod\limits_{m=1}^{\infty} (1 - r^m)^2}, \\ \sigma_{01}(u) &= - \frac{\omega_2}{\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \cos \frac{\pi u}{\omega_2} \cdot \frac{\prod\limits_{m=1}^{\infty} \left(1 + 2r^m \cos \frac{2\pi u}{\omega_2} + r^{2m}\right)}{\prod\limits_{m=1}^{\infty} (1 - r^m)^2}, \\ \sigma_{11}(u) &= - \frac{1 + i}{\sqrt{2}} \cdot \frac{\omega_2}{2\pi} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}} \cdot \frac{\prod\limits_{m=1}^{\infty} \left(1 + 2r^{\frac{2m-1}{2}} \cos \frac{2\pi u}{\omega_2} + r^{2m-1}\right)}{r^{\frac{1}{8}} \prod\limits_{m=1}^{\infty} (1 - r^m)^2}. \end{aligned} \tag{1}\]

\NFolio{I}{160}The products appearing here now admit an elegant series expansion if we go back to an identity given by Jacobi\Fn{See “Fundamenta nova theoriae functionum ellipticarum”\Qm{3} (Königsberg, 1829), article 64.}\Qt{3}{“New foundations of the theory of elliptic functions”}:
\[\prod_{m=1}^{\infty} \left(1 + r^{\frac{2m-1}{2}} z\right)\left(1 + r^{\frac{2m-1}{2}} z^{-1}\right) = \frac{1 + \sum\limits_{m=1}^{\infty} r^{\frac{m^2}{2}} (z^m + z^{-m})}{\prod\limits_{m=1}^{\infty} (1 - r^m)}.\]
Indeed, this identity turns the products that occur in \(\sigma_{10}(u)\) and \(\sigma_{11}(u)\) directly into series, and from these we then derive corresponding series for the other two products. \emph{The series that come to light in this way are just Jacobi’s \(\vartheta\)-functions:}
\[\begin{aligned} \vartheta_0\left(\frac{\pi u}{\omega_2}, r\right) &= 1 - 2r^{\frac{1}{2}} \cos \frac{2u\pi}{\omega_2} + 2r^{\frac{4}{2}} \cos \frac{4u\pi}{\omega_2} - 2r^{\frac{9}{2}} \cos \frac{6u\pi}{\omega_2} + \cdots, \\ \vartheta_1\left(\frac{\pi u}{\omega_2}, r\right) &= 2r^{\frac{1}{8}} \sin \frac{\pi u}{\omega_2} - 2r^{\frac{9}{8}} \sin \frac{3\pi u}{\omega_2} + 2r^{\frac{25}{8}} \sin \frac{5\pi u}{\omega_2} - \cdots, \\ \vartheta_2\left(\frac{\pi u}{\omega_2}, r\right) &= 2r^{\frac{1}{8}} \cos \frac{\pi u}{\omega_2} + 2r^{\frac{9}{8}} \cos \frac{3\pi u}{\omega_2} + 2r^{\frac{25}{8}} \cos \frac{5\pi u}{\omega_2} + \cdots, \\ \vartheta_3\left(\frac{\pi u}{\omega_2}, r\right) &= 1 + 2r^{\frac{1}{2}} \cos \frac{2u\pi}{\omega_2} + 2r^{\frac{4}{2}} \cos \frac{4u\pi}{\omega_2} + 2r^{\frac{9}{2}} \cos \frac{6u\pi}{\omega_2} + \cdots. \end{aligned} \tag{2}\]

If we replace the trigonometric functions in these series by their corresponding expressions in terms of the exponential quantity, the series expansions take another form that is often used:
\[\begin{aligned} \vartheta_0\left(\frac{\pi u}{\omega_2}, r\right) &= \sum_{m=-\infty}^{\infty} e^{m^2\omega\pi i + m\left(\frac{2u}{\omega_2} - 1\right)\pi i}, \\ \vartheta_1\left(\frac{\pi u}{\omega_2}, r\right) &= \sum_{m=-\infty}^{\infty} e^{\left(m + \frac{1}{2}\right)^2 \omega\pi i + \left(m + \frac{1}{2}\right)\left(\frac{2u}{\omega_2} - 1\right)\pi i}, \\ \vartheta_2\left(\frac{\pi u}{\omega_2}, r\right) &= \sum_{m=-\infty}^{\infty} e^{\left(m + \frac{1}{2}\right)^2 \omega\pi i + \left(m + \frac{1}{2}\right)\frac{2u}{\omega_2}\pi i}, \\ \vartheta_3\left(\frac{\pi u}{\omega_2}, r\right) &= \sum_{m=-\infty}^{\infty} e^{m^2\omega\pi i + m \cdot \frac{2u}{\omega_2}\pi i}. \end{aligned} \tag{3}\]

\NFolio{I}{161}If we use the notation introduced for the series on the left-hand sides of the last formulas and bring in the product expansion for the discriminant \(\Delta(\omega_1, \omega_2)\) given on \Go{en-f-I-154}{p. 154}, we get from (1) the following \emph{relation between Jacobi’s \(\vartheta\)-functions and the functions \(\sigma_{\lambda, \mu}(u)\) belonging to \(n = 2\):}
\[\begin{aligned} \sigma(u\,|\,\omega_1, \omega_2) &= \frac{e^{\frac{\eta_2 u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2\pi}} \sqrt[8]{\Delta}} \cdot \vartheta_1\left(\frac{\pi u}{\omega_2}, r\right), \\ \sigma_{10}(u\,|\,\omega_1, \omega_2) &= \frac{-i e^{\frac{\eta_2 u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2\pi}} \sqrt[8]{\Delta}} \cdot \vartheta_0\left(\frac{\pi u}{\omega_2}, r\right), \\ \sigma_{01}(u\,|\,\omega_1, \omega_2) &= \frac{-e^{\frac{\eta_2 u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2\pi}} \sqrt[8]{\Delta}} \cdot \vartheta_2\left(\frac{\pi u}{\omega_2}, r\right), \\ \sigma_{11}(u\,|\,\omega_1, \omega_2) &= \frac{-\frac{1 + i}{\sqrt{2}} \cdot e^{\frac{\eta_2 u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2\pi}} \sqrt[8]{\Delta}} \cdot \vartheta_3\left(\frac{\pi u}{\omega_2}, r\right). \end{aligned} \tag{4}\]

The \(\vartheta\)-functions, unlike the \(\sigma_{\lambda, \mu}(u)\), are of dimension zero in \(u\), \(\omega_1\), \(\omega_2\). Nor do the periods enter them symmetrically as they do in those functions. Instead, they behave particularly simply with respect to \(\omega_2\): either they are actually periodic with period \(\omega_2\), or they merely change sign when \(u\) is increased by \(\omega_2\). The behavior of the \(\vartheta\) when \(u\) is increased by \(\omega_1\) and \(\omega_2\) is given in detail by the following system of formulas\Fn{Cf. S. p. 44, 45 and H. \Go{en-f-I-254}{p. 254}.}:
\[\begin{aligned} \vartheta_0\left(\frac{\pi u}{\omega_2} + \pi\omega, r\right) &= - e^{-\left(\frac{2u}{\omega_2} + \omega\right)\pi i} \vartheta_0\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_1\left(\frac{\pi u}{\omega_2} + \pi\omega, r\right) &= - e^{-\left(\frac{2u}{\omega_2} + \omega\right)\pi i} \vartheta_1\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_2\left(\frac{\pi u}{\omega_2} + \pi\omega, r\right) &= e^{-\left(\frac{2u}{\omega_2} + \omega\right)\pi i} \vartheta_2\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_3\left(\frac{\pi u}{\omega_2} + \pi\omega, r\right) &= e^{-\left(\frac{2u}{\omega_2} + \omega\right)\pi i} \vartheta_3\left(\frac{\pi u}{\omega_2}, r\right) \end{aligned} \tag{5}\]
\NFolio{I}{162}\[\begin{aligned} \vartheta_0\left(\frac{\pi u}{\omega_2} + \pi, r\right) &= \vartheta_0\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_1\left(\frac{\pi u}{\omega_2} + \pi, r\right) &= - \vartheta_1\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_2\left(\frac{\pi u}{\omega_2} + \pi, r\right) &= - \vartheta_2\left(\frac{\pi u}{\omega_2}, r\right), \\ \vartheta_3\left(\frac{\pi u}{\omega_2} + \pi, r\right) &= \vartheta_3\left(\frac{\pi u}{\omega_2}, r\right). \end{aligned} \tag{6}\]

The great importance of the \(\vartheta\)-functions rests on the extraordinary elegance of their series expansions (2). It is precisely because these expansions are so simple that we can use them on all sorts of occasions in what follows. This will be especially true in the fourth part.

\clearpage
\Drop{\Here-1-2-0}{2}{II. Treatment of the fundamental problem in group theory}
\UnitStart{1-2-1}{3}{II, 1. On linear substitutions of one variable and their geometric interpretation}{4}
\NFolio{I}{163}\PartHead{Part II.}{Treatment of the fundamental problem in group theory.}
\ChapNo{Chapter 1.}\ChapTitle{On linear substitutions of one variable and their geometric interpretation.}
In the fourth chapter of the preceding part we announced the two problems to which the parts that now follow are to be devoted. The second of these two problems, the one in the theory of functions, cannot be taken up until we have settled the first, the one in group theory. Let us begin with that one, then, and try \emph{to find and study the subgroups of the modular group.}

The modular substitutions were special examples of fractional linear substitutions of one variable. We have already seen above that geometrically all such substitutions lead to the conformal maps called \emph{circular transformations}. For our purposes later on, however, this does not yet take us far enough in understanding the geometric meaning of fractional linear substitutions, and so we will first set about filling in what is still needed. Our discussion will naturally have many points of contact with what we did in the third chapter of the preceding part.

\SecHead{\SecMark{1-2-1-s1}{§ 1. Classification of linear substitutions of one variable}}{§ 1.}{Classification of linear substitutions of one variable.}
Let \(z\) be a complex variable, and let a general linear substitution be given by
\[z' = \frac{az + b}{cz + d}.\tag{1}\]
From now on we will always interpret \(z\) and \(z'\) (and this is what will give our new discussion its distinctive \NFolio{I}{164}character) \emph{in the same complex plane}. By (1) this plane is then put into one-to-one correspondence with itself. There are \emph{two} positions of \(z\) for which the corresponding point \(z'\) coincides with \(z\) itself. For if we set \(z' = z\) in (1), we get the quadratic equation in \(z\):
\[cz^2 + (d - a)z - b = 0,\]
whose two roots give the two values of \(z\) in question. If we call these points that correspond to themselves fixed points, we have the theorem: \emph{The substitution \((1)\) has two fixed points, namely:}
\[z_1, z_2 = \frac{a - d \pm \sqrt{(a - d)^2 + 4bc}}{2c}. \tag{2}\]

We now divide the substitutions (1) into \emph{two types}, the first comprising the substitutions \emph{with distinct fixed points}, the second those \emph{with coincident fixed points}. A substitution of the second type, characterized by the condition
\[(a - d)^2 + 4bc = 0,\]
will also be called a \emph{parabolic} substitution.

We divide the substitutions of the first type, that is, those with distinct fixed points, into subtypes. The expression \(\frac{z' - z_1}{z' - z_2}\) is a linear function of \(z\) that vanishes at \(z = z_1\) and becomes infinite at \(z = z_2\). Accordingly, substitution (1) must be expressible in the form
\[\frac{z' - z_1}{z' - z_2} = k \cdot \frac{z - z_1}{z - z_2}, \tag{3}\]
and indeed it is very easy to calculate the factor \(k\) that appears here:
\[k = \frac{(a + d - \sqrt{(a - d)^2 + 4bc})^2}{4(ad - bc)}.\]
Let \(\varkappa\) denote the absolute value of \(k\). We then write \(k = \varkappa \cdot e^{\vartheta i}\) and divide our substitutions with distinct fixed points still further into the following three subtypes:

I. In the first subtype we put the substitutions with \(\vartheta = 0\) and call them \emph{hyperbolic} substitutions. For these, then, \(k = \varkappa\) is a positive real number:
\[\frac{z' - z_1}{z' - z_2} = \varkappa \cdot \frac{z - z_1}{z - z_2}.\]

II. The second subtype is to consist of the substitutions with \(\varkappa = 1\), for which \(k\) is therefore a complex number of absolute value 1: \NFolio{I}{165}\[\frac{z'-z_1}{z'-z_2}=e^{\vartheta i}\cdot\frac{z-z_1}{z-z_2}.\]
We will call substitutions of this form \emph{elliptic}\Fn{The names “elliptic,” “parabolic,” and “hyperbolic” for substitutions were introduced by Klein in the paper on elliptic functions and equations of degree five mentioned on \Go{en-f-I-142}{p. 142}, Math. Ann. vol. 14 (1878). These names, incidentally, follow a usage widespread in geometry. Steiner, for example, speaks of elliptic, parabolic, or hyperbolic involutions on a line according as the two double points of the involution are conjugate imaginary, coincident, or, in the third case, real and distinct. Similarly, a point on a curved surface is called elliptic, parabolic, or hyperbolic according as the two asymptotic tangents to the surface at that point are imaginary, coincident, or real and distinct. And so on.}.

III. Finally, substitutions for which \(\varkappa\gtrless 1\) and at the same time \(\vartheta\) is not zero are to be called \emph{loxodromic}. Clearly, we can produce every loxodromic substitution by composing a certain hyperbolic substitution with a certain elliptic substitution\Fn{Klein used the name “loxodromic substitution,” whose meaning we will give shortly (\Go{en-1-2-1-s3}{§ 3}), in the paper \emph{“Neue Beiträge zur Riemann'schen Functionentheorie”} Math. Ann. vol. 21 (1882). The loxodromic substitutions, incidentally, come up only in passing in the next few sections; they do not appear again in the investigations we will undertake later.}.

\SecHead{\SecMark{1-2-1-s2}{§ 2. Geometric interpretation of substitutions with distinct fixed points in special positions}}{§ 2.}{Geometric interpretation of substitutions with distinct fixed points in special positions.}
For now we will follow up the substitutions with distinct fixed points in more detail, using a geometric interpretation that makes it very easy to see how the three subtypes we have just named differ in character. To that end, we imagine each point \(z\), to which (3) \Go{en-1-2-1-s1}{§ 1} assigns the point \(z'\), being carried into \(z'\) along a \emph{continuous path} in the complex plane. Let us denote the point traveling in this way from \(z\) to \(z'\) by \(\zeta\) and specify its path by the equation
\[\frac{\zeta-z_1}{\zeta-z_2}=k^\eta\cdot\frac{z-z_1}{z-z_2},\tag{1}\]
in which \(\eta\) is a \emph{real} number that is to increase from 0 to 1. As each point \(z\) is carried into \(z'\) as prescribed by (1), the whole \(z\)-plane will, generally speaking, change shape continuously, with its individual parts shifting from their places and either contracting or stretching. Even so, we will \NFolio{I}{166}say that the plane \emph{moves} within itself, and the whole motion we have specified by (1) is to give us a picture of what is distinctive about the particular substitution (3) \Go{en-1-2-1-s1}{§ 1} before us.

Now, to describe as simply as possible the “motions” of the plane that our convention assigns to the three subtypes of substitutions, we first use the substitution \(\overline{z}=\frac{z-z_1}{z-z_2}\) to pass to the \(\overline{z}\)-plane related to the original plane by a circular transformation. If we at once drop the bar over the complex variable, this simply means that we will first consider the substitutions \(z'=kz\) with the fixed points in the special positions \(z=0\) and \(z=\infty\). Equation (1) is then replaced by
\[\zeta=k^\eta\cdot z,\tag{2}\]
where each part of the equation keeps its former meaning.

Suppose now that (2) gives us a \emph{hyperbolic} substitution. Then \(k\) is a positive real number, which as before we call \(\varkappa\). We see that on this assumption each point \(\zeta\) moves along the straight line determined by the origin of the \(z\)-plane and the corresponding point \(z\). On that line \(\zeta\) travels from the point \(z\) either toward the origin or away from it, according as \(\varkappa<1\) or \(>1\). \emph{In this sense we will call the pencil of lines through the origin of the \(z\)-plane the system of \Sp{path curves} for this motion.}

Let us now make the further assumption that \(\eta\) increases uniformly from 0 to 1. Each point \(\zeta\) will then move along its path curve at a speed measured by the absolute value of
\[\frac{d\zeta}{d\eta}=\zeta\cdot\log\varkappa\]
\emph{and thus proportional to the distance of the point \(\zeta\) from the origin \(z=0\).} The moving points therefore pass through any given place in the \(z\)-plane at a speed that stays the same for that place. We have a steady motion of the \(z\)-plane within itself, which we stop at the moment when the point \(\zeta\) that set out from \(z\) reaches its final position \(\zeta=z'\).

Alongside the system of path curves we now introduce a second system of curves, each of which is to run everywhere orthogonally to the path curves. This system, which we will call \emph{the system of level lines of our motion}, clearly consists in this case \emph{of the concentric circles in the \(z\)-plane} \NFolio{I}{167}\emph{with \(z=0\) as their center.} From what we have just said about the speed of the moving points \(\zeta\), we can see that as the motion proceeds these level lines will go over into one another, all contracting or all expanding according as \(\varkappa<1\) or \(>1\). In the drawing given in \Go{en-fig-1-038}{Fig. 38} (for the special case \(\varkappa=\frac{4}{3}\)), the lines are arranged so that the substitution we are considering carries each level line into the very next one. The intervals between the level lines will then give us a measure, throughout the \(z\)-plane, of the speed of the moving points at each place. The radii of the circles we draw must therefore decrease toward the origin like the terms of a convergent geometric series, so that the nearer the circles come to the origin, the closer they lie to one another, and in this way infinitely many of them crowd around the origin.

\Figure{1-038}{Fig.~38.}
If we turn to the \emph{elliptic} substitution \(z'=e^{\vartheta i}\cdot z\), it means, in the simplest possible terms, \emph{a rotation of the \(z\)-plane about its origin through the angle \(\vartheta\).} The two systems of curves in \Go{en-fig-1-038}{Fig. 38} have simply exchanged roles. \emph{The concentric circles about \(z=0\) have become the path curves, and the pencil of lines through \(z=0\), orthogonal to these circles, gives the level lines, which pass into one another during the motion.}

Finally, for a \emph{loxodromic} substitution, differentiating (2) with respect to \(\eta\) gives
\[d\zeta=\zeta d\eta\cdot(\log\varkappa+\vartheta i).\]
\NFolio{I}{168}The element \(d\zeta\) of the path curve is thus turned, from the direction of the ray from \(z=0\) to \(z=\zeta\), through the angle \(\Theta\) that we compute, taking the square root to be positive, from
\[\cos\Theta=\frac{\log\varkappa}{\sqrt{\log^2\varkappa+\vartheta^2}},\quad \sin\Theta=\frac{\vartheta}{\sqrt{\log^2\varkappa+\vartheta^2}}.\]
Each path curve is thus defined by meeting the pencil of lines through the origin \(z=0\) at a constant angle \(\Theta\), which is clearly neither 0 nor any other multiple of \(\frac{\pi}{2}\). \emph{The path curves of a loxodromic substitution thus form a system of congruent logarithmic spirals,} as the curves marked with arrows in \Go{en-fig-1-039}{Fig. 39} show for the special case \(\varkappa=\frac{8}{9}\), \(\vartheta=\frac{\pi}{12}\)\Fn{On logarithmic spirals, and in particular on the figure we are considering here, see Holzmüller, \emph{Einführung in die Theorie der isogonalen Verwandtschaften u. s. w.} (Leipzig 1882), especially § 93 and \Go{en-fig-1-058}{Fig. 58}.}. A second system of logarithmic spirals runs orthogonally to the system of path curves. \emph{The spirals of this second system give us the level lines of this motion of the plane,} and in \Go{en-fig-1-039}{Fig. 39} in particular the level lines \NFolio{I}{169}are again drawn at such intervals that applying the substitution carries each one into the one next to it.

\Figure{1-039}{Fig.~39.}
\SecHead{\SecMark{1-2-1-s3}{§ 3. Projection of the resulting figures onto the surface of the sphere}}{§ 3.}{Projection of the resulting figures onto the surface of the sphere\Fn{Cf. “Ikos.” p. 29.}.}
In the discussion of the preceding section, which started from formula (2) \Go{en-f-I-166}{p. 166}, one of the fixed points of the substitution lay at the point at infinity of the \(z\)-plane. The drawback is that we cannot see directly how the \(z\)-plane moves in its neighborhood. To fill in what is missing, we will project the \(z\)-plane stereographically onto the surface of the sphere, a device we will need to keep at hand for repeated use later on as well. Let the sphere touch the \(z\)-plane at the origin. The two fixed points of the substitution then come to lie at opposite ends of a diameter on the surface of the sphere, and we will call them the two \emph{poles} of the sphere. The pencil of lines through the origin of the plane goes over into the system of \emph{meridian circles} belonging to these poles, while the concentric circles of the plane about \(z=0\) give the \emph{parallels} of the sphere. Let us also choose the diameter of the sphere to be one. If we now distinguish each parallel by the angle \(\varphi\) that the radii to its points make with the radius to the pole \(z=0\), then a point \(\zeta\) in the plane at distance \(|\zeta|\) from its origin goes to the parallel with angle
\[\varphi=2\operatorname{arctg}|\zeta|.\]

Let us now look at the “motions” of the sphere within itself corresponding to the three subtypes of substitutions. The \emph{elliptic} substitution \(z'=e^{\vartheta i}\cdot z\) of the preceding section is especially simple to deal with: \emph{it is simply a rotation of the sphere through the angle \(\vartheta\) about its axis joining the two poles.} The \emph{hyperbolic} substitution considered above, on the other hand, corresponds to a motion of the sphere within itself \emph{in which the individual points travel along the meridians.} All the points that lie on one parallel at any one time will continue to form a parallel as the motion proceeds. The measure of speed is then
\[\frac{d\varphi}{d\eta}=\frac{2\log\varkappa}{|\zeta|+\frac{1}{|\zeta|}},\]
so that the speed is greatest at the “equator” of the sphere and falls to 0 \emph{in the same way} toward the two poles. If we now want, \NFolio{I}{170}for example, to project \Go{en-fig-1-038}{Fig. 38} onto the surface of the sphere, the circles will have to crowd together toward the pole \(z=\infty\) just as we described above for the neighborhood of \(z=0\). For both kinds of substitution we have just discussed, we can see that the roles assigned to the two poles of the sphere in any particular case are equivalent\Fn{Only the “direction” of the motion at one pole is always exactly the reverse of that at the other.}. Thus the fixed point \(z=\infty\) really has lost the peculiarity that attached to it in the \(z\)-“plane.”

These remarks extend at once to the loxodromic substitutions, on which we will not linger. Let us add only that each path curve becomes a line on the surface of the sphere that meets the meridians everywhere at the constant angle \(\Theta\). A line defined in this way, which winds uniformly around both poles infinitely often, is precisely what is called a \emph{loxodrome.} These lines, then, gave the corresponding substitutions their name\Fn{Let us also mention that by central projection of the sphere onto a cylinder tangent to it along the equator, we find the \(z\)-plane again on this cylindrical surface in a form for which \emph{all} the substitutions considered in the last two sections take on the character of elementary displacements of the cylinder within itself. Rotations of the cylinder about its axis correspond to the elliptic substitutions, and displacements along its axis to the hyperbolic ones. As before, the loxodromic substitutions are composed of these two kinds, so that they correspond to screw motions of the cylinder within itself.}.

\SecHead{\SecMark{1-2-1-s4}{§ 4. Path curves and level lines for general positions of the fixed points}}{§ 4.}{Path curves and level lines for general positions of the fixed points.}
It is now very easy to carry the discussion of the preceding sections over to the case of two arbitrary fixed points \(z_1\), \(z_2\) at finite positions. We can either project the surface of the sphere described in the preceding section, with its path curves and level lines, stereographically onto the plane so that the two poles project precisely to \(z_1\) and \(z_2\), or, more simply still, we can start from the plane figures described in \Go{en-1-2-1-s2}{§ 2} and use the fact that the transformation is circular to pass directly from there to the general position of the fixed points.

The path curves of the \emph{hyperbolic} substitution, which were the meridians on the sphere, are now clearly given by \NFolio{I}{171}\emph{the pencil of circles passing through \(z_1\) and \(z_2\).} A second pencil of circles, everywhere \emph{orthogonal} to the first, comes from the parallels of the sphere and gives us the \emph{level lines} of the hyperbolic substitution with fixed points \(z_1\), \(z_2\). This is shown in \Go{en-fig-1-040}{Fig. 40}, and we may again imagine that applying the underlying hyperbolic substitution once carries each level line drawn in the figure into the next one. The spacing between the level lines is then a measure of the speed at the place in question, and if we wanted a complete picture of the motion, the level lines in the figure would have to crowd closer and closer together in the immediate neighborhood of the fixed points \(z_1\), \(z_2\).

\Figure{1-040}{Fig.~40.}
For the \emph{elliptic} substitutions with fixed points \(z_1\), \(z_2\), the two systems of circles in \Go{en-fig-1-040}{Fig. 40} have again simply exchanged roles. The circles through \(z_1\), \(z_2\) have now become level lines, and the lines of this kind we would draw, taken in a certain order, would always have to meet at \(z_1\) and \(z_2\) at the angle \(\vartheta\) if we wanted once more to arrange the drawing so that applying the elliptic substitution in question once carries each level line into the next in the chosen order.

Finally, the two mutually \NFolio{I}{172}orthogonal systems of spirals for a \emph{loxodromic} substitution shown in \Go{en-fig-1-039}{Fig. 39} carry over into two likewise \emph{mutually orthogonal systems of double spirals}\Fn{For all of this, see Holzmüller's book, already cited at the foot of p. 168, especially § 19 on the double spirals.}, each spiral winding infinitely often around each of the two fixed points \(z_1\), \(z_2\). The system of path curves in \Go{en-fig-1-041}{Fig. 41} is again marked with arrows to show the direction of motion. Each of these path curves meets the circles through \(z_1\) and \(z_2\) everywhere at the same angle \(\Theta\).

\Figure{1-041}{Fig.~41.}
\SecHead{\SecMark{1-2-1-s5}{§ 5. Treatment of parabolic substitutions}}{§ 5.}{Treatment of parabolic substitutions.}
Finally, we still have to deal with the substitutions with coincident fixed points, which we called \emph{parabolic} substitutions above. Let
\[z'=\frac{az+b}{cz+d}\tag{1}\]
be one of these. The four coefficients then satisfy the condition
\[(a-d)^2+4bc=0,\]
and the point of the \(z\)-plane at which the two fixed points coincide is
\[z_0=\frac{a-d}{2c}.\]

If we use the transformation \(\overline{z}=\frac{1}{z-z_0}\) to pass to the \NFolio{I}{173}\(\overline{z}\)-plane related to the original by a circular transformation, substitution (1) must turn into a parabolic substitution for \(\overline{z}\) whose two fixed points coincide at \(\overline{z}=\infty\). A glance at the quadratic equation set up in \Go{en-1-2-1-s1}{§ 1} for the fixed points \(z_1\), \(z_2\) in general shows that a substitution of this kind must satisfy the conditions \(c=0\), \(a=d\). So what we have here, in particular, are the substitutions
\[\overline{z}'=\overline{z}+A.\tag{2}\]
Returning to the variable \(z\), we have the theorem \emph{that the parabolic substitution \((1)\) can be put into the following form:}
\[\frac{1}{z'-z_0}=\frac{1}{z-z_0}+A.\tag{3}\]

Let us first propose a geometric interpretation of substitution (2). Using \(\zeta\) and \(\eta\) in their former senses, we will base the motion of the plane representing substitution (2) on the equation
\[\overline{\zeta}=\overline{z}+A\cdot\eta.\]
This represents nothing other than \emph{a translation of the plane within itself}, in which each point \(\overline{z}\) travels along a \emph{straight line} to its corresponding point \(\overline{z}'\). The direction of this motion determines a system of \emph{parallel lines} in the \(\overline{z}\)-plane, \emph{and this clearly gives us the path curves for this substitution. The system of parallel lines orthogonal to the path curves gives the level lines,} which we must take to be \emph{equally spaced} if applying the substitution once is to carry each one into the next.

For the more general case of a parabolic substitution with a finite fixed point \(z_0\), we accordingly take the equation
\[\frac{1}{\zeta-z_0}=\frac{1}{z-z_0}+A\cdot\eta\]
as the basis for the motion of the plane that represents it. The theorems on circular transformations give us the simplest way to pass from the special case just described to the form the path curves and level lines take here. Each system of parallel lines appears in the \(z\)-plane as \emph{a system of circles passing through \(z_0\) and all tangent to one another at that point \(z_0\).} Such a system of circles will give us first of all our system of path curves, and we can give its orientation in the \(z\)-plane at once by noting that among the path curves \NFolio{I}{174}there is a straight one, which accordingly serves as a common tangent to all the others. For the point \(z=\infty\) lies on this path curve, and for that very reason so does the point \(z=\frac{a}{c}\), which (1) assigns to the former. The common tangent to all our path curves is therefore the line through \(z_0=\frac{a-d}{2c}\) and \(z=\frac{a}{c}\). Another such system of circles through \(z_0\) gives the level lines of our parabolic substitution. It comes from the system of path curves simply by rotating the \(z\)-plane about \(z_0\) through the angle \(\frac{\pi}{2}\), as \Go{en-fig-1-042}{Fig. 42} shows in more detail.

\Figure{1-042}{Fig.~42.}
From \Go{en-fig-1-042}{Fig. 42}, a parabolic substitution appears as a limiting case of both the hyperbolic and the elliptic kinds, \emph{so that we can see it as the very transition between these two types of substitutions.} Indeed, if we let the two fixed points in \Go{en-fig-1-040}{Fig. 40} approach each other until they coincide, \Go{en-fig-1-042}{Fig. 42} comes into view, regardless of which of the two systems of circles in \Go{en-fig-1-040}{Fig. 40} gave the path curves and which the level lines.

More generally, a parabolic substitution can even be seen as a limiting case of a loxodromic substitution if the fixed points of the \NFolio{I}{175}latter have approached each other until they coincide. The transition is admittedly not as evident from \Go{en-fig-1-041}{Fig. 41} as it is from \Go{en-fig-1-040}{Fig. 40}. But here we can replace the geometric comparison by an analytic calculation that makes no reference at all to the particular subtype of substitution from which we start in taking the limit. In (3) \Go{en-1-2-1-s1}{§ 1} we will put the special values \(z_2=z_0\), \(z_1=z_0+dz_0\), and we need only see to it that the factor \(k\) approaches unity as \(dz_0\) goes to zero. The choice \(k=1-A\cdot dz_0\), where \(A\) is a constant, does this. Substitution (3) \Go{en-1-2-1-s1}{§ 1} then has the form
\[1-\frac{dz_0}{z'-z_0}=(1-A\cdot dz_0)\left(1-\frac{dz_0}{z-z_0}\right)\]
or, after a short calculation, in the limit \(dz_0=0\):
\[\frac{1}{z'-z_0}=\frac{1}{z-z_0}+A,\]
which is indeed formula (3) again.

\SecHead{\SecMark{1-2-1-s6}{§ 6. On the substitutions that occur in the s-functions of the first and second kinds}}{§ 6.}{On the substitutions that occur in the \(s\)-functions of the first and second kinds.}
We will now put what we have done to its first use, taking up the \(s\)-functions studied in the third chapter of the first part. In the triangle tessellation that arose from the law of symmetry for each \(s\)-function, the triangles of each kind (that is, either the shaded triangles or the unshaded ones) were always related to one another by direct circular transformations and accordingly went over into one another under certain fractional linear substitutions of \(s\). We can now ask how the substitutions occurring for each \(s\)-function fit into the scheme we have worked out in the preceding sections for fractional linear substitutions in general. With this in mind, let us first consider the \(s\)-functions of the first and second kinds, for which we gave all the corresponding triangle tessellations above.

When we projected the triangle tessellations for the \(s\)-functions of the first kind onto the surface of the sphere in a suitable way, we got precisely the four different tessellations of the sphere corresponding to the regular solids (cf. \Go{en-fig-1-013}{Fig. 13}, 15, \Go{en-f-I-72}{p. 72}, 76, and so on). The operations that brought each tessellation of the sphere into coincidence with itself were without exception \emph{rotations of the sphere about certain diameters.} We thus have the theorem: \emph{The substitutions that occur in the \(s\)-functions of the first kind are all elliptic.}

\NFolio{I}{176}We can check this at once analytically. In “Ikos.” p. 34, formula (14) gives the most general expression for a substitution that means a “rotation of the sphere about its center” and thus covers all the substitutions that concern us here. The formula in question is
\[z'=\frac{(d+ic)z-(b-ia)}{(b+ia)z+(d-ic)},\]
where \(a\), \(b\), \(c\), \(d\) are real numbers satisfying the condition
\[a^2+b^2+c^2+d^2=1.\]
Now calculate, as directed in \Go{en-1-2-1-s1}{§ 1}, the quantity there denoted by \(k\). We find
\[k=(2d^2-1)-i\cdot 2d\sqrt{1-d^2},\]
which is indeed a complex number of absolute value 1.

For the \(s\)-functions of the second kind, we start from the tessellations into straight-sided triangles given in \Go{en-fig-1-032}{Fig. 32} (\Go{en-f-I-107}{p. 107}). In each tessellation the triangles related by direct circular transformations then become congruent to one another, and the corresponding motions of the plane within itself take the elementary form of rigid displacements of the plane within itself. But the motions of the plane appeared in this form above in only two places, namely for the \emph{elliptic substitutions with one fixed point at the point at infinity of the plane,} and for the \emph{parabolic substitutions, again with the point at infinity remaining fixed.} We had either rotations of the plane about the one finite fixed point of the elliptic substitution or translations. \emph{Both kinds of substitution do in fact occur in the \(s\)-functions of the second kind,} as a glance at \Go{en-fig-1-032}{Fig. 32} will show at once. The vertices of the triangles give the finite fixed points of the elliptic substitutions.

Analytically, the substitutions in question are included in the general form
\[z'=e^{\frac{\nu i\pi}{6}}\cdot z+A,\]
where \(\nu\) is to be an integer and \(A\) an arbitrary constant. If this number \(\nu\) is divisible by 12, we have a parabolic substitution; otherwise we have an elliptic substitution whose finite fixed point is \(z_1=\frac{A}{1-e^{\frac{\nu i\pi}{6}}}\). It would be easy, for the three cases of \(s\)-functions of the second kind, to go on to determine explicitly which values of \(\nu\) and \(A\) occur.

\NFolio{I}{177}\SecHead{\SecMark{1-2-1-s7}{§ 7. The kinds of substitutions that occur in the s-function s(12, 13, 17; J)}}{§ 7.}{The kinds of substitutions that occur in the \(s\)-function \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{7}; J\right)\).}
Let us now discuss the triangle tessellations of the \(s\)-functions of the third kind in the same spirit as in the preceding section. As a prototype for the cases where the circular-arc triangles have only nonzero angles, we again take \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{7}; J\right)\) and accordingly use the tessellation outlined in \Go{en-fig-1-033}{Fig. 33} (\Go{en-f-I-109}{p. 109}). For simplicity, let us take the orthogonal circle of this tessellation, whose interior is completely filled by infinitely many triangles, to be the unit circle of the \(s\)-plane. In addition, let us invert the triangle tessellation in the orthogonal circle by the law of symmetry. We then get the mirror image outside it simply by completing, outside the orthogonal circle, the circles that separate the triangles of the inner tessellation.

With these conventions in place, we first convince ourselves, by making suitable use of the figures in the preceding sections, that the following theorem is true: \emph{If a circle is transformed into itself by any given substitution, it is either a path curve of that substitution or, in the special case where the substitution is elliptic with period two, it may also be a level line.} For in this special case applying the substitution transforms the inside of the circle precisely into the part of the complex plane outside it. In any case, then, it is impossible for a loxodromic substitution to transform a circle into itself. This gives the result: \emph{The substitutions that occur in any \(s\)-function of the third kind cannot be loxodromic;} after all, the orthogonal circle is always carried into itself. \emph{Moreover, it is always a path curve,} since any of the substitutions in question takes a point inside the orthogonal circle to a point that again lies inside it.

Now let us return in particular to \Go{en-fig-1-033}{Fig. 33}. The vertex of the outer tessellation corresponding to each vertex \(s_0\) of the inner tessellation is the point symmetric to \(s_0\) with respect to the orthogonal circle, \(\frac{1}{\overline{s}_0}\)\Fn{By \(\overline{s}_0\) we always mean the complex conjugate of \(s_0\).}. \emph{Two such corresponding points \(s_0\), \(\frac{1}{\overline{s}_0}\) clearly form a pair of fixed points} \NFolio{I}{178}\emph{for one or more elliptic substitutions that bring our tessellation into coincidence with itself.} The general form of these substitutions is
\[\frac{s'-s_0}{s'-\frac{1}{\overline{s}_0}}=e^{\frac{2m\pi i}{n}}\cdot\frac{s-s_0}{s-\frac{1}{\overline{s}_0}},\]
with integers \(m\), \(n\), and in particular \(n=2, 3, 7\) according to the kind of vertex \(s_0\) before us. The circles of the tessellation that pass through the two fixed points of the substitution are among the level lines of this substitution, while the only path curve visible in the figure is the orthogonal circle itself.

With infinitely many vertices in the tessellation, there are thus infinitely many elliptic substitutions that carry it into itself. But notice that the vertices come closer and closer to the orthogonal circle, so that the distance between the two vertices in each corresponding pair, one in the inner tessellation and one in the outer, grows smaller and smaller. We will say: \emph{As we go farther and farther out, the elliptic substitutions we encounter take on more and more of the character of parabolic substitutions.} They never quite get there, of course; indeed, we can even show \emph{that parabolic substitutions do not occur at all in this case.} Here, to be sure, we have to skip the proof, but later we will have an opportunity to give some indication of it.

Finally we find \emph{hyperbolic} substitutions as well, in quite extraordinary variety, that bring our triangle tessellation into coincidence with itself. To give an exhaustive account of them here is quite out of the question. Let it suffice instead to follow a very special class of the hyperbolic substitutions in question, namely those for which \Go{en-fig-1-033}{Fig. 33} shows one further path curve besides the orthogonal circle. Pick any circle that runs through the inner tessellation. It is made up of sides of the circular-arc triangles, and the first and seventh sides always belong to shaded triangles situated in similar ways along the circle we picked. Now the substitution that carries one of these two triangles into the other, which comes seventh in the sequence, clearly has the chosen circle as a path curve and its two points of intersection with the orthogonal circle as fixed points. \emph{Its hyperbolic character is thus evident.} Now although there is no limit to the number of hyperbolic substitutions \NFolio{I}{179}whose existence can be seen at once from the figure in this way, and although their fixed points are everywhere dense on the orthogonal circle, we must by no means think that they exhaust all the hyperbolic substitutions that concern us here. As things stand, though, we could hardly give a clear account of all these substitutions with the means at our disposal here. Thus for the \(s\)-functions of the third kind, just looking at the triangle tessellation gives us no more than a very preliminary knowledge of the hyperbolic substitutions that go with it.

\SecHead{\SecMark{1-2-1-s8}{§ 8. The kinds of modular substitutions, as seen from the modular tessellation}}{§ 8.}{The kinds of modular substitutions, as seen from the modular tessellation.}
Let us now return at last to the modular substitutions and use \Go{en-fig-1-035}{Figure 35} or 36 (\Go{en-f-I-112}{p. 112}, 113) to determine, as far as we can do so without difficulty, which kinds of substitution occur among them.

First, if we look at \Go{en-fig-1-035}{Figure 35}, say, it is plain that infinitely many \emph{elliptic} substitutions occur. Take any vertex \(\omega_0\) of the tessellation at which \emph{two} shaded triangles meet. This point, together with the point symmetric to it with respect to the orthogonal circle, clearly gives \emph{the pair of fixed points for an elliptic substitution} that transforms the modular tessellation into itself. If we apply this substitution once, the two shaded triangles that meet at \(\omega_0\) exchange places. If we apply it a second time, each of our two triangles is carried back to its original position. The elliptic substitution we are considering must therefore give the identity substitution when composed with itself, and in this sense we call it \emph{a substitution of period two.}

Now take a vertex of the tessellation where \emph{three} shaded triangles meet. This vertex, together with its symmetric point outside the orthogonal circle, gives the pair of fixed points \emph{for an elliptic substitution which the figure immediately shows to have period three.} Apart from the elliptic substitutions we have thus identified, there are no others among the modular substitutions. For an elliptic substitution would always have one of its two fixed points inside the orthogonal circle, where it would plainly have to be a vertex of the tessellation.

What is new here, compared with the preceding section, is that among \NFolio{I}{180}the modular substitutions there are also infinitely many \emph{parabolic} ones. Indeed, in \Go{en-fig-1-035}{Fig. 35} take the vertex of any shaded triangle at which it reaches the orthogonal circle. A whole fan of infinitely many triangles, alternately shaded and unshaded, radiates from this point into the interior of the orthogonal circle. There is a modular substitution that carries each shaded or unshaded triangle of this fan into the next triangle of the same kind in a given direction. The common cusp of all the triangles of this fan remains fixed, and the circles of the modular tessellation that issue from it pass into one another. These circles, which are tangent to one another, are clearly level lines of the substitution in question, \emph{and we thus recognize it as parabolic.} Now the cusps of the modular triangles, as we know, are everywhere dense on the orthogonal circle. We can therefore also say: \emph{The fixed points of the parabolic modular substitutions are everywhere dense on the orthogonal circle.}

Finally, let us also use \Go{en-fig-1-035}{Figures 35}, 36 to give a picture of the extraordinary variety of hyperbolic substitutions that carry the modular tessellation into itself. Let us first point out \emph{that the circles of the modular figure fall into two kinds, according as they are made up of two or four sides of triangles}\Fn{Notice that the only circles shown in \Go{en-fig-1-034}{Fig. 34} (\Go{en-f-I-111}{p. 111}) are of the first kind.}. A modular substitution always transforms a circle \(K\) of the first kind—and we will say no more here about the second kind—into another such circle \(K'\). Indeed, we can choose two such circles \(K\), \(K'\) arbitrarily, and in every case there are \emph{two} modular substitutions that carry \(K\) into \(K'\). For each of the two substitutions that carries one particular triangle adjoining the circle \(K\), say a shaded one, into one of the two shaded triangles adjoining \(K'\) will indeed transform \(K\) into \(K'\).

In particular, let us pair two circles of this kind, \(K\), \(K'\), that have the relative positions shown schematically in the adjoining figure. More precisely, the corresponding modular substitution is to carry the triangle adjoining \(K\) that we have included in the figure into the one drawn adjoining \(K'\). Pairs of circles \(K\), \(K'\) in just these relative positions can still be chosen in a great variety of ways, as \NFolio{I}{181}a glance at \Go{en-fig-1-035}{Fig. 35} shows. To picture the substitution that carries \(K\) into \(K'\) in the required way, a series of circular arcs has been drawn in \Go{en-fig-1-043}{Fig. 43}. The ones marked with arrows, in particular, represent path curves. The others are meant to show some of the intermediate positions of the circle \(K\) as it is carried into \(K'\)\Fn{Note that in general \(K\) and \(K'\) are by no means level lines of this substitution.}. The outer boundary of the drawing, a circle made up of two path curves, is meant to be the orthogonal circle of the modular tessellation. \emph{The relative positions of these circular arcs make it evident that we have a hyperbolic modular substitution.}

\Figure{1-043}{Fig.~43.}
With this infinite variety of possible pairings of circles \(K\), \(K'\) of the kind just described, the number of hyperbolic modular substitutions is itself infinite, and their fixed points are accordingly, at any rate, everywhere dense on the orthogonal circle. But that is all that follows without difficulty along the geometric route we have taken. We leave it to the arithmetic investigation to fill in the gaps that remain. We will then take up the modular substitutions in their original form as integral linear substitutions of determinant 1:
\[\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta},\quad \alpha\delta-\beta\gamma=1.\]
Accordingly, from now on we will consider as the modular tessellation only the triangle tessellation of the \(\omega\) half-plane outlined in \Go{en-fig-1-036}{Fig. 36}. Now how will we tell at once from the coefficients whether we have an elliptic, a parabolic, or a hyperbolic substitution in a given case? And how are we to characterize arithmetically the fixed points of the parabolic substitutions and those of the hyperbolic ones, when the former are just as dense along the real \(\omega\)-axis as the latter? The following section will answer these questions.

\SecHead{\SecMark{1-2-1-s9}{§ 9. A preliminary arithmetic study of the modular substitutions}}{§ 9.}{A preliminary arithmetic study of the modular substitutions.}
The fixed points of an arbitrary modular substitution \(\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) are found by solving the integral quadratic equation
\[\gamma\omega^2+(\delta-\alpha)\omega-\beta=0:\]
they lie at the two points \NFolio{I}{182}\[\omega_1, \omega_2=\frac{\alpha-\delta\pm\sqrt{(\alpha+\delta)^2-4}}{2\gamma}.\tag{1}\]
For the quantity denoted by \(k\) in \Go{en-1-2-1-s1}{§ 1} we find here
\[k=\frac{\left(\alpha+\delta-\sqrt{(\alpha+\delta)^2-4}\right)^2}{4}.\tag{2}\]
With these abbreviations, we know that we can put the given modular substitution into the form
\[\frac{\omega'-\omega_1}{\omega'-\omega_2}=k\cdot\frac{\omega-\omega_1}{\omega-\omega_2}.\]
From the form (2) of \(k\) we see that the kind of modular substitution under consideration depends only on the value of the sum \((\alpha+\delta)\). In what follows we will always assume that this sum \((\alpha+\delta)\) is \(\geqq 0\), which we can arrange, if necessary, by changing at once the signs of all four coefficients of the substitution, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). We accordingly distinguish the following four cases:

I. \(\alpha+\delta=0\).

The fixed points of the substitution are the two complex conjugate points
\[\omega_1, \omega_2=\frac{\alpha\pm i}{\gamma}.\tag{3}\]
Now \(k\) is equal to \(-1\), and the substitution takes the form
\[\frac{\omega'-\omega_1}{\omega'-\omega_2}=-\frac{\omega-\omega_1}{\omega-\omega_2}.\]
\emph{For \(\alpha+\delta=0\) we thus find elliptic substitutions of period two.} Let us add at once that in this way we have found \emph{all} of them, for elliptic substitutions of this period will not occur again. The substitution we earlier denoted by \(T\) belongs to this class, since it had the form \(T(\omega)=\frac{-1}{\omega}\).

II. \(\alpha+\delta=1\).

The substitutions in this case have the fixed points
\[\omega_1, \omega_2=\frac{\alpha+\varrho^{\pm 1}}{\gamma},\tag{4}\]
while \(k\) turns out to be either \(\varrho\) or \(\varrho^{-1}\), where \(\varrho\) always denotes the complex cube root of unity \(\frac{-1+i\sqrt{3}}{2}\). The substitutions here therefore have the general form
\[\frac{\omega'-\omega_1}{\omega'-\omega_2}=\varrho^{\pm 1}\cdot\frac{\omega-\omega_1}{\omega-\omega_2},\]
\emph{and we recognize them as elliptic substitutions of period three;} \NFolio{I}{183}\emph{at the same time, these are all such substitutions.} As an example of a substitution in this class we give \(U(\omega)=\frac{\omega+1}{-\omega}\).

III. \(\alpha+\delta=2\).

Here the fixed points coincide:
\[\omega_1=\omega_2=\frac{\alpha-1}{\gamma},\tag{5}\]
and this happens only for \(\alpha+\delta=2\). \emph{The substitutions with \(\alpha+\delta=2\) constitute the whole set of parabolic modular substitutions. Their fixed points are precisely the rational points of the real \(\omega\)-axis.} In particular, the substitution \(S\), given by \(\omega'=\omega+1\), belongs here. We will therefore count its fixed point \(\omega=\infty\) among the rational real values of \(\omega\).

IV. \(\alpha+\delta>2\).

\emph{All the remaining substitutions, which satisfy the condition just specified, are hyperbolic.} The fixed points \(\omega_1\), \(\omega_2\) of each are distinct points on the real \(\omega\)-axis, and, more precisely, these values \(\omega_1\), \(\omega_2\) are characterized by \emph{being the irrational roots of an integral quadratic equation.} That, conversely, every integral quadratic equation with nonsquare discriminant and real roots gives in those roots the fixed points of hyperbolic modular substitutions that actually occur will be a main theorem of the chapter after next.

If we want to look at an individual example of a hyperbolic substitution here too, let
\[\omega'=\frac{\omega-1}{-\omega+2}\]
serve. A simple calculation puts this substitution in the form
\[\frac{\omega'-\frac{1-\sqrt{5}}{2}}{\omega'-\frac{1+\sqrt{5}}{2}}=\frac{7-3\sqrt{5}}{2}\cdot\frac{\omega-\frac{1-\sqrt{5}}{2}}{\omega-\frac{1+\sqrt{5}}{2}}.\]

\SecHead{\SecMark{1-2-1-s10}{§ 10. The notions of equivalence and fundamental domain for a group of linear substitutions}}{§ 10.}{The notions of equivalence and fundamental domain for a group of linear substitutions.}
Now that what we have done has given us a number of important ways to picture fractional linear substitutions of one variable, let us introduce two notions. The second in particular governs the whole of this part of our book and the next.

Let any substitution \(z'=V(z)\) be given, no matter \NFolio{I}{184}what kind. \emph{If an arbitrary point \(z_0\) of the complex plane is carried into \(z_0'\) by one or more applications of this substitution \(V\), we will call this point \(z_0'\) equivalent to \(z_0\) with respect to the substitution \(V\).} If, as before, we denote by \(V^n\) the substitution produced by applying \(V\) \(n\) times, then, to begin with, for an arbitrarily chosen point \(z_0\), all the points
\[z_0^{(1)}=V(z_0),\quad z_0^{(2)}=V^2(z_0),\quad \cdots z_0^{(n)}=V^n(z_0),\quad \cdots\]
are equivalent to it with respect to \(V\). But if we again take \(V^{-1}\) to denote the substitution inverse to \(V\), then the following points, too, are equivalent to that point \(z_0\) with respect to \(V\):
\[z_0^{(-1)}=V^{-1}(z_0),\quad z_0^{(-2)}=V^{-2}(z_0),\quad \cdots z_0^{(-n)}=V^{-n}(z_0),\quad \cdots.\]
For the equivalence of two points is indeed meant to establish a \emph{mutual} correspondence between them, so that if \(z_0=V(z_0^{(-1)})\) is equivalent to \(z_0^{(-1)}\), then for that very reason \(z_0^{(-1)}\) in turn counts as equivalent to \(z_0\). Apart from the points we have now named, \(z_0\), \(z_0^{(1)}\), \(z_0^{(-1)}\), \(z_0^{(2)}\), \(z_0^{(-2)}\cdots\), whose number is finite or infinite according to the nature of \(V\), there are no further points in the complex plane equivalent to \(z_0\) with respect to \(V\).

All the substitutions we have used here,
\[V^n, (n=0, \pm 1, \pm 2\cdots),\]
are just the operations of a \emph{cyclic group,} whose generator is \(V\)\Fn{Recall that when a substitution \(V\) is given, its inverse \(V^{-1}\) is taken as given too.}. Thus we will say: With respect to \(V\), any two points of the complex plane are equivalent if and only if one is carried into the other by a substitution of this cyclic group. Accordingly, it will suit the situation better from the outset \emph{if we call two such points “equivalent with respect to this cyclic group” and thus attach the notion of equivalence not to the single substitution \(V\) but directly to the cyclic group it generates.}

Here we can take one more important step toward generality. Suppose, then, that we have any group of linear substitutions. We will pay no attention at all to whether it is cyclic or how it may otherwise be structured. \emph{We will always call two points \(z\), \(z'\) of the complex plane equivalent to each other with respect to this group if \(z\) is carried into \(z'\) by some substitution of the group.} Thus, in the \NFolio{I}{185}following chapter, we call two points \(\omega\) equivalent with respect to the modular group if one is carried into the other by a modular substitution.

Beside the notion of equivalence we have just arrived at, we set a second notion, which we will state at once for any given group of linear substitutions, whatever its particular structure. Imagine a region marked out in the complex \(z\)-plane and assigned to the group by the following requirement: \emph{For every point of the complex \(z\)-plane the region must contain \Sp{one and only one} point equivalent to it with respect to the group.} If such a region can indeed be found in the \(z\)-plane, we will call it \emph{a fundamental domain of the given group}. This gives us a very important notion, which we will soon define more precisely and work out further, so that we can put it to use later in a long series of applications.

The notion of a fundamental domain of a group of linear substitutions has long figured in the geometric study of special analytic functions. We have such fundamental domains before us, in fact, when in the theory of doubly periodic functions we divide the plane into congruent parallelograms. If in the triangle nets of Schwarz's \(s\)-function we join a shaded triangle to an adjoining unshaded one, we have a fundamental domain of the corresponding group of linear substitutions, as we will explain further below, and so on.

In another form the notion of a fundamental domain has long been at home in number theory, where we may recall, for example, the theory of binary quadratic forms of negative determinant. We speak of their equivalence and reduction, and in the chapter after next we will show that this is nothing other than considering equivalence with respect to the modular group and introducing a fundamental domain of that group. Indeed, the geometric notion of the fundamental domain of the modular group grew essentially out of that theory. It was Dedekind who, in his foundational paper\Fn{\emph{Schreiben an Herrn Borchardt über die Theorie der elliptischen Modulfunctionen,} Cr. J. vol. 83 (1877).} in volume 83 of Crelle's Journal, clothed the theory of the reduction of quadratic forms in geometric dress and so created the notion of what we will shortly call the \NFolio{I}{186}fundamental domain of the modular group. Klein then developed the notion in his first papers on elliptic modular functions to the full generality in which we will use it in what follows\Fn{In lectures and papers from 1877 onward. See the three papers in vol. 14 of Math. Ann. (1878) cited at the foot of \Go{en-f-I-142}{p. 142}; see also the communication \emph{“Zur Theorie der elliptischen Modulfunctionen”} in the proceedings of the Munich Academy for December 1879 (later reprinted in vol. 17 of Math. Ann., 1880). --- Poincaré's papers, in which he in turn takes the notion of a fundamental domain as his starting point, begin in 1881. They are followed, with new generalizations, by Klein's further paper in vol. 21 of Math. Ann. (1882): \emph{“Neue Beiträge zur Riemann'schen Functionentheorie,”} which gives numerous references to the other relevant literature.}.

The great importance of this notion for everything to follow prompts us to discuss it at length here, at our first opportunity. Let us return, then, to the cyclic groups that can be generated from a substitution \(V\). We will try, in this simplest case, to get a firm picture of the shape of the corresponding fundamental domain, a picture that will serve us well later in the more complicated cases.

\SecHead{\SecMark{1-2-1-s11}{§ 11. Shape of the fundamental domain of a cyclic group in the hyperbolic and parabolic cases}}{§ 11.}{Shape of the fundamental domain of a cyclic group in the hyperbolic and parabolic cases.}
As we now set out to construct a fundamental domain for the cyclic group generated by a given substitution \(z'=V(z)\), the figures we drew in the first part of this chapter to give a geometric picture of the individual substitution \(V\) will be a great help. Let \(V\) be hyperbolic to begin with. The cyclic group of the substitutions \(V^n\) is then of infinite order. Suppose \(V\) is represented by \Go{en-fig-1-040}{Fig. 40} (\Go{en-f-I-171}{p. 171}). Recall that we placed the level lines in that figure at intervals such that a single application of the substitution \(V\) carries each one into the next. Now choose any two successive level lines and look at the annular region they enclose (cf. \Go{en-fig-1-044}{Fig. 44}, where, for clarity, the level lines are spaced a little farther apart than in \Go{en-fig-1-040}{Fig. 40}). We claim: \emph{The region we have just found is a fundamental domain for our cyclic group, provided we also agree to count as belonging to it only those of its boundary points \NFolio{I}{187}that lie on one boundary circle, say the one drawn more heavily in Figure \(44\).}

To prove this, we apply the operations \(V^n\) of the group to the region itself, keeping in mind the motions of the plane by which we represented these substitutions above. The shaded region of \Go{en-fig-1-044}{Fig. 44} thus gives rise to infinitely many new regions, corresponding to the substitutions \(V^n\) of the group. For short, let us name each after the substitution \(V^n\) that produces it from the shaded region, calling it “the region \(V^n\)”; the shaded region itself takes the name 1 from the identity substitution. From the earlier theorems on hyperbolic substitutions we can see at once how all these infinitely many regions \(V^n\) \((n=-\infty\cdots+\infty)\) fit into the complex plane. On one side of the region 1 the region \(V\) fits snugly against it, and on the other side \(V^{-1}\). Likewise, on the two sides of \(V^n\) we have \(V^{n-1}\) and \(V^{n+1}\), fitting together without a gap and without a point of the complex plane in common. For by our agreement we can count the points on the common boundary circle of two neighboring regions \(V^n\), \(V^{n+1}\) as belonging to just one of them, \(V^n\).

\Figure{1-044}{Fig.~44.}
All this is plain from a glance at \Go{en-fig-1-044}{Fig. 44}, once we remember how the intervals between successive level lines were chosen. We described earlier in detail how these level lines close in more and more tightly around the two fixed points of the substitution \(V\). So the regions \(V^n\), as the exponent \(n\) grows in the positive or negative direction, will get narrower as they encircle one fixed point or the other. Around either point there is room for infinitely many more regions \(V^n\), always fitting snugly one against the next. In the end, \NFolio{I}{188}the complex plane is covered by the infinitely many regions \emph{without gaps anywhere, but also simply at every point}. The fixed points themselves, of course, play a special part, whose nature is easy to see from what we have just described.

It is now evident that the region 1 really is a fundamental domain for the group of the substitutions \(V^n\). Take any point \(z_0\) in the complex plane\Fn{But \(z_0\) is not to be either of the fixed points. Strictly speaking, the fundamental domain consists of the region 1 together with the two isolated fixed points; for our purposes later on, though, we need not make the notion this precise.}. It belongs to a particular annular region \(V^n\). Thus \(z=V^{-n}(z_0)\) is a point in the region 1 equivalent to \(z_0\). If, on the other hand, \(z_0\) is an arbitrary point in the region 1, then whatever exponent \(n\) other than 0 we choose, the point \(V^n(z_0)\) lies in the annulus \(V^n\) and for that very reason does not lie in the region 1. But the convention about the boundary points of the region 1 was needed for this to hold without exception: applying \(V\) does indeed carry one of these boundary circles into the other.

\Figure{1-045}{Fig.~45.}
Now that we have spent so much time on the case of a hyperbolic substitution \(V\), we can be \NFolio{I}{189}all the briefer about the other two cases, where \(V\) is parabolic or elliptic. To begin with, the case of a parabolic substitution \(V\) almost settles itself once we notice that such a substitution can be viewed as the limiting case of a hyperbolic substitution when the fixed points coincide. Indeed, in \Go{en-fig-1-044}{Fig. 44} let the fixed points come infinitely close together, in just such a way that the path curves and level lines in the figure take up the arrangement appropriate to the parabolic substitution \(V\)! \emph{In Fig. \(45\) the shaded region \(V^0=1\) then actually gives us a fundamental domain for the cyclic group of the infinitely many parabolic substitutions \(V^n\),} as is easy to see by analogy with our earlier discussion of the hyperbolic substitution \(V\).

There is just one case we must still take up explicitly, in which the fixed point of the parabolic substitution \(V\) lies at infinity. The path curves and level lines are then two systems of parallel straight lines, orthogonal to one another. \emph{Once again, if we take any two level lines such that \(V\) carries one into the other, they bound a fundamental domain. It takes the shape of a strip in the plane.} As before, the only boundary points that belong to the region are those on \emph{one} level line (say the one drawn heavily in \Go{en-fig-1-046}{Fig. 46}). Indeed, the points on the two boundary lines of our region are again equivalent to one another, since the generating substitution \(V\) of the group carries one line into the other.

\Figure{1-046}{Fig.~46.}
\SecHead{\SecMark{1-2-1-s12}{§ 12. Continued: the case of an elliptic substitution V; freedom in the shape of the fundamental domain of a cyclic group}}{§ 12.}{Continued: the case of an elliptic substitution \(V\); freedom in the shape of the fundamental domain of a cyclic group.}
Things are substantially different in the case of an elliptic substitution \(V\), which we now consider. Let us write \(V\) at once in the form:
\[\frac{z'-z_1}{z'-z_2}=e^{\vartheta i}\cdot\frac{z-z_1}{z-z_2}.\]

Here we must distinguish two cases. First, let us suppose \emph{that the ratio of the number \(\vartheta\) to \(\pi\) is numerically rational, \(\vartheta=2\pi\cdot\frac{p}{q}\),} where \(p\) and \(q\) are taken to be integers with no common divisor. In this case, repeating \NFolio{I}{190}\(V\) generates a cyclic group of \emph{finite} order \(q\), which clearly consists of the following substitutions:
\[\frac{z'-z_1}{z'-z_2}=e^{\frac{2\mu\pi i}{q}}\cdot\frac{z-z_1}{z-z_2},\quad (\mu=1, 2, \cdots q).\]
\emph{We will accordingly call \(V\) an elliptic substitution of period \(q\).}

Now take any circular arc joining the two fixed points \(z_1\), \(z_2\) of \(V\) as our first level line, and apply the \(q\) substitutions of the group to it. This gives a system of \(q\) level lines, arranged so that any two successive ones meet at the fixed points at an angle of \(\frac{2\pi}{q}\). In this way the whole plane is divided into \(q\) lune-shaped regions, each bounded by two successive lines among our \(q\) level lines. \emph{We can now use any one of these regions as a fundamental domain for our group, though of course we must again assign to it only the points on one boundary line.} \Go{en-fig-1-047}{Fig. 47} shows how this looks in the special case \(q=8\).

\Figure{1-047}{Fig.~47.}
For the proof, we again take the \(q\) regions we have just marked off by the level lines and, following our earlier principle, \NFolio{I}{191}name them after the substitutions of the group. Since \(V^q=1\), the exponent \(n\) in \(V^n\) can be reduced modulo \(q\) at will. If a point \(z_0\) now lies in the region \(V^n\), then in the region 1 we have the equivalent point \(z=V^{-n}(z_0)\). On the other hand, we see at once that no two equivalent points can be found in that region.

\emph{If, second, the ratio of the number \(\vartheta\) to \(2\pi\) is not rational,} then none of the substitutions \(V^n\) with \(n\gtrless 0\) is the identity, and we say that the elliptic substitution \(V\) is aperiodic. With each new application of \(V\), a point moves into yet another position, and these positions gradually become more and more densely distributed all along its path curve. So we can always find points equivalent to a given point arbitrarily close to it. If we wanted to speak of a fundamental domain here as well, it would have to be an infinitely narrow lune with the two vertices \(z_1\), \(z_2\), but at that point the geometric notion of a “region” no longer applies. \emph{Thus there is no proper fundamental domain in this case.} In any event, substitutions of this kind will not occur at all in what follows, so we have no need to dwell on them any longer.

We will pass over loxodromic substitutions here, but we must still point out how wide a variety of possible shapes we had to choose from when we singled out the fundamental domains above. Indeed, the fundamental domain of a group is in itself still very much a matter of choice. All the notion of a fundamental domain requires is that for \emph{every} point of the plane it supply \emph{one} equivalent point. So once we have fixed it in a particular way in any given case, we can cut off points or pieces of it as we please and replace them with equivalent ones. The new region will always meet the requirements for a fundamental domain just as well as the old one.

In general, the new region we have just been speaking of will consist of separate pieces, and that is a complication we will certainly leave aside. But even if it is to be connected throughout, there is still a great variety of ways to choose the fundamental domain in any given case. Picture once more the arrangement of the path curves and level lines of the given generating substitution \(V\), and draw a line \(C\) of any shape, subject to just \emph{one} condition: \emph{it must intersect every path curve, and each only once.} To this line we apply \NFolio{I}{192}all the operations \(V^n\) of the cyclic group, so that it takes up a finite or an infinite number of new positions \(C^{(n)}\), according as the group we are dealing with has finite or infinite order. Provided our group has a fundamental domain at all, any two neighboring curves among our \(C^{(n)}\) will always bound a region that meets all the requirements for a fundamental domain of the given group\Fn{It would even be permissible for \(C^{(0)}\) to intersect a given path curve \emph{more than once}, provided only that this line \(C^{(0)}\) crosses neither itself nor any of the other \(C^{(n)}\); the assumption in the text has only this to recommend it: it is particularly easy to picture.}. Of all these regions, the ones we gave at the outset are the simplest. They arise when we choose the curves \(C^{(n)}\) to be level lines (so that only the choice of the first \(C^{(0)}\) is left to us). Nor will we have any reason later on to depart from these simplest shapes of the fundamental domains of cyclic subgroups.

\SecHead{\SecMark{1-2-1-s13}{§ 13. Special considerations for modular substitutions: the elliptic modular substitutions}}{§ 13.}{Special considerations for modular substitutions: the elliptic modular substitutions.}
Let us now turn specifically to the group of modular substitutions. Among its cyclic subgroups made up of elliptic substitutions, we found in \Go{en-1-2-1-s9}{§ 9}, to begin with, subgroups of order \emph{two}. Let one of these contain the substitutions \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) and \(V^2(\omega)=\omega\), so that \(\alpha+\delta=0\). To construct a definite fundamental domain for this cyclic group to use in what follows, let us first mark the two fixed points of \(V\):
\[\omega_1, \omega_2=\frac{\alpha\pm i}{\gamma}.\]
The number denoted by \(q\) in the preceding section is 2 here, so the two level lines that bound the fundamental domain will make up a \emph{whole} circle. We arrange matters so that the fixed points lie at opposite ends of a diameter of this circle or, what comes to the same thing, so that each of our two level lines is just a semicircle. We choose the part of the plane \emph{outside} the circle just found as our fundamental domain, and we have shaded it in \Go{en-fig-1-048}{Fig. 48} below. Of the boundary points of the region, only those on the more heavily drawn level line are to belong to it.

\NFolio{I}{193}From \Go{en-fig-1-048}{Fig. 48} we read off the theorem: \emph{Of two points equivalent with respect to this cyclic group, one is separated from the real point \(\omega=\frac{\alpha}{\gamma}\) by a distance\Fn{In giving this distance, disregard a negative sign of \(\gamma\) if one occurs.} \(\leqq\frac{1}{\gamma}\).} In particular, we conclude: \emph{The fixed points of the substitutions in question can be at a distance of at most \(1\) from the real axis.} This happens for \(\gamma=1\), and thus, for example, for the substitution \(T\). For this substitution in particular, take \Go{en-fig-1-048}{Fig. 48} as your guide to the fundamental domain.

\Figure{1-048}{Fig.~48.}
There are also cyclic subgroups of order \emph{three} made up of \emph{elliptic} modular substitutions. Let \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) be a generator of such a subgroup. The fixed points of this substitution\Fn{Here and in what immediately follows we always keep to the convention \(\alpha+\delta\geqq 0\) already adopted above (\Go{en-1-2-1-s9}{§ 9}).} are
\[\omega_1, \omega_2=\frac{2\alpha-1\pm i\sqrt{3}}{2\gamma}.\]
For our first level line we choose the \emph{straight line joining} \(\omega_1\), \(\omega_2\). Since \(q=3\) here, \(V\) carries it into altogether \emph{two} other positions, which meet one another at the fixed points at angles of \(\frac{2\pi}{3}\). Let these last two level lines bound the fundamental domain of our cyclic group; the details can be seen in \Go{en-fig-1-049}{Fig. 49}. From this figure we draw a further conclusion: \emph{Of two points equivalent with respect to our cyclic group, one is always at a distance \(\leqq\frac{1}{\gamma}\) from either the point \(\omega=\frac{\alpha}{\gamma}\) or the point \(\omega=\frac{\alpha-1}{\gamma}\).} \NFolio{I}{194}And from this: \emph{The greatest distance from the real axis that the fixed points of these substitutions can reach is \(\frac{\sqrt{3}}{2}\).} This occurs for \(\gamma=1\) and thus in particular for the substitution \(U\).

\Figure{1-049}{Fig.~49.}
\SecHead{\SecMark{1-2-1-s14}{§ 14. Continued: conventions for the parabolic and hyperbolic modular substitutions}}{§ 14.}{Continued: conventions for the parabolic and hyperbolic modular substitutions.}
Now let \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) be a \emph{parabolic} modular substitution, that is, let \(\alpha+\delta=2\). Repeating \(V\) then generates a cyclic group of infinite order. Let us start with a fixed point at infinity, in which case \(V\) has the form \(V(\omega)=\omega+\beta\). \emph{In this case we bound the fundamental domain by two straight lines parallel to the imaginary axis at distances \(\pm\frac{1}{2}\beta\).} We count the points on the boundary line through \(\omega=-\frac{1}{2}\beta\) as belonging to the region. This is how we will construct the fundamental domain in the particular case \(V(\omega)=\omega+1\).

If the third coefficient \(\gamma\) of the parabolic substitution is not zero, its fixed point is the rational real point \(\omega=\frac{\alpha-1}{\gamma}\). It is then convenient to choose the level lines bounding the fundamental domain so that the resulting figure is symmetric about the fixed point in the elementary sense. The boundary circles of the fundamental domain are thus to be congruent and lie on opposite sides of the fixed point, as shown in the adjoining figure. The quantities that determine these circles are easy to calculate. If their diameter is \(d\), then besides the two intersections with the real axis that coincide at the fixed point, they meet it at \(\frac{\alpha-1}{\gamma}\pm d\). But the substitution must carry one of these two points into the other. We therefore have the equation:
\[\frac{\alpha-1}{\gamma}+d=V\left(\frac{\alpha-1}{\gamma}-d\right).\]
\NFolio{I}{195}Solving it for \(d\), we find, besides the obvious value \(d=0\), the one we are looking for, namely \(d=\frac{2}{\gamma}\). This gives the values marked in \Go{en-fig-1-050}{Fig. 50}.

\Figure{1-050}{Fig.~50.}
The following consequences are again immediate: \emph{Of two points equivalent with respect to the cyclic group generated by \(V(\omega)=\omega+\beta\), at most \Sp{one} is at a distance \(<\frac{1}{2}\beta\) from the imaginary \(\omega\)-axis.} And, correspondingly, from \Go{en-fig-1-050}{Fig. 50}: \emph{If two points are equivalent with respect to the cyclic group generated by the parabolic substitution \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\), \((\gamma\gtrless 0)\), one of them is at a distance \(\leqq\frac{1}{\gamma}\) from the point \(\omega=\frac{\alpha}{\gamma}\) or from the other point \(\omega=\frac{\alpha-2}{\gamma}\).}

Finally, let \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) be a hyperbolic substitution. First mark its two real irrational fixed points \(\omega_1\), \(\omega_2\). Then choose as boundaries of the fundamental domain the two congruent level lines of which \(V\) carries one into the other. This gives the arrangement of values shown in \Go{en-fig-1-051}{Fig. 51}. To check it, denote the intersections of the first of the two level lines with the real axis by \(x_1\) and \(x_2\), taking \(x_2\) between the fixed points of the substitution. The intersections of the real axis with the other boundary of the fundamental domain will then be at \(V(x_2)\) and \(V(x_1)\). Now follow the distance \(V(\omega)-\omega\) between pairs of real points \(\omega\) that correspond under our substitution. This is easy to do with the help of \Go{en-fig-1-040}{Fig. 40} (\Go{en-f-I-171}{p. 171}). We readily see that
\[f(\omega)=V(\omega)-\omega=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}-\omega,\]
if we disregard its sign, has a minimum at \(x_1\) but a maximum at \(x_2\). Now if we solve \(\frac{df}{d\omega}=0\) for \(\omega\), we find
\[x_1, x_2=\frac{-\delta\pm 1}{\gamma},\]
which gives our circles radii \(\frac{1}{\gamma}\). This \NFolio{I}{196}does indeed confirm at once the values of \(\omega\) marked in \Go{en-fig-1-051}{Fig. 51}. Finally, let us again keep the following theorem in mind: \emph{Of two points equivalent with respect to the cyclic group generated by the hyperbolic substitution \(V\), one always lies at a distance \(\leqq\frac{1}{\gamma}\) from either the point \(\omega=\frac{\alpha}{\gamma}\) or the point \(\omega=\frac{-\delta}{\gamma}\).}

\Figure{1-051}{Fig.~51.}
Looking back once more at the choices we have now made for the four kinds of modular substitutions, we see in particular that the theorem we have just stated about the positions of equivalent points holds in this form quite generally for all modular substitutions. Indeed, it reduces to the particular theorems above when we replace \(-\delta\) by \(\alpha\), \(\alpha-1\), or \(\alpha-2\), according to the case. The main reason is that we have bounded all the corresponding fundamental domains by circles of radius \(\frac{1}{\gamma}\). Keep these remarks in mind for later.

We have now solved one part of the problem this whole part of the book is meant to address. We have found a series of basic results about the \emph{cyclic subgroups} contained in the modular group. To be sure, we still have more work to do on these cyclic subgroups. But that calls for more advanced tools. We will prepare for that study in the next chapter and carry it out in the chapter after that. First, though, we have something to add that follows on from our earlier theorems on indirect circular transformations.

\SecHead{\SecMark{1-2-1-s15}{§ 15. On the substitutions of the variable z that represent indirect circular transformations}}{§ 15.}{On the substitutions of the variable \(z\) that represent indirect circular transformations\Fn{The work presented in the following three sections was first done by the editor.}.}
In the third chapter of the preceding part (\Go{en-f-I-89}{p. 89}), alongside the direct circular transformation between two planes or of a plane into itself, we introduced the indirect kind. In the indirect transformation, too, circles always corresponded to circles, and angles in one plane were equal in magnitude to their counterparts in the related plane. But its distinctive feature was this: in passing from an angle to its counterpart, the sides of the angle were reversed. We made a particular indirect circular transformation of the complex \(z\)-plane \NFolio{I}{197}by reflecting it in its real axis, and we now express this reflection analytically by sending \(z\) to
\[z'=\overline{z},\]
where \(\overline{z}\) is the complex conjugate of \(z\). Combining this particular case with the most general direct circular transformation gave us the most general indirect circular transformation. We thus find the latter represented by
\[\overline{V}(z)=\frac{a\overline{z}+b}{c\overline{z}+d},\tag{1}\]
where \(z'=\frac{az+b}{cz+d}\) is any of the substitutions discussed above\Fn{Cf. “Ikos.” p. 30, formula (2).}. From now on we will call these substitutions (1) \emph{operations or substitutions of the second kind}, as opposed to the linear substitutions, the only ones considered so far, which are of the first kind.

Composing an operation of the second kind \(\overline{V}\) with itself gives one of the first kind:
\[\overline{V}^2=V.\tag{2}\]
Here we distinguish cases according as the resulting substitution \(V\) is the identity, or is hyperbolic, parabolic, and so on. On that basis we divide the substitutions of the second kind into subtypes. Let us begin at once with a closer look at the substitutions \(\overline{V}\) that give \(\overline{V}^2=1\) and are therefore to be called \emph{substitutions of period two}.

The inverse of substitution (1) is
\[\overline{V}^{-1}(z)=\frac{-\overline{d}\overline{z}+\overline{b}}{+\overline{c}\overline{z}-\overline{a}},\tag{3}\]
where \(\overline{a}\) is the complex conjugate of \(a\), and so on. \(\overline{V}\) has period two if and only if \(\overline{V}^{-1}\) is identical to \(\overline{V}\). Let us therefore try making the coefficients in (1) and (3) proportional:
\[-\overline{d}=\pi a,\quad \overline{b}=\pi b,\quad \overline{c}=\pi c,\quad -\overline{a}=\pi d.\]
We can then examine the four equations this gives.

If at least one of the two coefficients \(b\), \(c\) is different from 0, we can also take it to be real, multiplying the four coefficients in (1) by a suitable common factor if necessary, as we are clearly still free to do. Then the proportionality factor we have just introduced is clearly \(\pi=1\). If we now \NFolio{I}{198}separate the coefficients into their real and imaginary parts, \(a=a_1+ia_2\) and so on, we get the following form for \(\overline{V}\):
\[\overline{V}(z)=\frac{(a_1+ia_2)\overline{z}+b_1}{c_1\overline{z}-(a_1-ia_2)}.\tag{4}\]
\emph{This substitution of the second kind does indeed have period two.}

If, on the other hand, both \(b\) and \(c\) vanish, we see at once that a necessary and sufficient condition for (1) and (3) to be identical is that \(\frac{a}{d}\) be a number of absolute value 1. But these operations clearly fall under the substitutions of form (4), and so we have the theorem: \emph{The substitutions of form \((4)\) represent precisely the operations of the second kind of period two.}

To calculate the fixed points of the substitution (4), if it has any, we set \(\overline{V}(z)=z=x+iy\) in (4) and find
\[c_1(x^2+y^2)-2a_1x-2a_2y-b_1=0,\tag{5}\]
an equation in which the imaginary parts have canceled identically. In (5) we now have the equation of a \emph{circle} in the complex \(z\)-plane, which is real, infinitely small, or, finally, imaginary, according to which relation holds in
\[a_1^2+a_2^2+b_1c_1\gtreqqless 0.\]
On the left here is the negative of the determinant of the substitution (4). Since 0 is ruled out for that determinant, \emph{we can further divide the operations in question into \Sp{two} subtypes, according as the circle \((5)\), which gives the points that \(\overline{V}\) sends to themselves, is real or imaginary,} or, in other words, \emph{according as the determinant of the substitution \((4)\) is negative or positive.} The operations of the first of these two subtypes are the ones we called \emph{reflections} in the preceding part. We will now extend this name to all substitutions of the second kind of period two, and accordingly call the circle (5) belonging to each such substitution, whether real or imaginary, its \emph{symmetry circle or circle of reflection.}

Now let the substitution (1) have a period higher than two. First of all, we form the substitution of the first kind
\[\overline{V}^2(z)=\frac{(a\overline{a}+b\overline{c})z+a\overline{b}+b\overline{d}}{(c\overline{a}+d\overline{c})z+c\overline{b}+d\overline{d}}\tag{6}\]
and denote its coefficients, for short, by \(a'\), \(b'\), \(c'\), \(d'\) in that order. Their determinant is \NFolio{I}{199}\[a'd'-b'c'=(ad-bc)(\overline{a}\overline{d}-\overline{b}\overline{c}),\]
and is therefore \emph{a positive real number.} Similarly, the sum of the first and fourth coefficients,
\[a'+d'=a\overline{a}+d\overline{d}+b\overline{c}+\overline{b}c,\]
clearly has a \emph{real} numerical value. These two facts are enough to show \emph{that \((6)\) can never be a loxodromic substitution.} Indeed, the number denoted by \(k\) in \Go{en-1-2-1-s1}{§ 1} (\Go{en-f-I-164}{p. 164}), when calculated for the substitution \(\overline{V}^2\), is
\[k=\frac{\left(a'+d'-\sqrt{(a'+d')^2-4(a'd'-b'c')}\right)^2}{4(a'd'-b'c')},\]
so for the values of \(a'\), \(b'\), \(c'\), \(d'\) here, the numerical value of \(k\) is either real and positive or complex of absolute value 1. This proves the claim we have just made. If, then, we call \(\overline{V}\) a hyperbolic substitution of the second kind when \(\overline{V}^2\) is a hyperbolic substitution of the first kind, and so on, \emph{the only remaining subtypes of operations of the second kind we have to name are the hyperbolic, parabolic, and elliptic.} The substitution \(\overline{V}\) belongs to the first, second, or third of these subtypes, according as the first, second, or third of the conditions
\[(a\overline{a}+d\overline{d}+b\overline{c}+\overline{b}c)^2\gtreqqless 4(ad-bc)(\overline{a}\overline{d}-\overline{b}\overline{c})\tag{7}\]
holds.

In asking now for the fixed points of a substitution \(\overline{V}\), we note that each would also have to be a fixed point of the substitution of the first kind \(\overline{V}^2\). Thus \(\overline{V}\) can have at most two fixed points, and for a parabolic substitution \(\overline{V}\) these would have to coincide in a single point. To look into this more closely, denote the fixed points of \(\overline{V}^2\) by \(z_1\) and \(z_2\). Applying \(\overline{V}\) either interchanges these two points or leaves each where it is. Indeed, notice that along with \(z_1\), the point \(z_1'=\overline{V}(z_1)\) is a fixed point of the substitution of the first kind \(\overline{V}^2\), since
\[\overline{V}^2(z_1')=\overline{V}(\overline{V}^2(z_1))=\overline{V}(z_1)=z_1'.\]
\emph{A parabolic substitution \(\overline{V}\) therefore always has a fixed point,} and the remaining cases turn out as follows: \emph{when we apply \(\overline{V}\), the two fixed points \(z_1\), \(z_2\) of \(\overline{V}^2\) each stay where they are if \(\overline{V}\) is hyperbolic, but \(z_1\), \(z_2\) are interchanged by \(\overline{V}\) if this substitution is elliptic.} To prove this we may take the two fixed points \(z_1\), \(z_2\) of \(\overline{V}^2\) to be in any particular positions we choose. So let us take, \NFolio{I}{200}as we have often done before, \(z_1=0\), \(z_2=\infty\). A substitution \(\overline{V}\) that leaves these two points individually in place must have the form \(z'=a\overline{z}\); on the other hand, a substitution \(\overline{V}\) that interchanges them has the form \(z'=\frac{b}{\overline{z}}\). Now the first of these two operations really is hyperbolic and the second elliptic, as we can see at once by calculating the corresponding substitutions \(\overline{V}^2\).

\SecHead{\SecMark{1-2-1-s16}{§ 16. Extension of a cyclic group of non-loxodromic operations of the first kind by associated reflections}}{§ 16.}{Extension of a cyclic group of non-loxodromic operations of the first kind by associated reflections.}
Let \(V\) first be any hyperbolic or elliptic substitution, and \(\overline{V}\) a reflection. From them we form the substitution of the first kind
\[V'=\overline{V}^{-1}V\overline{V}\tag{1}\]
and say that it comes from \(V\) by \emph{transformation}\Fn{Cf. “Ikos.” p. 6, 7.} under the reflection \(\overline{V}\). If \(z_1\), \(z_2\) are the fixed points of \(V\), then \(\overline{V}(z_1)\) and \(\overline{V}(z_2)\) are those of \(V'\), as we can see at once. So if we require \(V\) and \(V'\) to have the same fixed points, the operation \(\overline{V}\) must either carry \(z_1\), \(z_2\) each into itself or interchange them. For simplicity, let us confine ourselves here to reflections \(\overline{V}\) with a \emph{real} symmetry circle. It is then convenient to turn to \Go{en-fig-1-040}{Fig. 40} (\Go{en-f-I-171}{p. 171}), with the two systems of circles we used earlier to give a geometric picture of the substitution \(V\). We see the theorem at once: \emph{For \(V'\) and \(V\) to have the same fixed points, the only condition needed is that the symmetry circle of \(\overline{V}\) be a path curve or a level line of the substitution \(V\).}

To see more precisely which substitution \(V'\) this leads us to, we can of course use the fixed points \(z_1=0\), \(z_2=\infty\) again for the explicit calculation. We can also choose particular path curves and level lines as symmetry circles for the reflections we will use. So first write \(V(z)=\varkappa z\), taking \(V\) to be a hyperbolic substitution, and apply reflection in one of its path curves, \(\overline{V}(z)=\overline{z}\). We see at once that \(\overline{V}^{-1}V\overline{V}=V\). If instead we use reflection in one of its level lines, \(\overline{V}(z)=\frac{1}{\overline{z}}\), it is just as easy to check the equation
\[\overline{V}^{-1}V\overline{V}=V^{-1}.\]
\NFolio{I}{201}Doing the same at once for an elliptic substitution \(V\), we get the result: \emph{Reflection \(\overline{V}_B\) in a path curve always transforms an elliptic or hyperbolic substitution \(V\) into itself:}
\[\overline{V}_B^{-1}V\overline{V}_B=V;\tag{2}\]
\emph{under reflection \(\overline{V}_N\) in a level line, on the other hand, we have}
\[\overline{V}_N^{-1}V\overline{V}_N=V^{-1},\tag{3}\]
\emph{so \(V\) is transformed into its inverse substitution.}

\emph{This theorem holds in exactly the same form for parabolic substitutions as well.} For if we set \(V(z)=z+b\), with \(b\) a real number, then \(\overline{V}_B(z)=\overline{z}\) is reflection in a path curve, while \(\overline{V}_N(z)=-\overline{z}\) is reflection in a level line. We can check at once that equations (2) and (3) hold for these choices of \(V\), \(\overline{V}_B\), \(\overline{V}_N\) as well.

Formulas (2), (3) are now the starting point for a further, very important conclusion. If, along with the non-loxodromic substitution \(V\), we take as a generator of a group the reflection \(\overline{V}\) in one of its path curves or level lines, then the group will certainly contain the substitutions
\[V^n,\quad V^n\overline{V},\quad (n=0, \pm 1, \pm 2, \cdots).\tag{4}\]
Now it follows from equation (2) or (3) that these are also \emph{all} the operations of the group in question. For by those equations, every operation we generate from \(V\) and \(\overline{V}\) can be put into the form \(V^n\) or \(V^n\overline{V}\), according as the reflection \(\overline{V}\) was applied an even or an odd number of times. The group we have found contains the cyclic group of the substitutions \(V^n\) as a subgroup. We are only taking up an expression already used in the Vorlesungen über das Ikosaeder\Fn{Cf. “Ikos.” p. 23, 24.} when we say that \emph{the group is formed by extending its cyclic subgroup with an associated reflection \(\overline{V}\).} For short we may also speak of an \emph{extended cyclic group}, without meaning to claim that it is itself a cyclic group.

The nature of such an extended group is very different according as the reflection used to extend it is in \NFolio{I}{202}a path curve or a level line of the substitution \(V\). Let us take the first case to begin with, so that equation (2) applies. The extended group contains not only the cyclic subgroup of substitutions \(V^n\) already mentioned but also, in particular, the largest cyclic subgroup that the operation of the second kind \(V\overline{V}\) can generate. Composing this operation \(V\overline{V}\) with itself gives \(V^2\):
\[(V\overline{V})^2=V^2,\tag{5}\]
as follows at once from (2), \emph{so \(V\overline{V}\) agrees in subtype with \(V^2\), and thus also with \(V\).} Then by (5) all the operations of the cyclic group generated by \(V\overline{V}\) are represented by
\[V^{2m},\quad V^{2m+1}\overline{V},\quad (m=0, \pm 1, \pm 2\cdots).\]

These remarks take on still more importance when we prove \emph{that in this way we can reach all the cyclic groups that can be generated by operations of the second kind with a period \(>2\). In fact, every such operation can be represented in the form \(V\overline{V}\) by composing a non-loxodromic substitution \(V\) with the reflection \(\overline{V}\) in one of the path curves belonging to \(V\).} We can easily check this theorem by explicit calculation, taking the fixed points of the substitutions in question to be at \(z=0\) and \(z=\infty\), or at \(z=\infty\) alone if we are dealing with parabolic substitutions. With the fixed points in these particular positions, the forms for our three subtypes of substitutions are
\[z'=\varkappa e^{\vartheta i}\cdot\overline{z},\quad z'=\frac{\varkappa e^{\vartheta i}}{\overline{z}},\quad z'=e^{\vartheta i}\overline{z}+(\varkappa_1+i\varkappa_2)e^{\frac{\vartheta i}{2}},\]
which we have written straight away in a convenient form. Each of these substitutions can now be represented as a composition \(V\overline{V}\) if we take the following corresponding choices for \(V\) and \(\overline{V}\):
\[\begin{aligned} V(z)&=\varkappa z, & \overline{V}(z)&=e^{\vartheta i}\overline{z}, \\ V(z)&=e^{\vartheta i}z, & \overline{V}(z)&=\frac{\varkappa}{\overline{z}}, \\ V(z)&=z+\varkappa_1e^{\frac{\vartheta i}{2}}, & \overline{V}(z)&=e^{\vartheta i}\overline{z}+\varkappa_2ie^{\frac{\vartheta i}{2}}. \end{aligned}\]
Here, in all three cases, \(\overline{V}\) is indeed reflection in a path curve of \(V\). Moreover, it is very easy to see \emph{that each} \NFolio{I}{203}\emph{operation of the second kind can also be represented in the stated form \(V\overline{V}\) in only one way.}

If, on the other hand, \(\overline{V}\) is reflection in a level line of \(V\), the extended group has a substantially different structure. Since we can readily derive \(\overline{V}V^n\overline{V}=V^{-n}\) from (3) for every integer exponent \(n\), \emph{every substitution of the second kind \(V^n\overline{V}\) belonging to the extended group now in question is a reflection, and its symmetry circle is clearly a level line of \(V\).} The extended group thus has, in the abstract, the type of a \emph{dihedral group.} Finally, note that our group can be generated by certain pairs of reflections belonging to it. The two reflections \(\overline{V}\) and \(\overline{V}'=V\overline{V}\) do this, for example.

\SecHead{\SecMark{1-2-1-s17}{§ 17. Fundamental domains for the extended groups just considered}}{§ 17.}{Fundamental domains for the extended groups just considered.}
Carrying over the notions we introduced above, we call two points of the \(z\)-plane equivalent with respect to an extended group of the kind discussed if one is carried into the other by an operation of the first kind \(V^n\) or one of the second kind \(V^n\overline{V}\) in the group. A fundamental domain of the extended group is a region that contains, for any point of the plane, one and only one point equivalent to it with respect to the extended group. We will work out the fundamental domains in detail here only for the second class of extended groups just discussed, in which \(\overline{V}\) was reflection in a level line of \(V\); these groups alone matter for later use\Fn{The extended groups of the first class, by the way, are easy to deal with. As in the text, take the forms of the fundamental domain given earlier for whichever cyclic group of the substitutions \(V^n\) we are considering. The path curve of \(V\) that serves as the symmetry circle of \(\overline{V}\) divides this region into two pieces symmetric about that path curve, one of which we can choose as a fundamental domain for the extended group. With the help of the earlier \Go{en-fig-1-044}{Figures 44} (\Go{en-f-I-187}{p. 187}) etc., it is easy to see what shape it has and which boundary points belong to it. Applying the substitution \(V\) once to the region just found gives a new region next to it. Taken together, the two plainly give a fundamental domain for the cyclic group generated by the operation \(V\overline{V}\), an operation that, as we recall once more, can be taken as the most general of the second kind. We leave any further details on this point to the reader, however. It should be evident at once, by the way, that a fundamental domain for the cyclic group of order two generated by a single reflection with a real symmetry circle consists either of the inside of that symmetry circle or of the part of the plane outside it.}. Here again a more detailed treatment of the hyperbolic case may suffice.

\NFolio{I}{204}Using once more the familiar special positions of the fixed points, let us set \(V(z)=\varkappa z\) and thus \(\overline{V}(z)=\frac{\varkappa'}{\overline{z}}\), where \(\varkappa\), \(\varkappa'\) are positive real numbers and the first must also differ from 1. In particular, the operations of the second kind \(z'=\frac{\varkappa^n\varkappa'}{\overline{z}}\) belong to the extended group, and their symmetry circles are given by
\[x^2+y^2=\varkappa^n\varkappa',\quad (n=-\infty\cdots+\infty).\tag{1}\]
We denote each of them by \(K_n\) after the corresponding number \(n\). It is very easy to check that one application of the substitution \(V\) carries the circle \(K_n\) into \(K_{n+2}\). Let us note, then, that any two circles \(K_n\) and \(K_{n+2}\) bound a fundamental domain for the original cyclic group of the substitutions \(V^n\). Let us call this region \(B\) for short.

The circle \(K_{n+1}\) then divides the region \(B\) into two annular regions \emph{that are symmetric to one another with respect to this circle;} indeed, the two points \(\sqrt{\varkappa^n\varkappa'}\), \(\sqrt{\varkappa^{n+2}\cdot\varkappa'}\), lying on \(K_n\) and \(K_{n+2}\) respectively, are reflections of one another in \(K_{n+1}\). Of the two annuli that make up the region \(B\), let us call one \(\overline{B}\), \emph{and in it we then have a fundamental domain for our extended group.}

Indeed, every point \(z\) of the plane has an equivalent point \(z_0\) in the region \(B\). If \(z_0\) does not already lie in the region \(\overline{B}\), the equivalent point \(z_0'=V^{n+1}\overline{V}(z_0)\) certainly does. On the other hand, \(\overline{B}\) cannot contain two points equivalent with respect to the extended group. Certainly no operation of the first kind belonging to the group could carry one of two such points into the other, since \(\overline{B}\) lies entirely within the fundamental domain \(B\) of the original group. But neither can an operation of the second kind in the group carry two such points into one another, since the symmetry circle of that operation would have to pass between the two points, and the positions of the circles (1) rule this out. So we really do have \NFolio{I}{205}a fundamental domain for the extended group in \(\overline{B}\). We add one last point: \emph{here all boundary points without exception are to count as belonging to the region.}

We now name \(\overline{B}\) 1 after the identity substitution. Just as we did above in \Go{en-1-2-1-s11}{§ 11}, we then name the region that each operation of the extended group produces from \(\overline{B}\) after that operation. We thus have infinitely many annular regions corresponding to the full set of substitutions of the extended group, \emph{and they fit snugly together everywhere and, taken together, cover the \(z\)-plane completely and simply.} Indeed, it follows from the definition of a fundamental domain that any point \(z\) we pick lies in one, and only one, of these annular regions assigned to the substitutions of the group\Fn{Unless it happens to lie on the boundary circle of two neighboring regions.}.

An easy calculation shows that our infinitely many annular regions are precisely the ones into which the circles (1) divide the \(z\)-plane. So the shapes of the annuli and the way they crowd toward the fixed points are just what we have seen before. We have tried to make this clear with the drawing in \Go{en-fig-1-052}{Fig. 52}. In it both fixed points are taken to lie at finite points, and the constants \(\varkappa\), \(\varkappa'\) are also chosen so that the circles (1) include \NFolio{I}{206}the \emph{straight} level line. Any two neighboring annuli are then related to each other by an indirect circular transformation given by an operation of the second kind belonging to the group. We have therefore gone back to our earlier practice of alternating the shading.

\Figure{1-052}{Fig.~52.}
Finally, we must still discuss how much freedom there is in the shape of the fundamental domain \(\overline{B}\). Apart from the fact that we can choose any of the annuli in \Go{en-fig-1-052}{Fig. 52} for it, \emph{its shape is clearly determined completely}\Fn{We assume, of course, that the fundamental domain \(\overline{B}\) is to be connected, that is, not to fall into separate pieces.}, since it is bounded by two successive circles (1), which are fixed once the extended group is given. Here, then, we have a very striking difference from the fundamental domains of the cyclic groups made up of operations of the first kind alone. There was, after all, still the widest choice in shaping those regions\Fn{The reason the shape of \(\overline{B}\) is determined, incidentally, is that the extended group can be generated by reflections. Indeed, at the end of the preceding section we identified the two reflections \(\overline{V}\) and \(V\overline{V}\) as such generators. There is no room in the text to go any further into these matters.}. If we want to go back from the extended group to the original cyclic group of the substitutions \(V^n\) as a subgroup of it, our work above has already marked out the route to take. \emph{Clearly we have only to join two neighboring annuli in Fig. \(52\) into one larger annulus, and so arrive at the fundamental domain we seek.} We mention this theorem, which is obvious at this point, only because we will have to generalize it later.

\Figure{1-053}{Fig.~53.}
In the elliptic and parabolic cases the argument proceeds \NFolio{I}{207}along exactly analogous lines, and the results correspond in every respect to those we have just found. There seemed no need, then, to go into the details of the argument all over again here. Let it suffice to illustrate what happens with two more figures (\Go{en-fig-1-053}{Fig. 53}, 54), which will be clear without further explanation. As above, the elliptic case assumes that the ratio of the relevant number \(\vartheta\) to \(2\pi\) is numerically rational.

\Figure{1-054}{Fig.~54.}
\ShortRule
Now that we have finished our general discussion of operations of the second kind, we could return in particular to the modular substitutions and consider, alongside the ones examined above, modular substitutions of the second kind as well. But we had better save that discussion for the next chapter.

\clearpage
\UnitStart{1-2-2}{3}{II, 2. On the modular group and the corresponding tessellation of the ω half-plane}{4}
\NFolio{I}{208}\ChapNo{Chapter 2.}\ChapTitle{On the modular group and the corresponding tessellation of the \(\omega\) half-plane.}
In the tenth section of the preceding chapter we laid down the notions of equivalence and of a fundamental domain for groups of linear substitutions in general. We then studied them in particular for cyclic groups, and for certain groups formed from them by adjoining an associated reflection. In this new chapter we shall apply those two often-mentioned notions to the modular group. This will give us a chance to return in the fullest detail to the modular tessellation of the \(\omega\) half-plane, which we have already come across on several occasions. The purpose of this chapter is to make our intuition of that distinctive figure of triangles and of its relation to the modular group as vivid as we shall want it to be when we come to use the figure in treating our fundamental group-theoretic problem.

\SecHead{\SecMark{1-2-2-s1}{§ 1. Preliminary remarks on the fundamental domain of the modular group}}{§ 1.}{Preliminary remarks on the fundamental domain of the modular group.}
We have already called two points \(\omega'\), \(\omega\) of the complex \(\omega\)-plane \emph{equivalent with respect to the modular group if some modular substitution}
\[\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}\]
\emph{takes one to the other.} We shall keep coming back to pairs of points of this kind. So when we call them equivalent, let us leave out “with respect to the modular group” whenever it can be taken for granted.

Among the cyclic groups, as we saw on an earlier occasion, there are some for which fundamental domains do not exist. These are the cyclic groups generated by what are called aperiodic elliptic substitutions. All the more reason, then, when a noncyclic \NFolio{I}{209}group of linear substitutions is given to us by its substitutions, to treat the existence of a fundamental domain for it as an open question at first. But just as for most cyclic groups, we shall settle the question for the modular group by actually giving a fundamental domain for it.

In doing this we use the obvious principle that points equivalent with respect to a cyclic subgroup of the modular group are for that very reason equivalent with respect to the modular group itself. We conclude at once: \emph{A fundamental domain of the modular group can always be arranged to lie entirely within the fundamental domain of any cyclic subgroup of the modular group.}

Let us first choose the cyclic subgroup of parabolic substitutions generated by the operation \(S(\omega) = \omega + 1\). We took its fundamental domain\Fn{Cf. \Go{en-1-2-1-s14}{§ 14} of the preceding chapter (\Go{en-f-I-194}{p. 194}).} to be a strip of the plane bounded by two straight lines parallel to the imaginary axis at offsets \(\pm\frac{1}{2}\) from it. The points on the left boundary line were to be counted as part of the domain.

As our second cyclic subgroup let us take the one generated by \(T(\omega) = -\frac{1}{\omega}\), whose fundamental domain was the part of the \(\omega\)-plane outside the unit circle\Fn{See \Go{en-fig-1-048}{Fig. 48} (\Go{en-f-I-193}{p. 193}).}. The boundary points we were to count as part of this domain were those forming the semicircle from \(+i\) to \(-i\) through \(-1\).

We could therefore choose the shape of the fundamental domain of the modular group so that it lies entirely between the two straight lines parallel to the imaginary axis at offsets \(\pm\frac{1}{2}\) from it; alternatively, we could have it lie entirely outside the unit circle in the \(\omega\)-plane. But the question we now raise is this: Can we not shape the domain we are looking for so that it meets both requirements on its position at once? If we superimpose the two fundamental domains just described, for \(S\) and \(T\), as we do in \Go{en-fig-1-055}{Fig. 55} (\Go{en-f-I-210}{p. 210}), the region they both cover in the \(\omega\)-plane consists of two separate pieces symmetric about the real axis, picked out by shading in the figure. Can we, then, mark out a fundamental domain of the modular group within the region so bounded, which consists of \NFolio{I}{210}two separate pieces?

\emph{In fact, in the shaded region in Fig. \(55\) we have already found a fundamental domain of the modular group}, as we shall prove in the next section. For now let us just note that the shape of the region we have found is by no means unfamiliar. The imaginary axis divides the part in the upper half-plane into two symmetric halves, the left one being precisely the initial triangle of \Go{en-fig-1-036}{Fig. 36} (\Go{en-f-I-113}{p. 113}). Thus the upper part of the region drawn in \Go{en-fig-1-055}{Fig. 55} is made up of a shaded triangle and a neighboring unshaded triangle of the modular tessellation, and is itself again a circular-arc triangle, but with the angles
\[\frac{\pi}{3}, \frac{\pi}{3}, 0.\]
The lower part of the region in \Go{en-fig-1-055}{Fig. 55} is simply the reflection of the upper part in the real \(\omega\)-axis.

\Figure{1-055}{Fig.~55.}
If we were to bring the modular tessellation back into play in detail even now, we could indeed recognize a fundamental domain of the modular group in \Go{en-fig-1-055}{Fig. 55} by a short chain of reasoning. Such a procedure would even fit especially well with our general aim of keeping geometric intuition and the way we form group-theoretic concepts in constant, living contact. For now, however, we shall prove our theorem directly, by number-theoretic means. On the one hand, this ties in better with the preceding chapter, and on the other, it gives us further theorems that we would have to establish later anyway. Our argument falls into two parts, a negative one in which we show that the region in \Go{en-fig-1-055}{Fig. 55} contains no two equivalent points, and a positive one in which we must prove that every point of the \(\omega\)-plane really does have an equivalent point in the region\Fn{For the line of argument we shall follow here at first, one may consult the original works: first Dedekind’s often-mentioned letter to Borchardt in Crelle’s Journal, vol. 83, and then, in particular, Hurwitz’s paper \emph{“Grundlagen einer independenten Theorie der elliptischen Modulfunctionen u. s. w.”}, Math. Annalen, vol. 18 (1881), p. 528.}.

\NFolio{I}{211}\SecHead{\SecMark{1-2-2-s2}{§ 2. A closer look at the fundamental domain: the negative part of the required proof}}{§ 2.}{A closer look at the fundamental domain: the negative part of the required proof.}
Let us first show that no two points in the region we have so often referred to, in \Go{en-fig-1-055}{Fig. 55}, can be equivalent with respect to the modular group. This is easy if we go back to the theorems proved in \Go{en-1-2-1-s13}{§§ 13} and 14 of the preceding chapter. Suppose, contrary to our claim, that \(\omega'\) and \(\omega\) are two equivalent points in the region. Given the way we found the region, neither an operation
\[S^\beta(\omega) = \omega + \beta\]
nor \(T(\omega) = -\frac{1}{\omega}\) can possibly take one point to the other. It is true that the substitution \(S\) takes the straight boundary on the left to the one on the right, but of course only one of the two was to belong to the region. Likewise the points on the two circular arcs forming part of the boundary are equivalent in pairs, since the operation \(T\) takes them into one another. But there too, of course, only the halves drawn more heavily were to contribute points to the region.

So the equivalence of the two points \(\omega'\), \(\omega\) supposed to lie in our region would have to come from a substitution \(\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}\) with \(\gamma \gtrless 0\), distinct from \(T\). We now call on the theorem we found earlier (\Go{en-f-I-196}{p. 196}): Of the two points \(\omega'\), \(\omega\) equivalent under such a substitution, at least one lies at a distance \(\leqq \frac{1}{\gamma}\) from the real point \(\frac{\alpha}{\gamma}\) or from the other point \(\frac{-\delta}{\gamma}\), with \(\gamma\) taken to be positive. Now consider where our region lies in the \(\omega\)-plane. If \(\omega'\) and \(\omega\) both really lie in it, then by that theorem, as we can see, we must have \(\gamma = 1\), while one of the numbers \(\alpha\) or \(\delta\) must vanish. We are thus left with the substitutions:
\[\omega' = \frac{\alpha\omega - 1}{\omega}, \quad \omega' = \frac{-1}{\omega + \delta}.\]
But the substitutions of the first form are the inverses of those in \NFolio{I}{212}the second. Since inverse substitutions belong to the same cyclic subgroup, we can confine the rest of the argument to \(\omega' = \frac{\alpha\omega - 1}{\omega}\). Earlier we bounded the fundamental domain of this substitution, or of the cyclic group it generates, by two circles of radius 1 centered at \(\omega = 0\) and \(\omega = \alpha\); in each case the points of the circle drawn about \(\omega = 0\) were to belong to the fundamental domain so formed. We need only picture the geometry clearly to see that for any value of \(\alpha\) the region in \Go{en-fig-1-055}{Fig. 55} lies entirely within the fundamental domain given for the substitution \(\omega' = \frac{\alpha\omega - 1}{\omega}\). This makes it plain that the two equivalent points \(\omega'\), \(\omega\) cannot both lie in the region we have so often referred to.

We can sum up the geometry of our argument so far more briefly as follows. Imagine drawing the fundamental domains for all the cyclic subgroups of the modular group at once in the \(\omega\)-plane, in precisely the shapes we chose for them in the preceding chapter. We then find a region (the shaded one in \Go{en-fig-1-055}{Fig. 55}) common to \emph{all} these individual fundamental domains without exception. It is immediately clear that this region contains no \emph{two} points equivalent with respect to the modular group. What we must now show in more detail is that it also contains an equivalent point for \emph{every} point \(\omega\) we may choose.

\SecHead{\SecMark{1-2-2-s3}{§ 3. Continuation: the positive part of the proof; freedom in the shape of the fundamental domain}}{§ 3.}{Continuation: the positive part of the proof; freedom in the shape of the fundamental domain.}
To give the proof we still need, we must distinguish three cases according to where a point lies in the \(\omega\)-plane. The real \(\omega\)-axis is a path curve for every modular substitution. A point of the upper half-plane is therefore equivalent only to a point of that same half-plane, a point of the real axis only to a real point, and finally a point of the lower half-plane only to a point of that half-plane. For a point in the \emph{interior} of either half-plane, we must accordingly find an equivalent point in the triangular region that \Go{en-fig-1-055}{Fig. 55} gives for that half-plane. Both half-planes, however, can be treated in exactly the same way, so it will be enough to do this for one of them, say the upper half-plane. We shall consider the points of the real axis separately afterward.

\NFolio{I}{213}We now want to proceed by arithmetic alone, so let us first write down the condition for a point \(\omega' = x' + iy'\) to belong to the triangular region of \Go{en-fig-1-055}{Fig. 55} in the upper half-plane. It is clearly this:
\[-\frac{1}{2} \leqq x' < \frac{1}{2}, \quad x'^2 + y'^2 \geqq 1, \tag{1}\]
with the proviso that if equality holds in the last inequality, the first inequality is replaced by
\[-\frac{1}{2} \leqq x' \leqq 0.\tag{2}\]
But if for an arbitrary point \(\omega = x + iy\), \((y > 0)\) of the upper half-plane we want to find an equivalent point \(\omega'\) in the triangular region, it is enough to consider conditions (1) alone. For if it happened that \(0 < x' < \frac{1}{2}\), \(x'^2 + y'^2 = 1\), we would still have in \(\omega'' = -\frac{1}{\omega'} = -x' + iy'\) a point equivalent to \(\omega'\) that meets conditions (1), (2) in full.

Let us choose an arbitrary point \(\omega = x + iy\), subject only to having a nonzero positive ordinate \(y\) and finite \(x\), \(y\). Unless it already meets conditions (1), we shall now alternate two particular operations to form a finite chain of points \(\omega_1\), \(\omega_2\), \(\cdots\) equivalent to \(\omega\), the last of which will meet conditions (1). We go first to the equivalent point
\[\omega_1 = S^{a_1}(\omega) = \omega + a_1\]
and can choose the positive or negative integer \(a_1\) in only \emph{one} way so that the real part \(x_1\) of
\[\omega_1 = x_1 + iy_1\]
satisfies the inequality
\[-\frac{1}{2} \leqq x_1 < \frac{1}{2}.\tag{3}\]
If at the same time \(x_1^2 + y_1^2 \geqq 1\), then the point \(\omega_1\) we have just found already meets the requirements (1). If not, we apply the operation \(T\) to \(\omega_1\), which takes us to a new point equivalent to \(\omega\):
\[\omega_2 = -\frac{1}{\omega_1} = -\frac{x_1}{x_1^2 + y_1^2} + i\frac{y_1}{x_1^2 + y_1^2}.\]
Since \(\omega\) and \(\omega_1\) have the same ordinate \(y = y_1\) and \(x_1^2 + y_1^2 < 1\), \emph{the ordinate \(y_2\) of \(\omega_2 = x_2 + iy_2\) will be greater than that of \(\omega\). If in particular we take \(y = y_1 \leqq \frac{1}{2}\), then by \((3)\), \(y_2\) will even be at least twice as great as \(y_1\).}

\NFolio{I}{214}It is possible now that \(\omega_2 = x_2 + iy_2\) meets conditions (1), in which case we have reached our goal. If not, we repeat the same two operations we just applied to the original \(\omega = x + iy\). First we go to
\[\omega_3 = S^{a_2}(\omega_2) = \omega_2 + a_2\]
and choose the integer \(a_2\) so that \(x_3\) in \(\omega_3 = x_3 + iy_3\) satisfies the inequality \(-\frac{1}{2} \leqq x_3 < \frac{1}{2}\). Then either \(\omega_3\) is the point we are looking for, meeting conditions (1), or we apply the operation \(T\) again and go on to the new equivalent point \(\omega_4 = -\frac{1}{\omega_3}\).

We now claim \emph{that by alternating the operations \(S\) and \(T\) in this way we will in every case reach, after finitely many steps, a point \(\omega_n\) that actually meets conditions \((1)\).} For when we go from one point in our sequence to the next by the operation \(T\), we reach, as explained above, a point with a greater ordinate, and the ordinate is at least \emph{doubled} if the preceding one was \(\leqq \frac{1}{2}\). After a finite number of steps, then, we are sure to reach a point \(\omega_k = x_k + iy_k\) that, if it does not itself satisfy (1), at least satisfies the conditions
\[-\frac{1}{2} \leqq x_k < \frac{1}{2}, \quad y_k > \frac{1}{2}, \quad x_k^2 + y_k^2 < 1.\tag{4}\]
But then, as we shall now show, \(\omega_{k+2}\) is sure to meet the requirements of (1).

For the value of \(\omega_{k+2}\) is given by
\[\omega_{k+2} = x_{k+2} + iy_{k+2} = \frac{-x_k + a(x_k^2 + y_k^2)}{x_k^2 + y_k^2} + i\frac{y_k}{x_k^2 + y_k^2},\]
where the integer \(a\) is to be chosen so that
\[-\frac{1}{2} \leqq x_{k+2} < \frac{1}{2}.\]
In addition, (4) readily gives
\[(1 - ax_k)^2 + a^2y_k^2 \geqq x_k^2 + y_k^2,\]
whatever the integer \(a\) may be. A very short calculation turns this inequality into
\[\left\{\frac{-x_k + a(x_k^2 + y_k^2)}{x_k^2 + y_k^2}\right\}^2 + \left\{\frac{y_k}{x_k^2 + y_k^2}\right\}^2 \geqq 1,\]
that is, into \NFolio{I}{215}\[x_{k+2}^2 + y_{k+2}^2 \geqq 1.\]
\emph{So the point \(\omega_{k+2}\) does in fact meet conditions \((1)\).}

This takes care of the points of the upper \(\omega\) half-plane, and hence of those of the lower half-plane as well. Let us now turn to the points of the real axis. Here we must draw a basic distinction between the real rational and irrational points \(\omega\).

Let \(\omega = \frac{\alpha}{\gamma}\) be any one of the former. We take the fraction \(\frac{\alpha}{\gamma}\) to be in lowest terms, and then elementary theorems of number theory make it easy to find a modular substitution \(\omega' = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}\) whose first and third coefficients are precisely the numerator and denominator of that fraction. The modular substitution we have chosen now shows that \(\omega = \infty\) is equivalent to \(\omega' = \frac{\alpha}{\gamma}\). But the former of these points, which in keeping with \Go{en-fig-1-055}{Fig. 55} we had better denote by \(\omega = i\infty\), belongs to the triangular region in that figure. In fact, \(\omega = i\infty\) is one of its vertices, as we can see at once by projecting the \(\omega\)-plane stereographically onto the surface of a sphere. We have the result we wanted: \emph{A real rational point \(\omega\) and the point \(\omega = i\infty\) of our triangular region} (\Go{en-fig-1-055}{Fig. 55}, \Go{en-f-I-210}{p. 210}) \emph{are equivalent.} It follows, incidentally, that all real rational points are equivalent to one another.

If instead \(\omega\) is a real irrational point, then whatever the modular substitution, \(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\) is always again a finite real irrational point. But of the points on the real axis, only \(\omega = \infty\) belongs to the region in \Go{en-fig-1-055}{Fig. 55}, and this point, as we have just found, must be counted among the real rational points. Thus the region we have so often referred to contains no \emph{irrational} real point. As things stand, further considerations of an essentially new kind would be needed if we wanted to equip our fundamental domain so that it also gives an equivalent point for every real irrational point. We therefore decide for now to set the real irrational points aside altogether; and later on, too, we shall generally have to refrain from looking more deeply into these points.

With that qualification to what we said before, we reach the following result: \emph{The triangular region we have described, bounded by circular arcs or \NFolio{I}{216}straight lines and with vertices \(\omega = \varrho\), \(-\varrho^2\), \(+i\infty\), is a fundamental domain of the modular group for the upper \(\omega\) half-plane, including the real rational points \(\omega\). We can state a corresponding theorem at once for the lower half-plane and its triangular region in Fig. \(55\).}

We should add, though, that from the outset the shape of the fundamental domain of the modular group is undetermined to much the same degree as we found above for the fundamental domains of cyclic groups formed from operations of the first kind. Take just the fundamental domain for the upper half-plane, for example, and use the fact that its boundary curves correspond to one another partly by \(S\) and partly by \(T\). Cut out a piece of any shape from the edge of the region and apply the appropriate substitution \(S\) or \(T\) to attach it again at the corresponding place elsewhere on the boundary. We will always get another fundamental domain of the modular group for the upper half-plane. It should be plain at once that this does indeed let us give the boundary curves of the fundamental domain all sorts of further shapes. For what follows, however, it is convenient to start from the particular shape of the fundamental domain used in \Go{en-fig-1-055}{Fig. 55}.

\SecHead{\SecMark{1-2-2-s4}{§ 4. Singly and multiply equivalent points}}{§ 4.}{Singly and multiply equivalent points.}
If on some occasion we find that two points \(\omega\), \(\omega'\) are equivalent, we may want to decide how many modular substitutions take one to the other. If these are in all the \(m\) distinct substitutions
\[\omega' = V_i(\omega), \quad (i = 1, 2, 3, \ldots, m), \tag{1}\]
we call \(\omega'\), \(\omega\) \(m\)-fold equivalent to each other. The question is whether there are pairs of equivalent points with \(m > 1\).

Suppose \(\omega'\) and \(\omega\) lie in the upper half-plane. In (1) let us substitute for \(\omega'\), say, its value \(V_1(\omega)\). This gives the \(m\) new equations \(\omega = V_1^{-1}V_i(\omega)\), which, with the abbreviation \(V_1^{-1}V_i = V_i'\), we can also write as
\[\omega = V_i'(\omega), \quad (i = 1, 2, \cdots, m).\]
These \(m\) substitutions, the first of which is the identity, are all distinct. If \(m > 1\), then \(\omega\) is a fixed point of a substitution \(V_i'\), which, \NFolio{I}{217}given the assumed position of the point \(\omega\), can only be \emph{elliptic}. Let us therefore go through the fixed points of the elliptic substitutions listed in \Go{en-1-2-1-s9}{§ 9} of the preceding chapter (\Go{en-f-I-182}{p. 182}).

First let \(\omega = \frac{\alpha + i}{\gamma}\). The cyclic group of elliptic substitutions that belonged to this fixed point was of order \emph{two}. So in this case \(m = 2\). Now we have the following theorem at once: If \(\omega\) is \(m\)-fold equivalent to itself, so is every point equivalent to \(\omega\). We now look for the point of our fundamental domain equivalent to \(\omega = \frac{\alpha + i}{\gamma}\). By the theorem just stated, it too must be twofold equivalent to itself, and hence must be of the form \(\frac{\alpha + i}{\gamma}\), since there are no elliptic substitutions of period two other than those listed under I (\Go{en-f-I-182}{p. 182}). But for \(\frac{\alpha + i}{\gamma}\) to lie in the fundamental domain, we must have
\[-\frac{1}{2} \leqq \frac{\alpha}{\gamma} < \frac{1}{2}, \quad \left(\frac{\alpha}{\gamma}\right)^2 + \left(\frac{1}{\gamma}\right)^2 \geqq 1.\]
Now in the upper half-plane the \emph{only} solution of these inequalities is \(\alpha = 0\), \(\gamma = 1\), giving the fixed point \(\omega = i\) for the cyclic group generated by \(T(\omega) = -\frac{1}{\omega}\). To sum up: \emph{Two points \(\omega'\) and \(\omega\) of the upper half-plane are twofold equivalent to each other if and only if they are equivalent to \(\omega = i\); the points in question are those of the form \(\omega = \frac{\alpha + i}{\gamma}\).}

But there was also a second kind of cyclic subgroup of elliptic substitutions, namely those of order \emph{three.} The two fixed points of such a subgroup of the modular group lay at \(\frac{2\alpha - 1 \pm i\sqrt{3}}{2\gamma}\). \emph{All the points so specified, and no others, are threefold equivalent to themselves.} Let us see how many of them lie in the fundamental domain. There is certainly at least \emph{one} there. For this we have to find the integral solutions of the two inequalities:
\[-\frac{1}{2} \leqq \frac{2\alpha - 1}{2\gamma} < \frac{1}{2}, \quad \left(\frac{2\alpha - 1}{2\gamma}\right)^2 + \frac{3}{(2\gamma)^2} \geqq 1.\tag{2}\]
From the first we get
\[4\alpha^2 - 4\alpha + 1 \leqq \gamma^2,\]
while the second \NFolio{I}{218}gives
\[\alpha^2 - \alpha + 1 \geqq \gamma^2.\]
Subtraction gives the inequality \(3\alpha^2 \leqq 3\alpha\) for \(\alpha\), so that \(\alpha\) can only be 0 or \(+1\). For \(\alpha = 0\) the second condition (2) gives \(\gamma = \pm 1\), of which only \(\gamma = +1\) qualifies by the first. This first solution \(\alpha = 0\), \(\gamma = 1\) leads to \(\omega = \varrho\) if we consider only the upper half-plane. If we now take \(\alpha = 1\), the second inequality (2) again gives \(\gamma = \pm 1\), but this time only \(\gamma = -1\) qualifies by the first. Yet this second solution, the only other one, leads us back to the same point \(\omega = \varrho\), so this is the \emph{only} point of the fundamental domain threefold equivalent to itself. Hence the result: \emph{Two points of the upper half-plane are threefold equivalent to each other if and only if they are equivalent to \(\varrho\).} Finally, to complete the picture: \emph{For two equivalent points in the “interior” of the upper half-plane, \(m\) is always equal to \(1\), provided the point of the fundamental domain equivalent to them is distinct from \(i\) and \(\varrho\).}

Let us turn next to the real points, which can be dealt with at once. \emph{For any two real rational points, with \(\omega = i\infty\) included, we always have \(m = \infty\)}, an easy consequence of the fact that each such point is a fixed point of a cyclic group of parabolic modular substitutions.

In treating the upper half-plane we have dealt with the lower half-plane at the same time. In the discussions that follow, too, there is nothing special about the lower half-plane as compared to the upper one. From now on, then, we shall not consider it separately.

\SecHead{\SecMark{1-2-2-s5}{§ 5. The substitutions S and T as generators of the modular group}}{§ 5.}{The substitutions \(S\) and \(T\) as generators of the modular group.}
Let \(\omega' = V(\omega)\) be any modular substitution. Let us take \(\omega'\) here to be a point in the fundamental domain, but distinct from \(\varrho\) and \(i\). The point \(\omega\) then lies somewhere in the upper half-plane and, by our choice, is only singly equivalent to \(\omega'\). In \Go{en-1-2-2-s3}{§ 3} we saw how to take this point \(\omega\) to its equivalent point \(\omega'\) by applying the substitutions \(S\) and \(T\) in succession. If in doing so we apply \(S\) \(a_1\) times, then \(T\), then \(S\) again \(a_2\) times, and so on, we write symbolically:
\[\omega' = S^{a_n}TS^{a_{n-1}}T\cdots S^{a_2}TS^{a_1}(\omega). \tag{1}\]
\NFolio{I}{219}Here, as we saw above, \(n\) will always be a \emph{finite} integer. If we actually work out the substitution (1) found in this way, we must get precisely the given substitution \(V\), since \(\omega'\) and \(\omega\) are only singly equivalent. \emph{We can therefore form every modular substitution \(V\) by a finite chain of applications of the two substitutions \(S\), \(T\) in the form \((1)\), as the symbolic expression}
\[V = S^{a_n}TS^{a_{n-1}}T\cdots S^{a_2}TS^{a_1}\tag{2}\]
\emph{indicates. In this sense we call \(S\) and \(T\) the generating substitutions of the modular group}\Fn{Similarly, the homogeneous modular group can be generated by the two homogeneous substitutions \(S: \omega_1' = \omega_1 + \omega_2\), \(\omega_2' = \omega_2\) and \(T: \omega_1' = -\omega_2\), \(\omega_2' = \omega_1\). For if \(S\) and \(T\) in formula (2) of the text stand for these homogeneous substitutions, we are sure to get one of the two homogeneous substitutions corresponding to the symbol \(V\) (cf. \Go{en-f-I-143}{p. 143}); the other is then simply \(VT^2\). This also proves the theorem postulated above (\Go{en-f-I-59}{p. 59}) on forming all pairs of branches of \(\Omega_1(J)\), \(\Omega_2(J)\) from the initial branches.}.

It must therefore be possible, for example, to express the substitution \(U(\omega) = \frac{\omega + 1}{-\omega}\) in terms of \(S\) and \(T\). \emph{In fact, as we see at once:}
\[U = S^{-1}T. \tag{3}\]
From this formula \(TSU = 1\) follows at once, and indeed we saw earlier (\Go{en-f-I-58}{p. 58}) that applying \(U\), \(S\), and \(T\) in succession leads to the identity substitution, though that fact came up then in a substantially different form. Since \(U\) is of period three, \((S^{-1}T)^3\) is the identity substitution; thus \((S^{-1}T)^3 = 1\), an equation we can easily put into the other form:
\[STSTST = 1. \tag{4}\]
We call this equation \emph{a relation between \(S\) and \(T\)}\Fn{By the way, the only such relations for \(S\) and \(T\) are the two \(T^2 = 1\) and \(STSTST = 1\), as will be shown in detail later in this part, ch. 9 \Go{en-1-2-9-s1}{§ 1}.} and deduce from it, for example, the expression \(S^{-1} = TSTST\) for the substitution inverse to \(S\).

Finally let us write equation (1) in explicit form. With \(S\) and \(T\) given by
\[S(\omega) = \omega + 1, \quad T(\omega) = -\frac{1}{\omega},\]
we get from (1) \NFolio{I}{220}\[\omega' = a_n - \cfrac{1}{a_{n-1} - \ddots - \cfrac{1}{a_2 - \cfrac{1}{a_1 + \omega}}},\]
so that we have a \emph{continued fraction expansion} for the substitution \(V\).

\SecHead{\SecMark{1-2-2-s6}{§ 6. Covering the ω half-plane by equivalent circular-arc triangles with angles π3, π3, 0}}{§ 6.}{Covering the \(\omega\) half-plane by equivalent circular-arc triangles with angles \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), 0.}
In the preceding chapter, for example, in the case of a cyclic group of hyperbolic substitutions, we covered the whole \(z\)-plane with adjoining annular regions, which we named after the operations \(V^n\) of the group. Region 1 (corresponding to the identity substitution) was the original fundamental domain of the cyclic group; region \(V^n\) was its image under the substitution \(V^n\). The way these regions \(V^n\) cover the plane made it possible to see the most important properties of the cyclic group.

We shall now do something similar for the modular group, confining ourselves to the upper half-plane. We give the part of the fundamental domain we constructed above that lies there the name of the identity substitution 1 and, as we have done so often before, may also call it the \emph{initial region} or \emph{initial triangle.}

Region 1 is a circular-arc triangle with two vertices in the interior of the half-plane at \(\omega = \varrho\) and \(\omega = -\varrho^2\), while its third vertex, the point \(\omega = \infty\), lies on the real axis\Fn{Here, always keep in mind the stereographic projection of the \(\omega\)-plane onto the surface of a sphere as a way to picture it.}. The three circles forming the sides of triangle 1 are perpendicular to the real axis. If we now apply any modular substitution \(V\), the initial triangle 1 moves into a new position, which we name \(V\) after the substitution itself. This region \(V\) is in turn a circular-arc triangle whose sides are formed by circles perpendicular to the real axis and whose angles are again \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), 0. The vertex with angle 0 lies on the real axis, at a rational point \(\frac{\alpha}{\gamma}\) on it. The other two vertices are two points in the interior of the half-plane, equivalent to \(\varrho\) and \(-\varrho^2\), respectively. Between these two vertices, on the boundary of \NFolio{I}{221}triangle \(V\), lies a point equivalent to \(\omega = i\). The only boundary points counted as belonging to the triangle so named are those lying either on the side from the real rational vertex to the vertex equivalent to \(\varrho\), namely \(V(\varrho)\), or on the adjoining side between \(V(\varrho)\) and \(V(i)\).

Now let us construct one such triangle \(V\) for each modular substitution. The way the triangles sit in relation to one another must show in a characteristic way that in the initial triangle we really have a fundamental domain of the modular group. Pick an arbitrary point \(\omega'\) in the interior of the upper half-plane, for the moment not equivalent to either \(i\) or \(\varrho\). As we know, it has one and only one equivalent point \(\omega\) in the fundamental domain, and it is \emph{singly} equivalent to it, with, say, \(\omega' = V(\omega)\). We conclude that \(\omega'\) belongs to one particular triangle \(V\), the triangle swept out by \(\omega'\) as \(\omega\) describes the initial triangle 1. \emph{Taken together, the circular-arc triangles \(V\) therefore cover the entire upper half-plane without leaving a gap anywhere, while fitting neatly against one another without overlapping.} For if a point belongs to more than one triangle, by what we showed earlier it must be equivalent either to \(\varrho\) or to \(i\). But \(\varrho\) and \(i\) lie on the boundary of our initial triangle, so at those points too the triangles do not overlap but only meet. Here we shall keep to the convention we made about which triangles the boundary points belong to. Thus at each point equivalent to \(\varrho\) there are always \emph{three} triangles \(V\) that meet there \emph{and to which the point is counted as belonging}, and at each point equivalent to \(i\) there are \emph{two}.

In this way we have independently reached a series of theorems which, on the other hand, we could have read straight off the modular tessellation we already know. Let us now use that tessellation to illustrate the situation we have described in an actual figure. We said in the preceding chapter (\Go{en-f-I-180}{p. 180}) that the circles of the modular tessellation (\Go{en-fig-1-036}{Fig. 36}, \Go{en-f-I-113}{p. 113}) fall into two kinds, depending on whether they are made up of two or four sides of triangles. Imagine removing all the circles of the first kind from the figure and also taking away the alternating shading we used before for the triangles of the modular tessellation. \NFolio{I}{222}We then get precisely the figure that corresponds to the discussion we have just had. In \Go{en-fig-1-056}{Fig. 56} we have carried this out in more detail and entered in each triangle its corresponding substitution \(V\), written in terms of the generators \(S\) and \(T\). Triangle 1 is singled out by shading.

In \Go{en-fig-1-056}{Fig. 56} let us look in particular at which triangles the boundary points belong to. To show this, the boundary circles are always drawn with a double line on the side of the triangle to which they belong. We can then see that even the points on the boundaries of the triangles generally count as belonging to only one triangle. The only exceptions left are a point equivalent to \(i\), which belongs to two triangles, and a point equivalent to \(\varrho\), which belongs to as many as three of the six triangles surrounding it. This is how the multiple equivalence of these special points to themselves shows up geometrically.

\Figure{1-056}{Fig.~56.}
We also counted the real rational points as part of the upper half-plane. For these points too, the triangle tessellation we are considering lets us see a theorem stated in \Go{en-1-2-2-s4}{§ 4}. Every such point \(\omega = \frac{\alpha}{\gamma}\) was \(\infty\)-fold equivalent to itself. We now see in this simply the abstract formulation of the geometric theorem that from every real rational point a pencil of infinitely many triangles of the tessellation radiates into the \(\omega\) half-plane.

Finally we use \Go{en-fig-1-056}{Fig. 56} to practice an argument that we shall come back to \NFolio{I}{223}often in what follows. Each triangle \(V\) has three new triangles adjoining it along its three sides, and we want to find their names. If \(V\) is the initial triangle 1, its neighbors are the three triangles \(S\), \(T\), \(S^{-1}\), as indicated in \Go{en-fig-1-056}{Fig. 56}. If \(V\) is any other modular substitution, \(\omega' = V(\omega)\) sweeps out triangle \(V\) as \(\omega\) describes triangle 1. If \(\omega\) goes on to sweep out triangle \(S\), then \(V(\omega)\) describes the triangle adjoining \(V\) along the circle from \(V(i\infty)\) to \(V(-\varrho^2)\). We get precisely the same neighboring triangle if \(\omega\) describes the initial triangle in \(\omega' = V(\omega + 1) = VS(\omega)\). \emph{So the name of this neighbor of triangle \(V\) is \(VS\). In exactly the same way we find the names of the other two neighboring triangles to be \(VT\), \(VS^{-1}\), with the correspondence easy to see.} Finally, notice that \(U\) and \(U^2\) are the names of the two triangles that share the point \(\varrho\) with the initial triangle 1. Just as before we can easily conclude: \emph{Each point \(V(\varrho)\) equivalent to \(\varrho\) always belongs to the three triangles \(V\), \(VU\), \(VU^2\).}

\SecHead{\SecMark{1-2-2-s7}{§ 7. Extension of the modular group by reflections}}{§ 7.}{Extension of the modular group by reflections.}
In the preceding chapter we extended the cyclic groups of substitutions \(V^n\) discussed there by associated reflections. When we used the reflection \(\overline{V}\) for this purpose with any one of those groups, “the extended group” consisted of the substitutions \(V^n\), \(V^n\overline{V}\), \((n = 0,\penalty300  \pm 1,\penalty300  \pm 2,\penalty300  \cdots)\). We now want to see whether the modular group too can be extended in the same way. The general form of the operations of the second kind that represent reflections was (cf. formula (4), \Go{en-f-I-198}{p. 198}):
\[\overline{V}(\omega) = \frac{(a_1 + ia_2)\overline{\omega} + b_1}{c_1\overline{\omega} - (a_1 - ia_2)}. \tag{1}\]
Let us leave open whether the reflecting circle of \(\overline{V}\) is real or imaginary, or in other words whether the determinant of our substitution, \(-a_1^2 - a_2^2 - b_1c_1\), is negative or positive. We do, however, always want to assume that this determinant has the value \(-1\) or \(+1\):
\[a_1^2 + a_2^2 + b_1c_1 = \pm 1, \tag{2}\]
which we can always arrange if necessary by multiplying all four coefficients of the substitution by a common real factor.

If we now extend the modular group by the reflection \(\overline{V}\), the extended group will certainly contain, along with every modular substitution \NFolio{I}{224}\(V\), the operation of the second kind \(V\overline{V}\). But just as for the cyclic groups above, we now require that the substitutions \(V\), \(V\overline{V}\) we have named already make up the whole extended group, so that it contains no further operations of the first or second kind. For this, plainly, \emph{whenever \(V\) is a modular substitution, \(\overline{V}V\overline{V}\) must be one too}, which, using a customary turn of phrase from group theory, we express by saying \emph{that \(\overline{V}\) is to be permutable with the modular group.} The reflection \(\overline{V}\) always meets this requirement if it transforms the two operations \(S\) and \(T\) into operations of the group itself. This is easy to show from the theorem that \(S\) and \(T\) generate the modular group, once we remember that \(\overline{V}\) itself, as a reflection, must have period two. So let us see whether we can find reflections \(\overline{V}\) for which both \(\overline{V}S\overline{V}\) and \(\overline{V}T\overline{V}\) are again modular substitutions.

To specify the two operations of the first kind \(\overline{V}S\overline{V}\), \(\overline{V}T\overline{V}\) in a readily understood shorthand, we write only their four coefficients in each case. From (1) and the known forms of \(S\) and \(T\) we get:
\[\begin{aligned} \overline{V}S\overline{V} &= \begin{Bmatrix} a_1^2 + a_1c_1 + a_2^2 + b_1c_1 + i\cdot a_2c_1, & -a_1^2 + a_2^2 - i\cdot 2a_1a_2 \\ c_1^2, & a_1^2 + a_2^2 - a_1c_1 + b_1c_1 - i\cdot a_2c_1 \end{Bmatrix}, \\ \overline{V}T\overline{V} &= \begin{Bmatrix} a_1b_1 - a_1c_1 - i\cdot a_2(b_1 + c_1), & a_1^2 - a_2^2 + b_1^2 + i\cdot 2a_1a_2 \\ -a_1^2 + a_2^2 - c_1^2 + i\cdot 2a_1a_2, & -a_1(b_1 - c_1) + i\cdot a_2(b_1 + c_1) \end{Bmatrix}. \end{aligned} \tag{3}\]
These are to be modular substitutions. So let us identify the coefficients of these substitutions (3), one by one, with those of the substitutions \(\begin{pmatrix} e\alpha, & e\beta \\ e\gamma, & e\delta \end{pmatrix}\), where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are four integers with determinant 1, and where, for generality, we have included in the expression for these modular substitutions a real or complex factor \(e\) not yet specified more closely. We see at once, however, that this factor must be \(\pm 1\). For by (2) the determinant of the substitutions (3) is 1, so we must also have \(e^2(\alpha\delta - \beta\gamma) = e^2 = 1\). Since we can therefore disregard \(e\) altogether, the \emph{one} condition left is that the coefficients in the two substitutions (3) be real integers. This is possible only when \(a_2\) vanishes or, if \(a_2 \lessgtr 0\), when \(a_1 = b_1 = c_1 = 0\). The latter condition leads to the special operation: \NFolio{I}{225}\[\omega' = \overline{\omega}, \tag{4}\]
which does in fact meet the requirements, since for it we have \(\overline{V}S\overline{V} = S\), \(\overline{V}T\overline{V} = T\). Now let us look further at the operations with \(a_2 = 0\). Dropping the subscripts from the coefficients, which are now all real, we can write these operations as follows:
\[\overline{V}(\omega) = \frac{a\overline{\omega} + b}{c\overline{\omega} - a}, \quad -a^2 - bc = \pm 1. \tag{5}\]
Equations (3) now take the particular form:
\[\begin{aligned} \overline{V}S\overline{V} &= \begin{pmatrix} a^2 + ac + bc, & -a^2 \\ c^2, & a^2 - ac + bc \end{pmatrix}, \\ \overline{V}T\overline{V} &= \begin{pmatrix} a(b - c), & a^2 + b^2 \\ -a^2 - c^2, & -a(b - c) \end{pmatrix}. \end{aligned}\]
From the first of these equations it follows that \(a\) and \(c\) must be integers, and the second then requires \(b\) to have an integral value as well. There are no further conditions to meet. Hence the theorem: \emph{Besides \((4)\), any operation of the form \((5)\) can be used to extend the modular group, provided that \(a\), \(b\), \(c\) there are real integers.}

Yet the infinitely many operations (5) give us by no means infinitely many extensions of the modular group, but only \emph{two} distinct ones in all. For if we extend first by (4), the operations of the second kind in the extended group are
\[V\overline{V}(\omega) = \frac{\alpha\overline{\omega} + \beta}{\gamma\overline{\omega} + \delta}, \tag{6}\]
among which the reflections are characterized by \(\delta = -\alpha\). Thus all integral operations (5) of \emph{positive} determinant are already in the group extended this way, and if used in place of (4) would give no different extended group. But if we extend by the operation (5) of \emph{negative} determinant \(\omega' = -\overline{\omega}\), we get as the operations of the second kind in the extended group
\[V\overline{V}(\omega) = \frac{\alpha\overline{\omega} - \beta}{\gamma\overline{\omega} - \delta}, \tag{7}\]
which now include all integral operations (5) of negative determinant (namely when \(\alpha = \delta\)).

Of the two possible extensions of the modular group, \NFolio{I}{226}only the latter, by operations of the second kind with determinant \(-1\), will matter to us from now on. It is easy to check that an operation (6) always takes a point of either \(\omega\) half-plane to a point of the \emph{other} half-plane, \emph{whereas (7) takes each point \(\omega\) to a point of the same half-plane.} Looking ahead, however, we note that later we shall give significance in function theory only to operations that always take an arbitrary point of either half-plane to a point of the \emph{same} half-plane\Fn{Cf. also the earlier function-theoretic discussion on pages 113 and 114.}. \emph{From now on, accordingly, by the extended modular group we shall always mean only the one of these two groups that contains the operations \((7)\) as its substitutions of the second kind.} Let us therefore call only these operations \emph{modular substitutions of the second kind} and denote them in general by the abbreviation \(\overline{V}(\omega)\).

The operations of the second kind in the extended group are by no means all reflections. Only those with \(\alpha = \delta\) are. All the reflections so specified have a \emph{real} reflecting circle, since they have determinant \(-1\). In fact, this circle is given by the equation
\[\left(x - \frac{\alpha}{\gamma}\right)^2 + y^2 = \left(\frac{1}{\gamma}\right)^2 \tag{8}\]
or, if \(\gamma = 0\), by
\[2x = \beta,\tag{9}\]
where \(\omega = x + iy\). By contrast, note that among the operations (6) just \emph{one}, \(\omega' = \overline{\omega}\), has a real symmetry circle.

To tell which subtype each operation of the second kind in the extended modular group belongs to, we write inequality (7) on \Go{en-f-I-199}{p. 199} in terms of the coefficients at hand, so that it takes the form:
\[(\alpha^2 + \delta^2 - 2\beta\gamma)^2 = \{(\alpha - \delta)^2 + 2\}^2 \gtreqqless 4.\]
Apart from the case \(\alpha = \delta\), which gives the reflections, we clearly always have \(\{(\alpha - \delta)^2 + 2\}^2 > 4\). So by the general rule given in the passage cited, we have the theorem: \emph{The operations of the second kind in the extended modular group are \NFolio{I}{227}either reflections or hyperbolic substitutions of the second kind; elliptic or parabolic substitutions of this kind do not occur in the extended group.}

\SecHead{\SecMark{1-2-2-s8}{§ 8. The fundamental domain of the extended modular group}}{§ 8.}{The fundamental domain of the extended modular group.}
We will call any two points of the upper \(\omega\) half-plane equivalent with respect to the extended modular group if some modular substitution of the first or second kind takes one into the other. For any point of the upper half-plane, a fundamental domain of the extended modular group must contain one and only one equivalent point. Let us try to find a region of this kind.

To that end, let us use the circles given by (8), (9) \Go{en-1-2-2-s7}{§ 7}, which we found to be the mirror circles of the modular substitutions of the second kind with period two. Certainly none of these circles may pass through the “interior” of the domain we seek. Rather, just as with the extended cyclic groups above, if they play any part at all in the fundamental domain we are now looking for, they must be boundary curves of it. It is still not clear, though, whether we can bound the fundamental domain entirely by such mirror circles. Equation (9) \Go{en-1-2-2-s7}{§ 7} gives a system of straight lines parallel to the imaginary axis, spaced at intervals of \(\frac{1}{2}\). Two consecutive lines, for example, are specified by \(x = 0\) and \(2x + 1 = 0\). We have drawn them in \Go{en-fig-1-057}{Fig. 57} and added the circle given by (8) \Go{en-1-2-2-s7}{§ 7} for the particular values \(\alpha = 0\), \(\gamma = 1\).

\Figure{1-057}{Fig.~57.}
The three curves just indicated bound the circular-arc triangle shaded in the figure, with vertices at \(\omega = i\), \(\varrho\), \(i\infty\) and angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0, respectively. It takes only a little thought to see that none of the circles (8), (9) \Go{en-1-2-2-s7}{§ 7} passes through the interior of the region we have just found. This region is already very familiar to us. In fact, we have recovered the \emph{initial triangle} from which the whole \NFolio{I}{228}modular tessellation arose in the preceding part by the law of symmetry. \emph{Here we come to know this initial triangle in its role as a fundamental domain of the extended modular group; for that is indeed what it is}, as we can easily show.

For the point \(\omega = x + iy\) to lie in the region we constructed, the necessary and sufficient condition is
\[-\frac{1}{2} \leqq x \leqq 0, \quad x^2 + y^2 \geqq 1. \tag{1}\]
But no matter where we took a point in the half-plane, we could always find an equivalent point \(\omega' = x' + iy'\) satisfying conditions (1), (2) \Go{en-1-2-2-s3}{§ 3}. If this point does not also satisfy the condition \(-\frac{1}{2} \leqq x' \leqq 0\) given in (1), we go on to the equivalent point \(\omega'' = -\overline{\omega'}\). This point will certainly satisfy condition (1) and so lie in the region in question. We have thus established the first essential property of a fundamental domain.

On the other hand, if this is to be a fundamental domain, there must not be \emph{two} points in the region of \Go{en-fig-1-057}{Fig. 57} that are equivalent with respect to the extended group. And in fact no such points can be found. For if the two distinct equivalent points \(\omega'\), \(\omega\) belonged to our region, then by the earlier theorems there could certainly be no modular substitution of the first kind taking \(\omega\) into \(\omega'\). So we would have \(\omega' = \overline{V}(\omega)\), where \(\overline{V}\) would have to be a modular substitution of the second kind. But set \(\omega'' = -\overline{\omega}\). Then \(\omega''\) and \(\omega' = \overline{V}(-\overline{\omega}'') = V(\omega'')\) would have to be two distinct equivalent points, both satisfying conditions (1), (2) \Go{en-1-2-2-s3}{§ 3} and yet related by a modular substitution of the \emph{first} kind. No such pair of points exists, and that is just why the two points \(\omega'\), \(\omega\) we supposed cannot be found in our region either, as we wanted to prove. Moreover, our argument also shows that even on the boundary of our region there are no pairs of points equivalent with respect to the extended modular group. \emph{So we will include all its boundary points without exception in the fundamental domain of the extended group that we have just found}, unlike what we saw above for the fundamental domain of the original modular group.

Let us now give the fundamental domain we have found the name 1 of the identity substitution, to take up our old practice \NFolio{I}{229}here as well. Any operation of the extended group will then transform domain 1 into a new circular-arc triangle with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0, which in turn is to bear the name of the substitution used. \emph{The triangles thus produced, corresponding to all the modular substitutions of the first and second kinds, will then cover the upper \(\omega\) half-plane completely and without gaps.} As we have often done in much the same way before, we infer this from the general definition of a fundamental domain.

But now the connection with the preceding third chapter is complete: the covering of the half-plane by circular-arc triangles that we have before us is just the one \emph{given by the modular tessellation (Fig. \(36\), p. \(113\)).} Indeed, the fundamental domain of the extended group was identical with the initial triangle of that tessellation, and the substitutions that gave the direct circular transformations relating the initial triangle to the other shaded triangles of the tessellation were precisely the modular substitutions \(V(\omega) = \frac{\alpha\omega + \beta}{\gamma\omega + \delta}\). \emph{In exactly the same way, however, the unshaded triangles can be produced from the shaded initial triangle by the substitutions of the second kind \(\overline{V}(\omega) = \frac{\alpha\overline{\omega} - \beta}{\gamma\overline{\omega} - \delta}\);} for the unshaded triangle adjoining the shaded initial triangle along the imaginary axis is clearly given by \(\omega' = -\overline{\omega}\), and from this one all the other unshaded triangles arise by the operations of the first kind \(V(\omega)\).

If the figure we already know from the first part thus appears in a new light\Fn{Notice also that in (8) and (9) \Go{en-1-2-2-s7}{§ 7} we have characterized the circles of the modular tessellation directly by their equations. It would be easy to give arithmetic criteria on the coefficients of these equations for telling which of the two kinds of circle distinguished earlier we are dealing with.}, we can now in turn use it to derive new theorems for the extended modular group. Here, for example, are some consequences we can read off at once: A point in the “interior” of domain 1 (\Go{en-fig-1-057}{Fig. 57} \Go{en-f-I-227}{p. 227}) is singly equivalent to itself with respect to the extended modular group, since only the identity substitution takes it into itself. A point on the boundary of this domain other than a vertex is twofold equivalent to itself, for it is a fixed point of one of the reflections in question. But the vertices \(\omega = i\), \(\varrho\), \(i\infty\) \NFolio{I}{230}are fourfold, sixfold, and \(\infty\)-fold equivalent to themselves, respectively. We then find the degree of equivalence of other pairs of points in the half-plane by going back to their corresponding equivalent points in the fundamental domain, just as we have done once before.

\SecHead{\SecMark{1-2-2-s9}{§ 9. Comparison of the fundamental domains of the original and extended modular groups}}{§ 9.}{Comparison of the fundamental domains of the original and extended modular groups.}
We can bring out the meaning of the last discussion more clearly by comparing the fundamental domain of the extended modular group with that of the original group, which included only modular substitutions of the first kind. We keep this latter domain in the form described earlier and begin at once by returning to the covering of the half-plane by circular-arc triangles with angles \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), 0, as we sketched it above in \Go{en-1-2-2-s6}{§ 6}. Since here we will be dealing throughout with different kinds of circular-arc triangles side by side, we had better first agree on a more precise terminology. Whenever it is useful to make the distinction, we will call the circular-arc triangles of the modular tessellation proper (\Go{en-fig-1-036}{Fig. 36}, \Go{en-f-I-113}{p. 113}), that is, those with angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), 0 that we have just named after the operations of the extended modular group, \emph{elementary triangles}. The fundamental domain of the original modular group then consists of the two neighboring elementary triangles whose common side is the part of the imaginary \(\omega\)-axis from \(+i\) to \(+i\infty\). These two elementary triangles in turn form a circular-arc triangle, namely one with angles \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), 0, and in keeping with the way we have just formed it, we will call it a \emph{double triangle}\Fn{In terms of the construction we are now using, we could also call the fundamental domain of the original group a circular-arc quadrilateral, since its boundary consists of \emph{four} sides of elementary triangles. To say that the fundamental domain of the original group consists of two fundamental domains of the extended group amounts, we can say, to saying that the original group has half as many substitutions as the extended group. We will come back to this relationship more than once.}.

So from now on, whenever this more precise terminology is useful, we will call the triangles described in \Go{en-1-2-2-s6}{§ 6} double triangles. Each one, in fact, is formed by combining two neighboring elementary triangles that share the \NFolio{I}{231}side with the angles 0 and \(\frac{\pi}{2}\) at its ends in both triangles. Under the convention of \Go{en-1-2-2-s6}{§ 6}, each such double triangle bears the name of a substitution of the \emph{first} kind: the name we gave its shaded elementary triangle in the preceding section. As before, we also call double triangle 1 the \emph{initial triangle for the original modular group}, while elementary triangle 1 is called the \emph{initial triangle for the extended modular group}.

It is particularly interesting to compare how much freedom we have in shaping the two fundamental domains. We said above that the boundary of the fundamental domain of the original group could be drawn in a great variety of ways, and that bounding it by circles or straight lines was only the simplest choice. \emph{In contrast, the fundamental domain of the extended group is completely determined from the start} (always assuming that we choose it to be \emph{connected}), because its boundaries are fixed as the mirror circles of certain modular substitutions of the second kind. The only freedom left is to choose whichever elementary triangle of the modular tessellation we please as our fundamental domain.

This theorem is all the more interesting if we think back to the extended cyclic groups at the end of the preceding chapter. The shapes of their fundamental domains were fixed in much the same way. But we could still extend a cyclic group in a variety of ways, since we could add to it, as an operation of the second kind, the reflection in any one of the level lines in question. Things are quite different for the modular group, which could be extended in only two ways. Indeed, if we restricted ourselves to the upper \(\omega\) half-plane, as we had to do in view of what comes later, there remained only the \emph{one} possible extension, the one we actually made. So if, in constructing the fundamental domains we have spoken of so often, we make group extension our guiding principle, and thus deal first with the fundamental domain of the \emph{extended} group (if there is one), then pass from it to the original group in the way described, we rule out from the start every freedom in shaping our domains that is not inherent in the very notion of a fundamental domain\Fn{Finally, let us recall here the three kinds of \(s\)-functions discussed in the preceding part. For all of them we could work out a theory built, down to the details, along the same lines as the one sketched here for \(\omega(J)\). In each case we would have an original group of linear substitutions of the variable \(s\), which could then be enlarged to an extended group by adding certain operations of the second kind. A single triangle of the corresponding tessellation would then give a fundamental domain for the extended group; two neighboring triangles, which generally speaking form a circular-arc quadrilateral, would give a fundamental domain for the original group.}.

\NFolio{I}{232}\SecHead{\SecMark{1-2-2-s10}{§ 10. The generating operations of the extended group}}{§ 10.}{The generating operations of the extended group.}
The initial triangle of the extended group, which as such bears the name 1 of the identity substitution, is carried into its three neighboring triangles by the three reflections in the imaginary axis, in the line given by \(2x + 1 = 0\), and finally in the unit circle. We give these three operations of the second kind the special names \(A\), \(B\), and \(C\), respectively. We accordingly set (cf. \Go{en-fig-1-058}{Fig. 58}, which follows shortly)
\[A(\omega) = -\overline{\omega}, \quad B(\omega) = -\overline{\omega} - 1, \quad C(\omega) = \frac{1}{\overline{\omega}}. \tag{1}\]
These substitutions, being reflections, have period two:
\[A^2 = 1, \quad B^2 = 1, \quad C^2 = 1. \tag{2}\]

Now let \(V(\omega)\) name any shaded or unshaded elementary triangle\Fn{Here, then, we are including modular substitutions of the second kind under \(V\) as well.}, so that \(\omega' = V(\omega)\) traces out this triangle as \(\omega\) sweeps over the initial triangle. It is easy to see that the three elementary triangles neighboring \(V\) bear the names \(VA\), \(VB\), \(VC\). Now, by moving from one triangle to a neighboring one, we can get from elementary triangle 1 to any other elementary triangle at all. So the way we have just named neighboring triangles readily gives us the theorem: \emph{The three operations \(A\), \(B\), \(C\) are generators of the extended group, so that every substitution of this group can be written symbolically as a product of the factors \(A\), \(B\), \(C\)}\Fn{Generating the extended group from the operations \(A\), \(B\), \(C\) corresponds exactly to the way the modular figure arose from the initial triangle by the law of symmetry, as described in the preceding part.}. Notice that, by equations (2), the same factor need never occur twice in a row in this product, let alone more often.

An operation of the extended group is of the first or second kind according to whether we produce it by an \NFolio{I}{233}even or an odd number of applications of the three substitutions \(A\), \(B\), \(C\). In particular, we have the theorem: \emph{It must be possible to generate the substitutions of the original group from these particular substitutions in it:}
\[AB, BA, AC, CA, BC, CB, \tag{3}\]
\emph{which are clearly inverses of one another in pairs.}

To see what operations (3) mean, we have drawn a number of elementary triangles in \Go{en-fig-1-058}{Fig. 58} and labeled them with the names of the corresponding substitutions. We can now easily see \emph{that formulas \((3)\) give us back precisely our old operations \(S\), \(T\), \(U\):}
\[\begin{aligned} AB &= S, & BA &= S^{-1}, \\ AC &= T, & CA &= T, \\ BC &= U, & CB &= U^{-1}. \end{aligned} \tag{4}\]

\Figure{1-058}{Fig.~58.}
In particular, formulas (4) give us new geometric definitions of the substitutions \(S\), \(T\), \(U\). \emph{For example, \(T\) means a reflection in the imaginary axis combined with one in the unit circle}, and it makes no difference in which order the operations are applied. Conversely, from the known periodicity of the substitutions \(T\) and \(U\), we get two further relations for the generators \(A\), \(B\), \(C\) of the extended group, in addition to relations (2) already given:
\[ACAC = 1, \quad BCBCBC = 1. \tag{5}\]
The first of these simply records what we said before, that \(A\) and \(C\) commute.

\NFolio{I}{234}\SecHead{\SecMark{1-2-2-s11}{§ 11. Transformations of the modular tessellation into itself. Regions radiating from a rational real point}}{§ 11.}{Transformations of the modular tessellation into itself. Regions radiating from a rational real point.}
If we apply any modular substitution of the first or second kind, the modular tessellation of the \(\omega\) half-plane, taken as a whole, is transformed into itself. Of course, the names of the elementary triangles as assigned in \Go{en-1-2-2-s8}{§ 8} will change in the process, and if we have applied an operation of the second kind, we would have to reverse the shading as well if the figure were to have its original appearance again.

Among these transformations of the modular figure into itself, the reflections in the symmetry circles we have now considered in \Go{en-1-2-2-s7}{§ 7}, formulas (8) and (9), were already used extensively in the preceding part. Here, however, we want to say a little more about how our figure is taken into itself when we apply a modular substitution of the \emph{first} kind. Our geometric interpretations of these substitutions by their path curves and level lines, as we developed them in the preceding chapter, will serve us well again here. They give us a way to picture how each substitution takes the figure into itself. And a completely clear picture is just what we are after here.

Here we would have to start with the two kinds of elliptic substitutions distinguished above, according to whether the fixed point lying in the upper \(\omega\) half-plane is equivalent to \(\varrho\) or \(i\)\Fn{Take, for instance, the substitutions \(T\) and \(U\) themselves, and look in \Go{en-fig-1-036}{Fig. 36}, \Go{en-f-I-113}{p. 113}, for the elementary triangles that go over into one another in the corresponding transformations of the figure into itself.}. But we will not linger over them, since the elliptic modular substitutions have already been discussed sufficiently in \Go{en-1-2-1-s8}{§ 8} of the preceding chapter.

It is more important now to look at the \emph{parabolic} substitutions in detail. Suppose one of them has the fixed point \(\frac{\alpha}{\gamma}\). First, let us see how the double triangles are arranged near this point. Let one of these double triangles be \(V_0 = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). A fan of infinitely many triangles then radiates from the point \(\frac{\alpha}{\gamma}\) into the half-plane; their names are \NFolio{I}{235}\[V_n = \begin{pmatrix} \alpha, & n\alpha + \beta \\ \gamma, & n\gamma + \delta \end{pmatrix}, \quad (n = -\infty \cdots +\infty).\]
We will call the region covered by all these triangles with the common cusp \(\frac{\alpha}{\gamma}\) by the name \(B\left(\frac{\alpha}{\gamma}\right)\). We now want to look more closely at its shape\Fn{This account follows in particular Dedekind's discussion in Cr. J. vol. 83 p. 273.}. This is all the more important because the regions \(B\left(\frac{\alpha}{\gamma}\right)\) radiating from all the rational points \(\frac{\alpha}{\gamma}\) plainly account for all the triangles in the modular figure.

The regions \(B\left(\frac{\alpha}{\gamma}\right)\) include \(B(i\infty)\), and this one is particularly easy to picture. If we draw two parallels to the real axis through \(\omega = i\) and \(\omega = \varrho\), respectively, the boundary of the region runs between these two lines, as shown in \Go{en-fig-1-059}{Figure 59}. It is made up of an infinite chain of circular arcs, all tangent to the horizontal line drawn through \(\omega = i\). On either side of its point of contact, each arc extends as far as the horizontal line through \(\varrho\), which it meets at an angle of \(\frac{\pi}{6}\).

\Figure{1-059}{Fig.~59.}
From the familiar theorems on circular transformations we can see at once what any region \(B\left(\frac{\alpha}{\gamma}\right)\) looks like. We draw two circles tangent to the real axis at \(\omega = \frac{\alpha}{\gamma}\), the first through \(\frac{\alpha i + \beta}{\gamma i + \delta}\), the second through \(\frac{\alpha\varrho + \beta}{\gamma\varrho + \delta}\). We then draw a chain of circular arcs all lying between these two circles. All these arcs are to touch the first circle and meet the second at an angle of \(\frac{\pi}{6}\). This system of successive circular arcs is completely determined once \NFolio{I}{236}we also specify, say, the point \(\frac{\alpha i + \beta}{\gamma i + \delta}\) as the point of contact of a first arc with the smaller of the two circles. The region thus looks as indicated here in \Go{en-fig-1-060}{Fig. 60}\Fn{\Go{en-fig-1-060}{Figure 60}, by the way, is meant only as a schematic drawing. For example, a side of an elementary triangle in the region \(B\left(\frac{\alpha}{\gamma}\right)\) will not in general be straight.}.

\Figure{1-060}{Fig.~60.}
Let us now approach the point \(\omega = \frac{\alpha}{\gamma}\) from the upper half-plane along a straight path, starting with the case where the path is perpendicular to the real axis. This path will cross only a \emph{finite} number of elementary triangles, for it will soon be in the triangle of \(B\left(\frac{\alpha}{\gamma}\right)\) whose two boundaries issuing from \(\frac{\alpha}{\gamma}\) turn their convex sides toward each other. If our path meets the real axis at a nonzero angle other than a right angle, it will always pass through \emph{infinitely many} triangles before reaching its goal. \emph{But after passing through a finite number of triangles, it will lead us into \(B\left(\frac{\alpha}{\gamma}\right)\) and will soon pass only through triangles of this region, though of course it will pass through infinitely many of them.} Much the same happens if we approach the point \(\omega = \frac{\alpha}{\gamma}\) along a curved path that meets the real axis at a nonzero angle. We can even suppose that our path touches the real axis at its destination. \emph{Provided only that, at that point,} \NFolio{I}{237}\emph{the radius of curvature of our path is smaller than that of the circle drawn above through \(\frac{\alpha}{\gamma}\)} and \emph{\(\frac{\alpha i + \beta}{\gamma i + \delta}\), we will always, once we have passed through a finite number of triangles, stay entirely within the region \(B\left(\frac{\alpha}{\gamma}\right)\) for the rest of the way.}

After this attempt to explain how the triangles radiating from the fixed point \(\frac{\alpha}{\gamma}\) of a parabolic substitution \(V\) are arranged, let us recall the motion of the plane by which we interpreted this substitution \(V\). The region \(B\left(\frac{\alpha}{\gamma}\right)\) is carried into itself as its triangles undergo a “shift” within the region in one direction or the other without changing their order (though if we look at their dimensions, each triangle will clearly stretch or shrink). All the sides of these triangles issuing from \(\omega = \frac{\alpha}{\gamma}\) serve as level lines of \(V\), and if we extend them beyond \(B\left(\frac{\alpha}{\gamma}\right)\), we get a picture of how the triangles outside \(B\left(\frac{\alpha}{\gamma}\right)\) go over into one another. The first thing we see is how, as we apply \(V\) repeatedly, new triangles keep welling up out of one of the two cusps where the upper half-plane presses toward \(\omega = \frac{\alpha}{\gamma}\) between the region \(B\left(\frac{\alpha}{\gamma}\right)\) and the real axis, while the triangles already there are pushed toward the other cusp and disappear into it. All the other regions \(B\left(\frac{\alpha'}{\gamma'}\right)\) always go over into one another intact, that is, without any one of them being cut up. So in those two cusps, which narrow without limit between \(B\left(\frac{\alpha}{\gamma}\right)\) and the real axis, there are still an unlimited number of regions \(B\left(\frac{\alpha'}{\gamma'}\right)\), however close we have come to the point \(\frac{\alpha}{\gamma}\) within those cusps. This agrees completely with the picture of the modular tessellation we arrived at in the preceding part.

Now, finally, let us consider a \emph{hyperbolic} modular substitution \(V\), whose two fixed points, as we know, are real and irrational. But whatever the irrational real point \(\omega_0\), if we approach it from the upper half-plane \NFolio{I}{238}along a path, say, perpendicular to the real axis or inclined to it at a nonzero angle, the path will always pass through \emph{infinitely many regions \(B\left(\frac{\alpha}{\gamma}\right)\)} before it reaches its goal \(\omega_0\). Moreover, the regions \(B\left(\frac{\alpha}{\gamma}\right)\) that we pass through will keep getting smaller and smaller, and so the rational values \(\frac{\alpha}{\gamma}\) in question will come closer and closer in value to the irrational number \(\omega_0\), which, however, they can never quite reach as long as \(\alpha\) and \(\gamma\) remain finite.

Now the path curves of a hyperbolic substitution \(V\) run up to the two irrational fixed points in just this way (that is, they meet the real axis at a nonzero angle). Applying \(V\) therefore transforms the modular tessellation into itself by shifting each region \(B\left(\frac{\alpha}{\gamma}\right)\) along the chain of regions \(B\) that are lined up with it on the same path curve in the way we have just sketched. There is no reason why a single application of \(V\) should take \(B\left(\frac{\alpha}{\gamma}\right)\) into the very next region \(B\left(\frac{\alpha'}{\gamma'}\right)\) in this series. It could go straight into the 2\textsuperscript{nd}, the 3\textsuperscript{rd}, say straight into the \(\nu\)th. The only point is that \(\nu\) is a \emph{finite} number, for after all there are only finitely many elementary triangles between the first and the new position of \(B\left(\frac{\alpha}{\gamma}\right)\). But throughout this discussion we must stress that the path curve in question is to lie in the “interior” of the upper half-plane. For it is easy to see that, for the same substitution, the number \(\nu\) in question grows larger and larger as the chosen path curve, in its course as a whole, comes closer to the real axis. Our argument does not apply to the two path curves formed by the portions of the real axis bounded by the two fixed points of \(V\)\Fn{One of these two path curves goes through the point \(\omega = \infty\), where we should still picture it as one continuous curve; transfer the figure to the complex \(\omega\)-sphere.}. We may note in advance, too, that if we take the path curve of \(V\) orthogonal to the real axis, what we have just discussed will have an important application in the next chapter to the theory of integral quadratic forms.

\NFolio{I}{239}\SecHead{\SecMark{1-2-2-s12}{§ 12. Projection of the modular figure into a figure of straight-sided triangles}}{§ 12.}{Projection of the modular figure into a figure of straight-sided triangles.}
To conclude, we will discuss a striking projection of the modular tessellation. We will not use it later on, to be sure, but its close connection with synthetic geometry makes it particularly noteworthy. Let us map the \(\omega\)-plane stereographically onto the surface of a sphere in some way we need not specify further; some circle \(K\) on the sphere will then carry the real values \(\omega\). The circle \(K\) divides the whole surface of the sphere into two spherical caps, one of which corresponds to the upper \(\omega\) half-plane. In accordance with the modular tessellation, this cap will be covered by infinitely many circular-arc triangles whose sides lie on circles orthogonal to \(K\).

Now let us picture all these triangle sides, supplied by the symmetry circles of the modular tessellation, as cut out on the surface of the sphere by corresponding planes. Since the circle each such plane cuts out on the sphere is orthogonal to \(K\), the plane passes through the pole \(P\) of the plane of \(K\) with respect to the sphere. Thus all the planes that correspond in this way to the symmetry circles of the modular tessellation belong to the bundle of planes through \(P\). Clearly, each elementary triangle of the upper \(\omega\) half-plane corresponds to a trihedral angle bounded by three planes of our bundle. All these trihedral angles fit exactly together and fill the entire interior of the tangent cone from the point \(P\) to the sphere along the circle \(K\), crowding ever more closely together everywhere as they approach the surface of the cone.

Now let us cut our system of trihedral angles by an arbitrary plane \(E\), which must not, however, contain \(P\). This plane then cuts the tangent cone just described in a conic, and for simplicity we will choose the position of \(E\) so that the conic is an ellipse. Each trihedral angle then gives in the plane section \emph{a straight-sided triangle, and all these straight-sided triangles, in one-to-one correspondence with the elementary triangles of the upper half-plane, cover the interior of the ellipse completely and without gaps.} We picture the straight-sided \NFolio{I}{240}triangles shaded alternately, as indicated in \Go{en-fig-1-061}{Fig. 61}, with the shaded triangles inside the ellipse corresponding to the shaded triangles of the \(\omega\) half-plane. That gives us the new form of the triangle tessellation we were after.

\Figure{1-061}{Fig.~61.}
Now it turns out that a few theorems of projective geometry give us an exceptionally elegant rule for constructing our new figure independently. First, let us recall that in geometry we commonly relate different conics projectively to one another, and conics to ranges of points on a straight line as well. In two figures related projectively in this way, in particular, four harmonic points of one always correspond to four harmonic points of the other. The correspondence is completely determined once we assign to three points of one figure three arbitrary points of the other.

We now have a one-to-one correspondence between the real \(\omega\)-axis and the ellipse (\Go{en-fig-1-061}{Fig. 61}) by way of the circle \(K\). We see at once that this correspondence is projective, \emph{so that, in particular, four harmonic points on the real \(\omega\)-axis correspond to a harmonic quadruple of points on the ellipse.} Notice further that this projective correspondence is not uniquely determined until we assign to three points of the real \(\omega\)-axis three points of the ellipse of our choice. Indeed, there are so many free choices in the projection we made above that we can not only choose our ellipse at will but can then also assign to three real points \(\omega\) any three points we like on the ellipse.

With this in mind, in \Go{en-fig-1-062}{Fig. 62} alongside we have assigned three points of the ellipse to the points \(\omega = 0\), 1, \(\infty\) and labeled them with these \(\omega\)-values. Next, in the \(\omega\) half-plane, we pick out the three symmetry circles given by
\[\begin{gathered} x = 0, x = 1, \\ \left(x - \frac{1}{2}\right)^2 + y^2 = \frac{1}{4},\end{gathered}\]
of which the first joins the points \(\omega = 0\) and \(\omega = \infty\), the second the points \(\omega = \infty\) and \(\omega = 1\), and the third, finally, \(\omega = 1\) and \(\omega = 0\). These three symmetry circles \NFolio{I}{241}will give us the straight lines joining the three marked points on the ellipse. The circular-arc triangle with vertices at \(\omega = 0\), 1, \(\infty\), bounded by these three symmetry lines and made up of six elementary triangles, thus gives us in the plane \(E\) the straight-sided triangle whose vertices are the three points on the ellipse corresponding to \(\omega = 0\), 1, \(\infty\).

\Figure{1-062}{Fig.~62.}
Following the law of symmetry, we now lay out in the \(\omega\)-plane three new neighboring triangles around that circular-arc triangle with vertices at \(\omega = 0\), 1, \(\infty\). Each of them again consists of six elementary triangles. Let us look at any one of these three triangles. It has two vertices in common with the original triangle; \emph{but the third vertex of the new triangle is harmonically separated from the third vertex of the original triangle by the two common vertices}, as follows from the law of symmetry. If we now carry this over to the one straight-sided triangle already drawn in \Go{en-fig-1-062}{Fig. 62}, the projective correspondence between the real \(\omega\)-axis and the ellipse gives us the following theorem: Alongside the first triangle, whose vertices are the points on the ellipse corresponding to \(\omega = 0\), 1, \(\infty\), three new triangles take their places. \emph{Each of them has two vertices in common with the first, while its third vertex is harmonically separated from the third vertex of the first triangle by the common vertices on the ellipse.}

To construct the fourth harmonic point on the ellipse, we now use a very familiar rule, and label the points of the ellipse simply by the corresponding real \(\omega\)-values. Draw the three tangents at the points 0, 1, \(\infty\) of the ellipse; they form a triangle circumscribed about the ellipse. In this triangle, join each vertex by a straight line to the point of contact of the opposite side. \emph{These three lines then cut out on the ellipse the three points corresponding to the values \(\omega = -1\), \(\frac{1}{2}\), \(2\), giving us the new vertices for the triangles neighboring the first. But at the same time these three lines give the subdivision of that first triangle into its six elementary triangles;} for they clearly correspond to the symmetry circles of the \(\omega\) half-plane that do the same job there.

We have illustrated all this in \Go{en-fig-1-062}{Fig. 62}. Now look at the figure and see for yourself that the construction we have just carried out for the triangle with vertices 0, 1, \(\infty\) can be applied again to the neighboring triangles we have just added. For the triangle with vertices \NFolio{I}{242}0, \(\frac{1}{2}\), 1, for example, we will draw the whole of the corresponding circumscribed triangle and again join its vertices by straight lines to the points of contact of the opposite sides. This gives us the two new neighboring triangles and, at the same time, the subdivision of the triangle we are now considering into its six elementary triangles. It is clear how we can apply this rule of construction again and again. In the end we will have covered the whole interior of the ellipse once over and without gaps with nothing but straight-sided triangles, which crowd toward the ellipse itself everywhere in infinite throngs. This, then, is a figure that can be constructed with a straightedge alone, corresponds exactly to the modular tessellation of the \(\omega\) half-plane, and can be used in its place to particular advantage, for example, in number theory\Fn{I have brought up this figure (which leads to a host of further geometric observations) repeatedly in my lectures from 1877 onward, because it is quite remarkable from a purely synthetic point of view as well. For it gives us the clearest picture of how to carry out by construction a fundamental task of synthetic geometry: to cover a one-dimensional basic figure (here our ellipse) with infinitely many elements by constructing, again and again, the fourth harmonic element from three arbitrarily given elements of that figure. In the fall of 1873, I had a lively conversation with the late Clifford about how we must see it as a task of modern mathematics to bring the mathematical disciplines we have inherited, which stand apart from one another, into living interplay; we agreed that this might be hardest for synthetic geometry and number theory. \emph{Figure \((62)\) in the text makes this connection.} On this point, compare in particular the number-theoretic discussion in the next chapter. \NPar Klein.}.

\clearpage
\UnitStart{1-2-3}{3}{II, 3. On integral binary quadratic forms and the conjugacy of modular substitutions}{4}
\NFolio{I}{243}\ChapNo{Chapter 3.}\ChapTitle{On integral binary quadratic forms and the conjugacy of modular substitutions.}
We have just seen how closely the modular tessellation of the \(\omega\) half-plane is connected with synthetic geometry. In this chapter we shall bring out its significance for number theory by going into one particular part of that subject. We shall deal with integral binary quadratic forms, and in particular with their equivalence and reduction. We need this excursion in any case before we can go on to examine the individual cyclic groups formed from modular substitutions, a study we broke off in the first chapter.

Throughout this chapter, by the way, when we speak simply of modular substitutions, we mean only operations of the first kind. We therefore say triangle for short where double triangle would be more exact, and equivalent points are always homologous points of two double triangles. It would by no means be impossible to bring in the operations of the second kind of the extended modular group as well. But we touch on them only once, in passing in a footnote.

\SecHead{\SecMark{1-2-3-s1}{§ 1. Terminology for quadratic forms}}{§ 1.}{Terminology for quadratic forms\Fn{Throughout this discussion, cf. the fourth part of Dirichlet's \emph{Vorlesungen über Zahlentheorie}, edited and supplemented by Dedekind (third edition, Braunschweig 1879).}.}
Following Gauss, number theorists customarily write the binary quadratic form as
\[ax^2 + 2bxy + cy^2.\tag{1}\]
Thus, of the three integers \(a\), \(2b\), \(c\), the middle one is taken from the outset to be even, a convention from which we shall \NFolio{I}{244}depart only once, and then quite in passing. From now on we use the following abbreviated notation for the quadratic form (1):
\[(a, b, c).\]

The integer \(b^2 - ac\) is called the \emph{determinant of the quadratic form:}
\[D = b^2 - ac. \tag{2}\]

In the problems we shall discuss, the value of the determinant is of the greatest importance for each quadratic form. If the determinant is a positive square, with zero included, form (1) can be split into two linear factors with rational numerical coefficients. We leave such forms entirely out of account here. We divide the remaining forms according to the sign of \(D\) into quadratic forms of \emph{positive} and those of \emph{negative determinant}. In the latter the first and third coefficients \(a\) and \(c\) must clearly have the same sign. Depending on whether that sign is positive or negative, we speak in this case of a \emph{positive or negative form.}

Finally, the largest integer \(\sigma\) that divides \(a\), \(2b\), and \(c\) is called \emph{the divisor of the quadratic form \((a, b, c)\).}

Having recalled the most important terms in the theory of quadratic forms, we turn at once to its first main problem, that of the equivalence of quadratic forms.

\SecHead{\SecMark{1-2-3-s2}{§ 2. On the equivalence of quadratic forms}}{§ 2.}{On the equivalence of quadratic forms.}
We shall not take up the equivalence problem for forms in its most general shape, but narrow it at once to the case we will need later. Let \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) be four integers with determinant 1:
\[\alpha\delta - \beta\gamma = 1.\]
We then write
\[x' = \alpha x + \beta y, \quad y' = \gamma x + \delta y\]
and use \(x'\), \(y'\) in place of \(x\), \(y\) as the variables of a given quadratic form. This gives the equation
\[ax^2 + 2bxy + cy^2 = a'x'^2 + 2b'x'y' + c'y'^2,\]
where \(a'\), \(b'\), \(c'\) are easily expressed in terms of \(a\), \(b\), \(c\) and the coefficients of the substitution \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). The two forms
\[(a, b, c), \quad (a', b', c')\]
are then called \emph{equivalent forms}, and the \NFolio{I}{245}problem arises of examining the equivalence of forms more closely.

The substitution \(x'=-x\), \(y'=-y\) leaves every form unchanged, so the two substitutions
\[x'=\alpha x+\beta y, \quad y'=\gamma x+\delta y\]
and
\[x'=-\alpha x-\beta y, \quad y'=-\gamma x-\delta y\]
carry a given form into the same new one. It follows at once \emph{that we can take precisely our inhomogeneous modular substitutions}
\[\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}, \quad \alpha\delta-\beta\gamma=1\tag{1}\]
\emph{to be the substitutions that carry quadratic forms into equivalent ones.} To reflect this point of view, we introduce the quotient \(\omega=x:y\) in place of the numbers \(x\), \(y\), and accordingly we may also write a given quadratic form \((a, b, c)\) as
\[a\omega^2+2b\omega+c.\]
But each time we carry out a substitution (1), we must then multiply by \((\gamma\omega'-\alpha)^2\) to clear the denominator that appears.

Now that we have made contact with the previous chapter, let us just point out \emph{that equivalent forms always have the same determinant;} this corresponds to the familiar fact in algebra that the discriminant of a quadratic form is an invariant.

Let us state right away the two problems that the theory of equivalence of forms has to solve first. Given two forms of the \emph{same} determinant, we must first decide \emph{whether they are equivalent or not.} If they are equivalent, the second problem follows: \emph{find all the substitutions}
\[\omega'=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\]
\emph{that carry one form into the other.}

In answering these questions we find that forms of positive determinant behave quite differently from forms of negative determinant. The latter are simpler to investigate in every respect, so we shall begin with them. We speak here only of positive forms of this kind, since exactly the same theorems hold for negative ones. After all, the negative forms come from the positive ones simply by multiplication by \(-1\).

\NFolio{I}{246}\SecHead{\SecMark{1-2-3-s3}{§ 3. Representation and reduction of forms of negative determinant}}{§ 3.}{Representation and reduction of forms of negative determinant.}
Let the positive quadratic form \((a, b, c)\) have negative determinant \(D=b^2-ac\). In what follows we shall allow the variables of this form to vary without restriction, so \(\omega\) in
\[a\omega^2+2b\omega+c\]
may also take arbitrary complex values. We use this freedom to bring in the roots of the equation
\[a\omega^2+2b\omega+c=0.\]
These are the two complex conjugate values of \(\omega\):
\[\omega=\frac{-b\pm\sqrt{D}}{a}.\]

The form in question is uniquely determined by the position of one of these points, say the one in the upper half-plane, and by the value of the determinant. For that complex value \(\omega\) is a root of a uniquely determined quadratic equation with real coefficients:
\[\omega^2+2\lambda\omega+\mu=0.\]
Our form must therefore be of the shape
\[\varkappa\omega^2+2\varkappa\lambda\omega+\varkappa\mu.\]
But since the form is positive and has determinant \(D\), \(\varkappa\) must have the \emph{positive} value
\[\varkappa=\sqrt{\frac{-D}{\mu-\lambda^2}}.\]

We may thus \emph{represent an arbitrary form of determinant \(D\) by the point in the upper half-plane}
\[\omega=\frac{-b+\sqrt{D}}{a}.\]
With this representation, the modular tessellation of the \(\omega\) half-plane gives us an exceedingly convenient means of solving the problems posed for forms of negative determinant, or rather of giving a geometric picture of the solution long known in number theory. We shall work this out first for the question of whether two forms are equivalent.

Let us first make a convention: \emph{if the one point \(\omega\) we are considering here, the point representing the form \((a, b, c)\), belongs to the initial triangle,} \NFolio{I}{247}\emph{we call this form “reduced.”} Our theory of the modular tessellation then gives the theorem at once: \emph{Every form is equivalent to one and only one reduced form.} For with this representation, at a given negative determinant the equivalence of forms means exactly the same thing as the equivalence we defined above for points of the \(\omega\) half-plane.

We can now settle the question of when two forms \((a, b, c)\) and \((a', b', c')\) of the same determinant are equivalent. Find the two substitutions
\[V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}, \quad V'(\omega)=\frac{\alpha'\omega+\beta'}{\gamma'\omega+\delta'}\]
that move the corresponding points
\[\omega=\frac{-b+\sqrt{D}}{a}, \quad \omega'=\frac{-b'+\sqrt{D}}{a'}\]
into the initial triangle. \emph{If the points coincide after the move, the forms are equivalent. At the same time,}
\[\omega'=V'^{-1}V(\omega)\]
\emph{actually gives a substitution that carries one form into the other.}

We are only putting the same result another way when we state it in the usual language of number theory: pass from the given forms \emph{to the reduced forms} equivalent to them. \emph{These must be identical if the given forms are to be equivalent.}

\SecHead{\SecMark{1-2-3-s4}{§ 4. Number of substitutions giving the equivalence of two forms with D<0}}{§ 4.}{Number of substitutions giving the equivalence of two forms with \(D<0\).}
The second of our questions, too, about the number of substitutions that carry a given form into an equivalent one, can be answered at once from \Go{en-1-2-2-s4}{§ 4} of the previous chapter. We call two forms \((a, b, c)\) and \((a', b', c')\) \(m\)-fold equivalent if there are in all \(m\) different substitutions (1) of \Go{en-1-2-3-s2}{§ 2} that carry, say, the first into the second. The two representing points
\[\omega=\frac{-b+\sqrt{D}}{a}, \quad \omega'=\frac{-b'+\sqrt{D}}{a'}\]
are then likewise \(m\)-fold equivalent in the sense of the previous chapter. Hence the result: \emph{If the values \(\omega\), \(\omega'\) are equivalent either to \(i\) or to \(\varrho\), there are two or three different substitutions, respectively, that carry \((a, b, c)\) into \((a', b', c')\); in all other cases there is only one.}

\NFolio{I}{248}Let us look in particular at the reduced forms that belong to the exceptional cases of twofold and threefold equivalence. In the first case, \emph{the representing point must be \(\omega=i\), and hence the form must be}
\[a\omega^2+a=(a, 0, a),\]
so the determinant is the negative of a square. In the other case, \emph{with the representing point \(\varrho\), the form is}
\[2b\omega^2+2b\omega+2b=(2b, b, 2b),\]
so the determinant is the negative of three times a square.

In general, then, the only substitution that transforms a form into itself is the identity \(\omega'=\omega\); in the exceptional cases there are two or three substitutions, forming a cyclic group. Thus, as we can see, \((a, 0, a)\) goes into itself not only under the identity \(\omega'=\omega\) but also under the substitution
\[T(\omega)=-\frac{1}{\omega},\]
and likewise the form \((2b, b, 2b)\) under the two further substitutions
\[U(\omega)=\frac{\omega+1}{-\omega}, \quad U^2(\omega)=\frac{-1}{\omega+1}.\]

\SecHead{\SecMark{1-2-3-s5}{§ 5. How to recognize reduced forms; finiteness of the number of classes}}{§ 5.}{How to recognize reduced forms; finiteness of the number of classes.}
It is easy to tell from the values of the coefficients \(a\), \(b\), \(c\) whether a given form is reduced. Indeed, for
\[ax^2+2bxy+cy^2\]
to be reduced,
\[\omega=\frac{-b+i\sqrt{-D}}{a}\tag{1}\]
must belong to the initial triangle (\Go{en-fig-1-063}{Fig. 63}). So, as we can read off once more from the figure, the real part of this value of \(\omega\) must satisfy the inequality
\[-\frac{1}{2}\leqq-\frac{b}{a}<\frac{1}{2},\]
which, when rearranged, reads
\[-a<2b\leqq a.\]

\Figure{1-063}{Fig.~63.}
On the other hand, the absolute value of (1) must not fall below one, so we have the further inequality \NFolio{I}{249}\[\left(-\frac{b}{a}\right)^2+\left(\frac{\sqrt{-D}}{a}\right)^2\geqq 1.\]
Since our form is \emph{positive}, this reduces at once to
\[c\geqq a.\]

The only case that calls for a further word is \(c=a\), the case of a form
\[ax^2+2bxy+ay^2.\]
The operation \(T\) carries this form into
\[ax^2-2bxy+ay^2,\]
and by our earlier convention about which boundary points belong to the initial triangle, only the one with a nonnegative middle term is reduced. To sum up: \emph{A quadratic form \((a, b, c)\) is called reduced if}
\[-a<2b\leqq a, \quad a\leqq c\]
\emph{holds, with the further condition for \(a=c\) that}
\[b\geqq 0\FnM\]\FnT{We can now also see how one could arrive at the fundamental domain of the modular group from the theory of quadratic forms, as we pointed out when we first used the term fundamental domain and spoke of its history (cf. p. 185). Indeed, we may suppose that the purely number-theoretic conditions we have just found for reduced forms, which have long been used in number theory in this shape, gave Dedekind his immediate starting point. By interpreting them geometrically he arrived at the domain we call the fundamental domain of the modular group. — Here we should also mention the extended modular group. The situation is simple: two forms called \emph{improperly} equivalent in the language of number theory are represented by two points in the upper \(\omega\) half-plane that are homologous in two elementary triangles \emph{of unlike kinds} in the modular tessellation, and so correspond under a modular substitution of the second kind. In particular, if the representing point of a form lies on a circle of the modular tessellation, the form is both properly and improperly equivalent to itself. This includes in particular the so-called ambiguous forms; the representing point of such a form lies on a vertical line of the modular tessellation.}

These inequalities now lead us easily to another important theorem in the theory of quadratic forms. For a reduced form, as we can see,
\[b^2-D=ac\geqq a^2\geqq 4b^2,\]
from which it follows that
\[-\frac{1}{3}D\geqq b^2.\]

\NFolio{I}{250}If equality holds, \(b\) can only be positive. Taking the square root in what follows to mean its positive value, we therefore have
\[-\sqrt{-\frac{1}{3}D}<b\leqq\sqrt{-\frac{1}{3}D}.\]

For a given \(D\), only a \emph{finite} list of values is therefore possible for \(b\). Once \(b\) is chosen, we also have
\[b^2-D=ac,\]
and since the fixed number on the left can be split into two factors \(a\), \(c\) in only a \emph{finite} number of ways, further reduced by the requirement \(0<a\leqq c\), the number of possible reduced forms for a given \(D\) is bounded.

Usually this theorem is put a little differently. We gather all quadratic forms equivalent to one another into a \emph{class of forms.} Each class then contains only one reduced form, and we can state the theorem we have just found as follows: \emph{The number of classes of quadratic forms of a given negative determinant is always \Sp{finite}}\Fn{What we have just done does not apply directly to the papers by Gierster and Hurwitz on relations between the class numbers of quadratic forms of negative determinant, which we shall identify more fully in the last part. In those papers it proved impractical to keep the restriction that the second coefficient of the forms be even; there it may take any integral value, a convention that is also often used elsewhere. In the papers in question Gierster and Hurwitz use the notation \(Px^2+Qxy+Ry^2=(P, Q, R)\), with the determinant of this form written \(D=-\Delta=Q^2-4PR\). Of course everything we have just done in the text carries over without difficulty. The quadratic form \((P, Q, R)\), assumed positive, is represented by \(\omega=\frac{-Q+i\sqrt{\Delta}}{2P}\). The test for a reduced form is \(-P<Q\leqq P\), \(P\leqq R\), with the additional third condition, when \(P=R\), that \(Q\geqq 0\). From this we readily find \(-\sqrt{\frac{\Delta}{3}}<Q\leqq\sqrt{\frac{\Delta}{3}}\) for reduced forms, and prove, much as in the text, that the number of classes for a given negative determinant \(-\Delta\) is finite.}.

\SecHead{\SecMark{1-2-3-s6}{§ 6. Representation of forms of positive determinant4“On modular equations”}}{§ 6.}{Representation of forms of positive determinant\Fn{The modular tessellation was first used for the theory of quadratic forms of positive determinant by Stephen Smith in the paper “\emph{Sur les équations modulaires},”\Qm{4} written in 1874 and first submitted to the Paris Academy, then published in the Atti della Accademia Reale dei Lincei vol. I (1877). The space for the reduced forms is not, to be sure, fixed there as it is in the text; instead it has the shape of the domain we will very soon meet as the fundamental domain of the congruence group of level 2 (cf. Fig. 67, p. 276). This makes a direct connection with Gauss's treatment of forms of positive determinant, though equivalence is then more restricted than in the account in the text. We shall not discuss that restriction in detail until the next chapter. The account in the text is largely the one Klein gave in his lectures in the summer of 1879.}\Qt{4}{“On modular equations”}.}
Developing a corresponding theory for forms of positive nonsquare determinant \NFolio{I}{251}\(D\) is a much harder matter. Let us look from the outset for a suitable way to represent an individual form \((a, b, c)\) of this kind geometrically. The equation
\[a\omega^2+2b\omega+c=0\]
is now satisfied by the two real irrational values
\[\omega_1=\frac{-b+\sqrt{D}}{a}, \quad \omega_2=\frac{-b-\sqrt{D}}{a}.\]
With the convention that \(\sqrt{D}\) is always taken positive, we call \(\omega_1\) the first root and \(\omega_2\) the second. The notation \(\omega_1\), \(\omega_2\) chosen here, which in any case is only temporary, is hardly likely to be confused with the notation for the period of the elliptic integral of the first kind. We now join \(\omega_1\) and \(\omega_2\) by a semicircle in the upper \(\omega\) half-plane, whose equation is therefore
\[a(x^2+y^2)+2bx+c=0, \quad (\omega=x+iy).\]
\emph{Let this circle, together with the numerical value of \(D\), represent the form \((a, b, c)\).} But the representation is still ambiguous, for the same semicircle and the value of \(D\) that goes with it still represent both forms \((a, b, c)\) and \((-a, -b, -c)\) at once. So let us picture the semicircle marked with an arrow \emph{running from the first root to the second.} The first coefficient \(a\) of the form is then negative or positive according as the arrow points to the right or to the left.

Note in passing \emph{that when we pass to an equivalent form, the first root \(\omega_1\) always goes over into the first root \(\omega_1'\) of the equivalent form.} Indeed, if we apply the substitution
\[V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\]
to \((a, b, c)\), the first root \(\omega_1\) of the given form goes over into \NFolio{I}{252}\[\omega_1'=\frac{-b'+\sqrt{D}}{a'},\]
where \(\sqrt{D}\) is still to be taken positive. Thus when we apply the substitution \(V\), not only does the semicircle representing the first form go over into the one belonging to the second, but the direction of the arrow on the first circle, when transformed along with it, gives the right direction for the arrow on the second.

\SecHead{\SecMark{1-2-3-s7}{§ 7. First step toward transforming a form of positive determinant into itself}}{§ 7.}{First step toward transforming a form of positive determinant into itself.}
The first question to lead us into the study of equivalence for forms of positive determinant is this: \emph{Are there modular substitutions that transform the form \((a, b, c)\) into itself?} Such a substitution will certainly leave both points \(\omega_1\), \(\omega_2\) where they are. For the theorem at the end of the last section rules out an interchange of the two, since the first coefficient \(a\) of the form is to be preserved, not to change sign.

If there are substitutions that leave the irrational points \(\omega_1\), \(\omega_2\) fixed, they must be \emph{hyperbolic substitutions, and all of them together will form a cyclic group of hyperbolic substitutions.} Let us take any one of the substitutions in question,
\[V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta},\]
and see whether we can in fact arrive at it from the quadratic form \((a, b, c)\).

We must start from the fact that the equations
\[\begin{gathered} a\omega^2+2b\omega+c=0, \\ \gamma\omega^2+(\delta-\alpha)\omega-\beta=0, \end{gathered}\]
the second of which determines the fixed points of the substitution \(V\) in question, must have the same roots, and hence that their left-hand sides must agree up to a constant factor. If \((a, b, c)\) is a form of divisor \(\sigma\), we must set
\[\begin{aligned} &\sigma\gamma &&=au, \\ &\sigma(\delta-\alpha) &&=2bu, \\ &\sigma\beta &&=-cu, \end{aligned} \tag{1}\]
where \(u\) is a certain integer. Let us also denote the necessarily even integer \(\sigma(\alpha+\delta)\) by \(2t\). For \(\alpha\) and \(\delta\) separately we then find \NFolio{I}{253}\[\sigma\alpha=t-bu, \quad \sigma\delta=t+bu. \tag{2}\]
It follows that
\[\sigma^2(\alpha\delta-\beta\gamma)=\sigma^2=t^2-Du^2,\]
\emph{so \(t\) and \(u\) are two integers satisfying the equation}
\[\frac{t^2-Du^2}{\sigma^2}=1.\tag{3}\]

Conversely, if \(t\) and \(u\) are any two numbers satisfying this equation, then from these \(t\) and \(u\), together with \(a\), \(2b\), \(c\), the formulas above give us four coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of a hyperbolic substitution of the kind we are looking for. Our question of whether \((a, b, c)\) can be transformed into itself thus comes down to the other question, \emph{whether we can solve equation} (3).

\SecHead{\SecMark{1-2-3-s8}{§ 8. Account of Pell's equation}}{§ 8.}{Account of Pell's equation.}
The equation we have just found,
\[\frac{t^2-Du^2}{\sigma^2}=1,\tag{1}\]
is called \emph{Pell's equation} after the English mathematician Pell. For \(t\) and \(u\) it certainly admits the trivial solution \(t=\pm\sigma\), \(u=0\). But one of Lagrange's great achievements in number theory was to show \emph{that, for \(D>0\), Pell's equation can also be satisfied by other pairs of numbers \(t\), \(u\), both different from zero.} We shall put off the proof that such solutions exist (to give it in \Go{en-1-2-3-s13}{§ 13}) and go straight on to apply Lagrange's theorem, first to the rest of the theory of Pell's equation and then to our questions about quadratic forms of positive determinant.

We shall take both \(t\) and \(u\) to be positive, for the four solutions \(\pm t\), \(\pm u\) are hardly different in any essential way. If there are several such positive solutions, let a second be \(t'\), \(u'\), a third \(t''\), \(u''\), and so on. Taking the positive square root \(\sqrt{D}\), we form the following product:
\[\left(\frac{t+u\sqrt{D}}{\sigma}\right)^{\alpha}\cdot\left(\frac{t'+u'\sqrt{D}}{\sigma}\right)^{\alpha'}\cdot\left(\frac{t''+u''\sqrt{D}}{\sigma}\right)^{\alpha''}\cdots. \tag{2}\]
Imagine as many of our solutions as we please in this product, taken with arbitrary multiplicities \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\). An elementary calculation brings the product back to the form \NFolio{I}{254}\[\frac{t^{(\nu)}+u^{(\nu)}\sqrt{D}}{\sigma},\]
and we now claim \emph{that the numbers \(t^{(\nu)}\), \(u^{(\nu)}\), which are positive as well, again give a solution of (1).} Indeed, we have the two equations
\[\left(\frac{t\pm u\sqrt{D}}{\sigma}\right)^{\alpha}\cdot\left(\frac{t'\pm u'\sqrt{D}}{\sigma}\right)^{\alpha'}\cdots=\frac{t^{(\nu)}\pm u^{(\nu)}\sqrt{D}}{\sigma}\]
(taking the upper signs the first time and the lower signs the second). Multiplying the two equations gives directly
\[1=\frac{{t^{(\nu)}}^2-D{u^{(\nu)}}^2}{\sigma^2}.\]

Clearly, the larger \(t\) is, the larger the corresponding \(u\) that solves (1) with \(t\) must also be. We can therefore speak of a \emph{least positive solution of Pell's equation,} which we will denote by \(T\), \(U\). Now let us take this same least solution \(T\), \(U\) for every factor in product (2), and accordingly form the power
\[\left(\frac{T+U\sqrt{D}}{\sigma}\right)^n=\frac{t_n+u_n\sqrt{D}}{\sigma}. \tag{3}\]

In this way \(t_n\), \(u_n\) give us infinitely many positive solutions of Pell's equation, \emph{indeed, all of them,} as we now claim. For the left-hand side of the last equation grows without bound as \(n\) increases. So if there were a further solution \(t\), \(u\), the value of \(\frac{t+u\sqrt{D}}{\sigma}\) would have to lie between two successive powers of \(\frac{T+U\sqrt{D}}{\sigma}\):
\[\frac{t_n+u_n\sqrt{D}}{\sigma}<\frac{t+u\sqrt{D}}{\sigma}<\frac{t_n+u_n\sqrt{D}}{\sigma}\cdot\frac{T+U\sqrt{D}}{\sigma}.\]
If we then wrote
\[\frac{t+u\sqrt{D}}{\sigma}\cdot\frac{t_n-u_n\sqrt{D}}{\sigma}=\frac{T_0+U_0\sqrt{D}}{\sigma},\]
we would have
\[1<\frac{T_0+U_0\sqrt{D}}{\sigma}<\frac{T+U\sqrt{D}}{\sigma},\]
that is, it would be \(T_0\), \(U_0\), not \(T\), \(U\), that gave the least positive solution.

Let \(n\) in equation (3) now run through 0 and the negative integers as well. Clearly, \NFolio{I}{255}\[\begin{aligned} &t_0=\sigma, &&u_0=0 \\ &t_{-n}=t_n, &&u_{-n}=-u_n. \end{aligned}\]

\emph{For \(n=-\infty\cdots+\infty\), the \(t_n\), \(u_n\) defined in this way give us all the solutions of Pell's equation in which \(t_n\) is not negative.}

\SecHead{\SecMark{1-2-3-s9}{§ 9. Construction of all substitutions that transform a form of positive determinant into itself}}{§ 9.}{Construction of all substitutions that transform a form of positive determinant into itself.}
Let us return to the expression for the hyperbolic substitutions that transform the form \((a, b, c)\) of positive determinant into itself in terms of the integral solutions of Pell's equation:
\[\begin{aligned} &\sigma\alpha=t-bu, &&\sigma\beta=-cu, \\ &\sigma\gamma=au, &&\sigma\delta=t+bu. \end{aligned} \tag{1}\]
It is clear first of all that a simultaneous change of sign of \(t\) and \(u\) brings with it the same change for \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), and hence does not lead to an essentially different substitution. We will therefore get \emph{all} the substitutions we are after \emph{if we allow only the solutions noted at the end of the last section.}

Besides the first solution \(t\), \(u\) of Pell's equation used in (1), let a second solution \(t'\), \(u'\) be given, and let \(\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\) be the corresponding substitution. As before, we derive a third from the two solutions in question:
\[\frac{t+u\sqrt{D}}{\sigma}\cdot\frac{t'+u'\sqrt{D}}{\sigma}=\frac{t''+u''\sqrt{D}}{\sigma},\]
where, explicitly,
\[t''=\frac{tt'+Duu'}{\sigma}, \quad u''=\frac{tu'+t'u}{\sigma}.\]
If the hyperbolic substitution \(\begin{pmatrix} \alpha'', & \beta'' \\ \gamma'', & \delta'' \end{pmatrix}\) corresponds to this third solution, a simple calculation shows \emph{that this third substitution is just the composition of the first two:}
\[\begin{pmatrix} \alpha'', & \beta'' \\ \gamma'', & \delta'' \end{pmatrix}=\begin{pmatrix} \alpha\alpha'+\beta\gamma', & \alpha\beta'+\beta\delta' \\ \gamma\alpha'+\delta\gamma', & \gamma\beta'+\delta\delta' \end{pmatrix}.\]
Now let us in particular assign to the least positive solution \(T\), \(U\) the substitution
\[V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}.\]
Our main result is then this: \emph{The solution \(t_n\), \(u_n\) corresponds to the substitution we get by repeating \(\omega'=V(\omega)\) \(n\) times, namely \(\omega'=V^n(\omega)\).} Here \(n\) runs through all \NFolio{I}{256}integral values (positive as well as negative), and in particular \(V^0=1\) is the identity.

This gives us the fundamental theorem for the study of hyperbolic substitutions: \emph{If the irrational points \(\omega_1\), \(\omega_2\) are the roots of an integral quadratic equation, there is always a cyclic group of hyperbolic substitutions having these points as fixed points.} This also settles our question about the equivalence of a form of positive determinant to itself: \emph{A form \((a, b, c)\) with \(D>0\) is always transformed into itself by infinitely many hyperbolic substitutions, namely by all those that have \(\omega_1\), \(\omega_2\) as fixed points. The cyclic group of these substitutions also exhausts the set of substitutions that carry \((a, b, c)\) into itself.}

\SecHead{\SecMark{1-2-3-s10}{§ 10. Position in the ω half-plane of the semicircle representing a form of positive determinant}}{§ 10.}{Position in the \(\omega\) half-plane of the semicircle representing a form of positive determinant.}
The semicircle by which we represented a given form \((a, b, c)\) of positive determinant in \Go{en-1-2-3-s6}{§ 6} is a path curve of the cyclic group of hyperbolic substitutions that we have just assigned to this form. Recall the shape of the fundamental domain we fixed for this cyclic group in the first chapter, and picture in particular the \(\omega\) plane divided, in accordance with the individual substitutions of the cyclic group, into infinitely many annular regions equivalent with respect to our group, shrinking more and more as they approach the fixed points \(\omega_1\), \(\omega_2\). These regions divide not only the \(\omega\) plane but also the semicircle representing \((a, b, c)\) into infinitely many circular arcs that crowd toward \(\omega_1\) and \(\omega_2\) and are equivalent with respect to the cyclic group in question \emph{and hence also with respect to the modular group}\Fn{Cf. the figure given for hyperbolic substitutions in the first chapter (\Go{en-f-I-187}{p. 187}).}.

Let us now picture the whole modular tessellation drawn in the \(\omega\) half-plane and pick one of the arcs into which we have just seen the representing semicircle divided. We can arrange for this arc to begin right on the boundary of a double triangle; \emph{it will then pass through a definite finite number of double triangles, say \(\mu\).} For the arc lies wholly inside the half-plane, and its endpoint is equivalent to its starting point.

\NFolio{I}{257}Altogether, the double triangles of the modular tessellation cut the semicircle into infinitely many circular arcs that crowd toward \(\omega_1\) and \(\omega_2\). But in the sequence of these arcs, as we saw, the \(n\)th is always equivalent to the \((n+\mu)\)th. So if we move all these infinitely many arcs, each belonging to its own double triangle, into the initial triangle by the appropriate modular substitutions, \emph{the initial triangle will still show only \(\mu\) arcs crossing it,} though each of them must then be pictured as covered infinitely many times.

To make this clearer, let us go back to the picture in \Go{en-1-2-2-s11}{§ 11} of the previous chapter. There we used \(B\left(\frac{\alpha}{\gamma}\right)\) to denote the collection of double triangles that fan out from the rational point \(\frac{\alpha}{\gamma}\) on the real axis. Now the semicircle representing \((a, b, c)\) will certainly pass through infinitely many such regions \(B\left(\frac{\alpha}{\gamma}\right)\). As we approach \(\omega_1\), for example, the corresponding points \(\frac{\alpha}{\gamma}\) are now greater and now less than \(\omega_1\), enclosing that point within narrower and narrower bounds\Fn{Cf. in particular the closing discussion in \Go{en-1-2-2-s11}{§ 11} of the previous chapter.}. But the piece of the semicircle we singled out above, crossing \(\mu\) consecutive double triangles, passes through only a limited series of regions, fewer, in fact, than \(\mu\). \Go{en-fig-1-064}{Fig. 64} shows schematically the case in which our semicircle passes through the particular region \(B(i\infty)\). We see at once by counting that five of the \(\mu\) consecutive double triangles belong to the region \(B(i\infty)\), and it is easy to move into the initial triangle the five arcs that these double triangles cut out of our semicircle. As we do this in \Go{en-fig-1-064}{Fig. 64}, we can also see easily \NFolio{I}{258}how in general the \(\mu\) arcs crossing the initial triangle correspond to one another. Imagine running through them in the order in which they came on the semicircle. The endpoint of each arc goes over into the starting point of the next either by the substitution \(S\) or \(S^{-1}\) (the only substitution used in the case of \Go{en-fig-1-064}{Fig. 64}), or by \(T\). Between any two successive uses of \(T\), \(S\) is always used once or more. Each use of \(T\) means that the semicircle representing \((a, b, c)\) enters a new region \(B\left(\frac{\alpha}{\gamma}\right)\) at the point we have just reached. After we have thus applied \(S\) or \(T\) \((\mu-1)\) times in succession, the \(\mu\)th application takes us right back to the arc we started from. In this sense our \(\mu\) arcs crossing the initial triangle form a closed chain.

\Figure{1-064}{Fig.~64.}
This picture of what happens will now prove quite sufficient to settle the equivalence problem for forms of positive determinant as well.

\SecHead{\SecMark{1-2-3-s11}{§ 11. On reduced forms and their periods; solution of the equivalence problem}}{§ 11.}{On reduced forms and their periods; solution of the equivalence problem.}
After these preparations we turn to the equivalence of forms of positive determinant. Here too we begin by defining a reduced form: \emph{We call the form \((a, b, c)\) of positive determinant reduced if its representing semicircle crosses the initial triangle.} We call it a \emph{principal reduced form} if the representing semicircle crosses the lower circular boundary of the initial triangle, and a \emph{secondary reduced form} otherwise. (Cf. \Go{en-fig-1-065}{Fig. 65}.)

\Figure{1-065}{Fig.~65.}
It follows at once from what we have just done: \emph{A form \((a, b, c)\) of positive determinant is equivalent to exactly \(\mu\) distinct reduced forms,} where \(\mu\) is the finite, nonzero positive integer we have mentioned several times, the number of arcs crossing the initial triangle into which the semicircle representing \((a, b, c)\) is transformed in the way described above. Indeed, pick any one of the triangles that are cut by the representing \NFolio{I}{259}semicircle, with \(V\) the substitution belonging to it, and then transform the form \((a, b, c)\), or its semicircle, by the substitution \(V^{-1}\) inverse to \(V\). Each time this gives a reduced form equivalent to \((a, b, c)\).

Like the \(\mu\) circular arcs in the initial triangle, the \(\mu\) reduced forms equivalent to \((a, b, c)\) can now be arranged in a closed chain of \(\mu\) links, with each successive form coming from the preceding one by applying \(S\) or \(T\). Between two applications of \(T\), the substitution \(S\) is always applied once or more. We call this sequence of \(\mu\) forms \emph{a period of reduced forms. We can then also represent the whole class of forms equivalent to \((a, b, c)\) by the period of forms we have just found.}

We can now answer the first problem in the theory of equivalence for forms of positive determinant as follows: \emph{If two forms \((a, b, c)\) and \((a', b', c')\) are equivalent, they must have the same period of reduced forms.} At the same time, reducing \((a, b, c)\) and \((a', b', c')\) gives, if they are indeed equivalent, a substitution \(\omega'=V(\omega)\) that carries \((a, b, c)\) into \((a', b', c')\). Composing \(V\) with the hyperbolic substitutions that transform \((a, b, c)\) into itself gives all the other substitutions that likewise transform \((a, b, c)\) into its equivalent form \((a', b', c')\). \emph{And with that the second equivalence problem settles itself.}

\SecHead{\SecMark{1-2-3-s12}{§ 12. How to recognize reduced forms; finiteness of the number of classes}}{§ 12.}{How to recognize reduced forms; finiteness of the number of classes.}
If the semicircle given by the equation
\[a^2(x^2+y^2)+2abx+ac=0\tag{1}\]
and representing a given form \((a, b, c)\) is to cross the initial triangle, at least one of the two points \(\omega=\varrho\), \(-\varrho^2\) must lie inside it. If both lie inside, the form \((a, b, c)\) is a secondary reduced form; if only one of them lies inside the circle, \((a, b, c)\) is a principal reduced form. Now the two points \(\varrho\), \(-\varrho^2\) have coordinates
\[x=\mp\frac{1}{2}, \quad y=\frac{\sqrt{3}}{2}.\]
Substituting these values in the equation (1) of the circle, we find \emph{that the inequality}
\[a(a\pm b+c)<0\]
\NFolio{I}{260}\emph{must hold for one of the two signs in question or for both, according as \((a, b, c)\) is a principal or a secondary reduced form.}

Combining the inequality we have found with
\[D=b^2-ac,\]
we get the new inequality
\[a^2\pm ab+b^2<D.\]
For a given \(D\), only finitely many combinations of values of \(a\), \(b\) are possible for reduced forms. Since \(c\) is given as soon as \(a\), \(b\), and \(D\) are given, there are only finitely many reduced forms for a given determinant. All the more, \emph{the number of classes of equivalent forms of positive determinant \(D\) is finite.}

\SecHead{\SecMark{1-2-3-s13}{§ 13. Existence proof for the least positive solution T, U of Pell's equation}}{§ 13.}{Existence proof for the least positive solution \(T\), \(U\) of Pell's equation.}
Earlier (\Go{en-f-I-253}{p. 253}) we did no more than mention, by way of history, that Lagrange had proved Pell's equation solvable in general. But we can now go back and use what we have just done to show, in a way we can picture, that Pell's equation has solutions with nonvanishing \(t\), \(u\). Let us sketch the line of thought to follow.

For a given determinant \(D\), take the simplest form
\[(1, 0, -D),\]
show how to interpret it by a circle, and then define what it means for a form to be reduced and give the test for it. The test shows in particular that there are only finitely many reduced forms.

Next start from the form \((1, 0, -D)\) and pass to equivalent reduced forms by repeatedly applying \(S\) or \(T\). In this way begin to form the period of forms, keeping the figure in view all the while. It can contain only finitely many forms, for all its forms have the same determinant \(D\) and are reduced. Thus, in the way we have described, after, say, \(\mu\) forms have been computed, we are led back to the first, \((1, 0, -D)\). If we now put together the \(S\), \(T\) used up to that point as
\[S^aTS^bT\cdots(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta},\tag{1}\]
we have a substitution, clearly different from the identity, that transforms \((1, 0, -D)\) into itself.

Now, as in \Go{en-1-2-3-s7}{§ 7}, write down the general form of the substitutions that transform our form into itself. The \NFolio{I}{261}substitution (1) that we have found must be one of them, so it can be written
\[\alpha=T, \quad \beta=DU, \quad \gamma=U, \quad \delta=T.\]
Because \(\alpha\delta-\beta\gamma=1\), the nonzero integers \(T\), \(U\) defined in this way satisfy the condition
\[T^2-DU^2=1.\]
\emph{So \(T\), \(U\) give a solution of Pell's equation \(t^2-Du^2=1\),} and indeed, as we know, just the least solution, from which all the rest are formed in the way described above.

For the more general equation
\[t^2-Du^2=\sigma^2,\]
start with the simplest form for this case, \(\left(\sigma, 0, -\frac{D}{\sigma}\right)\), and follow the same line of thought step by step.

This brings our discussion of the theory of quadratic forms to a close, so far as we wished to pursue it here.

\SecHead{\SecMark{1-2-3-s14}{§ 14. Transformation of modular substitutions}}{§ 14.}{Transformation of modular substitutions.}
Now that we have seen how beautifully the modular tessellation of the \(\omega\) half-plane bears on number theory, we can turn the relation around and use number theory to establish a series of further theorems about modular substitutions. We denote by
\[W(\omega)=\frac{a\omega+b}{c\omega+d}\]
an arbitrary linear substitution of \(\omega\), whose coefficients can therefore be anything subject to the one condition \(ad-bc\gtrless 0\), while we still reserve the notation
\[V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\]
for modular substitutions. We write the substitution inverse to \(W\) as
\[W^{-1}(\omega)=\frac{+d\omega-b}{-c\omega+a}\]
and define a new substitution \(V'\) by forming the following composition of the operations just named:
\[V'(\omega)=W^{-1}VW(\omega). \tag{1}\]

We then say \emph{that \(V'\) is the result of transforming \(V\) by the operation \(W\)}\Fn{Cf. “Ikos.” p. 6, 7, and \Go{en-f-I-232}{p. 232}--234.}. The remarkable thing about this \NFolio{I}{262}procedure, which will be so important later, is that all the substitutions \(V'\) formed by transforming the whole set of modular substitutions \(V\) by \emph{one and the same} operation \(W\) \emph{in turn form a group, just as the \(V\) do;} for we have
\[W^{-1}V_1W\cdot W^{-1}V_2W=W^{-1}V_1V_2W.\]
If we match the substitution \(V_i\) of the original group with the substitution \(V_i'\) that comes from it in the “transformed group,” the last equation further shows \emph{that there is a holohedral isomorphism between the two groups.}

Taking the next step toward the particular case, we now choose \(W(\omega)\) itself to be a modular substitution. Then by (1) the transformed substitution \(V'\) is also a modular substitution. And the simplest examples show \emph{that \(V'\) in general differs from \(V\).} Still, when \(W\) is a modular substitution, the group of transformed substitutions we have just described is none other than the modular group itself, \emph{so we have a holohedral isomorphism of our modular group onto itself.}

All these notions will take on special importance in the following chapters. For now we pursue them in only one direction. \emph{When the transforming substitution \(W\) is itself a modular substitution of the first kind, we call the original and the transformed modular substitutions}
\[V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad V'=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\]
\emph{conjugate to each other.} It is easy to find the explicit formulas
\[\begin{aligned} &\alpha'=ad\alpha-ab\gamma+cd\beta-bc\delta, &&\beta'=bd\alpha+d^2\beta-b^2\gamma-bd\delta, \\ &\gamma'=-ac\alpha-c^2\beta+a^2\gamma+ac\delta, &&\delta'=-bc\alpha-cd\beta+ab\gamma+ad\delta. \end{aligned} \tag{2}\]

Let us also form the sum of the first and fourth coefficients \(\alpha'\), \(\delta'\):
\[\alpha'+\delta'=(ad-bc)(\alpha+\delta)=\alpha+\delta.\]
\emph{Conjugate substitutions thus have the same sum of their first and fourth coefficients.} An elliptic substitution can therefore be conjugate only to another elliptic substitution of the same period; likewise, a parabolic substitution can be conjugate only to a parabolic one, and a hyperbolic substitution only to a hyperbolic one. We shall now close this chapter by asking how far these statements can be reversed.

\NFolio{I}{263}\SecHead{\SecMark{1-2-3-s15}{§ 15. Conjugacy for elliptic and parabolic substitutions}}{§ 15.}{Conjugacy for elliptic and parabolic substitutions.}
To begin with elliptic modular substitutions of period two, let \(T'\) be any such substitution. Its fixed point is the point \(V(i)\) equivalent to \(i\). By what we found earlier, the two double triangles of the modular tessellation that meet at this point bear the names \(V\) and \(VT\), so that
\[\omega=V(\omega''), \quad \omega'=VT(\omega'')\tag{1}\]
are equivalent points in these two double triangles if \(\omega''\) is any point in the initial triangle. From (1) we get
\[\omega'=VTV^{-1}(\omega)\]
as the equation relating \(\omega'\) and \(\omega\). But by hypothesis \(T'\) was the substitution that carries the two triangles in question into one another. Since we can very easily choose \(\omega\) so that it is only singly equivalent to \(\omega'\), we get for \(T'\) the expression
\[T'=VTV^{-1}, \tag{2}\]
so that \(T'\) comes from \(T\) by transformation with the substitution \(V^{-1}\). \emph{Thus all elliptic substitutions of period two are conjugate to \(T\), and hence all are conjugate to one another.}

The elliptic substitutions of period three fall into two types, according as the angle \(\vartheta\) associated with a given substitution in the sense of \Go{en-f-I-165}{p. 165} is \(\frac{2\pi}{3}\) or \(\frac{4\pi}{3}\). (We take the point denoted there by \(z_1\) to be the fixed point of our substitution in the upper half-plane.) The substitution \(U\) in particular belongs to the first type, and we can now easily show \emph{that all the other substitutions of this type are conjugate to \(U\), and hence to one another.} Indeed, let \(U'\) be a substitution of this type whose fixed point is \(V(\varrho)\). As we saw, the substitution \(U'\) then transforms the triangle \(V\) into the triangle \(VU\). So if \(\omega'\) and \(\omega\) are two singly equivalent points of these two triangles, we have the two equations side by side:
\[\omega'=U'(\omega), \quad \omega'=VUV^{-1}(\omega),\]
from which we get \(U'=VUV^{-1}\), that is, the conjugacy of \(U\) and \(U'\).

We show in the same way that the elliptic substitutions of period three that make up the second type are conjugate to \(U^{-1}=U^2\), and hence are all conjugate to one another. \emph{But a substitution of the first of these two types is never conjugate to one} \NFolio{I}{264}\emph{of the second type.} We prove this here by giving a convenient arithmetic way to tell the two types apart. Choose the coefficients of a substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) of either type so that \(\alpha+\delta=+1\). Then \emph{the substitutions of the first type have positive \(\beta\) and negative \(\gamma\), while those of the second type have negative \(\beta\) and positive \(\gamma\).} In fact, by (2) of \Go{en-1-2-3-s14}{§ 14}, the most general form of a substitution conjugate to \(U=\begin{pmatrix} 1, & 1 \\ -1, & 0 \end{pmatrix}\) is
\[\begin{pmatrix} ad+ab+cd, & b^2+bd+d^2 \\ -a^2-ac-c^2, & -ab-bc-cd \end{pmatrix},\]
which really does have \(+1\) for the sum of its first and fourth coefficients, a positive number for its second coefficient, and a negative one for its third. By then writing down the most general form of the substitutions conjugate to \(U^2=\begin{pmatrix} 0, & -1 \\ 1, & 1 \end{pmatrix}\) as well, we can easily verify our claims in full.

By the way, instead of drawing here on the earlier theorems about naming neighboring double triangles of the modular tessellation, we could have proceeded by arithmetic alone, working directly with the special form of the elliptic substitutions. We now use an argument of this kind for the parabolic substitutions\Fn{Conversely, we could replace this last argument by one cast in more geometric terms.}.

Let \(S'\) be any particular parabolic substitution. We can write it at once in the form
\[S'=\begin{pmatrix} \alpha, & \beta \\ \gamma, & 2-\alpha \end{pmatrix}.\]
Its fixed point is at \(\omega=\frac{\alpha-1}{\gamma}\). Suppose the fraction \(\frac{\alpha-1}{\gamma}\) reads, when reduced to lowest terms,
\[\frac{\alpha-1}{\gamma}=\frac{d}{-c}.\]
Then, with \(\lambda\) a certain integer, we have to write
\[\alpha-1=\lambda d, \quad \gamma=-\lambda c.\]
A short calculation now puts \(S'\) in the form \NFolio{I}{265}\[S'=\begin{pmatrix} 1+\lambda d, & \frac{\lambda d^2}{c} \\ -\lambda c, & 1-\lambda d \end{pmatrix}.\]
Since \(\beta\) is an integer, \(\lambda\) must be divisible by \(c\). Writing \(\lambda=c\varkappa\) accordingly, we have
\[S'=\begin{pmatrix} 1+\varkappa cd, & \varkappa d^2 \\ -\varkappa c^2, & 1-\varkappa cd \end{pmatrix}.\]
We call the integer \(\varkappa\) that appears here the \emph{amplitude of the parabolic substitution \(S'\)} and denote the substitution more precisely by \(S_\varkappa'\). If we then write \(S_1'=S'\) for short, a simple calculation shows that
\[S_\varkappa'=S'^\varkappa, \quad (\varkappa=-\infty\cdots+\infty).\]
\emph{Thus the \(S_\varkappa'\) give us the substitutions of the cyclic group whose generator is the substitution \(S'\) of amplitude \(1\).}

Since \(c\) and \(d\) are relatively prime, we can now find two more integers \(a\), \(b\) to go with them so that
\[ad-bc=1.\]
We then use the substitution \(W\) given by
\[W=\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\]
to transform \(S'^\varkappa\), and a short calculation gives
\[WS'^\varkappa W^{-1}=\begin{pmatrix} 1, & \varkappa \\ 0, & 1 \end{pmatrix}=S^\varkappa.\]
It is easy to complete this result to give the following theorem: \emph{Two parabolic substitutions are conjugate if and only if they have the same amplitude.}

\SecHead{\SecMark{1-2-3-s16}{§ 16. Conjugacy of hyperbolic substitutions}}{§ 16.}{Conjugacy of hyperbolic substitutions.}
The elliptic substitutions were very closely connected with the quadratic forms whose determinant is the negative of a square or of three times a square, and we could just as well have brought in quadratic forms of vanishing determinant for the parabolic substitutions. In any case, we shall now settle the outstanding questions about hyperbolic substitutions by putting to use what we found earlier for quadratic forms of positive determinant.

Let a cyclic group of hyperbolic substitutions be given, with generator \NFolio{I}{266}\[V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}.\]
We find its fixed points by setting the quadratic form
\[2\gamma\omega^2+2(\delta-\alpha)\omega-2\beta \tag{1}\]
equal to zero. Let the representing semicircle of this form serve also as the representative of the substitution \(V\). Let us note as well the determinant of form (1),
\[D=(\alpha+\delta)^2-4, \tag{2}\]
and its divisor \(\sigma\).

We have now seen how to construct the substitutions \(V^n\) of the cyclic group from the infinitely many solutions of Pell's equation
\[t^2-Du^2=\sigma^2.\]
In particular, the least positive solution \(T\), \(U\) gave the substitution \(V\) itself, while \(t_n\) and \(u_n\) gave \(V^n\). We had
\[\frac{t_n+u_n\sqrt{D}}{\sigma}=\left(\frac{T+U\sqrt{D}}{\sigma}\right)^n,\]
and if we again call the exponent \(n\) here the \emph{amplitude} of the substitution \(V^n\), we get the following expression for it\Fn{This expression is closely related to the earlier way of writing the substitutions on \Go{en-f-I-164}{p. 164}: for the substitution \(V^n\), the number denoted there by \(k\) takes precisely the form \(k=\left(\frac{t_n+u_n\sqrt{D}}{\sigma}\right)^2\).}:
\[n=\frac{\log\left(\frac{t_n+u_n\sqrt{D}}{\sigma}\right)}{\log\left(\frac{T+U\sqrt{D}}{\sigma}\right)}. \tag{3}\]

Now choose an arbitrary modular substitution \(W\) and use it to transform our cyclic group of hyperbolic substitutions \(V^n\). This gives a holohedrically isomorphic cyclic group of hyperbolic substitutions with generator
\[V'(\omega)=W^{-1}VW(\omega).\tag{4}\]
The particular substitution \(V^n\) of amplitude \(n\) is matched with \(V'^n\) of the same amplitude \(n\), so we will in any event require the following: \emph{If two hyperbolic substitutions \NFolio{I}{267}are to be conjugate, they must have the same amplitude in their respective cyclic subgroups}\Fn{We note in passing, however, that there are particular hyperbolic substitutions that are conjugate to their inverses. In that case the theorem stated in the text would have to be supplemented in a way that is immediately clear. In each such case the representing semicircle passes through infinitely many points equivalent to \(\omega=i\). The quadratic forms in question are those equivalent to principal reduced forms of the shape \((a, b, -a)\). Clearly, then, every way of writing a given value of \(D\) as the sum of two squares \(D=b^2+a^2\) will lead to substitutions of this special kind.}.

The condition we have just found for the conjugacy of two substitutions \(V\), \(V'\) is not sufficient, however. We must also take into account that the representing semicircles of the two substitutions
\[V(\omega)\text{ and }V'(\omega)=W^{-1}VW(\omega)\]
are equivalent, since applying \(W^{-1}\) carries one into the other. To prove this, it is enough to show that applying \(W^{-1}\) to the fixed points \(\omega_1\), \(\omega_2\) of \(V\) carries them to the fixed points of the other substitution \(V'\). But substituting the value \(\omega_i'=W^{-1}(\omega_i)\), \((i=1, 2)\), for \(\omega\) gives
\[V'(\omega_i')=W^{-1}VWW^{-1}(\omega_i)=W^{-1}(\omega_i)=\omega_i',\]
so \(\omega_i'\) really is a fixed point of \(V'\). \emph{Thus conjugate hyperbolic substitutions \(V\), \(V'\) have equivalent representing circles}\Fn{Similarly, what we did above gives the theorem that conjugate elliptic or parabolic substitutions have equivalent fixed points.}.

We can now easily see in this the further condition that makes the first one sufficient. Using the main theorem we found earlier for equivalence of forms of positive determinant, we can therefore answer the question of the conjugacy of two hyperbolic substitutions as follows: First see whether the two substitutions have the same amplitude. If they do, transform the semicircle representing one of the substitutions, in the way discussed in detail above, into the \(\mu\) arcs that cross the initial triangle, and do the same with the semicircle of the other substitution. \emph{The two substitutions of the same amplitude are conjugate if and only if we arrive at the same system of arcs both times.}

\NFolio{I}{268}\SecHead{\SecMark{1-2-3-s17}{§ 17. Conjugacy of the cyclic subgroups of the modular group}}{§ 17.}{Conjugacy of the cyclic subgroups of the modular group.}
Finally, let us extend the notion of conjugacy from individual substitutions to the cyclic groups contained in the modular group. It is quite natural to call two cyclic subgroups of the modular group conjugate if they can be generated by two conjugate modular substitutions. If we apply this convention first to \emph{elliptic} modular substitutions, we get the theorem: \emph{All cyclic subgroups of order two are conjugate, and likewise all cyclic subgroups of order three are conjugate.} The former are generated by the elliptic modular substitutions of period two, and the latter by those of period three.

Let us further call a cyclic subgroup of the modular group a “largest” one if it is not contained as a subgroup in a larger cyclic group that also belongs to the modular group. Then \emph{all largest cyclic subgroups formed from parabolic modular substitutions are conjugate to one another}; for their generators are the parabolic modular substitutions of amplitude 1. In each such largest cyclic group, those substitutions whose amplitude is divisible by an arbitrarily chosen integer in turn form a subgroup of their own, and that integer is then the least amplitude that occurs among the substitutions of this subgroup. The general theorem, then, is \emph{that any two cyclic subgroups of parabolic modular substitutions are conjugate if the least amplitudes for the two groups, in this sense, are equal.}

Things are different, of course, for the cyclic subgroups consisting of \emph{hyperbolic} modular substitutions. If we put the conjugate subgroups of this kind together into classes, \emph{we can readily see that we still have an unlimited variety of such classes,} even if for the moment we consider only the largest cyclic subgroups in question. If, for example, we admit only primitive quadratic forms, that is, forms in which the numbers \(a\), \(b\), \(c\) have no common divisor, then we clearly have the theorem that the classes of conjugate cyclic subgroups just mentioned are in one-to-one correspondence with the classes of primitive quadratic forms of positive determinant. The number of the latter classes is \NFolio{I}{269}infinite, if only because there are infinitely many positive integers \(D\). That two conjugate largest cyclic groups of hyperbolic modular substitutions also contain conjugate subgroups follows easily, just as it did for parabolic modular substitutions\Fn{A special place again belongs to the classes of cyclic subgroups that certain modular substitutions of period two transform into themselves. These are the classes that contain operations of the form \(\begin{pmatrix} \alpha, & \beta \\ \beta, & \delta \end{pmatrix}\), or whose corresponding classes of forms contain reduced forms of the shape \((a, b, -a)\).}.

\ShortRule
The discussions of the last few sections have taken the study of the cyclic subgroups of the modular group as far as we meant to take it here. Now that we have thus settled part of our group-theoretic problem, it is time for us to go on to consider the noncyclic subgroups of the modular group.

\clearpage
\UnitStart{1-2-4}{3}{II, 4. A discussion of a particular subgroup of the modular group}{4}
\NFolio{I}{270}\ChapNo{Chapter 4.}\ChapTitle{A discussion of a particular subgroup of the modular group.}
In the three preceding chapters, along with a number of basic discussions, we took our fundamental problem in group theory as far as a study of the cyclic subgroups of the modular group. But the cyclic subgroups make up only a vanishingly small fraction of all the subgroups of the modular group. Let us now try to get our bearings among the noncyclic subgroups as well. Here fundamental domains, which were already an important aid above, will be of the greatest use to us. Our plan is to start with a particular subgroup that has long been known and use it to explain all the concepts that will matter later when we study subgroups in general. The present chapter is devoted to this particular subgroup.

\SecHead{\SecMark{1-2-4-s1}{§ 1. Definition of the subgroups Γ' and Γ'}}{§ 1.}{Definition of the subgroups \(\Gamma'\) and \(\overline{\Gamma}'\).}
Let us take two particular modular substitutions of the first kind and specify them, as we have often done before, simply by giving their coefficients:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad \begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}.\]
Composing them gives a third:
\[\begin{pmatrix} \alpha'', & \beta'' \\ \gamma'', & \delta'' \end{pmatrix}=\begin{pmatrix} \alpha\alpha'+\beta\gamma', & \alpha\beta'+\beta\delta' \\ \gamma\alpha'+\delta\gamma', & \gamma\beta'+\delta\delta' \end{pmatrix}.\]
If both \(\beta\) and \(\beta'\) happen to be even, we see that \(\beta''\) will also be even. Composing substitutions with even \(\beta\) thus always gives another such substitution, so they form a subgroup of the modular group. Even \(\gamma\), \(\gamma'\) likewise give an even \(\gamma''\), and in particular we can put the two observations together in the following \NFolio{I}{271}theorem: \emph{All modular substitutions of the first kind with even second and third coefficients \(\beta\), \(\gamma\) form a group of their own and thus constitute a subgroup of the modular group.} The coefficients \(\alpha\), \(\delta\) of these substitutions are, of course, odd.

It is the subgroup just defined that we will study in this chapter. For brevity we denote the whole group of modular substitutions of the first kind, that is, the original modular group, by \(\Gamma\). The subgroup we have just defined will be denoted by \(\Gamma'\) until we find a more fitting name for it (cf. the end of \Go{en-1-2-4-s6}{§ 6}, \Go{en-f-I-283}{p. 283}).

Our first task is to develop a theory for the group \(\Gamma'\) modeled on our treatment of the group \(\Gamma\) in the second chapter of this part. One essentially new element will, to be sure, enter as the discussion goes on, and that is naturally \emph{relating the group \(\Gamma'\) back to the group \(\Gamma\),} of which it is, after all, a subgroup. It is precisely this way of looking back to \(\Gamma\) that will make it possible later to generalize the study of the group \(\Gamma'\) we have in view.

It matters to us from the start that the group \(\Gamma'\), just like the whole group \(\Gamma\), can be extended by a reflection. Here, however, we have no intention of going into a general investigation of when such an extension is possible. Instead, we go straight to the particular extension that will serve us best in what follows. For the purposes of this argument and those to come, let the modular substitutions with even \(\beta\), \(\gamma\), which thus form our subgroup \(\Gamma'\), be put in some order and denoted by \(v_0=1\), \(v_1\), \(v_2\), \(\cdots\), the first, \(v_0\), being the identity. For the extension we will then use \(A(\omega)=-\overline{\omega}\), so that alongside each substitution of the first kind \(v_i\) in our subgroup we have \(v_iA\) as an operation of the second kind. The simplest calculation proves that the substitution \(A\) is permutable with the group \(\Gamma'\), \emph{so that the operations \(v_i\), \(v_iA\) do indeed form a group again. We call it the extended group \(\Gamma'\)} and denote it briefly by \(\overline{\Gamma}'\), while the operations of the second kind \(v_iA\) in the group just formed are also sometimes written \(\overline{v}_i\). In exactly the same way, from now on we denote the extended modular group found in the second chapter by \(\overline{\Gamma}\); \emph{the group \(\overline{\Gamma}'\) is then contained in this \(\overline{\Gamma}\) as a subgroup.}

\NFolio{I}{272}Our first task now is to construct fundamental domains for the groups \(\Gamma'\) and \(\overline{\Gamma}'\). From our experience in the second chapter, it will be helpful to start with the extended group \(\overline{\Gamma}'\). We can then indeed expect fundamental domains of a fixed shape for our groups, provided things turn out much as they did in the second chapter when we studied the groups \(\Gamma\), \(\overline{\Gamma}\).

\SecHead{\SecMark{1-2-4-s2}{§ 2. The fundamental domain for Γ'}}{§ 2.}{The fundamental domain for \(\overline{\Gamma}'\).}
Among the substitutions of the second kind in our extended subgroup \(\overline{\Gamma}'\),
\[\overline{v}(\omega)=\frac{\alpha\overline{\omega}-\beta}{\gamma\overline{\omega}-\delta},\]
those with \(\alpha=\delta\) are reflections, as follows from our earlier discussion. By formula (5) \Go{en-f-I-198}{p. 198} the symmetry circle for each such reflection is given by
\[\gamma(x^2+y^2)-2\alpha x+\beta=0,\tag{1}\]
where \(\beta\) and \(\gamma\) are subject to no restriction except that they must be chosen even, while we have
\[\alpha^2-\beta\gamma=1.\tag{2}\]

\emph{The semicircles \((1)\) in the upper half-plane are precisely the semicircles of the modular tessellation (\Go{en-fig-1-036}{Fig. 36}, \Go{en-f-I-113}{p. 113}) that are each made up of \Sp{two} sides of elementary triangles.} To find the general equation of a circle of this kind, recall that they were all equivalent with respect to \(\Gamma\) to any one of them, say the one represented by \(x=0\). Now take an arbitrary modular substitution of the first kind
\[\omega'=\frac{\alpha'\omega+\beta'}{\gamma'\omega+\delta'},\]
and let \(\omega'\) trace the imaginary axis of the \(\omega\)-plane. By an elementary calculation, \(\omega\) then traces the circle
\[2\alpha'\gamma'(x^2+y^2)+2(\alpha'\delta'+\beta'\gamma')x+2\beta'\delta'=0. \tag{3}\]
This equation is of the form (1), for its coefficients are even integers and in addition satisfy the condition
\[(\alpha'\delta'+\beta'\gamma')^2-2\alpha'\gamma'\cdot 2\beta'\delta'=1.\]
Conversely, (1) can always be put in the form (3). Let us denote the greatest common divisor of \((\alpha+1)\) and \(\gamma\), \NFolio{I}{273}which of course is even, by \(2\tau\). We then define the four numbers \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) from the coefficients of equation (1) as follows:
\[\alpha'=-\frac{\gamma}{2\tau}, \quad \beta'=\frac{\alpha+1}{2\tau}, \quad \gamma'=-\tau, \quad \delta'=\frac{\beta\tau}{\alpha+1}=\frac{\tau(\alpha-1)}{\gamma}.\]
The first three are immediately seen to be \emph{integers}, while (2) makes it very easy to see that the fourth is an integer too. Finally, we can verify at once that \(\alpha'\delta'-\beta'\gamma'=1\), so we can take our four numbers as the coefficients of a certain modular substitution of the first kind. If we then express the coefficients of (1) in terms of \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\), we do indeed get an equation of the form (3).

If, on the strength of this result, we take out of the familiar modular tessellation all the semicircles made up of four triangle sides each, what remains is the tessellation of the \(\omega\) half-plane produced by the symmetry circles of the reflections in the group \(\overline{\Gamma}'\). This is just the reverse of the step that took us above (\Go{en-f-I-111}{p. 111}, 112) from \Go{en-fig-1-034}{Fig. 34} to \Go{en-fig-1-035}{Fig. 35}. So the circles (1) now give us a tessellation of the \(\omega\) half-plane that is related to \Go{en-fig-1-034}{Fig. 34} by a circular transformation and consists of infinitely many circular-arc triangles, all of whose angles vanish. We have drawn some of them in \Go{en-fig-1-066}{Fig. 66} and, following \Go{en-fig-1-034}{Fig. 34}, have shaded them and left them unshaded in turn.

\Figure{1-066}{Fig.~66.}
\emph{Each of these triangles, for example the one labeled \(1\) in the figure, is,} we now claim, \emph{a fundamental domain for the extended group \(\overline{\Gamma}'\).} Let us note at once that of the three boundary curves of \NFolio{I}{274}the triangle we have chosen, the two straight lines are given by \(x=0\), \(x+1=0\), while the third side has the equation \(\left(x+\frac{1}{2}\right)^2+y^2=\left(\frac{1}{2}\right)^2\). The points of triangle 1 are thus characterized by the two conditions:
\[-1\leqq x\leqq 0, \quad x^2+x+y^2\geqq 0. \tag{4}\]

Here is why triangle 1 really is a fundamental domain for \(\overline{\Gamma}'\). First, all the triangles of \Go{en-fig-1-066}{Fig. 66} are equivalent to one of their number, say triangle 1, with respect to \(\overline{\Gamma}'\); for any two neighboring triangles are carried into each other by the reflection \(\overline{v}\) in the corresponding symmetry circle (1). Since these triangles together cover the whole \(\omega\) half-plane, every point of that half-plane has at least one point in triangle 1 equivalent to it with respect to \(\overline{\Gamma}'\). If, on the other hand, \(\omega'\) and \(\omega\) were two points in the interior of triangle 1 equivalent with respect to \(\overline{\Gamma}'\), then we certainly could not have \(\omega'=v(\omega)\). For such an operation \(v\) could in any case not have the form \(\begin{pmatrix} 1, & \beta \\ 0, & 1 \end{pmatrix}\), since triangle 1 lies entirely within a fundamental domain of \(S\). Our supposed substitution \(v\) would therefore have a nonzero third coefficient \(\gamma\), and we could write, say, \(v=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). But then we can apply the theorem that at least one of our two equivalent points \(\omega'\), \(\omega\) must be at a distance \(\leqq\frac{1}{\gamma}\) from one of the two real points \(\frac{\alpha}{\gamma}\), \(-\frac{\delta}{\gamma}\). Bearing in mind that here \(\gamma\) is always even and hence \(\alpha\) and \(\delta\) are odd, we can indeed see easily from these positions that at most one of the two points \(\omega'\), \(\omega\) can belong to triangle 1. There is, however, a second possibility: the two points \(\omega'\), \(\omega\) in triangle 1 that are equivalent with respect to \(\overline{\Gamma}'\) might be related by an operation of the second kind \(\overline{v}\) in that group. Then reflect, say, the point \(\omega'\) in the imaginary axis, carrying it to a point \(\omega''\) in the triangle labeled \(a\) in \Go{en-fig-1-066}{Fig. 66}. This point \(\omega''\) would then come from \(\omega\) by a substitution \(v\), but the very argument we have just used shows that this is impossible. Triangle 1 therefore contains no two points equivalent with respect to \(\overline{\Gamma}'\) and is indeed a fundamental domain for this group. We now draw several further conclusions from this at once.

\NFolio{I}{275}\SecHead{\SecMark{1-2-4-s3}{§ 3. The generators of Γ' and Γ'}}{§ 3.}{The generators of \(\overline{\Gamma}'\) and \(\Gamma'\).}
If we assign the fundamental domain for \(\overline{\Gamma}'\) just found to the identity substitution 1, each of the triangles in the tessellation of the half-plane shown in \Go{en-fig-1-066}{Fig. 66} is uniquely assigned to one of the operations \(v\), \(\overline{v}\) of \(\overline{\Gamma}'\); in particular, the shaded triangles always correspond to the operations of the first kind \(v\). We now see that points \(\omega\) on the boundary between two neighboring triangles are always equivalent to themselves in two ways with respect to \(\overline{\Gamma}'\). Besides the identity substitution, the reflection that interchanges just those two neighboring triangles also transforms each such point into itself. Equivalence to oneself in more than two ways with respect to \(\overline{\Gamma}'\) occurs only at the vertices of the triangles\Fn{Indeed, there is no elliptic substitution among the substitutions \(v\). Those of period three are absent, since for the substitutions \(v\) both \(\alpha\) and \(\delta\) are odd, which rules out \(\alpha+\delta=1\) here. Those of period two are absent as well, for in their case we would have to have \(-\beta\gamma=\alpha^2+1\), whereas \(\alpha^2+1\) can never be divisible by 4.}; any one such vertex, lying at a real rational point \(\omega\), is equivalent to itself in \(\infty\) ways, since it is a common vertex of infinitely many triangles in \Go{en-fig-1-066}{Fig. 66}.

With this brief observation made, let us now look at the three reflections in \(\overline{\Gamma}'\) that carry triangle 1 in \Go{en-fig-1-066}{Fig. 66} into the three unshaded triangles immediately next to it. We call these reflections \(a\), \(b\), \(c\) for short, in the order indicated in the figure, and find their explicit form by a very easy calculation:
\[a(\omega)=-\overline{\omega}, \quad b(\omega)=-\overline{\omega}-2, \quad c(\omega)=\frac{\overline{\omega}}{-2\overline{\omega}-1} \tag{1}\]
(where, of course, \(a\) is only another way of writing the operation otherwise denoted by \(A\)). More generally, the three operations \(a\), \(b\), \(c\) are to the group \(\overline{\Gamma}'\) what the substitutions \(A\), \(B\), \(C\) were to \(\overline{\Gamma}\). In fact, we can see from the figure \emph{that \(a\), \(b\), \(c\) form a system of generators for the extended group \(\overline{\Gamma}'\).} Every substitution \(v\), \(\overline{v}\) of this group can thus be written symbolically as a product with factors \(a\), \(b\), \(c\). In forming any such product, in particular, we need never apply the same substitution twice or more in succession, since \(a\), \(b\), \(c\), being reflections, satisfy the equations:
\[a^2=1, \quad b^2=1, \quad c^2=1.\]
According as the number of factors in any such product \NFolio{I}{276}is even or odd, it represents an operation of the first or second kind in the group \(\overline{\Gamma}'\).

It follows from this that the substitutions \(v\), which by themselves form the group \(\Gamma'\), can be generated by six of their number: \(ab\), \(ac\), \(bc\), \(ba\), \(ca\), \(cb\). But of these six operations \(v\) the last three are the inverses of the first three, and since, in the way we use the term group, a substitution always comes with its inverse, we can generate \(\Gamma'\) from the substitutions
\[s(\omega)=ab(\omega), \quad t(\omega)=ac(\omega), \quad u(\omega)=bc(\omega).\tag{2}\]
But we can reduce the list still further, for clearly
\[u=bc=ba\cdot ac=s^{-1}t.\]
Things are thus much as they were above for the whole group \(\Gamma\) (\Go{en-f-I-219}{p. 219}, 233). We have the theorem: \emph{The substitutions \(s\) and \(t\) defined in \((2)\) are generators of the subgroup \(\Gamma'\).} Explicitly, the two substitutions are:
\[s(\omega)=\omega+2, \quad t(\omega)=\frac{\omega}{2\omega+1}. \tag{3}\]
As the formulas show, they are parabolic substitutions, specifically of amplitude \(\pm 2\).

\SecHead{\SecMark{1-2-4-s4}{§ 4. The simplest fundamental domain for Γ'}}{§ 4.}{The simplest fundamental domain for \(\Gamma'\).}
Let us join the two circular-arc triangles 1 and \(a\) of the preceding section to make a larger region, the \emph{circular-arc quadrilateral} shown in \Go{en-fig-1-067}{Fig. 67}. \emph{This quadrilateral is a fundamental domain for the original subgroup \(\Gamma'\).} First, it is clear that wherever we choose a point in the \(\omega\) half-plane, it always has a point equivalent with respect to the group \(\Gamma'\) in the quadrilateral in \Go{en-fig-1-067}{Fig. 67} (in its shaded or unshaded triangle, according as the point itself lies in a shaded or an unshaded triangle of the covering of the plane shown in \NFolio{I}{277}\Go{en-fig-1-066}{Fig. 66}). On the other hand, our quadrilateral has no two points equivalent with respect to \(\Gamma'\), as we have in fact already proved on \Go{en-f-I-274}{p. 274}. To be sure, with respect to \(\overline{\Gamma}'\), as the figure shows, the points of the quadrilateral are always equivalent in pairs, each pair being matched by the reflection \(a\). But the operation \(a\), being of the second kind, does not belong to the group \(\Gamma'\), so the points in these pairs are not equivalent to each other with respect to \(\Gamma'\)\Fn{The relation of the fundamental domain of a cyclic group to that of the corresponding extended group took just the same form above, at the end of II, 1. There too, the latter domain could be made from the former by halving it symmetrically.}.

\Figure{1-067}{Fig.~67.}
In this discussion the points on the boundary of the quadrilateral naturally play a special part. In fact, the two straight lines that bound our quadrilateral on the right and on the left turn out to be equivalent with respect to \(\Gamma'\), since the substitution \(s(\omega)=\omega+2\) transforms one into the other. Likewise, the two semicircles bounding the quadrilateral below are equivalent with respect to \(\Gamma'\), since one passes into the other under the operation \(t(\omega)=\frac{\omega}{2\omega+1}\). But these are precisely the generators of the group \(\Gamma'\), so we can state the theorem: \emph{The boundary circles of the fundamental domain of \(\Gamma'\) are assigned to each other in pairs, and to each pair belongs one of the generating substitutions of \(\Gamma'\), which carries one circle of the pair into the other.} In \Go{en-fig-1-067}{Figure 67} the pairing of these boundary circles is indicated by arrows. But to make the quadrilateral fully meet the requirements for a fundamental domain for \(\Gamma'\), we will, in keeping with what we have just explained, count as part of it from now on only those boundary points that lie on the boundary circles drawn more heavily in the figure.

We must keep this last convention in mind if we want to state in purely arithmetical terms the conditions that the points of the fundamental domain of \(\Gamma'\) satisfy. From the equations of the boundary circles we then readily find the theorem: \emph{A point \(\omega=x+iy\) belongs to the fundamental domain of \(\Gamma'\) if and only if the following conditions are satisfied:}
\[-1\leqq x<+1, \quad x^2\pm x+y^2\geqq 0. \tag{1}\]
We must add \emph{that the second condition is to hold for both the upper and the lower sign as long as we use the sign \(>\),} \NFolio{I}{278}\emph{but that the equality sign in it is allowed at most for the upper sign \(+\).}

Our much-discussed circular-arc quadrilateral is now itself to take the name 1 of the identity substitution, which until now was given only to its shaded part. Region 1 will then serve as the \emph{initial quadrilateral or initial region of the group \(\Gamma'\)}; starting from it, we cover the entire \(\omega\) half-plane with circular-arc quadrilaterals corresponding to the substitutions \(v\) of \(\Gamma'\). Each of them in turn is to bear the name \(v\) of the substitution that produced it from quadrilateral 1. Together these quadrilaterals corresponding to the substitutions \(v\) will cover the \(\omega\) half-plane \emph{simply and without gaps}, as we can show by an argument we have used several times already. In fact, we need not go any further into this proof here, for we pass directly from the familiar covering of the half-plane by circular-arc triangles shown in \Go{en-fig-1-066}{Fig. 66} to the covering we now have in mind by joining each shaded triangle \(v\) to the neighboring unshaded triangle \(va\) to form the circular-arc quadrilateral \(v\). Picture this operation carried out, in particular, for the triangles included in \Go{en-fig-1-066}{Fig. 66}; we then also see that quadrilateral 1 is surrounded on all sides by the four new quadrilaterals \(s\), \(s^{-1}\), \(t\), \(t^{-1}\)\Fn{The initial quadrilateral of the group \(\Gamma'\) already appears in several places in the recent literature. See, for example, the paper by Schwarz already cited on \Go{en-f-I-63}{p. 63}, Cr. J. vol. 75 p. 318 and 319, and especially, for the relation to the modular tessellation, Klein's paper in vol. 14 of Math. Ann. p. 119 ff., also cited several times already. Further, the fundamental domain of the group \(\Gamma'\) serves as the initial region in St. Smith's work, mentioned earlier, on quadratic forms of positive determinant, a departure from our account above that we have already mentioned in passing (\Go{en-f-I-251}{p. 251}). Above all, though, it may be interesting to see that already in Gauss, along with the substitutions that here form \(\Gamma'\), we find the idea of a region in the complex plane of the variable on which the substitutions act, a region that quite unmistakably agrees in essentials with our initial quadrilateral. See the third volume of Gauss's Werke p. 478, where the substitutions of \(\Gamma'\) are fully characterized and the region in question is shown in a figure in which, admittedly, the semicircular boundary curves are hard to make out. In fact, though, the remarks on function theory in the passage cited leave no doubt that Gauss had the right figure in mind.}.

\SecHead{\SecMark{1-2-4-s5}{§ 5. An approach to relating the subgroup Γ' to the whole group Γ}}{§ 5.}{An approach to relating the subgroup \(\Gamma'\) to the whole group \(\Gamma\).}
What we have done so far shows the closest analogy between the groups \(\Gamma\) and \(\Gamma'\); indeed, up to this point we have been able \NFolio{I}{279}to treat the latter in just the same way as we treated the group \(\Gamma\) in the chapter before last. Now, however, we are to examine the relation between the two groups \(\Gamma\) and \(\Gamma'\), and this brings us to some essentially new points of view. Since the next considerations are confined entirely to these two groups, let us use shorter expressions for the equivalence of points in the \(\omega\) half-plane. Points equivalent with respect to the group \(\Gamma'\) are to be called “relatively equivalent” for short, while points equivalent with respect to the whole group \(\Gamma\) will be called simply “equivalent.”

In this sense, relatively equivalent points must always be called equivalent as well, for the substitution \(v\) that transforms one of these points into the other is a modular substitution and therefore also belongs to the group \(\Gamma\). But not every modular substitution belongs to the group \(\Gamma'\), so it does not follow that any two equivalent points are relatively equivalent. It is therefore quite possible to find pairs or triples and so on of equivalent points even in the interior of the fundamental domain of the group \(\Gamma'\). Let us make it our task to find out just how equivalence works among the points in the interior of the circular-arc quadrilateral in \Go{en-fig-1-067}{Fig. 67}.

To settle this, recall that equivalent points occupy homologous positions in the double triangles of the modular tessellation. If we draw the triangles of the modular tessellation in our circular-arc quadrilateral, we get \Go{en-fig-1-068}{Fig. 68}, shown alongside. From it we read off the important theorem: \emph{The fundamental domain of the subgroup \(\Gamma'\) is a complex of twelve elementary triangles of the modular tessellation, half shaded and half unshaded. Thus any point of the circular-arc quadrilateral is always one of \Sp{six} equivalent points belonging to that quadrilateral.} For example, in \Go{en-fig-1-068}{Fig. 68}, specifically in elementary triangle 1, we have chosen a point \(\omega_0\). The homologous points \(\omega_1\), \(\omega_2\), \(\cdots\), \(\omega_5\) in the other shaded triangles in the figure are then equivalent to it.

\Figure{1-068}{Fig.~68.}
\NFolio{I}{280}If we want to calculate the substitutions that connect six such equivalent points \(\omega_0\), \(\omega_1\), \(\cdots\), \(\omega_5\) of the circular-arc quadrilateral to one another, \emph{it makes a difference whether these points lie in shaded or in unshaded triangles.} In the former case, to which \Go{en-fig-1-068}{Fig. 68} thus applies directly, we take \(\omega_0\) in elementary triangle 1, and by the rules of the chapter before last we readily find the six substitutions
\[\begin{aligned} &\omega_0=\omega_0, &&\omega_1=\frac{\omega_0+1}{-\omega_0}, &&\omega_2=\frac{-1}{\omega_0+1}, \\ &\omega_3=\omega_0+1, &&\omega_4=\frac{-1}{\omega_0}, &&\omega_5=\frac{\omega_0}{\omega_0+1}, \end{aligned} \tag{1}\]
which we denote in order by \(V_0=1\), \(V_1\), \(\cdots\), \(V_5\). If, on the other hand, our six points lie in the six unshaded elementary triangles of \Go{en-fig-1-068}{Fig. 68}, with, say, \(\omega_0\) in triangle \(A\), then, as we can easily show, in place of the substitutions (1) we have
\[\begin{aligned} &\omega_0=\omega_0, &&\omega_1=\frac{\omega_0-1}{\omega_0}, &&\omega_2=\frac{-1}{\omega_0-1}, \\ &\omega_3=\omega_0-1, &&\omega_4=\frac{-1}{\omega_0}, &&\omega_5=\frac{\omega_0}{-\omega_0+1}, \end{aligned} \tag{2}\]
which we denote in order by \(V_0'=1\), \(V_1'\), \(\cdots\), \(V_5'\).

The two lists of six operations \(V_i\), \(V_i'\) found in this way agree only in that \(V_0'=V_0\), \(V_4'=V_4\); in all other cases \(V_i'\) differs from \(V_i\). This lack of agreement between the unshaded and shaded elementary triangles would be a great nuisance in drawing further conclusions if we could not get around it by a simple trick. We recall from our earlier discussion (\Go{en-f-I-191}{p. 191}) that the shape of the fundamental domain of the group \(\Gamma'\), which consists only of operations of the \emph{first} kind, can be chosen in a great many ways. Once we have chosen it in a particular shape, as in \Go{en-fig-1-067}{Fig. 67}, for example, where the boundary curves are relatively equivalent in pairs, nothing stops us from cutting a piece out of the domain somewhere along the boundary and applying to that piece alone the substitution of the subgroup \(\Gamma'\) that attaches it at the corresponding, relatively equivalent place on the boundary. The modified region will be just as much a fundamental domain of \(\Gamma'\) as the original one. We may now repeat such changes of shape and will always be led to new regions that are likewise fundamental domains for \(\Gamma'\). For short, we will call this operation a “\emph{permitted modification}” of the fundamental domain.

\NFolio{I}{281}By a permitted modification of the fundamental domain in \Go{en-fig-1-068}{Fig. 68}, we can now make the substitutions \(V\), \(V'\) belonging to the unshaded and shaded triangles agree. First cut off the three elementary triangles lying to the left of the line \(x=-\frac{1}{2}\) from the region in \Go{en-fig-1-068}{Fig. 68}, and apply the substitution \(s(\omega)=\omega+2\) to attach them again along the straight boundary line on the right. This gives the shape for the fundamental domain shown alongside (\Go{en-fig-1-069}{Fig. 69}); notice above all which boundary curves are now relatively equivalent to one another (the arrows in the figure show this). From the region we have just made, cut off the elementary triangles at the lower left and the lower right, and apply the corresponding substitutions \(v\) to attach them again at the relatively equivalent places (that is, at the bottom in the middle). This gives \Go{en-fig-1-070}{Fig. 70}.

\Figure{1-069}{Fig.~69.}
\Figure{1-070}{Fig.~70.}
Now let us use this fundamental domain to calculate the six substitutions that carry a point \(\omega_0\), say of double triangle 1, into the six equivalent points in the domain. We find that there is in fact no longer any difference between shaded and unshaded triangles. In either case we get
\[\begin{aligned} &\omega_0=\omega_0, &&\omega_1=\frac{\omega_0-1}{\omega_0}, &&\omega_2=\frac{-1}{\omega_0-1}, \\ &\omega_3=\omega_0+1, &&\omega_4=\frac{-1}{\omega_0}, &&\omega_5=\frac{\omega_0}{\omega_0+1}, \end{aligned} \tag{3}\]
six substitutions which we now call \(V_0=1\), \(V_1\), \(\cdots\), \(V_5\), since the substitutions (1), which have gone by this name up to now, will not \NFolio{I}{282}concern us any further. These \(V_i\) are in fact already marked in their proper order in \Go{en-fig-1-070}{Fig. 70}. For the next part of our discussion we will use the fundamental domain (\Go{en-fig-1-070}{Fig. 70}) for the subgroup \(\Gamma'\) in this shape. We stress explicitly \emph{that it can be put together from six particular double triangles of the modular tessellation.}

\SecHead{\SecMark{1-2-4-s6}{§ 6. System of representatives and index for the subgroup Γ'. The notation Γ₆ in place of Γ'}}{§ 6.}{System of representatives and index for the subgroup \(\Gamma'\). The notation \(\Gamma_6\) in place of \(\Gamma'\).}
Let an entirely arbitrary double triangle of the modular tessellation bear the name of the substitution \(V\) in the sense explained earlier. Thus, if \(\omega'\) is a point in the “interior” of this triangle and \(\omega\) is its equivalent point in the initial triangle of the group \(\Gamma\), then
\[\omega'=V(\omega). \tag{1}\]
On the other hand, the point \(\omega'\) has a relatively equivalent point \(\omega''\) in the fundamental domain of \(\Gamma'\), and let us write, say, \(\omega'=v_k(\omega'')\). Suppose now that this point \(\omega''\) lies in the double triangle \(V_i\) of \Go{en-fig-1-070}{Fig. 70}, so that \(\omega''=V_i(\omega)\) and we further have
\[\omega'=v_kV_i(\omega),\tag{2}\]
where \(\omega\) and \(\omega'\) are again the points in (1). Since, however, we took \(\omega'\) in the “interior” of its triangle \(V\), the points \(\omega\) and \(\omega'\) are equivalent in only one way, and we may conclude from (1) and (2) that the substitutions \(V\) and \(v_kV_i\) are identical. \emph{Any modular substitution \(V\) of the first kind can therefore be written in the form}
\[V=v_kV_i,\tag{3}\]
\emph{and in only one way,} as we will now show. Suppose that, besides the representation (3), \(V\) also had a second one, \(v_mV_l\). Then we would have
\[V_i(\omega)=v_k^{-1}v_mV_l(\omega)=v_nV_l(\omega),\]
where \(\omega\) may be any point at all. Now take it in the initial triangle of the group \(\Gamma\), and specifically in its “interior.” The two points \(V_i(\omega)\) and \(V_l(\omega)\) then lie in the “interior” of the fundamental domain of the group \(\Gamma'\). By the last equation they are relatively equivalent, so, situated as they are, they must coincide. Moreover, they are relatively equivalent in only \emph{one} way; hence \(v_k^{-1}v_m=v_n=1\), that is, \(v_k=v_m\) and for that very reason \(V_i=V_l\), as we had to show.

If, using the theorem just proved, we now write out the table of substitutions \NFolio{I}{283}\[\begin{array}{llllll} 1, & v_1, & v_2, & \cdots, & v_k, & \cdots, \\ V_1, & v_1V_1, & v_2V_1, & \cdots, & v_kV_1, & \cdots, \\ V_2, & v_1V_2, & v_2V_2, & \cdots, & v_kV_2, & \cdots, \\ \hdotsfor{6} \\ V_5, & v_1V_5, & v_2V_5, & \cdots, & v_kV_5, & \cdots, \end{array} \tag{4}\]
\emph{it includes all the substitutions of the group \(\Gamma\), and lists each one only once.} The substitutions of the group \(\Gamma\) thus appear arranged in six classes (the rows of the table) according to the subgroup \(\Gamma'\), the first class consisting of just the substitutions of the subgroup \(\Gamma'\). Any one of these classes is completely characterized by specifying a single one of its substitutions; we will say that any such substitution \emph{represents} its whole class. The obvious choice for this purpose is to use the substitutions \(V_0=1\), \(V_1\), \(V_2\), \(\cdots\), \(V_5\) themselves, which occupy the first column of the table (4). We put this in the following theorem: \emph{The six substitutions \(V_0=1\), \(V_1\), \(V_2\), \(\cdots\), \(V_5\) form a system of representatives, corresponding to the subgroup \(\Gamma'\), for the whole group \(\Gamma\) or, to put it more fully, for the six classes into which the substitutions of \(\Gamma\) split according to the subgroup \(\Gamma'\).}

In this connection let us introduce an expression that was mentioned in passing in the preceding part and will occur often from now on. To bring out the \emph{number} of representatives \(V_i\), we will say from now on that \emph{the group \(\Gamma'\) has index six as a subgroup of \(\Gamma\)}\Fn{We are plainly only taking up again what we began on \Go{en-f-I-140}{p. 140}. Here, as in the following section, we are dealing with quite elementary theorems of group theory, well known as such. What is distinctive about the account in the text is its constant reference to the figures in the \(\omega\) half-plane.}. Let us now put this index with respect to the whole group \(\Gamma\) directly into the name of the subgroup. \emph{From now on, instead of the provisional designation \(\Gamma'\), we will use the more informative designation \(\Gamma_6\).} In the same sense the whole group \(\Gamma\) could also be denoted by \(\Gamma_1\)\Fn{Just as the fundamental domain of \(\Gamma_6\) is made up here of \emph{six} fundamental domains of \(\Gamma\), so we found above in \Go{en-1-2-4-s4}{§ 4} that the fundamental domain of \(\Gamma'\) consists of two fundamental domains of \(\overline{\Gamma}'\); these are indeed corresponding theorems, since \(\Gamma'\) is a subgroup of index two in \(\overline{\Gamma}'\). Similarly, the fundamental domain of \(\Gamma\) comprises two fundamental domains of \(\overline{\Gamma}\) (two elementary triangles). All these are special cases of a general theorem that will come to the fore later and that we can state here already as follows: \emph{If one group is contained in a second as a subgroup of index \(\mu\), then the fundamental domain of the former group comprises \(\mu\) fundamental domains of the second.}}.

\NFolio{I}{284}\SecHead{\SecMark{1-2-4-s7}{§ 7. Γ₆ as a normal subgroup}}{§ 7.}{\(\Gamma_6\) as a normal subgroup.}
Let \(V\) be any modular substitution of the first kind. We now want to use \(V\) to transform the substitutions \(v_k\) of the subgroup \(\Gamma_6\). Let the individual substitution \(v_k\) go over into \(v_k'\), so that we have
\[v_k'=V^{-1}v_kV.\tag{1}\]
As we know, the set of substitutions \(v_k'\) that arises in this way is again a group, holohedrically isomorphic to \(\Gamma_6\) by the correspondence between \(v_k\) and \(v_k'\). Let us denote the group of substitutions \(v_k'\) by \(\Gamma_6'\) and return to a way of speaking we used for cyclic subgroups in the preceding chapter, \emph{calling the subgroup \(\Gamma_6'\) conjugate to \(\Gamma_6\) in the whole group \(\Gamma\),} which we will express symbolically by
\[\Gamma_6'=V^{-1}\Gamma_6V.\tag{2}\]

If \(V\) is a substitution of the group \(\Gamma_6\) itself, so that \(V=v_l\), it follows from the fact that \(\Gamma_6\) is a group that \(\Gamma_6'\) is identical with \(\Gamma_6\):
\[\Gamma_6=v_l^{-1}\Gamma_6v_l.\]
It follows in turn that the substitutions of any one row of the table (4) \Go{en-1-2-4-s6}{§ 6}, when used to transform \(\Gamma_6\), always lead to the very same group \(\Gamma_6'\) conjugate to \(\Gamma_6\); for we always have
\[(v_mV_i)^{-1}\Gamma_6(v_mV_i)=V_i^{-1}(v_m^{-1}\Gamma_6v_m)V_i=V_i^{-1}\Gamma_6V_i,\]
whichever substitution \(v_m\) we choose. \emph{We therefore get all the subgroups conjugate to \(\Gamma_6\) by using just the six substitutions of the system of representatives to do the transforming. The number of subgroups conjugate to \(\Gamma_6\), counting this group itself as one of them, can therefore be no greater than the index \(6\) of the subgroup \(\Gamma_6\).}

But there is no need for the number of different subgroups conjugate to \(\Gamma_6\) in this way to be equal to the index 6, and in fact we find here \emph{that \(\Gamma_6\) is conjugate only to itself, that is, every modular substitution \(V\) of the first kind, however chosen, transforms it \NFolio{I}{285}into itself.} For take an arbitrary substitution \(v_k=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) and use Latin letters, to distinguish them, for the coefficients of \(V\). The substitution \(v_k'\) defined in (1) is then given by
\[v_k'=\begin{pmatrix} ad\alpha+cd\beta-ab\gamma-bc\delta, & -b^2\gamma+bd(\alpha-\delta)+d^2\beta \\ a^2\gamma-ac(\alpha-\delta)-c^2\beta, & -bc\alpha-cd\beta+ab\gamma+ad\delta \end{pmatrix}.\]
Now when \(\beta\), \(\gamma\) are even, both \(\alpha\) and \(\delta\) are odd, so \((\alpha-\delta)\) is even, and \(v_k'\) itself belongs to the subgroup \(\Gamma_6\), whatever modular substitution \(V\) of the first kind we started with.

A subgroup that is transformed into itself by \emph{every} substitution of the whole group and is thus conjugate only to itself within that group is called \emph{normal in the whole group or a normal subgroup of the whole group}\Fn{We can now check at once, for example, that the original modular group \(\Gamma\) is also a normal subgroup of the extended group \(\overline{\Gamma}\), and that \(\Gamma'=\Gamma_6\) is likewise normal in \(\overline{\Gamma}'\). For the definition of normal subgroups, cf. “Ikos.” p. 6, 7, and the works on group theory cited there.}. \emph{In this sense we call \(\Gamma_6\) a normal subgroup of the modular group \(\Gamma\).} We will put this result to a very important use at once.

\SecHead{\SecMark{1-2-4-s8}{§ 8. The finite group G₆ corresponding to Γ₆. The subgroup Γ₂ and the three conjugate subgroups Γ₃}}{§ 8.}{The finite group \(G_6\) corresponding to \(\Gamma_6\). The subgroup \(\Gamma_2\) and the three conjugate subgroups \(\Gamma_3\).}
On the strength of the theorems just proved, we will now assign to the normal subgroup \(\Gamma_6\) a finite group of order six, \(G_6\)\Fn{To settle the notation, let us state explicitly here that the Greek letters \(\Gamma_\mu\) will from now on always denote subgroups of the modular group, with the subscript \(\mu\) giving in every case their \emph{index} with respect to \(\Gamma\). We will use \(G_n\) for other groups that come up, and there the subscript \(n\) will always mean their \emph{order}.}, which we will at once put to good use in its turn.

Take any two modular substitutions of the first kind and write them, with the help of the table (4) \Go{en-1-2-4-s6}{§ 6}, in the form \(v_gV_h\), \(v_iV_j\). The first is thus to belong to the \((h+1)\)th row of the table, the second to the \((j+1)\)th. We compose these two substitutions by applying first the second and then the first \NFolio{I}{286}substitution to the variable \(\omega\). This gives the substitution \(v_gV_hv_iV_j\). But since \(\Gamma_6\) is normal in \(\Gamma\), we can always write
\[V_hv_i=v_kV_h,\]
where \(v_k\) is a certain other substitution of the group \(\Gamma_6\). Next we calculate \(V_hV_j\), which may give
\[V_hV_j=v_lV_m,\tag{1}\]
and the substitution we just formed can then be written as
\[v_gV_hv_iV_j=v_gv_kV_hV_j=v_gv_kv_l\cdot V_m=v_nV_m.\]
By (1), the value of \(m\) here depends on \(h\) and \(j\) alone, so we can state the theorem: \emph{If we compose in a prescribed order two entirely arbitrary substitutions from two specified rows of the table, we get a substitution belonging to a particular third row.} If, for example, we compose two substitutions in the same row, then with the help of (3) \Go{en-f-I-281}{p. 281} an easy calculation gives the following results: two substitutions in the second row give one in the third, and two substitutions in the third row give one in the second, while a substitution in the second row combined with one in the third row, in either order, always gives one in the first. But if the substitutions both belong to the fourth, both to the fifth, or both to the sixth row, their composition always gives one in the first row\Fn{Cf. also the formulas (3) immediately below.}. We stress that this behavior rests solely on the fact that \(\Gamma_6\) is normal in \(\Gamma\).

This state of affairs now allows us to take a new point of view, which we introduce as follows. In the theorem just proved, the distinction between substitutions of the same row of the table was blurred, while the different rows were kept sharply separate. Accordingly, we will now regard the substitutions in each of our rows, and in particular the substitutions \(v\) of the subgroup \(\Gamma_6\), as differing from one another only in inessential ways\Fn{We point out here in advance that we will shortly (in \Go{en-1-2-4-s11}{§ 11}, \Go{en-f-I-294}{p. 294}) support this step with an elegant geometric device.}, and express this by introducing an equivalence sign and writing
\[v_g\sim v_h,\quad v_gV_i\sim v_hV_i,\]
\NFolio{I}{287}whatever the integers \(g\) and \(h\) may be. We can accordingly say: \emph{As soon as we take the substitutions of the subgroup \(\Gamma_6\) to be no different from one another, the full set of modular substitutions of the first kind reduces to just six different operations \(V_0'\), \(V_1',\cdots,V_5'\) (where \(V_i'\) can still be an entirely arbitrary operation in the \((i+1)\)th row of the table we have so often referred to).}

Composing two of the six chosen substitutions \(V_i'\) gives a substitution that, under the convention we have just made, counts as identical with a third of them:
\[V_i'V_k'\sim V_l'. \tag{2}\]
We can now restate the theorem proved at the beginning of the section as follows: \emph{The two numbers \(i\), \(k\) appearing in \((2)\) have this one definite number \(l\) assigned to them, quite independently of which particular substitution \(V_i'\) we chose from each row.} Let us therefore write just \(V_i\) again for \(V_i'\) and in particular 1 for \(V_0'\), using for the present purpose the representatives of the six rows introduced on \Go{en-f-I-281}{p. 281} in place of the general \(V_i'\). We have collected here a few special cases of formula (2), from which all the other compositions of our six substitutions can readily be worked out:
\[\begin{array}{lll} V_1^2\sim V_2, & V_2^2\sim V_1, & V_1V_2\sim 1, \\ V_3^2\sim 1, & V_4^2\sim 1, & V_5^2\sim 1, \\ V_1V_3\sim V_5, & V_1V_4\sim V_3, & V_1V_5\sim V_4. \end{array} \tag{3}\]

From formulas (2), (3) we can now plainly state the theorem: \emph{Under our new way of looking at them, the operations \(V_i\) form a group; it has order six, so we will call it \(G_6\), and (3) shows that it is a dihedral group.} We repeat: \emph{The whole group \(\Gamma\) reduces to a dihedral group \(G_6\) as soon as we count all the substitutions of \(\Gamma_6\) as identical with one of them, say the identity \(1\).}

Finally, let us introduce a short way of describing these relations that brings out just what is characteristic about them. We can plainly say \emph{that a dihedral group \(G_6\) and the modular group \(\Gamma\) stand in the relation of isomorphism; to be sure, it is an isomorphism of infinitely high merohedry.} To each operation \(V_i\) of \(G_6\), which we may take as given in any form\Fn{Think, for example, of the dihedral groups \(G_6\) discussed in “Ikos.”}, we then assign the whole set of modular substitutions \NFolio{I}{288}in a particular row of (4) \Go{en-1-2-4-s6}{§ 6}; conversely, each modular substitution corresponds to just one particular operation of \(G_6\). For two groups placed in isomorphic correspondence, it is a general theorem that to the identity substitution 1 of the group of smaller order there correspond, in the other group, the substitutions of a normal subgroup of that group. We note that this is indeed the case here: the substitutions \(v\) of \(\Gamma_6\) correspond to the operation 1 of \(G_6\).

Now to put the dihedral group \(G_6\) to use at once. Within it two kinds of cyclic subgroups come into consideration\Fn{For the structure of the dihedral group see “Ikos.” p. 9 ff., and cf. also the group of formulas (3) in the text.}. First, we have a subgroup \(G_3\) of order three, normal in \(G_6\), which comprises the substitutions 1, \(V_1\), \(V_2\). Next there are three conjugate subgroups \(G_2\) of order two, which contain, besides the identity 1, the substitutions \(V_3\), \(V_4\), \(V_5\), one in each subgroup. \emph{Each of these four subgroups necessarily corresponds to a subgroup in the isomorphic group \(\Gamma\),} so in this way we are led to four new subgroups of the modular group in all. First, corresponding to \(G_3\), we have a subgroup that brings together the substitutions of the first three rows of the table (4) \Go{en-1-2-4-s6}{§ 6}. If we want to arrange the substitutions of the whole group \(\Gamma\) in a table for this subgroup, analogous to (4) \Go{en-1-2-4-s6}{§ 6} for \(\Gamma_6\), the first three rows of (4) \Go{en-1-2-4-s6}{§ 6} now go into the first row of the new table, and the following three rows of (4) \Go{en-1-2-4-s6}{§ 6} into a second. \emph{We have therefore found a subgroup of index two, \(\Gamma_2\), and can readily check in addition that it is normal in \(\Gamma\).}

In just the same way we find \emph{that the three conjugate subgroups \(G_2\) of \(G_6\) correspond in the modular group to three conjugate subgroups of index three \(\Gamma_3\), \(\Gamma_3'\), \(\Gamma_3''\),} each of which contains, besides the substitutions of \(\Gamma_6\), those of the fourth, fifth, or sixth row of (4) \Go{en-1-2-4-s6}{§ 6}, respectively. Indeed, the existence of these subgroups follows directly from the formulas given in the middle row of (3). It is only their conjugacy that we might still wish to check directly. And indeed, by going back to the meaning of the substitutions \(V_k\) given in (3) \Go{en-f-I-281}{p. 281}, we find
\[V_1^{-1}\cdot v_gV_3\cdot V_1=v_h\cdot V_1^{-1}V_3V_1=v_hV_5,\]
and on the other hand \NFolio{I}{289}\[V_2^{-1}\cdot v_mV_3\cdot V_2=v_n\cdot V_2^{-1}V_3V_2=v_nV_4,\]
which makes the conjugacy of the three subgroups \(\Gamma_3\) in question evident.

\SecHead{\SecMark{1-2-4-s9}{§ 9. The fundamental domains F₃ of the conjugate Γ₃}}{§ 9.}{The fundamental domains \(F_3\) of the conjugate \(\Gamma_3\).}
We will now give fundamental domains for the three conjugate subgroups \(\Gamma_3\) of the preceding section. We can do this without much trouble by making suitable use of the fundamental domain of the subgroup \(\Gamma_6\). Let us begin at once with the first of our three groups \(\Gamma_3\), which contains the substitutions \(v_k\), \(v_kV_3\), and recall the explicit form of \(V_3\): it is none other than the substitution \(S\). As for the fundamental domain of \(\Gamma_6\), let us take it in its original form as given in \Go{en-fig-1-067}{Fig. 67} or 68 (\Go{en-f-I-276}{p. 276}, 279).

Since \(\Gamma_6\) is a subgroup of the \(\Gamma_3\) in question, for any point we care to pick in the half-plane we can be sure of finding a point equivalent to it with respect to \(\Gamma_3\) in the region in \Go{en-fig-1-068}{Fig. 68}. Now if this equivalent point does not happen already to lie between the two straight lines \(x=\pm\frac{1}{2}\) parallel to the imaginary axis, we can plainly move it into the part of the region in \Go{en-fig-1-068}{Fig. 68} that runs between those lines by applying the substitution \(V_3=S\) or \(V_3^{-1}=S^{-1}\), both of which of course belong to \(\Gamma_3\). This part of the fundamental domain of \(\Gamma_6\), shown alongside in \Go{en-fig-1-071}{Fig. 71}, thus contains, for every point of the half-plane, a point equivalent to it with respect to \(\Gamma_3\). But there cannot be two points \(\omega\), \(\omega'\) in its interior that are equivalent with respect to \(\Gamma_3\). Certainly no two such points, if they existed, could correspond to one another under a substitution \(v\). So we would have
\[\omega'=v_kV_3(\omega).\]
But given the position of \(\omega\), either \(V_3(\omega)\) or \(V_3^{-1}(\omega)\) lies in the region in \Go{en-fig-1-068}{Fig. 68}. Call this point \(\omega''\). Then we would have \(\omega=V_3^{\pm 1}(\omega'')\) and \(\omega'=v_kV_3V_3^{\pm 1}(\omega'')=v_l(\omega'')\), an equation that is impossible because we have a fundamental domain of \(\Gamma_6\) in \Go{en-fig-1-068}{Fig. 68}. \emph{We see, then, that Figure \(71\) gives a fundamental domain \NFolio{I}{290}of the group \(\Gamma_3\)}\Fn{Here we have another confirmation of the theorem stated in the note on \Go{en-f-I-284}{p. 284}. Indeed, notice that \(\Gamma_6\) is a subgroup of index two in \(\Gamma_3\). Correspondingly, the fundamental domain of \(\Gamma_6\) can be put together from two fundamental domains of \(\Gamma_3\), as is most easily seen by comparing \Go{en-fig-1-071}{Figures 71} and 69 (\Go{en-f-I-281}{p. 281}).}, and we need only decide which boundary points are to belong to the domain. These are, in fact, again equivalent in pairs with respect to \(\Gamma_3\): applying \(V_3=S\) carries the straight boundary line on the left into the one on the right, while the two lower circular boundary curves correspond under the substitution \(v=t\). The choices made accordingly, which should need no further explanation, are indicated in \Go{en-fig-1-071}{Fig. 71}.

\Figure{1-071}{Fig.~71.}
For the two groups \(\Gamma_3'\) and \(\Gamma_3''\) the argument is quite analogous, so we need not go into its details here. For \(\Gamma_3'\), notice that \(V_4\) is identical with the substitution \(T\) and that, as a result, for every point of the half-plane we can find a point equivalent to it with respect to \(\Gamma_3'\) in the region shown in \Go{en-fig-1-072}{Fig. 72}. Since no two points equivalent with respect to \(\Gamma_3'\) can be found in it either, \emph{it is a fundamental domain of \(\Gamma_3'\).} Similarly, we find the fundamental domain for \(\Gamma_3''\) in the form given in \Go{en-fig-1-073}{Fig. 73}.

\Figure{1-072}{Fig.~72.}
It is particularly instructive now to look more closely at how the three fundamental domains we have found are related, and we will first establish a general theorem about this. Let us take any one of the subgroups we have found so far and call it \(\Gamma_\mu\). For the moment we will again write its substitutions as 1, \(v_1\), \(v_2\), \(\cdots\), while its fundamental domain is to be called \(F_\mu\). For an arbitrary point \(\omega'\) of the half-plane there is then just one point \(\omega\) in \(F_\mu\) equivalent to it with respect to \(\Gamma_\mu\):
\[\omega'=v_k(\omega). \tag{1}\]
\NFolio{I}{291}We now apply an arbitrary modular substitution \(V\) of the first kind, which we can again think of, in the sense of \Go{en-f-I-166}{p. 166}, as effected by a “motion” of the half-plane into itself. Let the fundamental domain \(F_\mu\) be carried in this way into the region \(F_\mu'\), with the new boundary curves assigned to one another in just the same order as the original ones. At the same time our transformation carries the two points just denoted by \(\omega\) and \(\omega'\) and related by (1) into \(\omega_1=V(\omega)\) and \(\omega_1'=V(\omega')\), which are then plainly related by
\[\omega_1'=Vv_kV^{-1}(\omega_1).\]
From the meaning of \(F_\mu\) it follows at once that an arbitrary point of the half-plane can be carried into one and only one point of the region \(F_\mu'\) by a substitution from the list \(Vv_0V^{-1}\), \(Vv_1V^{-1}\), \(Vv_2V^{-1}\), \(\cdots\). But these are precisely the substitutions of the subgroup \(\Gamma_\mu'=V\Gamma_\mu V^{-1}\) conjugate to \(\Gamma_\mu\), so we have proved the theorem: \emph{If we transform any given subgroup by a modular substitution \(V\) of the first kind, we get a fundamental domain of the new subgroup by taking that of the original subgroup and applying to it the inverse of \(V\), the substitution \(V^{-1}\).}

\Figure{1-073}{Fig.~73.}
Let us now check this theorem by looking at the three fundamental domains given for the subgroups \(\Gamma_3\) one by one. For example, as an explicit calculation shows at once,
\[T^{-1}\Gamma_3T=\Gamma_3'',\quad S^{-1}\Gamma_3'S=\Gamma_3''. \tag{2}\]
Accordingly, applying the substitution \(T\) must carry the region drawn in \Go{en-fig-1-071}{Fig. 71} into the one shown in \Go{en-fig-1-073}{Fig. 73}. This is immediately evident from the particular motion of the plane corresponding to \(T\), which we described in detail earlier. If, further, following the second equation in (2), we apply the substitution \(S^{-1}\) to the region in \Go{en-fig-1-072}{Fig. 72}, we get the region shown alongside (\Go{en-fig-1-074}{Fig. 74}), which must be a fundamental domain of the subgroup \(\Gamma_3''\). It does not, of course, give us the form shown in \Go{en-fig-1-073}{Fig. 73} straightaway, but it is easy to see that it can be turned into that form by a “permitted modification.” In fact, \NFolio{I}{292}we have only to cut off the piece of the region in \Go{en-fig-1-074}{Fig. 74} lying to the left of the straight line \(x=-1\) and transform that piece on its own by the substitution \(S^2\) belonging to the subgroup, and we are straight back at \Go{en-fig-1-073}{Fig. 73}.

\Figure{1-074}{Fig.~74.}
The fundamental domains of the \(\Gamma_3\) that we now have before us thus fully bear out our general theorem on the fundamental domains of conjugate subgroups.

\SecHead{\SecMark{1-2-4-s10}{§ 10. A further look at the fundamental domain F₆ of the subgroup Γ₆}}{§ 10.}{A further look at the fundamental domain \(F_6\) of the subgroup \(\Gamma_6\).}
Applying the general theorem we reached in the preceding section to the fundamental domain \(F_6\) of the normal subgroup \(\Gamma_6\) gives us a new way of looking at things. If we apply to \(F_6\) the substitution \(V^{-1}\) of the first kind, the region goes over into \(F_6'\), a fundamental domain for the subgroup conjugate to \(\Gamma_6\), namely \(\Gamma_6'=V^{-1}\Gamma_6V\). But as a normal subgroup \(\Gamma_6\) is conjugate only to itself, so \(F_6'\) is also a fundamental domain of \(\Gamma_6\) and can therefore be carried into \(F_6\) itself by permitted modifications. \emph{Apart from permitted modifications, then, the fundamental domain \(F_6\) of the normal subgroup \(\Gamma_6\) is transformed into itself by every modular substitution of the first kind.}

If we want to check this theorem explicitly in the figures, there is no need at all to apply every modular substitution of the first kind and see what happens to \(F_6\). It is enough to apply the six substitutions of the system of representatives, or, if we work with the form of the fundamental domain \(F_6\) given in \Go{en-fig-1-068}{Fig. 68} (\Go{en-f-I-279}{p. 279}), which is more convenient here, the six substitutions that carry the elementary triangle 1 in that figure into its six shaded triangles. For the substitutions \(v\) of \(\Gamma_6\) itself certainly carry \(F_6\) into itself apart from permitted modifications. But we can make a further reduction. For if it turns out that \(F_6\) is carried into itself in the familiar sense both by \(S\) and by \(T\), then every other modular substitution transforms this region into itself as well, since each can be made up from \(S\) and \(T\).

Now follow the effect of these two operations in \Go{en-fig-1-068}{Fig. 68}. The substitution \(T\) is the easiest to deal with first: given how applying the substitution \(T\) interchanges the elementary triangles of the modular tessellation in pairs, it is at once evident that \(T\) carries the complex of triangles drawn in \Go{en-fig-1-068}{Fig. 68} \NFolio{I}{293}exactly into itself, and the correspondence of the boundary curves indicated by the arrows stays the same as before. If we apply \(S\) to \(F_6\), we first get a region \(F_6'\) lying between the two straight lines \(x=0\) and \(x=2\). But here we can make the permitted modification of cutting off the half of \(F_6'\) to the right of \(x=1\) and attaching it again at the relatively equivalent place by the substitution \(S^{-2}\), which belongs to \(\Gamma_6\). This takes us back to the form of \(F_6\) in \Go{en-fig-1-068}{Fig. 68}, so the property of this region stated above is indeed confirmed. Incidentally, we can easily see that in transformations of \(F_6\) into itself of this sort no fixed rule can be kept for which boundary points belong to the region. If, for example, we include in the region \(F_6\) the boundary curves drawn heavily in \Go{en-fig-1-067}{Fig. 67} (\Go{en-f-I-276}{p. 276}), and then apply, say, the operation \(T\), these heavily drawn boundary curves are carried precisely into the two other sides of the circular-arc quadrilateral \(F_6\). So it is best here not to decide at all which of each pair of boundary curves of \(F_6\) assigned to one another is to belong to the region.

Here it has still been fairly easy to apply the operations \(S\) and \(T\). But if we wanted to apply other operations \(V\) directly as well, without making use of their composition from \(S\) and \(T\), we would not always be able to avoid cumbersome arguments. In fact, in investigations of this sort too, we must regard the continual use of “permitted modifications” as merely a makeshift. We will be all the happier to do without it since there really is another way to make the properties of \(F_6\) we have just found visible at once. All that matters for these properties, as you can see, is the order in which the elementary triangles of \(F_6\) follow one another. That order is expressed in the way they lie and in the pairing of the boundary curves of the region \(F_6\) shown by the arrows in \Go{en-fig-1-068}{Fig. 68}. Any change of shape of \(F_6\) that proceeds, say, continuously and leaves the order of the triangles of this region intact thus gives us a new form for \(F_6\) in which we can see just as well the property of \(F_6\) stated at the beginning of the section. So let us now imagine \(F_6\) cut out of the surrounding \(\omega\) half-plane and make a particular continuous change of shape in the region thus set apart. The \NFolio{I}{294}resulting new shape of our region turns out in fact to be particularly well suited to showing the properties of \(F_6\) in question. This route will also give us some of the most important tools for carrying further what we did in the preceding \Go{en-1-2-4-s8}{§§ 8} and 9.

\SecHead{\SecMark{1-2-4-s11}{§ 11. Folding the fundamental domain F₆ into the dihedrally divided sphere. Relation of the dihedral tessellation to the modular tessellation}}{§ 11.}{Folding the fundamental domain \(F_6\) into the dihedrally divided sphere. Relation of the dihedral tessellation to the modular tessellation.}
We have already had occasion above (cf. \Go{en-fig-1-020}{Fig. 20} \Go{en-f-I-79}{p. 79}) to discuss a certain continuous change of shape by which we then made a simply covered plane out of a circular-arc triangle whose boundary points were assigned to one another in pairs. We now want to make a similar change to the circular-arc quadrilateral in \Go{en-fig-1-068}{Fig. 68} (\Go{en-f-I-279}{p. 279}), whose boundary points, as the arrows show, are likewise assigned to one another in pairs. Let the quadrilateral be stretched continuously while the boundary points assigned to one another are brought closer and closer together. It seemed best to show this process in a series of drawings set out together in \Go{en-fig-1-075a}{Fig. 75a}, b, c, d\Fn{As you can see, the geometric steps in the text are very closely related to the considerations on \Go{en-f-I-81}{p. 81}, 82 (in particular, compare \Go{en-fig-1-024}{Figures 24} and 25 there with 75b, c, d here). Later we will readily see how the two discussions are related, with the help of the relevant function-theoretic theorems of the following part.}. These drawings spare us \NFolio{I}{295}the trouble of going further into the details of the change of shape, so we will look at its final result at once. As the last step, we want to bring the boundary points assigned to one another, which were equivalent with respect to \(\Gamma_6\) in the \(\omega\) half-plane, into coincidence and imagine them actually fastened together. This gives \Go{en-fig-1-076}{Fig. 76}, in which we recognize at once our earlier \Go{en-fig-1-012}{Fig. 12} (\Go{en-f-I-70}{p. 70}). If we now go on to project this figure onto the surface of the sphere, as shown above in \Go{en-fig-1-013}{Fig. 13} (\Go{en-f-I-72}{p. 72}), we have the form into which we wanted to turn the region \(F_6\). So we have the result: \emph{By continuously deforming the fundamental domain of the subgroup \(\Gamma_6\), we can make the dihedrally divided sphere} (\Go{en-fig-1-013}{Fig. 13}) \emph{out of it.}

\Figure{1-075a}{Fig.~75a.}
\Figure{1-075b}{Fig.~75b.}
\Figure{1-075c}{Fig.~75c.}
\Figure{1-075d}{Fig.~75d.}
That we have just arrived at the dihedrally divided sphere itself at the end of the continuous change of shape can only make the procedure easier to picture. Still, we can carry out the deformation of \(F_6\), which ends in fastening together the boundary curves of \(F_6\) that are assigned to one another, in all sorts of other ways. We would then get the dihedrally divided plane or sphere in some distorted form; but the “relative positions” of the triangles would always remain the same, and indeed we could use any figure formed in this way for most of the applications we have in mind for \Go{en-fig-1-076}{Fig. 76}. --- Let us also note at once that the domains \(F_3\) of the \(\Gamma_3\) can similarly be folded into simply covered planes (or spheres), as we will in fact do in one of the next sections. We will discuss how to generalize this procedure in the next chapter; it will have the widest significance for our group-theoretic as well as our function-theoretic discussions generally.

\Figure{1-076}{Fig.~76.}
\NFolio{I}{296}We now return to the fundamental domain \(F_6\) and the new form we have given it. What seems most important at first is that relatively equivalent points have become identical in the new form of \(F_6\). This observation applies at first only to the boundary points of the fundamental domain in the \(\omega\) half-plane, but it is easily extended to the points of the \(\omega\) half-plane at large. The triangles of the fundamental domain \(F_6\) are in one-to-one correspondence with the triangles of the dihedral tessellation (\Go{en-fig-1-013}{Fig. 13}, \Go{en-f-I-72}{p. 72}). But we can also extend this way of looking at things as follows without disturbing any of this. We assign the double triangle 1 of the region \(F_6\) to the double triangle of the dihedral tessellation into which it is carried when we reshape \(F_6\) as described, with the sides of one triangle also uniquely assigned to those of the other. Now we want to assign a triangle of the dihedral tessellation to every triangle of the modular tessellation, by laying down this rule for relating the modular tessellation to the dihedral tessellation: \emph{adjacent triangles of one tessellation are always assigned triangles of the other that are adjacent in the same sense.} We call the triangles in each of the two pairs “adjacent in the same sense” because they are to lie next to one another in such a way that the common side of one pair of triangles really does correspond to the common side of the other. So far, our rules assign the triangles of one tessellation to those of the other only as wholes, though of course the vertices and sides of a triangle are uniquely assigned to those of the corresponding triangle in the other tessellation. It will, however, make things much easier to say later on if we also assign the interior points of one triangle uniquely to those of the other. Just how we do this is up to us here; we will only arrange the assignment so that a continuous path in one triangle corresponds to a path that is likewise continuous in the other. We also give the following rule: If our rules turn out to assign not only a first modular triangle but also a second to a given dihedral triangle, we assign the points of the latter to those of this second modular triangle \emph{in such a way that equivalent points of the two modular triangles always correspond to the same point of the dihedral triangle.}

You can see that this does indeed give the relation of \(F_6\) to the dihedral tessellation that we established before by means of \Go{en-fig-1-075a}{Fig. 75}. Our present way of looking at it, however, has wider scope. For let us draw from any point \(\omega\) in \(F_6\) a \NFolio{I}{297}continuous path to the relatively equivalent point \(s(\omega)\) and, using the correspondence we have set up from the modular to the dihedral tessellation, trace the corresponding path in the latter. It will start at the point assigned to \(\omega\) and, as you can easily see, will in the end return to its starting point along a closed path. This, then, is how things stand in general: \emph{any two relatively equivalent points \(\omega\) are assigned to the same point of the dihedral tessellation.} In keeping with this we may say: \emph{A single double triangle of the modular tessellation always corresponds to a definite double triangle of the dihedral tessellation, while conversely a single double triangle of the latter tessellation always corresponds to the whole set of infinitely many modular triangles relatively equivalent to a definite double triangle of \(F_6\).}

By folding \(F_6\) into the dihedral tessellation we have thus given a concrete geometric interpretation to the abstract ideas behind what we did in \Go{en-1-2-4-s8}{§ 8}. There we wanted to treat all the substitutions \(V_i\), \(v_1V_i\), \(v_2V_i\), \(\cdots\) as identical: here, in passing from the \(\omega\) half-plane to the dihedron, all the double triangles assigned to those substitutions have in fact become a single double triangle of the dihedral tessellation.

All these considerations apply in much the same way to the fundamental domains \(F_3\) of the \(\Gamma_3\), as we will show very soon, at least in part. But first let us add at once the further particular conclusions that follow from this and hold only for \(\Gamma_6\) as a “normal” subgroup.

\SecHead{\SecMark{1-2-4-s12}{§ 12. Interpretation of the group G₆ on the dihedrally divided sphere. Regularity of the fundamental domain F₆}}{§ 12.}{Interpretation of the group \(G_6\) on the dihedrally divided sphere. Regularity of the fundamental domain \(F_6\).}
The new form into which we have just transformed the fundamental domain \(F_6\) has already proved useful in giving a geometric interpretation to the considerations on which \Go{en-1-2-4-s8}{§ 8} rests. We will now use it above all for what we did in the section before last (\Go{en-f-I-292}{p. 292}, 293). In the \(\omega\) half-plane the fundamental domain \(F_6\) of \(\Gamma_6\) as a \emph{normal} subgroup of the modular group had the property that, apart from permitted modifications, it was carried into itself by the six substitutions 1, \(V_1\), \(V_2\), \(\cdots\), \(V_5\). This is now much easier to see in the dihedral tessellation. There, in fact, we need not keep making permitted modifications first, \NFolio{I}{298}as we had to when working with the original region \(F_6\), which made the work harder: \emph{The dihedral tessellation is carried straight into itself by the six operations that carry one of its double triangles into another.}

We have now found the most suitable interpretation for the group \(G_6\), which in \Go{en-1-2-4-s8}{§ 8} we assigned to the “normal” subgroup \(\Gamma_6\). Suppose that in the reshaping of the fundamental domain \(F_6\) that led us to the dihedral tessellation, the double triangles kept their names 1, \(V_1\), \(V_2\), \(\cdots\), \(V_5\) unchanged. Then we will plainly assign to the operation of \(G_6\) that we denoted above by \(V_k\) the dihedral rotation that moves the dihedral triangle 1 to \(V_k\). It is very easy to see (by going back to the “modular substitutions” \(V_k\)) \emph{that this makes \(G_6\) holohedrically isomorphic to the group of dihedral rotations.} The dihedral type of our \(G_6\), which we deduced abstractly above (\Go{en-f-I-287}{p. 287}), is thus evident from the outset once the region \(F_6\) is folded together.

Now let us go the other way and transfer the name “regular” tessellation of the sphere, which after all is used for the dihedral tessellation among others, to the fundamental domain \(F_6\) of the \(\omega\) half-plane as well. \emph{We will call the domain itself regular, and by regularity we mean the familiar property of the region \(F_6\) of being transformed into itself, apart from permitted modifications, by all six operations in the system of representatives of \(\Gamma_6\).} By contrast, we will (in the following section) call the fundamental domains of the subgroups \(\Gamma_3\) (\Go{en-fig-1-071}{Fig. 71}--73) irregular. The property in question here, that the fundamental domain \(F_6\) is carried into itself by all six operations 1, \(V_1\), \(V_2\), \(\cdots\), \(V_5\), was, as we have emphasized more than once, a consequence of the fact that \(\Gamma_6\) is normal in the whole group \(\Gamma\). \emph{The regularity of the fundamental domain \(F_6\), then, is the geometric expression of the fact that \(\Gamma_6\) is a normal subgroup of the modular group \(\Gamma\).}

This regularity is fully visible to the eye only in the region \(F_6\) folded into the dihedral sphere, where it shows in the regular arrangement of the six double triangles. Above all, it is important here to take one last, closer look at the vertices of the elementary triangles in the folded region \(F_6\), which, in a sense that will be clear at once, we call points equivalent to \(\varrho\), \(i\), or \(i\infty\). The first thing to notice is this: \emph{While the points of \(F_6\) are in general \NFolio{I}{299}equivalent in sets of six, for these vertices there is a reduction: in \(F_6\) we clearly have two points equivalent to \(\varrho\) and three each equivalent to \(i\) and \(i\infty\)} (cf. \Go{en-fig-1-076}{Fig. 76}, \Go{en-f-I-295}{p. 295}). But if one of the two points equivalent to \(\varrho\) is surrounded by six elementary triangles, \emph{then the regularity of \(F_6\) clearly requires that the same hold for the other;} if one of the three vertices equivalent to \(i\infty\) is surrounded by four elementary triangles, then by regularity the same holds for the other two, and so on. A glance at the dihedral tessellation confirms these statements at once.

\SecHead{\SecMark{1-2-4-s13}{§ 13. Bending the fundamental domains F₃ together into simply covered planes. Irregularity of the F₃}}{§ 13.}{Bending the fundamental domains \(F_3\) together into simply covered planes. Irregularity of the \(F_3\).}
As we said we would, we now want to reshape the fundamental domains \(F_3\) of the three conjugate subgroups \(\Gamma_3\) continuously in much the same way as we have just reshaped the region \(F_6\). This will give us a picture of the irregularity of the \(F_3\) in the first place, and will also take us on (in the following section) to important new considerations about the symmetry of our fundamental domains.

\Go{en-fig-1-071}{Fig. 71} (\Go{en-f-I-289}{p. 289}) shows the fundamental domain \(F_3\) of the first of our three subgroups \(\Gamma_3\). Let us now change its shape continuously in just this way, bending the boundary curves assigned to one another together until they coincide. This is worked out in detail in \Go{en-fig-1-077a}{Fig. 77a}, b, c. To make it easier to see what is happening, we have marked the vertices of the elementary triangles with letters: the vertices of \(F_3\) equivalent to \(\varrho\) we have called \(a\), those equivalent to \(i\) we have called \(b\), \(b'\), and finally the points equivalent to \(i\infty\) we have called \(c\), \(c'\), as the three drawings in \Go{en-fig-1-077a}{Figure 77} show.

\Figure{1-077a}{Fig.~77a.}
\Figure{1-077b}{Fig.~77b.}
\Figure{1-077c}{Fig.~77c.}
The drawing in \Go{en-fig-1-077c}{Fig. 77c} shows the region \(F_3\) after it has been bent together, with its \NFolio{I}{300}parts arranged as conveniently as possible. The vertices of the elementary triangles now lie without exception on the vertical straight line in the new figure, and the point \(c'\) has stayed at infinity. The two elementary triangles that made up the double triangle \(T\) in the \(\omega\) half-plane are still proper triangles in the new form of \(F_3\), with straight or continuously curved sides. All the other triangles of the original form of \(F_3\), on the other hand, have, strictly speaking, become digons. We still call them triangles, however, with an angle of 180° at one vertex (\(b'\) or \(c'\)). The shaded initial triangle of the \(\omega\) half-plane corresponds, in the third drawing in \Go{en-fig-1-077a}{Fig. 77}, to the shaded triangle on the outside at the left, with vertices \(a\), \(b\), \(c'\), the last of which is assigned to the point \(\omega=i\infty\).

The way the six elementary triangles of \(F_3\) lie in relation to one another will in any case come out still more clearly if we transfer the new, closed form of \(F_3\) onto the surface of the sphere. This will also do away with the apparently exceptional position of the vertex \(c'\) just mentioned, which lies at infinity. Let us project \Go{en-fig-1-077c}{Figure 77c} stereographically onto the surface of the sphere in such a way that the vertical straight line of the figure becomes a great circle of the sphere on which the three points \(a\), \(b\), \(c\) are equally spaced. The left side of our \Go{en-fig-1-077c}{Figure 77c} then maps onto one of the hemispheres cut off by that great circle, the one we have drawn (as seen from outside) in \Go{en-fig-1-078b}{Fig. 78b}. The other hemisphere is divided into three regions exactly symmetric to those shown in \Go{en-fig-1-078b}{Fig. 78b} with respect to the plane of the great circle we have mentioned so often. The only difference, as a glance at \Go{en-fig-1-077c}{Fig. 77c} or at the view of the sphere in \Go{en-fig-1-078a}{Fig. 78a} confirms, is that each shaded triangle corresponds to an unshaded one, and conversely.

\Figure{1-078a}{Fig.~78a.}
\Figure{1-078b}{Fig.~78b.}
Let us now also consider the other two groups \(\Gamma_3'\), \(\Gamma_3''\) of \Go{en-1-2-4-s8}{§ 8}. They were conjugate to \(\Gamma_3\), and this was reflected in the fact that the fundamental domain \(F_3\) of \(\Gamma_3\) could be carried into the fundamental domains \(F_3'\) and \(F_3''\) of the two groups \(\Gamma_3'\), \(\Gamma_3''\) by applying certain modular substitutions. But to reach the shapes of \(F_3'\) and \(F_3''\) shown in \Go{en-fig-1-072}{Fig. 72} and 73 in this way, of course, some permitted modifications might have to be made \NFolio{I}{301}first. If we now also want to reshape our regions \(F_3'\) and \(F_3''\) by bending together the boundary curves assigned to one another, it plainly makes no difference at all whether we start from \Go{en-fig-1-072}{Figures 72}, 73 or from any others that come from them by permitted modifications. For \(F_3'\) and \(F_3''\), then, we could also start straight from the shapes produced by applying the modular substitutions \(T\) and \(S^{-1}\), respectively, to \(F_3\) (\Go{en-f-I-291}{p. 291}). But remember that the effect of these modular substitutions on \(F_3\) can likewise be produced by a continuous reshaping of this region\Fn{In the sense of \Go{en-1-2-4-s2}{§§ 2}--5 in II, 1.}; \emph{so clearly, when we bend together the fundamental domains \(F_3'\) and \(F_3''\) of the subgroups conjugate to \(\Gamma_3\), namely \(\Gamma_3'\), \(\Gamma_3''\), the figures we get cannot differ from Figure \(77\text{c}\) or \(78\) in the general arrangement of their parts, which is the only thing that matters here.}

\Figure{1-079}{Fig.~79.}
The detailed construction we carry out here for \(F_3'\) confirms this. The region shown in \Go{en-fig-1-072}{Fig. 72} is easy to reshape continuously, and at the end we arrive at \Go{en-fig-1-079}{Fig. 79}. Here, besides labeling the vertices, we have added a few corresponding values of \(\omega\) to make it easier to find our way about. In the way its triangles lie in relation to one another, the figure we have made is indeed no different at all from \Go{en-fig-1-077c}{Figure 77c}. If this is not yet sufficiently clear in the plane figures, project \Go{en-fig-1-079}{Fig. 79} stereographically onto the surface of the sphere once more. If we again arrange the projection so that the vertical straight line in \Go{en-fig-1-079}{Fig. 79} becomes a great circle on the sphere, with the three points \(a\), \(b\), \(c\) equally spaced on it, we are indeed led right back to \Go{en-fig-1-078a}{Fig. 78}. One important point to notice here is \emph{that it is now the shaded triangle with vertices \(a\), \(b'\), \(c\) that is assigned to the elementary initial triangle of the \(\omega\) half-plane.} In just the same way we could also get to \Go{en-fig-1-078a}{Fig. 78} from \(F_3''\); but then the initial triangle of the \(\omega\) half-plane is assigned to the third shaded triangle, which lies on the lower hemisphere, not visible in \Go{en-fig-1-078b}{Fig. 78b}.

In the drawings of \Go{en-fig-1-078a}{Figure 78} the irregularity of the \(F_3\) now comes out clearly. Take the vertices of the triangles, for example. Among them are two points equivalent, as we say for short, to \(i\): \(b\) and \(b'\). But they by no means play the same part in \Go{en-fig-1-078a}{Fig. 78}: the first, namely \(b\), is surrounded by four, and the other, \(b'\), by \NFolio{I}{302}two, of the six elementary triangles of \Go{en-fig-1-078a}{Fig. 78}. Then there are two points equivalent to \(i\infty\), namely \(c\) and \(c'\), and here again the first is surrounded by four triangles and the other by only two.

We can also account for the irregularity of our region \(F_3\) as follows: If the system of representatives of \(\Gamma_3\) included a substitution other than the identity that carried \(F_3\) into itself, with the help of permitted modifications if need be, then it would have to be possible to move the surface of the sphere shown in the drawings of \Go{en-fig-1-078a}{Fig. 78}, with its division into six subregions, into itself so that the tessellation came into coincidence with itself. We certainly would not require here that this motion of the sphere into itself be merely a rigid motion, as it is for the dihedrally divided sphere: after all, in constructing the tessellation of the sphere shown in the drawings of \Go{en-fig-1-078a}{Fig. 78}, we paid no attention to any particular metric relations, only to how the triangles lie in relation to one another. So we would have to allow the surface of the sphere in question to stretch or shrink continuously as we move it into itself. We can put this even more abstractly: \emph{The surface of the sphere would have to admit a continuous single-valued correspondence with itself under which its division into six alternately shaded and unshaded triangles would again correspond to itself.} More precisely, since our single-valued correspondence was to come from a modular substitution of the first kind, a shaded triangle would always have to correspond to a shaded triangle, and an unshaded one only to an unshaded one; every vertex of a triangle would always have to be assigned to a vertex of the same kind.

With these points in mind, try now to put the tessellation of the sphere in \Go{en-fig-1-078a}{Fig. 78} into single-valued correspondence with itself. The circle with vertices \(a\), \(b'\), \(c\cdots\) must correspond to itself, and on it the point \(a\) in particular is assigned to itself. The point \(b\) might be assigned either to itself or to \(b'\), but the latter is out of the question: \(b\) is surrounded by four elementary triangles, whereas \(b'\) is surrounded by only two. In the same way we find that all the points \(a\), \(b\), \(b'\), \(c\), \(c'\) must correspond to themselves, which makes the theorem evident: \emph{Our tessellation of the sphere admits only one single-valued correspondence with itself of the intended kind, namely the identity, in which each point corresponds to itself.} And that is indeed what we wanted to show here.

\NFolio{I}{303}\SecHead{\SecMark{1-2-4-s14}{§ 14. The symmetry of the domains F₃. The regular-symmetric domain F₆}}{§ 14.}{The symmetry of the domains \(F_3\). The regular-symmetric domain \(F_6\).}
Although the tessellation of the sphere we have been considering has indeed turned out to be irregular, it still allows a continuous single-valued correspondence with itself in which each shaded triangle corresponds to an unshaded one, and conversely. In fact, we already noticed that our tessellation of the sphere (\Go{en-fig-1-078a}{Fig. 78}) had as a plane of symmetry the plane of the great circle so often mentioned in the preceding section. This is at once evident in the plane figures 77c and 79 as well. Reflecting these figures in their vertical straight lines brings them into coincidence with themselves (with the shading reversed at the same time).

The symmetries we have found in turn have a group-theoretic significance of the first importance. To see it, let us go back, say, to the original form of \(F_3\) (\Go{en-fig-1-071}{Fig. 71}, \Go{en-f-I-289}{p. 289}). When we go back to \Go{en-fig-1-071}{Fig. 71}, the symmetry line we have just found (i.e. the great circle of \Go{en-fig-1-078a}{Fig. 78} we have so often mentioned) breaks up partly into the imaginary \(\omega\)-axis and partly into the two pairs of boundary curves that enclose \Go{en-fig-1-071}{Figure 71}. These lines are circles of the modular tessellation, and we will now interpret the symmetry in question as follows: \emph{Reflection in the circles of the modular tessellation in question carries the fundamental domain \(F_3\) into itself (with the shading reversed and apart from permitted modifications).} In fact, for the reflection \(A\) this is at once evident in the \(\omega\) half-plane too. But for the other reflections \(\overline{V}\) in question we can also see that what we have just claimed is correct by looking directly at \Go{en-fig-1-071}{Fig. 71}. \emph{Conversely, however, the fundamental domain \(F_3\) cannot be symmetric to itself with respect to any of the remaining circles of the modular tessellation that pass through it.}

Now convince yourself, by an argument just like the one in \Go{en-1-2-4-s9}{§ 9}, that the following theorem is correct: If we transform \(F_3\) by the modular substitution \(\overline{V}\) of the second kind, we get from \(F_3\) a fundamental domain for the subgroup conjugate to \(\Gamma_3\) in the extended modular group \(\overline{\Gamma}\), namely \(\overline{V}\Gamma_3\overline{V}^{-1}\). \emph{If it turns out that the fundamental domain found in this way can be carried back into \(F_3\) by permitted modifications, then \(\Gamma_3\) is permutable with \(\overline{V}\).} Applying this theorem to the geometry we have just described gives us the result: \emph{The subgroup \(\Gamma_3\) is permutable with every reflection \(\overline{V}\) with respect to} \NFolio{I}{304}\emph{whose circle of reflection \(F_3\) is symmetric to itself in the sense we have so often used.} In particular, then, we have
\[A\Gamma_3=\Gamma_3A,\quad B\Gamma_3=\Gamma_3B. \tag{1}\]
By contrast, a comparison of \Go{en-fig-1-071}{Fig. 71} and 73 makes it clear at once that we will have
\[C\Gamma_3C=\Gamma_3'';\tag{2}\]
for indeed \(F_3\) goes over into \(F_3''\) when we apply the reflection \(C\).

We have gone into the details here only for \(\Gamma_3\), because the argument goes through in exactly the same way for the other two groups \(\Gamma_3'\), \(\Gamma_3''\). For these latter groups, then, let us be content simply to say how the three generators \(A\), \(B\), \(C\) of \(\overline{\Gamma}\) transform \(\Gamma_3'\) and \(\Gamma_3''\). We can easily read off the following results from the corresponding fundamental domains (\Go{en-fig-1-072}{Fig. 72}, 73):
\[\begin{array}{lll} A\Gamma_3'A=\Gamma_3', & B\Gamma_3'B=\Gamma_3'', & C\Gamma_3'C=\Gamma_3', \\ A\Gamma_3''A=\Gamma_3'', & B\Gamma_3''B=\Gamma_3', & C\Gamma_3''C=\Gamma_3. \end{array} \tag{3}\]
With the familiar expression of the operations \(S\) and \(T\) in terms of \(A\), \(B\), \(C\) (cf. formulas (4) \Go{en-f-I-233}{p. 233}), we recover formulas (2) \Go{en-f-I-291}{p. 291} from this at once\Fn{Notice also that since, for example, \(\Gamma_3\) is permutable with the reflection \(A\), this group can be extended by \(A\) in the sense used earlier. We thus get an extended group \(\overline{\Gamma}_3\), in which, alongside each modular substitution \(V\) of the first kind already contained in \(\Gamma_3\), there is also the operation \(VA\) of the second kind. A fundamental domain for \(\overline{\Gamma}_3\) is then given by either of the two symmetric halves into which the imaginary \(\omega\)-axis divides \(F_3\) (\Go{en-fig-1-071}{Fig. 71}).}.

Finally, the group-theoretic considerations we have just based on the symmetry of the \(F_3\) also apply widely to the group \(\Gamma_6\). For the dihedral tessellation (\Go{en-fig-1-013}{Fig. 13}, \Go{en-f-I-72}{p. 72}) is indeed symmetric to itself with respect to all four of its circles and so is carried into itself by six operations of the second kind as well as by the six dihedral rotations. We conclude at once: \emph{By reflection in any circle of the modular tessellation that passes through it, and hence by every modular substitution of the second kind} (apart from permitted modifications if necessary), \emph{the fundamental domain \(F_6\) is carried into itself.} We want to sum up the distinctive feature of the region \(F_6\) that we have just found \emph{by calling the region \(F_6\), or the arrangement of its twelve elementary triangles, regular-symmetric;} \NFolio{I}{305}\emph{the regular-symmetric tessellation of the dihedron or of the fundamental domain \(F_6\) is then clearly a geometric picture of the fact that \(\Gamma_6\) is normal in the extended modular group \(\overline{\Gamma}\)}\Fn{So \(\Gamma_6\) can in fact be extended by any operation of the second kind. But for a reason that is easy to see, we already reach all the possible extended groups \(\overline{\Gamma}_6\) here by combining \(\Gamma_6\) in turn with the six operations of the second kind \(A\), \(V_1A\), \(V_2A\), \(\cdots\), \(V_5A\), where \(V_1\), \(V_2\), \(\cdots\) have the meaning given in \Go{en-1-2-4-s6}{§ 6} (\Go{en-f-I-282}{p. 282}). The group \(\overline{\Gamma}_6\) that comes from extension by \(A\) is the \(\overline{\Gamma}'\) considered in detail at the beginning of the chapter.}.

Two further theorems seem self-evident; we mention them here only because we will come back to them later under more general assumptions: \emph{Once it is known that \(F_6\) is symmetric with respect to the three symmetry circles belonging to the reflections \(A\), \(B\), \(C\), it already follows that \(F_6\) is regular in the sense of} \Go{en-1-2-4-s12}{§ 12} (\Go{en-f-I-297}{p. 297}) \emph{and, in all the circles of the modular tessellation} (always apart from permitted modifications), \emph{symmetric as well;} for \(A\), \(B\), \(C\) were generators of \(\overline{\Gamma}\). On the other hand: \emph{As soon as we see that \(F_6\) is regular and symmetric in one circle of the modular tessellation, it already follows that \(F_6\) is symmetric in all the other circles of this tessellation.}

We have now used the subgroups \(\Gamma_3\) and \(\Gamma_6\) to explain in detail all the definitions that will now form the basis for setting out a general theory of the subgroups of the modular group. But as we move on in the next chapter to this very general investigation, we must always keep our \(\Gamma_3\) and \(\Gamma_6\) in mind as useful particular examples.

\SecHead{\SecMark{1-2-4-s15}{§ 15. Preliminary remarks on the function-theoretic significance of the subgroup Γ₆}}{§ 15.}{Preliminary remarks on the function-theoretic significance of the subgroup \(\Gamma_6\).}
We take this opportunity to point out the relation of our subgroup \(\Gamma_6\) to certain function-theoretic theorems in the third chapter of the first part. The relation is so plain to see that bringing it up hardly interrupts our present line of thought. There (\Go{en-f-I-101}{p. 101}) we met a function,
\[\omega(\lambda)=s(0, 0, 0; \lambda),\tag{1}\]
that mapped the half-plane of \(\lambda\) onto a circular-arc triangle \NFolio{I}{306}in the \(\omega\)-plane with all its angles vanishing. How this circular-arc triangle, whose vertices were the images of the points
\[\lambda=0, 1, \infty,\]
was oriented in the \(\omega\)-plane was left open above (\Go{en-f-I-111}{p. 111}, 112). Let us add a few details here, though even now they are to be only preliminary, since we will go into matters of this kind in detail only in the following part.

Recall first that a single elementary triangle of the modular tessellation is a conformal image of the upper or lower \(J\) half-plane. So \(J(\omega)\) always takes real values on the circles of the modular tessellation, and \Go{en-fig-1-036}{Fig. 36} (\Go{en-f-I-113}{p. 113}) shows that on the circles of the one kind (each made up of two sides of triangles) \(J\) is always positive and \(\geqq 1\), while the other real values of \(J\) occur on the circles of the other kind.

Now bring in equation (5) \Go{en-f-I-15}{p. 15} relating \(\lambda\) and \(J\), or better still go straight to \Go{en-fig-1-012}{Fig. 12} (\Go{en-f-I-70}{p. 70}), which makes that equation visible. We can read off from this figure that a real \(\lambda\) gives a positive real \(J\geqq 1\) and, conversely, that for such a \(J\), \(\lambda\) is always real too. This gives us the theorem: On the circles of the triangle tessellation belonging to \(\Gamma_6\) (\Go{en-fig-1-066}{Fig. 66}, \Go{en-f-I-273}{p. 273}), a tessellation made up of just the circles of that one kind in the modular tessellation, \(\lambda(\omega)\) will always be real; conversely, no other points \(\omega\) will give real values \(\lambda(\omega)\). Hence the result: \emph{A suitable initial branch of the function \(\omega(\lambda)\) maps one half-plane of \(\lambda\) onto the circular-arc triangle we called \(1\) above in connection with \(\overline{\Gamma}_6\)} (\Go{en-f-I-273}{p. 273}), \emph{while the circular-arc quadrilateral we called \(1\) in connection with \(\Gamma_6\)} (\Go{en-fig-1-067}{Fig. 67}, \Go{en-f-I-276}{p. 276}) \emph{is the conformal image of the whole \(\lambda\)-plane under that branch.}

It was for this reason that we also came to the dihedral tessellation of the \(\lambda\)-plane when we deformed the fundamental domain \(F_6\) of \(\Gamma_6\) by bending together its boundary curves assigned to one another (\Go{en-f-I-294}{p. 294}). For, as we saw earlier, the plane of \(\lambda\) is divided dihedrally precisely by its relation to the \(J\)-plane. The finite group \(G_6\), which we have spoken of so often above, finds its analytic expression in the six linear substitutions of \(\lambda\) that transform the relation between \(\lambda\) and \(J\) into itself. These linear substitutions were as follows (cf. \Go{en-f-I-15}{p. 15}):
\[\begin{array}{lll} \lambda'=\lambda, & \lambda'=\frac{\lambda-1}{\lambda}, & \lambda'=\frac{1}{1-\lambda}, \\ \lambda'=1-\lambda, & \lambda'=\frac{1}{\lambda}, & \lambda'=\frac{\lambda}{\lambda-1}. \end{array}\]
\NFolio{I}{307}We note that in just this order they correspond to the substitutions denoted above by \(V_0\), \(V_1\), \(\cdots\), \(V_5\) in (3), \Go{en-f-I-281}{p. 281}.

Let that be enough on these matters for now. As we have already noted, their definitive treatment is reserved for the following part. These considerations show (as will later be true of the whole discussion in the present second part) \emph{that the considerations in the chapter we have now brought to a close, and in particular the figures we have given there, have not only a group-theoretic significance but also a function-theoretic one.}

\clearpage
\UnitStart{1-2-5}{3}{II, 5. General approach to treating the subgroups of the modular group}{4}
\NFolio{I}{308}\ChapNo{Chapter 5.}\ChapTitle{General approach to treating the subgroups of the modular group.}
This chapter is meant to show that the concepts that have just guided us in treating the group \(\Gamma_6\) remain useful for all the subgroups of the modular group. In this chapter we take any one such subgroup as given and will work with certain group-theoretic theorems about it and, above all, with a fundamental domain for it. Let us say at the outset that we are concerned at first only with modular substitutions of the first kind, and thus with subgroups of \(\Gamma\); extensions by modular substitutions of the second kind will, of course, come up again here and there in the course of the chapter. All the arguments we will make have their model in what we did in the preceding chapter; whenever the reader runs into difficulties, then, they will do well to return to the fuller explanations in that chapter.

There is hardly any need to stress separately the importance of what we do in this chapter, and for that matter in the next, for the whole theory of elliptic modular functions. Together with the function-theoretic considerations of the following part, which follow directly on from them, they form the very foundation of that theory\Fn{Cf. once again the papers by Klein in vol. 14 of Math. Annalen (1878) cited below the text on \Go{en-f-I-142}{p. 142}, and then especially his note: \emph{Zur Theorie der elliptischen Modulfunctionen,} in the Münchener Berichte for Dec. 1879 (Math. Annalen vol. 17, p. 62). The guiding ideas for what we do in the text are sketched there.}.

\SecHead{\SecMark{1-2-5-s1}{§ 1. Index and system of representatives of a given subgroup}}{§ 1.}{Index and system of representatives of a given subgroup.}
Suppose some investigation has revealed the existence of a subgroup \(\Gamma'\) of the modular group \(\Gamma\). For \(\Gamma'\) we want first to generalize \NFolio{I}{309}the investigation carried out for \(\Gamma_6\) in \Go{en-1-2-4-s6}{§ 6} of the preceding chapter. The group \(\Gamma'\), which we take to be noncyclic, is of infinite order\Fn{In fact, there are no noncyclic subgroups of finite order in the modular group. If there were, then according to “Ikos.” p. 116 ff. they would have to have the structure of one of the groups that occur in the theory of regular solids. But since the modular group has cyclic subgroups only of orders two and three, its noncyclic subgroups of finite order could at most be of dihedral or tetrahedral type. It is easy to show directly, however, that no such subgroups can be built up from modular substitutions of the first kind.}; let us imagine its infinitely many substitutions labeled in some order as
\[v_0=1, \quad v_1, \quad v_2, \cdots.\]
Now let \(V_1\) be an operation of the whole group that does not also belong to the subgroup \(\Gamma'\). As in elementary group theory, we show that the substitutions listed in the two rows
\[\begin{array}{lllll} 1, & v_1, & v_2, & v_3, & \cdots \\ V_1, & v_1V_1, & v_2V_1, & v_3V_1, & \cdots\end{array}\]
are all distinct. If there is another modular substitution of the first kind \(V_2\) that occurs in neither of the two rows we have written down, then it brings with it, as new substitutions of the group \(\Gamma\), all the infinitely many substitutions \(v_kV_2\), which we put in a further row below the two already set out. If there is still another new modular substitution of the first kind \(V_3\), we add it and all the substitutions \(v_kV_3\) in another row and continue in the obvious way according to this rule.

Now we distinguish two cases. Our subgroup \(\Gamma'\) may be such that, however many more rows we add according to the given rule, there are still modular substitutions left in the whole group \(\Gamma\) that have not been assigned a place and so give rise to new rows. On the other hand, it may be that all the operations of the group \(\Gamma\) can be fitted into a finite number of rows, say \(\mu\):
\[\begin{array}{llll} 1, & v_1, & v_2, & \cdots \\ V_1, & v_1V_1, & v_2V_1, & \cdots \\ V_2, & v_1V_2, & v_2V_2, & \cdots \\ \hdotsfor{4} \\ V_{\mu-1}, & v_1V_{\mu-1}, & v_2V_{\mu-1}, & \cdots.\end{array} \tag{1}\]
\NFolio{I}{310}In the table we have set up, each operation of the group \(\Gamma\) now appears just once.

We will meet a great variety of examples of both kinds of subgroups later on. For now, though, let us settle our definitions by working with subgroups of the latter kind, for which the operations of the whole group \(\Gamma\) can be arranged in the \emph{finite} number of \(\mu\) rows (1). Elementary considerations show that this number of rows is determined solely by the given group \(\Gamma'\) and does not also depend on the choice of substitutions \(V_1\), \(V_2\), \(\cdots\). We must therefore regard this number as an attribute of the group \(\Gamma'\) \emph{and call it the index of the subgroup \(\Gamma'\) in the whole group \(\Gamma\).} As we did above, let us now make it a rule to include the index \(\mu\) in the notation for the subgroup under consideration, writing \(\Gamma_\mu\) instead of \(\Gamma'\)\Fn{It is only for completeness that we have briefly sketched again here the elementary group-theoretic discussion on \Go{en-f-I-140}{p. 140} of the first part.}.

Any row of table (1) for the subgroup \(\Gamma_\mu\) can be identified uniquely by specifying a single one of its substitutions. Thus, by picking a substitution at will from each row of (1), we get \emph{what we will call a system of representatives for the subgroup \(\Gamma_\mu\) in the whole group \(\Gamma\).} One such system of representatives, for example, consists of the \(\mu\) substitutions 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) that make up the first column of table (1). If the subgroup we are considering has no finite index \(\mu\), then of course the number of substitutions forming a system of representatives will be infinite as well.

\SecHead{\SecMark{1-2-5-s2}{§ 2. Constructing a fundamental domain Fμ for the given subgroup Γμ}}{§ 2.}{Constructing a fundamental domain \(F_\mu\) for the given subgroup \(\Gamma_\mu\).}
We now bring the modular tessellation back into the discussion.

Let \(\Gamma_\mu\) be a subgroup of finite index \(\mu\) in the modular group. If two points \(\omega\), or two double triangles of the modular tessellation, are equivalent under this subgroup, so that they are carried into each other by a substitution \(v_k\) of the subgroup, we simply call them “relatively equivalent.” The following argument, which in principle is the same as the one in the preceding section, will give us a \emph{fundamental domain} for \(\Gamma_\mu\) and will, moreover, give \NFolio{I}{311}it to us at once in a convenient form. Just as in the preceding chapter the fundamental domain \(F_6\) of \(\Gamma_6\) could be built up from six double triangles \emph{assigned to the six substitutions of a system of representatives,} so now, to say at once what we will find, the fundamental domain of \(\Gamma_\mu\), which we will denote by \(F_\mu\), will consist of \(\mu\) double triangles whose corresponding substitutions \(V\) form a system of representatives for \(\Gamma_\mu\). And just as \(F_6\) was a \emph{domain connected throughout,} so too, if suitably constructed, \(F_\mu\) will consist of a single piece.

In any event, \(F_\mu\) is to contain the double triangle 1. Starting from it, we will now construct the whole region \(F_\mu\) by adding new double triangles one after another according to a certain rule. The double triangle 1 is surrounded by a ring of other double triangles of the modular tessellation, which in any case are not all relatively equivalent to 1\Fn{Otherwise \(\Gamma_\mu\) would contain the substitutions \(S\) and \(T\) and would be identical with the whole group \(\Gamma\).}. Let us choose one of them, which for the sake of generality we will call \(V_1'\), and join it to 1 to form a complex of two double triangles. From the ring of double triangles now surrounding this complex, we choose a third that is relatively equivalent neither to 1 nor to \(V_1'\), and attach it (if such a triangle can be found in this ring at all) to the first two triangles 1, \(V_1'\), with which it now forms a connected complex of three double triangles. We go on in this way for as long as we can, each time attaching to the connected complex we have reached a neighboring double triangle that is not already relatively equivalent to a double triangle in the complex we have built.

But this process must soon come to an end: after all, for our subgroup of index \(\mu\) we can find at most \(\mu\) double triangles in all, no two of which are relatively equivalent. Once we have joined \(\mu_0\leqq\mu\) double triangles into a connected complex in the way described, every double triangle \(D_a\) just outside and adjacent to it will thus be relatively equivalent to a double triangle \(D_i\) in the complex. Notice, then, that \(D_i\) must lie right on the boundary of the complex. For one of the double triangles adjacent to \(D_a\) belongs to the complex, yet is relatively equivalent to a triangle adjacent to \(D_i\) that for this very reason \NFolio{I}{312}cannot belong to the complex. In this way \(D_i\) supplies one of its sides as a boundary curve of the complex, relatively equivalent to another boundary curve supplied by \(D_a\). \emph{Thus the boundary curves of the triangle complex are assigned to each other in pairs as relatively equivalent.} We will now define the region covered by our triangles more precisely by \emph{including in the complex only the points of one of the two boundary curves assigned to each other in this way.}

This theorem now makes it very easy to see \emph{that in the complex of double triangles we have constructed we already have a full fundamental domain for the subgroup \(\Gamma_\mu\).}

Indeed, first of all, no two relatively equivalent points can lie in it. Two such points would have to lie in corresponding positions in two double triangles, which would then clearly be relatively equivalent throughout. Now if our two points did not lie right on the boundary of the triangle complex, these two double triangles, once recognized as relatively equivalent, would both have to belong to the complex; but that is ruled out by the way we built it up. The points on the boundary of the complex will, of course, always be relatively equivalent in pairs; but on that score we have already made the necessary stipulation.

Next, for an arbitrary point \(\omega\) in the upper half-plane, we will be able to find a relatively equivalent point in the interior of the complex we have been discussing. Draw a line from an arbitrary point \(\omega_0\) of the complex to the chosen point \(\omega\), keeping it entirely within the upper half-plane, and follow it from \(\omega_0\). An initial stretch of our line lies in the complex, but at a certain point we cross its boundary and then pass through the outer triangle \(D_a\), right next to the boundary. This triangle, however, is relatively equivalent to a triangle \(D_i\) of the complex, and so for the next part of our path we can find a relatively equivalent path that first passes through that triangle \(D_i\) and then through a succession of other triangles of the modular tessellation. If we picture ourselves following two relatively equivalent paths at once in this way, the latter path, which at first runs in the interior of the complex, will soon cross its boundary again at a new point, and now enter \(D_a'\). If, in turn, \(D_a'\) is relatively equivalent to \(D_i'\), then we repeat this return to the interior of the complex for the next stretch of the path leading to \(\omega\), and so on.

\NFolio{I}{313}It is easy to see how this argument ends. Our original path from \(\omega_0\) to \(\omega\) passes through only finitely many triangles, since it was to run entirely within the upper half-plane. It thus carries over to only finitely many lines that cross the complex, each relatively equivalent, in the way described, to a piece of the path. The last of these will end at a point \(\omega'\) of the complex just as the endpoint \(\omega\) of the path is reached outside. The former endpoint \(\omega'\) is thus indeed a point in the interior of the triangle complex that is relatively equivalent to \(\omega\).

\emph{This completes the proof we set out to give.}

It is now easy to see after the fact that the number \(\mu_0\) we have just assigned to the double triangles of our complex must agree exactly with the index \(\mu\) of the subgroup \(\Gamma_\mu\). Indeed, for any double triangle we choose in the modular tessellation, \(F_\mu\) must contain one relatively equivalent to it. But the substitutions belonging to relatively equivalent double triangles stand in the same row of table (1) \Go{en-f-I-309}{p. 309}. We see, then, that \(\mu_0\) cannot be less than \(\mu\), which together with \(\mu_0\leqq\mu\) does indeed give \(\mu_0=\mu\). --- We can simply take the \(\mu\) substitutions whose triangles make up the fundamental domain we have constructed, just as above for \(\Gamma_6\), as our system of representatives for \(\Gamma_\mu\).

In shape, the fundamental domain \(F_\mu\) we have arrived at is a \emph{simply connected circular-arc polygon} with its sides assigned to each other in pairs. We will therefore also very often call it a \emph{fundamental polygon} (cf. Math. Ann. vol. 14, p. 133). There is, moreover, a great deal of freedom in the shape of our region \(F_\mu\). We could always cut out arbitrary pieces along the boundary of the region and attach them instead, by the substitutions in question, at the corresponding relatively equivalent places on the boundary. The two banks of the cut that freed the piece from \(F_\mu\) then give two boundary curves assigned to each other in the new form of the domain. As above, we will call this move a \emph{“permitted modification”} of the fundamental domain \(F_\mu\), and we will use it often in what follows. But we will always cut off only one or more \emph{whole} elementary triangles, so that after the modification \(F_\mu\) is once again bounded by certain circles of the modular tessellation.

\NFolio{I}{314}Finally, let us point out that the arguments of this section remain valid without exception for a subgroup of infinite index as well, as we can easily check by retracing our steps. In that case, of course, we get as our fundamental domain \(F_\infty\) a simply connected circular-arc polygon with infinitely many sides, but otherwise all the remarks we have just made for finite \(\mu\) apply to it.

\SecHead{\SecMark{1-2-5-s3}{§ 3. Covering the ω half-plane with polygons corresponding to the subgroup Γμ. Generating Γμ}}{§ 3.}{Covering the \(\omega\) half-plane with polygons corresponding to the subgroup \(\Gamma_\mu\). Generating \(\Gamma_\mu\).}
Suppose that for some given subgroup \(\Gamma_\mu\) a fundamental polygon \(F_\mu\) has been constructed as described above. It therefore consists of a simply connected complex of \(2\mu\) elementary triangles, or of infinitely many, according as we are dealing with a subgroup of finite or infinite index. Any substitution \(v_k\) of the subgroup \(\Gamma_\mu\) carries \(F_\mu\) into a new polygon, which we will call \(F_\mu^{(k)}\). Imagine drawing in the \(\omega\) half-plane, for all the substitutions of the subgroup \(\Gamma_\mu\), all the corresponding polygons \(F_\mu^{(0)}=F_\mu\), \(F_\mu^{(1)}\), \(F_\mu^{(2)}\), \(\cdots\). The situation we met above for the whole group \(\Gamma\) and for \(\Gamma_6\) now occurs in full generality. Since \(F_\mu\) is a fundamental domain for \(\Gamma_\mu\), we again draw an immediate consequence from the definition of a fundamental domain: \emph{Taken together, these polygons \(F_\mu^{(k)}\) will cover the half-plane completely without any two of them overlapping anywhere. Instead, they will fit neatly against one another everywhere, without ever colliding.}

As before, let us name each polygon after the substitution \(v_k\) that carries \(F_\mu\) into it, calling the polygon itself \(v_k\). We now want to look at the ring of polygons that surrounds the first one, 1 or \(F_\mu\), on all sides. Let the number of these polygons be \(m\). Then \(m\) will always be finite for subgroups of finite index, and in general will be infinite for those of infinite index. Let us designate the operations of the subgroup corresponding to these \(m\) polygons by \(v_1\), \(v_2\), \(\cdots\), \(v_m\) and put them first in our list of the substitutions of \(\Gamma_\mu\), after the identity \(v_0=1\). Now the polygon \(v_i=F_\mu^{(i)}\) shares a boundary curve with the fundamental polygon \NFolio{I}{315}\(1=F_\mu\). The substitution \(v_i\) will accordingly carry a certain other boundary curve of \(F_\mu\) into the one just mentioned, so the two must be relatively equivalent. Thus we see: \emph{The \(m\) substitutions \(v_1\), \(v_2\), \(\cdots\), \(v_m\) are the ones that establish the relative equivalence of the boundary curves of \(F_\mu\) assigned to each other in pairs. And along with each substitution \(v_i\), these \(m\) substitutions always include its inverse \(v_i^{-1}=v_k\).}

Now if \(v\) is any one of the polygons with which we have covered the \(\omega\) half-plane, it too is surrounded by \(m\) more polygons. We find their names just as we did above at the corresponding point for \(\Gamma_6\): they are plainly \(vv_1\), \(vv_2\), \(\cdots\), \(vv_m\). If, then, we start from polygon 1 and keep moving to neighboring polygons, all the names we reach can be written in the form \(v_{i_1}v_{i_2}v_{i_3}\cdots\), with \(i_1\), \(i_2\), \(i_3\), \(\cdots\) each drawn from the sequence 1, 2, 3, \(\cdots\), \(m\). But by moving to neighboring polygons we can reach \emph{every} polygon there is. Thus we get the theorem \emph{that every operation of the subgroup \(\Gamma_\mu\) can be expressed as a composition of the \(m\) operations \(v_1\), \(v_2\), \(\cdots\), \(v_m\). These \(m\) substitutions thus form a system of generators for the subgroup \(\Gamma_\mu\).} As we see at once here, the number \(m\) of these generators is itself always \emph{finite} for subgroups of finite index\Fn{If we wanted to apply strictly the rule that whenever a substitution is given, its inverse counts as given too, we could plainly reduce the system of generators \(v_1\), \(v_2\), \(\cdots\), \(v_m\) still further.}, but for subgroups of infinite index it is \emph{in general itself infinite}\Fn{Indeed, this last assertion needs a qualification. If, for example, as a makeshift illustration of the case \(\mu=\infty\), we take a \emph{cyclic} subgroup of the modular group, then for this subgroup \(m\) is as small as 2.}.

\SecHead{\SecMark{1-2-5-s4}{§ 4. Transformation of subgroups. Conjugate and normal subgroups}}{§ 4.}{Transformation of subgroups. Conjugate and normal subgroups.}
The discussion in the preceding chapter about transforming the subgroups \(\Gamma_3\) and \(\Gamma_6\), and the conclusions we drew from it, also carry over directly to the general case. If we transform the substitutions \(v_k\) of a given subgroup \(\Gamma_\mu\) by an arbitrarily chosen modular substitution \(V\) of the first kind and write
\[v_k'=V^{-1}v_kV,\]
\NFolio{I}{316}the substitutions \(v_k'\) again form a subgroup, which we may call \(\Gamma_\mu'\). Under the correspondence assigning \(v_k'\) to \(v_k\), it is holohedrically isomorphic to \(\Gamma_\mu\). We say that \(\Gamma_\mu'\) \emph{comes from \(\Gamma_\mu\) by transformation with \(V\):}
\[\Gamma_\mu'=V^{-1}\Gamma_\mu V, \tag{1}\]
\emph{and call \(\Gamma_\mu'\) and \(\Gamma_\mu\) conjugate within the whole group \(\Gamma\).}

If \(v_k\) is a substitution of the subgroup \(\Gamma_\mu\), then \(v_k^{-1}\Gamma_\mu v_k=\Gamma_\mu\), since \(\Gamma_\mu\) is a group. It further follows that
\[(v_kV_i)^{-1}\Gamma_\mu(v_kV_i)=V_i^{-1}v_k^{-1}\Gamma_\mu v_kV_i=V_i^{-1}\Gamma_\mu V_i,\]
where \(V_i\) is any of the \(\mu\) representatives we have chosen for the subgroup \(\Gamma_\mu\). Thus we get all the subgroups conjugate to \(\Gamma_\mu\) just by using the \(\mu\) substitutions in the corresponding system of representatives to transform \(\Gamma_\mu\). \emph{Accordingly, the number \(\nu\) of distinct subgroups conjugate to \(\Gamma_\mu\) (always counting \(\Gamma_\mu\) itself as one of them) is less than or equal to \(\mu\)}\Fn{A substantially stronger version of this theorem follows below in \Go{en-1-2-5-s8}{§ 8}, \Go{en-f-I-326}{p. 326}.}; we will denote them by \(\Gamma_\mu\), \(\Gamma_\mu'\), \(\cdots\), \(\Gamma_\mu^{(\nu-1)}\).

In the extreme case, a subgroup may be conjugate only to itself. Then every modular substitution of the first kind transforms it into itself. We can also say that every modular substitution of the first kind is permutable with the subgroup \(\Gamma_\mu\), since in this case we can indeed put (1) in the form
\[V\Gamma_\mu=\Gamma_\mu V.\]
\emph{Subgroups \(\Gamma_\mu\) of this kind are called normal in the whole group \(\Gamma\).} They will soon take on a privileged position. To recognize a subgroup \(\Gamma_\mu\) as normal in the whole group, it is of course enough to show that \(S\) and \(T\) are permutable with it.

We will now go on to allow transformations by modular substitutions of the second kind as well as by those of the first kind.

To recapitulate briefly, every modular substitution of the second kind can be put in the form \(v_kV_iA\), where \(v_k\) and \(V_i\) retain their previous meanings. Plainly, then, we can arrange all the operations of the extended modular group \(\overline{\Gamma}\) according to \(\Gamma_\mu\) in a table of \(2\mu\) rows. Its first half is just table (1), \Go{en-f-I-309}{p. 309}, while the substitutions in the last \(\mu\) rows arise from that table (1) simply by composing each substitution \(v_kV_i\) in it with \(A\) to make \(v_kV_iA\). We will say that \(\Gamma_\mu\) \emph{is contained in} \NFolio{I}{317}\emph{\(\overline{\Gamma}\) as a subgroup of index \(2\mu\), choosing as a convenient system of representatives the \(2\mu\) operations \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\), \(A\), \(V_1A\), \(\cdots\), \(V_{\mu-1}A\).}

We will now plainly get all the subgroups conjugate to \(\Gamma_\mu\) in the extended modular group simply by transforming \(\Gamma_\mu\) by the operations of the system of representatives we have just chosen. First we get back the \(\nu\) groups \(\Gamma_\mu\), \(\Gamma_\mu'\), \(\cdots\), \(\Gamma_\mu^{(\nu-1)}\) already conjugate to \(\Gamma_\mu\) in \(\Gamma\). Then we still have to transform each of them by \(A\), so that we have in
\[\begin{array}{llll} \Gamma_\mu, & \Gamma_\mu', & \cdots, & \Gamma_\mu^{(\nu-1)}, \\ A\Gamma_\mu A, & A\Gamma_\mu'A, & \cdots, & A\Gamma_\mu^{(\nu-1)}A\end{array} \tag{2}\]
all the subgroups conjugate to \(\Gamma_\mu\) in \(\overline{\Gamma}\).

Here we have to distinguish two possibilities. An elementary consideration shows that the second row of (2) contains \(\nu\) distinct subgroups that are likewise already conjugate to one another in the original group \(\Gamma\). Either none of these groups is among the \(\nu\) groups in the first row of (2), or the two rows, apart from their order, list the very same \(\nu\) subgroups (the latter is what happens for the groups \(\Gamma_3\) of the preceding chapter). \emph{In the first of these two cases, \(\Gamma_\mu\) is one of \(2\nu\) conjugate subgroups in \(\overline{\Gamma}\). We then have, corresponding to the two rows \((2)\), two systems, each of \(\nu\) subgroups conjugate in the original group \(\Gamma\). These two systems are not yet conjugate in \(\Gamma\), but become so in the extended group \(\overline{\Gamma}\). In the second case, even in the extended group \(\overline{\Gamma}\), \(\Gamma_\mu\) is conjugate only to those \(\nu\) subgroups that were already conjugate to it in the original group \(\Gamma\).}

We notice further at once that in the first of the two cases just distinguished, \(\Gamma_\mu\) is not permutable with a single operation of the second kind (and the same holds at once for all the other subgroups in (2)). \emph{So now it is \Sp{not} possible to extend \(\Gamma_\mu\) by an operation of the second kind.} In the latter case, however, \(A\Gamma_\mu A\) is a subgroup already conjugate to \(\Gamma_\mu\) in \(\Gamma\), say \(V_i^{-1}\Gamma_\mu V_i\). From \(A\Gamma_\mu A=V_i^{-1}\Gamma_\mu V_i\) we then conclude \emph{that \(\Gamma_\mu\) is now permutable with the operation \(\overline{V}=V_iA\) of the second kind and so forms an extended group \(\overline{\Gamma}_\mu\) when combined with it.} Here, instead of the extensions by reflections that alone came into play before, \NFolio{I}{318}we had to consider, more generally, extensions by operations of the second kind. We return to that more special case whenever the extended group \(\overline{\Gamma}_\mu\) contains at least one reflection. For clearly \(\Gamma_\mu\) would be permutable with that reflection and, combined with it, would give the very \(\overline{\Gamma}_\mu\) we are considering. At first sight, of course, the existence of groups \(\overline{\Gamma}_\mu\) that do not contain a single reflection does not seem to be ruled out. As it is, not a single example of such a group \(\overline{\Gamma}_\mu\) is known, and in fact from here on we will again consider only extensions by reflections\Fn{The extended groups \(\overline{\Gamma}\) and \(\overline{\Gamma}_6\) not only contained infinitely many reflections themselves, but could be generated \emph{solely} by reflections. This had the important consequence that the shape of the fundamental domains of those groups was fixed from the outset. As a closer investigation shows, the groups \(\overline{\Gamma}_\mu\) we will consider later can in general no longer be generated solely by reflections. Thus the fundamental domains of these groups \(\overline{\Gamma}_\mu\) lose the advantage of having a definite shape.}.

Finally, let us single out here again the particularly important special case \(\nu=1\). We then have a subgroup \(\Gamma_\mu\) normal in the original group \(\Gamma\), \emph{which is now plainly either normal in the extended group \(\overline{\Gamma}\) as well or one of two conjugate subgroups in that group, the other being given by \(A\Gamma_\mu A\).} Lastly, let us note the theorem that is clear at once: if a given subgroup \(\Gamma_\mu\) is permutable with the reflections \(A\), \(B\), \(C\), then it is normal in the extended modular group.

\SecHead{\SecMark{1-2-5-s5}{§ 5. On the fundamental polygons of conjugate and normal subgroups}}{§ 5.}{On the fundamental polygons of conjugate and normal subgroups.}
For a given subgroup \(\Gamma_\mu\) of finite or infinite index \(\mu\), suppose we have constructed, in the way explained earlier, a fundamental polygon \(F_\mu\) consisting of the \(\mu\) double triangles 1, \(V_1\), \(V_2\), \(\ldots\), \(V_{\mu-1}\). Let us now apply to \(F_\mu\) the modular substitution \(V_i^{-1}\) of the first kind, which moves the double triangle \(V_i\) of the fundamental polygon \(F_\mu\) to the initial triangle 1. Let the region that comes from \(F_\mu\) in this way be called \(F_\mu^{(i)}\). The correspondence of the boundary curves of \(F_\mu\) is to remain unchanged under this transformation. That is, in \(F_\mu^{(i)}\) two boundary curves are to be assigned to each other whenever, in their original position as boundary curves of \(F_\mu\), they were already assigned to each other. If two of these latter curves are \(K'\) and \(K\), then we had \NFolio{I}{319}\[K'=v_k(K), \tag{1}\]
where \(k\), keeping the notation of \Go{en-1-2-5-s3}{§ 3}, is a number from the sequence 1, 2, \(\cdots\), \(m\). Now let the substitution \(V_i^{-1}\) carry \(K\) into \(K_1=V_i^{-1}(K)\) and \(K'\) into \(K_1'=V_i^{-1}(K')\). For the relation between \(K_1'\) and \(K_1\), (1) then gives
\[K_1'=V_i^{-1}v_kV_i(K_1),\]
so that \(V_i^{-1}v_kV_i\), \((k=1,\penalty300  2,\penalty300  \cdots,\penalty300  m)\), are the substitutions that carry the boundary curves of \(F_\mu^{(i)}\) assigned to each other into one another. But these are just the generators of the subgroup conjugate to \(\Gamma_\mu\) given by
\[\Gamma_\mu'=V_i^{-1}\Gamma_\mu V_i,\]
so \(F_\mu^{(i)}\) will be a fundamental domain for this \(\Gamma_\mu'\). \emph{By applying the \(\mu\) substitutions \(V_i^{-1}\) to the polygon \(F_\mu\) of the subgroup \(\Gamma_\mu\), we get the polygons of all the subgroups conjugate to \(\Gamma_\mu\) in the group \(\Gamma\).}

If the subgroup \(\Gamma_\mu\) is transformed into itself by \(V_i^{-1}\), this must show up in the shape of the fundamental domain \(F_\mu\): it must be possible to carry \(F_\mu^{(i)}\) into \(F_\mu\) by a permitted modification. \emph{The fundamental polygon \(F_\mu\) of a normal subgroup \(\Gamma_\mu\) of \(\Gamma\) must accordingly, apart from permitted modifications, be transformed into itself by \Sp{all} \(\mu\) substitutions \(V_i^{-1}\), and thus by every modular substitution of the first kind. We will call a fundamental polygon of this kind \Sp{regular}}\Fn{Further details about regularity follow below in \Go{en-1-2-5-s10}{§ 10}, \Go{en-f-I-333}{p. 333} ff., where we also give the relevant references.}. To recognize a fundamental polygon as regular, it is enough that it be transformed into itself (apart from permitted modifications) by the two substitutions \(S\) and \(T\)\Fn{For the typical shape of such a regular fundamental polygon we must refer to the examples to come.}.

Things are much the same when a subgroup \(\Gamma_\mu\) is transformed by an operation of the second kind. If, for example, we use the reflection \(\overline{V}\) to pass to the group \(\Gamma_\mu'=\overline{V}\Gamma_\mu\overline{V}\) conjugate to \(\Gamma_\mu\) in \(\overline{\Gamma}\), we will construct a fundamental domain for it from the polygon \(F_\mu\) belonging to \(\Gamma_\mu\) by reflecting the polygon in the symmetry circle of \(\overline{V}\). Of course we then have to reverse the shading of the elementary triangles and assign two boundary curves of the new region to each other whenever, before we applied \(\overline{V}\), they were assigned to each other as \NFolio{I}{320}edges of the original \(F_\mu\). In particular, we get the theorem: \emph{A subgroup \(\Gamma_\mu\) can be extended by the reflection \(\overline{V}\) on condition that the polygon \(F_\mu\) of \(\Gamma_\mu\) is carried into itself by the reflection \(\overline{V}\), apart from permitted modifications.} In that case we will call \(F_\mu\) \emph{symmetric with itself about the circle of reflection of \(\overline{V}\).} If in particular \(\overline{V}=A\), the elementary triangles of \(F_\mu\) can thus be arranged so that the shape of \(F_\mu\) is symmetric in the ordinary sense about the imaginary axis of the \(\omega\) plane. One of the two halves of \(F_\mu\) cut apart by this axis then forms a fundamental domain for the subgroup \(\overline{\Gamma}_\mu\) that comes from extending \(\Gamma_\mu\) by \(A\). Which boundary points are to be included in this region, and how its boundary curves are to be assigned to each other in pairs, can easily be decided in each case from the shape of the region \(F_\mu\).

If \(\Gamma_\mu\) is normal not only in \(\Gamma\) but even in the extended modular group \(\overline{\Gamma}\), then \(F_\mu\), apart from permitted modifications, is symmetric with itself about \emph{all} the circles that pass through this region. \emph{We will call a fundamental polygon of this kind regular-symmetric, since it will indeed always be regular in the sense given above as well.} To recognize a polygon \(F_\mu\) as regular-symmetric, it is enough to check that it is symmetric about the circles of reflection of the three operations \(A\), \(B\), \(C\)\Fn{For further details on the symmetry of the fundamental polygons, cf. also below, in \Go{en-1-2-5-s10}{§ 10} and 11, \Go{en-f-I-333}{p. 333} ff.}.

\SecHead{\SecMark{1-2-5-s6}{§ 6. On the finite groups Gμ and G₂μ corresponding to a normal subgroup Γμ}}{§ 6.}{On the finite groups \(G_\mu\) and \(G_{2\mu}\) corresponding to a normal subgroup \(\Gamma_\mu\).}
What we did in \Go{en-1-2-4-s8}{§ 8} of the preceding chapter for the normal subgroup \(\Gamma_6\) now carries over almost word for word to the general case of a normal subgroup \(\Gamma_\mu\) of finite or infinite index \(\mu\). Take table (1) \Go{en-f-I-309}{p. 309} for the normal subgroup \(\Gamma_\mu\). By an argument that matches even in its details the one in \Go{en-1-2-4-s8}{§ 8} of the preceding chapter, we then prove the theorem: \emph{If we compose, in a prescribed order, two entirely \Sp{arbitrary} substitutions from two given rows of that table, the resulting substitution belongs to a \Sp{definite} third row.}

\NFolio{I}{321}Here again, just as above, a convenient way to take account of what we have found is to agree \emph{for the time being not to distinguish the substitutions \(v\) of the subgroup \(\Gamma_\mu\) from one another.} We express this by the equivalence sign:
\[v_g\sim v_h.\]
We then note the immediate consequence \(v_gV_i\sim v_hV_i\). As a result, we count all the operations in a single row of our table as indistinguishable. So we get the general theorem: \emph{If we do not distinguish the substitutions of the subgroup \(\Gamma_\mu\), normal in the whole group \(\Gamma\), from one another, the operations of the whole group \(\Gamma\) reduce to just \(\mu\) distinct ones.}

For these \(\mu\) distinct substitutions we will choose one at will from each row of the table, and may thus arrive, say, at the system of substitutions \(V_0'\), \(V_1'\), \(V_2'\), \(\cdots\), \(V_{\mu-1}'\). Then
\[V_i'V_k'\sim V_l', \tag{1}\]
and we will now restate the theorem at the beginning of this section by saying \emph{that to the two numbers \(i\), \(k\) that occur in \((1)\) in a given case there corresponds, in the stated way, this one definite number \(l\), entirely independently of which particular substitution \(V'\) we chose from each row.} From now on, then, let us again use as substitutions \(V_i'\) the \(\mu\) modular substitutions of the first kind that correspond to the \(\mu\) double triangles of whatever fundamental domain \(F_\mu\) we may have chosen for \(\Gamma_\mu\), and thus write \(V_i'=V_i\) and in particular \(V_0'=V_0=1\).

We will now give a precise meaning to the formula \(V_iV_k\sim V_l\) by saying: \emph{By our agreement, the \(\mu\) operations \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) form a group \(G_\mu\) whose order \(\mu\) agrees with the index of the normal subgroup \(\Gamma_\mu\) and is thus finite or infinite as the case may be.} The first theorem of the present section then shows \emph{that this group \(G_\mu\) can be put into isomorphic correspondence with the modular group \(\Gamma\),} by assigning to each operation of \(G_\mu\), whose “symbol” is \(V_i\), all the modular substitutions of the first kind in the \((i+1)\)th row of the table we have referred to so often. \emph{The isomorphism between \(G_\mu\) and \(\Gamma\) is therefore one of infinite merohedry.}

These theorems hold throughout only when \(\Gamma_\mu\) is a normal subgroup of \(\Gamma\). If \(\Gamma_\mu\) is normal even in \NFolio{I}{322}the extended modular group \(\overline{\Gamma}\), we can extend the discussion accordingly. Think of the table of \(2\mu\) rows we introduced just above, in which the substitutions of the group \(\overline{\Gamma}\) can be arranged according to \(\Gamma_\mu\). \emph{If we set \(v_g\sim v_h\) again, the substitutions of \(\overline{\Gamma}\) reduce to just \(2\mu\) distinct ones, for which we take \(1\), \(V_1\), \(\cdots\), \(V_{\mu-1}\), \(A\), \(V_1A\), \(\cdots\), \(V_{\mu-1}A\).} Keeping to our agreement that \(v_g\sim v_h\), we then get the theorem that these \(2\mu\) operations form \emph{a group} \(G_{2\mu}\). \emph{Thus the fact that \(\Gamma_\mu\) is normal in the extended modular group \(\overline{\Gamma}\) makes it possible to establish, in a way that is immediately clear, an isomorphism of infinite merohedry between the groups \(G_{2\mu}\) and \(\overline{\Gamma}\).} This theorem too will be important later. For now, though, let us stay with \(G_\mu\) alone and sketch in broad outline what we stand to gain from considering this group in treating our fundamental group-theoretic problem.

\SecHead{\SecMark{1-2-5-s7}{§ 7. General considerations for breaking down the groups Gμ into their subgroups}}{§ 7.}{General considerations for breaking down the groups \(G_\mu\) into their subgroups.}
The groups \(G_\mu\) that we have just associated with the normal subgroups \(\Gamma_\mu\) of the modular group \(\Gamma\) play an exceedingly important role in what follows. In particular, breaking down each \(G_\mu\) into all its subgroups is one of our most important aids in finding subgroups of the modular group. Before explaining this assertion in more detail, we want first to discuss a number of considerations that will guide us later when we break down such groups \(G_\mu\). The rules we want to work out here (and in the following section) have, moreover, quite general significance in group theory and are among the most widely used tools of group-theoretic investigations. Of course we will pursue these general arguments here only as far as we will need them later on. We suppose \(\mu\) finite at first and wait until the end of this section to ask how far our discussion remains valid when \(\mu=\infty\).

Let a group \(G_\mu\) of our kind and of finite order \(\mu\) be given. As before, we denote its operations by the symbols 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\), which, as we are using them now, have lost their character \NFolio{I}{323}as modular substitutions\Fn{In \Go{en-1-2-5-s10}{§ 10} (\Go{en-f-I-336}{p. 336}) we will again find a concrete meaning for the operations of \(G_\mu\) (cf. also \Go{en-1-2-4-s12}{§ 12} of the preceding chapter, \Go{en-f-I-297}{p. 297}).}. If \(G_\tau\) is a subgroup of \(G_\mu\), then \(\tau\) is a divisor of \(\mu\), and we set
\[\mu=\tau\cdot\mu_\tau, \tag{1}\]
with \(\mu_\tau\) understood to be the integer quotient of \(\mu\) by \(\tau\). In keeping with our practice so far, let us single out those among the operations \(V_k\) that make up the subgroup \(G_\tau\) and denote them by 1, \(v_1\), \(v_2\), \(\cdots\), \(v_{\tau-1}\). Then by a familiar argument we arrange the \(\mu\) operations of \(G_\mu\) in the rectangular table
\[\begin{array}{llll} 1, & v_1, & \cdots, & v_{\tau-1} \\ V_{a_1}, & v_1V_{a_1}, & \cdots, & v_{\tau-1}V_{a_1} \\ V_{a_2}, & v_1V_{a_2}, & \cdots, & v_{\tau-1}V_{a_2} \\ \hdotsfor{4} \\ \hdotsfor{4} \\ V_{a_{\mu_\tau-1}}, & v_1V_{a_{\mu_\tau-1}}, & \cdots, & v_{\tau-1}V_{a_{\mu_\tau-1}}, \end{array} \tag{2}\]
which we will call \(S_{\mu_\tau}\) for short from now on. We will accordingly say \emph{that \(G_\tau\) has index \(\mu_\tau\) as a subgroup of \(G_\mu\),} and we choose the \(\mu_\tau\) operations in the first column of \(S_{\mu_\tau}\) as our \emph{system of representatives for} \(G_\tau\). These concepts follow exactly the ones introduced above for the modular group.

Now notice: if two operations \(V_i\), \(V_k\) of \(G_\mu\) are permutable with the subgroup \(G_\tau\), the same is true of the third operation \(V_iV_k\). If we collect all the operations permutable with \(G_\tau\), we have the operations of a subgroup \(G_{\tau'}\), which plainly contains \(G_\tau\). We conclude first that the divisor \(\tau'\) of \(\mu\) is a multiple of \(\tau\); in turn, it follows from
\[\mu=\tau\cdot\mu_\tau=\tau'\cdot\mu_{\tau'} \tag{3}\]
\emph{that \(\mu_{\tau'}\) is a divisor of \(\mu_\tau\).} Let us also denote the operations of \(G_{\tau'}\) by 1, \(v_1\), \(v_2\), \(\cdots\), \(v_{\tau'-1}\) (with the \(\tau\) operations of \(G_\tau\) listed first) and choose 1, \(V_{a_1'}\), \(V_{a_2'}\), \(\cdots\), \(V_{a_{\mu_{\tau'}-1}'}\) as the system of representatives for \(G_{\tau'}\).

The group \(G_{\tau'}\) we have constructed contains just those operations that transform \(G_\tau\) into itself. It is thus the largest subgroup of \(G_\mu\) in which \(G_\tau\) is normal. To describe the situation briefly, let us agree to say that \emph{\(G_\tau\) is relatively normal, namely normal in the largest} \NFolio{I}{324}\emph{subgroup \(G_{\tau'}\).} We claim, then, \emph{that \(G_\tau\) is one of \(\mu_{\tau'}\) conjugate subgroups in the whole group \(G_\mu\), which we can write in the form:}
\[G_\tau,\quad V_{a_1'}^{-1}G_\tau V_{a_1'}, \cdots, V_{a_{\mu_{\tau'}-1}'}^{-1}G_\tau V_{a_{\mu_{\tau'}-1}'}. \tag{4}\]

Indeed, no two of the groups in (4) can be identical. For if, say,
\[V_{a_i'}^{-1}G_\tau V_{a_i'}=V_{a_k'}^{-1}G_\tau V_{a_k'},\quad (i\gtrless k),\]
then \(V_{a_i'}V_{a_k'}^{-1}\) would transform the group \(G_\tau\) into itself and would therefore be an operation \(v_l\) from the list 1, \(v_1\), \(\cdots\), \(v_{\tau'-1}\). We would then find for \(V_{a_i'}\) the expression \(V_{a_i'}=v_lV_{a_k'}\), contrary to the fact that the operations 1, \(V_{a_1'}\), \(V_{a_2'}\), \(\cdots\) form a system of representatives for \(G_{\tau'}\). On the other hand, no subgroups beyond those in (4) are conjugate to \(G_\tau\), since the operations in each row of the table \(S_{\mu_{\tau'}}\) belonging to \(G_{\tau'}\) will plainly all transform \(G_\tau\) into \emph{the same} other group.

Above all, let us keep in mind this theorem: \emph{The number \(\mu_{\tau'}\) of subgroups conjugate to \(G_\tau\) (always counting the subgroup itself) is a divisor of the index \(\mu_\tau\) of \(G_\tau\).}

Passing from a subgroup \(G_\tau\) to the largest subgroup \(G_{\tau'}\) in which it is relatively normal will be a tool we use over and over in the individual cases we work through later. The course our investigation should take can be sketched in broad outline as follows. Our aim is to enumerate all the subgroups of \(G_\mu\). We will first determine the periods of the individual operations of \(G_\mu\) by repeating them, and in this way find the \emph{cyclic} subgroups of \(G_\mu\). Then group the conjugate ones among these cyclic subgroups together and count them. If, say, we have found \(\mu_{\tau'}\) conjugate cyclic subgroups \(G_\tau\) of order \(\tau\), our argument above gives us at once the theorem \emph{that each of them is relatively normal in a group \(G_{\tau'}\) of order \(\tau'=\tau\cdot\frac{\mu_\tau}{\mu_{\tau'}}\).} If these new groups \(G_{\tau'}\) in turn form a system of \(\mu_{\tau''}\) conjugate subgroups, we again get the theorem that each \(G_{\tau'}\) is relatively normal in a \(G_{\tau''}\) of order \(\tau''=\tau'\cdot\frac{\mu_{\tau'}}{\mu_{\tau''}}\). This way of reasoning clearly comes to an end \NFolio{I}{325}whenever we reach a system of conjugate subgroups whose number, multiplied by their order, gives the order \(\mu\) of the whole group \(G_\mu\). We must stress that this method by itself gives no guarantee at all of leading us to all the subgroups of \(G_\mu\). Still, in every particular case of groups \(G_\mu\) that comes up later, it will in fact lead us with the greatest ease to by far the greater part of the subgroups in question\Fn{The \(G_6\) discussed in the preceding chapter is not yet complicated enough to illustrate the abstract rules in the text to good effect. We must instead refer to the corresponding examples later on. Meanwhile, of course, the rule we have given can be used to break down any group. In particular, be sure to use it to break down, for example, the icosahedral group \(G_{60}\). For lack of space we cannot fit an example into the text at this point.}.

Let us now turn to the case \(\mu=\infty\). For a \(G_\infty\), if we make a table on the pattern of (2) for any subgroup \(G_\tau\) we are considering, either the number of rows or that of columns, or indeed both at once, will be infinite. This does not prevent us from speaking of a finite or infinite index of the subgroup \(G_\tau\), or from setting up a system of representatives for it. What we said about the largest subgroup in which another is relatively normal also remains fully valid. Here, though, there is room for more possibilities: a subgroup \(G_\tau\) can be normal in the whole group \(G_\infty\), or it can be conjugate to a finite number, or even to an infinite number, of other subgroups of \(G_\infty\).

Moreover, breaking down a \(G_\infty\) is a problem that may be too complicated to admit any solution we can take in as a whole. By contrast, breaking down a \(G_\mu\) of finite order can always be carried through in finitely many steps. In fact, we will apply the rule we gave above for breaking down groups only when the order \(\mu\) is finite.

\SecHead{\SecMark{1-2-5-s8}{§ 8. Significance of the preceding section for our fundamental group-theoretic problem. A systematic solution of the problem}}{§ 8.}{Significance of the preceding section for our fundamental group-theoretic problem. A systematic solution of the problem.}
We now want to see what the decomposition of one of the groups \(G_\mu\) that arose in \Go{en-1-2-5-s6}{§ 6}, \Go{en-f-I-320}{p. 320}, means for the \NFolio{I}{326}solution of our fundamental problem. Our starting point is that each of those groups \(G_\mu\) was put into isomorphic correspondence with the modular group. Each modular substitution of the first kind corresponded to one and only one operation of \(G_\mu\); conversely, to each operation of \(G_\mu\) there corresponded certain modular substitutions, infinitely many of them. In particular, we assigned to the identity operation of \(G_\mu\) the modular substitutions of the normal subgroup \(\Gamma_\mu\), the very subgroup that gave rise to the group \(G_\mu\) in the first place.

In this situation the relevant theorems of group theory assign to each subgroup \(G_\tau\) a definite subgroup of the modular group \(\Gamma\). It consists of those modular substitutions that the isomorphism assigns to the operations of the subgroup \(G_\tau\). So to get a table for this subgroup of the modular group \(\Gamma\), we can take the table (2), \Go{en-f-I-323}{p. 323}, for the group \(G_\tau\) and replace each operation by all the modular substitutions corresponding to it. We have thus arrived at the theorem: \emph{To each subgroup \(G_\tau\) of \(G_\mu\) there corresponds a uniquely determined subgroup \(\Gamma_{\mu_\tau}\) of index \(\mu_\tau\) in the group \(\Gamma\), and clearly \(\Gamma_{\mu_\tau}\) in turn contains the group \(\Gamma_\mu\) as a subgroup.}

\emph{Conversely, in this way we also get all the subgroups of the modular group that contain \(\Gamma_\mu\).} Any such subgroup, since it contains \(\Gamma_\mu\), will consist of the substitutions in a certain number of rows of the table for \(\Gamma_\mu\). Let the number of these rows be \(\tau\); then the \(\tau\) operations of \(G_\mu\) assigned to those rows necessarily form a subgroup \(G_\tau\) of \(G_\mu\). This subgroup is thus uniquely assigned to the subgroup of the modular group in question, and starting from it we could have reached that subgroup of \(\Gamma\) in the way just described.

Now if \(G_\tau\) is normal in \(G_{\tau'}\), and thus relatively normal, the isomorphism at hand makes it easy to show that the corresponding groups \(\Gamma_{\mu_\tau}\) and \(\Gamma_{\mu_{\tau'}}\) stand in the same relation to each other. \emph{In particular, \(\Gamma_{\mu_\tau}\) will be relatively normal in the largest group \(\Gamma_{\mu_{\tau'}}\) if \(G_{\tau'}\) is the largest subgroup in which \(G_\tau\) is normal.} So if \(G_\tau\) has \(\mu_{\tau'}\) conjugates in \(G_\mu\), then correspondingly \(\Gamma_{\mu_\tau}\) is one of \(\mu_{\tau'}\) conjugate subgroups in \(\Gamma\). Since \(\mu_{\tau'}\) is a divisor of \(\mu_\tau\), we have the theorem (cf. note \Go{en-f-I-316}{p. 316}): \emph{For a given subgroup of finite index, the number of subgroups conjugate to it in the} \NFolio{I}{327}\emph{whole group \(\Gamma\) is always a divisor of that index.}

Given this state of affairs, when we look for subgroups of the modular group it seems best to begin by \emph{concentrating on finding normal subgroups \(\Gamma_\mu\), and then to work our way to the nonnormal subgroups by decomposing the corresponding groups \(G_\mu\).} This observation matters all the more because we can show \emph{that a subgroup \(\Gamma_\mu\) of finite index, of whatever kind, always contains a subgroup \(\Gamma_{\mathsf{M}}\), also of finite index, that is normal in the whole group \(\Gamma\).}

Before proving this claim, let us establish that the substitutions common to any two subgroups \(\Gamma_{\mu_1}\), \(\Gamma_{\mu_2}\) of finite indices \(\mu_1\), \(\mu_2\) form a subgroup \(\Gamma_{\mu_3}\) whose index is \(\mu_3\leqq \mu_1\cdot\mu_2\). Denote the operations of \(\Gamma_{\mu_1}\) by 1, \(v_1^{(1)}\), \(v_2^{(1)}\), \(\cdots\), and a system of representatives for this subgroup by 1, \(V_1^{(1)}\), \(V_2^{(1)}\), \(\cdots\), \(V_{\mu_1-1}^{(1)}\). Let us now arrange the operations \(v_k^{(1)}\) of the first subgroup \(\Gamma_{\mu_1}\) in a table according to the second group \(\Gamma_{\mu_2}\). In the first row we will write the substitutions 1, \(v_1\), \(v_2\), \(\cdots\) common to \(\Gamma_{\mu_1}\) and \(\Gamma_{\mu_2}\), while the number of rows in this table will clearly be \(\mu_2'\leqq\mu_2\). Let us represent these rows by the particular substitutions 1, \(V_1^{(2)}\), \(V_2^{(2)}\), \(\cdots\), \(V_{\mu_2'-1}^{(2)}\). An arbitrary modular substitution \(V\) can now be written as
\[V=v_g^{(1)}V_i^{(1)}=v_hV_k^{(2)}V_i^{(1)},\quad (i=0, 1, \cdots, \mu_1-1; k=0, 1, \cdots, \mu_2'-1).\]
The \(\mu_3=\mu_1\mu_2'\leqq\mu_1\mu_2\) substitutions \(V_k^{(2)}V_i^{(1)}\) thus form a system of representatives for the group \(\Gamma_{\mu_3}\) of substitutions
\[1, v_1, v_2, \cdots, v_k\cdots,\]
which belong to both \(\Gamma_{\mu_1}\) and \(\Gamma_{\mu_2}\). This confirms our claim above about \(\Gamma_{\mu_3}\).

Let us now return to the given subgroup \(\Gamma_\mu\) of finite index \(\mu\). Suppose that the \(\nu\) groups
\[\Gamma_\mu, \Gamma_\mu', \cdots, \Gamma_\mu^{(\nu-1)}\tag{1}\]
are all those in \(\Gamma\) conjugate to \(\Gamma_\mu\). Since \(\nu\) is a divisor of \(\mu\), it too is finite. The lemma we have just proved shows at once that the substitutions common to the \(\nu\) groups (1) form a subgroup \(\Gamma_{\mathsf{M}}\) of \emph{finite} index \(\mathsf{M}\leqq\mu^\nu\). \emph{But this \(\Gamma_{\mathsf{M}}\) is normal in \(\Gamma\).} Indeed, if we transform by the arbitrary modular substitution \(V\) of the first kind, the \(\nu\) subgroups that arise from (1) by this \NFolio{I}{328}transformation have the group \(\Gamma_{\mathsf{M}}'=V^{-1}\Gamma_{\mathsf{M}}V\) in common. But the \(\nu\) transformed groups are just the \(\nu\) groups (1), perhaps in a different order, so that we always have \(\Gamma_{\mathsf{M}}'=\Gamma_{\mathsf{M}}\), whatever the substitution \(V\) may be. At the same time our argument gives the theorem: \emph{The group \(\Gamma_{\mathsf{M}}\) found in this way is the largest subgroup normal in the whole group \(\Gamma\) that is contained in the given subgroup \(\Gamma_\mu\).}

Thus, if we knew all the normal subgroups of \emph{finite} index in the modular group, finding \emph{all} the nonnormal subgroups of finite index would come down to decomposing groups of \emph{finite} order into their subgroups.

\SecHead{\SecMark{1-2-5-s9}{§ 9. Bending the fundamental domain Fμ together to form a closed surface. Genus p of a subgroup Γμ. Relation to the ω half-plane}}{§ 9.}{Bending the fundamental domain \(F_\mu\) together to form a closed surface. Genus \(p\) of a subgroup \(\Gamma_\mu\). Relation to the \(\omega\) half-plane.}
In \Go{en-1-2-4-s11}{§ 11} of the preceding chapter (\Go{en-f-I-294}{p. 294}), it helped us enormously to understand the relations at issue there when we cut the fundamental domain \(F_6\) of \(\Gamma_6\) out of the \(\omega\) half-plane and made a closed surface from it by bending together the boundary curves assigned to each other. To understand our last discussion better, we will try to do something similar in general for an arbitrary given normal or nonnormal subgroup \(\Gamma_\mu\). For now, though, let us say explicitly that what follows is to apply only to subgroups of finite index \(\mu\). We will see later, in examples that we will examine in detail, that it still holds in essence for \(\mu=\infty\) as well.

Let us suppose, then, that we have chosen the fundamental polygon \(F_\mu\) of a subgroup \(\Gamma_\mu\) in some particular way, and cut it out of the \(\omega\) half-plane along its boundary curves. The boundary curves of the simply connected domain thus isolated are assigned to each other in pairs. Now imagine deforming \(F_\mu\) freely in space so as to bring the boundary curves assigned to each other closer together. Finally we are even to fasten them together, so that any two formerly relatively equivalent boundary points of \(F_\mu\) now coincide. The deformation we use need meet \NFolio{I}{329}only one condition: it must be continuous everywhere. \emph{In this way we have made a closed surface out of the polygon \(F_\mu\). We again call it \(F_\mu\), and it carries a division into \(2\mu\) alternately shaded and unshaded triangles, a division we will look at more closely in a moment.} The shape of this closed surface is still very much up to us, and unlike what we did above for \(\Gamma_6\), we will make no special stipulations about its shape here. So once we have a particular shape for the surface \(F_\mu\), we can change it afterward in any continuous way we please, as long as we do not tear it. This will not affect the use we mean to make here of the closed surface \(F_\mu\).

It makes no difference whatever to the closed surface \(F_\mu\) what particular shape of the polygon \(F_\mu\) we started with in the \(\omega\) half-plane. Indeed, consider the lines on the surface that came from fastening together the boundary curves of the polygon. Clearly we can take these as a “system of cuts” for the surface in Riemann's sense (along which it is then cut open into a simply connected surface). What we defined as a “permitted modification” for the polygon \(F_\mu\) in the \(\omega\) half-plane now means nothing more than “replacing the system of cuts we have drawn with a new one,” an operation, then, that leaves the surface \(F_\mu\) itself entirely unchanged.

Let us look at once, in particular, at what theorems we can state about the order of the \(2\mu\) elementary triangles that form a net over our surface \(F_\mu\). We will look especially at the neighborhoods of the points on the surface that come from the vertices of the triangles of the polygon \(F_\mu\) and that we call, in a sense clear at once, points equivalent to \(\varrho\), \(i\), or \(i\infty\). A point on the surface equivalent to \(\varrho\) may, first of all, be surrounded by six elementary triangles, an arrangement quite familiar to us from the \(\omega\) half-plane. On the other hand, it might be surrounded by only two elementary triangles. This always happens when \(\Gamma_\mu\) contains the elliptic modular substitution of period three that has the point in question in the \(\omega\) half-plane as its fixed point. The point in question will then lie on the boundary of the polygon \(F_\mu\), since the six modular triangles around it become relatively equivalent in groups of three. We can extend this reasoning \NFolio{I}{330}at once to the points equivalent to \(i\) and \(i\infty\)\Fn{For parabolic substitutions in particular, let us add this: If \(V\) is a parabolic substitution in \(\Gamma_\mu\) with fixed point \(\omega_0\), there is a point relatively equivalent to \(\omega_0\) that the polygon \(F_\mu\) of \(\Gamma_\mu\) approaches with a cusp. We have stated this theorem, which is immediately clear here, only to draw attention to the possibility of generalizing it to the groups of linear substitutions that occur for the \(s\)-functions (1), \Go{en-f-I-103}{p. 103}. It is in fact by considerations of this kind that we can verify the claim made above (\Go{en-f-I-178}{p. 178}) about parabolic substitutions.}. In stating the general theorem that follows, we will use a phrase clear at once: we will say that the neighborhood of one of these points is formed by a certain number of “triangles joined in a cycle.” Then we have the theorem: \emph{At a point on the surface equivalent to \(\varrho\), either six or two elementary triangles are joined in a cycle.} Correspondingly, we find \emph{that at a point equivalent to \(i\), either four or two elementary triangles are joined in a cycle;} the latter is the case if \(\Gamma_\mu\) contains the elliptic modular substitution of period two that has the corresponding point of the \(\omega\) half-plane as its fixed point. \emph{Finally, a point equivalent to \(i\infty\) will be surrounded by \(2n\) elementary triangles, where \(n\) is an arbitrary integer.} To determine it in a particular case, we must go back to the corresponding rational point \(\omega\) on the real axis and list the parabolic substitutions that have it as their fixed point. If we imagine these arranged in order of increasing amplitude, the one of amplitude \(n\) is the first of them to belong to the subgroup \(\Gamma_\mu\). — The subgroups considered in the preceding chapter provide suitable examples for all these theorems, but we cannot stop here to look at them in detail once again.

With the subgroup \(\Gamma_6\) of the preceding chapter, things were extremely simple in that the polygons \(F_3\) and \(F_6\) could each be bent together directly into the surface of a sphere. In general, though, we must certainly allow for the possibility that among our closed surfaces \(F_\mu\) we will also find some of higher connectivity than the surface of a sphere. As we know, the degree of connectivity of a closed surface is measured in general by the number of cross-cuts along which it is cut open so that it still remains connected, but any further cross-cut \NFolio{I}{331}will separate it into pieces\Fn{For more about the connectivity of surfaces meant here, see, for example, the seventh chapter of Neumann's work, already mentioned on \Go{en-f-I-28}{p. 28}, or Klein's \emph{Über Riemann's Theorie der algebraischen Functionen und ihrer Integrale} (Leipzig, 1881).}. If this number, which is always even, is \(2p\), we speak of \emph{a genus \(p\) of the closed surface \(F_\mu\).} Through the closed surface \(F_\mu\), this number \(p\) is uniquely assigned to the polygon \(F_\mu\) and the subgroup \(\Gamma_\mu\) as well. So we will take it as an attribute of the subgroup and from now on \emph{speak of a genus \(p\) of a given subgroup \(\Gamma_\mu\)} (cf. Math. Ann. vol. 17, p. 64).

The surface of a sphere is a surface of genus \(p=0\). And in the preceding chapter, the fundamental quadrilateral of the subgroup \(\Gamma_6\) and the fundamental domains \(F_3\) of the subgroups \(\Gamma_3\) could be folded together to make just such a surface. Thus the subgroups \(\Gamma_6\) and \(\Gamma_3\) considered in the preceding chapter are of genus \(p=0\). But it should be stressed in particular \emph{that the whole group \(\Gamma\) also has a genus \(p=0\).} Indeed, if we deform double triangle 1 of the modular tessellation as prescribed above, we can very easily bend it together into a singly covered sphere or plane (and by doing this in a suitable way we can in particular arrive at the complex plane of the quantity \(J(\omega)\))\Fn{Just as in the text, we could assign a genus to the cyclic groups of arbitrary operations of the first kind discussed in II, 1. Going back to the corresponding fundamental domains (\Go{en-fig-1-044}{Fig. 44}, 47, \Go{en-f-I-187}{p. 187}, 190), we would get these theorems: \emph{A cyclic group of elliptic substitutions is of genus \(p=0\), but one of hyperbolic substitutions is of genus \(p=1\).} To a group of parabolic substitutions, on the other hand, we must assign genus \(p=1\) or \(p=0\) according as we take its fundamental domain (cf. \Go{en-fig-1-045}{Fig. 45}, \Go{en-f-I-188}{p. 188}) to be connected or broken at the corresponding fixed point.}.

Let us now proceed just as we did above for \(\Gamma_6\) and set things up so that the closed surface \(F_\mu\) is related not only to the particular polygon \(F_\mu\), as it has been so far, but so that we have, quite generally, \emph{a relation between the surface \(F_\mu\) and the \(\omega\) half-plane}.

By our initial construction, the \(\mu\) double triangles of the polygon \(F_\mu\), which bore the names 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\), are in one-to-one correspondence with the \(\mu\) double triangles of the surface \(F_\mu\), since the latter came from the former by deforming the polygon. So for the \NFolio{I}{332}\(\mu\) double triangles of the surface \(F_\mu\), let us keep the corresponding names 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\). Then any two neighboring triangles \(V_i\), \(V_k\) on the surface are neighbors \emph{in the same sense} as the corresponding triangles \(V_i\), \(V_k\) in the polygon \(F_\mu\). We can in fact think of the correspondence of the polygon with the surface as fixed by this rule: \emph{assign triangle \(1\) of the polygon to triangle \(1\) of the surface, and from there on always make neighboring triangles in the polygon correspond to triangles on the surface that are neighbors in the same sense.} Of course, this at first assigns the triangles to each other only as wholes. But we hold on to the idea that there is also a continuous, single-valued correspondence between the interior points of any two corresponding triangles, as is indeed fixed by the continuous passage from the polygon \(F_\mu\) to the surface \(F_\mu\).

This way of looking at things lets us relate the parts of the \(\omega\) half-plane lying outside the polygon \(F_\mu\) directly to the surface as well. Indeed, if we now cross the boundary of the polygon \(F_\mu\) somewhere, still keeping to the rule we have just given, we first come to a modular triangle \(v_kV_i\) lying just outside the boundary of the polygon \(F_\mu\). By our rule, the double triangle assigned to it on the surface \(F_\mu\) is the one that already bears the name \(V_i\), for we deformed the polygon \(F_\mu\) precisely so that its boundary curves assigned to each other would coincide. Here again, to begin with, it is only as a whole that the modular triangle \(v_kV_i\) is assigned to triangle \(V_i\) of the surface. But again we imagine the interior points of these two triangles assigned to each other continuously, in such a way that relatively equivalent points in the two modular triangles \(V_i\), \(v_kV_i\) correspond to the same point of \(F_\mu\). For the rest, too, we adopt in full the detailed rules given on this point for \(\Gamma_6\) (\Go{en-f-I-296}{p. 296}). We can now follow the argument without difficulty and see its final result: \emph{The closed surface \(F_\mu\) and the upper \(\omega\) half-plane are in a one-to-\(\infty\) correspondence: to each double triangle \(v_kV_i\) of the half-plane is assigned one double triangle of the surface, namely \(V_i\), but to a single double triangle \(V_l\) of the surface are assigned the infinitely many modular triangles \(V_l\), \(v_1V_l\), \(v_2V_l\), \(\cdots\)}\Fn{If we want a one-to-one correspondence between the half-plane and the surface, we must imagine the latter covered infinitely many times, with the different sheets passing into one another along the lines that came from the boundary curves of the polygon \(F_\mu\) and already gave us a system of cuts for the surface \(F_\mu\). In fact, we have now stacked the infinitely many polygons \(F_\mu\), \(F_\mu'\), \(\cdots\) “above” one another; in \Go{en-1-2-5-s3}{§ 3} above (\Go{en-f-I-314}{p. 314}) we fitted them “beside” one another in the \(\omega\) half-plane.}.

\NFolio{I}{333}Thus any two relatively equivalent points \(\omega\) and \(\omega'=v_k(\omega)\) are related to the same point on the surface \(F_\mu\). So if we draw a path in the half-plane between two such points \(\omega\), \(\omega'\) and transfer it to the surface \(F_\mu\) by the correspondence we have now established, we find it again on \(F_\mu\) as \emph{a closed curve}. (For other investigations on a surface \(F_\mu\) of genus \(p>0\), it makes an important difference whether or not such a closed curve can be shrunk to a point on the surface without tearing.)

\SecHead{\SecMark{1-2-5-s10}{§ 10. Special considerations for the normal subgroups Γμ. Regularity and symmetry of the corresponding surface Fμ}}{§ 10.}{Special considerations for the normal subgroups \(\Gamma_\mu\). Regularity and symmetry of the corresponding surface \(F_\mu\).}
While what we have said about the surfaces \(F_\mu\) so far has applied to normal and nonnormal subgroups \(\Gamma_\mu\) alike, we now turn to a series of points that concern only subgroups \(\Gamma_\mu\) normal in the whole group \(\Gamma\). For now let us assume only that the modular substitution \(V_k\) (which we may take to be one of the \(\mu\) substitutions
\[1, V_1, V_2, \cdots, V_{\mu-1}\]
) transforms \(\Gamma_\mu\) into itself, or, in other words, is permutable with \(\Gamma_\mu\). For the shape of the fundamental polygon \(F_\mu\), this amounted to saying that \(V_k\) transformed it into itself, apart from a permitted modification. Under this transformation the triangles of the polygon are permuted in a way that clearly always takes neighboring triangles to triangles that are neighbors in the same sense. But for this to hold without restriction, we must also call two triangles on the boundary of the polygon neighbors if their sides lying on the boundary are relatively equivalent. We no longer need this qualification once we think of the polygon folded together into the closed surface. We can now state the theorem: \emph{The permutability of the substitution \(V_k\) with \(\Gamma_\mu\) is equivalent to the possibility of a single-valued transformation into itself of the surface \(F_\mu\) or, more precisely, of the} \NFolio{I}{334}\emph{triangle tessellation on \(F_\mu\): namely, the transformation in which triangle \(1\) goes to triangle \(V_k\) while neighboring triangles always go to neighboring triangles.}

Thus the surface \(F_6\) of the preceding chapter, with its division into six double triangles, could be transformed into itself so that double triangle 1 went to any \(V_k\) chosen from the six, with the other triangles then permuted accordingly\Fn{By contrast, for the closed surface \(F_3\) made in the preceding chapter from the fundamental domain of \(\Gamma_3\), we showed there in detail (\Go{en-f-I-302}{p. 302}) that it admits no transformation into itself of the kind called for in the text.}. We could even picture these transformations by continuously moving the surface \(F_6\) within itself, that is, by rotating the sphere \(F_6\) about its center. To make things clear, let us note in passing that on every surface \(F_\mu\) of genus \(p=0\), and sometimes for genus \(p=1\) as well, any transformation of the surface into itself that may occur in the sense of the theorem just stated can also be made by a continuous motion of the surface within itself. But for all surfaces \(F_\mu\) with \(p>1\), this way of picturing a transformation of the surface into itself is ruled out from the start.

Let us turn at once to the extreme case of a subgroup \(\Gamma_\mu\) normal in the whole group \(\Gamma\). For such a \(\Gamma_\mu\) we have at once the theorem: \emph{Every modular substitution of the first kind is permutable with the subgroup \(\Gamma_\mu\) if and only if there are \(\mu\) different ways to transform the corresponding surface \(F_\mu\) into itself so that its division into \(\mu\) double triangles is carried into itself.} (The identity transformation, in which each point of \(F_\mu\) corresponds to itself, of course counts as one of these \(\mu\) ways.) Just as we called the polygon \(F_\mu\) of a normal subgroup \(\Gamma_\mu\) regular, let us say of the corresponding closed surface \(F_\mu\) \emph{that it has a regular division into \(\mu\) double triangles} (cf. Math. Ann. vol. 14, p. 459). And here, indeed, the full meaning of regularity shows itself in the simplest way; this, in fact, is where the term “regularity” comes from. If we choose any two double triangles on the regularly divided surface \(F_\mu\), there is a transformation that takes \(F_\mu\) into itself and carries one of the chosen double triangles to the other. If we look only at the relations of position among the double triangles on the surface \(F_\mu\) and \NFolio{I}{335}leave metric relations entirely aside, we see that the double triangles are fitted together into a triangular net over \(F_\mu\) with such regularity \emph{that the \(\mu\) double triangles are arranged around any one of them exactly as they are around any other.} In particular, the regularity must also show up in the arrangement of the double triangles around the points on the surface equivalent to \(\varrho\), \(i\), and \(i\infty\). Here we plainly have the theorem: \emph{On a regular surface, each point in any one of these three categories will always be surrounded by exactly as many elementary triangles as any other point in the same category.}

To look for suitable examples to illustrate our general discussion, let us consider the notion of a regularly divided closed surface quite independently. We will use the name for any closed surface with a division into \(\mu\) regions if it can be put in single-valued correspondence with itself in \(\mu\) ways in which those \(\mu\) regions play exactly the part that the \(\mu\) double triangles have just played in the particular case. The most important examples for us, first of all, are the regular tessellations of the sphere that correspond to the ordinary regular solids. Take the icosahedral tessellation, for example. Its sixty regions are in fact double triangles too, and a closer look shows that they gather around their vertices in a way that fits directly into what we have found for our surfaces \(F_\mu\)\Fn{The same is also true of the other regular tessellations of the sphere, with a single exception. We will look further into this in the next chapter.}. These regular tessellations of the sphere, of course, give us examples only of regularly divided surfaces of genus \(p=0\), and one can show that they exhaust these completely. As for genera \(p=1\), 2, 3, which are the next to concern us, we refer here to the papers devoted to these subjects by Mr. Dyck, which we will often have occasion to cite again\Fn{\emph{Über regulär verzweigte Riemann'sche Flächen und die durch sie definierten Irrationalitäten} (dissertation, Munich 1879), \emph{Über Aufstellung und Untersuchung von Gruppe und Irrationalität regulärer Riemann'scher Flächen,} Math. Ann. vol. 17 p. 473 (1880), \emph{Gruppentheoretische Studien,} Math. Ann. vol. 20 p. 1 (1881). For further references to the literature, see especially the last paper.}. In these papers the regularly divided surfaces are discussed from the outset in their full function-theoretic significance, which we will come to know here (to the extent that it concerns us at all) only later.

\NFolio{I}{336}Returning now to our regularly divided surface \(F_\mu\), we see that its \(\mu\) transformations into itself plainly form \emph{a group of order \(\mu\).} \emph{This group is holohedrically isomorphic to the group \(G_\mu\) that we assigned above to the underlying normal subgroup \(\Gamma_\mu\),} with the operation of \(G_\mu\) denoted by the symbol \(V_k\) corresponding to the transformation of \(F_\mu\) into itself that carries double triangle 1 to the one named \(V_k\). The holohedral isomorphism is very easy to see, in fact, if we go back to the modular substitutions and modular triangles underlying the two groups. Indeed, the isomorphic correspondence between \(G_\mu\) and \(\Gamma\) set up in \Go{en-1-2-5-s6}{§ 6} agrees exactly with the correspondence between the double triangles of the closed surface \(F_\mu\) and those of the \(\omega\) half-plane, if we interpret \(V_k\) in the one case as a group operation and in the other as a double triangle. The result we have found is all the more important \emph{because it gives us a concrete meaning for the group \(G_\mu\),} whereas until now each of its operations was, after all, only a symbol for a certain infinite series of modular substitutions treated as identical\Fn{It is a good idea to think these relations through also with the surface \(F_\mu\) covered infinitely many times in mind, as discussed in the note on \Go{en-f-I-332}{p. 332} ff.}.

Much more briefly now, let us consider the case in which the given subgroup \(\Gamma_\mu\) is also normal in the whole extended group \(\overline{\Gamma}\). Then, apart from a permitted modification, the fundamental polygon \(F_\mu\) goes into itself not only under the \(\mu\) operations \(V_k\) but also under the \(\mu\) operations \(V_kA\) of the second kind. Among these operations, in particular, are the reflections in the circles of the modular tessellation that run through \(F_\mu\). We called the polygon \(F_\mu\) \emph{regular-symmetric} in this case, and will now carry this name over to the corresponding closed surface \(F_\mu\) by saying \emph{that it carries a regular-symmetric division into \(2\mu\) elementary triangles.} In addition to the \(\mu\) transformations of the surface \(F_\mu\) into itself discussed so far, there are \(\mu\) new ones here, which we will call “transformations with reversal of the angles.” These, too, carry the triangular net of the surface \(F_\mu\) into itself without breaking its continuity, but in such a way that shaded and unshaded triangles are \NFolio{I}{337}interchanged. Among these \(\mu\) transformations, in particular, are some that carry entire lines on the surface, made up of sides of triangles, into themselves point by point. We will call transformations of this kind, which correspond to the reflections of the \(\omega\) half-plane, \emph{symmetric} transformations of the surface \(F_\mu\) into itself; \emph{more generally, we call any surface that admits one or more such transformations into itself a symmetric surface}\Fn{Symmetric surfaces were first considered in general by Klein in the work already mentioned above (\Go{en-f-I-331}{p. 331}), \emph{“Über Riemann's Theorie etc.”}; following on from it is G. Weichold's paper \emph{Über symmetrische Riemann'sche Flächen und die Periodicitätsmoduln der zugehörigen Abel'schen Normalintegrale erster Gattung,} in the “Zeitschrift für Mathematik und Physik” vol. 28 p. 321 (1883). We will have several more occasions to return to this theory, which, by the way, unlike what we are considering here in the text, concerns “conformal” symmetric correspondences of a surface with itself.}. In particular, the regular-symmetric surface \(F_\mu\) in question will show symmetry along \emph{every} line made up of sides of triangles in its tessellation, since the underlying subgroup \(\Gamma_\mu\), being normal in the extended modular group \(\overline{\Gamma}\), is of course permutable with all the reflections in \(\overline{\Gamma}\). We hardly need to add again that all these geometric statements here concern only relations of position, not metric relations.

Finally, let us add that the \(2\mu\) transformations of our regular-symmetric surface into itself will again form a \emph{group}, in which we recognize at once the \(G_{2\mu}\) of \Go{en-1-2-5-s6}{§ 6}.

\SecHead{\SecMark{1-2-5-s11}{§ 11. Partial regularity or symmetry of the surfaces Fμ for relatively normal subgroups Γμ}}{§ 11.}{Partial regularity or symmetry of the surfaces \(F_\mu\) for relatively normal subgroups \(\Gamma_\mu\).}
So far we have considered only the extreme case in which a given subgroup \(\Gamma_\mu\) is normal in the whole group \(\Gamma\) or \(\overline{\Gamma}\). But what we have done can be extended to the other groups \(\Gamma_\mu\) as well. We must go back here to the largest group \(\Gamma_{\mu'}\) in which the \(\Gamma_\mu\) under consideration is normal. Its index \(\mu'\) is a divisor of \(\mu\), so \(\frac{\mu}{\mu'}=\tau\) is an \emph{integer}. By what we did in \Go{en-1-2-5-s7}{§§ 7}, 8 (\Go{en-f-I-322}{p. 322} ff.), this is the index of \(\Gamma_\mu\) as a subgroup of \(\Gamma_{\mu'}\). But we can also \NFolio{I}{338}put it this way: of the substitutions in the system of representatives for the subgroup \(\Gamma_\mu\), \(\tau\) in all belong to \(\Gamma_{\mu'}\). Let us denote them by 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\tau-1}\).

The \(\tau\) substitutions 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\tau-1}\) just found are those among the \(\mu\) substitutions of the system of representatives for \(\Gamma_\mu\) that are permutable with \(\Gamma_\mu\), and for that very reason carry the corresponding polygon \(F_\mu\) into itself apart from a permitted modification. So we find: \emph{Under these conditions, the closed surface belonging to \(\Gamma_\mu\) admits \(\tau\) transformations into itself under which its division into \(\mu\) double triangles coincides with itself.} For \(\tau=\mu\), and hence \(\Gamma_{\mu'}=\Gamma\), we are back to the case dealt with in the preceding section, while for \(\tau=1\) the subgroup \(\Gamma_\mu\) is normal only in itself. In the latter case we call the division of the corresponding surface \(F_\mu\) \emph{irregular,} while for the intermediate cases \(1<\tau<\mu\) we speak of \emph{partial regularity} of the corresponding surfaces \(F_\mu\)\Fn{In this case certain \(\mu'\) double triangles of the polygon \(F_\mu\) make up a polygon \(F_{\mu'}\) for \(\Gamma_{\mu'}\). We group them together on the surface \(F_\mu\) to form the region \(F_{\mu'}\), and by applying the \(\tau\) transformations of \(F_\mu\) into itself we will carry \(F_{\mu'}\) to \(\tau\) regions in all, which together now cover our surface \(F_\mu\) completely. They then clearly give us a regular division of the surface \(F_\mu\) once again, in the general sense of the preceding section.}.

Let us mention here, too, the subgroups that can be extended by a reflection \(\overline{V}\), for this clearly means that \(\Gamma_\mu\) is relatively normal in the extended group \(\overline{\Gamma}_\mu\) that arises in this way. We can imagine placing the polygon \(F_\mu\) so that the mirror circle of \(\overline{V}\) runs through \(F_\mu\). We see then \emph{that the closed surface \(F_\mu\) is symmetric;} for it certainly admits \emph{one} symmetric transformation into itself corresponding to \(\overline{V}\), under which the line on the surface \(F_\mu\) arising from the mirror circle of \(\overline{V}\), and perhaps other lines on it as well\Fn{For a fuller explanation we must refer here to the details worked out later.}, correspond to themselves point by point. We might indicate that our surface need not be symmetric with itself along all the lines of its tessellation by calling it partially symmetric in this case. But this would not agree with the definition of “symmetric surface” introduced above (\Go{en-f-I-337}{p. 337}).

\NFolio{I}{339}The \(\Gamma_3\) of the preceding chapter give suitable examples here. Their corresponding \(F_3\) are irregular and partially symmetric, as we can readily see.

\SecHead{\SecMark{1-2-5-s12}{§ 12. Rules for calculating the genus p of a subgroup Γμ. Diophantine equation for normal subgroups}}{§ 12.}{Rules for calculating the genus \(p\) of a subgroup \(\Gamma_\mu\). Diophantine equation for normal subgroups.}
To get a convenient formula for calculating the genus \(p\) of a given subgroup \(\Gamma_\mu\), let us, for simplicity, think of the elementary triangles of the corresponding closed surface \(F_\mu\) as plane triangles, bounded accordingly by straight lines. Then in \(F_\mu\) we have before us a polyhedron that is in general multiply connected, which we will describe as \emph{of genus \(p\)}. The elementary triangles give its faces, the sides of the triangles its edges, and finally the points on \(F_\mu\) equivalent to \(\varrho\), \(i\), \(i\infty\) its vertices. If we denote the numbers of these three elements of our polyhedron by \(f\), \(k\), and \(e\), respectively, then the generalized Euler theorem for polyhedra of this kind gives us an equation relating these numbers to the genus \(p\) of \(F_\mu\)\Fn{Since the proof of the generalization of Euler's polyhedron theorem to \(p>0\) does not seem to be very well known, we will give a brief sketch of it here. First cut the surface \(F_\mu\) open along \(2p\) cross-cuts to make a simply connected surface, so that the cross-cuts form \emph{one} boundary curve for \(F_\mu\) that closes on itself. (Cf. the relevant discussion in the first chapter of the next part, and especially the figure given there.) Now start just as in the elementary proof for \(p=0\): remove one by one all the triangles of the polyhedron that the cross-cuts do not run through, checking each time the numbers \(e\), \(f\), \(k\) that remain. The reasoning is indeed exactly the same as in the elementary proof, since the complex of triangles we are removing is \emph{simply} connected. Once all the triangles the cross-cuts do not run through are gone, we are left with \(2p\) chains of triangles, each closed into a ring. They are joined to each other partly directly and partly by further chains of triangles acting as bands, and so form a connected skeleton of the surface \(F_\mu\). Now slit each of these \(2p\) chains of triangles open along one of its edges. This increases the number \(k\) just reached by \(2p\) while leaving \(e\), \(f\) unchanged. In this way we again get a \emph{simply} connected complex of triangles and finish the proof by the familiar elementary reasoning. So in the formula valid for \(p=0\) we need only subtract \(2p\) from \(k\) to get the general formula, and (1) is indeed confirmed.}:
\[e+f=k-2p+2.\tag{1}\]

\NFolio{I}{340}To put this formula in a form better suited to our purposes, first note that \(f\) is just the number \(2\mu\) of elementary triangles of our surface \(F_\mu\). So we can write formula (1) as
\[p=-\mu+1+\frac{1}{2}(k-e).\]
Next, imagine numbering the vertices of the polyhedron, that is, the points on \(F_\mu\) equivalent to \(i\), \(\varrho\), or \(i\infty\), in any order with the numbers 1, 2, 3, \(\cdots\), \(e\). If the \(\nu\)th of them is surrounded by \(2n_\nu\) elementary triangles (cf. \Go{en-f-I-330}{p. 330}), then \(2n_\nu\) edges of the polyhedron meet there. If we now form the sum \(\sum\limits_{\nu=1}^{e}2n_\nu\), clearly every edge is counted twice in it, so we get \(k=\sum\limits_{\nu=1}^{e}n_\nu\). Since the number of terms in this sum is also \(e\), we have
\[k-e=\sum_{\nu=1}^{e}(n_\nu-1),\]
\emph{and so we get the final formula for the genus \(p\) of our subgroup \(\Gamma_\mu\):}
\[p=-\mu+1+\sum_{\nu=1}^{e}\frac{n_\nu-1}{2}.\tag{2}\]

Let us look at this formula in particular for a subgroup \(\Gamma_\mu\) normal in \(\Gamma\). For such a subgroup, equivalent vertices always have the same number \(n_\nu\). Specifically, by \Go{en-1-2-5-s9}{§ 9} ff., for the vertices equivalent to \(i\) the number \(n_\nu\) is either 1 or 2, and likewise for the vertices equivalent to \(\varrho\) the number \(n_\nu\) is either 1 or 3, while for the third category, that is, the vertices equivalent to \(i\infty\), the value \(n_\nu\) is not further determined in advance. Denote these three numbers for our normal subgroup \(\Gamma_\mu\) by \(n_i\), \(n_\varrho\), \(n_\infty\), respectively; \emph{from now on let us call the list}
\[\{n_i,\quad n_\varrho,\quad n_\infty\}\]
\emph{the branching scheme of the normal subgroup \(\Gamma_\mu\)}\Fn{We will explain the meaning of this name in more detail later.}. The numbers of vertices in the three categories are now easy to calculate in the present \NFolio{I}{341}case. Each elementary triangle contributes one vertex to each of the three categories of points on \(F_\mu\) in question. Now since each point equivalent to \(\varrho\), for example, is surrounded by \(2n_\varrho\) triangles, \(\frac{2\mu}{2n_\varrho}\) will be the number of points in this category. Similarly, on \(F_\mu\) there are in all \(\frac{\mu}{n_i}\) points equivalent to \(i\) and finally \(\frac{\mu}{n_\infty}\) points equivalent to \(i\infty\). Thus for a normal subgroup we can write the formula given in (2) in the following special form:
\[p=-\mu+1+\frac{\mu}{n_i}\cdot\frac{n_i-1}{2}+\frac{\mu}{n_\varrho}\cdot\frac{n_\varrho-1}{2}+\frac{\mu}{n_\infty}\cdot\frac{n_\infty-1}{2}.\tag{3}\]

Formula (3) is a \emph{Diophantine condition} on the branching scheme, index, and genus of a normal subgroup, which \emph{every} normal subgroup contained in \(\Gamma\) satisfies. \emph{But we cannot simply reverse this theorem.} There may be a normal \(\Gamma_\mu\) corresponding to a solution of (3) in integers; but just as well, there may be several normal subgroups \(\Gamma_\mu\), or none at all, corresponding to a solution of (3) we have found.

Let us put formula (3) to use at once by asking whether there are normal subgroups \(\Gamma_\mu\) with branching scheme \(\{1, 1, n_\infty\}\). In this case a short calculation puts (3) in the form
\[p=1-\frac{\mu(n_\infty+1)}{2n_\infty}.\]
Given the meanings of \(p\), \(\mu\), and \(n_\infty\), it follows that necessarily \(p=0\) and \(\mu(n_\infty+1)=2n_\infty\), from which we find
\[n_\infty=\frac{\mu}{2-\mu}.\]
But \(n_\infty\) must be a positive integer, so clearly \(\mu=1\), \(n_\infty=1\), and we conclude at once \emph{that the whole group \(\Gamma\) is the only group in this case.}

Discuss the two schemes \(\{2, 1, n_\infty\}\) and \(\{1, 3, n_\infty\}\) in the same way, bearing in mind that of the solutions of (3) in integers that turn up, only those \emph{in which \(n_\infty\) is a divisor of \(\mu\)} can be used. We find only two possibilities:
\[\begin{array}{llll} p=0, & \mu=2, & \text{Scheme:} & \{2, 1, 2\}, \\ p=0, & \mu=3, & \ldots & \{1, 3, 3\}. \end{array}\]
As we mention in passing, there are in fact two corresponding normal subgroups \NFolio{I}{342}\(\Gamma_2\) and \(\Gamma_3\)\Fn{The subgroup \(\Gamma_2\) is the one we already met under this name in \Go{en-1-2-4-s8}{§ 8} of the preceding chapter (\Go{en-f-I-288}{p. 288}).}. \emph{All the remaining normal subgroups \(\Gamma_\mu\) have the branching scheme \(\{2, 3, n\}\) and thus satisfy the Diophantine equation}
\[12np+\mu(6-n)=12n,\tag{4}\]
in which from now on we drop the subscript on \(n_\infty\).

Let us discuss (4) at once for the lowest values of \(p\). As we go, we will look ahead and point out for which of the resulting solutions subgroups will actually appear later.

First, for \(p=0\), since \(n\) must clearly be \(<6\) in this case, we have \emph{the following four possibilities:}
\[\begin{array}{lll} \mu=6, & \text{Scheme:} & \{2, 3, 2\}, \\ \mu=12, & \ldots & \{2, 3, 3\}, \\ \mu=24, & \ldots & \{2, 3, 4\}, \\ \mu=60, & \ldots & \{2, 3, 5\}. \end{array}\tag{5}\]
Here we meet familiar numbers, and in the next chapter we will assign a corresponding subgroup \(\Gamma_\mu\) to each of these possibilities.

Next we set \(p=1\) and find \(n=6\), \emph{so the normal subgroups \(\Gamma_\mu\) of genus \(p=1\) are those with scheme \(\{2, 3, 6\}\);} for now \(\mu\) remains undetermined, and this is reflected in the fact \emph{that the modular group has infinitely many normal subgroups with \(p=1\).}

For all genera \(p>1\) we write (4) in the form
\[\mu=n\cdot\frac{12(p-1)}{n-6},\tag{6}\]
where \(12(p-1)\) must now be divisible by \((n-6)\), since \(n\) is a divisor of \(\mu\). \emph{Thus for a given \(p\) there are only a limited number of solutions \(\mu\), \(n\).} For the lowest values of \(p\) and \(n\), we bring together a few solutions in the following table:
\[\begin{array}{c|c|r} p & n & \mu \\ \hline\hline 2 & 7 & 84 \\ 2 & 8 & 48 \\ 2 & 9 & 36 \\ 3 & 7 & 168 \\ 3 & 8 & 96\end{array}\tag{7}\]
\NFolio{I}{343}For the second, fourth, and fifth of these solutions, we will indeed meet normal subgroups \(\Gamma_{48}\), \(\Gamma_{168}\), and \(\Gamma_{96}\) later on.

\ShortRule
This last discussion is, of course, still quite preliminary; it tells us only that certain normal subgroups may exist, not what those subgroups are. But that gives us all the more reason now to look for ways to find which subgroups of the modular group actually exist.

\clearpage
\UnitStart{1-2-6}{3}{II, 6. Defining all subgroups of the modular group by means of the surfaces Fμ}{4}
\NFolio{I}{344}\ChapNo{Chapter 6.}\ChapTitle{Defining all subgroups of the modular group by means of the surfaces \(F_\mu\).}
In the preceding chapter we took an arbitrary subgroup of the modular group \(\Gamma\) as given and used it to work through a series of definitions in the abstract. Now it is up to us to ask which subgroups of \(\Gamma\) actually exist, and so to look for means of defining them. With this in mind, we must first develop a general method for determining all the subgroups of the modular group. Beyond that, however, in this chapter and the chapters immediately following it we shall get to know some of the subgroups of \(\Gamma\) down to the last detail, and these particular subgroups will then illustrate the general discussion of the preceding chapter beautifully.

\SecHead{\SecMark{1-2-6-s1}{§ 1. Method of defining subgroups by means of fundamental polygons or surfaces Fμ: the branching theorem}}{§ 1.}{Method of defining subgroups by means of fundamental polygons or surfaces \(F_\mu\): the branching theorem.}
In the preceding chapter, given a subgroup \(\Gamma_\mu\) of finite index \(\mu\) (for here too we defer consideration of the case \(\mu=\infty\)), we assigned it a fundamental polygon \(F_\mu\) and bent this polygon together to form the closed surface \(F_\mu\). We must call to mind once more just what distinguishes \(F_\mu\) in either form, and we might as well start at once with the network of \(2\mu\) alternating shaded and unshaded elementary triangles that covers the closed surface \(F_\mu\). These triangles clustered in a characteristic way around their vertices, which fell into three categories, according as they were equivalent in the \(\omega\) half-plane to \(\omega=i\), \(\varrho\), or \(i\infty\). Since from now on we shall very often have to refer to these vertices of the triangles on \(F_\mu\), let us denote those equivalent to \(i\) simply by \(a_1\), \(a_2\), \(a_3\), \(\cdots\) and call them collectively the points \(a\) of \(F_\mu\). Likewise, we shall call the vertices equivalent to \(\varrho\) \NFolio{I}{345}simply the points \(b\), and finally those equivalent to \(i\infty\) the points \(c\) of \(F_\mu\), again using subscripts on \(b\) or \(c\) to distinguish different points of the same category. Now the character of our network of triangles showed itself above all in the following arrangements: \emph{An individual point \(a\) of our surface had either two or four elementary triangles lying side by side}\Fn{It is not quite a precise way of speaking to say that in such a case two “triangles” surround a point \(a\). Still, we shall keep the expression and thus regard such a point \(a\) as a vertex of two triangles that have an angle of 180° there.} \emph{around it; an individual point \(b\) likewise had either two or six, and an individual point \(c\), finally, had any even number of elementary triangles lying side by side around it.}

Notice now that, conversely, by specifying the fundamental polygon \(F_\mu\) we could have defined our subgroup \(\Gamma_\mu\); for the way the boundary curves of this polygon are assigned to each other determines a system of generating substitutions for \(\Gamma_\mu\), and so the subgroup itself. Equally well, though, we could think of \(\Gamma_\mu\) as defined by the closed surface \(F_\mu\), provided we also specify which double triangle of the surface is assigned to initial triangle 1 of the \(\omega\) half-plane. We can very easily spread the surface back out in the \(\omega\) half-plane: first we cut the double triangle in question out of the surface and spread it over double triangle 1 of the half-plane, then take the elementary triangles off the surface one by one and attach them in the right places in the \(\omega\) half-plane. We can carry out this procedure in a great many different ways; but it follows at once from the discussion in \Go{en-1-2-5-s9}{§ 9} of the preceding chapter (\Go{en-f-I-328}{p. 328} ff.) that the corresponding subgroup \(\Gamma_\mu\) remains entirely unchanged. In fact, all the polygons of the \(\omega\) half-plane that we may get by taking off the elementary triangles in different ways can be made from one of them, for example from the original polygon \(F_\mu\), by a \emph{permitted modification}.

If, however, instead of assigning double triangle 1 of the surface to initial triangle 1 of the half-plane, we had assigned some other double triangle, say \(V_k\), to it and then spread the surface out in the half-plane on the basis of that assignment, we would clearly have got a polygon \(F_\mu'\) made from \(F_\mu\) above by the substitution \(V_k^{-1}\). But by \Go{en-1-2-5-s5}{§ 5} of the \NFolio{I}{346}preceding chapter (\Go{en-f-I-318}{p. 318}), this polygon \(F_\mu'\) is the polygon of the subgroup \(\Gamma_\mu'=V_k^{-1}\Gamma_\mu V_k\) conjugate to \(\Gamma_\mu\), and so we have the theorem: \emph{The closed surface \(F_\mu\) defines the given subgroup \(\Gamma_\mu\) or a conjugate subgroup, according as we assign double triangle \(1\) of the surface or another one to double triangle \(1\) of the half-plane.}

These considerations now lead us easily to the main theorem we are after. Let us now be given an entirely arbitrary closed surface, covered by a network of \(2\mu\) triangles with the characteristic arrangements that we recognized a moment ago in the surfaces \(F_\mu\): \emph{In the sense of our preceding discussion, this independently given closed surface always defines, by its triangle tessellation, a system of conjugate subgroups of the modular group of index \(\mu\); we single out one of them by assigning a particular double triangle of the surface to double triangle \(1\) of the half-plane.} From now on we shall call the main theorem in this form the “branching theorem,” though we shall not show the full meaning of the name until later\Fn{Cf. Math. Ann. vol. 14, p. 128 (note).}. Let us call the independently given surface \(F_\mu\) at once. In any particular case it will be easy to sort the vertices of its tessellation into the three categories and then, as above, to call them again the points \(a\), \(b\), \(c\). Finally, let us also take the elementary triangles of the surface to be shaded and unshaded alternately in the proper order. We now have our surface \(F_\mu\) in a form well suited to the proof of the branching theorem.

\SecHead{\SecMark{1-2-6-s2}{§ 2. Establishing a relation between the divided surface Fμ and the ω half-plane}}{§ 2.}{Establishing a relation between the divided surface \(F_\mu\) and the \(\omega\) half-plane.}
Before we go on to the proof of the branching theorem itself, let us establish a definite relation between the given surface \(F_\mu\) and the \(\omega\) half-plane by a procedure we have used several times before. First we assign any shaded triangle of the tessellation on \(F_\mu\) to the shaded initial triangle of the \(\omega\) half-plane. We are to match its vertices \(a\), \(b\), \(c\) with the points \(\omega=i\), \(\varrho\), \(i\infty\) in that order, and let the remaining points of the two triangles correspond one-to-one by any continuous rule. We then go further in the same way: neighboring triangles on \(F_\mu\) are always to correspond to triangles of the \NFolio{I}{347}modular tessellation that are neighbors in the same sense, and conversely. If we find that two different modular triangles correspond to the same triangle of the surface \(F_\mu\), we again match the interior points so that equivalent points of the two modular triangles correspond to the same point of the surface. Since the surface and the half-plane both carry “connected” networks of triangles, we shall find in this way that at least one modular triangle is assigned to every triangle of \(F_\mu\), and conversely that at least one triangle of the surface is assigned to every modular triangle.

Let \(\omega\) and \(p\) now be any two corresponding points of the half-plane and the surface, and let us look more closely at how their neighborhoods are related. We shall do this by going around one point on a small circular path and watching how the corresponding circuit around the other point turns out. If the two points \(\omega\), \(p\) are not vertices of their respective tessellations, things are very simple: \emph{one circuit around \(\omega\) then entails one circuit around \(p\), and conversely.} The same is true if \(p\) is a point \(a\) or \(b\), provided that the number of triangles around \(p\), that is, 4 or 6, is the same as the number surrounding the corresponding point \(\omega\). But things change in this case if \(p\) is surrounded by only two triangles, as can also happen: \emph{then one circuit around \(\omega\) takes us two or three times around \(p\), according as \(p\) is a point \(a\) or \(b\).} Finally, the points \(c\) play a special part here. If \(p\) is one of these, the corresponding point \(\omega\) (leaving aside the particular value \(\omega=i\infty\)) is a rational point on the real axis, \(\omega=\frac{\alpha}{\gamma}\). The \(2n\) elementary triangles that join up in a cycle around \(p\) are then assigned to the triangles of the region \(B\left(\frac{\alpha}{\gamma}\right)\)\Fn{Here we return to the notation of II, 2 \Go{en-1-2-2-s11}{§ 11}, \Go{en-f-I-235}{p. 235}.}, which now plays the part of the neighborhood of \(\omega=\frac{\alpha}{\gamma}\). Once the paths to the points \(c\) and \(\frac{\alpha}{\gamma}\) have given us an assignment of one of the \(2n\) triangles around \(c\) to a particular triangle of \(B\left(\frac{\alpha}{\gamma}\right)\), \emph{the neighborhood of \(c\) now stands in a one-to-\(\infty\) correspondence with \(B\left(\frac{\alpha}{\gamma}\right)\).} Indeed, we clearly find that each triangle of \(B\left(\frac{\alpha}{\gamma}\right)\) is assigned \emph{one} triangle in the neighborhood of \(c\), but that one of the latter is assigned infinitely many in \(B\left(\frac{\alpha}{\gamma}\right)\), \NFolio{I}{348}spaced at intervals of \(2n\) elementary triangles in the fan of triangles \(B\left(\frac{\alpha}{\gamma}\right)\).

Let us again take an arbitrary point \(\omega\) in the “interior” of the half-plane, with \(p\) a corresponding point on \(F_\mu\). From \(\omega\) let us draw a small closed path leading back to \(\omega\) and not crossing itself. It may run in a single modular triangle, may pass into neighboring triangles, and may even go around a point equivalent to \(\varrho\) or \(i\). We take the path in the direction that goes around the little region it encloses in the \emph{positive} sense. Let us look at the corresponding path traced by the associated point on \(F_\mu\). From what we have just seen, this path will clearly be closed too and so lead back to \(p\), whether or not it happens to go several times around a single point \(a\) or \(b\) of the surface \(F_\mu\). Now let \(\omega'\) and \(p'\) be any two corresponding points on our two closed paths. Let us take \(\omega'\) as the starting point of a similar closed path. At first we go a little way along the path already drawn, in the reverse direction; after that, we do not mean to meet the first path again until we reach the endpoint \(\omega'\). The new path encloses a small region in the \(\omega\) half-plane that joins the first enclosed region along the stretch we have now traversed twice. Likewise, on \(F_\mu\) we first go a little way from \(p'\) along the line already drawn, in the opposite direction, then turn off and come back to \(p'\) on a closed path. If we now start from \(\omega\) in the half-plane and follow the two closed paths without a break, keeping the direction of travel as before, we can clearly skip the stretch traced twice and get a larger closed path starting at \(\omega\). Corresponding to it, we clearly have a path on \(F_\mu\) starting at \(p\) and likewise \emph{closed}. But the \(\omega\) half-plane is a “simply” connected region, so by continuing in this way we can arrive at \emph{any} closed path in the half-plane starting at \(\omega\). We thus get the important theorem: \emph{In this relation between the surface \(F_\mu\) and the \(\omega\) half-plane, every path on the} \NFolio{I}{349}\emph{surface \(F_\mu\) corresponding to a closed path in the half-plane is likewise closed.} Let us add explicitly that the closed path in the half-plane may cross itself however it pleases. For in that case it can always be put together from several closed paths that do not cross themselves; and if the theorem just stated holds for each of these separately, it clearly holds for the whole path they make up.

Let us draw an important conclusion from this result at once. Suppose that, by the rule laid down at the beginning of the section, we find a particular triangle on \(F_\mu\) assigned to a modular triangle picked out at will. However we then go on to assign triangles of \(F_\mu\) to neighboring modular triangles by our agreed rule of continuity, if we return to the modular triangle in question along any closed path in the \(\omega\) half-plane, we find the very same triangle on \(F_\mu\) assigned to it again; for we must then have traced a closed path on \(F_\mu\) too. We have thus proved the theorem on which everything that follows rests: \emph{In this relation between the surface \(F_\mu\) and the \(\omega\) half-plane, only a \Sp{single} triangle of the surface \(F_\mu\) is ever assigned to any triangle of the half-plane.}

Conversely, we need not stop to prove that infinitely many modular triangles correspond to a triangle of \(F_\mu\), and hence that a closed path on the surface by no means always corresponds to closed paths in the half-plane.

\SecHead{\SecMark{1-2-6-s3}{§ 3. Spreading the surface Fμ out in the ω half-plane; proof of the branching theorem; immediate applications}}{§ 3.}{Spreading the surface \(F_\mu\) out in the \(\omega\) half-plane; proof of the branching theorem; immediate applications.}
What we have just learned makes it very easy now to verify the branching theorem stated in \Go{en-1-2-6-s1}{§ 1}. To do so, let us spread the surface \(F_\mu\) out in the \(\omega\) half-plane as follows. We cut out of the surface the shaded elementary triangle of \(F_\mu\) that we assigned to the shaded initial triangle of the modular tessellation, and spread it over that triangle. Then we cut off another triangle at the opening we have made in the surface and attach it to the triangle already transferred to the \(\omega\) half-plane. We go on until all \(2\mu\) triangles of the surface have been transferred. No two different triangles of \(F_\mu\) can be spread over the same modular triangle, for otherwise, in the relation between surface and half-plane examined in the preceding section, that modular triangle would have two triangles of \(F_\mu\) \NFolio{I}{350}assigned to it. \emph{We thus get in the half-plane a connected complex of \(2\mu\) elementary triangles lying side by side,} though it can take very different shapes depending on the order in which we took the triangles off \(F_\mu\). Let us call our complex of triangles the \emph{polygon \(F_\mu\).}

The polygon \(F_\mu\) will have a number of free boundary curves assigned to each other in pairs; indeed, we always assign to each other the two boundary curves whose images on \(F_\mu\) coincide. Let us imagine the lines of the tessellation of \(F_\mu\) that give the boundary curves of the polygon marked more heavily, or simply cut \(F_\mu\) open along those lines. Any modular triangle right at the boundary but outside the polygon \(F_\mu\) now clearly corresponds, in the sense of the preceding section, to a triangle of the surface lying along one of the cuts we have just made. When we spread the surface out in the half-plane, this triangle in turn went to a certain triangle right at the boundary but inside the polygon. The modular substitution of the first kind that takes the first of these triangles to the third is clearly just the one that transforms one of the two boundary curves of the polygon \(F_\mu\) in question into the other. In this way we now set up the whole system of modular substitutions of the first kind that express the correspondence between the boundary curves of the polygon \(F_\mu\). Let these modular substitutions of the first kind be denoted by
\[v_1, v_2, \cdots, v_{m-1}, v_m.\tag{1}\]

Now let an arbitrary point \(\omega\) go to \(\omega'=v_k(\omega)\) under one of these operations \(v_k\), and let us imagine \(\omega\) and \(\omega'\) joined by a path in the \(\omega\) half-plane. \emph{This path will then always go over to a closed curve on the surface.} For as we saw just now in introducing \(v_k\), two particular modular triangles \(V\) and \(V'=v_kV\) correspond to the same double triangle of the surface \(F_\mu\). From the way we have paired the surface \(F_\mu\) with the \(\omega\) half-plane, it follows at once that the two double triangles \(V'S\) and \(VS\) correspond to the same double triangle of the surface \(F_\mu\), and likewise that \(V'T\) and \(VT\) are assigned to one and the same double triangle of the surface. By a quite familiar argument we conclude that any two points \(\omega\) and \(\omega'=v_k(\omega)\) of the half-plane are assigned one and the same point of the surface \(F_\mu\).

Let us now make a permitted modification, which we can clearly carry out on our polygon \(F_\mu\) just as well \NFolio{I}{351}as we did earlier on the fundamental polygons of the subgroups, and reshape the polygon \(F_\mu\) so that the \(2\mu\) elementary triangles come together in \(\mu\) double triangles of the modular tessellation\Fn{We are thinking, then, of making the same change to \(F_\mu\) here as we made on \Go{en-f-I-281}{p. 281} to the polygon \(F_6\) studied there.}. Let these be the double triangles 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) of the modular tessellation, names that we at once take over for the double triangles of the surface \(F_\mu\) as well.

Now by composing and repeating the substitutions (1), we generate a group \(\Gamma'\) contained as a subgroup in the modular group \(\Gamma\) (it might even coincide with the group \(\Gamma\) itself, a possibility that for the moment we must still allow). Let 1, \(v_{m+1}\), \(v_{m+2}\), \(\cdots\) denote the new substitutions in \(\Gamma'\), counting the identity among them. Since \emph{every} boundary curve of the polygon \(F_\mu\) has been assigned to another one (by a substitution (1)), we can repeat without change the argument on \Go{en-f-I-312}{p. 312} and show that for \emph{every} point \(\omega'\) of the half-plane there is at least \emph{one} point \(\omega\) in the polygon \(F_\mu\) equivalent to it with respect to \(\Gamma'\). Now let \(\omega'\) lie in the double triangle \(V\) of the half-plane, and let the relatively equivalent point \(\omega\) belong to the double triangle \(V_k\) inside \(F_\mu\). Then \(V\) can be represented in the form
\[V=v_iV_k,\tag{2}\]
since \(\omega'\) and \(\omega\) were to be equivalent with respect to \(\Gamma'\). But a path from \(\omega\) to \(\omega'\) goes over on the surface \(F_\mu\) to a closed path, since it corresponds to an operation \(v\). Thus \(V_k\) is the very double triangle of \(F_\mu\) that in the preceding section we found was uniquely assigned to the modular triangle \(V\). In (2), then, once \(V\) is given, \(V_k\) and hence the substitution \(v_i=VV_k^{-1}\) are uniquely determined as well. We thus have the important theorem: \emph{Every modular substitution of the first kind has one and only one representation in the form} (2).

Now imagine a table made from the modular substitutions \(v_i\), \(V_k\) we are discussing here, matching in outward form the table (1), \Go{en-f-I-309}{p. 309}. From what we have said, it lists \emph{every} modular substitution of the first kind, and lists each only \emph{once,} with the substitutions of the group \(\Gamma'\) in the first row. These three properties of our table suffice to identify it as the table belonging to the subgroup \(\Gamma'\) in the sense of \Go{en-1-2-5-s1}{§ 1} of the preceding chapter (\Go{en-f-I-308}{p. 308}). We thus \NFolio{I}{352}have the result: \emph{\(\Gamma'\) is by no means identical with the whole group \(\Gamma\), but is a subgroup \(\Gamma_\mu\) of index \(\mu\) in it. We recognize 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) as a system of representatives for it, the polygon \(F_\mu\) as a fundamental domain, the substitutions \(v_1\), \(v_2\), \(\cdots\), which pair up the edges of the fundamental domain, as a system of generating substitutions, and finally the surface \(F_\mu\) as the closed surface belonging to \(\Gamma_\mu\) in the sense of § \(9\) of the preceding chapter.} This completes the proof of the branching theorem. That we can now reverse everything we did in the preceding chapter, that in particular we can define a normal subgroup \(\Gamma_\mu\) by a regularly divided surface \(F_\mu\), and so on, are consequences that follow at once from \Go{en-1-2-6-s1}{§ 1}, \Go{en-f-I-344}{p. 344} ff. Above all, though, we must also recall that the \(\omega\) half-plane is covered once and without gaps by infinitely many regions \(F_\mu\), \(F_\mu^{(1)}\), \(F_\mu^{(2)}\), \(\cdots\), which we assign, by \Go{en-1-2-5-s3}{§ 3} of the preceding chapter (\Go{en-f-I-314}{p. 314}), to the operations 1, \(v_1\), \(v_2\), \(\cdots\) of the subgroup \(\Gamma_\mu\) we have found. This gives us the most convenient picture of the 1-to-\(\infty\) correspondence of the “surface” \(F_\mu\) with the \(\omega\) half-plane that we set out in the preceding section; for the regions \(F_\mu\), \(F_\mu^{(1)}\), \(\cdots\) do indeed represent all the infinitely many images of the surface in the \(\omega\) half-plane.

The branching theorem thus gives us an entirely general means of defining the subgroups of the modular group; in this way we can get at all of them. Listing all the subgroups of a given finite index \(\mu\), for example, now presents itself as a task we can carry out. In doing so, though, we would do better to work at once with the polygons \(F_\mu\) instead of the closed surfaces. We would first put together all the possible complexes of \(\mu\) double triangles that can be built, say, starting at initial triangle 1. For each complex we would then have to specify a correspondence between the boundary curves meeting the one condition that, when we pass to the corresponding closed surface \(F_\mu\), the arrangement of its triangles meets the hypotheses of the branching theorem. For a given complex of triangles, this correspondence may still be set up in a great many different ways. Once completed in this way, each polygon \(F_\mu\) defines a subgroup \(\Gamma_\mu\), but all polygons that can be made from one another by permitted modifications define the same \(\Gamma_\mu\). From the line of thought we have just followed, one easily sees \emph{that only finitely many subgroups \(\Gamma_\mu\) of finite index \(\mu\)} \NFolio{I}{353}\emph{exist;} but it takes very little practice with the modular tessellation to see that for numerical values of \(\mu\) that are not particularly small, the number of corresponding \(\Gamma_\mu\) soon becomes extraordinarily large.

\SecHead{\SecMark{1-2-6-s4}{§ 4. The spherical nets of the regular solids and the normal subgroups of genus p=0 of the modular group Γ}}{§ 4.}{The spherical nets of the regular solids and the normal subgroups of genus \(p=0\) of the modular group \(\Gamma\).}
Let us now put the direct method we have found for setting up subgroups of \(\Gamma\) to the use that comes most naturally after our earlier discussion. We consider the \emph{regular-symmetric triangle tessellations of the surface of the sphere} that occur in the theory of the regular solids. Among them, the tessellations of the dihedron with \(n=3\) (\Go{en-fig-1-013}{Fig. 13}, \Go{en-f-I-72}{p. 72}), of the tetrahedron (\Go{en-fig-1-029}{Fig. 29}, \Go{en-f-I-104}{p. 104}), of the octahedron (\Go{en-fig-1-015}{Fig. 15}, \Go{en-f-I-76}{p. 76}), and of the icosahedron (\Go{en-fig-1-031}{Fig. 31}, \Go{en-f-I-106}{p. 106}) clearly meet the hypotheses of the branching theorem. \emph{Those tessellations of the sphere thus define four subgroups \(\Gamma_6\), \(\Gamma_{12}\), \(\Gamma_{24}\), and \(\Gamma_{60}\) of the modular group \(\Gamma\) that are normal in the extended modular group \(\overline{\Gamma}\). The genus of these four subgroups is \(p=0\), and their respective branching schemes can already be found in the table} (5) \Go{en-f-I-342}{p. 342}\emph{. The finite groups \(G_6\), \(G_{12}\), \(G_{24}\), \(G_{60}\) corresponding to our groups are holohedrically isomorphic to the groups of rotations that carry the respective regular solids into themselves}\Fn{The \(\Gamma_6\) that occurs here is identical with the subgroup \(\Gamma_6\) studied in the chapter before last.}. Each of these four groups can thus be related isomorphically to the modular group in the familiar way, and the same relation holds between the groups of the four regular solids enlarged by reflections on the one hand and the extended modular group \(\overline{\Gamma}\) on the other. Let us add \emph{that besides those four subgroups \(\Gamma_\mu\) there are no other normal subgroups of genus \(p=0\) in the modular group \(\Gamma\)} (so that there is always only \emph{one} subgroup corresponding to each entry in the scheme given on \Go{en-f-I-342}{p. 342}). We shall discuss this theorem, which rests on \Go{en-1-2-5-s12}{§ 12} of the preceding chapter, further in the next part\Fn{See the discussion of Galois Hauptmoduln in the next part, and alongside it the discussion in “Ikos.” p. 117 ff. Cf. also the corresponding discussion in vol. 14 of Math. Ann. p. 149 ff.}.

Above all, we shall now also want to see the fundamental polygons for the groups we have just found, set out in as convenient a form as possible. Since, as we have already indicated, \(\Gamma_6\) was dealt with in \NFolio{I}{354}the chapter before last, we go straight to \(\Gamma_{12}\), and in \Go{en-fig-1-080}{Fig. 80} we have reproduced, in a slightly different position, the tetrahedral tessellation of the plane already shown in \Go{en-fig-1-028}{Fig. 28}, \Go{en-f-I-104}{p. 104}. We have drawn in heavier lines those sides of the triangles that are to give the boundary curves when we pass to the polygon \(F_{12}\). If, then, we assign to the initial triangle of the modular tessellation, say, the shaded tetrahedral triangle at the upper left in \Go{en-fig-1-080}{Fig. 80} that stretches toward the point at infinity of the underlying complex plane, the sphere (or plane) \(F_{12}\) with its tetrahedral tessellation bends back into the fundamental polygon \(F_{12}\) of \(\Gamma_{12}\) shown in \Go{en-fig-1-081}{Fig. 81}. We have also marked in the figure itself which boundary curves of this polygon belong together. From this information we calculate \emph{the following generating substitutions of the normal subgroup \(\Gamma_{12}\):}
\[v_1=\begin{pmatrix} 1, & 3 \\ 0, & 1 \end{pmatrix},\quad v_2=\begin{pmatrix} 1, & 0 \\ -3, & 1 \end{pmatrix},\quad v_3=\begin{pmatrix} -2, & 3 \\ -3, & 4 \end{pmatrix},\quad v_4=\begin{pmatrix} 4, & 3 \\ -3, & -2 \end{pmatrix},\tag{1}\]
which we have also marked where they belong in \Go{en-fig-1-081}{Figure 81}.

\Figure{1-080}{Fig.~80.}
We shall deal rather more briefly with the two remaining groups \(\Gamma_{24}\) and \(\Gamma_{60}\), since clearly we have only to deform the octahedral and icosahedral tessellations in much the same way as we have just deformed the tetrahedral tessellation. Thus for \(\Gamma_{24}\) we find the fundamental polygon \(F_{24}\) shown in \Go{en-fig-1-082}{Fig. 82}, laid out as clearly as possible. From the correspondence between the boundary curves of \(F_{24}\) already indicated in the figure, we find that the following substitutions are \emph{generators of the subgroup \(\Gamma_{24}\):} \NFolio{I}{355}\[v_1=\begin{pmatrix} 1, & 4 \\ 0, & 1 \end{pmatrix},\quad v_2=\begin{pmatrix} 1, & 0 \\ -4, & 1 \end{pmatrix},\quad v_3=\begin{pmatrix} -3, & 4 \\ -4, & 5 \end{pmatrix},\quad v_4=\begin{pmatrix} -7, & 16 \\ -4, & 9 \end{pmatrix},\quad v_5=\begin{pmatrix} -11, & 36 \\ -4, & 13 \end{pmatrix}.\tag{2}\]

\Figure{1-081}{Fig.~81.}
The two polygons \(F_{12}\) and \(F_{24}\) we have thus found can be built up from six and eight strips, respectively, alternately symmetric and congruent, each strip lying between two successive straight lines of the modular tessellation. In the same way we find that the polygon \(F_{60}\) of the subgroup \(\Gamma_{60}\), which comes from the icosahedron, is built up from ten strips set side by side, alternately symmetric and congruent. It will therefore be enough, to save space, if we draw this polygon \(F_{60}\) only \NFolio{I}{356}in part, as we have done in \Go{en-fig-1-083}{Fig. 83}. If we consult the icosahedral tessellation given above in \Go{en-fig-1-030}{Fig. 30}, \Go{en-f-I-105}{p. 105}, we can easily determine the order in which the boundary curves of \(F_{60}\) are assigned to each other, and from that we find, finally, the following \emph{system of generators for the subgroup \(\Gamma_{60}\):}
\[\begin{gathered} v_1=\begin{pmatrix} 1, & 5 \\ 0, & 1 \end{pmatrix},\quad v_2=\begin{pmatrix} 1, & 0 \\ -5, & 1 \end{pmatrix},\quad v_3=\begin{pmatrix} -4, & 5 \\ -5, & 6 \end{pmatrix},\quad v_4=\begin{pmatrix} 6, & 5 \\ -5, & -4 \end{pmatrix}, \\ v_5=\begin{pmatrix} -9, & 20 \\ -5, & 11 \end{pmatrix},\quad v_6=\begin{pmatrix} 11, & 20 \\ -5, & -9 \end{pmatrix},\quad v_7=\begin{pmatrix} -9, & 5 \\ -20, & 11 \end{pmatrix},\quad v_8=\begin{pmatrix} 11, & 5 \\ -20, & -9 \end{pmatrix}, \\ v_9=\begin{pmatrix} -29, & 45 \\ -20, & 31 \end{pmatrix},\quad v_{10}=\begin{pmatrix} 31, & 45 \\ -20, & -29 \end{pmatrix},\quad v_{11}=\begin{pmatrix} 49, & 120 \\ 20, & 49 \end{pmatrix}. \end{gathered}\tag{3}\]

\Figure{1-082}{Fig.~82.}
\Figure{1-083}{Fig.~83.}
\SecHead{\SecMark{1-2-6-s5}{§ 5. On the subgroups Γₙ corresponding to the functions s(12, 13, 1n; J)}}{§ 5.}{On the subgroups \(\Gamma_{\{n\}}\) corresponding to the functions \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right)\).}
In the third chapter of the first part, the irrationalities of the regular solids we have just considered formed the first four members of the series of \(s\)-functions \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right)\), \((n=2,\penalty300  3,\penalty300  4,\penalty300  \cdots)\). They also exhaust the \(s\)-functions that belonged to the first kind in the sense of our earlier discussion (cf. \Go{en-f-I-102}{p. 102}). Next in the series, as its fifth member, came an \(s\)-function of the second kind for \(n=6\), while all the rest, for \(n>6\), belonged to the third kind. Let us now pick any \(s\)-function with \(n\geqq 6\) out of the series and call its triangle tessellation simply the “tessellation \((2, 3, n)\).” Moreover, for ease of expression, let us fix the shaded initial triangle of the tessellation \((2, 3, n)\) so that the two sides enclosing the angle \(\frac{\pi}{n}\) are straight, while the vertex of this angle lies at zero in the complex \(s\)-plane. For \(n>6\), let us always choose the third side of the initial triangle so that the orthogonal circle arising in these cases for the tessellation \((2, 3, n)\) coincides with the unit circle in the complex \(s\)-plane. Finally, let us orient our initial triangle so that the side common to its angles \(\frac{\pi}{n}\) and \(\frac{\pi}{2}\) lies along the negative imaginary \(s\)-axis. These are all choices we already made above, in \Go{en-fig-1-033}{Fig. 33} (\Go{en-f-I-109}{p. 109}), for \(n=7\).

Now it is very interesting \emph{that the arrangement of the triangles in the tessellation \((2, 3, n)\) meets exactly the hypotheses of the branching theorem, and that we can in fact apply the theorem to our tessellation \((2, 3, n)\) just} \NFolio{I}{357}\emph{as well as to any surface \(F_\mu\) with a finite number of triangles.} To show this in more detail, let us make the initial triangle of the tessellation \((2, 3, n)\) correspond to the initial triangle of the modular tessellation. Following the rule of \Go{en-1-2-6-s2}{§ 2}, we can then be sure of finding at least one triangle of either tessellation assigned to every triangle of the other, all the more so because this time we have simply connected tessellations on \emph{both} sides. Here too, in keeping with our earlier discussion, we take the interior points of any such pair of triangles to correspond. The points \(a\) and \(b\) of the tessellation \((2, 3, n)\) are surrounded by four and six elementary triangles, respectively, just as in the \(\omega\) half-plane. So once we have found by our rules two particular corresponding points in the two tessellations in \(\omega\) and \(s\), leaving aside for now only the points \(c\) for \(s\) and thus the rational points of the real axis for \(\omega\), it is immediately clear \emph{that the neighborhoods of these two points correspond one-to-one.} In particular, from now on we shall take the neighborhood of a point \(s\) to be the inside of a circle centered at \(s\) and reaching just as far as the nearest point \(c\) of the tessellation, and we fix the neighborhood of the corresponding point \(\omega\) so that it corresponds one-to-one to that of \(s\).

Things are different if the first of the two points \(s\), \(\omega\) is a vertex \(c\) of the tessellation, in which case \(\omega\) is a rational point \(\frac{\alpha}{\gamma}\) on the real axis. We take as the neighborhood of this point \(s\) the ring of \(2n\) triangles around it, and we find, as discussed at length before (\Go{en-f-I-347}{p. 347}), that this ring stands in a 1-to-\(\infty\) correspondence with the region \(B\left(\frac{\alpha}{\gamma}\right)\). Indeed, suppose we find one of the \(n\) double triangles at the point \(c\) in question assigned to the modular triangle \(V\) with cusp \(\omega=\frac{\alpha}{\gamma}\). Then a single circuit around that point \(c\), say in the positive sense, takes us back to the same double triangle of the tessellation \((2, 3, n)\), whereas the corresponding path in the region \(B\left(\frac{\alpha}{\gamma}\right)\) leads from the double triangle \(V\) to the new double triangle \(VS^n\). We get the latter from the double triangle \(V\) simply by applying to \(V\) the parabolic modular substitution \(VS^nV^{-1}\) of amplitude \(n\). Let us keep this theorem in mind: \emph{A single closed circuit around a point \(c\) of the tessellation \((2, 3, n)\), however it is transferred to the} \NFolio{I}{358}\emph{\(\omega\) half-plane, gives a path there that is not closed, with starting point \(\omega\) and endpoint}
\[\omega'=S_k^n(\omega),\tag{1}\]
\emph{where \(S_k\) is a certain parabolic substitution of amplitude \(+1\) whose fixed point corresponds to the point \(c\) we went around.}

The discussion in \Go{en-1-2-6-s2}{§ 2} now gives us the theorem that any closed path we can draw in the \(\omega\) half-plane always gives a closed path in the tessellation \((2, 3, n)\). Here we could even go the other way and show by the same means that a closed path in the tessellation \((2, 3, n)\) that can be shrunk to a point without being drawn across a point \(c\) can only correspond to a “closed” path in the \(\omega\) half-plane. As above, we also conclude: \emph{A modular triangle is always assigned only a \Sp{single} triangle of the tessellation \((2, 3, n)\). But here too, infinitely many modular triangles correspond to a triangle of the latter.}

To go on without retracing the whole of our earlier argument, we shall now proceed as follows. All the linear substitutions of the first kind in the complex variable \(s\) that carry the tessellation \((2, 3, n)\) into itself form a group of infinite order, which we shall call \(G_{\{n\}}\), and whose substitutions we shall denote simply by 1, \(W_1\), \(W_2\), \(W_3\), \(\cdots\). In the usual way we name the double triangles of the tessellation \((2, 3, n)\) after these substitutions, just as we name the triangles of the modular tessellation by the modular substitutions \(V\). The relation between the two tessellations thus sets up a correspondence between \(G_{\{n\}}\) and the modular group \(\Gamma\) in which every modular substitution \(V\) is assigned a definite operation \(W\), and conversely every operation \(W\) is assigned infinitely many \(V\). From the relation between the two tessellations, it is then very easy to recognize this correspondence between the two groups \(G_{\{n\}}\) and \(\Gamma\) as an isomorphism. \emph{Accordingly, the operations \(1\), \(v_1\), \(v_2\), \(\cdots\) that correspond to the identity substitution \(1\) of the group \(G_{\{n\}}\) form a normal subgroup of index \(\infty\) in the modular group; we shall denote this subgroup by \(\Gamma_{\{n\}}\).}

If we now actually transfer the triangles of \((2, 3, n)\) to the \(\omega\) half-plane, they will make up a fundamental polygon there for \(\Gamma_{\{n\}}\), which we accordingly call \(F_{\{n\}}\)\Fn{For the tessellation \((2, 3, 6)\) it is still easy to carry out this operation of spreading it out over the \(\omega\) half-plane explicitly; cf. the paper by the \Sp{editor}, \emph{Über die ausgezeichneten Untergruppen vom Geschlechte \(p=1\), welche in der Gruppe der linearen \(\omega\)-Substitutionen enthalten sind,} Math. Ann. vol. 30, p. 345 (1887).}. Let \NFolio{I}{359}the double triangle \(W_k\) be spread over the double triangle \(V_k\). \emph{Then the modular substitutions \(1\), \(V_1\), \(V_2\), \(\cdots\) give us a system of representatives for \(\Gamma_{\{n\}}\).} In fact, in the tessellation \((2, 3, n)\) we have for our subgroup \(\Gamma_{\{n\}}\) of index \(\infty\) what the closed surface \(F_\mu\) is for a subgroup of finite index \(\mu\), and if we treat the operations of \(\Gamma_{\{n\}}\) as all identical to one another, the modular substitutions of the first kind reduce to the substitutions of the system just named, 1, \(V_1\), \(V_2\), \(\cdots\). Moreover, as a glance at the tessellation \((2, 3, n)\) shows, the group \(G_{\{n\}}\) can be extended by reflection in a circle of the tessellation \((2, 3, n)\). We conclude at once \emph{that the subgroup \(\Gamma_{\{n\}}\) of index \(\infty\) is normal not only in \(\Gamma\) but also in the extended modular group \(\overline{\Gamma}\)}\Fn{If we replace the modular tessellation by the triangle tessellation belonging to \(\Gamma_6\) (cf. \Go{en-fig-1-066}{Fig. 66}, \Go{en-f-I-273}{p. 273}), we can in fact use all the functions \(s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; \lambda\right)\) just as we used \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right)\) in the text. But we shall not pursue the subject, since this way we are led to normal subgroups only of \(\Gamma_6\), not of \(\Gamma\).}.

To calculate a system of generating substitutions for our subgroup \(\Gamma_{\{n\}}\), let us note that a path drawn in the \(\omega\) half-plane between two points equivalent with respect to \(\Gamma_{\{n\}}\) becomes a closed path in the tessellation \((2, 3, n)\), but that conversely every closed path \(C\) of the tessellation \((2, 3, n)\), however we transfer it, joins two relatively equivalent points \(\omega\) and \(\omega'=v_k(\omega)\) in the half-plane. Now if \(C\) can be shrunk to a point without being pulled across a point \(c\) of the tessellation, it corresponds, as we noted above, to the identity substitution \(v_k=1\). If, on the other hand, \(C\) encloses \emph{one} point \(c\) and goes around it, say, in the positive sense, then \(v_k=S_i^n\) is a parabolic substitution of amplitude \(+n\); if \(C\) encloses two points \(c\) in the positive sense, then \(v_k=S_i^nS_k^n\), and so on and so forth. We conclude at once: An arbitrary closed path through the tessellation \((2, 3, n)\), when transferred to the \(\omega\) half-plane, joins two points \(\omega\) and \(\omega'\):
\[\omega'=S_i^{\nu_in}S_k^{\nu_kn}S_l^{\nu_ln}\cdots S_r^{\nu_rn}(\omega),\tag{2}\]
where the \(\nu\) stand for arbitrary positive or negative integers. \emph{Thus a certain collection of parabolic substitutions of amplitude \(n\) forms a system of generators for \(\Gamma_{\{n\}}\).} On the other hand, as we know, all parabolic substitutions of the same amplitude are \NFolio{I}{360}conjugate to one another. Add to this that \(\Gamma_{\{n\}}\) is normal in \(\Gamma\), and we have the theorem that \emph{all} parabolic substitutions of amplitude \(n\) lie in \(\Gamma_{\{n\}}\). \emph{We can therefore be sure to generate the latter group \(\Gamma_{\{n\}}\) from the set of all these substitutions \(S_k^n\).} An easy calculation gives these operations explicitly in the form
\[S_k^n(\omega)=\frac{(1-\alpha\gamma n)\omega+\alpha^2n}{-\gamma^2n\omega+1+\alpha\gamma n},\tag{3}\]
where \(\alpha\), \(\gamma\) are to range over all pairs of relatively prime numbers.

\SecHead{\SecMark{1-2-6-s6}{§ 6. The role of the Γₙ in solving the fundamental group-theoretic problem; division of the subgroups into classes}}{§ 6.}{The role of the \(\Gamma_{\{n\}}\) in solving the fundamental group-theoretic problem; division of the subgroups into classes.}
The subgroups \(\Gamma_{\{n\}}\) are of great use in a systematic solution of the fundamental group-theoretic problem, as we shall now explain. Let a subgroup \(\Gamma_\mu\) of finite index \(\mu\) be given. We mark out a fundamental polygon for it in the \(\omega\) half-plane, and then at once fold this polygon together to make the closed surface \(F_\mu\). The tessellation of the surface \(F_\mu\) will have a definite, finite number of points \(c\), surrounded in turn by rings of \(2n_1\), \(2n_2\), \(2n_3\), \(\cdots\) elementary triangles. Now take any rational point \(\omega=\frac{\alpha}{\gamma}\) on the real axis, and suppose that it is equivalent with respect to \(\Gamma_\mu\) to the point \(c_i\) of \(F_\mu\) that is surrounded on the closed surface by \(2n_i\) elementary triangles. An argument like the one we had to make in the preceding section easily shows us that the parabolic substitution \(S_i^{n_i}\) of amplitude \(n_i\) with fixed point \(\frac{\alpha}{\gamma}\) belongs to the subgroup \(\Gamma_\mu\). Let us now apply the same argument to the other rational points \(\omega\) on the real axis. If we then denote the least common multiple of the numbers \(n_1\), \(n_2\), \(n_3\), \(\cdots\) introduced above by \(n\), we clearly have the result: \emph{All parabolic substitutions of amplitude \(n\) lie in \(\Gamma_\mu\).} But this means \emph{that \(\Gamma_{\{n\}}\) is contained in \(\Gamma_\mu\) as a subgroup.} At the same time all the parabolic substitutions that the individual point \(c_i\), as we may put it briefly, gives us for \(\Gamma_\mu\) have amplitudes divisible by \(n_i\). So it is also very easy to see \emph{that no earlier group \(\Gamma_{\{n-1\}}\), \(\Gamma_{\{n-2\}}\), \(\cdots\) can already lie in \(\Gamma_\mu\) \NFolio{I}{361}as a subgroup.} To give what we have just found a short name, we shall from now on call \(\Gamma_\mu\) \emph{a subgroup of class \(n\).}

The group \(G_{\{n\}}\) of operations 1, \(W_1\), \(W_2\), \(\cdots\) from the preceding section is, as we know, related to the modular group by an isomorphism of infinite merohedry. Thus the subgroups of the modular group that belong to class \(n\) clearly correspond one-to-one to the individual subgroups of the group \(G_{\{n\}}\). Instead of looking directly for subgroups of class \(n\) in the modular group, we can therefore put our problem this way: we are to break down \(G_{\{n\}}\) into all its subgroups. \emph{We have thus broken our fundamental group-theoretic problem into an infinite series of similar problems of a simpler kind, one for each value of \(n\).} In each of these problems the tessellation \((2, 3, n)\) plays the part that the modular tessellation itself plays in the problem as a whole; and we shall carry over to the subgroups of \(G_{\{n\}}\) all the definitions and procedures we introduced for the subgroups of the modular group.

The discussion we have just been through matters above all for the \emph{fundamental polygons} of the subgroups of class \(n\); let us therefore look at these polygons a little more closely. Let \(\Gamma_\mu\) be a subgroup of class \(n\) and finite index \(\mu\), with fundamental polygon \(F_\mu\) in the \(\omega\) half-plane. Let us now transfer this polygon to the tessellation \((2, 3, n)\), using the relation set up between the \(\omega\) half-plane and the tessellation \((2, 3, n)\). No two double triangles of \(F_\mu\) can then lie over the same double triangle of the tessellation \((2, 3, n)\); they would be equivalent with respect to \(\Gamma_{\{n\}}\) and hence also with respect to \(\Gamma_\mu\), and as such could not \emph{both} belong to the polygon \(F_\mu\). In this way we get a polygon \(F_\mu'\) of the tessellation \((2, 3, n)\) made up of \(\mu\) double triangles, with boundary curves assigned to one another by those operations of \(G_{\{n\}}\) that the isomorphism assigns to certain of the generators of \(\Gamma_\mu\). \emph{\(F_\mu'\) is therefore the fundamental polygon of the subgroup of \(G_{\{n\}}\) that corresponds to \(\Gamma_\mu\).} Just as in the \(\omega\) half-plane, by reproducing \(F_\mu'\) over and over in accordance with the pairing of the edges, we shall accordingly cover the tessellation \((2, 3, n)\) once and completely with polygons \(F_\mu'\). Indeed, you will already have noticed that the polygon \(F_\mu'\) meets the conditions of a branching theorem for the tessellation \((2, 3, n)\). Clearly we can state that theorem here just as we did above for the modular tessellation itself, except that for the points \NFolio{I}{362}\(c\) we have one further condition; \emph{in fact, the number of double triangles that surround an individual point \(c\) on the closed surface must be a divisor of \(n\).} And it was from just this point of view that we introduced the division of the subgroups into classes above.

The value of these considerations lies in the difference in shape between our two polygons \(F_\mu\) and \(F_\mu'\). We have pointed out more than once that for most of the uses we shall make of fundamental polygons, all that matters is the way the double triangles are arranged. For these purposes, then, \(F_\mu'\) certainly serves us just as well as \(F_\mu\). What matters, though, is that the polygon \(F_\mu'\) spread out in the tessellation \((2, 3, n)\) is always much easier to take in than \(F_\mu\). \emph{In fact, for most of the investigations to come, we shall find it an advantage to use it in place of the original polygon in the \(\omega\) half-plane.} At first, of course, one might think it best to work with the \emph{closed} surface \(F_\mu\) throughout, since there are then no open boundary curves at all to deal with. The trouble, though, is that a closed surface of higher genus \(p\), divided into a great many triangles, is hard to picture directly. In contrast, we shall show in the following sections, by working through a couple of examples in detail, just how easy it is to handle polygons that lie in the tessellation \((2, 3, n)\). For this purpose we shall do well to use normal subgroups, since after all we meant to give them our attention first in listing the subgroups. Let us first, then, insert here a few general remarks about normal subgroups of class \(n\).

From \Go{en-1-2-5-s8}{§ 8} of the preceding chapter we know that every nonnormal subgroup of the modular group of finite index \(\mu\) contains a subgroup \(\Gamma_{\mu'}\), also of finite index \(\mu'\), that is normal in the whole group \(\Gamma\). \emph{If \(\Gamma_\mu\) is of class \(n\), then so is \(\Gamma_{\mu'}\).} For since \(\Gamma_{\{n\}}\) is normal, it is contained in every subgroup conjugate to \(\Gamma_\mu\) and hence belongs to the group \(\Gamma_{\mu'}\) too. \emph{That every normal subgroup of class \(n\) has the branching scheme \(\{2, 3, n\}\)} should also be clear without further argument.

A systematic way to deal with the problem underlying the whole of this \NFolio{I}{363}part would be to examine the classes belonging to the various values of \(n\) in turn. From what we have said, for each class we would first have to identify the relevant normal subgroups and then go from each such normal subgroup to the nonnormal ones, following \Go{en-1-2-5-s8}{§ 8} of the preceding chapter. As we just said, the fundamental polygons of the normal subgroups of class \(n\) all have the branching scheme \(\{2, 3, n\}\). If we fit them into the tessellations \((2, 3, n)\), the only boundary curves that will still be open are those that in the original form in the \(\omega\) half-plane corresponded to one another by \emph{hyperbolic} modular substitutions. This, as we shall soon see, gives us an extraordinary advantage.

Let us say something here at once about the lowest values of \(n\). For the first cases \(n=2\), 3, 4, 5, \(G_{\{n\}}\) is again one of the groups \(G_6\), \(G_{12}\), \(G_{24}\), \(G_{60}\) of the regular solids, whose decomposition into their respective subgroups was already carried out in Vorlesungen über das Ikosaeder. The class \(n=6\) stands on its own: here we have the tessellation \((2, 3, 6)\) of an \(s\)-function of the second kind. In this case it is still easy to see how things stand, and one can, for example, as we mention in passing, characterize all the normal subgroups in this class without much trouble\Fn{Some of these were given by Mr. Dyck in the paper \emph{“Über Aufstellung und Untersuchung von Gruppe und Irrationalität regulärer Riemann'scher Flächen,”} Math. Ann. vol. 17 p. 473 (1880), and others in his \emph{“Gruppentheoretische Studien,”} Math. Ann. vol. 20 p. 1 (1881); later they were studied in detail by the \Sp{editor}; cf. the paper already mentioned on \Go{en-f-I-358}{p. 358}.}. We know from the end of the preceding chapter (\Go{en-f-I-342}{p. 342}) that these subgroups are exactly those we elsewhere called the normal subgroups of genus \(p=1\). The remaining cases \(n=7\), 8, \(\cdots\) again have a character in common in that all of them are based on tessellations \((2, 3, n)\) of \(s\)-functions of the third kind. In the final sections of this chapter we shall take up in detail, from this point of view, an example for \(n=7\).

Although in the foregoing we have always dealt with subgroups \(\Gamma_\mu\) of finite index \(\mu\), nothing would keep us from speaking, when the occasion arises, of subgroups of class \(n\) \NFolio{I}{364}of index \(\infty\) as well. For clearly the subgroups of index \(\infty\) in \(G_{\{n\}}\) will give us such subgroups. We could likewise bring in the limiting case \(n=\infty\), when our first task would be to name the normal subgroups of class \(\infty\). All these have a branching scheme \(\{2, 3, \infty\}\), and \(G_{\{\infty\}}\) coincides with the whole modular group \(\Gamma\), while \(\Gamma_{\{\infty\}}\) consists of just the one operation \(\omega'=\omega\). But we must by no means suppose, as we mention here at the very end and quite in passing, that this \(\Gamma_{\{\infty\}}\), consisting only of the identity, is the only normal subgroup of class \(\infty\)\Fn{Normal subgroups of class \(\infty\) have been considered several times by the \Sp{editor}; cf. the paper \emph{“Über die Substitutionsgruppen, welche zu den aus dem Legendre'schen Integralmodul \(k^2(\omega)\) gezogenen Wurzeln gehören”} (especially \Go{en-1-2-6-s6}{§ 6}), Math. Ann. vol. 28 p. 99 (1886), and also \emph{“Über ausgezeichnete Untergruppen in der Gruppe der elliptischen Modulfunctionen”} (cf. above all the note to p. 232 there) Math. Ann. vol. 31 (1887).}.

\SecHead{\SecMark{1-2-6-s7}{§ 7. Discussion of a particular normal subgroup of class six and index 72}}{§ 7.}{Discussion of a particular normal subgroup of class six and index 72.}
The fundamental polygons in the \(\omega\) half-plane of the normal subgroups \(\Gamma_{\{n\}}\) discussed in \Go{en-1-2-6-s4}{§ 4} (\Go{en-f-I-353}{p. 353}) for the values \(n=2\), 3, 4, 5 could all be built out of \(2n\) strips, alternately mirror images and congruent copies. The shapes of the polygons let us see that the corresponding subgroups were permutable with the operations \(S\) and \(A\). If we now want to define subgroups of class \(n\) for larger values of \(n\) by their fundamental polygons in the \(\omega\) half-plane, and want them to be normal in the extended modular group \(\overline{\Gamma}\), it makes sense to choose the polygons in the same way, that is, to build them too out of \(2n\) vertical strips, alternately mirror images and congruent copies. Given the relation between the \(\omega\) half-plane and the \(s\)-tessellation, this amounts to arranging the corresponding polygons around the center \(s=0\) of the tessellation \((2, 3, n)\) so that they consist of \(2n\) sectors, alternately mirror images and congruent copies. Let us explain at once what this means, using the example we have in mind for \(n=6\).

The tessellation \((2, 3, 6)\), shown in the third drawing in \Go{en-fig-1-032}{Fig. 32} (\Go{en-f-I-107}{p. 107}), is particularly elementary in that it consists of straight-sided triangles. Of these, \NFolio{I}{365}we have fitted \(2\cdot 72\) together in \Go{en-fig-1-084}{Fig. 84}, alternately shaded and unshaded, to make a regular hexagon arranged symmetrically about the point \(s=0\). Let us now assign the opposite sides of this hexagon to each other in pairs, a convention also recorded beside \Go{en-fig-1-084}{Fig. 84}. If, for example, we slide the side marked 1 parallel to itself until it reaches side 4, we define, in the sense of chapter 1 of this part, a generating substitution for the subgroup of \(G_{\{6\}}\) belonging to our polygon. This subgroup can therefore be generated by three particular operations, and here it is especially easy to see how, by repeatedly applying these three generating operations to our hexagon, we gradually cover the whole \(s\)-plane with such hexagons, simply and without gaps. Indeed, all we are doing is composing operations that commute with each other pairwise.

\Figure{1-084}{Fig.~84.}
Let us now imagine bending our hexagon together, according to the correspondence of its boundary curves, into a closed surface \(F_{72}\)\Fn{It is by no means easy (nor does the text require it) to form a vivid picture of such a closed \(F_{72}\). This is precisely the advantage, noted above, of looking at the polygon fitted into the tessellation \((2, 3, n)\) rather than at closed surfaces. The same point comes out still more clearly in what we do for \(n=7\) in the next section.}. This \(F_{72}\) will then be covered by a division \NFolio{I}{366}into \(2\cdot 72\) alternately shaded and unshaded triangles. The triangles will cluster four at a time around 36 points \(a\), as can already be seen in part directly from the plane drawing in \Go{en-fig-1-084}{Fig. 84}. Only six particular points \(a\) of the closed surface lie on the lines that give the sides of the hexagon when the surface is spread out again in the \(s\)-plane. At each such point \(a\), two of the four surrounding triangles are separated from the other two, so that all four triangles that belong together in a given case come to lie on the boundary of the polygon. Further, the \(2\cdot 72\) triangles surround 24 points \(b\) of the closed surface, six triangles to a point, and this can be seen in every case in \Go{en-fig-1-084}{Fig. 84}. Finally, there are 12 points \(c\) on the surface, each surrounded by 12 elementary triangles of the tessellation. Seven of these twelve points can be seen in the interior of the hexagon in \Go{en-fig-1-084}{Fig. 84}, with all 12 of their triangles around them; three more points \(c\) come from the three pairs of opposite side midpoints of the hexagon; and finally the six vertices of the hexagon give the two remaining points \(c\): the vertices marked \(c_3\), \(c_4\), \(c_5\) in \Go{en-fig-1-084}{Fig. 84} give one of them, and the three vertices \(c_2\), \(c_6\), \(c_7\) give the other.

Now we want to see as simply as possible that our \(F_{72}\) is a regular-symmetric surface. First we note that the polygon in \Go{en-fig-1-084}{Fig. 84} is indeed made up of twelve sectors around its center \(s=0\), alternately mirror images and congruent copies. So if we turn it about \(s=0\) through the angle \(\frac{\pi}{3}\), it goes into itself, and after the rotation the edges are assigned to each other just as they were before. Likewise our polygon \(F_{72}\) goes directly into itself if we reflect the \(s\)-plane across its imaginary axis. Now imagine transferring the polygon \(F_{72}\) to the \(\omega\) half-plane. By the branching theorem it defines a subgroup \(\Gamma_{72}\) of class six and index 72 that is permutable with the substitutions \(S\) and \(A\); for these substitutions correspond precisely to the operations by which we have just transformed the hexagon into itself. On the other hand, \NFolio{I}{367}let us now make a permitted modification of the hexagon \(F_{72}\) as follows (cf. \Go{en-fig-1-084}{Fig. 84}, where the change is indicated): first cut off the triangle with vertices \(c_1\), \(c_2\), \(c_3\) and attach it again along side 6 as the triangle \(c_5c_6c_8\); in the same way, move the triangle \(c_1c_2c_4\) to its new position \(c_5c_7c_9\). The hexagon has now become a rectangle with vertices \(c_3\), \(c_4\), \(c_8\), \(c_9\), whose center is the point \(a\) of the initial triangle. If we also look at the correspondence of the boundary curves for this rectangle, we see at once that turning the rectangle about its center through the angle \(\pi\) takes it into itself along with the original assignment of its sides. But this rotation, as an operation of \(G_{\{6\}}\), corresponds to the modular substitution \(T\), so this substitution too is permutable with \(\Gamma_{72}\). And now we have what we want: \emph{Our group \(\Gamma_{72}\) of class six is normal in the extended modular group \(\overline{\Gamma}\); its fundamental polygon \(F_{72}\) is therefore regular-symmetric.}

We now want to calculate the generating substitutions of \(\Gamma_{72}\) as well. For this we must actually lay out the polygon \(F_{72}\) in the \(\omega\) half-plane in some way. To do so, we first transfer one of the twelve sectors in \Go{en-fig-1-084}{Fig. 84}, say the one adjoining the negative imaginary \(s\)-axis on the right. In the \(\omega\) half-plane it gives a complex of twelve elementary triangles adjoining the imaginary \(\omega\)-axis on the right. It is easy to see that it has the shape shown in \Go{en-fig-1-085}{Fig. 85}. Out of twelve such strips, alternately mirror images and congruent copies of one another, we build the whole polygon \(F_{72}\) in the \(\omega\) half-plane. Imagine arranging six of them side by side to the right of the imaginary \(\omega\)-axis and the other six to the left, so that the whole polygon lies between the two lines of the modular tessellation that pass through \(\omega=+3\) and \(\omega=-3\).

\Figure{1-085}{Fig.~85.}
The lower, semicircular boundary curves of the fundamental polygon we have just made for \(\Gamma_{72}\) are most easily specified by giving, in each case, the two rational real values of \(\omega\) at the feet where the circular arc meets the real \NFolio{I}{368}\(\omega\)-axis. We shall say, for example, that the one parallel strip of our polygon shown in \Go{en-fig-1-085}{Fig. 85} has the two boundary curves \((0, 1/3)\) and \((1/3, 1/2)\). We now have to read off from \Go{en-fig-1-084}{Fig. 84} how to pair the boundary curves of our new polygon \(F_{72}\) in the \(\omega\) half-plane.

Let us take one kind of boundary curve first. To begin with, the two vertical lines that bound \(F_{72}\) on the right and left are to be assigned to each other. One goes into the other by the substitution
\[v_1(\omega)=S^6(\omega)=\omega+6.\tag{1}\]
Next the boundary curve \((-3, -8/3)\) belongs with \((8/3, 3)\); the first is carried into the second by
\[v_2(\omega)=\frac{17\omega+48}{6\omega+17}.\tag{2}\]
Further, the two boundary curves that touch at each of the five points \(\omega=0\), \(\pm 1\), \(\pm 2\) belong together. The five substitutions, each of which carries one boundary curve of such a pair into the other, are, in order:
\[\begin{gathered} v_3(\omega)=\frac{\omega}{-6\omega+1}, \quad v_4(\omega)=\frac{7\omega+6}{-6\omega-5}, \quad v_5(\omega)=\frac{5\omega-6}{6\omega-7}, \\ v_6(\omega)=\frac{13\omega+24}{-6\omega-11}, \quad v_7(\omega)=\frac{11\omega-24}{6\omega-13}. \end{gathered} \tag{3}\]

The boundary curves we have dealt with so far correspond only to lines that, in the original form of \(F_{72}\), run through the interior of the hexagon in \Go{en-fig-1-084}{Fig. 84} and so become boundary curves only when we pass to the \(\omega\) half-plane. We still have to look at the boundary curves corresponding to the sides of the hexagon in the original form of \(F_{72}\). Of course we can see at once which ones belong together from the assignments in \Go{en-fig-1-084}{Fig. 84}. Here, then, we set out the two boundary curves of each pair side by side in a table, and next to them we write the modular substitution that carries the first boundary curve into the second in the right way. The table is as follows:
\[\begin{aligned} &(-8/3, -5/2), \quad (1/2, 2/3); \quad v_8(\omega)=\frac{7\omega+18}{12\omega+31}, \\ &(-5/3, -3/2), \quad (3/2, 5/3); \quad v_9(\omega)=\frac{19\omega+30}{12\omega+19}, \\ &(-2/3, -1/2), \quad (5/2, 8/3); \quad v_{10}(\omega)=\frac{31\omega+18}{12\omega+7} \end{aligned} \tag{4}\]
\NFolio{I}{369}\[\begin{aligned} &(1/3, 1/2), \quad (-5/2, -7/3); \quad v_{11}(\omega)=\frac{-29\omega+12}{12\omega-5}, \\ &(4/3, 3/2), \quad (-3/2, -4/3); \quad v_{12}(\omega)=\frac{-17\omega+24}{12\omega-17}, \\ &(7/3, 5/2), \quad (-1/2, -1/3); \quad v_{13}(\omega)=\frac{-5\omega+12}{12\omega-29}. \end{aligned} \tag{5}\]

\emph{The thirteen operations \(v_1\), \(v_2\), \(\cdots\), \(v_{13}\) that we have found in this way now give us a system of generators for our normal subgroup \(\Gamma_{72}\).} This closes, for now, the discussion that began with \Go{en-fig-1-084}{Fig. 84}. We shall return in the next chapter to the \(\Gamma_{72}\) we have found, and in particular to the form of the generating operations \(v_k\). We have been all the more willing to go into some detail because every one of the arguments we have discussed has general significance and is to be used again at once in a more complicated case.

\SecHead{\SecMark{1-2-6-s8}{§ 8. Definition of a particular normal subgroup of class seven and index 168}}{§ 8.}{Definition of a particular normal subgroup of class seven and index 168\Fn{For the results on \(G_{168}\) given here, cf. Klein's paper “\emph{Über die Transformation siebenter Ordnung der elliptischen Functionen},” Math. Ann. vol. 14 (1878). The discussion of \(G_{168}\) given here in §§ 8 to 12 on a purely geometric basis, as well as the investigation of \(\Gamma_{72}\) just presented, is due to the \Sp{editor}.}.}
The rest of this chapter is devoted to setting out and studying a particular subgroup of class seven, one of the most interesting subgroups we shall meet in the whole course of our investigation. In formula (6) \Go{en-f-I-342}{p. 342} we met a Diophantine relation connecting the genus \(p\) and the index \(\mu\) of a normal subgroup of class \(n\). For \(n=7\) this relation reads:
\[\mu=84(p-1).\]
Since \(p>1\) is required, the lowest solution that concerns us is \(p=2\), \(\mu=84\); next comes \(p=3\), \(\mu=168\). If, however, we were to follow the first of these two solutions and try building a polygon around the center of \Go{en-fig-1-033}{Fig. 33} (\Go{en-f-I-109}{p. 109}) out of 14 sectors, alternately mirror images and congruent copies (each of which would have to consist of twelve elementary triangles), we would not be able to make the boundary curves correspond as needed, though we shall not show that here. So we go straight to the second case, \(p=3\), \(\mu=168\). Each of our 14 sectors must then contain 24 elementary triangles, and now we find the \NFolio{I}{370}interesting fact \emph{that we can always fit \(24\) elementary triangles of the tessellation \((2, 3, 7)\) together in a certain order to make a larger circular-arc triangle with angles \(\frac{\pi}{7}\), \(\frac{\pi}{7}\), \(\frac{\pi}{7}\)}. This larger triangle is to serve as the individual sector of our polygon \(F_{168}\), which we shall define more precisely in a moment. Compare \Go{en-fig-1-086}{Fig. 86}, where 14 sectors of the kind described are indeed fitted together, alternately mirror images and congruent copies.

\Figure{1-086}{Fig.~86.}
Our next question is in what order to pair the 14 boundary curves of the complex of triangles we have just made. Many cases are conceivable to begin with, but we state here without proof that only a \emph{single} way of assigning the boundary curves gives a normal \(\Gamma_{168}\) of the kind we want. This assignment pairs each boundary line given an odd number in \Go{en-fig-1-086}{Fig. 86} with the even-numbered line whose number is 5 greater modulo 14; the tables accompanying \Go{en-fig-1-086}{Fig. 86} give this in more detail. We shall show in a moment that this really does give a \NFolio{I}{371}regular-symmetric \(F_{168}\). First notice how, under our conventions, the vertices of the triangles on the boundary of the polygon come together into points \(a\), \(b\), \(c\) on the corresponding closed surface \(F_{168}\). In particular, notice that among the 14 vertices of the polygon, the 1\textsuperscript{st}, 3\textsuperscript{rd}, 5\textsuperscript{th}, \(\cdots\), 13\textsuperscript{th} unite into one point \(c\) on the surface \(F_{168}\), and likewise the 2\textsuperscript{nd}, 4\textsuperscript{th}, \(\cdots\), 14\textsuperscript{th} into a second. \emph{Altogether there are \(84\) points \(a\), \(56\) points \(b\), and \(24\) points \(c\) on the closed surface \(F_{168}\)}, numbers we shall often meet again.

We now turn to proving that our \(F_{168}\) is regular-symmetric. The procedure is the same as before with \(F_{72}\). We say first: the polygon shown in \Go{en-fig-1-086}{Fig. 86} goes into itself, together with the assignment of its boundary curves, if we rotate it about its center through the angle \(\frac{2\pi}{7}\). Exactly the same holds if we reflect \Go{en-fig-1-086}{Fig. 86} across the vertical line through its center. But this rotation and this reflection are operations that take the tessellation \((2, 3, 7)\) into itself, and as such they correspond to the modular substitutions \(S\) and \(A\). We conclude at once: \emph{The subgroup \(\Gamma_{168}\) of class seven defined by our polygon \(F_{168}\) is permutable with \(S\) and \(A\).} To show that it is also permutable with \(T\), we make a permitted modification of \Go{en-fig-1-086}{Fig. 86} that gives our polygon the form shown in \Go{en-fig-1-087}{Fig. 87}. By comparing the two shapes, we can easily see what changes take us from \Go{en-fig-1-086}{Fig. 86} to 87. First we stripped off from sector 6 in \Go{en-fig-1-086}{Fig. 86} a complex of 21 triangles extending into sectors 5 and 7 as well, and attached it at boundary curve 1, as the assignment requires; this gives the boundary curve marked 15 in \Go{en-fig-1-087}{Fig. 87}. Then a complex of 12 triangles was cut off from the 4\textsuperscript{th} and 5\textsuperscript{th} sectors of \Go{en-fig-1-086}{Fig. 86} and moved, giving boundary curves 12 and 13 in \Go{en-fig-1-087}{Fig. 87}. Finally, another 6 triangles were taken from the 7\textsuperscript{th} sector and attached to the 12\textsuperscript{th}. So that we still have a figure symmetric about the vertical line, we finish by making the corresponding mirror transfers of triangles in sectors 9, 10, 8 and so on. This gives \Go{en-fig-1-087}{Fig. 87}; check now that the correspondence of the boundary curves given in the table beside the figure is correct. Our polygon is now not only symmetric about \NFolio{I}{372}the vertical line, but also goes entirely into itself when we reflect it across the other circle of the tessellation \((2, 3, 7)\), the one that passes horizontally through the point \(a_1\). But this point \(a_1\) corresponds to the point \(\omega=i\), so the reflection in question corresponds to the modular substitution \(C\). We thus find that \(\Gamma_{168}\) is permutable not only with \(A\), but also with \(C\) and hence, finally, with \(AC=T\). This gives the result we were after: \emph{The subgroup \(\Gamma_{168}\) of class seven and genus \(p=3\) defined by Fig. \(86\) is normal in the extended modular group \(\overline{\Gamma}\); its fundamental polygon \(F_{168}\) is therefore regular-symmetric.}

\Figure{1-087}{Fig.~87.}
Now, to give a fundamental polygon for \(\Gamma_{168}\) in the \(\omega\) half-plane as well, we first lay out sector 1 of \Go{en-fig-1-086}{Fig. 86} in the modular tessellation as clearly as possible. This gives us, for example, the complex of triangles shown in \Go{en-fig-1-088}{Fig. 88}. In making this passage, boundary curve 1 of the sector has become the two semicircles \((2/7, 1/3)\), \((1/3, 3/7)\); at the same time, two new boundary curves \((0, 2/7)\) and \((3/7, 1/2)\) appear, which in \Go{en-fig-1-086}{Fig. 86} had been bent together with other boundary curves inside the polygon. \NFolio{I}{373}If we now place another 13 strips beside the parallel strip we have just made, say to its right, alternating mirror images and congruent copies of it, we have a fundamental domain for \(\Gamma_{168}\).

\Figure{1-088}{Fig.~88.}
Finally, let us calculate a system of generators for \(\Gamma_{168}\) as well.

For this purpose, we first consider the boundary curves of the fundamental polygon that, as we have just seen, arise only when we pass to the \(\omega\) half-plane. First we must assign to each other the two vertical lines that bound \(F_{168}\) on the right and left; one goes into the other by the substitution
\[\omega'=\omega+7.\tag{1}\]
The boundary curves \((0, 2/7)\) and \((47/7, 7)\) are also assigned to each other, and the substitution corresponding to them in the same way is
\[\omega'=\frac{48\omega-7}{7\omega-1}. \tag{2}\]
If we let \(\nu\) run through the values 1, 2, \(\cdots\), 6 in turn, then \((\nu-2/7, \nu)\) and \((\nu, \nu+2/7)\) are six further pairs of corresponding boundary curves; the six substitutions for them are:
\[\omega'=\frac{(1+7\nu)\omega-7\nu^2}{+7\omega+(1-7\nu)}. \tag{3}\]
Likewise, for \(\nu=0,\penalty300  1,\penalty300  \cdots,\penalty300  6\) we have seven pairs of corresponding boundary curves in \((\nu+3/7, \nu+1/2)\), \((\nu+1/2, \nu+4/7)\); the seven operations for them are:
\[\omega'=\frac{(15+28\nu)\omega-7(1+2\nu)^2}{28\omega-(13+28\nu)}. \tag{4}\]

There now remain the boundary curves that were already boundary curves in \Go{en-fig-1-086}{Fig. 86}. First we have the seven pairs \((\nu+2/7, \nu+1/3)\), \((\nu+8/3, \nu+19/7)\) for \(\nu=0,\penalty300  1,\penalty300  \cdots,\penalty300  6\), with the seven corresponding substitutions:
\[\omega'=\frac{(113+42\nu)\omega-7(5+18\nu+6\nu^2)}{42\omega-(13+42\nu)}. \tag{5}\]
\NFolio{I}{374}Then, keeping \(\nu\) as before, we have the seven pairs \((\nu+1/3, \nu+3/7)\), \((\nu+18/7, \nu+8/3)\), to which we assign as many substitutions:
\[\omega'=\frac{(55+21\nu)\omega-21(1+3\nu+\nu^2)}{21\omega-(8+21\nu)}. \tag{6}\]

\emph{The substitutions listed under \((1)\) to \((6)\), \(29\) in all, form a system of generators for our subgroup \(\Gamma_{168}\).}

\SecHead{\SecMark{1-2-6-s9}{§ 9. The finite group G₁₆₈. The subgroups G₇ and G₂₁ of G₁₆₈}}{§ 9.}{The finite group \(G_{168}\). The subgroups \(G_7\) and \(G_{21}\) of \(G_{168}\).}
If we regard the operations of \(\Gamma_{72}\) or \(\Gamma_{168}\) as not essentially different from one another, the modular group \(\Gamma\) reduces to just 72 or 168 distinct operations, forming, in the familiar way, a \(G_{72}\) or a \(G_{168}\). The latter is the more important group for what follows, so we shall follow it a little further here and look in particular at its structure.

We must interpret the group \(G_{168}\) of order 168 as a group of single-valued transformations of the closed surface \(F_{168}\) into itself. Notice, then, that breaking up this \(G_{168}\) into its subgroups is a problem of the same kind as breaking up the icosahedral group. Indeed, in \Go{en-1-2-6-s4}{§ 4} we found a normal subgroup \(\Gamma_{60}\) of \(\Gamma\) whose fundamental polygon, put together in the right way, gives the icosahedrally divided sphere. We could thus interpret the corresponding \(G_{60}\) as the group of rotations of the icosahedron, and it was by using the icosahedron that we learned its structure. In the same way we shall now study the structure of our \(G_{168}\) in its geometric form, as the group of transformations of \(F_{168}\) into itself. We shall have a chance here to see, as we have already stressed more than once, how much more useful the polygon shown in \Go{en-fig-1-086}{Fig. 86} is than the closed surface \(F_{168}\)\Fn{Here a closed surface \(F_{168}\) of this kind really must be very complicated. For another way to picture such a surface, cf. also Mr. Haskell's treatise \emph{Über die zur Curve}
\[\lambda^3\mu+\mu^3\nu+\nu^3\lambda=0\]
\emph{im projectiven Sinne gehörige mehrfache Überdeckung der Ebene} (Göttingen dissertation, 1889).}.

Interestingly enough, we can trace the analogy between the structure of our \(G_{168}\) and that of the icosahedral group right down to the details. We shall accordingly take the comparison of \(G_{168}\) with the icosahedral group as the starting point for what follows.

\NFolio{I}{375}On the icosahedron, which we shall call \(F_{60}\) for short, there were twelve points \(c\), to begin with. To these twelve points \(c\) there corresponded six conjugate cyclic subgroups \(G_5\) of \(G_{60}\). Each had two points \(c\) as fixed points, while under that \(G_5\) the other ten points \(c\) were permuted cyclically in two sets of five. It is just the same with our \(G_{168}\). Here we have 24 points \(c\); let us focus first on the one at the center of \Go{en-fig-1-086}{Fig. 86}. A rotation about this point through the angle \(\frac{2\pi}{7}\) transforms the polygon \(F_{168}\) into itself, and repeating this rotation clearly generates a cyclic \(G_7\) contained in \(G_{168}\). Look at what happens to the other 23 points \(c\) under this \(G_7\). Two rings of seven such points each can be seen directly in the interior of the polygon in \Go{en-fig-1-086}{Fig. 86}; the 7 points of each ring are clearly permuted cyclically by \(G_7\). A third ring of 7 points that behave in the same way consists of those points \(c\) of \(F_{168}\) whose neighborhoods appear split in two by the boundary curves of the polygon. Finally, there are two points \(c\) left on \(F_{168}\), namely those formed from the 14 vertices of the polygon when we put it together. We see at once that these two points \(c\) are fixed points of our \(G_7\). To sum up: \emph{The \(G_7\) we have found has three points \(c\) as fixed points, while under \(G_7\) the other \(21\) points \(c\) are permuted cyclically in three sets of seven.}

In the same way, each of the 24 points \(c\) gives a cyclic \(G_7\) for which it is a fixed point, and since all 24 points \(c\) are equivalent under \(G_{168}\), all the \(G_7\) that arise in this way are conjugate in the whole group \(G_{168}\)\Fn{Recall here the principle on the conjugacy of operations whose fixed points are equivalent, stated in “Ikos.” p. 12 and already used repeatedly above in II, 3.}. But we by no means get 24 distinct \(G_7\) in this way. To see this, take, for example, the \(G_7\) we singled out above: if the \(G_7\) corresponding in the sense just described to \(c_1\) also has \(c_2\) and \(c_3\) as fixed points, then these last two points \(c_2\), \(c_3\) in turn give precisely the same \(G_7\). So the 24 points \(c\) give the same \(G_7\) three at a time, and we conclude: \emph{In \(G_{168}\) there are \(8\) conjugate cyclic subgroups \(G_7\) of order \(7\).} Corresponding to these eight groups, the 24 points \(c\) fall three at a time into 8 triples, \NFolio{I}{376}an arrangement we shall have occasion to recall often in the next section and later on. This arrangement, incidentally, corresponds to the way the 12 vertices of the icosahedron fall into 6 pairs of opposite vertices.

Let us now apply at once the general group-theoretic arguments developed in \Go{en-1-2-5-s7}{§ 7} of the preceding chapter (\Go{en-f-I-322}{p. 322}). Each \(G_7\), as one of 8 conjugate groups, is permutable with a total of \(168:8=21\) operations of \(G_{168}\), which form a \(G_{21}\). \emph{This gives eight conjugate subgroups \(G_{21}\) of order \(21\)}, which clearly correspond to the 6 conjugate \(G_{10}\) of the icosahedron. Indeed, the analogy can be carried through completely in geometry too, as we shall do in the next section. We start by looking again at the geometry, and in particular we introduce something new to help us see it: the 28 \emph{symmetry lines} of \(F_{168}\). From these we shall learn more about the structure of the eight \(G_{21}\) we have just found. At the same time we shall meet a number of further subgroups of \(G_{168}\); in fact, in the course of these sections we shall list them all.

\SecHead{\SecMark{1-2-6-s10}{§ 10. The 28 symmetry lines of F₁₆₈ and the subgroups G₃ and G₆ of G₁₆₈}}{§ 10.}{The 28 symmetry lines of \(F_{168}\) and the subgroups \(G_3\) and \(G_6\) of \(G_{168}\).}
In our drawing in \Go{en-fig-1-031}{Fig. 31} (\Go{en-f-I-106}{p. 106}), the icosahedral tessellation is formed by 15 great circles of the sphere, all equivalent under \(G_{60}\) and all symmetry circles of the tessellation. If we look at the corresponding relations for our regular-symmetric closed surface \(F_{168}\), we shall find that here too every line of its tessellation is a symmetry line of the tessellation; \emph{we shall therefore call any such line simply a symmetry line of the surface \(F_{168}\).} Now follow one such symmetry line on the plane drawing in \Go{en-fig-1-086}{Fig. 86}, say the one that runs vertically through the center. To see how this line continues on the surface past its two endpoints in \Go{en-fig-1-086}{Fig. 86}, we must first use the correspondence of the boundary curves to see how the triangles at the vertices of the polygon fit together into the neighborhoods of the two corresponding points \(c\) on the surface. It is then not hard to see that boundary curves 5 and 10 (\Go{en-fig-1-086}{Fig. 86}) join into one line on the closed surface. Put this together with the piece of curve corresponding to our vertical line, and we have on the surface \(F_{168}\) \NFolio{I}{377}a closed symmetry line. This symmetry line consists of 18 triangle sides in all. The order of the points \(a\), \(b\), \(c\) along it is given in \Go{en-fig-1-089}{Fig. 89}, which shows schematically a belt cut out of the closed surface along the symmetry line.

Notice in particular from the drawing in \Go{en-fig-1-089}{Fig. 89} that each of the three kinds of triangle side contributes six sides to our symmetry line. This gives the important theorem \emph{that all symmetry lines of our \(F_{168}\) are equivalent to one another.} Indeed, take any triangle side on an arbitrary symmetry line. On the symmetry line shown here we can find at once a side equivalent to it. The operation of \(G_{168}\) that transforms the first of these sides into the second will then at the same time take the one symmetry line into the other. Since all the symmetry lines thus have the shape shown in \Go{en-fig-1-089}{Fig. 89}, each in particular will consist of 18 triangle sides. So the total of \(3\cdot 168\) triangle sides gives altogether \(3\cdot 168:18=28\) symmetry lines. Hence the important result corresponding to the theorem stated at the beginning about the icosahedral tessellation: \emph{The regular-symmetric tessellation of our surface \(F_{168}\) is formed by \(28\) symmetry lines, all equivalent to one another.} (Cf. Math. Ann. vol. 14, p. 465).

\Figure{1-089}{Fig.~89.}
Since the 168 operations of \(G_{168}\) take any one symmetry line to only 28 symmetry lines, there must be \(168:28=6\) operations that transform it into itself, and these necessarily form a \(G_6\). Let us note, then: \emph{To the \(28\) equivalent symmetry lines there correspond \(28\) conjugate subgroups \(G_6\) of order six in \(G_{168}\)}\Fn{One might at first think that each \(G_6\) always takes several symmetry lines into themselves at once, in which case the number of \(G_6\) would be a divisor of 28 and not 28 itself. But this would contradict the fact, which we shall discuss in a moment, that the \(G_3\) contained in each \(G_6\) has only \emph{two} of the 56 points \(b\) as fixed points.}. \Go{en-fig-1-089}{Fig. 89} makes this immediately \NFolio{I}{378}evident, and at the same time shows that our \(G_6\) are subgroups of \(G_{168}\) of \emph{dihedral type}. Indeed, the symmetry line shown in \Go{en-fig-1-089}{Fig. 89} is first of all taken into itself by an operation of period three, shown schematically as a rotation through 120° about the center of the figure. Second, the line is evidently also taken into itself by three operations of period two, whose pairs of fixed points on the line are \(a_1\), \(a_4\); \(a_2\), \(a_5\); and \(a_3\), \(a_6\). We can picture these operations as flips of the figure about three diameters that cross at its center.

We can see the dihedral type of these \(G_6\) even more clearly by looking in our divided surface \(F_{168}\) for a framework of four symmetry lines like the one in \Go{en-fig-1-013}{Figure 13} (\Go{en-f-I-72}{p. 72}). The dihedral tessellation has three equivalent circles that all pass through two diametrically opposite points of the sphere, and a fourth circle that meets the other three orthogonally (cf. \Go{en-fig-1-013}{Fig. 13}). We must clearly match this last circle with the symmetry line in \Go{en-fig-1-089}{Fig. 89}, and the other three circles of the dihedral tessellation with the other symmetry lines that pass through the points \(a\) in \Go{en-fig-1-089}{Fig. 89}. Now follow these symmetry lines in \Go{en-fig-1-086}{Fig. 86}, \Go{en-f-I-370}{p. 370}. The interesting result you will see is this: \emph{The symmetry line through \(a_1\) also runs through \(a_4\), the one through \(a_2\) through \(a_5\), and the one through \(a_3\) through \(a_6\); all three of these symmetry lines, moreover, pass through the two points marked \(b_1\) and \(b_2\) in Fig. \(86\), but apart from \(b_1\) and \(b_2\) no two of them have a point in common.} So on \(F_{168}\) we do indeed have a figure corresponding to \(G_6\) that looks very much like the dihedral configuration.

But now we can conclude at once: \emph{The two points just marked \(b_1\) and \(b_2\) must be fixed points of the cyclic \(G_3\) contained in the \(G_6\) we are considering.} It is also easy to prove this directly from \Go{en-fig-1-086}{Fig. 86}. Indeed, in that figure match the initial triangle with the double triangle at the common vertex of the 7\textsuperscript{th} and 8\textsuperscript{th} boundary curves, and go on from there matching neighboring triangles with neighboring triangles, always in the same sense. You will find that the point \(b_1\), like \(b_2\), is assigned to itself, and that these are the only fixed points of the corresponding \(G_3\). Let us remember, then, the theorem: \emph{In \(G_{168}\) there are \(28\) cyclic subgroups \(G_3\) of order three; each of them has two fixed points among the points \(b\).} This, then, agrees \NFolio{I}{379}with the fact that we did indeed count 56 equivalent points \(b\) on the surface \(F_{168}\)\Fn{Let us briefly recall here again the corresponding subgroups of \(G_{60}\). The 28 \(G_3\) in the text correspond there to 15 \(G_2\), whose operations move the 15 symmetry circles of the icosahedron along themselves, one for each circle. In all, however, each symmetry line is transformed into itself by the 4 operations of a four-group \(G_4\), and these \(G_4\) clearly correspond to the \(G_6\) above. There is, admittedly, a difference: any one of these \(G_4\) always takes three symmetry circles into themselves at once, so that the number of conjugate \(G_4\) comes down to \(15:3=5\).}.

Let us now return briefly to the eight conjugate \(G_{21}\) found in the preceding section. The seven straight lines that pass through the center of the polygon in \Go{en-fig-1-086}{Fig. 86}, \Go{en-f-I-370}{p. 370}, join with the seven pairs of boundary curves to form as many symmetry lines. All seven of these symmetry lines pass through the three fixed points \(c_1\), \(c_3\), \(c_5\) of the \(G_7\) we studied at first, but have no other point of intersection in common. This, as you can see, gives a very simple definition of the triples of points \(c\) that belong together\Fn{Here and later, keep going back to the icosahedron for comparison, though we shall not always spell it out in detail ourselves.}. Now take the \(G_3\) belonging in the sense just described to one of these seven symmetry lines. \Go{en-fig-1-089}{Fig. 89} shows that the operations of \(G_3\) cyclically permute the three points \(c_1\), \(c_3\), \(c_5\), and from this it is easy to see that the operations of \(G_3\) are permutable with the \(G_7\) belonging to the fixed points \(c_1\), \(c_3\), \(c_5\). \emph{So those seven symmetry lines give \(7\) \(G_3\), whose \(14\) operations other than the identity, together with \(G_7\), form the \(G_{21}\) assigned to this group.} This determines the structure of the groups \(G_{21}\) completely; we might call them \emph{half-metacyclic} groups (cf. below II, 9).

\SecHead{\SecMark{1-2-6-s11}{§ 11. The 21 shortest lines of F₁₆₈ and the subgroups G₈, G₄, G₂ in G₁₆₈}}{§ 11.}{The 21 shortest lines of \(F_{168}\) and the subgroups \(G_8\), \(G_4\), \(G_2\) in \(G_{168}\).}
To find a number of further subgroups of \(G_{168}\), we have drawn through the polygon in \Go{en-fig-1-086}{Fig. 86} a single path curve of the substitution of \(s\) that carries boundary curve 10 into its assigned boundary curve 5. This substitution, incidentally, is hyperbolic. On the closed surface \(F_{168}\) this path curve gives a closed line, and to give it a convenient name we call it, for a reason that readily suggests itself, \emph{a shortest line on the surface \(F_{168}\)}. As \NFolio{I}{380}you can see, this shortest line passes through only eight unshaded triangles and eight shaded ones in the polygon\Fn{If there is any doubt that the 8 points \(a\) of these triangles lie on one and the same path curve of the tessellation \((2, 3, 7)\), replace the dotted line by the zigzag line also drawn in the figure. The latter serves our purposes just as well as the former.}. Let us give the eight triangles of each kind the numbers 1, 2, \(\cdots\), 8, numbering them in order from left to right. Now it is evident at once that if a triangle that the shortest line passes through is transformed into one of the eight others of its kind, the shortest line goes into itself. At the same time, there are no operations in \(G_{168}\) other than these eight that transform the line into itself. By an argument we have used often, it follows: \emph{On the closed surface there are in all \(168:8=21\) shortest lines of the kind described, all equivalent to one another.}

The eight operations that take the shortest line drawn in \Go{en-fig-1-086}{Fig. 86} into itself form a subgroup \(G_8\) of dihedral type. Indeed, take the unshaded triangle numbered 1 above into the third one; this singles out an operation of period 4, as we can see directly from the figure. Besides this \(G_4\), \(G_8\) contains four operations of period two, each of which has two of the 8 points \(a\) on the shortest line as fixed points. Indeed, for example, the operation of \(G_{168}\) that permutes unshaded triangles 1, 2 also interchanges unshaded triangles 5, 6, as can very easily be seen by following the shortest line itself, and so on. This makes the dihedral type of \(G_8\) plain.

If this \(G_8\) takes into itself only the \emph{one} shortest line with which we began, there are clearly 21 conjugate dihedral groups \(G_8\) in \(G_{168}\). It might, of course, turn out instead that this \(G_8\) takes not just one but always several shortest lines into themselves at once, say three, in which case there would be only 7 conjugate \(G_8\). To decide this, note that every \(G_8\) contains a cyclic \(G_4\) as a normal subgroup, and every such \(G_4\) in turn contains a cyclic \(G_2\) as a normal subgroup. If we can show that there are 21 conjugate \(G_2\) in \(G_{168}\), the same holds for the numbers of \(G_4\) and \(G_8\).

As the generator of the \(G_2\) contained in the \(G_4\) we singled out above, we take the operation that carries \NFolio{I}{381}unshaded triangle 1 of our shortest line into unshaded triangle 5. It is quite clear, however, that this operation takes into itself the symmetry line running vertically through the center of \Go{en-fig-1-086}{Fig. 86}. From the previous section we therefore already know that this \(G_2\) has two fixed points \(a\) on this symmetry line. So our \(G_2\) belongs to those groups whose operations leave points \(a\) fixed. The total number of these points was 84. If each of our \(G_2\) has \(m\) fixed points \(a\), the number of conjugate subgroups \(G_2\) of this kind is clearly \(\frac{84}{m}\). To find \(m\), the arrangement of the polygon given in \Go{en-fig-1-087}{Fig. 87}, \Go{en-f-I-372}{p. 372}, is very useful. This figure is made up of four quadrants alternately related by indirect and direct circular transformations, bounded by the two symmetry circles through the point \(a_1\) in \Go{en-fig-1-087}{Fig. 87}. Now consider the operation of period two in question that has \(a_1\) as a fixed point. It interchanges our first and third quadrants, and likewise our second and fourth. Let us now see directly which points \(a\) are assigned to themselves by this operation. Clearly no point \(a\) in the interior of the polygon in \Go{en-fig-1-087}{Fig. 87} can correspond to itself except \(a_1\). So we have to look on the boundary of our polygon for any further fixed points of the operation in question. First, it is clear that the four vertices marked \(a_2\) in \Go{en-fig-1-087}{Fig. 87} do indeed give one fixed point \(a\) of our \(G_2\) on the closed surface, while all the other vertices give points \(b\) or \(c\). Any remaining fixed points that concern us must be sought among the boundary points \(a\) other than the vertices. Now in \Go{en-fig-1-087}{Fig. 87} the operation we are considering takes the boundary curve numbered \(\nu\) into the \((\nu+16)\)th boundary curve. So if a boundary curve is to carry a fixed point \(a\) of the kind we are looking for, it must clearly be assigned to the \((\nu+16)\)th boundary curve by the correspondence of the boundary curves for \Go{en-fig-1-087}{Fig. 87}. Look, then, in the table of \Go{en-fig-1-087}{Fig. 87} to see how often the numbers of boundary curves assigned to one another differ by 16. This happens twice, namely for 5---21 and 12---28. Thus we find two more fixed points in \(a_3\) and \(a_4\), and there are no others. So \(m=4\), and to sum up, we have the following result: \emph{Corresponding to the \(21\) shortest lines, there are in all \(21\) conjugate cyclic \(G_4\) in \(G_{168}\), and just as many cyclic \(G_2\) in them; under the operations of period \(4\), of course,} \NFolio{I}{382}\emph{no point of \(F_{168}\) stays fixed, but each \(G_2\) has four of the \(84\) points \(a\) as fixed points. As one of \(21\) conjugate subgroups, each \(G_2\) is permutable with eight operations of a \(G_8\), and so we come back to the \(21\) conjugate dihedral groups \(G_8\) we met above}\Fn{The 21 \(G_4\) of \(G_{168}\) correspond to the 10 \(G_3\) in the icosahedral group \(G_{60}\), and the 21 dihedral groups \(G_8\) of \(G_{168}\) to the 10 dihedral groups \(G_6\) of \(G_{60}\), as we shall later show in more detail by arithmetic means.}.

Let us now count the total number of distinct operations of \(G_{168}\) that have come into play. The 8 \(G_7\) contained \(8\cdot 6\) distinct operations of period 7, the 28 \(G_3\) likewise \(28\cdot 2\) operations of period 3, and finally the 21 \(G_4\) contained \(21\cdot 3\) operations of period 4 or 2. If we now add the identity, that makes \(8\cdot 6+28\cdot 2+21\cdot 3+1=168\) operations in all. \emph{So in what precedes we have accounted for every operation of \(G_{168}\) and have thus found all its cyclic subgroups.} Besides the \(G_{21}\), \(G_6\), and \(G_8\) already named, however, \(G_{168}\) has two more kinds of noncyclic subgroups. We can find them very easily starting from the 21 conjugate \(G_8\), as we shall show in the next section\Fn{At this point it seemed best to use an abstract argument in place of the geometric considerations we have used up to now.}.

\SecHead{\SecMark{1-2-6-s12}{§ 12. The four-groups G₄ and octahedral groups G₂₄ in G₁₆₈}}{§ 12.}{The four-groups \(G_4\) and octahedral groups \(G_{24}\) in \(G_{168}\).}
Call \(v_1\) the generator of a cyclic \(G_4\) chosen arbitrarily from among the 21 conjugate groups of this kind; let \(v_2\) be an operation of period two distinct from \(v_1^2\) and permutable with \(G_4\). Then in
\[\begin{array}{cccc} 1, & v_1, & v_1^2, & v_1^3 \\ v_2, & v_2v_1, & v_2v_1^2, & v_2v_1^3\end{array} \tag{1}\]
we have the operations of one of the 21 conjugate dihedral groups \(G_8\). The second row consists entirely of operations of period two; for example, \(v_2v_1v_2v_1=1\), which we can also write as
\[v_2^{-1}v_1v_2=v_1^{-1}.\tag{2}\]
So \(v_2\) transforms the operation \(v_1\) into its inverse.

Now note that within our \(G_8\) the four operations
\[v_1^2, \quad v_2, \quad v_2v_1^2, \quad 1\tag{3}\]
\NFolio{I}{383}form on their own a subgroup \(G_4\) of four-group type, as follows easily from (2). Moreover, we can easily derive \(v_1^{-1}v_2v_1=v_2v_1^2\) and \(v_1^{-1}(v_2v_1^2)v_1=v_2\) from (2), so \(v_1\) transforms this \(G_4\) into itself, and hence so do all the operations of \(G_8\). In just the same way, the four operations
\[v_1^2, \quad v_2v_1, \quad v_2v_1^3, \quad 1\tag{4}\]
also form a four-group \(G_4'\), which is again permutable with all the operations of \(G_8\)\Fn{This takes us back to the theorems on conjugacy of the subgroups of order two in a dihedral group with even \(n\); cf. “Ikos.” p. 10, 11.}.

It follows at once that in each of the 21 \(G_8\) we find two four-groups, one conjugate to \(G_4\) and the other to \(G_4'\). But we must stress that in this way we do not get 21 distinct four-groups conjugate to \(G_4\), but only seven. For in finding the \(G_4\) given by (3), we started with the \(G_8\) that contained \(v_1^2\) as its distinguished operation of period two. If instead we start with the \(G_8\) containing \(v_2\) in this role, we shall find in it two four-groups, and one of them is precisely the same \(G_4\) of the operations (3). Likewise, we reach the same \(G_4\) by starting from the \(G_8\) that contains \(v_2v_1^2\) as its distinguished operation. So the number of conjugate four-groups that arise in this way really does come down to \(21:3=7\).

Since the same observation applies to \(G_4'\), we get two systems of 7 four-groups each, with \(G_4\) in the first and \(G_4'\) in the other. The seven groups in each system are conjugate to one another, as we have already noted. But there remains the question whether the groups in one system are conjugate to those in the other. Within each \(G_8\), to be sure, the two four-groups we found in it are not conjugate; but they might yet become conjugate when we pass from \(G_8\) to the whole group \(G_{168}\). This is \emph{not} the case, however. For if there were 14 conjugate four-groups, each would have to be permutable with the \(168:14=12\) operations of a \(G_{12}\). But we already know that each four-group is permutable with the 8 operations of a \(G_8\) containing it; this \(G_8\) would thus be contained in a \(G_{12}\), which \NFolio{I}{384}is impossible. So we have the result: \emph{There are in \(G_{168}\) two systems of seven conjugate four-groups \(G_4\) each; these two systems are \Sp{not} conjugate to one another.}

As one of seven conjugate subgroups, each four-group is permutable with 24 operations of \(G_{168}\), forming a \(G_{24}\). To finish, let us look a little more closely at the structure of this \(G_{24}\). \emph{That it contains a four-group as a normal subgroup} is just the converse of the statement before last. \emph{It will also contain those three cyclic \(G_4\)} that include the three operations of period two in that four-group. These three cyclic \(G_4\) contain ten distinct operations of \(G_{24}\) between them, leaving 14 more whose nature we still have to determine. Now each of our 7 \(G_{24}\) certainly contains at least one \(G_3\)\Fn{By Cauchy's theorem, one of the elementary theorems of group theory.}. We have 28 conjugate \(G_3\) of this kind, and we now assume that each occurs in \(\nu\) different ones of the 7 \(G_{24}\). Thus, clearly, \(28\nu\) \(G_3\) will be distributed among our 7 \(G_{24}\) (counting each \(G_3\) as many times as it occurs in the \(G_{24}\)), so that each \(G_{24}\) has a total of \(28\nu:7=4\nu\) groups \(G_3\). These give \(8\nu\) operations of period three, which therefore have to fit among those 14 operations of \(G_{24}\) not yet accounted for. Hence \(8\nu\leqq 14\), that is, \(\nu=1\), \emph{so that \(G_{24}\) contains four cyclic subgroups \(G_3\).} Now there are only 6 unknown operations of \(G_{24}\) left; these can only be operations of period two, because \(G_{168}\) has no other operations left to supply to \(G_{24}\). Let us note, then, \emph{that \(G_{24}\) contains, finally, another \(6\) cyclic subgroups \(G_2\).}

The cyclic subgroups we have found in \(G_{24}\) agree down to the last detail, in number and order, with the cyclic subgroups of the \emph{octahedral group}, and the fact that our \(G_{24}\) contains a four-group as a normal subgroup comes down to a well-known property of the octahedral group too. In fact, our \(G_{24}\) is a subgroup of octahedral type, as we shall see later, though we could also prove it here without difficulty. Reserving that proof for later, we state the result at once: \emph{There are in \(G_{168}\) two systems of seven conjugate \NFolio{I}{385}subgroups \(G_{24}\) of octahedral type.} This does in fact exhaust all the subgroups contained in \(G_{168}\), as we also mention here in advance\Fn{The subgroups considered in this last section clearly parallel the five four-groups and the corresponding five tetrahedral groups contained in the icosahedral group. Notice also, incidentally, that \(G_{168}\), like \(G_{60}\), is simple, that is, it contains no normal subgroup, a fact of particular importance later on that we can mention here only in passing.}; the problem we have been dealing with in the last few sections has thus really been brought to a close.

\ShortRule
The next task would now be to return to the modular group itself, define as many subgroups of class seven of the modular group to correspond to the subgroups we have found in \(G_{168}\), and study them more closely. But the groups corresponding to the subgroups of \(G_{168}\) will by no means all be of equal interest. So let us leave it for later to carry out this task explicitly only for those of the subgroups in question for which the course of our further discussion makes it desirable.

But this is where we break off the geometric discussions of the last few chapters altogether. In the chapter we are now finishing, the branching theorem has led us, through a close look at the figures, to a number of subgroups. Finding them by the route we took presented no particular difficulties, because their fundamental polygons were still easy enough to take in. With the same method we could present a few more normal subgroups here and study them more closely. But we must not hide the fact that this concrete geometric approach has only an extremely limited range when it comes to finding subgroups of the modular group explicitly. For in fact, once the numbers of triangles making up the polygons are no longer quite small, we can no longer take the polygons in directly.

If we are to make progress, then, in setting out the subgroups of the modular group explicitly, we shall have to draw on other means beyond immediate geometric intuition \NFolio{I}{386}to define subgroups. We find such means in the \emph{arithmetic study} of the modular substitutions, to which we now turn. Of course, even there an exhaustive theory is out of reach for now; but we get a series of remarkable new results with great ease. Indeed, in the next chapters this route will lead us to a whole family of important normal subgroups, in whose lowest special cases we shall recognize the \(\Gamma_6\), \(\Gamma_{12}\), \(\Gamma_{24}\), \(\Gamma_{60}\), \(\Gamma_{72}\), and \(\Gamma_{168}\) of this chapter.

\clearpage
\UnitStart{1-2-7}{3}{II, 7. On the congruence groups of level n contained in the modular group}{4}
\NFolio{I}{387}\ChapNo{Chapter 7.}\ChapTitle{On the congruence groups of level \(n\) contained in the modular group.}
Our discussion so far has in a sense solved the fundamental group-theoretic problem. We can define the subgroups by their fundamental polygons and thus in each case by a system of generating substitutions, and we have reduced the task of listing all subgroups of a given finite index \(\mu\), for example, to a chain of operations that can be carried out.

Once we have found a subgroup \(\Gamma_\mu\) in this way, surely we can go on to ask the deeper question: what arithmetical features distinguish the particular modular substitutions in \(\Gamma_\mu\) from the rest, and account for the fact that composing them with one another always gives another substitution from “their” set, so that they form a “group” \(\Gamma_\mu\)? Certainly, a thorough treatment of this arithmetical side of the fundamental group-theoretic problem would be a necessary part of a complete solution; but as things stand, we are still far from a definitive treatment of this side of our problem. Indeed, there is still plenty of room for future work in the field we have just described. Here, at any rate, let us try to settle the arithmetical question at least for the groups we set out explicitly in the preceding chapter. Along the way we shall at least find a first class of subgroups of the modular group that we can handle arithmetically as well.

\SecHead{\SecMark{1-2-7-s1}{§ 1. The principal congruence group of level n}}{§ 1.}{The principal congruence group of level \(n\).}
The first in the series of subgroups \(\Gamma_{\{n\}}\) was the group \(\Gamma_6\) that we studied in the fourth chapter, \Go{en-f-I-270}{p. 270} ff. We introduced it arithmetically from the outset, stipulating \NFolio{I}{388}that the coefficients \(\beta\), \(\gamma\) of its substitutions should be even, or in other words that it should contain all modular substitutions of the first kind satisfying the congruences
\[\alpha\equiv\delta\equiv\pm 1, \quad \beta\equiv\gamma\equiv 0, \Mod{2}.\]
This readily gives us a first approach to the question before us, that of the arithmetical character of the subgroups. We might begin by trying to determine it for the group \(\Gamma_{\{n\}}\). A glance at the generating substitutions of \(\Gamma_{\{n\}}\) (formula (3) \Go{en-f-I-360}{p. 360}) shows that they satisfy without exception the congruences
\[\alpha\equiv\delta\equiv\pm 1, \quad \beta\equiv\gamma\equiv 0, \Mod{n}; \tag{1}\]
and one sees at once \emph{that, quite generally, if two modular substitutions of the first kind}
\[V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \quad V'=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix} \tag{2}\]
\emph{both satisfy the congruences \((1)\), their composition}
\[VV'=\begin{pmatrix} \alpha\alpha'+\beta\gamma', & \alpha\beta'+\beta\delta' \\ \gamma\alpha'+\delta\gamma', & \gamma\beta'+\delta\delta' \end{pmatrix}\]
\emph{gives a substitution that again satisfies the congruences \((1)\). Thus all modular substitutions of the first kind that satisfy \((1)\) form a subgroup, which we shall call the principal congruence group of level \(n\) and denote by \(\Gamma_{\mu(n)}\)}\Fn{In speaking here of a \Sp{principal} congruence group of level \(n\), we are already suggesting by the very term that we shall later find other congruence groups of level \(n\) as well; cf. \Go{en-1-2-7-s6}{§ 6} of this chapter, \Go{en-f-I-399}{p. 399}.}.

The group \(\Gamma_{\{2\}}=\Gamma_6\), as we see at once, is identical with the principal congruence group of level 2. In general, all we can conclude for now is that \(\Gamma_{\{n\}}\) is a subgroup of the principal congruence group of level \(n\); it remains to decide whether or not \(\Gamma_{\{n\}}\) is identical with \(\Gamma_{\mu(n)}\) itself. If it is, we shall have described the arithmetical character of \(\Gamma_{\{n\}}\) in full by recognizing it as the principal congruence group of level \(n\); if, on the other hand, \(\Gamma_{\{n\}}\) does not coincide with this principal congruence group, the congruences (1) have shown us only part of the arithmetical character of the substitutions of \(\Gamma_{\{n\}}\). We shall now decide which of the two cases holds for each \(n\) by first taking a closer look at the principal congruence group of level \(n\). In fact, this is the subgroup that will be at the center of our inquiry from now on.

\NFolio{I}{389}To derive a first important theorem, conjugate an arbitrary modular substitution of the first kind \(V\) by the reflections \(A\), \(B\), \(C\). A simple intermediate calculation gives
\[\begin{gathered} A^{-1}VA=\begin{pmatrix} \alpha, & -\beta \\ -\gamma, & \delta \end{pmatrix}, \quad C^{-1}VC=\begin{pmatrix} \delta, & \gamma \\ \beta, & \alpha \end{pmatrix}, \\ B^{-1}VB=\begin{pmatrix} \alpha+\gamma, & \alpha-\beta+\gamma-\delta \\ -\gamma, & -\gamma+\delta \end{pmatrix}. \end{gathered}\]
If \(V\) belongs to the principal congruence group of level \(n\), clearly so does each of these three operations, and so it follows from earlier theorems: \emph{The principal congruence group of level \(n\), \(\Gamma_{\mu(n)}\), is normal in the extended modular group \(\overline{\Gamma}\).} It can therefore be extended by any reflection we choose. It belongs, moreover, to \emph{class \(n\)} in the sense of the preceding chapter and thus has branching scheme \(\{2, 3, n\}\); we need not stop to prove that in detail.

\SecHead{\SecMark{1-2-7-s2}{§ 2. Modular substitutions considered modulo n. The group Gμ₍ₙ₎ corresponding to Γμ₍ₙ₎}}{§ 2.}{Modular substitutions considered modulo \(n\). The group \(G_{\mu(n)}\) corresponding to \(\Gamma_{\mu(n)}\).}
For the discussion that follows, we agree to call any two modular substitutions \emph{congruent to each other modulo \(n\)} if the congruences in either the first or the second of the following rows hold:
\[\left.\begin{aligned} &\alpha'\equiv\alpha, & &\beta'\equiv\beta, & &\gamma'\equiv\gamma, & &\delta'\equiv\delta \\ &\alpha'\equiv-\alpha, & &\beta'\equiv-\beta, & &\gamma'\equiv-\gamma, & &\delta'\equiv-\delta \end{aligned}\right\}\Mod{n}. \tag{1}\]
From now on we shall write this briefly as
\[V'\equiv V, \Mod{n}.\]
With this notation we can say \emph{that \(\Gamma_{\mu(n)}\) consists of all substitutions congruent to the identity substitution \(1\) modulo \(n\):}
\[V\equiv 1, \Mod{n}.\tag{2}\]

Congruence of modular substitutions of the first kind, as we have just defined it, is governed by the following theorems. If one of two arbitrary substitutions \(V\), \(V'\) (always taken modulo \(n\)) is congruent to the identity, then \(VV'\) is congruent to the other. Again, if two substitutions \(V\), \(V'\) are congruent to each other, then \(V'V^{-1}\equiv 1\); but if \(V\) and \(V'\) are incongruent, then \(V'V^{-1}\) is not congruent to the identity. The converses of these theorems also hold, and a very simple calculation proves it all.

\NFolio{I}{390}From these facts we can draw the following conclusion about the scheme associated with \(\Gamma_{\mu(n)}\) in the sense of II, 5 \Go{en-1-2-5-s1}{§ 1}: \emph{All the substitutions in any one row are congruent to one another modulo \(n\), and conversely no two substitutions in different rows are congruent modulo \(n\).} And further: \emph{The number \(\mu(n)\) of rows is equal to the number of incongruent modular substitutions of the first kind modulo \(n\).} Thus if we take the coefficients of a modular substitution only modulo \(n\) or, as we shall say for short, distinguish modular substitutions only modulo \(n\), the whole group \(\Gamma\) reduces to a group \(G_{\mu(n)}\), associated in the familiar way with the principal congruence group as a normal subgroup\Fn{The extended modular group \(\overline{\Gamma}\) similarly reduces to a group \(\overline{G}_{2\mu(n)}\) that arises from \(G_{\mu(n)}\), say by adjoining the operation \(A\). We shall bring this \(\overline{G}_{2\mu(n)}\) back into the discussion later; for the basic discussion that comes next, however, it will be better to keep \(G_{\mu(n)}\) alone in view.}. \emph{This group \(G_{\mu(n)}\) is isomorphically related to the whole group of modular substitutions through the principal congruence group.}

But to get a much more convenient definition of the operations of the group \(G_{\mu(n)}\), let us reduce the coefficients of an arbitrary modular substitution of the first kind \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) modulo \(n\) to their least nonnegative residues. Let us again call these residues \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), though now the determinant of these integers is in general only \emph{congruent to one modulo \(n\)}:
\[\alpha\delta-\beta\gamma\equiv 1, \Mod{n}. \tag{3}\]
If we now reduce the first row of our scheme modulo \(n\), we get only the \emph{two} distinct quadruples of this kind \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\) and \(\begin{pmatrix} n-1, & 0 \\ 0, & n-1 \end{pmatrix}\); if we reduce any other row in the same way, we get \emph{two} particular quadruples satisfying congruence (3):
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \text{ and } \begin{pmatrix} n-\alpha, & n-\beta \\ n-\gamma, & n-\delta \end{pmatrix}.\]
These are always distinct modulo \(n\). Moreover, it is clear that no two different rows can reduce to the same pair of quadruples. In the other direction, it is easy (as \NFolio{I}{391}we shall show in a moment) to find, for any quadruple satisfying congruence (3), a modular substitution congruent to it modulo \(n\). We have, then, the following result: \emph{The index of the principal congruence group of level \(n\) is half the number of solutions of congruence \((3)\) that are incongruent modulo \(n\). We can take the quadruples \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) corresponding to these solutions as operations of the group \(G_{\mu(n)}\).} We shall then calculate with them just as with modular substitutions, except that each time we compose two operations we reduce the coefficients again modulo \(n\); of course, we must always keep in mind that any two quadruples \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) and \(\begin{pmatrix} n-\alpha, & n-\beta \\ n-\gamma, & n-\delta \end{pmatrix}\), which therefore differ modulo \(n\) only in the signs of their entries, represent one and the same operation of \(G_{\mu(n)}\). We shall keep the notation 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu(n)-1}\) for the operations of \(G_{\mu(n)}\) as thus defined, and finally we note \emph{that the group \(G_{\mu(n)}\) can be generated by the following two of its operations:}
\[\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}, \quad \begin{pmatrix} 0, & 1 \\ n-1, & 0 \end{pmatrix}\]
\emph{which we shall denote by \(S\) and \(T\) as operations of \(G_{\mu(n)}\).} Indeed, in the isomorphism between the group \(G_{\mu(n)}\) and the modular group \(\Gamma\), these two operations correspond to the modular substitutions \(S\) and \(T\), respectively, which were generators of the modular group \(\Gamma\).

It remains to prove the theorem we have just taken for granted: if \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are any four integers satisfying congruence (3), we can always find four more integers \(a\), \(b\), \(c\), \(d\) such that
\[\alpha'=\alpha+na, \quad \beta'=\beta+nb, \quad \gamma'=\gamma+nc, \quad \delta'=\delta+nd\]
satisfy the equation \(\alpha'\delta'-\beta'\gamma'=1\). For the proof, we simply take \(a=0\); we can then certainly choose \(b\) so that \(\beta'\) is relatively prime to \(\alpha'\). For if \(\alpha'\) is relatively prime to \(n\), we can choose \(b\) to satisfy the congruence \(\beta'=\beta+nb\equiv 1, \Mod{\alpha'}\), and then \(\beta'\) is certainly relatively prime to \(\alpha'\). But if \(\alpha'\) and \(n\) have prime factors in common, then by (3) \(\beta'\) is certainly not divisible by any of them. Let us then strip these prime factors out of \(\alpha'\), leaving a number \(\alpha_0'\) relatively prime to \(n\). With a suitable choice of \(b\) we can clearly satisfy the congruence \(\beta'=\beta+nb\equiv 1, \Mod{\alpha_0'}\) and so find \NFolio{I}{392}a \(\beta'\) relatively prime to \(\alpha'\). For the \(\alpha'\), \(\beta'\) we have found, we still have \(\alpha'\delta-\beta'\gamma\equiv 1, \Mod{n}\), and we accordingly write
\[\alpha'\delta-\beta'\gamma=1+en.\]
If we replace \(\gamma\) and \(\delta\) in this equation by \(\gamma'\) and \(\delta'\), we get
\[\alpha'\delta'-\beta'\gamma'-n(\alpha'd-\beta'c)=1+en;\]
and if we finally choose \(c\) and \(d\) to satisfy the condition \(\alpha'd-\beta'c=-e\), which is easy when \(\alpha'\), \(\beta'\) are relatively prime, we get just what we wanted:
\[\alpha'\delta'-\beta'\gamma'=1.\]

\SecHead{\SecMark{1-2-7-s3}{§ 3. On homogeneous modular substitutions and their groups. The homogeneous principal congruence group of level n}}{§ 3.}{On homogeneous modular substitutions and their groups. The homogeneous principal congruence group of level \(n\).}
In the preceding chapters, where our attention was above all on the modular tessellation and the fundamental polygons marked out in it, only the inhomogeneous modular substitutions were called for. For the rest of the present part, however, as we have said, the inquiry takes on a predominantly arithmetical character, so it will be convenient from now on to bring the homogeneous modular substitutions
\[\omega_1'=\alpha\omega_1+\beta\omega_2, \quad \omega_2'=\gamma\omega_1+\delta\omega_2\tag{1}\]
back into use as well. It was in this form, after all, that we first met our substitutions (cf. \Go{en-f-I-57}{p. 57} ff.), and in the fourth chapter of the first part (\Go{en-f-I-143}{p. 143}) we already called the set of all substitutions (1) the homogeneous modular group and showed its hemihedral isomorphism with the inhomogeneous modular group. Let us also recall briefly that later (note to \Go{en-f-I-219}{p. 219}) we recognized the two substitutions
\[\begin{aligned} &S: & &\omega_1'=\omega_1+\omega_2, & &\omega_2'=\omega_2, \\ &T: & &\omega_1'=-\omega_2, & &\omega_2'=\omega_1\end{aligned}\]
as a system of generators for the homogeneous modular group.

There were a few other places in the present part where we could have mentioned the homogeneous modular substitutions as well. In ch. 3, for example, we were led straight to them when we were dealing with the transformation and equivalence of quadratic forms (cf. \Go{en-f-I-244}{p. 244}). Above all, we could have brought in the homogeneous modular substitutions in the very first chapter to discuss the cyclic groups generated by repeating each of those substitutions. Let us add a few theorems on this point here.

\NFolio{I}{393}Under the isomorphism between our two groups, the identity 1 of the inhomogeneous modular group corresponds to a normal subgroup of order two in the homogeneous modular group. This subgroup clearly contains the substitutions \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\), \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\), which really are distinct when taken as homogeneous substitutions. Thus whenever \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) stands for the homogeneous modular substitution (1), we may no longer change the signs of all four coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) at once; and we find, moreover, by the simplest calculation, that \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) is the only homogeneous modular substitution of period \emph{two}. It follows at once \emph{that the homogeneous modular group can have no subgroup of index two that is holohedrically isomorphic to the inhomogeneous modular group;} for, as we have just said, the homogeneous group has no cyclic subgroups of order two\Fn{The normal \(\Gamma_2\) of inhomogeneous modular substitutions, which we spoke of on \Go{en-f-I-288}{p. 288}, does not contain the elliptic substitutions of period two. Under the isomorphism it does in fact correspond to a “homogeneous” \(\Gamma_2\) containing a subgroup that is “holohedrically” isomorphic to the inhomogeneous \(\Gamma_2\) and is a \(\Gamma_4\) in the whole homogeneous group; we can only mention this in passing here. Cf. also the corresponding problem in “Ikos.” p. 44 ff.}.

The cyclic subgroups of orders 2 and 3 of the inhomogeneous group correspond to subgroups of orders four and six, respectively, in the homogeneous group. Both kinds of subgroup must also be \emph{cyclic}, as follows once again from the fact that \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) is the only homogeneous modular substitution of period two. Indeed, a very simple calculation confirms that these subgroups of orders 4 and 6 are cyclic and gives us the following theorem in passing: \emph{A homogeneous modular substitution with \(\alpha+\delta=+1\) has period six; it has period three, on the other hand, if \(\alpha+\delta=-1\).}

A cyclic subgroup of the inhomogeneous group made up of parabolic substitutions has a hemihedrically isomorphic counterpart in the other group, but this subgroup no longer has the structure of a cyclic group. Take, for example, the inhomogeneous group generated by \(S\). The corresponding homogeneous group then contains side by side (and not conjugate to one another) two largest \NFolio{I}{394}cyclic subgroups, one generated by \(\begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}\), the other by \(\begin{pmatrix} -1, & -1 \\ 0, & -1 \end{pmatrix}\). These two cyclic groups have every second term in common.

For the cyclic subgroups of the modular group generated by hyperbolic inhomogeneous substitutions, things are much as they are for the parabolic ones; we shall not pursue this\Fn{We could also have written the modular substitutions of the second kind in homogeneous form,
\[\omega_1'=\alpha\overline{\omega}_1-\beta\overline{\omega}_2, \quad \omega_2'=\gamma\overline{\omega}_1-\delta\overline{\omega}_2;\]
together with the homogeneous modular substitutions of the first kind they would then have formed “the homogeneous extended modular group.” It is of course easy to extend our inquiry to them as well.}.

To return now to the principal congruence group of level \(n\), what we have just done shows it to be hemihedrically isomorphic to a normal subgroup of index \(\mu(n)\) in the homogeneous modular group. This subgroup contains all the homogeneous modular substitutions congruent modulo \(n\) to \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\) or \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\). But it is very important that the homogeneous group we have just found contains a subgroup holohedrically isomorphic to the principal congruence group of level \(n\). \emph{Indeed, we see at once that all homogeneous modular substitutions congruent to \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\), that is, all those satisfying the congruences}
\[\alpha\equiv\delta\equiv+1, \quad \beta\equiv\gamma\equiv 0, \Mod{n}\tag{2}\]
\emph{form a subgroup that is holohedrically isomorphic in an obvious way to the inhomogeneous principal congruence group of level \(n\).} The normal subgroup thus found, which from now on we shall call “\emph{the homogeneous principal congruence group of level \(n\)},” clearly has index \(2\mu(n)\) in the homogeneous modular group. By taking it as the basis for what follows, we gain a considerable advantage: we can take the operations of the corresponding homogeneous \(G_{2\mu(n)}\) directly and without restriction from the \(2\mu(n)\) incongruent solutions of the congruence
\[\alpha\delta-\beta\gamma\equiv 1, \Mod{n},\tag{3}\]
whereas before, with the inhomogeneous principal congruence group, two distinct solutions of this kind always determined one and the same operation of \(G_{\mu(n)}\)\Fn{We have gone straight on to use the notions that applied to inhomogeneous subgroups, such as index and so on, for homogeneous subgroups as well. A little thought shows that we are indeed entitled to do so. These notions concern quite general group-theoretic relations and are not peculiar to the modular group itself.}.

\NFolio{I}{395}\SecHead{\SecMark{1-2-7-s4}{§ 4. Calculation of the index μ(n) of the principal congruence group of level n}}{§ 4.}{Calculation of the index \(\mu(n)\) of the principal congruence group of level \(n\).}
We begin to calculate the index of the principal congruence group of level \(n\) by deriving an important property of the number \(\mu(n)\). Let \(n_1\) and \(n_2\) be two relatively prime numbers, and suppose we have a solution of the congruence
\[\alpha\delta-\beta\gamma\equiv 1, \Mod{n_1\cdot n_2}.\tag{1}\]
If the four integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) reduce modulo \(n_1\) to the least nonnegative residues \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\), and modulo \(n_2\) to \(\alpha_2\), \(\beta_2\), \(\gamma_2\), \(\delta_2\), these two quadruples give us two definite solutions, one for each of the congruences
\[\begin{aligned} \alpha_1\delta_1-\beta_1\gamma_1&\equiv 1, \Mod{n_1}, \\ \alpha_2\delta_2-\beta_2\gamma_2&\equiv 1, \Mod{n_2}. \end{aligned} \tag{2}\]
Conversely, from the \(2\mu(n_1)\) and \(2\mu(n_2)\) solutions of these two congruences (2), we can choose one each entirely at will and call them \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\) and \(\alpha_2\), \(\beta_2\), \(\gamma_2\), \(\delta_2\). We can then always find a definite solution \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of (1) that reduces modulo \(n_1\) to the first chosen solution and modulo \(n_2\) to the second. In fact, we need only meet the four requirements
\[\left.\begin{array}{l} \alpha=\alpha_1+n_1a_1\equiv\alpha_2 \\ \beta=\beta_1+n_1b_1\equiv\beta_2 \\ \hdotsfor{1} \end{array}\right\}\Mod{n_2},\]
which, when \(n_1\) and \(n_2\) are relatively prime, is easy to do by choosing \(a_1\), \(b_1\), \(c_1\), \(d_1\) suitably. This gives us the theorem: \emph{If \(n_1\), \(n_2\) are relatively prime, the number of incongruent solutions of \((1)\) is the product of the two numbers of incongruent solutions of congruences \((2)\).} Thus we have the formula
\[2\mu(n_1\cdot n_2)=2\mu(n_1)\cdot 2\mu(n_2). \tag{3}\]

For the modular substitutions this result leads to important theorems, to which we shall return later. If we speak of the \(2\mu(n)\) types of homogeneous modular substitutions modulo \(n\), we get, among other things, this result: \emph{Every row of the scheme for the principal congruence group of level \(n\) still contains substitutions of every type modulo \(n'\), provided that \(n'\) is relatively prime to \(n\).} In particular: \emph{If we reduce the substitutions of the homogeneous principal congruence group of level \(n\) modulo \(n'\), we} \NFolio{I}{396}\emph{get \Sp{all} the operations of \(G_{2\mu(n')}\).} A corresponding statement holds for the inhomogeneous groups as well.

Let us now return to finding the number \(2\mu(n)\). Clearly, the convenient thing is to split \(n\) into its prime factors:
\[n=q_1^{\nu_1}\cdot q_2^{\nu_2}\cdot q_3^{\nu_3}\cdots. \tag{4}\]
Then by (3) we have
\[2\mu(n)=2\mu(q_1^{\nu_1})\cdot 2\mu(q_2^{\nu_2})\cdots. \tag{5}\]
Our problem of finding \(\mu(n)\) thus comes down to the case in which \(n\) is a prime power \(q^\nu\). But this last problem can itself be reduced further. In fact, a little further thought gives the following theorem from the argument at the end of the section before last: if \(\alpha\) and \(\beta\) are any two numbers not both divisible by \(q\), we can always find two numbers \(\gamma\), \(\delta\) satisfying
\[\alpha\delta-\beta\gamma\equiv 1, \Mod{q^\nu},\]
and the general solution \(\gamma\), \(\delta\) is found from a particular solution \(\gamma_0\), \(\delta_0\) by the equations
\[\gamma=\gamma_0+\alpha t, \quad \delta=\delta_0+\beta t,\]
where \(t\) is an arbitrary integer. Now since \(\alpha\) and \(\beta\) are not both divisible by \(q\), we see at once by counting that there are altogether \(q^\nu\) incongruent solutions \(\gamma\), \(\delta\) modulo \(q^\nu\). So \(2\mu(q^\nu)\) is \(q^\nu\) times the number of incongruent pairs of numbers \(\alpha\), \(\beta\) for which \(\alpha\) and \(\beta\) are not both divisible by \(q\).

To determine this last number, first choose for \(\alpha\) one of the \((q^\nu-q^{\nu-1})\) residues modulo \(q^\nu\) not divisible by \(q\). We can then choose any residue at all for \(\beta\), giving \(q^\nu(q^\nu-q^{\nu-1})\) admissible pairs \(\alpha\), \(\beta\). If, on the other hand, \(\alpha\) is one of the \(q^{\nu-1}\) residues modulo \(q^\nu\) divisible by \(q\), we have to restrict \(\beta\) to the \((q^\nu-q^{\nu-1})\) residues not divisible by \(q\), which gives us another \(q^{\nu-1}(q^\nu-q^{\nu-1})\) pairs \(\alpha\), \(\beta\). Altogether, then, the number of admissible pairs \(\alpha\), \(\beta\) is
\[q^\nu(q^\nu-q^{\nu-1})+q^{\nu-1}(q^\nu-q^{\nu-1})=q^{2\nu-2}(q^2-1).\]
\emph{Thus the value of \(2\mu(q^\nu)\) is}
\[2\mu(q^\nu)=q^{3\nu}\left(1-\frac{1}{q^2}\right).\]
\emph{The index of the homogeneous principal congruence group of level \(n\)}\Fn{Cf. the discussion on \Go{en-f-I-93}{p. 93} ff. in C. Jordan, \emph{Traité des substitutions et des équations algébriques}, Paris (1870) [or also Oeuvres de Galois, Liouville's Journal vol. 11 (1846)].} \emph{is then:} \NFolio{I}{397}\[2\mu(n)=n^3\left(1-\frac{1}{q_1^2}\right)\left(1-\frac{1}{q_2^2}\right)\left(1-\frac{1}{q_3^2}\right)\cdots. \tag{6}\]

To return from here to the inhomogeneous principal congruence group of this level, we first adjoin the homogeneous substitution \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) to the homogeneous principal congruence group of the same level. By composition we then get, as we explained more fully above, the homogeneous subgroup corresponding to the inhomogeneous principal congruence group under the hemihedral isomorphism. \emph{We thus find the following index for the inhomogeneous principal congruence group \(\Gamma_{\mu(n)}\):}
\[\mu(n)=\frac{n^3}{2}\left(1-\frac{1}{q_1^2}\right)\left(1-\frac{1}{q_2^2}\right)\left(1-\frac{1}{q_3^2}\right)\cdots. \tag{7}\]

But here there is an exception that we have passed over so far for the sake of brevity: for \(n=2\), \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) already belongs to the homogeneous principal congruence group, so adjoining it will not \emph{reduce} the index to half its value. \emph{The inhomogeneous principal congruence group of level 2 therefore has exactly the same index as the homogeneous one, and by formula \((6)\) we find that it is six}; we have known this since chapter 4, of course.

\SecHead{\SecMark{1-2-7-s5}{§ 5. Comparison of the groups Γₙ and the principal congruence groups Γμ₍ₙ₎. Principal congruence groups of the preceding chapter}}{§ 5.}{Comparison of the groups \(\Gamma_{\{n\}}\) and the principal congruence groups \(\Gamma_{\mu(n)}\). Principal congruence groups of the preceding chapter.}
First of all, the counts in the preceding section give the important result \emph{that the principal congruence group is a subgroup of \Sp{finite} index in the modular group.} It follows at once that in all cases \(n\geqq 6\) the group \(\Gamma_{\{n\}}\) we studied earlier is indeed a subgroup of the principal congruence group of level \(n\), but does not coincide with it; for all the groups \(\Gamma_{\{6\}}\), \(\Gamma_{\{7\}}\), \(\cdots\) were, of course, subgroups of index \(\infty\). Thus for the groups \(\Gamma_{\{n\}}\) with \(n\geqq 6\), our discussion so far has answered the arithmetical question raised in \Go{en-1-2-7-s1}{§ 1} of this chapter only in part. At the end of this chapter we shall give some further results along these lines, essentially negative ones. But even these will not settle the principal question that remains for the groups \(\Gamma_{\{6\}}\), \(\Gamma_{\{7\}}\cdots\): what is the arithmetical character of their substitutions?

Let us now put together a table giving, for some \NFolio{I}{398}of the lowest levels \(n\), the index \(\mu\) and genus\Fn{The genus is found from \(\mu\) and \(n\) using formula (6) \Go{en-f-I-342}{p. 342}.} \(p\) of the corresponding principal congruence groups. We find by calculation:
\[\begin{array}{r|r|r} n & \mu & p \\ \hline\hline 2 & 6 & 0 \\ 3 & 12 & 0 \\ 4 & 24 & 0 \\ 5 & 60 & 0 \\ 6 & 72 & 1 \\ 7 & 168 & 3 \end{array} \quad \begin{array}{r|r|r} n & \mu & p \\ \hline\hline 8 & 192 & 5 \\ 9 & 324 & 10 \\ 10 & 360 & 13 \\ 11 & 660 & 26 \\ 12 & 576 & 25 \\ 16 & 1536 & 81\end{array} \tag{1}\]

First of all, we can see the important result at once: \emph{For}
\[n=2, 3, 4, 5\]
\emph{the subgroups \(\Gamma_{\{n\}}\) are identical with the corresponding principal congruence groups}; indeed, \(\Gamma_{\{n\}}\) is always contained in \(\Gamma_{\mu(n)}\), and for these four values the previously determined index of \(\Gamma_{\{n\}}\) in the whole group \(\Gamma\) agrees in each case with that of \(\Gamma_{\mu(n)}\). \emph{For \(n=2,\penalty300  3,\penalty300  4,\penalty300  5\), then, we know the arithmetical character of the subgroups \(\Gamma_{\{n\}}\) completely.}

Further, as the table above shows, the principal congruence group of level 6 gives us a normal subgroup of the sixth class and of index 72, and the principal congruence group of level 7 a normal subgroup of the seventh class and of index 168. It is natural now to wonder whether these subgroups \(\Gamma_{72}\) and \(\Gamma_{168}\) might be identical with the two subgroups of these indices that we defined for the sixth and seventh classes in the preceding chapter by the branching theorem. To decide this, we must go back to the generating substitutions\Fn{Cf. formulas (1) to (5) in \Go{en-1-2-6-s7}{§ 7} and formulas (1) to (6) in \Go{en-1-2-6-s8}{§ 8} of the preceding chapter, respectively.} of those two subgroups from the preceding chapter. We see at once: \emph{All the generators of the first of these two groups are congruent to the identity modulo \(6\), and all the generators of the second modulo \(7\).} The two groups are therefore certainly contained in the principal congruence groups of levels 6 and 7, respectively. But the groups in question had the same indices, 72 and 168, as these principal congruence groups, so we conclude that they must coincide with them. Hence the result: \emph{The normal subgroups of the sixth and seventh classes defined by the polygons in Fig. \(84\) p. \(365\) and Fig. \(86\)} \NFolio{I}{399}\emph{p. \(370\) are identical with the principal congruence groups of levels six and seven, respectively.}

But besides the groups we have just considered, we found a whole series of further subgroups of the seventh class in the preceding chapter by decomposing \(G_{168}\) into its subgroups using theorems established earlier. In the same way, by decomposing \(G_{72}\), \(G_{60}\), and so on, we could have defined subgroups of the sixth, fifth, and further classes. How are we to do justice to these subgroups here? To work this out, let us bring in at once, in full generality, the finite group \(G_{\mu(n)}\) corresponding to the principal congruence group \(\Gamma_{\mu(n)}\); in doing so we shall arrive at the general notion of congruence groups of level \(n\), which we referred to in the note above on \Go{en-f-I-388}{p. 388}.

We shall not return to the entries in our table (1) for \(n>7\) until later.

\SecHead{\SecMark{1-2-7-s6}{§ 6. General remarks on congruence groups of level n}}{§ 6.}{General remarks on congruence groups of level \(n\).}
As we know, the inhomogeneous principal congruence group of level \(n\) has a corresponding group \(G_{\mu(n)}\), to which the whole group \(\Gamma\) reduces when we no longer distinguish modular substitutions that are congruent modulo \(n\). In \Go{en-1-2-5-s8}{§ 8} of the chapter before last (\Go{en-f-I-325}{p. 325}) we discussed in general what decomposing this group \(G_{\mu(n)}\) into its subgroups means for solving our group-theoretic problem. In the way described there, decomposing \(G_{\mu(n)}\) gives us \emph{all} the subgroups of \(\Gamma\) that themselves contain the principal congruence group \(\Gamma_{\mu(n)}\). Let us speak again of the \(\mu(n)\) distinct types of inhomogeneous modular substitutions \(V\) modulo \(n\). Then, in the way just indicated, evidently \emph{we are led to subgroups consisting of \Sp{all} the substitutions that reduce modulo \(n\) to a particular list of types}; the operations of \(G_{\mu(n)}\) corresponding to these types then form a subgroup of \(G_{\mu(n)}\), the very one that led us to the subgroup of \(\Gamma\) in question.

We have found a kind of subgroup of the modular group \emph{whose arithmetical character can clearly be described in full by congruences modulo \(n\)}. We shall now call all such subgroups \emph{congruence groups of level \(n\)}. The principal congruence group of level \(n\) \NFolio{I}{400}is then a subgroup common to all the other congruence groups at this level, and we find \emph{all} of these by decomposing the group \(G_{\mu(n)}\) into all its subgroups. In particular, once we have found a subgroup \(G_\nu\) of order \(\nu\) in \(G_{\mu(n)}\), it will correspond to a congruence group of level \(n\) in which the principal congruence group has index \(\nu\), so the congruence group itself has index \(\frac{\mu(n)}{\nu}\) in the whole group \(\Gamma\). Indeed, that is just the index \(G_\nu\) would have in \(G_{\mu(n)}\). We can then use the corresponding fundamental polygons to explain geometrically the relation of the principal congruence group \(\Gamma_{\mu(n)}\) to the congruence group just described, \(\Gamma_{\frac{\mu(n)}{\nu}}\), of level \(n\) and index \(\frac{\mu(n)}{\nu}\). The polygon \(F_{\mu(n)}\) of the principal congruence group \(\Gamma_{\mu(n)}\) will split into \(\nu\) subregions relatively equivalent with respect to \(\Gamma_{\frac{\mu(n)}{\nu}}\), and any one of them can be chosen as the fundamental domain \(F_{\frac{\mu(n)}{\nu}}\) of \(\Gamma_{\frac{\mu(n)}{\nu}}\).

On this last point we are dealing, as we can see, with relations whose general validity we already discussed in the chapter before last. What is really new, however, is that we have defined particular groups \(G_{\mu(n)}\) in a form that lends itself especially well to investigation by arithmetical methods. \emph{Since we take the decomposition of the \(G_{\mu(n)}\) into their subgroups as our next and most important task, let us leave aside for now the corresponding congruence groups themselves and their fundamental polygons in the \(\omega\) half-plane.} Returning to them later will of course present no difficulty, and we shall put it off until another line of inquiry calls directly for the polygons as such.

Let us agree at once to make our terminology a little more precise. If the level is composite, say \(n=6\), the corresponding principal congruence group \(\Gamma_{72}\) is also contained, for instance, in all the subgroups we already met at level two, so decomposing \(G_{72}\) would lead us back to these as well. Even so, we shall assign these subgroups not to level six but to level two, since congruences modulo 2 are already enough to characterize them completely. \emph{In general, then, we shall} \NFolio{I}{401}\emph{assign a congruence group to level \(n\) if it can be characterized completely with \(n\) as the modulus, but not with a smaller divisor of \(n\).}

It is especially interesting to go back to the groups of the preceding chapter, to \(\Gamma_{168}\), for example. We now know this to be the principal congruence group of level 7, and accordingly we take the corresponding \(G_{168}\) to be the group of incongruent substitutions modulo 7. In decomposing it we must therefore recover all the subgroups that we showed by geometric considerations to exist in the \(G_{168}\) of the preceding chapter. Consider, for example, the parabolic substitutions \(S(\omega)=\omega+1\), \(S^2(\omega)=\omega+2\), and so on, modulo 7. They reduce to just \emph{seven} distinct operations \(S\), \(S^2\), \(\cdots\), \(S^6\), \(S^7\equiv 1\), which clearly form a cyclic \(G_7\) within \(G_{168}\). In fact, we found such groups \(G_7\) at the time and proved that each of them was permutable with 21 operations of \(G_{168}\) that formed a group \(G_{21}\). If we now want to write down the arithmetical form of these 21 operations \(V\), we must express the condition that the operation \(V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) conjugates the generator \(S\) of that \(G_7\) to a substitution that again belongs to \(G_7\); the operation \(V\) belongs to the \(G_{21}\) in question if and only if this condition holds. Written out, the condition is
\[V^{-1}SV\equiv\begin{pmatrix} 1+\gamma\delta, & \delta^2 \\ -\gamma^2, & 1-\gamma\delta \end{pmatrix}\equiv\begin{pmatrix} 1, & \nu \\ 0, & 1 \end{pmatrix}, \Mod{7},\]
where \(\nu\) is an arbitrary integer. We see, then, that \(\gamma\equiv 0, \Mod{7}\) must hold; at the same time, every operation with \(\gamma\equiv 0\) satisfies our condition. And indeed there are exactly 21 incongruent operations of this kind modulo 7; besides the operations of \(G_7\) itself, there are those of the types
\[V\equiv\begin{pmatrix} 2, & \beta \\ 0, & 4 \end{pmatrix}, \quad V\equiv\begin{pmatrix} 4, & \beta \\ 0, & 2 \end{pmatrix}, \Mod{7}.\]
In each case \(\beta\) runs through a system of residues modulo 7, so that we really do have 14 more operations \(V\). It is also very easy to check directly that the 21 operations we have described form a \(G_{21}\) on their own. We can likewise calculate at once that all 14 of the operations mentioned last have period three, without exception (as we already know from earlier); indeed, by repeating any operation \(V\equiv\begin{pmatrix} 2, & \beta \\ 0, & 4 \end{pmatrix}\) we immediately get \(V^2\equiv\begin{pmatrix} 4, & -\beta \\ 0, & 2 \end{pmatrix}\), \(V^3\equiv 1\), so that in \(V\) we have found the generator \NFolio{I}{402}of a cyclic \(G_3\). We shall not carry the discussion further here; that would only anticipate work we shall have to do at considerable length in the next chapters.

Finally, we must also turn to the homogeneous modular substitutions. As we know, modulo \(n\) they reduce to \(2\mu(n)\) incongruent operations forming the homogeneous group \(G_{2\mu(n)}\). The subgroups of this \(G_{2\mu(n)}\) then clearly give us the homogeneous congruence groups of level \(n\), and their relation to the homogeneous principal congruence group of level \(n\) is quite analogous to the corresponding relation for the inhomogeneous groups. Moreover, once we have decomposed the inhomogeneous \(G_{\mu(n)}\) into its subgroups, the hemihedral isomorphism between the two kinds of group makes it easy to decompose the homogeneous \(G_{2\mu(n)}\). Each inhomogeneous subgroup \(G_\nu\) corresponds to a homogeneous \(G_{2\nu}\) of twice the order, and all we need to examine in each case is whether this \(G_{2\nu}\) contains any homogeneous subgroups \(G_\nu\) holohedrically isomorphic to the inhomogeneous \(G_\nu\). We shall give detailed examples of this too in the next chapter.

\SecHead{\SecMark{1-2-7-s7}{§ 7. On an important principle of group theory}}{§ 7.}{On an important principle of group theory.}
Before we go on, we must pause for a discussion of general significance in group theory, which we will put to use at once in our further study of congruence groups\Fn{The discussion that follows was added by the \Sp{editor}. The group-theoretic principle used in the text is, incidentally, not new in itself; it has already been used on various occasions, at least in special cases. In keeping with a familiar property of quadric surfaces, the same principle appears at once when one studies groups of orthogonal substitutions in four variables. Cf., for example, Goursat, \emph{Sur les substitutions orthogonales\Qm{5} et les divisions régulières de l'espace}, Annales de l'Ecole Normale, ser. 3, vol. VI (1889).}\Qt{5}{“On orthogonal substitutions and regular divisions of space”}. Suppose we are given two groups \(G_s\) and \(G_t\) of finite orders \(s\) and \(t\), respectively, made up of operations of the same kind but not otherwise specified. Let us call the operations of the one 1, \(v_1\), \(v_2\), \(\cdots\), \(v_{s-1}\), and those of the other 1, \(w_1\), \(w_2\), \(\cdots\), \(w_{t-1}\), and require that every operation in the first of these two lists commute with every operation in the second, which we express symbolically by
\[v_iw_k=w_kv_i.\tag{1}\]
Under this assumption, combining \NFolio{I}{403}\(G_s\) and \(G_t\) gives a group \(G_{st}\) of order \(st\), whose operations we can conveniently arrange in the following table:
\[\begin{array}{ccccc} 1, & v_1, & v_2, & \cdots & v_{s-1}, \\ w_1, & v_1w_1, & v_2w_1, & \cdots & v_{s-1}w_1, \\ w_2, & v_1w_2, & v_2w_2, & \cdots & v_{s-1}w_2, \\ \hdotsfor{5} \\ w_{t-1}, & v_1w_{t-1}, & v_2w_{t-1}, & \cdots & v_{s-1}w_{t-1}. \end{array} \tag{2}\]
Within this \(G_{st}\) the two given groups \(G_s\) and \(G_t\) are normal subgroups. We assume that we have already found all the subgroups of each of these two groups \(G_s\), \(G_t\). Our task is to develop the means of finding the subgroups of \(G_{st}\) from these as simply as possible.

If \(G_\sigma\) is any subgroup we pick from \(G_s\), and \(G_\tau\) is any such subgroup of \(G_t\), combining \(G_\sigma\) and \(G_\tau\) clearly gives a \(G_{\sigma\tau}\). Imagine placing the \(\sigma\) operations of \(G_\sigma\) at the beginning of the first row of (2), and likewise the \(\tau\) operations of \(G_\tau\) at the head of the first column of (2). Then the \(\sigma\tau\) operations of \(G_{\sigma\tau}\) will fill a rectangle of \(\sigma\) columns and \(\tau\) rows set into the upper left corner of the table (2). \emph{From the way it is formed, we call \(G_{\sigma\tau}\) a combined subgroup of \(G_{st}\).} Now in general there are other subgroups of \(G_{st}\) besides the combined ones, and we must determine what distinguishes them.

To this end, let \(G\) be any subgroup of \(G_{st}\), as yet entirely unspecified. Let this subgroup \(G\) have in common with \(G_s\) a subgroup that we will again call \(G_\sigma\), with operations 1, \(v_1\), \(v_2\), \(\cdots\), \(v_{\sigma-1}\); likewise, let \(G\) have in common with \(G_t\) a subgroup \(G_\tau\) with operations 1, \(w_1\), \(w_2\), \(\cdots\), \(w_{\tau-1}\). \emph{Then the combined group \(G_{\sigma\tau}\) formed from these two groups \(G_\sigma\) and \(G_\tau\) must be contained in \(G\), and at the same time we see that \(G_{\sigma\tau}\) is the largest combined group contained in \(G\).}

We now establish the following theorem by elementary group-theoretic considerations: \(G\) contains either \(\sigma\) operations or none from any given row of (2), and likewise either \(\tau\) operations or none from any given column. If, then, \(G\) contains a further operation besides those of \(G_{\sigma\tau}\), we can arrange the table (2) so as to call this operation \(v_\sigma w_\tau\), and at once we find \(\sigma\tau\) more operations in \(G\), formed by composing \(v_\sigma w_\tau\) with \(G_{\sigma\tau}\). Let us picture \NFolio{I}{404}these \(\sigma\tau\) operations in the table (2) at the intersections of columns \((\sigma+1)\), \((\sigma+2)\), \(\cdots\), \(2\sigma\) with rows \((\tau+1)\), \((\tau+2)\), \(\cdots\), \(2\tau\). If we have still not exhausted the operations of \(G\), let us take \(v_{2\sigma}w_{2\tau}\) next, and with it at once another \(\sigma\tau\) new operations, which we can picture arranged in (2) in the same way as a third rectangle. Then let \(v_{3\sigma}w_{3\tau}\) be added, and so on, until finally, with \(v_{(\varkappa-1)\sigma}w_{(\varkappa-1)\tau}\) and the corresponding \(\sigma\tau\) operations formed by composing \(v_{(\varkappa-1)\sigma}w_{(\varkappa-1)\tau}\) with \(G_{\sigma\tau}\), we have exhausted the whole group \(G\). This last group will then contain \(\varkappa\cdot\sigma\tau\) distinct operations, so from now on we denote it by \(G_{\varkappa\sigma\tau}\). \emph{In keeping with our usual terminology, we will call \(G_{\sigma\tau}\) a subgroup of index \(\varkappa\) in \(G_{\varkappa\sigma\tau}\), and in the \(\varkappa\) operations}
\[1, v_\sigma w_\tau, v_{2\sigma}w_{2\tau}, \cdots, v_{(\varkappa-1)\sigma}w_{(\varkappa-1)\tau}\tag{3}\]
\emph{we have a system of representatives for \(G_{\sigma\tau}\) as a subgroup of \(G_{\varkappa\sigma\tau}\).}

The \(\varkappa\sigma\) operations we have just encountered, 1, \(v_1\), \(v_2\), \(\cdots\), \(v_{\varkappa\sigma-1}\), which occur, some on their own and others combined with operations \(w\), in \(G_{\varkappa\sigma\tau}\), now form a subgroup \(G_{\varkappa\sigma}\) of \(G_s\). Indeed, if \(v_i\) and \(v_k\) are any two of these \(\varkappa\sigma\) operations, then \(G_{\varkappa\sigma\tau}\) must contain two operations \(v_iw_g\), \(v_kw_h\), and with them \((v_iv_k)\cdot(w_gw_h)\) as well, so that \((v_iv_k)\) also belongs among the \(\varkappa\sigma\) operations \(v\) just named. In the same way, the \(\varkappa\tau\) operations 1, \(w_1\), \(w_2\), \(\cdots\), \(w_{\varkappa\tau-1}\) form a subgroup \(G_{\varkappa\tau}\) of \(G_t\), and we now use \(G_{\varkappa\sigma}\) and \(G_{\varkappa\tau}\) to form the combined group \(G_{\varkappa^2\sigma\tau}\). \emph{This, then, is the smallest combined subgroup of \(G_{st}\) that contains \(G_{\varkappa\sigma\tau}\).} Since we thus find \(G_{\varkappa\sigma\tau}\) lying between the two combined subgroups \(G_{\sigma\tau}\) and \(G_{\varkappa^2\sigma\tau}\), we will call our group \(G_{\varkappa\sigma\tau}\) an \emph{intermediate subgroup} of \(G_{st}\) to distinguish it from the combined groups.

To carry our argument further, we now have the important theorem \emph{that the subgroup denoted by \(G_\sigma\) is normal in \(G_{\varkappa\sigma}\).} For if \(v_i\) is an operation of \(G_\sigma\), so that \(i<\sigma\), and \(v_k\) is any operation of \(G_{\varkappa\sigma}\), then there is an operation \(w_lv_k\) in \(G_{\varkappa\sigma\tau}\), which must therefore also contain \((w_lv_k)^{-1}v_i(w_lv_k)=v_k^{-1}v_iv_k\). But this last operation at the same time belongs, by its form, to \(G_s\), and so, since both \(G_s\) and \(G_{\varkappa\sigma\tau}\) contain it, it is an operation of \(G_\sigma\): thus we do indeed have \(v_k^{-1}G_\sigma v_k=G_\sigma\) in general. \emph{Similarly, \(G_\tau\) is a normal subgroup of \(G_{\varkappa\tau}\)}, and by (1) we conclude at once \emph{that \(G_{\sigma\tau}\) is also a normal subgroup \NFolio{I}{405}of \(G_{\varkappa^2\sigma\tau}\) and hence, of course, of \(G_{\varkappa\sigma\tau}\) as well.} We will have a system of representatives for \(G_\sigma\) as a subgroup of \(G_{\varkappa\sigma}\) in
\[1, v_\sigma, v_{2\sigma}, \cdots, v_{(\varkappa-1)\sigma},\tag{4}\]
while a corresponding system for \(G_\tau\) as a subgroup of \(G_{\varkappa\tau}\) is made up of the operations
\[1, w_\tau, w_{2\tau}, \cdots, w_{(\varkappa-1)\tau}.\tag{5}\]

Let us now regard the operations of \(G_{\sigma\tau}\) as not essentially distinct from one another, a step we have already taken more than once with normal subgroups. Then \(G_{\varkappa\sigma}\) reduces to a \(g_\varkappa^{(v)}\), which we can identify as the group of operations (4); likewise \(G_{\varkappa\tau}\) becomes the \(g_\varkappa^{(w)}\) of operations (5), while our intermediate group \(G_{\varkappa\sigma\tau}\) itself reduces to the \(g_\varkappa\) of operations (3). The main theorem of our discussion is now the following: \emph{The groups \(g_\varkappa^{(v)}\) and \(g_\varkappa^{(w)}\) just introduced can be put in holohedrically isomorphic correspondence by assigning the \(\nu\)th operation in the list \((4)\) to the \(\nu\)th in the list \((5)\), with \(\nu\) running through the numbers \(1\), \(2\), \(3\), \(\cdots\), \(\varkappa\).} For if we compose any two operations \(v_{\alpha\sigma}w_{\alpha\tau}\) and \(v_{\beta\sigma}w_{\beta\tau}\) of \(g_\varkappa\), we get another operation of this group \(g_\varkappa\). Thus, using a sign for equivalence that we used before (\Go{en-f-I-321}{p. 321}) on a similar occasion, we have \(v_{\alpha\sigma}w_{\alpha\tau}\cdot v_{\beta\sigma}w_{\beta\tau}\sim v_{\gamma\sigma}w_{\gamma\tau}\), an equation that splits at once into the two:
\[v_{\alpha\sigma}v_{\beta\sigma}\sim v_{\gamma\sigma}, \quad w_{\alpha\tau}w_{\beta\tau}\sim w_{\gamma\tau},\]
which makes our assertion evident.

We can now reverse the result we have just reached and so arrive at the main theorem we have been aiming at here, on the existence of intermediate subgroups. Suppose that classifying the subgroups of \(G_s\) has led to two subgroups \(G_\sigma\) and \(G_{\varkappa\sigma}\), of which the former is normal in the latter; let the two subgroups \(G_\tau\) and \(G_{\varkappa\tau}\) found in \(G_t\) stand in the same relation to each other. On treating the operations of \(G_\sigma\) as not essentially distinct from one another, let \(G_{\varkappa\sigma}\) reduce to a \(g_\varkappa^{(v)}\), whose operations we may at once take to be denoted again by (4). Likewise, let \(G_{\varkappa\tau}\) reduce to a \(g_\varkappa^{(w)}\) of operations (5) if we no longer treat the operations of \(G_\tau\) as distinct from one another. \emph{To every possible holohedrically isomorphic correspondence between the groups \(g_\varkappa^{(v)}\) and \(g_\varkappa^{(w)}\) there then corresponds an intermediate subgroup \(G_{\varkappa\sigma\tau}\), lying between the \NFolio{I}{406}combined subgroups \(G_{\sigma\tau}\) and \(G_{\varkappa^2\sigma\tau}\) of \(G_{st}\), formed from \(G_\sigma\), \(G_\tau\) and from \(G_{\varkappa\sigma}\), \(G_{\varkappa\tau}\), respectively.} For if this holohedral isomorphism is brought about, say, by matching \(v_\sigma\) with \(w_\tau\), \(v_{2\sigma}\) with \(w_{2\tau}\), and so on, then let us compose these operations to give the \(\varkappa\) new ones 1, \(v_\sigma w_\tau\), \(v_{2\sigma}w_{2\tau}\), \(\cdots\), \(v_{(\varkappa-1)\sigma}w_{(\varkappa-1)\tau}\), which then form a subgroup \(g_\varkappa\) in the \(g_{\varkappa^2}\) formed by combining \(g_\varkappa^{(v)}\) and \(g_\varkappa^{(w)}\). From this \(g_\varkappa\) we now reason back, by an argument we have used repeatedly, to the existence of an intermediate \(G_{\varkappa\sigma\tau}\), formed by composing \(G_{\sigma\tau}\) with the operations 1, \(v_\sigma w_\tau\), \(v_{2\sigma}w_{2\tau}\), \(\cdots\), \(v_{(\varkappa-1)\sigma}w_{(\varkappa-1)\tau}\), provided that we now interpret these again as operations of the group \(G_{\varkappa^2\sigma\tau}\), no longer treating the operations of \(G_{\sigma\tau}\) as identical to one another.

We will now explain more fully how this discussion applies to congruence groups.

\SecHead{\SecMark{1-2-7-s8}{§ 8. Illustrating the discussion of the preceding section with the G₇₂ of level six}}{§ 8.}{Illustrating the discussion of the preceding section with the \(G_{72}\) of level six.}
The general discussion above now applies to our questions when we have to classify the subgroups of the finite groups \(G_{\mu(n)}\) that arise for composite levels \(n\). It will be useful to illustrate this application first with an example, before we discuss it for the most general case of a composite level. We choose level \(n=6\), at which the group whose subgroups we have to find is the \(G_{72}\) we already defined geometrically in the preceding chapter. With the theorems just proved, we will have no trouble classifying the subgroups of \(G_{72}\) if we have already done the same for the groups belonging to \(n=2\) and \(n=3\), namely \(G_6\) and \(G_{12}\), respectively. But this \(G_6\) is of course a dihedral group, while \(G_{12}\) is of tetrahedral type; we therefore know the structure of both from the “Vorlesungen über das Ikosaeder.”

The principal congruence group of level six \(\Gamma_{72}\) is contained in the principal congruence group of level three. Since the latter has index twelve in the whole group \(\Gamma\), the \(G_{72}\) belonging to level six will contain in all \(72:12=6\) operations congruent to the identity modulo 3, which we will call
\[1, v_1, v_2, v_3, v_4, v_5.\tag{1}\]
These substitutions form a normal \(G_6\) in \(G_{72}\), because the principal congruence group of level three is itself normal in the whole group \(\Gamma\). No two of the \NFolio{I}{407}six substitutions (1) can be congruent modulo 2. If \(v_i\equiv v_k, \Mod{2}\), it would follow at once that \(v_iv_k^{-1}\equiv 1, \Mod{2}\), while all six substitutions (1) are, of course, congruent to one another modulo 3:
\[1\equiv v_1\equiv v_2\equiv\cdots\equiv v_5, \quad \Mod{3}. \tag{2}\]
Accordingly, \(v_iv_k^{-1}\) would be congruent to the identity both modulo 2 and modulo 3, and hence also modulo 6, as we see at once. But that would give \(v_i\equiv v_k, \Mod{6}\), so that \(v_i\) and \(v_k\) would have to represent the same operation of \(G_{72}\). We see in this way that (1) gives us a system of substitutions incongruent modulo 2, \emph{and can therefore identify the \(G_6\) made up of them as the finite \(G_6\) belonging to the principal congruence group \(\Gamma_6\) of level two.}

In just the same way, there will be twelve substitutions in \(G_{72}\) congruent to the identity modulo 2,
\[1, w_1, w_2, \cdots, w_{11},\tag{3}\]
and these form a normal \(G_{12}\) in \(G_{72}\). In (3), then, we have a system of substitutions incongruent modulo 3, \emph{so that we can identify the \(G_{12}\) just mentioned as the finite \(G_{12}\) belonging to the principal congruence group of level three, and as such it is of tetrahedral type.}

Since our \(G_{12}\) is normal in \(G_{72}\), we certainly have \(v_i^{-1}w_kv_i\equiv w_l, \Mod{6}\). But if we take this last congruence only modulo 3, it reads \(w_k\equiv w_l, \Mod{3}\) by (2), from which it follows that \(w_k\) and \(w_l\) are identical. Thus we have
\[v_iw_k\equiv w_kv_i, \quad \Mod{6}; \tag{4}\]
that is, \emph{within our \(G_{72}\) every substitution \(v_i\) in the list \((1)\) commutes with every substitution \(w_k\) in the list \((3)\).} Combining \(G_6\) and \(G_{12}\) now gives \(G_{72}\) itself; we can see its operations in the following table:
\[\begin{array}{lllll} 1, & v_1, & v_2, & \cdots, & v_5 \\ w_1, & v_1w_1, & v_2w_1, & \cdots, & v_5w_1 \\ w_2, & v_1w_2, & v_2w_2, & \cdots, & v_5w_2 \\ \hdotsfor{5} \\ w_{11}, & v_1w_{11}, & v_2w_{11}, & \cdots, & v_5w_{11}.\end{array}\]

As we can see, the assumptions on which the discussion of the preceding section rests are fully satisfied by our \(G_{72}\); so let us now draw for it, too, the conclusions that held quite generally above for \(G_{st}\).

First, we can specify at once quite a number of combined subgroups \NFolio{I}{408}of \(G_{72}\) by combining each subgroup of \(G_6\) with each of those of \(G_{12}\). Beyond these, however, there are also intermediate subgroups, and we want to examine at least one of them here in a little more detail. In \(G_6\) there is a normal subgroup \(G_3\); let its substitutions be 1, \(v_1\), \(v_2\). Let us choose this \(G_3\) as the subgroup denoted in general above by \(G_\sigma\), with \(G_{\varkappa\sigma}\) now to be our \(G_6\). In \(G_{12}\) there is a four-group \(G_4\), and in it three \(G_2\), each normal in \(G_4\). Let the operations of \(G_4\) be 1, \(w_1\), \(w_2\), \(w_3\); let a particular \(G_2\) we single out contain 1 and \(w_1\). We then take this \(G_2\) as the group denoted above by \(G_\tau\), while \(G_{\varkappa\tau}\) will now be our four-group \(G_4\). In place of \(g_\varkappa^{(v)}\) and \(g_\varkappa^{(w)}\) we have here two groups \(g_2\) of order two. In fact, we can at once put these into holohedrically isomorphic correspondence in \emph{one} definite way; more generally, any two cyclic groups of the same order can always be put into this relation. We see that all the conditions for the existence of an intermediate \(G_{2\cdot 2\cdot 3}\) are met here; let us now find its substitutions explicitly as well.

Combining the four-group \(G_4\) with the \(G_6\) of substitutions (1) gives a \(G_{24}\) whose operations, arranged in the usual way, are as follows:
\[G_4\left\{\overbrace{\begin{array}{r|l} G_2\left\{\overbrace{\begin{array}{lll} 1, & \begin{pmatrix} 1, & 3 \\ 3, & 4 \end{pmatrix}, & \begin{pmatrix} 2, & 3 \\ 3, & 5 \end{pmatrix} \\ \begin{pmatrix} 1, & 2 \\ 2, & 5 \end{pmatrix}, & \begin{pmatrix} 1, & 5 \\ 5, & 2 \end{pmatrix}, & \begin{pmatrix} 2, & 1 \\ 1, & 1 \end{pmatrix} \end{array}}^{G_3}\right. & \begin{array}{lll} \begin{pmatrix} 1, & 3 \\ 0, & 1 \end{pmatrix}, & \begin{pmatrix} 1, & 0 \\ 3, & 1 \end{pmatrix}, & \begin{pmatrix} 2, & 3 \\ 3, & 2 \end{pmatrix} \\ \begin{pmatrix} 1, & 5 \\ 2, & 5 \end{pmatrix}, & \begin{pmatrix} 1, & 2 \\ 5, & 5 \end{pmatrix}, & \begin{pmatrix} 2, & 1 \\ 1, & 4 \end{pmatrix} \end{array} \\ \hline \begin{array}{lll} \begin{pmatrix} 1, & 4 \\ 4, & 5 \end{pmatrix}, & \begin{pmatrix} 1, & 1 \\ 1, & 2 \end{pmatrix}, & \begin{pmatrix} 2, & 5 \\ 5, & 1 \end{pmatrix} \\ \begin{pmatrix} 3, & 2 \\ 4, & 3 \end{pmatrix}, & \begin{pmatrix} 3, & 5 \\ 1, & 0 \end{pmatrix}, & \begin{pmatrix} 0, & 1 \\ 5, & 3 \end{pmatrix} \end{array} & \begin{array}{lll} \begin{pmatrix} 1, & 1 \\ 4, & 5 \end{pmatrix}, & \begin{pmatrix} 1, & 4 \\ 1, & 5 \end{pmatrix}, & \begin{pmatrix} 2, & 5 \\ 5, & 4 \end{pmatrix} \\ \begin{pmatrix} 3, & 5 \\ 4, & 3 \end{pmatrix}, & \begin{pmatrix} 3, & 2 \\ 1, & 3 \end{pmatrix}, & \begin{pmatrix} 0, & 1 \\ 5, & 0 \end{pmatrix} \end{array} \end{array}}^{G_6}\right.\]
Since for us \(\varkappa=2\), the operation denoted above by \(v_\sigma w_\tau\) is \(\begin{pmatrix} 1, & 1 \\ 4, & 5 \end{pmatrix}\). As an immediate calculation shows, the combined subgroup \(G_{2\cdot 3}\) is a cyclic \(G_6\), and composing its six substitutions with \(\begin{pmatrix} 1, & 1 \\ 4, & 5 \end{pmatrix}\) gives the six operations listed in the last rectangle of the table we have just set out, which we can also \NFolio{I}{409}readily recognize as operations of period two. \emph{The intermediate \(G_{12}\), made up of these last six substitutions and the combined \(G_{2\cdot 3}\), thus turns out to be a group \(G_{12}\) of dihedral type.}

\SecHead{\SecMark{1-2-7-s9}{§ 9. Reduction of the problem of classifying the subgroups of Gμ₍ₙ₎ or G₂μ₍ₙ₎. Historical remarks}}{§ 9.}{Reduction of the problem of classifying the subgroups of \(G_{\mu(n)}\) or \(G_{2\mu(n)}\). Historical remarks.}
What we did in the preceding sections is of general significance for levels \(n=n_1\cdot n_2\) that are the product of two relatively prime numbers \(n_1\), \(n_2\). To discuss this in general, however, we must use homogeneous substitutions, something that was not yet strictly necessary for the case \(n=6\) in the preceding section.

Two homogeneous modular substitutions are congruent modulo \(n\) if and only if they are congruent to each other modulo \(n_1\) and modulo \(n_2\) separately\Fn{It is easy to show that this theorem does not hold for inhomogeneous substitutions. In that case there are always \emph{two} operations incongruent modulo \(n\) that are both \(\equiv 1\) modulo \(n_1\) and modulo \(n_2\) separately. For example, the two types \(\begin{pmatrix} 7, & 0 \\ 0, & 7 \end{pmatrix}\), \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\), though distinct modulo 12, are nevertheless both congruent to the identity modulo 3 and modulo 4. It is for just this reason that we must bring in homogeneous substitutions in the text. There is, however, an exception when one of the numbers \(n_1\), \(n_2\) is 2; then the theorem holds for inhomogeneous substitutions in exactly the form in which it was stated in the text for homogeneous ones. This includes the example \(n=6\) considered in the preceding section, which is why we could work with inhomogeneous substitutions there without trouble.}. Now in the \(G_{2\mu(n)}\) of substitutions incongruent modulo \(n\) there will be a certain set of substitutions congruent to the identity modulo \(n_2\). No two substitutions in this set can be congruent modulo \(n_1\), while on the other hand all \(2\mu(n_1)\) types incongruent modulo \(n_1\) must occur in it. This is because, by \Go{en-1-2-7-s4}{§ 4}, \Go{en-f-I-395}{p. 395}, all types modulo \(n_1\) still occur in the principal congruence group of level \(n_2\). Thus the number of substitutions of \(G_{2\mu(n)}\) congruent to the identity modulo \(n_2\) is \(2\mu(n_1)\). \emph{These form a normal subgroup \(G_{2\mu(n_1)}\) in \(G_{2\mu(n)}\);} let it consist of
\[1, v_1, v_2, \cdots, v_{2\mu(n_1)-1}.\tag{1}\]
On the other hand, we can regard these \(2\mu(n_1)\) operations as a system of representatives for the homogeneous principal congruence group \(\Gamma_{2\mu(n_1)}\) in the whole group \(\Gamma\); \emph{this \(G_{2\mu(n_1)}\) is thus the finite group of order \(2\mu(n_1)\) belonging to level \(n_1\).} In \NFolio{I}{410}exactly the same way, the substitutions congruent to the identity modulo \(n_1\) form a normal \(G_{2\mu(n_2)}\) in \(G_{2\mu(n)}\), which we can regard as the finite group of order \(2\mu(n_2)\) belonging to level \(n_2\). Let its substitutions be denoted by
\[1, w_1, w_2, \cdots, w_{2\mu(n_2)-1}. \tag{2}\]

Since \(G_{2\mu(n_1)}\) is normal in \(G_{2\mu(n)}\), we certainly have
\[w_k^{-1}v_iw_k\equiv v_l, \Mod{n_1\cdot n_2}.\]
But if we consider this congruence only modulo \(n_1\), we get \(v_i\equiv v_l\Mod{n_1}\), since \(w_k\equiv 1, \Mod{n_1}\). But the substitutions (1) are all distinct modulo \(n_1\); we must therefore have \emph{\(i=l\), so that every operation in \((1)\) commutes with each individual operation in \((2)\):}
\[v_iw_k\equiv w_kv_i, \Mod{n}. \tag{3}\]

\emph{The group \(G_{2\mu(n)}\) is now clearly formed by combining its two subgroups \(G_{2\mu(n_1)}\), \(G_{2\mu(n_2)}\);} indeed, we also have (cf. 3 \Go{en-f-I-395}{p. 395}):
\[2\mu(n)=2\mu(n_1)\cdot 2\mu(n_2).\]

We see that once again all the assumptions for the discussion in \Go{en-1-2-7-s7}{§ 7}, \Go{en-f-I-402}{p. 402}, are satisfied, and that the group denoted there by \(G_{st}\) can therefore be identified directly with \(G_{2\mu(n)}\). Thus, following the rules worked out there, we can find all the subgroups contained in \(G_{2\mu(n)}\) by simple steps, if we suppose that we have first classified all the subgroups of \(G_{2\mu(n_1)}\) and \(G_{2\mu(n_2)}\) separately. \emph{We have thus reduced the problem of classifying the subgroups of \(G_{2\mu(n)}\) essentially to the two simpler problems of classifying the subgroups of \(G_{2\mu(n_1)}\) and \(G_{2\mu(n_2)}\).} It is plain how we are to carry the reduction of our task further. If factoring the number \(n\) into primes gives \(n=q^\nu\cdot q_1^{\nu_1}\cdot q_2^{\nu_2}\cdots\), we will first classify the subgroups of \(G_{2\mu(q^\nu)}\), \(G_{2\mu(q_1^{\nu_1})}\), \(\cdots\) separately, and then apply the rules of \Go{en-1-2-7-s7}{§ 7} repeatedly. There is thus no need at all to classify the subgroups of \(G_{2\mu(n)}\) for every possible value of \(n\); \emph{in essence our problem comes down instead to actually classifying, for all prime powers \(q^\nu\), the subgroups of the corresponding \(G_{2\mu(q^\nu)}\).} After that, for any given \(n\) we would have to go through the perhaps lengthy but in principle elementary steps of \Go{en-1-2-7-s7}{§ 7}, to complete the classification for \(G_{2\mu(n)}\) on the strength of the work already done for the groups \(G_{2\mu(q^\nu)}\).

\NFolio{I}{411}Let us say at once how far the problems posed here have been solved to date. Mr. Gierster has in fact classified the subgroups of the inhomogeneous \(G_{\mu(q^\nu)}\) for an arbitrary prime power\Fn{See the paper \emph{“Über die Galois'sche Gruppe der Modulargleichung, wenn der Transformationsgrad die Potenz einer Primzahl \(>2\) ist,”} Math. Ann. vol. 26, p. 309 (1885).}. (Only the case \(q=2\) was left aside for the time being, since it does not fall directly under the general case.) If we add that from here we could pass to the homogeneous groups \(G_{2\mu(q^\nu)}\) without any great effort, then, in view of what we have just said, we may consider the problem of classifying the subgroups of \(G_{2\mu(n)}\), and with it the problem of finding all congruence groups, essentially solved. It is in this sense that we recognize the great significance of the paper by Gierster just cited.

For the sake of brevity, to be sure, we cannot go on to follow Mr. Gierster all the way to the general case of a prime power \(q^\nu\). Instead, the only case we will treat in detail is the lowest one that arises here, that of a prime \(q\) itself. \emph{Indeed, this is just what we are to do in the next two chapters: give the complete classification of the subgroups of the inhomogeneous group \(G_{\mu(q)}\)} (which will give us the means to list all congruence groups of prime level). Here again, at prime level \(q\), a paper by Mr. Gierster has been fundamental\Fn{See Gierster's paper \emph{“Die Untergruppen der Galois'schen Gruppe der Modulargleichung für den Fall eines primzahligen Transformationsgrades,”} Math. Ann. vol. 18, p. 319 (1881).}, for it was there that the subgroups of \(G_{\mu(q)}\) were classified \Sp{completely} for the first time, and the completeness of the classification was proved. Many of the subgroups contained in \(G_{\mu(q)}\) had, to be sure, already been listed and studied by J. A. Serret\Fn{Cf. Serret's communications on this subject in the Comptes Rendus of 1859 and 1860, and his \emph{Cours d'algèbre supérieure\Qm{6}} vol. II, \Go{en-f-II-363}{p. 363} ff.}\Qt{6}{“Course in higher algebra”}. This is true, as we may note here by way of anticipation, particularly of the cyclic subgroups of \(G_{\mu(q)}\), which we will list in the next chapter. We will return on several occasions to the first investigations Galois carried out into the questions that concern us here\Fn{Oeuvres de Galois\Qm{7} l. c. (Lettre à Mr. Chevalier\Qm{8} of May 29, 1832).}\Qt{7}{“Works of Galois”}\Qt{8}{“Letter to Mr. Chevalier”}.

\NFolio{I}{412}\SecHead{\SecMark{1-2-7-s10}{§ 10. The branching scheme of normal congruence groups}}{§ 10.}{The branching scheme of normal congruence groups.}
At the end of this chapter we add a few more considerations to show how far our method of defining subgroups of the modular group by congruences modulo \(n\) extends. It is convenient to begin with the branching scheme of a normal congruence group of level \(n\), which we will call \(\Gamma^{(n)}\). Since \(\Gamma^{(n)}\) contains the principal congruence group of level \(n\) as a subgroup, the polygon of the latter can be covered once and completely by a definite number of polygons of \(\Gamma^{(n)}\). In particular, it follows that the branching scheme of the normal \(\Gamma^{(n)}\) will be \(\left\{2, 3, \frac{n}{\tau}\right\}\), where \(\tau\) is a divisor of the number \(n\). What we now want to show is that \(\tau\) must be 1 here, that is, \emph{that every congruence group that belongs to level \(n\) in the strict sense of § \(6\), p. \(401\), always has the branching scheme \(\{2, 3, n\}\).}

To this end we factor the level \(n\) into its prime factors \(n=q^\nu\cdot q_1^{\nu_1}\cdot q_2^{\nu_2}\cdots\) and pick out one of them, say \(q\), assuming that its exponent satisfies \(\nu>1\). Since under these circumstances we have \(\mu(n)=q^3\cdot\mu\left(\frac{n}{q}\right)\) by (7) \Go{en-f-I-397}{p. 397}, there will be in all \(q^3\) substitutions congruent to the identity modulo \(\frac{n}{q}\) in the \(G_{\mu(n)}\) of substitutions incongruent modulo \(n\). We find their form at once:
\[V\equiv\begin{pmatrix} 1+a\frac{n}{q}, & b\frac{n}{q} \\ c\frac{n}{q}, & 1-a\frac{n}{q} \end{pmatrix}, \quad \Mod{n}, \tag{1}\]
where \(a\), \(b\), \(c\) run independently through systems of residues modulo \(q\). These \(q^3\) operations form a normal subgroup \(G_{q^3}\) in \(G_{\mu(n)}\), since it is the principal congruence group of level \(\left(\frac{n}{q}\right)\) that reduces modulo \(n\) to this \(G_{q^3}\). The structure of this \(G_{q^3}\) is very easy to find. If we write an individual operation (1) briefly as \((a, b, c)\), an easy calculation gives the formula for composing two of them:
\[(a, b, c)\cdot(a', b', c')=(a+a', b+b', c+c').\]
From this we see, first, that every substitution (1) except the identity has period \(q\), and further that any two substitutions \NFolio{I}{413}(1) commute. Consequently there are in all \((q^2+q+1)\) cyclic \(G_q\) in \(G_{q^3}\), while combining any two of them gives a \(G_{q^2}\). One such \(G_{q^2}\), for example, consists of the \(q^2\) operations \((0, b, c)\), which can be generated by the two \((0, 1, 0)\) and \((0, 0, 1)\). Let us draw one more conclusion from this: \(G_{q^3}\) can be generated by the three operations
\[V_1=\begin{pmatrix} 1, & \frac{n}{q} \\ 0, & 1 \end{pmatrix}, \quad V_2=\begin{pmatrix} 1, & 0 \\ -\frac{n}{q}, & 1 \end{pmatrix}, \quad V_3=\begin{pmatrix} 1+\frac{n}{q}, & \frac{n}{q} \\ -\frac{n}{q}, & 1-\frac{n}{q} \end{pmatrix}, \tag{2}\]
which, incidentally, we recognize as three mutually conjugate parabolic modular substitutions of amplitude \(\left(\frac{n}{q}\right)\).

A congruence group of level \(\left(\frac{n}{q}\right)\) will always reduce modulo \(n\) to a subgroup of \(G_{\mu(n)}\) containing our \(G_{q^3}\). But the converse, too, clearly holds: if a subgroup \(\Gamma_{\mu'}\) of the modular group can be completely defined by congruences modulo \(n\) and reduces modulo \(n\) to a subgroup of \(G_{\mu(n)}\) containing \(G_{q^3}\), then \(\Gamma_{\mu'}\) already contains the principal congruence group of level \(\left(\frac{n}{q}\right)\) and is to be assigned to level \(\left(\frac{n}{q}\right)\) or to a still lower level. To apply this theorem, it is clearly enough to find the three operations (2) in the reduction modulo \(n\) of \(\Gamma_{\mu'}\); if this can be done, the whole of \(G_{q^3}\) will be found in the reduced \(\Gamma_{\mu'}\). If, in addition, \(\Gamma_{\mu'}\) is normal in the whole group \(\Gamma\), then as soon as any one of the substitutions (2) occurs in the reduction modulo \(n\) of \(\Gamma_{\mu'}\), the other two occur as well. We can therefore state our theorem more simply: \emph{A normal subgroup of the modular group \(\Gamma\) that can be completely defined by congruences modulo \(n\), but that contains a substitution congruent modulo \(n\) to \(\begin{pmatrix} 1, & \frac{n}{q} \\ 0, & 1 \end{pmatrix}\), can already be completely defined by congruences modulo \(\frac{n}{q}\).}

A corresponding theorem holds even when only the first power of the prime \(q\) divides \(n\); the situation here, however, is different in several respects. We write \(n=q\cdot n'\), so that \(n'\) is no longer divisible by \(q\), and for convenience go back for a moment to the \NFolio{I}{414}homogeneous modular substitutions. In the homogeneous \(G_{2\mu(n)}\) there are \(2\mu(q)\) operations congruent to the identity modulo \(n'\), and they form a normal \(G_{2\mu(q)}\). In this \(G_{2\mu(q)}\) we have the group of homogeneous modular substitutions incongruent modulo \(q\), and we know that this group can be generated, for example, by the two operations it contains that are congruent modulo \(q\) to \(S\) and \(T\). If we return to inhomogeneous substitutions, all those homogeneous subgroups of \(G_{2\mu(n)}\) that contain the homogeneous substitution congruent to \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) modulo \(n\) reduce to inhomogeneous subgroups of \(G_{\mu(n)}\) of half the order in each case; all homogeneous subgroups not containing \(\begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}\) modulo \(n\) retain their order when we pass back to the inhomogeneous \(G_{\mu(n)}\). Now \(G_{2\mu(q)}\) is one of the subgroups of this latter kind, and in fact there are \(2\mu(q)\) distinct operations in \(G_{\mu(n)}\) congruent to the identity modulo \(n'\). Thus there is a \Sp{holo}hedral isomorphism between the inhomogeneous \(G_{2\mu(q)}\) and the homogeneous \(G_{2\mu(q)}\): writing an operation of the latter group in inhomogeneous form gives the corresponding operation of the former directly, whereas conversely an operation of the former can be converted into the corresponding homogeneous substitution only by fixing the sign of its coefficients in a definite way. At any rate, it is clear that the two operations of the homogeneous \(G_{2\mu(q)}\) congruent to \(S\) and \(T\) modulo \(q\) are matched with the two operations of the inhomogeneous \(G_{2\mu(q)}\) congruent to the inhomogeneous substitutions \(S\) and \(T\), respectively, modulo \(q\); the latter are therefore \emph{generating} operations of the inhomogeneous \(G_{2\mu(q)}\)\Fn{Cf. also the note on the next page.}.

Now suppose we are again given an (inhomogeneous) subgroup \(\Gamma_{\mu'}\) of the modular group \(\Gamma\) that can be fully characterized by congruences modulo \(n\). If the reduction modulo \(n\) of \(\Gamma_{\mu'}\) contains two operations congruent to the identity modulo \(n'\) but to \(S\) and \(T\), respectively, modulo \(q\), then \(\Gamma_{\mu'}\) contains the principal congruence group of level \(n'\) and can already be fully characterized by congruences modulo \(\frac{n}{q}\). If in particular \(\Gamma_{\mu'}\) is normal, and if \(V\) is the operation of \(\Gamma_{\mu'}\) congruent to 1 modulo \(n'\) but to \(S\) modulo \(q\), then besides \(V\) we will also have in \NFolio{I}{415}the subgroup \(\Gamma_{\mu'}\) the operation \(T^{-1}VT=TVT\) and hence also \(VTVTV=V'\); but clearly \(V'\equiv 1, \Mod{n'}\) and \(V'\equiv STSTS\Mod{q}\), and this last substitution \(STSTS\) is none other than \(T\)\Fn{Notice, incidentally, that although the substitution \(V'=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) is \(\equiv 1\Mod{n'}\) and has period two modulo \(q\), as an operation of \(G_{\mu(n)}\), that is, when taken modulo \(n\), it nevertheless has period \emph{four}. Indeed, if
\[V'^2=\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix},\]
we calculate at once that \(\beta'\equiv\gamma'\equiv 0, \Mod{n}\), but that \(\alpha'\equiv\delta'\equiv -1, \Mod{q}\) and \(\alpha'\equiv\delta'\equiv +1, \left(\text{mod. }\frac{n}{q}\right)\); taken modulo \(n\), then, \(\alpha'\) and \(\delta'\) can be congruent neither to \(+1\) nor to \(-1\). But we can easily show that \(V'^4\equiv 1, \Mod{n}\).}. We arrive, finally, at this result: \emph{If the normal subgroup \(\Gamma_{\mu'}\), which can be completely characterized by congruences modulo \(n\), contains a substitution congruent modulo \(\frac{n}{q}\) to \(1\) but modulo \(q\) to \(S\), then \(\Gamma_{\mu'}\) can already be completely defined by congruences modulo \(\frac{n}{q}\).}

We now apply this argument to the normal congruence group denoted at the start of the section by \(\Gamma^{(n)}\). It was to belong to level \(n\), which, as we emphasize once more, already means that \(\Gamma^{(n)}\) cannot be defined by congruences with respect to a divisor of \(n\) other than \(n\) itself. Suppose now that the branching scheme of \(\Gamma^{(n)}\) is \(\left\{2, 3, \frac{n}{\tau}\right\}\). Then every parabolic modular substitution whose amplitude is divisible by \(\frac{n}{\tau}\) will be contained in \(\Gamma^{(n)}\). Suppose that the prime \(q\), which occurs in \(n\) with exponent \(\nu>1\), divides \(\frac{n}{\tau}\) only with exponent \(\nu'<\nu\). Then \(\frac{n}{q}\) is certainly divisible by \(\frac{n}{\tau}\), and \(\begin{pmatrix} 1, & \frac{n}{q} \\ 0, & 1 \end{pmatrix}\) is a substitution contained in \(\Gamma^{(n)}\). Under these circumstances \(\Gamma^{(n)}\) could not belong to level \(n\). Suppose, secondly, that \(q\) occurs in \(n\) only to the first power but does not occur in \(\frac{n}{\tau}\) at all. Then \(\frac{n}{\tau}\) certainly divides the number \(\frac{n}{q}=n'\); thus \(\Gamma^{(n)}\) contains the parabolic substitutions \(V=\begin{pmatrix} 1, & bn' \\ 0, & 1 \end{pmatrix}\), and here we can readily choose the integer \(b\) so that \(bn'\equiv 1, \Mod{q}\), since \(n'\) is relatively \NFolio{I}{416}prime to \(q\). But the operation \(V\) we have thus found in \(\Gamma^{(n)}\) would be \(\equiv 1, \Mod{n'}\) and \(\equiv S, \Mod{q}\), so that under these circumstances too \(\Gamma^{(n)}\) could not belong to level \(n\). Putting this together, we see that in either case \(q\) must occur just as many times in \(\frac{n}{\tau}\) as in \(n\). Since the same argument applies to all the primes in \(n\), it follows that \(\frac{n}{\tau}\) and \(n\) are equal, and we have the result we set out to prove: \emph{A normal congruence group of level \(n\) has the branching scheme \(\{2, 3, n\}\).}

\SecHead{\SecMark{1-2-7-s11}{§ 11. Congruence character of subgroups of class n. Scope of congruence groups}}{§ 11.}{Congruence character of subgroups of class \(n\). Scope of congruence groups.}
Finally, let us draw from the last theorem of the preceding section a series of consequences that we already pointed to at the beginning of \Go{en-1-2-7-s5}{§ 5}, \Go{en-f-I-397}{p. 397}. Taking up the argument there, we start with the normal subgroup of index \(\infty\) belonging to the number \(n\) and denoted above by \(\Gamma_{\{n\}}\)\Fn{So we take \(n\geqq 6\).}. Let us reduce its substitutions with respect to an arbitrarily chosen modulus \(m\). In doing so we will get either all \(\mu(m)\) types of substitutions incongruent modulo \(m\), or not all but only some of them, which then form a \emph{normal} subgroup in \(G_{\mu(m)}\); the latter follows easily from the fact that \(\Gamma_{\{n\}}\) is normal in \(\Gamma\). In the first of these cases \(\Gamma_{\{n\}}\) is in no way restricted by congruences modulo \(m\); in the second it is a subgroup of a normal congruence group of level \(m\). This congruence group now has the branching scheme \(\{2, 3, m\}\), and on the other hand, by earlier theorems, the corresponding fundamental polygon must not only fit exactly into the tessellation \((2, 3, n)\) but also, when reproduced by the corresponding generating substitutions, give a \emph{single} covering of the tessellation \((2, 3, n)\). So \(m\) must be a divisor of the number \(n\). But we already know that \(\Gamma_{\{n\}}\) is a subgroup of the principal congruence group of level \(n\). We therefore get the theorem: \emph{\(\Gamma_{\{n\}}\) is indeed a subgroup of the principal congruence group \(\Gamma_{\mu(n)}\) and so, more generally, a subgroup of every congruence group of level \(n\) or \(\frac{n}{\tau}\), where \(\tau\) is an arbitrary divisor of \(n\); but it is \Sp{not} a subgroup of any other congruence group of any level.} We can also put it this way: \emph{The substitutions \(v\) of \(\Gamma_{\{n\}}\)} \NFolio{I}{417}\emph{are subject to the condition \(v\equiv 1, \Mod{n}\); any further arithmetic features of these substitutions are of a kind that cannot be characterized in our way by congruences with respect to fixed moduli \(m\)}\Fn{This theorem on the congruence character of the subgroups \(\Gamma_{\{n\}}\) was stated without proof by Mr. Pick in correspondence with the editor (summer 1886). The argument just given in the text, and indeed the systematic use made of the subgroups \(\Gamma_{\{n\}}\) in general, go back to investigations by the \Sp{editor} not published elsewhere.}.

Suppose we are now given any subgroup \(\Gamma_\mu\) of finite index \(\mu\). We first want to determine its class, and suppose we find it to be class \(n\). Then \(\Gamma_{\{n\}}\) is a subgroup of \(\Gamma_\mu\), and of course \(\Gamma_\mu\), taken modulo \(m\), contains all the types of modular substitutions already contained in \(\Gamma_{\{n\}}\). The theorem just proved for \(\Gamma_{\{n\}}\) thus gives us this important result: \emph{If a subgroup of class \(n\) in the modular group is contained in a congruence group, the level of that group is \(n\) or a divisor of \(n\).}

Suppose, for example, that we have defined the subgroup \(\Gamma_\mu\) by the branching theorem and now have to decide whether its distinctive arithmetic features can be characterized in our way by congruences, either completely or even just in part. By the theorem we have just proved, the procedure is as follows: we reduce the generating substitutions of \(\Gamma_\mu\) modulo \(n\), where \(n\) is the class of \(\Gamma_\mu\); suppose this gives the operations \(V_1\), \(V_2\), \(V_3\), \(\cdots\). By composing and repeating these we get a definite subgroup of \(G_{\mu(n)}\), and we now have to distinguish the following cases: \emph{Either the resulting subgroup of \(G_{\mu(n)}\) coincides with \(G_{\mu(n)}\) itself, in which case \(\Gamma_\mu\) is not restricted by any congruences even modulo \(n\), or we have a proper subgroup of \(G_{\mu(n)}\), which then characterizes the restriction that can be specified for \(\Gamma_\mu\) by congruences. If, in particular, the subgroup of \(G_{\mu(n)}\) in question gives a congruence group of level \(n\) whose index agrees with the index \(\mu\) of the originally given \(\Gamma_\mu\), then \(\Gamma_\mu\) is actually identical with that congruence group and so can be \Sp{completely} defined by congruences modulo \(n\).} Incidentally, in the first of these cases there is no need actually to produce all the operations of \(G_{\mu(n)}\) from \(V_1\), \(V_2\), \(\cdots\); it is enough to use \(V_1\), \(V_2\), \(\cdots\) \NFolio{I}{418}to produce two substitutions congruent to \(S\) and \(T\) modulo \(n\), respectively. These two, as we know, are then sure to generate the whole of \(G_{\mu(n)}\)\Fn{This device, which is extremely important for practical purposes and which we already used extensively in the preceding section, was first applied by Pick to a kind of subgroup that will come up explicitly later in the text; cf. his paper \emph{Über gewisse ganzzahlige lineare Substitutionen, welche sich nicht durch algebraische Congruenzen erklären lassen,} Math. Ann. vol. 28, p. 119 (1886).}.

In light of these results, we see that the method we will use almost exclusively in what follows, of defining subgroups of the modular group \(\Gamma\) by congruences modulo \(n\), has an extremely narrow scope compared with the group-theoretic problem as a whole\Fn{Klein was the first to state explicitly that not every subgroup of the modular group is a congruence group, in the note already mentioned on \Go{en-f-I-308}{p. 308} that he presented to the Munich Academy in Dec. 1879: \emph{Zur Theorie der elliptischen Modulfunctionen} (reprinted in Math. Ann. vol. 17). The word \Sp{congruence group} was first used there as well. Cf. also the paper of the \Sp{editor} already mentioned on an earlier occasion: \emph{Über die Substitutionsgruppen, welche zu den aus dem Legendre'schen Integralmodul gezogenen Wurzeln gehören,} Math. Ann. vol. 28 (1886).}. If for subgroups of class \(n\) we start at once from the corresponding triangle tessellation \((2, 3, n)\) and mark off fundamental polygons for subgroups of class \(n\) within it, following the branching theorem, the number of subgroups of class \(n\) turns out to be unbounded; yet only a \emph{finite} number of them can ever be completely defined by congruences, specifically modulo \(n\). We do not yet know what arithmetic features come into play for the substitutions of the remaining subgroups of class \(n\); but here, it seems, a wide field of important number-theoretic discoveries lies open to future research.

\clearpage
\UnitStart{1-2-8}{3}{II, 8. The cyclic subgroups of the groups Gq(q²-1)2, Gq₍q₂₋₁₎ and Gq₍q₂₋₁₎ belonging to prime level q}{4}
\NFolio{I}{419}\ChapNo{Chapter 8.}\ChapTitle{The cyclic subgroups of the groups \(G_{\frac{q(q^2-1)}{2}}\), \(G_{q(q^2-1)}\) and \(\overline{G}_{q(q^2-1)}\) belonging to prime level \(q\).}
In \Go{en-1-2-8-s9}{§ 9} of the last chapter we already stated the subject that will occupy us for the rest of this part. For the general case of prime level \(q\), we want to break up the corresponding finite group \(G_{\frac{q(q^2-1)}{2}}\) into its subgroups and so give ourselves the means to list all congruence groups of prime level. We shall consider the homogeneous substitutions as well from time to time, but the main way in which we broaden our task a little is by following the modular substitutions of the second kind as we go along. Reduced modulo \(q\), the extended modular group \(\overline{\Gamma}\) becomes a \(\overline{G}_{q(q^2-1)}\) in which the \(G_{\frac{q(q^2-1)}{2}}\) is a normal subgroup of index two; so we want to consider this extended \(\overline{G}_{q(q^2-1)}\) as well.

Leaving \(q=2\), 3 aside, the smallest special values are \(q=5\) and 7. For both cases we already know the decomposition, at least for the \(G_{\frac{q(q^2-1)}{2}}\), in full: for \(q=5\) from the Vorlesungen über das Ikosaeder, for \(q=7\) from the last part of our discussion in the chapter before last. We already saw many parallels in the structure of the two groups \(G_{60}\) and \(G_{168}\) that arise for \(q=5\) and 7, respectively. This now comes down to the fact that \(q=5\), 7 are special cases of the general prime level \(q\), and that for this very reason the structure of the general \(G_{\frac{q(q^2-1)}{2}}\) must show itself in the corresponding way in the groups \(G_{60}\) and \(G_{168}\). On the other hand, we can put our earlier discussion of \(q=5\), 7 to very good use in illustrating the general considerations that follow. In particular, the geometric work on the polygon \(F_{168}\) \NFolio{I}{420}will be of great value to us when it comes to carrying out similar arguments for the general prime level, as we shall indeed set out to do. We shall divide up the tasks we have now set ourselves as follows: in this eighth chapter we treat the cyclic subgroups of \(G_{\frac{q(q^2-1)}{2}}\), \(G_{q(q^2-1)}\) and \(\overline{G}_{q(q^2-1)}\), and in the next chapter the noncyclic ones. So to begin with we are concerned with investigations that, as we said in more detail above, were first carried out by J. A. Serret\Fn{The extended \(\overline{G}_{q(q^2-1)}\), of course, does not occur in Serret, nor do the geometric ideas with which we work here.}.

There is a number-theoretic tool that will serve us very well in carrying out the investigations we have planned. We must discuss it here first (in the first two sections), since it is not usually treated in elementary number theory.

\SecHead{\SecMark{1-2-8-s1}{§ 1. Galois’s imaginary numbers}}{§ 1.}{Galois’s imaginary numbers.}
Suppose we are given a congruence of degree two in one unknown, \(x^2\equiv N, \Mod{q}\), where \(N\) is a quadratic non-residue modulo \(q\), chosen arbitrarily but fixed. No real integer can satisfy this congruence. This leads us, with Galois\Fn{Cf. Galois’s original paper: \emph{Sur la théorie des nombres,} Bulletin des Sciences Mathématiques de Férussac, vol. 13 p. 428 (1830), or Serret, \emph{Cours d'algèbre supérieure,} vol. 2 p. 179, or, finally, Camille Jordan, \emph{Traité des substitutions et des équations algébriques,} p. 14. In the text, incidentally, we do not consider Galois’s creation in its full generality.}, to define an imaginary number \(\varepsilon\) outside the domain of real numbers by stipulating that
\[\varepsilon^2\equiv N, \quad \Mod{q}\tag{1}\]
is to hold. We recognize at once that creating this imaginary number \(\varepsilon\) is a step entirely analogous to introducing the imaginary unit \(i\) by the equation \(x^2=-1\). Using the real integers \(m\), \(n\), \(\cdots\) and our imaginary number \(\varepsilon\), we shall now build up the complex integers
\[m+n\varepsilon,\]
of which, as is easy to show, there are \(q^2\) incongruent modulo \(q\) in all, counting the real numbers as well.

To see at once what introducing these complex \NFolio{I}{421}numbers \(m+n\varepsilon\) lets us do, suppose we are given any congruence of degree two in one unknown with real integral coefficients:
\[ax^2+2bx+c\equiv 0, \quad \Mod{q}.\]
We rewrite it at once in the form
\[(ax+b)^2\equiv b^2-ac, \quad \Mod{q}. \tag{2}\]
Now if \((b^2-ac)\) is a quadratic residue modulo \(q\) or is divisible by \(q\), we can at once give two real values or one real value, respectively, for \(x\) that satisfy our congruence. If, on the other hand, \(b^2-ac\equiv N'\) is a non-residue modulo \(q\), we can find a number \(d\) that satisfies the congruence \(N'\equiv d^2N\), where \(N\) is the particular non-residue in (1). But then (2) clearly has the two roots\Fn{By \(\frac{b}{a}\) we mean the real integer that, when multiplied by \(a\), gives a product congruent to \(b\) modulo \(q\).}
\[x\equiv-\frac{b}{a}\pm\frac{d}{a}\cdot\varepsilon\equiv m\pm n\varepsilon, \quad \Mod{q}.\]
From now on we shall call two complex numbers of this kind, which differ only in the sign of their imaginary part, complex conjugates. So let us remember the theorem: \emph{A congruence of degree two that is irreducible in the domain of real integers becomes reducible in the domain of our complex numbers and then has two complex conjugate roots \(m\pm n\varepsilon\).}

A congruence of higher degree in one unknown, say of degree \(\nu\), \(f_\nu(x)\equiv 0, \Mod{q}\), will have genuinely complex roots \(m+n\varepsilon\), that is, roots for which \(n\) is not divisible by \(q\), in \emph{the} case where, in the domain of real integers, \(f_\nu(x)\) has factors of degree two that are irreducible in the usual sense. But the point to stress here above all is \emph{that the total number of incongruent real or complex roots \((m+n\varepsilon)\) of the congruence \(f_\nu(x)\equiv 0\) cannot exceed its degree \(\nu\).} Starting with the domain of the \(q^2\) incongruent numbers \(m+n\varepsilon\), we deduce this theorem from the fact that \(q\) is prime in exactly the same way as it is proved in elementary number theory\Fn{Here and in what follows, cf. the second part of \emph{Dirichlet’s Vorlesungen über Zahlentheorie,} edited by Dedekind.} for the domain of real integers alone.

If \(\mathsf{A}=m+n\varepsilon\) is any one of the \((q^2-1)\) nonzero numbers of our system, let \(\overline{\mathsf{A}}\) be its complex conjugate: \(\overline{\mathsf{A}}=m-n\varepsilon\). \emph{The following important congruence then always holds:}
\[\overline{\mathsf{A}}\equiv\mathsf{A}^q, \quad \Mod{q}. \tag{3}\]
\NFolio{I}{422}For if we expand \((m+n\varepsilon)^q\) by the binomial theorem, every term of the expansion except the first and the last has a coefficient divisible by \(q\):
\[(m+n\varepsilon)^q\equiv m^q+n^q\cdot\varepsilon^q\equiv m^q+n^q\cdot\varepsilon\cdot N^{\frac{q-1}{2}}.\]
Now for the real numbers Fermat’s theorem gives \(m^q\equiv m\), \(n^q\equiv n\), and for \(N\) as a quadratic non-residue modulo \(q\) it gives \(N^{\frac{q-1}{2}}\equiv -1\). So we do in fact have
\[(m+n\varepsilon)^q\equiv m-n\varepsilon,\]
which verifies congruence (3).

It follows at once from (3) that \(\mathsf{A}\equiv\overline{\mathsf{A}}^q\equiv\mathsf{A}^{q^2}, \Mod{q}\), a congruence that, when \(\mathsf{A}\) is different from zero, we can reduce to the form
\[\mathsf{A}^{q^2-1}\equiv 1, \quad \Mod{q}. \tag{4}\]
In this congruence we have \emph{the generalization of Fermat’s theorem} for our complex numbers. Since the only condition on the number \(\mathsf{A}\) is that it not be congruent to \(0\Mod{q}\), congruence (4) has the important property that it has exactly as many incongruent roots \(m+n\varepsilon\) as its degree indicates. The familiar argument then shows: \emph{If \(\tau\) is any divisor of \(q^2-1\), the congruence}
\[x^\tau-1\equiv 0, \quad \Mod{q}\]
\emph{has exactly \(\tau\) incongruent roots \(m+n\varepsilon\).} If \(\mathsf{A}\) is one of them and also has the property of not already satisfying a congruence \(x^{\tau'}-1\equiv 0\) with \(\tau'<\tau\), we shall say that \(\mathsf{A}\) \emph{belongs to the exponent \(\tau\).} It is especially important \emph{that there are also numbers that belong in this sense to the exponent \((q^2-1)\),} and that we should therefore call \emph{the primitive roots of the prime \(q\)} within the domain of numbers we are dealing with.

To go into the existence proof for these primitive roots in a little more detail, we use exactly the same argument as for real numbers alone. First we break up \((q^2-1)\) into its real prime factors:
\[q^2-1=p_1^{\nu_1}p_2^{\nu_2}\cdots,\]
and prove that there is a number \(\mathsf{A}\) belonging to the exponent \(p_1^{\nu_1}\). For if none of the \(p_1^{\nu_1}\) incongruent roots of \(x^{p_1^{\nu_1}}\equiv 1\) belonged to the exponent \(p_1^{\nu_1}\), they would all satisfy the congruence \(x^{p_1^{\nu_1-1}}\equiv 1\) already, which, given their number \(p_1^{\nu_1}\), is plainly \NFolio{I}{423}impossible. In the same way we see that there is a number belonging to \(p_2^{\nu_2}\), and so on. Now, on the other hand, let \(\tau_1\) and \(\tau_2\) be two relatively prime divisors of \((q^2-1)\), and let \(\mathsf{A}_1\) belong to the exponent \(\tau_1\) and \(\mathsf{A}_2\) to the exponent \(\tau_2\). Then
\[\mathsf{A}=\mathsf{A}_1\mathsf{A}_2^{\tau_2-1}\equiv\mathsf{A}_1\mathsf{A}_2^{-1}\]
belongs to the exponent \(\tau_1\tau_2\). Indeed, if \(\mathsf{A}^\tau\equiv 1\), then \(\mathsf{A}_1^\tau\equiv\mathsf{A}_2^\tau\) would follow. But a power of \(\mathsf{A}_1\) can belong only to an exponent that divides \(\tau_1\), just as a power of \(\mathsf{A}_2\) belongs to an exponent dividing \(\tau_2\). Hence \(\mathsf{A}_1^\tau\equiv\mathsf{A}_2^\tau\) must belong to their common divisor 1 as exponent, that is,
\[\mathsf{A}_1^\tau\equiv\mathsf{A}_2^\tau\equiv 1, \quad \Mod{q}.\]
By this congruence \(\tau\) is a multiple of \(\tau_1\) and \(\tau_2\), so its least possible value is \(\tau=\tau_1\tau_2\), for which of course \(\mathsf{A}^\tau\equiv 1\) does hold. So we see that we can in fact make a primitive root of \(q\) directly from the numbers belonging to the individual exponents \(p_1^{\nu_1}\), \(p_2^{\nu_2}\), \(\cdots\). If we now call this primitive root itself \(\mathsf{A}\) again, then clearly \(\mathsf{A}^{\frac{q^2-1}{\tau}}\) belongs to the exponent \(\tau\); \emph{so for each divisor \(\tau\) of \((q^2-1)\) we can actually give corresponding numbers \(\mathsf{A}\).}

Finally, this is the place to say a few words about the numbers belonging to the exponent \((q+1)\). If \(j\) is one of them, the \((q+1)\) incongruent roots of the congruence
\[x^{q+1}\equiv 1, \quad \Mod{q}\tag{5}\]
are given by \(j\), \(j^2\), \(j^3\), \(\cdots\), \(j^q\), 1. Among them, as we readily see, \(j^{\frac{q+1}{2}}\equiv -1\), so that any two such roots \(j^\mu\), \(j^{\mu'}\) for which the difference of \(\mu\) and \(\mu'\) is \(\frac{q+1}{2}\) differ only in sign. On the other hand, \(j\) is the complex conjugate of \(j^q\equiv j^{-1}\), \emph{so in \((j+j^{-1})\) we have a real number and in \((j-j^{-1})\) what we shall call a purely imaginary number;} the latter in the sense that the square of \((j-j^{-1})\) will be a real quadratic non-residue modulo \(q\). Since we have not yet made any particular choice for \(N\) in (1), we simply set from now on
\[\varepsilon=j-j^{-1}. \tag{6}\]

Let us also note the two immediately evident theorems that follow: \emph{If the product of \(\mathsf{A}\) and its complex conjugate \(\overline{\mathsf{A}}\) is to be congruent to \(1\) modulo \(q\), then \(\mathsf{A}\) is a power of \(j\).} If we prefer to represent our \(q^2\) incongruent numbers not by \(\varepsilon\) but by \NFolio{I}{424}\(j\), they will take the form \((a+bj)\), with \(a\) and \(b\) real integers; \emph{the two numbers \((a+bj)\) and \((a+bj^{-1})\) are then always complex conjugates.}

\SecHead{\SecMark{1-2-8-s2}{§ 2. Imaginary form of the group Gq(q²-1)2}}{§ 2.}{Imaginary form of the group \(G_{\frac{q(q^2-1)}{2}}\).}
Let \(\mathsf{A}\) and \(\mathsf{B}\) now be two of our \(q^2\) incongruent numbers satisfying the condition
\[\mathsf{A}\overline{\mathsf{A}}-\mathsf{B}\overline{\mathsf{B}}\equiv 1, \quad \Mod{q}, \tag{1}\]
where \(\overline{\mathsf{A}}\) and \(\overline{\mathsf{B}}\) mean the complex conjugates of \(\mathsf{A}\) and \(\mathsf{B}\), respectively. From these numbers \(\mathsf{A}\), \(\mathsf{B}\) we then construct the substitution
\[W(\xi)\equiv\frac{\mathsf{A}\xi+\mathsf{B}}{\overline{\mathsf{B}}\xi+\overline{\mathsf{A}}}, \quad \Mod{q},\]
where we have used the congruence sign to indicate that throughout, the coefficients of the substitutions are to be taken only modulo \(q\). Once again, we also allow a simultaneous change of sign of the four coefficients of each substitution \(W\). \emph{All substitutions \(W\) satisfying condition \((1)\) form a group \(G'\), as direct calculation shows. We shall show that it is holohedrically isomorphic to our group \(G_{\frac{q(q^2-1)}{2}}\) of the \(\frac{q(q^2-1)}{2}\) modular substitutions incongruent modulo \(q\):}
\[V(\omega)\equiv\frac{\alpha\omega+\beta}{\gamma\omega+\delta}, \quad \Mod{q}.\]

Indeed, if we write out the individual substitution \(W\) explicitly as
\[W(\xi)\equiv\frac{(m+n\varepsilon)\xi+(r+s\varepsilon)}{(r-s\varepsilon)\xi+(m-n\varepsilon)}, \quad \Mod{q}, \tag{2}\]
we have four real integers \(m\), \(n\), \(r\), \(s\) that satisfy the condition
\[m^2-n^2\varepsilon^2-r^2+s^2\varepsilon^2\equiv 1, \quad \Mod{q}.\]
Let us put this last congruence in the form
\[(m-r)(m+r)-(n+s)\cdot N(n-s)\equiv 1,\]
and from it define four real integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) by the congruences
\[\alpha\equiv m-r, \quad \delta\equiv m+r, \quad \beta\equiv -(n+s), \quad \gamma\equiv -N(n-s), \quad \Mod{q}. \tag{3}\]
The determinant of these four integers is then clearly congruent to 1 modulo \(q\): \(\alpha\delta-\beta\gamma\equiv 1, \Mod{q}\). Because of this last fact, \NFolio{I}{425}there is an operation \(V(\omega)\equiv\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) in the \(G_{\frac{q(q^2-1)}{2}}\) with precisely the numbers found in (3) as its coefficients. In this way each operation \(W\) of \(G'\) is always assigned a definite operation \(V\) of the \(G_{\frac{q(q^2-1)}{2}}\). But the congruences (3) can be inverted at once and uniquely, so we can assign to every quadruple \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of determinant 1 four uniquely determined integers
\[m\equiv\frac{\alpha+\delta}{2}, \quad r\equiv-\frac{\alpha-\delta}{2}, \quad n\equiv-\frac{\beta+\gamma N^{-1}}{2}, \quad s\equiv-\frac{\beta-\gamma N^{-1}}{2},\tag{4}\]
which give rise to a definite substitution (2). Moreover, by (3) and (4), a simultaneous change of sign of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) brings about the same change in \(m\), \(n\), \(r\), \(s\). We thus see: \emph{The operations of the two groups \(G_{\frac{q(q^2-1)}{2}}\) and \(G'\) are assigned to each other one-to-one;} accordingly we shall from now on call the latter group \(G'_{\frac{q(q^2-1)}{2}}\), since it too must therefore have order \(\frac{q(q^2-1)}{2}\).

\emph{The correspondence we have established between the two groups \(G_{\frac{q(q^2-1)}{2}}\) and \(G'_{\frac{q(q^2-1)}{2}}\) now gives a holohedral isomorphism between them.} We prove this in the simplest way by actually transforming one group into the other, using the expression “transformation” of a substitution or of a group of substitutions in the sense in which we defined it generally on \Go{en-f-I-261}{p. 261}. Let us set
\[\xi=Q(\omega)=\frac{-\varepsilon\omega+1}{+\varepsilon\omega+1}\tag{5}\]
and carry out the indicated transformation of the \(G'_{\frac{q(q^2-1)}{2}}\). The individual operation (2), \(\xi'\equiv W(\xi)\), then becomes
\[\omega'\equiv Q^{-1}WQ(\omega), \quad \Mod{q}.\]
As we calculate it explicitly, we leave out at once the common factor \(-2\varepsilon\) that appears in the four coefficients, so as to get a substitution of determinant 1, and thus find:
\[\omega'\equiv Q^{-1}WQ(\omega)\equiv\frac{(m-r)\omega-(n+s)}{-(n-s)\varepsilon^2\omega+(m+r)}.\]
\NFolio{I}{426}Now by (3) this really is the operation \(V\) of the \(G_{\frac{q(q^2-1)}{2}}\) that we assigned to the very operation \(W\) in question.

Holohedrically isomorphic groups can be taken to be identical in the abstract sense, if we look only at their structure and treat the form in which they are represented as incidental. In this sense we shall say from now on that \emph{\(G'_{\frac{q(q^2-1)}{2}}\) is the group \(G_{\frac{q(q^2-1)}{2}}\) in imaginary form.} We see at once that the homogeneous \(G_{q(q^2-1)}\) can also be put in imaginary form. Indeed, to do this we need only split the individual inhomogeneous substitution (2) into two homogeneous ones in the familiar way. A simultaneous change of sign of the four coefficients then takes one of them into the other.

We have to be a little more careful in putting the extended \(\overline{G}_{q(q^2-1)}\) into imaginary form. Here it is essential that we take \(\xi\) to be a variable belonging to the domain of complex numbers of the preceding section. The complex conjugate of \(\omega=\frac{-\xi+1}{\varepsilon\xi+\varepsilon}\) will then be \(\overline{\omega}=\frac{-\overline{\xi}+1}{-\varepsilon\overline{\xi}-\varepsilon}\), and the modular substitution \(\omega'=-\overline{\omega}\) plainly corresponds to the operation \(\xi'=\overline{\xi}\), which we shall denote by \(A\), just as we have denoted the operation \(\omega'=-\overline{\omega}\) up to now. \emph{The operations of the second kind in the extended \(\overline{G}'_{q(q^2-1)}\) thus take the form}
\[\overline{W}(\xi)=WA(\xi)\equiv\frac{(m+n\varepsilon)\overline{\xi}+(r+s\varepsilon)}{(r-s\varepsilon)\overline{\xi}+(m-n\varepsilon)}, \tag{6}\]
and in particular we also have for the operation of the first kind \(AWA\) the form
\[AWA(\xi)\equiv\frac{(m-n\varepsilon)\xi+(r-s\varepsilon)}{(r+s\varepsilon)\xi+(m+n\varepsilon)}. \tag{7}\]
Formula (7), incidentally, shows directly that we have extended the group in the right way. First, we see from it that the \(G'_{\frac{q(q^2-1)}{2}}\) is indeed permutable with the operation \(A(\xi)\), and that adding the latter to the \(G'_{\frac{q(q^2-1)}{2}}\) therefore leads to an extended \(\overline{G}'_{q(q^2-1)}\). Further, by (4), \(AWA\) really is assigned to the operation \(AVA(\omega)=\frac{\alpha\omega-\beta}{-\gamma\omega+\delta}\), from which it follows easily that the \(\overline{G}'_{q(q^2-1)}\) is holohedrically \NFolio{I}{427}isomorphic to the extended group \(\overline{G}_{q(q^2-1)}\). So again we may call the \(\overline{G}'_{q(q^2-1)}\) the imaginary form of the \(\overline{G}_{q(q^2-1)}\).

The great advantage of what we have just done, when we come to break up our groups, is that we no longer have to rely solely on the ordinary \(\omega\) substitutions to represent their operations. Depending on the task at hand, we shall be able to work to better effect sometimes with the real form of the groups and sometimes with the imaginary form. (The use of the latter form was introduced, incidentally, by J. A. Serret l. c.)

\SecHead{\SecMark{1-2-8-s3}{§ 3. The cyclic subgroups Gq of order q}}{§ 3.}{The cyclic subgroups \(G_q\) of order \(q\).}
Now let us actually take up our task of breaking up the group of \(\frac{q(q^2-1)}{2}\) modular substitutions incongruent modulo \(q\) into its subgroups. The first thing to do here, as we said, is to specify its cyclic subgroups, and we go about it by a purely inductive route. Using the real form of the group to begin with, we examine the operation \(S(\omega)\equiv\omega+1\) and the cyclic group generated by repeating it. Here, just as we did for the \(G_{168}\) in the chapter before last, we shall continue to make extensive use of the principles set out in general for decompositions of this kind in \Go{en-1-2-8-s8}{§ 8} of the fifth chapter (\Go{en-f-I-325}{p. 325}).

Repeating the operation \(S\) generates a cyclic subgroup of order \(q\), \(G_q\), comprising the operations
\[S, S^2, S^3, \cdots, S^{q-1}, S^q\equiv 1. \tag{1}\]
Since this group is of prime order, any of its substitutions except the identity 1 alone can generate it. We now choose from the \(G_q\) an operation \(S^\nu\) different from the identity and transform it by \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\). A short calculation gives:
\[V^{-1}S^\nu V(\omega)\equiv\frac{(1+\gamma\delta\nu)\omega+\delta^2\nu}{-\gamma^2\nu\omega+(1-\gamma\delta\nu)}. \tag{2}\]
If \(V^{-1}S^\nu V\equiv S^\nu\) is to hold, we clearly have the two conditions \(\gamma\equiv 0\), \(\delta\equiv\pm 1, \Mod{q}\) on \(V\), which bring us straight back to the \(q\) operations (1). Thus \(S^\nu\) commutes with only \(q\) operations of the \(G_{\frac{q(q^2-1)}{2}}\) in all, and from the discussion just cited from the fifth \NFolio{I}{428}chapter we conclude: \emph{The operation \(S^\nu\) is one of \(\frac{q(q^2-1)}{2}:q=\frac{q^2-1}{2}\) conjugate operations.}

If the operation \(V^{-1}S^\nu V\) in (2) is again to belong to the \(G_q\) generated by \(S\), then \(V\) need satisfy only the condition \(\gamma\equiv 0\), while \(\delta\) remains arbitrary. Of the substitutions in the \(G_q\), then, \(S^\nu\), \(S^{2^2\nu}\), \(S^{3^2\nu}\), \(\cdots\) are conjugate to \(S^\nu\) in the whole group. So we shall divide the \((q-1)\) operations (1) different from the identity into two classes of \(\frac{q-1}{2}\) each, according as the exponent of an individual operation (1) is a quadratic residue or a non-residue modulo \(q\). \emph{The \(\frac{q-1}{2}\) operations in each of these two classes are then conjugate to one another in the whole group.}

The \(\frac{q^2-1}{2}\) operations conjugate to \(S^\nu\) are thus distributed among the cyclic subgroups conjugate to \(G_q\), with \(\frac{q-1}{2}\) operations in each. Since any two of these groups, being of prime order \(q\), can have only the identity in common, it follows at once: \emph{In the \(G_{\frac{q(q^2-1)}{2}}\) there are \(\frac{q^2-1}{2}:\frac{q-1}{2}=(q+1)\) conjugate cyclic subgroups \(G_q\) of order \(q\), of which the group of operations \((1)\) is an example.}

Altogether these \((q+1)\) subgroups \(G_q\) contain, apart from the identity, \((q+1)(q-1)=q^2-1\) distinct operations, which, as we have just seen, fall into two systems of \(\frac{q^2-1}{2}\) mutually conjugate operations each. Now notice also that for the operations (1) we have \(k=\frac{\alpha+\delta}{2}=\pm 1\). But the sum of the first and fourth coefficients of the substitution is always the same, apart from sign, for conjugate substitutions. So let us state one last theorem: \emph{For the \((q^2-1)\) operations of period \(q\) just listed, the number \(\frac{\alpha+\delta}{2}\) that we have just denoted by \(k\) satisfies the condition \(k^2-1\equiv 0, \Mod{q}\).}

\SecHead{\SecMark{1-2-8-s4}{§ 4. The cyclic subgroups Gq-12 of order q-12}}{§ 4.}{The cyclic subgroups \(G_{\frac{q-1}{2}}\) of order \(\frac{q-1}{2}\).}
To specify a second kind of cyclic subgroup, let \(a\) be a number belonging to the exponent \((q-1)\) in the sense of \Go{en-1-2-8-s1}{§ 1}. It will therefore be real, and in the domain of real numbers it is called a primitive root of the prime \(q\). There is then an operation in the \(G_{\frac{q(q^2-1)}{2}}\) of the form \NFolio{I}{429}\[v(\omega)\equiv\frac{a\omega}{a^{-1}}, \quad \Mod{q}, \tag{1}\]
and by repeating it we find by an easy calculation
\[v^\nu(\omega)\equiv\frac{a^\nu\omega}{a^{-\nu}}, \quad \Mod{q}.\tag{2}\]
Of the successive powers of \(a\), \(a^{\frac{q-1}{2}}\) is the first that is congruent to \(\pm 1\), since in fact
\[a^{\frac{q-1}{2}}\equiv -1, \Mod{q}.\]
Accordingly, of the operations (2), \(v^{\frac{q-1}{2}}\) is the first that is congruent to the identity modulo \(q\). \emph{So by repeating \(v\) we get a cyclic subgroup \(G_{\frac{q-1}{2}}\) of order \(\frac{q-1}{2}\), comprising the substitutions:}
\[v, v^2, v^3, \cdots, v^{\frac{q-1}{2}}\equiv 1, \quad \Mod{q}. \tag{3}\]

We add right away two remarks about this \(G_{\frac{q-1}{2}}\). First, if an operation of the \(G_{\frac{q(q^2-1)}{2}}\) has \(\beta\) and \(\gamma\) congruent to zero, it plainly has the form (2); so we can also define the operations of the \(G_{\frac{q-1}{2}}\) by the congruences \(\beta\equiv 0\), \(\gamma\equiv 0\). Second, let us see when the \(G_{\frac{q-1}{2}}\) contains operations of period two. In that case the prime \(q\) would obviously have to be of the form \(q=4h+1\), so that \(-1\) is a quadratic residue modulo \(q\). If, under these conditions, the operation (2) is to have period two, then \(a^{2\nu}\equiv\pm 1\) must hold; it follows that \(a^\nu\equiv\pm 1\) or \(a^\nu\equiv\pm\sqrt{-1}\), where by the symbol \(\sqrt{-1}\) we mean one of the two numbers whose squares are congruent to \(-1\) modulo \(q\). The result is clear at once: \emph{For primes of the form \(q=4h+1\) there is \Sp{one} operation of period two in the \(G_{\frac{q-1}{2}}\), namely:}
\[v^{\frac{q-1}{4}}(\omega)\equiv\frac{\sqrt{-1}\omega}{-\sqrt{-1}}, \quad \Mod{q}. \tag{4}\]

Now let us transform an arbitrary one of the substitutions \(v^\nu\) of the \(G_{\frac{q-1}{2}}\), with the identity \NFolio{I}{430}alone excepted, by an operation \(V\) of the \(G_{\frac{q(q^2-1)}{2}}\). We arrive at the operation conjugate to \(v^\nu\):
\[V^{-1}v^\nu V(\omega)\equiv\frac{\{a^\nu+\beta\gamma(a^\nu-a^{-\nu})\}\omega+\beta\delta(a^\nu-a^{-\nu})}{-\alpha\gamma(a^\nu-a^{-\nu})\omega+\{a^{-\nu}-\beta\gamma(a^\nu-a^{-\nu})\}}.\tag{5}\]
Its form leads us to ask again the questions we raised at the corresponding point in the preceding section. If \(V^{-1}v^\nu V\) is itself to belong to the \(G_{\frac{q-1}{2}}\), the conditions on the operation \(V\) are
\[\beta\delta\equiv 0, \quad \alpha\gamma\equiv 0, \quad \Mod{q}, \tag{6}\]
since it is easy to show that \((a^\nu-a^{-\nu})\) is not divisible by \(q\). By the first congruence, either \(\beta\) or \(\delta\) is divisible by \(q\). If we choose the first possibility, \(\beta\equiv 0\), we must satisfy the second congruence (6) by taking \(\gamma\equiv 0\). In this case \(V\) is again a substitution of the form (2), and indeed we have at once \(V^{-1}v^\nu V\equiv v^\nu\). If instead we satisfy the first congruence (6) by taking \(\delta\equiv 0\), the second requires \(\alpha\equiv 0\), and we get
\[V(\omega)\equiv\frac{\beta}{\gamma\omega}, \quad \beta\gamma\equiv -1, \quad \Mod{q}. \tag{7}\]
In that case
\[V^{-1}v^\nu V(\omega)\equiv\frac{a^{-\nu}\omega}{a^\nu}, \quad \Mod{q},\]
so an operation (7) transforms \(v^\nu\) into its inverse operation \(v^{-\nu}\). From this discussion we get the following results: \emph{Any one operation \(v^\nu\) of the \(G_{\frac{q-1}{2}}\) other than the identity commutes only with the \(\frac{q-1}{2}\) operations in this cyclic subgroup; the operations of the form \((7)\), of which there must likewise be \(\frac{q-1}{2}\)}\Fn{For the total number of operations that transform \(v^\nu\) into one given operation conjugate to it is, as we know, exactly as large as the number of operations that commute with \(v^\nu\).}\emph{, transform \(v^\nu\) into its inverse operation \(v^{-\nu}\).} Naturally, the one operation of period two in the \(G_{\frac{q-1}{2}}\) when \(q=4h+1\) is a special case. It is identical to its inverse \emph{and so is transformed into itself by all \(2\cdot\frac{q-1}{2}\) operations \((2)\) and \((7)\).} Conversely, \NFolio{I}{431}we infer from this: \emph{The operation \(v^\nu\) is one of \(q(q+1)\) conjugate operations if its period is \(>2\); the operation \(v^\nu\) of period two, if it occurs, belongs to a system of \(\frac{q(q+1)}{2}\) conjugate operations.}

If \(v'\) is an operation conjugate to \(v\) but not identical with either \(v\) or \(v^{-1}\), repeated application of \(v'\) generates a cyclic subgroup \(G'_{\frac{q-1}{2}}\) conjugate to \(G_{\frac{q-1}{2}}\). We claim that these two groups can have no operation in common apart from the identity. For if, for an operation other than the identity, \(v'^\mu\equiv v^\nu, \Mod{q}\), it would follow at once that \(v'^{-1}v^\nu v'\equiv v^\nu\), and \(v'\) would therefore have to be an operation of period \(\frac{q-1}{2}\) that commutes with \(v^\nu\). Since the operations (7) all have period two without exception, as a direct calculation confirms, what we found above would force \(v'\) to be an operation of period \(\frac{q-1}{2}\) contained in the \(G_{\frac{q-1}{2}}\); for these are the only operations of period \(\frac{q-1}{2}\) that commute with \(v^\nu\). So we find: if \(G'_{\frac{q-1}{2}}\) and \(G_{\frac{q-1}{2}}\) had another operation in common besides the identity, the operation \(v'\) that generates the \(G'_{\frac{q-1}{2}}\) would necessarily lie in the group \(G_{\frac{q-1}{2}}\), and the two groups \(G_{\frac{q-1}{2}}\) and \(G'_{\frac{q-1}{2}}\) would then be identical. It follows easily that any two distinct subgroups conjugate to \(G_{\frac{q-1}{2}}\) can have no operation in common apart from the identity 1.

If to what we have just found we add the fact already proved above that exactly \emph{two} of the \(q(q+1)\) operations conjugate to \(v^\nu\) fall in each \(G_{\frac{q-1}{2}}\), we arrive at the main result: \emph{In the \(G_{\frac{q(q^2-1)}{2}}\) there are \(\frac{q(q+1)}{2}\) mutually conjugate cyclic subgroups \(G_{\frac{q-1}{2}}\) of order \(\frac{q-1}{2}\).} Apart from the identity, these groups together contain \(\frac{q(q+1)(q-3)}{4}\) distinct operations; \emph{for all of them, \((k^2-1)\) is a \NFolio{I}{432}quadratic residue modulo \(q\),} with \(k\) used in the same sense as at the end of the preceding section. Indeed, a short calculation makes this property plain for the operations (2), and so it holds in general for the operations in question.

\SecHead{\SecMark{1-2-8-s5}{§ 5. The cyclic subgroups Gq+12 of order q+12}}{§ 5.}{The cyclic subgroups \(G_{\frac{q+1}{2}}\) of order \(\frac{q+1}{2}\).}
We now have a third kind of cyclic subgroup to discuss, very closely analogous to the \(G_{\frac{q-1}{2}}\) we have just found. It comes into view, however, only when we use the imaginary form of our group. If we return to the notation of the first two sections, we find in the \(G'_{\frac{q(q^2-1)}{2}}\) an operation of the form
\[w(\xi)\equiv\frac{j\xi}{j^{-1}}, \quad \Mod{q}, \tag{1}\]
which, when applied \(\nu\) times, gives
\[w^\nu(\xi)\equiv\frac{j^\nu\xi}{j^{-\nu}}, \quad \Mod{q}.\tag{2}\]
The first power of \(j\) that is congruent to \(\pm 1\) is \(j^{\frac{q+1}{2}}\), since in fact \(j^{\frac{q+1}{2}}\equiv -1\). Accordingly, the first substitution (2) congruent to the identity modulo \(q\) is \(w^{\frac{q+1}{2}}\), and (1) generates a cyclic subgroup \(G_{\frac{q+1}{2}}\) of order \(\frac{q+1}{2}\).

The \(G_{\frac{q+1}{2}}\) we have found contains all operations of the \(G'_{\frac{q(q^2-1)}{2}}\) whose second, and therefore also third, coefficients are divisible by \(q\); for we found above that every number belonging to the domain of numbers of \Go{en-1-2-8-s1}{§ 1} that gives a product congruent to 1 modulo \(q\) when multiplied by its complex conjugate is a power of the number \(j\). The \(G_{\frac{q+1}{2}}\) also has \emph{one} operation of period two, namely
\[w^{\frac{q+1}{4}}(\xi)\equiv\frac{\sqrt{-1}\xi}{-\sqrt{-1}}, \tag{3}\]
if the prime \(q\) is of the form \(4h-1\) and hence \(-1\) is a quadratic non-residue modulo \(q\).

\NFolio{I}{433}We now transform (2) by an arbitrary operation
\[W(\xi)\equiv\frac{\mathsf{A}\xi+\mathsf{B}}{\overline{\mathsf{B}}\xi+\overline{\mathsf{A}}}\]
of the whole group and find the following operation conjugate to (2):
\[W^{-1}w^\nu W(\xi)\equiv\frac{\{j^\nu+\mathsf{B}\overline{\mathsf{B}}(j^\nu-j^{-\nu})\}\xi+\mathsf{B}\overline{\mathsf{A}}(j^\nu-j^{-\nu})}{-\mathsf{A}\overline{\mathsf{B}}(j^\nu-j^{-\nu})\xi+\{j^{-\nu}-\mathsf{B}\overline{\mathsf{B}}(j^\nu-j^{-\nu})\}}. \tag{4}\]
If this operation is again to belong to the \(G_{\frac{q+1}{2}}\), its second and third coefficients must become congruent to zero, which gives the two conditions on \(W\):
\[\mathsf{B}\overline{\mathsf{A}}(j^\nu-j^{-\nu})\equiv 0, \quad \mathsf{A}\overline{\mathsf{B}}(j^\nu-j^{-\nu})\equiv 0, \quad \Mod{q}. \tag{5}\]

First let us quickly verify the following theorem: If the product of two of our complex integers \(\mathsf{A}_1\), \(\mathsf{A}_2\) is congruent to zero modulo \(q\), then at least one of the factors \(\mathsf{A}_1\), \(\mathsf{A}_2\) is congruent to zero. For if, say, \(\mathsf{A}_1\) is not congruent to zero, neither is the conjugate number \(\overline{\mathsf{A}}_1\), and it is very easy to see that \(\mathsf{A}_1\overline{\mathsf{A}}_1\) is a real number not divisible by \(q\). But now \(\mathsf{A}_1\mathsf{A}_2\equiv 0\) immediately gives \(\mathsf{A}_1\overline{\mathsf{A}}_1\cdot\mathsf{A}_2\equiv 0\), so on multiplying by the real integer \((\mathsf{A}_1\overline{\mathsf{A}}_1)^{-1}\) we have \(\mathsf{A}_2\equiv 0\), as we wanted to prove.

Now in (5), \((j^\nu-j^{-\nu})\) is certainly different from zero, for we are choosing an operation \(w^\nu\) different from the identity to transform. If we then satisfy the congruences (5) by choosing \(\mathsf{B}\equiv 0\), we come back to the \(\frac{q+1}{2}\) operations (2), and indeed all of these commute with \(w^\nu\). If, however, \(\mathsf{B}\) is not divisible by \(q\), the congruences (5) necessarily require \(\mathsf{A}\equiv 0\), which leads to
\[W(\xi)\equiv\frac{\mathsf{B}}{\overline{\mathsf{B}}\xi}, \quad \mathsf{B}\overline{\mathsf{B}}\equiv -1, \quad \Mod{q}.\tag{6}\]
These operations transform \(w^\nu\) into its inverse substitution
\[W^{-1}w^\nu W(\xi)\equiv\frac{j^{-\nu}\xi}{j^\nu}, \quad \Mod{q},\]
so in particular there must again be \(\frac{q+1}{2}\) distinct operations (6), all of which, incidentally, have period two\Fn{In the text we do not call particular attention at each step to the continuing analogy with the discussion in the preceding section.}. To sum up, then, we state the results: \NFolio{I}{434}\emph{Each operation of the cyclic subgroup we have found, other than the identity, commutes with \(\frac{q+1}{2}\) operations of the \(G'_{\frac{q(q^2-1)}{2}}\) and is thus one of \(q(q-1)\) operations conjugate in the whole group. But this holds only if the operation in question is not of period two; if it does have period two, it commutes with \((q+1)\) operations in all and is thus one of \(\frac{q(q-1)}{2}\) conjugate operations.}

The rest of the argument goes, word for word, just as in the preceding section. Here too we see that any two subgroups conjugate to \(G_{\frac{q+1}{2}}\) can have no operation in common except the identity. Now of the \(\frac{q+1}{2}\) operations (2), only pairs of inverses \(w^\nu\) and \(w^{-\nu}\) are conjugate to each other in the whole group. So from the count we have just made of the operations in question we get: \emph{In the group \(G_{\frac{q(q^2-1)}{2}}\) there are \(\frac{q(q-1)}{2}\) mutually conjugate cyclic subgroups \(G_{\frac{q+1}{2}}\) of order \(\frac{q+1}{2}\).} Leaving aside the identity, they contain in all \(\frac{q(q-1)^2}{4}\) distinct operations. \emph{For all of them, \((k^2-1)\) is a quadratic non-residue modulo \(q\).} In fact, this is again easy to prove directly for the operations (2), and with that our assertion is verified in general.

\SecHead{\SecMark{1-2-8-s6}{§ 6. On the set of all cyclic subgroups. A preliminary look at the surfaces Fq(q²-1)2}}{§ 6.}{On the set of all cyclic subgroups. A preliminary look at the surfaces \(F_{\frac{q(q^2-1)}{2}}\).}
The numbers of operations we considered in the preceding three sections, leaving out the identity each time, were \(q^2-1\), \(\frac{q(q+1)(q-3)}{4}\), \(\frac{q(q-1)^2}{4}\). So in all, counting the identity, we have considered
\[q^2-1+\frac{q(q+1)(q-3)}{4}+\frac{q(q-1)^2}{4}+1=\frac{q(q^2-1)}{2}\]
operations, that is, all the operations of the \(G_{\frac{q(q^2-1)}{2}}\). We conclude in particular that we shall know all the cyclic subgroups of the \(G_{\frac{q(q^2-1)}{2}}\) as soon as we \NFolio{I}{435}also take account of the subgroups contained in the \(G_{\frac{q\pm 1}{2}}\) of the last two sections. These will be easy to deal with.

If \(\sigma\) is any divisor of \(\frac{q-1}{2}\) other than \(\frac{q-1}{2}\) itself, and if \(v\) is the generator of any one of the \(G_{\frac{q-1}{2}}\) set out in the section before last, then \(v^\sigma\) is evidently an operation of period \(\frac{q-1}{2\sigma}\). On the other hand, an elementary number-theoretic argument shows that any operation of period \(\frac{q-1}{2\sigma}\) contained in this \(G_{\frac{q-1}{2}}\) can be written in the form \(v^{\nu\sigma}\). Accordingly there is one and only one cyclic subgroup of order \(\frac{q-1}{2\sigma}\) in the \(G_{\frac{q-1}{2}}\). Putting it all together, we have: \emph{In the \(G_{\frac{q(q^2-1)}{2}}\) there are, for each divisor \(\sigma<\frac{q-1}{2}\) of the number \(\frac{q-1}{2}\), a total of \(\frac{q(q+1)}{2}\) conjugate cyclic subgroups \(G_{\frac{q-1}{2\sigma}}\) of order \(\frac{q-1}{2\sigma}\).} An entirely analogous argument gives the theorem: \emph{In the \(G_{\frac{q(q^2-1)}{2}}\) there are, for each divisor \(\tau<\frac{q+1}{2}\) of the number \(\frac{q+1}{2}\), a total of \(\frac{q(q-1)}{2}\) conjugate cyclic subgroups \(G_{\frac{q+1}{2\tau}}\) of order \(\frac{q+1}{2\tau}\).}

Among the subgroups we have now found there are always some of orders two and three. Let \(\left(\frac{q}{3}\right)\) denote the Legendre symbol used in the theory of quadratic residues. Then \(\left(\frac{q}{3}\right)=+1\) or \(-1\), according as \(q\), when divided by 3, leaves the remainder \(+1\) or \(-1\). So \(\frac{q-\left(\frac{q}{3}\right)}{6}\) is always an \emph{integer}, and in fact it is a divisor either of \(\frac{q-1}{2}\) or of \(\frac{q+1}{2}\). Substituting this divisor for \(\sigma\) or \(\tau\), as the case may be, in the theorem just found, we get: \emph{In the \(G_{\frac{q(q^2-1)}{2}}\) there are \(\frac{1}{2}q\left[q+\left(\frac{q}{3}\right)\right]\) \NFolio{I}{436}conjugate cyclic subgroups \(G_3\) of order three.} In the same way, using the Legendre symbol \(\left(\frac{-1}{q}\right)=(-1)^{\frac{q-1}{2}}\), we get the further theorem: \emph{In the \(G_{\frac{q(q^2-1)}{2}}\) there are \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\) conjugate cyclic subgroups \(G_2\) of order two.} Beyond these, there are no other subgroups of these orders two and three in the \(G_{\frac{q(q^2-1)}{2}}\). Let us also bear in mind the following theorem, which is easy to prove by direct calculation: \emph{The \(q\left[q+\left(\frac{q}{3}\right)\right]\) conjugate operations of period three just found are those for which \(\alpha+\delta\equiv\pm 1, \Mod{q}\). Likewise, the \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\) conjugate operations of period two are exactly those operations of the \(G_{\frac{q(q^2-1)}{2}}\) for which \(\alpha+\delta\equiv 0\).}

Let us now relate these last groups straightaway to the polygon \(F_{\frac{q(q^2-1)}{2}}\) belonging to \(\Gamma_{\frac{q(q^2-1)}{2}}\), or rather to the corresponding closed surface. To recap briefly, what we did in general was to give a concrete picture of the \(\frac{q(q^2-1)}{2}\) operations of our \(G_{\frac{q(q^2-1)}{2}}\) by means of just as many single-valued transformations of the closed surface \(F_{\frac{q(q^2-1)}{2}}\) into itself. These single-valued transformations of the surface into itself brought the division of the \(F_{\frac{q(q^2-1)}{2}}\) into \(\frac{q(q^2-1)}{2}\) double triangles into coincidence with itself, with each elementary triangle always going over into a triangle of the same kind. The triangles were arranged on the closed surface so that four elementary triangles lay around each of the \(\frac{q(q^2-1)}{4}\) points \(a\), likewise six around each of the \(\frac{q(q^2-1)}{6}\) points \(b\), and finally, around each of the \(\frac{q^2-1}{2}\) points \(c\) there were \(2q\) elementary triangles.

Now that we have recalled this, let us go back to the cyclic subgroups of order three contained in the modular group, to start with these, say. To each point in the \(\omega\) half-plane equivalent to \(\varrho\) there corresponded, in a one-to-one fashion, \NFolio{I}{437}a subgroup of order three made up of elliptic modular substitutions. If we reduce the modular group modulo \(q\), these subgroups of order three will give the \(\frac{1}{2}q\left[q+\left(\frac{q}{3}\right)\right]\) conjugate \(G_3\) above, since an elliptic modular substitution of period three cannot be congruent to the identity modulo \(q\). So to each point \(b\) of the closed surface \(F_{\frac{q(q^2-1)}{2}}\) a \(G_3\) will be assigned in such a way that the transformations of the surface into itself corresponding to this group \(G_3\) carry the point \(b\) in question into itself. But it is by no means necessary that two distinct points \(b\) be assigned two distinct \(G_3\) in the \(G_{\frac{q(q^2-1)}{2}}\). What does happen is that two distinct cyclic subgroups of order three contained in the modular group turn out to be congruent modulo \(q\) even though their fixed points are not equivalent with respect to the principal congruence group of level \(q\). In fact, we have only \(\frac{1}{2}q\left[q+\left(\frac{q}{3}\right)\right]\) conjugate \(G_3\), as against \(\frac{q(q^2-1)}{6}\) points \(b\). But since all the \(G_3\) are conjugate, we at once infer the theorem: \emph{Each of the \(\frac{1}{2}q\left[q+\left(\frac{q}{3}\right)\right]\) \(G_3\) has \(\frac{1}{3}\left[q-\left(\frac{q}{3}\right)\right]\) fixed points \(b\) on the closed surface.} By fixed points of the \(G_3\) we mean, of course, those points that are carried into themselves by the transformations of the surface \(F_{\frac{q(q^2-1)}{2}}\) belonging to the \(G_3\).

The very same considerations apply to the cyclic subgroups of order two in the modular group and to those made up of parabolic modular substitutions. We can give the corresponding results here at once: \emph{Each of the \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\) conjugate subgroups \(G_2\) of the \(G_{\frac{q(q^2-1)}{2}}\) has \(\frac{1}{2}\left[q-\left(\frac{-1}{q}\right)\right]\) fixed points on the closed surface, which are points \(a\) of that surface. Finally, each of the \((q+1)\) conjugate \(G_q\) has as fixed points on \(F_{\frac{q(q^2-1)}{2}}\) a total of \(\frac{q-1}{2}\) points \(c\) of this surface.} — We shall continue to make geometric arguments of this kind about the surface \(F_{\frac{q(q^2-1)}{2}}\) as we go along, to give ourselves a convenient way of picturing the arithmetic of our groups, \NFolio{I}{438}as well as to generalize the earlier geometric discussion of the cases \(q=5\), 7\Fn{Let us mention now some considerations on this subject by Messrs. Klein and Dyck, to which we shall return later; see Dyck, \emph{Versuch einer übersichtlichen Darstellung der Riemann'schen Fläche, welche der Galois'schen Resolvente der Modulargleichung für Primzahltransformation der elliptischen Functionen entspricht,} Math. Ann. vol. 18, p. 507 (1881).}.

If we now specialize our general results to \(q=5\), we must come back to the cyclic groups of rotations of the icosahedron into itself. Indeed, the \((q+1)\) \(G_q\) of \Go{en-1-2-8-s3}{§ 3} now give six cyclic \(G_5\), and in the same way \Go{en-1-2-8-s4}{§§ 4} and 5 give fifteen conjugate \(G_2\) and ten conjugate \(G_3\). Our last general considerations about the \(G_3\) and \(G_2\), incidentally, also lead to these last two kinds of cyclic subgroup. As for the fixed points of the cyclic subgroups of the \(G_{60}\), for \(q=5\) we find 2 as the common value of \(\frac{q-1}{2}\), \(\frac{1}{2}\left[q-\left(\frac{-1}{q}\right)\right]\) and \(\frac{1}{3}\left[q-\left(\frac{q}{3}\right)\right]\). All this, as we know, agrees with the icosahedral group and the figure of the icosahedron. It is especially interesting to see, too, how fully the general results we have now reached by arithmetic agree for \(q=7\) with what we learned about the cyclic subgroups of the \(G_{168}\) by purely geometric means in the chapter before last; it is easy to trace this in detail. Giving the cyclic subgroups of the \(G_{\frac{q(q^2-1)}{2}}\) in general has plainly brought out the reason for the parallels we noticed earlier between the groups \(G_{60}\) and \(G_{168}\).

\SecHead{\SecMark{1-2-8-s7}{§ 7. The cyclic subgroups of the homogeneous Gq₍q₂₋₁₎}}{§ 7.}{The cyclic subgroups of the homogeneous \(G_{q(q^2-1)}\).}
It is now very easy to list the cyclic subgroups contained in the homogeneous \(G_{q(q^2-1)}\). Since this group is hemihedrically isomorphic to the \(G_{\frac{q(q^2-1)}{2}}\), the identity operation of the latter will correspond, first of all, to \emph{a normal \(G_2\)} of the former. Besides the identity it contains the operation of period two \(\omega_1'=-\omega_1\), \(\omega_2'=-\omega_2\), which as an operation of the \(G'_{q(q^2-1)}\) we have to write in the form \(\xi_1'=-\xi_1\), \(\xi_2'=-\xi_2\). This operation, which incidentally comes from a single repetition of \NFolio{I}{439}the substitution \(T\) written in homogeneous form, \emph{will commute with every operation of the \(G_{q(q^2-1)}\),} since the \(G_2\) it generates is normal in the whole group.

We now have the following general theorem: \emph{To every cyclic subgroup of the \(G_{\frac{q(q^2-1)}{2}}\) the isomorphism between the two groups assigns a \Sp{cyclic} subgroup of twice the order in the \(G_{q(q^2-1)}\).} We have just seen this for the subgroup \(G_1\) of the \(G_{\frac{q(q^2-1)}{2}}\) consisting of the identity alone, for it corresponded to the homogeneous \(G_2\). The following argument shows that the theorem we have just stated holds in general.

The homogeneous operation \(S\): \(\omega_1'=\omega_1+\omega_2\), \(\omega_2'=\omega_2\) turns out to have period \(q\), just like the inhomogeneous operation \(S\). But if we compose the former with \(T^2\), then by what we said above about \(T^2\) we have in \(ST^2\) an operation of period \(2q\): in fact, \((ST^2)^q\equiv T^2\), and only at twice that exponent do we get \((ST^2)^{2q}\equiv 1\). \emph{There are therefore \((q+1)\) conjugate cyclic \(G_{2q}\) of order \(2q\) in all in the \(G_{q(q^2-1)}\); within them there are just as many, that is, \((q+1)\) conjugate \(G_q\), but only one \(G_2\).}

If we look next at the homogeneous operation \(v\):
\[\omega_1'\equiv a\omega_1, \quad \omega_2'\equiv a^{-1}\omega_2,\]
taking the number \(a\) in the sense of \Go{en-1-2-8-s4}{§ 4}, that is, as a real primitive root of \(q\), we see at once that it has period \((q-1)\). So we learn: \emph{In the \(G_{q(q^2-1)}\) there are \(\frac{q(q+1)}{2}\) mutually conjugate cyclic subgroups \(G_{q-1}\) of order \((q-1)\).} We add at once a fact that is easy to verify: \emph{Within the \(G_{q-1}\) we have now found there are, for each divisor \(\sigma<\frac{q-1}{2}\) of \((q-1)\), just as many, that is, \(\frac{q(q+1)}{2}\) conjugate cyclic \(G_{\frac{q-1}{\sigma}}\), while in addition all the \(G_{q-1}\) share the \(G_2\) we have mentioned several times already.}

Finally, the homogeneous substitution \(w\): \(\xi_1'\equiv j\xi_1\), \(\xi_2'\equiv j^{-1}\xi_2\) is one of period \((q+1)\), and we see that things are much the same for the groups in question here as for the ones we have just discussed. \emph{In the \(G_{q(q^2-1)}\) there are in all \(\frac{q(q-1)}{2}\) conjugate cyclic \(G_{q+1}\), and within them, \NFolio{I}{440}for every divisor \(\tau<\frac{q+1}{2}\) of \((q+1)\), there are in all \(\frac{q(q-1)}{2}\) conjugate cyclic subgroups \(G_{\frac{q+1}{\tau}}\); moreover, the normal \(G_2\) is of course again common to the \(G_{q+1}\).}

This lists all the cyclic subgroups of the homogeneous \(G_{q(q^2-1)}\).

\SecHead{\SecMark{1-2-8-s8}{§ 8. Cyclic subgroups of the Gq₍q₂₋₁₎ in the case q=4h+1}}{§ 8.}{Cyclic subgroups of the \(\overline{G}_{q(q^2-1)}\) in the case \(q=4h+1\)\Fn{The arguments in the two following sections were carried out only recently by the \Sp{editor} and are given here for the first time.}.}
If we now at last consider the \(\overline{G}_{q(q^2-1)}\) as well, we shall be able to characterize its cyclic subgroups by relating them as closely as possible to those of the \(G_{\frac{q(q^2-1)}{2}}\). For if an individual operation \(\overline{V}(\omega)\equiv\frac{\alpha\overline{\omega}-\beta}{\gamma\overline{\omega}-\delta}\) generates a cyclic \(\overline{G}_{2\varkappa}\), that group contains a cyclic \(G_\varkappa\) generated by
\[\overline{V}^2(\omega)=V(\omega)\equiv\frac{(\alpha^2-\beta\gamma)\omega-\beta(\alpha-\delta)}{\gamma(\alpha-\delta)\omega+(\delta^2-\beta\gamma)}.\tag{1}\]
From the known groups \(G_\varkappa\) of the latter kind it will be easy to work our way to the \(\overline{G}_{2\varkappa}\).

Let \(\varkappa=1\) first, so that we are dealing with the cyclic \(\overline{G}_2\) in the \(\overline{G}_{q(q^2-1)}\). If \(\overline{V}\) is the generator of one of these, we must have \(\overline{V}^2\equiv 1, \Mod{q}\). First of all, this holds for all substitutions \(\overline{V}\) with \(\alpha\equiv\delta\), of which there are \(\frac{q(q+1)}{2}\) in all; indeed, it is very easy to find that the number of incongruent solutions of \(\alpha^2-\beta\gamma\equiv 1\) is \(q(q+1)\). \emph{The \(\frac{q(q+1)}{2}\) operations we have found, among them \(A(\omega)=-\overline{\omega}\), are all conjugate in the \(\overline{G}_{q(q^2-1)}\).} To show this, we count the operations of the first kind \(V\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) that commute with \(A\). Here we must require \(AVA\equiv V\), or, explicitly,
\[\begin{pmatrix} \alpha, & -\beta \\ -\gamma, & \delta \end{pmatrix}\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \Mod{q},\]
that is, in full,
\[\alpha\equiv\pm\alpha, \quad \beta\equiv\mp\beta, \quad \gamma\equiv\mp\gamma, \quad \delta\equiv\pm\delta,\]
\NFolio{I}{441}where either the four upper signs or the four lower signs apply. Combining the first and third congruences, and the second and fourth, gives
\[\alpha\gamma\equiv 0, \quad \beta\delta\equiv 0, \Mod{q},\]
the very congruences given under (6) \Go{en-f-I-430}{p. 430}. Indeed, the \((q-1)\) operations \(V\) we then derived from these conditions, and only those, commute with \(A\). Whenever \(V\) commutes with \(A\), so does \(VA\); and every operation of the second kind that commutes with \(A\) must be among these \((q-1)\) operations \(VA\). So within the \(\overline{G}_{q(q^2-1)}\), \(A\) commutes with \(2(q-1)\) operations and is thus one of \(\frac{q(q+1)}{2}\) conjugate operations. Since a calculation readily shows \emph{that for conjugate operations of the second kind the value of}
\[\overline{k}^2+1=\left(\frac{\alpha-\delta}{2}\right)^2+1\tag{2}\]
\emph{is the same,} we see at once that, as we claimed, the \(\frac{q(q+1)}{2}\) substitutions \(\overline{V}\) with \(\alpha\equiv\delta\) do indeed form a system of conjugate operations in the \(\overline{G}_{q(q^2-1)}\).

If there is to be another \(\overline{G}_2\), then by (1) we must have \(\beta\equiv\gamma\equiv 0\) and \(\alpha^2\equiv\delta^2\equiv\pm 1\) for its generator. The upper sign brings us back to the operation \(A\). But if the lower sign is to apply, \emph{then clearly \(q\) must be of the form \((4h+1)\), which we shall accordingly assume until further notice.} We then find \emph{one more \(\overline{G}_2\) that stands alone and is therefore normal, with}
\[\overline{V}(\omega)\equiv\frac{\sqrt{-1}\cdot\overline{\omega}}{\sqrt{-1}}, \Mod{q}\tag{3}\]
\emph{as its generator,} the symbol \(\sqrt{-1}\) being used in the sense explained earlier (\Go{en-f-I-429}{p. 429}).

For the remaining operations \(\overline{V}\) we have \((\alpha-\delta)\gtrless 0, \Mod{q}\). Let us therefore use (1) to calculate for \(\overline{V}^2\) the number we previously denoted (\Go{en-f-I-428}{p. 428}) by \((k^2-1)\). With \(\overline{k}\) used in the sense of (2), we find:
\[\left(\frac{k^2-1}{q}\right)=\left(\frac{\overline{k}^2+1}{q}\right).\]
\emph{The periodicity of an operation \(\overline{V}\) thus depends in the first place on the quadratic character of \((\overline{k}^2+1)\),} just as for the operations \(V\) \NFolio{I}{442}it is determined by the quadratic character of \((k^2-1)\). So by going back to the corresponding theorems on the \(G_{\frac{q(q^2-1)}{2}}\) we get: \emph{The period of an operation \(\overline{V}\) with \(\overline{k}^2+1\equiv 0, \Mod{q}\) is a divisor of \(2q\); furthermore, the period of \(\overline{V}\) is a divisor of \((q-1)\) or \((q+1)\), according as \((\overline{k}^2+1)\) is a quadratic residue or non-residue modulo \(q\).} As we now go through these three cases in turn, we shall each time pick out a single operation \(V\) of the kind in question and try to determine the operations \(\overline{V}\) whose square \(\overline{V}^2\) gives precisely that operation of the first kind \(V\). We shall use the symbol \(\sqrt{V}\) for all operations of the second kind meant in this way.

If we first put the particular operation \(S\) in place of \(V\) in (1), a short argument shows that for our case \(q=4h+1\) there is one and only one operation \(\sqrt{S}\), namely:
\[\sqrt{S}(\omega)\equiv\frac{\sqrt{-1}\cdot\overline{\omega}+\frac{\sqrt{-1}}{2}}{\sqrt{-1}}, \Mod{q}. \tag{4}\]
\emph{It is the generator of a cyclic \(\overline{G}_{2q}\), and in the \(\overline{G}_{q(q^2-1)}\) there will be \((q+1)\) conjugate subgroups of this kind in all.} If two of these groups have an operation in common other than the identity, it can only be an operation \(\overline{V}\) of period two, since the corresponding operation of the first kind \(\overline{V}^2\) would also have to belong to both groups. But among the operations \((\sqrt{S})^\nu\) only
\[\sqrt{S}^q(\omega)\equiv\frac{\sqrt{-1}\cdot\overline{\omega}}{\sqrt{-1}}\]
has period two. We have already recognized this as an operation distinguished in the \(\overline{G}_{q(q^2-1)}\), and it is therefore indeed common to all \((q+1)\) \(\overline{G}_{2q}\). \emph{Apart from this operation, the \(\overline{G}_{2q}\) contain \((q^2-1)\) distinct operations \(\overline{V}\) in all; they all have period \(2q\) and satisfy \(\overline{k}^2+1\equiv 0, \Mod{q}\).}

We turn straightaway to the operations \(\overline{V}\) for which \((\overline{k}^2+1)\) is a quadratic non-residue, for in the present case of a prime \(q=4h+1\) these are easier to deal with than the operations for which \((\overline{k}^2+1)\) is a quadratic residue. Here we shall have to use the imaginary form of our group, and in particular return to the operation denoted by \(w\) in \Go{en-1-2-8-s5}{§ 5} (\Go{en-f-I-432}{p. 432}), \(w(\xi)\equiv\frac{j\xi}{j^{-1}}\), of period \NFolio{I}{443}\(\frac{q+1}{2}\). The following operation is a corresponding \(\sqrt{w}\):
\[\sqrt{w}(\xi)\equiv\frac{j^{\frac{q+3}{4}}\sqrt{-1}}{j^{-\frac{q+3}{4}}\sqrt{-1}\cdot\overline{\xi}}, \Mod{q}, \tag{5}\]
and we note in advance that there is no other operation \(\sqrt{w}\). Since \(\sqrt{w}\) has period \((q+1)\), \emph{there are in all \(\frac{q(q-1)}{2}\) conjugate cyclic subgroups \(\overline{G}_{q+1}\) in the \(\overline{G}_{q(q^2-1)}\).} The \(\overline{G}_{q+1}\) generated by (5) contains the \((q+1)\) operations
\[\xi'\equiv\frac{j^\nu\xi}{j^{-\nu}}, \quad \xi'\equiv\frac{j^\nu\sqrt{-1}}{j^{-\nu}\sqrt{-1}\cdot\overline{\xi}}, \Mod{q}. \tag{6}\]
If two distinct \(\overline{G}_{q+1}\) share another operation besides the identity, it cannot, as we know, be an operation of the first kind; it would have to be one of the second kind of period two. But among the substitutions (6), only \(\xi'\equiv\frac{\sqrt{-1}}{\sqrt{-1}\cdot\overline{\xi}}\) has this period. This last substitution must in fact be common to all the \(\overline{G}_{q+1}\), for in it we again have the operation \(\overline{V}\) of period two that we already know to be distinguished in the whole group \(\overline{G}_{q(q^2-1)}\). It is then easy to count \emph{a total of \(\frac{q(q-1)^2}{4}\) distinct operations of the second kind contained in the \(\overline{G}_{q+1}\).}

As we come finally to the \(\frac{q(q+1)}{2}\) conjugate \(G_{\frac{q-1}{2}}\), we again use \(v\) in the sense of \Go{en-1-2-8-s4}{§ 4}: \(v(\omega)\equiv\frac{a\omega}{a^{-1}}\). At the very beginning of the section we found that \emph{all} the operations of the \(G_{\frac{q-1}{2}}\) generated by \(v\) commuted with \(A\), something that was not true of all the operations of any other \(G_{\frac{q-1}{2}}\). So we find the important theorem: \emph{The \(\frac{q(q+1)}{2}\) groups \(G_{\frac{q-1}{2}}\) correspond one-to-one to the \(\frac{q(q+1)}{2}\) operations conjugate to \(A\), in the sense that, for each of the latter operations, every single operation of the corresponding \(G_{\frac{q-1}{2}}\) \NFolio{I}{444}commutes with it.} If each time we add the operation conjugate to \(A\) to the corresponding \(G_{\frac{q-1}{2}}\), \emph{we get a total of \(\frac{q(q+1)}{2}\) conjugate extended \(\overline{G}_{q-1}\),} which contain the remaining operations of the second kind not yet listed. \emph{These \(\overline{G}_{q-1}\) are not cyclic; rather, the largest cyclic subgroups they contain are of order \(\frac{q-1}{2}\).} Indeed, applying \(v^\nu A\) twice gives the operation \(v^{2\nu}\), so that \(v^\nu A\) can in fact have period at most \(\frac{q-1}{2}\). At the same time we see \emph{that it is only the operations \(v^{2\nu}\) of the \(G_{\frac{q-1}{4}}\) contained in the \(G_{\frac{q-1}{2}}\) that are assigned operations \(\sqrt{v^{2\nu}}\), and always two, since in fact each of the two operations}
\[\begin{gathered} \sqrt{v^{2\nu}}(\omega)=v^\nu A(\omega)\equiv\frac{a^\nu\overline{\omega}}{-a^{-\nu}}, \\ \sqrt{v^{2\nu}}(\omega)=v^{\nu+\frac{q-1}{4}}A(\omega)\equiv\frac{a^\nu\sqrt{-1}\cdot\overline{\omega}}{a^{-\nu}\sqrt{-1}}\end{gathered} \tag{7}\]
\emph{gives \(v^{2\nu}\) when applied twice.} There are two distinct operations of the second kind of period two in each \(\overline{G}_{q-1}\); for example, among the substitutions (7) both \(A\) and \(v^{\frac{q-1}{4}}A\) have this period, and we recognize the latter at once as the distinguished \(\overline{V}\) of period two. The total number of other operations of the second kind contained in the \(\overline{G}_{q-1}\) is \(\frac{q(q+1)(q-5)}{4}\); their periods are of the form \(\frac{q-1}{2\sigma}\), where \(\sigma\) is a divisor of \(\frac{q-1}{2}\), with \(\sigma<\frac{q-1}{4}\).

With the cyclic subgroups of the extended group \(\overline{G}_{q(q^2-1)}\) now fully described, we have also found all the operations of the second kind contained in this \(\overline{G}_{q(q^2-1)}\), for in fact
\[1+\frac{q(q+1)}{2}+(q^2-1)+\frac{q(q-1)^2}{4}+\frac{q(q+1)(q-5)}{4}=\frac{q(q^2-1)}{2}.\]
We shall not go on to characterize exhaustively the cyclic subgroups contained in the \(\overline{G}_{q\pm 1}\)\Fn{For the \(\overline{G}_{q+1}\) this would present no difficulty; for the \(\overline{G}_{q-1}\), however, we would have to make fresh distinctions again and again, according to the remainders that \(q\) leaves modulo 16, 32, 64, and so on.}.

\NFolio{I}{445}\SecHead{\SecMark{1-2-8-s9}{§ 9. Cyclic subgroups of the Gq₍q₂₋₁₎ in the case q=4h-1}}{§ 9.}{Cyclic subgroups of the \(\overline{G}_{q(q^2-1)}\) in the case \(q=4h-1\).}
The structure of the \(\overline{G}_{q(q^2-1)}\) is incomparably simpler in the case still to be dealt with, that of a prime \(q\) of the form \(4h-1\). First, there are no other \(\overline{G}_2\) besides the \(\frac{q(q+1)}{2}\) conjugate \(\overline{G}_2\) listed at the beginning of the preceding section. Nor are there any operations \(\overline{V}\) of period \(2q\) at all, since \((\overline{k}^2+1)\) cannot be divisible by \(q\).

As before, the operations \(v^\nu(\omega)\equiv\frac{a^\nu\omega}{a^{-\nu}}\) commute with \(A\). But now the corresponding extended \(\overline{G}_{q-1}\) is cyclic: indeed, when composed with itself, \(v^{\frac{q+1}{4}}A\) gives the operation \(v\), and so it must have period \((q-1)\). \emph{We thus find in the \(\overline{G}_{q(q^2-1)}\) now \(\frac{q(q+1)}{2}\) conjugate cyclic \(\overline{G}_{q-1}\), which contain the \(\overline{G}_2\) mentioned above.} These groups contain in all \(\frac{q(q^2-1)}{4}\) distinct operations of the second kind, for all of which \((\overline{k}^2+1)\) is a quadratic residue, and these exhaust the operations of residue character.

To deal now with the operations for which \((\overline{k}^2+1)\) is a quadratic non-residue, we consider a particular operation of the form
\[\overline{w}(\xi)\equiv\frac{\mathsf{B}}{\overline{\mathsf{B}}\cdot\overline{\xi}}, \Mod{q}, \tag{1}\]
in which, then, \(\mathsf{B}\) must satisfy the condition \(\mathsf{B}\overline{\mathsf{B}}\equiv-1\). Applying (1) twice gives \(\overline{w}^2(\xi)\equiv\frac{\mathsf{B}^2\cdot\xi}{\overline{\mathsf{B}}^2}\); here we have an operation in the \(G_{\frac{q+1}{2}}\) generated by \(w(\xi)\equiv\frac{j\xi}{j^{-1}}\). Let \(\mathsf{B}^2\equiv j^\mu, \Mod{q}\), say. We claim that \(\mu\) is an \emph{odd} number; for otherwise we would clearly have \(\mathsf{B}\overline{\mathsf{B}}\equiv\mathsf{B}^{q+1}\equiv 1\), which contradicts the assumption we made about \(\mathsf{B}\). So put \(\mathsf{B}^2\equiv j^{1-2\lambda}\). Then \((\mathsf{B}j^\lambda)^2\equiv j\), and so clearly
\[\sqrt{w}(\xi)\equiv\frac{\mathsf{B}j^\lambda}{\overline{\mathsf{B}}j^{-\lambda}\cdot\overline{\xi}}, \Mod{q}\tag{2}\]
is an operation of period \((q+1)\). \emph{In this way we get \(\frac{q(q-1)}{2}\) conjugate cyclic subgroups \(\overline{G}_{q+1}\), each of which contains a cyclic \NFolio{I}{446}\(G_{\frac{q+1}{2}}\).} Among the operations of the first kind \(w^\nu\), only those with \emph{odd} exponents \(\nu\) have operations of the second kind \(\sqrt{w^\nu}\) assigned to them, and each has \emph{two}. For example, besides operation (2), the following also gives \(w\) when applied twice:
\[\sqrt{w}(\xi)\equiv\frac{\mathsf{B}j^{\lambda+\frac{q+1}{4}}}{\overline{\mathsf{B}}j^{-\lambda-\frac{q+1}{4}}\cdot\overline{\xi}}.\]
Since no two \(\overline{G}_{q+1}\) can share an operation apart from the identity, the \(\overline{G}_{q+1}\) contain in all \(\frac{q(q^2-1)}{4}\) operations of the second kind, which is just the whole remainder of operations of this kind left over from the \(\overline{G}_{q-1}\).

\SecHead{\SecMark{1-2-8-s10}{§ 10. On the symmetric transformations of the surface Fq(q²-1)2 into itself}}{§ 10.}{On the symmetric transformations of the surface \(F_{\frac{q(q^2-1)}{2}}\) into itself.}
Among the operations of the extended group \(\overline{G}_{q(q^2-1)}\), those of period two are particularly important for the geometric study of the closed surface. They stand for single-valued transformations of the \(F_{\frac{q(q^2-1)}{2}}\) into itself that reverse the angles and that, when applied a second time, put each point of the surface back in its original place. Let us call such a transformation of the surface \(F_{\frac{q(q^2-1)}{2}}\) into itself simply a \emph{symmetric transformation} of the surface. We have already used the term symmetric surfaces quite generally for closed surfaces with symmetric transformations into themselves\Fn{Cf. the papers on symmetric surfaces already mentioned on \Go{en-f-I-337}{p. 337}.}, and now we must point out an important distinction that has been introduced for symmetric transformations of the kind described. It may be that such a transformation carries one or more closed lines on the surface into themselves point by point; we shall call them \emph{transition lines or symmetry lines}. A second possibility is that not a single point of the surface is carried into itself. In the first case we speak of a symmetric transformation with transition curves and go on \NFolio{I}{447}to classify them by the number of these curves; in the second case we have a symmetric transformation without a transition curve\Fn{We cannot pursue in the text the further division of symmetric surfaces into orthosymmetric and diasymmetric surfaces (cf. Weichold’s paper), and note in this connection only that our \(F_{\frac{q(q^2-1)}{2}}\), provided only that their genus satisfies \(p>0\), that is, for \(q>5\), are always diasymmetric surfaces.}.

Among the symmetric transformations of the \(F_{\frac{q(q^2-1)}{2}}\) supplied by the \(\overline{G}_2\), the one corresponding to the normal \(\overline{G}_2\) stands apart, first of all, in the case \(q=4h+1\). Under this transformation no point of the closed surface can go over into itself. For if the \(\overline{G}_2\) had a fixed point on the boundary of any one of the \(q(q^2-1)\) elementary triangles of \(F_{\frac{q(q^2-1)}{2}}\), then all the points homologous to it in the other triangles would likewise have to be fixed points of the \(\overline{G}_2\), since this \(\overline{G}_2\) is normal in the \(\overline{G}_{q(q^2-1)}\); and it is very easy to see that this is impossible. We conclude: \emph{For prime levels \(q\) of the form \(q=4h+1\), the \(F_{\frac{q(q^2-1)}{2}}\) admits a distinguished symmetric transformation with no transition curve.} For \(q=5\) we immediately recognize this as the transformation of the icosahedrally divided sphere into itself that carries each point to the diametrically opposite point.

\emph{In addition, for every prime level \(q\) there are \(\frac{q(q+1)}{2}\) further conjugate symmetric transformations of the \(F_{\frac{q(q^2-1)}{2}}\) which have symmetry lines}\Fn{Cf. the reference given in full on p. 438.}. Indeed, the operations of the \(\overline{G}_{q(q^2-1)}\) we are dealing with here are precisely those that come from the reflections of the extended modular group on reduction modulo \(q\). Let us therefore again call these \(\frac{q(q+1)}{2}\) symmetric transformations simply \emph{reflections}. For \(q=5\), we did indeed have fifteen such reflections in all, corresponding to the fifteen symmetry circles of the icosahedral tessellation. For \(q=7\), too, we come back to familiar ground: we have 28 reflections, and they clearly correspond to the 28 symmetry lines of the \(F_{168}\) that we discussed in detail above (\Go{en-f-I-376}{p. 376}).

In general, things are arranged just as in the special case \NFolio{I}{448}\(q=7\), so that our argument there applies here too, step by step. If we give the elementary triangles on the closed surface the angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{q}\) at their vertices throughout, \emph{every} side of a triangle continues beyond its endpoints into certain other sides with continuous curvature. Each side of a triangle is thus a link in a whole chain of such sides, which together form a closed line of continuous curvature on the surface \(F_{\frac{q(q^2-1)}{2}}\). We can see at once from the \((2, 3, q)\) triangle tessellation that the points \(a\), \(b\), \(c\) succeed one another on this closed line in exactly the same order as they did for \(q=7\). As there (cf. \Go{en-fig-1-089}{Fig. 89}, \Go{en-f-I-377}{p. 377}), we always have periods of six points in the order \(c\), \(a\), \(c\), \(b\), \(a\), \(b\), with the six sides of the triangles between a given point \(c\) and the point six places after it in the sequence (again a point \(c\)) coming from just \emph{two} symmetry circles of the modular tessellation; incidentally, these give us one example apiece of the two kinds of symmetry circle.

Since the \(F_{\frac{q(q^2-1)}{2}}\) is regular, we conclude, just as we did above for the \(F_{168}\), \emph{that all the closed lines in question in the tessellation of the \(F_{\frac{q(q^2-1)}{2}}\) are equivalent}; in particular, they will all consist of the same number of triangle sides. Since, moreover, the \(F_{\frac{q(q^2-1)}{2}}\) is regular-\emph{symmetric}, \emph{each of our lines will be a symmetry line of the \(F_{\frac{q(q^2-1)}{2}}\) and will belong to one of our \(\frac{q(q+1)}{2}\) reflections as a transition curve.} If one of these reflections has, say, \(d\) transition lines in all, then the same is true of the others, since they are all conjugate to one another. We then have a total of \(\frac{d\cdot q(q+1)}{2}\) symmetry lines of the kind described, and since every side of a triangle in our tessellation belongs to a symmetry line, each such line will be made up of \(\frac{3(q-1)}{d}\) triangle sides. Notice, finally, \emph{that no one of our \(\frac{d\cdot q(q+1)}{2}\) symmetry lines crosses itself}; otherwise it could not stay in place point by point under the corresponding reflection.

In the special cases \(q=5\) and \(q=7\) we had \(d=1\), since \NFolio{I}{449}we did in fact find 15 and 28 symmetry lines at the time. To characterize the number \(d\) finally in the general case, let us focus, say, on the particular symmetry line containing the vertices \(c\), \(a\) of the \Sp{initial} triangle of the tessellation of our closed surface. If we follow the triangles lying along this symmetry line, then at the seventh place, counting from the initial triangle, we come to a triangle situated just as the initial triangle is with respect to the symmetry line. As we continue along the symmetry line, the pattern repeats periodically. The substitution that carries the initial triangle into the other triangle we just mentioned is easy to calculate, and we find that modulo \(q\) it reduces to
\[V(\omega)\equiv\frac{2\omega}{2^{-1}}.\]
Now if we want to count the sides making up our symmetry line, let us take the one running along the initial triangle as the first. The 7\textsuperscript{th} then belongs to the triangle \(V\), the 13\textsuperscript{th} to the triangle \(V^2\), and so on. But the \(\left(\frac{3(q-1)}{d}+1\right)\)th is supposed to belong to the initial triangle again. Thus we must have
\[V^{\frac{q-1}{2d}}(\omega)\equiv\frac{2^{\frac{q-1}{2d}}\omega}{2^{-\frac{q-1}{2d}}}\equiv 1, \Mod{q},\]
while this is not to hold for any earlier power of \(V\). So our result is: \emph{Find the lowest power of the number \(2\) that is congruent to \(+1\) or \(-1\) modulo \(q\); if this is the \(\nu\)th power, then \(d=\frac{q-1}{2\nu}\) is the number \(d\) sought.} For example, \(d\) is always 1 if 2 is a primitive root of the prime \(q\). The smallest case in which \(d>1\) is \(q=17\); here \(2^4\equiv-1\), and we get \(d=2\). Next comes 31 with \(d=3\), then 41 with \(d=2\), and so on\Fn{The irregular behavior of the different primes \(q\) that has come to light here is connected with the variations in the structure of the \(\overline{G}_{q-1}\) that we mentioned below the text on p. 444.}.

\ShortRule
A great many more remarks about the symmetry lines of the \(F_{\frac{q(q^2-1)}{2}}\) we shall save for appropriate places in the following \NFolio{I}{450}chapter, which will deal with the noncyclic subgroups of the \(G_{\frac{q(q^2-1)}{2}}\). Indeed, when we give the geometric interpretation of these subgroups by means of the surfaces \(F_{\frac{q(q^2-1)}{2}}\), the symmetry lines will be of the greatest help in making the relations in question easy to picture.

\clearpage
\UnitStart{1-2-9}{3}{II, 9. Enumeration of all non-cyclic subgroups of the group Gq(q²-1)2 belonging to prime level q}{4}
\NFolio{I}{451}\ChapNo{Chapter 9.}\ChapTitle{Enumeration of all non-cyclic subgroups of the group \(G_{\frac{q(q^2-1)}{2}}\) belonging to prime level \(q\).}
From what we did in the preceding chapter it will now be easy to give the non-cyclic subgroups of \(G_{\frac{q(q^2-1)}{2}}\) as well. A complete enumeration of them is to be the main task of this chapter. Along the way we shall also refer more than once to the homogeneous \(G_{q(q^2-1)}\) and the extended \(\overline{G}_{q(q^2-1)}\); but for these groups an exhaustive study, though by no means difficult, would be cumbersome and by no means necessary for our later purposes.

Of the subgroups of \(G_{\frac{q(q^2-1)}{2}}\) that we are about to list, those we call half-metacyclic, as well as those of dihedral type, were already given by Serret\Fn{At the place cited on \Go{en-f-I-411}{p. 411}.}. The other subgroups to consider, of tetrahedral, octahedral, and icosahedral type, were first derived and studied for a general prime level by Mr. Gierster, and we owe him as well the proof that the decomposition of \(G_{\frac{q(q^2-1)}{2}}\) we are about to derive is complete\Fn{Cf. Gierster's paper in volume 18 of Math. Annalen, cited on \Go{en-f-I-411}{p. 411}.}.

The arguments in the first two sections below lead us to some very interesting theorems of general significance in group theory, and we can no longer do without them in the rest of this chapter. In substance, of course, they are already intimately connected with earlier chapters as well.

\NFolio{I}{452}\SecHead{\SecMark{1-2-9-s1}{§ 1. On the generating substitutions of the group Gₙ belonging to an arbitrary number n}}{§ 1.}{On the generating substitutions of the group \(G_{\{n\}}\) belonging to an arbitrary number \(n\).}
Let us return once more to the triangle tessellation \((2, 3, n)\) that we have used so often, and to its group \(G_{\{n\}}\) of substitutions of the first kind that carry the tessellation into itself. Earlier we related this \(G_{\{n\}}\) to the modular group \(\Gamma\) by a merohedric isomorphism. We shall now call the operations of \(G_{\{n\}}\) that correspond to the modular substitutions \(S\) and \(T\) by the same names, \(S\) and \(T\). These two operations give us a system of generators for \(G_{\{n\}}\); \(S\) has period \(n\), while \(T\) and \(ST\) (just like the corresponding modular substitutions) have periods two and three, respectively. We can put this by saying \emph{that the relations}
\[S^n=1, \quad T^2=1, \quad (ST)^3=1\tag{1}\]
\emph{are satisfied by the generators \(S\) and \(T\) of \(G_{\{n\}}\).} We now claim \emph{that apart from} (1) \emph{there can be no further, essentially new relation for \(S\) and \(T\).}

Here is what the claim means. We get a relation for \(S\) and \(T\) whenever a composition of \(S\), \(T\), which we write symbolically as a product \(\Pi(S, T)=S^aT^bS^c\cdots\), gives the identity operation. The relation is then \(\Pi(S, T)=1\). First we have relations that hold independently of the particular meaning of the operations \(S\), \(T\), and we shall call these \emph{identical} from now on. To begin with, they are clearly the following four:
\[SS^{-1}=1, \quad S^{-1}S=1, \quad TT^{-1}=1, \quad T^{-1}T=1. \tag{2}\]
But we also count among them the relations that arise by combining or nesting these four, for example \(S^2S^{-2}=1\) or \(S^3TS^{-1}ST^{-1}S^{-3}=1\). We shall call the insertion or removal of factors \(SS^{-1}\), \(S^{-1}S\), etc., once or repeatedly at any places in an arbitrary symbolic product \(\Pi(S, T)\), an “identical rewriting” of the product. Thus every identical relation can be brought to the form \(1=1\) by identical rewriting. The formulas (1), by contrast, are to be called “essential relations,” since they hold only because of the particular meaning of our operations \(S\), \(T\). But since they do hold, the factors
\[S^n, S^{-n}, T^2, T^{-2}, (ST)^3, (ST)^{-3}\tag{3}\]
\NFolio{I}{453}may be inserted or removed, once or repeatedly, at any places in a symbolic product \(\Pi(S, T)\) without changing the substitution of \(G_{\{n\}}\) represented by \(\Pi(S, T)\). Our claim above now clearly means \emph{that any relation \(\Pi(S, T)=1\) we find can always be turned into an identical relation by such insertions and removals of factors} (3), \emph{perhaps together with identical rewritings.}

Understood in this sense, the claim is very easy to prove geometrically by going back to the tessellation \((2, 3, n)\). Suppose we have a product of the most general form \(\Pi(S, T)=S^\alpha T^\beta S^\gamma T^\delta S^\varepsilon\cdots\) that represents the identity substitution of \(G_{\{n\}}\): \(\Pi(S, T)=1\). We give the product \(\Pi\) the following geometric interpretation. From a point of the initial triangle of the tessellation \((2, 3, n)\), we draw \emph{a line \(C\) that avoids the vertices \(a\), \(b\), \(c\) of the tessellation throughout} and passes in succession through the double triangles \(1,\penalty300  S,\penalty300  S^2,\penalty300  \cdots,\penalty300  S^\alpha,\penalty300  S^\alpha T,\penalty300  S^\alpha T^2,\penalty300  \cdots,\penalty300  S^\alpha T^\beta,\penalty300  S^\alpha T^\beta S,\penalty300  \cdots\), where \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \varepsilon,\penalty300  \cdots\) are just the exponents that occur in \(\Pi(S, T)\). If we continue to guide \(C\) in this way according to the explicit form of \(\Pi(S, T)\), we shall eventually reach the initial triangle itself again in the double triangle \(\Pi(S, T)=1\), and there we let the curve \(C\) end at its starting point. It will thus be a closed line running in the interior of the tessellation \((2, 3, n)\), and it may cross itself as often as we like.

Precisely because the curve \(C\) is to avoid the vertices \(a\), \(b\), \(c\) throughout, it in turn determines the product \(\Pi(S, T)\) \emph{uniquely}. We must now see what happens to this product when we change the shape of \(C\) continuously, but subject to the restriction that we must not pull the line \(C\) across any of the vertices \(a\), \(b\), \(c\) of the tessellation \((2, 3, n)\) as we do so. Changes so restricted can only come about by pulling \(C\), once or repeatedly, across a single side of a triangle, making a bulge into the neighboring double triangle from which \(C\) then goes straight back to the first double triangle, or by making such bulges disappear\Fn{Keep in mind throughout \Go{en-fig-1-033}{Fig. 33}, \Go{en-f-I-109}{p. 109}, which shows the tessellation \((2, 3, 7)\).}. Now it is immediately obvious that making or removing one such bulge amounts, for \(\Pi(S, T)\), to inserting or removing one of the factors \NFolio{I}{454}(2) at a certain place. So we can sum up the result: \emph{These continuous changes in the shape of \(C\) amount to identical rewritings of \(\Pi(S, T)\).}

Now because the tessellation \((2, 3, n)\) covers a simply connected domain, we have the familiar theorem, also widely used in the theory of functions, that by the changes allowed here we can turn \(C\), keeping its starting point fixed, into a path \(C'\) made up of a series of “loops” issuing from that starting point and to be traversed in a definite order\Fn{Cf., for example, Clebsch-Gordan, \emph{Theorie der Abel'schen Functionen} (Leipzig, 1866) p. 82 ff.}. By a loop we mean here a path that leads from that starting point, always avoiding the vertices \(a\), \(b\), \(c\), into the immediate neighborhood of one particular vertex, circles it once or several times in one direction or the other, and then returns to the starting point along the path already traveled. Notice, then, that by identical rewriting of its left-hand side, \(\Pi(S, T)=1\) can be brought to the form \(\pi_1(S, T)\cdot\pi_2(S, T)\cdots=1\), where the individual factors on the left now correspond to the individual loops making up \(C'\). The shape of the corresponding loop itself now gives each of these products \(\pi_\varkappa(S, T)\) a characteristic form. Clearly, \(\pi_\varkappa\) is made up of three parts: first a product \(S^\alpha T^\beta\cdots S^\zeta T^\eta S^\vartheta\), the path to the vertex in question; then, depending on the kind of vertex and on the number and direction of the circuits, a certain power of one of the factors (3); and finally, corresponding to the way back, the inverse \(S^{-\vartheta}T^{-\eta}S^{-\zeta}\cdots T^{-\beta}S^{-\alpha}\) of that first product. If, for example, we have a vertex \(c\), then
\[\pi_\varkappa(S, T)=S^\alpha T^\beta\cdots S^\zeta T^\eta S^\vartheta\cdot S^{\nu n}\cdot S^{-\vartheta}T^{-\eta}S^{-\zeta}\cdots T^{-\beta}S^{-\alpha}.\]
Here it is at once clear that by removing a factor (3) once or repeatedly we can turn the relation \(\pi_\varkappa(S, T)=1\) into an identical one. And that does indeed verify the claim we made at the beginning of this section.

Finally, let us note, as is easy to see, that the results we have found remain valid in the limiting case \(n=\infty\), that is, for the modular group \(\Gamma\): \emph{The generating modular substitutions \(S\), \(T\) satisfy no further relations apart from \(T^2=1\), \((ST)^3=1\).} It is just as easy to extend our reasoning \NFolio{I}{455}to the other triangle tessellations and associated groups discussed in chapter 3 of the preceding part, since there too our triangle tessellations always cover a \emph{simply connected} domain (the interior of the corresponding orthogonal circle or a whole complex plane) \emph{simply}.

\SecHead{\SecMark{1-2-9-s2}{§ 2. Dyck's theorem on the generation of groups holohedrically isomorphic to Gₙ}}{§ 2.}{Dyck's theorem on the generation of groups holohedrically isomorphic to \(G_{\{n\}}\).}
By what we have found, generating all the substitutions \(V\) of \(G_{\{n\}}\) from the two particular linear substitutions \(S\) and \(T\) now comes down solely to a problem in combinatorics. We form every possible product \(\Pi(S, T)\), and from each set of products that can be turned into one another by identical rewriting or by inserting factors (3) of \Go{en-1-2-9-s1}{§ 1}, we choose any one. \emph{This gives us every operation \(V\) of \(G_{\{n\}}\), and each only \Sp{once}.} The first point is obvious at once, since by \Go{en-1-2-9-s1}{§ 1} the changes to the product \(\Pi(S, T)\) that we have mentioned so often do not alter the substitution \(V=\Pi(S, T)\) it represents. But if two products \(\Pi_1\), \(\Pi_2\) that cannot be turned into one another were to represent one and the same substitution \(V\), then \(\Pi_1(S, T)=\Pi_2(S, T)\). If by \(\Pi_2^{-1}(S, T)\) we then mean the inverse product to \(\Pi_2\), the one with the factors of \(\Pi_2\) in reverse order and with opposite exponents, we would in these circumstances have an essentially new relation in \(\Pi_1(S, T)\cdot\Pi_2^{-1}(S, T)=1\), which of course is out of the question.

Look again at the reasoning we have just gone through, and you will notice that we have completely set aside the specific meaning of \(S\), \(T\) as linear substitutions in one variable. The \Sp{only} thing we have to assume for our reasoning to hold throughout is \emph{that \(S\) and \(T\) satisfy only the relations} (1) of \Go{en-1-2-9-s1}{§ 1} \emph{and are operations of one and the same kind, whatever that kind may be, which, when repeated and combined with one another, again produce operations of the same kind.} From this assumption about \(S\) and \(T\) alone we can conclude, quite abstractly, that all the operations \(V\) defined by those particular products \(\Pi(S, T)\) we chose form a definite group. This group becomes identical with our \(G_{\{n\}}\) if we restore to the generators \(S\), \(T\) their earlier meaning as particular fractional linear substitutions in one variable.

Let us now put the same point in a slightly different form in the following \NFolio{I}{456}theorem, which, incidentally, has quite general significance for group theory: \emph{Two operations \(S'\), \(T'\) of the same kind, which when combined always give operations of that kind again, and which also satisfy the relations}
\[S'^n=1, \quad T'^2=1, \quad (S'T')^3=1, \tag{1}\]
\emph{but no essentially new ones beyond them, generate a group \(G'_{\{n\}}\) holohedrically isomorphic to \(G_{\{n\}}\).} The principle we see at work here is that of defining groups by generating operations whose meaning is not specified at all but between which certain relations are prescribed. Following Cayley\Fn{See his paper “\emph{The theory of groups}” in vol. 1 of the American Journal of Mathematics (1878).}, Dyck set out this principle in more detail for group theory\Fn{Cf. \emph{Gruppentheoretische Studien}, Math. Ann. vol. 20, p. 1 (1882).}. In particular, in the paper cited Mr. Dyck also derived explicitly the theorem we have just arrived at for the special cases \(n=2,\penalty300  3,\penalty300  4,\penalty300  5\). Let us therefore call this theorem \emph{Dyck}'s theorem from now on.

What makes these first cases \(n=2,\penalty300  3,\penalty300  4,\penalty300  5\) especially interesting is that the groups generated by \(S'\), \(T'\) are finite and are of dihedral, tetrahedral, octahedral, and icosahedral type, in that order. It ought also to be possible to see this by a direct combinatorial argument, as we shall actually do here for \(n=3\). Dropping the superscripts on the operations for brevity, suppose we are given any two operations \(S\) and \(T\) of the same kind that satisfy no relations other than
\[S^3=1, \quad T^2=1, \quad (ST)^3=1.\tag{2}\]
Using the second and first relations, we at once rewrite the third in the new forms
\[STSTS=T, \quad STS=TS^2T,\tag{3}\]
and now set out to construct the group \(G\) generated by \(S\) and \(T\).

Certainly \(G\) contains the operation \(R=S^{-1}TS=S^2TS\), which is conjugate to \(T\) and hence has period two. Now \(R\) is different from \(T\): if \(S^2TS=T\), we would have the relation \(TS^2TS=1\). But by (3) and (2) this equation at once becomes \(STS^{-1}=1\), which certainly cannot hold, since on the left is an operation conjugate to \(T\) and hence different from the identity. By forming \(RT\) next, \NFolio{I}{457}we get a new operation of period two, for by (3) and (2) we have
\[(RT)^2=S\cdot STSTS\cdot STST=S\cdot T\cdot STST=1.\]
Accordingly, \(RT=(RT)^{-1}=T^{-1}R^{-1}=TR\), that is, \(R\) and \(T\) commute with one another. \emph{Thus the four operations \(1\), \(R\), \(T\), \(RT\) form a \(G_4\) by themselves, and it is clearly of four-group type.}

Now the \(G_4\) we have found is permutable with the operation \(S\). Indeed, \(S\) transforms \(T\) into \(R\), as we already saw above. By using (3) we find further that
\[S^{-1}RST=S\cdot TS^2T=S^2TS=R,\]
so that \(S^{-1}RS=RT\). Third, from what we have already found, it follows that
\[S^{-1}RTS=S^{-1}RS\cdot S^{-1}TS=RTR=T,\]
so that we do indeed have \(S^{-1}G_4S=G_4\) and hence also \(S^{-2}G_4S^2=G_4\), which we can write as \(SG_4=G_4S\), \(S^2G_4=G_4S^2\).

Now form the operations:
\[\begin{array}{cccc} 1, & T, & R, & RT, \\ S, & TS, & RS, & RTS, \\ S^2, & TS^2, & RS^2, & RTS^2. \end{array}\]
By the equations \(SG_4=G_4S, \cdots\) just proved, we see at once \emph{that they form a group.} But no two of the twelve operations listed can be identical; \emph{our group must instead be a \(G_{12}\) of order twelve}, since it contains both a \(G_3\) and a \(G_4\). It is then very easy to see that \(G_{12}\) is of tetrahedral type by studying the cyclic subgroups of \(G_{12}\). We shall not go any further into the details here.

\SecHead{\SecMark{1-2-9-s3}{§ 3. Non-cyclic subgroups of Gq(q²-1)2 and Gq₍q₂₋₁₎ that contain a Gq}}{§ 3.}{Non-cyclic subgroups of \(G_{\frac{q(q^2-1)}{2}}\) and \(G_{q(q^2-1)}\) that contain a \(G_q\).}
After these preliminaries we return to our main task, to name the non-cyclic subgroups contained in \(G_{\frac{q(q^2-1)}{2}}\). We consider first the \((q+1)\) conjugate cyclic \(G_q\), and start from them in our usual way. For example, the \(G_q\) generated by the substitution \(S\), as one of \((q+1)\) \NFolio{I}{458}conjugate groups, is permutable as a whole with \(\frac{q(q^2-1)}{2}:(q+1)=\frac{q(q-1)}{2}\) operations, which form a \(G_{\frac{q(q-1)}{2}}\). As we learned earlier, these are the operations for which \(\gamma\) is divisible by \(q\):
\[\omega'\equiv\frac{\alpha\omega+\beta}{\alpha^{-1}}, \Mod{q}, \tag{1}\]
and so we shall be able to see very easily which cyclic subgroups \(G_{\frac{q(q-1)}{2}}\) contains besides the \(G_q\) already mentioned. First we have the \(G_{\frac{q-1}{2}}\) generated by the operation (1) \Go{en-f-I-429}{p. 429}, and with it the groups conjugate to it:
\[G_{\frac{q-1}{2}}^{(\nu)}=S^{-\nu}G_{\frac{q-1}{2}}S^\nu, \quad \nu=0, 1, 2, \cdots, (q-1).\]
No two of these groups can be identical; otherwise \(G_{\frac{q-1}{2}}\) would be permutable with a power of \(S\) different from the identity, and so also with \(S\) itself, which is not the case. \emph{Thus the group \(G_{\frac{q(q-1)}{2}}\) is made up of a single \(G_q\) and a particular set of \(q\) conjugate \(G_{\frac{q-1}{2}}\)}, and these groups do indeed give precisely \(\frac{q(q-1)}{2}\) distinct operations. But since \(G_{\frac{q(q-1)}{2}}\) contains only \emph{one} \(G_q\), we conclude at once: \emph{In all, there are exactly \((q+1)\) conjugate subgroups \(G_{\frac{q(q-1)}{2}}\) of this structure in \(G_{\frac{q(q^2-1)}{2}}\).}

Let us add at once the further non-cyclic subgroups contained in the \(G_{\frac{q(q-1)}{2}}\). Each \(G_{\frac{q-1}{2}}\) contained \emph{one} \(G_{\frac{q-1}{2\sigma}}\) for every divisor \(\sigma\) of \(\frac{q-1}{2}\) that is \(<\frac{q-1}{2}\). \emph{Correspondingly, in each \(G_{\frac{q(q-1)}{2}}\) there is a \(G_{\frac{q(q-1)}{2\sigma}}\) that contains all the substitutions:}
\[\omega'\equiv\frac{a^{\nu\sigma}\omega+\beta}{a^{-\nu\sigma}}, \Mod{q},\]
where, as before, \(a\) is a primitive root modulo \(q\). But it is easy to see that the individual \(G_{\frac{q(q-1)}{2}}\) contains \NFolio{I}{459}no further subgroups that contain the corresponding \(G_q\) itself.

\emph{This now exhausts all the subgroups in which operations of period \(q\) occur.} For if the operation \(S\) were to occur in some subgroup \(G\) of \(G_{\frac{q(q^2-1)}{2}}\) other than those we have now mentioned, then \(G\) would have to contain at least \Sp{one} operation \(V=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) with \(\gamma\) not divisible by \(q\); otherwise, of course, \(G\) would be contained in \(G_{\frac{q(q-1)}{2}}\). Together with \(S\) and \(V\), \(G\) also contains \(S^{\frac{1-\alpha}{\gamma}}VS^{\frac{1-\delta}{\gamma}}\), where, as usual, by \(\frac{1-\alpha}{\gamma}\), \(\frac{1-\delta}{\gamma}\) we mean the integers that, when multiplied by \(\gamma\), give the residues \(1-\alpha\), \(1-\delta\) modulo \(q\), in that order. But an easy calculation gives
\[S^{\frac{1-\alpha}{\gamma}}VS^{\frac{1-\delta}{\gamma}}\equiv\begin{pmatrix} 1, & 0 \\ \gamma, & 1 \end{pmatrix}, \Mod{q}.\]
Together with the substitution just found, we also find in \(G\)
\[\left.\begin{aligned} \left(S^{\frac{1-\alpha}{\gamma}}VS^{\frac{1-\delta}{\gamma}}\right)^{-\frac{1}{\gamma}}&\equiv\begin{pmatrix} 1, & 0 \\ -1, & 1 \end{pmatrix} \\ S\left(S^{\frac{1-\alpha}{\gamma}}VS^{\frac{1-\delta}{\gamma}}\right)^{-\frac{1}{\gamma}}S&\equiv\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}=T \end{aligned}\right\} \Mod{q}.\]
Thus the group \(G\) contains \(S\) and \(T\) and so is the whole group \(G_{\frac{q(q^2-1)}{2}}\) itself.

Let us also take note here of the homogeneous groups assigned to the preceding \(G_{\frac{q(q-1)}{2}}\) by the hemihedric isomorphism. These will clearly be \(G_{q(q-1)}\), and to the \(G_{\frac{q(q-1)}{2}}\) singled out above there corresponds the \(G_{q(q-1)}\) of the operations
\[\omega_1'\equiv\alpha\omega_1+\beta\omega_2, \quad \omega_2'\equiv\alpha^{-1}\omega_2, \Mod{q}.\]
Elsewhere this group of substitutions is called the \emph{metacyclic group}\Fn{See the note in “Ikos.” p. 12.}. Let us adopt this name here and call all our \((q+1)\) conjugate \(G_{q(q-1)}\) the metacyclic subgroups of the homogeneous \(G_{q(q^2-1)}\). Correspondingly, \NFolio{I}{460}we shall call the inhomogeneous \(G_{\frac{q(q-1)}{2}}\) the \emph{half-metacyclic subgroups} of \(G_{\frac{q(q^2-1)}{2}}\).

The names we have just introduced are also sometimes used for the \(G_{\frac{q(q-1)}{\sigma}}\) and for the corresponding inhomogeneous \(G_{\frac{q(q-1)}{2\sigma}}\), respectively. But since from now on we shall usually deal only with the \(G_{q(q-1)}\) and the \(G_{\frac{q(q-1)}{2}}\), we shall leave this extension of our new terminology aside.

\SecHead{\SecMark{1-2-9-s4}{§ 4. The half-metacyclic subgroups at an arbitrary level n}}{§ 4.}{The half-metacyclic subgroups at an arbitrary level \(n\).}
The half-metacyclic \(G_{\frac{q(q-1)}{2}}\) lead to the most important of all the non-normal congruence groups of level \(q\), and later on we shall also need the corresponding congruence groups for composite levels from time to time. Let us therefore take up here the study we shall need for an arbitrary level \(n=q^\nu q_1^{\nu_1}q_2^{\nu_2}\cdots\).

First let us explain a few symbols, also used in number theory, that we shall need from time to time here and later. As usual we put
\[\varphi(n)=n\left(1-\frac{1}{q}\right)\left(1-\frac{1}{q_1}\right)\cdots, \tag{1}\]
which, as we know, is the number of residue classes modulo \(n\) relatively prime to \(n\). We also write
\[\psi(n)=n\left(1+\frac{1}{q}\right)\left(1+\frac{1}{q_1}\right)\cdots, \tag{2}\]
so that the index of the homogeneous principal congruence group of level \(n\), \(2\mu(n)\), takes the following form:
\[2\mu(n)=n\varphi(n)\psi(n). \tag{3}\]

Now consider the inhomogeneous substitution \(S\) modulo \(n\). We see at once that \(S^n\) is its lowest power congruent to 1. Thus in \(G_{\mu(n)}\) of level \(n\), \(S\) is the generator of a cyclic subgroup \(G_n\) of order \(n\). Now let \(V\) be an operation of \(G_{\mu(n)}\) permutable with this \(G_n\). We want to find the form of the substitution \(V\). The necessary and sufficient condition on \(V\) is that it transform \(S\) into some substitution \(S^\nu\) of \(G_n\): \(V^{-1}SV\equiv S^\nu, \Mod{n}\). \NFolio{I}{461}We work out this congruence and split it, as usual, into the following four, introducing a factor \(e=\pm 1\):
\[1+\gamma\delta\equiv e, \quad 1-\gamma\delta\equiv e, \quad -\gamma^2\equiv 0, \quad \delta^2\equiv e\nu.\]
Assuming \(n>4\), we find by adding the first two congruences that \(e=+1\), so they immediately reduce to \(\gamma\delta\equiv 0\). If we multiply this congruence by \(\alpha\) and add the third of the four congruences just written, after multiplying it by \(\beta\), we get
\[\gamma(\alpha\delta-\beta\gamma)\equiv\gamma\equiv 0.\]
Note, moreover, that the condition \(\gamma\equiv 0\) is sufficient for our purposes, so that all the operations
\[V(\omega)\equiv\frac{\alpha\omega+\beta}{\alpha^{-1}}, \Mod{n}\tag{4}\]
of \(G_{\mu(n)}\) are permutable with \(G_n\).

To count the incongruent substitutions (4), bear in mind that the only condition on \(\alpha\) is that it be relatively prime to \(n\). Thus \(\alpha\) is restricted to \(\varphi(n)\) residue classes, while \(\beta\) is entirely arbitrary. Since we can still change the signs of the coefficients of \(V\) simultaneously without changing the substitution \(V\) itself, there are altogether \(\frac{1}{2}n\varphi(n)\) operations in \(G_{\mu(n)}\) permutable with \(G_n\). We conclude, first, \emph{that the operations} (4) \emph{form a subgroup \(G_{\frac{1}{2}n\varphi(n)}\) in \(G_{\mu(n)}\)}, and further, \emph{that there are altogether \(\mu(n):\frac{1}{2}n\varphi(n)=\psi(n)\) conjugate cyclic \(G_n\) in \(G_{\mu(n)}\).}

As for the structure of this \(G_{\frac{1}{2}n\varphi(n)}\) (which we shall again call a half-metacyclic subgroup), it is easy to pick out within it, besides the \(G_n\), \(n\) conjugate \(G_{\frac{1}{2}\varphi(n)}\), which generalize the cyclic \(G_{\frac{q-1}{2}}\) (though they are by no means cyclic in every case). All operations (4) in which \(\alpha\) differs from \(\pm 1\) belong to one or another of these \(G_{\frac{1}{2}\varphi(n)}\), so at any rate \(G_{\frac{1}{2}n\varphi(n)}\) contains only \emph{one} \(G_n\), whose operations are characterized by \(\alpha=1\). Let us go on to conclude: \emph{In \NFolio{I}{462}\(G_{\mu(n)}\) there are in all \(\psi(n)\) conjugate half-metacyclic subgroups \(G_{\frac{1}{2}n\varphi(n)}\) of order \(\frac{1}{2}n\varphi(n)\).}

\SecHead{\SecMark{1-2-9-s5}{§ 5. Decomposition of the surface Fq(q²-1)2 into q-12 rings of polygons}}{§ 5.}{Decomposition of the surface \(F_{\frac{q(q^2-1)}{2}}\) into \(\frac{q-1}{2}\) rings of polygons\Fn{Cf. the reference given in the note on p. 438.}.}
Returning to prime level \(q\), we can now use the half-metacyclic \(G_{\frac{q(q-1)}{2}}\) to get a very convenient view of the shape of the surface \(F_{\frac{q(q^2-1)}{2}}\). On this surface there are altogether \(\frac{q^2-1}{2}\) points \(c\), each surrounded in a circle by \(q\) double triangles, which together form a polygon of \(q\) sides. These \(\frac{q^2-1}{2}\) polygons are just enough to cover our surface simply and completely; this is a first, relatively simple picture we can form of the surface. To characterize one of these points \(c\), let us go back to the \(q\) incongruent substitutions belonging to the double triangles around it. If one of these is \(V\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\), they are all represented by \(VS^\nu\equiv\begin{pmatrix} \alpha, & \beta+\nu\alpha \\ \gamma, & \delta+\nu\gamma \end{pmatrix}\), where \(\nu\) is to run through a system of residues modulo \(q\). Thus we can characterize an individual point \(c\), say, by giving the pair of numbers \(\alpha\), \(\gamma\) that supply the first and third coefficients in the corresponding substitutions \(VS^\nu\). We shall speak simply of the point \((\alpha, \gamma)\), and in this way we get all the points \(c\) by letting \(\alpha\) and \(\gamma\) run through a system of pairs of numbers incongruent modulo \(q\) and not both divisible by \(q\), always counting \((\alpha, \gamma)\) and \((-\alpha, -\gamma)\) as the same.

We have already seen (\Go{en-f-I-437}{p. 437}) that each \(G_q\) has \(\frac{q-1}{2}\) fixed points \(c\). Let us now specify them for the \(G_q\) generated by \(S\). Applying the substitution \(S\) carries the double triangle \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) into \(\begin{pmatrix} \alpha+\gamma, & \beta+\delta \\ \gamma, & \delta \end{pmatrix}\) and hence the point \((\alpha, \gamma)\) into \((\alpha+\gamma, \gamma)\). If \((\alpha, \gamma)\) is to be a fixed point of \(G_q\), we must therefore have \(\gamma\equiv 0, \Mod{q}\), which does indeed give exactly \(\frac{q-1}{2}\) points \(c\): \emph{The fixed points of the \(G_q\) generated by \(S\) are the following points \(c\):}
\[(1, 0), \quad (2, 0), \cdots, \left(\frac{q-1}{2}, 0\right). \tag{1}\]

\NFolio{I}{463}Let us number the \(q\) double triangles around an individual point \(c\) in the order in which they follow one another: if \(V\) is number 1, \(VS\) is to be 2, \(VS^2\) is to be 3, and so on. If, for example, at the point \((\alpha, 0)\) we take the triangle \(\begin{pmatrix} \alpha, & 0 \\ 0, & \alpha^{-1} \end{pmatrix}\) as the first, then \(\begin{pmatrix} \alpha, & \alpha \\ 0, & \alpha^{-1} \end{pmatrix}\) will be the second, and in general \(\begin{pmatrix} \alpha, & (\nu-1)\alpha \\ 0, & \alpha^{-1} \end{pmatrix}\) the \(\nu\)th. Now \(S\) transforms the triangle
\[\begin{pmatrix} \alpha, & 0 \\ 0, & \alpha^{-1} \end{pmatrix}\text{ in }\begin{pmatrix} \alpha, & \alpha^{-1} \\ 0, & \alpha^{-1} \end{pmatrix}\equiv\begin{pmatrix} \alpha, & \alpha^{-2}\cdot\alpha \\ 0, & \alpha^{-1} \end{pmatrix};\]
that is, \(S\) carries the first triangle into the \((\alpha^{-2}+1)\)th. But for the \(\frac{q-1}{2}\) points (1), \(\alpha^{-2}\) runs through precisely the \(\frac{q-1}{2}\) quadratic residues modulo \(q\). Thus, if we may say that the substitution \(S\) amounts to a “rotation” of the \(q\) double triangles about each fixed point \(c\)\Fn{Let us not forget that at higher genus \(p\) a transformation of our surface \(F_{\frac{q(q^2-1)}{2}}\) into itself cannot be effected by a continuous displacement of the surface into itself; the word “rotation” is thus used here only in a figurative sense.}, \emph{then the speed of this rotation will not be the same at any two of the \(\frac{q-1}{2}\) fixed points} (1). Indeed, if we take the speed at the point \((1, 0)\) as our unit, the speeds at the \(\frac{q-1}{2}\) points (1) will be measured by just the \(\frac{q-1}{2}\) integers \emph{that represent the incongruent quadratic residues of the prime \(q\).}

If we now go from the \(q\) double triangles \(VS^\nu\equiv\begin{pmatrix} \alpha, & \beta+\nu\alpha \\ \gamma, & \delta+\nu\gamma \end{pmatrix}\) to the \(q\) triangles next to them on the outside, \(VS^\nu T\equiv\begin{pmatrix} \beta+\nu\alpha, & -\alpha \\ \delta+\nu\gamma, & -\gamma \end{pmatrix}\), no two of these will have their vertex \(c\) in common. Instead, we come to \(q\) new points \((\beta+\nu\alpha, \delta+\nu\gamma)\) whose polygons, each made up of \(q\) double triangles, clearly surround the inner polygon about \((\alpha, \gamma)\) on all sides. \Go{en-fig-1-090}{Fig. 90} (\Go{en-f-I-464}{p. 464}) shows this for the special case \(q=7\), from which the general arrangement is easy to picture. Let us call the ring of \((q+1)\) polygons arranged symmetrically in this way about the point \((\alpha, \gamma)\) a \emph{ring of polygons} for short \NFolio{I}{464}and look in particular at the rings of this kind around the \(\frac{q-1}{2}\) points (1). The polygon with center \((\alpha, 0)\) is surrounded by the \(q\) polygons with centers \((0,\penalty300  \alpha^{-1}),\penalty300  (1,\penalty300  \alpha^{-1}),\penalty300  \cdots,\penalty300  (q-1,\penalty300  \alpha^{-1})\). So we see that to the \(\frac{q-1}{2}\) points \(c\) listed in (1) there correspond just as many rings of polygons, \emph{no two of which have a polygon in common.} But since there are no more than \(\frac{q^2-1}{2}\) polygons of \(q\) double triangles each, those \(\frac{q-1}{2}\) rings of polygons account for every one of the \(\frac{q(q^2-1)}{2}\) double triangles of the surface \(F_{\frac{q(q^2-1)}{2}}\). \emph{Thus, corresponding to the \((q+1)\) conjugate \(G_q\), we can build up the whole triangle tessellation of the surface \(F_{\frac{q(q^2-1)}{2}}\) in \((q+1)\) different ways from \(\frac{q-1}{2}\) rings of polygons as described.}

\Figure{1-090}{Fig.~90.}
Finally, let us recall the cyclic \(G_{\frac{q-1}{2}}\) contained in the \(G_{\frac{q(q-1)}{2}}\) belonging to the \(G_q\) under consideration. An easy calculation shows that the operation \(V(\omega)\equiv\frac{a\omega+\beta}{a^{-1}}\) (where \(a\) is a primitive root modulo \(q\)) transforms the point \((\alpha, 0)\) into \((a\alpha, 0)\). We \NFolio{I}{465}conclude at once: \emph{When the operations of one of the \(q\) groups \(G_{\frac{q-1}{2}}\) in question are applied, the \(\frac{q-1}{2}\) points} (1) \emph{are permuted among themselves, and cyclically at that.} We shall soon have a geometric interpretation of this theorem that is very easy to picture, once we have looked more closely at how the \(\frac{q(q+1)}{2}\) conjugate \(G_{\frac{q-1}{2}}\) are related to the \(\frac{d\cdot q(q+1)}{2}\) symmetry lines of the surface \(F_{\frac{q(q^2-1)}{2}}\), which we shall do in the section after next.

To picture the geometry we have been discussing, take in particular the special cases \(q=5, 7\). For the first, turn to \Go{en-fig-1-030}{Fig. 30}, \Go{en-f-I-105}{p. 105}, or to its stereographic projection onto the surface of the sphere in \Go{en-fig-1-031}{Fig. 31}, \Go{en-f-I-106}{p. 106}. There it is indeed easy to split the whole array of sixty double triangles into two rings of polygons of our kind (and to do so in six different ways). For \(q=7\), we have just given a single ring of polygons in \Go{en-fig-1-090}{Fig. 90}; three such rings will make up the whole surface \(F_{168}\).

\SecHead{\SecMark{1-2-9-s6}{§ 6. The subgroups of dihedral type contained in Gq(q²-1)2}}{§ 6.}{The subgroups of dihedral type contained in \(G_{\frac{q(q^2-1)}{2}}\).}
As we pass now to the remaining cyclic subgroups of \(G_{\frac{q(q^2-1)}{2}}\), we see here too how complete the analogy is between the \(G_{\frac{q-1}{2}}\) and the \(G_{\frac{q+1}{2}}\). We can simply speak of both kinds of groups together as the \(\frac{q(q\mp 1)}{2}\) conjugate \(G_{\frac{q\pm 1}{2}}\), and we shall take what follows to apply to the upper and lower signs separately.

As each \(G_{\frac{q\pm 1}{2}}\) is one of \(\frac{q(q\mp 1)}{2}\) conjugate subgroups, it is permutable with a total of
\[\frac{q(q^2-1)}{2}:\frac{q(q\mp 1)}{2}=q\pm 1\]
operations of \(G_{\frac{q(q^2-1)}{2}}\), which together form a \(G_{q\pm 1}\). From \Go{en-1-2-8-s4}{§ 4} of the preceding chapter (\Go{en-f-I-428}{p. 428} ff.) we know as an example of a \(G_{q-1}\) the group of operations: \NFolio{I}{466}\[v^\nu(\omega)\equiv\frac{a^\nu\omega}{a^{-\nu}}, \quad v_2v^\nu(\omega)\equiv\frac{-a^{-\nu}}{a^\nu\omega}, \Mod{q}, \tag{1}\]
while for a \(G_{q+1}\) we give the corresponding example in imaginary form (cf. \Go{en-f-I-432}{p. 432} ff.):
\[w^\nu(\xi)\equiv\frac{j^\nu\xi}{j^{-\nu}}, \quad w_2w^\nu(\xi)\equiv\frac{\mathsf{B}j^\nu}{\overline{\mathsf{B}}j^{-\nu}\cdot\xi}, \Mod{q}. \tag{2}\]
Let us recall also the congruences we used in the preceding chapter:
\[v_2v^\nu v_2\equiv v^{-\nu}, \quad w_2w^\nu w_2\equiv w^{-\nu}, \Mod{q}. \tag{3}\]

As we can see, each of the subgroups \(G_{q\pm 1}\) thus found contains, besides a cyclic \(G_{\frac{q\pm 1}{2}}\), just \(\frac{q\pm 1}{2}\) operations of period two. But that is precisely the type of the dihedral groups (cf. “Ikos.” p. 10 ff.); we shall therefore say: \emph{In \(G_{\frac{q(q^2-1)}{2}}\) there are \(\frac{q(q+1)}{2}\) conjugate dihedral groups \(G_{q-1}\), and also \(\frac{q(q-1)}{2}\) such groups \(G_{q+1}\).}

Of the numbers \(\frac{q\pm 1}{2}\), one is even and the other odd. The relations among the operations of period two in the dihedral group \(G_{q-1}\) are accordingly quite different from those in \(G_{q+1}\). In \(G_{q\pm 1}\) with \(\frac{q\pm 1}{2}\) odd, there are only \(\frac{q\pm 1}{2}\) operations of period two in all; they are certainly conjugate in the whole group, but they are already conjugate in the dihedral group \(G_{q\pm 1}\) itself. In \(G_{q\pm 1}\) with \(\frac{q\pm 1}{2}\) even, there is first an operation of period two, distinguished within this very \(G_{q\pm 1}\), which comes from the cyclic \(G_{\frac{q\pm 1}{2}}\). We also find two sets, each of \(\frac{q\pm 1}{4}\) conjugate operations of period two; the operations from the two sets are conjugate to one another in the whole group, to be sure, but by no means in \(G_{q\pm 1}\). These are very familiar theorems on the structure of the dihedral group. At the place just cited (“Ikos.” p. 10 ff.), however, they were derived geometrically from the dihedral tessellation of the sphere, so let us give an abstract proof of them here as well.

From (3) we have at once \(v^{-\nu}v_2v^\nu\equiv v_2v^{2\nu}\). Now if \(\frac{q-1}{2}\) is odd, \(2\nu\) runs with \(\nu\) through a system of residues modulo \(\frac{q-1}{2}\). Thus the \(\frac{q-1}{2}\) operations \(v^\nu\) \NFolio{I}{467}transform \(v_2\) into precisely all the operations \(v_2v^\nu\). If, on the other hand, \(\frac{q-1}{2}\) is even, all \((q-1)\) operations (1) transform the operation of period two \(v^{\frac{q-1}{4}}\) into itself, as we already know (\Go{en-f-I-430}{p. 430}). The two rows, each of \(\frac{q-1}{4}\) conjugate operations, are then:
\[\begin{array}{lllll} v_2, & v_2v^2, & v_2v^4, & \cdots, & v_2v^{\frac{q-5}{2}}, \\ v_2v, & v_2v^3, & v_2v^5, & \cdots, & v_2v^{\frac{q-3}{2}}. \end{array} \tag{4}\]
Now \(v_2v^\nu\) cannot be conjugate within \(G_{q-1}\) to more than \(\frac{q-1}{4}\) operations, for it does in fact commute with the four operations that form a \(G_4\):
\[1, \quad v^{\frac{q-1}{4}}, \quad v_2v^\nu, \quad v_2v^\nu v^{\frac{q-1}{4}}\tag{5}\]
\Fn{We scarcely need to stress that the argument goes exactly the same way for the operations \(w\).}. —

All this has important consequences when we turn to the subgroups that may be found in each dihedral group \(G_{q\pm 1}\). Let \(\tau\) be any divisor of \(\frac{q\pm 1}{2}\), subject, however, to the restriction \(\tau<\frac{q\pm 1}{4}\)\Fn{The divisor \(\tau=\frac{q\pm 1}{4}\) that occurs for one of the two signs needs a separate study, which follows in \Go{en-1-2-9-s8}{§ 8}.}. Then, as we know, in each cyclic \(G_{\frac{q\pm 1}{2}}\) there is \Sp{one} cyclic \(G_{\frac{q\pm 1}{2\tau}}\), which is normal in the corresponding dihedral group \(G_{q\pm 1}\). The \(G_{\frac{q\pm 1}{2\tau}}\) is thus permutable in particular with the individual operation of period two \(v_2v^\nu\) (or \(w_2w^\nu\)), and by combining it with this operation we get a \(G_{\frac{q\pm 1}{\tau}}\), which we recognize at once as another dihedral group. In the \(G_{q-1}\) of operations (1) we find in this way a total of \(\tau\) groups \(G_{\frac{q-1}{\tau}}\) of this kind, with the substitutions:
\[\begin{gathered} v^\tau, \quad v^{2\tau}, \quad v^{3\tau}, \quad \cdots, \quad v^{\frac{q-1}{2\tau}\cdot\tau}\equiv 1, \\ v_2v^{\mu+\tau}, \quad v_2v^{\mu+2\tau}, \quad v_2v^{\mu+3\tau}, \quad \cdots, \quad v_2v^{\mu+\frac{q-1}{2\tau}\cdot\tau}\equiv v_2v^\mu, \end{gathered} \tag{6}\]
\NFolio{I}{468}where \(\mu\) is to be a number in the series \(\mu=1,\penalty300  2,\penalty300  \cdots,\penalty300  \tau\). Let us decide at once whether these \(\tau\) groups \(G_{\frac{q-1}{\tau}}\) are conjugate in \(G_{\frac{q(q^2-1)}{2}}\) or not. If we are to transform one of them into another, the cyclic \(G_{\frac{q-1}{2\tau}}\), whose operations stand in the first row of (6), will clearly have to go into itself. But then we may use only the operations (1) for the transformation, for they alone are permutable with that \(G_{\frac{q-1}{2\tau}}\). Thus two of our \(\tau\) groups \(G_{\frac{q-1}{\tau}}\) that are conjugate in the whole group are already conjugate in \(G_{q-1}\). It is now plain at once that if \(\tau\) is odd, half the operations in the second row of (6) belong to the first row of (4) and half to the second, so all \(\tau\) groups \(G_{\frac{q-1}{\tau}}\) can be transformed into one another. If instead \(\tau\) is even, the operations in the second row of (6) are all in the first row of (4) or all in the second. We then have \Sp{two} sets, not conjugate to each other, each of \(\frac{\tau}{2}\) conjugate \(G_{\frac{q-1}{\tau}}\).

Since we see at once that exactly the same reasoning applies to the operations \(w\), let us consider right away all \(\frac{q(q\mp 1)}{2}\) groups \(G_{q\pm 1}\). The result is now clear: \emph{For each odd divisor \(\tau<\frac{q\pm 1}{4}\) of \(\frac{q\pm 1}{2}\), there are in all \(\frac{\tau\cdot q(q\mp 1)}{2}\) conjugate subgroups \(G_{\frac{q\pm 1}{\tau}}\) of dihedral type in \(G_{\frac{q(q^2-1)}{2}}\); for each even divisor \(\tau<\frac{q\pm 1}{4}\) of \(\frac{q\pm 1}{2}\), on the other hand, we have two sets, each of \(\frac{\tau q(q\mp 1)}{4}\) conjugate dihedral groups \(G_{\frac{q\pm 1}{\tau}}\), but these sets are not conjugate to each other.}

\SecHead{\SecMark{1-2-9-s7}{§ 7. Putting the rings of polygons together to form the surface Fq(q²-1)2}}{§ 7.}{Putting the rings of polygons together to form the surface \(F_{\frac{q(q^2-1)}{2}}\).}
Now that we have found the dihedral groups \(G_{q-1}\), let us follow them up with some geometry, which in particular will give us a \NFolio{I}{469}very clear picture of the surface \(F_{\frac{q(q^2-1)}{2}}\). We found earlier that the reflection \(A\) commuted with just the \((q-1)\) operations of the first kind listed under (1) \Go{en-f-I-466}{p. 466}. Thus the \(\frac{q(q+1)}{2}\) reflections found in the extended \(\overline{G}_{q(q^2-1)}\) are assigned uniquely to the \(\frac{q(q+1)}{2}\) conjugate dihedral groups \(G_{q-1}\). We can now see this geometrically as clearly as possible by going back to the \(\frac{d\cdot q(q+1)}{2}\) symmetry lines of \(F_{\frac{q(q^2-1)}{2}}\). For brevity, we shall follow only the simplest case, \(d=1\), in which the \(\frac{q(q+1)}{2}\) symmetry lines are assigned uniquely to the \(\frac{q(q+1)}{2}\) groups \(G_{q-1}\) in the sense \emph{that each symmetry line is carried into itself by the \((q-1)\) operations of the corresponding \(G_{q-1}\) and by no others.} The dihedral type of \(G_{q-1}\) now stands out as clearly as can be: the substitutions of the cyclic \(G_{\frac{q-1}{2}}\) contained in \(G_{q-1}\) correspond to transformations of the symmetry line into itself that, if we consider the symmetry line by itself, can be effected by continuous displacements of the line into itself (cf. \Go{en-fig-1-089}{Fig. 89}, \Go{en-f-I-377}{p. 377}). The \(\frac{q-1}{2}\) operations of period two, on the other hand, correspond to transformations of the symmetry line into itself that we shall describe, in the same sense, as flips, each about two diametrically opposite points \(a\) on the line. Just by looking at the figure we have cited, we can also see very easily the geometric meaning of the fact that when \(\frac{q-1}{2}\) is even, the operations of period two in question fall into two distinct classes that are not conjugate.

With the results we have since found for the cyclic \(G_{\frac{q-1}{2}}\), we can now add something important to the geometry of the section before last. There, corresponding to an individual \(G_{\frac{q(q-1)}{2}}\), we split the whole surface \(F_{\frac{q(q^2-1)}{2}}\) into \(\frac{q-1}{2}\) rings of polygons, which for the \(G_{\frac{q(q-1)}{2}}\) we singled out then had centers \((\alpha, 0)\). Let us keep to this group \(G_{\frac{q(q-1)}{2}}\) \NFolio{I}{470}of operations \(\omega'\equiv\frac{\alpha\omega+\beta}{\delta}\) here as well. It is then just the \(q\) symmetry lines passing through the center \((1, 0)\) of the first ring of polygons that are assigned, in the sense just described, to the \(q\) cyclic subgroups \(G_{\frac{q-1}{2}}\) contained in \(G_{\frac{q(q-1)}{2}}\). Indeed, we already saw (\Go{en-f-I-449}{p. 449}) that the \(G_{\frac{q-1}{2}}\) of operations \(v^\nu(\omega)\equiv\frac{a^\nu\omega}{a^{-\nu}}\) belongs to the symmetry line that bisects the initial double triangle. Recall also that the operations of the groups \(G_{\frac{q-1}{2}}\) contained in \(G_{\frac{q(q-1)}{2}}\) permute the \(\frac{q-1}{2}\) centers \((\alpha, 0)\) of the rings of polygons cyclically. If we now take into account the geometric meaning we have since found for the \(G_{\frac{q-1}{2}}\), we arrive at the following theorem: \emph{The \(q\) symmetry lines in question not only have a common point of intersection at \((1, 0)\), but all of them also pass through \((2,\penalty300  0),\penalty300  (3,\penalty300  0),\penalty300  \cdots,\penalty300  \left(\frac{q-1}{2},\penalty300  0\right)\). Beyond these \(\frac{q-1}{2}\) points of intersection common to all the lines, no two of them meet anywhere else.}

Conversely, we conclude from this: \emph{Along each of these symmetry lines the \(\frac{q-1}{2}\) rings of polygons that we arranged about the centers \((\alpha, 0)\) in the section before last look like \(\frac{q-1}{2}\) links strung together in a closed chain.} In this way we get a very vivid picture of the shape of \(F_{\frac{q(q^2-1)}{2}}\), especially if we bring in what we did on \Go{en-f-I-463}{p. 463} ff. as well. And here again, be sure to use the figures given earlier for the special cases \(q=5, 7\) to see just what this last theorem looks like. Now in general \(F_{\frac{q(q^2-1)}{2}}\) can be split in \((q+1)\) different ways into \(\frac{q-1}{2}\) rings of polygons each, and through each center \((\alpha, \gamma)\) there pass altogether \(q\) symmetry lines. So the arrangement of \(F_{\frac{q(q^2-1)}{2}}\) we have just described, in a chain of rings of polygons, can be made in all in \(q(q+1)\) different ways. Each of the \(\frac{q(q+1)}{2}\) symmetry lines \NFolio{I}{471}is therefore always used in two different arrangements among these \(q(q+1)\). Indeed, each symmetry line has \((q-1)\) points \(c\) on it, half of which give the centers of the rings of polygons in one of the two arrangements for this line, and the other half in the other.

\SecHead{\SecMark{1-2-9-s8}{§ 8. The four-groups contained in Gq(q²-1)2}}{§ 8.}{The four-groups contained in \(G_{\frac{q(q^2-1)}{2}}\).}
Of the two numbers \((q\pm 1)\), it is \(q-\left(\frac{-1}{q}\right)\) that is divisible by 4. So in the dihedral groups \(G_{q-\left(\frac{-1}{q}\right)}\) we have a distinguished substitution of period two, which we shall now call simply \(V_2\), as well as two systems of \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) conjugate substitutions of period two each. If \(V_2'\) is any one of the latter substitutions\Fn{It seems convenient here to append the period of each substitution \(V\) as a subscript to \(V\).}, then \(V_2\) and \(V_2'\) commute with each other, so \(V_2V_2'\) is again a substitution of period two, \(V_2''\), which of course also belongs to the particular \(G_{q-\left(\frac{-1}{q}\right)}\) in question. From the congruence \(V_2V_2'\equiv V_2'', \Mod{q}\) it is easy to see that the four operations
\[1, \quad V_2, \quad V_2', \quad V_2''\tag{1}\]
form by themselves a subgroup \(G_4\) of \(G_{\frac{q(q^2-1)}{2}}\), which is clearly of \emph{four-group type}\Fn{Cf. “Ikos.” p. 12 ff.}. On the other hand, \(V_2\) can generate a four-group only with an operation of period two with which it commutes. But as we already know from the preceding chapter, these are precisely the substitutions of period two contained in \(G_{q-\left(\frac{-1}{q}\right)}\), so the procedure just described will give us \emph{all} the four-groups contained in \(G_{\frac{q(q^2-1)}{2}}\).

Notice also that in each \(G_{q-\left(\frac{-1}{q}\right)}\) there are clearly \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) four-groups in all to which \(V_2\) belongs. \NFolio{I}{472}Looking first within \(G_{q-\left(\frac{-1}{q}\right)}\) itself, are they all conjugate to one another or not? Let us first suppose that \(\left(\frac{-1}{q}\right)=+1\). Then within \(G_{q-\left(\frac{-1}{q}\right)}\) all \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) groups \(G_4\) are quite clearly conjugate if \(V_2'\) and \(V_2''\) do not belong to the same row of (4) \Go{en-f-I-467}{p. 467}. They fall, however, into two systems of \(\frac{1}{8}\left[q-\left(\frac{-1}{q}\right)\right]\) conjugate \(G_4\) each if \(V_2'\), \(V_2''\) both stand in the first row or both in the second row of (4) \Go{en-f-I-467}{p. 467}. This result takes an exceedingly simple form if we go back to the two congruences:
\[V_2\equiv v^{\frac{q-\left(\frac{-1}{q}\right)}{4}}, \quad V_2''\equiv V_2'v^{\frac{q-\left(\frac{-1}{q}\right)}{4}}, \Mod{q}.\]
Let us state the result at once for the case \(\left(\frac{-1}{q}\right)=-1\) as well (where to prove it we would have to consider the \(w\) instead of the \(v\)): \emph{The first of the two cases we have distinguished occurs when \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) is odd, that is, for primes of the form \(q=8h\pm 3\); the second occurs when \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) is even, that is, for primes of the form \(q=8h\pm 1\).}

In the latter case, for the sake of a conclusion we shall draw in a moment, let us also call attention to the dihedral group \(G_8\), which comprises the substitutions:
\[\begin{gathered} 1, \quad v^{\frac{q-\left(\frac{-1}{q}\right)}{8}}, \quad V_2\equiv v^{\frac{q-\left(\frac{-1}{q}\right)}{4}}, \quad v^{-\frac{q-\left(\frac{-1}{q}\right)}{8}}, \\ V_2', \quad V_2'v^{\frac{q-\left(\frac{-1}{q}\right)}{8}}, \quad V_2'V_2\equiv V_2'', \quad V_2'v^{-\frac{q-\left(\frac{-1}{q}\right)}{8}}. \end{gathered}\tag{2}\]
In this \(G_8\), the \(G_4\) of operations (1) is normal, a point to keep in mind.

Now each \(G_{q-\left(\frac{-1}{q}\right)}\) does indeed contain a total of \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) distinct \(G_4\) of the kind described. But if we consider all the \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\) conjugate \(G_{q-\left(\frac{-1}{q}\right)}\), \NFolio{I}{473}we find not \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\cdot\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]=\frac{q(q^2-1)}{8}\) distinct \(G_4\) by any means, but only \(\frac{q(q^2-1)}{24}\) in all. Indeed, we reach the \(G_4\) of operations (1), for example, a second time from the \(G_{q-\left(\frac{-1}{q}\right)}\) in which \(V_2'\) is distinguished, and finally a third time from the \(G_{q-\left(\frac{-1}{q}\right)}\) in which \(V_2''\) is distinguished in the same way. It is also immediately clear from what we did above that these \(\frac{q(q^2-1)}{24}\) \(G_4\) are all conjugate for \(q=8h\pm 3\). Only in the other case, \(q=8h\pm 1\), do we still have to decide whether there are two distinct systems of \(\frac{q(q^2-1)}{48}\) conjugate \(G_4\) each, or whether the two systems become conjugate when considered in the whole group \(G_{\frac{q(q^2-1)}{2}}\). Here we use the point of view that already proved useful at the same stage in our study of the particular group \(G_{168}\) for \(q=7\). If the latter possibility were the right one, each \(G_4\), as one of \(\frac{q(q^2-1)}{24}\) conjugate groups, would be permutable only with the \emph{twelve} operations of a \(G_{12}\). This \(G_{12}\) would then have to contain the \(G_8\) of the operations listed in (2) as a subgroup, which is a contradiction. So we have our main result: \emph{In the group \(G_{\frac{q(q^2-1)}{2}}\) of substitutions incongruent modulo \(q\), there are \(\frac{q(q^2-1)}{24}\) four-groups \(G_4\). When \(q=8h\pm 3\) they are all conjugate to one another, whereas for primes \(q=8h\pm 1\) they split into two systems of \(\frac{q(q^2-1)}{48}\) conjugate \(G_4\) each, with no conjugacy between the two systems.}

Here are two further remarks about the four-groups we have found.

\emph{First, let us make it explicit once again that in \(G_{\frac{q(q^2-1)}{2}}\) there are no subgroups \(G_4\) of four-group type besides the \(\frac{q(q^2-1)}{24}\) \(G_4\) we have found.} We have already seen that each substitution of period two belongs to a total of \(\frac{1}{4}\left[q-\left(\frac{-1}{q}\right)\right]\) four-groups. If we multiply this number by the number \(\frac{1}{2}q\left[q+\left(\frac{-1}{q}\right)\right]\) of all the operations of period two contained in \NFolio{I}{474}\(G_{\frac{q(q^2-1)}{2}}\), we clearly get three times the total number of four-groups contained in \(G_{\frac{q(q^2-1)}{2}}\). Their number thus really is \(\frac{q(q^2-1)}{24}\).

Next let us decide whether the two systems that occur for \(q=8h\pm 1\), each consisting of \(\frac{q(q^2-1)}{48}\) conjugate \(G_4\), though not conjugate in \(G_{\frac{q(q^2-1)}{2}}\), might be conjugate in the extended \(\overline{G}_{q(q^2-1)}\)\Fn{What we say here and in the following sections about whether groups can be extended by operations of the second kind, about the conjugacy of subgroups within \(\overline{G}_{q(q^2-1)}\), and so on, is based on investigations of the \Sp{editor} not published elsewhere. These remarks, here and in what follows, are in any case made entirely in passing; indeed, we are by no means aiming here at an exhaustive decomposition of \(\overline{G}_{q(q^2-1)}\).}. \emph{This will certainly not be the case for \(q=8h+1\)}; for then the four-groups are supplied by the dihedral groups \(G_{q-1}\), which correspond one-to-one to the reflections of \(\overline{G}_{q(q^2-1)}\). So for a given \(G_4\) we can immediately find a reflection (in three different ways, in fact) that commutes with each operation of \(G_4\) and hence is permutable with \(G_4\) itself. Thus, since we already have in \(G_{\frac{q(q^2-1)}{2}}\)
\[24=\frac{q(q^2-1)}{2}:\frac{q(q^2-1)}{48}\]
operations permutable with \(G_4\)\Fn{We shall look at these more closely as soon as we come to the next section.}, composing them with the reflection just mentioned gives us a total of 48 operations of \(\overline{G}_{q(q^2-1)}\) permutable with \(G_4\). There can be no more, since \(G_4\) is already one of \(\frac{q(q^2-1)}{48}\) conjugate subgroups in \(G_{\frac{q(q^2-1)}{2}}\). \emph{These \(48\) operations will therefore form an extended \(\overline{G}_{48}\), and we see that in \(\overline{G}_{q(q^2-1)}\) too each \(G_4\) is only one of \(\frac{q(q^2-1)}{48}\) conjugate groups.}

By contrast, we find \emph{that for \(q=8h-1\) the two systems of four-groups are conjugate to each other} \NFolio{I}{475}\emph{within \(\overline{G}_{q(q^2-1)}\).} For if in this case too there were some operation \(\overline{V}\) that transformed a given \(G_4\) into itself, then \(G_4\) and this \(\overline{V}\) would give rise to a \(\overline{G}_8\) whose four operations \(\overline{V}\) would necessarily be reflections. Indeed, by the first theorem on \Go{en-f-I-446}{p. 446}, which plainly applies here when \(q=8h-1\), there is no corresponding \(\sqrt{V_2}\) for any \(V_2\) contained in our \(G_4\). With \(\overline{G}_8\) there would then also be a conjugate \(\overline{G}_8'\) containing, in particular, the reflection \(A\). Now notice that either \(A\) transforms each of the three operations \(V_2\), \(V_2'\), \(V_2''\) of this \(\overline{G}_8'\) into itself, or this must hold for at least one of them, in which case \(A\) interchanges the other two. Let us examine these two cases in turn. The operations of period two that commute with \(A\) are now those of the form \(\omega'\equiv\frac{-a^\nu}{a^{-\nu}\omega}\). In the first of our two cases, then, the three operations of period two of our \(G_4\) would have to be
\[V_2(\omega)\equiv\frac{-a^\nu}{a^{-\nu}\omega}, \quad V_2'(\omega)\equiv\frac{-a^{\nu'}}{a^{-\nu'}\omega}, \quad V_2''(\omega)\equiv\frac{-a^{\nu''}}{a^{-\nu''}\omega}.\]
But then we would have
\[V_2V_2'(\omega)\equiv\frac{a^{\nu-\nu'}\omega}{a^{\nu'-\nu}},\]
which plainly contradicts \(V_2V_2'\equiv V_2''\). In the other case we would have\Fn{We already found on \Go{en-f-I-436}{p. 436} that the operations of period two have \(\alpha+\delta\equiv 0\).}
\[\begin{gathered} V_2(\omega)\equiv\frac{-a^\nu}{a^{-\nu}\omega}, \quad V_2'(\omega)\equiv\frac{\alpha\omega+\beta}{\gamma\omega-\alpha}, \quad V_2''(\omega)\equiv\frac{\alpha\omega-\beta}{-\gamma\omega-\alpha}, \\ V_2(\omega)\equiv V_2'V_2''(\omega)\equiv\frac{(\alpha^2-\beta\gamma)\omega-2\alpha\beta}{2\alpha\gamma\omega+(\alpha^2-\beta\gamma)}\equiv\frac{-a^\nu}{a^{-\nu}\omega}. \end{gathered}\]
Here, then, the three numbers \(\alpha\), \(\beta\), \(\gamma\) would have to satisfy both conditions \(\alpha^2+\beta\gamma\equiv-1\), \(\alpha^2-\beta\gamma\equiv 0\) at once, which clearly gives
\[(2\alpha)^2\equiv-2, \Mod{q}.\]
But this last congruence is impossible, since \((-2)\) is a non-residue for every prime of the form \(q=8h-1\). \emph{Thus even in the whole group \(\overline{G}_{q(q^2-1)}\), \(G_4\) is permutable with only \(24\) operations (of the first kind), and so within \(\overline{G}_{q(q^2-1)}\) it is one of \(\frac{q(q^2-1)}{24}\) conjugate \(G_4\)}, just as we meant to show.

\NFolio{I}{476}\SecHead{\SecMark{1-2-9-s9}{§ 9. The subgroups of Gq(q²-1)2 of tetrahedral and octahedral type}}{§ 9.}{The subgroups of \(G_{\frac{q(q^2-1)}{2}}\) of tetrahedral and octahedral type.}
For prime levels \(q\) of the form \(q=8h\pm 3\), each four-group \(G_4\) is one of \(\frac{q(q^2-1)}{24}\) conjugate groups. It is therefore permutable with twelve operations of \(G_{\frac{q(q^2-1)}{2}}\), which form a \(G_{12}\) within it. For prime levels \(q\) of the form \(q=8h\pm 1\), each \(G_4\) is one of \(\frac{q(q^2-1)}{48}\) conjugate subgroups. It is therefore permutable with 24 operations of \(G_{\frac{q(q^2-1)}{2}}\), which form a \(G_{24}\). We claim: \emph{The former \(G_{12}\) is of tetrahedral type, the latter \(G_{24}\) of octahedral type.}

Let 1, \(V_2\), \(V_2'\), \(V_2''\) again be the operations of \(G_4\). If we take a \(G_{12}\) first, it is known to have at least one subgroup \(G_3\), which we may take to be generated by an operation \(V_3\) of period three. If we transform \(G_4\) by this \(V_3\), then either the substitutions \(V_2\), \(V_2'\), \(V_2''\) are each transformed into themselves, or these three operations are permuted cyclically. It is the latter of these two possibilities that occurs\Fn{In general, the former possibility, which does not arise here, corresponds to a \(G_{12}\) with three conjugate cyclic \(G_6\) and a normal cyclic \(G_3\) common to the \(G_6\). Apart from this \(G_{12}\) and the tetrahedral group, there is no other \(G_{12}\) containing a normal four-group.}. To be sure, if \(q-\left(\frac{-1}{q}\right)\) is also divisible by 3, then \(V_2\) is transformed into itself by the two operations of period three that belong to the same cyclic \(G_{\frac{q-\left(\frac{-1}{q}\right)}{2}}\) as \(V_2\). But these operations will certainly not also transform \(V_2'\) and \(V_2''\) into themselves, as one can easily see from the earlier theorems about \(G_{\frac{q-\left(\frac{-1}{q}\right)}{2}}\). We therefore write:
\[V_3^{-1}V_2V_3\equiv V_2', \quad V_3^{-1}V_2'V_3\equiv V_2'', \quad V_3^{-1}V_2''V_3\equiv V_2. \tag{1}\]
Along with \(V_3\) and \(V_2\), \(V_3V_2\) will also belong to \(G_{12}\), and this operation \(V_3V_2\) is of period three. For we can write \((V_3V_2)^3=V_3V_2V_3^{-1}\cdot V_3^{-1}V_2V_3\cdot V_2\), which by (1) \NFolio{I}{477}is the same as \(V_2''V_2'V_2\), that is, the identity. Thus \(V_3\) and \(V_2\) are two operations satisfying the conditions
\[V_3^3\equiv 1, \quad V_2^2\equiv 1, \quad (V_3V_2)^3\equiv 1, \Mod{q};\]
by Dyck's theorem, then, our \(G_{12}\), generated by \(V_3\) and \(V_2\), is a tetrahedral group.

If, secondly, we have a \(G_{24}\) in the case \(q=8h\pm 1\), we reason first just as above. The \(G_{24}\) will have a \(G_3\) and thus contains a subgroup \(G_{12}\) of tetrahedral type. Beyond this, we already found in the preceding section that \(G_4\) is permutable with the operations of a dihedral group \(G_8\), which we shall now write as
\[\begin{array}{cccc} 1, & V_4, & V_4^2\equiv V_2, & V_4^{-1}, \\ V_2', & V_4V_2', & V_2V_2', & V_4^{-1}V_2'.\end{array}\]
There are three such dihedral groups in all, corresponding to the three operations \(V_2\), \(V_2'\), \(V_2''\), and they give the twelve operations that \(G_{24}\) contains in addition to those of \(G_{12}\). These are clearly six operations of period four \(V_4^{\pm 1}\), \(V_4'^{\pm 1}\), \(V_4''^{\pm 1}\), and six new operations of period two \(V_4V_2'\), \(V_4^{-1}V_2'\equiv V_4V_2''\), and so on. For it is easy to show that no two of the three \(G_8\) in question can have any operations of period two in common apart from \(V_2\), \(V_2'\), \(V_2''\).

All this, then, agrees with familiar properties of the octahedral group. But to show that our \(G_{24}\) really is of octahedral type, we again use Dyck's theorem. In \(G_{24}\) there are eight substitutions of period three, which of course are already contained in \(G_{12}\). If we compose them with the one operation \(V_4\), we get eight distinct operations belonging to \(G_{24}\) but not already to \(G_{12}\); so at least two of them must have period two. Suppose, for example, that \(V_3'V_4\equiv V_2'''\) has this period. Then conversely in \(V_4V_2'''\) we have a substitution of period three. Now, as is very easy to show, \(V_4\) and \(V_2'''\) are generators of our \(G_{24}\). But since they satisfy the conditions
\[V_4^4\equiv 1, \quad V_2'''^2\equiv 1, \quad (V_4V_2''')^3\equiv 1, \Mod{q},\]
we do indeed have an octahedral group in \(G_{24}\).

Now we need only recall the familiar fact that the octahedral group, like the tetrahedral group, contains only \emph{one} normal four-group, and the preceding section at once gives us the result: \emph{For prime levels \(q\)} \NFolio{I}{478}\emph{of the form \(q=8h\pm 3\), \(G_{\frac{q(q^2-1)}{2}}\) contains in all \(\frac{q(q^2-1)}{24}\) conjugate subgroups \(G_{12}\) of tetrahedral type. For prime levels \(q\) of the form \(q=8h\pm 1\), there are in \(G_{\frac{q(q^2-1)}{2}}\) two systems that are not conjugate to each other, each consisting of \(\frac{q(q^2-1)}{48}\) conjugate octahedral groups \(G_{24}\).} But every octahedral group contains a normal tetrahedral group, so we have in addition: \emph{For \(q=8h\pm 1\) there are in \(G_{\frac{q(q^2-1)}{2}}\) two systems of \(\frac{q(q^2-1)}{48}\) tetrahedral groups \(G_{12}\) each.} From the relevant theorems of the preceding section it is also easy to draw these further conclusions: \emph{When \(q=8h+1\), the \(G_{24}\) can be extended by operations of the second kind of \(\overline{G}_{q(q^2-1)}\). In the latter group we then have two systems of \(\frac{q(q^2-1)}{48}\) conjugate \(\overline{G}_{48}\) each, but the two systems are not conjugate even within \(\overline{G}_{q(q^2-1)}\). By contrast, for \(q=8h-1\) the two sets of \(\frac{q(q^2-1)}{48}\) octahedral groups \(G_{24}\) are \Sp{all} conjugate to one another within \(\overline{G}_{q(q^2-1)}\) and accordingly do \Sp{not} admit extension by operations of the second kind of \(\overline{G}_{q(q^2-1)}\). These last theorems carry over directly to the \(G_{12}\) contained in the \(G_{24}\).}~---

Up to now we have gone in each case from a group to the group in which it is normal. Notice now that this way of reasoning can lead us to no further subgroups of \(G_{\frac{q(q^2-1)}{2}}\): the half-metacyclic \(G_{\frac{q(q-1)}{2}}\), the dihedral groups \(G_{q\pm 1}\), and finally the octahedral groups \(G_{24}\) just found, or the tetrahedral groups \(G_{12}\) (for \(q=8h\pm 3\)), are all permutable only with their own substitutions. Nor can there be any more subgroups in \(G_{\frac{q(q^2-1)}{2}}\) of the types we have just listed. For every dihedral group contains a normal cyclic group, and we have used all the latter to construct dihedral groups; an octahedral group contains a normal four-group, and again all these \(G_4\) have been used, and so on. If under these circumstances there are to be any further subgroups in \(G_{\frac{q(q^2-1)}{2}}\), they must be of such a kind \NFolio{I}{479}that they contain no normal subgroup of any of the types we have met so far. Of the groups we know from before, the icosahedral group meets this requirement, and indeed we shall now see that in certain cases \(G_{\frac{q(q^2-1)}{2}}\) contains subgroups \(G_{60}\) of icosahedral type.

\SecHead{\SecMark{1-2-9-s10}{§ 10. Construction and enumeration of the subgroups of icosahedral type contained in Gq(q²-1)2}}{§ 10.}{Construction and enumeration of the subgroups of icosahedral type contained in \(G_{\frac{q(q^2-1)}{2}}\).}
If \(G_{\frac{q(q^2-1)}{2}}\) is to contain a subgroup of icosahedral type, its order \(\frac{q(q^2-1)}{2}\) must be divisible by 60. So in any case what follows applies only to primes \(q\) of the form \(q=10h\pm 1\). In both cases Dyck's theorem does indeed give the existence of icosahedral groups \(G_{60}\). Take \(q=10h+1\) first. In the \(G_{\frac{q-1}{2}}\) generated by \(v(\omega)\equiv\frac{a\omega}{a^{-1}}\) there are four operations of period five, one of which we shall denote by \(V_5(\omega)\equiv\frac{a^\sigma\omega}{a^{-\sigma}}\). We compose this with the operation \(V_2(\omega)\equiv\frac{\alpha\omega+\beta}{\gamma\omega-\alpha}\) of period two, chosen so that
\[V_5V_2(\omega)\equiv\frac{a^\sigma\alpha\omega+a^\sigma\beta}{a^{-\sigma}\gamma\omega-a^{-\sigma}\alpha}, \Mod{q}\]
has period three. To this end, fixing the sign of \(\alpha\), \(\beta\), \(\gamma\), set
\[\alpha(a^\sigma-a^{-\sigma})\equiv 1, \quad -\beta\gamma(a^\sigma-a^{-\sigma})^2\equiv a^{2\sigma}-1+a^{-2\sigma}, \Mod{q}.\]
We point out explicitly here that the right side of the last congruence cannot be divisible by \(q\), given what \(a^\sigma\) stands for in this case. The requirement on \(V_2\) plainly gives \(\alpha\) one definite value, while the product \(\beta\gamma\) need only be congruent modulo \(q\) to a certain nonzero number. Accordingly there are \((q-1)\) distinct \(V_2\) of the required kind. Taking into account that in the present case \(G_{\frac{q(q^2-1)}{2}}\) contains \(2q(q+1)\) operations of period five, we record our first result: \emph{For \(q=10h+1\) there are} \NFolio{I}{480}\emph{in \(G_{\frac{q(q^2-1)}{2}}\) a total of \(2q(q^2-1)\) pairs of operations \(V_5\), \(V_2\) for which the condition}
\[V_5^5\equiv 1, \quad V_2^2\equiv 1, \quad (V_5V_2)^3\equiv 1, \Mod{q}\tag{1}\]
\emph{holds.}

Exactly the same theorem holds for \(q=10h-1\) as well. Here we must write
\[V_5(\xi)\equiv\frac{j^\tau\xi}{j^{-\tau}}, \quad V_2(\xi)\equiv\frac{\mathsf{A}\xi+\mathsf{B}}{\overline{\mathsf{B}}\xi-\mathsf{A}},\]
and we then meet the requirement \((V_5V_2)^3\equiv 1\) by taking values of \(\mathsf{A}\), \(\mathsf{B}\) that satisfy the conditions
\[\mathsf{A}(j^\tau-j^{-\tau})\equiv 1, \quad \mathsf{B}\overline{\mathsf{B}}\equiv\mathsf{B}^{q+1}\equiv-(\mathsf{A}^2+1), \Mod{q}.\]
Here again \(\mathsf{A}\) is uniquely determined and, as we can see, is indeed a “purely imaginary number.” Here too, since \(j^\tau\) is a number belonging to exponent 5 or 10, \((\mathsf{A}^2+1)\) is necessarily relatively prime to \(q\). Furthermore, the congruence \(\mathsf{B}^{q+1}\equiv-(\mathsf{A}^2+1)\) has exactly \((q+1)\) incongruent roots in all. For if \(\mathsf{B}_0\) satisfies it, so do \(\mathsf{B}_0,\penalty300  \mathsf{B}_0j,\penalty300  \mathsf{B}_0j^2,\penalty300  \cdots,\penalty300  \mathsf{B}_0j^q\). Moreover, any further root \(\mathsf{B}_0'\) must give, in \(\frac{\mathsf{B}_0'}{\mathsf{B}_0}\), a root of the congruence \(\left(\frac{\mathsf{B}_0'}{\mathsf{B}_0}\right)^{q+1}\equiv 1\), so \(\mathsf{B}_0'\) must have the form \(\mathsf{B}_0j^\nu\)\Fn{To see that at least one root \(\mathsf{B}_0\) actually occurs, raise all \((q^2-1)\) incongruent nonzero complex numbers \((m+n\varepsilon)\) to the \((q+1)\)th power. We get nothing but real numbers, none more than \((q+1)\) times. But since there are only \((q-1)\) incongruent real numbers modulo \(q\) that are not divisible by \(q\), \emph{each} of these actually occurs as the \((q+1)\)th power of some complex numbers.}. Thus for the chosen operation \(V_5\) there are now \((q+1)\) operations \(V_2\) in all that meet our requirement. But in the present case there are \(2q(q-1)\) distinct \(V_5\) in \(G_{\frac{q(q^2-1)}{2}}\), \emph{so for \(q=10h-1\) too we really do have a total of \(2q(q^2-1)\) pairs of substitutions \(V_5\), \(V_2\) satisfying condition} (1)\emph{.}

These \(2q(q^2-1)\) pairs of substitutions now generate just as many \(G_{60}\) of icosahedral type\Fn{One might perhaps still ask for proof that there are no further relations between \(V_5\), \(V_2\) apart from (1). If there were, perhaps not \(G_{60}\) itself but only a subgroup of it would be generated. Clearly such a subgroup could only be of order 30, but as we know there is no \(G_{30}\) in the icosahedral group \(G_{60}\).}, and in this way we certainly get \NFolio{I}{481}all the icosahedral groups contained in \(G_{\frac{q(q^2-1)}{2}}\). But they are by no means all distinct, and to count the distinct \(G_{60}\) of this kind we first have to find out how many such pairs \(V_5\), \(V_2\) belonging to an individual icosahedral group can generate it. Consider the \(G_{60}\) of substitutions incongruent modulo 5, which is of course of icosahedral type. Then, for example,
\[S^\nu(\omega)\equiv\omega+\nu, \Mod{5}\]
with \(\nu\) relatively prime to 5 is one of its \(V_5\). It is very easy to calculate that precisely the five operations
\[V_2(\omega)\equiv\frac{\alpha\omega-(\alpha^2+1)\nu}{\nu^{-1}\omega-\alpha}, \Mod{5},\]
with \(\alpha\) left arbitrary, satisfy the condition \((V_5V_2)^3\equiv 1\). But there are 24 operations of period five in \(G_{60}\), so in this group we can find a total of \(24\cdot 5=120\) pairs \(V_5\), \(V_2\) that satisfy \((V_5V_2)^3\equiv 1\). Since we constructed each \(G_{60}\) 120 times above, we arrive at the result: \emph{In \(G_{\frac{q(q^2-1)}{2}}\), provided \(q=10h\pm 1\), there are in all \(\frac{q(q^2-1)}{60}\) subgroups \(G_{60}\) of icosahedral type.}

We shall now easily decide whether these \(\frac{q(q^2-1)}{60}\) subgroups \(G_{60}\) are all conjugate to one another or split into several systems of conjugate \(G_{60}\). In any case each \(G_{60}\) is permutable with \(60\cdot\nu\) operations of \(G_{\frac{q(q^2-1)}{2}}\), where \(\nu\) is an \emph{integer} whose exact value we do not yet know. This \(G_{60}\) is thus one of \(\frac{q(q^2-1)}{120\cdot\nu}\) conjugate subgroups, which already shows that the \(\frac{q(q^2-1)}{60}\) icosahedral groups cannot all be conjugate within the whole group.

First suppose \(q=8h'\pm 3\), and note that every \(G_{60}\) has five tetrahedral groups \(G_{12}\). In the \(\frac{q(q^2-1)}{120\cdot\nu}\) \(G_{60}\) we thus get a total of \(\frac{5q(q^2-1)}{120\cdot\nu}\) such \(G_{12}\). Since each of them occurs in \(\mu\) distinct \(G_{60}\), there are in all \(\frac{5q(q^2-1)}{120\mu\nu}\) conjugate \(G_{12}\). By \Go{en-1-2-9-s9}{§ 9}, however, this number is equal to \(\frac{q(q^2-1)}{24}\), so that \(\mu\nu=1\) and hence \(\mu=\nu=1\). Hence the theorem: \NFolio{I}{482}\emph{For \(q=10h\pm 1=8h'\pm 3\) there are in \(G_{\frac{q(q^2-1)}{2}}\) altogether two systems that are not conjugate to each other, each consisting of \(\frac{q(q^2-1)}{120}\) conjugate subgroups \(G_{60}\) of icosahedral type. Each tetrahedral group \(G_{12}\) then belongs to two subgroups \(G_{60}\), one from the first system and one from the second.}

When \(q=8h\pm 1\), we had two systems of \(\frac{q(q^2-1)}{48}\) conjugate \(G_{12}\) each. Keeping the meanings just given to \(\mu\) and \(\nu\), we can see at once that \(\mu\nu=2\), leaving two possibilities: \(\mu=2\), \(\nu=1\) or \(\mu=1\), \(\nu=2\). To decide between them without a lengthy discussion, we appeal to the theorem to be proved in \Go{en-1-2-9-s12}{§ 12}: in \(G_{\frac{q(q^2-1)}{2}}\) there is no \(G_{120}\), or any group of still higher order, in which one of our \(G_{60}\) is normal. It follows at once that \(\mu=2\), \(\nu=1\) is the case, and so we have: \emph{For \(q=10h\pm 1=8h'\pm 1\) too there are in \(G_{\frac{q(q^2-1)}{2}}\) two systems that are not conjugate to each other, each consisting of \(\frac{q(q^2-1)}{120}\) conjugate subgroups \(G_{60}\) of icosahedral type. Each \(G_{12}\) now always belongs to two conjugate \(G_{60}\)}\Fn{In passing, let us mention here another interesting way to write down the operations of an individual \(G_{60}\) directly. In “Ikos.” p. 41 the 120 homogeneous icosahedral substitutions are written so that their coefficients are rational in the 5\textsuperscript{th} roots of unity and, in addition, give a determinant of 1. Now replace the primitive 5\textsuperscript{th} root of unity \(\varepsilon\) by an integer belonging to exponent 5 modulo \(q\) (which, incidentally, is real or imaginary according as \(q=10h+1\) or \(10h-1\)). If we then pass to inhomogeneous notation, we have actually written down 60 operations of \(G_{\frac{q(q^2-1)}{2}}\) that form an icosahedral group. The same procedure can be used for the tetrahedral and octahedral groups too; see Mr. Gierster, l. c., for all the details.}.

We could now go on to ask whether the two systems of \(G_{60}\) found for \(q=10h\pm 1\) become conjugate within \(\overline{G}_{q(q^2-1)}\) or not. In the latter case we would have extended \(\overline{G}_{120}\) in \(\overline{G}_{q(q^2-1)}\), but not in the former. Now one immediately sees that such \(\overline{G}_{120}\) exist when \(q=4h'+1\). For there is then a distinguished operation \(\overline{V}\) of period two in the whole of \(\overline{G}_{q(q^2-1)}\) which, combined with any \(G_{60}\), clearly gives an extended \(\overline{G}_{120}\), and in fact \NFolio{I}{483}one of the type of the extended icosahedral group (cf. “Ikos.” p. 23). \emph{For \(q=4h'+1\) the two systems of \(G_{60}\) are therefore \Sp{not} conjugate within the extended group \(\overline{G}_{q(q^2-1)}\) either.} When \(q=4h'-1\), \(\overline{G}_{q(q^2-1)}\) can in any case contain no \(\overline{G}_{120}\) of the type of the extended icosahedral group found for \(q=4h'+1\). For in such a \(\overline{G}_{120}\) there is always a distinguished \(\overline{V}\) of period two (cf. \Go{en-f-I-447}{p. 447}), and as we know there is in this case no \(\overline{V}\) of this period in \(\overline{G}_{q(q^2-1)}\) that commutes with the 60 operations of a \(G_{60}\). But we cannot rule out from the start that an individual \(G_{60}\) might extend to a \(\overline{G}_{120}\) of another type. Since we would have to go a little further to answer the question fully, at least when \(q=8h'+3\), let us just say for now that in the case \(q=11\), which will chiefly concern us later, the two systems that occur, of 11 \(G_{60}\) each, do in fact become conjugate within the whole extended group. We shall prove this directly later.

\SecHead{\SecMark{1-2-9-s11}{§ 11. General conditions on the order of a subgroup of Gq(q²-1)2}}{§ 11.}{General conditions on the order of a subgroup of \(G_{\frac{q(q^2-1)}{2}}\).}
In the end, there is just one task left here for our \(G_{\frac{q(q^2-1)}{2}}\): to show that it contains no subgroups beyond those we have now listed. Our proof rests on a line of reasoning first taken by Camille Jordan\Fn{C. Jordan, \emph{Mémoire sur les équations différentielles linéaires à intégrale algébrique}, Crelle's Journ. vol. 84 (1878).} in a similar but still more general problem, and then worked out by Mr. Gierster\Fn{In the paper so often cited, in vol. 18 of Math. Ann., p. 358.} for our particular problem.

Let \(G_Q\) be any subgroup of \(G_{\frac{q(q^2-1)}{2}}\). Our first task is to find some conditions on \(Q\). To begin with, recall that above (\Go{en-f-I-459}{p. 459}) we found \emph{all} subgroups that contain subgroups \(G_q\). We therefore need not consider these again here and \emph{can thus assume that \(Q\) is a divisor of \(\frac{q^2-1}{2}\).}

\NFolio{I}{484}Now let \(G_{\pi_1}\) be a first “largest” cyclic subgroup of \(G_Q\). By what we have just said, \(\pi_1\) is then a number of the form \(\frac{q\pm 1}{2\tau}\). We call \(G_{\pi_1}\) a largest cyclic subgroup of \(G_Q\) in the sense that there is no larger cyclic subgroup \(G_{\nu\pi_1}\) in \(G_Q\) containing \(G_{\pi_1}\). With this stipulation, none of the operations of the cyclic \(G_{\frac{q\pm 1}{2}}\) containing \(G_{\pi_1}\) can belong to \(G_Q\) except the operations of \(G_{\pi_1}\) itself. In these circumstances \(G_{\pi_1}\) is permutable “within \(G_Q\)” either only with its own \(\pi_1\) operations or with a further \(\pi_1\) as well. The latter is the case if \(G_Q\) contains operations\Fn{We continue here, too, to indicate the period of each operation by its subscript.} \(V_2\) that transform each operation of \(G_{\pi_1}\) into its inverse. It is easy to see that the number of these \(V_2\), if there are any at all in \(G_Q\), must likewise be \(\pi_1\). \emph{So if we let \(\sigma_1\) stand for either \(1\) or \(2\)}, we have as our first result that there are in \(G_Q\) altogether \(\frac{Q}{\sigma_1\pi_1}\) cyclic subgroups of order \(\pi_1\) conjugate to \(G_{\pi_1}\), all of which, like \(G_{\pi_1}\) itself, are clearly largest cyclic subgroups of \(G_Q\). Since no two of them can have any operation other than the identity in common, the \(\frac{Q}{\sigma_1\pi_1}\) groups just found contain in all
\[\frac{(\pi_1-1)Q}{\sigma_1\pi_1}\]
distinct operations.

Either these substitutions together with the identity now make up the whole of \(G_Q\), or there are still other operations in the group. In the latter case we can pick out a second cyclic subgroup \(G_{\pi_2}\) of \(G_Q\), also largest in the same sense, which then cannot have any operation except the identity in common with any of the preceding \(G_{\pi_1}\). Reasoning just as we did a moment ago about the subgroups conjugate to \(G_{\pi_2}\) within \(G_Q\), we find in all
\[\frac{(\pi_2-1)Q}{\sigma_2\pi_2}\]
new operations in \(G_Q\).

Continuing in this way, we can finally arrange all the operations of \(G_Q\) into \(\nu\) distinct systems, each consisting of conjugate largest \NFolio{I}{485}cyclic subgroups. Each of these systems gives, always leaving out the identity,
\[\frac{(\pi_i-1)Q}{\sigma_i\pi_i},\quad (i=1, 2, \cdots, \nu)\]
distinct operations of \(G_Q\), none of which can belong to two different systems at once. So if we add all these counts together and include the identity, we must get back the number \(Q\) of all the operations of \(G_Q\). \emph{The numbers in question therefore satisfy the identity:}
\[Q=1+\sum_{i=1}^{\nu}\frac{(\pi_i-1)Q}{\sigma_i\pi_i}.\tag{1}\]

Let us add a couple of further conditions on \(Q\). First, of course,
\[Q\geqq\sigma_i\pi_i\tag{2}\]
for all the values of \(i\) in question. Second, suppose that \(G_Q\) contains two nonconjugate cyclic subgroups \(G_{\pi_i}\), \(G_{\pi_\varkappa}\) of \emph{odd} orders \(\pi_i\), \(\pi_\varkappa\), and call their generators \(V_{\pi_i}\) and \(V_{\pi_\varkappa}\), respectively. Then in the two rows
\[\begin{aligned} &G_{\pi_i},\quad V_{\pi_\varkappa}^{-1}G_{\pi_i}V_{\pi_\varkappa},\quad V_{\pi_\varkappa}^{-2}G_{\pi_i}V_{\pi_\varkappa}^{2},\quad \cdots,\quad V_{\pi_\varkappa}^{-\pi_\varkappa+1}G_{\pi_i}V_{\pi_\varkappa}^{\pi_\varkappa-1},\\ &G_{\pi_\varkappa},\quad V_{\pi_i}^{-1}G_{\pi_\varkappa}V_{\pi_i},\quad V_{\pi_i}^{-2}G_{\pi_\varkappa}V_{\pi_i}^{2},\quad \cdots,\quad V_{\pi_i}^{-\pi_i+1}G_{\pi_\varkappa}V_{\pi_i}^{\pi_i-1}\end{aligned}\]
we have \((\pi_i+\pi_\varkappa)\) cyclic subgroups of \(G_Q\), which are very easily seen to be all distinct. The groups in the first row give a total of \(\pi_\varkappa(\pi_i-1)\) operations of \(G_Q\) other than the identity, and those in the second row give \(\pi_i(\pi_\varkappa-1)\) such operations. This gives a further condition on \(Q\):
\[Q\geqq 2\pi_i\pi_\varkappa-\pi_i-\pi_\varkappa+1.\tag{3}\]

\SecHead{\SecMark{1-2-9-s12}{§ 12. Proof that the given decomposition of Gq(q²-1)2 is complete}}{§ 12.}{Proof that the given decomposition of \(G_{\frac{q(q^2-1)}{2}}\) is complete.}
Let us now discuss the most important of the conditions we set up for \(Q\), namely equation (1) \Go{en-1-2-9-s11}{§ 11}, which, solved for \(Q\), reads
\[Q=\frac{1}{1-\sum_{i=1}^{\nu}\frac{\pi_i-1}{\sigma_i\pi_i}}.\tag{1}\]
\NFolio{I}{486}Since \(\sigma_i\) can only ever be one of the numbers 1, 2, the smallest value any term \(\frac{\pi_i-1}{\sigma_i\pi_i}\) in the sum in the denominator on the right side of (1) can have is clearly \(\frac{1}{4}\). But since the number \(Q\) is positive, this sum can have at most three terms. If we go through equation (1) in these three cases \(\nu=1, 2, 3\) in turn, we find that in each case it has only a very limited number of solutions in integers \(Q\), \(\pi_i\), \(\sigma_i\). Here is the full list:
\[\begin{gathered} \nu=1,\quad \sigma_1=1;\quad \pi_1=\pi_1,\quad Q=\pi_1,\\ \nu=2\left\{\begin{array}{llll} \sigma_1=\sigma_2=2; & \pi_1=\pi_1, & \pi_2=\pi_2; & Q=\frac{2\pi_1\pi_2}{\pi_1+\pi_2},\\ \sigma_1=2, \sigma_2=1; & \pi_1=\pi_1, & \pi_2=2; & Q=2\pi_1,\\ \sigma_1=1, \sigma_2=2; & \pi_1=3, & \pi_2=2; & Q=12, \end{array}\right.\\ \nu=3\left\{\begin{array}{lllll} \sigma_1=\sigma_2=\sigma_3=2; & \pi_1=\pi_1, & \pi_2=2, & \pi_3=2; & Q=2\pi_1,\\ \sigma_1=\sigma_2=\sigma_3=2; & \pi_1=3, & \pi_2=3, & \pi_3=2; & Q=12,\\ \sigma_1=\sigma_2=\sigma_3=2; & \pi_1=4, & \pi_2=3, & \pi_3=2; & Q=24,\\ \sigma_1=\sigma_2=\sigma_3=2; & \pi_1=5, & \pi_2=3, & \pi_3=2; & Q=60. \end{array}\right. \end{gathered}\]
The first solution with \(\nu=2\) violates condition (2) \Go{en-1-2-9-s11}{§ 11}, and the second with \(\nu=3\) violates (3) \Go{en-1-2-9-s11}{§ 11}. Discarding these leaves the following:
\[\nu=1,\quad \sigma_1=1,\quad \pi_1=\pi_1,\quad Q=\pi_1,\tag{2}\]
\[\left\{\begin{array}{lllll} \nu=2; & \sigma_1=2,\quad \sigma_2=1; & \pi_1=\pi_1, & \pi_2=2; & Q=2\pi_1,\\ \nu=3; & \sigma_1=\sigma_2=\sigma_3=2; & \pi_1=\pi_1, & \pi_2=\pi_3=2; & Q=2\pi_1, \end{array}\right.\tag{3}\]
\[\nu=2;\quad \sigma_1=1,\quad \sigma_2=2;\quad \pi_1=3,\quad \pi_2=2;\quad Q=12,\tag{4}\]
\[\nu=3;\quad \sigma_1=\sigma_2=\sigma_3=2;\quad \pi_1=4,\quad \pi_2=3,\quad \pi_3=2;\quad Q=24,\tag{5}\]
\[\nu=3;\quad \sigma_1=\sigma_2=\sigma_3=2;\quad \pi_1=5,\quad \pi_2=3,\quad \pi_3=2;\quad Q=60.\tag{6}\]

It is very easy to see how the subgroups of \(G_{\frac{q(q^2-1)}{2}}\) that we found in the last two chapters fit into this scheme. But every \(G_Q\) satisfying conditions (2) through (6) does indeed appear among the subgroups we constructed above, as we shall now show in detail.

Cases (2) and (3) offer not the slightest difficulty. Here we are plainly dealing with cyclic groups, dihedral groups, and four-groups, \NFolio{I}{487}and as we know there are no further subgroups of these kinds in \(G_{\frac{q(q^2-1)}{2}}\) beyond those given above. Cases (4) and (5) are easily settled too. A subgroup satisfying these conditions is of tetrahedral or octahedral type, respectively, and we found all the subgroups of both types above. Indeed, it is easy to show that a \(G_{12}\) belonging under (4), as well as a \(G_{24}\) belonging under (5), contains a normal four-group. This establishes what we have just said about the types of \(G_{12}\) and \(G_{24}\). In fact, in a \(G_{12}\), each \(V_2\) commutes with 2 other \(V_2\) because \(\sigma_2=2\). But as there are only three \(V_2\) in all in \(G_{12}\), these together with the identity must form a four-group normal in \(G_{12}\). For \(G_{24}\), notice first that it contains three conjugate cyclic \(G_4\) whose generators we call \(V_4\), \(V_4'\), \(V_4''\). If we transform these three cyclic \(G_4\) by any one of the three substitutions just written down, one \(G_4\) is transformed into itself; the other two are either transformed into themselves as well or are interchanged. In either case, however, \(V_4^2\) clearly transforms each \(G_4\) into itself, and the same is true of \(V_4'^2\), \(V_4''^2\). Thus the three conjugate \(V_2\) contained in the \(G_4\) commute with each other and so form a four-group normal in \(G_{24}\).

That leaves only case (6) to consider. A \(G_{60}\) in this case contains in all 6 \(G_5\), 10 \(G_3\), and 15 \(G_2\) as cyclic subgroups. And since
\[\sigma_1=\sigma_2=\sigma_3=2,\]
it also contains 6 \(G_{10}\) and 10 \(G_6\) of dihedral type, as well as 5 conjugate four-groups \(G_4\), whose number, for the reason we know, is one-third of the number of \(G_2\). As one of 5 conjugate groups, each \(G_4\) is then normal in a \(G_{12}\) of tetrahedral type, which gives five conjugate \(G_{12}\) of that type in \(G_{60}\). All this agrees, as is well known, with the structure of the icosahedral group. But to show that we really have such a group here, we use Dyck's theorem several times in the following argument: Take one of the \(V_3\) contained in \(G_{60}\) and compose it in turn with the 15 \(V_2\) to form \(V_3V_2\). If \(V_3V_2=V_2'\), then \(V_3\) and \(V_2\) generate a dihedral group \(G_6\). In fact, \(V_3\) belongs to \emph{one} such \(G_6\), so there are three substitutions \(V_2\) for which \(V_3V_2\) is again a substitution of period two. If \(V_3V_2=V_3'\), then \(V_3\) \NFolio{I}{488}and \(V_2\) generate a tetrahedral group. Since, as an easy count shows, \(V_3\) belongs to only two such \(G_{12}\), there are six operations \(V_2\) in \(G_{60}\) satisfying the condition \((V_3V_2)^3\equiv 1\). Any of the 6 remaining \(V_2\) now gives \(V_3V_2=V_5\), which we immediately rewrite as \(V_5V_2=V_3\). Here \(V_5\) and \(V_2\) generate an icosahedral group, which must be the \(G_{60}\) we started with. Thus every subgroup satisfying conditions (6) is of icosahedral type, and we found all the subgroups of this type in \Go{en-1-2-9-s10}{§ 10}.

This does indeed complete the proof \emph{that the decomposition of \(G_{\frac{q(q^2-1)}{2}}\) we developed above was exhaustive.}

\SecHead{\SecMark{1-2-9-s13}{§ 13. Simplicity of Gq(q²-1)2. Galois's theorem. Concluding remarks}}{§ 13.}{Simplicity of \(G_{\frac{q(q^2-1)}{2}}\). Galois's theorem. Concluding remarks.}
As we look back once more at the close of the chapter over what we have done, we should above all state explicitly the important theorem that \(G_{\frac{q(q^2-1)}{2}}\) contains no normal subgroup, apart from the two trivial cases in which such a group either contains only the identity or coincides with \(G_{\frac{q(q^2-1)}{2}}\) itself. \emph{So in \(G_{\frac{q(q^2-1)}{2}}\) we have a \Sp{simple} group}; or, as we can also put it: \emph{There is only one normal congruence group of prime level \(q\), namely the principal congruence group \(\Gamma_{\frac{q(q^2-1)}{2}}\).}

Since in stating this last theorem we have already returned to the congruence groups of level \(q\) themselves, we might now go back to them more generally. We would then assign to each system of conjugate subgroups \(G_Q\) of \(G_{\frac{q(q^2-1)}{2}}\) a system of just as many conjugate congruence groups \(\Gamma_{\frac{q(q^2-1)}{2Q}}\) of level \(q\) and index \(\frac{q(q^2-1)}{2Q}\). For each such system we would have to pick out fundamental polygons \(F_{\frac{q(q^2-1)}{2Q}}\) in the \(\omega\) half-plane, each of which represents, as we shall say, “a \(Q\)th part” of the polygon \(F_{\frac{q(q^2-1)}{2}}\). We \NFolio{I}{489}would have to determine the genera \(p\) of these subgroups, and so on. But it is neither interesting nor necessary for our later investigations to carry out these tasks in full here. We prefer to leave it to what follows to show which of the congruence groups of level \(q\) seem particularly worth studying in detail, and for those in particular we shall then easily be able to settle the questions just described.

That decision need not stop us from asking at least this much here: Which congruence groups of level \(q\) are of “smallest index”? They will clearly correspond to the subgroups of largest order in \(G_{\frac{q(q^2-1)}{2}}\). Now the orders of the subgroups of \(G_{\frac{q(q^2-1)}{2}}\) that are not contained in any larger subgroup other than the whole group \(G_{\frac{q(q^2-1)}{2}}\) itself were as follows:
\[\frac{q(q-1)}{2},\quad (q-1),\quad (q+1),\quad 12,\quad 24,\quad 60.\tag{1}\]
Of course, the order 12 comes into consideration only for levels of the form \(q=8h\pm 3\) that are not at the same time of the form \(10h'\pm 1\), likewise the order 24 only for \(q=8h\pm 1\), and 60 only for \(q=10h\pm 1\). Since we are assuming \(q\geqq 5\), we always have \(\frac{q(q-1)}{2}>q+1>q-1\), so we need only compare \(\frac{q(q-1)}{2}\) with the last three numbers in (1). In fact, \(\frac{q(q-1)}{2}\leqq 12\) holds for \(q=5\), \(\frac{q(q-1)}{2}\leqq 24\) for \(q=7\), the only case that comes into consideration here, and similarly \(\frac{q(q-1)}{2}\leqq 60\) only for \(q=11\). Beyond these cases, however, \(\frac{q(q-1)}{2}\) is always greater than the other numbers listed in (1). We have thus arrived at an interesting theorem with far-reaching consequences: \emph{The \((q+1)\) conjugate congruence groups \(\Gamma_{q+1}\) of level \(q\) and index \((q+1)\), corresponding to the half-metacyclic \(G_{\frac{q(q-1)}{2}}\), are the congruence groups of lowest index in the general case of prime level \(q\). The only exceptions occur for \(q=5, 7, 11\), where, corresponding respectively to \(G_{12}\), \(G_{24}\), and \(G_{60}\), we have one system for \(q=5\), but two systems each for \(q=7\) and \(11\), with \(q\) conjugate \(\Gamma_q\) of index \(q\) in each system.}

\NFolio{I}{490}Galois\Fn{Cf. Galois's letter to his friend Auguste Chevalier, published in the Revue encyclopédique in 1832 and later together with Galois's collected works in Liouville's Journal vol. 11 (1846). The latter have recently appeared in a German edition by H. Maser (Berlin, 1889).} already recognized that \(q=5, 7, 11\), and only these, are exceptions to the general rule. So from now on let us refer to the theorem we have just stated simply as \Sp{Galois's theorem}\Fn{The first proof of Galois's theorem is probably due to Betti, \emph{Sopra l'abbassamento delle equazioni modulari delle funzioni ellittiche}, in Tortolini's Annali di scienze matematiche etc. vol. 4 (1853). See also Klein's paper, cited several times already, \emph{Über die Erniedrigung der Modulargleichungen}, Math. Ann. vol. 14, which gives numerous further references.}. Galois, though, still states the theorem in isolation, and it is Mr. Gierster who deserves the credit for putting the exceptional character of the three cases \(q=5, 7, 11\) in its proper perspective. For example, having found the \(G_{60}\) in \(G_{\frac{q(q^2-1)}{2}}\) for \(q=10h\pm 1\), we would state Galois's theorem specifically for \(q=10h\pm 1\) as follows: \emph{For all prime levels of the indicated form there are two systems, each consisting of \(\frac{q(q^2-1)}{120}\) conjugate congruence groups \(\Gamma_{\frac{q(q^2-1)}{120}}\) of index \(\frac{q(q^2-1)}{120}\), so that for \(q=11\) they give two sets of \(11\) conjugate \(\Gamma_{11}\).} Corresponding theorems can be stated at once starting from the \(G_{12}\) and \(G_{24}\).

\ShortRule
As we now bring the second part as a whole to a close, let us say once more in a few words how far we have come in solving our fundamental group-theoretic problem. After the general geometric introduction (ch. 1, 2) and the number-theoretic study based on it of the cyclic subgroups of the modular group (ch. 3), came the theoretical solution of our problem in the form of a general exposition of the theory of subgroups (in particular those of finite index) on a geometric basis (ch. 5, 6). We then carried those general ideas through to complete studies of particular cases by examining the congruence groups in detail, especially those of prime level, partly on a geometric basis (ch. 6) and partly on an essentially arithmetic one (ch. 7, 8, 9).

\NFolio{I}{491}The treatment of the fundamental problem in function theory that we are now about to undertake will follow exactly the same course. From the outset we shall restrict ourselves to subgroups of finite index (because for the higher subgroups, those of infinite index, the necessary tools from function theory are not yet available). We shall first outline, on a geometric basis, a general account of how to solve the function-theoretic problem; then we shall work out the general approach in detail for the congruence groups. The plan can be carried out directly, to be sure, only at low levels, so in the next part we shall not go beyond these.

\clearpage
\Drop{\Here-1-3-0}{2}{III. Treatment of the fundamental problem in function theory}
\UnitStart{1-3-1}{3}{III, 1. Foundations of Riemann's theory of algebraic functions and their integrals}{4}
\NFolio{I}{492}\PartHead{Part III.}{Treatment of the fundamental problem in function theory.}
\ChapNo{Chapter 1.}\ChapTitle{Foundations of Riemann's theory of algebraic functions and their integrals.}
The second problem that had to be solved in order to carry out the fundamental task formulated on \Go{en-f-I-137}{p. 137} ff. was the one we called “function-theoretic” on \Go{en-f-I-141}{p. 141}. As we explained in detail then, its aim was \emph{to set up and study the elliptic modular functions that belong to the particular subgroup \(\Gamma_\mu\) of the modular group \(\Gamma\) under consideration in \Sp{this} sense: they are invariant under transformations of their argument \(\omega\) by the substitutions of \(\Gamma_\mu\), but under no other transformations.}

For the solution of this problem, the theory of fundamental polygons \(F_\mu\) developed in the preceding part is of the greatest importance. For, as we already indicated above (\Go{en-f-I-142}{p. 142}), we can link the geometric points of view and procedures that Riemann introduced into the theory of algebraic functions directly to the fundamental polygons. Before we show this in detail, we will need to take up Riemann's theory on its own in a short excursion (chs. 1 and 2 of the present part). We do not intend to be exhaustive, but will carry our excursion only as far as seems necessary in view of the use we will make of it later and of the other literature available to us\Fn{The two original papers by Riemann that concern us here are: \emph{Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse} (doctoral dissertation, Göttingen, 1851), \emph{Theorie der Abel'schen} \emph{Functionen} (Crelle's Journal, vol. 54, 1857). Of the many expositions by other mathematicians that build on these papers, the ones we will cite especially often in what follows are: Neumann, \emph{Vorlesungen über Riemann's Theorie der Abel'schen Integrale} (2\textsuperscript{nd} ed., Leipzig, 1884) and Klein, \emph{Über Riemann's Theorie der algebraischen Functionen und ihrer Integrale} (Leipzig, 1882). In the chapter we are now beginning, we cite the first of these two works simply by giving the author's name and the page number in question.}.

\NFolio{I}{493}\SecHead{\SecMark{1-3-1-s1}{§ 1. The many-sheeted Riemann surface Fₙ over a plane}}{§ 1.}{The many-sheeted Riemann surface \(F_n\) over a plane.}
Already in the first part we had occasion more than once\Fn{In I, 2 \Go{en-1-1-2-s1}{§ 1} (\Go{en-f-I-27}{p. 27}), when introducing the periods of the elliptic integral of the first kind, and in I, 3 \Go{en-1-1-3-s1}{§ 1} (\Go{en-f-I-65}{p. 65}), when replacing certain Riemann surfaces by planes divided into regions.} to work with many-sheeted Riemann surfaces. For what follows, they are the very foundation of our reasoning, so let us first recall briefly a few points that matter in their construction.

Let us take an algebraic function \(w(z)\) of degree \(n\), which we suppose to be defined by the algebraic equation
\[f(w, z)=0,\]
in which \(w\) thus goes up to degree \(n\) and \(z\), say, to degree \(m\). As is well known, to picture how this algebraic function \(w\) behaves, we use the corresponding \(n\)-sheeted Riemann surface over the plane of the complex variable \(z\), a surface we will denote simply by \(F_n\) from now on. The sheets of \(F_n\) are joined, two or more at a time, at certain “branch points.” In any case, the total number of these branch points is finite, for, as is well known, they can occur only at those places \(z\) that satisfy both equations
\[f(w, z)=0,\quad \frac{\partial f(w, z)}{\partial w}=0.\tag{1}\]
By going around the branch points we pass from one sheet into others. The sheets are, in fact, joined in such a way as to show how the \(n\) branches of our function \(w(z)\) are connected\Fn{For an introduction to working with many-sheeted Riemann surfaces, Neumann, chs. 4 and 5, is useful.}.

As to how the \(n\) sheets are connected to one another, there is now an important distinction. Either we can reach all the other sheets from an initial sheet by letting a point \(z\) move continuously along suitable paths, \NFolio{I}{494}or only a limited number of sheets can be reached in this way, say \(n'<n\). In the latter case our \(n\)-sheeted surface splits, since those \(n'\) sheets make up a surface of their own that is not connected to the remaining \((n-n')\) sheets. As is well known, this comes down to saying that the integral rational function \(f(w, z)\) of \(w\) and \(z\) can be written as a product of several functions, likewise integral rational in \(w\) and \(z\). One of the resulting factors goes up to degree \(n'\) in \(w\) and comprises the \(n'\) branches of our algebraic function \(w(z)\) pictured by the \(n'\) sheets of the surface that has split off on its own. Now since this \(n'\)-sheeted surface does not in turn split into separate pieces, that factor \(f'(w, z)\) of degree \(n'\) in \(w\) must be irreducible. From now on we will consider only this irreducible factor, and thus only the algebraic function \(w(z)\) of degree \(n'\) defined by \(f'(w, z)=0\). If we now drop the primes on \(n'\) and \(f'\) again, this amounts to \emph{assuming that the underlying equation \(f(w, z)=0\) is irreducible, so that we are dealing with a Riemann surface \(F_n\) that does not split.}

Next we recall how Riemann surfaces are divided into genera. The surface we took as our starting point above on \Go{en-f-I-27}{p. 27} ff. could be cut open by two suitably chosen cross-cuts to give a “simply connected” surface, that is, one that is itself still connected but is split into separate pieces by any further cross-cut. In just the same way, our \(n\)-sheeted surface \(F_n\), not yet specified any further, can be cut open along an \emph{even} number of cross-cuts, say \(2p\), so that it is itself still connected but any \((2p+1)\)st cross-cut splits it into separate pieces. The number \(p\) that comes to light in this way invariably has the same value, whatever system of cross-cuts we choose\Fn{Cf. Neumann, ch. 7.}; from now on we call it \emph{the genus of the Riemann surface \(F_n\)}. Thus the two-sheeted surface with four branch points (cf. \Go{en-f-I-27}{p. 27}) is one of genus \(p=1\). We also note the important relation between the number of sheets \(n\), the genus \(p\), and the number \(\nu\) of sheets joined at each branch point. It reads:
\[p=-n+1+\sum\frac{\nu-1}{2},\tag{2}\]
\NFolio{I}{495}where the sum is to be taken over all the branch points belonging to the surface \(F_n\)\Fn{Here we recall at once the closed surfaces \(F_\mu\) of the preceding part, which we likewise divided into genera on the principle just used in the text (cf. \Go{en-f-I-330}{p. 330}). The ideas we used then will soon come together with those we are using now.}.

A particularly convenient system of cross-cuts can be made as follows. From an arbitrarily chosen point \(z_0\) on a sheet of our Riemann surface \(F_n\) we draw a first cross-cut that does not cross itself and ends not at \(z_0\) itself but at another point it has already passed through. In \Go{en-fig-1-091}{Fig. 91} it is shown schematically by the line made up of \(c_1\) and the closed curve \(a_1\). This cross-cut is certainly not to divide the surface into separate pieces, so it must be possible to go from one bank of the line \(a_1\) along a closed path that does not cross \(a_1\) to the point opposite it on the other bank. Such a closed path is shown schematically in \Go{en-fig-1-091}{Fig. 91} and marked \(b_1\); we will take it as the second cross-cut of the Riemann surface \(F_n\)\Fn{On a surface \(F_n\) of genus \(p=1\), for example the \(F_2\) with 4 branch points, this cuts the surface into a simply connected surface. Indeed, \Go{en-fig-1-001}{Fig. 1}, \Go{en-f-I-28}{p. 28}, for that \(F_2\) fits the prescription in the text directly, except that our first cross-cut there did not include the segment denoted here by \(c_1\), which in fact does not come into play when \(p=1\).}. If the genus of our surface is \(p>1\), we can draw a second such pair of cross-cuts from \(z_0\) in just the same way. It is shown schematically in \Go{en-fig-1-091}{Fig. 91} by \(c_2\), \(a_2\) on the one hand and \(b_2\) on the other. \emph{In fact, on a surface \(F_n\) of genus \(p\) we can draw a total of \(p\) such pairs of cross-cuts from \(z_0\), and by doing so we have cut \(F_n\) into a simply connected surface.} We will make up the \(i\)th pair of cross-cuts, just like the first two, from three lines \(c_i\), \(a_i\), \(b_i\), and always think of them as being traversed in a given direction, as indicated more precisely in \Go{en-fig-1-091}{Fig. 91}, so that we can speak as needed of a right and a left bank of each of the lines \(c_i\), \(a_i\), \(b_i\). Our figure, which pictures the case \(p=2\), shows at once how \(F_n\) \NFolio{I}{496}of genus \(p\) is given \emph{one} connected boundary curve by the whole set of \(2p\) cross-cuts. In traversing it we pass along both banks of each line \(c_i\), \(a_i\), \(b_i\), the left in the direction of the arrow and the right in the opposite direction. Let us call the \(2p\) cross-cuts just specified \emph{a normal system of cross-cuts of \(F_n\)} from now on.

\Figure{1-091}{Fig.~91.}
Finally, we take a step we have already taken several times, replacing the plane of the complex variable \(z\) by the surface of the sphere that comes from it by stereographic projection. Our plane covered by \(n\) sheets then becomes an “\emph{\(n\)-sheeted Riemann surface \(F_n\) of genus \(p\) over the sphere}.” On this surface the point \(z=\infty\) no longer plays the special role it has when we picture the \(z\)-plane; indeed, singling out \(z=\infty\) in this way is not at all in keeping with the reasoning that follows.

\SecHead{\SecMark{1-3-1-s2}{§ 2. The algebraic functions belonging to the surface Fₙ under consideration}}{§ 2.}{The algebraic functions belonging to the surface \(F_n\) under consideration.}
At each place \(z\) there are \(n\) points lying one over the other on our surface \(F_n\), and we find the values of the function \(w\) at these points by solving the equation \(f(w, z)=0\) after putting in the particular value of \(z\) we have in mind. The \(n\) values of \(w\) that result, and that are distributed among the \(n\) sheets of the surface in a quite definite way, are in general distinct. The only exceptions are these: first, there may be a branch point of \(F_n\) at the chosen place \(z\). If, say, \(\nu\) sheets are joined at this point, the \(\nu\) branches of \(w\) corresponding to these sheets will take the same value at that place \(z\). But secondly we must also allow for the possibility that at \(z\) the same value of \(w\) may occur \emph{on two or more sheets that are not joined to one another there}. Such a system of values \(w\), \(z\) will then satisfy not only the two equations \(f(w, z)=0\) and \(\frac{\partial f(w, z)}{\partial w}=0\), but necessarily also \(\frac{\partial f(w, z)}{\partial z}=0\), since when we solve the equation \(f(w, z)=0\) for \(z\) at the value of \(w\) in question, it must have a multiple root \(z\). Thus there can certainly be only finitely many systems of values \(w\), \(z\) of this special kind (those occurring at two or more distinct points of \(F_n\)). Turning this around, we can state the theorem as follows: \emph{A} \NFolio{I}{497}\emph{single system of values \(w\), \(z\) satisfying the equation \(f(w, z)=0\) occurs, in general, at only \Sp{one} point of \(F_n\), which can therefore be specified by giving this system \(w\), \(z\); there are at most finitely many exceptional systems of values \(w\), \(z\), each occurring at more than one but fewer than \((n+1)\) points of \(F_n\).} But since there are only finitely many of these special systems of values, they will not get seriously in our way later.

We now return in more detail to the fact that \(z\) was to go up to degree \(m\) in the equation \(f(w, z)=0\). If, then, we choose any complex value of \(w\), solving \(f(w, z)=0\) for \(z\) always gives \(m\) corresponding values of \(z\). We will express this by saying that each complex value of \(w\) always occurs at \(m\) points of \(F_n\) (distinct or partly coincident), and in this sense we call \(w\) an \emph{\(m\)-valent algebraic function of \(z\).}

Let us now pick any value \(w_0\) of \(w\) that is taken at a point of the surface \(F_n\) over \(z_0\). In particular investigations we will often have to ask how many of the \(m\) points of \(F_n\) belonging to \(w_0\) coincide at this point of the surface over \(z_0\); to answer this, we must use series expansions. As is well known, we can in general expand \((w-w_0)\) at \(z_0\) in a series in ascending integral powers of \((z-z_0)\):
\[w-w_0=a_0(z-z_0)^{\mu}+a_1(z-z_0)^{\mu+1}+a_2(z-z_0)^{\mu+2}+\cdots,\tag{1}\]
where the exponent \(\mu\) of the first term is a positive integer. \emph{It is just this number \(\mu\) that tells us how many of the \(m\) points in question coincide at that point over \(z_0\).} We do, however, have a few qualifications to add about the validity of (1) in all cases. To begin with, we have assumed that neither \(w_0\) nor \(z_0\) has the value \(\infty\). To get around this special case, however, we need only keep the convention we made in the note at the foot of p. 35, that when \(w_0\) or \(z_0=\infty\), by \((w-w_0)\) or \((z-z_0)\) we mean simply \(\left(\frac{1}{w}\right)\) or \(\left(\frac{1}{z}\right)\), respectively. Furthermore, formula (1) assumes that the point of \(F_n\) over \(z_0\) that we are considering is not a branch point of the surface. But we can get around this special case too by making a similar convention about \((z-z_0)\). For if the point in question is a branch point at which \(\nu\) sheets are joined, then, as is well known, \NFolio{I}{498}we must expand not in powers of \((z-z_0)\) but in ascending powers of \((z-z_0)^{\frac{1}{\nu}}\); the first exponent \(\mu\) of this expansion variable again gives us the number we are looking for. So in this case let us take \((z-z_0)\) to mean simply \((z-z_0)^{\frac{1}{\nu}}\). --- Notice, by the way, that in each case the quantity in which we expand, as we will say, vanishes algebraically to first order at the point of \(F_n\) in question.

Now let us form an arbitrary rational function of \(w\) and \(z\), which we will call \(w'\):
\[w'=R(w, z).\tag{2}\]
Like \(w\) and \(z\) themselves, this function \(w'\) will have a uniquely determined value at each point of \(F_n\), or, as we will say, it will be a single-valued function on the surface \(F_n\). Corresponding to each value of \(z\) there will always be \(n\) values of \(w'\), in general distinct\Fn{For specially constructed functions \(R(w, z)\) it can happen, to be sure, that the number of distinct values of \(w'\) for each \(z\) is a divisor \(\tau\) of the number \(n\) other than \(n\) itself. We set this case aside for the moment in the text. In this case \(w'\) is a root of an irreducible relation of degree \(\tau\) that would not lead on its own to the whole \(F_n\), but rather to an \(F_\tau\) from which \(F_n\) could be made only by taking an \((n:\tau)\)-fold covering. The general notion of an “algebraic function of \(F_n\)” that we are about to give, however, also includes these special \(R(w, z)\) that we are setting aside for now.}, which we find by substituting the corresponding values of \(w\) in (2). Symmetric expressions in these \(n\) values of \(w'\) will depend on \(z\) in a single-valued way and hence rationally, so we conclude at once that \(w'\) too is a root of an irreducible equation \(f'(w', z)=0\) of degree \(n\). If in this equation \(f'(w', z)=0\) the highest power of \(z\) is, say, the \(m'\)th, we recognize \(w'\) as an \(m'\)-valent algebraic function of \(z\) that would itself have led us to the very surface \(F_n\) we have taken as our starting point here. We will therefore sum up our reasoning by saying: \emph{All quantities \(w'\) of the form (2) are algebraic functions of our \(n\)-sheeted surface \(F_n\).} We must now consider how far this theorem can be reversed.

It is of fundamental importance here that we can define the algebraic functions (2) of \(F_n\) that we have just found in an entirely independent way. Suppose we are given a function\Fn{For the general definition of a function of \(z\), cf., for example, Neumann, p. 10 ff.} \(w'\) of \(z\) that depends on \(z\) in such a way \NFolio{I}{499}\emph{that it can be understood as a single-valued function of position on our \(F_n\).} Furthermore, this function \(w'\) is to be \emph{continuous} everywhere on \(F_n\), except at a \emph{finite} number of points, at each of which \(w'\) \emph{becomes algebraically infinite to a finite integral order}\Fn{To sum up in more recent terminology, the properties we require of \(w'\) are that it be a single-valued function on \(F_n\) with no essential singular points.}. \emph{All functions \(w'\) characterized in this way, and only these, are what we will henceforth call the algebraic functions of \(F_n\).} We then claim: \emph{\(w'\) can be written in the form (2) as a rational function of \(w\) and \(z\), so that the full set of algebraic functions of \(F_n\) we have now characterized in general is exactly the set of quantities \(R(w, z)\) we set up earlier.}

To show this we will have to carry out the representation of \(w'\) in terms of \(w\) and \(z\) that we have just described. To this end, denote the values of \(w\) and \(w'\) at the \(n\) points of \(F_n\) lying one over the other at an arbitrary place \(z\) by \(w_1,\penalty300  w_2,\penalty300  \cdots,\penalty300  w_n\) and \(w_1',\penalty300  w_2',\penalty300  \cdots,\penalty300  w_n'\), respectively. Letting \(i\) be any number in the list \(0,\penalty300  1,\penalty300  2,\penalty300  \cdots,\penalty300  (n-1)\), form the symmetric expression
\[w_1^iw_1'+w_2^iw_2'+w_3^iw_3'+\cdots+w_n^iw_n'.\]
Clearly it takes the same value at all \(n\) points lying one over the other at \(z\), and hence is already a single-valued function of \(z\) alone. More precisely, under the assumptions made here for \(w\) and \(w'\), it is a rational function of \(z\), as follows from familiar theorems in function theory. Let us now write down the system of \(n\) equations we get in this way:
\[\begin{array}{rrrl} w_1'+ & w_2'+\cdots+ & w_n' & =r^{(0)}(z),\\ w_1w_1'+ & w_2w_2'+\cdots+ & w_nw_n' & =r^{(1)}(z),\\ \hdotsfor{4}\\ w_1^{n-1}w_1'+ & w_2^{n-1}w_2'+\cdots+ & w_n^{n-1}w_n' & =r^{(n-1)}(z). \end{array}\tag{3}\]
This is a system of \(n\) linear equations in the \(n\) unknowns \(w_1',\penalty300  w_2',\penalty300  \cdots,\penalty300  w_n'\), and by familiar theorems the square of the determinant of this system of equations is a rational function of \(z\) that does not vanish identically. Solving (3) for \(w_1'\), we now find this value as a quotient whose denominator is the determinant just mentioned and whose numerator is a rational function of \(z,\penalty300  w_2,\penalty300  w_3,\penalty300  \cdots,\penalty300  w_n\), with the further property that these last \((n-1)\) arguments \(w_2, \cdots, w_n\) occur in the determinant in the numerator of \(w_1'\) in such a way that interchanging any two \NFolio{I}{500}of them merely changes the sign of the numerator. We see at once that if we multiply both numerator and denominator of the quotient \(w_1'\) by the determinant in its denominator, the new denominator is rational in \(z\), while the new numerator is symmetric in \(w_2,\penalty300  w_3,\penalty300  \cdots,\penalty300  w_n\). But it is easy to see that a symmetric function of these \((n-1)\) roots \(w_2, \ldots, w_n\) of \(f(w, z)=0\) can be expressed rationally in terms of \(z\) and the root \(w_1\). We thus get the following expression for \(w_1'\):
\[w_1'=R(w_1, z).\]
The other branches \(w_2', w_3', \ldots\) can then be expressed in the same form in terms of \(w_2\), \(w_3, \ldots\), respectively, together with \(z\). We can confirm this either directly, by repeating the argument we have just used, or by analytic continuation of the first branch \(w_1'\). Thus we have \(w'=R(w, z)\) in general, which verifies what we claimed for the function \(w'\)\Fn{It may seem surprising that the two quantities \(w\), \(z\) suffice to express all functions \(w'\) rationally. After all, we may well be able to find isolated systems of values \(w\), \(z\) that occur at more than one point of \(F_n\), and at such points an arbitrarily chosen function \(w'\) will in general take different values. The contradiction this seems to pose to writing \(w'=R(w, z)\) disappears because, for such a system of values, the numerator and denominator of the rational function \(R\) vanish at the same time. The so-called “true” value of \(w'\), which we find by taking a limit, can perfectly well be different at the different points \((w, z)\).}.

The function \(w\) we started from thus takes its place among the full set of algebraic functions of the surface \(F_n\) that we have now characterized completely (a set that, as we see, also includes \(z\) itself). This being so, we could have started, instead of \(w\), with any other function (2) related to \(z\) by an irreducible relation \(f'(w', z)=0\) of degree \(n\). We would have arrived at this very \(F_n\) from that starting point too and could now express all its algebraic functions rationally in terms of \(w'\) and \(z\)\Fn{Following Riemann, we call the functions (2) a “system of algebraic functions of \(z\) with the same branching.” We will, by the way, return to a substantially more general view of these matters in the next chapter.}.

\SecHead{\SecMark{1-3-1-s3}{§ 3. The integrals belonging to the surface Fₙ under consideration}}{§ 3.}{The integrals belonging to the surface \(F_n\) under consideration.}
The chief use of the Riemann surface \(F_n\) introduced in \Go{en-1-3-1-s1}{§ 1} is in studying the integrals \(j\) belonging to its algebraic functions. Using (2) \Go{en-f-I-498}{p. 498}, we write these in the general form \NFolio{I}{501}\[j=\int\limits_{z_0, w_0}^{z, w}R(w, z)dz.\tag{1}\]
Here a fixed lower limit of integration on the surface is denoted by \(z_0\), \(w_0\), while the upper limit, taken to be variable, is denoted by \(z\), \(w\). We call (1) simply “an integral belonging to \(F_n\).”

First we recall the division of these integrals into three kinds, according to the nature of their points of discontinuity on the surface \(F_n\)\Fn{Cf. Neumann, ch. 9.}. \emph{The first kind comprises those integrals that are everywhere finite on the surface.} We will have to show in detail later that integrals of this kind do in fact exist on every surface \(F_n\) of genus \(p>0\). We will see that for this kind the points of discontinuity of the function \(R(w, z)\) under the integral sign in (1) all lie at branch points of \(F_n\), and moreover must have quite definite multiplicities there. Thus we always get an integral \(j\) not of the first kind if \(R(w, z)\) does not become infinite on \(F_n\) in this particular way. In any case, to make a further distinction here, we can write the quantity under the integral sign in (1), in the neighborhood of a point over \(z_0\), approximately in the form
\[\frac{a_\nu d(z-z_0)}{(z-z_0)^{\nu}}+\frac{a_{\nu-1}d(z-z_0)}{(z-z_0)^{\nu-1}}+\cdots+\frac{a_1d(z-z_0)}{z-z_0}+a_0d(z-z_0),\tag{2}\]
keeping the conventions made on \Go{en-f-I-497}{p. 497} for \((z-z_0)\). Here, if \(\nu\geqq 1\), we distinguish the case \(a_1=0\) from the other case, in which \(a_1\) is a nonzero constant. Hence the further classification of the integrals: \emph{We call (1) an integral of the second kind if it has only algebraic points of discontinuity on \(F_n\); we call it one of the third kind if it also has logarithmic points of discontinuity besides any algebraic ones it may have.} In fact, (2) gives a term \(a_1\log(z-z_0)\) for \(j\) at \(z_0\) when \(a_1\gtrless 0\). The coefficient \(a_1\) that occurs here is called the logarithmic residue of the point of discontinuity in question. We have, by the way, the theorem that the sum of the residues at all the logarithmic points of discontinuity of any single integral of the third kind vanishes\Fn{Cf. Neumann, p. 203.}. One of the simplest integrals of the second kind would clearly be one that becomes discontinuous at a point of \(F_n\) over \(z_0\) as \(\frac{1}{z-z_0}\) does, but is \NFolio{I}{502}everywhere else continuous on \(F_n\). We could call it an elementary integral of the second kind; in fact, later we will construct and study in detail integrals of this kind. Finally, one of the simplest integrals of the third kind would be one with only two logarithmic points of discontinuity, \(z_1\), \(w_1\) and \(z_2\), \(w_2\), at which \(j\) behaves like \(\log(z-z_1)\) and \(-\log(z-z_2)\), respectively, while \(j\) has no other points of discontinuity on \(F_n\). We will come back to integrals of this kind soon as well, though we will put off a more thorough discussion of them until a later part.

We go a little more fully into the periodicity of the integrals \(j\) here, so that when we study them later we will not have to stop over it again. If the genus of our surface is \(p>0\), we can always draw closed curves on it that cannot be contracted to a point without tearing them. \emph{If we carry a given integral \(j\) from a point on one of these closed curves along its whole length back to the starting point, it has gained an increment that we call a period of \(j\)}\Fn{This definition agrees exactly with the definition of the periods given on \Go{en-f-I-27}{p. 27} and 28 in the special case \(p=1\).}. We call that closed curve the corresponding period path, and we have the theorem that for an integral of the first or second kind the period retains its value under any deformation of the period path on \(F_n\) that takes place without tearing it. For an integral \(j\) of the third kind, however, we must always also take the logarithmic points of discontinuity into account. If we make a circuit in the positive direction about one of these, say one over \(z_0\), then \(j\) increases by the additive constant \(2a_1\pi i\) if it behaves there like \(a_1\log(z-z_0)\). Thus in this case we must not pull a given period path across a logarithmic point of discontinuity of \(j\) if its period is to stay unchanged as we move the path.

The first closed paths of this kind that we can use as period paths are the curves \(a_i\), \(b_i\) which, together with the lines \(c_i\), made up the normal system of cross-cuts of our \(F_n\) in \Go{en-fig-1-091}{Fig. 91}, \Go{en-f-I-495}{p. 495}. Suppose that a given integral, carried along the curve \(a_i\) in the direction of the arrow in \Go{en-fig-1-091}{Fig. 91}, increases by the period \(\omega_1^{(i)}\), and likewise, when carried along \(b_i\), by \NFolio{I}{503}the period \(\omega_2^{(i)}\). If we then find that the value of our integral at the point of the surface we are considering is \(j\), \emph{the most general value of the integral at this point of \(F_n\) that can be reached by analytic continuation is given by:}
\[j'=j+\sum_{i=1}^{p}\alpha_i\omega_1^{(i)}+\sum_{i=1}^{p}\beta_i\omega_2^{(i)},\tag{3}\]
\emph{where the \(\alpha\), \(\beta\) are arbitrary integers.} We must of course add that for integrals \(j\) of the third kind there are also additive constants arising from circuits around the logarithmic points of discontinuity.

The proof of this assertion in the general case goes just as it did above on \Go{en-f-I-28}{p. 28} ff. in the special case \(p=1\). Imagine \(F_n\) cut into a simply connected surface by the normal system of cross-cuts (\Go{en-fig-1-091}{Fig. 91}, \Go{en-f-I-495}{p. 495}). On this surface, integrals of the first and second kinds (to consider only these for brevity) are single-valued functions of position. Yet at points directly opposite one another on the banks of the cuts \(a_i\), \(b_i\), \(c_i\), the particular integral \(j\) under consideration will in general not have the same values. To begin with, at the end of the line \(b_i\) the value of \(j\) is greater by \(\omega_2^{(i)}\) than at the start of \(b_i\). But since we can slide the point where the period path \(b_i\) crosses \(a_i\) as far to the right or left along \(a_i\) as we like without changing the value \(\omega_2^{(i)}\), we see \emph{that \(j\) has the constant difference in value \(\omega_2^{(i)}\) between the two banks of the cut \(a_i\) all along it}, this being the amount by which the value of the integral \(j\) on the right bank exceeds the value on the left. By taking this reasoning a little further\Fn{For all of this, cf. also the detailed account in Neumann, chs. 8 and 9.}, we see that our integral \(j\), restricted to the cut surface, likewise has a constant difference in value along \(c_i\); \emph{here, however, the difference is, quite simply, always zero}, as we can show by writing down the values of \(j\) at the three vertices of the cut-open \(F_n\) at the junction of \(c_i\) with \(a_i\). \emph{Finally, \(j\) has the constant difference in value \(\omega_1^{(i)}\) along the cut \(b_i\)}, and according to \Go{en-fig-1-091}{Fig. 91} this is the amount by which the value of \(j\) on the \emph{left} bank of \(b_i\) exceeds the value \(j\) at the point directly opposite. --- Suppose we have now reached the value \(j\) of the integral at some point of \(F_n\), and from here follow any \NFolio{I}{504}period path on the uncut \(F_n\). Suppose that once we have traversed it, \(j\) has gone over into \(j'\). We then need only count how often and in which direction this period path crosses each of the curves \(a_i\), \(b_i\) to read off the integers \(\alpha\), \(\beta\) of relation (3), which connects \(j'\) with \(j\). From the argument we have just given it should, moreover, be quite evident that by choosing suitable period paths we can also reach \emph{every} combination of integers \(\alpha_i\), \(\beta_i\).

Finally, we must stress in particular that we can give an independent definition of the integrals of the surface \(F_n\), just as we did of the algebraic functions in the preceding section. \emph{Suppose, then, that \(j\) is a function of \(z\) that is continuous everywhere on \(F_n\), except perhaps at a finite number of special points of \(F_n\) at which \(j\) becomes infinite either algebraically to an integral order or logarithmically. If, with these restrictions, \(j\) also has the property that in traversing a closed path on the uncut \(F_n\) it gains, in general, an additive constant, then it is an integral of the Riemann surface \(F_n\) in the sense explained above.} Indeed, the derivative \(\frac{dj}{dz}\) will be a single-valued function on \(F_n\), and we see at once in \(\frac{dj}{dz}\) all the characteristic properties of an algebraic function of \(F_n\). Hence \(\frac{dj}{dz}=R(w, z)\), which gives us the representation (1) directly for the function \(j\) defined here.

\SecHead{\SecMark{1-3-1-s4}{§ 4. The potentials belonging to the surface Fₙ under consideration}}{§ 4.}{The potentials belonging to the surface \(F_n\) under consideration.}
Let \(w\) now denote any one of the functions considered in the preceding two sections, that is, either an algebraic function of the surface or the integral of such a function. We want to split \(w\) into its real and imaginary parts, writing \(w=u+iv\), and at the same time write the independent variable \(z\) in the corresponding form \(z=x+iy\). This step is not only necessary for what we are about to do; it is in fact of fundamental importance for Riemann's theory of algebraic functions as a whole. For now \(u\) and \(v\) will be real functions of the two independent real variables \(x\), \(y\), and, as is very well known\Fn{Cf. Neumann, p. 12.}, as such \(u\) and \(v\) satisfy the differential equations: \NFolio{I}{505}\[\frac{\partial u}{\partial x}=\frac{\partial v}{\partial y},\quad \frac{\partial u}{\partial y}=-\frac{\partial v}{\partial x},\tag{1}\]
\[\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0,\quad \frac{\partial^2v}{\partial x^2}+\frac{\partial^2v}{\partial y^2}=0.\tag{2}\]
Now in the language of mathematical physics, solutions \(u\) of the differential equation (2) are called \emph{potentials.} In splitting \(w\) into the potentials \(u\) and \(v\), then, we have made contact with the ways of thinking of mathematical physics, a connection that historically was of the greatest importance for the development of Riemann's theory\Fn{Cf. the preface to Klein's work named on \Go{en-f-I-493}{p. 493}.}.

The importance of introducing potentials for what follows will become plain enough in the coming sections. For now we have a few general definitions and explanations to give about them. We keep in mind above all that \(w\) was to be a function belonging to our \(F_n\), and will likewise say that the corresponding potentials \(u\) and \(v\) belong to the surface \(F_n\). Any two such potentials \(u\) and \(v\) belonging to \(F_n\) that give a function of the surface in the combination \((u+iv)\) are to be called \emph{conjugate potentials}. One fact in particular has far-reaching consequences: \emph{each potential determines its conjugate potential uniquely, up to an additive constant}; indeed, using relations (1), we can write, for example, \(v\) in terms of \(u\) in the form:
\[v=\int\limits_{x_0, y_0}^{x, y}\left(\frac{\partial u}{\partial x}dy-\frac{\partial u}{\partial y}dx\right),\tag{3}\]
where by (2) the expression under the integral sign is an exact differential, and only the lower limit of integration, which we must choose for ourselves, is left undetermined by \(u\) alone\Fn{Cf. Neumann, p. 388 ff.}.

We call the potentials belonging to the algebraic functions of \(F_n\) \emph{algebraic potentials} of the surface, and in just the same way, to match the integrals, we speak simply of \emph{potentials of the first, second and third kinds} on the surface \(F_n\). All these potentials can also be defined independently, as we will explain more fully for the potentials of the first and second kinds in particular, since we will need this later. \emph{A potential \(u\) that is continuous everywhere on \(F_n\) and that, in general, increases by a constant when we follow proper period paths is of the first} \NFolio{I}{506}\emph{kind.} For by (3) the conjugate potential \(v\) will in such a case have the same character as \(u\), so that from the theorems of the preceding section we recognize \((u+iv)\) as an integral of the first kind. Furthermore: \emph{Suppose we have a potential \(u\) that is continuous everywhere on \(F_n\) except at a finite number of points, at each of which it is discontinuous like the real part of a certain function}
\[\frac{a_\nu}{(z-z_0)^{\nu}}+\frac{a_{\nu-1}}{(z-z_0)^{\nu-1}}+\cdots+\frac{a_1}{z-z_0}+a_0\tag{4}\]
\emph{with integral \(\nu\). If in addition \(u\) has the periodicity property we have described several times, then we have a potential of the second kind.} In particular, it can happen that a potential \(u\) of the second kind is \emph{single-valued} on the uncut \(F_n\) (which, as we will see, cannot happen for potentials of the first kind). But by its integral form (3) the conjugate potential \(v\) will then in general still be one that increases by constants on traversing period paths\Fn{Only those potentials \(u\) of the kind we are discussing whose conjugate potentials are also single-valued are algebraic.}. A single-valued potential of the second kind on \(F_n\) will play an important part later on, namely one that is discontinuous at only one point of the surface \(F_n\), which we may prescribe arbitrarily, and behaves there like the real part of \(\frac{c}{z-z_0}\), where \(z_0\) is the value of \(z\) at the point of discontinuity. We will call this an \emph{elementary potential of the second kind}. --- Finally, it would not be hard here to give a direct definition of the potentials of the third kind as well.

In what follows we will sometimes use certain surfaces to give a geometric picture of our potentials \(u\). Now that we have split \(z\) into \(x\) and \(y\), the plane of the complex variable \(z\) has become our coordinate plane \(x\), \(y\). At the origin \(x=y=0\) we now erect a third coordinate axis perpendicular to this plane, and call it the \(z\)-axis right away, since the name \(z\) for the complex variable \((x+iy)\) will not come into play for the moment. Given a potential \(u\), \emph{we picture it by means of the surface that}
\[z-u(x, y)=0\tag{5}\]
\emph{represents.} This gives us a connected surface, which stretches vertically to infinity above all the points of discontinuity of \(u\) in a characteristic \NFolio{I}{507}way\Fn{Models of such surfaces for some particular potentials were made by Mr. Dyck and published by Brill (Darmstadt).}, and which each line parallel to the \(z\)-axis pierces in \(n\) or infinitely many points, according as \(u\) is single-valued or infinitely many-valued on \(F_n\).

Suppose our potential \(u\) is continuous in the neighborhood of some point of \(F_n\) with coordinates \(x_0\), \(y_0\). By Taylor's theorem, we can then expand it in a series in that neighborhood. Writing also \(u(x_0, y_0)=u_0=z_0\), we find our surface (5) represented near the point \(x_0\), \(y_0\), \(z_0\) by:
\[\begin{gathered} (z-z_0)=(x-x_0)\frac{\partial u_0}{\partial x_0}+(y-y_0)\frac{\partial u_0}{\partial y_0}\\ +\frac{1}{2}\left\{(x-x_0)^2\frac{\partial^2u_0}{\partial {x_0}^2}+2(x-x_0)(y-y_0)\frac{\partial^2u_0}{\partial x_0\partial y_0}+(y-y_0)^2\frac{\partial^2u_0}{\partial {y_0}^2}\right\}+\cdots.\end{gathered}\tag{6}\]
From this equation, we want to give a simple geometric interpretation of the differential relation (2) \Go{en-f-I-505}{p. 505}. The bundle of lines in the space of \(x\), \(y\), \(z\) through the point \(x_0\), \(y_0\), \(z_0\) is represented by:
\[\frac{x-x_0}{\alpha}=\frac{y-y_0}{\beta}=\frac{z-z_0}{\gamma},\tag{7}\]
where \(\alpha\), \(\beta\), \(\gamma\) are three finite direction ratios. If, among these lines, we want in particular the asymptotic tangents of the surface (6) at the point \(x_0\), \(y_0\), \(z_0\), that is, the lines that have three successive points in common with the surface there, we must substitute \(x-x_0=\varkappa\alpha\), \(y-y_0=\varkappa\beta\), \(z-z_0=\varkappa\gamma\) in (6), then arrange the left-hand side of (6) in powers of the parameter \(\varkappa\) and set the coefficients of \(\varkappa\) and \(\varkappa^2\) identically equal to zero. We thus find the following two homogeneous equations for \(\alpha\), \(\beta\), \(\gamma\):
\[\begin{gathered} \alpha\frac{\partial u_0}{\partial x_0}+\beta\frac{\partial u_0}{\partial y_0}-\gamma=0,\\ \alpha^2\frac{\partial^2u_0}{\partial {x_0}^2}+2\alpha\beta\frac{\partial^2u_0}{\partial x_0\partial y_0}+\beta^2\frac{\partial^2u_0}{\partial {y_0}^2}=0. \end{gathered}\tag{8}\]
Now equation (2) \Go{en-f-I-505}{p. 505} says that the roots \(\frac{\alpha}{\beta}\) of the second of these two equations are always real and that their product is equal to negative one. Geometrically this means: \emph{our surface (6) is hyperbolically curved at the point \(x_0\), \(y_0\), \(z_0\) under consideration (and thus at every nonsingular point), and its two asymptotic tangents there, projected onto the \(xy\)-plane, give two lines that meet at right angles.} This gives us the interpretation of equation (2) we wanted.

\NFolio{I}{508}\SecHead{\SecMark{1-3-1-s5}{§ 5. Statement of the existence theorem for any given Riemann surface Fₙ. Plan of the proof}}{§ 5.}{Statement of the existence theorem for any given Riemann surface \(F_n\). Plan of the proof.}
In all the preceding discussion, \(F_n\) was the Riemann surface over the \(z\)-plane that corresponded to the irreducible relation \(f(w, z)=0\) given at the outset. But in what follows the situation will be reversed: we will be given \(n\)-sheeted Riemann surfaces over a plane \emph{independently}, without knowing in advance any relation \(f(w, z)=0\) that a given surface of this kind would serve to picture. Indeed, we can imagine constructing a connected \(n\)-sheeted Riemann surface \(F_n\) over the \(z\)-plane quite independently, by purely geometric means, with a finite number of branch points situated however we please and with the sheets joined in any arrangement. We now clearly have to ask the converse question: \emph{Does the surface \(F_n\) given in this way always have an actual system of algebraic functions and integrals of the kind we came to know in the preceding sections for the \(F_n\) we started from there?}

Now it is a fundamental theorem of Riemann's theory of algebraic functions that the answer to this question is in fact \emph{yes}, that such a system of functions really does always belong to the given \(F_n\), \emph{so that we can say outright that \(F_n\) defines the system.} From now on we will call this fundamental principle of Riemann's theory simply the “existence theorem.” For all the fundamental importance of the existence theorem to what we will do later with elliptic modular functions, there is no question of our giving a complete proof here. We must be content instead to point out the main lines of the proof and then refer to the accounts devoted specifically to this subject for all further details. First, a few historical remarks.

Riemann himself thought (in his two papers cited on \Go{en-f-I-492}{p. 492}) that he could prove the existence theorem by an argument from the calculus of variations that we will not go into here. This kind of argument had long been used in the potential theory of the plane and of space, and Riemann called it \emph{Dirichlet's principle} in honor of his teacher Dirichlet. This argument, however, was found by \NFolio{I}{509}Weierstrass to be insufficient, so that Riemann's proof of his existence theorem no longer stood. In the meantime, Messrs. Schwarz and C. Neumann succeeded in establishing the relevant theorems of potential theory, and with them Riemann's existence theorem, in another way\Fn{Cf. the references collected in Klein's paper, \emph{Neue Beiträge zur Riemann'schen Functionentheorie,} Math. Ann. vol. 21 p. 156. --- In his work on Riemann's theory, Klein dispensed altogether with a rigorous proof of the existence theorem and brought to the fore instead the physical considerations from which all the theorems on potentials related to the existence theorem originally arose. This makes the account particularly easy to picture, something we unfortunately had to do without in the text, since we could not go too far afield. Moreover, Klein considers there functions not only on closed surfaces spread over a plane but on arbitrary closed surfaces extending through space. This generalization is quite essential for more far-reaching investigations in function theory. But it is not needed for what we are going to do in the text and so will likewise be left aside. --- More recently, Mr. Jules Riemann has given in his dissertation, \emph{Sur le problème de Dirichlet} (Paris, 1888), a connected account of Schwarz's investigations, while on the other hand the relevant original papers have become much more accessible with the appearance of Schwarz's \emph{Gesammelte Mathematische Abhandlungen} (Berlin, 1890, in 2 volumes). Cf. in particular the additions there in vol. 2, p. 356--362.}. These investigations, which go back to the beginning of the seventies, can be taken to have been completed, as far as we need them here (that is, only for closed surfaces), with the publication in 1884 of Neumann's work, which we have mentioned several times. To sketch the main lines of the proof in question, then, we will follow closely the work just named and refer to it for all the particulars.

As we have said, we are not going to begin by proving the existence of \emph{functions} on our arbitrarily chosen surface \(F_n\). Rather, we have to start with \emph{potentials}. The one we want to get first is the elementary potential of the second kind defined in the preceding section, so that from it we can derive the potentials of the first and third kinds without much trouble. So our immediate aim is \emph{to prove that on \(F_n\) there is a single-valued potential \(u\) that is continuous everywhere, except that at one point of the surface over \(z_0\) it behaves just like the real part of the function} \(\frac{c}{z-z_0}\), where \(c\) is an arbitrary complex constant. Let us \NFolio{I}{510}note at once that this potential, if it exists at all, is completely determined. For if there were two potentials \(u'\) and \(u\) with the required property, their difference \((u'-u)\) would be a single-valued potential of the \emph{first} kind with value zero at that point over \(z_0\). But a “single-valued” potential of the first kind, as we will show on \Go{en-f-I-523}{p. 523}, is identically equal to a constant, which here clearly has the particular value zero.

To prove the existence of this potential of the second kind, we have to carry out two quite different investigations. We can sketch the first right away as follows. Let a circular region \(K\) be marked out on one sheet of \(F_n\), at first with no branch point of \(F_n\) either inside it or on its boundary. Imagine a continuous but otherwise arbitrary assignment of real values along the circumference of \(K\). Then we can show: \emph{There is in the region \(K\) a single-valued, everywhere continuous potential that extends continuously to the prescribed boundary values.} And further: \emph{There is on \(K\) a potential with all the properties just listed, except that at one point of \(K\) it is discontinuous like the real part of} \(\frac{c}{z-z_0}\). In general, we call the problem of constructing a potential for a region \(B\) with prescribed boundary values and precisely specified points of discontinuity in the interior of \(B\) a “boundary value problem.” This problem has the characteristic that it admits only a \emph{single} solution, if it can be solved at all\Fn{Cf. Neumann, p. 393--396.}. For the disk, as we just said, we can indeed give this solution, and in a fairly simple way. We will go into this in more detail in the following section.

Once the boundary value problem has actually been solved for circular regions \(K\), we have solved it at the same time for all regions \emph{that can be mapped conformally onto the disk \(K\).} One case is especially important for us. Suppose the center of \(K\) is at \(z=z_1\); write \(z'-z_1'=(z-z_1)^{\nu}\) and find the conformal image of \(K\) in the \(z'\)-plane. It is clearly a disk covered \(\nu\) times, with a branch point at the center where all \(\nu\) sheets lying one over the other are joined cyclically. It is just such \(\nu\)-fold covered regions that we will need to mark off around the branch points of our \(F_n\) later. So we can solve the boundary value problem for them as well, once we have solved it for simply covered disks \(K\).

\NFolio{I}{511}To settle the existence theorem completely, we now follow the first part of our investigation with a second argument of a very different kind. Let us mark out on \(F_n\) two regions \(B_1\) and \(B_2\), which may run as we please through the different sheets of \(F_n\) and contain any branch points of \(F_n\). We suppose that \(B_1\) and \(B_2\) partly overlap and thus cover in common a smaller region lying in one or more sheets of \(F_n\). Let this smaller region be called \(b\), and let \(B_1\) and \(B_2\) together make up the region \(B\). Suppose now that we have a way to solve the boundary value problem for each of \(B_1\) and \(B_2\) separately. We can then prove \emph{that the boundary value problem can also be solved for the region \(B\) made by joining \(B_1\) and \(B_2\).} The existence of a potential satisfying the boundary value problem for \(B\) is proved by what is called the \emph{alternating method}; this whole approach is called the \emph{method of combination.} In the next section but one, we will explain this method of combination in one of the simplest examples. We cannot give a full account of all the various cases that can arise according to the shape of the regions \(B_1\) and \(B_2\), so for these we refer again to Neumann's work (ch. 18).

It is now easy to see how the two investigations we have just described fit together to prove the existence of the elementary potential of the second kind on the given \(F_n\). First we take \(B_1\) and \(B_2\) to be two circular regions \(K_1\) and \(K_2\) for which we can solve the boundary value problem separately, and then we will be able to solve it for the region \(B\) formed by joining \(K_1\) and \(K_2\). Next we join \(B\) to another disk \(K_3\), and go on covering our surface \(F_n\), through all its sheets, with disks overlapping like roof tiles, until at last there is no gap left. Of course, whenever we have come near a branch point, we will have to attach not an ordinary disk but a multiply covered disk of the kind described above. The continuous assignments of boundary values we use to construct the corresponding potentials on our ever larger region \(B\) are entirely up to us. But we must construct everywhere continuous potentials as long as the prescribed point of discontinuity of the potential of the second kind we are working toward does not yet lie inside \(B\). Once we have \NFolio{I}{512}extended the region past this point, our potentials must from then on become infinite there in the prescribed way, but be everywhere else continuous. When at last the surface \(F_n\) has in this way been completely covered with disks through all its sheets (so that every gap, and with it every boundary point, has disappeared), the construction itself has given us, as we can see at once, the very potential whose existence we wanted to prove\Fn{On this, cf. Neumann, p. 454.}.

Our next task now, as we have already said, is to look a little more closely at the two particular investigations at issue here, namely the solution of the boundary value problem for circular regions and the method of combination.

\SecHead{\SecMark{1-3-1-s6}{§ 6. Solution of the boundary value problem for circular regions}}{§ 6.}{Solution of the boundary value problem for circular regions\Fn{Cf. Neumann, ch. 17.}.}
We begin now by giving a few more details about the solution of the boundary value problem for circular regions. For simplicity, we take as our circle \(K\) the unit circle in the \(xy\)-plane and suppose that an arbitrary continuous assignment of real values is given on its circumference. The problem, then, is to give a potential \(u\) that is everywhere continuous and single-valued on \(K\) and passes continuously into the boundary values set up there. We proceed as follows.

\Figure{1-092}{Fig.~92.}
Let an arbitrary point on the circumference of \(K\) have coordinates \(x_0\), \(y_0\), and an arbitrary point inside \(K\) have coordinates \(x\), \(y\). The latter point divides the chord of the circle \(K\) drawn through these two points into the two segments \(t\) and \(t'\), as shown in \Go{en-fig-1-092}{Fig. 92} alongside. The quotient
\[\frac{t'}{t}=\frac{1-x^2-y^2}{(x-x_0)^2+(y-y_0)^2},\tag{1}\]
interpreted as a function of \(x\), \(y\) with \(x_0\), \(y_0\) held fixed, is then, as an easy calculation confirms, an everywhere continuous potential in the whole interior of \(K\). For now we will not look any more closely at the quotient (1) at the boundary points of \(K\) itself. We now denote by \(u_s\) the boundary value prescribed for the potential we seek at the point \(x_0\), \(y_0\), and at the same time denote by \(ds\) an element of the boundary of \(K\) at \(x_0\), \(y_0\) (cf. \NFolio{I}{513}\Go{en-fig-1-092}{Fig. 92}). We then form the product \(\frac{t'}{t}u_sds\) and, now holding \(x\), \(y\) fixed, form the following sum of such potentials,
\[u(x, y)=\frac{1}{2\pi}\int\frac{t'}{t}u_sds,\tag{2}\]
taken over the whole circumference of \(K\)\Fn{The integral on the right-hand side of formula (2), which can, incidentally, be put into a whole series of different forms, is called the Poisson integral. On this name, cf. Schwarz's remarks in a paper we will cite in a moment, in Crelle's Journal, vol. 74, p. 227.}. \emph{The function \(u(x, y)\) of \(x\) and \(y\) found in this way, which is continuous everywhere inside \(K\), is, we now claim, the potential \(u\) we seek.}

That (2) really does give a potential is clear in itself, since each factor \(\frac{t'}{t}\) is one. It remains only to show that as we approach the circumference of \(K\), the potential (2) passes continuously into the boundary values set up there. For this purpose we use an interpretation of formula (2) given by Mr. Schwarz\Fn{Cf. Ges. Abhandlungen, II, p. 360.}. \Go{en-fig-1-092}{Fig. 92} also shows the chord of the circle \(K\) determined by the endpoint of the element \(ds\) and the point \(x\), \(y\). The arc element \(ds\) is thus seen projected through the point \(x\), \(y\) onto the element \(ds'\). Clearly \(\frac{t'ds}{t}=ds'\), so we can put formula (2) in the following form:
\[u(x, y)=\frac{1}{2\pi}\int u_sds'=\frac{1}{2\pi}\int u_{s'}ds.\tag{3}\]
\emph{Thus, to find the value of \(2\pi\cdot u(x, y)\), multiply the arc element \(ds\) by the boundary value \(u_{s'}\) at the other endpoint of the chord determined by the position of \(ds\) and the point \(x\), \(y\), and integrate the resulting differential \(u_{s'}ds\) over the circumference of \(K\).} A moment's thought about this picture is enough to see that as the point \(x\), \(y\) approaches a boundary point of \(K\), \(u(x, y)\) passes continuously into just the value prescribed there. The problem before us really is solved, then, by the potential \(u(x, y)\) given in (2)\Fn{Whether the potential \(u(x, y)\) defined in the interior of \(K\) also has partial derivatives with respect to \(x\) and \(y\) on the boundary of this region, and satisfies the differential equation (2) \Go{en-f-I-505}{p. 505} there as well, clearly depends on the boundary values chosen. There is no need, though, for us to go into more particular questions of this sort here. Instead, cf. on this point the paper by Schwarz just mentioned, \emph{Zur Integration der partiellen Differentialgleichung \(\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0\)}, Crelle's Journ. vol. 74 (1871) or Ges. Abh. II, p. 184, and also the paper by Prym, \emph{Zur Integration der partiellen Differentialgleichung \(\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0\)}, in Crelle's Journal, vol. 73 (1871).}.

\NFolio{I}{514}The case in which a point of discontinuity of the kind we are considering is prescribed for \(u\) in the interior of \(K\) is now easily dealt with. Let \(u\) be discontinuous at the point \(z_0\) of \(K\) in the same way as the real part of \(\frac{c}{z-z_0}\). This real part \(u'\) gives a potential on \(K\) whose boundary values we will denote by \(u_s'\), while the boundary values prescribed for \(u\) are called \(u_s\) as before. By subtracting the two sets of boundary values we form a third, \(u_s^{(0)}=u_s-u_s'\), and use the rule we have just found to construct the everywhere continuous potential \(u^{(0)}\) on \(K\) corresponding to these boundary values \(u_s^{(0)}\). \emph{Then clearly}
\[u=u'+u^{(0)}\tag{4}\]
\emph{is the potential we seek, and its existence is proved.}

\SecHead{\SecMark{1-3-1-s7}{§ 7. Description of the method of combination in a special case}}{§ 7.}{Description of the method of combination in a special case.}
To give a brief account of the \emph{method of combination} as well, let us suppose that the two regions denoted by \(B_1\) and \(B_2\) two sections back are simply circles \(K_1\), \(K_2\) that intersect at two points \(P\), \(Q\) (cf. \Go{en-fig-1-093}{Fig. 93}). As we have just seen, we can in fact solve the boundary value problem for \(K_1\) and \(K_2\) separately. For the potentials on \(K_1\) and \(K_2\) it is particularly useful now to return to the geometric interpretation of potentials described at the end of \Go{en-1-3-1-s4}{§ 4} (\Go{en-f-I-506}{p. 506}). So we picture a single potential, say one on \(K_1\), as a surface suspended over \(K_1\) and stretched on a boundary curve hanging over the boundary of \(K_1\). Here, for simplicity, we prescribe no points of discontinuity inside \(K_1\) (or \(K_2\)) for the potentials we are to construct, so each of the surfaces we have in mind is completely determined by specifying its boundary curve suspended over the circumference of \(K_1\).

\Figure{1-093}{Fig.~93.}
\NFolio{I}{515}Before we go on, we must first point out one more property of our potentials. We will sketch it at once, using the corresponding surfaces to make it easy to picture. \emph{The two points of a given surface with greatest and least ordinate \(z\) are always found on its boundary, that is, over the circumference of \(K_1\), never in the interior of the surface}\Fn{Neumann, p. 395; cf. also our discussion above of the hyperbolic curvature throughout these surfaces (\Go{en-f-I-507}{p. 507}).}. The variations in height of our surface over the boundary of \(K_1\) thus even out more and more as we go into the interior. In particular, draw any curve through the interior of the surface. The ratio of the difference between the ordinates \(z\) of the highest and lowest points of the surface along this curve to the corresponding difference on the boundary has as its numerical value a \emph{proper} fraction differing from unity by a \emph{finite} amount\Fn{For a fuller account and a proof of these statements, cf. Neumann, ch. 16 \Go{en-1-3-1-s3}{§ 3}, \Go{en-f-I-397}{p. 397} ff.}. We hardly need to add that these remarks, made in the first instance for \(K_1\), of course apply in exactly the same way to \(K_2\).

As already indicated in \Go{en-fig-1-093}{Fig. 93}, let \(b\) be the region covered by both \(K_1\) and \(K_2\), and let \(B\) be the larger region formed by merging \(K_1\) and \(K_2\) along \(b\). For the arcs cut off by the points \(P\) and \(Q\) on the two circumferences, we adopt the labels \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) given in the figure. Now we are given a continuous assignment of real values along the boundary of \(B\), which consists of \(\alpha\) and \(\delta\); we denote the values by \(u_\alpha\) along \(\alpha\) and by \(u_\delta\) along \(\delta\). Our task is \emph{to form a potential that is everywhere continuous and single-valued on \(B\) and passes continuously into these boundary values \(u_\alpha\), \(u_\delta\).} To solve it we proceed as follows.

Let us plot the values \(u_\alpha\) as ordinates along \(\alpha\). Next, along \(\gamma\) choose an arbitrary continuous assignment of real values \(u_\gamma\), requiring only that they pass continuously into the values \(u_\alpha\) across \(P\) and \(Q\), and set up the values \(u_\gamma\) as ordinates as well. We have thus drawn a boundary curve over the circumference of \(K_1\), and on it we now stretch the surface that represents the corresponding potential \(u^{(1)}\). Let \(u_\beta^{(1)}\) denote the values of \(u^{(1)}\) along \(\beta\) taken together; with \(u_\delta\) they form a continuous assignment of real values prescribed along the boundary of \(K_2\). We now stretch the surface corresponding to these boundary values \NFolio{I}{516}over \(K_2\) to represent the potential \(u^{(2)}\); this surface will then be fastened above \(\beta\) to the one we have just stretched over \(K_1\). Reversing the roles, we now denote the values of \(u^{(2)}\) above \(\gamma\) by \(u_\gamma^{(2)}\), and in \(u_\alpha\) and \(u_\gamma^{(2)}\) we have a set of boundary values we can use for \(K_1\). For these values we stretch a new surface over \(K_1\), corresponding to a potential \(u^{(3)}\). We then use this potential just as we used \(u^{(1)}\), to find a new potential \(u^{(4)}\) for \(K_2\), and so on. This construction of potentials alternately for \(K_1\) and \(K_2\) by the rule we have described is precisely the method of combination we wanted to illustrate here\Fn{The basic idea of this method comes from mathematical physics. Recall, for example, how we picture the electrical charging of two conducting bodies that act on each other by induction.}.

Indeed, the first thing we can now prove is that the process we have described is \emph{convergent}. Over \(K_1\) we have stretched a succession of surfaces representing the potentials \(u^{(1)},\penalty300  u^{(3)},\penalty300  u^{(5)},\penalty300  \cdots\). The difference between two successive surfaces, we claim, dies away more and more as we go further along the succession. These surfaces thus approach a certain position of rest, \emph{which defines on \(K_1\) a single-valued, everywhere continuous function \(u^{(\infty)}=u_1\) of \(x\) and \(y\).} For consider the difference \(U^{(2k-1)}=u^{(2k+1)}-u^{(2k-1)}\) between two successive potentials and set, correspondingly, \(U^{(2k)}=u^{(2k+2)}-u^{(2k)}\) for the region \(K_2\). The difference \(U^{(2k-1)}\) is represented by a surface stretched over \(K_1\). On the left in \Go{en-fig-1-093}{Fig. 93} this surface is fastened to the arc \(\alpha\) itself, but on the right, along \(\gamma\), it may rise above the \(xy\)-plane or sink below it. From our earlier remarks on surfaces of this kind, the variations in height of this surface \(U^{(2k-1)}\) along \(\beta\) are smaller than those along \(\gamma\). But it is just above \(\beta\) that the surface of \(U^{(2k)}\) is attached to the surface of \(U^{(2k-1)}\), while on the other side the surface of \(U^{(2k)}\) is stretched on the arc \(\delta\) itself. We now reason the other way around: the variations in height of this latter surface above \(\gamma\) are smaller than those it shows along \(\beta\). But above \(\gamma\) the surface of \(U^{(2k+1)}\) is in turn attached to this surface, so the conclusion is easy to see: the surface of \(U^{(2k+1)}\), which is also stretched on the arc \(\alpha\) on the left, shows smaller variations in height along \(\gamma\) than the surface of \(U^{(2k-1)}\). If \NFolio{I}{517}we denote the vertical difference between the highest and lowest points of these surfaces along \(\gamma\) by \(M(U_\gamma^{(2k+1)})\) and \(M(U_\gamma^{(2k-1)})\), respectively, we have
\[M(U_\gamma^{(2k+1)})\leqq eM(U_\gamma^{(2k-1)}),\tag{1}\]
and we should particularly emphasize that \(e\) can be taken here to be a proper fraction independent of \(k\), differing from unity by a finite amount. We can now clearly represent the potential \(u^{(2k+1)}\) defined for \(K_1\) by the series
\[u^{(2k+1)}=u^{(1)}+U^{(1)}+U^{(3)}+\cdots+U^{(2k-1)}.\tag{2}\]
But since, as we know, the greatest and least values of a potential on \(K_1\) are always found on the boundary of \(K_1\), it follows from (1) that even as the number \(k\) grows without bound, the series in (2) has a finite sum \(u^{(\infty)}=u_1\) throughout the region \(K_1\); for this holds along the entire boundary of \(K_1\).

More precisely, by an argument we cannot reproduce here\Fn{Cf. Neumann, p. 432 ff.}, (1) shows that the sum \(u_1\) is everywhere continuous and single-valued in \(K_1\) and satisfies the differential equation (2) \Go{en-f-I-505}{p. 505}. Indeed, this last point is by no means proved just by showing that \(u_1\) is finite. It is true that the potentials \(U^{(1)},\penalty300  U^{(3)},\penalty300  U^{(5)},\penalty300  \cdots\), or, as we shall call them in a moment, the surfaces \(U^{(1)}, U^{(3)}, \cdots\), grow flatter and flatter when taken separately. Yet in their sum (2) they could make up a surface \(u^{(2k+1)}\) that grows more and more wavy as \(k\) increases, until at \(k=\infty\) it becomes a surface that shows variations in height in every finite part, however small. Then \(u_1\) would in general have no derivatives with respect to \(x\) and \(y\) and could not, therefore, be an integral of the differential equation (2) \Go{en-f-I-505}{p. 505}. This possibility is ruled out, however, as the reader can see l. c., so we can state the theorem: \emph{\(u_1\) is a single-valued potential, continuous everywhere on \(K_1\).} --- An entirely analogous argument proves the same for the quantity \(u_2\), which the succession of potentials \(u^{(2)},\penalty300  u^{(4)},\penalty300  u^{(6)},\penalty300  \cdots\) approaches more and more closely.

To finish, notice now that the potentials \(u^{(1)}\), \(u^{(2)}\), \(u^{(3)}\), \(\cdots\) are all defined on the region \(b\) with boundary curves \(\beta\) and \(\gamma\). For arbitrary \(k\), let us denote the \NFolio{I}{518}difference between \(u^{(2k)}\) and \(u^{(2k-1)}\) by \(\overline{U}^{(k)}\) and look more closely at how it behaves over the region \(b\). Since \(u^{(2k)}\) and \(u^{(2k-1)}\) have the same values along \(\beta\), at every point of this circular arc \(\overline{U}^{(k)}=u^{(2k)}-u^{(2k-1)}=0\). Along \(\gamma\), \(u^{(2k-1)}\) is everywhere equal to \(u^{(2k-2)}\); so here
\[\overline{U}^{(k)}=u^{(2k)}-u^{(2k-2)}=U^{(2k-2)},\]
and we now know that as \(k\) grows without bound, the values of \(U^{(2k-2)}\) converge to zero throughout the region \(K_2\) and hence at every point of the curve \(\gamma\) as well. The potential \(\overline{U}^{(\infty)}=u_2-u_1\) will therefore vanish on the entire boundary of \(b\), and thus at every interior point of this region as well. Since, then, \(u_1\) and \(u_2\) agree on the region \(b\) covered by both \(K_1\) and \(K_2\), \emph{taken together they form a single potential, defined on the whole region \(B\), single-valued and everywhere continuous. That this is just the potential we wanted} follows at once from our initial discussion.

In this way we have brought out, in a special case, all the points that prove sufficient for a full proof of the existence theorem as well. This is indeed what one finds in studying Neumann's work.

\SecHead{\SecMark{1-3-1-s8}{§ 8. Construction of potentials of the third and first kinds}}{§ 8.}{Construction of potentials of the third and first kinds.}
Returning now to our arbitrarily chosen Riemann surface \(F_n\), we may assume after our digression that a single-valued potential of the second kind \(u\) does in fact exist on it, discontinuous only at one point of \(F_n\) lying over the arbitrarily chosen position \(z_0\), where it behaves like the real part of \(\frac{c}{z-z_0}\). It is easy now to transform this potential \(u\) so that we can find from it, without difficulty, the potentials of the first and third kinds on \(F_n\). To do so, multiply \(u\) by the infinitely small \emph{real} number \(da\) and set \(uda=u_{z_0}\); on the other hand, write the product of the finite complex constant \(c\) with \(da\) as the complex differential \(dz_0=cda\). We see at once: \emph{The elementary potential \(u_{z_0}\) is everywhere single-valued and continuous on \(F_n\) except at that point over \(z_0\), and is of the same order of magnitude as \(dz_0\); at the one point just excepted, however, it behaves like the real part of \(\frac{dz_0}{z-z_0}\).} Let us emphasize expressly that this \NFolio{I}{519}elementary potential \(u_{z_0}\) is uniquely determined by the differential \(dz_0\) and the specification of its point of discontinuity on \(F_n\) (cf. \Go{en-f-I-510}{p. 510}).

To get back now to quantities of finite order, we must add together infinitely many such potentials \(u_{z_0}\). We will do just that here in two characteristically different ways. First lay off the differential \(dz_0\) on the surface \(F_n\) at the point of discontinuity \(z_0\) of \(u_{z_0}\), and from now on call the line element leading from the point at \(z_0\) to the neighboring point \((z_0+dz_0)\) the axis of the potential \(u_{z_0}\). This axis is then completely determined by its starting point on \(F_n\), its length, and its direction, and we note further \emph{that the elementary potential of the second kind \(u_{z_0}\) is itself uniquely determined by specifying its axis.} On the one hand, let us now arrange infinitely many elementary potentials of our kind in succession so that the starting point of the axis of each potential coincides with the endpoint of the axis of the one before it. All the axes in question will then make up a broken line, say as shown in \Go{en-fig-1-094}{Fig. 94}, leading from \(z_0=a\) to \(z_0=b\). We will call this, for short, an “axial” arrangement of elementary potentials \(u_{z_0}\). On the other hand, take the axes we have just used and imagine every one of them turned, say about its starting point, through 90° in the direction of increasing angles. The line already drawn from \(z_0=a\) to \(z_0=b\) is now lined with axes all running perpendicular to it, as \Go{en-fig-1-095}{Fig. 95} shows. In this case we speak of a “transverse” arrangement of the potentials belonging to these axes\Fn{Cf. Klein's remarks in the 21\textsuperscript{st} volume of Mathem. Ann., p. 161 and 162, especially on how the two procedures we have in mind are related to mathematical physics (the arrangement of magnetic molecules in a row). In Neumann (ch. 18) the existence proof is not directed first at the elementary potential of the second kind, but rather at the potentials of the third kind, which we construct only afterward, from those of the second kind.}.

\Figure{1-094}{Fig.~94.}
\Figure{1-095}{Fig.~95.}
The axial arrangement can now be dealt with very simply. Let the chain of axes joined together begin, as we already assumed, at \(z_0=a\) and end at \(z_0=b\), while \NFolio{I}{520}between these two points it follows the course shown schematically in \Go{en-fig-1-094}{Fig. 94}. Adding all the corresponding elementary potentials of the second kind gives the potential \(u_{a, b}\), which we can write as the integral
\[u_{a, b}=\int\limits_{z_0=a}^{z_0=b}u_{z_0},\tag{1}\]
taken along the path shown in \Go{en-fig-1-094}{Fig. 94}. To study the behavior of the potential \(u_{a, b}\) in the neighborhood of the path of integration, we must go back to the behavior of each elementary potential \(u_{z_0}\) at its point of discontinuity. Clearly, as far as discontinuities are concerned, \(u_{a, b}\) behaves like the real part of the integral
\[\int\limits_{z_0=a}^{z_0=b}\frac{dz_0}{z-z_0}.\]
But
\[\int\limits_{z_0=a}^{z_0=b}\frac{dz_0}{z-z_0}=\log\left(\frac{z-a}{z-b}\right),\tag{2}\]
so the real part in question is single-valued everywhere in the neighborhood of the path of integration, and continuous there too except at the two points \(z=a\) and \(z=b\), where it is discontinuous like the real part of \(\log(z-a)\) and of \(-\log(z-b)\), respectively. And since \(u_{a, b}\) is in any case single-valued and continuous in all other parts of the surface \(F_n\), we arrive at the result: \emph{An axial arrangement of elementary potentials of the second kind \(u_{z_0}\) gives a single-valued potential of the third kind on \(F_n\) with two logarithmic points of discontinuity, at the starting point and the endpoint of the chain of axes.}

This suggests a new way to look at the elementary potential of the second kind. If in \(u_{a, b}\) we give \(a\) and \(b\) the special values \(z_0\) and \((z_0+dz_0)\), respectively, then \(u_{a, b}\) clearly goes back to the elementary potential of the second kind \(u_{z_0}\). \emph{We can therefore think of the latter as a single-valued potential of the third kind with two logarithmic points of discontinuity infinitely close together.} This way of looking at it makes it particularly easy to see why, in the arrangement carried out in (1), all the points of discontinuity cancel in the interior of the path of integration, while just one logarithmic point of discontinuity remains at the beginning and one at the end.

To carry out the transverse arrangement now, using \Go{en-fig-1-095}{Fig. 95}, we must first equip ourselves with the \NFolio{I}{521}single-valued elementary potentials \(u_{z_0}'\) that agree with the potentials used in (1) in the location of their points of discontinuity, but have all their axes turned through 90°. These potentials \(u_{z_0}'\) are easy to find. The complex constant denoted by \(c\) at the beginning of the section was, in fact, entirely arbitrary. So just put \(ic\) in place of \(c\), and correspondingly \(idz_0\) in place of \(dz_0\), and repeat the steps above. In place of \(u_{z_0}\) we then arrive at just the quantities we wanted, \(u_{z_0}'\). We thus have the result: \emph{The elementary potential \(u_{z_0}'\) is everywhere single-valued and continuous on \(F_n\) except at the point over \(z_0\), and is of the same order as \(dz_0\); at the point just excepted, however, it behaves like the real part of \(\frac{idz_0}{z-z_0}\).}

If we now arrange the potentials in succession along the path already used in (1) and include a suitable numerical factor, we get:
\[u_{a, b}'=\frac{-1}{2\pi}\int\limits_{z_0=a}^{z_0=b}u_{z_0}'.\tag{3}\]
To investigate this integral, first imagine the surface \(F_n\) cut open along the path of integration, with the variable \(z\) not allowed to pass through the cross-cut. Let us call the Riemann surface prepared in this way \(F_n'\) for short. Without asking at once for the values of the integral at points of the path of integration itself, we have in any case a single-valued continuous potential \(u_{a, b}'\) on all other parts of \(F_n'\). But notice that at opposite points of the cross-cut this single-valued potential \(u_{a, b}'\) on \(F_n'\) will show a constant difference in value of 1; for in this respect, as we can easily see, \(u_{a, b}'\) must behave on \(F_n'\) just like the real part of
\[\frac{-1}{2\pi}\int\limits_{z_0=a}^{z_0=b}\frac{idz_0}{z-z_0}=\frac{-i}{2\pi}\log\frac{z-a}{z-b}.\tag{4}\]
Now form from \(u_{a, b}'\) the infinitely many functions \(u_{a, b}'\pm 1\), \(u_{a, b}'\pm 2\), \(\cdots\), all single-valued on \(F_n'\). Joined in a suitable order, they clearly give us the infinitely many branches of a potential continuous everywhere on the uncut surface. It thus remains continuous, as we wish to emphasize in particular (on the basis of formula 4), even at the two points \(z=a, b\). We see \emph{that we have arrived in this way at a many-valued potential} \NFolio{I}{522}\emph{of the third kind}, which changes by \(+1\) on a positive circuit around the point \(z=a\) and by \(-1\) on a positive circuit around \(z=b\), \emph{and whose single branch \(u_{a, b}'\) found at first is greater by \(+1\) on the right bank of the cross-cut drawn above than on the left}\Fn{We imagine traversing this cross-cut in the direction from \(a\) to \(b\), so that the arrows in \Go{en-fig-1-095}{Fig. 95} point from the right bank to the left.}.

We are now led to essentially new results if, for the path of integration we have used repeatedly here, we take a period path of \(F_n\), \emph{so that we must assume the genus \(p\) of our \(F_n\) to be greater than zero.} With the axial arrangement, the point of discontinuity that appears at the starting point of the path when we begin the integration is exactly canceled when we complete it, so that the potentials \(u\) and \(u'\) arising in the two cases are \emph{finite and continuous on the whole surface \(F_n\).} We see at once that \(u\) is single-valued even on the uncut \(F_n\) and so, by a theorem we are about to prove, is identically equal to a constant. \emph{In contrast, in \(u'\) we have a potential that is single-valued on the Riemann surface \(F_n\) cut open along the path of integration, but that has a constant difference in value of \(+1\) along the cross-cut.} On the uncut \(F_n\), then, we have in \(u'\) a potential \emph{that is indeed continuous everywhere but is no longer single-valued: instead, corresponding to that constant difference in value, it has the period \(+1\).} In \(u'\) we have thus found a potential of the \emph{first} kind on \(F_n\), and from here it will be easy to form all such potentials\Fn{We might also consider what happens if we carry out the transverse arrangement (3) along a closed curve that divides \(F_n\) into two separate pieces. We then clearly have at first two separate, everywhere continuous functions for the two regions, differing by \(+1\) along that closed curve. But these functions must now be mere constants. For if we increase one of the functions by \(+1\), then together they give a single-valued potential continuous on the whole surface, and such a potential is a constant. This also makes it clear why the discussion in the text assumes \(p>0\).}.

From the potentials of the first and second kinds we have now found, we shall go straight back to the integrals of those kinds. We put off the corresponding passage to the integrals of the third kind until later.

\NFolio{I}{523}\SecHead{\SecMark{1-3-1-s9}{§ 9. Two lemmas on potentials and integrals of the first kind}}{§ 9.}{Two lemmas on potentials and integrals of the first kind.}
To survey all the integrals of the \emph{first} kind on our arbitrarily chosen surface \(F_n\), we need to look a little more closely at the corresponding potentials themselves. We pause here, then, to prove two lemmas, the first of which we have already used repeatedly. For these considerations about potentials and integrals of the \emph{first} kind we assume, of course, as we have said, that the genus of \(F_n\) satisfies \(p>0\). Where necessary, let us use a normal system of cross-cuts (cf. \Go{en-fig-1-091}{Fig. 91}, \Go{en-f-I-495}{p. 495}) to cut open \(F_n\); for short, we denote the surface cut open in this way by \(F_n'\).

To prove these lemmas, let \(w=u+iv\) be any function that is single-valued and continuous throughout a region marked off on \(F_n\). Elementary considerations\Fn{This is a special case of what is called Green's theorem, cf. Neumann p. 26.} then give the identity
\[\int\int\left\{\left(\frac{\partial u}{\partial x}\right)^2+\left(\frac{\partial u}{\partial y}\right)^2\right\}dxdy=\int udv,\tag{1}\]
where the integral on the left is taken over the entire interior of the region in question, and the integral on the right around its entire boundary in the positive direction. We will specialize formula (1) by taking \(u\) to be a potential of the first kind and thus \(v\) to be its conjugate potential of the first kind, and by choosing the cut surface \(F_n'\) as the region. The boundary in question is then made up of the lines \(a_k\), \(b_k\), \(c_k\) in \Go{en-fig-1-091}{Fig. 91}, \Go{en-f-I-495}{p. 495}, and in each case we traverse the left bank in the direction of the arrow and the right bank in the opposite direction.

Here we can first easily prove \emph{that a potential of the first kind that is single-valued on \(F_n\) is identically equal to a constant,} a theorem we have already used repeatedly. For suppose that \(u\) is a single-valued potential of the first kind on \(F_n\). Of course we must initially treat the conjugate potential \(v\) as a many-valued potential of the first kind, but its many-valuedness is limited to the possible addition of periods. Consider two line elements on the path of integration around the boundary of \(F_n'\) that lie directly opposite each other on \NFolio{I}{524}one of the lines \(a_k\), \(b_k\), \(c_k\). For both elements \(u\) has the same value, whereas \(dv\) has in one element just the opposite value from that in the other. After all, the direction of integration in one element is just the opposite of that in the other, and \(dv\) as such is single-valued on our surface. We see that the contributions of the two elements to our integral just cancel each other, and it follows at once that in the present case the right-hand side of (1) vanishes. But the integral on the left-hand side of (1) is made up, as we can see, entirely of real, nonnegative differentials. We conclude at once that in our case they must all vanish without exception. Thus \(\frac{\partial u}{\partial x}=\frac{\partial u}{\partial y}=0\) over the entire surface, that is, \(u\) is identically equal to a constant, as we claimed.

By the same means we can now prove the following theorem, which we shall also use often: \emph{An integral of the first kind \(w=u+iv\) on \(F_n\) that always yields an integral value of zero when taken along any one of the \(p\) curves \(b_k\), or, in other words, has no differences in value along the cross-cuts \(a_k\) when restricted to the cut surface \(F_n'\), is identically equal to a constant.}

Indeed, for the potentials \(u\), \(v\) now in question, the right-hand side of (1) will again vanish if we use the same path of integration as before. For the parts of the path formed by the banks of the lines \(a_k\), \(c_k\), the situation is in fact exactly as in the case we have just discussed. Consider next the two stretches of our path given by the two banks of the line \(b_k\), say. In two opposite elements on the left and right of \(b_k\), let the real part of our integral \(w\) have values \(u\) and \((u+\tau)\), respectively, so that \(\tau\) is a constant fixed along the cut \(b_k\). If, further, the differential of the imaginary part of the integral \(w\) in the element on the left is \(dv\), then on the right it has the value \(-dv\) (since again the direction of integration on the right is the opposite one), and the two elements together contribute the amount
\[udv-(u+\tau)dv=-\tau dv\]
to the boundary integral on the right-hand side of (1). Thus the whole line \(b_k\) (that is, both its banks) contributes \(-\tau\int\limits_{b_k}dv\) to the right-hand side of (1), where this integral is now to be taken in \NFolio{I}{525}the direction of the arrow in \Go{en-fig-1-091}{Fig. 91}, \Go{en-f-I-495}{p. 495}, along the closed line \(b_k\). But by our hypothesis this last integral \(\int dv\) itself is identically zero, since it gives the difference in value that \(v\), restricted to \(F_n'\), has along \(a_k\). The right-hand side of (1) therefore vanishes again, which confirms our assertion.

\SecHead{\SecMark{1-3-1-s10}{§ 10. The 2p potentials and the p integrals of the first kind on Fₙ}}{§ 10.}{The \(2p\) potentials and the \(p\) integrals of the first kind on \(F_n\).}
The potential of the first kind \(u\) that we found on our arbitrarily chosen \(F_n\) at the end of the section before last becomes a single-valued function of the point on the surface if we cut the surface open again along the period path we used then and restrict \(u\) to the resulting cut surface. On the right bank of the cut, \(u\) then takes values that each exceed the value at the opposite point by \(+1\).

For the period path in question we now take, in turn, the \(2p\) closed lines \(a_k\), \(b_k\), and find a corresponding set of \(2p\) potentials \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\), with \(u_k\) belonging to the line \(a_k\) and \(u_{p+k}\) to \(b_k\) in the sense just recalled. So, to emphasize it once more, \(u_1\) is to be single-valued on \(F_n'\) and have a nonvanishing difference in value (namely \(+1\)) at the cut \(a_1\) alone, and so on. We note \emph{that the \(2p\) potentials of the first kind \(u_1, u_2, \cdots\) thus introduced are determined by their periodicity properties up to additive constants.} For if there is a potential of the first kind \(u_1'\) with the same periodicity properties as \(u_1\), then \((u_1'-u_1)\) is single-valued throughout \(F_n\) and so, by the lemma we have just proved, is identically equal to a constant.

We now claim further: \emph{There is a potential of the first kind \(u\) on \(F_n\) which, when restricted to \(F_n'\), has at the \(2p\) cuts \(a_k\), \(b_k\) an arbitrarily chosen set of \(2p\) real differences in value \(A_k\), \(B_k\)}\Fn{As before, by \(A_k\), \(B_k\) we always mean the excess of the values on the right bank of the cross-cut in question over those on the left bank.}; \emph{this potential \(u\) is determined up to an additive constant.} The latter point follows at once from the argument we just used for \(u_1\). The existence of the potential \(u\), however, follows at once by expressing it in terms of \NFolio{I}{526}the potentials \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\) just constructed. Indeed, the expression is
\[u = \sum_{k=1}^{p}(A_k u_k + B_k u_{p+k}) + C,\tag{1}\]
where \(A_k\), \(B_k\) are the chosen real numbers and \(C\) denotes the real constant that remains arbitrary.

Thus, on the one hand, all the potentials of the first kind on \(F_n\) can be expressed linearly in terms of the \(2p\) potentials \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\); on the other hand, these in turn form, as we should emphasize here, \emph{a system of linearly independent quantities.} For suppose that the following linear identity with real coefficients held between them:
\[\sum_{k=1}^{p}(\alpha_k u_k + \beta_k u_{p+k}) = c. \tag{2}\]
Just follow the left-hand side of (2) on \(F_n'\) as a potential of the first kind. It will have the differences in value \(\alpha_k\), \(\beta_k\) at the cuts \(a_k\), \(b_k\), respectively. But since it is to be identically equal to \(c\) on the whole of \(F_n\), it follows that
\[\alpha_k = \beta_k = 0,\]
and hence also that \(c=0\). No identity (2) can therefore hold\Fn{We hardly need to emphasize that a system of \(2p\) linearly independent potentials of the first kind can be chosen in a great many other ways. Any system of \(2p\) linear functions of \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\) with real coefficients gives such a system, provided only that the determinant of order \(2p\) of the resulting coefficients of the \(u_k\) has a nonzero value.}.

To get to the integrals of the first kind themselves, let \(v_k\) be the potential of the first kind conjugate to the potential just denoted by \(u_k\). We first form the \(2p\) integrals of the first kind belonging to \(F_n\),
\[w_k = u_k + iv_k,\]
and from what we have just said about the potentials we get the theorem: \emph{Every integral of the first kind \(w = u + iv\) belonging to \(F_n\) can be written (and in only one way), with real coefficients \(A_k\), \(B_k\), in the form}
\[w = \sum_{k=1}^{p}(A_k w_k + B_k w_{k+p}) + C',\tag{3}\]
\emph{where \(C'\) is a constant, in general complex.} For the potential \(u\) that is the real part of \(w\) can be expressed as in (1), and the conjugate \NFolio{I}{527}potential \(v\) can then be expressed in the same form in terms of the \(v_k\), except that the constant term may have a different value. From these two expressions it is easy to put together formula (3).

Now the integrals of the first kind, whose full set we have found in this way, are “complex” functions on \(F_n\), and it is entirely fitting that we should now wish to use complex coefficients as well, in place of the real ones we just used in (3). Then it may very well be that we do not need all \(2p\) integrals \(w_1,\penalty300  w_2,\penalty300  \cdots,\penalty300  w_{2p}\) to express all the integrals of the first kind on \(F_n\) linearly. To make this clear, imagine selecting from the list of the \(w\) a system of \(q\leqq 2p\) integrals that are themselves still linearly independent but suffice to express any \((q+1)\)st integral of the first kind on \(F_n\) linearly. Let us call these \(q\) integrals \(w_1',\penalty300  w_2',\penalty300  \cdots,\penalty300  w_q'\), say. Our first task, then, is to find the value of the number denoted here by \(q\).

To that end, notice that any integral of the first kind \(w = u + iv\) on \(F_n\) can in any case be expressed linearly in terms of the \(q\) integrals \(w_l' = u_l' + iv_l'\) in only one way, in the form
\[u + iv = \sum_{l=1}^{q}(\alpha_l + i\beta_l)(u_l' + iv_l') + c_1 + ic_2.\]
Identifying \(u\) with the real part of the right-hand side, we find that an arbitrary potential of the first kind \(u\) can be expressed in \emph{one and only one} way in terms of the \(2q\) potentials \(u_l'\), \(v_l'\). This makes it clear that \(q=p\): since the expression of \(u\) in terms of the \(2q\) potentials \(u_l'\), \(v_l'\) is possible at all, we must have \(2q\geqq 2p\); on the other hand, since it can be given in only \emph{one} way, the \(u_l'\), \(v_l'\) must be linearly independent, so that \(2q\leqq 2p\)\Fn{All this follows at once from the results about potentials of the first kind found at the beginning of this section.}. We have thus proved: \emph{From all the integrals of the first kind belonging to \(F_n\) we can select (and again in a great many ways) a system of \(p\) linearly independent integrals, in terms of which any \((p+1)\)st can be expressed linearly with constant coefficients.} In the next section we shall introduce a particularly convenient system of \(p\) linearly independent integrals of the first kind.

\NFolio{I}{528}\SecHead{\SecMark{1-3-1-s11}{§ 11. The p normal integrals of the first kind on Fₙ}}{§ 11.}{The \(p\) normal integrals of the first kind on \(F_n\).}
The two lemmas in the section before last suggest a very striking comparison between the potentials and the integrals of the first kind on \(F_n\).

Of all the potentials of the first kind on the surface \(F_n\) we can choose \(2p\) in all that are linearly independent, and of all the integrals of the first kind we can likewise choose \(p\) in all. There is a potential of the first kind \(u\) on \(F_n\) that, restricted to \(F_n'\), has arbitrarily chosen real differences in value\Fn{These differences in value could always be called periods of \(u\), as we would like to recall here in passing.} along the \(2p\) lines \(a_k\), \(b_k\); these differences in value determine \(u\) up to an additive constant. In particular, we defined the \(2p\) linearly independent potentials \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\) by their differences in value so that, as we discussed in detail above, they were assigned in a characteristic way to the \(2p\) curves \(a_k\), \(b_k\). \emph{In just the same way the integrals of the first kind can be assigned to half the cross-cuts, say to the \(p\) lines \(a_k\)}, as we will now explain in more detail. First notice \emph{that an integral of the first kind \(w\) is itself determined up to a constant by the \(p\) differences in value that it has along the lines \(a_k\) when restricted to \(F_n'\).} Indeed, this follows from the second lemma of \Go{en-1-3-1-s9}{§ 9} just as the analogous theorem for the potentials follows from the first lemma there. Here the analogy would be complete if we could choose the \(p\) differences in value at the lines \(a_k\) arbitrarily (real or complex) and then always be sure of the existence of a corresponding integral of the first kind on \(F_n\). We really can do this, as we will prove here by introducing a system of \(p\) “normal integrals” of the first kind.

Let \(w_1,\penalty300  w_2,\penalty300  \cdots,\penalty300  w_p\) denote a system of \(p\) linearly independent integrals of the first kind on \(F_n\). Let any one of them, \(w_k\), when restricted to \(F_n'\), have the difference in value \(\mathsf{A}_{ik}\) along the curve \(a_i\). The determinant of order \(p\), \(|\mathsf{A}_{ik}|\), formed from these \(p^2\) numbers \(\mathsf{A}_{ik}\), must, we claim to begin with, have a nonzero value. For if it were zero, by familiar theorems we could find \(p\) constants \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_p\), not all zero, such that for all \(p\) values of \(i\) we would have
\[c_1\mathsf{A}_{i1} + c_2\mathsf{A}_{i2} + \cdots + c_p\mathsf{A}_{ip} = 0.\]
But the left-hand sides of these \(p\) equations give the differences in value of the integral \((c_1w_1 + c_2w_2 + \cdots + c_pw_p)\) at the \NFolio{I}{529}cross-cuts \(a_i\). Since all these differences in value vanish, this integral is, by \Go{en-1-3-1-s9}{§ 9}, identically equal to a constant, say \(-c_0\), so that an equation with coefficients not all zero would hold identically:
\[c_0 + c_1w_1 + \cdots + c_pw_p = 0.\]
But this contradicts the assumption that the \(w\) are linearly independent, and so necessarily \(|\mathsf{A}_{ik}|\gtrless 0\).

We now form a new system of \(p\) integrals of the first kind for \(F_n\):
\[\begin{array}{l} j_1 = c_{11}w_1 + c_{12}w_2 + \cdots + c_{1p}w_p, \\ j_2 = c_{21}w_1 + c_{22}w_2 + \cdots + c_{2p}w_p, \\ \hdotsfor{1} \\ j_p = c_{p1}w_1 + c_{p2}w_2 + \cdots + c_{pp}w_p, \end{array}\tag{1}\]
with the \(p^2\) coefficients \(c\) to be determined as follows. We require that each integral \(j_i\), when restricted to \(F_n'\), have a nonzero difference in value at only one of the \(p\) cuts \(a\), namely at \(a_i\), and that this difference be \(+1\). The \(p\) coefficients \(c_{i1},\penalty300  c_{i2},\penalty300  \cdots,\penalty300  c_{ip}\) must accordingly satisfy the \(p\) linear equations
\[\begin{aligned} & c_{i1}\mathsf{A}_{k1} + c_{i2}\mathsf{A}_{k2} + \cdots + c_{ip}\mathsf{A}_{kp} = 0, \quad k\gtrless i, \\ & c_{i1}\mathsf{A}_{i1} + c_{i2}\mathsf{A}_{i2} + \cdots + c_{ip}\mathsf{A}_{ip} = 1.\end{aligned}\]
But these determine the \(c_{i1},\penalty300  c_{i2},\penalty300  \cdots,\penalty300  c_{ip}\) uniquely, since the determinant satisfies \(|\mathsf{A}_{ik}|\gtrless 0\), as we have just seen.

We can now easily check that the \(p\) integrals (1) found in this way form a system of linearly independent quantities. We will call them simply \emph{the normal integrals of the first kind on \(F_n\)}\Fn{Clearly, they are determined as soon as we fix the normal system of cross-cuts. But this system can be chosen in infinitely many ways in the general case too, just as we already saw for \(p=1\) (cf. \Go{en-f-I-28}{p. 28} ff.). Accordingly, systems of normal integrals of the first kind on \(F_n\) can be fixed in infinitely many ways as well. --- Unfortunately, we cannot go into this important subject more closely here.}. These \(p\) normal integrals \(j\) stand in just the same relation to the \(p\) cross-cuts \(a_i\) as the potentials \(u_1,\penalty300  u_2,\penalty300  \cdots,\penalty300  u_{2p}\) of the preceding section do to the \(2p\) curves \(a_i\), \(b_i\). The analogy between potentials and integrals of the first kind thus really does hold to the extent we indicated at the beginning of this section.

We do not know in advance just what differences in value the \(j\), considered on \(F_n'\), have at the cross-cuts \(b\). \NFolio{I}{530}If we should happen to need them, we will denote them by \(\tau_{ik}\); the details can be read from the table we have drawn up here for the differences in value, or, in other words, the periods of the normal integrals:
\[\begin{array}{c|cccc|cccc} & a_1, & a_2, & \cdots, & a_p & b_1, & b_2, & \cdots, & b_p \\ \hline\hline j_1 & 1, & 0, & \cdots, & 0 & \tau_{11}, & \tau_{12}, & \cdots, & \tau_{1p} \\ j_2 & 0, & 1, & \cdots, & 0 & \tau_{21}, & \tau_{22}, & \cdots, & \tau_{2p} \\ \hdotsfor{9} \\ j_p & 0, & 0, & \cdots, & 1 & \tau_{p1}, & \tau_{p2}, & \cdots, & \tau_{pp} \end{array}\]
Among the \(p^2\) quantities \(\tau_{ik}\), incidentally, the two \(\tau_{ik}\) and \(\tau_{ki}\) are always equal. We will not go into the proof of this assertion here, or into the further theorems connected with it\Fn{On this point, cf. Neumann, p. 246 ff.}, since we will not be using them later anyway.

\SecHead{\SecMark{1-3-1-s12}{§ 12. The integrals, in particular the normal integrals, of the second kind on Fₙ}}{§ 12.}{The integrals, in particular the normal integrals, of the second kind on \(F_n\).}
While the preceding discussion always assumed the genus \(p\) of the surface \(F_n\) to be \(>0\), the considerations that follow, starting from the potentials of the second kind, apply equally to the surfaces \(F_n\) of genus \(p=0\). For now, though, we shall still assume \(p>0\), so that we can later work out the particularly simple consequences for the case \(p=0\) in a section of its own.

As we saw earlier, on our arbitrarily chosen surface \(F_n\) there is a single-valued potential \(u\) that is at the same time continuous everywhere except at a point chosen arbitrarily on \(F_n\), say one lying over \(z_0\), at which \(u\) becomes infinite like the real part of \(\frac{1}{z-z_0}\). Let \(v\) be the potential conjugate to \(u\). Like \(u\), it is a potential of the second kind on \(F_n\), but in general it is many-valued on \(F_n\). Putting \(u\) and \(v\) together now to form \(w_{z_0} = u + iv\), we have in \(w_{z_0}\) a complex function on \(F_n\) that is continuous everywhere except at that one point over \(z_0\), where \(w_{z_0}\) becomes infinite like \(\frac{1}{z-z_0}\). It is also single-valued on \(F_n'\) and has purely imaginary differences in value at every one of the cuts \(a_i\), \(b_i\). By earlier theorems, then, \(w_{z_0}\) is \emph{an integral of the second kind on \(F_n\)}, and we call \(w_{z_0}\) more precisely \emph{an integral of the second kind belonging to that point \(z_0\).}

\NFolio{I}{531}From the first lemma in \Go{en-1-3-1-s9}{§ 9}, \Go{en-f-I-523}{p. 523}, it is now easy to prove that the stated properties determine \(w_{z_0}\) up to an additive constant. If we now drop the requirement that the constant differences in value along the \(a_i\), \(b_i\) be purely imaginary, and ask instead for an integral \(w_{z_0}'\) that has all the other properties of \(w_{z_0}\) but whose differences in value may be arbitrary complex numbers, then \(w_{z_0}'\) is by no means determined yet. Indeed, the requirements are clearly met by every function
\[w_{z_0}' = w_{z_0} + c_0 + c_1j_1 + c_2j_2 + \cdots + c_pj_p, \tag{1}\]
where \(w_{z_0}\) is the particular integral just described, the quantities \(c\) are arbitrary complex constants, and the \(j\) denote our normal integrals of the first kind. At the same time we can see that every integral of the second kind on \(F_n\) belonging to the point \(z_0\) can be written in the form (1).

What is particularly noteworthy now is that we can choose the constants \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_p\) \emph{so that the integral \(w_{z_0}'\) so expressed, restricted to \(F_n'\), has vanishing differences in value along all \(p\) cross-cuts \(a_i\).} Indeed, if the differences in value of \(w_{z_0}\) at the cross-cuts \(a_i\) in question are denoted by \(\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_p\), then, introducing a notation of its own, we write
\[Z_{z_0} = w_{z_0} - \nu_1j_1 - \nu_2j_2 - \cdots - \nu_pj_p. \tag{2}\]
We call the quantity so defined \emph{the normal integral of the second kind belonging to the point \(z_0\)}; it does indeed have no differences in value along the curves \(a_i\) when restricted to \(F_n'\). It follows from the second theorem of \Go{en-1-3-1-s9}{§ 9}, \Go{en-f-I-524}{p. 524}, \emph{that the normal integral \(Z_{z_0}\) is determined by its point of discontinuity up to an additive constant.}

The constant differences in value that \(Z_{z_0}\) has at the \(p\) cross-cuts \(b\) will be denoted by \(\tau_1,\penalty300  \tau_2,\penalty300  \cdots,\penalty300  \tau_p\). There is a very important expression for these numbers \(\tau_k\) in terms of the normal integrals of the first kind, which we shall use later. So let us derive this expression right now! To do so, we integrate the differential \(Z_{z_0}dj_k\) around the whole boundary of \(F_n'\), in the direction we already chose in \Go{en-1-3-1-s9}{§ 9}, \Go{en-f-I-523}{p. 523}. The considerations that mattered in the passage we have just cited apply here again exactly as before. First, the lines \(c_i\) and \(a_i\) make no contribution to our integral \(\int Z_{z_0}dj_k\), since \(Z_{z_0}\) has no nonzero differences along these cuts. Next, we can again combine the two parts of our boundary integral \NFolio{I}{532}corresponding to the banks of an individual cross-cut \(b_i\); they contribute \(-\tau_i\int dj_k\), with the latter integral to be taken along the closed curve \(b_i\) in the direction of the arrow in \Go{en-fig-1-091}{Fig. 91}, \Go{en-f-I-495}{p. 495}. By the definition of the normal integrals \(j\), however, this integral has the value zero whenever \(i\gtrless k\), and the value \(+1\) if \(i=k\). So the total value of our integral around the boundary of \(F_n'\) is
\[\int Z_{z_0}dj_k = -\tau_k. \tag{3}\]

We can now shrink the path of integration on \(F_n'\) without changing the value of the integral, as long as we do not pull it across the point of discontinuity of \(Z_{z_0}\) at \(z=z_0\). In particular, since \(F_n'\) is simply connected, we can shrink the path in question to an arbitrarily small circle around this point of discontinuity; with the direction of integration we have here, the circle is to be traversed in the positive sense. If we take the radius of the circle to be very small, then to evaluate the integral we can set
\[Z_{z_0} = \frac{1}{z-z_0}, \quad dj_k = \left(\frac{dj_k}{dz}\right)_{z=z_0}\cdot dz,\]
with the derivative of \(j_k\) in the last formula taken at the point of discontinuity of \(Z_{z_0}\). This gives us
\[\int Z_{z_0}dj_k = \left(\frac{dj_k}{dz}\right)_{z=z_0}\cdot\int\frac{dz}{z-z_0} = 2i\pi\left(\frac{dj_k}{dz}\right)_{z=z_0}. \tag{4}\]
\emph{Comparing \((3)\) and \((4)\) gives the intended expression for \(\tau_k\):}
\[\tau_k = -2i\pi\left(\frac{dj_k}{dz}\right)_{z=z_0}. \tag{5}\]

\ShortRule
The consequences for \(p=0\) that follow at once, and to which we pointed above, take us back into the proper domain of the algebraic functions on \(F_n\). We shall give a connected account of these functions in the next chapter.

\clearpage
\UnitStart{1-3-2}{3}{III, 2. Continuation of Riemann's theory of algebraic functions}{4}
\NFolio{I}{533}\ChapNo{Chapter 2.}\ChapTitle{Continuation of Riemann's theory of algebraic functions.}
In the preceding chapter we established the existence of integrals of the first and second kinds on our arbitrarily chosen surface \(F_n\), and we could also have constructed those of the third kind without difficulty, though we shall not call on them until later. With these results in hand, it is now no trouble to construct the algebraic functions of \(F_n\) as well, and this is indeed the purpose of the present chapter. Since later on we shall be concerned primarily with the algebraic functions of \(F_n\), we shall have to dwell a little longer here on how to construct them. In particular, we must do justice to the peculiarities of each \(F_n\) according to its genus \(p\). With this in mind, we begin straight away by considering the two special cases of genus \(p=0\) and \(p=1\).

\SecHead{\SecMark{1-3-2-s1}{§ 1. The algebraic functions on a Riemann surface Fₙ of genus p=0}}{§ 1.}{The algebraic functions on a Riemann surface \(F_n\) of genus \(p=0\).}
A first important result of what we have done so far is a particularly simple theory for the case in which our arbitrarily chosen surface \(F_n\) is of genus \(p=0\). Let us see at once what becomes in this case of the integrals of the first and second kinds that we introduced above for the general case.

First let us repeat: on \(F_n\) of genus \(p=0\) there is no proper period path, hence no potential of the first kind and therefore no integral of that kind. The potentials of the second kind constructed above, on the other hand, exist on all surfaces, and so on those of genus \(p=0\) as well. What is special in this last case is that such a potential \(u\) not only can be chosen to be single-valued on \(F_n\), but is single-valued however it is chosen, again because there are no proper period paths on \(F_n\). For \NFolio{I}{534}the same reason, the potential \(v\) conjugate to \(u\) is also single-valued on \(F_n\). So if we take the potentials \(u\), \(v\) here just as in \Go{en-1-3-2-s12}{§ 12}, \Go{en-f-I-530}{p. 530} of the preceding chapter, we have in \(w = u + iv\), on \(F_n\), a \emph{single-valued function that is continuous everywhere except at a single, otherwise arbitrarily chosen point lying over \(z_0\), where \(w\) behaves like \(\frac{1}{z-z_0}\) and so becomes infinite to first order.}

From what we did on \Go{en-f-I-498}{p. 498} ff., we recognize at once in \(w\) \emph{a univalent algebraic function of the surface}, which thus takes every complex value at one and only one point of \(F_n\). In general we shall now call a univalent algebraic function of our \(F_n\) a \emph{principal function} of the surface, and, as we have just seen, we are in any case sure that at least one such principal function exists. But let \(w\) at once stand for any principal function of our surface \(F_n\) of genus \(p=0\). From the discussion in the preceding chapter just cited, it follows directly that \(w\) and \(z\) satisfy an irreducible algebraic relation \(f(w, z)=0\) in which \(w\) occurs to degree \(n\), whereas \(z\) occurs only to the first degree. \emph{It follows from the latter fact that \(z\) can be expressed in the form}
\[z = r(w),\tag{1}\]
\emph{as a rational function of the principal function \(w\).}

Along with \(w\), all rational functions of \(w\) and \(z\) are now algebraic functions belonging to the surface \(F_n\), and in this way, as we know (cf. \Go{en-f-I-499}{p. 499}), we get all the algebraic functions belonging to \(F_n\). But since by (1) we can in turn express \(z\) as a rational function of \(w\), we have the following theorem, which will be of great importance later on: \emph{The system of algebraic functions belonging to our surface of genus \(p=0\) coincides with the system of rational functions \(R(w)\) of our principal function \(w\) belonging to \(F_n\).} It is easy to see that this theorem characterizes the surfaces of genus \(p=0\).

So far we have proved the existence of just one principal function \(w\) of \(F_n\), which of course was enough to establish the theorems we have just reached. Now we want to find out about all the principal functions of \(F_n\). Let \(w'\) be a second one. It can then be expressed rationally in terms of \(w\), as \(w' = R(w)\), and in fact this rational function \(R\) must be \emph{linear}:
\[w' = \frac{aw+b}{cw+d}. \tag{2}\]
\NFolio{I}{535}For, like \(w\), \(w'\) is to be univalent on \(F_n\). Conversely, we note that every such \(w'\) expressed in the form (2) is a principal function of \(F_n\), provided only that the determinant \((ad-bc)\) has a numerical value different from zero (so that \(w'\) does not become a constant). There is, however, only \(\infty^3\)-fold freedom in choosing the four coefficients of (2), since we can multiply them by any common nonzero factor without changing \(w'\). Let us keep this in mind, then: \emph{On our surface \(F_n\) of genus zero there are \(\infty^3\) principal functions, all of which can be expressed linearly in terms of any one of them, chosen arbitrarily.}

The question is how we can single out one particular principal function of \(F_n\) from among them all in the simplest way. We shall state the rule for doing so at once in the form in which we shall so often use it later. Fix three distinct points of \(F_n\), at which the particular principal function \(w\) on which we have so far based our representation of the others takes, say, the values \(w_0\), \(w_1\), \(w_2\). \emph{We are to construct a principal function \(w'\) that takes the values \(0\), \(1\), \(\infty\) at these three points in that order;} this, we claim, completely determines \(w'\). For if we substitute in (2) the three corresponding systems of values of \(w\) and \(w'\), we get the three equations
\[aw_0 + b = 0, \quad cw_2 + d = 0, \quad cw_1 + d = aw_1 + b,\]
which turn out to be just enough to settle the ratios of \(a\), \(b\), \(c\), \(d\) and give
\[w' = \frac{w-w_0}{w-w_2}\cdot\frac{w_1-w_2}{w_1-w_0}.\tag{3}\]

Finally, it is particularly interesting (because it takes us back to earlier investigations) to set the complex plane of any particular principal function \(w\) beside the given Riemann surface \(F_n\). Since \(w\) is a univalent algebraic function of \(F_n\), and on the other hand only one value of \(w\) belongs to each point of \(F_n\), that plane is clearly in one-to-one correspondence, point for point, with \(F_n\). Hence the following result (again characteristic of \(p=0\)): \emph{The given \(n\)-sheeted surface \(F_n\) of genus zero can be mapped conformally onto a simply covered plane, namely the complex plane of the principal function \(w\)}\Fn{For this map by \(w(z)\), the branch points of \(F_n\) are singular points in the sense of \Go{en-f-I-83}{p. 83} (last paragraph).}. Thus, in agreement with formula (1) of this section, \NFolio{I}{536}we have now recovered directly the starting point of our discussion on \Go{en-f-I-65}{p. 65} ff. That discussion therefore holds quite generally for all Riemann surfaces of genus \(p=0\). In our case, for example, we shall find that the \(n\) sheets of \(F_n\) lying one above another are mapped conformally, in the complex plane of the principal function \(w\), onto \(n\) regions lying side by side in the \(w\)-plane. The different planes corresponding to the different principal functions \(w\) of the same \(F_n\) are, in agreement with formula (2) of this section, related by circular transformations. We shall see a great many examples of these general theorems later.

\SecHead{\SecMark{1-3-2-s2}{§ 2. The algebraic functions on a Riemann surface Fₙ of genus p=1}}{§ 2.}{The algebraic functions on a Riemann surface \(F_n\) of genus \(p=1\).}
The case in which our arbitrarily chosen surface \(F_n\) is of genus \(p=1\) is scarcely less simple to deal with. First, as we saw in the discussion on \Go{en-f-I-527}{p. 527}, on such a surface \(F_n\) there is an \emph{integral of the first kind}, which we shall call \(u\) in keeping with the notation we used earlier (\Go{en-f-I-145}{p. 145} ff.). Every other integral of the first kind \(u'\) belonging to the surface is then, as we know, a linear polynomial \(u' = au + b\) in that arbitrarily chosen particular integral \(u\), and it would not be hard to single out one of all these integrals by suitable means. If we restrict the integral \(u\) to the surface cut open along the cross-cuts \(a_1\) and \(b_1\), it is a single-valued function of the point of that surface. We denote the jumps in value that then occur along the two cross-cuts, as usual, by \(\omega_1\) and \(\omega_2\).

The integral \(u\) now plays a role on our surface with \(p=1\) much like that of a single principal function just now for \(p=0\): the functions belonging to \(F_n\) are particularly easy to describe if we consider how they depend on the integral \(u\). The problem we have just set for our general surface of genus \(p=1\) is plainly the same one we posed on \Go{en-f-I-147}{p. 147} for the particular \(F_2\) with four branch points that we considered there. So here too, let us see first of all what the conformal map by the integral \(u\) looks like when we have cut the surface \(F_n\) open along \(a_1\), \(b_1\). This investigation rests on the following theorem, which we shall substantiate later: \emph{If at an arbitrarily chosen point \(z_0\)} \NFolio{I}{537}\emph{of \(F_n\) the integral \(u\) has the value \(u_0\), then \(u\) maps the neighborhood of that point of \(F_n\) smoothly onto the simply covered neighborhood of \(u_0\)}\Fn{If \(z_0\) is a branch point of \(F_n\), its neighborhood on the surface \(F_n\) will cover itself several times over; even so, its image in the \(u\)-plane is a simply covered region around \(u_0\). We shall prove these assertions more fully below in \Go{en-1-3-2-s6}{§ 6}.}. It follows that the image of the whole of \(F_n'\) in the \(u\)-plane is a simply connected region lying wholly in the finite part of that plane \emph{and containing no branch point.} If we take the cuts \(a_1\), \(b_1\) themselves to be continuously curved, this region will be bounded by four continuously curved boundary curves, the images of the four banks of \(a_1\) and \(b_1\). The substitution \(u' = u + \omega_1\) will carry one of the four boundary curves of our region onto the one opposite it, and likewise \(u' = u + \omega_2\) will carry a third boundary curve onto the fourth, opposite it.

Let us sum up what we have just found in the following theorem: \emph{The integral \(u\) maps the surface \(F_n'\) conformally onto a parallelogram in the \(u\)-plane, in general with curved sides, whose opposite sides can be carried into one another by the substitutions just written: one pair by \(u' = u + \omega_1\), the other by \(u' = u + \omega_2\).} This gives us a result directly comparable to the one stated above (\Go{en-f-I-147}{p. 147}) for \(F_2\). As we did then, we can now make the parallelogram in the \(u\)-plane straight-sided, with vertices \(u=0\), \(\omega_1\), \(\omega_2\), \(\omega_1+\omega_2\), by suitably placing the cuts \(a_1\), \(b_1\), or by choosing a suitable particular \(u\). If we then map our surface by the infinitely many-valued function \(u\) that arises when we allow arbitrary crossings of the two cross-cuts, we find, exactly as we showed in \Go{en-fig-1-037}{Fig. 37}, \Go{en-f-I-148}{p. 148}, that the infinitely many images of the surface in the \(u\)-plane are infinitely many congruent parallelograms, which cover the plane simply and without gaps. This establishes a one-to-\(\infty\) conformal correspondence between the \(u\)-plane and our surface \(F_n\): every point of the \(u\)-plane corresponds to \emph{one} point of \(F_n\), but every point of \(F_n\) corresponds to the infinitely many points of the \(u\)-plane that occupy corresponding positions in the infinitely many parallelograms of that plane\Fn{We have gone into some detail in this sketch because the analogy with certain investigations of the preceding part is plainly as close as can be. Indeed, replace the \(u\)-plane by the \(\omega\) half-plane, the period parallelogram by the fundamental polygon \(F_\mu\) of a subgroup of the modular group, and finally the surface \(F_n\) by the closed surface \(F_\mu\) corresponding to that polygon. You will recover the earlier analogous theorems almost word for word from those in the text. Please keep this observation in mind, for the analogy we have found holds not only for the geometric arrangements discussed so far but also throughout the function-theoretic considerations that follow on both sides. In fact, in the next chapter we shall have to carry through exactly the same arguments and trains of thought as are about to follow in the text for the \(u\)-plane and the surface \(F_n\), this time for the other case of the polygons \(F_\mu\) and the closed surfaces \(F_\mu\).}.

\NFolio{I}{538}Nothing now stands in the way of making full use of our earlier discussion in I, 5. Using formulas (2) \Go{en-f-I-149}{p. 149}, we shall first construct from \(u\), \(\omega_1\), \(\omega_2\) the two functions \(\wp(u\,|\,\omega_1,\penalty300  \omega_2)\), \(\wp'(u\,|\,\omega_1,\penalty300  \omega_2)\), and then use the theorem that all doubly periodic functions of degree \(n\) in \(u\) with periods \(\omega_1\), \(\omega_2\) are rational functions \(R(\wp, \wp')\) of \(\wp\) and \(\wp'\). Now interpret \(u\) once more as a function on our \(n\)-sheeted surface \(F_n\) over the \(z\)-plane. Then, for example, the function \(\wp(u)\) becomes an analytic function \(\wp(u(z))\) of \(z\) that is \emph{single-valued} on the uncut \(F_n\). Indeed, under the correspondence we have described between \(F_n\) and the \(u\)-plane, arbitrary period paths of \(F_n\) become lines in that plane between corresponding points of two parallelograms. Moreover, the function \(\wp(u(z))\) is continuous everywhere on \(F_n\) except at one point (\(u=0\)), where it becomes algebraically infinite to order two. \emph{Thus we recognize in \(\wp(u(z))\) a bivalent algebraic function of \(F_n\).} By the same reasoning we conclude at once in general: \emph{The doubly periodic functions of degree \(m\) in \(u\) with periods \(\omega_1\), \(\omega_2\), when transferred to \(F_n\), give all its \(m\)-valent algebraic functions, and conversely}\Fn{We already used the converse of this theorem on \Go{en-f-I-148}{p. 148} for the particular case we were considering then.}.

In this way we have not only proved that algebraic functions exist on our surface \(F_n\); we can also draw from the relevant earlier theorems a simple rule for expressing all these algebraic functions in terms of some of them. There is no univalent algebraic function on our \(F_n\) (cf. \Go{en-f-I-149}{p. 149}). Indeed, such a function would map \(F_n\) conformally onto a simply covered sphere (which we may think of as carrying the complex values of that univalent \NFolio{I}{539}function), and such a sphere has genus \(p=0\), not \(p=1\) as it would have to. There are, on the other hand, bivalent functions on \(F_n\), and let \(\wp\) be one particular such function, the one corresponding to the doubly periodic function \(\wp(u\,|\,\omega_1,\penalty300  \omega_2)\). In the same way, let the trivalent algebraic function \(\wp'\) of \(F_n\) arise from the doubly periodic function \(\wp'(u\,|\,\omega_1,\penalty300  \omega_2)\). We then plainly have the theorem: \emph{All algebraic functions of \(F_n\) can be expressed as rational functions \(R(\wp, \wp')\) of two particular ones among them, \(\wp\), \(\wp'\), which are linked by the relation}
\[\wp'^2 = 4\wp^3 - g_2\wp - g_3. \tag{1}\]
\emph{Conversely, all functions \(R(\wp, \wp')\) are algebraic functions on the surface.}

Just as we mapped the given \(F_n\) a little while ago, for \(p=0\), by a principal function belonging to it, we shall take a corresponding step here and map our \(F_n\) of genus \(p=1\) by its bivalent function \(\wp\) or any other bivalent function on it. Since any given complex value \(\wp\) always occurs at two points of \(F_n\), two points will always have to be laid one on top of the other as we pass to the complex \(\wp\)-plane, and so we arrive at a double covering of the entire \(\wp\)-plane. Of course, as we know, for isolated values of \(\wp\) (e.g., \(\wp=\infty\)) the two corresponding points of \(F_n\) coincide. At those places in the \(\wp\)-plane the two sheets lying one above another will then be joined. Indeed, the two sheets must be joined by branching in some way if they are to form a “connected” Riemann surface \(F_2\), since the given surface \(F_n\) is itself connected. Formula (2) \Go{en-f-I-494}{p. 494} gives four as the number of branch points that \(F_2\) acquires in this way. Hence the result: \emph{Our given surface \(F_n\) of genus \(p=1\) is mapped by the function \(\wp\), or by any other of its bivalent functions, onto a two-sheeted Riemann surface with four branch points.} This makes it quite clear that our arbitrarily chosen \(F_n\) with \(p=1\) involves in principle exactly the same situation that we dealt with above in I, 5.

\NFolio{I}{540}\SecHead{\SecMark{1-3-2-s3}{§ 3. The algebraic functions on a Riemann surface Fₙ of arbitrary genus}}{§ 3.}{The algebraic functions on a Riemann surface \(F_n\) of arbitrary genus.}
Now let the given surface \(F_n\) be quite arbitrary, of any genus \(p\), which for brevity alone we assume to be \(>1\). Even under this assumption it is now easy to prove the existence of the corresponding algebraic functions. A convenient way to do so is to use the integrals of the second kind belonging to \(F_n\) in the normal form \(Z_z\) introduced on \Go{en-f-I-531}{p. 531}.

Let us choose on \(F_n\) a series of \(m\) points, lying say over \(z = z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\), no two of which are to coincide or lie one above the other on \(F_n\). We want to try to construct an \(m\)-valent algebraic function of \(F_n\) that becomes algebraically infinite to first order at each of the designated \(m\) points. Suppose first that such an algebraic function \(w\) exists, and that at the point over \(z=z_i\) it becomes infinite like \(\frac{c_i}{z-z_i}\). Form the normal integral \(Z_{z_i}\) belonging to that point and examine how the expression
\[w - c_1Z_{z_1} - c_2Z_{z_2} - \cdots - c_mZ_{z_m}\tag{1}\]
behaves on \(F_n\). It is clearly continuous everywhere on \(F_n\); it is also single-valued on \(F_n'\) and has constant jumps in value along the cuts \(a\) and \(b\), so it is an integral of the first kind. But along the cuts \(a\) these jumps in value are all zero, since that is true for each individual integral \(Z_z\). The expression (1) must therefore (cf. \Go{en-f-I-524}{p. 524}) be identically equal on \(F_n\) to a \emph{constant} \(c_0\), and so we have the representation of \(w\):
\[w = c_0 + c_1Z_{z_1} + c_2Z_{z_2} + \cdots + c_mZ_{z_m}. \tag{2}\]

Let us now return to the question whether there exists an algebraic function that becomes infinite to first order at each of those \(m\) points and nowhere else. As we see, such a function would have to admit a representation (2); let us therefore base our further discussion on this representation, with the constants \(c\) now taking any values, still to be determined. The right side of (2) in general represents an integral of the second kind with \(m\) points of discontinuity. If we restrict it to \(F_n'\), it has no nonzero jumps in value along the cuts \(a\). If \(Z_{z_i}\) has the jump \(\tau_k^{(i)}\) along \(b_k\), then along this cut \NFolio{I}{541}the sum on the right side of (2) has the jump \(\sum_{i=1}^{m} c_i\tau_k^{(i)}\). If, then, the sum is to be single-valued on \(F_n\), \emph{it is necessary and sufficient that for all \(p\) values \(k = 1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  p\) the identity}
\[c_1\tau_k^{(1)} + c_2\tau_k^{(2)} + \cdots + c_m\tau_k^{(m)} = 0\tag{3}\]
\emph{hold.}

Our problem thus comes down to solving a system of \(p\) homogeneous linear equations in the \(m\) unknowns \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_m\). Without trying to draw every possible conclusion at once, we can at least see that for \(m\geqq p+1\) our system of equations (3) admits one or more solutions in which the \(c\) do not all vanish. If we put one of these solutions into the right side of (2), that right side represents a single-valued function of \(F_n\) and hence, as we see at once, an algebraic function, which we again call \(w\). If all the coefficients \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_m\) are different from zero, \(w\) is \(m\)-valent. But some of these coefficients might also vanish, and it is in this sense that we shall say that \(w\) is \emph{in general} an \(m\)-valent algebraic function of \(F_n\). \emph{As such it is linked to \(z\) by an irreducible algebraic equation \(f(w, z)=0\) in which \(w\) occurs to degree \(n\) and \(z\) to degree \(m\)}\Fn{Here too we must recall the special case discussed in the second note on \Go{en-f-I-498}{p. 498}. By what was said there, it might happen that \(w\) occurs in the irreducible relation \(f(w, z)=0\) only to degree \(\frac{n}{\tau}\); the relation itself would then lead to a surface \(F_{\frac{n}{\tau}}\), from which our \(F_n\) would arise only by a \(\tau\)-fold covering. Each corresponding system of values \(w\), \(z\) then occurs \(\tau\) times on \(F_n\). For the function denoted by \(w\) in the text, however, this case cannot occur, since we expressly required the value \(w=\infty\) to have \(m\) \emph{distinct} values of \(z\) corresponding to it.}. Along with \(w\), all rational functions \(R(w, z)\) are now algebraic functions of \(F_n\), and conversely, as we know, all algebraic functions of \(F_n\) can be expressed in the form \(R(w, z)\). \emph{This fully establishes the existence of algebraic functions for our arbitrarily chosen surface \(F_n\) of genus \(p\).}

Let us add that a representation (2) can be given for every algebraic function \(w\) of our \(F_n\). Our original approach does fail, of course, if some or even all of the \(m\) points of discontinuity \NFolio{I}{542}of \(w\) coincide. When this happens, choose the constant \(a\) in \(w' = \frac{1}{w-a}\), to avoid complications such as introducing integrals with points of infinity of higher order, so that the \(m\) points of discontinuity of \(w'\) are all distinct (which is not difficult). We can then put \(w'\) in the form (2) instead of \(w\).

Following the corresponding discussions for \(p=0\) and \(p=1\), let us finish here by considering how \(F_n\) is mapped by one of its algebraic functions \(w\). Let the \(m\)-valent function \(w\) be related to \(z\) by the irreducible relation \(f(w, z)=0\), with \(w\) chosen so that in general a given system of values \(w\), \(z\) occurs at just \emph{one} point of \(F_n\). Now take the variable \(w\) to be independent in \(f(w, z)=0\) and picture the relation \(f(w, z)=0\) accordingly as an \(m\)-sheeted surface \(F_m\) over the complex \(w\)-plane. On this \(F_m\) too a given system of values \(w\), \(z\) occurs in general at just one point, and clearly the two surfaces \(F_n\) and \(F_m\) are thus in one-to-one correspondence. But since \(w\) is an algebraic function of \(z\), we can plainly put the result as follows: \emph{The given surface \(F_n\) is mapped conformally by an \(m\)-valent algebraic function \(w\) belonging to it onto an \(m\)-sheeted surface \(F_m\) over the \(w\)-plane} (cf. note \Go{en-f-I-535}{p. 535}).

The algebraic functions of \(F_m\) are the quantities \(R(w, z)\), so they coincide outright with those of \(F_n\). We shall interpret this state of affairs as follows. We think of the algebraic functions of \(F_n\) as depending on the individual point of \(F_n\). In carrying this point over to \(F_m\) above the \(w\)-plane, \emph{we think of ourselves as transferring along with it the value of each algebraic function at that point.} Taken as a whole, our function then goes over into an algebraic function of \(F_m\). In exactly the same way, the integrals of the three kinds on \(F_n\), when transferred, give rise to the corresponding integrals of the same kinds on \(F_m\). So to study this system of algebraic functions \(R(w, z)\) and their integrals, we can choose at will one of infinitely many Riemann surfaces, all in one-to-one correspondence with one another. This puts the special place of \(z\) in our discussion so far into its proper perspective. In fact, we now see \(z\) take its place on an equal footing in the whole system of algebraically related \NFolio{I}{543}quantities \(R(w, z)\), one of which becomes distinguished only when we take one particular Riemann surface from among all those surfaces as our starting point. Or, to put it another way: among all the different Riemann surfaces that can be mapped onto one another one-to-one and correspond to the different functions \(R(w, z)\), the \(F_n\) we started from is distinguished only insofar as we choose to treat \(R(w, z)=z\) as the function that varies independently\Fn{To avoid favoring any one of the functions \(R(w, z)\), we like to use a term from Weierstrass's lectures and call the whole set an \emph{algebraic configuration.} \NPar This view finds a clear geometric basis if, with Klein in his little work mentioned above (\Go{en-f-I-493}{p. 493}, note), we begin to build up Riemann's theory by taking as our starting point not a many-sheeted surface over the \((x+iy)\)-plane but any closed surface, which each individual “algebraic” (i.e., single-valued) function on it then maps onto a many-sheeted surface over the plane. Unfortunately we cannot pursue this more general view of the theory any further in the text. Nor is it necessary, though, since for the Riemann surfaces we shall be considering we always know a distinguished algebraic function from the outset.}.

\SecHead{\SecMark{1-3-2-s4}{§ 4. The functions φ of a surface Fₙ of higher genus}}{§ 4.}{The functions \(\varphi\) of a surface \(F_n\) of higher genus.}
Now that we have proved in all cases the existence of algebraic functions belonging to our arbitrarily chosen \(F_n\), we must go further into their study in the case \(p>1\). To that end we start from the integrals of the first kind and define a particular kind of algebraic function on \(F_n\) that is to play a very important part in what follows.

Let \(w_1,\penalty300  w_2,\penalty300  \cdots,\penalty300  w_p\) be a system of \(p\) linearly independent integrals of the first kind on \(F_n\), and let \(w\) be an arbitrary \((p+1)\)st such integral. It can be expressed in terms of those \(p\) integrals in the form
\[w = \alpha_0 + \alpha_1w_1 + \alpha_2w_2 + \cdots + \alpha_pw_p\tag{1}\]
with constant coefficients \(\alpha\). Differentiating \(w\) with respect to \(z\) gives, as we remarked in passing, an algebraic function of \(F_n\). We denote it in general by
\[\varphi = \frac{dw}{dz}\]
and likewise denote the functions to be formed from \(w_1,\penalty300  w_2,\penalty300  \cdots,\penalty300  w_p\) by \(\varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_p\). \emph{These last functions are then linearly independent}; for if a relation \NFolio{I}{544}\[\beta_0 + \beta_1\varphi_1 + \beta_2\varphi_2 + \cdots + \beta_p\varphi_p = 0\]
held identically, integration with respect to \(z\) would give
\[\beta_0z + \beta_1w_1 + \beta_2w_2 + \cdots + \beta_pw_p = c,\tag{2}\]
where \(c\) is the constant of integration. For the left side of the last equation to retain its value \(c\) even at \(z=\infty\), we must clearly have \(\beta_0=0\). But then (2) becomes a linear identity among the \(w_i\), which by our assumption cannot exist. Thus the \(p\) functions \(\varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_p\) are indeed linearly independent, and differentiating (1) gives the important theorem: \emph{Every function \(\varphi\) belonging to \(F_n\) is a homogeneous linear combination}
\[\varphi = \alpha_1\varphi_1 + \alpha_2\varphi_2 + \cdots + \alpha_p\varphi_p\tag{3}\]
\emph{of \(p\) specially chosen, linearly independent functions \(\varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_p\).}

To determine now the valence of an arbitrary function \(\varphi\) on \(F_n\), pick out any point of \(F_n\), say over \(z_0\), where the integral of the first kind \(w\) corresponding to \(\varphi\) has the value \(w_0\). In the neighborhood of \(z_0\), we can then write \(w\), which is certainly finite, in the form
\[w - w_0 = a_1(z-z_0) + a_2(z-z_0)^2 + \cdots. \tag{4}\]
But we must recall what meaning we intended to give the expression \((z-z_0)\) when the point \(z_0\) lies in a special position. First, in the case \(z_0=\infty\) we have in place of the expansion (4) the expansion
\[w - w_0 = \frac{a_1}{z} + \frac{a_2}{z^2} + \cdots, \tag{5}\]
while at a branch point \(z_0\) where \(\nu\) sheets are joined we have the expansion
\[w - w_0 = a_1(z-z_0)^{\frac{1}{\nu}} + a_2(z-z_0)^{\frac{2}{\nu}} + \cdots. \tag{6}\]

We shall be able to find particular points on the surface \(F_n\) at which the first coefficient \(a_1\) in the corresponding expansion (4) vanishes. At such points the algebraic function \(\varphi = \frac{dw}{dz}\) will then vanish. But note that in the special expansions (5) and (6), so long as \(w\) is to be an arbitrary integral of the first kind, we must assume \(a_1\gtrless 0\) for the coefficients. The special case in which one or more of the initial coefficients \NFolio{I}{545}\(a_1, a_2, \cdots\) we have written down vanish even in these expansions, which apply at only finitely many points, will need a separate explanation later.

Differentiating our formulas (4) to (6) now shows at once that at each branch point \(\varphi\) becomes algebraically infinite to order \((\nu-1)\). Indeed, (6) gives
\[\varphi = \frac{dw}{dz} = \frac{a_1}{\nu}(z-z_0)^{-\frac{\nu-1}{\nu}} + \cdots,\]
and \((z-z_0)^{\frac{1}{\nu}}\) vanishes algebraically to first order at that point of \(F_n\). At the same time, as is immediately clear, \(\varphi\) does not become infinite anywhere else on \(F_n\). Thus by (2) \Go{en-f-I-494}{p. 494} the valence of \(\varphi\) is
\[\sum(\nu-1) = 2p-2+2n, \tag{7}\]
where the sum on the left runs over all the branch points of \(F_n\). We conclude at once that \(\varphi\) has a total of \((2p-2+2n)\) zeros on \(F_n\). Of these, \(2n\) lie at \(z=\infty\), for by (5) \(\varphi\) does indeed vanish algebraically to order two on each of the \(n\) sheets at \(z=\infty\)\Fn{For brevity we assume here that no branch point of \(F_n\) lies at \(z=\infty\), which is no essential restriction.}. There are thus \((2p-2)\) zeros left, not one of which, as we have still to show shortly (in \Go{en-1-3-2-s6}{§ 6}), has a position fixed in advance on \(F_n\). Let us sum this up in the theorem: \emph{Our functions \(\varphi\) have \((2p-2)\) movable zeros on \(F_n\), while the remaining zeros, as well as all the points of discontinuity, have the same positions for all the different \(\varphi\).}

It is now also clear what it means for \(a_1\) to vanish in an expansion (5) or (6). One of the \((2p-2)\) movable zeros will then plainly have moved into the particular point in whose neighborhood the series expansion holds. Because those \((2p-2)\) points are movable, as we have emphasized, we must indeed assume \(a_1\gtrless 0\) in (5) and (6) for a general \(w\). If, for a particular \(\varphi\), one of the \((2p-2)\) movable zeros should move into a point of discontinuity, we shall still count it as a zero there, though it will then of course coincide with a \((\nu-1)\)-fold point of discontinuity. The same remark is to apply if one of these movable zeros falls at \(z=\infty\).

\NFolio{I}{546}This last way of looking at things is especially convenient when, as we shall usually do in what follows, we consider \Sp{quotients} of the functions \(\varphi\) belonging to our surface \(F_n\). Since by our convention all the \(\varphi\) behave alike at the branch points and at \(z=\infty\), the only things that still count in the quotient of two of them, \(\varphi\), \(\varphi'\), are the \((2p-2)\) movable zeros of each. \emph{Such a quotient, then, is a \((2p-2)\)-valent algebraic function of \(F_n\), or one of still lower valence if some of the movable zeros of \(\varphi\) coincide with those of \(\varphi'\).}

The \(\varphi\)-quotients take on a very special significance if we return to the point of view of the preceding section, in which \(F_n\) is one of infinitely many Riemann surfaces in one-to-one correspondence with one another. To each of these, by what we have done so far, there belongs a particular system of functions \(\varphi\). For if we take \(F_m\) instead of \(F_n\) as our starting point, then to get the \(\varphi\) belonging to \(F_m\) we must of course divide the differentials of the integrals of the first kind by the differential of the algebraic function that maps \(F_n\) onto \(F_m\). But when we form \(\varphi\)-quotients, we are left with nothing but quotients of differentials of integrals of the first kind. All reference to any particular one of those infinitely many surfaces really does disappear, and we can therefore state the theorem: \emph{The \(\varphi\)-quotients of the surface \(F_n\), when \(F_n\) is transformed by an \(m\)-valent algebraic function belonging to it, pass directly into the \(\varphi\)-quotients of the corresponding \(F_m\); they are therefore invariant under this transformation.}

\SecHead{\SecMark{1-3-2-s5}{§ 5. The Riemann–Roch theorem}}{§ 5.}{The Riemann–Roch theorem.}
In the section before last, for an arbitrary genus \(p>1\), we did no more than prove in general the existence of algebraic functions on our \(F_n\). We must now go a little further into these functions, and the functions \(\varphi\) we have set up in the meantime will be of great use to us.

We take up directly the line of reasoning we followed in \Go{en-1-3-2-s3}{§ 3}, and in particular formula (3) \Go{en-f-I-541}{p. 541}. We now suppose that the prescribed \(m\) points of discontinuity over \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) have been chosen so that none lies at a branch point of \(F_n\) or falls at \(z=\infty\). Such a restriction, to be sure, \NFolio{I}{547}is in no way inherent in the investigation we are about to undertake; we introduce it here only so as not to complicate our discussion by letting those \(m\) points of discontinuity coincide with fixed zeros and points of discontinuity of the functions \(\varphi\). Indeed, if that should happen, we could take an \(F_m\) in place of \(F_n\) as our starting point, choosing it to meet our requirement. This requirement therefore puts no restriction at all on the main theorem we are about to state.

We now want to count all the algebraic functions that become infinite nowhere on \(F_n\) except at the designated points \(z_i\), and even there at most to first order. To this end we introduce the system of \(p\) functions \(\varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_p\) corresponding to the \(p\) normal integrals \(j_1,\penalty300  j_2,\penalty300  \cdots,\penalty300  j_p\) defined on \Go{en-f-I-529}{p. 529}. By (5) \Go{en-f-I-532}{p. 532} the period \(\tau_k^{(i)}\) belonging to the integral \(Z_{z_i}\) is in each case, apart from the factor \(-2i\pi\), just the value \(\varphi_k(z_i)\) of the function \(\varphi_k\) at the corresponding point of discontinuity over \(z_i\). Thus the system of \(p\) equations (3) \Go{en-f-I-541}{p. 541} takes the form
\[\begin{array}{l} c_1\varphi_1(z_1) + c_2\varphi_1(z_2) + \cdots + c_m\varphi_1(z_m) = 0, \\ c_1\varphi_2(z_1) + c_2\varphi_2(z_2) + \cdots + c_m\varphi_2(z_m) = 0, \\ \hdotsfor{1} \\ c_1\varphi_p(z_1) + c_2\varphi_p(z_2) + \cdots + c_m\varphi_p(z_m) = 0. \end{array} \tag{1}\]
We now have to examine this system further.

Suppose that in all \(\tau\) equations among (1) are consequences of the other \((p-\tau)\) equations; let us put these last \((p-\tau)\) equations first, say, in system (1). Then by taking suitable linear combinations of the left sides of the first \((p-\tau)\) equations (1), we can reproduce each of the left sides of the last \(\tau\) equations identically, that is, independently of the \(c\). To put this in still fuller detail, we can find \((p-\tau)\) constants \(\alpha_k^{(l)}\) for which the equation
\[\varphi_{p-\tau+l}(z_i) = \alpha_1^{(l)}\varphi_1(z_i) + \alpha_2^{(l)}\varphi_2(z_i) + \cdots + \alpha_{p-\tau}^{(l)}\varphi_{p-\tau}(z_i)\tag{2}\]
holds for all \(\tau\cdot m\) combinations of values \(i = 1,\penalty300  2,\penalty300  \cdots,\penalty300  m\); \(l = 1,\penalty300  2,\penalty300  \cdots,\penalty300  \tau\).

We can now read the \(\tau\cdot m\) equations (2) we have just arrived at in another way: each of the \(\tau\) particular functions
\[\varphi_{p-\tau+l}' = \varphi_{p-\tau+l} - \alpha_1^{(l)}\varphi_1 - \alpha_2^{(l)}\varphi_2 - \cdots - \alpha_{p-\tau}^{(l)}\varphi_{p-\tau}\tag{3}\]
\NFolio{I}{548}with \(l = 1,\penalty300  2,\penalty300  3,\penalty300  \cdots \tau\) vanishes without exception at all \(m\) points over \(z_1,\penalty300  z_2,\penalty300  z_3,\penalty300  \cdots,\penalty300  z_m\). We shall now draw some further conclusions from this way of looking at the matter. Notice that we can use the \(p\) functions
\[\varphi_1, \varphi_2, \cdots, \varphi_{p-\tau}, \varphi_{p-\tau+1}', \varphi_{p-\tau+2}', \cdots, \varphi_p'\tag{4}\]
in place of the original ones as a system of linearly independent functions \(\varphi\), for (3) does indeed let us express the original \(\varphi\) linearly in terms of the functions (4). In particular, the last \(\tau\) of the functions (4) are linearly independent, so \emph{under our assumption about equations \((1)\) there exist \(\tau\) linearly independent functions \(\varphi\), each of which vanishes at all \(m\) points \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\).}

We now claim further that no \((\tau+1)\)st \(\varphi\) linearly independent of those \(\tau\) functions \(\varphi\) can also vanish at all \(m\) points \(z_i\). For such a function would admit a representation
\[\varphi = \beta_1\varphi_1 + \beta_2\varphi_2 + \cdots + \beta_{p-\tau}\varphi_{p-\tau} + \gamma_1\varphi_{p-\tau+1}' + \cdots + \gamma_\tau\varphi_p'\]
with the \(\beta\) not all zero, and if \(\varphi\) really did vanish at all \(m\) points \(z_i\), then by (2) it is clear that
\[\beta_1\varphi_1(z_i) + \beta_2\varphi_2(z_i) + \cdots + \beta_{p-\tau}\varphi_{p-\tau}(z_i) = 0\]
would hold for all \(m\) values \(i = 1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  m\). But this would mean that even the first \((p-\tau)\) equations (1) are not linearly independent of one another, when we have assumed that they are. So when we said at the outset that of the \(p\) equations (1) a total of \(\tau\) are consequences of the others, we can also explain the number \(\tau\) thus defined by saying: \emph{Exactly \(\tau\) linearly independent functions \(\varphi\) can be found}\Fn{And once again, of course, in a great variety of ways.}, \emph{each of which vanishes at all \(m\) points \(z_i\).}

Solving system (1), we can now express \((p-\tau)\) of the coefficients \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_m\) linearly and homogeneously in terms of the remaining \((m-p+\tau)\); these last \((m-p+\tau)\) coefficients can then be chosen quite arbitrarily. Here we must bear in mind that any given solution \(c_1,\penalty300  c_2,\penalty300  \cdots,\penalty300  c_m\) can of course include \(c\) that are identically zero. Each time this happens the corresponding term drops out of (2) \Go{en-f-I-540}{p. 540}, and so the valence of the function represented falls by one. It could even happen that in \emph{all} possible solutions for the \(c\) the last coefficient \(c_m\), say, vanishes. Then the valence of the \NFolio{I}{549}functions in question would always be \(\leqq(m-1)\). So if we set out all the solutions of (1), we get all those algebraic functions of \(F_n\) of valence \(\leqq m\) \emph{that at each of the \(m\) prescribed points either become infinite to first order or are finite, and are certainly finite at all other points of \(F_n\)}\Fn{Messrs. Brill and Noether, in particular, emphasized in their paper in vol. 7 of Math. Ann., to be cited shortly, that there are cases in which some of the prescribed points \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) do in fact drop out of the list of points of discontinuity.}. Since of the coefficients \(c\) a total of \((m-p+\tau)\) remain arbitrary, we have the following theorem for the algebraic functions of \(F_n\) we have just described: \emph{they can all be built up linearly, with constant coefficients, from \((m-p+\tau)\) particular linearly independent functions of their kind.} But in general this linear representation still contains an additive constant \(c_0\), as one sees in (2) \Go{en-f-I-540}{p. 540}. Taking this into account, we can formulate our result as follows: \emph{The most general algebraic function of this kind still depends linearly and homogeneously on a total of \((m-p+\tau+1)\) arbitrary constants.}

Riemann only began this count in no. 5 of his “Abel'schen Functionen”; Roch then completed it in just the way we have described\Fn{Cf. Roch's paper, \emph{Über die Anzahl der willkürlichen Constanten in algebraischen Functionen}, Crelle's Journ. vol. 64, p. 372 (1865).}. It is in this sense that we shall henceforth call it the \emph{Riemann–Roch theorem.} Its great generality makes it one of the most important foundations of the theory of algebraic functions.

\SecHead{\SecMark{1-3-2-s6}{§ 6. Extension of the Riemann–Roch theorem to p=0 and p=1. A particular application of it for p>1}}{§ 6.}{Extension of the Riemann–Roch theorem to \(p=0\) and \(p=1\). A particular application of it for \(p>1\).}
In the last three sections we have always assumed the genus \(p\) of our arbitrarily chosen surface to be \(>1\). The results we found, however, hold in the simplest way in the two cases \(p=0\) and \(p=1\) as well, as we shall now go back and show.

First, for \(p=0\) there are, as we saw, no integrals of the first kind, while the principal functions took the place of the integrals of the second kind. If we denote one particular choice of principal function by \NFolio{I}{550}\(w\), and \(w_i\) is the value of \(w\) at the point \(z_i\) of \(F_n\), then in the present case we can simply put the expression \(\frac{1}{w-w_i}\) in place of the integral \(Z_{z_i}\) in (2) \Go{en-f-I-540}{p. 540}. If we now look for an algebraic function \(w'\) of \(F_n\) that becomes infinite to first order at each of \(m\) points of \(F_n\) chosen over \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) but remains finite elsewhere, then clearly its most general expression is
\[w' = c_0 + \frac{c_1}{w-w_1} + \frac{c_2}{w-w_2} + \cdots + \frac{c_m}{w-w_m}, \tag{1}\]
where \(c_0,\penalty300  c_1,\penalty300  \cdots,\penalty300  c_m\) are arbitrary constants. In place of (2) \Go{en-f-I-540}{p. 540}, then, for \(p=0\) we have the \emph{partial fraction decomposition} of the expression \(R(w)\) for our function \(w'\). Apart from that, counting the constants in (1) shows that \emph{if in the case \(p=0\) we simply put zero for \(\tau\), the Riemann–Roch theorem holds also for the surfaces \(F_n\) of genus \(p=0\).} It is also easy to see that \emph{in this case \(m\) linearly independent functions \((1)\) can be chosen as \(m\)-valent functions of \(F_n\) in a great variety of ways}; so the dropping out of individual points of infinity, which we just said was possible in the general case, certainly does not occur for \(p=0\).

For \(p=1\) the distinctive feature is that there is just one function \(\varphi\) on \(F_n\). It vanishes to order two at \(z=\infty\) on each sheet of \(F_n\), and at each branch point it becomes infinite to order \((\nu-1)\). At every other point of \(F_n\), by contrast, \(\varphi\) is finite and nonzero. We may note in passing that this is the basis of the theorem used earlier (\Go{en-f-I-537}{p. 537}): when \(F_n\) is mapped by the integral \(u = \int\varphi dz\), the neighborhood of each point \(z_0\) of \(F_n\) maps smoothly onto the simply covered neighborhood of a corresponding point \(u_0\). This happens, in fact, if at the point in question \((u-u_0)\) is to a first approximation proportional to \((z-z_0)\), the latter expression \((z-z_0)\) always being used for branch points and so on in the sense explained earlier. That \((u-u_0)\) and \((z-z_0)\) really are proportional in this sense at \emph{all} points of \(F_n\) follows directly, as one can easily check in detail, from what we have just said about the zeros and points of discontinuity of \(\varphi\)\Fn{Be sure to carry out the corresponding argument for \(p>1\) as well. In the map of \(F_n'\) by an integral \(\int\varphi dz\), a branch point will occur only at a point that is the image of one of the \((2p-2)\) movable zeros of \(\varphi\). We state without proof that the resulting image consists of \(p\) parallelograms stacked one above another, with any two parallelograms lying directly one above the other joined at two branch points. So in all there are indeed \((2p-2)\) such branch points (cf. Riemann, Abel'sche Functionen, no. 12).}.

\NFolio{I}{551}All our earlier arguments based on the integrals of the second kind, \emph{and thus in particular the derivation of the Riemann–Roch theorem, now remain valid without restriction for \(p=1\).} The only change, by the argument we have just given, is the same simplification as for \(p=0\), \emph{namely that \(\tau\) always has the value zero.} The case \(p=1\) also resembles the case \(p=0\) in that, as we see at once, we can certainly satisfy the single equation (3) \Go{en-f-I-541}{p. 541} required here with all the \(c\) nonzero. \emph{Thus for the chosen system of \(m\) points of discontinuity \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\) there are, for \(p=1\) as well, corresponding algebraic functions that really are \(m\)-valent}; let us keep this in mind for later.

Finally, let us use the Riemann–Roch theorem to supply the proof of the assertion left unproved in § 4, that for \(p>1\) those \((2p-2)\) zeros of the functions \(\varphi\) really are all movable on \(F_n\). Suppose, to the contrary, that at a point lying, say, over \(z_1\), all the functions \(\varphi\) vanish. Let us see, then, how many \emph{uni}valent functions there are on \(F_n\) that become infinite over \(z_1\). The Riemann–Roch theorem gives the value \(m-p+\tau+1 = 2\) for this number, since by our assumption \(m=1\), \(\tau=p\). These functions cannot all turn out to be functions of valence zero, that is, constants, either, as one can see by glancing at formula (1) \Go{en-f-I-547}{p. 547}. So there would really have to be univalent algebraic functions on \(F_n\). As is well known, this is impossible for \(p>0\), because otherwise the Riemann surface, whose genus is \(p>0\), could be mapped conformally onto a single-sheeted plane. We can state the result we have reached in the following concise form: \emph{Among the \(\varphi\)-quotients of \(F_n\) there are certainly some of valence exactly \((2p-2)\).}

\SecHead{\SecMark{1-3-2-s7}{§ 7. The Brill–Noether reciprocity theorem. Special functions}}{§ 7.}{The Brill–Noether reciprocity theorem. Special functions.}
Let \(w\) be an \(m\)-valent algebraic function on \(F_n\) with \(p>1\), whose \(m\) points of discontinuity lie at \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\); we assume that no two of these \(m\) points of \(F_n\) \NFolio{I}{552}coincide. By the Riemann–Roch theorem, the most general algebraic function that becomes infinite to the first order at each of these \(m\) places, or even at only some of them, and is otherwise finite, still contains a total of \((m-p+\tau+1)\) arbitrary constants, entering linearly. We now want to distinguish two cases, according as the integer \(\tau\) that occurs here is zero or positive. \emph{In the former case \((\tau=0)\) we call the given function \(w\) general; in the latter case \((\tau>0)\) we call it a special function.} Thus, to repeat, we use this last name for every \(m\)-valent algebraic function on \(F_n\) at whose \(m\) points of discontinuity one or more functions \(\varphi\) vanish. It is clear, then, that the valence of a special function satisfies \(m\leqq 2p-2\). We now want to see what more can be said about these special functions on \(F_n\).

Let the function \(w\) we started with be a special function, and let the \(\tau\) linearly independent functions \(\varphi\) that vanish at its points of discontinuity be chosen in some particular way and denoted by \(\varphi_1,\penalty300  \varphi_2,\penalty300  \cdots,\penalty300  \varphi_\tau\). Let the movable zeros of any one of them, say the first, \(\varphi_1\), lie at \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m,\penalty300  z_{m+1},\penalty300  \cdots,\penalty300  z_{2p-2}\), of which the first \(m\) are the given points of discontinuity of our special function \(w\). Now form the following function, which still contains \(\tau\) arbitrary parameters \(\alpha\):
\[w' = \frac{\alpha_1\varphi_1 + \alpha_2\varphi_2 + \cdots + \alpha_\tau\varphi_\tau}{\varphi_1}. \tag{1}\]
Its form shows that it too is a special function. As we see, \(w'\) is one of those algebraic functions on \(F_n\) that become infinite to the first order at each of the \(m' = 2p-2-m\) points \(z_{m+1},\penalty300  z_{m+2},\penalty300  \cdots,\penalty300  z_{2p-2}\), or even at only some of them, and remain finite elsewhere. By the Riemann–Roch theorem the most general function of this kind contains exactly \((m'-p+\tau'+1)\) arbitrary parameters, where \(\tau'\) is the number of linearly independent \(\varphi\) that vanish at the \(m'\) points \(z_{m+1}, \cdots\) in question. But the function \(w'\) is of this kind and already contains \(\tau\) parameters; it follows that we must have
\[\tau\leqq m'-p+\tau'+1.\tag{2}\]

We now make an entirely analogous argument, starting from one particular function among (1). Let the \(\tau'\) linearly independent functions \(\varphi\) that vanish at the \(m'\) points \(z_{m+1}, \cdots\) be \(\varphi_1,\penalty300  \varphi_2',\penalty300  \varphi_3',\penalty300  \cdots,\penalty300  \varphi_{\tau'}'\), the first of them, \(\varphi_1\), being the function we have \NFolio{I}{553}been calling by that name all along. Now form the following function, containing \(\tau'\) arbitrary constants:
\[w'' = \frac{\beta_1\varphi_1 + \beta_2\varphi_2' + \cdots + \beta_{\tau'}\varphi_{\tau'}'}{\varphi_1}. \tag{3}\]
Clearly it belongs to those functions that become infinite at the \(m\) points \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\), or at some of them, and are finite everywhere else. So, applying the Riemann–Roch theorem again, we find
\[\tau'\leqq m-p+\tau+1. \tag{4}\]

Now let us add formulas (2) and (4). Since \(m+m' = 2p-2\), this gives \(\tau+\tau'\leqq\tau+\tau'\). Reasoning back from this, we now conclude \emph{that only the equality sign can hold in both \((2)\) and \((4)\)}, and hence that the integers in question satisfy the equations
\[\begin{aligned} \tau &= m'-p+\tau'+1, \\ \tau' &= m-p+\tau+1, \end{aligned} \tag{5}\]
either of which, incidentally, follows from the other by \(m+m' = 2p-2\). Several important theorems follow from this. We state first the following theorem, which characterizes the reciprocal relation between the special functions (1) and (3): \emph{If \(m\) of the \((2p-2)\) movable zeros of an arbitrary function \(\varphi\) have altogether \(\infty^{\tau'}\) special functions on \(F_n\) belonging to them in the sense we have often specified}\Fn{This means that the most general of them contains \(\tau'\) variable parameters linearly, or is a linear combination of \((\tau'-1)\) particular functions of its kind together with an additive constant (cf. formula (3) in the text).}, \emph{then to the \(m' = 2p-2-m\) remaining zeros of the same \(\varphi\) there belongs a system of \(\infty^\tau\) special functions, with \(\tau\) and \(\tau'\) linked by the identities \((5)\).}

The theorem we have just reached was first stated in full by Brill and Noether\Fn{In the important paper already mentioned on \Go{en-f-I-549}{p. 549}: \emph{Über die algebraischen Functionen und ihre Anwendung in der Geometrie}, Math. Ann. vol. 7, p. 269 (1873).}, but in the passage just cited they called it simply the Riemann–Roch theorem\Fn{Cf. the introduction (\Go{en-f-I-271}{p. 271}) and \Go{en-1-3-2-s5}{§ 5} (\Go{en-f-I-280}{p. 280}) of the paper just named; cf. also the clarifications Mr. Brill has recently given on this question of priority in vol. 36 of the Mathematische Annalen (\emph{Über algebraische Correspondenzen} II, cf. especially p. 321 ff. there).}. \NFolio{I}{554}Yet in establishing this reciprocity between different systems of special functions, the theorem goes in a characteristic way beyond the Riemann–Roch theorem proper (as presented above). For this reason we depart from the name the two authors originally introduced and call it here instead the \emph{Brill–Noether reciprocity theorem}.

We now draw another important conclusion from the fact that, by formula (5), (3) gives the most general algebraic function on \(F_n\) belonging in our usual sense to the \(m\) points \(z_1,\penalty300  z_2,\penalty300  \cdots,\penalty300  z_m\). Indeed, the function (3) is a linear combination of \((\tau'-1)\) particular functions of its kind, \(\frac{\varphi_2'}{\varphi_1},\penalty300  \frac{\varphi_3'}{\varphi_1},\penalty300  \cdots,\penalty300  \frac{\varphi_{\tau'}'}{\varphi_1}\). But among the functions belonging to \(z_1, \ldots, z_m\) is the function \(w\) we started with. Since it was to be an arbitrary special function on \(F_n\), we can read off from the right-hand side of (3) that \emph{every special function on \(F_n\) can be represented as a quotient of two functions \(\varphi\)}, a theorem whose converse is immediately evident. At the same time this says, in the simplest way, that all we have done here on the special functions of \(F_n\) has a meaning \emph{independent of the particular Riemann surface \(F_n\) on which we based the discussion}\Fn{Incidentally, it is easy to prove directly that every special function \(w\) is a \(\varphi\)-quotient. Suppose \(\varphi\) vanishes at the points of discontinuity of \(w\). Then \(\varphi\cdot w\) is an algebraic function that behaves just as \(\varphi\) does at the branch points of \(F_n\) and at \(z=\infty\), and in any case has no discontinuities elsewhere. That is already enough to recognize \(\int\varphi w dz\) as an integral of the first kind, and hence \(\varphi w = \varphi'\) as a function \(\varphi\) on \(F_n\). This proves the theorem in question. From here, by working back, we can recover the Brill–Noether reciprocity theorem.}.

Let us now be given any algebraic function \(w\) on \(F_n\) whose valence is \(m<p+1\). By the Riemann–Roch theorem, for every algebraic function that exists we have \(m-p+\tau>0\). We conclude that if \(m<p+1\), we must have \(\tau>0\). Hence: \emph{Every algebraic function on \(F_n\) with valence \(m<p+1\) is a special function and as such can be represented as a quotient of two functions \(\varphi\).}

To find and study the special functions belonging to a surface \(F_n\) is one of the most interesting, but also one of the most difficult, parts of Riemann's theory, and the problem has so far by no means lent itself \NFolio{I}{555}to a complete solution. Indeed, it is here that we have to do full justice to the differences in type among surfaces of one and the same genus. For at the same \(p\), the theory of the corresponding special functions can turn out very differently for two distinct surfaces (that is, two surfaces that cannot be transformed into one another by means of their algebraic functions)\Fn{Cf. Brill and Noether l. c., and Brill's paper in vol. 36 of the Math. Annalen, just mentioned (\Go{en-f-I-553}{p. 553}).}. We are all the less obliged, moreover, to go into these questions at length here, since we would have no occasion later to make use of such an account. So let the following remarks suffice.

For the rational representation of the algebraic functions on \(F_n\) we take the function \(w\) alongside \(z\). We return to the \(p\) linear equations (1) \Go{en-f-I-547}{p. 547} and replace the functions \(\varphi\) used there by their rational expressions \(\varphi_k = R_k(w, z)\) in \(w\) and \(z\). The equations then read
\[c_1R_k(w_1, z_1) + c_2R_k(w_2, z_2) + \cdots + c_mR_k(w_m, z_m) = 0,\tag{6}\]
with \(k = 1,\penalty300  2,\penalty300  \cdots,\penalty300  p\). The \(m\) systems of values of \(w\), \(z\) are each linked by the equation \(f(w, z)=0\) between \(w\) and \(z\), so that besides (6) we have the following \(m\) equations:
\[f(w_1, z_1) = 0, \quad f(w_2, z_2) = 0, \cdots, f(w_m, z_m) = 0. \tag{7}\]
If we now want all the \(m\)-valent functions on \(F_n\), we will have to let not only the \(c\) but also the \(2m\) quantities \(w_1, z_1; w_2, z_2; \cdots\) vary. Each solution of equations (6), (7) then gives us (by the corresponding equation (2) \Go{en-f-I-540}{p. 540}) an algebraic function belonging to our surface.

Here in particular the question arises: for a given \(F_n\), what is the smallest value of \(m\) for which there are still functions of that valence on \(F_n\)? If \(w\) is an \(m\)-valent function, then so is \(w' = \frac{1}{w-a}\), and clearly we can always choose \(a\) so that one of the points of discontinuity of \(w'\) lies at any prescribed point of \(F_n\). So if for a particular \(m\) there is any solution of (6) and (7) at all, there \NFolio{I}{556}will still be one if, say, the system of values \(z_m\), \(w_m\) is chosen arbitrarily, subject of course to the relation \(f(w_m, z_m)=0\). But then the only unknowns left in our relations are the \((2m-2)\) quantities \(w_1, z_1; \cdots; w_{m-1}, z_{m-1}\), to which we must add as further unknowns the \((m-1)\) ratios of the \(c\). Altogether, then, we have \((3m-3)\) unknowns with which to satisfy \((m+p-1)\) equations. If we assume that these equations are independent of one another, we have solutions if and only if \(m+p-1\leqq 3m-3\). Solving this inequality for \(m\) gives the theorem: \emph{On \(F_n\) there are algebraic functions belonging to the surface only for those values \(m\) that satisfy the inequality:}
\[m\geqq\frac{p+2}{2}. \tag{8}\]

We can, however, state this theorem only with strong qualifications; and in fact it is extremely easy to show that there are exceptions. For example, construct any two-sheeted surface over the \(z\)-plane with \((2p+2)\) branch points. It has genus \(p\), and yet \(z\) is a bivalent algebraic function on it. In the same way, by constructing suitable three-sheeted surfaces and so on, we show that there are surfaces of genus \(p\) with trivalent, tetravalent, and so on, algebraic functions. So here we have special surfaces of genus \(p\) for which the minimum value of \(m\) falls below the bound given by (8). We maintain, however: \emph{Not every surface of genus \(p\) has bivalent algebraic functions, and so on.} To be sure, we cannot stop here for the general proof of this theorem; in any event, we will return in detail to the assertion just made when we come to the case \(p=3\), which will be of most interest to us later.

\SecHead{\SecMark{1-3-2-s8}{§ 8. Introducing the language of analytic geometry}}{§ 8.}{Introducing the language of analytic geometry.}
If we want to put our results to good use and carry them further, it helps in several ways to use the language that has grown up in analytic geometry and then to recast our questions of function theory in its ways of picturing things, in a manner we will specify in a moment. The foundations for this are given by the theory \emph{of algebraic curves}, as the geometers had worked it out by the time Riemann appeared. It was Clebsch who first brought Riemann's theory and the theory of curves into closer contact, \NFolio{I}{557}and Brill and Noether in particular who developed the connection\Fn{Cf. the paper already mentioned on p. 553 in vol. 7 of the Math. Annalen (1873), and Clebsch's \emph{Vorlesungen über Geometrie}, edited by Lindemann (sixth part, 1876).}. Moreover, this method goes beyond Riemann in one respect that we will specify more closely later; it is therefore not just a matter of form.

Suppose we are given a system of \(\nu\) linearly independent \(m\)-valent algebraic functions on \(F_n\), namely \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\), all of which become infinite at the very same \(m\) points of \(F_n\). The idea is then a simple one: \emph{to take these \(\nu\) variable quantities \(w\) as point coordinates in the space \(R_\nu\) of \(\nu\) dimensions.} If this step is not to cause confusion, it needs some further explanation on two counts. We are all the more willing to give it because the points that matter here are usually passed over rather quickly. That may explain why even now one often notices a certain reluctance among function theorists to adopt this way of thinking.

We stress first of all that by interpreting the \(w\) as ordinary coordinates we by no means intend to rule out \emph{complex values} for them. In fact, this puts us in no conflict whatever with the usual ways of thinking in the analytic geometry of the plane and of space. There too, when necessary, we allow the coordinates to take arbitrary complex values, and so retain the language drawn from direct intuition of real figures for a field of algebraic inquiry that is not itself immediately open to direct intuition and can be made accessible to it only by artificial means\Fn{Namely by von Staudt's interpretation, which we will not go into further in the text (von Staudt, Beiträge zur Geometrie der Lage, Nuremberg 1856--61).}. Some inconsistencies of wording are then unavoidable. Take, for example, the lowest case \(\nu=1\). We have only one coordinate \(w_0\) and accordingly need a space \(R_1\) of one dimension, which we will interpret in the usual way by the points \emph{of a fixed straight line}. But what we mean by \(R_1\) is really a two-dimensional region, namely the set of \emph{complex values} of the quantity \(w_0\), the very same set that we have been in the habit of picturing in a “plane.” So from now on we will call \NFolio{I}{558}what used to be a “many-sheeted surface over the plane of the complex variable” a “multiply covered straight line.” This change in terms may be inconvenient, but there is no real difficulty in it. As we go on, the context will never leave any doubt about what each expression means.

Next we point out that from the outset we put \emph{arbitrarily many} coordinates \(w\) side by side, namely \(\nu\) of them, and so look ahead to geometric considerations and constructions in a space \(R_\nu\) of \(\nu\) dimensions. Take this, too, as nothing more than a wish to retain the flexible language of ordinary geometry in a field not open to direct intuition.

It is interesting, by the way, to see how slowly the step we are advocating gained ground in the theory of algebraic curves, despite the much earlier discussions by Grassmann (1844) and others. In the paper by Brill and Noether we have cited repeatedly, for example, they speak explicitly only of curves in \(R_2\) or \(R_3\), although they have everything they need there to consider \(R_4, R_5, \cdots\) as well. The first paper in this line of work to give spaces of higher dimension quite the same standing was probably Clifford's (\emph{on the Classification of Loci}, Philosophical Transactions, vol. 169, Jan. 1879). That \(R_1\), finally, is to count as a full member of the sequence of spaces \(R_\nu\) (so that, as we have already indicated, the entire theory of many-sheeted surfaces over the \((x+iy)\)-plane turns into a theory of the multiply covered straight line) was probably first stressed in several places by Klein (cf., for example, the paper \emph{Über unendlich viele Normalformen des elliptischen Integrals erster Gattung} in the Sitzungsberichte der Münchener Akademie for 1880, or in vol. 17 of the Math. Annalen). Riemann's theory of functions clearly uses only \(R_1\); what is new now is to consider \(R_2, R_3, \cdots\). We can readily see why this may be an advantage when we remember that many relations are much easier to see in plane geometry or in the geometry of ordinary space than in the geometry of the straight line.

\SecHead{\SecMark{1-3-2-s9}{§ 9. The curve in the space Rν of ν dimensions}}{§ 9.}{The curve in the space \(R_\nu\) of \(\nu\) dimensions.}
We now have to carry out the idea we have proposed in a little more detail. The quantities \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\), which up to now we have considered on the given Riemann \NFolio{I}{559}surface, are henceforth, we said, to be interpreted as point coordinates in \(R_\nu\). By considering all the systems of values of the \(w\) that correspond to the different points of our Riemann surface, we clearly get the points of a definite \emph{curve} in \(R_\nu\), and this curve will now take the place of the Riemann surface as our counterpart to the algebraic configuration.

Here there are two possibilities we will have to distinguish from the outset. Generally speaking, a given system of values of \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) that we are considering may occur at only one point of our Riemann surface, or it may occur at \(\mu\) points of the surface. In the first case our curve corresponds uniquely, point for point, to the given Riemann surface (which is not to rule out isolated exceptions if our curve has multiple points at which different branches meet). In the other case, to make the correspondence unique, we have to resort to a device that we just used quite naturally for the straight line (which represented \(R_1\)). That is, \emph{we will think of the curve in \(R_\nu\) as covered \(\mu\) times.} The \emph{order} of the curve, however, will be \(m\) in the first case and \(\frac{m}{\mu}\) in the second. For the left-hand side of the linear equation
\[\alpha_0w_0 + \alpha_1w_1 + \cdots + \alpha_{\nu-1}w_{\nu-1} + \alpha_\nu = 0,\tag{1}\]
with arbitrarily chosen coefficients \(\alpha\), has by our assumption \(m\) \emph{zeros} on the Riemann surface. The linear space \(R_{\nu-1}\) represented by this equation will therefore have just as many points of \emph{intersection} with our curve, provided only that, to make the correspondence with the Riemann surface unique, we think of the curve as multiply covered if necessary. But of the \(m\) points of intersection that arise, groups of \(\mu\) clearly coincide at a single point, so that we have only \(\frac{m}{\mu}\) distinct points of intersection, as was to be proved.

Let us also note why in the last section we explicitly required \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) to be linearly independent. If they were not, so that an equation (1) held for \emph{all} the values they take on the Riemann surface, the corresponding equation would hold identically on our curve in \(R_\nu\). So our curve would not lie \emph{properly} in \(R_\nu\), but would already lie in the \(R_{\nu-1}\) represented by (1).

\NFolio{I}{560}What we have to do now is to go over, in geometric form and with our curve before us, all the considerations we brought to bear on the functions that exist on a given Riemann surface. Let us first take, say, the case of a simply covered curve and consider what the algebraic functions belonging to the Riemann surface mean in the space \(R_\nu\). By hypothesis, any given system of values that \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) can take on the Riemann surface is taken, generally speaking, at only \emph{one} point of it. It is easy to see, then, that the algebraic functions in question can be expressed \emph{rationally} in terms of \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) (as we showed in full detail above on \Go{en-f-I-499}{p. 499} in the special case of a curve in \(R_2\)). Conversely, every rational function of the \(w\) in turn gives an algebraic function on the surface. Now let us write any such rational function of \(w_0,\penalty300  w_1,\penalty300  \cdots,\penalty300  w_{\nu-1}\) as the quotient of two integral functions:
\[R(w_0, w_1, \cdots, w_{\nu-1}) = \frac{\Psi(w_0, w_1, \cdots, w_{\nu-1})}{\mathsf{X}(w_0, w_1, \cdots, w_{\nu-1})}. \tag{2}\]
The points of our Riemann surface at which \(R\) takes an arbitrarily chosen value \(C\) then appear as the points of our curve at which the equation
\[\Psi - C\mathsf{X} = 0\tag{3}\]
is satisfied without \(\Psi\) and \(\mathsf{X}\) both vanishing. For brevity, let us call the manifold represented by \(\Psi=0\) or \(\mathsf{X}=0\) a \emph{surface} in the space \(R_\nu\) (just as we will call the linear manifolds (1) \emph{planes} whenever this cannot cause a misunderstanding). Equation (3) then gives what geometry calls a \emph{pencil of surfaces}. The points at which \(\Psi\) and \(\mathsf{X}\) vanish together (if there are any) are called \emph{base points} of the pencil (3). It follows that the points of our Riemann surface at which \(R=C\) correspond to \emph{those points of intersection of our curve with the surface represented by \((3)\) that are not base points of the pencil in question.}

Or (to give another example of this sort of translation), let us consider in turn the curves in \(R_1,\penalty300  R_2,\penalty300  R_3,\penalty300  \cdots\) that correspond to our Riemann surface when we take first \(w_0\) alone as given, then \(w_0\) and \(w_1\) together, then \(w_0\), \(w_1\), \(w_2\), and so on. Thus we have in turn a straight line, a plane curve, a space curve proper (in \(R_3\)), and so on. And what will be their geometric relation to one another? \NFolio{I}{561}If of the coordinates \(x\), \(y\) of a point in the plane we take only the \(x\), what this means geometrically is that we “project” the point onto the \(x\)-axis. \emph{So each of our successive curves will be a projection of the next.} Here we see quite clearly what we only hinted at at the end of the preceding section: it can be simpler to consider larger values of \(\nu\) than smaller ones. Indeed, a plane curve, a space curve, and so on can have elegant properties that are lost in projection or at any rate are hard to discern there\Fn{This brings us to a general method of geometric deduction. Cf., for example, G. Veronese: \emph{Behandlung der projectiven Verhältnisse der Räume von verschiedenen Dimensionen durch das Princip des Projicierens und des Schneidens}, Math. Ann. vol. 19 (1881), and the interesting investigations by Segre and others.}.

\SecHead{\SecMark{1-3-2-s10}{§ 10. Equivalent systems of points. Homogeneous coordinates. The projective point of view}}{§ 10.}{Equivalent systems of points. Homogeneous coordinates. The projective point of view.}
What we said briefly in the last section is already enough to make clear how considering the curve in \(R_\nu\) can lead us to broaden the concepts of function theory we have explained so far. Up to now, whenever we dealt with an algebraic function on a Riemann surface, we always paid particular attention to the system of its points of infinity. But in (2) of the last section we wrote such a function in the form \(R = \frac{\Psi}{\mathsf{X}}\), and geometrically speaking \(\mathsf{X}=0\) is by no means necessarily distinguished among the surfaces of the pencil \(\Psi - C\mathsf{X} = 0\). We will therefore want to give all the systems of points of our curve specified by varying \(C\) the same attention that we have so far given only to the system corresponding to \(C=\infty\). Indeed, we can easily replace our function \(R\) by one for which any one of these systems of points, say the one given by
\[\Psi - C'\mathsf{X} = 0,\]
supplies the points of infinity, while at the same time some other system of points, for example the one represented by
\[\Psi - C''\mathsf{X} = 0,\]
supplies the zeros. In place of \(R = \frac{\Psi}{\mathsf{X}}\) we need only consider the quotient \NFolio{I}{562}\[\frac{\Psi - C''\mathsf{X}}{\Psi - C'\mathsf{X}}.\tag{1}\]
\emph{So from now on we will name the systems of points in question in such a way that none appears distinguished from the others.} In general, we will call two such systems of points of our curve (or Riemann surface) \emph{equivalent} if they can serve as the zeros and points of infinity of a function \(R\). The infinitely many systems of points represented by
\[R = C, \quad \text{ or } \Psi - C\mathsf{X} = 0\tag{2}\]
are then all equivalent to one another and, since \(C\) enters equation (2) linearly, form \emph{a singly infinite linear family of equivalent systems of points}\Fn{Brill and Noether l. c. use the term “corresidual” in place of the word “equivalent”; the word “equivalent” in the sense meant in the text was introduced by Dedekind and Weber (Crelle's Journal, vol. 92, 1880).}.

We can now clearly argue in exactly the same way if, instead of the single function \(R\), we start from a linear combination of several, say \(\mu\), arbitrary rational functions of \(w_0, w_1, \cdots\):
\[R + \alpha_1R_1 + \cdots + \alpha_{\mu-1}R_{\mu-1}\tag{3}\]
(where the \(\alpha\) are parameters that can vary arbitrarily). For we can put any such linear combination in the form
\[\frac{\Psi + \alpha_1\Psi_1 + \cdots + \alpha_{\mu-1}\Psi_{\mu-1}}{\mathsf{X}},\]
where the \(\Psi\), \(\mathsf{X}\) are integral rational functions of our coordinates \(w\), and we will then find that any two systems of points
\[\left\{\begin{aligned} & \Psi + \alpha_1'\Psi_1 + \cdots + \alpha_{\mu-1}'\Psi_{\mu-1} - C'\mathsf{X} = 0, \\ & \Psi + \alpha_1''\Psi_1 + \cdots + \alpha_{\mu-1}''\Psi_{\mu-1} - C''\mathsf{X} = 0\end{aligned}\right. \tag{4}\]
(where the \(\alpha'\), \(\alpha''\), \(C'\), \(C''\) are any constants) are equivalent to one another\Fn{We always, however, leave out of the individual system of points the “base points,” where \(\Psi,\penalty300  \Psi_1,\penalty300  \cdots,\penalty300  \Psi_{\mu-1},\penalty300  \mathsf{X}\) vanish together.}. \emph{So, corresponding to formula \((4)\), we now have a \(\mu\)-fold infinite linear family of equivalent systems of points.} All these systems of points are now of equal interest to us. We prefer no one of them, any more than we single out one particular rational function from all the different ones we can form in accordance with formulas (4):
\[\frac{\Psi + \alpha_1''\Psi_1 + \cdots + \alpha_{\mu-1}''\Psi_{\mu-1} - C''\mathsf{X}}{\Psi + \alpha_1'\Psi_1 + \cdots + \alpha_{\mu-1}'\Psi_{\mu-1} - C'\mathsf{X}}.\]

\NFolio{I}{563}We can see how the theory of algebraic functions determined by their points of infinity thus turns into a theory of linear families of systems of points equivalent to one another. In particular, the Riemann–Roch theorem turns into this one: \emph{A system of \(m\) points of our curve at which a total of \(\tau\) linearly independent functions \(\varphi\) vanish always belongs to an \((m-p+\tau)\)-fold infinite linear family of equivalent systems of points.}

We have set this out as briefly as possible, without saying anything in particular about those points of our curve that lie infinitely far away in \(R_\nu\), that is, those to which infinitely large values of our coordinates \(w\) belong. But if we want to look more closely, we will have to use the analytic device without which more general investigations of algebraic curves are altogether unthinkable, \emph{the device of homogeneous coordinates.} In place of the \(\nu\) quantities \(w_0, \cdots, w_{\nu-1}\) we then introduce the \emph{ratios} of \((\nu+1)\) quantities \(x_0, \cdots, x_\nu\), writing, say,
\[w_0 : w_1 : \cdots : w_{\nu-1} : 1 = x_0 : x_1 : \cdots : x_{\nu-1} : x_\nu, \tag{5}\]
and so turn the integral rational functions \(\Psi\), \(\mathsf{X}\) of the \(w\) that we were just considering into \emph{homogeneous} integral rational functions of the \(x\) (so-called \emph{forms} in the \(x\)). We will not carry this any further here for the general functions (3), but will now confine ourselves instead to the linear functions
\[w_0 + \alpha_1w_1 + \cdots + \alpha_{\nu-1}w_{\nu-1}. \tag{6}\]
By putting them in the form
\[\frac{x_0 + \alpha_1x_1 + \cdots + \alpha_{\nu-1}x_{\nu-1}}{x_\nu}, \tag{7}\]
we see that the points of our curve at \(\infty\) (cut out by \(x_\nu=0\)) are equivalent to every system of points cut out by an arbitrary “plane”
\[x_0 + \alpha_1x_1 + \cdots + \alpha_{\nu-1}x_{\nu-1} - Cx_\nu = 0,\tag{8}\]
and that, corresponding to the \(\infty^\nu\) planes in our \(R_\nu\), we have on our curve \emph{a \(\nu\)-fold infinite linear family of equivalent systems of points.}

And now recall the point of view of \emph{projective geometry.} From this point of view the coordinate system of the \(x\) appears as only one of infinitely many systems on an equal footing, which are given by \NFolio{I}{564}\[x_i' = \sum a_{ik}x_k, (i, k = 0, 1, \cdots \nu; |a_{ik}|\gtrless 0),\tag{9}\]
and thus arise from that system by a linear substitution. In representing the curve, this comes down to our being free to replace the \((\nu+1)\) planes \(x_k=0\) by any \((\nu+1)\) linearly independent planes \(x_i'=0\). For the systems of points cut out on our curve by the planes of the coordinate system, this plainly gives precise expression to the principle we laid down above, \emph{that equivalent systems of points are to be treated on an equal footing and that the representation of a linear family of equivalent systems of points is therefore not to be based on any particular ones among them}. Accordingly, from now on we will consider the curve in \(R_\nu\) throughout in the \emph{projective sense}\Fn{From the algebraic point of view, what we have done in the text leads us to consider on the curve in \(R_\nu\), in general, the \emph{forms} made from \(x_0,\penalty300  x_1,\penalty300  \cdots,\penalty300  x_\nu\) in the sense of \emph{invariant theory}. We will return to this idea later when we have occasion to do so; for the present we refer to Klein's account: \emph{Zur Theorie der Abel'schen Functionen} (Math. Ann. vol. 36, 1889).}. Two curves that can be transformed into one another by a substitution (9) then count as identical for us. Thus, corresponding to the \(\nu\)-fold infinite linear family of equivalent systems of points (8), we have in this sense a single, completely determined curve in \(R_\nu\). \emph{In the same sense, every singly, doubly, \(\ldots\) infinite linear family of equivalent systems of points we may construct on the Riemann surface will have a well-defined curve in \(R_1, R_2, \cdots\), respectively.} This is the point of view we wanted finally to reach here, and it is the one we will work with in the sections that follow.

\SecHead{\SecMark{1-3-2-s11}{§ 11. On the normal curves Cm}}{§ 11.}{On the normal curves \(C_m\).}
The linear families of equivalent systems of points we distinguished a little while ago on a Riemann surface can be divided into types in several ways. By the Riemann–Roch theorem, as we already noted, every system of \(m\) given points belongs to an \((m-p+\tau)\)-fold infinite linear family. The first distinction that suggests itself is whether \(\tau=0\) or \(>0\). In the first case we will speak of a \emph{general} family, in the second, following the terminology of \Go{en-1-3-2-s7}{§ 7}, of a “\emph{special family}”\Fn{Cf. Brill and Noether, l. c.}. But there is another distinction \NFolio{I}{565}that we want above all to consider here.

For this we first have to explain a rather difficult point\Fn{Cf. Brill and Noether, l. c.}. Suppose \(m\) points are given at will. It may happen that one or more of these points is \emph{common} to \emph{all} the \(\infty^{m-p+\tau}\) systems of points equivalent to the system of the given points. This happens when \((\tau+1)\), or \((\tau+2)\), \(\cdots\) functions \(\varphi\) vanish at the remaining \((m-1)\), or \((m-2)\), \(\cdots\) points, respectively. For then there will likewise be \(\infty^{m-p+\tau}\) systems of points equivalent to the \((m-1)\), \((m-2)\), \(\cdots\) points left: \emph{So if we leave the fixed \(1\)st, \(2\)nd, \(\cdots\) point out of account, we arrive at the same systems of points whether we start from the \(m\) given points or from the \((m-1)\), the \((m-2)\), \(\cdots\).} For the systems in question now each contain not \(m\) but only \((m-1)\) or \((m-2)\), \(\cdots\) \emph{movable} points. --- In view of this possibility we will now make a natural simplifying convention. We will agree that for any given linear family of equivalent systems of points we will always consider only the \emph{movable} points of the individual systems and denote the number so found by \(m\). Only under this convention are the following statements exact.

Here is the distinction we want to introduce into the theory of linear families. Suppose we are given a family each of whose systems contains \(m\) (movable) points. The family is then either identical with the whole family that the Riemann–Roch theorem lets us construct from one of its systems of \(m\) points, and which has \((m-p+\tau)\) dimensions, or merely contained in that whole family. In the former case we will speak of a \emph{complete family}, in the other of a \emph{partial family}. The number \(\nu\) of parameters in a partial family is of course \(<(m-p+\tau)\).

We now look again at the curve in \(R_\nu\). By hypothesis the systems of points were each to contain \(m\) movable points, so the corresponding curve, if indeed we may take it to be simply covered, will be of order \(m\): it is a \(C_m\). Now we distinguish whether we started from a complete family or a partial family. In the first case
\[\nu=m-p+\tau; \tag{1}\]
\emph{we then speak of a normal curve \(C_m\).} Clearly, beside the \NFolio{I}{566}normal curves, the other \(C_m\) (corresponding to partial families) are only of secondary importance. \emph{For all these \(C_m\) lying in spaces of lower dimension can be derived from the corresponding normal curve in \(R_{m-p+\tau}\) by repeated projection.} Indeed, their analytic representation follows from the formula
\[w_0:w_1:\cdots:w_{m-p+\tau-1}:1=x_0:x_1:\cdots:x_{m-p+\tau}, \tag{2}\]
which gives the normal curve, by leaving out some of the \(w\), that is, some of the \(x\). Conversely, the normal curve \(C_m\) itself is certainly not the projection of a curve of order \(m\) lying in a space of higher dimension. This does not rule out its being the projection of a curve of order \((m+1)\), \((m+2)\), \(\cdots\); we will only have to make the projection from a point that belongs to the curve we are projecting (for then the order of the curve drops under projection, a point we will not go into further here).

For completeness, let us now also consider the case of \emph{multiply covered} normal curves. Suppose we have a \(\mu\)-fold covering, so that our normal curve is a curve of order \(\frac{m}{\mu}\) counted \(\mu\) times. Now it is clear from elementary considerations of analytic geometry that in a space of \((m-p+\tau)\) dimensions no curve of order \(<m-p+\tau\) can lie properly (any curve of lower order belonging to \(R_{m-p+\tau}\) already lies in a space of lower dimension). We thus find the inequality that will be useful later:
\[\frac{m}{\mu}\geqq m-p+\tau\]
or
\[\mu\leqq\frac{m}{m-p+\tau}. \tag{3}\]

\SecHead{\SecMark{1-3-2-s12}{§ 12. Rational and elliptic normal curves in particular}}{§ 12.}{Rational and elliptic normal curves in particular.}
We will now spell out what we did in the last section for the two lowest cases \(p=0\) and \(p=1\). In both of them there is a particular simplification over the general theory: the number \(\tau\) in the Riemann–Roch theorem is always equal to zero. The complications discussed at the beginning of the last section thus fall away of themselves in these cases.

As for the case \(p=0\), the simplest functions on the Riemann surface are the \NFolio{I}{567}\emph{principal functions} (cf. \Go{en-1-3-2-s1}{§ 1}, \Go{en-f-I-533}{p. 533} ff.), and we will start straightaway with one of them, which we will call \(z\). Next let
\[a_1, a_2, \cdots, a_m\]
be a first list of \(m\) places on the surface, and
\[b_1, b_2, \cdots, b_m\]
a second such list. In
\[\frac{(z-a_1)(z-a_2)\cdots(z-a_m)}{(z-b_1)(z-b_2)\cdots(z-b_m)}\tag{1}\]
we then have an algebraic function belonging to the surface that vanishes at the points \(a\) (and nowhere else) and becomes infinite at the points \(b\) (and nowhere else). We see that \emph{any two systems of \(m\) points on the surface are equivalent to one another.} This agrees with the count in the Riemann–Roch theorem (cf. \Go{en-f-I-563}{p. 563}), which in this case gives for every system of \(m\) points an \(m\)-fold infinite linear family of equivalent systems of points. It follows \emph{that (from our projective point of view) for \(p=0\) there is only a single normal curve \(C_m\) in the space \(R_m\).} It is well known in the more recent geometric literature as the \emph{rational normal curve \(C_m\)}\Fn{Cf., for example, Franz Meyer's systematic account in his book \emph{Apolarität und rationale Curven} (Tübingen, 1883).}. To represent it, we write
\[x_0:x_1:\cdots:x_m=g_0(z):g_1(z):\cdots:g_m(z), \tag{2}\]
where the \(g\) are linearly independent integral rational functions of \(z\) of degree \(m\). As special cases, for \(m=1\) we have the simply covered straight line, for \(m=2\) the plane conic, and so on. More generally, from the projective point of view there is only \emph{one} \(C_m\) lying properly in \(R_m\). Indeed, every such \(C_m\) has genus \(p=0\), as we can readily infer from the fact that it can be projected repeatedly, each time from one of its points, down to a \(C_1\) in \(R_1\), that is, a simple straight line.

Let us now consider the case \(p=1\). The simplest form of equation belonging to a Riemann surface of genus 1 that we established earlier was the following:
\[\wp'^2=4\wp^3-g_2\wp-g_3. \tag{3}\]
Here the absolute invariant \(\frac{g_2^3}{g_3^2}\) is a constant that cannot be changed in any way, so its value is characteristic of the configuration \(p=1\) under consideration. We usually express this by saying that \emph{the configurations \(p=1\) have a modulus.} This is a first essential difference from the case \(p=0\).

\NFolio{I}{568}We now consider linear families of equivalent systems of points on the particular configuration given by (3). For these the Riemann–Roch theorem gives: \emph{Every system of \(m\) points belongs to an \((m-1)\)-fold infinite linear family.}

From this we conclude that on our Riemann surface belonging to (3) there is altogether a singly infinite set of such linear families of systems of \(m\) points each, and so \emph{we can pass from (3) to normal curves \(C_m\) in \(R_{m-1}\) in a singly infinite number of ways.} For \(m=2\) we have the doubly covered straight line (which we have long known must carry 4 branch points if it is to have genus \(p=1\)), for \(m=3\) the plane curve of order three, and so on and so on.

The best way to look more closely at the normal curves that arise in this way is to use the theory of elliptic functions. Let
\[u=\int\frac{d\wp}{\sqrt{4\wp^3-g_2\wp-g_3}}\tag{4}\]
be the one everywhere finite integral belonging to (3). The coordinates of the points of the normal curve \(C_m\) then turn out to be proportional to doubly periodic functions of \(u\) that vanish \(m\) times within the period parallelogram of the \(u\)-plane. And now a very remarkable fact emerges. In accordance with the formula
\[u'=u+C,\tag{5}\]
our equation (3) is transformed into itself in a singly infinite number of ways. These transformations permute precisely the distinct linear families we found just now, the singly infinite collection of \((m-1)\)-dimensional families of systems of \(m\) points each. The result is \emph{that the normal curves \(C_m\) we can derive from \((3)\) for these different families all turn out to be identical to one another (to put it briefly).} We will come back to this below, where we will treat the theory of these normal curves in detail, and for the moment will content ourselves with referring to Klein's paper: \emph{Über die elliptischen Normalcurven der \(n^{\text{ten}}\) Ordnung und zugehörige Modulfunctionen der \(n^{\text{ten}}\) Stufe} (Abhandl. der K. sächs. Ges. der Wiss., Math.-phys. Classe, vol. 13, 1885)\Fn{Cf. also Segre: \emph{Remarques sur les transformations uniformes des courbes elliptiques en elles-mêmes}, Math. Ann. vol. 27 (1886).}.

\NFolio{I}{569}\SecHead{\SecMark{1-3-2-s13}{§ 13. The cases p>1: the normal curve of the φ}}{§ 13.}{The cases \(p>1\): the normal curve of the \(\varphi\).}
Of the various normal curves belonging to a Riemann surface with \(p>1\), we will look a little more closely at just one here, which will be especially important later. If we denote \(p\) linearly independent everywhere finite integrals belonging to the surface by \(j_1\), \(j_2\), \(\cdots\), \(j_p\), it was the \(p\) derivatives
\[\frac{dj_1}{dz}, \frac{dj_2}{dz}, \cdots, \frac{dj_p}{dz}\tag{1}\]
that gave us \(p\) linearly independent functions \(\varphi\). \emph{We will now take \(p\) homogeneous variables \(x_1\), \(x_2\), \(\cdots\), \(x_p\) proportional to these functions \(\varphi\),} which clearly comes down to writing the chain of ratios
\[x_1:x_2:\cdots:x_p=dj_1:dj_2:\cdots:dj_p. \tag{2}\]
As we run over our Riemann surface with the differentials \(dj\), the point with coordinates \(x\) so determined traces a curve that lies properly in the space \(R_{p-1}\), since the \(\varphi\), or the \(dj\), are linearly independent. \emph{This is the curve we will henceforth call the normal curve of the \(\varphi\).}

We saw earlier that each function \(\varphi\) vanishes at \((2p-2)\) “movable” points of the surface and that none of these \((2p-2)\) zeros is common to all the functions \(\varphi\). So the order of our curve, if we think of it as covered \(\mu\) times, is \(\frac{2p-2}{\mu}\). But now let us bring in inequality (3) \Go{en-f-I-566}{p. 566}. Here we must set \(m=2p-2\) and \(\tau\) \(=1\) (since, of course, we are dealing with systems of points in each of which \emph{one} function \(\varphi\) vanishes). This gives
\[\mu\leqq\frac{2p-2}{p-1}, \text{ d. h. } \mu\leqq 2.\]

We therefore have two cases to distinguish:

\emph{Either our curve is covered only once; it is then of order \((2p-2)\), and all the algebraic functions belonging to our Riemann surface can be expressed rationally in terms of the ratios of the \(\varphi\);}~---

\emph{or our curve is doubly covered, the curve as such being of order \((p-1)\) and therefore (since it lies “properly” in \(R_{p-1}\)) of genus zero.}

We will call the first case the \emph{general} case and the second the \emph{hyperelliptic} case. In fact it is only for \(p=2\) (when the normal curve of the \(\varphi\) must be the doubly covered straight line) that the hyperelliptic case always occurs; for all larger values \NFolio{I}{570}of \(p\) it is to be taken as an exception. We will go into the hyperelliptic case more closely in a moment; here let us add one particular remark on the general case.

We learned earlier that all special functions on a Riemann surface can be expressed as quotients of linear combinations of the \(\varphi\). This now means that all the \emph{special families} on the surface are cut out of our normal curve of the \(\varphi\) by linear aggregates (pencils, nets, and so on) of \emph{planes}. Let
\[\psi_1=0, \quad \psi_2=0, \cdots, \psi_\nu=0\]
be \(\nu\) linearly independent planes determining such a linear aggregate, and let
\[\psi_{\nu+1}=0, \cdots, \psi_p=0\]
be another \((p-\nu)\) planes linearly independent of one another and of \(\psi_1\), \(\cdots\), \(\psi_\nu\). If we now introduce point coordinates \(y\) and write
\[y_1:y_2:\cdots:y_\nu=\psi_1:\psi_2:\cdots:\psi_\nu, \tag{3}\]
we have the \emph{special curve} corresponding to our special family. If we write, correspondingly,
\[y_1:\cdots:y_\nu:\cdots:y_p=\psi_1:\cdots:\psi_\nu:\cdots:\psi_p, \tag{4}\]
we have our original normal curve of the \(\varphi\), referred to the coordinate system of the \(y\). Now formula (3) follows from formula (4) by dropping the last \((p-\nu)\) terms from both sides: \emph{The special curve thus arises from the normal curve of the \(\varphi\) by \((p-\nu)\) successive projections.}

The question, moreover, of what kinds of special curves exist in each case cannot be answered for all curves of a given genus \(p\) at once; here we have to distinguish between types (cf. \Go{en-f-I-555}{p. 555}). So we will not undertake any general investigations of this question either, but refer here and now to the various individual cases we will deal with later, which are also interesting from a more general point of view\Fn{For more details on the normal curve of the \(\varphi\) and the special curves that can be derived from it, cf. especially Weber: \emph{Über gewisse in der Theorie der Abel'schen Functionen auftretende Ausnahmefälle}, Math. Ann. vol. 13 (1878), Noether: \emph{Über die invariante Darstellung algebraischer Functionen}, Math. Ann. vol. 17 (1880), and shorter notes by Kraus and by Noether in vol. 16 and vol. 26 of the Math. Ann. (1879, 1886), respectively.}.

\NFolio{I}{571}\SecHead{\SecMark{1-3-2-s14}{§ 14. The cases p>1: the hyperelliptic case}}{§ 14.}{The cases \(p>1\): the hyperelliptic case.}
In the hyperelliptic case the normal curve of the \(\varphi\) was the doubly covered \(C_{p-1}\) in \(R_{p-1}\). Since such a \(C_{p-1}\) has genus zero, it can always be put into one-to-one correspondence with a straight line. We can therefore always picture the hyperelliptic configuration as a doubly covered straight line (or, to put it another way, as a two-sheeted Riemann surface over the \(z\)-plane). For this to give genus \(=p\), the two sheets must be joined at \(2p+2\) points. Let \(f_{2p+2}(z)=0\) be the equation by which we can specify these \(2p+2\) points (branch points). \emph{Then all the algebraic functions belonging to the hyperelliptic configuration must be expressible rationally in terms of \(z\) and \(\sqrt{f_{2p+2}(z)}\).} In particular, let us keep in mind this theorem, which is easy to prove indirectly: \emph{Every bivalent function belonging to our configuration is linear in \(z\).}

\emph{Conversely, the algebraic configuration defined by \(z\), \(\sqrt{f_{2p+2}(z)}\)} (provided only that \(f_{2p+2}(z)=0\) has distinct roots) \emph{is in every case a hyperelliptic configuration of genus \(p\)}\Fn{Thus for \(p>1\) every two-sheeted surface, and hence every \(F_n\) with bivalent functions at all, is hyperelliptic.}. For we find that
\[j_1=\int\frac{dz}{\sqrt{f(z)}}, \quad j_2=\int\frac{z\,dz}{\sqrt{f(z)}}, \cdots, j_p=\int\frac{z^{p-1}dz}{\sqrt{f(z)}}\tag{1}\]
are the corresponding integrals of the first kind, and so we have
\[\varphi_1:\varphi_2:\cdots:\varphi_p=1:z:\cdots:z^{p-1}. \tag{2}\]
The ratios of the \(\varphi\) are therefore indeed unable to specify an individual point of the configuration; rather, they take the same values at each pair of points that differ only in the sign of the square root \(\sqrt{f(z)}\).

These theorems characterize hyperelliptic configurations so simply that there seems to be no need to stay with them any longer\Fn{As represented in the text, the hyperelliptic configurations appear as a \emph{limiting case} of the general configurations, arising when the normal curve of the \(\varphi\), which in general is a \(C_{2p-2}\) counted once, degenerates in this particular case into a \(C_{p-1}\) counted twice. This point of view was introduced for \(p=3\) by Klein; see his paper: \emph{Über den Verlauf der Abel'schen Integrale bei den Curven \(4^{\text{ten}}\) Grades}, II. (Math. Ann. vol. 11, 1876). For general \(p\) it seems to have been first expressed by Kraus in the note just cited (\emph{Über aussergewöhnliche Specialgruppen auf algebraischen} \emph{Curven}, Math. Ann. vol. 16, 1879). Up to that time the hyperelliptic case had been regarded more or less as an actual exception to the general case.}.

\NFolio{I}{572}\SecHead{\SecMark{1-3-2-s15}{§ 15. Concluding remark}}{§ 15.}{Concluding remark.}
We have now finished what we set out to give here of our general discussion of Riemann's theory of algebraic functions. Not only have we proved, for an arbitrarily given Riemann surface \(F_n\), that algebraic functions belonging to it exist, but in every possible case we have also made a definite choice of algebraic functions on \(F_n\) in terms of which the others can be expressed rationally. To that end (to recap briefly), for \(p=0\) we started with a single principal function, and for \(p=1\) with a bivalent function together with a trivalent one, for example the very functions that correspond to the doubly periodic \(\wp(u)\), \(\wp'(u)\). For a surface \(F_n\) with \(p>1\) we had to distinguish whether we were dealing with a hyperelliptic configuration or not. In the former case a bivalent function \(z\) together with the corresponding square root \(\sqrt{f(z)}\) gave us what we call, for short, a full system of functions; in the latter case we could take the ratios of \(p\) linearly independent functions \(\varphi\) as such a system.

But none of this is meant to say that on particular surfaces \(F_n\) of higher \(p\) there might not also be other systems of functions that, for example, are more useful than the corresponding system of the \(\varphi\) for the particular investigations in hand. In fact, on surfaces we will consider later we will find such more suitable systems of functions in abundance. In most cases, incidentally, these are systems of special functions, that is, of functions each of which is a quotient of two linear combinations of the \(\varphi\).

\clearpage
\UnitStart{1-3-3}{3}{III, 3. General solution of the fundamental problem in function theory}{4}
\NFolio{I}{573}\ChapNo{Chapter 3.}\ChapTitle{General solution of the fundamental problem in function theory.}
As we now set out to find the modular functions belonging to each subgroup of the modular group \(\Gamma\), in accordance with the fundamental problem in function theory formulated on \Go{en-f-I-141}{p. 141}, one fact is fundamental to the course we have chosen: for one of the groups that come into consideration here, we already know a function that remains unchanged, in precisely the sense of our problem, under \emph{all} substitutions of this group and \emph{only} under these. The single-valued function \(J(\omega)\) does indeed belong in just this way to the whole group \(\Gamma\) itself, as we discussed in detail above (\Go{en-f-I-113}{p. 113} ff.); more precisely, we found that the singly covered \(J\)-plane was just the conformal image of a single double triangle of the modular tessellation.

But bringing in the function \(J(\omega)\) again does more for us than let us solve the problem in function theory in a special case. We shall put \(J(\omega)\) to a much wider use here. We now want to establish the existence and character of modular functions for the other subgroups \(\Gamma_\mu\) as well, by treating these modular functions not straightaway as functions of \(\omega\), but as functions of \(J\). This is just the turn in the argument that gives the theory we are about to present its distinctive character; and we shall soon see how, once we put our problem in this form, the digression in the preceding chapter gives us the means to carry it through. Indeed, it is \emph{Riemann's existence theorem} from the preceding chapters that will now also give us \emph{the existence proof for the modular functions we seek} for all subgroups \(\Gamma_\mu\), except that we shall have to confine ourselves to finite \(\mu\).

As we carry out the work within these limits, however, our account will reach the high point toward which \NFolio{I}{574}most of the preceding investigations have been leading. In fact, it is fair to say that the chief result of Klein's first papers on the subject\Fn{What we have in mind here, first of all, are the papers mentioned on \Go{en-f-I-142}{p. 142} in vol. 14 of Math. Ann., and then the note cited in full on \Go{en-f-I-418}{p. 418}, \emph{Zur Theorie der elliptischen Modulfunctionen}, which briefly sketches the general theory to be drawn from the concrete examples in the first papers.} was to make it possible, in the way we are about to describe, to apply Riemann's theory to the question of the resolvents of the modulus equation, which at first was purely group-theoretic and algebraic. Riemann's theory, already in place, at once gave us a host of fruitful approaches. The purpose of this chapter is to set out the argument in general form; the following chapters will give us the opportunity to illustrate it with examples.

We lay the foundation for the investigation we are about to undertake by solving the mapping problem in the first sections of the chapter.

\SecHead{\SecMark{1-3-3-s1}{§ 1. Conversion of the polygons or closed surfaces Fμ into Riemann surfaces}}{§ 1.}{Conversion of the polygons or closed surfaces \(F_\mu\) into Riemann surfaces.}
Let \(\Gamma_\mu\) be any subgroup of finite index \(\mu\) contained in \(\Gamma\). Choose any fundamental polygon \(F_\mu\) for it and join it up to make the closed surface \(F_\mu\). But imagine the value \(J(\omega)\) belonging to each point of the original polygon firmly attached to that point, so that the corresponding point of the surface \(F_\mu\) also carries its value \(J\). The values \(J\) thus marked on the surface \(F_\mu\) will then vary continuously as we move continuously across the surface itself. The only exceptions are the vertices \(c\) of the triangle tessellation on the surface, at each of which \(J\) becomes infinite.

A given complex value \(J\) will now always occur at \(\mu\) points of the surface altogether, in corresponding positions in the \(\mu\) double triangles into which \(F_\mu\) is divided. In this sense we can borrow a familiar expression and call \(J\) a \(\mu\)-valent function on \(F_\mu\). These \(\mu\) points of the surface with the same \(J\) are all distinct from one another whenever that value of \(J\) differs from 0, 1, \(\infty\). \NFolio{I}{575}For the special values \(J=1\), 0, \(\infty\), on the other hand, some of the \(\mu\) points coincide; these values occur at the points \(a\), \(b\), \(c\) of the division of \(F_\mu\), respectively. From the way the triangles are grouped on \(F_\mu\) (cf. \Go{en-f-I-345}{p. 345}), we see at once: \emph{The \(\mu\) points of \(F_\mu\) with \(J=1\) are either all distinct, or some or all of them coincide in \Sp{pairs}; likewise the \(\mu\) points with \(J=0\) are either all distinct, or some or all of them coincide in groups of \Sp{three}; finally, the \(\mu\) points of \(F_\mu\) with \(J=\infty\) can come together at the points \(c\) in any multiplicities.}

We are now to use this distribution of the values of \(J\) on the closed surface \(F_\mu\) to map the surface (and with it the original polygon) onto the plane of the complex variable \(J\). There is nothing unfamiliar about this kind of problem. Notice, in fact, that in all essentials it is the same operation we used repeatedly in the preceding chapter, when we mapped an \(n\)-sheeted Riemann surface by one of its \(m\)-valent algebraic functions onto an \(m\)-sheeted one. After all, we have just called \(J\) a \(\mu\)-valent function on \(F_\mu\), and we see at once: \emph{The image of the closed surface \(F_\mu\) is a closed \(\mu\)-sheeted Riemann surface over the \(J\)-plane,} which, as before, we shall at once call \(F_\mu\) again. Each of the \(\mu\) shaded elementary triangles of the closed surface \(F_\mu\), in its original position in the \(\omega\) half-plane, was itself an image of the upper \(J\) half-plane. Going the other way now, these triangles give us back the \(\mu\) positive half-sheets of the Riemann surface \(F_\mu\); likewise, the \(\mu\) unshaded triangles give us the \(\mu\) negative half-sheets of our Riemann surface.

Above all, however, we can at once say something definite about the branching of the many-sheeted surface we have found. First: \emph{At any point other than \(J=1\), \(0\), \(\infty\), all \(\mu\) sheets will certainly run separately;} for on the surface \(F_\mu\) lying in space, a value \(J\) other than 1, 0, \(\infty\) always occurred at \(\mu\) points that were all distinct. Branch points can therefore occur only over these three special points \(J=1\), 0, \(\infty\), and for these we clearly find: \emph{At \(J=1\) each sheet of our Riemann surface \(F_\mu\) either runs separately or joins one other sheet; at \(J=0\) each sheet either runs separately or is one of three joined cyclically; at \(J=\infty\) the \NFolio{I}{576}branching cannot be specified any further in advance; here the sheets may be joined cyclically in any numbers at branch points.}

Further, notice that the genus \(p\) of the Riemann surface \(F_\mu\), as given by formula (2) \Go{en-f-I-494}{p. 494}, is of course identical with the genus \(p\) we assigned in the preceding part (\Go{en-f-I-331}{p. 331}) to the underlying polygon \(F_\mu\) or group \(\Gamma_\mu\). After all, this last number \(p\) was the genus of the closed surface \(F_\mu\) in space, and since that surface is in one-to-one correspondence with the \(\mu\)-sheeted Riemann surface \(F_\mu\), it must have the same genus as the latter. And in fact in both places, (2) \Go{en-f-I-340}{p. 340} and (2) \Go{en-f-I-494}{p. 494}, the calculation of \(p\) uses the very same formula.

What we have just done is closely connected with the discussion in I, 3, \Go{en-1-1-3-s1}{§ 1} (\Go{en-f-I-65}{p. 65} ff.), although the argument there ran in just the opposite direction to ours here. There we turned \(\mu\)-sheeted Riemann surfaces (of genus \(p=0\)) into singly covered closed surfaces (namely, surfaces of spheres) divided into \(\mu\) regions. Here, conversely, we have turned our closed surface \(F_\mu\), divided into \(\mu\) double triangles, into a \(\mu\)-sheeted Riemann surface over a plane. It is important to emphasize that our present assumptions are more general in that we allow an entirely arbitrary genus \(p\), whereas the discussion just cited (\Go{en-f-I-65}{p. 65} ff.) assumes throughout that \(p=0\)\Fn{We already pointed to the generalization to arbitrary genus on \Go{en-f-I-69}{p. 69}. Just as we can replace our \(\mu\)-sheeted surfaces \(F_\mu\) over the \(J\)-plane here by the closed surfaces \(F_\mu\) in space, so any many-sheeted Riemann surfaces of arbitrary genus can be turned into singly covered, closed surfaces lying in space. On this point, cf. Klein's often cited work on Riemann and the note on p. 543. In that work, incidentally, we must emphasize that the correspondences between ordinary Riemann surfaces and closed surfaces in space are \emph{conformal} throughout. In the text, where we bring in these latter surfaces only to make the general connectivity relations visible, it is enough to set up a continuous one-to-one correspondence between the many-sheeted Riemann surface and \(F_\mu\) in space.}. And just as the surface of the sphere with its division was in many respects much more convenient then than the corresponding many-sheeted Riemann surface, so in what follows we shall often replace the \(\mu\)-sheeted surface over the \(J\)-plane by the surface \(F_\mu\) lying in \NFolio{I}{577}space, with its \(\mu\) double triangles. In this sense we shall refer to it simply as “\emph{the Riemann surface \(F_\mu\) lying in space}”\Fn{Cf. Math. Ann. vol. 14, p. 152.}. This substitute for the many-sheeted \(F_\mu\) is almost indispensable in some arguments that rely on intuition, for example, when we want to bring out the particular character of normal \(\Gamma_\mu\) by means of properties of \(F_\mu\) that we can see (cf. \Go{en-f-I-333}{p. 333} ff., as well as the discussion below in \Go{en-1-3-3-s8}{§ 8}, \Go{en-f-I-599}{p. 599} ff.).

As we just noted in the footnote, a many-sheeted surface can always be turned without tearing into a singly covered, closed surface in space. In particular, all \(\mu\)-sheeted surfaces over the \(J\)-plane that are branched only at \(J=1\), 0, \(\infty\), and there in the characteristic way, will thus give closed surfaces in space whose division into \(\mu\) double triangles meets the conditions of the branching theorem (\Go{en-f-I-345}{p. 345}). So we have the result\Fn{If we want to avoid turning the \(\mu\)-sheeted surface into a closed shape in space at this point, all the arguments given above (\Go{en-f-I-346}{p. 346} ff.) to prove the branching theorem can, as is easy to see, be applied directly to the \(\mu\)-sheeted surface over the \(J\)-plane.}: \emph{Every \(\mu\)-sheeted Riemann surface of the specified kind and of genus \(p\) over the \(J\)-plane defines, in just the same way as \(F_\mu\) lying in space, a system of conjugate subgroups \(\Gamma_\mu\) of index \(\mu\) and genus \(p\)}\Fn{Cf. Math. Ann. vol. 14, p. 128.}. This, then, is the form of the branching theorem suited to our present circumstances. It was with this form of the theorem in mind, starting as it does from surfaces with specified branching over the \(J\)-plane, that we introduced the name “branching theorem” above.

\SecHead{\SecMark{1-3-3-s2}{§ 2. Study of the functions ω(J) and s(J) on the Riemann surface Fμ}}{§ 2.}{Study of the functions \(\omega(J)\) and \(s(J)\) on the Riemann surface \(F_\mu\).}
Now that we have turned the polygon \(F_\mu\) of the given subgroup \(\Gamma_\mu\) into a \(\mu\)-sheeted Riemann surface over the \(J\)-plane, we have firmly connected our work with Riemann's theory as developed in the preceding chapters. We shall make further use of this connection in the course of this chapter. The notation \(F_\mu\) will come up often, and so that we can always say at once, and briefly, whether we mean the polygon in the \NFolio{I}{578}\(\omega\) half-plane or the surface over the \(J\)-plane, let us write \(F_\mu^{(\omega)}\) for the former and \(F_\mu^{(J)}\) for the latter. We may reserve \(F_\mu\) by itself for the Riemann surface lying in space, while \(F_\mu^{(s)}\), a notation we shall also need for a while, is to denote the polygon set into the triangle tessellation \((2, 3, n)\) belonging to the corresponding \(s\)-function. We shall, however, use these more specific notations only as long as clarity calls for them.

Before we turn to the functions of \(J\) that exist on \(F_\mu\) by Riemann's existence theorem, let us look at how the function \(\omega(J)\) behaves on the Riemann surface \(F_\mu^{(J)}\). This will give a fuller justification for the connection between \(F_\mu^{(J)}\) and the \(\omega\) half-plane established in the preceding section. One way to justify treating \(\omega(J)\) as a function on \(F_\mu^{(J)}\) is to imagine taking the values \(\omega\) that occur in the initial triangle of the \(\omega\) half-plane as values of \(\omega(J)\) on the corresponding sheet of \(F_\mu^{(J)}\), and then continuing analytically across the surface from there. The most convenient way to describe the chief properties of this function \(\omega(J)\) on \(F_\mu^{(J)}\) is to work with the Riemann surface \(F_\mu\) lying in space, as follows:

\emph{The function \(\omega(J)\) is certainly finite, single-valued, and continuous in a neighborhood of every point of \(F_\mu\) except the vertices \(a\), \(b\), \(c\) of the tessellation.} But once we have reached a vertex \(a\) and found there a value \(\omega_0\) of \(\omega\), we have, as we know, to a first approximation \((\omega-\omega_0)=c_1\sqrt{J-1}\), while at a point \(b\) we similarly have, approximately, \((\omega-\omega_0)=c_0\sqrt[3]{J}\)\Fn{Cf. the specific formulas (1) \Go{en-f-I-100}{p. 100}.}. So we find: \emph{In a neighborhood of a point \(a\) or \(b\), too, \(\omega(J)\) is single-valued and continuous if the point is surrounded by four or six elementary triangles, respectively; otherwise \(\omega(J)\) is branched there in a way that is immediately clear.} Finally, if at a point \(c\) we have reached the value \(\frac{\alpha}{\gamma}\) for \(\omega(J)\), then to a first approximation we have there:
\[\left(\omega-\frac{\alpha}{\gamma}\right)=\frac{2\pi i}{\gamma^2\log J}, \tag{1}\]
where \(J\) becomes algebraically infinite of order \(\nu\) at the point \(c\), and \(2\nu\) is the number of elementary triangles surrounding the point \(c\) in question. Since either \(\omega\) itself or a suitable linear \NFolio{I}{579}function of \(\omega\) has a logarithmic discontinuity here, \emph{each point \(c\) is a branch point of our function \(\omega(J)\), where infinitely many of its branches meet.}

Let us follow this by setting out the properties of \(\omega(J)\) that correspond to the periodicity properties of integrals. By carrying over familiar properties of \(\omega\) directly, we arrive at the following main theorem: \emph{When we traverse any closed path on the Riemann surface, the analytic function \(\omega(J)\) on \(F_\mu\) generally undergoes a fractional \Sp{linear} substitution, whether or not we are dealing with a proper period path;} we count the case where \(\omega\) comes back unchanged as the identity substitution. Without going further into the details, let us at once cut \(F_\mu\) open so that, on the cut surface, \(\omega(J)\) is a single-valued function of position. We thus isolate one branch of the analytic function \(\omega(J)\). For this purpose we first have to lay out a normal system of cross-cuts, consisting of \(3p\) suitably drawn lines \(a_i\), \(b_i\), \(c_i\). We must also remember that \(\omega(J)\) branches at all points \(c\) and possibly at some points \(a\), \(b\). From each of these branch points we must make a single cut as far as the system of cross-cuts already drawn; none of these extra cuts, however, is to cross itself or meet any other. It is easy to see that the two banks of all the cuts still form a single boundary curve that closes on itself around the cut surface.

The relation between the surface \(F_\mu\) and the \(\omega\) half-plane\Fn{Cf. \Go{en-f-I-346}{p. 346} ff.} (to which, incidentally, we shall return at once in a little more detail) now makes it very easy to see that \(\omega(J)\), restricted to the cut surface \(F_\mu\), depends in a single-valued way on the point. At one bank of a cut, the values of \(\omega(J)\) come from the corresponding values on the opposite bank by a linear substitution, and this substitution stays the same along each stretch of the cut between the points where other cuts meet it\Fn{As is easy to see, along the cuts \(a_i\), \(b_i\), \(c_i\) we shall have hyperbolic substitutions, while parabolic substitutions occur for the additional cuts issuing from the points \(c\) and elliptic substitutions for those issuing from the points \(a\) and \(b\).}. \NFolio{I}{580}Let us now map the cut surface \(F_\mu\) onto the plane of \(\omega\) by a single branch of \(\omega(J)\) isolated in this way! What we get is very familiar to us: \emph{Clearly we are led back to the fundamental polygon \(F_\mu^{(\omega)}\) of the group \(\Gamma_\mu\) we were given at the outset, either to its original shape or to one that comes from it by a permitted modification}\Fn{If we want to return directly to the original shape of \(F_\mu^{(\omega)}\), clearly we must cut \(F_\mu\) only along lines of the triangle tessellation marked on \(F_\mu\).}. But since \(\omega(J)\) is a many-valued function on \(F_\mu^{(J)}\), the infinitely many branches of \(\omega(J)\) accessible by analytic continuation will give us infinitely many polygons as images of the cut surface. Taken together, they cover the \(\omega\) half-plane in the familiar way, once and without gaps. The relation between the Riemann surface \(F_\mu\) and the \(\omega\) half-plane now has its full analytic foundation. --- Notice, moreover, that we now have a completely definite conformal relation between the surface \(F_\mu^{(J)}\) and the \(\omega\) half-plane, whereas, when we first envisaged the relation provisionally in the preceding part (\Go{en-f-I-346}{p. 346} ff.), it still left us some freedom in assigning points in the interiors of the individual triangles, which is now gone. There is also a difference from the preceding section: here the correspondence from \(F_\mu^{(J)}\) to \(F_\mu^{(\omega)}\) is conformal, not merely continuous and one-to-one.

By treating \(\omega(J)\) as a complex function belonging to the Riemann surface \(F_\mu^{(J)}\), we catch sight of a very interesting extension of Riemann's theory beyond the bounds we kept to in the last two chapters. For we can evidently characterize the integrals of a Riemann surface as those functions on it that are defined (in addition to the way they become discontinuous) by the property \emph{that they undergo affine parabolic substitutions when we traverse any closed paths.} It is only a perfectly natural next step, then, to bring in functions on a Riemann surface \emph{that undergo linear substitutions of any kind when we traverse closed paths, but by no means exclusively parabolic or affine ones.} The example of such a function on \NFolio{I}{581}our \(F_\mu^{(J)}\) is \(\omega(J)\); we shall briefly discuss another example here in passing, though it has no direct bearing on our subject.

What we want to consider in this digression, then, is the function \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right)\), in particular as a function on \(F_\mu^{(J)}\) belonging to a \emph{normal} \(\Gamma_\mu\) of class \(n\). First recall what this function means for the lowest values of \(n\). For \(n=2\), 3, 4, 5 the corresponding surfaces \(F_6^{(J)}\), \(F_{12}^{(J)}\), \(\ldots\) have genus \(p=0\), as we know, and we see at once: \emph{Here the corresponding \(s\) is in each case a principal function of \(F_{\mu(n)}^{(J)}\).} Now let \(n>5\). Then, whichever of the \(\Gamma_\mu\) in question we take, \(F_\mu^{(J)}\) has the branching scheme \(\{2, 3, n\}\). Look now at the behavior of the corresponding function \(s\) at the special values \(J=1\), 0, \(\infty\) (cf. \Go{en-f-I-96}{p. 96}, 97), and the fundamental theorem is immediately clear: \emph{On the whole surface \(F_\mu\) (that is, at the points \(a\), \(b\), \(c\) of the tessellation as well), \(s\) is an unbranched function which, when we traverse closed paths, reproduces itself by a linear substitution (in general a fractional one).}

The function we have just found must already be single-valued if we restrict it to the surface cut open along just the lines \(c_i\), \(a_i\), \(b_i\). What image this cut surface \(F_\mu\) gives us in the \(s\)-plane is clear at once from our earlier investigations: we evidently arrive at the polygon \(F_\mu^{(s)}\) set into the \(s\)-plane, either in a shape that corresponds directly to the original shape of the polygon \(F_\mu^{(\omega)}\) or in one that comes from it by a permitted modification. Conversely, we see from this \emph{that the function \(s\) maps a neighborhood of each point of \(F_\mu^{(J)}\) conformally onto a singly covered neighborhood of a corresponding point of the \(s\)-plane,} with the infinitely many images of the cut surface, supplied by all the branches of \(s\), lying side by side in the familiar simple arrangement.

Let us add that for \(n=6\) the substitutions of the corresponding \(s\) become affine, and in fact parabolic, provided we keep to the particular choice of this \(s\)-function given by \Go{en-fig-1-032}{Fig. 32}, \Go{en-f-I-107}{p. 107}: \emph{Here, then, \(s\) is clearly an integral of the first kind on \(F_\mu\),} and indeed every normal \(\Gamma_\mu\) of the sixth class had genus \(p=1\), which explains why just \emph{one} integral of the first kind makes its appearance. In the higher cases, then, the function \(s\) appears as a generalization of the principal function for \(p=0\) (\(n=2\), 3, 4, 5) or of the integral of the first kind for \(p=1\) (\(n=6\))\Fn{We have been all the more glad to pause for a moment over these matters because all the theorems just stated have a general significance for arbitrary Riemann surfaces. Cf. the discussion of the \(\eta\)-function in Klein's often cited paper \emph{Neue Beiträge zur Riemann'schen Functionentheorie}, Math. Ann. vol. 21 (1882). If we follow out these relations, we find the whole theory of modular functions fitted as a special case into the more general theory of functions with linear transformations into themselves. For this latter theory we must refer to the paper just cited and to the fuller account given below (at the end of the present volume). There we shall also have occasion to refer to Poincaré's important investigations that bear on this subject.}.

\NFolio{I}{582}\SecHead{\SecMark{1-3-3-s3}{§ 3. The functions on Fμ⁽J⁾ viewed as functions of ω}}{§ 3.}{The functions on \(F_\mu^{(J)}\) viewed as functions of \(\omega\).}
By what we did in the two preceding chapters, there are algebraic functions and their integrals on our given, fully specified Riemann surface \(F_\mu^{(J)}\). For now we consider only the integrals of the first kind, and call a single one of them \(j\), while we denote an arbitrary algebraic function on the surface by \(z\). Our task here is to discuss how \(z\) and \(j\) depend on the function \(\omega(J)\), which likewise belongs to \(F_\mu^{(J)}\). To make this explicit, we shall write \(z\) and \(j\) as \(z(\omega)\) and \(j(\omega)\). To carry out this task, let us first put together the propositions that follow at once from what we have already done: \emph{The infinitely many images of the suitably cut surface \(F_\mu^{(J)}\) that correspond to the infinitely many branches of the function \(\omega(J)\) belonging to the surface arise from one of them by applying the substitutions \(\omega'=v_k(\omega)\) that form our original \(\Gamma_\mu\).} But there is more: a closed path within the \(\omega\) half-plane can always be shrunk to a point without tearing. In the 1-to-\(\infty\) correspondence of the surface \(F_\mu\) with the \(\omega\) half-plane, a closed path in the half-plane necessarily corresponds to a closed path on \(F_\mu\) that can likewise be shrunk to a point. So we have the result: \emph{A proper period path on \(F_\mu^{(J)}\), however we carry it over to the \(\omega\) half-plane, always gives a path there connecting two points that are equivalent with respect to \(\Gamma_\mu\) but not identical} (cf. \Go{en-f-I-346}{p. 346} ff.).

Now consider the sheet of the Riemann surface \(F_\mu^{(J)}\) that corresponds to the initial triangle in the \(\omega\) half-plane. Carry the system of values \(z\), \(j\) found on that sheet over to the initial triangle as values of the functions \(z(\omega)\), \(j(\omega)\), and from there form the analytic functions \NFolio{I}{583}\(z(\omega)\), \(j(\omega)\) by continuation. To do this we can use \(F_\mu^{(J)}\) once more: trace out arbitrary paths over the surface from that sheet, and follow the corresponding paths traced by \(\omega\) on the one hand and the values of \(z\) and \(j\) on the other. However we carry out this last step, we shall always be confined to the upper \(\omega\) half-plane alone, but within it we can reach every point by choosing suitable paths on the surface \(F_\mu^{(J)}\). Thus our first result: \emph{Our functions \(z(\omega)\), \(j(\omega)\) exist only in the upper half-plane and have the real \(\omega\)-axis as a natural boundary}\Fn{Cf. the discussion on \Go{en-f-I-110}{p. 110} ff., which we shall not repeat here.}.

Suppose that for some particular point \(\omega_0\) in the half-plane we have found, in the course of the analytic continuations just described, the corresponding values \(z_0\) and \(j_0\). Now trace an entirely arbitrary closed path within the half-plane from \(\omega_0\) back to \(\omega_0\). Carried over to the surface \(F_\mu\), this path becomes a closed path there that can be shrunk to a point without tearing. So when we reach the point \(\omega_0\) again at the end of our path in the half-plane, \(z\) and \(j\) are back to their initial values \(z_0\), \(j_0\). Thus only one definite value of \(z(\omega)\) and one of \(j(\omega)\) belong to each point of the half-plane, or in other words: \emph{The functions \(z(\omega)\) and \(j(\omega)\) are single-valued functions of the argument \(\omega\) throughout the region in which they exist at all.}

Finally we use the fact that, quite generally, closed paths on the surface unfold into paths between relatively equivalent points \(\omega\) of the half-plane, and conversely that every path between relatively equivalent points \(\omega\) gives a closed path on the surface. The result is clear: \emph{The function \(z(\omega)\) keeps the same value when its argument \(\omega\) is transformed by a substitution \(v_k\) belonging to \(\Gamma_\mu\); by contrast, \(j(\omega)\) acquires an additive constant \(c_k\) uniquely assigned to the substitution \(v_k\) but independent of \(\omega\)}\Fn{For the introduction of the functions \(z(\omega)\), cf. the reference given at the beginning of the chapter. The \(j(\omega)\) were probably first considered explicitly in a special case by Mr. Poincaré (cf. his paper \emph{Sur l'intégration algébrique des équations linéaires}, Comptes Rendus, vol. 97, p. 1189, 1883). It is to Mr. Hurwitz, however, that we owe the closer study of the functions \(j(\omega)\); see his note \emph{Zur Theorie der Modulargleichungen}, Göttinger Nachrichten, 1883, and the series of brilliant publications that followed it, in which Mr. Hurwitz applies these functions of \(\omega\) to problems in number theory that we shall discuss later.}:
\[z(v_k(\omega))=z(\omega), \quad j(v_k(\omega))=j(\omega)+c_k. \tag{1}\]

\NFolio{I}{584}In the following section we shall describe the character of the functions \(z(\omega)\) and \(j(\omega)\) we have now found a little more closely, and then in \Go{en-1-3-3-s5}{§ 5} see to what extent we can use them to give \emph{a solution of the fundamental problem in function theory}. First, though, let us add the following observation to what we said at the end of the preceding section. If \(s\) again stands for the function belonging to class \(n\) of \(\Gamma_\mu\),
\[s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J\right),\]
notice that between the corresponding triangle tessellation \((2, 3, n)\) and the surface \(F_\mu\) there is a 1-to-\(\infty\) correspondence that resembles in all essentials the one between the modular tessellation and \(F_\mu\). In particular, an argument much like the one above shows \emph{that the functions \(z\) and \(j\) on the surface \(F_\mu^{(J)}\), viewed as functions of \(s\), are single-valued functions of this argument, but exist only in the region covered by the tessellation \((2, 3, n)\)}\Fn{Klein stated a corresponding theorem for arbitrary Riemann surfaces in Math. Ann. vol. 21, p. 214.}.

Last of all, recall the 1-to-\(\infty\) correspondence between the tessellation \((2, 3, n)\) and the modular tessellation established on \Go{en-f-I-356}{p. 356} ff. To each point \(s\) there always corresponded infinitely many points \(\omega\), all equivalent to one of them with respect to the corresponding \(\Gamma_{\{n\}}\). Looking back, we can now readily see that, if we treat \(s\) as a function of \(\omega\), then \(s(\omega)\) maps a single polygon of \(\Gamma_{\{n\}}\) onto the region covered by the tessellation \((2, 3, n)\), covering it just once. The function \(s(\omega)\) proves to be a single-valued\Fn{Here we have a special case of a general theorem that can be proved by the reasoning of the text: the \(s\)-function \(s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; J\right)\) is a single-valued function of the other one, \(s\left(\frac{1}{\alpha_1\nu_1}, \frac{1}{\alpha_2\nu_2}, \frac{1}{\alpha_3\nu_3}; J\right)\), where \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) can be any integers. If in particular we choose \(\alpha_1=\alpha_2=\alpha_3=\infty\) and write \(\lambda\) instead of \(J\), it follows that every \(s\)-function of our kind, \(s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; \lambda\right)\), is single-valued in \(s(0, 0, 0; \lambda)\). Now give \(\lambda\) again the meaning it had on \Go{en-f-I-305}{p. 305} ff. Then \(s(0, 0, 0; \lambda)=\omega(\lambda)\), and so we have the result: \emph{Every function}
\[s\left(\frac{1}{\nu_1}, \frac{1}{\nu_2}, \frac{1}{\nu_3}; \lambda\right)\]
\emph{is a single-valued function of \(\omega\).} Cf. Klein, Math. Ann. vol. 14, p. 159, at the bottom, and “Ikos.” p. 131, as well as Papperitz's paper \emph{Über die Darstellung der hypergeometrischen Transcendenten durch eindeutige Functionen}, Math. Ann. vol. 34 (1888). The principle of single-valuedness we have reached here appears in a considerably more general form in Poincaré's work.} function of \(\omega\) that exists only in the positive \NFolio{I}{585}\(\omega\) half-plane and takes the same value at all points equivalent with respect to the group \(\Gamma_{\{n\}}\). Conversely, the infinitely many branches of the many-valued function \(\omega(s)\) map this often mentioned region of the \(s\)-plane onto the infinitely many polygons of \(\Gamma_{\{n\}}\), which, in the familiar way, cover the upper \(\omega\) half-plane once and without gaps. --- We shall not, by the way, need to return to these theorems about \(s\)-functions.

\SecHead{\SecMark{1-3-3-s4}{§ 4. Character of z(ω) and j(ω) as the modular functions sought for the Γμ}}{§ 4.}{Character of \(z(\omega)\) and \(j(\omega)\) as the modular functions sought for the \(\Gamma_\mu\).}
Returning to the functions \(z(\omega)\) and \(j(\omega)\) we have just found, we want above all to describe their character far enough to determine these functions completely. To take \(z(\omega)\) alone to begin with, suppose the original \(z\) on the \(\mu\)-sheeted Riemann surface \(F_\mu^{(J)}\) is an \(m\)-valent algebraic function. If we then spread \(F_\mu^{(J)}\) out in any way on a polygon \(F_\mu^{(\omega)}\) of the \(\omega\) half-plane belonging to the \(\Gamma_\mu\) first chosen, then, in addition to what we established in the preceding section about the character of each function \(z(\omega)\), we must above all say \emph{that nowhere within the polygon \(F_\mu^{(\omega)}\) does it have an essential singularity, but rather it takes every complex value exactly \(m\) times}\Fn{We can also put this by saying that the function \(z(\omega)\) is to have the character of a rational function “within the polygon \(F_\mu^{(\omega)}\).”}.

First we still have to explain more precisely what it means to say that \(z(\omega)\) behaves as we have just described “within the polygon”; for that we must go back to the Riemann surface \(F_\mu^{(J)}\) itself and to the behavior of its algebraic functions, that is, to spell it out, of the single-valued functions on it with no essential singularities. If \(z_0\) is the value of the \(z\) we are considering at a point of the surface lying over \(J_0\), then, as we explained in detail earlier \NFolio{I}{586}(\Go{en-f-I-497}{p. 497} ff.), we have the following representation of our function near the point \(J_0\) in question:
\[z-z_0=a_1(J-J_0)+a_2(J-J_0)^2+\cdots. \tag{1}\]
Let us briefly recall the special meanings of \((z-z_0)\) and \((J-J_0)\) for special values of \(z_0\) and \(J_0\) (cf. \Go{en-f-I-497}{p. 497}): the notation \((z-z_0)\) for \(z_0=\infty\) was to mean nothing other than \(\frac{1}{z}\), and the same applies to \(J\); moreover, \((J-J_0)\) is to mean \(\sqrt[\nu]{J-J_0}\) if the point in question at \(J_0\) is a branch point where \(\nu\) sheets are joined cyclically. Now if the first term actually present in (1) has exponent \(n\), then, as we know, we say that \(z\) takes the value \(z_0\) at that point with multiplicity \(n\). From the relation of the surface \(F_\mu^{(J)}\) to the \(\omega\) half-plane, which we have described at length, we can now see at once that these propositions, recalled from the chapter before last, give the following results:

Let \(\omega_0\) be \emph{any point in the interior} of the upper half-plane, and let \(z\) have its definite value \(z_0\) there. Then in a neighborhood of \(\omega_0\) we have a representation
\[z-z_0=\alpha_1(\omega-\omega_0)+\alpha_2(\omega-\omega_0)^2+\cdots\tag{2}\]
of \((z-z_0)\) in ascending powers of \((\omega-\omega_0)\). If \(\omega_0\) is not a vertex of the modular tessellation and the lowest term actually present in (2) has exponent \(n\), we say again that \emph{\(z\) takes the value \(z_0\) there with multiplicity \(n\)}. This holds whether we consider the behavior of \(z\) in the \(\omega\) half-plane at large or look at it directly within the polygon \(F_\mu^{(\omega)}\).

But we must restrict our consideration to the polygon \(F_\mu^{(\omega)}\) as soon as the point \(\omega_0\) under consideration is \emph{a vertex of the modular tessellation}, for these vertices correspond to the branch points of \(F_\mu^{(J)}\).

First let \(\omega_0\) be \emph{a point equivalent to \(\omega=i\)}. We must distinguish whether four or two elementary triangles surround the point in question on the closed surface \(F_\mu\). In the former case the rule just given after (2) for arbitrary points \(\omega_0\) other than vertices still applies. In the latter case (where \((J-J_0)\) is proportional to \((\omega-\omega_0)^2\) to leading order), however, we have in place of (2) the expansion
\[z-z_0=\alpha_1(\omega-\omega_0)^2+\alpha_2(\omega-\omega_0)^4+\cdots, \tag{3}\]
and here we must evidently say \emph{that \(z\) takes the value \(z_0\) “within the polygon” at the point \NFolio{I}{587}\(\omega_0\) in question with multiplicity \(n\) if the first exponent actually appearing in \((3)\) is \(2n\).} An entirely analogous remark clearly holds for the vertices of the modular tessellation equivalent to \(\omega=\varrho\); we need not spell it out separately.

We still have to give separate consideration to \emph{the cusps at which our polygon \(F_\mu^{(\omega)}\) reaches the real axis.} To find the value of \(z(\omega)\) at any one of them, we shall approach it without leaving the polygon. Beyond this we need only recall that \(J-J_0\) at such a point means \(J^{-\frac{1}{\nu}}\) (where \(2\nu\) is the number of triangles surrounding the point in question on the closed surface \(F_\mu\)), and that \(J^{-1}\) there is proportional, to a first approximation, to
\[r'=e^{2\pi i\frac{+\delta\omega-\beta}{-\gamma\omega+\alpha}}\]
(cf. formula (1) \Go{en-f-I-578}{p. 578}), where \(\omega_0=\frac{\alpha}{\gamma}\) is the value of \(\omega\) at the cusp in question. This expansion variable \(r'\) at once gives us a representation for \(z\):
\[z(\omega)-z_0=\alpha_1r'^{\frac{1}{\nu}}+\alpha_2r'^{\frac{2}{\nu}}+\alpha_3r'^{\frac{3}{\nu}}+\cdots.\tag{4}\]
We can now state the theorem: \emph{\(z(\omega)\) takes the value \(z_0\) within the polygon \(F_\mu^{(\omega)}\) at the cusp \(\omega_0=\frac{\alpha}{\gamma}\) with multiplicity \(n\) if the first exponent actually occurring in \((4)\) is \(\frac{n}{\nu}\).} If we now also put \(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) for \(\omega\) in (4), then \(r'\) becomes our expansion variable \(r\) directly (cf. (4) \Go{en-f-I-146}{p. 146}). The representation (4) then gives
\[z\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)-z_0=\alpha_1r^{\frac{1}{\nu}}+\alpha_2r^{\frac{2}{\nu}}+\alpha_3r^{\frac{3}{\nu}}+\cdots, \tag{5}\]
and we now need only look at \(\omega=i\infty\) to find out how \(z\left(\frac{\alpha}{\gamma}\right)\) behaves. In later applications, being able to confine the investigation to the cusp \(\omega=i\infty\) will sometimes make the calculation easier.

What we asserted at the beginning of the section, that \(z(\omega)\) has no singular point “within the polygon,” now plainly means nothing other than this: \emph{\(z(\omega)\) everywhere admits expansions of type \((2)\), \((3)\), or \((4)\), as appropriate.} For the rest, let us sum up the \NFolio{I}{588}chief properties of \(z(\omega)\) once more, as follows: \emph{\(z(\omega)\) is a single-valued analytic function of \(\omega\) that exists only in the upper half-plane and remains unchanged if we transform its argument \(\omega\) by any substitution \(v_k\) belonging to \(\Gamma_\mu\), so it always has the same value at relatively equivalent points of the various polygons \(F_\mu^{(\omega)}\); moreover, the function \(z(\omega)\) takes any given value, for example \(\infty\), a total of \(m\) times within a single polygon of \(\Gamma_\mu\), in the sense just explained, where \(m\) is an integer not yet specified more closely.} Above all, let us add \emph{that the function \(z(\omega)\) is to be taken as defined by the properties we have just listed,} as follows at once from the corresponding theorems on the algebraic functions of \(F_\mu^{(J)}\).

You will long since have recognized that in the \(z(\omega)\) we have found exactly the kind of functions that our fundamental problem in function theory (cf. \Go{en-f-I-141}{p. 141} ff.) set us to find for the \(\Gamma_\mu\). Indeed, if in addition to the properties we then postulated for elliptic modular functions we now require that, as far as expansion in the power series (2), (3), (4) is concerned, they share the character of our \(z(\omega)\), we arrive at once at the \emph{fundamental theorem: \Sp{For every subgroup} \(\Gamma_\mu\) \Sp{of finite index there are elliptic modular functions belonging to it, namely those we have found, the} \(z(\omega)\); \Sp{but there are no others.}} Having thus been able to solve the fundamental problem in function theory in general by Riemann's theory, we shall now go straight on to see what form the solution takes in detail. First, though, let us say a little more about the functions \(j(\omega)\), since we shall also be using them in many ways later on.

By also calling \(j(\omega)\) an elliptic modular function belonging to \(\Gamma_\mu\), we are not, of course, keeping strictly within the original framework of our fundamental problem in function theory. It therefore seems appropriate, in keeping with the situation on the surface \(F_\mu^{(J)}\), to call \(j(\omega)\) a “\emph{transcendental}” modular function of \(\Gamma_\mu\), and by contrast to call \(z(\omega)\) an “\emph{algebraic}” modular function of \(\Gamma_\mu\). The rules given for examining \(z(\omega)\) at an individual point of the polygon apply at once to \(j(\omega)\) as well; here we note that \(j(\omega)\) is everywhere finite and continuous within the polygon. Suppose, for example, that \(j_1(\omega)\), \(j_2(\omega)\), \(\cdots\), \(j_p(\omega)\) correspond to a system of linearly independent integrals of the first kind on \(F_\mu^{(J)}\). For later \NFolio{I}{589}use, let us note above all the following theorem, which is clear at once\Fn{Again, the proof follows at once if we go back to the Riemann surface \(F_\mu^{(J)}\).}: \emph{If \(j(\omega)\) is a single-valued function of \(\omega\) that, generally speaking, acquires an additive constant under each substitution of \(\Gamma_\mu\), and moreover has no essential singularity in the polygon of \(\Gamma_\mu\) and is \Sp{everywhere finite} there, then \(j(\omega)\) can be written in the following form:}
\[j(\omega)=c_0+c_1j_1(\omega)+c_2j_2(\omega)+\cdots+c_pj_p(\omega). \tag{6}\]

\SecHead{\SecMark{1-3-3-s5}{§ 5. The full systems of moduli of the subgroups Γμ and the corresponding algebraic resolvents of the modulus equation}}{§ 5.}{The full systems of moduli of the subgroups \(\Gamma_\mu\) and the corresponding algebraic resolvents of the modulus equation.}
For an arbitrary given subgroup \(\Gamma_\mu\) of finite index, we have just seen that there are corresponding (algebraic) modular functions and what sort of functions they are. We shall now consider how they let us solve the fundamental problem in function theory in its full scope (cf. \Go{en-f-I-142}{p. 142}).

To give a full account of the functions \(z(\omega)\) belonging to the given \(\Gamma_\mu\), we shall have, above all, to find explicit analytic representations of them. The formulas (2) to (5) of the preceding section give us what we need to start. Of course we must put off carrying these formulas any further until we actually have particular examples of modular functions. Accordingly, we shall come back to this question only in a later part, and in particular we shall work out, for the modular functions we have found by then, the expansion set up in (5) \Go{en-f-I-587}{p. 587}.

Here, instead, we turn directly to the other side of our problem: to study the algebraic connections among the modular functions belonging to \(\Gamma_\mu\), and above all their connections with \(J(\omega)\). This is precisely how we shall reach our goal of setting up resolvents of the modulus equation. First of all, notice the main theorem that follows at once from what we have already done: \emph{The algebraic relations that hold among the (algebraic) modular functions belonging to \(\Gamma_\mu\) are those that hold among the corresponding algebraic functions on its \(F_\mu^{(J)}\).} Thus, using the relevant theorems of the preceding chapter, we have the following approach, which applies to all subgroups \(\Gamma_\mu\) of finite \NFolio{I}{590}index: \emph{Among the modular functions belonging to \(\Gamma_\mu\), we can choose a function, say an \(m\)-valent \(z(\omega)\), such that, generally speaking, a given pair of corresponding values \(z(\omega)\), \(J(\omega)\) occurs at just one point of the polygon \(F_\mu^{(\omega)}\) of \(\Gamma_\mu\). This function \(z(\omega)\) is then connected with \(J\) by an irreducible algebraic relation}
\[f(z, J)=0\tag{1}\]
\emph{in which the degree in \(z\) is \(\mu\) and the degree in \(J\) is \(m\). Every modulus}\Fn{From now on we shall often use this shorter expression “modulus” for modular function; it was already used on \Go{en-f-I-26}{p. 26}.} \emph{\(z'(\omega)\) belonging to \(\Gamma_\mu\) can then be expressed rationally in \(z\) and \(J\):}
\[z'=R(z, J), \tag{2}\]
\emph{and in this sense we call \(z\) and \(J\) a full system of moduli of \(\Gamma_\mu\). In \((1)\) we have directly before us the algebraic resolvent of the modulus equation belonging to \(\Gamma_\mu\).}

In the other direction, we can now use the branching theorem (cf. \Go{en-f-I-577}{p. 577}) to characterize at once the whole range of algebraic resolvents of the modulus equation. Suppose we are given an algebraic relation \(f(z, J)=0\) between the variables \(z\) and \(J\) that itself gives rise to a \(\mu\)-sheeted Riemann surface \(F_\mu^{(J)}\) over the \(J\)-plane which meets the requirements of the branching theorem: \emph{Then we can interpret \(z\) as a function of \(\omega\) in \(\mu\) different ways, depending on which sheet of the \(\mu\)-sheeted surface we assign to the initial triangle of the modular tessellation. All these \(\mu\) functions are single-valued functions of \(\omega\) and belong, as algebraic modular functions, to the conjugate subgroups \(\Gamma_\mu\) defined by that surface \(F_\mu^{(J)}\).} It also follows easily from the earlier theorems: \emph{If \(z(\omega)\) is one of the functions we are considering, and \(\Gamma_\mu\) is the particular subgroup assigned to it, then the corresponding \(\mu\) functions are given by}
\[z(\omega), \quad z(V_1(\omega)), \quad z(V_2(\omega)), \quad \cdots, \quad z(V_{\mu-1}(\omega)),\tag{3}\]
\emph{where \(1\), \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\) form a system of representatives of \(\Gamma_\mu\)} (cf. also \Go{en-1-3-3-s8}{§ 8} below, \Go{en-f-I-599}{p. 599} ff.).

What we have just said applies without exception to every subgroup of finite index. From the preceding chapter, however, we have everything we need to take fuller account of the differences between the various kinds of subgroups \(\Gamma_\mu\).

\NFolio{I}{591}Suppose first that we have a \(\Gamma_\mu\) of genus \(p=0\). Then we shall draw in particular on the principal functions of \(F_\mu^{(J)}\). Let \(\tau(\omega)\) be the modular function corresponding to one particular choice among them; from now on we shall call it \emph{a Hauptmodul belonging to \(\Gamma_\mu\)}. Along with \(\tau\), all the quantities
\[\tau'=\frac{a\tau+b}{c\tau+d}, \quad ad-bc\gtrless 0\tag{4}\]
are then Hauptmoduln of \(\Gamma_\mu\), and in this way we get all of them. We can fix any one of them by prescribing, as we please, three distinct values for it at three distinct points of the polygon \(F_\mu^{(\omega)}\) (cf. \Go{en-f-I-535}{p. 535} for all of this). In \(\tau(\omega)\) we now have directly a modular function \emph{that maps the polygon \(F_\mu^{(\omega)}\) of \(\Gamma_\mu\) conformally onto the singly covered \(\tau\)-plane}\Fn{Many examples of this will follow further on.}; and let us single out the theorem: \emph{Two points of the \(\omega\) half-plane that carry the same value of our Hauptmodul \(\tau(\omega)\) are equivalent with respect to \(\Gamma_\mu\).}

Next, suppose \(\Gamma_\mu\) falls under the elliptic or the hyperelliptic case. It will be convenient in the former case to pair a bivalent function \(z_1(\omega)\) with a trivalent \(z_2(\omega)\), and in the latter to pair a bivalent \(z_1(\omega)\) with a \((2p+2)\)-valent function \(z_2(\omega)\), following directly what we did earlier in these cases. Two moduli of this kind always suffice to express the others belonging to \(\Gamma_\mu\) rationally: \emph{they form a full system of moduli.}

In the general case of genus \(p\), on the other hand, we can form a full system of moduli from, say, the \(p\) linearly independent quantities
\[\varphi_1(\omega)=\frac{dj_1}{dJ}, \quad \varphi_2(\omega)=\frac{dj_2}{dJ}, \quad \cdots, \quad \varphi_p(\omega)=\frac{dj_p}{dJ},\tag{5}\]
where the \(j\) are taken in the sense of the preceding section. To pursue our approach a little further, let us take, in full generality, a \(\Gamma_\mu\) with \(p>0\) and use the \(\nu\) corresponding moduli
\[z_0(\omega), \quad z_1(\omega), \quad \cdots, \quad z_{\nu-1}(\omega)\tag{6}\]
as a full system of moduli. We then use these moduli, in the familiar way, as coordinates in a space \(R_\nu\), \emph{and so by \((6)\) we find the polygon of \(\Gamma_\mu\) in one-to-one correspondence with an algebraic curve \(C_m\) in this space.} We could then represent this \(C_m\) algebraically by the algebraic relations among the \NFolio{I}{592}moduli (6); indeed, all the relevant theorems from the second half of the preceding chapter apply at once.

The special moduli we have just described, in turn, have their counterparts in special forms of the algebraic resolvents of the modulus equation. We shall now discuss these forms in general.

First suppose that the given subgroup \(\Gamma_\mu\) has genus \(p=0\) and that \(\tau(\omega)\) is a Hauptmodul belonging to it. Then \(J\), itself a \(\mu\)-valent modular function belonging to \(\Gamma_\mu\), is a rational function of degree \(\mu\) in \(\tau\): \(J=\frac{\Phi(\tau)}{\mathsf{X}(\tau)}\), where \(\Phi\) and \(\mathsf{X}\) are to be polynomials of degree \(\mu\) in \(\tau\). Let us also write \((\Phi-\mathsf{X})\) simply as \(\Psi\). We then have the typical form of the resolvent we seek:
\[J:J-1:1=\Phi(\tau):\Psi(\tau):\mathsf{X}(\tau), \tag{7}\]
and we shall always keep to this form from now on\Fn{This form of the resolvents was already used extensively in part I; cf., for example, \Go{en-f-I-104}{p. 104} ff.}.

We can proceed in the same way for a \(\Gamma_\mu\) with \(p>0\). Here we first put \(J\) in the form
\[J:J-1:1=\Phi(z_0, z_1, \cdots):\Psi(z_0, z_1, \cdots):\mathsf{X}(z_0, z_1, \cdots),\tag{8}\]
but then, to get the complete expression for the corresponding resolvent of degree \(\mu\), we still have to add to equation (8) the algebraic relations among the moduli \(z\). The only difference from the resolvents (1) and (7), and an entirely inessential one, is that a root of the resolvent is not a single quantity (like \(z\) in (1) and \(\tau\) in (7)), but a single system of corresponding values of the \(\nu\) quantities \(z_0\), \(z_1\), \(\cdots\), \(z_{\nu-1}\).

Before we go on to illustrate all these general considerations with particular examples, however, we must do fuller justice to the aspects of Galois's theory of equations that come into play here. First and foremost, we shall take the cases of symmetric, conjugate, and normal subgroups \(\Gamma_\mu\), already familiar to us from group theory, and look more closely at their character in function theory.

\NFolio{I}{593}\SecHead{\SecMark{1-3-3-s6}{§ 6. General discussion of symmetric subgroups}}{§ 6.}{General discussion of symmetric subgroups.}
Let us open the discussion we have just announced by considering the case in which a given subgroup \(\Gamma_\mu\) is permutable with a reflection \(\overline{V}\) in the extended modular group \(\overline{\Gamma}\). As we saw earlier (cf. \Go{en-f-I-336}{p. 336} ff.), the closed Riemann surface \(F_\mu\) then admits a symmetric transformation into itself corresponding to the reflection \(\overline{V}\), under which one or more symmetry lines running along the surface remain fixed point by point. Following terminology customary elsewhere as well (cf. the reference on \Go{en-f-I-337}{p. 337}), we called the closed surface \(F_\mu\) symmetric in this case. Let us see what particular conclusions we can draw about the moduli of our \(\Gamma_\mu\) in these circumstances. For this purpose we shall identify each point of the surface \(F_\mu\) simply by the value \(\omega\) at the corresponding point of the original polygon \(F_\mu^{(\omega)}\). The advantage is that we can then denote any two points that go over into each other under the symmetric transformation of \(F_\mu\) simply by \(\omega\) and \(\overline{V}(\omega)\).

Now in \(J(\omega)\) we have a \(\mu\)-valent algebraic function belonging to the Riemann surface \(F_\mu\) that takes \emph{real} values everywhere on each symmetry line belonging to \(\overline{V}\); for indeed every such symmetry line of \(F_\mu\) comes from circles of the modular tessellation, on which \(J(\omega)\) takes real values throughout. Here is a first important theorem: \emph{From any algebraic function \(z\) of \(F_\mu\) we can readily form another algebraic function \(z'\) belonging to \(F_\mu\) that, like \(J\), takes a real value at every point of the symmetry lines in question.} Let the given function take the values \(z(\omega)\) and \(z(\overline{V}(\omega))\) at any two symmetric points of \(F_\mu\). Now imagine carrying the function value \(z(\overline{V}(\omega))\) from the point \(\overline{V}(\omega)\), where it occurs, over to \(\omega\) itself. That is, if we treat \(z(\overline{V}(\omega))\) as depending on \(\omega\), these values \(z(\overline{V}(\omega))\) will of course not directly constitute an algebraic function belonging to \(F_\mu\) (by the differential relations (1) \Go{en-f-I-505}{p. 505}). But clearly we need only replace \(z(\overline{V}(\omega))\) by its complex conjugate \(\bar{z}(\overline{V}(\omega))\) to have, in the values \(\bar{z}(\overline{V}(\omega))\) now planted at the points \(\omega\) of the surface, the collection of values of an algebraic function belonging to the surface once again. Now if we form the sum \NFolio{I}{594}\[z'(\omega)=z(\omega)+\bar{z}(\overline{V}(\omega)), \tag{1}\]
the algebraic function \(z'\) of \(F_\mu\) just formed satisfies the equation
\[z'(\overline{V}(\omega))=\bar{z}'(\omega). \tag{2}\]
\emph{Thus the function \(z'\) takes complex conjugate values at any two symmetric points of the surface \(F_\mu\), and so is real at every point lying on a symmetry line itself.}

The argument we have just made may come to nothing if \(z'\) is not really a function of \(F_\mu\) but is identically constant. If this happens, the value of this constant, which we shall call \(2c\), will in any case be real, since formula (2) and the theorem that follows from it still hold. In this case equation (1) can be rewritten as follows:
\[iz(\omega)-ic=-i\bar{z}(\overline{V}(\omega))+ic.\]
In
\[z'(\omega)=iz(\omega)-ic\]
we now have an algebraic function of \(F_\mu\) that is certainly not identically constant, satisfies (2), and takes real numerical values all along the symmetry lines of \(\overline{V}\). This gives us the desired algebraic function from \(z\) in every case.

Dropping the prime, let \(z\) now be any algebraic function of \(F_\mu\) that takes complex conjugate values at symmetric points and is therefore real all along the symmetry lines. The points of discontinuity of \(z\) will clearly be arranged symmetrically on the surface \(F_\mu\), but apart from that, the only conditions on their number and position are those imposed by the nature of the Riemann surface \(F_\mu\) itself. We can readily conclude that we can always choose the function \(z\) so that, together with \(J\), it suffices to express all the other algebraic functions of \(F_\mu\) rationally, and thus the corresponding moduli \(z(\omega)\), \(J(\omega)\) form a full system of moduli of \(\Gamma_\mu\). Here the irreducible relation between \(z\) and \(J\),
\[f(z, J)=0,\tag{3}\]
will clearly be satisfied by infinitely many systems of real values \(z\), \(J\), corresponding to the infinitely many points on the symmetry lines we have so often mentioned. This gives us a second result: \emph{The algebraic equation \((3)\) between \(z\) and \(J\) will in this case have only} \NFolio{I}{595}\emph{\Sp{real} coefficients; at the same time all the other moduli of \(\Gamma_\mu\) that satisfy condition \((2)\) can be expressed rationally in \(z\) and \(J\) with \Sp{real} coefficients throughout.}

Let us mention in passing that the procedure we have just followed applies to symmetric Riemann surfaces in full generality\Fn{Cf. the references given on \Go{en-f-I-337}{p. 337}.}. With what comes later in mind, we were able just now to confine our detailed discussion to those symmetric transformations of \(F_\mu\) that correspond to reflections in the extended modular group \(\overline{\Gamma}\). But given any symmetric transformation at all of \(F_\mu\) into itself\Fn{The number of associated transition curves does not matter at all here. On a surface of genus \(p\) this number, as we may also mention in passing, can never exceed \((p+1)\); on the other hand, it can quite well drop to zero. A symmetric transformation without transition curves occurred, for example, on the closed surfaces belonging to the principal congruence groups of prime level \(q=4h+1\) (cf. \Go{en-f-I-447}{p. 447}).}, we can take it as our starting point and use the argument above to turn any algebraic function into one that goes over into its complex conjugate when the transformation is applied. In this way, then, we can find real equations for any symmetric surface whatever.

\SecHead{\SecMark{1-3-3-s7}{§ 7. Hauptmoduln and systems of moduli of symmetric subgroups}}{§ 7.}{Hauptmoduln and systems of moduli of symmetric subgroups.}
Let us carry the discussion of symmetry we have just begun over to the particular moduli we met in the second half of \Go{en-1-3-3-s5}{§ 5} (\Go{en-f-I-591}{p. 591}). First, then, let the subgroup \(\Gamma_\mu\) of genus \(p=0\) be permutable with the reflection \(\overline{V}\). To choose a corresponding Hauptmodul \(\tau(\omega)\), take one of the symmetry lines belonging to \(\overline{V}\) on the corresponding closed surface \(F_\mu\), pick any three distinct points on it, and require \(\tau(\omega)\) to take the values 0, 1, \(\infty\) at those points in that order; this, as we know, uniquely determines the Hauptmodul \(\tau\). Now, much as in the preceding section, form from \(\tau(\omega)\) the function
\[\tau'(\omega)=\bar{\tau}(\overline{V}(\omega)). \tag{1}\]
We see at once that this is again a Hauptmodul of \(\Gamma_\mu\). But at the three points on the symmetry line \NFolio{I}{596}that we chose, it clearly takes the same values 0, 1, \(\infty\), and so is identical with \(\tau(\omega)\) itself. We thus find: \emph{The Hauptmodul \(\tau(\omega)\) fixed by the rule above satisfies the equation}
\[\tau(\overline{V}(\omega))=\bar{\tau}(\omega)\tag{2}\]
\emph{and so is real all along the symmetry lines belonging to \(\overline{V}\).}

Now recall that in this case we can use the complex \(\tau\)-plane itself as the closed surface \(F_\mu\). Then (2) makes it clear that we can carry out the symmetric transformation of \(F_\mu\) into itself corresponding to the reflection \(\overline{V}\) simply by flipping the \(\tau\)-plane over about its real axis. This at once makes it evident \emph{that in genus \(p=0\) there is always just a single symmetry line for a given reflection \(\overline{V}\).} Using familiar theorems about circular transformations, let us draw the general conclusion: \emph{However the Hauptmodul \(\tau\) is chosen, the symmetry line corresponding to the reflection \(\overline{V}\) appears in the \(\tau\)-plane as a circle, and \(\overline{V}\) itself acts as reflection of the \(\tau\)-plane in this circle}\Fn{We already know from \Go{en-f-I-198}{p. 198} that for \(p=0\) there are also symmetric transformations without transition curves; there, using the \(\tau\)-plane, we called them reflections with an imaginary symmetry circle. A transformation of this sort occurred as the distinguished \(\overline{V}_2\) in the extended icosahedral group (cf. \Go{en-f-I-447}{p. 447}); apart from that, these transformations will not concern us further in the text.}.

If several reflections that are not equivalent with respect to \(\Gamma_\mu\) are permutable with \(\Gamma_\mu\), then just as many symmetry circles will appear in the image of the fundamental polygon of \(\Gamma_\mu\) under a corresponding Hauptmodul \(\tau(\omega)\). We refer here in particular to the Hauptmoduln of the \emph{normal} subgroups with \(p=0\), which we shall consider in detail in the next chapter. These groups are permutable with all reflections \(\overline{V}\): \emph{so the triangle tessellations of the corresponding \(\tau\)-planes are formed entirely by circles,} which indeed brings us back to familiar theorems.

Next, suppose we are given a symmetric subgroup \(\Gamma_\mu\) of genus \(p=1\). For a subgroup of this genus, we wanted in general to pair a bivalent function with a trivalent one. If we keep to the quantities \(\wp\), \(\wp'\) themselves, the two points of discontinuity of one of our functions and the three points of discontinuity of the other will all coincide at \emph{a single} point on the surface \(F_\mu\) (cf. \Go{en-f-I-147}{p. 147} ff.). But we can choose this point arbitrarily on \(F_\mu\) to begin with, and we therefore put \NFolio{I}{597}it on a symmetry line belonging to the reflection \(\overline{V}\) in question here. If we now use the rule of the preceding section to form from our two functions \(\wp\), \(\wp'\) new functions \(z\), \(z'\) that are real on the symmetry lines of \(\overline{V}\), it is easy to see what our choice has accomplished: the new functions are again bivalent and trivalent, respectively. \emph{In this case, then, we can always put together a bivalent function \(z(\omega)\) and a trivalent function \(z'(\omega)\) to form the full system of moduli, with complex conjugate values at symmetric points and hence real values on the symmetry lines of \(\overline{V}\). The relation between \(z\), \(z'\) will consequently have real coefficients throughout.}

Let us next suppose that the subgroup \(\Gamma_\mu\) permutable with \(\overline{V}\) leads to the hyperelliptic case. Let \(z(\omega)\) be a corresponding modulus that comes from a bivalent function of the corresponding \(F_\mu\). Then \(\bar{z}(\overline{V}(\omega))\) will also be a bivalent function of \(F_\mu\), and as such, by what we saw on \Go{en-f-I-571}{p. 571}, it can be expressed linearly in \(z(\omega)\). We see at once, then, that
\[z(\overline{V}(\omega))=\frac{a\bar{z}(\omega)+b}{c\bar{z}(\omega)+d},\]
and we infer that the operation \(\overline{V}\) must correspond to reflection of the \(z\)-plane in a \emph{real} symmetry circle. Let us now choose \(z\) precisely so that this circle becomes the real \(z\)-axis, and arrange \(F_\mu\) as a two-sheeted surface over the \(z\)-plane thus fixed. Since this surface goes over into itself under the reflection in question, its \((2p+2)\) branch points will all lie symmetrically about the real axis. Thus in the function \(\sqrt{f(z)}\) that we still have to adjoin to \(z\), the expression under the radical must be a polynomial in \(z\) with real coefficients throughout. \emph{So here too the two moduli to be chosen will be related by an equation with entirely real coefficients.}

Finally, in the general case of genus \(p\), we consider the moduli (5) \Go{en-f-I-591}{p. 591} that correspond to the functions \(\varphi\). If we choose a full system of moduli \(z\), \(J\) of \(\Gamma_\mu\) in the way outlined at the end of the preceding section, we can express our \(p\) moduli \(\varphi\) in the form: \NFolio{I}{598}\[\varphi_k=\frac{dj_k}{dJ}=R_k(z, J), \quad (k=1, 2, 3, \cdots, p).\]
Now we separate the real and imaginary parts of the constant coefficients of the \(p\) functions \(R_k\) to write
\[R_k(z, J)=R_k'(z, J)+iR_k''(z, J),\]
where the \(2p\) rational functions \(R'\), \(R''\) have real coefficients throughout and are therefore themselves real, along with \(z\) and \(J\), on the symmetry lines belonging to \(\overline{V}\). In the decomposition
\[\int R_k(z, J)dJ=\int R_k'(z, J)dJ+i\int R_k''(z, J)dJ,\]
each of the two integrals
\[\int R_k'(z, J)dJ, \quad \int R_k''(z, J)dJ\]
is now clearly itself an integral of the first kind belonging to \(F_\mu\); that is, all \(2p\) quantities \(R_k'\), \(R_k''\) are functions \(\varphi\) of the surface, and plainly they all satisfy the equation \(\varphi(\overline{V}(\omega))=\overline{\varphi}(\omega)\). On the other hand, as we can see, every function \(\varphi\) of \(F_\mu\) can be expressed as a homogeneous linear combination of the \(2p\) functions in question, and that is just why we can choose a system of \(p\) linearly independent ones from those \(2p\) functions \(\varphi\). Let us sum up: \emph{For the given subgroup \(\Gamma_\mu\) permutable with the reflection \(\overline{V}\), we can always choose a system of \(p\) linearly independent moduli \(\varphi_k(\omega)\) so that the \(p\) conditions}
\[\varphi_k(\overline{V}(\omega))=\overline{\varphi}_k(\omega)\]
\emph{are satisfied; each of these \(p\) functions will thus take complex conjugate values at symmetric points and be real all along the corresponding symmetry lines, while of course the algebraic relations between the \(\varphi_k\) so chosen have real coefficients.}

If we take these \(\varphi_k\) as homogeneous coordinates of a space \(R_{p-1}\), then to every point on one of the symmetry lines in question there always corresponds a \emph{real} point in this space \(R_{p-1}\). A whole symmetry line corresponds to a real component of the normal curve \(C_{2p-2}\) of the \(\varphi\), and we reach the result: \emph{With the system just described, the corresponding normal curve \(C_{2p-2}\) has exactly as many real components as the reflection \(\overline{V}\) has symmetry lines on the surface \(F_\mu\).}

We hardly need add explicitly that in all these cases the resolvents of the modulus equation that belong, by \Go{en-1-3-3-s5}{§ 5}, to the particular systems of moduli we have now found have entirely real coefficients.

\NFolio{I}{599}\SecHead{\SecMark{1-3-3-s8}{§ 8. General remarks on the moduli of conjugate and normal subgroups}}{§ 8.}{General remarks on the moduli of conjugate and normal subgroups.}
Let us go on to see what characteristic differences the moduli of a subgroup show according as the subgroup is conjugate to others in the whole group \(\Gamma\) or normal in it. Suppose, then, that we are given any algebraic modular function \(z(\omega)\), and that all the substitutions under which \(z(\omega)\) remains unchanged form the subgroup \(\Gamma_\mu\) of finite index \(\mu\). Then \(z\) is linked to \(J\) by an irreducible relation \(f(z, J)=0\), and in \(z(\omega)\), \(J(\omega)\) we clearly have a full system of moduli of \(\Gamma_\mu\). Let us also denote the operations of this \(\Gamma_\mu\) by 1, \(v_1\), \(v_2\), \(\cdots\), and a system of representatives for \(\Gamma_\mu\) by 1, \(V_1\), \(V_2\), \(\cdots\), \(V_{\mu-1}\).

Now notice that the equation
\[f\{z(\omega), J(\omega)\}=0\tag{1}\]
holds at every point \(\omega\) of the upper half-plane, and for that very reason it still holds if we replace \(\omega\) by \(V(\omega)\), with \(V\) any modular substitution of the first kind. But \(J\) keeps its value under this transformation of \(\omega\), so we see that along with \(z(\omega)\) every quantity \(z(V(\omega))\) satisfies equation (1). Among all these quantities \(z(V(\omega))\), however, there are clearly only the following \(\mu\) distinct ones:
\[z(\omega), \quad z(V_1(\omega)), \quad z(V_2(\omega)), \quad \cdots, \quad z(V_{\mu-1}(\omega)), \tag{2}\]
with the substitutions \(V_k\) used in the sense just explained. If we denote these quantities, as functions of \(\omega\), by
\[z(\omega), \quad z_1(\omega), \quad z_2(\omega), \quad \cdots, \quad z_{\mu-1}(\omega),\tag{3}\]
we have at once the theorem: \emph{The \(\mu\) quantities \((3)\) are the roots of the irreducible equation \((1)\).}

To find the subgroups belonging to the modular functions (3), start with the equation \(z(v_iV_k(\omega))=z(V_k(\omega))\), which certainly holds, and infer the following:
\[z_k(V_k^{-1}v_iV_k(\omega))=z_k(\omega). \tag{4}\]
We see at once: \emph{\(z_k(\omega)\) is an algebraic modular function that remains unchanged under the operations of the subgroup conjugate to \(\Gamma_\mu\) given by \(\Gamma_\mu^{(k)}=V_k^{-1}\Gamma_\mu V_k\), and only under those operations.} In this sense we shall refer to the \(\mu\) quantities (3) as \emph{the modular functions conjugate to \(z(\omega)\)}. (Cf. also the remark above on \Go{en-f-I-590}{p. 590} about the branching theorem.)

\NFolio{I}{600}The relation among the \(\mu\) conjugate moduli (3) now takes quite different forms depending on the position of the subgroup \(\Gamma_\mu\) within the whole group \(\Gamma\). If we collect all the modular substitutions of the first kind that are permutable with \(\Gamma_\mu\), we get, as we know, a subgroup \(\Gamma_{\mu:\nu}\) of \(\Gamma\), where \(\nu\) is a divisor of \(\mu\). Here we had to distinguish three cases, according as \(\nu=1\), \(1<\nu<\mu\), or, finally, \(\nu=\mu\)\Fn{Cf. the detailed group-theoretic discussions relevant here on \Go{en-f-I-315}{p. 315} ff. and on \Go{en-f-I-333}{p. 333} ff.}. In the first case \(\Gamma_\mu\) was permutable only with its own substitutions, and we called the corresponding surface \(F_\mu\), or its division into \(\mu\) double triangles, \emph{irregular}. In the second case \emph{partial regularity} took its place; in the last, where \(\Gamma_\mu\) was normal in the whole group \(\Gamma\), we had simply \emph{regularity}. First of all, let us carry these names over to the corresponding \(\mu\)-sheeted Riemann surfaces \(F_\mu^{(J)}\) over the \(J\)-plane. A regular surface \(F_\mu^{(J)}\), for example, is thus characterized by allowing \(\mu\) transformations into itself, each of which effects a certain permutation of the \(\mu\) sheets of the surface. In general, it is easy to see what distinguishes the regular and partially regular Riemann surfaces \(F_\mu^{(J)}\) by carrying over the corresponding theorems from \Go{en-f-I-334}{p. 334} ff.

Now for the consequences of these theorems in the theory of functions! Complete irregularity gives us no particular results directly; of the other two cases, let us take regularity first, since it is by far the most important. In this case \(\Gamma_\mu\) is normal in the whole group, so all the \(\mu\) quantities (3) belong as moduli to the same subgroup \(\Gamma_\mu\), and consequently all of them can be expressed rationally in its full system of moduli \(z\), \(J\). We can therefore state the important result: \emph{For a normal subgroup \(\Gamma_\mu\), the \(\mu\) conjugate moduli \((3)\) can be expressed rationally in any one of them, say \(z\), and \(J\):}
\[z_k=R_k(z, J). \tag{5}\]
If for a moment we again think of \(z\) as an algebraic function of \(J\) belonging to \(F_\mu^{(J)}\), then \(z\), \(z_1\), \(z_2\), \(\ldots\) will be its \(\mu\) branches. We can then characterize each point of the Riemann surface in question by a single system of values \(z\), \(J\). Now when we transform the point \(z\), \(J\) of the surface by (5) into the point \NFolio{I}{601}\(z_k\), \(J\) uniquely assigned to it, the whole surface goes over into itself. Let us remember, then: \emph{The \(\mu\) transformations of our \(\mu\)-sheeted regular surface into itself find their analytic expression in the \(\mu\) formulas \((5)\).}

If \(\Gamma_\mu\) is even normal in \(\overline{\Gamma}\), we shall accordingly call \(F_\mu^{(J)}\) regular-symmetric. The \(\mu\) rational transformations (5) are then joined by another \(\mu\), formed by composing them with the single transformation:
\[z'=\bar{z}, \quad J'=\overline{J}.\]
The system of moduli \(z\), \(J\) of \(\Gamma_\mu\) is understood to have been chosen in the sense of the last theorem of \Go{en-1-3-3-s6}{§ 6}.

We can also interpret these results as saying that, when \(\Gamma_\mu\) is normal, \(f(z, J)=0\) is an equation all of whose roots \(z\) can be expressed rationally, by (5), in one of them and \(J\). \emph{Thus a normal subgroup \(\Gamma_\mu\) corresponds to a degree-\(\mu\) resolvent of the modulus equation, and that resolvent is its own Galois resolvent} (cf. \Go{en-f-I-138}{p. 138} ff., and “Ikos.” p. 92). Conversely, if equation (1) is its own Galois resolvent, then the corresponding \(F_\mu\) is always a regular Riemann surface and the corresponding \(\Gamma_\mu\) a normal subgroup of \(\Gamma\)\Fn{Quite generally, we may call an \(n\)-sheeted Riemann surface regular if it allows \(n\) transformations into itself under which the \(n\) sheets are permuted as wholes. There will then always be a corresponding equation of degree \(n\) that is its own Galois resolvent; cf. Dyck's papers cited on \Go{en-f-I-335}{p. 335}. More broadly, we are touching here on the important theory of algebraic configurations with single-valued transformations into themselves, which includes the theory of the regular surfaces just mentioned and for which our discussion later on will give us some extremely interesting examples. For the general theory of these configurations, cf. Hurwitz's foundational paper: \emph{Über diejenigen algebraischen Gebilde, welche eindeutige Transformationen in sich zulassen}, Göttinger Nachrichten 1887 (Math. Ann. vol. 32).}.

We shall say only a few words about the second case, \(1<\nu<\mu\), which we earlier described for short as the case of a relatively normal \(\Gamma_\mu\). Here \(\nu\) of the representatives 1, \(V_1\), \(\ldots\), \(V_{\mu-1}\) of \(\Gamma_\mu\) will lie in the subgroup \(\Gamma_{\mu:\nu}\). Let these, say, be the \(\nu\) particular representatives 1, \(V_{\frac{\mu}{\nu}}\), \(V_{\frac{2\mu}{\nu}}\), \(\ldots\), \(V_{\frac{(\nu-1)\mu}{\nu}}\), and let us take 1, \(V_1\), \(V_2\), \(\ldots\), \(V_{\frac{\mu}{\nu}-1}\) as a system of representatives for \(\Gamma_{\mu:\nu}\). Now clearly the \(\mu\) groups \(\Gamma_\mu^{(k)}=V_k^{-1}\Gamma_\mu V_k\) always coincide in sets of \(\nu\), and in particular all \(\nu\) subgroups \(\Gamma_\mu\), \(\Gamma_\mu^{\left(\frac{\mu}{\nu}\right)}\), \(\Gamma_\mu^{\left(\frac{2\mu}{\nu}\right)}\), \(\cdots\) coincide with \(\Gamma_\mu\). \NFolio{I}{602}Under these circumstances the modular functions conjugate to \(z(\omega)\) belong to the same subgroup in sets of \(\nu\), and specifically the ones belonging to \(\Gamma_\mu\) are \(z\), \(z_{\frac{\mu}{\nu}}\), \(z_{\frac{2\mu}{\nu}}\), \(\cdots\), \(z_{\frac{(\nu-1)\mu}{\nu}}\). \emph{All these \(\nu\) quantities can therefore be expressed rationally in the first of them, \(z\), with the help of \(J\),} and we may write, for instance,
\[z_{\frac{l\mu}{\nu}}=R_{\frac{l\mu}{\nu}}(z, J), \quad l=0, 1, 2, \ldots, (\nu-1),\tag{6}\]
where the first equation \(z_0=z\) is included only for completeness. The equations (6) will then give us the analytic expression for the \(\nu\) transformations of the surface \(F_\mu\) into itself that it still allows in this case.

Finally, in the case of an irregular surface, we must content ourselves with the negative statement that not a single one of the conjugate modular functions (3) can be expressed rationally in \(z\) and \(J\).

\SecHead{\SecMark{1-3-3-s9}{§ 9. Details on the Hauptmoduln and systems of moduli of normal subgroups}}{§ 9.}{Details on the Hauptmoduln and systems of moduli of normal subgroups.}
Just as we did before in discussing symmetry, we now specialize our discussion of regularity to the particular moduli introduced in \Go{en-1-3-3-s5}{§ 5} \Go{en-f-I-591}{p. 591}.

To begin, then, with a \emph{normal \(\Gamma_\mu\) of genus \(p=0\)}, let \(\tau(\omega)\) be one of its Hauptmoduln. The \(\mu\) moduli \(\tau\), \(\tau_1\), \(\tau_2\), \(\ldots\), \(\tau_{\mu-1}\) conjugate to \(\tau\) are clearly also Hauptmoduln of \(\Gamma_\mu\), and it follows \emph{that they are all linear functions of \(\tau\):}
\[\tau_k=\frac{a_k\tau+b_k}{c_k\tau+d_k}, \tag{1}\]
which gives us the special form, in this case, of the general equation (5) of the preceding section\Fn{If \(\Gamma_\mu\) is even a normal subgroup of the extended modular group \(\overline{\Gamma}\), it is easy to extend the argument in the text accordingly.}.

We can also read equation (1) as saying that \(\tau(\omega)\) undergoes a definite linear substitution when its argument is transformed by any modular substitution of the first kind \(V=v_iV_k\):
\[\tau(V(\omega))=\tau(v_iV_k(\omega))=\frac{a_k\tau(\omega)+b_k}{c_k\tau(\omega)+d_k}.\]
But altogether there are only \(\mu\) different substitutions corresponding to all the modular substitutions of the first kind, and these, as \NFolio{I}{603}we see at once, will form a group \(G_\mu\) of order \(\mu\). By the very way we have introduced it here, this group \(G_\mu\) is directly and merohedrically isomorphic to the modular group \(\Gamma\); its substitutions are assigned one-to-one to the operations in the system of representatives for \(\Gamma_\mu\), and so we see at once: \emph{The finite group \(G_\mu\) of substitutions \((1)\) that we have just found is holohedrically isomorphic to, and hence abstractly identical with, the finite \(G_\mu\) that we are to assign to the normal \(\Gamma_\mu\) according to p. \(320\) ff.}\Fn{We could incidentally have given a similar argument starting from formula (5) of the preceding section.}. The Hauptmodul \(\tau\) of \(\Gamma_\mu\) thus gives us a convenient analytic representation of our familiar \(G_\mu\).

On the other hand, all this agrees completely with what we did on \Go{en-f-I-333}{p. 333} ff. There we interpreted \(G_\mu\) geometrically as the group of transformations of the surface \(F_\mu\) into itself that also carry the division of \(F_\mu\) into \(\mu\) double triangles into itself. But here we can take for the surface \(F_\mu\) the plane or sphere itself that we picture as carrying the complex values \(\tau\). \emph{The \(\mu\) substitutions \((1)\) then carry it, together with its division into \(\mu\) double triangles, into itself.} This is also the place to add something to \Go{en-f-I-353}{p. 353}. A group of linear substitutions of a single variable \(\tau\) (and the \(G_\mu\) of substitutions (1) is such a group) must be of one of the types that occur in the theory of regular solids (see “Ikos.” p. 117 ff.), and accordingly the division of the \(\tau\)-sphere into its \(\mu\) double triangles must be identical to one of the familiar regular tessellations of the sphere\Fn{With a suitable choice of the Hauptmodul \(\tau\).}. Now we have already used all of these, insofar as they satisfy the branching theorem, to define subgroups of the modular group (cf. \Go{en-f-I-353}{p. 353} ff.). \emph{Thus we had already met at that point} (as we said there too) \emph{all normal subgroups \(\Gamma_\mu\) of genus \(p=0\).}

If we now have \emph{a relatively normal \(\Gamma_\mu\) of genus \(p=0\)}, the corresponding \(\nu\) transformations (6) \Go{en-1-3-3-s8}{§ 8} will now be expressed as linear substitutions of a Hauptmodul we choose. The resulting group \(G_\nu\) must again be one of those that occur in the theory of regular solids, and accordingly we find the following for the division of the \(\tau\)-sphere: With a suitable choice of \(\tau\), the division will be carried into itself by \(\nu\) rotations of the \(\tau\)-sphere about its center. It must then \NFolio{I}{604}always be possible to put together \(\frac{\mu}{\nu}\) double triangles of the tessellation to make a larger triangle, and in all \(\nu\) such larger triangles cover the \(\tau\)-sphere simply and without gaps (cf. \Go{en-fig-1-101}{Fig. 101}, 102 below).

From here on we consider only the \(\Gamma_\mu\) that are \emph{normal} in the whole group \(\Gamma\). Let us take first the \emph{general} case of genus \(p>2\), in order to work in this case, in particular, with a linearly independent system of the \(\varphi_i=\frac{dj_i}{dJ}\). Now the modulus \(\varphi_i(V_k(\omega))\) conjugate to \(\varphi_i(\omega)\) is again a modulus \(\varphi\) of our normal \(\Gamma_\mu\), as we can check, for example, by going back to the constituents \(dj_i\), \(dJ\) of \(\varphi_i\). The modulus in question
\[\varphi_i^{(k)}(\omega)=\varphi_i(V_k(\omega))\]
must therefore, by familiar theorems, be expressible as a homogeneous linear combination of the moduli in the system \(\varphi_1(\omega)\), \(\varphi_2(\omega)\), \(\ldots\), \(\varphi_p(\omega)\). Thus, corresponding to the operation \(V_k\), we have for the entire system of moduli a homogeneous linear substitution of the form:
\[\begin{array}{rcl} \varphi_1^{(k)} & = & \alpha_{11}^{(k)}\varphi_1+\alpha_{12}^{(k)}\varphi_2+\cdots+\alpha_{1p}^{(k)}\varphi_p, \\ \varphi_2^{(k)} & = & \alpha_{21}^{(k)}\varphi_1+\alpha_{22}^{(k)}\varphi_2+\cdots+\alpha_{2p}^{(k)}\varphi_p, \\ \hdotsfor{3} \\ \varphi_p^{(k)} & = & \alpha_{p1}^{(k)}\varphi_1+\alpha_{p2}^{(k)}\varphi_2+\cdots+\alpha_{pp}^{(k)}\varphi_p. \end{array} \tag{2}\]
A definite substitution (2) of the moduli \(\varphi\) thus corresponds to each of the \(\mu\) operations \(V_k\), \emph{and the \(\mu\) substitutions we get in this way will together again form a group \(G_\mu\) of finite order \(\mu\).} Here, then, is an elegant analytic representation in this case for the finite group \(G_\mu\) belonging to the normal \(\Gamma_\mu\).

Let us recall here the interpretation of the \(p\) moduli \(\varphi\) as homogeneous coordinates of a space \(R_{p-1}\). What equations (2) represent, then, is a \emph{collineation} of this space. Now if we have a system of values for the original coordinates \(\varphi_1\), \(\varphi_2\), \(\ldots\), \(\varphi_p\) that actually occurs at a point of the Riemann surface \(F_\mu\), the transformed system of values of the \(\varphi_i^{(k)}\) will clearly likewise occur at another definite point of \(F_\mu\). In geometric terms, we shall say that under each collineation (2), a point of the curve \(C_{2p-2}\) of the \(\varphi\) always goes over into a point that again lies on this \(C_{2p-2}\). Putting it all together: \emph{Corresponding to the \(\mu\) transformations into itself of the surface \(F_\mu\) belonging to the normal \(\Gamma_\mu\), the normal curve \(C_{2p-2}\) of the moduli \(\varphi\) undergoes a total of \(\mu\) collineations into itself.} These collineations \NFolio{I}{605}of \(C_{2p-2}\) into itself will of course form a group again and give us another distinctive interpretation of our much-mentioned \(G_\mu\).

The fact that the systems of moduli or Hauptmoduln we have just considered are reproduced \emph{linearly} throughout under the operations \(V_k\) of the system of representatives for the normal \(\Gamma_\mu\) is especially useful in all explicit calculations, as we shall have occasion to see again and again. Let us see, then, how the moduli we took as our general starting point for the elliptic and hyperelliptic cases in \Go{en-1-3-3-s5}{§ 5} behave in this respect.

For a \emph{normal \(\Gamma_\mu\) of genus \(p=1\)}, we wanted to pair a bivalent function with a trivalent one to form the full system of moduli, and for that purpose we could choose just those functions that correspond to the doubly periodic functions \(\wp(u)\), \(\wp'(u)\) of the corresponding elliptic configuration. In the sense of \Go{en-f-I-559}{p. 559} ff., this amounts to mapping the fundamental polygon of \(\Gamma_\mu\) onto a plane curve of order three, \(C_3\). Let \(z_1(\omega)\), \(z_2(\omega)\) be our two moduli, say, and now apply to \(\omega\) one of the \(\mu\) substitutions \(V_k\). The conjugate moduli \(z_1^{(k)}(\omega)=z_1(V_k(\omega))\), \(z_2^{(k)}(\omega)=z_2(V_k(\omega))\) can be expressed rationally in the full system of moduli \(z_1\), \(z_2\) of \(\Gamma_\mu\):
\[z_1^{(k)}=R_k(z_1, z_2),\quad z_2^{(k)}=R_k'(z_1, z_2), \tag{3}\]
and just as before with the \(C_{2p-2}\) of the \(\varphi\), \emph{our curve of order three \(C_3\) is now carried into itself in a single-valued way by the \(\mu\) rational transformations \((3)\).} Here we must anticipate a theorem that we shall prove in detail later, namely that the elliptic normal curve of order \(n\) admits a total of \(2n^2\) collineations carrying it into itself, which would give 18 collineations in all for our \(C_3\). \emph{Thus there may be \(18\) linear transformations among the transformations \((3)\), but the whole remainder is certainly of degree \(\geqq 2\)}\Fn{If the elliptic configuration has vanishing invariant \(g_2\) or \(g_3\), this theorem changes in an easily recognized way.}. If, then, we want to deal exclusively with linear transformations here too, for \(\mu>18\) we shall have to work with an elliptic normal curve of higher order in place of \(C_3\), something we shall not pursue further here.

Finally, if \emph{the subgroup \(\Gamma_\mu\) normal in the whole group belongs to the hyperelliptic case,} then following \Go{en-f-I-591}{p. 591} we take as our starting point the bivalent function \(z\) together with the associated \(\sqrt{f(z)}\), which as moduli \NFolio{I}{606}of \(\Gamma_\mu\) we shall denote by \(z(\omega)\) and \(z_1(\omega)=\sqrt{f(z)}\). If we look first at \(z(\omega)\) by itself, every modulus \(z_k(\omega)\) conjugate to \(z(\omega)\) will again give a bivalent function of \(F_\mu\), which, as is well known, depends linearly on \(z\). To the \(\mu\) operations \(V_k\) there thus correspond \(\mu\) linear substitutions of \(z\):
\[z_k=\frac{a_k z+b_k}{c_k z+d_k}, \tag{4}\]
which together form a group. As for the order of this group, it can only be \(\mu\) or \(\frac{\mu}{2}\). Our hyperelliptic surface in any case admits the transformation into itself represented by \(z'=z\), \(z_1'=-z_1\). If this occurs among the \(\mu\) transformations of \(F_\mu\) into itself that correspond to the \(G_\mu\) belonging to \(\Gamma_\mu\), then clearly the \(\mu\) transformations (4) will coincide in pairs, so that the substitutions together form a \(G_{\frac{\mu}{2}}\). It is now easy to see that the case we have just outlined is the only possible one. Recall that by \Go{en-f-I-342}{p. 342} the class of our normal \(\Gamma_\mu\) of genus \(p>1\) must be \(>6\), and that for this reason, in the \(G_\mu\) belonging to \(\Gamma_\mu\), the parabolic modular substitutions (for example, \(S\)) give cyclic subgroups of order \(>6\). On the other hand, the group of substitutions (4) must be of a kind that occurs in the theory of regular solids, and none of those that come into question here has a cyclic subgroup of order \(>6\)\Fn{One might perhaps think that the group of substitutions (4) is a dihedral group with \(n=\mu:2\), or even a cyclic one with \(n=\mu\). In both cases all elliptic modular substitutions of period 3 would clearly have to be contained in \(\Gamma_\mu\). By \Go{en-f-I-341}{p. 341} this holds, apart from the whole group \(\Gamma\), only for the \(\Gamma_2\) of level two mentioned there. The possibility just described is thus ruled out in the text.}. We thus have the result: \emph{Under the \(\mu\) substitutions of the system of representatives, the bivalent function \(z(\omega)\) undergoes \(\frac{\mu}{2}\) linear substitutions \((4)\), which form a \(G_{\frac{\mu}{2}}\); from it the \(G_\mu\) of the normal \(\Gamma_\mu\) arises by composing the \(\frac{\mu}{2}\) substitutions \((4)\) with the single substitution:}
\[z_1'=-z_1. \tag{5}\]

This argument at once gives us a definitive result on the occurrence of normal subgroups \(\Gamma_\mu\) belonging to the \NFolio{I}{607}hyperelliptic case. For as we have just seen, all the substitutions that carry the bivalent function \(z(\omega)\) into itself form a \(\Gamma_{\frac{\mu}{2}}\), to which \(z(\omega)\) belongs as a univalent function, that is, as a Hauptmodul. Now precisely because \(z(\omega)\) is reproduced linearly throughout, this \(\Gamma_{\frac{\mu}{2}}\) is a \emph{normal} subgroup of genus \(p=0\). Since, moreover, the class of the normal \(\Gamma_{\frac{\mu}{2}}\) thus found must be \(>3\), there are clearly only two possibilities for it: the principal congruence group of level 4, \(\Gamma_{24}\), or that of level 5, \(\Gamma_{60}\). \emph{Accordingly, there are at most two normal subgroups leading to the hyperelliptic case, namely a \(\Gamma_{48}\) of class \(8\) and a \(\Gamma_{120}\) of class \(10\); we shall in fact meet two such subgroups later on}\Fn{The theorems on the hyperelliptic cases given here were first worked out by the \Sp{editor}.}.

\SecHead{\SecMark{1-3-3-s10}{§ 10. The Galois problems and their resolvents. Plan for what follows}}{§ 10.}{The Galois problems and their resolvents. Plan for what follows.}
To see how all the foregoing discussion fits together, we must make somewhat fuller use of the ideas of Galois's theory of equations. We start with the resolvent of the modulus equation belonging to a normal subgroup \(\Gamma_\mu\):
\[f(z, J)=0.\tag{1}\]
Here we have an irreducible equation of degree \(\mu\) for \(z\), all of whose roots \(z_k\), as we saw in \Go{en-1-3-3-s8}{§ 8}, can be expressed rationally in one of them, \(z\), and \(J\):
\[z_k=R_k(z, J). \tag{2}\]
In this sense we have already called equation (1) its own Galois resolvent. We now look as well at the \(\mu\) transformations (2) as forming a group \(G_\mu\), which is our familiar \(G_\mu\) belonging to \(\Gamma_\mu\). In this \(G_\mu\), according to “Ikos.” p. 90 ff., we have, abstractly speaking, the Galois\Fn{By this we always mean the monodromy group.} group of equation (1).

Only the form, not the substance, of these relations changes if instead of \(z\), \(J\) we take a longer list \NFolio{I}{608}of moduli, say the \(\varphi\), as the full system of moduli of our normal \(\Gamma_\mu\) in the general case of a larger \(p\). Then by (8) \Go{en-f-I-592}{p. 592} equation (1) is replaced by the following:
\[J:J-1:1=\Phi(\varphi_1, \varphi_2, \cdots):\Psi(\varphi_1, \varphi_2, \cdots):\mathsf{X}(\varphi_1, \varphi_2, \cdots), \tag{3}\]
to which we must add the algebraic relations between the \(\varphi\). In place of the individual root \(z\) that equation (1) has for a given \(J\), we now have an individual system of corresponding values of the \(\varphi\) that satisfy the last equations for a given \(J\). But since \(J\) is a \(\mu\)-valent function on the \(F_\mu\) belonging to \(\Gamma_\mu\), the equations in question have in all \(\mu\) solutions, each a system of values of the \(\varphi\). The Galois character of this problem is clear at once: from any single one of these systems of values, all the other \((\mu-1)\) can be found rationally, since in the particular case of the system of the \(\varphi\) they can even be expressed linearly in that system of values. Let us sum this up by saying \emph{that in the sense of our fundamental problem} (\Go{en-f-I-139}{p. 139}), \emph{the normal subgroups \(\Gamma_\mu\) correspond to resolvents of the modulus equation which, in the form adopted here, we call Galois problems of degree \(\mu\).} In keeping with the character of the normal subgroups just described, let us call the modulus \(z\) of the normal \(\Gamma_\mu\) used in (1) a \emph{Galois modulus}; the corresponding names for the Hauptmodul and the full system of moduli of a normal \(\Gamma_\mu\) are \emph{Galois Hauptmodul and Galois system.}

If we now want to treat each of our Galois problems of degree \(\mu\) exhaustively, we must begin by breaking down the corresponding Galois group \(G_\mu\) into all its subgroups, for this gives us the means to survey the lower resolvents of our problem. \emph{In them, then, we have finite-degree resolvents of the modulus equation of the kind that correspond to nonnormal subgroups \(\Gamma_\mu\).} As the nonnormal subgroups fall into place in our present account, we remain in full agreement with the plan we advocated on \Go{en-f-I-327}{p. 327} for handling the group-theoretic problem. The first business there was to find the normal subgroups \(\Gamma_\mu\), while we meant to find the rest only by starting from them, that is, by breaking down the associated \(G_\mu\). Of course that does not rule out taking \NFolio{I}{609}just the opposite course now and then in the particular investigations that follow, beginning with the lower resolvents and only then working our way up to the Galois problem.

We have now assigned to the infinitely many normal subgroups of the modular group an unlimited number of individual Galois problems. On the one hand, every one of them is governed by the modulus equation, since the solutions of these problems are single-valued functions of \(\omega\); conversely, each of them can characterize a particular stage in the process of solving the modulus equation. The first links in this chain of problems, covering all the cases \(p=0\), are the problems of the regular solids, corresponding to the principal congruence groups of the lowest levels. But as their natural continuation (to stay with the principal congruence groups for the moment), we find a whole infinite chain of problems of the same kind, no less interesting though more and more complicated, corresponding to increasing values of the level \(n\).

If we are now to illustrate all these general considerations in what follows with well-chosen examples, there is indeed more than enough material on which to try our hand with the tools we have prepared here from Riemann's theory. But it must suffice to illustrate the four cases that keep recurring, \(p=0\), \(p=1\), hyperelliptic, and general, by working out one or a few examples explicitly in each. In doing so we choose normal subgroups that we already know thoroughly from our earlier work. For \(p=0\), then, let us take the principal congruence groups of levels \(n=2,\penalty300  3,\penalty300  4,\penalty300  5\), which already covers all the groups that concern us here. We shall follow this at once with a discussion of the two hyperelliptic cases, in which, as we saw, the bivalent functions are just the Galois Hauptmoduln for \(n=4\) and \(n=5\), respectively. In close connection with the Galois Hauptmoduln, we shall also deal with a number of further moduli that arise from them and have played an important part in the historical development of the theory of elliptic functions, which alone is reason enough not to pass them over. It remains, finally, to give one example each for \(p=1\) and for the general case \(p>2\). For this purpose we choose the \(\Gamma_{72}\) of level six as well as the \(\Gamma_{168}\) of level seven, groups to which we already devoted a detailed study above (\Go{en-f-I-364}{p. 364} ff.).

\NFolio{I}{610}Covering the ground we have just marked out is the task we set ourselves for the rest of this part. In each case we shall fix the moduli once and for all, explicitly calculate their systems of substitutions and the resolvents themselves, and so on. At the same time we shall make the fullest use of the \emph{modular forms} (cf. \Go{en-f-I-143}{p. 143}) corresponding to the homogeneous modular substitutions, to which so far we have paid no special attention, since they do indeed simplify the procedure substantially in several respects. But we must leave it to later parts to pursue all the further problems and points of view that grow out of this.

\ShortRule
We should not leave it unsaid, however, that our direct approach along Riemann's lines, now fully prepared, allows only a limited number of applications as it stands; indeed, beyond what we shall do in the next chapters, it proves effective at yielding particular results for only a very few more subgroups \(\Gamma_\mu\). Still, by this method we shall come to know, among a great many further modular functions, all those in particular (in ch. III, 5) that play a part in the traditional theory. We shall see how, in the theory of these quantities, a number of points that the theory of doubly periodic functions alone could clarify only imperfectly are set in a new light by the ways of picturing them now open to us, and so find their proper explanation.

\clearpage
\UnitStart{1-3-4}{3}{III, 4. The modular functions belonging to the normal subgroups of genus p=0}{4}
\NFolio{I}{611}\ChapNo{Chapter 4.}\ChapTitle{The modular functions belonging to the normal subgroups of genus \(p=0\).}
Following the plan we have just laid out, we devote this fourth chapter to a detailed study of the normal subgroups of genus \(p=0\). For these subgroups we can work out explicitly and without difficulty the points we discussed in general above. These subgroups are the principal congruence groups \(\Gamma_6\), \(\Gamma_{12}\), \(\Gamma_{24}\), and \(\Gamma_{60}\) of levels 2, 3, 4, and 5. As we have already remarked more than once, the corresponding Galois problems of degrees 6, 12, 24, and 60 are none other than the long-familiar problems of the dihedron \(n=3\), the tetrahedron, the octahedron, and the icosahedron. For the subgroups in question, then, we have no need as yet to apply Riemann's own arguments directly. Instead, we will start straight from the theory of the regular solids as presented in Vorlesungen über das Ikosaeder. Indeed, in the equations of the regular solids (cf. formula (5) \Go{en-f-I-15}{p. 15}, (1) \Go{en-f-I-104}{p. 104}, and so on) we already have the resolvents belonging to our subgroups \(\Gamma_6\), \(\Gamma_{12}\), \(\cdots\) in finished form. We will thus be all the freer to turn to an aspect of our question for which we gave no general formulation in the preceding chapter, namely the form-theoretic one\Fn{In principle, the form-theoretic formulations can be based on general principles just as well as the function-theoretic ones; cf. Mr. Klein's recent remarks on this in vol. 36 of Math. Ann. (\emph{Zur Theorie der Abel'schen Functionen}). But these considerations are still too new and have so far been too little worked out for us to have gone into them in the text.}. That is indeed what we will do in the first half of the chapter; Riemann's own way of thinking comes in again only at the beginning of the second half (\Go{en-1-3-4-s7}{§ 7}).

\NFolio{I}{612}There are two ways to extend the series of Galois Hauptmoduln in question. First, we can take the whole group \(\Gamma\) as a congruence group of level one and thus as the first link in the chain, with \(J(\omega)\) itself as the corresponding Galois Hauptmodul. In fact, we will have several occasions in what follows to consider the “first level” on the same footing as the others. We can mention the other extension of the series of Galois Hauptmoduln only in passing. We have remarked more than once that the natural continuation of our subgroups \(\Gamma_6\), \(\Gamma_{12}\), \(\cdots\) is formed by the groups \(\Gamma_{\{6\}}\), \(\Gamma_{\{7\}}\), \(\cdots\) that we introduced on \Go{en-f-I-356}{p. 356} ff. But what we will call the “Hauptmodul” belonging to \(\Gamma_{\{n\}}\) is the function \(s\left(\frac{1}{2}, \frac{1}{3}, \frac{1}{n}; J(\omega)\right)\), which we found on \Go{en-f-I-584}{p. 584} to depend on \(\omega\) in a single-valued way. It is not hard, then, to repeat in full generality, for the transcendental moduli that arise when \(n>5\), a good many of the arguments we intend to give for the Galois Hauptmoduln. But going into this any further lies outside our plan.

\SecHead{\SecMark{1-3-4-s1}{§ 1. Fixing the Galois Hauptmoduln and collecting the relevant formulas}}{§ 1.}{Fixing the Galois Hauptmoduln and collecting the relevant formulas.}
As early as \Go{en-f-I-143}{p. 143} we proposed the following notation for the Galois Hauptmoduln of \(\Gamma_6\) and so on:
\[\lambda(\omega),\quad \xi(\omega),\quad \mu(\omega),\quad \zeta(\omega), \tag{1}\]
and we will keep it. Following \Go{en-f-I-354}{p. 354} ff., we now take the divisions of the respective planes shown in \Go{en-fig-1-012}{Figures 12} \Go{en-f-I-70}{p. 70}, 28 \Go{en-f-I-104}{p. 104}, 14 \Go{en-f-I-75}{p. 75}, and 30 \Go{en-f-I-105}{p. 105} as the polygons of \(\Gamma_6\) and so on joined to form the surfaces \(F_6\), \(F_{12}\), \(F_{24}\), and \(F_{60}\). Note that the moduli (1) can be fixed uniquely by assigning a single, arbitrarily chosen shaded triangle in the division in question to the initial triangle of the modular tessellation. This prescribes three definite values of the Hauptmodul at the vertices of this last triangle, and, as we saw on \Go{en-f-I-591}{p. 591}, specifying such values at three points of the polygon suffices, quite generally, to fix the Hauptmodul of a subgroup of genus \(p=0\). For this purpose it has proved convenient to assign to the initial triangle of the modular tessellation the triangle at the lower left in \Go{en-fig-1-012}{Fig. 12}, the one at the upper right in \Go{en-fig-1-028}{Fig. 28}, in \Go{en-fig-1-014}{Fig. 14} again the \NFolio{I}{613}triangle farthest to the right above the real axis, and finally the triangle in \Go{en-fig-1-030}{Fig. 30} that attaches directly to the real \(\zeta\)-axis from below at the point \(\zeta=0\). It is not hard to see\Fn{If necessary, consult \Go{en-fig-1-080}{Figures 80} ff., \Go{en-f-I-354}{p. 354} as well.} that we fix the moduli (1) in exactly the same way if, in place of the geometric specifications just given, we impose the abstract requirements expressed by the following system of formulas:
\[\begin{array}{lll} \lambda(i\infty)=\infty, & \lambda(0)=0, & \lambda(1)=1, \\ \xi(i\infty)=\infty, & \xi(0)=1, & \xi(1)=\varrho^2, \\ \mu(i\infty)=\infty, & \mu(0)=1, & \mu(2)=-1, \\ \zeta(i\infty)=0, & \zeta(0)=\varepsilon+\varepsilon^4, & \zeta\left(\frac{2}{5}\right)=\infty, \end{array} \tag{2}\]
with \(\varepsilon\) taken to be the complex fifth root of unity \(e^{\frac{2i\pi}{5}}\).

For the equations connecting the Galois Hauptmoduln fixed in this way with \(J\), see (5) \Go{en-f-I-15}{p. 15}, (1) \Go{en-f-I-104}{p. 104}, (4) \Go{en-f-I-20}{p. 20}, and finally the bottom of \Go{en-f-I-105}{p. 105}. They are simply the equations of the regular solids, which, as we have said, now express our Galois problems of degree \(\mu\).

We use these equations to derive some approximate formulas that we will often need in later calculations. As we saw on \Go{en-f-I-587}{p. 587}, near \(\omega=i\infty\) a modular function of class \(n\) can be expanded in a series in ascending integral powers of \(r^{\frac{1}{n}}\). We want to find the first terms of these series expansions for each of our Hauptmoduln (1). We explain the procedure in detail for \(\lambda(\omega)\). At \(\omega=i\infty\), \(\lambda\) becomes infinite by (2), so (5) \Go{en-f-I-15}{p. 15} gives approximately \(J=\frac{4}{27}\lambda^2\). Now recall, on the other hand, formulas (2) \Go{en-f-I-127}{p. 127} and so on, which gave the following approximate values of \(g_2\), \(g_3\), \(\Delta\) at the point \(\omega\) in question:
\[g_2=\frac{1}{12}\left(\frac{2\pi}{\omega_2}\right)^4,\quad g_3=\frac{1}{216}\left(\frac{2\pi}{\omega_2}\right)^6,\quad \Delta=\left(\frac{2\pi}{\omega_2}\right)^{12} r. \tag{3}\]
From these derive the approximation we have already given several times:
\[J=\frac{g_2^3}{\Delta}=\frac{1}{12^3 r}. \tag{4}\]
For \(\lambda^2\) this at once gives \(\lambda^2=\frac{1}{2^8 r}\); we must still calculate \(\lambda\) \NFolio{I}{614}from it. But by our convention \(\lambda\) is real and negative on the imaginary \(\omega\)-axis, whereas \(r=e^{2\pi i\omega}\) is real and positive there. We therefore find\Fn{From now on, \(r^{\frac{1}{n}}\) will always mean the uniquely determined quantity \(e^{\frac{2\pi i\omega}{n}}\).}:
\[\lambda=-\frac{1}{16}r^{-\frac{1}{2}}. \tag{5}\]
In exactly the same way we find:
\[\xi=\frac{1}{3}r^{-\frac{1}{3}},\quad \mu=\frac{1}{2}r^{-\frac{1}{4}},\quad \zeta=r^{+\frac{1}{5}}. \tag{6}\]

From now on we call an (algebraic) modular function belonging to the principal congruence group of level \(n\) a \emph{congruence modulus of level \(n\).} The first thing to state, then, is the theorem: \emph{The congruence moduli of levels 2, 3, 4, and 5 are rational functions of \(\lambda\), \(\xi\), \(\mu\), and \(\zeta\), respectively, and likewise the congruence moduli of level one are rational functions of \(J\).} In particular, the moduli conjugate to any one of our Hauptmoduln can be expressed linearly in it. This gives us, as on \Go{en-f-I-603}{p. 603}, the task of expressing the finite groups \(G_6\), \(G_{12}\), \(G_{24}\), and \(G_{60}\) analytically by linear substitutions of our Galois Hauptmoduln. We again use \(\lambda(\omega)\) to show how to find these substitutions (by the way, quite familiar from “Ikos.”) with the means at our disposal here. To calculate first the substitution of \(\lambda\) corresponding to the modular substitution \(S\), we set:
\[\lambda(\omega+1)=\frac{a\lambda(\omega)+b}{c\lambda(\omega)+d}.\]
This equation holds independently of \(\omega\), so let us first put \(\omega=i\infty\), where by (2) we have \(\lambda(\omega+1)=\lambda(\omega)=\infty\) as the corresponding values. If these are also to satisfy the equation we have just set up, we must have \(c=0\) in it, leaving us with the simpler equation
\[\lambda(\omega+1)=a\lambda(\omega)+b.\]
Now put \(\omega=0\) here, and (2) immediately gives \(b=1\). Finally, the special value \(\omega=1\), together with \(\lambda(2)=\lambda(0)=0\), gives the value \(-1\) for \(a\). In much the same way, for the substitution \(T\) \NFolio{I}{615}we calculate \(\lambda\left(\frac{-1}{\omega}\right)\) as a linear function of \(\lambda(\omega)\), so that altogether we find\Fn{Of course, we could also have derived these substitutions from the triangle tessellation of the \(\lambda\)-plane, using the way we assigned it to the \(\omega\) half-plane.}:
\[\lambda(\omega+1)=1-\lambda(\omega),\quad \lambda\left(\frac{-1}{\omega}\right)=\frac{1}{\lambda(\omega)}. \tag{7}\]
These two substitutions, corresponding to \(S\) and \(T\), are, as we know, generators of \(G_6\), so the whole group could now be written down without difficulty. Exactly analogous considerations give the following generating substitutions for the other Galois Hauptmoduln:
\[\begin{aligned} \xi(\omega+1)&=\varrho^2\xi(\omega), & \xi\left(\frac{-1}{\omega}\right)&=\frac{\xi(\omega)+2}{\xi(\omega)-1}, \\ \mu(\omega+1)&=-i\mu(\omega), & \mu\left(\frac{-1}{\omega}\right)&=\frac{\mu(\omega)+1}{\mu(\omega)-1}, \\ \zeta(\omega+1)&=\varepsilon\zeta(\omega), & \zeta\left(\frac{-1}{\omega}\right)&=\frac{-(\varepsilon-\varepsilon^4)\zeta(\omega)+(\varepsilon^2-\varepsilon^3)}{(\varepsilon^2-\varepsilon^3)\zeta(\omega)+(\varepsilon-\varepsilon^4)}. \end{aligned} \tag{8}\]

The six \(\lambda\) substitutions arising from (7) and forming \(G_6\) are listed in “Ikos.” p. 44, and we reproduced them above on \Go{en-f-I-15}{p. 15}. The twelve substitutions of \(\xi\), fully worked out, are
\[\xi'=\varrho^i\xi,\quad \xi'=\varrho^i\cdot\frac{\xi+2\varrho^k}{\xi-\varrho^k},\quad (i, k=0, 1, 2).\]
We have had to give them here because it is only through the transformation given in (2) \Go{en-f-I-104}{p. 104} that they take the form of the tetrahedral substitutions given in “Ikos.” p. 43, formula (30b). Finally, \(G_{24}\) and \(G_{60}\), which arise for \(\mu\) and \(\zeta\) from the generators given in (8), already have the form in which “Ikos.” gives the octahedral and icosahedral groups in formulas (31a) and (32) p. 43.

\SecHead{\SecMark{1-3-4-s2}{§ 2. Introducing the modular forms belonging to the Galois Hauptmoduln}}{§ 2.}{Introducing the modular forms belonging to the Galois Hauptmoduln.}
We already indicated at the beginning of this chapter that a substantial part of our task here would be to consider the modular forms as well. How we are to introduce the modular forms belonging to the Galois Hauptmoduln is immediately clear by analogy with \Go{en-f-I-117}{p. 117} ff.: we will apply to \(\lambda(\omega)\) and the others \NFolio{I}{616}the same process of differentiation that was applied there to \(J(\omega)\)\Fn{It was the \Sp{editor} who worked out the arguments in the theory of forms given here and in the following sections.}. Let \(\tau(\omega)\) be any one of our four Hauptmoduln. Then, as we know, on applying any modular substitution of the first kind we have:
\[\tau\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\frac{a\tau(\omega)+b}{c\tau(\omega)+d}. \tag{1}\]
If \(\tau'\) denotes the derivative of \(\tau\) with respect to the argument written with it, differentiating (1) with respect to \(\omega\) gives:
\[\tau'\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)\cdot\frac{1}{(\gamma\omega+\delta)^2}=\frac{ad-bc}{(c\tau(\omega)+d)^2}\cdot\tau'(\omega).\]
Now take reciprocals on both sides, at the same time write \(\omega\) in terms of \(\omega_1\) and \(\omega_2\), and finally take the square root on both sides. This gives us:
\[\pm\sqrt{ad-bc}\cdot\frac{\gamma\omega_1+\delta\omega_2}{\sqrt{\tau'\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)}}=c\cdot\frac{\omega_2\tau(\omega)}{\sqrt{\tau'(\omega)}}+d\cdot\frac{\omega_2}{\sqrt{\tau'(\omega)}}. \tag{2}\]

To explain what it means to take the square root here, we return to the expression of \(J\) as a rational function of the Hauptmodul \(\tau\): \(J=r(\tau)\). Differentiation with respect to \(\omega\) gives
\[\frac{dJ}{d\omega}=\frac{dr}{d\tau}\cdot\frac{d\tau}{d\omega},\]
from which, using (3) \Go{en-f-I-118}{p. 118}, we calculate:
\[\frac{\omega_2}{\sqrt{\frac{d\tau}{d\omega}}}=\frac{\sqrt{\pi i\Delta}}{3g_2\sqrt{g_3}}\cdot\sqrt{\frac{dr}{d\tau}}. \tag{3}\]
On the right is \emph{an algebraic function of the two variables \(g_2\) and \(g_3\),} as you can see from the individual parts of the formula. \emph{So the left side of \((3)\) is also an algebraic function of \(g_2\) and \(g_3\).} Moreover, the radicand \(\frac{d\tau}{d\omega}\) is a single-valued function of \(\omega\). In any case, it can vanish or become infinite only at points \(\omega\) where the map from the \(\tau\)-plane onto the \(\omega\) half-plane ceases to be conformal. But we know that this happens only at the cusps where the fundamental polygon belonging to \(\tau(\omega)\) reaches the real \(\omega\)-axis, so the square root \(\sqrt{\tau'(\omega)}\) has branch points only at certain places on the real \(\omega\)-axis. Now our variables \(\omega_1\), \(\omega_2\) are allowed to vary only in such a way that \(\omega\) never enters the lower half-plane. This rules out from the start any circuit around one of the \NFolio{I}{617}branch points of \(\sqrt{\tau'(\omega)}\). We thus find: \emph{The algebraic function of \(g_2\) and \(g_3\) on the left of \((3)\) is a \Sp{single-valued} function of the two variables \(\omega_1\), \(\omega_2\) throughout the upper \(\omega\) half-plane.} This single-valued function \(\frac{\omega_2}{\sqrt{\tau'(\omega)}}\) is homogeneous of dimension one in \(\omega_1\), \(\omega_2\), and, as we will see in a moment, it remains unchanged under the homogeneous substitutions of a certain subgroup. It has, then, all the properties required of an \emph{elliptic modular form} on \Go{en-f-I-144}{p. 144}, a name we will accordingly use again from now on.

Now, following equation (2), we write:
\[\tau_1(\omega_1, \omega_2)=\frac{\varkappa\omega_2\tau(\omega)}{\sqrt{\frac{d\tau}{d\omega}}},\quad \tau_2(\omega_1, \omega_2)=\frac{\varkappa\omega_2}{\sqrt{\frac{d\tau}{d\omega}}}, \tag{4}\]
where \(\varkappa\) is a numerical constant to be chosen to suit each case. \emph{We have thus written \(\tau=\frac{\tau_1}{\tau_2}\), a quotient of two modular forms of dimension one, \(\tau_1\), \(\tau_2\).} Formulas (2) and (1) now give us at once:
\[\begin{aligned} \pm\sqrt{ad-bc}\cdot\tau_1(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)&=a\cdot\tau_1(\omega_1, \omega_2)+b\cdot\tau_2(\omega_1, \omega_2), \\ \pm\sqrt{ad-bc}\cdot\tau_2(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)&=c\cdot\tau_1(\omega_1, \omega_2)+d\cdot\tau_2(\omega_1, \omega_2). \end{aligned} \tag{5}\]
\emph{Under homogeneous modular substitutions, then, the forms \(\tau_1\), \(\tau_2\) undergo homogeneous binary substitutions of determinant \(1\), which give back the inhomogeneous substitutions \((1)\) directly.} Because of the two signs on the left of (5), each substitution (1) corresponds to a pair of substitutions (5) differing only in the signs of their coefficients. This corresponds exactly to the fact that the inhomogeneous substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) always gives rise to two homogeneous substitutions (cf. \Go{en-f-I-143}{p. 143}). \emph{The upper sign in \((5)\) goes with one, the lower sign with the other,} for indeed changing the signs of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) changes the signs of our modular forms themselves, since they are of dimension \emph{one}. \emph{All told, alongside the \(G_\mu\) of substitutions \((1)\) we get a homogeneous \(G_{2\mu}\) of substitutions \((5)\), so the modular forms \(\tau_1\), \(\tau_2\) belong to a homogeneous subgroup \(\Gamma_{2\mu}\) of index \(2\mu\).} We will examine below whether the homogeneous \(\Gamma_{2\mu}\) we get in this way are the homogeneous principal congruence groups of these levels defined on \Go{en-f-I-394}{p. 394}, or, if not, what form they take arithmetically.

\NFolio{I}{618}\SecHead{\SecMark{1-3-4-s3}{§ 3. Final specification of the modular forms λ₁, λ₂, and so on}}{§ 3.}{Final specification of the modular forms \(\lambda_1\), \(\lambda_2\), and so on.}
As we now work out the discussion of the preceding section in the particular cases, our first task is to choose a suitable value for the numerical constant \(\varkappa\) introduced in the definition of the modular forms in (4) \Go{en-1-3-4-s2}{§ 2}. With the calculations we are about to make in mind, we write:
\[\begin{aligned} \lambda_1&=-\frac{1+i}{\sqrt{2\pi}}\cdot\frac{\omega_2\lambda}{\sqrt{\frac{d\lambda}{d\omega}}}, & \lambda_2&=-\frac{1+i}{\sqrt{2\pi}}\cdot\frac{\omega_2}{\sqrt{\frac{d\lambda}{d\omega}}}, \\ \xi_1&=\frac{1-i}{2\sqrt{\pi}}\cdot\frac{\omega_2\xi}{\sqrt{\frac{d\xi}{d\omega}}}, & \xi_2&=\frac{1-i}{2\sqrt{\pi}}\cdot\frac{\omega_2}{\sqrt{\frac{d\xi}{d\omega}}}, \\ \mu_1&=\frac{1-i}{2\sqrt{2\pi}}\cdot\frac{\omega_2\mu}{\sqrt{\frac{d\mu}{d\omega}}}, & \mu_2&=\frac{1-i}{2\sqrt{2\pi}}\cdot\frac{\omega_2}{\sqrt{\frac{d\mu}{d\omega}}}, \\ \zeta_1&=\frac{1+i}{\sqrt{20\pi}}\cdot\frac{\omega_2\zeta}{\sqrt{\frac{d\zeta}{d\omega}}}, & \zeta_2&=\frac{1+i}{\sqrt{20\pi}}\cdot\frac{\omega_2}{\sqrt{\frac{d\zeta}{d\omega}}}, \end{aligned} \tag{1}\]
taking the square roots in the numerical factors always to be positive. But even then each of the roots \(\sqrt{\frac{d\lambda}{d\omega}}\), \(\sqrt{\frac{d\xi}{d\omega}}\), \(\cdots\) still offers a choice of two values. We must settle this in the usual way by fixing once and for all the signs of the values \(\sqrt{\frac{d\lambda}{d\omega}}\), \(\cdots\) at an arbitrary point \(\omega\) chosen in the upper half-plane. Only then do we have uniquely determined modular forms in (1). To do this we use (5) and (6) \Go{en-f-I-614}{p. 614} to calculate the approximate values of the moduli (1) as we approach the point \(\omega=i\infty\) of the initial triangle. In each of the four cases we are free to choose the sign one way or the other. Let us take the following approximations:
\[\begin{aligned} \lambda_1&=\frac{\omega_2}{4\pi}r^{-\frac{1}{4}}, & \lambda_2&=-\frac{4\omega_2}{\pi}r^{\frac{1}{4}}, \\ \xi_1&=\frac{\omega_2}{2\pi}r^{-\frac{1}{6}}, & \xi_2&=\frac{3\omega_2}{2\pi}r^{\frac{1}{6}} \end{aligned} \tag{2}\]
\NFolio{I}{619}\[\begin{aligned} \mu_1&=\frac{\omega_2}{2\pi}r^{-\frac{1}{8}}, & \mu_2&=\frac{\omega_2}{\pi}r^{\frac{1}{8}}, \\ \zeta_1&=\frac{\omega_2}{2\pi}r^{\frac{1}{10}}, & \zeta_2&=\frac{\omega_2}{2\pi}r^{-\frac{1}{10}}. \end{aligned} \tag{2}\]
\emph{This uniquely determines our modular forms \(\lambda_1\), \(\lambda_2\), \(\cdots\).}

The binary substitutions of our moduli were determined in the preceding section only up to a sign that remained open in the formulas. Now is the time to settle it. To do so we will determine once and for all, for our four systems of moduli, the binary substitutions corresponding to the homogeneous substitutions \(S\) and \(T\):
\[\begin{array}{lll} S: & \omega_1'=\omega_1+\omega_2, & \omega_2'=\omega_2, \\ T: & \omega_1'=-\omega_2, & \omega_2'=\omega_1.\end{array} \tag{3}\]
The remaining binary substitutions can then be generated from the ones we find, in the usual way. For the substitution \(S\), formulas (7) \Go{en-f-I-615}{p. 615} and (5) \Go{en-f-I-617}{p. 617} give us at any rate the following setup for \(\lambda_1\), \(\lambda_2\):
\[\pm i\lambda_1'=-\lambda_1+\lambda_2,\quad \pm i\lambda_2'=\lambda_2.\]
But (2) gives for \(\lambda_2\) at \(\omega=i\infty\) the value \(\lambda_2=-\frac{4\omega_2}{\pi}\cdot e^{\frac{\pi i\omega}{2}}\). Apply the homogeneous substitution \(S\) to this, that is, increase the value of \(\omega\) by 1 while keeping \(\omega_2\) unchanged, and the approximate value clearly picks up the factor \(i\): \(\lambda_2'=i\lambda_2\). The lower signs in what we have written are therefore the right ones, so the substitution \(S\) corresponds to the following substitution of \(\lambda_1\), \(\lambda_2\):
\[-i\lambda_1'=-\lambda_1+\lambda_2,\quad -i\lambda_2'=\lambda_2.\]
For \(T\), the formulas we have been using give in turn:
\[\pm i\lambda_1'=\lambda_2,\quad \pm i\lambda_2'=\lambda_1,\]
and to settle the sign here we proceed as follows. Combining the last formula with the one already found for \(S\), we calculate:
\[\begin{aligned} \lambda_1(\omega_1-\omega_2, \omega_1)&=\pm\lambda_1(\omega_1, \omega_2)\mp\lambda_2(\omega_1, \omega_2), \\ \lambda_2(\omega_1-\omega_2, \omega_1)&=\pm\lambda_1(\omega_1, \omega_2), \end{aligned}\]
with the upper signs corresponding to the upper signs in our setup for \(T\), and the lower signs to the lower. But now the modular substitution \(\omega_1'=\omega_1-\omega_2\), \(\omega_2'=\omega_1\) has period six. The same must hold for the corresponding \(\lambda\) substitution, since \(\lambda_1\), \(\lambda_2\) are of dimension one, and it is easy to check that this holds only for the upper signs in the last formula. Exactly the same considerations lead us \NFolio{I}{620}to the result in the other three cases almost as quickly, \emph{and in this way we find the following generators \(S\), \(T\) for the homogeneous groups \(G_{12}\), \(G_{24}\), \(G_{48}\), \(G_{120}\) we are considering:}
\[\lambda:\left\{\begin{aligned} S:&& -i\lambda_1'&=-\lambda_1+\lambda_2, & -i\lambda_2'&=\lambda_2, \\ T:&& i\lambda_1'&=\lambda_2, & i\lambda_2'&=\lambda_1, \end{aligned}\right. \tag{4}\]
\[\xi:\left\{\begin{aligned} S:&& \xi_1'&=-\varrho\xi_1, & \xi_2'&=-\varrho^2\xi_2, \\ T:&& -i\sqrt{3}\xi_1'&=\xi_1+2\xi_2, & -i\sqrt{3}\xi_2'&=\xi_1-\xi_2, \end{aligned}\right. \tag{5}\]
\[\mu:\left\{\begin{aligned} S:&& \frac{1-i}{\sqrt{2}}\mu_1'&=-i\mu_1, & \frac{1-i}{\sqrt{2}}\mu_2'&=\mu_2, \\ T:&& -i\sqrt{2}\mu_1'&=\mu_1+\mu_2, & -i\sqrt{2}\mu_2'&=\mu_1-\mu_2, \end{aligned}\right. \tag{6}\]
\[\zeta:\left\{\begin{aligned} S:&& \zeta_1'&=-\varepsilon^3\zeta_1, & \zeta_2'&=-\varepsilon^2\zeta_2, \\ T:&& \sqrt{5}\zeta_1'&=-(\varepsilon-\varepsilon^4)\zeta_1+(\varepsilon^2-\varepsilon^3)\zeta_2, \\ && \sqrt{5}\zeta_2'&=(\varepsilon^2-\varepsilon^3)\zeta_1+(\varepsilon-\varepsilon^4)\zeta_2. \end{aligned}\right. \tag{7}\]

\SecHead{\SecMark{1-3-4-s4}{§ 4. Relations between the modular forms λ₁, λ₂, etc. and g₂, g₃. The form problems}}{§ 4.}{Relations between the modular forms \(\lambda_1\), \(\lambda_2\), etc. and \(g_2\), \(g_3\). The form problems.}
Before we determine the homogeneous subgroups belonging to the modular forms \(\lambda_1\), \(\lambda_2\), etc., we will settle a few further questions that arise here. Our first task is to write out explicitly the relations connecting the modular forms of level one \(g_2\), \(g_3\) with our \(\lambda_1\), \(\lambda_2\), etc. We can then take these relations as the very definition of \(\lambda_1\), \(\lambda_2\), etc. as algebraic functions of \(g_2\), \(g_3\). Once again the calculations we need are essentially the same in all four cases, so it will suffice to give them in detail in the first case, that of \(\lambda_1\), \(\lambda_2\).

If we write the equation between \(\lambda\) and \(J\) using modular forms throughout, it reads:
\[\begin{aligned} g_2^3:27g_3^2:\Delta=4(\lambda_1^2-\lambda_1\lambda_2+\lambda_2^2)^3&:(2\lambda_1^3-3\lambda_1^2\lambda_2-3\lambda_1\lambda_2^2+2\lambda_2^3)^2 \\ &:27(\lambda_1\lambda_2(\lambda_1-\lambda_2))^2. \end{aligned}\]
We introduce a factor of proportionality \(\sigma\), which we allow to depend on \(\omega_1\), \(\omega_2\), and split this chain of ratios into the three equations:
\[\begin{aligned} 4(\lambda_1^2-\lambda_1\lambda_2+\lambda_2^2)^3&=g_2^3\cdot\sigma(\omega_1, \omega_2), \\ (2\lambda_1^3-3\lambda_1^2\lambda_2-3\lambda_1\lambda_2^2+2\lambda_2^3)^2&=27g_3^2\cdot\sigma(\omega_1, \omega_2), \\ 27(\lambda_1\lambda_2(\lambda_1-\lambda_2))^2&=\Delta\cdot\sigma(\omega_1, \omega_2). \end{aligned} \tag{1}\]
\NFolio{I}{621}Given the dimensions of the modular forms \(g_2\), \(g_3\), \(\Delta\) in \(\omega_1\), \(\omega_2\), we see from (1) that \(\sigma\) is a modular form of dimension 18. Thus \(\Delta^3\sigma^2\) is of dimension zero, that is, it is a modular function. From the last equation in (1) we at once find the expression:
\[\Delta^3\sigma^2=3^6\cdot\Delta\cdot(\lambda_1\cdot\lambda_2(\lambda_1-\lambda_2))^4.\]
Here \(\Delta\) is certainly a modular form of level one (cf. (6) \Go{en-f-I-118}{p. 118}), and from (4) \Go{en-f-I-620}{p. 620} it is easy to check that the other factor on the right of the last equation also remains unchanged under the operations \(S\) and \(T\). Thus \(\Delta^3\sigma^2\) is a modular function of level one and as such is rational in \(J\):
\[\Delta^3\sigma^2=3^6\cdot\Delta\cdot(\lambda_1\lambda_2(\lambda_1-\lambda_2))^4=R(J).\]

Now consider where in the initial triangle this modular function of level one can become infinite. At most this can happen at \(\omega=i\infty\), for at every other point of the initial triangle \(\Delta\), \(\lambda_1\), \(\lambda_2\) are each finite (cf. \Go{en-f-I-128}{p. 128}, 617)\Fn{We are assuming here that the homogeneous variables \(\omega_1\), \(\omega_2\) are restricted to finite values throughout.}. But at \(\omega=i\infty\), (3) \Go{en-f-I-613}{p. 613} and (2) \Go{en-f-I-618}{p. 618} give simply \(2^4\cdot 3^6\) for the value of our modular function. It does not become infinite anywhere in the initial triangle, then, and so by well-known theorems it is identically equal to a constant. And we have just found the value of this constant to be \(2^4\cdot 3^6\). It is now a simple matter to calculate
\[\sigma=\frac{108}{(\sqrt{\Delta})^3},\]
and from (1) we get the final formulas:
\[\lambda:\left\{\begin{aligned} \lambda_1^2-\lambda_1\lambda_2+\lambda_2^2&=\frac{3g_2}{\sqrt{\Delta}}, \\ 2\lambda_1^3-3\lambda_1^2\lambda_2-3\lambda_1\lambda_2^2+2\lambda_2^3&=\frac{54g_3}{\sqrt{\Delta\sqrt{\Delta}}}, \\ \lambda_1\lambda_2(\lambda_1-\lambda_2)&=-\frac{2}{\sqrt[4]{\Delta}}. \end{aligned}\right. \tag{2}\]

We have two remarks to make here. First, in going from equations (1) to (2) we have taken the cube root or the square root, as the case may be, on both sides of each equation. This brings out the remarkable fact, which we will pursue a little further in a moment, \emph{that \(\sqrt[4]{\Delta}\) is a single-valued modular form.} \NFolio{I}{622}But in any case \(\sqrt[4]{\Delta}\) is a \emph{definite} modular form only once we choose its value, say at \(\omega=i\infty\), from the four possibilities open to us. Accordingly, we write as the approximate value at \(\omega=i\infty\): \(\sqrt[4]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^3 r^{\frac{1}{4}}\), and for the cube root \(\sqrt[3]{\Delta}\) that we will consider in a moment, to which much the same remarks apply, we use \(\sqrt[3]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^4 r^{\frac{1}{3}}\). Only with this understanding are formulas (2) and the relations we are about to give in (3) and (4) correct. --- A second remark concerns the numerical factors on the right of (2). Their values clearly depend on how we chose the numerical factors \(\varkappa\) (formula (4), \Go{en-f-I-617}{p. 617}) that we included in the definition of our modular forms \(\lambda_1\), \(\lambda_2\). In fact, we fixed \(\varkappa\) above so that the three coefficients on the right of (2) would be as small as possible but all integral; and for the other modular forms \(\xi_1\), \(\xi_2\), and so on, we chose the numerical factors on the same principle, with an eye to the relations (3) and so on below.

After discussing the first case in detail, for the three remaining cases it will suffice simply to list the relations corresponding to equations (2). We find:
\[\xi:\left\{\begin{aligned} \xi_1^4+8\xi_1\xi_2^3&=\frac{12g_2}{(\sqrt[3]{\Delta})^2}, \\ \xi_1^6-20\xi_1^3\xi_2^3-8\xi_2^6&=\frac{216g_3}{\Delta}, \\ \xi_1^3\xi_2-\xi_2^4&=\frac{3}{\sqrt[3]{\Delta}}, \end{aligned}\right. \tag{3}\]
\[\mu:\left\{\begin{aligned} \mu_1^8+14\mu_1^4\mu_2^4+\mu_2^8&=\frac{12g_2}{\Delta}, \\ \mu_1^{12}-33\mu_1^8\mu_2^4-33\mu_1^4\mu_2^8+\mu_2^{12}&=\frac{216g_3}{\Delta\sqrt{\Delta}}, \\ \mu_1\mu_2(\mu_1^4-\mu_2^4)&=\frac{2}{\sqrt{\Delta}}, \end{aligned}\right. \tag{4}\]
\[\zeta:\left\{\begin{aligned} -(\zeta_1^{20}+\zeta_2^{20})+228(\zeta_1^{15}\zeta_2^5-\zeta_1^5\zeta_2^{15})-494\zeta_1^{10}\zeta_2^{10}&=-\frac{12g_2}{\Delta^2}, \\ (\zeta_1^{30}+\zeta_2^{30})+522(\zeta_1^{25}\zeta_2^5-\zeta_1^5\zeta_2^{25})-10005(\zeta_1^{20}\zeta_2^{10}+\zeta_1^{10}\zeta_2^{20})&=\frac{216g_3}{\Delta^3}, \\ \zeta_1\zeta_2(\zeta_1^{10}+11\zeta_1^5\zeta_2^5-\zeta_2^{10})&=-\frac{1}{\Delta}. \end{aligned}\right. \tag{5}\]

\NFolio{I}{623}Just as the relations between \(J\) and \(\lambda\) and so on let us define the Galois problems of degrees 6, 12, 24, and 60 corresponding to the four principal congruence groups in question, we can now take the four corresponding \emph{form problems}\Fn{Cf. “Ikos.” p. 63 ff.} to be formulated by the four systems of equations (2) through (5). Here \(g_2\), \(g_3\) are given arbitrary numerical values, while \(\sqrt[3]{\Delta}\) and \(\sqrt[4]{\Delta}\) must be chosen subject to the relation \(\Delta=g_2^3-27g_3^2\). We seek the corresponding systems of values \(\lambda_1\), \(\lambda_2\) or \(\xi_1\), \(\xi_2\), and so on. It will be clear at once what we mean when we say \emph{that we have Galois form problems of degrees \(12\), \(24\), \(48\), and \(120\), whose groups are given by the homogeneous \(G_{12}\), \(G_{24}\), \(G_{48}\), and \(G_{120}\).}

For any further discussion of these problems and of the form of relations (2) and the rest, we refer to the relevant passages in Vorlesungen über das Ikosaeder.

\SecHead{\SecMark{1-3-4-s5}{§ 5. The single-valued modular forms √[3]Δ, √[4]Δ, and √[12]Δ}}{§ 5.}{The single-valued modular forms \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\), and \(\sqrt[12]{\Delta}\).}
As we have already indicated, some particularly important consequences follow from the third relation in each of (2) and (3) of the preceding section. From these we get:
\[\sqrt[3]{\Delta}=\frac{3}{\xi_1^3\xi_2-\xi_2^4},\quad \sqrt[4]{\Delta}=-\frac{2}{\lambda_1\lambda_2(\lambda_1-\lambda_2)}, \tag{1}\]
and by dividing:
\[\sqrt[12]{\Delta}=-\frac{3\lambda_1\lambda_2(\lambda_1-\lambda_2)}{2\xi_2(\xi_1^3-\xi_2^3)}. \tag{2}\]
This gives us the remarkable theorem: \emph{The twelfth root of the discriminant \(\Delta\), which, incidentally, is fixed once and for all here by requiring that at \(\omega=i\infty\) the approximation}
\[\sqrt[12]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)r^{\frac{1}{12}}\]
\emph{holds, is a single-valued elliptic modular form; and the same is then true at once of \(\sqrt[3]{\Delta}\) and \(\sqrt[4]{\Delta}\).}

Under homogeneous modular substitutions the modular forms we have just found can change at most by a multiplicative twelfth, third, or fourth root of unity. Let us first find out in this respect how they behave under the homogeneous operations \(S\) and \(T\). From the expressions (1) and (2) \NFolio{I}{624}and formulas (4) and (5) \Go{en-f-I-620}{p. 620}, a straightforward calculation gives the following results:
\[\sqrt[3]{\Delta}(\omega_1+\omega_2, \omega_2)=\varrho\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2),\quad \sqrt[3]{\Delta}(-\omega_2, \omega_1)=\sqrt[3]{\Delta}(\omega_1, \omega_2), \tag{3}\]
\[\sqrt[4]{\Delta}(\omega_1+\omega_2, \omega_2)=i\cdot\sqrt[4]{\Delta}(\omega_1, \omega_2),\quad \sqrt[4]{\Delta}(-\omega_2, \omega_1)=i\cdot\sqrt[4]{\Delta}(\omega_1, \omega_2). \tag{4}\]
Dividing these gives in turn:
\[\begin{aligned} \sqrt[12]{\Delta}(\omega_1+\omega_2, \omega_2)&=e^{\frac{\pi i}{6}}\cdot\sqrt[12]{\Delta}(\omega_1, \omega_2), \\ \sqrt[12]{\Delta}(-\omega_2, \omega_1)&=-i\cdot\sqrt[12]{\Delta}(\omega_1, \omega_2). \end{aligned} \tag{5}\]
In particular, applying \(T\) twice gives:
\[\begin{gathered} \sqrt[3]{\Delta}(-\omega_1, -\omega_2)=\sqrt[3]{\Delta}(\omega_1, \omega_2),\quad \sqrt[4]{\Delta}(-\omega_1, -\omega_2)=-\sqrt[4]{\Delta}(\omega_1, \omega_2), \\ \sqrt[12]{\Delta}(-\omega_1, -\omega_2)=-\sqrt[12]{\Delta}(\omega_1, \omega_2). \end{gathered}\]
This result agrees with the fact \emph{that \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\), and \(\sqrt[12]{\Delta}\) are modular forms of dimensions \((-4)\), \((-3)\), and \((-1)\), respectively,} as the dimension \((-12)\) of \(\Delta\) itself tells us from the outset.

Before we discuss the general expression for the root of unity by which each of our three modular forms changes under an arbitrary modular substitution, let us set down the homogeneous subgroups belonging to \(\sqrt[3]{\Delta}\) and \(\sqrt[4]{\Delta}\); this will give us at the same time the homogeneous group belonging to \(\sqrt[12]{\Delta}\). Clearly \(\sqrt[3]{\Delta}\) belongs to a \(\Gamma_3\) of index three, and \(\sqrt[4]{\Delta}\) to a homogeneous \(\Gamma_4\). Now note that whenever either of these subgroups contains a substitution \(v\), it also contains every substitution \(V^{-1}vV\), where \(V\) is an arbitrary modular substitution. This follows readily from the fact that applying \(V\) to our moduli merely multiplies them by a factor independent of \(\omega\). Let us record, then: \emph{The two homogeneous groups \(\Gamma_3\) and \(\Gamma_4\) belonging to \(\sqrt[3]{\Delta}\) and \(\sqrt[4]{\Delta}\) are normal subgroups.} By the first equations in (3) and (4), \(\Gamma_3\) contains the operation \(S^3\) and \(\Gamma_4\) the operation \(S^4\). Thus \(\Gamma_3\) also contains every operation conjugate to \(S^3\), just as \(\Gamma_4\) contains every operation conjugate to \(S^4\). From our earlier theorems it follows at once that \(\Gamma_3\) contains the homogeneous principal congruence group of level three, and \(\Gamma_4\) its counterpart of level four. We can also put it this way: \emph{The forms \(\sqrt[3]{\Delta}\) and \(\sqrt[4]{\Delta}\) are congruence moduli of levels three and four, respectively, and for that very reason \(\sqrt[12]{\Delta}\) is a congruence modulus of level twelve.}

To finish determining \(\Gamma_3\) and \(\Gamma_4\), note that \NFolio{I}{625}the homogeneous operation \(T^2\) belongs to \(\Gamma_3\) but not to \(\Gamma_4\). It follows in the usual way that \(\Gamma_3\) has an associated normal inhomogeneous \(\Gamma_3\), while \(\Gamma_4\) has an associated normal inhomogeneous \(\Gamma_2\). Now, when this inhomogeneous \(\Gamma_3\) of level three is reduced modulo 3, it must give a normal \(G_4\) inside the \(G_{12}\) of tetrahedral type that we are considering. Similarly, the inhomogeneous \(\Gamma_2\) will give a normal \(G_{12}\) inside the inhomogeneous \(G_{24}\) of level four and octahedral type. But that \(G_{12}\) has only one normal \(G_4\), namely its four-group, which consists of the identity together with the operations of period two of \(G_{12}\); and \(G_{24}\) has only one normal \(G_{12}\), namely its tetrahedral group. Now recall that in the \(G_{12}\) of substitutions incongruent modulo 3, the operations of period two are characterized by \(\alpha+\delta\equiv 0, \Mod{3}\). It follows, first: \emph{The modular form \(\sqrt[3]{\Delta}\) remains unchanged under all homogeneous modular substitutions congruent modulo \(3\) to one of the following eight types:}
\[\begin{array}{llll} \begin{pmatrix} +1, & 0 \\ 0, & +1 \end{pmatrix}, & \begin{pmatrix} 0, & -1 \\ +1, & 0 \end{pmatrix}, & \begin{pmatrix} +1, & +1 \\ +1, & +2 \end{pmatrix}, & \begin{pmatrix} +2, & +1 \\ +1, & +1 \end{pmatrix}, \\ \begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}, & \begin{pmatrix} 0, & +1 \\ -1, & 0 \end{pmatrix}, & \begin{pmatrix} -1, & -1 \\ -1, & -2 \end{pmatrix}, & \begin{pmatrix} -2, & -1 \\ -1, & -1 \end{pmatrix},\end{array} \tag{6}\]
\emph{and only under these} (which, by the way, can also be derived easily by using formulas (3) directly). For \(\sqrt[4]{\Delta}\) we first characterize the normal \(\Gamma_2\) just mentioned, which, as we can see at once, belongs to the single-valued modular form \(\sqrt{\Delta}\)\Fn{With its help we can form the modular function \(\frac{g_3}{\sqrt{\Delta}}\).}. This inhomogeneous \(\Gamma_2\) reduces modulo 4 to the twelve types:
\[\begin{array}{llll} \begin{pmatrix} +1, & 0 \\ 0, & +1 \end{pmatrix}, & \begin{pmatrix} -1, & +2 \\ 0, & -1 \end{pmatrix}, & \begin{pmatrix} -1, & 0 \\ +2, & -1 \end{pmatrix}, & \begin{pmatrix} +1, & +2 \\ +2, & +5 \end{pmatrix}, \\ \begin{pmatrix} -1, & -1 \\ +1, & 0 \end{pmatrix}, & \begin{pmatrix} +1, & +3 \\ -1, & -2 \end{pmatrix}, & \begin{pmatrix} +3, & +1 \\ -1, & 0 \end{pmatrix}, & \begin{pmatrix} -3, & -7 \\ +1, & +2 \end{pmatrix}, \\ \begin{pmatrix} 0, & +1 \\ -1, & -1 \end{pmatrix}, & \begin{pmatrix} 0, & -1 \\ +1, & +3 \end{pmatrix}, & \begin{pmatrix} -2, & -1 \\ +3, & +1 \end{pmatrix}, & \begin{pmatrix} +2, & +5 \\ -3, & -7 \end{pmatrix}. \end{array} \tag{7}\]
Indeed, taken inhomogeneously, these twelve substitutions form, modulo 4, a subgroup \(G_{12}\) within \(G_{24}\), and we \NFolio{I}{626}readily recognize the tetrahedral type of this \(G_{12}\), since it is generated by its two substitutions
\[V_3\equiv\begin{pmatrix} -1, & -1 \\ 1, & 0 \end{pmatrix},\quad V_2\equiv\begin{pmatrix} -1, & 2 \\ 0, & -1 \end{pmatrix},\quad \Mod{4},\]
which satisfy the conditions
\[V_3^3\equiv 1,\quad V_2^2\equiv 1,\quad (V_3V_2)^3\equiv 1.\tag{8}\]
But note now that \(V_3\) and \(V_2\), taken as homogeneous substitutions with the signs chosen here for their coefficients, still satisfy the very same conditions (8), and so generate a homogeneous tetrahedral group \(G_{12}\). This last \(G_{12}\) then comprises exactly the twelve types (7) modulo 4 when we take them as homogeneous substitutions with the signs chosen for their coefficients, as a quick calculation shows\Fn{Thus the inhomogeneous \(G_{12}\) of tetrahedral type contained in \(G_{24}\) has an associated \(G_{24}\) inside the homogeneous \(G_{48}\). Within this latter group, in turn, we can single out a homogeneous \(G_{12}\); this \(G_{12}\) is holohedrically isomorphic to the original inhomogeneous \(G_{12}\). This was already discussed in a note on p. 393.}. The homogeneous \(G_{12}\) we have found now leads to the subgroup \(\Gamma_4\) belonging to \(\sqrt[4]{\Delta}\), because \(\sqrt[4]{\Delta}\) does not change under the homogeneous operations denoted here by \(V_3\) and \(V_2\). Indeed, \(\sqrt[4]{\Delta}\) cannot change under the operation \(V_3\) of period \emph{three}, since in general applying a modular substitution multiplies it by a \emph{fourth} root of unity. And \(V_2\equiv S^2T^2\), so by (4) \(\sqrt[4]{\Delta}\) does not change under \(V_2\) either. Thus we have the theorem: \emph{The \(\Gamma_4\) belonging to \(\sqrt[4]{\Delta}\) is the normal homogeneous congruence group of level four that reduces modulo \(4\) to the twelve operations \((7)\)}\Fn{Mr. Hurwitz was the first to determine the groups \(\Gamma_3\), \(\Gamma_4\), in the paper already cited on \Go{en-f-I-118}{p. 118}, in vol. 18 of Math. Ann. p. 563 ff.}.

To determine in general the roots of unity that \(\sqrt[3]{\Delta}\) and \(\sqrt[4]{\Delta}\) acquire under arbitrary modular substitutions, we set:
\[\sqrt[3]{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=\varrho^A\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2),\tag{9}\]
and determine the integer denoted by \(A\), which depends uniquely on \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), as follows. First suppose \(\alpha\equiv\pm 1\Mod{3}\). We apply \(S^{-\alpha\beta}\) to \(\omega_1\) and \(\omega_2\) in (9) and, in the result given by (3), reduce the coefficients on the left modulo 3 where appropriate. We are free to do this for the congruence modulus of level three \(\sqrt[3]{\Delta}\). It follows: \NFolio{I}{627}\[\sqrt[3]{\Delta}(\alpha\omega_1, \gamma\omega_1+\alpha\omega_2)=\varrho^{A-\alpha\beta}\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2).\]
Applying \(T\) then gives:
\[\sqrt[3]{\Delta}(-\alpha\omega_2, \alpha\omega_1-\gamma\omega_2)=\varrho^{A-\alpha\beta}\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2),\]
and if we now apply \(S^{\alpha\gamma}\) and then \(T\) once more, we get:
\[\sqrt[3]{\Delta}(\omega_1, \omega_2)=\varrho^{A-\alpha\beta+\alpha\gamma}\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2).\]
We conclude that for \(\alpha\equiv\pm 1, \Mod{3}\) the number \(A\) is given by
\[A\equiv\alpha\beta-\alpha\gamma, \Mod{3}.\tag{10}\]
For \(\alpha\equiv 0, \Mod{3}\) we again set:
\[\sqrt[3]{\Delta}(\beta\omega_2, \gamma\omega_1+\delta\omega_2)=\varrho^A\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2).\]
Here, applying \(S^{-\gamma\delta}\) and \(T\) gives, much as before:
\[A\equiv\gamma\delta, \Mod{3}. \tag{11}\]
The congruences (10) and (11) can now be combined into the general expression for \(A\):
\[A\equiv\alpha^2(\alpha\beta-\alpha\gamma)+(1-\alpha^2)\gamma\delta, \Mod{3}, \tag{12}\]
which we can readily put in the form:
\[A\equiv\alpha\beta-\alpha\gamma+\gamma\delta-\alpha^2\gamma\delta\equiv(\alpha^2+\gamma^2)(\alpha\beta+\gamma\delta). \tag{13}\]
\emph{So the third root of unity that appears when we transform \(\sqrt[3]{\Delta}\) is given in general by:}
\[\sqrt[3]{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=\varrho^{(\alpha^2+\gamma^2)(\alpha\beta+\gamma\delta)}\cdot\sqrt[3]{\Delta}(\omega_1, \omega_2). \tag{14}\]

For the modulus of level four \(\sqrt[4]{\Delta}\) we follow exactly the same procedure, setting
\[\sqrt[4]{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=i^B\cdot\sqrt[4]{\Delta}(\omega_1, \omega_2)\]
and once again applying substitutions \(S\) and \(T\) in a suitable order. Rather than go through the calculation explicitly again, we give its result at once. We find:
\[B\equiv\gamma(1-\alpha^2)(\alpha+\delta+1)+\alpha^2(1-\alpha+\alpha\beta-\alpha\gamma), \Mod{4}. \tag{15}\]
\emph{Thus the behavior of the fourth root \(\sqrt[4]{\Delta}\) of the discriminant under modular substitutions is given by:}
\[\sqrt[4]{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=i^{\gamma(1-\alpha^2)(\alpha+\delta+1)+\alpha^2(1-\alpha+\alpha\beta-\alpha\gamma)}\cdot\sqrt[4]{\Delta}(\omega_1, \omega_2). \tag{16}\]
It is easy to deduce further that
\[\sqrt{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=(-1)^{\alpha\beta+\beta\gamma+\gamma\delta}\cdot\sqrt{\Delta}(\omega_1, \omega_2),\tag{17}\]
\NFolio{I}{628}and by suitably combining (14) and (16) we find the corresponding behavior of the single-valued modular form \(\sqrt[12]{\Delta}\).\Fn{Mr. Hurwitz was the first to determine, by the method used here, the roots of unity that appear for \(\sqrt[3]{\Delta}\) and \(\sqrt[4]{\Delta}\), l. c. p. 564 ff. In the theory of the linear transformation of theta functions, \(\sqrt[8]{\Delta}\), and with it \(\sqrt[24]{\Delta}\), also plays an important role. The behavior of the latter had already been investigated in detail by Mr. Dedekind, whose function \(\eta\) is nothing but \(\sqrt{\frac{\omega_2}{2\pi}}\sqrt[24]{\Delta}\). In addition to the work already cited on \Go{en-f-I-142}{p. 142}, see the \emph{“Erläuterungen zu den Riemann'schen Fragmenten über die Grenzfälle der elliptischen Modulfunctionen”} in Riemann's Werke (Leipzig 1876) p. 438. More recent studies of \(\sqrt[24]{\Delta}\) were carried out by Mr. Th. Molien (cf. his note: \emph{Über gewisse in der Theorie der elliptischen Functionen auftretende Einheitswurzeln,} Berichte des Kgl. Sächs. Gesellsch. d. W. zu Leipzig, 1885), likewise by Mr. Kiepert (in the course of his paper: \emph{Über Teilung und Transformation der elliptischen Functionen,} Math. Ann. vol. 26 (1885)), and finally, following Dedekind, by Mr. H. Weber in his paper, \emph{Zur Theorie der elliptischen Functionen,} Acta Mathematica vol. 6 p. 329 ff. (1885). We must leave \(\sqrt[24]{\Delta}\) out of the text, for it is of dimension \(\left(-\frac{1}{2}\right)\) in \(\omega_1\), \(\omega_2\), and so is no longer a single-valued modular form in the sense we have fixed.}

\SecHead{\SecMark{1-3-4-s6}{§ 6. Determining the homogeneous subgroups belonging to the modular forms λ₁, λ₂, etc}}{§ 6.}{Determining the homogeneous subgroups belonging to the modular forms \(\lambda_1\), \(\lambda_2\), etc\Fn{The work presented in this section was carried out only recently by the \Sp{editor}.}.}
The results we have since found for the roots of the discriminant now make it easy to determine the homogeneous subgroups belonging to the modular forms introduced in \Go{en-1-3-4-s3}{§ 3}, \Go{en-f-I-618}{p. 618}. Let us begin at once with \(\lambda_1\), \(\lambda_2\) and combine these moduli with \(\sqrt[4]{\Delta}\) to form the two new moduli:
\[\lambda_3=\frac{\lambda_1}{\sqrt[4]{\Delta}},\quad \lambda_4=\frac{\lambda_2}{\sqrt[4]{\Delta}}. \tag{1}\]
By (4) \Go{en-f-I-620}{p. 620} and (4) \Go{en-f-I-624}{p. 624}, they behave as follows under \(S\) and \(T\):
\[\begin{array}{lll} S: & \lambda_3'=-\lambda_3+\lambda_4, & \lambda_4'=\lambda_4, \\ T: & \lambda_3'=-\lambda_4, & \lambda_4'=-\lambda_3.\end{array} \tag{2}\]
Now, since each of our systems of moduli always transforms linearly into itself under the modular substitutions, let us first draw the general conclusion: \emph{The full set of homogeneous} \NFolio{I}{629}\emph{modular substitutions that leave a given one of our systems of moduli unchanged forms a normal subgroup of the homogeneous modular group.} But we see at once that \(\lambda_3\), \(\lambda_4\) remain unchanged under \(S^2\) and hence also under all substitutions conjugate to \(S^2\). These operations generate the homogeneous principal congruence group of level two, \emph{and so \(\lambda_3\) and \(\lambda_4\) are modular forms of level two.} On the other hand, we have already recognized \(\sqrt[4]{\Delta}\) as a congruence modulus of level four, \emph{so \(\lambda_1\) and \(\lambda_2\) are modular forms of level four along with it}, and by (1) they will behave like \(\sqrt[4]{\Delta}\) under a substitution congruent to the identity modulo 2. Thus by (16) \Go{en-f-I-627}{p. 627} we have, for a substitution of this kind,
\[\lambda_1(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=(-1)^{\frac{1-\alpha+\beta-\gamma}{2}}\cdot\lambda_1(\omega_1, \omega_2),\]
and similarly for \(\lambda_2\). In view of the subgroup of \(\sqrt[4]{\Delta}\) characterized in (7) \Go{en-f-I-625}{p. 625}, we can now conclude at once: \emph{The normal homogeneous congruence group belonging to the modular forms \(\lambda_1\), \(\lambda_2\) of level four comprises all homogeneous substitutions congruent mod. \(4\) to one of the four types:}
\[\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} -1, & 2 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & 0 \\ 2, & -1 \end{pmatrix},\quad \begin{pmatrix} 1, & 2 \\ 2, & 5 \end{pmatrix}.\tag{3}\]

Now, while the \(G_6\) arising from \(\lambda_3\), \(\lambda_4\) has exactly the structure of the inhomogeneous dihedral group (\(n=3\)), we will call the homogeneous \(G_{12}\) of the forms \(\lambda_1\), \(\lambda_2\) arising from (4) \Go{en-f-I-620}{p. 620} a homogeneous dihedral group (\(n=3\)), since it is hemihedrically isomorphic to the \(G_6\)\Fn{Here we must allow from the outset for the possibility that an inhomogeneous \(G_6\) of the uniquely determined dihedral type can be extended to homogeneous \(G_{12}\) in several essentially different ways, that is, that several distinct structures may be possible for a homogeneous dihedral group \(G_{12}\). The same remark applies to the other groups of the regular solids.}. This homogeneous \(G_{12}\), as is easy to show, contains a cyclic \(G_6\) and three cyclic \(G_4\) as subgroups. For completeness, let us also calculate the relations between \(\lambda_3\) and \(\lambda_4\) on the one hand and \(g_2\), \(g_3\) on the other. From (2) \Go{en-f-I-621}{p. 621} we find at once for \(\lambda_3\), \(\lambda_4\):
\[\left\{\begin{aligned} \lambda_3^2-\lambda_3\lambda_4+\lambda_4^2&=\frac{3g_2}{\Delta}, \\ 2\lambda_3^3-3\lambda_3^2\lambda_4-3\lambda_3\lambda_4^2+2\lambda_4^3&=\frac{54g_3}{\Delta\sqrt{\Delta}}, \\ -\lambda_3\lambda_4(\lambda_3-\lambda_4)&=\frac{2}{\Delta}. \text{ --- }\end{aligned}\right. \tag{4}\]

\NFolio{I}{630}In just the same way, alongside the system \(\xi_1\), \(\xi_2\) we now define the two further modular forms of dimension \((-1)\):
\[\xi_3=\xi_1\sqrt[6]{\Delta},\quad \xi_4=\xi_2\sqrt[6]{\Delta}. \tag{5}\]
Under the homogeneous substitutions \(S\) and \(T\) these forms undergo the changes:
\[\begin{aligned} S:&& \xi_3'&=\xi_3, & \xi_4'&=\varrho\xi_4, \\ T:&& i\sqrt{3}\xi_3'&=\xi_3+2\xi_4, & i\sqrt{3}\xi_4'&=\xi_3-\xi_4. \end{aligned} \tag{6}\]
Thus \(\xi_3\), \(\xi_4\) are invariant under \(S^3\) and consequently turn out to be moduli of level \emph{three}. But since \(\xi_3\), \(\xi_4\) are of odd dimension in \(\omega_1\), \(\omega_2\), they change sign under \(T^2\), \emph{and from \((6)\) there arises a homogeneous tetrahedral group \(G_{24}\), which clearly gives us directly the finite \(G_{24}\) belonging to the homogeneous principal congruence group of level three.} Let us also record at once, for \(\xi_3\), \(\xi_4\), the equations corresponding to the relations (4):
\[\left\{\begin{aligned} \xi_3^4+8\xi_3\xi_4^3&=12g_2, \\ \xi_3^6-20\xi_3^3\xi_4^3-8\xi_4^6&=216g_3, \\ \xi_3^3\xi_4-\xi_4^4&=3\sqrt[3]{\Delta}. \end{aligned}\right. \tag{7}\]

What is especially interesting now is that the operations (5) \Go{en-f-I-620}{p. 620} also give rise to a homogeneous group of 24 operations on \(\xi_1\), \(\xi_2\), and that these agree, taken as a whole, with the substitutions of \(\xi_3\), \(\xi_4\) just considered. \emph{The \(G_{24}\) of \(\xi_1\), \(\xi_2\) thus has the homogeneous tetrahedral type we have just found. The forms \(\xi_1\), \(\xi_2\), however, like \(\sqrt[6]{\Delta}\), are congruence moduli of level six;} they therefore belong to a normal homogeneous \(\Gamma_{24}\) of level six, whose corresponding finite \(G_{24}\) has the same structure as the homogeneous \(G_{24}\) belonging to the principal congruence group \(\Gamma_{24}\) of level three. To determine that \(\Gamma_{24}\) of level 6, let us first write down the inhomogeneous substitutions that are distinct mod. 6 and congruent to 1 mod. 3:
\[\begin{pmatrix} 1, & 3 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 3, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 3 \\ 3, & 4 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ 3, & -5 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ -3, & 4 \end{pmatrix}.\]
Of the corresponding twelve homogeneous substitutions, half will change the signs of \(\xi_1\), \(\xi_2\) and half will leave them unchanged; the latter six will characterize our \(\Gamma_{24}\) mod. 6. Now, if we keep the \NFolio{I}{631}signs chosen for their coefficients, the six substitutions just written each leave \(\xi_3\), \(\xi_4\), \(\sqrt[3]{\Delta}\) unchanged, whereas by (17) \Go{en-f-I-627}{p. 627} \(\sqrt{\Delta}\) changes sign under the first, second, and last substitutions but remains unchanged under the other three. Taking account of the odd dimension of \(\xi_3\), \(\xi_4\), we readily conclude: \emph{The homogeneous \(\Gamma_{24}\) of level six belonging to \(\xi_1\), \(\xi_2\) comprises all homogeneous modular substitutions congruent modulo \(6\) to one of the following types:}
\[\begin{pmatrix} -1, & 3 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & 0 \\ 3, & -1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 3 \\ 3, & 4 \end{pmatrix},\quad \begin{pmatrix} -2, & 3 \\ 3, & -5 \end{pmatrix},\quad \begin{pmatrix} 2, & -3 \\ 3, & -4 \end{pmatrix}.\tag{8}\]
That these six types actually form, modulo 6, a normal \(G_6\) in the homogeneous \(G_{144}\) can of course also be proved directly. —

Let us put off \(\mu_1\), \(\mu_2\) for now and take \(\zeta_1\), \(\zeta_2\) first, since exactly the same reasoning applies here, step by step, as it did just now to \(\xi_1\), \(\xi_2\). We write:
\[\zeta_3=\zeta_1\sqrt{\Delta},\quad \zeta_4=\zeta_2\sqrt{\Delta}. \tag{9}\]
By (7) \Go{en-f-I-620}{p. 620} and (17) \Go{en-f-I-627}{p. 627}, these modular forms undergo the following changes under \(S\) and \(T\):
\[\begin{aligned} S:&& \zeta_3'&=\varepsilon^3\zeta_3, & \zeta_4'&=\varepsilon^2\zeta_4, \\ T:&& \sqrt{5}\zeta_3'&=(\varepsilon-\varepsilon^4)\zeta_3-(\varepsilon^2-\varepsilon^3)\zeta_4, & \sqrt{5}\zeta_4'&=-(\varepsilon^2-\varepsilon^3)\zeta_3-(\varepsilon-\varepsilon^4)\zeta_4. \end{aligned} \tag{10}\]
\emph{The operation \(S^5\) leaves \(\zeta_3\), \(\zeta_4\) unchanged, so in them we have modular forms of level five and, incidentally, of dimension \((-5)\).} The homogeneous icosahedral group arising from (10) thus gives us the homogeneous \(G_{120}\) belonging to the principal congruence group of level five. The relations of \(\zeta_3\), \(\zeta_4\) to \(g_2\), \(g_3\) are:
\[\left\{\begin{aligned} H(\zeta_3, \zeta_4)&=-12g_2\Delta^8, \\ T(\zeta_3, \zeta_4)&=216g_3\Delta^{12}, \\ f(\zeta_3, \zeta_4)&=-\Delta^5, \end{aligned}\right. \tag{11}\]
where \(H\), \(T\), \(f\) are the well-known icosahedral forms.

On the other hand, (7) \Go{en-f-I-620}{p. 620} gives rise to a \(G_{120}\) whose substitutions, taken as a whole, again agree exactly with those of \(\zeta_3\), \(\zeta_4\). \emph{But \(\zeta_1\), \(\zeta_2\) are modular forms of level ten and as such belong to a normal homogeneous \(\Gamma_{120}\) of this level. Its corresponding \(G_{120}\), as we see, has the same structure as the \(G_{120}\) belonging to the homogeneous principal congruence group of level five. The \(\Gamma_{120}\) of level ten in question reduces mod. \(10\) to the six substitutions:}
\[\begin{pmatrix} -1, & 5 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & 0 \\ 5, & -1 \end{pmatrix},\quad \begin{pmatrix} -6, & 5 \\ 5, & -6 \end{pmatrix},\quad \begin{pmatrix} 1, & 5 \\ 5, & 6 \end{pmatrix},\quad \begin{pmatrix} 6, & 5 \\ 5, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}. \text{ --- }\tag{12}\]

\NFolio{I}{632}The one remaining system of moduli, \(\mu_1\), \(\mu_2\), stands apart. Here we can see, to begin with, the realization of the possibilities we envisaged for the homogeneous dihedral group in the footnote on \Go{en-f-I-629}{p. 629}. As we will see in more detail in a moment, formulas (6) \Go{en-f-I-620}{p. 620} give rise to a homogeneous \(G_{48}\) that we will have to call a homogeneous octahedral group. We stress in particular that the cyclic \(G_4\) of the inhomogeneous octahedral group correspond in this homogeneous \(G_{48}\) to \emph{cyclic} \(G_8\), as we can read off at once from the first of the formulas just cited. On the other hand, the homogeneous principal congruence group of level four has a corresponding \(G_{48}\) that we can call a homogeneous octahedral group with just as much right. But in this \(G_{48}\), the inhomogeneous \(G_4\) arising from \(S\) corresponds to the homogeneous \(G_8\) of the operations:
\[\begin{gathered} \begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 3 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \\ \begin{pmatrix} -1, & -1 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & -2 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & -3 \\ 0, & -1 \end{pmatrix},\quad \begin{pmatrix} -1, & 0 \\ 0, & -1 \end{pmatrix}.\end{gathered}\]
And this, as we see at once, is by no means cyclic. So here we have two different homogeneous octahedral groups.

For the system \(\mu_1\), \(\mu_2\) we have no auxiliary factor that could turn these moduli into moduli of level four along the lines of the preceding examples. In fact, no system of moduli has yet been found that transforms by substitutions holohedrically isomorphic to the homogeneous octahedral group \(G_{48}\) of the latter type. This makes it a little more involved to prove that \(\mu_1\), \(\mu_2\) belong to level eight. Here is how we proceed:

By combining our moduli \(\mu_1\), \(\mu_2\) with the fourth root of the discriminant, we define the two modular forms of dimension \((-2)\):
\[\mu_3=\mu_1\sqrt[4]{\Delta},\quad \mu_4=\mu_2\sqrt[4]{\Delta}. \tag{13}\]
Under \(S\) and \(T\) they behave as follows:
\[\begin{aligned} S:&& \mu_3'&=\frac{1+i}{\sqrt{2}}\mu_3, & \mu_4'&=\frac{-1+i}{\sqrt{2}}\mu_4, \\ T:&& -\sqrt{2}\mu_3'&=\mu_3+\mu_4, & -\sqrt{2}\mu_4'&=\mu_3-\mu_4 \end{aligned} \tag{14}\]
(which, incidentally, gives rise in turn to an essentially new homogeneous \NFolio{I}{633}octahedral group). These new moduli turn out to be linked to \(g_2\), \(g_3\) by the relations:
\[\left\{\begin{aligned} \mu_3^8+14\mu_3^4\mu_4^4+\mu_4^8&=12g_2\Delta, \\ \mu_3^{12}-33\mu_3^8\mu_4^4-33\mu_3^4\mu_4^8+\mu_4^{12}&=216g_3\Delta\sqrt{\Delta}, \\ \mu_3\mu_4(\mu_3^4-\mu_4^4)&=2\Delta. \end{aligned}\right. \tag{15}\]

We can now show that the moduli \(\mu_3\), \(\mu_4\) just defined belong to level eight, provided we make use here of a normal inhomogeneous congruence group \(\Gamma_{48}\) of level eight that we will examine in detail later. To anticipate, this group can be generated by \(S^8\), the two substitutions \(\begin{pmatrix} 17, & 4 \\ 4, & 1 \end{pmatrix}\), \(\begin{pmatrix} -15, & 4 \\ -4, & 1 \end{pmatrix}\), and the further substitutions obtained from the two just listed by repeatedly transforming them by \(S\). Indeed, from (14) it is easy to prove that for \(k=3, 4\) the equations
\[\begin{aligned} \mu_k(\pm 17\omega_1\pm 4\omega_2, \pm 4\omega_1\pm\omega_2)&=\mu_k(\omega_1, \omega_2), \\ \mu_k(\mp 15\omega_1\pm 4\omega_2, \mp 4\omega_1\pm\omega_2)&=\mu_k(\omega_1, \omega_2)\end{aligned}\]
hold, and from this we conclude at once in the usual way that all substitutions conjugate to those just applied also leave \(\mu_3\) and \(\mu_4\) unchanged. But since \(\mu_3\), \(\mu_4\) are also carried into themselves by \(S^8\), they do indeed belong to the \(\Gamma_{48}\) in question. As is easy to calculate, this group reduces mod. 8 to the four inhomogeneous types \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\), \(\begin{pmatrix} 5, & 4 \\ 0, & 5 \end{pmatrix}\), \(\begin{pmatrix} 5, & 0 \\ 4, & 5 \end{pmatrix}\), \(\begin{pmatrix} 1, & 4 \\ 4, & 1 \end{pmatrix}\). Let us record the result: \emph{The two forms \(\mu_3\) and \(\mu_4\) are congruence moduli of level eight and dimension \((-2)\) and belong to a normal homogeneous \(\Gamma_{48}\) that comprises all homogeneous modular substitutions congruent modulo \(8\) to one of the following types:}
\[\begin{gathered} \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 5, & 4 \\ 0, & 5 \end{pmatrix},\quad \begin{pmatrix} 5, & 0 \\ 4, & 5 \end{pmatrix},\quad \begin{pmatrix} 1, & 4 \\ 4, & 1 \end{pmatrix}, \\ \begin{pmatrix} 7, & 0 \\ 0, & 7 \end{pmatrix},\quad \begin{pmatrix} 3, & 4 \\ 0, & 3 \end{pmatrix},\quad \begin{pmatrix} 3, & 0 \\ 4, & 3 \end{pmatrix},\quad \begin{pmatrix} 7, & 4 \\ 4, & 7 \end{pmatrix}.\end{gathered} \tag{16}\]

Since \(\sqrt[4]{\Delta}\) has already turned out to be a congruence modulus of level four, we now see that \(\mu_1\), \(\mu_2\), which after all cannot belong to level four, are likewise moduli of level \emph{eight}. They belong to a normal homogeneous \(\Gamma_{48}\) of this level, which we find by taking into account the behavior of \(\sqrt[4]{\Delta}\) and reasoning just as we did above for the \NFolio{I}{634}groups of \(\xi_1\), \(\xi_2\) and \(\zeta_1\), \(\zeta_2\). We find \emph{that the normal \(\Gamma_{48}\) in question reduces mod. \(8\) to the eight homogeneous operations:}
\[\begin{gathered} \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 5, & 0 \\ 4, & 5 \end{pmatrix},\quad \begin{pmatrix} 5, & 4 \\ 0, & 5 \end{pmatrix},\quad \begin{pmatrix} 1, & 4 \\ 4, & 1 \end{pmatrix}, \\ \begin{pmatrix} 3, & 0 \\ 0, & 3 \end{pmatrix},\quad \begin{pmatrix} 7, & 4 \\ 0, & 7 \end{pmatrix},\quad \begin{pmatrix} 7, & 0 \\ 4, & 7 \end{pmatrix},\quad \begin{pmatrix} 3, & 4 \\ 4, & 3 \end{pmatrix}.\end{gathered} \tag{17}\]
It is indeed easy to prove directly as well that the subgroups \(G_8\) characterized by (16) and (17) are normal in the homogeneous \(G_{384}\) belonging to level eight.

This concludes our form-theoretic considerations arising from the Galois Hauptmoduln.

\SecHead{\SecMark{1-3-4-s7}{§ 7. The six conjugate Γ₆ of level five and the corresponding F₆}}{§ 7.}{The six conjugate \(\Gamma_6\) of level five and the corresponding \(F_6\).}
In the second part of this chapter, which now begins, we turn to investigations of a decidedly different kind: for the levels treated so far, we now want to study also the congruence groups that are not normal. By our general discussion bearing on this question (\Go{en-1-3-3-s10}{§ 10} of the preceding chapter), each system of conjugate subgroups \(\Gamma_\mu\) of this kind corresponds to a resolvent of degree \(\mu\) of the Galois problem in question. Setting up such resolvents will therefore be our first task. There can be no question of doing this exhaustively here, however. We turn at once instead to level five, since the analogous work for the preceding levels can in fact be done in the simplest possible way\Fn{On this point we refer the reader in advance to the work cited at the beginning of the next section.}. Even at level five we have no intention of giving all the resolvents of the problem of degree sixty; instead, we will consider only the two systems of subgroups of level five with the smallest index. These are, by \Go{en-f-I-489}{p. 489}, first \emph{six conjugate} \(\Gamma_6\), corresponding to the half-metacyclic subgroups of the \(G_{60}\), and then, by Galois's theorem, \emph{five conjugate} \(\Gamma_5\). From them we get a resolvent of degree six and one of degree five for the icosahedral equation, resolvents that of course already played the most fundamental role in icosahedral theory. But we have all the more reason \NFolio{I}{635}to go into these equations here, since the very way we intend to derive them is characteristic of the theory of modular functions in general and will be used in a whole series of cases later on.

One of the six conjugate \(\Gamma_6\) (to begin with these) is, for example, by (1) \Go{en-f-I-458}{p. 458}, the subgroup containing all substitutions of the form:
\[v(\omega)\equiv\frac{\alpha\omega+\beta}{\delta}, \Mod{5}.\tag{1}\]
This \(\Gamma_6\) contains the substitution \(S\); a fundamental polygon \(F_6\) of \(\Gamma_6\) must therefore fit entirely between the two lines of the modular tessellation passing through \(\omega=\pm\frac{1}{2}\), and it makes up a tenth of the polygon of \(\Gamma_{60}\) indicated in \Go{en-fig-1-083}{Fig. 83} \Go{en-f-I-355}{p. 355}. It is not particularly hard to see that the polygon of this \(\Gamma_6\) has the shape shown here in \Go{en-fig-1-096}{Fig. 96}. But to prove that \Go{en-fig-1-096}{Fig. 96} is correct, we will go the other way: we start from the figure, use the branching theorem to define a subgroup, and show that it is our \(\Gamma_6\) given by (1). The substitutions \(v_1\), \(v_2\), \(v_3\), \(v_4\) that match the corresponding boundary curves of \Go{en-fig-1-096}{Fig. 96} are easy to calculate:
\[v_1(\omega)=\omega+1,\quad v_2(\omega)=\frac{\omega}{5\omega+1},\quad v_3(\omega)=\frac{2\omega-1}{5\omega-2},\quad v_4(\omega)=\frac{2\omega+1}{-5\omega-2}; \tag{2}\]
\emph{indeed, they all have the form \((1)\).} But to show that the polygon drawn in \Go{en-fig-1-096}{Fig. 96} satisfies the branching theorem, \NFolio{I}{636}we must bend together the boundary curves assigned to each other and close up the polygon to make the surface \(F_6\). This surface can be made into a plane in the simplest way, since the polygon in \Go{en-fig-1-096}{Fig. 96} is of genus \(p=0\). In this way the twelve elementary triangles of \Go{en-fig-1-096}{Fig. 96} give rise to the division of the plane indicated in \Go{en-fig-1-097}{Fig. 97}. To make it easier still to see how the latter figure comes from the former, we have labeled the corresponding double triangles in both figures with the numbers 1 to 6. For greater clarity, we have also drawn heavier lines in the latter figure where boundary curves assigned to each other have been fastened together. — The division of the plane in \Go{en-fig-1-097}{Fig. 97} now meets the requirements of the branching theorem in every particular (cf. \Go{en-f-I-345}{p. 345}), as you can check, \emph{so in the figures drawn we do indeed have the polygon and the surface \(F_6\) of the given \(\Gamma_6\).}

\Figure{1-096}{Fig.~96.}
\Figure{1-097}{Fig.~97.}
We will shortly need the six-sheeted Riemann surface \(F_6\) that belongs to \(\Gamma_6\) and lies over the \(J\)-plane, so let us establish its branching here. It is plain to see in the division of the plane in \Go{en-fig-1-097}{Fig. 97}; indeed, in the sense explained on \Go{en-f-I-65}{p. 65} ff., this figure is a convenient substitute for the Riemann surface \(F_6\) in question. Thus we read off directly from \Go{en-fig-1-097}{Fig. 97}: \emph{The surface \(F_6\) is branched only at \(J=0, 1, \infty\). At \(J=0\) the six sheets come together three at a time at two branch points; at \(J=1\) two sheets remain separate and the other four meet in pairs at two branch points; finally, at \(J=\infty\) one sheet remains separate while the other five are branched cyclically together.} We will now make an interesting use of this.

\SecHead{\SecMark{1-3-4-s8}{§ 8. Setting up the resolvent of degree six}}{§ 8.}{Setting up the resolvent of degree six\Fn{The method used here to set up the resolvent was first worked out by Klein in the paper \emph{Über lineare Differentialgleichungen}, Math. Ann. vol. 12 (1877), and then used extensively in the papers cited in detail on p. 142. The equations calculated there include, besides the resolvent in the text, the corresponding resolvents for levels 2, 3, 4, as well as resolvents for levels 5, 7, 13, which are not treated in the text until later.}.}
The subgroup \(\Gamma_6\) of the preceding section is of genus \(p=0\) and so has a Hauptmodul \(\tau(\omega)\). As we know, we can take the complex plane of \(\tau\) to be the very plane underlying \Go{en-fig-1-097}{Fig. 97}, and in any case we will want \NFolio{I}{637}to fix the Hauptmodul so that the straight line in \Go{en-fig-1-097}{Fig. 97} becomes the real \(\tau\)-axis. From what we did in \Go{en-1-3-3-s7}{§ 7} of the preceding chapter, this presents no difficulty. Indeed, in keeping with this aim we can begin by setting
\[\tau(i\infty)=0,\quad \tau(0)=\infty.\tag{1}\]
Of course this defines \(\tau\) only up to a constant factor, but we will soon choose that factor to suit our purpose. Let us first follow out the relation of \(\tau\) to \(J\), which (by \Go{en-1-3-3-s5}{§ 5} of the preceding chapter) gives us the expression for the resolvent of degree six we are after.

There is an algebraic relation between \(\tau\) and \(J\), of the general form given in (7) \Go{en-f-I-592}{p. 592}. In the present case \(\Phi\), \(\Psi\), \(\mathsf{X}\) stand for polynomials of degree six in \(\tau\) which, when set equal to zero, give the values of \(\tau\) corresponding to \(J=0, 1, \infty\), respectively. Now look at \Go{en-fig-1-097}{Fig. 97}: the six points \(\tau\) with \(J=0\) coincide in threes at two distinct places, as we said in a slightly different form at the end of the preceding section. Hence \(\Phi(\tau)=0\) must have two triple roots, so we will set
\[\Phi(\tau)=(\tau^2+a\tau+b)^3.\]
In just the same way, we read off from \Go{en-fig-1-097}{Fig. 97} or from the concluding statement of the preceding section the expressions to set up for \(\Psi\) and \(\mathsf{X}\):
\[\Psi(\tau)=(\tau^2+c\tau+d)(\tau^2+e\tau+f)^2,\quad \mathsf{X}(\tau)=g\tau.\]
In writing \(\mathsf{X}\) we have also taken into account that, by our choice of the Hauptmodul \(\tau\), the fivefold root of \(\mathsf{X}=0\) lies at \(\tau=\infty\) and the simple root at \(\tau=0\). Here \(a\), \(b\), \(c\), \(\cdots\) are numerical quantities not yet known more precisely. Let us therefore note \emph{that the branching of \(\tau\) over \(J\) found in the preceding section requires us to set up the relation in question in the following form:}
\[J:J-1:1=(\tau^2+a\tau+b)^3:(\tau^2+c\tau+d)(\tau^2+e\tau+f)^2:g\tau. \tag{2}\]
We were free to set the coefficient of \(\tau^6\) in \(\Phi\) equal to 1 at once, since \(\tau=\infty\) is not a root of \(\Phi=0\). But then the leading coefficient in \(\Psi=0\) must also be taken equal to 1, since the equation \(\Phi-\mathsf{X}=\Psi\) must clearly hold identically.

Now what is especially interesting is that our reasoning has not only let us set up the proposed resolvent of \NFolio{I}{638}degree six in the still partly undetermined form (2), \emph{but also lets us go on from here to find the finished form of our resolvent with a few calculations, without calling on any substantially new means}\Fn{Clearly, this is because our \(F_6\) is already completely determined by specifying its branch points at \(J=0, 1, \infty\), as one can easily confirm geometrically as well.}. Before doing these calculations, we must fix \(\tau\) once and for all, and we will do so by setting the constant \(g\) in (2) equal to \(-1728\). Then, as is easy to calculate from (2), \(\tau\) has the approximate value near \(\omega=0\):
\[\tau=-e^{\frac{2\pi i}{5\omega}}.\]
It is thus completely determined and, in agreement with our convention above, is a \emph{real} quantity on the imaginary \(\omega\)-axis.

To determine the still unknown coefficients \(a\), \(b\), \(c\), \(\cdots\), we now use the identity \(\Phi-\mathsf{X}=\Psi\). Indeed, an elementary argument shows that the functional determinant of \(\Phi\) and \(\mathsf{X}\),
\[\Phi\frac{d\mathsf{X}}{d\tau}-\mathsf{X}\frac{d\Phi}{d\tau}=-5g(\tau^2+a\tau+b)^2\left(\tau^2+\frac{2a}{5}\tau-\frac{b}{5}\right),\]
will still contain to the first power the factor \((\tau^2+e\tau+f)\) that occurs squared in \(\Phi-\mathsf{X}=\Psi\). But \(\Psi\) can certainly have no linear factor in common with \(\Phi\), so we necessarily have the identity:
\[\tau^2+e\tau+f=\tau^2+\frac{2a}{5}\tau-\frac{b}{5},\]
which gives us \(e=\frac{2a}{5}\), \(f=-\frac{b}{5}\).

Now write out the identity \(\Phi-\mathsf{X}=\Psi\) using the values \(e\), \(f\) just calculated. It reads:
\[\begin{gathered} \tau^6+3a\tau^5+3(a^2+b)\tau^4+(a^3+6ab)\tau^3+3(b^2+a^2b)\tau^2+(3ab^2+1728)\tau+b^3 \\ =(\tau^2+c\tau+d)\left(\tau^4+\frac{4a}{5}\tau^3+\frac{4a^2-10b}{25}\tau^2-\frac{4ab}{25}\tau+\frac{b^2}{25}\right). \end{gathered}\]
Here like powers on the right and left must have the same coefficients. Comparing first the 5th powers and the constant terms, we find:
\[c=\frac{11a}{5},\quad d=25b.\]
The fourth powers give \NFolio{I}{639}\[b=\frac{a^2}{20},\]
and finally the first powers, using the relations already found, give
\[a^5=-10^5.\]
But because our symmetric choice of \(\tau\) makes all the coefficients of the equation real, we must have \(a=-10\). Thus all the unknown constants in (2) turn out to have rational numerical values:
\[a=-10,\quad b=5,\quad c=-22,\quad d=125,\quad e=-4,\quad f=-1.\]
\emph{Our resolvent of degree six therefore has the finished form}\Fn{Cf. “Ikos.” p. 111 formula (49).}:
\[\begin{aligned} J:J-1:1=(\tau^2-10\tau+5)^3&:(\tau^2-22\tau+125)(\tau^2-4\tau-1)^2 \\ &:-1728\tau. \end{aligned} \tag{3}\]

From now on we call equation (3) the \emph{function-theoretic} form of our resolvent of degree six and set beside it a second, \emph{form-theoretic} version. In the first form the unknown \(\tau\) is a modular function; in the second the unknown will correspondingly be a modular form. To get the second form, we first have to express the Hauptmodul \(\tau\) as a rational function of \(\zeta\). Instead of going into the details of deriving this expression \(\tau=R(\zeta)\), however, we give the finished result at once:
\[\tau=\frac{125}{\zeta^5-\frac{1}{\zeta^5}+11}.\tag{4}\]
We then go the other way and verify all the essential properties of \(\tau\) for the right-hand side of (4). In fact, the right-hand side of (4) is unchanged under the ten substitutions of \(\zeta\):
\[\zeta'=\varepsilon^\nu\zeta,\quad \zeta'=\frac{-\varepsilon^\nu}{\zeta},\quad (\nu=0, 1, 2, 3, 4),\]
which, as a simple calculation shows, form the subgroup \(G_{10}\) of the \(G_{60}\) corresponding to our \(\Gamma_6\)\Fn{Cf. the full list of the 60 icosahedral substitutions in “Ikos.” p. 43 formula (32).}. And since (4) gives us a rational function of degree ten in \(\zeta\), it will be univalent on the polygon of \(\Gamma_6\) and so will serve as a Hauptmodul for \(\Gamma_6\). As we can calculate from (2) \Go{en-f-I-613}{p. 613}, it vanishes at \(\omega=i\infty\) and becomes infinite at \(\omega=0\), so it agrees with \(\tau\) at least up to a numerical factor. But that this factor equals 1 \NFolio{I}{640}follows from the fact that the right and left sides of (4) have the same approximation \(-125r\) at \(\omega=i\infty\), as is easy to check from (3) \Go{en-f-I-639}{p. 639} and (6) \Go{en-f-I-614}{p. 614}. Equation (4) does indeed give the correct expression for \(\tau\) as a function of \(\zeta\).

Now, using the forms \(\zeta_1\), \(\zeta_2\), we write equation (4) in the homogeneous form:
\[\tau=\frac{125\zeta_1^6\zeta_2^6}{\zeta_1\zeta_2(\zeta_1^{10}+11\zeta_1^5\zeta_2^5-\zeta_2^{10})}.\]
By (5) \Go{en-f-I-622}{p. 622}, however, the denominator here is nothing but \(-\Delta^{-1}\), so we find the remarkable expression for \(\tau\):
\[\tau=-125\zeta_1^6\zeta_2^6\Delta.\tag{5}\]
We see that \emph{even \(\sqrt[6]{\frac{\tau}{-\Delta}}\) is a single-valued modular form of level five, for, with a suitable choice of the sixth root of unity, it is identical to \(\zeta_1\zeta_2\sqrt{5}\).} To be sure, \(\zeta_1\zeta_2\sqrt{5}\) does not belong directly to \(\Gamma_6\), since this quantity still changes sign under the substitution \(\zeta_1'=-\zeta_2\), \(\zeta_2'=\zeta_1\). But the modular form
\[z=\sqrt[3]{\frac{\tau}{-\Delta}}=5\zeta_1^2\zeta_2^2\tag{6}\]
does belong to this group again, and we now want to substitute this \(z\) for \(\tau\) in (3). First we turn the proportion (3) into the equation
\[-\frac{\tau}{\Delta}=\left(\frac{\tau^2-10\tau+5}{12g_2}\right)^3,\]
from which, on taking the cube root, we get
\[z=\frac{\tau^2-10\tau+5}{12g_2}.\]
That no complex cube root of unity appears as a factor on the left or the right in this last step can again be shown by approaching \(\omega=i\infty\) and using the expression (6) for \(z\). Now substitute \(\tau=-z^3\Delta\) in the last equation, and we get the equation for \(z\):
\[z^6+\frac{10}{\Delta}z^3-\frac{12g_2}{\Delta^2}z+\frac{5}{\Delta^2}=0. \tag{7}\]
\emph{This gives us the form-theoretic version of our resolvent that we were looking for}\Fn{In “Ikos.” p. 110--112 the order is just the reverse of the one in the text here: the form-theoretic resolvent is set up first, and the function-theoretic resolvent is derived from it.}.

\NFolio{I}{641}Notice that the left-hand side of equation (7) is homogeneous in \(\omega_1\), \(\omega_2\): every term is of dimension 24 in \(\omega_1\), \(\omega_2\). Indeed, \(z\) is a modular form of dimension four. And since \(\sqrt[3]{\Delta}\) is of dimension \((-4)\), \(x=-z\sqrt[3]{\Delta}\) is of dimension zero and so is a modular function. Substituting \(x\) for \(z\) in the last equation gives the often-used form of our resolvent:
\[x^6-10x^3+\frac{12g_2}{\sqrt[3]{\Delta}}\cdot x+5=0. \tag{8}\]

Strictly speaking, though, this equation belongs not to level five but to level fifteen; indeed, \(x=-z\sqrt[3]{\Delta}\) is itself a modular function of level fifteen\Fn{We could, incidentally, stay at level five if we substituted the function \(x=-g_2z\) for \(z\). The resolvent would then be (cf. “Ikos.” p. 111):
\[x^6-10Jx^3+12J^2x+5J^2=0.\]
}.

\SecHead{\SecMark{1-3-4-s9}{§ 9. More on the resolvent of degree six. The question of its affect}}{§ 9.}{More on the resolvent of degree six. The question of its affect.}
The equations of degree six in the preceding section are resolvents of the icosahedral equation and as such have a Galois group\Fn{Here this always means the monodromy group.} of order sixty. We will derive this result again here, starting from the form-theoretic resolvent
\[z^6+\frac{10}{\Delta}z^3-\frac{12g_2}{\Delta^2}z+\frac{5}{\Delta^2}=0,\tag{1}\]
and then base a series of further algebraic considerations on this especially interesting form of our resolvent.

Following a notation already used by Galois, we call the six roots of (1) \(z_\infty\), \(z_0\), \(z_1\), \(z_2\), \(z_3\), \(z_4\). Let \(z_\infty\) be the modulus denoted simply by \(z\) in the preceding section:
\[z_\infty=z(\omega_1, \omega_2)=5\zeta_1^2\zeta_2^2, \tag{2}\]
and then, following \Go{en-fig-1-096}{Fig. 96}, \Go{en-f-I-635}{p. 635}, write:
\[z_\nu=z(-\omega_2, \omega_1-\nu\omega_2).\tag{3}\]
Now if we let \(J\) describe any closed paths in its plane, this amounts to applying modular substitutions to \(\omega\). Suppose we put the six roots of (1) in the order just given and then, in keeping with the form-theoretic version of (1), \NFolio{I}{642}apply homogeneous modular substitutions. Each such substitution then has a definite permutation of \(z_\infty\), \(z_0\), \(z_1\), \(\cdots\) associated with it\Fn{If one prefers to keep to inhomogeneous substitutions, one can also start, instead of (1), with the form of the resolvent given in the footnote on the preceding page.}. The permutations corresponding to the substitutions \(S\) and \(T\) are:
\[\begin{aligned} S:&\quad z_\infty'=z_\infty,\quad z_\nu'=z_{\nu-1}, \\ T:&\left\{\begin{array}{lll} z_\infty'=z_0, & z_0'=z_\infty, & z_2'=z_2, \\ z_1'=z_4, & z_4'=z_1, & z_3'=z_3, \end{array}\right. \end{aligned} \tag{4}\]
as is easy to show. But since all six \(z\) are moduli of level five and are also of even dimension in \(\omega_1\), \(\omega_2\), we get only sixty permutations in all, forming a \(G_{60}\) generated by the two permutations (4). \emph{This \(G_{60}\) is clearly holohedrically isomorphic to the icosahedral group and gives us the Galois group of equation \((1)\) in its elementary form as a permutation group, taking as our domain of rationality that of the coefficients of \((1)\).} Indeed, every function of the six roots that does not change value under the sixty permutations of the \(G_{60}\) is a modular form of level one. As such, given the dimension of the \(z\), it can be expressed rationally in \(g_2\) and \(J\), and hence in the coefficients of (1) as well; that is, it is rationally known to us.

We can ask here how best, in this situation, to characterize what sets equation (1) apart from the general equation of degree six, or, to use Kronecker's expression, how most simply to specify the \emph{affect} of equation (1). We will follow the usual practice and take a rational function \(f\) of the six roots, formed so that its numerical value is unchanged under the sixty permutations of the \(G_{60}\) but changes under every other permutation of the six quantities \(z_\infty\), \(z_0\), \(\cdots\). We call such a function \(f\) an \emph{affect function} of (1), and from the fundamental theorem of Galois theory we draw the general conclusion that any affect function of (1) is rational in one particular choice of affect function and in the symmetric functions of the six roots. In the present case such an \(f\) would accordingly still be a \(\frac{6!}{60}=12\)-valued function relative to the whole group of all \(6!\) permutations of the \(z\). As such it would satisfy an equation of degree twelve whose coefficients are built up from the symmetric functions of the \(z\) \NFolio{I}{643}by rational operations. It may be convenient, though, to use, instead of a single affect function of this kind, several rational functions \(f\), \(f'\), \(\cdots\), of the six roots that all remain numerically unchanged together under just those 60 permutations and no others, although an individual function may also keep its value under other permutations of the \(z\). It is easy to see that such a system \(f\), \(f'\), \(\cdots\), can take the place of a single affect function. \emph{The shortest way to specify the affect of \((1)\), then, is actually to give a single affect function \(f\) or a system of affect functions of this kind.}

It would not be hard to construct a single affect function for equation (1) directly; but the procedure would no longer apply to the similarly formed equations of higher degree that we will have to deal with later. We will therefore turn to other means of settling our question, and here we can make good use of the fact that our resolvent (1) is a particular way of expressing a ternary form problem, namely the “problem of the \(\mathsf{A}\),” which was treated at length in “Ikos.” II, ch. 4. First, then, we must recall these forms \(\mathsf{A}\). This step does, of course, mean that instead of taking the equation of degree six for \(z\) as our starting point, we will take the equation of degree twelve that \(\sqrt{z}\) satisfies. We will see at once that this, too, is a resolvent of the icosahedral equation.

\SecHead{\SecMark{1-3-4-s10}{§ 10. The system of moduli of the A. Affect of the resolvent of degree twelve}}{§ 10.}{The system of moduli of the \(\mathsf{A}\). Affect of the resolvent of degree twelve.}
Following “Ikos.” II, 4 (\Go{en-f-I-211}{p. 211} ff.), we denote the three quadratic combinations of the forms \(\zeta_1\), \(\zeta_2\) as follows:
\[\mathsf{A}_0=-\zeta_1\zeta_2,\quad \mathsf{A}_1=\zeta_2^2,\quad \mathsf{A}_2=-\zeta_1^2. \tag{1}\]
These \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\) give us three modular forms of level five and dimension two, which in turn express the Hauptmodul \(\zeta\) in the form:
\[\zeta=-\frac{\mathsf{A}_0}{\mathsf{A}_1}=\frac{\mathsf{A}_2}{\mathsf{A}_0}.\tag{2}\]
There is clearly a relation between the \(\mathsf{A}\):
\[\mathsf{A}_0^2+\mathsf{A}_1\mathsf{A}_2=0. \tag{3}\]
If you like, you can read this as the equation of a conic written in homogeneous form. The conic is then in one-to-one correspondence with the polygon of the principal congruence group of level five, in the sense of our general discussion on \Go{en-f-I-591}{p. 591}.

\NFolio{I}{644}From the corresponding behavior of \(\zeta_1\), \(\zeta_2\) we can calculate at once how the \(\mathsf{A}\) behave when we apply homogeneous modular substitutions. We find that the \(\mathsf{A}\) transform by homogeneous ternary substitutions. In particular, for the operations \(S\) and \(T\), (7) \Go{en-f-I-620}{p. 620} gives the following substitutions (cf. “Ikos.” p. 213, formula (4)):
\[\left\{\begin{aligned} S:&\quad \mathsf{A}_0'=\mathsf{A}_0,\quad \mathsf{A}_1'=\varepsilon^4\mathsf{A}_1,\quad \mathsf{A}_2'=\varepsilon\mathsf{A}_2, \\ T:&\left\{\begin{aligned} \sqrt{5}\mathsf{A}_0'&=\mathsf{A}_0+\mathsf{A}_1+\mathsf{A}_2, \\ \sqrt{5}\mathsf{A}_1'&=2\mathsf{A}_0+(\varepsilon^2+\varepsilon^3)\mathsf{A}_1+(\varepsilon+\varepsilon^4)\mathsf{A}_2, \\ \sqrt{5}\mathsf{A}_2'&=2\mathsf{A}_0+(\varepsilon+\varepsilon^4)\mathsf{A}_1+(\varepsilon^2+\varepsilon^3)\mathsf{A}_2. \end{aligned}\right. \end{aligned}\right. \tag{4}\]
By repeating and composing these substitutions, we obtain a \(G_{60}\) of ternary \(\mathsf{A}\)-substitutions that is holohedrically isomorphic to the icosahedral group. There would be no difficulty in writing it out in full. One further point deserves particular notice: because of their even dimension the \(\mathsf{A}\) give only 60 substitutions in all, in contrast to the forms \(\zeta_1\), \(\zeta_2\), which, as forms of dimension one, give rise to a \emph{homogeneous} icosahedral group \(G_{120}\).

If we write the three icosahedral forms \(H\), \(T\), \(f\) as integral rational expressions in the quadratic combinations of \(\zeta_1\), \(\zeta_2\), we can at once express them as homogeneous polynomials of degrees 10, 15, and 6, respectively, in the \(\mathsf{A}\). In place of formulas (5) \Go{en-f-I-622}{p. 622} we then get the three equations:
\[\begin{gathered} \Phi(\mathsf{A}_0, \mathsf{A}_1, \mathsf{A}_2)=-\frac{12g_2}{\Delta^2},\quad \Psi(\mathsf{A}_0, \mathsf{A}_1, \mathsf{A}_2)=\frac{216g_3}{\Delta^3}, \\ \mathsf{X}(\mathsf{A}_0, \mathsf{A}_1, \mathsf{A}_2)=-\frac{1}{\Delta}, \end{gathered} \tag{5}\]
where the left-hand sides are the three forms in question. They are invariant under the operations (4), using identity (3) if necessary, and it is precisely because of this identity that they can be put into a great many different forms\Fn{See, for example, the forms \(C'\), \(D\), \(B'\) given in “Ikos.” p. 215, which, up to numerical factors and taking (3) into account, are identical to the forms \(\Phi\), \(\Psi\), \(\mathsf{X}\). But the forms \(C'\), \(D\), \(B'\) also have a wider significance: they are invariant under the substitutions (4) even without assuming that identity (3) holds. We cannot go into the generalization suggested by this fact here.}. Now let us choose the three forms \(\Phi\), \(\Psi\), \(\mathsf{X}\) subject to the relation between them:
\[\Phi^3+\Psi^2-1728\mathsf{X}^5=0.\]
\NFolio{I}{645}Apart from that, the choice is arbitrary. We then ask to calculate the corresponding systems of values \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\) that satisfy equation (3). We will call the problem of degree sixty thus posed \emph{the form problem of the \(\mathsf{A}\)}. Its Galois character shows itself in the fact that all sixty solution systems \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\) can be expressed linearly in one of them by means of the substitutions arising from (4).

Now the point is that the problem of the \(\mathsf{A}\) we have just formulated has as its resolvent the equation of degree six (1) \Go{en-f-I-641}{p. 641} or, more simply, the equation of degree twelve
\[(\sqrt{z})^{12}+\frac{10}{\Delta}(\sqrt{z})^6-\frac{12g_2}{\Delta^2}(\sqrt{z})^2+\frac{5}{\Delta^2}=0,\tag{6}\]
which \(\sqrt{z}\) satisfies\Fn{As one can easily see from (6) \Go{en-f-I-640}{p. 640}, this equation belongs to the six \(\Gamma_{12}\) that correspond to the six cyclic \(G_5\) within the \(G_{60}\).}. \emph{Indeed, the square roots of the \(z\) can be expressed very elegantly in terms of \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\)}. This expression follows from formulas (6) \Go{en-f-I-640}{p. 640} and (3) \Go{en-f-I-641}{p. 641}, taking into account the behavior of the \(\mathsf{A}\) under \(S\) and \(T\):
\[\begin{aligned}\sqrt{z_\infty}&=-\sqrt{5}\mathsf{A}_0,\\ \sqrt{z_\nu}&=\mathsf{A}_0+\varepsilon^\nu\mathsf{A}_1+\varepsilon^{4\nu}\mathsf{A}_2\FnM\end{aligned}\tag{7}\]\FnT{Passing from \(z\) to \(\sqrt{z}\) requires choosing a sign that is at first undetermined. The right-hand sides of formulas (7) show how it is fixed for the modular forms \(\sqrt{z}\) given there.}
On the other hand, the coefficients of (6) also turn out to be rational functions of the quantities \(\Phi\), \(\mathsf{X}\) known in the problem of the \(\mathsf{A}\). In passing, let us note that Jacobi formulated the scheme in (7) generally for \((n+1)\) quantities (with \(n\) an odd prime), and that at Brioschi's suggestion equations of the kind we have here are therefore called Jacobi equations\Fn{Cf. “Ikos.” p. 147, 150.}.

To make the affect of equation (6) apparent, we need only refer back to the problem of the \(\mathsf{A}\). From relations (7) we calculate
\[\begin{gathered}5\mathsf{A}_0=-\sqrt{5}\sqrt{z_\infty},\\ 5\mathsf{A}_1=\sum_{\nu=0}^{4}\varepsilon^{-\nu}\sqrt{z_\nu},\quad 5\mathsf{A}_2=\sum_{\nu=0}^{4}\varepsilon^{\nu}\sqrt{z_\nu},\end{gathered}\tag{8}\]
while on the other hand the same relations also give: \NFolio{I}{646}\[\begin{gathered}\sqrt{5}\sqrt{z_\infty}+\sum_{\nu}\sqrt{z_\nu}=0,\\ \sum_{\nu}\varepsilon^{2\nu}\sqrt{z_\nu}=0,\quad \sum_{\nu}\varepsilon^{3\nu}\sqrt{z_\nu}=0.\end{gathered}\tag{9}\]
Now we conclude from (8) that not only \(\Phi\) and \(\mathsf{X}\) but also \(\Psi\) is rational in the \(\sqrt{z}\), and we suppose that, in addition to the coefficients of (6), the value of \(\Psi\), which can be calculated from these coefficients only by taking a square root, is explicitly given. \emph{In the domain of rationality thus fixed, the left-hand sides of \((9)\) will then form a system of affect functions for our equation of degree twelve.} Indeed, although the left-hand sides of (9) are not symmetric in the roots of (6), they are rationally known, since their value is simply zero. They also suffice to specify the affect. For if we assume that equations (9) hold, formulas (8) define three quantities \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\) that satisfy identity (3) \Go{en-f-I-643}{p. 643}, and conversely we can now formulate for them the “problem of the \(\mathsf{A}\)” from our equation (6) and the adjoined value \(\Psi\). But this problem has only 60 solutions, and correspondingly, as we will not go into here in detail, there are just 60 permutations of the \(\sqrt{z}\) under which the left-hand sides of (9) all keep their values, namely those that make up the Galois group of (6).

\SecHead{\SecMark{1-3-4-s11}{§ 11. The five conjugate Γ₅ of level five and the corresponding surface F₅}}{§ 11.}{The five conjugate \(\Gamma_5\) of level five and the corresponding surface \(F_5\)\Fn{This section and the next are based on Klein's paper \emph{Über die Erniedrigung der Modulargleichungen}, Math. Ann. vol. 14 (1878).}.}
By Galois's theorem as stated on \Go{en-f-I-489}{p. 489}, for \(q=5\) the congruence groups of smallest index are five conjugate \(\Gamma_5\), corresponding to the five conjugate tetrahedral groups \(G_{12}\) within the icosahedral group \(G_{60}\). We will now examine these groups more closely, so as to set up the corresponding resolvent of degree five of the icosahedral equation, again by a method from function theory and geometry.

Let \(\Gamma_5\) be one of the groups in question, and \(G_{12}\) its corresponding subgroup in the \(G_{60}\). Now this \(G_{12}\) certainly does not contain the \(G_5\) of the five substitutions 1, \(S\), \(S^2\), \(S^3\), \(S^4\), and from this we see at once that no two of the five double triangles 1, \(S\), \(S^2\), \(S^3\), \(S^4\) are equivalent with respect to \(\Gamma_5\). \NFolio{I}{647}But there are only five inequivalent double triangles in all for \(\Gamma_5\), so we can build a fundamental polygon for \(\Gamma_5\) out of these five double triangles. Instead, though, we can choose the double triangles \(S^{-2}\), \(S^{-1}\), 1, \(S\), \(S^2\), as we have done in \Go{en-fig-1-098}{Fig. 98}, where the triangles are labeled 1 to 5.

\Figure{1-098}{Fig.~98.}
For a start, the two straight boundary curves that close off \Go{en-fig-1-098}{Fig. 98} on the right and left must be assigned to each other, for they correspond by the substitution \(S^5\). It remains to ask how the ten free sides of the elementary triangles at the bottom of \Go{en-fig-1-098}{Fig. 98} should be paired. Without going into the details of the investigation here, we can say at once that the pairing indicated in \Go{en-fig-1-098}{Fig. 98} does lead to one of our \(\Gamma_5\). First, by bending together the boundary curves assigned to each other we can turn the polygon in \Go{en-fig-1-098}{Fig. 98} into a singly covered plane. Its division as shown in \Go{en-fig-1-099}{Fig. 99} fully meets the conditions of the branching theorem, as you can check. Thus the polygon in \Go{en-fig-1-098}{Fig. 98} defines a \(\Gamma_5\), and one of class five, as we can see from the number of triangles joined at \(\omega=i\infty\). But by the theorems we know from the preceding part, a subgroup of class five is necessarily a congruence group of level five, and there is only one kind having index 5, that of our five conjugate \(\Gamma_5\). \emph{So \Go{en-fig-1-098}{Fig. 98} really does show us the polygon, and \Go{en-fig-1-099}{Fig. 99} the closed surface \(F_5\), of one of our \(\Gamma_5\).} We get the polygons of the other four \(\Gamma_5\) simply by taking, in \Go{en-fig-1-098}{Fig. 98}, not triangle 3 as the initial triangle of the modular tessellation, but in turn triangles 1, 2, 4, 5\Fn{Our reasoning in the text also shows that the boundary curves of \Go{en-fig-1-098}{Fig. 98} cannot be assigned to each other in any ways other than the ones found here, if we are to stay in agreement with the branching theorem. This in turn explains why, once the Hauptmodul is chosen, the resolvent of degree five that we are about to calculate is uniquely determined simply by specifying the branch points of \(F_5^{(J)}\).}.

\Figure{1-099}{Fig.~99.}
\NFolio{I}{648}We can also confirm this result by calculation alone, as follows. Besides \(S^5\), the generators of the \(\Gamma_5\) first considered are the three substitutions marked \(v_1\), \(v_2\), \(v_3\) in \Go{en-fig-1-098}{Fig. 98}. It is easy to calculate their form:
\[v_1(\omega)=\frac{\omega+3}{-\omega-2},\quad v_2(\omega)=\frac{-1}{\omega},\quad v_3(\omega)=\frac{2\omega-3}{\omega-1}.\tag{1}\]
Here \(v_1\), \(v_2\) satisfy the congruences:
\[{v_1}^3\equiv 1,\quad {v_2}^2\equiv 1,\quad (v_1v_2)^3\equiv 1, \Mod{5},\]
so, taken modulo 5, they generate a tetrahedral group \(G_{12}\). But the operation \(v_3\) also belongs to this \(G_{12}\), since we can calculate at once that the congruence \(v_3\equiv {v_1}^2v_2\) holds modulo 5.

The branching of the five-sheeted surface \(F_5\) belonging to our \(\Gamma_5\) over the \(J\)-plane is plain to see in \Go{en-fig-1-099}{Fig. 99}. Let us conclude here by listing the positions and kinds of the branch points in full: \emph{At \(J=1\) one sheet of \(F_5\) remains separate, and the other four are joined in pairs at two branch points; at \(J=0\) two sheets remain separate, while the other three are joined cyclically at one branch point; at \(J=\infty\) all five sheets are joined cyclically at one branch point.} We will use these statements in a moment.

\SecHead{\SecMark{1-3-4-s12}{§ 12. Setting up the resolvent of degree five}}{§ 12.}{Setting up the resolvent of degree five.}
We now find the resolvent of degree five in much the same way as we found the resolvent of degree six in \Go{en-1-3-4-s8}{§ 8}. The \(\Gamma_5\) defined by \Go{en-fig-1-098}{Fig. 98} is of genus \(p=0\) and so has a Hauptmodul, which we will call \(\tau\). In any case we will fix it so that the vertical symmetry line in \Go{en-fig-1-099}{Fig. 99} becomes the real \(\tau\)-axis. This is what happens if at the three points \(\omega=i\), \(\varrho\), \(i\infty\) we give \(\tau(\omega)\) the values:
\[\tau(i)=0,\quad \tau(\varrho)=3,\quad \tau(i\infty)=\infty.\tag{1}\]

Since \(\tau\) is again related to \(J\) by a relation of the form (7) \Go{en-f-I-592}{p. 592}, what we said at the end of the preceding section lets us set up this relation more specifically as follows: \NFolio{I}{649}\[J:J-1:1=(\tau^2+a\tau+b)(\tau-3)^3:\tau(\tau^2+c\tau+d)^2:e,\tag{2}\]
where \(a\), \(b\), \(c\), \(d\), \(e\) are numerical coefficients still to be determined. To find them we calculate the functional determinant of \(\mathsf{X}\) and \(\Psi\), which here takes the very simple form:
\[e\frac{d\Psi}{d\tau}=5e(\tau^2+c\tau+d)\left(\tau^2+\frac{3c}{5}\tau+\frac{d}{5}\right).\tag{3}\]
From the identity \(\Phi=\Psi+\mathsf{X}\), elementary reasoning shows that (3) still contains the cubed factor of \(\Phi\) to the second power. But \(\Phi\) and \(\Psi\) certainly cannot have any linear factors in common, so the reasoning just given yields the identity:
\[\tau^2+\frac{3c}{5}\tau+\frac{d}{5}=(\tau-3)^2,\]
and thus we find \(c=-10\), \(d=45\). Next, the functional determinant
\[\mathsf{X}\frac{d\Phi}{d\tau}-\Phi\frac{d\mathsf{X}}{d\tau}=5e(\tau-3)^2\left(\tau^2+\frac{4a-6}{5}\tau+\frac{3b-3a}{5}\right)\]
will still contain the quadratic factor \((\tau^2-10\tau+45)\) of \(\Psi\) to the first power, from which we read off the identity:
\[\tau^2+\frac{4a-6}{5}\tau+\frac{3b-3a}{5}=\tau^2-10\tau+45.\]
Comparing coefficients gives \(a=-11\), \(b=64\), and finally for \(e\) we find the value:
\[e=\Phi(0)-\Psi(0)=-1728.\]
\emph{The simplest function-theoretic form of the resolvent of degree five, with the calculation now complete, is therefore}\Fn{Cf. “Ikos.” p. 102 formula (21), where the quantity denoted here by \(\tau\) is called \(r\). For its expression in terms of \(\zeta\), see “Ikos.” p. 103 ff. Many other forms of the resolvent of degree five are calculated there as well.}:
\[J:J-1:1=(\tau^2-11\tau+64)(\tau-3)^3:\tau(\tau^2-10\tau+45)^2:-1728.\tag{4}\]

To get a form-theoretic version of the resolvent of degree five, we first draw from proportion (4) the equation
\[\frac{1728\cdot 27{g_3}^2}{-\Delta}=\tau(\tau^2-10\tau+45)^2\]
and then introduce the modular form of level five and dimension six:
\[z=\sqrt{\frac{\tau}{-\Delta}}=\frac{6^3g_3}{\Delta(\tau^2-10\tau+45)},\tag{5}\]
where the sign of \(z\), at first undetermined, is fixed uniquely by the expression for this modulus on the \NFolio{I}{650}right. Changing variables from \(\tau\) to \(z\) throughout, \emph{we get the form-theoretic version of the resolvent}\Fn{Cf. “Ikos.” p. 105 formula (27).}:
\[z^5+\frac{10}{\Delta}z^3+\frac{45}{\Delta^2}z-\frac{216g_3}{\Delta^3}=0.\tag{6}\]
We can get other simple forms of this resolvent by making the substitution \(x=z\sqrt{-\Delta}\), which gives
\[x^5-10x^3+45x+\frac{216g_3}{\sqrt{-\Delta}}=0\tag{7}\]
(an equation that properly belongs to level ten), or by making the substitution \(y=3g_3z\), which gives:
\[3y^5+10(J-1)y^3+15(J-1)^2y-8(J-1)^3=0.\tag{8}\]

We have now met, in a number of different forms, an equation of degree five with a monodromy group of order sixty. As a permutation group of the five roots, this group must consist of the sixty even permutations of the roots. The simplest affect function we could give here is therefore the product of the differences of the roots, and it is in fact rationally known: it can be expressed rationally in \(g_2\) and \(g_3\). Cf. the discussion in “Ikos.” p. 108 and 109, where for three different forms of the resolvent the product of differences in question is calculated rationally in terms of the known quantities.

\ShortRule
We have thus discussed the two most interesting resolvents for the problem of degree sixty belonging to level five. What we have done must now suffice to characterize the normal subgroups of genus \(p=0\) in general.

\clearpage
\UnitStart{1-3-5}{3}{III, 5. On modular functions that can be constructed from the Galois Hauptmoduln}{4}
\NFolio{I}{651}\ChapNo{Chapter 5.}\ChapTitle{On modular functions that can be constructed from the Galois Hauptmoduln.\Fn{Unless otherwise indicated, the work in this chapter grew out of earlier investigations by the \Sp{editor}.}}
With the theory of the Galois Hauptmoduln just outlined, we can now treat a whole series of further subgroups by function-theoretic means: some of their moduli can be constructed from the Galois Hauptmoduln by simple operations, while others can readily be found explicitly by using the laws that came to light in the study of the Galois Hauptmoduln. We will see a number of examples of this in the course of the chapter. In choosing them, our first aim is to give a detailed treatment of the hyperelliptic and elliptic cases. With this in mind, we begin the chapter by dealing with the two normal subgroups \(\Gamma_{48}\) and \(\Gamma_{120}\), which by \Go{en-f-I-607}{p. 607} lead to hyperelliptic surfaces, while the close of the chapter is devoted to a connected study of the normal subgroup \(\Gamma_{72}\) belonging to \(p=1\). On the other hand, we must discuss here the modular functions that have long been considered in the theory of elliptic functions. In our terminology they belong to levels 4, 8, and 16; for the sake of the exposition, however, it is better to deal with these moduli before we study the \(\Gamma_{72}\) of level 6. We will therefore turn to these quantities as soon as we have dealt with the hyperelliptic cases.

\SecHead{\SecMark{1-3-5-s1}{§ 1. The normal subgroups Γ₄₈ and Γ₁₂₀ that lead to hyperelliptic configurations}}{§ 1.}{The normal subgroups \(\Gamma_{48}\) and \(\Gamma_{120}\) that lead to hyperelliptic configurations.}
In the chapter before last (\Go{en-f-I-607}{p. 607}) we saw that among all the normal subgroups \(\Gamma_\mu\) of the modular group there can be at most two \NFolio{I}{652}whose modular functions form a hyperelliptic configuration. The first was a \(\Gamma_{48}\) of class eight, and we now want to see whether such a group actually exists.

The group we found for the modular forms \(\mu_3\), \(\mu_4\) of dimension \((-2)\) was the homogeneous normal congruence group of level eight that reduced modulo 8 to the substitutions given in (16) \Go{en-f-I-633}{p. 633}. As we see, this homogeneous \(\Gamma_{48}\) contains the operation \(T^2\), so that it corresponds in the inhomogeneous modular group \(\Gamma\) to a subgroup \(\Gamma_{48}\) of level eight and the same index, 48. The inhomogeneous normal congruence group of level eight that we have just found consists of all substitutions congruent modulo 8 to one of the following:
\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 4\\ 4, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 4\\ 0, & 5\end{pmatrix},\quad \begin{pmatrix}5, & 0\\ 4, & 5\end{pmatrix}.\tag{1}\]
As we can calculate at once, it has genus \(p=2\), so the hyperelliptic case really does occur here.

This \(\Gamma_{48}\) is contained in the principal congruence group of level four as a subgroup of index two. Conversely, then, we can build the polygon \(F_{48}\) of \(\Gamma_{48}\) out of two polygons of the \(\Gamma_{24}\) just mentioned. In fact, we get an \(F_{48}\) by attaching an identical complex of triangles to the right of the one shown in \Go{en-fig-1-082}{Fig. 82} (\Go{en-f-I-355}{p. 355}) and pairing the lower boundary curves according to the rule\Fn{Here we again use the notation already used on \Go{en-f-I-368}{p. 368} ff.}:
\[\begin{gathered}(\nu-1/2, \nu)-(\nu+4, \nu+9/2),\quad (\nu, \nu+1/2)-(\nu+7/2, \nu+4);\\ \nu=0, 1, 2, 3.\end{gathered}\]
For it is easy to calculate that the generating substitutions corresponding to this pairing all belong, modulo 8, to the types (1). The fact that the polygon \(F_{48}\) is built from two polygons \(F_{24}\) of level four means in turn that the simplest way to get the closed surface \(F_{48}\) is to take a double covering of the sphere divided octahedrally. For \(p=2\), the two sheets must be joined at six branch points, and we see at once that these can lie nowhere but at the six vertices of the octahedron.

\NFolio{I}{653}From here the function-theoretic treatment of \(\Gamma_{48}\) almost takes care of itself. As a bivalent function on \(F_{48}\) we can take, for example, the Hauptmodul \(\mu\) of the preceding chapter, which then takes the values 0, \(\infty\), \(\pm 1\), \(\pm i\) at the six branch points just mentioned. By \Go{en-f-I-571}{p. 571} we conclude at once: \emph{The two quantities
\[\mu, \sqrt{\mu(\mu^4-1)}\tag{2}\]
form a full system of moduli for \(\Gamma_{48}\)}\Fn{Incidentally, the two quantities \({\mu_1}^2\mu_2\cdot\sqrt[4]{\Delta}\), \(\mu_1{\mu_2}^2\cdot\sqrt[4]{\Delta}\) give a more symmetrically constructed full system for \(\Gamma_{48}\).}. Under the substitutions of the finite \(G_{48}\) belonging to \(\Gamma_{48}\), \(\mu\) undergoes only 24 linear substitutions (in agreement with the theorem on this point on \Go{en-f-I-606}{p. 606}). By contrast, notice that in
\[\mu_3=\mu_1\sqrt[4]{\Delta},\quad \mu_4=\mu_2\sqrt[4]{\Delta}\tag{3}\]
we have two modular forms belonging to \(\Gamma_{48}\) \emph{that undergo a group of 48 binary substitutions holohedrically isomorphic to the inhomogeneous \(G_{48}\).} The system of the two modular functions of \(\Gamma_{48}\) therefore has the same simple character:
\[\mu_5=\frac{\mu_3g_2}{g_3},\quad \mu_6=\frac{\mu_4g_2}{g_3}.\]
In these two functions we have another full system of moduli for \(\Gamma_{48}\), for we can indeed express the two quantities (2) without difficulty as rational functions of \(\mu_5\) and \(\mu_6\) in the following form:
\[\mu=\frac{\mu_5}{\mu_6},\quad \sqrt{\mu(\mu^4-1)}=\frac{\mu_6}{9\sqrt{2}}\cdot\frac{\mu^{12}-33\mu^8-33\mu^4+1}{\mu^8+14\mu^4+1}.\]

The \(\Gamma_{48}\) is the first group of genus \(p>0\) that we have considered in detail, and we take this opportunity to bring its two integrals of the first kind explicitly into the discussion as well. Inserting a suitable numerical factor, we write them, following \Go{en-f-I-571}{p. 571}, in the form
\[j_1(\omega)=-\frac{3}{2\sqrt{2}}\int\frac{\mu d\mu}{\sqrt{\mu(\mu^4-1)}},\quad j_2(\omega)=-\frac{3}{2\sqrt{2}}\int\frac{d\mu}{\sqrt{\mu(\mu^4-1)}}.\]
We will now put them in a much more elegant form. First, from (1) \Go{en-f-I-618}{p. 618} and using (3), we find the following expression for the differential \(d\mu\):
\[d\mu=\frac{{\omega_2}^2d\omega}{4\pi i{\mu_2}^2}=\frac{-\sqrt{\Delta}(\omega_1d\omega_2-\omega_2d\omega_1)}{4\pi i{\mu_4}^2}.\]
\NFolio{I}{654}On the right we have replaced the differential \({\omega_2}^2d\omega\) by \(-(\omega_1d\omega_2-\omega_2d\omega_1)\); when \({\omega_2}^2d\omega\) is written this way, the invariance of this expression under homogeneous modular substitutions is immediately evident. On the other hand, (15) \Go{en-f-I-633}{p. 633} gives at once
\[\frac{1}{\sqrt{\mu(\mu^4-1)}}=\frac{{\mu_4}^3}{\sqrt{2\Delta}},\]
so the two integrals of \(\Gamma_{48}\) take the form
\[j_1=\frac{3}{16\pi i}\int\mu_3(\omega_1d\omega_2-\omega_2d\omega_1),\quad j_2=\frac{3}{16\pi i}\int\mu_4(\omega_1d\omega_2-\omega_2d\omega_1).\tag{4}\]

The numerical factors in the integrals are adjusted so that the coefficients of the first terms in the series expansions of \(j_1\), \(j_2\) in powers of \(r^{\frac{1}{8}}\) come out as simple as possible. Indeed, using (6) \Go{en-f-I-614}{p. 614}, we find the following expansions valid at \(\omega=i\infty\):
\[j_1=3r^{\frac{1}{8}}+\cdots,\quad j_2=2r^{\frac{3}{8}}+\cdots.\tag{5}\]
With these formulas, incidentally, we can also prove directly that the two integrals \(j_1\) and \(j_2\) given in (4) are everywhere finite in the polygon of \(\Gamma_{48}\). We are all the more glad to go through the argument because we will have occasion to use it again and again in similar circumstances. Notice first that the way the modular functions on the right-hand sides of (4) are constructed ensures that they cannot be discontinuous in the interior of the polygon, but at most at its cusps. At the cusp at \(\omega=i\infty\), however, they clearly remain finite by (5). To examine what happens next at \(\omega=\frac{\alpha}{\gamma}\), notice that since \(\mu_3\), \(\mu_4\) are reproduced linearly under modular substitutions, \(j_1\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)\) is a linear polynomial in the two quantities (4),
\[j_1\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=Aj_1(\omega)+Bj_2(\omega)+C,\]
with finite coefficients \(A\), \(B\), \(C\) independent of \(\omega\). The value of \(j_1\left(\frac{\alpha}{\gamma}\right)\) is therefore \(C\), that is, it is finite, and we at once find the analogous result for \(j_2\left(\frac{\alpha}{\gamma}\right)\). The functions (4) thus do indeed turn out to be finite throughout the polygon \(F_{48}\).

\NFolio{I}{655}We can now deal much more briefly with the second hyperelliptic case among the normal subgroups \(\Gamma_\mu\). This case was to be based on a \(\Gamma_{120}\) of class 10, which would therefore have genus \(p=5\). There is indeed a normal congruence group \(\Gamma_{120}\) of level ten that contains all substitutions congruent modulo 10 to one of the following:
\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 5\\ 5, & 6\end{pmatrix},\quad \begin{pmatrix}6, & 5\\ 5, & 1\end{pmatrix}.\tag{6}\]
It is thus contained in the principal congruence group of level five as a subgroup of index two. For this last reason the polygon \(F_{120}\) of \(\Gamma_{120}\) can again be made by doubling the complex of triangles shown in \Go{en-fig-1-083}{Fig. 83} (\Go{en-f-I-355}{p. 355}), with a suitable change in the way the edges are joined. The corresponding closed surface can be arranged as a double covering of the sphere divided icosahedrally, with the twelve branch points clearly at the twelve vertices of the icosahedron.

We can see at once that we have a hyperelliptic surface here. On it \(\zeta\) is clearly a bivalent function, and we have the theorem at once: \emph{The two quantities
\[\zeta, \sqrt{\zeta(\zeta^{10}+11\zeta^5-1)}\tag{7}\]
form a full system of moduli for the normal \(\Gamma_{120}\).} It may be enough to follow this by writing down just the five corresponding integrals of the first kind. We write them as
\[j_\alpha=\left(\alpha+\frac{1}{2}\right)\int\frac{\zeta^\alpha d\zeta}{\sqrt{\zeta(\zeta^{10}+11\zeta^5-1)}},\quad \alpha=0, 1, 2, 3, 4\]
and will transform them much as we did just now with the integrals of \(\Gamma_{48}\). From the relevant formulas in the preceding chapter we find
\[\begin{gathered}d\zeta=\frac{\omega_1d\omega_2-\omega_2d\omega_1}{10\pi i{\zeta_2}^2},\\ \frac{1}{\sqrt{\zeta(\zeta^{10}+11\zeta^5-1)}}=i{\zeta_2}^6\sqrt{\Delta},\end{gathered}\]
so the integrals take the new form
\[j_\alpha(\omega)=\frac{2\alpha+1}{20\pi}\int\zeta_1^\alpha\zeta_2^{4-\alpha}\cdot\sqrt{\Delta}\cdot(\omega_1d\omega_2-\omega_2d\omega_1).\tag{8}\]
Here again the numerical factors are chosen to make the first \NFolio{I}{656}coefficients of the series expansions in powers of \(r^{\frac{1}{10}}\) as simple as possible. At \(\omega=i\infty\) we have
\[j_\alpha=r^{\frac{2\alpha+1}{10}}+\cdots.\]
We hardly need add that from this we could again give a direct proof that our quantities are finite throughout the polygon \(F_{120}\)\Fn{For more on level ten, see the doctoral dissertation of the \Sp{editor} (Leipzig, 1885).}.

\SecHead{\SecMark{1-3-5-s2}{§ 2. The single-valued modular functions √[n]λ, √[n]1-λ, and so on}}{§ 2.}{The single-valued modular functions \(\sqrt[n]{\lambda}\), \(\sqrt[n]{1-\lambda}\), and so on.}
In the next few sections we will follow a quite different line of inquiry, which among other things will introduce us to several quantities that arise from the Galois Hauptmoduln and have long played an important part in the theory of elliptic functions. We start from the relation already given in (6) \Go{en-f-I-21}{p. 21},
\[\lambda:\lambda-1:1=(\mu^2-1)^2:(\mu^2+1)^2:-4\mu^2,\tag{1}\]
and will first make sure that it still agrees with the way we fixed the moduli \(\lambda\) and \(\mu\) in the preceding chapter. To that end, follow the distribution of values of the function \(\lambda\), which is four-valent on the polygon of the principal congruence group of level four (\Go{en-fig-1-082}{Fig. 82}, \Go{en-f-I-355}{p. 355}). As we can easily see, the four zeros of \(\lambda\) do in fact come together in pairs at \(\mu=+1\) and \(\mu=-1\), and the points of discontinuity come together in pairs at \(\mu=0\) and \(\mu=\infty\); from here it is easy to finish checking (1).

Now from (1) we get the two formulas
\[\sqrt{\lambda}=i\frac{\mu^2-1}{2\mu},\quad \sqrt{1-\lambda}=\frac{\mu^2+1}{2\mu},\tag{2}\]
which show that \(\sqrt{\lambda}\) and \(\sqrt{1-\lambda}\) are \emph{single-valued modular functions, specifically of level four}. The signs of \(\sqrt{\lambda}\) and \(\sqrt{1-\lambda}\), left in doubt at first by the square roots, are fixed uniquely by the expressions on the right of (2). Conversely, from the formulas (2) we get the following expression for \(\mu\):
\[\mu=-i\sqrt{\lambda}+\sqrt{1-\lambda}.\tag{3}\]
\NFolio{I}{657}The two quantities \(\sqrt{\lambda}\), \(\sqrt{1-\lambda}\), taken together, can therefore stand in place of \(\mu\) as \emph{a full system of moduli for the principal congruence group of level four}. They are then connected by the obvious relation
\[(\sqrt{\lambda})^2+(\sqrt{1-\lambda})^2=1,\]
which, in the sense of our general discussion on \Go{en-f-I-591}{p. 591} ff., we are to interpret as a circle (or conic) in single-valued correspondence with the polygon of \(\Gamma_{24}\).

Now it is very interesting \emph{that not only \(\sqrt{\lambda}\) and \(\sqrt{1-\lambda}\), but in general \(\sqrt[n]{\lambda}\), \(\sqrt[n]{1-\lambda}\) for every integer \(n\), are single-valued modular functions}, a result we can reach without difficulty from the branching theorem. Take \Go{en-fig-1-013}{Fig. 13}, \Go{en-f-I-72}{p. 72}, which pictures the \(\lambda\)-sphere for us, and imagine covering it \(n\) times in the way required, say, by \(\sqrt[n]{\lambda}\) to begin with. The \(n\) sheets are thus joined at just two branch points, at \(\lambda=0\) and \(\lambda=\infty\), and at each of them all \(n\) sheets pass cyclically into one another. If we return to our old names, points \(a\), \(b\), and \(c\), for the vertices of the triangles where \(J=1\), 0, \(\infty\), the whole picture is quite easy to see: on our \(n\)-sheeted surface there are \(3n\) points \(a\) in all, each surrounded by four elementary triangles, and then there are \(2n\) points \(b\), each surrounded by six triangles, while the points \(c\) fall into two kinds. First we have two points \(c\), the two branch points, each surrounded by \(4n\) elementary triangles, and then there are \(n\) further points (where \(\lambda=1\)), each surrounded by four triangles. \emph{By the branching theorem} (\Go{en-f-I-345}{p. 345}) \emph{this surface defines a subgroup \(\Gamma_{6n}\) of index \(6n\) and class \(2n\) in the modular group; it is at once seen to have genus \(p=0\) and to have \(\sqrt[n]{\lambda(\omega)}\) as its Hauptmodul}\Fn{The same argument applies at once to \(\sqrt[n]{1-\lambda}\); the group \(\Gamma_{6n}'\) of this Hauptmodul is simply \(\Gamma_{6n}'=S^{-1}\Gamma_{6n}S\).}.

To get a fundamental polygon for this \(\Gamma_{6n}\), we must spread out the \(n\)-sheeted surface just described in the \(\omega\) half-plane. Let us use the drawing in \Go{en-fig-1-012}{Fig. 12} (\Go{en-f-I-70}{p. 70}) for the \(\lambda\)-plane and take the negative real axis as the branch cut, so that crossing it takes us from each sheet to \NFolio{I}{658}the next! If we now cut along this branch cut through all the sheets, so as to bend each of the \(n\) sheets thus separated back into a polygon \(F_6\) of the principal congruence group of level two, then to get the polygon \(F_{6n}\) we must lay these polygons \(F_6\) side by side along the boundary curves that correspond on each sheet to the upper and lower banks of the negative \(\lambda\)-axis. But to turn the sheets back into the corresponding polygons \(F_6\), we still have to cut each sheet separately along the positive \(\lambda\)-axis between 0 and 1. This gives two semicircular boundary curves for each \(F_6\), and they are therefore to be taken as belonging together\Fn{Cf. the reverse process of turning a polygon \(F_6\) into the \(\lambda\)-plane, described on \Go{en-f-I-294}{p. 294} ff.}. The \(n\) polygons now lie right next to one another, as \Go{en-fig-1-100}{Fig. 100} shows for the particular case \(n=3\). Besides the pairing of the lower boundary curves already indicated in the figure, we must now also assign to each other the two straight lines that close off the whole polygon on the right and left.

\Figure{1-100}{Fig.~100.}
From \Go{en-fig-1-100}{Figure 100} we now calculate at once a system of generators for the subgroup \(\Gamma_{6n}\): \emph{\(\Gamma_{6n}\) can be generated by the substitution \(S^{2n}\) together with the following \(n\) further substitutions:
\[\omega'=\frac{(4\nu+3)\omega-(8\nu^2+8\nu+2)}{2\omega-(4\nu+1)},\quad \nu=0, 1, 2,\cdots, (n-1).\tag{4}\]
} The generators of \(\Gamma_{6n}'\), the group belonging to \(\sqrt[n]{1-\lambda}\), come simply from transforming the substitutions just given by the operation \(S\), as the note on the preceding page tells us.

Our way of making higher Hauptmoduln by taking roots of \(\lambda\) has, incidentally, a quite general meaning. Suppose we have any subgroup \(\Gamma_\mu\) of genus \(p=0\). \NFolio{I}{659}Choose at will two points \(c\) of the triangle tessellation on the closed surface \(F_\mu\), and fix the corresponding Hauptmodul \(\tau\) so that \(\tau=0\) at one of these points and \(\tau=\infty\) at the other. Now, just as before for \(\sqrt[n]{\lambda}\), we see that the surface belonging to \(\sqrt[n]{\tau}\) is \(n\)-sheeted over the \(\tau\)-plane and carries a division into \(2n\mu\) elementary triangles that satisfies the branching theorem throughout. Hence the theorem: \emph{Along with \(\tau\), \(\sqrt[n]{\tau}\) is a single-valued modular function for every positive number \(n\), and is the Hauptmodul of a subgroup \(\Gamma_{n\mu}\) of index \(n\mu\) and genus \(p=0\).}\Fn{For brevity, we leave aside the generalization to \(p>0\) here.}

Let us note one particular case: \(\sqrt[3]{\xi-1}\) is the Hauptmodul of a \(\Gamma_{36}\) of genus zero whose generators, besides \(S^9\), are the following substitutions:
\[\begin{gathered}\omega'=\frac{(3\nu+1)\omega-3\nu^2}{3\omega-(3\nu-1)},\quad \nu=1, 2, 4, 5, 7, 8;\\ \omega'=\frac{(3\nu+8)\omega-(3\nu^2+9\nu+3)}{3\omega-(3\nu+1)},\quad \nu=0, 3, 6.\end{gathered}\tag{5}\]
The two Hauptmoduln \(\sqrt[3]{\xi-\varrho}\) and \(\sqrt[3]{\xi-\varrho^2}\) are conjugate to \(\sqrt[3]{\xi-1}\); the generators of the corresponding subgroups come from (5) by transformation by \(S^2\) and \(S\) respectively.

\SecHead{\SecMark{1-3-5-s3}{§ 3. Enumeration of all the congruence moduli among the quantities √[n]λ and so on}}{§ 3.}{Enumeration of all the congruence moduli among the quantities \(\sqrt[n]{\lambda}\) and so on.}
In the course of our present study we generally start with subgroups \(\Gamma_\mu\) of the modular group and infer the existence of corresponding modular functions, but in the preceding section we went in just the opposite direction. There, for example, we formed the single-valued modular functions \(\sqrt[n]{\lambda}\) directly by taking roots of the Galois Hauptmodul of level two, and only afterward did we reach a complete definition of the corresponding \(\Gamma_{6n}\), at least in the sense that we gave its generators. But as we know, that is still far from giving us a complete picture of the arithmetic character of these subgroups \(\Gamma_{6n}\). All the more pressing now is the question of how to define all the substitutions of each \(\Gamma_{6n}\) directly and exhaustively by their number-theoretic characteristics. \NFolio{I}{660}From our remarks on p. 418 you will expect that we cannot give a complete solution to this problem at present, and in fact we must keep within much narrower bounds in what we actually work out. We will only decide which of the subgroups found in the preceding section are congruence groups. We can also put this by saying \emph{that we want to identify the congruence moduli that can be found by taking roots of the Galois Hauptmoduln.}

To simplify the solution, let us first go through the following argument. Let \(n_1\) and \(n_2\) be any two relatively prime numbers. We can always find two integers \(a\), \(b\) satisfying the equation \(an_1+bn_2=1\), and for these we have
\[\left(\sqrt[n_1]{\lambda}\right)^b\left(\sqrt[n_2]{\lambda}\right)^a=\sqrt[n_1n_2]{\lambda}.\tag{1}\]
From this equation we see that every substitution contained in both subgroups \(\Gamma_{6n_1}\) and \(\Gamma_{6n_2}\) belonging to \(\sqrt[n_1]{\lambda}\) and \(\sqrt[n_2]{\lambda}\) also transforms \(\sqrt[n_1n_2]{\lambda}\) into itself, that is, belongs to the corresponding \(\Gamma_{6n_1n_2}\). Conversely, every operation of \(\Gamma_{6n_1n_2}\) will of course belong to both \(\Gamma_{6n_1}\) and \(\Gamma_{6n_2}\), so we can simply define \(\Gamma_{6n_1n_2}\) as the common subgroup of \(\Gamma_{6n_1}\) and \(\Gamma_{6n_2}\). Thus we will have fully determined the arithmetic character of \(\Gamma_{6n_1n_2}\) once we have done so for the subgroups \(\Gamma_{6n_1}\) and \(\Gamma_{6n_2}\) separately, and for that reason we need examine directly only the subgroups \(\Gamma_{6n}\) for which \(n\) is a prime power \(q^\alpha\). In doing this, we will also draw on our general discussion on \Go{en-f-I-416}{p. 416} ff.

For the calculation it is convenient to replace \(\Gamma_{6n}\), generated by the operations (4) \Go{en-f-I-658}{p. 658}, by its conjugate subgroup \(\Gamma_{6n}'=TS^{-1}\Gamma_{6n}ST\), which is generated by composing and repeating the operations \((TS^{2n}T)\) and
\[v_\nu(\omega)=\frac{(4\nu+1)\omega-2}{8\nu^2\omega-(4\nu-1)},\quad \nu=0, 1, 2,\cdots, (n-1).\tag{2}\]
As far as the general congruence character is concerned, what holds for \(\Gamma_{6n}\) holds just as well for \(\Gamma_{6n}'\). Now if \(\Gamma_{6n}'\) is a congruence group at all, its level is \(2n\) or a divisor of \(2n\), as was shown on \Go{en-f-I-417}{p. 417}. Let \(n=q^\alpha\) and take \(q\) first to be any odd prime. We must then reduce the operations (2) modulo \(2q^\alpha\) to see what subgroup of the corresponding \NFolio{I}{661}\(G_{\mu(2q^\alpha)}\) they generate. Here, then, is a first important result: \emph{modulo 2 the substitutions \((2)\) are all congruent to the identity, whereas modulo \(q^\alpha\) they generate all \(\mu(q^\alpha)\) different types.} The first assertion is obvious. We prove the second by constructing from (2) two substitutions congruent to \(S\) and \(T\) modulo \(q^\alpha\) (cf. \Go{en-f-I-417}{p. 417}, bottom). In fact, as an easy calculation shows,
\[{v_0}^{-\frac{1}{2}}\equiv S,\quad {v_0}^{\frac{3}{2}}{v_{\frac{1}{4}}}^2{v_0}^{-\frac{1}{2}}\equiv T, \Mod{q^\alpha}\FnM\]\FnT{Here again \(\frac{a}{b}\) denotes the integer that, when multiplied by \(b\), gives a residue congruent to \(a\) modulo \(q^\alpha\).}
In this situation, a glance at the discussion on \Go{en-f-I-402}{p. 402} ff. shows that the subgroup of \(G_{\mu(2q^\alpha)}\) generated by (2) is the \(G_{\mu(q^\alpha)}\) consisting of all the operations of \(G_{\mu(2q^\alpha)}\) congruent to the identity modulo 2. \emph{Thus the only restriction on \(\Gamma_{6q^\alpha}\) modulo \(2q^\alpha\) is that its substitutions are congruent to 1 modulo 2.} So \(\Gamma_{6q^\alpha}\) is certainly not a congruence group.

It remains to examine the case \(n=2^\alpha\), in which we will have to reduce the operations (2) modulo \(2^{\alpha+1}\). Assume first that \(\alpha>3\). Recall that the \(G_{\mu(2^{\alpha+1})}\) of level \(2^{\alpha+1}\) contains eight substitutions in all congruent to the identity modulo \(2^\alpha\), namely:
\[V\equiv\begin{pmatrix}1+e_12^\alpha, & e_22^\alpha\\ e_32^\alpha, & 1-e_12^\alpha\end{pmatrix},\quad e_1, e_2, e_3=0, 1.\tag{3}\]
They form a subgroup \(G_8\) of \(G_{\mu(2^{\alpha+1})}\) (cf. \Go{en-f-I-412}{p. 412}). Any congruence group of level \(2^{\alpha+1}\) that contains the \(G_8\) of substitutions (3) can therefore already be characterized completely by congruences modulo \(2^\alpha\). In fact, we can easily construct the eight types (3) modulo \(2^{\alpha+1}\) from the operations (2). First we calculate
\[v_\nu^\tau(\omega)=\frac{(4\nu\tau+1)\omega-2\tau}{8\nu^2\tau\omega-(4\nu\tau-1)},\tag{4}\]
and then with this formula a very short calculation verifies the following congruences modulo \(2^{\alpha+1}\):
\[\begin{gathered}{v_0}^{2^{\alpha-1}}\equiv\begin{pmatrix}1, & 2^\alpha\\ 0, & 1\end{pmatrix},\quad v_{2^{\alpha-2}}{v_0}^{-1}\equiv\begin{pmatrix}1+2^\alpha, & 0\\ 0, & 1+2^\alpha\end{pmatrix},\\ v_0^{-2^{\alpha-4}}v_2^{-2^{\alpha-4}}v_1^{2^{\alpha-3}}\equiv\begin{pmatrix}1, & 0\\ 2^\alpha, & 1\end{pmatrix},\FnM\end{gathered}\]\FnT{For \(\alpha=4\), however, the type \(\begin{pmatrix}1, & 2^\alpha\\ 2^\alpha, & 1\end{pmatrix}\) appears on the right-hand side of the last congruence; this does not affect the conclusions that follow in the text.}
\NFolio{I}{662}By composing these we do indeed get the whole \(G_8\) of operations (3). Thus, when reduced modulo \(2^{\alpha+1}\), \(\Gamma_{6\cdot 2^\alpha}\) is subject at most to restrictions that can already be stated in full modulo \(2^\alpha\). But if we reduce the generators of \(\Gamma_{6\cdot 2^\alpha}\) modulo \(2^\alpha\), then, provided \(\alpha-1>3\) still holds, we can go through exactly the same argument as before and find that whatever restrictions may hold modulo \(2^\alpha\) can already be expressed exhaustively modulo \(2^{\alpha-1}\). We continue in this way until we finally reach the modulus \(2^{3+1}=16\). Here we must again examine the case directly, and for now we note the theorem: \emph{If \(\Gamma_{6\cdot 2^\alpha}\) for \(\alpha>3\) is restricted at all by congruences of our kind, then the corresponding modulus is \(16\).}

So we now have to reduce the operations (2) modulo 16. Here they generate the following 32 types, with \(\tau\) still arbitrary:
\[\begin{pmatrix}1, & 2\tau\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 2\tau\\ 8, & 13\end{pmatrix},\quad \begin{pmatrix}9, & 2\tau\\ 0, & 9\end{pmatrix},\quad \begin{pmatrix}13, & 2\tau\\ 8, & 5\end{pmatrix}, \Mod{16}.\tag{5}\]
These specify a \(G_{32}\) within the corresponding \(G_{1536}\)\Fn{Cf. the table on \Go{en-f-I-398}{p. 398}.} and \emph{thus define a congruence group \(\Gamma_{48}\) of level sixteen.} But this group, as we see, cannot be described completely modulo 8 alone, and is instead a group of exact level 16. Now for \(n=8\) the \(\Gamma_{6n}\) is precisely a subgroup of index 48, \emph{so \(\Gamma_{6\cdot 8}\) coincides exactly with the congruence group of level sixteen defined by \((5)\)} (cf. the main theorem on \Go{en-f-I-417}{p. 417}). And we see at once that \emph{\(\Gamma_{6\cdot 4}\) is a congruence group of level eight containing all substitutions congruent modulo \(8\) to}
\[\begin{pmatrix}1, & 2\tau\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 2\tau\\ 0, & 5\end{pmatrix}.\tag{6}\]
And further: \emph{\(\Gamma_{6\cdot 2}\) is a congruence group of level four containing all substitutions congruent modulo \(4\) to}
\[\begin{pmatrix}1, & 2\tau\\ 0, & 1\end{pmatrix}.\tag{7}\]

Putting together all that we have done in this section, we get the main theorem: \emph{Among all the groups \(\Gamma_{6\cdot n}\) defined in the preceding section, only the four for \(n=1,\penalty300  2,\penalty300  4,\penalty300  8\) are congruence groups; \NFolio{I}{663}all the others are restricted by congruences with respect to fixed moduli only to the extent that each is contained in a particular one of the congruence groups \(\Gamma_6\), \(\Gamma_{12}\), \(\Gamma_{24}\), \(\Gamma_{48}\) just listed.} In other words: \emph{Among the infinitely many modular functions \(\sqrt[n]{\lambda}\), besides \(\lambda\) itself, only the three \(\sqrt{\lambda}\), \(\sqrt[4]{\lambda}\), \(\sqrt[8]{\lambda}\) are congruence moduli; we must call all the others non-congruence moduli}\Fn{The first announcement of this result appears (without proof) in Klein’s note, already cited several times: \emph{Zur Theorie der elliptischen Modulfunctionen}, Math. Ann. vol. 17 (1879). Proofs of this theorem were later supplied by Mr. Pick (cf. his paper \emph{Über gewisse ganzzahlige lineare Substitutionen, welche sich nicht durch algebraische Congruenzen erklären lassen}, Math. Ann. vol. 28, 1886, which we have drawn on in the text), and also by the \Sp{editor} in the work cited on \Go{en-f-I-418}{p. 418}.}. \emph{The same theorems hold for \(\sqrt[n]{1-\lambda}\).}

For the other modular functions that arise by taking roots of the Galois Hauptmoduln, we can ask the corresponding questions at once and answer them by the same means. We set out the results of these investigations at once: \emph{Of the modular functions \(\sqrt[n]{\xi-1}\), \(\sqrt[n]{\xi-\varrho}\), \(\sqrt[n]{\xi-\varrho^2}\) arising from the Hauptmodul of level three, only those for \(n=3\) are congruence moduli, and they are of level nine; the \(\Gamma_{36}\) belonging to \(\sqrt[3]{\xi-1}\) consists of all substitutions congruent modulo \(9\) to}
\[\begin{pmatrix}4, & -3\tau\\ 3\tau, & 7\end{pmatrix},\quad \begin{pmatrix}7, & -3\tau\\ 3\tau, & 4\end{pmatrix},\quad \begin{pmatrix}1, & -3\tau\\ 3\tau, & 1\end{pmatrix},\quad \tau=0, 1, 2.\tag{8}\]
\emph{Of all the roots formed from \(\mu\), only the three conjugate roots \(\sqrt{\mu}\), \(\sqrt{\frac{\mu+1}{\mu-1}}\), \(\sqrt{\frac{\mu+i}{\mu-i}}\) are congruence moduli, and they are of level eight; the \(\Gamma_{48}\) belonging to \(\sqrt{\mu}\) is defined by}
\[\begin{pmatrix}1, & 0\\ 4, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 4\\ 4, & 5\end{pmatrix},\quad \begin{pmatrix}5, & 4\\ 0, & 5\end{pmatrix},\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix}, \Mod{8}.\tag{9}\]
\emph{All the modular functions that can be constructed from \(\zeta\) by the rule worked out on p. \(659\) are non-congruence moduli.}

\SecHead{\SecMark{1-3-5-s4}{§ 4. A closer study of the congruence moduli √[8]λ, √[8]1-λ}}{§ 4.}{A closer study of the congruence moduli \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1-\lambda}\).}
The moduli \(\sqrt[4]{\lambda}\), \(\sqrt[8]{\lambda}\) found in the preceding section are the ones that have long been studied almost to the exclusion of all others in the traditional theory of elliptic functions. It may seem surprising that in developing \NFolio{I}{664}that theory one found reason to stop at precisely the eighth root of \(\lambda\) and not consider the sixteenth or any other, especially since they are \emph{all} single-valued functions of the period ratio \(\omega\). The theorems of the preceding section explain this: \emph{Of all the roots of \(\lambda\), only \(\sqrt{\lambda}\), \(\sqrt[4]{\lambda}\), \(\sqrt[8]{\lambda}\) are congruence moduli;} and indeed we may assert \emph{that all the single-valued functions of the period ratio \(\omega\) that occur as necessary parts of the arguments in the traditional theory are, and must be, congruence moduli.}

Mr. Hermite was the first to study these moduli in particular detail as single-valued functions of \(\omega\)\Fn{In his paper \emph{Sur la résolution de l'équation du cinquième degré\Qm{9}}, Comptes rendus, vol. 46, p. 508--515 (1858). Of the principal works that followed up Hermite’s results, the one closest to them in time is Stephen Smith’s paper, \emph{Report on the theory of numbers}, Part VI, Reports of the British Association for the advancement of sciences 1865. In it the substitutions that transform \(\sqrt[8]{\lambda}\), \(\sqrt[4]{\lambda}\), and so on into themselves are characterized modulo 16, 8, and so on. St. Smith had already recognized the converse as well, which interests us here: if two numerical values \(\omega\) with positive imaginary part have the same value of \(\sqrt[8]{\lambda}\), \(\sqrt[4]{\lambda}\), and so on, they must be linked by one of the substitutions characterized modulo 16 or 8, and so on, as the case may be. As we see, this states a characteristic feature of the quantities \(\sqrt[8]{\lambda}\) and so on as \emph{Hauptmoduln} of their subgroup. We may infer, incidentally, from occasional remarks by Hermite that the ways of thinking in the traditional theory of elliptic functions give too little preparation for this theorem, so that it comes as a surprise [cf. his note on a paper by Fuchs in Crelle's Journal vol. 83, p. 29 (1877), as well as Dedekind’s explanations there].}\Qt{9}{“On the solution of the equation of the fifth degree”}. To look a little more closely at this work from the point of view of our theory, let us first relate Hermite’s notation, and the other notation in common use, to our own. For the calculation, incidentally, it is easier to use \(\sqrt[8]{-\lambda}\) in place of \(\sqrt[8]{\lambda}\). We fix this modulus once and for all by requiring its values on the imaginary \(\omega\)-axis to be real and positive. Among the moduli conjugate to \(\lambda\) are, for example, \(1-\lambda\) and \(\frac{\lambda}{\lambda-1}\); and to give our discussion the proper symmetry, as we will soon see, we must set alongside \(\sqrt[8]{\lambda}\) both \(\sqrt[8]{1-\lambda}\) and \(\sqrt[8]{\frac{\lambda}{\lambda-1}}\). We fix the last two \NFolio{I}{665}moduli as well by requiring them to be real and positive on the imaginary \(\omega\)-axis. Thus in the limit at \(\omega=i\infty\) (cf. 5 \Go{en-f-I-614}{p. 614}) we have in particular
\[\sqrt[8]{-\lambda}=\frac{1}{\sqrt{2}}r^{-\frac{1}{16}},\quad \sqrt[8]{1-\lambda}=\frac{1}{\sqrt{2}}r^{-\frac{1}{16}},\quad \sqrt[8]{\frac{\lambda}{\lambda-1}}=1.\tag{1}\]
Now we write
\[\varphi(\omega)=\frac{1}{\sqrt[8]{1-\lambda}},\quad \psi(\omega)=\sqrt[8]{\frac{\lambda}{\lambda-1}},\quad \chi(\omega)=\sqrt[8]{-\lambda},\tag{2}\]
so that \(\varphi\) and \(\psi\) give us Hermite’s notation exactly\Fn{Cf. also Königsberger, \emph{Vorlesungen über die Theorie der elliptischen Functionen} (Leipzig, 1874) vol. II lecture 27, as well as a related earlier paper in volume 3 of Mathem. Annalen (1871). We must point out explicitly here that the notation \(\chi\), which suggests itself in the text, is used in several different senses in the works just cited. By \(\chi\) Hermite means the cube root \(\sqrt[3]{\varphi\psi}\), a quantity we will soon return to in detail; Königsberger calls the product \(\varphi\psi\) itself \(\chi\). But if we want \(\varphi\), \(\psi\), \(\chi\) to be three conjugate moduli in our sense, then by \(\chi\) we must mean, as in the text, the quotient \(\frac{\psi}{\varphi}\). --- Cf. also the paper by Schläfli in vol. 72 of Crelle's Journ., which we will cite in more detail in the next section; the notation there is again Hermite’s.}, while we must add \(\chi(\omega)\), as we said, for symmetry. Now the quantities \(\varphi\) and \(\psi\) are none other than the moduli usually denoted by \(\sqrt[4]{k}\) and \(\sqrt[4]{k'}\), where \(k^2\) means the so-called Legendre integral modulus and \(k'^2\) the complementary modulus \(k'^2=1-k^2\)\Fn{Cf. the remarks on \Go{en-f-I-26}{p. 26}.}. Let us therefore keep the following formulas in mind for later use:
\[\sqrt[4]{k}=\frac{1}{\sqrt[8]{1-\lambda}},\quad \sqrt[4]{k'}=\sqrt[8]{\frac{\lambda}{\lambda-1}},\quad \sqrt[4]{\frac{k'}{k}}=\sqrt[8]{-\lambda}.\tag{3}\]

We should certainly begin a detailed study of the moduli \(\varphi\), \(\psi\), \(\chi\) by going back to their congruence groups of level sixteen and index 48. Let us call these groups \(\Gamma_{48}\), \(\Gamma_{48}'\), \(\Gamma_{48}''\) respectively. Now recall that \(\lambda\) is transformed by the operation \(T\) into \(\frac{1}{\lambda}\), and by \(S\) into \((1-\lambda)\). It follows that, up to a root of unity, \NFolio{I}{666}\(\varphi\) goes over into \(\psi\) under \(T\) and into \(\frac{1}{\chi}\) under \(S\), and we conclude that the following relations hold between our three groups:
\[\Gamma_{48}'=T^{-1}\Gamma_{48}T,\quad \Gamma_{48}''=S^{-1}\Gamma_{48}S.\tag{4}\]
Now \(\Gamma_{48}''\) is the subgroup of \(\sqrt[8]{\lambda}\) itself, which in the preceding section we replaced, as you will recall, by the subgroup \(TS^{-1}\Gamma_{48}''ST\). What we met in (5) \Go{en-f-I-662}{p. 662} is therefore our present \(\Gamma_{48}'\); we construct the other two groups from it using our present equation (4). It will be especially useful, moreover, that we can write the substitutions of our subgroups in a simple form using the Legendre symbol \(\left(\frac{2}{a}\right)\). We have, in fact:
\[\left.\begin{aligned}\Gamma_{48}:\quad v_{a,b}&\equiv\begin{pmatrix}a, & 4-4\left(\frac{2}{a}\right)\\ 2b, & a+4-4\left(\frac{2}{a}\right)\end{pmatrix},\\ \Gamma_{48}':\quad v_{a,b}'&\equiv\begin{pmatrix}a, & 2b\\ 4-4\left(\frac{2}{a}\right), & a+4-4\left(\frac{2}{a}\right)\end{pmatrix},\\ \Gamma_{48}'':\quad v_{a,b}''&\equiv\begin{pmatrix}a+2b, & -2b\\ 2b, & a-2b+4-4\left(\frac{2}{a}\right)\end{pmatrix},\end{aligned}\right\}\Mod{16},\tag{5}\]
where the first of the two numbers \(a\), \(b\) must be odd, while the other is arbitrary. Indeed, check that the 32 substitutions \(v_{a,b}'\) distinct modulo 16 are precisely those given in (5) \Go{en-f-I-662}{p. 662}. The operations \(v_{a,b}\) and \(v_{a,b}''\) then follow by transformation by \(T\) and \(S\).

Now check the following theorem by direct calculation: both \(S\) and \(T\) permute the three groups (5), so they form a system of three (and no more) conjugate subgroups. This is why, alongside the Hauptmoduln \(\varphi\) and \(\psi\), we had to put \(\chi\) as a third. Each of our groups (4) must therefore be relatively normal in a subgroup of index three. In the resulting \(\Gamma_3\), \(\Gamma_3'\), \(\Gamma_3''\) it is easy to recognize the three conjugate subgroups of level two that correspond to the three cyclic \(G_2\) within the dihedral group \(G_6\). The three groups in question are defined by: \NFolio{I}{667}\[\left.\begin{aligned}\Gamma_3&:\quad \begin{pmatrix}1, & 0\\ 1, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\\ \Gamma_3'&:\quad \begin{pmatrix}1, & 1\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\\ \Gamma_3''&:\quad \begin{pmatrix}0, & -1\\ 1, & 0\end{pmatrix},\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\end{aligned}\right\}\Mod{2}.\tag{6}\]
Indeed, it is also easy to check directly that \(\Gamma_{48}\) is permutable with the operations of \(\Gamma_3\), and so on.

By our general discussion on \Go{en-f-I-603}{p. 603} (bottom), reducing \(\Gamma_3\) with respect to \(\Gamma_{48}\) leaves a finite \(G_{16}\), and in this way the groups (5) give us three groups in all, \(G_{16}\), \(G_{16}'\), \(G_{16}''\), of the same type. Now, since we are dealing here with \(\Gamma_{48}\) of genus \(p=0\), this type must be one of those that occur in the theory of the regular solids. We are therefore dealing with either cyclic or dihedral \(G_{16}\). We will see at once that the latter is the case and that, for \(\varphi\), for example, the \(G_{16}\) in question is represented by the substitutions
\[\varphi'=e^{\frac{\nu\pi i}{4}}\varphi,\quad \varphi'=\frac{e^{\frac{\nu\pi i}{4}}}{\varphi}.\tag{7}\]
But first we must look more closely at how our moduli behave under arbitrary modular substitutions, which we will do in the next section.

\SecHead{\SecMark{1-3-5-s5}{§ 5. Behavior of φ, ψ, χ under arbitrary modular substitutions}}{§ 5.}{Behavior of \(\varphi\), \(\psi\), \(\chi\) under arbitrary modular substitutions.}
It is quite easy, first of all, to find out how our three familiar moduli behave under the generating substitutions \(S\) and \(T\): we need only go back to the behavior of \(\lambda\) itself, using what was said in the preceding section. To work out one example, by (7) \Go{en-f-I-615}{p. 615} we have the formula \(-\lambda(\omega+1)=-(1-\lambda(\omega))\), and so, taking the eighth root and using (2) \Go{en-f-I-665}{p. 665}, we get
\[\chi(\omega+1)=\frac{\sqrt[8]{-1}}{\varphi(\omega)}.\]
To determine the still unknown value of the 16\textsuperscript{th} root of unity \(\sqrt[8]{-1}\), we use (1) \Go{en-f-I-665}{p. 665} to calculate the approximate values of the left- and right-hand sides of the last equation at \(\omega=i\infty\) \NFolio{I}{668}and by comparing them find \(\sqrt[8]{-1}=e^{-\frac{\pi i}{8}}\). All told, considerations of this kind give the six formulas
\[\begin{gathered}\varphi(\omega+1)=\frac{e^{\frac{\pi i}{8}}}{\chi(\omega)},\quad \psi(\omega+1)=\frac{1}{\psi(\omega)},\quad \chi(\omega+1)=\frac{e^{-\frac{\pi i}{8}}}{\varphi(\omega)},\\ \varphi\left(\frac{-1}{\omega}\right)=\psi(\omega),\quad \psi\left(\frac{-1}{\omega}\right)=\varphi(\omega),\quad \chi\left(\frac{-1}{\omega}\right)=\frac{1}{\chi(\omega)},\end{gathered}\tag{1}\]
and then by repeating \(S\) we get
\[\begin{gathered}\varphi(\omega+2b)=e^{\frac{b\pi i}{4}}\varphi(\omega),\quad \psi(\omega+2b)=\psi(\omega),\\ \chi(\omega+2b)=e^{-\frac{b\pi i}{4}}\chi(\omega).\end{gathered}\tag{2}\]
This already confirms what we said at the end of the preceding section, in particular the formulas (7) there.

To make our discussion more general, let \(V=\begin{pmatrix}\alpha, & \beta\\ \gamma, & \delta\end{pmatrix}\) be a substitution congruent to the identity modulo 2. We then have, to begin with \(\varphi\),
\[\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=e^{\frac{\nu\pi i}{4}}\varphi(\omega).\tag{3}\]
Here \(\nu\) denotes an integer that depends unambiguously on the coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of the substitution. We ask how this dependence of \(\nu\) can be expressed, and in particular whether, much as for \(\sqrt[3]{\Delta}\) and \(\sqrt[4]{\Delta}\), the number \(\nu\) might be written as an integral rational function of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). First note: \emph{If \(\varphi\) were a non-congruence modulus, then this simplest way for \(\nu\) to depend on \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) would certainly be ruled out; it thus appears as a characteristic feature of a congruence modulus.} For if \(\nu\) is an integral rational function of the coefficients, substitutions congruent modulo 16 will clearly give the same \(e^{\frac{\nu\pi i}{4}}\), which confirms our assertion.

Now it is quite easy actually to give the desired expression for \(\nu\). Let us write (3) a little more briefly, say, as \(\varphi(V(\omega))=\varkappa\varphi(\omega)\), and apply to \(\omega\) the particular operation of \(\Gamma_{48}\) that, following (5) \Go{en-f-I-666}{p. 666}, we denote by \(v_{\delta,-\frac{1}{2}\gamma}\). On the right \(\varphi(\omega)\) is transformed straight into itself, while on the left we at once reduce the resulting substitution \(Vv_{\delta,-\frac{1}{2}\gamma}\) modulo 16. This gives: \NFolio{I}{669}\[\varphi\left(\omega+\beta\delta+4\left[1-\left(\frac{2}{\delta}\right)\right]\right)=\varkappa\varphi(\omega).\]
But the value of the left-hand side comes straight from (2), so by comparison we see at once what \(\varkappa\) is:
\[\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\left(\frac{2}{\delta}\right)e^{\frac{\pi i}{8}\beta\delta}\varphi(\omega).\]
To arrive directly at Hermite’s formula, we now apply to \(\omega\) the operation inverse to \(V\), namely \(V^{-1}\), and then in place of \(-\delta\) and \(-\alpha\) write \(\alpha\) and \(\delta\) again. This gives
\[\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\left(\frac{2}{\alpha}\right)e^{\frac{\pi i}{8}\alpha\beta}\varphi(\omega),\tag{4}\]
the formula we wanted.

Let us repeat that formula (4) is valid under the conditions \(\alpha\equiv\delta\equiv 1\), \(\beta\equiv\gamma\equiv 0, \Mod{2}\); but by combining (1) and (4) suitably, we can very easily work out corresponding formulas for the other five types of substitutions incongruent modulo 2. For example, apply the operation \(T\) to \(\omega\) in (4) and use (1) to find
\[\varphi\left(\frac{\beta\omega-\alpha}{\delta\omega-\gamma}\right)=\left(\frac{2}{\alpha}\right)e^{\frac{\pi i}{8}\alpha\beta}\psi(\omega).\]
On renaming the coefficients of the substitution we get at once
\[\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\left(\frac{2}{\beta}\right)e^{-\frac{\pi i}{8}\alpha\beta}\psi(\omega).\]
This formula clearly holds under the condition \(\alpha\equiv\delta\equiv 0\), \(\beta\equiv\gamma\equiv 1, \Mod{2}\). Or, to give another example, apply the substitution \(S\) to (4). It gives
\[\varphi\left(\frac{\alpha\omega+\alpha+\beta}{\gamma\omega+\gamma+\delta}\right)=\left(\frac{2}{\alpha}\right)e^{\frac{\pi i}{8}(\alpha\beta+1)}\frac{1}{\chi(\omega)}.\]
Again, on changing the notation and using
\[\left(\frac{2}{\alpha}\right)=e^{\frac{\pi i}{8}(1-\alpha^2)},\]
we get the formula
\[\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=e^{\frac{\pi i}{8}\alpha\beta}\frac{1}{\chi(\omega)},\]
which now clearly holds for \(\alpha\equiv\beta\equiv\delta\equiv 1\), \(\gamma\equiv 0, \Mod{2}\). The three types still outstanding follow just as easily, and we put all the results together here in a table: \NFolio{I}{670}\[\left\{\begin{aligned}&\alpha\equiv\delta\equiv 1,\quad \beta\equiv\gamma\equiv 0;& &\varphi'=\left(\frac{2}{\alpha}\right)e^{\frac{\pi i}{8}\alpha\beta}\varphi,\\ &\alpha\equiv\gamma\equiv\delta\equiv 1,\quad \beta\equiv 0;& &\varphi'=\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{8}\alpha\beta}\frac{1}{\varphi},\\ &\alpha\equiv\delta\equiv 0,\quad \beta\equiv\gamma\equiv 1;& &\varphi'=\left(\frac{2}{\beta}\right)e^{-\frac{\pi i}{8}\alpha\beta}\psi,\\ &\alpha\equiv 0,\quad \beta\equiv\gamma\equiv\delta\equiv 1;& &\varphi'=\left(\frac{2}{\beta}\right)e^{\frac{\pi i}{8}\alpha\beta}\frac{1}{\psi},\\ &\alpha\equiv\beta\equiv\gamma\equiv 1,\quad \delta\equiv 0;& &\varphi'=e^{-\frac{\pi i}{8}\alpha\beta}\chi,\\ &\alpha\equiv\beta\equiv\delta\equiv 1,\quad \gamma\equiv 0;& &\varphi'=e^{\frac{\pi i}{8}\alpha\beta}\frac{1}{\chi},\end{aligned}\right.\tag{5}\]
where the congruences are all modulo 2. By using \(\varphi\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\psi\left(\frac{\gamma\omega+\delta}{-\alpha\omega-\beta}\right)\), we get corresponding formulas for \(\psi\) from (5) at once. Keeping the order just used for the types of substitutions incongruent modulo 2, these are the six formulas:
\[\left\{\begin{aligned}&\psi'=\left(\frac{2}{\delta}\right)e^{-\frac{\pi i}{8}\gamma\delta}\psi,& &\psi'=e^{-\frac{\pi i}{8}\gamma\delta}\chi,& &\psi'=\left(\frac{2}{\gamma}\right)e^{\frac{\pi i}{8}\gamma\delta}\varphi,\\ &\psi'=e^{\frac{\pi i}{8}\gamma\delta}\frac{1}{\chi},& &\psi'=\left(\frac{2}{\gamma}\right)e^{-\frac{\pi i}{8}\gamma\delta}\frac{1}{\varphi},& &\psi'=\left(\frac{2}{\delta}\right)e^{\frac{\pi i}{8}\gamma\delta}\frac{1}{\psi}.\end{aligned}\right.\tag{6}\]
We will not draw up a similar table for \(\chi\) as well, since it can be made at once from (5) and (6) by using \(\chi=\frac{\psi}{\varphi}\)\Fn{Hermite first gave the systems of formulas (5) and (6) in the paper cited on \Go{en-f-I-664}{p. 664}; Schläfli later gave a derivation of his own in the paper \emph{Beweis der Hermite'schen Verwandlungstafeln für die elliptischen Modularfunctionen}, Crelle's Journ. vol. 72 (1870); cf. also Königsberger’s papers cited on \Go{en-f-I-665}{p. 665}. On the possibility of deriving the formulas in the text from the behavior of \(\sqrt[24]{\Delta}\) or of \(\log\Delta\), see Dedekind in Riemann's Werke p. 439.}.

\SecHead{\SecMark{1-3-5-s6}{§ 6. A list of further congruence moduli}}{§. 6.}{A list of further congruence moduli.}
What we have done here starting from the Hauptmodul \(\lambda\) can be done in much the same way starting from the Hauptmoduln \(\xi\) and \(\mu\); for in these cases too some of the corresponding roots were congruence moduli. To sketch this in a little more detail, we recognized in \NFolio{I}{671}\(\sqrt[3]{\xi-1}\) a modulus of level nine, and its \(\Gamma_{36}\) had as generators the operations given in (8) \Go{en-f-I-663}{p. 663}. Combining them, we find that \(\Gamma_{36}\), reduced modulo 9, gives the following nine types:
\[v_{a,b}(\omega)\equiv\frac{a\omega+3b}{-3b\omega+\left(\frac{a}{3}\right)a^2}, \Mod{9}.\tag{1}\]
This group is one of six conjugate groups, and as the corresponding Hauptmoduln we can use \(\sqrt[3]{\xi-1}\), \(\sqrt[3]{\xi-\varrho}\), \(\sqrt[3]{\xi-\varrho^2}\), as well as the quotients formed by dividing the first of these three roots by the second, the first by the third, and the second by the third. Thus \(\Gamma_{36}\) is relatively normal in a \(\Gamma_6\); here, however, we find not six such \(\Gamma_6\) but only three, which belong to level three and correspond to the three cyclic \(G_2\) of the tetrahedral group. Each \(\Gamma_6\) will therefore contain two of our six conjugate \(\Gamma_{36}\) as normal subgroups. Moreover, reducing \(\Gamma_6\) with respect to a corresponding \(\Gamma_{36}\) gives a finite \(G_6\) whose dihedral type we recognize at once.

We can now go straight on to give the cube root of unity that, for example, \(\sqrt[3]{\xi-1}\) acquires as a factor when we apply an operation of the corresponding \(\Gamma_6\). For a substitution congruent to the identity modulo 3, for example, we can set down:
\[\sqrt[3]{\xi-1}\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\varkappa\cdot\sqrt[3]{\xi-1}(\omega),\]
where \(\varkappa\) is the cube root of unity we have to find. Apply to \(\omega\) the substitution \(v_{\delta,\frac{1}{3}\gamma}\) given in (1), and we find:
\[\sqrt[3]{\xi-1}(\omega+\alpha\gamma+\beta\delta)=\varkappa\cdot\sqrt[3]{\xi-1}(\omega).\]
If we then check directly what applying \(S^3\) does to our modulus, we get at once:
\[\sqrt[3]{\xi-1}\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=e^{-\frac{2\pi i}{9}(\alpha\gamma+\beta\delta)}\cdot\sqrt[3]{\xi-1}(\omega),\tag{2}\]
a formula that stands directly alongside equation (4) of the preceding section.

Exactly the same considerations apply to \(\mu\). To sum this up briefly as well, in \(\sqrt{\mu}\) we have a congruence modulus of level eight whose \(\Gamma_{48}\), by (9) \Go{en-f-I-663}{p. 663}, consists of all operations congruent to
\[v_{a,b}(\omega)\equiv\frac{a\omega+2-2\left(\frac{2}{a}\right)}{4b\omega+a}, \Mod{8}.\tag{3}\]
\NFolio{I}{672}From this we conclude in the usual way that \(\sqrt{\mu}\) changes as follows under an arbitrary substitution with \(\gamma\equiv 0\Mod{4}\):
\[\sqrt{\mu}\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{4}\alpha\beta}\sqrt{\mu}.\tag{4}\]

It is perhaps particularly interesting, though, that in \(\sqrt[8]{1-\mu^4}\) we have a congruence modulus of level 32. We could quite well prove this in our usual way; but the so-called transformation of degree two makes the procedure so much easier here that we cannot pass it up, even though a full discussion of it belongs elsewhere in our work. Put \(\frac{\omega}{2}\) in place of \(\omega\) to form the single-valued function \(\mu^4\left(\frac{\omega}{2}\right)\) of \(\omega\), and apply to it an arbitrary substitution congruent to the identity modulo 2. We get:
\[\mu^4\left(\frac{1}{2}\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\mu^4\left(\frac{\alpha\left(\frac{\omega}{2}\right)+\left(\frac{\beta}{2}\right)}{2\gamma\left(\frac{\omega}{2}\right)+\delta}\right)=\mu^4\left(\frac{\omega}{2}\right),\]
since clearly
\[\begin{pmatrix}\alpha, & \frac{\beta}{2}\\ 2\gamma, & \delta\end{pmatrix}\equiv\begin{pmatrix}1, & \pm\frac{\beta}{2}\\ 0, & 1\end{pmatrix}, \Mod{4}.\]
We conclude at once that there is an equation \(\mu^4\left(\frac{\omega}{2}\right)=R(\lambda(\omega))\), and note right away that its left side takes the values \(\infty\), 1, and 0 at \(i\infty\), 0, and 1 of the polygon of level two (\Go{en-fig-1-068}{Fig. 68}, \Go{en-f-I-279}{p. 279}), in that order, while in the interior of the polygon there are in any case no further zeros or points of discontinuity. From the distribution of values of \(\lambda\) it follows at once that \(1-\mu^4\left(\frac{\omega}{2}\right)\) is proportional to a positive integral power of \(\lambda\):
\[1-\mu^4\left(\frac{\omega}{2}\right)=c\lambda^a.\]
To find \(a\) and \(c\), we now use (5) and (6) \Go{en-f-I-614}{p. 614} to approximate the right and left sides of this equation near \(\omega=i\infty\). Comparing them, we readily find:
\[1-\mu^4\left(\frac{\omega}{2}\right)=\lambda(\omega).\tag{5}\]
\NFolio{I}{673}If we now also apply to \(\omega\) the operation \(\begin{pmatrix}1, & 0\\ -1, & 1\end{pmatrix}\), its known effect on \(\mu\) and \(\lambda\) gives the equation:
\[1-\frac{1}{\mu^4\left(\frac{\omega}{2}\right)}=\frac{\lambda(\omega)}{\lambda(\omega)-1}.\tag{6}\]

Now take the eighth root of both sides of (5) and write \(2\omega\) for \(\omega\):
\[\sqrt[8]{1-\mu^4(\omega)}=\sqrt[8]{\lambda(2\omega)}.\]
If we apply to \(\omega\) a substitution congruent to 1 mod. 32, then, as an easy calculation shows, \(2\omega\) undergoes a substitution congruent to 1 mod. 16. The right side of the last equation remains unchanged under this substitution, and so does the left, \emph{which is therefore a congruence modulus of level \(32\).}

To look more closely, it is better to take the eighth root in (6), which gives the function \(\psi(\omega)\) directly on the right (cf. (2) \Go{en-f-I-665}{p. 665}). This stays unchanged, apart from a root of unity that appears as a factor, under every substitution congruent to 1 mod. 2. But we already saw that applying such an operation induces on \(\frac{\omega}{2}\) a modular substitution whose third coefficient is divisible by 4. More precisely, that root of unity is \(\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{8}\alpha\gamma}\), and the substitution just mentioned is \(\begin{pmatrix}\alpha, & \frac{\beta}{2}\\ 2\gamma, & \delta\end{pmatrix}\). Now replace \(\omega\), \(\beta\), \(\gamma\) by \(2\omega\), \(2\beta\), \(\frac{1}{2}\gamma\), in that order. All this clearly gives the theorem: \emph{If we apply to \(\omega\) an arbitrary substitution with \(\gamma\equiv 0, \Mod{4}\), then \(\frac{\sqrt[8]{\mu^4-1}}{\sqrt{\mu}}\) changes as follows:}
\[\left[\frac{\sqrt[8]{\mu^4-1}}{\sqrt{\mu}}\right]'=\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{16}\alpha\gamma}\cdot\frac{\sqrt[8]{\mu^4-1}}{\sqrt{\mu}}.\tag{7}\]
Multiplying by (4) then gives:
\[(\sqrt[8]{\mu^4-1})'=e^{-\frac{\pi i}{16}\alpha(\gamma+4\beta)}\cdot\sqrt[8]{\mu^4-1}.\tag{8}\]
We can also draw the following immediate conclusions: \emph{The condition \(4\beta+\gamma\equiv 0, \Mod{32}\) defines a group \(\Gamma_{48}\) of level \(32\) and genus \(p=0\)}, which, we might add in passing, is one of six conjugate subgroups \(\Gamma_{48}\).

We make one more important use of the formulas \NFolio{I}{674}\[\lambda_3\lambda_4(\lambda_3-\lambda_4)=-\frac{2}{\Delta},\quad \xi_3^3\xi_4-\xi_4^4=3\sqrt[3]{\Delta},\]
which were derived in the preceding chapter (\Go{en-f-I-629}{p. 629} ff.). We read off at once:
\[\sqrt[3]{\lambda(\lambda-1)}=-\frac{2}{\lambda_4\sqrt[3]{4\Delta}},\quad \sqrt{\xi^3-1}=\frac{\sqrt{3\Delta}}{{\xi_4}^2\sqrt[3]{\Delta}}.\tag{9}\]
Thus the corresponding results of the preceding chapter tell us \emph{that \(\sqrt[3]{\lambda(\lambda-1)}\) and \(\sqrt{\xi^3-1}\) are congruence moduli of level six.} How they behave under modular substitutions follows at once from formulas (14) and (17) \Go{en-f-I-627}{p. 627}:
\[\begin{gathered}\sqrt[3]{\lambda(\lambda-1)}'=\varrho^{-(\alpha^2+\gamma^2)(\alpha\beta+\gamma\delta)}\cdot\sqrt[3]{\lambda(\lambda-1)};\quad \gamma\equiv 0, \Mod{2},\\ \sqrt{\xi^3-1}'=(-1)^{\alpha\beta+\beta\gamma+\gamma\delta}\cdot\sqrt{\xi^3-1};\quad \gamma\equiv 0, \Mod{3}.\end{gathered}\tag{10}\]
These formulas, however, hold only under the congruence conditions appended on the right. If we also bring in the formula from the tables on \Go{en-f-I-670}{p. 670} that holds under the condition \(\gamma\equiv 0, \Mod{2}\):
\[\sqrt[8]{\lambda(\lambda-1)}'=\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{8}\alpha(2\beta+\gamma)}\cdot\sqrt[8]{\lambda(\lambda-1)},\tag{11}\]
a suitable combination of (10) and (11) then gives us at once the behavior of \emph{the congruence modulus of level forty-eight} \(\sqrt[24]{\lambda(\lambda-1)}\), which of course is again a Hauptmodul\Fn{The modular function \(\sqrt[24]{\lambda(\lambda-1)}\) is, incidentally, conjugate to the quantity Hermite calls \(\chi\); cf. his paper \emph{Sur la résolution de l'équation du quatrième degré\Qm{10}}, Comptes Rendus vol. 46 (1858), where he also works out a table of the behavior of \(\chi\) under linear substitutions of \(\omega\).}\Qt{10}{“On the solution of the equation of degree four”}. Once we have recognized the congruence character of the roots of \(\lambda\), incidentally, it is easy to go back and show \emph{that of all the roots \(\sqrt[n]{\lambda(\lambda-1)}\), the only congruence moduli are \(\sqrt[24]{\lambda(\lambda-1)}\) and the roots we get from it by raising it to integral powers} (cf. Math. Ann. vol. 28, p. 123 or p. 117)\Fn{This result matters all the more because it fundamentally changes the earlier view of the nature of the roots \(\sqrt[n]{\lambda(\lambda-1)}\) that Hermite held. In the paper just cited, Hermite stresses that one can take the cube root of the product of the two functions \(\varphi(\omega)\) and \(\psi(\omega)\) and still arrive at a \emph{single-valued} function of \(\omega\). As the text shows, however, what chiefly matters about the \emph{cube} root \(\sqrt[3]{\varphi\psi}\) is not that it is single-valued in \(\omega\) (for this, as we know, is true of every root of \(\varphi\psi\)); what sets \(\sqrt[3]{\varphi\psi}\) apart from all the other quantities \(\sqrt[n]{\varphi\psi}\) is rather that it is a \emph{congruence modulus}.}. We can also see from (9), incidentally, \NFolio{I}{675}that \(\sqrt[4]{\xi^3-1}\) too is a congruence modulus, this time of level twelve. If we now also bring in \(\sqrt[3]{\xi-1}\), \(\sqrt[3]{\xi-\varrho}\), etc., we can give the Hauptmodul \(\sqrt[12]{\xi^3-1}\) as belonging to level 36. — We could proceed similarly from \(\mu\) and \(\zeta\).

We have already pointed out in passing that the moduli occurring in the traditional theory of elliptic functions are all congruence moduli, and that they belong almost exclusively to the levels 2, 4, 8, that is, in general, \(2^\nu\). Indeed, at the center of this theory stand the moduli of level sixteen \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\). Given the close kinship between \(\lambda\) and \(\mu\), the congruence moduli arising from \(\mu\) have, moreover, long been known, except that they were constructed not from \(\mu\) itself but, by a more complicated route, from \(k\), \(k'\). To make this relation clearer, let us rewrite in terms of \(k\), \(k'\) a few of the congruence moduli that can be formed from \(\mu\). First, from (2) \Go{en-f-I-656}{p. 656} together with (3) \Go{en-f-I-665}{p. 665} we get:
\[\frac{\mu^2+1}{2\mu}=\frac{1}{k},\quad \frac{\mu^2-1}{2\mu}=\frac{k'}{k}.\]
Adding and taking a square root then gives:
\[\mu=\frac{1+k'}{k},\quad \sqrt{\mu}=\frac{\sqrt{1+k'}}{\sqrt{k}},\tag{12}\]
so that we recognize \(\sqrt{1+k'}\) as a modulus of level eight. A little calculation from the first formula (12) also gives:
\[k'\left(\frac{1+k'}{2}\right)^2=\frac{(\mu^4-1)k^4}{16}.\]
If we take the eighth root, the right side gives a congruence modulus of level 32; so
\[\sqrt[4]{\frac{1+k'}{2}\sqrt{k'}}\tag{13}\]
too belongs to level 32 as a congruence modulus. One can also see at once from (9) and (11) that \(\sqrt[12]{kk'}\) is a congruence modulus of level 48\Fn{Irrationalities of the kind discussed here are plentiful in Mr. Schröter's paper \emph{De aequationibus modularibus\Qm{11}}, Regiomonti\Qm{12}, 1854; for the rest, see the surveys of the subject and its literature in Enneper, \emph{Elliptische Functionen, Theorie und Geschichte}, 2\textsuperscript{nd} ed., edited by Felix Müller (Halle, 1890) p. 471 ff.}\Qt{11}{“On modular equations”}\Qt{12}{“At Königsberg”}.

\NFolio{I}{676}\SecHead{\SecMark{1-3-5-s7}{§ 7. The Galois systems to be formed from the moduli we have considered}}{§ 7.}{The Galois systems to be formed from the moduli we have considered.}
We have departed from our general plan in what we have done so far in one respect: we have always examined the individual Hauptmoduln, but not the normal subgroups they give. It will be easy enough now to go back and identify these normal subgroups. We will not, however, go into them in any detail here, but refer instead to the original papers on the subject.

Taking the levels in their natural order here, we have first to discuss the two moduli of level six \(\sqrt[3]{\lambda(\lambda-1)}\) and \(\sqrt{\xi^3-1}\). For the first we go back to the expression (9) \Go{en-f-I-674}{p. 674}, where we see directly\Fn{Cf. the behavior of \(\lambda_4\) as given by formula (2) \Go{en-f-I-628}{p. 628}.} that it is one of the three conjugate moduli:
\[\frac{2}{\lambda_3\sqrt[3]{4\Delta}},\quad \frac{2}{\lambda_4\sqrt[3]{4\Delta}},\quad \frac{2}{(\lambda_3-\lambda_4)\sqrt[3]{4\Delta}}.\tag{1}\]
We conclude at once: all the modular substitutions that leave each of the three moduli (1) unchanged form a normal \(\Gamma_\mu\) of level 6 and for that very reason of genus \(p=1\). In place of (1) we can also use the two moduli
\[\lambda,\quad \sqrt[3]{\lambda(\lambda-1)}\tag{2}\]
as a Galois system for this \(\Gamma_\mu\). They are then tied together by the relation of genus 1:
\[[\sqrt[3]{\lambda(\lambda-1)}]^3-[\lambda]^2+[\lambda]=0.\]
Indeed, we can at once express each of the moduli (1) rationally in \(\lambda\), \(\sqrt[3]{\lambda(\lambda-1)}\), and conversely express \(\lambda\) rationally in the moduli (1). By (10) \Go{en-f-I-674}{p. 674}, our \(\Gamma_\mu\) also contains all substitutions satisfying the conditions
\[\beta\equiv\gamma\equiv 0, \Mod{2},\quad \alpha\beta+\gamma\delta\equiv 0, \Mod{3}.\]
Taken mod. 6, these are just the four in the first column of the table on \Go{en-f-I-408}{p. 408}. Let us keep in mind, then, the theorem: \emph{The system of moduli \(\lambda\), \(\sqrt[3]{\lambda(\lambda-1)}\) defines a normal congruence group \(\Gamma_{18}\) of level six that contains all substitutions congruent to one of the following:} \NFolio{I}{677}\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 2\\ 2, & 5\end{pmatrix},\quad \begin{pmatrix}1, & 4\\ 4, & 5\end{pmatrix},\quad \begin{pmatrix}3, & 2\\ 4, & 3\end{pmatrix}, \Mod{6}.\tag{3}\]

A very similar argument starts from \(\sqrt{\xi^3-1}\). By (9) \Go{en-f-I-674}{p. 674} and (6) \Go{en-f-I-630}{p. 630} we have the Galois system
\[\frac{\sqrt{3\Delta}}{{\xi_4}^2\sqrt[3]{\Delta}},\quad \frac{\sqrt{3\Delta}}{(\xi_3-\xi_4)^2\sqrt[3]{\Delta}},\quad \frac{\sqrt{3\Delta}}{(\xi_3-\varrho\xi_4)^2\sqrt[3]{\Delta}},\quad \frac{\sqrt{3\Delta}}{(\xi_3-\varrho^2\xi_4)^2\sqrt[3]{\Delta}},\tag{4}\]
but we can replace it with
\[\xi,\quad \sqrt{\xi^3-1}.\tag{5}\]
The relation between these two moduli is then:
\[[\sqrt{\xi^3-1}]^2-[\xi]^3+1=0.\]
Indeed, we first see easily that with the help of \(\xi\) we can express the moduli (4) rationally in the first of them, that is, in \(\sqrt{\xi^3-1}\). Conversely, taking quotients in (4) gives at once the three moduli \((\xi-1)^2\), \((\xi-\varrho)^2\), \((\xi-\varrho^2)^2\) and with them:
\[-\frac{1}{6}\left\{(\xi-1)^2+\varrho^2(\xi-\varrho)^2+\varrho(\xi-\varrho^2)^2\right\}=\xi.\]
By (10) \Go{en-f-I-674}{p. 674}, the moduli (5) stay unchanged under all substitutions satisfying the congruences
\[\beta\equiv\gamma\equiv 0, \Mod{3},\quad \alpha\beta+\beta\gamma+\gamma\delta\equiv 0\Mod{2}.\]
Taken mod. 6, these are the three operations grouped together as \(G_3\) in the first row of the table on \Go{en-f-I-408}{p. 408}. Hence the theorem: \emph{The two quantities \(\xi\) and \(\sqrt{\xi^3-1}\) define a normal congruence group \(\Gamma_{24}\) of level six that contains all substitutions congruent to one of the following:}
\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 3\\ 3, & 4\end{pmatrix},\quad \begin{pmatrix}2, & 3\\ 3, & 5\end{pmatrix}, \Mod{6}.\tag{6}\]

We can cut out fundamental polygons \(F_{18}\) and \(F_{24}\) for our subgroups very easily in \Go{en-fig-1-084}{Fig. 84} \Go{en-f-I-365}{p. 365}. In the simplest arrangement they have the shape of regular hexagons, with the two sides in each opposite pair assigned to each other\Fn{Cf. the paper by the \Sp{editor}: \emph{Die Congruenzgruppen der sechsten Stufe}, Math. Ann. vol. 29 (1886), especially p. 103 and 113.}.

Let us next spend a moment with the three conjugate moduli of level eight \(\sqrt[4]{\lambda}\), \(\sqrt[4]{1-\lambda}\), \(\sqrt[4]{\frac{\lambda}{\lambda-1}}\). Since the third is rational in the first two, we already have in \NFolio{I}{678}\[\sqrt[4]{\lambda}, \sqrt[4]{1-\lambda}\tag{7}\]
a Galois system for a normal \(\Gamma_\mu\) of level eight. The \(\Gamma_{24}\) belonging to one of our three moduli is defined in (6) \Go{en-f-I-662}{p. 662}. If we now form \(\Gamma_{24}'=T\Gamma_{24}T\) and gather the substitutions common to \(\Gamma_{24}\) and \(\Gamma_{24}'\), we get just two types for the normal \(\Gamma_\mu\):
\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 0\\ 0, & 5\end{pmatrix}, \Mod{8}.\tag{8}\]
But since there are 192 incongruent substitutions mod. 8 in all, we have the theorem: \emph{The system of moduli \((7)\) has a normal \(\Gamma_{96}\) of level \(8\) belonging to it, defined directly by \((8)\), and its genus comes out to be \(p=3\).} The quantities (7) are tied together by the relation
\[[\sqrt[4]{\lambda}]^4+[\sqrt[4]{1-\lambda}]^4=1,\]
which, in the sense of our general theory (\Go{en-f-I-559}{p. 559} ff.), we will read as the equation of a plane curve of order four. So here we have directly the normal curve of the \(\varphi\)’s that exists for our configuration \(p=3\)\Fn{Cf. two papers on this subject by Mr. Dyck in vol. 17 of Math. Ann. (1880). The first (\emph{Über Aufstellung und Untersuchung von Gruppe und Irrationalität regulärer Riemann'scher Flächen}, l. c. p. 473) gives the polygon \(F_{96}\) and decomposes \(G_{96}\); in the second (\emph{Notiz über eine reguläre Riemann'sche Fläche vom Geschlechte drei und die zugehörige Normalcurve vierter Ordnung}, l. c. p. 510), Mr. Dyck studies the \(C_4\) just mentioned in the text and in particular draws a number of conclusions in the theory of invariants from the fact that this \(C_4\) admits a group of 96 \emph{collineations} into itself.}.

Let us mention, very briefly, that the three moduli
\[\sqrt{\mu}, \sqrt{\frac{\mu+1}{\mu-1}}, \sqrt{\frac{\mu+i}{\mu-i}}\tag{9}\]
form a Galois system for the principal congruence group \(\Gamma_{192}\) of level eight, and that the system
\[\sqrt[3]{\xi-1},\quad \sqrt[3]{\xi-\varrho},\quad \sqrt[3]{\xi-\varrho^2}\tag{10}\]
belongs in the same sense to level nine. Finally,
\[\sqrt[8]{\lambda},\quad \sqrt[8]{1-\lambda}\tag{11}\]
give a full system of moduli for a normal \(\Gamma_{384}\) of level 16 defined by the congruences \NFolio{I}{679}\[\begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}5, & 8\\ 8, & 13\end{pmatrix},\quad \begin{pmatrix}9, & 0\\ 0, & 9\end{pmatrix},\quad \begin{pmatrix}13, & 8\\ 8, & 5\end{pmatrix}, \Mod{16}.\]
All of this can be read off without much trouble from the relevant discussion in \Go{en-1-3-5-s3}{§ 3}\Fn{For the levels considered in this section, a number of resolvents can be found in Mr. Gierster's paper \emph{Notiz über Modulargleichungen bei zusammengesetztem Transformationsgrad}, Math. Annalen vol. 14 (1878).}.

\SecHead{\SecMark{1-3-5-s8}{§ 8. A list of some congruence groups of level six}}{§ 8.}{A list of some congruence groups of level six\Fn{For the sections that close this chapter, cf. the paper by the \Sp{editor}: \emph{Die Congruenzgruppen sechster Stufe}, Math. Ann. vol. 29 (1886), and in particular the plate of figures that accompanies it. The treatment of level six given here, incidentally, was worked out by the \Sp{editor} only recently.}.}
We have already touched several times on level six. We now turn to a more systematic study of it and will begin by naming some important congruence groups of this level. First we return to the two groups \(\Gamma_{18}\) and \(\Gamma_{24}\) that we have just considered. Reduced modulo 6, they give two groups of orders four and three, which we will call \(g_4\) and \(g_3\) for short. They consist of the following substitutions, respectively:
\[\left.\begin{aligned}g_4&:\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 2\\ 2, & 5\end{pmatrix},\quad \begin{pmatrix}1, & 4\\ 4, & 5\end{pmatrix},\quad \begin{pmatrix}3, & 2\\ 4, & 3\end{pmatrix}\\ g_3&:\quad \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix},\quad \begin{pmatrix}1, & 3\\ 3, & 4\end{pmatrix},\quad \begin{pmatrix}2, & 3\\ 3, & 5\end{pmatrix}\end{aligned}\right\}, \Mod{6}.\tag{1}\]

Next let us take up the substitution \(S\) and, to study it, bring out the polygon \(F_{72}\) of \(\Gamma_{72}\) given in \Go{en-fig-1-084}{Fig. 84}, \Go{en-f-I-365}{p. 365}. \(S\) is a rotation of \(F_{72}\) about the center of the hexagon through the angle \(\frac{\pi}{3}\). Recall how the vertices of the triangles on the boundary of the hexagon come together into points \(c\) (\Go{en-f-I-366}{p. 366}), and you will then readily see that when we apply \(S\), of the twelve points \(c\) on the closed \(F_{72}\) only the \emph{one} point \(c\) that corresponds to \(\omega=i\infty\) stays fixed. Since \(S\) has period 6 modulo 6, it follows at once: \emph{The cyclic \(G_6\) generated by \(S\) is one of twelve conjugate subgroups of \(G_{72}\).}

In this group \(G_6\) generated by \(S\), the three operations \NFolio{I}{680}1, \(S^2\), \(S^4\) form a cyclic \(G_3\) under which, besides the center of \Go{en-fig-1-084}{Fig. 84}, the two other points \(c\) put together from the six vertices of the hexagon are taken into themselves. Since \(G_3\) thus rotates, as we will say for short, about three of the twelve points \(c\), it will be one of four conjugate subgroups of \(G_{72}\). \emph{Corresponding to them we have four conjugate congruence groups \(\Gamma_{24}\), each of which is consequently relatively normal in a \(\Gamma_4\).} But each of these \(\Gamma_4\) reduces, with respect to its \(\Gamma_{24}\), to a finite \(G_6\) whose type we want to determine at once.

To do this, we cut out a polygon \(F_{24}\) for our \(\Gamma_{24}\) from \Go{en-fig-1-084}{Fig. 84} by making two straight cuts from the center of the figure to the vertices \(c_6\) and \(c_7\). To make the resulting diamond-shaped arrangement of triangles into the polygon \(F_{24}\), we assign to each other, first, the two edges we have just cut and, second, the two sides of the hexagon marked 1 and 6 in \Go{en-fig-1-084}{Fig. 84}. We see at once: \(\Gamma_{24}\) \emph{is of genus \(p=0\), so \(G_6\) is either cyclic or dihedral.} But if we bend \(F_{24}\) open, following the correspondence of its edges, so that it covers the entire plane, we get \Go{en-fig-1-101}{Fig. 101}. The symmetry line that runs through our \(F_{24}\) from the center to \(c_5\) in \Go{en-fig-1-084}{Fig. 84} gives the middle stretch of the symmetry line that divides \Go{en-fig-1-101}{Fig. 101} vertically. The extensions of this line upward and downward are then formed by the two pairs of boundary curves we just matched in the polygon \(F_{24}\). This should make it easy to see clearly how the two figures are related. Here in \Go{en-fig-1-101}{Fig. 101} we now see the four symmetry circles of the dihedral tessellation (\Go{en-fig-1-012}{Fig. 12}, \Go{en-f-I-70}{p. 70}) before our eyes: \emph{The \(G_6\) belonging to \(\Gamma_{24}\) in the sense described above is therefore a dihedral group}, a fact we will very soon use in the theory of functions.

\Figure{1-101}{Fig.~101.}
Let us note at once, too, that the four operations of \(g_4\) given in (1) can serve as a system of representatives \NFolio{I}{681}for the \(\Gamma_4\) belonging to \(\Gamma_{24}\)\Fn{Indeed, one sees at once that of the operations of \(g_4\) only the first takes \(\Gamma_{24}\) into itself.}. If we denote our four conjugate subgroups by \(\Gamma_{24}\), \(\Gamma_{24}'\), \(\Gamma_{24}''\), \(\Gamma_{24}'''\), \emph{we get them all from the first by the four operations of \(g_4\).}

Let us go back to the \(G_6\) we first generated from \(S\) and follow in much the same way its subgroup \(G_2\) consisting of 1, \(S^3\). Under \(S^3\), not only the center of \Go{en-fig-1-084}{Fig. 84} but also the three other points \(c\) formed from the midpoints of the sides of the hexagon stay in place. With four fixed points in all, \emph{we get three conjugate \(G_2\) and hence just as many conjugate congruence groups \(\Gamma_{36}\).} Each \(\Gamma_{36}\) is thus normal in a \(\Gamma_3\), which reduces with respect to \(\Gamma_{36}\) to a finite \(G_{12}\). Once again our task is to find out what its structure is.

If we cut \Go{en-fig-1-084}{Fig. 84} open along the symmetry line that runs horizontally through its center, we can make a polygon \(F_{36}\) for our \(\Gamma_{36}\), say from the lower half, by matching the boundary lines appropriately. As we can readily see, we must assign the right half of the cut we have just made to the left, then on each of the hexagon sides 1 and 6 assign one half of the side to the other as well; finally, it remains to assign to each other the two vertical straight lines that bound our polygon \(F_{36}\) on the right and left. Once again our first conclusion is this: \emph{Our \(\Gamma_{36}\) is of genus \(p=0\), and so \(G_{12}\) is a group that occurs in the theory of regular solids.}

Here it is particularly easy to see how the polygon \(F_{36}\) fits together into a closed surface. Call the points \(c\) of \Go{en-fig-1-084}{Fig. 84} marked with the numbers 1, 2, 5, 6 simply points 1, 2, 5, 6, and call the center of \Go{en-fig-1-084}{Fig. 84} simply point 0. Now mark the five straight lines joining the points in each of the following pairs in parentheses: \((0, 1)\), \((0, 6)\), \((5, 6)\), \((6, 1)\), \((1, 2)\). Imagine folding the polygon \(F_{36}\) along these lines; you can then make an ordinary regular tetrahedron out of \(F_{36}\) without changing its shape any further. If we project the tetrahedron from its center onto the surface of a concentric sphere and then map that surface stereographically onto a plane in a suitable way, \NFolio{I}{682}we get \Go{en-fig-1-102}{Fig. 102}. There we see at once the symmetry circles of the \emph{tetrahedral tessellation}, \emph{so our \(G_{12}\) is a tetrahedral group.}

We have thus found two interesting examples for our general discussion of relatively normal subgroups of genus \(p=0\); we will now make them explicit for the function-theoretic treatment of level six. First let us note \emph{that the subgroups conjugate to \(\Gamma_{36}\) come from it by transformation under the operations of the normal \(g_3\) given in \((1)\).}

\Figure{1-102}{Fig.~102.}
\SecHead{\SecMark{1-3-5-s9}{§ 9. The congruence moduli y(ω) and x(ω) of level six}}{§ 9.}{The congruence moduli \(y(\omega)\) and \(x(\omega)\) of level six.}
The subgroups \(\Gamma_{24}\) of the preceding section were of genus zero. Each therefore has a Hauptmodul. For the particular \(\Gamma_{24}\) we just considered, for example, we denote it by \(l(\omega)\) because \Go{en-fig-1-101}{Fig. 101} establishes its kinship with the dihedral irrationality \(\lambda\). To fix \(l(\omega)\) we follow the prescriptions of \Go{en-fig-1-012}{Fig. 12}, \Go{en-f-I-70}{p. 70}, with the further stipulation that the upper part of the vertical symmetry line of \Go{en-fig-1-101}{Fig. 101} is to be the positive real \(l\)-axis. If \NFolio{I}{683}we go down this symmetry line from top to bottom, it crosses the other symmetry circles of \Go{en-fig-1-101}{Fig. 101} in order at the points \(l=\infty\), 2, 1, \(\frac{1}{2}\), 0, \(-1\). If we trace these points back into the polygon \(F_{24}\) and from there return them to the \(\omega\) half-plane, the corresponding values of \(\omega\) turn out to be \(\pm\frac{2}{3}\), \(\pm 1\), \(i\infty\), 0, \(\pm\frac{1}{3}\), \(\pm\frac{1}{2}\), in that order.

Among the 24 moduli conjugate to \(l\) are six linear functions of \(l\), whose form is given at the bottom of \Go{en-f-I-15}{p. 15}. These six substitutions of \(l\) form a dihedral group \(G_6\), and in particular the three operations of the normal \(g_3\) given in (1) \Go{en-f-I-679}{p. 679} correspond to the normal \(G_3\) contained in this dihedral group. In fact, as you can now check, the operations of \(g_3\) take our \(\Gamma_{24}\) into itself, and we readily find:
\[l\left(\frac{\omega+3}{3\omega+10}\right)=\frac{l(\omega)-1}{l(\omega)},\quad l\left(\frac{2\omega+3}{3\omega+5}\right)=\frac{1}{1-l(\omega)}.\tag{1}\]
On the other hand, for the operation \(S\) we have:
\[l(\omega+1)=\frac{1}{l(\omega)}.\tag{2}\]

For some calculations still to come, it is convenient to use, in place of \(l(\omega)\),
\[y(\omega)=\frac{1+l(\omega)}{1-l(\omega)}\tag{3}\]
as the Hauptmodul of \(\Gamma_{24}\). From what was said for \(l\) we read off at once the distribution of values of \(y(\omega)\):
\[\begin{gathered}y(i\infty)=\infty,\quad y(0)=3,\quad y\left(\pm\frac{1}{2}\right)=0,\\ y(\pm 1)=-3,\quad y\left(\pm\frac{1}{3}\right)=1,\quad y\left(\pm\frac{2}{3}\right)=-1.\end{gathered}\tag{4}\]
The six linear substitutions of \(y\) now take the form:
\[y'=\pm y,\quad y'=\pm\frac{y+3}{y-1},\quad y'=\pm\frac{y-3}{y+1}.\]
In particular, corresponding to formulas (1) and (2), we have:
\[\begin{gathered}y\left(\frac{\omega+3}{3\omega+10}\right)=\frac{y(\omega)-3}{y(\omega)+1},\quad y\left(\frac{2\omega+3}{3\omega+5}\right)=-\frac{y(\omega)+3}{y(\omega)-1},\\ y(\omega+1)=-y(\omega).\end{gathered}\tag{5}\]

Because of its kinship with the tetrahedral irrationality \(\xi\), we call the Hauptmodul of the \(\Gamma_{36}\) singled out earlier \NFolio{I}{684}\(x(\omega)\) and keep the usual distribution of values, in which the four vertices of the tetrahedron are assigned the values \(x=\infty\), 1, \(\varrho\), \(\varrho^2\). Taking the intersections of the symmetry circles of \Go{en-fig-1-102}{Fig. 102} back into the \(\omega\) half-plane, we find the following distribution of values of \(x(\omega)\):
\[\begin{gathered}x(i\infty)=\infty,\quad x\left(-\frac{1}{2}\right)=\varrho^2,\quad x\left(\frac{1}{2}\right)=\varrho,\quad x\left(\frac{3}{2}\right)=1,\\ x\left(\frac{1}{3}\right)=0,\quad x(0)=-2,\quad x(-1)=-2\varrho,\quad x(1)=-2\varrho^2.\end{gathered}\tag{6}\]
By \Go{en-f-I-615}{p. 615} the twelve substitutions of \(x\) are given by:
\[x'=\varrho^\alpha x,\quad x'=\varrho^\alpha\frac{x+2\varrho^\beta}{x-\varrho^\beta},\]
and in particular the \(g_4\) written in (1) \Go{en-f-I-679}{p. 679} gives us the normal four-group within the tetrahedral group:
\[\begin{gathered}x\left(\frac{\omega+2}{2\omega+5}\right)=\frac{\varrho x(\omega)+2\varrho^2}{x(\omega)-\varrho},\quad x\left(\frac{\omega+4}{4\omega+17}\right)=\frac{\varrho^2x(\omega)+2\varrho}{x(\omega)-\varrho^2},\\ x\left(\frac{3\omega+2}{4\omega+3}\right)=\frac{x(\omega)+2}{x(\omega)-1},\end{gathered}\tag{7}\]
while on the other hand for \(S\) we readily calculate:
\[x(\omega+1)=\varrho^2\cdot x(\omega).\tag{8}\]

On the closed surface \(F_{72}\), \(y\) is a trivalent function and \(x\) a bivalent one; taken together, the two functions will therefore suffice to determine each point of the surface: \emph{The two moduli \(x(\omega)\), \(y(\omega)\) form a Galois system for the principal congruence group \(\Gamma_{72}\) of level six.} To find the relation between them, notice that \(y^2\) and \(x^3\) are two functions of valence six on the whole polygon \(F_{72}\) and that by (5) and (8) they are unchanged when we apply the substitution \(S\). They are therefore \emph{uni}valent functions on the polygon \(F_{12}\) of genus \(p=0\) belonging to the \(G_6\) generated by \(S\), so, for example, \(y^2\) must be a linear function of \(x^3\)\Fn{The root \(\tau\) of the resolvent of degree twelve calculated by Mr. Gierster l. c. (Math. Ann. vol. 14) p. 541 under No. 2 is:
\[\tau=\frac{36}{y^2-9}=-\frac{36}{x^3+8}.\]
}. Let us add at once that this linear function is a polynomial, since \(y^2\) and \(x^3\) become infinite together at \(\omega=i\infty\). So write provisionally:
\[y^2=ax^3+b,\]
and to find \(a\) and \(b\), substitute the two values 0, \(\frac{1}{2}\) \NFolio{I}{685}in turn for \(\omega\) in this equation. Inserting the corresponding values for \(x\) and \(y\) given in (4) and (6), we get two linear equations for \(a\) and \(b\), from which we calculate \(a=-b=-1\). \emph{The relation between \(x\) and \(y\) is therefore:}
\[x^3+y^2=1. \tag{9}\]

According to what we found in the preceding section, the following moduli are conjugate to \(y\):
\[y_1(\omega)=y\left(\frac{\omega+2}{2\omega+5}\right), \quad y_2(\omega)=y\left(\frac{\omega+4}{4\omega+17}\right), \quad y_3(\omega)=y\left(\frac{3\omega+2}{4\omega+3}\right).\]
In the system of moduli \(x\), \(y\) they will be rational functions, and we set out to find the form of these functions \(y_i=R_i(x,y)\). Since \(y^2=1-x^3\) always holds independently of \(\omega\), it follows first from formula (7) for \(y_1\) that:
\[{y_1}^2=1-\left(\frac{\varrho x+2\varrho^2}{x-\varrho}\right)^3=\frac{-9(x^2\varrho+x\varrho^2+1)}{(x-\varrho)^3}.\]
It must now be possible to use \(y\) to recast the right side as the square of a rational function of \(x\) and \(y\). In fact, multiplying numerator and denominator by \((x-\varrho)\) and doing a little elementary algebra gives:
\[{y_1}^2=\frac{9(1-x^3)}{(\varrho^2x-1)^4}=\left\{\frac{3y}{(\varrho^2x-1)^2}\right\}^2.\]
When we take the square root, we can insert, say, the particular value \(\omega=-1\) to fix the sign, and we find:
\[y_1=-\frac{3y}{(\varrho^2x-1)^2}.\]
Using the other two formulas (7) as well, \emph{we find altogether the following expressions for the moduli \(y_1\), \(y_2\), \(y_3\):}
\[y_1=\frac{-3y}{(\varrho^2x-1)^2}, \quad y_2=\frac{-3y}{(\varrho x-1)^2}, \quad y_3=\frac{-3y}{(x-1)^2}. \tag{10}\]

We deal with \(x\) in just the same way. For the three conjugate \(\Gamma_{36}\) we have, besides \(x\), the Hauptmoduln
\[x_1(\omega)=x\left(\frac{\omega+3}{3\omega+10}\right), \quad x_2(\omega)=x\left(\frac{2\omega+3}{3\omega+5}\right),\]
whose expressions in \(x\), \(y\) we can readily calculate starting from formulas (5). Indeed, for example, we have:
\[{x_1}^3=1-\left(\frac{y-3}{y+1}\right)^2=\frac{8(y-1)}{(y+1)^2}.\]
Multiplying numerator and denominator by \((y+1)\) now gives: \NFolio{I}{686}\[{x_1}^3=\frac{8(y^2-1)}{(y+1)^3}=\left(\frac{-2x}{y+1}\right)^3,\]
and when we take the cube root we fix the root of unity that appears by using the particular value \(\omega=-4\). \emph{Thus for the moduli \(x_1\), \(x_2\) we find these expressions in \(x\), \(y\):}
\[x_1=\frac{-2x}{y+1}, \quad x_2=\frac{2x}{y-1}. \tag{11}\]

We will put these formulas to another use at once.

\SecHead{\SecMark{1-3-5-s10}{§ 10. The 72 transformations of the C₃ into itself. Geometric theorems}}{§ 10.}{The 72 transformations of the \(C_3\) into itself. Geometric theorems.}
Using the system of moduli \(x\), \(y\), in the preceding section we put the polygon \(F_{72}\) in one-to-one correspondence with the plane curve of order three given by
\[y^2=-x^3+1.\tag{1}\]
Comparing equation (1) with the general equation (1) \Go{en-f-I-539}{p. 539}, we see that the rational invariant \(g_2\) vanishes for our algebraic configuration of genus 1. We are therefore dealing here with the \emph{equianharmonic} case of an elliptic configuration (cf. the top of \Go{en-f-I-13}{p. 13}). Corresponding to \(G_{72}\), our \(C_3\) will admit \emph{a group of 72 single-valued transformations} into itself, whose generators we calculate to be
\[\begin{aligned} S&: & x'&=\varrho^2x, & y'&=-y, \\ T&: & x'&=\frac{2x-2y-2}{2x+y+1}, & y'&=\frac{3(x-1)^2+3y}{(x-1)^2-3y}\end{aligned} \tag{2}\]
\Fn{The last two formulas can be found at once by combining \(\begin{pmatrix} 3, & 2 \\ 4, & 3 \end{pmatrix}\) and \(\begin{pmatrix} 2, & 3 \\ 3, & 5 \end{pmatrix}\) and then applying \(S^3\); the effect of these substitutions on \(x\) and \(y\) is given in the preceding section.}.

Now the question is how many of these 72 transformations are collineations, the simplest kind. Let us start by stating that in the equianharmonic case an elliptic \(C_3\) admits altogether 54 collineations into itself. In the general case, of course, there are only 18; here, however, the operation \(x'=\varrho x\), of period three, joins the \(G_{18}\) in question as a new collineation, giving \(G_{54}\).

Let us now construct the transcendental representation of these collineation groups using the integral of the first kind \(u\) belonging to our elliptic configuration. We have already remarked several times that this integral is nothing other than the \(s\)-function, in \NFolio{I}{687}whose plane we placed our polygon \(F_{72}\) in \Go{en-fig-1-084}{Fig. 84}, \Go{en-f-I-365}{p. 365}. We must therefore be able to turn this hexagon into the corresponding period parallelogram by a permitted modification, and indeed this is quite easy to do. In particular, we can do it in such a way that to the generators \(S\) and \(T\) there correspond the substitutions
\[S:\ u'=-\varrho^2u, \quad T:\ u'=-u+\frac{\omega_1+\omega_2}{6}\tag{3}\]
of \(u\), with \(\omega_1\), \(\omega_2\) denoting the periods of our elliptic configuration. In the notation we have just set up, the transcendental representation of the collineation group that exists in the general case for a plane elliptic \(C_3\) takes the form
\[u'=\pm u+\frac{\alpha\omega_1+\beta\omega_2}{3},\tag{4}\]
with which, in the equianharmonic case, we must also combine \(u'=\varrho u\)\Fn{Cf. throughout Klein's paper \emph{Über die elliptischen Normalcurven der \(n^{\text{ten}}\) Ordnung u. s. w.}, Abh. der Math.-phys. Classe der Kgl. Sächs. Gesellsch. der Wissenschaften, vol. 13, especially p. 357; we will return to this theory later.}.

Returning to our particular \(C_3\) and its \(G_{72}\), we see that the latter and the collineation group \(G_{54}\) we have now mentioned several times can have at most a subgroup \(G_{18}\) in common. In fact, however, corresponding to the operation \(\begin{pmatrix} 1, & 3 \\ 3, & 10 \end{pmatrix}\) of period three we find:
\[x':y':1=-2x:(y-3):(y+1). \tag{5}\]
\emph{Combining this with the collineation given in \((2)\) for \(S\) does indeed give a \(G_{18}\) of collineations of the \(C_3\) into itself that is contained in \(G_{72}\).} We add in passing that this \(G_{18}\) is by no means the collineation group that also exists in the general case for a \(C_3\); our \(G_{18}\) has only a dihedral \(G_6\) in common with that group.

Finally, we give here an interesting application of the theorems that the theory of elliptic functions has supplied for studying plane curves of order three. This is chiefly a matter of constructing tangents to the \(C_3\)\Fn{Cf. Clebsch's lectures on geometry as edited by Lindemann (Leipzig, 1876) p. 602 ff.}, though we will not spend long on the elementary derivation of the theorems we give. We want to characterize the relative positions \NFolio{I}{688}of those points on our \(C_3\) that correspond to the vertices \(a\), \(b\), \(c\) of the triangles of the polygon \(F_{72}\), and first state the theorem that follows at once from the shape of the polygon: \(J\), read as a rational function on the \(C_3\), takes each complex value at 72 points that are in general distinct; \emph{only for \(J=1\) do these points come together in pairs at the 36 points \(a\), for \(J=0\) in threes at the 24 points \(b\), and for \(J=\infty\) six at a time at the twelve points \(c\).} To begin with these last twelve points \(c\), three of them, as one readily finds, have the arguments \(u=0\), \(\frac{\omega_1+\omega_2}{3}\), \(\frac{2\omega_1+2\omega_2}{3}\). So by familiar theorems these are \emph{inflection points} of the \(C_3\) (1), and indeed they are its three real inflection points. Their inflection tangents are the two lines \(y\pm 1=0\) and the line at infinity of the \(xy\)-plane.

From an inflection point we can draw three further tangents to the \(C_3\) besides the inflection tangent. Doing this from our three real inflection points gives nine more points where these tangents touch; \emph{this marks the nine remaining points \(c\) on our \(C_3\).}

From each of the nine points just found, four tangents can be drawn to the \(C_3\), not counting the tangent at the point itself. \emph{The 36 points of contact so found are the 36 points \(a\) of the \(C_3\).}

Finally, the six imaginary inflection points give us 6 of the 24 points \(b\). \emph{The points of contact of the \(3\cdot 6\) further tangents that can be drawn from them give the rest of the points \(b\).}

\SecHead{\SecMark{1-3-5-s11}{§ 11. The moduli √[3]λ(λ-1), √ξ³-1. The normal Γ₆}}{§ 11.}{The moduli \(\sqrt[3]{\lambda(\lambda-1)}\), \(\sqrt{\xi^3-1}\). The normal \(\Gamma_6\).}
For completeness we add a few short arguments here, first to express the moduli of level six \(\sqrt[3]{\lambda(\lambda-1)}\), \(\sqrt{\xi^3-1}\) in the full system of moduli \(x\), \(y\), and second to consider a normal congruence group of index 6 that we have not yet named explicitly.

Let us start from the fact that the \(\Gamma_{36}\) belonging to the modulus \(x(\omega)\) is a subgroup of the principal congruence group \(\Gamma_{12}\) of level three. From this we see, going the other way, that \(\xi\) is a rational function of degree three in \(x\): \(\xi=R(x)\). But at \(\omega=i\infty\) both \(\xi\) and \(x\) become infinite to the same degree, so clearly the polynomial in \(x\) in the numerator of \(R\) is of degree three, while the one in the denominator goes only up to degree two. Thus \NFolio{I}{689}\(\frac{\xi}{x}\) too is of degree three in \(x\), and since this quotient is invariant under the substitution \(S\), it must be linear in \(x^3\). So we set:
\[\xi=\frac{ax^3+b}{x^2}.\]
Inserting the particular values \(\omega=0\), \(\frac{1}{2}\) gives two equations for \(a\) and \(b\), enough to determine these coefficients. We can treat \(\lambda\) in much the same way, and so we find for \(\lambda\) and \(\xi\):
\[\lambda=\frac{(3-y)^3(1+y)}{16y^3}, \quad \xi=\frac{x^3-4}{-3x^2}. \tag{1}\]

Now we go on as follows. The modulus \(\sqrt[3]{\lambda(\lambda-1)}\) stays invariant under the \(\Gamma_{36}\) belonging to \(x\), and \(\sqrt{\xi^3-1}\) likewise under the \(\Gamma_{24}\) belonging to \(y\). If, then, we calculate the rational expression for \(\lambda(\lambda-1)\) from (1) and introduce the modulus \(x\) in place of \(y\), we must get the cube of a rational function of \(x\). In the same way, \((\xi^3-1)\) will turn out to be the square of a rational function of \(y\). The calculation does indeed confirm this, giving the following expressions for the two functions in question:
\[\sqrt[3]{\lambda(\lambda-1)}=\frac{x(8+x^3)}{2^{\frac{8}{3}}(1-x^3)}, \quad \sqrt{\xi^3-1}=\frac{(y^2-9)y}{3^{\frac{3}{2}}(y^2-1)}. \tag{2}\]

We find the \(\Gamma_6\) still to be discussed very easily, starting from \(\sqrt[6]{\Delta}\). We saw earlier that this modular form of dimension \((-2)\) belongs to a normal homogeneous subgroup of level six and index 6. But because \(\sqrt[6]{\Delta}\) has even dimension in \(\omega_1\), \(\omega_2\), this subgroup certainly contains the operation \(T^2\) as well, \emph{so that when we pass to the inhomogeneous substitutions it corresponds to a normal inhomogeneous \(\Gamma_6\) of level six.} This is the group we still had to mention here. From (14) and (17) \Go{en-f-I-627}{p. 627}, its substitutions are characterized by the congruences \(\alpha\beta+\gamma\delta\equiv 0, \Mod{3}\), \(\alpha\beta+\beta\gamma+\gamma\delta\equiv 0, \Mod{2}\), which, when taken mod. 6, can be combined into the single congruence:
\[\alpha\beta+3\beta\gamma+\gamma\delta\equiv 0, \Mod{6}. \tag{3}\]
In passing, we note that \(\Gamma_6\) reduces modulo 6 to a normal \(G_{12}\) of the type mentioned in the note on \Go{en-f-I-476}{p. 476}. The \(g_4\) and \(g_3\) set out at the beginning of \Go{en-1-3-5-s8}{§ 8}, \Go{en-f-I-679}{p. 679} are subgroups of this \(G_{12}\).

\NFolio{I}{690}We can find a Galois system of moduli for our \(\Gamma_6\) with the greatest ease. Along with \(\sqrt[6]{\Delta}\), the two quantities
\[\sqrt{J-1}=\frac{3\sqrt{3}\,g_3}{\sqrt{\Delta}}, \quad \sqrt[3]{J}=\frac{g_2}{\sqrt[3]{\Delta}}\tag{4}\]
plainly belong to \(\Gamma_6\). The first is trivalent on the polygon \(F_6\) of \(\Gamma_6\), and the other bivalent. \emph{Taken together, then, they form exactly the system of moduli we were looking for, and are tied to each other by the relation of genus \(p=1\):}
\[(\sqrt{J-1})^2=(\sqrt[3]{J})^3-1. \tag{5}\]

From this we get a very elegant representation for the integral of the first kind of level six. Following (5), we write it with a numerical factor \(\varkappa\):
\[u=\varkappa\int\frac{d\sqrt[3]{J}}{\sqrt{J-1}}=\frac{\varkappa i}{3}\int\frac{dJ}{J^{\frac{2}{3}}\sqrt{1-J}}.\]
Now take the sixth root of the third relation (5) \Go{en-f-I-118}{p. 118}. After a slight rearrangement this gives:
\[\sqrt[6]{\Delta}(\omega_1d\omega_2-\omega_2d\omega_1)=\frac{\pi}{\sqrt{3}}\frac{dJ}{J^{\frac{2}{3}}\sqrt{1-J}}.\]
So if we set \(\varkappa=-\pi i\sqrt{3}\), \emph{we arrive at the representation for \(u\):}
\[u=\int\sqrt[6]{\Delta}(\omega_1d\omega_2-\omega_2d\omega_1), \tag{6}\]
from which conversely \(\sqrt[6]{\Delta}\) is given directly as a single-valued modular form of level six in the form:
\[\sqrt[6]{\Delta}=\frac{du}{\omega_1d\omega_2-\omega_2d\omega_1}.\tag{7}\]
We will have occasion to return to formula (6).

We have already noted in passing that for the normal subgroups \(\Gamma_{18}\), \(\Gamma_{24}\), \(\Gamma_{72}\) the corresponding integrals of the first kind, up to numerical factors, are once again just the function \(u\) given in (6). It is now easy to confirm this directly as well. First, using formulas (5) \Go{en-f-I-15}{p. 15} and (1) \Go{en-f-I-104}{p. 104}, a little elementary calculation gives the identity:
\[\int\frac{d\sqrt[3]{J}}{\sqrt{J-1}}=\frac{-2}{\sqrt[6]{108}}\int\frac{d\lambda}{\sqrt[3]{\lambda^2(1-\lambda)^2}}=2\int\frac{d\xi}{\sqrt{\xi^3-1}},\]
where on the right the integrals belonging to \(\Gamma_{18}\) and \(\Gamma_{24}\), respectively, \NFolio{I}{691}do in fact appear. Finally, using formulas (1) and (2), we readily arrive at the equation:
\[\int\frac{d\sqrt[3]{J}}{\sqrt{J-1}}=-2\sqrt{3}\int\frac{dx}{y},\]
whose right side is indeed the integral of the first kind belonging to \(\Gamma_{72}\).

Let us note in closing that the treatment given here of the principal congruence group of level six \(\Gamma_{72}\) can also be applied to the other normal subgroups of genus \(p=1\) contained in the modular group. It would take us too far afield, however, to go into them in detail here as well\Fn{On this point cf. the paper by the \Sp{editor}: \emph{Über die ausgezeichneten Untergruppen vom Geschlechte \(p=1\), welche in der Gruppe der linearen \(\omega\)-Substitutionen enthalten sind,} Math. Ann. vol. 30 (1887).}.

\clearpage
\UnitStart{1-3-6}{3}{III, 6. The systems of moduli zα and Aγ of level seven}{4}
\NFolio{I}{692}\ChapNo{Chapter 6.}\ChapTitle{The systems of moduli \(z_\alpha\) and \(\mathsf{A}_\gamma\) of level seven\Fn{In content, this chapter and the next largely reproduce Klein's often cited paper: \emph{Über Transformation siebenter Ordnung der elliptischen Functionen,} Math. Ann. vol. 14 (1878). Mr. Klein added the discussion of the curve of order six of the \(\mathsf{A}_\gamma\) in his paper \emph{“Über Auflösung gewisser Gleichungen vom \(7^{\text{ten}}\) und \(8^{\text{ten}}\) Grade,”} Math. Ann. vol. 15 (1879). Throughout, it was the \Sp{editor} who first worked out the treatment in the theory of forms.}.}
To carry out in full the plan of study laid out on \Go{en-f-I-609}{p. 609}, all that remains is to examine in detail the modular functions belonging to the principal congruence group of level seven \(\Gamma_{168}\). This \(\Gamma_{168}\) is of genus \(p=3\) and, as we know, falls into the general (non-hyperelliptic) case, so that from three linearly independent functions \(\varphi\) we get a full system of moduli belonging to \(\Gamma_{168}\). We will now turn these functions \(\varphi\) into three modular forms \(z_\alpha\) of level seven in a convenient way. They give us a system of quantities whose closer study is one of the most interesting parts of our whole discussion. We then use these modular forms \(z_\alpha\) to define a new system of moduli \(\mathsf{A}_\gamma\) of level seven, and a closer look at this system will close the present chapter. How the Galois problem of degree 168 presents itself in terms of these various modular forms, and what form the lower resolvents of this problem take, will be the subject of the next chapter.

\SecHead{\SecMark{1-3-6-s1}{§ 1. Introduction of the modular forms zα and the curve C₄}}{§ 1.}{Introduction of the modular forms \(z_\alpha\) and the curve \(C_4\).}
If \(j_1\), \(j_2\), \(j_4\) are three linearly independent integrals of the first kind belonging to \(\Gamma_{168}\)\Fn{It is convenient to use the 3 quadratic residues modulo 7 as subscripts of the \(j\).}, let us divide their differentials \(dj_\alpha\) by the differential \((\omega_1d\omega_2-\omega_2d\omega_1)=-{\omega_2}^2d\omega\), which is invariant under all homogeneous modular substitutions, to get the three \emph{modular forms of level seven} of \emph{dimension} \((-2)\): \NFolio{I}{693}\[z_\alpha(\omega_1, \omega_2)=\frac{dj_\alpha}{\omega_1d\omega_2-\omega_2d\omega_1}.\tag{1}\]
Instead of these, of course, we could start with any linearly independent system of three homogeneous linear combinations of the \(z_\alpha\), and soon we will have to pick out a particular one from among all these systems.

A whole series of theorems about our forms (1) follows at once from the relevant general discussion in the third chapter (\Go{en-f-I-604}{p. 604} ff.). Above all, we can say: \emph{The quotient}
\[\frac{\alpha_1z_1+\alpha_2z_2+\alpha_4z_4}{\beta_1z_1+\beta_2z_2+\beta_4z_4}\tag{2}\]
\emph{of any two linear combinations of our moduli, unless it is simply constant, is either a four-valent or a three-valent function on the surface \(F_{168}\), the latter when a single one of the four moving zeros of the numerator of (2) coincides with one of the four moving zeros of the denominator.} But let us go straight to a still more general point of view and ask where the \emph{forms} \(z_\alpha\) have zeros and points of discontinuity in the polygon \(F_{168}\)\Fn{Here, as always when we use modular forms, we keep to the view of \(\omega_1\), \(\omega_2\) as variables that are continuous throughout and hence everywhere finite, and never vanish simultaneously, with their quotient \(\omega\) restricted to the half-plane or to the polygon \(F_{168}\); apart from this, the calculations in the text are based on the general discussion on \Go{en-f-I-586}{p. 586} ff.}. To this end we rewrite formula (1) as
\[z_\alpha=-\frac{dj_\alpha}{dJ}\cdot\frac{dJ}{{\omega_2}^2d\omega},\]
and using (3) \Go{en-f-I-118}{p. 118} we get the following expression for our forms \(z_\alpha\):
\[z_\alpha=-\frac{dj_\alpha}{dJ}\cdot\frac{9{g_2}^2g_3}{\pi i\Delta}.\tag{3}\]
Now at a point \(a\) of \(F_{168}\) the first factor on the right becomes infinite to the first order, but \(g_3\) vanishes there to the same order while \(g_2\) and \(\Delta\) stay finite (cf. \Go{en-f-I-128}{p. 128}), so that \(z_\alpha\) itself stays finite. In the same way we see that at the points \(b\), too, the forms \(z_\alpha\) are finite and nonzero. At a point \(c\), \(\frac{dj_\alpha}{dJ}\) vanishes to order 8\Fn{Here, to a first approximation, \((j-j_0)=cJ^{-\frac{1}{7}}\), which at once confirms what was said in the text.}, while, measured on \(F_{168}\), \NFolio{I}{694}\(\Delta\) vanishes to order seven and \(g_2\), \(g_3\) stay finite. To sum up, then: \emph{Apart from its four moving zeros, each \(z_\alpha\) has a simple zero at every point \(c\) of \(F_{168}\) and is otherwise finite and nonzero on \(F_{168}\)}\Fn{Strictly speaking, these statements apply not to \(z_\alpha\) itself but only to the single-valued function \({\omega_2}^2z_\alpha\) of \(\omega\) alone. Note, for example, that under our convention we can reach the point \(\omega=i\infty\) only by letting \(\omega_2\) go to zero. But the text takes no further account of this vanishing of \(\omega_2\), because it occurs in the same way for all modular forms of the same dimension. --- An appropriately modified convention about how \(\omega_1\), \(\omega_2\) vary disposes of this objection still more directly. If we otherwise keep to what we have just laid down, but (following \Go{en-f-I-55}{p. 55}) reach the point \(\omega=i\infty\) by letting \(\omega_1\) go over to \(i\log 1728J\) and \(\omega_2\) to \(2\pi\) (which then calls for a corresponding convention for the rational real points \(\omega\)), the statements in the text plainly hold without qualification.}.

When we apply homogeneous modular substitutions, our \(z_\alpha\) necessarily undergo 168 different ternary substitutions in all:
\[\begin{aligned} z_1'&=a_{11}z_1+a_{12}z_2+a_{14}z_4, \\ z_2'&=a_{21}z_1+a_{22}z_2+a_{24}z_4, \\ z_4'&=a_{41}z_1+a_{42}z_2+a_{44}z_4. \end{aligned} \tag{4}\]
These form a ternary group \emph{holohedrically} isomorphic to the inhomogeneous \(G_{168}\). Here we see an important difference between the system \(z_1\), \(z_2\), \(z_4\) and, for example, the system of moduli \(\zeta_1\), \(\zeta_2\) of level five: the latter formed a homogeneous \(G_{120}\) that was only \emph{hemihedrically} isomorphic to the inhomogeneous icosahedral group. --- Now for the further results: The ternary \(G_{168}\) can be generated by the two particular operations corresponding to the modular substitutions \(S\) and \(T\). These two ternary operations must clearly have periods seven and two, respectively, so their determinants \(|a_{ik}|\) will be a seventh and a second root of unity, in that order. Let these roots of unity be \(e^{\frac{2\pi i\alpha}{7}}\) and \(e^{\pi i\beta}\). Then the determinant of the ternary substitution \(ST\) is clearly \(e^{\frac{(2\alpha+7\beta)\pi i}{7}}\). But \(ST\) has period three, so this last root of unity is a third root. The two numbers \(\alpha\), \(\beta\) therefore satisfy the congruence
\[6\alpha+21\beta\equiv 0, \Mod{14},\]
from which we conclude at once that \(\alpha\equiv 0, \Mod{7}\), \(\beta\equiv 0, \Mod{2}\). Hence the theorem: \emph{The 168 ternary substitutions \((4)\) all have determinant 1, without exception.}

\NFolio{I}{695}All modular functions of level seven are homogeneous rational functions of dimension zero in the three quantities \(z_1\), \(z_2\), \(z_4\). These three quantities in turn are linked by \emph{a homogeneous biquadratic relation}, which we take to be given by
\[f(z_1, z_2, z_4)=0.\tag{5}\]
The most important property of this relation is \emph{that its left-hand side is transformed into itself by the 168 different ternary substitutions \((4)\).} If we interpret the \(z_\alpha\) as homogeneous coordinates in a plane, equation (5) gives us \emph{a curve of order four \(C_4\)} in one-to-one correspondence with the fundamental polygon \(F_{168}\). \emph{This plane \(C_4\) admits a group of 168 collineations taking it into itself, expressed in \((4)\).} This fact opens the way for us to apply the tools of ternary invariant theory to our \(C_4\), and we will soon draw the most important conclusions from them. For now, let us note that choosing a particular system of moduli \(z_\alpha\) now comes down to fixing a particular coordinate triangle for our \(C_4\). This, then, is how we will soon introduce a system \(z_1\), \(z_2\), \(z_4\).

\SecHead{\SecMark{1-3-6-s2}{§ 2. Geometric meaning of the points a, b, c on C₄}}{§ 2.}{Geometric meaning of the points \(a\), \(b\), \(c\) on \(C_4\).}
For a first application of invariant-theoretic considerations to our curve \(C_4\), recall that \(J\) itself is a 168-valent function on the \(C_4\). It takes any given value at 168 generally distinct points. Only for \(J=1\) do these 168 points come together in pairs at 84 places, which we now call the 84 points \(a\) on the \(C_4\) as well. Next, for \(J=0\) the corresponding 168 points of the \(C_4\) come together in threes at the 56 points \(b\), and finally for \(J=\infty\) the 168 points coincide in sevens at the 24 points \(c\) of the \(C_4\). Now notice that in general the 168 points of the \(C_4\) with the same \(J\) are permuted as a closed system under the collineations of the \(C_4\). In particular, we conclude: \emph{The 84 points \(a\) are permuted only among themselves under the 168 collineations, and} \NFolio{I}{696}\emph{the same holds for the system of the 56 points \(b\) and, finally, for the 24 points \(c\) as well.}

For an application we are about to make, let us use these considerations to set up the most general system of points on the \(C_4\) that is permuted as a closed system under the 168 collineations. We are not ruling out coincidences of points in this system, of whatever multiplicity. Here we need only note \emph{that the number of points in such a system must be expressible in the form}
\[168\alpha+84\beta+56\gamma+24\delta,\tag{1}\]
\emph{where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are nonnegative integers.} Indeed, a system of this kind must be made up of the systems we have just singled out, and we see at once that we get the number (1) when \(\beta\) points of the system come together at each point \(a\), \(\gamma\) at each point \(b\), and so on.

Now it is especially interesting that the theory of curves already gives us several such systems of points on a plane \(C_4\) that must, quite generally, be permuted as closed systems under collineations of the \(C_4\). Notice, for example, that under a linear transformation an inflection point of a \(C_4\) necessarily becomes an inflection point of the transformed curve. Now every curve of order four has 24 inflection points, which may all lie apart or may in some way coincide in part. In any case, the inflection points of our \(C_4\) give us a system of 24 points of the kind we considered generally under (1). But setting the number (1) equal to 24 gives \(\alpha=\beta=\gamma=0\), \(\delta=1\), and this proves the theorem at once: \emph{The 24 points \(c\) are the inflection points of our curve \(C_4\), which for this very reason are all distinct on the \(C_4\).}

We also know that the points of contact of a bitangent to the \(C_4\) give a pair of points that under a linear transformation always goes over into the pair of points of contact of a bitangent to the transformed \(C_4\). But a curve of order four has 28 bitangents, so their 56 points of contact give us a second system of points of the kind we are considering on the \(C_4\) of the \(z_\alpha\). Now if we set the number (1) equal to 56, the only solution of the resulting Diophantine equation in nonnegative integers \(\alpha\), \(\beta\), \(\cdots\) is given by \(\alpha=\beta=\delta=0\), \(\gamma=1\). This proves the theorem: \emph{The 56 points \(b\) of the \(C_4\) are the} \NFolio{I}{697}\emph{points of contact of its 28 bitangents; thus these points of contact, as points \(b\), are again all distinct.}

A third system of points of this kind may be a little less familiar. Following Cayley, we call them the sextactic points of the \(C_4\). What characterizes them is that at any one such point a conic can have six consecutive points of intersection in common with the \(C_4\). This in itself says that the sextactic points retain their character under linear transformation. One can show that there are 84 such points in all on a \(C_4\)\Fn{For these statements, cf. Cayley, Philosophical Transactions 155 (1865) p. 545. The number of sextactic points on the general curve of order \(n\) is \(n(12n-27)\).}, so on our \(C_4\) the 84 points must again form a system of points permuted among themselves by the 168 collineations. But if we set the number (1) equal to 84, the only solution is \(\beta=1\), \(\alpha=\gamma=\delta=0\), and this establishes the theorem: \emph{The 84 points \(a\) of our curve of order four are its sextactic points; these are therefore all distinct from one another, and also from the inflection points and the points of contact of the bitangents.}

After these first results we go back to the structure of the \(G_{168}\), as worked out above on \Go{en-f-I-374}{p. 374} ff. To each of the groups introduced there we will now match the corresponding group of collineations taking the \(C_4\) into itself, and a detailed look at them will give us a wealth of interesting geometric theorems about the \(C_4\).

\SecHead{\SecMark{1-3-6-s3}{§ 3. The eight inflection triangles and the eight G₂₁. Choice of particular zα}}{§ 3.}{The eight inflection triangles and the eight \(G_{21}\). Choice of particular \(z_\alpha\).}
We previously found eight conjugate \(G_7\) in the \(G_{168}\), each of which had three points \(c\) on the surface \(F_{168}\) as fixed points. Thus the \(G_7\) generated by \(S\) had the three fixed points that, in the original position of the polygon \(F_{168}\) in the \(\omega\) half-plane, were the cusps \(\omega=i\infty\), \(\frac{2}{7}\), \(\frac{3}{7}\) (cf. \Go{en-fig-1-088}{Fig. 88}, \Go{en-f-I-373}{p. 373}). These three fixed points were cyclically permuted by the \(G_3\) generated by repeating the operation we shall from now on denote by \(U\):
\[U\equiv\begin{pmatrix} 2, & 0 \\ 0, & 4 \end{pmatrix}, \Mod{7}.\tag{1}\]
\NFolio{I}{698}Accordingly, this triplet of points \(c\), taken as a whole, is carried into itself by the half-metacyclic \(G_{21}\) that can be generated by \(S\) and \(U\) and so comprises the operations
\[\omega'\equiv\frac{\alpha\omega+\beta}{\delta}, \Mod{7}.\]
In this way the eight triplets of points \(c\) on \(F_{168}\) correspond to the eight half-metacyclic \(G_{21}\) that we found in the \(G_{168}\).

To follow these relations now in geometric guise as theorems about our \(C_4\), let us start from the fact that each inflection tangent meets the \(C_4\) at \emph{one} further point. From these further points of the inflection tangents we get another system of 24 points in all on the \(C_4\), and we see at once that this system, too, has the property we mentioned so often in the preceding section: it is permuted as a closed system under the \(G_{168}\). But we have just seen that there is only \emph{one} system of 24 points of this kind, namely the system of the points \(c\), that is, the 24 inflection points themselves. So we conclude: \emph{Each of the 24 inflection tangents meets our \(C_4\) at a further inflection point.}

This lets us arrange the inflection tangents in closed chains in a curious way. Start from a single inflection point and draw its inflection tangent. It cuts out a further inflection point on the \(C_4\), and we immediately draw the inflection tangent at this point. At the further intersection of this tangent with the \(C_4\) we find a new inflection point, and we add its tangent to the first two in the same way. Since all points \(c\), that is, all inflection points, are conjugate, after a finite number of intersections we will get back to the first inflection point, and so we will have drawn a whole closed chain of inflection tangents. First of all, how many tangents make up this chain? To decide this, notice that in the \(G_{168}\) there are seven collineations that take the \(C_4\) into itself and leave fixed the inflection point we chose as the start of our chain. Its inflection tangent, then, also stays fixed under these collineations, and as we see at once, all the other tangents and inflection points that make up our chain must also be taken individually into themselves by this \(G_7\). But a \(G_7\) has three fixed points \(c\), so \NFolio{I}{699}our chain of inflection tangents (since it cannot possibly contain just one or two inflection tangents) consists of exactly \emph{three} such tangents. We will say that these tangents form an \emph{inflection triangle}, and in keeping with the arrangement of the 24 points \(c\) in the eight triplets, we have the following important theorem about our \(C_4\): \emph{The 24 inflection tangents are arranged as described into eight inflection triangles, each of which, taken as a whole, is left fixed by the collineations of a particular one of the eight conjugate \(G_{21}\).}

We now bring a new element into the discussion by taking one of these eight inflection triangles as the coordinate triangle in the plane of the \(C_4\). Let us begin, say, by drawing the inflection tangent to the \(C_4\) at the point \(c\) corresponding to \(\omega=i\infty\), and take it as the side \(z_1=0\) of the coordinate triangle. The other two points of the triplet belonging to \(\omega=i\infty\) are those that correspond to the cusps \(\omega=\frac{2}{7}\) and \(\omega=\frac{3}{7}\), and we have to decide which of these two points \(z_1=0\) cuts out on the \(C_4\). We say that it is the point corresponding to the cusp \(\omega=\frac{2}{7}\), and in the next section we will see that this is right. At the point we have thus reached, let us draw the tangent, which we call \(z_2=0\), and finally complete the coordinate triangle with the third tangent \(z_4=0\).

These stipulations determine the modular forms \(z_\alpha\) themselves only up to numerical factors. But let us now agree on conventions that settle these as well. To this end, notice that the “moving” zeros of our moduli \(z_\alpha\) are there for us to see in the four intersections of the line \(z_\alpha=0\) with the \(C_4\). We see, then, that three of the four “moving” zeros of \(z_1\) coincide at \(\omega=i\infty\) in the polygon, and since \(z_1\) already has a simple “fixed” zero at this point, we see at once that \({\omega_2}^2z_1\) at \(\omega=i\infty\) is proportional to \(r^{\frac{4}{7}}\) to a first approximation. \emph{We now fix our modular form once and for all by prescribing the following approximation there:}
\[z_1=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}. \tag{2}\]
We proceed a little differently with \(z_2\) and \(z_4\). Here we start \NFolio{I}{700}from the fact that when we apply the substitution \(U\) given under (1), the sides of our coordinate triangle are cyclically permuted in an order that is easy to see. For our modular forms, applying \(U\) accordingly gives the substitution
\[z_1'=c_4z_4, \quad z_4'=c_2z_2, \quad z_2'=c_1z_1,\]
where the \(c\) are three numbers satisfying \(c_1c_2c_4=1\) (cf. \Go{en-f-I-694}{p. 694}), but otherwise depend on how we fix the numerical factors for \(z_2\), \(z_4\) that are still to be chosen. \emph{This last fact lets us fix \(z_2\), \(z_4\) once and for all by setting \(c_4=c_2=1\). We then have the following definitions of the modular forms \(z_2\), \(z_4\):}
\[\begin{aligned} z_4(\omega_1, \omega_2)&=z_1(2\omega_1+7\omega_2, 7\omega_1+25\omega_2), \\ z_2(\omega_1, \omega_2)&=z_4(2\omega_1+7\omega_2, 7\omega_1+25\omega_2). \end{aligned}\]
The third constant \(c_1\) is then automatically 1, so corresponding to the operation \(U\) we have the substitution
\[z_1'=z_4, \quad z_4'=z_2, \quad z_2'=z_1. \tag{3}\]

The same reasoning that just led us to formula (2) readily gives, in general,
\[z_1=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}, \quad z_2=\varkappa_2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{7}}, \quad z_4=\varkappa_4\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{2}{7}}\tag{4}\]
as approximate values at \(\omega=i\infty\). At this point, however, we cannot yet say what values the numerical factors \(\varkappa\) introduced here have.

The operation \(S\) takes each of our three inflection tangents \(z_\alpha=0\) into itself. Thus when we apply \(S\), each \(z_\alpha\) reproduces itself up to a numerical factor. Formulas (4) make it immediately clear what this factor is. Writing \(e^{\frac{2i\pi}{7}}\) as \(\varepsilon\) for short, we can plainly sum this up as follows:
\[z_\alpha(\omega_1+\omega_2, \omega_2)=\varepsilon^{4\alpha}z_\alpha(\omega_1, \omega_2).\]
Combining this formula with (3), we readily find the form of the ternary \(G_{21}\) corresponding to the half-metacyclic \(G_{21}\) singled out at the beginning of this section. Indeed, the operation \(S^\mu U^\nu\) is given as a ternary substitution by
\[S^\mu U^\nu:\quad z_\alpha'=\varepsilon^{4\mu\alpha}z_{4^\nu\alpha}, \quad \begin{aligned} \mu&=0, 1, \cdots, 6, \\ \nu&=0, 1, 2. \end{aligned} \tag{5}\]
This also gives us a list of all the substitutions of the \(G_{168}\) that take the coordinate triangle into itself.

\NFolio{I}{701}\SecHead{\SecMark{1-3-6-s4}{§ 4. Deriving the equation of the C₄. The real branch}}{§ 4.}{Deriving the equation of the \(C_4\). The real branch.}
Rather than turn at once to the geometric meaning of the remaining collineations of the \(G_{168}\) as well, let us first put the results of the preceding section to further use. To begin with, they make it extraordinarily easy to write down the equation \(f(z_1, z_2, z_4)=0\) of the \(C_4\) explicitly. Of the intersections of the \(C_4\) with \(z_2=0\), three lay on \(z_1=0\) and one on \(z_4=0\), so for \(z_2=0\) the form \(f(z_1, z_2, z_4)\) reduces to \(a{z_1}^3z_4\), where \(a\) is a nonzero constant. In the same way, for \(z_1=0\) the integral homogeneous function \(f\) of degree four reduces to \(b{z_4}^3z_2\), and finally for \(z_4=0\) to \(c{z_2}^3z_1\). So we may put \(f\) in the form
\[f=a{z_1}^3z_4+b{z_4}^3z_2+c{z_2}^3z_1+(dz_1+ez_2+fz_4)z_1z_2z_4.\]

But \(f=0\) is to go over into itself under \(U\), that is, under cyclic permutation of the \(z_\alpha\). More precisely, then, we have
\[f={z_1}^3z_4+{z_4}^3z_2+{z_2}^3z_1+dz_1z_2z_4(z_1+z_2+z_4),\]
where we have set the coefficient \(a\), which is certainly nonzero, equal to unity at once. Now apply \(S\), under which \(f\) must go over into itself up to a factor. But this factor is simply 1, since the first three terms of \(f\) remain entirely unchanged when we apply \(S\). Thus
\[f={z_1}^3z_4+{z_4}^3z_2+{z_2}^3z_1+dz_1z_2z_4(\varepsilon^4z_1+\varepsilon z_2+\varepsilon^2z_4),\]
and we see at once that \(d\) must be zero. \emph{The equation of our curve of order four with 168 collineations into itself is thus given explicitly, when referred to an inflection triangle and with conventions \((3)\) of the preceding section, by}
\[f(z_1, z_2, z_4)={z_1}^3z_4+{z_4}^3z_2+{z_2}^3z_1=0.\tag{1}\]

Let us first use formula (1), which we have just found, to take what we said under (4) in the preceding section one step further. From these last formulas we calculate that, to a first approximation at \(\omega=i\infty\),
\[f(z_1, z_2, z_4)=({\varkappa_4}^3\varkappa_2-{\varkappa_2}^3)\left(\frac{2\pi}{\omega_2}\right)^8r.\]
But \(f=0\) is to hold identically, that is, independently of \(\omega\), and since \(\varkappa_2\gtrless 0\) must hold, this is possible only if \({\varkappa_4}^3-{\varkappa_2}^2=0\) \NFolio{I}{702}holds. Writing simply \(\varkappa\) instead of \(\varkappa_2\) from now on, we therefore replace formulas (4) of the preceding section by the following:
\[z_1=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}, \quad z_2=\varkappa\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{7}}, \quad z_4=\varkappa^{\frac{2}{3}}\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{2}{7}}. \tag{2}\]

The left-hand side of equation (1) is a biquadratic ternary form in the \(z_\alpha\) which, as we said, stays absolutely unchanged when we apply the operation \(S\). Under the operation \(T\) it either stays unchanged as well or changes sign. But remember that in the latter case \(f\) would also change sign under \(ST\), and hence under \((ST)^3\), even though \((ST)^3=1\). So \(T\), too, takes the form \(f\) directly into itself, and we have the following theorem for later use: \emph{The biquadratic ternary form \(f\) is transformed into itself unchanged by all 168 ternary substitutions of the \(z_\alpha\).}

The discussion we add here is chiefly meant to connect with our general discussion of the symmetry of the surfaces \(F_\mu\), and also to prove a claim made in passing in the preceding section. The plane curve of order four represented by
\[{z_1}^3z_4+{z_4}^3z_2+{z_2}^3z_1=0\]
has a real branch for which an elementary study gives essentially the shape sketched alongside in \Go{en-fig-1-103}{Fig. 103}\Fn{Cf. the second part of Mr. Haskell's dissertation, already mentioned on \Go{en-f-I-374}{p. 374} and recently published (July 1890), which studies the multiple covering of the plane “associated in the projective sense” with the \(C_4\) of the text. (Here we are dealing with the “new kind of Riemann surface” that Mr. Klein introduced in vol. 7 of Math. Ann. (1874), considerations that we unfortunately cannot pursue further in the text.)}. Notice that this real branch is carried into itself by cyclic permutation of the \(z_\alpha\). But the corresponding operation \(U\) carried into itself the symmetry line of the surface \(F_{168}\) that ran vertically through the middle of \Go{en-fig-1-086}{Fig. 86}, \Go{en-f-I-370}{p. 370}, and that we \NFolio{I}{703}then showed separately in \Go{en-fig-1-089}{Fig. 89}, \Go{en-f-I-377}{p. 377}. In agreement with our general discussion (\Go{en-f-I-598}{p. 598}), we have thus arrived at the remarkable theorem \emph{that this symmetry line maps, in the plane of the \(z_\alpha\), onto the branch drawn in Fig. \(103\).} Let us follow this a little further into the details.

\Figure{1-103}{Fig.~103.}
On this symmetry line there are altogether six points of each of the kinds \(a\), \(b\), \(c\), which we distinguished by numbers in \Go{en-fig-1-089}{Fig. 89}. We conclude: \emph{Our \(C_4\) has six real sextactic points, six real points of contact of bitangents, and finally six real inflection points, all on the branch shown in Fig. \(103\).} In fact we see these three sets of six points right in \Go{en-fig-1-103}{Fig. 103}, where we have labeled them in the same way as in \Go{en-fig-1-089}{Fig. 89}. Besides the coordinate triangle we started from, the \(C_4\) therefore has a second real inflection triangle, shown dotted in \Go{en-fig-1-103}{Fig. 103}. Above all, though, we can now see the proof that the inflection tangent \(z_1=0\) cuts out on the \(C_4\) the inflection point assigned to the cusp \(\omega=\frac{2}{7}\). Indeed, it is only on this assumption that the order of the points \(a\), \(b\), \(c\) on the real branch of the \(C_4\) is the same as on the symmetry line in \Go{en-fig-1-089}{Fig. 89}, \Go{en-f-I-377}{p. 377}\Fn{We particularly wish to point out that the derivation of the equation of the \(C_4\) is independent of the assumption that the inflection tangent \(z_1=0\) leads to the cusp \(\omega=\frac{2}{7}\) (so there is no circularity in the argument in the text).}.

\SecHead{\SecMark{1-3-6-s5}{§ 5. Writing out the 168 ternary substitutions. Additional remarks}}{§ 5.}{Writing out the 168 ternary substitutions. Additional remarks.}
Now that we have fixed the \(z_\alpha\) once and for all and already know the form of the operations \(S\) and \(U\) as substitutions of the \(z_\alpha\), it is also easy to write out all 168 ternary substitutions of the \(z_\alpha\) explicitly. It all comes down to finding the ternary substitution \(T\):
\[\left\{\begin{aligned} z_1'&=a_1z_1+a_2z_2+a_4z_4,\\ z_2'&=b_1z_1+b_2z_2+b_4z_4,\\ z_4'&=c_1z_1+c_2z_2+c_4z_4.\end{aligned}\right.\tag{1}\]
It has, by the way, nine coefficients, all nonzero, as we can see from a glance at \Go{en-fig-1-103}{Fig. 103}. Three steps will lead us to the explicit coefficients of the substitution in (1).

First, we verify by a simple calculation \NFolio{I}{704}that the congruence \(UT\equiv TU^2, \Mod{7}\) holds. Now if we apply each of the two operations \(UT\) and \(TU^2\) in turn to the \(z_\alpha\), we get the following two ternary substitutions, which we give briefly as arrays of coefficients:
\[\begin{pmatrix} c_1, & c_2, & c_4 \\ a_1, & a_2, & a_4 \\ b_1, & b_2, & b_4 \end{pmatrix},\quad \begin{pmatrix} a_4, & a_1, & a_2 \\ b_4, & b_1, & b_2 \\ c_4, & c_1, & c_2 \end{pmatrix}.\]
Since we are dealing with one and the same substitution, we must now equate each coefficient in the first array to the corresponding one in the second. This gives us at once six of our coefficients in terms of the other three, and so we have the following, more specific form for \(T\):
\[\left\{\begin{aligned} z_1'&=az_1+bz_2+cz_4,\\ z_2'&=bz_1+cz_2+az_4,\\ z_4'&=cz_1+az_2+bz_4. \end{aligned}\right.\tag{2}\]

Second, we use the fact that both \(TS\) and \(TS^{-1}\) have period three. First, though, we give a completely elementary proof that for a ternary substitution of period three the sum of the diagonal entries is zero. So if we combine substitution (2) first with \(S\) and then with \(S^{-1}\), we get the two linear equations for the diagonal entries \(a\), \(c\), \(b\):
\[\begin{gathered} \varepsilon^4a+\varepsilon c+\varepsilon^2b=0,\\ \varepsilon^3a+\varepsilon^6c+\varepsilon^5b=0. \end{gathered}\]
From these we find the values of \(a\), \(c\), and \(b\):
\[a=k(\varepsilon-\varepsilon^6),\quad c=k(\varepsilon^2-\varepsilon^5),\quad b=k(\varepsilon^4-\varepsilon^3),\tag{3}\]
where \(k\) stands for a finite nonzero number still to be determined.

The third step, finally, is to find \(k\). For this we use the fact that \(T\) has period two. Substitution (2) must therefore be identical with its inverse, which gives, for example, the equation \(a=bc-a^2\). If we insert the values (3) here and use
\[\varepsilon+\varepsilon^2+\varepsilon^4-\varepsilon^3-\varepsilon^5-\varepsilon^6=i\sqrt{7},\tag{4}\]
a short intermediate calculation gives \(k=\frac{1}{-i\sqrt{7}}\). \emph{The ternary substitution \(T\) thus has its final form:} \NFolio{I}{705}\[T:\left\{\begin{aligned} -i\sqrt{7}\,z_1'&=(\varepsilon-\varepsilon^6)z_1+(\varepsilon^4-\varepsilon^3)z_2+(\varepsilon^2-\varepsilon^5)z_4,\\ -i\sqrt{7}\,z_2'&=(\varepsilon^4-\varepsilon^3)z_1+(\varepsilon^2-\varepsilon^5)z_2+(\varepsilon-\varepsilon^6)z_4,\\ -i\sqrt{7}\,z_4'&=(\varepsilon^2-\varepsilon^5)z_1+(\varepsilon-\varepsilon^6)z_2+(\varepsilon^4-\varepsilon^3)z_4. \end{aligned}\right.\tag{5}\]
We can also combine these three formulas into one:
\[-i\sqrt{7}\,z_\alpha'=\sum_{\beta=1,2,4}\left(\varepsilon^{(\alpha\beta)^2}-\varepsilon^{-(\alpha\beta)^2}\right)z_\beta.\tag{6}\]

It is now easy to combine (6) with (5) \Go{en-f-I-700}{p. 700} and write down all 168 ternary substitutions in a form that is easy to survey. We find:
\[\begin{aligned} &S^\mu U^\nu,\quad z_\alpha'=\varepsilon^{4\mu\alpha}z_{4^\nu\cdot\alpha},\\ &S^\lambda TS^\mu U^\nu,\quad -i\sqrt{7}\,z_\alpha'=\sum_{\beta=1,2,4}\left(\varepsilon^{(\alpha\beta)^2}-\varepsilon^{-(\alpha\beta)^2}\right)\varepsilon^{4(\lambda\alpha+\mu\beta)}z_{4^\nu\cdot\beta}. \end{aligned}\tag{7}\]

Let us take this opportunity to add a few remarks. First we write
\[y_\alpha=-z_\alpha\frac{\omega_2^2d\omega}{dJ},\]
and more generally
\[y=\frac{dj}{dJ},\]
where \(j\) is any integral of the first kind on the \(F_{168}\). Then
\[y=c_1y_1+c_2y_2+c_4y_4,\tag{8}\]
with coefficients \(c\) independent of \(\omega\). Under any modular substitution the \(y_\alpha\) reproduce themselves linearly with determinant 1, and we see at once that the same is true of the three moduli \(\frac{dy_\alpha}{dJ}\), of the three \(\frac{d^2y_\alpha}{dJ^2}\), and so on. Indeed, these systems undergo the very same substitution as the \(y_\alpha\) themselves. Now differentiate (8) to form the four equations
\[\frac{d^\nu y}{dJ^\nu}=c_1\frac{d^\nu y_1}{dJ^\nu}+c_2\frac{d^\nu y_2}{dJ^\nu}+c_4\frac{d^\nu y_4}{dJ^\nu}\]
for \(\nu=0,\penalty300  1,\penalty300  2,\penalty300  3\), and eliminate the three quantities \(c_1\), \(c_2\), \(c_4\) from them. Expand the resulting determinant of order four according to \(\frac{d^3y}{dJ^3}\), \(\frac{d^2y}{dJ^2}\), \(\cdots\), and we find coefficients whose determinant form plainly makes them invariant under all modular substitutions. But since these coefficients are built up from algebraic functions of \(J\), namely the derivatives of the \(y_\alpha\), they will themselves be rational in \(J\). \emph{So the \(y\) satisfy a} \NFolio{I}{706}\emph{homogeneous linear differential equation of the third order with rational coefficients:}
\[\frac{d^3y}{dJ^3}+R_1(J)\frac{d^2y}{dJ^2}+R_2(J)\frac{dy}{dJ}+R_3(J)y=0.\]

This differential equation has been studied by Halphen\Fn{\emph{Sur une équation différentielle du troisième ordre,} Math. Ann. vol. 24 (1884).} and Hurwitz\Fn{\emph{Über eine besondere homogene lineare Differentialgleichung,} Math. Ann. vol. 26 (1885).}, so we refer to their papers for a fuller account. It may suffice to state the explicit form of the equation here without proof; it is given by\Fn{Hurwitz, l. c. p. 120 formula (8).}:
\[\begin{gathered} J^2(J-1)^2\frac{d^3y}{dJ^3}+J(J-1)(7J-4)\frac{d^2y}{dJ^2}\\ +\left\{\frac{72}{7}J(J-1)-\frac{20}{9}(J-1)+\frac{3}{4}J\right\}\frac{dy}{dJ}+\left\{\frac{72\cdot 11}{7^3}(J-1)+\frac{5}{8}+\frac{2}{63}\right\}y=0. \end{gathered}\tag{9}\]

Hurwitz and Poincaré\Fn{Hurwitz, l. c. p. 123, Poincaré in the paper cited in full on \Go{en-f-I-583}{p. 583}.} have studied the properties of the periods of the normal integrals of the first kind on \(F_{168}\). Here too we will give a brief account of the main result, as a matter of history, because it is not without interest; but we will make no use of it later on. With a suitable dissection of the corresponding Riemann surface, we find the following table of periods (cf. \Go{en-f-I-530}{p. 530}) for these normal integrals:
\[\left.\begin{array}{llllll} 1, & 0, & 0, & \tau, & \tau-1, & -\tau \\ 0, & 1, & 0, & \tau-1, & -\tau, & \tau \\ 0, & 0, & 1, & -\tau, & \tau, & \tau-1 \end{array}\right\},\quad \left(\tau=\frac{1+i\sqrt{7}}{4}\right).\]
This, as we see, contains the interesting theorem that each of these three normal integrals, taken by itself, is elliptic. For all its periods are integral combinations of just two quantities.

\SecHead{\SecMark{1-3-6-s6}{§ 6. The collineations of periods three and two in the G₁₆₈}}{§ 6.}{The collineations of periods three and two in the \(G_{168}\).}
Now that we have enough analytic tools, we take up the geometric considerations of \Go{en-1-3-6-s2}{§§ 2} and 3 again, beginning with a detailed discussion of the cyclic \(G_3\) and \(G_2\) within the \(G_{168}\).

\NFolio{I}{707}When we considered the 28 symmetry lines on the surface \(F_{168}\) (\Go{en-f-I-377}{p. 377} ff.), we found 28 conjugate cyclic subgroups \(G_3\) in the \(G_{168}\), in one-to-one correspondence with the symmetry lines. When we applied the operations of a given \(G_3\), we saw its symmetry line, taken by itself, shift along itself, as we illustrated separately in \Go{en-fig-1-089}{Fig. 89}, \Go{en-f-I-377}{p. 377}. Each \(G_3\) also had two fixed points \(b\) on the \(F_{168}\). In this sense, for example, the two points labeled \(b_1\) and \(b_2\) in \Go{en-fig-1-086}{Fig. 86}, \Go{en-f-I-370}{p. 370} belonged to the \(G_3\) generated by \(U\), which in turn corresponded to the symmetry line running vertically through the middle of that figure.

Now notice, on the other hand, that a collineation taking the \(C_4\) into itself and fixing a point of contact \(b\) of a bitangent necessarily takes this bitangent into itself as well. Hence the theorem: \emph{The 28 bitangents of our \(C_4\) correspond one-to-one to the 28 \(G_3\), in the sense that each bitangent is taken into itself by the collineations of its corresponding \(G_3\).} But if we map a line collinearly onto itself, then, as is well known, there are always two points on the line that correspond to themselves. \emph{On the bitangents the \(2\cdot 28\) points that correspond to themselves in this way clearly give the 56 points \(b\) of the \(C_4\).}

This also sets up a one-to-one correspondence between the 28 symmetry lines of the \(F_{168}\) and the 28 bitangents of the \(C_4\). Let us use it here to calculate in particular the bitangent, together with its points of contact, that corresponds to the symmetry line belonging to \(U\) and thus to the real branch of the \(C_4\) found in \Go{en-1-3-6-s4}{§ 4} (\Go{en-fig-1-103}{Fig. 103}, \Go{en-f-I-702}{p. 702}). The two points \(b\) in question must be among the fixed points of the collineation represented by \(z_\alpha'=z_{4\alpha}\). If we set these \(z_\alpha'\) proportional to the \(z_\alpha\), we find as fixed points, besides the point \(z_1:z_2:z_4=1:1:1\) not on the \(C_4\), the following two:
\[z_1:z_2:z_4=1:\varrho^{\pm 1}:\varrho^{\mp 1}.\tag{1}\]
With the particular metric we chose in \Go{en-fig-1-103}{Fig. 103}, these are none other than \emph{the two imaginary circular points of our coordinate system on the line at infinity.} These latter points do in fact lie on the \(C_4\), as we can check at once, and they give us, \emph{in the line at infinity of the coordinate system}
\[z_1+z_2+z_4=0\tag{2}\]
\emph{(the line joining them), the required bitangent belonging to \(U\).}

\NFolio{I}{708}From here it is easy to find the coordinates of the remaining points \(b\) and the equations of the remaining bitangents. To do this, we clearly need only apply suitable substitutions from (7) \Go{en-f-I-705}{p. 705} to the coordinates (1) or the equation (2). In particular, for later use let us write down the equations of the three bitangents visible in Fig. (103) \Go{en-f-I-702}{p. 702}. We find:
\[z_1(\varepsilon^\alpha-\varepsilon^{-\alpha})^2+z_2(\varepsilon^{2\alpha}-\varepsilon^{-2\alpha})^2+z_4(\varepsilon^{4\alpha}-\varepsilon^{-4\alpha})^2=0,\tag{3}\]
where \(\alpha\) is to take the values 1, 2, 4 in turn. If we now go on to apply the seven operations \(S^\nu\) in turn to the four equations (2) and (3), we will have found all 28 bitangents.~---

We go on to discuss the 21 conjugate \(G_2\) that we found on \Go{en-f-I-381}{p. 381} in the \(G_{168}\), each of which had four points \(a\) as fixed points. First we have to establish what characterizes ternary collineations of period two in general. To do so, we argue as follows.

If a collineation takes every line of the plane to itself, we see at once that it also takes every point of the plane into itself, and so it must be the identity collineation. Now given any collineation \(V\) of period two, we can always find two lines \(a_z=0\), \(b_z=0\) such that \(V\) takes them to lines \(a_z'=0\) and \(b_z'=0\) that do not coincide with them, and in fact no two of the four lines thus chosen coincide at all. Now since \(V\) has period two, the converse holds: applying \(V\) takes the lines \(a_z'=0\) and \(b_z'=0\) back to \(a_z=0\) and \(b_z=0\), respectively. This shows that the intersection of \(a_z=0\) with \(a_z'=0\), and likewise the intersection of \(b_z=0\) with \(b_z'=0\), are both fixed by \(V\).

On these facts let us base a new choice of coordinates in our plane. Take the line joining the two fixed points we have just found for \(V\) to be \(x_1=0\), with \(a_z=0\) and \(b_z=0\) as the sides \(x_2=0\) and \(x_3=0\), respectively, of the new coordinate triangle. With a proportionality factor \(\sigma\) included, we can then write the collineation \(V\) in the form
\[\sigma x_1'=-x_1,\quad \sigma x_2'=ax_1+bx_2,\quad \sigma x_3'=cx_1+dx_3,\]
and we now want to express the requirement that the collineation we have written down has period two. A simple calculation \NFolio{I}{709}shows that this is possible only for \(b=d=1\), so that \(V\) takes the form
\[\sigma x_1'=-x_1,\quad \sigma x_2'=ax_1+x_2,\quad \sigma x_3'=cx_1+x_3.\tag{4}\]

Now change coordinates once more by writing
\[y_1=x_1,\quad y_2=ax_1+2x_2,\quad y_3=cx_1+2x_3,\]
and so transform formulas (4) into
\[\sigma y_1'=-y_1,\quad \sigma y_2'=y_2,\quad \sigma y_3'=y_3.\tag{5}\]
This shows that \(V\) is the kind of collineation usually called a \emph{perspectivity}\Fn{Cf., for example, Clebsch-Lindemann, \emph{Vorlesungen über Geometrie} (Leipzig, 1876) p. 256.}. The elements fixed by \(V\) are all the points on the line \(y_1=0\), the “axis of the perspectivity,” and also the point \(y_2=0\), \(y_3=0\) off the axis, the “center of the perspectivity.” All the other points are permuted in pairs, so that the line joining any two points paired by \(V\) passes through the center \(y_2=y_3=0\). This describes the general character of perspectivities. In our particular operation \(V\), however, (5) gives the further property that two corresponding points are harmonically separated from each other by the point where their joining line meets the axis on the one hand and the center of the perspectivity on the other. In this sense we call \(V\) a harmonic perspectivity, and as the result of the discussion we have just completed we can state the theorem: \emph{Every collineation of period two is a harmonic perspectivity.}

This theorem also tells us the essentials about the geometric meaning, which we now come to, of the 21 conjugate \(G_2\) that we found on \Go{en-f-I-381}{p. 381}. Here we plainly have the theorem: \emph{Corresponding to the \(G_2\), our \(C_4\) is carried into itself by 21 harmonic perspectivities.} In a perspectivity of the \(C_4\) into itself, the four intersections of its axis with the \(C_4\) must stay where they are. So we have the further result: \emph{The 84 sextactic points of the \(C_4\) are cut out by 21 straight lines, namely the axes of these perspectivities.} But each \(G_2\) had only four fixed points on the surface \(F_{168}\), \emph{so the 21 centers of perspectivity themselves do not lie on the curve of order four.}

\NFolio{I}{710}This completes our account of the geometric meaning of the collineation groups \(G_3\) and \(G_2\) contained in the \(G_{168}\)\Fn{Incidentally, Mr. Haskell studies the bitangents, axes of perspectivity, and so on at length by analytic means in the paper mentioned on \Go{en-f-I-702}{p. 702}.}.

\SecHead{\SecMark{1-3-6-s7}{§ 7. The collineation groups G₆, G₄, and G₂₄ contained in G₁₆₈}}{§ 7.}{The collineation groups \(G_6\), \(G_4\), and \(G_{24}\) contained in \(G_{168}\).}
The geometric results of the preceding section take on a particularly rich form when we now bring in the 28 dihedral groups \(G_6\) (cf. \Go{en-f-I-377}{p. 377}), as well as the \(2\cdot 7\) four-groups \(G_4\) and octahedral groups \(G_{24}\) (cf. \Go{en-f-I-382}{p. 382}).

Earlier we found that each of the 28 conjugate \(G_3\) was permutable with three different operations \(V_2\) of period two. Geometrically, this meant that the two fixed points of the \(G_3\) were interchanged by each of the three operations \(V_2\)\Fn{Cf. the geometric discussion on \Go{en-f-I-378}{p. 378}.}. We will now conclude that each bitangent is transformed into itself by three of the 21 perspectivities, which interchange its two points of contact. \emph{Thus on each bitangent there always lie three centers of perspectivity, and the collineations that carry this tangent into itself are precisely those of a \(G_6\) contained in \(G_{168}\),} in agreement with what we found earlier for the symmetry line assigned to the bitangent.

But each \(V_2\) always belonged to four different ones of the 28 conjugate dihedral groups \(G_6\) in question. Each harmonic perspectivity thus carries four bitangents of \(C_4\) into themselves at once. Looking at it the other way around, we can now state the theorem: \emph{Through each of the 21 centers of perspectivity pass four bitangents in all.}

Suppose, for example, we want to calculate the three centers of perspectivity on the bitangent belonging to \(U\) and given by (2) \Go{en-f-I-707}{p. 707}. The centers will belong to the collineations \(T\), \(TU\), \(TU^2\), and we should note that they are clearly cut out by the three real bitangents given in (3) \Go{en-f-I-708}{p. 708}. Solving the two equations
\[\begin{gathered} z_1(\varepsilon^\alpha-\varepsilon^{-\alpha})^2+z_2(\varepsilon^{2\alpha}-\varepsilon^{-2\alpha})^2+z_4(\varepsilon^{4\alpha}-\varepsilon^{-4\alpha})^2=0,\\ z_1+z_2+z_4=0,\end{gathered}\tag{1}\]
\NFolio{I}{711}we find at once the coordinates of the three centers in question:
\[\begin{gathered} z_1:z_2:z_4=(\varepsilon^\alpha-\varepsilon^{4\alpha}-\varepsilon^{-4\alpha}+\varepsilon^{-\alpha})\\ :(\varepsilon^{2\alpha}-\varepsilon^\alpha-\varepsilon^{-\alpha}+\varepsilon^{-2\alpha}):(\varepsilon^{4\alpha}-\varepsilon^{2\alpha}-\varepsilon^{-2\alpha}+\varepsilon^{-4\alpha}), \end{gathered}\tag{2}\]
where \(\alpha\) is to take the three numerical values 1, 2, 4 in turn. Conversely, besides the two bitangents (1), two more will pass through the center of perspectivity given in (2). We find that they are a nonreal conjugate pair, for an elementary calculation gives their equations as follows:
\[z_1\cdot\varepsilon^{\pm 2\alpha}(\varepsilon^{4\alpha}-\varepsilon^{-4\alpha})^2+z_2\cdot\varepsilon^{\pm 4\alpha}(\varepsilon^\alpha-\varepsilon^{-\alpha})^2+z_4\cdot\varepsilon^{\pm\alpha}(\varepsilon^{2\alpha}-\varepsilon^{-2\alpha})^2=0.\tag{3}\]

For each \(G_6\) we found above (\Go{en-f-I-378}{p. 378}) a system of four symmetry lines that behave under the operations of \(G_6\) just as the four symmetry circles of the dihedral tessellation \(n=3\) do under the corresponding motions of the sphere into itself. If we pass from the symmetry lines of \(F_{168}\) to their associated bitangents of \(C_4\), we will find corresponding relations there for the collineations of \(G_6\). For this group we have, first, a distinguished bitangent, the one we have already found to be associated with the \(G_3\) contained in \(G_6\), and then three conjugate bitangents. Their six points of contact are those points \(b\) which, when viewed on \(F_{168}\), lie on the symmetry line belonging to the distinguished bitangent just mentioned. We then have the theorem: \emph{Under the collineations of this \(G_6\), the distinguished bitangent always goes into itself, while the three conjugate bitangents are permuted in all six ways.}

To give an example here too, for the \(G_6\) generated by \(T\) and \(U\) the distinguished bitangent in our figure is the line at infinity (2) \Go{en-f-I-707}{p. 707}, while the three real bitangents (3) \Go{en-f-I-708}{p. 708} are the three conjugate ones. In \Go{en-fig-1-103}{Fig. 103} \Go{en-f-I-702}{p. 702} we can indeed see directly how they are permuted among themselves by the six real collineations of \(C_4\). Multiplying the left-hand sides of the three equations (3) \Go{en-f-I-708}{p. 708} together and dropping the factor \(-7\), we get:
\[(z_1^3+\cdots)+5(z_1^2z_2+\cdots)+6(z_1^2z_4+\cdots)+13z_1z_2z_4=0\FnM\tag{4}\]\FnT{The dots indicate that in each parenthesis we are to put beside the term actually written the other two terms that arise from it under the operations \(U\) and \(U^2\).}
\emph{This equation clearly goes into itself under the collineations of \(G_6\), \NFolio{I}{712}and the equation that} (4) \emph{gives when multiplied by} (2) \Go{en-f-I-707}{p. 707} \emph{will do the same:}
\[(z_1^4+\cdots)+6(z_1^3z_2+\cdots)+11(z_1^2z_2^2+\cdots)+24z_1z_2z_4(z_1+\cdots)=0.\text{ ---}\tag{5}\]

Within \(G_{168}\) there were two systems of four-groups, with seven \(G_4\) in each, and each \(V_2\) always belonged to just one \(G_4\) of each system. All told, then, \(V_2\) commutes with four other operations of period two, which clearly means geometrically: \emph{On each of the 21 axes of perspectivity there lie four centers of perspectivity, so that conversely four such axes must pass through each center.} Take any one four-group. The three corresponding axes clearly form a triangle, in which each vertex is the center belonging to the opposite side. We are to compare the way the sides of this triangle behave under the operations of \(G_4\) with the behavior of the three symmetry circles of the four-group tessellation (\Go{en-fig-1-022}{Fig. 22}, \Go{en-f-I-80}{p. 80}). \emph{Moreover, the 21 axes can be arranged in two ways into seven such triangles each.} These \(2\cdot 7\) triangles in turn correspond uniquely to the \(2\cdot 7\) octahedral groups \(G_{24}\) found in \(G_{168}\), in the sense that each triangle, taken as a whole, goes into itself under the collineations of its \(G_{24}\); the sides of the triangle are permuted in all six possible ways.

Above all, however, there is one more important point to consider about the two systems, each of seven octahedral groups \(G_{24}\): Each \(G_{24}\) contains four conjugate \(G_3\), which are permuted in all 24 ways when transformed by the operations of \(G_{24}\). (They correspond, after all, to the four diagonals of the cube in the octahedral configuration, and these are in fact permuted in every way by the octahedral rotations.) But the bitangents of \(C_4\) are associated with the \(G_3\); hence the theorem: \emph{Each octahedral group \(G_{24}\) within \(G_{168}\) has an associated quadruple of bitangents, which are permuted in all 24 ways by the collineations of \(G_{24}\). The 28 bitangents can in turn be arranged in two different ways into seven quadruples of this kind, so that each bitangent belongs to one quadruple of the one kind and one quadruple of the other.}

We can now easily see how the bitangents in one of these quadruples are arranged with respect to one another. Take a bitangent \(t\) that belongs to \(G_{24}\) in the sense of the result we have just reached. \NFolio{I}{713}The \(G_3\) belonging to \(t\) will then be contained in \(G_{24}\); say this \(G_3\) is generated by \(V_3\). There are three centers of perspectivity in all on \(t\), and we see at once that the three corresponding \(V_2\) are contained in \(G_{24}\)\Fn{Since the octahedral group contains subgroups \(G_6\).}. But because of the structure of the octahedral group, each \(V_2\) is also permutable with \emph{one} other \(G_3\) within \(G_{24}\), so that \emph{one} other tangent of the quadruple passes through the center of \(V_2\) in question. Now recall that besides \(t\) there are three other tangents \(t_1\), \(t_2\), \(t_3\) passing through this center. Let us call their images under \(V_3\) and \(V_3^2\) respectively \(t_1'\), \(t_2'\), \(t_3'\) and \(t_1''\), \(t_2''\), \(t_3''\). Our quadruple is then clearly one of these three:
\[(t, t_i, t_i', t_i''),\quad i=1, 2, 3.\tag{6}\]
But one of these quadruples will be conjugate to the one given in (5) and, like it, will belong to a system of 28 conjugate quadruples. \emph{The two quadruples} (6) \emph{that then remain are clearly just the two we are looking for that contain \(t\).}

To work through an example here too, let us choose, say, the bitangent at infinity in our figure for \(t\) again. Clearly we must then add to it each of the two triples given in (3) \Go{en-f-I-711}{p. 711}. If we represent these two quadruples, say, by \(Q_t=0\) and \(Q_t'=0\), a short calculation gives the explicit forms of \(Q_t\) and \(Q_t'\):
\[\left\{\begin{aligned} Q_t&=(z_1^4+\cdots)-(1-i\sqrt{7})(z_1^3z_2+\cdots)+\frac{1-i\sqrt{7}}{2}(z_1^2z_2^2+\cdots)\\ &\quad -4z_1z_2z_4(z_1+\cdots),\\ Q_t'&=(z_1^4+\cdots)-(1+i\sqrt{7})(z_1^3z_2+\cdots)+\frac{1+i\sqrt{7}}{2}(z_1^2z_2^2+\cdots)\\ &\quad -4z_1z_2z_4(z_1+\cdots).\text{ ---}\end{aligned}\right.\tag{7}\]

This completes the geometric interpretation of the subgroups of \(G_{168}\), which, as we see, can be stated using nothing more than the bitangents and the axes of perspectivity.

\SecHead{\SecMark{1-3-6-s8}{§ 8. The three kinds of conics through eight points b}}{§ 8.}{The three kinds of conics through eight points \(b\).}
We now use the results of our investigations so far into the quartic of the \(z_\alpha\) as the starting point for a series of further investigations, which will be useful to us later, especially when we consider the resolvents of the Galois problem of degree 168.

\NFolio{I}{714}We take any four bitangents of our \(C_4\), multiply the left-hand sides of their equations together, and so find the quadruple represented by an equation of degree four, which we denote briefly by \(Q=0\). Our quartic \(f(z_\alpha)=0\) is then inscribed in the quadrilateral \(Q=0\) in the sense that \(C_4\) touches each side of the quadrilateral at two points \(b\). But notice that, in the same sense, every \(C_4\) of the entire pencil
\[Q+\varkappa f=0\tag{1}\]
is inscribed in the quadrilateral, since it too touches the quadrilateral \(Q=0\) at the very same eight points \(b\). The question we want to ask here is whether the pencil of quartics (1) might contain conics counted twice. Counted just once, such a conic would cut out the eight points \(b\) in question on the quadrilateral \(Q=0\)\Fn{The more general theory of curves of order 4 tells us that the question in the text is indeed to be answered in the affirmative for 315 of the quadruples that can be formed from the bitangents; cf., for example, Clebsch-Lindemann, \emph{Vorlesungen über Geometrie,} p. 852. We will not pursue this further in the text, however.}.

Now in the preceding section we found three particular systems of quadruples \(Q\), the first containing 28 conjugate quadruples and the other two seven conjugate quadruples each. For an example of the first system, we take as \(Q=0\) the equation given explicitly in (5) \Go{en-f-I-712}{p. 712}. This particular quadruple consists of the three real bitangents visible in \Go{en-fig-1-103}{Fig. 103} \Go{en-f-I-702}{p. 702} together with the line at infinity of the plane, and it is associated with the \(G_6\) of real collineations carrying \(C_4\) into itself. Here the figure shows us directly that the corresponding pencil of curves \(C_4\) contains a conic counted twice. Indeed, as the figure indicates, the six real points \(b\) lie on a circle. This then passes automatically through the two imaginary points \(b\) in question, since they are just the two imaginary circular points. Calculation confirms this result at once. We are to set up the equation of the conic in the form:
\[z_1^2+z_2^2+z_4^2+a(z_2z_4+z_4z_1+z_1z_2)=0.\tag{2}\]
Next, in (1) we substitute for \(Q\) and \(f\) their expressions (5) \Go{en-f-I-712}{p. 712} and (1) \Go{en-f-I-701}{p. 701}, and then we must determine \(\varkappa\) so that \((Q+\varkappa f)\) is the square of the left-hand side \NFolio{I}{715}of (2). As is easy to calculate, this is possible in only one way, namely for \(\varkappa=6\), \(a=3\):
\[Q+6f=(z_1^2+z_2^2+z_4^2+3z_1z_2+3z_2z_4+3z_4z_1)^2.\]
\emph{We thus have in}
\[z_1^2+z_2^2+z_4^2+3(z_1z_2+z_2z_4+z_4z_1)=0\tag{3}\]
\emph{a conic through the eight points \(b\) in question, and this conic itself of course belongs to a system of 28 conics conjugate under \(G_{168}\).}

There are much farther-reaching consequences when we now bring in the two systems of seven quadruples each, of which the \(Q_t\) and \(Q_t'\) given in (7) \Go{en-f-I-713}{p. 713} are examples. Here too each pencil of curves \(C_4\) contains \emph{one} conic counted twice, for we can verify at once, for example:
\[Q_t-(1-i\sqrt{7})f=\left\{z_1^2+z_2^2+z_4^2-\frac{1-i\sqrt{7}}{2}(z_1z_2+z_2z_4+z_4z_1)\right\}^2.\]
The seven conjugate conics in turn arise from one of them by repeatedly applying the operation \(S\)\Fn{Notice, for example, that the operations 1, \(S\), \(S^2\), \(\ldots\), \(S^6\) give a system of representatives for the corresponding \(G_{24}\).}. We therefore have the following important result: \emph{There are two different ways to cut out the 56 points \(b\) of \(C_4\) eight at a time by seven conjugate conics. The conics of the one kind are given by:}
\[\varepsilon^\nu z_1^2+\varepsilon^{2\nu}z_2^2+\varepsilon^{4\nu}z_4^2-\frac{1-i\sqrt{7}}{2}(\varepsilon^{5\nu}z_1z_2+\varepsilon^{3\nu}z_2z_4+\varepsilon^{6\nu}z_4z_1)=0;\tag{4}\]
\emph{those of the other kind by:}
\[\varepsilon^\nu z_1^2+\varepsilon^{2\nu}z_2^2+\varepsilon^{4\nu}z_4^2-\frac{1+i\sqrt{7}}{2}(\varepsilon^{5\nu}z_1z_2+\varepsilon^{3\nu}z_2z_4+\varepsilon^{6\nu}z_4z_1)=0.\tag{5}\]

Like the quadruples of bitangents we last considered, the \(2\cdot 7\) conics (4) and (5) correspond uniquely to the \(2\cdot 7\) octahedral groups \(G_{24}\), in such a way \emph{that each conic is carried into itself by the 24 collineations of its \(G_{24}\).} Here, however, let us at once take the still more general point of view and treat the left-hand sides of equations (4) and (5) as \emph{modular forms of level seven and dimension \(-4\)}. Let us note at once for later use that in the polygon each of these forms vanishes to order one at eight particular points equivalent to \(\omega=\varrho\), and also to order two at every cusp\Fn{Because of the corresponding property of the \(z_\alpha\).}; elsewhere, however, it is \NFolio{I}{716}everywhere finite and nonzero. Each of our \(2\cdot 7\) modular forms is reproduced up to a factor by each of the operations of its \(G_{24}\). But since \(G_{24}\) can be generated by a \(V_4\) and a \(V_2\) whose product \(V_4V_2\) is an operation \(V_3\), it is easy to see \emph{that the form in question is reproduced up to sign by the 24 operations.} We will readily see later that in fact it remains unchanged.

\SecHead{\SecMark{1-3-6-s9}{§ 9. The cubic contact curves of C₄. A distinguished system of them}}{§ 9.}{The cubic contact curves of \(C_4\). A distinguished system of them.}
A particularly interesting part of the theory of quartic curves deals with their \emph{cubic contact curves}\Fn{For these curves cf., for example, Clebsch-Lindemann, \emph{Vorl. über Geometrie} p. 852, and the discussion of root functions of order three in Weber, \emph{Theorie der Abel'schen Functionen vom Geschlechte 3} (Berlin, 1876) p. 119.}. As we intend to look more closely at some of them for our particular \(C_4\) of the \(z_\alpha\), let us first recall the following general theorems.

If the \(C_3\) given by \(g=0\) has simple contact at six points with a \(C_4\) represented by \(f=0\), we call \(C_3\) a contact curve of \(C_4\). For a \(C_4\) that does not split we can always give contact curves \(C_3\); any triple of bitangents we choose forms one. But starting from a single contact \(C_3\) represented by \(g=0\), it is easy to construct a whole system of \(\infty^3\) such curves for \(C_4\). For there are in all a further \(\infty^3\) plane cubics through the six points of contact of \(g=0\), since a \(C_3\) is not determined until nine of its points are given. This system of \(\infty^3\) cubics meets \(C_4\), besides the six points of contact of \(g=0\), in \(\infty^3\) further sextuples of points, \emph{and each such sextuple gives,} we claim, \emph{the set of points of contact for a certain contact \(C_3\) of the quartic.}

Let \(h=0\) be any one of the \(\infty^3\) cubics through the six points of contact of \(g=0\). Then the \(C_6\) represented by \(h^2=0\) passes through all twelve intersections of \(f=0\) and \(g=0\). By a familiar argument in geometry, the left-hand side of the equation \(h^2=0\) can therefore be written in the form
\[h^2=\mathsf{A}(z)\cdot f+\mathsf{B}(z)\cdot g,\tag{1}\]
where \(\mathsf{A}\) and \(\mathsf{B}\) are integral homogeneous functions of degree two and three, respectively, \NFolio{I}{717}in the three homogeneous coordinates. We can now see at once that \(\mathsf{B}=0\) gives the contact \(C_3\) that belongs to the curve \(h=0\) in the sense of our claim.

In passing we note that for a \(C_4\) there are altogether 64 distinct systems of \(\infty^3\) such contact curves \(C_3\) each, 36 of even and 28 of odd characteristic, in the terminology of the theory of the corresponding \(\vartheta\)-functions\Fn{These systems were first studied by Hesse; see his paper: \emph{Über Determinanten und ihre Anwendung in der Geometrie, insbesondere auf Curven vierter Ordnung,} Crelle's Journ. vol. 49 (1855). For the relation to theta functions cf. Clebsch: \emph{Über die Anwendung der Abel'schen Functionen in der Geometrie,} Cr. Journ. vol. 63 (1864), and Clebsch-Lindemann and Weber l. c.}. The 28 systems of the latter kind have a characteristic relation to the 28 bitangents of \(C_4\); on this point, see the references given. Above all, let us also keep in mind the theorem: \emph{Two contact curves \(C_3\) represented by \(\mathsf{B}=0\) and \(g=0\) belong to the same system if and only if \(\mathsf{B}\) and \(g\) can satisfy an equation}
\[\mathsf{B}g=h^2-\mathsf{A}f\tag{2}\]
\emph{or, what amounts to the same thing, if the twelve points of contact of \(\mathsf{B}=0\) and \(g=0\) lie on a cubic \(h=0\).}

Returning now to our particular \(C_4\) of the \(z_\alpha\), we see that its eight inflection triangles can clearly also be taken as contact curves \(C_3\), with the six points of contact of each of these curves coinciding in pairs at three points \(c\). It is these particular contact curves that we will consider next, so let us get their equations first of all. For the first inflection triangle let us take, say, our coordinate triangle of the \(z_\alpha\), which is thus represented by \(z_1z_2z_4=0\). A second arises from it by the operation \(T\), and the other six arise from the one so found by applying the operations \(S\), \(S^2\), \(\ldots\), \(S^6\). To put the resulting formulas in a convenient form, we write
\[\Delta\delta_\infty=7z_1z_2z_4,\]
where the factor \(\Delta\) on the left is later to be identified with the discriminant of the modular functions and was included to simplify the formulas that come up further on. We then write \(\delta_\nu(\omega_1, \omega_2)=\delta_\infty(-\omega_2, \omega_1+\nu\omega_2)\), with \(\nu\) running through the numbers 0, 1, \(\ldots\), 6. A short calculation gives: \NFolio{I}{718}\[\left\{\begin{aligned} \Delta\delta_\infty&=+7z_1z_2z_4,\\ \Delta\delta_\nu&=-z_1z_2z_4+\varepsilon^{5\nu}(z_1^3-z_4^2z_2)+\varepsilon^{3\nu}(z_2^3-z_1^2z_4)+\varepsilon^{6\nu}(z_4^3-z_2^2z_1)\\ &\quad -2(\varepsilon^{2\nu}z_1^2z_2+\varepsilon^{4\nu}z_2^2z_4+\varepsilon^\nu z_4^2z_1). \end{aligned}\right.\tag{3}\]
Setting these eight expressions equal to zero then gives our eight inflection triangles.

Let us add at once that these eight triangles are naturally associated with the eight conjugate half-metacyclic \(G_{21}\). After all, we have seen more than once that \(\Delta\delta_\infty\), when taken as a modular form of level 7, remains unchanged under all operations
\[\omega'\equiv\frac{\alpha\omega+\beta}{\delta}, \Mod{7}.\]
The 168 collineations of the \(z_\alpha\) give a permutation group \(G_{168}\) on the 8 triangles in question. Let us note its generators:
\[\left\{\begin{aligned} S:&\quad \delta_\infty(\omega_1+\omega_2, \omega_2)=\delta_\infty(\omega_1, \omega_2),\quad \delta_\nu(\omega_1+\omega_2, \omega_2)=\delta_{\nu+1}(\omega_1, \omega_2),\\ T:&\quad \delta_\infty(-\omega_2, \omega_1)=\delta_0(\omega_1, \omega_2),\quad \delta_\nu(-\omega_2, \omega_1)=\delta_{-\frac{1}{\nu}}(\omega_1, \omega_2), \end{aligned}\right.\tag{4}\]
where the indices in the two equations on the right are to be taken modulo 7.

The question now presents itself: to how many different ones of the 64 systems of contact curves \(C_3\) do the eight inflection triangles belong? \emph{They all belong, we claim, to one and the same system.} We show this at once by noting that our \(\delta\) satisfy the following identity:
\[-\frac{1}{7}\Delta\delta_\infty\cdot\Delta\delta_\nu=h_\nu^2(z_\alpha)-(\varepsilon^{6\nu}z_1z_4+\varepsilon^{3\nu}z_4z_2+\varepsilon^{5\nu}z_2z_1)f(z_\alpha),\tag{5}\]
where \(h\) is used as an abbreviation for the following expression:
\[h_\nu(z_\alpha)=z_1z_2z_4+\varepsilon^{3\nu}z_1^2z_4+\varepsilon^{5\nu}z_4^2z_2+\varepsilon^{6\nu}z_2^2z_1.\tag{6}\]
Thus for our particular \(C_4\) of the \(z_\alpha\) there is a distinguished system of cubic contact curves\Fn{Of even characteristic, moreover, since otherwise one of the 28 bitangents would have to be distinguished from the others, which, as we know, is not the case for our curve.}, namely the one that contains our eight inflection triangles. \emph{We want a system of cubics \(h=0\) whose moving intersections with \(C_4\) cut out the sextuples of points of contact for the system of contact curves \(C_3\) in question. Following} (5), \emph{we represent such a system by:}
\[h(z_\alpha)=\varkappa_0z_1z_2z_4+\varkappa_1z_1z_2^2+\varkappa_2z_2z_4^2+\varkappa_4z_4z_1^2=0.\tag{7}\]
Indeed, a direct calculation shows at once that each \NFolio{I}{719}of the \(\infty^3\) cubics given by (7) has, as it must, two points of intersection with our \(C_4\) at each vertex of the coordinate triangle of the \(z_\alpha\). \emph{For each curve \(h(z_\alpha)=0\),}
\[\begin{gathered} \Delta g=-\varkappa_0^2z_1z_2z_4+(\varkappa_1^2z_1^3+\cdots)-2(\varkappa_1\varkappa_2z_2^2z_4+\cdots)\\ -[(2\varkappa_0\varkappa_1-\varkappa_4^2)z_1z_2^2+\cdots]=0\end{gathered}\tag{8}\]
\emph{then gives the corresponding cubic contact curve,} with the abbreviation \(\Delta g\) for the left-hand side of this equation chosen in keeping with formula (5). And indeed a direct calculation shows at once that the following equation holds identically:
\[-\frac{1}{7}\Delta\delta_\infty\cdot\Delta g=h^2-(\varkappa_1^2z_1z_2+\varkappa_2^2z_2z_4+\varkappa_4^2z_4z_1)\cdot f.\tag{9}\]
We can see at once how equations (3) and (5) are included in (8) and (9). --- Finally, for equation (7) let us add that instead of \(\Delta\delta_\infty=0\) we could of course just as well have taken any of the other seven inflection triangles as our starting point for constructing a net of curves \(C_3\) that cuts out on \(C_4\) the same sextuples of points as (7).

\SecHead{\SecMark{1-3-6-s10}{§ 10. Introduction of the system of moduli Aγ}}{§ 10.}{Introduction of the system of moduli \(\mathsf{A}_\gamma\).}
What we did in the preceding section has especially far-reaching consequences if we now take the \(z_\alpha\) once more as moduli of level seven. On this assumption we must set \(f(z_\alpha)=0\), and by taking square roots in equations (5) and (9) of the preceding section we find:
\[\sqrt{\delta_\infty}\cdot\sqrt{\delta_\nu}=i\sqrt{7}\cdot\frac{h_\nu}{\Delta},\quad \sqrt{\delta_\infty}\cdot\sqrt{g}=i\sqrt{7}\cdot\frac{h}{\Delta}.\tag{1}\]
We see then that the products \(\sqrt{\delta_\infty}\cdot\sqrt{\delta_\nu}\), and more generally \(\sqrt{\delta_\infty}\cdot\sqrt{g}\), are moduli of level seven. The question we now take as our starting point is whether the same might hold for the factors \(\sqrt{\delta_\infty}\), \(\sqrt{\delta_\nu}\), etc., taken separately. In fact we will have to answer this question in the affirmative: \emph{The factors in question are, even when taken separately, single-valued modular forms, and indeed of level \(7\),} though this last property was achieved only by including the factor \(\Delta\) in the formulas of the preceding section.

Clearly we need prove our claim for only one of the quantities \(\sqrt{g}\), say for \(\sqrt{\delta_\infty}\); \NFolio{I}{720}it will then hold for them all. For this we go back to the first formula (3) \Go{en-f-I-718}{p. 718} and use it to interpret \(z_1z_2z_4\Delta^{-1}\) as a modular form of level seven and dimension six, so as to list in particular its zeros and points of discontinuity on the polygon \(F_{168}\). To begin with, however, each \(z_\alpha\) has a simple zero at each point \(c\), while \(\Delta\) vanishes there to order seven. In addition, there are the twelve zeros arising from the intersections of \(C_4\) with \(z_1z_2z_4=0\). From the known positions of these intersections we can sum up the result at once: \(z_1z_2z_4\Delta^{-1}\) becomes infinite to order four at each of the 24 points \(c\), except at the three vertices of the inflection triangle \(\Delta\delta_\infty=0\), where the quantity in question remains finite and nonvanishing. This last statement also holds for \(z_1z_2z_4\Delta^{-1}\) at every other point of the polygon \(F_{168}\).

If we now follow up this observation by taking the square root and passing from \(z_1z_2z_4\Delta^{-1}\) to
\[\mathsf{A}_0=\sqrt{\frac{z_1z_2z_4}{-\Delta}}\tag{2}\]
(a notation we introduce in place of \(\sqrt{\delta_\infty}\)), then by familiar theorems we have defined \emph{a single-valued modular form of dimension three}\Fn{Notice, for example, that \(\mathsf{A}_0^4\Delta\) is a modular function of level 7 that takes the values 0 or \(\infty\) only at the cusps of the polygon. Accordingly, as we know (cf. \Go{en-f-I-659}{p. 659}), \(\sqrt[4]{\Delta\mathsf{A}_0^4}\) is a modular function, and so \(\mathsf{A}_0\) is a modular form.}, which is reproduced under the operations of the principal congruence group of level seven, apart perhaps from its sign. We will see later, however, that the modular form \(\mathsf{A}_0\) actually remains unchanged under these operations, and it is in this sense that we already call it \emph{a modulus of level seven.} Pending this last proof, then, our claim above about the \(\sqrt{g}\) has been confirmed. --- For what comes next, by the way, it is enough to know that \(\mathsf{A}_0\), and with it the \(\sqrt{g}\) in general, are (single-valued) modular forms.

The modular form \(\mathsf{A}_0\), which we will now study further, \emph{becomes infinite to order two at each of the 21 points \(c\) other than the vertices of the coordinate triangle of the \(z_\alpha\), as follows directly from what we have just seen. At all other points of \(F_{168}\), including the three remaining points \(c\), \(\mathsf{A}_0\) is finite and nonvanishing. That \(\mathsf{A}_0\) is one of eight conjugate moduli uniquely associated with the eight inflection triangles and thus with the eight \(G_{21}\)} is clear at a glance.

\NFolio{I}{721}We will soon see, too, the fundamental importance of singling out three of the remaining moduli \(\sqrt{g}\) to study more closely. We can introduce them, say, by going back to (8) \Go{en-f-I-719}{p. 719}. If we set \(\varkappa_0=1\), \(\varkappa_1=\varkappa_2=\varkappa_4=0\), we get back, as \(\sqrt{g}\), the modulus \(\mathsf{A}_0\). If we next take \(\varkappa_1=1\), then \(\varkappa_2=1\), and finally \(\varkappa_4=1\), with the three other quantities zero in each case, we get three further moduli to go with \(\mathsf{A}_0\):
\[\mathsf{A}_1=\sqrt{\frac{z_1^3+z_2z_4^2}{\Delta}},\quad \mathsf{A}_2=\sqrt{\frac{z_2^3+z_4z_1^2}{\Delta}},\quad \mathsf{A}_4=\sqrt{\frac{z_4^3+z_1z_2^2}{\Delta}}.\tag{3}\]
As for the position of these moduli in the group, we see that they are reproduced by the operation \(S\) up to a root of unity, but are permuted by \(U\). We conclude at once: \emph{Our quantities belong to a system of 24 conjugate moduli that split into eight triples associated with the \(G_{21}\).} Thus the three moduli (3) belong with \(\mathsf{A}_0\) to the same \(G_{21}\).

So far the four quantities \(\mathsf{A}_\gamma\) have been determined only up to sign. To make a definite choice here, let us begin by fixing for \(\mathsf{A}_0\), in accordance with (2) \Go{en-f-I-702}{p. 702}, the approximation valid at \(\omega=i\infty\):
\[\mathsf{A}_0=\left(\frac{\omega_2}{2\pi}\right)^3\cdot\varkappa^{\frac{5}{6}},\tag{4}\]
where \(\varkappa\) is the numerical constant that already occurs in the formulas (2) \Go{en-f-I-702}{p. 702} just cited. For the other three \(\mathsf{A}_\gamma\), let us take the corresponding choice from the formulas:
\[\frac{\mathsf{A}_1}{\mathsf{A}_0}=\frac{z_2}{z_4},\quad \frac{\mathsf{A}_2}{\mathsf{A}_0}=\frac{z_4}{z_1},\quad \frac{\mathsf{A}_4}{\mathsf{A}_0}=\frac{z_1}{z_2}.\tag{5}\]
These follow very easily, up to signs, from (2) and (3) when we take \(f(z_\alpha)=0\) into account. With the signs chosen as in formula (5), the \(\mathsf{A}_\gamma\) are now indeed completely determined.

We now use formulas (5) in turn, together with the known behavior of \(\mathsf{A}_0\) and the \(z_\alpha\), to find the zeros and points of discontinuity of the other three \(\mathsf{A}_\gamma\) on the polygon. A moment's thought gives: \emph{At each of the points \(c\), \(\mathsf{A}_\gamma\) becomes infinite to order two, except only at the three vertices \(c_\alpha\) of the coordinate triangle\Fn{Let \(c_\alpha\) be the point of contact of the tangent \(z_\alpha=0\) to \(C_4\).}; at the point \(c_\gamma\), \(\mathsf{A}_\gamma\) is \(\infty\) to order one, at the point \(c_{4\gamma}\) it is \(\infty\) to order two, and at the point \(c_{2\gamma}\) it vanishes to order three.} At all other points of the polygon, however, \(\mathsf{A}_\gamma\) is finite and nonzero.

\NFolio{I}{722}We can look at these facts in a still more uniform way by thinking of the four moduli \(\mathsf{A}_\gamma\) as having a point of discontinuity of order two at each of the 24 points \(c\). We see at once that in this view each \(\mathsf{A}_\gamma\) has \emph{six} zeros in all on the polygon: \emph{for \(\mathsf{A}_0\) they lie in pairs at the three points \(c_\gamma\), while for \(\mathsf{A}_\gamma\) (with \(\gamma=1, 2, 4\)) one zero lies at \(c_\gamma\) and the other five are all at \(c_{2\gamma}\).} Apart from the zeros and points of discontinuity thus identified, there are no others on the polygon for our modular forms \(\mathsf{A}_\gamma\).

Now, with arbitrary constants \(\varkappa\), form the expression
\[\varkappa_0\mathsf{A}_0+\varkappa_1\mathsf{A}_1+\varkappa_2\mathsf{A}_2+\varkappa_4\mathsf{A}_4\tag{6}\]
and divide it by \(\mathsf{A}_0\). The quotient is an algebraic function on \(F_{168}\), and one with six points of discontinuity provided that \(\varkappa_1\), \(\varkappa_2\), \(\varkappa_4\) are nonzero. At the same time, we see that the function in question can be identically equal to a constant (namely 0) only if all four \(\varkappa=0\); the four \(\mathsf{A}_\gamma\) are thus, as we shall say, linearly independent. \emph{In} (6) \emph{we have thus found a system of \(\infty^3\) moduli of level seven with six moving zeros, and the resulting sextuples of points form} (to use the terminology of \Go{en-f-I-562}{p. 562} ff.) \emph{an \(\infty^3\)-fold complete family.} We know this family very well: if we set expression (6) equal to zero and use (5) to replace the \(\mathsf{A}\) by the \(z_\alpha\), we come back to the equation \(h(z_\alpha)=0\) given in (7) \Go{en-f-I-718}{p. 718}. Given the meaning of this last equation, it follows at once: \emph{The system of zeros of} (6), \emph{viewed on \(C_4\), is exactly the family of sextuples of points of contact for our distinguished system of contact curves \(C_3\).} We may therefore say that the purpose of introducing the system of moduli \(\mathsf{A}_\gamma\) is to let us use these quantities to represent the often-mentioned \(\infty^3\)-fold family of sextuples of points of contact in the simplest way, namely by setting the linear expression (6) equal to zero.

Of the many consequences of this, we take up first those that lead us back to the formulas of the preceding section.

\SecHead{\SecMark{1-3-6-s11}{§ 11. Relations between √δ and the Aγ. The system of substitutions of the Aγ}}{§ 11.}{Relations between \(\sqrt{\delta}\) and the \(\mathsf{A}_\gamma\). The system of substitutions of the \(\mathsf{A}_\gamma\).}
Now that the four quantities \(\mathsf{A}_\gamma\) alone have proved sufficient to represent the \(\infty^3\)-fold complete family of the sextuples of points so often mentioned, \NFolio{I}{723}let us consider any one of the modular forms \(\sqrt{g}\). The six points of contact of the contact \(C_3\) given by \(g=0\) (cf. formula (1) \Go{en-f-I-719}{p. 719}) give the zeros of the form \(\sqrt{g}\), and these zeros therefore form one of the sets of points in this family. It follows without difficulty that \(\sqrt{g}\) must be expressible in the form (6), and in fact a short calculation from the formulas of the section before last gives:
\[\sqrt{g}=\varkappa_0\mathsf{A}_0+\varkappa_1\mathsf{A}_1+\varkappa_2\mathsf{A}_2+\varkappa_4\mathsf{A}_4.\]
This includes the particular formulas
\[\left\{\begin{aligned} \sqrt{\delta_\infty}&=-i\sqrt{7}\mathsf{A}_0,\\ \sqrt{\delta_\nu}&=\mathsf{A}_0+\varepsilon^{-\nu}\mathsf{A}_1+\varepsilon^{-2\nu}\mathsf{A}_2+\varepsilon^{-4\nu}\mathsf{A}_4, \end{aligned}\right.\tag{1}\]
which, by the way, also follow directly from (5) \Go{en-f-I-718}{p. 718}. \emph{By these formulas, the eight quantities \(\sqrt{\delta}\) are expressed in terms of the four \(\mathsf{A}_\gamma\) by a Jacobi scheme} (cf. \Go{en-f-I-645}{p. 645}). The right-hand sides of equations (1) also show how the signs of these moduli of level seven are chosen in passing from \(\delta\) to \(\sqrt{\delta}\).

By combining formulas (1) suitably, we can, conversely, \emph{express the \(\mathsf{A}_\gamma\) in terms of the roots \(\sqrt{\delta}\),} as follows:
\[\left\{\begin{aligned} 7\mathsf{A}_0&=i\sqrt{7}\sqrt{\delta_\infty}=\sum\sqrt{\delta_\nu},\\ 7\mathsf{A}_1&=\sum\varepsilon^\nu\sqrt{\delta_\nu},\\ 7\mathsf{A}_2&=\sum\varepsilon^{2\nu}\sqrt{\delta_\nu},\\ 7\mathsf{A}_4&=\sum\varepsilon^{4\nu}\sqrt{\delta_\nu}, \end{aligned}\right.\tag{2}\]
where the sums are over \(\nu\) and run through the values 0, 1, 2, \(\cdots\), 6. On the other hand, we have the following identities for the \(\sqrt{\delta}\):
\[\sum\varepsilon^{-\nu}\sqrt{\delta_\nu}=0,\quad \sum\varepsilon^{-2\nu}\sqrt{\delta_\nu}=0,\quad \sum\varepsilon^{-4\nu}\sqrt{\delta_\nu}=0.\tag{3}\]

Under the homogeneous modular substitutions the \(\sqrt{\delta}\) give a permutation group, though changes of sign of the individual quantities will also occur. The order of the group that arises in this way will not, however, be 168 but \(2\cdot 168\). For we are now dealing with modular forms of \emph{odd} dimension, and these change sign when the homogeneous operation \(T^2\) is applied. From this, using formulas (2) and (1), \NFolio{I}{724}we can also see how the \(\mathsf{A}_\gamma\) behave under homogeneous modular substitutions. We express a transformed \(\mathsf{A}_\gamma\) linearly in terms of the permuted \(\sqrt{\delta}\), i.e. in terms of the original \(\sqrt{\delta}\); then by (1) we replace these by linear combinations of the original \(\mathsf{A}_\gamma\). Thus the theorem: \emph{The four moduli \(\mathsf{A}_\gamma\) are reproduced linearly under homogeneous modular substitutions\Fn{The linear reproduction of the \(\mathsf{A}_\gamma\) also follows from our general discussion of this point on \Go{en-f-I-564}{p. 564} ff. Note that the \(\infty^3\)-fold family of sets of zeros of (6) \Go{en-f-I-722}{p. 722}, being distinguished, is carried into itself by the 168 collineations of \(C_4\).}. Unlike the \(z_\alpha\), however, they are modular forms of odd dimension, and will thus form a quaternary substitution group of order \(2\cdot 168\) holohedrically isomorphic to the homogeneous \(G_{2\cdot 168}\)\Fn{Note throughout the analogy between what we are doing now and what we did for level five (\Go{en-f-I-643}{p. 643} ff.). We will discuss these points together at the end of the following chapter.}.}

To compute the system of substitutions of the \(\mathsf{A}_\gamma\), we can, for example, find the effect on the \(\mathsf{A}_\gamma\) of the two homogeneous substitutions \(S\) and \(T\) fixed in (1) and (2) \Go{en-f-I-57}{p. 57}. To begin with, \(S\) presents not the slightest difficulty. Since \(\delta_\infty\) is invariant under \(S\), at most the sign of \(\mathsf{A}_0\) can change. But as we see easily from the approximation formula (4) \Go{en-f-I-721}{p. 721}, \(\mathsf{A}_0\) itself remains unchanged. Next, the behavior of \(\mathsf{A}_1\), \(\mathsf{A}_2\), \(\mathsf{A}_4\) follows from (5) \Go{en-f-I-721}{p. 721} by using the corresponding behavior of the \(z_\alpha\). To sum up, we find:
\[S:\quad \mathsf{A}_0'=\mathsf{A}_0,\quad \mathsf{A}_1'=\varepsilon^{-1}\mathsf{A}_1,\quad \mathsf{A}_2'=\varepsilon^{-2}\mathsf{A}_2,\quad \mathsf{A}_4'=\varepsilon^{-4}\mathsf{A}_4.\tag{4}\]
Conversely, by (1) we get from this, for the \(\sqrt{\delta}\):
\[S:\quad \sqrt{\delta_\infty'}=\sqrt{\delta_\infty},\quad \sqrt{\delta_\nu'}=\sqrt{\delta_{\nu+1}}.\tag{5}\]

Finding the quaternary substitution \(T\) takes a little more work. For the effect of \(T\) on \(\sqrt{\delta}\) we first write down from (4) \Go{en-f-I-718}{p. 718} the following provisional equations:
\[\begin{gathered} \sqrt{\delta_\infty'}=e\sqrt{\delta_0},\\ \sqrt{\delta_1'}=e_1\sqrt{\delta_6},\quad \sqrt{\delta_2'}=e_2\sqrt{\delta_3},\quad \sqrt{\delta_4'}=e_4\sqrt{\delta_5}, \end{gathered}\]
where the \(e_\alpha\) stand for \(+1\) or \(-1\). To begin with, we claim that \(e_1=e_2=e_4=e\). To prove this, we read off from (1) \Go{en-f-I-723}{p. 723} and (5) \Go{en-f-I-721}{p. 721}:
\[\frac{\sqrt{\delta_1'}}{\sqrt{\delta_\infty'}}=\frac{-1}{i\sqrt{7}}\left(1+\varepsilon^{-1}\frac{z_2'}{z_4'}+\varepsilon^{-2}\frac{z_4'}{z_1'}+\varepsilon^{-4}\frac{z_1'}{z_2'}\right),\tag{6}\]
\NFolio{I}{725}\[\frac{\sqrt{\delta_6}}{\sqrt{\delta_0}} = \frac{1 + \varepsilon\frac{z_2}{z_4} + \varepsilon^2\frac{z_4}{z_1} + \varepsilon^4\frac{z_1}{z_2}}{1 + \frac{z_2}{z_4} + \frac{z_4}{z_1} + \frac{z_1}{z_2}}, \tag{7}\]
while on the other hand we have the identity
\[\frac{\sqrt{\delta_1'}}{\sqrt{\delta_\infty'}} = \frac{e_1}{e}\frac{\sqrt{\delta_6}}{\sqrt{\delta_0}}.\tag{8}\]
Now set \(\omega = i\infty\) in the last equation. Of the three quotients of the \(z_\alpha\) in (7), the second, \(\frac{z_4}{z_1}\), becomes infinite to the highest order, so that the value of expression (7) is simply \(\varepsilon^2\). On the other hand, from (5) \Go{en-f-I-705}{p. 705} we get for the \(z_\alpha'\) in (6) the ratios:
\[z_1' : z_2' : z_4' = (\varepsilon^4 - \varepsilon^3) : (\varepsilon^2 - \varepsilon^5) : (\varepsilon - \varepsilon^6),\]
from which we calculate at once:
\[\frac{z_1'}{z_2'} = \varepsilon^2 + \varepsilon^5, \quad \frac{z_2'}{z_4'} = \varepsilon + \varepsilon^6, \quad \frac{z_4'}{z_1'} = \varepsilon^4 + \varepsilon^3.\]
Thus for \(\omega = i\infty\), (8) reads explicitly:
\[1 + \varepsilon^{-1}(\varepsilon + \varepsilon^6) + \varepsilon^{-2}(\varepsilon^4 + \varepsilon^3) + \varepsilon^{-4}(\varepsilon^2 + \varepsilon^5) = -\frac{e_1}{e}\cdot\varepsilon^2\cdot i\sqrt{7},\]
and evaluating the left-hand side now gives \(e_1 = e\). We find \(e_2 = e\) and \(e_4 = e\) in exactly the same way. To determine the value of \(e\), however, we use an argument we have made several times already: we require that \(ST\) give the identity for the first time on the sixth application. This gives \(e = +1\), and with it the permutation \(T\) of the \(\sqrt{\delta}\) in its final form:
\[\left\{\begin{aligned} &\sqrt{\delta_\infty'} = \sqrt{\delta_0}, \quad \sqrt{\delta_0'} = -\sqrt{\delta_\infty}, \\ &\sqrt{\delta_1'} = \sqrt{\delta_6}, \quad \sqrt{\delta_2'} = \sqrt{\delta_3}, \quad \sqrt{\delta_4'} = \sqrt{\delta_5}. \end{aligned}\right. \tag{9}\]
We now follow the procedure given above. Using (2) and (9), we express \(\mathsf{A}_\gamma'\) in terms of the original \(\sqrt{\delta}\), and then express these in terms of the \(\mathsf{A}_\gamma\). A short calculation gives, for \(T\):
\[T: \left\{\begin{aligned} -i\sqrt{7}\mathsf{A}_0' &= \mathsf{A}_0 + \mathsf{A}_1 + \mathsf{A}_2 + \mathsf{A}_4, \\ -i\sqrt{7}\mathsf{A}_1' &= 2\mathsf{A}_0 + (\varepsilon^2 + \varepsilon^5)\mathsf{A}_1 + (\varepsilon + \varepsilon^6)\mathsf{A}_2 + (\varepsilon^4 + \varepsilon^3)\mathsf{A}_4, \\ -i\sqrt{7}\mathsf{A}_2' &= 2\mathsf{A}_0 + (\varepsilon + \varepsilon^6)\mathsf{A}_1 + (\varepsilon^4 + \varepsilon^3)\mathsf{A}_2 + (\varepsilon^2 + \varepsilon^5)\mathsf{A}_4, \\ -i\sqrt{7}\mathsf{A}_4' &= 2\mathsf{A}_0 + (\varepsilon^4 + \varepsilon^3)\mathsf{A}_1 + (\varepsilon^2 + \varepsilon^5)\mathsf{A}_2 + (\varepsilon + \varepsilon^6)\mathsf{A}_4. \end{aligned}\right. \tag{10}\]
In (4) and (10) taken together we now have \emph{the generators of the quaternary substitution group \(G_{2\cdot 168}\) of the modular forms \(\mathsf{A}_\gamma\)}. From here it would \NFolio{I}{726}be no trouble at all to set out the whole quaternary group in a form easy to survey.

We now have everything we need to see that the \(\mathsf{A}_\gamma\) really are moduli of level \emph{seven}. We form the generators of the homogeneous principal congruence group of level seven from \(S\) and \(T\) and calculate how they act on the \(\mathsf{A}_\gamma\) using (4) and (10). The \(\mathsf{A}_\gamma\) themselves are unchanged, as a suitable procedure shows without much calculation. Still, let us note that we will later have other means of seeing quite directly that the \(\mathsf{A}_\gamma\) are modular forms of level seven.

\SecHead{\SecMark{1-3-6-s12}{§ 12. The sextic space curve of the Aγ}}{§ 12.}{The sextic space curve of the \(\mathsf{A}_\gamma\).}
Our investigations into the system of moduli \(\mathsf{A}_\gamma\) take a particularly clear form if we apply the general discussion of normal curves on \Go{en-f-I-565}{p. 565} ff. to the concluding results of the section before last. In the sense of that discussion, the sets of zeros of the moduli (6) \Go{en-f-I-722}{p. 722}, as we have already stressed, form an \(\infty^3\)-fold complete family of sextuples of points, and all six points of each set are moving, without exception. If we then take the \(\mathsf{A}_\gamma\) as homogeneous coordinates of the space \(R_3\), \emph{the Riemann surface \(F_{168}\) is put in single-valued correspondence with a sextic curve lying properly in this space, which we will from now on call the \(C_6\) of the \(\mathsf{A}_\gamma\).}

We can read off the following theorems about this curve directly from what we have done. By way of the Riemann surface \(F_{168}\), the \(C_6\) of the \(\mathsf{A}_\gamma\) is in single-valued correspondence with the \(C_4\) of the \(z_\alpha\); this correspondence is expressed rationally by the formulas already set down in (5) \Go{en-f-I-721}{p. 721}:
\[\frac{\mathsf{A}_1}{\mathsf{A}_0} = \frac{z_2}{z_4}, \quad \frac{\mathsf{A}_2}{\mathsf{A}_0} = \frac{z_4}{z_1}, \quad \frac{\mathsf{A}_4}{\mathsf{A}_0} = \frac{z_1}{z_2}. \tag{1}\]
We leave a direct representation of \(C_6\) for the next section. The \(C_6\) of the \(\mathsf{A}_\gamma\) is carried into itself by 168 different collineations of the space \(R_3\). The generators of this collineation group are given in formulas (4) and (10) of the preceding section. We return here to 168 as the number of collineations, by the way, because in our setup only the ratios of the \(\mathsf{A}_\gamma\) have geometric meaning, so that changing the signs of all the \(\mathsf{A}_\gamma\) at once leaves every point of \(R_3\) where it is. Finally, the sextuples of points at which the \(C_4\) of the \(z_\alpha\) is touched by \NFolio{I}{727}the contact curves \(C_3\) of the distinguished system become on \(C_6\) the sets of points cut out by the planes of the \(R_3\) of the \(\mathsf{A}_\gamma\). This is clear from the outset, given the way we introduced \(C_6\).

Above all, however, we can now give an elegant interpretation of our theorems on the vanishing of the forms \(\mathsf{A}_\gamma\). Let us call the plane represented by \(\mathsf{A}_0 = 0\) a \emph{principal plane} in the space \(R_3\) of the \(\mathsf{A}_\gamma\). Under the 168 collineations there are then \emph{eight} conjugate principal planes altogether, whose equations we read off from formulas (10) and (4) of the preceding section:
\[\mathsf{A}_0 = 0, \quad \mathsf{A}_0 + \varepsilon^{-\nu}\mathsf{A}_1 + \varepsilon^{-2\nu}\mathsf{A}_2 + \varepsilon^{-4\nu}\mathsf{A}_4 = 0.\tag{2}\]
The six zeros of \(\mathsf{A}_0\) came together in pairs at the three points \(c_1\), \(c_2\), \(c_4\). Hence the theorem: \emph{Each principal plane touches \(C_6\) at three distinct points, and all the resulting \(3 \cdot 8\) points of contact give us directly the set of \(24\) points \(c\) on \(C_6\).}

The planes of \(R_3\) represented by \(\mathsf{A}_1 = 0\), \(\mathsf{A}_2 = 0\), \(\mathsf{A}_4 = 0\) will be called \emph{secondary planes}. Under the 168 collineations we get in all 24 secondary planes, conjugate to one another, whose equations we could easily copy out from (10) \Go{en-f-I-725}{p. 725}. From the positions of the zeros of each form \(\mathsf{A}_\gamma\) we have the result: \emph{Each secondary plane has five consecutive points of intersection with \(C_6\) at a particular point \(c\). It thus has contact of order four there and then cuts out one further point \(c\) on \(C_6\).}

Following up this theorem, we come to an arrangement of the 24 secondary planes quite analogous to the one we found for the 24 inflection tangents of the \(C_4\) of the \(z_\alpha\). We find that each triple of points \(c\) on \(C_6\) cut out by a principal plane has an associated triple of secondary planes. Together with the corresponding principal plane, this triple forms a \emph{tetrahedron, and there are clearly eight conjugate tetrahedra of this kind, associated in the familiar way with the eight half-metacyclic \(G_{21}\).} One of these tetrahedra is our coordinate tetrahedron of the \(\mathsf{A}_\gamma\), and it is carried into itself by the \(G_{21}\) of the operations
\[\omega' \equiv \frac{\alpha\omega + \beta}{\delta}, \Mod{7}. \tag{3}\]

For an application we will make in the following section, let us call the vertices of these tetrahedra opposite the principal planes the \emph{eight principal points}, while the other 24 vertices, by contrast, are to be called the \NFolio{I}{728}24 \emph{secondary points}. The coordinates of the principal point belonging to the tetrahedron of the \(\mathsf{A}_\gamma\) are
\[\mathsf{A}_0 : \mathsf{A}_1 : \mathsf{A}_2 : \mathsf{A}_4 = 1 : 0 : 0 : 0; \tag{4}\]
from these, by a suitable use of (4) and (10) \Go{en-1-3-6-s11}{§ 11}, we calculate the coordinates of the other seven principal points:
\[\mathsf{A}_0 : \mathsf{A}_1 : \mathsf{A}_2 : \mathsf{A}_4 = 1 : 2\varepsilon^{-\nu} : 2\varepsilon^{-2\nu} : 2\varepsilon^{-4\nu}. \tag{5}\]
Finally, we see at once that the 24 secondary points are the points \(c\) of the sextic curve, whereas the eight principal points do not lie on \(C_6\) at all.

\SecHead{\SecMark{1-3-6-s13}{§ 13. Direct representation of the C₆ of the Aγ. The C₆ as the curve of cone vertices for a net of quadrics}}{§ 13.}{Direct representation of the \(C_6\) of the \(\mathsf{A}_\gamma\). The \(C_6\) as the curve of cone vertices for a net of quadrics.}
So far we have not given a direct algebraic representation of the \(C_6\) of the \(\mathsf{A}_\gamma\). To conclude, we want to do this in the course of a very interesting geometric argument, which will show us the single-valued correspondence of the \(C_6\) of the \(\mathsf{A}_\gamma\) with the \(C_4\) of the \(z_\alpha\) in an entirely new light.

First, from (1) \Go{en-f-I-726}{p. 726} together with \(f(z_\alpha) = 0\), let us derive the following four relations that hold identically between the modular forms \(\mathsf{A}_\gamma\):
\[\left\{\begin{aligned} &\mathsf{A}_0^3 = \mathsf{A}_1\mathsf{A}_2\mathsf{A}_4, \\ &\mathsf{A}_0\mathsf{A}_1^2 + \mathsf{A}_1\mathsf{A}_4^2 + \mathsf{A}_2\mathsf{A}_0^2 = 0, \\ &\mathsf{A}_0\mathsf{A}_2^2 + \mathsf{A}_2\mathsf{A}_1^2 + \mathsf{A}_4\mathsf{A}_0^2 = 0, \\ &\mathsf{A}_0\mathsf{A}_4^2 + \mathsf{A}_4\mathsf{A}_2^2 + \mathsf{A}_1\mathsf{A}_0^2 = 0. \end{aligned}\right. \tag{1}\]
The first follows directly from (1) \Go{en-f-I-726}{p. 726}. For the other three, divide \(f(z_\alpha) = 0\) in turn by the three terms of \(f\) and, using (1) \Go{en-f-I-726}{p. 726}, replace the quotients of the \(z_\alpha\) by the \(\mathsf{A}_\gamma\). We will interpret equations (1) as \emph{cubic surfaces} in the space of the \(\mathsf{A}_\gamma\), and we note \emph{that the whole \(C_6\) of the \(\mathsf{A}_\gamma\) lies on each one of these surfaces.} But here the question arises whether or not these four surfaces cut out \emph{just} \(C_6\). Rather than settle this directly, let us give the geometric argument we have in view, which will then let us answer the question\Fn{The general theory we are using here is due to Hesse, who worked it out in his two papers: \emph{Über Determinanten und ihre} \emph{Anwendung in der Geometrie}, \emph{Über Doppeltangenten der ebenen Curve vierter Ordnung}, Cr. Journal vol. 49, 1855. We will, however, present Hesse's theory at once in the notation and under the assumptions used here in the text.}.

\NFolio{I}{729}At the end of the preceding section we gave the coordinates of the eight principal points in the space of the \(\mathsf{A}_\gamma\) (formulas (4) and (5) \Go{en-1-3-6-s12}{§ 12}), and we now claim \emph{that these eight points are the base points of a net of quadrics.} Rather than assume any general theorems on this point, we give directly, in
\[2\mathsf{A}_0\mathsf{A}_4 - \mathsf{A}_2^2 = 0, \quad 2\mathsf{A}_0\mathsf{A}_1 - \mathsf{A}_4^2 = 0, \quad 2\mathsf{A}_0\mathsf{A}_2 - \mathsf{A}_1^2 = 0,\tag{2}\]
three quadrics that clearly do not belong to the same pencil, and that each pass through all eight principal points, as an easy calculation shows. If, then, we take \(z_1 : z_2 : z_4\) for now to be nothing more than freely varying parameters, in
\[z_1(2\mathsf{A}_0\mathsf{A}_4 - \mathsf{A}_2^2) + z_2(2\mathsf{A}_0\mathsf{A}_1 - \mathsf{A}_4^2) + z_4(2\mathsf{A}_0\mathsf{A}_2 - \mathsf{A}_1^2) = 0\tag{3}\]
we have written down directly the net of surfaces whose existence we claimed.

As for the shape of the three surfaces (2), we readily recognize them as cones of degree 2, with the three secondary points among the vertices of the coordinate tetrahedron as their respective vertices. Each cone, moreover, touches the principal plane \(\mathsf{A}_0 = 0\) and one of the secondary planes \(\mathsf{A}_\gamma = 0\) in a characteristic way. Following this up, let us now look in general for the cones among the surfaces of the net (3). As we will see at once, this gives us \emph{one} condition on \(z_1 : z_2 : z_4\), so that there are \(\infty^1\) cones in all in the net (3). What matters most, however, is that the vertices of these cones form a singly infinite manifold in the space of the \(\mathsf{A}_\gamma\), that is, a \emph{curve}. We call it \emph{the curve of cone vertices belonging to the net \((3)\).}

To find the equations of this curve \(C\), recall that if \(F(\mathsf{A}_\gamma) = 0\) represents a cone, at its vertex all four derivatives vanish at the same time: \(\frac{\partial F}{\partial \mathsf{A}_\gamma} = 0\). Forming these four derivatives for (3) and setting them equal to zero, we get the following system of four equations: \NFolio{I}{730}\[\begin{array}{rrrl} z_1\mathsf{A}_4 & + z_2\mathsf{A}_1 & + z_4\mathsf{A}_2 & = 0, \\ & z_2\mathsf{A}_0 & - z_4\mathsf{A}_1 & = 0, \\ -z_1\mathsf{A}_2 & & + z_4\mathsf{A}_0 & = 0, \\ z_1\mathsf{A}_0 & - z_2\mathsf{A}_4 & & = 0. \end{array} \tag{4}\]
Now we eliminate the \(\mathsf{A}\) to find the discriminant of (3) in the form
\[\begin{vmatrix} 0, & z_1, & z_2, & z_4 \\ z_1, & -z_2, & 0, & 0 \\ z_2, & 0, & -z_4, & 0 \\ z_4, & 0, & 0, & -z_1 \end{vmatrix} = 0. \tag{5}\]
If, however, we now interpret the \(z_\alpha\) as homogeneous coordinates in a plane, (5) represents \emph{a quartic curve \(C_4\)} in that plane, and the following theorem is immediate: \emph{To each point of this \(C_4\) there corresponds a unique cone \((3)\) and hence a point of the curve of cone vertices \(C\), and conversely.} The equations of this last curve \(C\) follow simply by eliminating the \(z_\alpha\) from (4), in the form of a matrix set equal to zero:
\[\begin{vmatrix} \mathsf{A}_4, & \mathsf{A}_1, & \mathsf{A}_2 \\ 0, & \mathsf{A}_0, & -\mathsf{A}_1 \\ -\mathsf{A}_2, & 0, & \mathsf{A}_0 \\ \mathsf{A}_0, & -\mathsf{A}_4, & 0 \end{vmatrix} = 0. \tag{6}\]
Written out in full, this must then be split into the four equations:
\[\begin{gathered} \begin{vmatrix} 0, & \mathsf{A}_0, & -\mathsf{A}_1 \\ -\mathsf{A}_2, & 0, & \mathsf{A}_0 \\ \mathsf{A}_0, & -\mathsf{A}_4, & 0 \end{vmatrix} = 0, \quad \begin{vmatrix} \mathsf{A}_4, & \mathsf{A}_1, & \mathsf{A}_2 \\ 0, & \mathsf{A}_0, & -\mathsf{A}_1 \\ \mathsf{A}_0, & -\mathsf{A}_4, & 0 \end{vmatrix} = 0, \\ \begin{vmatrix} \mathsf{A}_4, & \mathsf{A}_1, & \mathsf{A}_2 \\ 0, & \mathsf{A}_0, & -\mathsf{A}_1 \\ -\mathsf{A}_2, & 0, & \mathsf{A}_0 \end{vmatrix} = 0, \quad \begin{vmatrix} \mathsf{A}_4, & \mathsf{A}_1, & \mathsf{A}_2 \\ -\mathsf{A}_2, & 0, & \mathsf{A}_0 \\ \mathsf{A}_0, & -\mathsf{A}_4, & 0 \end{vmatrix} = 0. \end{gathered} \tag{7}\]

To conclude, let us now evaluate the determinants (5) and (7) explicitly. In place of (5) we get:
\[z_1^3z_4 + z_4^3z_2 + z_2^3z_1 = 0. \tag{8}\]
Thus the result: \emph{The plane \(C_4\) in one-to-one correspondence with the curve of cone vertices is our familiar \(C_4\) of the \(z_\alpha\).} If, on the other hand, we work out in full the four equations (7), which describe just the curve of cone vertices, we come straight back to the four relations (1). \NFolio{I}{731}Thus the further result: \emph{The \(C_6\) of the \(\mathsf{A}_\gamma\) is either a component of the curve of cone vertices or actually identical with it, according as the four equations \((1)\) do not yet suffice to represent \(C_6\) or they represent this curve alone.} Only the latter of these two cases is possible, however, for through the \(C_4\) of the \(z_\alpha\) the curve of cone vertices is related to the \(C_6\) of the \(\mathsf{A}_\gamma\) by a correspondence that is single-valued \emph{in both directions}\Fn{The same conclusion can also be reached by examining equations (6) in a suitable way and recognizing the curve of cone vertices as a sextic space curve.}. \emph{Thus our sextic curve of the \(\mathsf{A}_\gamma\) is the curve of cone vertices of the net \((3)\) of quadrics, and as such it is cut out exactly by the relations \((1)\).}

The mutual correspondence between the two curves can now readily be expressed by solving equations (4). We can clearly set the \(\mathsf{A}_\gamma\) proportional to integral rational functions of degree three in the \(z_\alpha\) in four different ways, just as, conversely, we can find the \(z_\alpha\) proportional to integral rational functions of degree two in the \(\mathsf{A}_\gamma\) in six ways. But all these proportions can be derived from (1) \Go{en-f-I-726}{p. 726} by means of (1) and (7), and so tell us nothing new.

\ShortRule
We thus bring to a close the theory of the systems of moduli \(z_\alpha\) and \(\mathsf{A}_\gamma\) of level seven; in the form we have given it, it will prove entirely sufficient for treating the corresponding Galois problem.

\clearpage
\UnitStart{1-3-7}{3}{III, 7. The Galois problem of degree 168 and its resolvents of degrees 8 and 7. – Closing remarks}{4}
\NFolio{I}{732}\ChapNo{Chapter 7.}\ChapTitle{The Galois problem of degree 168 and its resolvents of degrees 8 and 7. --- Closing remarks.}
The detailed account we gave in the preceding chapter of the systems of moduli \(z_\alpha\) and \(\mathsf{A}_\gamma\) belonging to level \(q = 7\) now lets us set up, with comparatively little effort, the Galois problem of degree 168 belonging to the principal congruence group \(\Gamma_{168}\). If we look only at prime levels, this is the next in the series of problems that follow the icosahedral problem (\(q = 5\)). Just as a series of \emph{invariant-theoretic} arguments gave us the icosahedral equation explicitly there (“Ikos.” p. 56), so we shall proceed here in quite the same way with the equation of degree 168. The decomposition of the finite \(G_{168}\), as we learned it earlier, then gives us an overview of the \emph{resolvents} of this Galois problem. Of course, we shall take up only the lowest of these resolvents for explicit study. The first is one of degree eight, namely the one corresponding to the eight conjugate half-metacyclic \(G_{21}\). Then, corresponding to the two systems of seven conjugate \(G_{24}\) each, we have two resolvents of degree seven. By Galois's theorem (\Go{en-f-I-490}{p. 490}), it is the existence of these resolvents that gives level \(q = 7\) its particular interest over the general prime level \(q > 11\).

\SecHead{\SecMark{1-3-7-s1}{§ 1. The three covariants of the biquadratic ternary form f(zα)}}{§ 1.}{The three covariants of the biquadratic ternary form \(f(z_\alpha)\).}
As we found above (\Go{en-f-I-702}{p. 702}), our biquadratic ternary form
\[f(z_\alpha) = z_1^3z_4 + z_4^3z_2 + z_2^3z_1\tag{1}\]
is carried into itself unchanged by the 168 ternary \(z_\alpha\) substitutions (7) \Go{en-f-I-705}{p. 705}, which had determinant one. Let us stress at once that from now on we take the three \(z_\alpha\) to be independently variable quantities; only in \Go{en-1-3-7-s2}{§ 2}, when we set \(f = 0\), shall we identify them again with \NFolio{I}{733}our moduli of level 7. By the elements of invariant theory, every form covariant with \(f(z_\alpha)\) must likewise remain unchanged under the 168 substitutions of the \(z_\alpha\). Using the appropriate tools of invariant theory, then, we shall start from \(f(z_\alpha)\) and find new forms that share this property.

The first covariant of \(f(z_\alpha)\) is the \emph{Hessian determinant} of the form \(f\), for which we introduce the notation:
\[54\mathsf{X}(z_1, z_2, z_4) = \begin{vmatrix} \frac{\partial^2 f}{\partial z_1^2}, & \frac{\partial^2 f}{\partial z_1 \partial z_2}, & \frac{\partial^2 f}{\partial z_1 \partial z_4} \\ \frac{\partial^2 f}{\partial z_1 \partial z_2}, & \frac{\partial^2 f}{\partial z_2^2}, & \frac{\partial^2 f}{\partial z_2 \partial z_4} \\ \frac{\partial^2 f}{\partial z_1 \partial z_4}, & \frac{\partial^2 f}{\partial z_2 \partial z_4}, & \frac{\partial^2 f}{\partial z_4^2} \end{vmatrix}. \tag{2}\]
We have put the factor 54 on the left to make \(\mathsf{X}(z_\alpha)\) as simple as possible when written out. A short calculation gives:
\[\mathsf{X}(z_1, z_2, z_4) = 5z_1^2z_2^2z_4^2 - z_1z_4^5 - z_4z_2^5 - z_2z_1^5. \tag{3}\]
To turn at once to the geometric meaning of the \(C_6\) represented by \(\mathsf{X}(z_\alpha) = 0\), as far as we need it, first check by an easy calculation that this \(C_6\) does not in any case contain the \(C_4\) of the \(z_\alpha\) as a component. The \(C_6\) will therefore cut out a system of 24 points on the \(C_4\), and clearly all 168 collineations must carry this system of points into itself. But by the argument on \Go{en-f-I-696}{p. 696} there is only one such system of points on our \(C_4\), namely that of the points \(c\). So we have the theorem: \emph{The plane curve of order six given by setting the form \((3)\) equal to zero cuts out the 24 points \(c\) on the \(C_4\) of the \(z_\alpha\)} (which, incidentally, comes down to a well-known theorem of analytic geometry).

Next we form, say, the covariant
\[9\Phi(z_1, z_2, z_4) = \begin{vmatrix} \frac{\partial^2 f}{\partial z_1^2}, & \frac{\partial^2 f}{\partial z_1 \partial z_2}, & \frac{\partial^2 f}{\partial z_1 \partial z_4}, & \frac{\partial \mathsf{X}}{\partial z_1} \\ \frac{\partial^2 f}{\partial z_2 \partial z_1}, & \frac{\partial^2 f}{\partial z_2^2}, & \frac{\partial^2 f}{\partial z_2 \partial z_4}, & \frac{\partial \mathsf{X}}{\partial z_2} \\ \frac{\partial^2 f}{\partial z_4 \partial z_1}, & \frac{\partial^2 f}{\partial z_4 \partial z_2}, & \frac{\partial^2 f}{\partial z_4^2}, & \frac{\partial \mathsf{X}}{\partial z_4} \\ \frac{\partial \mathsf{X}}{\partial z_1}, & \frac{\partial \mathsf{X}}{\partial z_2}, & \frac{\partial \mathsf{X}}{\partial z_4}, & 0 \end{vmatrix}, \tag{4}\]
whose expanded form\Fn{The expanded form of the covariant \(\Phi\), as well as that of \(\Psi\), which we shall give in a moment, was published by Mr. Gordan; see his paper \emph{Über die typische Darstellung der ternären biquadratischen Form \(f(z_\alpha)\)}, Math. Ann. vol. 17 p. 372 (1880). In formulas (5) and so on in the text, incidentally, we use an abbreviation already familiar from \Go{en-f-I-711}{p. 711}.} is as follows: \NFolio{I}{734}\[\begin{aligned} \Phi(z_1, z_2, z_4) &= z_1^{14} + z_2^{14} + z_4^{14} - 34z_1z_2z_4(z_1^{10}z_4 + \cdots) - 250z_1z_2z_4(z_1^8z_2^3 + \cdots) \\ &+ 375z_1^2z_2^2z_4^2(z_1^6z_4^2 + \cdots) + 18(z_1^7z_2^7 + \cdots) - 126z_1^3z_2^3z_4^3(z_1^3z_2^2 + \cdots). \end{aligned} \tag{5}\]
Here again we see directly that \(\Phi\) certainly does not contain the form \(f(z_\alpha)\) as a factor, and hence that the curve of order fourteen represented by \(\Phi = 0\) does not contain the \(C_4\) of the \(z_\alpha\) as a component. The \(C_{14}\) will therefore meet the \(C_4\) in a system of 56 points invariant under the \(G_{168}\), and we know from \Go{en-f-I-696}{p. 696} that this system can consist only of the points \(b\) of the \(C_4\). So we have the theorem: \emph{The \(C_{14}\) represented by \(\Phi = 0\) cuts out on the \(C_4\) the 56 points \(b\), that is, the points of contact of the 28 bitangents.}

Finally, to treat the 84 sextactic points of the \(C_4\) in the same way, we shall look for a covariant of degree 21 in the \(z_\alpha\). We do indeed find one in the functional determinant of \(f\), \(\mathsf{X}\), \(\Phi\):
\[14\Psi(z_1, z_2, z_4) = \begin{vmatrix} \frac{\partial f}{\partial z_1}, & \frac{\partial \Phi}{\partial z_1}, & \frac{\partial \mathsf{X}}{\partial z_1} \\ \frac{\partial f}{\partial z_2}, & \frac{\partial \Phi}{\partial z_2}, & \frac{\partial \mathsf{X}}{\partial z_2} \\ \frac{\partial f}{\partial z_4}, & \frac{\partial \Phi}{\partial z_4}, & \frac{\partial \mathsf{X}}{\partial z_4} \end{vmatrix}, \tag{6}\]
which, when written out, is:
\[\begin{aligned} \Psi(z_1, z_2, z_4) &= z_1^{21} + z_2^{21} + z_4^{21} - 7z_1z_2z_4(z_1^{17}z_4 + \cdots) + 217z_1z_2z_4(z_1^{15}z_2^3 + \cdots) \\ &- 308z_1^2z_2^2z_4^2(z_1^{13}z_4^2 + \cdots) - 57(z_1^{14}z_4^7 + \cdots) - 289(z_1^{14}z_2^7 + \cdots) \\ &+ 4018z_1^3z_2^3z_4^3(z_1^{10}z_2^2 + \cdots) + 637z_1^3z_2^3z_4^3(z_1^9z_4^3 + \cdots) \\ &+ 1638z_1z_2z_4(z_1^{10}z_4^8 + \cdots) - 6279z_1^2z_2^2z_4^2(z_1^9z_2^6 + \cdots) \\ &+ 7007z_1^5z_2^5z_4^5(z_1^5z_2 + \cdots) - 10010z_1^4z_2^4z_4^4(z_1^5z_4^4 + \cdots) \\ &+ 10296z_1^7z_2^7z_4^7. \end{aligned} \tag{7}\]
Since \(\Psi\) too clearly does not contain the factor \(f(z_\alpha)\), we conclude in the usual way: \emph{The plane \(C_{21}\) represented by \(\Psi = 0\)} (which, incidentally, is nothing but the union of the 21 axes of perspectivity) \emph{cuts out on the \(C_4\) of the \(z_\alpha\) the 84 sextactic points \(a\)}\Fn{Note that \(f\), \(\Phi\), \(\Psi\), \(\mathsf{X}\) form the “full system of forms” belonging to the form \(f\), as long as we restrict ourselves to the point coordinates \(z_\alpha\); cf. throughout the fundamental paper by Klein (Math. Ann. vol. 14, here especially p. 448). If we introduce line coordinates \(u_\alpha\) as well, the range of forms grows considerably, cf. Gordan: \emph{Über das volle Formensystem} \emph{der ternären biquadratischen Form \(f(z_\alpha)\)}, Math. Ann. vol. 17 p. 217 (1880). As an important result of the latter paper, we may also mention that Mr. Gordan succeeded, by purely invariant-theoretic means, in pinning down what distinguishes the biquadratic form \(f(z_\alpha)\) from the general biquadratic ternary form. If \(\varphi = 2(ffu)^4\), \(i = \frac{4}{3}f_\varphi^4\), then \(f_\varphi^2 - \frac{i}{8}u_z^2 \equiv 0\) is the necessary and sufficient condition (cf. Math. Ann. vol. 17, p. 227).}.

\NFolio{I}{735}\SecHead{\SecMark{1-3-7-s2}{§ 2. The Φ, Ψ, X as modular forms of level one. Formulation of the Galois problem of degree 168}}{§ 2.}{The \(\Phi\), \(\Psi\), \(\mathsf{X}\) as modular forms of level one. Formulation of the Galois problem of degree 168.}
Now let the \(z_\alpha\) have their meaning once more as modular forms of level seven. Then \(f(z_\alpha)\) will be identically zero, \emph{while \(\mathsf{X}(z_\alpha)\), \(\Phi(z_\alpha)\), \(\Psi(z_\alpha)\) become modular forms of dimensions \((-12)\), \((-28)\), and \((-42)\), which remain unchanged under all homogeneous modular substitutions and hence belong to level one.} From what we know about the \(z_\alpha\), we can say a number of things at once about where these moduli of level one vanish or become infinite. In particular, we are led to the relations that tie \(\Phi\), \(\Psi\), \(\mathsf{X}\) to the modular forms \(g_2\), \(g_3\), \(\Delta\).

To begin with \(\mathsf{X}\), let us first name the zeros that we see in the intersections of the curve \(\mathsf{X} = 0\) with the \(C_4\) of the \(z_\alpha\). These are 24 simple zeros of \(\mathsf{X}\), distributed over the 24 points \(c\) of the surface \(F_{168}\). But in addition we must remember that the \(z_\alpha\) have a simple zero in common at each of the points \(c\) of the \(F_{168}\) (cf. \Go{en-f-I-694}{p. 694}), and that \(\mathsf{X}\) is homogeneous of dimension 6 in the \(z\). Thus at each point \(c\) there are six further zeros of \(\mathsf{X}\) to add, and we arrive at the theorem: The modular form of level one \(\mathsf{X}\) has a sevenfold zero at each point \(c\) of the polygon \(F_{168}\) and is otherwise everywhere finite and nonzero. On the polygon of level one, that is, in the initial triangle, \(\mathsf{X}\) thus has a simple zero at the vertex \(\omega = i\infty\) and is otherwise finite and nonzero. We found exactly the same thing for \(\Delta\) earlier (\Go{en-f-I-128}{p. 128} ff.). Now (since both quantities have the same dimension in \(\omega_1\), \(\omega_2\)) we find in \(\mathsf{X} : \Delta\) a modular \emph{function} of level one that is everywhere finite and nonzero in the initial triangle. By known theorems, such a function is identically equal to a constant \(c_1\), which gives us the equation: \(\mathsf{X} = c_1\Delta\).

Exactly the same argument applies to \(\Phi\) and \(\Psi\). \NFolio{I}{736}Rather than go through it again, let us at once write down all three equations together:
\[\mathsf{X} = c_1\Delta, \quad \Phi = c_2g_2\Delta^2, \quad \Psi = c_3g_3\Delta^3. \tag{1}\]

To determine the factors \(c\), we first compute the approximations in the last formulas at \(\omega = i\infty\). For this we take from (2) \Go{en-f-I-702}{p. 702} the approximate values for the \(z_\alpha\):
\[z_2 = \varkappa\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{7}}, \quad z_4 = \varkappa^{\frac{2}{3}}\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{2}{7}}, \quad z_1 = -\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}.\tag{2}\]
On this assumption we can easily find from the formulas of the preceding section a few initial terms in the series expansions of \(\Phi\), \(\Psi\), \(\mathsf{X}\):
\[\left\{\begin{aligned} \left(\frac{\omega_2}{2\pi}\right)^{28}\Phi &= \varkappa^{14}r^2 + 234\varkappa^{\frac{35}{3}}r^3 + \cdots \\ \left(\frac{\omega_2}{2\pi}\right)^{42}\Psi &= \varkappa^{21}r^3 - 513\varkappa^{\frac{56}{3}}r^4 + \cdots \\ \left(\frac{\omega_2}{2\pi}\right)^{12}\mathsf{X} &= -\varkappa^{\frac{17}{3}}r + \cdots.\end{aligned}\right. \tag{3}\]
Using only the first term in each case and drawing on formulas (3) \Go{en-f-I-613}{p. 613} for \(g_2\), \(g_3\), \(\Delta\), we get at once:
\[c_1 = -\varkappa^{\frac{17}{3}}, \quad c_2 = 12\varkappa^{14}, \quad c_3 = 216\varkappa^{21}.\]
We still have \(\varkappa\) itself to determine. For this, use the values just found for \(c_1\), \(c_2\), \(c_3\) to rewrite the relation \(g_2^3 - 27g_3^2 = \Delta\) as
\[\Psi^2 - \Phi^3 = 12^3\varkappa^{\frac{7}{3}}\mathsf{X}^7.\tag{4}\]
From (3) we find at once that the approximate value of the left side is \(-12^3\varkappa^{\frac{119}{3}}r^7\), while the right side of (4) gives \(-12^3\varkappa^{\frac{126}{3}}r^7\). We see that \(\varkappa^{\frac{7}{3}} = 1\) must hold, and infer that \(\varkappa = 1\), since it is indeed easy to see from the theorems of the preceding chapter that the factors \(\varkappa\), \(\varkappa^{\frac{2}{3}}\) in (2) must be real. \emph{Thus in place of \((2)\) we have, definitively:}
\[z_1 = -\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}, \quad z_2 = \left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{7}}, \quad z_4 = \left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{2}{7}};\tag{5}\]
\emph{at the same time, we get the relations between \(\Phi\), \(\Psi\), \(\mathsf{X}\) on the one hand and \(g_2\), \(g_3\), \(\Delta\) on the other:} \NFolio{I}{737}\[\Phi = 12g_2\Delta^2, \quad \Psi = 216g_3\Delta^3, \quad \mathsf{X} = -\Delta; \tag{6}\]
\emph{and finally, from \((4)\) we read off the following relation among \(\Phi\), \(\Psi\), and \(\mathsf{X}\)}\Fn{Corresponding to this formula is an identity among the four forms \(f\), \(\Phi\), \(\Psi\), \(\mathsf{X}\) in the independent variables \(z_1\), \(z_2\), \(z_4\). Gordan computed it explicitly in vol. 17 of Math. Ann. p. 371; it reads:
\[\begin{aligned} \Psi^2 = \Phi^3 &+ 1728\mathsf{X}^7 - 88if^2\mathsf{X}\Phi^2 + 16\cdot 63if\mathsf{X}^4\Phi + 17\cdot 64i^2f^4\mathsf{X}^2\Phi - 256if^7\Phi \\ &- 128\cdot 469i^2f^3\mathsf{X}^5 + 43\cdot 512i^3f^6\mathsf{X}^3 - 2048i^4f^9\mathsf{X}; \end{aligned}\]
here \(i\) is the invariant defined on \Go{en-f-I-735}{p. 735} (note).}:
\[\Phi^3 - \Psi^2 + 1728\mathsf{X}^7 = 0. \tag{7}\]

From equations (6) we can now define \emph{the Galois problem of degree \(168\) in its form-theoretic version} as follows: \emph{The numerical values of \(g_2\), \(g_3\), \(\Delta\) are given in accordance with their relation; the task is to compute the corresponding systems of solutions \(z_1\), \(z_2\), \(z_4\) from equations \((6)\), to which we must also add the equation \(f(z_\alpha) = 0\).} For short, we can call this the \emph{form problem of the \(z_\alpha\)}. To state our problem in \emph{function-theoretic} form, however, let us set, say, \(z_1 = x\), \(z_2 = y\), \(z_4 = 1\). Formulas (6) and \(f(z_\alpha) = 0\) then give the equations:
\[J : J - 1 : 1 = \Phi^3(x, y, 1) : \Psi^2(x, y, 1) : -1728\mathsf{X}^7(x, y, 1), \tag{8}\]
\[x^3 + xy^3 + y = 0. \tag{9}\]
Our \emph{equation problem of degree \(168\)} is now \emph{to compute, for a given \(J\), the corresponding systems of solutions \(x\), \(y\) from these equations.}

Unlike the problems that arise for \(n = 5\), 4 and so on, the form problem of the \(z_\alpha\) is by no means of twice the degree of the equation problem, but rather of the same degree (which, incidentally, is easily seen to be 168 by looking directly at the formulas just given). This is of course due to the \emph{even} dimension of the moduli \(z_\alpha\), or, to put it another way, to the fact that the number of homogeneous substitutions of the \(z_\alpha\) is just as large (\(= 168\)) as the number of inhomogeneous ones.

\SecHead{\SecMark{1-3-7-s3}{§ 3. The problem of the Aγ. A word on the extended problems}}{§ 3.}{The problem of the \(\mathsf{A}_\gamma\). A word on the extended problems.}
Results like those we found for the \(z_\alpha\) in the two preceding sections can be established to some extent for the system of moduli \(\mathsf{A}_\gamma\) as well. The first question is whether, just as with the \(C_4\) in the plane of the \(z_\alpha\), we might find surfaces in the \NFolio{I}{738}space of the \(\mathsf{A}_\gamma\) that cut out \emph{exactly} the special systems of points \(a\), \(b\), \(c\) on the \(C_6\) of the \(\mathsf{A}_\gamma\). Here one sees at once that for the 56 points \(b\) this is certainly impossible, for the simple reason that 56 is not divisible by 6. We shall try, on the other hand, to cut out exactly the 24 points \(c\) by a surface of the \emph{fourth} order \(\mathsf{X}'(\mathsf{A}_\gamma) = 0\), and exactly the 84 points \(a\) by a surface of the \emph{fourteenth} order \(\Psi'(\mathsf{A}_\gamma) = 0\), and in fact we shall do so without difficulty.

If these surfaces really do exist, let us first see what follows from their equations. Restoring the meaning of the \(\mathsf{A}_\gamma\) as moduli of level seven and dimension three, \emph{we now recognize} (just as with \(\Phi(z_\alpha)\), etc., before) \emph{in \(\mathsf{X}'(\mathsf{A}_\gamma)\) and \(\Psi'(\mathsf{A}_\gamma)\) modular forms of level one and dimensions \(12\) and \(42\), respectively.} Again we can give the zeros and points of discontinuity of these moduli at once; let us do so explicitly, say, for \(\mathsf{X}'(\mathsf{A}_\gamma)\). To begin with, the intersections of the \(C_6\) with the surface \(\mathsf{X}' = 0\) give us 24 simple zeros, distributed over the 24 points \(c\) of the polygon. In addition, however, all the \(\mathsf{A}_\gamma\) become infinite to order two at each of the points \(c\) (cf. \Go{en-f-I-722}{p. 722}). Taking these facts together, we conclude that \(\mathsf{X}'(\mathsf{A}_\gamma)\) becomes infinite to order seven at each of the points \(c\), and is otherwise everywhere finite and nonvanishing in the \(F_{168}\). Exactly the same holds for \(\Delta^{-1}\) if we consider this modulus on the surface \(F_{168}\). Since \(\mathsf{X}'\cdot\Delta\) is also of dimension zero, we see at once that this product is a constant. A similar argument is easy to give for \(\Psi'\), and leads us to set:
\[\mathsf{X}'(\mathsf{A}_\gamma) = \frac{c_1}{\Delta}, \quad \Psi'(\mathsf{A}_\gamma) = \frac{c_2g_3}{\Delta^4}. \tag{1}\]

Now we can in fact find the surfaces of order four and fourteen without difficulty by going back to the modular form \(\mathsf{A}_0\). In \(-7\mathsf{A}_0^2\) we had one of \emph{eight} conjugate modular forms, all given by:
\[-7\mathsf{A}_0^2, \quad (\mathsf{A}_0 + \varepsilon^{-\nu}\mathsf{A}_1 + \varepsilon^{-2\nu}\mathsf{A}_2 + \varepsilon^{-4\nu}\mathsf{A}_4)^2, \quad \nu = 0, 1, 2, \cdots, 6. \tag{2}\]
These eight quantities are permuted among themselves by the \(2\cdot 168\) quaternary \(\mathsf{A}_\gamma\) substitutions, so every symmetric function of them must remain unchanged under these substitutions. With this in mind, form the following two symmetric expressions in (2), to which we shall give at once the names \(\mathsf{X}'\), \(\Psi'\) that we introduced above: \NFolio{I}{739}\[\left\{\begin{aligned} 28\mathsf{X}'(\mathsf{A}_\gamma) &= 49\mathsf{A}_0^4 + \sum_\nu(\mathsf{A}_0 + \varepsilon^{-\nu}\mathsf{A}_1 + \varepsilon^{-2\nu}\mathsf{A}_2 + \varepsilon^{-4\nu}\mathsf{A}_4)^4, \text{ or } \\ \mathsf{X}'(\mathsf{A}_\gamma) &= 2\mathsf{A}_0^4 + 6\mathsf{A}_0\mathsf{A}_1\mathsf{A}_2\mathsf{A}_4 + \mathsf{A}_1^3\mathsf{A}_4 + \mathsf{A}_4^3\mathsf{A}_2 + \mathsf{A}_2^3\mathsf{A}_1, \end{aligned}\right. \tag{3}\]
and on the other hand:
\[7\Psi'(\mathsf{A}_\gamma) = -7^7\mathsf{A}_0^{14} + \sum_\nu(\mathsf{A}_0 + \varepsilon^{-\nu}\mathsf{A}_1 + \varepsilon^{-2\nu}\mathsf{A}_2 + \varepsilon^{-4\nu}\mathsf{A}_4)^{14}. \tag{4}\]
We shall not write out \(\Psi'\) here, since it comes to a rather long expression\Fn{For more on the expanded form of (4), however, cf. the paper by Brioschi that is relevant here: \emph{Über die Jacobi'sche Modulargleichung vom achten Grade}, Math. Ann. vol. 15 (1879).}. These expressions \(\mathsf{X}'\) and \(\Psi'\), built up from the modular forms of level seven, certainly cannot be identically zero. Indeed, if we now verify the approximate formulas for the \(\mathsf{A}_\gamma\) at \(\omega = i\infty\):
\[\begin{aligned} \mathsf{A}_0 &= \left(\frac{\omega_2}{2\pi}\right)^3, & \mathsf{A}_1 &= \left(\frac{\omega_2}{2\pi}\right)^3r^{-\frac{1}{7}}, \\ \mathsf{A}_2 &= -\left(\frac{\omega_2}{2\pi}\right)^3r^{-\frac{2}{7}}, & \mathsf{A}_4 &= -\left(\frac{\omega_2}{2\pi}\right)^3r^{\frac{3}{7}}, \end{aligned} \tag{5}\]
a short calculation gives us the initial terms of the series expansions of \(\mathsf{X}'\) and \(\Psi'\) valid at \(\omega = i\infty\):
\[\mathsf{X}' = -\left(\frac{\omega_2}{2\pi}\right)^{12}r^{-1}, \quad \Psi' = \left(\frac{\omega_2}{2\pi}\right)^{42}r^{-4}. \tag{6}\]
By this argument we do indeed have, in \(\mathsf{X}'\) and \(\Psi'\), two nonvanishing modular forms of level one.

Now, on the other hand, go back to the space \(R_3\) of the \(\mathsf{A}_\gamma\), and there interpret the equations \(\mathsf{X}'(\mathsf{A}_\gamma) = 0\), \(\Psi'(\mathsf{A}_\gamma) = 0\) as surfaces of order four and fourteen, respectively. The \(C_6\) of the \(\mathsf{A}_\gamma\) cannot lie entirely on either surface (for otherwise \(\mathsf{X}'\), \(\Psi'\), interpreted as modular forms, would vanish identically). Instead, the first surface meets it in 24 points and the second in 84; by an argument we have often used, we infer that these systems of points are our familiar points \(c\) and \(a\). The surfaces we sought at the beginning of the section are therefore indeed given by setting the expressions (3) and (4) equal to zero.

Taking \(\omega_1\), \(\omega_2\) once more as independent variables, use the approximations (6) at \(\omega = i\infty\) to work out formulas (1) explicitly. \emph{Taking \((3)\) p. \(613\) into account, we find the following expressions for \(\Psi'\) and \(\mathsf{X}'\) in terms of \(g_3\) and \(\Delta\):} \NFolio{I}{740}\[\mathsf{X}'(\mathsf{A}_\gamma) = -\frac{1}{\Delta}, \quad \Psi'(\mathsf{A}_\gamma) = \frac{216g_3}{\Delta^4}; \tag{7}\]
\emph{this represents \(J\) as a function of valence 168 on the \(C_6\):}
\[J - 1 = -\frac{\Psi'^2}{1728\mathsf{X}'^7};\tag{8}\]
\emph{it is thus cut out exactly by a pencil of surfaces of order \(28\).}

Still taking the quantities \(\mathsf{A}_\gamma\) as modular forms of level seven, we now use (8) to state the \emph{equation problem of the \(\mathsf{A}_\gamma\)}: \emph{We are given the numerical value of \(J\); we are to determine the ratios of the \(\mathsf{A}_\gamma\) from \((8)\), taking the relations \((1)\) p. \(728\) into account.} Geometrically, this problem of degree 168 comes down to determining, for a given \(J\), the corresponding points on the \(C_6\) of the \(\mathsf{A}_\gamma\). For the \emph{form problem of the \(\mathsf{A}_\gamma\)} we must start from formulas (7). Their right sides are given to us as arbitrary numerical values: \emph{we are to compute the \(\mathsf{A}_\gamma\) themselves from these two equations together with the identities among them. Unlike the form problem of the \(z_\alpha\), that of the \(\mathsf{A}_\gamma\) is of degree \(2\cdot 168\).}

This is finally the place to mention a natural extension of our problems. Whenever we came to state one of these problems, we have so far taken the quantities \(z_\alpha\) or \(\mathsf{A}_\gamma\) to be moduli of level seven, not arbitrarily variable quantities. In other words, we have assumed that we are dealing with points \(z\) on our curve of order four or points \(\mathsf{A}\) on our curve of order six. Now, to speak at first only of the \(z_\alpha\), we can broaden our point of view as follows. We take the \(z_\alpha\) as arbitrarily variable quantities, write down their 168 ternary substitutions, and form the four forms \(f\), \(\Phi\), \(\Psi\), \(\mathsf{X}\), which are absolutely invariant under these substitutions. Here, incidentally, \(\Psi^2\) is an integral function of the other three forms (cf. \Go{en-f-I-737}{p. 737}, note). \emph{Now we give numerical values for \(f\), \(\Phi\), \(\Psi\), \(\mathsf{X}\), subject to this relation but otherwise arbitrary, and ask for the corresponding systems of values of the \(z_\alpha\).} If we look only at the ratios of the \(z_\alpha\), this comes down to determining the corresponding points in the plane of the \(z_\alpha\). These points, however, now lie on the \(C_4\) of the \(z_\alpha\) only if we take \(f = 0\), which is not ruled out, but is a very special case. Let us call the problem just stated \emph{the extended problem of the \(z_\alpha\)}; we shall come back to it \NFolio{I}{741}when we have occasion. For now we refer to what Klein has done on this in vol. 15 of the Annalen\Fn{In the paper \emph{Über Auflösung gewisser Gleichungen vom siebenten und achten Grade} (1879).}, and add that the way of looking at the \(z_\alpha\) just described underlies all of Gordan's papers cited on \Go{en-f-I-734}{p. 734}. --- That we could also set up an extended problem of the \(\mathsf{A}_\gamma\) in the same way is clear at once. To state it explicitly, however, we would have to form, besides the forms \(\Psi'\), \(\mathsf{X}'\) that we set up above, a whole series of invariant forms (all of which, of course, vanish at the points of our curve of order six), so we shall not go into the details here\Fn{Cf. the paper by Brioschi already cited on \Go{en-f-I-739}{p. 739}; all the coefficients Brioschi computed for the general Jacobi equation of degree eight are forms of the kind sought in the text. --- The corresponding extended problem of the \(\mathsf{A}_\gamma\) for \(q = 5\), incidentally, is treated in detail in “Ikos.” ch. II, 4; all the main ideas of the discussion there would still apply here for \(q = 7\).}.

\SecHead{\SecMark{1-3-7-s4}{§ 4. Function-theoretic construction of the resolvent of degree eight}}{§ 4.}{Function-theoretic construction of the resolvent of degree eight\Fn{Cf. Math. Ann. vol. 14, p. 136, 37, 141--143.}.}
We now want to round out our discussion of the Galois problems set up for level seven by constructing and studying their lowest resolvents. Here we start with the equation problem of degree 168 and take up its resolvent of degree eight, which is assigned to the eight half-metacyclic subgroups \(G_{21}\) of the \(G_{168}\). Of the corresponding congruence groups, we single out for use here the \(\Gamma_8\) which contains the operations:
\[v(\omega) \equiv \frac{\alpha\omega + \beta}{\delta}, \Mod{7};\tag{1}\]
this will give us the most convenient way of drawing later on what we did in the preceding chapter.

To begin by marking out a fundamental polygon for our chosen \(\Gamma_8\) in the \(\omega\) half-plane, note that no two of the eight modular substitutions 1, \(T\), \(TS\), \(TS^2\), \(\cdots\), \(TS^6\) are relatively equivalent with respect to the \(\Gamma_8\), as a calculation confirms. These eight operations thus form a system of representatives for the \(\Gamma_8\), and the corresponding double triangles form \NFolio{I}{742}a fundamental polygon \(F_8\) for it. For a clearer picture, however, let us replace the three double triangles \(TS^4\), \(TS^5\), \(TS^6\) by the relatively equivalent \(TS^{-3}\), \(TS^{-2}\), \(TS^{-1}\). The eight double triangles then lie symmetrically about the imaginary \(\omega\) axis. Indeed, the polygon \(F_8\) must be symmetric about the imaginary axis, since \(\Gamma_8\) is permutable with the reflection \(A\).

To turn the complex of triangles we have found into the polygon \(F_8\), we now have to assign its boundary curves to each other in the way shown in \Go{en-fig-1-104}{Fig. 104}. To prove that this is the right assignment, let us first reason geometrically as follows, using the branching theorem. In any case the two boundary curves issuing from \(\omega = 0\) must be assigned to each other, since on the closed \(F_8\) no more than 14 elementary triangles can surround the point \(c\) that comes from \(\omega = 0\). A second point \(c\) of the closed \(F_8\) comes from \(\omega = i\infty\), and only two elementary triangles can then be left to surround it. The two straight lines that bound our complex of triangles on the right and left must therefore be assigned to each other.

\Figure{1-104}{Fig.~104.}
Next consider the points \(b\) of the closed \(F_8\), or go straight to the point \(J = 0\) of the Riemann surface \(F_8^{(J)}\). Of the eight sheets, two in any case run separately there (by the branching theorem). Because the whole figure is symmetric, they must come from vertices in \Go{en-fig-1-104}{Fig. 104} equivalent to \(\omega = \varrho\) that themselves lie symmetrically about the imaginary \(\omega\) axis. Let us look at the vertices of the polygon in \Go{en-fig-1-104}{Fig. 104} with this in mind. In any case the two points cannot be the point of \(TS^2\) equivalent to \(\omega = \varrho\) and the one symmetric to it. For then we would have to pair the open edge of the shaded triangle \(TS^2\) with that of the unshaded \NFolio{I}{743}triangle \(TS\); but this conflicts with the pairing of the two straight boundaries of our polygon that we have already found. As you can see, the only possibility left is that the two vertices are the point of \(TS^3\) equivalent to \(\omega = \varrho\) and the point of \(TS^{-3}\) equivalent to \(\omega = -\varrho^2\). The assignment of the boundary curves must therefore be completed as indicated by the arrows \(v_3\) and \(v_4\) in \Go{en-fig-1-104}{Fig. 104}.

To check this result arithmetically after the fact, let us work out the four generators \(v_1\), \(v_2\), \(v_3\), \(v_4\) of the \(\Gamma_8\) as given by \Go{en-fig-1-104}{Fig. 104}. Starting, say, with \(v_3\), we see in \(v_3\) the operation that transforms the double triangle \(TS^{-2}\) into \(TS^{-3}T\). We therefore have at once the identity \(v_3TS^{-2} = TS^{-3}T\), and hence
\[v_3 = TS^{-3}TS^2T.\]
In the same way we find the remaining generators:
\[v_4 = TS^2TS^{-3}T, \quad v_1 = S, \quad v_2 = TS^7T.\]
Written out, they are: \NFolio{I}{744}\[v_1 = \begin{pmatrix} 1, & 1 \\ 0, & 1 \end{pmatrix}, \quad v_2 = \begin{pmatrix} 1, & 0 \\ -7, & 1 \end{pmatrix}, \quad v_3 = \begin{pmatrix} 2, & -1 \\ 7, & -3 \end{pmatrix}, \quad v_4 = \begin{pmatrix} 3, & 1 \\ -7, & -2 \end{pmatrix},\]
substitutions that do indeed satisfy congruence (1) without exception.

\Figure{1-105}{Fig.~105.}
The most important result of what we have done so far is \emph{that the eight conjugate \(\Gamma_8\) are of genus \(p = 0\).} Indeed, the polygon \(F_8\) folds up into the singly covered plane \(F_8\) shown in \Go{en-fig-1-105}{Fig. 105}, whose division into \(2\cdot 8\) alternately shaded and unshaded regions arises in the familiar way from the triangles of \Go{en-fig-1-104}{Fig. 104}. We can read off at once from \Go{en-fig-1-105}{Fig. 105} how the eight-sheeted Riemann surface \(F_8^{(J)}\) branches: \emph{At \(J = 0\) two sheets run separately, and the other six are joined in threes at two branch points; at \(J = 1\) the eight sheets are joined in pairs at four branch points; at \(J = \infty\) one sheet runs separately, and the other seven are joined cyclically at one branch point.}

This result gives us all we need to write down the resolvent
\[J : J - 1 : 1 = \Phi(\tau) : \Psi(\tau) : \mathsf{X}(\tau)\]
belonging to the \(\Gamma_8\) in its final form by a short calculation\Fn{That the information already given is enough to determine the resolvent \emph{uniquely} comes, of course, from the fact that there is only one surface \(F_8\) with the branch points described.}. We can say at once that \(\Phi(\tau)\) consists of a single quadratic factor and the cube of a second quadratic factor, and so on. Let us determine the Hauptmodul \(\tau\) up to a factor by the conditions
\[\tau(i\infty) = 0, \quad \tau(0) = \infty,\tag{2}\]
and fix this factor by setting up the following expression:
\[J : J - 1 : 1 = (\tau^2 + a\tau + 49)(\tau^2 + b\tau + c)^3 : (\tau^4 + d\tau^3 + e\tau^2 + f\tau + g)^2 : h\tau.\]
Note that the third term of the first factor of \(\Phi\) is certainly nonzero, since \(\tau = 0\) must not be a root of \(\Phi(\tau) = 0\). By setting that term equal to 49, we fix, as is easy to see, the numerical factor still to be included in the definition of \(\tau\) up to sign; we shall decide on the sign in a moment. The identity \(\Phi - \mathsf{X} = \Psi\), incidentally, allowed us to set the leading coefficients of \(\Phi\) and \(\Psi\) equal to 1 from the start.

\NFolio{I}{745}To find the coefficients \(a\), \(b\), \(\cdots\) that are still undetermined, first form the functional determinant of \(\Phi\) and \(\mathsf{X}\). Here we have often used the fact that it must still contain the squared factor of \(\Psi(\tau)\) to the first power. But \(\Psi\) itself is a perfect square, and so the determinant must contain the factor
\[\Psi^{\frac{1}{2}}(\tau) = (\tau^4 + d\tau^3 + e\tau^2 + f\tau + g).\]
Yet once we strip off a factor that is of no use in any case, it reduces to this very expression of degree four:
\[\tau^4 + \frac{1}{7}(6a + 4b)\tau^3 + \frac{1}{7}(245 + 3ab + c)\tau^2 + 14b\tau - 7c.\]
This expression is thus identical to \(\Psi^{\frac{1}{2}}\), giving the numbers \(d\), \(e\), \(f\), \(g\) in terms of \(a\), \(b\), \(c\). --- On the other hand, the functional determinant of \(\Psi\) and \(\mathsf{X}\) must still contain the cubed factor of \(\Phi\) to the second power. A short argument then gives the new identity
\[\tau^4 + \frac{5}{7}d\tau^3 + \frac{3}{7}e\tau^2 + \frac{1}{7}f\tau - \frac{1}{7}g = \tau^4 + 2b\tau^3 + (b^2 + 2c)\tau^2 + 2bc\tau + c^2.\]

From the equations between the coefficients now at our disposal we readily find:
\[\begin{gathered} b = \frac{5}{13}a, \quad c = 1, \quad d = \frac{14}{13}a, \quad f = \frac{70}{13}a, \quad g = -7, \\ e = \frac{246}{7} + \frac{15}{91}a^2 = \frac{14}{3} + \frac{175}{507}a^2; \end{gathered}\]
the last equation then gives \(a = \pm 13\). We are free to choose the sign still in question, and only then is the Hauptmodul \(\tau\) finally fixed. Indeed, if we preferred \(-\tau\) to \(\tau\) as Hauptmodul, we see that the only effect on our resolvent would be to change the signs of the coefficients \(a\), \(b\), \(d\), \(f\), \(h\). So we set \(a = 13\) and find at the same time from the identity \(\Phi - \mathsf{X} = \Psi\) that \(h = 1728\) must hold. \emph{The resolvent of degree eight we set out to find thus takes the form:}
\[\begin{aligned} J : J - 1 : 1 &= (\tau^2 + 13\tau + 49)(\tau^2 + 5\tau + 1)^3 \\ &: (\tau^4 + 14\tau^3 + 63\tau^2 + 70\tau - 7)^2 : 1728\tau. \end{aligned} \tag{3}\]
Since its roots are modular \emph{functions}, we shall call it from now on \emph{the function-theoretic resolvent of degree eight}.

\NFolio{I}{746}\SecHead{\SecMark{1-3-7-s5}{§ 5. Expressions for the moduli τ in terms of the zα. The form-theoretic resolvents of degree eight}}{§ 5.}{Expressions for the moduli \(\tau\) in terms of the \(z_\alpha\). The form-theoretic resolvents of degree eight.}
To express the Hauptmoduln \(\tau\) that we fixed in the preceding section for the conjugate \(\Gamma_8\) in terms of the \(z_\alpha\), we go back to the fact that the product \(z_1z_2z_4\) remains unchanged under all the operations (5) \Go{en-f-I-700}{p. 700}. The same therefore holds for \(z_1^2z_2^2z_4^2\cdot\Delta^{-1}\), and since this quantity is also of dimension zero in \(\omega_1\), \(\omega_2\), \(z_1^2z_2^2z_4^2\cdot\Delta^{-1}\) will be a rational function of the Hauptmodul \(\tau\) belonging to the polygon in \Go{en-fig-1-104}{Fig. 104}. But recall that this rational function \(z_1^2z_2^2z_4^2\cdot\Delta^{-1}\) can in any case vanish or become infinite only at the cusps of the polygon \(F_8\), and \(F_8\) has only two such cusps, at \(\omega = i\infty\) and \(\omega = 0\). So let us examine the quantity at these two points. At \(\omega = i\infty\), as we have counted several times already, \(z_1z_2z_4\) vanishes to order seven in the polygon \(F_{168}\). So \(z_1^2z_2^2z_4^2\cdot\Delta^{-1}\) vanishes there to order seven in the polygon \(F_{168}\) and hence to order one as measured in the polygon \(F_8\). It is just as easy to see that at the other cusp of \(F_8\), at \(\omega = 0\), the quantity becomes infinite to order one (which can also be inferred a priori\Qm{13}\Qt{13}{“by reasoning from what is already known”} from the result just found, since of course there must be as many points of infinity in the polygon as there are zeros). Thus \(z_1^2z_2^2z_4^2\cdot\Delta^{-1}\) must be identical to \(\tau\) up to a numerical factor:
\[\tau(\omega) = c\cdot\frac{z_1^2z_2^2z_4^2}{\Delta}. \tag{1}\]

To determine \(c\), we compute the approximate values of the right and left sides of the last equation at \(\omega = i\infty\). There \(\tau\) vanishes, and so from formula (3) \Go{en-f-I-745}{p. 745} we get
\[J = \frac{1}{1728\cdot r} = \frac{49}{1728\cdot\tau}, \quad \tau = 49r.\]
Compute the approximate value of the right side of (1) from (5) \Go{en-f-I-736}{p. 736} and (3) \Go{en-f-I-613}{p. 613}; a comparison gives \(c = 49\). \emph{Thus the expression for the Hauptmodul \(\tau\) in terms of the \(z_\alpha\) is:}
\[\tau(\omega) = \frac{(7z_1z_2z_4)^2}{\Delta}; \tag{2}\]
\emph{from here, using formulas} (3) \Go{en-f-I-718}{p. 718}, \emph{we can compute corresponding expressions for the moduli conjugate to \(\tau\) in the full system of moduli \(z_\alpha\)}\Fn{If we rewrite (2) using (6) \Go{en-f-I-737}{p. 737} as
\[49z_1^2z_2^2z_4^2 + \tau\mathsf{X}(z_\alpha) = 0,\]
we can say that the function \(\tau\) of valence 21 is cut out on the \(C_4\) of the \(z_\alpha\) by a pencil of curves of order six. Of the 24 points of intersection, then, only 21 are movable and the remaining three are fixed. It is easy to see that the latter lie at the vertices of the coordinate triangle of the \(z_\alpha\).}.

\NFolio{I}{747}From formula (2), using (3) \Go{en-f-I-718}{p. 718}, we get the further equation
\[\sqrt{\frac{\tau}{\Delta}} = \frac{7z_1z_2z_4}{\Delta} = \delta_\infty. \tag{3}\]
\emph{The square root on the left, then, is itself a modular form of level seven, belonging in particular to the \(\Gamma_8\).} Note, to be sure, that \(\sqrt{\tau}\) by itself is a modular function of level 14; but dividing it by \(\sqrt{\Delta}\) is just what brings it back to level seven.

We have just seen that the eight roots of (3) \Go{en-f-I-745}{p. 745} are very closely related to the eight moduli \(\delta_\infty\), \(\delta_0\), \(\delta_1\), \(\cdots\). Now we can turn things around and use equation (3) \Go{en-f-I-745}{p. 745} to construct \emph{an equation of degree eight with the eight roots \(\delta_\infty\), \(\delta_0\), \(\delta_1\), \(\cdots\)}. We will then have a resolvent in another form for the eight conjugate \(\Gamma_8\). For this we first draw from the proportion (3) \Go{en-f-I-745}{p. 745} the equation
\[\frac{g_3^2}{\Delta} = \frac{(\tau^4 + 14\tau^3 + 63\tau^2 + 70\tau - 7)^2}{216^2\tau}.\]
Here, using (3), we substitute the product \(\delta^2\Delta\) for \(\tau\). We can then take the square root on both sides of the last equation and find
\[\delta^8\Delta^4 + 14\delta^6\Delta^3 + 63\delta^4\Delta^2 + 70\delta^2\Delta - 7 = \pm 216\delta g_3,\]
where we must now decide on the sign of the right side before going further. For this purpose take \(\delta\) to be the particular root \(\delta_\infty\), and compute the approximate values of the right and left sides of our equation at \(\omega = i\infty\). It turns out that the upper sign is the right one, and after a little rearrangement we have:
\[\delta^8 + \frac{14}{\Delta}\delta^6 + \frac{63}{\Delta^2}\delta^4 + \frac{70}{\Delta^3}\delta^2 - \frac{216g_3}{\Delta^4}\delta - \frac{7}{\Delta^4} = 0, \tag{4}\]
an equation that we shall call from now on the \emph{form-theoretic resolvent of degree eight of the problem of degree 168}\Fn{Cf. the analogous discussion for \(q = 5\) on p. 639 ff.}.

There is, incidentally, quite another way to construct such form-theoretic resolvents, which we shall discuss here in \NFolio{I}{748}passing (cf. Math. Ann. vol. 14, p. 452). Suppose, for example, that we take \(y = 7z_1z_2z_4 = \Delta\delta_\infty\) as the unknown of an equation of degree eight. Its coefficients, as symmetric expressions in the eight conjugate \(y\), are integral rational functions of the \(z_\alpha\) whose degrees are easy to give. But these functions do not change under the 168 substitutions, so they must represent moduli of level one and are therefore rational in \(g_2\), \(g_3\), or, by (6) \Go{en-f-I-737}{p. 737}, in \(\Phi\), \(\Psi\), \(\mathsf{X}\). Now we can infer from the fact that the expressions in the \(y\) are \emph{integral} functions of the \(z_\alpha\) that their rational expressions in \(\Phi\), \(\Psi\), \(\mathsf{X}\) are \emph{integral} too. Using this theorem, go through the coefficients of the equation of degree eight one by one. The coefficient of \(y^7\) is of dimension three in the \(z_\alpha\), and there is no integral rational function of \(\Phi\), \(\Psi\), \(\mathsf{X}\) of this dimension in the \(z_\alpha\). So the coefficient is 0. Next, the only integral function of \(\Phi\), \(\Psi\), \(\mathsf{X}\) of dimension six in the \(z_\alpha\) is \(\mathsf{X}\) itself; hence the coefficient of \(y^6\) is \(a\mathsf{X}\) (with \(a\) a numerical constant). Continuing in this way, we find that the equation of degree eight must take the form:
\[y^8 + a\mathsf{X}y^6 + b\mathsf{X}^2y^4 + c\mathsf{X}^3y^2 + d\Psi y + e\mathsf{X}^4 = 0,\]
where \(a\), \(b\), \(c\), and so on are numerical coefficients.

To determine \(a\), \(b\), \(c\), and so on, we can now go several ways. Either we compute from (5) \Go{en-f-I-736}{p. 736} the initial term of the expansion in \(r\) of the symmetric functions of the \(y\) near \(\omega = i\infty\), do the same for \(\mathsf{X}\), \(\Psi\), and find \(a\), \(b\), and so on by comparison; or we substitute, say, the expression \(7z_1z_2z_4\) for \(y\) and likewise the expressions in the \(z_\alpha\) for \(\mathsf{X}\) and \(\Psi\), and require that the last equation, with the help of \(f(z_\alpha) = 0\), become an identity. This gives enough conditions on the numbers \(a\), \(b\), and so on\Fn{It is easy to see that if we keep to this latter method and modify the preceding argument slightly, we get a resolvent of degree eight for the extended problem of the \(z_\alpha\) as well. One was in fact computed by Klein; cf. Math. Ann. vol. XV p. 266 formula (13), and the correction in Gordan, Math. Ann. vol. XVII, p. 375, note.}. For us, of course, the explicit form of the last equation will follow from (4) by the simple substitution
\[\delta = y\Delta^{-1}, \quad \mathsf{X} = -\Delta, \quad \Psi = 216g_3\Delta^3,\]
which gives us:
\[y^8 - 14\mathsf{X}y^6 + 63\mathsf{X}^2y^4 - 70\mathsf{X}^3y^2 - \Psi y - 7\mathsf{X}^4 = 0. \tag{5}\]

\NFolio{I}{749}Now, using (1) \Go{en-f-I-723}{p. 723}, let us make the substitution \(\delta = -7\mathsf{A}^2\) in (4) and thus form \emph{the equation of degree 16}:
\[\mathsf{A}^{16} + \frac{2}{7\Delta}\mathsf{A}^{12} + \frac{9}{7^3\Delta^2}\mathsf{A}^8 + \frac{10}{7^5\Delta^3}\mathsf{A}^4 + \frac{216g_3}{7^7\Delta^4}\mathsf{A}^2 - \frac{1}{7^7\Delta^4} = 0. \tag{6}\]
\emph{We have clearly found here a resolvent of the form problem of the \(\mathsf{A}_\gamma\).} Of the 16 roots of (6), eight differ from the other eight only in sign. The first eight are expressed in terms of the four quantities \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\), \(\mathsf{A}_4\) by Jacobi's scheme (1) \Go{en-f-I-723}{p. 723}, and inverting this scheme immediately gives expressions for the four moduli \(\mathsf{A}_\gamma\) in terms of the roots of (6)\Fn{Cf. formulas (2) \Go{en-f-I-723}{p. 723}, where the quantities \(\sqrt{\delta}\) always stand in place of the roots of equation (6) of the text.}. Since things stand this way, we again call equation (6) \emph{a Jacobi equation of degree sixteen}; for the rest, much the same remarks apply to our equations as we had to make on the affect and so on of the resolvents of degrees six and twelve at level five. Only the odd dimension of the present \(\mathsf{A}_\gamma\) (as against the even dimension of the modular forms \(\mathsf{A}_\gamma\) of level five) calls in each case for a corresponding change. Thus equation (6) belongs to homogeneous \(\Gamma_{16}\) that do not contain the operation \(T^2\), and for that very reason only the \(\Gamma_8\) of the preceding section are assigned to them in the inhomogeneous modular group \(\Gamma\). At the corresponding place at level five, on the other hand, we had homogeneous \(\Gamma_{12}\) to which inhomogeneous subgroups of the same index \emph{twelve} were assigned within \(\Gamma\) as well.

\SecHead{\SecMark{1-3-7-s6}{§ 6. The two resolvents of degree seven in function-theoretic form}}{§ 6.}{The two resolvents of degree seven in function-theoretic form\Fn{Klein first gave the argument we are about to make in the paper \emph{Über Erniedrigung der Modulargleichungen}, Math. Ann. vol. 14 (1878).}.}
We shall bring our discussion of level seven to a close by finally setting up and studying the two resolvents of degree seven whose existence for \(q = 7\) follows from Galois's theorem. We can again construct them in function-theoretic form by the argument from function theory and geometry that we have used repeatedly, most recently in the section before last. Here, however, it will suit us to use it in precisely the opposite order for once.

\NFolio{I}{750}Take any one of the \(2\cdot 7\) subgroups \(\Gamma_7\) in question. As we know, modulo 7 it reduces to an octahedral group \(G_{24}\). Imagine that we have marked out a fundamental polygon \(F_7\) for this group on the closed \(F_{168}\), and draw the following preliminary conclusions about its shape. The \(G_{24}\) contains in all 9 \(G_2\), and each has four points \(a\) as its fixed points. So for 36 points \(a\) altogether, the two double triangles that meet at each of them are equivalent with respect to the \(G_{24}\). Now the \(2\cdot 36\) double triangles in question must clearly be equivalent in sets of 24 with respect to the \(G_{24}\), and for this very reason \emph{three} fall to the polygon \(F_7\). Thus we have at once the result for the Riemann surface \(F_7^{(J)}\): \emph{Of the seven sheets of the \(F_7^{(J)}\), three run separately at \(J = 1\) and the other four are joined in pairs.} Next, the \(G_{24}\) has four subgroups \(G_3\), and since each has two fixed points \(b\), at eight points \(b\) in all the three surrounding double triangles in each case are relatively equivalent. And since the \(3\cdot 8\) triangles in question must be relatively equivalent in sets of 24, it follows at once: \emph{At \(J = 0\) one sheet of the \(F_7^{(J)}\) runs separately, while the other six are joined in threes at two branch points.} Finally, since the \(G_{24}\) contains not a single \(G_7\), we conclude: \emph{At \(J = \infty\) all seven sheets branch cyclically into one another.}

Now use formula (2) \Go{en-f-I-494}{p. 494} to prove \emph{that an \(F_7\) branched in this way must in any case have genus \(p = 0\)}, however the sheets may be joined in other respects. Our \(\Gamma_7\) thus has a Hauptmodul \(\tau\), in terms of which the resolvent belonging to the \(\Gamma_7\) takes the form:
\[J : J - 1 : 1 = \Phi(\tau) : \Psi(\tau) : \mathsf{X}(\tau). \tag{1}\]
Let us now see how far what we have said can specify this equation. First of all, to fix the Hauptmodul \(\tau\) that we want to use, let \(\tau = \infty\) coincide in the \(F_7^{(J)}\) with the one point over \(J = \infty\), and let \(\tau = 0\) occur at \(J = 0\) on the one sheet that runs separately there. This determines our Hauptmodul up to a factor, which we shall now determine much as we did in the section before last. This choice of \(\tau\) certainly makes \(\mathsf{X}\) a mere constant and gives \(\Phi\) the factor \(\tau\). Now use the information about the branching of the \(F_7^{(J)}\), and in place of (1) we find \NFolio{I}{751}the more detailed setup:
\[J : J - 1 : 1 = \tau(\tau^2 + a\tau + 7b)^3 : (\tau^3 + c\tau^2 + d\tau + e)(\tau^2 + f\tau + g)^2 : h. \tag{2}\]
Once again the identity \(\Phi - \mathsf{X} = \Psi\) allowed us to set the coefficients of the highest terms \(\tau^7\) in \(\Phi\) and \(\Psi\), which are certainly nonzero, equal to 1. We have also put the factor 7 into the third term of the cubed factor of \(\Phi\) to shorten the calculation that follows.

With this particular form of \(\mathsf{X}(\tau)\), the functional determinant of \(\Phi\) and \(\mathsf{X}\) is simply the derivative of \(\Phi\), and that of \(\Psi\) and \(\mathsf{X}\) is the derivative of \(\Psi\). Applying to these derivatives the argument we have so often used, we get the following two identities for finding the undetermined coefficients in (2):
\[\tau^2 + \frac{4a}{7}\tau + b = \tau^2 + f\tau + g, \tag{3}\]
\[\begin{aligned} 7\tau^4 + (6c + 5f)\tau^3 + (5d + 4cf + 3g)\tau^2 &+ (4e + 3df + 2cg)\tau + (dg + 2ef) \\ &= 7\tau^4 + 14a\tau^3 + 7(a^2 + 14b)\tau^2 + 98ab\tau + 343b^2. \end{aligned} \tag{4}\]

We now claim first of all that \(a \gtrless 0\). For if \(a = 0\), then by (3) we would also have \(f = 0\), and by (4) we would then have \(c = 0\) and \(e = 0\) as well. In that case \(\Phi\) and \(\Psi\) would have the linear factor \(\tau\) in common, which is certainly impossible. This being so, we may finally fix the Hauptmodul \(\tau\) by setting \(a\) equal to 7, say. Equation (3) then gives us altogether:
\[a = 7, \quad f = 4, \quad b = g. \tag{5}\]
Using (5), the terms in \(\tau^3\), \(\tau^2\), \(\tau\) of (4) further give
\[c = 13, \quad d = 27 + 19b, \quad e = -81 + 108b, \tag{6}\]
while on the other hand comparing the constant terms in (4) and using the identity \(\Phi(0) - h = \Psi(0)\) gives, with (6) and (5), the conditions on \(b\) and \(h\):
\[4b^2 - 11b + 8 = 0, \quad h = 81b^2 - 108b^3. \tag{7}\]
This gives the two systems of values for the coefficients that were still undetermined:
\[\begin{aligned} b = g &= \frac{11 \pm i\sqrt{7}}{8}, & d &= \frac{425 \pm 19i\sqrt{7}}{8}, \\ e &= \frac{135 \pm 27i\sqrt{7}}{2}, & h &= -\frac{351 \pm 189i\sqrt{7}}{4}. \end{aligned} \tag{8}\]

\NFolio{I}{752}According to this result there are \emph{only two} equations (1) of degree seven with the branching described at the beginning of this section. \emph{These must be just our two function-theoretic resolvents of degree seven, and so their form is:}
\[\begin{aligned} J : J - 1 : 1 &= \tau\left(\tau^2 + 7\tau + \frac{77 \pm 7i\sqrt{7}}{8}\right)^3 \\ &: \left(\tau^3 + 13\tau^2 + \frac{425 \pm 19i\sqrt{7}}{8}\tau + \frac{135 \pm 27i\sqrt{7}}{2}\right)\cdot\left(\tau^2 + 4\tau + \frac{11 \pm i\sqrt{7}}{8}\right)^2 \\ &: -\frac{351 \pm 189i\sqrt{7}}{4}. \end{aligned} \tag{9}\]

As we see, there are only two Riemann surfaces \(F_7^{(J)}\) with the branching over the \(J\) plane just described. So if we can divide a singly covered plane into \(2\cdot 7\) alternately shaded and unshaded triangular regions, arranged around their vertices \(a\), \(b\), \(c\) in the way in question, the division itself will define one of our two resolvents (9). Now check that \Go{en-fig-1-106}{Fig. 106} does in fact give such a division; it must therefore belong to one of the equations (9). Notice in particular the asymmetry of the division in \Go{en-fig-1-106}{Fig. 106}. If we turn the plane \NFolio{I}{753}carrying this division over about a straight line in it and at the same time reverse the shading, we shall clearly get the division belonging to the other resolvent (9)\Fn{This agrees with the theorem we found earlier (\Go{en-f-I-478}{p. 478}) that the \(2\cdot 7\) subgroups \(\Gamma_7\) are all conjugate to one another in the extended modular group \(\overline{\Gamma}\).}.

\Figure{1-106}{Fig.~106.}
We can again back up these statements by looking at the matter directly. To finish, bend the plane division in \Go{en-fig-1-106}{Fig. 106} back into a fundamental polygon \(F_7\) of the \(\omega\) half-plane. Imagine cutting the plane open along the heavier line and then identifying double triangle 1 in \Go{en-fig-1-106}{Fig. 106} with double triangle 1 of the modular tessellation. We get the fundamental polygon shown in \Go{en-fig-1-107}{Fig. 107}, which itself defines a particular \(\Gamma_7\). Following \Go{en-fig-1-107}{Fig. 107}, we name the generators of this \(\Gamma_7\) \(v_1\), \(v_2\), \(\cdots\), \(v_6\). An easy inspection shows what they are:
\[\begin{gathered} v_1 = S^7, \quad v_2 = T, \quad v_3 = S^{-2}TS^2, \quad v_4 = S^{-3}TS^3, \\ v_5 = STS^{-2}, \quad v_6 = S^{-1}TS^{-3}. \end{gathered}\]
Working these out gives the following substitutions:
\[\begin{aligned} v_1 &= \begin{pmatrix} 1, & 7 \\ 0, & 1 \end{pmatrix}, & v_2 &= \begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}, & v_3 &= \begin{pmatrix} 2, & 5 \\ -1, & -2 \end{pmatrix}, \\ v_4 &= \begin{pmatrix} 3, & 10 \\ -1, & -3 \end{pmatrix}, & v_5 &= \begin{pmatrix} 1, & -3 \\ 1, & -2 \end{pmatrix}, & v_6 &= \begin{pmatrix} 1, & -2 \\ -1, & 3 \end{pmatrix}. \end{aligned} \tag{10}\]
Now reduce operations (10) modulo 7 to see to which subgroup of the \(G_{168}\) the \(\Gamma_7\) reduces. We have the following congruences modulo 7:
\[v_1 \equiv 1, \quad v_3 \equiv v_2v_6^{-1}v_2v_6v_2, \quad v_4 \equiv v_2v_6^2v_2, \quad v_5 \equiv v_2v_6,\]
so the subgroup of the \(G_{168}\) in question can already be \NFolio{I}{754}generated by \(v_2\) and \(v_6\). These operations satisfy the conditions
\[v_6^4 \equiv 1, \quad v_2^2 \equiv 1, \quad (v_6v_2)^3 \equiv 1, \quad \Mod{7},\]
and consequently generate a subgroup \(G_{24}\) of octahedral type (cf. \Go{en-f-I-456}{p. 456}). This brings us back to where we started.

\Figure{1-107}{Fig.~107.}
\SecHead{\SecMark{1-3-7-s7}{§ 7. Expressions for the moduli τ belonging to the Γ₇ in terms of the zα}}{§ 7.}{Expressions for the moduli \(\tau\) belonging to the \(\Gamma_7\) in terms of the \(z_\alpha\).}
To express the Hauptmoduln \(\tau\) of the two resolvents of degree seven rationally in the full system of moduli \(z_\alpha\), let us return to the \(2\cdot 7\) conics assigned to the \(G_{24}\), each passing through eight points \(b\) (cf. \Go{en-f-I-715}{p. 715}). We now take the left sides of their equations,
\[\left\{\begin{aligned} x_\nu(z_\alpha) &= \varepsilon^\nu z_1^2 + \varepsilon^{2\nu}z_2^2 + \varepsilon^{4\nu}z_4^2 - \frac{1 + i\sqrt{7}}{2}(\varepsilon^{-\nu}z_1z_4 + \varepsilon^{-2\nu}z_2z_1 + \varepsilon^{-4\nu}z_4z_2), \\ y_\nu(z_\alpha) &= \varepsilon^\nu z_1^2 + \varepsilon^{2\nu}z_2^2 + \varepsilon^{4\nu}z_4^2 - \frac{1 - i\sqrt{7}}{2}(\varepsilon^{-\nu}z_1z_4 + \varepsilon^{-2\nu}z_2z_1 + \varepsilon^{-4\nu}z_4z_2),\end{aligned}\right. \tag{1}\]
as moduli of level seven on the polygon \(F_{168}\). Each of these moduli was assigned to one of the \(G_{24}\) in the sense that the substitutions of this group reproduced it (perhaps apart from its sign). In a moment we shall see that it remains entirely unchanged under the 24 operations in question. We shall see this by looking for the relation of the moduli (1) to the moduli \(\tau\) of the preceding section that the \(G_{24}\) uniquely assign to them.

Let \(\tau\) be the Hauptmodul belonging, in the sense just stated, to the particular quantity \(x_\nu\), and compare the zeros and points of discontinuity of these two quantities on the polygon \(F_{168}\). For \(x_\nu\) we have, as usual, to distinguish two kinds of zeros, depending on whether they come from the intersections of the conic \(x_\nu = 0\) with the \(C_4\) or from the common zeros of the three \(z_\alpha\) that are fixed once and for all. The latter kind gives a double zero at each of the 24 points \(c\), and the former gives eight simple zeros at certain eight points \(b\). The associated \(G_{24}\) must permute these eight points among themselves, and from this we readily infer that they must be the eight points \(b\) at each of which the corresponding Hauptmodul \(\tau\) vanishes to order three. Since \(x_\nu\) otherwise neither vanishes nor becomes infinite on the surface \(F_{168}\), it is easy to see that the \NFolio{I}{755}quotient \(\frac{x_\nu^3}{\Delta}\) vanishes and becomes infinite on the surface \(F_{168}\) in exactly the same way as this \(\tau\). Since the quotient we have just formed is also of dimension zero in \(\omega_1\), \(\omega_2\) and so represents a modular \emph{function} of level seven, it agrees with \(\tau\) up to a constant factor. This lets us write:
\[\frac{x_\nu^3(z_\alpha)}{\Delta} = \varkappa\cdot\tau(\omega), \tag{2}\]
where \(\varkappa\) is a pure number.

We shall again determine the value of \(\varkappa\) by computing approximations at \(\omega = i\infty\). This time, however, the calculations are a little more involved, because we must decide at the same time whether the modulus \(\tau\) in question is a root of the first or of the second resolvent (9) \Go{en-f-I-752}{p. 752}. From the expression common to the two resolvents, we first find the first two terms of the series expansions of the 14 moduli \(\tau\) at \(\omega = i\infty\). We must set them up in the form
\[\tau = ar^{-\frac{1}{7}} + b + \cdots\]
(cf. \Go{en-f-I-587}{p. 587}). On the other hand, a short calculation from (9) \Go{en-f-I-752}{p. 752} gives
\[\left(\frac{1 \mp i\sqrt{7}}{4}\right)^7\cdot 1728J = \tau^7 + 21\tau^6 + \cdots.\]
Keeping only the terms in \(r^{-1}\) and \(r^{-\frac{6}{7}}\) on the left and right, we have the identity:
\[\left(\frac{1 \mp i\sqrt{7}}{4}\right)^7r^{-1} = a^7r^{-1} + 7a^6(b + 3)r^{-\frac{6}{7}}.\]
\emph{The initial terms of the 14 series expansions for the \(\tau\) are thus:}
\[\tau = \varepsilon^\mu\frac{1 \mp i\sqrt{7}}{4}r^{-\frac{1}{7}} - 3 + \cdots, \tag{3}\]
where \(\mu\) runs through a system of residues modulo 7.

On the other hand, for \(x_\nu\) we find approximately (cf. (5) \Go{en-f-I-736}{p. 736}):
\[x_\nu = \varepsilon^{2\nu}z_2^2 - \frac{1 + i\sqrt{7}}{2}\varepsilon^{3\nu}z_2z_4 = \left(\frac{2\pi}{\omega_2}\right)^4\left(\varepsilon^{2\nu}r^{\frac{2}{7}} - \frac{1 + i\sqrt{7}}{2}\varepsilon^{3\nu}r^{\frac{3}{7}} + \cdots\right)\FnM, \tag{4}\]\FnT{Here we must use the fact that \(z_\alpha\cdot r^{-\frac{4\alpha}{7}}\), being a function invariant under \(S\), can be expanded in a series in \emph{integral} powers of \(r\).}
\NFolio{I}{756}so that from formula (2) we derive the identity:
\[\varepsilon^{6\nu}r^{\frac{6}{7}} - \frac{1 + i\sqrt{7}}{2}\cdot 3r + \cdots = \frac{1 \mp i\sqrt{7}}{4}\cdot\varkappa\cdot\varepsilon^\mu r^{\frac{6}{7}} - 3\varkappa r + \cdots.\]
Comparing the second terms gives \(\varkappa = \frac{1 + i\sqrt{7}}{2}\); comparing the first then gives \(\mu = -\nu\) and shows that the upper sign is the right one. \emph{Thus the upper signs in resolvent \((9)\) p. \(752\) belong to the moduli \(x_\nu\), and the lower signs to the \(y_\nu\). On the other hand, the moduli \(\tau\) of the first resolvent are expressed explicitly in the \(z_\alpha\) by:}
\[\frac{1 + i\sqrt{7}}{2}\cdot\tau(\omega) = \frac{x_\nu^3(z_\alpha)}{\Delta}. \tag{5}\]
To express the other seven Hauptmoduln \(\tau\), we have only to replace \(x_\nu\) by \(y_\nu\) and at the same time change the sign of \(i\) on the left. Equation (5), incidentally, can again be read as saying that the function \(\tau\) of valence 24 on the \(C_4\) of the \(z_\alpha\) is represented by the pencil of curves of order six:
\[x_\nu^3(z_\alpha) + \frac{1 + i\sqrt{7}}{2}\tau\cdot\mathsf{X}(z_\alpha) = 0.\]

\SecHead{\SecMark{1-3-7-s8}{§ 8. Construction and study of the form-theoretic resolvents of degree seven}}{§ 8.}{Construction and study of the form-theoretic resolvents of degree seven.}
It is clear from formula (5) of the preceding section that \(x_\nu\) remains completely unchanged under the operations of the corresponding \(G_{24}\). For if its sign could still change, the sign of the Hauptmodul \(\tau\) would have to change as well, contrary to its nature. Thus \(x_\nu\) is a \emph{seven-valued} modular form of level seven, and we can take this quantity as a root of \emph{a form-theoretic resolvent of degree seven}, which all seven conjugate moduli \(x_\nu\) then satisfy.

Let us set up this resolvent by the theory of forms for once. To this end, note that the symmetric functions of the \(x_\nu\) are again integral rational functions of the forms \(\Phi(z_\alpha)\), \(\Psi(z_\alpha)\), \(\mathsf{X}(z_\alpha)\) given in \Go{en-1-3-7-s1}{§ 1} (\Go{en-f-I-733}{p. 733}). But the coefficient of \(x^6\) in the equation we seek will have dimension two in the \(z_\alpha\). For that very reason it must vanish: there is no integral function of \(\Phi\), \(\Psi\), \(\mathsf{X}\) of degree two in the \(z_\alpha\). Continuing this argument, we find the following form for the equation of degree seven: \NFolio{I}{757}\[x^7 + a\mathsf{X}\cdot x^4 + b\mathsf{X}^2\cdot x + c\Phi = 0, \tag{1}\]
where \(a\), \(b\), \(c\) are three numerical coefficients still to be determined.

To determine \(a\), \(b\), \(c\), take \(x\) to be the root \(x_0\) in particular and expand the left side of (1) in ascending powers of \(r^{\frac{1}{7}}\) near \(\omega = i\infty\). We must then require the resulting series to vanish term by term, since of course equation (1) is to hold independently of \(\omega\). Since we are to find three quantities, we need the first three terms of the series expansion. So let us first add a third term to the expansion for \(x_\nu\) given in (4) \Go{en-f-I-755}{p. 755}; this term, incidentally, comes from \(\varepsilon^{4\nu}z_4^2\) in (1) \Go{en-f-I-754}{p. 754}. For \(x_0\), or \(x\), we find in particular:
\[x = \left(\frac{2\pi}{\omega_2}\right)^4\left\{r^{\frac{2}{7}} - \frac{1 + i\sqrt{7}}{2}r^{\frac{3}{7}} + r^{\frac{4}{7}} + \cdots\right\},\]
while for \(\mathsf{X}\) and \(\Phi\) we take the relevant expansions from (3) \Go{en-f-I-736}{p. 736}. A short calculation then gives the series expansion of the left side of (1):
\[\begin{aligned} r^2(1 + c) &- r^{\frac{15}{7}}\left(a + \frac{7 + 7i\sqrt{7}}{2}\right) \\ &+ r^{\frac{16}{7}}\left(b + 2a(1 + i\sqrt{7}) + \frac{-49 + 21i\sqrt{7}}{2}\right) + \cdots. \end{aligned}\]
Setting the three coefficients in turn equal to zero, we find at once:
\[c = -1, \quad a = -\frac{7 + 7i\sqrt{7}}{2}, \quad b = -\frac{35 - 7i\sqrt{7}}{2}. \tag{2}\]
\emph{The form-theoretic resolvent for the \(x_\nu\) thus takes the form:}
\[x^7 - \frac{7 + 7i\sqrt{7}}{2}\mathsf{X}\cdot x^4 - \frac{35 - 7i\sqrt{7}}{2}\mathsf{X}^2\cdot x - \Phi = 0; \tag{3}\]
\emph{we can then write down at once the resolvent for the \(y_\nu\):}
\[y^7 - \frac{7 - 7i\sqrt{7}}{2}\mathsf{X}\cdot y^4 - \frac{35 + 7i\sqrt{7}}{2}\mathsf{X}^2\cdot y - \Phi = 0\FnM \tag{4}\]\FnT{Corresponding resolvents for the extended problem of the \(z_\alpha\) are given by Mr. Klein in vol. 15 of Math. Ann. p. 266.}

On the other hand, we can reach these resolvents from (9) \Go{en-f-I-752}{p. 752} by substituting the \(x\) or the \(y\) for \(\tau\). For example, let us write the first function-theoretic resolvent (the one that leads to the \(x_\nu\)) in the form: \NFolio{I}{758}\[\left(\frac{1 - i\sqrt{7}}{4}\right)^7\cdot 1728J = \tau\left(\tau^2 + 7\tau + \frac{77 + 7i\sqrt{7}}{8}\right)^3,\]
multiply by \(\left(\frac{1 + i\sqrt{7}}{2}\right)^7\), and introduce the \(x\) in place of \(\tau\). Multiplying by \(\Delta^7\) as well then gives:
\[12^3g_2^3\Delta^6 = x^3\left(x^6 + \frac{7 + 7i\sqrt{7}}{2}\Delta x^3 - \frac{35 - 7i\sqrt{7}}{2}\Delta^2\right)^3.\]
In taking the cube root, as is easy to show, we need not introduce a complex cube root of unity, and so we find the resolvent for the \(x_\nu\):
\[x^7 + \frac{7 + 7i\sqrt{7}}{2}\Delta\cdot x^4 - \frac{35 - 7i\sqrt{7}}{2}\Delta^2\cdot x - 12g_2\Delta^2 = 0. \tag{5}\]
From here, by relations (6) \Go{en-f-I-737}{p. 737}, we are brought at once back to form (3) of our resolvent above\Fn{The resolvent of degree 7 discussed here, whose existence Galois had of course already recognized, was studied some time ago by Hermite; cf. in particular his paper \emph{Sur l'abaissement de l'équation modulaire du huitième degré\Qm{14}}, Tortolini's Annali di Matematica, II, p. 59 (1860), where a form of the resolvent closely related to equation (5) of the text is in fact worked out. For the rest, we refer to the detailed references in Klein's paper \emph{Über Erniedrigung der Modulargleichungen}, Math. Ann. vol. 14 (see in particular the introduction and the concluding remark of that paper), and also to Gordan's paper relevant here, \emph{Über Gleichungen siebenten Grades mit einer Gruppe von 168 Substitutionen}, Math. Ann. vol. 20, p. 515 (1882).}\Qt{14}{“On lowering the degree of the modular equation of degree eight”}.

Notice now \emph{that the quadratic expressions in the \(z_\alpha\) can be expressed rationally, and indeed linearly, in the \(x_\nu\) or the \(y_\nu\).} In fact, formulas (1) of the preceding section give at once:
\[\left\{\begin{aligned} &7z_1^2 = \sum\varepsilon^{-\nu}x_\nu, \quad 7z_2^2 = \sum\varepsilon^{-2\nu}x_\nu, \quad 7z_4^2 = \sum\varepsilon^{-4\nu}x_\nu, \\ &7z_1^2 = \sum\varepsilon^{-\nu}y_\nu, \quad 7z_2^2 = \sum\varepsilon^{-2\nu}y_\nu, \quad 7z_4^2 = \sum\varepsilon^{-4\nu}y_\nu, \\ &-z_1z_4 = \frac{1 - i\sqrt{7}}{28}\sum\varepsilon^\nu x_\nu = \frac{1 + i\sqrt{7}}{28}\sum\varepsilon^\nu y_\nu, \\ &-z_2z_1 = \frac{1 - i\sqrt{7}}{28}\sum\varepsilon^{2\nu}x_\nu = \frac{1 + i\sqrt{7}}{28}\sum\varepsilon^{2\nu}y_\nu, \\ &-z_4z_2 = \frac{1 - i\sqrt{7}}{28}\sum\varepsilon^{4\nu}x_\nu = \frac{1 + i\sqrt{7}}{28}\sum\varepsilon^{4\nu}y_\nu. \end{aligned}\right. \tag{6}\]
Taking (1) \Go{en-f-I-754}{p. 754} into account, we arrive at the interesting fact \emph{that each individual root \(x\) of resolvent \((3)\) can be expressed linearly and homogeneously in the roots of \((4)\), while conversely} \NFolio{I}{759}\emph{each individual root \(y_\nu\) is expressed in the same form in terms of the \(x\).} Thus for the \(y\), for example, we find:
\[(1 + i\sqrt{7})y_\nu = -2(x_{\nu+3} + x_{\nu+5} + x_{\nu+6}). \tag{7}\]
These relations, however, are determined only up to the addition to their right sides of the sum \((x_0 + x_1 + \cdots + x_6)\) multiplied by an arbitrary factor. For this sum is of course identically zero (while it is easy to show that there can be no further linear identity among the \(x\)). We can express the \(x\) in terms of the \(y\) either directly or by inverting formulas (7) (using the point just made):
\[(1 - i\sqrt{7})x_\nu = -2(y_{\nu+1} + y_{\nu+2} + y_{\nu+4}). \text{ --- }\tag{8}\]

Let us also mention Gordan's work on this (in the paper just cited in vol. 20 of Math. Ann.), which, incidentally, applies in the same way to the resolvents of degree 7 of the extended problem. Its main result may be stated as follows: by relations (7) and (8), the symmetric functions of the roots of either equation give \emph{the full system of affect functions} for the other equation. We use the latter expression to mean that every other affect function of the equation in question that is integral in its roots can be expressed rationally and integrally in those symmetric functions. If we put \(f(z_\alpha) = 0\) once more, the theorem just stated carries straight over to our equations (3) and (4).

\SecHead{\SecMark{1-3-7-s9}{§ 9. Comparison of the levels q = 5 and q = 7. Plan for what follows}}{§ 9.}{Comparison of the levels \(q = 5\) and \(q = 7\). Plan for what follows.}
In the course of our work, now complete, on level seven, we have already had many occasions to point out the connections with what happens at \(q = 5\). We return to them all the more gladly in closing, since we can at the same time look ahead to how we shall later generalize these investigations.

Starting at once with the systems of moduli introduced on the two sides, we shall clearly have to place the two moduli \(\zeta_1\), \(\zeta_2\) of level five alongside the three \(z_\alpha\) of level \(q = 7\). The correspondence between these two systems rests first of all on the similarity of their behavior under modular substitutions, for which we must go back to the similar structure of the two groups \(G_{60}\) and \(G_{168}\). The \(\zeta_\alpha\) remained unchanged except for a \NFolio{I}{760}fifth root of unity as a factor when we applied the operation \(S\). Under the \(V_2\) that commute with \(S\), on the other hand, they were permuted (apart from the sign). To these \(V_2\) correspond, in the \(G_{168}\), the \(V_3\) that commute with \(S\), and we know that the \(z_\alpha\) are permuted cyclically by these \(V_3\), while they acquire a seventh root of unity as a factor when \(S\) is applied. More generally, note that the substitutions of the \(\zeta_\alpha\) are all built up from fifth roots of unity in essentially just the same way as the substitutions of the \(z_\alpha\) from seventh roots of unity (cf. formula (7) \Go{en-f-I-620}{p. 620} and formulas (5), (7) \Go{en-f-I-705}{p. 705}). Only here we must always note the one difference that the \(\zeta_\alpha\) are of odd dimension, but the \(z_\alpha\) of even dimension. The consequence, as we know, is that the \(\zeta_\alpha\) are subject to a \(G_{2\cdot 60}\), but the \(z_\alpha\) only to a \(G_{168}\).

We found earlier that the structural correspondence between the \(G_{60}\) and the \(G_{168}\) comes from the fact that both groups are special cases of the \(G_{\frac{q(q^2-1)}{2}}\) belonging to prime level \(q\). In the latter group, \(S\) gave a cyclic \(G_q\), and the cyclic \(G_2\) and \(G_3\) of the \(G_{60}\) and \(G_{168}\) had as their general counterparts the cyclic \(G_{\frac{q-1}{2}}\). Now in full generality we shall later find a system of \(\frac{q-1}{2}\) moduli of level \(q\) that behave under the subgroups just described exactly as the \(\zeta_\alpha\) at \(q = 5\) and the \(z_\alpha\) at \(q = 7\) do under the corresponding groups. Under the modular substitutions these moduli undergo a system of linear substitutions built up from \(q\)th roots of unity in exactly the same way as the substitutions of the \(z_\alpha\) from seventh and those of the \(\zeta_\alpha\) from fifth roots of unity. These modular forms will have a dimension in \(\omega_1\), \(\omega_2\) congruent modulo 2 to \(\frac{q+1}{2}\), and indeed \(\frac{q+1}{2}\) is odd for \(q = 5\) and even for \(q = 7\).

Beyond this, we can at once place the three moduli \(\mathsf{A}_\gamma\) for \(q = 5\) alongside the four \(\mathsf{A}_\gamma\) of level seven. From this point of view, compare both the formulas, which are indeed quite analogous, linking the systems of the \(\mathsf{A}_\gamma\) to the \(\zeta_\alpha\) and the \(z_\alpha\), and the two systems of substitutions for the \(\mathsf{A}_\gamma\). And indeed, later we shall find these two systems of moduli as special cases of a system of \(\frac{q+1}{2}\) quantities \(\mathsf{A}_\gamma\) that exists at level \(q\). In these quantities we shall find generalizations of all the important formulas established above for the \(\mathsf{A}_\gamma\) of levels \(q = 5\), 7. These moduli \(\mathsf{A}_\gamma\) of level \(q\) will, incidentally, have a dimension in \(\omega_1\), \(\omega_2\) \NFolio{I}{761}congruent modulo 2 to \(\frac{q-1}{2}\), which for \(q = 5\) and 7 brings us back to the familiar situation.

Using the systems of moduli we had introduced, we were able to formulate the Galois problems in detail for both levels, \(q = 5\), 7, and in turn the resolvents we considered for the two problems corresponded down to the details. Alongside the resolvent of degree six at \(q = 5\) stood the resolvent of degree eight at \(q = 7\), and we see at once that at a general prime level we have a corresponding resolvent of degree \((q + 1)\), namely the one belonging to the \((q + 1)\) half-metacyclic \(G_{\frac{q(q-1)}{2}}\).

The parallel is less complete when we set the resolvent of degree five at \(q = 5\) alongside the two resolvents of degree seven at \(q = 7\). For here, as we know, the drop in degree to the level \(q\) itself is a special property that levels \(q = 5\), 7 share only with \(q = 11\). Even so, we shall have to count it among our main tasks for later actually to construct the two resolvents of degree 11 at \(q = 11\) as simply as possible.

To make possible the generalizations we have just outlined, however, we ought to equip ourselves with new tools. It would of course be possible to deal completely with level 11 as well, for example, using Riemann's direct method of argument\Fn{Cf. on this point Klein's paper \emph{Über Transformation elfter Ordnung der elliptischen Functionen}, Math. Ann. vol. 15, p. 533 (1879).}. But as the level rises, it becomes harder and harder to find the initial terms of the series expansions for the moduli we are to introduce, and we have repeatedly found that we need these terms at every turn in detailed calculations. It therefore seems necessary, at higher levels, to take analytic expressions for the moduli we want to use as our very starting point. And the important point now is that, if we set about it the right way, the \emph{transformation and division of doubly periodic functions} give us such expressions. Given this situation, our next task must be to go into that subject. But doing so has another purpose as well: we want to put the methods and points of view we have used so far directly to the test by applying them to the theory of transformation \NFolio{I}{762}and division of doubly periodic functions. We shall find not only that the whole theory fits into the clear scheme of our preceding discussion, but also that what we have done earlier gives us just the means to clarify the theory of transformations in several respects where its traditional form could give us only an incomplete answer. In general, from this we get complete \emph{analytic expressions for the moduli we have met in the last four chapters, in terms of \(\omega_1\), \(\omega_2\).} Giving such expressions is indeed one of the tasks we set ourselves (cf. \Go{en-f-I-589}{p. 589}). --- In mentioning some of the main tasks to be taken up in what follows, we also want to add expressly that we hope there to do justice to the \emph{number-theoretic applications} of the theory of transformations and of modular functions in general. For the rest, it goes without saying that in this short overview we have been able to mark out only the main branches of our work to come.

\SecHead{\SecMark{1-3-7-s10}{§ 10. On the significance of modular functions for the theory of general linear-automorphic functions}}{§ 10.}{On the significance of modular functions for the theory of general linear-automorphic functions.}
Finally, we cannot leave without a look at one more very important use of what we have done, which of course takes us beyond the narrower subject of modular functions. We can, in fact, regard the theory of modular functions, in just the way we have treated it here, as a preliminary to the general work of Poincaré and Klein on single-valued functions with linear transformations into themselves. This includes, for example, the functions we found earlier by taking the algebraic functions of a surface \(F_\mu\) as functions of the corresponding \(s\)-function, or, finally, more generally still, by referring the algebraic functions of an arbitrary \(F_n\) to the corresponding \(\eta\)-function (cf. the note \Go{en-f-I-581}{p. 581})\Fn{Besides a fairly long series of shorter notes in the Comptes Rendus beginning in 1881, Mr. Poincaré published on these functions first a paper in Mathematische Annalen in 1881 (vol. 19: \emph{Sur les fonctions uniformes qui se reproduisent par des substitutions linéaires\Qm{15}}), and then, in the years 1882--84, five longer papers in the first volumes of Acta mathematica. They are: 1) \emph{Théorie des groupes fuchsiens\Qm{16}} (vol. 1, p. 1), 2) \emph{Mémoire sur les fonctions fuchsiennes\Qm{17}} (vol. 1, p. 193), 3) \emph{Mémoire sur les groupes kleinéens\Qm{18}} (vol. 3, p. 49), 4) \emph{Sur les groupes des équations linéaires\Qm{19}} (vol. 4, p. 201), 5) \emph{Mémoire sur les fonctions zétafuchsiennes\Qm{20}} (vol. 5, p. 209). The relevant works of Mr. Klein, besides the papers on modular functions cited again and again above (cf. the references on \Go{en-f-I-142}{p. 142} and 308), are: \emph{Über eindeutige Functionen mit linearen Transformationen in sich} (Math. Ann. vol. 19 and 20, 1882), \emph{Neue Beiträge zur Riemann'schen Functionentheorie} (Math. Ann. vol. 21, 1882). Mr. Klein now calls the functions in question \emph{linear-automorphic functions}, or simply \emph{automorphic functions}.}\Qt{15}{“On single-valued functions that are reproduced by linear substitutions”}\Qt{16}{“Theory of Fuchsian groups”}\Qt{17}{“Memoir on Fuchsian functions”}\Qt{18}{“Memoir on Kleinian groups”}\Qt{19}{“On the groups of linear equations”}\Qt{20}{“Memoir on zeta-Fuchsian functions”}.

\NFolio{I}{763}For the theory of these functions, all the main points of the general discussion in our parts II and III do indeed turn out to be fundamental. To see this, recall for now just the theory set out in II, 1 of linear substitutions and of the fundamental domains belonging to groups of linear substitutions. This theory makes no particular reference to the modular group; instead, it applies equally to all groups of linear substitutions. We learned to distinguish groups with a finite fundamental domain from groups without one (cf. \Go{en-f-I-191}{p. 191} and 209), and noted that only groups of the first kind can enter into the theory of single-valued functions. Since the assignment of the edges of the fundamental domain of such a group specified a system of generators, we could take the group as defined outright by the fundamental polygon, a theorem we used extensively for groups made up of modular substitutions.

In forming “the functions belonging to a group”\Fn{The expression is to be understood in just the sense in which we used it above for the groups made up of modular substitutions.}, Poincaré and Klein took different paths. The former constructed the corresponding functions by writing down convergent series of a characteristic kind directly\Fn{Their construction rests on an important generalization of the Eisenstein series for doubly periodic functions.}; for Klein the natural way was to start from Riemann's theory of algebraic functions and the existence theorems that go with it. Indeed, it should be clear to us at once how, just as in our third part, even in the more general case we can turn a group's polygon into a Riemann surface lying in space by folding together the edges assigned to each other. We then take the functions we want for our group from the single-valued functions on this surface that have no essential singularities. Thus the whole apparatus of Riemann's theory applies directly to the \NFolio{I}{764}latter functions, exactly as we saw above in the particular case of modular functions.

It is of particular interest to us, incidentally, that Poincaré's series directly give him only the functions he calls “\emph{fonctions théta}”\Qm{21}\Qt{21}{“theta functions”}; it is only by forming quotients of these that we get functions unchanged by the substitutions of the group. We should see at once why this is so: the functions in question correspond directly to our modular \emph{forms}, and the analogy would have been even more striking if Mr. Poincaré had used \emph{homogeneous notation}. But we have all the more reason to recognize the latter as appropriate for our purposes, since the forms are directly invariant under the homogeneous substitutions, while Poincaré's “fonctions théta” still change by a factor depending on the substitution when one of the corresponding substitutions is applied.

If, then, the elliptic modular functions really do provide the first examples studied in detail in the theory of automorphic functions as we have delimited it, we may ask why the history of the subject gave us precisely these examples first. We must point first to the close kinship of modular functions and doubly periodic functions, and then to the particularly accessible arithmetic character of the modular group. The main point, it would seem, is the latter; for the former, too, leads back to it, as it would be easy to explain further.

So here in general we find the same state of affairs as we found in particular above (\Go{en-f-I-387}{p. 387}) when discussing the group-theoretic problem of modular functions. \emph{The only automorphic functions we can treat exhaustively are those whose groups we have under control from the arithmetic side}, and for the time being those are only the congruence groups within the modular group and a few groups of a related kind. There is still a mismatch between number theory and the variety of geometric figures whose law of formation we can survey. Here we can only repeat what we stressed once before (\Go{en-f-I-418}{p. 418}): number theory is likely to advance substantially through the wealth of problems that geometry presses upon us here. And we must now add that the precise working out of the theory of automorphic functions seems to depend on this very thing.

\clearpage
\Drop{\Here-vol2}{1}{Volume II}
\UnitStart{R2}{2}{Band II. Title, preface and contents}{4}
\NFolio{II}{I}\Center{Felix Klein,}
\Center{Lectures}
\Center{on the}
\Center{theory of elliptic modular functions}
\Center{Worked out and completed}
\Center{by}
\Center{\textsc{Dr.} Robert Fricke.}
\ShortRule
\Center{Second volume.}
\Center{Further development and application of the theory.}
\ShortRule
\Center{With a few figures printed in the text.}
\Center{Leipzig,}
\Center{Printed and published by B. G. Teubner.}
\Center{1892.}
\clearpage\NFolio{II}{III}\ChapTitle{\SecMark{R2-h3}{Preface}Preface.}
If, in bringing out the second volume of the “Vorlesungen über die Theorie der elliptischen Modulfunctionen,” I take the opportunity once again to say a few words by way of introduction, I do so with the student in mind. Our treatment of modular functions has grown to no small size, and there is some danger that the student in particular may run short of time or find their energy flagging as they read the work and look for its main ideas. Of course, the book is as long as it is in good part because of the breadth of exposition I have aimed at from the outset, precisely to make a first study easier. On the other hand, much of the discussion is only a kind of concession to other ways of looking at our subjects, while other investigations merely work out particular cases in detail. These last, at least, need not all be studied systematically if one is to understand the work as a whole. It is certainly not always easy for a beginner to tell at once and with confidence where a particular investigation fits into the overall structure of the book. I believe, then, that the book can only be the more useful if I take the liberty here of offering a few pointers on that score.

In any case, I think by far the best way to study the book is to begin with the first three chapters of the second part. If you like, you may skip §§ 6 to 8 of chapter II, 1 at first, since they refer back to part I. Even so, § 9 will be intelligible if you are willing to learn just the notion of a modular substitution from part I\Fn{To find the relevant passages, use the subject index at the end of this volume.}. Next I would recommend a systematic study of chapter I, 3, \NFolio{II}{IV}since the four chapters named so far are the real foundation of the theory of modular functions. As for the many connections in this last chapter, I, 3, some with what came before and some with the Vorlesungen über das Ikosaeder, I hope they will do more to stimulate the reader than to make the chapter harder to understand.

The reference to the theory of elliptic functions in its traditional form takes us beyond the main line of thought of the book. In this sense I cannot stress too strongly that chapters I, 1 and I, 2, and parts of I, 4, are by no means to be counted among the foundational chapters; their importance is only incidental. So I can only advise you, on a first reading, to make yourself familiar with the two fundamental problems of the theory of moduli as soon as you have finished the four chapters named above, II, 1, 2, 3, I, 3. The problems are worked out in chapter I, 4, p. 139 ff.; from there you can go on in the way I am about to describe. Readers who know the theory of the icosahedron will turn of their own accord to the detailed account of what underlies those two fundamental problems in §§ 6 to 13 of chapter I, 4. But I may surely hope that chapter I, 2 and the opening sections of I, 4 go far enough to meet the wishes of those who study differential equations.

The discussions I must single out next as quite essential are those that make up the two chapters II, 4, 5. Above all, it is the geometric reasoning and procedures that should become second nature here through repeated practice, and it would be a complete misunderstanding to give geometry only a minor part in these chapters, say as a means of illustrating steps that are otherwise analytic. The training we aim to give here in using intuition to treat the objects of group theory and function theory is of the greatest importance, especially for the theory of automorphic functions (which, after all, our book is meant to prepare the reader for).

There is much more room to shorten the reading in the next two chapters, II, 6, 7; the only sections I would call indispensable are the first three of II, 6 and the first five of II, 7. Everything else in those chapters, as well as the two chapters II, 8 and II, 9 in particular, consists of detailed studies of particular cases. This is by no means to deny these special investigations whatever importance they may have in their own right. \NFolio{II}{V}In fact, it would have made little sense to keep piling up tool upon tool for future investigations if we did not now mean to show how useful they are by applying them directly to the material we are investigating. Even so, we must leave it to the reader to some extent to choose among the many group-theoretic details in these chapters, following their own judgment and taste. Let me add only that the half-metacyclic subgroups on \Go{en-f-II-460}{p. 460} play a part again and again in the later portions of the work, and that above all the wonderful theorem of Galois stated on \Go{en-f-II-489}{p. 489}, together with its later applications (\Go{en-f-I-646}{p. 646} and 749 in the first volume, \Go{en-f-II-419}{p. 419} of the second volume), has given the theory of modular functions what is perhaps its most beautiful ornament.

As for the function-theoretic discussions, the two chapters III, 1, 2, and their continuation in the second volume (chapters VI, 1, 2 there), go beyond the main line of the theory of modular functions: together they give a self-contained outline of Riemann's general theory of algebraic functions. As we carry the theory of modular functions further, only particular results from that general theory ever come into play; but that was no reason not at least to give the reader a chance to see how those results are reached as well. Still, I cannot doubt that a reader who has grasped just the meaning of the existence theorems, the distinctive character of the functions \(\varphi\), and, finally, a little of the way of thinking in the theory of curves, will meet with hardly any difficulty in parts III, IV, V. To understand the general theory of algebraic correspondences and of modular correspondences fully, however, one certainly needs a somewhat broader view of the theory of algebraic functions and must study those chapters more closely.

The fact that Riemann's general existence theorems apply to the function-theoretic fundamental problem of the theory of moduli leads in chapter III, 3 to the general solution of this problem. In that sense one may look on chapter III, 3 as the true center of the whole work. What was said of the closing chapters of the second part holds once again for the four remaining chapters of the third part: they work out particular cases, this time of the general theory in III, 3. By far the most interesting theory, \NFolio{II}{VI}that of level seven, was put last on purpose: I did not want treatments such as those of levels eight and sixteen, which after all can claim some interest, especially on historical grounds, to seem too much overshadowed by it.

We have already left it to the reader more than once to choose from the material we offer according to their own purposes; this applies to a still greater degree to the entire contents of the second volume. Large portions of it belong to the theory of elliptic functions, and this is true first and foremost of most of the fourth part. Here the theory of transformations takes up more room than the division of doubly periodic functions, and I do not want to leave it unsaid that the most important are chapter IV, 2 and sections 6, 7, 8, and 9 of chapter IV, 3. With the first five sections of chapter IV, 3, however, things are peculiar. To show systematically how the questions of the theory of transformations of higher level arise, I found it necessary to insert the abstract, and consequently difficult, arguments in §§ 3 and 4 of this chapter. But with the help of §§ 6 ff. of IV, 3 you can surely show that transformation equations, and modular equations in particular, are possible in “special cases” of congruence moduli of higher level, even without the general principles in §§ 3, 4. Finally, let me point out that the two investigations in § 10 and 11 of this chapter are not used again at all.

It would probably serve no purpose to go on giving directions for the study of this work in the same detail as before. From the remaining chapters of the second volume, the geometer will in any case pick out the theory of elliptic normal curves and that of correspondences, and the analyst the accounts in chapters V, 2 to V, 4, especially the remarkable power series in V, 3. The arithmetician, in turn, will find the many applications to the theory of binary quadratic forms and their class number relations; for the function theorist, finally, there is the extension of the theory of elliptic functions in the direction of modular equations and modular correspondences.

Let me make one more remark, and only on this last point. It may seem that we have gone too far into the details of the theory of modular equations \NFolio{II}{VII}in part V. I can answer this --- if indeed there is anything here to defend --- only with the same thought I took the liberty of expressing once before: what good is it to say time and again that the theory of modular functions has taken us a good deal further toward solving the traditional problems of elliptic functions if we do not show, where we can, that it really has!

Our treatment of modular correspondences may invite the opposite charge: that we have not done sufficient justice to the detailed work already done in this area. Anyone familiar with the subject knows, of course, that we are dealing here with the much-courted field of \(\vartheta\)-relations and irrational modular equations. Let me grant at once that only a very limited portion of the many investigations on this subject could be considered directly (in VI, 6). But it was no part of the purpose of our book to outdo what we had inherited by producing new individual results. Rather, the whole emphasis was on making the new view of irrational modular equations clear through a narrowly defined selection of examples. That view may then in time find its way to the other \(\vartheta\)-relations as well. And the value of this new view seemed to lie in this: the irrational modular equations appeared not as unexplained products of an analytic calculation guided by chance, but as ways of representing certain modular correspondences and hence as necessary links in a geometric and algebraic line of thought whose power to carry us forward is not in question in other parts of function theory.~---

Perhaps I should allow myself a brief word here at the end of the preface about the planned continuation of the “Vorlesungen über die Theorie der Modulfunctionen”; but I could only repeat what the closing lines of our present book say about the prospect of a future treatment of “automorphic functions.”

\Sp{Kiel}, July 31, 1892.

\Right{\textbf{Robert Fricke.}}
\clearpage\NFolio{II}{VIII}\ChapTitle{\SecMark{R2-h4}{Table of contents}Table of contents.}
\TocPart{Part IV.}{Introduction of division and transformation quantities and their algebraic relations.}{2-4-0}
\TocChap{Chapter 1.}{The division values of doubly periodic functions and the special division equations.}{2-4-1}
\TocSec{§ 1.}{Group-theoretic foundations for the theory of elliptic functions}{2}{2-4-1-s1}
\TocSec{§ 2.}{Formulation of the fundamental problems of the theory of elliptic functions}{5}{2-4-1-s2}
\TocSec{§ 3.}{Group-theoretic study of the \(n\)th division values \(f_{\lambda\mu}\) of a doubly periodic function of level one}{8}{2-4-1-s3}
\TocSec{§ 4.}{The division equations for the division values \(f_{\lambda,\mu}\)}{10}{2-4-1-s4}
\TocSec{§ 5.}{Algebraic character of the \(f_{\lambda\mu}\). Division values \(\wp_{\lambda\mu}\), \(\wp_{\lambda\mu}'\)}{12}{2-4-1-s5}
\TocSec{§ 6.}{Method for determining the coefficients of the division equations}{15}{2-4-1-s6}
\TocSec{§ 7.}{Normalization of the \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\). Special considerations for \(n=3\), 4, 5}{18}{2-4-1-s7}
\TocSec{§ 8.}{Introduction of the functions \(\sigma_{\lambda,\mu}(u\,|\,\omega_1,\omega_2)\)}{22}{2-4-1-s8}
\TocSec{§ 9.}{Group-theoretic study of the \(\sigma\) division values}{24}{2-4-1-s9}
\TocSec{§ 10.}{Function-theoretic study of the \(\sigma\) division values}{26}{2-4-1-s10}
\TocSec{§ 11.}{Special study of the \(\sigma_{\lambda\mu}\) for \(n=2\) and 3}{29}{2-4-1-s11}
\TocSec{§ 12.}{Special considerations on the \(\sigma_{\lambda,\mu}\) for \(n=5\) and 7. Generalization}{31}{2-4-1-s12}
\TocChap{Chapter 2.}{The transformation of order \(n\) at level one and the transformation equations at level one.}{2-4-2}
\TocSec{§ 1.}{First introduction of the transformation of order \(n\) at level one. Function-theoretic representatives}{37}{2-4-2-s1}
\TocSec{§ 2.}{The transformation polygon of order \(n\)}{40}{2-4-2-s2}
\TocSec{§ 3.}{Second introduction of the transformation of order \(n\) at level one. The arithmetic representatives}{44}{2-4-2-s3}
\TocSec{§ 4.}{Relation between the function-theoretic and arithmetic representatives}{46}{2-4-2-s4}
\NFolio{II}{IX}\TocSec{§ 5.}{Branching and genus of the transformation polygon of order \(n\)}{49}{2-4-2-s5}
\TocSec{§ 6.}{Function-theoretic study of the transformation. The transformation equations}{52}{2-4-2-s6}
\TocSec{§ 7.}{Transformation equations for \(J(\omega)\). Notion of a modular equation}{54}{2-4-2-s7}
\TocSec{§ 8.}{Substitute for the modular equation for the orders of genus \(p=0\)}{58}{2-4-2-s8}
\TocSec{§ 9.}{Relation of the Hauptmoduln \(\tau\) to the transformed discriminant \(\Delta\)}{62}{2-4-2-s9}
\TocSec{§ 10.}{Further formulas for the transformed discriminant \(\Delta\)}{65}{2-4-2-s10}
\TocSec{§ 11.}{Remarks on the formulas for the transformed \(\Delta\)}{68}{2-4-2-s11}
\TocSec{§ 12.}{Introduction of the form-theoretic transformation equations adjoint to level one}{72}{2-4-2-s12}
\TocSec{§ 13.}{Existence of the form-theoretic transformation equations for prime order \(n=q\) and for \(n=q^2\)}{74}{2-4-2-s13}
\TocSec{§ 14.}{Form of the transformation equations for the roots of \(\Delta\)}{77}{2-4-2-s14}
\TocSec{§ 15.}{Historical notes on the form-theoretic transformation equations}{80}{2-4-2-s15}
\TocChap{Chapter 3.}{General foundations for the transformation of order \(n\) of an arbitrary modular function.}{2-4-3}
\TocSec{§ 1.}{Character of a transformed modular function}{84}{2-4-3-s1}
\TocSec{§ 2.}{Group of a transformed modular function \(z'\). Reducibility of the relation \(f(z', J)=0\)}{86}{2-4-3-s2}
\TocSec{§ 3.}{Digression on a general principle of group theory: the case of normal subgroups}{88}{2-4-3-s3}
\TocSec{§ 4.}{Digression continued: the case of arbitrary subgroups}{91}{2-4-3-s4}
\TocSec{§ 5.}{Conjugacy among the transformed moduli \(z'(\omega)\)}{94}{2-4-3-s5}
\TocSec{§ 6.}{Remarks on the relation between \(z'\) and \(z\). Exclusion of non-congruence moduli}{96}{2-4-3-s6}
\TocSec{§ 7.}{Transformation equation for a congruence modulus \(z\) of arbitrary level}{99}{2-4-3-s7}
\TocSec{§ 8.}{Modular equations of higher level}{102}{2-4-3-s8}
\TocSec{§ 9.}{Systems of representatives of level \(m\) for transformation of order \(n\)}{105}{2-4-3-s9}
\TocSec{§ 10.}{Special theorem for the case in which \(m\), \(n\) are not relatively prime}{108}{2-4-3-s10}
\TocSec{§ 11.}{Calculating \(\omega\) from a given modulus by chains of transformations}{111}{2-4-3-s11}
\TocChap{Chapter 4.}{On constructing modular equations of higher level, with special attention to \(m=5\) and 16.}{2-4-4}
\TocSec{§ 1.}{Existence and number of modular equations for some Hauptmoduln}{118}{2-4-4-s1}
\TocSec{§ 2.}{Interchangeability of the arguments in the expressions for the modular equations}{122}{2-4-4-s2}
\TocSec{§ 3.}{Invariant-theoretic method for constructing modular equations}{126}{2-4-4-s3}
\TocSec{§ 4.}{Construction of systems of forms by polarization in the case of cogredience}{130}{2-4-4-s4}
\TocSec{§ 5.}{On the scope of the case of cogredience}{133}{2-4-4-s5}
\TocSec{§ 6.}{Full systems of forms for the modular equations of the icosahedron}{137}{2-4-4-s6}
\TocSec{§ 7.}{Full systems of forms for Jacobi's modular equations}{141}{2-4-4-s7}
\NFolio{II}{X}\TocSec{§ 8.}{Further means of constructing the modular equations. Historical notes}{144}{2-4-4-s8}
\TocSec{§ 9.}{Examples of modular equations for \(m=5, 16\). Remark on non-congruence moduli}{150}{2-4-4-s9}
\TocSec{§ 10.}{Irrational forms of Jacobi's modular equations, modular correspondences, and \(\vartheta\)-relations}{154}{2-4-4-s10}
\TocChap{Chapter 5.}{Application of modular equations of level one to the theory of integral binary quadratic forms.}{2-4-5}
\TocSec{§ 1.}{New theorems on the geometric interpretation of binary quadratic forms}{161}{2-4-5-s1}
\TocSec{§ 2.}{Smith curve arising from the modular equation for forms of positive determinant}{165}{2-4-5-s2}
\TocSec{§ 3.}{Transfer of the Smith curve to the transformation polygon}{169}{2-4-5-s3}
\TocSec{§ 4.}{Introduction of the singular moduli of level one and order \(n\)}{174}{2-4-5-s4}
\TocSec{§ 5.}{Relation of singular moduli to quadratic forms of negative determinant}{177}{2-4-5-s5}
\TocSec{§ 6.}{Derivation of the class number relations of level one}{182}{2-4-5-s6}
\TocSec{§ 7.}{Singular moduli belonging “properly” to order \(n\) and their study in the transformation polygon}{185}{2-4-5-s7}
\TocSec{§ 8.}{Historical account of the equation of complex multiplication}{190}{2-4-5-s8}
\TocSec{§ 9.}{Special discussion of the orders \(n=5\) and 7}{196}{2-4-5-s9}
\TocChap{Chapter 6.}{Application of the icosahedral modular equations to the theory of integral binary quadratic forms.}{2-4-6}
\TocSec{§ 1.}{Modular equations of level 5 and forms of positive determinant}{204}{2-4-6-s1}
\TocSec{§ 2.}{Setup for calculating the class number relations of level five}{207}{2-4-6-s2}
\TocSec{§ 3.}{Arithmetical count of the zeros in the interior of the polygon}{213}{2-4-6-s3}
\TocSec{§ 4.}{First part of the function-theoretic investigation at the cusps of the polygon}{218}{2-4-6-s4}
\TocSec{§ 5.}{Second part of the function-theoretic investigation at the cusps of the polygon}{223}{2-4-6-s5}
\TocSec{§ 6.}{Summary of the results at the cusps of the polygon}{228}{2-4-6-s6}
\TocSec{§ 7.}{System of class number relations of level five. Statement of the class number relations of level three}{231}{2-4-6-s7}
\NFolio{II}{XI}\TocPart{Part V.}{Analytic treatment of the fundamental problem of function theory for the congruence groups.}{2-5-0}
\TocChap{Chapter 1.}{Introduction to the theory of elliptic normal curves of order \(n\).}{2-5-1}
\TocSec{§ 1.}{The definition of the elliptic normal curve of order \(n\) and its single-valued transformations into itself}{237}{2-5-1-s1}
\TocSec{§ 2.}{Geometric conclusions about the normal curve from the method of projection}{242}{2-5-1-s2}
\TocSec{§ 3.}{Canonical coordinate system of the normal curve}{246}{2-5-1-s3}
\TocSec{§ 4.}{Singular coordinate system of \(C_3\). The \(X_\alpha\) for \(n=3\)}{250}{2-5-1-s4}
\TocSec{§ 5.}{Representations of the \(X_\alpha\) by the \(\sigma\)-function for \(n=3\)}{254}{2-5-1-s5}
\TocSec{§ 6.}{Singular coordinate system of the \(X_\alpha\) for arbitrary \(n\)}{257}{2-5-1-s6}
\TocSec{§ 7.}{First normalization of the \(X_\alpha\). Expression of the collineation group \(G_{2n^2}\) in terms of the \(X_\alpha\)}{261}{2-5-1-s7}
\TocSec{§ 8.}{Series expansions of the \(X_\alpha\) for arbitrary \(n\)}{265}{2-5-1-s8}
\TocSec{§ 9.}{Quadratic relations among the \(X_\alpha\)}{267}{2-5-1-s9}
\TocSec{§ 10.}{Theory of division and transformation based on elliptic normal curves}{270}{2-5-1-s10}
\TocChap{Chapter 2.}{The quantities \(X_\alpha\) considered as functions of the periods \(\omega_1\), \(\omega_2\).}{2-5-2}
\TocSec{§ 1.}{Final normalization of the \(X_\alpha\) for odd \(n\)}{274}{2-5-2-s1}
\TocSec{§ 2.}{Level of the \(X_\alpha\) for odd \(n\). Analytic representations}{277}{2-5-2-s2}
\TocSec{§ 3.}{Modular forms \(z_\alpha\), \(y_\alpha, \ldots\) for odd \(n\)}{280}{2-5-2-s3}
\TocSec{§ 4.}{Final normalization of the \(X_\alpha\) for even \(n\)}{285}{2-5-2-s4}
\TocSec{§ 5.}{Level of the \(X_\alpha\) for even \(n\). Analytic representations}{287}{2-5-2-s5}
\TocSec{§ 6.}{Modular forms \(z_\alpha\), \(y_\alpha, \ldots\) for even \(n\)}{289}{2-5-2-s6}
\TocSec{§ 7.}{Transformation of the \(X_\alpha\) by \(S\) and \(T\) for odd \(n\)}{291}{2-5-2-s7}
\TocSec{§ 8.}{Transformation of the \(X_\alpha\) by \(S\) and \(T\) for even \(n\)}{297}{2-5-2-s8}
\TocSec{§ 9.}{Number of singular coordinate polyhedra. The \(X_\alpha\) group for a prime \(n=q\)}{300}{2-5-2-s9}
\TocSec{§ 10.}{Digression on Gauss sums}{304}{2-5-2-s10}
\TocSec{§ 11.}{Isomorphism of the \(X_\alpha\) group with itself when \(\varepsilon\) is replaced by \(\varepsilon^p\)}{309}{2-5-2-s11}
\TocSec{§ 12.}{Substitution groups of the \(y_\alpha\) and \(z_\alpha\). Biquadratic relations among the \(z_\alpha\)}{312}{2-5-2-s12}
\TocChap{Chapter 3.}{Formation of new functions of level \(n\) by bilinear combinations of the \(X_\alpha\).}{2-5-3}
\TocSec{§ 1.}{Two- and three-term bilinear combinations \(B_\alpha\) of the \(X_\alpha\)}{319}{2-5-3-s1}
\TocSec{§ 2.}{The three kinds I, II, III of \(p\)-term bilinear combinations \(B_\alpha^{(p, n)}\) of the \(X_\alpha\)}{324}{2-5-3-s2}
\TocSec{§ 3.}{Series expansion of the moduli \(\mathsf{A}_\alpha\) for \(n\) relatively prime to 6}{329}{2-5-3-s3}
\NFolio{II}{XII}\TocSec{§ 4.}{Representation and manifold of the \(B_\alpha^{(p, n)}\) in case I. Functions \(\mathsf{X}_\alpha(u, v)\)}{333}{2-5-3-s4}
\TocSec{§ 5.}{Representations of the \(B_\alpha\) or \(\mathsf{X}_\alpha\) in cases II and III}{337}{2-5-3-s5}
\TocSec{§ 6.}{Integral quadratic forms \(f(\xi, \eta)\) in cases II and III}{341}{2-5-3-s6}
\TocSec{§ 7.}{Manifold of the systems of functions \(\mathsf{X}_\alpha\) in case II}{346}{2-5-3-s7}
\TocSec{§ 8.}{Manifold of the systems of functions \(\mathsf{X}_\alpha\) in case III}{349}{2-5-3-s8}
\TocSec{§ 9.}{Modular forms \(\mathsf{A}_\alpha\), \(z_\alpha\), \(y_\alpha, \ldots\) arising from the \(\mathsf{X}_\alpha\)}{351}{2-5-3-s9}
\TocSec{§ 10.}{Series expansion of the modular forms \(\mathsf{A}_\alpha\), \(z_\alpha, \ldots\) in case I}{354}{2-5-3-s10}
\TocSec{§ 11.}{Series expansion of the \(\mathsf{A}_\alpha\), \(z_\alpha, \ldots\) in case II. Rearrangement in ascending powers of \(r\)}{357}{2-5-3-s11}
\TocChap{Chapter 4.}{Form-theoretic and analytic investigations at the lowest levels.}{2-5-4}
\TocSec{§ 1.}{Principles for the study of integral algebraic modular forms}{362}{2-5-4-s1}
\TocSec{§ 2.}{Integral modular forms of level 2 and their laws of formation}{365}{2-5-4-s2}
\TocSec{§ 3.}{Moduli \(\xi_3\), \(\xi_4\), \(\sqrt[3]{\Delta}\) of level 3. Relation to the \(\wp_{\lambda\mu}\), \(\wp_{\lambda\mu}'\)}{369}{2-5-4-s3}
\TocSec{§ 4.}{Forms \(\sqrt[6]{\Delta}\) and \(y_\alpha\) adjoint to level 3}{373}{2-5-4-s4}
\TocSec{§ 5.}{Integral modular forms of level 4. Formulas for \(\sqrt[4]{\Delta}\) and \(\mu(\omega)\)}{376}{2-5-4-s5}
\TocSec{§ 6.}{Two digredient binary systems \(z_\alpha\) for \(n=5\)}{379}{2-5-4-s6}
\TocSec{§ 7.}{Formulas for the Hauptmodul \(\zeta(\omega)\). Expression of the second \(z_\alpha\) system of level five in terms of the \(\zeta_1\), \(\zeta_2\)}{383}{2-5-4-s7}
\TocSec{§ 8.}{Form-theoretic version of the resolvent of degree 5 and level 5}{386}{2-5-4-s8}
\TocSec{§ 9.}{Ternary system of moduli \(\mathsf{A}_\alpha\) for \(n=5\)}{388}{2-5-4-s9}
\TocSec{§ 10.}{Series expansions of the moduli \(y(\omega)\), \(x(\omega)\) of level 6}{390}{2-5-4-s10}
\TocSec{§ 11.}{Power series for the moduli \(z_\alpha\), \(\mathsf{A}_\alpha\) of level 7}{392}{2-5-4-s11}
\TocSec{§ 12.}{Quaternary system of the \(\mathsf{B}_\alpha\) for \(n=7\)}{395}{2-5-4-s12}
\TocChap{Chapter 5.}{The systems of moduli of level eleven and the corresponding resolvents of degrees eleven and twelve.}{2-5-5}
\TocSec{§ 1.}{Three \(z_\alpha\) systems of level eleven}{402}{2-5-5-s1}
\TocSec{§ 2.}{Algebraic relations among the \(z_\alpha\). Special case of the \(z_\alpha^{(1)}\)}{406}{2-5-5-s2}
\TocSec{§ 3.}{Invariant combinations of the \(z_\alpha\) belonging to \(G_{660}\). Relations to \(g_2\), \(g_3\), \(\Delta\)}{410}{2-5-5-s3}
\TocSec{§ 4.}{Geometric figures of degrees 20, 80, 50 in the space \(R_4\) corresponding to the systems of the \(z_\alpha\)}{414}{2-5-5-s4}
\TocSec{§ 5.}{Intersection of the curves \(C_{20}\), \(C_{80}\) and the ruled surface \(F_{100}\) with the spaces \(\Phi=0\), \(\Psi=0\)}{416}{2-5-5-s5}
\TocSec{§ 6.}{Subgroups \(G_{60}\) of icosahedral type. Corresponding polygon \(F_{11}\)}{419}{2-5-5-s6}
\TocSec{§ 7.}{Simplest moduli of \(\Gamma_{11}\)}{422}{2-5-5-s7}
\TocSec{§ 8.}{Two resolvents of degree 11 in function-theoretic and form-theoretic form}{426}{2-5-5-s8}
\TocSec{§ 9.}{Transformation polygon of order 11 and genus \(p=1\)}{429}{2-5-5-s9}
\TocSec{§ 10.}{Univalent forms \(\mathsf{A}\), \(\mathsf{B}\) and the bivalent function \(\tau\) of \(\Gamma_{12}\)}{431}{2-5-5-s10}
\NFolio{II}{XIII}\TocSec{§ 11.}{Trivalent moduli \(\mathsf{E}\) and \(\tau'\) of \(\Gamma_{12}\). Relation between \(\tau\) and \(\tau'\)}{434}{2-5-5-s11}
\TocSec{§ 12.}{Transformation of order 11 of \(g_2\), \(g_3\), \(\Delta\). Function-theoretic resolvent of degree 12}{437}{2-5-5-s12}
\TocSec{§ 13.}{Form-theoretic resolvents of degree 12}{441}{2-5-5-s13}
\TocChap{Chapter 6.}{On the algebraic configurations defined by the modular equations of level one for \(n>11\).}{2-5-6}
\TocSec{§ 1}{Transformation polygon of order 31 and its modular forms of dimensions \(-1\) and \(-2\)}{446}{2-5-6-s1}
\TocSec{§ 2.}{System of moduli of \(\Gamma_{32}\). Application to singular moduli of order 31}{449}{2-5-6-s2}
\TocSec{§ 3.}{Calculation of the transformation of order 31}{452}{2-5-6-s3}
\TocSec{§ 4.}{Transformation polygon and corresponding system of moduli for \(n=35\)}{457}{2-5-6-s4}
\TocSec{§ 5.}{Hauptmoduln of the transformations \(n=5, 7\) on the polygon for \(n=35\)}{461}{2-5-6-s5}
\TocSec{§ 6.}{Transformation polygon for \(n=47\) and its modular forms}{463}{2-5-6-s6}
\TocSec{§ 7.}{Hyperelliptic relation for the transformation \(n=47\)}{466}{2-5-6-s7}
\TocSec{§ 8.}{Foundations for the transformation of order 71}{470}{2-5-6-s8}

\TocPart{Part VI.}{Theory of modular correspondences and the class number relations that arise from them.}{2-6-0}
\TocChap{Chapter 1.}{Further work on Riemann’s theory of algebraic functions.}{2-6-1}
\TocSec{§ 1.}{Integrals of the third kind \(Q_{\xi\eta}^{xy}\), in particular the normal integrals \(\Pi_{\xi\eta}^{xy}\)}{476}{2-6-1-s1}
\TocSec{§ 2.}{Periods of \(\Pi_{\xi\eta}^{xy}\). Interchangeability of parameter and argument}{479}{2-6-1-s2}
\TocSec{§ 3.}{Abel's theorem}{481}{2-6-1-s3}
\TocSec{§ 4.}{Foundations and history of the form-theoretic approach}{484}{2-6-1-s4}
\TocSec{§ 5.}{Algebraic forms, especially integral algebraic forms \(G(z_1, z_2)\)}{486}{2-6-1-s5}
\TocSec{§ 6.}{Theorem on the minimal basis}{489}{2-6-1-s6}
\TocSec{§ 7.}{Form-theoretic representation of the integrals of the three kinds}{493}{2-6-1-s7}
\TocSec{§ 8.}{Theory of forms in three variables}{497}{2-6-1-s8}
\TocSec{§ 9.}{Introduction of the prime form \(P(x, y)\)}{502}{2-6-1-s9}
\TocSec{§ 10.}{Periodicity properties of \(P(x, y)\). Relation to the \(\vartheta\)-function}{506}{2-6-1-s10}
\TocSec{§ 11.}{Representation of algebraic functions and integrals by \(P(x, y)\)}{510}{2-6-1-s11}
\TocSec{§ 12.}{On the inversion problem and its solution}{512}{2-6-1-s12}
\TocChap{Chapter 2.}{General theory of algebraic correspondences and the correspondence principle.}{2-6-2}
\TocSec{§ 1.}{Correspondences and the geometers' correspondence principle}{519}{2-6-2-s1}
\TocSec{§ 2.}{General setups for the integrals of correspondences}{523}{2-6-2-s2}
\TocSec{§ 3.}{On the totality of algebraic configurations of genus \(p\)}{527}{2-6-2-s3}
\NFolio{II}{XIV}\TocSec{§ 4.}{Singular Riemann surfaces. Singular and ordinary correspondences}{530}{2-6-2-s4}
\TocSec{§ 5.}{Representation of ordinary correspondences by the prime form. Cayley–Brill correspondence formula}{534}{2-6-2-s5}
\TocSec{§ 6.}{Arithmetic foundations of the general theory of correspondences}{540}{2-6-2-s6}
\TocSec{§ 7.}{Minimal basis for all solution systems \((\pi_\varepsilon)\) of a surface \(F_n\)}{543}{2-6-2-s7}
\TocSec{§ 8.}{Existence of correspondences. Choice of a minimal basis \([K_\varepsilon]\) of correspondences}{547}{2-6-2-s8}
\TocSec{§ 9.}{Representation of all correspondences on a surface \(F_n\) by the prime form. Hurwitz correspondence formula}{550}{2-6-2-s9}
\TocSec{§ 10.}{Riemann surfaces with single-valued transformations into themselves}{554}{2-6-2-s10}
\TocChap{Chapter 3.}{Theory of integrals of the first kind for congruence groups of prime level.}{2-6-3}
\TocSec{§ 1.}{Theory of forms on a surface \(F_\mu\) based on \(\omega_1\), \(\omega_2\)}{558}{2-6-3-s1}
\TocSec{§ 2.}{Modular forms of the first and third kinds. Choice of the integrals \(j\) at a prime level \(q\)}{562}{2-6-3-s2}
\TocSec{§ 3.}{Details on the integrals \(j\) of the division polygon}{566}{2-6-3-s3}
\TocSec{§ 4.}{General law of formation for the integrals \(j\) of level \(q\)}{572}{2-6-3-s4}
\TocSec{§ 5.}{Principle of integral coefficients in the expansions of the integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\)}{576}{2-6-3-s5}
\TocSec{§ 6.}{Introduction of the expansion functions \(\psi(m)\), \(\chi(m)\)}{579}{2-6-3-s6}
\TocSec{§ 7.}{Arithmetic definition of \(\psi_1\) for \(q=7, 11\). Binary expansion principle}{582}{2-6-3-s7}
\TocSec{§ 8.}{Expansion functions of level 11. Quaternary expansion principle}{585}{2-6-3-s8}
\TocSec{§ 9.}{Results on the integrals at low composite levels}{589}{2-6-3-s9}
\TocSec{§ 10.}{Further questions about the integrals of the first kind}{592}{2-6-3-s10}
\TocChap{Chapter 4.}{Special theory of modular correspondences of order \(n\) at an arbitrary level.}{2-6-4}
\TocSec{§ 1.}{Definition and character of modular correspondences}{597}{2-6-4-s1}
\TocSec{§ 2.}{Setup for the integral relation for correspondences of level 6}{600}{2-6-4-s2}
\TocSec{§ 3.}{Setup for the integral relation for correspondences of level 7}{603}{2-6-4-s3}
\TocSec{§ 4.}{Statement of the integral setup for the correspondences of \(\Gamma_{96}\) of level 8}{607}{2-6-4-s4}
\TocSec{§ 5.}{Representation by the prime form and coincidences of a correspondence in the case of a single expansion function}{608}{2-6-4-s5}
\TocSec{§ 6.}{Setup for the integral relations for correspondences of prime level \(q\)}{611}{2-6-4-s6}
\TocSec{§ 7.}{Calculation of the integral relations for \(q=11\)}{616}{2-6-4-s7}
\TocSec{§ 8.}{Remarks on the choice of a basis of correspondences of level \(q\)}{619}{2-6-4-s8}
\TocSec{§ 9.}{Basis of correspondences of level \(q\) for a residue \(n\)}{621}{2-6-4-s9}
\TocSec{§ 10.}{Basis of correspondences of level \(q\) for a non-residue \(n\)}{626}{2-6-4-s10}
\TocSec{§ 11.}{Representation of correspondences of level \(q\) by the prime form in the chosen bases}{627}{2-6-4-s11}
\TocSec{§ 12.}{Count of the coincidences of correspondences of level \(q\)}{630}{2-6-4-s12}
\NFolio{II}{XV}\TocChap{Chapter 5.}{Class number relations for an arbitrary prime level, with the cases \(q = 7\) and 11 worked out in detail.}{2-6-5}
\TocSec{§ 1.}{Preliminaries for determining the number of coincidences arithmetically}{637}{2-6-5-s1}
\TocSec{§ 2.}{Zeros of \(h(\omega)\) in the interior of the polygon. Distinction of cases I, II, III}{641}{2-6-5-s2}
\TocSec{§ 3.}{Count of the zeros of \(h(\omega)\) in cases I, II, III}{643}{2-6-5-s3}
\TocSec{§ 4.}{Lemma on the number of incongruent solutions of a quadratic congruence}{647}{2-6-5-s4}
\TocSec{§ 5.}{Count of the zeros of \(h(\omega)\) at the cusps of the polygon}{649}{2-6-5-s5}
\TocSec{§ 6.}{Summary of the results for the number \(\nu(n)\)}{654}{2-6-5-s6}
\TocSec{§ 7.}{Two systems of class number relations of level seven}{656}{2-6-5-s7}
\TocSec{§ 8.}{Setup for the class number relations of level \(q\)}{660}{2-6-5-s8}
\TocSec{§ 9.}{Two systems of class number relations of level eleven}{663}{2-6-5-s9}
\TocChap{Chapter 6.}{Algebraic representation of modular correspondences, with a special discussion of \(q=7\).}{2-6-6}
\TocSec{§ 1.}{Algebraic functions of two points of a surface}{668}{2-6-6-s1}
\TocSec{§ 2.}{Representation of correspondences by algebraic equations}{673}{2-6-6-s2}
\TocSec{§ 3.}{On the freedom in choosing the equation \(\Phi(x_i | y_i)=0\) when the valence is nonnegative}{676}{2-6-6-s3}
\TocSec{§ 4.}{Choice of three special classes of modular correspondences}{679}{2-6-6-s4}
\TocSec{§ 5.}{Correspondences of valence zero for the groups \(\Gamma_{168}\), \(\Gamma_{96}\), \(\Gamma_{384}\)}{681}{2-6-6-s5}
\TocSec{§ 6.}{General remarks on intersection-system correspondences. Identification on the curves \(C_4\), \(C_8\) of \(\Gamma_{96}\), \(\Gamma_{384}\)}{685}{2-6-6-s6}
\TocSec{§ 7.}{Intersection-system correspondences on the \(C_4\) of \(\Gamma_{168}\)}{687}{2-6-6-s7}
\TocSec{§ 8.}{Invariant-theoretic setup for the correspondence equations}{690}{2-6-6-s8}
\TocSec{§ 9.}{Construction of some biternary invariants of the group \(G_{168}\)}{693}{2-6-6-s9}
\TocSec{§ 10.}{Correspondence equations of level 7 for \(n=3, 6, 19, 12\)}{696}{2-6-6-s10}
\TocSec{§ 11.}{Statement of the completed correspondence equations for the groups \(\Gamma_{96}\) and \(\Gamma_{384}\)}{699}{2-6-6-s11}

\clearpage
\Drop{\Here-2-4-0}{2}{IV. Introduction of division and transformation quantities and their algebraic relations}
\UnitStart{2-4-1}{3}{IV, 1. The division values of doubly periodic functions and the special division equations}{4}
\NFolio{II}{1}\PartHead{Part IV.}{Introduction of division and transformation quantities and their algebraic relations.}
\ChapNo{Chapter 1.}\ChapTitle{The division values of doubly periodic functions and the special division equations.}
In the introduction to the first part of our account of modular functions, we already pointed out their close connection with the theory of elliptic functions. But this connection receded altogether as we went further into the questions of group theory and function theory that we had to work out in the second and third parts. Now, however, we want to take up that connection again and say outright that \emph{the chief aim of what follows is to describe how the two mathematical disciplines interlock, as far as the investigations now available give us the means to do so.} We will first want to test the ways of thinking in function theory and group theory that we gained in the first volume, to see how useful they are in solving the problems of the traditional theory of elliptic functions that concern us here. In carrying out some of this plan here in the fourth part, we shall give a picture of these problems and their solutions that is richer in many respects and as true as possible to their nature. More than that, as we pursue the problems further with a definite aim in view, we shall be led beyond the bounds of the traditional theory. Then, in the fifth part, the doubly periodic \NFolio{II}{2}functions are in turn to help us bring the function-theoretic study of congruence moduli and the solution of our fundamental algebraic problems to the conclusion called for by the work on these questions in the first volume. Finally, the sixth part is to settle a problem left over from the fourth. We have to postpone its solution because we cannot work it out until we have made certain general investigations. These will take further the fundamental work in function theory with which we began the third part.

Let us make one more remark before we go on. An \emph{exhaustive} treatment of all the investigations we have just outlined is neither possible nor necessary for us at present. Throughout we can be content to describe the investigations actually carried out so far and thus to point out the path that would have to be followed in carrying out our program in full, an aim to strive for in the future. Nor do we count it part of our task to go more deeply into the \emph{traditional} theory of elliptic functions itself. For the details of its earlier course, we can refer the reader to the older textbooks, but above all to the comprehensive historical account in Enneper's book\Fn{Enneper, \emph{Theorie und Geschichte der elliptischen Functionen}, 2nd ed., edited by Felix Müller (Halle, 1890).}. On the other hand, let us draw attention here and now to Mr. H. Weber's recently published book “\emph{Elliptische Functionen und algebraische Zahlen}”\Fn{Braunschweig, 1890.}. Its third part, on arithmetic, has in particular brought many a previously less accessible subject within reach of the general reader.

\SecHead{\SecMark{2-4-1-s1}{§ 1. Group-theoretic foundations for the theory of elliptic functions}}{§ 1.}{Group-theoretic foundations for the theory of elliptic functions.}
In I, \Go{en-f-I-149}{p. 149} ff.\Fn{We always give references to the first volume in this form; references with a page number alone always refer to this volume.}, we met the doubly periodic functions \(\wp\) and \(\wp'\) as functions of the three arguments \(u\), \(\omega_1\), \(\omega_2\) that remained unchanged on the one hand when we applied an arbitrary homogeneous modular substitution (that is, a linear substitution of \(\omega_1\), \(\omega_2\) alone), and on the other when we added to \(u\) \NFolio{II}{3}integral multiples of the periods \(\omega_1\), \(\omega_2\). We combine these two kinds of changes to the arguments by considering the effect on the three variables \(u\), \(\omega_1\), \(\omega_2\) of \emph{an arbitrary integral ternary substitution with determinant \(1\) and the following form:}
\[u'=u+m_1\omega_1+m_2\omega_2,\quad \omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2.\tag{1}\]
Taken together, these substitutions form a \emph{ternary group}, which we shall call \(\Gamma^{(3)}\). For the composition of two operations in this group, the rules are as follows, in a notation that is immediately clear:
\[\left\{\begin{aligned} &m_1''=m_1'+m_1\alpha'+m_2\gamma',\quad m_2''=m_2'+m_1\beta'+m_2\delta', \\ &\alpha''=\alpha\alpha'+\beta\gamma',\quad \beta''=\alpha\beta'+\beta\delta',\quad \gamma''=\gamma\alpha'+\delta\gamma',\quad \delta''=\gamma\beta'+\delta\delta'. \end{aligned}\right. \tag{2}\]
All operations of \(\Gamma^{(3)}\) of the form
\[u'=u+m_1\omega_1+m_2\omega_2,\quad \omega_1'=\omega_1,\quad \omega_2'=\omega_2\tag{3}\]
form a \emph{normal unary subgroup} contained in \(\Gamma^{(3)}\); we call it \(\Gamma^{(1)}\). On the other hand, all operations
\[u'=u,\quad \omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2\tag{4}\]
form a \emph{non-normal binary subgroup} \(\Gamma^{(2)}\), which we can identify directly with the homogeneous modular group. By applying the definitions of group theory to \(\Gamma^{(3)}\), we can now get a systematically ordered picture of the theory of doubly periodic functions, just as we have done so far by similar considerations in the narrower field of elliptic modular functions alone. By way of introduction, let us sketch the foundations of this approach as briefly as possible.

We can first ask about the \emph{subgroups} of \(\Gamma^{(3)}\). It is not, of course, the most general approach, but it will do perfectly well for our purposes if we first take \(\Gamma^{(1)}\) as our starting point and proceed as follows. As one sees at once, the subgroups of finite index in \(\Gamma^{(1)}\) are all congruence groups without exception, and we can find them all by the line of argument already worked out in I, \Go{en-f-I-320}{p. 320} ff. To do this, reduce \(\Gamma^{(1)}\) modulo \(n\) to a finite group \(G_{n^2}\) of order \(n^2\), whose subgroups we must now work out. Of the \(n^2\) pairs of numbers \(m_1\), \(m_2\) incongruent modulo \(n\), there are \(\varphi(n)\cdot\psi(n)\) in all for which the greatest common divisor of \(m_1\), \(m_2\) is relatively prime to \(n\)\Fn{The meanings of \(\varphi\) and \(\psi\) are given in I, \Go{en-f-I-460}{p. 460}.}. Each corresponding substitution \(u'=u+m_1\omega_1+m_2\omega_2\) \NFolio{II}{4}generates modulo \(n\) a cyclic \(G_n\) which, clearly, could also have been generated by \(\varphi(n)-1\) other substitutions of this kind in the same group. In this way we find in \(G_{n^2}\) a total of \(\psi(n)\) cyclic groups \(G_n\), to which we assign as many subgroups \(\Gamma_n^{(1)}\) of \(\Gamma^{(1)}\); these \(\psi(n)\) congruence groups \(\Gamma_n^{(1)}\) are not conjugate in \(\Gamma^{(1)}\), but they are in \(\Gamma^{(3)}\), as we note in passing. Besides these, we also record the principal congruence group of level \(n\), \(\Gamma_{n^2}^{(1)}\), which corresponds to the identity substitution of \(G_{n^2}\).

On the other hand, if we subject \(\Gamma^{(2)}\) to the same kind of study on its own, we come straight back to the original group-theoretic problem of the theory of moduli. The next task is then to combine subgroups of \(\Gamma^{(1)}\) with those of \(\Gamma^{(2)}\) to get ternary subgroups of \(\Gamma^{(3)}\). Here we find a certain organic connection between the two groups \(\Gamma^{(1)}\) and \(\Gamma^{(2)}\), though it does not go very far. \emph{For if we combine one of the \(\psi(n)\) groups \(\Gamma_n^{(1)}\) with a subgroup \(\Gamma_\nu^{(2)}\) of \(\Gamma^{(2)}\), and require the first rows of the substitutions in the group thus generated to show only operations of \(\Gamma_n^{(1)}\), then \(\Gamma_\nu^{(2)}\) must be contained in a certain one of the \(\psi(n)\) conjugate congruence groups \(\Gamma_{\psi(n)}^{(2)}\) of level \(n\)} (cf. I, \Go{en-f-I-461}{p. 461}). If, for example, \(\Gamma_n^{(1)}\) is defined by \(m_1\equiv 0, \Mod{n}\), we infer from (2) that the condition we have just stated can be met only if \(\gamma'\equiv 0, \Mod{n}\); but it is just this last congruence that defines one of the groups \(\Gamma_{\psi(n)}^{(2)}\). By combining each of the \(\Gamma_n^{(1)}\) directly with its corresponding \(\Gamma_\psi^{(2)}\), we get \(\psi(n)\) conjugate ternary congruence groups \(\Gamma_{n\psi(n)}^{(3)}\) of level \(n\). --- Alongside these we should note, above all, the \emph{ternary principal congruence group of level \(n\)}. It consists of all ternary substitutions (1) congruent to the identity modulo \(n\), and its index in the whole group \(\Gamma^{(3)}\) works out to \(n^3\varphi(n)\psi(n)\). By working out the subgroups of the corresponding finite \(G_{n^3\varphi\psi}\), we could deduce in the familiar way all the ternary congruence groups of level \(n\). The finite group \(G_{n^3\varphi\psi}\) that appears here is, for \(n=2\), a \(G_{24}\) of octahedral type; for \(n=3\), it is a \(G_{216}\) whose structure is known from another context as well, and so on\Fn{We have left quite out of account here any subgroups of \(\Gamma^{(2)}\) for which congruences with respect to a fixed numerical modulus no longer suffice as a definition. Otherwise the formulations in function theory that we are about to give would go too far beyond the traditional framework of elliptic functions.}.

\NFolio{II}{5}In studying the subgroups of \(\Gamma^{(1)}\), we can make exactly the same use of \emph{the tessellation of the \(u\)-plane by parallelograms} that we made of the modular tessellation in treating the group-theoretic fundamental problem of the second part. The fundamental polygons in the \(u\)-plane are then simply parallelograms in every case, with opposite sides assigned to each other. In particular, we shall assign a \emph{pair} of polygons as a fundamental domain to the ternary principal congruence group \(\Gamma_{n^3\varphi\psi}^{(3)}\): one is a parallelogram in the \(u\)-plane made up of \(n^2\) elementary parallelograms, and the other is the polygon in the \(\omega\) half-plane for the principal congruence group of level \(n\), \(\Gamma_{n\varphi\psi}^{(2)}\). Likewise, for the \(\psi\) groups \(\Gamma_{n\psi}^{(3)}\), we make pairs of polygons in the \(u\)-plane and the \(\omega\) half-plane into fundamental domains.

\SecHead{\SecMark{2-4-1-s2}{§ 2. Further considerations from function theory. Formulation of the fundamental problems of the theory of elliptic functions}}{§ 2.}{Further considerations from function theory. Formulation of the fundamental problems of the theory of elliptic functions.}
We now pass straight from the group-theoretic considerations above to the following ones from function theory:

\emph{We call a single-valued homogeneous function of the three arguments \(u\), \(\omega_1\), \(\omega_2\) a \Sp{doubly periodic or elliptic function of level \(n\)} if and only if it meets the following three conditions:}

\emph{it must remain unchanged when an operation of the principal congruence group \(\Gamma_{n^3\varphi\psi}^{(3)}\) is applied to its arguments;}

\emph{viewed as a function of \(u\) with \(\omega_1\), \(\omega_2\) held fixed, it is to have no essential singularities in the fundamental parallelogram of \(\Gamma_{n^2}^{(1)}\);}

\emph{finally, with \(u\) held constant, it is to have the character of an algebraic modular form of level \(n\) as a function of \(\omega_1\), \(\omega_2\)} (cf. I, \Go{en-f-I-616}{p. 616} ff.)\Fn{Cf. also Burkhardt's definition of hyperelliptic functions in \emph{Systematik der hyperelliptischen Functionen} (from lectures by F. Klein), Math. Ann. vol. 35 p. 217 ff. (1889). The definition there cannot, to be sure, be stated quite as squarely on first principles as the one given here in the text for elliptic functions. In the hyperelliptic case we always have to deal with functions of several variables, whose algebraic singularities are harder to characterize, and instead of fundamental polygons we have to consider fundamental domains in space, whose particular character we do not yet understand.}.

We can now set down the following two fundamental problems of the theory of elliptic functions: \emph{First we are actually to construct elliptic functions of level one and of higher levels; second,} \NFolio{II}{6}\emph{we are to investigate the relations that hold among all these quantities.}

The problem of elliptic functions has probably not yet been posed explicitly from first principles in just this way. Yet the theory has in fact developed historically in the direction just indicated, although a direct solution has been given only in the two lowest cases, those of levels one and two: for level one we have Weierstrass's theory, and for level two Jacobi's (which also shows in the simplest way how the two theories stand in relation to each other). Indeed, we recognize at once that \(\wp(u\,|\,\omega_1,\penalty300 \omega_2)\), \(\wp'(u\,|\,\omega_1,\penalty300 \omega_2)\), \(g_2\), \(g_3\) are elliptic functions of level \emph{one}, and conversely we have the theorem that every such function of level one can be expressed rationally in \(\wp\), \(\wp'\), \(g_2\), \(g_3\). The group underlying level two is, as we noted, a ternary \(G_{24}\) of octahedral type, which, as we know, contains three conjugate groups \(G_2\) that together form the normal four-group in \(G_{24}\). These \(G_2\) correspond to as many conjugate ternary groups \(\Gamma_{12}^{(3)}\) of level two. If we assign to them three suitably chosen conjugate doubly periodic functions of level two and put in suitable factors to make them homogeneous of dimension zero, we are led to Jacobi's three functions sin am \(u\), cos am \(u\), \(\Delta\) am \(u\). Since Jacobi's theory keeps to dimension zero throughout, the modular \emph{function} \(\lambda\) of level two must here take the place of the forms \(g_2\), \(g_3\) of level one. Together with sin am, cos am, \(\Delta\) am it in turn suffices to express rationally all elliptic functions of level two and dimension zero.

As we have already indicated, no corresponding theory of level three or higher has yet been worked out, although it would not be hard to devise one (cf. what we do in the fifth part)\Fn{Cf. also Klein's paper \emph{Über unendlich viele Normalformen des elliptischen Integrals erster Gattung} in the 1880 proceedings of the Munich Academy (reprinted in vol. 17 of Mathematische Annalen).}. On the other hand, there have long been two ways of producing elliptic functions of higher level indirectly from ones of lower level. We describe these briefly here, applying them exclusively to functions of \emph{level one}. To begin with, by \emph{\(n\)-division} we mean passing from
\[\wp(u\,|\,\omega_1,\omega_2),\quad \wp'(u\,|\,\omega_1,\omega_2)\]
to the new functions \NFolio{II}{7}\[\wp\left(\frac{u+\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right),\quad \wp'\left(\frac{u+\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right), \tag{1}\]
where \(\lambda\), \(\mu\) are to be any two integers. Without going more closely into the nature of these quantities (1) for the moment, we note here only that they really are doubly periodic functions of level \(n\) in our sense. On the other hand, we use \emph{transformation of order \(n\)} for the passage from
\[\wp(u\,|\,\omega_1,\omega_2),\quad \wp'(u\,|\,\omega_1,\omega_2),\quad g_2(\omega_1,\omega_2),\quad g_3(\omega_1,\omega_2)\]
to the quantities
\[\wp(u|n\omega_1,\omega_2),\quad \wp'(u|n\omega_1,\omega_2),\quad g_2(n\omega_1,\omega_2),\quad g_3(n\omega_1,\omega_2). \tag{2}\]
Viewed as functions of \(u\), the quantities thus found belong to the congruence group \(\Gamma_n^{(1)}\) defined by \(m_1\equiv 0, \Mod{n}\); as elliptic functions of level \(n\), they belong to the corresponding ternary \(\Gamma_{n\psi(n)}^{(3)}\). Since a transformation of order \(n\), unlike division, is an operation applied to the periods (and only to them), it applies of course to \(g_2\) and \(g_3\) as well. We may, if we like, restrict our attention to the transformation of \(g_2\) and \(g_3\) alone; keep this in mind for later. The operations of division and transformation of order \(n\) just defined can be applied equally well to arbitrary doubly periodic functions of higher level; in this sense we shall later speak of a \emph{division or transformation of order \(n\) at level \(m\)}.

We called the \emph{construction} of suitable doubly periodic functions the first problem above; for the second, we said that we were to investigate the \emph{relations} among elliptic functions of the different levels. The main theorem here is \emph{that an elliptic function of level \(n\) is always an \Sp{algebraic} function of \(\wp\), \(\wp'\), \(g_2\), \(g_3\).} We can prove this theorem by Riemann's principles. But we may leave the proof, and also a more precise formulation and generalization of the theorem, to a fuller treatment of the theory of elliptic functions. For our purposes here, we are to consider only the algebraic relations that appear in division and transformation of order \(n\). Even these relations, though, will concern us from now on only so far as they belong to our narrower program for the theory of moduli. In place of division in general, then, we shall take what is called \emph{“special” division}. This deals with \NFolio{II}{8}the functions of \(\omega_1\), \(\omega_2\) alone that arise from quantities of the kind shown in (1) by the substitution \(u=0\). We shall later show explicitly that these modular forms, which we call \emph{\(n\)th division values}, really are algebraic. Furthermore, in place of transformation of order \(n\) in general we shall take the \emph{special transformation of a modular function or modular form}. But while we shall carry out division only at level one, and then only in passing, as far as seems necessary for a general orientation and for later applications, we shall discuss transformation of order \(n\) in more detail, not just at level one but at higher levels too. There is no matter of principle behind this difference in the treatment of two problems that stand on an equal footing; it is due chiefly to the state of the preparatory work.

\SecHead{\SecMark{2-4-1-s3}{§ 3. Group-theoretic study of the nth division values fλμ of a doubly periodic function of level one}}{§ 3.}{Group-theoretic study of the \(n\)th division values \(f_{\lambda\mu}\) of a doubly periodic function of level one.}
Let \(f(u\,|\,\omega_1,\penalty300 \omega_2)\) be any doubly periodic function of level one. Form its \(n\)th division values and denote them by
\[f_{\lambda,\mu}(\omega_1,\omega_2)=f\left(\frac{\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right), \tag{1}\]
where \(\lambda\), \(\mu\) may clearly be restricted to a system of \(n^2\) pairs of numbers incongruent modulo \(n\). As particularly important examples of this kind we have the division values of the \(\wp\)-function, \(\wp_{\lambda,\mu}\), and also the \(\wp_{\lambda,\mu}'\). In any case, \(f_{\lambda,\mu}\) can be expressed rationally in \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) with the help of \(g_2\), \(g_3\). But because of the special character of the \(\wp\)- and \(\wp'\)-functions, these last division values have particular properties which, for the sake of generality, we do not want to assume at the outset for the \(f_{\lambda,\mu}\). So let us assume of \(f\) that it is neither even nor odd as a function of \(u\), and also that no pair of numbers \((\lambda,\mu)\) has to be left out because \(f_{\lambda,\mu}\) vanishes or becomes infinite. This last circumstance occurs, of course, for the \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) with the combination \(\lambda=\mu=0\). With these stipulations, let us look at the \(n^2\) division values \(f_{\lambda,\mu}\) as functions of \(\omega_1\), \(\omega_2\), first from the point of view of group theory and then from that of function theory.

The group-theoretic study before us is very closely connected with what was done in I, \Go{en-f-I-460}{p. 460} ff., if we imagine that argument carried out for homogeneous modular substitutions \NFolio{II}{9}as well, which presents no difficulty\Fn{For homogeneous substitutions, by the way, the condition \(n>4\) imposed there falls away, as one readily sees. When \(n=1\), take \(\varphi=\psi=1\) for consistency.}. First take the particular division value \(f_{0,1}\) and apply an arbitrary modular substitution to it. We find
\[f_{0,1}(\alpha\omega_1+\beta\omega_2,\gamma\omega_1+\delta\omega_2)=f_{\gamma,\delta}(\omega_1,\omega_2), \tag{2}\]
so that \(f_{0,1}\) is transformed into itself only by the \(n\) operations 1, \(S\), \(S^2\), \(\ldots\), \(S^{n-1}\) that are distinct modulo \(n\). \emph{By the theorems given l. c., \(f_{0,1}\) thus belongs to a homogeneous congruence group \(\Gamma_{\varphi(n)\psi(n)}\) of level \(n\) and is therefore one of \(\varphi(n)\psi(n)\) conjugate modular forms of level \(n\).} From (2), taking into account the argument in I, \Go{en-f-I-390}{p. 390} ff., we can name these \(\varphi(n)\psi(n)\) moduli of level \(n\) at once: \emph{they are simply all the division values \(f_{\lambda,\mu}\) for which the greatest common divisor \(\tau\) of \(\lambda\) and \(\mu\) is relatively prime to \(n\).} But as we know there are only \(\psi(n)\) conjugate groups \(\Gamma_{\varphi\psi}\) in all. \emph{Hence a total of \(\varphi(n)\) of our modular forms \(f_{\lambda,\mu}\) must belong to each of these subgroups.} Thus, for example, the \(\varphi(n)\) moduli \(f_{0,\mu}\), in which \(\mu\) runs through a system of incongruent numbers relatively prime to \(n\), all belong to the same \(\Gamma_{\varphi\psi}\), which reduces modulo \(n\) to the \(n\) substitutions \(S^\nu\). The \(\varphi(n)\) division values that belong together in this way are permuted by the operations of one of the groups \(G_{\varphi(n)}\) that, when combined with the corresponding \(G_n\), form the associated metacyclic \(G_{n\varphi(n)}\) (cf. I, \Go{en-f-I-461}{p. 461}). Thus combinations of these \(\varphi(n)\) division values that are invariant under the operations of \(G_{\varphi(n)}\) give us quantities that belong to the metacyclic \(G_{n\varphi(n)}\) or, better, to the corresponding congruence group \(\Gamma_{\psi(n)}\), as we wished to note in passing\Fn{Mr. Kiepert has pursued these last relations at length in his paper \emph{Über Teilung und Transformation der elliptischen Functionen}, Math. Ann. vol. 26 (1885). The simplest case is when the degree of division \(n\) is a prime \(q\). The groups \(G_{\varphi(n)}\) are then cyclic, as we know, which is by no means true in general.}.

Now if \(\lambda\), \(\mu\), \(n\) have greatest common divisor \(\tau>1\), then \(f_{\lambda,\mu}\) is “properly speaking” an \(\left(\frac{n}{\tau}\right)\)th division value, and so belongs to level \(\frac{n}{\tau}\). We must therefore qualify what we have just worked out by adding this: \emph{The only division values properly of level \(n\) are those \(\varphi(n)\psi(n)\) conjugate division values of which \(f_{0,1}\) was one.} But since, as we found, the total number of division values \(f_{\lambda,\mu}\), properly and improperly \NFolio{II}{10}of level \(n\), is \(n^2\), we get the equation
\[\sum_{\tau}\varphi\left(\frac{n}{\tau}\right)\psi\left(\frac{n}{\tau}\right)=n^2, \tag{3}\]
where the sum runs over all divisors \(\tau\) of \(n\). For \(\tau=n\) we have the quantity \(f_{0,0}\) of level one, which is of course included in formula (3).

We can now easily state what is special about the functions \(\wp(u)\), \(\wp'(u)\). First, the values \(\wp_{0,0}\), \(\wp_{0,0}'\) drop out, since both are \(\infty\). Moreover, since \(\wp\) is an even and \(\wp'\) an odd function of \(u\), the counts given in I, \Go{en-f-I-460}{p. 460} for inhomogeneous modular substitutions apply directly. Thus we have \(\frac{1}{2}\varphi(n)\psi(n)\) division values \(\wp_{\lambda,\mu}\) properly of level \(n\) and just as many essentially distinct \(\wp_{\lambda,\mu}'\), while by simply changing the signs of these moduli we get the other half of the \(n\)th division values \(\wp_{\lambda,\mu}'\). Here again the only exception is the familiar case \(n=2\), in which we have not \(\frac{1}{2}\varphi(n)\psi(n)\) but \(\varphi(n)\psi(n)=3\) distinct division values. But this last result holds only for \(\wp\): at the three points \(u=\frac{\lambda\omega_1+\mu\omega_2}{2}\) the function \(\wp'(u)\) vanishes identically, so for \(n=2\) we have no division values of \(\wp'\) at all. Thus the total number of essentially distinct division values of \(\wp\) and \(\wp'\) at degree of division \(n\) is \(\frac{n^2-1}{2}\) for odd \(n\); for even \(n\), on the other hand, we have \(\frac{n^2+2}{2}\) division values \(\wp_{\lambda,\mu}\) in all and \(\frac{n^2-4}{2}\) essentially distinct \(\wp_{\lambda,\mu}'\).

\SecHead{\SecMark{2-4-1-s4}{§ 4. The division equations for the division values fλ,μ}}{§ 4.}{The division equations for the division values \(f_{\lambda,\mu}\).}
In the most general case of the modular forms \(f_{\lambda,\mu}\) considered at the beginning of the preceding section, an \(f_{\lambda,\mu}\) properly of level \(n\) was one of \(\varphi(n)\psi(n)\) conjugate forms. We shall supply a full proof of the algebraic nature of the moduli \(f_{\lambda,\mu}\) in the very next section. Meanwhile, we have here an important immediate consequence of the principles worked out in vol. I: \emph{\(f_{\lambda,\mu}\) is a root of an irreducible\Fn{Irreducibility, like the monodromy group to be specified in a moment, always refers here to the domain of rationality \(g_2\), \(g_3\). There is, moreover, something new in the theory of division equations in our appeal to the general principles of vol. I: until now the existence of the division equations has always been deduced exclusively from the addition theorem for doubly periodic functions.} algebraic equation of degree \(\varphi(n)\psi(n)\):} \NFolio{II}{11}\[f^{\varphi\psi}+R_1(g_2,g_3)f^{\varphi\psi-1}+R_2(g_2,g_3)f^{\varphi\psi-2}+\cdots+R_{\varphi\psi}(g_2,g_3)=0, \tag{1}\]
\emph{whose coefficients are rational functions of \(g_2\) and \(g_3\).} We call this relation a \emph{division equation} or, more precisely, a \emph{special division equation} for degree of division \(n\). By the latter name we mean to distinguish this relation (1) from the general division equation that arises in the division of doubly periodic functions in the sense of the main theorem stated in the section before last (\Go{en-f-II-7}{p. 7}). The way we have derived it also makes it plain at once \emph{that the division equation \((1)\) is a resolvent of the Galois problem of degree \(2\mu(n)\) that occurs at level \(n\)}. Conversely, then, we can say that equation (1) has a Galois group\Fn{Once again it is the monodromy group that is meant here. The Galois group proper has been investigated more closely, at least for some division equations; see the note on this in the next section.} of order \(2\mu(n)\). Thus equation (1) for the fifth degree of division has the homogeneous icosahedral equation as its Galois resolvent, and for the seventh degree it has, for example, the homogeneous problem of the \(\mathsf{A}_\gamma\) of degree \(2\cdot 168\) (cf. I, \Go{en-f-I-740}{p. 740} (7)). If \(n\) is composite, we could multiply together all the equations (1) for the divisors of \(n\) taken as degrees of division, and thus get an equation of degree \(n^2\) satisfied by all the division values that occur at degree of division \(n\). From now on, in contrast to the \emph{irreducible} equation (1), we shall call this equation simply the \emph{reducible} division equation for degree of division \(n\).

If \(f(u)\) is an odd function, all the coefficients \(R_\nu\) in (1) with odd index \(\nu\) vanish identically and so drop out; this happens, for example, for \(\wp_{\lambda,\mu}'\). If \(f(u)\) is even, like \(\wp(u)\) for example, our discussion so far must be modified for all degrees of division \(n>2\). Here (1) is clearly reducible, since its left-hand side becomes the square of an expression of degree \(\frac{1}{2}\varphi(n)\psi(n)\). We now set this expression itself equal to zero:
\[f^{\frac{1}{2}\varphi\psi}+R_1(g_2,g_3)f^{\frac{1}{2}\varphi\psi-1}+\cdots+R_{\frac{1}{2}\varphi\psi}(g_2,g_3)=0. \tag{2}\]
This gives us the irreducible division equation, whose group clearly has order \(\mu(n)\).

To say at once a little more about the degree of the reducible division equation for \(\wp\) or \(\wp'\), we must again, as at the end of the preceding section, distinguish an odd \(n\) from an \NFolio{II}{12}even one. For odd \(n\), the equation of degree \(n^2\) familiar from the general case of \(f_{\lambda,\mu}\) first drops to degree \((n^2-1)\), since one of the roots in question, \(\wp_{0,0}\) or \(\wp_{0,0}'\), has the value \(\infty\). In addition, the left-hand side of the equation for \(\wp\) is the square of an expression of degree \(\frac{n^2-1}{2}\). For even \(n\), the degree again drops to \((n^2-1)\). Then the factor \(\wp'^3\) splits off for \(\wp'\), and the factor \((4\wp^3-g_2\wp-g_3)\) for \(\wp\), leaving in the latter case the square of an expression of degree \(\frac{n^2-4}{2}\).

\SecHead{\SecMark{2-4-1-s5}{§ 5. The algebraic character of the fλ,μ. Special properties of the division values ℘λ,μ, ℘λ,μ'}}{§ 5.}{The algebraic character of the \(f_{\lambda,\mu}\). Special properties of the division values \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\).}
To show that the division values \(f_{\lambda,\mu}\) are algebraic, a fact we have already used more than once, and to derive in addition a number of special properties of the \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\), it seems best to start from analytic expressions for these last division values. We get them from the series expansions (4) in I, \Go{en-f-I-150}{p. 150}, using formula (2) in I, \Go{en-f-I-153}{p. 153}. We write \(\varepsilon\) for the primitive \(n\)th root of unity \(e^{\frac{2i\pi}{n}}\) and first find the following expressions for the division values with \(\lambda>0\):
\[\begin{aligned} \left(\frac{\omega_2}{2\pi}\right)^2\wp_{\lambda,\mu}=&-\frac{1}{12}-\varepsilon^\mu r^{\frac{\lambda}{n}}\left(\sum_{s=0}^{\infty}\varepsilon^{\mu s}r^{\frac{\lambda s}{n}}\right)^2 \\ &+\sum_{s=1}^{\infty}\sum_{t=1}^{\infty}s\left(2r^{st}-\varepsilon^{s\mu}r^{\frac{s(nt+\lambda)}{n}}-\varepsilon^{-s\mu}r^{\frac{s(nt-\lambda)}{n}}\right), \end{aligned} \tag{1}\]
\[\begin{aligned} \left(\frac{\omega_2}{2i\pi}\right)^3\wp_{\lambda,\mu}'=&\left(\varepsilon^\mu r^{\frac{\lambda}{n}}+\varepsilon^{2\mu}r^{\frac{2\lambda}{n}}\right)\left(\sum_{s=0}^{\infty}\varepsilon^{\mu s}r^{\frac{\lambda s}{n}}\right)^3 \\ &+\sum_{s=1}^{\infty}\sum_{t=1}^{\infty}s^2\left(\varepsilon^{s\mu}r^{\frac{s(nt+\lambda)}{n}}-\varepsilon^{-s\mu}r^{\frac{s(nt-\lambda)}{n}}\right). \end{aligned} \tag{2}\]
When \(\lambda=0\), we can readily put the series in a somewhat more compact form. In this case we get
\[\left(\frac{\omega_2}{2\pi}\right)^2\wp_{0,\mu}=-\frac{1}{12}+\frac{1}{4\sin^2\frac{\mu\pi}{n}}+\sum_{m=1}^{\infty}h_\mu(m)r^m \tag{3}\]
\NFolio{II}{13}\[\left(\frac{\omega_2}{2\pi}\right)^3\wp_{0,\mu}'=-\frac{\cos\frac{\mu\pi}{n}}{4\sin^3\frac{\mu\pi}{n}}+\sum_{m=1}^{\infty}h_\mu'(m)r^m, \tag{4}\]
where \(h\) and \(h'\) mean the following:
\[\left\{\begin{aligned} h_\mu(m)&=2\sum_t t\left(1-\cos\frac{2t\mu\pi}{n}\right), \\ h_\mu'(m)&=2\sum_t t^2\sin\frac{2t\mu\pi}{n}, \end{aligned}\right. \tag{5}\]
each sum running over all divisors \(t\) of \(m\).

All these series expansions (1) to (4) fit the general form
\[a_0+a_1r^{\frac{1}{n}}+a_2r^{\frac{2}{n}}+\cdots\FnM\]\FnT{cf. formula (5) I, p. 587.}
For a conclusion we are to draw in \Go{en-2-4-1-s6}{§ 6}, let us stress now that the numerical coefficients \(a_0\), \(a_1\), \(\ldots\) can be expressed rationally in the \(n\)th root of unity \(\varepsilon^\mu\) and, with the exception of \(a_0\), even \emph{integrally}. Above all, it is now easy to \emph{make the algebraic character of our division values evident.} The nature of the functions \(\wp(u)\) and \(\wp'(u)\) makes it quite clear that a division value \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) can never become infinite at a point inside the polygon of level \(n\). At the cusp of the polygon at \(\omega=i\infty\), however, the quantities \(\omega_2^2\wp_{\lambda,\mu}\), \(\omega_2^3\wp_{\lambda,\mu}'\) are, generally speaking, proportional to an integral power of \(r^{\frac{1}{n}}\), and at the remaining cusps of the polygon we recognize the same character in the division values by the rule worked out for this case in I, \Go{en-f-I-587}{p. 587}. \emph{Thus \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\), viewed inside the polygon, have no essential singularities anywhere, and that is precisely why they are algebraic modular forms of level \(n\). --- The same holds at once for the \(f_{\lambda,\mu}\) in general}, since, as we have already noted, these division values can be expressed rationally in \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\), \(g_2\), \(g_3\).

Returning now to the irreducible division equations for \(\wp\) and \(\wp'\), note that their coefficients are \emph{integral} symmetric combinations of the division values in question. As we have said, the \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) do not become infinite inside the polygon of level \(n\). So the coefficients \(R_\nu(g_2,g_3)\) of the division equations can become infinite in the initial triangle at most at the cusp \(\omega=i\infty\). Now if the \NFolio{II}{14}dimension of \(R_\nu\) in \(\omega_1\), \(\omega_2\) is denoted by \(-\varkappa\), then \(R_\nu^{12}\Delta^{-\varkappa}\) is a modular function of level one that can become infinite in the initial triangle at most at \(\omega=i\infty\). Thus \(R_\nu^{12}\Delta^{-\varkappa}\) is an \emph{integral} rational function of \(J\), say of degree \(\sigma\):
\[R_\nu^{12}\Delta^{-\varkappa}=aJ^\sigma+bJ^{\sigma-1}+\cdots+h.\]
If we now substitute the quotient \(g_2^3:\Delta\) for \(J\) and write \(\varkappa-\sigma=\tau\), we get
\[R_\nu^{12}=\Delta^\tau.G(g_2,g_3),\]
where \(\tau\) is a negative or positive integer and \(G\) is an integral rational function of \(g_2\), \(g_3\) that (by the next-to-last formula) becomes equal at \(\omega=i\infty\) to a finite nonzero quantity apart from a power of \(\omega_2\). Accordingly, \(\omega_2^{12\varkappa}R_\nu^{12}\) is proportional to \(r^\tau\) at \(\omega=i\infty\); and note that no powers of \(r\) with negative exponents occur anywhere in the series expansions for \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\). For this reason \(\tau\geqq 0\), and we can combine \(\Delta^\tau G(g_2,g_3)\) into \(G'(g_2,g_3)\). But if the twelfth power of \(R_\nu(g_2,g_3)\) is an \emph{integral} function of \(g_2\), \(g_3\), the same holds for \(R_\nu\) itself. This gives us the main theorem: \emph{The division values \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) satisfy the equations:}
\[\left\{\begin{aligned} &\wp^{\frac{1}{2}\varphi\psi}+G_2\wp^{\frac{1}{2}\varphi\psi-1}+G_4\wp^{\frac{1}{2}\varphi\psi-2}+\cdots+G_{\varphi\psi}=0, \\ &\wp'^{\varphi\psi}+G_6'\wp'^{\varphi\psi-2}+G_{12}'\wp'^{\varphi\psi-4}+\cdots+G_{3\varphi\psi}'=0, \end{aligned}\right. \tag{6}\]
\emph{where \(G_\nu\), \(G_\nu'\) are \Sp{integral} rational functions of \(g_2\), \(g_3\), of dimension \((-\nu)\) in \(\omega_1\), \(\omega_2\).} In this sense we call the \(n\)th division values of the functions \(\wp\) and \(\wp'\) \emph{integral} modular forms of level \(n\).

Now, given the dimensions of \(g_2\), \(g_3\), no integral function of \(g_2\), \(g_3\) can have dimension \((-2)\) in \(\omega_1\), \(\omega_2\); so \(G_2\) is identically zero. The only possible function \(G_4\) is \(ag_2\), where \(a\) is a number; the only possible \(G_6\) is \(bg_3\), and so on. Thanks to our approach through the theory of forms, we can therefore write down the coefficients of the division equation in question at once for a given \(n\), apart from their numerical constants. Thus, with \(n\) still unspecified, we have the initial terms:
\[\begin{aligned} \wp^{\frac{1}{2}\varphi\psi}&+ag_2\wp^{\frac{1}{2}\varphi\psi-2}+bg_3\wp^{\frac{1}{2}\varphi\psi-3}+cg_2^2\wp^{\frac{1}{2}\varphi\psi-4} \\ &+dg_2g_3\wp^{\frac{1}{2}\varphi\psi-5}+\cdots=0, \end{aligned} \tag{7}\]
\[\begin{aligned} \wp'^{\varphi\psi}&+a'g_3\wp'^{\varphi\psi-2}+(b'g_2^3+c'g_3^2)\wp'^{\varphi\psi-4} \\ &+(d'g_2^3g_3+e'g_3^3)\wp'^{\varphi\psi-6}+\cdots=0\FnM \end{aligned} \tag{8}\]\FnT{The older work on our subject, of course, all concerns the division equations for the functions of level two, sin am \(u\) and so on. These are also the equations dealt with in the studies of the corresponding Galois groups that we mentioned in passing in the note to p. 11. The first papers to treat the latter question exhaustively are those of Sylow, \emph{Sur le groupe de l'équation pour la division des périodes des fonctions elliptiques}, Forhandlinger i Videnskabs-Selskabet i Christiania (1871), and Kronecker, \emph{Über die algebraischen Gleichungen, von denen die Teilung der elliptischen Functionen abhängt}, Berliner Monatsberichte 1875. These studies, in which Abel's relations that we will mention later also play an important part, show that the numerical irrationality whose adjunction reduces the Galois group to the monodromy group is the primitive \(n\)th root of unity denoted by \(\varepsilon\) in the text. Mr. Weber has recently returned to this subject in his paper “\emph{Zur Theorie der elliptischen Functionen},” Acta mathem. vol. 6 (1885). Incidentally, the theorem on the adjunction of \(\varepsilon\) holds without any change for equations (7) and (8) in the text as well, which belong to division at level one.}

\NFolio{II}{15}\SecHead{\SecMark{2-4-1-s6}{§ 6. Method for determining the coefficients G(g₂,g₃) in full. The constant term of the division equation for the ℘λ,μ'}}{§ 6.}{Method for determining the coefficients \(G(g_2,g_3)\) in full. The constant term of the division equation for the \(\wp_{\lambda,\mu}'\).}
To determine all the numerical constants in the coefficients \(G_\nu(g_2,g_3)\) of the special division equations (7), (8) in \Go{en-2-4-1-s5}{§ 5}, we can, for example, proceed by a method we shall have occasion to use very often\Fn{This method has already been used on occasion in vol. I in a slightly modified form; cf., for example, the calculations on \Go{en-f-I-755}{p. 755} and 757.}: Use the series of \Go{en-2-4-1-s5}{§ 5} to expand in powers of \(r\) those integral symmetric functions of the division values in question that give the desired coefficients of (7) or (8) in \Go{en-2-4-1-s5}{§ 5}. Each such power series expansion will now contain only integral powers of \(r\), and the coefficients of these powers will be rational numbers. Indeed, a given coefficient can depend on the root of unity \(\varepsilon\) only in such a way that it is unchanged when we replace \(\varepsilon\) by another primitive \(n\)th root of unity. On the other hand, the coefficient of the division equation in question is
\[G_\nu(g_2,g_3)=\sum_{\sigma,\tau}a_\sigma g_2^\sigma g_3^\tau,\]
summed over all nonnegative integral solutions of the equation \(4\sigma+6\tau=\nu\). If we now substitute for \(g_2\), \(g_3\) their expansions in ascending powers of \(r\), we get a second expansion of \(G_\nu\) in powers of \(r\). In this expansion the coefficients (always apart from a common power of \(\left(\frac{2\pi}{\omega_2}\right)\)) are linear \NFolio{II}{16}homogeneous functions of the unknown numbers \(a_\sigma\) with rational numerical constants. Equating corresponding coefficients in the two expansions of \(G_\nu\) in powers of \(r\) gives us linear equations for the \(a_\sigma\), from which the \(a_\sigma\) can clearly be determined as rational numbers. Let us take note, then, of this theorem as well: \emph{The coefficients of the division equations for \(\wp\) and \(\wp'\) are integral functions of \(g_2\), \(g_3\) with \Sp{rational} numerical coefficients.}

To use this method to calculate, say, the equation
\[\wp^4+ag_2\wp^2+bg_3\wp+cg_2^2=0\tag{1}\]
for \(n=3\), we need only consider the initial terms
\[g_2=\frac{1}{12}\left(\frac{2\pi}{\omega_2}\right)^4,\quad g_3=\frac{1}{216}\left(\frac{2\pi}{\omega_2}\right)^6.\]
If we then write \(x\) for \(\left(\frac{\omega_2}{2\pi}\right)^2\wp\) for short, (1) becomes
\[x^4+\frac{a}{12}x^2+\frac{b}{216}x+\frac{c}{144}=0. \tag{2}\]
On the other hand, the four third division values have the initial terms
\[\left(\frac{\omega_2}{2\pi}\right)^2\wp_{0,1}=\frac{1}{4},\quad \left(\frac{\omega_2}{2\pi}\right)^2\wp_{\lambda,\mu}=-\frac{1}{12},\quad (\lambda>0),\]
so that (2) will be identical with
\[\left(x-\frac{1}{4}\right)\left(x+\frac{1}{12}\right)^3=x^4-\frac{1}{24}x^2-\frac{1}{216}x-\frac{1}{48\cdot 144}=0.\]
This gives \(a\), \(b\), \(c\) at once, and we arrive at
\[\wp^4-\frac{1}{2}g_2\wp^2-g_3\wp-\frac{1}{48}g_2^2=0\tag{3}\]
as the completed division equation.

Even for an arbitrary degree of division, we could give the initial terms of the division equations explicitly without much trouble. But at least in the case of \(\wp'\) we can go further and state a number of interesting theorems about the constant term \(G_{3\varphi\psi}'\). We must first make a few remarks that establish a fundamental distinction between the division values \(\wp_{\lambda,\mu}\) and \(\wp_{\lambda,\mu}'\) in any closer function-theoretic study. As is well known (cf. I, \Go{en-f-I-157}{p. 157} (3)), the zeros of \(\wp'(u)\) in the \(u\)-plane lie at the points \(\frac{\lambda\omega_1+\mu\omega_2}{2}\) (where \(\lambda\) and \(\mu\) are not both even). For \(n>2\), therefore, \(\wp_{\lambda,\mu}'\) has the particularly important property \emph{of being not only finite at every point \(\omega\) inside the half-plane, but} \NFolio{II}{17}\emph{also nonzero.} By contrast, the positions of the zeros of \(\wp(u)\) in the \(u\)-plane depend entirely on the period ratio \(\omega\), and there are always special values of \(\omega\) for which a zero of \(\wp(u)\) comes to lie at a prescribed \(n\)th part of a period \(\frac{\lambda\omega_1+\mu\omega_2}{n}\). This means precisely that the division value \(\wp_{\lambda,\mu}\) vanishes at such points \(\omega\).

From this we see that for \emph{odd \(n\)}\Fn{For even \(n\), as is easy to see, the argument needs a slight modification.} the constant term \(G_{3\varphi\psi}'\) of the division equation for \(\wp'\) is a modular form of level one and dimension \(-3\varphi\psi\) that is everywhere finite and nonzero inside the half-plane. Known theorems thus give us the identity at once:
\[G_{3\varphi\psi}'(g_2,g_3)=\varkappa\cdot\Delta^{\frac{1}{4}\varphi\psi},\tag{4}\]
with a numerical constant \(\varkappa\).

We will now determine this constant \(\varkappa\) completely (up to sign), beginning as usual with an approximate calculation at \(\omega=i\infty\). Taking the initial terms of the series expansions for the \(\wp_{\lambda,\mu}'\) into account, we clearly get
\[\pm\varkappa=\prod\frac{\cos\frac{\mu\pi}{n}}{4\sin^3\frac{\mu\pi}{n}}, \tag{5}\]
where \(\mu\) is to run through a system of incongruent numbers relatively prime to \(n\). Let us call this product \(P(n)\) for short, and write \(Q(n)\) for the product (5) in which \(\mu\) runs through a complete system of residues modulo \(n\) with the exception of \(\mu=0\). By theorems of cyclotomic theory, \(P(n)=\pm q^{-3}\) if \(n\) is a power of the prime \(q\), while \(P(n)=\pm 1\) whenever the odd number \(n\) has at least two distinct prime factors \(q_1\), \(q_2\).

But rather than take this theorem for granted here, let us sketch a proof. In any case,
\[Q(n)=\prod_\tau P\left(\frac{n}{\tau}\right), \tag{6}\]
where \(\tau\) runs through all divisors of \(n\), and it is also easy to verify that
\[Q(n)=\pm n^{-3}. \tag{7}\]
Now (taking \(q\) to be an odd prime) we clearly have \(Q(q^\nu):Q(q^{\nu-1})=P(q^\nu)\), so by (7) we get, as claimed: \NFolio{II}{18}\[P(q^\nu)=\pm q^{-3}. \tag{8}\]
Further, if \(q_1\) and \(q_2\) are distinct odd primes, then \(Q(q_1q_2)=P(q_1)P(q_2)P(q_1q_2)\), and hence by (7) and (8):
\[P(q_1q_2)=\pm 1. \tag{9}\]
More generally, by (6) we have
\[\begin{gathered} Q(q_1^{\nu_1}q_2^{\nu_2})=Q(q_1^{\nu_1})Q(q_2^{\nu_2})\cdot\prod_{\mu_i}P(q_1^{\mu_1}q_2^{\mu_2}),\quad 0<\mu_i\leqq\nu_i, \\ \prod_{\mu_i}P(q_1^{\mu_1}q_2^{\mu_2})=\pm 1. \end{gathered}\]
Now if we know that all factors in this product except \(P(q_1^{\nu_1}q_2^{\nu_2})\) are equal to \(\pm 1\), then clearly \(P(q_1^{\nu_1}q_2^{\nu_2})=\pm 1\) as well. Starting from (9), then, we find by mathematical induction that \(P(q_1^{\nu_1}q_2^{\nu_2})=\pm 1\). We can easily bring in a third prime, then a fourth, and in this way prove the theorem in general.

This argument, then, has brought us to the remarkable result: \emph{For odd \(n\), the constant term of the irreducible division equation for \(\wp'\) is either}
\[\pm q^{-3}\Delta^{\frac{1}{4}\varphi\psi}\quad\text{\emph{or}}\quad\pm\Delta^{\frac{1}{4}\varphi\psi} \tag{10}\]
\emph{according as \(n\) is a power of the prime \(q\) or else has at least two distinct prime factors.}

\SecHead{\SecMark{2-4-1-s7}{§ 7. Normalization of the ℘λ,μ, ℘λ,μ'. Special considerations for n=3, 4, 5}}{§ 7.}{Normalization of the \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\). Special considerations for \(n=3\), 4, 5.}
The usefulness of the theory of forms in setting up the division equations should be clear from what we have done, but at low levels in particular we can also find these equations by function-theoretic reasoning. For this the most natural first step would be to multiply the division values by certain factors of level \emph{one} to normalize them as modular \emph{functions}. We would then consider, in place of \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\), the respective quantities
\[\frac{g_2}{g_3}\wp_{\lambda,\mu},\quad \frac{\wp_{\lambda,\mu}'^2}{g_3}.\tag{1}\]
But we would give up the advantage of working with functions that nowhere become infinite inside the \(\omega\) half-plane. For this reason we prefer to use the following normalized division values from now on: \NFolio{II}{19}\[x_{\lambda,\mu}=\frac{\wp_{\lambda,\mu}}{\sqrt[6]{\Delta}},\quad y_{\lambda,\mu}=\frac{\wp_{\lambda,\mu}'}{\sqrt[4]{\Delta}}, \tag{2}\]
which do indeed share the stated property with the \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\).

The additional factors in (2), however, are of levels six and four, respectively. So in both cases we leave the domain of rationality \(g_2\), \(g_3\); for the \(x_{\lambda,\mu}\), according to I, \Go{en-f-I-690}{p. 690}, it is replaced by the domain of rationality \(\sqrt{J-1}\), \(\sqrt[3]{J}\). Accordingly, the coefficients of the division equation for the \(x_{\lambda,\mu}\) are integral rational functions of \(\sqrt{J-1}\) and \(\sqrt[3]{J}\), and the equation begins as follows:
\[x^{\frac{1}{2}\varphi\psi}+a\sqrt[3]{J}\cdot x^{\frac{1}{2}\varphi\psi-2}+b\sqrt{J-1}\cdot x^{\frac{1}{2}\varphi\psi-3}+c\left(\sqrt[3]{J}\right)^2\cdot x^{\frac{1}{2}\varphi\psi-4}+\cdots=0.\]
Things are particularly simple for \(y_{\lambda,\mu}\). Here clearly only \(\sqrt{\Delta}\) comes into play, and so the domain of rationality consists of the single quantity
\[Y=\frac{g_3}{\sqrt{\Delta}}=\frac{1}{3\sqrt{3}}\sqrt{J-1}. \tag{3}\]
The division equation then takes the form
\[y^{\varphi\psi}+aY\cdot y^{\varphi\psi-2}+\cdots+G_\nu(Y)\cdot y^{\varphi\psi-2\nu}+\cdots+G_{\frac{1}{2}\varphi\psi}=0, \tag{4}\]
where \(G_\nu(Y)\) is an integral rational function in \(Y\) of degree at most \(\nu\), with rational numerical coefficients. The last term is always independent of \(Y\), and for odd \(n\) we have
\[G_{\frac{1}{2}\varphi\psi}=\pm q^{-3}\text{ or }=\pm 1 \tag{5}\]
according as the first or the second of the two cases described at the end of \Go{en-2-4-1-s6}{§ 6} (\Go{en-f-II-18}{p. 18}) occurs.

Of the division values normalized as modular functions, those of the \(\wp'\)-function in particular lend themselves very readily to direct function-theoretic study on the polygon. We will pursue this line of thought for the \(\wp_{\lambda,\mu}'\) at a few of the first values of \(n\). On the one hand, this tells us how these division values are related to the modular functions we came to know in I by purely function-theoretic means for the levels \(n\) in question. On the other hand, this very approach gives us new ways to write down the corresponding division equations in their final form without using the methods worked out in \Go{en-2-4-1-s5}{§ 5} and 6.

For degree of division \(n=3\) we will use a normalization that differs a little from (2). We have here, in \(\wp_{01}'\), \NFolio{II}{20}\(\sqrt[3]{\Delta}\), and the quantity \(\xi_4\) defined in I, \Go{en-f-I-630}{p. 630}, three modular forms of level three that can vanish or become infinite only at the cusps of the polygon of level three (I, \Go{en-f-I-354}{p. 354} \Go{en-fig-1-081}{Fig. 81}). The same holds, then, for the modular function
\[\frac{\wp_{01}'\xi_4}{\sqrt[3]{\Delta}}, \tag{6}\]
which is also unchanged by the substitution \(S\), as is easily verified from I, \Go{en-f-I-624}{p. 624} (3) and \Go{en-f-I-630}{p. 630} (6). Because of this, the modular function (6) is already rational in \(\xi^3\), and to study (6) we need only the third of the polygon just cited that we can, for example, bound by the vertical lines of the modular tessellation at \(\omega=\pm\frac{1}{2}\). This part by itself forms the polygon \(F_4\) of the congruence group \(\Gamma_4\) characterized by \(\gamma\equiv 0\Mod{3}\), and has only two cusps in all (\(\omega=i\infty\), 0), where \(\xi^3=\infty\) and \(=1\), respectively\Fn{For arbitrary \(n\), incidentally, we get a “polygon of the division equation,” or an \(n\)th division polygon \(F_{\frac{1}{2}\varphi\psi}\) for short, in exactly the same way, by cutting out just such an \(n\)th part from the whole polygon of level \(n\). The correspondence of the boundary curves is always easy to determine if it is known for the whole polygon of level \(n\).}. So if the modular function (6) is not a constant, it will become \(\infty\) at one of these cusps and zero at the other, to the same order (measured on \(F_4\)). Accordingly, we set
\[\frac{\wp_{01}'\xi_4}{\sqrt[3]{\Delta}}=c(\xi^3-1)^\nu, \tag{7}\]
where \(c\) is a constant and \(\nu\) is a positive or negative integer, or zero. We now evaluate formula (7) at \(\omega=i\infty\), taking the approximate values of \(\xi_4\) and \(\sqrt[3]{\Delta}\) from I, l. c., and that of \(\wp_{01}'\) from (4) \Go{en-f-II-13}{p. 13}:
\[-\frac{1}{\sqrt{3}}=c(27r)^{-\nu}.\]
This gives \(\nu=0\), \(c=-\frac{1}{\sqrt{3}}\) at once, and hence the following expression for \(\wp_{01}'\):
\[\wp_{01}'=-\frac{\sqrt[3]{\Delta}}{\xi_4\sqrt{3}}, \tag{8}\]
\emph{so that the \(\wp'\) division values are very closely related to the reciprocals of the modular forms conjugate to \(\xi_4\).}

\NFolio{II}{21}To calculate the division equation from here, we combine (8) with the third equation (7) in I, \Go{en-f-I-630}{p. 630} and find
\[\xi_4=-\frac{\sqrt[3]{\Delta}}{\wp_{01}'\sqrt{3}},\quad \xi_3^3=-\frac{\Delta}{3\sqrt{3}\wp_{01}'^3}-3\sqrt{3}\wp_{01}'.\]
If we substitute these values in the second equation (7) in I, \Go{en-f-I-630}{p. 630} and drop the subscripts of \(\wp_{01}'\), we get directly
\[\wp'^8-8g_3\wp'^6-\frac{2}{3}\Delta\wp'^4-3^{-3}\Delta^2=0\tag{9}\]
as the equation for division by three, in full agreement with our earlier results.

For \(n=4\), an equally easy investigation brings out the very close connection between the \(\wp_{\lambda,\mu}'\) and the various conjugate forms of the Hauptmodul \(\mu\). We simply have
\[\wp_{01}'=-\mu\sqrt[4]{\Delta},\tag{10}\]
and from here, by making suitable use of the octahedral equation (I, \Go{en-f-I-20}{p. 20} (4)), we get the division equation
\[\begin{aligned} \wp'^{12}-54g_3\wp'^{10}&-33\Delta\wp'^8+108g_3\Delta\wp'^6-33\Delta^2\wp'^4 \\ &-54g_3\Delta^2\wp'^2+\Delta^3=0. \end{aligned} \tag{11}\]

For \(n=5\), the most convenient way would be to tie the division equation to the resolvent of degree six, for example by studying the division values \(\wp_{01}'\), \(\wp_{02}'\) in relation to the Hauptmodul \(\tau\) set up in I, \Go{en-f-I-637}{p. 637}. It takes no great effort to prove the relations
\[\wp_{01}'^2\wp_{02}'^2=-\frac{\Delta}{\tau},\quad \wp_{01}'^2+\wp_{02}'^2=\frac{-216g_3}{\tau^2-4\tau-1},\tag{12}\]
and with some calculation we could go on from here to derive the division equation. But even here we would see what we are to expect from the division values in what follows for our function-theoretic purposes, simple as things have just turned out to be for \(n=3\) and 4. It is true that at general levels \(n\) the division values give us resolvents of the corresponding Galois problems of degrees \(\mu(n)\) and \(2\mu(n)\), respectively. But these resolvents are of degree \(\varphi(n)\psi(n)\) (in the homogeneous setting), whereas we know that there are always resolvents of degree \(\psi(n)\). So as we go on we will come to know, by other routes, new moduli of level \(n\) whose function-theoretic behavior is much simpler, and which for that very reason are much better suited to our aim of finding the lowest-degree resolvents of the Galois problems of degree \(\mu(n)\) and putting these problems themselves into a suitable form.

\NFolio{II}{22}\SecHead{\SecMark{2-4-1-s8}{§ 8. Introduction of the functions σλ,μ(u|ω₁,ω₂)}}{§ 8.}{Introduction of the functions \(\sigma_{\lambda,\mu}(u\,|\,\omega_1,\penalty300 \omega_2)\).}
Since the \(\sigma\)-function is the simplest element in the theory of doubly periodic functions, one might suppose that applying division by \(n\) to the \(\sigma\)-function would give particularly useful division quantities. Indeed, we will easily see that the group-theoretic arguments (\Go{en-2-4-1-s3}{§ 3}, \Go{en-f-II-8}{p. 8} ff.) underlying what we have done will still apply in essence to the division quantities
\[\sigma\left(\frac{\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right).\tag{1}\]
On closer inspection, however, things are a little harder here, because \(\sigma(u)\) is multiplied by an exponential quantity when periods are added to \(u\). As a result, when we apply a substitution congruent to the identity modulo \(n\), the division value (1) changes in general by an exponential factor that depends on \(\omega_1\), \(\omega_2\). The quantities (1), then, are certainly not yet algebraic modular forms; but a very simple modification will turn them into such forms.

Take, for example, the particular division quantity \(\sigma\left(\frac{\omega_1}{n}\,\Big|\,\omega_1,\penalty300 \omega_2\right)\) and apply to it the substitution \(S^n\), congruent to 1 modulo \(n\):
\[\omega_1'=\omega_1+n\omega_2,\quad \omega_2'=\omega_2.\]
From I, \Go{en-f-I-156}{p. 156} (8) we have at once:
\[\sigma\left(\frac{\omega_1'}{n}\,\Big|\,\omega_1',\omega_2'\right)=e^{\frac{2\omega_1\eta_2+n\omega_2\eta_2}{2n}+\pi i}\sigma\left(\frac{\omega_1}{n}\,\Big|\,\omega_1,\omega_2\right). \tag{2}\]
Now the exponent on the right is the starting point for the following calculation. The periods \(\eta_1\), \(\eta_2\) are cogredient with \(\omega_1\), \(\omega_2\) (cf. I, \Go{en-f-I-122}{p. 122}), so that
\[\omega_1'\eta_1'-\omega_1\eta_1=n(\omega_1\eta_2+\omega_2\eta_1)+n^2\omega_2\eta_2,\]
and if we apply Legendre's relation (I, \Go{en-f-I-117}{p. 117}) on the right, we get
\[\frac{\omega_1'\eta_1'}{2n^2}-\frac{\omega_1\eta_1}{2n^2}+\frac{(n+1)\pi i}{n}=\frac{2\omega_1\eta_2+n\omega_2\eta_2}{2n}+\pi i.\]
On the right in this last formula stands precisely the exponent of (2), so that formula at once becomes
\[e^{-\frac{\omega_1'\eta_1'}{2n^2}}\sigma\left(\frac{\omega_1'}{n}\,\Big|\,\omega_1',\omega_2'\right)=e^{\frac{(n+1)\pi i}{n}}\cdot e^{-\frac{\omega_1\eta_1}{2n^2}}\sigma\left(\frac{\omega_1}{n}\,\Big|\,\omega_1,\omega_2\right). \tag{3}\]
\NFolio{II}{23}If we accordingly give \(\sigma\left(\frac{\omega_1}{n}\right)\) the additional factor \(e^{-\frac{\omega_1\eta_1}{2n^2}}\) and call \(e^{-\frac{\eta_1\omega_1}{2n^2}}\sigma\left(\frac{\omega_1}{n}\right)\) an \(n\)th division value of \(\sigma\), then the factor that appears under \(S^n\) is independent of \(\omega_1\), \(\omega_2\); it is an \(n\)th or \((2n)\)th root of unity according as \(n\) is odd or even. Now apply an arbitrary modular substitution to the division value we have just found, writing \(\lambda\) and \(\mu\) at once for its first and second coefficients, and finally put in a minus sign (to simplify later formulas). \emph{Then we get the general form of an \(n\)th division value of \(\sigma\):}
\[\sigma_{\lambda,\mu}(\omega_1,\omega_2)=-e^{-\frac{(\lambda\eta_1+\mu\eta_2)(\lambda\omega_1+\mu\omega_2)}{2n^2}}\sigma\left(\frac{\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right). \tag{4}\]

Before we examine these quantities more closely, we must, in preparation for later investigations, connect what we have just done with what we did in I, \Go{en-f-I-158}{p. 158}. Taking into account only the dependence on \(u\), we constructed the quantity
\[c_{\lambda,\mu}\cdot e^{\frac{(\lambda\eta_1+\mu\eta_2)u}{n}}\cdot\sigma\left(u-\frac{\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right), \tag{5}\]
where \(c_{\lambda,\mu}\) was independent of \(u\) but was quite free to depend on the periods. We will now, of course, choose this factor \(c_{\lambda,\mu}\) so that (5) reduces to (4) for \(u=0\); then the function (5), written out in full, is
\[\sigma_{\lambda,\mu}(u\,|\,\omega_1,\omega_2)=e^{\frac{\lambda\eta_1+\mu\eta_2}{n}\left(u-\frac{\lambda\omega_1+\mu\omega_2}{2n}\right)}\sigma\left(u-\frac{\lambda\omega_1+\mu\omega_2}{n}\,\Big|\,\omega_1,\omega_2\right), \tag{6}\]
the very quantity we had already introduced provisionally in I, \Go{en-f-I-159}{p. 159}\Fn{Division values of the \(\sigma\)-function or of the \(\vartheta\)-functions have always been studied in the theory of elliptic functions from more or less fundamental points of view. The normalization adopted in the text, under which the \emph{individual} \(\sigma_{\lambda,\mu}\) appears as an algebraic modular form, was introduced by Klein in the paper we will now have occasion to cite repeatedly: \emph{Über die elliptischen Normalcurven der \(n^{\text{ten}}\) Ordnung und zugehörige Modulfunctionen der \(n^{\text{ten}}\) Stufe} (Abh. der Kgl. Sächs. Ges. d. Wiss. vol. 13 no. 4, 1885). We will use “Normalcurven” as the short title of this paper from now on.}.

For \(n=1\), the only combination that comes into (6) is \(\lambda=\mu=0\), and so we recover the original \(\sigma\)-function. But for higher \(n\), by modifying as indicated the \NFolio{II}{24}quantities \(\sigma\left(u-\frac{\lambda\omega_1+\mu\omega_2}{n}\right)\) that first suggest themselves, we have made their behavior as simple as possible both when periods are added to \(u\) and when modular substitutions are applied, that is, under the ternary operations of the \(\Gamma^{(3)}\) introduced in \Go{en-2-4-1-s1}{§ 1}. We now have to work this out in detail. For the addition of periods to \(u\), the fundamental formula comes without calculation from I, \Go{en-f-I-158}{p. 158} (3), if we take I, \Go{en-f-I-156}{p. 156} (9) into account. It is:
\[\begin{gathered} \sigma_{\lambda,\mu}(u+m_1\omega_1+m_2\omega_2) \\ =(-1)^{m_1m_2+m_1+m_2}\cdot e^{(m_1\eta_1+m_2\eta_2)\left(u+\frac{m_1\omega_1+m_2\omega_2}{2}\right)+\frac{2i\pi}{n}(m_1\mu-m_2\lambda)}\cdot\sigma_{\lambda,\mu}(u). \end{gathered} \tag{7}\]
Modular substitutions require a somewhat fuller investigation, in which we may, incidentally, keep the variable \(u\) for a while longer.

\SecHead{\SecMark{2-4-1-s9}{§ 9. Detailed group-theoretic study of the σ division values}}{§ 9.}{Detailed group-theoretic study of the \(\sigma\) division values.}
To make it clear from the notation itself that a homogeneous modular substitution is congruent to 1 modulo \(n\), we write it as
\[\omega_1'=(an+1)\omega_1+bn\omega_2,\quad \omega_2'=cn\omega_1+(dn+1)\omega_2. \tag{1}\]
Let \(\sigma_{\lambda,\mu}(u)\) go over into \(\sigma_{\lambda,\mu}'(u)\) when (1) is applied. Then (7) in \Go{en-2-4-1-s8}{§ 8} and Legendre's relation give \(\sigma_{\lambda,\mu}'(u)\) after a short calculation in the form
\[\begin{gathered} \sigma_{\lambda,\mu}'(u) \\ =(-1)^{\lambda^2(ab+a+b)+\lambda\mu(ad+bc)+\mu^2(cd+c+d)}e^{\frac{\pi i}{n}(b\lambda^2+(d-a)\lambda\mu-c\mu^2)}\sigma_{\lambda,\mu}(u). \end{gathered} \tag{2}\]
Functions that are reproduced up to multiplicative roots of unity by the substitutions of a \(\Gamma_\mu\) will be called \emph{adjoint to this subgroup \(\Gamma_\mu\)}. In this sense we have the theorem: \emph{The \(\sigma_{\lambda,\mu}(u)\) for degree of division \(n\) are all adjoint to the principal congruence group of level \(n\), or, for short, to level \(n\).}

To see what level the \(\sigma_{\lambda,\mu}(u)\) belong to absolutely, let us first write down the condition that the four numbers \(a\), \(b\), \(c\), \(d\) must in any case satisfy:
\[(ad-bc)n+a+d=0.\tag{3}\]
We must now separate odd \(n\) from even.

In the first case (that is, for odd \(n\)), we infer from (3) the congruences: \NFolio{II}{25}\[ad+bc\equiv a-d,\quad ab+a\equiv cd+d\equiv 0,\quad \Mod{2},\]
which we use to rewrite (2). With the abbreviation \(e^{\frac{2i\pi}{n}}=\varepsilon\), formula (2) becomes
\[\sigma_{\lambda,\mu}'(u)=\varepsilon^{\frac{n-1}{2}(-b\lambda^2+(a-d)\lambda\mu+c\mu^2)}\cdot\sigma_{\lambda,\mu}(u). \tag{4}\]
Now test in turn the three combinations \((\lambda,\mu)=(0,1)\), \((1,0)\), \((1,1)\). We see at once that we must have \(b\equiv c\equiv a-d\equiv 0, \Mod{n}\) if the substitution in question is to carry all the \(\sigma_{\lambda,\mu}(u)\) arising from division by \(n\) into themselves. In view of (3), the last congruence \(a-d\equiv 0, \Mod{n}\) splits into \(a\equiv d\equiv 0, \Mod{n}\), and so we arrive at the result: \emph{For odd \(n\), the substitutions that leave all the \(\sigma_{\lambda,\mu}(u)\) unchanged form the homogeneous principal congruence group \(\Gamma_{2\mu(n^2)}\) of level \(n^2\).}

For even \(n\) we write the root of unity on the right-hand side of (2) as
\[\varepsilon^{\frac{1}{2}\left\{\lambda^2(nab+na+nb+b)+\lambda\mu(n(ad-bc)+d-a)+\mu^2(ncd+nc+nd-c)\right\}}. \tag{5}\]
For this root to be unity itself for every combination \((\lambda,\mu)\), it is necessary and sufficient that
\[\left.\begin{aligned} nab+na+nb+b&\equiv 0, \\ n(ad-bc)+d-a&\equiv 0, \\ ncd+nc+nd-c&\equiv 0, \end{aligned}\right\}\Mod{2n}. \tag{6}\]
With (3), the middle congruence yields \(a\equiv d\equiv 0, \Mod{n}\). The first and third then become \((n+1)b\equiv 0\) and \((n-1)c\equiv 0\), respectively, from which we see at once that \(b\equiv c\equiv 0, \Mod{2n}\). The second congruence (6) now requires in turn \(a\equiv d, \Mod{2n}\), and that takes care of all the conditions. Let us state this result as a theorem: \emph{For even \(n\), the modular substitutions that carry all the \(\sigma_{\lambda,\mu}(u)\) into themselves form the normal homogeneous congruence group \(\Gamma_{\mu(2n^2)}\) that has just the substitutions}
\[\begin{pmatrix} n^2+1, & 0 \\ 0, & n^2+1 \end{pmatrix},\quad \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \Mod{2n^2}\tag{7}\]
\emph{on reduction modulo \(2n^2\).}

As for the subgroup belonging to an \emph{individual} \(\sigma_{\lambda,\mu}(u)\), the general considerations for division values in \Go{en-2-4-1-s3}{§ 3} \Go{en-f-II-8}{p. 8} ff. apply here with only minor changes.

\NFolio{II}{26}First, as in formula (3) \Go{en-f-II-10}{p. 10}, all the \(n^2\) functions \(\sigma_{\lambda,\mu}(u)\) that occur at degree of division \(n\) split into as many separate systems as \(n\) has divisors. For the divisor \(\frac{n}{\tau}\) there are \(\varphi\left(\frac{n}{\tau}\right)\psi\left(\frac{n}{\tau}\right)\) distinct \(\sigma_{\lambda,\mu}(u)\) in all. In particular, the ones belonging to \(n\) itself are the \(\varphi(n)\psi(n)\) quantities \(\sigma_{\lambda,\mu}(u)\) for which the greatest common divisor of \(\lambda\) and \(\mu\) is relatively prime to \(n\).

Further, the \(\varphi(n)\psi(n)\) functions \(\sigma_{\lambda,\mu}\) that properly belong to degree \(n\) are conjugate to one another and fall into \(\psi(n)\) distinct systems of \(\varphi(n)\) each, assigned to certain \(\psi(n)\) conjugate subgroups. These subgroups arise from the normal group \(\Gamma_{2\mu(n^2)}\) or \(\Gamma_{\mu(2n^2)}\) just assigned to all \(n^2\) quantities \(\sigma_{\lambda,\mu}(u)\) by adding a parabolic substitution of amplitude 1 that is well characterized modulo \(n\) in each case. Thus, for the \(\varphi(n)\) quantities \(\sigma_{0,\mu}(u)\), we add the substitution \(S\) to the normal subgroup in question, to generate by composition the group belonging to the \(\sigma_{0,\mu}\).

For more detailed investigations it is important, moreover, that the \(n\)th or \((2n)\)th powers of the \(\sigma_{\lambda,\mu}(u)\) belong absolutely to level \(n\). More precisely, the congruence groups of level \(n\) belonging to these powers of the \(\sigma_{\lambda,\mu}\) are the very same as those that occurred for the division values \(f_{\lambda,\mu}\) at the corresponding point in the first part of the chapter.

Throughout we have taken \(\lambda\), \(\mu\) to be restricted from the outset to a system of \(n^2\) pairs of numbers incongruent modulo \(n\). Even so, we may note the slight change that the \(\sigma_{\lambda,\mu}(u)\) undergo if we increase \(\lambda\) and \(\mu\) by arbitrary integral multiples \(an\) and \(bn\), respectively, of the number \(n\). From Legendre's relation we easily find:
\[\sigma_{\lambda+an,\mu+bn}(u)=(-1)^{a^2+ab+b^2}\cdot e^{-\frac{\pi i}{n}(a\mu-b\lambda)}\sigma_{\lambda,\mu}(u). \tag{8}\]

\SecHead{\SecMark{2-4-1-s10}{§ 10. Function-theoretic study of the division values σλ,μ}}{§ 10.}{Function-theoretic study of the division values \(\sigma_{\lambda,\mu}\).}
We now set \(u=0\) in the functions of the preceding section and so return to the \(\sigma\) division values
\[\sigma_{\lambda,\mu}(\omega_1,\omega_2)=-e^{-\frac{(\lambda\omega_1+\mu\omega_2)(\lambda\eta_1+\mu\eta_2)}{2n^2}}\sigma\left(\frac{\lambda\omega_1+\mu\omega_2}{n}\right).\tag{1}\]
This step calls for one further remark on the group-theoretic account of the preceding section. The \(\sigma\)-function is odd in its first argument \(u\), and for that very reason we have the equation: \NFolio{II}{27}\[\sigma_{-\lambda,-\mu}(\omega_1,\omega_2)=-\sigma_{\lambda,\mu}(\omega_1,\omega_2).\tag{2}\]
Of the \(\varphi(n)\psi(n)\) division values that properly belong to degree of division \(n\), then, one half again differs from the other only in sign (setting aside, as before, the particular case \(n=2\)). Thus we can already get all \(\frac{1}{2}\varphi(n)\psi(n)\) essentially distinct \(\sigma_{\lambda,\mu}\) by restricting \(\lambda\) to the interval
\[0\leqq\lambda\leqq\frac{n}{2}.\tag{3}\]

To see now what is distinctive about our new division values as functions, we go back to I, \Go{en-f-I-161}{p. 161} (4) and draw the following relation from the first of those formulas:
\[-\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}\cdot\sigma_{\lambda,\mu}(\omega_1,\omega_2)=e^{\frac{(\lambda^2\omega+\lambda\mu)i\pi}{n^2}}\vartheta_1\left(\frac{\lambda\omega+\mu}{n}\pi,r\right), \tag{4}\]
which expresses the \(\sigma_{\lambda,\mu}\) in terms of division values of the function \(\vartheta_1\). If we now use the series for \(\vartheta_1\) given in I, \Go{en-f-I-160}{p. 160} (3), a short intermediate calculation gives the very valuable analytic representation
\[\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}\cdot\sigma_{\lambda,\mu}(\omega_1,\omega_2)=i\varepsilon^{\frac{\mu(\lambda+n)}{2n}}\sum_{m=-\infty}^{\infty}(-1)^m\varepsilon^{\mu m}r^{\frac{1}{2}\left(m+\frac{2\lambda+n}{2n}\right)^2}, \tag{5}\]
a series expansion for our division values that converges everywhere inside the \(\omega\) half-plane. At \(\omega=i\infty\), (5) gives us the approximate values
\[\begin{gathered} \sigma_{0,\mu}=-\frac{\omega_2}{\pi}\sin\frac{\mu\pi}{n}, \\ \sigma_{\lambda,\mu}=\frac{\omega_2}{2i\pi}\varepsilon^{\frac{\mu(\lambda-n)}{2n}}r^{\frac{\lambda(\lambda-n)}{2n^2}},\quad \lambda>0, \end{gathered} \tag{6}\]
while by our principle in I, \Go{en-f-I-587}{p. 587} and the relation
\[\sigma_{\lambda,\mu}(\alpha\omega_1+\beta\omega_2,\gamma\omega_1+\delta\omega_2)=\sigma_{\alpha\lambda+\gamma\mu,\beta\lambda+\delta\mu}(\omega_1,\omega_2),\tag{7}\]
the behavior of \(\sigma_{\lambda,\mu}(\omega_1,\omega_2)\) on approaching the point \(\omega=\frac{\alpha}{\gamma}\) agrees with that of \(\sigma_{\alpha\lambda+\gamma\mu,\beta\lambda+\delta\mu}\) on approaching \(\omega=i\infty\). \emph{We have thus recognized the division values \(\sigma_{\lambda,\mu}\) as algebraic modular forms (of dimension one), and so we can apply to them the tools provided by \(\text{I}\).}

Before we do so, we must also mention the product expansion of the \(\sigma_{\lambda,\mu}\), which we can get from I, \Go{en-f-I-159}{p. 159}, formula (1). After a short intermediate calculation we find: \NFolio{II}{28}\[\begin{gathered} \sqrt[12]{\Delta}\cdot\sigma_{\lambda,\mu} \\ =-i\varepsilon^{\frac{\mu(\lambda-n)}{2n}}r^{\frac{\lambda(\lambda-n)}{2n^2}+\frac{1}{12}}\prod_{m=0}^{\infty}\left(1-\varepsilon^\mu r^{m+\frac{\lambda}{n}}\right)\prod_{m=1}^{\infty}\left(1-\varepsilon^{-\mu}r^{m-\frac{\lambda}{n}}\right), \end{gathered} \tag{8}\]
and from this representation the important theorem follows at once: \emph{Like the \(\wp_{\lambda,\mu}'\), the division values \(\sigma_{\lambda,\mu}\) are everywhere finite and nonzero inside the \(\omega\) half-plane.}

There is a fundamental difference between the two representations (5) and (8) of the \(\sigma_{\lambda,\mu}\) that we must not pass over. In both, \(\sigma_{\lambda,\mu}\) is multiplied by a quantity that makes the product depend on \(\omega\) alone. But the additional factor in (5) is quite different in kind from the one in (8). Of the roots of \(\Delta\), according to I, \Go{en-f-I-623}{p. 623}, only \(\sqrt[12]{\Delta}\) is a single-valued modular form (as, of course, are its integral powers). Thus \(\sqrt[8]{\Delta}\cdot\sigma_{\lambda,\mu}\) is not a single-valued modular form at all, and it is only by multiplying it by \(\sqrt{\frac{\omega_2}{2\pi}}\) that we can again make it a single-valued function of \(\omega\). Though the resulting product no longer has the straightforward behavior of a modular form\Fn{We refer here to the group-theoretic discussion of this subject in the second part of the next chapter; cf. also the remarks on the subject at the beginning of the third chapter of the next part (\Go{en-2-4-1-s1}{§ 1} there).}, the \(\vartheta_1\) series still gives us an extremely useful series expansion for it, as you can see, for example, by comparing formula (5) with the expansions given above (\Go{en-f-II-12}{p. 12}) for the \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\). \emph{Unlike the series \((5)\), the product expansion \((8)\) gives us a single-valued algebraic modular function \(\sqrt[12]{\Delta}\cdot\sigma_{\lambda,\mu}\) directly;} it is adjoint to level \(n\) and has the useful property that its zeros and points of discontinuity lie only at the cusps of the polygon.

What remains to be said in general about the function-theoretic character of the \(\sigma_{\lambda,\mu}\) is easily settled. For odd \(n\), the \(n\)th powers of the \(\varphi\psi\) functions \(\sigma_{\lambda,\mu}\) that properly belong to degree of division \(n\) are the roots of an irreducible equation of degree \(\varphi\psi\) in which all odd powers of the unknown drop out. The coefficients of this \emph{special division equation for division of the \(\sigma\)-function by \(n\)} are rational in \(g_2\), \(g_3\) and are easily seen to have the form \(\Delta^\nu\cdot G(g_2,g_3)\). But since the series expansions for \(\sigma_{\lambda,\mu}\) show initial terms with negative exponents of \(r\), \(\nu\) will in \NFolio{II}{29}general be a negative integer, \emph{and so, unlike the \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\), the \(\sigma\) division values are by no means integral algebraic modular forms}\Fn{It should be stressed, by contrast, that the modular functions \(\sqrt[12]{\Delta}\cdot\sigma_{\lambda,\mu}\) given in (8) are \emph{integral} algebraic functions of \(J\).}. For even \(n\), corresponding theorems hold with minor changes: the \(n\)th powers of the \(\sigma_{\lambda,\mu}\) are now replaced by the \((2n)\)th powers, while the degree of the irreducible division equation drops to \(\frac{1}{2}\varphi\psi\) (again excepting the particular case \(n=2\)). Thus we see that the division equation has exactly the same outward form for even and odd \(n\).

\SecHead{\SecMark{2-4-1-s11}{§ 11. Special study of the σλ,μ for n=2 and 3}}{§ 11.}{Special study of the \(\sigma_{\lambda,\mu}\) for \(n=2\) and 3.}
Now that the \(\sigma\) division values have fitted readily into the scheme of the general theory of modular functions, we will touch briefly on how far they give us useful tools for dealing with our fundamental function-theoretic problem. We begin as we did for the \(\wp_{\lambda,\mu}\): at the lowest levels \(n\), we compare the simplest moduli we know from I with the \(\sigma_{\lambda,\mu}\).

For \(n=2\) we have the three division values \(\sigma_{01}\), \(\sigma_{10}\), \(\sigma_{11}\), whose fourth powers belong to level two. We bring in the modular forms of level two and dimension four \(\lambda_3\), \(\lambda_4\), defined in I, \Go{en-f-I-628}{p. 628} (1), and consider in particular the product \(\sigma_{01}^4\lambda_4^{-1}\), which is a modular function of level two invariant under the operation \(S\). We can already study it on the second division polygon\Fn{In a note to \Go{en-2-4-1-s7}{§ 7} (\Go{en-f-II-20}{p. 20}) we already called the \(n\)th part of the whole polygon of level \(n\) that falls in the fundamental domain of the operation \(S\) the \(n\)th division polygon.}, which has two cusps \(\omega=0\), \(i\infty\). Now \(\sigma_{01}^4\lambda_4^{-1}\) either is identically a constant or takes the values 0 and \(\infty\) at the two cusps in question. Of these two possibilities, however, it is the first that occurs, since we find \(-8\) as the approximate value of \(\sigma_{01}^4\lambda_4^{-1}\) at \(\omega=i\infty\). We therefore have the relation \(\sigma_{01}^4=-8\lambda_4\). Applying \(T\) to this relation and then \(S\) to the resulting formula, we get the following expressions for all three division values:
\[\sigma_{01}^4=-8\lambda_4,\quad \sigma_{10}^4=8\lambda_3,\quad \sigma_{11}^4=-8(\lambda_3-\lambda_4). \tag{1}\]
The relations
\[\sigma_{01}^4+\sigma_{10}^4+\sigma_{11}^4=0, \tag{2}\]
\[\lambda(\omega)=-\left(\frac{\sigma_{10}}{\sigma_{01}}\right)^4,\quad 1-\lambda(\omega)=-\left(\frac{\sigma_{11}}{\sigma_{01}}\right)^4 \tag{3}\]
follow at once from (1). \NFolio{II}{30}In view of (7) \Go{en-2-4-1-s9}{§ 9}, we find immediate confirmation of the theorem stated in I, \Go{en-f-I-678}{p. 678}, that \(\sqrt[4]{\lambda}\), \(\sqrt[4]{1-\lambda}\) form the system of moduli of a normal \(\Gamma_{96}\) of level eight, and we can now read (2) directly as the equation, written in homogeneous form, of the normal curve \(C_4\) of \(\Gamma_{96}\) already mentioned l. c.

We have, in fact, already considered the second division values \(\sigma_{\lambda,\mu}\) in I, \Go{en-f-I-161}{p. 161}. From formulas (4) there we take the following relations with the values at zero of the three even \(\vartheta\)-functions:
\[\sigma_{01}=\frac{-\vartheta_2}{\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}},\quad \sigma_{10}=\frac{-i\vartheta_0}{\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}},\quad \sigma_{11}=\frac{-\frac{1+i}{\sqrt{2}}\vartheta_3}{\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}}. \tag{4}\]
If, on the other hand, we use I, \Go{en-f-I-665}{p. 665} (3) to introduce the moduli \(k\), \(k'\) of the traditional theory of elliptic functions in place of \(\lambda\), (2) and (3) turn into the very familiar formulas
\[\begin{gathered} \vartheta_0^4+\vartheta_2^4=\vartheta_3^4, \\ k^2=\frac{\vartheta_2^4}{\vartheta_3^4},\quad k'^2=\frac{\vartheta_0^4}{\vartheta_3^4}. \end{gathered} \tag{5}\]

Let us also settle \(n=3\) at once, where there are four essentially distinct division values. Using the system of moduli given in I, \Go{en-f-I-630}{p. 630} (5), we consider \((\sigma_{01}\xi_4)^3\) on the third division polygon, where we set \((\sigma_{01}\xi_4)^3=a(\xi^3-1)^\nu\) in the usual way. Evaluating at \(\omega=i\infty\) gives \(a=-3\sqrt{3}\), \(\nu=-1\), and from there, by repeatedly applying the homogeneous operations \(T\) and \(S\), we get the four expressions we wanted:
\[\begin{gathered} \sigma_{10}^3=\frac{\xi_3-\xi_4}{-i\sqrt[3]{\Delta}},\quad \sigma_{11}^3=\frac{\varrho^2\xi_3-\xi_4}{-i\sqrt[3]{\Delta}},\quad \sigma_{12}^3=\frac{\varrho\xi_3-\xi_4}{-i\sqrt[3]{\Delta}}, \\ \sigma_{01}^3=-\frac{\xi_4\sqrt{3}}{\sqrt[3]{\Delta}}. \end{gathered} \tag{6}\]
Dividing the first three of these formulas by the fourth gives the following remarkable expressions for the Hauptmodul \(\xi\) in terms of the third division values\Fn{Mr. Bianchi was the first to derive these formulas, by another route; see his paper: \emph{Über die Normalformen dritter und fünfter Stufe des elliptischen Integrals erster Gattung}, Math. Ann. vol. 17 (1880).}:
\[\xi-1=i\sqrt{3}\left(\frac{\sigma_{10}}{\sigma_{01}}\right)^3,\quad \varrho^2\xi-1=i\sqrt{3}\left(\frac{\sigma_{11}}{\sigma_{01}}\right)^3,\quad \varrho\xi-1=i\sqrt{3}\left(\frac{\sigma_{12}}{\sigma_{01}}\right)^3. \tag{7}\]
\NFolio{II}{31}In (7), in turn, we find confirmation of the theorem stated in I, \Go{en-f-I-678}{p. 678}, that \(\sqrt[3]{\xi-1}\), \(\sqrt[3]{\xi-\varrho}\), \(\sqrt[3]{\xi-\varrho^2}\) are congruence moduli of level nine and form a full system of moduli for the corresponding principal congruence group. — What we have found, then, is \emph{that for \(n=2\) and \(3\) the \(\sigma_{\lambda,\mu}\) do indeed give the simplest moduli of their levels directly.}

\SecHead{\SecMark{2-4-1-s12}{§ 12. Special considerations on the σλ,μ for n=5 and 7. Generalization}}{§ 12.}{Special considerations on the \(\sigma_{\lambda,\mu}\) for \(n=5\) and 7. Generalization.}
For \(n=5\) we could again use a suitable additional factor to normalize a single \(\sigma_{\lambda,\mu}\) as a modular function of level five and then express this function as a rational function of \(\zeta\). But if we do this, we find that a single \(\sigma_{\lambda,\mu}\) now behaves nowhere near as simply as for \(n=2\) and \(n=3\). What is characteristic, rather, is that we recover the simplest moduli of level five known to us from I only by putting the \(\sigma_{\lambda,\mu}\) together into products of a remarkable form\Fn{This again agrees with the approach of Mr. Kiepert in the paper cited on \Go{en-f-II-9}{p. 9} and in other investigations by the same author; we shall return to them in more detail later.}.

Our moduli \(\zeta_\alpha\), \(\mathsf{A}_\gamma\) of level five behaved particularly simply under the special parabolic substitution \(S\). To start, then, with products of \(\sigma\) division values that have the same property, let us first form, for example, the expression
\[\sigma_{10}\sigma_{11}\sigma_{12}\sigma_{13}\sigma_{14}. \tag{1}\]
At \(\omega=i\infty\) it becomes \(-i\varepsilon\left(\frac{\omega_2}{2\pi}\right)^5r^{-\frac{2}{5}}\), as follows easily from (6) \Go{en-f-II-27}{p. 27}. If we therefore multiply (1) by the modular form \(\zeta_4\) defined in I, \Go{en-f-I-631}{p. 631} (9), which becomes \(\left(\frac{2\pi}{\omega_2}\right)^5r^{\frac{2}{5}}\) at \(\omega=i\infty\) and has dimension \((-5)\), we get a modular function adjoint to level five that satisfies the condition
\[\lim_{\omega=i\infty}(\sigma_{10}\sigma_{11}\sigma_{12}\sigma_{13}\sigma_{14}\cdot\zeta_4)=-i\varepsilon.\tag{2}\]
A wholly analogous argument gives
\[\lim_{\omega=i\infty}(\sigma_{20}\sigma_{21}\sigma_{22}\sigma_{23}\sigma_{24}\cdot\zeta_3)=-i\varepsilon^2, \tag{3}\]
a formula that, incidentally, we can also derive from (2) by applying a modular substitution congruent modulo 5 to \(\begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix}\).

\NFolio{II}{32}The fifth powers of the modular functions considered in (2) and (3) certainly belong to level five. By (2) and (3) they are also unchanged by the substitution \(S\), so we can already study them completely on the fifth division polygon (cf. \Go{en-fig-1-083}{Fig. 83} I, \Go{en-f-I-355}{p. 355}). This polygon \(F_{12}\) (taken as closed) has four points \(c\) coming from the cusps \(\omega=i\infty\), 0, \(\frac{2}{5}\), \(\frac{1}{2}\), and only at these four points \(c\) can our functions have zeros or points of discontinuity. But at the first point \(c(i\infty)\) both remain finite and nonzero by (2) and (3), and the same holds at the third point \(c(\frac{2}{5})\), since by I, \Go{en-f-I-587}{p. 587} one of our functions behaves there exactly as the other does at \(c(i\infty)\). Now notice that \(\sigma_{\lambda,\mu}\) at \(\omega=0\) behaves like \(\sigma_{\mu,-\lambda}\) at \(\omega=i\infty\), and that whether a \(\sigma_{\lambda,\mu}\) vanishes or becomes infinite is determined entirely by the first subscript. The quotient of our two functions (2), (3) will therefore remain finite at \(c(0)\), and the same holds again at \(c(\frac{1}{2})\), since passing from one point to the other again merely permutes the two functions, apart from constant factors. Suppose now that our two functions vanished to the same order at \(c(0)\). Then the same would have to happen at \(c(\frac{1}{2})\), so the functions would have zeros on the division polygon but no point of discontinuity. Since for the same reason they cannot be \(\infty\) at \(c(0)\), all that remains is for them to be constants, and so (2) and (3) give:
\[\prod_{\mu=0}^{4}\sigma_{1,\mu}=-i\varepsilon\zeta_4^{-1},\quad \prod_{\mu=0}^{4}\sigma_{2,\mu}=-i\varepsilon^2\zeta_3^{-1}, \tag{4}\]
confirming the remark we made at the start of the section.

In this way we get the following expression for the Hauptmodul \(\zeta\) in terms of the \(\sigma_{\lambda,\mu}\)\Fn{Mr. Bianchi, l. c., derived this formula too by a different route.}:
\[\zeta=\varepsilon\prod_{\mu=0}^{4}\left(\frac{\sigma_{1,\mu}}{\sigma_{2,\mu}}\right). \tag{5}\]

To derive a few related equations, we start from the fact that the product of all twelve distinct fifth division values \(\sigma_{\lambda,\mu}\) must clearly agree with \(\Delta^{-1}\) up to a factor. In fact, the usual approximate calculation at \(\omega=i\infty\) gives the relation: \NFolio{II}{33}\[\varepsilon^2\prod_{\lambda,\mu}\sigma_{\lambda,\mu}=\frac{-\sqrt{5}}{\Delta}. \tag{6}\]
If we separate out the two products (4) here and replace them by their values given in (4), we get
\[\sigma_{01}\sigma_{02}=\frac{\zeta_3\zeta_4\sqrt{5}}{\Delta}=\zeta_1\zeta_2\sqrt{5},\]
and from this, with the notation of I, \Go{en-f-I-643}{p. 643}, we find
\[\sigma_{01}\sigma_{02}=-\mathsf{A}_0\sqrt{5}. \tag{7}\]

After the detailed proof of these formulas for \(n=5\), we can be much briefer in the remaining case \(n=7\). Following an entirely analogous line of thought here, we form the four products
\[\sigma_{01}\sigma_{02}\sigma_{03},\quad \prod_{\mu=0}^{6}\sigma_{\alpha,\mu},\quad (\alpha=1,2,4),\]
and consider the last three first. Each has dimension 7, and since the \(z_\alpha\) and \(\mathsf{A}_\gamma\) for \(n=7\) (cf. I, \Go{en-f-I-692}{p. 692} ff.) have dimensions \(-2\) and \(+3\), respectively, the three quantities
\[\Delta\mathsf{A}_0z_{\alpha^2}^{-1}\cdot\prod_{\mu=0}^{6}\sigma_{\alpha,\mu}\tag{8}\]
are modular functions adjoint to level seven. A simple calculation shows that they satisfy the condition
\[\lim_{\omega=i\infty}\left(\Delta\mathsf{A}_0z_{\alpha^2}^{-1}\cdot\prod_{\mu=0}^{6}\sigma_{\alpha,\mu}\right)=-i\varepsilon^{-2\alpha}; \tag{9}\]
therefore they are invariant under \(S\) and can already be studied completely on the seventh division polygon, one half of which is shown in \Go{en-fig-1-088}{Figure 88} I, \Go{en-f-I-373}{p. 373}. Here the argument follows down to the last detail the one we have just made for \(n=5\), and at the end we find again that the three functions (8) must be constants. Their values follow from (9), so we get the following relation of the seventh division values \(\sigma_{\lambda,\mu}\) to the system of moduli \(z_\alpha\) of level seven:
\[i\varepsilon^{2\alpha}\cdot\Delta\mathsf{A}_0\prod_{\mu=0}^{6}\sigma_{\alpha,\mu}=z_{\alpha^2}(\omega_1,\omega_2). \tag{10}\]

The product of all 24 distinct \(\sigma_{\lambda,\mu}\) will be proportional to \(\Delta^{-2}\), and the exact relation is: \NFolio{II}{34}\[\sigma_{01}\sigma_{02}\sigma_{04}\prod_\alpha\prod_\mu\sigma_{\alpha,\mu}=\frac{i\sqrt{7}}{\Delta^2}. \tag{11}\]
With (10) and I, \Go{en-f-I-720}{p. 720} (2), it follows that
\[\sigma_{01}\sigma_{02}\sigma_{04}=-\mathsf{A}_0\sqrt{7}, \tag{12}\]
exactly as in formula (7) just encountered for \(n=5\). Conversely, we can now replace (10) by
\[\varepsilon^{2\alpha}\cdot\sigma_{01}\sigma_{02}\sigma_{04}\prod_{\mu=0}^{6}\sigma_{\alpha,\mu}=i\sqrt{7}\Delta^{-1}\cdot z_{\alpha^2}(\omega_1,\omega_2), \tag{13}\]
and these formulas are all the more remarkable because their counterparts for \(n=5\), which are easy to calculate,
\[\begin{aligned} \varepsilon^4\sigma_{01}\sigma_{02}\prod_{\mu=0}^{4}\sigma_{1,\mu}&=-i\sqrt{5}\Delta^{-1}\zeta_3(\omega_1,\omega_2), \\ \varepsilon^3\sigma_{01}\sigma_{02}\prod_{\mu=0}^{4}\sigma_{2,\mu}&=-i\sqrt{5}\Delta^{-1}\zeta_4(\omega_1,\omega_2),\end{aligned} \tag{14}\]
are evidently built on the same pattern down to the last detail.

This evident analogy between \(n=5\) and \(n=7\) suggests that we try, for example for arbitrary primes \(n\), to connect similar results with the \(\frac{n^2-1}{2}\) quantities \(\sigma_{\lambda,\mu}\) that then occur. We could at once write down, by analogy with (13) and (14), a system of \(\frac{n-1}{2}\) moduli \(z_\alpha\) of level \(n\), and, by analogy with (7) and (12), a single quantity of level \(n\), \(\mathsf{A}_0\). Nor would it be hard to give a group-theoretic account of these modular forms on the basis of the relevant discussion in I, \Go{en-f-I-419}{p. 419} ff. And in fact the modular forms put together in this way from the \(\sigma_{\lambda,\mu}\) are among the simplest and most useful that we can lay hold of anywhere in our function-theoretic investigations. The trouble is that for general \(n\), this approach, which proceeds for the most part simply by seeking the zeros and points of infinity of the functions, leaves us largely in the dark about the most important properties of those quantities and their relation to other, equally remarkable functions of level \(n\). As we break off our discussion of the \(\sigma_{\lambda,\mu}\) here (and with it the whole discussion of division values), let us note \NFolio{II}{35}in advance that we will meet those moduli \(z_\alpha\) and \(\mathsf{A}_0\) again in the next part, where we will have substantially new tools at hand for studying them\Fn{One final remark, incidentally: the \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) can also be expressed simply in terms of the \(\sigma_{\lambda,\mu}\); cf. Klein, “Normalcurven,” p. 15, or the relevant formulas in the second chapter of the next part.}.

\ShortRule
After completing our study of special division of level one, we could now go on to describe division of higher levels, beginning with level two. We would then have to deal with the division values of the three functions sin am, cos am, \(\Delta\) am and would clearly have to compare the \(\sigma\) or \(\vartheta_1\) division values with the division values of the three even \(\sigma\)- or \(\vartheta\)-functions. It would not be difficult to give a systematic account of the properties of these quantities on the basis of the theory we outlined in vol. I, but this has not yet been done. As we leave such an account aside here, let us add that these very quantities arising from level two are dealt with at length not only in the older literature but also in the more recent work of Kronecker (Berliner Berichte of 1886) and Weber l. c.

\clearpage
\UnitStart{2-4-2}{3}{IV, 2. The transformation of order n at level one and the transformation equations at level one}{4}
\NFolio{II}{36}\ChapNo{Chapter 2.}\ChapTitle{The transformation of order \(n\) at level one and the transformation equations at level one\Fn{The second chapter is based on the work of Mr. Klein that we have already mentioned several times, \emph{Über die Transformation der elliptischen Functionen und die Auflösung der Gleichungen fünften Grades}, Math. Ann. vol. 14 (1878). Of the more recent works, we are concerned in particular with the substantial paper by Mr. Kiepert, \emph{Über die Transformation der elliptischen Functionen bei zusammengesetztem Transformationsgrade}, Math. Ann. vol. 32 (1887), followed by a further paper by the same author, \emph{Über gewisse Vereinfachungen der Transformationsgleichungen in der Theorie der elliptischen Functionen}, Math. Ann. vol. 37 (1890).}.}
Alongside division of degree \(n\), what is known as the transformation of order \(n\) has long played an important and wide-ranging part in the theory of elliptic functions. As we have already suggested, it too gives us a way to construct modular functions of higher level from those of lower levels. For the time being, however, we shall go no further into the consequences this has for our later purposes; \emph{our first concern, rather, will be to set out the essentials of the traditional theory of transformation with the tools vol. I has given us.} We shall follow exactly the same line of thought as in the preceding chapter: the transformation of order \(n\) can be applied to quantities of level one, and it can also be applied to quantities of higher level; the present chapter is devoted exclusively to the former\Fn{In putting off the study of the higher levels, we shall also have to wait until later to refer to the older works on the theory of transformation, since they all take as their starting point the modulus of Legendre's integral or the congruence moduli obtained from it by extracting roots.}. In detail, too, we shall proceed as before: we shall study the transformation of order \(n\) first from the group-theoretic and then from the function-theoretic point of view, and finally \NFolio{II}{37}take up some particular questions, often with the aim of giving the reader some initial bearings in the extensive field before us.

\SecHead{\SecMark{2-4-2-s1}{§ 1. First introduction of the transformation of order n at level one and its group-theoretic study. The function-theoretic representatives}}{§ 1.}{First introduction of the transformation of order \(n\) at level one and its group-theoretic study. The function-theoretic representatives.}
Let \(F(\omega_1,\omega_2)\) be an arbitrary modular form of level one (or a doubly periodic function of level one, to which the group-theoretic considerations we are about to go through apply just as well as to modular forms). Alongside the quantity \(F(\omega_1,\omega_2)\) put the following new function of the two variables \(\omega_1\), \(\omega_2\):
\[F'(\omega_1,\omega_2)=F\left(\omega_1,\frac{\omega_2}{n}\right)\tag{1}\]
and call the passage from \(F\) to \(F'\) a \emph{transformation of order \(n\) at level one}\Fn{Cf. the preliminary remarks in formula (2) \Go{en-f-II-7}{p. 7}.}. This last qualification, however, does not concern the definition of the transformation of order \(n\) (which we shall choose in exactly the same way later for moduli of higher level). It refers, rather, to the theory of this transformation of order \(n\) that we are about to work out. For functions or forms of level one it has a character of its own, and here again it takes its simplest shape in comparison with the higher levels.

We first take a closer look at the transformed modulus of level one \(F\left(\omega_1,\frac{\omega_2}{n}\right)\) from the \emph{group-theoretic} point of view. To do this, we apply an arbitrary modular substitution to \(\omega_1\) and \(\omega_2\) and ask whether we can find a subgroup to which \(F\left(\omega_1,\frac{\omega_2}{n}\right)\) belongs as a modular form. Its substitutions would therefore have to satisfy the condition
\[F\left(\alpha\omega_1+\beta\omega_2,\frac{\gamma\omega_1+\delta\omega_2}{n}\right)=F\left(\omega_1,\frac{\omega_2}{n}\right),\]
which we immediately rewrite in the more convenient form
\[F\left(\alpha\omega_1+n\beta\cdot\frac{\omega_2}{n},\frac{\gamma}{n}\cdot\omega_1+\delta\cdot\frac{\omega_2}{n}\right)=F\left(\omega_1,\frac{\omega_2}{n}\right). \tag{2}\]
Here we have obviously applied the linear substitution with the four coefficients \(\alpha\), \(n\beta\), \(\frac{1}{n}\gamma\), \(\delta\) to the arguments \(\omega_1\), \(\frac{\omega_2}{n}\). If we also make the assumption we need for the general case, \NFolio{II}{38}that \(F(\omega_1,\omega_2)\) remains unchanged under no linear substitutions except those of the modular group, the necessary and sufficient condition for (2) to hold is the following:
\[\gamma\equiv 0, \Mod{n}. \tag{3}\]
\emph{A transformed modulus \((1)\) is therefore an (algebraic) modular form of level \(n\); more precisely, it remains unchanged under all the substitutions characterized by \((3)\), which by \(\text{I}\), p. \(461\), form a homogeneous congruence group \(\Gamma_{\psi(n)}\) of index \(\psi(n)\).} This \(\Gamma_{\psi(n)}\) obviously also contains the homogeneous operation \(T^2\). When we pass to inhomogeneous substitutions, \(\Gamma_{\psi(n)}\) accordingly keeps its index \(\psi(n)\) and goes straight over into the group mentioned in I, \Go{en-f-I-461}{p. 461}, of substitutions
\[v(\omega)\equiv\frac{\alpha\omega+\beta}{\alpha^{-1}}, \Mod{n}.\tag{4}\]
This is why our argument applies without any change to modular \emph{functions} of level one: that is simply the special case in which the dimension of \(F(\omega_1,\omega_2)\) is zero. That the transformed quantities (1) really are \emph{algebraic} modular forms (as we have already suggested) will be plain at once from figures we shall discuss later.

By what we have found, \(F\left(\omega_1,\frac{\omega_2}{n}\right)\) is one of \(\psi(n)\) conjugate modular forms:
\[F^{(\nu)}(\omega_1,\omega_2)=F\left(\alpha_\nu\omega_1+\beta_\nu\omega_2,\frac{\gamma_\nu\omega_1+\delta_\nu\omega_2}{n}\right). \tag{5}\]
We can obviously construct them by letting \(\begin{pmatrix} \alpha_\nu, & \beta_\nu \\ \gamma_\nu, & \delta_\nu \end{pmatrix}\) run through a system of representatives for \(\Gamma_{\psi(n)}\), the group of operations (4). \emph{These \(\psi(n)\) quantities \(F'\), \(F''\), \(\ldots\), \(F^{(\psi)}\) then belong to the \(\psi(n)\) conjugate congruence groups \(\Gamma_{\psi(n)}\).}

To do fuller justice to the situation we have just described, let us give the transformation of order \(n\) a slightly more general meaning from the outset, \emph{by counting every form of the kind}
\[F\left(\alpha\omega_1+\beta\omega_2,\frac{\gamma\omega_1+\delta\omega_2}{n}\right)\tag{6}\]
\emph{as a transformed modulus \(F\).} All these moduli (6), corresponding to the infinitely many modular substitutions, will then obviously fall into \(\psi(n)\) classes, with all the forms in any one class identical as functions of \(\omega_1\), \(\omega_2\). A single form from each class can therefore represent it, and for the representative of the \(\nu\)th class we may take the form \(F^{(\nu)}\) given in (5).

\NFolio{II}{39}To make our discussion easier, we gave it a concrete basis from the outset by starting with the form \(F\). Nothing prevents us from dispensing with this assumption. \emph{Clearly, we then call the passage from \(\omega_1\), \(\omega_2\) to}
\[\omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\frac{\gamma\omega_1+\delta\omega_2}{n}\tag{7}\]
\emph{a transformation of order \(n\), and we always put pairs \(\omega_1'\), \(\omega_2'\) that are equivalent with respect to the modular group in the same class. This gives just \(\psi(n)\) different classes, and for their representatives we can take the \(\psi(n)\) pairs:}
\[\omega_1^{(\nu)}=\alpha_\nu\omega_1+\beta_\nu\omega_2,\quad \omega_2^{(\nu)}=\frac{\gamma_\nu\omega_1+\delta_\nu\omega_2}{n}.\tag{8}\]

When \(n=q\) is prime, we can write down the \(\psi(n)=q+1\) representatives without difficulty. Here, with the notation suitably adapted to this case, the representatives for \(\Gamma_{q+1}\), the group of operations (4), are
\[V_\infty(\omega)=\omega,\quad V_\nu(\omega)=\frac{-1}{\omega+\nu},\quad (\nu=0,1,\ldots,q-1),\]
as calculation readily confirms. The \((q+1)\) representatives (8) are therefore
\[\omega_1^{(\infty)}=\omega_1,\quad \omega_2^{(\infty)}=\frac{\omega_2}{q};\quad \omega_1^{(\nu)}=-\omega_2,\quad \omega_2^{(\nu)}=\frac{\omega_1+\nu\omega_2}{q}, \tag{9}\]
and on this basis the \((q+1)\) conjugate moduli (5) in this case are
\[F^{(\infty)}=F\left(\omega_1,\frac{\omega_2}{q}\right),\quad F^{(\nu)}=F\left(-\omega_2,\frac{\omega_1+\nu\omega_2}{q}\right).\FnM\tag{10}\]\FnT{Cf. Klein l. c. p. 130.}

Finally, we still have to say briefly how the \(\psi(n)\) subgroups \(\Gamma_{\psi(n)}\) stand in relation to some other congruence groups of level \(n\). First of all, let us consider the normal congruence group of level \(n\) that is the common part of all the \(\Gamma_{\psi(n)}\). Transform \(\Gamma_{\psi(n)}\), the group of operations (4), by \(T\); the resulting conjugate \(\Gamma_{\psi(n)}'\) is defined by \(\beta\equiv 0\). The operations of the subgroup we are looking for therefore satisfy the condition \(\beta\equiv\gamma\equiv 0, \Mod{n}\). But whenever \(\alpha\) and \(\delta\) differ modulo \(n\) in such a substitution, \(S\) transforms it into a substitution with \(\beta\gtrless 0, \Mod{n}\). Only when we get down to the substitutions \NFolio{II}{40}\[v(\omega)\equiv\frac{\alpha\omega}{\alpha}, \Mod{n}\tag{11}\]
do we have a normal subgroup, and we see at once that it is the one we are looking for. The number of incongruent substitutions (11) is now obviously (assuming \(n>2\)\Fn{For \(n=2\) we see at once that the principal congruence group is the normal subgroup we are looking for.}) half the number of incongruent solutions of the congruence \(x^2\equiv 1, \Mod{n}\). This latter number is worked out in elementary number theory\Fn{Cf. Dirichlet-Dedekind, Zahlentheorie p. 87 of the third edition.}. \emph{We thus find that the index of the normal subgroup common to the \(\Gamma_{\psi(n)}\) is}
\[\frac{n\varphi(n)\psi(n)}{2^{\varkappa+\sigma}}=\frac{\mu(n)}{2^{\varkappa+\sigma-1}}, \tag{12}\]
\emph{where \(\varkappa\) is the number of distinct odd primes dividing \(n\), and \(\sigma\) is \(2\), \(1\), or \(0\) according as \(n\) is divisible by \(8\), is four times an odd number, or is neither.}

Finally, consider the relation between the \(\psi(n)\) groups \(\Gamma_{\psi(n)}\) and the \(\psi(n)\) groups \(\Gamma_{\varphi(n)\psi(n)}\) that arise for the division values. These two families of \(\psi(n)\) groups correspond to each other, each \(\Gamma_{\varphi\psi}\) being contained in a particular \(\Gamma_\psi\) as a subgroup of index \(\varphi(n)\). Forming symmetric functions of the \(\varphi(n)\) division values belonging to a given \(\Gamma_{\varphi\psi}\) thus appears in a new light: it is obviously through processes of this kind that we should look for the passage from the division values to the transformed moduli for the same \(n\)\Fn{Cf. again the papers of Mr. Kiepert, for example the first of his papers cited at the beginning of this chapter.}.

\SecHead{\SecMark{2-4-2-s2}{§ 2. The transformation polygon of order n}}{§ 2.}{The transformation polygon of order \(n\).}
Just as in the preceding chapter we called the polygon of \(\Gamma_{\frac{1}{2}\varphi\psi}\), the group of inhomogeneous substitutions \(\omega'\equiv\omega+\beta, \Mod{n}\), the \(n\)th division polygon, let us now call the polygon of the particular \(\Gamma_{\psi(n)}\) of the substitutions
\[v(\omega)\equiv\frac{\alpha\omega+\beta}{\alpha^{-1}}, \Mod{n}\tag{1}\]
the \emph{transformation polygon of order \(n\), \(F_{\psi(n)}\), or simply the \(n\)th transformation polygon.} Given the way we chose \(\Gamma_\psi\) among the \(\psi\) conjugate groups, this polygon consists of \(\psi(n)\) double triangles that can obviously all be arranged between the two vertical lines of the modular tessellation at \(\omega=\pm\frac{1}{2}\). \NFolio{II}{41}The division polygon \(F_{\frac{1}{2}\varphi\psi}\) can be built up from \(\frac{1}{2}\varphi\) transformation polygons \(F_\psi\). This will give a \emph{regular} division of the closed surface \(F_{\frac{1}{2}\varphi\psi}\) into \(\frac{1}{2}\varphi\) regions \(F_{\psi(n)}\), since \(\Gamma_{\frac{1}{2}\varphi\psi}\) is normal in \(\Gamma_\psi\). The corresponding finite \(G_{\frac{1}{2}\varphi}\) of transformations of \(F_{\frac{1}{2}\varphi\psi}\) into itself is then cyclic if and only if, for the \(n\) in question, there are numbers belonging to the exponent \(\frac{1}{2}\varphi(n)\), as we can readily check from our earlier work.

For \(n=2\) the transformation and division polygons coincide. The same is true for the other \(n\) for which \(\varphi(n)=2\), that is, for \(n=3\), 4, 6. For \(n=3\), 4 we get the figures in question simply by cutting a suitable third or quarter, respectively, out of the corresponding full polygons (\Go{en-fig-1-081}{Fig. 81}, 82, I, \Go{en-f-I-354}{p. 354}). For \(n=6\) we get \(F_{\frac{1}{2}\varphi\psi}=F_\psi\) directly by doubling \Go{en-fig-1-085}{Fig. 85}, I, \Go{en-f-I-367}{p. 367}. For the polygon \(F_{\psi(5)}\) see \Go{en-fig-1-096}{Fig. 96}, I, \Go{en-f-I-635}{p. 635}, and for \(F_{\psi(7)}\) see \Go{en-fig-1-104}{Fig. 104}, I, \Go{en-f-I-742}{p. 742}. In these last two cases, \(q=5\), 7, it is easy, using the corresponding figures in I, to put together the division polygons out of two or three polygons \(F_\psi\), respectively. From \(F_{\psi(5)}\) and \(F_{\psi(7)}\) it is also very easy to see the shape of \(F_\psi\) for an arbitrary prime \(n=q\): it is obviously most convenient in this case to put \(F_{q+1}\) together from the \((q+1)\) double triangles
\[1,\quad T,\quad TS^{\pm 1},\quad TS^{\pm 2},\quad \ldots,\quad TS^{\pm\frac{q-1}{2}},\tag{2}\]
whose free boundary curves must of course then be matched up properly. The operation \(T\) takes this polygon \(F_\psi\) into the polygon \(F_\psi'\) of the triangles
\[T,\quad 1,\quad S^{\pm 1},\quad S^{\pm 2},\quad \ldots,\quad S^{\pm\frac{q-1}{2}}.\tag{3}\]
This polygon would thus belong to the subgroup \(\Gamma_\psi'=T\Gamma_\psi T\), conjugate to \(\Gamma_\psi\), and it too has a shape that is particularly easy to take in\Fn{Mr. Klein originally started from these polygons \(F_\psi'\) in the paper mentioned at the beginning of this chapter, and it was from here that the general theory of fundamental polygons arose; cf. \Go{en-fig-1-009}{Fig. 9}, 11, 13 there.}.

\emph{For every \(n\), the transformation polygon \(F_{\psi(n)}\) is symmetric about the imaginary \(\omega\)-axis;} the corresponding closed surface \(F_\psi\) thus always admits a symmetric transformation into itself corresponding to the modular substitution of the second kind \(A\), a fact we shall put to use \NFolio{II}{42}later in our function-theoretic study. Far more interesting, though, is a transformation \emph{of the first kind} that likewise takes the polygon \(F_\psi\), and correspondingly the closed surface \(F_\psi\), into itself for general \(n\). We could in fact have used this to introduce the transformation of order \(n\) in the first place.

\Figure{2-001}{Fig.~1.}
To look at this more closely, let us transform the modular substitution \(V(\omega)=\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\) by the linear substitution
\[W(\omega)=-\frac{1}{n\omega}=\frac{-(\sqrt{n})^{-1}}{\sqrt{n}\omega},\tag{4}\]
which we shall have occasion to use very often later on as well. We find as the transformed operation
\[V'(\omega)=W^{-1}VW(\omega)=\frac{-\delta\omega+n^{-1}\gamma}{n\beta\omega-\alpha}, \tag{5}\]
so that \(V'\) is itself again a modular substitution \NFolio{II}{43}if and only if \(V\) belonged to our \(\Gamma_{\psi(n)}\). Given the form of (5), we can put this more precisely by saying \emph{that \((4)\) transforms the modular group \(\Gamma\) into a group \(\Gamma'=W^{-1}\Gamma W\), and that our \(\Gamma_{\psi(n)}\) is the largest subgroup common to \(\Gamma\) and \(\Gamma'\).}

Since \(\Gamma_\psi\) is now permutable with \(W\), \emph{it follows from known theorems that \(W\) transforms the polygon \(F_\psi\) into itself, apart from permitted modifications.} We should not expect, however, to be able to make these permitted modifications in every case by cutting off \emph{whole} elementary triangles, as in our earlier discussions; the nature of the operation \(W\) rules this out in general. For some of the smaller \(n\), to be sure, things are particularly simple. Look, for example, at \Go{en-fig-2-001}{Fig. 1} above, drawn for \(n=6\), where the transformed polygon coincides with the original without any alteration. But already for \(n=5\) we see in \Go{en-fig-2-002}{Fig. 2} that some of the triangles have to be cut into pieces\Fn{For \(n=11\) Mr. Papperitz drew the figure in question and studied it more closely; cf. his paper “\emph{Untersuchungen über die algebraische Transformation der hypergeometrischen Functionen}” Math. Ann. vol. 27 (1886).}. To understand these \NFolio{II}{44}figures, which are to play a very important part at certain points in our discussion, note the following. The triangles marked by vertical shading form the polygon \(F_\psi\) in the original \(\omega\) half-plane. Now apply \(\omega'=W(\omega)\) and picture the operation, in the way familiar from I, \Go{en-f-I-165}{p. 165} ff., as a transformation of the \(\omega\)-plane into itself. The triangles of \(F_\psi\) go over into the triangles marked by horizontal shading. As we can see, the latter alone make up, in the \(\omega'\)-half-plane, a polygon for \(\Gamma_\psi'\), which is conjugate to \(\Gamma_\psi\) (and consists of \(\omega'\) substitutions); it is easy to confirm this by calculation.

\Figure{2-002}{Fig.~2.}
It hardly needs saying, moreover, that all the \(F_{\psi(n)}\) now admit a \(\overline{G}_4\) of transformations into themselves (consisting of 1, \(W\), \(A\), \(WA\)). The two transformations \(W\) and \(WA\) of the closed surface into itself will be used below (ch. 5 of this part) to draw some very interesting number-theoretic conclusions.

\SecHead{\SecMark{2-4-2-s3}{§ 3. Second introduction of the transformation of order n at level one. The arithmetic representatives}}{§ 3.}{Second introduction of the transformation of order \(n\) at level one. The arithmetic representatives\Fn{Alongside the papers just mentioned, we are concerned here especially with Dedekind's letter to Borchardt, often cited in vol. I, “\emph{Über die Theorie der elliptischen Modulfunctionen}” Crelle's Journ. vol. 83 (1877).}.}
Before we put the foundation we have now laid to use in the function-theoretic study of the transformation, we must consider another way of introducing the transformation of order \(n\), which we shall give at once in terms of inhomogeneous substitutions. If we call the application of a modular substitution \(V\) a transformation of order \emph{one}, it will seem only natural to extend the notion \emph{by defining a transformation of order \(n\) as the application of the substitution}
\[\omega'=\frac{a\omega+b}{c\omega+d},\quad ad-bc=n\tag{1}\]
\emph{with integers \(a\), \(b\), \(c\), \(d\) and positive determinant \(n\).} It is very easy to see that there are infinitely many substitutions (1), and hence infinitely many transformed \(\omega'\) even for \emph{one} initial \(\omega\); but we shall again put all the \(\omega'\) equivalent to one another (with respect to the modular group) in the same class. \emph{A class of transformations of order \(n\) will then be made up of all substitutions} \NFolio{II}{45}\[\omega'=V\left(\frac{a\omega+b}{c\omega+d}\right)=\frac{(\alpha a+\beta c)\omega+(\alpha b+\beta d)}{(\gamma a+\delta c)\omega+(\gamma b+\delta d)} \tag{2}\]
\emph{for which \(a\), \(b\), \(c\), \(d\) are a fixed solution of \(ad-bc=n\), while \(V\) runs through the whole modular group \(\Gamma\).}

Let us now select a single substitution as representative of the class (2), which we can obviously do by specifying \(V\) to suit our purpose. Let \(A\) be the greatest common divisor of the two numbers \(a\) and \(c\); we then write
\[\gamma=-\frac{c}{A},\quad \delta=\frac{a}{A}, \tag{3}\]
which are obviously two relatively prime numbers. Take these as the third and fourth coefficients of \(V\), in that order, and let \(\alpha_0\), \(\beta_0\) be a corresponding pair of coefficients. The most general such pair is given by
\[\alpha=\alpha_0-\frac{c}{A}\varepsilon,\quad \beta=\beta_0+\frac{a}{A}\varepsilon,\tag{4}\]
where \(\varepsilon\) is an arbitrary integer. If we introduce the integer \(D\) by the condition \(n=AD\), then (2) becomes
\[\omega'=\frac{A\omega+(\alpha_0 b+\beta_0 d)+D\varepsilon}{D},\]
and we finally fix \(\varepsilon\) by the condition
\[0\leqq\alpha_0 b+\beta_0 d+D\varepsilon<D.\]
Since \(V\) is uniquely determined in this way, the result is: \emph{In every class \((2)\) of transformations of order \(n\) there is one and only one substitution of the form}
\[\omega'=\frac{A\omega+B}{D},\quad AD=n,\quad 0\leqq B<D \tag{5}\]
\emph{in which the integers \(A\), \(B\), \(D\) satisfy the conditions appended on the right in \((5)\).} It is convenient to represent each class by the substitution (5) that belongs to it. We shall call these substitutions simply \emph{arithmetic representatives}, since they are especially useful for arithmetic applications of the transformation of order \(n\).

To count the distinct substitutions (5), let \(D\) run through all the divisors of \(n\), while for each fixed \(D\), \(B\) must run through a system of residues modulo \(D\). \emph{The total number of classes of transformations of order \(n\) is therefore the sum of all the divisors of \(n\), a number-theoretic \NFolio{II}{46}function of \(n\) that we shall from now on denote by the symbol \(\Phi(n)\).} By contrast, the number of representatives we set up in \Go{en-2-4-2-s1}{§ 1} for the transformation of order \(n\), which we shall henceforth call \emph{the function-theoretic representatives} (as we already indicated in the heading of \Go{en-2-4-2-s1}{§ 1}), was \(\psi(n)\); this is in general a different number from \(\Phi(n)\). We must therefore now determine the precise relation between the two systems of representatives.

\SecHead{\SecMark{2-4-2-s4}{§ 4. Relation between the function-theoretic and the arithmetic representatives. Extension of the transformation of order n}}{§ 4.}{Relation between the function-theoretic and the arithmetic representatives. Extension of the transformation of order \(n\).}
A simple argument shows that the greatest common divisor \(\tau\) of the four coefficients \(a\), \(b\), \(c\), \(d\) in (1) \Go{en-2-4-2-s3}{§ 3} is also the greatest common divisor of the four coefficients of every substitution (2) \Go{en-2-4-2-s3}{§ 3}: \emph{this divisor \(\tau\) is therefore an attribute of the whole class.}

Now the function-theoretic representatives, if we write them directly in inhomogeneous form, had the form
\[\omega^{(\nu)}=n\cdot\frac{\alpha_\nu\omega+\beta_\nu}{\gamma_\nu\omega+\delta_\nu}, \tag{1}\]
where the modular substitution on the right is to run through a system of representatives for the \(\Gamma_{\psi(n)}\) we have mentioned so often. This substitution (1) clearly falls under (1) \Go{en-2-4-2-s3}{§ 3}, and more precisely we have \(\tau=1\). \emph{To each function-theoretic representative, then, there corresponds an arithmetic representative whose \(\tau\) is \(1\).}

Conversely, if \(A\), \(B\), \(D\) are any three positive numbers satisfying the conditions \(AD=n\), \(0\leqq B<D\) and having no common divisor \(>1\), we can always find a modular substitution \(V\) satisfying the equation
\[V\left(\frac{A\omega+B}{D}\right)=n\cdot V'(\omega),\tag{2}\]
with \(V'\) again a modular substitution. Indeed, the left-hand side of (2) written out is
\[V\left(\frac{A\omega+B}{D}\right)=\frac{\alpha A\omega+(\alpha B+\beta D)}{\gamma A\omega+(\gamma B+\delta D)}, \tag{3}\]
and so to determine \(V\) we have to examine the congruences
\[\alpha A\equiv 0,\quad \alpha B+\beta D\equiv 0, \Mod{n}.\tag{4}\]
For this, let \(\sigma\) be the greatest common divisor of \(A\) and \(B\), and let \(\zeta_0\), \(\varepsilon_0\) be two integers satisfying the equation \NFolio{II}{47}\[\zeta\frac{A}{\sigma}-\varepsilon\frac{B}{\sigma}=1.\tag{5}\]
The most general solution of (5) is then
\[\zeta=\zeta_0+\eta\frac{B}{\sigma},\quad \varepsilon=\varepsilon_0+\eta\frac{A}{\sigma},\]
where the integer \(\eta\) is arbitrary. For now, though, we choose \(\eta\) so that \(\varepsilon\) is relatively prime to \(\sigma\). This is not hard to do. First, as a solution of (5), \(\varepsilon\) is relatively prime to every prime divisor of \(\sigma\) that divides \(\frac{A}{\sigma}\). Strip these out of \(\sigma\) and call what is left \(\sigma_0\); this number is now relatively prime to \(\frac{A}{\sigma}\). For just this reason we can now choose \(\eta\) so that \(\varepsilon\) becomes relatively prime to \(\sigma_0\) and hence to \(\sigma\). Now simply put
\[\alpha=\varepsilon D,\quad \beta=\sigma=\zeta A-\varepsilon B,\]
which gives us two relatively prime numbers satisfying (4). We choose an arbitrary corresponding pair of numbers \(\gamma\), \(\delta\), and this determines \(V\). Introducing the new notation
\[\varepsilon=\alpha',\quad \zeta=\beta',\quad \gamma A=\gamma',\quad \gamma B+\delta D=\delta',\]
we have found four integers \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\) with determinant
\[\alpha'\delta'-\beta'\gamma'=\varepsilon D\delta-(\zeta A-\varepsilon B)\gamma=\alpha\delta-\beta\gamma=1.\]
They obviously give the coefficients of the substitution \(V'\) satisfying (2). \emph{To every arithmetic representative with divisor \(\tau=1\) there thus corresponds a function-theoretic representative.}

If we now have a transformation (5) \Go{en-2-4-2-s3}{§ 3} with divisor \(\tau>1\), canceling this divisor gives us a transformation of determinant \(\frac{n}{\tau^2}\), to which the argument we have just made applies directly, since its three coefficients have no common divisor \(>1\). We can therefore state the main theorem at once: \emph{Among the \(\Phi(n)\) classes of the preceding section, classes are conjugate in our sense if and only if they have the same \(\tau\); the number of classes for each \(\tau\) is \(\psi\left(\frac{n}{\tau^2}\right)\), so that we have the number-theoretic relation}
\[\Phi(n)=\sum_{\tau}\psi\left(\frac{n}{\tau^2}\right), \tag{6}\]
\emph{with the sum taken over all square divisors \(\tau^2\) of \(n\).} Formula (6) is somewhat analogous to equation (3) \Go{en-f-II-10}{p. 10}, and indeed (6) suggests remarks like those we made then about (3) \Go{en-f-II-10}{p. 10}. \NFolio{II}{48}We shall call the transformation in the sense of the preceding section the \emph{extended transformation of order \(n\)}, and that of \Go{en-2-4-2-s1}{§ 1}, in contrast, the \emph{proper one.} The former obviously comprises all the proper transformations of orders \(\frac{n}{\tau^2}\). Whenever \(n\) is squarefree, \(\Phi(n)=\psi(n)\); this is the case in particular for primes \(n\), where it is very easy to pass from either system of representatives to the other. Of course, when \(n\) is itself a square, the transformation of order \emph{one} also enters into the extended transformation.~---

Let us agree on the following abbreviated notation for our two kinds of representatives:
\[R_i(\omega)=\frac{A_i\omega+B_i}{D_i},\quad R_i'(\omega)=n\frac{\alpha_i\omega+\beta_i}{\gamma_i\omega+\delta_i}, \tag{7}\]
where for proper transformation \(i\) runs through the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  \psi-1\), while as an index of \(R\) for extended transformation it runs through the sequence \(0,\penalty300  1,\penalty300  \ldots,\penalty300  \Phi(n)-1\). The two representatives (7) agree in one and only one case, obviously when \(A_i=n\), \(B_i=0\), \(D_i=1\); we take this representative to come first, as \(R_0'=R_0\), in the lists (7).

From \Go{en-2-4-2-s1}{§ 1} we know that the \(\psi(n)\) representatives (7) of the proper transformation of order \(n\) are uniquely assigned to the \(\psi(n)\) conjugate subgroups \(\Gamma_\psi^{(i)}\), in the sense that applying a substitution \(v^{(i)}\) of \(\Gamma_\psi^{(i)}\) to the argument \(\omega\) in \(R_i'(\omega)\) or \(R_i(\omega)\) merely gives another transformation of the same class:
\[R_i'(v^{(i)}(\omega))=V(R_i'(\omega)). \tag{8}\]
But we can see at once that the essential difference between \(R\) and \(R'\) is this: the \(R'\) are chosen with reference to one particular subgroup among the \(\Gamma_\psi\) (namely, the one assigned to the class \(R_0=R_0'\)), while no such consideration enters into the choice of the \(R_i\). What we showed above, then, was that there are \(\psi(n)\) modular substitutions \(V_i\) satisfying \(V_iR_i=R_i'\); in attaching these \(V_i\) to the system of representatives \(R_i\), we stamp it with a special relation to \(\Gamma_\psi^{(0)}\). But we could just as well take account of any of the \((\psi-1)\) other \(\Gamma_\psi\) and in this way, for example, find \(\psi(n)\) substitutions \(V_i'\) such that the system of representatives
\[V_i'R_i(\omega)=R_i''(\omega)=\frac{1}{n}\frac{\alpha_i'\omega+\beta_i'}{\gamma_i'\omega+\delta_i'}\tag{9}\]
\NFolio{II}{49}stands in the same relation to \(\Gamma_\psi'=T^{-1}\Gamma_\psi^{(0)}T\) as the \(R_i'\) do to \(\Gamma_\psi^{(0)}\). What makes it particularly advantageous to favor \(\Gamma_\psi^{(0)}\), in the end, is simply that \(\Gamma_\psi^{(0)}\) contains the substitution \(S\), and accordingly the modular functions belonging to \(\Gamma_\psi^{(0)}\) must admit expansions in \emph{integral} powers of \(r\).

\SecHead{\SecMark{2-4-2-s5}{§ 5. Branching and genus of the transformation polygon of order n}}{§ 5.}{Branching and genus of the transformation polygon of order \(n\).}
We first use the arithmetic system of representatives to determine the branching and genus of the transformation surface of order \(n\), \(F_{\psi(n)}\)\Fn{This, of course, is what we may call for short the transformation polygon of order \(n\) once it has been folded together into a closed surface.}. Let
\[V_0=1,\quad V_1, \ldots,\quad V_{\psi-1}\]
be a system of representatives for \(\Gamma_\psi\). Then the polygon \(F_\psi\) consists of the \(\psi\) double triangles \(1,\penalty300  V_1,\penalty300  \ldots,\penalty300  V_{\psi-1}\), and we have
\[V_i'R_i(\omega)=nV_i(\omega). \tag{1}\]
Here, too, the \(V_i'\) are of course different from the substitutions meant in (9) \Go{en-2-4-2-s4}{§ 4}.

Now fix one of the vertices \(a\) on the closed \(F_\psi\). In the polygon \(F_\psi\) let this be the point of the double triangle \(V_i\) equivalent to \(\omega=i\); the double triangle also shares this vertex with the other triangle \(V_iT\). We see at once that on the closed \(F_\psi\) the point \(a\) is surrounded by two elementary triangles if and only if the two transformations
\[V_i'R_iT(\omega)=nV_iT(\omega),\quad V_i'R_i(\omega)=nV_i(\omega)\tag{2}\]
belong to the same class, that is, if we can find a modular substitution \(V\) satisfying the condition
\[VR_iT(\omega)=R_i(\omega).\tag{3}\]
If no such \(V\) exists, a is surrounded by four elementary triangles.

To examine (3), we write the equation out explicitly:
\[V\left(\frac{B\omega-A}{D\omega}\right)=\frac{A\omega+B}{D}.\tag{4}\]
Once we identify it with (2) \Go{en-f-II-45}{p. 45}, we have all we need there to finish the argument. Look back at that passage and you will see that \(A\) must be the greatest common divisor \NFolio{II}{50}of \(B\) and \(D\). But since we are dealing with proper transformation, this gives \(A=1\), \(D=n\) and \(B\) relatively prime to \(n\). Further, by (3) \Go{en-2-4-2-s3}{§ 3}, the third and fourth coefficients of the substitution \(V\) are
\[\gamma=-n,\quad \delta=B,\]
and for \(\alpha\) and \(\beta\) we have to solve
\[\alpha B+\beta n=1,\tag{5}\]
after which equation (4) takes the form
\[\frac{\omega-\alpha}{n}=\frac{\omega+B}{n}.\]
It follows further that \(\alpha=-B\), so that equation (5) gives the congruence
\[B^2\equiv -1, \Mod{n}.\tag{6}\]
Conversely, whenever this congruence is satisfied,
\[V(\omega)=\frac{B\omega-\frac{B^2+1}{n}}{n\omega-B}\]
gives us the modular substitution \(V\) we are looking for, and we get the result at once: \emph{If \(\varepsilon_1\) is the number of incongruent solutions of the congruence \((6)\), then on the closed \(F_\psi\) there are altogether \(\varepsilon_1\) points \(a\), each surrounded by only two elementary triangles. The other \(\frac{1}{2}(\psi-\varepsilon_1)\) points \(a\) are surrounded by four triangles each.}

Now let a point \(b\) of \(F_\psi\) be the vertex of \(V_i\) in the polygon equivalent to \(\omega=\varrho\). The point \(b\) is surrounded by only two elementary triangles if and only if there is a modular substitution \(V\) that satisfies \(VR_iU(\omega)=R_i(\omega)\), or explicitly
\[V\left(\frac{(A-B)\omega+A}{-D\omega}\right)=\frac{A\omega+B}{D}.\tag{7}\]
This time \(A\) is the greatest divisor of both \((A-B)\) and \(D\), so once again \(A=1\), \(D=n\), \(\gamma=n\), \(\delta=1-B\), while \(\alpha\), \(\beta\) satisfy
\[\alpha(1-B)-\beta n=1.\tag{8}\]
If we write out (7) as far as we have determined it, we likewise find \(\alpha=B\), so that (8) gives the congruence
\[B^2-B+1\equiv 0, \Mod{n}.\tag{9}\]
Conversely, whenever this congruence holds,
\[V(\omega)=\frac{B\omega+\frac{B^2-B+1}{-n}}{n\omega+(1-B)}\]
\NFolio{II}{51}indeed gives us the substitution we are looking for. \emph{If \(\varepsilon_0\) is the number of incongruent solutions of \((9)\), then \(\varepsilon_0\) points \(b\) of \(F_\psi\) are surrounded by two elementary triangles each; the remaining \(\frac{1}{3}(\psi-\varepsilon_0)\) points \(b\) are surrounded by six triangles each.}

Finally, let the third vertex of the double triangle \(V_i\) reach the point \(c\), and suppose that on \(F_\psi\) this point is surrounded by \(2\nu\) elementary triangles in all. Since \(\Gamma_\psi\) is a subgroup of class \(n\), \(\nu\) is certainly a divisor of \(n\). To find out more about \(\nu\), however, we have to set \(VR_iS^\nu(\omega)=R_i(\omega)\), or explicitly
\[V\left(\frac{A\omega+\nu A+B}{D}\right)=\frac{A\omega+B}{D};\tag{10}\]
here \(\nu\) is the least positive number for which we can find a corresponding modular substitution \(V\) in (10). By the rules of \Go{en-2-4-2-s3}{§ 3} we immediately get \(\alpha=\delta=1\), \(\gamma=0\), \(\nu A+\beta D=0\). So if \(t\) is the greatest common divisor of \(A\) and \(D\), then clearly \(\nu=\frac{D}{t}\). But to get all the corresponding \(R_i(\omega)\) for a fixed value of \(D\), we must, as we know, choose \(B\) relatively prime to \(t\) and in the interval \(0\leqq B<D\). We count at once \(\frac{D}{t}\varphi(t)\) different \(B\) of this kind, which also gives us the relation
\[\psi(n)=\sum_{D}\frac{D}{t}\varphi(t).\tag{11}\]
\emph{On the closed \(F_\psi\), the \(\frac{D}{t}\varphi(t)\) double triangles for a given \(D\) will arrange themselves into \(\varphi(t)\) rings of \(\frac{D}{t}\) double triangles each, and so surround \(\varphi(t)\) points \(c\) of the closed surface.}

We can now determine the genus \(p\) of our surface \(F_\psi\) directly from I, \Go{en-f-I-340}{p. 340}, formula (2). We find
\[p=-\psi+1+\frac{1}{4}(\psi-\varepsilon_1)+\frac{1}{3}(\psi-\varepsilon_0)+\frac{1}{2}\sum_{D}\varphi(t)\left(\frac{D}{t}-1\right),\]
\emph{which with the help of \((11)\) reduces to the following final formula:}
\[p=1+\frac{1}{12}\psi-\frac{1}{3}\varepsilon_0-\frac{1}{4}\varepsilon_1-\frac{1}{2}\sum_{D}\varphi(t).\FnM\tag{12}\]\FnT{This formula was first given by Mr. Gierster; cf. his “\emph{Notiz über Modulargleichungen bei zusammengesetztem Transformationsgrad},” Math. Ann. vol. 14 (1879).}

\NFolio{II}{52}For primes \(n=q>3\), \(D\) takes only the two values \(D=1, q\), and in both cases \(\varphi(t)=1\). Moreover, by elementary rules of number theory we find
\[\psi=q+1,\quad \varepsilon_1=1+\left(\frac{-1}{q}\right),\quad \varepsilon_0=1+\left(\frac{q}{3}\right),\]
where on the right-hand side of the last two formulas we have used the Legendre symbol familiar from the theory of quadratic residues. Formula (12) therefore gives the \emph{genus of the transformation polygon of prime order \(q\):}
\[p=-\frac{1}{2}+\frac{1}{12}q-\frac{1}{3}\left(\frac{q}{3}\right)-\frac{1}{4}\left(\frac{-1}{q}\right). \tag{13}\]

A closer calculation shows that the only prime orders for which \(\Gamma_\psi\) gives genus \(p=0\) are
\[q=2, 3, 5, 7, 13;\tag{14}\]
the case \(q=11\) has genus \(p=1\). Among the composite orders \(n\), moreover, only
\[n=4, 6, 8, 9, 10, 12, 16, 18, 25\tag{15}\]
have genus \(p=0\)\Fn{Cf. the table extending to \(n=61\) that Mr. Kiepert gave in his paper in vol. 32 of Math. Ann., cited at the beginning of this chapter.}.

\SecHead{\SecMark{2-4-2-s6}{§ 6. Function-theoretic study of the transformation. The transformation equations}}{§ 6.}{Function-theoretic study of the transformation. The transformation equations.}
For the function-theoretic study of the (proper) transformation of order \(n\), we pick up directly where the discussion in \Go{en-2-4-2-s1}{§ 1} left off, and so here too we take \(F(\omega_1, \omega_2)\) to be an algebraic modular form of level one, though it may also be of dimension zero. That \(F\left(\omega_1, \frac{\omega_2}{n}\right)\) too is \emph{algebraic}, as a modulus of level \(n\) belonging to \(\Gamma_\psi\), should be evident at once from the doubly divided polygons of \Go{en-2-4-2-s2}{§ 2}. We can thus apply our arguments from vol. I directly, with the result: \emph{The transformed modulus \(F\left(\omega_1, \frac{\omega_2}{n}\right)\) is a root of an irreducible algebraic equation of degree \(\psi\):}
\[x^\psi+R_1(g_2, g_3)x^{\psi-1}+R_2(g_2, g_3)x^{\psi-2}+\cdots+R_\psi(g_2, g_3)=0, \tag{1}\]
\emph{whose coefficients are rational functions of \(g_2\), \(g_3\).} We shall call such an equation simply \emph{a transformation equation of order \(n\)}, and distinguish between \emph{form-theoretic} and \emph{function-theoretic} \NFolio{II}{53}transformation equations. In the latter case we can also write, instead of (1),
\[x^\psi+R_1(J)x^{\psi-1}+\cdots+R_\psi(J)=0.\tag{2}\]
In this direct inference that equations (1) and (2) exist we see another success of the algebraic principles we developed in I. Formerly, by contrast, the transformation equations were introduced indirectly, as resolvents of the division equations, by a line of thought that we have mentioned several times already, most recently at the end of \Go{en-2-4-2-s1}{§ 1} of this chapter. The existence of the division equations themselves was inferred, as we have already noted, from the addition theorem for doubly periodic functions.

\emph{By \((12)\) § \(1\), the transformation equations of order \(n\) have a monodromy group of order}
\[\frac{\mu(n)}{2^{\varkappa+\sigma-1}}=\frac{n\varphi(n)\psi(n)}{2^{\varkappa+\sigma}}, \tag{3}\]
\emph{with \(\varkappa\) and \(\sigma\) as before.} Put the other way round, these transformation equations are resolvents of a Galois problem of level \(n\) of the degree given in (3). Here, however, we have the degree of the principal Galois problem belonging to level \(n\) (the one corresponding to the principal congruence group of level \(n\)) if and only if \(n=2\) or 4 or a prime power or, finally, twice a prime power.

If \(n\) is not squarefree, we can extend the transformation of order \(n\) in the way already explained by putting together the proper transformations of all orders \(\frac{n}{\tau^2}\). If we then form all the corresponding irreducible transformation equations for one and the same form \(F(\omega_1, \omega_2)\) and set the product of their left-hand sides identically equal to zero, we arrive at \emph{a reducible transformation equation of order \(n\).} Its degree is \(\Phi(n)\), the sum of the divisors of \(n\).

After these general considerations, let us see what particular consequences follow from a particular choice of the modulus to be transformed. First take \(F\) to be an \emph{integral} algebraic modular form of level one\Fn{That is, an \emph{integral} rational function of \(g_2\), \(g_3\).}, the simplest examples being \(g_2\), \(g_3\), and \(\Delta\). In the interior of the half-plane \NFolio{II}{54}neither the original nor, consequently, the transformed \(F\) ever becomes infinite. Moreover, the series expansion of \(F\) at \(\omega=i\infty\) has only \emph{positive} exponents of \(r\) (and we can see from the arithmetic representatives that this also holds for the transformed \(F\)). Thus we can use the argument already given (\Go{en-f-II-13}{p. 13} ff.) again, step by step, and we find the theorem: \emph{If \(F\) is an \Sp{integral} modular form of level one, the transformed \(F\) satisfies an irreducible equation of degree \(\psi\):}
\[x^\psi+G_1(g_2, g_3)x^{\psi-1}+\cdots+G_\psi(g_2, g_3)=0, \tag{4}\]
\emph{whose coefficients are \Sp{integral} rational functions of \(g_2\), \(g_3\).} --- Thus \emph{integral} modular forms of level one give, when transformed, \emph{integral} modular forms of level \(n\).

To write down an equation (4) explicitly, of course, we again turn to the form-theoretic approach that already served us so well in I (\Go{en-f-I-756}{p. 756}) and, for the division values of \(\wp\), \(\wp'\), in the preceding chapter. For example, for \(F=g_2\) we have in place of (4), apart from the numerical coefficients,
\[x^\psi+ag_2x^{\psi-1}+bg_2^2x^{\psi-2}+(cg_2^3+dg_3^2)x^{\psi-3}+\cdots=0, \tag{5}\]
or for \(F=\Delta\):
\[x^\psi+(ag_2^3+bg_3^2)x^{\psi-1}+(cg_2^6+dg_2^3g_3^2+eg_3^4)x^{\psi-2}+\cdots=0. \tag{6}\]
The numerical coefficients \(a\), \(b\), \(c\ldots\) here are always \emph{rational} numbers, which we can find by the methods already explained above (\Go{en-f-II-15}{p. 15}) for the division equations\Fn{At Weierstrass's suggestion, Mr. Felix Müller was the first to write down transformation equations for \(g_2\), \(g_3\), in his dissertation “\emph{De transformatione functionum ellipticarum},”\Qm{22} Berlin (1867). Cf. also Brioschi in the Comptes Rendus vol. 79 (1874): “\emph{Sur une formule de transformation des fonctions elliptiques}.”\Qm{23}}\Qt{22}{“On the transformation of elliptic functions”}\Qt{23}{“On a transformation formula for elliptic functions”}.

\SecHead{\SecMark{2-4-2-s7}{§ 7. Continued: the transformation equations for J(ω). The notion of a modular equation}}{§ 7.}{Continued: the transformation equations for \(J(\omega)\). The notion of a modular equation.}
Among the function-theoretic transformation equations, those for \(J(\omega)\) are of greatest interest. If we write \(J'=J(n\omega)\), then \(J'\), like all its conjugate moduli, will be everywhere finite in the interior of the half-plane. In this case, therefore, the coefficients of the transformation equation are all \emph{integral} rational functions of \(J\):
\[J'^\psi+G_1(J)\cdot J'^{\psi-1}+\cdots+G_\psi(J)=0, \tag{1}\]
an equation whose left-hand side we shall denote by \(f(J', J)\). The degree of the polynomials \(G(J)\) is unknown for the moment; but \NFolio{II}{55}we shall see at once that no \(G\) can have degree greater than \(\psi\). To get (1) explicitly, then, we could write all the \(G\) as polynomials of degree \(\psi\) with undetermined coefficients, say, and find these coefficients by one of the methods we have mentioned several times. We could, for example, get from I, \Go{en-f-I-154}{p. 154} (2) an expansion of \(J(\omega)\) in powers of \(r\), actually calculating a number of its initial terms. From this we could write down the corresponding expansion for \(J'=J(n\omega)\) at once and use the two expansions to turn the left-hand side of (1) itself into a series in ascending powers of \(r\). The coefficients of this series, which for a familiar reason must all be identically zero, are linear functions of the quantities left undetermined in (1); this gives us enough linear equations to find them. That there really is one and only one solution follows easily from the existence and irreducibility of equation (1). Moreover, the nature of the series expansion for \(J\) shows us here again that the numerical coefficients of equation (1) are all \emph{real rational} numbers\Fn{Mr. Pick discusses the number-theoretic properties of the coefficients of equation (1) in more detail in his note “\emph{Zur Lehre von den Modulargleichungen der elliptischen Functionen},” Berichte der Wiener Akademie vol. 91 p. 138 (1885).}. But since the method in practice becomes extremely laborious, even when we take into account the known branching of \(J'\) as a function of \(J\), we shall not work through an example here at all\Fn{The equation of degree four for \(n=3\) was calculated by Stephen Smith and has the form
\[\begin{aligned} & x(x+2^7.3.5^3)^3+y(y+2^7.3.5^3)^3 \\ & -2^{16}x^3y^3+2^{11}.3^2.31x^2y^2(x+y)-2^2.3^3.9907xy(x^2+y^2) \\ & +2.3^4.13.193.6367x^2y^2+2^8.3^5.5^3.4471xy(x+y)-2^{15}.5^6.22973xy=0, \end{aligned}\]
where we have taken \(x=\frac{27}{4}J\), \(y=\frac{27}{4}J'\); cf. Proceedings of the London Mathematical Society 1878, p. 242 and 1879, p. 87.}.

The reflection \(A\) transforms the transformation polygon into itself, and since it takes both \(J(\omega)\) and \(J(n\omega)\) to their complex conjugates, the numerical coefficients in (1) must all be real. We have just seen this in another way, but for the further study of (1) it is particularly important now to use the fact that there is a transformation \(W\) [cf. (4) \NFolio{II}{56}\Go{en-f-II-42}{p. 42}] of the polygon \(F_\psi\) into itself. For if, in \(f(J', J)=0\) or, written out, in \(f(J(n\omega), J(\omega))=0\), we apply to \(\omega\) the operation of period two \(W(\omega)=\frac{-1}{n\omega}\), then, since \(J\) is invariant under \(T\), we get
\[f(J(\omega), J(n\omega))=0,\text{ d. i. }f(J, J')=0;\]
\emph{thus \(J'\) is the same algebraic function of \(J\) as \(J\) is of \(J'\).} Now we also use the fact that the left-hand side of (1) is an irreducible polynomial in \(J\), \(J'\). First, this tells us that when we interchange its two arguments, the left-hand side \(f(J', J)\) of equation (1) must go over into itself up to a constant factor \(\varkappa\); that is, the following relation holds identically:
\[f(J, J')=\varkappa f(J', J).\]
If in this equation, which holds for arbitrary \(J\), \(J'\), we interchange the names \(J\), \(J'\) of the variables, it follows that
\[f(J', J)=\varkappa f(J, J'),\]
and hence \(\varkappa=\pm 1\), so we only have to decide between the two equations \(f(J, J')=\pm f(J', J)\). But if the lower sign were correct, then in
\[f(J, J')-f(J', J)=-2f(J', J)\]
the right-hand side, and therefore the left-hand side too, would be irreducible, contrary to the obvious fact that the left-hand side has the factor \((J'-J)\). Thus we must have \(f(J, J')=f(J', J)\) for independently varying \(J\), \(J'\), and we have the result: \emph{The left-hand side of the transformation equation of degree \(\psi(n)\) for \(J\) is an irreducible symmetric polynomial in \(J\) and \(J'\).}

What seems particularly characteristic of the modular function \(J\) here is that the transformed modulus is bound \emph{to its original value alone} by an algebraic relation of degree \(\psi(n)\). Since this singles out the equation for \(J\) among the transformation equations considered so far\Fn{See, for example, the equations given under (5) and (6) \Go{en-2-4-2-s6}{§ 6}, in which both \(g_2\) and \(g_3\) always go into making up the coefficients.}, we shall give it a special name, following an old practice in calling it a \emph{modular equation}. What distinguishes a modular equation from all the other transformation equations one might write down, in our view, is \emph{that it is an} \NFolio{II}{57}\emph{irreducible relation of degree \(\psi\) between the original and transformed values of a modular function; that its left-hand side allows us to interchange the original and transformed moduli or, in short, its two arguments; and, finally, that the monodromy group of the modular equation has the order given in \((12)\) p. \(40\)}\Fn{Cf. Klein, Mathem. Annalen vol. 17 p. 67 (1879).}. Indeed, these are the properties of the higher-level transformation equations that Jacobi and others in their day called modular equations.

We can see very easily the full range of modular equations that occur at level one. Every modular function \(F(\omega)\) of level one is linked to its transform \(F'(\omega)=F(n\omega)\) by an irreducible algebraic relation, for both are moduli belonging to \(\Gamma_\psi\). But if \(F\) is \(m\)-valent in the initial triangle, it is easy to see that the degree of this relation is \(m\psi(n)\). Hence the result: \emph{Modular equations exist only for the \Sp{Hauptmoduln} of level one, but for these they always exist;} indeed, they are all fractional linear functions of \(J\).

The modular equations for \(J\) have often been studied. Among the most important works on them, we must again mention first Mr. Dedekind's often-cited letter to Borchardt\Fn{Crelle's Journal vol. 83 (1877).}, in which he introduces these equations as valence equations. The investigations of Mr. Klein\Fn{Mathem. Annalen vol. 14 (1878).} cited in full at the beginning of the chapter concern especially the prime cases of genus \(p=0\) listed under (14) \Go{en-f-II-52}{p. 52}. For these cases, explicit formulas could be found indirectly, as we shall see in a moment. Using the principles introduced by Mr. Klein, Mr. Gierster\Fn{Cf. the citation \Go{en-f-II-51}{p. 51}.} then dealt with the composite orders \(n\) of genus \(p=0\) (cf. (15) \Go{en-f-II-52}{p. 52}). To these we may add the investigations of Mr. Kiepert cited at the beginning of the chapter. By bringing in further tools, notably the division values of \(\wp\) and \(\sigma\) (used to construct moduli belonging to the transformation polygon that are as simple as possible), he was able to carry these investigations far beyond the initial cases \(p=0\). We shall look at some of the investigations mentioned here in more detail later. Finally, we \NFolio{II}{58}still have to mention the two papers of Mr. Weber on this subject\Fn{\emph{Zur Theorie der elliptischen Functionen,} Acta mathem. vol. 6 and 11 (1885 and 89). The notation \(j(\omega)\) that Mr. Weber uses means \(j(\omega)=12^3J(\omega)\). For the arithmetic studies that follow on from the modular equations, the use of the notation \(j\) brings important advantages, since the series expansion of \(j\) in powers of \(r\) has only integer coefficients. Cf. also Pick in the Math. Annalen vol. 25 and 26 (1885).}, in which he uses the modular equations for \(J\) in investigations of an arithmetic character. We shall come back to these matters below. --- In most of these works the chief aim has been to construct the modular equations themselves or something equivalent to them. A closer study of the algebraic nature of the modular equations, of their affect and how to represent it by a suitable choice of affect functions (cf. the explanations in I, \Go{en-f-I-642}{p. 642} ff.), had for the time being to take second place, and it cannot come to the fore in what follows, either.

\SecHead{\SecMark{2-4-2-s8}{§ 8. A substitute for the modular equation for the orders of genus p=0}}{§ 8.}{A substitute for the modular equation for the orders of genus \(p=0\).}
The method given in the preceding section for producing the modular equations \(f(J', J)=0\) in explicit form reaches its goal, as we have already noted, only by rather involved calculations; we are thus driven to look for indirect means. The function-theoretic study of the fundamental polygon gives us just such means. On the transformation polygon \(F_\psi\), \(J(\omega)\) and \(J(n\omega)\) are both functions of valence \(\psi\), yet we already know from vol. I that on the surface \(F_\psi\) there are in general functions of much lower valence. Thus in all the cases \(p=0\) that we listed under (14) and (15) \Go{en-f-II-52}{p. 52}, the corresponding groups \(\Gamma_\psi\) have Hauptmoduln. We shall see at once that the way forward in the questions before us is to use these Hauptmoduln and, in the cases \(p>0\) that follow, the functions of least valence. For the transformation orders \(n=2,\penalty300  3,\penalty300  4,\penalty300  5,\penalty300  6,\penalty300  7\) we can go straight back to the corresponding calculations in vol. I and so proceed as follows\Fn{Klein, Mathem. Annalen vol. 14 p. 141 ff.}:

As a Hauptmodul of the polygon \(F_{\psi(2)}\) (left half of \Go{en-fig-1-069}{Fig. 69} in \NFolio{II}{59}I, \Go{en-f-I-281}{p. 281}), a convenient choice, if we want the simplest possible formulas later on, is
\[\tau(\omega)=\frac{-1}{4\lambda(1-\lambda)}. \tag{1}\]
From the dihedral equation (5) I, \Go{en-f-I-15}{p. 15}, a short calculation gives the relation of this \(\tau\) to \(J(\omega)\):
\[J:J-1:1=(4\tau+1)^3:(8\tau-1)^2(\tau+1):27\tau. \tag{2}\]
Now we apply the operation \(W(\omega)=\frac{-1}{2\omega}\) of period two, which takes \(J(\omega)\) and \(\tau(\omega)\) into
\[J'(\omega)=J\left(\frac{-1}{2\omega}\right)=J(2\omega),\quad \tau'(\omega)=\tau\left(\frac{-1}{2\omega}\right), \tag{3}\]
while from equation (2) we can immediately copy out the following equation between \(J'\) and \(\tau'\):
\[J':J'-1:1=(4\tau'+1)^3:(8\tau'-1)^2(\tau'+1):27\tau'. \tag{4}\]
The quantity \(\tau'(\omega)\) we found in (3) is clearly a Hauptmodul of the group \(W^{-1}\Gamma_\psi W\). But by \Go{en-2-4-2-s2}{§ 2} this group is none other than \(\Gamma_\psi\) itself, \emph{and so \(\tau'\) is a linear function of \(\tau\).} Its form is easy to find. Since \(W\) interchanges precisely the two points \(\omega=i\infty\) and \(\omega=0\), to which the values \(\tau=0, \infty\) correspond respectively, the relation will simply have the form \(\tau'=\frac{\varkappa}{\tau}\), and all that remains is to determine the numerical constant \(\varkappa\). To do so we calculate the initial terms of the series expansions of \(\tau\) and \(\tau'\) at \(\omega=i\infty\). Since \(\tau\) vanishes here, (2) first gives
\[J=\frac{1}{12^3r}=\frac{1}{27\tau};\quad \tau(\omega)=64r+\cdots, \tag{5}\]
from which we conclude that \(\tau\) is positive on the imaginary \(\omega\)-axis. At \(\omega=i\infty\), \(\tau'\) becomes infinite, so (4) gives
\[J(2\omega)=\frac{1}{12^3r^2}=\frac{64\tau'^2}{27};\quad \tau'=\frac{1}{64}r^{-1}+\cdots. \tag{6}\]
The sign chosen here for \(\tau'\) is fixed by the observation that on the imaginary \(\omega\)-axis \(\tau'\) clearly has the same sign as \(\tau\). Now (5) and (6) give
\[\lim_{\omega=i\infty}\tau(\omega).\tau'(\omega)=1,\]
so in general \(\tau'(\omega)=\frac{1}{\tau(\omega)}\). If we wished, we could now eliminate the two quantities \(\tau\) and \(\tau'\) from the equation \(\tau'.\tau=1\) we have just found and the two \NFolio{II}{60}equations (2) and (4), and so get the irreducible relation between \(J'\) and \(J\), that is, the modular equation. \emph{Instead, we simply propose the set of three equations}
\[\left\{\begin{aligned} & J:J-1:1=(4\tau+1)^3:(\tau+1)(8\tau-1)^2:27\tau, \\ & J':J'-1:1=(4\tau'+1)^3:(\tau'+1)(8\tau'-1)^2:27\tau', \\ & \tau'\tau=1\end{aligned}\right. \tag{7}\]
\emph{as a substitute for the explicit modular equation for a transformation of order two.}

We see at once that the argument works in exactly the same way for all orders \(n\) of genus \(p=0\). Thus for \(n=3\) and \(n=4\) we use the two Hauptmoduln
\[\tau=\frac{1}{\xi^3-1},\quad \tau=\frac{2}{\mu^4-1}, \tag{8}\]
which again have plainly been chosen so that the relations between \(\tau'(\omega)=\tau(W(\omega))\) and \(\tau(\omega)\) take the form \(\tau\tau'=\varkappa\). The relations between \(\tau\) and \(J\) follow directly from the tetrahedral and octahedral equations, and we will then use those very relations to determine \(\varkappa\), just as before. \emph{Thus, as substitutes for the modular equations for \(n=3\) and \(n=4\), we find, in that order, the systems of equations:}
\[\left\{\begin{aligned} & J:J-1:1=(\tau+1)(9\tau+1)^3:(27\tau^2+18\tau-1)^2:64\tau, \\ & J':J'-1:1=(\tau'+1)(9\tau'+1)^3:(27\tau'^2+18\tau'-1)^2:64\tau', \\ & \tau'\tau=1; \end{aligned}\right. \tag{9}\]
\[\left\{\begin{aligned} & J:J-1:1=(4\tau^2+8\tau+1)^3:(8\tau^3+24\tau^2+15\tau-1)^2 \\ & \quad :27\tau(\tau+2), \\ & J':J'-1:1=(4\tau'^2+8\tau'+1)^3:(8\tau'^3+24\tau'^2+15\tau'-1)^2 \\ & \quad :27\tau'(\tau'+2), \\ & \tau'\tau=4. \end{aligned}\right. \tag{10}\]

For \(n=5\) and \(n=7\) we keep the corresponding modular forms \(\tau\) just as we fixed them in I, \Go{en-f-I-639}{p. 639} and \Go{en-f-I-745}{p. 745}, except that for \(n=5\) we allow ourselves a change of sign of \(\tau\). From the function-theoretic resolvents found there we then get the following \emph{expressions for the transformations \(n=5\) and \(n=7\), respectively:} \NFolio{II}{61}\[\left\{\begin{aligned} & J:J-1:1=(\tau^2+10\tau+5)^3:(\tau^2+22\tau+125)(\tau^2+4\tau-1)^2 \\ & \quad :1728\tau, \\ & J':J'-1:1=(\tau'^2+10\tau'+5)^3:(\tau'^2+22\tau'+125)(\tau'^2+4\tau'-1)^2 \\ & \quad :1728\tau', \\ & \tau\tau'=125; \end{aligned}\right. \tag{11}\]
\[\left\{\begin{aligned} & J:J-1:1=(\tau^2+13\tau+49)(\tau^2+5\tau+1)^3 \\ & \quad :(\tau^4+14\tau^3+63\tau^2+70\tau-7)^2:1728\tau, \\ & J':J'-1:1=(\tau'^2+13\tau'+49)(\tau'^2+5\tau'+1)^3 \\ & \quad :(\tau'^4+14\tau'^3+63\tau'^2+70\tau'-7)^2:1728\tau', \\ & \tau\tau'=49. \end{aligned}\right. \tag{12}\]

For the case of a transformation of order \emph{six}, which we also want to work out in detail, go back to the discussion in I, \Go{en-f-I-683}{p. 683} ff. We already noted there that Mr. Gierster used as a Hauptmodul \(\tau(\omega)\) of \(\Gamma_\psi\) the expression
\[\tau=\frac{-36}{x^3+8},\tag{13}\]
with the function \(x(\omega)\) understood in the sense it has l. c. Eliminating this \(x\) between (13) and the second equation (1) in I, \Go{en-f-I-689}{p. 689}, gives the following expression for \(\xi^3\) in terms of \(\tau\):
\[\xi^3=\frac{4(\tau+3)^3}{\tau(2\tau+9)^2}. \tag{14}\]
Substituting this expression for \(\xi^3\) in the tetrahedral equation gives the relation between \(J\) and \(\tau\). For the rest, the same conclusions apply as in the cases just discussed, \emph{and as a substitute for the modular equation for a transformation of order six we find the system of equations:}
\[\left\{\begin{aligned} & J:J-1:1=4(\tau+3)^3(\tau^3+9\tau^2+21\tau+3)^3 \\ & \quad :(\tau^2+6\tau+6)^2(2\tau^4+24\tau^3+96\tau^2+126\tau-9)^2 \\ & \quad :27\tau(\tau+4)^3(2\tau+9)^2, \\ & J':J'-1:1=4(\tau'+3)^3(\tau'^3+9\tau'^2+21\tau'+3)^3:\cdots, \\ & \tau\tau'=18. \end{aligned}\right. \tag{15}\]

The case \(n=13\) is also worked out in Klein's paper that we have cited several times (vol. 14 of the Annalen). The calculation was carried out at the time by Mr. Gierster and was no different in principle from the cases \(n=5\) and \(n=7\); let us just give the result here: \NFolio{II}{62}\[\left\{\begin{aligned} & J:J-1:1=(\tau^2+5\tau+13)(\tau^4+7\tau^3+20\tau^2+19\tau+1)^3 \\ & \quad :(\tau^2+6\tau+13)(\tau^6+10\tau^5+46\tau^4+108\tau^3 \\ & \quad\quad +122\tau^2+38\tau-1)^2 \\ & \quad :1728\tau \\ & J':J'-1:1=(\tau'^2+5\tau'+13)\ldots, \\ & \tau\tau'=13. \end{aligned}\right. \tag{16}\]

For further examples, which can in principle be worked out in the same way, see the papers by Gierster and Kiepert listed in the preceding section. We shall, incidentally, come back to these matters from time to time in the next part, when we will have just the means at hand to find particularly simple moduli of the groups \(\Gamma_{\psi(n)}\).

\SecHead{\SecMark{2-4-2-s9}{§ 9. Relation of the Hauptmoduln τ to the transformed discriminant Δ(ω₁, ω₂)}}{§ 9.}{Relation of the Hauptmoduln \(\tau\) to the transformed discriminant \(\Delta(\omega_1, \omega_2)\).}
The transformation of order \(n\) at level one gives us moduli for those congruence groups of level \(n\) that we previously identified, at least for prime levels \(q>11\), as precisely those of lowest index. Broadly speaking, then, the transformation equations give us resolvents of level \(n\) \emph{of lowest degree} at arbitrary levels, and from a theoretical point of view the modular equations for \(J\) that we have just discussed stand out above all the other resolvents. But when it comes to actually producing such a resolvent, we have found, at least at the lowest levels, for example for \(q=7\), that the resolvent of degree eight satisfied by \(J(7\omega)\) is far more cumbersome than, say, the resolvent (3) satisfied by \(\tau\) that we set up in I, \Go{en-f-I-745}{p. 745}. The reason one would give for this is that in the case \(q=7\) at hand, a transformed Hauptmodul of level one is always of valence eight on the polygon \(F_{\psi(7)}\), whereas \(\tau\) is univalent on the same polygon. It has now turned out \emph{that by applying the transformation of order \(n\) to the discriminant \(\Delta\) we arrive not just at the resolvent of degree eight for \(\tau\) when \(n=7\), but quite generally at transformation equations of particularly simple form.} As we go on to look at this matter more closely, we first find, in particular, a series of remarkable expressions in terms of the discriminant \(\Delta\) for all the Hauptmoduln \(\tau\) of the preceding section\Fn{See here again Klein, vol. 14 of the Math. Annalen, p. 144 ff.}.

\NFolio{II}{63}The quantity \(\Delta\left(\omega_1, \frac{\omega_2}{n}\right)\) is a modular \emph{form} belonging to \(\Gamma_\psi\). To carry out our investigation directly on the polygon \(F_\psi\), let us divide this form, say, by \(\Delta(\omega_1, \omega_2)\); this gives the function belonging to \(\Gamma_\psi\):
\[F(\omega)=\frac{\Delta\left(\omega_1, \frac{\omega_2}{n}\right)}{\Delta(\omega_1, \omega_2)}=\frac{n^{12}\Delta(n\omega_1, \omega_2)}{\Delta(\omega_1, \omega_2)}. \tag{1}\]
Its distinguishing property is that it can vanish or become infinite only at the cusps of the polygon \(F_\psi\). We can see at once just how this happens by our often-used principle. Let the triangle \(V\) reach up to any cusp of \(F_\psi\), and let the class of transformations of order \(n\) represented by \(nV\) have the arithmetic representative \(R(\omega)=\frac{A\omega+B}{D}\). The function (1) will then vanish or become infinite at that cusp in just the same way as
\[\frac{\Delta(A\omega_1+B\omega_2, D\omega_2)}{\Delta(\omega_1, \omega_2)}\tag{2}\]
does at \(\omega=i\infty\). If we accordingly use the notation \(t\) in the sense of \Go{en-2-4-2-s5}{§ 5} (\Go{en-f-II-51}{p. 51}), then \(\frac{D}{t}\) double triangles of \(F_\psi\) will be joined in a cycle at the cusp in question. Thus, by our rules for this (I, \Go{en-f-I-587}{p. 587}), in assessing the behavior of (2) at \(\omega=i\infty\) we must count the quantity \(r^{\frac{t}{D}}\) as vanishing to first order. But apart from a factor, (2) behaves at \(\omega=i\infty\) like \(r^{\frac{A}{D}-1}\), so we conclude at once: \emph{The function \((1)\) vanishes at the point \(c\) in question on the closed surface \(F_\psi\) to order}
\[\frac{A-D}{t}=\frac{n-D^2}{Dt}.\tag{3}\]

Let us now apply this argument to the cases examined in detail in the preceding section! They are all of genus \(p=0\), so we will be able to express the quantities (1) in question rationally in terms of the corresponding Hauptmoduln \(\tau\) already known to us. In the cases \(n=2,\penalty300  3,\penalty300  5,\penalty300  7,\penalty300  13\), \(F_\psi\) has only \emph{two} cusps in each case; clearly one of them must carry the zero of (1), and the other its point of discontinuity. But the zero and point of discontinuity of each corresponding \(\tau\) lie at these same points, and by \NFolio{II}{64}the general rule (3) the functions (1) vanish at \(\omega=i\infty\) to order \((n-1)\) as measured on \(F_\psi\). So we can plainly set
\[\frac{\Delta\left(\omega_1, \frac{\omega_2}{n}\right)}{\Delta(\omega_1, \omega_2)}=\varkappa_n\tau_n^{n-1}(\omega), \tag{4}\]
where we have attached the order \(n\) as a subscript to \(\tau\) to distinguish the cases. To determine the constants \(\varkappa_n\), calculate more precisely the value \(n^{12}r^{n-1}\) as an approximation to the left-hand side at \(\omega=i\infty\); the corresponding approximations for the \(\tau_n\) were already used in the preceding section. Comparing the two gives \(\varkappa\), \emph{and so in the five cases in question we get the following expressions for the transformed discriminant:}
\[\left\{\begin{aligned} \Delta\left(\omega_1, \frac{\omega_2}{2}\right) & =2^6\tau_2(\omega)\Delta(\omega_1, \omega_2), \\ \Delta\left(\omega_1, \frac{\omega_2}{3}\right) & =3^6\tau_3^2(\omega)\Delta(\omega_1, \omega_2), \\ \Delta\left(\omega_1, \frac{\omega_2}{5}\right) & =\tau_5^4(\omega)\Delta(\omega_1, \omega_2), \\ \Delta\left(\omega_1, \frac{\omega_2}{7}\right) & =\tau_7^6(\omega)\Delta(\omega_1, \omega_2), \\ \Delta\left(\omega_1, \frac{\omega_2}{13}\right) & =\tau_{13}^{12}(\omega)\Delta(\omega_1, \omega_2). \end{aligned}\right. \tag{5}\]
We have included here the formula for \(n=13\) as well, which is easy to verify with equation (16) of the preceding section.

The transformation polygon \(F_{\psi(4)}\) has three cusps, corresponding to the values \(D=1, 2, 4\). Since \(\frac{D}{t}=1, 1, 4\) for these, 1, 1 and 4 double triangles are joined at the three points in \(F_\psi\), in that order. A glance at \Go{en-fig-1-082}{Fig. 82} (I, \Go{en-f-I-355}{p. 355}), of which \(F_\psi\) is a quarter, does indeed confirm this; we find there that the numbers \(D=1, 4, 2\) are assigned respectively to the vertices \(\omega=i\infty, 0, \frac{1}{2}\). By (3), then, the function (1) we are considering has a triple 0, a triple \(\infty\), and a finite value at the three points \(\omega=i\infty, 0, \frac{1}{2}\) in \(F_\psi\), respectively. We put this together in the expression \(F^{(4)}(\omega)=\varkappa_4\tau_4^3\). For \(n=6\), \(F_{\psi(6)}\) has, as you can see in \Go{en-fig-2-001}{Fig. 1} \Go{en-f-II-42}{p. 42}, the four inequivalent vertices \(\omega=i\infty,\penalty300  0,\penalty300  \frac{1}{3},\penalty300  \frac{1}{2}\), which we at once find assigned to the values \(D=1,\penalty300  6,\penalty300  2,\penalty300  3\). At these points \(F^{(6)}(\omega)\) is, by (3), respectively equal to \(0^5\), \(\infty^5\), \(0^1\), \(\infty^1\), and so the corresponding values of the Hauptmodul \(\tau_6\) again give us an expression \NFolio{II}{65}much like the ones we have had so far. The usual approximate calculation at \(\omega=i\infty\) determines the multiplicative constants still unknown in these expressions. \emph{In this way we get the following expressions for the transformed discriminant for \(n=4\) and \(6\):}
\[\left\{\begin{aligned} \Delta\left(\omega_1, \frac{\omega_2}{4}\right) & =2^9\tau_4^3(\omega)\Delta(\omega_1, \omega_2), \\ \Delta\left(\omega_1, \frac{\omega_2}{6}\right) & =2^4\tau_6^5\cdot\frac{2\tau_6+9}{\tau_6+4}\cdot\Delta(\omega_1, \omega_2).\FnM\end{aligned}\right. \tag{6}\]\FnT{For the subsequent formulas in the cases of composite \(n\) of genus \(p=0\), we must take into account a supplementary note that Mr. Gierster, prompted by Mr. Kiepert's investigations, published as a sequel to his paper mentioned on p. 51. This supplement appeared in vol. 26 of the Mathem. Annalen (1886) under the title: \emph{Bemerkung zu dem Aufsatze “Notiz über Modulargleichungen bei zusammengesetztem Transformationsgrad”}.}

\SecHead{\SecMark{2-4-2-s10}{§ 10. Collection of further formulas for the transformed Δ}}{§ 10.}{Collection of further formulas for the transformed \(\Delta\).}
Before using the formulas of the preceding section to study the transformation equations for \(\Delta\), we derive from them a series of further equations relating the transformed \(\Delta\) to the modular functions we already know.

In the case \(n=2\), we replace \(\tau_2\) by the expression for this Hauptmodul in terms of \(\lambda\) [cf. formula (1) \Go{en-2-4-2-s8}{§ 8}], first apply the modular substitution \(T\) to this equation, and then apply the substitution \(S\) to the resulting formula. We thus get the three conjugate relations:
\[\left\{\begin{aligned} \Delta\left(\omega_1, \frac{\omega_2}{2}\right) & =\frac{16\Delta}{\lambda(\lambda-1)}, \\ \Delta\left(\frac{\omega_1}{2}, \omega_2\right) & =\frac{16\lambda^2\Delta}{1-\lambda}, \\ \Delta\left(\frac{\omega_1+\omega_2}{2}, \omega_2\right) & =\frac{16(1-\lambda)^2\Delta}{\lambda}, \end{aligned}\right. \tag{1}\]
where on the right the arguments of \(\lambda\) and \(\Delta\) are always understood to be \(\omega_1\) and \(\omega_2\). By taking quotients of these formulas we get some remarkable expressions, much used elsewhere, for the three modular functions of level sixteen uniquely defined in vol. I, \Go{en-f-I-665}{p. 665}: \NFolio{II}{66}\[\left\{\begin{aligned} \sqrt[8]{-\lambda} & =\sqrt[24]{\frac{\Delta\left(\frac{\omega_1}{2}, \omega_2\right)}{\Delta\left(\omega_1, \frac{\omega_2}{2}\right)}}, \\ \sqrt[8]{1-\lambda} & =e^{-\frac{\pi i}{24}}\sqrt[24]{\frac{\Delta\left(\frac{\omega_1+\omega_2}{2}, \omega_2\right)}{\Delta\left(\omega_1, \frac{\omega_2}{2}\right)}}, \\ \sqrt[8]{\frac{\lambda}{\lambda-1}} & =e^{+\frac{\pi i}{24}}\sqrt[24]{\frac{\Delta\left(\frac{\omega_1}{2}, \omega_2\right)}{\Delta\left(\frac{\omega_1+\omega_2}{2}, \omega_2\right)}}. \end{aligned}\right. \tag{2}\]
The 24th roots on the right are taken to be fixed by prescribing at \(\omega=i\infty\) the approximation
\[\lim\sqrt[24]{\Delta}=\sqrt{\frac{2\pi}{\omega_2}}r^{\frac{1}{24}}.\tag{3}\]
By I, \Go{en-f-I-674}{p. 674}, in addition to the three quantities (2), \(\sqrt[24]{\lambda(\lambda-1)}\) is also a congruence modulus, of level 48; (1) gives the expression
\[\sqrt[24]{\lambda(\lambda-1)}=\sqrt[24]{\frac{16\Delta(\omega_1, \omega_2)}{\Delta\left(\omega_1, \frac{\omega_2}{2}\right)}}\tag{4}\]
and corresponding formulas for the conjugate moduli.

Alongside these very well-known formulas are some further, less familiar ones adjoint to level three. Here (5) \Go{en-2-4-2-s9}{§ 9} gives us at once the relation
\[\sqrt[12]{\xi^3-1}=\sqrt[4]{3}\sqrt[24]{\frac{\Delta(\omega_1, \omega_2)}{\Delta\left(\omega_1, \frac{\omega_2}{3}\right)}}, \tag{5}\]
and by applying \(S\) and \(T\) to it we find after a short calculation:
\[\left\{\begin{aligned} & \sqrt[3]{\xi-1}:\sqrt[3]{\xi-\varrho}:\sqrt[3]{\xi-\varrho^2} \\ & =\sqrt[24]{\Delta}\left(\frac{\omega_1}{3}, \omega_2\right):e^{-\frac{\pi i}{36}}\sqrt[24]{\Delta}\left(\frac{\omega_1+\omega_2}{3}, \omega_2\right):e^{\frac{\pi i}{36}}\sqrt[24]{\Delta}\left(\frac{\omega_1-\omega_2}{3}, \omega_2\right). \end{aligned}\right. \tag{6}\]
On the left we have just those radical expressions adjoint to level three that we recognized as congruence moduli in I, \Go{en-f-I-663}{p. 663}.

Starting from the corresponding equations (5) of the preceding section, we get a group of formulas of a substantially different kind for \(n=5, 7\).

For \(n=5\), using I, \Go{en-f-I-640}{p. 640} (5), we find at once: \NFolio{II}{67}\[\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta^5(\omega_1, \omega_2)}=\left(\frac{\tau}{\Delta}\right)^4=(125\zeta_1^6\zeta_2^6)^4,\]
from which, by taking the 24th root and using I, \Go{en-f-I-643}{p. 643} (1), we get the relations:
\[\sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta^5(\omega_1, \omega_2)}}=\sqrt{5}\zeta_1\zeta_2,\quad \sqrt[24]{\frac{\Delta(5\omega_1, \omega_2)}{\Delta^5(\omega_1, \omega_2)}}=-\mathsf{A}_0\FnM \tag{7}\]\FnT{We do not stop to say every time that when a root is extracted, an approximate calculation at \(\omega=i\infty\) is needed to determine the roots of unity that arise.}
The relation of the quantity in question to the division values of the preceding chapter also turns out to be interesting. Here we must use formulas (12) \Go{en-f-II-21}{p. 21} and (7) \Go{en-f-II-33}{p. 33}, and we find:
\[\sqrt[8]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta^5(\omega_1, \omega_2)}}=\frac{1}{\wp_{01}'\cdot\wp_{02}'},\quad \sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta^5(\omega_1, \omega_2)}}=\sigma_{01}\sigma_{02}. \tag{8}\]

The formulas to be derived along the same lines for \(n=7\) bear the closest resemblance to those we have just found; for example, without setting out the details of the calculation once again, we find:
\[\sqrt[24]{\frac{\Delta(7\omega_1, \omega_2)}{\Delta^7(\omega_1, \omega_2)}}=\mathsf{A}_0,\quad \sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{7}\right)}{\Delta^7(\omega_1, \omega_2)}}=-\sigma_{01}\sigma_{02}\sigma_{04}. \tag{9}\]

Later on we will see, in full generality, the relations just uncovered between the transformed \(\Delta\) and the division values. For prime order \(n=q\) we can already give the formulas without any calculation, thanks to the fact that the transformation polygon \(F_{\psi(q)}\) has only \emph{two} cusps, \(\omega=i\infty\) and \(\omega=0\). Indeed, if we put the \(q\)th power of \(\Delta(\omega_1, \omega_2)\) beneath the transformed quantity \(\Delta\left(\omega_1, \frac{\omega_2}{q}\right)\), we get a modular form of dimension \(12(q-1)\) that belongs to \(\Gamma_\psi\) and is finite and nonzero at one of the cusps, namely \(\omega=i\infty\). Now consider the 8th power of the product \(\wp_{01}'\wp_{02}'\ldots\wp_{0,\frac{q-1}{2}}'\); it has dimension \(-12(q-1)\), likewise belongs to \(\Gamma_\psi\), and is again finite and nonzero at \(\omega=i\infty\). But since both our quantities can vanish or become infinite only at the cusps of \(F_\psi\), their product, of dimension \emph{zero}, is a modular \emph{function} of \(\Gamma_\psi\), with just the \emph{one} cusp \(\omega=0\) of \(\Gamma_\psi\) left for all its zeros and points of discontinuity together; so it follows: \NFolio{II}{68}\[\left(\wp_{01}'\wp_{02}'\ldots\wp_{0,\frac{q-1}{2}}'\right)^8\cdot\frac{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}{\Delta^q(\omega_1, \omega_2)}=\text{const.}\]
Applying exactly the same argument to the corresponding \(\sigma\) product gives the two formulas, with numerical constants \(\varkappa\) and \(\varkappa'\):
\[\begin{aligned} \sqrt[8]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}{\Delta^q(\omega_1, \omega_2)}} & =\frac{\varkappa'}{\wp_{01}'\wp_{02}'\cdots\wp_{0,\frac{q-1}{2}}'}, \\ \sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}{\Delta^q(\omega_1, \omega_2)}} & =\varkappa\cdot\sigma_{01}\sigma_{02}\cdots\sigma_{0,\frac{q-1}{2}}. \end{aligned} \tag{10}\]
It would be easy to find the values of the constants \(\varkappa\), \(\varkappa'\) here as well by our familiar device of an approximate calculation at \(\omega=i\infty\); but this calculation would only take us still farther from the real aim of our present investigation.

\SecHead{\SecMark{2-4-2-s11}{§ 11. Further remarks on the formulas found for the transformed Δ}}{§ 11.}{Further remarks on the formulas found for the transformed \(\Delta\).}
In vol. I, \Go{en-f-I-623}{p. 623} ff., we studied the modular forms \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\), \(\sqrt[12]{\Delta}\) and recognized them as congruence moduli of levels 3, 4 and 12. Now the formulas of the preceding section, in which only congruence moduli appear, naturally suggest considering the twenty-fourth root of the discriminant \(\sqrt[24]{\Delta}\) as well. In \(\omega_1\), \(\omega_2\), \(\sqrt[24]{\Delta}\) has dimension \(\left(-\frac{1}{2}\right)\) and so, for a start, is no longer a single-valued function of \(\omega_1\), \(\omega_2\) (even under our standing assumption that \(\omega\) stays in the upper half-plane). It is, of course, very easy to restrict \(\omega_1\), \(\omega_2\) so that \(\sqrt[24]{\Delta}\) depends in a single-valued way on the restricted variables. Suppose, for example, that we cut the \(\omega_2\)-plane along the positive real axis and do not let \(\omega_2\) cross this cut. Under this restriction, as is easy to see, not only \(\sqrt[24]{\Delta}\) but every \(\sqrt[n]{\Delta}\), as well as \(\log\Delta\), becomes a single-valued function of \(\omega_1\), \(\omega_2\); to see this we need only write \(\omega_2^{-12}\cdot\Delta(\omega, 1)\) for \(\Delta(\omega_1, \omega_2)\). If we then want to apply a modular substitution \NFolio{II}{69}\[\omega_1'=\alpha\omega_1+\beta\omega_2,\quad \omega_2'=\gamma\omega_1+\delta\omega_2\tag{1}\]
by letting the variables move from \(\omega_1\), \(\omega_2\) to \(\omega_1'\), \(\omega_2'\) along a continuous path, without \(\omega_2\) crossing the cut or \(\omega\) crossing its real axis, \emph{we will get a corresponding formula:}
\[\sqrt[n]{\Delta}(\alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=e^{\frac{2\nu\pi i}{n}}\sqrt[n]{\Delta}(\omega_1, \omega_2), \tag{2}\]
\emph{where \(\nu\) is an integer, to be taken modulo \(n\), uniquely determined by \(\alpha\), \(\beta\), \(\gamma\), \(\delta\).}

\emph{Yet the basic group-theoretic notions of the theory of moduli that have guided our reasoning throughout no longer apply in general to the formula \((2)\) found in this way.} If we compose (1) with a second modular substitution, assuming that \(n\) is not a divisor of 12, we are by no means free to compose the two corresponding formulas (2) as well, in the way we have long been used to, to get the effect of the third modular substitution. For when we apply the second modular substitution to \(\omega_1\), \(\omega_2\) in (2), restricting \(\omega_1\), \(\omega_2\) as indicated, the path traced by the argument \(\omega_2'=\gamma\omega_1+\delta\omega_2\) on the left will \emph{by no means} in general be subject to the same restriction, that it not cross the positive real axis of \(\omega_2\)\Fn{If, following Mr. Dedekind, we were to introduce the function \(\eta(\omega)=\sqrt{\frac{\omega_2}{2\pi}}\sqrt[24]{\Delta}\), single-valued in the \(\omega\) half-plane, then we could indeed once again compose the substitutions in the sense of the text. On the other hand, when a substitution is applied, this \(\eta\) generally changes by a factor depending on \(\omega\) as well, and that is precisely what would keep us from applying our basic group-theoretic notions consistently.}.

And so, within the modular group, we found normal subgroups of index \(n\) and level \(n\) \emph{only} for \(n=2,\penalty300  3,\penalty300  4,\penalty300  6,\penalty300  12\). For \(n=2, 3, 6\) they existed in both the homogeneous and the inhomogeneous \(\Gamma\), but for \(n=4\) and 12 only in the homogeneous one; for all other levels \(n\) there were no longer any \emph{normal} groups of index \(n\). If, then, we mean to set the bounds of our investigations where the structure of the modular group sets them, we will leave \(\sqrt[24]{\Delta}\), and likewise \(\sqrt[8]{\Delta}\), out of consideration. This is all the more remarkable because at this point the traditional theory of elliptic functions goes one step further. Indeed, \NFolio{II}{70}as we shall indicate in a little more detail in a moment, it also considers the \emph{eighth} root of the discriminant \(\sqrt[8]{\Delta}\), which no longer fits into the domain of our group-theoretic study of single-valued functions. But that the means at our disposal in this more restricted domain are suited to giving a full and appropriate account of all the questions and points of view that arise in the theory of transformations will be borne out, in particular, by what we do in the following chapters.

None of this, however, need stop us from briefly giving the main result of earlier investigations of \(\sqrt[n]{\Delta}\), since it is closely connected with the results we found above. For \(n=8\), the number \(\nu\) that occurs in (2) was determined in all essentials by Hermite's earlier investigations\Fn{Liouville's Journal, série 2, vol. 3 (1858).}, which start from the linear transformation of the \(\vartheta\) functions; for general \(n\), the number \(\nu\) was studied by Dedekind\Fn{See his discussion, cited in I, \Go{en-f-I-628}{p. 628}, in Riemann's Werken p. 438 ff.}; for \(n=24\) we have already given detailed references in I, \Go{en-f-I-628}{p. 628}. It turned out that only for \(n=8\), and thus for \(n=24\), could an expression for \(\nu\) be found in which, besides integral rational functions of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), no higher number-theoretic functions enter than a Legendre symbol appearing as a factor; for the other \(n\) this did not seem possible. With the help of the ideas about non-congruence moduli developed in I, \Go{en-f-I-664}{p. 664} ff.\Fn{Cf. in particular the theorem printed in italics in I, \Go{en-f-I-668}{p. 668}.}, this must put the formulas of the preceding section in a new light. If, for example, we apply the two transformations of order \(q\), \(\omega'=q\omega\) and \(\omega'=\frac{\omega}{q}\), the \emph{quotient} of the two quantities
\[\sqrt[n]{\Delta}(q\omega_1, \omega_2),\quad \sqrt[n]{\Delta}(\omega_1, q\omega_2)\]
will again be accessible to our way of looking at things, since it is a modular function \emph{adjoint} to level \(q\). \emph{But taken on its own, as can be shown, it is a congruence modulus only if \(n=24\) or \(n\) is a divisor of that number;} this does indeed agree with all the formulas found in the preceding section.

The considerations before us also prompt a few remarks about what we did in \Go{en-2-4-2-s9}{§ 9}. There we saw the extraordinary simplicity of the prime-order polygons \(F_{\psi(q)}\), \NFolio{II}{71}which had only two cusps. In consequence, the closed surfaces \(F_{\psi(q)}\) had only two points \(c\), at one of which the corresponding function \(\Delta(q\omega_1, \omega_2):\Delta(\omega_1, \omega_2)\) was zero to order \((q-1)\), and at the other infinite to the same order, whereas everywhere else it was finite and nonvanishing. Notice \emph{that this very same simplicity is also found for orders \(n=q^2\), but for no others}\Fn{The explanations given here and later concerning prime squares are due to the \Sp{editor}.}. Indeed, the easiest way to make \(F_{\psi(q^2)}\) is to arrange \(q\) polygons \(F_{\psi(q)}\) in a row; \(F_{\psi(q^2)}\) then has, besides the cusps \(i\infty\), 0, the \((q-1)\) further cusps
\[\omega=\pm\frac{1}{q},\quad \pm\frac{1}{2q},\quad \ldots,\quad \pm\frac{1}{\frac{q-1}{2}\cdot q}.\]
But the latter correspond to the representatives \(A=D=q\), \(0<B<q\); so at all of them \(\Delta(q^2\omega_1, \omega_2):\Delta(\omega_1, \omega_2)\) is finite and nonvanishing by (3) \Go{en-f-II-63}{p. 63}. Since, on the other hand, for all other \(n\) there are further cusps with \(A\gtrless D\), we note the theorem: \emph{Only if the order \(n\) is a prime \(q\) or the square of one will the function on the closed \(F_\psi\)}
\[\Delta(n\omega_1, \omega_2):\Delta(\omega_1, \omega_2)\]
\emph{have just \Sp{one} zero and \Sp{one} point of discontinuity, each of order \((n-1)\).}

Now for the orders \(n\) thus characterized, follow the quantity
\[\sqrt[n-1]{\frac{\Delta(n\omega_1, \omega_2)}{\Delta(\omega_1, \omega_2)}} \tag{3}\]
on the surface \(F_\psi\). It will be an unbranched function on the surface \(F_\psi\) with a simple zero and a simple point of discontinuity, but after traversing a period path it will in general have changed by a factor that is an \((n-1)\)th root of unity\Fn{Such quantities are called root functions of the surface; cf., for example, on the surface \(p=1\), the functions \(\tau_{\lambda,\mu}\) given under (2) in I, \Go{en-f-I-158}{p. 158}.}. The factor that comes in need not always be a primitive \((n-1)\)th root of unity. Now suppose in particular that \(F_\psi\) has genus \(p=0\). Since there are then no period paths at all, (3) is single-valued on \(F_\psi\) and plainly gives us a principal function of that surface. In this case, then, (3) is a Hauptmodul of \(\Gamma_\psi\) and hence also a congruence modulus. From the remarks above on the roots of \(\Delta\) we will accordingly \NFolio{II}{72}conclude that \((n-1)\) is a divisor of 24. It follows that among prime orders only \(q=2,\penalty300  3,\penalty300  5,\penalty300  7,\penalty300  13\) can belong to genus \(p=0\), and among prime squares only \(q^2=4, 9, 25\). This is indeed in agreement with what was said at the end of \Go{en-2-4-2-s5}{§ 5} (\Go{en-f-II-52}{p. 52}).

\SecHead{\SecMark{2-4-2-s12}{§ 12. Introduction of the form-theoretic transformation equations adjoint to level one}}{§ 12.}{Introduction of the form-theoretic transformation equations adjoint to level one.}
The transformation equation for \(\Delta\) at order \(n\), set up in general under (6) \Go{en-f-II-54}{p. 54}, was a resolvent of level \(n\) of the lowest degree, namely \(\psi(n)\). For convenience, so that we have modular functions on its left-hand side, we divide by \(\Delta^\psi(\omega_1, \omega_2)\), and the equation takes the form:
\[x^\psi+G_1(J)\cdot x^{\psi-1}+\cdots+G_\psi(J)=0. \tag{1}\]
Here \(G_\nu\) is a polynomial in \(J\) of degree at most \(\nu\) (in particular, \(G_\psi\) is easily seen to be a constant), while the roots of (1) are the quotients of the transformed discriminant by the original one. Despite its dimension zero, we will still call equation (1) a form-theoretic transformation equation.

The formulas of \Go{en-2-4-2-s9}{§ 9} (\Go{en-f-II-64}{p. 64}) give us some most remarkable results about the nature of equation (1). Let us take in turn some of the particular values \(n\) used there, beginning with \(n=5\). Equation (1) is irreducible in the domain of rationality \(J\); \emph{but if we substitute \(\tau^4\) for \(x\) according to \((5)\) p. \(64\), we get a reducible equation, for indeed the resolvent for \(\tau\) set up earlier in} I, \emph{p. \(639\)}\Fn{Recall that in the meantime we have changed the sign of the Hauptmodul \(\tau\) from that in vol. I.},
\[(\tau^2+10\tau+5)^3-1728J\tau=0,\tag{2}\]
\emph{must occur as a factor} (the others can be derived from it by repeatedly applying the operation \(\tau'=i\tau\)). The same procedure can be repeated once more, as we already did in vol. I, \Go{en-f-I-640}{p. 640}: the substitution \(\tau=z^3\) again made (2) reducible, \emph{except that this time we had to extend the domain of rationality, namely to \(\sqrt[3]{J}\).} One of the three resulting factors was written: \NFolio{II}{73}\[z^6+10z^3-12\sqrt[3]{J}z+5=0, \tag{3}\]
where of course \(\sqrt[3]{J}\) is understood to be uniquely fixed among the three possibilities. Taking its degree \(\psi(n)\) to be the first essential attribute of a transformation equation, let us sum up this argument in the following theorem, which for now is only provisional: \emph{For a transformation of order five there are transformation equations also for}
\[\tau=\sqrt[4]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta(\omega_1, \omega_2)}},\quad z=\sqrt[12]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{5}\right)}{\Delta(\omega_1, \omega_2)}},\tag{4}\]
\emph{though the latter is based on the domain of rationality \(\sqrt[3]{J}\).} The further step to the 24th root, however, is \emph{not} permissible, as we shall see.

We find much the same situation, though not quite the same, for \(n=7\). Here, following (5) \Go{en-f-II-64}{p. 64}, we make the substitution \(x=\tau^6\) in (1) and get a reducible equation of degree 48, which splits into six irreducible equations. One of these is our resolvent (3) in I, \Go{en-f-I-745}{p. 745}:
\[(\tau^4+14\tau^3+63\tau^2+70\tau-7)^2-1728(J-1)\tau=0. \tag{5}\]
If we now put \(\tau=z^2\), we again get reducibility, and one of the two resulting irreducible equations is:
\[z^8+14z^6+63z^4+70z^2+24\sqrt{3}\sqrt{J-1}\cdot z-7=0. \tag{6}\]
The result, then, is this: \emph{For a transformation of order seven there are transformation equations also for}
\[\tau=\sqrt[6]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{7}\right)}{\Delta(\omega_1, \omega_2)}},\quad z=\sqrt[12]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{7}\right)}{\Delta(\omega_1, \omega_2)}}; \tag{7}\]
\emph{for the latter, however, the domain of rationality must be extended to \(\sqrt{J-1}\).}

Finally, for a transformation of order thirteen the last formula (5) \Go{en-f-II-64}{p. 64} gives:
\[\tau_{13}=\sqrt[12]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{13}\right)}{\Delta(\omega_1, \omega_2)}}. \tag{8}\]
\emph{Here, then, there is a transformation equation for the \Sp{twelfth} root \((8)\), and no extension of the domain of rationality of \((1)\) is required.}

\NFolio{II}{74}Equations of degree \(\psi\) for the transformed roots of \(\Delta\), such as those we have now found, we will call in general \emph{transformation equations adjoint to level one}. Comparing with vol. I, we see that for \(n=5\) and 7 they give the simplest resolvents of degree \(\psi\) that exist for these levels. All the more reason, then, to use the transformation of the roots of \(\Delta\) to find suitable resolvents of degree \(\psi\) for more general levels as well. In this connection let us add at once the following result for \(n=25\), which follows directly from the preceding section. In the case \(n=25\) the transformation polygon \(F_\psi\) is of genus \(p=0\), and as the corresponding Hauptmodul we have:
\[\tau_{25}=\sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{25}\right)}{\Delta(\omega_1, \omega_2)}}. \tag{9}\]
\emph{So for \(n=25\) there is a transformation equation even for the \(24\)th root of the discriminant, and here too no extension of the original domain of rationality is required.}

\SecHead{\SecMark{2-4-2-s13}{§ 13. Fundamental theorems on the existence of the transformation equations adjoint to level one in the cases n=q and n=q²}}{§ 13.}{Fundamental theorems on the existence of the transformation equations adjoint to level one in the cases \(n=q\) and \(n=q^2\).}
The various results of the preceding section can easily be brought into a single account. We will give it here by settling the question of the existence of these equations completely for prime order \(q\) and for prime-square order \(q^2\). In doing so we will make essential use of the equation
\[\sqrt[8]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{n}\right)}{\Delta^n(\omega_1, \omega_2)}}=\frac{\varkappa}{\wp_{01}'\wp_{02}'\cdots\wp_{0,\frac{n-1}{2}}'}\tag{1}\]
that we proved for primes \(n=q\) at the end of the tenth section (\Go{en-f-II-68}{p. 68})\Fn{This formula shows directly that the transformation equation for \(\sqrt[8]{\overline{\Delta}}:\sqrt[8]{\Delta^n}\) is a resolvent of the division equation for the \(\wp'\), as we pointed out earlier (\Go{en-f-II-53}{p. 53}).}. Later we will prove it for odd numbers \(n\) in general; for now it is enough to see that it also holds in the case \(n=q^2\). This is \NFolio{II}{75}easy because of the simple shape of the polygon \(F_{\psi(q^2)}\) (cf. \Go{en-f-II-70}{p. 70} above). Use the familiar rules to see how an individual division value \(\wp_{0\mu}'\) behaves at the cusp \(\pm\frac{1}{\nu q}\) of the polygon, and you will readily see that the product in the denominator of (1) vanishes at that point of the polygon to order \(\frac{q^2-1}{8}\). On the left we can write:
\[\sqrt[8]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q^2}\right)}{\Delta^{q^2}(\omega_1, \omega_2)}}=\Delta^{-\frac{q^2-1}{8}}\cdot\sqrt[8]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q^2}\right)}{\Delta(\omega_1, \omega_2)}},\]
and the second factor on the right remains finite and nonzero at the point in question. We again have all we need to conclude that the left-hand side of (1), multiplied by the \(\wp'\) product, gives a function on \(F_{\psi(q^2)}\) that neither vanishes nor becomes infinite on this polygon.

Now let \(g\) be a primitive root of \(q^2\), and let \(n\) be either the number \(q\) or \(q^2\). The operation \(V\),
\[V:\quad \omega_1'\equiv g^{-1}\omega_1,\quad \omega_2'\equiv g\omega_2, \Mod{n},\tag{2}\]
then has period \(\varphi(n)\), or period \(\frac{1}{2}\varphi(n)\) as an inhomogeneous substitution, and together with \(S\) it leads in the familiar way to \(\Gamma_\psi\). With this in mind, let us arrange the product \(P_n\) in the denominator on the right of (1) as follows in the two cases \(n=q\) and \(n=q^2\):
\[P_q=\prod_{\nu=0}^{\frac{1}{2}\varphi(q)-1}\wp_{0,g^\nu}',\quad P_{q^2}=\prod_{\nu=0}^{\frac{q^2-q}{2}-1}\wp_{0,g^\nu}'\prod_{\nu'=0}^{\frac{q-3}{2}}\wp_{0,g^{\nu'}q}', \tag{3}\]
where on the left the division values are those belonging to \(n=q\), and on the right those belonging to \(n=q^2\).

After these preparations we return to our main question, and first note that in I, l. c., we had already replaced the resolvents (3), (6) \Go{en-2-4-2-s12}{§ 12} by ones that, to be sure, no longer had dimension zero in \(\omega_1\), \(\omega_2\), but did not require any extension of the original domain of rationality \(g_2\), \(g_3\). This now amounts simply to using the roots of \(\Delta\left(\omega_1, \frac{\omega_2}{n}\right):\Delta^n(\omega_1, \omega_2)\) in place of those of \(\Delta\left(\omega_1, \frac{\omega_2}{n}\right):\Delta(\omega_1, \omega_2)\). Since \(n\) is odd, \NFolio{II}{76}\[\sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{n}\right)}{\Delta^n(\omega_1, \omega_2)}}\tag{4}\]
falls within the scope of our considerations as a single-valued modular form; in general, however, we cannot take a further root.

To decide now on general grounds whether transformation equations of the kind in question exist, we must look at how the quantity (4) and its powers behave under the modular substitutions. We assume \(q>3\), since the case \(q=3\) can indeed be taken as settled by our earlier investigations of particular cases. We first discuss the third power of the quantity (4), which by (1), apart from a numerical factor, is identical with the reciprocal of the product \(P_q\) or \(P_{q^2}\) given under (3). As we can see, the operation \(S\) changes neither \(P_q\) nor \(P_{q^2}\). It is another matter with the operation \(V\) written in (2): under this operation \(\wp_{0,g^\nu}'\) goes over to \(\wp_{0,g^{\nu+1}}'\), and since
\[g^{\frac{1}{2}\varphi(q)}\equiv -1, \Mod{q},\quad g^{\frac{1}{2}\varphi(q^2)}\equiv -1, \Mod{q^2},\]
while on the other hand we always have
\[\wp_{0,-1}'=-\wp_{0,1}',\]
applying \(V\) changes the sign of the product \(P_q\) but leaves \(P_{q^2}\) unchanged: \emph{Under \(\Gamma_\psi\) the third power of the modulus \((4)\) remains unchanged when \(n=q^2\), whereas when \(n=q\) it is only the sixth power, not already the third, that remains unchanged.}

To deal with the eighth power of the quantity (4), we go back to formula (14) proved in I, \Go{en-f-I-627}{p. 627}, and apply an operation belonging to \(\Gamma_\psi\), for which \(\frac{\gamma}{n}\) is therefore an integer. We see at once that the eighth power in question acquires the factor
\[\varrho^{\left(\alpha^2+\left(\frac{\gamma}{n}\right)^2\right)\left(\alpha\beta n+\frac{\gamma}{n}\delta\right)-n(\alpha^2+\gamma^2)(\alpha\beta+\gamma\delta)},\tag{5}\]
and here, since by assumption \(n\) is relatively prime to 3, the exponent is always an integer divisible by 3.

Putting these together, we find:

\emph{For prime-square order \(n=q^2\) the quantity \((4)\) remains completely unchanged under \(\Gamma_{\psi(q^2)}\), whereas for prime order \(n=q\) it is only the square of the quantity now under consideration that remains unchanged under the corresponding \(\Gamma_{\psi(q)}\).}

\emph{Accordingly, for prime-square order there are transformation equations \NFolio{II}{77}for the \(24\)th root of the discriminant}\Fn{For \(n=9\) an equation for the 8th root, as is easily seen, takes its place.}, \emph{but for prime order itself we get them only for the \(12\)th root.}

It hardly needs saying that of course there are transformation equations also for all roots whose degrees divide 24 or 12, respectively. Let us add, finally, that if we always start from the quotient of the transformed discriminant by the \(n\)th power of the original one, the coefficients of all these transformation equations come out rational in \(g_2\) and \(g_3\). --- Some of the particular theorems of the preceding section have thus been brought under general rules\Fn{The function-theoretic proof given in the text for the transformation equations for the roots of \(\Delta\), including in particular the treatment of the prime squares \(q^2\), is due to the \Sp{editor}; we do not bring together the extensive literature on our subject until the end of this chapter.}.

\SecHead{\SecMark{2-4-2-s14}{§ 14. Form of the transformation equations for the roots of Δ}}{§ 14.}{Form of the transformation equations for the roots of \(\Delta\).}
Before looking more closely at the outward form of the transformation equations for the roots of \(\Delta\), we give a very simple form-theoretic theorem that will also play a fundamental role in many investigations in the next part. It states: \emph{An integral rational function \(G(g_2, g_3)\) of \(g_2\), \(g_3\) that becomes proportional to \(r^\nu\) at \(\omega=i\infty\) contains the factor \(\Delta^\nu\).} Indeed, choose two nonnegative integers \(\alpha\), \(\beta\) as small as possible so that the dimension of \(g_2^\alpha g_3^\beta G\) becomes a multiple of 12, say \(-12\lambda\), and divide by \(\Delta^\lambda\). We get a \emph{polynomial} in \(J\) which, by its behavior at \(\omega=i\infty\), has degree \((\lambda-\nu)\) in \(J\). Thus the equation
\[\frac{g_2^\alpha g_3^\beta G(g_2, g_3)}{\Delta^\lambda}=\frac{G'(g_2, g_3)}{\Delta^{\lambda-\nu}}\]
holds identically; for that very reason the function \(G'\) must be divisible by \(g_2^\alpha g_3^\beta\), and we get
\[G(g_2, g_3)=\Delta^\nu G''(g_2, g_3), \tag{1}\]
where \(G''\) now plainly tends to a finite, nonvanishing limit at \(\omega=i\infty\).

With this theorem established, we consider first the more important case of a transformation of prime order \(n=q\). The simplest resolvents come from taking the highest possible root \NFolio{II}{78}of \(\Delta\); so we go straight to the twelfth. We write:
\[x=\sqrt[12]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}{\Delta^q(\omega_1, \omega_2)}},\tag{2}\]
and note that by (1) \Go{en-f-II-74}{p. 74}, \(\frac{1}{x}\) and hence its conjugates are \emph{integral} algebraic modular forms. Thus \(x^{-1}\) satisfies an equation of degree \(\psi=(q+1)\) whose coefficients are \emph{integral} functions of \(g_2\), \(g_3\). In particular, we readily recognize in its constant term, apart from a multiplicative constant, the power \(\frac{\psi(q-1)}{12}=\left(\frac{q^2-1}{12}\right)\) of \(\Delta(\omega_1, \omega_2)\). It follows at once: \emph{The quantity \((2)\) is a root of the equation:}
\[x^{q+1}+\frac{G_1(g_2, g_3)}{\Delta^{\lambda_1}}x^q+\cdots+\frac{G_q(g_2, g_3)}{\Delta^{\lambda_q}}x+c\Delta^{-\frac{q^2-1}{12}}=0, \tag{3}\]
\emph{in whose coefficients the \(G_i\) are integral rational functions of \(g_2\), \(g_3\); we take out of the \(G\) any factors \(\Delta\) that may at first occur, after which the \(G\) converge to a finite, nonvanishing limit at \(\omega=i\infty\), while the integral exponents \(\lambda\leqq\frac{q^2-1}{12}\).} The resolvent of degree \((q+1)\) and level \(q\) thus found is the most favorable one we have yet encountered. For \(q=5\) and 7 it gives exactly the resolvents of degrees six and eight that we assigned to these levels in I, \Go{en-f-I-640}{p. 640} (7) and \Go{en-f-I-747}{p. 747} (4) as the simplest resolvents there are.

To turn equation (3) into one of dimension zero, substitute
\[y=x\Delta^{\frac{q-1}{12}}=\sqrt[12]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}{\Delta(\omega_1, \omega_2)}},\tag{4}\]
and for \(y\) we find the equation:
\[y^{q+1}+\frac{G_1(g_2, g_3)}{\Delta^{\lambda_1-\frac{q-1}{12}}}\cdot y^q+\cdots+\frac{G_q(g_2, g_3)}{\Delta^{\lambda_q-q\cdot\frac{q-1}{12}}}\cdot y+c=0. \tag{5}\]
Here we plainly have to distinguish cases for \(q\) modulo 12: for \(q\equiv 1, \Mod{12}\) the coefficients of (5) are rational in \(g_2\), \(g_3\); but if \(q\equiv 5, 7\) or, finally, 11, then \(\sqrt[3]{\Delta}\), \(\sqrt{\Delta}\), or, finally, both \(\sqrt[3]{\Delta}\) and \(\sqrt{\Delta}\) occur as well, respectively. Since the coefficients, however, have dimension zero and the denominator contains only a power of \(\Delta\), it follows: \emph{For \(q\equiv 1,\penalty300  5,\penalty300  7,\penalty300  11,\penalty300  \Mod{12}\),} \NFolio{II}{79}\emph{the coefficients of \((5)\) are rational and integral, respectively, in \(J\), \(\sqrt[3]{J}\), \(\sqrt{J-1}\), or, finally, in \(\sqrt[3]{J}\) and \(\sqrt{J-1}\) taken together.} In this way a number of further individual properties of the equations of \Go{en-2-4-2-s12}{§ 12} have been brought under general rules.

Finally, let us mention a third form of equation (3), which comes from the substitution
\[z=x\Delta^{\frac{q}{12}}=\sqrt[12]{\Delta\left(\omega_1, \frac{\omega_2}{q}\right)}.\tag{6}\]
We get
\[z^{q+1}+\Delta^{\frac{q}{12}-\lambda_1}G_1z^q+\Delta^{2\frac{q}{12}-\lambda_2}G_2z^{q-1}+\cdots+c\Delta^{\frac{q+1}{12}}=0, \tag{7}\]
and what matters here is that the exponents \(\frac{\nu q-12\lambda_\nu}{12}\) of \(\Delta\) must all be \emph{positive}, since \(z\) is an \emph{integral} algebraic modular form. To put (7) in a slightly more convenient form, we determine the integer \(\varkappa_\nu\) by the conditions
\[\nu q-12\lambda_\nu\equiv\varkappa_\nu, \Mod{12},\quad 0\leqq\varkappa_\nu<12\tag{8}\]
and at the same time write \(\Delta^{\frac{\nu q-12\lambda_\nu-\varkappa_\nu}{12}}G_\nu(g_2, g_3)=G_\nu'(g_2, g_3)\); (7) then becomes:
\[z^{q+1}+\Delta^{\frac{\varkappa_1}{12}}G_1'z^q+\Delta^{\frac{\varkappa_2}{12}}G_2'z^{q-1}+\cdots+c\Delta^{\frac{q+1}{12}}=0. \tag{9}\]

The \((\nu+1)\)th coefficient \(\Delta^{\frac{\varkappa_\nu}{12}}G_\nu'\) has dimension \(-\nu\) in \(\omega_1\), \(\omega_2\); so if \(G_\nu'\) has dimension \(-\delta_\nu\), we have the equation \(\delta_\nu=\nu-\varkappa_\nu\). This gives us an interesting form-theoretic setup for (9), and in particular it matters that all the \(G_\nu'\) for which \(\delta_\nu\) is not one of the numbers \(0,\penalty300  4,\penalty300  6,\penalty300  8,\penalty300  \ldots\) must vanish identically. Thus, for example, in the case \(q=12h+5\) we get the initial values \(\varkappa_1=5\), \(\varkappa_2=10\), \(\varkappa_3=3\), and so on, \(\delta_1=-4\), \(\delta_2=-8\), \(\delta_3=0\), and so on, and at once find the following setup, rewritten in the form (3):
\[\begin{aligned} & x^{q+1}+\frac{\alpha}{\Delta^{3h+1}}x^{q-2}+\frac{\beta g_2}{\Delta^{5h+2}}x^{q-4}+\frac{\gamma}{\Delta^{6h+2}}x^{q-5}+\frac{\delta g_2}{\Delta^{8h+3}}x^{q-7} \\ & \quad +\frac{\varepsilon}{\Delta^{9h+3}}x^{q-8}+\frac{\zeta g_2^2}{\Delta^{10h+4}}x^{q-9}+\frac{\eta g_2}{\Delta^{11h+4}}x^{q-10}+\cdots \\ & \quad\quad +\frac{\vartheta}{\Delta^{12h^2+10h+2}}=0, \end{aligned} \tag{10}\]
where \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) are numerical factors. In the simplest \NFolio{II}{80}case \(h=0\) we find our old resolvent of degree six again; it did indeed have the form (cf. I, \Go{en-f-I-640}{p. 640} (7)):
\[x^6+\frac{\alpha}{\Delta}x^3+\frac{\beta g_2}{\Delta^2}x+\frac{\gamma}{\Delta^2}=0. \tag{11}\]
To calculate the numerical coefficients in (10), we could again use the same rules that we set out for the division equations and so on. For now, though, we will save further examples for the next part, where we will meet these resolvents again with new means at our disposal and from a broader point of view.~---

It is easy to fill in what changes in the argument just given when \(n=q^2\). Here, first of all, we must take
\[x=\sqrt[24]{\frac{\Delta\left(\omega_1, \frac{\omega_2}{q^2}\right)}{\Delta^{q^2}(\omega_1, \omega_2)}}\tag{12}\]
as a root of a resolvent of degree \((q^2+q)\), with the single exception of \(q=3\). The coefficients of this resolvent are rational in \(g_2\), \(g_3\) and have the same form that we already saw in (3). Since \(q^2\equiv 1\Mod{24}\), the coefficients of the resolvent of dimension zero corresponding to (5) are \emph{integral rational functions of \(J\), with no need to distinguish cases.} For \(q^2=25\), incidentally, the explicit equation in this last form follows at once, by (9) \Go{en-f-II-74}{p. 74}, from the relations that Mr. Gierster calculated l. c. for this order.

\SecHead{\SecMark{2-4-2-s15}{§ 15. Historical notes on the transformation equations adjoint to level one}}{§ 15.}{Historical notes on the transformation equations adjoint to level one.}
Messrs. Kiepert and Klein were led to consider the transformation equations (3) and so on from different directions at about the same time. Among Mr. Kiepert's papers (which start from the theory of doubly periodic functions and make extensive use of equations (10) \Go{en-f-II-68}{p. 68} and of analogous relations), the first to mention is the one on \emph{Auflösung der Gleichungen fünften Grades} (Göttinger Nachrichten 1878 or also Crelle's Journal vol. 87), which treats the case \(n=5\), followed by three papers, “\emph{Zur Transformationstheorie der elliptischen Functionen}” (Crelle's Journal vol. 87 and 88, 1879; vol. 95, \NFolio{II}{81}1883), on the case of an arbitrary prime. In the paper “\emph{Über Teilung und Transformation der elliptischen Functionen}” (Math. Ann. vol. 26, 1885), already mentioned on \Go{en-f-II-9}{p. 9} of this volume, Mr. Kiepert extends his investigations to the general equations that take the place of equation (5) for an arbitrary degree of transformation, and in particular develops the theory of the equations (12) that arise in the case of a prime square. Among Klein's writings, besides the one mentioned at the beginning of the chapter (which gives all the arguments presented above for the cases \(n=5, 7, 13\)), there is also a letter addressed to Mr. Brioschi, dated Dec. 30, 1878\Fn{Reprinted in the Rendiconti del Istituto Lombardo of January 2, 1879, and in the Math. Ann. vol. 15, p. 86--88. Mr. Brioschi had given preliminary investigations of these equations shortly before, in the ninth volume of the Annali di matematica (ser. 2): “\emph{Sopra una classe di equazioni modulari}”\Qm{24} (Nov. 1878). Incidentally, the transformation equation of degree eight for \(n=7\), both in its original form given on \Go{en-f-II-61}{p. 61} and in the form (6) \Go{en-f-II-73}{p. 73}, was first published by Mr. Klein in two notes presented to the Erlangen Society in March and May 1878.}\Qt{24}{“On a class of modular equations”}, in which Mr. Klein discusses in particular the form-theoretic setup we just made in connection with equation (9) and also gives the equation for \(n=11\) for the first time\Fn{In the papers cited, Mr. Kiepert gave a long series of further numerical examples: in vol. 87 and 95 of the Journal, the equations (5) for \(n=17\), 19 and 23, and in vol. 26 of the Annalen, equation (12) for \(n=25\) and 49.}. The ideas touched on in this letter were then worked out by Mr. Hurwitz in his often-cited paper “\emph{Grundlagen einer independenten Theorie der elliptischen Modulfunctionen und Theorie der Multiplicatorgleichungen erster Stufe}” (Math. Ann. 18, 1881). He considers equation (5) there for arbitrary \(n\) relatively prime to 12; but in contrast to the arguments we have just given, his method is to study how the original and transformed twelfth roots of the discriminant, \(\sqrt[12]{\Delta}\), behave under arbitrary modular substitutions. In particular, this brings out the behavior of the transformation equation for \(J=0\) and \(J=1\). --- The name “multiplier equation of level one,” which appears in the title of Hurwitz's paper and is also used by Mr. Klein, refers to the fact that, in a transformation of order \(n\) of the elliptic integral of the first kind in Weierstrass form, once the integral is normalized by including the factor \(\sqrt[12]{\Delta}\), the quotient \(\sqrt[12]{\frac{\overline{\Delta}}{\Delta}}\) does indeed take on the role of the “multiplier.” \NFolio{II}{82}We cannot go further into this way of looking at things here, since it is foreign to the guiding ideas of our account; it must suffice to refer to Klein's paper in vol. 14 of the Mathematische Annalen and, for the analogous equations in Jacobi's theory, to the textbooks on elliptic functions\Fn{Cf. in particular Königsberger, \emph{Vorlesungen über die Theorie der elliptischen Functionen,} Leipzig 1874, and Joubert's monograph, \emph{Sur les équations qui se rencontrent\Qm{25} dans la théorie de la transformation des fonctions elliptiques,} Paris 1876. The latter work was the first to mention the special behavior of prime squares in this theory.}\Qt{25}{“On the equations encountered in the theory of the transformation of elliptic functions”}. Mr. Klein calls these latter equations multiplier equations of level two in the sense of our general group-theoretic scheme. We shall, moreover, as already noted, meet these equations again in the next part and learn essential properties of them for which we do not yet have an approach. There we will also have all the means we need to generalize equation (5), which, of course, concerns only transformations of prime order, to arbitrary orders \(n\).

We called the transformation equation (9) for the twelfth root of \(\Delta\) adjoint to level one; strictly speaking, it is an equation of the \emph{twelfth} level. But if we give this point its due weight, we arrive at the theorem that under certain circumstances there can also be transformation equations of degree \(\psi\) for moduli of higher level, and that they sometimes turn out simpler than the equations of level one. We are led to the same observation by the theory of Jacobi's multiplier equations, which we have just touched on in passing. With this point of view to guide us, we will now have to consider systematically the transformation of order \(n\) at a \emph{higher} level.

\clearpage
\UnitStart{2-4-3}{3}{IV, 3. General foundations for the transformation of order n of arbitrary modular functions}{4}
\NFolio{II}{83}\ChapNo{Chapter 3.}\ChapTitle{General foundations for the transformation of order \(n\) of arbitrary modular functions.}
When we extend transformation of order \(n\) to higher levels, and more generally to algebraic modular functions and modular forms, the relations we encounter fall into so many different patterns that this chapter is devoted almost entirely to considering them in general. To begin with, we take the algebraic moduli to be transformed as arbitrary. We must then characterize in general, in the theory of groups and in the theory of functions, the quantities that arise from their transformation and the relations that hold for them. Naturally the congruence moduli familiar from vol. I will have to receive particular attention here; but we postpone their individual study, which will aim in particular at setting up transformation equations for congruence moduli of higher level, until the next chapter. The chief foundation for the work of this chapter, which, by the way, was only recently carried out in full by the \Sp{editor}, lies in the discussion in abstract group theory in \Go{en-2-4-3-s3}{§§ 3} and 4. That discussion may well have some interest for its general significance alone. Two subgroups of finite index in a group have in turn a subgroup of finite index in common, and in the two sections just mentioned we are to describe in general and exhaustively what happens here. As far as we know, this has not been done before, despite the fundamental importance of the question for all of group theory. There is another reason why the investigations in this chapter may be of particular interest in their own right. They give us a general scheme that accommodates as special cases, alongside other, new modular equations connected with the theory of the regular solids, the modular equations for the roots of \(k\), \(k'\), which have been studied repeatedly and in detail since Jacobi in the \NFolio{II}{84}theory of elliptic functions, as well as the modular equations introduced by Schläfli and others for the roots of \(kk'\). As we have already said, we shall go into these in detail only in the next chapter.

\SecHead{\SecMark{2-4-3-s1}{§ 1. General character of a transformed modular function}}{§ 1.}{General character of a transformed modular function.}
Let \(z(\omega)\) be an arbitrarily chosen algebraic modular function, and let the subgroup \(\Gamma_\mu\) of finite index \(\mu\) consist of all modular substitutions that take \(z(\omega)\) into itself. On the polygon \(F_\mu\), let \(z(\omega)\) be a function of valence \(\nu\), and let us further assume explicitly that this function \(z(\omega)\) cannot be transformed into itself by any linear substitutions of \(\omega\) other than the modular substitutions that make up \(\Gamma_\mu\). Let a system of representatives of this subgroup be
\[1,\quad V_1,\quad V_2,\quad \ldots,\quad V_{\mu-1}, \tag{1}\]
and finally let the algebraic relation between \(z\) and \(J\) be given by
\[z^\mu+R_1(J)\cdot z^{\mu-1}+\cdots+R_\mu(J)=0.\tag{2}\]
If we clear the denominators of the \(R(J)\) in (2) by multiplying by a suitable quantity \(G(J)\), then in the new form of the relation the degree in \(J\) is \(\nu\).

For now we deal only with \emph{proper} transformations of order \(n\), but we want to introduce them at once in their most general form. We write:
\[R(\omega)=\frac{a\omega+b}{c\omega+d},\quad ad-bc=n, \tag{3}\]
\emph{where \(a\), \(b\), \(c\), \(d\) are to be any four integers with determinant \(n\), but with no divisor common to all four.} Applying substitution (3) to \(z(\omega)\) gives the transformed modulus
\[z'(\omega)=z\left(\frac{a\omega+b}{c\omega+d}\right), \tag{4}\]
which, like \(z(\omega)\) itself, is a \emph{single-valued} function of \(\omega\) in the upper half-plane. If we now set \(J'(\omega)=J(R(\omega))\), then (2) and the preceding chapter (\Go{en-f-II-54}{p. 54}) give us the two equations
\[\begin{gathered} z'^\mu+R_1(J')\cdot z'^{\mu-1}+\cdots+R_\mu(J')=0, \\ J'^\psi+G_1(J)\cdot J'^{\psi-1}+\cdots+G_\psi(J)=0, \end{gathered}\]
in the second of which \(J\) and \(J'\) both reach degree \(\psi\). If we now eliminate \(J'\) from these two equations, then by \NFolio{II}{85}Bézout’s theorem on the degree of the resultant of two algebraic equations we find a relation:
\[z'^{\mu\psi}+r_1(J)\cdot z'^{\mu\psi-1}+\cdots+r_{\mu\psi}(J)=0. \tag{5}\]
We shall call its left-hand side \(f(z', J)\) for short. If we write the left-hand side of (5) as a polynomial in \(z'\) and \(J\), its degree in \(J\) is \(\nu\psi\).

By (5), \(z'\) is an algebraic function of \(J\); since \(z'\) is also single-valued in \(\omega\), \emph{we see at once that the transformed modulus \(z'(\omega)\) is an algebraic modular function}, whose group we may call \(\Gamma_{\mu'}\). \emph{Its index \(\mu'\) is \(\leqq \mu\psi\), according as the relation found in} (5) \emph{is irreducible or reducible.} We shall have to look at this last point in more detail; first, one more general consideration:

Since \(z'\) reaches degree \(\mu\psi\) in (5), we can start from \(z(\omega)\) and use transformation of order \(n\) in the way specified to construct \(\mu\psi\) modular functions in all, and, as we shall see in a moment, \(\mu\psi\) that are in general distinct. In other words: \emph{If we divide all the transformations} (3) \emph{into classes, putting in the same class just those \(R(\omega)\), \(R'(\omega)\), \(\ldots\) whose numerical values are relatively equivalent with respect to \(\Gamma_\mu\) for any choice of \(\omega\), then there are altogether \(\mu\psi\) classes.} Now the roots of the equation we used a moment ago,
\[z'^{\mu}+R_1(J')\cdot z'^{\mu-1}+\cdots=0,\]
are clearly \(z(V_0R(\omega))\), \(z(V_1R(\omega))\), \(\ldots\), \(z(V_{\mu-1}R(\omega))\), with the \(V\) as in (1). So for these \(\mu\psi\) classes we have a \emph{system of representatives} in
\[V_iR^{(k)}(\omega),\quad i=0, 1, \ldots, \mu-1;\quad k=0, 1, \ldots, \psi-1,\tag{6}\]
provided that \(R\), \(R'\), \(\ldots\), \(R^{(\psi-1)}\) give one of the systems of representatives fixed in the previous chapter for transformation of order \(n\) at level one.

These considerations carry over at once to modular forms, and here it is convenient to argue as follows. Suppose, for example, that the algebraic modular form \(z(\omega_1, \omega_2)\) belongs to a homogeneous \(\Gamma_\mu\) and is defined by
\[z^{\mu}+R_1(g_2, g_3)\cdot z^{\mu-1}+\cdots+R_\mu(g_2, g_3)=0. \tag{7}\]
Applying the transformation \(R^{(k)}\) turns (7) into
\[z'^{\mu}+R_1(g_2^{(k)}, g_3^{(k)})\cdot z'^{\mu-1}+\cdots+R_\mu(g_2^{(k)}, g_3^{(k)})=0, \tag{8}\]
and for the \(\psi\) values of \(k\) we have \NFolio{II}{86}\(\psi\) such equations in all. Multiplying them gives an equation symmetric in the \(\psi\) pairs of quantities \(g_2^{(k)}\), \(g_3^{(k)}\); its coefficients are therefore modular forms of level one and, as such, rational functions of \(g_2\), \(g_3\). Thus we get the equation corresponding to (5),
\[z'^{\mu\psi}+r_1(g_2, g_3)\cdot z'^{\mu\psi-1}+\cdots+r_{\mu\psi}(g_2, g_3)=0, \tag{9}\]
which we again denote, this time by \(f(z'; g_2, g_3)=0\). The conclusions already drawn from (5) apply to it too. If, moreover, the coefficients of (7) are integral, so are those of (9). Since (5), too, could have been derived from (2) just as (9) was from (7), we see at once: \emph{An \Sp{integral} modular function or form always transforms into another \Sp{integral} modular function or form of the same kind.} Of course, this is also easy to see by looking directly at the \(z'\).

\SecHead{\SecMark{2-4-3-s2}{§ 2. Group of the transformed modulus z'. Reducibility of the relation f(z', J)=0}}{§ 2.}{Group of the transformed modulus \(z'\). Reducibility of the relation \(f(z', J)=0\).}
The relation \(f(z', J)=0\) of the previous section, or, more generally, the equation \(f(z'; g_2, g_3)=0\), is reducible under certain circumstances. We now want to look into this more closely. In any case, certain \(\psi\) modular substitutions turn relation (8) of \Go{en-2-4-3-s1}{§ 1} into the \(\psi\) conjugate relations, and from a single \(z'\) we thus get \(\psi\) conjugates at once. Naturally these \(\mu\) systems of \(\psi\) moduli \(z'\) each may then turn out to be conjugate to one another within certain sets, or even all together, so we have this preliminary theorem: \emph{If the relation in question is not irreducible, it splits into irreducible factors whose degrees in \(z'\) are divisible by \(\psi\).}

To study this equation more closely in the domain of rationality \(g_2\), \(g_3\) or \(J\), we consider in particular the modulus
\[z'(\omega)=z(R_0(\omega))=z(n\omega). \tag{1}\]
This does narrow our inquiry for the moment, but it will not be hard to see the general situation from here. If the modular substitution \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) is to transform the function (1) into itself, then by the equation
\[z\left(\frac{\alpha\cdot n\omega+\beta n}{\frac{\gamma}{n}\cdot n\omega+\delta}\right)=z(n\omega)\]
\NFolio{II}{87}and by our assumptions about \(z\), \(\gamma\) must be divisible by \(n\). There is then the further condition that the substitution
\[v=\begin{pmatrix} \alpha, & \beta n \\ \gamma n^{-1}, & \delta \end{pmatrix}\tag{2}\]
must belong to \(\Gamma_\mu\). On the other hand, if \(v'\) is an operation of \(\Gamma_\mu\) that also satisfies \(\beta\equiv 0\Mod{n}\), then transforming by \(R_0\) gives us, in \(R_0^{-1}v'R_0\), a modular substitution belonging to \(z'(\omega)\).

Thus, to find the whole group belonging to \(z'(\omega)\), we go back to the congruence group of level \(n\) denoted by \(\Gamma_\psi'\), which is characterized by \(\beta\equiv 0\). Let \(\Gamma_\nu'\) be the common subgroup of \(\Gamma_\psi'\) and \(\Gamma_\mu\). Its index \(\nu\) is clearly a common multiple of \(\mu\) and \(\psi\), say
\[\nu=\varkappa\cdot\frac{\mu\psi}{\tau}, \tag{3}\]
where \(\tau\) is the greatest common divisor of \(\mu\) and \(\psi\), while \(\varkappa\) is an integer not specified further, for which, however, it is very easy to establish the bound \(0<\varkappa\leqq\tau\). As we can see, a polygon \(F_{\varkappa\cdot\frac{\mu\psi}{\tau}}'\) belonging to the group we have found can be built out of \(\frac{\varkappa\mu}{\tau}\) polygons \(F_\psi'\), or out of \(\frac{\varkappa\psi}{\tau}\) polygons \(F_\mu\).

If we now transform by \(R_0\), each polygon \(F_\psi'\) by itself becomes a polygon \(F_\psi\) of the group \(\Gamma_\psi\) defined by \(\gamma\equiv 0\Mod{n}\): \(F_\psi=R_0(F_\psi')\). In general, of course, the resulting polygon is by no means yet made up of a number of \emph{undivided} modular triangles. \emph{In contrast, note for later that \(F_\mu'=R_0(F_\mu)\) does not in general also become the polygon of a subgroup of the modular group;} in fact, only the operations of \(\Gamma_\psi'\) have the property that transforming them by \(R_0\) yields modular substitutions again. If we now transform \(F_{\varkappa\cdot\frac{\mu\psi}{\tau}}'\), then by what we have just worked out we get a transformed polygon \(F_{\varkappa\cdot\frac{\mu\psi}{\tau}}=R_0(F_{\varkappa\cdot\frac{\mu\psi}{\tau}}')\) made up of \(\frac{\varkappa\mu}{\tau}\) polygons \(F_\psi\). \emph{But by our argument at the beginning, this is the polygon of the group belonging to \(z'(\omega)\), and the group is thus a subgroup}
\[\Gamma_{\varkappa\cdot\frac{\mu\psi}{\tau}}=R_0^{-1}\Gamma_{\varkappa\cdot\frac{\mu\psi}{\tau}}'R_0\tag{4}\]
\NFolio{II}{88}\emph{of index \(\varkappa\cdot\frac{\mu\psi}{\tau}\).} It is immediately clear that this \(\Gamma_{\varkappa\cdot\frac{\mu\psi}{\tau}}\) is a subgroup of index \(\frac{\varkappa\mu}{\tau}\) in \(\Gamma_\psi\). But as we have said, \(R_0^{-1}\Gamma_\mu R_0\), by contrast, is not a subgroup of the modular group\Fn{Unless we are in the special case where the group \(\Gamma_\mu\) is contained in \(\Gamma_\psi'\).}; and it is by no means always obvious that there is a \(\Gamma_\mu'\) that stands in the same relation to the group (4) (that is, contains it as a subgroup) as \(\Gamma_\mu\) does to \(\Gamma_{\varkappa\cdot\frac{\mu\psi}{\tau}}'\).

An immediate consequence of our argument is this: \emph{\(z'(\omega)\) is one of \(\varkappa\cdot\frac{\mu\psi}{\tau}\) mutually conjugate modular functions or forms. If \(\varkappa=\tau\), then \(f(z', J)=0\) or \(f(z'; g_2, g_3)=0\) is therefore irreducible; if \(\varkappa<\tau\), an irreducible factor of degree \(\varkappa\cdot\frac{\mu\psi}{\tau}\) splits off from \(f\), and setting it equal to zero gives the equation for \(z'\).}

But if we are to determine more precisely the value of the number \(\varkappa\) that occurs here (and to do so at once for all the irreducible factors of \(f\)), we must now pause for the promised digression into general group theory.

\SecHead{\SecMark{2-4-3-s3}{§ 3. Digression on a general principle of group theory: the case of normal subgroups}}{§ 3.}{Digression on a general principle of group theory: the case of normal subgroups.}
The common subgroup of the two groups \(\Gamma_\mu\) and \(\Gamma_\psi'\) played a fundamental part just now, as we have seen. But to say more about this subgroup, let us first make clear in general what happens when we have to find the common subgroup of two subgroups \(\Gamma_{\mu_1}\), \(\Gamma_{\mu_2}\) of the modular group. The argument we need, as already noted, has quite general significance for the theory of infinite groups.

Our question is very easily settled if \(\Gamma_{\mu_1}\) and \(\Gamma_{\mu_2}\) are both \emph{normal} in the whole group, as we shall assume to begin with. Let the operations of \(\Gamma_{\mu_1}\) be denoted by 1, \(v_1\), \(v_2\), \(\ldots\), and those of \(\Gamma_{\mu_2}\) by 1, \(w_1\), \(w_2\), \(\ldots\). Since \(\Gamma_{\mu_i}\) is normal, we always have:
\[v_gw_h=w_hv_i,\quad w_kv_l=v_lw_m. \tag{1}\]
Using the equivalence sign introduced for a normal subgroup in I, \Go{en-f-I-321}{p. 321}, we get from (1), for the \NFolio{II}{89}particular substitutions in these formulas, on treating the \(w\) and the \(v\) as equivalent to 1 in the two cases:
\[v_g\sim v_i, (\text{with respect to }\Gamma_{\mu_2});\quad w_k\sim w_m, (\text{with respect to }\Gamma_{\mu_1}).\FnM\tag{2}\]\FnT{This inference rests on the theorem stated in italics in I, p. 320 (bottom).}
Let \(\Gamma_{\mu_1}\) and \(\Gamma_{\mu_2}\) together generate the group \(\Gamma_\tau\), whose index \(\tau\) is in any case a common divisor of \(\mu_1\), \(\mu_2\). By (1) every substitution in \(\Gamma_\tau\) can be put in the form \(v_iw_k\), and since
\[V^{-1}v_iw_kV=V^{-1}v_iV\cdot V^{-1}w_kV=v_lw_m,\]
\emph{\(\Gamma_\tau\), too, is a normal subgroup of the whole group.} If the classes\Fn{Cf. I, \Go{en-f-I-360}{p. 360} ff.} of \(\Gamma_{\mu_1}\) and \(\Gamma_{\mu_2}\) are \(m_1\) and \(m_2\), respectively, we see at once that the class \(t\) of \(\Gamma_\tau\) is a common divisor of \(m_1\) and \(m_2\). In particular, \emph{if \(m_1\), \(m_2\) are relatively prime, then \(\Gamma_\tau\) is the whole group;} and further, \emph{if \(\Gamma_{\mu_1}\) is a congruence group but \(\Gamma_{\mu_2}\) is not restricted by congruences, then again \(\Gamma_\tau\) is the whole group.} Otherwise \(\Gamma_\tau\) would have to be a congruence group, since it contains \(\Gamma_{\mu_1}\), and at the same time would have to contain the non-congruence group \(\Gamma_{\mu_2}\).

Let the group \(\Gamma_\tau\) reduce to the finite group \(G_{\frac{\mu_1}{\tau}}\) with respect to \(\Gamma_{\mu_1}\), and to \(G_{\frac{\mu_2}{\tau}}\) with respect to \(\Gamma_{\mu_2}\). In symbols:
\[\Gamma_\tau\sim G_{\frac{\mu_1}{\tau}}, (\text{with respect to }\Gamma_{\mu_1});\quad \Gamma_\tau\sim G_{\frac{\mu_2}{\tau}}, (\text{with respect to }\Gamma_{\mu_2}). \tag{3}\]
A system of representatives of \(\Gamma_\tau\) with respect to \(\Gamma_{\mu_1}\) gives the substitutions of \(G_{\frac{\mu_1}{\tau}}\). If we have first chosen \(v_iw_k\) as one of these substitutions, we can afterward replace it by \(w_k\) because \(v_iw_k\sim w_k\) (with respect to \(\Gamma_{\mu_1}\)). Similarly we can make up a system of representatives of \(\Gamma_\tau\) with respect to \(\Gamma_{\mu_2}\) entirely of operations \(v\), and so we may, in particular, take the operations of our two groups \(G\) to be:
\[\left\{\begin{aligned} &G_{\frac{\mu_1}{\tau}}: 1, w_1, w_2, \ldots, w_{\frac{\mu_1}{\tau}-1}, \\ &G_{\frac{\mu_2}{\tau}}: 1, v_1, v_2, \ldots, v_{\frac{\mu_2}{\tau}-1}. \end{aligned}\right. \tag{4}\]

Let \(\Gamma_\nu\) be the common subgroup of \(\Gamma_{\mu_1}\) and \(\Gamma_{\mu_2}\). It too is normal, and its class is the least common \NFolio{II}{90}multiple of \(m_1\) and \(m_2\). With respect to \(\Gamma_\nu\), \(\Gamma_\tau\) reduces to a finite \(G_{\frac{\nu}{\tau}}\), whose operations we take to be a system of representatives of \(\Gamma_\tau\) with respect to \(\Gamma_\nu\). Here note that an arbitrary operation \(w_gv_h\) of \(\Gamma_\tau\) satisfies the following equivalences:
\[w_gv_h\sim w_iv_l\;(\text{with respect to }\Gamma_{\mu_1}),\quad w_gv_h\sim w_mv_k\;(\text{with respect to }\Gamma_{\mu_2});\]
in the first, \(w_i\) is a definite operation from the first row of (4), and in the second, \(v_k\) is a definite operation from the second row of (4). But \(v_l\) and \(w_m\) can be chosen arbitrarily, so we take \(v_l=v_k\) and \(w_m=w_i\). Then
\[w_gv_h\sim w_iv_k\;(\text{with respect to }\Gamma_{\mu_1}, \Gamma_{\mu_2}), 0\leqq i, k<\frac{\mu_1}{\tau}\text{ respectively }\frac{\mu_2}{\tau}, \tag{5}\]
and conversely, for four substitutions from the rows of (4),
\[w_iv_k\sim w_rv_s\;(\text{with respect to }\Gamma_{\mu_1}, \Gamma_{\mu_2})\]
necessarily implies the equations \(i=r\) and \(k=s\). Thus when we form all \(\frac{\mu_1\mu_2}{\tau^2}\) products \(w_iv_k\), we have formed precisely a system of representatives of \(\Gamma_\tau\) with respect to \(\Gamma_\nu\). So we arrive at the concluding theorem: \emph{The common subgroup of \(\Gamma_{\mu_1}\) and \(\Gamma_{\mu_2}\) is a subgroup \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) of index \(\frac{\mu_1\mu_2}{\tau}\), normal in the whole group.}

Let us add at once a series of geometric explanations, which are essential for making our group-theoretic arguments easier to grasp.

The whole group reduces with respect to the normal \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) to a finite group \(G_{\frac{\mu_1\mu_2}{\tau}}\). We can conveniently picture its operations arranged in a parallelepipedal scheme. Take, for example, a rectangular coordinate system, as we have indicated here in \Go{en-fig-2-003}{Fig. 3}. On the positive \(x\)-axis we can mark \(w_0=1\) at the origin and then the other \(\left(\frac{\mu_1}{\tau}-1\right)\) operations \(w_1\), \(w_2\), \(\ldots\), \(w_{\frac{\mu_1}{\tau}-1}\) at equal intervals. \NFolio{II}{91}Next, in the same way, mark \(v_1\), \(v_2\), \(\ldots\), \(v_{\frac{\mu_2}{\tau}-1}\) on the positive \(y\)-axis. The \(\frac{\mu_1\mu_2}{\tau^2}\) operations \(w_iv_k\) of \(G_{\frac{\mu_1\mu_2}{\tau^2}}\) now find their places in the \(xy\)-plane; moreover, as we can see, they satisfy the condition:
\[w_iv_k\sim v_kw_i, \left(\text{with respect to }\Gamma_{\frac{\mu_1\mu_2}{\tau}}\right).\]
Let a system of representatives of the whole group with respect to \(\Gamma_\tau\) be given by 1, \(u_1\), \(u_2\), \(\ldots\), \(u_{\tau-1}\). Mark these \(\tau\) operations in the same way on the \(z\)-axis, and we have indeed arranged the \(\frac{\mu_1\mu_2}{\tau}\) operations \(w_iv_ku_l\) of \(G_{\frac{\mu_1\mu_2}{\tau}}\) on a plan we can take in at a glance, in the shape of a parallelepiped.

\Figure{2-003}{Fig.~3.}
If we reduce the whole group \(\Gamma\) with respect to \(\Gamma_{\mu_1}\), we get the \(G_{\mu_1}\) of the operations \(w_iu_l\) in the \(xz\)-plane of the scheme. If we reduce \(\Gamma\) with respect to \(\Gamma_{\mu_2}\), we get the \(G_{\mu_2}\) of the operations \(v_ku_l\) in the \(yz\)-plane. Finally, if we reduce \(\Gamma\) with respect to \(\Gamma_\tau\), we get the \(G_\tau\) of the operations \(u_l\) on the \(z\)-axis\Fn{In the rectangular coordinate system of \Go{en-fig-2-003}{Fig. 3}, all these reductions now appear as simple projections onto coordinate planes or axes.}. In contrast, as we indicated a moment ago, the operations in the \(xy\)-plane and on the \(x\)- and \(y\)-axes form the subgroups \(G_{\frac{\mu_1\mu_2}{\tau^2}}\), \(G_{\frac{\mu_1}{\tau}}\), and \(G_{\frac{\mu_2}{\tau}}\), corresponding in that order to the groups we have just considered, \(\Gamma_\tau\), \(\Gamma_{\mu_2}\), \(\Gamma_{\mu_1}\), with respect to \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\).

We must now use the picture we have just drawn to settle our group-theoretic question in full.

\SecHead{\SecMark{2-4-3-s4}{§ 4. Group-theoretic digression continued: the case of non-normal subgroups}}{§ 4.}{Group-theoretic digression continued: the case of non-normal subgroups.}
If we are given two non-normal\Fn{The discussion that follows, by the way, is quite general and covers at once the case in which one or even both of the given subgroups are normal.} subgroups of the modular group \(\Gamma\), then to settle our question about the part common to the two we go back to the theorem that inside every subgroup of finite index there is a \NFolio{II}{92}subgroup normal in the whole group and likewise of finite index (cf. I, \Go{en-f-I-327}{p. 327}). Keeping all the notation of the previous section, we thus take \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) and \(\Gamma_{\frac{\mu_2}{\sigma_2}}\) as the two given groups, with \(\Gamma_{\mu_1}\) and \(\Gamma_{\mu_2}\) as the corresponding normal subgroups. Of course \(\sigma_1\), \(\sigma_2\) are divisors of \(\mu_1\), \(\mu_2\) respectively, and in general we will choose these normal subgroups so that their indices are as low as possible. For what follows, however, this is not essential.

The common part of \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) and \(\Gamma_{\frac{\mu_2}{\sigma_2}}\) contains \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\). Instead of considering the group we want at once, let us first find the finite group to which it reduces with respect to \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\). Now \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) reduces with respect to \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) to a \(G_{\frac{\sigma_1\mu_2}{\tau}}\). Here we must picture more precisely where the \(\frac{\sigma_1\mu_2}{\tau}\) operations of this group lie in the scheme of the previous section. Since \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) contains \(\Gamma_{\mu_1}\), the \(\frac{\sigma_1\mu_2}{\tau}\) operations of \(G_{\frac{\sigma_1\mu_2}{\tau}}\) will fill exactly \(\sigma_1\) transverse lines of our scheme parallel to the \(y\)-axis. Looked at the other way, this means: \emph{With respect to \(\Gamma_{\mu_1}\), \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) reduces to a \(G_{\sigma_1}\) of \(\sigma_1\) operations \(w_iu_k\), all of which therefore lie in the \(xz\)-plane and form a subgroup of the \(G_{\mu_1}\) that lies there, to which the whole group \(\Gamma\) reduces with respect to \(\Gamma_{\mu_1}\).} We already know \(G_{\frac{\mu_1}{\tau}}\sim\Gamma_{\mu_2}\) (with respect to \(\Gamma_{\mu_1}\)) as a subgroup of this \(G_{\mu_1}\), and from now on we denote by \(G_{\frac{\sigma_1}{s_1}}\) the common subgroup of \(G_{\sigma_1}\) and \(G_{\frac{\mu_1}{\tau}}\). It consists of those operations \(w_iu_k\) of \(G_{\sigma_1}\) in which, in particular, \(u_k=1\). We then claim: \emph{If \(G_{\sigma_1}\) is now reduced also with respect to \(\Gamma_{\mu_2}\), it gives a subgroup \(G_{s_1}\) of the \(G_\tau\) that fills the \(z\)-axis of our scheme. Draw lines parallel to the \(x\)-axis through the \(s_1\) points occupied by \(G_{s_1}\) on the \(z\)-axis, and on each of them lie \(\frac{\sigma_1}{s_1}\) operations of \(G_{\sigma_1}\).}

To prove this claim, take the equivalence
\[w_gu_h\cdot w_iu_k\sim w_lu_m, (\text{with respect to }\Gamma_{\mu_1})\]
and use the equation \(u_hw_i=w_nu_h\), which holds in any case, to turn it into \NFolio{II}{93}\[u_hu_ku_m^{-1}\sim w_n^{-1}w_g^{-1}w_l, (\text{with respect to }\Gamma_{\mu_1}),\]
which, when reduced further with respect to \(\Gamma_\tau\), gives
\[u_hu_ku_m^{-1}\sim 1,\quad u_hu_k\sim u_m\;(\text{with respect to }\Gamma_\tau).\]
This is the basis for the theorem: Any two operations, one from each of two specified rows of the \(xz\)-plane, give, when composed in the prescribed order, an operation from a definite third row\Fn{Think of the \(z\)-axis as vertical, as \Go{en-fig-2-003}{Fig. 3} indicates. As is easy to see, the theorem just stated says only that \(G_{\frac{\mu_1}{\tau}}\) is a normal subgroup of \(G_{\mu_1}\).}. Now by an argument we have used several times before, we see that if a row of the \(xz\)-plane contributes to our \(G_{\sigma_1}\) at all, it contributes exactly \(\frac{\sigma_1}{s_1}\) operations, and no more. This proves our claim in full. While we are here, note also the following immediately evident definition of the group \(G_{s_1}\): \emph{If we reduce \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) with respect to the normal \(\Gamma_\tau\)} (without, of course, requiring \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) to contain \(\Gamma_\tau\)), \emph{we get the subgroup \(G_{s_1}\) of \(G_\tau\):}
\[\Gamma_{\frac{\mu_1}{\sigma_1}}\sim G_{s_1}, (\text{with respect to }\Gamma_\tau). \tag{1}\]

The same considerations apply in full to \(\Gamma_{\frac{\mu_2}{\sigma_2}}\), which we let reduce to the group \(G_{\frac{\sigma_2\mu_1}{\tau}}\) with respect to \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\), while with respect to \(\Gamma_\tau\) it is to give \(G_{s_2}\):
\[\Gamma_{\frac{\mu_2}{\sigma_2}}\sim G_{s_2}, (\text{with respect to }\Gamma_\tau). \tag{2}\]
The \(\frac{\sigma_2\mu_1}{\tau}\) operations of \(G_{\frac{\sigma_2\mu_1}{\tau}}\) completely fill a certain set of \(\sigma_2\) transverse lines of the scheme, parallel to its \(x\)-axis. There are \(\frac{\sigma_2}{s_2}\) such lines in each of the \(s_2\) horizontal planes indicated by the operations \(u\) of \(G_{s_2}\).

The common subgroup of \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) and \(\Gamma_{\frac{\mu_2}{\sigma_2}}\), the one we really want, clearly reduces with respect to \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) to the common subgroup of the \(G_{\frac{\sigma_1\mu_2}{\tau}}\) and \(G_{\frac{\sigma_2\mu_1}{\tau}}\) we have just considered. \NFolio{II}{94}Let \(G_t\), then, be the common subgroup of \(G_{s_1}\) and \(G_{s_2}\) (so that \(t\) is a common divisor of \(s_1\) and \(s_2\)). Then only in the \(t\) horizontal planes indicated by the operations of \(G_t\) will we find operations that belong both to \(G_{\frac{\sigma_1\mu_2}{\tau}}\) and to \(G_{\frac{\sigma_2\mu_1}{\tau}}\), and in each there are clearly \(\frac{\sigma_1\sigma_2}{s_1s_2}\) such operations. Thus \(G_{\frac{\sigma_1\mu_2}{\tau}}\) and \(G_{\frac{\sigma_2\mu_1}{\tau}}\) have a \(G_{\frac{t\sigma_1\sigma_2}{s_1s_2}}\) in common. And since \(\Gamma_{\frac{\mu_1\mu_2}{\tau}}\) is contained in both \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) and \(\Gamma_{\frac{\mu_2}{\sigma_2}}\), we arrive at the theorem: \emph{The common subgroup of the two given groups \(\Gamma_{\frac{\mu_1}{\sigma_1}}\) and \(\Gamma_{\frac{\mu_2}{\sigma_2}}\) is a \(\Gamma_{\frac{\mu_1\mu_2s_1s_2}{\sigma_1\sigma_2\tau t}}\) of finite index \(\frac{\mu_1\mu_2s_1s_2}{\sigma_1\sigma_2\tau t}\).}

In deriving this result, as we have already said, we did not assume that \(\Gamma_{\mu_1}\) and \(\Gamma_{\mu_2}\) were the largest subgroups normal in the whole group to be found in the two given groups. If it is convenient, then, we may take \(\Gamma_{\mu_1}\), \(\Gamma_{\mu_2}\) to be subgroups of this kind other than the largest, without changing the preceding argument or its result. Now if \(\Gamma_\tau\) is the whole group, the numbers \(s_1\), \(s_2\), \(t\), \(\tau\) each have the value 1, and so we have, for example, the following special theorems: \emph{If the classes of the two given subgroups are relatively prime to one another, or if one of the subgroups is a congruence group but the other is not, then the index of their common subgroup is the product of the indices of the two given groups.} It is in the cases \(\tau>1\), by contrast, that the ideas we have just developed come fully into play.

\SecHead{\SecMark{2-4-3-s5}{§ 5. Settling the question of conjugacy among the transformed moduli z'(ω)}}{§ 5.}{Settling the question of conjugacy among the transformed moduli \(z'(\omega)\).}
With the theorems we have now proved, we can easily finish the investigation of \Go{en-2-4-3-s1}{§§ 1}, 2. The question was how the left-hand side of the equation \(f(z', J)=0\) for the \(\mu\psi\) transformed moduli \(z'\) splits into irreducible factors\Fn{For brevity, we consider only modular functions here, not forms.}. \(\Gamma_\mu\) was the group of \(z(\omega)\); but to get at an arbitrary irreducible factor we must start from any \(\Gamma_\mu^{(i)}\) conjugate to \(\Gamma_\mu\), to which the modulus \(z_i(\omega)\) conjugate to \(z(\omega)\) belongs. The subgroup belonging to the modular function \(z_i(n\omega)\) had the same index as the common subgroup of \(\Gamma_\mu^{(i)}\) and \(\Gamma_\psi'\). To determine it, \NFolio{II}{95}let \(\Gamma_{\sigma\mu}\) denote the largest subgroup normal in the whole group that is contained in \(\Gamma_\mu^{(i)}\), and which is clearly the same for all \(\Gamma_\mu\), \(\Gamma_\mu'\), \(\ldots\). Next, as the normal subgroup contained in \(\Gamma_\psi'\) we take the principal congruence group of level \(n\), so that we must define the group \(\Gamma_\tau\) of the previous section here as the normal congruence group of level \(n\) of largest possible index that contains \(\Gamma_{\sigma\mu}\). Thus, to sum up, the notation of the previous section has the following special meaning here:
\[\sigma_1=\sigma,\quad \mu_1=\sigma\mu,\quad \sigma_2=\frac{1}{2}n\varphi(n),\quad \mu_2=\frac{1}{2}n\varphi\psi, \tag{1}\]
while in addition we are to have
\[\Gamma_\mu^{(i)}\sim G_{s_1^{(i)}},\quad \Gamma_\psi'\sim G_{s_2}\;(\text{with respect to }\Gamma_\tau),\tag{2}\]
and we denote the common subgroup of \(G_{s_1^{(i)}}\) and \(G_{s_2}\) by \(G_{t_i}\). An immediate application of the main theorem of the previous section gives: \emph{The irreducible factor of \(f(z', J)=0\) that \(z_i'\) satisfies has the following degree in \(z'\):}
\[\frac{\mu\psi s_1^{(i)}s_2}{\tau t_i}. \tag{3}\]

Thus whenever the group \(\Gamma_\mu\) of \(z(\omega)\) is subject to no restrictive congruence conditions with respect to \(n\), as happens in particular whenever the class \(m\) of \(\Gamma_\mu\) is relatively prime to the degree \(n\) of the transformation, we have \(\tau=1\) and for that very reason also \(s_1^{(i)}=s_2=t_i=1\). \emph{In all these cases the relation \(f(z', J)=0\) of degree \(\mu\psi\) is irreducible, or, in other words, all \(\mu\psi\) transformed modular functions \(z'(\omega)\) are conjugate to one another.}

By contrast, a wider range of possibilities arises \emph{whenever \(\Gamma_\mu\) is a subgroup of a congruence group of level \(n\).}

As an example of the latter case, suppose that \(\Gamma_\mu\) is the principal congruence group of level \(n\) itself. Then we have
\[\mu=\tau, s_1^{(i)}=t_i=1, s_2=\frac{1}{2}n\varphi(n),\]
and accordingly the relation \(f(z', J)=0\) splits into \(\psi\) irreducible equations of degree \(\frac{1}{2}n\varphi\psi\). In the special case \(n=2\) (where the numbers just given undergo a familiar modification), we have three relations of degree six; we shall find this confirmed later.

Suppose next, for example, that \(z(\omega)=\sqrt[8m]{\lambda}(\omega)\), where \(m\) is an arbitrary integer. We have three conjugate \(\Gamma_{48m}^{(i)}\) restricted modulo 16, in that they reduce to the three congruence groups modulo 16 \NFolio{II}{96}listed in I, \Go{en-f-I-666}{p. 666} (5). We choose \(n=8\) as the degree of the transformation, and can therefore take \(\Gamma_\tau\) to be the principal congruence group of level eight, \(\Gamma_{192}\). Now reduction with respect to \(\Gamma_{192}\), that is, taking the groups modulo 8, gives:
\[\left.\begin{aligned} \Gamma_{48m}&\sim G_8;\quad v\equiv\begin{pmatrix} a, & 0 \\ 2b, & a \end{pmatrix}, \\ \Gamma_{48m}'&\sim G_8';\quad v\equiv\begin{pmatrix} a, & 2b \\ 0, & a \end{pmatrix}, \\ \Gamma_{48m}''&\sim G_8'';\quad v\equiv\begin{pmatrix} a+2b, & -2b \\ 2b, & a-2b \end{pmatrix}, \end{aligned}\right\}\Mod{8},\]
where in each case we have given at once the operations in the particular \(G_8^{(i)}\). On the other hand,
\[\Gamma_{\psi(8)}'\sim G_{16};\quad v\equiv\begin{pmatrix} a, & 0 \\ b, & a \end{pmatrix}, \Mod{8},\]
so it follows that \(t_0=8\), \(t_1=2\), \(t_2=2\). An easy intermediate calculation gives this result: the relation of degree \(576\cdot m\) for the transformed \(\sqrt[8m]{\lambda}\) splits into six irreducible factors, four of degree \(48\cdot m\) and the last two of degree \(192\cdot m\).

\SecHead{\SecMark{2-4-3-s6}{§ 6. General remarks on the relation between z' and z. Exclusion of non-congruence moduli}}{§ 6.}{General remarks on the relation between \(z'\) and \(z\). Exclusion of non-congruence moduli.}
In what follows we assume that the class \(m\) of the modulus \(z(\omega)\) to be transformed is relatively prime to the degree \(n\) of the transformation. This makes the relation \(f(z', J)=0\) of degree \(\mu\psi\) irreducible. But as we have said, this irreducibility is with respect to the domain of rationality \(J\), and we now ask \emph{what factors \(f(z', J)\) splits into when we adjoin the original modular function \(z\) (or the modular form \(z\), if we are working with \(f(z'; g_2, g_3)\)).} We can easily put this question in purely group-theoretic terms, as follows. We previously determined a certain \(\Gamma_{\mu\psi}\) as the group of \(z(n\omega)\). Let \(\Gamma_{\mu\psi}^{(i)}\), conjugate to it, be the group belonging to an arbitrary root \(z_i'\) of \(f(z', J)=0\). Following the rules we have developed, we find the common subgroup \(\Gamma_{\mu\varkappa}^{(i)}\) of \(\Gamma_\mu\) and \(\Gamma_{\mu\psi}^{(i)}\) and note that its polygon \(F_{\mu\varkappa}^{(i)}\) can be put together out of \(\varkappa\) polygons \(F_\mu\). Here \(\varkappa\) is an integer that may well take different values for the different \(\Gamma_{\mu\varkappa}^{(i)}\). For \(\Gamma_\mu\), \((z, J)\) is a full system of moduli, so we conclude at once that \(z_i'\) satisfies an irreducible relation of degree \(\varkappa\) \NFolio{II}{97}\[z'^{\varkappa}+R_1(z, J)\cdot z'^{\varkappa-1}+\cdots+R_\varkappa(z, J)=0,\tag{1}\]
whose left-hand side is one of the factors of \(f(z', J)\). The other factors can be found in the same way by taking up the groups \(\Gamma_{\mu\psi}^{(i)}\) not yet accounted for by (1). If instead of \(z(\omega)\) we adjoin a conjugate modular function \(z(V(\omega))\), we can easily see that this makes no change at all in the form of the factors of \(f(z', J)\). Only the identity of the roots of each equation (1) may change, in that the \(\mu\psi\) moduli \(z'\) may now be grouped differently.

As we can see, we lay the foundation for solving the problem we have posed by finding the common subgroup of \(\Gamma_{\mu\psi}^{(i)}\) and \(\Gamma_\mu\). But at the same time we have settled in principle another question that will become particularly important later on. In the preceding chapter, the simplest transformation equations from a theoretical point of view were those that linked a transformed \(J'\) to the original \(J\). The corresponding task here is to find the algebraic relation \(F(z', z)=0\) that links \(z'\) to \(z\). For this, recall that the degree in \(J\) is \(\nu\) in relation (2) \Go{en-f-II-84}{p. 84} between \(z\) and \(J\), but \(\nu\psi\) in \(f(z', J)=0\), if \(z\) is a function of valence \(\nu\) on the polygon \(F_\mu\). \emph{Eliminating \(J\) from the two equations therefore gives a relation:}
\[z'^{\mu\nu\psi}+R_1(z)\cdot z'^{\mu\nu\psi-1}+\cdots+R_{\mu\nu\psi}(z)=0, \tag{2}\]
\emph{which every transformed \(z'\) satisfies as an algebraic function of the original;} when we clear the denominators of the functions \(R(z)\) on the left-hand side of (2) by multiplying, the degree in \(z\) will likewise be \(\mu\nu\psi\). We call the left-hand side of (2) in this last form \(F(z', z)\) and may again call \(F(z', z)=0\) a transformation equation.

The problem already mentioned that now arises is clearly this: \emph{to split \(F(z', z)\) into its irreducible factors.} If, as before, \(\Gamma_{\varkappa\mu}\) is the common subgroup of \(\Gamma_\mu\) and \(\Gamma_{\mu\psi}^{(i)}\), then on its polygon \(F_{\varkappa\mu}\) the two functions \(z_i'(\omega)\) and \(z(\omega)\) belonging to \(\Gamma_{\varkappa\mu}\) are each of valence \(\varkappa\nu\) and are thus linked by a relation:
\[z'^{\varkappa\nu}+R_1^{(i)}(z)\cdot z'^{\varkappa\nu-1}+\cdots+R_{\varkappa\nu}^{(i)}(z)=0, \tag{3}\]
which in the familiar sense is also of degree \(\varkappa\nu\) in \(z\). This \NFolio{II}{98}clearly gives us one of the irreducible factors of (2). To get an overview, let us begin by setting out the two extreme cases that can arise in this investigation. Clearly, the highest value \(\varkappa\) can take is \(\varkappa=\mu\psi\); \emph{in that case} (2) \emph{itself is already irreducible.} The lowest value of \(\varkappa\) is \(\psi\); it occurs if \(\Gamma_{\mu\psi}^{(i)}\) is contained in \(\Gamma_\mu\). If, in addition, \(\Gamma_\mu\) is a subgroup of genus \(p=0\) and \(z\) is a Hauptmodul for it, \emph{then} (3) \emph{is a relation of degree \(\psi\) in both \(z'\) and \(z\).} We have thus recovered the same simplicity that we already know from level one, and for that reason we shall very soon consider this case at length. First, though, let us develop a few more theorems meant to clear the ground for our inquiry by excluding non-congruence moduli.

If in particular \(W\) denotes the transformation \(\omega'=n\omega\), we can also put our question about the reducibility of (2) in terms of the common subgroup of \(\Gamma_\mu\) and \(W^{-1}\Gamma_\mu W\). For \(\Gamma_{\mu\psi}\) is, in fact, just the part common to the modular group \(\Gamma\) and the group \(W^{-1}\Gamma_\mu W\). Now if \(\Gamma_{\mu\psi}\) is a subgroup of \(\Gamma_\mu\), we shall say: \emph{The arithmetic character of \(\Gamma_\mu\) has been completely preserved under transformation by \(W\).} If \(\Gamma_\mu\) and \(\Gamma_{\mu\psi}\) are contained together in no group smaller than the whole group \(\Gamma\), the arithmetic character of \(\Gamma_\mu\) has been completely lost in the transformation by \(W\); in the cases in between, it has been preserved in part. For now, let us consider only the normal subgroups \(\Gamma_\mu\). Then we have the important theorem: \emph{For the principal congruence group \(\Gamma_\mu\) of level \(m\), which belongs to class \(m\), the arithmetic character is completely preserved under transformation by \(W\);} and we must add: \emph{We may take this to be a special property of that congruence group alone, one that does not seem to hold at all for normal non-congruence groups of class \(m\).}

The first theorem is immediately evident. Indeed, if
\[v=\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\equiv 1, \Mod{m},\]
then the congruence
\[v'=W^{-1}vW=\begin{pmatrix} \alpha, & n^{-1}\beta \\ n\gamma, & \delta \end{pmatrix}\equiv 1, \Mod{m} \tag{4}\]
clearly also holds, provided that \(v'\) is a modular substitution at all. It was a detailed study of particular transformation equations that suggested the latter theorem, which we have put forward as \NFolio{II}{99}probable. We can also start from the fact that the non-congruence group \(\Gamma_\mu\) is assumed to belong to class \(m\) and reason from there. Such arguments would make the theorem we have stated easier to understand; it seems, though, that a complete account is harder to give because we can say almost nothing but negative things about the arithmetic character of non-congruence groups. By contrast, the invariance we have actually established for the principal congruence group of level \(m\) under transformation by \(W\) gives us a basis on which to take our work an important step further; accordingly, from now on we restrict it to congruence groups alone.

\SecHead{\SecMark{2-4-3-s7}{§ 7. Study of the transformation equation for a congruence modulus z of arbitrary level}}{§ 7.}{Study of the transformation equation for a congruence modulus \(z\) of arbitrary level.}
In keeping with the restriction we have just made, from now on we take \(\Gamma_\mu\) to be an arbitrary congruence group of level \(m\), and, as before, take the degree \(n\) of the transformation to be relatively prime to \(m\). In this case \(\Gamma_{\mu\psi}\), like every \(\Gamma_{\mu\psi}^{(i)}\) conjugate to it, is a congruence group of level \(mn\). Indeed, \(\Gamma_\mu\) contains the principal congruence group of level \(m\), whose index we shall for the moment denote by \((m)\) to distinguish it more easily; hence \(\Gamma_{\mu\psi}\) contains the subgroup that \(\Gamma_{(m)}\) has in common with the congruence group \(\Gamma_{\psi(n)}\) of level \(n\). — Thus, when we want the subgroup common to \(\Gamma_\mu\) and \(\Gamma_{\mu\psi}^{(i)}\), we shall take the two normal subgroups denoted in \Go{en-2-4-3-s4}{§ 4} by \(\Gamma_{\mu_1}\) and \(\Gamma_{\mu_2}\) to be \(\Gamma_{(m)}\) and \(\Gamma_{(m\cdot n)}\) here. Then \(\Gamma_\tau\) coincides with \(\Gamma_{(m)}\), and reducing \(\Gamma_\mu\), \(\Gamma_{\mu\psi}^{(i)}\) with respect to \(\Gamma_\tau\) now means simply taking them modulo \(m\). Let
\[\Gamma_\mu\equiv G_s, \Mod{m}\tag{1}\]
and let \(v\equiv\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) be any operation of \(G_s\). As we know, we are still free to choose a modular substitution congruent to \(v\) modulo \(m\) whose second coefficient is divisible by \(n\). If we transform this substitution by \(W\), we get a substitution of \(\Gamma_{\mu\psi}\) that reduces modulo \(m\) to
\[v'\equiv W^{-1}vW\equiv\begin{pmatrix} \alpha, & \beta n^{-1} \\ \gamma n, & \delta \end{pmatrix}, \Mod{m},\tag{2}\]
\NFolio{II}{100}with the symbol \(n^{-1}\Mod{m}\) used in its usual sense. Thus all \(s\) operations \(v'\) that are distinct modulo \(m\) occur in the subgroup of \(G_{(m)}\) to which \(\Gamma_{\mu\psi}\) reduces modulo \(m\); by transforming this subgroup of \(G_{(m)}\) by \(W^{-1}\) we can easily prove that we get all its operations in this way. \emph{Thus we have the result:}
\[\Gamma_{\mu\psi}\equiv G_s'=W^{-1}G_sW, \Mod{m}, \tag{3}\]
\emph{and we can see very easily that \(G_s'\) is a subgroup of \(G_{(m)}\) holohedrically isomorphic to \(G_s\).} Let \(G_s''\), \(G_s'''\), \(\ldots\) be the groups conjugate to \(G_s'\) (within \(G_{(m)}\)); the remaining \(\Gamma_{\mu\psi}^{(i)}\) then reduce to these modulo \(m\).

Now suppose that the groups \(G_s\) and \(G_s^{(i)}\) within \(G_{(m)}\) have the subgroup \(G_{t_i}\) in common. Then by the rules of \Go{en-2-4-3-s4}{§ 4} the group \(\Gamma_\mu\) has in common with \(\Gamma_{\mu\psi}^{(i-1)}\) a subgroup of finite index
\[\frac{\mu^2\psi s^2}{(m)\cdot t_i}=\frac{\mu\psi s}{t_i}.\tag{4}\]
\emph{An irreducible factor of degree \(\frac{\nu\psi s}{t_i}\) in \(z'\) then splits off from the transformation equation \(F(z', z)=0\) of degree \(\mu\nu\psi\),} and we see at once \emph{that the degree of this factor in \(z\) also goes up to \(\frac{\nu\psi s}{t_i}\),} since \(z'\) has valence \(\nu\psi\) on the polygon of the group \(\Gamma_{\mu\psi}^{(i-1)}\). This also takes care of \(\frac{s}{t_i}\) of the subgroups \(G_s'\), \(G_s''\), \(\ldots\); we shall deal with the rest on the same principle to get all the irreducible factors of \(F(z', z)=0\).

Thus, as soon as \(m>1\), a great many different cases are possible for the reducibility of a transformation equation \(F(z', z)=0\) of level \(m\), and, as we can see, what matters first is the residue of the degree \(n\) of the transformation modulo \(m\); \emph{indeed, the irreducible factors of \(F(z', z)\) agree in number and degree for all degrees of transformation \(n\) that are congruent modulo \(m\).} For \(F(z', z)\) to have a factor of the lowest degree \(\nu\psi\), the corresponding number must be \(t_i=s\), and hence \(G_s^{(i)}=G_s\). Clearly this happens if and only if \(W\) transforms \(G_s\) into a group conjugate to it:
\[G_s'\equiv W^{-1}G_sW\equiv VG_sV^{-1}, \Mod{m}; \tag{5}\]
in this case, then, a certain transformation of \NFolio{II}{101}order \(n\), namely \(WV\), carries \(G_s\) into itself. For \(F(z', z)\) to split entirely into factors of degree \(\nu\psi\), all the \(G_s^{(i)}\) must turn out to be identical to one another and to \(G_s\): \emph{reduction to factors all of degree \(\nu\psi\) thus occurs only for those normal subgroups of level \(m\) that are permutable with \(W\).}

Whenever \(n\equiv 1\Mod{m}\), the isomorphic correspondence of \(G_{(m)}\) with itself indicated by \(G_{(m)}=W^{-1}G_{(m)}W\) is the identity, in which every operation of \(G_{(m)}\) corresponds to itself. If \(n\equiv -1\), we can get the same effect as transforming by \(W\) by using the modular substitution \(A\) of the second kind. Thus in the first case \(G_s\) is always conjugate to the \(G_s^{(i)}\); in the second there is conjugacy, if not already within \(G_{(m)}\), then at any rate within the extended \(\overline{G}_{2(m)}\). For \(n\gtrless 1, \Mod{m}\) we certainly cannot expect \(G_s\) to be conjugate to \(G_s'\) within \(G_{(m)}\) in general. But since these relations depend not just on the residue of \(n\) modulo \(m\) but very much on the particular nature of the \(G_s\) we are considering, we need to know the structure of \(G_{(m)}\) to treat our questions in general. So here we shall consider first of all \emph{the case of prime level \(m=q\),} where we can build on what we did in I, \Go{en-f-I-419}{p. 419} ff.

For \(m=q\) things are particularly simple because within \(G_{(q)}=G_{\frac{q(q^2-1)}{2}}\) two subgroups of the same structure are also conjugate in the vast majority of cases. In these cases our investigation need only find the subgroup that \(G_s\) has in common with each of its conjugate subgroups \(G_s\), \(G_s'\), \(G_s''\), \(\ldots\). Take, for example, the case of the cyclic \(G_q\) we set out in I, \Go{en-f-I-427}{p. 427}. The full relation \(F(z', z)=0\) is then of degree \(\nu\psi\cdot\frac{q^2-1}{2}\). Now, as we know, the \(\frac{q^2-1}{2}\) conjugate \(G_q\) coincide in sets of \(\frac{q-1}{2}\), so that for these groups we have \(s=t_i=q\) \emph{and thus get, to begin with, a total of \(\frac{q-1}{2}\) irreducible factors of degree \(\nu\psi\).} But, as we know, any one of \(G_q'\), \(G_q''\), \(\ldots\) has only the identity in common with \(G_q\), so for the remaining groups we must now put \(s=q\), \(t_i=1\). The factor still left in \(F(z', z)\), however, has degree \(\frac{q(q-1)}{2}\cdot\nu\psi\); \emph{it therefore splits into \(\frac{q-1}{2}\) irreducible factors of degree \(q\nu\psi\).} — If we want, perhaps, to \NFolio{II}{102}go on to consider the \((q+1)\) conjugate \(\Gamma_{q+1}\equiv G_{\frac{q(q-1)}{2}}, \Mod{q}\), notice that each \(G_{\frac{q(q-1)}{2}}\) contains altogether \(q\) conjugate \(G_{\frac{q-1}{2}}\), so that conversely each \(G_{\frac{q-1}{2}}\) always belongs to \emph{two} groups \(G_{\frac{q(q-1)}{2}}\) (cf. I, \Go{en-f-I-431}{p. 431}). We easily reach the result: \emph{The transformation equation \(F(z', z)=0\), which now has degree \((q+1)\nu\psi\) in \(z'\) (and in \(z\) as well), splits into two irreducible parts, of degrees \(\nu\psi\) and \(q\nu\psi\).}

If we want equations \(F(z', z)=0\) for which not a single irreducible factor drops to the lowest degree \(\nu\psi\), we must turn to subgroups of such a structure that there are several systems of them within \(G_{\frac{q(q^2-1)}{2}}\) that are not conjugate to one another. For example, for \(q=8h-1\) we had two systems of \(\frac{q(q^2-1)}{48}\) octahedral groups \(G_{24}\) each, which turned out to be conjugate within the extended \(\overline{G}_{2(q)}\) but not within \(G_{(q)}\) itself. Since \((-1)\) is a quadratic non-residue modulo \(q\), we can easily draw the conclusion: \emph{Only if the degree \(n\) of the transformation is a quadratic residue modulo \(q\) will one (and, as we can easily see, only one) irreducible factor of degree \(\nu\psi\) occur in \(F(z', z)\); for non-residues \(n\) not a single factor drops to this degree.} We can easily work out more precise information about the irreducible factors of the \(F(z', z)\) in question from the theorems on the \(G_{24}\) established in I, \Go{en-f-I-476}{p. 476} ff.

\SecHead{\SecMark{2-4-3-s8}{§ 8. A closer look at the case ν=1. The modular equations of higher level}}{§ 8.}{A closer look at the case \(\nu=1\). The modular equations of higher level.}
The theorems we have just established also apply directly to the splitting of the relation \(f(z', J)=0\) that we had in mind at the beginning of \Go{en-2-4-3-s6}{§ 6}, the splitting that occurs after we adjoin \(z\); only, for the degrees of these factors in \(z'\), we must put 1 in place of \(\nu\) every time in what was said above, while no general statement can be made about the degree in \(z\) and \(J\). In the particularly important case \emph{where \(\nu=1\) from the outset,} the two problems posed at the beginning of \Go{en-2-4-3-s6}{§ 6} coincide. \emph{Indeed, \(\Gamma_\mu\) is then a subgroup of genus \(p=0\), \(z(\omega)\) is a Hauptmodul for it, and so \(J\) is rational in \(z\).} If, moreover, it happens that \(W\) transforms \(G_s(\equiv\Gamma_\mu, \text{mod. }m)\) into a conjugate \NFolio{II}{103}\(G_s^{(i)}\), then from \(F(z', z)\) we get an equation associated with \(G_s^{(i)}\):
\[z'^{\psi}+r_1(z)\cdot z'^{\psi-1}+r_2(z)\cdot z'^{\psi-2}+\cdots+r_\psi(z)=0, \tag{1}\]
which is very closely analogous to the modular equations of level one (cf. preceding ch., \Go{en-f-II-54}{p. 54}) and for that very reason may be called \emph{a modular equation of level \(m\)}.

Indeed, equation (1) has degree \(\psi\) both in \(z'\) and in \(z\) (once it is put into the required form). As for the monodromy group of (1), it again has exactly the order and structure of the group of order \(\frac{n\varphi(n)\psi(n)}{2^{\varkappa+\sigma}}\) given for the transformation equations of level one in \Go{en-2-4-2-s6}{§ 6} of the preceding chapter (\Go{en-f-II-53}{p. 53}). For since \(m\) and \(n\) are relatively prime, \(\Gamma_\mu\) still contains modular substitutions of every type that can be distinguished modulo \(n\). So by the operations of \(\Gamma_\mu\) alone we can produce all those permutations of the \(\psi\) roots \(z'\) of (1) that we produced at level one by applying the modular substitutions distinct modulo \(n\) to the \(\psi\) classes of the transformation; and it is just these permutations of the \(\psi\) classes of transformation of order \(n\), or now of the \(\psi\) roots of (1), that form the group we have just named. Now every rational function of the \(\psi\) roots \(z'\) left unchanged by these permutations must in turn belong to \(\Gamma_\mu\), and so counts as known in the domain of rationality \(z\) on which equation (1) is based. So equation (1) does indeed have the same monodromy group as the modular equation of order \(n\) at level one. But besides their degree and their monodromy group, there should also be a third defining property of modular equations: the interchangeability of their arguments \(z'\), \(z\) (cf. \Go{en-f-II-57}{p. 57}). We shall see in detail, in the special cases we consider below, how for modular equations of higher level this third property has to be understood a little more generally than for those of level one.

As for the existence of modular equations of higher level, let us state the theorem once more: \emph{In any case, modular equations exist only for Hauptmoduln \(z(\omega)\).} We can add at once: \emph{There are also modular equations for every Hauptmodul, provided the degree \(n\) of the transformation leaves the remainder \(1\) when divided by the level \(m\).} We cannot say more in general. It is true that from the preceding section we know of Hauptmoduln that have modular equations for \emph{all} degrees of transformation \(n\) relatively prime to \(m\); but \NFolio{II}{104}on the other hand, for \(q=7\) the seven conjugate \(G_{24}\) in each system give us examples of Hauptmoduln (cf. I, \Go{en-f-I-384}{p. 384}) that have modular equations only for those \(n\) that are quadratic residues modulo 7.

If modular equations exist for a given \(\Gamma_\mu\) of genus \(p=0\) at a fixed \(n\), it is then important to give the number of these equations, that is, the number of factors of degree \(\psi\) of \(F(z', z)\). This is another question we shall have to answer by group-theoretic means. Indeed, if \(\Gamma_{\frac{\mu}{\varkappa}}\) is the largest subgroup in which \(\Gamma_\mu\) is normal, then when we transform \(\Gamma_\mu\) by the operations of a system of representatives (of the whole group) for \(\Gamma_\mu\), a total of \(\varkappa\) groups turn out to be identical to \(\Gamma_\mu\). Correspondingly, among the groups conjugate to \(W^{-1}G_sW\) there are altogether \(\varkappa\) identical to \(G_s\), \emph{and so there are altogether \(\varkappa\) modular equations for a Hauptmodul \(z\) belonging to \(\Gamma_\mu\).} But these equations are very closely related to one another. For if
\[\Gamma_{\frac{\mu}{\varkappa}}\sim G_\varkappa\;(\text{with respect to }\Gamma_\mu), \tag{2}\]
then by I, \Go{en-f-I-603}{p. 603}, the most convenient way to represent this \(G_\varkappa\) is as a group of \(\varkappa\) linear substitutions of the Hauptmodul \(z\). Here we can easily see the following: \emph{From a single modular equation we get all \(\varkappa\) by leaving \(z'\) unchanged and applying those \(\varkappa\) linear substitutions of \(G_\varkappa\) to \(z\).} Moreover, it takes only a brief argument to prove that those \(\varkappa\) modular equations are all different from one another in outward form as well. Still, we shall save all such detailed investigations for the next chapter, where we shall discuss examples of modular equations at length.

Finally, let us note in passing that the foundations laid in the preceding sections retain their significance for \emph{form-theoretic} transformation equations. This would explain, for example, from the group-theoretic side, why the transformation equations adjoint to level one for the roots of \(\Delta\) exist (cf. preceding ch., \Go{en-f-II-74}{p. 74} ff.)\Fn{These are just the group-theoretic ideas that Mr. Hurwitz uses in his paper in vol. 18 of the Annalen, which we have cited several times.}. It would simply come down to the fact that the groups belonging to \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\), \(\sqrt[12]{\Delta}\), namely \(\Gamma_3\), \(\Gamma_4\), \(\Gamma_{12}\), are \emph{normal} groups of their respective levels \(m\), \NFolio{II}{105}and that on reduction modulo \(m\) they give groups all of which are \emph{permutable with \(W\)}, provided only we keep to the assumption made throughout that \(m\), \(n\) are relatively prime\Fn{For the extensive literature on modular equations of higher level, cf. the references in the following chapter. Among the form-theoretic equations of higher level, which we shall not be able to return to later, we must count above all, by their very nature, \emph{Jacobi's multiplier equations}; we have to adjoin them to level two, as we have already remarked in passing. Mr. Paul Biedermann has recently carried out extensive investigations of equations of this kind at levels \(m=2,\penalty300  3,\penalty300  4,\penalty300  5\); see his Leipzig dissertation \emph{“Über Multiplicatorgleichungen höherer Stufe im Gebiete der elliptischen Functionen”}, Grunert's Archiv, 2nd series, vol. 5 (1887). (Here the term “multiplier equation” is used in a still more general sense than in the closing remarks of the preceding chapter and means exactly the same as our term “form-theoretic transformation equation.”)}.

\SecHead{\SecMark{2-4-3-s9}{§ 9. The systems of representatives of level m for transformation of order n}}{§ 9.}{The systems of representatives of level \(m\) for transformation of order \(n\).}
Let \(R_0\), \(R_1\), \(\ldots\), \(R_{\psi-1}\) be an arbitrary system of representatives of order \(n\) at level one. In the preceding chapter we wrote all proper transformations of order \(n\) in the form \(V_iR_k\), with \(V_i\) running through the modular group \(\Gamma\); all the transformations \(R_{k-1}\), \(V_1R_{k-1}\), \(V_2R_{k-1}\), \(\ldots\) together made up the \(k\)th class. When, on the other hand, we considered the numbers \(V_iR_k(\omega)\) in terms of their equivalence with respect to the congruence group \(\Gamma_\mu\) of level \(m\), each of those \(\psi\) classes now split into \(\mu\) distinct classes, and we had to represent them by \(R_k\), \(V_1R_k\), \(V_2R_k\), \(\ldots\), \(V_{\mu-1}R_k\) (\Go{en-f-II-85}{p. 85}), where 1, \(V_1\), \(\ldots\), \(V_{\mu-1}\) now form a system of representatives for \(\Gamma_\mu\). We may picture the \(\mu\psi\) representatives for transformation of order \(n\) at level \(m\) that arise in this way laid out in a rectangular table whose \((k+1)\)st row consists of the transformations \(R_k\), \(V_1R_k\), \(\ldots\), \(V_{\mu-1}R_k\).

We have thus arranged the \(\mu\psi\) classes in rows of the table by the rule that all \(\mu\) classes in any one row are equivalent with respect to the whole group \(\Gamma\). For arranging them in columns, what we did above on modular equations of higher level gives us a corresponding rule, which we must clearly carry out by choosing the \(R_k\) suitably. Let \(z(\omega)\) be a modulus belonging to \(\Gamma_\mu\), and let \(z(R_0(\omega))\) be an algebraic function of degree \(\nu\psi\) \NFolio{II}{106}of \(z(\omega)\), with the number \(\nu\) used in the same sense as before. Within \(\Gamma_\mu\), there are then a total of \(\psi\) moduli \(z(R_0v_k(\omega))\) conjugate to \(z'(\omega)=z(R_0(\omega))\), which are also roots of that relation of degree \(\nu\psi\). The \(v_k\) must belong to \(\Gamma_\mu\), \emph{and we shall now meet this requirement by imposing the following congruence throughout:}
\[v_k\equiv 1, \Mod{m}. \tag{1}\]
But in addition the \(v_k\) must form a system of representatives for one particular group among the \(\psi\) congruence groups \(\Gamma_\psi\) of level \(n\). For simplicity we take as \(\Gamma_\psi\) the particular group characterized by \(\gamma\equiv 0\Mod{n}\), the one we have always meant up to now by \(\Gamma_\psi\) without qualification; we must then take \(R_0\) to be the particular transformation \(R_0(\omega)=n\omega\). Now finally set \(R_k=R_0v_k\), and we have the choice of the \(R_k\) we wanted.

In the table thus fixed, let the \((i+1)\)st column now consist of the transformations \(R_0^{(i)}\), \(R_1^{(i)}\), \(\ldots\), \(R_{\psi-1}^{(i)}\), so that we can write \(R_k^{(i)}\) as follows:
\[R_k^{(i)}(\omega)=V_iR_0v_k(\omega). \tag{2}\]
Our choice of the \(R_k\) then gives us the congruence
\[R_0^{(i)}(\omega)\equiv R_1^{(i)}(\omega)\equiv R_2^{(i)}(\omega)\equiv\cdots\equiv\frac{a_i\omega+b_i}{c_i\omega+d_i}, \Mod{m};\tag{3}\]
as usual, we call two representatives
\[R(\omega)=\frac{a\omega+b}{c\omega+d},\quad R'(\omega)=\frac{a'\omega+b'}{c'\omega+d'}\]
congruent to one another modulo \(m\) if the condition
\[a'\equiv\pm a,\quad b'\equiv\pm b,\quad c'\equiv\pm c,\quad d'\equiv\pm d, \Mod{m}\]
holds, where of course either the upper signs apply throughout or the lower signs do. In contrast to the formulas (3), however, any two representatives from different columns are always incongruent to one another modulo \(m\).

\emph{Any column of our table, for example the \((i+1)\)st:}
\[R_0^{(i)}, R_1^{(i)}, \ldots, R_{\psi-1}^{(i)},\tag{4}\]
\emph{now gives us what we call a system of representatives belonging to \(\Gamma_\mu\) for transformation of order \(n\).} On this understanding there are then \(\mu\) different systems of representatives for \(\Gamma_\mu\), \emph{and we shall characterize each of them by taking from} (3) \emph{the \NFolio{II}{107}table of four numbers \(\begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix}\).} If \(\Gamma_\mu\) is in particular the principal congruence group of level \(m\), we call (4) simply a system of representatives of level \(m\) for transformation of order \(n\). For this particular \(\Gamma_\mu\), if we replace a representative by another in its class (that is, put a modular substitution congruent to 1 modulo \(m\) on its left), the congruences (3) still hold for the altered system. This argument, meant at first for the principal congruence group alone, can easily be turned into the following theorem: \emph{If we have any system of representatives of order \(n\) at level one whose operations are all congruent to one another modulo \(m\), it is also a system of representatives of level \(m\), since it does indeed represent the \(\psi\) classes in one column of our table.} It is easy to see that for every other group \(\Gamma_\mu\) of level \(m\), this system also gives one of its \(\mu\) systems of representatives.

Now take \(\Gamma_\mu\) again to be an arbitrary group of level \(m\) and put a substitution \(v\) congruent to 1 modulo \(m\) on the right of the operations \(V_iR_0\), \(V_iR_1\), \(\ldots\) of the \((i+1)\)st column. Then \(V_iR_0v\), \(V_iR_1v\), \(\ldots\) still form a system of representatives of level one, and so by the theorem above they form one for \(\Gamma_\mu\) as well. Since we also have
\[V_iR_kv\equiv V_iR_k\Mod{m},\]
we can sum up as follows: \emph{Putting an arbitrary modular substitution on the left of the representatives \(R_k^{(i)}\) permutes the columns of the table while leaving the rows unchanged; if, on the other hand, we put a substitution \(v\equiv 1\Mod{m}\) on the right of the \(R_k^{(i)}\), we permute the rows of the table while leaving the columns unchanged.} We can easily see that the group of these latter permutations is holohedrically isomorphic to the monodromy group of the modular equation.

A further question here is how to choose from the class of transformations \(R_k^{(i)}\), \(v_1R_k^{(i)}\), \(v_2R_k^{(i)}\), \(\ldots\) a representative in a form as useful as possible for detailed investigations. Here too we consider first of all the principal congruence group \(\Gamma_{\mu(m)}\), and for it we shall first pick out a system corresponding to the table \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\). The arithmetic representatives of level one were:
\[R_k'(\omega)=\frac{A_k\omega+B_k}{D_k},\quad A_kD_k=n, 0\leqq B_k<D_k, \tag{5}\]
\NFolio{II}{108}with the added condition that the numbers \(A\), \(B\), \(D\) are to have no common divisor. First replace each transformation (5) by
\[\omega'=\frac{A_k\omega+mB_k}{D_k}. \tag{6}\]
This gives us another system of representatives of level one, since \(m\), \(n\) are relatively prime and so the numbers \(mB_k\) run through a system of residues modulo \(D_k\) just as \(B_k\) does. \emph{Now simply write the system of representatives we are constructing in its most convenient form:}
\[R_k(\omega)=V_k\left(\frac{A_k\omega+mB_k}{D_k}\right),\quad V_k\equiv\begin{pmatrix} D_k, & 0 \\ 0, & D_k^{-1} \end{pmatrix}, \Mod{m}, \tag{7}\]
\emph{where \(V_k\) is a modular substitution satisfying the congruence modulo \(m\) given on the right;} such a substitution can indeed always be found, since \(D_k\), as a divisor of \(n\), is relatively prime to \(m\). From the first column of our rectangular table, which we have now constructed, we then form the others as described above by putting suitable substitutions \(V_i\) on the left.

If we now have not the principal congruence group \(\Gamma_{\mu(m)}\) of level \(m\) but a different group \(\Gamma_{\frac{\mu(m)}{\varkappa}}\) of this level, its rectangular table comes from that of \(\Gamma_{\mu(m)}\) by grouping the columns of the latter into sets of \(\varkappa\) equivalent columns; to fix any one \(R_k^{(i)}\), we must always choose suitably among \(\varkappa\) representatives from the larger table.

Finally, just as at level one, we must also mention extended transformation of order \(n\), in which the four coefficients of an individual transformation may have a common factor \(>1\). If in (7) we keep \(A_k\), \(D_k\) fixed and let the number \(B_k\) run through a system of residues modulo \(D_k\) without restriction, we get \emph{a system of representatives belonging to the table \(\begin{pmatrix} n,\penalty300  & 0 \\ 0,\penalty300  & 1 \end{pmatrix},\penalty300  \Mod{m}\) for extended transformation of order \(n\).} The number of representatives of this latter kind is again \(\Phi(n)\); in fact, all the relevant theorems from level one carry over directly to this extension.

\SecHead{\SecMark{2-4-3-s10}{§ 10. A special theorem for the case in which m, n are not relatively prime. Examples}}{§ 10.}{A special theorem for the case in which \(m\), \(n\) are not relatively prime. Examples.}
When the degree \(n\) of the transformation and the level \(m\) of the modulus to be transformed have a divisor \(>1\) \NFolio{II}{109}in common, it is not so easy to set up a general theory as in the case of relatively prime \(m\), \(n\) considered above; for now the possibilities are much more varied and the number of cases we have to distinguish is very much greater. For this reason we give just one investigation for the case in which \(m\), \(n\) are not relatively prime, though we shall work it out here and now in full detail.

Let \((z, J)\) be a full system of moduli for the principal congruence group \(\Gamma_{(q)}\) of level \(q\), with \(q\) again taken to be a prime. Let us pass from \(z(\omega)\) to \(z(q\omega)\) and show that an operation of \(\Gamma_{(q)}\) transforms \(z'(\omega)=z(q\omega)\) into itself if and only if its third coefficient \(\gamma\) is divisible by \(q^2\). Now an elementary calculation shows that the group of level \(q^2\) defined by
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\equiv 1, \Mod{q};\quad \gamma\equiv 0, \Mod{q^2}\tag{1}\]
is a \emph{normal subgroup of index \(q\)} in \(\Gamma_{(q)}\); we call it \(\Gamma_{q(q)}\)\Fn{We could use here, for example, the argument given in I, \Go{en-f-I-412}{p. 412} ff.}. Thus \(\Gamma_{(q)}\) reduces with respect to \(\Gamma_{q(q)}\) to a finite group \(G_q\) of order \(q\), and since \(q\) is prime this can only be a \emph{cyclic} group. The transformed function \(z'(\omega)=z(q\omega)\) accordingly satisfies an equation of degree \(q\):
\[z'^{q}+R_1(z, J)\cdot z'^{q-1}+\cdots+R_q(z, J)=0, \tag{2}\]
whose coefficients are rational functions of \(z\) and \(J\), while its monodromy group is holohedrically isomorphic to the cyclic group \(G_q\). From this last fact, by the principles of Galois's theory of equations, we get the result \emph{that \(z'\) can be expressed in terms of \(z\) and \(J\) with the help of a \(q\)th root.}

In the smallest cases \(q=2,\penalty300  3,\penalty300  5,\penalty300  \ldots\), where the modular functions we know from vol. I let us carry out the calculation directly and easily, we find this result confirmed.

The function \(\lambda(2\omega)\) is of level four, is invariant under \(S\), and so can be expressed rationally in \(\mu^4(\omega)\). But the division polygon of level four\Fn{Cf. the fourth part of \Go{en-fig-1-082}{Figure 82} in I, \Go{en-f-I-355}{p. 355}.} has only three cusps \(\omega=i\infty, 0, \frac{1}{2}\), and at them, in order, \(\lambda(2\omega)\) takes the values \(\infty\), 0, 1, whereas \(\mu^4\) takes the values \(\infty\), 1, 0. Moreover, since at the first cusp both \(\lambda(2\omega)\) and \(\mu^4(\omega)\) become proportional to \(r^{-1}\), we get without further calculation the relation between the two quantities: \NFolio{II}{110}\[\lambda(2\omega)=1-\mu^4(\omega),\quad 1-\lambda(2\omega)=\mu^4(\omega).\FnM\tag{3}\]\FnT{This relation was already used in I, p. 673.}
If we now use formulas (3) in I, \Go{en-f-I-665}{p. 665}, to pass to the notation \(k\), \(k'\), we find:
\[k^2(2\omega)=\frac{1}{\mu^4(\omega)},\quad k'^2(2\omega)=\frac{\mu^4(\omega)-1}{\mu^4(\omega)}.\]
Finally, if we now use the formulas in I, \Go{en-f-I-675}{p. 675}, to replace \(\mu\) by the moduli \(k\), \(k'\), and take the fourth and second roots in that order, we get the familiar formulas:
\[\sqrt{k(2\omega)}=\frac{k}{1+k'},\quad k'(2\omega)=\frac{2\sqrt{k'}}{1+k'}, \tag{4}\]
in which \(\omega\) is understood to be the argument of \(k\), \(k'\) on the right\Fn{Cf. Jacobi, \emph{Fundamenta nova etc.}, Gesammelte Werke, vol. I, p. 149.}. Here \(k^2(2\omega)\) is indeed expressed rationally in \(k^2(\omega)\) and \(k'(\omega)=\sqrt{1-k^2(\omega)}\), which confirms our general theorem for \(q=2\).

For \(q=3\) it is most convenient to start from \(\xi\left(\frac{\omega}{3}\right)\), which belongs to the congruence group of level nine defined by \(\beta\equiv 0, \Mod{9}\). But since applying \(S^3\) only multiplies it by a cube root of unity, \(\xi^3\left(\frac{\omega}{3}\right)\) belongs to the group \(\Gamma_4\) of level three defined by \(\beta\equiv 0, \Mod{3}\), whose polygon we can easily cut out of \Go{en-fig-1-081}{Fig. 81} in I, \Go{en-f-I-354}{p. 354}. Now \(\xi^3\left(\frac{\omega}{3}\right)\) has only a simple pole at the cusp \(\omega=i\infty\) of this polygon. We conclude that \(\xi^3\left(\frac{-1}{3\omega}\right)\) is a Hauptmodul for the third transformation polygon \(F_4\), if we keep to the choice of polygon made in the preceding chapter (\Go{en-f-II-40}{p. 40} ff.). On the other hand, \(\xi^3(\omega)\) is also a Hauptmodul for this polygon, and from the behavior of the two moduli at the cusps we get the relation without further calculation:
\[\xi^3\left(\frac{-1}{3\omega}\right)-1=\frac{c}{\xi^3(\omega)-1}.\]
We determine the constant \(c\) by making the substitution \(\omega=\frac{-1}{\omega'}\) (using the known behavior of \(\xi(\omega)\) on the right) and then approaching \(\omega=i\infty\). We find \(c=1\), and with that the expression for \(\xi(3\omega)\): \NFolio{II}{111}\[\frac{\xi(3\omega)+2}{\xi(3\omega)-1}=\frac{\xi(\omega)}{\sqrt[3]{\xi^3(\omega)-1}}, \tag{5}\]
which confirms our theorem above for \(q=3\).

An argument analogous down to the details gives us for \(q=5\) the relation corresponding to formula (5):
\[\frac{(\varepsilon^2-\varepsilon^3)\zeta(5\omega)+(\varepsilon-\varepsilon^4)}{-(\varepsilon-\varepsilon^4)\zeta(5\omega)+(\varepsilon^2-\varepsilon^3)}=\sqrt[5]{\frac{11+5\sqrt{5}}{2}+125\cdot\Delta\zeta_1^6\zeta_2^6}. \tag{6}\]
On the right, \(\omega_1\), \(\omega_2\) are understood to be the arguments of the forms under the radical sign; the radicand, by the way, is easily expressed in terms of \(\zeta(\omega)\) using the formulas in I, \Go{en-f-I-640}{p. 640}.

\SecHead{\SecMark{2-4-3-s11}{§ 11. Calculating ω from a given modulus by chains of transformations}}{§ 11.}{Calculating \(\omega\) from a given modulus by chains of transformations.}
The formulas of the preceding section give us a distinctive way to solve, by approximation, the fundamental problem: given the value of a modular function, for example \(\lambda(\omega)\) or \(\xi(\omega)\), find the value of the corresponding argument \(\omega\). We do this by applying one and the same transformation infinitely many times: a transformation of order two if we want to work with \(\lambda(\omega)\) as the given quantity.

To work this out in more detail, write for short:
\[\lambda_\nu(\omega)=\lambda(2^\nu\omega),\tag{1}\]
and from the formulas of the preceding section take the relations:
\[\left\{\begin{aligned} \lambda_{\nu+1}&=-4\left(2\lambda_\nu(\lambda_\nu-1)-(2\lambda_\nu-1)\sqrt{\lambda_\nu(\lambda_\nu-1)}\right), \\ \lambda_{\nu-1}&=\frac{1}{2}+\frac{\lambda_\nu-2}{4\sqrt{1-\lambda_\nu}}, \end{aligned}\right. \tag{2}\]
one of which is the inverse of the other. For these formulas to be usable in numerical calculation, or even just to be correct, we must choose the roots they contain unambiguously. With this in mind, let us first make the root \(\sqrt{\lambda_\nu(\lambda_\nu-1)}\) a well-defined modular function by taking it to be real and positive on the imaginary \(\omega\)-axis, while \(\sqrt{1-\lambda_\nu}\), on the other hand, is to equal 1 at \(\omega=0\). Only under these assumptions are formulas (2) correct. To see this, picture how the values of \(\lambda\) are distributed on the polygon of the principal congruence group of level two. Thus, for fairly large \(\lambda_\nu\), we can calculate \(\sqrt{\lambda_\nu(\lambda_\nu-1)}\) from \NFolio{II}{112}\[\sqrt{\lambda_\nu(\lambda_\nu-1)}=-\lambda_\nu+\frac{1}{2}+\frac{1}{8\lambda_\nu}+\frac{1}{16\lambda_\nu^2}+\cdots,\tag{3}\]
and likewise, for sufficiently small \(\lambda_\nu\), the root \((1-\lambda_\nu)^{-\frac{1}{2}}\) from
\[\frac{1}{\sqrt{1-\lambda_\nu}}=1+\frac{1}{2}\lambda_\nu+\frac{1\cdot 3}{2\cdot 4}\lambda_\nu^2+\cdots. \tag{4}\]

Now suppose the numerical value of \(\lambda_0=\lambda(\omega)\) is given and is different from 0, 1, \(\infty\), since in these latter cases we can at once characterize the corresponding \(\omega\) as real rational fractions. So any value \(\omega\) corresponding to \(\lambda_0\) lies in the interior of the half-plane, and as \(\nu\) increases, \(\omega_\nu=2^\nu\omega\) moves away from the real \(\omega\)-axis faster and faster. But to use the first recursion formula (2), we shall take \(\omega\) to be the particular argument corresponding to \(\lambda_0\) that lies within the polygon \(F_6\) of level two that we marked out earlier (cf. \Go{en-fig-1-068}{Fig. 68}, I, \Go{en-f-I-279}{p. 279}), keeping to the rule we gave then for boundary points.

Now when we calculate \(\lambda_1\) from \(\lambda_0\) by formula (2) above, we must make ample use of the relevant figures in vol. I so as to get the sign of the root \(\sqrt{\lambda_0(\lambda_0-1)}\) right. Use the correspondence of the \(\lambda\)-plane with the polygon \(F_6\)\Fn{Cf. the corresponding drawings in I, \Go{en-f-I-294}{p. 294} ff.} to picture roughly where the point \(\omega(\lambda_0)\) lies in \(F_6\). If the real part of \(\omega\) lies between \(+\frac{1}{2}\) and \(-\frac{1}{2}\), the real part of \((2\lambda-1)\) is negative, but that of \(\sqrt{\lambda(\lambda-1)}\) is positive. The first of these two claims is easily confirmed by comparing the two figures 75a and 76 in I, \Go{en-f-I-294}{p. 294}. To prove the second, note that \(\lambda(\lambda-1)\) is real and negative along the entire boundary of the polygon \(F_3\) drawn in I, \Go{en-f-I-289}{p. 289}. It is easy to carry this elementary argument further. Notice also that each of the numbers \(\omega_1\), \(\omega_2\), \(\omega_3\), \(\ldots\), if need be, can be moved back to \(F_6\) by applying \(S^{\pm 2}\) once or repeatedly. But since \(S^{\pm 2}\) changes neither \(\lambda\) nor \(\sqrt{\lambda(\lambda-1)}\), we can easily derive the following rule, which holds in general when we calculate \(\lambda_1\), \(\lambda_2\), \(\ldots\) recursively from \(\lambda_0\): \emph{Always choose the number \(\sqrt{\lambda_\nu(\lambda_\nu-1)}\) so that the sign of its real part is opposite to that of the real part of \((2\lambda_\nu-1)\). If, however, \(\sqrt{\lambda_\nu(\lambda_\nu-1)}\) is purely imaginary, then either the same is true of \((2\lambda_\nu-1)\), in which case the two numbers must have opposite \NFolio{II}{113}signs; or \((2\lambda_\nu-1)\) is real and less than \(1\) in absolute value, in which case \(\sqrt{\lambda_\nu(\lambda_\nu-1)}\) is to be fixed as a positive imaginary number.}

If \(\omega_\nu'=S^{\pm 2\varkappa}(\omega_\nu)\) lies in the polygon \(F_6\), then \(\lambda_\nu=\lambda(\omega_\nu)=\lambda(\omega_\nu')\); meanwhile, as \(\nu\) increases, the point \(\omega_\nu'\) is driven farther and farther into the cusp \(\omega=i\infty\) of \(F_6\). Now it is very important that, since the number \(\varkappa\) is not specified more precisely, we cannot yet calculate the original \(\omega\) completely from \(\omega_\nu'\), but only its imaginary part, which is clearly the imaginary part of \(\omega_\nu'\) divided by \(2^\nu\). Indeed, it is already inherent in the argument we have followed so far that for now it can give us no more than the imaginary part of \(\omega\).

For suppose we have carried the recursion by (2) as far as a \(\lambda_\nu\), or a corresponding \(\omega_\nu'\), for which we can use, to a first approximation, the formula valid at \(\omega=i\infty\):
\[\lambda_\nu=-\frac{1}{16}e^{-\pi i\omega_\nu'}.\tag{5}\]
Now solve for \(\omega_\nu'\) and then go straight back to the original \(\omega\). We get
\[-\frac{\log(-16\lambda_\nu)}{2^\nu\pi i}=\omega+c,\]
with \(c\) a real number that does indeed remain undetermined because of the logarithm on the left. So if, as usual, we write \(|z|\) for the absolute value of the number \(z\), we finally get:
\[\omega=c_1+i\frac{\log|16\lambda_\nu|}{2^\nu\pi}, (\lim\nu=+\infty), \tag{6}\]
where \(c_1\) is a real constant we cannot specify more precisely and the logarithm may be taken as real. \emph{Thus our chain of transformations of order two does not yet give us \(\omega\) itself, but only the path curve belonging to the operation \(S\)\Fn{Cf. I, \Go{en-f-I-163}{p. 163} ff.} on which the point \(\omega\) lies.}

To find \(\omega\) completely, we must also use the second recursion formula (2) and with it calculate, starting from \(\lambda_0\), the sequence of values \(\lambda_{-1}\), \(\lambda_{-2}\), \(\ldots\). The argument here is quite like the earlier one, down to the details: Notice, \NFolio{II}{114}for example, that each of the points \(\omega_{-1}\), \(\omega_{-2}\), \(\ldots\) either already lies in \(F_6\) itself or can be moved back to \(F_6\) by applying an operation \(TS^{\pm 2}T\) once or repeatedly (cf. \Go{en-fig-1-068}{Fig. 68}, I, \Go{en-f-I-279}{p. 279} or \Go{en-fig-1-082}{Fig. 82}, I, \Go{en-f-I-355}{p. 355}). This last operation changes neither \(\lambda\) nor \(\sqrt{1-\lambda}\), and for the recursion with the second formula (2) we easily get the rule: Always choose the sign of \(\sqrt{1-\lambda_\nu}\) \emph{so that the real part of \(\sqrt{1-\lambda_\nu}\) is positive;} \(\sqrt{1-\lambda_\nu}\) can never be purely imaginary for \(\nu<0\); but if \(\sqrt{1-\lambda_0}\) is purely imaginary, choose this imaginary quantity to be \emph{positive.}

For negative indices \(\nu\), as we have already noted, we can assign to each quantity \(\omega_\nu\) an \(\omega_\nu'\) by
\[T(\omega_\nu')=S^{\pm 2\varkappa}T(\omega_\nu),\tag{7}\]
so that \(T(\omega_\nu')\) lies in \(F_6\). We can see that in this way, as \(\nu\) increases, \(\omega_\nu'\) is pushed farther and farther into the cusp \(\omega=0\) of the polygon \(F_6\); here, however, with \(\varkappa\) unknown, we cannot go directly from \(\omega_\nu'\) back to \(\omega\), but can infer only the path curve belonging to \(TST\) on which \(\omega\) lies.

Now in the neighborhood of the cusp \(\omega=0\) of our polygon \(F_6\) we have, to a first approximation:
\[\lambda(\omega)=-16e^{-\frac{\pi i}{\omega}}.\]
From this a short calculation gives a new expression for the required \(\omega\) corresponding to \(\lambda_0\):
\[\frac{1}{\omega}=c_2+i\frac{\log|16^{-1}\cdot\lambda_{-\nu}|}{2^\nu\pi}, (\lim\nu=+\infty). \tag{8}\]
To match formula (6), we have again taken the index \(\nu\) to be a positive number chosen sufficiently large. Take the logarithm in (8) to be real; it will then be negative (since \(\lambda_{-\nu}\) approaches zero as \(\nu\) increases), as of course it must be for the value \(\omega\) given in (8) to lie in the upper half-plane. Finally, \(c_2\) is a real constant that remains undetermined; so (8), as we have already noted, gives us only the path curve belonging to \(TST\) through the point we seek.

To get \(\omega\) itself at last, multiply equations (6) and (8) together, then separate the real and imaginary parts to find two equations for \(c_1\) and \(c_2\). If in the course of the calculation we write for short \NFolio{II}{115}\[\Lambda_\nu=-\frac{\log|16\lambda_\nu|\cdot\log|16^{-1}\lambda_{-\nu}|}{4^\nu\pi^2},\tag{9}\]
we find the following expression for the value \(\omega\) we are looking for:
\[\omega=\pm\frac{2^\nu\pi\sqrt{\Lambda_\nu-\Lambda_\nu^2}}{\log|16^{-1}\lambda_{-\nu}|}-i\frac{2^\nu\pi\Lambda_\nu}{\log|16^{-1}\lambda_{-\nu}|}, (\lim\nu=+\infty). \tag{10}\]
It thus seems possible \emph{to solve the equation \(\lambda(\omega)=\lambda_0\) for \(\omega\) by a double chain of infinitely many quadratic equations with the help of logarithms.} As for which of the two values (10) is the right one, we can easily decide from the given number \(\lambda_0\) by looking at how the values of \(\lambda(\omega)\) are distributed in the polygon \(F_6\)\Fn{Only recently did the \Sp{editor} work out the argument in the text in its general form, which made it seem necessary to use both formulas (2) together and gave formula (10), valid for arbitrary complex \(\lambda_0\).}.

If we repeatedly apply the third transformation of order two, \(\omega'=\frac{\omega+1}{2}\), to \(\lambda(\omega)\), we get values of \(\lambda\) for a chain of points \(\omega\), \(\omega_1\), \(\omega_2\), \(\ldots\) of the polygon \(F_6\), driven farther and farther into the third cusp of \(F_6\), at \(\omega=1\). The values of \(\lambda\) in question will converge to 1, so that if we multiply all these \(\lambda\)-values together we get something convergent. In fact, it turns out that the product we get in this way, multiplied by a suitable power of \(\omega_2\), gives a remarkably simple modular form. Incidentally, instead of transforming \(\lambda(\omega)\) by \(\omega'=\frac{\omega+1}{2}\), we can transform \(\frac{\lambda}{\lambda-1}\), that is, \(k'^2(\omega)\), by \(\omega'=2\omega\). Then, writing \(k_\nu'=k'(2^\nu\omega)\) for short, we have to use the recursion formula that follows from formula (4) of the preceding section:
\[k_\nu'=\frac{2\sqrt{k_{\nu-1}'}}{1+k_{\nu-1}'}.\FnM\tag{11}\]\FnT{That the \(k_\nu'\) calculated from (11) converge to 1 as \(\nu\) increases follows from \emph{Gauss}'s theory of the \emph{arithmetic-geometric mean}, quite independently of what \(k'\) means here (cf. Gauss' Werke, vol. 3, p. 352 ff.).}
Forming the infinite product \(k'k_1'k_2'\ldots\) and evaluating it take us straight to \emph{Jacobi's} treatment of the matter in article 38 of the \emph{Fundamenta nova}, to \NFolio{II}{116}which we may refer here for brevity\Fn{Cf. Jacobi's Werke, vol. I, \Go{en-f-I-149}{p. 149} ff.}. Jacobi's formulas, put into the newer notation, give the relations:
\[\left\{\begin{aligned} \frac{\omega_2}{\pi}&=\frac{\sqrt[3]{2kk'}}{\sqrt{k'}\sqrt[12]{\Delta}}\cdot\left\{\sqrt{k_1'}\sqrt{k_2'}\sqrt{k_3'}\ldots\right\}, \\ \frac{\omega_2}{\pi}&=\frac{\sqrt[3]{2kk'}}{\sqrt[12]{\Delta}}\cdot\left\{\frac{2}{1+k'}\cdot\frac{2}{1+k_1'}\cdot\frac{2}{1+k_2'}\cdots\right\}. \end{aligned}\right. \tag{12}\]
Formulas (11) and (12) give a very striking expression for the argument \(\omega_2\) when the values of \(\lambda\) and \(\Delta\) are given\Fn{For the two representatives of transformation of order two that we considered first, the exact analog of forming Jacobi's product would be to use the second formula (2) \Go{en-f-II-111}{p. 111} to form the \emph{infinite series:}
\[\lambda_0+\lambda_{-1}+\lambda_{-2}+\cdots,\]
and the first formula (2) \Go{en-f-II-111}{p. 111} to form the series:
\[\lambda_0^{-1}+\lambda_1^{-1}+\lambda_2^{-1}+\cdots.\]
But we must leave aside a detailed investigation of these series here.}.

\ShortRule
There is no doubt that we can do for levels 3, 4, \(\ldots\) what we have done here for level two; formulas (5) and so on from the preceding section would then come into play. But to do so would take us too far afield and still give us nothing qualitatively new.

\clearpage
\UnitStart{2-4-4}{3}{IV, 4. On constructing modular equations of higher level, with special attention to m=5 and 16}{4}
\NFolio{II}{117}\ChapNo{Chapter 4.}\ChapTitle{On constructing modular equations of higher level, with special attention to \(m=5\) and 16.}
Among the transformation equations of higher level, for whose existence and nature we laid the general foundations in the preceding chapter, the \emph{modular equations} of higher level stood out for their elegant properties; in this chapter we shall actually construct them. Modular equations, as we found, existed only for Hauptmoduln; but there seem to be only a limited number of such moduli among the congruence groups, so that the number of different kinds of modular equations would be limited as well\Fn{For a list of Hauptmoduln that is complete for prime levels, cf. Mr. Gierster's paper: \emph{Über Congruenzgruppen von Primzahlstufe,} Math. Ann. vol. 22 (1883).}. We shall of course confine ourselves to the Hauptmoduln we know from I, taking up first the Galois Hauptmoduln and then the roots of \(\lambda\) and the like that occur at levels eight and sixteen. Only these latter equations are known to the traditional theory\Fn{Cf. the historical accounts in the work by Enneper-Müller mentioned on \Go{en-f-II-2}{p. 2}.}, and they surely rank among the simplest modular equations of all. By contrast, it was only through our group-theoretic principles that we arrived at a natural way to delimit the notion of a modular equation. And it is easy to see that the modular equations of the Galois Hauptmoduln must take the first and most important place here, precisely because these Hauptmoduln belong to normal subgroups.

Let us name at once the two aids that can simplify from the outset the construction of modular equations in the two cases we shall consider. Above all we shall use certain \emph{invariant-theoretic} procedures, \NFolio{II}{118}of a kind familiar to us from the Vorlesungen über das Ikosaeder; how they come into play in the present question follows readily from what we did in the preceding chapter. Besides this, we shall have to make some use, though a limited one, of the \emph{branching} of the modular equation. Especially for small degrees of transformation, these aids let us narrow down the form of the modular equation so far that only a few numerical coefficients remain to be calculated by substituting the series expansions of our moduli in powers of \(r\).

All these arguments rest on the basic ideas that Mr. Klein developed above all in his often-cited paper from the fall of 1879 (\emph{Zur Theorie der elliptischen Modulfunctionen}, Sitzungsber. d. Münchener Akademie of Dec. 1879, Math. Ann. vol. 17). The arguments in their present form were first given by the \Sp{editor}, except where other references are indicated; this applies in particular to the discussion below of the theory of the Jacobi–Sohncke modular equations.

\SecHead{\SecMark{2-4-4-s1}{§ 1. Existence and number of modular equations for the Hauptmoduln we shall consider}}{§ 1.}{Existence and number of modular equations for the Hauptmoduln we shall consider.}
For the Galois Hauptmoduln \(\lambda(\omega)\), \(\xi(\omega)\), \(\mu(\omega)\), and \(\zeta(\omega)\), or, in other words, for the cross-ratio and the tetrahedral, octahedral, and icosahedral irrationalities, what we did in \Go{en-2-4-4-s8}{§ 8} of ch. 3 (\Go{en-f-II-102}{p. 102} ff.) gives the following results at once:

\emph{Each of these four modular functions has, for every degree of transformation \(n\) relatively prime to its level \(m\), a total of \(\mu(m)\) distinct modular equations. They can all be derived from one of them by keeping the original modulus fixed and applying in turn to the transformed modulus the \(\mu(m)\) familiar linear \(\lambda\)-, \(\xi\)-, \(\ldots\) substitutions of the finite group \(G_{\mu(m)}\).}

\emph{For a first equation among these, which otherwise all stand on an equal footing, we may take, for example, the one whose roots are the values of the Hauptmodul in question at the arguments}
\[R(\omega)=V\left(\frac{A\omega+Bm}{D}\right),\tag{1}\]
\emph{where we use the notation of} (1) \emph{in the sense of} (7) \Go{en-f-II-108}{p. 108}, \emph{so that in} (1) \emph{we have a system of representatives of level \(m\) belonging to the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\).}

\NFolio{II}{119}At level sixteen, instead of \(\sqrt[8]{\lambda}\) and the like, we use from the start the notation \(\varphi\), \(\psi\), \(\chi\) explained in I, \Go{en-f-I-665}{p. 665}. Each of the groups \(\Gamma_{48}\) belonging to these modular functions was normal in a certain group \(\Gamma_3\) of level two\Fn{For all of this, cf. I, \Go{en-f-I-665}{p. 665} ff.}, and each of these groups \(\Gamma_3\) reduced with respect to its \(\Gamma_{48}\) to a dihedral group \(G_{16}\). Under this \(G_{16}\), the corresponding Hauptmodul \(\varphi\), \(\psi\), or \(\chi\) underwent the dihedral substitutions in their familiar form. We conclude at once:

\emph{For every odd degree of transformation \(n\), the Hauptmodul \(\varphi\) (and likewise \(\psi\) and \(\chi\)) has sixteen distinct modular equations, all of which can be derived from one of them by keeping the original modulus fixed and applying to the transformed modulus the sixteen dihedral substitutions of \(G_{16}\).} Indeed, as you can check, all three groups \(\Gamma_{48}\) are transformed into themselves by \(W(\omega)=n\omega\).

Among the sixteen modular equations there is one whose roots are the values of the modular function in question at the arguments
\[R(\omega)=V\left(\frac{A\omega+16B}{D}\right),\quad V\equiv\begin{pmatrix} D, & 0 \\ 0, & D^{-1} \end{pmatrix}, \Mod{16}. \tag{2}\]
Note, however, that the three conjugate groups \(\Gamma_{48}\) have a common normal subgroup \(\Gamma_{384}\), which reduces modulo 16 to the group \(G_4\)
\[\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix},\quad \begin{pmatrix} 5, & 8 \\ 8, & 13 \end{pmatrix},\quad \begin{pmatrix} 9, & 0 \\ 0, & 9 \end{pmatrix},\quad \begin{pmatrix} 13, & 8 \\ 8, & 5 \end{pmatrix}.\]
Thus, whichever of the three functions \(\varphi\), \(\psi\), \(\chi\) we are considering, we may compose the \(R\) given in (2) on the left with any operation of \(\Gamma_{384}\). For this we choose the particular operation
\[\begin{pmatrix} D^{-1}, & 4-4\left(\frac{2}{D}\right) \\ 4-4\left(\frac{2}{D}\right), & D \end{pmatrix},\]
which combines with \(V\) to give the modular substitution
\[\omega'=\frac{\omega+4-4\left(\frac{2}{D}\right)}{\omega\left(4-4\left(\frac{2}{D}\right)\right)+1+32\left(1-\left(\frac{2}{D}\right)\right)}.\]
\emph{The system of representatives in question then takes the form:} \NFolio{II}{120}\[R(\omega)=\frac{A\omega+16B+4D\left(1-\left(\frac{2}{D}\right)\right)}{4A\left(1-\left(\frac{2}{D}\right)\right)\omega+D+32(2B+D)\left(1-\left(\frac{2}{D}\right)\right)}, \tag{3}\]
\emph{where the familiar conditions on \(A\), \(B\), \(D\) are that \(AD=n\), that \(0\leqq B<D\), and that \(A\), \(B\), \(D\) have no common factor.}

Starting from this, for each of our three Hauptmoduln we shall construct the 48 systems of representatives by applying to (3) 48 modular substitutions that are inequivalent with respect to the corresponding \(\Gamma_{48}\). Sixteen of these 48 systems (the corresponding \(\Gamma_3\) determines which) correspond to the sixteen modular equations. The other \(2\cdot 16\) systems of representatives plainly give two systems of 16 equations each, in complete agreement with the modular equations in degree and form, except that (if we are dealing, say, with \(\varphi\)) these equations relate the transformed \(\varphi\) not to the original \(\varphi\) but instead to the original \(\psi\) or \(\chi\). If for these systems of representatives too we want the relations between the original and transformed \(\varphi\), we shall no longer be dealing with equations of degree \(\psi(n)\); instead, by the rules of the preceding chapter, we shall have in all four irreducible relations of degree \(8\psi(n)\).~---

We can construct modular equations for \(\sqrt[4]{\lambda}\) straightaway from the 16 modular equations for \(\sqrt[8]{\lambda}\) by multiplying them together in pairs in a certain order. If we go on in the same way, we get modular equations for \(\sqrt{\lambda}\), and finally, by multiplying the \(3\cdot 16\) modular equations for \(\varphi\), \(\psi\), \(\chi\) together in groups of eight in the right order, we can construct from them the six modular equations for \(\lambda\). On the other hand, we might try putting, say, \(\varphi=x^2\), \(\varphi'=y^2\) in a single modular equation for \(\varphi\) and testing the resulting relation of degree \(2\psi(n)\) between \(x\) and \(y\) for reducibility. If what we said above about the non-congruence moduli (\Go{en-f-II-98}{p. 98}) is correct, no further reduction into two relations of degree \(\psi(n)\) can take place here. We shall actually carry out this test below in a single example.

If we think through the calculations that turn the modular equations for \(\sqrt[8]{\lambda}\) into those for \(\sqrt[4]{\lambda}\), it is evident that the former equations will have a simpler form than the latter. \NFolio{II}{121}With the roots of \(\Delta\), too, the higher the level of the root in question, the simpler the transformation equations became. From this point of view, we shall find it useful to bring in the Hauptmodul \(\sqrt[24]{\lambda(\lambda-1)}\) as well when constructing modular equations\Fn{Here and below, cf. I, \Go{en-f-I-674}{p. 674}.}; for its level was \(m=48\), and accordingly, if we are to keep the assumptions of the preceding chapter, we need only restrict the degree of transformation to odd numbers \(n\) not divisible by 3. In fact, these modular equations too have been studied on various occasions (we shall give references further on); so let us briefly set out here as well what foundation the preceding chapter gives us for the modular equations of \(\sqrt[24]{\lambda(\lambda-1)}\)!

According to our earlier investigations, under any modular substitution subject only to the condition \(\gamma\equiv 0\Mod{2}\), the Hauptmodul \(\sqrt[24]{\lambda(\lambda-1)}\) changes by the factor
\[\left(\frac{2}{\alpha}\right)e^{-\frac{\pi i}{8}3\alpha(2\beta+\gamma)+\frac{2\pi i}{3}(\alpha^2+\gamma^2)(\alpha\beta+\gamma\delta)}\tag{4}\]
and so belongs to a group \(\Gamma_{72}\) of level 48, which is completely characterized by the three congruences
\[\gamma\equiv 0, (\text{mod. }2),\quad \alpha\beta+\gamma\delta\equiv 0, (\text{mod. }3),\quad \beta+\frac{\gamma}{2}\equiv 0, (\text{mod. }8). \tag{5}\]
In the group \(\Gamma_3\) of level 2 defined by the first of these conditions, \(\Gamma_{72}\) is normal, and \(\Gamma_3\) reduces with respect to \(\Gamma_{72}\) to a \emph{cyclic} group \(G_{24}\), for whose generator we can take \(S\):
\[\sqrt[24]{\lambda(\lambda-1)'}=e^{-\frac{\pi i}{12}}\sqrt[24]{\lambda(\lambda-1)}.\tag{6}\]
Since for every degree of transformation \(n\) relatively prime to 2 and 3 we have \(n\equiv n^{-1}\Mod{24}\), the congruences (5) make it very easy to prove that \(\Gamma_{72}\), considered modulo 48, is transformed into itself by \(W(\omega)=n\omega\). We thus arrive at the following theorems at once: \emph{For the Hauptmodul in question, there are in all \(24\) distinct modular equations for each degree of transformation \(n\) relatively prime to \(6\). They all arise from one of them by letting the group generated by} (6)\emph{, the cyclic \(G_{24}\), act on the transformed modulus (with the original modulus unchanged).}~---

We shall not consider separately the subgroups conjugate to \(\Gamma_{72}\), nor any other Hauptmoduln.

\NFolio{II}{122}\SecHead{\SecMark{2-4-4-s2}{§ 2. On the interchangeability of the arguments on the left-hand sides of modular equations}}{§ 2.}{On the interchangeability of the arguments on the left-hand sides of modular equations.}
The left-hand side of a modular equation of level one \(f(J', J)=0\) was a symmetric function of its two arguments, \(J'\) and \(J\); let us now see how matters stand in this respect for modular equations of higher level. Let \(\tau\), then, be a Hauptmodul of level \(m\) for which there are \(\varkappa\) modular equations for a transformation of order \(n\). We write one of them as \(f(\tau', \tau)=0\) and take its left-hand side to be a polynomial in both \(\tau\) and \(\tau'\), the degree of each argument in \(f\) then being \(\psi(n)\). Written out in more detail, this is
\[f\left(\tau\left(\frac{a\omega+b}{c\omega+d}\right), \tau(\omega)\right)=0, \tag{1}\]
and since this equation holds identically in \(\omega\), we infer at once the further equation
\[f\left(\tau(\omega), \tau\left(\frac{+d\omega-b}{-c\omega+a}\right)\right)=0. \tag{2}\]
In (2) we again write simply \(\tau\) for the original modulus \(\tau(\omega)\), and \(\tau'\) for the transformed modulus, so that our equation becomes \(f(\tau, \tau')=0\). It is plainly itself one of the \(\varkappa\) modular equations, and so we readily infer the theorem: \emph{When we interchange the arguments \(\tau\), \(\tau'\), some of the left-hand sides of our \(\varkappa\) modular equations are exchanged in pairs, while others may be carried into themselves;} for now we disregard entirely any constant factors that may come in.

To make this theorem more precise, we proceed as follows. We insert in the equations (2) a modular substitution \(V\), which we shall specify in a moment, and write
\[f\left[\tau(\omega), \tau\left(V^{-1}V\left(\frac{+d\omega-b}{-c\omega+a}\right)\right)\right]=0.\]
We are to choose \(V\) so that \(V\left(\frac{+d\omega-b}{-c\omega+a}\right)\) and \(\frac{a\omega+b}{c\omega+d}\) belong to the same one of the \(\varkappa\) systems of representatives for the \(\varkappa\) modular equations. We achieve this precisely by determining \(V\) from the congruence
\[V\left(\frac{+d\omega-b}{-c\omega+a}\right)\equiv\frac{a\omega+b}{c\omega+d}, \Mod{m}.\tag{3}\]
Next we use the formula \NFolio{II}{123}\[\tau(V^{-1}(\omega))=\frac{\mathsf{A}\tau(\omega)+\mathsf{B}}{\Gamma\tau(\omega)+\Delta}\tag{4}\]
and in this way turn equation (2) into
\[f\left(\tau, \frac{\mathsf{A}\tau'+\mathsf{B}}{\Gamma\tau'+\Delta}\right)=0, \tag{5}\]
which is satisfied by \(\tau'=\tau\left(\frac{a\omega+b}{c\omega+d}\right)\). So this is the result: \emph{If we interchange the arguments \(\tau'\) and \(\tau\) on the left-hand side of the equation we started with, but then apply to \(\tau'\) a certain linear substitution in the corresponding \(G_\varkappa\), we return to the original equation.}

The first thing to examine more closely, then, is the substitution \(V\), whose coefficients we calculate from (3) as follows:
\[\left\{\begin{aligned} \alpha&\equiv(a^2+bc)n^{-1}, &\quad \delta&\equiv(bc+d^2)n^{-1}, \\ \beta&\equiv(a+d)bn^{-1}, &\quad \gamma&\equiv(a+d)cn^{-1}, \end{aligned}\right\}\Mod{m}. \tag{6}\]
It will be convenient now to set
\[\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}=\begin{pmatrix} n\alpha', & \beta' \\ n\gamma', & \delta' \end{pmatrix}.\tag{7}\]
This gives us one transformation of order \(n\) from each of the \(\varkappa\) systems of representatives in question if we let the modular substitution \(\begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix}\) run through a system of representatives in \(\Gamma_{\frac{\mu}{\varkappa}}\) with respect to the group \(\Gamma_\mu\) belonging to \(\tau(\omega)\). By (7), the coefficients of \(V\) in (6) now take the form
\[\left\{\begin{aligned} \alpha&\equiv n\alpha'^2+\beta'\gamma', &\quad \delta&\equiv n^{-1}\delta'^2+\beta'\gamma', \\ \beta&\equiv\beta'(\alpha'+\delta'n^{-1}), &\quad \gamma&\equiv\gamma'(n\alpha'+\delta'), \end{aligned}\right\}\Mod{m}. \tag{8}\]
The most noteworthy special case is the one in which the substitution \(V\) so obtained belongs to \(\Gamma_\mu\): \emph{It is always and only in this case that the modular equation belonging to the representative} (7) \emph{is carried into itself when \(\tau'\) and \(\tau\) are interchanged.}

Let us illustrate these theorems first by looking more closely at the case of the modular equations of level five, \(m=5\). We write \(V'\) for the operation of \(G_{60}\) on the right in (7), and we must also distinguish four cases, \(n\equiv 1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  \Mod{5}\):

First, if \(n\equiv 1\), it follows that
\[V^{-1}\equiv V'^2, \Mod{5}, \tag{9}\]
\NFolio{II}{124}which at once gives the theorem: \emph{Only if \(V'\) is the identity or one of the \(15\) operations of period two in \(G_{60}\) will \(V\) belong to the principal congruence group \(\Gamma_{60}\). Thus for \(n\equiv 1\Mod{5}\), only sixteen of the sixty modular equations are carried into themselves when the arguments are interchanged.}

If \(n\equiv -1\), we find
\[V^{-1}\equiv V'AV'A, \Mod{5}, \tag{10}\]
where, as usual, \(A\) denotes reflection in the imaginary \(\omega\)-axis. For \(V^{-1}\equiv 1\), we need \(V'A\) to be an operation of period two in the extended group \(\overline{G}_{60}\). Now this group had sixteen reflections (fifteen with a real symmetry circle and one without): \emph{For \(n\equiv -1\) too, then, there are sixteen modular equations that are carried into themselves when the arguments are interchanged.} The corresponding sixteen systems of representatives are of course by no means all the same as those that gave modular equations with interchangeable arguments when \(n\equiv +1\). Note, however, that the system belonging to the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\), for which \(V'=1\), gives \(V^{-1}\equiv 1\) in both cases.

To find, for \(n\equiv\pm 2\), the \(V'\) that give \(V\equiv 1\), we must find all the solutions of
\[\begin{gathered} \pm 2\alpha'^2+\beta'\gamma'\equiv\pm 3\delta'^2+\beta'\gamma'\equiv\pm 1, \\ (\pm 2\alpha'+\delta')\beta'\equiv(\pm 2\alpha'+\delta')\gamma'\equiv 0, \\ \alpha'\delta'-\beta'\gamma'\equiv 1.\end{gathered}\]
There are ten in both cases, \emph{so for \(n\equiv +2\) as for \(n\equiv -2\), a total of ten of the sixty modular equations have interchangeable arguments.} If we put \(V'=1\), we get \(V\equiv\begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix}\); hence the theorem: \emph{For \(n\equiv\pm 2\), the modular equation belonging to the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) is carried into itself when we replace \(\tau'\) by \(\tau\) and \(\tau\) by \(-\frac{1}{\tau'}\).} We may also note in passing: \emph{The modular equations belonging to the schemes \(\begin{pmatrix} 0, & -1 \\ n, & 0 \end{pmatrix}\), \(\begin{pmatrix} 0, & 2 \\ 2n, & 0 \end{pmatrix}\) are carried into themselves in all four cases when the arguments are interchanged.}

Next we take \(m=16\), but consider only the modular equations for \(\varphi\); for the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) we write the \NFolio{II}{125}equation as \(f(\varphi', \varphi)=0\). For this scheme (8) gives \(V\equiv\begin{pmatrix} n, & 0 \\ 0, & n^{-1} \end{pmatrix}\Mod{16}\), and by I, \Go{en-f-I-670}{p. 670},
\[\varphi(V^{-1}(\omega))=(-1)^{\frac{n^2-1}{8}}\varphi(\omega),\]
which in this special case takes the place of equation (4) above. This gives us the theorem: \emph{The modular equation \(f(\varphi', \varphi)=0\) is carried into itself if we put \(\varphi\) in place of \(\varphi'\) and at the same time \((-1)^{\frac{n^2-1}{8}}\varphi'\) in place of \(\varphi\);} here we therefore have interchangeability, to begin with, only for \(n=8h\pm 1\). To give schemes for the cases \(n=8h\pm 3\) as well, with corresponding modular equations \(f'=0\) in which the original and transformed moduli can be interchanged, we specialize (8) as follows:
\[\left\{\begin{aligned} n&=8h+3, V_3'(\omega)=\begin{pmatrix} 1, & 2 \\ 2, & 5 \end{pmatrix}, V_3\equiv\begin{pmatrix} 8h+7, & 0 \\ 0, & 8h+7 \end{pmatrix} \\ n&=8h+5, V_5'(\omega)=\begin{pmatrix} 1, & 4 \\ 4, & 17 \end{pmatrix}, V_5\equiv\begin{pmatrix} 8h+5, & 8 \\ 8, & 8h+13 \end{pmatrix} \end{aligned}\right\}(\text{mod. }16). \tag{11}\]
These substitutions \(V_\varkappa\) leave \(\varphi(\omega)\) unchanged, and so the corresponding modular equations \(f'(\varphi(V_\varkappa'(n\omega)), \varphi(\omega))=0\) are carried into themselves when the two arguments are interchanged. The action of the \(V_\varkappa'\) on \(\varphi\) also shows that \(f'\left(\frac{1+i}{\sqrt{2}}\varphi', \varphi\right)\) or \(f'(i\varphi', \varphi)\), as the case may be, gives directly the left-hand side \(f(\varphi', \varphi)\) of the equation belonging to the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\):
\[f'\left(\frac{1+i}{\sqrt{2}}\varphi', \varphi\right)=f(\varphi', \varphi),\quad n=8h+3, \tag{12}\]
\[f'(i\varphi', \varphi)=f(\varphi', \varphi),\quad n=8h+5. \tag{13}\]
We take any factor that may still occur here to have been absorbed into \(f\).~---

If a modular equation is carried into itself when the two moduli are interchanged, then, with the arguments treated as independent, its left-hand side certainly reproduces itself up to a factor when we interchange them. But it follows from the irreducibility of the equation, just as at level one, \emph{that in this case the left-hand side of the modular equation must actually be a symmetric function of its two arguments.} For the \(\varphi\) modular equations \(f(\varphi', \varphi)=0\), with \(\varphi'\), \(\varphi\) treated as independent, in the case \(n=8h\pm 3\) we can as yet infer only the equation \NFolio{II}{126}\[f(\varphi, -\varphi')=c\cdot f(\varphi', \varphi), \tag{14}\]
together with the further theorem: The polynomial \(f(\varphi', \varphi)\) in the two variables \(\varphi'\) and \(\varphi\) is symmetric in \(\frac{1+i}{\sqrt{2}}\varphi'\), \(\varphi\) or in \(i\varphi'\), \(\varphi\), according as \(n=8h+3\) or \(8h+5\). To determine \(c\) from this, however, let us make one more observation:

For a root \(\varphi'=\varphi(R(\omega))\) of our modular equation to become infinite, we must have \(R(\omega)=\frac{\alpha}{\gamma}\) with \(\alpha\equiv\gamma\equiv 1\Mod{2}\); for by I, \Go{en-f-I-665}{p. 665} (2), the argument of \(\varphi\) must then move into a cusp of the polygon equivalent to \(\omega=1\) \(\Mod{2}\). From the form of \(R\) (cf. (3) \Go{en-f-II-120}{p. 120}) we find conversely that
\[\omega=\frac{\alpha'}{\gamma'}=R^{-1}\left(\frac{\alpha}{\gamma}\right),\quad \alpha'\equiv\gamma'\equiv 1\Mod{2}, \tag{15}\]
so that the \(\varphi\) corresponding to \(\varphi'=\infty\) is likewise \(\infty\). Since we can easily reverse this reasoning, we get the following theorem, which is useful elsewhere as well: \emph{Of the two quantities \(\varphi'\) and \(\varphi\), each is an \Sp{integral} algebraic function of the other.} Thus \(f(\varphi', \varphi)\) has the form
\[f(\varphi', \varphi)=\varphi'^{\psi}+c\varphi^{\psi}+\cdots, \tag{16}\]
where in every omitted term the exponents of \(\varphi'\) and \(\varphi\) are both \(<\psi\).

Now \(c\) in formula (16) clearly has the same meaning as in (14), since \(\psi(n)\) is always even for \(n>2\). But the value of \(c\) follows at once from the fact that \(f(\varphi', \varphi)\) is symmetric in \(\frac{1+i}{\sqrt{2}}\varphi'\), \(\varphi\) or in \(i\varphi'\), \(\varphi\); clearly we have
\[\left\{\begin{aligned} c&=i^{\frac{3}{2}\psi(n)} &&\text{ for }n=8h+3, \\ c&=(-1)^{\frac{1}{2}\psi(n)} &&\text{ for }n=8h+5. \end{aligned}\right. \tag{17}\]
If we go back to the meaning of \(\psi(n)\), we finally reach the following theorem, valid in both cases \(n=8h\pm 3\): \emph{In the equation \(f(\varphi, -\varphi')=\pm f(\varphi', \varphi)\), the lower sign applies in just one case, that of a prime power \(n\); but if \(n\) has at least two distinct prime factors, the upper sign always applies.}

\SecHead{\SecMark{2-4-4-s3}{§ 3. Foundations of the invariant-theoretic method for constructing modular equations}}{§ 3.}{Foundations of the invariant-theoretic method for constructing modular equations.}
Let \(\tau(\omega)\) be a Hauptmodul that has in all \(\varkappa\) modular equations for a transformation of order \(n\). As we know, we can construct any given \NFolio{II}{127}one of them, \(f'(\tau', \tau) = 0\), from a first one, \(f(\tau', \tau) = 0\), by leaving \(\tau\) fixed and applying to \(\tau'\) a certain linear \(\tau'\) substitution in the group \(G_\varkappa\), the one assigned to the equation \(f' = 0\). If we write the left-hand sides of the \(\varkappa\) modular equations as polynomials in \(\tau'\) and \(\tau\), then in this sense we have the identity, even with \(\tau'\), \(\tau\) treated as independent:
\[f'(\tau', \tau) = \text{Const. } (c'\tau' + d')^\psi \cdot f\left(\frac{a'\tau' + b'}{c'\tau' + d'}, \tau\right). \tag{1}\]
But by the reciprocity we have just found between the original and transformed moduli, we can also start, for example, with \(f'(\tau', \tau) = 0\) and construct the other equations by leaving \(\tau'\) fixed and applying the operations of \(G_\varkappa\) to \(\tau\). In particular, there will be a certain substitution \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) in \(G_\varkappa\) which, applied to \(\tau\), leads back to \(f(\tau', \tau) = 0\); in this sense the equation
\[f(\tau', \tau) = \text{Const. } (c\tau + d)^\psi \cdot f'\left(\tau', \frac{a\tau + b}{c\tau + d}\right) \tag{2}\]
will hold identically. Combining the identities (1) and (2) gives the new identity
\[f(\tau', \tau) = C \cdot (c'\tau' + d')^\psi (c\tau + d)^\psi \cdot f\left(\frac{a'\tau' + b'}{c'\tau' + d'}, \frac{a\tau + b}{c\tau + d}\right), \tag{3}\]
where \(C\) is a numerical constant not yet determined more precisely.

\emph{We now take this identity as the starting point for an invariant-theoretic method for constructing modular equations.} We shall describe the method more fully at the end of this section; first we make a few preliminary remarks. Notice above all that for the particular modular equation \(f = 0\), (3) sets up a one-to-one correspondence of the finite group \(G_\varkappa\) with itself, which we can indicate by placing the substitutions side by side:
\[\begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix}, \begin{pmatrix} a, & b \\ c, & d \end{pmatrix}.\tag{4}\]
This correspondence of \(G_\varkappa\) with itself is very familiar to us: if we write out the modular equation in question as \(f[\tau(R(\omega)), \tau(\omega)] = 0\), then, since it holds identically in \(\omega\), we can also write
\[f[\tau(RV(\omega)), \tau(V(\omega))] = 0.\tag{5}\]
\NFolio{II}{128}We now choose \(V\) from \(\Gamma_{\frac{\mu}{\varkappa}}\) and further reduce this substitution with respect to \(\Gamma_\mu\), so that it corresponds to a particular substitution of the modulus in \(G_\varkappa\), say the second substitution in (4). As we see at once, not only \(\Gamma_\mu\) but also \(\Gamma_{\frac{\mu}{\varkappa}}\), reduced modulo \(m\), is transformed into itself by \(R\). Thus \(RVR^{-1}\) also belongs to \(\Gamma_{\frac{\mu}{\varkappa}}\) and, reduced with respect to \(\Gamma_\mu\), gives another operation of \(G_\varkappa\). A glance at (5) shows that this can only be the first substitution in (4). \emph{The correspondence of \(G_\varkappa\) with itself that we have here is precisely the one we arrived at elsewhere by transforming with \(R\).}

We shall now call two such substitutions (4), paired as we have just seen, \emph{one simultaneous substitution of the two variables \(\tau'\), \(\tau\)}; the \(\varkappa\) simultaneous substitutions then of course form, taken abstractly, our group \(G_\varkappa\) again. For the moment, then, let us express equation (3) by saying \emph{that every modular equation admits a group \(G_\varkappa\) of \(\varkappa\) distinct simultaneous substitutions.}

But this theorem and equation (3) come into their own only when we again take the \emph{homogeneous} point of view. Following the rules worked out in I, \Go{en-f-I-616}{p. 616} ff., we write, say, \(\tau(\omega)\) as the quotient of two modular forms \(\tau_1(\omega_1, \omega_2)\), \(\tau_2(\omega_1, \omega_2)\) and then set, as we did at level one (cf. \Go{en-f-II-37}{p. 37}):
\[\tau_i'(\omega_1, \omega_2) = \tau_i\left(\alpha\omega_1 + \beta\omega_2, \frac{\gamma\omega_1 + \delta\omega_2}{n}\right). \tag{6}\]
We take the substitutions (4) to have determinant 1; each substitution (4) then splits into \emph{two} homogeneous substitutions, and the stipulation (6) tells us exactly how to pair them. \emph{Altogether we get a homogeneous \(G_{2\varkappa}\) of simultaneous binary substitutions of the two sets of variables \(\tau_1'\), \(\tau_2'\) and \(\tau_1\), \(\tau_2\).} Above all, however, we now set
\[\tau_2'^{\psi} \tau_2^\psi f(\tau', \tau) = f(\tau_1', \tau_2'; \tau_1, \tau_2), \tag{7}\]
\emph{making the left-hand side of our modular equation a double binary form in the sets of variables \(\tau_1'\), \(\tau_2'\) and \(\tau_1\), \(\tau_2\), of dimension \(\psi\) in each set.} Equation (3) then takes the smoother form
\[f(a'\tau_1' + b'\tau_2', c'\tau_1' + d'\tau_2'; a\tau_1 + b\tau_2, c\tau_1 + d\tau_2) = C \cdot f(\tau_1', \tau_2'; \tau_1, \tau_2), \tag{8}\]
where the only change from (3) is that we have adjusted the meaning of the numerical factor \(C\) \NFolio{II}{129}for convenience. \emph{By \((8)\), the double binary form \(f\) has the fundamental property that each of the \(2\varkappa\) simultaneous substitutions of \(G_{2\varkappa}\) reproduces it up to a factor.}

As for the constant \(C\), it is particularly interesting that in the vast majority of cases we can give its value in advance by purely group-theoretic reasoning. This is because we already know the structure of the group \(G_\varkappa\) in each case. Take, for example, \(m = 5\), the case of the icosahedron. Then \(G_{2\varkappa}\) is the homogeneous icosahedral group. But as we know, this group can be generated by two substitutions \(S\), \(T\), the first of period five and the second of period four, with \((ST)^3 = 1\). \(T^2\) changes the signs of the four quantities \(\tau_i\), \(\tau_i'\), and this certainly leaves \(f\) unchanged. Applying \(T\), then, can at most change the sign of \(f\): \(C_T = \pm 1\), while \(f\) in general picks up a fifth root of unity as a factor when we apply \(S\): \(C_S = \varepsilon^\nu\). But since \(ST\) has period three, \(\pm \varepsilon^\nu\) must be a third root of unity, so \(C_S = C_T = +1\).\Fn{This is exactly the argument already used in vol. I, \Go{en-f-I-694}{p. 694}.} \emph{The left-hand side \(f(\zeta_1', \zeta_2'; \zeta_1, \zeta_2)\) of a modular equation of level five is absolutely invariant under all \(120\) simultaneous binary substitutions of \(G_{120}\).}

The same result holds for the modular equations for \(\xi\) at \(m = 3\), whereas at \(m = 2\) and 4 the group-theoretic argument we have described gives us as yet only \(C = \pm 1\) for the modular equations for \(\lambda\) and \(\mu\). To look a little more closely at the modular equations for \(\varphi(\omega)\) at \(m = 16\), we must start from the homogeneous dihedral group \(G_{32}\). It can be generated by a substitution \(S\) of period sixteen and a second one \(T\) of period four, with their product \(ST\) likewise of period four. But in place of \(S\) and \(T\) we can also take \(T\) and \(ST\) as generators of this \(G_{32}\), and again it is easy to see that under either \(T\) or \(ST\) the form \(f(\varphi_1', \varphi_2'; \varphi_1, \varphi_2)\) either remains unchanged or changes sign: \emph{Under the \(32\) homogeneous simultaneous substitutions of \(G_{32}\), the left-hand side \(f(\varphi_1', \varphi_2'; \varphi_1, \varphi_2)\) of a modular equation for \(\varphi\) either remains entirely unchanged or merely changes sign.} The only modular equations for which this kind of group-theoretic reasoning alone does not yet determine \(C\) are those for \(\sqrt[24]{\lambda(\lambda - 1)}\) at level \(m = 48\), since \NFolio{II}{130}here \(G_\varkappa\) is a \emph{cyclic} group \(G_{24}\). We shall not, however, consider these modular equations separately at this point.

Whenever \(C\) is no longer \(+1\) throughout but takes both values \(\pm 1\), exactly half of the substitutions of \(G_{2\varkappa}\) must clearly have \(C = +1\) and the other half \(C = -1\). Those \(\varkappa\) substitutions with \(C = +1\) must then form a normal subgroup \(G_\varkappa\) of \(G_{2\varkappa}\), which, when we pass to the inhomogeneous notation, gives a normal subgroup \(G_{\frac{\varkappa}{2}}\) of \(G_\varkappa\)\Fn{This argument was already used in vol. I, \Go{en-f-I-624}{p. 624} for the roots of \(\Delta\).}. Thus, if \(C = \pm 1\) really occurs for \(m = 4\), \(G_{\frac{\varkappa}{2}}\) is the tetrahedral group normal in the octahedral group; for \(m = 2\) it is the cyclic group \(G_3\) contained in \(G_6\); and for \(m = 16\), \(G_{\frac{\varkappa}{2}}\) would be one of the three subgroups \(G_8\) normal in the dihedral group \(G_{16}\).\Fn{Cf. I, \Go{en-f-I-466}{p. 466} ff.}

In every case we have now shown that our double binary forms \(f\) admit a \(G_{2\varkappa}\), or at least a \(G_\varkappa\), of homogeneous simultaneous substitutions, and we base on this result the following method of constructing the forms \(f(\tau_1', \tau_2'; \tau_1, \tau_2)\): \emph{Instead of studying the form of \(f\) directly, we set ourselves the preliminary task of finding, in general, the double binary forms of the same dimension in \(\tau_1'\), \(\tau_2'\) and in \(\tau_1\), \(\tau_2\) that in each case are (absolutely) invariant under the group of simultaneous substitutions.} In particular, we aim \emph{always to find the full systems of such forms; for then, taking account of their dimension \(\psi\), we can at once write down the left-hand sides of the modular equations in question as integral rational functions of the forms of that full system, with a few unknown numerical coefficients.} How we are to determine the latter will be a question for further consideration; first let us work out the invariant-theoretic approach just outlined by looking at a few examples.

\SecHead{\SecMark{2-4-4-s4}{§ 4. On constructing the full systems of forms by polarization in the case of cogredience}}{§ 4.}{On constructing the full systems of forms by polarization in the case of cogredience\Fn{For this section, cf. the textbooks on invariant theory, for example Clebsch, \emph{Theorie der binären algebraischen Formen} (Leipzig, 1872), first part § 7, or Gordan, \emph{Vorlesungen über Invariantentheorie} (edited by Kerschensteiner, Leipzig 1887), II, 1, § 7.}.}
How we carry out the approach we have just developed depends first of all on the nature, in each case, of the often-mentioned correspondence of the \NFolio{II}{131}group \(G_{2\varkappa}\) with itself. Clearly, the simplest possible case in this respect is the one in which each operation of \(G_{2\varkappa}\) is assigned to itself. In that case the binary variables \(\tau_1'\), \(\tau_2'\) always undergo the same substitution at the same time as \(\tau_1\), \(\tau_2\), so that we call the two systems \emph{cogredient}\Fn{Cf. “Ikos.” p. 232.}. Let us work out at once what reasoning leads to the desired full system of forms in this case of cogredience! This is a familiar approach in invariant theory, which we shall derive here very briefly.

Let \(f(\tau_1', \tau_2'; \tau_1, \tau_2)\), or more briefly \(f(\tau_i', \tau_i)\), be any double binary form of dimension \(\nu\) in each set of variables that is invariant under \(G_{2\varkappa}\). Setting the two sets of variables equal, \(\tau_i' = \tau_i\), turns \(f\) into a single binary form
\[f(\tau_1, \tau_2; \tau_1, \tau_2) = g(\tau_1, \tau_2)\tag{1}\]
of dimension \(2\nu\), which likewise remains unchanged under the operations of \(G_{2\varkappa}\). Now take the \(\nu\)th polar of this last form in \(\tau_1'\), \(\tau_2'\) and write it as
\[g_\nu(\tau_1', \tau_2'; \tau_1, \tau_2) = \frac{\nu!}{(2\nu)!} \left(\tau_1' \frac{\partial g}{\partial \tau_1} + \tau_2' \frac{\partial g}{\partial \tau_2}\right)^\nu, \tag{2}\]
where on the right we have used familiar symbolic notation for the higher derivatives of \(g\). It is a theorem proved in elementary invariant theory that a form \(g(\tau_1, \tau_2)\) has each of its polars as a covariant, provided only that the new variables are cogredient with the old ones. Thus \(g_\nu(\tau_i', \tau_i)\) too is an invariant of \(G_{2\varkappa}\).

Now let us use Euler's theorem on homogeneous functions to conclude from (2) that
\[g_\nu(\tau_1, \tau_2; \tau_1, \tau_2) = g(\tau_1, \tau_2);\tag{3}\]
for that very reason, (1) tells us that the difference
\[f(\tau_1', \tau_2'; \tau_1, \tau_2) - g_\nu(\tau_1', \tau_2'; \tau_1, \tau_2)\tag{4}\]
must vanish identically under the condition \(\tau_i' = \tau_i\). This in turn implies that the form (4) must have the determinant
\[(\tau', \tau) = \tau_1' \tau_2 - \tau_1 \tau_2'\tag{5}\]
as a factor, so that we get the identity \NFolio{II}{132}\[f(\tau_1', \tau_2'; \tau_1, \tau_2) = g_\nu(\tau_i', \tau_i) + (\tau', \tau) \cdot f_{\nu-1}(\tau_i', \tau_i), \tag{6}\]
where \(f_{\nu-1}\) is a double binary form of dimension \(\nu - 1\) in each of the two sets of variables.

The determinant (5) has the distinguishing property of remaining unchanged under every simultaneous substitution of the cogredient variables \(\tau_i'\), \(\tau_i\), since we fixed these substitutions to have determinant \(+1\); for this reason we call \((\tau', \tau)\) an \emph{identical invariant}. From the identity (6) it follows, then, that \(f_{\nu-1}\) too must remain unchanged under all \(2\varkappa\) operations of \(G_{2\varkappa}\). But now the same line of thought repeats itself, for we can apply it to \(f_{\nu-1}\) just as well as we did to \(f\) itself. We shall arrive at an identity of the same form as (6):
\[f_{\nu-1}(\tau_i', \tau_i) = g_{\nu-1}(\tau_i'; \tau_i) + (\tau', \tau) \cdot f_{\nu-2}(\tau_i'; \tau_i).\]
If we now apply the same reasoning to \(f_{\nu-2}\) and so on, for a total of \(\nu\) times in succession, and then eliminate \(f_{\nu-1}\), \(f_{\nu-2}\) and so on from all these equations, we finally get the identity
\[f(\tau_i'; \tau_i) = g_\nu + (\tau', \tau) \cdot g_{\nu-1} + (\tau', \tau)^2 \cdot g_{\nu-2} + \cdots + (\tau', \tau)^\nu \cdot g_0. \tag{7}\]
\emph{Here the \(g_\mu\) are always \(\mu\)th polars of single binary forms of dimension \(2\mu\) that belong to \(G_{2\varkappa}\) in the sense repeatedly mentioned. Every form \(f(\tau_i'; \tau_i)\) characterized above can be built up rationally and integrally from such polars and the identical invariant \((\tau', \tau)\).}

In the realm of single binary forms, in every case we shall study, all the forms for the given \(G_{2\varkappa}\) can be built up rationally and integrally from \emph{three} special forms of the same kind, \(F_1\), \(F_2\), \(F_3\). These forms are of course of even dimension (since they remain unchanged even when \(\tau_1\), \(\tau_2\) change sign simultaneously). On the other hand, the polar of a sum is the sum of the polars of its terms, so to express all the polars \(g_\nu\) rationally and integrally we clearly need only polarize as described the forms \(F_1^\alpha F_2^\beta F_3^\gamma\) with arbitrary positive integers \(\alpha\), \(\beta\), \(\gamma\). But this task can be reduced by the following reasoning. Let the total dimension of \(F_1^\alpha F_2^\beta F_3^\gamma\) be \(2\nu\), and let \(G_\nu(\tau_i', \tau_i)\) be its \(\nu\)th polar. Let \(G_1(\tau_i', \tau_i)\), \(G_2(\tau_i', \tau_i)\), \(G_3(\tau_i', \tau_i)\) further be the polars derived from \(F_1\), \(F_2\), \(F_3\) that have the same dimension in the original and the new variables. The very same reasoning that led to formula (6) now gives the identity \NFolio{II}{133}\[G_\nu(\tau_i', \tau_i) = G_1^\alpha G_2^\beta G_3^\gamma + (\tau', \tau) \cdot f_{\nu-1}(\tau_i', \tau_i), \tag{8}\]
where \(f_{\nu-1}\) is an invariant form of dimension \((\nu - 1)\) in each set of variables. Here we must combine formula (8) with (7) in a recursive procedure. By (7) we express \(f_{\nu-1}\) in terms of \((\tau', \tau)\) and polars of single binary forms whose dimension is \(\leqq 2\nu - 2\). We write these latter forms in turn as sums of terms \(F_1^\delta F_2^\varepsilon F_3^\zeta\), and then, by (8), we must build up their polars rationally and integrally from \((\tau', \tau)\), \(G_1\), \(G_2\), \(G_3\) and from forms \(f(\tau_i', \tau_i)\) whose dimension in each set of variables is now \(\leqq \nu - 2\). We see at once how the process we have begun comes to an end after a finite number of steps, and in particular we get the main theorem: \emph{Every double binary form of the same dimension in the two sets of variables that is invariant under the \(2\varkappa\) simultaneous substitutions of \(G_{2\varkappa}\) can be expressed rationally and integrally in \((\tau', \tau)\), \(G_1(\tau_i', \tau_i)\), \(G_2(\tau_i', \tau_i)\), \(G_3(\tau_i', \tau_i)\).}

This completely settles the question of the full system of double binary forms in the case of cogredience.

\SecHead{\SecMark{2-4-4-s5}{§ 5. On the scope of the case of cogredience}}{§ 5.}{On the scope of the case of cogredience.}
Before we actually construct full systems of forms by the rules of the preceding section, we must see how far the case of cogredience, the only one we have considered so far, extends. For this purpose we need the following group-theoretic argument, in which we may restrict ourselves to the inhomogeneous group \(G_\varkappa\); it was already discussed, specifically for \(m = 5\), in “Ikos.” p. 232 ff.

We can at once give \(\varkappa\) ways of putting the group \(G_\varkappa\) into holohedrically isomorphic correspondence with itself: we transform \(G_\varkappa\) in turn by its \(\varkappa\) substitutions, each time assigning the transformed substitution to the original one. For one of these correspondences to be the identity and hence give cogredience, the substitution of \(G_\varkappa\) used for the transformation must be distinguished within this group. For the groups we are considering this is generally true only of the identity. The only exception is the dihedral group \(G_{2\nu}\) with \emph{even} \(\nu\), where in fact there is a distinguished \(V_2\) besides 1\Fn{For brevity we leave aside the modular equations for \(\sqrt[24]{\lambda(\lambda - 1)}\), for which \(G_\varkappa\) is cyclic, especially since others have studied these equations at length (cf. below).}. In this way we get \NFolio{II}{134}a total of \(\varkappa\) distinct correspondences of \(G_\varkappa\) with itself, or \(\frac{\varkappa}{2}\) for the dihedron with even \(\nu\).

Now suppose we have any holohedrically isomorphic correspondence of \(G_\varkappa\) with itself. From it we can construct at once a total of \(\varkappa\) or \(\frac{1}{2}\varkappa\) such correspondences if we follow it by transforming by the operations of \(G_\varkappa\) in the way just described. We collect these \(\varkappa\) or \(\frac{1}{2}\varkappa\) correspondences into a \emph{class}; if the identity correspondence is among them, we are plainly back at the first class, which we can now call the “class of cogredience.” This particular class of cogredience exists for every group \(G_\varkappa\), of course. Whether there are any further classes naturally depends on the nature of the group \(G_\varkappa\); at any rate it is clear \emph{that the total number of possible correspondences of \(G_\varkappa\) with itself is a multiple of \(\varkappa\), or of \(\frac{1}{2}\varkappa\), and that dividing this number by \(\varkappa\), or by \(\frac{1}{2}\varkappa\), gives the number of classes.}

For our questions in invariant theory about the double binary forms belonging to each correspondence of \(G_\varkappa\), we shall have dealt with all \(\varkappa\) or \(\frac{1}{2}\varkappa\) correspondences in a class at once if we have calculated the full system of forms for just one of them. Clearly, things stand here exactly as they do with the modular equations themselves: \emph{In the forms of that full system we shall keep, say, \(\tau_1'\), \(\tau_2'\) fixed and apply to \(\tau_1\), \(\tau_2\) in turn all the substitutions of the homogeneous \(G_{2\varkappa}\), to find the full systems of forms for all \(\varkappa\) or \(\frac{1}{2}\varkappa\) correspondences in question of the group with itself.} Merely changing the signs of \(\tau_1\), \(\tau_2\) gives no essentially new forms, and for the dihedron with even \(\nu\), the distinguished \(V_2\) also leads back to essentially the same system of forms.

For what follows, it is essential that we can give in advance, for each of the groups \(G_\varkappa\) under consideration, the number of isomorphic correspondences of that group with itself. Let us explain this first for the icosahedral group \(G_{60}\), as follows. The group \(G_{60}\) can be generated by two of its substitutions \(V_5\), \(V_2\) with \((V_5 V_2)^3 = 1\). In a correspondence of \(G_{60}\) with itself, \(V_5\), \(V_2\) in turn correspond to two substitutions \(V_5'\), \(V_2'\) with \((V_5' V_2')^3 = 1\). Conversely, we can always define an isomorphic correspondence of \(G_{60}\) with itself by making any two such pairs of substitutions \(V_5\), \(V_2\) and \(V_5'\), \(V_2'\) \NFolio{II}{135}correspond to one another\Fn{Cf. I, \Go{en-f-I-455}{p. 455} ff.}. Now we already found in I, \Go{en-f-I-481}{p. 481}, that there are 120 pairs \(V_5\), \(V_2\) of the stated kind in every \(G_{60}\), \emph{so an icosahedral group can be put into isomorphic correspondence with itself in \(120\) ways. These \(120\) ways form \Sp{two} classes, one of them the class of cogredience}\Fn{On this, cf. “Ikos.” l. c.}.

We now ask whether both classes actually occur in a transformation of order \(n\) of level five. They do, as we can readily show in detail. For the degree of transformation \(n\), we must distinguish the cases \(n \equiv \pm 1, \pm 2, \Mod{5}\). \emph{The first case \(n \equiv 1\) plainly belongs to the class of cogredience, which the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) gives us directly.} In the second case \(n \equiv -1\), if we again take the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) as our starting point, the homogeneous substitutions \(S\), \(T\) correspond to the new substitutions \(S^{-1}\), \(T^{-1}\). But these substitutions satisfy the congruences
\[S^{-1} \equiv U^{-1}SU, \quad T^{-1} \equiv U^{-1}TU, \Mod{5},\]
where \(U\) denotes the homogeneous substitution \(\begin{pmatrix} 2, & 0 \\ 0, & 3 \end{pmatrix}\). Thus they come from \(S\) and \(T\) by transformation by an operation of \(G_{60}\) itself. \emph{So \(n \equiv -1\) also leads to the class of cogredience, and if we want to keep to the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) throughout, we shall derive a full system of forms for \(n \equiv -1\) from the one for cogredience by putting \(-\zeta_2\), \(\zeta_1\) in place of \(\zeta_1\), \(\zeta_2\) in the latter.} The two remaining cases \(n \equiv \pm 2\), however, necessarily lead to the second class, which we may call the \emph{class of digredience}\Fn{In the Vorlesungen über das Ikosaeder the case just mentioned is called the case of \emph{contragredience}. But the term suggested in the text seems preferable, since we shall use the notion of contragredience further on in a standard sense that does not apply here.}. Indeed, when we use the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\), the operations \(S^{\pm 2}\) assigned to the operation \(S\) are conjugate to one another within \(G_{120}\), but not to \(S\). The cases \(n \equiv \pm 2 \Mod{5}\) are therefore not yet covered by the rules of the preceding section; we must consider them separately further on.

\NFolio{II}{136}Now notice also that the octahedral group \(G_{24}\) contains six \(V_4\), and since four edges run out from each vertex of the octahedron, we can assign to each \(V_4\) four \(V_2\) that give \((V_4 V_2)^3 = 1\). Thus \(G_{24}\) can be put into isomorphic correspondence with itself in only 24 ways, so that here the class of cogredience alone exists. For the tetrahedral group \(G_{12}\) we find at once 24 pairs \(V_3\), \(V_2\) with \((V_3 V_2)^3 = 1\). Here, then, we have two classes to begin with, but they plainly merge into one as soon as we also allow ourselves to transform \(G_{12}\) by the substitutions of the octahedral group in which \(G_{12}\) is normal: \emph{For the modular equations for \(\mu(\omega)\) and \(\xi(\omega)\), the polarization procedures of the preceding section thus already give us the full systems of forms for every case.}

There remains the case of a dihedral group \(G_{2\nu}\), which we generate from two inhomogeneous substitutions \(s\) and \(t\) satisfying the conditions
\[s^\nu = 1, \quad t^2 = 1, \quad (st)^2 = 1.\]
Among the substitutions \(s^\nu\), \(\varphi(\nu)\) have period \(\nu\); any one of these, combined with one of the \(\nu\) substitutions \(s^\nu t\), gives \(G_{2\nu}\). Thus this group can be put into isomorphic correspondence with itself in \(\nu\varphi(\nu)\) ways, and these ways form \(\frac{1}{2}\varphi(\nu)\) or \(\varphi(\nu)\) classes according as \(\nu\) is odd or even. For \(\nu = 3\) we have only the one class of cogredience, \emph{so for the modular equations for \(\lambda\) at \(m = 2\) the polarization procedures of the preceding section provide a complete basis.} For the modular equations for \(\varphi(\omega) = \sqrt[4]{k(\omega)}\) at \(m = 16\), four classes arise to begin with, but only two actually occur in transformations of order \(n\). In fact, for the operations \(s\), \(t\) we have
\[s(\varphi) = e^{\frac{\pi i}{4}}\varphi, \quad t(\varphi) = \frac{1}{\varphi}, \tag{1}\]
which by table (5) in I, \Go{en-f-I-670}{p. 670} correspond to the modular substitutions \(\begin{pmatrix} 1, & 2 \\ 0, & 1 \end{pmatrix}\), \(\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}\), respectively. If we base the transformation of order \(n\) on the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\), then plainly we are to assign to the two substitutions (1) the following:
\[s'(\varphi) = e^{\frac{\pi i n}{4}}\varphi, \quad t'(\varphi) = \frac{1}{\varphi}. \tag{2}\]
For \(n = 8h + 1\) we have cogredience directly; but for \(n = 8h - 1\) too we are in the class of cogredience, since \NFolio{II}{137}here we have
\[s' = t^{-1}st, \quad t' = t^{-1}tt.\]
The two cases \(n = 8h \pm 3\), however, belong to a second class. But let us keep in mind that here too the correspondence of \(G_{16}\) with itself fixed by (1) and (2) for \(n = 8h - 3\) is carried into the one for \(n = 8h + 3\) by transforming with \(t\). If we are again to distinguish the two classes that have come into play as those of cogredience and digredience, note the following: \emph{For the cases of cogredience, which occur when \(n = 8h \pm 1\), the results of the preceding section provide a complete basis; the cases of digredience, namely \(n = 8h \pm 3\), remain to be dealt with.}

\SecHead{\SecMark{2-4-4-s6}{§ 6. Construction of the full systems of forms for the modular equations of the icosahedron that arise for m = 5}}{§ 6.}{Construction of the full systems of forms for the modular equations of the icosahedron that arise for \(m = 5\).}
From the whole field covered by our discussion so far, we now single out for closer study, first, the modular equations of level five and then those of \(\varphi(\omega)\) that arise for \(m = 16\). We shall therefore construct the full systems of forms for these equations alone, which plainly gives us a chance to investigate the only two cases not already settled by our treatment of cogredience. We begin with the \(\zeta\)-forms. To keep the notation clear, it is better not to write the transformed \(\zeta_1\), \(\zeta_2\) as \(\zeta_1'\), \(\zeta_2'\) as before, but to give them names of their own, say \(\eta_1\), \(\eta_2\). Now, if \(\zeta_1\), \(\zeta_2\) are really to be modular forms of level five, we must understand by \(\zeta_1\), \(\zeta_2\) the quantities we formerly denoted by \(\zeta_3\), \(\zeta_4\) (cf. I, \Go{en-f-I-631}{p. 631} (9)). Accordingly, for the generators \(S\), \(T\) of the homogeneous icosahedral group we must take the substitutions given l. c. in (10). In working out the details, we distinguish at once between cogredience and digredience.

First, in the case of cogredience, the generators of the group \(G_{120}\) of simultaneous substitutions are:
\[\begin{aligned} S:\quad & \eta_1' = \varepsilon^3 \eta_1, \quad \eta_2' = \varepsilon^2 \eta_2; \quad \zeta_1' = \varepsilon^3 \zeta_1, \quad \zeta_2' = \varepsilon^2 \zeta_2 \\ T:\quad & \left\{\begin{aligned} \sqrt{5}\, \eta_1' &= + (\varepsilon - \varepsilon^4)\eta_1 - (\varepsilon^2 - \varepsilon^3)\eta_2, \\ \sqrt{5}\, \eta_2' &= - (\varepsilon^2 - \varepsilon^3)\eta_1 - (\varepsilon - \varepsilon^4)\eta_2; \\ \sqrt{5}\, \zeta_1' &= + (\varepsilon - \varepsilon^4)\zeta_1 - (\varepsilon^2 - \varepsilon^3)\zeta_2, \\ \sqrt{5}\, \zeta_2' &= - (\varepsilon^2 - \varepsilon^3)\zeta_1 - (\varepsilon - \varepsilon^4)\zeta_2. \end{aligned}\right. \end{aligned} \tag{1}\]
\NFolio{II}{138}Besides the identical invariant \(\mathsf{A}_1 = \eta_1\zeta_2 - \eta_2\zeta_1\), the full system of forms comprises the sixth, tenth, and fifteenth polars of the three familiar icosahedral forms \(f\), \(H\), \(T\), respectively. These polars are calculated on p. 215 of the Vorlesungen über das Ikosaeder. The forms \(B'\), \(C'\), \(D\) given there are precisely the polars in question, if only we replace the quantities \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_2\) used l. c. by what they stand for:
\[\mathsf{A}_0 = -\frac{1}{2}(\eta_1\zeta_2 + \eta_2\zeta_1), \quad \mathsf{A}_1 = \eta_2\zeta_2, \quad \mathsf{A}_2 = -\eta_1\zeta_1\]
(cf. “Ikos.” p. 211). Keeping the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) for the transformation, we thus find, first, for the case \(n = 5h + 1\), the following

\Center{\emph{full system of forms in the \(\eta_i\), \(\zeta_i\) for \(n \equiv 1 \Mod{5}\):}}
\noindent \[\left\{\begin{aligned} \mathsf{A}_1 &= \eta_1\zeta_2 - \eta_2\zeta_1, \\ \mathsf{A}_6 &= 42(\eta_1\zeta_2 + \eta_2\zeta_1)(\eta_1^5\zeta_1^5 - \eta_2^5\zeta_2^5) \\ &\quad + \{\eta_1^6\zeta_2^6 + \eta_2^6\zeta_1^6 + 6^2\eta_1\eta_2\zeta_1\zeta_2(\eta_1^4\zeta_2^4 + \eta_2^4\zeta_1^4) \\ &\quad + 15^2\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2(\eta_1^2\zeta_2^2 + \eta_2^2\zeta_1^2) + 20^2\eta_1^3\eta_2^3\zeta_1^3\zeta_2^3\}, \\ \mathsf{A}_{10} &= 17 \cdot 22(\eta_1^{10}\zeta_1^{10} + \eta_2^{10}\zeta_2^{10}) - 66(\eta_1^5\zeta_1^5 - \eta_2^5\zeta_2^5) \\ &\quad \cdot \{21(\eta_1^5\zeta_2^5 + \eta_2^5\zeta_1^5) + 175\eta_1\eta_2\zeta_1\zeta_2(\eta_1^3\zeta_2^3 + \eta_2^3\zeta_1^3) \\ &\quad + 450\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2(\eta_1\zeta_2 + \eta_2\zeta_1)\} \\ &\quad + \{(\eta_1^{10}\zeta_2^{10} + \eta_2^{10}\zeta_1^{10}) + 10^2\eta_1\eta_2\zeta_1\zeta_2(\eta_1^8\zeta_2^8 + \eta_2^8\zeta_1^8) \\ &\quad + 45^2\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2(\eta_1^6\zeta_2^6 + \eta_2^6\zeta_1^6) \\ &\quad + 120^2\eta_1^3\eta_2^3\zeta_1^3\zeta_2^3(\eta_1^4\zeta_2^4 + \eta_2^4\zeta_1^4) \\ &\quad + 210^2\eta_1^4\eta_2^4\zeta_1^4\zeta_2^4(\eta_1^2\zeta_2^2 + \eta_2^2\zeta_1^2) + 252^2\eta_1^5\eta_2^5\zeta_1^5\zeta_2^5\}, \\ \mathsf{A}_{15} &= (\eta_1^{15}\zeta_1^{15} + \eta_2^{15}\zeta_2^{15}) + (\eta_1^{10}\zeta_1^{10} - \eta_2^{10}\zeta_2^{10}) \\ &\quad \cdot \{11(\eta_1^5\zeta_2^5 + \eta_2^5\zeta_1^5) + 75\eta_1\eta_2\zeta_1\zeta_2(\eta_1^3\zeta_2^3 + \eta_2^3\zeta_1^3) \\ &\quad + 175\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2(\eta_1\zeta_2 + \eta_2\zeta_1)\} - (\eta_1^5\zeta_1^5 + \eta_2^5\zeta_2^5) \\ &\quad \cdot \{(\eta_1^{10}\zeta_2^{10} + \eta_2^{10}\zeta_1^{10}) + 25\eta_1\eta_2\zeta_1\zeta_2(\eta_1^8\zeta_2^8 + \eta_2^8\zeta_1^8) \\ &\quad + 225\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2(\eta_1^6\zeta_2^6 + \eta_2^6\zeta_1^6) \\ &\quad + 975\eta_1^3\eta_2^3\zeta_1^3\zeta_2^3(\eta_1^4\zeta_2^4 + \eta_2^4\zeta_1^4) \\ &\quad + 2275\eta_1^4\eta_2^4\zeta_1^4\zeta_2^4(\eta_1^2\zeta_2^2 + \eta_2^2\zeta_1^2) + 3003\eta_1^5\eta_2^5\zeta_1^5\zeta_2^5\}. \end{aligned}\right. \tag{2}\]

If now, in the case \(n = 5h - 1\) as well, we keep the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) for the transformation, the rules of the preceding section give us the corresponding system of forms: we simply leave the \(\eta_i\) unchanged and write \(-\zeta_2\), \(\zeta_1\) in place of \(\zeta_1\), \(\zeta_2\). This gives the following

\NFolio{II}{139}\Center{\emph{full system of forms in the \(\eta_i\), \(\zeta_i\) for \(n \equiv -1 \Mod{5}\):}}
\noindent \[\left\{\begin{aligned} &\mathsf{B}_1(\eta_1, \eta_2; \zeta_1, \zeta_2) = \mathsf{A}_1(\eta_1, \eta_2; -\zeta_2, \zeta_1) = \eta_1\zeta_1 + \eta_2\zeta_2, \\ &\mathsf{B}_k(\eta_1, \eta_2; \zeta_1, \zeta_2) = \mathsf{A}_k(\eta_1, \eta_2; -\zeta_2, \zeta_1); \quad k = 6, 10, 15. \end{aligned}\right. \tag{3}\]

For the case of digredience, too, the full system of double binary forms was worked out (from \emph{Gordan}'s investigations) in the Vorlesungen über das Ikosaeder, where it can be found at the top of p. 196. But it may be hard to follow that argument out of context, so let us briefly sketch a line of thought that leads to those forms. We assume \(n \equiv 2 \Mod{5}\) and must then assign to the homogeneous substitutions \(S\), \(T\) the following two operations:
\[S' = S^2, \quad T' \equiv \begin{pmatrix} 0, & 3 \\ 3, & 0 \end{pmatrix} \equiv \begin{pmatrix} 0, & -1 \\ 1, & 0 \end{pmatrix} \cdot \begin{pmatrix} 3, & 0 \\ 0, & 2 \end{pmatrix}, \Mod{5}.\]
The generators of the group \(G_{120}\) of 120 simultaneous substitutions are accordingly:
\[\begin{aligned} S:\quad & \eta_1' = \varepsilon\eta_1, \quad \eta_2' = \varepsilon^4 \eta_2; \quad \zeta_1' = \varepsilon^3 \zeta_1, \quad \zeta_2' = \varepsilon^2 \zeta_2, \\ T:\quad & \left\{\begin{aligned} \sqrt{5}\eta_1' &= - (\varepsilon^2 - \varepsilon^3)\eta_1 - (\varepsilon - \varepsilon^4)\eta_2; \\ \sqrt{5}\eta_2' &= - (\varepsilon - \varepsilon^4)\eta_1 + (\varepsilon^2 - \varepsilon^3)\eta_2, \\ \sqrt{5}\zeta_1' &= + (\varepsilon - \varepsilon^4)\zeta_1 - (\varepsilon^2 - \varepsilon^3)\zeta_2; \\ \sqrt{5}\zeta_2' &= - (\varepsilon^2 - \varepsilon^3)\zeta_1 - (\varepsilon - \varepsilon^4)\zeta_2. \end{aligned}\right. \end{aligned} \tag{4}\]
Thus each \(\zeta\)-substitution becomes the corresponding \(\eta\)-substitution when we put \(\varepsilon^2\) in place of \(\varepsilon\); in making this replacement we must also change the sign of \(\sqrt{5} = \varepsilon + \varepsilon^4 - \varepsilon^2 - \varepsilon^3\).

The forms we seek are in any case integral homogeneous functions of the four quantities:
\[y_1 = \eta_2\zeta_2, \quad y_2 = \eta_2\zeta_1, \quad y_3 = -\eta_1\zeta_2, \quad y_4 = \eta_1\zeta_1. \tag{5}\]
A simple calculation shows how these quantities behave under the operations \(S\) and \(T\) given in (4):
\[\begin{aligned} S:\quad & y_\nu' = \varepsilon^\nu y_\nu, \\ T:\quad & \left\{\begin{aligned} \sqrt{5}y_1' &= + y_1 - \frac{1 - \sqrt{5}}{2}y_2 + \frac{1 + \sqrt{5}}{2}y_3 - y_4, \\ \sqrt{5}y_2' &= - \frac{1 - \sqrt{5}}{2}y_1 - y_2 + y_3 + \frac{1 + \sqrt{5}}{2}y_4, \\ \sqrt{5}y_3' &= + \frac{1 + \sqrt{5}}{2}y_1 + y_2 - y_3 - \frac{1 - \sqrt{5}}{2}y_4, \\ \sqrt{5}y_4' &= - y_1 + \frac{1 + \sqrt{5}}{2}y_2 - \frac{1 - \sqrt{5}}{2}y_3 + y_4. \end{aligned}\right. \end{aligned} \tag{6}\]
\NFolio{II}{140}Now set (\(\nu = 0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\)):
\[z_\nu = \varepsilon^\nu y_1 + \varepsilon^{2\nu} y_2 + \varepsilon^{3\nu} y_3 + \varepsilon^{4\nu} y_4. \tag{7}\]
From these five formulas we can calculate the \(y\) at once in the form:
\[5y_\nu = z_0 + \varepsilon^{-\nu} z_1 + \varepsilon^{-2\nu} z_2 + \varepsilon^{-3\nu} z_3 + \varepsilon^{-4\nu} z_4. \tag{8}\]
We can therefore write the forms we seek as integral homogeneous functions of the \(z_\nu\) as well. But from (6) we calculate that the \(z\) behave as follows under \(S\) and \(T\):
\[\left\{\begin{aligned} S:\quad & z_\nu' = z_{\nu+1}, \\ T:\quad & z_0' = z_0, \quad z_1' = z_2, \quad z_2' = z_1, \quad z_3' = z_4, \quad z_4' = z_3. \end{aligned}\right. \tag{9}\]
The simultaneous change of sign of the \(\eta_i\), \(\zeta_i\) leaves the \(y_\nu\) unchanged, so the generating permutations (9) give an icosahedral group \(G_{60}\), and it is immediately clear that this is the group of even permutations of the five \(z_\nu\).

If we now write the left-hand side of the modular equation as an integral homogeneous function of the \(z\), the result just reached shows that it takes the form
\[f(\eta_1, \eta_2; \zeta_1, \zeta_2) = s_1 + s_2\sqrt{D}, \tag{10}\]
where \(s_1\), \(s_2\) are any two symmetric integral functions of the five \(z_\nu\), and \(D\) is the discriminant of the \(z_\nu\). But by the rules developed in \Go{en-2-4-4-s2}{§ 2} (\Go{en-f-II-124}{p. 124}), \(f(\eta_i, \zeta_i)\) must reproduce itself up to a factor when we replace \(\eta_1\), \(\eta_2\), \(\zeta_1\), \(\zeta_2\) by \(-\zeta_2\), \(\zeta_1\), \(\eta_1\), \(\eta_2\), respectively. This change gives the permutation \(y_\nu' = y_{2\nu}\) of the \(y\), which in turn gives the \emph{odd} permutation \(z_\nu' = z_{3\nu}\) of the \(z\), so that \((s_1 - s_2\sqrt{D})\) must agree with \((s_1 + s_2\sqrt{D})\) up to a factor. Clearly, this is possible only if either \(s_1\) or \(s_2\) vanishes identically, and the first of these two cases is impossible because the modular equation would then be reducible. \emph{The left-hand side of the modular equation is therefore an integral symmetric function of the five \(z_\nu\), and as such is integral and rational in the elementary symmetric functions of the quantities \(z_\nu\).}

If, on the strength of this result, we turn to, say, the five power sums of the \(z_\nu\) for a full system of forms, it matters that by (7) both the sum of the \(z\) and the sum of their squares are identically zero. Only the third, fourth, and fifth power sums remain. When we express them in terms of \(\eta_i\), \(\zeta_i\), we remove the factors 15, 20, and 5, respectively. This gives the following

\NFolio{II}{141}\Center{\emph{full system of forms for \(n \equiv 2 \Mod{5}\):}}
\noindent \[\left\{\begin{aligned} \mathsf{A}_3 &= \eta_1^3\zeta_1\zeta_2^2 + \eta_1^2\eta_2\zeta_1^3 - \eta_1\eta_2^2\zeta_2^3 + \eta_2^3\zeta_1^2\zeta_2, \\ \mathsf{A}_4 &= - \eta_1^4\zeta_1^3\zeta_2 - \eta_1^3\eta_2\zeta_2^4 - 3\eta_1^2\eta_2^2\zeta_1^2\zeta_2^2 \\ &\quad + \eta_1\eta_2^3\zeta_1^4 + \eta_2^4\zeta_1\zeta_2^3, \\ \mathsf{A}_5 &= \eta_1^5(\zeta_1^5 - \zeta_2^5) + 10\eta_1^4\eta_2\zeta_1^2\zeta_2^3 - 10\eta_1^3\eta_2^2\zeta_1^4\zeta_2 \\ &\quad + 10\eta_1^2\eta_2^3\zeta_1\zeta_2^4 + 10\eta_1\eta_2^4\zeta_1^3\zeta_2^2 + \eta_2^5(\zeta_1^5 + \zeta_2^5). \end{aligned}\right. \tag{11}\]
For the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) we can now pass directly from this to the

\Center{\emph{full system of forms for \(n \equiv 3 \Mod{5}\):}}
\noindent \[\mathsf{B}_k(\eta_1, \eta_2; \zeta_1, \zeta_2) = \mathsf{A}_k(\eta_1, \eta_2; -\zeta_2, \zeta_1). \tag{12}\]

\SecHead{\SecMark{2-4-4-s7}{§ 7. Construction of the full systems of forms for the modular equations of φ(ω) that arise for m = 16}}{§ 7.}{Construction of the full systems of forms for the modular equations of \(\varphi(\omega)\) that arise for \(m = 16\).}
Finally, we want to give the full systems of forms for the level 16 modular equations of \(\varphi(\omega) = \sqrt[4]{k}\) as well. Here again it is convenient to change our notation much as we did in the preceding section. Let us go back, say, to the long-established notation \(\varphi = u\), \(\varphi' = v\), and then, to write these modular functions in homogeneous form, replace them by the ratios \(u_1 : u_2\) and \(v_1 : v_2\), respectively. As we shall see, there is no need to define these \(u_1\), \(u_2\), and so on more explicitly as modular forms.

In \Go{en-2-4-4-s3}{§ 3} we found only that the left-hand side of a modular equation for \(\varphi(\omega)\) (written in homogeneous form) was reproduced, apart from its sign, by the 32 substitutions of the homogeneous dihedral group \(G_{32}\). What we have to decide here is whether or not it actually changes sign under half of those 32 substitutions. For this purpose we calculate from what was said in \Go{en-2-4-4-s2}{§ 2}, and in particular from formulas (16) and (17) there, the following initial terms for the left-hand side of the modular equation\Fn{These forms express precisely the theorem mentioned earlier that both \(u\) and \(v\), and also \(u^{-1}\) and \(v^{-1}\), are \emph{integral} algebraic functions of each other.}:
\[\left\{\begin{aligned} &n = 8h \pm 1, \quad f(v_1, v_2; u_1, u_2) \\ &\qquad = v_1^\psi u_2^\psi + v_2^\psi u_1^\psi + v_1 v_2 u_1 u_2 (a v_1^{\psi-2} u_1^{\psi-2} + \cdots) = 0, \\ &n = 8h \pm 3, \quad f(v_1, v_2; u_1, u_2) \\ &\qquad = v_1^\psi u_2^\psi - v_2^\psi u_1^\psi + v_1 v_2 u_1 u_2 (b v_1^{\psi-2} u_1^{\psi-2} + \cdots) = 0.\end{aligned}\right. \tag{1}\]
\NFolio{II}{142}We must add that for \(n = 8h \pm 3\) the degree of the transformation \(n\) was assumed to be a prime power (otherwise the second term \(v_2^\psi u_1^\psi\) would have had a plus sign). But this prime-power case (for \(n = 8h \pm 3\)), being the most important, is the only one we shall consider here. We now take the cases one by one.

In the case \(n = 8h + 1\), still using the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\), the \(v_i\), \(u_i\) are cogredient, and the generators of \(G_{32}\) are\Fn{Cf. “Ikos.” p. 37, formula (20).}:
\[s: \left\{\begin{aligned} v_1' &= e^{\frac{\pi i}{8}} v_1, \quad v_2' = e^{-\frac{\pi i}{8}} v_2, \\ u_1' &= e^{\frac{\pi i}{8}} u_1, \quad u_2' = e^{-\frac{\pi i}{8}} u_2, \end{aligned}\right. \quad t: \left\{\begin{aligned} v_1' &= iv_2, \quad v_2' = iv_1, \\ u_1' &= iu_2, \quad u_2' = iu_1. \end{aligned}\right. \tag{2}\]
Since \(\psi\) is always even, it follows that \emph{\(f(v_i, u_i)\) is absolutely invariant under the \(32\) simultaneous substitutions.} Now, for single binary forms, the full system of invariant forms is given by:
\[u_1^2 u_2^2, \quad u_1^{16} + u_2^{16}, \quad u_1 u_2 (u_1^{16} - u_2^{16}).\FnM\tag{3}\]\FnT{Cf. “Ikos.” p. 63, formula (5\textsuperscript{a}).}
We form the second, eighth, and ninth polars of these forms, respectively, and add the identical invariant. We can simplify the resulting forms still further by combining them suitably, \emph{and the full system of double binary forms for the \(G_{32}\) generated by \((2)\) is}:
\[\left\{\begin{gathered} \mathsf{A}_1 = v_1 u_2 - v_2 u_1, \quad \mathsf{A}_2 = v_1 v_2 u_1 u_2, \quad \mathsf{A}_8 = v_1^8 u_1^8 + v_2^8 u_2^8, \\ \mathsf{A}_9 = (v_1 u_2 + v_2 u_1)(v_1^8 u_1^8 - v_2^8 u_2^8). \end{gathered}\right. \tag{4}\]

From these formulas for \(n = 8h + 1\) we pass directly to those for \(n = 8h - 1\); we need only interchange \(u_1\) and \(u_2\) (\Go{en-f-II-136}{p. 136}). This gives the following \emph{full system of forms for \(n = 8h - 1\)}:
\[\left\{\begin{gathered} \mathsf{B}_1 = v_1 u_1 - v_2 u_2, \quad \mathsf{B}_2 = v_1 v_2 u_1 u_2, \quad \mathsf{B}_8 = v_1^8 u_2^8 + v_2^8 u_1^8, \\ \mathsf{B}_9 = (v_1 u_1 + v_2 u_2)(v_1^8 u_2^8 - v_2^8 u_1^8). \end{gathered}\right. \tag{5}\]

For \(n = 8h \pm 1\) we can add the following statements. The modular equation remains unchanged when we interchange the two sets of variables \(v_i\), \(u_i\), and the same holds for the forms \(f(v_i, u_i)\), as a glance at the first equation (1) shows. Accordingly, \(\mathsf{A}_1\) \NFolio{II}{143}and \(\mathsf{B}_9\) will enter the forms \(f\) only in \emph{even} powers. For that very reason, since \(\psi\) is always even, \(\mathsf{A}_9\) and \(\mathsf{B}_1\) will likewise occur only in even powers in the corresponding \(f\). So we can write down the full systems of forms for the left-hand sides of the modular equations directly:
\[\left\{\begin{aligned} &n = 8h + 1:\quad \mathsf{A}_1^2, \mathsf{A}_2, \mathsf{A}_8, \mathsf{A}_9^2, \\ &n = 8h - 1:\quad \mathsf{B}_1^2, \mathsf{B}_2, \mathsf{B}_8, \mathsf{B}_9^2. \text{ --- }\end{aligned}\right. \tag{6}\]

In the case \(n = 8h + 5\) we have to map the inhomogeneous \(G_{16}\) onto itself, making \(s\), \(t\) correspond to the operations \(s^5\), \(t\), respectively. On passing back to the homogeneous substitutions \(s\), \(t\), we must decide which of the two homogeneous substitutions for \(s^5\), and which of the two for \(t\), to assign to the two \(u\)-substitutions \(s\), \(t\) written in (2). But we may decide as we please, for (since \(\psi\) is even) changing the signs of one set of variables leaves the form \(f\) unchanged. So let us take, for example, the following generators of the 32 simultaneous substitutions:
\[s: \left\{\begin{aligned} v_1' &= e^{\frac{5\pi i}{8}} v_1, \quad v_2' = e^{-\frac{5\pi i}{8}} v_2, \\ u_1' &= e^{\frac{\pi i}{8}} u_1, \quad u_2' = e^{-\frac{\pi i}{8}} u_2, \end{aligned}\right. \quad t: \left\{\begin{aligned} v_1' &= iv_2, \quad v_2' = iv_1, \\ u_1' &= iu_2, \quad u_2' = iu_1. \end{aligned}\right. \tag{7}\]
Here \(\psi\) is twice an odd number. It follows \emph{that \(f\) changes sign under both \(s\) and \(t\), and is therefore absolutely invariant only under the homogeneous dihedral group \(G_{16}\) with the two generators}:
\[\begin{aligned} s' = s^2: &\left\{\begin{aligned} u_1' &= e^{\frac{\pi i}{4}} u_1, & u_2' &= e^{-\frac{\pi i}{4}} u_2, \\ v_1' &= - e^{\frac{\pi i}{4}} v_1, & v_2' &= - e^{-\frac{\pi i}{4}} v_2, \end{aligned}\right. \\ t' = st: &\left\{\begin{aligned} u_1' &= e^{\frac{5\pi i}{8}} u_2, & u_2' &= e^{\frac{3\pi i}{8}} u_1, \\ v_1' &= - e^{\frac{\pi i}{8}} v_2, & v_2' &= e^{-\frac{\pi i}{8}} v_1. \end{aligned}\right. \end{aligned}\]
But here, since \(\psi\) is even, we may change the signs of \(v_1\), \(v_2\) on the right in the \(v\)-substitution \(s'\). If we also write
\[x_1 = e^{-\frac{\pi i}{8}} u_1, \quad x_2 = u_2; \quad y_1 = e^{-\frac{5\pi i}{8}} v_1, \quad y_2 = v_2,\]
we have, in these new variables, the following generators of the homogeneous group \(G_{16}\): \NFolio{II}{144}\[s': \left\{\begin{aligned} x_1' &= \frac{1 + i}{\sqrt{2}} x_1, \quad x_2' = \frac{1 - i}{\sqrt{2}} x_2, \\ y_1' &= \frac{1 + i}{\sqrt{2}} y_1, \quad y_2' = \frac{1 - i}{\sqrt{2}} y_2, \end{aligned}\right. \quad t': \left\{\begin{aligned} x_1' &= ix_2, \quad x_2' = ix_1, \\ y_1' &= iy_2, \quad y_2' = iy_1. \end{aligned}\right. \tag{8}\]
By this indirect route, then, we have once again arrived at \emph{cogredient} variables \(x_i\), \(y_i\). Calculating the system of forms first in the \(x_i\), \(y_i\) gives:
\[\begin{gathered} x_1 y_2 - x_2 y_1, \quad x_1 x_2 y_1 y_2, \quad x_1^4 y_1^4 + x_2^4 y_2^4, \\ (x_1 y_2 + x_2 y_1)(x_1^4 y_1^4 - x_2^4 y_2^4). \end{gathered}\]
Now convert it back to \(u\), \(v\). Since the degree of the modular equation is \emph{even}, we may again combine the resulting forms in suitable ways, and in the end we find, for our purposes, the following \emph{full system of forms for \(n = 8h + 5\)}:
\[\left\{\begin{gathered} \mathsf{A}_2 = v_1 v_2 u_1 u_2, \quad \mathsf{A}_2' = v_1^2 u_2^2 - v_2^2 u_1^2, \quad \mathsf{A}_4 = v_1^4 u_1^4 - v_2^4 u_2^4, \\ \mathsf{A}_6 = (v_1^2 u_2^2 + v_2^2 u_1^2)(v_1^4 u_1^4 + v_2^4 u_2^4). \end{gathered}\right. \tag{9}\]
Note one more thing: \emph{Under each of the substitutions \(s\) and \(t\) written in \((7)\), \(\mathsf{A}_2\) and \(\mathsf{A}_6\) remain unchanged, while \(\mathsf{A}_2'\) and \(\mathsf{A}_4\) change sign.} It is easy to see what this means for setting up the modular equations.

Finally, for \(n = 8h + 3\) we can at once write down the generators \(s\) and \(t\) of the simultaneous substitutions and show \emph{that \(f(v_i, u_i)\) again changes sign under both \(s\) and \(t\).} The details work out much as in the case we have just settled, \emph{and in particular we get the following system of forms, which suffices for our purposes when \(n = 8h + 3\)}:
\[\left\{\begin{gathered} \mathsf{B}_2 = v_1 v_2 u_1 u_2, \quad \mathsf{B}_2' = v_1^2 u_1^2 - v_2^2 u_2^2, \quad \mathsf{B}_4 = v_1^4 u_2^4 - v_2^4 u_1^4, \\ \mathsf{B}_6 = (v_1^2 u_1^2 + v_2^2 u_2^2)(v_1^4 u_2^4 + v_2^4 u_1^4). \end{gathered}\right. \tag{10}\]
Here again we have the result \emph{that \(\mathsf{B}_2'\) and \(\mathsf{B}_4\) change sign under \(s\) and \(t\), while \(\mathsf{B}_2\) and \(\mathsf{B}_6\) remain unchanged in both cases.}~---

\SecHead{\SecMark{2-4-4-s8}{§ 8. Further means of determining the modular equations completely. Historical notes}}{§ 8.}{Further means of determining the modular equations completely. Historical notes.}
When, in a particular case, we use the full system of forms that applies to set up an expression for the left-hand side of the modular equation, several numerical coefficients in it will in general still be unknown. The next question is \NFolio{II}{145}how to determine them. The two methods that give us the finished form of the modular equations without much trouble at the lowest degrees of transformation are always the same ones we used earlier on similar occasions.

First, in the case at hand we can find \emph{series expansions in ascending powers of \(r\)} for the forms of the full system, and then expand the expression we have set up for the left-hand side of the modular equation in a power series in \(r\). Its coefficients are linear functions of the numbers still unknown in that expression. Clearly, each of these linear functions must be identically zero, since the modular equation holds independently of \(\omega\). For the unknown numbers, the resulting linear equations give one and only one solution with entries not all zero, as follows at once from the existence and irreducibility of the modular equation.

Second, recall the method we used extensively at level one: examining \emph{the branching of the modular equation} more closely. Of course, at higher levels too, this way of getting at the very nature of the algebraic dependence between the original and transformed moduli can yield useful theorems for setting up the modular equations. By way of example, let us briefly consider the modular equations of \(\varphi(\omega) = u(\omega)\) for a transformation of prime degree \(n = q\).

Here, as usual, we replace the ordinary complex \(u\)-plane at once by the dihedrally divided sphere (\(\nu = 8\)), with the values \(u = 0\) and \(u = \infty\) at its two poles and the eight values \(u = 1,\penalty300  \frac{1 + i}{\sqrt{2}},\penalty300  i,\penalty300  \frac{-1 + i}{\sqrt{2}},\penalty300  -1,\penalty300  \ldots\) marked at equal intervals around the equator. To picture the branching of the modular equation, we cover this sphere with \((q + 1)\) sheets. We see at once that branch points can occur only at the ten places:
\[u = 0, \infty, \frac{1 + i}{\sqrt{2}}, i, \frac{-1 + i}{\sqrt{2}}, -1, \frac{-1 - i}{\sqrt{2}}, -i, \frac{1 - i}{\sqrt{2}}, 1.\tag{1}\]
These are precisely the values of \(u\) given by the cusps of the corresponding fundamental polygon in the \(\omega\) half-plane. The surface \(F_{q+1}\) \NFolio{II}{146}has the further important property that \emph{sixteen single-valued transformations carry it into itself}, which we have just represented by the sixteen simultaneous \(u\)-\(v\) substitutions\Fn{Of course, we must add the substitution of period two or four given by \(u' = v\), \(v' = \left(\frac{2}{n}\right)u\).}. One particular consequence is that the branching of \(F_{q+1}\) at \(u = \infty\) is just the same as at \(u = 0\), and likewise at the eight points \(u = 1, \frac{1 + i}{\sqrt{2}}, \ldots\) it is just the same as at the first of them, \(u = 1\). We can therefore restrict the discussion to the points \(u = 0, 1\), and we note that these values belong to the cusps \(\omega = i\infty\) and \(\omega = 0\). For the present case \(n = q\), let us now copy out from (3) \Go{en-f-II-120}{p. 120} the following roots of the modular equation for the scheme \(\begin{pmatrix} q, & 0 \\ 0, & 1 \end{pmatrix}\), which we have preferred throughout:
\[\begin{gathered} \left\{\begin{aligned} &q = 8h \pm 1, \quad v_\infty = u(q\omega), \quad v_s = u\left(\frac{\omega + 16s}{q}\right), \\ &q = 8h \pm 3, \quad v_\infty = u(q\omega), \quad v_s = u\left(\frac{\omega + 8q + 16s}{8\omega + 65q + 128s}\right), \end{aligned}\right. \\ (s = 0, 1, \ldots, q - 1). \end{gathered} \tag{2}\]
From here the usual calculations readily give the result: \emph{At all ten branch points the branching is such that one sheet always runs separately, while the other \(q\) are joined in a cycle.} We add that at \(u = 1\) the sheet that runs separately carries the branch \(v_0\) of our algebraic function \(v(u)\).

We can next ask what values \(v\) takes at the individual branch points. We have already dealt with the two poles of our dihedrally divided sphere in this respect: we found that \(u = 0, \infty\) always gives \(v = 0\) and \(\infty\), respectively. Of the remaining branch points we shall consider only \(u = 1\). At the ramification point there, the value is
\[v_\infty(0) = u(0) = 1,\tag{3}\]
but on the sheet that runs separately it is
\[v_0(0) = \left\{\begin{aligned} &u(0) = 1 & &\text{ for } q = 8h \pm 1, \\ &u\left(\frac{8}{65}\right) = -1 & &\text{ for } q = 8h \pm 3. \end{aligned}\right.\FnM\tag{4}\]\FnT{To reach these results, simply put \(\omega = 0\) in the relevant formulas (2) and use table (5) in I, p. 670 to evaluate the corresponding \(u\).}
\NFolio{II}{147}We can also put this result in the following form: \emph{If we take the left-hand side of the modular equation in homogeneous form (cf. formulas} (1) \Go{en-f-II-141}{p. 141}) and set \(u_1 = u_2 = 1\), \emph{we get the following identities:}
\[\left\{\begin{aligned} &q = 8h \pm 1, \quad f(v_1, v_2; 1, 1) = (v_1 - v_2)^{q+1}, \\ &q = 8h \pm 3, \quad f(v_1, v_2; 1, 1) = (v_1 + v_2)(v_1 - v_2)^q. \text{ --- }\end{aligned}\right. \tag{5}\]

Before we put all the means now at our disposal to work and actually construct some modular equations, this is a good place to say a few words about the earlier investigations of our subject.

From now on let us call the modular equations for \(\varphi(\omega) = u(\omega)\) that we have so often mentioned Jacobi's modular equations, for it was indeed Jacobi who first arrived at them\Fn{Cf. the first articles of the \emph{Fundamenta\Qm{26} nova\Qm{27}} (Königsberg 1829).}\Qt{26}{“Foundations”}\Qt{27}{“New foundations”}, in the algebraic transformation of Legendre's normal differential of the first kind. The modular equations for the degrees \(n = 3\) and 5 emerged in finished form from Jacobi's original work. Beyond these, however, it was not yet possible to construct the equations directly, and overcoming the difficulties that stood in the way called for the transcendental theory of elliptic functions that Abel and Jacobi had created and developed. This was done in Sohncke's investigations, undertaken at Jacobi's suggestion a few years after the “Fundamenta” appeared\Fn{Cf. his paper \emph{Aequationes modulares pro transformatione functionum ellipticarum\Qm{28}}, Crelle's Journal vol. 16 (1836).}\Qt{28}{“Modular equations for the transformation of elliptic functions”}. In that work he used the series expansions of the original and transformed moduli \(\sqrt[4]{k}\) in powers of the expansion variable \(q\) (which in our notation is the same as \(r^{\frac{1}{2}}\)) to derive properties of the modular equation concerning the interchangeability of its arguments, the simultaneous substitutions that carry it into itself, and finally the form it takes at the special value \(u = 1\). Sohncke then sets up expressions for the left-hand sides of the modular equations and goes on to determine the remaining unknown coefficients by the method of series expansions described at the beginning of this section. In this way Sohncke actually calculated the modular equations for transformation degrees 7, 11, 13, 17, 19.

As we see, Sohncke already has at his command all the points of view \NFolio{II}{148}that we have assembled over the last few sections for constructing Jacobi's modular equations. We have here, then, a particularly favorable example in which to ask how far the principles we have advocated throughout our investigations have advanced the theory as we inherited it. You will have noticed how Sohncke's theorems for \(u = 1\) contain the germ of an investigation of the branching of the modular equation. After the discussion in the preceding chapters, however, we need not explain further what the deliberate use of Riemann's ways of thinking actually means for the problems of transformation theory\Fn{We should add, however, that even before Riemann's methods were used systematically, the branching of Jacobi's modular equations had occasionally been considered. In this respect we find the account in Briot and Bouquet, \emph{Théorie des fonctions elliptiques\Qm{29}}, book 8, ch. 2 (Paris 1875), especially noteworthy.}\Qt{29}{“Theory of elliptic functions”}. We mention this only in passing and dwell a little longer on the other point to be made here: \emph{what matters is the consistent use of the group-theoretic point of view that grew out of Galois's ideas.} For Jacobi's modular equations, the theorems about their transformation into themselves do come out more fully and smoothly if we start with the \(G_{16}\) and use homogeneous notation than they do in Sohncke's treatment. This, to be sure, matters less for the immediate aim of the investigation, namely to construct the modular equations; in fact, one will not want to calculate any beyond those Sohncke calculated. But notice that throughout the last few chapters it was only by making constant use of the modular group and its subgroups that we could give a full answer to all the questions about the existence of transformation equations, their reducibility, the scope of the notion of a modular equation, and so on. From the standpoint of the traditional theory, we may say this: the use of Galois's and Riemann's points of view did not have to create a theory of elliptic functions from scratch. But for the traditional theory of transformation and division, it gives us the means both to see its natural limits (which turned out to extend much farther than had been supposed until then) and, within those limits, \NFolio{II}{149}to give a full account ordered by principles.

To continue these historical remarks, we recall that, as we proved above, there are modular equations for all congruence Hauptmoduln (subject to certain restrictions on the degree of the transformation). By contrast, apart from the modular equations for \(\varphi\), the only ones considered before were those for the product \(\varphi\psi\) or for \(\sqrt[3]{\varphi\psi}\). Joubert seems to have been the first to notice the equations for \(\varphi\psi\)\Fn{\emph{Sur diverses équations analogues aux équations modulaires.\Qm{30}} Comptes Rendus 47, 1858.}\Qt{30}{“On various equations analogous to modular equations.”}, and Königsberger then investigated them more closely\Fn{\emph{Algebraische Untersuchungen aus der Theorie der elliptischen Functionen}, Crelle's Journ. vol. 72, 1869.}; the equations for \(\sqrt[3]{\varphi\psi}\) first appear in Schläfli's work\Fn{In the course of the paper \emph{Beweis der Hermite'schen Verwandlungstafeln für die elliptischen Modularfunctionen}, Crelle's Journal vol. 72 (1870).}. As we have already indicated, we could all the more readily leave aside a detailed investigation of these equations since they are treated at length in the work of Mr. H. Weber already mentioned on \Go{en-f-II-2}{p. 2}.

For an obvious reason we can also call the modular equations of the Galois Hauptmoduln the \emph{modular equations of the regular solids}, and in particular call the \(\zeta\)-modular equations those of the icosahedron. Mr. Klein was the first to establish the fundamental theorems on the existence and construction of these equations, in Math. Ann. vol. 14 (1878); then, in 1884/85, at Klein's suggestion, Mr. G. Friedrich undertook to work out in detail the invariant-theoretic approach to the modular equations of the regular solids. The results are collected in his Leipzig dissertation “\emph{Die Modulargleichungen der Galois'schen Moduln der \(2^{\text{ten}}\) bis \(5^{\text{ten}}\) Stufe}”\Fn{Cf. also Grunert's Archiv, second series vol. 3 (1886).}, and in the following section we give from it, in particular, some modular equations of the icosahedron. Cayley had already found the level two modular equations\Fn{Philosophical Transactions vol. 164 p. 450 (1874). We take this opportunity to refer to the noteworthy \emph{geometrical} investigations that Stephen Smith made on the modular equations in question (\emph{On the Singularities of the Modular Equations and Curves}, Proc. of the London Math. Soc. vol. 9, 1878).} by suitably combining corresponding Jacobi \NFolio{II}{150}modular equations (cf. above \Go{en-f-II-120}{p. 120}). Finally, we should still note that by relation (3) \Go{en-f-II-110}{p. 110} the octahedral modular equations must agree exactly with the level eight modular equations for \(\varphi^2\), \(\psi^2\), \(\chi^2\).

\SecHead{\SecMark{2-4-4-s9}{§ 9. A selection of modular equations of levels 5 and 16. A remark on non-congruence moduli}}{§ 9.}{A selection of modular equations of levels 5 and 16. A remark on non-congruence moduli.}
We can derive series expansions in powers of \(r\) for the modular forms of level five lately denoted by \(\zeta_1\), \(\zeta_2\) from the expression of these moduli in terms of the division values \(\sigma_{\lambda,\mu}\) belonging to \(n = 5\) (cf. formula (4) \Go{en-f-II-32}{p. 32}), if we use the power series in \(r\) for these division values. It is then convenient to take \(\eta_i(\omega_1, \omega_2)\) to mean \(\zeta_i\left(\omega_1, \frac{\omega_2}{n}\right)\), so that we can form the series expansions for the \(\eta_i\) directly from those for the \(\zeta_i\). At any rate, this gives us a way to find some initial terms of the corresponding expansions for the full systems of forms in the \(\eta_i\), \(\zeta_i\) assembled in \Go{en-2-4-4-s6}{§ 6}\Fn{We note in passing that power series for \(\zeta_1\), \(\zeta_2\) are given explicitly in the following part.}. With these series expansions we can then use the rule laid down at the beginning of the preceding section to determine the numerical coefficients that are initially unknown in the expression for the left-hand side of the modular equation.

This is of course by no means the place to work through calculations of this kind in detail. Let it suffice instead to give here, in the notation of \Go{en-2-4-4-s6}{§ 6}, the finished equations for a few low degrees of transformation. The icosahedral modular equations take a particularly simple form in the cases of digredience. Here, for example, we have
\[\left\{\begin{aligned} n &= 2: & &\mathsf{A}_3 = 0, \\ n &= 3: & &\mathsf{B}_4 = 0, \\ n &= 7: & &\mathsf{A}_4^2 - \mathsf{A}_3\mathsf{A}_5 = 0, \\ n &= 8: & &\mathsf{B}_3^4 + \mathsf{B}_4^3 - \mathsf{B}_3\mathsf{B}_4\mathsf{B}_5 = 0, \\ n &= 13: & &\mathsf{B}_3^3\mathsf{B}_5 - \mathsf{B}_3^2\mathsf{B}_4^2 - \mathsf{B}_4\mathsf{B}_5^2 = 0. \end{aligned}\right. \tag{1}\]
To these we add the following examples of cogredience: \NFolio{II}{151}\[\left\{\begin{aligned} n &= 4: & &\mathsf{B}_1^6 - \mathsf{B}_6 = 0, \\ n &= 6: & &11 \cdot 17\mathsf{A}_6^2 - 18 \cdot 49\mathsf{A}_1^2\mathsf{A}_{10} + 16 \cdot 121\mathsf{A}_1^6\mathsf{A}_6 \\ & & &\qquad - 17 \cdot 73\mathsf{A}_1^{12} = 0, \\ n &= 9: & &11 \cdot 17\mathsf{B}_6^2 + 6 \cdot 49\mathsf{B}_1^2\mathsf{B}_{10} + 11 \cdot 16 \cdot 53\mathsf{B}_1^6\mathsf{B}_6 \\ & & &\qquad - 17 \cdot 577\mathsf{B}_1^{12} = 0, \\ n &= 11: & &11 \cdot 17\mathsf{A}_6^2 - 18 \cdot 49\mathsf{A}_1^2\mathsf{A}_{10} - 8 \cdot 11 \cdot 335\mathsf{A}_1^6\mathsf{A}_6 \\ & & &\qquad - 17 \cdot 75841\mathsf{A}_1^{12} = 0. \text{ --- }\end{aligned}\right. \tag{2}\]

For Jacobi's modular equations, let us begin with the lowest case, \(n = 3\). We must form from the system of forms (10) \Go{en-f-II-144}{p. 144} those combinations that are of dimension four in the \(v_i\) (and \(u_i\)) and change sign when we apply the operation \(s\). The only combinations of this kind are \(\mathsf{B}_4\) and \(\mathsf{B}_2\mathsf{B}_2'\). Since \(\mathsf{B}_4\) must in any case occur as a separate term in the left-hand side of the modular equation (by (1) \Go{en-f-II-141}{p. 141}), we set up the expression:
\[f(v_1, v_2; u_1, u_2) = \mathsf{B}_4 + a\mathsf{B}_2\mathsf{B}_2'.\]
Formula (5) of the preceding section now gives
\[f(v_1, v_2; 1, 1) = v_1^4 - v_2^4 + av_1v_2(v_1^2 - v_2^2) = (v_1 + v_2)(v_1 - v_2)^3, \tag{3}\]
from which we find \(a = -2\). For \(n = 5\) we use the theorems of \Go{en-2-4-4-s7}{§ 7} in the same way and set up the expression:
\[f(v_1, v_2; u_1, u_2) = \mathsf{A}_2'^3 + a\mathsf{A}_2\mathsf{A}_4 + b\mathsf{A}_2^2\mathsf{A}_2'.\]
Using identity (5) \Go{en-f-II-147}{p. 147}, we readily find \(a = -4\), \(b = 8\). We can proceed in the same way in the next few cases. Here, for example, are the finished formulas for \(n = 3, 5, 7\):
\[\left\{\begin{aligned} &n = 3:\quad \mathsf{B}_4 - 2\mathsf{B}_2\mathsf{B}_2' = 0, \\ &n = 5:\quad \mathsf{A}_2'^3 - 4\mathsf{A}_2\mathsf{A}_4 + 8\mathsf{A}_2^2\mathsf{A}_2' = 0, \\ &n = 7:\quad \mathsf{B}_8 - 2\mathsf{B}_2(\mathsf{B}_2^3 + 8\mathsf{B}_2^2\mathsf{B}_1^2 + 10\mathsf{B}_2\mathsf{B}_1^4 + 4\mathsf{B}_1^6) = 0, \end{aligned}\right. \tag{4}\]
or, written out in full and in inhomogeneous form:
\[\left\{\begin{aligned} &n = 3:\quad v^4 - u^4 - 2vu(v^2u^2 - 1) = 0, \\ &n = 5:\quad (v^2 - u^2)^3 - 4vu(v^4u^4 - 1) + 8v^2u^2(v^2 - u^2) = 0, \\ &n = 7:\quad v^8 + u^8 - 2v^4u^4 - 16v^3u^3(vu - 1)^2 - 20v^2u^2(vu - 1)^4 \\ &\qquad\qquad - 8vu(vu - 1)^6 = 0. \end{aligned}\right. \tag{5}\]
The formulas given for \(n = 3\) and \(n = 5\) become the usual forms of these modular equations only after a change of sign of \(u\). This is just what should happen, for the practice \NFolio{II}{152}elsewhere has always been simply to use the transformed \(u = v_s\) as we defined them in the first line (2) \Go{en-f-II-146}{p. 146}, in the cases \(n = 8h \pm 3\) as well. As you can easily calculate, this would amount for us to taking, in the cases \(n = 8h \pm 3\), the transformation scheme \(\begin{pmatrix} n, & 8 \\ 8, & 1 \end{pmatrix}\) as our starting point.~---

We can add here a further remark on our earlier assertion about the transformation of non-congruence moduli. The transformation of order three of the level two function \(\varphi^8\) has a modular equation of degree four, which we can picture as a four-sheeted Riemann surface. For the complex values of \(\varphi^8\) we again take a sphere, with the points \(0, \infty\) at its poles and the values with absolute value 1 on its equator. The Riemann surface branches at \(\varphi^8 = 0, 1, \infty\) in such a way that one sheet always runs separately while the other three are joined in a cycle. For this surface, however, \(\varphi^8\) and \(\varphi'^8\) form a full system of functions. Now map our surface onto the sphere of complex values of \(\varphi^4 = \sqrt{\varphi^8}\). Over that sphere we get a very similar surface \(F_4\), with just one more branch point of the kind described, namely at \(\varphi^4 = -1\). For this surface \(\varphi^4\), \(\varphi'^8\) form a full system of functions, linked by an irreducible relation of degree four in \(\varphi'^8\) but of degree eight in \(\varphi^4\). On the new \(F_4\), \(\varphi'^4 = \sqrt{\varphi'^8}\) is certainly unbranched, but the question is whether it is also single-valued. If it is, the relation just mentioned will be reducible in the domain of \(\varphi^4\), \(\varphi'^4\). Now from the congruence character of the function \(\varphi^4\) we know that it is indeed reducible. We can repeat the step just described twice more in exactly the same way and with the same result, thus arriving at the first equation (5). But if we now go on to set \(u = x^2\), \(v = y^2\), \emph{the resulting relation}
\[y^8 - 2y^6x^6 + 2y^2x^2 - x^8 = 0\tag{6}\]
\emph{must be irreducible in the domain of \(x\), \(y\), if our assertion that there are no modular equations at all for non-congruence moduli is to hold.} The irreducibility of (6) can in fact be shown quite easily, as we shall now see:

In any case the left-hand side of (6) is irreducible in the domain of rationality \(y^2\), \(x\), and hence also in \(y\), \(x^2\). One way to see this in the theory of functions is to note \NFolio{II}{153}that, for example, under the substitution \(S^{16}\) the function \(\sqrt{v}(\omega) = \sqrt{u}(3\omega)\) changes sign while \(u(\omega)\) remains unchanged, and that for a given \(u\) we can therefore reach \emph{eight} corresponding values of \(\sqrt{v}\) by monodromy in \(u\). So if our equation were to split into two factors in the domain of \(x\), \(y\), each of them would have to contain odd powers of both \(y\) and \(x\). We accordingly write the first factor in the form
\[f = y - \frac{ax + b}{cx + d}, \tag{7}\]
where \(a\), \(b\), \(c\), \(d\) are integral functions of \(x\) and \(y\) that contain only even powers of these quantities. But since the product of the two factors contains \(y\) only in even powers, the second factor will come from (7) simply by changing the sign of the second term. The expression for the left-hand side of (6) would then be:
\[c^2x^2y^2 + d^2y^2 - a^2x^2 - b^2 + 2cdxy^2 - 2abx. \tag{8}\]
Since no odd powers of \(x\) may now occur, one of the following four cases must hold:
\[\begin{aligned} &\text{1) } a = c = 0, & &\text{3) } b = c = 0, \\ &\text{2) } a = d = 0, & &\text{4) } b = d = 0. \end{aligned}\]
The first and last cases can be ruled out at once; in either case \(f\) would contain only even powers of \(x\). Nor can \(b = c = 0\) hold. In this case (8) would become \((d^2y^2 - a^2x^2)\), and the term \(y^8\) would have to come from \(d^2y^2\), even though \(y\) can occur in \(d\) only up to the second power. That leaves case (2), which gives the identity:
\[y^8 - x^8 - 2y^6x^6 + 2y^2x^2 = b^2 - c^2x^2y^2.\]
Since \(x\), \(y\) occur in \(c\) only up to degree two, put \(c = \alpha x^2y^2 + \beta x^2 + \gamma y^2 + \delta\); then
\[(\alpha x^2y^2 + \beta x^2 + \gamma y^2 + \delta)^2 x^2y^2 + y^8 - x^8 - 2y^6x^6 + 2y^2x^2\]
would have to be identically the square of an integral function of \(x^2\), \(y^2\). It is easy to check the details and see that no choice of the numerical quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) can make this happen. The left-hand side of (6) is therefore indeed irreducible.

\NFolio{II}{154}\SecHead{\SecMark{2-4-4-s10}{§ 10. On the irrational forms of Jacobi's modular equations, modular correspondences, and the relations between transformed ϑ-constants}}{§ 10.}{On the irrational forms of Jacobi's modular equations, modular correspondences, and the relations between transformed \(\vartheta\)-constants.}
It has long been known that for some degrees of transformation Jacobi's modular equations take a surprisingly simple form if, along with roots of the modulus of Legendre's integral, we always allow roots of the complementary modulus \(k'^2 = 1 - k^2\) in the expression as well. We shall actually derive these “irrational forms of the modular equation” for the degrees of transformation 3 and 7, where we are led to particularly simple formulas. Here we use \(l^2\) and \(l'^2\) for the corresponding transformed moduli.

For the degree of transformation \(n = 3\), it is not Jacobi's modular equation (5) \Go{en-2-4-4-s9}{§ 9} itself that we put into irrational form, but rather the corresponding modular equation of level eight. By our earlier rules, we get this equation by leaving \(v\) unchanged, changing the sign of \(u\) in the first equation (5) \Go{en-f-II-151}{p. 151}, and multiplying the resulting equation by the original one. This gives
\[(v^4 - u^4)^2 = 4v^2u^2(v^2u^2 - 1)^2,\]
which we can at once put into the form:
\[(1 - u^8)(1 - v^8) = (1 - u^2v^2)^4.\]
Now put \(u^8 = k^2\), \(1 - u^8 = k'^2\), \(v^8 = l^2\), \(1 - v^8 = l'^2\); we get
\[k'^2l'^2 = (1 - \sqrt{k}\sqrt{l})^4,\]
and by taking the fourth root we finally get the desired equation:
\[\sqrt{k}\sqrt{l} + \sqrt{k'}\sqrt{l'} = 1.\FnM\tag{1}\]\FnT{Jacobi gave this derivation in Art. 30 of the Fundamenta nova\Qm{31}. Equation (1), incidentally, was already known to Legendre and is accordingly known as Legendre's modular equation.}
\Qt{31}{“New foundations”}

For the transformation of degree seven we work directly with the third equation (5) \Go{en-f-II-151}{p. 151}, which we write out explicitly:
\[v^8 + u^8 - 8v^7u^7 + 28v^6u^6 - 56v^5u^5 + 70v^4u^4 - 56v^3u^3 + 28v^2u^2 - 8vu = 0.\tag{2}\]
We see that (2) can be condensed at once to the simple form
\[(1 - u^8)(1 - v^8) = (1 - uv)^8,\]
\NFolio{II}{155}which, on taking the eighth root and introducing \(k\), \(k'\), \(l\), \(l'\), gives the intended relation:
\[\sqrt[4]{k}\sqrt[4]{l} + \sqrt[4]{k'}\sqrt[4]{l'} = 1.\FnM\tag{3}\]\FnT{Gützlaff derived this equation in the paper \emph{Aequatio modularis pro transformatione functionum ellipticarum septimi ordinis\Qm{32}}, Crelle's Journal, vol. 12 (1834).}
\Qt{32}{“Modular equation for the seventh-order transformation of elliptic functions”}

Rather than derive a corresponding relation for \(n = 5\) as well (which would in any case turn out somewhat less simple\Fn{Cf. \emph{Fundamenta nova\Qm{33}} Article 30.}\Qt{33}{“New foundations”}), we want to indicate the interesting light that the theory we developed in vol. I sheds on the nature of these remarkable relations. Let us put it at once in full generality. Let \(\Gamma_\mu\) be a congruence group of level \(m\), and let \(z\), \(J\) be a full system of moduli for it. Suppose further that the degree of the transformation \(n\) is relatively prime to \(m\) and that \(\Gamma_\mu\), taken modulo \(m\), is transformed into itself by \(\omega' = n\omega\). The principles of the preceding chapter then tell us that \(z' = z(n\omega)\) satisfies an irreducible equation of degree \(\psi\) whose coefficients are rational in \(z\) and \(J\). Now imagine making the polygon \(F_\mu\) into a closed surface \(F_\mu\) in space. Each point of this surface will then be assigned \(\psi\) values of \(z'\), and these are plainly the values \(z(R_i(\omega))\), where the \(R_i\) run through a system of representatives for the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\). The whole point now is that to each of these \(\psi\) numerical values \(z(R_i(\omega))\) we can add the corresponding value \(J(R_i(\omega))\). In this way we assign to the original system of values \(z\), \(J\) a set of \(\psi\) systems of values \(z'\), \(J'\), and these can clearly be taken to define \(\psi\) points of the surface \(F_\mu\). \emph{In this sense a transformation of order \(n\) with a given scheme gives rise to a certain point correspondence}\Fn{This term, first used in geometry (see the discussion immediately below), is due to Chasles.} \emph{on the Riemann surface \(F_\mu\): to every point of \(F_\mu\) it assigns \(\psi\) definite points of the same surface. The correspondence as such is of course independent of the particular system of moduli \(z\), \(J\) chosen}\Fn{In fact, the very same result follows quite readily from the theorems of the preceding chapter by using the representatives \(R_i(\omega)\) and the fundamental polygons of the \(\omega\) half-plane directly, without mentioning any particular modular functions belonging to the polygon. We shall come back in more detail to this way of looking at the matter below (in the last part).}.

\NFolio{II}{156}This way of understanding the transformation is quite independent of whether the genus of the surface \(F_\mu\) is \(p = 0\) or \(p > 0\). In the first case let \(z\) be a corresponding Hauptmodul. We can then express the correspondence in question by an algebraic equation \(f(z', z) = 0\) of degree \(\psi\) in \(z'\), which is clearly the corresponding modular equation. But if \(p > 0\), a single quantity \(z\) can no longer suffice to express the correspondence; as we know, the relation \(f(z', z) = 0\) would then exceed degree \(\psi\). \emph{Here, instead, we must always subject all the moduli \(z_0,\penalty300  z_1,\penalty300  \ldots,\penalty300  z_{\nu-1}\) of a full system to the same individual transformation of order \(n\) at once; apart from that, it makes no difference how we choose the moduli \(z\).} If we now use the \(z\) to map the surface \(F_\mu\) onto a curve \(C\) in the space \(R_\nu\) of \(\nu\) dimensions, in the manner explained in I, \Go{en-f-I-557}{p. 557} ff., we can also state the principle just given as follows: \emph{On the curve \(C\) of genus \(p\), a transformation of order \(n\) with a given scheme gives rise to a certain correspondence, algebraic moreover, that assigns to each point of \(C\) a definite set of \(\psi\) further points of the same curve.} This correspondence, which we shall henceforth call a \emph{modular correspondence}, is expressed by the algebraic relations between the original and transformed moduli \(z_0,\penalty300  z_1,\penalty300  \ldots,\penalty300  z_{\nu-1}\).

By adding the transformation of systems of moduli to that of Hauptmoduln, we have found that the theory of modular equations is the first link in \emph{the general theory of modular correspondences}. This more general theory shares the simplicity of modular equations in all essential points: the degree \(\psi\), the interchangeability of the arguments, and the Galois group\Fn{Mr. Klein first sketched the line of thought that leads to modular correspondences in the paper mentioned at the beginning of the chapter. We shall return in detail below to the related work of Messrs. Hurwitz and E. Fiedler.}. We want to bring all the means of modern function theory to bear on a detailed study of modular correspondences. But to put those means in place we must postpone that study until the part after next. Here we give only the interpretation that equations (1) and (3) take on in light of the point of view we have just reached.

The two modular functions \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1 - \lambda}\) or, as it is more convenient to say here, \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\), form the full system of moduli of a normal subgroup of \NFolio{II}{157}level 16, \(\Gamma_{384}\), whose definition can be found in vol. I, \Go{en-f-I-679}{p. 679} (top). Through this system of moduli the polygon of the group is mapped in a single-valued way onto the curve of order eight
\[(\sqrt[4]{k})^8 + (\sqrt[4]{k'})^8 = 1,\tag{4}\]
which, after introducing the homogeneous coordinates
\[x_1 : x_2 : x_3 = \sqrt[4]{k} : \sqrt[4]{k'} : 1,\tag{5}\]
we write in homogeneous form:
\[x_1^8 + x_2^8 - x_3^8 = 0. \tag{6}\]
Now let the degree of the transformation \(n\) be any odd number. Plainly \(\Gamma_{384}\), reduced modulo 16, is transformed into itself by \(\omega' = n\omega\), so that, for example, for \(n = 7\) there is an algebraic correspondence on the \(C_8\) given by (6) that assigns eight further points to each point of \(C_8\). Here we shall interpret equation (3) as saying \emph{that the correspondence in question is cut out in the simplest possible way, by straight lines.} Indeed, if, in keeping with equation (5), we introduce for the transformed moduli the notation
\[y_1 : y_2 : y_3 = \sqrt[4]{l} : \sqrt[4]{l'} : 1,\]
equation (3) can be written in the new form:
\[y_1x_1 + y_2x_2 - y_3x_3 = 0. \tag{7}\]
In our correspondence, each fixed point \((x_1, x_2, x_3)\) of \(C_8\) is thus matched with the eight further points cut out by the line (7); here, of course, the \(y_i\) are the variable coordinates on \(C_8\). In just the same way we can link the interpretation of Legendre's modular equation (1) to the normal \(\Gamma_{96}\) of level eight, or to the corresponding curve of order four.

If, in passing, we adjoin \(\sqrt[3]{kk'}\) and go to levels 12, 24, and 48, then the following relations, for example,
\[\left\{\begin{aligned} kl + k'l' &+ 2\sqrt[3]{4} & &\sqrt[3]{klk'l'} = 1, \\ \sqrt{kl} + \sqrt{k'l'} &+ 2\sqrt[3]{2} & &\sqrt[6]{klk'l'} = 1, \\ \sqrt[4]{kl} + \sqrt[4]{k'l'} &+ \sqrt[3]{4} & &\sqrt[12]{klk'l'} = 1, \end{aligned}\right. \tag{8}\]
which correspond in order to the degrees of transformation \(n = 5, 11, 23\), can also be understood at once from the theory of modular correspondences just outlined. They concern correspondences of degrees 6, 12, and 24 on the associated space curves. We \NFolio{II}{158}shall return to these matters, as we have said, in greater detail in the last part, where we shall also give fuller references to the literature for equations (8).

This interpretation of the irrational modular equations in terms of function theory is, as we noted, quite recent. The earlier investigations of other mathematicians aimed rather at deriving directly individual elegant formulas that hold in special cases. This, for example, is the aim that governs the dissertation of Mr. \emph{Schröter}\Fn{\emph{De aequationibus modularibus\Qm{34}}, Regiomonti 1854; cf. also the communication in vol. V of the Acta Mathematica, p. 208 (1884).}\Qt{34}{“On modular equations”}. As for the method used there, notice that by formulas (5) on \Go{en-f-II-30}{p. 30} the irrational modular equations just given become relations between the original and transformed \(\vartheta\)-constants \(\vartheta_0\), \(\vartheta_2\), \(\vartheta_3\). The problem, then, was to derive corresponding relations between \(\vartheta\)-division values directly for the individual degrees of transformation, and it was the series and product expansions of the \(\vartheta\) that provided the basis for the work.

The study of such \(\vartheta\)-relations took on historical interest when work on them was found among Gauss's posthumous papers\Fn{See the papers “\emph{Zur Theorie der neuen Transcendenten}” in the third volume of the collected works p. 465.}. Gauss's “new transcendents” \(P(x)\), \(Q(x)\), \(R(x)\) are precisely the \(\vartheta\)-constants \(\vartheta_0\), \(\vartheta_2\), \(\vartheta_3\), and with this identification his work gives \(\vartheta\)-relations for the degrees of transformation 3 and 5. Investigations of such relations for \(n = 3, 5, 7 \ldots\) have been very numerous and continue down to the present\Fn{We name, for example, the following papers: Schering, \emph{Mitteilungen über den dritten Band von} Gauss' \emph{Werken} (Math. Ann. vol. 1, 1868); Göring, \emph{Untersuchung über die Teilwerte der Jacobi'schen Thetafunctionen und die im Gauss'schen Nachlasse mitgeteilten Beziehungen derselben} (Math. Ann. vol. 7, 1874); Herstowski, \emph{Zur Theorie der Jacobi'schen Thetafunctionen} (Math. Ann., vol. 11, 1876); Krause, \emph{Sur la transformation des fonctions elliptiques\Qm{35}} (Acta Math. vol. 3, 1883); F. Müller, \emph{Zur Transformation der \(\vartheta\)-Functionen} (Grunert's Archiv, 2nd series vol. 1, 1884); Rohde, \emph{Zur Transformation der \(\vartheta\)-Functionen} (ibid. vol. 3, 1885); Russell, \emph{On \(kl - k'l'\) modular equations}, (Lond. Math. Soc. Proc. vol. 19, 1888).}\Qt{35}{“On the transformation of elliptic functions”}. In general the work was by no means confined to a single relation for each degree of transformation that could take the place of the corresponding Jacobi modular equation. On the contrary, the methods usually yielded a great many different \NFolio{II}{159}relations at once, and the more elegant ones were calculated in full, but the algebraic relationships among them were not followed out in detail. The \Sp{editor} has had occasion to discuss how these relationships arise from the theory of modular functions and how, once this is understood, the full set of \(\vartheta\)-relations for a given degree of transformation can readily be surveyed on the basis of uniform algebraic principles. He has worked this out in full for the degrees of transformation \(n = 3, 5\)\Fn{Cf. the Leipzig dissertation \emph{Über Systeme elliptischer Modulfunctionen} (Braunschweig, 1886) and the paper \emph{Die Congruenzgruppen der sechsten Stufe} (Math. Ann. vol. 29, 1886).}.

\clearpage
\UnitStart{2-4-5}{3}{IV, 5. Application of modular equations of level one to the theory of integral binary quadratic forms}{4}
\NFolio{II}{160}\ChapNo{Chapter 5.}\ChapTitle{Application of modular equations of level one to the theory of integral binary quadratic forms.}
In part II, ch. 3 (vol. I, \Go{en-f-I-243}{p. 243} ff.), we explained how the modular tessellation of the \(\omega\) half-plane can be applied to the theory of integral binary quadratic forms in elementary number theory. By choosing a suitable geometric representation of the forms, we were able to show how equivalence and reduction work using only what we can see in the modular tessellation, and at the same time a couple of further arithmetical arguments established that there are finitely many classes for a given positive or negative determinant \(D\). As we know, finding this number of classes for a given determinant \(D\) is the main problem in the more detailed theory of these quadratic forms; and it is here that the theory of transformations outlined in the preceding chapters, and in particular the theory of modular equations, offers us a series of beautiful applications. The papers by Kronecker and Stephen Smith that we will draw on here (the precise references come later in the text) start from modular equations of level two, or from Jacobi's modular equations. But if we want to use the familiar form of the theory of quadratic forms and so make the argument as simple and clear as it can be, we must first take as our basis the transformation of level \emph{one}, and hence the modular equations of level \emph{one}; and indeed we find here fresh evidence for the soundness of the view we have taken throughout, that level one should be considered \emph{before} the others. Of course, this means that the higher levels are to be studied later in the same way, as we will do in the next chapter and in the sixth part further on. — As for the theory of complex multiplication of elliptic functions, which follows \NFolio{II}{161}directly on the discussion in this chapter, we can unfortunately add only a brief account and must otherwise refer to other treatments of the subject.

\SecHead{\SecMark{2-4-5-s1}{§ 1. Supplementary theorems on binary quadratic forms and their geometric representation}}{§ 1.}{Supplementary theorems on binary quadratic forms and their geometric representation.}
Before we turn to our new investigation itself, we must first gather a number of general theorems about integral binary quadratic forms that supplement in several respects the theory of these forms outlined in vol. I, l. c.

A given form \((a, b, c)\) goes over into \((a, -b, c)\) under the integral substitution \(x' = -x\), \(y' = y\) of determinant \(-1\). If it has negative determinant \(D = -\Delta\), the representing point \(\frac{b + i\sqrt{\Delta}}{a}\) of the new form is obtained from that of the original, \(\frac{-b + i\sqrt{\Delta}}{a}\), by applying the modular substitution \(A\) of the \emph{second} kind. The same holds, when the determinant \(D\) is positive, for the two representing semicircles of the forms in question:
\[a(x^2 + y^2) \pm 2bx + c = 0.\]
Now every form that is “improperly” equivalent to \((a, b, c)\) in the terminology of number theory is properly equivalent to \((a, -b, c)\), and so the theorem follows at once: \emph{If two forms \((a, b, c)\), \((a', b', c')\) are improperly equivalent, their representing points or semicircles are carried into one another by modular substitutions of the second kind, and conversely}\Fn{Cf. the preliminary note below the text in I, \Go{en-f-I-249}{p. 249}.}.

First of all, let us give a full account of the theorems about transformations of a form into itself, taking improper equivalence and hence substitutions of the second kind into account. We start with \emph{negative} determinants. For \(D < 0\), we will take the forms from the outset in the shape \((P, Q, R)\), i.e., \(Px^2 + Qxy + Ry^2\), which we introduced below the text in I, \Go{en-f-I-250}{p. 250}. The determinant is then
\[D = -\Delta = Q^2 - 4PR, \tag{1}\]
\NFolio{II}{162}and the representing point is
\[\omega = \frac{-Q + i\sqrt{\Delta}}{2P}. \tag{2}\]
This formula clearly assumes that we want to work here only with positive forms \((P, Q, R)\); otherwise the point \(\omega\) given in (2) would lie in the lower half-plane.

If the representing point (2) lies in the interior of its elementary triangle, we know that \((P, Q, R)\) is carried into itself \emph{only} by the identity.

The next special case that can occur is when the point (2) lies on a symmetry circle, but not right at a vertex of the modular tessellation. Then \((P, Q, R)\) is carried into itself not only by 1 but also by the reflection in that circle, thus by the operations of a \(\overline{G}_2\) contained in the extended \(\overline{\Gamma}\). It is therefore both properly and improperly equivalent to itself. If this happens, we can at once give infinitely many forms equivalent to \((P, Q, R)\) whose representing points lie on the vertical lines of the modular tessellation. Forms \((P, Q, R)\) of this last kind are characterized by the fact that their middle coefficient \(Q\) is divisible by the first, \(P\). But these are just the ambiguous forms\Fn{Cf. Dirichlet-Dedekind, \emph{Zahlentheorie} p. 138.}, and we can state the theorem at once: \emph{If a form is improperly equivalent to itself, it belongs to an ambiguous class of forms.} We could distinguish three kinds of ambiguous classes of forms according to the side of the shaded initial triangle on which the representing point lies; the reduced forms of these three kinds of classes have the shapes \((P, 0, R)\), \((P, Q, P)\), and \((P, P, R)\), respectively.

We already considered in detail in I, \Go{en-f-I-247}{p. 247} the case in which the representing point (2) of a given form lies at a vertex of the modular tessellation equivalent to \(\omega = i\) or \(\varrho\). We can add that the forms in these cases are always ambiguous and that, as reduced forms, they have the shape \((P, 0, P)\) or \((P, P, P)\), respectively. The full set of substitutions that carry a form \((P, Q, R)\) of this kind into itself makes up a \(\overline{G}_4\) or a \(\overline{G}_6\), respectively.

If we now use \((a, b, c)\) in the usual notation for a form of \emph{positive} determinant \(D\), we know first of all that this form has a cyclic group \(G_\infty\) of hyperbolic \NFolio{II}{163}substitutions that transform \((a, b, c)\) into itself. The generator of this \(G_\infty\) was
\[v = \begin{pmatrix} \frac{T - bU}{\sigma}, & -\frac{cU}{\sigma} \\ \frac{aU}{\sigma}, & \frac{T + bU}{\sigma} \end{pmatrix}, \tag{3}\]
where \(T\), \(U\) gave the least positive solution of Pell's equation \(t^2 - Du^2 = \sigma^2\), and \(\sigma\) was the divisor of the form \((a, b, c)\).

Let us again start with the special case in which \((a, b, c)\) is improperly equivalent to itself. The representing semicircle of \((a, b, c)\) must then be carried into itself by the corresponding modular substitution of the second kind. But here we must make an important point at once: if \((a, b, c)\) and \((a', b', c')\) are equivalent, the corresponding modular substitution of the first kind takes the first root of \(a\omega^2 + 2b\omega + c = 0\) to the \emph{first} root of \(a'\omega^2 + 2b'\omega + c' = 0\) in turn (cf. I, \Go{en-f-I-251}{p. 251}). But if we pass by the substitution \(\omega' = -\omega\) from \((a, b, c)\) to the improperly equivalent form \((a, -b, c)\), the first root of one form becomes the second root of the other. Now we wanted to replace the operation \(\omega' = -\omega\) by the modular substitution \(A\) (so as to stay in the upper \(\omega\) half-plane). So when we apply \(A\), as is at once geometrically obvious, we must reverse the arrow we imagined putting on the semicircle of \((a, b, c)\) in I, \Go{en-f-I-251}{p. 251}, so that it shows the correct direction of the arrow for \((a, -b, c)\) on its semicircle. This is of course a general rule for improperly equivalent forms, as you will see at once (since, after all, with proper equivalence the first root of one form always gives the first root of the other, so the arrow is not reversed). If we now go back to the form \((a, b, c)\) above, which is carried into itself by \(\overline{V}\), we can say at once, more precisely, that \(\overline{V}\) transforms the associated semicircle into itself and interchanges its two endpoints on the real axis. Consequently \(\overline{V}\) has a fixed point on the semicircle, in the interior of the half-plane, and is therefore a reflection by I, \Go{en-f-I-226}{p. 226}. Hence the result: \emph{If \((a, b, c)\) is improperly equivalent to itself, the representing semicircle crosses one, and hence infinitely many, symmetry circles of the modular tessellation orthogonally; the corresponding reflections extend the \(G_\infty\) generated from \((3)\) to a \(\overline{G}_{2\infty}\), which now gives all the substitutions that carry \((a, b, c)\) into itself.} — By transforming a \NFolio{II}{164}single one of the symmetry circles of the modular tessellation that are crossed orthogonally into one of its vertical lines, we turn \((a, b, c)\) into an equivalent form \((a', b', c')\) whose doubled middle coefficient \(2b'\) is divisible by \(a'\). \emph{So for \(D > 0\) as well, the forms that are improperly equivalent to themselves give us the ambiguous classes of determinant \(D\).} Among the corresponding reduced forms we can find some that have one of the three shapes \((a, 0, c)\), \((a, b, a)\), \((2b, b, c)\).

Suppose, secondly, that besides the operations of the \(G_\infty\), some further modular substitution of the \emph{first} kind is to carry \((a, b, c)\) into itself. It could only be a \(V_2\) whose fixed point lies on the semicircle of \((a, b, c)\). But as we see from the discussion above about the directions of the arrows on the semicircles, \(V_2\) does not in fact transform \((a, b, c)\) into itself, but into \((-a, -b, -c)\), which we may call the \emph{inverse} of \((a, b, c)\). So we note as a first theorem: \emph{A class of forms is self-inverse if and only if the semicircle of a form in it contains one, and hence at once infinitely many, points equivalent to \(\omega = i\).} The infinitely many elliptic \(V_2\) belonging to the vertices of the tessellation that the semicircle passes through enlarge the \(G_\infty\) arising from (3) to a \(G_{2\infty}\) whose structure is analogous to that of the finite groups of dihedral type (cf. the note in I, \Go{en-f-I-269}{p. 269}).

In the latter case, that of a self-inverse class, the discussion in I, \Go{en-f-I-257}{p. 257} needs an essential addition\Fn{This is also the only addition needed here; in particular, it is easy to see that the point \(\omega = \varrho\) plays nothing like the exceptional role of \(\omega = i\).}. There we had transformed the representing circle of \((a, b, c)\) into a closed chain of circular-arc segments crossing the initial triangle. Traversed in a certain direction, they gave us a picture of the period of reduced forms (cf. \Go{en-fig-1-064}{Fig. 64}, I, \Go{en-f-I-257}{p. 257}). If in following the chain we now reach \(\omega = i\), the operation \(T\) that we are to apply next takes us right back to the preceding segment, only now we traverse it in the opposite direction. \emph{Thus in this special case the whole chain is made up of two coincident halves: we traverse the same half first in one direction and then immediately in the opposite direction.}

Now for a step that will be important in what follows: starting at \(\omega = i\), we traverse only half of our chain and so come back to \(\omega = i\). The last \NFolio{II}{165}circular-arc segment we traverse represents a form \((a, b, -a)\). Now draw the segment orthogonal to it at the point \(\omega = i\); this second segment represents the form \((-b, a, b)\) of determinant \(D\), which comes from \((a, b, -a)\) by the irrational substitution of determinant 1:
\[x' = \frac{1}{\sqrt{2}}x + \frac{1}{\sqrt{2}}y, \quad y' = -\frac{1}{\sqrt{2}}x + \frac{1}{\sqrt{2}}y.\]
In this way a second chain joins onto the first. Again, however, we traverse only half of it, and now attach a third chain in the same way. Of course, this system of chains joined to one another closes after a finite number of steps. But whether or not all the self-inverse classes that occur for determinant \(D\) are thus strung into \emph{one} closed system is something we will not go on to decide here in general.

Finally, a few remarks by way of clarification: \emph{Not every ambiguous class is self-inverse;} for example, the principal form \((1, 0, -D)\) of determinant \(D\), which is of course always ambiguous, can be equivalent to its inverse only if the prime divisors of \(D\) are all of the form \((4h + 1)\). \emph{Not every self-inverse class is ambiguous;} this is shown, for example, by the form \((14, -5, -14)\) of determinant \(D = 221\), on whose representing circle \(\omega = i\) and \(\omega = \frac{7 + i}{5}\) are two consecutive vertices of the modular tessellation. We can read off at once from \Go{en-fig-1-036}{Fig. 36} (I, \Go{en-f-I-113}{p. 113}) that half of the corresponding period of forms contains five reduced forms, but that between the two points \(\omega = i, \frac{7 + i}{5}\) no circle of the modular tessellation crosses the representing circle of \((14, -5, -14)\) orthogonally. Of course, there are also classes \emph{that are both ambiguous and self-inverse} (cf., for example, the classes of forms of determinant \(D = 5\) that we will consider below); the full set of operations that carry a form of this kind into itself up to a change of sign of its coefficients is a \(\overline{G}_{4\infty}\) contained in the extended modular group.

\SecHead{\SecMark{2-4-5-s2}{§ 2. Relation of modular equations of level one to quadratic forms of positive determinant. The Smith curve}}{§ 2.}{Relation of modular equations of level one to quadratic forms of positive determinant. The Smith curve.}
For the proper transformation of order \(n\), we proved above (\Go{en-f-II-54}{p. 54} ff.) that there is a modular equation of level one \(f(J', J) = 0\), and we examined it in some detail. Its left-hand side was an integral rational and symmetric function \NFolio{II}{166}of the two arguments \(J'\) and \(J\), of degree \(\psi(n)\) in each; the numerical coefficients in \(f(J', J)\) were real and rational throughout. — Now split \(J\) into its real and imaginary parts: \(J = X + iY\), and look for the points \(J\) of the \(XY\)-plane for which at least one of the \(\psi(n)\) corresponding values \(J'\) takes the value complex conjugate to \(J\), namely \(J' = X - iY\). To do this, substitute \(J' = X - iY\), \(J = X + iY\) into the left-hand side of the modular equation. It becomes an integral rational function of the two real variables \(X\), \(Y\), which clearly again has real rational coefficients throughout and contains only even powers of \(Y\). Set the function we have found equal to zero:
\[f(X - iY, X + iY) = h(X, Y) = 0. \tag{1}\]
This gives the equation of an algebraic curve in the \(J\)-plane, and for now only its \emph{real} points interest us. In fact, they give us exactly all the values \(J\) we are looking for (those for which at least one of the corresponding \(J'\) is complex conjugate to \(J\)). Notice also at once that the curve \(h = 0\) is symmetric about the \(X\)-axis.

The algebraic curve \(h = 0\) is very closely related to the quadratic forms of \emph{positive} determinant \(D = n\). To see this, let us look at how the function \(\omega(J)\) transfers \(h = 0\) to the initial triangle of the modular tessellation. To fit in at once with the usual notation for quadratic forms, we write a transformation of order \(n\) as
\[R(\omega) = \frac{b\omega + c}{a\omega + d}, \quad bd - ac = n, \tag{2}\]
so for the moment the letters \(a\), \(b\), \(c\) are cyclically permuted compared with our usual notation. Now if \(\omega\) lies in the initial triangle and \(J(nV(\omega))\) is complex conjugate to \(J(\omega)\), clearly \(nV(\omega)\) and \(-\overline{\omega}\) are equivalent points: \(V'nV(\omega) = -\overline{\omega}\). Since \(V'nV\) is of the form (2), we will write
\[\frac{b\omega + c}{a\omega + d} + \overline{\omega} = 0.\]
If we substitute the value \((x + iy)\) for \(\omega\) here and write it out, we find
\[a(x^2 + y^2) + (b + d)x + (b - d)iy + c = 0.\]
Clearly, this equation can hold only if \(b = d\); it then \NFolio{II}{167}gives the following condition for the point in the initial triangle:
\[a(x^2 + y^2) + 2bx + c = 0, \tag{3}\]
while the second equation in (2) becomes
\[b^2 - ac = n. \tag{4}\]
Conversely, whenever an equation (3) holds at a point \(\omega\) of the initial triangle, with \(a\), \(b\), \(c\) three integers satisfying \(b^2 - ac = n\) and having no factor common to all three, we find in \(J'(\omega) = J\left(\frac{b\omega + c}{a\omega + b}\right)\) a number complex conjugate to \(J(\omega)\).

The circular-arc segments (3) in the initial triangle now give us precisely all the reduced forms \((a, b, c)\) of determinant \(D = n\), provided we restrict ourselves here to primitive forms of the first and second kinds, i.e., forms of divisor \(\tau = 1\)\Fn{Cf. Dirichlet-Dedekind, \emph{Zahlentheorie}, 3rd ed. p. 148.}. It is very easy to see \emph{that on passing to the \(J\)-plane the segments of each closed chain map to a closed real branch of the curve \(h = 0\) that is smoothly curved throughout.} They \emph{exhaust} this branch, so we can take it as the representative of the corresponding class. Here again the self-inverse classes alone make an easily recognized exception. For since the angles issuing from \(\omega = i\) appear doubled on passing to the \(J\)-plane, the part of the curve \(h = 0\) coming from \((a, b, -a)\) clearly continues smoothly through \(J = 1\) into the part belonging to \((-b, a, b)\). \emph{For the self-inverse classes, then, only when we put together all the chains that we joined into a closed system in the previous section do we get a closed real branch of \(h = 0\).}

The remarkable relation between modular equations and classes of forms of positive determinant that has just come to light was first pointed out by Stephen Smith\Fn{In the paper “\emph{Sur les équations modulaires}” (1873, or 1877) cited in I, \Go{en-f-I-251}{p. 251}, which starts from the modular equation between \(\lambda\) and \(\lambda'\). The theory “of level one” developed in the text, as well as the investigation in the previous section, was carried out by the \Sp{editor}. It is also interesting to compare what Stephen Smith himself says about how he came to make these investigations (Proceedings of the London Math. Soc., vol. 9, 1878, p. 245); according to his account, Smith noticed early on that some things took a simpler form at level one than at level two, but in the end could not bring himself to depart from the customary use of the modulus \(\lambda\).}; for this reason we will henceforth call \NFolio{II}{168}the curve \(h = 0\) the Smith curve, or, more precisely, the Smith curve \emph{of level one and determinant \(D\)}. Subject to some qualifications to be added at once, we have the following theorem: \emph{The Smith curve of level one and determinant \(D\) has exactly as many real branches as there are classes of primitive forms of determinant \(D\).} The qualifications are these: \emph{If there are real branches of the Smith curve that pass through \(J = 1\), each such branch gives as many self-inverse classes as there are parts into which the branch is divided by the point \(J = 1\).} And further: \emph{Of two inverse classes, only one is ever counted in these theorems, so in particular only half of each period of forms of a self-inverse class counts.} For otherwise the Smith curve would have branches that count twice, and in view of formula (1) the irreducibility of the modular equation \(f(J', J) = 0\) shows that this is impossible.

If we cut along the real \(J\)-axis from \(J = 1\) through 0 to \(-\infty\), each real branch of the Smith curve is cut into a number of pieces, which correspond one-to-one to the forms of the associated period. These pieces can have several shapes, shown schematically in \Go{en-fig-2-004}{Fig. 4} (cf. also \Go{en-fig-1-065}{Fig. 65} in I, \Go{en-f-I-258}{p. 258}). In the first case, where we have a circuit around the pair of points \(J = 0, 1\), the corresponding form is a secondary reduced form. If we have a principal reduced form, then the neighboring form on one side or the other will be one too. We distinguish two cases here, according as neither of the two corresponding circular arcs in the initial triangle crosses the imaginary \(\omega\)-axis or one of them does; Fig. \(4_2\) shows the first case, and Fig. \(4_3\) the second, in which an inflection point of the Smith curve occurs. Of course, there is nothing to rule out longer runs of principal reduced forms either. — The ambiguous classes, moreover, clearly correspond to real branches of \(h = 0\) that are themselves symmetric about the real \(J\)-axis. Wherever such a branch meets the real \(J\)-axis, it either crosses it orthogonally or has a double point there.

\Figure{2-004}{Fig.~4.}
\NFolio{II}{169}Finally, in this connection we still have to consider the extended transformation of order \(n\). As we know, this can occur only when \(n=D\) has square divisors \(\tau^2\), and it consists of all the proper transformations of degrees \(\frac{n}{\tau^2}\cdot\) But we see at once: \emph{If we take the extended transformation of order \(n\) as our basis, then all the primitive and derived}\Fn{Cf. Dirichlet-Dedekind, \emph{Zahlentheorie}. l. c.} \emph{forms of determinant \(D\) will count in just the way that only the primitive forms counted in our previous discussion.} This broader way of looking at things will, moreover, become very important further on.

\SecHead{\SecMark{2-4-5-s3}{§ 3. Transfer of the Smith curve to the nth transformation polygon}}{§ 3.}{Transfer of the Smith curve to the \(n\)th transformation polygon\Fn{[A more recent investigation by the \Sp{editor}.]}.}
If we take \(J'\) and \(J\) as Cartesian coordinates (without ruling out complex values for them), then \(f(J', J)=0\) represents a plane algebraic curve, sometimes called the modular curve. If in particular \(J'\) is the root \(J'=J(n\omega)\), the modular curve is in one-to-one correspondence with the transformation polygon \(F_{\psi(n)}\) that we studied in detail above (\Go{en-f-II-40}{p. 40} ff.). If we now reintroduce
\[X=\frac{J+J'}{2},\quad Y=\frac{J-J'}{2i}\tag{1}\]
and accordingly allow \(X\) and \(Y\) to take complex values for the moment, the simple collineation (1) turns the modular curve into the Smith curve \(h=0\). This last curve is therefore not only irreducible; it also has the same degree and genus as the modular curve. The genus, incidentally, is given in general by formula (12) \Go{en-f-II-51}{p. 51}. But we saw earlier that the system of moduli \(J'\), \(J\) is never the most convenient one to use for the transformation polygon; there were always simpler moduli, in terms of which we then expressed both \(J\) and \(J'\) rationally. The question that comes to mind at once is this: What form will our considerations about the real parts of the curve \(h=0\) take if we use other modular functions of the transformation polygon in place of \(J\), \(J'\)? But if we accordingly shift our attention \NFolio{II}{170}from the initial triangle of the \(\omega\) half-plane to the transformation polygon, leaving any particular moduli of the polygon entirely aside for now, we will gain several new and elegant perspectives on the meaning and shape of the Smith curve.

We found the circular-arc segments in the initial triangle earlier by setting all \(\psi(n)\) roots \(J(nV(\omega))\) alongside \(J(\omega)\) in turn and looking, for each pair, for the points \(\omega\) of double triangle 1 that gave complex conjugate values \(J(nV(\omega))\), \(J(\omega)\); that each segment is given by only \emph{one} particular pair is easy to see from the nature of the modular equation. Clearly, we can find all the segments just as well by setting only the pair of functions \(J(n\omega)\), \(J(\omega)\) side by side, but now comparing them at every point \(\omega\) of the \(\psi(n)\) double triangles \(V\) of \(F_{\psi(n)}\). We have gained a striking simplification: the segments no longer all lie over the one initial triangle. Instead they are spread out, each in a definite one of the \(\psi(n)\) double triangles \(V\), and as we can see, they join to form larger circular arcs running through the transformation polygon \(F_{\psi(n)}\). We may call this system of circular arcs \emph{the Smith curve transferred to the polygon \(F_\psi\)}, and in a moment we will speak in the same sense of a Smith curve \emph{transferred to the closed surface \(F_\psi\)}.

Here is a fine use for those two superimposed triangle patterns that we described in detail above (\Go{en-f-II-42}{p. 42} ff.). The transformation polygon was transformed into itself by the substitution of period two:
\[W(\omega)=\frac{-1}{n\omega}\tag{2}\]
(cf. (5) \Go{en-f-II-42}{p. 42}), and we imagined laying the polygon \(F_\psi\) in its original form and in its new form \(W(F_\psi)\) on top of one another so that they coincide. The triangles of one kind (either those for \(\omega\) or those for \(\omega'=W(\omega)\)) were, of course, in general cut up at the boundary of \(F_\psi\). The resulting division of \(F_\psi\) generally shows circular-arc quadrilaterals, but triangles or pentagons, or even hexagons, can occur, and we will not go into that further here (cf. also \Go{en-fig-2-001}{Fig. 1}, 2 \Go{en-f-II-42}{p. 42}). The regions of the twice-divided polygon \(F_\psi\) are then either unshaded, singly shaded, or, finally, doubly shaded. In this figure the circular arcs we discussed above, orthogonal to the \NFolio{II}{171}real axis, stand out at once. In fact, any one of these circles will pass only through singly shaded regions of \(F_\psi\); whenever it crosses a circle of the \(\omega\)-tessellation, it will also cross a circle of the \(\omega'\)-tessellation. Such an arc will therefore always serve as a diagonal of each singly shaded region it passes through, unless it crosses two coincident circles of the \(\omega\)- and \(\omega'\)-tessellations, pairs of which are always found here and there\Fn{Cf. the figure drawn below for \(n=5\); and in \Go{en-fig-2-001}{Fig. 1} \Go{en-f-II-42}{p. 42}, which belongs to the case \(n=6\), you will easily see where the one circle that represents the Smith curve here lies.}.

The circular arcs we have just drawn in the transformation polygon appear in quite a new light when we assemble it into the closed surface \(F_\psi\). As we noted on \Go{en-f-II-44}{p. 44}, the surface as a whole admits a \(\overline{G}_4\) of transformations into itself, consisting of the operations 1, \(A\), \(W\), \(WA\). This last operation \(WA\) is an operation of the second kind that takes the surface into itself, and in terms of the system of functions \(J\), \(J'\) its analytic expression, as we know, is the passage from \(J\), \(J'\) to \(\overline{J'}\), \(\overline{J}\), respectively. As a symmetric transformation of the surface into itself, \(WA\) has a certain number of symmetry lines on it, and clearly they are given by those points of the surface at which \(J'=\overline{J}\) and hence also \(J=\overline{J'}\). But that was just the definition of the Smith curve: \emph{the Smith curve transferred to the surface \(F_\psi\) is simply the aggregate of these symmetry lines}\Fn{One might object that two \emph{different} points of \(F_\psi\) assigned to each other by \(WA\) could carry one and the same system of values \(J\), \(J'\). But points of this kind occur (if at all) only in isolation on the surface. Our reasoning in the text is therefore sure not to lead to them, since equating \(J'\) and \(\overline{J}\) gives us whole lines on \(F_\psi\).}. So if we want to put the result of the previous section succinctly, we will say: \emph{The number of symmetry lines of the transformation \(WA\) of the surface \(F_\psi\) into itself is equal to the number of classes of primitive forms of positive determinant \(n\).} Of course, we again need a qualification for the self-inverse classes: \emph{A symmetry line that passes through vertices \(J=1\) of the \(\omega\)-tessellation drawn on \(F_\psi\) gives several self-inverse classes; the number of these classes of forms is equal to the number of parts into \NFolio{II}{172}which the symmetry line is divided by the vertices of this kind that lie on it.}

Moreover, we see at once that wherever the Smith curve transferred to \(F_\psi\) meets a vertex \(a\) or \(b\) of the \(\omega\)-tessellation, it passes through a vertex of the same kind of the \(\omega'\)-tessellation. If we put such a point back in the \(\omega\) half-plane, then in its neighborhood \(J(\omega)\), \(J'(\omega)\) will be a two-to-one or three-to-one system of functions. The point will therefore lie on the boundary of the polygon \(F_\psi\), and an elliptic substitution of period two or three in \(\Gamma_\psi\) will belong to it. It is also easy to prove the converse; so, bearing \Go{en-f-II-50}{p. 50} in mind, we find, for example, the remarkable result: \emph{The number of self-inverse classes of primitive forms of determinant \(n\) is exactly the number of incongruent solutions of the congruence \(x^2\equiv -1, \Mod{n}\).} The relation we have found with the operation \(WA\) also tells us something about the shape of the Smith curve transferred to \(F_\psi\). For example, it follows \emph{that no two branches of this curve can cross or touch each other}\Fn{Notice also how very simple it is to get back from here to the original Smith curve in the \(J\)-plane. We need only fold the surface \(F_\psi\), lying in space, with the curve on it, into the \(\psi\)-sheeted Riemann surface over the \(J\)-plane; the Smith curve will then run through the various sheets of this surface. Now let all the sheets, with their different branches of the curve, drop down onto the bottom sheet, and we clearly get back to the original figure.}.

Let \(z(\omega)\) now be as simple a function of \(\Gamma_\psi\) as possible, but one that is real on the imaginary \(\omega\)-axis and, moreover, is not transformed into itself by the operation \(W\). The “Smith curve in the \(z\)-plane” then comes simply from mapping the surface \(F_\psi\) onto the \(z\)-plane, where of course each point will in general have several points of \(F_\psi\) corresponding to it. If we now introduce \(z(\omega)\) and \(z'(\omega)=z\left(\frac{-1}{n\omega}\right)\) as a full system of moduli of \(\Gamma_\psi\), we can find the analytic expression for the Smith curve in the \(z=(\xi+i\eta)\)-plane just as before. For if \(g(z', z)=0\) is the algebraic relation (with real coefficients) between \(z'\) and \(z\), the curve is given simply by
\[g(\xi-i\eta,\quad \xi+i\eta)=k(\xi, \eta)=0,\tag{3}\]
since the operation \(WA\) is again represented by passing from \(z\), \(z'\) to \(\bar{z}'\), \(\bar{z}\), respectively.

\NFolio{II}{173}We can also easily write down explicit formulas for the one-to-one correspondence between the curves \(k(\xi, \eta)=0\) and \(h(X, Y)=0\). Indeed, we have
\[z=R(J', J),\quad z'=R(J, J'),\tag{4}\]
and conversely
\[J=R'(z', z),\quad J'=R'(z, z').\tag{5}\]
So if we separate the real and imaginary parts throughout for the points of the Smith curve,
\[z=\xi+i\eta=R(X-iY, X+iY)=R_1(X, Y)+iR_2(X, Y)\text{ etc.},\]
we get on the one hand the formulas
\[\xi=R_1(X, Y),\quad \eta=R_2(X, Y),\tag{6}\]
and from (5), as the inverses of (6),
\[X=R_1'(\xi, \eta),\quad Y=R_2'(\xi, \eta). \text{---}\tag{7}\]

Of course, things are particularly simple in the 14 cases of genus \(p=0\) that we listed above (\Go{en-f-II-52}{p. 52}). We take \(z\) in each case to be a Hauptmodul, and then (3) represents, in the simplest possible way, a \emph{circle} (since after all there is a linear equation between \(z\) and \(z'\)). It follows: \emph{For the determinants \(D=n\) belonging to genus \(p=0\), there are either (if, that is, \(x^2\equiv -1\Mod{n}\) has no solutions) just two classes inverse to one another, or else there are as many self-inverse classes as \(x^2\equiv -1\) has incongruent solutions.} The latter case includes the four determinants \(D=5\), 10, 13, 25, for each of which we have \emph{two} self-inverse classes; the remaining ten determinants belong to the former case.

We can see how rich a harvest the modular equations of level one can yield here for forms of positive determinant, and working this out in many particular cases should take all the less effort since, in particular, Mr. Kiepert's papers on the transformation of \(J(\omega)\) provide a wealth of numerical material that should be ready to use as it stands. We will, however, be able to consider only a few examples from this area. Before we do, we must show how forms of negative determinant fit into the theory we have developed so far.

\NFolio{II}{174}\SecHead{\SecMark{2-4-5-s4}{§ 4. Introduction of the singular moduli of level one and order n and of the modular function Hₙ(ω) of level one}}{§ 4.}{Introduction of the singular moduli of level one and order \(n\) and of the modular function \(H_n(\omega)\) of level one.}
Much more beautiful still, or at least more far-reaching, is the application we can make of the modular equations to the theory of quadratic forms of \emph{negative} determinant. We come here to ground first opened up by Mr. Kronecker, who followed up a few remarks of Abel's (cf. \Go{en-2-4-5-s8}{§ 8} below) by using the modular equations for the modulus \(k^2\)\Fn{Mr. Kronecker's first papers on the subject are: “\emph{Über elliptische Functionen, für welche complexe Multiplication stattfindet}” Berliner Monatsberichte of 1857, “\emph{Über die Anzahl der verschiedenen Classen quadratischer Formen von negativer Determinante}” Crelle's Journal vol. 57 (1860). A number of further papers by Kronecker follow, most of them published in the Monatsberichte of the Berlin Academy; we will name some of them further on.}. But since, as we noted in the introduction, we are going to pose our problems at level one first, we will start from an interpretation already given in passing (at the end of the previous chapter) of the modular equation \(f(J', J)=0\) for the transformation of order \(n\). We interpret the complex values of \(J\) and \(J'\) in one and the same plane; clearly, \(f(J', J)=0\) then always assigns every point \(J\) a total of \(\psi(n)\) points \(J'\) of the plane, and conversely just as many \(J\) correspond to every point \(J'\). What we get in the \(J\)-plane is what we called there a modular correspondence. This one is \(\psi\)-\(\psi\)-valued, and the correspondence between the points \(J\), \(J'\) is symmetric. \emph{Let our problem be to find those points \(J\) for which at least one of the corresponding points \(J'\) coincides with \(J\), and to show what these points mean}\Fn{Clearly, we could also say that we are to find the intersection of the modular curve \(f(J', J)=0\) with the straight line \(J'-J=0\).}.

All the points in question are clearly given by the complete solution of the algebraic equation
\[f(J, J)=0;\tag{1}\]
so in the \(J\)-plane we no longer find whole branches of a curve (as we did above with the Smith curve), but only finitely many isolated points. Taking up Kronecker's terminology, we will call the corresponding values \(J\) \emph{singular moduli}, or, more precisely, \NFolio{II}{175}\emph{singular moduli of level one and order \(n\).} Let us call the algebraic equation (1) the equation of the singular moduli of level one and order \(n\); its degree is \(\geqq\psi(n)\), and its numerical coefficients are real and rational throughout. Some of the roots of (1) may occur in complex conjugate pairs; but as for the real roots, we see at once that they are given as the coordinates \(X\) of the intersections of the \(X\)-axis with the real branches of the Smith curve \(h(X, Y)=0\), and each of these values \(J=X\) occurs as a root of (1) with the very same multiplicity as at the intersection of \(h=0\) and \(Y=0\).

The left-hand side of (1), viewed as a function of \(\omega\), is a remarkable modular function of level one, which we will denote by \(G(\omega)\) or, more precisely, by \(G_n(\omega)\). It is an integral rational function of \(J\), so in the initial triangle it becomes infinite only at \(\omega=i\infty\), with a certain multiplicity, while the zeros of \(G(\omega)\) scattered through that triangle mark the points at which the corresponding \(J\) are the singular moduli. But because the initial triangle is conformally related to the \(J\)-plane, we can say more precisely at once: \emph{If \(J_0=J(\omega_0)\) is a \(\nu\)-fold root of (1), then \(G(\omega)\) vanishes at \(\omega_0\) to precisely order \(\nu\), measured in the initial triangle} (cf. I, \Go{en-f-I-586}{p. 586} ff.). This last qualification matters for any of the points \(\omega_0=i\), \(\varrho\) that may occur. If we measure the vanishing of \(G(\omega)\) there directly in the \(\omega\) half-plane, its order will be twice the multiplicity of the corresponding root in the first case and three times that multiplicity in the second.

If the \(\psi\) substitutions \(\omega'=R_i(\omega)\) form a system of representatives for the proper transformation of order \(n\), we can clearly write the left-hand side of the modular equation in the form
\[f(J', J)=\prod_{i=0}^{\psi-1}\{J'-J(R_i(\omega))\}.\tag{2}\]
This gives the following expression for the modular function of level one \(G(\omega)\):
\[G(\omega)=\prod_{i=0}^{\psi-1}\{J(\omega)-J(R_i(\omega))\}.\tag{3}\]
This at once suggests the following important observation: if \(G\) is to vanish at the point \(\omega_0\), then \(\omega_0\) must be equivalent to one of the \(\psi\) numbers \(R_i(\omega_0)\): \(\omega_0=VR_i(\omega_0)\). If we write \(VR_i\) as the substitution
\[R(\omega)=\frac{a\omega+b}{c\omega+d},\quad ad-bc=n\tag{4}\]
\NFolio{II}{176}and at the same time give the \(\omega_0\) in question an obvious special name, we can say: \emph{An individual singular \(\omega_0\) belonging to order \(n\) is always a fixed point of an elliptic \(\omega\)-substitution of the form \((4)\).} This point \(\omega_0\) can of course always be taken in the initial triangle.

In the immediate neighborhood of the fixed point \(\omega_0\), the substitution \(\omega'=R(\omega)\) can be written (cf. I, \Go{en-f-I-164}{p. 164}) as
\[\omega'-\omega_0=k(\omega-\omega_0),\quad \sqrt{k}=\frac{a+d-\sqrt{(a+d)^2-4n}}{2\sqrt{n}}.\tag{5}\]
Here \(k\) is always different from 1. At \(\omega_0=i\) or \(\varrho\) it is also different from \(-1\) or \(\varrho^{\pm 1}\), respectively, for otherwise \(R\) would be the modular substitution \(T\) or \(U\). It is then easy to determine to what order the factor of (3) now in question,
\[J(\omega)-J(\omega')=J(\omega)-J(R(\omega)),\tag{6}\]
vanishes at \(\omega_0\). For near \(\omega_0\) we have, approximately (by I, \Go{en-f-I-586}{p. 586}), \(J(\omega)-J_0=\alpha(\omega-\omega_0)^\nu\), where \(\alpha\) is a nonzero constant and \(\nu\) is the integer 3, 2, or 1, according as \(\omega_0=\varrho\), \(i\), or, finally, some other point of the initial triangle. A glance at (5) and (6) then gives, to the same approximation,
\[J(\omega)-J(R(\omega))=\alpha(1-k^\nu)(\omega-\omega_0)^\nu=\alpha'(\omega-\omega_0)^\nu,\]
where \(\alpha'\) is clearly again finite and different from zero. We have the result: \emph{At the singular point \(\omega_0\), \(G(\omega)\) vanishes to order \(\mu\), measured in the initial triangle, if \(\mu\) factors on the right-hand side of \((3)\) vanish there while the others remain finite.}

Before we use these results to study arithmetically the singular points \(\omega_0\) belonging to order \(n\), we must make one preliminary remark. In pursuing part of our investigation, it turns out to be convenient, for orders \(n\) with square divisors \(\tau^2\), always to consider together from the start all the singular moduli belonging properly to the various orders \(\frac{n}{\tau^2}\). We call all these moduli simply moduli belonging to order \(n\) whenever the context does not call for a more precise expression. This of course amounts to taking the extended transformation of order \(n\) as our basis, in which case in place of the previous \NFolio{II}{177}modular equation \(f_n(J', J)=0\) we put the equation, reducible in general,
\[\sideset{}{'}\prod_{\tau}f_{\frac{n}{\tau^2}}(J', J)=0.\tag{7}\]
But when \(n\) is a perfect square, we will leave out \(\tau=\sqrt{n}\), i.e., the transformation of order one, since the corresponding modular equation \(J'-J=0\) vanishes identically for \(J'=J\); here and below we indicate the omission of \(\tau=\sqrt{n}\) in the case specified by a superscript on the product sign, as we have already done in formula (7). Under the substitution \(J'=J\), let (7) go over into the algebraic equation
\[g_n(J)=0,\tag{8}\]
which is now the equation of the singular moduli of order \(n\). Viewed as a function of \(\omega\), the left-hand side of (8) is to be denoted by \(H_n(\omega)\); this modular function of level one can also be defined as the product of all the functions \(G_{\frac{n}{\tau^2}}\):
\[H_n(\omega)=\sideset{}{'}\prod_{\tau}G_{\frac{n}{\tau^2}}(\omega).\tag{9}\]
If \(R_i(\omega)\) runs through a system of \(\Phi(n)\) representatives for the extended transformation, we can also define \(H_n(\omega)\) by
\[H_n(\omega)=\sideset{}{'}\prod_{i=0}^{\Phi-1}\{J(\omega)-J(R_i(\omega))\},\tag{10}\]
where, as already indicated, for \(n\) a perfect square the one representative
\[R(\omega)=\frac{\sqrt{n}\omega}{\sqrt{n}}\tag{11}\]
is to be left out. The theorems we proved above about the relation of the roots of \(f_n(J, J)=0\) to the zeros of \(G_n(\omega)\), and about the order of vanishing of this last modular function, now carry over directly to the corresponding theorems for \(g_n(J)=0\) and \(H_n(\omega)\).

\SecHead{\SecMark{2-4-5-s5}{§ 5. The relation between singular moduli and quadratic forms of negative determinant. Arithmetic determination of the degree of the equation gₙ(J)=0}}{§ 5.}{The relation between singular moduli and quadratic forms of negative determinant. Arithmetic determination of the degree of the equation \(g_n(J)=0\).}
If \(R_i\) is one of the \(\Phi'(n)\) representatives, it gives one of the singular points \(\omega\) we are looking for in the initial triangle whenever \(\omega\) and \(R_i(\omega)\) are equivalent numbers. When this happens, \NFolio{II}{178}there are one, two, or three modular substitutions \(V\) satisfying the equation \(VR_i(\omega)=\omega\), depending on whether \(\omega\) is any other point of the initial triangle, whether \(\omega=i\), or, finally, whether \(\omega=\varrho\). Let us put off discussing the last two special positions of \(\omega\) for the moment and now write:
\[VR_i=\begin{pmatrix} a, & b \\ c, & d \end{pmatrix},\quad c\omega^2+(d-a)\omega-b=0.\tag{1}\]
Once we specify the singular point \(\omega\) and the corresponding representative \(R_i\), the four integers \(a\), \(b\), \(c\), \(d\), with determinant \(n\) and divisor \(\tau\), are fixed up to a common sign. We choose that sign so that \(c\) is positive.

Following equation (1), we now write
\[c=P,\quad d-a=Q,\quad d+a=\varkappa,\quad -b=R\tag{2}\]
and with this notation find that the singular point in question in the initial triangle is determined by the quadratic equation with integral coefficients
\[P\omega^2+Q\omega+R=0.\tag{3}\]
Here \((P, Q, R)\) is a reduced quadratic form whose divisor \(\sigma\) is a multiple of \(\tau\) and whose negative determinant
\[D=-\Delta=Q^2-4PR\]
is given at once by
\[\Delta=-4bc-(a-d)^2=4n-\varkappa^2;\tag{4}\]
hence the absolute value \(|\varkappa|\) of the number \(\varkappa\) satisfies the inequality \(|\varkappa|<2\sqrt{n}\).\Fn{For the number denoted by \(k\) in (5) of the preceding section, we find here \(\sqrt{k}=\frac{\varkappa-i\sqrt{\Delta}}{2\sqrt{n}}\). So if that elliptic substitution rotates, as we say for short, through the angle \(\vartheta\), the angle is determined by the equations
\[\cos\frac{\vartheta}{2}=\frac{\varkappa}{2\sqrt{n}},\quad \sin\frac{\vartheta}{2}=-\frac{\sqrt{\Delta}}{2\sqrt{n}}\cdot.\]
} For the point \(\omega_0\) in question and its corresponding singular modulus we find
\[\omega_0=\frac{-Q+i\sqrt{\Delta}}{2P},\quad J\left(\frac{-Q+i\sqrt{\Delta}}{2P}\right);\tag{5}\]
we may now also call the latter \emph{a singular modulus of order \(n\) belonging to the determinant \(-\Delta\).} Still—and this is something to keep in mind particularly for later—this way of naming the singular moduli by no means rules out the possibility that one \NFolio{II}{179}and the same number, as a singular modulus of order \(n\), belongs not only to \(-\Delta\) but also to a determinant \(-t^2\Delta\). This will happen for the modulus (5) if two integers \(t\), \(\varkappa'\) can be found from
\[t^2(4n-\varkappa^2)=4n-\varkappa'^2.\]
In these circumstances we must say more precisely: \emph{To each individual zero of \(H_n(\omega)\) in the initial triangle, fully specified (by giving the corresponding representative \(R_i\) as well), we find that a certain positive reduced form \((P, Q, R)\) of a determinant \(-\Delta=-(4n-\varkappa^2)\) is uniquely assigned, provided the zero is not precisely \(\omega=i\) or \(\varrho\); at the same time the sign of the number \(\varkappa\) is uniquely determined by the data at hand, namely by \(R_i\); the zero in question is the representing point of \((P, Q, R)\), and the singular modulus is the value that \(J\) takes there.}

Now, secondly, if the zero of \(H_n(\omega)\) in question lies at \(\omega=i\), we can use \(TV\) as well as the substitution \(V\) used in (1). In place of the single pair of equations (1) we now have the two systems of equations
\[\left\{\begin{aligned} R&=\begin{pmatrix} a, & -c \\ c, & a \end{pmatrix}, & c\omega^2+c&=0, \\ R'&=\begin{pmatrix} c, & a \\ -a, & c \end{pmatrix}, & -a\omega^2-a&=0, \end{aligned}\right.\tag{6}\]
and hence the two forms
\[\left\{\begin{aligned} &(P, 0, P), & P&=c, & \varkappa&=2a, \\ &(P', 0, P'), & P'&=-a=-\frac{\varkappa}{2}, & \varkappa'&=2c=2P, \end{aligned}\right.\tag{7}\]
except that in the second case alone we change the signs of \(P'\) and \(\varkappa'\) together if \(a\) and \(c\) have the same sign. If the two forms (7) are to be identical, we must have \(c=\mp a\) and hence \(n=2a^2\); but then, by the convention we just made, \(\varkappa\) and \(\varkappa'\) clearly differ in sign. So we have the result: \emph{To each individual zero of \(H_n(\omega)\) at \(\omega=i\) are uniquely assigned two forms \((P, 0, P)\), \((P', 0, P')\), in general distinct, together with two definite corresponding numbers \(\varkappa\), \(\varkappa'\); only if \(n\) is twice a square and the representative (which represents a proper transformation of order two) is}
\[R=\begin{pmatrix} \sqrt{\frac{n}{2}}, & -\sqrt{\frac{n}{2}} \\ \sqrt{\frac{n}{2}}, & \sqrt{\frac{n}{2}} \end{pmatrix}\tag{8}\]
\NFolio{II}{180}\emph{do the two forms become identical, while \(\varkappa\), \(\varkappa'\) are two nonzero numbers that are negatives of each other.}

Finally, if the zero of the function \(H_n(\omega)\) furnished by \(R(\omega)\) is to fall at \(\omega=\varrho\), then \(R\) satisfies the conditions
\[c=-b=d-a,\quad n=a^2+ac+c^2,\tag{9}\]
and the single pair of equations (1) is replaced by the three pairs
\[\left\{\begin{aligned} R&=\begin{pmatrix} a, & -c \\ c, & a+c \end{pmatrix}, & c\omega^2+c\omega+c&=0, \\ UR&=\begin{pmatrix} a+c, & a \\ -a, & c \end{pmatrix}, & -a\omega^2-a\omega-a&=0, \\ U^2R&=\begin{pmatrix} c, & a+c \\ -a-c, & -a \end{pmatrix}, & -(a+c)\omega^2-(a+c)\omega-(a+c)&=0, \end{aligned}\right.\tag{10}\]
with the corresponding forms and numbers \(\varkappa\) given by
\[\left\{\begin{aligned} &(P, P, P), & P&=c, & \varkappa&=2a+c, \\ &(P', P', P'), & \pm P'&=-a, & \pm\varkappa'&=a+2c, \\ &(P'', P'', P''), & \pm P''&=-(a+c), & \pm\varkappa''&=-a+c.\end{aligned}\right.\tag{11}\]
In the second row we take either both upper or both lower signs, and likewise in the third row; we choose so that \(P'\) and \(P''\) are positive. It is again easy to finish the discussion of when two or all three of the forms (11) are identical. For \(P=P'\) we must have \(c=a\), since for \(c=-a\) the substitution \(R\) would represent a transformation of order \emph{one}; but \(a=c\) gives
\[n=3a^2,\quad R=\begin{pmatrix} \sqrt{\frac{n}{3}}, & -\sqrt{\frac{n}{3}} \\ \sqrt{\frac{n}{3}}, & 2\sqrt{\frac{n}{3}} \end{pmatrix},\quad \varkappa=-\varkappa'=\sqrt{3n},\tag{12}\]
where \(R\) now represents a proper transformation of order \emph{three}. We can further show that either \(P=P''\) or \(P'=P''\) leads back to the same transformation. To sum up, then: \emph{To each fully specified zero of \(H_n(\omega)\) falling at \(\omega=\varrho\) are assigned three particular reduced forms of the shape \((P, P, P)\) together with their uniquely corresponding numbers \(\varkappa\). These forms are in general distinct; only if \(n\) is three times a square do two of the forms \((11)\) become identical, but distinct from the third, for the one transformation written in \((12)\); the numbers \(\varkappa\) belonging to the identical forms are \(\gtrless 0\) and are negatives of each other.}

\NFolio{II}{181}The important point now is that we can reverse the argument we have just made: we choose any integer \(\varkappa\) in the range \(-2\sqrt{n}<\varkappa<2\sqrt{n}\), write \(\Delta=4n-\varkappa^2\), and take an arbitrary \emph{reduced} form \((P, Q, R)\) of determinant \(-\Delta\). Solving equations (2) for \(a\), \(b\), \(c\), \(d\) then gives
\[R=\begin{pmatrix} \frac{-Q+\varkappa}{2}, & -R \\ P, & \frac{Q+\varkappa}{2} \end{pmatrix},\tag{13}\]
which is an integral substitution of determinant \(n\). Now, unless \(R\) belongs to the very representative \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) that was to be left out when \(n\) is a perfect square, (13) gives a definite transformation appearing among the factors of (10) in \Go{en-2-4-5-s4}{§ 4}. We will look separately at that special case in a moment; for now we have the result: \emph{Each “system” \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) gives a zero of \(H_n\); two different systems give in general two different zeros, though these may very well coincide; the only exceptions are that the systems \((P,\penalty300  0,\penalty300  P,\penalty300  \varkappa)\) give the same zero in groups of \Sp{two}, and, finally, the systems \((P,\penalty300  P,\penalty300  P,\penalty300  \varkappa)\) in groups of \Sp{three}.}

If we write \(\mathsf{H}(\Delta)\) for the number of all reduced forms, that is, the \emph{number of classes} for the negative determinant \(D=-\Delta\), and agree to count classes with reduced forms of the shapes \((P, 0, P)\), \((P, P, P)\) with weights \(\frac{1}{2}\) and \(\frac{1}{3}\), respectively, \emph{then we have for the total number \(\nu\) of zeros of \(H_n(\omega)\) in the initial triangle, and hence for the \Sp{degree \(\nu\) of the equation \(g_n(J)=0\) for the singular moduli of order \(n\):}}
\[\nu=\sum_{\varkappa=0,\pm 1,\ldots}\mathsf{H}(4n-\varkappa^2),\quad -2\sqrt{n}<\varkappa<2\sqrt{n},\tag{14}\]
\emph{the sum running over all positive and negative integers \(\varkappa\) in the stated interval.}

Now for the supplement that formula (14) requires when \(n\) is a perfect square: for (13) to represent a proper transformation of order one in this case, all four numbers \(P\), \(Q\), \(R\), \(\varkappa\) must obviously be divisible by \(\sqrt{n}\):
\[P=P'\sqrt{n},\quad Q=Q'\sqrt{n},\quad R=R'\sqrt{n},\quad \varkappa=0, \pm\sqrt{n}.\tag{15}\]
For \(\varkappa=0\), we have \(\Delta=4n\), so \((P', Q', R')\) is a reduced form of determinant \(-4\). Since \(Q'\) must be even, we have, by \NFolio{II}{182}I, \Go{en-f-I-250}{p. 250} (note), only the one possibility \(Q'=0\), which gives \(P'=R'=1\). For \(\varkappa=\pm\sqrt{n}\), \((P', Q', R')\) is a reduced form of determinant \(-3\); the only such form is \((1, 1, 1)\). If we were simply to extend (14) to square \(n\), we would be counting three systems too many, namely
\[\left\{\begin{aligned} &(\sqrt{n}, 0, \sqrt{n}), & \varkappa&=0, \\ &(\sqrt{n}, \sqrt{n}, \sqrt{n}), & \varkappa&=\pm\sqrt{n}, \end{aligned}\right.\tag{16}\]
which together contribute \(\frac{7}{6}\) to the right-hand side of (14). But a slight change to formula (14) will remove this restriction on its validity. We extend the interval for \(\varkappa\) to \(-2\sqrt{n}\leqq\varkappa\leqq 2\sqrt{n}\) (which of course makes a difference only when \(n\) is a square) and at the same time take \(\mathsf{H}(0)\) to mean the fraction \(-\frac{1}{12}\cdot\) This gives a theorem valid in general: \emph{The degree \(\nu\) of the equation \(g_n(J)=0\) is:}
\[\nu=\sum_{\varkappa=0,\pm 1,\ldots}\mathsf{H}(4n-\varkappa^2)-\varepsilon_n,\quad -2\sqrt{n}\leqq\varkappa\leqq 2\sqrt{n},\tag{17}\]
\emph{where \(\varepsilon_n\) is one for square \(n\) and zero in every other case.}

\SecHead{\SecMark{2-4-5-s6}{§ 6. Function-theoretic determination of the degree of the equation gₙ(J)=0. The class number relations of level one}}{§ 6.}{Function-theoretic determination of the degree of the equation \(g_n(J)=0\). The class number relations of level one.}
But we can also find the degree \(\nu\) of the algebraic equation \(g_n(J)=0\) in another way, and we will call this determination function-theoretic because it rests on an argument from function theory. That degree \(\nu\) was equal to the number of zeros, counted with multiplicity, of the modular function of level one \(H_n(\omega)\) in the initial triangle. But in that triangle \(H_n(\omega)\) becomes infinite just as often as it vanishes, and the points of infinity, as we know, all come together at \(\omega=i\infty\). Thus we have approximately
\[\lim_{\omega=i\infty}H_n(\omega)=c\cdot r^{-\nu},\tag{1}\]
where \(c\) is a nonzero constant. But the exponent \(-\nu\) that occurs here can now be found by direct calculation, as we will show.

Using the form we took earlier (\Go{en-f-II-45}{p. 45}) for the representatives \(R_i\), we can write \(H_n(\omega)\) as follows: \NFolio{II}{183}\[H_n(\omega)=\sideset{}{'}\prod\left\{J(\omega)-J\left(\frac{A\omega+B}{D}\right)\right\},\quad AD=n,\quad 0\leqq B<D.\tag{2}\]
The numbers \(A\), \(B\), \(D\) are to run through all \(\Phi(n)\) systems satisfying the stated conditions, with the exception already indicated in (2): when \(n\) is a perfect square, the system \(A=D=\sqrt{n}\), \(B=0\) is to be left out. For a single factor on the right-hand side of (2) we have at \(\omega=i\infty\) the approximate expression
\[12^3\left\{J(\omega)-J\left(\frac{A\omega+B}{D}\right)\right\}=r^{-1}+\cdots-e^{-\frac{2\pi iB}{D}}\cdot r^{-\frac{A}{D}}\cdots.\tag{3}\]
So in the initial triangle it becomes infinite at \(\omega=i\infty\) to \emph{first} order whenever \(A\leqq D\) (for in the case of equality \(A=D=\sqrt{n}\), the value \(e^{-\frac{2\pi iB}{D}}\) is always different from 1); for \(A>D\), by contrast, the factor (3) becomes infinite at that point to order \(\frac{A}{D}\cdot\) For fixed \(A\), \(D\) we have \(D\) factors (3) to consider, one for each of the \(D\) corresponding values of \(B\); only in the case \(A=D=\sqrt{n}\) is a single one of these to be left out.

From this it is indeed easy now to calculate \(\nu\). To put it conveniently, let \(\delta\) be an arbitrary divisor of \(n\), first with \(\delta\leqq\sqrt{n}\), and set \(A=\delta\), \(D=\frac{n}{\delta}\). The factors (3) for this combination together become infinite to order \(D=\frac{n}{\delta}\), or to order \(\left(\frac{n}{\delta}-1\right)\) if \(\delta=\sqrt{n}\). Thus the factors (2) with \(A\leqq D\) become infinite, in all, to order
\[-\varepsilon_n+\sum_{\delta\leqq\sqrt{n}}\frac{n}{\delta},\]
where the sum runs over all divisors \(\delta\) of \(n\) satisfying the stated condition, and \(\varepsilon_n\) has exactly the same meaning as at the end of the preceding section. If, on the other hand, \(\delta>\sqrt{n}\), again write \(A=\delta\), \(D=\frac{n}{\delta}\); since each factor (3) now becomes infinite to order \(\frac{A}{D}\), the factors for each combination \(A\), \(D\) contribute a total order \(\delta\). \emph{So the number \(\nu\) we are looking for can be written as:}
\[\nu=\sum_{\delta\leqq\sqrt{n}}\left(\frac{n}{\delta}\right)+\sum_{\delta>\sqrt{n}}\delta-\varepsilon_n.\tag{4}\]

\NFolio{II}{184}We now make one more small change to the right-hand side of (4). Of course we have
\[\sum_{\delta>\sqrt{n}}\frac{n}{\delta}=\sum_{\delta<\sqrt{n}}\delta,\tag{5}\]
and on the other hand
\[\sum_{\delta\leqq\sqrt{n}}\frac{n}{\delta}+\sum_{\delta>\sqrt{n}}\frac{n}{\delta}=\sum\delta=\Phi(n),\tag{6}\]
where \(\Phi(n)\), as before, means the sum of all divisors of the number \(n\). So we can put formula (4) into the new forms
\[\begin{gathered} \nu=\sum_{\delta\leqq\sqrt{n}}\frac{n}{\delta}+\sum_{\delta>\sqrt{n}}\frac{n}{\delta}+\sum_{\delta>\sqrt{n}}\delta-\sum_{\delta<\sqrt{n}}\delta-\varepsilon_n, \\ \nu=\Phi(n)+\left(\sum_{\delta>\sqrt{n}}\delta-\sum_{\delta<\sqrt{n}}\delta\right)-\varepsilon_n. \end{gathered}\]
The number in parentheses is the excess of the sum of the divisors of \(n\) that are \(>\sqrt{n}\) over the sum of all those that are \(<\sqrt{n}\); from now on we denote this excess by the symbol \(\Psi(n)\):
\[\Psi(n)=\sum_{\delta>\sqrt{n}}\delta-\sum_{\delta<\sqrt{n}}\delta.\tag{7}\]
\emph{Thus we find at last for the degree \(\nu\) of the equation \(g_n(J)=0\):}
\[\nu=\Phi(n)+\Psi(n)-\varepsilon_n.\tag{8}\]

The integer \(\nu\) in this formula is made up of elements quite different in kind from those at the end of the preceding section: there \(\nu\) was a sum of class numbers of quadratic forms; here \(\nu\) is expressed by sums of divisors. This suggests that we \emph{eliminate \(\nu\) from the two formulas to find a numerical relation linking the class numbers to the sums of divisors.} The resulting equation is
\[\sum_{\varkappa=0,\pm 1,\ldots}\mathsf{H}(4n-\varkappa^2)=\Phi(n)+\Psi(n),\quad -2\sqrt{n}\leqq\varkappa\leqq 2\sqrt{n};\tag{9}\]
we call it the \emph{class number relation of level one and order \(n\).} With it we have found one of the results that Mr. Kronecker, as we mentioned, derived by studying Jacobi's modular equations. We will go into this in more detail only in the next chapter, where we will discuss class number relations of higher level in general.

\NFolio{II}{185}\SecHead{\SecMark{2-4-5-s7}{§ 7. The singular moduli that occur in proper transformation of order n. Their study in the transformation polygon Fψ₍ₙ₎}}{§. 7.}{The singular moduli that occur in proper transformation of order \(n\). Their study in the transformation polygon \(F_{\psi(n)}\).}
We return to proper transformation of order \(n\) and so to the equation \(f_n(J, J)=0\), whose roots are the singular moduli that belong properly to order \(n\). To study them we can make especially good use of the transformation polygon of order \(n\), just as we did above for Smith's curve. But before we go into this, we have a couple of preliminary questions to settle.

First we have to ask which of all the singular moduli we have just considered at order \(n\) are to be counted as belonging “properly” to this order in the more precise sense. The formulas of the section before last tell us at once. For a single system \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\), let \(\sigma_0\) denote the greatest common divisor of the four numbers \(P\), \(Q\), \(R\), \(\varkappa\). Then by (13) \Go{en-f-II-181}{p. 181}, \(\sigma_0\) divides all four numbers \(2a\), \(2d\), \(b\), \(c\). So there are only two possibilities, \(\sigma_0=1\), \(\sigma_0=2\). Since in the case \(\sigma_0=2\) both \(Q\) and \(\varkappa\), and also \(b\) and \(c\), are even, \(a\) and \(d\) must be odd, and for this very reason \(Q\) and \(\varkappa\) must not be congruent to each other modulo 4. But there are no further conditions to satisfy, and so we have the rule: \emph{Among all the systems \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) listed in the section before last, if we mean to restrict ourselves to proper transformation, we are to consider only those with \(\sigma_0=1\) or \(\sigma_0=2\), and among those with \(\sigma_0=2\) only those for which \(Q\equiv\varkappa+2, \Mod{4}\).}

A second inquiry answers the question of the multiplicity of each root of \(f_n(J, J)=0\). Here bear in mind that two systems \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) and \((P,\penalty300  Q,\penalty300  R,\penalty300  -\varkappa)\) with nonzero \(\varkappa\) give two coincident zeros of \(H_n(\omega)\), and that the two corresponding representatives have the same divisor \(\tau\). So whenever two such systems count for \(f_n(J, J)=0\), they always give a double root of that equation. But here we must exclude the two representatives (8) and (12) of \Go{en-2-4-5-s5}{§ 5}, for which changing the sign of \(\varkappa\) alone did not always lead to a new zero of \(H_n\). If these representatives are to be “proper” transformations of order \(n\), then clearly \(n=2\) and \(n=3\), respectively. We can easily settle these cases directly, however, and leave them \NFolio{II}{186}out of the present general discussion as special cases. We can therefore get simple roots only from systems with \(\varkappa=0\), and since in this case the number we just denoted by \(\sigma_0\) is simply the divisor \(\sigma\) of the form \((P, Q, R)\), we have the theorem: \emph{The simple roots of \(f_n(J, J)=0\) can come at most from the primitive forms of determinant \(-\Delta=-4n\) and the forms of divisor \(2\) of this same determinant.}

But dividing the latter forms by 2 gives primitive forms of determinant \(-n\). So as we go on through the numbers \(\Delta=4n-1\), \(=4n-4\), \(\ldots\), they will occur again (apart from the factor 2) if \(n=4n-\varkappa^2\) can be solved for \emph{integer} values of \(\varkappa\). This happens when \(n\) is three times a square, and we then have \(\varkappa=\pm\sqrt{3n}\). But for forms with divisor 2 at \(\Delta=4n\) to count at all for \(f_n(J, J)=0\), we saw that their \(Q\) must be twice an odd number. Thus
\[\Delta=4n=4PR-Q^2\equiv -4, \Mod{16}\text{, that is, }n\equiv -1, \Mod{4}\]
is a necessary condition for these forms with divisor \(\sigma=2\) to occur at all. Let us sum up these results as follows: \emph{In general, the simple roots of \(f_n(J, J)=0\) come only from the primitive forms of determinant \(-4n\). For \(n\equiv -1\Mod{4}\), the primitive forms of determinant \(-n\) also give simple roots; if, however, \(n\) is three times a perfect square, the singular moduli belonging to these latter forms are triple roots of the equation \(f_n(J, J)=0\).}

As we now connect the preceding arithmetic with our geometric aids, let us first pause for a moment over Smith's curve \(h_n(X, Y)=0\) in the \(J\)-plane, or the modular curve \(f_n(J', J)=0\) related to it by a collineation\Fn{[The end of this section contains a more recent investigation by the \Sp{editor}.]}. We recall the theorem: \emph{The singular moduli \(J\) belonging to the ambiguous classes, and only these, have real values; the singular \(J\) of this kind that occur in proper transformation of order \(n\) are cut out by the real branches of the curve \(h_n=0\).} The occurrence of double roots of the equation \(h_n(X, 0)=0\), that is, \(f_n(J, J)=0\), is immediately clear from the shape of the curve \(h_n=0\). In fact, \NFolio{II}{187}the real \(J\)-axis met this curve in general at double points, and at simple points only where the curve ran perpendicular to the real axis; these last points evidently give us the ambiguous classes of divisor \(\sigma=1\) or 2 and determinant \(D=-4n\).

We pass to the transformation polygon \(F_{\psi(n)}\) by exactly the same argument as before in \Go{en-2-4-5-s3}{§ 3} for the forms of positive determinant. Instead of examining all \(\psi(n)\) representatives \(J'\) in turn in the initial triangle to see where they coincide with \(J\), we consider just the representative \(J'(\omega)=J(n\omega)\), but in the whole transformation polygon \(F_\psi\). If at a point of \(F_\psi\) the difference \((J(\omega)-J(n\omega))\) is zero, then it vanishes there to exactly the first order “as measured in the polygon \(F_\psi\)”; for if the zero in question were at a vertex equivalent to \(\omega=i\), the corresponding point of the closed surface \(F_\psi\) would clearly have only \emph{two} elementary triangles around it. \emph{The zeros of \(f_n(J, J)\) have thus spread out in the polygon \(F_\psi\), or on the surface \(F_\psi\), in such a way that no two zeros coincide there any longer.}

For the ambiguous classes this agrees with our earlier theorems about Smith's curve transferred to \(F_\psi\): its real branches, indeed, no longer had double points on \(F_\psi\) (cf. \Go{en-f-II-172}{p. 172}). More generally, we can now read off the ambiguous classes at once for every \(n\) from the doubly divided polygons \(F_\psi\) of \Go{en-2-4-5-s3}{§ 3}: their singular \(\omega\) are clearly the crossings where the semicircles of the forms of positive determinant \(n\) cut through the circular arcs of the two divisions of \(F_\psi\).

The singular \(\omega\) belonging to nonambiguous classes are not as easy to see in the doubly divided polygon \(F_\psi\). Such points will lie in the interiors of unshaded or doubly shaded regions, and must of course always come in pairs related by the substitutions 1, \(A\), \(W\), \(AW\). But to read off these points directly from the figures, we would have to picture in somewhat more detail how the values of \(J\) and \(J'\) are distributed on \(F_\psi\), which we cannot do here.

Now let \(z(\omega)\) be an arbitrary modular function belonging to \(\Gamma_{\psi(n)}\), except that it is not to go into itself when we apply the substitution \(W\). It can be expressed rationally, and indeed nonsymmetrically, in terms of \(J'\), \(J\): \NFolio{II}{188}\[z=R(J', J)=\frac{G_1(J', J)}{G_2(J', J)},\tag{1}\]
where on the right we take the rational function \(R\) to be split into two integral functions, one divided by the other. By familiar principles of the theory of algebraic functions, the two integral functions \(G_1\), \(G_2\) vanish simultaneously at every multiple point of the modular curve \(f(J', J)=0\). But we can always choose the \(G_1\), \(G_2\) so that they do not vanish simultaneously at any of a certain finite set of \emph{simple} points of the curve \(f(J', J)=0\). In particular, then, arrange for \(G_1\) and \(G_2\) not to vanish together at any of the points that come from the zeros of \(f(J, J)=0\) described above, whether we take those points on the modular curve or on the polygon \(F_\psi\), whose points are assigned uniquely to points of the curve. Let us also derive from (1) at once
\[z'(\omega)=z\left(\frac{-1}{n\omega}\right)=R(J, J'),\tag{2}\]
and turn to the singular \(\omega\) belonging to order \(n\) as distributed over the polygon \(F_\psi\). At all such \(\omega\) whose corresponding \(J\) are multiple roots of \(f(J, J)=0\), \(R(J', J)\) must take the form \(\frac{0}{0}\), so from (1) and (2) we can say nothing further yet about the corresponding values \(z\), \(z'\). At all such \(\omega\) whose singular moduli \(J\) are \emph{simple} roots of \(f(J, J)=0\), the two modular functions \(z(\omega)\) and \(z'(\omega)\) have one and the same value by (1) and (2), no matter how we choose \(z(\omega)\). Let \(\omega_0\) be a particular one of these last points. If \(\omega_0\) and \(W(\omega_0)\) are \emph{different} points on the closed surface \(F_\psi\), then clearly we can choose \(z(\omega)\) so that this function has different values at the two points. But that directly contradicts the result we just found, that we must always have \(z'(\omega_0)=z(W(\omega_0))=z(\omega_0)\), so the theorem follows: \emph{The singular \(\omega_0\) that belong to the simple roots of \(f(J, J)=0\), when transferred to the closed surface \(F_\psi\) as described, are fixed points of the transformation of the surface \(F_\psi\) into itself represented by \(W\).}

This argument is easy to reverse as well. If \(\omega_0\) is one of those fixed points, then \(W(\omega_0)\) is equivalent to \(\omega_0\) with respect to \(\Gamma_\psi\):
\[-\frac{1}{n\omega_0}=\frac{\alpha\omega_0+\beta}{n\gamma_0\omega_0+\delta}\cdot.\]
Thus the numerical value \(\omega_0\) can be calculated from the equation
\[n\alpha\cdot\omega_0^2+n(\beta+\gamma_0)\cdot\omega_0+\delta=0,\]
\NFolio{II}{189}and the corresponding values of \(\Delta\) and \(\varkappa\) are
\[\Delta=4n-n^2(\beta-\gamma_0)^2,\quad \varkappa=\pm n(\beta-\gamma_0).\]
If we again exclude the special cases \(n=2\), 3, the condition \(-2\sqrt{n}<\varkappa<2\sqrt{n}\) necessarily gives \(\beta=\gamma_0\) and hence \(\Delta=4n\). This proves the theorem: \emph{If \(n\equiv 0, 1, 2\Mod{4}\) (except in the special cases \(n=1\), \(2\)), the number of classes of primitive forms of determinant \(D=-4n\) equals the number of fixed points of the transformation \(W\) of the surface \(F_\psi\) into itself. If \(n\equiv 3, \Mod{4}\), where for brevity we leave out the case of \(n\) being three times a square, the number of those fixed points is the number of classes of primitive forms of determinant \(D=-4n\) plus the number of classes of primitive forms of determinant \(D=-n\).} This theorem clearly ties in as directly as possible with the result we found on \Go{en-f-II-171}{p. 171} for the positive determinant \(D=n\)\Fn{Now that two of the transformations \(W\), \(A\), \(WA\) of the surface \(F_\psi\) into itself have taken on an interesting number-theoretic meaning, we might be tempted to pursue similar considerations for the symmetric transformation \(A\) of \(F_\psi\) into itself. A natural geometric interpretation connects the elements fixed by this last transformation with the real branches of the modular curve \(f(J', J)=0\); for now, however, we must refrain from going further into the arithmetic meaning of these considerations.}.

Incidentally, in the simpler cases the number of fixed points of \(W\) on \(F_\psi\) can be given at once. Whenever the genus of our surface is \(p=0\), we have \emph{two} fixed points; applications of our theorem here are for
\[n=4, 5, 6, 7, 8, 9, 10, 13, 16, 18, 25.\tag{3}\]
In the cases \(p=1\) we always have \emph{four} fixed points\Fn{Indeed, by choosing the corresponding integral of the first kind appropriately, we can use it to write \(W\) in the transcendental form \(u'=-u\), so that the fixed points in the period parallelogram are the four: \(u=0\), \(\frac{\omega_1}{2}\), \(\frac{\omega_2}{2}\), \(\frac{\omega_1+\omega_2}{2}\).}; these cases include
\[n=11, 14, 15, 17, 19, 20, 21, 24, 32, 36, 49.\tag{4}\]

In closing, let us stress one more point: to calculate the singular moduli in question in practice, we of course always fall back on as simple a function of \(\Gamma_{\psi(n)}\) as possible. Let us call it \(z(\omega)\) again. Then \NFolio{II}{190}\[J=R'(z', z)=\frac{G_1'(z', z)}{G_2'(z', z)},\quad J'=R'(z, z')=\frac{G_1'(z, z')}{G_2'(z, z')},\tag{5}\]
and solving the equations
\[G_1'(z', z)G_2'(z, z')-G_1'(z, z')G_2'(z', z)=0,\tag{6}\]
\[f'(z', z)=0,\tag{7}\]
of which the latter is the algebraic relation between \(z'\) and \(z\), will in any case give all the desired systems of values \(z'\), \(z\). In general, to be sure, there will also be other solutions \(z'\), \(z\) that do not belong to our problem; but the details here must be settled by a separate investigation in each case.

\SecHead{\SecMark{2-4-5-s8}{§ 8. A historical account of the equation for the singular moduli belonging properly to the determinant -Δ. Complex multiplication of elliptic functions}}{§ 8.}{A historical account of the equation for the singular moduli belonging properly to the determinant \(-\Delta\). Complex multiplication of elliptic functions.}
Before illustrating what we have done in the preceding sections by examples, let us give a short account here of several other questions and investigations concerning the singular moduli. We can start from the fact that for \(n\equiv 0, 1, 2\Mod{4}\) the simple roots of \(f_n(J, J)=0\) come from the primitive forms of determinant \(D=-\Delta=-4n\), whose number of classes we can denote by \(\eta(\Delta)\). Now if \((P, Q, R)\) is a \emph{primitive} form of an arbitrary negative determinant \(-\Delta\), we will say that the corresponding singular modulus \(J\left(\frac{-Q+i\sqrt{\Delta}}{2P}\right)\) \emph{belongs “properly” to the determinant \(-\Delta\)}. So if we have a determinant \(-\Delta\) satisfying one of the conditions \(\Delta\equiv 0, 4, 8\Mod{16}\), the remark just made lets us separate out the product of the \emph{simple} linear factors of \(f_{\frac{\Delta}{4}}(J, J)\) by the usual rules. This gives an integral rational function \(g_\Delta'(J)\) of degree \(\eta(\Delta)\) which, set equal to zero, has exactly the \(\eta(\Delta)\) singular moduli belonging properly to the determinant \(-\Delta\) as its roots. Now from its form \((4PR-Q^2)\), the number \(\Delta\) is either divisible by 4 or \(\equiv -1, \Mod{4}\). In all these cases let us use \(g_\Delta'(J)\) in the same sense as just now in the cases \(\Delta\equiv 0,\penalty300  4,\penalty300  8,\penalty300  \Mod{16}\), \emph{namely that the equation \(g_\Delta'=0\) gives the singular moduli belonging properly to the determinant \(-\Delta\).} We can then use the following rules to find \(g_\Delta'(J)\) in the cases still to be dealt with:

\NFolio{II}{191}If \(\Delta\equiv 12, \Mod{16}\), separating out the simple linear factors of \(f_{\frac{\Delta}{4}}(J, J)\) first gives \(g_\Delta'(J)\cdot g_{\frac{\Delta}{4}}'(J)\); but the function \(f_{\frac{\Delta+4}{16}}(J, J)\) plainly contains \(g_{\frac{\Delta}{4}}'(J)\) and is relatively prime to \(g_\Delta'(J)\). So by separating out the common factor of those two functions we get \(g_\Delta'(J)\) and \(g_{\frac{\Delta}{4}}'(J)\) separately. --- If \(\Delta\equiv -1\Mod{4}\), we need only substitute \(\Delta'=4\Delta\) for the \(\Delta\) meant in the last few lines, and in that \(g_{\frac{\Delta'}{4}}'\) we find the \(g_\Delta'(J)\) we now seek. --- An exception to these last rules occurs only when \(\Delta\) is three times a perfect square: first, if \(\Delta\equiv 12, \Mod{16}\), then \(g_\Delta'(J)\) is directly the product of the simple linear factors of \(f_{\frac{\Delta}{4}}(J, J)\); but if \(\Delta\equiv -1, \Mod{4}\), then \(g_\Delta'(J)\) is plainly the product of the linear factors that occur \emph{three times} in \(f_\Delta(J, J)\).~---

To sum up, in every case the calculations leading to \(g_\Delta'(J)\) have been \emph{rational}, and so we conclude: \emph{The equation \(g_\Delta'(J)=0\) of degree \(\eta(\Delta)\) has rational numerical coefficients throughout.}

This ordering of the singular moduli by the numbers \(\Delta\) is probably the most natural one; and that is why it is the equation \(g_\Delta'(J)=0\) (or the corresponding equation for the modulus \(k^2\) of Jacobi's integral) that has long held so much interest for mathematicians. To appreciate this fully, let us briefly sketch the history of the interesting relation between the singular moduli and the \emph{multiplication of doubly periodic functions} on the one hand, and between the particular equation \(g_\Delta'(J)=0\) and the \emph{composition of quadratic forms} on the other.

If \(n\) is a rational integer, \(\wp(nu\,|\,\omega_1,\penalty300  \omega_2)\) as a function of \(u\) certainly has the periods \(\omega_1\), \(\omega_2\) and so is a rational function of \(\wp(u\,|\,\omega_1,\penalty300  \omega_2)\) and \(\wp'(u\,|\,\omega_1,\penalty300  \omega_2)\). Passing from \(\wp(u)\) to \(\wp(nu)\) is called \emph{multiplication} of \(\wp(u)\), and \(n\) is called the corresponding multiplier. This raises the question: besides the rational integers \(n\), are there perhaps other numbers \(\mu\) that can also act as multipliers in \Sp{the} sense that \(\wp(\mu u)\) is a rational function of \(\wp(u)\) and \(\wp'(u)\)? Clearly this will happen if and only if both \(\mu\omega_1\) and \(\mu\omega_2\) are integral combinations of \(\omega_1\), \(\omega_2\): \NFolio{II}{192}\[\mu\omega_1=a\omega_1+b\omega_2,\quad \mu\omega_2=c\omega_1+d\omega_2;\tag{1}\]
so we must discuss these equations under the assumption that \(a\), \(b\), \(c\), \(d\) are rational integers. If we write (1) in the form
\[\left\{\begin{aligned} &(a-\mu)\omega_1+b\omega_2=0, \\ &c\omega_1+(d-\mu)\omega_2=0, \end{aligned}\right.\tag{2}\]
it is clear first of all that when \(\omega_1\), \(\omega_2\) vary \emph{arbitrarily}, we must have \(b=c=0\), \(a=d=\mu\); so here we are back at the elementary case \(\mu=n\) just considered. But this does not rule out the possibility that other solutions of (2) occur for specified \(\omega\). We may even choose the four integers \(a\), \(b\), \(c\), \(d\) arbitrarily (they then form a determinant \((ad-bc)\), which we will again call \(n\)), and it will always be possible to give two particular values of \(\mu\) together with corresponding ratios \(\omega_1:\omega_2\) that satisfy (2). Clearly we must calculate \(\mu\) from
\[\begin{vmatrix} a-\mu, & b \\ c, & d-\mu \end{vmatrix}=0,\quad \mu^2-\mu(a+d)+n=0,\tag{3}\]
and using our previous notation \(a+d=\varkappa\), \(\Delta=4n-\varkappa^2\), and so on, we find for \(\mu\) the values
\[\mu=\frac{\varkappa\pm i\sqrt{\Delta}}{2},\tag{4}\]
while for the corresponding period ratio we find
\[\omega=\frac{a-d\pm i\sqrt{\Delta}}{2c}=\frac{-Q\pm i\sqrt{\Delta}}{2P}.\tag{5}\]
For \(\omega\) to lie in the upper half-plane, we must take \(\sqrt{\Delta}\) positive (assuming \(c\) positive):
\[\mu=\frac{\varkappa+i\sqrt{\Delta}}{2},\quad \omega=\frac{-Q+i\sqrt{\Delta}}{2P};\tag{6}\]
above all, we can see that \(n\) must be positive, while \(\varkappa\) satisfies the condition \(-2\sqrt{n}<\varkappa<2\sqrt{n}\). This brings us right back to what we did before, and we can state the theorem: \emph{Besides ordinary multiplication of doubly periodic functions, there is also what is called complex multiplication of these functions, whose multipliers \(\mu\) are complex numbers of the form \((6)\); but multiplication by a particular such \(\mu\) does not occur for an arbitrary value of the absolute invariant \(J\). Rather, it occurs only for the singular moduli \(J\left(\frac{-Q+i\sqrt{\Delta}}{2P}\right)\) corresponding to that particular \(\mu\).}

\NFolio{II}{193}Abel discovered the existence of complex multiplication\Fn{Cf. “\emph{Recherches sur les fonctions elliptiques}”\Qm{36} (§ 10), Crelle's Journal vols. 2 and 3 (1827, 28), or the new edition of the “\emph{Gesammelten Werke}” (Christiania 1881) p. 377.}\Qt{36}{“Investigations on elliptic functions”}, and what is especially admirable is that in the same paper (l. c. p. 426) Abel already states the most important arithmetic property of the singular moduli, \emph{namely that their numerical values can be calculated from rational numbers by extracting roots.} After Abel's discovery, Jacobi, Hermite, Eisenstein, and others repeatedly touched on the problem of complex multiplication and the associated singular moduli, but it was not until Mr. Kronecker that a complete theory of these moduli was worked out. Kronecker's results were published in a long series of short papers in the monthly reports of the Berlin Academy (from 1857 on). But since these are more in the nature of brief announcements than a full account of the theory, the need for such an account made itself felt more than once. Moreover, Kronecker's investigations, too, concerned the modulus \(k^2\) alone, so it seemed desirable to recast them using the absolute rational invariant \(J\) in place of \(k^2\). These needs have recently been met, at about the same time, by the work on this subject of Messrs. Pick\Fn{“\emph{Über die complexe Multiplication der elliptischen Functionen},” Math. Ann. vol. 25 (1885), and also ibid. vol. 26 (1886).} and Weber\Fn{“\emph{Zur Theorie der elliptischen Functionen},” Acta Math. vol. 6 (1885) and vol. 11 (1888).}, and a little later by Mr. Sylow's paper on the subject\Fn{“\emph{Sur la multiplication complexe des fonctions elliptiques},”\Qm{37} Liouville's Journal, 4\textsuperscript{th} series vol. 3 (1887); Sylow's investigations, however, are once again based on the modulus \(k^2\) alone.}\Qt{37}{“On the complex multiplication of elliptic functions”}.

Although these subjects are among the most beautiful that the interplay between modular functions and number theory has led to so far, we cannot possibly treat them exhaustively here; we would have to go too far into purely number-theoretic considerations. Besides, there is all the less call for it nowadays, since Mr. Weber, in his book “\emph{Elliptische Functionen und algebraische Zahlen},” which we have mentioned more than once, has drawn extensively on arithmetic and algebra to give an account of this side of our problem \NFolio{II}{194}that is accessible to all\Fn{Incidentally, the investigations of Mr. Weber l. c. by no means apply uniformly to level one, where he at once encountered considerable difficulties in calculating the singular moduli \(J\). But the means he brings in to overcome them is not the one we advocated above (namely, to replace the system of moduli \(J\), \(J'\) of the polygon \(F_\psi\) with the simplest conceivable system for that same polygon); instead, Mr. Weber often calculates the singular values of the roots of \(k\), \(k'\), and especially of the modulus \(\sqrt[12]{kk'}\) (starting from the modular equations for this quantity). Mr. Kiepert, incidentally, has quite recently taken up complex multiplication as it applies specifically to moduli of level one (Math. Ann. vol. 39). --- For us, of course, a \emph{systematic extension of the theorems in the text to higher levels} will be a goal; that will then have to encompass all those particular discussions of \(k^2\), \(\sqrt[12]{kk'}\), etc. A first step in this direction is taken in the next chapter's treatment of class number relations of higher level.}. Let it suffice, then, if we point out a few of the main results:

The \(\eta(\Delta)\) singular moduli belonging properly to the determinant \(-\Delta\) were the roots of an algebraic equation \(g_\Delta'(J)=0\) of degree \(\eta(\Delta)\), all of whose coefficients are rational numbers. \emph{This equation is irreducible in the domain of rationality of the rational numbers and remains irreducible when we take \(\sqrt{-\Delta}\), the square root of the corresponding determinant, as known.} But when we adjoin this square root, the equation \(g_\Delta'(J)=0\) acquires a Galois group that has long been known in number theory in an essentially different form. To make this clear, we must go a little further back.

In the \emph{composition of quadratic forms}, founded by Gauss, a simple algorithm produces a third binary quadratic form from two given ones by “composing those two”\Fn{\emph{Disquisitiones arithmeticae\Qm{38}}, Article 234, or Dirichlet-Dedekind, \emph{Zahlentheorie} (3\textsuperscript{rd} ed.) p. 387 ff. Notice, incidentally, that Gauss and Dirichlet use the quadratic forms in the shape \((a, b, c)\) and not in the shape \((P, Q, R)\) used in the text.}\Qt{38}{“Arithmetical investigations”}. By the rules of this operation, composing two primitive forms \((P, Q, R)\), \((P', Q', R')\) of determinant \(-\Delta\) gives another primitive form of the same determinant. And, what is particularly important, if we compose two \emph{arbitrary} forms from two \emph{specified} classes, we always get a form from a \emph{specified} third class. We can therefore speak of composition of the \(\eta(\Delta)\) classes: composing any two of them always produces a definite third, \NFolio{II}{195}and in particular we see that this third class is independent of the order in which we compose the first two. Clearly we are back at a long-familiar notion: \emph{Under composition the \(\eta(\Delta)\) classes form a group, which we will call for short “the composition group”; it is of order \(\eta(\Delta)\) and has the special property that any two of its operations commute with each other}\Fn{For small values of the determinant, by the way, the composition group is simply cyclic in structure; the smallest determinant for which the group is more complicated is \(\Delta=243\); cf. the table given in vol. II of Gauss's Werke p. 450 ff.}.

We can now readily turn the composition group into a permutation group of the roots of \(g_\Delta'(J)=0\). Put the \(\eta(\Delta)\) classes in an initial order, and then compose the elements of this list with each of the \(\eta(\Delta)\) classes in turn. This gives a total of \(\eta(\Delta)\) permutations of the initial list of \(\eta\) classes or, what comes to the same thing, of the \(\eta(\Delta)\) roots of \(g_\Delta'=0\). These permutations plainly form a group holohedrically isomorphic to the composition group, and its action is, as we can see, simply transitive.

It can now be proved that the Galois group of the equation \(g_\Delta'(J)=0\) must be contained in the group we have just found, once we take \(\sqrt{-\Delta}\) as known. But every proper subgroup of this group is necessarily intransitive, whereas \(g_\Delta'=0\) remains irreducible even after we adjoin \(\sqrt{-\Delta}\). The familiar theorems of algebra thus give us the result: \emph{The Galois group of the equation \(g_\Delta'=0\), after adjoining \(\sqrt{-\Delta}\), is identical with the composition group.} This also shows that the Galois group of \(g_\Delta'=0\) consists entirely of substitutions that commute with each other; so \(g_\Delta'(J)=0\) \emph{belongs to the class of equations called Abelian.} But these equations are known to be solvable by extracting roots, and so, given the nature of the coefficients of \(g_\Delta'=0\), we have the theorem: \emph{The roots of \(g_\Delta'=0\), that is, the singular moduli of determinant \(-\Delta\), can be calculated from rational numbers by extracting roots.} This gives us back Abel's fundamental theorem, which we will find confirmed in the examples that follow. --- Let these indications suffice for our purposes as an account of the theory of the equation \(g_\Delta'=0\) and its many connections.

\NFolio{II}{196}\SecHead{\SecMark{2-4-5-s9}{§ 9. The preceding results made explicit for n=5 and n=7}}{§ 9.}{The preceding results made explicit for \(n=5\) and \(n=7\).}
At the close of this chapter, let us illustrate what we have done throughout it by working out a couple of examples. Let us start, say, with the case \(n=5\); the quite simple cases \(n=2\), 3, 4, the first two of which we set aside several times in the preceding sections, can easily be dealt with directly on the model of the account we are about to give.

The transformation polygon \(F_{\psi(5)}=F_6\) is shown in \Go{en-fig-1-096}{Fig. 96} (I, \Go{en-f-I-635}{p. 635}), and the doubly divided polygon \(F_6\) can be found alongside in \Go{en-fig-2-005}{Fig. 5}. It seems convenient to denote the variable \(\omega'=W(\omega)\) once again by \(\omega\) itself, that is, to take as the \(\omega\)-tessellation of \Go{en-fig-2-005}{Figure 5} the one with the double triangles 1, \(S^{\pm 1}\), \(S^{\pm 2}\), \(T\). This makes no essential change, and it gives us the advantage that from now on we can always find the reduced forms merely by applying the operation \(S\).

\Figure{2-005}{Fig.~5.}
Our first question now concerns the forms of \emph{positive} determinant \(D=5\). In \Go{en-fig-2-005}{Fig. 5} we see first the circle that leads to the principal class: \NFolio{II}{197}\[x^2+y^2-5=0,\tag{1}\]
which meets the boundary of the polygon \(F_6\) on the left and right at the two points equivalent to \(\omega=i\), namely \((\pm 2+i)\). There a second circular arc joins it at right angles, appearing in two pieces on the right and left sides of the figure. A short calculation gives the equation of the arc on the right:
\[x^2+y^2-5x+5=0.\tag{2}\]
The circular arcs we have named so far fit together into a closed system; no further arcs enter our figure, as follows from the rules of \Go{en-2-4-5-s3}{§ 3} (\Go{en-f-II-173}{p. 173}), since the polygon \(F_6\) is of genus \(p=0\).

So for the positive determinant \(D=5\) there are \emph{two} classes of (primitive) forms in all. One class contains \emph{ten} reduced forms, including four principal reduced forms; the other contains \emph{four} reduced forms, all principal reduced forms. Both classes are ambiguous and are their own inverses. By carrying the individual pieces of the circles back into the initial triangle by means of \(S^{\pm 1}\), we calculate as half the period of forms of the principal class
\[\begin{gathered} (1, 2, -1),\quad (1, 1, -4),\quad (1, 0, -5) \\ (1, -1, -4),\quad (1, -2, -1),\end{gathered}\]
and for the other class, correspondingly,
\[(2, -1, -2),\quad (2, 1, -2);\]
in the first we have primitive forms of the \emph{first} kind, and in the second primitive forms of the \emph{second} kind.

To deal with the corresponding forms of \emph{negative} determinant, we first find the intersections of the two circles (1), (2) with the circular arcs of \Go{en-fig-2-005}{Figure 5}. Carried back into the initial triangle, they give the following six points:
\[\begin{gathered} \omega_0=i\sqrt{5},\quad \omega_1=\frac{-1+i\sqrt{19}}{2},\quad \omega_2=2i,\quad \omega_3=\frac{-1+i\sqrt{11}}{2}, \\ \omega_4=i,\quad \omega_5=\frac{-1+i\sqrt{5}}{2}\cdot.\end{gathered}\tag{3}\]
These are the representing points for all the reduced ambiguous forms of determinants \(-20\), \(-19\), \(-16\), \(-11\), \(-4\). For \(\Delta=20\), only \(\omega_0\) and \(\omega_5\) can come into consideration, and they plainly give the forms
\[(1, 0, 5),\quad (2, 2, 3).\tag{4}\]
\NFolio{II}{198}For \(\Delta=19\), only the point \(\omega_1\) gives a form, namely
\[(1, 1, 5).\tag{5}\]
Then for \(\Delta=16\) we have the points \(\omega_2\), \(\omega_4\), for \(\Delta=11\) the point \(\omega_3\), and finally for \(\Delta=4\) only \(\omega_4\); the corresponding forms are
\[\left\{\begin{aligned} &(1, 0, 4),\quad (2, 0, 2), \\ &(1, 1, 3), \\ &(1, 0, 1). \end{aligned}\right.\tag{6}\]

If the determinants in question had only ambiguous forms, the numbers \(\mathsf{H}(20-\varkappa^2)\) would take the values
\[\begin{gathered} \mathsf{H}(20)=2,\quad \mathsf{H}(19)=1,\quad \mathsf{H}(16)=1+\frac{1}{2}, \\ \mathsf{H}(11)=1,\quad \mathsf{H}(4)=\frac{1}{2}. \end{gathered}\tag{7}\]
We would then have \(\sum\mathsf{H}(20-\varkappa^2)=10\) for the left-hand side of the class number relation of order five. But in fact \(\Phi(5)+\Psi(5)=10\) as well, so we have already characterized all the classes of forms of the negative determinants in question.

Finally we calculate the \emph{singular moduli} belonging to the classes (4), (5), (6). Of course it is enough here to calculate the singular values of the Hauptmodul \(\tau(\omega)\)\Fn{The Hauptmodul \(\tau(\omega)\) meant here is, of course, the one belonging to the polygon of the triangles 1, \(T\), \(S^{\pm 1}\), \(S^{\pm 2}\).}, from which we can find the corresponding singular \(J\) by formula (11) \Go{en-f-II-61}{p. 61}. If we write for short
\[\Psi(\tau)=(\tau^2+22\tau+125)(\tau^2+4\tau-1)^2,\]
then according to the formula just cited we have
\[12^3J=\frac{\Psi(\tau)}{\tau},\quad 12^3J'=\frac{\tau}{125}\Psi\left(\frac{125}{\tau}\right).\]
The values of \(\tau\) in question are thus the roots of
\[125\Psi(\tau)-\tau^2\Psi\left(\frac{125}{\tau}\right)=0.\tag{8}\]
The factor \((\tau^2+22\tau+125)\) separates off here, and setting it equal to zero gives the two values \(\tau=-11\pm 2i\); these clearly occur at the two points \(\omega=\pm 2+i\) of the polygon \(F_6\). What remains of (8) is
\[(\tau^2+4\tau-1)^2=\left(\frac{5^6}{\tau^2}+\frac{4\cdot 5^3}{\tau}-1\right)^2.\]
\NFolio{II}{199}By making the substitution \(\tau=5\sqrt{5}z\), we now split this equation into the following two:
\[\begin{gathered} 5\sqrt{5}\left(z^2-\frac{1}{z^2}\right)+4\left(z-\frac{1}{z}\right)=0, \\ 125\left(z^2+\frac{1}{z^2}\right)+20\sqrt{5}\left(z+\frac{1}{z}\right)-2=0, \end{gathered}\]
which give us the other eight values of \(\tau\) at once. To see how these values of \(\tau\) are distributed among the crossings of the circles in \Go{en-fig-2-005}{Fig. 5}, notice that in the polygon \(F_6\) bent together into the \(\tau\)-plane, the two circles (1) and (2) give the circle \(\xi^2+\eta^2=125\). So that is the circle on which we must look for all the points \(\tau\) in question. From the numerical values of these \(\tau\) we can immediately see their order around the circle and hence their order on the circular arcs in the \(\omega\) half-plane. Let us put the result straight into the following table:
\[\left\{\begin{aligned} &\tau(i\sqrt{5})=5\sqrt{5}, & &\tau\left(\frac{5+i\sqrt{5}}{2}\right)=-5\sqrt{5}, \\ &\tau(\pm 1+2i)=-2\mp 11i, & &\tau(\pm 2+i)=-11\mp 2i, \\ &\tau\left(\frac{\pm 1+i\sqrt{19}}{2}\right)=7\mp 2i\sqrt{19}, & &\tau\left(\frac{\pm 3+i\sqrt{11}}{2}\right)=-9\mp 2i\sqrt{11}. \end{aligned}\right.\tag{9}\]

For \(n=7\) we take equations (12) \Go{en-f-II-61}{p. 61} as our starting point, and here again, instead of the usual shape of the polygon \(F_8\) (cf. \Go{en-fig-1-104}{Fig. 104}, I, \Go{en-f-I-742}{p. 742}), we use the one that comes from applying the modular substitution \(T\). Rather than explicitly bringing in the doubly divided figure, we argue as follows. Since \(n=7\) likewise belongs to genus \(p=0\), Smith's curve in the plane of the Hauptmodul \(\tau\) is again a circle, which in this case we calculate (by (12) \Go{en-f-II-61}{p. 61}) to be \(\xi^2+\eta^2=49\). Since, moreover, \((-1)\) is a quadratic non-residue modulo 7, this circle gives just one class of forms of positive determinant (not its own inverse), or two if we choose to count the inverse class separately; as the principal class of determinant \(D=7\), it will be ambiguous. The polygon \(F_8\) has two points equivalent to \(\omega=\varrho\) at which only two elementary triangles are joined. So this is where the circle belonging to the principal form \((1, 0, -7)\) reaches the boundary of \(F_8\), and two further circular arcs join it, one on either side, at an angle of \(\frac{\pi}{3}\), given by the equations
\[2(x^2+y^2)\pm 14x+21=0.\tag{10}\]
Together these circular arcs give a period of seven reduced forms for the only \NFolio{II}{200}class there is. We find them to be
\[(1, 0, -7),\quad (1, \pm 1, -6),\quad (1, \pm 2, -3),\quad (2, \pm 1, -3).\tag{11}\]

The circular arcs just described intersect the symmetry circles of the tessellation of \(F_8\) at the following fourteen points:
\[\left\{\begin{aligned} &\omega_0=i\sqrt{7},\quad \omega_\infty=\frac{7+i\sqrt{7}}{2},\quad \omega_{\pm 1}=\frac{\pm 1+3i\sqrt{3}}{2}, \\ &\omega_{\pm 2}=\pm 1+i\sqrt{6},\quad \omega_{\pm 3}=\frac{\pm 3+i\sqrt{19}}{2},\quad \omega_{\pm 4}=\pm 2+i\sqrt{3}, \\ &\omega_{\pm 5}=\frac{\pm 5+i\sqrt{3}}{2},\quad \omega_{\pm 6}=\frac{\pm 6+i\sqrt{6}}{2}\cdot.\end{aligned}\right.\tag{12}\]
From these numerical values we find the following reduced ambiguous forms for the negative determinants \(-\Delta=-28+\varkappa^2\):
\[\left\{\begin{aligned} &\Delta=28;\quad \omega_0, \omega_\infty;\quad (1, 0, 7),\quad (2, 2, 4), \\ &\Delta=27;\quad \omega_1, \omega_5;\quad (1, 1, 7),\quad (3, 3, 3), \\ &\Delta=24;\quad \omega_2, \omega_6;\quad (1, 0, 6),\quad (2, 0, 3), \\ &\Delta=12;\quad \omega_4, \omega_5;\quad (1, 0, 3),\quad (2, 2, 2), \\ &\Delta=19;\quad \omega_3;\quad (1, 1, 5);\quad \Delta=3;\quad \omega_5;\quad (1, 1, 1). \end{aligned}\right.\tag{13}\]
Here too there are only ambiguous classes, and from (13) we read off
\[\begin{gathered} \mathsf{H}(28)=2,\quad \mathsf{H}(27)=1+\frac{1}{3};\quad \mathsf{H}(24)=2,\quad \mathsf{H}(19)=1, \\ \mathsf{H}(12)=1+\frac{1}{3},\quad \mathsf{H}(3)=\frac{1}{3}; \end{gathered}\tag{14}\]
in fact, this gives 14 for the left-hand side of the class number relation of order seven, which is also the value of the right-hand side.

The singular moduli belonging to the arguments (12) are calculated in exactly the same way as before for \(n=5\). Taking into account the conformal map of the polygon \(F_8\) onto the \(\tau\)-plane, we find:
\[\left\{\begin{aligned} &\tau(\omega_0)=7,\quad \tau(\omega_\infty)=-7,\quad \tau(\omega_{\pm 1})=\frac{11\mp 5i\sqrt{3}}{2}, \\ &\tau(\omega_{\pm 2})=\frac{-5+6\sqrt{2}\mp i\sqrt{3}(5+2\sqrt{2})}{2},\quad \tau(\omega_{\pm 3})=\frac{-5\mp 3i\sqrt{19}}{2}, \\ &\tau(\omega_{\pm 4})=\frac{-11\mp 5i\sqrt{3}}{2},\quad \tau(\omega_{\pm 5})=\frac{-13\mp 3i\sqrt{3}}{2}, \\ &\tau(\omega_{\pm 6})=\frac{-5-6\sqrt{2}\mp i\sqrt{3}(5-2\sqrt{2})}{2}\cdot.\text{ ---}\end{aligned}\right.\tag{15}\]

\NFolio{II}{201}Here, as in (9), we find our earlier statements about the arithmetic nature of the singular moduli confirmed.~---

Incidentally, if we were to continue these individual investigations, which we break off here, we would have no particular difficulty with the next values of \(n\) either. It should be especially easy to settle the case \(n=6\) using \Go{en-fig-2-001}{Fig. 1} \Go{en-f-II-42}{p. 42} and the relevant discussion on \Go{en-f-II-61}{p. 61}; but we leave the work to the reader.

\clearpage
\UnitStart{2-4-6}{3}{IV, 6. Application of the icosahedral modular equations to the theory of integral binary quadratic forms}{4}
\NFolio{II}{202}\ChapNo{Chapter 6.}\ChapTitle{Application of the icosahedral modular equations to the theory of integral binary quadratic forms.}
Just as we connected the modular equations between \(J\) and \(J'\) with the theory of binary quadratic forms above, we can now do the same with any modular equations of higher level. In particular, we can try to derive from them \emph{class number relations} like the relation of level one found in the preceding chapter. A few historical remarks on this last subject are now in order. We have already mentioned that Mr. Kronecker based his investigations on Jacobi’s modular equations. Besides the relation we called the relation of level one, he found seven further class number relations in all, built on the same plan: on the left a sum of class numbers, and on the right an aggregate of sums of divisors\Fn{Cf. the first detailed communication in Crelle’s Journ. vol. 57 (1860), and the Berliner Monatsberichte for 1857, 1862, and 1875. The first communications give only results, without proofs; how to give the proofs was apparently first worked out by Stephen Smith in part VI of his “\emph{Report on the theory of Numbers}” in vol. 35 of the Reports of the British Association (1865).}. At first, attempts to find still more class number relations by a similar approach came to nothing\Fn{In setting \(J'=J\) in \(f(J', J)=0\), we are forming, so to speak, the resultant of the modular equation \(f=0\) (which corresponds to degree of transformation \(n\)) and the equation \(J-J'=0\) belonging to transformation of order one. In the same way one can consider the resultant of two modular equations \(f=0\), \(f'=0\) belonging to any degrees of transformation \(n\), \(n'\); one can also investigate the discriminant of the equation \(f=0\). The latter was done in particular by Hermite (for Jacobi’s modular equations) (Comptes Rendus. vol. 49, 1859: \emph{Sur la Théorie des équations modulaires\Qm{39}}). But in 1875 Mr. Kronecker showed in the Berliner Monatsberichte (l. c.) that the relation Hermite had found was in fact a linear combination of his eight fundamental relations.}\Qt{39}{“On the theory of modular equations”}, and it was natural to \NFolio{II}{203}think that Mr. Kronecker’s eight equations had, for the time being, exhausted the ground open to this approach\Fn{Cf. the arithmetical considerations Mr. Kronecker sets out in his 1884 paper “\emph{Über bilineare Formen mit vier Variabelen}” (Abhandlungen der Berliner Akademie).}. The general theory of elliptic modular functions, as we present it here, and the knowledge it gives us of numerous new forms of modular equations of higher level have considerably broadened this view. It is to Mr. Gierster’s great credit that he broke new ground here. In a first communication in the Göttinger Nachrichten for 1879\Fn{\emph{Über Relationen zwischen Classenzahlen binärer quadratischer Formen von negativer Determinante} (later reprinted in vol. 17 of Math. Annalen p. 71--73).}, he treats \emph{the modular equations of the regular solids} from the points of view that concern us here. Along with the class number relation of level one (which appears explicitly as such here for the first time), he finds a series of relations at each of levels two, three, four, and five, all of which appear to stand on exactly the same footing arithmetically. Soon afterward Mr. Gierster extended his investigations to arbitrary modular equations of prime level and also to modular correspondences\Fn{Cf. the communication to the Munich Academy of Feb. 1880 (reprinted in Math. Annalen 17), and the more detailed papers in vols. 21 and 22 of Math. Annalen (1882, 83), all published under the same title (\emph{Über Relationen zwischen Classenzahlen etc.}).}. With the latter, however, a complication arose. It was not hard to write down, in general, the sums of class numbers that appear on the left in the corresponding class number relations; what was lacking was a way to define the number-theoretic functions that appear on the right. This is connected with the difficulty of giving a general algebraic representation of modular correspondences, a difficulty we have already pointed out and whose resolution by Mr. Hurwitz will occupy us at length below, in the sixth part. It was Mr. Hurwitz, then, who, as we shall explain later, first overcame this arithmetical difficulty in principle, opening up the prospect of an infinite series of class number relations, though their right-hand sides contain number-theoretic functions of increasing complexity\Fn{Cf. the communication in the Göttinger Nachrichten of Nov. 1883 “\emph{Zur Theorie der Modulargleichungen},” the paper “\emph{Über Relationen zwischen Classenzahlen binärer quadratischer Formen von negativer Determinante}” in vol. 25 of Math. Ann. (1884), and finally the article “\emph{Über die Classenzahlrelationen und Modularcorrespondenzen primzahliger Stufe}” in the Sitzungsberichte der Sächsischen Ges. d. W. for 1885.}. As early as 1875, \NFolio{II}{204}Mr. Kronecker had found a special result of this kind by another route\Fn{In the Berliner Monatsberichte.}, with a sum of complex divisors of the form \(a+bi\) on the right; it now falls under level sixteen. We also find confirmation of a formula Mr. Gierster had arrived at by induction for \(n=7\), 11\Fn{In the paper already cited in vol. 22 of Math. Annalen.}, which involves complex divisors of the form \(a+b\sqrt{-7}\) and \(a+b\sqrt{-11}\), respectively. --- We shall cite further work on this subject below.

Of the extensive investigations just touched on, only those that concern modular equations proper can of course occupy us here. And among these, for brevity, we shall pick out just one case of particular interest to us, \emph{the modular equations of the icosahedron.} In our algebraic study of these equations above, we confined ourselves to the case in which the degree of the transformation is relatively prime to 5. We shall keep the same restriction here, although Mr. Gierster has already dealt with degrees of transformation divisible by 5 as well. We shall say something about his results for that case at the end of the chapter. First, though, we transfer the theory of Smith’s curve to the case of the icosahedral modular equations.

\SecHead{\SecMark{2-4-6-s1}{§ 1. Connection of the modular equations of level five with binary quadratic forms of positive determinant}}{§ 1.}{Connection of the modular equations of level five with binary quadratic forms of positive determinant.}
When we map the complex \(J\)-plane conformally by the algebraic function \(\zeta\) of degree sixty onto the icosahedrally divided sphere of the variable \(\zeta\), the curve \(h(X, Y)=0\) in the \(J\)-plane (\Go{en-f-II-166}{p. 166}), to begin with it again here, is carried over into an algebraic curve on the \(\zeta\)-sphere. The former curve was related to the modular curve by a collineation (if we take its imaginary part into account), and under the passage just described, the modular equation of level one for proper transformation of order \(n\)\Fn{We assume at once that \(n\) is relatively prime to 5. Nothing would prevent us from treating \(n\) divisible by 5 along the same lines, except that the treatment would be less uniform than in the text. We return below to Mr. Gierster’s results for this case.} splits into \NFolio{II}{205}60 irreducible equations of level five \(f_0(\zeta',\penalty300  \zeta)=0,\penalty300  \ldots,\penalty300  f_{59}(\zeta',\penalty300  \zeta)=0\), all of which arise from one of them by leaving \(\zeta\) unchanged and applying the icosahedral substitutions to \(\zeta'\). Accordingly, the algebraic curve found on the \(\zeta\)-sphere must become reducible: it splits into the sixty irreducible curves:
\[f_0(\xi-i\eta,\quad \xi+i\eta)=0, \ldots,\quad f_{59}(\xi-i\eta,\quad \xi+i\eta)=0.\tag{1}\]

Of these curves, only the real branches matter for forms of positive determinant \(D=n\), and we can easily identify them on the icosahedron (\Go{en-fig-1-030}{Fig. 30}, I, \Go{en-f-I-105}{p. 105}). Indeed, we need only map the circular segments of the primitive forms of determinant \(D=n\) that lie in the initial triangle of the modular tessellation onto all sixty double triangles of the icosahedron. There they join into continuously curving branches that make up the real parts of the curve (1).

Not every curve (1) has real branches. Rather, the condition that suggests itself at once is that the left-hand side of the corresponding modular equation \(f_i(\zeta, \zeta')=0\) must be symmetric in \(\zeta'\), \(\zeta\). As we found earlier, this holds for fifteen of the sixty modular equations when \(n\equiv\pm 1\Mod{5}\), but for only ten when \(n\equiv\pm 2\) (cf. \Go{en-f-II-123}{p. 123} ff.). This does in fact agree with the arithmetical count that we shall now carry out for the separate cases \(n\equiv\pm 1\), \(\pm 2\).

For a given proper transformation of order \(n\) to contribute at all to a real part of a curve (1), its first coefficient must agree with its fourth. Now the sixty schemes of transformation of order \(n\) belonging to equations (1) are:
\[R^{(i)}=\begin{pmatrix} n\alpha_i, & n\beta_i \\ \gamma_i, & \delta_i \end{pmatrix},\quad \alpha_i\delta_i-\beta_i\gamma_i\equiv 1, \Mod{5}.\tag{2}\]
For \(n\equiv 1\) we have in (2) the sixty substitutions incongruent modulo 5, and among them, as we know, there are fifteen with \(\alpha_i\equiv\delta_i\), which correspond one-to-one to the fifteen symmetry circles of the icosahedral tessellation. For \(n\equiv -1\) the \(R^{(i)}\) with \(\alpha_i+\delta_i\equiv 0\) come into play. These are the fifteen rotations about the midpoints of the edges of the icosahedron, and they in turn are matched one-to-one with the fifteen symmetry circles by pairing the substitutions
\[\begin{pmatrix} \alpha_i, & \beta_i \\ \gamma_i, & -\alpha_i \end{pmatrix}\text{ and }\begin{pmatrix} 2\alpha_i, & -2\beta_i \\ 2\gamma_i, & 2\alpha_i \end{pmatrix}\tag{3}\]
\NFolio{II}{206}in the familiar way. For \(n\equiv\pm 2\) the operations with \(\pm 2\alpha_i\equiv\delta_i\) come into play, and in both cases one easily finds that there are ten. They have, however, no relation to the icosahedral tessellation that one can readily picture\Fn{In “Ikos.” ch. II, 2, both cases \(n\equiv\pm 1\), \(\pm 2\) do, however, receive a geometric interpretation in space. To give some further idea of what happens in the case \(n\equiv\pm 2\) left out of the text, the five quantities \(z_0,\penalty300  z_1,\penalty300  \ldots,\penalty300  z_4\) given in (7) \Go{en-f-II-140}{p. 140} are taken as pentahedral coordinates in ordinary space \(R_3\). This is possible because the sum of the \(z_\nu\) is identically zero. An argument that we cannot give in more detail here then shows that the ten cases characterized in the text for \(n\equiv\pm 2\) correspond to \emph{the ten edges of the coordinate pentahedron}.}.

These results apply directly when we now examine the primitive forms of a positive determinant \(D=n\) not divisible by 5 for equivalence with respect to the principal congruence group of level five \(\Gamma_{60}\). For two relatively equivalent forms \((a, b, c)\), \((a', b', c')\) we always have \(a'\equiv a\), \(b'\equiv b\), \(c'\equiv c\Mod{5}\), so we can speak not only of forms congruent modulo 5 but also of congruent classes of forms. If for each \(n\) we put all congruent classes into one division, there are plainly ten or fifteen distinct divisions, according as \(n\) is a quadratic non-residue or residue modulo 5.

In the latter case, of course, we can bring out the connection with the 15 circles of the icosahedron once more. The circles of the modular tessellation, reduced mod. 5, give fifteen types:
\[\gamma(x^2+y^2)-2\alpha x+\beta=0,\]
and the representing semicircles of the forms \((a, b, c)\), reduced mod. 5, come down to just these same types: directly for \(n\equiv 1\), whereas for \(n\equiv -1\) we must first multiply the coefficients of the last equation by 2.

Let us add the following discussion, say for \(n\equiv 1\). If we single out the real \(\zeta\)-axis, which runs horizontally through the middle in \Go{en-fig-1-030}{Fig. 30} (I, \Go{en-f-I-105}{p. 105}), from the other symmetry circles, this breaks the symmetry of the arrangement and gives four systems containing 1, 2, 4, and 8 circles, respectively. The first system consists of the real \(\zeta\)-axis alone, and to it belongs the division of forms for which \(a\equiv c\equiv 0\). Next we find in \Go{en-fig-1-030}{Fig. 30} two circles that cross the real \(\zeta\)-axis at right angles, and to them belong the two divisions of forms with \(b\equiv 0\). Then come four circles that cross the real axis at angles \(\pm\frac{\pi}{3}\), \NFolio{II}{207}and with them four divisions of forms with \(\left(\frac{b}{5}\right)=-1\). Last come eight circles that intersect the real axis at angles \(\pm\frac{\pi}{5}\), \(\pm\frac{2\pi}{5}\) and correspond to the eight divisions of forms with \(\left(\frac{b}{5}\right)=+1\). The reason for pointing this out is that later, for \(n\equiv 1\) (and also for \(n\equiv -1\)), we shall meet four distinct class number relations of level five in all, which run exactly parallel to these four systems of circles on the icosahedron\Fn{An entirely analogous argument applies for \(n\equiv\pm 2\) in the space \(R_3\) of the coordinate pentahedron of the \(z_\nu\) mentioned in the preceding note. With respect to any one of its ten edges, the edges of the pentahedron split into \emph{three} divisions. The first consists of the singled-out edge alone; next come the six edges that meet it; and finally there remain three edges for the third division that do not meet the first edge. Correspondingly, we shall later find \emph{three} distinct class number relations for the cases \(n\equiv\pm 2\Mod{5}\) in question.}.

For each \(n\) we now assign to each division of forms one of the 10 or 15 curves \(f_k(\xi-i\eta, \xi+i\eta)=0\), and sort the forms in the division into classes according as they are relatively equivalent or not. We then have at once the theorem: \emph{Each division contains as many classes of forms of positive determinant \(D=n\) as the corresponding curve \(f_k(\xi-i\eta, \xi+i\eta)=0\) has real branches.} Here, of course, only one of two mutually inverse classes is counted. There are no classes that are their own inverses, since there are no elliptic substitutions of period two in \(\Gamma_{60}\). It would, moreover, be no trouble to develop a theory of reduced forms and periods of forms starting from the polygon \(F_{60}\) in the \(\omega\) half-plane.

We see that the theorems developed at level one for positive determinants carry over without difficulty in this way. In carrying them over, however, we reach important results only with forms of negative determinant.

\SecHead{\SecMark{2-4-6-s2}{§ 2. Transition to the class number relations of level five and the setup for calculating them}}{§ 2.}{Transition to the class number relations of level five and the setup for calculating them.}
As we remarked in the introduction to this chapter, the most important application of the modular equations of level five is to establish the class number relations of level five. What we are to understand by these relations is almost immediately clear from \NFolio{II}{208}\Go{en-2-4-6-s6}{§ 6} of the preceding chapter (\Go{en-f-II-182}{p. 182}). There we considered the function of level one
\[H(\omega)=\sideset{}{'}\prod\left\{J(\omega)-J\left(\frac{A\omega+B}{D}\right)\right\}\tag{1}\]
and, by comparing its zeros and points of discontinuity in the initial triangle, found the equation:
\[\sum_{\varkappa=0, \pm 1, \ldots}\mathsf{H}(4n-\varkappa^2)=\Phi(n)+\Psi(n),\quad -2\sqrt{n}\leqq\varkappa\leqq 2\sqrt{n},\tag{2}\]
that is, \emph{the class number relation of level one.} Continuing, as just now, to assume that \(n\) is relatively prime to 5, we take the modular equation of level one for \emph{extended} transformation of order \(n\), \(f(J', J)=0\), and substitute for \(J'\) and \(J\) their rational expressions in \(\zeta'\) and \(\zeta\). The equation then splits into sixty new equations
\[f_0(\zeta', \zeta)=0, \ldots, f_{59}(\zeta', \zeta)=0,\]
whose left-hand sides we again take to be written as \emph{polynomial} functions of \(\zeta'\), \(\zeta\). Now \(\prod_k f_k(\zeta', \zeta)\) is not simply identical to \(f(J', J)\), but it is not hard to give the relation between them explicitly. Indeed, if we apply the 60 icosahedral substitutions to \(\zeta'\) in \(f_0(\zeta', \zeta)\) and multiply the sixty expressions thus formed, we plainly get the quotient of
\[\prod_k f_k(\zeta', \zeta)\text{ and }\{\zeta'(\zeta'^{10}+11\zeta'^5-1)\}^{5\Phi};\]
and this quotient depends on \(\zeta'\) only in such a way that it is already rational in \(J'\). Carrying this argument a little further, we find:
\[f(J', J)=\frac{c\cdot\prod_k f_k(\zeta', \zeta)}{\{\zeta'(\zeta'^{10}+11\zeta'^5-1)\cdot\zeta(\zeta^{10}+11\zeta^5-1)\}^{5\Phi}},\tag{3}\]
from which, on setting \(\zeta\) and \(\zeta'\) equal, we get the relation:
\[c\cdot\prod_k f_k(\zeta, \zeta)=\{\zeta(\zeta^{10}+11\zeta^5-1)\}^{10\Phi}\cdot f(J, J).\tag{4}\]
Instead of examining \(f(J, J)\) on the polygon \(F_{60}\) for where it vanishes and becomes infinite, we can equally well examine the right-hand side of (4) for the same purpose. In either case, by the familiar argument, we get relation (2), only multiplied by 60. But now we can count on \(F_{60}\), separately for each factor \(f_k(\zeta, \zeta)\) on the left of (4), the number of zeros and, on the other hand, the number of points of discontinuity. Equating the two counts gives sixty relations in all, \NFolio{II}{209}whose sum, by what we have just said, must give (2). \emph{The relations that arise in this way are what we call the class number relations of level five.}

There is no need for all sixty relations to be distinct, but notice that they cannot all be identical. In each relation the number \(\varkappa^2=(a+d)^2\) that occurs in the arguments of \(\mathsf{H}\), when reduced modulo 5, leaves a remainder fixed by the scheme of \(f_k(\zeta, \zeta)\). We must therefore always expect at least three relations, corresponding to the values \(\varkappa^2\equiv 0\), 1, 4. Let us add at once that for \(\left(\frac{n}{5}\right)=-1\) we shall indeed get only three relations, whereas for \(\left(\frac{n}{5}\right)=+1\) we shall get four. Here, when \(\varkappa^2\equiv 4n\), the forms \((P, Q, R)\) with divisor 5 that enter in this case give rise to a separate relation\Fn{Cf. the remarks in the preceding section, where the number of distinct class number relations was put in a geometric setting.}. The distinct relations for each order \(n\), multiplied by suitable factors and added together, then of course give the class number relation of level one. \emph{What characterizes the class number relations of level five, then, is that they split \((2)\) into a series of equations by grouping together the \(\mathsf{H}(\Delta)\) with congruent \(\Delta\) modulo \(5\).}

Since we are led to analogous results at all the other levels, we see that each level \(m\) has its own characteristic way of splitting the relation of level one given by (2) into a series of class number relations of level \(m\). We are by no means claiming that the relations of one level cannot be derived from those of other levels by intermediate arguments that go deeper into the nature of the numbers of classes. But one sees that it is inconceivable that simple linear combinations or multiplications of the class number relations of a single level \(m\) should give the corresponding relations of any level \(m'\) that is not a divisor of \(m\).

We set up the class number relations of level five as follows. Any one of the modular functions of level five \(f_k(\zeta, \zeta)\) can in any case become infinite only at the cusps of the polygon \(F_{60}\). Apart from these, or, as we shall say for short, \emph{“in the interior” of the polygon \(F_{60}\)}, \NFolio{II}{210}only zeros of \(f_k(\zeta, \zeta)\) need concern us: \emph{Our first task is to use an arithmetical argument to express the number of these zeros as a sum of class numbers.} We reason from equation (4) as follows. In the preceding chapter (\Go{en-f-II-181}{p. 181}) all the zeros of \(f(J, J)\), counted with multiplicity, were given by the systems \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\). The systems with reduced forms \((P, P, P)\) gave the same zero in threes, those with reduced forms \((P, 0, P)\) in pairs, while otherwise \emph{one} zero always came from only \emph{one} system \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\). In passing to \(F_{60}\) we must multiply the number of these zeros \(\omega_0\) by sixty, to match the 60 double triangles of \(F_{60}\). Accordingly, in place of the one equation
\[\omega_0=\frac{\frac{-Q+\varkappa}{2}\cdot\omega_0-R}{P\omega_0+\frac{Q+\varkappa}{2}}\]
we have the whole system of sixty equations:
\[\omega_0=V_i^{-1}\left(\frac{\frac{-Q+\varkappa}{2}\cdot V_i(\omega_0)-R}{P\cdot V_i(\omega_0)+\frac{Q+\varkappa}{2}}\right),\tag{5}\]
where \(V_i\) must run through a system of modular substitutions incongruent modulo 5. But now we must ask \emph{how to distribute all the zeros on the left-hand side of \((4)\) arising from the setup \((5)\) among the \(60\) factors \(f_k\).} To this end, notice that a particular factor \(f_k\) has a certain scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) attached to it. Now (5) gives a zero of this particular factor \(f_k(\zeta, \zeta)\) if and only if the transformation of order \(n\) on the right of (5) belongs to that very scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\), that is, if the congruence holds:
\[V_i^{-1}\begin{pmatrix} \frac{-Q+\varkappa}{2}, & -R \\ P, & \frac{Q+\varkappa}{2} \end{pmatrix}V_i\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}, \Mod{5}.\tag{6}\]
So we have the rule: \emph{Each system \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) gives the factor \(f_k(\zeta, \zeta)\) of scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) exactly as many simple (or \(\frac{1}{2}\)-fold or \(\frac{1}{3}\)-fold) zeros as there are substitutions \(V_i\) incongruent modulo \(5\) that satisfy \((6)\).} --- Since the sixty double triangles of \(F_{60}\) stand on an equal footing, \NFolio{II}{211}we need not, incidentally, take \((P, Q, R)\) reduced here at all. We may instead represent the class in question by any other form whose representing point lies in any double triangle of the polygon \(F_{60}\) other than 1. We shall make use of this on occasion. The cases of (6) in which there is a transformation of order \emph{one} call for special consideration; we shall deal with them below. This completes the setup for investigating the zeros of the factors \(f_k\) in the “interior” of the polygon.~---

We investigate the \(f_k(\zeta, \zeta)\) \emph{at the twelve inequivalent cusps} of \(F_{60}\) by \emph{function-theoretic} arguments, and to carry these through we must first put the \(f_k(\zeta, \zeta)\) in a suitable form. Following (2) \Go{en-f-II-183}{p. 183}, we can write each of the sixty modular equations of level five in the form:
\[\sideset{}{'}\prod_{A, B, D}\left\{\zeta' - \zeta\left(V_k v_D\left(\frac{A\omega + 5B}{D}\right)\right)\right\} = 0. \tag{7}\]
Here \(A\), \(B\), \(D\) run, as required for extended transformation, through all triples of integers satisfying \(AD = n\), \(0 \leqq B < D\); \(v_D\) is a modular substitution satisfying the congruence \(v_D \equiv \begin{pmatrix} D, & 0 \\ 0, & D^{-1} \end{pmatrix}\) modulo 5, and the modular substitution \(V_k\) determines the scheme of the transformation belonging to equation (7). Now the left-hand side of (7) is not \(f_k(\zeta', \zeta)\) itself, but rather the quotient of \(f_k(\zeta', \zeta)\) by the integral rational function of \(\zeta\) that is the coefficient of the highest power of \(\zeta'\) in \(f_k(\zeta', \zeta)\). But this function of \(\zeta\) can plainly vanish or become infinite only at the cusps. Thus the excess of the number of points of discontinuity over the number of zeros at the cusps is exactly the same for \(f_k(\zeta, \zeta)\) as for
\[\sideset{}{'}\prod_{A, B, D}\left\{\zeta(\omega) - \zeta\left(V_k v_D\left(\frac{A\omega + 5B}{D}\right)\right)\right\}, \tag{8}\]
and this excess is all we are after. We may therefore \emph{carry out our count on the product} (8).

But even these functions (8) we use directly only in the one case \(V_k = V_0 = 1\). After all, we could get the other 59 equations from \(f_0(\zeta', \zeta) = 0\) by applying the icosahedral substitutions \NFolio{II}{212}to \(\zeta'\) alone. We therefore replace the quantities (8) by the sixty functions of level five:
\[h_k(\omega) = \sideset{}{'}\prod_{A, B, D}\left\{\zeta(V_k(\omega)) - \zeta\left(v_D\left(\frac{A\omega + 5B}{D}\right)\right)\right\},\tag{9}\]
and note at once that the scheme of the transformation belonging to (9) is \(nV_k^{-1}\). Now, as is again easy to see, examining the products (9) at the cusps makes no difference at all to the final result of our count. For greater clarity we write out \(V_k\) and use the familiar action of \(v_D\) on \(\zeta\). \emph{This finally gives the following explicit form of the modular functions of level five to be examined at the cusps:}
\[\begin{gathered} h_k(\omega) = \sideset{}{'}\prod_{A, B, D}\left\{\zeta\left(\frac{\alpha_k\omega + \beta_k}{\gamma_k\omega + \delta_k}\right) - \left(\frac{D}{5}\right) \cdot \zeta^{\left(\frac{D}{5}\right)}\left(\frac{A\omega + 5B}{D}\right)\right\}, \\ R^{(k)} \equiv \begin{pmatrix} n\delta_k, & -n\beta_k \\ -\gamma_k, & \alpha_k \end{pmatrix}. \end{gathered} \tag{10}\]

Finally, a few special remarks are needed. For \emph{perfect squares \(n\)}, in contrast to what we did at level one, we generally include the factor
\[\left\{\zeta(V_k(\omega)) - \zeta\left(\frac{\sqrt{n}\,\omega}{\sqrt{n^{-1}}}\right)\right\}.\tag{11}\]
Indeed, it vanishes identically only for
\[V_k \equiv \begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n^{-1}} \end{pmatrix}, \quad R^{(k)} \equiv \begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}.\tag{12}\]
We therefore omit factor (11) only for this scheme, as we indicated by the superscript on the product signs in the preceding formulas. In view of this, in the arithmetical count based on (6) we must now also include all cases in which there is a \emph{proper transformation of order one}. Note that in these cases, for the particular scheme \(\begin{pmatrix} a,\penalty300  & b \\ c,\penalty300  & d \end{pmatrix} \equiv \begin{pmatrix} \sqrt{n},\penalty300  & 0 \\ 0,\penalty300  & \sqrt{n} \end{pmatrix}\) there are no solutions \(V_i\) of (6) at all. Indeed, we already know from \Go{en-2-4-5-s5}{§ 5} of the preceding chapter that in the case at issue the left-hand side of (6), after division by \(\sqrt{n}\), takes one of the two forms \(V_i^{-1}TV_i\), \(V_i^{-1}UV_i\); but neither can be \(\equiv 1\), mod. 5. It is also easy to check in detail that the \NFolio{II}{213}transformations of order 1 that count give, by (6), the correct multiplicities for the two zeros of (11) that can fall in the interior of \(F_{60}\)\Fn{Here one must use the fact that within \(G_{60}\) the operation \(T\) commutes with four substitutions in all, while \(U\) commutes with three.}. Let us note, then, \emph{that under our convention no deduction is to be made after the arithmetical count of the zeros, even for perfect squares \(n\).}

With these setups justified, we shall now carry them through in the next few sections.

\SecHead{\SecMark{2-4-6-s3}{§ 3. Arithmetical count of the zeros of the functions h(ω) in the interior of F₆₀}}{§ 3.}{Arithmetical count of the zeros of the functions \(h(\omega)\) in the interior of \(F_{60}\).\Fn{In §§ 3 and 5, the editor has been guided by Gierster’s paper in vol. 17 of Math. Annalen and, in particular, by the opening sections of Hurwitz’s paper in vol. 25 of Math. Annalen, already cited on p. 203.}}
To count the zeros in the interior of the polygon, starting from formula (6) of the preceding section, we write out \(V_i^{-1} = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\) and put
\[\frac{-Q + \varkappa}{2} = a_1, \quad -R = b_1, \quad P = c_1, \quad \frac{Q + \varkappa}{2} = d_1, \tag{1}\]
so that the formula just cited takes the form:
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} a_1, & b_1 \\ c_1, & d_1 \end{pmatrix} \equiv \begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \Mod{5}. \tag{2}\]
Here we are to think of the scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) as fixed, while all the systems \((P,\penalty300  Q,\penalty300  R,\penalty300  \varkappa)\) with \(\Delta = 4n - \varkappa^2 > 0\) are substituted in turn. For each we have to find from (2) the number of incongruent substitutions \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). First, taking \(e\) to mean either \(+1\) or \(-1\), let us write out (2) in full as:
\[\left\{\begin{aligned} \alpha a_1 + \beta c_1 &\equiv e(\alpha a + \gamma b), \\ \alpha b_1 + \beta d_1 &\equiv e(\beta a + \delta b), \\ \gamma a_1 + \delta c_1 &\equiv e(\alpha c + \gamma d), \\ \gamma b_1 + \delta d_1 &\equiv e(\beta c + \delta d), \\ \alpha\delta - \beta\gamma &\equiv 1, \end{aligned}\right\} \Mod{5}. \tag{3}\]

\NFolio{II}{214}We now distinguish two cases, according as the divisor \(\sigma\) of \((P, Q, R)\) is \emph{relatively prime to} 5 or \emph{divisible} \emph{by} 5.

In the former case, which we treat first, we may suppose that the form \((P, Q, R)\) representing its class has been chosen so that \(P = c_1\) is itself relatively prime to 5. Then the first and third formulas (3) give for \(\beta\) and \(\delta\):
\[\left\{\begin{aligned} \beta &\equiv e(\alpha a + \gamma b) \cdot c_1^{-1} - \alpha a_1 \cdot c_1^{-1}, \\ \delta &\equiv e(\alpha c + \gamma d) \cdot c_1^{-1} - \gamma a_1 \cdot c_1^{-1}, \end{aligned}\right. \tag{4}\]
and by substituting these values in the other three congruences (3), we get:
\[\left\{\begin{aligned} \{(a_1 + d_1) - e(a + d)\}(a\alpha + b\gamma) &\equiv 0, \\ \{(a_1 + d_1) - e(a + d)\}(c\alpha + d\gamma) &\equiv 0, \\ c\alpha^2 + (d - a)\alpha\gamma - b\gamma^2 &\equiv ec_1. \end{aligned}\right. \tag{5}\]
Since \(n\) is relatively prime to 5, the first two congruences (5) necessarily require \(a_1 + d_1 \equiv e(a + d)\), and this settles both of them. Altogether, then, we replace the five congruences (3) by the four equivalent congruences:
\[\left\{\begin{aligned} &a_1 + d_1 \equiv e(a + d), \\ &c\alpha^2 + (d - a)\alpha\gamma - b\gamma^2 \equiv ec_1, \\ &\beta \equiv e(\alpha a + \gamma b) \cdot c_1^{-1} - \alpha a_1 \cdot c_1^{-1}, \\ &\delta \equiv e(\alpha c + \gamma d) \cdot c_1^{-1} - \gamma a_1 \cdot c_1^{-1}, \end{aligned}\right\}, \Mod{5}, \tag{6}\]
which we shall discuss more closely below.

If, in the second case, \((P, Q, R)\) has divisor 5, then \(a_1 \equiv d_1\), \(b_1 \equiv c_1 \equiv 0\), and since at the same time \(\Delta = 4n - (a_1 + d_1)^2 \equiv 0\), we must have in this case:
\[a_1 \equiv d_1 \equiv \pm\sqrt{n}, \quad b_1 \equiv c_1 \equiv 0, \Mod{5}. \tag{7}\]
Accordingly, the congruences (3) give in this case:
\[\left\{\begin{aligned} \alpha a + \gamma b &\equiv \pm e\alpha\sqrt{n}, \\ \beta a + \delta b &\equiv \pm e\beta\sqrt{n}, \\ \alpha c + \gamma d &\equiv \pm e\gamma\sqrt{n}, \\ \beta c + \delta d &\equiv \pm e\delta\sqrt{n}, \\ \alpha\delta - \beta\gamma &\equiv 1 \end{aligned}\right\}, \Mod{5}. \tag{8}\]

In discussing the congruences (6) and (8) we distinguish the following \emph{three} cases:

\NFolio{II}{215}I. \(\Delta\) \emph{relatively prime to} 5,

II. \(\Delta \equiv 0\), \emph{but at least one of the numbers \(b\), \(c\) is relatively prime to} 5,

III. \(\Delta \equiv 0\), \(b \equiv c \equiv 0\), \(a \equiv d \equiv \pm\sqrt{n}\). In the third case we have added at once the congruence \(a \equiv d \equiv \pm\sqrt{n}\), which is easily verified. Indeed, we can read it off directly from (8), while from (6) it follows on taking account of \(\Delta \equiv 4n - (a + d)^2 \equiv 0\), \(ad \equiv n\). Moreover, it is easy to see that the congruences (8) can hold only in case III, and conversely that in case III the congruences (7) follow at once from (3). \emph{Case III thus comprises the forms \((P, Q, R)\) with divisor \(5\) and only these}\Fn{Of course III occurs only for \(\left(\frac{n}{5}\right) = +1\), and there it will give us the special class number relation that we thought of earlier (\Go{en-f-II-206}{p. 206}) as assigned to the real \(\zeta\)-axis.}.

\Sp{Discussion of case} I. Here we must choose a scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) different from \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\), and in such a way that \((a + d)^2 \equiv 4n\) does not hold. By \((6_1)\) we must then choose the number \(\varkappa \equiv e(a + d)\); it is therefore restricted to one or two residue classes modulo 5, according as \(a + d \equiv 0\) or not. If the latter, the choice of \(\varkappa\) fixes \(e\) as well; in the former, take the following argument to be carried out both for \(e = +1\) and for \(e = -1\). Having fixed \(\varkappa\), \(e\), we now choose a suitable form \((P, Q, R)\) from each class of determinant \(-\Delta = -(4n - \varkappa^2)\) and solve the congruence \((6_2)\), that is:
\[c\alpha^2 + (d - a)\alpha\gamma - b\gamma^2 \equiv eP, \Mod{5}. \tag{9}\]
We shall show in a moment that the total number of incongruent solutions \(\alpha\), \(\gamma\) (if we do not count \(-\alpha\), \(-\gamma\) and \(\alpha\), \(\gamma\) as distinct) is
\[\frac{1}{2}\left[5 - \left(\frac{\Delta}{5}\right)\right].\tag{10}\]
For now, note further that for each solution \(\alpha\), \(\gamma\) the last two congruences (6) give a unique corresponding pair \(\beta\), \(\delta\). \emph{In case I, then, we find the following total number \(\nu\) of zeros:}
\[\nu = \frac{1}{2}\left[5 - \left(\frac{\Delta}{5}\right)\right] \cdot \sum_{\varkappa \equiv \pm(a + d)} \mathsf{H}(4n - \varkappa^2), \tag{11}\]
\emph{where the integer \(\varkappa\), besides satisfying the congruence already indicated in} (11), \emph{is restricted to the interval:} \NFolio{II}{216}\[-2\sqrt{n} < \varkappa < 2\sqrt{n}.\]
Let us emphasize once more that even for \(a + d \equiv 0\) both signs in \(\varkappa \equiv \pm(a + d)\) must be counted separately, since besides \(e = +1\) we must also allow \(e = -1\).

It remains to show that the number of distinct solutions of (9) really is given by (10). If \(b \equiv c \equiv 0\), then \(\Delta \equiv -(a - d)^2\) is a quadratic residue, and indeed \((d - a)\alpha\gamma \equiv eP\) gives two distinct solutions \(\alpha\), \(\gamma\), in agreement with (10). If \(b\), \(c\) are not both divisible by 5, suppose, say, that \(c\) is relatively prime to 5 (if only \(b\) is relatively prime to 5, the argument is quite analogous). We then find:
\[c\alpha \equiv \frac{a - d}{2} \cdot \gamma \pm \sqrt{ecP\left(1 + \frac{e\Delta}{cP} \cdot \gamma^2\right)}, \tag{12}\]
and here we must always choose \(\gamma\) so that \(\left(1 + \frac{e\Delta}{cP} \cdot \gamma^2\right)\) either has the same quadratic character as \(cP\) or is divisible by 5. Examining this requirement case by case gives two essentially distinct solutions \(\alpha\), \(\gamma\) for \(\Delta \equiv \pm 1\) and three for \(\Delta \equiv \pm 2\), again in agreement with (10).

\Sp{Discussion of case} II. If we have a scheme for which \((a + d)^2 \equiv 4n\) while \(b\), \(c\) are not both divisible by 5, we are in case II, so the congruences (6) apply. First we have \(\varkappa \equiv e(a + d) \equiv \pm 2\sqrt{n}\), so that once \(\varkappa\) is chosen correctly, \(e\) is always fixed as well. According as \(b\) or \(c\) is relatively prime to 5, the second congruence (6) takes the first or the second of the forms
\[\left\{\begin{aligned} \left(b\gamma - \frac{d - a}{2}\alpha\right)^2 &\equiv -ebP \\ \left(c\alpha + \frac{d - a}{2}\gamma\right)^2 &\equiv ecP \end{aligned}\right\} \Mod{5},\tag{13}\]
and from this we draw the necessary condition:
\[\left(\frac{P}{5}\right) = \left(\frac{b}{5}\right), \text{ or } \left(\frac{P}{5}\right) = \left(\frac{c}{5}\right). \tag{14}\]
Moreover, if \(b\) and \(c\) are relatively prime to 5, it follows very easily from \((a + d)^2 \equiv 4(ad - bc)\) that \(b\) and \(c\) have the same quadratic character mod. 5.

Now, in dividing quadratic forms into genera\Fn{Cf. Dirichlet-Dedekind, \emph{Zahlentheorie} p. 313 (3rd ed.).}, one shows that within any one class the Legendre symbols \(\left(\frac{P}{5}\right)\) have the same value for \emph{all} forms \NFolio{II}{217}whose first coefficient \(P\) is not divisible by 5. If all have \(\left(\frac{P}{5}\right) = +1\), let us call the class one of character \(+1\), and otherwise one of character \(-1\). According as \(b\) or \(c\) is a residue or a non-residue, we may admit only forms of character \(+1\) or \(-1\), respectively. For every form that qualifies, however, (13) gives, as we see at once by counting, \emph{five} distinct solutions \(\alpha\), \(\gamma\) in all. \emph{If, then, for a \(\Delta\) divisible by \(5\), \(\mathsf{H}_{+1}(\Delta)\) is the number of classes of character \(+1\), and \(\mathsf{H}_{-1}(\Delta)\) the number of classes of character \(-1\), we find in case II that the total number \(\nu\) of zeros to be counted is one or the other of the following:}
\[\left\{\begin{aligned} \nu &= 5\sum_{\varkappa \equiv \pm 2\sqrt{n}} \mathsf{H}_{+1}(4n - \varkappa^2) \\ \nu &= 5\sum_{\varkappa \equiv \pm 2\sqrt{n}} \mathsf{H}_{-1}(4n - \varkappa^2) \end{aligned}\right\}, \quad -2\sqrt{n} < \varkappa < 2\sqrt{n}, \tag{15}\]
\emph{according as \(b\) or \(c\) is a residue or a non-residue modulo \(5\).}

\Sp{Discussion of case} III. For the only scheme now left, \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\), the congruences (8) give the value 1 for \(e\) and are then satisfied automatically for all sixty incongruent substitutions. The number \(\varkappa\) is again to be chosen \(\equiv \pm 2\sqrt{n}\), and the forms that enter here are just all the forms of determinant \(-\frac{4n - \varkappa^2}{25}\) (whenever this is an integer), provided we first multiply them by the factor 5. We see at once: \emph{The total number of zeros to be counted in the interior of the polygon in case III is:}
\[\nu = 60\sum_{\varkappa \equiv \pm 2\sqrt{n}} \mathsf{H}\left(\frac{4n - \varkappa^2}{25}\right), \quad -2\sqrt{n} < \varkappa < 2\sqrt{n}, \tag{16}\]
\emph{with the further proviso that all \(\mathsf{H}\) with nonintegral arguments are to have the value zero.}

This completes the arithmetical count.

\NFolio{II}{218}\SecHead{\SecMark{2-4-6-s4}{§ 4. First part of the function-theoretic investigation of the functions hi(ω) at the cusps of the polygon}}{§ 4.}{First part of the function-theoretic investigation of the functions \(h_i(\omega)\) at the cusps of the polygon.}
In the function-theoretic investigation, too, of the quantities
\[\begin{gathered} h_i(\omega) = \sideset{}{'}\prod_{A, B, D}\left\{\zeta\left(\frac{\alpha_i\omega + \beta_i}{\gamma_i\omega + \delta_i}\right) - \left(\frac{D}{5}\right) \cdot \zeta^{\left(\frac{D}{5}\right)}\left(\frac{A\omega + 5B}{D}\right)\right\}, \\ \begin{pmatrix} a, & b \\ c, & d \end{pmatrix} \equiv \begin{pmatrix} n\delta_i, & -n\beta_i \\ -\gamma_i, & \alpha_i \end{pmatrix}\end{gathered} \tag{1}\]
at the twelve inequivalent cusps \(\omega = \frac{\alpha}{\gamma}\) of the polygon, we have a number of cases to distinguish.

In this section we look first only at the cusps:
\[\frac{\alpha}{\gamma} \equiv i\infty, \quad \frac{2}{5}, \quad -\frac{\delta_i}{\gamma_i}, \quad -\frac{2\delta_i}{2\gamma_i}. \tag{2}\]
These are the only ones at which the first or second term of an individual factor in (1) can vanish or become infinite. The first two cusps in (2) give the zeros and points of discontinuity for the second terms of the factors in (1), and the third and fourth cusps in (2) give those for the first terms. The multiplicity with which \(h_i\) becomes infinite at any given cusp in (2) must of course always be measured in the polygon \(F_{60}\); points of discontinuity of negative order are, naturally, zeros. --- We distinguish further the cases \(c \equiv -\gamma_i \equiv 0 \Mod{5}\), where the four cusps in (2) coincide in pairs, from the others, \(c \gtrless 0 \Mod{5}\). We begin with the latter, where there are four distinct cusps in (2).

For \(c \equiv -\gamma_i \gtrless 0\), at \(\omega = i\infty\) expression (1) takes approximately the form:
\[h_i = \prod\left\{\zeta\left(\frac{\alpha_i}{\gamma_i}\right) - \left(\frac{D}{5}\right)e^{\frac{2i\pi B}{D} \cdot \left(\frac{D}{5}\right)} \cdot r^{\left(\frac{D}{5}\right)\frac{A}{5D}}\right\}. \tag{3}\]
All factors with \(\left(\frac{D}{5}\right) = +1\) are finite and nonzero, while those with \(\left(\frac{D}{5}\right) = -1\) become infinite like \(r^{-\frac{A}{5D}}\). If, then, we let \(C\) stand until further notice for some finite nonzero constant, and recall that for fixed \(A\), \(D\) the number \(B\) is to run through a system of residues modulo \(D\), it follows that:
\[h_i = C \cdot \prod_{A, B, D} r^{\frac{A}{5D} \cdot \frac{1}{2}\left\{\left(\frac{D}{5}\right) - 1\right\}} = C \cdot r^{-\frac{1}{10}\sum\limits_A\left\{A - \left(\frac{D}{5}\right)A\right\}}. \tag{4}\]
\NFolio{II}{219}In words: \emph{At \(\omega = i\infty\), for \(c \gtrless 0\), \(h_i\) becomes infinite to order:}
\[\frac{1}{2}\sum_A\left\{A - \left(\frac{D}{5}\right)A\right\}, \tag{5}\]
\emph{the sum being over all divisors \(A\) of \(n\).}

Instead of next examining \(h_i(\omega)\) at \(\omega = \frac{2}{5}\), let us examine \(h_i(v_2(\omega))\) at \(\omega = i\infty\)\Fn{The substitution \(v_2\) is of course used here in just the sense in which \(v_D\) was used in general in \Go{en-2-4-6-s2}{§ 2}.}. The second terms of the products (1) are now the quantities \(\zeta\left(v_D\left(\frac{Av_2(\omega) + 5B}{D}\right)\right)\); notice that their arguments form a system of representatives of level five with scheme \(\begin{pmatrix} 2n, & 0 \\ 0, & 3 \end{pmatrix}\). But elsewhere\Fn{Cf. the theorems developed above, \Go{en-f-II-107}{p. 107} ff., on systems of representatives.} we wrote this system in the form \(v_2v_D\left(\frac{A\omega + 5B}{D}\right) \equiv v_{2D}\left(\frac{A\omega + 5B}{D}\right)\), and accordingly the quantities
\[\zeta\left(v_D\left(\frac{Av_2(\omega) + 5B}{D}\right)\right) \text{ and } \zeta\left(v_{2D}\left(\frac{A\omega + 5B}{D}\right)\right)\]
are identical apart from their order. Given the action of \(v_2\) on \(\zeta\), what we now have to estimate at \(\omega = i\infty\) is thus
\[\prod\left\{C_k + \left(\frac{D}{5}\right) \cdot \zeta^{-\left(\frac{D}{5}\right)}\left(\frac{A\omega + 5B}{D}\right)\right\} = C \cdot r^{-\frac{1}{10}\sum\limits_A\left\{A + \left(\frac{D}{5}\right)A\right\}}.\tag{6}\]
It follows: \emph{At \(\omega = \frac{2}{5}\), for \(c \gtrless 0\), \(h_i\) becomes infinite to order}
\[\frac{1}{2}\sum_A\left\{A + \left(\frac{D}{5}\right)A\right\}.\tag{7}\]

At the third and fourth points in (2) the second term of each factor in (1) is always finite and nonzero, whereas the first term vanishes at the third cusp in (2) but becomes infinite to order one at the fourth. It follows: \emph{\(h_i\) remains finite and nonzero at the third cusp} (2); \emph{at the fourth there is a point of discontinuity of order \(\Phi(n)\).}

Putting these together, we get the result: \emph{For \(c \gtrless 0\) modulo \(5\), \(h_i(\omega)\) becomes infinite at the four cusps} (2) \emph{to a total order of}
\[\Phi(n) + \frac{1}{2}\sum_A\left\{A - \left(\frac{D}{5}\right)A\right\} + \frac{1}{2}\sum_A\left\{A + \left(\frac{D}{5}\right)A\right\} = 2\Phi(n).\tag{8}\]

\NFolio{II}{220}For \(c \equiv -\gamma_i \equiv 0 \Mod{5}\) we need only examine the two cusps \(\omega = i\infty\), \(\frac{2}{5}\). Here for the first terms of the factors in (1) we use the equation (from I, \Go{en-f-I-615}{p. 615} (8)):
\[\zeta\left(\frac{\alpha_i\omega + \beta_i}{\delta_i}\right) = \left(\frac{\delta_i}{5}\right) \cdot \zeta^{\left(\frac{\delta_i}{5}\right)}(\omega + \beta_i\delta_i) = \varepsilon^{\left(\frac{\delta_i}{5}\right)\beta_i\delta_i} \cdot \left(\frac{\delta_i}{5}\right) \cdot \zeta^{\left(\frac{\delta_i}{5}\right)}(\omega),\]
which, by the notation indicated in the second formula of (1), we can also write as
\[\zeta\left(\frac{\alpha_i\omega + \beta_i}{\delta_i}\right) = \varepsilon^{-\left(\frac{d}{5}\right)n^2ab} \cdot \left(\frac{d}{5}\right) \cdot \zeta^{\left(\frac{d}{5}\right)}(\omega).\]
For \(h_i(\omega)\), then, we get the form:
\[h_i(\omega) = \sideset{}{'}\prod\left\{\varepsilon^{-\frac{b}{a}} \cdot \left(\frac{d}{5}\right) \cdot \zeta^{\left(\frac{d}{5}\right)}(\omega) - \left(\frac{D}{5}\right) \cdot \zeta^{\left(\frac{D}{5}\right)}\left(\frac{A\omega + 5B}{D}\right)\right\}. \tag{9}\]

If we first examine the expression just found at \(\omega = i\infty\), we have the approximations:
\[\left\{\begin{aligned} &\text{for } \left(\frac{d}{5}\right) = +1, \quad \sideset{}{'}\prod\left\{+\varepsilon^{-\frac{b}{a}}r^{+\frac{1}{5}} - \left(\frac{D}{5}\right)e^{\frac{2i\pi B}{D}\left(\frac{D}{5}\right)}r^{\left(\frac{D}{5}\right)\frac{A}{5D}}\right\}, \\ &\text{for } \left(\frac{d}{5}\right) = -1, \quad \sideset{}{'}\prod\left\{-\varepsilon^{-\frac{b}{a}}r^{-\frac{1}{5}} - \left(\frac{D}{5}\right)e^{\frac{2i\pi B}{D}\left(\frac{D}{5}\right)}r^{\left(\frac{D}{5}\right)\frac{A}{5D}}\right\}. \end{aligned}\right. \tag{10}\]

Notice first that in no factor can the two terms be identical. That would be possible only if
\[A = D = \sqrt{n}, \quad \left(\frac{\sqrt{n}}{5}\right) = \left(\frac{d}{5}\right), \quad d \equiv \pm\sqrt{n}, \quad e^{\frac{2i\pi B}{\sqrt{n}}\left(\frac{\sqrt{n}}{5}\right)} = e^{-\frac{2i\pi}{5}ba^3}.\]
Since \(n\) is relatively prime to 5, we would then also have \(B = 0\), \(b \equiv 0\), \(a \equiv d \equiv \pm\sqrt{n} \Mod{5}\); so we would have precisely the factor excluded when \(n\) is a perfect square and the scheme is \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\). If, however, while estimating the order to which (10) becomes infinite, we count the combination \(A = D = \sqrt{n}\), \(B = 0\) in the case just described, then clearly we still have to add one to the result for \(\left(\frac{d}{5}\right) = 1\), and subtract one for \(\left(\frac{d}{5}\right) = -1\). This accounts for the term \(\eta_n\) in the formulas below: it is \NFolio{II}{221}zero in general, but is to be one when \(n\) is a perfect square and the scheme is \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\).

In a given factor of \((10_1)\), the second term determines the behavior of the whole factor when \(\left(\frac{D}{5}\right) = -1\), and also when \(\left(\frac{D}{5}\right) = +1\), \(A \leqq D\); but when \(\left(\frac{D}{5}\right) = +1\), \(A > D\), the first term decides. There is no difficulty in stating the corresponding rule for \((10_2)\). Since there are always \(D\) factors for each pair \(A\), \(D\), the multiplicity with which (10) becomes infinite is plainly:
\[\left\{\begin{aligned} \text{for } \left(\frac{d}{5}\right) = +1, \quad \frac{1}{2}\sum_A\left\{1 - \left(\frac{D}{5}\right)\right\}A &- \frac{1}{2}\sum_{A \leqq D}\left\{1 + \left(\frac{D}{5}\right)\right\}A \\ &- \frac{1}{2}\sum_{A > D}\left\{1 + \left(\frac{D}{5}\right)\right\}D + \eta_n, \\ \text{for } \left(\frac{d}{5}\right) = -1, \quad \frac{1}{2}\sum_D\left\{1 + \left(\frac{D}{5}\right)\right\}D &+ \frac{1}{2}\sum_{A \leqq D}\left\{1 - \left(\frac{D}{5}\right)\right\}D \\ &+ \frac{1}{2}\sum_{A > D}\left\{1 - \left(\frac{D}{5}\right)\right\}A - \eta_n. \end{aligned}\right. \tag{11}\]

Instead of examining \(h_i(\omega)\) at \(\omega = \frac{2}{5}\), we again examine \(h_i(v_2(\omega))\) at \(\omega = i\infty\). Choose \(v_2 \equiv 1 \Mod{n}\) here, so that the transformation \(\frac{Av_2(\omega) + 5B}{D}\) reduces directly to \(v_2\left(\frac{A\omega + 5B}{D}\right)\) with the same \(A\), \(B\), \(D\). In place of (9), then, we now plainly have the formula:
\[h_i'(\omega) = \pm\sideset{}{'}\prod\left\{\varepsilon^{-a^3b} \cdot \left(\frac{d}{5}\right) \cdot \zeta^{-\left(\frac{d}{5}\right)}(\omega) - \left(\frac{D}{5}\right) \cdot \zeta^{-\left(\frac{D}{5}\right)}\left(\frac{A\omega + 5B}{D}\right)\right\}. \tag{12}\]
Accordingly, as approximations at \(\omega = i\infty\) we find:
\[\left\{\begin{aligned} &\left(\frac{d}{5}\right) = +1, \quad h_i' = \pm\sideset{}{'}\prod\left\{\varepsilon^{-a^3b}r^{-\frac{1}{5}} - \left(\frac{D}{5}\right)e^{-\frac{2i\pi B}{D}\left(\frac{D}{5}\right)}r^{-\left(\frac{D}{5}\right)\frac{A}{5D}}\right\}, \\ &\left(\frac{d}{5}\right) = -1, \quad h_i' = \pm\sideset{}{'}\prod\left\{\varepsilon^{-a^3b}r^{+\frac{1}{5}} - \left(\frac{D}{5}\right)e^{-\frac{2i\pi B}{D}\left(\frac{D}{5}\right)}r^{-\left(\frac{D}{5}\right)\frac{A}{5D}}\right\}, \end{aligned}\right. \tag{13}\]
which we discuss in detail in just the same way as formulas (10). We find that the orders to which the function becomes infinite are: \NFolio{II}{222}\[\left\{\begin{aligned} \left(\frac{d}{5}\right) = +1, \quad \frac{1}{2}\sum_D\left\{1 - \left(\frac{D}{5}\right)\right\}D &+ \frac{1}{2}\sum_{A \leqq D}\left\{1 + \left(\frac{D}{5}\right)\right\}D \\ &+ \frac{1}{2}\sum_{A > D}\left\{1 + \left(\frac{D}{5}\right)\right\}A - \eta_n, \\ \left(\frac{d}{5}\right) = -1, \quad \frac{1}{2}\sum_A\left\{1 + \left(\frac{D}{5}\right)\right\}A &- \frac{1}{2}\sum_{A \leqq D}\left\{1 - \left(\frac{D}{5}\right)\right\}A \\ &- \frac{1}{2}\sum_{A > D}\left\{1 - \left(\frac{D}{5}\right)\right\}D + \eta_n. \end{aligned}\right. \tag{14}\]

As in formula (8), we shall again put together the multiplicities with which each \(h_i\) becomes infinite at \(\omega = i\infty\) and \(\omega = \frac{2}{5}\). It is convenient to use, alongside the \(\Phi(n)\), \(\Psi(n)\) used so far, \emph{two new number-theoretic functions}, which we define by the formulas:
\[\Psi_{\pm 1}(n) = \sum_{D > A}\left\{D \pm \left(\frac{A}{5}\right)A\right\} + \frac{1}{2}\varepsilon_n\sqrt{n}\left\{1 \pm \left(\frac{\sqrt{n}}{5}\right)\right\}.\tag{15}\]
In the second term of each summand, \(A\) of course means \(\frac{n}{D}\), as it always has. We also use \(\varepsilon_n\) in the same sense as in the preceding chapter (\Go{en-f-II-182}{p. 182} ff.): it is 1 for perfect squares \(n\), and always zero otherwise.

Now suppose first that \(n\) is a \emph{quadratic residue modulo} 5, so that \(A\) and \(D\) have the same quadratic character, and let us first add the two numbers (11) and (14) for \(\left(\frac{d}{5}\right) = 1\). After a few easy rearrangements we find the sum:
\[\sum_{D \geqq A}\left\{D - \left(\frac{A}{5}\right)A\right\} + \sum_{D > A}\left\{D - \left(\frac{A}{5}\right)A\right\} = 2\Psi_{-1}(n). \tag{16}\]
If, second, \(\left(\frac{d}{5}\right) = -1\), we get correspondingly:
\[\sum_{D \geqq A}\left\{D + \left(\frac{A}{5}\right)A\right\} + \sum_{D > A}\left\{D + \left(\frac{A}{5}\right)A\right\} = 2\Psi_{+1}(n). \tag{17}\]
The result is simpler still for \emph{quadratic non-residues \(n\).} Using here the symbol \(\Psi(n)\) already explained above (cf. (7) \Go{en-f-II-184}{p. 184}), we get, by adding (11) and (14), regardless of the quadratic character of \(d\):
\[\Phi(n) + \Psi(n). \tag{18}\]
\NFolio{II}{223}To sum up, then: \emph{The functions \(h_i(\omega)\) belonging to \(c \equiv 0\) become infinite at the cusps} (2) \emph{taken together to the following orders:}
\[\left\{\begin{aligned} &\text{\emph{for} } \left(\frac{n}{5}\right) = +1, \quad 2\Psi_{-\left(\frac{d}{5}\right)}(n), \\ &\text{\emph{for} } \left(\frac{n}{5}\right) = -1, \quad \Phi(n) + \Psi(n). \end{aligned}\right. \tag{19}\]

\SecHead{\SecMark{2-4-6-s5}{§ 5. Second part of the investigation of the functions hi(ω) at the cusps of the polygon}}{§ 5.}{Second part of the investigation of the functions \(h_i(\omega)\) at the cusps of the polygon.}
At the remaining eight or ten cusps of the polygon there can be no further points of discontinuity for any \(h_i(\omega)\), but zeros may very well still occur. They would have to arise at a cusp where the two terms \(\zeta(V_i(\omega))\) and \(\zeta\left(v_D\left(\frac{A\omega + 5B}{D}\right)\right)\) of an individual factor in our product \(h_i(\omega)\) are both finite and nonzero and yet agree. How many such zeros \(h_i\) has is what we still have to find.

We can make this task a good deal easier as follows. First, we do not use the form (9) \Go{en-f-II-212}{p. 212} of \(h(\omega)\) directly for the investigation; instead we consider:
\[h_i'(\omega) = h_i(V_i^{-1}(\omega)) = \prod_k^{'}\{\zeta(\omega) - \zeta(R_k(\omega))\}, \quad R_k \equiv \begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix},\tag{1}\]
and, as before, we may drop the subscripts \(i\) in denoting the particular scheme at hand and on \(h_i'\). We need then examine the function \(h_i'\) only at the cusps \(\frac{\alpha}{\gamma}\) with \(\gamma \gtrless 0 \Mod{5}\). Cusps at which the second term of a factor of (1) becomes infinite\Fn{We know from the preceding section that at two particular cusps the second terms in question have nothing but zeros or points of discontinuity, \emph{none} being finite and nonzero there.} are then automatically left out, since we are looking only for cusps at which \(\zeta\left(R_k\left(\frac{\alpha}{\gamma}\right)\right)\) is identical to \(\zeta\left(\frac{\alpha}{\gamma}\right)\).

Next we shall choose our system of representatives to suit the task as closely as possible. The representatives \(\begin{pmatrix} A, & B \\ 0, & D \end{pmatrix}\) are useful because of their close connection with the cusp \(\omega = i\infty\). \NFolio{II}{224}If we want to work at the point \(\frac{\alpha}{\gamma}\), we first choose a corresponding modular substitution:
\[\omega' = v(\omega) = \frac{+\delta\omega - \beta}{-\gamma\omega + \alpha},\tag{2}\]
and then the most convenient system of representatives for extended transformation of level \emph{one} is:
\[\frac{Av(\omega) + B}{D} = \frac{A\omega' + B}{D}, \quad AD = n, \quad 0 \leqq B < D. \tag{3}\]
To turn this into a system of level five with the right scheme, we must still put a specially chosen modular substitution \(V_k\) before each transformation (3), so that
\[R_k(\omega) = \frac{a_k\omega + b_k}{c_k\omega + d_k} = V_k\left(\frac{Av(\omega) + B}{D}\right) \equiv \frac{a\omega + b}{c\omega + d}, \Mod{5}\tag{4}\]
is satisfied. Accordingly, in place of (1) we have, more explicitly:
\[h'(\omega) = \sideset{}{'}\prod\left\{\zeta(\omega) - \zeta\left(V_k\left(\frac{Av(\omega) + B}{D}\right)\right)\right\}, \quad AD = n, \quad 0 \leqq B < D. \tag{5}\]
It is also easy to check that the representative to be excluded when \(n\) is a square and the scheme is \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) is again given by \(A = D = \sqrt{n}\), \(B = 0\).

Now let us suppose first that an individual factor of (5) vanishes at the cusp \(\frac{\alpha}{\gamma}\) and find at once what multiplicity this zero has. For this purpose we go back to (2) and write the factor in question in the form:
\[\zeta\left(\frac{\alpha\omega' + \beta}{\gamma\omega' + \delta}\right) - \zeta\left(V_k\left(\frac{A\omega' + B}{D}\right)\right),\tag{6}\]
and plainly we have to find its order of vanishing at \(\omega' = i\infty\) in the polygon \(F_{60}'\). At the cusp \(\omega' = i\infty\) both the first and the second term of (6) take the same finite value \(\zeta_0 = \zeta\left(\frac{\alpha}{\gamma}\right)\). But from the fact that \(\zeta\) itself changes by a linear substitution under the modular substitutions, we find:
\[\begin{gathered} \zeta\left(\frac{\alpha\omega' + \beta}{\gamma\omega' + \delta}\right) - \zeta_0 = \frac{\mathsf{A}\zeta(\omega')}{\mathsf{A}'\zeta(\omega') + 1}, \\ \zeta\left(V_k\left(\frac{A\omega' + B}{D}\right)\right) - \zeta_0 = \frac{\mathsf{B}\zeta\left(\frac{A\omega' + B}{D}\right)}{\mathsf{B}'\zeta\left(\frac{A\omega' + B}{D}\right) + 1}, \end{gathered} \tag{7}\]
\NFolio{II}{225}where the coefficients \(\mathsf{A}\), \(\mathsf{B}\), like \(\zeta_0\), are certain rational combinations of fifth roots of unity, as the structure of the icosahedral substitutions shows. From (7) we get at once:
\[\begin{gathered} \lim_{\omega' = i\infty}\left\{\zeta\left(\frac{\alpha\omega' + \beta}{\gamma\omega' + \delta}\right) - \zeta\left(V_k\left(\frac{A\omega' + B}{D}\right)\right)\right\} \\ = \mathsf{A}r'^{\frac{1}{5}} - \mathsf{B} \cdot e^{\frac{2i\pi B}{5D}}r'^{\frac{A}{5D}}. \end{gathered} \tag{8}\]

Now suppose that on the right-hand side of (8) the minuend and the subtrahend are identical. Then \(A = D = \sqrt{n}\), so \(n\) is a perfect square. But since \(n\) is relatively prime to 5, in view of what \(\mathsf{A}\), \(\mathsf{B}\) stand for, we would then get the value 0 for \(B\). Finally, \(\mathsf{A} = \mathsf{B}\) would give by (7) the congruence \(V_k \equiv v^{-1} \Mod{5}\)\Fn{In fact, from the form of the icosahedral substitutions (“Ikos.” p. 43), \(\mathsf{A} = \mathsf{B}\) at once also gives \(\mathsf{A}' = \mathsf{B}'\).}, so that by (4) we would have the scheme \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\); but for this very scheme we left out \(A = D = \sqrt{n}\), \(B = 0\). A glance at (8), then, gives the result: \emph{If a factor of} (5) \emph{vanishes at the cusp \(\omega = \frac{\alpha}{\gamma}\), the multiplicity of this zero is \(1\) whenever \(A \geqq D\), but \(\frac{A}{D}\) when \(A < D\).}

In counting the zeros now at issue we shall need a new number-theoretic symbol, which we explain now so as not to interrupt the argument later. We define it by:
\[\mathsf{X}_\nu(n) = \sum_{A < D,\ A \equiv \pm\nu} A + \Theta_n^{(\nu)} \cdot \frac{1}{2}\sqrt{n}. \tag{9}\]
Here \(\nu\) is understood to be an integer relatively prime to 5, and \(\Theta_n^{(\nu)} = 1\) for perfect squares \(n\) if at the same time \(\nu \equiv \pm\sqrt{n}\); otherwise \(\Theta_n^{(\nu)} = 0\) is always to hold. Let us add at once that later we shall be able to express the number-theoretic function defined in (9) in terms of the \(\Phi\), \(\Psi\), \(\Psi_{\pm 1}\) we have used so far.

For a factor of (5) to vanish at \(\omega = \frac{\alpha}{\gamma}\), the cusps \(\frac{\alpha}{\gamma}\) and \(R_k\left(\frac{\alpha}{\gamma}\right) = \frac{a_k\alpha + b_k\gamma}{c_k\alpha + d_k\gamma}\) must be relatively equivalent. From (4) we find, moreover, that the numerator and denominator of the latter fraction are \(\alpha_kA\) and \(\gamma_kA\), and that their greatest common divisor \NFolio{II}{226}is plainly \(A\). Thus the relative equivalence of these rational real points takes the explicit form of the two congruences:
\[a_k\alpha + b_k\gamma \equiv eA\alpha, \quad c_k\alpha + d_k\gamma \equiv eA\gamma, \Mod{5}, \tag{10}\]
where \(e\) is either \(+1\) or \(-1\). Here we can replace the numbers \(a_k\), \(b_k\), \(c_k\), \(d_k\) directly by the four numbers \(a\), \(b\), \(c\), \(d\) of the given scheme, and so in place of (10) we have to discuss the system of congruences:
\[\left.\begin{aligned} (a - eA)\alpha + b\gamma &\equiv 0 \\ c\alpha + (d - eA)\gamma &\equiv 0 \end{aligned}\right\} \Mod{5}.\tag{11}\]
What is notable about (11) is that the number \(B\) does not enter at all. With \Sp{one} vanishing factor of (5), then, we find at once that there are \(D\) of them, since for fixed \(A\), \(D\) the number \(B\) is to run through a full system of residues modulo \(D\). If we bring in our result above on the multiplicity of the zeros, it plainly follows: \emph{For a given scheme every possible solution of} (11) \emph{in integers \(A\), \(\alpha\), \(\gamma\), the first a divisor of \(n\) and the last relatively prime to \(5\), will give a \(D\)-fold or \(A\)-fold zero at the cusp \(\frac{\alpha}{\gamma}\) according as \(A \geqq D\) or \(A < D\).}

For the congruences (11) to hold together, we must have
\[(a - eA)(d - eA) - bc \equiv n - eA(a + d) + A^2 \equiv 0.\]
On the one hand we divide this by \(A\) and infer:
\[A + D \equiv e(a + d), \Mod{5}; \tag{12}\]
on the other, using the earlier notation \(\Delta \equiv 4n - (a + d)^2\), we get the congruences for \(A\) and \(D\):
\[\left\{\begin{aligned} eA &\equiv 3(a + d) \pm \sqrt{\Delta} \\ eD &\equiv 3(a + d) \mp \sqrt{\Delta} \end{aligned}\right\} \Mod{5}. \tag{13}\]
Substituting the value found for \(eA\), the congruences for \(\alpha\), \(\gamma\) take the new form:
\[\left.\begin{aligned} \{3(a - d) \mp \sqrt{\Delta}\}\alpha + b\gamma &\equiv 0 \\ c\alpha + \{2(a - d) \mp \sqrt{\Delta}\}\gamma &\equiv 0 \end{aligned}\right\} \Mod{5}. \tag{14}\]
In (13) and (14) we take either the upper signs throughout or the lower signs throughout. One thing is clear at once: \emph{Only schemes with \(\Delta\) divisible by \(5\) or a quadratic residue modulo \(5\) give zeros of the kind in question; the others need not be considered here at all.}

To discuss the congruences (13), (14) more closely, we again need to distinguish several cases. We take

\NFolio{II}{227}I. \(\Delta \equiv \pm 1\), \(c \gtrless 0, \Mod{5}\).

In this case, the upper signs in (13) and (14) give two points \(\frac{\alpha}{\gamma}\) in all, namely:
\[\frac{\alpha}{\gamma} \equiv \frac{2(d - a) + \sqrt{\Delta}}{c}, \quad \equiv \frac{a - d + 2\sqrt{\Delta}}{2c},\tag{15}\]
with corresponding values of \(A\) and \(D\):
\[eA \equiv 3(a + d) + \sqrt{\Delta}, \quad eD \equiv 3(a + d) - \sqrt{\Delta}, \Mod{5}. \tag{16}\]
For the lower signs we get correspondingly:
\[\frac{\alpha}{\gamma} \equiv \frac{2(d - a) - \sqrt{\Delta}}{c}, \quad \equiv \frac{a - d - 2\sqrt{\Delta}}{2c}; \tag{17}\]
\[eA \equiv 3(a + d) - \sqrt{\Delta}, \quad eD \equiv 3(a + d) + \sqrt{\Delta}, \Mod{5}. \tag{18}\]
By (I), no two of the four cusps \(\frac{\alpha}{\gamma}\) found in (15) and (17) are relatively equivalent. For each cusp (15), we now bring in all the divisors \(A\) of \(n\) that satisfy condition (16), taking \(e = +1\) and then \(e = -1\). Over these divisors \(A\) we have to form the sum
\[\sum_{A \leqq \sqrt{n}} A + \sum_{A > \sqrt{n}} D = \sum_{A \leqq \sqrt{n}} A + \sum_{D < \sqrt{n}} D\]
and take it twice, since we have two distinct cusps in (15). We find an entirely similar expression for the cusps (17), except that \(A\) and \(D\) must satisfy the congruences (18). Combining the two and using the notation set up in (9), we get the result: \emph{In case I, at the cusps of the polygon there are in all a further}
\[4\mathsf{X}_{3(a + d) + \sqrt{\Delta}}(n) + 4\mathsf{X}_{3(a + d) - \sqrt{\Delta}}(n)\tag{19}\]
\emph{zeros of \(h_i(\omega)\), counted with multiplicity.}

II. \(\Delta \equiv \pm 1\), \(c \equiv 0, \Mod{5}\).

Go back to the congruences (11), the second of which gives \(Ae \equiv d\), since \(\gamma\) is to be relatively prime to 5. The first congruence (11) now gives \((a - d)\alpha + b\gamma \equiv 0\), and \((a - d)\) is certainly relatively prime to 5, since otherwise we would have \(\Delta \equiv 0\). We get only two points:
\[\frac{\alpha}{\gamma} \equiv \frac{b}{d - a}, \quad \equiv \frac{2b}{2d - 2a} \text{ with } eA \equiv d, \quad eD \equiv a. \tag{20}\]
\NFolio{II}{228}It is easy to count from this \emph{that in case II the total number of zeros of \(h_i(\omega)\) of the kind in question is}
\[2\mathsf{X}_a(n) + 2\mathsf{X}_d(n).\tag{21}\]

III. \(\Delta \equiv 0\), and at least one of the numbers \(b\), \(c \gtrless 0 \Mod{5}\).

First, if \(c \equiv 0\), we find \(eA \equiv d\) as before, and the first congruence (14) requires \((a - d) \gtrless 0 \Mod{5}\). On the other hand,
\[-\Delta \equiv (a + d)^2 - 4ad \equiv 0\]
plainly gives \(a \equiv d\), \emph{so that in case III there are no solutions if \(c \equiv 0\).} But for \(c \gtrless 0\) the congruences (14) give the two solutions:
\[\frac{\alpha}{\gamma} \equiv \frac{2(d - a)}{c}, \quad \equiv \frac{a - d}{2c} \text{ with } eA \equiv \sqrt{n}. \tag{22}\]
\emph{For \(\Delta \equiv 0\), \(c \gtrless 0, \Mod{5}\), we accordingly find a total of}
\[4\mathsf{X}_{\sqrt{n}}(n)\tag{23}\]
\emph{zeros of the kind sought.}

Finally, there remains:

IV. \(\Delta \equiv 0\), \(b \equiv c \equiv 0\), \(a \equiv d \equiv \sqrt{n}, \Mod{5}\).

With \(eA \equiv \sqrt{n}\), the congruences (11) are at once satisfied at all ten cusps \(\frac{\alpha}{\gamma}\) now at issue. Taking into account also the case of a perfect square \(n\), \emph{we thus find the following number of zeros:}
\[20\mathsf{X}_{\sqrt{n}}(n) - 10\varepsilon_n. \tag{24}\]

\SecHead{\SecMark{2-4-6-s6}{§ 6. Summary of the results at the cusps of the polygon}}{§ 6.}{Summary of the results at the cusps of the polygon.}
As already indicated, the two sums of divisors \(\mathsf{X}_1(n)\) and \(\mathsf{X}_2(n)\) used in the preceding section can be expressed in terms of \(\Phi\), \(\Psi\), \(\Psi_{\pm 1}\). We shall look at these formulas before arranging the results of the last two sections so that they can be seen at a glance. Written a little more fully than above, the definition of the two \(\mathsf{X}_\nu\) is:
\[\left\{\begin{aligned} \mathsf{X}_1(n) &= \sum_{A < \sqrt{n},\ A \equiv \pm 1} A + \frac{1}{4}\varepsilon_n\sqrt{n}\left\{1 + \left(\frac{\sqrt{n}}{5}\right)\right\}, \\ \mathsf{X}_2(n) &= \sum_{A < \sqrt{n},\ A \equiv \pm 2} A + \frac{1}{4}\varepsilon_n\sqrt{n}\left\{1 - \left(\frac{\sqrt{n}}{5}\right)\right\}. \end{aligned}\right. \tag{1}\]
\NFolio{II}{229}Now the definitions of the symbols \(\Phi\), \(\Psi\) on the one hand and \(\Psi_{\pm 1}\) on the other give at once the formulas:
\[\Phi(n) - \Psi(n) = 2\sum_{A < \sqrt{n}} A + \varepsilon_n\sqrt{n}, \tag{2}\]
\[\Psi_{+1}(n) - \Psi_{-1}(n) = 2\sum_{A < \sqrt{n}}\left(\frac{A}{5}\right)A + \varepsilon_n\sqrt{n} \cdot \left(\frac{\sqrt{n}}{5}\right), \tag{3}\]
and by adding and subtracting these we plainly get at once the numbers \(4\mathsf{X}_1(n)\) and \(4\mathsf{X}_2(n)\), respectively. Accordingly, we have
\[4\mathsf{X}_\nu(n) = \Phi(n) - \Psi(n) + \Psi_{\left(\frac{\nu}{5}\right)} - \Psi_{-\left(\frac{\nu}{5}\right)}, \tag{4}\]
which gives the desired expression. With it we shall remove the \(\mathsf{X}_\nu\) altogether from the final results. Notice also that among \(\Phi\), \(\Psi\), \(\Psi_{\pm 1}\) there is a relation, which we very easily find to be
\[\Phi(n) + \Psi(n) = \Psi_{+1}(n) + \Psi_{-1}(n).\tag{5}\]
We use it throughout what follows to give the results the simplest possible form.

We shall now set out in a table the number of zeros considered in the preceding section, and in each case put beside it on the right the number of points of discontinuity, counted with multiplicity, as given by \Go{en-2-4-6-s4}{§ 4}. We also separate the two cases \(\left(\frac{n}{5}\right) = -1\) and \(\left(\frac{n}{5}\right) = +1\), and note that by \(\Delta \equiv 4n - (a + d)^2\) the former case necessarily has \(\Delta \gtrless 0\). A few easy intermediate calculations give:
\[\text{I.}\quad \left(\frac{n}{5}\right) = -1, \quad \Delta \equiv \pm 1, \Mod{5}\]
\[c \gtrless 0, \quad 2\Phi - 2\Psi, \quad 2\Phi, \tag{6}\]
\[c \equiv 0, \quad \Phi - \Psi, \quad \Phi + \Psi \tag{7}\]

\ShortRule
\noindent \[\text{II.}\quad \left(\frac{n}{5}\right) = +1, \quad \Delta \equiv \pm 1, \Mod{5}\]
\[c \gtrless 0, \quad 2\Phi - 2\Psi + 2\Psi_{-\left(\frac{\sqrt{n}}{5}\right)} - 2\Psi_{\left(\frac{\sqrt{n}}{5}\right)}, \quad 2\Phi, \tag{8}\]
\[c \equiv 0, \quad \Phi - \Psi + \Psi_{-\left(\frac{\sqrt{n}}{5}\right)} - \Psi_{\left(\frac{\sqrt{n}}{5}\right)}, \quad 2\Psi_{\left(\frac{\sqrt{n}}{5}\right)} \tag{9}\]

\ShortRule
\noindent \NFolio{II}{230}\[\text{III.}\quad \left(\frac{n}{5}\right) = +1, \quad \Delta \equiv 0, \Mod{5}\]
\[b \gtrless 0, \quad c \equiv 0, \quad \text{no zeros}, \quad 2\Psi_{-\left(\frac{\sqrt{n}}{5}\right)}, \tag{10}\]
\[c \gtrless 0, \quad \Phi - \Psi + \Psi_{\left(\frac{\sqrt{n}}{5}\right)} - \Psi_{-\left(\frac{\sqrt{n}}{5}\right)}, \quad 2\Phi, \tag{11}\]
\[\begin{gathered} b \equiv c \equiv 0, \quad 5\Phi - 5\Psi + 5\Psi_{\left(\frac{\sqrt{n}}{5}\right)} - 5\Psi_{-\left(\frac{\sqrt{n}}{5}\right)} - 10\varepsilon_n, \\ 2\Psi_{-\left(\frac{\sqrt{n}}{5}\right)} \end{gathered} \tag{12}\]

As for the proofs of these formulas, a few remarks will do. If \(n\) is a non-residue, then \(A\) and \(D\) have different quadratic characters, so formula (19) \Go{en-f-II-227}{p. 227} gives \(4\mathsf{X}_1 + 4\mathsf{X}_2\) in this case; but that is \(2\Phi - 2\Psi\). Formula (7) is settled in the same way. If both \(\Delta\) and \(n\) are quadratic residues, then by \(-(a + d)^2 \equiv \Delta + n\) we must have \(a + d \equiv 0\) and hence \(\sqrt{\Delta} \equiv \pm 2\sqrt{n}\); thus (8) follows by (4) from (19) \Go{en-f-II-227}{p. 227}. If, in addition, \(c \equiv 0\), then \(ad \equiv n\) gives the values \(a \equiv -d \equiv \pm 2\sqrt{n}\) for \(a\) and \(d\), so (9) follows from (21) \Go{en-f-II-228}{p. 228} and (19) \Go{en-f-II-223}{p. 223}. For the three remaining formulas (10) to (12), one need only note, for instance, that when \(\Delta \equiv c \equiv 0\), we must have \(a \equiv d \equiv \pm\sqrt{n}\).

Next, let \(\nu\) denote the excess of the number of points of discontinuity over the number of zeros at the twelve cusps of the polygon, both counted with multiplicity. In the cases \(\Delta \equiv \pm 2\), this number \(\nu\) is then given directly by the number of points of discontinuity calculated in \Go{en-2-4-6-s4}{§ 4}; for \(\Delta \equiv 0\), \(\pm 1\) we must in each case subtract one from the other of the two numbers standing side by side in formulas (6) to (12) above. This greatly reduces the number of distinct cases. Indeed, taking (5) into account, we find:
\[\Delta \equiv \pm 2; \quad \nu = 2\Phi(n), \tag{13}\]
\[\left(\frac{n}{5}\right) = -1, \quad \Delta \equiv \pm 1; \quad \nu = 2\Psi(n), \tag{14}\]
\[\left(\frac{n}{5}\right) = +1, \quad \Delta \equiv \pm 1; \quad \nu = -2\Phi(n) + 4\Psi_{\left(\frac{\sqrt{n}}{5}\right)}(n), \tag{15}\]
\[\Delta \equiv 0, \quad b \text{ or } c \gtrless 0; \quad \nu = 2\Psi_{-\left(\frac{\sqrt{n}}{5}\right)}(n), \tag{16}\]
\[\Delta \equiv 0, \quad b \equiv c \equiv 0; \quad \nu = -10\Phi(n) + 12\Psi_{-\left(\frac{\sqrt{n}}{5}\right)}(n) + 10\varepsilon_n. \tag{17}\]
We might add just one remark here: \NFolio{II}{231}for \(\Delta \equiv \pm 2\), \(c\) is necessarily relatively prime to 5. --- This brings the investigation of the functions \(h_i(\omega)\) at the twelve inequivalent cusps of the polygon to the conclusion we wanted.

\SecHead{\SecMark{2-4-6-s7}{§ 7. The system of class number relations of level five. The class number relations of level three}}{§ 7.}{The system of class number relations of level five. The class number relations of level three.}
The integer \(\nu\) that we have just defined as the excess of the number of points of discontinuity at the cusps of the polygon over the number of zeros there for a given \(h_i(\omega)\) must be identical to the number \(\nu\), expressed in \Go{en-2-4-6-s3}{§ 3}, of zeros of \(h_i(\omega)\) in the interior of the polygon, counted with multiplicity. After all, the \(h_i(\omega)\) are modular functions of level five. Equating the two expressions found in different ways for the same number \(\nu\), we now get \emph{the class number relations of level five}, whose derivation was the object of our investigation.

These relations take their simplest form for quadratic non-residues \(n\), where we shall also distinguish \(n \equiv 2\) and \(n \equiv 3\). As we have already remarked in passing, there are only \emph{three} relations in either case. To write them down, all we now have to check is when \(\Delta\) is a residue and when it is a non-residue. \emph{For \(n \equiv 2\) we find:}
\[\left\{\begin{aligned} 3\sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n), \\ 3\sum_{\varkappa \equiv \pm 1} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n), \\ 2\sum_{\varkappa \equiv \pm 2} \mathsf{H}(4n - \varkappa^2) &= 2\Psi(n), \end{aligned}\right. \tag{1}\]
\emph{followed for \(n \equiv 3\) by these three relations:}
\[\left\{\begin{aligned} 3\sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n), \\ 2\sum_{\varkappa \equiv \pm 1} \mathsf{H}(4n - \varkappa^2) &= 2\Psi(n), \\ 3\sum_{\varkappa \equiv \pm 2} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n). \end{aligned}\right. \tag{2}\]

If we are to recover the class number relations of level one by combining relations (1) or (2), we must keep in mind that in \Go{en-2-4-6-s3}{§ 3} we counted every \(\varkappa\) divisible by 5 twice. If we want to count them only once, the left-hand sides of the first equations in (1) and (2) need a factor of 2 as well. If, then, for example in case (1), we \NFolio{II}{232}multiply the second and third equations by 2 and 3, respectively, and add them to the first, we do indeed get \(6\sum \mathsf{H}(4n - \varkappa^2)\) on the left and \(6\Phi + 6\Psi\) on the right, as the class number relation of level one requires.

For non-residues \(n\) it makes no difference if, in place of the inequalities \(-2\sqrt{n} < \varkappa < 2\sqrt{n}\) that have held so far, we now prescribe again, as in the preceding chapter,
\[-2\sqrt{n} \leqq \varkappa \leqq +2\sqrt{n}\tag{3}\]
as the interval for the integer \(\varkappa\). For perfect squares \(n\), on the other hand, this matters in the cases \(\Delta \equiv 0\), that is, for formulas (15) and (16) \Go{en-f-II-217}{p. 217}. Here, in agreement with \Go{en-f-II-182}{p. 182}, we set:
\[\mathsf{H}(0) = -\frac{1}{12}, \quad \mathsf{H}_{+1}(0) = 0, \quad \mathsf{H}_{-1}(0) = 0. \tag{4}\]
Formulas (15) \Go{en-f-II-217}{p. 217} will then still hold unchanged. But when formula (16) \Go{en-f-II-217}{p. 217} is referred to the interval (3), the term \(10\varepsilon_n\) must plainly be added on the right; it will exactly cancel the \(10\varepsilon_n\) on the right of (17) \Go{en-f-II-230}{p. 230}. \emph{Thus, in the case \(n \equiv +1\), we first find these four distinct class number relations in all:}
\[\left\{\begin{aligned} &60\sum_{\varkappa \equiv \pm 2} \mathsf{H}\left(\frac{4n - \varkappa^2}{25}\right) = -10\Phi(n) + 12\Psi_{-1}(n), \\ &5\sum_{\varkappa \equiv \pm 2} \mathsf{H}_{+1}(4n - \varkappa^2) = 5\sum_{\varkappa \equiv \pm 2} \mathsf{H}_{-1}(4n - \varkappa^2) = 2\Psi_{-1}(n), \\ &3\sum_{\varkappa \equiv \pm 1} \mathsf{H}(4n - \varkappa^2) = 2\Phi(n), \\ &2\sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) = -2\Phi(n) + 4\Psi_{+1}(n). \end{aligned}\right. \tag{5}\]
\emph{To these we add the relations for the case \(n \equiv 4 \Mod{5}\):}
\[\left\{\begin{aligned} &60\sum_{\varkappa \equiv \pm 1} \mathsf{H}\left(\frac{4n - \varkappa^2}{25}\right) = -10\Phi(n) + 12\Psi_{+1}(n), \\ &5\sum_{\varkappa \equiv \pm 1} \mathsf{H}_{+1}(4n - \varkappa^2) = 5\sum_{\varkappa \equiv \pm 1} \mathsf{H}_{-1}(4n - \varkappa^2) = 2\Psi_{+1}(n), \\ &3\sum_{\varkappa \equiv \pm 2} \mathsf{H}(4n - \varkappa^2) = 2\Phi(n), \\ &2\sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) = -2\Phi(n) + 4\Psi_{-1}(n). \end{aligned}\right. \tag{6}\]

\NFolio{II}{233}The second formula in (5) or (6) has led to an interesting law of number theory. In calculating \(\nu\) arithmetically in this case we had to distinguish whether \(b\) (or \(c\)) was a residue or a non-residue modulo 5 (cf. formula (15) \Go{en-f-II-217}{p. 217}). The function-theoretic calculation of \(\nu\) gave the same numerical value in both cases. Hence the theorem: \emph{If, among all the \(\mathsf{H}(\Delta)\) classes of a determinant \(-\Delta\) divisible by \(5\), we first set aside the classes whose divisor is divisible by \(5\), half of the remaining classes have character \(\left(\frac{P}{5}\right) = +1\) and the other half have character \(\left(\frac{P}{5}\right) = -1\).}

Under these circumstances we shall, moreover, get 60 times the left-hand side of the class number relation of level one from (5) (or (6)) by multiplying the second, third, and fourth equations by 24, 20, and 15, respectively, and adding them to the first. Indeed, on the right we then find, as we must (using (5) \Go{en-f-II-229}{p. 229}):
\[-10\Phi + 12\Psi_{-1} + 48\Psi_{-1} + 40\Phi - 30\Phi + 60\Psi_{+1} = 60(\Phi + \Psi).\]

For comparison, let us note that in Mr. Gierster’s original formulas (Math. Ann. vol. 17) the summation letter \(\varkappa\) in the class number sums is restricted to positive values. The sums are therefore always exactly half as large as those on the left-hand sides of relations (1), (2) and (5), (6). This is why these formulas agree fully with Gierster’s relations only after we divide by 2 everywhere on the right. Let us rewrite Gierster’s results for \(n\) divisible by 5 (which we shall not go into in detail) so that \(\varkappa\), just as in the formulas so far, is to run over both positive and negative values alike. \emph{These, then, are the two relations:}
\[\left\{\begin{aligned} &\sum_{\varkappa \equiv \pm 0} \mathsf{H}_{+1}(4n - \varkappa^2) = 2\Phi(m) + 4\Phi\left(\frac{n}{25}\right) + 4\Psi\left(\frac{n}{25}\right), \\ &\sum\left(\frac{\varkappa}{5}\right)\mathsf{H}(4n - \varkappa^2) = 2\sigma(n), \end{aligned}\right. \tag{7}\]
\emph{that Mr. Gierster found for \(n\) divisible by \(5\).} Here we set \(n = 5^\mu m\), \(m \gtrless 0 \Mod{5}\), and \(\Phi(\nu)\), \(\Psi(\nu)\) are to mean zero whenever \(\nu\) is not an integer. In the second relation \(\varkappa\) is to run through all positive and negative integers for which the argument of \(\mathsf{H}\) is positive, and finally Mr. Gierster defines the symbol \(\sigma(n)\) by: \NFolio{II}{234}\[\sigma(n) = -\sum\left\{\left(\frac{A}{5}\right) + \left(\frac{D}{5}\right)\right\}A, \quad AD = n, \quad A < D.\]

Of the other relations Mr. Gierster calculated for the lowest levels, those of level \emph{three} are the most directly akin to those of level five. In our notation they are as follows:
\[\text{I.}\quad n \equiv -1, \Mod{3}\]
\[\left\{\begin{aligned} \sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) &= 2\Psi(n), \\ 2\sum_{\varkappa \equiv \pm 1} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n). \end{aligned}\right. \tag{8}\]
\[\text{II.}\quad n \equiv 1, \Mod{3}\]
\[\left\{\begin{aligned} 12\sum_{\varkappa \equiv \pm 1} \mathsf{H}\left(\frac{4n - \varkappa^2}{9}\right) &= 4\Psi(n) - 2\Phi(n), \\ 4\sum_{\varkappa \equiv \pm 1} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n) + 4\Psi(n), \\ 2\sum_{\varkappa \equiv \pm 0} \mathsf{H}(4n - \varkappa^2) &= 2\Phi(n). \end{aligned}\right. \tag{9}\]

One last point deserves particular notice, in contrast to level one: the numbers \(\mathsf{H}(\Delta)\) can be calculated recursively from the relations of a single higher level; \emph{thus the five formulas} (8) \emph{and} (9) \emph{already contain a complete definition of the symbols \(\mathsf{H}(\Delta)\).} To do the calculation, each time we express the highest term on the left-hand side of the particular formula in (8) and (9) (that is, the one with the smallest possible \(\varkappa\) in magnitude) in terms of the other terms and the right-hand side. We have to distinguish the number \(\Delta\) modulo 12: for \(\Delta \equiv 0\), 11 we must use the third relation in (8), (9), and for \(\Delta \equiv 3\), 4, 7, 8, the fourth, fifth, second, and first, respectively. In this way we can easily calculate a long series of initial values \(\mathsf{H}(\Delta)\) and use the numbers we find for fresh checks of all the class number relations we have given.

\ShortRule
This brings the transformation theory of elliptic functions and its application to arithmetic to a close for the time being. How we should go on from here is \NFolio{II}{235}plain. For the general theory of modular correspondences (cf. \Go{en-f-II-154}{p. 154}), we shall have to bring in new points of view and new tools if, beyond the domain of the Hauptmoduln, we are to see our objects as simply as we now can in the theory of modular equations. But as we have already indicated, this calls for new general work in function theory that goes beyond the approach of part III. We shall return to this in part VI. For now, using the transformation and division quantities we have found in the meantime, we first complete the treatment of the fundamental problem of function theory for congruence groups, not yet fully settled in vol. I, though we do so by an indirect route.

\clearpage
\Drop{\Here-2-5-0}{2}{V. Analytic treatment of the fundamental problem of function theory for the congruence groups}
\UnitStart{2-5-1}{3}{V, 1. Introduction to the theory of elliptic normal curves Cₙ of order n}{4}
\NFolio{II}{236}\PartHead{Part V.}{Analytic treatment of the fundamental problem of function theory for the congruence groups.}
\ChapNo{Chapter 1.}\ChapTitle{Introduction to the theory of elliptic normal curves \(C_n\) of order \(n\).}
In solving the fundamental problem of function theory in the third part, even after restricting ourselves to the congruence groups, we had by no means reached the same degree of generality in our results as in our group-theoretic investigations at the close of the second part. Direct deductions from Riemann's theory of algebraic functions alone still did not give us tools that went far enough at the higher levels; and we promised that only the theory of division and transformation developed above would enable us to reach the goal we had in mind. Indeed, these two operations have now become a rich source for constructing modular functions of higher level from those of lower level and from doubly periodic functions, and to reach the goal still before us we shall need to pick out only a very small part of all the quantities that arise in this way.

In making this choice and deciding what course to follow, we shall be guided by our plan to put the \emph{elliptic normal curves of order \(n\)}\Fn{Cf. I, \Go{en-f-I-567}{p. 567}; cf. also, once more, the reference on p. 23 of this volume.} at the center of a first part of our new discussion. This is one of several possible \NFolio{II}{237}routes, and it will be up to us to show by the results how well it serves. For now, though, let the following two considerations guide our use of elliptic normal curves. In studying the normal curves we assume that, besides the quantities \(\omega_1\), \(\omega_2\), we mean for the time being to work also with the variable \(u\) (that is, with the integral of the first kind); and indeed we shall see how useful \(u\) is even for questions in the pure theory of modular functions if we wish to answer them analytically. The second point is this: if we present the study we are about to make of certain doubly periodic functions of level one or higher (cf. \Go{en-f-II-5}{p. 5}) in the guise of a theory of elliptic normal curves, our aim is first of all the familiar one of using the language of geometry to give a series of ideas an organic structure, a structure that matters to us.

For our purposes, in any case, this is only an \emph{introduction} to the theory of elliptic normal curves. We cannot go into the fully developed geometric theory of these curves at length, and in particular we shall leave aside the use of normal curves to build up the theory of doubly periodic functions systematically. Even so, at the close of the chapter we do want to sketch briefly in what sense the study of division and transformation of order \(n\) might be tied to the elliptic normal curve of order \(n\).

\SecHead{\SecMark{2-5-1-s1}{§ 1. The definition of the elliptic normal curve of order n and its single-valued transformations into itself}}{§ 1.}{The definition of the elliptic normal curve of order \(n\) and its single-valued transformations into itself.}
In vol. I, \Go{en-f-I-568}{p. 568}, we already gave a preliminary definition of the elliptic normal curve of order \(n\), starting from the plane curve of order three and genus \(p = 1\) and using Brill and Noether's definitions; but it will be well to take one more step back here. Let us start, say, with the three variables \(u\), \(\omega_1\), \(\omega_2\). \emph{With \(\omega_1\), \(\omega_2\) held fixed}, we picture the plane of the complex quantity \(u\) divided into the parallelograms belonging to \(\omega_1\), \(\omega_2\), and for the moment map a single one of these parallelograms by any corresponding doubly periodic function of degree \(m\) and level one onto an \(m\)-sheeted Riemann surface of genus \(p = 1\), which we call \(F_m\) in the usual way (cf. I, \Go{en-f-I-536}{p. 536} ff.).

Choose now any system of \(n\) points on the surface \(F_m\). By I, \Go{en-f-I-551}{p. 551}, there are then exactly \((n - 1)\) linearly independent \NFolio{II}{238}\(n\)-valent algebraic functions on the surface that become infinite to first order at each of the \(n\) places indicated. More precisely, any algebraic function on \(F_m\) that either becomes infinite to first order or remains finite at each of those \(n\) places, but is everywhere else finite on \(F_m\), can be expressed linearly in \((n - 1)\) particular functions of this kind. These are to be chosen linearly independent. If we now take them as Cartesian coordinates in a space \(R_{n-1}\) of \((n - 1)\) dimensions (cf. I, \Go{en-f-I-556}{p. 556} ff.), they put the surface \(F_m\) into one-to-one correspondence with a curve \(C_n\) of order \(n\) that spans \(R_{n-1}\), and this is precisely our elliptic normal curve.

But to bring in homogeneous coordinates at once, we return to the variable \(u\) and, following I, \Go{en-f-I-157}{p. 157}, write the \((n - 1)\) linearly independent functions just chosen on \(F_m\) as so many quotients of \(\sigma\)-products of \(n\) factors, with the same product in every denominator. We then set the one denominator product alongside the \((n - 1)\) numerator products as the \(n\)th, \emph{so that the formulas}
\[x_i = C_i\prod_{k=1}^n \sigma(u - a_{ik}), \quad i = 1, 2, \ldots, n\tag{1}\]
\emph{give us the homogeneous coordinates we want for the space \(R_{n-1}\).} Here the \(C_i\) are quantities independent of \(u\), and the sum
\[s = \sum_{k=1}^n a_{ik}, \tag{2}\]
which we call the sum of the residues of the product \(x_i\), has a value independent of \(i\), determined up to integral multiples of the periods by the choice of those \(n\) places on the surface \(F_m\). \emph{If we now let \(u\) sweep over a single period parallelogram, the point \(x_i\) in the space \(R_{n-1}\) defined by} (1) \emph{traces out exactly the whole of the closed normal curve \(C_n\)}\Fn{This is the setup from which Mr. Klein originally started in his note \emph{“Über unendlich viele Normalformen des elliptischen Integrals erster Gattung”}, presented to the Munich Academy on July 3, 1880 (reprinted in Math. Ann. vol. 17); a fuller account of this setup is given in Klein's paper often cited in the preceding part under the short title “Normalcurven,” which is the basis for what we say here and in what follows.}.

In homogeneous coordinates, the Riemann–Roch \NFolio{II}{239}theorem on the number of linearly independent functions with those \(n\) points of discontinuity chosen at the outset takes the following remarkable form: \emph{Every \(\sigma\)-product of \(n\) factors with sum of the residues \(s\), which we may call \(x'\), can be expressed as a linear homogeneous combination of the \(n\) linearly independent \(\sigma\)-products \(x_i\):}
\[x' = \alpha_1x_1 + \alpha_2x_2 + \cdots + \alpha_nx_n, \tag{3}\]
\emph{where the coefficients \(\alpha_i\) are independent of \(u\)}\Fn{If the sum of the residues of \(x'\) agrees with \(s\) only up to integral multiples of the periods, then by I, \Go{en-f-I-157}{p. 157}, the \(x'\) are linear functions of the \(x_i\) of the form (3) only after they have been multiplied by a certain exponential factor.}. The theorem in this form, which we shall use again and again, was stated by Mr. Hermite long before Riemann and Roch arrived at the general theorem, and for that reason we shall call it Hermite's theorem\Fn{See Hermite's letter to Jacobi of August 1844 in Crelle's Journal, vol. 32, or again in Jacobi's gesammelte Werke, vol. II, p. 102.}. Of course, the theorem was originally proved by purely analytic means. The proof followed simply from the fact that, in the series expansion of the most general \(\vartheta\)-function of order \(n\) with a given sum of the residues, the first \(n\) coefficients remain completely arbitrary, while they uniquely determine all the ones that follow.~---

Clearly, the numerical value of the sum of the residues \(s\) need be taken only up to integral multiples of the periods \(\omega_1\), \(\omega_2\), which, as we have already said, are fixed. But even if we restrict \(s\) to a period parallelogram, there are still infinitely many normal curves \(C_n\) as \(s\) varies, and we must look more closely at the relation between them.

For this purpose let us start from the \emph{most general rational transformation of the Riemann surface \(F_m\) into itself} and note that the integral of the first kind \(u\) must then undergo an affine linear substitution:
\[u' = bu + c.\]
It is easy to give a complete account of the coefficients \(b\), \(c\) that occur here, and this is an important task that we must settle first.

If we let \(u\) describe a period path on \(F_m\), so must \(u'\); that is, the equations
\[b\omega_1 = -\delta\omega_1 + \beta\omega_2, \quad b\omega_2 = \gamma\omega_1 - \alpha\omega_2\]
must hold, where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are for the moment four otherwise unspecified \NFolio{II}{240}integers. For these two equations to hold together, it is necessary that
\[b^2 + \varkappa b + (\alpha\delta - \beta\gamma) = 0, \quad (\varkappa = \alpha + \delta), \tag{4}\]
so that \(b\) is a root of a quadratic equation with integral coefficients and leading coefficient 1. But precisely the same demand must be made of \(b^{-1}\), since conversely \(u\) will describe period paths when \(u'\) does; accordingly,
\[\alpha\delta - \beta\gamma = 1, \quad b = \frac{-\varkappa \pm \sqrt{\varkappa^2 - 4}}{2}. \tag{5}\]
Take first the case \(\gamma = 0\). Then
\[\varkappa = \mp 2, \quad b = \pm 1, \quad u' = \pm u + c, \tag{6}\]
while \(\omega\) is subject to no restriction. If, on the other hand, \(\gamma \gtrless 0\), we get the particular value
\[\omega = \frac{\alpha + b}{\gamma}\]
for the period ratio. But if the point \(\omega\) indicated here is to lie in the upper half-plane of \(\omega\), \(b\) must not be real, so in this second case, \(\gamma \gtrless 0\), we need only pursue the two possibilities \(\varkappa = 0\) and \(\varkappa = \pm 1\). They give the following two particular sets of formulas:
\[\varkappa = 0, \quad b = \pm i, \quad u' = \pm iu + c, \quad \omega = \frac{\alpha \pm i}{\gamma}, \tag{7}\]
\[\begin{gathered} \varkappa = \pm 1, \quad b = \pm\varrho, \quad \pm\varrho^2, \quad u' = \pm\varrho u + c, \quad \pm\varrho^2u + c, \\ \omega = \frac{\alpha \pm \varrho^{\pm 1}}{\gamma}. \end{gathered} \tag{8}\]
These last two cases can therefore occur only when the invariant \(g_3\) or \(g_2\) is zero, that is, only in the harmonic or the equianharmonic case, respectively (cf. I, \Go{en-f-I-12}{p. 12}).

On the other hand, let us check that all the formulas \(u' = bu + c\) found so far, with \(c\) left entirely arbitrary, really do give transformations of the surface \(F_m\) into itself. For this purpose apply the substitution of \(u\) in question to a single period parallelogram. You will find that, apart from a “permitted modification”\Fn{This expression has the same sense and the same function-theoretic meaning here as in the second part (cf., for example, I, \Go{en-f-I-280}{p. 280}).}, the parallelogram is transformed exactly into itself. In the two particular cases of formulas (7) and (8), it is convenient to choose the primitive pair of periods \NFolio{II}{241}so that the period parallelogram is equilateral and has angles \(\frac{\pi}{2}\) in the first case and \(\frac{\pi}{3}\), \(\frac{2\pi}{3}\) in the second.

If we now go straight back from the period parallelogram, or from the surface \(F_m\), to the normal curve, we get the theorem: \emph{The elliptic normal curve \(C_n\) allows infinitely many single-valued transformations into itself; in general these are the transformations that have the transcendental form}
\[u' = \pm u + c;\tag{9}\]
\emph{in the harmonic and equianharmonic cases, however, the substitutions}
\[u' = \pm iu + c \text{ \emph{or} } u' = \pm\varrho^{\pm 1}u + c\tag{10}\]
\emph{are added to} (9)\emph{; the constant \(c\) is left undetermined throughout.}

The preceding discussion now answers precisely the question of how the normal curves corresponding to the different values of the sum of the residues \(s\) are related when the period ratio \(\omega_1 : \omega_2\) is the same. Keeping the notation of formulas (1) and (2), let us make the transformation \(u' = u + c\), choosing \(c\) in this particular case from \(nc = s\) and setting \(a_{ik} - c = a_{ik}'\). Then, by the general theorems on the functions of the surface \(F_m\), the quantities
\[x_i' = C_i\prod_{k=1}^n \sigma(u' - a_{ik}) = C_i\prod_{k=1}^n \sigma(u - a_{ik}')\tag{11}\]
are proportional to homogeneous integral rational functions \(G_i(x_1, x_2, \ldots)\) of the original \(x_i\). On the other hand, the \(x_i'\), as we see, are \(\sigma\)-products with sum of the residues zero, \(\sum_{k=1}^n a_{ik}' = 0\). If we now think of the coordinate system as fixed, \emph{the transformation of the normal curve into itself indicated by \(u' = u + c\) is represented by}
\[x_1' : x_2' : \cdots : x_n' = G_1(x_i) : G_2(x_i) : \cdots : G_n(x_i),\]
\emph{and so the change we have made in the sum of the residues comes down to this transformation.}

This also shows that there is no real loss of generality if we choose a particular value for the sum of the residues (2) from the start; \emph{so from now on let us prescribe, say, the value zero for it.}

Among the transformations of the normal curve \(C_n\) into itself there are always some that are quite simply \emph{collineations}. To find them, we apply \(u' = \pm u + c\) and get, to begin with, as the sum of the residues \NFolio{II}{242}of the resulting \(x_i'\) the value \(\mp nc\), since of course \(\sigma(-u) = -\sigma(u)\) and the sum of the residues of the \(x_i\) was to be zero. If \(\mp nc\) is now an integral combination of the periods, we can, by giving the \(x_i'\) a common exponential factor (cf. I, \Go{en-f-I-157}{p. 157}), express them once more as \(\sigma\)-products with \(s = 0\). Only in this case, but always then, can we set the \(x_i'\) proportional to \(n\) linear homogeneous combinations of the original \(x_i\). Let us therefore write \(nc = \lambda\omega_1 + \mu\omega_2\) (where we can clearly restrict the integers \(\lambda\), \(\mu\) to the range \(0,\penalty300  1,\penalty300  \ldots,\penalty300  (n - 1)\)). We then have the theorem: \emph{The elliptic normal curve of order \(n\) is carried into itself by \(2n^2\) collineations of the space \(R_{n-1}\), corresponding to the \(2n^2\) substitutions}
\[u' = \pm u + \frac{\lambda\omega_1 + \mu\omega_2}{n};\tag{12}\]
\emph{these are the only such collineations if neither \(g_2\) nor \(g_3\) vanishes}\Fn{If \(g_3\) or \(g_2\) vanishes, the number of collineations of \(C_n\) into itself clearly rises to \(4n^2\) or \(6n^2\), respectively. We already had occasion to use the latter case for \(n = 3\) in I, \Go{en-f-I-686}{p. 686} ff.}. These collineations form a group \(G_{2n^2}\), in which the \(G_{n^2}\) considered above (\Go{en-f-II-3}{p. 3} ff.) is a normal subgroup of index two\Fn{Further investigations on the geometric side of the single-valued transformations (9) of \(C_n\) into itself have been made in particular by Mr. Segre. For example, he takes a closer look at the ruled surfaces of order \((n - 2)\) in \(R_{n-1}\) whose generators are the straight lines joining pairs of points of \(C_n\) assigned to each other by the transformation under consideration. In the case \(n = 4\) each transformation gives a ruled surface of degree 2 on which \(C_n\) lies. For the details, though, cf. Segre's paper cited in I, \Go{en-f-I-568}{p. 568}. We cannot go into the numerous investigations along the same lines by other geometers. We may add, however, that the collineations of the curve of order 3 into itself first appear in Klein's paper \emph{“Über eine geometrische Repräsentation der Resolventen algebraischer Gleichungen”}, Math. Ann. vol. 4 (1871); cf. in particular p. 353 ff. Next in this line comes Harnack's article \emph{Über die Darstellung der Raumcurve vierter Ordnung erster Species durch doppeltperiodische Functionen}, Math. Ann. vol. 12 (1877).}.

\SecHead{\SecMark{2-5-1-s2}{§ 2. Geometric conclusions about the normal curves Cₙ from the method of projection}}{§ 2.}{Geometric conclusions about the normal curves \(C_n\) from the method of projection.}
In vol. I, \Go{en-f-I-560}{p. 560} ff., we mentioned, for normal curves of arbitrary genus \(p\), a kind of geometric deduction known as the method of projection and section, used in particular \NFolio{II}{243}by the modern Italian geometers. By reasoning in this way we shall have no difficulty drawing a number of conclusions about elliptic normal curves.

For fixed values of \(\omega_1\), \(\omega_2\) (or, better still, for given \(g_2\), \(g_3\)), from the projective point of view there is essentially just one normal curve \(C_n\) spanning \(R_{n-1}\), in the sense of the preceding section. Now project \(C_n\) from a point of \(R_{n-1}\) onto a plane of \(R_{n-1}\) that does not pass through this point, or, more precisely, onto a linear space \(R_{n-2}\) of \((n - 2)\) dimensions lying in \(R_{n-1}\) and not containing the center of projection. We must distinguish two cases, according as the center of projection lies on \(C_n\) itself or not. \emph{In the first case, the projection is the normal curve \(C_{n-1}\) of \(R_{n-2}\); in the second, it is an elliptic curve \(C_n\) of order \(n\) in the space \(R_{n-2}\).}

We can easily give this operation an analytic basis and so prove the theorem just stated. Let us choose the coordinate polyhedron of the \(x_i\) so that the center of projection falls at the vertex
\[x_1 = x_2 = \cdots = x_{n-1} = 0,\]
while the opposite face \(x_n = 0\) is to be the projection base \(R_{n-2}\). The projection then consists simply in dropping the \(n\)th variable \(x_n\) and reading the others as homogeneous coordinates in \(R_{n-2}\). If the vertex chosen as the center of projection lies on \(C_n\) and the value of the integral there is \(u = a\), the first \((n - 1)\) \(\sigma\)-products \(x_i\) have the factor \(\sigma(u - a)\) in common. When we read their ratios as homogeneous coordinates in \(R_{n-2}\), we can therefore cancel the common factor \(\sigma(u - a)\), and are indeed left with \(\sigma\)-products of only \((n - 1)\) factors. In the other case (when, that is, the center of projection does not lie on \(C_n\)), the \(x_1, \ldots, x_{n-1}\) remain \(\sigma\)-products of \(n\) factors and will therefore again map the period parallelogram of the \(u\)-plane onto a \(C_n\) of order \(n\) in \(R_{n-2}\).

In projecting from a point on the curve just now, we tacitly assumed, by the way, that it was not a multiple point of \(C_n\). If we continue to choose the center of projection on \(C_n\) in the same way, we can project \(C_{n-1}\) into \(C_{n-2}\) in \(R_{n-3}\), this \NFolio{II}{244}one into \(C_{n-3}\) in \(R_{n-4}\), and so on\Fn{These successive operations can, by the way, be combined into a single step. For example, we can take the first two projections together as \emph{one} projection of \(C_n\) from the edge of the polyhedron \(x_1 = x_2 = \cdots = x_{n-2} = 0\) onto the linear \(R_{n-3}\) given by \(x_{n-1} = x_n = 0\). Picture this in the example of \(C_4\): the edge of the tetrahedron we project from must be a secant of \(C_4\) if the projection of \(C_4\) onto the opposite edge is to give that edge doubly covered.}. In the end we come in this way to \(C_4\) in \(R_3\), to \(C_3\) in \(R_2\), and finally to the doubly covered line with four branch points (cf. I, \Go{en-f-I-568}{p. 568}). Now the following argument is geometrically evident: since the plane \(C_3\) of genus \(p = 1\) has neither arcs counted twice nor multiple points, neither can occur in \(C_4\) in \(R_3\), in \(C_5\) in \(R_4\), and so on. \emph{Thus the elliptic normal curve \(C_n\) in \(R_{n-1}\) has neither arcs counted twice nor multiple points of any kind.} We can of course also state this theorem analytically as a property of the \(\sigma\)-products \(x_i\) of \(n\) factors.

Let us pause for a moment over the case where projections from points off the curve are also made. In general we shall then get elliptic curves of order \(n\) in a space \(R_\nu\) of \(\nu < n - 1\) dimensions. Conversely, it is also quite easy to see (by looking at the corresponding \(\sigma\)-products) that every elliptic curve \(C_n\) of order \(n > \nu + 1\) lying in an \(R_\nu\) can be viewed as a projection of the one \(C_n\) of \(R_{n-1}\). In several respects these general elliptic curves in \(R_\nu\) of order \(> \nu + 1\) fall short in simplicity of the one normal \(C_{\nu+1}\) belonging to this space \(R_\nu\). First of all, there is nothing to rule out multiple points on these curves, and for \(\nu = 2\) such points necessarily occur. On the other hand, note that even when \(n = \nu + 2\), from the projective point of view itself there is no longer just one elliptic curve in \(R_\nu\), but infinitely many essentially different ones. A little further thought should justify this from the freedom to choose the center of projection in \(R_{\nu+1}\).~---

Finally, we can make good use of the method of projection in discussing an algebraic representation of the normal curve of order \(n\). To arrive at one, form the \(\frac{n(n + 1)}{2}\) quadratic combinations of the \(x_i\) and note that \NFolio{II}{245}they are \(\sigma\)-products of \(2n\) factors with sum of the residues zero. By Hermite's theorem, then, at most \(2n\) quantities among them can be linearly independent, and through these we can express the remaining \(\frac{n(n - 3)}{2}\) products \(x_ix_k\) linearly. \emph{Thus we get \(\frac{n(n - 3)}{2}\) linearly independent homogeneous relations of degree two among the \(x_i\); we shall interpret them as so many surfaces of degree two in \(R_{n-1}\), each containing the whole of \(C_n\).} In fact, below we shall get \(2n\) linearly independent \(\sigma\)-products of \(2n\) factors in just this way, after which we can write down the \(\frac{n(n - 3)}{2}\) quadratic relations at once. It is interesting to note already that not only are these relations linearly independent, as we have just indicated, \emph{but conversely any further quadratic relation is only a linear combination of those \(\frac{n(n - 3)}{2}\) equations.} This latter point, too, follows easily from the linear independence of the \(2n\) \(\sigma\)-products formed to begin with\Fn{The cubic, biquadratic, and other relations among the \(x\) could be treated in the same way.}.

By the method of projection we can now prove \emph{that the \(\frac{n(n - 3)}{2}\) surfaces of degree two just mentioned cut out the normal curve of order \(n\) and nothing else.} Indeed, suppose the surfaces have, besides \(C_n\), a further component \(C^{(n)}\) in common, and project from a point of \(C_n\). To describe what becomes of the surfaces of degree two, let us put the analytic deduction, which is easy to carry out, straight into geometric language. We take the \(\frac{n(n - 3)}{2}\) surfaces as members of a \(\frac{n^2 - 3n - 2}{2}\)-dimensional linear system of such surfaces, and in this system we find in particular a \(\frac{n^2 - 5n + 2}{2}\)-dimensional linear system of cones whose common vertex is the center of projection. These cones alone give, after projection, a system of \(\frac{(n - 1)(n - 4)}{2}\) linearly independent surfaces of degree two in \(R_{n-2}\), which, on our assumption, will in turn cut out the curve \(C_{n-1} + C^{(n-1)}\). Notice here that this last curve must in any event contain the entire projection of the intersection \(C_n + C^{(n)}\) of the surfaces of degree 2 in \NFolio{II}{246}\(R_{n-1}\), and that for this very reason, if a part \(C^{(n)}\) really occurs, an arc \(C^{(n-1)}\) must in any event occur as well. Repeat the very same argument until we come down to the space \(R_3\). Clearly, if an arc \(C^{(4)}\) were really to occur, two surfaces of degree two would now have to have more than a \(C_4\) in common. But we know that the elliptic normal \(C_4\) of \(R_3\) is the complete intersection of two surfaces of degree two, and this in turn proves our assertion above that the surfaces cut out \(C_n\) alone.

\SecHead{\SecMark{2-5-1-s3}{§ 3. The canonical coordinate system of C₃ and its generalization to Cₙ}}{§ 3.}{The canonical coordinate system of \(C_3\) and its generalization to \(C_n\).}
The significance of elliptic normal curves for the problems of division and transformation rests on the fact that we can choose especially characteristic coordinate systems to represent \(C_n\). We shall do well, then, to consider first a few of the customary coordinate systems for the plane \(C_3\), beginning with the familiar equation
\[\wp'^2 = 4\wp^3 - g_2\wp - g_3,\]
which we at once put in homogeneous form by introducing the homogeneous coordinates
\[x_1 : x_2 : x_3 = \wp' : \wp : 1:\tag{1}\]
\[x_1^2x_3 - 4x_2^3 + g_2x_2x_3^2 + g_3x_3^3 = 0.\FnM\tag{2}\]\FnT{If we go back to formulas (3) in I, p. 157, we see, by the way, that the \(x_i\) occurring here are proportional to certain \(\sigma\)-products of three factors, which gives us a formal link with the system of equations (1) in the section before last.}

Let us call the form we have just written for the equation of \(C_3\) the \emph{canonical} form, a name we extend to the coordinate system on which it is based. Before we go straight on to describe the geometric meaning of the canonical coordinate system, notice how closely the canonical form (2) is connected with the linear invariant theory of ternary cubic forms. A form of this kind, as we know, has two invariants, denoted by \(S\) and \(T\) after Aronhold, who discovered them. The first is of dimension four in the coefficients and the other of dimension six; their full expressions can be found, for example, in Salmon's Vorlesungen über \NFolio{II}{247}höhere ebene Curven. If we calculate the two invariants for the form (2), we get
\[S = -\frac{4}{27}g_2, \quad T = \frac{64}{27}g_3; \tag{3}\]
\emph{so, apart from numerical factors, the coefficients of our canonical equation are just the two Aronhold invariants themselves.} If we wish to rewrite equation (2) so that the coefficients involve only the absolute rational invariant \(J\), apply the transformation
\[x_1 : x_2 : x_3 = (g_3^{\frac{3}{2}} \cdot y_1) : (g_3g_2^{\frac{1}{2}} \cdot y_2) : (g_2^{\frac{3}{2}} \cdot y_3). \tag{4}\]
Equation (2) then takes the form
\[y_1^2y_3 - 4y_2^3 + \frac{27J}{J - 1}(y_2y_3^2 + y_3^3) = 0. \tag{5}\]

Here it is only the \emph{rational} invariants (cf. I, \Go{en-f-I-3}{p. 3} ff.) that occur in the coefficients of our equations (2) and (5). Keep this in mind as a contrast with what we shall do later, when we shall again meet \emph{irrational} invariants as coefficients of equations. Above all, though, let us draw at once the following conclusion from the rationality of the coefficients of (2): \emph{An arbitrarily given elliptic \(C_3\) can be represented by only one equation of canonical form;} for its coefficients are, after all, rational in those of the original equation. The next question is how many distinct linear transformations take a given general equation of \(C_3\) into canonical form. \emph{Clearly there are eighteen such transformations in all}\Fn{In the cases \(g_3 = 0\) and \(g_2 = 0\) there are clearly, by the same reasoning, 36 and 54 linear transformations, respectively, taking a general equation into canonical form.}, since eighteen collineations take \(C_3\) into itself.

This being so, the normal curve of order three must always have eighteen different canonical coordinate systems, all on an equal footing in that they arise from one of them by the collineations of \(G_{18}\). This by no means says that there are also eighteen distinct canonical coordinate \emph{triangles}; an individual triangle may very well be carried into itself by a \(G_\nu\) with \(\nu > 1\) contained in \(G_{18}\). It would be very easy to settle the details analytically; but a \NFolio{II}{248}geometric look at the canonical system will give us a better view still. We see at once that \(x_3 = 0\) is an \emph{inflection tangent} of our curve, with its point of contact at the vertex \(x_2 = x_3 = 0\), and that the \emph{harmonic polar} of this inflection point is given by \(x_1 = 0\). To see what the third side of the triangle means, cut \(C_3\) by the pencil of lines \(\varkappa_3x_2 - \varkappa_2x_3 = 0\) through this inflection point. Among these lines are four tangents to \(C_3\), whose parameters \(\varkappa_2\), \(\varkappa_3\), as we easily calculate, are determined by
\[\varkappa_3(4\varkappa_2^3 - g_2\varkappa_2\varkappa_3^2 - g_3\varkappa_3^3) = 0.\tag{6}\]
Thus, with I, \Go{en-f-I-17}{p. 17} ff. in mind, we see that \(x_2 = 0\) gives \emph{the linear polar of the inflection tangent \((\varkappa_3 = 0)\) with respect to the other three tangents} (6). Since a plane \(C_3\) of genus \(p = 1\) has nine inflection points, \emph{our geometric analysis gives a total of nine canonical coordinate triangles.} Each of them must therefore be left unchanged by a \(G_2\). This \(G_2\) can itself be recognized geometrically from the start: clearly the harmonic perspectivity (cf. I, \Go{en-f-I-709}{p. 709}) whose center is the inflection point \(x_2 = x_3 = 0\) and whose axis is the harmonic polar \(x_1 = 0\) must take both \(C_3\) and the coordinate triangle of the \(x_i\) into themselves.

The nine harmonic perspectivities of \(C_3\) into itself are clearly those operations of \(G_{18}\) that have the transcendental form \(u' = -u + c\). In particular, \(u' = -u\) belongs to the coordinate triangle (1), and algebraically this transformation is written very simply by changing the sign of \(x_1\) and leaving \(x_2\), \(x_3\) unchanged. The other nine transformations
\[u' = u + \frac{\lambda\omega_1 + \mu\omega_2}{3}\tag{7}\]
of \(C_3\) into itself, which on their own form a subgroup \(G_9\) of \(G_{18}\), will be represented in the \(x_i\) by linear substitutions whose nine coefficients (except, of course, for the identity \(u' = u\)) are all nonzero. It is easy to say more about these coefficients. We denote the \(\wp\)- and \(\wp'\)-functions of the particular argument (7) by \(\wp_{\lambda, \mu}(u)\) and \(\wp_{\lambda, \mu}'(u)\), and plainly we can set up the two equations
\[\wp_{\lambda, \mu}'(u) = \frac{a_1\wp'(u) + a_2\wp(u) + a_3}{c_1\wp'(u) + c_2\wp(u) + c_3}, \quad \wp_{\lambda, \mu}(u) = \frac{b_1\wp'(u) + b_2\wp(u) + b_3}{c_1\wp'(u) + c_2\wp(u) + c_3}, \tag{8}\]
where the \(a_i\), \(b_i\), \(c_i\) are coefficients independent of \(u\). To determine, for example, the \(b_i\), \(c_i\), note that \NFolio{II}{249}\[\wp_{\lambda, \mu}(u) \cdot \{c_1\wp'(u) + c_2\wp(u) + c_3\} - b_1\wp'(u) - b_2\wp(u) - b_3 = 0\tag{9}\]
must hold independently of \(u\). Now expand the left-hand side of (9) in a series in ascending powers of \(u\), using formulas I, \Go{en-f-I-149}{p. 149} (1) for \(\wp(u)\), \(\wp'(u)\), while for \(\wp_{\lambda, \mu}(u)\) we use the Taylor expansion
\[\wp_{\lambda, \mu}(u) = \wp_{\lambda, \mu} + u \cdot \wp_{\lambda, \mu}' + \frac{u^2}{2}\wp_{\lambda, \mu}'' + \frac{u^3}{6}\wp_{\lambda, \mu}''' + \cdots\tag{10}\]
\Fn{Cf. the notation for the division values introduced in the preceding part, \Go{en-f-II-12}{p. 12}.}. The coefficient of every power of \(u\) in the series that results for (9) must vanish identically. This gives linear equations for determining the \(b_i\), \(c_i\). Notice, moreover, that not only is the square of \(\wp'(u)\) integral and rational in \(\wp(u)\), \(g_2\), \(g_3\), but, above all, every higher derivative \(\wp''(u), \cdots\) can likewise be expressed integrally and rationally in \(\wp(u)\), \(\wp'(u)\), \(g_2\), \(g_3\). Clearly the same reasoning applies to the first equation (8), so that the coefficients \(a\), \(b\), \(c\) can be expressed as integral rational functions of \(g_2\), \(g_3\) and the two particular division values \(\wp_{\lambda, \mu}\), \(\wp_{\lambda, \mu}'\). All powers of \(\wp_{\lambda, \mu}'\) higher than the first, and all powers of \(\wp_{\lambda, \mu}\) higher than the third, can be eliminated (cf. formula (3) \Go{en-f-II-16}{p. 16}); once this calculation has been carried out, the coefficients of each of the equations (8) are uniquely determined up to a factor common to them all.

Carrying out the elementary calculation we have just outlined gives the following substitution, which we write at once in homogeneous form again:
\[\left\{\begin{aligned} \pi x_1' &= 8\wp_{\lambda\mu}'^2 \cdot x_1 - 4\wp_{\lambda\mu}'(12\wp_{\lambda\mu}^2 - g_2) \cdot x_2 \\ &\quad - 4\wp_{\lambda\mu}'(12\wp_{\lambda\mu}^3 - 5g_2\wp_{\lambda\mu} - 6g_3) \cdot x_3, \\ \pi x_2' &= 8\wp_{\lambda\mu}\wp_{\lambda\mu}' \cdot x_1 - 4(4\wp_{\lambda\mu}^3 - 3g_2\wp_{\lambda\mu} - 4g_3) \cdot x_2 \\ &\quad + (4g_2\wp_{\lambda\mu}^2 + 24g_3\wp_{\lambda\mu} + g_2^2) \cdot x_3, \\ \pi x_3' &= 8\wp_{\lambda\mu}' \cdot x_1 + 4(12\wp_{\lambda\mu}^2 - g_2) \cdot x_2 \\ &\quad - 4(4\wp_{\lambda\mu}^3 + g_2\wp_{\lambda\mu} + 2g_3) \cdot x_3, \end{aligned}\right. \tag{11}\]
where \(\pi\) denotes the factor of proportionality. If we now also assign the identity substitution of the \(x_i\) to the combination \(\lambda = \mu = 0\) in (7), the different values \(\lambda\), \(\mu\) give us nine substitutions in all, which form a group. Of course, if we actually want to get a third operation of \(G_9\) by composing two such substitutions, we shall have to make extensive use \NFolio{II}{250}of the algebraic relations that hold for the \(\wp_{\lambda, \mu}\), \(\wp_{\lambda, \mu}'\) as integral modular forms of level three. Likewise, the special division equations themselves come into play if we actually want to carry equation (2) into itself by the substitution (11).

There is more than one way to generalize the canonical coordinate system to the normal curves \(C_4\), \(C_5\), and so on. The point is always that we want to deal exclusively with the \emph{rational} invariants or, to put it another way at once, with quantities of level \emph{one}. For example, we can do this by taking \(\wp(u),\penalty300  \wp'(u),\penalty300  \wp''(u),\penalty300  \ldots,\penalty300  \wp^{(n-2)}(u)\) as the Cartesian coordinates for \(C_n\) in \(R_{n-1}\)\Fn{The canonical coordinate system is generalized somewhat differently in “Normalcurven,” § 7.}; the initial terms of their series expansions in \(u\) make it easy to see that these quantities really are linearly independent. For the space curve of order four, for instance, the two linearly independent surfaces of degree two that have it as their intersection are then given by the two equations
\[\left\{\begin{gathered} 2\wp'' - 12\wp^2 + g_2 = 0, \\ 3\wp'^2 - 2\wp\wp'' + 2g_2\wp + 3g_3 = 0,\end{gathered}\right. \tag{12}\]
in whose coefficients, apart from numerical constants, only the invariants \(g_2\), \(g_3\) occur. In place of (8) we now have the equations
\[\wp_{\lambda, \mu}(u) = \frac{a_1\wp''(u) + a_2\wp'(u) + a_3\wp(u) + a_4}{b_1\wp''(u) + b_2\wp'(u) + b_3\wp(u) + b_4}, \text{ etc.}\tag{13}\]
What we said about the coefficients of equations (13) carries over directly from the case \(n = 3\), and clearly we find similar relations for the elliptic normal curve of order \(n\) in general. In any case, we have all the less reason to dwell on this in more detail, since for our later purposes in the theory of modular functions in the narrower sense the canonical coordinate system is nowhere near as important as the “singular” system we are about to discuss.

\SecHead{\SecMark{2-5-1-s4}{§ 4. The singular coordinate system for the normal curve C₃. First introduction of the quantities Xα}}{§ 4.}{The singular coordinate system for the normal curve \(C_3\).\Fn{Cf. here the paper by Mr. Bianchi, \emph{Über die Normalformen dritter und fünfter Stufe des elliptischen Integrals erster Gattung}, Math. Ann. vol. 17 (1880), which we shall have occasion to cite several more times.} First introduction of the quantities \(X_\alpha\).}
From its behavior under the modular group, we might also call the canonical coordinate system of the normal curve of \NFolio{II}{251}order \(n\) the system of level \emph{one}. But it has also turned out that we can construct another coordinate system for \(C_n\) in a transparent way, one that is just as closely connected with level \(n\); we shall call this new coordinate system the \emph{singular} system. In the case \(n = 3\), which we again consider separately to begin with, it is simply the so-called Hessian normal form of the equation of the curve. As is well known, the equation reads
\[X_0^3 + X_1^3 + X_2^3 + 6aX_0X_1X_2 = 0; \tag{1}\]
we have denoted the coordinates by the letter \(X\), as we shall generally do from now on whenever we use the singular coordinate system.

To specialize the general considerations of \Go{en-2-5-1-s1}{§ 1} and \Go{en-2-5-1-s2}{§ 2} to this equation, first notice how simply the \(G_{18}\) of all collineations of \(C_3\) into itself is expressed when we use the \(X_\alpha\). For (1) is carried into itself, first, by the six permutations of the \(X_\alpha\), which form a subgroup \(G_6\), and also by the \(G_3\) arising from \(X_\alpha' = \varrho^\alpha X_\alpha\), which together with \(G_6\) forms \(G_{18}\)\Fn{For brevity we leave aside the special cases \(g_2 = 0\) and \(g_3 = 0\) here.}. We see \emph{that the coordinate triangle of the \(X_\alpha\) is transformed into itself by all eighteen collineations of \(G_{18}\)}, and for just this reason its nine points of intersection with \(C_3\), no two of which coincide, as an easy calculation shows, must form a system of nine points of \(C_3\) that is carried into itself by all eighteen collineations in question. We will at once suspect that we are dealing here with the system of nine inflection points of \(C_3\), and indeed, by the familiar theorems on curves of order 3, we can prove this by calculating the Hessian curve of (1), for which we find the equation
\[X_0^3 + X_1^3 + X_2^3 - \frac{1 + 2a^3}{a^2} \cdot X_0X_1X_2 = 0.\]

It is a well-known theorem about plane curves of order three that there are four ways of cutting out the nine inflection points by three straight lines at a time, and these four triples of lines are called the four \emph{inflection triangles} of \(C_3\). Since the triangle of the \(X_\alpha\) is one of them, the first \NFolio{II}{252}result we get is \emph{that our singular coordinate triangle of \(C_3\) is one of four on an equal footing.} We can then easily determine the total number of singular coordinate systems themselves by counting how many substitutions \(X_\alpha' = c_\alpha X_\beta\) turn (1) into an equation of the same form. Clearly, for this purpose we may first multiply each \(X_\alpha\) by an arbitrary cube root of unity, which gives nine possibilities for the ratios of the \(X_\alpha\). Combining these with the six permutations of the \(X_\alpha\) still gives us 54 different systems with the triangle held fixed, \emph{so that the total number of singular coordinate systems for the normal curve of order three comes to \(216\).}

Instead of speaking here of 216 coordinate transformations, we can also hold a first system fixed and regard the 216 substitutions that result as a group \(G_{216}\) of collineations of the plane. Since (1) is then carried into itself by a subgroup \(G_{18}\), we get twelve distinct equations (1) in all, \emph{that is, the coefficient \(a\) is a twelve-valued quantity}\Fn{The twelve curves \(C_3\) that arise when we look at it this way all belong, by the way, to the so-called syzygetic pencil, formed linearly from the original curve and its Hessian (cf. Clebsch-Lindemann, \emph{Vorlesungen über Geometrie} I, p. 505); in the harmonic case those twelve curves coincide in pairs, and in the equianharmonic case in threes.}. To find out more precisely what this quantity means, let us consider the following.

When we go from a given general equation of \(C_3\) to Hessian normal form by one of the 216 substitutions, \(a\) will in any case be a homogeneous function of dimension zero in the original coefficients. Let us therefore note at once \emph{that \(a\) can be considered a twelve-valued function of the absolute invariant \(J\) alone.} More precisely, it is easy to express all twelve values of \(a\) in terms of one of them. First, under \(G_{54}\), which transforms the coordinate triangle of the \(X_\alpha\) into itself, the two values \(a' = \varrho a\), \(a' = \varrho^2a\) will clearly accompany \(a\) itself. Next, however, we must find how to pass from the triangle of the \(X_\alpha\) to a second inflection triangle. For this purpose note the coordinates \(X_\alpha\) of the nine inflection points:
\[(0, -1, \varrho^\nu), \quad (-1, \varrho^\nu, 0), \quad (\varrho^\nu, 0, -1); \quad \nu = 0, 1, 2. \tag{2}\]
So if we write, for example,
\[\pi \cdot X_\alpha' = X_0 + \varrho^{2\alpha}X_1 + \varrho^\alpha X_2, \tag{3}\]
\NFolio{II}{253}we clearly have another inflection triangle in the triangle of the \(X_\alpha'\). But the collineation (3) takes (1) to the new equation
\[X_0^3+X_1^3+X_2^3+6\frac{1-a}{1+2a}X_0X_1X_2=0,\]
and since this equation again has Hessian normal form, the operation (3) belongs to \(G_{216}\). We can read off a new form of the coefficient in question from the last equation, and so get all twelve forms at once:
\[a'=\varrho^ia,\quad a'=\varrho^i\cdot\frac{1-a\varrho^k}{1+2a\varrho^k}.\tag{4}\]

Here we have recovered the twelve \emph{tetrahedral substitutions}, though not yet directly in the form of I, \Go{en-f-I-615}{p. 615}. We can use either
\[a=\frac{1}{\xi}\text{ or }a=-\frac{\xi}{2}\tag{5}\]
to get that form, and these two possibilities are clearly explained by the fact that the tetrahedral group is normal not only in itself but also in the octahedral group. We now claim that the second formula (5) is the one for us, \emph{so that the coefficient \(a\), multiplied by the factor \(-2\), as a function of the rational invariant \(J\), gives directly the tetrahedral irrationality \(\xi\) with the normalization we chose at the time.} In fact, starting from the form (1), we find the following expressions for the invariants \(S\), \(T\) (cf. Salmon l. c.):
\[S=a-a^4,\quad T=1-20a^3-8a^6.\]
If we use the second equation (5) to rewrite this in terms of \(\xi\) and go back to (3) \Go{en-f-II-247}{p. 247}, we get
\[\frac{J}{J-1}=-\frac{64S^3}{T^2}=\frac{\xi^3(\xi^3+8)^3}{(\xi^6-20\xi^3-8)^2},\]
which does indeed give us the tetrahedral equation (I, \Go{en-f-I-104}{p. 104} (1)) again.

The result we have just reached shows that the \(G_{216}\) we found as a collineation group of the \(X_\alpha\) arises, in the abstract, by combining the \(G_{18}\) of collineations of \(C_3\) into itself with the inhomogeneous tetrahedral group \(G_{12}\). Notice that this gives just the \(G_{216}\) that we took as our starting point above (\Go{en-f-II-2}{p. 2} ff.) for the study of elliptic functions of level three. For if we combine \(G_{12}\) with the single substitution of period two, \(u'=-u\), we get \NFolio{II}{254}a group holohedrically isomorphic to the homogeneous tetrahedral group \(G_{24}\). We must then add the \(G_9\) of the operations
\[u'=u+\frac{\lambda\omega_1+\mu\omega_2}{3},\]
and this is essentially just the group \(G_9\) that we were dealing with there as well\Fn{Using the \(X_0\), \(X_1\), \(X_2\), we find in \(G_{216}\) a new ternary group of linear substitutions, just as we found such a ternary \(G_{168}\) at the end of I for level 7. This \(G_{216}\) was probably first given explicitly by Mr. Camille Jordan in his paper on finite groups of ternary linear substitutions in vol. 84 of Crelle's Journal (1878).}.

\SecHead{\SecMark{2-5-1-s5}{§ 5. Representing the Xα for C₃ by σ-products and transformed σ}}{§ 5.}{Representing the \(X_\alpha\) for \(C_3\) by \(\sigma\)-products and transformed \(\sigma\).}
The importance of the tetrahedral group for the singular coordinate system of \(C_3\) emerged at the end of the preceding section. We will now make it visible in the formulas themselves by actually working out representations for the \(X_\alpha\) in the form (1) \Go{en-f-II-238}{p. 238}. Since we want to work with \(\sigma\)-products whose sum of the residues is zero, the nine inflection points of \(C_3\) have the transcendental arguments \(u=\frac{\lambda\omega_1+\mu\omega_2}{3}\), and we can label each inflection point by the symbol \((\lambda, \mu)\). Three inflection points will then lie on a straight line whenever the sum of their three \(\lambda\)’s and likewise the sum of their three \(\mu\)’s is divisible by 3. With this in mind, we can readily characterize the four inflection triangles of \(C_3\) by arranging the symbols \((\lambda, \mu)\) in a particular scheme\Fn{Cf. Clebsch-Lindemann, \emph{Vorlesungen über Geometrie} I, p. 507.}. Now if we want to keep the usual normalization of the Hauptmodul \(\xi(\omega)\), the second formula (5) of \Go{en-2-5-1-s4}{§ 4} has already singled out one particular inflection triangle among the four as the coordinate triangle of the \(X_\alpha\); and we claim that we get the right one by writing
\[X_\alpha(u)=c_\alpha\sigma_{\alpha0}(u)\sigma_{\alpha1}(u)\sigma_{\alpha2}(u),\tag{1}\]
where the \(\sigma_{\lambda,\mu}(u)\) have the meaning adopted in ch. 1 of the preceding part (\Go{en-f-II-23}{p. 23}).

Notice that the \(X_\alpha(u)\) just introduced, as a function of \(u\), vanishes in the period parallelogram only at the three points \((\alpha, 0)\), \((\alpha, 1)\), \((\alpha, 2)\). But by using the \(\sigma_{\lambda,\mu}(u)\) from the outset instead of the ordinary \(\sigma\)-function, we have introduced into (1) certain exponential factors not present in the \NFolio{II}{255}earlier setup (1) \Go{en-f-II-238}{p. 238}. We need them in any case, since in (1) the sum of the residues is so far zero only up to multiples of \(\omega_1\) and \(\omega_2\). Formula (7) \Go{en-f-II-24}{p. 24} shows at once, however, that the ratios of the \(X_\alpha\) defined by (1) do in fact have both \(\omega_1\) and \(\omega_2\) as periods. Finally, we prove by a group-theoretic argument that the choice of inflection triangle made in (1) agrees exactly with our earlier normalization of \(\xi\). For the four conjugate subgroups \(G_3\) within \(G_{12}\) correspond one-to-one to the four inflection triangles, in the sense that each \(G_3\) takes its own triangle into itself while cyclically permuting the other three. What we mean is that, for example, the substitution \(S\) takes the inflection point \((\lambda, \mu)=\frac{\lambda\omega_1+\mu\omega_2}{3}\) to \((\lambda, \lambda+\mu)\); now check that it is precisely the triangle of the \(X_\alpha\) given by (1) that belongs to the \(G_3\) generated by \(S\). That, however, had to be so: for \(\xi(\omega+1)=\varrho^2\xi(\omega)\), and above it was just such a collineation, one that took the coordinate triangle into itself, that took \(\xi\) to \(\varrho^2\xi\).

We now follow formula (1) with another important representation of \(X_\alpha\). The zeros of each \(X_\alpha\) lie at the three points \(\frac{\alpha\omega_1}{3}\), \(\frac{\alpha\omega_1+\omega_2}{3}\), \(\frac{\alpha\omega_1+2\omega_2}{3}\) of the period parallelogram; but exactly the same zeros occur for the function
\[\sigma\left(u-\frac{\alpha\omega_1}{3}\,\middle|\,\omega_1, \frac{\omega_2}{3}\right)\text{ or alternatively }\sigma_{\alpha0}\left(u\,\middle|\,\omega_1, \frac{\omega_2}{3}\right),\]
where on the right we are using the \(\sigma\) division values formed for the transformed periods \(\omega_1\), \(\frac{\omega_2}{3}\). From familiar theorems we conclude that these differ from the corresponding \(X_\alpha\) only by exponential factors; and this gives the new representation of the \(X_\alpha\):
\[X_\alpha(u)=c_\alpha'e^{G_\alpha(u)}\sigma_{\alpha0}\left(u\,|\,\omega_1, \frac{\omega_2}{3}\right),\tag{2}\]
where the \(c_\alpha'\) are independent of \(u\), while the \(G_\alpha(u)\) are integral rational functions of \(u\).

We must determine the \(G_\alpha(u)\) so that the ratio of the right-hand sides of (2) and (1) is doubly periodic. It is then actually constant, that is, independent of \(u\), since it is finite everywhere in the period parallelogram. Next we must choose the constants \(c_\alpha'\) and hence also the \(c_\alpha\) of formula (1) so that the ratios \NFolio{II}{256}of the \(X_\alpha\) really do undergo, under the operations \(u'=u+\frac{\lambda\omega_1+\mu\omega_2}{3}\), the very linear substitutions that we read off directly from the Hessian normal form of the curve’s equation in the preceding section. Of course, this so far determines only the ratios of the \(c_\alpha\), and we will now see \emph{that we can fix the coefficients \(c_\alpha\) themselves as functions of \(\omega_1\), \(\omega_2\), so that each \(X_\alpha\), as a function of \(\omega_1\), \(\omega_2\), plays the role of a modular form of level three.} We will fix the \(c_\alpha\) so that the \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) are \emph{even} functions of their three arguments; the \(X_\alpha\) will then be \emph{absolutely} invariant under the operations of the homogeneous principal congruence group of level three. The 24 substitutions incongruent modulo 3, however, will in turn act on them by a ternary group of 24 substitutions, which have \emph{homogeneous linear} form for the very reason that geometrically they mean nothing more than passing from one singular system to the others. By choosing the \(c_\alpha\) we can accordingly make the \(X_\alpha\) functions of their \emph{three} arguments \(u\), \(\omega_1\), \(\omega_2\) whose ratios, when we apply the 216 substitutions
\[\left\{\begin{aligned}&u'\equiv u+\frac{\lambda\omega_1+\mu\omega_2}{3},\Mod{\omega_1, \omega_2}\\&\omega_1'\equiv\alpha\omega_1+\beta\omega_2,\quad\omega_2'\equiv\gamma\omega_1+\delta\omega_2,\Mod{3},\end{aligned}\right.\tag{3}\]
directly represent the very ternary group \(G_{216}\) that we interpreted above as the group of 216 collineations of the plane of the \(X_\alpha\).

We will not carry out these tasks for this case alone, because with little extra calculation we can do them all at once in full generality for arbitrary \(n\); from the general results we can then answer the questions raised in the preceding paragraph by simply specializing to \(n=3\). Note for now, though, that the singular form of the equation of \(C_3\) gives a distinctive representation of the Hauptmodul \(\xi\) in terms of the three \(X_\alpha\). We plainly get
\[\xi-1=\frac{(X_0+X_1+X_2)(X_0+\varrho X_1+\varrho^2X_2)(X_0+\varrho^2X_1+\varrho X_2)}{3X_0X_1X_2},\tag{4}\]
and once we have put in the final expressions (1), we can pass to the limit in a simple way to recover the formulas (7) \Go{en-f-II-30}{p. 30}, which we arrived at earlier by another route\Fn{For details of this formula for \(\xi\), see Bianchi l. c.}.

\NFolio{II}{257}\SecHead{\SecMark{2-5-1-s6}{§ 6. Introducing the singular coordinate polyhedron of the Xα for the elliptic normal curve Cₙ of arbitrary order}}{§ 6.}{Introducing the singular coordinate polyhedron of the \(X_\alpha\) for the elliptic normal curve \(C_n\) of arbitrary order.}
The formulas of the preceding section will now guide us in setting up singular coordinate systems for the normal curve \(C_n\) at higher \(n\) as well. To generalize in a way that suits our purpose, we take as the counterpart on \(C_n\) of the nine points \((\lambda, \mu)\) of \(C_3\) the one-parameter family of sets of \(n^2\) points on the latter curve specified by the arguments
\[u=u_0+\frac{\lambda\omega_1+\mu\omega_2}{n},\]
with the parameter \(u_0\) arbitrary but fixed for each set. Following formula (1) \Go{en-f-II-254}{p. 254}, let us arrange the \(n^2\) arguments \(u\) just given, with \(u_0\) held fixed, in a square table whose rows have constant \(\lambda\) and whose columns have constant \(\mu\). If we take the arguments of each row as the residues for one of the \(n\) \(\sigma\)-products we are to form, their sums of the residues will all have the value \(\left(nu_0+\frac{n-1}{2}\omega_2\right)\) up to multiples of the periods. But we have meant all along to work with \(\sigma\)-products whose sums of the residues are integral combinations of the periods. \emph{We meet this requirement by simply putting \(u_0=0\) for odd \(n\), but \(u_0=\frac{\omega_1}{2}+\frac{\omega_2}{2n}\) for even \(n\),} the latter choice of \(u_0\) being guided in part by the wish to simplify formulas that will come up later. Finally, if in place of the shorter notation \(\sigma_{\lambda,\mu}\) we use the fuller \(\sigma_{\frac{\lambda}{n},\frac{\mu}{n}}\), which incorporates the degree of division \(n\) into the indices themselves, the following seems to us a convenient generalization of formulas (1) of the preceding section:
\[\left\{\begin{aligned}&X_\alpha(u)=c_\alpha\prod_{\mu=0}^{n-1}\sigma_{\frac{\alpha}{n},\frac{\mu}{n}}(u\,|\,\omega_1, \omega_2),&&n\equiv 1\Mod{2},\\&X_\alpha(u)=c_\alpha\prod_{\mu=0}^{n-1}\sigma_{\frac{\alpha}{n}+\frac{1}{2},\frac{\mu}{n}+\frac{1}{2n}}(u\,|\,\omega_1, \omega_2),&&n\equiv 0\Mod{2}.\end{aligned}\right.\tag{1}\]

The ratios of these \(n\) quantities \(X_\alpha\) defined for general \(n\) really are doubly periodic functions of \(u\) with the periods \(\omega_1\), \(\omega_2\). We will show below that the \(X_\alpha\) for each \(n\) form a system of linearly independent functions of \NFolio{II}{258}\(u\), \(\omega_1\), \(\omega_2\), so that we can indeed use them to give coordinates in \(R_{n-1}\) for the normal curve \(C_n\). To complete the coordinate system we must, as already indicated, fix the ratios of the quantities \(c_\alpha\) that are independent of \(u\). We will do this in the following section, where our task will be to use the \(X_\alpha\) to represent analytically the collineation group \(G_{2n^2}\) preserving the normal curve. We will not fix the \(c_\alpha\) absolutely, as we also said we would, until the following chapter, where we study the effect of modular substitutions on the \(X_\alpha\). First, a few geometric remarks about the coordinate polyhedron fixed by (1).

The closest analogy with the case \(n=3\) is clearly for odd \(n\). Here the \(n\) planes of the coordinate polyhedron cut the normal curve at the \(n^2\) points with arguments \(u=\frac{\lambda\omega_1+\mu\omega_2}{n}\). They correspond exactly to the nine inflection points of \(C_3\), and we may call them the \(n^2\) \emph{“singular”} points \((\lambda, \mu)\) of \(C_n\) (which of course we have just as well on curves \(C_n\) of even orders \(n\)). The geometric meaning of the \(n^2\) singular points follows from Abel’s theorem or (what comes to the same thing here) from Hermite’s theorem, by which any \(n\) points of \(C_n\) whose \(n\) arguments \(u\) add up to an integral combination of the periods lie in a “plane” of \(R_{n-1}\). \emph{The \(n^2\) singular points of \(C_n\) are thus the points at which a plane has \(n\) consecutive points in common with the curve, that is, has \((n-1)\)-fold contact with \(C_n\).}

Just as \emph{all} nine inflection points of \(C_3\) were to be found on the three sides of any one inflection triangle, so the planes \(X_\alpha=0\) in \(R_{n-1}\) again cut out on \(C_n\) \emph{all} the singular points. For \(n=3\) there were only four such triangles, and they were all on an equal footing in that they could be carried into one another by applying modular substitutions to the arguments \(\omega_1\), \(\omega_2\) that occur in the \(X_\alpha\). As we go to higher orders, though, the possibilities in this respect are much more varied. We can pass a “plane” of \(R_{n-1}\) through any \((n-1)\) points of \(C_n\), and if those \((n-1)\) points of \(C_n\) are all singular, then clearly so is the \(n\)th point of intersection. Now the most general problem we might set ourselves is to make coordinate polyhedra out of \(n\) planes of this kind, with each singular point required to lie on one and only one plane. \NFolio{II}{259}The problem can clearly be put this way for even \(n\) as well. As it turns out (to mention this in passing), for the next case \(n=4\) the total number of possible tetrahedra of this kind is 745, but these are by no means all on an equal footing under the modular group\Fn{The 16 “singular” points of \(C_4\) are also called “points of stationary contact.” Mr. Lange’s Leipzig dissertation (1881), \emph{“Über die \(16\) Wendeberührungspunkte der Raumcurve vierter Ordnung erster Species”} (reprinted in vol. 28 of Schlömilch’s journal), gives a detailed account of the geometry of these points in just the sense meant in the text.}.

We would reach a still higher degree of generality if we also allowed the coordinate polyhedron to be built from planes that may touch \(C_n\) at some of the singular points but otherwise still cut out only singular points on \(C_n\). In contrast to what we have just considered, the planes of any one polyhedron would then no longer cut out all the singular points of \(C_n\). For \(n=3\), for example, such a coordinate system underlies the familiar form of the equation
\[(x_1+x_2+x_3)^3-6kx_1x_2x_3=0.\tag{2}\]
Here the three sides of the triangle are inflection tangents to the curve, with their three points of contact lying on \emph{one} straight line (namely, the one represented by \(x_1+x_2+x_3=0\)). We can at once generalize such a system to \(C_n\) in a variety of ways\Fn{Cf. Mr. Schönflies’s study in vol. 35 of Math. Ann. (1890); it considers particular configurations that can be defined in connection with the normal curve \(C_n\).}.

It is a problem of great interest in its own right to examine in detail the wide scope there is here for studying particular cases. This approach might yield further distinctive results for the theory of the irrational invariants of the normal curves, that is, for the modular functions of higher levels, for example if we look at the coefficients of the substitutions that arise when we pass from one system to another, and also at the coefficients of the equations that can be used to represent \(C_n\) algebraically, and so on. All the same, we will have to be content with having fixed in (1) a first coordinate polyhedron, and a particularly useful one at that; for now we will discuss this one alone.

Let us add a few remarks about formula (1) \NFolio{II}{260}for even \(n\). Here it is not the singular points of \(C_n\) at all that the planes of the coordinate polyhedron cut out. In their place we have the \(n^2\) points of \(C_n\) whose arguments \(u\) come from those of the singular points by adding to each the \(2n\)th part \(\frac{\omega_2}{2n}\) of the period \(\omega_2\). It was Mr. Hurwitz who first worked out, in a paper we will cite several more times, how this change in the approach we followed for odd \(n\) gives the best possible agreement, for even \(n\), with the results for odd orders \(n\)\Fn{See Math. Ann. vol. 27, p. 183, \emph{“Über endliche Gruppen linearer Substitutionen, welche in der Theorie der elliptischen Transcendenten auftreten”} (1885).}.

If we pause for a moment over the case \(n=4\), we can make the following geometric observation. Let one singular point of \(C_4\) have argument \(u_0\). From it we draw the twelve secants of \(C_4\) to those singular points whose arguments differ from \(u_0\) by none of the four amounts
\[0,\quad\frac{\omega_1}{2},\quad\frac{\omega_2}{2},\quad\frac{\omega_1+\omega_2}{2}.\]
This gives 96 secants in all, which we take as the axes of as many pencils of planes. Each pencil contains four tangent planes, and the \(4\cdot 96\) points of contact coincide eight at a time at 48 points of \(C_4\) whose arguments \(u\) are the “proper” eighths of the periods. The 48 points in question now fall into three sets of sixteen points each, with the arguments of the respective sets formed from those of the singular points simply by adding \(\frac{\omega_1}{8}\), \(\frac{\omega_2}{8}\), or \(\frac{\omega_1+\omega_2}{8}\). As we have already remarked in the general case, the second of these sets underlies the coordinate polyhedron (1), and here the only question one might still ask is why we did not use the first or the third, given that these sets of points are, after all, on an equal footing. But we see at once that we would have been led to the first set if we had started with \(\sigma\)-products of the type \(\sigma_{0,\alpha}\sigma_{1,\alpha}\sigma_{2,\alpha}\ldots\), and to the third if we had used products of the type \(\sigma_{\alpha,0}\sigma_{\alpha+1,1}\sigma_{\alpha+2,2}\ldots\). The asymmetry we have thus introduced in defining the \(X_\alpha\) will disappear on its own later when we apply modular substitutions to the \(X_\alpha\): these very operations will take us from the coordinate polyhedron (1) to its equivalents.

\NFolio{II}{261}We will not repeat these considerations separately for arbitrary even \(n\), since they do indeed carry over very easily. As things stand, it is not altogether consistent to speak of a \emph{singular coordinate polyhedron} fixed by (1) for even \(n\) as well as odd; for the sake of uniformity, however, we will keep the expression unchanged.

\SecHead{\SecMark{2-5-1-s7}{§ 7. Preliminary normalization of the Xα. Expressing the collineation group G₂ₙ₂ in terms of the Xα}}{§ 7.}{Preliminary normalization of the \(X_\alpha\). Expressing the collineation group \(G_{2n^2}\) in terms of the \(X_\alpha\).}
Our next task is to determine the ratios of the quantities \(c_\alpha\) in (1) \Go{en-2-5-1-s6}{§ 6} that are independent of \(u\), and we will do this at the same time as we represent the group \(G_{2n^2}\) of collineations preserving the curve \(C_n\). It is convenient here to start from the new expression for the \(X_\alpha\) that we gave for \(n=3\) in formula (2) \Go{en-f-II-255}{p. 255}. To generalize this formula, we first combine the two formulas (1) of the preceding section into the single formula
\[X_\alpha(u)=c_\alpha\prod_{\mu=0}^{n-1}\sigma_{\frac{\alpha}{n}+\varepsilon,\frac{\mu+\varepsilon}{n}}(u\,|\,\omega_1, \omega_2),\tag{1}\]
in which we put
\[\varepsilon=0\text{ or }=\frac{1}{2}\tag{2}\]
according as \(n\) is odd or even. For the calculations ahead, let us also note at once how the \(X_\alpha(u)\) change when we add periods to \(u\). The ratio of \(X_\alpha(u)\) to the \(n\)th power of the original \(\sigma\)-function is periodic with periods \(\omega_1\), \(\omega_2\) (cf. also formulas (2), (3) in I, \Go{en-f-I-158}{p. 158}), so when we add periods to \(u\), \(X_\alpha(u)\) behaves just as \(\sigma^n(u)\) does; see I, \Go{en-f-I-156}{p. 156} (9):
\[\begin{aligned}&X_\alpha(u+m_1\omega_1+m_2\omega_2)\\&=(-1)^{n(m_1m_2+m_1+m_2)}e^{n(m_1\eta_1+m_2\eta_2)\left(u+\frac{m_1\omega_1+m_2\omega_2}{2}\right)}\cdot X_\alpha(u).\end{aligned}\tag{3}\]

Next, the zeros of \(X_\alpha(u)\) in the period parallelogram of \(\omega_1\), \(\omega_2\) in the \(u\)-plane lie at the points
\[u=\left(\frac{\alpha}{n}+\varepsilon\right)\omega_1+\frac{\mu+\varepsilon}{n}\omega_2,\quad\mu=0, 1, \cdots,\quad n-1.\tag{4}\]
The function that comes from the transformation of order \(n\), \NFolio{II}{262}\[\sigma_{\frac{\alpha}{n}+\varepsilon,\varepsilon}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right),\tag{5}\]
has exactly the same zeros; and since neither it nor \(X_\alpha(u)\) has any points of discontinuity in the period parallelogram, the ratio of (1) to (5) is an exponential expression in \(u\). We thus arrive in general at the setup we already gave for \(n=3\):
\[X_\alpha(u)=a_\alpha e^{G(u)}\cdot\sigma_{\frac{\alpha}{n}+\varepsilon,\varepsilon}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right).\tag{6}\]

As we indicated then, we must now determine \(G(u)\) so that the right-hand side of (6) behaves as specified by (3) when we add periods to \(u\). This determines \(G\) uniquely up to an additive constant. We can readily work out from the earlier formulas how the \(\sigma\)-factor on the right-hand side of (6) behaves. To keep the notation apart, we can, when needed, give the transformed periods \(\omega_1\), \(\frac{\omega_2}{n}\) the separate names \(\overline{\omega}_1\), \(\overline{\omega}_2\) and correspondingly denote by \(\overline{\eta}_1\), \(\overline{\eta}_2\) the periods of the integral of the second kind that belong to them and are cogredient with them. If we add \(\omega_1\) to \(u\) in one case and \(\omega_2\) in the other, a short calculation gives the two conditions that \(G(u)\) must satisfy:
\[\left\{\begin{aligned}&G(u+\omega_1)-G(u)=\left(u+\frac{\omega_1}{2}\right)(n\eta_1-\overline{\eta}_1),\\&G(u+\omega_2)-G(u)=\left(u+\frac{\omega_2}{2}\right)(n\eta_2-n\overline{\eta}_2).\end{aligned}\right.\tag{7}\]
By Legendre’s relation for the transformed periods, we have identically
\[\frac{\overline{\eta}_1-n\eta_1}{2\omega_1}=\frac{n\overline{\eta}_2-n\eta_2}{2\omega_2},\tag{8}\]
and we will call the common value of the right- and left-hand sides of (8) \(G_1\), following a notation also used elsewhere\Fn{See, for example, Felix Müller’s dissertation, \emph{De transformatione functionum ellipticarum\Qm{40},} Berlin 1867.}\Qt{40}{“On the transformation of elliptic functions”}. Formulas (7) then take the new form
\[\begin{aligned}&G(u+\omega_1)-G(u)=-G_1\cdot(2u\omega_1+\omega_1^2),\\&G(u+\omega_2)-G(u)=-G_1\cdot(2u\omega_2+\omega_2^2),\end{aligned}\]
and we see that the exponent in (6) is simply \(-G_1\cdot u^2\). \emph{We thus get a new representation of the \(X_\alpha\):} \NFolio{II}{263}\[X_\alpha(u\,|\,\omega_1, \omega_2)=a_\alpha e^{-G_1\cdot u^2}\cdot\sigma_{\frac{\alpha}{n}+\varepsilon,\varepsilon}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right),\tag{9}\]
\emph{or in full, going back to the original \(\sigma\)-function itself:}
\[\begin{aligned}&X_\alpha(u)=a_\alpha\cdot e^{-\frac{\overline{\eta}_1-n\eta_1}{2\omega_1}u^2+\left(\frac{\alpha+\varepsilon n}{n}\overline{\eta}_1+\varepsilon\overline{\eta}_2\right)u-\left(\frac{\alpha+\varepsilon n}{n}\overline{\eta}_1+\varepsilon\overline{\eta}_2\right)\left(\frac{\alpha+\varepsilon n}{2n}\omega_1+\frac{\varepsilon\omega_2}{2n}\right)}\\&\cdot\sigma\left(u-\frac{\alpha+\varepsilon n}{n}\omega_1-\frac{\varepsilon\omega_2}{n}\,\middle|\,\omega_1, \frac{\omega_2}{n}\right).\end{aligned}\tag{10}\]
We take this formula, by the way, to define the \(X_\alpha\) also for integral \(\alpha\) outside the range \(0,\penalty300  1,\penalty300  \ldots,\penalty300  n-1\).

To find out now how the \(X_\alpha\) change under the \(2n^2\) operations
\[u'=\pm u+\frac{\lambda\omega_1+\mu\omega_2}{n},\]
notice first that \(X_\alpha\left(u+\frac{\lambda\omega_1}{n}\right)\) clearly has the same zeros in the period parallelogram as \(X_{\alpha-\lambda}(u)\). So the ratio of the two functions is an exponential expression in \(u\), and a short calculation from (10) gives it as
\[\frac{a_\alpha}{a_{\alpha-\lambda}}\cdot e^{\varepsilon\cdot\frac{\pi i\lambda}{n}}\cdot e^{\lambda\eta_1\left(u+\frac{\lambda\omega_1}{2n}\right)}.\]
\emph{With the formulas still to come in mind, it is convenient here to make the following final choice for the ratios of the \(a_\alpha\):}
\[a_\alpha=(-1)^{\alpha n}e^{-\varepsilon\left(\frac{\pi i\alpha}{n}+\frac{5i\pi}{2}\right)}\cdot\varkappa,\tag{11}\]
\emph{where \(\varkappa\) is a function of the periods, independent of \(u\), which we will determine in a later investigation.} With this choice, the change in \(X_\alpha\) when we apply the operation \(u'=u+\frac{\lambda\omega_1}{n}\) is given by
\[X_\alpha\left(u+\frac{\lambda\omega_1}{n}\right)=(-1)^{n\lambda}e^{\lambda\eta_1\left(u+\frac{\lambda\omega_1}{2n}\right)}X_{\alpha-\lambda}(u).\tag{12}\]

Next, \(X_\alpha\left(u+\frac{\omega_2}{n}\right)\) clearly has the same zeros as \(X_\alpha(u)\), so again the ratio of the two quantities is an exponential function of \(u\). The calculation differs hardly at all from the one we have just made and gives
\[X_\alpha\left(u+\frac{\omega_2}{n}\right)=(-1)^ne^{-\frac{2i\pi\alpha}{n}}e^{\eta_2\left(u+\frac{\omega_2}{2n}\right)}X_\alpha(u).\]
\NFolio{II}{264}Repeating this formula gives the slightly more general one:
\[X_\alpha\left(u+\frac{\mu\omega_2}{n}\right)=(-1)^{\mu n}e^{-\frac{2i\pi}{n}\mu\alpha}e^{\mu\eta_2\left(u+\frac{\mu\omega_2}{2n}\right)}X_\alpha(u).\tag{13}\]

Finally, the operation \(u'=-u\) is particularly easy to deal with: \(X_\alpha(-u)\) has the same zeros as \(X_{n-\alpha}(u)\), and the ratio of the two functions is actually constant, equal to \((-1)^n\).

We collect the results, which follow almost directly from the formulas we have calculated, in a table and number the equations separately for ease of reference later:
\[X_{\alpha+n}(u)=X_\alpha(u),\tag{I}\]
\[X_\alpha(-u)=(-1)^nX_{n-\alpha}(u),\tag{II}\]
\[\begin{aligned}&X_\alpha\left(u+\frac{\lambda\omega_1+\mu\omega_2}{n}\right)\\&=(-1)^{n(\lambda+\mu)}e^{\frac{\mu\pi i}{n}(\lambda-2\alpha)}e^{(\lambda\eta_1+\mu\eta_2)\left(u+\frac{\lambda\omega_1+\mu\omega_2}{2n}\right)}X_{\alpha-\lambda}(u),\end{aligned}\tag{III}\]
\[X_\alpha(u)=(-1)^{n\alpha}e^{\alpha\eta_1\left(u-\frac{\alpha\omega_1}{2n}\right)}X_0\left(u-\frac{\alpha\omega_1}{n}\right).\tag{IV}\]
The first of these formulas comes from comparing (3) and (12), if we set \(m_1=-1\), \(m_2=0\) in the former and \(\lambda=-n\) in the latter. The third formula comes from combining (13) and (12), and the last, finally, follows from (12) if we put first \(\alpha=0\) and then \(\lambda=-\alpha\) there.

\emph{The collineation group \(G_{2n^2}\) preserving the normal curve \(C_n\)} can thus be generated by the following three operations:
\[\pi_1\cdot X_\alpha'=X_{n-\alpha},\quad\pi_2\cdot X_\alpha'=X_{\alpha+1},\quad\pi_3\cdot X_\alpha'=e^{\frac{2i\pi\alpha}{n}}X_\alpha.\tag{14}\]
Here \(\pi_1\), \(\pi_2\), \(\pi_3\) are three factors of proportionality, and by (I) we may reduce the subscripts of the \(X\) modulo \(n\) at will.

\emph{We can now also go back and easily prove that the \(n\) quantities \(X_\alpha(u)\) cannot possibly satisfy a linear identity holding for all \(u\):}
\[c_0X_0(u)+c_1X_1(u)+\cdots+c_{n-1}X_{n-1}(u)=0\tag{15}\]
\emph{with coefficients \(c\) that do not all vanish.}

For if there were an identity (15), it would still hold if we applied any of the operations (14) to the \(X\). Now apply the second substitution (14) \((n-\lambda)\) times, \NFolio{II}{265}where \(\lambda\) is any integer in the range \(1,\penalty300  2,\penalty300  \ldots,\penalty300  n\), to get
\[c_\lambda X_0+c_{\lambda+1}X_1+c_{\lambda+2}X_2+\cdots=0.\tag{16}\]
If we apply the third operation (14) to this equation \((n-1)\) times in succession and add all the \((n-1)\) resulting equations to (16), we clearly get the identity \(nc_\lambda X_0(u)=0\), which requires \(c_\lambda=0\). So all the coefficients in (15) are necessarily identically zero.

\SecHead{\SecMark{2-5-1-s8}{§ 8. Series expansions of the functions Xα(u|ω₁, ω₂) for arbitrary n}}{§ 8.}{Series expansions of the functions \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) for arbitrary \(n\).}
To prepare for calculations we will make later, we follow up formula (9) of the preceding section with analytic representations of the functions \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) as power series. To this end we first introduce the functions \(\vartheta\) into the formula just cited. We treat odd \(n\) separately from even \(n\), starting with the former, and write down the first formula (4) in I, \Go{en-f-I-161}{p. 161} for the transformed periods \(\omega_1\), \(\frac{\omega_2}{n}\):
\[\sigma\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right)=\frac{e^{\frac{n\overline{\eta}_2}{2\omega_2}\cdot u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\vartheta_1\left(\frac{nu\pi}{\omega_2}, r^n\right),\tag{1}\]
where we define the notation \(\overline{\Delta}\), which we will often use again, by
\[\overline{\Delta}(\omega_1, \omega_2)=\Delta\left(\omega_1, \frac{\omega_2}{n}\right).\tag{2}\]
In view of the meaning of \(G_1\), we now get, first of all, for \(X_0\):
\[X_0(u\,|\,\omega_1, \omega_2)=\varkappa\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\vartheta_1\left(\frac{nu\pi}{\omega_2}, r^n\right).\tag{3}\]
From here formula (IV) leads to a corresponding representation of the other \(X_\alpha\), for which we also take up again the notation \(z\) from I, \Go{en-f-I-156}{p. 156}:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=(-1)^\alpha\varkappa\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}\cdot u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot z^{-\alpha}r^{\frac{\alpha^2}{2n}}\cdot\vartheta_1\left(\frac{nu-\alpha\omega_1}{\omega_2}\cdot\pi, r^n\right).\tag{4}\]

Using \(z\) and \(r\), we can rewrite the series expansion for the \(\vartheta_1\)-function given in I, \Go{en-f-I-160}{p. 160} as \NFolio{II}{266}\[\vartheta_1\left(\frac{\pi u}{\omega_2}, r\right)=\frac{1}{i}\sum_{m=-\infty}^{+\infty}(-1)^mr^{\frac{(2m+1)^2}{8}}z^{\frac{2m+1}{2}}.\tag{5}\]
Putting this expansion into (4) and doing a short calculation, we get the \emph{series representation of the \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) for \Sp{odd} \(n\):}
\[\begin{aligned}&X_\alpha(u\,|\,\omega_1, \omega_2)=\frac{(-1)^\alpha\varkappa}{i}\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\\&\cdot\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{((2m+1)n-2\alpha)^2}{8n}}z^{\frac{(2m+1)n-2\alpha}{2}}.\end{aligned}\tag{6}\]

For even \(n\) we proceed in the same way from the fourth of formulas (4) in I, \Go{en-f-I-161}{p. 161}, which for the transformed periods takes the form
\[\sigma_{\frac{1}{2},\frac{1}{2}}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right)=e^{\frac{5i\pi}{4}}\cdot\frac{e^{\frac{n\overline{\eta}_2u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\vartheta_3\left(\frac{nu\pi}{\omega_2}, r^n\right).\tag{7}\]
For \(X_0\) we now get simply
\[X_0(u\,|\,\omega_1, \omega_2)=\varkappa\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\vartheta_3\left(\frac{nu\pi}{\omega_2}, r^n\right),\tag{8}\]
and from this, by (IV), in general:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=\varkappa\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot z^{-\alpha}r^{\frac{\alpha^2}{2n}}\cdot\vartheta_3\left(\frac{nu-\alpha\omega_1}{\omega_2}\cdot\pi, r^n\right).\tag{9}\]
Finally, if we use the series expansion for \(\vartheta_3\):
\[\vartheta_3\left(\frac{\pi u}{\omega_2}, r\right)=\sum_{m=-\infty}^{\infty}r^{\frac{m^2}{2}}z^m,\tag{10}\]
\emph{we get the following representations of the \(X_\alpha\) for \Sp{even} \(n\):}
\[X_\alpha(u\,|\,\omega_1, \omega_2)=\varkappa\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\overline{\Delta}}}\cdot\sum_{m=-\infty}^{\infty}r^{\frac{(mn-\alpha)^2}{2n}}z^{mn-\alpha}.\tag{11}\]
You will also have noticed why the right-hand side of formula \NFolio{II}{267}(11) of the preceding section includes the factor \(e^{-\varepsilon\frac{5i\pi}{2}}\)\Fn{Incidentally, if in place of the \(\sigma\)-product (1) \Go{en-f-II-257}{p. 257} that we actually used for even \(n\) we had used one of the two products mentioned on \Go{en-f-II-260}{p. 260}, we would have had here, in place of the function \(\vartheta_3\), either \(\vartheta_0\) or \(\vartheta_2\).}.

We will also have several occasions to use power series expansions in \(u\) for the \(X_\alpha\). We write these in the following general form, which we will use again and again:
\[X_\alpha(u)=z_\alpha+y_\alpha\cdot u+x_\alpha\frac{u^2}{2}+w_\alpha\frac{u^3}{6}+v_\alpha\frac{u^4}{24}+\cdots.\tag{12}\]
The coefficients \(z_\alpha\), \(y_\alpha\), and so on that occur here are functions of the periods alone, and studying them more closely will be one of our main tasks. A few things about them follow from formula (II) \Go{en-2-5-1-s7}{§ 7}, by which \(X_\alpha(-u)\) is identical with \((-1)^nX_{n-\alpha}(u)\). Indeed, for \emph{odd \(n\)} the following identities hold:
\[z_{n-\alpha}=-z_\alpha,\quad y_{n-\alpha}=y_\alpha,\quad x_{n-\alpha}=-x_\alpha,\quad w_{n-\alpha}=w_\alpha\text{ etc.},\tag{13}\]
and in particular:
\[z_0=0,\quad x_0=0,\quad v_0=0\text{ etc.},\tag{14}\]
whereas for \emph{even \(n\)} we find the following identities:
\[z_{n-\alpha}=z_\alpha,\quad y_{n-\alpha}=-y_\alpha,\quad x_{n-\alpha}=x_\alpha\text{ etc.},\tag{15}\]
and from these in particular:
\[y_0=0,\quad y_{\frac{n}{2}}=0,\quad w_0=0,\quad w_{\frac{n}{2}}=0\text{ etc.},\tag{16}\]
equations we will come back to often.

\SecHead{\SecMark{2-5-1-s9}{§ 9. Deriving the n(n-3)2 linearly independent quadratic relations among the general Xα}}{§ 9.}{Deriving the \(\frac{n(n-3)}{2}\) linearly independent quadratic relations among the general \(X_\alpha\).}
Already in \Go{en-2-5-1-s2}{§ 2} of this chapter (\Go{en-f-II-245}{p. 245}) we discussed \(\frac{n(n-3)}{2}\) linearly independent surfaces of degree two in the space \(R_{n-1}\) that were sufficient to represent the normal curve \(C_n\) of order \(n\) and nothing else. Using the singular coordinate system of the \(X_\alpha\), we can readily give the equations of these surfaces, starting from the familiar \(\sigma\)-relation \NFolio{II}{268}\[\begin{aligned}&\sigma(u_1+u_2)\sigma(u_1-u_2)\sigma(u_3+u_4)\sigma(u_3-u_4)\\&+\sigma(u_1+u_3)\sigma(u_1-u_3)\sigma(u_4+u_2)\sigma(u_4-u_2)\\&+\sigma(u_1+u_4)\sigma(u_1-u_4)\sigma(u_2+u_3)\sigma(u_2-u_3)=0\end{aligned}\tag{1}\]
\Fn{See Schwarz, \emph{Formeln und Lehrsätze zum Gebrauche der elliptischen Functionen} (Article 38), and Weierstrass in the Berlin reports for 1882.}.

Take this formula (1) for the transformed periods \(\omega_1\), \(\frac{\omega_2}{n}\), and substitute the following particular values for the arguments \(u_i\):
\[u_i=\frac{u}{2}-\frac{\alpha_i\omega_1}{n}-\varepsilon\left(\frac{\omega_1}{2}+\frac{\omega_2}{2n}\right),\tag{2}\]
with \(\varepsilon\) used in the sense of the section before last (cf. formula (2) there). Next, by inserting certain exponential factors, replace the ordinary \(\sigma\)-functions by the \(\sigma_{\lambda,\mu}\) or the \(X_\alpha\), as appropriate; it happens that all three terms of relation (1) require exactly the same additional factor. Using also the abbreviated notation
\[\sigma_{\lambda,\mu}\left(\omega_1, \frac{\omega_2}{n}\right)=\overline{\sigma}_{\lambda,\mu}(\omega_1, \omega_2)=\overline{\sigma}_{\lambda,\mu},\tag{3}\]
we get from (1), by the change just described, the desired relation among the \(X_\alpha\) in the general form
\[\begin{aligned}&X_{\alpha_1+\alpha_2}X_{\alpha_3+\alpha_4}\cdot\overline{\sigma}_{\frac{\alpha_2-\alpha_1}{n},0}\overline{\sigma}_{\frac{\alpha_4-\alpha_3}{n},0}+X_{\alpha_1+\alpha_3}X_{\alpha_4+\alpha_2}\cdot\overline{\sigma}_{\frac{\alpha_3-\alpha_1}{n},0}\overline{\sigma}_{\frac{\alpha_2-\alpha_4}{n},0}\\&+X_{\alpha_1+\alpha_4}X_{\alpha_2+\alpha_3}\cdot\overline{\sigma}_{\frac{\alpha_4-\alpha_1}{n},0}\overline{\sigma}_{\frac{\alpha_3-\alpha_2}{n},0}=0.\end{aligned}\tag{4}\]
If \(n\) is odd, \(\overline{\sigma}_{\frac{\alpha}{n},0}\) is proportional to \((-1)^\alpha X_\alpha(0)\), that is, in the notation of (12) \Go{en-2-5-1-s8}{§ 8}, to \((-1)^\alpha z_\alpha\); so in this case we can rewrite (4) as
\[\begin{aligned}&X_{\alpha_1+\alpha_2}X_{\alpha_3+\alpha_4}\cdot z_{\alpha_2-\alpha_1}z_{\alpha_4-\alpha_3}+X_{\alpha_1+\alpha_3}X_{\alpha_4+\alpha_2}\cdot z_{\alpha_3-\alpha_1}z_{\alpha_2-\alpha_4}\\&+X_{\alpha_1+\alpha_4}X_{\alpha_2+\alpha_3}\cdot z_{\alpha_4-\alpha_1}z_{\alpha_3-\alpha_2}=0.\end{aligned}\tag{5}\]
\emph{These, then, are the quadratic relations among the \(X_\alpha\) insofar as they follow directly from (1).}

We now have to see how many linearly independent relations the general form (4) contains. The sum \(s=\alpha+\beta\) of the indices in the quadratic products \(X_\alpha X_\beta\) appearing in (4) is the same in all three terms of the equation. \NFolio{II}{269}Indeed, by the third operation (14) \Go{en-f-II-264}{p. 264}, an individual quadratic relation will contain only terms with the same \(s\); and on the other hand, one of our relations can in any case be expressed as a linear combination only of relations that all have the same \(s\) as it does. The quadratic products of the \(X\) for a given \(s\) are
\[X_0X_s,\quad X_1X_{s-1}, \ldots,\quad X_iX_{s-i}, \ldots,\]
and there are clearly \(\frac{n+1}{2}\) of them if for now we take \(n\) to be \emph{odd}. By (4) we can express all the other \(\frac{n-3}{2}\) products in terms of the first two, in the form
\[X_iX_{s-i}=a_iX_0X_s+b_iX_1X_{s-1};\tag{6}\]
indeed, for this we choose the \(\alpha_i\) to satisfy the congruences
\[2\alpha_1\equiv 1+i-s,\quad\alpha_2\equiv-\alpha_1,\quad\alpha_3\equiv-\alpha_1+1,\quad\alpha_4\equiv-\alpha_1+i,\Mod{n}.\tag{7}\]
For fixed \(s\) this gives us \(\frac{n-3}{2}\) evidently linearly independent relations, and so in all, for the different values of \(s\), we get \(\frac{n(n-3)}{2}\).

For \emph{even \(n\)} we must distinguish whether \(s\) is odd or even. In the first case we have the \(\frac{n}{2}\) distinct products \(X_0X_s\), \(X_2X_{s-2}\), \(\ldots\), \(X_{n-2}X_{s-n+2}\); and using (4) and (7), we express the other \(\frac{n-4}{2}\) products in terms of \(X_0X_s\), \(X_{s-1}X_1\) in the form (6), which for the \(\frac{n}{2}\) values of \(s\) gives \(\frac{n(n-4)}{4}\) linearly independent relations. When \(s\) is even we use the same choice (7) as before for odd \(i\); for even values of \(i\), though, we put
\[2\alpha_1\equiv 2+i-s,\quad\alpha_2\equiv-\alpha_1,\quad\alpha_3\equiv-\alpha_1+2,\quad\alpha_4\equiv-\alpha_1+i,\Mod{n},\tag{8}\]
and from (4) we get, in place of (6), relations of the form
\[X_iX_{s-i}=c_iX_0X_s+d_iX_2X_{s-2}.\tag{9}\]
But since for each even \(s\) it is easy to count \(\frac{n+2}{2}\) distinct quadratic products \(X_iX_{s-i}\), we have found in (4) a total of \(\frac{n(n-2)}{4}\) linearly independent quadratic \NFolio{II}{270}relations for \(n\equiv s\equiv 0\Mod{2}\); their total number for even \(n\) is thus:
\[\frac{n(n-4)}{4}+\frac{n(n-2)}{4}=\frac{n(n-3)}{2}.\]
What we have just shown, then, is this: \emph{The full system of quadratic relations among the \(X_\alpha\) is given by the formulas (4) and (5) in their respective cases}\Fn{For \(n=5\), Mr. Bianchi derived the quadratic relations in the text by a more direct method of analytic geometry in the paper we have cited several times (Math. Ann. vol. 17). Halphen, too, treated these very relations for \(n=5\); see his paper \emph{“Sur la réduction des équations différentielles linéaires aux formes intégrables”\Qm{41}}, in which the \(X_\alpha\) occur for odd \(n\) in general (vol. 28 p. 289 of the \emph{“Mémoires présentés à l'Académie des Sciences de Paris”\Qm{42}}, 1883).}\Qt{41}{“On the reduction of linear differential equations to integrable forms”}\Qt{42}{“Memoirs presented to the Paris Academy of Sciences”}.

\SecHead{\SecMark{2-5-1-s10}{§ 10. Interpreting problems in the theory of division and transformation by means of the normal curves}}{§ 10.}{Interpreting problems in the theory of division and transformation by means of the normal curves.}
In what precedes we have developed the foundations of the theory of elliptic normal curves as far as we will need them in our study of modular functions. Before pursuing that aim further, though, let us pause for a moment over a few problems in the theory of division and transformation that admit a natural geometric interpretation by means of the elliptic normal curves \(C_n\). One might even try to build a systematic account of the theory of doubly periodic functions on the normal curve of order \(n\)\Fn{Cf. in particular the aim of Klein’s paper, already cited several times, \emph{Über unendlich viele Normalformen des elliptischen Integrals erster Gattung,} reports of the Munich Academy for July 1880, reprinted in Annalen vol. 17.}, though of course we would then find the material worked out explicitly in any detail only for the lowest values of \(n\)\Fn{For \(n=3\), what Mr. Pick does in \emph{Zur Theorie der elliptischen Functionen,} Math. Ann. vol. 28 (1886), fits the idea put forward in the text particularly well. He treats elliptic functions there as \emph{covariants of two points of the normal \(C_3\)}, and in particular gives explicit representations of this kind for \(\wp(u)\), \(\wp'(u)\). The investigations for \(n=4\) by Halphen in vol. 2 of his often cited work, and by Mr. Pick in the Vienna reports for 1888, follow on from these. Cf. also the reference in I, \Go{en-f-I-2}{p. 2}.}. For now, though, we draw the limits of our discussion much more narrowly: we will show only how the two kinds of coordinate systems for \(C_n\) discussed above bear on \NFolio{II}{271}certain questions in the theory of division and transformation.

First of all, the \emph{canonical} coordinate system of \(C_n\) is very closely connected with \emph{division of order \(n\) at the first level}, as we understood it in ch. 1 of the preceding part. This leads us to apply division of order \(n\) not just to \(\wp(u)\) and \(\wp'(u)\) but always to all \((n-1)\) quantities \(\wp(u)\), \(\wp'(u)\), \(\wp''(u)\), \(\ldots\) at once, the ones we took as coordinates of \(C_n\). This has important consequences, as we will see in a moment. Now in the \emph{general} division problem we are given the coordinates of an arbitrary point of the curve with transcendental argument \(u\), and our task, \emph{for the \(n^2\) points of the curve with arguments}
\[u'=\frac{u}{n}+\frac{\lambda\omega_1+\mu\omega_2}{n},\tag{1}\]
\emph{is to compute their coordinates from the ones given.} Here it is particularly useful to consider all \((n-1)\) quantities \(\wp(u)\), \(\wp'(u)\), \(\wp''(u)\), \(\ldots\) at the same time, for the \(n^2\) points (1) arise from any one of them by the subgroup \(G_{n^2}\) contained in the collineation group \(G_{2n^2}\). Accordingly, we can express all \(n^2\) systems of solutions of the general division problem \emph{linearly} in terms of one of them, though of course we must take it that, besides \(g_2\) and \(g_3\), the special division values \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) have also been adjoined. We reach these latter, and with them the \emph{special division problem of order \(n\)}, by setting \(u=0\). This problem at once takes on the form of the task of \emph{giving the coordinates of the \(n^2\) singular points in the canonical system.} Thus special trisection comes down to finding the 9 inflection points of \(C_3\) when it is given in canonical form\Fn{If \(C_3\) is given not in canonical form but in entirely arbitrary form, finding the inflection points corresponds to the general division problem; cf. Clebsch-Lindemann, \emph{Vorles. über Geometrie} I, 5th division.}, while special quadrisection comes down to finding the 16 points of stationary contact of the space curve of order four and genus 1 given in the corresponding form.

There is a similar analogy between the \emph{transformation problem of order \(n\)} and finding the \emph{singular} coordinate systems of \(C_n\). We saw above that there are four distinct inflection triangles of \(C_3\) in all; in \Go{en-2-5-1-s5}{§ 5} we found them to correspond one-to-one, in the sense explained there, to the four conjugate congruence groups \(\Gamma_4\) of level three. But it follows from the formulas \NFolio{II}{272}of the next chapter in full generality \emph{that the singular coordinate polyhedron of \(C_n\), as we fixed it, is one of \(\psi(n)\) equivalent polyhedra, which in turn correspond to the \(\psi(n)\) groups \(\Gamma_{\psi(n)}\) of level \(n\).} These are just the subgroups on which the transformation of order \(n\) is based. And so we can say: \emph{Passing from the canonical coordinate system (that is, the system of the first level) to a single singular polyhedron gives a picture of finding one root of a transformation equation.} In this statement we think of the polyhedron as a whole; if we split it into its individual planes, \emph{this corresponds}, we claim, \emph{to solving the transformation equation completely.} The reason, as we will soon see, is that the different equivalent systems of the \(X_\alpha\) for the normal curve can all be calculated from one of them \emph{linearly with numerical coefficients}. Seen from the other side, these linear formulas give us a new approach to the transformation problem itself. It would be all the more worthwhile to follow it up at some point, since it brings a number of Jacobi’s results on the transformation problem, which otherwise seem to stand alone, into a general system of relations. We will come back to this in the next chapter as the occasion arises.

\clearpage
\UnitStart{2-5-2}{3}{V, 2. The quantities Xα considered as functions of the periods ω₁, ω₂}{4}
\NFolio{II}{273}\ChapNo{Chapter 2.}\ChapTitle{The quantities \(X_\alpha\) considered as functions of the periods \(\omega_1\), \(\omega_2\).}
We now turn explicitly to our real purpose, which is to contribute to the theory of congruence moduli, by considering how the quantities introduced in the preceding chapter depend on the arguments \(\omega_1\), \(\omega_2\). The functions used to construct the \emph{canonical} coordinate system for the normal curve \(C_n\) can be disposed of at once: as quantities of level one they simply remain unchanged under any modular substitution. The quantities \(X_\alpha\), on which we based the singular coordinate system, behave quite differently. For \(n=3\) they led straight to level three, and for arbitrary \(n\) we will reach analogous results, as we already suggested in passing in the preceding chapter. First of all, we must fix once and for all the factor \(\varkappa\) that the defining formulas for the \(X_\alpha\) have so far left undetermined. By choosing it in a particular way at the beginning of this chapter, first for odd \(n\) and then for even, we will get particularly simple results when we come to determine the action of the modular substitution \(T\) on the \(X_\alpha\).

Most of what we are about to consider has a geometric meaning for the theory of elliptic normal curves. Already for \(n=3\) we found that applying certain modular substitutions meant passing from an initial singular coordinate system to the others conjugate to it. For arbitrary \(n\) we will find analogous relations. But whereas for \(n=3\) they could be seen directly from geometry alone, for general \(n\) the variety of geometric relations we encounter will force us to abandon any such line of deduction from the outset. It therefore seemed advisable \NFolio{II}{274}not to introduce the investigations we are about to undertake by means of a geometric picture drawn from the theory of elliptic normal curves at all (cf. \Go{en-2-5-2-s9}{§ 9} below, however).

\SecHead{\SecMark{2-5-2-s1}{§ 1. Final choice and representations of the additional factor ϰ of the Xα(u|ω₁, ω₂) for odd n}}{§ 1.}{Final choice and representations of the additional factor \(\varkappa\) of the \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) for odd \(n\).}
In \Go{en-2-5-1-s7}{§ 7} of the preceding chapter the \(X_\alpha\) of each order \(n\) were determined only up to a common factor \(\varkappa\) independent of \(u\). We will now specify this factor as a function of the periods for \emph{odd \(n\)} as follows\Fn{Cf. Klein, “Normalcurven” p. 34 ff.}:
\[\varkappa=\sqrt[8]{\frac{\overline{\Delta}}{\Delta^n}}=\sqrt[8]{\frac{\overline{\Delta}}{\Delta}}\cdot(\sqrt[4]{\Delta})^{-\frac{n-1}{2}}.\tag{1}\]
By our earlier theorems on the subject, the second expression for \(\varkappa\) shows that it is a single-valued modular form. Its dimension is \(\frac{3}{2}(n-1)\), and, given the meaning of \(\overline{\Delta}\) in (2) \Go{en-f-II-265}{p. 265}, it will belong to level \(n\), either absolutely or as an adjoint form.

To settle this last point at once, we will generalize the systems of formulas that gave us, on \Go{en-f-II-68}{p. 68} above, the connection between the quantity (1) and the division values of the \(\wp'\)- and \(\sigma\)-functions at a prime level. In place of the argument from function theory that we used then, it is better here to give an analytic derivation, and for this purpose we may start with the formula we know from (8) \Go{en-f-II-28}{p. 28}:
\[\sigma_{0,\mu}=-\frac{\omega_2}{\pi}\sin\frac{\mu\pi}{n}\cdot\prod_{m=1}^{\infty}\left(\frac{1-r^m\varepsilon^\mu}{1-r^m}\right)\cdot\left(\frac{1-r^m\varepsilon^{-\mu}}{1-r^m}\right).\tag{2}\]
Let us stress that the degree of division for the division values occurring in this section and the next two is to be the arbitrary odd number \(n\). Until further notice, moreover, we use \(\varepsilon\) for the \(n\)th root of unity
\[\varepsilon=e^{\frac{2i\pi}{n}},\tag{3}\]
since in fact we will no longer need the notation \(\varepsilon\) defined in (2) \Go{en-f-II-261}{p. 261} of the preceding chapter. Write out formula (2) for the numerical values \(\mu=1,\penalty300  2,\penalty300  \ldots,\penalty300  \frac{n-1}{2}\) and multiply \NFolio{II}{275}the \(\frac{n-1}{2}\) equations together. The factors on the right combine in a way that is easy to see, and we get the equation
\[c\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}=\frac{\sqrt{\frac{2n\pi}{\omega_2}}r^{\frac{n}{24}}\prod_{m=1}^{\infty}(1-r^{mn})}{\left(\sqrt{\frac{2\pi}{\omega_2}}\right)^n\left(r^{\frac{1}{24}}\prod_{m=1}^{\infty}(1-r^m)\right)^n}.\tag{4}\]
By I, \Go{en-f-I-154}{p. 154} (1), the right-hand side is nothing other than the single-valued modular form
\[\sqrt[24]{\frac{\overline{\Delta}}{\Delta^n}}=\sqrt[24]{\frac{\overline{\Delta}}{\Delta}}\cdot(\sqrt[12]{\Delta})^{-\frac{n-1}{2}},\]
so we have the identity (with \(c\) in (4) and (5) a numerical constant)
\[c\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}=\sqrt[24]{\frac{\overline{\Delta}}{\Delta^n}}.\tag{5}\]
We now fix the modular form on the right uniquely by prescribing, at \(\omega=i\infty\), the approximate value \(\left(\frac{\omega_2}{2\pi}\right)^{\frac{n-1}{2}}\cdot\sqrt{n}\), taking the positive value of \(\sqrt{n}\). The numerical constant is then clearly determined by the equation
\[c\cdot 2^{\frac{n-1}{2}}\cdot\prod_{\mu=1}^{\frac{n-1}{2}}\sin\frac{\mu\pi}{n}=(-1)^{\frac{n-1}{2}}\sqrt{n}.\]
The square of the product on the left, as one can easily read off from the cyclotomic equation for \(n\), has the value \(n:2^{n-1}\). Since all its factors are positive, the product itself thus has the value \(\sqrt{n}:2^{\frac{n-1}{2}}\). We therefore find the \emph{following relation between the \(\sigma\) division values and the cube root of the modular form given in (1):}
\[\sqrt[24]{\frac{\overline{\Delta}}{\Delta^n}}=(-1)^{\frac{n-1}{2}}\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}.\FnM\tag{6}\]\FnT{This formula first appears in Kiepert, \emph{Zur Transformationstheorie der elliptischen Functionen,} Crelle's Journal vol. 87 p. 199 ff. (1879).}

\NFolio{II}{276}On the other hand, there are important relations between the quantity (1) and the division values of \(\wp(u)\) and \(\wp'(u)\), which we will derive not directly, however, but from formula (6). For this purpose we go back to the following two formulas:
\[\wp(u)-\wp(v)=-\frac{\sigma(u-v)\cdot\sigma(u+v)}{\sigma^2(u)\cdot\sigma^2(v)},\quad\wp'(u)=-\frac{\sigma(2u)}{\sigma^4(u)}.\tag{7}\]
The first was already given in I, \Go{en-f-I-158}{p. 158} (4). To verify the second, notice that the quotient on the right is doubly periodic, has the right zeros and points of discontinuity in the period parallelogram, and has the right initial term in its power series expansion in \(u\) at \(u=0\). Substitute certain \(n\)th parts of the period \(\omega_2\) for \(u\) and \(v\) as appropriate, and then multiply the numerator and denominator in each resulting formula by a suitable common exponential factor. This gives the representations:
\[\wp_{0,2\mu}-\wp_{0,\mu}=-\frac{\sigma_{0,3\mu}}{\sigma_{0,\mu}\sigma_{0,2\mu}^2},\quad\wp_{0,\mu}'=+\frac{\sigma_{0,2\mu}}{\sigma_{0,\mu}^4}.\tag{8}\]
Write out the second of these equations for \(\mu=1,\penalty300  2,\penalty300  \cdots,\penalty300  \frac{n-1}{2}\) and multiply all the resulting formulas together. Since \(n\) is odd, the numerator gives us the product on the right of (6) again, up to a numerical factor. To determine this factor, we can use an approximation at \(\omega=i\infty\) (cf. formula (4) \Go{en-f-II-13}{p. 13}), or we can use \(\sigma_{0,n-\mu}=\sigma_{0,\mu}\). We thus find:
\[\prod_{\mu=1}^{\frac{n-1}{2}}\wp_{0,\mu}'=\frac{1}{\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}^3},\quad\sqrt[8]{\frac{\overline{\Delta}}{\Delta^n}}=\frac{(-1)^{\frac{n-1}{2}}}{\prod_{\mu=1}^{\frac{n-1}{2}}\wp_{0,\mu}'}.\tag{9}\]

If we want to proceed in the same way with the first formula in (8), we must bear in mind that the product in the numerator on the right reduces to the product (6) only \emph{if \(n\) is relatively prime to \(3\).} With this assumption for the moment, a short calculation gives us two more formulas to set alongside (9):
\[\prod_{\mu=1}^{\frac{n-1}{2}}(\wp_{0,2\mu}-\wp_{0,\mu})=\frac{\left(\frac{n}{3}\right)}{\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}^2},\quad\sqrt[12]{\frac{\overline{\Delta}}{\Delta^n}}=\frac{\left(\frac{n}{3}\right)}{\prod_{\mu=1}^{\frac{n-1}{2}}(\wp_{0,2\mu}-\wp_{0,\mu})}.\tag{10}\]

\NFolio{II}{277}One particularly important result we draw from these formulas also settles our opening question: \emph{The modular form (1) belongs absolutely to level \(n\) for all odd \(n\); the same holds even for its cube root, provided that the odd number \(n\) is relatively prime to \(3\).} That this last condition is necessary as well follows by applying formula (4) \Go{en-f-II-25}{p. 25} to the right-hand side of equation (6).

\SecHead{\SecMark{2-5-2-s2}{§ 2. Representations of the normalized Xα(u|ω₁, ω₂) and determination of their level for odd n}}{§ 2.}{Representations of the normalized \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) and determination of their level for odd \(n\).}
After these preliminaries about the additional factor \(\varkappa\) with which we will finish normalizing the \(X_\alpha\), let us now copy out from (9) and (11) \Go{en-f-II-263}{p. 263} the final form of the \(X_\alpha\) for our odd \(n\). We find:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=(-1)^\alpha\sqrt[8]{\frac{\overline{\Delta}}{\Delta^n}}\cdot e^{-G_1u^2}\cdot\sigma_{\frac{\alpha}{n},0}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right).\tag{1}\]
Alongside this we have the representation in terms of the function \(\vartheta_1\):
\[X_\alpha(u\,|\,\omega_1, \omega_2)=(-1)^\alpha\cdot\frac{e^{\frac{n\eta_2u^2}{2\omega_2}}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\Delta^n}}\cdot z^{-\alpha}r^{\frac{\alpha^2}{2n}}\cdot\vartheta_1\left(\frac{nu-\alpha\omega_1}{\omega_2}\pi, r^n\right);\tag{2}\]
and finally the series expansion:
\[X_\alpha=\frac{(-1)^\alpha}{i}\cdot\frac{e^{\frac{n\eta_2}{2\omega_2}u^2}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\Delta^n}}\cdot\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{((2m+1)n-2\alpha)^2}{8n}}z^{\frac{(2m+1)n-2\alpha}{2}}.\tag{3}\]
\emph{The \(X_\alpha\) normalized in this way, as homogeneous functions of their three arguments \(u\), \(\omega_1\), \(\omega_2\), have dimension \(\frac{3n-1}{2}\)}\Fn{Of course, there is nothing new about considering the transformed \(\vartheta_1\)-function in (2). But it seems to have been Mr. Klein who first carried out this form-theoretic normalization; besides “Normalcurven” one should also see the note \emph{“Über gewisse Teilwerte der \(\vartheta_1\)-Function”} Math. Ann. vol. 17 (1881). The real advantage of the normalization only becomes apparent further on, in the simple group-theoretic behavior of the \(X_\alpha\).}. To determine the level of these \(X_\alpha\), however, we will derive a few more representations of them in terms of the functions \(\sigma\), \(\wp\), \(\wp'\), which will also matter for what we do in the next section.

\NFolio{II}{278}We already know from the preceding chapter that the quotient \(X_0(u):\sigma^n(u)\) is doubly periodic, and in fact of degree \(n-1\). Since it is also an even function of \(u\) and is discontinuous only at the vertices of the parallelogram tessellation, it must be a polynomial of degree \(\frac{n-1}{2}\) in \(\wp(u)\). In fact, we have the representation directly:
\[e^{-G_1u^2}\cdot\frac{\sigma\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right)}{\sigma^n(u\,|\,\omega_1, \omega_2)}=\prod_{\mu=1}^{\frac{n-1}{2}}(\wp(u)-\wp_{0,\mu}).\tag{4}\]
Notice that the zeros on the left of (4) coincide with those on the right, and that once again the initial terms of the series expansions in \(u\) on the two sides agree. From (1) and (4), together with formula (9) of the preceding section, we now find:
\[X_0(u\,|\,\omega_1, \omega_2)=(-1)^{\frac{n-1}{2}}\sigma^n(u)\cdot\prod_{\mu=1}^{\frac{n-1}{2}}\left(\frac{\wp(u)-\wp_{0,\mu}}{\wp_{0,\mu}'}\right),\FnM,\tag{5}\]\FnT{It is easy to see that from here one could derive formulas relating the singular coordinate system of \(C_n\) to the canonical one. But for that purpose the canonical coordinate system would have to be built using higher powers of \(\wp(u)\) rather than higher derivatives of this function. And to carry this approach through to the end without difficulty, we would also have to refer, in general, to the action of modular substitutions on the \(X_\alpha\), which we will determine only later.}
and so, using (IV) \Go{en-f-II-264}{p. 264}, we get in general:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=(-1)^{\alpha+\frac{n-1}{2}}\sigma_{\alpha,0}^n(u)\cdot\prod_{\mu=1}^{\frac{n-1}{2}}\left(\frac{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{0,\mu}}{\wp_{0,\mu}'}\right).\tag{6}\]

A short calculation from (7) \Go{en-f-II-276}{p. 276} also gives:
\[\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{0,\mu}=-\frac{\sigma_{\alpha,\mu}(u)\cdot\sigma_{\alpha,-\mu}(u)}{\sigma_{\alpha,0}^2(u)\cdot\sigma_{0,\mu}^2}.\]
Substitute this in (6) and use the first formula (9) of the preceding section to eliminate the division values of \(\wp'\). We arrive at the following representation of the \(X_\alpha\):
\[X_\alpha(u\,|\,\omega_1, \omega_2)=(-1)^\alpha\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}\prod_{\mu=-\frac{n-1}{2}}^{\frac{n-1}{2}}\sigma_{\alpha,\mu}(u),\tag{7}\]
\NFolio{II}{279}which gives the first formula (1) \Go{en-f-II-257}{p. 257} in its final form. To make one last small change to formula (6), first consider the product
\[\prod_{\lambda=1}^{\frac{n-1}{2}}\left(\frac{\wp(u)-\wp_{\lambda,0}}{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{\lambda,0}}\right),\tag{8}\]
with \(\alpha\) not equal to 0. At \(u=0\) its numerator becomes infinite to order \(n-1\), while one of the factors in its denominator has a simple zero. The whole product (8) thus has a point of discontinuity of order \(n\) there. In the same way we find a zero of order \(n\) at \(\frac{\alpha\omega_1}{n}\), while (8) is finite and nonzero everywhere else in the period parallelogram. Thus (8) agrees, up to a factor independent of \(u\), with the \(n\)th power of the quotient \(\sigma_{\alpha,0}(u):\sigma(u)\), which is of course likewise doubly periodic (cf. (4) \Go{en-f-II-25}{p. 25}). Indeed, the formula in question is easy to derive directly: use (7) \Go{en-f-II-276}{p. 276} to express each of the \(\wp\)-differences in (8) in terms of the \(\sigma\)-functions. We thus find:
\[(-1)^\alpha\left(\frac{\sigma_{\alpha,0}(u)}{\sigma(u)}\right)^n=\prod_{\lambda=1}^{\frac{n-1}{2}}\left(\frac{\wp(u)-\wp_{\lambda,0}}{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{\lambda,0}}\right).\tag{9}\]
Multiplying this formula by (6), we get the following final representation of the \(X_\alpha\):
\[\begin{aligned}&\frac{X_\alpha(u\,|\,\omega_1, \omega_2)}{\sigma^n(u)}=\\&=(-1)^{\frac{n-1}{2}}\prod_{\mu=1}^{\frac{n-1}{2}}\left(\frac{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{0,\mu}}{\wp_{0,\mu}'}\right)\prod_{\lambda=1}^{\frac{n-1}{2}}\left(\frac{\wp(u)-\wp_{\lambda,0}}{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{\lambda,0}}\right).\end{aligned}\tag{10}\]
Formula (5) is its immediate counterpart for the special case \(\alpha=0\). —

We can now answer the question of the level of the quantities \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) without difficulty. Since only quantities of level one and of level \(n\) stand on the right of (10), it follows \emph{that the \(X_\alpha\), for odd \(n\), belong absolutely to level \(n\).} But this theorem is still only preliminary: we want to determine the congruence group of level \(n\) consisting of the substitutions that take all \(n\) functions \(X_\alpha\) into themselves at once. Now the \NFolio{II}{280}system of zeros of \(X_\lambda\) in the period parallelogram is given by
\[\frac{\lambda\omega_1}{n}+\mu\cdot\frac{\omega_2}{n},\quad\mu=0, 1, \ldots, n-1.\FnM\tag{11}\]\FnT{To avoid confusing the index of the functions \(X\) with the coefficient \(\alpha\) of the substitution, we denote the index by \(\lambda\) for the moment.}
Thus, for \(X_\lambda(u | \alpha\omega_1+\beta\omega_2,\penalty300  \gamma\omega_1+\delta\omega_2)=X_\lambda(u\,|\,\omega_1,\penalty300  \omega_2)\) to hold, the system of points
\[\frac{\lambda(\alpha\omega_1+\beta\omega_2)}{n}+\mu\cdot\frac{\gamma\omega_1+\delta\omega_2}{n}=\frac{(\lambda\alpha+\mu\gamma)\omega_1}{n}+\frac{(\lambda\beta+\mu\delta)\omega_2}{n},\tag{12}\]
formed for \(\mu=0,\penalty300  1,\penalty300  \ldots,\penalty300  n-1\) at each fixed value of \(\lambda\), must give us back the system (11) up to integral combinations of the periods. This is clearly so if and only if \(\alpha\equiv 1\), \(\gamma\equiv 0, \Mod{n}\), from which \(\delta\equiv 1\) follows at once. But from a fact that will come out later (namely, that the \(X_\alpha\) are reproduced linearly under an arbitrary modular substitution), we can conclude that the congruence group we are looking for, whose substitutions leave all \(n\) of the \(X_\alpha\) unchanged at once, is normal. We therefore infer \(\beta\equiv 0\) and thus the result: \emph{For odd \(n\), the \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) all remain unchanged only under the substitutions of the homogeneous principal congruence group of level \(n\) and of index \(n\varphi(n)\psi(n)\) (cf. I, p. \(460\)).}

\SecHead{\SecMark{2-5-2-s3}{§ 3. The modular forms of level n, zα, yα, etc., and their relation to the division values for odd n}}{§ 3.}{The modular forms of level \(n\), \(z_\alpha\), \(y_\alpha\), etc., and their relation to the division values for odd \(n\).}
If the \(X_\alpha(u)\) belong to level \(n\), then the same must be true of \(X_\alpha(0)\), that is, of their values at zero, and of the values at zero of their derivatives with respect to \(u\). Now these values at zero are just the coefficients \(z_\alpha\), \(y_\alpha\), etc., of the series expansion
\[X_\alpha(u)=z_\alpha+y_\alpha u+x_\alpha\frac{u^2}{2}+w_\alpha\frac{u^3}{6}+v_\alpha\frac{u^4}{24}+\cdots,\]
which we already gave in (12) \Go{en-f-II-267}{p. 267}. \emph{Thus in the \(z_\alpha\), \(y_\alpha\), \(x_\alpha\), and so on we have modular forms of level \(n\), clearly of dimensions \(\frac{3n-1}{2}\), \(\frac{3n-3}{2}\), \(\frac{3n-5}{2}\), and so on, in that order. By relations (13) and (14), already worked out on p. \(267\), we have \(\frac{n-1}{2}\) essentially distinct quantities \(z_\alpha\), just as many \(x_\alpha\), and so on, whereas there are \(\frac{n+1}{2}\) moduli \(y_\alpha\), \(w_\alpha\), and so on.} The modular forms we have just found, \NFolio{II}{281}and especially the \(z_\alpha\), are among the simplest we can get hold of at all; we therefore draw at once a series of conclusions about them that follow directly from the formulas of the preceding sections.

First, from formula (1) of the preceding section, we have this representation of the \(z_\alpha\):
\[z_\alpha(\omega_1, \omega_2)=(-1)^\alpha\sqrt[8]{\frac{\overline{\Delta}}{\Delta^n}}\sigma_{\frac{\alpha}{n},0}\left(\omega_1, \frac{\omega_2}{n}\right),\tag{1}\]
or, from formula (2) in the same section:
\[z_\alpha(\omega_1, \omega_2)=\frac{(-1)^{\alpha+1}}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\Delta^n}}r^{\frac{\alpha^2}{2n}}\vartheta_1(\alpha\omega\pi, r^n),\tag{2}\]
followed by the series expansion:
\[z_\alpha(\omega_1, \omega_2)=\frac{(-1)^{\alpha+1}i}{\sqrt{\frac{\omega_2}{2n\pi}}\sqrt[8]{\Delta^n}}\cdot\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{((2m+1)n-2\alpha)^2}{8n}}.\tag{3}\]
We can also read off series expansions in \(r\) for the \(y_\alpha\) almost directly from (3) \Go{en-f-II-277}{p. 277}, namely:
\[\begin{aligned}&y_\alpha(\omega_1, \omega_2)=\\&=\frac{(-1)^\alpha\sqrt{2n}}{\left(\sqrt{\frac{\omega_2}{\pi}}\sqrt[24]{\Delta^n}\right)^3}\sum_{m=-\infty}^{\infty}(-1)^m((2m+1)n-2\alpha)r^{\frac{((2m+1)n-2\alpha)^2}{8n}},\end{aligned}\tag{4}\]
while the corresponding expansions for the \(x_\alpha\) and so on are a little more complicated because of the exponential factor before the summation sign in formula (3) \Go{en-f-II-277}{p. 277}.

The formulas of the preceding section also give us some \emph{expressions for \(z_\alpha\) and \(y_0\) in terms of the division values of degree \(n\).} First we take from (7) \Go{en-f-II-278}{p. 278}:
\[z_\alpha=(-1)^\alpha\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}\prod_{\mu=-\frac{n-1}{2}}^{\frac{n-1}{2}}\sigma_{\alpha,\mu}.\tag{5}\]
Then for \(\alpha=0\) we find, again from (7) \Go{en-f-II-278}{p. 278}, using (9) \Go{en-f-II-276}{p. 276}:
\[y_0=(-1)^{\frac{n-1}{2}}\prod_{\mu=1}^{\frac{n-1}{2}}\sigma_{0,\mu}^3=(-1)^{\frac{n-1}{2}}\prod_{\mu=1}^{\frac{n-1}{2}}\frac{1}{\wp_{0,\mu}'}.\tag{6}\]
\NFolio{II}{282}Formula (6) \Go{en-f-II-278}{p. 278} gives a second representation of the \(z_\alpha\) of this kind:
\[z_\alpha=(-1)^{\alpha+\frac{n-1}{2}}\sigma_{\alpha,0}^n\prod_{\mu=1}^{\frac{n-1}{2}}\left(\frac{\wp_{\alpha,0}-\wp_{0,\mu}}{\wp_{0,\mu}'}\right).\tag{7}\]
If we wish, we can eliminate the factor \(\sigma_{\alpha,0}^n\) here by using (9) \Go{en-f-II-279}{p. 279}. For at \(u=0\) that formula reads:
\[(-1)^\alpha\sigma_{\alpha,0}^n=\left(\frac{u}{\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{\alpha,0}}\right)_{\lim u=0}\cdot\sideset{}{'}\prod_{\lambda=1}^{\frac{n-1}{2}}\frac{1}{\wp_{\alpha,0}-\wp_{\lambda,0}},\]
except that the value \(\lambda\equiv\pm\alpha\) must be omitted from the product on the right. As usual, we have marked this with a superscript on the product sign. Taking the indicated limit gives:
\[\wp_{\alpha,0}'\sideset{}{'}\prod_{\lambda=1}^{\frac{n-1}{2}}(\wp_{\alpha,0}-\wp_{\lambda,0})=\frac{(-1)^{\alpha+1}}{\sigma_{\alpha,0}^n}.\tag{8}\]
But we will not write out the result of substituting this value of \(\sigma_{\alpha,0}^n\) into formula (7).

\emph{On the other hand, we can express the division values in terms of the modular forms \(z_\alpha\) and so on.} To do this, consider the sum
\[\sum_{\mu=0}^{n-1}\varepsilon^{-\mu\alpha}Z\left(u-\frac{\mu\omega_2}{n}\right),\tag{9}\]
where \(\alpha\) is to be one of the numbers \(1,\penalty300  2,\penalty300  \ldots,\penalty300  n-1\), and \(Z(u)\) denotes the elliptic integral of the second kind in (1) I, \Go{en-f-I-155}{p. 155}. By formulas (2) there, (9) is a doubly periodic function, and, as we can see, of degree \(n\), whose \(n\) points of discontinuity in the parallelogram coincide with the zeros of \(X_0(u)\). By Hermite's theorem there must therefore be a representation:
\[\sum_{\mu=0}^{n-1}\varepsilon^{-\mu\alpha}Z\left(u-\frac{\mu\omega_2}{n}\right)=\frac{\sum_{\lambda=0}^{n-1}c_\lambda X_\lambda(u)}{X_0(u)}.\tag{10}\]
To determine the coefficients \(c\), put \(u-\frac{\omega_2}{n}\) in place of \(u\) in (10), use formula (13) \Go{en-f-II-264}{p. 264} for the right-hand side, and multiply the resulting relation by \(\varepsilon^{-\alpha}\). This gives: \NFolio{II}{283}\[\begin{aligned}&\sum_{\mu=0}^{n-1}\varepsilon^{-(\mu+1)\alpha}Z\left(u-\frac{(\mu+1)\omega_2}{n}\right)\\&=\sum_{\mu=0}^{n-1}\varepsilon^{-\mu\alpha}Z\left(u-\frac{\mu\omega_2}{n}\right)+\{Z(u-\omega_2)-Z(u)\}\\&=\frac{\sum_{\lambda=0}^{n-1}c_\lambda\varepsilon^{\lambda-\alpha}X_\lambda(u)}{X_0(u)}.\end{aligned}\tag{11}\]
Subtract (10) from (11) and use I, \Go{en-f-I-155}{p. 155} (2). We find:
\[\{c_0(\varepsilon^{-\alpha}-1)-\eta_2\}X_0+\sum_{\lambda=1}^{n-1}c_\lambda(\varepsilon^{\lambda-\alpha}-1)X_\lambda=0,\tag{12}\]
a linear identity among the \(X\). Since all its coefficients must vanish, we find \(c_0\) from \(c_0(\varepsilon^{-\alpha}-1)=\eta_2\), while of the remaining \(c_\lambda\) only \(c_\alpha\) is nonzero. To determine \(c_\alpha\), expand (10) on both sides in powers of \(u\). On the left the initial term is \(-u^{-1}\), but on the right it is \(\frac{c_\alpha z_\alpha}{y_0}u^{-1}\). To put the final formula in a slightly more general form, write \(\left(u-\frac{\lambda\omega_1}{n}\right)\) in place of \(u\). We then find:
\[\sum_{\mu=0}^{n-1}\varepsilon^{-\mu\alpha}Z\left(u-\frac{\lambda\omega_1+\mu\omega_2}{n}\right)=\frac{\eta_2}{\varepsilon^{-\alpha}-1}-\frac{y_0X_{\alpha+\lambda}(u)}{z_\alpha X_\lambda(u)}.\FnM\tag{13}\]\FnT{The formula we have found here was already given by Jacobi (in quite different notation, of course) and made the basis of the so-called inverse transformation; cf. \emph{“Suite des notices sur les fonctions elliptiques”} IV, Crelle's Journal vol. 4 (1829), or Ges. Werke I, p. 271 ff. Mr. Kiepert recast Jacobi's formula as the corresponding formula for the functions introduced by Weierstrass in a paper we have already had occasion to mention; cf. \emph{“Transformationsgleichungen und Division der elliptischen Functionen”}, Crelle's Journal vol. 76 p. 34 ff. (1873). See also Frobenius and Stickelberger, \emph{Über Addition und Multiplication der elliptischen Functionen,} Crelle's Journal vol. 88 p. 146 ff. (1879).}

Now differentiate formula (13) with respect to \(u\) for \(\lambda=0\). This gives:
\[\sum_{\mu=0}^{n-1}\varepsilon^{-\mu\alpha}\wp\left(u-\frac{\mu\omega_2}{n}\right)=\frac{y_0\left(X_\alpha\frac{dX_0}{du}-X_0\frac{dX_\alpha}{du}\right)}{z_\alpha X_0^2}.\tag{14}\]
Expand both sides in ascending powers of \(u\). The coefficients on the left are certain sums over division values, while on the right they are rational combinations of the \(z_\alpha\), \(y_\alpha\), and so on. \NFolio{II}{284}Equating the constant terms and then the coefficients of \(u\) gives the two relations:
\[\sum_{\mu=1}^{n-1}\varepsilon^{-\mu\alpha}\wp_{0,\mu}=\frac{z_\alpha w_0-3x_\alpha y_0}{6y_0z_\alpha},\quad\sum_{\mu=1}^{n-1}\varepsilon^{-\mu\alpha}\wp_{0,\mu}'=\frac{w_\alpha y_0-w_0y_\alpha}{3z_\alpha y_0}.\tag{15}\]
These, we repeat, hold only for \(\alpha=1,\penalty300  2,\penalty300  \ldots,\penalty300  n-1\). To get corresponding formulas for \(\alpha=0\), we turn to formula (5) \Go{en-f-II-278}{p. 278} for the division values of \(\wp\), expanding it again on both sides in powers of \(u\). A short calculation comparing the coefficients of \(u\) and \(u^3\) on the two sides gives:
\[\sum_{\mu=1}^{n-1}\wp_{0,\mu}=-\frac{w_0}{3y_0}.\tag{16}\]
Finally, since \(\wp_{0,-\mu}'=-\wp_{0,\mu}'\), for the function \(\wp'\) we have simply:
\[\sum_{\mu=1}^{n-1}\wp_{0,\mu}'=0.\tag{17}\]
A simple combination of the relations we have just found now gives the expressions we wanted for the division values of \(\wp\), \(\wp'\) in terms of the \(z_\alpha\), \(y_\alpha\), and so on. We find:
\[\left\{\begin{aligned}&\wp_{0,\mu}=-\frac{w_0}{2ny_0}-\sum_{\alpha=1}^{\frac{n-1}{2}}\frac{\varepsilon^{\mu\alpha}+\varepsilon^{-\mu\alpha}}{2n}\cdot\frac{x_\alpha}{z_\alpha},\\&\wp_{0,\mu}'=\sum_{\alpha=1}^{\frac{n-1}{2}}\frac{\varepsilon^{\mu\alpha}-\varepsilon^{-\mu\alpha}}{3n}\cdot\left(\frac{w_\alpha}{z_\alpha}-\frac{w_0y_\alpha}{y_0z_\alpha}\right).\end{aligned}\right.\FnM\tag{18}\]\FnT{These relations stand alongside the formulas in which Mr. Kronecker expresses the division values of the functions \(\sin^2\) am \(u\) in terms of the roots of Jacobi's modular and multiplier equations; see the Berliner Monatsberichte for 1875 p. 498 ff.}

To get corresponding representations of the division values \(\wp_{\lambda,\mu}\), \(\wp_{\lambda,\mu}'\) with nonzero \(\lambda\), we can apply suitable modular substitutions to (18). How they act on the modular forms \(z_\alpha\) and so on will soon be the main subject of our investigation\Fn{For the so-called \Sp{Abel relations} among the division values of \(\wp\), \(\wp'\), which can be derived from formula (13) in the text, we refer to Mr. F. Engel's note on the subject in the Berichte der Kgl. Sächs. Gesell. der Wiss. for 1884; see also “Normalcurven” p. 43 (note).}.

\NFolio{II}{285}\SecHead{\SecMark{2-5-2-s4}{§ 4. Final choice and representation of the additional factor ϰ of the Xα(u|ω₁, ω₂) for even n}}{§ 4.}{Final choice and representation of the additional factor \(\varkappa\) of the \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) for even \(n\).}
As we prepare to carry out the investigations of the preceding sections for \emph{even \(n\)} as well, we follow Mr. Hurwitz\Fn{Math. Ann. vol. 27 p. 195.} and for even orders \(n\) give the quantity \(\varkappa\), still left undetermined in (11) \Go{en-f-II-266}{p. 266}, the following meaning:
\[\varkappa=\sqrt[8]{\overline{\Delta}\cdot\Delta}=\sqrt[4]{\Delta}\cdot\sqrt[8]{\frac{\overline{\Delta}}{\Delta}}.\tag{1}\]
We will explain below why this choice of \(\varkappa\) is suitable, and in a certain sense even the only suitable one. First note that the modular form of dimension \(-3\) we have chosen for \(\varkappa\) is adjoint to level \(n\): when a modular substitution congruent to the identity modulo \(n\) is applied, it is in general multiplied by an 8th root of unity. Our first task is to determine this root of unity, so we introduce a representation of \(\varkappa\) that we can deal with directly using the tools of our earlier investigations, which is not the case with \(\sqrt[8]{\overline{\Delta}\cdot\Delta}\).

Write out formula (2) \Go{en-f-II-274}{p. 274}, which holds for both odd and even \(n\), for \(\mu=1,\penalty300  2,\penalty300  \ldots,\penalty300  n-1\). Multiply the \((n-1)\) equations together and collect the products on the right once more by the same principle as above (\Go{en-f-II-274}{p. 274}). It follows\Fn{In our notation for the division values we must now indicate the degree of division explicitly throughout.}:
\[\prod_{\mu=1}^{n-1}\sigma_{0,\frac{\mu}{n}}=\sigma_{0,\frac{1}{2}}\cdot\prod_{\mu=1}^{\frac{n-2}{2}}\sigma_{0,\frac{\mu}{n}}^2=-\sqrt[12]{\frac{\overline{\Delta}}{\Delta^n}}.\tag{2}\]
Here again the numerical factor was determined from the cyclotomic equation. From (2) we further get:
\[\sqrt[4]{\overline{\Delta}\cdot\Delta}=-\sqrt[4]{\Delta^n}\cdot\left(\sqrt[4]{\Delta}\cdot\sigma_{0,\frac{1}{2}}^3\right)\cdot\prod_{\mu=1}^{\frac{n-2}{2}}\sigma_{0,\frac{\mu}{n}}^6.\tag{3}\]
Apart from a numerical factor, the expression in parentheses on the right is the reciprocal of \(\sqrt[4]{\lambda(\lambda-1)}\)\Fn{Cf. the formulas on \Go{en-f-II-29}{p. 29} ff.}. Substitute this reciprocal in (3), \NFolio{II}{286}take the square root on both sides, and then determine the numerical factor by approaching \(\omega=i\infty\). This gives the representation we wanted for \(\varkappa\):
\[\varkappa=\sqrt[8]{\overline{\Delta}\cdot\Delta}=(-1)^{\frac{n-2}{2}}\sqrt{2}\cdot\frac{(\sqrt[4]{\Delta})^{\frac{n}{2}}}{\sqrt[8]{\lambda(\lambda-1)}}\cdot\prod_{\mu=1}^{\frac{n-2}{2}}\sigma_{0,\frac{\mu}{n}}^3.\tag{4}\]

So that the substitution of the homogeneous principal congruence group of level \(n\) we are now about to apply can be recognized at once as such, we write its coefficients in the form:
\[\alpha=an+1,\quad\beta=bn,\quad\gamma=cn,\quad\delta=dn+1.\tag{5}\]
We can then calculate the changes in the separate factors on the right of (4) in order from formula (16) in I, \Go{en-f-I-627}{p. 627}, from (11) I, \Go{en-f-I-674}{p. 674}, and finally from (2) \Go{en-f-II-24}{p. 24}. We find the following results:
\[\left\{\begin{aligned}\sqrt[4]{\Delta'}&=i^{n(b+c+d)}\sqrt[4]{\Delta},\\\sqrt[8]{\lambda'(\lambda'-1)}&=e^{-\frac{n\pi i}{8}(d^2n+2d+(2b+c)(nd+1))}\sqrt[8]{\lambda(\lambda-1)},\\\prod_{\mu=1}^{\frac{n-2}{2}}\sigma_{0,\frac{\mu}{n}}'^3&=(-1)^{\frac{n(n-2)}{8}(cd+c+d)}e^{-\frac{c\pi i}{4}\cdot\frac{(n-1)(n-2)}{2}}\prod_{\mu=1}^{\frac{n-2}{2}}\sigma_{0,\frac{\mu}{n}}^3.\end{aligned}\right.\tag{6}\]

When we put these formulas together as indicated by the right-hand side of equation (4), it is convenient in the intermediate calculation to distinguish between the case in which \(n\) is divisible by 4 and the case in which it leaves remainder 2 when divided by 4. In the final result we put the two cases straight back together, and find the following change in \(\sqrt[8]{\overline{\Delta}\cdot\Delta}\) under the substitution given by (5):
\[\sqrt[8]{\overline{\Delta}'\cdot\Delta'}=(-1)^{\frac{n}{2}\left\{(b+c)(d+1)+\frac{d(d-1)}{2}\right\}}\cdot e^{\frac{\pi i}{4}(nb+nc-ncd-c)}\sqrt[8]{\overline{\Delta}\cdot\Delta}.\tag{7}\]

Contrary to what we found for odd \(n\), then, the additional factor \(\varkappa\) here by no means belongs absolutely to level \(n\), but rather to level \(8n\), as we readily see. Thus it is not possible to express the present \(\varkappa\) in terms of division values of \(\wp\) or \(\wp'\) of degree \(n\), along the lines of formulas (9) and (10) \Go{en-f-II-276}{p. 276}, for example. From the equation that follows from (8) \Go{en-f-II-276}{p. 276},
\[\wp_{0,\mu}'^2(\wp_{0,2\mu}-\wp_{0,\mu})=-\frac{\sigma_{0,3\mu}}{\sigma_{0,\mu}^9},\tag{8}\]
one might try, for all numbers \(n\) not divisible by 3, to make use of the formula: \NFolio{II}{287}\[\prod_{\mu=1}^{\frac{n-2}{2}}\wp_{0,\mu}'^2(\wp_{0,2\mu}-\wp_{0,\mu})=\pm\prod_{\mu=1}^{\frac{n-2}{2}}\frac{1}{\sigma_{0,\mu}^8}.\tag{9}\]
Even so, (4) takes us from here only to \(\sqrt[3]{\overline{\Delta}\cdot\Delta}\), not to \(\sqrt[8]{\overline{\Delta}\cdot\Delta}\).

\SecHead{\SecMark{2-5-2-s5}{§ 5. Representations of the normalized Xα(u|ω₁, ω₂) and determination of their level for even n}}{§ 5.}{Representations of the normalized \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) and determination of their level for even \(n\).}
With this choice of \(\varkappa\), the \(X_\alpha\) for \emph{even} numbers \(n\) have become \emph{homogeneous functions of dimension \(-2\)} in the three arguments \(u\), \(\omega_1\), \(\omega_2\). To begin with, we have the following two explicit representations of them:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=e^{-\frac{\pi i\alpha}{2n}+\frac{3\pi i}{4}}\cdot\sqrt[8]{\overline{\Delta}\cdot\Delta}\cdot e^{-G_1u^2}\cdot\sigma_{\frac{\alpha}{n}+\frac{1}{2},\frac{1}{2}}\left(u\,|\,\omega_1, \frac{\omega_2}{n}\right);\tag{1}\]
\[X_\alpha(u\,|\,\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot e^{\frac{n\eta_2}{2\omega_2}u^2}\cdot z^{-\alpha}r^{\frac{\alpha^2}{2n}}\cdot\vartheta_3\left(\frac{nu-\alpha\omega_1}{\omega_2}\pi, r^n\right).\tag{2}\]
To these we may add the series expansion:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot e^{\frac{n\eta_2}{2\omega_2}u^2}\cdot\sum_{m=-\infty}^{\infty}r^{\frac{(mn-\alpha)^2}{2n}}z^{mn-\alpha}.\tag{3}\]
We can just as easily give a representation of the \(X_\alpha\) in terms of the function \(\wp\) as we did for odd \(n\) in (6) \Go{en-f-II-278}{p. 278}. First, as we readily verify, we find for \(X_0(u)\):
\[\frac{X_0(u)}{\sigma^n(u)}=z_0\cdot\prod_{\mu=0}^{\frac{n-2}{2}}\left(\wp(u)-\wp_{\frac{1}{2},\frac{2\mu+1}{2n}}\right),\tag{4}\]
and then, by formula (IV) \Go{en-f-II-264}{p. 264}, in general:
\[X_\alpha(u\,|\,\omega_1, \omega_2)=z_0\sigma_{\frac{\alpha}{n},0}^n(u)\prod_{\mu=0}^{\frac{n-2}{2}}\left(\wp\left(u-\frac{\alpha\omega_1}{n}\right)-\wp_{\frac{1}{2},\frac{2\mu+1}{2n}}\right).\tag{5}\]
Using the first formula (7) \Go{en-f-II-276}{p. 276} brings us back from here to the original \(\sigma\)-product (1) \Go{en-f-II-257}{p. 257} for the function \(X_\alpha\). But we will leave this and other ways of recasting the \(X_\alpha\) aside, and base the rest of our discussion on the formulas we have found so far.

To determine the level of the functions \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\), we must now go into a little more detail. \NFolio{II}{288}To avoid a clash of notation, we denote the index of the functions \(X\) by \(\lambda\) for the moment. If we also use the abbreviation \(\lambda'=\lambda+\frac{n}{2}\), we can list the zeros of \(X_\lambda(u)\) in the period parallelogram as follows:
\[\frac{\lambda'\omega_1}{n}+\frac{2\mu+1}{2n}\cdot\omega_2,\quad\mu=0, 1, \cdots, n-1.\tag{6}\]
Now if \(X_\lambda(u | \alpha\omega_1+\beta\omega_2, \gamma\omega_1+\delta\omega_2)=X_\lambda(u)\) is to hold, we conclude just as we did for odd \(n\) (\Go{en-f-II-280}{p. 280}) that the system of points
\[\left(\frac{\alpha\lambda'}{n}+\frac{\gamma(2\mu+1)}{2n}\right)\omega_1+\left(\frac{\beta\lambda+\delta\mu}{n}+\frac{\beta n+\delta}{2n}\right)\omega_2,\tag{7}\]
up to integral combinations of the periods, must once again reduce to the system of points (6). In particular, then,
\[\frac{(\alpha-1)\lambda'}{n}+\frac{\gamma(2\mu+1)}{2n}\]
must be an integer for arbitrary integral \(\lambda'\), \(\mu\), so the necessary conditions are \(\alpha\equiv 1\Mod{n}\) and \(\gamma\equiv 0\Mod{2n}\). A further immediate consequence is \(\delta\equiv 1\Mod{n}\), and finally \(\beta\equiv 0\Mod{2n}\) follows from the fact, already mentioned several times, that the modular substitutions that take all the \(X_\alpha\) into themselves form a normal subgroup. It is precisely this normal subgroup that we now want to determine.

The conditions we have found,
\[\alpha\equiv\delta\equiv 1\Mod{n},\quad\beta\equiv\gamma\equiv 0\Mod{2n},\tag{8}\]
are clearly sufficient for the system of points (7) to be identical with the one given in (6). Thus the product on the right of (5) remains entirely unchanged under a modular substitution satisfying these conditions. The same follows at once for the factor \(\sigma_{\alpha,0}^n(u)\) from (2) \Go{en-f-II-24}{p. 24}, so the action of such a modular substitution on \(X_\alpha\) is the same as its action on:
\[z_0(\omega_1, \omega_2)=\frac{-1+i}{\sqrt{2}}\cdot\sqrt[8]{\overline{\Delta}\cdot\Delta}\cdot\sigma_{\frac{1}{2},\frac{1}{2}}\left(\omega_1, \frac{\omega_2}{n}\right).\tag{9}\]

But to determine how the quantity \(z_0\) changes, we use the notation for our modular substitution already introduced in (5) \Go{en-f-II-286}{p. 286} and put, more precisely:
\[\beta=nb=2nb_0,\quad\gamma=nc=2nc_0.\tag{10}\]
\NFolio{II}{289}The numbers \(a\), \(b_0\), \(c_0\), \(d\) used here then satisfy the condition
\[n\cdot ad+a+d=4nb_0c_0,\quad a+d\equiv 0, \Mod{2}.\tag{11}\]
We denote the \(\sigma\)-factor on the right of (9) by \(\overline{\sigma}_{\frac{1}{2},\frac{1}{2}}\), since it belongs to the transformed periods. From (2) \Go{en-f-II-24}{p. 24} we find that the substitution we are applying has the effect:
\[\overline{\sigma}_{\frac{1}{2},\frac{1}{2}}'=(-1)^{c_0+c_0d\cdot\frac{n}{2}+ad\cdot\left(\frac{n}{2}\right)^2+\frac{d-a}{2}\cdot\frac{n}{2}}\cdot i^{-c_0}\overline{\sigma}_{\frac{1}{2},\frac{1}{2}}.\tag{12}\]
Now bring in formula (7) \Go{en-f-II-286}{p. 286} as well. An easy calculation gives the change in \(z_0\):
\[z_0'=(-1)^{\frac{n}{2}\left(b_0+c_0-\frac{a(a+1)}{2}\right)}z_0.\tag{13}\]
We can now read off the final results. First:

\emph{If \(n\) is divisible by \(4\), then the \(X_\alpha\), considered as functions of the periods, are moduli of level \(2n\): they all remain unchanged only under the subgroup characterized by (8), which is at once seen to be a congruence group of level \(2n\) and of index \(n\varphi(2n)\psi(2n)\).}

If, on the other hand, \(n\) is twice an odd number, it follows easily from (11) that \(a\equiv d\Mod{4}\). Thus, with \(k\) now denoting an arbitrary integer, we have, in addition to (8), the following condition for the \(X_\alpha\) to remain completely unchanged:
\[a\equiv d\equiv k\Mod{4},\quad b_0+c_0\equiv\frac{k(k+1)}{2}\Mod{2}.\tag{14}\]
Let us put it in the alternative form:
\[\alpha\equiv\delta\equiv 1+kn,\quad\beta+\gamma\equiv nk(k+1)\Mod{4n}.\tag{15}\]
Hence the further result:

\emph{If \(n\) leaves remainder \(2\) when divided by \(4\), then the \(X_\alpha\), as functions of the periods, are moduli only once we reach level \(4n\), and as such they all belong to a normal subgroup of index}
\[\frac{n}{2}\varphi(4n)\psi(4n).\]
In fact, one readily counts eight substitutions incongruent modulo \(4n\) that satisfy (8) and (15).

\SecHead{\SecMark{2-5-2-s6}{§ 6. Introduction of the modular forms zα, yα, etc. of level 2n or 4n for even values of n}}{§ 6.}{Introduction of the modular forms \(z_\alpha\), \(y_\alpha\), etc. of level \(2n\) or \(4n\) for even values of \(n\).}
The values at zero of the \(X_\alpha\), and then of their derivatives with respect to \(u\), give us the modular forms of dimension \(-2\), \(-3\), and so on that we denoted by \(z_\alpha\), \(y_\alpha\), and so on. Their \NFolio{II}{290}level, of course, is again \(2n\) or \(4n\), according as \(n\) is divisible by 4 or \(\equiv 2\Mod{4}\). Perhaps the only thing to point out is that the \emph{quotients} of the \(z_\alpha\), and likewise those of the \(y_\alpha\) and so on, as modular functions in any case already belong to the congruence group of level \(2n\) characterized by (8) \Go{en-f-II-288}{p. 288}. This follows from what we found in the preceding section: when we apply a substitution of this subgroup, the \(z_\alpha\) either all change sign or all remain unchanged.

\emph{There are \(\frac{n+2}{2}\) distinct moduli \(z_\alpha\), for which we can take \(z_0\), \(z_1\), \(z_2\), \(\ldots z_{\frac{n}{2}}\). By contrast there are \(\frac{n-2}{2}\) essentially distinct moduli \(y_\alpha\), say \(y_1\), \(y_2\), \(\ldots\), \(y_{\frac{n-2}{2}}\)} (cf. (15) \Go{en-f-II-267}{p. 267}). \emph{In this respect the \(x_\alpha\), \(w_\alpha\), and so on always follow the same pattern as the \(z_\alpha\) and \(y_\alpha\).}

But our main object here is to collect the analytic representations of our modular forms that follow from the equations of the preceding section. For the \(\frac{n+2}{2}\) modular forms \(z_\alpha(\omega_1, \omega_2)\) we have, first, the two expressions in terms of the \(\sigma\)- and \(\vartheta_3\)-functions:
\[z_\alpha(\omega_1, \omega_2)=e^{-\frac{\pi i\alpha}{2n}+\frac{3\pi i}{4}}\cdot\sqrt[8]{\overline{\Delta}\cdot\Delta}\cdot\sigma_{\frac{\alpha}{n}+\frac{1}{2},\frac{1}{2}}\left(\omega_1, \frac{\omega_2}{n}\right);\tag{1}\]
\[z_\alpha(\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot r^{\frac{\alpha^2}{2n}}\vartheta_3(\alpha\omega\pi, r^n).\tag{2}\]
Moreover, (3) \Go{en-f-II-287}{p. 287} gives the series expansion for the \(z_\alpha\):
\[z_\alpha(\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot\sum_{m=-\infty}^{\infty}r^{\frac{(mn-\alpha)^2}{2n}}.\tag{3}\]
The series representations of the quantities \(y_\alpha\) follow:
\[y_\alpha(\omega_1, \omega_2)=i\sqrt{n}\cdot\left(\sqrt{\frac{2\pi}{\omega_2}}\sqrt[24]{\Delta}\right)^3\cdot\sum_{m=-\infty}^{\infty}(mn-\alpha)r^{\frac{(mn-\alpha)^2}{2n}},\tag{4}\]
while those for the \(x_\alpha\) and so on would again be a little more cumbersome.

As one particular relation between the modular forms \(z_\alpha\) we have introduced and the division values of the \(\sigma\)- and \(\wp\)-functions, we take the following from (5) \Go{en-f-II-287}{p. 287} for \(\alpha>0\):
\[\frac{z_\alpha}{z_0}=\sigma_{\frac{\alpha}{n},0}^n\cdot\prod_{\mu=0}^{\frac{n-2}{2}}\left(\wp_{\frac{\alpha}{n},0}-\wp_{\frac{1}{2},\frac{2\mu+1}{2n}}\right).\tag{5}\]
\NFolio{II}{291}For even \(n\), however, no further investigations of this subject have yet been carried out (such as those that occupied us above in \Go{en-2-5-2-s3}{§ 3} \Go{en-f-II-281}{p. 281} ff. for odd \(n\)). It also looks as though the situation here might not lead to results as simple as in the cases of odd \(n\). We therefore leave the subject aside and turn to some important new work on the \(X_\alpha\).

\SecHead{\SecMark{2-5-2-s7}{§ 7. Transformation of the Xα by modular substitutions, in particular by S and T, for odd n}}{§ 7.}{Transformation of the \(X_\alpha\) by modular substitutions, in particular by \(S\) and \(T\), for odd \(n\).}
Our analytic work so far has given us the means to decide under which modular substitutions the \(X_\alpha\) remain unchanged. This leads to the basic question of how the \(X_\alpha\) behave under the other modular substitutions, a question whose answer has the most far-reaching consequences for the course of our investigations. Apply an arbitrary homogeneous modular substitution and call the \(X_\alpha\) formed with the transformed periods simply \(X_\alpha'\). Clearly \(X_\alpha':\sigma^n(u)\) is again a doubly periodic function of degree \(n\), so by Hermite's theorem \(X_\alpha'\) is a homogeneous linear function of the original \(X\):
\[X_\alpha'=\sum_{\beta=0}^{n-1}c_{\alpha\beta}X_\beta,\tag{1}\]
with coefficients \(c_{\alpha\beta}\) independent of \(u\). Hence the fundamental theorem: \emph{Whether \(n\) is even or odd, the system of \(n\) quantities \(X_\alpha\) itself undergoes a homogeneous linear substitution whenever an arbitrary homogeneous modular substitution is applied.} This is exactly what accounts for the fact, which we have used several times already, that the modular substitutions that leave all the \(X_\alpha\) unchanged at once form a normal subgroup. In light of the results we found above we can at once draw a further conclusion: \emph{When we apply modular substitutions, the \(n\) functions \(X_\alpha\) themselves give a group of homogeneous linear substitutions isomorphically related to the homogeneous modular group. This relation is merohedric to an infinite degree, for the group of the \(X_\alpha\) is, as we have seen, a finite group, namely a \(G_{n\varphi(n)\psi(n)}\), a \(G_{n\varphi(2n)\psi(2n)}\), or a \(G_{\frac{n}{2}\varphi(4n)\psi(4n)}\), according as \(n\) is odd, divisible by \(4\), or twice an odd number.} To study these \(X_\alpha\)-groups more closely, we will have to determine how the \(X_\alpha\) behave when \NFolio{II}{292}the homogeneous substitutions \(S\) and \(T\) are applied. We will do this first for odd \(n\).

The substitution \(S\) had the form \(\omega_1'=\omega_1+\omega_2\), \(\omega_2'=\omega_2\). Under it the system of zeros of \(X_\alpha\) is taken into itself (cf. (11) \Go{en-f-II-280}{p. 280}), so \(X_\alpha':X_\alpha\) is independent of \(u\). Thus for the action of \(S\) on \(X_\alpha\) we set \(X_\alpha'=c_\alpha X_\alpha\), and \(c_\alpha\) can only be an \(n\)th root of unity, since \(S^n\equiv 1\Mod{n}\). A short calculation by approximation at \(\omega=i\infty\) confirms this as well. For if we set \(u=0\), we have \(z_\alpha'=c_\alpha z_\alpha\), and at the point in question \(z_\alpha\) is to a first approximation proportional to \(\omega_2^{\frac{3n-1}{2}}r^{-\frac{\alpha(n-\alpha)}{2n}}\), as we can read off from (3) \Go{en-f-II-281}{p. 281}. \emph{When \(S\) is applied, the \(X_\alpha\) therefore behave as}
\[X_\alpha'=\varepsilon^{-\frac{\alpha(n-\alpha)}{2}}X_\alpha\tag{2}\]
\emph{indicates.} To be sure, the derivation of formula (2) so far applies only to \(\alpha>0\). But (2) holds unchanged for \(\alpha=0\) as well, as we can see, for example, from representation (5) \Go{en-f-II-278}{p. 278} for \(X_0\).

It will take us much longer to deal with the substitution \(T\), and we will begin by making ample use of formulas (I) to (IV) \Go{en-f-II-264}{p. 264}. In the formula
\[X_0(u | -\omega_2, \omega_1)=\sum_{\beta=0}^{n-1}c_\beta X_\beta(u\,|\,\omega_1, \omega_2)\]
we first put \(\left(u+\frac{\omega_1}{n}\right)\) in place of \(u\) and find from (III) and (I):
\[X_0(u | -\omega_2, \omega_1)=\sum_{\beta=0}^{n-1}c_\beta X_{\beta-1}=\sum_{\beta=0}^{n-1}c_{\beta+1}X_\beta(u\,|\,\omega_1, \omega_2),\]
where on the left we have used the more special formula (13) \Go{en-f-II-264}{p. 264}. Comparing the last two equations gives \(c_0=c_1=\cdots=c_{n-1}\), so let us denote the common value of these coefficients by \(c\). Then on substituting \(u+\frac{\alpha\omega_2}{n}\) for \(u\) in
\[X_0(u | -\omega_2, \omega_1)=c\sum_{\beta=0}^{n-1}X_\beta(u\,|\,\omega_1, \omega_2),\]
we get, using \NFolio{II}{293}(IV) and (13) \Go{en-f-II-264}{p. 264}, \emph{the following form for the action of the substitution \(T\) on \(X_\alpha\):}
\[X_\alpha'(u)=c\sum_{\beta=0}^{n-1}\varepsilon^{-\alpha\beta}X_\beta(u).\tag{3}\]

The quantity \(c\) we have to determine is independent of \(u\); but it is also, to anticipate, \emph{independent of \(\omega\) and hence numerical}. This is the important gain from the choice of the factor \(\varkappa\) in (1) \Go{en-f-II-274}{p. 274}. To establish this and at the same time find the numerical value of \(c\), expand formula (3) for \(\alpha=0\) on both sides in powers of \(u\), equate the two coefficients of \(u\) itself, and so calculate the value of \(c\):
\[c=\frac{y_0(-\omega_2, \omega_1)}{\sum_{\alpha=0}^{n-1}y_\alpha(\omega_1, \omega_2)}.\tag{4}\]

For the denominator here, (4) \Go{en-f-II-281}{p. 281} gives:
\[\begin{aligned}&\sum_{\alpha=0}^{n-1}y_\alpha(\omega_1, \omega_2)=\\&=\frac{\sqrt{2n}}{\frac{\omega_2}{\pi}\sqrt{\frac{\omega_2}{\pi}}\sqrt[8]{\Delta^n}}\sum_{m=-\infty}^{\infty}\sum_{\alpha=0}^{n-1}(-1)^{m+\alpha}((2m+1)n-2\alpha)r^{\frac{((2m+1)n-2\alpha)^2}{8n}};\end{aligned}\]
\[\sum_{\alpha=0}^{n-1}y_\alpha(\omega_1, \omega_2)=\frac{(-1)^{\frac{n-1}{2}}\sqrt{2n}}{\frac{\omega_2}{\pi}\sqrt{\frac{\omega_2}{\pi}}\sqrt[8]{\Delta^n}}\sum_{m=-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8n}}.\tag{5}\]
Before working out the right-hand side of (4) any further, we must now give a special series representation of \(\sqrt[8]{\Delta}\) that we will often use later too. Differentiate the first formula (4) in I, \Go{en-f-I-161}{p. 161} with respect to \(u\), then set \(u=0\). This gives the expansion we want:
\[\frac{\omega_2}{\pi}\sqrt{\frac{\omega_2}{2\pi}}\sqrt[8]{\Delta}(\omega_1, \omega_2)=\vartheta_1'(0, r)=\sum_{m=-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}.\tag{6}\]
Here \(\vartheta_1'\left(\frac{\pi u}{\omega_2}, r\right)\) means the derivative of the function \(\vartheta_1\) with respect to \(u\), and we have also used the series expansion I, \Go{en-f-I-160}{p. 160} (2) \NFolio{II}{294}for this function. Now (4) \Go{en-f-II-281}{p. 281} together with (6) gives the following representation for \(y_0\):
\[y_0(\omega_1, \omega_2)=\frac{n\sqrt{n}}{(\sqrt[4]{\Delta})^{\frac{n-1}{2}}}\cdot\frac{\sum_{-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2n}{8}}}{\sum_{-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}},\tag{7}\]
while formula (5) becomes:
\[\sum_{\alpha=0}^{n-1}y_\alpha(\omega_1, \omega_2)=\frac{(-1)^{\frac{n-1}{2}}\sqrt{n}}{(\sqrt[4]{\Delta})^{\frac{n-1}{2}}}\cdot\frac{\sum_{-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8n}}}{\sum_{-\infty}^{\infty}(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}}.\tag{8}\]
Throughout, the summation is over \(m\), which runs through all positive and negative integers.

To form the right-hand side of formula (4), we now transform (7) by \(T\) and divide by (8). The behavior of \(\sqrt[4]{\Delta}\) under \(T\) is recorded in I, \Go{en-f-I-624}{p. 624} (4). The quantity \(r\) goes over into \(e^{-\frac{2i\pi}{\omega}}\), which we may call \(s\). This gives the following representation for \(c\):
\[\frac{c}{i^{\frac{n-1}{2}}\cdot n}=\frac{\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}}{\sum(-1)^m(2m+1)s^{\frac{(2m+1)^2}{8}}}\cdot\frac{\sum(-1)^m(2m+1)s^{\frac{(2m+1)^2n}{8}}}{\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8n}}}.\tag{9}\]

The calculation we have just completed puts \(c\) in a wholly unambiguous form (9) that we can readily examine more closely. Let us write \(Q(\omega)\) for the first quotient of series on the right of (9). Formula (9) thus defines \(Q(\omega)\) as a function of its argument that is single-valued everywhere in the upper half-plane, and we will give it explicitly in a moment. First note that \(Q(i)\) must equal 1, because when \(\omega=i\) the two quantities \(r\) and \(s\) are identical, while the series in the numerator and denominator of \(Q\) converge everywhere in the interior of the half-plane to finite, nonzero values (cf. formula (6)). The formula we have just cited further gives: \NFolio{II}{295}\[\frac{\omega_1}{\pi}\sqrt{\frac{\omega_1}{2\pi}}\sqrt[8]{\Delta}(-\omega_2, \omega_1)=\sum_{m=-\infty}^{\infty}(-1)^m(2m+1)s^{\frac{(2m+1)^2}{8}}.\tag{10}\]
So the eighth power of \(Q\) is simply \(\omega^{-12}\). For \(Q(\omega)\) itself we therefore find:
\[Q(\omega)=\frac{-1+i}{\sqrt{2}}\cdot\frac{1}{\omega\sqrt{\omega}},\tag{11}\]
with the qualification that the quantity \(\sqrt{\omega}\), which is single-valued “within the upper half-plane,” is clearly to be specified by requiring it to take the value \(\frac{1+i}{\sqrt{2}}\) at \(\omega=i\). This does indeed satisfy the equation \(Q(i)=1\) we established just above. It is easy to see now that the second factor on the right of (9) is the reciprocal of
\[Q\left(\frac{\omega}{n}\right)=\frac{-1+i}{\sqrt{2}}\cdot\frac{n\sqrt{n}}{\omega\sqrt{\omega}},\tag{12}\]
\emph{where we must take the \Sp{positive} value of the square root \(\sqrt{n}\)} if we are to keep in (12) the choice we have just made for \(\sqrt{\omega}\). \emph{Now \((9)\), \((11)\), and \((12)\) give at once:}
\[c=n\cdot i^{\frac{n-1}{2}}\cdot\frac{Q(\omega)}{Q\left(\frac{\omega}{n}\right)}=\frac{i^{\frac{n-1}{2}}}{\sqrt{n}},\tag{13}\]
\emph{which determines the numerical value of \(c\) and at the same time confirms our assertion above that \(c\) is independent of \(\omega\).}

We could also have found the value of the constant \(c\) in another way. For example, using (6) and (10), put the right-hand side of (9) in the form:
\[c=\frac{i^{\frac{n-1}{2}}}{\sqrt{n}}\cdot\frac{\sqrt[8]{\Delta}(\omega_1, \omega_2)}{\sqrt[8]{\Delta}(-\omega_2, \omega_1)}\cdot\frac{\sqrt[8]{\Delta}\left(-\omega_2, \frac{\omega_1}{n}\right)}{\sqrt[8]{\Delta}\left(\frac{\omega_1}{n}, \omega_2\right)}.\tag{14}\]
To make the eighth root of the discriminant a single-valued function of \(\omega_1\), \(\omega_2\), one would have to impose on \(\omega_1\), \(\omega_2\) the restrictions we discussed in detail above (\Go{en-f-II-68}{p. 68}). As we readily see, these requirements would mean taking the square root \(\sqrt{n}\) to be positive in (14). Under the operation \(T\), \(\sqrt[8]{\Delta}\) then acquires \NFolio{II}{296}a uniquely determined 8th root of unity as a factor\Fn{This is the 8th root of unity that plays a fundamental part in the theory of the linear transformation of the \(\vartheta\)-functions.}. But to determine \(c\) we need to know only that this is so, not the root of unity itself: as we can see, it cancels of its own accord in (14), and we are back at the value (13).

If, on the other hand, we assume that \(c\) is independent of \(\omega\), we can also proceed as follows from the starting formula (3). Repeating the transformation (3) clearly gives, for \(X_0\):
\[X_0(u | -\omega_1, -\omega_2)=nc^2X_0(u\,|\,\omega_1, \omega_2).\]
From the dimension of the \(X_\alpha\) in their three arguments, and using (II) \Go{en-f-II-264}{p. 264}, we also find:
\[\begin{aligned} X_0(u | -\omega_1, -\omega_2)&=(-1)^{\frac{3n-1}{2}}X_0(-u\,|\,\omega_1, \omega_2)=\\ &=(-1)^{\frac{n-1}{2}}X_0(u\,|\,\omega_1, \omega_2). \end{aligned}\]
Comparing this with the previous formula gives \(\pm c\sqrt{n}=i^{\frac{n-1}{2}}\). Here the sign is to be chosen so that composing (2) and (3) in \(ST\) gives a substitution of period three. This calculation, incidentally, calls for the so-called Gauss sums. Conversely, however, now that we have found the value of \(c\) by a function-theoretic argument, we have a new way of calculating the Gauss sums. We return to this point below (namely in \Go{en-2-5-2-s10}{§ 10}, \Go{en-f-II-304}{p. 304}).

After these remarks, let us finally put formulas (2) and (3) together again, inserting the value of \(c\) in the latter. \emph{The actions of the generating modular substitutions \(S\) and \(T\) on the \(X_\alpha\) are as follows:}
\[(S)\quad X_\alpha'=\varepsilon^{-\frac{\alpha(n-\alpha)}{2}}\cdot X_\alpha;\tag{15}\]
\[(T)\quad X_\alpha'=\frac{i^{\frac{n-1}{2}}}{\sqrt{n}}\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-\alpha\beta}X_\beta.\tag{16}\]
\emph{By repeating and composing these operations we could produce all \(n\varphi(n)\psi(n)\) distinct substitutions of the finite \(X_\alpha\)-group \(G_{n\varphi(n)\psi(n)}\)}\Fn{If we substitute in formula (16) the expressions for the \(X\) in terms of \(\vartheta_1\), we get a formula that is already found in numerous older works on the transformation of order \(n\) of the \(\vartheta\)-functions. Cf. the references on the subject in “Normalcurven” p. 54.}.

\NFolio{II}{297}\SecHead{\SecMark{2-5-2-s8}{§ 8. Effect of the substitutions S and T on the Xα for even n. General remark on the additional factors ϰ}}{§ 8.}{Effect of the substitutions \(S\) and \(T\) on the \(X_\alpha\) for even \(n\). General remark on the additional factors \(\varkappa\).}
We must now treat the cases of even \(n\) along the same lines and, first of all, determine which linear substitutions of the \(X_\alpha\) are induced in this case by applying the operations \(S\) and \(T\) to \(\omega_1\), \(\omega_2\). Since the substitution \(S\) again carries the set of zeros of \(X_\alpha\) into itself (cf. (6) \Go{en-f-II-288}{p. 288}), we again start from
\[X_\alpha(\omega_1+\omega_2, \omega_2)=c_\alpha\cdot X_\alpha(\omega_1, \omega_2)\]
and proceed as before to find \(c_\alpha\). Set \(u=0\), then, and note that, by (3) \Go{en-f-II-290}{p. 290}, at \(\omega=i\infty\) the quantity \(z_\alpha\) is proportional, to a first approximation, to \(\omega_2^{-2}r^{\frac{1}{8}+\frac{\alpha^2}{2n}}\). \emph{We thus find the following effect of the operation \(S\) on \(X_\alpha\):}
\[(S)\quad X_\alpha'=\varepsilon^{\frac{n}{8}+\frac{\alpha^2}{2}}\cdot X_\alpha.\tag{1}\]
The factor that occurs is a \(2n\)th or a \(4n\)th root of unity, according as \(n\) is divisible by 4 or is twice an odd number. This prompts an aside: since the \(X_\alpha\) are reproduced linearly under all modular substitutions, the first parabolic substitutions to reproduce the entire system of the \(X_\alpha\) unchanged are those of amplitude \(2n\) or \(4n\), respectively. In light of our earlier theorems on the branching schemes of the normal congruence groups (I, \Go{en-f-I-412}{p. 412} ff.), we thus recover from formula (1) what we said above about the level of the \(X_\alpha\).

For the substitution \(T\), too, a line of thought like the one in the preceding section brings us to our goal. Reasoning exactly as before, we first arrive at the following setup:
\[X_\alpha(u | -\omega_2, \omega_1)=c(\omega)\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-\alpha\beta}X_\beta(u\,|\,\omega_1, \omega_2),\tag{2}\]
where, to stress that \(c\) may depend on \(\omega\), we have written \(c(\omega)\) for \(c\) from the outset. To calculate \(c\), we can now use just the constant terms of the series expansions \NFolio{II}{298}in (2), and so we find \(c\) given by:
\[c(\omega)=\frac{z_0(-\omega_2, \omega_1)}{\sum_{\alpha=0}^{n-1}z_\alpha(\omega_1, \omega_2)}.\tag{3}\]

We use (3) \Go{en-f-II-290}{p. 290} to expand the denominator here as follows:
\[\sum_{\alpha=0}^{n-1}z_\alpha(\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\sum_{m=-\infty}^{\infty}\sum_{\alpha=0}^{n-1}r^{\frac{(mn-\alpha)^2}{2n}},\]
\[\sum_{\alpha=0}^{n-1}z_\alpha(\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\sum_{-\infty}^{\infty}r^{\frac{m^2}{2n}},\tag{4}\]
while \(z_0\), on the other hand, is given by:
\[z_0(\omega_1, \omega_2)=\sqrt{\frac{2n\pi}{\omega_2}}\sqrt[8]{\Delta}\sum_{-\infty}^{\infty}r^{\frac{m^2n}{2}}.\tag{5}\]
If we insert the series expansion for the eighth root of the discriminant written down under (6) in the preceding section, the last two equations, taken in reverse order, become:
\[z_0(\omega_1, \omega_2)=2\sqrt{n}\left(\frac{\pi}{\omega_2}\right)^2\cdot\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}\cdot\sum r^{\frac{m^2n}{2}},\tag{6}\]
\[\sum_{\alpha=0}^{n-1}z_\alpha(\omega_1, \omega_2)=2\sqrt{n}\left(\frac{\pi}{\omega_2}\right)^2\cdot\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}\cdot\sum r^{\frac{m^2}{2n}}.\tag{7}\]
The same sign must be taken for \(\sqrt{n}\) in both formulas; which sign we take remains a matter of convention when we introduce the normalized \(X_\alpha\). Now apply \(T\) to formula (6), then divide by formula (7). The result is:
\[\omega^2\cdot c(\omega)=\frac{\sum(-1)^m(2m+1)s^{\frac{(2m+1)^2}{8}}\cdot\sum s^{\frac{m^2n}{2}}}{\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}\cdot\sum r^{\frac{m^2}{2n}}},\tag{8}\]
where \(s\) has the same meaning as in the preceding section. Multiply the last equation by formula (9) of the preceding section, taking the \(c\) in that equation to have the value \(i^{\frac{n-1}{2}}:\sqrt{n}\) we found then. \NFolio{II}{299}In the resulting product, also write \(n\cdot\omega\) in place of the variable \(\omega\); this gives:
\[\omega^2\sqrt{n}\cdot c(n\omega)=\frac{\sum(-1)^m(2m+1)s^{\frac{(2m+1)^2}{8}}\cdot\sum s^{\frac{m^2}{2}}}{\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}\cdot\sum r^{\frac{m^2}{2}}}.\tag{9}\]

Now the fourth formula of (4) in I, \Go{en-f-I-161}{p. 161} gives:
\[2\left(\frac{\omega_2}{2\pi}\right)^2\sqrt[4]{\Delta}\sigma_{\frac{1}{2}, \frac{1}{2}}=-\frac{1+i}{\sqrt{2}}\cdot\sum(-1)^m(2m+1)r^{\frac{(2m+1)^2}{8}}\cdot\sum r^{\frac{m^2}{2}},\tag{10}\]
so that (9) takes the new form:
\[\sqrt{n}\cdot c(n\omega)=\frac{\sqrt[4]{\Delta}(-\omega_2, \omega_1)\cdot\sigma_{\frac{1}{2}, \frac{1}{2}}(-\omega_2, \omega_1)}{\sqrt[4]{\Delta}(\omega_1, \omega_2)\cdot\sigma_{\frac{1}{2}, \frac{1}{2}}(\omega_1, \omega_2)}.\tag{11}\]
Legendre's relation gives us the behavior of the modular form \(\sigma_{\frac{1}{2}, \frac{1}{2}}\) under the substitution \(T\) at once from its definition: \(\sigma_{\frac{1}{2}, \frac{1}{2}}'=i\sigma_{\frac{1}{2}, \frac{1}{2}}\), while, as we know, \(\sqrt[4]{\Delta'}=i\sqrt[4]{\Delta}\); thus \(c\) is just the numerical quantity \(\frac{-1}{\sqrt{n}}\), independent of \(\omega\).

To sum up, \emph{for even \(n\) the generators of the finite group \(G_{n\varphi(2n)\psi(2n)}\)} or \emph{\(G_{\frac{n}{2}\varphi(4n)\psi(4n)}\) of \(X_\alpha\) substitutions are the following two substitutions:}
\[(S)\quad X_\alpha'=\varepsilon^{\frac{n}{8}+\frac{\alpha^2}{2}}\cdot X_\alpha,\tag{12}\]
\[(T)\quad X_\alpha'=\frac{-1}{\sqrt{n}}\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-\alpha\beta}X_\beta.\text{ ---}\tag{13}\]

Let us now go back once more to the additional factors \(\varkappa\) of the \(X_\alpha\), so that with these results in hand we can see the full significance of our choice of the \(\varkappa\). For even as well as for odd \(n\), this choice of the \(\varkappa\) has made the coefficients of the substitutions in the \(X_\alpha\) groups numerical quantities throughout. But suppose we now wanted to give the \(X_\alpha\) a further common factor, which, as a function of \(\omega_1\), \(\omega_2\), would of course have to be an algebraic modular form, and required the modified \(X_\alpha\) to behave just as simply (with purely numerical coefficients of the substitutions). Then every modular substitution would have to reproduce the added modular form up to a numerical factor. We can see easily from the notion of an algebraic modular form that \NFolio{II}{300}these factors must be roots of unity. Apart from this, note that for no ratio \(\omega_1:\omega_2\) in the “interior” of the half-plane do the \(X_\alpha\), as we normalized them earlier, vanish identically, that is, independently of \(u\). To avoid complications, then, we will likewise require the modular form we have just added to be everywhere nonzero in the interior of the half-plane, and of course finite as well. As we know, the only modular forms that meet our requirements are \(\sqrt[12]{\Delta}\) and its integral powers. For the moment we may say that multiplying by an integral power of \(\Delta\) itself makes no difference to the questions before us. But for odd \(n\), multiplying by a power of \(\sqrt[12]{\Delta}\) whose exponent is not divisible by 12 would raise the level\Fn{Unless \(n\) happens to be divisible by 3 and the factor added is \(\sqrt[3]{\Delta}\).}, which in any case we want to avoid for now. For even \(n\) we can multiply by a power of \(\sqrt[4]{\Delta}\) without raising or lowering the level of the \(X_\alpha\); but here too it seems best (for the sake of later applications) to keep the normalization of the \(X_\alpha\) that we have already chosen.

\SecHead{\SecMark{2-5-2-s9}{§ 9. Connection with the previous chapter. Final form of the Xα group for a prime n=q}}{§ 9.}{Connection with the previous chapter. Final form of the \(X_\alpha\) group for a prime \(n=q\).}
If \(n\) is odd, a modular substitution that takes \(X_\lambda\) into itself up to a factor had to satisfy the conditions \(\alpha\equiv 1\), \(\gamma\equiv 0\Mod{n}\), provided only that \(\lambda>0\) (cf. \Go{en-f-II-280}{p. 280}). But if all we require is that \(X_\lambda\) be taken, up to a factor, not necessarily into itself but simply into one of the \(n\) quantities \(X\), then \(\gamma\equiv 0\Mod{n}\) is necessary and sufficient (cf. (11) and (12) \Go{en-f-II-280}{p. 280}). Similarly, for even \(n\) we find that the congruence \(\gamma\equiv 0\Mod{2n}\) is necessary and sufficient for the \(X\) to be permuted up to factors.

We can state these results succinctly by returning to the geometric ideas of the preceding chapter. \emph{In those terms we can view an individual \(X_\alpha\) substitution}
\[X_\alpha'=\sum_{\beta=0}^{n-1}c_{\alpha\beta}X_\beta,\tag{1}\]
\NFolio{II}{301}\emph{such as we found in the preceding sections, as a transformation of the singular coordinate system of the normal curve \(C_n\). We then clearly get \(n\varphi(n)\psi(n)\), \(n\varphi(2n)\psi(2n)\), or finally \(\frac{n}{2}\varphi(4n)\psi(4n)\) mutually conjugate singular coordinate systems.} The theorems stated above then say: \emph{All these coordinate systems are built from just \(\psi(n)\) or \(\psi(2n)\) distinct coordinate polyhedra, according as \(n\) is odd or even.} This generalizes the theorem we found directly for \(n=3\) above (\Go{en-f-II-252}{p. 252}).

On the other hand, we could interpret substitutions (1) as a group of collineations into itself of the space \(R_{n-1}\) in which we earlier took the normal curve \(C_n\) to lie. We would then have to say \emph{that each coordinate polyhedron is always carried into itself by the \(n\varphi(n)\), \(n\varphi(2n)\), or \(n\varphi(4n)\) operations of a certain subgroup of the whole group.} We could then combine this collineation group with the \(2n^2\) collineations of the normal curve \(C_n\) into itself to make a larger group. We would thus arrive in general at a situation like the one we described in detail above (\Go{en-f-II-252}{p. 252} ff.) for \(n=3\)\Fn{For the geometric discussion it would probably be best to start not from the elliptic \emph{curve} represented by the ratios of the \(X_\alpha\) when we take \(u\) alone as a parameter, but straight from the \emph{two-dimensional configuration} defined by the ratios of the \(X_\alpha\) when we take all three quantities \(u\), \(\omega_1\), \(\omega_2\) (which enter homogeneously) as parameters. This configuration is then carried into itself by all the operations of the group named in the text. — For \(n=3\) the configuration in question is simply the plane of the \(X_\alpha\).}. We will not go into these matters again here. As for the connection between these objects and the group-theoretic principles we laid down earlier (\Go{en-f-II-2}{p. 2} ff.) as the general basis for elliptic functions, we refer you there too to our discussion of \(n=3\). Here, instead, we will keep to the modular substitutions alone, and hence to the groups \(G_{n\varphi(n)\psi(n)}\) found in the preceding sections.

For some of the modular substitutions incongruent modulo \(n\) or modulo \(2n\), we can give the effect on the \(X_\alpha\) particularly easily. They are the substitutions
\[\omega_1'\equiv\alpha\omega_1+\beta\omega_2, \quad \omega_2'\equiv\alpha^{-1}\omega_2\Mod{n\text{ or }2n}\]
which, to put it once more in geometric terms, transform the coordinate polyhedron of the \(X_\alpha\) into itself. For, since we know the \NFolio{II}{302}effect of the substitution \(S\) (cf. formula (15) \Go{en-f-II-296}{p. 296} and (12) \Go{en-f-II-299}{p. 299}), we will have no trouble writing down all these \(X_\alpha\) substitutions once we have said how \(X_\alpha\) behaves under
\[\omega_1'\equiv a\omega_1, \quad \omega_2'\equiv a^{-1}\omega_2, \Mod{n\text{ or }2n},\tag{2}\]
an operation we may call \(U\) for the moment\Fn{The present substitution \(U\) is hardly likely to be confused with the modular substitution given that name in the first volume, \Go{en-f-I-58}{p. 58} ff.}. We now treat the cases of odd \(n\) using the expression (10) \Go{en-f-II-279}{p. 279} for the \(X_\alpha\); we see at once that the substitution \(U\) must correspond to the \(X_\alpha\) substitution
\[X_\alpha'=\pm X_{a\alpha},\tag{3}\]
where any change of sign comes from the \(\wp'\) division values in (10) \Go{en-f-II-279}{p. 279}. Indeed, the sign still unsettled in (3) is the same as the sign in question in the formula:
\[\prod_{\mu=1}^{\frac{n-1}{2}}\wp_{0, a\mu}'=\pm\prod_{\mu=1}^{\frac{n-1}{2}}\wp_{0, \mu}'.\tag{4}\]
For even \(n\), a few intermediate calculations using the formulas on \Go{en-f-II-287}{p. 287} likewise lead back to the form (3) for the \(X_\alpha\) substitution \(U\). Moreover, it follows easily from our earlier formulas that, for the given modular substitution, the sign on the right of (3) is independent of \(\alpha\) and is the same for all \(n\) quantities \(X_\alpha\). For if in \(X_\alpha'(u)=k\cdot X_{a\alpha}(u)\) we replace \(u\) by \(u+\frac{a\omega_1}{n}\), a short calculation using (12) and (III) \Go{en-f-II-263}{p. 263} ff. gives \(X_{\alpha-1}'=kX_{a(\alpha-1)}\); let us keep this fact in mind for later.

We will not now determine the sign in question in (3) or (4) in general, but only in the case that has always deserved our particular attention, namely for odd primes \(n=q\). Note that in this case, as \(\mu=1,\penalty300  2,\penalty300  \cdots,\penalty300  \frac{q-1}{2}\) varies, \(a\mu\) likewise runs through a system of \(\frac{q-1}{2}\) numbers, none of which is congruent modulo \(q\) to another or to the negative of another. So if \(e_\mu=+1\) or \(=-1\) according as the least absolute residue of \(a\mu\) modulo \(q\) is positive or negative, then the \(\frac{q-1}{2}\) numbers \(a\mu e_\mu\), reduced modulo \(q\), \NFolio{II}{303}give just \(1,\penalty300  2,\penalty300  \cdots,\penalty300  \frac{q-1}{2}\), apart from their order. Since we also have
\[\wp_{0, a\mu}'=e_\mu\wp_{0, a\mu e_\mu}',\]
formula (4) gives:
\[\prod_{\mu=1}^{\frac{q-1}{2}}e_\mu\cdot\wp_{0, a\mu e_\mu}'=\prod_{\mu=1}^{\frac{q-1}{2}}e_\mu\cdot\prod_{\mu=1}^{\frac{q-1}{2}}\wp_{0, \mu}'=\pm\prod_{\mu=1}^{\frac{q-1}{2}}\wp_{0, \mu}',\tag{5}\]
while on the other hand, as we just saw,
\[\begin{gathered} \prod_{\mu=1}^{\frac{q-1}{2}}a\mu e_\mu=a^{\frac{q-1}{2}}\prod_{\mu=1}^{\frac{q-1}{2}}\mu\cdot\prod_{\mu=1}^{\frac{q-1}{2}}e_\mu\equiv\prod_{\mu=1}^{\frac{q-1}{2}}\mu, \Mod{q},\\ \prod_{\mu=1}^{\frac{q-1}{2}}e_\mu\equiv a^{\frac{q-1}{2}}\equiv\left(\frac{a}{q}\right), \Mod{q},\end{gathered}\]
where \(\left(\frac{a}{q}\right)\) denotes the Legendre symbol. \emph{Thus, for an odd prime \(n=q\), the effect of the modular substitution \(U\) on the \(X_\alpha\) is given by the formula:}
\[X_\alpha'=\left(\frac{a}{q}\right)X_{a\alpha}.\tag{6}\]
If, then, as is convenient, we choose \(a\) to be a primitive root modulo \(q\), the lower sign in (3) applies in this case.

Since the structure of the finite group \(G_{q(q^2-1)}\) belonging to the homogeneous principal congruence group of level \(q\) is well known, we can now write down the entire group \(G_{q(q^2-1)}\) of \(X_\alpha\) substitutions in a form that is easy to survey. In I, \Go{en-f-I-705}{p. 705}, we already formed all the incongruent substitutions for \(q=7\) from \(S\), \(T\), \(U\) in just the way we need here. Exactly as we did then, we now form:
\[S^\mu U^\nu, \quad S^\lambda TS^\mu U^\nu; \quad \lambda, \mu=0, 1, \cdots, q-1; \quad \nu=0, 1, \cdots, q-2,\tag{7}\]
or, written out explicitly:
\[S^\mu U^\nu\equiv\begin{pmatrix} a^\nu, & \mu a^{-\nu} \\ 0, & a^{-\nu} \end{pmatrix}, \quad S^\lambda TS^\mu U^\nu\equiv\begin{pmatrix} a^\nu\lambda, & a^{-\nu}(\lambda\mu-1) \\ a^\nu, & a^{-\nu}\mu \end{pmatrix}, \Mod{q}.\tag{8}\]
This gives the entire group of substitutions incongruent modulo \(q\). \emph{Following this enumeration, we find the final form of the \(X_\alpha\) group for a prime \(n=q\):}
\[(S^\mu U^\nu)\quad X_\alpha'=(-1)^\nu\varepsilon^{-\mu\frac{\alpha(q-\alpha)}{2}}X_{a^\nu\alpha}\tag{9}\]
\NFolio{II}{304}\[(S^\lambda TS^\mu U^\nu)\quad X_\alpha'=(-1)^\nu\cdot\frac{i^{\frac{q-1}{2}}}{\sqrt{q}}\sum_{\beta=0}^{q-1}\varepsilon^{-\alpha\beta-\lambda\frac{\alpha(q-\alpha)}{2}-\mu\frac{\beta(q-\beta)}{2}}X_{a^\nu\beta}.\tag{10}\]
The substitutions listed under (9) are the ones that transform the singular coordinate polyhedron of the \(X_\alpha\) into itself.

\SecHead{\SecMark{2-5-2-s10}{§ 10. Digression on Gauss sums}}{§ 10.}{Digression on Gauss sums.}
From our considerations at the beginning of the chapter we knew that composing and repeating the \(X_\alpha\) substitutions \(S\) and \(T\) can lead to only finitely many distinct new substitutions. Since then we have built up the coefficients of the \(X_\alpha\) substitutions \(S\), \(T\) from the irrationality \(\sqrt{n}\) and roots of unity, and we ought now to be able to read off the \Sp{finiteness} of the \(X_\alpha\) group from the properties of these coefficients alone. Instead, however, we may turn the matter right around and use the finiteness of the \(X_\alpha\) group to infer properties of the coefficients of the \(X_\alpha\) substitutions. This point of view is in fact of interest, for it gives us back the relations that Gauss established in the theory of cyclotomy and that concern what are called \Sp{Gauss sums}\Fn{See the original paper, \emph{Summatio quarumdam serierum singularium\Qm{43},} Ges. Werke, vol. 2, p. 9, and also Dirichlet-Dedekind, \emph{Zahlentheorie,} Supplement 1.}\Qt{43}{“Summation of certain special series”}. We would want to know these sums in any case, so we take this opportunity to derive them\Fn{The derivation of the Gauss sums given in the text is due to the \Sp{editor}.}.

Taking \(n\) first to be an arbitrary \emph{odd} number, we compose (15) and (16) \Go{en-f-II-296}{p. 296} to calculate the effect of the substitution \((ST)\) on \(X_\alpha\). Applying the resulting formula once more, we find in particular for \(X_0\):
\[(STST)\quad X_0'=\frac{(-1)^{\frac{n-1}{2}}}{n}\sum_{\beta=0}^{n-1}\left\{X_\beta\cdot\sum_{\alpha=0}^{n-1}\varepsilon^{-\alpha\beta-\frac{\alpha(n-\alpha)}{2}}\right\}.\tag{1}\]
Now \(STST=TS^{-1}\), so substitution (1) must be identical with the following:
\[(TS^{-1})\quad X_0'=\frac{i^{\frac{n-1}{2}}}{\sqrt{n}}\sum_{\beta=0}^{n-1}X_\beta\cdot\varepsilon^{\frac{\beta(n-\beta)}{2}}.\tag{2}\]
\NFolio{II}{305}If, for example, we equate the expressions that occur as coefficients of \(X_0\) on the right in (1) and (2), we get:
\[(-i)^{\frac{n-1}{2}}\sqrt{n}=\sum_{\alpha=0}^{n-1}\varepsilon^{-\frac{\alpha(n-\alpha)}{2}}.\tag{3}\]
An individual term of this series does not change if we change \(\alpha\) by a multiple of \(n\). We use this fact by substituting \(\alpha\equiv 2\alpha'\) and letting \(\alpha'\) run through a system of residues modulo \(n\). If we then drop the prime on \(\alpha'\) again at once and write out what \(\varepsilon\) stands for, \emph{we get the Gauss sum formula for odd \(n\):}
\[(-i)^{\frac{n-1}{2}}\sqrt{n}=\sum_{\alpha=0}^{n-1}e^{\frac{2i\pi}{n}\cdot 2\alpha^2},\tag{4}\]
where, of course, just as in the \(X_\alpha\) substitutions, \(\sqrt{n}\) is to be taken \emph{positive}.

We proceed in much the same way for an arbitrary \emph{even} number \(n\). Composing (12) and (13) \Go{en-f-II-299}{p. 299} gives, as the substitution \((ST)^2\) for \(X_0\):
\[(STST)\quad X_0'=\frac{1}{n}\varepsilon^{\frac{n}{4}}\sum_{\beta=0}^{n-1}\left(X_\beta\cdot\sum_{\alpha=0}^{n-1}\varepsilon^{-\alpha\beta+\frac{1}{2}\alpha^2}\right),\]
while for \(TS^{-1}\) we find instead:
\[(TS^{-1})\quad X_0'=\frac{-1}{\sqrt{n}}\varepsilon^{-\frac{n}{8}}\sum_{\beta=0}^{n-1}X_\beta\varepsilon^{-\frac{1}{2}\beta^2}.\]
Equating the two coefficients of \(X_0\) on the right as before, \emph{we get the following Gauss sum formula for even \(n\):}
\[\frac{1+i}{\sqrt{2}}\sqrt{n}=\sum_{\alpha=0}^{n-1}e^{\frac{\pi i}{n}\alpha^2},\tag{5}\]
\emph{or, in a slightly different form:}
\[\sqrt{n}=e^{-\frac{\pi i}{4}}\sum_{\alpha=0}^{n-1}e^{\frac{\pi i}{n}\alpha^2}.\tag{6}\]
Clearly we can also put formula (5) in the form:
\[\frac{1+i}{2}\sqrt{2n}=\frac{1}{2}\sum_{\alpha=0}^{2n-1}e^{\frac{2\pi i}{2n}\cdot\alpha^2}.\]
If we now go back to writing \(n\) in place of \(2n\), \emph{then \(n\) will be an arbitrary number divisible by \(4\); for all these \(n\) we have the formula:} \NFolio{II}{306}\[(1+i)\sqrt{n}=\sum_{\alpha=0}^{n-1}e^{\frac{2i\pi}{n}\alpha^2}.\tag{7}\]

Formula (4) is usually given at first in a slightly different form. If, following Dirichlet-Dedekind l. c., we write
\[\varphi(p, n)=\sum_{\alpha=0}^{n-1}e^{p\cdot\frac{2i\pi}{n}\cdot\alpha^2},\tag{8}\]
then it is the value of \(\varphi(2, n)\) that formula (4) gives, whereas the usual practice is to find \(\varphi(1, n)\) first. Following up on this remark, however, we want to take our discussion for \emph{odd \(n\)} a little further and give the value of \(\varphi(p, n)\) in general for any \(p\) relatively prime to \(n\); in fact, we will need the resulting formulas later. We must proceed step by step, taking \(n\) first to be an odd prime \(q\), then a power \(q^\nu\) of an odd prime \(q\), and finally an arbitrary odd number. In doing this, we must use not only the usual Legendre symbol but also the Jacobi symbol, likewise used in the theory of quadratic residues, whose definition we will briefly recall here. If the odd number \(n\) is factored into primes as
\[n=q\cdot q'\cdot q''\cdots,\]
where of course the \(q, q', \ldots\) may repeat in any pattern, we write with Jacobi\Fn{See the Monatsberichte der Berliner Akademie for 1837.}:
\[\left(\frac{p}{n}\right)=\left(\frac{p}{q}\right)\left(\frac{p}{q'}\right)\left(\frac{p}{q''}\right)\cdots\tag{9}\]
with \(p\) still standing for an arbitrary number relatively prime to \(n\). For the laws governing the Jacobi symbol (9), see Dirichlet-Dedekind, p. 104 ff. of the 3rd ed.; we note in particular:
\[\left(\frac{-1}{n}\right)=(-1)^{\frac{n-1}{2}}, \quad \left(\frac{2}{n}\right)=(-1)^{\frac{n^2-1}{8}},\tag{10}\]
and also the formula valid for \emph{odd \(p\)}:
\[\left(\frac{p}{n}\right)\left(\frac{n}{p}\right)=(-1)^{\frac{n-1}{2}\cdot\frac{p-1}{2}},\tag{11}\]
which expresses the generalized reciprocity law.

After this aside we return to the question we \NFolio{II}{307}raised earlier about the value of \(\varphi(p, n)\), and take \(n\) first to be an odd \emph{prime}, \(n=q\). Here we have the equation:
\[\sum_{\alpha=0}^{q-1}e^{p\cdot\frac{2i\pi}{q}\alpha^2}=\left(\frac{p}{q}\right)\sum_{\alpha=0}^{q-1}e^{\frac{2i\pi}{q}\alpha^2},\tag{12}\]
as we can see at once if \(p\) is a quadratic residue modulo \(q\), while for a non-residue \(p\) we need only appeal to the identity \(1+\varepsilon+\varepsilon^2+\cdots+\varepsilon^{q-1}=0\). Putting \(p=2\), we get from (12) and (4):
\[\varphi(2, q)=i^{\frac{q^2-1}{4}}\cdot\varphi(1, q)=(-i)^{\frac{q-1}{2}}\sqrt{q}.\]
If we calculate \(\varphi(1, q)\) from this and then at once use (12) again, we find:
\[\varphi(p, q)=\left(\frac{p}{q}\right)i^{\left(\frac{q-1}{2}\right)^2}\sqrt{q}.\tag{13}\]

Second, if \(n\) is a \emph{prime power} \(q^\nu\) with \(\nu>1\), we split the series \(\varphi(p, q^\nu)\) into two parts, as follows:
\[\varphi(p, q^\nu)=\sum_{\alpha}e^{p\cdot\frac{2i\pi}{q^\nu}\alpha^2}+q\sum_{\beta=0}^{q^{\nu-2}-1}e^{p\cdot\frac{2i\pi}{q^{\nu-2}}\cdot\beta^2}.\]
Here the sum over \(\alpha\) runs over all the \(q^{\nu-1}(q-1)\) numbers \(\alpha\) that are incongruent modulo \(q^\nu\) and relatively prime to \(q\). Modulo \(q^\nu\), the numbers \(p\alpha^2\) run twice through the set of the
\[\frac{1}{2}q^{\nu-1}(q-1)\]
numbers that have the same quadratic character as \(p\) with respect to \(q\)\Fn{Cf. Dirichlet-Dedekind, p. 81 ff. of the 3rd ed.}. For this very reason the sum in question can take only two different values as \(p\) varies: we get one if we take \(p\) to be a residue \(R\) modulo \(q\), and the other for a non-residue \(p=N\). Moreover, it is easy to see that these two values differ only in sign, a point we will come back to in a moment. First let us put the last equation in the form
\[\varphi(p, q^\nu)=\sum_{\alpha}e^{p\cdot\frac{2i\pi}{q^\nu}\alpha^2}+q\cdot\varphi(p, q^{\nu-2})\tag{14}\]
and infer from (13) that \(\varphi(p, q)\) too takes only the two values \(\varphi(R, q)\) and \(\varphi(N, q)\) as \(p\) varies, while \(\varphi(p, 1)\) is directly seen to be 1. By recursion it now follows from (14): \emph{\(\varphi(p, q^\nu)\), too,} \NFolio{II}{308}\emph{for any \(\nu\), takes only the two values \(\varphi(R, q^\nu)\) and \(\varphi(N, q^\nu)\) as \(p\) varies.}

To determine these values, we deduce from (14) the new recursion formula:
\[\varphi(R, q^\nu)+\varphi(N, q^\nu)=q\{\varphi(R, q^{\nu-2})+\varphi(N, q^{\nu-2})\},\tag{15}\]
and recall at the same time that:
\[\varphi(R, q)+\varphi(N, q)=0, \quad \varphi(R, 1)+\varphi(N, 1)=2.\]
Here we must distinguish whether \(\nu\) is even or odd. Writing \(\nu=2\mu\) or \(=2\mu+1\), respectively, we find from (15):
\[\varphi(R, q^{2\mu})+\varphi(N, q^{2\mu})=2q^\mu,\tag{16}\]
\[\varphi(R, q^{2\mu+1})+\varphi(N, q^{2\mu+1})=0.\tag{17}\]
Since the square of an odd number is congruent to 1 modulo 8, (4) gives simply \(q^\mu\) for the value of \(\varphi(2, q^{2\mu})\), just half the right-hand side of (16). Thus from (16) and (17) we have to conclude:
\[\varphi(N, q^\nu)=(-1)^\nu\varphi(R, q^\nu),\]
which we can also write as:
\[\varphi(p, q^\nu)=\left(\frac{p}{q}\right)^\nu\varphi(1, q^\nu).\]
If we go back to the notation \(q^\nu=n\), the Jacobi symbol appears on the right:
\[\varphi(p, n)=\left(\frac{p}{n}\right)\varphi(1, n).\tag{18}\]
Finally, put \(p=2\) here and use the value of \(\varphi(2, n)\) supplied by (4) as well as formula (10). This gives the value of \(\varphi(1, n)\), and then using (18) once more gives \emph{the formula that holds for all prime powers \(n\):}
\[\varphi(p, n)=\left(\frac{p}{n}\right)i^{\left(\frac{n-1}{2}\right)^2}\sqrt{n}.\tag{19}\]
It includes equation (13) as a special case.

The situation, then, is \emph{that formula \((19)\) remains valid for arbitrary odd numbers \(n\).} For if \(m\) and \(n\) are odd and relatively prime, and \(p\) is relatively prime to \(mn\), the integer \(\gamma\) runs through precisely a complete system of residues modulo \(mn\) when we put
\[\gamma=m\alpha+n\beta\]
and let \(\alpha\) run through a complete system of residues modulo \(n\) and \(\beta\) through one modulo \(m\). It follows that: \NFolio{II}{309}\[\varphi(p, mn)=\sum_{\alpha, \beta}e^{p\cdot\frac{2i\pi}{mn}(m^2\alpha^2+n^2\beta^2)}=\sum_{\alpha}e^{mp\cdot\frac{2i\pi}{n}\alpha^2}\cdot\sum_{\beta}e^{np\cdot\frac{2i\pi}{m}\beta^2},\tag{20}\]
which we can also write as:
\[\varphi(p, mn)=\varphi(mp, n)\cdot\varphi(np, m).\tag{21}\]
Now suppose (19) holds for our present \(m\), \(n\). Then formula (21), written in another form, is clearly:
\[\varphi(p, mn)=\left(\frac{m}{n}\right)\left(\frac{n}{m}\right)i^{\left(\frac{n-1}{2}\right)^2+\left(\frac{m-1}{2}\right)^2}\left(\frac{p}{mn}\right)\sqrt{mn}.\]
Finally, applying formula (11) here gives:
\[\varphi(p, mn)=\left(\frac{p}{mn}\right)i^{\left(\frac{mn-1}{2}\right)^2}\sqrt{mn},\]
which confirms our claim that (19) holds in general for odd numbers \(n\).

We could carry out similar arguments starting from formulas (6) and (7) for even \(n\), but this is not strictly necessary for our later purposes.

\SecHead{\SecMark{2-5-2-s11}{§ 11. Isomorphic correspondence of the Xα group with itself when ε is replaced by εp}}{§ 11.}{Isomorphic correspondence of the \(X_\alpha\) group with itself when \(\varepsilon\) is replaced by \(\varepsilon^p\).}
As a first application of the digression on Gauss sums we have just finished, we give here a remarkable way of putting the \(X_\alpha\) group into a holohedrically isomorphic correspondence with itself. To do this we must once again begin with a brief point of arithmetic.

The coefficients of the \(X_\alpha\) substitutions contained as irrational constituents, besides the \(n\)th roots of unity, the irrationality \((-i)^{\frac{n-1}{2}}\sqrt{n}\) for odd \(n\), but simply \(\sqrt{n}\) for even \(n\). \emph{We can express these two irrationalities themselves in terms of roots of unity.} For odd \(n\) this is done simply by formula (4) of the preceding section; for even \(n\) we could use formula (6), but we prefer to take an indirect route. Let \(m\) be the greatest odd divisor of \(n\) and write \(n=2^\nu\cdot m\). Then put, for an even \(\nu\):
\[\sqrt{n}=2^{\frac{\nu}{2}}\cdot i^{\frac{m-1}{2}}\cdot\left(i^{-\frac{m-1}{2}}\sqrt{m}\right),\tag{1}\]
and for an odd exponent \(\nu\):
\[\sqrt{n}=2^{\frac{\nu-1}{2}}\cdot\left(e^{\frac{\pi i}{4}}+e^{-\frac{\pi i}{4}}\right)\cdot i^{\frac{m-1}{2}}\cdot\left(i^{-\frac{m-1}{2}}\sqrt{m}\right).\tag{2}\]
\NFolio{II}{310}Since \(m\) is odd, we can express the last parenthesis in each of (1) and (2) in terms of \(m\)th roots of unity; taken as a whole, then, (1) or (2) gives an expression for \(\sqrt{n}\) in terms of \(n\)th or \(4n\)th roots of unity, according as \(n\) is divisible by 4 or is twice an odd number.

If we now insert the expressions given for \((-i)^{\frac{n-1}{2}}\sqrt{n}\) or \(\sqrt{n}\) into the \(X_\alpha\) substitutions, \emph{the coefficients of these substitutions are numerical quantities built up rationally from the root of unity \(e^{\frac{2i\pi}{n}}\) or \(e^{\frac{2i\pi}{2n}}\) or \(e^{\frac{2i\pi}{4n}}\), according as \(n\) is odd, divisible by \(4\), or twice an odd number.} Let us for a moment set aside entirely the meaning of the \(X_\alpha\) as functions of \(u\), \(\omega_1\), \(\omega_2\) and take these quantities merely as \(n\) variables undergoing their characteristic substitutions, which form a group and have numerical coefficients. Now suppose that in these substitutions we replace the underlying root of unity \(e^{\frac{2i\pi}{n}}\), \(e^{\frac{2i\pi}{2n}}\), or \(e^{\frac{2i\pi}{4n}}\) by any other primitive root of unity \(e^{p\cdot\frac{2i\pi}{n}}\) or \(e^{p\cdot\frac{2i\pi}{2n}}\) etc. of the same order. The irreducibility of the cyclotomic equation then shows at once \emph{that the new \(X_\alpha\) substitutions we get again form a group that is holohedrically isomorphic to the original \(X_\alpha\) group}\Fn{Mr. Kronecker was the first to replace the root of unity in the coefficients of the substitutions by a primitive root of unity of the same order, and he did so in the theory of Jacobi equations; see Kronecker's communications on algebraic work in the Berliner Monatsberichte of 1861.}.

To write down at least the generators of this new \(X_\alpha\) group in full, we will not actually replace the irrationality \((-i)^{\frac{n-1}{2}}\sqrt{n}\) or \(\sqrt{n}\) explicitly by its expression in roots of unity; instead, we will look directly at what happens to this irrationality when we replace the root of unity. For odd \(n\) what we did in the preceding section gives the answer at once: \((-i)^{\frac{n-1}{2}}\sqrt{n}\) must pick up the factor \(\left(\frac{p}{n}\right)\) when we replace \(e^{\frac{2i\pi}{n}}\) by \(e^{p\cdot\frac{2i\pi}{n}}\). Thus the generators \(S\), \(T\) of the new group are, for \emph{odd \(n\)}: \NFolio{II}{311}\[\left\{\begin{aligned} (S)\quad X_\alpha'&=\varepsilon^{-p\cdot\frac{\alpha(n-\alpha)}{2}}X_\alpha,\\ (T)\quad X_\alpha'&=\frac{i^{\frac{n-1}{2}}}{\left(\frac{p}{n}\right)\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-p\cdot\alpha\beta}X_\beta. \end{aligned}\right.\tag{3}\]
For \emph{even \(n\)}, of course, \(p\) is odd, and here we must first go back to formulas (1) and (2). Taking (1), we see that when we replace \(e^{\frac{2i\pi}{2n}}\) by \(e^{p\cdot\frac{2i\pi}{2n}}\), \(i^{\frac{m-1}{2}}\) plainly picks up the factor \((-1)^{\frac{p-1}{2}\cdot\frac{m-1}{2}}\), while \((-i)^{\frac{m-1}{2}}\sqrt{m}\) picks up the factor \(\left(\frac{p}{m}\right)\). So the irrationality \(\sqrt{n}\) goes into itself multiplied by
\[(-1)^{\frac{p-1}{2}\cdot\frac{m-1}{2}}\left(\frac{p}{m}\right)=\left(\frac{m}{p}\right)=\left(\frac{n}{p}\right),\tag{4}\]
and (11) \Go{en-f-II-306}{p. 306} lets us check at once the change of form of this factor in (4). Starting from (2), a similar argument leads easily to the same result, and so we have as generators of the new \(X_\alpha\) group for even \(n\):
\[\left\{\begin{aligned} (S)\quad X_\alpha'&=\varepsilon^{p\cdot\left(\frac{n}{8}+\frac{\alpha^2}{2}\right)}X_\alpha,\\ (T)\quad X_\alpha'&=\frac{-1}{\left(\frac{n}{p}\right)\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-p\cdot\alpha\beta}X_\beta. \end{aligned}\right.\tag{5}\]

Now it is quite remarkable that, taken as a whole, the substitutions of the new \(X_\alpha\) group arising from (3) or (5) do not differ at all from the substitutions of the original group. Only their arrangement has changed, \emph{so that we have now found exactly as many isomorphic correspondences of the \(X_\alpha\) group with itself as there are numbers \(p\) incongruent modulo \(n\) or \(2n\) or \(4n\) and relatively prime to the corresponding modulus \(n\), \(2n\), or \(4n\).} The question now is whether these isomorphic correspondences of the \(X_\alpha\) group with itself are of the kind we set up in I (cf. \Go{en-f-I-261}{p. 261}) by transforming with modular substitutions. In that case we will clearly be able to say in turn that the correspondence of the \(X_\alpha\) group with itself can be realized by transforming with a substitution in the group itself. To decide this, note that for a given \(p\) the substitution \(S\) is assigned its \(p\)th power \(S^p\). So the transformation could only be brought about by a modular substitution \(V\) \NFolio{II}{312}belonging to the same subgroup \(\Gamma_{\psi(n)}\) as \(S\)\Fn{See the discussion in I, \Go{en-f-I-460}{p. 460} ff.}. Since \(S\) is, of course, also conjugate to itself, we may take \(V\) to be a modular substitution congruent modulo \(n\) or, for even \(n\), modulo \(2n\) to
\[\omega_1'\equiv a\omega_1, \quad \omega_2'\equiv d\omega_2.\]
If we now transform the original group by this \(V\), a short calculation from (3) \Go{en-f-II-302}{p. 302} gives as generators of the transformed group substitutions (3) or (5) with \(d^2\) written in place of \(p\). This gives us the result: \emph{Only if \(p\) is congruent to a square modulo \(n\) can the isomorphic correspondence of the \(X_\alpha\) group with itself associated with \(p\) be realized by transforming with one of its own substitutions.} Thus, in the special case when \(n\) is prime, half of all the \((n-1)\) isomorphic correspondences can be realized in the way just described. Finally, let us mention a particularly simple property of primes \(n\) of the form \(4h+3\): for these, the remaining \(\frac{n-1}{2}\) correspondences can be realized by transforming with certain modular substitutions of the \emph{second} kind\Fn{Cf. I, \Go{en-f-I-445}{p. 445}, on this.}.

\SecHead{\SecMark{2-5-2-s12}{§ 12. The substitution groups of the modular forms zα, yα and the biquadratic relations of the zα for odd n}}{§ 12.}{The substitution groups of the modular forms \(z_\alpha\), \(y_\alpha\) and the biquadratic relations of the \(z_\alpha\) for odd \(n\).}
The simple group-theoretic properties of the functions \(X_\alpha(u\,|\,\omega_1,\penalty300  \omega_2)\) that we have found by now also give us important properties of the systems of moduli \(z_\alpha\), \(y_\alpha\), \(x_\alpha\) etc. that we derived from the \(X_\alpha\). Indeed, we have at once the following theorem, fundamental to all that follows: \emph{Under any modular substitution, each of the systems of modular forms in question transforms linearly into itself with numerical coefficients.} We will spell out this theorem for the individual systems of moduli, in each case giving in particular the generators \(S\) and \(T\) of the resulting substitution group.

To begin again with \emph{odd \(n\)}, we had first \emph{the system of \(\frac{n-1}{2}\) modular forms \(z_\alpha(\omega_1, \omega_2)\) of level \(n\) and dimension \(\frac{3n-1}{2}\).} The effect of the substitutions \(S\) and \(T\) is \NFolio{II}{313}easily read off from (15) and (16) \Go{en-f-II-296}{p. 296} using equations (13) \Go{en-f-II-267}{p. 267}; we find:
\[(S)\quad z_\alpha'=\varepsilon^{-\frac{\alpha(n-\alpha)}{2}}z_\alpha,\tag{1}\]
\[(T)\quad -\sqrt{n}\cdot z_\alpha'=i^{\frac{n-1}{2}}\sum_{\beta=1}^{\frac{n-1}{2}}(\varepsilon^{\alpha\beta}-\varepsilon^{-\alpha\beta})z_\beta.\tag{2}\]
Next comes \emph{the system of \(\frac{n+1}{2}\) modular forms \(y_0,\penalty300  y_1,\penalty300  \ldots,\penalty300  y_{\frac{n-1}{2}}\) of dimension \(\frac{3n-3}{2}\).} Their behavior under \(S\) and \(T\) is given by:
\[(S)\quad y_\alpha'=\varepsilon^{-\frac{\alpha(n-\alpha)}{2}}y_\alpha,\tag{3}\]
\[(T)\quad \sqrt{n}\cdot y_\alpha'=i^{\frac{n-1}{2}}\left(y_0+\sum_{\beta=1}^{\frac{n-1}{2}}(\varepsilon^{\alpha\beta}+\varepsilon^{-\alpha\beta})y_\beta\right).\tag{4}\]

The next question is whether the group of linear \(z_\alpha\) or \(y_\alpha\) substitutions arising from (1), (2) or from (3), (4) is holohedrically or merohedrically isomorphic to the \(X_\alpha\) group. If the latter is the case, the \(G_{n\varphi\psi}\) of homogeneous modular substitutions incongruent modulo \(n\) must contain a normal subgroup whose substitutions leave all the \(z_\alpha\) or all the \(y_\alpha\) unchanged. But it follows easily from the nature of the \(X_\alpha\) (cf. especially (II) \Go{en-f-II-264}{p. 264} and (3) \Go{en-f-II-268}{p. 268}) that this normal subgroup can consist only of the substitutions \(T^2\) and 1, and under \(T^2\) the \(z_\alpha\), \(y_\alpha\) behave as follows:
\[(T^2)\quad z_\alpha'=(-1)^{\frac{n+1}{2}}z_\alpha, \quad y_\alpha'=(-1)^{\frac{n-1}{2}}y_\alpha,\]
as their dimension shows at once. The result is this: \emph{If \(n\) is an odd number of the form \(n=4h+1\), the \(z_\alpha\) group is of order \(n\varphi(n)\psi(n)\), but the \(y_\alpha\) group is of order \(\frac{1}{2}n\varphi(n)\psi(n)\); if \(n=4h-1\), we have instead a \(G_{\frac{1}{2}n\varphi\psi}\) of \(z_\alpha\) substitutions and a \(G_{n\varphi\psi}\) of \(y_\alpha\) substitutions.} We hardly need to stress again that the \(G_{\frac{1}{2}n\varphi\psi}\) that recurs here is holohedrically isomorphic to the group of inhomogeneous modular substitutions distinct modulo \(n\).

For the modular forms \(x_\alpha\), \(w_\alpha\) etc. we find the same two situations, those of \(z_\alpha\) and \(y_\alpha\), recurring in alternation. So we need not, either here or shortly when we come to even \(n\), restate the \NFolio{II}{314}theorems just given, this time specifically for the \(x_\alpha\) etc. —

For \emph{even \(n\)}, we know first of all \emph{the system of \(\frac{n+2}{2}\) modular forms \(z_0,\penalty300  z_1,\penalty300  \ldots,\penalty300  z_{\frac{n}{2}}\) of dimension \(-2\) and level \(2n\) or \(4n\)}, and can read off from (12) and (13) \Go{en-f-II-299}{p. 299}, taking (15) \Go{en-f-II-267}{p. 267} into account, how the substitutions \(S\), \(T\) act on them:
\[(S)\quad z_\alpha'=\varepsilon^{\frac{n}{8}+\frac{\alpha^2}{2}}z_\alpha,\tag{5}\]
\[(T)\quad -\sqrt{n}\cdot z_\alpha'=z_0+(-1)^\alpha z_{\frac{n}{2}}+\sum_{\beta=1}^{\frac{n-2}{2}}(\varepsilon^{\alpha\beta}+\varepsilon^{-\alpha\beta})z_\beta.\tag{6}\]
Next comes \emph{the system of \(\frac{n-2}{2}\) quantities \(y_1,\penalty300  y_2,\penalty300  \ldots,\penalty300  y_{\frac{n-2}{2}}\) of dimension \(-3\) and level \(2n\) or \(4n\),} for which we similarly find the following behavior:
\[(S)\quad y_\alpha'=\varepsilon^{\frac{n}{8}+\frac{\alpha^2}{2}}y_\alpha,\tag{7}\]
\[(T)\quad \sqrt{n}\cdot y_\alpha'=\sum_{\beta=1}^{\frac{n-2}{2}}(\varepsilon^{\alpha\beta}-\varepsilon^{-\alpha\beta})y_\beta.\tag{8}\]
\emph{Here the \(z_\alpha\) group is always hemihedrically isomorphic to the group of \(X_\alpha\) substitutions, while the \(y_\alpha\) group is holohedrically isomorphic to it.} —

Of our two kinds of systems of moduli \(z_\alpha\), \(y_\alpha\), it is particularly the \(z_\alpha\) systems that stand out for their extraordinarily simple properties, as we will see again and again in our later investigations. This is probably due above all to the fact \emph{that the \(z_\alpha\) are not only finite but also nonzero everywhere in the interior of the polygon of level \(n\),} as we see at once from their expression in terms of the \(\vartheta\) functions (cf. formula (2) \Go{en-f-II-281}{p. 281} and (2) \Go{en-f-II-290}{p. 290}). In addition, let us draw at once an important conclusion for the \(z_\alpha\) belonging to \emph{odd \(n\)} from the quadratic relations between the \(X_\alpha(u)\) set down in (5) \Go{en-f-II-268}{p. 268}. \emph{If we put \(u=0\) in the formulas just cited, we get biquadratic relations linking the \(z_\alpha\) for odd \(n\) to one another. The general form of these relations is:}
\[\begin{aligned} &z_{\alpha_1+\alpha_2}z_{\alpha_3+\alpha_4}z_{\alpha_2-\alpha_1}z_{\alpha_4-\alpha_3}+z_{\alpha_1+\alpha_3}z_{\alpha_2+\alpha_4}z_{\alpha_3-\alpha_1}z_{\alpha_2-\alpha_4}+\\ &\quad+z_{\alpha_1+\alpha_4}z_{\alpha_2+\alpha_3}z_{\alpha_4-\alpha_1}z_{\alpha_3-\alpha_2}=0 \end{aligned}\tag{9}\]
\NFolio{II}{315}We will return to this formula more than once later, and in particular, for \(n=7\), we will recover in it the very biquadratic equation by which we represented in I the \(z_\alpha\) curve of order 4 that we studied in detail at level seven (cf. I, \Go{en-f-I-701}{p. 701}).

We could now, once again quite independently of what the \(z_\alpha\), \(y_\alpha\) mean as functions, pursue a number of questions about the form of the substitutions that the individual systems of quantities undergo. We could, for example, again replace the \(\varepsilon\) that occurs in the formulas above by \(\varepsilon^p\), etc. We will not do that here, and will add only a few historical remarks. Of course not one of these groups occurs as such in explicit form in the older works, since the concept of a group had not come into general use at the time. All the same, it should be stressed that for the group of \(\frac{n+1}{2}\) quantities for odd \(n\), all the starting points are already there in Jacobi's work. See the “\emph{suite des notices sur les fonctions elliptiques}”\Qm{44}\Qt{44}{“Continuation of the notes on elliptic functions”} of 1828\Fn{Werke, vol. 1, p. 255 ff.}, where Jacobi gives \(\frac{n+1}{2}\) quantities \(A_0,\penalty300  A_1,\penalty300  \ldots,\penalty300  A_{\frac{n-1}{2}}\) from which the roots of the multiplier equation are put together in the simplest way\Fn{For \(n=5\) see the discussion in I, \Go{en-f-I-645}{p. 645}, but for \(n=7\) see I, \Go{en-f-I-723}{p. 723}.}. From Jacobi's formulas on the subject we could derive the form of our \(y_\alpha\) substitutions at once\Fn{Cf. also the various discussions of “Jacobi equations” in “Ikos.” p. 147, 149, 212.}. By contrast, the \(z_\alpha\) group, in which the \emph{differences} \((\varepsilon^\nu-\varepsilon^{-\nu})\) give the pattern for the coefficients of the substitutions, was first found by Mr. Klein. Note, in fact, \emph{that for \(n=5\) we are simply dealing with the icosahedral substitutions} (cf. I, \Go{en-f-I-631}{p. 631} (10)), \emph{and that for \(n=7\), on the other hand, we come straight back to the ternary substitutions that the three moduli \(z_\alpha\) of level \(7\) studied in} I \emph{undergo} (cf. I, \Go{en-f-I-705}{p. 705}). These are the two cases of the group of \(z_\alpha\) substitutions in question that first presented themselves. But the formulas for the \(z_\alpha\) substitutions known from these two particular cases could be generalized to arbitrary odd \(n\) (giving the group (1), (2)), as Mr. Klein pointed out in his paper “\emph{Über die Auflösung gewisser Gleichungen vom \(7^{\text{ten}}\) und \(8^{\text{ten}}\) Grade},” Math. Ann., vol. 15 (1879). The system of substitutions \NFolio{II}{316}of the \(X_\alpha\), and with it the connection between the substitution groups of the \(\frac{n+1}{2}\) and the \(\frac{n-1}{2}\) quantities, then emerged from the theory of normal curves. Finally, the \(z_\alpha\) and \(y_\alpha\) groups for even \(n\) could be derived directly from Mr. Hurwitz's work on the subject\Fn{See the paper cited on \Go{en-f-II-260}{p. 260}.}.

\ShortRule
The question that follows at once from what we have just done is how the moduli \(z_\alpha\), \(y_\alpha\), and then also the \(x_\alpha\) etc., now defined analytically (namely from their series expansions), are related, for the lowest values of \(n\), to the modular forms of these levels \(n\) studied in I, part 3. For the time being, however, we will put off this investigation. For although the \(z_\alpha\) in particular are in every case modular forms of special simplicity, there are other very simple, and hence particularly important, moduli of level \(n\) that we now want to get to know first.

\clearpage
\UnitStart{2-5-3}{3}{V, 3. Formation of new functions of level n by bilinear combinations of the Xα}{4}
\NFolio{II}{317}\ChapNo{Chapter 3.}\ChapTitle{Formation of new functions of level \(n\) by bilinear combinations of the \(X_\alpha\).}
We considered the functions \(X_\alpha\) supplied by the elliptic normal curves primarily in order to derive from them modular forms \(z_\alpha\), \(y_\alpha\), etc., with simple group-theoretic behavior. We shall now form new functions of level \(n\) in \(u\), \(\omega_1\), \(\omega_2\), and then use them to construct modular forms of level \(n\) in exactly the same way. In their group-theoretic behavior these new functions and modular forms of level \(n\) will be directly connected with the quantities of the preceding chapter. Indeed, let us emphasize here that from now on the most fundamental role will be played by the \(X_\alpha\) group in its general form from \Go{en-2-5-2-s11}{§ 11} of the preceding chapter, and in connection with it by the four different forms of the group in \Go{en-2-5-2-s12}{§ 12} of that chapter.

As for how we form our new functions, we shall not go looking afresh for tools from outside: it is the functions \(X_\alpha\) themselves that give us the functions in question, in distinctive \emph{bilinear} combinations. We shall illustrate these bilinear expressions at once (in \Go{en-2-5-3-s1}{§ 1}) with a couple of the simplest examples, and then give the general rule for forming them. Along the way we shall give the references relevant to this discussion. But let us say at the outset that the \(X_\alpha\) we have had so far, and hence the \(z_\alpha\), \(y_\alpha\), etc., themselves fit quite naturally among the new quantities; at bottom, then, we are only extending our earlier results.

There is another point to consider: The \emph{analytic representations} of the \(X_\alpha\), \(z_\alpha\), \(y_\alpha\), etc., given by the formulas of the preceding chapter are not yet worked out to the point of having the simplest structure possible. Only in this chapter shall we give, for all the \NFolio{II}{318}quantities of level \(n\) that we are to consider, remarkably transparent analytic laws of formation, which have a striking relation to \emph{integral binary quadratic forms}. But we must say at once that this relation to binary quadratic forms owes much to the particular course our exposition takes. In fact, \emph{trilinear} combinations of the \(X_\alpha\) would lead us in just the same way to \emph{ternary} quadratic forms, and so on, just as we can relate a single \(\vartheta\) series to “\emph{unary}” quadratic forms.

The general question of analytic laws of formation for modular forms, incidentally, can be approached in several other ways as well, and we may take this opportunity to add a few historical remarks along these lines.

First of all: While we work here throughout with power series in \(r\), for the moduli of higher levels one might also look for expansions in series of partial fractions of the kind we gave in I, \Go{en-f-I-151}{p. 151} for \(g_2\) and \(g_3\). That would bring us closer to the methods Mr. Poincaré\Fn{See the relevant references in I, \Go{en-f-I-762}{p. 762}.} uses quite generally in the theory of automorphic functions. The idea behind these expansions, stated, say, for our principal congruence group of level \(n\), \(\Gamma_{\mu(n)}\), is this: Choose a rational form \(F(\omega_1, \omega_2)\) and form the expressions \(F(\omega_1, \omega_2)\), \(F(v_1(\omega_1, \omega_2))\), \(F(v_2(\omega_1, \omega_2))\), \(\ldots\), one for each of the infinitely many substitutions \(1,\penalty300  v_1,\penalty300  v_2,\penalty300  \ldots\) of \(\Gamma_{\mu(n)}\). If we can choose \(F(\omega_1, \omega_2)\) so that the sum of all these expressions is an absolutely convergent series that, moreover, does not vanish identically as a function of \(\omega_1\), \(\omega_2\), then the series will represent a modular form of level \(n\). — This approach is of the greatest importance for the general theory of automorphic functions, since there is still no other law of formation for them that works in full generality. In our case we could dispense with it, since the theory of doubly periodic functions put fully developed tools at our disposal straightaway. After all, to have formulas we can readily calculate with, at general levels we would still have to convert the Poincaré series into power series in \(r\), as Mr. Hurwitz actually did at the first level for the particular Eisenstein series\Fn{Cf. the first part of Mr. Hurwitz's paper in vol. 18 of Mathem. Ann. (1881), cited repeatedly in I.}.

\NFolio{II}{319}Further, once we have succeeded in forming modular forms of level \(n\) in one way or another, we can easily combine them into quantities which, under substitutions of \(\omega_1\), \(\omega_2\), in turn undergo the substitutions of the \(X_\alpha\) (or related substitutions). This is done by a simple combinatorial principle that Mr. Klein sets out in vol. 15 of Math. Ann. (1879)\Fn{\emph{Ueber die Auflösung gewisser Gleichungen siebenten und achten Grades.}} and that Mr. Poincaré then uses in his more general investigations\Fn{Acta Mathematica. Vol. 5.}; the only thing to watch in applying it is that the resulting expressions do not vanish identically. Mr. Morera pursued this approach for the \(X_\alpha\) and related systems of quantities in vol. 25 of Math. Ann. (1884), taking the division values of arbitrary doubly periodic functions as his starting forms of level \(n\)\Fn{\emph{Über einige Bildungsgesetze in der Theorie der Teilung und Transformation der elliptischen Functionen.}}. As things stand, however, some of the expressions he constructed seem to vanish identically; in any event, the matter has not yet been worked out far enough for us to pass directly from there to our \(X_\alpha\), etc.

Finally, we can unfortunately do no more than mention the many investigations with which Mr. Kronecker has lately\Fn{See in particular the more recent volumes of the Monatsberichte der Berliner Akademie (since 1885), in which Mr. Kronecker presents the investigations in question in a long series of shorter communications, all bearing the same title, “\emph{Zur Theorie der elliptischen Functionen}.”} enriched the theory of modular functions. They are indeed very directly connected with our whole view of the subject; a detailed discussion, however, would take us too far from our immediate aims.

\SecHead{\SecMark{2-5-3-s1}{§ 1. The two- and three-term bilinear combinations Bα of the Xα}}{§ 1.}{The two- and three-term bilinear combinations \(B_\alpha\) of the \(X_\alpha\).}
Since from here on we shall be dealing throughout with \(X_\alpha\) of different orders \(n\), we need to include \(n\) in the notation for the function \(X_\alpha\). To be more precise, then, we shall write \(X_\alpha^{(n)}\) whenever it is useful to make the distinction.

First let \(n\) be an arbitrary \emph{odd} number, and take the two quantities \(X^{(2)}\) on the one hand and the \(2n\) functions \(X^{(2n)}\) on the other. We then form the following two-term expression, \NFolio{II}{320}which is linear and homogeneous in each of these two sets of quantities:
\[X_0^{(2)}X_{2\alpha}^{(2n)}+X_1^{(2)}X_{2\alpha+n}^{(2n)}.\tag{1}\]
To recall the term bilinear combination, we denote this expression by \(B_\alpha\) for short and, more precisely (to distinguish it from similar constructions that will arise later), by \(B_\alpha^{(2, n)}\). For the arguments \(\omega_1\), \(\omega_2\) of the system \(X^{(2n)}\) we take the same ones as in \(X^{(2)}\). On the other hand, it is desirable not to identify at once the argument \(u\) in one of our two sets of \(X_\alpha\) with the argument \(u\) in the quantities of the other system. By letting \(B_\alpha\) be a function of the \emph{four} quantities \(u_1\), \(u_2\), \(\omega_1\), \(\omega_2\) in this way, we leave ourselves a little more freedom in our analytic work. We can now, for example, set \(u_1\) alone equal to zero straightaway, and so take up the following quantities for closer study:
\[B_\alpha=z_0X_{2\alpha}^{(2n)}+z_1X_{2\alpha+n}^{(2n)},\tag{2}\]
where \(z_0\) and \(z_1\) are the two moduli for \(n=2\) from the preceding chapter.

First convince yourself \emph{that there are exactly \(n\) distinct quantities \(B_\alpha\);} for when we increase the lower index in (2) by \(n\), formula (I) \Go{en-f-II-264}{p. 264} shows that the quantity \(B_\alpha\) remains unchanged.

Next we examine how the \(n\) quantities \(B_\alpha\) behave when we apply the modular substitution \(T\). The quantities \(z_0\), \(z_1\) then transform as follows:
\[-\sqrt{2}z_0'=z_0+z_1, \quad -\sqrt{2}z_1'=z_0-z_1,\]
while for the behavior of the \(X^{(2n)}\) we have only to copy formula (13) \Go{en-f-II-299}{p. 299}, putting \(2n\) in place of \(n\). Accordingly, \(T\) takes \(B_\alpha\) to
\[B_\alpha'=\frac{1}{2\sqrt{n}}\left\{(z_0+z_1)\sum_{\beta=0}^{2n-1}\varepsilon^{-\alpha\beta}X_\beta^{(2n)}+(z_0-z_1)\sum_{\beta=0}^{2n-1}(-1)^\beta\varepsilon^{-\alpha\beta}X_\beta^{(2n)}\right\},\]
where \(\varepsilon\) has its usual meaning of \(e^{\frac{2i\pi}{n}}\). But since \(n\) is odd, the right-hand side of the last equation at once reduces to
\[\frac{1}{\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-2\alpha\beta}(z_0X_{2\beta}^{(2n)}+z_1X_{2\beta+n}^{(2n)}),\]
and so we have the result:
\[(T)\quad B_\alpha'=\frac{1}{\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-2\alpha\beta}B_\beta.\tag{3}\]

\NFolio{II}{321}When we apply \(S\), our quantities \(z\), \(X\) behave as follows:
\[z_0'=e^{\frac{\pi i}{4}}z_0, \quad z_1'=e^{\frac{3\pi i}{4}}z_1, \quad X_\alpha'^{(2n)}=e^{\frac{\pi i}{4}+\frac{\pi i\alpha^2}{2n}}\cdot X_\alpha^{(2n)}.\]
Thus we find the following action of \(S\) on the \(B_\alpha\):
\[B_\alpha'=i\varepsilon^{\alpha^2}\cdot z_0X_{2\alpha}^{(2n)}+i^{-n}\varepsilon^{\alpha^2}z_1X_{2\alpha+n}^{(2n)}.\tag{4}\]
\emph{So \(B_\alpha\) will be reproduced up to a factor if we now make the further assumption that the odd number \(n\) is of the form \((4h+3)\);} in fact, we now have
\[(S)\quad B_\alpha'=i\varepsilon^{\alpha^2}B_\alpha.\tag{5}\]

It is already clear that under every modular substitution the \(B_\alpha\) transform linearly among themselves. \emph{In fact, we return to the very \(X_\alpha\) group of § 11 of the preceding ch., namely the group with \(p=2\), if we also normalize the \(B_\alpha\) by the factor \(\Delta^{-\frac{1}{4}}\);} after all, we can always multiply the moduli of a given system by powers of the twelfth root of \(\Delta\) without disturbing the essential property of such a system (that its quantities transform linearly among themselves). To verify this claim, let us denote the normalized \(B_\alpha\) by, say, \(\overline{B}_\alpha\), a notation that we shall use again on similar occasions in what follows. Taking account of I, \Go{en-f-I-624}{p. 624} (4), we then find:
\[\left\{\begin{aligned} (S)\quad \overline{B}_\alpha'&=\varepsilon^{\alpha^2}\overline{B}_\alpha.\\ (T)\quad \overline{B}_\alpha'&=-\frac{i}{\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-2\alpha\beta}\overline{B}_\beta; \end{aligned}\right.\tag{6}\]
these are indeed the substitutions (3) \Go{en-f-II-311}{p. 311} for \(n=4h+3\) and \(p=2\). Let us sum up, then: \emph{For all odd numbers \(n\) of the form \(n=4h+3\), the bilinear combinations normalized by \(\Delta^{-\frac{1}{4}}\)}
\[\overline{B}_\alpha^{(2, n)}=B_\alpha^{(2, n)}\cdot\Delta^{-\frac{1}{4}}\tag{7}\]
\emph{undergo the \(X_\alpha\) substitutions with \(p=2\).}

Let us now try to do much the same with \emph{three}-term combinations of the \(X_\alpha\). To do this, we take \(n\) to be \emph{relatively prime to \(3\)} and form, exactly as in (1), the expression
\[X_0^{(3)}X_{3\alpha}^{(3n)}+X_1^{(3)}X_{3\alpha+n}^{(3n)}+X_2^{(3)}X_{3\alpha+2n}^{(3n)},\tag{8}\]
where, however, we again set the argument \(u_1\) of the first set of quantities \(X_\alpha^{(3)}\) equal to zero at once. Then, as we know (\Go{en-f-II-267}{p. 267}), \(X_1^{(3)}\) and \(-X_2^{(3)}\) are equal, and in fact equal to the one quantity that occurs for \(n=3\), \NFolio{II}{322}namely \(z_1\), while \(X_0\) simply vanishes. So we have to look more closely at the expressions
\[B_\alpha=z_1(X_{3\alpha+n}^{(3n)}-X_{3\alpha-n}^{(3n)}),\tag{9}\]
\emph{of which we can at once count \(n\) again.}

For the case before us, formulas (1), (2) \Go{en-f-II-313}{p. 313} take the simple form
\[(S)\quad z_1'=\varrho^2z_1, \quad (T)\quad z_1'=z_1,\tag{10}\]
to which we shall return in more detail below. For now we use these formulas to determine how the \(n\) quantities (9) behave under \(S\) and \(T\), again beginning with the latter substitution. For short, let us denote by \((n)\) the numerical factor that stands before the summation sign on the right in the \(X_\alpha\) substitutions \(T\), namely in (16) \Go{en-f-II-296}{p. 296} and (13) \Go{en-f-II-299}{p. 299}. Then for \(T\) we find:
\[B_\alpha'=(3n)\cdot z_1\cdot\sum_{\beta=0}^{3n-1}\left(e^{-\frac{2i\pi}{3n}(3\alpha+n)\beta}X_\beta^{(3n)}-e^{-\frac{2i\pi}{3n}(3\alpha-n)\beta}X_\beta^{(3n)}\right).\]
This at once reduces to
\[B_\alpha'=-(3n)z_1\cdot\sum_{\beta=0}^{3n-1}(\varrho^\beta-\varrho^{-\beta})\cdot\varepsilon^{-\alpha\beta}X_\beta^{(3n)}.\]
All terms with \(\beta\) divisible by 3 now vanish. We divide the remaining \(2n\) terms into two classes, according as \(\beta\equiv+1\) or \(\equiv-1\Mod{3}\). We do this by putting first \(3\beta+n\) and then \(3\beta-n\) in place of \(\beta\), letting \(\beta\) run through a system of residues modulo \(n\) each time. Finally, if we also take account of the evidently valid equation
\[\varrho^n-\varrho^{-n}=\left(\frac{n}{3}\right)\cdot i\sqrt{3},\tag{11}\]
the last equation becomes
\[B_\alpha'=-\left(\frac{n}{3}\right)i\sqrt{3}\cdot(3n)\sum_{\beta=0}^{n-1}\varepsilon^{-3\alpha\beta}\cdot z_1(X_{3\beta+n}^{(3n)}-X_{3\beta-n}^{(3n)}).\tag{12}\]
This gives us the result that when we apply \(T\) the \(B_\alpha\) defined in (9) undergo the substitution
\[B_\alpha'=-\left(\frac{n}{3}\right)i\sqrt{3}\cdot(3n)\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-3\alpha\beta}B_\beta.\tag{13}\]

Now suppose first that \(n\) is an \emph{odd} number. Then we have: \NFolio{II}{323}\[(3n)=\frac{i^{\frac{3n-1}{2}}}{\sqrt{3n}}\text{ and hence }-\left(\frac{n}{3}\right)i\sqrt{3}\cdot(3n)=(-1)^{\frac{n-1}{2}}\left(\frac{n}{3}\right)\cdot\frac{i^{\frac{n-1}{2}}}{\sqrt{n}},\]
so that, by formula (11) \Go{en-f-II-306}{p. 306}, we can put substitution (13) into its final form:
\[(T)\quad B_\alpha'=\frac{i^{\frac{n-1}{2}}}{\left(\frac{3}{n}\right)\sqrt{n}}\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-3\alpha\beta}B_\beta.\tag{14}\]
To determine at once the action of the substitution \(S\) on the \(B_\alpha\) for odd \(n\), we use formula (10) above and also formula (15) \Go{en-f-II-296}{p. 296}. A short intermediate calculation then gives:
\[B_\alpha'=\varrho^{2-n}\cdot\varepsilon^{-3\cdot\frac{\alpha(n-\alpha)}{2}}B_\alpha.\]
To get back to the \(X_\alpha\) substitutions, and thus to quantities of level \(n\), we normalize where necessary by \(\sqrt[3]{\Delta}\). In view of I, \Go{en-f-I-624}{p. 624} (3), we write:
\[\left.\begin{aligned} \overline{B}_\alpha&=B_\alpha\Delta^{-\frac{1}{3}}&&\text{ for }n\equiv 1\\ \overline{B}_\alpha&=B_\alpha&&\text{ for }n\equiv 2 \end{aligned}\right\}\Mod{3}.\tag{15}\]
\emph{The three-term bilinear combinations \(\overline{B}_\alpha^{(3, n)}\) so normalized undergo the \(X_\alpha\) substitutions with \(p=3\) and as such form a system of \(n\) functions of level \(n\).}

Next, let us make formula (13) explicit for \emph{even \(n\)}. We then have
\[-\left(\frac{n}{3}\right)\cdot i\sqrt{3}\cdot(3n)=-i\cdot\frac{-1}{\left(\frac{n}{3}\right)\sqrt{n}},\]
while for the action of \(S\) on \(B_\alpha\) it is easy to calculate:
\[(S)\quad B_\alpha'=-i\cdot\varrho^{2-n}\cdot\varepsilon^{3\left(\frac{n}{8}+\frac{\alpha^2}{2}\right)}B_\alpha.\]
We get back to formulas (5) \Go{en-f-II-311}{p. 311} by making the following normalizations:
\[\left.\begin{aligned} \overline{B}_\alpha&=B_\alpha\Delta^{-\frac{1}{12}}&&\text{ for }n\equiv 1\\ \overline{B}_\alpha&=B_\alpha\Delta^{\frac{1}{4}}&&\text{ for }n\equiv 2 \end{aligned}\right\}\Mod{3}.\tag{16}\]
\emph{Under the modular substitutions, the \(n\) quantities \(\overline{B}_\alpha\) formed in this way once again undergo the \(X_\alpha\) substitutions for their \(n\), with \(p=3\).}

The system of quantities (15), which pertains to odd numbers \(n\) not divisible by \NFolio{II}{324}3, was introduced by Mr. Klein in essentially the form given here in the “Normalcurven” (see formula (126) in § 15). These \(n\) quantities made it possible to generalize the systems of moduli that we denoted by \(\mathsf{A}\) in I for \(n=5\) and \(n=7\), and that gave us at the time the resolvents of the \(\mathsf{A}\), so simple in form. We shall come back to these matters shortly. First we have to explain how Mr. Hurwitz generalized the discussion sketched in this section\Fn{The bilinear combinations of the \(X_\alpha\) at issue here can, incidentally, also be derived from Mr. Klein's general combinatorial approach, which we spoke of briefly in the introduction to this chapter. This is how Mr. Hurwitz proceeds in his original exposition, starting from the fact that the substitution groups of the \(X_\alpha^{(3)}\), \(X_\alpha^{(n)}\), \(X_\alpha^{(3n)}\) are related isomorphically to one another through their relation to the modular group. This does not, however, make the actual calculation of the bilinear forms in question any simpler, so in the text we are content to look for the bilinear forms directly.}.

\SecHead{\SecMark{2-5-3-s2}{§ 2. The three kinds I, II, III of p-term bilinear combinations Bα⁽p, ⁿ⁾ of the Xα}}{§ 2.}{The three kinds I, II, III of \(p\)-term bilinear combinations \(B_\alpha^{(p, n)}\) of the \(X_\alpha\).}
To generalize what we have done so far, we proceed by analogy. We take \(p\) to be \emph{any number relatively prime to the order \(n\)}, without excluding the values \(p=2, 3\) treated in the preceding section, or even the value \(p=1\). We then take the two systems of quantities
\[X_\alpha^{(p)}(u_1\,|\,\omega_1, \omega_2), \quad X_\beta^{(np)}(u_2\,|\,\omega_1, \omega_2)\tag{1}\]
and, following Mr. Hurwitz\Fn{“\emph{Über endliche Gruppen linearer Substitutionen, welche in der Theorie der elliptischen Transcendenten auftreten},” Math. Ann. vol. 27 (1885).}, form from them the bilinear expression
\[B_\alpha^{(p, n)}=\sum_{\lambda=0}^{p-1}X_\lambda^{(p)}X_{p\alpha+nq\lambda}^{(np)}.\tag{2}\]
For \(p=2\), \(q=1\), as well as for \(p=3\), \(q=1\), it reduces to expressions (1) and (8) of the preceding section; in general we leave ourselves free for now to choose the integer \(q\) as best suits us. Since (I) \Go{en-f-II-264}{p. 264} immediately gives \(B_{n+\alpha}=B_\alpha\), \emph{the total number of distinct quantities \((2)\) is once again exactly \(n\).}

\NFolio{II}{325}Let us go straight to the group-theoretic study of the quantities (2). The substitution \(T\) can be dealt with almost as easily here as in the particular cases of \Go{en-2-5-3-s1}{§ 1}. From (16) \Go{en-f-II-296}{p. 296} or (13) \Go{en-f-II-299}{p. 299} we have:
\[B_\alpha'=(p)(np)\sum_{\lambda=0}^{p-1}\sum_{\nu=0}^{p-1}\sum_{\mu=0}^{np-1}e^{-\frac{2i\pi}{p}\lambda\nu-\frac{2i\pi}{np}(p\alpha+nq\lambda)\mu}X_\nu^{(p)}X_\mu^{(np)}.\]
Rearrange the right-hand side a little, and the formula at once takes the form:
\[B_\alpha'=(p)(np)\sum_{\mu, \nu}\left\{\varepsilon^{-\alpha\mu}X_\nu^{(p)}X_\mu^{(np)}\cdot\sum_{\lambda=0}^{p-1}e^{-\frac{2i\pi}{p}(\mu q+\nu)\lambda}\right\}.\]
All terms of the sum over \(\mu\), \(\nu\) for which \(\mu q+\nu\) is not \(\equiv 0\Mod{p}\) drop out, since the sum over \(\lambda\) then vanishes; if, however, \(\mu q+\nu\equiv 0\Mod{p}\), the sum over \(\lambda\) is simply \(p\). So the result is:
\[B_\alpha'=p\cdot(p)(np)\sum_{\mu=0}^{np-1}\varepsilon^{-\alpha\mu}X_{-\mu q}^{(p)}X_\mu^{(np)}.\tag{3}\]
Now \(\mu\) clearly runs through a complete system of residues modulo \(np\) if we write \(\mu=p\beta+n\gamma\) and let \(\beta\) run through a system of residues modulo \(n\), and \(\gamma\) through one modulo \(p\). When we substitute this value of \(\mu\) in (3), we get:
\[B_\alpha'=p\cdot(p)(np)\sum_{\beta=0}^{n-1}\left(\varepsilon^{-p\cdot\alpha\beta}\sum_{\gamma=0}^{p-1}X_{-nq\gamma}^{(p)}X_{p\beta+n\gamma}^{(np)}\right).\]
It is now convenient to take the integer \(q\) relatively prime to \(p\); then, as \(\gamma\) runs through a system of residues modulo \(p\), so does \(\lambda=-nq\gamma\). The number \(\gamma\) corresponding to \(\lambda\) modulo \(p\) is then given by
\[\gamma\equiv-\lambda\cdot(nq)^{-1}\Mod{p},\tag{4}\]
so the last equation takes the new form:
\[B_\alpha'=p\cdot(p)(np)\sum_{\beta=0}^{n-1}\left(\varepsilon^{-p\cdot\alpha\beta}\cdot\sum_{\lambda=0}^{p-1}X_\lambda^{(p)}X_{p\beta-n\lambda\cdot(nq)^{-1}}^{(np)}\right).\]
Comparing with (2), we see that the sum over \(\lambda\) in the last formula is just \(B_\beta^{(p, n)}\), \emph{provided we now decide to satisfy the congruence}
\[nq^2+1\equiv 0\Mod{p}\tag{5}\]
\NFolio{II}{326}\emph{by our choice of an integer \(q\).} In that case the last formula does indeed give the provisional result:
\[(T)\quad B_\alpha'=p\cdot(p)(np)\sum_{\beta=0}^{n-1}\varepsilon^{-p\alpha\beta}B_\beta.\tag{6}\]

Condition (5), which we shall require \(q\) to satisfy from now on, means that our general discussion does not yet cover the case \(p=3\) to the full extent to which we treated it in the preceding section. For when \(q=1\), \(p=3\), (5) requires \(n\) to be of the form \(n=3h+2\), an assumption we did not make in the preceding section. It is easy to see why the argument there applied more widely: from the outset we set the argument \(u_1\) of the \(X^{(3)}\) identically equal to zero. The results for \(p=2\) in the preceding section, on the other hand, are covered in full by our present general discussion. Keep this in mind for the applications to come.

If we are to go straight on with our discussion of the general approach (2), we must distinguish three cases, which correspond exactly to the three different kinds of bilinear combinations (7), (15), (16) of the preceding section. As a generalization of (7) \Go{en-2-5-3-s1}{§ 1} we consider the \(B_\alpha^{(p, n)}\) with \emph{an even number of terms}, and as generalizations of (15), (16) \Go{en-2-5-3-s1}{§ 1}, the \(B_\alpha^{(p, n)}\) with \emph{an odd number of terms} for which \(n\) is \emph{odd or even, respectively}; we shall call these cases I, II, III in what follows.

Let us begin with:
\[\text{I.}\quad p\equiv 0\Mod{2}, \quad n\equiv 1\Mod{2}.\]

Under this assumption we use formula (12) \Go{en-f-II-299}{p. 299} for the action of \(S\) on the individual terms of \(B_\alpha\). By that formula, each such term is reproduced multiplied by
\[e^{\frac{2\pi i}{p}\left(\frac{p}{8}+\frac{\lambda^2}{2}\right)+\frac{2i\pi}{np}\left(\frac{np}{8}+\frac{(p\alpha+nq\lambda)^2}{2}\right)}=i\cdot\varepsilon^{p\cdot\frac{\alpha^2}{2}}\cdot e^{\frac{\lambda^2\pi i}{p}(1+nq^2)}.\tag{7}\]
But this factor will be independent of \(\lambda\) only if, in place of (5), we write more precisely:
\[nq^2+1\equiv 0\Mod{2p}.\tag{8}\]
Let us therefore assume \emph{that when \(p\) is even, \(q\) is chosen to satisfy this condition}, which in particular entails \emph{that \(n\) must be an odd number of the form \(n=4h+3\).} Since the numerical factor on the right-hand side of (6) in our present \NFolio{II}{327}case comes to just \(\frac{1}{\sqrt{n}}\), we can sum up as follows:
\[\left\{\begin{aligned} (S)\quad B_\alpha'&=i\cdot\varepsilon^{-p\cdot\frac{\alpha(n-\alpha)}{2}}B_\alpha,\\ (T)\quad B_\alpha'&=i\cdot\frac{i^{\frac{n-1}{2}}}{\left(\frac{p}{n}\right)\sqrt{n}}\sum_{\beta=0}^{n-1}\varepsilon^{-p\cdot\alpha\beta}B_\beta. \end{aligned}\right.\tag{9}\]
The factor on the right-hand side of the first equation can be checked straightaway; for the factor on the right-hand side of the substitution \(T\) we clearly have to show that
\[\left(\frac{p}{n}\right)=i^{\frac{n+1}{2}},\tag{10}\]
and we do so as follows: Let \(t\) be the greatest odd divisor of \(p\), and write \(p=2^\nu t\). Since by (8) \(-n\) is clearly a quadratic residue modulo \(t\), (11) \Go{en-f-II-306}{p. 306} gives:
\[1=\left(\frac{-n}{t}\right)=(-1)^{\frac{t-1}{2}\cdot\frac{n+1}{2}}\left(\frac{t}{n}\right)=\left(\frac{t}{n}\right).\]
This, together with (10) \Go{en-f-II-306}{p. 306}, gives in turn
\[\left(\frac{p}{n}\right)=\left(\frac{2}{n}\right)^\nu=(-1)^{\nu\cdot\frac{n^2-1}{8}}.\tag{11}\]
Now if \(\nu>1\), (8) gives \(n=8h+7\), so that (11) immediately confirms (10); the same result is easily reached when \(\nu=1\).

To remove the factors \(i\) on the right-hand sides of (9), let us now normalize by the reciprocal of \(\sqrt[4]{\Delta}\). Here is the final result: \emph{For an odd number \(n\) of the form \(n=4h+3\), the normalized bilinear combinations}
\[\overline{B}_\alpha=B_\alpha\cdot\Delta^{-\frac{1}{4}}\tag{12}\]
\emph{with an even number \(p\) of terms form a system of \(n\) quantities which, under the modular substitutions, undergo the \(X_\alpha\) substitutions \((3)\) p. \(311\) for \(p=p\).}

\ShortRule
\noindent \[\text{II.}\quad p\equiv 1\Mod{2}, \quad n\equiv 1\Mod{2}\]

In case II, formula (15) \Go{en-f-II-296}{p. 296} shows that the individual term \(X_\lambda^{(p)}X_{p\alpha+nq\lambda}^{(np)}\) of \(B_\alpha\) acquires under \(S\) the factor
\[e^{\frac{\pi i}{p}(\lambda^2-\lambda p)+\frac{\pi i}{np}((p\alpha+n\lambda q)^2-np(p\alpha+n\lambda q))}=\varepsilon^{-p\cdot\frac{\alpha(n-\alpha)}{2}},\]
\NFolio{II}{328}as is easily checked using (5); the factor is thus, as we see, independent of \(\lambda\). On the other hand, the numerical factor before the summation sign in (6) has the value
\[p\cdot(p)(np)=p\cdot\frac{i^{\frac{p-1}{2}}}{\sqrt{p}}\cdot\frac{i^{\frac{np-1}{2}}}{\sqrt{np}}=(-1)^{\frac{p-1}{2}\cdot\frac{n+1}{2}}\cdot\frac{i^{\frac{n-1}{2}}}{\sqrt{n}}.\]
But from (5) and the generalized reciprocity law (11) \Go{en-f-II-306}{p. 306} we have:
\[1=\left(\frac{-n}{p}\right)=(-1)^{\frac{p-1}{2}}\cdot(-1)^{\frac{p-1}{2}\cdot\frac{n-1}{2}}\left(\frac{p}{n}\right).\]
Using this, \emph{we find that the \(B_\alpha\) behave under \(S\) and \(T\) as follows:}
\[\left\{\begin{aligned} (S)\quad B_\alpha'&=\varepsilon^{-p\cdot\frac{\alpha(n-\alpha)}{2}}B_\alpha,\\ (T)\quad B_\alpha'&=\frac{i^{\frac{n-1}{2}}}{\left(\frac{p}{n}\right)\sqrt{n}}\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-p\cdot\alpha\beta}B_\beta. \end{aligned}\right.\tag{13}\]
\emph{Thus the \(B_\alpha\) belonging to case} II \emph{undergo the \(X_\alpha\) substitutions \((3)\) p. \(311\) for \(p=p\) without any further normalization.}

\ShortRule
\noindent \[\text{III.}\quad p\equiv 1\Mod{2}, \quad n\equiv 0\Mod{2}\]

To study the substitution \(S\) we must now take both formulas (15) \Go{en-f-II-296}{p. 296} and (12) \Go{en-f-II-299}{p. 299} into account. The calculation whose result we give in formula (14) can easily be carried out on the pattern of what we have just done. The particular value of \(p\cdot(p)(np)\) in the present case is:
\[p\cdot(p)(np)=-p\cdot\frac{i^{\frac{p-1}{2}}}{\sqrt{p}}\cdot\frac{1}{\sqrt{np}}=i^{\frac{p-1}{2}}\cdot\frac{-1}{\sqrt{n}}.\]
It is also easy to check:
\[1=\left(\frac{-n}{p}\right)=(-1)^{\frac{p-1}{2}}\left(\frac{n}{p}\right), \quad (-1)^{\frac{p-1}{2}}=\left(\frac{n}{p}\right).\]
\emph{The behavior of the \(B_\alpha\) under \(S\) and \(T\) is therefore as follows:}
\[\left\{\begin{aligned} (S)\quad B_\alpha'&=(-i)^{\frac{p-1}{2}}\cdot\varepsilon^{p\left(\frac{n}{8}+\frac{\alpha^2}{2}\right)}B_\alpha,\\ (T)\quad B_\alpha'&=(-i)^{\frac{p-1}{2}}\frac{-1}{\left(\frac{n}{p}\right)\sqrt{n}}\cdot\sum_{\beta=0}^{n-1}\varepsilon^{-p\cdot\alpha\beta}B_\beta. \end{aligned}\right.\tag{14}\]
To get back to quantities of level \(n\), we must therefore normalize by \(\sqrt[4]{\Delta}\); \emph{here we shall write:} \NFolio{II}{329}\[\overline{B}_\alpha=B_\alpha\cdot\Delta^{\frac{p-1}{8}};\tag{15}\]
\emph{the \(\overline{B}_\alpha\) so normalized do indeed again undergo exactly the \(X_\alpha\) substitutions \((5)\) p. \(311\)} with \(p=p\). —

This completely characterizes the group-theoretic behavior of all the quantities with which this chapter is concerned. We shall now study analytic representations of our systems of quantities, beginning with the three-term combinations of the preceding section and then treating in the same way the general systems of the \(B_\alpha^{(p, n)}\) that we have just constructed. Let us give one main result of this new investigation right away: To begin with, as \(p\) varies we have formed infinitely many systems of quantities \(B_\alpha^{(p, n)}\) for each single \(n\). \emph{It will turn out that, for each value \(n\), all these systems reduce to just a \Sp{finite} number of distinct systems of functions, which can be clearly delimited by arithmetic means.} —

\SecHead{\SecMark{2-5-3-s3}{§ 3. Analytic expansions for the modular forms Aα when n is odd and relatively prime to 3}}{§ 3.}{Analytic expansions for the modular forms \(\mathsf{A}_\alpha\) when \(n\) is odd and relatively prime to 3.}
To make it easier to see what we are doing, we first describe, in a particular example, the steps we shall use again and again throughout the rest of this chapter. We choose the \(B_\alpha\) that arise for \emph{odd \(n\) and \(p=3\)}, because this system of quantities is particularly important. Here we may specialize the discussion from the outset by setting \(u_2\), the first argument in the \(X^{(3n)}\), identically equal to zero as well\Fn{In passing, let us at least record, for \(n=1\), the representation of the single function \(B(u\,|\,\omega_1,\penalty300  \omega_2)\) that arises here. Apart from numerical factors and roots of \(\Delta\), we easily get from (3) \Go{en-f-II-277}{p. 277} the series expansion:
\[\sqrt{\frac{6\pi}{\omega_2}}\cdot e^{\frac{3\eta_2}{2\omega_2}u^2}\cdot\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{(6m+1)^2}{24}}\cos(6m+1)\frac{\pi u}{\omega_2}.\]
Mr. Kiepert was the first to give this series and repeatedly made it the starting point for extensive investigations; cf. \Sp{Crelle's Journal} vol. 87 p. 213 (1879) or Math. Ann. vol. 26 p. 408 (1885); see also “Normalcurven” § 19.}. When \(u_2=0\), the normalized bilinear combinations \(B_\alpha^{(3, n)}\) give modular functions of level \(n\), which we shall denote by \(\mathsf{A}_\alpha\). We leave ourselves free, of course, to normalize the \(\mathsf{A}_\alpha\) of a given system, if it seems \NFolio{II}{330}convenient, by multiplying by an additional numerical quantity or by a power of \(\Delta\).

The values of the as yet unnormalized \(B_\alpha^{(3, n)}\) when \(u_2=0\) are:
\[z_1^{(3)}(z_{n+3\alpha}^{(3n)}+z_{n-3\alpha}^{(3n)}).\tag{1}\]
Hence \(\mathsf{A}_{-\alpha}=\mathsf{A}_\alpha\), \emph{and the \(\mathsf{A}_\alpha\) form a system of \(\frac{n+1}{2}\) moduli of level \(n\).} The \(\mathsf{A}_\alpha\) substitutions will thus have the form of the \(y_\alpha\) substitutions given in (3) and (4) \Go{en-f-II-313}{p. 313}, except that of course we must take into account that \(p\) has the value 3 here. Thus, to give the generators of the \(\mathsf{A}_\alpha\) group once more in full, we have:
\[\left\{\begin{aligned} (S)\quad \mathsf{A}_\alpha'&=\varepsilon^{-3\cdot\frac{\alpha(n-\alpha)}{2}}\mathsf{A}_\alpha,\\ (T)\quad \left(\frac{3}{n}\right)\mathsf{A}_\alpha'&=\frac{i^{\frac{n-1}{2}}}{\sqrt{n}}\left(\mathsf{A}_0+\sum_{\beta=1}^{\frac{n-1}{2}}(\varepsilon^{3\alpha\beta}+\varepsilon^{-3\alpha\beta})\mathsf{A}_\beta\right). \end{aligned}\right.\tag{2}\]
For now, let us note that for \(n=5\) and \(n=7\) we come back to precisely the substitutions (4) in I, \Go{en-f-I-644}{p. 644} and (10) in I, \Go{en-f-I-725}{p. 725}, respectively, if we simply put \(2\mathsf{A}_0\) in place of \(\mathsf{A}_0\) in (2); for the time being this remark may justify our use of the notation \(\mathsf{A}_\alpha\).

We now come to our real aim, to develop analytic representations for the \(\mathsf{A}_\alpha\), but first we must make a general remark to settle our notation. The most important components of the representations (2) \Go{en-f-II-277}{p. 277} and \Go{en-f-II-287}{p. 287} of the \(X_\alpha\) are a \(\vartheta\) series and an odd power of \(\sqrt[8]{\Delta}\). Only in their product \(X_\alpha\) do these give quantities of level \(n\); neither component by itself is even single-valued in the periods \(\omega_1\), \(\omega_2\). But our \(B_\alpha^{(p, n)}\) are always quadratic combinations of the \(X_\alpha\), so in their analytic expressions we have only powers of \(\sqrt[4]{\Delta}\) left. We can omit these without leaving the domain of \emph{single-valued} modular forms. Thus, from the right-hand side of (2) \Go{en-f-II-277}{p. 277} or \Go{en-f-II-287}{p. 287}, and apart from inessential components, we get \emph{for \((1)\) the product of two \(\vartheta\) series multiplied by \(\omega_2^{-1}\). It is these quantities of dimension \((-1)\) that we shall always aim at in our analytic representations}, a choice that will prove convenient. In general, to be sure, these quantities are only adjoint to level \(n\): it takes a normalization by an integral power of \(\sqrt[4]{\Delta}\), or occasionally of \(\sqrt[12]{\Delta}\), to turn them into quantities of level \(n\) \NFolio{II}{331}in their own right. But which power we need in any given case is apparent at once as soon as we look at the exponent of \(r\) in a single term of the corresponding series expansion.

For the first factor of expression (1), (3) \Go{en-f-II-281}{p. 281} gives the series:
\[z_1^{(3)}=i\Delta^{-\frac{3}{8}}\cdot\sqrt{\frac{6\pi}{\omega_2}}\sum_{-\infty}^{\infty}(-1)^mr^{\frac{(6m+1)^2}{24}}.\]
But here we can clearly also write \((6m-1)\) in the numerator of the exponent of \(r\). Thus if we let \(\eta\) run through all integers of the form \((6m\pm 1)\), we have
\[6m=\eta-\left(\frac{\eta}{3}\right), \quad (-1)^m=(-1)^{\frac{1}{2}\left[\eta-\left(\frac{\eta}{3}\right)\right]},\]
and for \(z_1^{(3)}\) we get the representation:
\[z_1^{(3)}\Delta^{\frac{3}{8}}=\frac{i\sqrt{3}}{2}\sqrt{\frac{2\pi}{\omega_2}}\sum(-1)^{\frac{1}{2}\left[\eta-\left(\frac{\eta}{3}\right)\right]}\cdot r^{\frac{\eta^2}{24}}, \quad \eta\equiv\pm 1\Mod{6},\tag{3}\]
where \(\eta\) is to run through all the (positive and negative) integers that satisfy the condition modulo 6 already given in (3).

For the binomial in parentheses in (1), (3) \Go{en-f-II-281}{p. 281} gives the representation:
\[\begin{gathered} i\Delta^{\frac{3n}{8}}\cdot(z_{n+3\alpha}^{(3n)}+z_{n-3\alpha}^{(3n)})=\\ =\sqrt{\frac{6n\pi}{\omega_2}}\sum_{m=-\infty}^{\infty}(-1)^{m+\alpha}\left\{r^{\frac{((6m+1)n-6\alpha)^2}{24n}}+r^{\frac{((6m-1)n-6\alpha)^2}{24n}}\right\}. \end{gathered}\]
As before, we write \(\xi\) for \((6m\pm 1)n-6\alpha\) for short, so that \(\xi\) is to run through all integers satisfying the conditions
\[\xi\equiv\pm 1\Mod{6}, \quad \xi\equiv-6\alpha\Mod{n}.\tag{4}\]
But then
\[m+\alpha\equiv\frac{\xi\mp n}{2}\equiv\frac{\xi-n\left(\frac{\xi}{3}\right)}{2}, \Mod{2},\]
which is easily put into the form
\[m+\alpha\equiv\frac{1}{2}\left[\xi-\left(\frac{\xi}{3}\right)\right]+\frac{n-1}{2}, \Mod{2}.\]
The last equation thereupon takes the more transparent form:
\[\left(\frac{-1}{n}\right)\cdot\frac{i}{\sqrt{3n}}\Delta^{\frac{3n}{8}}\cdot(z_{n+3\alpha}^{(3n)}+z_{n-3\alpha}^{(3n)})=\sqrt{\frac{2\pi}{\omega_2}}\sum(-1)^{\frac{1}{2}\left[\xi-\left(\frac{\xi}{3}\right)\right]}\cdot r^{\frac{\xi^2}{24n}},\tag{5}\]
where \(\xi\) is subject to the congruences (4).

\NFolio{II}{332}Given the form of (3) and (5), to get quantities of dimension \((-1)\) we multiply the \(\frac{n+1}{2}\) expressions (1) by the factor
\[-\left(\frac{-1}{n}\right)\frac{1}{3\sqrt{n}}(\sqrt[4]{\Delta})^{3\cdot\frac{n+1}{2}}.\]
Let us again call the \(\frac{n+1}{2}\) moduli of dimension \((-1)\) that result \(\mathsf{A}_\alpha\), distinguishing them from the quantities (1) normalized to be moduli of level \(n\), which we may also denote by \(\overline{\mathsf{A}}_\alpha\). Taking account of
\[(-1)^{\frac{1}{2}\left[\left(\frac{\xi}{3}\right)+\left(\frac{\eta}{3}\right)\right]}=-\left(\frac{\xi\eta}{3}\right),\]
we find from (3) and (5):
\[\mathsf{A}_\alpha=\frac{\pi}{\omega_2}\sum_{\xi, \eta}(-1)^{\frac{\xi+\eta}{2}}\left(\frac{\xi\eta}{3}\right)r^{\frac{\xi^2+n\eta^2}{24n}}.\tag{6}\]
Now whenever the pair \(\xi\), \(\eta\) occurs in the sum, so does the pair \(\xi\), \(-\eta\), and the two give exactly the same contribution to the right-hand side of (6). So let us keep just the one of the two pairs for which \(\xi\) is congruent to \(\eta\) modulo 3. Then the Legendre symbol in the sum (6) is simply 1, but we must now multiply the right-hand side of that equation by 2. \emph{Thus we have arrived at the following final representations of the \(\mathsf{A}_\alpha\), and hence indirectly also of the normalized \(\overline{\mathsf{A}}_\alpha\) meant in \((1)\) and \((2)\):}
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi, \eta}(-1)^{\frac{\xi+\eta}{2}}r^{\frac{\xi^2+n\eta^2}{24n}},\tag{7}\]
\emph{where \(\xi\) and \(\eta\), subject to the congruences}
\[\xi\equiv-6\alpha\Mod{n}, \quad \xi\equiv\eta\equiv\pm 1\Mod{6},\tag{8}\]
\emph{are to run through all pairs of integers.}

In (7) we have a very simple example of a kind of series expansion that will recur again and again in what follows. What marks this expansion is \emph{that the numerator of the exponent of \(r\) is an integral binary quadratic form (here the principal form) of negative determinant \(D=-4n\)}\Fn{For the occurrence of specifically \emph{binary} quadratic forms, cf. the remarks already made in the introduction to this chapter (\Go{en-f-II-318}{p. 318}).}. As quadratic combinations of \(\vartheta\) series, these power series \emph{converge absolutely throughout the entire} \NFolio{II}{333}\emph{upper \(\omega\) half-plane}, a point to keep in mind for what follows.

If we want to rearrange a given series (7) \emph{in ascending powers} of \(r\), we write:
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{m}\chi(m)r^{\frac{m}{24n}}.\tag{9}\]
The sum on the right extends over all the integers \(m\) \emph{that admit representations in the form \(\xi^2+n\eta^2\) by integers \(\xi\), \(\eta\) satisfying conditions \((8)\);} these numbers \(m\) are clearly all even and (for any one series) all congruent to one another modulo \(24n\). \emph{The coefficient \(\chi(m)\) of the expansion, however, is an integer uniquely determined by \(m\), which we define by the sum}
\[\chi(m)=\sum(-1)^{\frac{\xi+\eta}{2}}, \quad m=\xi^2+n\eta^2.\tag{10}\]
Thus we have the following arithmetic interpretation of these coefficients of the expansion: \emph{\(\chi(m)\) gives the excess of the number of the specified representations of \(m\) in which \(\xi\) and \(\eta\) are incongruent modulo \(4\) over the number of the other representations}\Fn{Mr. Hurwitz introduced power series expansions of the kind (9) or (7) into the theory of modular functions, initially to represent the integrals of the first kind (which we take up in the next part); cf. the note “\emph{Zur Theorie der Modulargleichungen}” in the Göttinger Nachrichten of 1883. The editor has used these “power series with arithmetic coefficients” here and in what follows, quite generally, to represent integral algebraic modular forms.}.

\SecHead{\SecMark{2-5-3-s4}{§ 4. Analytic representation and range of the Bα⁽p, ⁿ⁾ arising in case I; introduction of the Xα(u, v)}}{§ 4.}{Analytic representation and range of the \(B_\alpha^{(p, n)}\) arising in case I; introduction of the \(\mathsf{X}_\alpha(u, v)\)\Fn{Cf. Hurwitz l. c. § 12.}.}
We now set out to carry through the investigation of the preceding section for the bilinear combinations of \Go{en-2-5-3-s2}{§ 2} in full generality, and we begin again with the case of an \emph{even} number \(p\) of terms. In this case we normalized the \(B_\alpha\) given in (2) \Go{en-f-II-324}{p. 324} to \(\overline{B}_\alpha\) by multiplying by the reciprocal of \(\sqrt[4]{\Delta}\). Let us also recall the congruence (8) \Go{en-f-II-326}{p. 326}, which we may put in the form of an equation with \(s\) an integer:
\[nq^2+1=2ps.\tag{1}\]

Both systems of \(X_\alpha\) that make up the \(B_\alpha\) here are of \NFolio{II}{334}even orders, so for them we have to use formula (3) \Go{en-f-II-287}{p. 287}. Let us introduce abbreviations at once for the numerators in the exponents of \(r\) that occur in \(X_\lambda^{(p)}\) and \(X_{p\alpha+nq\lambda}^{(np)}\). We write, say:
\[m_1p-\lambda=M_1, \quad m_2np-p\alpha-nq\lambda=M_2,\tag{2}\]
where the summation index \(m_1\) refers to the \(X^{(p)}\), and \(m_2\) to the \(X^{(np)}\). If we write, in matching notation,
\[e^{\frac{2\pi iu_1}{\omega_2}}=z_1, \quad e^{\frac{2\pi iu_2}{\omega_2}}=z_2,\tag{3}\]
then simply multiplying out gives the following first expression for the normalized \(\overline{B}_\alpha\):
\[\frac{1}{p\sqrt{n}}\overline{B}_\alpha=\frac{2\pi}{\omega_2}e^{\frac{p\eta_2}{2\omega_2}(u_1^2+nu_2^2)}\sum_{\lambda, m_1, m_2}r^{\frac{M_1^2n+M_2^2}{2np}}z_1^{M_1}z_2^{M_2}.\]
A simple rearrangement puts it into a very elegant form.

To do this, notice that \(M_1\) simply runs through all (positive and negative) integers \(\eta\). For a given \(\eta\), the value of \(\lambda\) (the least nonnegative residue of \(-\eta\) modulo \(p\)), and with it \(m_1\), is uniquely determined. On the other hand, \(M_2\) has the following value:
\[M_2=nq\eta+p(m_2n-\alpha-m_1qn).\]
We now call the trinomial in parentheses \(\xi\) for short. Clearly, for each \(\eta\), \(\xi\) still has simply to run through all integers congruent modulo \(n\) to \(-\alpha\). With these new summation indices \(\xi\), \(\eta\), we have:
\[\begin{aligned} M_1^2n+M_2^2&=(p\xi+nq\eta)^2+n\eta^2,\\ M_1^2n+M_2^2&=2p\left(\frac{p}{2}\xi^2+nq\xi\eta+ns\eta^2\right). \end{aligned}\]
What stands in the last parentheses here \emph{is an integral binary quadratic form \((P, Q, R)\) of determinant \(D=-n\);} by (1) this form is \emph{primitive}, and it has, moreover, an odd middle coefficient. Let us denote this form from now on simply by
\[f(\xi, \eta)=\frac{p}{2}\xi^2+nq\xi\eta+ns\eta^2.\tag{4}\]

For a further simplification we make a linear transformation of \(u_1\), \(u_2\), setting: \NFolio{II}{335}\[u_1=u+\frac{nq}{p}v, \quad u_2=-\frac{v}{p}.\tag{5}\]
Then clearly we have:
\[\frac{p}{2}(u_1^2+nu_2^2)=f(u, v), \quad M_1u_1+M_2u_2=\eta u-\xi v.\]
Substituting these expressions into the preliminary representation of \(\overline{B}_\alpha\) above gives it a form in which there is no longer any trace of the bilinear combination of the \(X_\alpha\). To reflect this, let us introduce the new notation:
\[\overline{B}_\alpha^{(p, n)}(u_1, u_2\,|\,\omega_1, \omega_2)=p\sqrt{n}\cdot\mathsf{X}_\alpha^{(p, n)}(u, v\,|\,\omega_1, \omega_2).\tag{6}\]
\emph{We thus get as the final analytic representation of our systems of quantities with even \(p\):}
\[\mathsf{X}_\alpha(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{\omega_2}f(u, v)}\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}e^{\frac{2\pi i}{\omega_2}(\eta u-\xi v)},\tag{7}\]
\emph{where the sum, subject only to the condition}
\[\xi\equiv-\alpha\Mod{n},\tag{8}\]
\emph{runs over all pairs of integers \(\xi\), \(\eta\).}

In (7) we have arrived at a result directly akin to formula (7) of the preceding section. Here, though, the situation is much more general, since the three integers \(p\), \(q\), \(s\), apart from the requirement that the first be even, need only satisfy condition (1). Indeed, from \emph{every} class of primitive forms
\[(P, Q, R)\text{ with }D=Q^2-4PR=-n\tag{9}\]
we can select a form \(f(\xi, \eta)\) of our type (4). In fact, by well-known theorems of arithmetic\Fn{Cf. Dirichlet-Dedekind, 3rd ed. p. 232.}, there is no difficulty in selecting from a given class a form (9) whose first coefficient is relatively prime to \(n\). Then apply \(S^\nu\) to pass from it to the equivalent form
\[(P', Q', R')=(P, 2\nu P+Q, \nu^2P+\nu Q+R),\tag{10}\]
and choose \(\nu\) so that \(Q'\) is divisible by \(n\), whereupon \(R'\) too is a multiple of \(n\). Then write
\[2P'=p, \quad \frac{Q'}{n}=q, \quad \frac{R'}{n}=s,\]
and we have indeed found a form \(f(\xi, \eta)\) that can be used in (7).

To understand, then, the full range of systems of functions (7) that arise for the present \(n=4h+3\), \NFolio{II}{336}we must look at the relation between two such systems belonging to equivalent forms \(f\) and \(f'\). Here we must first study the equivalence of the two forms \(f\) and \(f'\) separately, for we are not dealing with equivalence without qualification, but (because of the particular shape (4) of our forms) with relative equivalence with respect to a certain congruence group of level \(n\). To avoid a clash with the notation for the lower index \(\alpha\) in (7), we denote the four coefficients of a modular substitution \(V\) by Latin letters, just for the moment, of course. The equivalence of the form \(f'=(\frac{1}{2}p', nq', ns')\) to \(f\) is then expressed by the formulas:
\[\left\{\begin{aligned} \tfrac{1}{2}p' &= \tfrac{1}{2}pa^2+nqac+nsc^2, \\ nq' &= pab+nq(ad+bc)+2nscd, \\ ns' &= \tfrac{1}{2}pb^2+nqbd+nsd^2. \end{aligned}\right. \tag{11}\]
We see at once from these that for the substitution \(V\), \(b\equiv 0\Mod{n}\) is the necessary and sufficient condition for equations (11) to hold. So we have the result: \emph{The relative equivalence of our forms \(f\) is given by the substitutions \(V\) of the congruence group \(\Gamma_{\psi(n)}\) of level \(n\) defined by \(b\equiv 0\Mod{n}\).}

Now choose any particular substitution \(V\) with \(b\equiv 0\Mod{n}\) and, taking \(u\), \(v\) above all to be cogredient with \(\xi\), \(\eta\), set:
\[\left\{\begin{aligned} \xi' &= a\xi+b\eta, \quad \eta'=c\xi+d\eta, \\ u' &= au+bv, \quad v'=cu+dv. \end{aligned}\right. \tag{12}\]
In line with (11) we then write \(f(\xi', \eta')=f'(\xi, \eta)\) and note:
\[\eta'u'-\xi'v'=\eta u-\xi v. \tag{13}\]
Using the summation indices \(\xi'\), \(\eta'\), form, exactly as prescribed by (7) and (8),
\[\mathsf{X}_{a\alpha}(u', v')=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{\omega_2}f(u', v')}\sum_{\xi', \eta'}r^{\frac{f(\xi', \eta')}{n}}e^{\frac{2\pi i}{\omega_2}(\eta'u'-\xi'v')},\tag{14}\]
with the summation condition
\[\xi'\equiv -a\alpha\Mod{n},\tag{15}\]
and let us also denote the system of functions (7) belonging to the quadratic form \(f'\) by \(\mathsf{X}_\alpha'\). Using (12) and (13), we can rewrite formula (14) as: \NFolio{II}{337}\[\mathsf{X}_{a\alpha}(u', v')=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{\omega_2}f'(u, v)}\sum_{\xi, \eta}r^{\frac{f'(\xi, \eta)}{n}}e^{\frac{2\pi i}{\omega_2}(\eta u-\xi v)}, \tag{16}\]
while the congruence (15) is correspondingly transformed into:
\[\xi'=a\xi+b\eta\equiv a\xi\equiv -a\alpha, \quad \xi\equiv -\alpha\Mod{n}. \tag{17}\]
\emph{Comparison with} (7) \emph{and} (8) \emph{thus gives the important result:}
\[\mathsf{X}_\alpha'(u, v)=\mathsf{X}_{a\alpha}(au+bv, cu+dv). \tag{18}\]

The main use we shall make of the \(\mathsf{X}_\alpha(u, v)\) later is this: just as we did above with the \(X_\alpha\) themselves, we shall expand \(\mathsf{X}_\alpha\) in a series in ascending powers of \(u\) and \(v\), and introduce the coefficients of the expansion as modular forms of level \(n\). For a given \(\alpha\), the terms of dimension \(\varkappa\) give \(\varkappa+1\) moduli, as we can see, and it is at once clear that these undergo a linear homogeneous substitution if we transform \(u\) and \(v\) linearly. Thus, apart from a permutation of the lower indices \(\alpha\), passing from the \(\mathsf{X}_\alpha\) to the \(\mathsf{X}_\alpha'\) amounts to a substitution of this sort. For our purposes later on, we shall count this change as irrelevant and hence regard the \(\mathsf{X}_\alpha'\) as differing from the \(\mathsf{X}_\alpha\) only in an inessential way. Further, a simultaneous change of sign of \(\eta\) and \(u\) in (7) likewise gives no essentially new \(\mathsf{X}_\alpha\). This gives us the important result: \emph{The total number of essentially different systems of quantities \(\mathsf{X}_\alpha\) that occur for \(n=4h+3\) is certainly no greater than the number of ambiguous classes of primitive forms \((P, Q, R)\) of determinant \(D=-n\), plus half the number of non-ambiguous classes of this kind.}

We have phrased this theorem indirectly, since we have by no means yet been able to prove here that the systems of quantities \(\mathsf{X}_\alpha\) belonging to different classes of forms really are essentially different. In any event, for even \(p\) the bilinear process of \Go{en-2-5-3-s2}{§ 2} has in fact led us to a finite range of systems \(\mathsf{X}_\alpha\) that is easy to list in full for each value of \(n\). Let us now see whether the situation is similar in the two cases with odd \(p\)!

\SecHead{\SecMark{2-5-3-s5}{§ 5. Analytic representations of the Bα or Xα(u, v) that occur in cases II and III}}{§ 5.}{Analytic representations of the \(B_\alpha\) or \(\mathsf{X}_\alpha(u, v)\) that occur in cases II and III\Fn{Cf. Hurwitz l. c. § 10 and 14.}.}
The analytic part of the investigations just described carries over without difficulty to cases II and III of \Go{en-2-5-3-s2}{§ 2}. Let us \NFolio{II}{338}write the congruence (5) \Go{en-f-II-325}{p. 325} that comes into play here at once in the form:
\[nq^2+1=ps\tag{1}\]
and note at the outset that increasing \(q\) by \(p\) does not change the functions \(B_\alpha\) in any way, as we can check at once from the expression (2) \Go{en-f-II-324}{p. 324} for the \(B_\alpha\) with the help of (I) \Go{en-f-II-264}{p. 264}. We use this freedom to choose \(q\) always congruent to \(n\) modulo 2: \emph{thus \(q\) is odd in case II but even in case III.} We now treat the two cases separately and begin with:
\[\text{II.}\quad p\equiv 1\Mod{2}, \quad n\equiv q\equiv 1\Mod{2}\]

Here formula (3) \Go{en-f-II-277}{p. 277} applies to both \(X^{(p)}\) and \(X^{(np)}\); we use \(m_1\) and \(m_2\) for the respective summation indices and again take \(z_1\) and \(z_2\) in the sense of (3) \Go{en-2-5-3-s4}{§ 4}. The numerators of the exponents of \(r\) in the series for \(X_\lambda^{(p)}\), \(X_{p\alpha+qn\lambda}^{(np)}\) now become:
\[M_1=(2m_1+1)p-2\lambda, \quad M_2=(2m_2+1)pn-2p\alpha-2nq\lambda \tag{2}\]
and an easy calculation gives:
\[\begin{aligned} &\frac{1}{p\sqrt{n}}(\sqrt[4]{\Delta})^{p\cdot\frac{n+1}{2}}B_\alpha= \\ &=\frac{2\pi}{\omega_2}e^{\frac{p\eta_2}{2\omega_2}(u_1^2+nu_2^2)}\sum_{\lambda, m_1, m_2}(-1)^{\alpha+m_1+m_2}r^{\frac{nM_1^2+M_2^2}{8np}}z_1^{\frac{M_1}{2}}z_2^{\frac{M_2}{2}} \end{aligned} \tag{3}\]
where the sum over \(\lambda\) runs through the numbers \(0,\penalty300  1,\penalty300  \cdots,\penalty300  p-1\), while \(m_1\) and \(m_2\) run independently through all the integers.

We now proceed exactly as before, noting first that \(M_1\) clearly runs through just the set of all \emph{odd} integers \(\eta\). With \(\eta\) given, \(\lambda\) and \(m_1\) are again uniquely determined, while we have:
\[M_2=nq\eta+2p\left(m_2n-m_1nq+n\frac{1-q}{2}-\alpha\right)\]
With \(\eta\) held fixed, the integer in parentheses, which we again call \(\xi\), still has to take all the integer values satisfying \(\xi\equiv -\alpha\Mod{n}\). To sum up once more, we will therefore put in (3):
\[M_1=\eta, \quad M_2=nq\eta+2p\xi \tag{4}\]
with the following conditions on \(\eta\), \(\xi\):
\[\eta\equiv 1\Mod{2}, \quad \xi\equiv -\alpha\Mod{n}. \tag{5}\]

\NFolio{II}{339}The first step in recasting formula (3) on this basis is to use (1) to write:
\[nM_1^2+M_2^2=2p\cdot f(\xi, \eta)\tag{6}\]
where \(f(\xi, \eta)\) is shorthand for the binary quadratic form:
\[f(\xi, \eta)=2p\xi^2+2nq\xi\eta+\frac{ns}{2}\eta^2. \tag{7}\]

On the other hand, we again make a linear transformation of \(u_1\), \(u_2\), namely:
\[u_1=u+\frac{nq}{2p}v, \quad u_2=-\frac{v}{2p} \tag{8}\]
and then find:
\[M_1u_1+M_2u_2=\eta u-\xi v. \tag{9}\]

Finally, here we must also take account of the sign of each term of the sum (3). To this end we readily infer from (2), using the conditions of case II:
\[pM_1+npM_2\equiv 2(\alpha+m_1+m_2)+2, \Mod{4}\]
whereas from (4) we calculate:
\[pM_1+npM_2\equiv p\eta+pq\eta+2n\xi\equiv 2\xi+q+1, \Mod{4}.\]
Combining these two congruences therefore gives:
\[\alpha+m_1+m_2\equiv\xi+\frac{q-1}{2}, \Mod{2}. \tag{10}\]

To normalize the \(B_\alpha\) again as functions of dimension \(-1\) in \(u\), \(v\), \(\omega_1\), \(\omega_2\), we now write:
\[\left(\frac{-1}{q}\right)\frac{1}{p\sqrt{n}}B_\alpha\cdot(\sqrt[4]{\Delta})^{p\cdot\frac{n+1}{2}}=\mathsf{X}_\alpha(u, v\,|\,\omega_1, \omega_2). \tag{11}\]
Putting together the steps prepared in (6), (9), and (10), \emph{we find that the final analytic representation of the \(\mathsf{X}_\alpha\), and thus indirectly of the \(B_\alpha\), in case} II \emph{is the following:}
\[\mathsf{X}_\alpha(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u, v)}\sum_{\xi, \eta}(-1)^\xi r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)} \tag{12}\]
\emph{with congruences} (5) \emph{as the summation conditions.} The form of this formula clearly matches that of formula (7) in the preceding section exactly.

Finally, we deal with case:
\[\text{III.}\quad p\equiv 1\Mod{2}, \quad n\equiv q\equiv 0\Mod{2}\]
Here formulas (3) \Go{en-f-II-277}{p. 277} and (3) \Go{en-f-II-287}{p. 287} are to be used side by side. We set: \NFolio{II}{340}\[M_1=(2m_1+1)p-2\lambda, \quad M_2=m_2np-p\alpha-nq\lambda \tag{13}\]
and then get, in the usual way, the starting formula:
\[\begin{aligned} &\frac{i}{p\sqrt{n}}B_\alpha\cdot(\sqrt[4]{\Delta})^{\frac{p-1}{2}}= \\ &=\frac{2\pi}{\omega_2}e^{\frac{p\eta_2}{2\omega_2}(u_1^2+nu_2^2)}\sum_{\lambda, m_1, m_2}(-1)^{\lambda+m_1}r^{\frac{nM_1^2+4M_2^2}{8np}}z_1^{\frac{M_1}{2}}z_2^{M_2}. \end{aligned} \tag{14}\]
Now write:
\[M_1=\eta, \quad 2M_2=nq\eta+2p\xi\tag{15}\]
and it is easy to show, as before, that we get exactly all the terms of the series (14) if we take for \(\xi\), \(\eta\) all the integer pairs satisfying conditions (5). From the two expressions (13) and (15) for \(M_1\) it is also easy to infer:
\[\lambda+m_1\equiv\frac{\eta-1}{2}+\frac{p-1}{2}, \Mod{2}\]
while equations (7) and (8) remain unchanged as the definitions of the form \(f\) and the variables \(u\), \(v\) in the present case. If we finally also set:
\[\left(\frac{-1}{p}\right)\frac{i}{p\sqrt{n}}B_\alpha\cdot(\sqrt[4]{\Delta})^{\frac{p-1}{2}}=\mathsf{X}_\alpha(u, v\,|\,\omega_1, \omega_2)\tag{16}\]
then this is the result of our calculation: \emph{In case} III \emph{the final representation of the \(\mathsf{X}_\alpha\), and thus of the \(B_\alpha\) as well, is given by:}
\[\mathsf{X}_\alpha(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}\cdot f(u, v)}\sum_{\xi, \eta}(-1)^{\frac{\eta-1}{2}}r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)} \tag{17}\]
\emph{where conditions} (5) \emph{specify all the integer pairs \(\xi\), \(\eta\) over which we sum.}

Now that the analytic investigation is finished, we follow it, again as in \Go{en-2-5-3-s4}{§ 4}, with arithmetical considerations aimed at delimiting the full range of systems of functions of our kind that occur for each \(n\). The investigation is a little more involved here, since in cases II and III we meet essentially the same arithmetical complications we met earlier in passing from the transformation of level one to that of higher levels. We must therefore proceed step by step, taking up first the quadratic forms \(f(\xi, \eta)\) that occur in cases II and III and their relative equivalence.

\NFolio{II}{341}\SecHead{\SecMark{2-5-3-s6}{§ 6. Study of the quadratic forms f(ξ, η) that occur in cases II and III and of their relative equivalence}}{§ 6.}{Study of the quadratic forms \(f(\xi, \eta)\) that occur in cases II and III and of their relative equivalence.}
In both cases II and III we started from the equation:
\[nq^2+1=ps\tag{1}\]
so that the binary quadratic form:
\[f(\xi, \eta)=2p\xi^2+2nq\xi\eta+\frac{ns}{2}\eta^2\tag{2}\]
is, first of all, always \emph{integral}; for in II, where \(n\) is odd, we chose \(q\) odd too, so that \(s\) is divisible by 2. The middle coefficient of \(f\) is now even; we could therefore use the theory of quadratic forms \((a, b, c)\) in Gauss’s notation, in which \(f\) would have determinant \(D=-n\). For the sake of uniformity, however, it is better to keep to the forms \((P, Q, R)\), \emph{so that the form \(f(\xi, \eta)\) is one of determinant \(D=-4n\).}

Since \(p\) is odd and, by (1), relatively prime to \(n\) and \(q\), form (2) is either primitive or has divisor 2, according as \(ns\) is twice an odd number or is divisible by 4. In case II, \(s\) is congruent to \((n+1)\) modulo 4; so in particular: \emph{For odd \(n\), the form \(f(\xi, \eta)\) is primitive or has divisor \(2\), according as \(n\) is congruent modulo \(4\) to \(1\) or \(3\).} Since, further, \(s\) is odd in III, \emph{for even \(n\) form} (2) \emph{is primitive or has divisor \(2\), according as \(n\) is congruent modulo \(4\) to \(2\) or \(0\).} Of course, dividing the forms of divisor 2 by 2 always gives primitive forms of determinant \(D=-n\).

Let us turn next to the relative equivalence of forms (2) and pass, say, by applying the substitution:
\[(V)\quad \xi'=a\xi+b\eta, \quad \eta'=c\xi+d\eta\tag{3}\]
to the equivalent form \(f'\) with numbers \(p'\), \(q'\), \(s'\) and otherwise of the form (2). Written out in full, we then have:
\[\left\{\begin{aligned} 2p' &= 2pa^2+2nqac+\frac{ns}{2}c^2, \\ nq' &= 2pab+nq(ad+bc)+\frac{ns}{2}cd, \\ \frac{ns'}{2} &= 2pb^2+2nqbd+\frac{ns}{2}d^2 \end{aligned}\right. \tag{4}\]
and, just as in case I of \Go{en-2-5-3-s4}{§ 4} (\Go{en-f-II-336}{p. 336}), we now have to find the conditions that the substitution \NFolio{II}{342}\(V\) must satisfy for these three equations to hold. For this we must return to our distinction between cases and take first:
\[\text{II.}\quad p\equiv 1\Mod{2}, \quad n\equiv q\equiv 1\Mod{2}\]

Since \(p'\) is to be relatively prime to \(n\), the same must hold for \(a\), so the second equation (4) requires that \(b\equiv 0\Mod{n}\). But in general this is not yet enough. In fact, given the evident congruence \(s\equiv p(n+1)\Mod{8}\), the condition necessary and sufficient for \(p'\) to be odd is:
\[2a^2+2ac+\frac{n+1}{2}c^2\equiv 2, \Mod{4}.\tag{5}\]
If \(n=8h+3\), then (5) holds for the first and third coefficients \(a\), \(c\) of every substitution \(V\); but if \(n=4h+1\) or \(8h+7\), then \(c\), as we readily see, must be even. This also ensures that the second and third equations (4) are satisfied as required. Now \(c\equiv 0\Mod{2}\) characterizes a familiar congruence group \(\Gamma_3\) of level two, which has a subgroup \(\Gamma_{3\psi(n)}\) in common with the \(\Gamma_{\psi(n)}\) determined by \(b\equiv 0\Mod{n}\). We thus have the result: \emph{For \(n=8h+3\), the substitutions \(V\) that establish the relative equivalence of \(f\) and \(f'\) form the group \(\Gamma_{\psi(n)}\) of level \(n\) defined by \(b\equiv 0\Mod{n}\); for \(n=4h+1\) or \(n=8h+7\), on the other hand, these substitutions \(V\) form the group \(\Gamma_{3\psi(n)}\) of level \(2n\) specified by \(b\equiv 0\Mod{n}\), \(c\equiv 0\Mod{2}\).}

The next case is a little more involved:
\[\text{III.}\quad p\equiv 1\Mod{2}, \quad n\equiv q\equiv 0\Mod{2}\]
Here let \(v\) denote those substitutions \(V\) with \emph{even} \(c\), and let us first find the subgroup formed by the \(v\). We can say at once that this subgroup is completely defined by:
\[2b\equiv 0\Mod{n}, \quad c\equiv\frac{4b}{n}\Mod{4}.\tag{6}\]
Indeed, by these last two congruences \(c\) is even and \(2b\) is a multiple of \(n\), so \(a\), as the first coefficient of the modular substitution \(V\), is relatively prime to \(n\). For this very reason it follows from the first equation (4) that \(p'\), as well as \(p\), is relatively prime to \(n\). Moreover, the second congruence (6) also makes \(q'\) even, so our congruences are certainly sufficient. Conversely, it is also easy to show that congruences (6) are necessary for the \(v\) we are looking for. --- Now (6) defines, generally \NFolio{II}{343}speaking, a congruence group of level \(2n\), and the substitutions \(v\) reduce modulo \(2n\) to the types:
\[v\equiv\begin{pmatrix} a, & e\cdot\frac{n}{2} \\ 2e+4f, & a^{-1}+a^{-1}ne^2 \end{pmatrix}\Mod{2n} \tag{7}\]
Here \(a\) is to run through a system of incongruent numbers relatively prime to \(2n\), \(e\) through a complete system of residues modulo 4, and \(f\) through a complete system modulo \(\frac{n}{2}\). The total number of (homogeneous) substitutions \(v\) distinct modulo \(2n\) is therefore \(2n\varphi(2n)\), so the index of the subgroup of the \(v\) is:
\[2n\varphi(2n)\psi(2n) : 2n\varphi(2n)=\psi(2n)=2\psi(n).\]
\emph{The subgroup of the substitutions} (3) \emph{now in question with \(c\equiv 0\Mod{2}\) is accordingly a \(\Gamma_{2\psi(n)}\).}

If there are any further substitutions \(V\) that satisfy our conditions, let us first pick out those among them with \emph{even \(d\)}, and hence with odd \(b\), \(c\); we call these substitutions \(v_1\). Since \(b\), and likewise \(p\), \(s\), and \(s'\), are odd, the third equation (4), reduced modulo 4, gives \(\frac{n}{2}\equiv 2p\). \emph{Substitutions \(v_1\) can therefore occur only if \(n\) is of the form \(n=8h+4\).} We then infer the following necessary and sufficient conditions for \(v_1\):
\[a\equiv 0\Mod{2}, \quad a+d\equiv 0\Mod{4}, \quad b\equiv 0\Mod{\frac{n}{4}} \tag{8}\]
as is easy to check in detail. The substitutions \(v_1\) thus have the form:
\[v_1\equiv\begin{pmatrix} 2e, & f\cdot\frac{n}{4} \\ c, & 4g-2e \end{pmatrix}\Mod{n} \tag{9}\]
which also makes it clear that substitutions of this kind do in fact occur for \(n=8h+4\). We need not count the \(v_1\) at all; for in the present case \(n=8h+4\) we clearly have \(v_1\equiv T\), \(v\equiv 1\Mod{2}\), so composing any two substitutions \(v_1\) gives a \(v\), and composing any \(v_1\) with a \(v\) gives another substitution \(v_1\). This means: \emph{The \(v_1\) and \(v\) together form a subgroup \(\Gamma_{\psi(n)}\), in which the group \(\Gamma_{2\psi(n)}\) of the substitutions \(v\) is a normal subgroup of index \(2\).}

Finally, there might still be substitutions \(V\) for which \emph{both \(c\) and \(d\) are odd}; we will call these substitutions \(v_2\). Multiply the second \NFolio{II}{344}equation (4) by 2 and divide it by \(n\), and it is clear that \((4ab : n)\) is an odd number. Since one of the numbers \(a\), \(b\) must be even in the present case, \emph{substitutions \(v_2\) can occur only for \(n\) divisible by \(8\).} If we assume this condition is met, however, the first equation (4) gives the condition \(a\equiv 1\Mod{2}\), and by carrying the argument a little further we easily find the necessary and sufficient conditions for \(v_2\):
\[a\equiv 1\Mod{2}, \quad 2b\equiv\frac{n}{2}\Mod{n}, \quad c\equiv b-\frac{4b}{n}\Mod{4}. \tag{10}\]
We will not write out the full form of \(v_2\), but note that we now have:
\[v_2\equiv\begin{pmatrix} 1, & 0 \\ 1, & 1 \end{pmatrix}, \quad v\equiv\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \Mod{2}.\tag{11}\]
By the familiar theorems on congruence groups of level two, the result we find here for the \(v_2\), \(v\) thus agrees exactly with the theorem of the preceding case. We will not state it separately, then, but give the following theorem to sum up:

\emph{The substitutions \(V\) that establish the relative equivalence of the forms \(f(\xi, \eta)\) in case} III \emph{of even \(n\) form the group \(\Gamma_{2\psi(n)}\) defined by} (6) \emph{if \(n\) is twice an odd number; they form the group \(\Gamma_{\psi(n)}\) consisting of the \(v\) defined by} (6) \emph{and the \(v_1\) defined by} (8) \emph{if \(n\) is divisible by \(4\) but not by \(8\); finally, they form the group \(\Gamma_{\psi(n)}\) consisting of the \(v\) defined by} (6) \emph{together with the \(v_2\) defined by} (10) \emph{if \(n\) is divisible by \(8\). In the last two cases, the substitutions \(v\) contained in \(\Gamma_{\psi(n)}\) form a \(\Gamma_{2\psi(n)}\) that is a normal subgroup of index \(2\) in its \(\Gamma_{\psi(n)}\).}~---

Finally, all that remains to be shown in this arithmetical interlude is \emph{that in every class of forms covered by the theorems at the beginning of the section, forms \(f(\xi, \eta)\) of the form} (2) \emph{can also be found.} This investigation, too, is a little more involved than the corresponding one in \Go{en-2-5-3-s4}{§ 4}, since in the groups just determined the numerical modulus 2 or 4 always enters separately alongside the numerical modulus \(n\). We can always get where we want, though, with the help of the theorem we also used in case I: from a primitive class we can always choose a form whose first coefficient is relatively prime to \(2n\).

First, the cases \(n\equiv 0, 3\Mod{4}\) are easily settled, since the classes of forms in question have divisor 2 and, when divided by \NFolio{II}{345}2, give primitive forms of determinant \(-n\). From each class of such forms, first choose a particular form whose first coefficient \(P=p\) is relatively prime to \(2n\). The second coefficient \(Q\) is then clearly congruent to \(n\) modulo 2; so if we apply \(S^\nu\), we can choose \(\nu\) so that:
\[Q'=2\nu p+Q\equiv 0\Mod{2n}\text{ or }\Mod{n}\]
holds according as \(n\) is even or odd. If we then write \(Q'=nq\), we have \(q\equiv n\Mod{2}\). Now the form \((p, nq, R)\) we have just reached has determinant \(-n\), so that:
\[n^2q^2-4pR=-n\]
and hence \(n\) divides \(4R\). If we call the quotient of \(4R\) by \(n\) the number \(s\), we have indeed reached a form \(\left(p, nq, \frac{ns}{4}\right)\) that gives (2) when multiplied by 2.

If \(n\equiv 1\Mod{4}\), we are dealing with the primitive classes of determinant \(-4n\). From each such class we first take a form \((P, Q, R)\) whose third coefficient \(R\) is relatively prime to \(2n\). We can then find an equivalent form with the same \(R\) whose middle coefficient \(Q'=Q+2\nu R\) can clearly be made relatively prime to \(n\) by a suitable choice of \(\nu\). The number \(Q'\) will be even; but if it is divisible by 4, we increase the value of \(\nu\) just chosen by \(n\), and \(Q'\) becomes twice an odd number relatively prime to \(n\). By the equation:
\[Q'^2-4P'R=-4n\tag{12}\]
the coefficient \(P'\), like \(Q'\), is relatively prime to \(n\); but if we reduce this equation modulo 16, we get:
\[\begin{gathered} 4-4P'R\equiv -4\Mod{16}, \\ P'R\equiv 2\equiv P'\Mod{4} \end{gathered}\]
so that \(P'\) is twice an odd number \(p\) relatively prime to \(n\). Now pass from \((2p, Q', R)\) to the form:
\[(2p, 4\nu p+Q', R')\]
and a suitable choice of \(\nu\) will at once give a form of the shape (2).

This leaves only the case \(n=4h+2\) with the primitive classes of determinant \(-4n\). Proceeding just as before, we first choose from each class a form with \(R\) relatively prime to \(2n\). There is then an equivalent form with the same \(R\) and \(Q'=Q+2\nu R\), and we can easily choose \NFolio{II}{346}\(\nu\) so that \(Q'\) is relatively prime to \(\frac{n}{2}\) but divisible by 4. If we reduce equation (12), which holds here again, modulo 16, we find that \(P'\) is twice an odd number \(p\) relatively prime to \(\frac{n}{2}\). From here we can finish at once in the usual way.~---

\SecHead{\SecMark{2-5-3-s7}{§ 7. On the variety of the systems of functions Xα(u, v) that occur in case II}}{§. 7.}{On the variety of the systems of functions \(\mathsf{X}_\alpha(u, v)\) that occur in case II.}
We will now use the theorems of the preceding section to characterize the full variety of systems of functions \(\mathsf{X}_\alpha\) for each \(n\) in cases II and III, much as we did above for case I. We proceed exactly as in \Go{en-2-5-3-s4}{§ 4} for case I: we use a substitution \(V\) of the kind now under consideration (keeping our earlier notation for it) to transform both the summation indices and the variables \(u\), \(v\) in an initial system of \(\mathsf{X}_\alpha\) at once. If we transform \(\xi\), \(\eta\) in the summation conditions as well, the value of \(\mathsf{X}_\alpha\) again remains unchanged. We then see whether or not the new form of \(\mathsf{X}_\alpha\) leads us straight to the \(\mathsf{X}_\alpha'\) of the transformed form \(f'(\xi, \eta)=f(\xi', \eta')\).

To begin with case II, the substitutions \(V\) in general formed the group \(\Gamma_{3\psi}\) defined by \(b\equiv 0\Mod{n}\), \(c\equiv 0\Mod{2}\). Only in the case \(n=8h+3\) did \(\Gamma_{3\psi}\) account for just one third of all the \(V\), since the \(V\) are then subject to no restrictions modulo 2. Now the group \(\Gamma_3\) of level two with \(c\equiv 0\Mod{2}\) has a polygon \(F_3\), shown in \Go{en-fig-1-071}{Fig. 71}, I, \Go{en-f-I-289}{p. 289}; a corresponding system of representatives consists of the substitutions:
\[v_0\equiv 1, \quad v_1\equiv\begin{pmatrix} 0, & 1 \\ 1, & 0 \end{pmatrix}, \quad v_2\equiv\begin{pmatrix} 0, & 1 \\ 1, & 1 \end{pmatrix}\Mod{2}.\]
If \(n=8h+3\), we therefore have to apply, besides the substitutions \(V\) of \(\Gamma_{3\psi}\), two further classes of substitutions \(V_1\), \(V_2\) defined by the conditions:
\[\left\{\begin{aligned} &(V_1)\quad b\equiv 0\Mod{n}, \quad c\equiv 1, \quad d\equiv 0\Mod{2}, \\ &(V_2)\quad b\equiv 0\Mod{n}, \quad c\equiv 1, \quad d\equiv 1\Mod{2}. \end{aligned}\right. \tag{1}\]

Now write, just as in (14) \Go{en-f-II-336}{p. 336}:
\[\begin{gathered} \mathsf{X}_{a\alpha}(u', v')=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u', v')}\sum_{\xi', \eta'}(-1)^{\xi'}r^{\frac{f(\xi', \eta')}{4n}}e^{\frac{\pi i}{\omega_2}(\eta'u'-\xi'v')}, \\ \xi'\equiv -a\alpha\Mod{n}, \quad \eta'\equiv 1\Mod{2}. \end{gathered}\]
\NFolio{II}{347}If we return to the original \(\xi\), \(\eta\) and remember that \(b\) is divisible by \(n\), so that \(a\) is relatively prime to \(n\), we get:
\[\mathsf{X}_{a\alpha}(u', v')=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f'(u, v)}\sum(-1)^{a\xi+b\eta}r^{\frac{f'(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}, \tag{2}\]
\[\xi\equiv -\alpha\Mod{n}, \quad c\xi+d\eta\equiv 1\Mod{2}. \tag{3}\]

Suppose first that \(V\) is a substitution of \(\Gamma_{3\psi}\). We then have:
\[c\xi+d\eta\equiv d\eta\equiv\eta\equiv 1, \quad a\xi+b\eta\equiv\xi+b\Mod{2}\]
and comparison with (12) and (5) of \Go{en-2-5-3-s5}{§ 5} gives us directly:
\[\mathsf{X}_\alpha'(u, v)=(-1)^b\mathsf{X}_{a\alpha}(au+bv, cu+dv),\]
\emph{so that the systems of \(\mathsf{X}_\alpha\) belonging to the two forms \(f\), \(f'\) again differ only inessentially}\Fn{Cf. the corresponding argument on \Go{en-f-II-337}{p. 337}.}.

We now have only the second step left: to discuss the substitutions \(V_1\), \(V_2\) of \(\Gamma_{\psi(n)}\) that come into play when \(n=8h+3\). But if we apply one of these substitutions, the right-hand side of (2), with its corresponding summation conditions, does \emph{not} have the form of the \(\mathsf{X}_\alpha\), so the \(\mathsf{X}_\alpha\) for the form \(f'\) do not now reduce to those for the form \(f\). Instead we will define, for the form \(f\), the additional functions \(\mathsf{X}_\alpha^{(1)}\) (in accordance with conditions (1) for the substitution \(V_1\)) by:
\[\left\{\begin{gathered} \mathsf{X}_\alpha^{(1)}(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u, v)}\sum_{\xi, \eta}(-1)^\eta r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}, \\ \xi\equiv -\alpha\Mod{n}, \quad \xi\equiv 1\Mod{2}\end{gathered}\right. \tag{5}\]
and, on the other hand, the functions \(\mathsf{X}_\alpha^{(2)}\) (in accordance with conditions (1) for the substitution \(V_2\)) by:
\[\left\{\begin{gathered} \mathsf{X}_\alpha^{(2)}(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u, v)}\sum_{\xi, \eta}(-1)^\xi r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}, \\ \xi\equiv -\alpha\Mod{n}, \quad \xi+\eta\equiv 1\Mod{2}. \end{gathered}\right. \tag{6}\]
A very simple argument then leads, for \(V_1\), to the formula:
\[\mathsf{X}_{a\alpha}(u', v')=(-1)^a\mathsf{X}_\alpha'^{(1)}(u, v)\tag{7}\]
and, for \(V_2\), to:
\[\mathsf{X}_{a\alpha}(u', v')=(-1)^b\mathsf{X}_\alpha'^{(2)}(u, v). \tag{8}\]

The two series defined by (5) and (6) of course represent no new systems of functions at all. Rather, \NFolio{II}{348}as (7) and (8) above show, they are functions \(\mathsf{X}_\alpha\) formed for certain forms equivalent to \(f\), and so, of course, as functions of \(\omega_1\), \(\omega_2\) they share the group-theoretic behavior of the \(\mathsf{X}_\alpha\). But to get all the essentially distinct systems of \(\mathsf{X}_\alpha\) in the case \(n=8h+3\), it is no longer enough to take a \emph{single} form from each class and form its \(\mathsf{X}_\alpha\): \emph{instead, we must either form the \(\mathsf{X}_\alpha\) for three forms \(f\), \(f'\), \(f''\) that are to be equivalent with respect to \(\Gamma_{\psi(n)}\) but not already with respect to \(\Gamma_{3\psi(n)}\), or take the one form \(f\) and form, besides the \(\mathsf{X}_\alpha\), the two systems of functions \(\mathsf{X}_\alpha^{(1)}\), \(\mathsf{X}_\alpha^{(2)}\), with} (5) \emph{and} (6) \emph{as their definitions.}

The only exception here is the case \(n=3\), and it is easy to see why. For there is only one class of forms \(2^{-1}f(\xi, \eta)\) of determinant \(D=-3\), and the corresponding representing points in the upper \(\omega\) half-plane are the vertices equivalent to \(\omega=\varrho\) (cf. I, \Go{en-f-I-250}{p. 250}). Now three substitutions \(V_1\), \(V_1^2\), \(V_1^3=1\) transform \(f(\xi, \eta)\) into itself; reduced modulo 2, they give:
\[V_1\equiv\begin{pmatrix} 1, & 1 \\ 1, & 0 \end{pmatrix}, \quad V_1^2\equiv\begin{pmatrix} 0, & 1 \\ 1, & 1 \end{pmatrix}, \quad V_1^3\equiv 1\]
(cf. I, \Go{en-f-I-281}{p. 281}). Of these three substitutions only \emph{one}, namely \(V_1^3=1\), belongs to \(\Gamma_{3\psi}\), so adjoining \(V_1\) and \(V_1^2\) to \(\Gamma_{3\psi}\) gives \(\Gamma_\psi\). \emph{The three quadratic forms \(f\), \(f'\), \(f''\) of the result stated in the preceding paragraph, and thus also the three corresponding systems of \(\mathsf{X}_\alpha\), therefore turn out to be identical for \(n=3\).}

In the analytic expression for any one of the \(\mathsf{X}_\alpha\) now in question, we always take the pair \(\xi\), \(-\eta\) alongside \(\xi\), \(\eta\), so the \emph{improper} equivalence of the forms \(f\) is settled at once. For if we set:
\[f'=\left(2p, -2nq, \frac{ns}{2}\right)\]
and again call the corresponding quantity (12) \Go{en-f-II-339}{p. 339} \(\mathsf{X}_\alpha'\), then clearly:
\[\mathsf{X}_\alpha'(u, v)=\mathsf{X}_\alpha(-u, v). \tag{9}\]

Putting all this together, we arrive at the following conclusion, which again has to be stated indirectly: \emph{The number of essentially distinct systems of \(\mathsf{X}_\alpha\) for odd \(n\) and \(p\) is no greater than the number of ambiguous classes plus half the number of non-ambiguous classes, counted among the primitive classes of forms of determinant \(D=-4n\) or \(D=-n\), according as \(n=4h+1\) or \(4h+3\); only in the case \(n=8h+3\) with \(h>0\) must this number be tripled to give the upper bound on the number of distinct systems of \(\mathsf{X}_\alpha\).}

\NFolio{II}{349}\SecHead{\SecMark{2-5-3-s8}{§ 8. On the variety of the systems of functions Xα(u, v) that occur in case III}}{§ 8.}{On the variety of the systems of functions \(\mathsf{X}_\alpha(u, v)\) that occur in case III.}
In just the same way we finally deal with the one remaining case, that of the systems of \(\mathsf{X}_\alpha\) belonging to \emph{even} numbers \(n\). We again form the \(\mathsf{X}_\alpha\) belonging to the form \(f(\xi, \eta)\) and, on the other hand, the \(\mathsf{X}_\alpha'\) belonging to the form \(f'\) equivalent to \(f\). By a calculation like those in the earlier cases, which we need hardly go through in detail, we get from (17) \Go{en-f-II-340}{p. 340}:
\[\mathsf{X}_\alpha(u', v')=\frac{2\pi}{\omega_2}\cdot e^{\frac{\eta_2}{4\omega_2}f'(u, v)}\sum_{\xi, \eta}(-1)^{\frac{c\xi+d\eta-1}{2}}r^{\frac{f'(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}\tag{1}\]
with the summation conditions:
\[a\xi+b\eta\equiv -\alpha\Mod{n}, \quad c\xi+d\eta\equiv 1\Mod{2}. \tag{2}\]

Suppose first that the substitution \(V\) belongs to the group \(\Gamma_{2\psi}\) determined in \Go{en-2-5-3-s6}{§ 6}. Then, to begin with, \(c\) is even, and using (6) \Go{en-f-II-342}{p. 342} we readily find the congruences:
\[\begin{aligned} c\xi+d\eta\equiv\eta &\equiv 1\Mod{2}, \\ \xi &\equiv -d\alpha-b\Mod{n} \end{aligned}\]
and then the further congruences:
\[\begin{gathered} 2\xi\equiv 2d\alpha+2b\equiv 2(\alpha+b)\Mod{4}, \\ \left.\begin{aligned} c\xi+d\eta-1 &\equiv\frac{c}{2}\cdot 2\xi+(d-1)+\eta-1 \\ c\xi+d\eta-1 &\equiv c(\alpha+b)+(d-1)+\eta-1 \end{aligned}\right\}\Mod{4}. \end{gathered}\]
\emph{When \(V\) belongs to \(\Gamma_{2\psi}\), then, we simply have the relation:}
\[\mathsf{X}_\alpha(u', v')=(-1)^{\frac{c}{2}(b+\alpha)+\frac{d-1}{2}}\mathsf{X}_{d\alpha+b}'(u, v). \tag{3}\]

If \(n\) is \emph{four times an odd number}, \(\Gamma_{2\psi}\) contains only half of all the substitutions \(V\), and here we have still to examine the \(V\) defined by condition (8) \Go{en-f-II-343}{p. 343}. The second congruence (2) now gives:
\[\xi\equiv 1\Mod{2}\]
while the first congruence (2), since \(a\) is now relatively prime only to \(\frac{n}{4}\), must be split into the two congruences:
\[\xi\equiv -d\alpha\Mod{\frac{n}{4}}, \quad \eta\equiv c(a+\alpha)\Mod{4}.\]
From these we find at once: \NFolio{II}{350}\[\left.\begin{aligned} c\xi+d\eta-1 &\equiv\xi(c-1)+(\xi-1)+dc(a+\alpha) \\ c\xi+d\eta-1 &\equiv(c-1)+(\xi-1)+cd\alpha \end{aligned}\right\}\Mod{4}.\]
This leaves us no choice but to introduce the following new series expansion:
\[\left\{\begin{aligned} &\mathsf{X}_\alpha^{(1)}(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u, v)}\sum_{\xi, \eta}(-1)^{\frac{\xi-1}{2}}r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)}, \\ &\xi\equiv -\alpha\Mod{\frac{n}{4}}, \quad \xi\equiv 1\Mod{2}, \quad \eta\equiv\alpha\Mod{4}. \end{aligned}\right. \tag{4}\]
The preceding calculations then give:
\[\mathsf{X}_\alpha(u', v')=(-1)^{\frac{c-1}{2}+\alpha\cdot\frac{d}{2}}\mathsf{X}_\beta'^{(1)}(u, v) \tag{5}\]
where the index \(\beta\), taken modulo \(n\), is determined by the congruences:
\[\beta\equiv d\alpha\Mod{\frac{n}{4}}, \quad \beta\equiv c(a+\alpha)\Mod{4}. \tag{6}\]
Let us keep this result in mind, then: \emph{To get all the distinct systems of \(\mathsf{X}_\alpha\) for \(n=8h+4\), either take from each class two forms \(f\), \(f'\) equivalent with respect to \(\Gamma_{\psi(n)}\) but not already equivalent with respect to \(\Gamma_{2\psi(n)}\), and form the two corresponding systems of \(\mathsf{X}_\alpha\), or take a single form, say \(f\), and form the functions \(\mathsf{X}_\alpha^{(1)}\) as well as the \(\mathsf{X}_\alpha\).}

Finally, for all \emph{\(n\) divisible by \(8\)}, \(\Gamma_{2\psi}\) again contains only half of all the substitutions \(V\), and we have still to examine the action of the \(V\) defined by (10) \Go{en-f-II-344}{p. 344}. Here, of the four numbers \(a\), \(b\), \(c\), \(d\), only the second is even, so conditions (2) now give:
\[\xi\equiv\alpha, \quad \eta\equiv 1-\alpha\Mod{2}.\]
Let us first write the second congruence (10) \Go{en-f-II-344}{p. 344} more explicitly in the form:
\[b\equiv\varepsilon\frac{n}{4}\Mod{n}\]
where \(\varepsilon\) is thus either \(+1\) or \(-1\). The first condition (2) now gives:
\[a\xi+\varepsilon\frac{n}{4}\eta\equiv -\alpha\Mod{n}\]
while, on the other hand, it is easy to check the following congruences modulo 4:
\[\begin{aligned} c\xi+d\eta-1 &\equiv ac(b\eta-\alpha)+(d-1)\eta+\eta-1 \\ &\equiv -ac\alpha+abc(1-\alpha)+(d-1)(1-\alpha)+\eta-1 \\ &\equiv -\alpha(ac+1)+(2d-a-1)(1-\alpha)+(\eta-1+\alpha). \end{aligned}\]
\NFolio{II}{351}Let us now introduce the following new series expansion for the present case:
\[\left\{\begin{gathered} \mathsf{X}_\alpha^{(\varepsilon)}(u, v)=\frac{2\pi}{\omega_2}e^{\frac{\eta_2}{4\omega_2}f(u, v)}\sum_{\xi, \eta}(-1)^{\frac{\eta-1+\alpha}{2}}r^{\frac{f(\xi, \eta)}{4n}}e^{\frac{\pi i}{\omega_2}(\eta u-\xi v)} \\ \xi+\varepsilon\cdot\frac{n}{4}\eta\equiv -\alpha\Mod{n}, \quad \eta\equiv 1-\alpha\Mod{2}. \end{gathered}\right. \tag{7}\]
It might seem that this introduces two different systems of quantities, corresponding to the two values \(\varepsilon=+1\) and \(\varepsilon=-1\). But that is not so at all; for we can check at once that:
\[\mathsf{X}_\alpha^{(-1)}(u, v)=\mathsf{X}_\beta^{(+1)}(u, v), \quad \beta\equiv(\alpha-1)\frac{n}{2}+\alpha\Mod{n}. \tag{8}\]
Starting from (1) and (2) and using the congruences just worked out, we now get:
\[\mathsf{X}_\alpha(u', v')=(-1)^{\alpha\frac{ac+1}{2}+\left(d-\frac{a+1}{2}\right)(1-\alpha)}\mathsf{X}_\beta'^{(\varepsilon)}(u, v) \tag{9}\]
where the lower index \(\beta\), taken modulo \(n\), and the value of \(\varepsilon\) are determined by the congruences:
\[a\beta\equiv\alpha\Mod{n}, \quad a\varepsilon\equiv\frac{4b}{n}\Mod{4}. \tag{10}\]
\emph{To get all the systems of \(\mathsf{X}_\alpha\) for \(n=8h\), then, the very same instructions apply, word for word, as for \(n=8h+4\).}

Considering the improper equivalence of the forms \(f\) leads us to much the same situation as in cases I and II. We need not go into it in detail, then, and can go straight to the following final result: \emph{If \(n\) is twice an odd number, the number of essentially distinct systems of \(\mathsf{X}_\alpha\) is at most the number of ambiguous primitive classes of forms of determinant \(D=-4n\) plus half the number of non-ambiguous classes of this kind; if, on the other hand, \(n\) is divisible by \(4\), the number of systems of \(\mathsf{X}_\alpha\) is at most the number of non-ambiguous primitive classes of determinant \(D=-n\) plus twice the number of ambiguous classes of this kind.}~---

This accounts fully, in all cases, for what the bilinear processes of \Go{en-2-5-3-s2}{§ 2} can do.

\SecHead{\SecMark{2-5-3-s9}{§ 9. On the modular forms of level n, Aα, zα, yα, xα, …, that arise from the general Xα(u, v)}}{§ 9.}{On the modular forms of level \(n\), \(\mathsf{A}_\alpha\), \(z_\alpha\), \(y_\alpha\), \(x_\alpha\), \(\ldots\), that arise from the general \(\mathsf{X}_\alpha(u, v)\)\Fn{The discussion that follows is the work of the \Sp{editor}; so, incidentally, are the arithmetical investigations of § 6, which proved necessary for a complete derivation of the theorems in § 7 and 8.}.}
As we have already suggested, for the purposes of the narrower theory of modular forms the functions \(\mathsf{X}_\alpha(u, v)\) can be used in the same \NFolio{II}{352}way as the \(X_\alpha(u)\) in the preceding chapter. Expand \(\mathsf{X}_\alpha(u, v)\) in a series in ascending powers of \(u\) and \(v\), and from all \(n\) series corresponding to the different values of \(\alpha\), pick out the coefficients of a single term, say \(u^\lambda v^\mu\). These will form a system of modular forms of dimension:
\[\nu=-1-\lambda-\mu.\tag{1}\]
Their group-theoretic behavior again follows directly from that of the \(\mathsf{X}_\alpha\).

To look at this more closely, let us agree on the following notation for the power series expansion of \(\mathsf{X}_\alpha\):
\[\begin{aligned} \mathsf{X}_\alpha(u, v)=\mathsf{A}_\alpha &+z_\alpha^{(1)}u+z_\alpha^{(2)}v+\frac{1}{2}y_\alpha^{(1)}u^2+y_\alpha^{(2)}uv+ \\ &+\frac{1}{2}y_\alpha^{(3)}v^2+\frac{1}{6}x_\alpha^{(1)}u^3+\cdots. \end{aligned} \tag{2}\]

First of all, notice that we have kept entirely to the notation used in the preceding chapter. To begin with, \(X^{(1)}\) is nothing but the original \(\sigma\)-function, so that \(\mathsf{X}_\alpha^{(1, n)}\) represents, apart from any normalization factors, the product:
\[\sigma(u_1)X_\alpha^{(n)}(u_2)=\left(u_1-\frac{g_2}{2^4\cdot 3\cdot 5}u_1^5+\cdots\right)(z_\alpha+y_\alpha u_2+\frac{1}{2}x_\alpha u_2^2+\cdots)\]
whose expansion in the notation \(z_\alpha\), \(y_\alpha\), \(\ldots\) of the preceding chapter leads to:
\[\mathsf{X}^{(1, n)}=z_\alpha u_1+y_\alpha u_1u_2+\frac{1}{2}x_\alpha u_1u_2^2+\cdots.\tag{3}\]
We will not also carry out here the substitution (8) \Go{en-f-II-339}{p. 339} by which we introduced \(u\), \(v\) above; for it is clear already that in (3), as in (2), the coefficients of the linear terms are denoted by \(z\), those of the quadratic terms by \(y\), and so on. No term independent of \(u\), \(v\) occurs in (3); but, as we shall see, it is by no means absent from every \(\mathsf{X}^{(p, n)}\). Whenever a constant term does occur, however, it is a modular form of dimension \(-1\); so in (2) we have used for this term the same notation \(\mathsf{A}_\alpha\) that we already used in \Go{en-2-5-3-s3}{§ 3}, \Go{en-f-II-329}{p. 329}, for moduli of dimension \(-1\).

The quantities \(X_\alpha\), being essentially the functions \(\mathsf{X}^{(p, n)}\) for \(p=1\), fall under cases II and \NFolio{II}{353}III of the preceding discussion. For the corresponding binary quadratic form \(f\), (2) of \Go{en-2-5-3-s6}{§ 6} gives us first, for \emph{odd \(n\)}:
\[f(\xi, \eta)=2\xi^2+2nq\xi\eta+\frac{ns}{2}\eta^2\]
where \(q\) is odd. But here we can pass at once to an equivalent form with \(q=1\), \emph{so that the quadratic form characteristic of the moduli \(z_\alpha\), \(y_\alpha\), etc. of the preceding chapter, as we now view them, is:}
\[f(\xi, \eta)=2\xi^2+2n\xi\eta+\frac{n(n+1)}{2}\eta^2;\tag{4}\]
\emph{for even \(n\) the corresponding form in the same sense is:}
\[f(\xi, \eta)=2\xi^2+\frac{n}{2}\eta^2. \tag{5}\]

As for the number of distinct moduli in each system, in general things are exactly as for the particular \(\mathsf{X}^{(1, n)}\) we know from the preceding chapter. A glance at the analytic representations of the \(\mathsf{X}_\alpha\) in the three cases we have distinguished throughout confirms that:
\[\mathsf{X}_\alpha(-u, -v)=(-1)^{n+1}\mathsf{X}_{n-\alpha}(u, v).\]
We thus get just the same reductions that we described earlier by formulas (13) etc. \Go{en-f-II-267}{p. 267}. \emph{If \(n\) is odd, then, we have systems of \(\frac{n+1}{2}\) moduli \(\mathsf{A}_\alpha\) each, systems of \(\frac{n+1}{2}\) moduli \(y_\alpha\) each, and so on, but systems of \(\frac{n-1}{2}\) quantities \(z_\alpha\), \(x_\alpha\), etc.;} the former moduli are always of odd dimension, the latter of even dimension. \emph{If \(n\) is even, we have systems of \(\frac{n-2}{2}\) moduli \(\mathsf{A}_\alpha\), \(y_\alpha\), etc., but systems of \(\frac{n+2}{2}\) quantities \(z_\alpha\), etc.}

In view of this, the group of linear substitutions to which each of our systems of moduli gives rise will still have one of the four forms we met in the last section of the preceding chapter (\Go{en-f-II-313}{p. 313}); this time, of course, we have to get the substitutions \(S\) and \(T\) from the equations given there by replacing, generally speaking, \(\varepsilon\) with \(\varepsilon^p\). In case II, incidentally, the moduli of each system must first be normalized to quantities of level \(n\) by a suitable power of \(\sqrt[4]{\Delta}\); the section after next gives the details.

Finally, let us add a point about the algebraic character of the modular forms we have found, a point that will be fundamental for later investigations: The series expansion representing each \NFolio{II}{354}\(\mathsf{X}_\alpha\) was, apart from a constant multiplier, an integral binary combination of \(\vartheta\)-series; as such, each expansion of \(\mathsf{X}_\alpha\) will converge absolutely for all period ratios \(\omega_1 : \omega_2\) in the “interior” of the half-plane. Consequently, none of our modular forms can be discontinuous in the “interior” of the polygon of level \(n\). On the other hand, we shall see in a moment that the series expansions of our moduli in powers of \(r\) contain no negative exponents anywhere. Hence none of the modular forms in question can have a point of discontinuity at the cusp \(\omega=i\infty\) of the polygon. The same can be said at once for the remaining cusps of the polygon, since the moduli of each system are always reproduced linearly by any modular substitution. So we are in just the same situation as before with the division values \(\wp_{\lambda, \mu}\) and \(\wp_{\lambda, \mu}'\), and since, moreover, it is clear at once from what we have done that the \(\mathsf{A}_\alpha\), \(z_\alpha\) etc. are \emph{algebraic} modular forms, we get the result: \emph{The moduli \(\mathsf{A}_\alpha\), \(z_\alpha\), \(y_\alpha\) etc. are without exception \Sp{integral} algebraic modular forms.} It will be clear at once how far this theorem will reach in our later detailed investigations of the quantities \(\mathsf{A}_\alpha\), \(z_\alpha\), \(\ldots\).

\SecHead{\SecMark{2-5-3-s10}{§ 10. Series expansions for the modular forms Aα, zα, yα etc. in case I}}{§ 10.}{Series expansions for the modular forms \(\mathsf{A}_\alpha\), \(z_\alpha\), \(y_\alpha\) etc. in case I.}
For detailed analytic representations of the modular forms \(\mathsf{A}_\alpha\) etc., we will have to carry out the expansions of the \(\mathsf{X}_\alpha(u, v)\) in ascending powers of \(u\) and \(v\). The exponential series must be used twice: in (7) \Go{en-f-II-335}{p. 335}, for example, first for the exponential factor in front of the summation sign, and then for the exponential expression depending on \(u\) and \(v\) under the summation sign. Let us illustrate these calculations with case I, to which the formula (7) \Go{en-f-II-335}{p. 335} just cited refers.

Elementary considerations first give:
\[\begin{aligned} &\mathsf{X}_\alpha(u, v)=\frac{2\pi}{\omega_2}\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}\left\{1+i\frac{2\pi}{\omega_2}(\eta u-\xi v)\right. \\ &+\frac{1}{2}\left(\frac{2\pi}{\omega_2}\right)^2\left[\left(\frac{\eta_2\omega_2}{4\pi^2}p-\eta^2\right)u^2+\left(\frac{\eta_2\omega_2}{2\pi^2}nq+2\xi\eta\right)uv+\left(\frac{\eta_2\omega_2}{2\pi^2}ns-\xi^2\right)v^2\right] \\ &+\frac{i}{6}\left(\frac{2\pi}{\omega_2}\right)^3\left[\left(\frac{3\eta_2\omega_2}{4\pi^2}p-\eta^2\right)\eta u^3+\left(\frac{3\eta_2\omega_2}{4\pi^2}(2nq\eta-p\xi)+3\xi\eta^2\right)u^2v\right. \\ &\left.\left.+\left(\frac{3\eta_2\omega_2}{2\pi^2}(ns\eta-nq\xi)-3\xi^2\eta\right)uv^2-\left(\frac{3\eta_2\omega_2}{2\pi^2}ns-\xi^2\right)\xi v^3\right]+\cdots\right\}. \end{aligned} \tag{1}\]
\NFolio{II}{355}If we now allow ourselves a few quite inessential changes in the notation, \emph{then in case} I \emph{we get the following representations of the modular forms in question:}

1) \emph{for the system of dimension \(-1\):}
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}},\tag{2}\]
\emph{with the condition \(\xi\equiv -\alpha\Mod{n}\), which stays the same throughout the items that follow;}

2) \emph{for the two systems of dimension \(-2\):}
\[z_\alpha^{(1)}=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}\xi\cdot r^{\frac{f(\xi, \eta)}{n}}, \quad z_\alpha^{(2)}=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}\eta\cdot r^{\frac{f(\xi, \eta)}{n}}; \tag{3}\]

3) \emph{for the three systems of dimension \(-3\):}
\[\left\{\begin{aligned} y_\alpha^{(1)} &= \left(\frac{2\pi}{\omega_2}\right)^3\left\{\sum_{\xi, \eta}\xi^2\cdot r^{\frac{f(\xi, \eta)}{n}}-ns\cdot\frac{\omega_2\eta_2}{2\pi^2}\cdot\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}\right\}, \\ y_\alpha^{(2)} &= \left(\frac{2\pi}{\omega_2}\right)^3\left\{2\sum_{\xi, \eta}\xi\eta\cdot r^{\frac{f(\xi, \eta)}{n}}+nq\cdot\frac{\omega_2\eta_2}{2\pi^2}\cdot\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}\right\}, \\ y_\alpha^{(3)} &= \left(\frac{2\pi}{\omega_2}\right)^3\left\{\sum_{\xi, \eta}\eta^2\cdot r^{\frac{f(\xi, \eta)}{n}}-\frac{1}{2}p\cdot\frac{\omega_2\eta_2}{2\pi^2}\cdot\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}\right\}; \end{aligned}\right. \tag{4}\]

4) \emph{for the four systems of dimension \(-4\):}
\[\left\{\begin{aligned} x_\alpha^{(1)} &= \left(\frac{2\pi}{\omega_2}\right)^4\left\{\sum_{\xi, \eta}\xi^3\cdot r^{\frac{f(\xi, \eta)}{n}}-\frac{3\eta_2\omega_2}{2\pi^2}\cdot\sum_{\xi, \eta}ns\xi\cdot r^{\frac{f(\xi, \eta)}{n}}\right\}, \\ x_\alpha^{(2)} &= \left(\frac{2\pi}{\omega_2}\right)^4\left\{\sum_{\xi, \eta}3\xi^2\eta\cdot r^{\frac{f(\xi, \eta)}{n}}+\frac{3\eta_2\omega_2}{2\pi^2}\cdot\sum_{\xi, \eta}(nq\xi-ns\eta)\cdot r^{\frac{f(\xi, \eta)}{n}}\right\}, \\ x_\alpha^{(3)} &= \left(\frac{2\pi}{\omega_2}\right)^4\left\{\sum_{\xi, \eta}3\xi\eta^2\cdot r^{\frac{f(\xi, \eta)}{n}}-\frac{3\eta_2\omega_2}{4\pi^2}\cdot\sum_{\xi, \eta}(p\xi-2nq\eta)\cdot r^{\frac{f(\xi, \eta)}{n}}\right\}, \\ x_\alpha^{(4)} &= \left(\frac{2\pi}{\omega_2}\right)^4\left\{\sum_{\xi, \eta}\eta^3\cdot r^{\frac{f(\xi, \eta)}{n}}-\frac{3\eta_2\omega_2}{4\pi^2}\cdot\sum_{\xi, \eta}p\eta\cdot r^{\frac{f(\xi, \eta)}{n}}\right\}. \end{aligned}\right. \tag{5}\]
It will be enough to have gone as far as dimension \(-4\) here.

On the right-hand sides of the formulas just given, the braces contain, besides power series in \(r\), the component \(\frac{3\omega_2\eta_2}{\pi^2}\) to the first power, and later also to higher powers. If we like, we can also substitute for it the power series expansion: \NFolio{II}{356}\[\frac{3\omega_2\eta_2}{\pi^2}=1-24\sum_{m=1}^\infty\Phi(m)\cdot r^m\tag{6}\]
where \(\Phi(m)\) denotes as usual the sum of all the divisors of \(m\); this equation follows directly from the first formula (2) in I, \Go{en-f-I-153}{p. 153}.

The analytic expressions for \(\mathsf{A}_\alpha\) and \(z_\alpha\) have turned out to be particularly simple. But already in (4) each \(y_\alpha^{(i)}\) is represented by two series; apart from numerical factors, the second is the same for all three \(y_\alpha\), and we can see that it is the product of the quantity (6) and \(\frac{\omega_2}{2\pi}\mathsf{A}_\alpha\). This suggests the following line of thought: the three systems of the \(y_\alpha^{(i)}\) are of the same dimension and, above all, transform \emph{cogrediently}. If, then, we form the \(\frac{n+1}{2}\) quantities:
\[y_\alpha=c_1y_\alpha^{(1)}+c_2y_\alpha^{(2)}+c_3y_\alpha^{(3)} \tag{7}\]
where the \(c\) are three constants (independent of \(\alpha\)), \emph{then} (7) \emph{defines a system of \(\frac{n+1}{2}\) moduli \(y_\alpha\) of dimension \(-3\) that are again cogredient with the \(y_\alpha^{(i)}\).} There are now clearly \emph{two} essentially different ways to choose the \(c\) so that the component:
\[\frac{\omega_2\eta_2}{2\pi^2}\sum_{\xi, \eta}r^{\frac{f(\xi, \eta)}{n}}\tag{8}\]
disappears from the representations of the corresponding \(y_\alpha\). \emph{The two systems of \(y_\alpha\) “with a simple analytic representation” thus meant are:}
\[\left\{\begin{aligned} y_\alpha &= \left(\frac{2\pi}{\omega_2}\right)^3\sum_{\xi, \eta}(q\xi^2+2s\xi\eta)r^{\frac{f(\xi, \eta)}{n}}, \\ y_\alpha &= \left(\frac{2\pi}{\omega_2}\right)^3\sum_{\xi, \eta}(p\xi\eta+nq\eta^2)r^{\frac{f(\xi, \eta)}{n}}. \end{aligned}\right. \tag{9}\]

Just the same line of thought applies to the group of formulas (5); this time, though, we have to eliminate the \emph{two} quantities that come from multiplying (6) by each of the series in (3). \emph{We again find two systems of \(x_\alpha\) “with a simple representation,” for example:}
\[\left\{\begin{aligned} &pqx_\alpha^{(1)}+psx_\alpha^{(2)}-2ns^2x_\alpha^{(4)}, \\ &p^2x_\alpha^{(1)}-2npsx_\alpha^{(3)}-4n^2qsx_\alpha^{(4)}. \end{aligned}\right. \tag{10}\]
\NFolio{II}{357}Thus in each term of the expanded series we find, as the factor of the corresponding power of \(r\), respectively:
\[\left\{\begin{aligned} &pq\cdot\xi^3+3ps\cdot\xi^2\eta-2ns^2\cdot\eta^3, \\ &p^2\cdot\xi^3-6nps\cdot\xi\eta^2-4n^2qs\cdot\eta^3.\text{ ---}\end{aligned}\right. \tag{11}\]

No similar argument can be made for the systems of moduli that follow, of dimensions \(-5, \ldots\). To be sure, at \(-5\) the number of components to be eliminated (namely 4) is still one less than the number of systems of moduli. But the result of the elimination, as the calculation shows, vanishes identically. Beyond that, the number of quantities to be eliminated is always greater than the number of distinct systems of moduli.

\SecHead{\SecMark{2-5-3-s11}{§ 11. Series expansions of the moduli Aα etc. in cases II and III. Rearrangement in ascending powers of r}}{§ 11.}{Series expansions of the moduli \(\mathsf{A}_\alpha\) etc. in cases II and III. Rearrangement in ascending powers of \(r\).}
In the two cases of odd \(p\) we find much the same situation as in the case we have just finished. For dimensions \(-3\) and \(-4\), let us give here only those systems of moduli whose analytic representations are as simple as those of the systems (9) and (11) of the preceding section. \emph{By an elementary calculation we then find, for case} II, \emph{the following systems of moduli:}

1) \emph{the one system of dimension \(-1\):}
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi, \eta}(-1)^\xi r^{\frac{f(\xi, \eta)}{4n}}; \tag{1}\]

2) \emph{the two systems of dimension \(-2\):}
\[z_\alpha^{(1)}=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}(-1)^\xi\xi\cdot r^{\frac{f(\xi, \eta)}{4n}}, \quad z_\alpha^{(2)}=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}(-1)^\xi\eta\cdot r^{\frac{f(\xi, \eta)}{4n}}; \tag{2}\]

3) \emph{the two systems of dimension \(-3\):}
\[\left\{\begin{aligned} y_\alpha^{(1)} &= \left(\frac{2\pi}{\omega_2}\right)^3\sum_{\xi, \eta}(-1)^\xi(2q\xi^2+s\xi\eta)\cdot r^{\frac{f(\xi, \eta)}{4n}}, \\ y_\alpha^{(2)} &= \left(\frac{2\pi}{\omega_2}\right)^3\sum_{\xi, \eta}(-1)^\xi(2p\xi\eta+nq\eta^2)\cdot r^{\frac{f(\xi, \eta)}{4n}}; \end{aligned}\right. \tag{3}\]

4) \emph{finally, the two systems of dimension \(-4\), for which, for brevity, we again give only the factor of the power of \(r\) in each summand:}
\[\left\{\begin{aligned} &(-1)^\xi(16pq\cdot\xi^3+12ps\cdot\xi^2\eta-ns^2\cdot\eta^3), \\ &(-1)^\xi(4p^2\cdot\xi^3-3nps\cdot\xi\eta^2-n^2qs\cdot\eta^3). \end{aligned}\right. \tag{4}\]
\NFolio{II}{358}The summation condition in all four cases is:
\[\xi\equiv -\alpha\Mod{n}, \quad \eta\equiv 1\Mod{2}. \tag{5}\]

The counts of distinct systems of moduli of each kind are of course those we set out in detail earlier for the systems of \(\mathsf{X}_\alpha\). As we discussed there, when we pass to a form \(f'\) equivalent with respect to \(\Gamma_{3\psi}\) or \(\Gamma_\psi\), the system of moduli \(\mathsf{A}_\alpha\) goes straight into itself, while the two systems of the \(z_\alpha\), and likewise those of the \(y_\alpha\), the \(x_\alpha\), and so on, are reproduced linearly. These remarks of course carry over without change to the systems of moduli of the two cases I and III.

The systems of moduli of the preceding section, incidentally, belonged to level \(n\) without further work, and as such led straight to the familiar forms of the substitution groups (\Go{en-f-II-313}{p. 313}); the systems we are now considering in case II, by contrast, have to be normalized by a suitable power of \(\sqrt[4]{\Delta}\) before we can do the same. Let us multiply, say, by \(\Delta^{\frac{\nu}{4}}\), where \(\nu\) is an integer as small as possible but not negative; this clearly makes the normalized quantities, too, \emph{integral} algebraic modular forms of level \(n\). We can readily find the numerical value of \(\nu\) from the series expansions (1) etc. by the obvious requirement that \(f(\xi, \eta)+n\nu\) be divisible by 4; in other words, \(\nu\) is to be determined from the congruence:
\[2p\xi^2+2nq\xi\eta+n\frac{s}{2}\eta^2+n\nu\equiv 0, \Mod{4}.\]
Since \(p\), \(n\), \(q\), and \(\eta\) are odd, this gives:
\[\begin{gathered} n\nu\equiv 2\xi^2+2\xi+3n\cdot\frac{s}{2}\equiv -n\cdot\frac{s}{2}, \\ \nu\equiv -\frac{1}{2}s, \Mod{4}. \end{gathered}\]
On the other hand, from (1) \Go{en-f-II-341}{p. 341} we have:
\[s\equiv p(nq^2+1)\equiv p(n+1), \Mod{8}\]
so that we get:
\[\nu\equiv -p\cdot\frac{n+1}{2}, \Mod{4}.\]
\emph{The value of the integer \(\nu\) is thus given by the table:}
\[\left\{\begin{array}{llll} n=8h+1, & +3, & +5, & +7, \\ \nu=2+\left(\frac{-1}{p}\right), & 2, & 2-\left(\frac{-1}{p}\right), & 0. \end{array}\right. \tag{6}\]

\NFolio{II}{359}\emph{Lastly, for case} III \emph{we have the following systems of moduli:}

1) \emph{the one system of dimension \(-1\):}
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi, \eta}(-1)^{\frac{\eta-1}{2}}r^{\frac{f(\xi, \eta)}{4n}}; \tag{7}\]

2) \emph{the two systems of dimension \(-2\):}
\[\left\{\begin{aligned} z_\alpha^{(1)} &= \left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}(-1)^{\frac{\eta-1}{2}}\xi\cdot r^{\frac{f(\xi, \eta)}{4n}}, \\ z_\alpha^{(2)} &= \left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi, \eta}(-1)^{\frac{\eta-1}{2}}\eta\cdot r^{\frac{f(\xi, \eta)}{4n}}. \end{aligned}\right. \tag{8}\]
In what follows, too, the only outward difference from formulas (1) through (4) is that in place of the factor \((-1)^\xi\) we now have \((-1)^{\frac{\eta-1}{2}}\) everywhere under the summation signs; the summation condition (5) likewise remains unchanged in form.~---

To generalize what we did in \Go{en-2-5-3-s3}{§ 3} in every respect, we will take the series expansions already given for our moduli and also \emph{rearrange them in ascending powers of \(r\)}. Let us, as before, use \(\chi(m)\) in general to denote the integral coefficients of the resulting expansions as functions of the exponent \(m\) in each case. To give ourselves at least a first way of distinguishing them, let us append the dimension number of the modular form in question to \(\chi\) as a subscript. So, for example, in case I we get:
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_m\chi_1(m)\cdot r^{\frac{m}{n}}, \quad m\equiv 2^{-1}p\alpha^2\Mod{n} \tag{9}\]
where \(\chi_1(m)\) is the number of representations of \(m\) in the form:
\[m=\frac{1}{2}p\xi^2+nq\xi\eta+ns\eta^2\]
for which \(\xi\equiv -\alpha\Mod{n}\) holds. Or, to take another example, for the second system of the \(z_\alpha\) in case II we get:
\[z_\alpha=\left(\frac{2\pi}{\omega_2}\right)^2\sum_m\chi_2(m)\cdot r^{\frac{m}{4n}}, \quad m\equiv 2p\alpha^2+2n\alpha+p\frac{n(n+1)}{2}, \Mod{4n} \tag{10}\]
where \(\chi_2(m)\) is defined by the sum:
\[\chi_2(m)=\sum(-1)^\xi\eta \tag{11}\]
\NFolio{II}{360}taken over all representations of \(m\) satisfying conditions (5) and having the form:
\[m=2p\xi^2+2nq\xi\eta+\frac{ns}{2}\eta^2.\]
It is easy to expand the remaining systems of moduli in ascending powers of \(r\) in the same way and to describe the character of the resulting coefficients of expansion as arithmetical functions of the corresponding exponents \(m\).

\ShortRule
This account of the systems of moduli we have so often mentioned is not yet complete, by the way. First of all, we have not touched at all on the question of whether an individual system of moduli might drop out because the terms in question never occur in the power series expansions of the corresponding \(\mathsf{X}_\alpha(u, v)\). Thus for \(p=1\), as you can see in (3) \Go{en-f-II-352}{p. 352}, the systems of the \(\mathsf{A}_\alpha\) are absent; in this case, too, the two systems of the \(z_\alpha\) will not differ essentially from each other, and neither will those of the \(y_\alpha\), as is easy to check. It is generally not hard to see whether individual systems vanish identically or whether different systems turn out to be identical. For instance, it is easy to prove that the systems (9) of the \(\mathsf{A}_\alpha\) for \(n=4h+3\) can never vanish identically, since the corresponding coefficients of expansion \(\chi_1(m)\) are by their very nature always positive numbers. But we do not propose to pursue such supplementary considerations here. Indeed, our aim in what follows will be less to build systematically on the analytic results discussed here than to bring the fundamental \emph{algebraic} considerations of our earlier theory of moduli back into play, as we turn to a \emph{systematic theory of \Sp{integral} modular forms}. In doing so, we shall welcome all the results drawn so far from the theory of doubly periodic functions as valuable aids to our calculations.

\clearpage
\UnitStart{2-5-4}{3}{V, 4. Form-theoretic and analytic investigations at the lowest levels}{4}
\NFolio{II}{361}\ChapNo{Chapter 4.}\ChapTitle{Form-theoretic and analytic investigations at the lowest levels\Fn{Unless expressly stated otherwise, the work in this chapter is by the \Sp{editor}.}.}
In what precedes we have made all the preparations we need to pick up the line of thought interrupted at the end of the third part of vol. I and carry it forward successfully. At that time we took the function-theoretic and algebraic arguments based on direct reasoning in Riemann’s manner only as far as level \(n=7\). At the higher levels we could not at once recognize the corresponding functions in a form sufficiently worked out to let us give a definitive solution to the fundamental problem of function theory at those levels. Now, however, in the division values, the transformed moduli, and finally the systems of quantities \(\mathsf{A}_\alpha\), \(z_\alpha\) etc. of the preceding chapter, we have fully specified functions of an arbitrary level whose values can always be calculated from the series expansions; equipped with these means, \emph{we will now carry our treatment of the fundamental problem of function theory for congruence groups as far as seems within reach at present.}

The first aim here must plainly be to connect, for levels \(n\leqq 7\), what we have worked out by analytic calculation in the preceding chapters with the corresponding results of vol. I. But as we see in every case how closely the analytically defined moduli are related to the systems of quantities that we recognized in I as the simplest modular functions at their respective levels, the work we are about to do in this chapter on the first seven levels takes on importance in another way as well. For by learning to express the moduli of vol. I in terms of the \(\mathsf{A}_\alpha\), \(z_\alpha\) etc., we find for those \NFolio{II}{362}quantities \emph{analytic laws of formation} in the form of power series expansions in \(r\). But we already pointed out in I, \Go{en-f-I-762}{p. 762} that giving such explicit representations for the congruence moduli was a task still facing the theory of modular functions even at the lower levels.

Throughout what follows, moreover, we are dealing with \emph{integral} algebraic modular \emph{forms}. In studying them we work out a form-theoretic method of reasoning. We lay down its main lines in \Go{en-2-5-4-s1}{§ 1} just below, and, as we will see from numerous examples, it is extraordinarily useful. We have already had repeated occasion to use modular \emph{forms}; but looking ahead, we can go so far as to say \emph{that the most convenient way to carry through the analytic approaches is to base them throughout on form-theoretic principles.} In taking this view we are in full agreement with the tendency that is to prevail from the beginning of the next part; there, quite generally, on arbitrary Riemann surfaces, we will work not with algebraic functions but with the corresponding \emph{algebraic forms}.

Finally, let us mention that along the way we will take several opportunities to include arithmetic applications of our investigations. These will concern the representation of integers by quadratic forms and, as one can easily see, rest on the number-theoretic nature of the coefficients in the power series expansions of the preceding chapter.

\SecHead{\SecMark{2-5-4-s1}{§ 1. Principles for the study of integral algebraic modular forms}}{§ 1.}{Principles for the study of integral algebraic modular forms.}
In vol. I we had already considered modular forms alongside functions on several occasions: for level one on \Go{en-f-II-117}{p. 117} ff., for levels 2 to 5 on \Go{en-f-II-615}{p. 615} ff., and finally for level seven on \Go{en-f-II-692}{p. 692} ff.\Fn{In the last of these places, see especially the note at the foot of p. 694. The points made there apply generally, and we will not repeat them here.}. There it was differentiation that allowed us to construct forms indirectly from modular functions; the quantities we have just taken from the theory of doubly periodic functions come to us directly as modular forms. If we now want to reason on the fundamental polygons \NFolio{II}{363}or the corresponding Riemann surfaces, we could go straight back from forms to functions by taking quotients. It is, however, as we will see, of the greatest importance \emph{to see the forms directly as quantities that exist on the polygon or the surface, and to work with them in that sense.} Let us first set out a few principles for working in this way.

We will consider only those modular forms \(z(\omega_1, \omega_2)\) of a subgroup \(\Gamma_\mu\) that nowhere become infinite in the interior of the corresponding polygon. Here, as before, we call such quantities \emph{integral} modular forms of \(\Gamma_\mu\). This does not rule out the possibility that the substitutions of \(\Gamma_\mu\) reproduce \(z\) only up to a factor; in this case we called \(z(\omega_1, \omega_2)\) “adjoint” to the subgroup \(\Gamma_\mu\), and we will keep that expression. The factor that appears when we apply substitutions of \(\Gamma_\mu\) is moreover always a root of unity, so in particular some power of \(z\) belongs “absolutely” to \(\Gamma_\mu\).

An integral modular form is, moreover, as we know, a root of an algebraic equation whose coefficients are \emph{integral} rational functions of \(g_2\), \(g_3\) and whose leading coefficient, in particular, is unity. It follows that integral algebraic modular forms always have an integral \emph{negative} dimension in \(\omega_1\), \(\omega_2\). The simplest integral modular forms are of course \(g_2\), \(g_3\) and \(\Delta\); they belong to level one, while \(\sqrt[12]{\Delta}\) is adjoint to that level.

At an arbitrary point of the polygon \(F_\mu\), the value of the corresponding modular form \(z\) is determined only up to a power of \(\omega_2\), unless \(z\) happens to vanish there. This will of course always happen at isolated points of the polygon \(F_\mu\), and we now want to call the number of zeros of \(z\), counted with multiplicity and measured in the polygon \(F_\mu\), the \emph{valence} of the integral modular form \(z\). What is interesting is that this valence depends solely on the dimension of the form and the index of the subgroup, not on the particular modular form at hand. The following theorem holds: \emph{An integral algebraic modular form \(z\) of dimension \(-\nu\) that is adjoint to the subgroup \(\Gamma_\mu\) of index \(\mu\) has valence \(\frac{\mu\nu}{12}\) on the polygon \(F_\mu\).}

Suppose the \(k\)th power of \(z\) belongs absolutely to \(\Gamma_\mu\). Then \NFolio{II}{364}\(z^{12k}\) and \(\Delta^{k\nu}\) are two integral modular forms of the same dimension belonging to \(\Gamma_\mu\), so their quotient is a modular function of \(\Gamma_\mu\). Now \(\Delta\) has a simple zero in each individual double triangle of \(F_\mu\) (namely at its cusp with angle zero, cf. I, \Go{en-f-I-128}{p. 128}) and so has valence \(k\mu\nu\) on \(F_\mu\). Thus \(z^{12k}\) must have the same valence, and for the modular form \(z\) we get the valence given in the theorem above.

Whenever \(\mu\nu\) is not divisible by 12, the valence of \(z\) on \(F_\mu\) will be a \emph{fractional} number. This phenomenon, foreign to the theory of modular \emph{functions} on a polygon \(F_\mu\), has by contrast long been familiar to us for \emph{forms}, even at level one. As we showed directly in I, \Go{en-f-I-128}{p. 128}, the modular form \(g_2\) had a zero of order \(\frac{1}{3}\) at \(J=0\) in the individual double triangle, or in other words in the \(J\)-plane, and the form \(g_3\) had a zero of order \(\frac{1}{2}\) at \(J=1\); both facts now agree with our general theorem.

Zeros of fractional order cannot occur at just any point of the surface \(F_\mu\): \emph{they are confined, rather, to those vertices \(a\), \(b\), \(c\) of the subdivision of \(F_\mu\) at which its correspondence with the \(\omega\) half-plane ceases to be conformal.} More precisely, at the points \(a\) surrounded on \(F_\mu\) by only two elementary triangles—let us call them “exceptional points \(a\)” for short—the only possible fractional orders of zeros are of the form \(\frac{m}{2}\), and likewise at the exceptional points \(b\) the orders are of the form \(\frac{n}{3}\), where \(m\) and \(n\) are integers. For if \(z\) is of dimension \(-\nu\), then \(\omega_2^\nu z\) is a single-valued function of \(\omega\) alone, and as such it can be expanded in \emph{integral} powers of \((\omega-\omega_0)\) in a neighborhood of a point \(\omega_0\) in the “interior” of the half-plane. The statements just made follow at once from this fact.

Considerations of this last kind are governed by the following general principle, which we will often use below: \emph{Let \(z\) and \(z'\) be two modular forms of the same dimension, adjoint to \(\Gamma_\mu\), that have the same multiplicative behavior under the generators of \(\Gamma_\mu\). If \(z\) vanishes to fractional order at an exceptional point \(a\), \(b\) or \(c\) of the surface \(F_\mu\), then \(z'\) must likewise vanish to fractional order at that very point, with the difference between the two orders an \Sp{integer}.} The proof is immediately clear from the fact \NFolio{II}{365}that the quotient of \(z\) and \(z'\) is an algebraic function on the surface \(F_\mu\). We will see many examples of this rule below. Let us also note at once that at a vertex \(c\) of \(F_\mu\) a form \(z\) that belongs \emph{absolutely} to \(\Gamma_\mu\) can only ever vanish to \emph{integral} order, in contrast to what we have already seen with \(g_2\) and \(g_3\) at the exceptional points \(a\) and \(b\); the claim about the points \(c\) follows easily from the analytic representation of the modular form \(z\) in \(r\).

We may also ask how many linearly independent integral modular forms of a prescribed dimension \(-\nu\) there are on \(F_\mu\). On this question the Riemann–Roch theorem (I, \Go{en-f-I-549}{p. 549}) gives the following result, which is easy to verify: \emph{An individual modular form \(z\) of dimension \(-\nu\) adjoint to \(\Gamma_\mu\) always belongs to a system of}
\[\frac{\mu\nu}{12}-p+\tau+1\tag{1}\]
\emph{linearly independent integral modular forms of dimension \(-\nu\) that have the same multiplicative behavior under the generators of \(\Gamma_\mu\) as \(z\)}; here, as usual, \(\tau\) is the number of linearly independent functions \(\varphi\) on the surface \(F_\mu\) that vanish simultaneously at the zeros of \(z\). We will apply this rule at once in a few cases of genus \(p=0\).

\SecHead{\SecMark{2-5-4-s2}{§ 2. On integral modular forms of level two and their laws of formation}}{§ 2.}{On integral modular forms of level two and their laws of formation.}
The discussion of integral modular forms of \emph{level one} should be complete after what we did in I, \Go{en-f-I-117}{p. 117} ff., and the analytic representations there on \Go{en-f-I-151}{p. 151} ff. Let us go straight, then, to the principal congruence group \(\Gamma_6\) of \emph{level two}, and note that an integral modular form of dimension \(-\nu\) belonging to it has valence \(\frac{\nu}{2}\) on \(F_6\). As we are dealing here only with modular forms \(z\) that belong “absolutely” to \(\Gamma_6\), \(\nu\) must be even, so the smallest value of \(\nu\) that can occur here at all is \(\nu=2\). Now the \(z\) belonging to \(\nu=2\) are univalent, \emph{so by the rule just derived,} (1) of \Go{en-2-5-4-s1}{§ 1}, \emph{there can be only \Sp{two} linearly independent quantities of this kind}, since the genus of \(\Gamma_6\) is \(p=0\). Once we have two such quantities, \(z_0\) and \(z_1\), it is also immediately clear \emph{that every integral modular form} \NFolio{II}{366}\emph{of level two and of dimension \(-2\nu\) is an integral homogeneous function of degree \(\nu\) in \(z_0\) and \(z_1\).}

It is now easy to construct the two moduli \(z_0\), \(z_1\) that we called for. For, as we saw on \Go{en-f-II-29}{p. 29} ff., the fourth powers of the three \(\sigma\) division values of order two were absolutely invariant under the substitutions of the homogeneous \(\Gamma_6\). The same then holds for the three products \(\sigma_{\lambda\mu}^4\sqrt{\Delta}\), which by (4) \Go{en-f-II-30}{p. 30} were identical, apart from constant factors, to the three quantities
\[\left(\frac{2\pi}{\omega_2}\right)^2\vartheta_0^4, \quad \left(\frac{2\pi}{\omega_2}\right)^2\vartheta_2^4, \quad \left(\frac{2\pi}{\omega_2}\right)^2\vartheta_3^4.\tag{1}\]
Their series expansions show at once that these quantities are \emph{integral} modular forms; indeed, a familiar linear relation holds between them (in agreement with the theorem we just stated), and it is written down in (5) \Go{en-f-II-30}{p. 30}.

We could simply take \(z_0\) and \(z_1\) to be two of the three quantities (1); it is convenient, however, to set
\[z_0=\tfrac{1}{2}\left(\frac{2\pi}{\omega_2}\right)^2(\vartheta_0^4+\vartheta_3^4), \quad z_1=\left(\frac{2\pi}{\omega_2}\right)^2\vartheta_2^4. \tag{2}\]
Note that, given the form of the relation (5) \Go{en-f-II-30}{p. 30}, \(z_0\) and \(z_1\) really are linearly independent.

The law of formation of the series expansions we are to derive for these two quantities from the \(\vartheta\) series follows directly on that of the series in the preceding chapter; the only difference is that the quadratic forms appearing in the exponents of \(r\) are not \emph{binary}, as they were there, but \emph{quaternary}. In fact, we can, for example, write the \(\vartheta_2\) series in the form
\[\vartheta_2=\sum r^{\frac{\xi^2}{8}},\]
where \(\xi\) runs through all the positive and negative odd integers (cf. I, \Go{en-f-I-160}{p. 160}). Thus, letting \(\xi_1\), \(\xi_2\), \(\xi_3\), \(\xi_4\) each run independently through that very same set of numbers, we have
\[\vartheta_2^4=\sum r^{\frac{\xi_1^2+\xi_2^2+\xi_3^2+\xi_4^2}{8}}.\tag{3}\]
Similarly we find
\[\vartheta_3^4=\sum r^{\frac{\xi_1^2+\xi_2^2+\xi_3^2+\xi_4^2}{2}}, \tag{4}\]
where the \(\xi\) are now each to run independently through all integers without distinction; the corresponding expression for \(\vartheta_0^4\) is easy to form. On arranging these series in ascending powers of \(r\), \emph{we get, after an easy} \NFolio{II}{367}\emph{intermediate calculation, the following series expansions for our two modular forms \(z_\alpha\) of dimension \(-2\):}
\[\left\{\begin{aligned} z_0 &= \left(\frac{2\pi}{\omega_2}\right)^2\sum\chi(m)r^m, \\ z_1 &= \left(\frac{2\pi}{\omega_2}\right)^2\sum_{m\equiv 1\,(\text{mod. }2)}\chi'(m)r^{\frac{m}{2}}; \end{aligned}\right. \tag{5}\]
\emph{here \(\chi(m)\) is the number of distinct representations of \(2m\) in the form}
\[2m=\xi_1^2+\xi_2^2+\xi_3^2+\xi_4^2\tag{6}\]
\emph{by arbitrary integers, while \(\chi'(m)\) is the number of representations of \(4m\) in the form}
\[4m=\xi_1^2+\xi_2^2+\xi_3^2+\xi_4^2\tag{7}\]
\emph{by arbitrary odd integers.} Two representations in which the same numerical values \(\xi_i\) occur, but in a different order, must, as one can easily see, be counted as distinct. Of course, for \(z_0\) we use arbitrary positive integers \(m\), while for \(z_1\) we use only odd integers \(m\).

The moduli \(\lambda_3\), \(\lambda_4\) of level two, derived by differentiation in I, \Go{en-f-I-628}{p. 628}, have dimension \(+4\) and so cannot yet be integral modular forms. But the products \(\lambda_3\sqrt{\Delta}\), \(\lambda_4\sqrt{\Delta}\) are integral modular forms and lead straight back to the quantities (1), as we have already shown in a somewhat different way above on \Go{en-f-II-29}{p. 29} ff.

Now \emph{the three \(\wp\) division values of order two}, \(\wp_{\lambda\mu}\), are also integral modular forms of dimension \(-2\) of \(\Gamma_6\). They must therefore simply be linear combinations of \(z_0\), \(z_1\), and the way our quantities behave under the substitution \(S\) gives us in particular, without any further calculation, the relation
\[\wp_{01}=cz_0.\tag{8}\]
These relations between the division values \(\wp_{\lambda\mu}\) and \(z_0\), \(z_1\) are of some interest because we found above (\Go{en-f-II-12}{p. 12} ff.) series for the \(\wp_{\lambda\mu}\) that follow quite a different law of formation from the series (5) for the \(z_\alpha\). If, for example, we are to pursue the case of equation (8) a little further, we need the series expansion (3) \Go{en-f-II-12}{p. 12}, with \(n=2\), \(\mu=1\); as one can check in (5) \Go{en-f-II-13}{p. 13}, \(h_1(m)\) here means four times the sum of all the odd divisors of \(m\). So if \(\Phi_2(m)\) is simply \emph{the sum of all divisors of \(m\) relatively prime to \(2\)}, we get
\[6\wp_{01}=\left(\frac{2\pi}{\omega_2}\right)^2\left\{1+24\sum_{m=1}^\infty\Phi_2(m)r^m\right\}. \tag{9}\]
\NFolio{II}{368}Now \(\chi(m)\) is clearly 1 for \(m=0\), so \(c\) in formula (8) must be equal to \(\frac{1}{6}\), and hence the first series (5) must be identical to (9). The arithmetic result that follows is this: \emph{If \(m\) is any positive integer, then the number of distinct representations of \(2m\) in the form} (6) \emph{is 24 times the sum of all odd divisors of \(m\).} Take, for example, \(m=10\). Then, if we disregard the order of the \(\xi\) and take them all positive, only the two quadruples \((4,\penalty300  2,\penalty300  0,\penalty300  0)\), \((3,\penalty300  3,\penalty300  1,\penalty300  1)\) need be considered. If we apply all possible permutations, the first quadruple gives \emph{twelve} representations and the second \emph{six} such representations with all the numbers \(\xi\) positive. If we now allow all the different combinations of signs as well, then plainly each of the twelve arrangements of the first quadruple gives \emph{four} representations of 20, and each arrangement of the second gives 16. The total number of representations of 20 is thus \(4\cdot 12+16\cdot 6=144\). On the other hand, \(\Phi_2(10)=6\), so in fact \(24\cdot\Phi_2(10)=144\).

This arithmetic result ties in directly with Jacobi’s well-known theorem, which concerns the symbol \(\chi'(m)\) as we defined it earlier\Fn{\emph{Note sur la décomposition d'un nombre donné en quatre carrés\Qm{45}}, Crelle’s Journal, vol. 3 (1828), or Werke, vol. I, p. 247.}\Qt{45}{“Note on the decomposition of a given number into four squares”}. We would have arrived directly at that result if we had considered the identity
\[\wp_{10}-\wp_{11}=cz_1\]
in place of (8) and expanded the left-hand side in a power series in \(r\), starting from \Go{en-f-II-12}{p. 12} or from I, \Go{en-f-I-150}{p. 150} (4). Notice, moreover, that our derivation of the arithmetic theorem rests on the function-theoretic argument that \(6\wp_{01}\) and \(z_0\) are identical, whereas in Jacobi’s work a formal transformation of the series takes its place\Fn{See in particular the elegant arguments in the last articles of the Fundamenta nova\Qm{46}, and the concluding remark there.}\Qt{46}{“New foundations”}. This will matter when we want to get similar results at higher levels. There, too, the function-theoretic argument for the identity of certain series can be made at once; but actually transforming the different series into one another would be more laborious, because at the higher levels there is no analytic theory as fully worked out as the one Jacobi provided for \(n=2\)\Fn{More recently it is Hermite in particular who has repeatedly worked out arithmetic applications of the \(\vartheta\) functions in Jacobi’s spirit; alongside sums of divisors, the numbers of classes of quadratic forms of negative determinant appear as coefficients of power series expansions. Cf., for example, \emph{“Remarques sur les formes quadratiques de déterminant négatif”\Qm{47}}, Bulletin des sciences mathem. (2) vol. 10 (1886), and above all the paper \emph{“Sur quelques conséquences arithmétiques des formules de la théorie des fonctions elliptiques”\Qm{48}}, Acta mathem. vol. 5 (1884). In the latter work, distinctive representations are worked out for certain cubic combinations of the \(\vartheta\), which Kronecker had already found in another way (cf. Berl. Ber. of 1875). Finally, see Lipschitz’s note, \emph{Sur une formule de M. Hermite\Qm{49}}, Crelle’s Journ. vol. 100 (1886).}\Qt{47}{“Remarks on quadratic forms of negative determinant”}\Qt{48}{“On some arithmetic consequences of the formulas of the theory of elliptic functions”}\Qt{49}{“On a formula of Mr. Hermite”}.

\NFolio{II}{369}\SecHead{\SecMark{2-5-4-s3}{§ 3. The integral modular forms ξ₃, ξ₄ and √[3]Δ of level three. Their relation to the division values ℘λ, μ, ℘λ, μ'}}{§ 3.}{The integral modular forms \(\xi_3\), \(\xi_4\) and \(\sqrt[3]{\Delta}\) of level three. Their relation to the division values \(\wp_{\lambda, \mu}\), \(\wp_{\lambda, \mu}'\).}
At \(n=3\) too, the principles of \Go{en-2-5-4-s1}{§ 1} lead us to complete results, at least for modular forms belonging absolutely to level three. Since the polygon in this case has twelve double triangles, there can be integral modular forms of dimension \(-1\) on it, and they would be univalent. In any case, the polygon \(F_{12}\) has no exceptional points \(a\), \(b\), so the one zero of a form of this kind would have a position on \(F_{12}\) not fixed any further. \emph{For this very reason there can be only \Sp{two} linearly independent integral modular forms of level three of dimension \(-1\), and every integral modular form of level three of dimension \(-\nu\) can then be expressed as an integral homogeneous function of degree \(\nu\) in them.}

We now have two quantities of the required kind in the binary system of moduli \(\mathsf{A}_0\), \(\mathsf{A}_1\), which formula (2) \Go{en-f-II-355}{p. 355} gives for \(n=3\). An easy intermediate calculation gives the analytic representations of these quantities:
\[\mathsf{A}_0=\frac{2\pi}{\omega_2}\sum r^{\xi^2+3\xi\eta+3\eta^2}, \tag{1}\]
where \(\xi\), \(\eta\) are to run through all pairs of integers, and
\[\mathsf{A}_1=\frac{2\pi}{\omega_2}\sum r^{\frac{\xi^2+3\xi\eta+3\eta^2}{3}},\tag{2}\]
with the additional condition \(\xi\equiv 2\Mod{3}\). Arranging in ascending powers of \(r\) gives the following laws of formation for our moduli:
\[\mathsf{A}_0=\frac{2\pi}{\omega_2}\sum\chi(m)r^m, \tag{3}\]
\emph{where \(\chi(m)\) is the number of distinct representations of \(m\) by the form \(\xi^2+3\xi\eta+3\eta^2\) or by the equivalent form \(\xi^2+\xi\eta+\eta^2\)}, while for \(\mathsf{A}_1\) we have the expansion
\[\mathsf{A}_1=\frac{2\pi}{\omega_2}\sum\chi'(m)r^{\frac{m}{3}}, \quad m\equiv 1\Mod{3}, \tag{4}\]
\NFolio{II}{370}\emph{where \(\chi'(m)\) is half the total number of representations of the number \(m\) congruent to \(1\Mod{3}\) by the form \(\xi^2+\xi\eta+\eta^2\).} The initial terms of the power series expansions (3) and (4) are
\[\left\{\begin{aligned} \mathsf{A}_0 &= \frac{2\pi}{\omega_2}(1+6r+6r^3+6r^4+\cdots), \\ \mathsf{A}_1 &= \frac{2\pi}{\omega_2}\cdot 3r^{\frac{1}{3}}(1+r+2r^2+2r^4+\cdots). \end{aligned}\right. \tag{5}\]

From formulas (3) and (4) \Go{en-f-II-313}{p. 313} we calculate the action of the substitutions \(S\) and \(T\) on \(\mathsf{A}_0\), \(\mathsf{A}_1\) to be
\[\left\{\begin{array}{lrlrl} (S) & \mathsf{A}_0' &= \mathsf{A}_0, & \mathsf{A}_1' &= \varrho\mathsf{A}_1, \\ (T) & i\sqrt{3}\mathsf{A}_0' &= \mathsf{A}_0+2\mathsf{A}_1, & i\sqrt{3}\mathsf{A}_1' &= \mathsf{A}_0-\mathsf{A}_1, \end{array}\right. \tag{6}\]
bearing in mind only that in the cited formulas on \Go{en-f-II-313}{p. 313} the root of unity \(\varepsilon\) must in our case be replaced by \(\varepsilon^2\). Our moduli \(\mathsf{A}_\alpha\) are thus \emph{cogredient} with the two quantities \(\xi_3\), \(\xi_4\) that we found by differentiation in I, \Go{en-f-I-630}{p. 630}. \emph{But in fact we have the identities}
\[\mathsf{A}_0=\xi_3, \quad \mathsf{A}_1=\xi_4, \tag{7}\]
\emph{so we have already found the law of formation for the system of moduli \(\xi_3\), \(\xi_4\).} We could prove this by showing that \(\xi_3\), \(\xi_4\) are \emph{integral} modular forms. It is more convenient still to note that by I, \Go{en-f-I-630}{p. 630} the two expressions
\[\mathsf{A}_0^4+8\mathsf{A}_0\mathsf{A}_1^3, \quad \mathsf{A}_0^6-20\mathsf{A}_0^3\mathsf{A}_1^3-8\mathsf{A}_1^6\tag{8}\]
are invariant under both substitutions (6), and as such are integral modular forms of \emph{level one}. By their dimension in \(\omega_1\), \(\omega_2\), the two expressions (8) can differ from \(g_2\) and \(g_3\) only by constant factors. We determine these by substituting the special value \(\omega=i\infty\), and using (5) we get
\[\begin{gathered} \mathsf{A}_0^4+8\mathsf{A}_0\mathsf{A}_1^3=12g_2, \\ \mathsf{A}_0^6-20\mathsf{A}_0^3\mathsf{A}_1^3-8\mathsf{A}_1^6=216g_3, \end{gathered}\]
in full agreement with I, \Go{en-f-I-630}{p. 630} (7). In particular, then, the quotient of \(\mathsf{A}_0\) and \(\mathsf{A}_1\) is the same as that of \(\xi_3\) and \(\xi_4\), \emph{so we get a law of formation for the Hauptmodul \(\xi(\omega)\) of level three by writing it as the quotient of the series} (1), (2) \emph{or of} (3), (4). Next we find
\[\frac{12g_2}{\xi^4+8\xi}=\xi_4^4=\mathsf{A}_1^4,\]
so \(\xi_4\) and \(\mathsf{A}_1\) can in any event differ only by a multiplicative fourth root of unity. But this must be \NFolio{II}{371}unity itself, since the initial terms of the series expansions of \(\xi_4\) and \(\mathsf{A}_1\) agree\Fn{For \(\xi_4\), see I, \Go{en-f-I-618}{p. 618} (2) and 630 (5).}. This proves the exact identity of our two systems of moduli; instead of \(\mathsf{A}_0\), \(\mathsf{A}_1\) we will therefore go back to the customary notation \(\xi_3\), \(\xi_4\) for this binary system.

Let us add at once a few observations about the next lower dimensions \(-\nu\).

For \(\nu=2\) there are \emph{three} linearly independent integral modular forms on \(F_{12}\). We may take them first of all in the form \(\xi_3^2\), \(\xi_3\xi_4\), \(\xi_4^2\); on the other hand, \emph{the four division values belonging to \(n=3\)}, \(\wp_{\lambda\mu}\), also give us quantities of the desired kind, for which the identity
\[\wp_{01}+\wp_{10}+\wp_{11}+\wp_{12}=0\tag{9}\]
holds. There must accordingly be linear relations between the two sets of quantities, and the behavior under the substitution \(S\) readily gives us, in particular, the relations
\[\left\{\begin{aligned} \wp_{01} &= c_0\xi_3^2, \\ \wp_{10}+\varrho^2\wp_{11}+\varrho\wp_{12} &= c_1\xi_3\xi_4, \\ \wp_{10}+\varrho\wp_{11}+\varrho^2\wp_{12} &= c_2\xi_4^2. \end{aligned}\right. \tag{10}\]
The numerical factors on the right are easily found to be
\[c_0=\tfrac{1}{4}, \quad c_1=c_2=-1.\]
Check the value \(c_0\) from the series expansions; \(c_1\) and \(c_2\) then follow easily by applying the operations \(S\) and \(T\) to \(4\wp_{01}=\xi_3^2\) in a suitable order.

The identities (10) again have \emph{arithmetic consequences}, and these are simplest for the first relation (10). First, formula (3) \Go{en-f-II-12}{p. 12} gives
\[4\wp_{01}=\left(\frac{2\pi}{\omega_2}\right)^2\left\{1+12\sum_{m=1}^\infty\Phi_3(m)r^m\right\}, \tag{11}\]
where \(\Phi_3(m)\) is the sum of all divisors of \(m\) relatively prime to 3. On the other hand, start from formula (1) and put \(\xi_3\), by an easy intermediate calculation, in the form
\[\xi_3=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+3y^2}{4}}, \quad x\equiv y\Mod{2}, \tag{12}\]
where, as already indicated, we take all pairs of integers \(x\), \(y\) congruent modulo 2. By squaring \NFolio{II}{372}and arranging the terms in ascending powers, we get the theorem: \emph{If \(m\) is a positive integer, then the number of representations of \(4m\) in the form}
\[4m=x_1^2+x_2^2+3y_1^2+3y_2^2\tag{13}\]
\emph{by integers satisfying the conditions \(x_i\equiv y_i\Mod{2}\) is equal to twelve times the sum of all divisors of \(m\) relatively prime to \(3\)}\Fn{Incidentally, for any quadruple \(x_1\), \(x_2\), \(\ldots\) satisfying relation (13), the conditions \(x_i\equiv y_i\Mod{2}\) can be met, if necessary, by interchanging \(x_1\) and \(x_2\).}.

For \(\nu=3\) there are altogether four linearly independent integral modular forms on \(F_{12}\). We can form them either as the division values \(\wp_{\lambda\mu}'\) or as cubic combinations of \(\xi_3\), \(\xi_4\). The linear relations between these two sets of quantities follow easily from formula (8) \Go{en-f-II-20}{p. 20} together with I, \Go{en-f-I-630}{p. 630} (7). We will not dwell on this any longer, but turn at once to \(\nu=4\), where there is an integral modular form whose four zeros fall precisely at the four tetrahedral vertices of \(F_{12}\). We recognize at once the modular form \(\sqrt[3]{\Delta}\), which we already expressed in terms of \(\xi_3\), \(\xi_4\) in I, \Go{en-f-I-630}{p. 630}. The important point is that the forms of the preceding chapter now let us derive \emph{a simple law of formation for \(\sqrt[3]{\Delta}\)}; let us take a somewhat wider view on this occasion.

For the systems of \(\frac{n+1}{2}\) and \(\frac{n-1}{2}\) moduli set up for \(n=4h+3\) in \Go{en-2-5-3-s9}{§ 9} of the preceding chapter (\Go{en-f-II-351}{p. 351} ff.) under case I there, only the \emph{one} quadratic form \(\xi^2+3\xi\eta+3\eta^2\) enters when \(n=3\). All systems of odd dimension become binary here and are cogredient with the first of them, the system of the \(\mathsf{A}_\alpha\) just considered. \emph{The systems of even dimension each consist of just one quantity, and they are all cogredient with the first of these, \(z_1\), which, by} (1) \emph{and} (2) \Go{en-f-II-313}{p. 313}, \emph{undergoes the substitutions}\Fn{Recall that in the cited formula \(\varepsilon^2\) is to be taken in place of \(\varepsilon\).}:
\[(S)\quad z_1'=\varrho z_1, \quad (T)\quad z_1'=z_1. \tag{14}\]
Now these are precisely the substitutions for \(\sqrt[3]{\Delta}\) as well, so that any one of our individual moduli \(z_1\), \(x_1\), \(\ldots\), when divided by \(\sqrt[3]{\Delta}\), belongs to \emph{level one}, and, as one readily proves, is an \emph{integral} modular form. The quantities \(z_1\), \(x_1\), \(v_1\), \(\ldots\) can therefore be written in the form \NFolio{II}{373}\[\sqrt[3]{\Delta}\cdot G(g_2, g_3), \tag{15}\]
where \(G(g_2, g_3)\) is an integral rational function of its arguments, whose dimension in \(\omega_1\), \(\omega_2\) we can read off at once from that of \(z_1\), \(x_1\) etc. Now formulas (3) \Go{en-f-II-355}{p. 355} give two series \(z_1\), but both must vanish identically, since \(G\) would have dimension \(+2\) in this case. We also have four series \(x_1\) from (5) \Go{en-f-II-355}{p. 355}; each that does not vanish identically must represent \(\sqrt[3]{\Delta}\) up to a numerical factor. If, for example, we take the first formula (5) \Go{en-f-II-355}{p. 355}, whose right-hand side is considerably simplified because \(z_1\) vanishes identically, \emph{we do indeed get the following analytic representation of \(\sqrt[3]{\Delta}\):}
\[6\sqrt[3]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^4\sum\xi^3r^{\frac{\xi^2+3\xi\eta+3\eta^2}{3}}, \quad \xi\equiv 2\Mod{3}. \tag{16}\]
For if we arrange the right-hand side of (16) in ascending powers of \(r\), we find the initial terms
\[\sqrt[3]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^4r^{\frac{1}{3}}(1-8r+20r^2+*-70r^4+\cdots). \tag{17}\]
This proves, first, that the series (16) is not identically zero and, second, that the numerical factor on the left-hand side of (16) was fixed correctly.

We might now go on to consider the binary systems \(y_\alpha\), \(w_\alpha\) etc., and ask in particular how to characterize their integral rational expressions in \(\xi_3\), \(\xi_4\) more precisely from the standpoint of invariant theory, since all these systems are cogredient with \(\xi_3\), \(\xi_4\); but we will not go further into these matters here.

\SecHead{\SecMark{2-5-4-s4}{§ 4. The modular forms √[6]Δ, yα adjoint to level three. A second representation of the Hauptmodul ξ(ω)}}{§ 4.}{The modular forms \(\sqrt[6]{\Delta}\), \(y_\alpha\) adjoint to level three. A second representation of the Hauptmodul \(\xi(\omega)\).}
For \(n=3\) we must now also consider formulas (1) ff. \Go{en-f-II-357}{p. 357}, for which we again need only a single quadratic form, namely \(2\xi^2+6\xi\eta+6\eta^2\). But these systems of quantities \(\mathsf{A}_\alpha\), \(z_\alpha\) etc. are as yet only adjoint to level three; normalizing with \(\sqrt{\Delta}\) will bring them back to this level in the absolute sense. We again get binary systems and individual moduli in alternation; let us begin with the latter.

The integral modular form \(z_1\), which stands by itself, belongs as such to \NFolio{II}{374}level six and is of dimension \(-2\); the substitutions \(S\) and \(T\) act on it as follows:
\[(S)\quad z_1'=-\varrho^2z_1, \quad (T)\quad z_1'=-z_1. \tag{1}\]
If this \(z_1\) really does exist, then \(z_1^6\) will be an integral modular form of level one that vanishes at \(\omega=i\infty\). For by (1) the series expansion of \(z_1\) will begin with a power \(r^{m+\frac{1}{6}}\), where \(m\) is an integer \(\geqq 0\). But \(z_1^6\) has dimension \(-12\) and so is identical to \(\Delta\) up to a constant factor, since by \Go{en-f-II-77}{p. 77} an integral modular form of level one that vanishes at \(\omega=i\infty\) always has \(\Delta\) as a factor. Now under the summation conditions
\[\xi\equiv 2\Mod{3}, \quad \eta\equiv 1\Mod{2}\tag{2}\]
we do in fact have the identity
\[\sum(-1)^\xi\xi\cdot r^{\frac{\xi^2+3\xi\eta+3\eta^2}{6}}=3r^{\frac{1}{6}}(1-4r+2r^2+\cdots),\]
so this series cannot vanish identically: \emph{\(z_1\) is thus identical to \(\sqrt[6]{\Delta}\) up to a numerical factor, and, more precisely, we get for \(\sqrt[6]{\Delta}\) the expansion}
\[3\sqrt[6]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^2\sum(-1)^\xi\xi\cdot r^{\frac{\xi^2+3\xi\eta+3\eta^2}{6}}\tag{3}\]
\emph{with the initial terms}
\[\sqrt[6]{\Delta}=\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{6}}(1-4r+2r^2+8r^3-5r^4+\ldots). \tag{4}\]

This result leads to an important derivation concerning \(\sqrt[24]{\Delta}\) that we will draw on repeatedly below. Notice that our present \(z_1\), or in other words \(\sqrt[6]{\Delta}\), becomes the quantity \(z_1\) given by formula (3) \Go{en-f-II-281}{p. 281} only after division by \(\sqrt{\Delta}\). Thus if we set \(n=3\) in that formula, we get the relation
\[\frac{\sqrt[6]{\Delta}}{\sqrt{\Delta}}=\sqrt{\frac{2\pi}{\omega_2}}\frac{1}{\sqrt[8]{\Delta^3}}\sum_{m=-\infty}^\infty(-1)^mr^{\frac{(6m+1)^2}{24}}.\]
A little simplification then gives the \emph{series expansion of the} 24th \emph{root of the discriminant \(\Delta\):}
\[\sqrt[24]{\Delta}=\sqrt{\frac{2\pi}{\omega_2}}\sum_{m=-\infty}^\infty(-1)^mr^{\frac{(6m+1)^2}{24}}. \tag{5}\]
The initial terms of this expansion are \NFolio{II}{375}\[\sqrt[24]{\Delta}=\sqrt{\frac{2\pi}{\omega_2}}r^{\frac{1}{24}}(1-r-r^2+r^5+r^7-r^{12}-r^{15}+\cdots)\FnM \tag{6}\]\FnT{Incidentally, the series (6) for \(\sqrt[24]{\Delta}\), already derived in Jacobi’s Fundamenta (article 66), follows at once from Kiepert’s series given on p. 329 by taking the special value \(u=0\).}

The series expansions in question correspond, in the sense of the preceding chapter, to the number \(p=1\) and therefore to the original \(X_\alpha(u)\). Thus, as we said earlier (cf. (3) \Go{en-f-II-352}{p. 352}), no moduli \(\mathsf{A}_\alpha\) will come in here, and the three systems of the \(y_\alpha\) are essentially identical. Let us, then, take up, say, the system \(y_0\), \(y_1\) given for \(n=3\) by the second series (3) \Go{en-f-II-357}{p. 357} and look at this one at least a little more closely. We calculate the initial terms to be
\[y_0=-6\left(\frac{2\pi}{\omega_2}\right)^3r^{\frac{1}{2}}, \quad y_1=\left(\frac{2\pi}{\omega_2}\right)^3r^{\frac{1}{6}}, \tag{7}\]
so the two quotients
\[\frac{y_1}{\sqrt[6]{\Delta}}, \quad -\frac{y_0}{2\sqrt[6]{\Delta}}\tag{8}\]
are also \emph{integral} modular forms; here we need only note that the two quantities (8) do not become infinite at \(\omega=i\infty\) and transform linearly under \(S\) and \(T\). Now the two quotients (8) belong absolutely to level three, and since they also have dimension \(-1\), they are integral linear functions of \(\xi_3\), \(\xi_4\). \emph{In fact we have the identities}
\[\frac{y_1}{\sqrt[6]{\Delta}}=\xi_3, \quad -\frac{y_0}{2\sqrt[6]{\Delta}}=\xi_4, \tag{9}\]
as we see from the initial terms of the series expansions.

The \(y_\alpha\) we have here are identical, up to normalization factors, to the moduli given by formulas (4) \Go{en-f-II-281}{p. 281}. Thus if we put \(n=3\) into this formula and then take the quotient of the two \(y_\alpha\), we get, using (9), the following \emph{new representation for the Galois Hauptmodul \(\xi(\omega)\)}\Fn{This is the representation of \(\xi(\omega)\) that Mr. Klein gave in his lectures in connection with the “Normalcurven.” Cf. also “Ikos.” p. 133 (21\textsuperscript{b}); only the \(\xi\) used there is the same as our \(-2\xi^{-1}\).}:
\[\xi(\omega)=\frac{2\sum\limits_{-\infty}^\infty(-1)^m(6m+1)r^{\frac{(6m+1)^2}{24}}}{3\sum\limits_{-\infty}^\infty(-1)^m(2m+1)r^{\frac{3(2m+1)^2}{8}}}. \tag{10}\]

\NFolio{II}{376}\SecHead{\SecMark{2-5-4-s5}{§ 5. The integral modular forms of level four. Representations for √[4]Δ and the Galois Hauptmodul μ(ω)}}{§ 5.}{The integral modular forms of level four. Representations for \(\sqrt[4]{\Delta}\) and the Galois Hauptmodul \(\mu(\omega)\).}
At level four, too, let us begin with the modular forms that belong to it in the absolute sense. Integral modular forms of dimension \(-1\) on the polygon \(F_{24}\) will be \emph{bivalent}; we recognize at once in
\[\frac{2\pi}{\omega_2}\vartheta_0^2, \quad \frac{2\pi}{\omega_2}\vartheta_2^2, \quad \frac{2\pi}{\omega_2}\vartheta_3^2\tag{1}\]
three linearly independent integral modular forms, and thus in
\[\frac{2\pi}{\omega_2}(\alpha_0\vartheta_0^2+\alpha_2\vartheta_2^2+\alpha_3\vartheta_3^2)\tag{2}\]
the most general integral modular form of dimension \(-1\) of the polygon \(F_{24}\). In the sense of our general discussion in I, \Go{en-f-I-558}{p. 558} ff., the three forms (1) map the polygon \(F_{24}\) onto a plane curve of order two, \(C_2\), with (5) \Go{en-f-II-30}{p. 30} as its equation. The two zeros of form (2) then correspond to the two points where the straight line we get in the plane of \(C_2\) by setting (2) equal to zero meets the curve. \emph{Above all, though, every integral modular form belonging to level four in the absolute sense is an integral rational homogeneous function of the three quantities} (1); using relation (5) \Go{en-f-II-30}{p. 30}, we can eliminate from the expression for this function all powers of any one of the quantities (1) with exponent \(>2\).

We could now once again relate the quadratic combinations of the moduli (1) linearly to the \(\wp\) division values of order four, and in particular we could again draw arithmetic conclusions from the relations that emerge. We will not go further into this, and of all the \(\infty^7\) integral modular forms of dimension \(-3\) we will consider only the one whose six zeros fall at the six octahedral vertices of \(F_{24}\). The substitutions \(S\) and \(T\) must transform this modular form into itself up to a constant factor, and as we can see at once, we are dealing here with \(\sqrt[4]{\Delta}\). For the sake of uniformity, we want to give a simple law of formation for this root of the discriminant as well.

To do this, note that the systems of \(\frac{n+1}{2}\) moduli set up on \Go{en-f-II-357}{p. 357} of the preceding chapter for odd \(n\) again give, for \(n=1\), only single quantities, each of which gives an integral modular form of level one when normalized with either \(\sqrt[4]{\Delta}\) or \(\sqrt[4]{\Delta^3}\). Take in particular the form \(y_0\) of dimension \(-3\). \NFolio{II}{377}After normalization it gives a form of level one of dimension \(-6\) or \(-12\). Of these two cases it must be the latter, since the form of level one in question vanishes at \(\omega=i\infty\) and so has \(\Delta\) as a factor. As it has dimension \(-12\), it is then directly proportional to \(\Delta\), so \(y_0\) itself is identical to \(\sqrt[4]{\Delta}\) up to a constant factor. We determine this factor in the usual way and make a slight change to simplify the series expansion of \(y_0\). \emph{This gives, as the analytic law of formation for the fourth root of the discriminant,}
\[\sqrt[4]{\Delta}=-\frac{1}{2}\left(\frac{2\pi}{\omega_2}\right)^3\sum_{\xi,\eta}(-1)^{\xi}\xi^2\cdot r^{\frac{\xi^2+\eta^2}{4}},\quad \xi+\eta\equiv 1\Mod{2}, \tag{3}\]
\emph{where \(\xi\), \(\eta\) are to run through all pairs of integers incongruent modulo \(2\).} We have tacitly assumed here that the series (3) does not vanish identically; to prove that it really does not, rearrange the series in ascending powers of \(r\).

On the other hand, we could also have derived formula (3) from the following \emph{representation of the eighth root of the discriminant}:
\[\sqrt[8]{\Delta}=\frac{\pi}{\omega_2}\sqrt{\frac{2\pi}{\omega_2}}\sum(-1)^{\frac{\eta-1}{2}}\eta\cdot r^{\frac{\eta^2}{8}}, \tag{4}\]
\emph{where \(\eta\) is to run through all odd integers.} Formula (4) follows directly from the first formula (4) in I, \Go{en-f-I-161}{p. 161}: differentiate that equation with respect to \(u\), then set \(u=0\) and use the second equation (2) in I, \Go{en-f-I-160}{p. 160}.

But this, above all, is the place to give analytic representations for the \emph{Hauptmodul of level four} \(\mu(\omega)\) and the forms \(\mu_3\), \(\mu_4\) that we derived from it by differentiation in I (cf. I, \Go{en-f-I-632}{p. 632}). The systems of moduli (8) \Go{en-f-II-359}{p. 359} give us such representations if we take \(n=2\). These systems of moduli are of dimension \(-2\), and in particular the second of them is given by
\[z_\alpha=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{\xi,\eta}(-1)^{\frac{\eta-1}{2}}\eta\cdot r^{\frac{2\xi^2+\eta^2}{8}},\tag{5}\]
with the summation conditions
\[\xi\equiv-\alpha,\quad \eta\equiv 1\Mod{2}. \tag{6}\]
To show that this system of moduli \(z_0\), \(z_1\) does not drop out through the identical vanishing of the series (5), work out \NFolio{II}{378}the initial terms of the series (5) after arranging them in ascending powers. Here we find
\[\left\{\begin{aligned} z_0&=2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{8}}(1-r-6r^2+5r^3+\cdots),\\ z_1&=4\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{3}{8}}(1-3r+r^2+2r^3+\cdots). \end{aligned}\right. \tag{7}\]

From (5) and (6) \Go{en-f-II-314}{p. 314} we read off the behavior of \(z_0\), \(z_1\) under \(S\) and \(T\):
\[\left\{\begin{array}{lrr} (S) & z_0'=\frac{1+i}{\sqrt{2}}z_0, & z_1'=\frac{-1+i}{\sqrt{2}}z_1, \\ (T) & -\sqrt{2}z_0'=z_0+z_1, & -\sqrt{2}z_1'=z_0-z_1. \end{array}\right. \tag{8}\]
Comparison with I, \Go{en-f-I-632}{p. 632} (14) shows \emph{that the \(z_0\), \(z_1\) are cogredient with the earlier moduli \(\mu_3\), \(\mu_4\).} Once again, a short form-theoretic argument readily establishes the identity of the two systems. This time, for example, we can argue as follows:

Since \(z_0\), \(z_1\) are reproduced linearly under \(S\) and \(T\), the modular form adjoint to level four
\[a_0z_0+a_1z_1, \tag{9}\]
which we build from \(z_0\), \(z_1\) using two parameters \(a\), will vanish at \emph{all} six octahedral vertices of the closed surface \(F_{24}\), to order \(\frac{1}{2}\) at each; for by (7) it is proportional to \(r^{\frac{1}{8}}\) at \(\omega=i\infty\). Thus three of the four zeros of (9) lie at those octahedral vertices, so only \emph{one} can move with \(a_0\), \(a_1\). The quotient of two distinct combinations (9) is therefore a Hauptmodul of level four, and in particular there must be a representation of \(\mu(\omega)\) of the form
\[\mu(\omega)=\frac{a_0z_0+a_1z_1}{b_0z_0+b_1z_1}. \tag{10}\]
To determine the \(a\), \(b\), note that the quotient \(\frac{z_0}{z_1}\) becomes infinite at \(\omega=i\infty\) just as \(\mu\) does, and in exactly the same way (cf. I, \Go{en-f-I-614}{p. 614} formula (6)); so \(b_0=0\), \(a_0=b_1\). But since the effect of \(S\) on the quotient of the \(z\) is the same as on \(\mu\), we must have \(a_1=0\). \emph{The Hauptmodul \(\mu(\omega)\) is therefore identical to the quotient \(z_0:z_1\), so (5) gives us a first law of formation for \(\mu(\omega)\).}

Note next that by I, \Go{en-f-I-633}{p. 633} (15) the expression \(z_0z_1(z_0^4-z_1^4)\) must be an integral modular form of \emph{level one}, since the \(z_\alpha\) are cogredient with \(\mu_3\), \(\mu_4\). Since \(z_0z_1(z_0^4-z_1^4)\) also vanishes at \NFolio{II}{379}\(\omega=i\infty\), this expression is identical to \(\Delta\) up to a numerical factor, which we easily determine from (7) to be \(2^7\). From the formula just proved, and using the third formula (15) in I, \Go{en-f-I-633}{p. 633}, we get at the same time the identity
\[\frac{2^7\Delta}{\mu(\mu^4-1)}=z_1^6=(2\mu_4)^6,\]
so \(z_1\) is identical to \(2\mu_4\) up to a sixth root of unity. But this root of unity is 1 itself, since the initial terms of the series expansions of \(z_1\) and \(2\mu_4\) agree. \emph{The integral modular forms \(z_0\), \(z_1\) are thus exactly the moduli \(2\mu_3\), \(2\mu_4\) of our earlier theory.}

Note also that, up to a common numerical factor, the two \(z\) we are working with here are the very ones to which representation (2) \Go{en-f-II-290}{p. 290} applied. \emph{We thus get a second representation of the Galois Hauptmodul \(\mu\) of level four}\Fn{Cf. “Ikos.” p. 132 (19).}:
\[\mu(\omega)=r^{-\frac{1}{4}}\cdot\frac{\vartheta_3(0,r^2)}{\vartheta_3(\omega\pi,r^2)}=\frac{\sum_{m=-\infty}^{+\infty}r^{m^2}}{\sum_{m=-\infty}^{+\infty}r^{\frac{(2m-1)^2}{4}}}. \tag{11}\]

Because the combination (9) has \emph{one} movable zero, \(z_0\), \(z_1\) could be put to a distinctive use in giving integral rational representations of integral modular forms of level four in general. We will not go further into that here, however, nor will we discuss the further systems of moduli of level four cogredient with \(z_0\), \(z_1\) that the general approaches of the preceding chapter supply.

\SecHead{\SecMark{2-5-4-s6}{§ 6. The two digredient binary systems zα of dimension -2 for n=5}}{§ 6.}{The two digredient binary systems \(z_\alpha\) of dimension \(-2\) for \(n=5\).}
As we go on to \(n=5\), for the first time we forgo a general discussion of the forms of dimension \(-1\) that belong to this level in the absolute sense. The reason is that among the analytically defined moduli immediately at our disposal there are none of the kind we have in mind. It would no doubt be easy enough to construct them from the \(\wp\) division values; for now, however, we turn at once to specializing the general setups (1) ff. \Go{en-f-II-357}{p. 357} to \(n=5\), and within \NFolio{II}{380}these systems of moduli we shall in fact find all the quantities that occupied us at level five in I.

For \(n=5\), \emph{two} distinct classes of forms enter into the series expansions cited for the first time. Their reduced forms are \((2,2,3)\) and \((1,0,5)\). For our series expansions, however, we shall use the equivalent forms in their place:
\[\left\{\begin{aligned} f(\xi,\eta)&=2\xi^2+10\xi\eta+15\eta^2,\\ f'(\xi,\eta)&=6\xi^2+10\xi\eta+5\eta^2.\end{aligned}\right. \tag{1}\]
Halving the first coefficient of each form gives \(p=1\) and \(p=3\). The corresponding rule (6) on \Go{en-f-II-358}{p. 358} therefore tells us: \emph{The systems belonging to the form \(f\) are to be normalized to moduli of level five by the additional factor \(\sqrt[4]{\Delta}\), but the systems of moduli for the quadratic form \(f'\) by \(\sqrt[4]{\Delta^3}\).}

The setups (1), (2) \Go{en-f-II-357}{p. 357} now give, for the quadratic forms (1), a total of two ternary systems of the \(\mathsf{A}_\alpha\) and four binary systems of the \(z_\alpha\) (if we mean to deal with only the two lowest dimensions). A closer look, however, shows that the six systems just listed reduce to only \emph{three} distinct ones. The \(\mathsf{A}_\alpha\) will have expansions in powers of \(r\) with exponents \(\frac{\varkappa}{20}\); let \(\varkappa_1\) and \(\varkappa_2\), in particular, be the smallest numbers \(\varkappa\) that occur in the first and second systems of the \(\mathsf{A}_\alpha\), respectively. Then
\[\frac{\varkappa_1}{20}+\frac{1}{4}=\frac{\varkappa_1+5}{20},\quad \frac{\varkappa_2}{20}+\frac{3}{4}=\frac{\varkappa_2+15}{20}\]
must be fractions with denominator 5. The smallest possible numerical values are therefore \(\varkappa_1=3\), \(\varkappa_2=1\), since these numbers must be positive. Thus at each of the twelve icosahedral vertices of the closed surface \(F_{60}\) the first system of the \(\mathsf{A}_\alpha\) will have a zero of order \(\frac{3}{4}\) and the second a zero of order \(\frac{1}{4}\). Now a form
\[c_0\mathsf{A}_0+c_1\mathsf{A}_1+c_2\mathsf{A}_2\tag{2}\]
has a total of 5 zeros on \(F_{60}\). So if we form (2) in the first system, \(5-9=-4\) moving zeros would be left, while in the second system \(5-3=2\) would be left. And indeed the calculation shows that the series \(\mathsf{A}_\alpha\) for the form \(f\) vanish identically, \emph{whereas \(f'\) gives us a ternary system with two moving zeros;} we shall look more closely at this system below.

\NFolio{II}{381}For the \(z_\alpha\) we follow exactly the same argument up to the determination of \(\varkappa_1=3\) and \(\varkappa_2=1\). What now matters is that a modular form of dimension \(-2\) has ten zeros on \(F_{60}\). A single system \(z_1\), \(z_2\) supplied by \(f(\xi,\eta)\) would then clearly give, in
\[c_1z_1+c_2z_2,\tag{3}\]
a modular form with \emph{one} moving zero, while a system of the \(z_\alpha\) belonging to \(f'(\xi,\eta)\) would give a form (3) with \emph{seven} zeros, provided that terms with \(\varkappa_1=3\) and \(\varkappa_2=1\) actually occur in the series expansions. But systems of moduli \(z_\alpha\) in which these terms are missing cannot occur at all. For example, for \(f'\) the next smallest number would be \(\varkappa_2=5\), and the corresponding modular form (3) would have to vanish to order \(\frac{5}{4}\) at each of the 12 icosahedral vertices, which contradicts its valence of 10. Finally, if there were \emph{two} distinct cogredient systems of the \(z_\alpha\) for \(f(\xi,\eta)\) [or for \(f'(\xi,\eta)\)], they could be combined into a new system of the \(z_\alpha\) missing the term with \(\varkappa_1=3\). But as we have just seen, no such system can exist. \emph{So we are left with only two binary systems of dimension \(-2\), one, \(z_\alpha\), for the quadratic form \(f(\xi,\eta)\), and a second, which we may distinguish by writing \(z_\alpha'\), corresponding to the form \(f'(\xi,\eta)\).}

We can give the first system by the two series
\[z_\alpha=\left(\frac{2\pi}{\omega_2}\right)^2\sum(-1)^{\xi}\eta\cdot r^{\frac{2\xi^2+10\xi\eta+15\eta^2}{20}}\tag{4}\]
with the summation conditions
\[\xi\equiv-\alpha\Mod{5},\quad \eta\equiv 1\Mod{2}.\]
From the initial terms
\[\left\{\begin{aligned} z_1&=-2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{7}{20}}(1-4r+3r^2+\cdots),\\ z_2&=+2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{3}{20}}(1-3r-r^2+\cdots)\end{aligned}\right. \tag{5}\]
we see that the series (4) do not in fact vanish identically. But we could already have drawn the same conclusion from the form
\[z_\alpha=(-1)^{\alpha+1}\cdot 2i\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot r^{\frac{\alpha^2}{10}}\vartheta_1(\alpha\omega\pi,r^5)\tag{6}\]
or its expansion
\[z_\alpha=(-1)^{\alpha}2\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{(10m+5-2\alpha)^2}{40}}.\tag{7}\]
\NFolio{II}{382}These representations of our system of moduli follow from the general formulas (2), (3) \Go{en-f-II-281}{p. 281}.

For the quadratic form \(f'\), the substitution \(\xi=\xi'\), \(\eta=-\xi'+\eta'\) takes us to the principal form \((1,0,5)\), and we can then define the system of moduli \(z_\alpha'\) in the simplest way by
\[z_\alpha'=\left(\frac{2\pi}{\omega_2}\right)^2\sum(-1)^{\xi}\xi\cdot r^{\frac{\xi^2+5\eta^2}{20}}\tag{8}\]
with the summation conditions
\[\xi\equiv-\alpha\Mod{5},\quad \xi+\eta\equiv 1\Mod{2}.\]
Again we see that these series do not vanish identically from the initial terms of the expansions arranged in ascending powers of \(r\):
\[\left\{\begin{aligned} z_1'&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{20}}(1+10r-12r^2+8r^3+\cdots),\\ z_2'&=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{9}{20}}(7+6r-3r^2-30r^3+\cdots). \end{aligned}\right. \tag{9}\]

To normalize our \(z_\alpha\), \(z_\alpha'\) to modular forms of level five, we write
\[2\zeta_1=-z_1\sqrt[4]{\Delta},\quad 2\zeta_2=+z_2\sqrt[4]{\Delta} \tag{10}\]
and
\[\eta_1=z_2'(\sqrt[4]{\Delta})^3,\quad \eta_2=z_1'(\sqrt[4]{\Delta})^3. \tag{11}\]
The advantages of this particular choice of notation will soon appear. To derive the action of \(S\) and \(T\) on the \(\zeta_\alpha\), \(\eta_\alpha\) from the general formulas (1), (2) \Go{en-f-II-313}{p. 313}, we must take the respective numerical values \(p=1\) and \(p=3\) into account in the usual way. \emph{A short calculation gives us the action of \(S\) and \(T\) on the \(\zeta_\alpha\):}
\[(S)\quad \zeta_1'=\varepsilon^3\zeta_1,\quad \zeta_2'=\varepsilon^2\zeta_2, \tag{12}\]
\[(T)\quad \left\{\begin{aligned} \sqrt{5}\zeta_1'&=+(\varepsilon-\varepsilon^4)\zeta_1-(\varepsilon^2-\varepsilon^3)\zeta_2,\\ \sqrt{5}\zeta_2'&=-(\varepsilon^2-\varepsilon^3)\zeta_1-(\varepsilon-\varepsilon^4)\zeta_2; \end{aligned}\right. \tag{13}\]
\emph{for the system of the \(\eta_\alpha\) we have the corresponding two substitutions:}
\[(S)\quad \eta_1'=\varepsilon\eta_1,\quad \eta_2'=\varepsilon^4\eta_2, \tag{14}\]
\[(T)\quad \left\{\begin{aligned} \sqrt{5}\eta_1'&=-(\varepsilon^2-\varepsilon^3)\eta_1-(\varepsilon-\varepsilon^4)\eta_2,\\ \sqrt{5}\eta_2'&=-(\varepsilon-\varepsilon^4)\eta_1+(\varepsilon^2-\varepsilon^3)\eta_2. \end{aligned}\right. \tag{15}\]
Once again, then, we have the case of two \emph{digredient} systems of level five that occupied us in the preceding part (\Go{en-f-II-139}{p. 139} ff.). Thanks to the notation chosen in (10) and (11), the present formulas agree exactly with (4) \Go{en-f-II-139}{p. 139}.

\NFolio{II}{383}Finally, let us sum up what follows directly from what we have just done: \emph{The \(\zeta_\alpha\) have dimension \(-5\) and the \(\eta_\alpha\) dimension \(-11\). Of the 25 zeros of an arbitrary form \((c_1\zeta_1+c_2\zeta_2)\) only one is moving; the remaining 24 lie two at each of the twelve icosahedral vertices of \(F_{60}\). Of the 55 zeros of the form \((c_1\eta_1+c_2\eta_2)\), seven in all are moving, while the remaining 48 lie four at each of the twelve icosahedral vertices.} These statements will be the foundation for our further reasoning.

\SecHead{\SecMark{2-5-4-s7}{§ 7. Analytic laws of formation for the Galois Hauptmodul ζ(ω). Expressing the ηα in terms of the ζα}}{§ 7.}{Analytic laws of formation for the Galois Hauptmodul \(\zeta(\omega)\). Expressing the \(\eta_\alpha\) in terms of the \(\zeta_\alpha\).}
The moduli \(\zeta_1\), \(\zeta_2\) defined in the preceding section are \emph{cogredient} with the \(\zeta_3\), \(\zeta_4\) of I, \Go{en-f-I-631}{p. 631}. Here again it is easy to prove in the usual way that the two systems are identical. Since \(c_1\zeta_1+c_2\zeta_2\) has only \emph{one} moving zero on \(F_{60}\), the Hauptmodul \(\zeta(\omega)\) of level five has the representation
\[\zeta(\omega)=\frac{c_1\zeta_1+c_2\zeta_2}{d_1\zeta_1+d_2\zeta_2}. \tag{1}\]
Now at \(\omega=i\infty\) the quotient \(\zeta_1:\zeta_2\) vanishes like \(r^{\frac{1}{5}}\); by I, \Go{en-f-I-614}{p. 614} (6), this is just the approximate value of \(\zeta\) at \(\omega=i\infty\), so in (1) we have \(c_2=0\) and \(c_1=d_2\). Moreover, since \(\zeta\) and \(\zeta_1:\zeta_2\) both acquire the factor \(\varepsilon\) when we apply \(S\), we must have \(d_1=0\). \emph{Thus \(\zeta(\omega)\) is the quotient of \(\zeta_1\) and \(\zeta_2\), so for the Galois Hauptmodul \(\zeta(\omega)\) we have the analytic representations}\Fn{Mr. Klein first gave this representation of \(\zeta(\omega)\) by the function \(\vartheta_1\) in the note \emph{Über gewisse Teilwerte der \(\vartheta\)-Function,} Math. Ann. vol. 17 (1881).}:
\[\zeta(\omega)=r^{-\frac{3}{10}}\cdot\frac{\vartheta_1(\omega\pi,r^5)}{\vartheta_1(2\omega\pi,r^5)}, \tag{2}\]
\[\zeta(\omega)=r^{\frac{1}{5}}\cdot\frac{\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{5m^2+3m}{2}}}{\sum_{m=-\infty}^{\infty}(-1)^mr^{\frac{5m^2+m}{2}}}. \tag{3}\]

A further calculation now shows that at \(\omega=i\infty\) the new \(\zeta_1\), \(\zeta_2\) have the same initial terms in their expansions in \(r\) as the \(\zeta_3\), \(\zeta_4\) constructed in I, namely: \NFolio{II}{384}\[\zeta_1=\left(\frac{2\pi}{\omega_2}\right)^5r^{\frac{3}{5}},\quad \zeta_2=\left(\frac{2\pi}{\omega_2}\right)^5r^{\frac{2}{5}}. \tag{4}\]
\emph{The exact identity of the two systems} is then proved by noting that, by a familiar intermediate argument, the icosahedral form \(f\) evaluated at \(\zeta_1\), \(\zeta_2\) must be identical to \(-\Delta^5\), and that this is also the value of \(f(\zeta_3,\zeta_4)\).

The two forms \(\zeta_1\), \(\zeta_2\) of dimension \(-5\), with the help of the discriminant \(\Delta\), are particularly well suited to giving an integral rational representation of every integral modular form of level five. Suppose, for example, that \(Z(\omega_1,\omega_2)\) is an integral modular form of level five of dimension \(-\nu\). It will then have a total of \(5\nu\) zeros on \(F_{60}\), counted with multiplicity. Now the expression \((a\zeta_1+b\zeta_2)\) had only \emph{one} moving zero left, so let us form the \(5\nu\) expressions \((a_i\zeta_1+b_i\zeta_2)\) that vanish at the \(5\nu\) zeros of \(Z(\omega_1,\omega_2)\). Then the quotient of
\[\prod_{i=1}^{5\nu}(a_i\zeta_1+b_i\zeta_2)\text{ and }Z(\omega_1,\omega_2)\tag{5}\]
will clearly be an \emph{integral} modular form of level five, since it nowhere becomes infinite on \(F_{60}\). Moreover, this modular form has dimension \(-24\nu\), and its \(120\nu\) zeros are distributed among the twelve icosahedral vertices, \(10\nu\) at each. There is only \emph{one} modular form of this kind, namely \(\Delta^{2\nu}\); \emph{so we get the following representation of \(Z\):}
\[Z(\omega_1,\omega_2)=\frac{\prod_{i=1}^{5\nu}(a_i\zeta_1+b_i\zeta_2)}{\Delta^{2\nu}}. \tag{6}\]

If \(Z\) itself vanishes to a certain order at all 12 icosahedral vertices, some factors in the numerator of (6) can be combined into a power of \(\Delta\), which can then be canceled against the denominator. This is what happens when we use rule (6) to express our two moduli \(\eta_1\), \(\eta_2\) in terms of \(\zeta_\alpha\). For each \(\eta_\alpha\), its seven free zeros call for a product of seven factors \((a\zeta_1+b\zeta_2)\). This product has dimension \(-35\) and vanishes to order 14 at each of the twelve icosahedral vertices. If we divide the product by \(\Delta^2\), we get a quotient of dimension \(-11\) with 4 fixed zeros at each vertex. Thus, for suitable integral homogeneous expressions \(f_1\) and \(f_2\) of degree 7 in \(\zeta_1\), \(\zeta_2\), there must be representations of \(\eta_1\), \(\eta_2\) as follows:
\[\eta_1=\frac{f_1(\zeta_1,\zeta_2)}{\Delta^2},\quad \eta_2=\frac{f_2(\zeta_1,\zeta_2)}{\Delta^2}. \tag{7}\]

\NFolio{II}{385}The \(f_\alpha\) are extremely easy to determine. First, \(f_1\) can contain only terms \(\zeta_1^{\varkappa}\zeta_2^{7-\varkappa}\) that acquire the factor \(\varepsilon\) under the substitution \(S\). From the way \(\zeta_1\), \(\zeta_2\) behave under \(S\), we see that \(\varkappa\) must therefore satisfy the congruence
\[3\varkappa+2(7-\varkappa)\equiv 1\Mod{5},\]
so that \(\varkappa\equiv 2\Mod{5}\) and only the two terms \(\zeta_1^7\), \(\zeta_1^2\zeta_2^5\) occur. Treating \(\eta_2\) in the same way, we set
\[\Delta^2\eta_1=a\zeta_1^7+b\zeta_1^2\zeta_2^5,\quad \Delta^2\eta_2=c\zeta_1^5\zeta_2^2+d\zeta_2^7,\]
which in terms of the original \(z_\alpha'\), \(z_\alpha\) can be rewritten as
\[2^7\Delta z_2'=-az_1^7+bz_1^2z_2^5,\quad 2^7\Delta z_1'=-cz_1^5z_2^2+dz_2^7.\]
We use the series expansions to determine the constants \(a\), \(b\), \(c\), \(d\). To do this for \(a\), \(b\), say, substitute the relevant series into the expression just written to get
\[-r^{\frac{29}{20}}(7-162r)=ar^{\frac{49}{20}}+br^{\frac{29}{20}}(1-23r).\]
We read off \(b=-7\), \(a=1\). A similar calculation gives \(c=7\), \(d=1\), \emph{so that we have expressed \(\eta_1\), \(\eta_2\) in terms of \(\zeta_1\), \(\zeta_2\) by:}
\[\Delta^2\eta_1=\zeta_1^7-7\zeta_1^2\zeta_2^5,\quad \Delta^2\eta_2=7\zeta_1^5\zeta_2^2+\zeta_2^7. \tag{8}\]

These formulas lead to an interesting historical remark. When we apply the substitutions of the \(\zeta_\alpha\), the two expressions on the right-hand sides of (8) undergo linear substitutions, cogredient with \(\eta_1\), \(\eta_2\) or, and this is what we want to stress now, contragredient with \(\eta_2\), \(-\eta_1\)\Fn{Let us briefly recall the general notion of contragredience: two systems with the same number of variables, \(x_1,x_2\ldots,x_m\) and \(y_1,y_2\ldots,y_m\), are called contragredient if they are simultaneously subjected to substitutions that relate the original and transformed values of the variables by the identity
\[x_1'y_1'+x_2'y_2'+\cdots+x_m'y_m'=x_1y_1+x_2y_2+\cdots+x_my_m.\]
}. For this reason the double binary expression
\[\eta_1(7\zeta_1^5\zeta_2^2+\zeta_2^7)+\eta_2(7\zeta_1^2\zeta_2^5-\zeta_1^7)\tag{9}\]
must \emph{formally} go over into itself if we apply to it the digredient substitutions of the \(\eta\), \(\zeta\) simultaneously. That the \emph{value} of the expression (9) stays unchanged goes without saying; by the function-theoretic relations we have here between \(\eta_\alpha\) and \(\zeta_\alpha\), it is simply identically zero. What we had to stress, then, was that the \emph{form} of (9), too, is reproduced unchanged, \NFolio{II}{386}so that the invariance holds for arbitrary values of the digredient variables \(\eta_\alpha\), \(\zeta_\alpha\).

Some time ago Mr. Gordan set up the full system of double binary forms that, like the form (9), are absolutely invariant (in form) under simultaneous digredient substitutions\Fn{In the course of the paper \emph{“Über die Auflösung der Gleichungen vom \(5^{\text{ten}}\) Grade”}, Math. Ann. vol. 13 (1878).}. Alongside a considerable number of other forms\Fn{See in particular the table Gordan gives l. c. The diagonal entries of the table contain the forms of equal dimension in \(\eta_\alpha\), \(\zeta_\alpha\); these are the three expressions listed above on \Go{en-f-II-141}{p. 141} under (11). Cf. also Ikos. p. 194 ff.}, there are altogether \emph{four} forms linear in \(\eta_1\), \(\eta_2\); the first is the form (9), and the other three have degrees 13, 17 and 23, respectively, in the \(\zeta_\alpha\). Any further invariant form linear in the \(\eta_\alpha\) can be built up linearly and homogeneously from those four forms. The coefficients are integral rational expressions in the icosahedral forms \(f(\zeta_1,\zeta_2)\), \(H(\zeta_1,\zeta_2)\), \(T(\zeta_1,\zeta_2)\), chosen so that the whole expression is homogeneous in the \(\zeta_\alpha\). One could apply this theorem in particular to the binary systems of moduli cogredient with the \(\eta_\alpha\) that the general setups of the preceding chapter give for the higher dimensions \(-4\), \(-6\) and so on: all these systems of moduli would have to be linear combinations of four of them, and the coefficients of these linear combinations would be integral modular forms of level one. But it would take us too far afield to go into these matters in more detail\Fn{Incidentally, Gordan gives the four double binary forms of the kind (9) mentioned in the text, at least in part, only in symbolic form. The finished expressions are all collected in Mr. O. Fischer's dissertation \emph{“Conforme Abbildung sphärischer Dreiecke auf einander mittels algebraischer Functionen”} (Leipzig, 1885) p. 63. There he studies the maps from an icosahedral triangle of the \(\zeta\)-plane onto the plane of the complex variable \(\eta=\eta_1:\eta_2\), such as those given by equations of the kind (9).}. We could, by the way, have carried out similar investigations at the preceding levels already.

\SecHead{\SecMark{2-5-4-s8}{§ 8. Form-theoretic version of the quintic resolvent of the icosahedral equation. Relation to the Hauptmodul τ of the subgroup Γ₅}}{§ 8.}{Form-theoretic version of the quintic resolvent of the icosahedral equation. Relation to the Hauptmodul \(\tau\) of the subgroup \(\Gamma_5\).}
The forms \(\zeta_\alpha\), \(\eta_\alpha\) give us a chance to return here to the quintic resolvent of level five, \NFolio{II}{387}for which we saw a first, function-theoretic form in I, \Go{en-f-I-649}{p. 649} (4). We want to derive a form-theoretic version of the quintic resolvent in the form of a \emph{principal equation} of degree five, that is, an equation in which not only the fourth but also the \emph{third} power of the unknown is missing\Fn{Cf. especially “Ikos.” p. 105--107; in the “principal resolvent” of the icosahedral equation constructed there one need only set \(m=-g_2\), \(n=0\) to get the equation we are about to derive in the text.}.

It is convenient here to take up what we did in the preceding part, \Go{en-f-II-139}{p. 139} ff. There we recognized that the five expressions formed for the values \(\nu=0,\penalty300 1,\penalty300 \ldots,\penalty300 4\), namely
\[\varepsilon^{4\nu}\zeta_1\eta_1-\varepsilon^{3\nu}\zeta_2\eta_1+\varepsilon^{2\nu}\zeta_1\eta_2+\varepsilon^{\nu}\zeta_2\eta_2,\tag{1}\]
give quantities that behave under \(S\) and \(T\) as indicated l. c. under (9). If we now take \(\zeta_\alpha\), \(\eta_\alpha\) to be the moduli we have just studied, then (1) defines five modular forms of level five that are simply permuted when we apply \(S\) and \(T\), so they form a system of conjugate moduli. They have dimension \(-16\) and vanish to order 6 at each of the twelve icosahedral vertices; for just that reason, the quotients of the expressions (1) by \(\Delta\) are still \emph{integral} modular forms of level five, now of dimension \(-4\). We call the five conjugate quotients thus obtained \(y_\nu\), and for \(y_0\) in particular we find the initial terms of the power series expansion:
\[y_0=\left(\frac{2\pi}{\omega_2}\right)^4\left\{r^{\frac{1}{5}}+r^{\frac{2}{5}}+7r^{\frac{3}{5}}-7r^{\frac{4}{5}}+\cdots\right\}. \tag{2}\]

As one of five conjugate integral modular forms, \(y_0\) satisfies an equation of degree five whose coefficients are integral modular forms of level one, while the leading coefficient is 1. Since the \(y_\nu\) vanish at \(\omega=i\infty\), a theorem we have often used tells us that the coefficients in this quintic have the factor \(\Delta\) throughout. The equation must therefore have the form
\[y^5+a\Delta y^2+bg_2\Delta y+cg_2^2\Delta=0, \tag{3}\]
since integral modular forms of level one with the factor \(\Delta\) do not occur before dimension \(-12\). To determine \(a\), \(b\), \(c\), substitute the expansion (2) for \(y\) in (3) and use the initial terms of \(\Delta\) and \(g_2\); \emph{a short calculation then gives the form-theoretic version of the quintic resolvent:}
\[y^5-40\Delta\cdot y^2-60g_2\Delta\cdot y-144g_2^2\Delta=0. \tag{4}\]

\NFolio{II}{388}To reduce equation (4) to the function-theoretic resolvent of degree 5, first consider which of the five moduli \(y_\nu\) belongs to the polygon \(F_5\) shown in I, \Go{en-f-I-647}{p. 647}, in \Go{en-fig-1-098}{Fig. 98}. It is simply \(y_0\), as we can prove from the symmetry of the polygon about the imaginary \(\omega\)-axis, using the \emph{real} coefficients of the expansion in (2). Now on the polygon \(F_5\), \(y_0\) is a form of dimension \(-4\) and so has valence \(\frac{5}{3}\). One zero, as we see in (2), falls at the cusp \(\omega=i\infty\); the other two, each of order \(\frac{1}{3}\), lie by the rules of \Go{en-2-5-4-s1}{§ 1} (\Go{en-f-II-364}{p. 364}) at the two exceptional points \(b\) of \(F_5\). At these two points \(b\) the quotient \(g_2:y_0\) is therefore finite and nonzero. At the third point \(b\) of \(F_5\), by contrast, this quotient must clearly have a simple zero, and in addition it becomes infinite to order one at the cusp \(\omega=i\infty\); there are no other zeros or points of discontinuity of \(g_2:y_0\). The quotient is thus related to the Hauptmodul \(\tau\) defined in I for \(F_5\) by an equation linear in each variable, and from the distribution of values of \(\tau\) we are led to set
\[(\tau-3)y_0=c\cdot g_2.\]
A calculation to a first approximation at \(\omega=i\infty\) gives \(c=-12\) at once, \emph{so that the relation between \(y_0\) and \(\tau\) has the form:}
\[y_0=\frac{12g_2}{3-\tau}. \tag{5}\]

To check what we have done, substitute the resulting expression for \(y_0\) in (4). We find
\[(\tau-3)^3\{(\tau-3)^2-5(\tau-3)+40\}+1728J=0,\]
or, expanding a little further,
\[(\tau-3)^3(\tau^2-11\tau+64)+1728J=0,\]
which gives us back the function-theoretic resolvent.

\SecHead{\SecMark{2-5-4-s9}{§ 9. The ternary system of moduli Aα of level five}}{§ 9.}{The ternary system of moduli \(\mathsf{A}_\alpha\) of level five.}
It now remains to discuss the ternary system of the \(\mathsf{A}_\alpha\) found in \Go{en-2-5-4-s6}{§ 6} (\Go{en-f-II-380}{p. 380}), taking the series
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}(-1)^{\xi}r^{\frac{\xi^2+5\eta^2}{20}}\tag{1}\]
with the conditions
\[\xi\equiv-\alpha\Mod{5},\quad \xi+\eta\equiv 1\Mod{2}\]
\NFolio{II}{389}as its definition\Fn{The system of the \(\mathsf{A}_\alpha\) introduced in general in the preceding ch., \Go{en-f-II-329}{p. 329} ff., also leads back to the present system of moduli for \(n=5\). See “Normalcurven” § 20 on this point.}. The initial terms of the series expansions are:
\[\left\{\begin{aligned} \mathsf{A}_0&=2\left(\frac{2\pi}{\omega_2}\right)r^{\frac{1}{4}}\left\{1-r-r^2+r^6+2r^7+\cdots\right\},\\ \mathsf{A}_1&=-\left(\frac{2\pi}{\omega_2}\right)r^{\frac{1}{20}}\left\{1-2r^2-2r^3+r^4+2r^5+r^6+\cdots\right\},\\ \mathsf{A}_2&=+\left(\frac{2\pi}{\omega_2}\right)r^{\frac{9}{20}}\left\{1-2r+r^2-2r^4+2r^5+\cdots\right\}. \end{aligned}\right. \tag{2}\]

To normalize the \(\mathsf{A}_\alpha\) to moduli of level five, we write
\[\mathsf{A}_0=-2\overline{\mathsf{A}}_0\sqrt[4]{\Delta},\quad \mathsf{A}_1=-\overline{\mathsf{A}}_1\sqrt[4]{\Delta},\quad \mathsf{A}_2=-\overline{\mathsf{A}}_2\sqrt[4]{\Delta}, \tag{3}\]
so that it is only the products \(\overline{\mathsf{A}}_\alpha\Delta\) that are \emph{integral} modular forms of level five. We shall, however, use the more precise notation \(\overline{\mathsf{A}}\) for the normalized moduli, already proposed on \Go{en-f-II-332}{p. 332}, only when we need to distinguish them. The initial terms of the expansions of the normalized \(\mathsf{A}_\alpha\) are
\[\mathsf{A}_0=-\left(\frac{\omega_2}{2\pi}\right)^2,\quad \mathsf{A}_1=+\left(\frac{\omega_2}{2\pi}\right)^2r^{-\frac{1}{5}},\quad \mathsf{A}_2=-\left(\frac{\omega_2}{2\pi}\right)^2r^{\frac{1}{5}}, \tag{4}\]
and under \(S\) and \(T\) they behave as follows:
\[\begin{array}{ll} (S) & \mathsf{A}_0'=\mathsf{A}_0,\quad \mathsf{A}_1'=\varepsilon^4\mathsf{A}_1,\quad \mathsf{A}_2'=\varepsilon\mathsf{A}_2, \\ (T) & \left\{\begin{aligned} \sqrt{5}\mathsf{A}_0'&=\mathsf{A}_0+\mathsf{A}_1+\mathsf{A}_2,\\ \sqrt{5}\mathsf{A}_1'&=2\mathsf{A}_0+(\varepsilon^2+\varepsilon^3)\mathsf{A}_1+(\varepsilon+\varepsilon^4)\mathsf{A}_2,\\ \sqrt{5}\mathsf{A}_2'&=2\mathsf{A}_0+(\varepsilon+\varepsilon^4)\mathsf{A}_1+(\varepsilon^2+\varepsilon^3)\mathsf{A}_2. \end{aligned}\right. \end{array}\]
This follows easily from the earlier rules once we take into account the factor 2 included on the right-hand side of the first formula in (3). Comparing with I, \Go{en-f-I-644}{p. 644} (4) now gives this result: \emph{The normalized moduli \(\mathsf{A}_\alpha\) we have now defined analytically are cogredient with the quantities \(\mathsf{A}_\alpha\) formed in} I \emph{for \(n=5\).} The two systems also have the same dimension and agree in their initial terms (4)\Fn{On the latter point cf. formulas (1) \Go{en-f-I-643}{p. 643} and (2) \Go{en-f-I-619}{p. 619} in I.}.

As we established in \Go{en-2-5-4-s6}{§ 6}, the integral modular form of level 5 and dimension \(-10\)
\[\Delta(c_0\mathsf{A}_0+c_1\mathsf{A}_1+c_2\mathsf{A}_2)\tag{5}\]
has only \emph{two} moving zeros on \(F_{60}\), leaving four zeros fixed at each of the 12 icosahedral vertices. For just that reason the expression \NFolio{II}{390}(5) can be represented as an integral homogeneous function of degree two in \(\zeta_1\), \(\zeta_2\), without multiplying by any further power of \(\Delta\). Thus the three expressions \(\Delta\mathsf{A}_\alpha\) are quadratic expressions in \(\zeta_1\), \(\zeta_2\) that behave under \(S\) in the same way as the \(\mathsf{A}_\alpha\). From (12) \Go{en-f-II-382}{p. 382} we then see at once that the three products \(\Delta\mathsf{A}_\alpha\) are identical, up to numerical factors, to \(\zeta_1\cdot\zeta_2\), \(\zeta_2^2\) and \(\zeta_1^2\), respectively. The initial terms of the corresponding series expansions tell us what these factors must be; we find:
\[\mathsf{A}_0=-\frac{\zeta_1\zeta_2}{\Delta},\quad \mathsf{A}_1=+\frac{\zeta_2^2}{\Delta},\quad \mathsf{A}_2=-\frac{\zeta_1^2}{\Delta}. \tag{6}\]
Recall that the present moduli \(\zeta_1\), \(\zeta_2\) come from the system denoted this way in vol. I by normalizing with \(\sqrt{\Delta}\) (cf. I, \Go{en-f-I-631}{p. 631} (9)). Comparing the formulas (6) we have just derived with those in I, \Go{en-f-I-643}{p. 643} (1) then shows \emph{that the earlier \(\mathsf{A}_\alpha\) are identical to the new moduli \(\mathsf{A}_\alpha\) of level five.}

We have thus indeed been able to give analytic representations for all the moduli studied in vol. I for \(n=5\).

\SecHead{\SecMark{2-5-4-s10}{§ 10. Analytic representations for the simplest modular functions of level six, y(ω) and x(ω)}}{§ 10.}{Analytic representations for the simplest modular functions of level six, \(y(\omega)\) and \(x(\omega)\)\Fn{Cf. here the paper by the \Sp{editor}, \emph{“Die Congruenzgruppen der sechsten Stufe”}, Math. Ann. vol. 29 p. 97 (1886), especially § 10.}.}
The discussion in I, \Go{en-f-I-683}{p. 683} ff. was devoted to modular functions of level six. At the time it seemed convenient, as a full system of moduli for \(n=6\), to pair a trivalent function \(y(\omega)\) on the polygon \(F_{72}\) with a bivalent function \(x(\omega)\). The former changed sign when we applied \(S\), the latter acquired the factor \(\varrho^2\), and the two were linked by the relation \(x^3+y^2=1\). Finally, let us also note the initial terms of their expansions in \(r\):
\[y=+r^{-\frac{1}{2}},\quad x=-r^{-\frac{1}{3}}. \tag{1}\]

Now extremely simple analytic representations for \(y\) and \(x\) can be given in terms of the function \(\vartheta_2\). We shall give them here, though we will leave out a number of details in the intermediate steps; these can easily be filled in at every point.

To begin with \(y(\omega)\), \(y^2(\omega)\) is a Hauptmodul for the transformation polygon of order six \(F_{12}\)\Fn{Cf. \Go{en-fig-2-001}{Fig. 1} \Go{en-f-II-42}{p. 42} or also I, \Go{en-f-I-367}{p. 367} \Go{en-fig-1-085}{Fig. 85}.}, on which it is discontinuous at the cusp \(\omega=i\infty\) and vanishes at \(\omega=\frac{1}{2}\). As we saw on \Go{en-f-II-366}{p. 366}, \NFolio{II}{391}the modular form \(\left(\frac{2\pi}{\omega_2}\right)^2\vartheta_2^4(r)\) is adjoint to this polygon \(F_{12}\) and has two zeros on it, which can lie only at its cusps. One zero, of order \(\frac{1}{2}\), lies at \(\omega=i\infty\), and the other, of order \(\frac{3}{2}\), at \(\omega=\frac{1}{2}\). Note that the modular form in question vanishes only at cusps \(\frac{\alpha}{\gamma}\) with even \(\gamma\). Since our modular form belongs to level 2, a transformation of order three will give a form belonging to level 6 in the absolute sense. In particular, the form \(\left(\frac{2\pi}{\omega_2}\right)^2\vartheta_2^4(r^3)\) is again adjoint to the polygon \(F_{12}\); it vanishes to order \(\frac{3}{2}\) at \(\omega=i\infty\) and to order \(\frac{1}{2}\) at \(\omega=\frac{1}{2}\). From this and (1) it is immediately clear \emph{that \(y(\omega)\) can be represented in terms of \(\vartheta_2\) as follows:}
\[y(\omega)=\frac{\vartheta_2^2(r)}{\vartheta_2^2(r^3)}. \tag{2}\]
If we insert the series expansions, \emph{the explicit expression for \(y\) can conveniently be written as:}
\[\sqrt{y(\omega)}=r^{-\frac{1}{4}}\cdot\frac{\sum_{m=0}^{\infty}r^{\frac{m(m+1)}{2}}}{\sum_{m=0}^{\infty}r^{\frac{3m(m+1)}{2}}}. \tag{3}\]

To get a corresponding representation for \(x(\omega)\), we apply a transformation of order three to \(y\) and examine the expression \(y^2\left(\frac{\omega}{3}\right)\). This quantity, as one readily checks, is a Hauptmodul for the congruence group \(\Gamma_{12}\) of level six defined by \(\beta\equiv 0\Mod{3}\), \(\gamma\equiv 0\Mod{2}\). The clearest way to see the shape of its polygon is to set it into \Go{en-fig-1-084}{Fig. 84} in I, \Go{en-f-I-365}{p. 365}; there it is just the isosceles triangle whose vertices \(c\) are labeled 2, 5 and \(c_1\). The two shorter sides of the triangle are assigned to each other, and the left half of the longest side is paired with the right. The relation between this polygon and the one for \(x\) is now easy to see, and we can put the results of this geometric argument directly into the formula
\[\frac{y^2\left(\frac{\omega}{3}\right)}{y^2\left(\frac{\omega}{3}\right)-9}=\left(\frac{x(\omega)-1}{x(\omega)+2}\right)^3.\]
\NFolio{II}{392}Using the relation between \(x\) and \(y\), we readily get from this
\[y(\omega)\cdot y\left(\frac{\omega}{3}\right)=(1-x)^2,\]
\emph{so that \((2)\) and \((1)\) give us the representation of \(x(\omega)\) in terms of \(\vartheta_2\):}
\[x(\omega)=\frac{\vartheta_2(r^3)-\vartheta_2\left(r^{\frac{1}{3}}\right)}{\vartheta_2(r^3)}. \tag{4}\]
\emph{Substituting the series, we also find:}
\[x(\omega)=-\frac{\sum_{-\infty}^{\infty}r^{\frac{(6m+1)^2}{24}}}{\sum_{0}^{\infty}r^{\frac{3(2m+1)^2}{8}}}=-r^{-\frac{1}{3}}\cdot\frac{\sum_{-\infty}^{\infty}r^{\frac{3m^2+m}{2}}}{\sum_{0}^{\infty}r^{\frac{3m^2+3m}{2}}}, \tag{5}\]
a result fully on a par with formula (3) for simplicity of expression.

\SecHead{\SecMark{2-5-4-s11}{§ 11. Analytic representations for the systems of the zα and the Aα of level seven studied in vol. I}}{§ 11.}{Analytic representations for the systems of the \(z_\alpha\) and the \(\mathsf{A}_\alpha\) of level seven studied in vol. I.}
For \(n=7\), the general systems of moduli set up in the last two sections of the preceding chapter belong to level seven in the absolute sense without further normalization. Let us first get our bearings by asking how many distinct \emph{ternary systems of the \(z_\alpha\)} can occur here. Let \(z_1\), \(z_2\), \(z_4\) be one of them. The modular form
\[c_1z_1+c_2z_2+c_4z_4\tag{1}\]
will then have a total of 28 zeros on \(F_{168}\), counted with multiplicity. Now the \(z_\alpha\) all vanish at the cusps. Let \(r^{\frac{\sigma}{7}}\) be the lowest power of \(r\) occurring in the expansions of the \(z_\alpha\). Then \(\sigma\) is certainly \(>0\), and of the 28 zeros of (1), \(\sigma\) are fixed at each of the 24 points \(c\). We see that necessarily \(\sigma=1\), so that the expression (1) has \emph{four} moving zeros left. Now one of the \(z_\alpha\) acquires the root of unity \(\varepsilon\) as a factor under \(S\). Hence, as you can check from (1), (2) \Go{en-f-II-313}{p. 313}, the \(z_\alpha\), either directly or after a permutation of the subscripts \(\alpha\), are \emph{cogredient with the \(z_\alpha\) studied in} I, \Go{en-f-I-705}{p. 705}. Since it follows that all the systems of the \(z_\alpha\) supplied by the preceding chapter are cogredient with one another as well, \emph{they must all agree in essence;} for if there were two distinct ones, we could combine them \NFolio{II}{393}linearly into a new system of the \(z_\alpha\) for which the integer just denoted by \(\sigma\) would be \(>1\), contrary to our argument. \emph{That we come back directly here to the system of the \(z_\alpha\) from vol. I} follows from the fact that those quantities \(z_\alpha\) were likewise \emph{integral} modular forms of level 7. For we derived them by the formulas
\[z_\alpha=\frac{dj_\alpha}{\omega_1d\omega_2-\omega_2d\omega_1}\]
from the integrals of the first kind \(j_\alpha(\omega)\) of level 7, and in this way one always gets integral algebraic modular forms of dimension \(-2\). At most, one might still suspect that points of discontinuity could occur at the cusps of the polygon; but rewriting the differential as
\[\frac{2\pi i}{\omega_1d\omega_2-\omega_2d\omega_1}=\left(\frac{2\pi}{\omega_2}\right)^2\frac{r}{dr}\]
rules out this possibility.

So to get power series expansions for our ternary system of moduli we may choose at will from the setups of the preceding chapter. Let us take, for example,
\[z_\alpha=\left(\frac{2\pi}{\omega_2}\right)^2\sum\xi\cdot r^{\frac{\xi^2+7\xi\eta+14\eta^2}{7}}, \tag{2}\]
with the summation condition (an inessential change from our earlier convention) that \(\xi\), \(\eta\) run through all pairs of integers satisfying
\[\xi\equiv 2\alpha^2\Mod{7}.\tag{3}\]
\emph{These \(z_\alpha\) are just the modular forms denoted by the same symbols in vol. I;} for when we arrange the series (2) in ascending powers, we get
\[\left\{\begin{aligned} z_1&=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{7}}(1-4r+3r^2+5r^3+\cdots),\\ z_2&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{7}}(1-3r+*+4r^3+\cdots),\\ z_4&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{2}{7}}(1-3r-r^2+8r^3+\cdots), \end{aligned}\right. \tag{4}\]
and indeed the initial terms here agree exactly with (5) in I, \Go{en-f-I-736}{p. 736}.

From (2) \Go{en-f-II-281}{p. 281} we derive the following \emph{representations of our quantities \(z_\alpha\) in terms of the function \(\vartheta_1\)}: \NFolio{II}{394}\[z_\alpha=\frac{(-1)^{\beta}}{i}\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot r^{\frac{\beta^2}{14}}\vartheta_1(\beta\omega\pi,r^7). \tag{5}\]
Here \(\beta\) is to run through the numerical values 1, 2, 4, and we have:
\[\alpha\equiv\beta^2\Mod{7}. \tag{6}\]
Substituting the series expansions of \(\vartheta_1\) gives \emph{the following representations for the quotients of the \(z_\alpha\)}\Fn{Mr. Klein gave the representation of the \(z_\alpha\) by the function \(\vartheta_1\) in forms (5) and (7) in the paper we have cited several times, \emph{“Über gewisse Teilwerte der \(\vartheta\)-Function”}, Math. Ann. vol. 17.}:
\[\begin{gathered} z_1:z_2:z_4=\\ -\sum_{-\infty}^{\infty}(-1)^mr^{\frac{(14m+5)^2}{56}}:\sum_{-\infty}^{\infty}(-1)^mr^{\frac{(14m-1)^2}{56}}:\sum_{-\infty}^{\infty}(-1)^mr^{\frac{(14m+3)^2}{56}}. \end{gathered} \tag{7}\]

For the \(z_\alpha\) before us we established above (\Go{en-f-II-314}{p. 314}), quite generally for arbitrary odd \(n\), the biquadratic relation given there under (9). It is interesting to note that in the present case \(n=7\) this relation gives directly the familiar equation from I for the curve \(C_4\) of the \(z_\alpha\). For this we must choose the numbers \(\alpha_i\) of the general setup as follows:
\[\alpha_1=0,\quad \alpha_2=1,\quad \alpha_3=2,\quad \alpha_4=3.\]
We must also take into account that in formula (5) of the text the two moduli \(z_2\) and \(z_4\) are interchanged from the order used for general \(n\) in (9) \Go{en-f-II-314}{p. 314}.

Alongside the \(z_\alpha\), the quaternary system of the \(\mathsf{A}_\alpha\) played an important part in I for \(n=7\), and now we shall be able to give analytic representations for it as well. For this we take up the general system, defined in \Go{en-2-5-3-s3}{§ 3} of the preceding chapter (\Go{en-f-II-329}{p. 329} ff.), of \(\frac{n+1}{2}\) modular forms \(\mathsf{A}_\alpha\) of dimension \(-1\). For \(n=7\) they take the special form
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}(-1)^{\frac{\xi+\eta}{2}}r^{\frac{\xi^2+7\eta^2}{168}}\tag{8}\]
with the summation conditions
\[\xi\equiv-6\alpha\Mod{7},\quad \xi\equiv\eta\equiv\pm 1\Mod{6}.\]
The initial terms of the expansions in ascending powers for these four moduli \(\mathsf{A}_\alpha\) are easy to calculate:
\[\mathsf{A}_0=\frac{2\pi}{\omega_2}\cdot 2r^{\frac{1}{3}},\quad \mathsf{A}_1=-\frac{2\pi}{\omega_2}r^{\frac{1}{21}},\quad \mathsf{A}_2=\frac{2\pi}{\omega_2}r^{\frac{4}{21}},\quad \mathsf{A}_4=-\frac{2\pi}{\omega_2}r^{\frac{16}{21}}. \tag{9}\]
\NFolio{II}{395}Normalizing the \(\mathsf{A}_\alpha\) so defined by \(\sqrt[3]{\Delta^2}\) turns them into moduli \(\overline{\mathsf{A}}_\alpha\) of level seven. More precisely, let us write
\[\mathsf{A}_0\Delta^{\frac{2}{3}}=2\overline{\mathsf{A}}_0,\quad \mathsf{A}_\alpha\Delta^{\frac{2}{3}}=\overline{\mathsf{A}}_{2\alpha^2}, \tag{10}\]
so that the initial terms of the moduli \(\overline{\mathsf{A}}_\alpha\) of level seven defined this way are as follows:
\[\overline{\mathsf{A}}_0=\left(\frac{2\pi}{\omega_2}\right)^9r,\quad \overline{\mathsf{A}}_1=\left(\frac{2\pi}{\omega_2}\right)^9r^{\frac{6}{7}},\quad \overline{\mathsf{A}}_2=-\left(\frac{2\pi}{\omega_2}\right)^9r^{\frac{5}{7}},\quad \overline{\mathsf{A}}_4=-\left(\frac{2\pi}{\omega_2}\right)^9r^{\frac{10}{7}}. \tag{11}\]

We already pointed out above (cf. \Go{en-f-II-330}{p. 330}) that for \(n=7\) the general system of moduli \(\mathsf{A}_\alpha\) formulated there becomes cogredient with the four moduli \(\mathsf{A}_\alpha\) of vol. I, provided we make a very simple change in notation. As is easy to check, the convention (10) has already made just this change, \emph{so that the integral modular forms \(\overline{\mathsf{A}}_\alpha\) meant in \((11)\) are exactly cogredient with the quaternary system of moduli \(\mathsf{A}_\alpha\) from I.}

Now the \(\mathsf{A}_\alpha\) constructed in I are not by themselves integral modular forms; they become so, however, after normalization with \(\Delta\) (cf. I, \Go{en-f-I-720}{p. 720} (2) and (3)). Moreover, the \(\Delta\cdot\mathsf{A}_\alpha\) normalized this way are of dimension \(-9\) and have exactly the same initial terms (11), as one can see from I, \Go{en-f-I-739}{p. 739} (5). \emph{It is thus obvious that the two quaternary systems are identical, or, to put it a little more precisely, that the relations \(\overline{\mathsf{A}}_\alpha=\Delta\mathsf{A}_\alpha\) hold.} For if \(\overline{\mathsf{A}}_\alpha\) and \(\Delta\mathsf{A}_\alpha\) were not identical systems, we could combine them linearly into a new quaternary system of the \(\mathsf{A}_\alpha\) with more than five zeros at each of the 24 points \(c\) of \(F_{168}\). This would, as we know, contradict the dimension \(-9\) of these \(\mathsf{A}_\alpha\).

\SecHead{\SecMark{2-5-4-s12}{§ 12. The quaternary system of moduli Bα for n=7}}{§ 12.}{The quaternary system of moduli \(\mathsf{B}_\alpha\) for \(n=7\).}
Besides the systems of the \(z_\alpha\) and the \(\mathsf{A}_\alpha\) we have considered, the setups of the preceding chapter also give, for dimension \(-1\), a \emph{second quaternary system of moduli} that we had not yet had occasion to consider in vol. I. The best way to see why this system exists is to start from the transformation polygon of order 7, \(F_8\), whose shape is shown in \Go{en-fig-1-104}{Figure 104} in I, \Go{en-f-I-742}{p. 742}. Of the \(\frac{n+1}{2}\) moduli of any one system, the first (the one with index 0) always belongs to the transformation polygon \(F_{\psi(n)}\). \NFolio{II}{396}So let us first consider, in our case \(F_8\), what modular forms of dimension \(-1\) may belong to this polygon.

The polygon \(F_8\) has \emph{two} exceptional points \(b\), but no exceptional point \(a\). A form of dimension \(-1\) has valence \(\frac{2}{3}\) on \(F_8\), and by the rules on \Go{en-f-II-364}{p. 364} it must vanish to order \(\frac{1}{3}\) at each of the two points \(b\) just mentioned. This leaves no room for another zero, so there is only a single integral modular form of dimension \((-1)\) on \(F_8\) (up to a numerical factor, of course). But the first form of the quaternary system also fixes the other three, since they can be built up from the eight conjugate forms of that first modular form. \emph{Accordingly, there is at most \Sp{one} quaternary system of moduli of dimension \(-1\) belonging to level \(7\) in the absolute sense, and the expansions \((2)\) p. \(355\) do in fact give it when we start from the quadratic form \((1,7,14)\).} To distinguish the systems more clearly, let us modify the notation used l. c. by writing \(\mathsf{B}_{\alpha^2}\) for \(\mathsf{A}_\alpha\). We then have for these moduli \(\mathsf{B}\) the representations
\[\mathsf{B}_{\alpha^2}=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}r^{\frac{\xi^2+7\xi\eta+14\eta^2}{7}},\quad \xi\equiv-\alpha\Mod{7}. \tag{1}\]
The initial terms of the expansions in ascending powers are:
\[\left\{\begin{aligned} \mathsf{B}_0&=\frac{2\pi}{\omega_2}(1+2r+4r^2+\cdots),\\ \mathsf{B}_1&=\frac{2\pi}{\omega_2}r^{\frac{1}{7}}(1+4r+*+\cdots),\\ \mathsf{B}_2&=\frac{2\pi}{\omega_2}r^{\frac{2}{7}}(2+r+5r^2+\cdots),\\ \mathsf{B}_4&=\frac{2\pi}{\omega_2}r^{\frac{4}{7}}(3+2r+2r^2+\cdots). \end{aligned}\right. \tag{2}\]

We easily calculate from the general setups how the \(\mathsf{B}_\alpha\) behave under the substitutions \(S\) and \(T\); we find:
\[(S)\quad \mathsf{B}_0'=\mathsf{B}_0,\quad \mathsf{B}_1'=\varepsilon\mathsf{B}_1,\quad \mathsf{B}_2'=\varepsilon^2\mathsf{B}_2,\quad \mathsf{B}_4'=\varepsilon^4\mathsf{B}_4, \tag{3}\]
\[(T)\quad \left\{\begin{aligned} i\sqrt{7}\mathsf{B}_0'&=\mathsf{B}_0+2\mathsf{B}_1+2\mathsf{B}_2+2\mathsf{B}_4,\\ i\sqrt{7}\mathsf{B}_1'&=\mathsf{B}_0+(\varepsilon^2+\varepsilon^5)\mathsf{B}_1+(\varepsilon+\varepsilon^6)\mathsf{B}_2+(\varepsilon^4+\varepsilon^3)\mathsf{B}_4,\\ i\sqrt{7}\mathsf{B}_2'&=\mathsf{B}_0+(\varepsilon+\varepsilon^6)\mathsf{B}_1+(\varepsilon^4+\varepsilon^3)\mathsf{B}_2+(\varepsilon^2+\varepsilon^5)\mathsf{B}_4,\\ i\sqrt{7}\mathsf{B}_4'&=\mathsf{B}_0+(\varepsilon^4+\varepsilon^3)\mathsf{B}_1+(\varepsilon^2+\varepsilon^5)\mathsf{B}_2+(\varepsilon+\varepsilon^6)\mathsf{B}_4. \end{aligned}\right. \tag{4}\]
Comparing with I, \Go{en-f-I-724}{p. 724} (4) and (10) shows \emph{that the \(\mathsf{B}_\alpha\) are contragredient to the \(\mathsf{A}_\alpha\).} The bilinear combination \NFolio{II}{397}\[\mathsf{B}_0\mathsf{A}_0+\mathsf{B}_1\mathsf{A}_1+\mathsf{B}_2\mathsf{A}_2+\mathsf{B}_4\mathsf{A}_4\tag{5}\]
of our two systems will thus be an integral modular form of dimension \(-10\) and level \emph{one}, provided we fix the \(\mathsf{A}_\alpha\) as forms of dimension \(-9\), as in the preceding section. \emph{But the expression \((5)\) will actually be identically zero}, since it vanishes at \(\omega=i\infty\).

Since \(\mathsf{B}_0\) is nonzero at \(\omega=i\infty\), the modular form
\[c_0\mathsf{B}_0+c_1\mathsf{B}_1+c_2\mathsf{B}_2+c_4\mathsf{B}_4\tag{6}\]
has a total of \emph{fourteen} zeros on \(F_{168}\), \emph{moving as the \(c\) vary}. If, then, we take the \(\mathsf{B}_\alpha\) as homogeneous coordinates of the three-dimensional space \(R_3\)\Fn{In view of the contragredience to the \(\mathsf{A}_\alpha\) we have just recognized, we could also interpret the \(\mathsf{B}_\alpha\) as plane coordinates in the space of the \(\mathsf{A}_\alpha\).}, we shall get, as the image of the polygon \(F_{168}\), \emph{a curve \(C_{14}\) of order fourteen} in this space, carried into itself by 168 collineations generated by (3) and (4).

Of course, we could use the \(C_{14}\) of \(R_3\) to formulate a Galois problem for the \(\mathsf{B}_\alpha\) and in particular associate with it (just as in I for the problem of the \(\mathsf{A}_\alpha\)) a \emph{resolvent of degree eight}. Let us return to this resolvent in a little more detail. Since the form \(\mathsf{B}_0\) has odd dimension, the homogeneous substitutions of the \(\Gamma_8\) belonging to the transformation polygon \(F_8\) will in general reproduce it only up to sign. Its square \(\mathsf{B}_0^2\), however, belongs to the homogeneous \(\Gamma_8\) in the absolute sense. If we also give the square of \(\mathsf{B}_0\) the factor \(-7\), the eight conjugate forms of this modular form will be as follows:
\[\left\{\begin{aligned} y_\infty&=-7\mathsf{B}_0^2,\\ y_\nu&=(\mathsf{B}_0+2\varepsilon^{\nu}\mathsf{B}_1+2\varepsilon^{2\nu}\mathsf{B}_2+2\varepsilon^{4\nu}\mathsf{B}_4)^2. \end{aligned}\right. \tag{7}\]

Since the \(y\) have dimension \((-2)\) and are integral modular forms, the equation of degree eight they satisfy will have the form
\[\begin{gathered} y^8+\alpha g_2\cdot y^6+\beta g_3\cdot y^5+\gamma g_2^2\cdot y^4+\delta g_2g_3\cdot y^3+(\varepsilon g_2^3+\zeta\Delta)\cdot y^2\\ +\eta g_2^2g_3\cdot y+\vartheta g_2^4=0. \end{gathered} \tag{8}\]
In the last term we could write just \(\vartheta g_2^4\) at once, rather than \((\vartheta g_2^4+\iota g_2\Delta)\), which is the most general integral modular form of level one of dimension \(-16\). For we know from the beginning of the section that all the zeros of the product of the \(y\) in the initial triangle are gathered at the vertex \(b\).

\NFolio{II}{398}It is extremely easy to determine the numerical factors \(\alpha\), \(\beta\) and so on in (8). At \(\omega=i\infty\), (2) and (7) give our resolvent the form
\[\left\{y+7\left(\frac{2\pi}{\omega_2}\right)^2\right\}\left\{y-\left(\frac{2\pi}{\omega_2}\right)^2\right\}^7=0.\tag{9}\]
So if we substitute
\[g_2=\frac{1}{12}\left(\frac{2\pi}{\omega_2}\right)^4,\quad g_3=\frac{1}{216}\left(\frac{2\pi}{\omega_2}\right)^6,\quad \Delta=0\]
in (8), the resulting equation must be identical to (9). This determines all the unknown coefficients in (8) at a stroke except \(\zeta\). But we can easily calculate the numerical value of \(\zeta\) by using one more term of the series expansions. \emph{This gives us the resolvent of degree eight of the \(\mathsf{B}_\alpha\) in its finished form:}
\[\begin{gathered} y^8-2^4\cdot 3\cdot 7g_2\cdot y^6+2^7\cdot 3^3\cdot 7g_3\cdot y^5-2^5\cdot 3^3\cdot 5\cdot 7g_2^2\cdot y^4+2^{10}\cdot 3^4\cdot 7g_2g_3\cdot y^3\\ -(2^8\cdot 3^3\cdot 5\cdot 7g_2^3-2^{12}\cdot 7^2\Delta)\cdot y^2+2^{11}\cdot 3^6g_2^2g_3\cdot y-2^8\cdot 3^4\cdot 7g_2^4=0. \end{gathered} \tag{10}\]

We may ask how the resolvent (10) is related to the resolvent of the \(\mathsf{A}\) given in I, \Go{en-f-I-749}{p. 749} under (6). To answer this, we shall express the modular form \(\mathsf{B}_0\) in terms of \(\mathsf{A}_0\) and \(g_2\), \(g_3\), \(\Delta\). It is convenient here to keep \(\mathsf{A}_0\) fixed as a form of dimension \(+3\), since that is just the assumption behind the cited formula (6) in I, \Go{en-f-I-749}{p. 749}. The relation between \(\mathsf{A}_0\) and the Hauptmodul \(\tau\) of \(\Gamma_8\), as we fixed it in I, \Go{en-f-I-744}{p. 744}, is then:
\[\tau=49\Delta\mathsf{A}_0^4. \tag{11}\]
Now note that \(g_2\mathsf{A}_0:\mathsf{B}_0\) is a \emph{function} belonging to \(\Gamma_8\), whose zeros and points of discontinuity are easy to specify. There is a point of discontinuity of order two (coming from \(\mathsf{A}_0\)) at \(\omega=0\), where \(\tau=\infty\). There are two zeros, each of order 1, at the two points \(b\) of \(F_8\) that have six elementary triangles around them on the closed \(F_8\). By I, \Go{en-f-I-745}{p. 745} (3) the two corresponding values of \(\tau\) are found from \(\tau^2+5\tau+1=0\). Carrying the calculation a little further with (11) readily gives \emph{the expression of \(\mathsf{B}_0\) in terms of \(\mathsf{A}_0\), \(g_2\) and} \(\Delta\) in the following form:
\[\mathsf{B}_0=\frac{2^2\cdot 3g_2\mathsf{A}_0}{7^4\Delta^2\mathsf{A}_0^8+5\cdot 7^2\Delta\mathsf{A}_0^4+1}. \tag{12}\]

Finally, equation (10) and the modular form \(\mathsf{B}_0\) suggest one more consideration. The form-theoretic argument at the beginning of the section shows that, up \NFolio{II}{399}to a multiplicative constant, there is only \emph{one} integral modular form of dimension \(-2\) on \(F_8\), namely \(\mathsf{B}_0^2\). Let \(\wp_{\lambda,\mu}\) denote the division values of order 7. Then the sum \((\wp_{01}+\wp_{02}+\wp_{04})\) also belongs to \(F_8\) in the absolute sense\Fn{The sum of the distinct division values \(\wp_{0\mu}\), as it occurs in the text for \(n=7\), was in fact used long ago by Weierstrass in the theory of transformations. See especially Mr. F. Müller's dissertation \emph{De transformatione functionum ellipticarum,} Berlin (1867), which we have already cited several times above. The sum in question is denoted there by \(G_1\), and for a number of lower values of \(n\) the equations of degree \(n+1\) that \(G_1\) satisfies are actually given.}. To see that this sum cannot vanish identically, we may, for example, look at its power series expansion in \(r\). From (3) and (5) \Go{en-f-II-12}{p. 12}, a short calculation gives it the form
\[\left(\frac{\omega_2}{2\pi}\right)^2(\wp_{01}+\wp_{02}+\wp_{04})=7\left(\frac{1}{4}+\sum_{m=1}^{\infty}\Phi_7(m)\cdot r^m\right), \tag{13}\]
\emph{where \(\Phi_7(m)\) is the sum of all the divisors of \(m\) relatively prime to \(7\).} We therefore infer at once the following \emph{identity relating the \(\wp\) division values and the modulus \(\mathsf{B}_0\)}\Fn{In the recently published third (fragmentary) volume of Halphen's \emph{“Traité des fonctions elliptiques”} the equation of degree eight for the form on the left-hand side of (14) is actually made the basis for treating level 7. If we call this form \(x\) (as Halphen does), then the substitution \(y=-4x\) should take equation (10) of the text to Halphen's relation (15) l. c. p. 51; the calculation confirms this.}:
\[\wp_{01}+\wp_{02}+\wp_{04}=\frac{7}{4}\mathsf{B}_0^2. \tag{14}\]

Let us use this opportunity once more to derive an \emph{arithmetical} result. For this, rewrite the series expansion (1) of \(\mathsf{B}_0\) in the form
\[\mathsf{B}_0=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}r^{\xi^2+\xi\eta+2\eta^2}, \tag{15}\]
where the pairs of integers \(\xi\), \(\eta\) are subject to no restriction. Instead of (15) we can also write
\[\mathsf{B}_0=\frac{2\pi}{\omega_2}\sum_{x,y}r^{\frac{x^2+7y^2}{4}},\quad x\equiv y\Mod{2}, \tag{16}\]
but now the integers \(x\), \(y\) must be congruent to one another modulo 2. The expansion of \(\mathsf{B}_0^2\) in ascending powers of \(r\) would then be as follows: \NFolio{II}{400}\[\mathsf{B}_0^2=\left(\frac{2\pi}{\omega_2}\right)^2\sum_{m=0}^{\infty}\chi(m)r^m; \tag{17}\]
\emph{and here \(\chi(m)\) denotes the number of distinct representations of \(4m\) in the form:}
\[4m=x_1^2+x_2^2+7y_1^2+7y_2^2\tag{18}\]
\emph{by positive or negative integers \(x\), \(y\) satisfying \(x_1\equiv y_1\), and hence also \(x_2\equiv y_2\) mod. \(2\)}\Fn{If necessary, we can meet this additional condition mod. 2 for \emph{every} quadruple of integers \(x\), \(y\) satisfying (18) by interchanging \(x_1\) and \(x_2\).}. The theorem that follows here from identity (14) is clearly \emph{that the number \(\chi(m)\) of representations \((18)\), counted in this way, is always four times the sum of the divisors of \(m\) relatively prime to \(7\).} It is easy to check the rule on particular examples.

\ShortRule
In the chapter we have just finished, we have succeeded in finding analytic representations for all the modular functions and modular forms studied in vol. I. In the cases \(n=3,\penalty300 4,\penalty300 5,\penalty300 7\), the particularly useful quantities turned out to be precisely those we defined in the preceding chapter quite generally for arbitrary levels. Since these quantities have thus proved useful at the lowest levels, we shall go on using them as we try to solve the tasks set by the fundamental function-theoretic problem.

\clearpage
\UnitStart{2-5-5}{3}{V, 5. The systems of moduli of level eleven and the corresponding resolvents of degrees eleven and twelve}{4}
\NFolio{II}{401}\ChapNo{Chapter 5.}\ChapTitle{The systems of moduli of level eleven and the corresponding resolvents of degrees eleven and twelve.}
Next in order after the discussion we have just finished would come the corresponding treatment of the eighth and ninth levels. We will not go into these separately, however, since what we did in I makes it easy to handle them starting from the levels \(n=2,3,4\), and since, on the other hand, when we discussed the division values of \(\sigma\) (cf. \Go{en-f-II-30}{p. 30}), the most important moduli for \(n=8\) and 9 were already given analytic representations. We leave the tenth level aside as well. It can be treated much as we treated level \(n=6\), half in I and half in \Go{en-2-5-4-s10}{§ 10} of the preceding chapter. The part played by the tetrahedral irrationality for \(n=6\) is then of course played by the icosahedral irrationality for \(n=10\)\Fn{For the analytic representations of the modular functions of level ten, cf. also chapter 7 of the \Sp{editor}'s dissertation, already mentioned on \Go{en-f-II-159}{p. 159}.}.

For \(n=11\), by contrast, the “simplicity” of the group \(G_{660}\) prevents us from building on what we have done at lower levels. Here we have to make a fresh start, and we will now develop a detailed theory of level eleven based on the systems of moduli of the third chapter. By and large it will follow the theory of level 7, since the groups \(G_{168}\) and \(G_{660}\) have much the same structure. But we will have to discuss not \emph{one} system of the \(z_\alpha\), as we did for \(n=7\), but \emph{three}; and the most fundamental difference from \(n=7\) is that for \(n=11\) the groups \(\Gamma_{12}\) arising from the half-metacyclic \(G_{55}\) are no longer of genus zero, but have \(p=1\).

As for the earlier work on which our account rests, first place must again go to Klein's papers on \NFolio{II}{402}level eleven\Fn{Cf. in particular Math. Ann. vol. 15, \emph{“Über die Transformation elfter Ordnung der elliptischen Functionen”} (1879). For the form-theoretic resolvent of degree 12, Klein's letter to Brioschi, \emph{“Über Multiplicatorgleichungen”}, already mentioned on \Go{en-f-II-81}{p. 81}, should also be considered.}; but for the resolvent of degree twelve we should also mention Kiepert's paper on transformation theory, published in vol. 32 of Math. Ann.\Fn{\emph{Über die Transformation der elliptischen Functionen bei zusammengesetztem Transformationsgrade} (1887).} There Mr. Kiepert used transformed moduli to work out the resolvent of degree twelve fully in function-theoretic form for the first time. The results of Messrs. Klein and Kiepert are now presented here by the \Sp{editor} in a considerably more developed form. First, the greater wealth of analytic tools available from ch. 3 made for a fuller theory of the systems of the \(z_\alpha\): in place of the one system of the \(z_\alpha\) given by the function \(\vartheta_1\), we now have, as already mentioned, \emph{three} systems of the \(z_\alpha\), and their relations to one another bring out more sharply, in particular, the geometric theorems about the corresponding curves. --- It should be stressed, however, that the system of the \(z_\alpha\) given by \(\vartheta_1\) suffices to construct the resolvent of degree 11, the chief aim of Klein's papers cited above, fully and in the simplest possible way. Incidentally, we already mentioned in I, \Go{en-f-I-761}{p. 761} that Mr. Klein constructed the system of the \(z_\alpha\) just mentioned, for \(n=11\), by a direct argument in function theory and geometry; only later did the simple analytic expression for these \(z_\alpha\) in terms of \(\vartheta_1\) come to light. --- Then there is the consistent use of \emph{form-theoretic reasoning} by the \Sp{editor} throughout the chapter. What can be gained in this way was particularly clear in deriving the function-theoretic form of the resolvent of degree twelve. Without form-theoretic reasoning, the final form of that resolvent can be established only at the cost of a very considerable amount of numerical calculation; with well-directed form-theoretic reasoning, very little of such calculation is needed.~---

\SecHead{\SecMark{2-5-5-s1}{§ 1. Introduction of the three systems of moduli zα of dimension -2}}{§ 1.}{Introduction of the three systems of moduli \(z_\alpha\) of dimension \(-2\).}
Since 11 is congruent to 3 modulo 4, both the \NFolio{II}{403}setups (3) \Go{en-f-II-355}{p. 355} and (2) \Go{en-f-II-357}{p. 357} apply to the systems of moduli of dimension \(-2\) with which we begin. The former gives systems of five moduli \(z_\alpha\) each that belong directly to level eleven; the \(z_\alpha\) given by the other setup must first be normalized by the factor \(\sqrt{\Delta}\) to make them moduli of level eleven. Let us now use an argument we have often used before to get a picture of all the possible systems of the \(z_\alpha\) of dimension \(-2\).

If the \(z_\alpha\) are to belong absolutely to level eleven, their expansions proceed in integral powers of \(r^{\frac{1}{11}}\); let \(r^{\frac{\sigma}{11}}\) be the lowest power that occurs. An individual \(z_\alpha\) then has \(\sigma\) zeros at each of the 60 points \(c\) of \(F_{660}\), so that, by the dimension of the \(z_\alpha\), \((110-60\sigma)\) free zeros remain. We see at once: \emph{We must have \(\sigma=1\), so there can be only \Sp{one} system of this kind, which then still has \Sp{fifty} movable zeros on \(F_{660}\).} To distinguish the moduli of this system from two other systems we are about to discuss, we denote them by \(z_\alpha^{(3)}\); \emph{they are in fact given by the setups \((3)\) p. \(355\) when we specialize them to the quadratic form \((1,11,33)\).} We give a few initial terms of the power series expansions, using, just as for \(n=7\), the five quadratic residues of 11 as the subscripts \(\alpha\) of the \(z_\alpha^{(3)}\):
\[\left\{\begin{aligned} z_1&=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{11}}(1+2r-9r^2+\cdots),\\ z_3&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{9}{11}}(2-6r+5r^2+\cdots),\\ z_9&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{4}{11}}(2-3r+*+\cdots),\\ z_5&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{3}{11}}(1+*-4r^2+\cdots),\\ z_4&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{5}{11}}(3-4r-5r^2+\cdots). \end{aligned}\right. \tag{1}\]

The moduli \(z_\alpha\) of a system as yet only adjoint to level eleven admit power series expansions in \(r^{\frac{1}{22}}\), and if we again call the lowest power that actually occurs \(r^{\frac{\sigma}{22}}\), then \(\sigma\) is an odd number \(\geqq 1\). Here a total of \(30\sigma\) zeros are fixed at the points \(c\) of \(F_{660}\), leaving \((110-30\sigma)\) free. The only admissible values are therefore \(\sigma=1\) and \(\sigma=3\). By the usual argument we conclude \emph{that there can be only one system with \(\sigma=3\);} we call it \(z_\alpha^{(1)}\) and note at once \emph{that a linear combination of these \(z_\alpha^{(1)}\) will still have \Sp{twenty}} \NFolio{II}{404}\emph{movable zeros on \(F_{660}\).} By contrast there may well be infinitely many systems of the \(z_\alpha\) with \(\sigma=1\); but as one readily sees, they must be related in this simple way: \emph{they can all be formed by taking linear combinations of one of them and the system of the \(z_\alpha^{(1)}\).} In this sense we will say \emph{that there can be only \Sp{one} essentially new system of the \(z_\alpha\) with \(\sigma=1\), which will, incidentally, have \(80\) free zeros on \(F_{660}\);} we call this system \(z_\alpha^{(2)}\) and will now actually construct \(z_\alpha^{(1)}\) and \(z_\alpha^{(2)}\).

Forming the series (2) \Go{en-f-II-357}{p. 357} for the quadratic form \((2,22,66)\) gives us the system of the \(z_\alpha^{(1)}\); for these moduli \(z_\alpha^{(1)}\) we calculate the following initial terms:
\[\left\{\begin{aligned} z_1&=-2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{23}{22}}(1-4r+3r^2+5r^3-5r^4+\cdots),\\ z_3&=-2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{9}{22}}(1-3r+*+4r^3+3r^4+\cdots),\\ z_9&=-2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{15}{22}}(1-3r-r^2+8r^3+*+\cdots),\\ z_5&=-2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{3}{22}}(1-3r+*+5r^3+*+\cdots),\\ z_4&=+2\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{5}{22}}(1-3r+*+5r^3-r^4+\cdots). \end{aligned}\right. \tag{2}\]
From the remarks on \Go{en-f-II-353}{p. 353} we see that this is the system of the \(z_\alpha\) expressible in terms of \(\vartheta_1\). For completeness let us derive the expressions here, but for once let the subscript \(\alpha\) run through the numbers \(1,\penalty300 2,\penalty300 \ldots,\penalty300 5\); we then have:
\[z_\alpha=(-1)^{\alpha+1}\cdot 2i\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\cdot r^{\frac{\alpha^2}{22}}\vartheta_1(\alpha\omega\pi,r^{11}). \tag{3}\]

To construct, last of all, the system \(z_\alpha^{(2)}\) we had in mind, recall that for \(n=8h+3\), in the discussion in chapter 3 of the cases with odd \(p\) (cf. \Go{en-f-II-347}{p. 347}), we had to take \emph{three} distinct individual forms from each class of quadratic forms in question. On the other hand, we could keep to a single form, but then we still had to form the two special kinds of series given by formulas (5) and (6) \Go{en-f-II-347}{p. 347}. This is the course we take now: we form the series defined in general in (2) \Go{en-f-II-357}{p. 357}, again using the quadratic form \((2,22,66)\) that we have just used, but now with the summation conditions: \NFolio{II}{405}\[\xi\equiv-\alpha\Mod{11},\quad \xi+\eta\equiv 1\Mod{2}. \tag{4}\]
We then arrive, without of course going through the details of the calculation here, at precisely a system of moduli of the kind we called \(z_\alpha^{(2)}\) above; let us note above all its initial terms:
\[\left\{\begin{aligned} z_1&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{22}}(1+10r+\cdots),\\ z_3&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{9}{22}}(11-14r+\cdots),\\ z_9&=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{15}{22}}(2+20r+\cdots),\\ z_5&=+\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{3}{22}}(6-11r+\cdots),\\ z_4&=-\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{5}{22}}(4-26r+\cdots). \end{aligned}\right. \tag{5}\]

Finally, let us also work out at once how our three systems of moduli behave under \(S\) and \(T\), as follows directly from the earlier rules. If, after normalizing the first two systems \(z^{(1)}\), \(z^{(2)}\), we use the notation
\[\zeta_\alpha=z_\alpha\sqrt{\Delta}, \tag{6}\]
\emph{then the two systems of the \(\zeta_\alpha\), of dimension \(-8\), are certainly cogredient.} For the number denoted by \(p\) in ch. 3 is simply 1 for both systems, so we copy from (1) and (2) \Go{en-f-II-313}{p. 313}:
\[\left\{\begin{array}{ll} (S) & \zeta_1'=\varepsilon^6\zeta_1,\quad \zeta_3'=\varepsilon^{10}\zeta_3,\quad \zeta_9'=\varepsilon^2\zeta_9,\quad \zeta_5'=\varepsilon^7\zeta_5,\quad \zeta_4'=\varepsilon^8\zeta_4, \\ (T) & \begin{aligned} i\sqrt{11}\zeta_\alpha'=(\varepsilon^{\alpha}-\varepsilon^{-\alpha})\zeta_1&+(\varepsilon^{3\alpha}-\varepsilon^{-3\alpha})\zeta_3+(\varepsilon^{9\alpha}-\varepsilon^{-9\alpha})\zeta_9\\ &+(\varepsilon^{5\alpha}-\varepsilon^{-5\alpha})\zeta_5+(\varepsilon^{4\alpha}-\varepsilon^{-4\alpha})\zeta_4, \end{aligned} \\ (U) & \zeta_1'=\zeta_3,\quad \zeta_3'=\zeta_9,\quad \zeta_9'=\zeta_5,\quad \zeta_5'=\zeta_4,\quad \zeta_4'=\zeta_1. \end{array}\right. \tag{7}\]
Here we have also added a third substitution \(U\), one congruent modulo 11 to \(\begin{pmatrix} 3, & 0 \\ 0, & 4 \end{pmatrix}\); we will often use it in later calculations. The system of the \(z_\alpha^{(3)}\) stands on its own: for this system \(p=2\), and 2 is a quadratic non-residue of 11. To find the substitutions of the \(z_\alpha^{(3)}\), we must therefore replace \(\varepsilon\) by \(\varepsilon^2\) in (7); thus for \(S\) and \(T\) we find:
\[\left\{\begin{array}{ll} (S) & z_1'=\varepsilon z_1,\quad z_3'=\varepsilon^9z_3,\quad z_9'=\varepsilon^4z_9,\quad z_5'=\varepsilon^3z_5,\quad z_4'=\varepsilon^5z_4, \\ (T) & \begin{aligned} -i\sqrt{11}z_\alpha'=(\varepsilon^{2\alpha}-\varepsilon^{-2\alpha})z_1&+(\varepsilon^{6\alpha}-\varepsilon^{-6\alpha})z_3+(\varepsilon^{7\alpha}-\varepsilon^{-7\alpha})z_9\\ &+(\varepsilon^{10\alpha}-\varepsilon^{-10\alpha})z_5+(\varepsilon^{8\alpha}-\varepsilon^{-8\alpha})z_4. \end{aligned} \end{array}\right. \tag{8}\]
\NFolio{II}{406}Comparing with (7) shows \emph{that our third system of moduli in the order \(z_4\), \(z_1\), \(z_3\), \(z_9\), \(z_5\) is contragredient to the \(\zeta_\alpha\) in their original order.} The bilinear combination
\[z_1\zeta_3+z_3\zeta_9+z_9\zeta_5+z_5\zeta_4+z_4\zeta_1,\]
where the \(\zeta_\alpha\) are the moduli of either of the two systems but the \(z_\alpha\) are those of the third system \(z_\alpha^{(3)}\), will accordingly give an integral modular form of \emph{level one}; it must, however, vanish identically, since it vanishes at \(\omega=i\infty\) and has dimension \(-10\). \emph{Thus each of the two systems of the \(\zeta_\alpha\) is linked to the system of the \(z_\alpha=z_\alpha^{(3)}\) by the identity:}
\[z_1\zeta_3+z_3\zeta_9+z_9\zeta_5+z_5\zeta_4+z_4\zeta_1=0. \tag{9}\]
If, incidentally, we substitute the series expansions (1) together with (2) or (5) into (9) and then arrange the terms once again in ascending powers of \(r\), all the coefficients of the resulting series must be identically zero. Carrying out this calculation does in fact confirm the coefficients of the expansions given in (1), (2) and (5).

\SecHead{\SecMark{2-5-5-s2}{§ 2. On finding the algebraic relations among the zα; the special case of the zα⁽¹⁾}}{§ 2.}{On finding the algebraic relations among the \(z_\alpha\); the special case of the \(z_\alpha^{(1)}\).}
The question of what algebraic relations hold for the moduli of a single system can be answered systematically for \(n=11\), just as it always can elsewhere. In posing the problem, we first specify the dimension \(\nu\) of the relations sought, which are of course homogeneous in the \(z_\alpha\). \emph{We will then ask at once for all the linearly independent relations of degree \(\nu\) among the \(z_\alpha\). Later we may interpret them geometrically as just as many linearly independent surfaces, each of which would contain the whole corresponding curve of the \(z_\alpha\).} But we can always take the left side of such a relation \(f(z_\alpha)=0\) to reproduce itself under the operation \(S\) up to a particular root of unity. For if \(f(z_\alpha)\) split into several parts that picked up different eleventh roots of unity under \(S\), we would plainly have to set each of these parts equal to zero separately. We therefore take the following route to answer our question:

We first form all products of \(\nu\) factors \(z_\alpha\) and sort them into \emph{eleven classes}, according to the eleventh root of unity they acquire as a factor under \(S\). The class with factor \NFolio{II}{407}\(\varepsilon^0=1\) stands by itself; the other ten classes fall into two sets of five, the classes in each set being carried into one another by the operation \(U\). Now form a homogeneous linear function, with numerical coefficients, of the products of the \(z_\alpha\) in each class. This function, which we may again call \(f(z_\alpha)\), is an integral modular form of dimension \(-2\nu\), in general adjoint to level 11, and as such has valence \(110\nu\) on the principal polygon \(F_{660}\). But a good many of the \(110\nu\) zeros lie at the points \(c\) of the polygon, no matter how we have chosen the coefficients of \(f(z_\alpha)\). It is convenient here to consider separately the five points \(c\) that come from the cusps of the polygon \(\omega=i\infty\), \(U(i\infty)\), \(U^2(i\infty)\), \(\ldots\), setting them apart from the other 55 points \(c\). At these last points \(f(z_\alpha)\) behaves uniformly; for example, \(f(z_\alpha^{(1)})\) will vanish to order \(\frac{3\nu}{2}\) at each of the 55 points in question, leaving only \(\frac{55\nu}{2}\) zeros. At the five points \(c\) we set apart first, however, \(f(z_\alpha)\) will in general vanish to still higher order, as one can always readily see in each case from the sets of formulas (1) or (2), (5) \Go{en-2-5-5-s1}{§ 1}.

The argument so far, as already mentioned, applies to any choice of the coefficients of \(f(z_\alpha)\). Now we may try to choose the coefficients so that as many as possible of the remaining zeros fall at the five special points \(c\) of the polygon. To do this, we try to choose the coefficients so as to cancel as many initial terms as possible in the power series expansions of \(f(z_\alpha)\), \(f(z_{3\alpha})\), \(f(z_{9\alpha})\), \(\ldots\) in \(r\). \emph{If we can choose the coefficients so that the total number of zeros of \(f(z_\alpha)\) at the points \(c\) exceeds \(110\nu\), then this \(f(z_\alpha)\) must obviously be identically zero on the polygon;} here \(f(z_\alpha)=0\) will combine exactly \(\varkappa\) linearly independent relations if \(\varkappa\) coefficients of \(f(z_\alpha)\) are left undetermined in this calculation. --- It is easy to see, though, that by this route we must also arrive at all the relations of degree \(\nu\).

Now note further: the valence of \(f(z_\alpha)\) grows in proportion to \(\nu\), but the number of products of the \(z_\alpha\) in each class, that is, the number of coefficients available in \(f(z_\alpha)\), grows much faster. We may therefore expect to be able to give relations \(f(z_\alpha)=0\) whenever \NFolio{II}{408}\(\nu\) exceeds a certain bound, and in particular the question arises \emph{what the smallest value of \(\nu\) is for which there are relations \(f(z_\alpha)=0\).} Once we have found relations of degree \(\nu\), \(f(z_\alpha)=0\), \(f'(z_\alpha)=0\), \(\ldots\), we can of course already derive equations of degree \((\nu+1)\) and so on among the \(z_\alpha\) by forming, for example, combinations
\[z_\beta f(z_\alpha)+z_\gamma f'(z_\alpha)+\cdots=0\]
and similar ones of higher degree\Fn{Incidentally, Mr. Hilbert has proved that there is always a \emph{finite} number of independent relations \(f(z_\alpha)=0\), \(f'(z_\alpha)=0\), \(\ldots\) (of different dimensions \(\nu\)), from which \emph{all} the remaining relations can be written, as in the text, with the aid of integral rational combinations \(g\), \(g'\), \(\ldots\) in the form
\[g(z_\alpha)f(z_\alpha)+g'(z_\alpha)f'(z_\alpha)+\cdots=0.\]
See his paper on the subject in Mathem. Annalen vol. 36 (1889).}.

Let us now illustrate this general argument with the system of moduli \(z_\alpha^{(1)}\). Since these five quantities are linearly independent, let us start with \(\nu=2\). The 15 \emph{quadratic} combinations of the \(z_\alpha\) are distributed among ten classes in such a way that each class in one set contains two products of the \(z_\alpha\), namely \(z_\alpha^2\) and \(z_{3\alpha}z_{9\alpha}\), while the classes in the other set each contain only \emph{one} product. Thus if there are any quadratic identities among the moduli \(z_\alpha\) at all, they will be the five conjugate identities:
\[az_\alpha^2+bz_{3\alpha}z_{9\alpha}=0.\FnM\tag{1}\]\FnT{Here we simply write \(z_\alpha\) throughout in place of \(\zeta_\alpha\), so that we can substitute the series expansions (2) § 1 directly.}
But if we take \(\alpha=1\) here, we see from the series (2) \Go{en-2-5-5-s1}{§ 1} that the two terms of (1) vanish to different orders at \(\omega=i\infty\). Equation (1) therefore cannot hold identically with nonzero \(a\), \(b\), and so it follows: \emph{There are no algebraic relations of degree two among the five moduli \(z_\alpha^{(1)}\).}

The 35 \emph{cubic} combinations of the \(z_\alpha\) first give us the five products \(z_\alpha^2z_{3\alpha}\) for the class with factor \(\varepsilon^0=1\), and so we must consider whether there are relations of the form
\[c_1z_1^2z_3+c_3z_3^2z_9+c_9z_9^2z_5+c_5z_5^2z_4+c_4z_4^2z_1=0.\tag{2}\]
At \(\omega=i\infty\), however, the fourth term of (2) vanishes to lower order than all the others, so that in the identity (2) we must have \(c_5=0\). Now apply the substitution \(U\) to (2), and the same argument gives \(c_9=0\), and so on. There is therefore \NFolio{II}{409}no relation (2) with nonzero \(c_\alpha\). The remaining 30 cubic combinations of the \(z_\alpha\) are distributed three to a class among the ten classes of the two sets, and we see from them that any cubic identities that might still hold would have to take one of the forms:
\[\begin{gathered} a_1z_\alpha^3+b_1z_{4\alpha}^2z_{9\alpha}+c_1z_\alpha z_{3\alpha}z_{9\alpha}=0,\\ a_2z_\alpha z_{3\alpha}^2+b_2z_{3\alpha}z_{4\alpha}^2+c_2z_\alpha z_{5\alpha}z_{9\alpha}=0.\end{gathered}\]
But it is again easy to see, by looking at what happens at \(\omega=i\infty\), that neither equation can hold identically with nonzero \(a\), \(b\), \(c\). Hence the theorem: \emph{There are no algebraic relations of degree three for the \(z_\alpha^{(1)}\) either.}

But \emph{biquadratic} relations among the \(z_\alpha\) do exist. We need not derive them in the systematic way we have just used, but can copy them from equation (9) \Go{en-f-II-314}{p. 314}, which we proved at the time quite generally for the \(z_\alpha\) expressible in terms of the function \(\vartheta_1\). First we set the four numbers \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) in the cited relation equal to 0, \(\alpha\), \(2\alpha\), \(3\alpha\) in that order, with \(\alpha\), as always, denoting an arbitrary quadratic residue of 11. \emph{This gives a first system of five conjugate biquadratic identities of the \(z_\alpha\):}
\[z_\alpha^3z_{5\alpha}+z_{9\alpha}^3z_{4\alpha}+z_{3\alpha}^3z_\alpha=0. \tag{3}\]
Next set the \(\alpha_i\) in formula (9) \Go{en-f-II-314}{p. 314} equal to 0, 1, 2, 4 in that order, \emph{and we get a second system of five conjugate biquadratic relations:}
\[z_\alpha^2z_{5\alpha}z_{9\alpha}+z_\alpha z_{3\alpha}z_{4\alpha}^2-z_{3\alpha}z_{5\alpha}z_{9\alpha}^2=0. \tag{4}\]
We follow up relations (4) with this calculation. Call the left side of (4) \(h(z_\alpha)\) and note that \(h(z_\alpha)\) belongs to the class with factor \(\varepsilon^{10\alpha^2}\). Now define \(f(z_\alpha)\) by:
\[z_{3\alpha}h(z_\alpha)+z_{9\alpha}h(z_{9\alpha})=z_\alpha f(z_\alpha). \tag{5}\]
A short calculation shows that the left side of (5) has the factor \(z_\alpha\), so \(f(z_\alpha)\) is again an integral homogeneous function of degree four in the \(z_\alpha\), and under the substitution \(S\) it takes the factor \(\varepsilon^{3\alpha^2}\). But since the left side of (5) vanishes identically, so does \(f(z_\alpha)\), \emph{giving us five further conjugate biquadratic relations:}
\[z_{3\alpha}^2z_{4\alpha}^2+z_{4\alpha}z_{9\alpha}^3-z_{4\alpha}^2z_{5\alpha}z_{9\alpha}+z_\alpha z_{3\alpha}z_{5\alpha}z_{9\alpha}=0. \tag{6}\]

The fifteen relations (3), (4), (6) are distributed among the ten classes so that the only relations sharing a class are a relation (3) and the relation (6) for the same \(\alpha\). These \NFolio{II}{410}two relations are certainly linearly independent, however, and since relations can plainly be linearly dependent only within the same class, we reach the result: \emph{The fifteen equations \((3)\), \((4)\), \((6)\) form a system of linearly independent relations of degree four that hold among the moduli \(z_\alpha\) of the first system}\Fn{Mr. Klein derived the fifteen biquadratic relations among the moduli of the first system of the \(z_\alpha\) by direct considerations in vol. 15 l. c.}.

We will not consider further relations for the \(z_\alpha^{(1)}\) separately.

\SecHead{\SecMark{2-5-5-s3}{§ 3. Invariant combinations of the zα belonging to G₆₆₀ and their relation to the modular forms g₂, g₃, Δ of level one}}{§ 3.}{Invariant combinations of the \(z_\alpha\) belonging to \(G_{660}\) and their relation to the modular forms \(g_2\), \(g_3\), \(\Delta\) of level one.}
In the theory of level 7 (I, \Go{en-f-I-733}{p. 733}) we formed several integral homogeneous functions of the \(z_\alpha\) used there, which had the property that the 168 substitutions of those \(z_\alpha\) left them unchanged not only in value but also in \emph{form}. The question is whether we can form analogous combinations at level 11 from the 5 “variables” \(z_\alpha\) or \(\zeta_\alpha\), which we could call \emph{invariants of the group \(G_{660}\)}. If we later substitute for the variables in any one such invariant either the \(\zeta_\alpha\) of one of the two systems or the \(z_\alpha^{(3)}\), the resulting expressions (as functions of \(\omega_1\), \(\omega_2\)) must either vanish identically or be integral modular forms of level one.

For a systematic derivation of these invariants of \(G_{660}\) we can use the ideas of the preceding section. If the invariant is to be homogeneous of dimension \(\nu\) in the \(z_\alpha\), we will consider only the products of \(\nu\) factors \(z_\alpha\) from the single class that stands apart: the products invariant under \(S\). Then form a linear combination of these products that is symmetric in each set of five products that arise from one another under \(U\). We can then shorten the rest of the derivation by using form-theoretic arguments based on the transformation polygon \(F_{12}\). Let us see at once how this is done in an example.

Products of the \(z_\alpha\) invariant under \(S\) first appeared at \(\nu=3\), and there we found the five products \(z_\alpha^2z_{3\alpha}\). Thus there can be at most the one invariant of degree three:
\[\Phi(z_\alpha)=z_1^2z_3+z_3^2z_9+z_9^2z_5+z_5^2z_4+z_4^2z_1.\tag{1}\]
Rather than checking directly whether \(\Phi(z_\alpha)\) really is \NFolio{II}{411}invariant under \(T\) as well, which would take a somewhat cumbersome calculation, we proceed indirectly as follows. Substitute the \(z_\alpha^{(1)}\) in particular into (1). Then \(\Phi\left(z_\alpha^{(1)}\right)\) is a modular form of dimension \(-6\) adjoint to the polygon \(F_{12}\). But the \(z_\alpha^{(1)}\) become moduli of level 11 when multiplied by \(\sqrt{\Delta}\), so the quotient \(\Phi\left(z_\alpha^{(1)}\right):\sqrt{\Delta}\) is a function belonging to the polygon \(F_{12}\). We calculate at once from (2) \Go{en-f-II-404}{p. 404} that it takes the value 8 at \(\omega=i\infty\), so it can become infinite only at the other cusp \(\omega=0\) of \(F_{12}\). Here, however, each individual \(z_\alpha^{(1)}\) has a zero of order \(\frac{3}{2}\), so \(\Phi\left(z_\alpha^{(1)}\right)\) has a zero of order either \(\frac{9}{2}\) or \(\frac{11}{2}\), as follows at once from the valence 6 of \(\Phi\). Since \(\sqrt{\Delta}\) has a zero of order \(\frac{11}{2}\) at that point, it follows that either the quotient \(\Phi\left(z_\alpha^{(1)}\right):\sqrt{\Delta}\) remains finite everywhere on \(F_{12}\), or it is a univalent function on \(F_{12}\). But the latter contradicts the fact that \(F_{12}\) has genus \(p=1\), \emph{so we find the relations:}
\[\Phi\left(z_\alpha^{(1)}\right)=8\sqrt{\Delta},\quad \Phi\left(\zeta_\alpha^{(1)}\right)=8\Delta^2. \tag{2}\]
Now suppose \(T\) carries \(\Phi(z_\alpha)\) into \(\Phi'(z_\alpha)\). The equation \(\Phi(\zeta_\alpha)-\Phi'(\zeta_\alpha)=0\) then holds independently of the particular values of \(\omega_1\), \(\omega_2\); but it must already hold identically in the \(\zeta_\alpha\), since we saw in the preceding section that there are no cubic relations among the \(z_\alpha^{(1)}\). \emph{The form \(\Phi(z_\alpha)\) really is, then, an invariant of \(G_{660}\)}\Fn{In these statements, let the general notation \(z_\alpha\) also include the normalized moduli of the first two systems.}.

By similar arguments one can show that there is no invariant of degree four of \(G_{660}\). But we now have a simple way to form \emph{an invariant of degree five} from \(\Phi(z_\alpha)\). As at earlier levels, for example at \(n=7\), we simply \emph{calculate the Hessian determinant of \(\Phi\):}
\[\Psi(z_\alpha)=\begin{vmatrix} z_1 & z_4 & 0 & 0 & z_5 \\ z_4 & z_3 & z_1 & 0 & 0 \\ 0 & z_1 & z_9 & z_3 & 0 \\ 0 & 0 & z_3 & z_5 & z_9 \\ z_5 & 0 & 0 & z_9 & z_4 \end{vmatrix},\tag{3}\]
\emph{and find the following explicit expression for the invariant of degree five thus obtained:}
\[\Psi(z_\alpha)=\sum_{\alpha}z_\alpha z_{9\alpha}^2(z_\alpha^2-z_{3\alpha}z_{9\alpha})+3z_1z_3z_9z_5z_4. \tag{4}\]

\NFolio{II}{412}Passing over the next few values of \(\nu\), let us go straight to \(\nu=11\). Here we can proceed much as we did in I, \Go{en-f-I-739}{p. 739} (4) in the problem of the \(\mathsf{A}_\alpha\) for \(n=7\). Note that \(z_\alpha^{11}\), or equally \((i\sqrt{11}z_\alpha)^{11}\), belongs to the division polygon of order 11 (since this modular form is invariant under \(S\)), and so the modular substitutions carry it into 60 distinct conjugate moduli in all. From the form of the substitutions of the \(z_\alpha\) we can readily derive these 60 conjugate quantities, and their sum gives us \emph{an invariant of degree \(11\) belonging to \(G_{660}\):}
\[\begin{gathered} \mathsf{X}(z_\alpha)=(i\sqrt{11})^{-11}\cdot\sum_{\alpha}\{(i\sqrt{11}\cdot z_\alpha)^{11}\\ +\sum_{\beta=0}^{10}[(\varepsilon^{\alpha}-\varepsilon^{-\alpha})\varepsilon^{6\beta}z_1+(\varepsilon^{3\alpha}-\varepsilon^{-3\alpha})\varepsilon^{10\beta}z_3+(\varepsilon^{9\alpha}-\varepsilon^{-9\alpha})\varepsilon^{2\beta}z_9\\ +(\varepsilon^{5\alpha}-\varepsilon^{-5\alpha})\varepsilon^{7\beta}z_5+(\varepsilon^{4\alpha}-\varepsilon^{-4\alpha})\varepsilon^{8\beta}z_4]^{11}\}. \end{gathered} \tag{5}\]
To be sure, we still have to show by a short calculation that the expression on the right side of (5) does not vanish identically in the \(z_\alpha\). We will see in a moment whether it vanishes identically in \(\omega_1\), \(\omega_2\) when we identify the \(z_\alpha\) with the moduli of one of our three systems \(\zeta_\alpha\), \(z_\alpha^{(3)}\).~---

We now substitute the moduli of each of the three systems in turn into the three invariants we have found, and relate the resulting expressions to the moduli of level one. The meaning of \(\Phi\left(\zeta_\alpha^{(1)}\right)\) is already given in (2). The expression defined by \(\Psi\left(z_\alpha^{(1)}\right)\) becomes an integral modular form of level one and dimension \(-16\) when multiplied by \(\sqrt{\Delta}\), so in the usual way we are led to set:
\[\Psi\left(z_\alpha^{(1)}\right)=ag_2\sqrt{\Delta}. \tag{6}\]
But the series expansion of the left side of (6) has no term with the power \(r^{\frac{1}{2}}\), so \(a=0\). Further, at \(\omega=i\infty\) all the other \(z_\alpha^{(1)}\) vanish in comparison with \(z_5^{(1)}\), so for the third invariant we have:
\[\lim_{\omega=i\infty}\mathsf{X}\left(z_\alpha^{(1)}\right)=z_5^{11}=-2^{11}\left(\frac{2\pi}{\omega_2}\right)^{22}r^{\frac{3}{2}}, \tag{7}\]
as one can easily show. On the other hand, \(\mathsf{X}\left(z_\alpha^{(1)}\right)\) is an integral modular form that is brought back to level one by multiplication by \(\sqrt{\Delta}\), so by its dimension and the approximation (7) it must be proportional to \(g_2\Delta\sqrt{\Delta}\). We can easily \NFolio{II}{413}finish the calculation and summarize the results for the \(z_\alpha^{(1)}\) in the following theorem: \emph{The three invariants \((1)\), \((3)\), \((5)\) of \(G_{660}\), formed from the moduli \(\zeta_\alpha^{(1)}\) of our first system, give the identities:}
\[\Phi(\zeta_\alpha)=8\Delta^2,\quad \Psi(\zeta_\alpha)=0,\quad \mathsf{X}(\zeta_\alpha)=-2^{13}\cdot 3g_2\Delta^7. \tag{8}\]
\emph{The relation of the \Sp{first} system of moduli \(\zeta_\alpha\) to the Hauptmodul \(J\) of level one is therefore as follows:}
\[\frac{\mathsf{X}^3(\zeta_\alpha)}{\Phi^{11}(\zeta_\alpha)}=-1728J(\omega). \tag{9}\]

For the second system of moduli, the \(\zeta_\alpha^{(2)}\) corresponding to formulas (5) \Go{en-f-II-405}{p. 405}, the expression for \(\mathsf{X}(\zeta_\alpha)\) in terms of \(g_2\) and \(g_3\) turns out a little more complicated; we are readily led to set:
\[\mathsf{X}(\zeta_\alpha)=(ag_2^3+bg_3^2)g_2\Delta^6, \tag{10}\]
where the two numbers \(a\), \(b\) certainly are not in the ratio \(1:-27\), so that no power of \(\Delta\) higher than the sixth occurs on the right side of (10). To finish determining formula (10), which we will not do here, we would thus need two terms of the series expansion of \(\mathsf{X}(\zeta_\alpha)\). The expressions for \(\Phi\) and \(\Psi\) are simpler; \emph{for these two invariants, formed from our second system of moduli \(\zeta_\alpha^{(2)}\), we find the following representations in terms of \(g_2\), \(g_3\):}
\[\Phi(\zeta_\alpha)=-3^2\cdot 13\Delta^2,\quad \Psi(\zeta_\alpha)=2^6\cdot 3^2\cdot 5g_2\Delta^3, \tag{11}\]
\emph{from which we get the expression for \(J(\omega)\) in the \Sp{second} system of moduli \(\zeta_\alpha\):}
\[3^4\cdot 13^5\cdot\frac{\Psi^3(\zeta_\alpha)}{\Phi^5(\zeta_\alpha)}=-2^{18}\cdot 5^3\cdot J. \tag{12}\]

Finally, in the system of moduli \(z_\alpha^{(3)}\) both invariants \(\Phi\) and \(\Psi\) necessarily vanish identically, since otherwise they would be integral modular forms of level one, of dimensions \(-6\) and \(-10\), vanishing at \(\omega=i\infty\); \emph{in all, then, for the \Sp{third} system of moduli, the \(z_\alpha^{(3)}\), we find the relations:}
\[\Phi(z_\alpha)=0,\quad \Psi(z_\alpha)=0,\quad \mathsf{X}(z_\alpha)=-2^5\cdot 3^4g_2g_3\Delta. \tag{13}\]
Thus to express \(J\) in terms of the \(z_\alpha^{(3)}\), we would have to bring in further invariants of \(G_{660}\)\Fn{The invariant forms \(\Phi\), \(\Psi\), \(\mathsf{X}\), as well as their study for the first system of moduli \(z_\alpha^{(1)}\) (formulas (8) and (9) of the text), were already fully worked out by Mr. Klein in the work cited.}.~---

\NFolio{II}{414}\SecHead{\SecMark{2-5-5-s4}{§ 4. On the geometric figures of degrees 20, 80 and 50 in the space R₄ corresponding to the three systems of the zα}}{§ 4.}{On the geometric figures of degrees 20, 80 and 50 in the space \(R_4\) corresponding to the three systems of the \(z_\alpha\)\Fn{The geometric discussions given here and in the following section should be taken as something of an aside. They are meant to make the relations among the three systems of moduli of the \(z_\alpha\) easier to picture, but will be used only in passing later on in the theory of the resolvents of degrees 11 and 12.}.}
The formulas of the preceding section take on a new meaning when we interpret the \(\zeta_\alpha\) geometrically, in the usual way, \emph{as homogeneous coordinates in a space \(R_4\) of four dimensions}. In \(R_4\) we take as our basis an arbitrary coordinate pentahedron made up of five linear “spaces” with no point common to all five\Fn{For consistency we use the term “spaces” without qualification for the \emph{three}-dimensional figures of \(R_4\) represented by a \emph{single} equation among the coordinates \(\zeta_\alpha\). We can use this terminology here because in the \(R_4\) of the text we are dealing only with figures of one, two or three dimensions.}, and first refer to it the point coordinates \(\zeta_1\), \(\zeta_3\), \(\ldots\). In keeping with the contragredience of the third system of moduli to the first two, we supplement these coordinates with “space” coordinates (formed analogously to the line coordinates of plane geometry and the plane coordinates of ordinary solid geometry). Let us call these new coordinates \(z_\alpha\); each particular choice of them fixes a linear space lying in \(R_4\). We determine them so that the equation
\[z_1\zeta_3+z_3\zeta_9+z_9\zeta_5+z_5\zeta_4+z_4\zeta_1=0\tag{1}\]
indicates that the point \((\zeta_\alpha)\) and the space \((z_\alpha)\) are incident. Now apply a collineation of \(R_4\), and the \(z_\alpha\) will indeed transform contragrediently to the \(\zeta_\alpha\), as they should.

With \(R_4\) set up in this way, there are many geometric figures to consider. \emph{By § \(1\) the points \(\zeta_\alpha=\zeta_\alpha^{(1)}\) trace a curve \(C_{20}\) of order twenty lying properly in \(R_4\), while the points \(\zeta_\alpha=\zeta_\alpha^{(2)}\) similarly trace a \(C_{80}\) of order eighty.} Both curves are \emph{simply} covered (as is easily proved\Fn{Namely, from the fact that the 660 substitutions of the \(\zeta_\alpha\) are \emph{distinct} and that the dependence of \(J\) on each system of the \(\zeta_\alpha\) is \emph{single-valued}; cf. (9) and (12) \Go{en-2-5-5-s3}{§ 3}.}), and so are in \emph{one-to-one} correspondence with one another. Now the correspondence of \(C_{20}\) with \(C_{80}\) is undisturbed by the 660 collineations of \(G_{660}\). So if we join each pair of corresponding points of the two curves by a straight line, \emph{all these lines together give \NFolio{II}{415}a ruled surface in \(R_4\), which the \(660\) collineations of \(G_{660}\) transform into itself.}

We can also think of this ruled surface as arising in another way. Take \(\varkappa_1\), \(\varkappa_2\) as parameters and form the five moduli of level 11:
\[\zeta_\alpha=\varkappa_1\zeta_\alpha^{(1)}+\varkappa_2\zeta_\alpha^{(2)}. \tag{2}\]
They are of course cogredient with the \(\zeta_\alpha^{(1)}\), \(\zeta_\alpha^{(2)}\); at \(\omega=i\infty\), on the other hand, they will behave like the \(\zeta_\alpha^{(2)}\), as we find by comparing formulas (2) and (5) \Go{en-2-5-5-s1}{§ 1}. From this last fact we conclude: \emph{For arbitrarily fixed \(\varkappa_i\), the \(\zeta_\alpha\) defined in \((2)\) trace a \(C_{80}\) in \(R_4\) as \(\omega\) sweeps over the polygon \(F_{660}\); only for \(\varkappa_2=0\) does a \(C_{20}\) take the place of the \(C_{80}\).} But we see at once \emph{that all the curves \(C_{80}\) we can get in this way generate precisely the ruled surface described above.} The question now is how to explain geometrically why the order of the curve suddenly drops from 80 to 20 at \(\varkappa_2=0\). The answer follows almost immediately from the fact that of the 80 movable zeros of the linear combination \(\sum c_\alpha\zeta_\alpha\) formed from the moduli (2), sixty become fixed at the points \(c\) of the polygon \(F_{660}\) in the special case \(\varkappa_2=0\). To these 60 points \(c\) there correspond just as many straight lines on the ruled surface, and we can now state the theorem: \emph{For \(\varkappa_2=0\), the \(C_{80}\) corresponding to the system of moduli \((2)\) splits into those \(60\) straight lines and the curve \(C_{20}\) of the system \(\zeta_\alpha^{(1)}\).}

Picture, then, how the curves \(C_{80}\) run over the ruled surface. One of those 60 straight lines is the edge of the pentahedron opposite the “plane” of the coordinate pentahedron represented by \(\zeta_1=0\), \(\zeta_5=0\). Near this line all the curves \(C_{80}\) on the ruled surface converge toward the vertex \(\zeta_1\gtrless 0\), \(\zeta_3=\zeta_9=\cdots=0\) of the pentahedron. But as \(\varkappa_2\) becomes smaller, the \(C_{80}\) hug the line in question and the \(C_{20}\) more and more closely. The same happens at the other 59 lines, which arise from the first under an icosahedral \(G_{60}\) contained in \(G_{660}\).

Finally, to the \emph{third} system of moduli \(z_\alpha\) there corresponds \emph{a figure in \(R_4\) made up of \(\infty^1\) linear spaces, analogous to the developable surfaces of ordinary solid geometry;} we must assign this figure \emph{class} 50, since through each point of \(R_4\) pass 50 linear spaces belonging to the figure. Our new figure will of course also be carried into itself by the 660 collineations. \emph{By equation \((9)\) § \(1\), each individual linear space of} \NFolio{II}{416}\emph{this figure intersects the ruled surface (besides other components) in the straight line uniquely assigned to the point in question of the figure of class \(50\) by their common relation to the polygon \(F_{660}\).} This last figure is thus actually \emph{in perspective} with the ruled surface, with which it is in one-to-one correspondence.

\SecHead{\SecMark{2-5-5-s5}{§ 5. Intersection of the curves C₂₀, C₈₀ and the ruled surface with the spaces Φ(ζ)=0 and Ψ(ζ)=0}}{§ 5.}{Intersection of the curves \(C_{20}\), \(C_{80}\) and the ruled surface with the spaces \(\Phi(\zeta)=0\) and \(\Psi(\zeta)=0\).}
To the figures in \(R_4\) considered in the preceding section we now add \emph{the cubic space} \emph{represented by}
\[\Phi(\zeta_\alpha)=0,\tag{1}\]
which also has the important property that the 660 collineations of \(R_4\) carry it into itself. When we intersect the space (1) with one of the curves \(C_{80}\) or \(C_{20}\), we can use arguments we used repeatedly in vol. I, for example for \(n=7\) (\Go{en-f-II-696}{p. 696}). If one of our curves does not lie wholly in the space \(\Phi=0\), that space cuts out on the curve a system of points invariant under \(G_{660}\). For just this reason the number of points of intersection must be expressible in terms of nonnegative integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) in the form:
\[660\alpha+330\beta+220\gamma+60\delta, \tag{2}\]
where the points of the curve counted in the last three terms of (2) have their familiar special positions on the curve. Now \(\Phi=0\) cuts the \(C_{20}\) of the \(\zeta_\alpha^{(1)}\) in 60 points, so in (2) we must take \(\alpha=\beta=\gamma=0\), \(\delta=1\), since \(\Phi(\zeta_\alpha^{(1)})\) is not identically zero. \emph{The space \((1)\) thus cuts out on the \(C_{20}\) of the \(\zeta_\alpha^{(1)}\) the system of the \(60\) points \(c\)}, as a glance at the first formula in (8) \Go{en-f-II-413}{p. 413} at once confirms: these are precisely the points of the \(C_{20}\) at which \(\Delta\) vanishes. By the same argument we find \emph{that the space \((1)\) meets the \(C_{80}\) of the \(\zeta_\alpha^{(2)}\) in the system of sixty points \(c\) counted four times \((\delta=4)\).}

Now, to see more clearly what is going on, let us intersect the space \(\Phi=0\) directly with the ruled surface of the curves of the \(\zeta_\alpha\), and here an interesting argument comes in. In general the expression \(\Phi\) formed for the system of moduli \(\zeta_\alpha\) given in (2) \Go{en-2-5-5-s4}{§ 4}, as a modular form of level one, is proportional to \(\Delta^2\). But since \(\Phi\) is of degree three, there will be \NFolio{II}{417}three special values of the ratio \(\varkappa_1:\varkappa_2\) for which the usual initial term with the power \(r^2\) drops out of the expansion of \(\Phi(\zeta_\alpha)\). We calculate the following cubic equation for these special values \(\varkappa\):
\[8\varkappa_1^3-60\varkappa_1^2\varkappa_2+150\varkappa_1\varkappa_2^2-117\varkappa_2^3=0. \tag{3}\]
Solving it gives the three \emph{distinct} roots:
\[\frac{\varkappa_1}{\varkappa_2}=\frac{3}{2},\quad =\frac{6+i\sqrt{3}}{2},\quad =\frac{6-i\sqrt{3}}{2}. \tag{4}\]
You will already have noticed that these three systems of moduli \(\zeta_\alpha\) must give three expressions \(\Phi(\zeta_\alpha)\) that vanish identically, and again we put the result in the form of a geometric theorem: \emph{The space \((1)\) cuts out on the ruled surface \Sp{three} distinct curves from among the curves \(C_{80}\).} Any other \(\mathrm{C}_{80}\) (and the \(C_{20}\) as well) has only its points \(c\) in common with the space (1). By the theorem just given in italics, an individual one of the 60 straight lines \(c\) (of the ruled surface) has \emph{three} consecutive points in common with (1) at the corresponding point \(c\) of the \(C_{80}\). Yet it also meets the space \(\Phi=0\) at the corresponding point \(c\) of the \(C_{20}\). That line therefore lies wholly in the space \(\Phi=0\), since a straight line not lying in it meets it in only \emph{three} points. Putting all this together, we find, from the way the curves \(C_{80}\) cover the ruled surface, the result: \emph{The full intersection of the space \(\Phi=0\) with the ruled surface consists of three distinct curves \(C_{80}\) specified by \((4)\) together with the sixty straight lines \(c\).} It follows further that \emph{the ruled surface has order \(100\)}\Fn{To make sure of the argument we have just used, note that none of the figures we found in the intersection of the ruled surface with the space \(\Phi=0\) is counted more than once. For the three curves \(C_{80}\) this is easy to see from the argument above; in any case the fact that equation (3) of the text has no double root expresses it directly (compare, by contrast, equation (5) just below). But if one of the straight lines \(c\) were counted more than once in the intersection of the ruled surface and the space \(\Phi=0\), then the space \(\Phi=0\) would plainly have to meet the \(C_{20}\), which lies wholly on the ruled surface, more than once at that point \(c\). But as we have already found, that is not so.}.

The \emph{space of order five} \(\Psi=0\) must contain the whole \(C_{20}\) of the \(\zeta_\alpha^{(1)}\), since on this curve there is no invariant system of 100 points. On the other hand, 400 can be written in the form (2) only with \(\alpha=\beta=0\), \(\gamma=1\), \(\delta=3\). Thus if the space \(\Psi=0\) does not contain a given curve \(C_{80}\) entirely, it will cut out on the \(C_{80}\) the system of 220 points \(b\) counted once, but the 60 points \(c\) counted \NFolio{II}{418}three times. The corresponding formulas (8) and (11) \Go{en-2-5-5-s3}{§ 3} confirm these last statements.

To study the intersection of \(\Psi=0\) with the ruled surface, note that there are now five values of \(\varkappa_1:\varkappa_2\) for which \(\Psi\), formed from the corresponding \(\zeta_\alpha\), must vanish identically. The equation we find for these special parameters is:
\[(\varkappa_1-3\varkappa_2)(2\varkappa_1^2-13\varkappa_1\varkappa_2+20\varkappa_2^2)\varkappa_2^2=0, \tag{5}\]
with roots:
\[\varkappa_2^2=0,\quad \frac{\varkappa_1}{\varkappa_2}=3,\quad \frac{5}{2},\quad \frac{8}{2}.\tag{6}\]
\emph{The space \(\Psi=0\) thus cuts out on the ruled surface not only the \(C_{20}\) but also three distinct curves \(C_{80}\).} But since \(\Psi(\zeta_\alpha)\) is in general proportional to \(g_2\Delta^3\), \emph{the whole set of \(220\) lines \(b\) lying on the ruled surface will also be contained in its intersection with \(\Psi=0\).} If all the components of the intersection listed so far counted only once, together they would make up a curve of order \(220+20+3\cdot 80=480\). But \(\Psi=0\) cuts the ruled surface in a \(C_{500}\), so we are still missing a \(C_{20}\). Now, as you will have seen, \emph{new} components of the intersection are out of the question, so the missing \(C_{20}\) is our curve of the \(\zeta_\alpha^{(1)}\), as the double root \(\varkappa_2=0\) of (5) does indeed confirm. \emph{The \(C_{20}\) of the \(\zeta_\alpha^{(1)}\) therefore counts twice in this intersection}, and this can happen only if either \(\Psi=0\) is tangent to the ruled surface along the \(C_{20}\), or this \(C_{20}\) is a double curve of the space \(\Psi=0\).

Of these two possibilities, it is in fact the second that occurs. Indeed, if we differentiate the explicit expression \(\Psi(z_\alpha)\) with respect to any one of the five quantities \(z_\alpha\), we always get a biquadratic expression in the \(z_\alpha\) which is a linear combination of the left sides of two particular relations (3) and (6) \Go{en-f-II-409}{p. 409}. Thus all five first derivatives of \(\Psi(\zeta_\alpha)\) vanish identically at the points of the \(C_{20}\), \emph{so that the curve \(C_{20}\) is indeed a double curve of the space \(\Psi=0\) of order five.} The result we have just reached is the exact analog in \(R_4\) of an argument due to Sylvester and Clebsch in the theory of surfaces of order three in ordinary space \(R_3\)\Fn{See the detailed account of this theory in Salmon's Raumgeometrie (German edition, 3rd ed., 1880), Article 296 and following.}, and this becomes even clearer if we note \emph{that the fifteen distinct minors of order four of \((3)\) p. \(411\), set identically equal to zero, give back the fifteen} \NFolio{II}{419}\emph{relations of § \(2\).} If, in the same way in \(R_3\), we represent the Hessian surface of a surface of order three by setting a determinant of order four equal to zero, then setting the ten first minors equal to zero (by the theory just cited) gives the ten nodes of that Hessian surface. It is with this system of nodes, then, that we should compare, in our space \(R_4\), the \(C_{20}\) of the \(z_\alpha\) as a double curve of the Hessian surface \(\Psi=0\)\Fn{This sketches the line of thought by which Mr. Klein first derived the curve \(C_{20}\) of the \(z_\alpha\) l. c.}.

We break off these considerations here, though they could easily be carried further. We could now also pursue the equation \(\mathsf{X}(\zeta_\alpha)=0\), as well as the figures in space represented by \(\Phi(z_\alpha)=0\) and \(\Psi(z_\alpha)=0\). Above all, we could also turn things around and study further, from the function-theoretic side, the systems of the \(\zeta_\alpha\) corresponding to the particular parameter values (4) and (6), and go on to make extensive use of all that we have done in the theory of resolvents we are about to present. But so as not to take up too much space with the theory of level 11, we will go no further with the system of the \(z_\alpha^{(1)}\) than to base our study of the resolvent of degree 11 on it; for the resolvent of degree 12 we will later bring in other moduli particularly suited to that resolvent.

\SecHead{\SecMark{2-5-5-s6}{§ 6. Choice of a particular subgroup G₆₀ of G₆₆₀ and study of the polygon F₁₁ belonging to G₆₀}}{§ 6.}{Choice of a particular subgroup \(G_{60}\) of \(G_{660}\) and study of the polygon \(F_{11}\) belonging to \(G_{60}\).}
Once we have found all the algebraic relations among the five moduli of a given system, and also between them and the moduli \(g_2\), \(g_3\), \(\Delta\) of level one, we may now, in the usual way, turn this around and take these equations, for given \(g_2\), \(g_3\), as the definition of the five moduli \(\zeta_\alpha\) or \(z_\alpha\). But we will not linger over the detailed formulation of the Galois problem in this sense. Instead we go straight to its resolvents of lowest degree, and here it is the two resolvents of degree 11 that chiefly claim our interest because of their exceptional position (cf. I, \Go{en-f-I-490}{p. 490}). Let us therefore study these resolvents first of all!

In vol. I, \Go{en-f-I-479}{p. 479} ff., we found within \(G_{660}\) two systems, each of 11 conjugate groups \(G_{60}\) of icosahedral type. The two systems could be transformed into one another only when we went from \(G_{660}\) to \(\overline{G}_{660}\), the group extended by \NFolio{II}{420}reflections. To study the polygons \(F_{11}\) for the two corresponding congruence groups \(\Gamma_{11}\) of index 11, let us pick, say, the one of the 22 groups \(G_{60}\) that we can generate from the substitutions:
\[s\equiv U\equiv\begin{pmatrix} 3, & 0 \\ 0, & 4 \end{pmatrix},\quad t\equiv S^{-1}TS\equiv\begin{pmatrix} 1, & 2 \\ -1, & -1 \end{pmatrix}\Mod{11}.\tag{1}\]
Dyck's theorem (I, \Go{en-f-I-456}{p. 456}) shows that these substitutions really do form an icosahedral group \(G_{60}\) within \(G_{660}\). For one sees at once that the conditions of that theorem,
\[s^5\equiv 1,\quad t^2\equiv 1,\quad (st)^3\equiv 1\Mod{11},\]
are satisfied by the substitutions (1). This \(G_{60}\) also contains, incidentally, the operation:
\[u=s^2ts^2ts^3t\equiv T\equiv\begin{pmatrix} 0, & 1 \\ -1, & 0 \end{pmatrix}\Mod{11}. \tag{2}\]

Let us also note at once what form \(G_{60}\) takes when we represent it by the substitutions of the \(\zeta_\alpha\); from the corresponding statements in \Go{en-2-5-5-s1}{§ 1} we find for the substitutions \(s\), \(t\), \(u\):
\[\left\{\begin{aligned} &(s) & \zeta_\alpha'&=\zeta_{3\alpha}, \\ &(t) & i\sqrt{11}\,\zeta_\alpha'&=\sum_\beta\varepsilon^{6(\beta^2-\alpha^2)}(\varepsilon^{\alpha\beta}-\varepsilon^{-\alpha\beta})\zeta_\beta, \\ &(u) & i\sqrt{11}\,\zeta_\alpha'&=\sum_\beta(\varepsilon^{\alpha\beta}-\varepsilon^{-\alpha\beta})\zeta_\beta. \end{aligned}\right. \tag{3}\]

\Figure{2-006}{Fig.~6.}
The polygon of the chosen congruence group \(\Gamma_{11}\) has the shape drawn in \Go{en-fig-2-006}{Figure 6}. Rather than analyze this figure in detail, we will simply confirm that it is correct by now deriving the generating substitutions \(v_1\) to \(v_5\), already marked in the drawing, from the substitutions \(s\), \(t\), \(u\) of \(G_{60}\) given in (1) and (2). In fact, we \NFolio{II}{421}readily check that the five congruences modulo 11 hold:
\[\begin{gathered} v_1\equiv s^2ts^3u,\quad v_4\equiv sts^4u, \\ v_2\equiv s^4ts^4,\quad v_5\equiv s^2ts^2,\quad v_3\equiv tu. \end{gathered}\]

We can already see in \Go{en-fig-2-006}{Fig. 6} \emph{that the group \(\Gamma_{11}\) has genus \(p=0\).} If, then, in the usual way we bend together the boundary curves of \Go{en-fig-2-006}{Fig. 6} that are assigned to one another, the polygon becomes a plane covered simply and completely, whose division into \(2\cdot 11\) elementary regions is shown schematically in \Go{en-fig-2-007}{Fig. 7}. The branching over the \(J\)-plane of the 11-sheeted Riemann surface \(F_{11}\) belonging to \(\Gamma_{11}\) can be read directly from \Go{en-fig-2-007}{Fig. 7}. We find: \emph{At \(J=\infty\) the \(11\) sheets join cyclically at \Sp{one} branch point; at \(J=1\) \Sp{three} sheets run separately, while the other eight are branched together in pairs; at \(J=0\) \Sp{two} sheets run separately, while the other nine join in threes at three branch points. There are no further branch points.}

\Figure{2-007}{Fig.~7.}
The polygons of the subgroups conjugate to \(\Gamma_{11}\) in \(\Gamma\) arise from \Go{en-fig-2-006}{Fig. 6} simply by transformation with \(S\), \(S^2\ldots\). As we know, the Riemann surfaces \(F_{11}\) belonging to them are in no way different from the \(F_{11}\) just described; on passing to the other \(\Gamma_{11}\), the only thing that changes is the relation of the surface \(F_{11}\) to the \(\omega\) half-plane. To get the polygons of the other system of 11 groups \(\Gamma_{11}\) we simply reflect the polygons just mentioned in the imaginary \(\omega\)-axis. To them there corresponds a second Riemann surface \(F_{11}\), which of course arises from the first surface over the \(J\)-plane simply by reflecting it in the real \(J\)-axis. --- Incidentally, if we look at the branching of the \(F_{11}\) only insofar as it is characterized in the italicized statement just given by the number and kind of branch points and the corresponding values of \(J\), \NFolio{II}{422}then there are not just two but ten distinct eleven-sheeted Riemann surfaces in all, all with this branching\Fn{Mr. Klein showed this in the paper already cited at the beginning of the chapter, \emph{“Über Transformation elfter Ordnung der elliptischen Functionen”} (Math. Ann. vol. 15). More recently Mr. Hurwitz has treated with great success the fundamental problem of enumerating all distinct \(n\)-sheeted Riemann surfaces with given branch points; cf. his paper \emph{“Über Riemann'sche Flächen mit gegebenen Verzweigungspunkten”}, Math. Ann. vol. 39 p. 1 (1891).}. This is precisely why the branching information we have given does not by itself determine the resolvents of degree 11, as it did for the single resolvent of degree \(n\) at \(n=5\) and for both at \(n=7\)\Fn{See the relevant paper of Klein, \emph{“Über die Erniedrigung der Modulargleichungen”}, Math. Ann. vol. 14 (1878).}. Here at \(n=11\) it was absolutely necessary, in order to find the resolvent of degree 11, to go back to the system of moduli of the \(z_\alpha\). --- By the branching theorem (I, \Go{en-f-I-346}{p. 346}), the other eleven-sheeted surfaces \(F_{11}\) we just mentioned naturally also define subgroups \(\Gamma_{11}\) of the modular group. The corresponding resolvents thus lead us to a series of remarkable non-congruence moduli of class 11, which, incidentally, have not yet been studied in any detail.

\SecHead{\SecMark{2-5-5-s7}{§ 7. The simplest modular forms and the Hauptmodul of the chosen Γ₁₁}}{§ 7.}{The simplest modular forms and the Hauptmodul of the chosen \(\Gamma_{11}\).}
Returning to the particular \(\Gamma_{11}\) of the preceding section, the one to which \Go{en-fig-2-006}{Fig. 6} referred, we ask what the simplest integral modular forms belonging to it are. We could begin with some general considerations based on the theorems on the valence of modular forms, but we do well to restrict our attention at once to those modular forms of \(\Gamma_{11}\) that can be expressed as integral rational functions of the \(\zeta_\alpha\). Here again a geometric consideration in the space \(R_4\) gives us a convenient starting point.

Setting the expression
\[y_\infty=\zeta_1+\zeta_3+\zeta_9+\zeta_5+\zeta_4\tag{1}\]
equal to zero gives the linear “unit space” belonging to the coordinate pentahedron of \(R_4\). This space is carried into itself by the substitution \(s\), but also by \(u\): as we can easily calculate from (3) \Go{en-2-5-5-s6}{§ 6}, both \(s\) and \(u\) \NFolio{II}{423}carry the form \(y_\infty\) into itself. Under the 60 collineations of the subgroup \(G_{60}\), then, this space takes up six distinct positions in all. Indeed, the five operations \(ts^\nu\) carry \(y_\infty\) into the five distinct expressions \(y_\nu\):
\[i\sqrt{11}\,y_\nu=\sum_{\beta=1,3,\ldots}\zeta_{3^\nu\beta}(\varepsilon^{\beta^2}+2\varepsilon^{2\beta^2}-2\varepsilon^{5\beta^2}-\varepsilon^{6\beta^2}).\tag{2}\]

To get quantities belonging to \(G_{60}\), we now form symmetric combinations of the six \(y\). The sum of the \(y\) itself is of no use for this purpose, of course, since by (1) and (2) it vanishes identically. Let us therefore go straight to the \emph{sum of the squares of the \(y\)} and write this sum in terms of the \(\zeta_\alpha\) in the form
\[y_\infty^2+y_0^2+y_1^2+\cdots+y_4^2=-(1+i\sqrt{11})\cdot f(\zeta_\alpha); \tag{3}\]
a short calculation then gives the explicit expression for \(f(\zeta_\alpha)\):
\[f(\zeta_\alpha)=\sum_{\alpha=1,3,\ldots}\left(\zeta_\alpha^2-\zeta_\alpha\zeta_{4\alpha}-\frac{1-i\sqrt{11}}{2}\zeta_\alpha\zeta_{5\alpha}\right). \tag{4}\]
From this it is indeed clear \emph{that the sum of the squares of the \(y\) does not vanish identically.}

The equation \(f(\zeta_\alpha)=0\) represents a space of degree two in \(R_4\) that all 60 collineations of \(G_{60}\) carry into itself. It would surely lead to interesting results to study how this space is related to all the configurations constructed above (\Go{en-2-5-5-s4}{§ 4}) in \(R_4\); here, however, we shall follow only the intersection of \(f(\zeta_\alpha)=0\) with the \(C_{20}\) of the \(\zeta_\alpha\). Since there is no quadratic relation among the moduli \(\zeta_\alpha^{(1)}\), this space cuts the \(C_{20}\) in 40 points, each of which \(G_{60}\) can carry only into a point of the same set. These 40 points of intersection on the \(C_{20}\) must therefore correspond to the 20 pairs of exceptional points \(b\) of the polygon whose associated substitutions of period 3 lie in \(G_{60}\) (look at the polygon \(F_{11}\) in \Go{en-fig-2-006}{Fig. 6} with this in mind). If we now set beside the particular \(\Gamma_{11}\) of our argument so far the \(2\cdot 11\) groups conjugate to it in the extended modular group, we have the result: \emph{In \(R_4\) there are twice eleven conjugate spaces of degree two, each passing through \(40\) points \(b\) of the \(C_{20}\) of the \(\zeta_\alpha\)}\Fn{Note the analogy with the twice seven conics, each passing through 8 points \(b\) of the \(C_4\) for \(n=7\) (cf. I, \Go{en-f-I-715}{p. 715}).}.

\NFolio{II}{424}That \(f\) vanishes at those 40 points \(b\) also follows easily from the theorem on the valence of integral modular forms. Indeed,
\[f(z_\alpha)=\Delta^{-1}f(\zeta_\alpha)\tag{5}\]
is an integral modular form of dimension \((-4)\) belonging to \(F_{11}\); for that very reason it has valence \(\frac{11}{3}\) on this polygon and must vanish to order \(\frac{1}{3}\) at each of the two points \(b\) in question (\Go{en-f-II-364}{p. 364}). By our geometric argument, the three remaining zeros of \(f(z_\alpha)\) must lie at the cusp \(\omega=i\infty\) of the polygon. This in turn is confirmed at once by the series expansion of \(f(z_\alpha)\), of which we give a few terms here:
\[f(z_\alpha)=4\left(\frac{2\pi}{\omega_2}\right)^4\left\{r^{\frac{3}{11}}+r^{\frac{4}{11}}+r^{\frac{5}{11}}-\frac{1-i\sqrt{11}}{2}r^{\frac{6}{11}}+\frac{1-i\sqrt{11}}{2}r^{\frac{7}{11}}+\cdots\right\}. \tag{6}\]
With the zeros of \(f\) so favorably placed, we may expect the equation of degree eleven that relates \(f(z_\alpha)\) to \(g_2\), \(g_3\) to turn out especially simple; we shall indeed find this confirmed below. —

After the second power sum of the \(y\), we now take up the \emph{third}, writing it more precisely as
\[-i\sqrt{11}(y_\infty^3+y_0^3+y_1^3+\cdots+y_4^3)=g(\zeta_\alpha). \tag{7}\]
The equation \(g=0\) then represents a space of degree three in \(R_4\). Since it cannot contain the \(C_{20}\) of the \(\zeta_\alpha\), it cuts the curve in 60 points equivalent under \(G_{60}\). We now combine the space \(g=0\) with the cubic space given by (1) \Go{en-f-II-416}{p. 416}, so that in
\[\varkappa_1g(\zeta_\alpha)+\varkappa_2\Phi(\zeta_\alpha)=0\tag{8}\]
we have at once a whole pencil of spaces of the same kind. Here we must take into account that \(\Phi\) and \(g\), as is easy to prove, are not identical on the polygon. For that very reason the pencil (8) cuts out on the \(C_{20}\) a system of 60 points with exactly one degree of freedom as the parameter \(\varkappa_1:\varkappa_2\) varies. To simplify the expression of \(g\) in terms of \(\zeta_\alpha\), we replace \(g=0\) by the space \(h=0\) in the family (8) whose equation is the one in which the terms \(\zeta_\alpha^2\zeta_{3\alpha}\) of \(\Phi\) cancel. The explicit expression for \(h(\zeta_\alpha)\) so defined is
\[\begin{aligned} h(\zeta_\alpha)=\sum_\alpha\Bigl\{&\zeta_\alpha^3+3\zeta_\alpha\zeta_{5\alpha}(\zeta_\alpha-\zeta_{4\alpha}) \\ &+\frac{1+i\sqrt{11}}{2}\zeta_\alpha(\zeta_\alpha\zeta_{4\alpha}-\zeta_{4\alpha}\zeta_{9\alpha}-2\zeta_{9\alpha}\zeta_\alpha)\Bigr\}. \end{aligned} \tag{9}\]
\NFolio{II}{425}This also makes clear what we have not yet shown, \emph{that the third power sum \((7)\) does not vanish identically in the \(\zeta_\alpha\).}

Now that we have introduced \(h\), we put the equation for the pencil (8) of spaces of order three in the form
\[h(\zeta_\alpha)+\tau\Phi(\zeta_\alpha)=0. \tag{10}\]
But for each fixed value of \(\tau\), only a \emph{single} point of intersection of the \(C_{20}\) of the \(\zeta_\alpha\) with the space (10) falls on the part of the curve \(C_{20}\) that we are to take as the image of the polygon \(F_{11}\). \emph{Conversely, then, the modular function belonging to \(\Gamma_{11}\),}
\[\tau(\omega)=-\frac{h(\zeta_\alpha)}{\Phi(\zeta_\alpha)}=-\frac{h(z_\alpha)}{\Phi(z_\alpha)},\tag{11}\]
\emph{or, written differently,}
\[\tau(\omega)=-\frac{h(\zeta_\alpha)}{8\Delta^2}=-\frac{h(z_\alpha)}{8\sqrt{\Delta}},\tag{12}\]
\emph{is a Hauptmodul for this group \(\Gamma_{11}\) of genus \(p=0\).}

The argument from the theory of forms confirms this result at once. The initial terms of the series expansion for \(h(z_\alpha)\) are
\[\begin{aligned} h(z_\alpha)=-8\left(\frac{2\pi}{\omega_2}\right)^6r^{\frac{9}{22}}\Bigl\{&1+*+\frac{1+i\sqrt{11}}{2}r^{\frac{2}{11}}+2r^{\frac{3}{11}} \\ &+\frac{1+i\sqrt{11}}{2}r^{\frac{4}{11}}+\cdots\Bigr\}, \end{aligned} \tag{13}\]
so the modular form \(h(z_\alpha)\), of valence \(\frac{11}{2}\), can have only \emph{one simple} zero left in the interior of the polygon \(F_{11}\). At \(\omega=i\infty\), moreover, we find the approximation for \(\tau(\omega)\)
\[\lim_{\omega=i\infty}\tau(\omega)=r^{-\frac{1}{11}}, \tag{14}\]
so that the point of discontinuity of \(\tau(\omega)\) lies at the cusp \(\omega=i\infty\) of the polygon.

There are two notable algebraic relations between the modular forms \(f(\zeta_\alpha)\), \(h(\zeta_\alpha)\) and the function \(\tau\) of \(\Gamma_{11}\). We derive the first as follows. The quotient of \(f^3(z_\alpha)\) and \(\Delta\) is clearly a bivalent modular function of \(\Gamma_{11}\) whose zeros are the two exceptional points \(b\) of \(F_{11}\), while at \(\omega=i\infty\) this quotient becomes \(64\tau^2\). This gives the equation
\[\frac{f^3(z_\alpha)}{\Delta}=64\tau^2+8a\tau+b,\]
which we immediately put into homogeneous form:
\[f^3(z_\alpha)=h^2(z_\alpha)-a\cdot\sqrt{\Delta}\cdot h(z_\alpha)+b\cdot\Delta.\]
\NFolio{II}{426}We determine the two numbers \(a\), \(b\) in the usual way by substituting the expansions (6) and (13), using only the initial term \(\left(\frac{2\pi}{\omega_2}\right)^6r^{\frac{1}{2}}\) for \(\sqrt{\Delta}\). \emph{In this way we find the following explicit form of the relation:}
\[\left\{\begin{aligned} f^3(z_\alpha)&=h^2(z_\alpha)-24\sqrt{\Delta}\,h(z_\alpha)+64(5-i\sqrt{11})\Delta, \\ \frac{f^3(z_\alpha)}{64\Delta}&=\tau^2+3\tau+(5-i\sqrt{11}). \end{aligned}\right. \tag{15}\]
\emph{Setting the right-hand side of the latter equation equal to zero and solving gives the values of \(\tau\) at the two exceptional points \(b\) of \(F_{11}\).}

On the other hand, the quotient of \(g_2\) and \(f(z_\alpha)\) gives us a trivalent modular function of \(\Gamma_{11}\) whose zeros are the three remaining points \(b\) of \(F_{11}\), while its points of discontinuity all come together at \(\omega=i\infty\). Here we set up the equations
\[\begin{gathered} \frac{48g_2}{f(z_\alpha)}=\tau^3+\frac{\alpha}{8}\tau^2+\frac{\beta}{64}\tau+\frac{\gamma}{512}, \\ -3\cdot 2^{13}g_2\Delta\sqrt{\Delta}=f\{h^3-\alpha\cdot\sqrt{\Delta}\,h^2+\beta\cdot\Delta h-\gamma\cdot\Delta\sqrt{\Delta}\}. \end{gathered}\]
Again we determine the numbers \(\alpha\), \(\beta\), \(\gamma\) from the series expansions \emph{and so find the explicit form of the new relation:}
\[\left\{\begin{aligned} -3\cdot 2^{13}g_2\Delta\sqrt{\Delta}&=f\{h^3+8\sqrt{\Delta}\,h^2-96(1+i\sqrt{11})\Delta h \\ &\quad+256(7-i\sqrt{11})\Delta\sqrt{\Delta}\}, \\ \frac{48g_2}{f(z_\alpha)}&=\tau^3-\tau^2-\frac{3+3i\sqrt{11}}{2}\tau-\frac{7-i\sqrt{11}}{2}. \end{aligned}\right. \tag{16}\]
In the first of these two equations, too, the arguments of \(f\) and \(h\) are understood to be the \(z_\alpha\); \emph{setting the right-hand side of the latter equation equal to zero and solving gives the numerical values of \(\tau\) at the three points \(b\) of \(F_{11}\) not already accounted for by the right-hand side of \((15)\).}

\SecHead{\SecMark{2-5-5-s8}{§ 8. The two resolvents of degree eleven in function-theoretic and form-theoretic form}}{§ 8.}{The two resolvents of degree eleven in function-theoretic and form-theoretic form.}
The calculations we have just made have already set up the two resolvents of degree eleven implicitly. From the branching of the Riemann surface \(F_{11}\), then, taking (14) \Go{en-2-5-5-s7}{§ 7} into account, we set up the relation between the Hauptmodul \(\tau\) and \(J\) in the form \NFolio{II}{427}\[\begin{aligned} J:J-1:1&=(\tau^2+a\tau+b)(\tau^3+c\tau^2+d\tau+e)^3 \\ &:(\tau^3+\alpha\tau^2+\beta\tau+\gamma)(\tau^4+\delta\tau^3+\varepsilon\tau^2+\zeta\tau+\eta)^2 \\ &:1728. \end{aligned}\FnM\]\FnT{The very same setup would of course apply to all those non-congruence moduli belonging to the subgroups \(\Gamma_{11}\) referred to at the end of § 6.}
But here the quadratic factor of the first term on the right is nothing other than the right-hand side of equation (15) \Go{en-2-5-5-s7}{§ 7}, while the cubic factor of that term, counted three times, is exactly the right-hand side of equation (16). The middle term on the right of the proportion we have just written now follows from the other two by an elementary calculation. \emph{This gives the completed function-theoretic form of one of the resolvents of degree eleven:}
\[\begin{aligned} J:J-1:1&=(\tau^2+3\tau+5-i\sqrt{11})\left(\tau^3-\tau^2-\frac{3+3i\sqrt{11}}{2}\tau-\frac{7-i\sqrt{11}}{2}\right)^3 \\ &:\left(\tau^3-4\tau^2+\frac{7-5i\sqrt{11}}{2}\tau-4+6i\sqrt{11}\right)\Bigl(\tau^4+2\tau^3 \\ &\quad+\frac{3-3i\sqrt{11}}{2}\tau^2-(5+i\sqrt{11})\tau-\frac{15+3i\sqrt{11}}{2}\Bigr)^2 \\ &:1728. \end{aligned} \tag{1}\]

From this we get the other resolvent of degree eleven simply \emph{by reversing the sign of the square root \(\sqrt{11}\) everywhere.} For since \(-1\) is a quadratic non-residue modulo 11, replacing \(\varepsilon\) by \(\varepsilon^\nu\) for a non-residue \(\nu\) maps the \(G_{660}\) of the \(\zeta_\alpha\) substitutions isomorphically onto itself in such a way that one system of subgroups \(G_{60}\) goes over into the other\Fn{Here we use the theorems established in I, \Go{en-f-I-427}{p. 427} ff. on the conjugacy of the substitutions \(S\), \(S^2\), \(S^3\), \(\ldots\).}. But since the irrationality \(i\sqrt{11}\) changes sign when we replace \(\varepsilon\) in this way, the assertion follows at once.

As we have already noted, the modular form \(f(z_\alpha)\) of dimension \((-4)\) is particularly well suited to serve as a root of a \emph{form-theoretic resolvent} of degree 11. To simplify the numerical coefficients, put \(f(z_\alpha)\) equal to \(4x(\omega_1, \omega_2)\) and deduce for this integral modular form \(x\) from (15) and (16) \Go{en-2-5-5-s7}{§ 7} the two equations
\[\begin{aligned} x^3&=\Delta(\tau^2+3\tau+5-i\sqrt{11}), \\ 12g_2&=x\left(\tau^3-\tau^2-\frac{3+3i\sqrt{11}}{2}\tau-\frac{7-i\sqrt{11}}{2}\right). \end{aligned}\]
\NFolio{II}{428}\emph{Eliminating \(\tau\) from these two equations gives the simplest form-theoretic form of one of the resolvents of degree eleven:}
\[\begin{aligned} &x^{11}-22\Delta\cdot x^8+11(9+2i\sqrt{11})\Delta^2\cdot x^5-11\cdot 12g_2\Delta^2\cdot x^4 \\ &\quad+88i\sqrt{11}\,\Delta^3\cdot x^2+11(3-i\sqrt{11})\cdot 6g_2\Delta^3\cdot x-144g_2^2\Delta^3=0. \end{aligned} \tag{2}\]
The other form-theoretic resolvent again follows from (2) simply by changing the sign of the root \(\sqrt{11}\). Of course we could also have derived equation (2) by setting it up in terms of forms and using the series expansion (6) \Go{en-2-5-5-s7}{§ 7}.

Here again we have an instructive opportunity to see the preeminence of the first level over the others in the theory of transformations, a point we have often stressed. It was of course natural, in keeping with tradition, that people should once have sought to realize the special resolvents of degrees five, seven, and eleven discovered by Galois by starting from Jacobi’s modular equations of those degrees, which do indeed have the same monodromy group as the equations \(f(J', J)=0\). This was precisely the aim of Hermite’s thorough investigations\Fn{\emph{Sur la théorie des équations modulaires}, Paris 1859 (Comptes Rendus t. 49).}, but his setup was far too extensive for carrying it through in full to be within the bounds of “actual feasibility”\Fn{Indeed, in Hermite’s equation 27 numerical constants still remain to be calculated.}. Here too it was only by systematically tying the theory of transformations to the \emph{first} level, while always using Riemann’s principles to find the simplest functions of the algebraic configuration at hand, that Mr. Klein managed actually to produce the resolvent of degree eleven in its simplest forms (1) and (2). —

As for the relation between the two form-theoretic resolvents of degree eleven (2), the same theorems apply as at the corresponding point in our discussion of the resolvents of degree 7 of level 7: \emph{The roots of one resolvent are linear functions of the roots of the other.} Indeed, if we distinguish the various roots of (2) by subscripts \(\nu\) and denote the corresponding roots of the other resolvent by \(y_\nu\), then by (4) \Go{en-f-II-423}{p. 423} we have
\[4x_\nu=\sum_\alpha\varepsilon^{\nu\alpha^2}(z_\alpha^2-z_{3\alpha}z_{9\alpha})-\frac{1-i\sqrt{11}}{2}\sum_\alpha\varepsilon^{-\nu\alpha^2}z_{4\alpha}z_{9\alpha}, \tag{3}\]
\[4y_\nu=\sum_\alpha\varepsilon^{\nu\alpha^2}(z_\alpha^2-z_{3\alpha}z_{9\alpha})-\frac{1+i\sqrt{11}}{2}\sum_\alpha\varepsilon^{-\nu\alpha^2}z_{4\alpha}z_{9\alpha}. \tag{4}\]
\NFolio{II}{429}Inverting the eleven equations (3) gives
\[z_\alpha^2-z_{3\alpha}z_{9\alpha}=\frac{4}{11}\cdot\sum_{\nu=0}^{10}\varepsilon^{-\nu\alpha^2}x_\nu,\quad \frac{-1+i\sqrt{11}}{2}\cdot z_{4\alpha}z_{9\alpha}=\frac{4}{11}\cdot\sum_{\nu=0}^{10}\varepsilon^{\nu\alpha^2}x_\nu; \tag{5}\]
substituting these expressions for the two-term combinations of the \(z_\alpha\) into (4) gives the expressions for the \(y_\nu\) in terms of the \(x\). Since the sum of the eleven \(x_\nu\) vanishes identically, each \(y_\nu\) can still be expressed in the desired form in \(\infty^1\) ways. Particularly simple are the formulas
\[-\frac{1-i\sqrt{11}}{2}y_\nu=x_{\nu+1}+x_{\nu+3}+x_{\nu+9}+x_{\nu+5}+x_{\nu+4}, \tag{6}\]
which clearly have exactly the same form as formulas (8) in I, \Go{en-f-I-759}{p. 759}. Alongside them we have the following expressions for the \(x\) in terms of the \(y\):
\[-\frac{1+i\sqrt{11}}{2}x_\nu=y_{\nu+2}+y_{\nu+6}+y_{\nu+7}+y_{\nu+8}+y_{\nu+10}, \tag{7}\]
so that the subscripts in (6) and (7), too, follow the same rule as we found l. c. for \(n=7\).

\SecHead{\SecMark{2-5-5-s9}{§ 9. The transformation polygon of order eleven and genus p=1}}{§ 9.}{The transformation polygon of order eleven and genus \(p=1\).}
To treat level eleven exhaustively, at this point we would have to go on to study the systems of moduli \(\mathsf{A}_\alpha\) of dimension \((-1)\) belonging to \(n=11\). Now ch. 3 (\Go{en-f-II-354}{p. 354} ff.) gives us \emph{two} such systems in all, and the study of the resolvent of degree 12 would naturally follow, just as we connected the resolvents of degree 11 with the \(z_\alpha\) above. For now, let us go straight to the resolvent of degree 12, or rather to its Riemann surface \(F_{12}\); further on, when the occasion arises, we shall briefly return to the two systems of the \(\mathsf{A}_\alpha\), though only in passing.

The Riemann surface \(F_{12}\) just mentioned is given to us by the twelve conjugate subgroups \(\Gamma_{12}\) of index 12 that come from the half-metacyclic subgroups of \(G_{660}\). One of them is defined arithmetically by the congruence \(\gamma\equiv 0\Mod{11}\), and as usual we call its polygon \(F_{12}\) the \emph{transformation polygon of order eleven}. We described its shape in detail above (ch. 2 of the preceding part), and \NFolio{II}{430}as we know (cf. \Go{en-f-II-52}{p. 52}), it has genus \(p=1\). It must therefore be possible, by joining some of the edges assigned to each other, to reshape this polygon into a simply covered parallelogram whose opposite sides are assigned to each other in pairs. We need not carry out this operation explicitly here, since we already know the branching of the surface \(F_{12}\) (cf. \Go{en-f-II-50}{p. 50} ff.); see also the paper by Mr. Papperitz cited on \Go{en-f-II-43}{p. 43}, where the first of the accompanying plates shows the period parallelogram in question.

Now the substitution
\[W(\omega)=-\frac{1}{11\omega}\tag{1}\]
carries the transformation polygon into itself, as we explained in detail above. Adding operation (1) therefore extends \(\Gamma_{12}\) to a group \(\Gamma_6'\) in which \(\Gamma_{12}\) is a normal subgroup of index two. Of course this \(\Gamma_6'\) is no longer a subgroup of the modular group, and we shall always use the superscript in \(\Gamma_6'\) to remind us of this. The polygon \(F_6'\) belonging to \(\Gamma_6'\) is formed by taking half of \(F_{12}\), and our whole argument now rests on the important fact \emph{that the polygon \(F_6'\) has genus \(p=0\).}

In fact, in terms of the integral of the first kind \(u\) of \(\Gamma_{12}\), the transformation \(W\) necessarily takes the form
\[u'=-u+c,\tag{2}\]
since the substitution \(\omega'=W(\omega)\) has period \emph{two} but also, as we can easily see, has a fixed point on the imaginary \(\omega\)-axis. Choose \(u\) at once so that the constant \(c\) in (2) is zero. The fixed points of the substitution \(W\) in the \(u\)-plane can then be written, using integers \(\lambda\), \(\mu\), simply in the form
\[u_0=\frac{\lambda\omega_1+\mu\omega_2}{2};\tag{3}\]
here in (3) and in (4) just below, \(\omega_1\), \(\omega_2\) temporarily denote the two periods of the elliptic configuration before us. \Go{en-fig-2-008}{Figure 8} is meant to show us schematically the images of the polygons \(F_{12}\) and \(F_6'\): the former maps onto the large parallelogram arranged symmetrically about the origin of the \(u\)-plane (with opposite sides assigned to each other), while \(F_6'\) gives its upper \NFolio{II}{431}(shaded) half. The boundary lines of this shaded domain are assigned to each other by the substitutions
\[v_1(u)=-u,\quad v_2(u)=-u+\omega_1,\quad v_3(u)=u+\omega_2,\tag{4}\]
whose action is shown in part in \Go{en-fig-2-008}{Fig. 8}. It is now immediately clear that we are dealing with a fundamental domain of genus \(p=0\), and by the conformal map, of course, the same must hold for the original polygon \(F_6'\) in the \(\omega\) half-plane.

\Figure{2-008}{Fig.~8.}
If we now map \(F_6'\) onto a complex plane by a univalent function belonging to it, then \(F_{12}\) can be laid out over that plane \emph{as a two-sheeted Riemann surface}. The \emph{four} branch points that arise correspond, of course, to the fixed points (3) of the substitution \(W\), and as such they have an interesting number-theoretic meaning by \Go{en-f-II-189}{p. 189}: in the \(\omega\) half-plane they give the representing points for the primitive classes of forms of negative determinants \(D=-11\) and \(D=-44\). And indeed, according to I, \Go{en-f-I-250}{p. 250}, among the reduced primitive forms \((P, Q, R)\) for \(D=-11\) we find only the \emph{one:}
\[(1, 1, 3)\text{ with }\omega=\frac{-1+i\sqrt{11}}{2}\]
as its representing point, and for \(D=-44\) the \emph{three:}
\[\begin{gathered} (1, 0, 11)\text{ with }\omega=i\sqrt{11}, \\ (3, \pm 2, 4)\text{ with }\omega=\frac{\mp 1+i\sqrt{11}}{3}\end{gathered}\]
as their representing points.

\SecHead{\SecMark{2-5-5-s10}{§ 10. The two univalent modular forms A, B adjoint to the polygon F₁₂ and the bivalent function τ(ω)}}{§ 10.}{The two univalent modular forms \(\mathsf{A}\), \(\mathsf{B}\) adjoint to the polygon \(F_{12}\) and the bivalent function \(\tau(\omega)\).}
An \emph{adjoint modular form of dimension \((-1)\)} for the polygon \(F_{12}\) will have valence 1 on it. The two systems of the \(\mathsf{A}_\alpha\) mentioned at the beginning of the preceding section now give us, in their first terms \(\mathsf{A}_0\), \emph{two} such modular forms, which we shall distinguish at once by the names \(\mathsf{A}\), \(\mathsf{B}\). Let the modular form \(\mathsf{A}(\omega_1, \omega_2)\) be the one given by system (7) \Go{en-f-II-332}{p. 332} for \(n=11\) and \(\alpha=0\); after a little rearrangement of the earlier formula we therefore have
\[\mathsf{A}=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}(-1)^{\frac{\xi+\eta}{2}}r^{\frac{\xi^2+11\eta^2}{24}},\quad \xi\equiv\eta\equiv\pm 1\Mod{6}, \tag{1}\]
summed over all pairs of numbers satisfying the stated congruence. \NFolio{II}{432}The modular form \(\mathsf{B}(\omega_1, \omega_2)\) is given by (2) \Go{en-f-II-355}{p. 355}, and its simplest expression is
\[\mathsf{B}=\frac{2\pi}{\omega_2}\sum_{\xi,\eta}r^{\xi^2+\xi\eta+3\eta^2}, \tag{2}\]
summed over all pairs of integers \(\xi\), \(\eta\). For the initial terms of the series (1) and (2), arranged in ascending powers, we find
\[\mathsf{A}=\frac{2\pi}{\omega_2}r^{\frac{1}{2}}(1-r-r^2+r^5+r^7-r^{11}\cdots), \tag{3}\]
\[\mathsf{B}=\frac{2\pi}{\omega_2}(1+2r+4r^3+2r^4+4r^5\cdots). \tag{4}\]

Since the polygon \(F_{12}\) has no exceptional points \(a\), \(b\) (cf. \Go{en-f-II-52}{p. 52}), \(\mathsf{B}\) vanishes to order 1 at a point in the interior of \(F_{12}\). By contrast, \(\mathsf{A}\) vanishes to order \(\frac{1}{2}\) at the cusp \(\omega=i\infty\) and must therefore vanish to the same order at the other cusp \(\omega=0\) of the polygon. Our two moduli have no other zeros. Now the homogeneous operations of \(\Gamma_{12}\) carry \(\mathsf{A}\) and \(\mathsf{B}\) into themselves only up to sign, \emph{so that it is only their squares that belong to \(F_{12}\) in the absolute sense;} let us record at once the initial terms for these squares:
\[\mathsf{A}^2=\left(\frac{2\pi}{\omega_2}\right)^2\{*+r-2r^2-r^3+2r^4+r^5-\cdots\}, \tag{5}\]
\[\mathsf{B}^2=\left(\frac{2\pi}{\omega_2}\right)^2\{1+4r+4r^2+8r^3+20r^4+16r^5+\cdots\}. \tag{6}\]

As things stand, we have \emph{a bivalent modular function belonging to the polygon \(F_{12}\) of genus \(p=1\)} in the quotient
\[\tau(\omega)=\frac{\mathsf{A}^2}{\mathsf{B}^2}; \tag{7}\]
\emph{it will vanish simply at each of the two cusps of the polygon, but become infinite to order two at a certain point in its interior.}

We can now pin down still further the location on \(F_{12}\) of this last point (the zero of \(\mathsf{B}\)). As we know, the substitution \(W\) permutes the zeros of \(\tau\). Thus the numerator of \(\tau\), considered as a function of the integral \(u\) fixed above, has sum of the residues zero (cf. I, \Go{en-f-I-157}{p. 157}). Since the same must hold for the sum of the residues of the denominator, \emph{the zero of \(\mathsf{B}\) is clearly one of the four fixed points of the operation \(W\).} To decide now at which of these four fixed points \(\mathsf{B}\) vanishes, observe first that it certainly cannot be \NFolio{II}{433}the one on the imaginary \(\omega\)-axis. For if we call the power series within the braces in (4) \(\mathsf{B}_0\) for short—it has real values all along the imaginary \(\omega\)-axis—we can show that \(\mathsf{B}_0\) does not change sign on that axis and so cannot vanish there either. For sufficiently small \(\omega_2\) (i.e. near the cusp \(\omega=i\infty\)), we have the approximate formula\Fn{This follows immediately from the behavior of the system of moduli \(\mathsf{B}_\alpha\) in question under the substitution \(T\); just note that in our case the number \(p\) is 2, i.e. a non-residue modulo 11, and that of the six moduli \(\mathsf{B}_\alpha\) only the first, \(\mathsf{B}_0=\mathsf{B}\), remains finite at the cusps of the polygon.}:
\[i\sqrt{11}\,\mathsf{B}(-\omega_2, \omega_1)=\mathsf{B}(\omega_1, \omega_2), \tag{8}\]
from which we get at once
\[\sqrt{11}\,\mathsf{B}_0\left(\frac{-1}{\omega}\right)=\left(\frac{\omega}{i}\right)\mathsf{B}_0(\omega)\]
as an approximation for a point \(\omega\) on the imaginary axis near \(\omega=i\infty\). This last equation confirms our assertion, provided we bear in mind that \(\mathsf{B}\), as a \emph{uni}valent modular form of \(\Gamma_{12}\), can change sign at most once on the imaginary \(\omega\)-axis. — And since \(\tau\) will have conjugate complex values at the two fixed points arising from the classes of forms \((3, \pm 2, 4)\), \emph{the only possibility left is that the zero of \(\mathsf{B}\) on the polygon \(F_{12}\) coincides with the representing point of the one class of forms belonging to \(D=-11\).}

For the calculations ahead we must put the substitution \(W\) into homogeneous form:
\[(W)\quad \omega_1'=\frac{i\omega_2}{\sqrt{11}},\quad \omega_2'=\frac{\omega_1\sqrt{11}}{i}.\tag{9}\]
We shall make repeated use of the fact \emph{that the homogeneous substitution \(W\) so defined also has period two.} Let us find at once how the homogeneous operation \(W\) acts on the forms \(\mathsf{A}\) and \(\mathsf{B}\). In any case, \(\mathsf{A}\) and \(\mathsf{B}\) can change only by constant factors, since in each case \(W\) carries the zeros into themselves. But these constant factors can only be \(+1\) or \(-1\), since operation (9) has period two. So let us write
\[\mathsf{A}\left(\frac{i\omega_2}{\sqrt{11}}, \frac{\omega_1\sqrt{11}}{i}\right)=\pm\mathsf{A}(\omega_1, \omega_2),\]
and likewise for \(\mathsf{B}\). Now substitute the special values \NFolio{II}{434}\(\omega_1=i\), \(\omega_2=\sqrt{11}\), which give a quotient \(\omega\) in the upper half-plane, on the imaginary axis. This gives
\[\mathsf{A}(i, \sqrt{11})=\pm\mathsf{A}(i, \sqrt{11}),\quad \mathsf{B}(i, \sqrt{11})=\pm\mathsf{B}(i, \sqrt{11}). \tag{10}\]
Recall now that on the imaginary \(\omega\)-axis, in the interior of the half-plane, neither \(\mathsf{A}\) nor \(\mathsf{B}\) has a zero. Thus in formula (10) the upper sign must hold in both cases. We have reached the result: \emph{Under the homogeneous substitution \(W\), each of the forms \(\mathsf{A}\), \(\mathsf{B}\) is carried into itself unchanged:}
\[\left\{\begin{aligned} \mathsf{A}\left(\frac{i\omega_2}{\sqrt{11}}, \frac{\omega_1\sqrt{11}}{i}\right)&=\mathsf{A}(\omega_1, \omega_2), \\ \mathsf{B}\left(\frac{i\omega_2}{\sqrt{11}}, \frac{\omega_1\sqrt{11}}{i}\right)&=\mathsf{B}(\omega_1, \omega_2). \end{aligned}\right. \tag{11}\]

Finally, it follows at once for the bivalent function \(\tau(\omega)\) \emph{that \(W\) carries it too into itself unchanged:}
\[\tau\left(\frac{-1}{11\omega}\right)=\tau(\omega). \tag{12}\]
We may also state this result by saying \emph{that \(\tau(\omega)\) is a Hauptmodul of the group \(\Gamma_6'\) of genus \(p=0\).} We shall build on this next.

\SecHead{\SecMark{2-5-5-s11}{§ 11. The trivalent quantities E(ω₁, ω₂) and τ'(ω) belonging to the polygon F₁₂. Relation between τ(ω) and τ'(ω)}}{§ 11.}{The trivalent quantities \(\mathsf{E}(\omega_1, \omega_2)\) and \(\tau'(\omega)\) belonging to the polygon \(F_{12}\). Relation between \(\tau(\omega)\) and \(\tau'(\omega)\).}
If we take the zero of \(\mathsf{B}\) as the lower limit of the integral of the first kind \(u\) of \(F_{12}\), then \(\tau(\omega)\), considered as a function of \(u\), will either be identical with the function \(\wp(u)\) or at any rate be a linear polynomial in \(\wp(u)\). We now want to find a further function \(\tau'(\omega)\) that, considered as a function of \(u\), is identical with \(\wp'(u)\) up to a constant factor. This function \(\tau'(\omega)\) will be \emph{trivalent} on \(F_{12}\), and its three zeros will lie at the three fixed points of \(W\) at which \(\mathsf{B}\) is different from zero; moreover, \(\tau'(\omega)\) will become infinite to order three at the zero of \(\mathsf{B}\). In these circumstances,
\[\mathsf{E}(\omega_1, \omega_2)=\tau'(\omega)\cdot\mathsf{B}^3(\omega_1, \omega_2)\tag{1}\]
will be an \emph{integral} modular form of dimension \((-3)\) belonging to the polygon \(F_{12}\), which we shall later combine with \(\mathsf{A}\) and \(\mathsf{B}\) into a full system of moduli for the group \(\Gamma_{12}\).

\NFolio{II}{435}To find \(\mathsf{E}\) explicitly, and with it \(\tau'\), we start from \emph{two different expressions for the integral \(u\).} First, the \emph{algebraic} theory of configurations of genus 1 tells us that \(u\) can be written in the form
\[u=\int\frac{d\tau}{\tau'}. \tag{2}\]
On the other hand, we find by \emph{transcendental} means that
\[u'=\int\mathsf{A}^2\cdot(\omega_1d\omega_2-\omega_2d\omega_1)\tag{3}\]
also gives an everywhere finite integral on our surface \(F_{12}\); for the quantity in (3) now depends on \(\omega\) alone and, as we can show in the usual way, has no points of discontinuity anywhere on the polygon (including both cusps). We conclude that
\[\frac{d\tau}{\tau'}=-c\mathsf{A}^2\cdot(\omega_1d\omega_2-\omega_2d\omega_1),\]
and from this, using (1), find the following expression for \(\mathsf{E}\):
\[c\cdot\mathsf{E}(\omega_1, \omega_2)=\frac{\mathsf{B}^3\cdot d\tau}{\mathsf{A}^2\omega_2^2d\omega}. \tag{4}\]
Following a shorthand we used in the preceding section, let
\[\mathsf{A}_0=\frac{\omega_2}{2\pi}\mathsf{A},\quad \mathsf{B}_0=\frac{\omega_2}{2\pi}\mathsf{B},\]
so that \(\mathsf{A}_0\) and \(\mathsf{B}_0\) now depend on \(r\) alone. We then substitute in (4) the expression for \(\tau\) in terms of \(\mathsf{A}_0\) and \(\mathsf{B}_0\), and at the same time choose the numerical constant \(c\) suitably. Working out (4) now gives \emph{for the integral modular form \(\mathsf{E}(\omega_1, \omega_2)\) the expression that we take as the definition of \(\mathsf{E}\):}
\[\mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^32r\mathsf{A}_0^{-1}\cdot\left(\mathsf{B}_0\frac{d\mathsf{A}_0}{dr}-\mathsf{A}_0\frac{d\mathsf{B}_0}{dr}\right). \tag{5}\]

From this it is easy to calculate a few of the \emph{initial terms of the power series expansion of \(\mathsf{E}\) in \(r\)}; indeed, we find
\[\mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^3\{1-4r-10r^2-40r^3-52r^4-104r^5\cdots\}. \tag{6}\]
For what follows it is enough to give these initial terms of \(\mathsf{E}\) without working out a general analytic law of formation for this modular form. Anyone who wishes can easily decide afterward whether or not the setups on \Go{en-f-II-355}{p. 355} ff., specialized to dimension \((-3)\), lead to our \(\mathsf{E}\).

\NFolio{II}{436}Now the square of the modular function \(\tau'(\omega)\) is a polynomial of degree three in \(\tau(\omega)\), with constant term 1, since at \(\omega=i\infty\) the function \(\tau\) vanishes while \(\tau'\) becomes 1. We therefore set
\[\tau'^2=1+a\tau+b\tau^2+c\tau^3. \tag{7}\]
To calculate the numerical factors \(a\), \(b\), \(c\), substitute the modular forms \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) into (7), which then becomes
\[\mathsf{E}^2=\mathsf{B}^6+a\mathsf{B}^4\mathsf{A}^2+b\mathsf{B}^2\mathsf{A}^4+c\mathsf{A}^6. \tag{8}\]
Substituting the series expansions (6) and those in (5) and (6) \Go{en-2-5-5-s10}{§ 10}, we easily find
\[a=-20,\quad b=56,\quad c=-44.\FnM\]\FnT{In calculations of this kind one should always derive one extra linear equation for the unknown coefficients, so as to check the numerical values calculated.}
Thus the result: \emph{The two modular functions \(\tau(\omega)\) and \(\tau'(\omega)\) satisfy the cubic relation of genus \(p=1\):}
\[\tau'^2=1-20\tau+56\tau^2-44\tau^3, \tag{9}\]
\emph{which we may also put into homogeneous form:}
\[\mathsf{E}^2-\mathsf{B}^6+20\mathsf{B}^4\mathsf{A}^2-56\mathsf{B}^2\mathsf{A}^4+44\mathsf{A}^6=0, \tag{10}\]
\emph{an equation characteristic of our configuration of genus \(p=1\).}

We can also put the result this way: \emph{The two quantities \(\tau(\omega)\), \(\tau'(\omega)\) give us a full system of modular functions for the subgroup \(\Gamma_{12}\); the transformation \(W\) of the surface \(F_{12}\) into itself is then represented simply by changing the sign of \(\tau'\) while holding \(\tau\) fixed.} Taking (11) \Go{en-2-5-5-s10}{§ 10} into account, we further deduce for \(\mathsf{E}\) that
\[\mathsf{E}\left(\frac{i\omega_2}{\sqrt{11}}, \frac{\omega_1\sqrt{11}}{i}\right)=-\mathsf{E}(\omega_1, \omega_2), \tag{11}\]
which can also be checked easily from expression (4) for \(\mathsf{E}\).

Let us also make the following \emph{form-theoretic} argument at once. The quadratic combination \((\varkappa_1\mathsf{A}^2+\varkappa_2\mathsf{B}^2)\) is a modular form of dimension \(-2\) belonging to the polygon \(F_6'\) in the absolute sense, and it has only a single zero on this polygon, which can be moved at will by varying the \(\varkappa_i\). It follows immediately: \emph{Every integral modular form belonging to \(F_6'\) in the absolute sense, which as such will have an even dimension \(-2\nu\), is a homogeneous integral rational function of degree \(\nu\) in \(\mathsf{A}^2\) and \(\mathsf{B}^2\).} By contrast, to repeat, \(\mathsf{A}\), \(\mathsf{B}\), and \(\mathsf{E}\) are only adjoint to the polygon \(F_6'\). Their valences on \(F_6'\) are \(\frac{1}{2}\), \(\frac{1}{2}\), and \(\frac{3}{2}\), in that order. More precisely, \NFolio{II}{437}\(\mathsf{A}\) vanishes to order \(\frac{1}{2}\) at the cusp \(\omega=i\infty\) of the polygon, \(\mathsf{E}\) vanishes to order \(\frac{1}{2}\) at each of the three vertices of the polygon belonging to the classes of forms for \(D=-44\), and finally \(\mathsf{B}\) vanishes to order \(\frac{1}{2}\) at the vertex of \(F_6'\) that we had to assign to the one class of forms of determinant \(D=-11\). These considerations will be of fundamental importance in what follows.

\SecHead{\SecMark{2-5-5-s12}{§ 12. Representation of g₂, g₃, √Δ and their transformed values g₂', g₃', √Δ' in terms of E, A, B. Expression for the function-theoretic resolvent of degree 12}}{§ 12.}{Representation of \(g_2\), \(g_3\), \(\sqrt{\Delta}\) and their transformed values \(g_2'\), \(g_3'\), \(\sqrt{\Delta'}\) in terms of \(\mathsf{E}\), \(\mathsf{A}\), \(\mathsf{B}\). Expression for the function-theoretic resolvent of degree 12.}
Now that we have learned to handle the functions and forms belonging to the subgroup \(\Gamma_{12}\) by means of the simplest quantities among them, we turn to our real aim, namely to find a function-theoretic expression for the \emph{resolvent of degree twelve}. As we have so often done, we shall do this by expressing \(J(\omega)\) rationally in the system of moduli \(\tau\), \(\tau'\). But here again, as we indicated in the introduction, we first take the form-theoretic route, relating the modular forms \(g_2\), \(g_3\) of level one to the forms \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) of \(\Gamma_{12}\).

Let \(g_k(\omega_1, \omega_2)\) be one of the two forms \(g_2\), \(g_3\) of level one. Then \(g_k\) will of course belong to \(\Gamma_{12}\), and the same is true of the form
\[g_k'(\omega_1, \omega_2)=g_k\left(\frac{i\omega_2}{\sqrt{11}}, \frac{\omega_1\sqrt{11}}{i}\right), \tag{1}\]
which comes from \(g_k\) by applying the substitution \(W\) of period two. Note that this form \(g_k'\) differs only in an inessential way from the form \(g_k(11\omega_1, \omega_2)\) that we previously constructed from \(g_k\) by a transformation of order 11. Indeed, as is easy to check, we have
\[g_k'(\omega_1, \omega_2)=(-11)^kg_k(11\omega_1, \omega_2).\]
Since \(W\) has period two, applying \(W\) again to \(g_k'\) takes us back to \(g_k\). It follows immediately: \emph{The expressions \((g_k'\pm g_k)\) are integral modular forms of \(\Gamma_{12}\) that remain unchanged or change sign under \(W\), according as we take the upper or the lower sign in \((g_k'\pm g_k)\).} On this we base the expression of \(g_2\), \(g_3\) in terms of \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\), using \NFolio{II}{438}the theorems established at the end of the preceding section.

Since \(\tau'\) and \(\mathsf{B}^2\) belong to \(\Gamma_{12}\) in the absolute sense, (1) \Go{en-2-5-5-s11}{§ 11} tells us that the same is true of \(\mathsf{B}\mathsf{E}\), a product that changes sign under \(W\). Hence
\[\frac{g_2'-g_2}{\mathsf{B}\mathsf{E}}\text{ and }\frac{g_3'-g_3}{\mathsf{B}\mathsf{E}(\alpha\mathsf{A}^2+\beta\mathsf{B}^2)}\tag{2}\]
are modular \emph{functions} of \(\Gamma_6'\), and as such are single-valued even near the zeros of \(\mathsf{B}\) and \(\mathsf{E}\) \emph{on the “plane” \(F_6'\)}. At each of these four points, then, the numerator in each quotient (2), like the denominator, must vanish to order at least \(\frac{1}{2}\). Thus the quotient of \(g_k'-g_k\) and \(\mathsf{B}\mathsf{E}\) is still an \emph{integral} modular form of \(\Gamma_{12}\), but is now absolutely invariant under \(W\) and for that very reason can be expressed as an integral homogeneous function of \(\mathsf{A}^2\) and \(\mathsf{B}^2\). The dimension in \(\omega_1\), \(\omega_2\) then leads at once to the equations
\[g_2'-g_2=a\mathsf{B}\mathsf{E},\quad g_3'-g_3=\mathsf{B}\mathsf{E}(\alpha\mathsf{A}^2+\beta\mathsf{B}^2). \tag{3}\]

The two expressions \(g_k'+g_k\) can be dealt with even more directly, for here we can clearly write
\[\left\{\begin{aligned} g_2'+g_2&=b\mathsf{A}^4+c\mathsf{A}^2\mathsf{B}^2+d\mathsf{B}^4, \\ g_3'+g_3&=\gamma\mathsf{A}^6+\delta\mathsf{A}^4\mathsf{B}^2+\varepsilon\mathsf{A}^2\mathsf{B}^4+\zeta\mathsf{B}^6. \end{aligned}\right. \tag{4}\]

To find the numerical coefficients still unknown, substitute the series expansions. For \(g_2\) and \(g_3\) themselves the following initial terms suffice, even including the extra ones brought in to check the calculation:
\[\left\{\begin{aligned} 12\left(\frac{\omega_2}{2\pi}\right)^4g_2&=1+12\cdot 20(r+9r^2+28r^3+\cdots), \\ 216\left(\frac{\omega_2}{2\pi}\right)^6g_3&=1-14\cdot 36(r+33r^2+244r^3+1057r^4+\cdots). \end{aligned}\right. \tag{5}\]
Once we have finished the calculation, we combine the resulting equations to find \(g_k\) and \(g_k'\) separately. \emph{This gives the following expressions for the modular forms \(g_2\), \(g_3\) and their transformed values \(g_2'\), \(g_3'\) in terms of the modular forms \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) of \(\Gamma_{12}\):}
\[12g_2,\ 12g_2'=2^5\cdot 11\mathsf{A}^4-2^4\cdot 23\mathsf{A}^2\mathsf{B}^2+61\mathsf{B}^4\mp 2^2\cdot 3\cdot 5\cdot\mathsf{B}\mathsf{E}, \tag{6}\]
\[\begin{aligned} 216g_3,\ 216g_3'&=7(2^3\cdot 11^2\mathsf{A}^6-2^6\cdot 3\cdot 11\mathsf{A}^4\mathsf{B}^2+2^4\cdot 3\cdot 23\mathsf{A}^2\mathsf{B}^4-5\cdot 19\mathsf{B}^6) \\ &\quad\mp 2\cdot 3^2\mathsf{B}\mathsf{E}(2^3\cdot 11\mathsf{A}^2-37\mathsf{B}^2). \end{aligned} \tag{7}\]
The upper signs always refer to the original moduli, the lower ones to the transformed moduli.

\NFolio{II}{439}To find corresponding expressions for \(\Delta\) and \(\Delta'\) we consider \(\sqrt{\Delta}\) on \(F_{12}\). What matters here is \emph{that \(\sqrt[12]{\Delta\Delta'}\) agrees with \(\mathsf{A}^2\) up to a numerical factor;} the formula is given below. The identity of these two modular forms follows simply because their zeros agree in position and order, as is easy to check in detail\Fn{Cf. also the sections immediately following, as well as \Go{en-f-II-67}{p. 67} ff. above.}. It follows that \(\sqrt{\Delta\Delta'}\) belongs to \(F_6'\) in the absolute sense, and the two forms \((\sqrt{\Delta'}\pm\sqrt{\Delta})\) are adjoint to this polygon \(F_6'\). Now form the two quotients
\[\frac{\sqrt{\Delta'}+\sqrt{\Delta}}{\mathsf{A}\mathsf{B}(a\mathsf{A}^4+b\mathsf{A}^2\mathsf{B}^2+c\mathsf{B}^4)},\quad \frac{\sqrt{\Delta'}-\sqrt{\Delta}}{\mathsf{A}\mathsf{E}(\alpha\mathsf{A}^2+\beta\mathsf{B}^2)}, \tag{8}\]
where for the moment the coefficients \(a\), \(b\), \(c\) and \(\alpha\), \(\beta\) may be chosen arbitrarily. As we can see, the expressions (8) are modular \emph{functions} whose squares belong to \(\Gamma_6'\) in the absolute sense, while the functions themselves, by the earlier formulas, are absolutely invariant under both \(S\) and \(W\). Thus, for example, given the position and order of the zeros of \(\mathsf{A}\) and \(\mathsf{E}\), \((\sqrt{\Delta'}-\sqrt{\Delta})\) must vanish at the cusp \(\omega=i\infty\) of \(F_6'\) and at each of the three vertices of \(F_6'\) belonging to \(D=-44\) to one of the orders \(\frac{1}{2}\), \(\frac{3}{2}\), \(\frac{5}{2}\), \(\ldots\) (as measured on \(F_6'\)). At the vertex belonging to \(D=-11\), on the other hand, \((\sqrt{\Delta'}-\sqrt{\Delta})\) will either remain finite or vanish to integral order on \(F_6'\), since here \(\mathsf{A}\) and \(\mathsf{E}\) themselves are finite and different from zero. At other (ordinary) points of \(F_6'\), the second expression (8) can of course become zero or \(\infty\) only to integral order, since it is a modular function. If we now recall that \(F_6'\) has genus \(p=0\), we see that on the closed surface \(F_6'\) not just the square of the second expression (8) but the expression itself will be a \emph{single-valued} function, since nowhere does it become 0 or \(\infty\) to fractional order. — We proceed in the same way with the first expression (8) and see at last that the quotients \((\sqrt{\Delta'}+\sqrt{\Delta}):\mathsf{A}\mathsf{B}\) and \((\sqrt{\Delta'}-\sqrt{\Delta}):\mathsf{A}\mathsf{E}\), as \emph{integral} modular forms, belong \emph{absolutely} to \(\Gamma_6'\). We have thus arrived at the equations
\[\sqrt{\Delta'}+\sqrt{\Delta}=\mathsf{A}\mathsf{B}(a\mathsf{A}^4+b\mathsf{A}^2\mathsf{B}^2+c\mathsf{B}^4),\quad \sqrt{\Delta'}-\sqrt{\Delta}=\mathsf{A}\mathsf{E}(\alpha\mathsf{A}^2+\beta\mathsf{B}^2),\]
from which the desired \NFolio{II}{440}results now follow easily in the usual way. \emph{The final expressions for the moduli \(\sqrt{\Delta}\) and \(\sqrt{\Delta'}\) in terms of the modular forms \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) of \(\Gamma_{12}\) are:}
\[2\sqrt{\Delta},\ 2\sqrt{\Delta'}=\mathsf{A}\mathsf{B}(2^3\cdot 11\mathsf{A}^4-3\cdot 7\mathsf{A}^2\mathsf{B}^2+\mathsf{B}^4)\mp\mathsf{A}\mathsf{E}(11\mathsf{A}^2-\mathsf{B}^2). \tag{9}\]

This last result, by the way, admits an interesting check. We have already indicated that \(\sqrt[24]{\Delta'\Delta}\) is identical with \(\mathsf{A}\) up to a numerical factor. But from (9) it follows that
\[4\sqrt{\Delta'\Delta}=\mathsf{A}^2\mathsf{B}^2(88\mathsf{A}^4-21\mathsf{A}^2\mathsf{B}^2+\mathsf{B}^4)^2-\mathsf{A}^2\mathsf{E}^2(11\mathsf{A}^2-\mathsf{B}^2)^2.\]
If we now replace \(\mathsf{E}^2\) by its expression in \(\mathsf{A}\), \(\mathsf{B}\) from (10) \Go{en-f-II-436}{p. 436}, the right-hand side of the last equation must reduce to the single term with \(\mathsf{A}^{12}\). The calculation confirms this and gives the relation
\[\sqrt{\Delta'\Delta}=1331\mathsf{A}^{12}. \tag{10}\]

With what we have done so far, we have already set up the \emph{function-theoretic resolvent of degree twelve} implicitly. We need only go back to the proportion
\[J:J-1:1=g_2^3:27g_3^2:\Delta\]
and replace \(g_2\), \(g_3\), \(\Delta\) on its right-hand side by their expressions (6), (7), and (9). Then, returning to inhomogeneous notation, that is, to the modular functions \(\tau\), \(\tau'\) of \(\Gamma_{12}\), we get the result\Fn{Cf. here the investigations by Mr. Kiepert already cited in the introduction to this chapter. Formula (325 b) \Go{en-f-II-98}{p. 98} l. c. is precisely equation (11) of the text in another form, while our equation (12) agrees with equation (320) \Go{en-f-II-96}{p. 96} in Mr. Kiepert’s paper; indeed, one of these last two equations can be turned into the other without difficulty.}:
\[\begin{aligned} J:J-1:1&=[2^5\cdot 11\cdot\tau^2-2^4\cdot 23\cdot\tau+61-2^2\cdot 3\cdot 5\cdot\tau']^3 \\ &:[7(2^3\cdot 11^2\tau^3-2^6\cdot 3\cdot 11\cdot\tau^2+2^4\cdot 3\cdot 23\cdot\tau-5\cdot 19) \\ &\quad-2\cdot 3^2\cdot\tau'(2^3\cdot 11\cdot\tau-37)]^2 \\ &:2^4\cdot 3^3\cdot\tau[2^3\cdot 11\cdot\tau^2-3\cdot 7\cdot\tau+1-\tau'(11\tau-1)]^2. \end{aligned} \tag{11}\]
\emph{This equation, together with the algebraic relation between \(\tau\) and \(\tau'\):}
\[\tau'^2-1+20\tau-56\tau^2+44\tau^3=0,\tag{12}\]
\emph{gives us in the usual sense the expression for the function-theoretic resolvent of degree twelve.} On the other hand, we have here an interesting result for the way of expressing the modular equations of level one that we called for in general above, \Go{en-f-II-58}{p. 58} ff., \NFolio{II}{441}and worked out fully for the cases of genus \(p=0\). Indeed, for \(J'(\omega)=J(11\omega)\) a proportion of exactly the same form as relation (11) will hold, whose right-hand side follows from that of (11) simply by changing the sign of \(\tau'\). \emph{The equation just described, together with \((11)\) and \((12)\), then takes the place of the modular equation of level one and order eleven.} The only difference from what we did earlier, as we can see, is that (because of the genus \(p=1\)) we can no longer make do with a single quantity \(\tau\) but must use \emph{two} side by side, linked by the algebraic relation (12).

\SecHead{\SecMark{2-5-5-s13}{§ 13. On the form-theoretic resolvents of degree twelve}}{§ 13.}{On the form-theoretic resolvents of degree twelve.}
At the lower levels \(n=5\), 7, deriving the form-theoretic resolvents from the function-theoretic ones was straightforward. Here, for \(n=11\), things are different because of the particular nature of the modular functions \(\tau\), \(\tau'\) we started from: these simplest functions of \(\Gamma_{12}\) are quotients of forms that all belong only to level \emph{eleven}, whereas for \(n=5\) or 7 the Hauptmodul \(\tau\) was the quotient of two forms, one of which was adjoint to the \emph{first} level (cf. formulas (5) \Go{en-f-II-64}{p. 64}).

In these circumstances we will have to start afresh to find the form-theoretic resolvents of degree twelve. Since a modular form that is to belong to the homogeneous \(\Gamma_{12}\) in the absolute sense must have even dimension (it would otherwise change sign under \(T^2\)), we will clearly get as simple a form-theoretic resolvent as possible if we choose as its root \emph{an integral modular form of dimension \((-2)\)} of \(\Gamma_{12}\). As we know, however, the most general form of this kind is
\[y_\infty=11(\varkappa_1\mathsf{A}^2-\varkappa_2\mathsf{B}^2), \tag{1}\]
written at once in standard form (with the parameter \(\varkappa_1:\varkappa_2\) left arbitrary). \emph{In this way, then, we get at once a simply infinite family of essentially different resolvents of degree twelve.}

For the form of all these equations, the essential distinction is whether \(\varkappa_2\) is nonzero or zero. In the former case, which we take up first, we simply set \(\varkappa_2=1\) and recall that \(\mathsf{B}=\mathsf{B}_0\) is the only one of the twelve quantities in the two underlying systems of moduli \(\mathsf{A}_\alpha\), \(\mathsf{B}_\alpha\) that converges to a value different from zero at \(\omega=i\infty\). \NFolio{II}{442}Just as we showed in detail for \(n=7\) in the preceding chapter (\Go{en-f-II-398}{p. 398}), this means that very near \(\omega=i\infty\) the resolvent in question takes approximately the form
\[\left\{y+11\left(\frac{2\pi}{\omega_2}\right)^2\right\}\left\{y-\left(\frac{2\pi}{\omega_2}\right)^2\right\}^{11}=0.\]
This determines the coefficients of the resolvent at once, except for terms that vanish with \(r\); \emph{indeed, a short calculation gives the following expression for the form-theoretic resolvent for \(\varkappa_2=1\):}
\[\left\{\begin{aligned} &y^{12}-6\cdot 11\cdot 12g_2y^{10}+11\cdot 40\cdot 216g_3y^9-11\cdot 135\cdot 12^2g_2^2y^8 \\ &\quad+11\cdot 288\cdot 12g_2\cdot 216g_3y^7-(11\cdot 420\cdot 12^3g_2^3+\alpha\Delta)y^6 \\ &\quad+11\cdot 432\cdot 12^2g_2^2\cdot 216g_3y^5-(11\cdot 315\cdot 12^4g_2^4+\beta g_2\Delta)y^4 \\ &\quad+(11\cdot 160\cdot 12^3g_2^3\cdot 216g_3+\gamma\cdot g_3\Delta)y^3-(11\cdot 54\cdot 12^5g_2^5+\delta g_2^2\Delta)y^2 \\ &\quad+(120\cdot 12^4g_2^4\cdot 216g_3+\varepsilon g_2g_3\Delta)y-(11\cdot 12^6g_2^6+\zeta g_2^3\Delta+\vartheta\Delta^2)=0. \end{aligned}\right. \tag{2}\]
The seven numerical coefficients \(\alpha\), \(\beta\), \(\ldots\), \(\vartheta\) remain undetermined along with \(\varkappa_1\), since they are clearly integral rational functions of this parameter. One could find their expressions from the series expansions in \(r\), though by a somewhat cumbersome calculation.

In contrast to the lengthy equation (2), note how simple the particular resolvent is that belongs to the case \(\varkappa_1=1\), \(\varkappa_2=0\) in (1). In this case all the coefficients of the resolvent must be integral modular forms of level one that vanish with \(r\), so that all the terms we were able to determine explicitly in (2) now drop out. Of those left, \(\zeta\cdot g_2^3\Delta\) must also drop out, since the product of the twelve conjugate \(y\) is clearly proportional at \(\omega=i\infty\) to a power of \(r\) higher than the first. We find the six remaining coefficients, finally, from the series expansions. \emph{In this way we find the following completed form of the resolvent of degree twelve for \(y_\infty=+11\mathsf{A}^2\):}
\[\begin{aligned} &y^{12}-11\cdot 90\Delta\cdot y^6+11\cdot 40\cdot 12g_2\Delta\cdot y^4-11\cdot 15\cdot 216g_3\Delta y^3 \\ &\quad+11\cdot 2\cdot 12^2g_2^2\Delta y^2-12g_2\cdot 216g_3\Delta y-11\Delta^2=0. \end{aligned} \tag{3}\]
By identity (10) \Go{en-2-5-5-s12}{§ 12}, which we may now also write in the form
\[y_\infty=\sqrt[12]{\Delta\left(\omega_1, \frac{\omega_2}{11}\right)\Delta(\omega_1, \omega_2)},\tag{4}\]
we have here none other than \emph{the form-theoretic transformation equation \NFolio{II}{443}for \(n=11\) that in the preceding part (p. \(72\)) we called adjoint to the first level}\Fn{It was from this point of view that Mr. Klein originally set up equation (3) of the text and communicated it in his letter to Brioschi cited on \Go{en-f-II-402}{p. 402}.}.

The advance we have now made over the work just mentioned in the preceding part is not merely that we know the finished form of the resolvent (3). Above all, we shall now once more regard \(\mathsf{A}=\mathsf{A}_0\) as the first modular form in the system of six forms \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\ldots\), \(\mathsf{A}_5\) of level eleven, and we could work out a theory of this system of moduli for which the corresponding work on the quaternary system of moduli of the \(\mathsf{A}_\alpha\) for \(n=7\) would furnish an exact model. We would then \emph{have to formulate a Galois problem for the \(\mathsf{A}_\alpha\), whose simplest resolvent is equation \((3)\);} we could express the square roots of the twelve quantities \(y\) in terms of the six \(\mathsf{A}_\alpha\) in the form of a \emph{Jacobi scheme}, and thus recognize (3) as a \emph{Jacobi equation}, and so on.

But we find the same situation not just with resolvent (3) but also, as is immediately clear, with resolvent (2) for the values \(\varkappa_1=0\), \(\varkappa_2=1\) in (1). This brings us to the system of moduli of the \(\mathsf{B}_\alpha\), which (when put in the right order) transforms \emph{contragrediently} to the normalized \(\mathsf{A}_\alpha\). Nothing would stop us from formulating a \emph{problem for the} \(\mathsf{B}_\alpha\) as well, for which this equation (2) would then give the simplest resolvent.

The fact that \(\sqrt{y_\infty}\) is itself a single-valued modular form holds (as we may add here) not only for the two values 0 and \(\infty\) of the parameter \(\varkappa_1:\varkappa_2\) but also for the three values to be calculated from the equation
\[\varkappa_1^3-20\varkappa_1^2\varkappa_2+56\varkappa_1\varkappa_2^2-44\varkappa_2^3=0.\tag{5}\]
Indeed, only for these three \(y_\infty\) do the two zeros on the polygon \(F_{12}\) coincide, so that the square root \(\sqrt{y_\infty}\) has no zeros of fractional order in the interior of the \(\omega\) half-plane. Our initial work did not lead us to these three modular forms of dimension \((-1)\), which would surely repay closer study, if only because here, both for the coefficients of the power series expansions in \(r\) and for the numerical parts of the corresponding resolvents (2), we enter an \emph{irrational number field}, namely the one characterized by the cubic equation \NFolio{II}{444}(5). You will already have noticed, by the way, that the three quotients \(\varkappa_1:\varkappa_2\) in question are the reciprocals of the three \emph{singular moduli \(\tau\)} belonging to the three primitive classes of forms \emph{of determinant \(D=-44\)}.

The situation we have described can also be understood from the general theory of levels, applied to the elliptic configuration given by the surface \(F_{12}\)\Fn{See, for example, the theory of elliptic normal curves of the various orders \(n\) and their relation to modular functions of level \(n\) in the first two chapters of this part; cf. in particular also the general scheme of levels for the theory of elliptic functions set out at the beginning of the fourth part (\Go{en-f-II-2}{p. 2} to 8).}. The form \(\mathsf{B}\) then clearly corresponds to the \(\sigma\)-function of the \emph{first} level, while the three modular forms \(\sqrt{y_\infty}\) that correspond to equation (5) would have to be identified with the three functions \(\sigma_{10}(u)\), \(\sigma_{01}(u)\), \(\sigma_{11}(u)\) belonging to the \emph{second} level. For our \(F_{12}\), then, the passage from the first level to the second would have the following character in \emph{arithmetic} terms: \emph{we extend the domain of numbers by adjoining the three singular moduli \(\tau\) belonging to \(D=-44\).}

In this connection it may also be interesting to know what \emph{numerical} values the rational invariants, and especially the absolute invariant among them, take for our elliptic configuration. To avoid confusion, let us denote all the elliptic functions of level one that occur here by the corresponding German letters. Equation (12) \Go{en-2-5-5-s12}{§ 12} can then be converted into Weierstrass normal form:
\[\mathfrak{p}'^2=4\mathfrak{p}^3-\frac{2^2\cdot 31}{3}\mathfrak{p}-\frac{41\cdot 61}{3^3},\]
and from this we find the following values of the invariants:
\[\mathfrak{g}_2=\frac{2^2\cdot 31}{3},\quad \mathfrak{g}_3=\frac{41\cdot 61}{3^3},\quad \mathfrak{D}=-11^5,\quad \mathfrak{J}=-\frac{2^6\cdot 31^3}{3^3\cdot 11^5}.\]

\ShortRule
With what we have just done we must bring the theory of level eleven to a close. Using the systems of moduli of ch. 3, we have been able to work out this theory to the same degree as the theory of level seven in vol. I, and so have once again found evidence of the usefulness of the general analytic approaches of the next-to-last chapter.

\clearpage
\UnitStart{2-5-6}{3}{V, 6. On the algebraic configurations defined by the modular equations of level one for n>11}{4}
\NFolio{II}{445}\ChapNo{Chapter 6.}\ChapTitle{On the algebraic configurations defined by the modular equations of level one for \(n>11\).}
If we were to continue our detailed function-theoretic investigations beyond the case \(n=11\), the first things to consider at the succeeding levels might again be the systems of moduli of the \(\mathsf{A}_\alpha\), the \(z_\alpha\), etc., supplied by the general constructions of the third chapter. Whether \(n\) is prime or composite, even or odd, we can always assign to each of the given systems of moduli its curve by the usual reasoning, and then readily give its order and genus. Each such curve will be in single-valued correspondence with the polygon of the principal congruence group of the level in question, and the transformations of this polygon into itself will induce just as many collineations of the curve into itself.

But for \(n=11\) the real reason we examined the moduli \(z_\alpha\) in detail was that we wanted to form the resolvents of degree 11. At higher levels the resolvents of lowest degree are always those of degree \(\psi(n)\), and these are accessible by function-theoretic means even without a prior detailed discussion of those Galois systems of moduli. This is because we can always readily derive moduli of the transformation polygon \(F_{\psi(n)}\) from the systems of \(\frac{n+1}{2}\) or \(\frac{n+2}{2}\) quantities. When \(n\) is odd, they are the very quantities \(\mathsf{A}_0\), \(y_0\), etc.

That being so, let us now set the aim of this chapter as follows: \emph{For a number of further levels \(n\), we are to investigate the resolvent of degree \(\psi(n)\) and the algebraic configuration it defines, using the moduli \(\mathsf{A}_0\), etc., at our disposal.} Here we do indeed still find a whole series of particular investigations that are easily within reach, whereas the systems of moduli of the \(z_\alpha\), \(\mathsf{A}_\alpha\), etc., associated with the regular \NFolio{II}{446}surfaces \(F_{\mu(n)}\) of the same orders \(n\), no longer lend themselves to an exhaustive treatment as readily as they did for \(n\leqq 11\).

Except for the case \(n=35\), what follows deals only with prime levels. This was chiefly because of the simple shape of the transformation polygon \(F_{\psi(n)}\) when \(n\) is prime. We have picked out a number of levels \(n\) that are convenient to investigate, and what guided our choice was that our analytic constructions prove useful above all in the cases that lead to elliptic or hyperelliptic configurations.

The investigations in this chapter were carried out only recently by the \Sp{editor}\Fn{Cf. also Math. Ann. vol. 40.}; they are based entirely on the use of the Riemann surfaces \(F_{\psi(n)}\) and the modular \emph{forms} that belong to them, and in this sense too they are a direct counterpart to the corresponding discussion of \(n=11\) in the preceding chapter (\Go{en-2-5-5-s10}{§ 10} and the following sections). Apart from this, they are most closely related to Mr. Kiepert's paper in vol. 32 of Mathem. Ann., which we have already mentioned often. But with the sole exception of the case \(n=11\), that paper deals only with composite levels.

\SecHead{\SecMark{2-5-6-s1}{§ 1. The transformation polygon of order n=31 and its modular forms of dimensions -1 and -2}}{§ 1.}{The transformation polygon of order \(n=31\) and its modular forms of dimensions \(-1\) and \(-2\).}
Order \(n=11\), treated in the preceding chapter, can serve as the prototype for the cases \(n\) that lead to an algebraic configuration of genus \(p=1\). For the cases \(p=2\) we propose order \(n=31\)\Fn{The orders \(n=19\) and 23, belonging to \(p=1\) and \(p=2\), respectively, are treated in the paper by the \Sp{editor} just mentioned.}. By our earlier rules the corresponding transformation polygon \(F_{32}\), arranged as a 32-sheeted surface over the \(J\)-plane, has the following branching: \emph{At \(J=0\) two sheets remain separate, while the other thirty join in threes at ten branch points; at \(J=1\) the sheets join in pairs at sixteen branch points; finally, at \(J=\infty\) one sheet remains separate, while the remaining \(31\) join in a cycle.} The two sheets that remain separate at \(J=0\) give two vertices \(b\) in the original polygon \(F_{32}\), which are fixed points of two elliptic substitutions \NFolio{II}{447}of period three contained in \(\Gamma_{32}\). Keeping our earlier name, we will call these two vertices the “exceptional points \(b\)” of the polygon \(F_{32}\) for short.

The most important property of the polygon \(F_{32}\) is \emph{that it admits, as a transformation into itself, the transformation of period two denoted earlier (p. \(42\)) by \(W\).} Now this transformation \(W\) had a very remarkable arithmetic meaning for our surface \(F_{32}\). Indeed, as we found earlier (\Go{en-f-II-189}{p. 189}), the fixed points of \(W\) in the polygon \(F_{32}\) represent precisely all the classes of primitive quadratic forms \((P, Q, R)\) of the two determinants \(D=-31\) and \(D=-124\). From I, \Go{en-f-I-250}{p. 250} we can at once specify \emph{three} reduced primitive forms for \(D=-31\) and as many for \(D=-124\); they are the forms
\[\left\{\begin{aligned} D&=-31, & &(1, 1, 8), & &(2, \pm 1, 4), \\ D&=-124, & &(1, 0, 31), & &(5, \pm 4, 7). \end{aligned}\right. \tag{1}\]
Let us call the group obtained from \(\Gamma_{32}\) by adjoining \(W\) the group \(\Gamma_{(31)}\), and its polygon \(F_{(31)}\). What we have just seen gives the important theorem \emph{that this polygon \(F_{(31)}\) belongs to genus \(p=0\).} Indeed, if we fold up \(F_{(31)}\) into a closed surface, then conversely we can recover \(F_{32}\) by covering that surface twice, taking care only to have the two sheets meet at the six branch points characterized by (1). Now notice that a doubly covered \emph{plane} with six branch points does indeed lead to genus \(p=2\), whereas an elliptic surface covered twice with this same branching already has genus 4. Clearly we can also put our result this way: \emph{it is the substitution \(W\) that leaves the bivalent functions of our hyperelliptic surface unchanged.}

The series \(\mathsf{A}_0\) set up in (2) \Go{en-f-II-355}{p. 355} are by far the best way into the analytic treatment of our surface \(F_{32}\). We are to form them for the two quadratic forms \((1, 1, 8)\), \((2, 1, 4)\), or rather for two equivalent forms that meet the requirements on their shape laid down l. c. If we put \(31\xi\) in place of \(\xi\) at once to meet the summation condition \(\xi\equiv 0\Mod{31}\), we get the two series
\[\frac{2\pi}{\omega_2}\sum r^{\xi^2+\xi\eta+8\eta^2},\quad \frac{2\pi}{\omega_2}\sum r^{2\xi^2+\xi\eta+4\eta^2}, \tag{2}\]
\NFolio{II}{448}where in both cases \(\xi\) and \(\eta\) run through all pairs of integers. If we make a further natural simplification in the notation for the exponents and at the same time go back to the notation \(\mathsf{B}(\omega_1, \omega_2)\) already used for \(n=11\), we have
\[\begin{aligned} \mathsf{B}&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+31y^2}{4}},\quad x\equiv y\Mod{2}, \\ \mathsf{B}'&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+31y^2}{8}},\quad x\equiv y\Mod{4}\end{aligned}\]
as the two modular forms to start from. But it is more convenient still to introduce the form \(\mathsf{A}\) in place of \(\mathsf{B}'\) by setting \(2\mathsf{A}=\mathsf{B}-\mathsf{B}'\), and to use the system of moduli \(\mathsf{A}\), \(\mathsf{B}\). Let us note at once the initial terms of the expansions of \(\mathsf{A}\) and \(\mathsf{B}\) in powers of \(r\):
\[\mathsf{A}=\frac{2\pi}{\omega_2}(r-r^2-r^5-r^7+r^8+r^9+\cdots), \tag{3}\]
\[\mathsf{B}=\frac{2\pi}{\omega_2}(1+2r+2r^4+4r^8+2r^9+\cdots). \tag{4}\]

A modular form of dimension \(-1\) has valence \(\frac{8}{3}\) on the polygon \(F_{32}\). It vanishes to order \(\frac{1}{3}\) at each of the exceptional points \(b\) of the polygon, but in addition has \emph{two} zeros on \(F_{32}\), counted with multiplicity, that in general cannot be specified more closely. Indeed, for the linear combination
\[\alpha\mathsf{A}+\beta\mathsf{B},\tag{5}\]
these two zeros themselves move as the ratio \(\alpha:\beta\) varies. \emph{The quotient of any two linearly independent combinations \((5)\) will therefore give a bivalent function on the surface \(F_{32}\), and in this way we clearly get all its bivalent functions as well.} In the next section we will choose one of them for particular use.

The zeros of any one modular form (5) are carried into themselves by the transformation \(W\), as we have just found. Thus \(\mathsf{A}\) and \(\mathsf{B}\) must each go into itself up to sign under the \emph{homogeneous} substitution \(W\):
\[(W)\quad \omega_1'=\frac{i\omega_2}{\sqrt{31}},\quad \omega_2'=\frac{\omega_1\sqrt{31}}{i},\tag{6}\]
for in this homogeneous form too \(W\) has period two. But from the behavior of the forms \(\mathsf{B}\) under the modular substitution \(T\) we conclude, just as for \(n=11\), that in fact the equations hold as follows:
\[\mathsf{A}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)=\mathsf{A}(\omega_1, \omega_2),\quad \mathsf{B}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)=\mathsf{B}(\omega_1, \omega_2). \tag{7}\]

\NFolio{II}{449}The most general integral modular form of dimension \(-2\) that belongs absolutely to \(\Gamma_{32}\) is
\[\varkappa\mathsf{A}^2+\lambda\mathsf{A}\mathsf{B}+\mu\mathsf{B}^2. \tag{8}\]
As we see, the moving zeros of these forms make up an \(\infty^2\)-fold family of equivalent systems of four points each on our hyperelliptic surface \(F_{32}\). The integral modular form of dimension \(-2\) given by
\[\mathsf{P}(\omega_1, \omega_2)=\frac{1}{31}\sum_{\mu=1}^{15}\wp_{0,\mu}(\omega_1, \omega_2),\tag{9}\]
which likewise belongs to \(\Gamma_{32}\), can therefore be written in the form (8). To work out this representation here, we go back to the characteristic series expansion of the form (9):
\[\mathsf{P}(\omega_1, \omega_2)=\left(\frac{2\pi}{\omega_2}\right)^2\left\{\frac{5}{4}+\sum_{m=1}^{\infty}\Phi_{31}(m)r^m\right\}, \tag{10}\]
where \(\Phi_{31}(m)\) is the sum of all divisors of \(m\) relatively prime to 31. Bringing in the expansions for the quadratic combinations of \(\mathsf{A}\) and \(\mathsf{B}\), we find by the familiar numerical calculations the following representation of the modular form (9):
\[4\mathsf{P}=8\mathsf{A}^2-16\mathsf{A}\mathsf{B}+5\mathsf{B}^2. \tag{11}\]

\SecHead{\SecMark{2-5-6-s2}{§ 2. The full system of moduli of Γ₃₂. The singular moduli and Smith's curve of the transformation polygon F₃₂}}{§ 2.}{The full system of moduli of \(\Gamma_{32}\). The singular moduli and Smith's curve of the transformation polygon \(F_{32}\).}
Among the homogeneous combinations of degree six in \(\mathsf{A}\) and \(\mathsf{B}\) there must be one whose twelve “moving” zeros on \(F_{32}\) coincide in pairs at the six fixed points of the substitution \(W\). The square root of this combination of \(\mathsf{A}\) and \(\mathsf{B}\) is still a modular form, which we will call \(\mathsf{E}(\omega_1, \omega_2)\) and which, of course, is at first determined only up to a numerical factor. \emph{\(\mathsf{E}\) is then an integral modular form of dimension \(-3\) with a simple zero at each of the six fixed points of \(W\) just mentioned and also at each of the two exceptional points \(b\) of \(F_{32}\).}

To get a closer look at this modular form \(\mathsf{E}\), we go back, just as for \(n=11\), to the everywhere finite integrals of the surface \(F_{32}\). If the modular form given in (8) of the preceding section is to vanish at both cusps of the polygon \(F_{32}\), we must set \(\mu=0\). From this we find by \emph{transcendental} means (that is, starting from \(\omega_1\), \(\omega_2\)) the most general integral of the first kind on \(F_{32}\):
\[\int(\varkappa\mathsf{A}^2+\lambda\mathsf{A}\mathsf{B})(\omega_1d\omega_2-\omega_2d\omega_1). \tag{1}\]
\NFolio{II}{450}On the other hand, we can also form these integrals by \emph{algebraic} means, using the abbreviations
\[\mathsf{A}_0=\frac{\omega_2}{2\pi}\mathsf{A},\quad \mathsf{B}_0=\frac{\omega_2}{2\pi}\mathsf{B},\quad \mathsf{E}_0=\left(\frac{\omega_2}{2\pi}\right)^3\mathsf{E}.\]
In place of (1) we now have the formulas
\[\int\frac{\varkappa'\mathsf{A}_0+\lambda'\mathsf{B}_0}{\mathsf{E}_0}\cdot(\mathsf{B}_0d\mathsf{A}_0-\mathsf{A}_0d\mathsf{B}_0),\tag{2}\]
with \(\varkappa'\), \(\lambda'\) chosen arbitrarily. We need not settle in full how the pairs \(\varkappa\), \(\lambda\) and \(\varkappa'\), \(\lambda'\) correspond uniquely to each other. At any rate, \(\lambda=0\) certainly entails \(\lambda'=0\). If we now equate the two integrals (1) and (2) formed for \(\lambda=0\) and \(\lambda'=0\), \emph{a short calculation gives us the following representation of the modular form \(\mathsf{E}\):}
\[\mathsf{E}_0=\frac{r\mathsf{B}_0}{\mathsf{A}_0}\cdot\frac{d\mathsf{A}_0}{dr}-r\frac{d\mathsf{B}_0}{dr},\tag{3}\]
\emph{from which we compute the following initial terms of its power series expansion:}
\[\mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^3\{1-r-3r^2-3r^3-13r^4-18r^5-27r^6-36r^7-59r^8-\cdots\}. \tag{4}\]

The expression for \(\mathsf{E}^2\) in terms of \(\mathsf{A}\) and \(\mathsf{B}\) contains seven numerical coefficients. The expansion (4), together with the power series of the preceding section, will therefore not only let us determine these coefficients but also give us the means of checking the computed values in the familiar way. We find \emph{the following algebraic relation between the three modular forms \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) of the surface \(F_{32}\):}
\[\mathsf{E}^2=-3\mathsf{A}^6-2^3\mathsf{A}^5\mathsf{B}+2\cdot 3\cdot 11\mathsf{A}^4\mathsf{B}^2-2\cdot 53\mathsf{A}^3\mathsf{B}^3+61\mathsf{A}^2\mathsf{B}^4-2\cdot 7\mathsf{A}\mathsf{B}^5+\mathsf{B}^6. \tag{5}\]

To form a full system of modular \emph{functions} of the group \(\Gamma_{32}\), we simply take the two quotients
\[\tau(\omega)=\frac{\mathsf{A}}{\mathsf{B}},\quad \sigma(\omega)=\frac{\mathsf{E}}{\mathsf{B}^3}\tag{6}\]
side by side. The first gives a \emph{bivalent} function on the surface \(F_{32}\), and the second a \emph{six-valent} one. They are linked by the relation that follows immediately from (5):
\[\sigma^2+3\tau^6+8\tau^5-66\tau^4+106\tau^3-61\tau^2+14\tau-1=0. \tag{7}\]
Under the transformation \(W\), \(\tau(\omega)\) remains unchanged, while \(\sigma(\omega)\) changes sign:
\[\tau\left(\frac{-1}{31\omega}\right)=\tau(\omega),\quad \sigma\left(\frac{-1}{31\omega}\right)=-\sigma(\omega). \tag{8}\]
\NFolio{II}{451}For just this reason the modular form \(\mathsf{E}\) also changes sign under the homogeneous operation \(W\):
\[\mathsf{E}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)=-\mathsf{E}(\omega_1, \omega_2). \tag{9}\]

If we set \(\sigma\) equal to 0 in (7), the corresponding six values of \(\tau\) are the “singular moduli \(\tau\)” belonging, in the sense of \Go{en-f-II-185}{p. 185} ff., to the two sets of three primitive classes of forms of determinants \(D=-31\) and \(D=-124\). For this reason, by the theorems on complex multiplication of elliptic functions given earlier, the polynomial of degree six in \(\tau\) must split into two cubic factors whose coefficients are likewise \emph{rational} numbers. And indeed it does: we can write the relation (7) in the form
\[\sigma^2+(\tau^3+6\tau^2-5\tau+1)(3\tau^3-10\tau^2+9\tau-1)=0. \tag{10}\]
It is easy to decide which of the two cubic factors belongs to determinant \(D=-31\) and which to determinant \(D=-124\). In fact, the assignment is
\[D=-31,\quad \tau^3+6\tau^2-5\tau+1=0, \tag{11}\]
\[D=-124,\quad 3\tau^3-10\tau^2+9\tau-1=0. \tag{12}\]
For each of these equations has \emph{one} real root, corresponding to the two ambiguous classes of forms \((1, 1, 8)\) and \((1, 0, 31)\). The representing point of the latter form lies on the imaginary \(\omega\)-axis, where \(\tau\), as one readily checks, has positive real values. But of equations (11) and (12), clearly only the latter has a positive real root.

The general discussion on \Go{en-f-II-169}{p. 169} ff. gives us an interesting application here to the quadratic forms of \emph{positive} determinant \(D=31\) as well. For this we must use the symmetric transformation of the surface \(F_{32}\) into itself that comes from composing the substitution \(\omega'=W(\omega)\) with reflection in the imaginary \(\omega\)-axis. In terms of \(\sigma\) and \(\tau\), this operation takes the form
\[\sigma'=-\overline{\sigma},\quad \tau'=\overline{\tau}, \tag{13}\]
where \(\overline{\sigma}\) and \(\overline{\tau}\) are the complex conjugates of \(\sigma\) and \(\tau\). By the results found l. c., “Smith's curve transferred to the surface \(F_{32}\)” thus consists of the curves on that surface \emph{that carry real values of \(\tau\) and negative real values of \(\sigma^2\).} If we arrange \(F_{32}\) as a two-sheeted surface over the \(\tau\)-plane, the position of Smith's curve is particularly easy to see. Two \NFolio{II}{452}of the six branch points of this \(F_2\)—let us call them \(P_1\) and \(P_2\)—lie on the real \(\tau\)-axis and divide it into two parts. We choose the one that does \emph{not} contain the origin \(\tau=0\). Starting, say, at \(P_1\), we follow this stretch to \(P_2\) on the upper sheet of \(F_2\) and return along it on the lower sheet to \(P_1\), thus tracing out exactly the whole of Smith's curve.

This shows that there is only \emph{one} class of quadratic forms \((a, b, c)\) of determinant \(D=31\)\Fn{Or, if one prefers to put it this way, two classes inverse to each other; cf. \Go{en-f-II-164}{p. 164} above.}. To find the corresponding cycle of forms, we now transfer Smith's curve back to the transformation polygon \(F_{32}\). It breaks up into the seven circular arcs cutting across the polygon that are given by the equations
\[\left\{\begin{aligned} 31(x^2+y^2)-1&=0, \\ 6\cdot 31(x^2+y^2)\pm 2\cdot 31x+5&=0, \\ 10\cdot 31(x^2+y^2)\pm 2\cdot 31x+3&=0, \\ 15\cdot 31(x^2+y^2)\pm 2\cdot 31x+2&=0.\end{aligned}\right. \tag{14}\]
The correspondence of the boundary curves of the polygon \(F_{32}\) of course joins these seven circular arcs into a closed chain. If we actually draw the seven arcs in the polygon, we see, moreover, that the cycle of forms for the one class belonging to \(D=31\) contains 29 reduced forms in all. By the meaning of the transformation (13), we can of course also describe the seven circular arcs (14) as the curves in the polygon \(F_{32}\) that carry real \(\tau\) and purely imaginary \(\sigma\). The points with real \(\tau\) and \emph{real} \(\sigma\), on the other hand, are given by the symmetry lines of the transformation of the surface \(F_{32}\) into itself that comes from \(\omega'=-\overline{\omega}\).

\SecHead{\SecMark{2-5-6-s3}{§ 3. The modular forms Z, H of Γ₃₂. Expression of Δ, g₂, and J in terms of the moduli of Γ₃₂}}{§ 3.}{The modular forms \(\mathsf{Z}\), \(\mathsf{H}\) of \(\Gamma_{32}\). Expression of \(\Delta\), \(g_2\), and \(J\) in terms of the moduli of \(\Gamma_{32}\).}
The factorization of the expression of degree six in \(\tau\) given in formula (10) of the preceding section is also important from a function-theoretic point of view. It teaches us how to split the modular form \(\mathsf{A}\mathsf{E}\) of dimension \(-4\) into a product \emph{of the two integral modular forms \(\mathsf{Z}\) and \(\mathsf{H}\) of dimension \(-2\):} \NFolio{II}{453}\[\left\{\begin{aligned} \mathsf{Z}(\omega_1, \omega_2)&=\sqrt{\mathsf{A}\mathsf{B}^3-5\mathsf{A}^2\mathsf{B}^2+6\mathsf{A}^3\mathsf{B}+\mathsf{A}^4}, \\ \mathsf{H}(\omega_1, \omega_2)&=\sqrt{\mathsf{A}\mathsf{B}^3-9\mathsf{A}^2\mathsf{B}^2+10\mathsf{A}^3\mathsf{B}-3\mathsf{A}^4},\end{aligned}\right. \tag{1}\]
though each by itself is only adjoint to the polygon \(F_{32}\). The zeros of these new forms have a very characteristic distribution in the polygon \(F_{32}\). First, each form vanishes to order \(\frac{1}{2}\) at each of the two cusps of the polygon and to order \(\frac{2}{3}\) at each of the two exceptional points \(b\). Then there are three zeros left for each of \(\mathsf{Z}\) and \(\mathsf{H}\): for \(\mathsf{Z}\) these are the representing points of the three classes of forms for \(D=-31\), and for \(\mathsf{H}\) those of the three classes of forms of determinant \(D=-124\).

We readily compute the following initial terms of the power series for \(\mathsf{Z}\) and \(\mathsf{H}\):
\[\left\{\begin{aligned} \mathsf{Z}&=\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{2}}(1+*+r^2+3r^3-3r^4+6r^5+\cdots), \\ \mathsf{H}&=\left(\frac{2\pi}{\omega_2}\right)^2r^{\frac{1}{2}}(1-2r-3r^2-r^3+r^4-6r^5+\cdots). \end{aligned}\right. \tag{2}\]
We also have to see how \(\mathsf{Z}\) and \(\mathsf{H}\) behave under the homogeneous operation \(W\). In any event, one of the two modular forms \(\mathsf{Z}\), \(\mathsf{H}\) must change sign and the other remain unchanged, since their product changes sign but their squares do not. That it is \(\mathsf{H}\) that changes sign under \(W\) follows simply from the fact that \(\mathsf{H}\) has a simple zero on the imaginary \(\omega\)-axis, so that the power series \((1-2r-\ldots)\) given for \(\mathsf{H}\) on the right of (2) changes sign as we travel along the imaginary \(\omega\)-axis. Let us note the formulas, then:
\[\mathsf{Z}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)=\mathsf{Z}(\omega_1, \omega_2),\quad \mathsf{H}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right)=-\mathsf{H}(\omega_1, \omega_2). \tag{3}\]

The two quantities \(\mathsf{H}\), \(\mathsf{Z}\) now become particularly important when we want to express the modular form \(\Delta\) of \emph{level one} in terms of the moduli of \(\Gamma_{32}\). Let us start with the sixth root \(\sqrt[6]{\Delta}\) of the discriminant, and let the homogeneous operation \(W\) carry it into
\[\sqrt[6]{\Delta'}(\omega_1, \omega_2)=\sqrt[6]{\Delta}\left(\frac{i\omega_2}{\sqrt{31}}, \frac{\omega_1\sqrt{31}}{i}\right).\]
Since 31 is congruent to 1 modulo 6, \(\sqrt[6]{\Delta'}\) changes by the same root of unity as \(\sqrt[6]{\Delta}\) when a substitution of \(\Gamma_{32}\) is applied. This can in fact be shown by an elementary intermediate calculation starting from formulas (14) and (17) in I, \Go{en-f-I-627}{p. 627}. \NFolio{II}{454}The two-term combinations \((\sqrt[6]{\Delta}\pm\sqrt[6]{\Delta'})\) thus turn out to be modular forms of dimension \(-2\) adjoint to the polygon \(F_{(31)}\), and we will now examine the modular \emph{functions:}
\[\frac{\sqrt[6]{\Delta}+\sqrt[6]{\Delta'}}{\mathsf{Z}},\quad \frac{\sqrt[6]{\Delta}-\sqrt[6]{\Delta'}}{\mathsf{H}}\tag{4}\]
on the polygon.

On \(F_{(31)}\) each numerator in (4) has valence \(\frac{8}{3}\) and vanishes to order \(\frac{1}{6}\) at the one cusp that now counts, at \(\omega=i\infty\). This leaves zeros of total order \(\frac{5}{2}\). There must therefore be zeros of order \(\frac{1}{2}\) as well, and these can clearly lie only at the vertices of the polygon \(F_{(31)}\) that represent the classes of forms of determinants \(D=-31\) and \(D=-124\). Now notice that the expressions for the functions (4) in terms of \(\tau\) cannot possibly contain explicitly as coefficients the irrational numbers that we assigned in the preceding section as singular moduli \(\tau\) to the determinants \(D=-31\) and \(-124\). For the coefficients in the power series in \(r\) are \emph{rational} numbers for \emph{all} the modular forms in question, and the constants in the expressions for (4) in terms of \(\tau\) are determined from these coefficients by \emph{rational} means. Now since the first numerator in (4) remains unchanged under \(W\), while the second changes sign, it is evident that \(\sqrt[6]{\Delta}+\sqrt[6]{\Delta'}\) vanishes to order \(\frac{1}{2}\) at each of the three vertices of \(F_{(31)}\) belonging to \(D=-31\), while \(\sqrt[6]{\Delta}-\sqrt[6]{\Delta'}\) does so at the three vertices belonging to \(D=-124\). For each function in (4) only \emph{one} zero now remains, in the interior of \(F_{(31)}\), and in each case it must be balanced by points of discontinuity of total order 1. There is one of order \(\frac{1}{3}\) at \(\omega=i\infty\), and the remaining one, being of order \(\frac{2}{3}\), can lie only at the \emph{one} exceptional point \(b\) that still counts for \(F_{(31)}\).

If we look at how the values of \(\tau\) are distributed, our reasoning takes the following form:
\[\frac{\sqrt[6]{\Delta}+\sqrt[6]{\Delta'}}{\mathsf{Z}}=\frac{1+a\tau}{\sqrt[3]{\tau(1+c\tau)^2}},\quad \frac{\sqrt[6]{\Delta}-\sqrt[6]{\Delta'}}{\mathsf{H}}=\frac{1+b\tau}{\sqrt[3]{\tau(1+c\tau)^2}},\]
where in particular \(\tau=-c^{-1}\) would be the value of this modular function at the exceptional point \(b\). If we put the forms \(\mathsf{A}\), \(\mathsf{B}\) in place of \(\tau\) here and use a few initial terms of the series expansions, we find the numerical values of \(a\), \(b\), \(c\). We combine \NFolio{II}{455}the resulting formulas at once and find the following \emph{expressions for the sixth roots of the original and transformed discriminants:}
\[\sqrt[6]{\Delta},\ \sqrt[6]{\Delta'}=\frac{\mathsf{Z}(\mathsf{B}-7\mathsf{A})\pm\mathsf{H}(\mathsf{B}-5\mathsf{A})}{2\sqrt[3]{\mathsf{A}(3\mathsf{A}-\mathsf{B})^2}}, \tag{5}\]
where the upper sign refers to \(\sqrt[6]{\Delta}\) and the lower to \(\sqrt[6]{\Delta'}\).

Now that we have found (5), we can check it another way. For if we multiply the two formulas (5) together, the product of the numerators reduces to a single term, namely a power of \(\mathsf{A}\). We get
\[\sqrt[24]{\Delta\Delta'}=\frac{\sqrt[4]{31}\cdot\sqrt[3]{\mathsf{A}^4}}{\sqrt[3]{3\mathsf{A}-\mathsf{B}}}, \tag{6}\]
which is just the formula we could readily have derived directly.

We now also relate the modular form \(g_2\) to the \(\mathsf{A}\), \(\mathsf{B}\), etc., that we have considered so far. The sum \((g_2'+g_2)\), as we can infer from its valence, has five zeros on \(F_{(31)}\), counted with multiplicity, and in addition vanishes at the exceptional point \(b\) to order \(\frac{1}{3}\). But every \emph{polynomial} of degree five in \(\mathsf{A}\) and \(\mathsf{B}\) vanishes there to order \(\frac{5}{3}\), while \((3\mathsf{A}-\mathsf{B})\) vanishes to order \(\frac{4}{3}\). Thus \((g_2'+g_2)(3\mathsf{A}-\mathsf{B})\) must be identical to a homogeneous polynomial of degree five in \(\mathsf{A}\) and \(\mathsf{B}\). By similar reasoning, \((g_2'-g_2)(3\mathsf{A}-\mathsf{B})\) is the product of \(\mathsf{E}\) and an integral homogeneous combination of degree two in \(\mathsf{A}\) and \(\mathsf{B}\). From the series expansions we calculate the constants in these expressions of degrees 5 and 2 in \(\mathsf{A}\), \(\mathsf{B}\) \emph{and so find the following as the desired representations of \(g_2'\pm g_2\):}
\[\left\{\begin{gathered} 6(g_2'+g_2)(\mathsf{B}-3\mathsf{A})= \\ 13\cdot 37\mathsf{B}^5-5171\mathsf{B}^4\mathsf{A}+2^5\cdot 5\cdot 11^2\mathsf{B}^3\mathsf{A}^2-2^4\cdot 23\cdot 83\mathsf{B}^2\mathsf{A}^3 \\ +2^4\cdot 3^2\cdot 131\mathsf{B}\mathsf{A}^4-2^5\cdot 5\cdot 23\mathsf{A}^5, \\ (g_2'-g_2)(\mathsf{B}-3\mathsf{A})=2^2\cdot 5\cdot\mathsf{E}(2^2\mathsf{B}^2-17\mathsf{A}\mathsf{B}+2^4\mathsf{A}^2), \end{gathered}\right. \tag{7}\]
from which the formulas for \(g_2\) and \(g_2'\) separately follow at once.

What we have found so far is already enough to express \(J\) in the system of moduli of \(\Gamma_{32}\). \emph{Indeed, an elementary intermediate calculation gives the following expression for \(J\) in terms of the two functions \(\sigma\) and \(\tau\) that we took as a basis for \(\Gamma_{32}\):} \NFolio{II}{456}\[\left\{\begin{aligned} 6^3J\tau\{(13\tau^5-280\tau^4+328\tau^3-125\tau^2+19\tau-1)-\sigma(35\tau^2-12\tau+1)\}^3& \\ =\{(3680\tau^5-18864\tau^4+30544\tau^3-19360\tau^2+5171\tau-481)& \\ +120\cdot\sigma\cdot(16\tau^2-17\tau+4)\}^3(1-3\tau).&.\end{aligned}\right. \tag{8}\]
The expression for the transformed quantity \(J(31\omega)\) follows from (8) simply by changing the sign of \(\sigma\) and leaving \(\tau\) unchanged. The two equations together with (7) \Go{en-f-II-450}{p. 450} then give us, in the familiar sense, an equivalent of the modular equation of level one belonging to \(n=31\).

A complete treatment of the transformation of order 31 would now go on to discuss the simplest \emph{form-theoretic resolvents of degree 32}. Here we clearly get the simplest possible equation by taking the square of the modular form \(\mathsf{A}\) as the unknown \(x\). For since \(\mathsf{A}\), and thus also the moduli conjugate to \(\mathsf{A}\), vanish at all the cusps of the polygon, the coefficients of the corresponding resolvent will be integral modular forms of level one, all having the factor \(\Delta\). The resolvent therefore has the form
\[x^{32}+a\cdot\Delta x^{26}+b\cdot g_2\Delta x^{24}+c\cdot g_3\Delta x^{23}+d\cdot g_2^2\Delta x^{22}+\cdots=0. \tag{9}\]
There is of course no difficulty in principle in calculating this equation in full, but we must leave it aside, since the numerical calculations it would take are too extensive.

Still, it is important to have pointed out equation (9), since here we are \emph{not} dealing with the form-theoretic transformation equation whose general theory we laid out above (\Go{en-f-II-72}{p. 72} ff.). That equation, rather, has as a root, here for \(n=31\), the square of the modular form
\[\sqrt[24]{\overline{\Delta}\Delta^5}=\frac{\mathsf{A}\mathsf{Z}(\mathsf{B}-7\mathsf{A})+\mathsf{A}\mathsf{H}(\mathsf{B}-5\mathsf{A})}{2(3\mathsf{A}-\mathsf{B})},\tag{10}\]
and this square already belongs to dimension \(-6\) and is therefore less simple than the root of (9). We find the same situation, incidentally, at all prime orders \(n\) not congruent to \(11\Mod{12}\). In all these cases the polygon \(F_{n+1}\) has exceptional points \(a\) or \(b\), and the corresponding modular forms of dimensions \(-1\) and \(-2\), which are after all the first to suggest themselves for forming form-theoretic resolvents, must have fixed zeros at these exceptional points. This is not true of the roots of the multiplier equations of the preceding part; they are nonzero everywhere in the \(\omega\) half-plane. This, then, is the reason \NFolio{II}{457}why l. c. we had to distinguish four cases for the prime order \(n\) modulo 12 in the multiplier equations of level one.

\SecHead{\SecMark{2-5-6-s4}{§ 4. The surface F₄₈ belonging to n=35 and its simplest system of moduli}}{§ 4.}{The surface \(F_{48}\) belonging to \(n=35\) and its simplest system of moduli.}
To illustrate the character of composite \(n\) in at least one example, we now go on to discuss order \(n=35\). Since \(\psi(35)=48\), the transformation polygon will comprise 48 double triangles, whose arrangement can be found from the general theorems on \Go{en-f-II-50}{p. 50} ff. In particular, the Riemann surface \(F_{48}\) laid over the \(J\)-plane has the following branching: \emph{At \(J=0\) the \(48\) sheets join in threes at \(16\) branch points; at \(J=1\) they join in pairs at \(24\) branch points; finally, we have four points of the surface with \(J=\infty\), which we may call \(c_1\), \(c_2\), \(c_3\), and \(c_4\): at the branch point \(c_1\), \(35\) sheets of the surface join in a cycle, at \(c_2\) seven of them join, at \(c_3\) five, while one last sheet, carrying \(c_4\), remains separate at \(J=\infty\).} From this it is easy to find \(p=3\) for the genus of the surface \(F_{48}\).

Now \(\Gamma_{48}\) is contained as a subgroup of index 6 in the group \(\Gamma_8\) belonging to \(n=7\), whose fundamental polygon is shown in I, \Go{en-f-I-742}{p. 742}. The simply covered plane that results from deforming this polygon, with its sixteen regions, is also shown l. c. in \Go{en-fig-1-105}{Fig. 105}, and it must now be possible to construct our Riemann surface \(F_{48}\) by covering this plane \(F_8\) six times with a characteristic branching. It is easy to see what this branching is like. Indeed, branch points will occur only at the two points \(c\) of the plane \(F_8\) where the Hauptmodul \(\tau\) we used there takes the values 0 and \(\infty\), and at the two exceptional points \(b\) of \(F_8\), where \(\tau\) takes the two values \(\frac{-13\pm 3i\sqrt{3}}{2}\) (cf. (12) \Go{en-f-II-61}{p. 61}). \emph{At \(\tau=0\) and at \(\tau=\infty\) one sheet of the six-sheeted surface remains separate, while in each case the other five join in a cycle; finally, at the two points \(\tau=\frac{-13\pm 3i\sqrt{3}}{2}\) the sheets join in threes, giving two branch points in each case.} This confirms the value \(p=3\).

Finally, \(\Gamma_{48}\) is contained as a subgroup of index 8 in the group \(\Gamma_6\) belonging to \(n=5\), whose polygon can be found in its two \NFolio{II}{458}characteristic shapes in I, \Go{en-f-I-635}{p. 635}. Thus we can construct \(F_{48}\) by covering the plane \(F_6\) eight times, and branching again occurs only at the two points \(c\) and at the two exceptional points \(a\) of the polygon \(F_6\). At the former points the corresponding Hauptmodul \(\tau\) takes the values 0, \(\infty\), and at the latter, by (11) \Go{en-f-II-61}{p. 61}, the values \(-11\pm 2i\). A little thought shows the following: \emph{At \(\tau=0\) and at \(\tau=\infty\) one sheet of the eight-sheeted surface remains separate, while in each case the other seven join in a cycle; at the two points \(\tau=-11\pm 2i\) the sheets join in pairs, giving four branch points in each case.} These data confirm once more the genus \(p=3\) of \(F_{48}\).

Let us now adjoin to the group \(\Gamma_{48}\) the operation \(W\) belonging to \(n=35\), and in keeping with our earlier notation call the enlarged group \(\Gamma_{(35)}\). The four points \(c\) of the polygon \(F_{48}\) are interchanged in pairs by \(W\): \(c_1\) and \(c_4\) are interchanged, and so are \(c_2\) and \(c_3\). \emph{The polygon \(F_{(35)}\) that results from halving \(F_{48}\) will therefore still have two cusps \(c\)}, a point we will come back to in a moment. The fixed points of \(W\) on \(F_{48}\), that is, the vertices of the polygon \(F_{(35)}\) lying in the interior of the \(\omega\) half-plane, of course again correspond to the classes of forms of determinants \(D=-35\) and \(D=-140\). For this we should note the following reduced forms:
\[\begin{aligned} D&=-35, & &(1, 1, 9), & &(3, \pm 1, 3), \\ D&=-140, & &(1, 0, 35), & &(3, \pm 2, 12), & &(4, \pm 2, 9). \end{aligned}\]
Here we have to count the two forms \((3, \pm 1, 3)\) separately, although they are equivalent and only the first would be reduced in the sense of I, \Go{en-f-I-250}{p. 250}. We must, however, supplement the corresponding discussion on \Go{en-f-II-189}{p. 189} by saying that in those counts the ambiguous classes are as a rule to be counted twice\Fn{In making this count, count an ambiguous class only once if and only if its representing point, transferred to the transformation polygon, lies on a symmetry line of the operation \(A\). In all other cases Smith's curve, transferred to \(F_\psi\), gives \emph{two} intersections with sides of triangles in the division of \(F_\psi\) that belong to that ambiguous class; cf. throughout the detailed discussion on \Go{en-f-II-187}{p. 187} ff.}; in the case at hand each of the two forms \((3, \pm 1, 3)\) is in fact to be counted as reduced. Since \(W\) accordingly has eight fixed points in the polygon \(F_{48}\), we can represent \(F_{48}\) as the doubly covered surface \(F_{(35)}\) with \NFolio{II}{459}eight branch points. Conversely, it follows at once \emph{that the polygon \(F_{(35)}\) belongs to genus \(p=0\), and that the surface \(F_{48}\) is therefore hyperelliptic.} The way is now clear for the function-theoretic treatment of the case \(n=35\).

The particular ease with which we can approach composite orders \(n\) is borne out for \(n=35\) by the fact that here we have no need at all to go back to the general constructions of ch. 3; the transformed values of the discriminant already take us where we want to go. Form the expression
\[\frac{\Delta\left(\sqrt{5}\,\omega_1, \frac{\omega_2}{\sqrt{5}}\right)\cdot\Delta\left(\sqrt{7}\,\omega_1, \frac{\omega_2}{\sqrt{7}}\right)}{\Delta\left(\sqrt{35}\,\omega_1, \frac{\omega_2}{\sqrt{35}}\right)\cdot\Delta(\omega_1, \omega_2)}. \tag{1}\]
It not only belongs to \(\Gamma_{48}\) but also goes into itself under the operation
\[(W)\quad \omega_1'=\frac{i\omega_2}{\sqrt{35}}, \quad \omega_2'=\frac{\omega_1\sqrt{35}}{i},\tag{2}\]
and so gives a modular function belonging to \(\Gamma_{(35)}\). But this function can vanish or become infinite only at the two cusps \(c\) of the polygon. And in fact a simple calculation shows that (1) is proportional to \(r^{-24}\) at \(\omega=i\infty\). \emph{Consequently the 24th root of the expression \((1)\) gives a Hauptmodul of the group \(\Gamma_{(35)}\), with its point of discontinuity at \(\omega=i\infty\) and its zero at the other cusp of the polygon}\Fn{Mr. Kiepert makes extensive use of expressions of the kind in (1) in his papers that we have mentioned several times. For the present case \(n=35\) cf. in particular Math. Ann. vol. 37 p. 395.}.

To work with modular forms that are easy to get at, we may write
\[\left\{\begin{aligned} \mathsf{A}(\omega_1, \omega_2)&=\sqrt[24]{\Delta}(5\omega_1, \omega_2)\cdot\sqrt[24]{\Delta}(7\omega_1, \omega_2), \\ \mathsf{B}(\omega_1, \omega_2)&=\sqrt[24]{\Delta}(35\omega_1, \omega_2)\cdot\sqrt[24]{\Delta}(\omega_1, \omega_2)\end{aligned}\right. \tag{3}\]
and choose the Hauptmodul \(\tau(\omega)\) of the group \(\Gamma_{(35)}\) in the form
\[\tau(\omega)=\frac{\mathsf{A}}{\mathsf{B}}. \tag{4}\]
From (6) \Go{en-f-II-375}{p. 375} we readily compute the following initial terms of the series expansions for \(\mathsf{A}\) and \(\mathsf{B}\):
\[\left\{\begin{aligned} \mathsf{A}&=\frac{2\pi}{\omega_2}r^{\frac{1}{2}}(1-r^5-r^7-r^{10}+r^{12}+\cdots), \\ \mathsf{B}&=\frac{2\pi}{\omega_2}r^{\frac{3}{2}}(1-r-r^2+r^5+r^7-r^{12}+\cdots). \end{aligned}\right. \tag{5}\]
\NFolio{II}{460}Each of these modular forms has valence \emph{two} on \(F_{(35)}\). The form \(\mathsf{A}\) has a zero of order \(\frac{1}{2}\) at the cusp at \(\omega=i\infty\), and one of order \(\frac{3}{2}\) at the other cusp; \(\mathsf{B}\) behaves in just the opposite way. As one readily checks, both forms remain unchanged under the homogeneous operation \(W\).

Let us now complete \(\mathsf{A}\), \(\mathsf{B}\) to a full system of moduli of \(\Gamma_{48}\) in the usual way, using the everywhere finite integrals of \(\Gamma_{48}\). Let \(f(\mathsf{A}, \mathsf{B})\) be the homogeneous combination of degree eight in \(\mathsf{A}\) and \(\mathsf{B}\) that has a double zero at each of the eight fixed points of \(W\) on \(F_{48}\). Then write
\[\mathsf{E}(\omega_1, \omega_2)=\sqrt{f(\mathsf{A}, \mathsf{B})}\tag{6}\]
and show that the two integrals
\[\int \mathsf{A}^2\cdot(\omega_1 d\omega_2-\omega_2 d\omega_1), \quad \int\frac{\mathsf{A}_0 d\mathsf{B}_0-\mathsf{B}_0 d\mathsf{A}_0}{\mathsf{E}_0}\cdot{\mathsf{A}_0}^2\]
must agree up to a factor. In the second integral the notation \(\mathsf{A}_0\), etc., is used in its earlier sense (\Go{en-f-II-450}{p. 450}). We find the following representation for \(\mathsf{E}\):
\[\left(\frac{\omega_2}{2\pi}\right)^4\mathsf{E}=c\cdot\frac{\mathsf{A}_0 d\mathsf{B}_0-\mathsf{B}_0 d\mathsf{A}_0}{d\omega},\]
and in particular compute the following initial terms of the power series expansion of the modular form so obtained:
\[\mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^4 r^2(1-2r-3r^2+10r^5-3r^6+12r^7-5r^8-4r^9+8r^{10}+\cdots). \tag{7}\]
The modular form \(\mathsf{E}\) changes sign under the operation \(W\) and, as measured on the polygon \(F_{(35)}\), has valence 8. Indeed, there are eight zeros on \(F_{(35)}\), each of order \(\frac{1}{2}\), at the eight vertices of this polygon lying in the interior of the \(\omega\) half-plane, and a zero of order 2 at each of the two cusps of \(F_{(35)}\).

To compute the expression \(f(\mathsf{A}, \mathsf{B})\) in full, we now substitute the series expansions (5) and (7) in the usual way. \emph{This gives the following hyperelliptic relation of genus \(p=3\) between \(\mathsf{A}\), \(\mathsf{B}\), and \(\mathsf{E}\):}
\[\begin{aligned} \mathsf{E}^2=\mathsf{A}^8&-4\mathsf{A}^7\mathsf{B}-6\mathsf{A}^6\mathsf{B}^2-4\mathsf{A}^5\mathsf{B}^3-9\mathsf{A}^4\mathsf{B}^4+4\mathsf{A}^3\mathsf{B}^5-6\mathsf{A}^2\mathsf{B}^6 \\ &+4\mathsf{A}\mathsf{B}^7+\mathsf{B}^8. \end{aligned} \tag{8}\]
For nonhomogeneous notation we use, as before,
\[\frac{\mathsf{E}}{\mathsf{B}^4}=\sigma(\omega), \quad \frac{\mathsf{A}}{\mathsf{B}}=\tau(\omega). \tag{9}\]
\NFolio{II}{461}\emph{The full system of modular functions of \(\Gamma_{48}\) given by \(\sigma\) and \(\tau\) then satisfies the following algebraic relation:}
\[\sigma^2=\tau^8-4\tau^7-6\tau^6-4\tau^5-9\tau^4+4\tau^3-6\tau^2+4\tau+1. \tag{10}\]

\SecHead{\SecMark{2-5-6-s5}{§ 5. Expression of the Hauptmoduln of the groups Γ₈ and Γ₆ belonging to n=7 and n=5 in terms of the moduli of Γ₄₈ belonging to n=35}}{§ 5.}{Expression of the Hauptmoduln of the groups \(\Gamma_8\) and \(\Gamma_6\) belonging to \(n=7\) and \(n=5\) in terms of the moduli of \(\Gamma_{48}\) belonging to \(n=35\).}
At the beginning of the preceding section we recast the transformation polygon \(F_{48}\) as two Riemann surfaces, one lying \emph{six-sheeted} and the other \emph{eight-sheeted} over a plane. In both cases we also gave the types and locations of the branch points. We now want to find the algebraic functions that give precisely these two characteristic maps of the polygon \(F_{48}\), and to this end we must derive their rational expressions in \(\sigma\) and \(\tau\).

Considered as functions of \(\omega\), these two quantities are of course the Hauptmoduln of the two subgroups \(\Gamma_8\) and \(\Gamma_6\) underlying the transformations of orders \(n=7\) and \(n=5\), respectively. To avoid confusion with the modulus \(\tau(\omega)\) introduced in (4) of the preceding section, let us call the Hauptmodul of \(\Gamma_8\) by the name \(x(\omega)\) and that of \(\Gamma_6\) by the name \(z(\omega)\), and first read off from \Go{en-f-II-61}{p. 61} the following relations of \(x\) and \(z\) to \(J\):
\[\left\{\begin{aligned} J:J-1:1&=(x^2+13x+49)(x^2+5x+1)^3 \\ &\quad:(x^4+14x^3+63x^2+70x-7)^2:1728x, \\ J:J-1:1&=(z^2+10z+5)^3:(z^2+22z+125)(z^2+4z-1)^2:1728z. \end{aligned}\right. \tag{1}\]
If one likes, one can take the \(x\), \(z\) thus introduced as a full system of moduli of \(\Gamma_{48}\), with the two quantities then satisfying the relation of genus \(p=3\) given by
\[z(x^2+13x+49)(x^2+5x+1)^3-x(z^2+10z+5)^3=0. \tag{2}\]
From this we can state our task outright: we are to find the rational transformation
\[x=R_1(\sigma, \tau), \quad z=R_2(\sigma, \tau)\tag{3}\]
that takes the relation (2) into the hyperelliptic normal form (10) of the preceding section.

We solve the problem just stated, once again, by form-theoretic reasoning, using the representations (5) \Go{en-f-II-64}{p. 64} of \(x\) and \(z\).

\NFolio{II}{462}Let the operation \(W\) take \(x\) and \(z\) into \(x'\) and \(z'\). For \(x\) we have, first,
\[x=7\sqrt[6]{\frac{\Delta\left(\sqrt{7}\,\omega_1, \frac{\omega_2}{\sqrt{7}}\right)}{\Delta(\omega_1, \omega_2)}}, \quad x'=7\sqrt[6]{\frac{\Delta\left(\sqrt{5}\,\omega_1, \frac{\omega_2}{\sqrt{5}}\right)}{\Delta\left(\sqrt{35}\,\omega_1, \frac{\omega_2}{\sqrt{35}}\right)}}. \tag{4}\]
By the formulas of the preceding section, the product of these two expressions leads directly to
\[xx'=49\tau^4(\omega). \tag{5}\]
On the other hand, for the difference of \(x\), \(x'\) compute the expression
\[\begin{gathered} \frac{(x'-x)\mathsf{B}^4}{\mathsf{E}}=\frac{x'-x}{\sigma}= \\ -\frac{\sqrt[6]{\Delta}\left(\sqrt{7}\,\omega_1, \frac{\omega_2}{\sqrt{7}}\right)\cdot\sqrt[6]{\Delta}\left(\sqrt{35}\,\omega_1, \frac{\omega_2}{\sqrt{35}}\right)-\sqrt[6]{\Delta}\left(\sqrt{5}\,\omega_1, \frac{\omega_2}{\sqrt{5}}\right)\cdot\sqrt[6]{\Delta}(\omega_1, \omega_2)}{5\mathsf{E}(\omega_1, \omega_2)},\end{gathered} \tag{6}\]
and now examine the quotient on the right by form-theoretic reasoning on the polygon \(F_{(35)}\). This quotient not only belongs to \(\Gamma_{48}\) but also remains unchanged under \(W\), and so is a rational function of \(\tau(\omega)\). The numerator of the quotient, like the denominator, has valence 8 on \(F_{(35)}\). Two zeros of order 1 lie at the two cusps, and eight further zeros of order \(\frac{1}{2}\) each lie at the eight vertices of \(F_{(35)}\) in the interior of the half-plane. Taking account of the behavior of \(\mathsf{E}\), we are led to set
\[\frac{x'-x}{\sigma}=\frac{a\tau^2+b\tau+c}{\tau},\]
and when we determine \(a\), \(b\), \(c\) in the usual way, our reasoning is confirmed. We find
\[x'-x=\frac{\sigma(\tau^2-3\tau-1)}{\tau}. \tag{7}\]
If we now combine (5) and (7) to calculate \(x\) and \(x'\), the square root that appears must be expressible rationally in \(\sigma\) and \(\tau\). This is indeed so, and an elementary intermediate calculation gives us the following \emph{rational expressions for \(x\) and \(x'\) in terms of \(\sigma\) and \(\tau\):}
\[x, x'=\frac{\tau^6-5\tau^5+5\tau^3-5\tau-1\mp\sigma(\tau^2-3\tau-1)}{2\tau}. \tag{8}\]

We treat the Hauptmodul \(z\) by an entirely analogous method. Let us start here from the representations \NFolio{II}{463}\[z=5\sqrt{5}\sqrt[4]{\frac{\Delta\left(\sqrt{5}\,\omega_1, \frac{\omega_2}{\sqrt{5}}\right)}{\Delta(\omega_1, \omega_2)}}, \quad z'=5\sqrt{5}\sqrt[4]{\frac{\Delta\left(\sqrt{7}\,\omega_1, \frac{\omega_2}{\sqrt{7}}\right)}{\Delta\left(\sqrt{35}\,\omega_1, \frac{\omega_2}{\sqrt{35}}\right)}}. \tag{9}\]
On the one hand, the formula
\[z'z=125\tau^6\tag{10}\]
follows immediately; on the other, a little form-theoretic reasoning leads us to set
\[\frac{z'-z}{\sigma}=\frac{\mathsf{A}^5+a\mathsf{A}^4\mathsf{B}+b\mathsf{A}^3\mathsf{B}^2+c\mathsf{A}^2\mathsf{B}^3+d\mathsf{A}\mathsf{B}^4+e\mathsf{B}^5}{\mathsf{A}^2\mathsf{B}^3}.\]
The numerical coefficients on the right of the last equation are worked out in the familiar way and lead \emph{to the following representations for \(z\) and \(z'\):}
\[z, z'=\frac{(\tau^8-7\tau^7+7\tau^6+14\tau^5+14\tau^3-7\tau^2-7\tau-1)\mp\sigma(\tau^4-5\tau^3+2\tau^2+5\tau+1)}{2\tau}. \tag{11}\]

Thus (8) and (11) do indeed give the rational transformation that takes the hyperelliptic relation (2) into the normal form \(f(\sigma, \tau)=0\). On the other hand, we can now form \emph{the rational expression for \(J\) (and \(J'\)) in terms of the system of moduli \(\sigma\), \(\tau\)} in two ways: either by substituting the expression (8) for \(x\) in the first equation (1), or by substituting the expression (11) for \(z\) in the second equation (1). The two resulting representations of \(J\) can then be converted into one another by the relation between \(\sigma\) and \(\tau\). We will not, however, carry out this calculation here.

\SecHead{\SecMark{2-5-6-s6}{§ 6. The transformation polygon F₄₈ belonging to n=47 and its modular forms of dimensions -1 and -2}}{§ 6.}{The transformation polygon \(F_{48}\) belonging to \(n=47\) and its modular forms of dimensions \(-1\) and \(-2\).}
Beyond \(n=35\) we consider only prime orders \(n\), and among them only those of the form \(n=4h+3\), because the analytic constructions of chapter 3 give us more resources in these cases than for \(n=4h+1\). The next case to discuss would thus be \(n=43\), whose Riemann surface \(F_{44}\) belongs to genus \(p=3\). But the number of classes of forms for \(D=-43\) and \(D=-172\) is four, and for that very reason the Riemann surface \(F_{(43)}\), which comes from halving the polygon \(F_{44}\) in the familiar way, must belong to genus \(p=1\). So the surface of genus \(p=3\) is no longer hyperelliptic. This brings a twofold \NFolio{II}{464}complication: first, the modular functions of a surface of genus \(p=1\) are of course less accessible to direct function-theoretic study than those of a surface of genus \(p=0\); second, since there is only \emph{one} class of forms for \(D=-43\), the construction (2) \Go{en-f-II-355}{p. 355} gives us only one modular form \(\mathsf{A}_0\) of dimension \(-1\). We could, to be sure, also specialize the other constructions of ch. 3 to \(n=43\) and bring in, in particular, the two forms
\[\sqrt[6]{\Delta}\left(\sqrt{43}\,\omega_1, \frac{\omega_2}{\sqrt{43}}\right)\pm\sqrt[6]{\Delta}(\omega_1, \omega_2).\]
But it seems that even then we cannot avoid some involved form-theoretic considerations if we want to get \emph{all three} functions \(\varphi\) of the surface \(F_{44}\) of genus \(p=3\). In view of this we go straight to the case \(n=47\), which can be treated along entirely analogous lines to \(n=31\).

The surface \(F_{48}\) belonging to \(n=47\) has the branching characteristic of all primes \(n\) of the form \(n=12h-1\): \emph{At \(J=\infty\) one sheet remains separate and the remaining \(47\) join in a cycle; at \(J=0\) the \(48\) sheets join in threes at \(16\) branch points, and at \(J=1\) they join in pairs at \(24\) branch points. The surface \(F_{48}\) accordingly has genus \(p=4\).}

We also have the following results. The reduced forms of determinants \(D=-47\) and \(D=-188\) are
\[\left\{\begin{array}{llll} D=-47, & (1, 1, 12), & (2, \pm 1, 6), & (3, \pm 1, 4), \\ D=-4\cdot 47, & (1, 0, 47), & (3, \pm 2, 16), & (7, \pm 6, 8). \end{array}\right. \tag{1}\]
The transformation \(W\) of the surface \(F_{48}\) into itself accordingly has ten fixed points on it\Fn{As one readily checks, each of the ambiguous classes in (1) is to be counted only once here.}, and so we have once again the immediate consequence: \emph{The group \(\Gamma_{(47)}\), which results from adjoining \(W\) to \(\Gamma_{48}\), belongs to genus \(p=0\), so that \(F_{48}\) is a hyperelliptic surface.} We will see this result confirmed at once by function-theoretic means.

Since one of the five classes of forms of determinant \(D=-47\) is ambiguous, the general construction (2) \Go{en-f-II-355}{p. 355} gives us, in the present case \(n=47\), a total of \emph{three} modular forms of dimension \(-1\), which, as usual, we denote by \(\mathsf{B}\), \(\mathsf{B}'\), \(\mathsf{B}''\). The simplest way to give the analytic law of formation is as follows: \NFolio{II}{465}\[\left\{\begin{aligned} \mathsf{B}(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+47y^2}{4}}, \quad x\equiv y\Mod{2}, \\ \mathsf{B}'(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+47y^2}{8}}, \quad x\equiv y\Mod{4}, \\ \mathsf{B}''(\omega_1, \omega_2)&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+47y^2}{12}}, \quad x\equiv y\Mod{6}. \end{aligned}\right. \tag{2}\]
But for calculations it is more convenient to use the following three combinations in place of these three forms:
\[\mathsf{B}_0=\frac{\mathsf{B}+\mathsf{B}''}{2}, \quad \mathsf{B}_1=\frac{\mathsf{B}-\mathsf{B}''}{2}, \quad \mathsf{B}_2=\frac{\mathsf{B}'-\mathsf{B}''}{2}. \tag{3}\]
The initial terms of the power series expansions of the modular forms thus introduced are
\[\left\{\begin{aligned} \mathsf{B}_0&=\frac{2\pi}{\omega_2}(1+r+r^3+2r^4+r^6+r^8+r^9+3r^{12}+3r^{14}+\cdots), \\ \mathsf{B}_1&=\frac{2\pi}{\omega_2}(r-r^3-r^6-r^8+r^9+r^{12}+r^{14}+\cdots), \\ \mathsf{B}_2&=\frac{2\pi}{\omega_2}(r^2-r^3-r^4+r^7+r^9-r^{14}+\cdots). \end{aligned}\right. \tag{4}\]

A modular form of dimension \(-1\) has valence 4 on \(F_{48}\). The three forms \(\mathsf{B}\) are clearly linearly independent and, as we can easily check in detail from (4), they have no zeros in common on \(F_{48}\). The combination
\[\varkappa\mathsf{B}_0+\lambda\mathsf{B}_1+\mu\mathsf{B}_2\tag{5}\]
will therefore specify a doubly infinite family of sets of four moving zeros each on \(F_{48}\). The general principles set out in I, \Go{en-f-I-559}{p. 559} ff. give us at once: \emph{If we take the \(\mathsf{B}\) as homogeneous coordinates of the plane, the polygon \(F_{48}\) appears in that plane in single-valued correspondence with a curve of order four.} But a proper plane curve of order four can have genus at most \(p=3\), and that only if it has no singular points. Our \(C_4\) of the \(\mathsf{B}\), however, has genus \(p=4\); \emph{it must therefore be a doubly covered \(C_2\), and as such it will have to have ten branch points to belong to genus \(p=4\).} So the hyperelliptic character of the surface \(F_{48}\) is plain once more.

We can also prove quite directly that a quadratic relation holds identically between the three moduli \(\mathsf{B}\). For of the six quadratic combinations of the \(\mathsf{B}\), the five \NFolio{II}{466}\[\mathsf{B}_0\mathsf{B}_1, \quad \mathsf{B}_0\mathsf{B}_2, \quad {\mathsf{B}_1}^2, \quad \mathsf{B}_1\mathsf{B}_2, \quad {\mathsf{B}_2}^2\tag{6}\]
vanish at the cusps of the polygon. Thus if we multiply these by the differential \((\omega_1 d\omega_2-\omega_2 d\omega_1)\) and integrate, they give five everywhere finite integrals of the surface \(F_{48}\). But this surface has genus \(p=4\), so a linear identity holds between the quantities (6). To find its form, we add the five combinations (6), each with an undetermined coefficient, and expand the resulting expression in ascending powers of \(r\). Those undetermined coefficients can then be chosen in only one way to make all the coefficients of this power series in \(r\) identically zero. \emph{The calculation just outlined gives the following form for the quadratic relation between the three moduli \(\mathsf{B}\):}
\[{\mathsf{B}_1}^2-\mathsf{B}_0\mathsf{B}_2=0. \tag{7}\]
We will interpret it geometrically as a conic in single-valued correspondence with the polygon \(F_{(47)}\) of the group \(\Gamma_{(47)}\). The form of the relation (7) will now guide us in forming a full system of moduli of the group \(\Gamma_{48}\).

\SecHead{\SecMark{2-5-6-s7}{§ 7. The full system of moduli of Γ₄₈ and the corresponding hyperelliptic relation of degree ten}}{§ 7.}{The full system of moduli of \(\Gamma_{48}\) and the corresponding hyperelliptic relation of degree ten.}
Since the Riemann surface \(F_{48}\) is hyperelliptic, there are \emph{bivalent} functions on it, and we choose in particular the following one to work with:
\[\tau(\omega)=\frac{\mathsf{B}_2}{\mathsf{B}_1}=\frac{\mathsf{B}_1}{\mathsf{B}_0},\tag{1}\]
whose expression in terms of the \(\mathsf{B}\) follows from the relation (7) just found between the three \(\mathsf{B}\).

Next, as for \(n=31\), form, say from \(\mathsf{B}_1\) and \(\mathsf{B}_2\), the expression \(f(\mathsf{B}_1, \mathsf{B}_2)\) of degree ten that, besides having a zero of order ten at each cusp of the polygon \(F_{48}\), vanishes to order two at each of the ten fixed points of the operation \(W\). Starting from this expression \(f(\mathsf{B}_1, \mathsf{B}_2)\), we define the integral modular form of dimension \(-5\) by
\[\mathsf{E}(\omega_1, \omega_2)=\sqrt{f(\mathsf{B}_1, \mathsf{B}_2)}\tag{2}\]
and again give a second representation of \(\mathsf{E}\) using the integrals of the first kind. If we write for short
\[\beta_i=\frac{\omega_2}{2\pi}\mathsf{B}_i, \tag{3}\]
\NFolio{II}{467}then, in view of the reasoning in the preceding section, we get by transcendental means the following integrals of the first kind:
\[\int\beta_0\beta_1 d\omega, \quad \int\beta_0\beta_2 d\omega, \quad \int\beta_1\beta_2 d\omega, \quad \int{\beta_2}^2 d\omega, \tag{4}\]
while algebraic reasoning gives us the following expressions for these integrals of \(\Gamma_{48}\):
\[\int\frac{\beta_1 d\beta_2-\beta_2 d\beta_1}{\sqrt{f(\beta_1, \beta_2)}}\cdot{\beta_1}^{\nu}{\beta_2}^{3-\nu}, \quad \nu=0, 1, 2, 3. \tag{5}\]
We need not investigate in general the linear dependence of the quantities (4) on the four quantities (5). It is enough to establish that the two integrals
\[\int{\beta_2}^2 d\omega, \quad \int\frac{\beta_1 d\beta_2-\beta_2 d\beta_1}{\sqrt{f(\beta_1, \beta_2)}}\cdot{\beta_2}^3,\]
with the same lower limit, agree up to a constant factor. This gives the direct definition of the modular form \(\mathsf{E}\):
\[\left(\frac{\omega_2}{2\pi}\right)^5\mathsf{E}(\omega_1, \omega_2)=r\beta_2\cdot\frac{\beta_1 d\beta_2-\beta_2 d\beta_1}{dr}. \tag{6}\]
From it we find the following initial terms of the power series expansion of the modular form \(\mathsf{E}\):
\[\begin{aligned} \mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^5 r^5(1&-3r-r^2+4r^3+3r^4+10r^5-16r^6-19r^8-r^9 \\ &+30r^{10}-12r^{11}+\cdots). \end{aligned} \tag{7}\]

As a \emph{full system of modular forms} of \(\Gamma_{48}\) we propose \(\mathsf{E}\), \(\mathsf{B}_1\), \(\mathsf{B}_2\). This has the advantage that the only common zeros of these three forms lie at the cusps of the polygon. From the series expansions we have found in the meantime we can now work out the full expression for \(f(\mathsf{B}_1, \mathsf{B}_2)\), and in this way we find the following \emph{algebraic relation between the moduli \(\mathsf{E}\), \(\mathsf{B}_1\), \(\mathsf{B}_2\):}
\[\begin{aligned} \mathsf{E}^2={\mathsf{B}_1}^{10}&-6{\mathsf{B}_1}^9\mathsf{B}_2+11{\mathsf{B}_1}^8{\mathsf{B}_2}^2-24{\mathsf{B}_1}^7{\mathsf{B}_2}^3+19{\mathsf{B}_1}^6{\mathsf{B}_2}^4-16{\mathsf{B}_1}^5{\mathsf{B}_2}^5 \\ &-13{\mathsf{B}_1}^4{\mathsf{B}_2}^6+30{\mathsf{B}_1}^3{\mathsf{B}_2}^7-38{\mathsf{B}_1}^2{\mathsf{B}_2}^8+28\mathsf{B}_1{\mathsf{B}_2}^9-11{\mathsf{B}_2}^{10}. \end{aligned} \tag{8}\]

To pass to nonhomogeneous notation, we supplement the bivalent function \(\tau\) already introduced in (1) by making the definitions
\[\sigma(\omega)=\frac{\mathsf{E}}{{\mathsf{B}_1}^5}, \quad \tau(\omega)=\frac{\mathsf{B}_2}{\mathsf{B}_1},\tag{9}\]
thus forming a \emph{full system of modular functions of \(\Gamma_{48}\)}. The hyperelliptic relation between \(\sigma\) and \(\tau\) then takes the form: \NFolio{II}{468}\[\begin{aligned} \sigma^2=1&-6\tau+11\tau^2-24\tau^3+19\tau^4-16\tau^5-13\tau^6+30\tau^7-38\tau^8 \\ &+28\tau^9-11\tau^{10}. \end{aligned} \tag{10}\]

The results we have found apply to the integral quadratic forms of determinants \(D=\pm 47\) and \(-4\cdot 47\) in much the same way here as for \(n=31\).

Let us take \(D=+47\) first. The symmetry lines of the symmetric transformation of the surface \(F_{48}\) into itself given by
\[\sigma'=-\overline{\sigma}, \quad \tau'=\overline{\tau}\tag{11}\]
yield Smith's curve belonging to \(n=47\). Its course is easiest to follow if we arrange \(F_{48}\) as a two-sheeted surface over the \(\tau\)-plane. Then by (1) \Go{en-2-5-6-s6}{§ 6} only those \emph{two} branch points will lie on the real \(\tau\)-axis that belong to the two ambiguous classes of forms named there. So (11) gives us at once: on the “\(F_{48}\) closed up in space,” the points with real values of \(\tau\) fill out two closed curves crossing one another at two points. On one of them the corresponding values of \(\sigma\) are real, and this is the symmetry line of the transformation of \(F_{48}\) into itself defined by \(\omega'=-\overline{\omega}\); on the other of the two curves \(\sigma\) is purely imaginary, and this gives Smith's curve for determinant \(D=47\). Since \(F_{48}\) has no exceptional points with \(J=1\), it follows above all \emph{that there is only \Sp{one} class of forms of positive determinant \(D=47\) that is not its own inverse.} A calculation by the rules of I, \Go{en-f-I-250}{p. 250} confirms this at once: we find 23 reduced forms that make up a single cycle of forms. Principal reduced forms occur at only two places in this cycle, and for that very reason Smith's curve, when drawn in the original polygon \(F_{48}\), will be made up of \emph{three} circular arcs. We find the following equations for them:
\[\begin{gathered} 47(x^2+y^2)-1=0, \\ 23\cdot 47(x^2+y^2)\pm 2\cdot 47x+2=0. \text{ ---}\end{gathered}\]

On the other hand, the right side of (10) has an interesting relation to the forms of \emph{negative} determinants \(D=-47\) and \(-4\cdot 47\). For if we set \(\sigma\) equal to zero in (10), the associated ten values of \(\tau\) are the singular moduli \(\tau\) of the two sets of five classes of forms of determinants \(D=-47\), \(D=-4\cdot 47\). Thus the polynomial of degree ten on the right of (10) will split, in correspondence with these two determinants, into two polynomials of degree five, which also have \emph{integral} \NFolio{II}{469}coefficients. The two expressions of degree five are readily found, since the right side of (10) takes only prime values for \(\tau=0\), \(\pm 1\), \(\infty\). Taking account of how the values of \(\tau\) are distributed, we thus find the following \emph{equations for the singular moduli \(\tau\) for \(D=-47\) and \(D=-4\cdot 47\):}
\[\left\{\begin{array}{ll} D=-47, & \tau^5-2\tau^4+\tau^3+\tau^2-\tau+1=0, \\ D=-4\cdot 47, & 11\tau^5-6\tau^4+15\tau^3-5\tau^2+5\tau-1=0. \end{array}\right. \tag{12}\]

The factorization just carried out for the expression of degree 10 that we have so often mentioned is also important in developing the function-theoretic treatment of the transformation of order 47. Here, much as for \(n=31\), we will use (12) to define the two modular forms
\[\left\{\begin{aligned} \mathsf{Z}&=\sqrt{{\mathsf{B}_1}^5{\mathsf{B}_2}^{-1}-{\mathsf{B}_1}^4+{\mathsf{B}_1}^3\mathsf{B}_2+{\mathsf{B}_1}^2{\mathsf{B}_2}^2-2\mathsf{B}_1{\mathsf{B}_2}^3+{\mathsf{B}_2}^4}, \\ \mathsf{H}&=\sqrt{{\mathsf{B}_1}^5{\mathsf{B}_2}^{-1}-5{\mathsf{B}_1}^4+5{\mathsf{B}_1}^3\mathsf{B}_2-15{\mathsf{B}_1}^2{\mathsf{B}_2}^2+6\mathsf{B}_1{\mathsf{B}_2}^3-11{\mathsf{B}_2}^4}, \end{aligned}\right. \tag{13}\]
which by their zeros are assigned in a characteristic way to the two determinants \(D=-47\) and \(D=-4\cdot 47\). A short calculation gives us the following initial terms of the power series expansions of these forms:
\[\left\{\begin{aligned} \mathsf{Z}&=\left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{3}{2}}(1-r^2+r^3-2r^4-r^7-2r^8+2r^9+2r^{10}+\cdots), \\ \mathsf{H}&=\left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{3}{2}}(1-2r-r^2-3r^3+4r^4+4r^5+2r^6+3r^7-8r^8 \\ &\qquad -6r^9-14r^{10}+\cdots). \end{aligned}\right. \tag{14}\]

The two modular forms just introduced are useful when we want to express the discriminant \(\Delta\) in terms of the moduli of \(\Gamma_{48}\). We naturally start again with the two expressions \((\sqrt{\Delta}\pm\sqrt{\Delta'})\), which are to be examined by form-theoretic reasoning on the polygon \(F_{(47)}\). We find that the two expressions
\[{\mathsf{B}_2}^5(\sqrt{\Delta}+\sqrt{\Delta'}), \quad {\mathsf{B}_2}^5(\sqrt{\Delta}-\sqrt{\Delta'})\]
must be expressible as products of \(\mathsf{Z}\) and \(\mathsf{H}\), respectively, with integral homogeneous combinations of degree 9 in the \(\mathsf{B}_1\), \(\mathsf{B}_2\). We have worked out the formulas in question at least in part and find:
\[\left\{\begin{aligned} {\mathsf{B}_2}^5\cdot(\sqrt{\Delta}+\sqrt{\Delta'})&=\mathsf{Z}\cdot({\mathsf{B}_1}^9-17{\mathsf{B}_1}^8\mathsf{B}_2+2^4\cdot 7{\mathsf{B}_1}^7{\mathsf{B}_2}^2-5\cdot 71{\mathsf{B}_1}^6{\mathsf{B}_2}^3 \\ &\qquad +2\cdot 3\cdot 7\cdot 13{\mathsf{B}_1}^5{\mathsf{B}_2}^4+\cdots), \\ {\mathsf{B}_2}^5\cdot(\sqrt{\Delta}-\sqrt{\Delta'})&=\mathsf{H}\cdot({\mathsf{B}_1}^9-3\cdot 5{\mathsf{B}_1}^8\mathsf{B}_2+2^2\cdot 3\cdot 7{\mathsf{B}_1}^7{\mathsf{B}_2}^2 \\ &\qquad -3^2\cdot 23{\mathsf{B}_1}^6{\mathsf{B}_2}^3+2^2\cdot 43{\mathsf{B}_1}^5{\mathsf{B}_2}^4+\cdots). \end{aligned}\right. \tag{15}\]
\NFolio{II}{470}There is of course no difficulty in carrying these calculations further. In fact the initial terms given in the foregoing power series expansions of \(\mathsf{B}\), \(\mathsf{Z}\), \(\mathsf{H}\) are already enough for this.

To express \(g_2\) we need only the two forms \(\mathsf{B}_1\), \(\mathsf{B}_2\) and \(\mathsf{E}\). Here we find the following form and initial terms of the corresponding formulas:
\[\left\{\begin{aligned} 6{\mathsf{B}_2}^4(g_2'+g_2)&=5(13\cdot 17{\mathsf{B}_1}^8-2^2\cdot 5\cdot 43{\mathsf{B}_1}^7\mathsf{B}_2+2\cdot 3\cdot 5\cdot 7^2{\mathsf{B}_1}^6{\mathsf{B}_2}^2 \\ &\qquad -2^2\cdot 3\cdot 193{\mathsf{B}_1}^5{\mathsf{B}_2}^3+\cdots), \\ 3{\mathsf{B}_2}^4(g_2'-g_2)&=4\mathsf{E}(2\cdot 3\cdot 23{\mathsf{B}_1}^3-3^2\cdot 17{\mathsf{B}_1}^2\mathsf{B}_2+3\cdot 47\mathsf{B}_1{\mathsf{B}_2}^2 \\ &\qquad -2^4\cdot 3{\mathsf{B}_2}^3). \end{aligned}\right. \tag{16}\]
The first of these two formulas can be completed without any particular difficulty, after which the rational expression for \(J\) in \(\sigma\) and \(\tau\) can be written down directly from formulas (15) and (16).~---

\SecHead{\SecMark{2-5-6-s8}{§ 8. Foundations for the transformation of order n=71}}{§ 8.}{Foundations for the transformation of order \(n=71\).}
Judging by what we have found so far, the investigation is particularly accessible for those orders \(n\) for which the number of classes of quadratic forms of the \emph{negative} determinants \(D=-n\) and \(D=-4n\) is as \emph{large} as possible, and that for the \emph{positive} determinant \(D=n\) is as \emph{small} as possible. Among prime orders \(n=4h+3\), this happens in a particularly striking way once more at \(n=71\), so that we can again treat this case in just the same way as \(n=47\), \(n=31\), etc., above. The branching of the corresponding Riemann surface \(F_{72}\) is of course the familiar one. In particular, there are no exceptional points with \(J=0\) or \(J=1\); the genus of the surface in question works out to \(p=6\).

We have arranged the reduced primitive forms of the two determinants \(-71\) and \(-4\cdot 71\) in the following table:
\[\left\{\begin{array}{lllll} D=-71, & (1, 1, 18), & (2, \pm 1, 9), & (3, \pm 1, 6), & (4, \pm 3, 5), \\ D=-4\cdot 71, & (1, 0, 71), & (3, \pm 2, 24), & (8, \pm 2, 9), & (5, \pm 4, 15). \end{array}\right. \tag{1}\]
The transformation \(W\) of the surface \(F_{72}\) into itself belonging to \(n=71\) therefore has \emph{fourteen}\Fn{The two ambiguous classes in (1) are each again to be counted only once, since their representing points in the polygon \(F_{72}\) lie on the symmetry line of the operation \(A\).} fixed points on it. By the usual reasoning we conclude \emph{that the surface \(F_{(71)}\), which results from the familiar \NFolio{II}{471}halving of \(F_{72}\), belongs to genus \(p=0\); the surface \(F_{72}\) is therefore again hyperelliptic.}

We arrive at the very same result by analytic means. Since only one of the forms (1) of determinant \(D=-71\) is ambiguous, the construction (2) \Go{en-f-II-355}{p. 355} supplies four distinct modular forms of dimension \(-1\), which we denote by \(\mathsf{B}\), following our practice so far. The simplest analytic law of formation for these modular forms is given by
\[\left\{\begin{aligned} \mathsf{B}&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+71y^2}{4}}, \quad x\equiv y\Mod{2}, \\ \mathsf{B}'&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+71y^2}{8}}, \quad x\equiv y\Mod{4}, \\ \mathsf{B}''&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+71y^2}{12}}, \quad x\equiv y\Mod{6}, \\ \mathsf{B}'''&=\frac{2\pi}{\omega_2}\sum r^{\frac{x^2+71y^2}{16}}, \quad x\equiv 3y\Mod{8}. \end{aligned}\right. \tag{2}\]
But for calculations the following combinations of the modular forms (2) are more convenient still:
\[\mathsf{B}_1=\mathsf{B}, \quad \mathsf{B}_2=\frac{\mathsf{B}-\mathsf{B}'}{2}, \quad \mathsf{B}_3=\frac{\mathsf{B}'-\mathsf{B}''}{2}, \quad \mathsf{B}_4=\frac{\mathsf{B}''-\mathsf{B}'''}{2}.\]
The initial terms for the modular forms thus defined are
\[\left\{\begin{aligned} \mathsf{B}_1&=\frac{2\pi}{\omega_2}(1+2r+2r^4+2r^9+2r^{16}+\cdots), \\ \mathsf{B}_2&=\frac{2\pi}{\omega_2}(r-r^2+r^4-r^8-r^{10}-r^{12}-r^{15}+\cdots), \\ \mathsf{B}_3&=\frac{2\pi}{\omega_2}(r^2-r^3-r^6+r^9+r^{15}-r^{16}+r^{18}+\cdots), \\ \mathsf{B}_4&=\frac{2\pi}{\omega_2}(r^3-r^4-r^5+r^8+r^{10}-r^{15}-r^{18}+\cdots), \end{aligned}\right. \tag{3}\]
and the advantage of using these forms is that some initial terms of the expansion drop out of the second, third, and fourth forms.

Each individual form \(\mathsf{B}\) is \emph{six-valent} on \(F_{72}\). So if we take the \(\mathsf{B}\) as homogeneous coordinates of ordinary space, the surface \(F_{72}\) appears in single-valued correspondence with a curve of order six \(C_6\) in that space. \emph{But this \(C_6\) is necessarily a doubly covered space curve of order three \(C_3\), which, taken on its own, is then in single-valued correspondence with the polygon \(F_{(71)}\).} To see this, notice that the nine quadratic combinations
\[\mathsf{B}_1\mathsf{B}_2, \mathsf{B}_1\mathsf{B}_3, \mathsf{B}_1\mathsf{B}_4, {\mathsf{B}_2}^2, {\mathsf{B}_3}^2, {\mathsf{B}_4}^2, \mathsf{B}_2\mathsf{B}_3, \mathsf{B}_2\mathsf{B}_4, \mathsf{B}_3\mathsf{B}_4\tag{4}\]
\NFolio{II}{472}vanish not only at \(\omega=i\infty\) but also at the other cusp of the polygon, at \(\omega=0\). The latter fact is easy to infer from what we already know of the behavior of the forms \(\mathsf{B}\) under the modular substitution \(T\). Thus if we multiply the combinations (4) by \({\omega_2}^2 d\omega\) and integrate, they give nine everywhere finite integrals of the surface \(F_{72}\) of genus \(p=6\). So three linear relations hold identically between the nine quadratic combinations in question. \emph{These identities, quadratic in the \(\mathsf{B}\), have the form:}
\[\left\{\begin{gathered} {\mathsf{B}_3}^2-{\mathsf{B}_4}^2-\mathsf{B}_2\mathsf{B}_4=0, \\ {\mathsf{B}_2}^2-\mathsf{B}_1\mathsf{B}_3+2{\mathsf{B}_4}^2+3\mathsf{B}_2\mathsf{B}_3+3\mathsf{B}_2\mathsf{B}_4+\mathsf{B}_3\mathsf{B}_4=0, \\ {\mathsf{B}_4}^2-\mathsf{B}_1\mathsf{B}_4+\mathsf{B}_2\mathsf{B}_3+3\mathsf{B}_2\mathsf{B}_4+2\mathsf{B}_3\mathsf{B}_4=0, \end{gathered}\right. \tag{5}\]
\emph{three equations that are plainly linearly independent.} If we now interpret the relations (5) geometrically, they represent three linearly independent surfaces of the second order \emph{whose common component is indeed a space curve of order three.} Here, then, we have directly found the \(C_3\) that, when covered twice with 14 branch points, gives the curve of order six \(C_6\) described above.

As for proving the relations (5), expand their left sides in ascending powers of \(r\) using (3). We will find that at any rate all terms in which the exponent of \(r\) is less than 12 drop out. So if any of the quadratic combinations (5) were not identically zero, it would be a modular form of dimension \(-2\) of \(\Gamma_{72}\) whose twelve zeros on \(F_{72}\) all come together at the cusp at \(\omega=i\infty\). But this form also vanishes at the cusp at \(\omega=0\), and so the number of zeros, which would be \(\geqq 13\), would not agree with the valence of our modular form.

One consequence of what we have just found is that the modular forms \(\mathsf{B}\) are each reproduced up to a factor by the substitution \(W\). That this factor has the simplest possible value, 1, for all four \(\mathsf{B}\) follows in the way we worked out in the earlier examples. We can now also give the \emph{bivalent functions} of the hyperelliptic surface \(F_{72}\) at once. Indeed, of the six zeros of \(\varkappa\mathsf{B}_3+\lambda\mathsf{B}_4\), two are fixed at each cusp of the polygon, so that only two remain free to move: \emph{the quotients of linearly independent combinations \(\varkappa\mathsf{B}_3+\lambda\mathsf{B}_4\) therefore give the bivalent functions of \(\Gamma_{72}\).}

\NFolio{II}{473}Finally, as before, we complete the forms \(\mathsf{B}_3\), \(\mathsf{B}_4\) to a full system of moduli of \(\Gamma_{72}\) by adding a form \(\mathsf{E}\). This integral modular form \(\mathsf{E}\) must have dimension \(-7\), and of its 42 zeros on \(F_{72}\), 14 are to lie at each of the cusps, while the remaining 14 must coincide with the 14 branch points of the doubly covered surface \(F_{(71)}\). Writing \(\beta_i=\frac{\omega_2}{2\pi}\mathsf{B}_i\) for short, we use the everywhere finite integrals of \(F_{72}\) in the usual way to find the following representation for \(\mathsf{E}\):
\[\left(\frac{\omega_2}{2\pi}\right)^7\mathsf{E}=r{\beta_4}^3\cdot\frac{\beta_3 d\beta_4-\beta_4 d\beta_3}{dr}. \tag{6}\]
\emph{From this we calculate the following initial terms of the series expansion for the integral modular form \(\mathsf{E}\):}
\[\begin{aligned} \mathsf{E}=\left(\frac{2\pi}{\omega_2}\right)^7 r^{14}(1&-5r+4r^2+13r^3-13r^4-15r^5-15r^6+49r^7 \\ &+26r^8-36r^9-8r^{10}-60r^{11}+32r^{12}+46r^{13} \\ &+46r^{14}-152r^{15}+\cdots). \end{aligned} \tag{7}\]

We now have everything we need to work out explicitly the expression of degree 14 in \(\mathsf{B}_3\), \(\mathsf{B}_4\) that is identical to \(\mathsf{E}^2\). If, for convenience of notation, we put \(\mathsf{B}_3=\mathsf{A}\), \(\mathsf{B}_4=\mathsf{B}\), \emph{the algebraic relation between \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{E}\) is as follows:}
\[\begin{aligned} \mathsf{E}^2=\mathsf{A}^{14}&+4\mathsf{A}^{13}\mathsf{B}-2\mathsf{A}^{12}\mathsf{B}^2-38\mathsf{A}^{11}\mathsf{B}^3-77\mathsf{A}^{10}\mathsf{B}^4-26\mathsf{A}^9\mathsf{B}^5+111\mathsf{A}^8\mathsf{B}^6 \\ &+148\mathsf{A}^7\mathsf{B}^7+\mathsf{A}^6\mathsf{B}^8-122\mathsf{A}^5\mathsf{B}^9-70\mathsf{A}^4\mathsf{B}^{10}+30\mathsf{A}^3\mathsf{B}^{11}+40\mathsf{A}^2\mathsf{B}^{12} \\ &+4\mathsf{A}\mathsf{B}^{13}-11\mathsf{B}^{14}. \end{aligned} \tag{8}\]

If we wish, finally, to use nonhomogeneous notation, we propose
\[\sigma(\omega)=\frac{\mathsf{E}}{\mathsf{B}^7}, \quad \tau(\omega)=\frac{\mathsf{A}}{\mathsf{B}}\tag{9}\]
as a \emph{full system of modular functions of \(\Gamma_{72}\)}. By (8), these two functions are then linked by the \emph{hyperelliptic relation of degree 14:}
\[\begin{aligned} \sigma^2=\tau^{14}&+4\tau^{13}-2\tau^{12}-38\tau^{11}-77\tau^{10}-26\tau^9+111\tau^8+148\tau^7 \\ &+\tau^6-122\tau^5-70\tau^4+30\tau^3+40\tau^2+4\tau-11. \end{aligned} \tag{10}\]

We will not go on here to discuss the relation of \(g_2\), \(g_3\), \(\Delta\), and \(J\) to the functions of \(\Gamma_{72}\) that we have investigated.

\ShortRule
In the preceding chapters, thanks to the analytic means that come from the theory of doubly periodic \NFolio{II}{474}functions, we have been able to extend our treatment of the fundamental function-theoretic problem well beyond the limits we kept to in vol. I. It would not be difficult to make further use of these analytic constructions for our function-theoretic problems about moduli, but we would only be going over the same lines of thought that we have already come to know at length. For this reason we bring the present discussion to a close and turn now to new and important investigations.

\clearpage
\Drop{\Here-2-6-0}{2}{VI. Theory of modular correspondences and the class number relations that arise from them}
\UnitStart{2-6-1}{3}{VI, 1. Further work on Riemann’s theory of algebraic functions}{4}
\NFolio{II}{475}\PartHead{Part VI.}{Theory of modular correspondences and the class number relations that arise from them.}
\ChapNo{Chapter 1.}\ChapTitle{Further work on Riemann’s theory of algebraic functions.}
The task that still remains for us is already laid out at the end of the fourth part (\Go{en-f-II-235}{p. 235}): We are to develop the \emph{general theory of modular correspondences}, of which the theory of modular \emph{equations} treated above formed the first part. Just as we then put those equations to extensive use for \emph{arithmetic} purposes in chapters 5 and 6 of the fourth part, so now modular correspondences in full generality are to be a source of \emph{new class number relations of more general levels}, following on from the relations of levels one and five in part 4.

But here again we cannot go straight to our new subject; we must first give a series of preparatory chapters. Above all, it is Riemann’s theory of algebraic functions, for which we only laid the foundations in the first two chapters of the third part (I, \Go{en-f-I-493}{p. 493} ff.), that we must now take further in a general treatment. For one thing, we will add a few points to our discussion of the integrals on a Riemann surface, particularly those of the third kind. Above all, though, \emph{form-theoretic} methods, whose usefulness in the narrower domain of congruence moduli has just been made clear by numerous examples, are now to serve as the general basis for studying the functions on a Riemann \NFolio{II}{476}surface. By introducing the general notion of a “form on a Riemann surface” and working it out as the subject demands, we will indeed be able to draw on certain ideas of Weierstrass, which we will mention in a moment, to give ourselves the means of expressing, later on, the modular correspondences belonging to the special surfaces \(F_\mu\) of modular theory in the simplest way.

We have kept the scope of our account narrow in view of what we will need later. But for anyone who wants to go further, particularly into the principles of the theory of forms, there is a long series of specialized studies listed in Klein’s paper “\emph{Zur Theorie der Abel'schen Functionen}”\Fn{Math. Ann. vol. 36 (1889).}. It was in this paper that the principles of the theory of forms were first worked out in full generality and brought into connection, in particular, with Weierstrass’s theory of the prime function. This function, which Weierstrass takes as the basis for representing the other quantities of an algebraic configuration, reappears in Klein’s form-theoretic treatment in a much clearer form as the \emph{prime form}\Fn{On Weierstrass’s prime function, cf. also Schottky’s paper in Crelle’s Journal, vol. 101 (1887); Weierstrass himself made his theory known directly only in his lectures.}.

\SecHead{\SecMark{2-6-1-s1}{§ 1. Introduction of the integrals of the third kind Qξ, ηx, y and, in particular, of the normal integrals ξ, ηx, y}}{§ 1.}{Introduction of the integrals of the third kind \(Q_{\xi, \eta}^{x, y}\) and, in particular, of the normal integrals \(\Pi_{\xi, \eta}^{x, y}\).}
For the assumptions and notation in what follows, we will pick up directly where we left off at the end of the first chapter of the third part (I, \Go{en-f-I-492}{p. 492} to 532). There we had carried the theory of integrals of the \emph{third} kind on an arbitrary Riemann surface \(F_n\) only as far as constructing their potentials. These were the quantities \(u_{a, b}\) (cf. \Go{en-f-II-520}{p. 520}), which we formed by joining elementary potentials of the second kind end to end \emph{axially}. It will be convenient in what follows to think of the two points of discontinuity of \(u_{a, b}\), which lie on the surface \(F_n\) at \(z=a\) and \(z=b\), as themselves variable. Let us allow for that now by using the symbols \(\xi\) and \(\eta\) in place of \(a\), \(b\) from now on. Of course \(\xi\) and \(\eta\) are also values of the variable \(z\), over whose \NFolio{II}{477}plane the surface \(F_n\) is constructed, but by “the point \(\xi\) or \(\eta\) of \(F_n\)” we will still always mean only a particular \emph{one} of the \(n\) points of the surface lying one above another at \(z=\xi\) or \(z=\eta\).

With that convention, we form the potential \(v_{\xi\eta}\) conjugate to \(u_{\xi\eta}\) and from it the \emph{integral of the third kind:}
\[Q_{\xi\eta}=u_{\xi\eta}+iv_{\xi\eta}. \tag{1}\]
Because this integral has only \emph{two} (logarithmic) points of discontinuity on \(F_n\), it is sometimes also called an \emph{elementary} integral of the third kind; we will not use this more precise name in what follows, however. In any case, \(\xi\) and \(\eta\) will from now on be called the \emph{parameters of the integral \(Q\)}.

To turn (1) into a definite integral, we integrate \(dQ_{\xi\eta}\) from the point \(y\) of the surface \(F_n\) to the point \(x\), using the symbols \(x\) and \(y\) in exactly the same sense as we just specified for \(\xi\) and \(\eta\) on \(F_n\). We thus introduce the full notation
\[Q_{\xi\eta}^{xy}=\int\limits_y^x dQ_{\xi\eta}.\tag{2}\]
By I, \Go{en-f-I-520}{p. 520}, the integral (2), as a function of the point \(x\), will then behave near the two points \(\xi\) and \(\eta\) as follows:
\[+\log(x-\xi) \text{ or } -\log(x-\eta).\]
But if we take the integral (2) as a function of its lower limit \(y\), this function will behave at the two points \(\xi\), \(\eta\) of the surface as follows:
\[-\log(y-\xi) \text{ or } +\log(y-\eta).\]

To describe the \emph{period properties} of the integral \(Q_{\xi\eta}^{xy}\), imagine drawing on \(F_n\) a canonical system of cross-cuts, as described in I, \Go{en-f-I-495}{p. 495}. In addition, draw a line \(l\) from the point \(\eta\) to \(\xi\) that crosses neither itself nor the cuts \(a_i\), \(b_i\), \(c_i\) of the canonical system, and imagine cutting the surface \(F_n\) open along \(l\) as well. Let us call the resulting surface \(F_n'\), say, and denote the function (2), restricted to \(F_n'\), by \(\overline{Q}_{\xi\eta}^{xy}\) whenever this more precise notation is desirable. We then have the following statements: \emph{The function \(\overline{Q}_{\xi\eta}^{xy}\), considered as depending on the upper limit \(x\), has a constant (purely imaginary) difference in value along each of the \(2p\) closed lines \(a_i\), \(b_i\); along the lines \(c_i\), however, a nonzero difference in value} \NFolio{II}{478}\emph{does not occur; finally, along the line \(l\) the difference in value is \(-2i\pi\)}\Fn{Here we have kept to the convention we adopted in I: the difference in value along a cut is the value of the function at a point on the \emph{right} side minus its value at the opposite point on the left bank.}.

To introduce \emph{normal integrals} of the third kind, we follow the same line of thought as for the integrals of the second kind in I, \Go{en-f-I-531}{p. 531}. Just as in I, \Go{en-f-I-529}{p. 529}, let \(j_1, j_2\cdots j_p\) be the normal integrals of the first kind belonging to the chosen system of cross-cuts. Then, just as in (2), we include the limits \(x\), \(y\) in the notation and write
\[j_k^{xy}=\int\limits_y^x dj_k. \tag{3}\]
Now form the \emph{general integral of the third kind with parameters \(\xi\), \(\eta\)} from the particular integral \(Q_{\xi\eta}^{xy}\):
\[Q_{\xi\eta}^{xy}+\sum_{k=1}^p c_k j_k^{xy}, \tag{4}\]
where the \(c_k\) are constants chosen in any way we like. The integral (4) clearly shares all the properties of \(Q_{\xi\eta}^{xy}\) we have mentioned so far, with just this one exception: the differences in value of (4) along \(a_i\), \(b_i\) no longer need be purely imaginary. As we did for the integrals of the second kind in I, \Go{en-f-I-531}{p. 531}, we now choose the constant coefficients \(c_k\) \emph{so that the differences in value of the integral \((4)\) along all \(p\) lines \(a_i\) are identically zero.} Let us denote the resulting integral by
\[\Pi_{\xi\eta}^{xy}=Q_{\xi\eta}^{xy}+\sum_k c_k j_k^{xy}\tag{5}\]
and call it from now on the \emph{normal integral of the third kind with parameters \(\xi\), \(\eta\)}. As we can easily see, it is uniquely determined by the canonical system of cross-cuts we have drawn and by its parameters \(\xi\), \(\eta\) as well.

Let us also note in passing how the integrals of the \emph{second} kind fit in here. Indeed, we now get the integral \(Z_\xi^{x, y}\), in the notation used in I, \Go{en-f-I-531}{p. 531}, simply by differentiating \(Q_{\xi\eta}^{xy}\) with respect to \(\xi\). In particular, \(\Pi_{\xi\eta}^{xy}\) gives the normal integral of the second kind under this operation. We \NFolio{II}{479}will come back to this derivation of the integrals of the second kind when the occasion arises\Fn{For the discussion in this and the next few sections, cf. also Riemann’s paper “\emph{Theorie der Abel'schen Functionen},” Crelle’s Journ. vol. 54 (1857), and \emph{Clebsch-Gordan, Theorie der Abel'schen Functionen}, Leipzig (1866).}.

\SecHead{\SecMark{2-6-1-s2}{§ 2. Periods of the normal integral ξηxy. Theorem on the interchangeability of parameter and argument in ξηxy}}{§ 2.}{Periods of the normal integral \(\Pi_{\xi\eta}^{xy}\). Theorem on the interchangeability of parameter and argument in \(\Pi_{\xi\eta}^{xy}\).}
We already found some of the periods of the normal integral \(\Pi_{\xi\eta}^{xy}\) on the surface \(F_n\) in the preceding section. Along the line \(l\), in fact, the normal integral has the same difference in value as any other integral \(Q_{\xi\eta}^{xy}\), namely \(-2i\pi\). At the \(p\) cuts \(a_i\), the difference in value for \(\Pi_{\xi\eta}^{xy}\) is zero: that was precisely how we defined our normal integral. This leaves only the \(p\) lines \(b_k\).

Let \(\tau_k\) be the difference in value of \(\Pi_{\xi\eta}^{xy}\) along the line \(b_k\). We calculate the values \(\tau_k\) by exactly the same reasoning as we used for the periods of the integrals of the second kind in I, \Go{en-f-I-531}{p. 531}. We form the integral
\[\int\Pi_{\xi\eta}\,dj_k\tag{1}\]
and first take it in the positive direction around the closed boundary of the surface \(F_n\) cut open along \(a_i\), \(b_i\), \(c_i\). Thanks to the simple behavior of the normal integrals \(j_k\) (cf. I, \Go{en-f-I-530}{p. 530}), a little reasoning gives us simply the difference in value \(-\tau_k\) of \(\Pi_{\xi\eta}^{xy}\) just mentioned as the value of this integral. But we can now contract the path of integration prescribed for (1), without changing the value \(-\tau_k\) of the integral, to a closed line \(L\) that closely surrounds the cut \(l\) on all sides. The value of the integral (1) taken along this line \(L\) is easily found to be \(-2i\pi j_k^{\xi\eta}\). Let us state the result accordingly: \emph{The periods of the normal integral \(\Pi_{\xi\eta}^{xy}\) are given by the scheme}
\[-2i\pi\,|\,0, 0, \ldots, 0\,|\,2i\pi j_1^{\xi\eta}, \ldots, 2i\pi j_p^{\xi\eta}\,|\,, \tag{2}\]
\emph{where the \(j_k\) are the normal integrals of the first kind.} The order in (2) should be clear without further explanation.

A theorem often used is the one on the \emph{interchangeability of parameter and argument in the normal integrals of the third kind \(\Pi_{\xi\eta}^{xy}\):}
\[\Pi_{\xi\eta}^{xy}=\Pi_{xy}^{\xi\eta}. \tag{3}\]

\NFolio{II}{480}To prove equation (3), form the two indefinite integrals \(\Pi_{\xi\eta}\), \(\Pi_{xy}\) and now imagine the points \(y\), \(x\) joined by a line \(\lambda\) that crosses neither \(a_i\), \(b_i\), \(c_i\) nor \(l\). Now take the integral
\[\int\Pi_{\xi\eta}\,d\Pi_{xy}\tag{4}\]
around the boundary of the surface cut open along \(a_i\), \(b_i\), \(c_i\). The usual reasoning will readily show from (2) that the value of (4) along this path is zero. But we can now contract the path we have just traversed to two lines: one is the line \(L\) we used before, while the other, \(\Lambda\), similarly encloses the cut \(\lambda\) closely. To sum up, what we have just done gives the identity
\[\int\limits_L\Pi_{\xi\eta}\,d\Pi_{xy}+\int\limits_{\Lambda}\Pi_{\xi\eta}\,d\Pi_{xy}=0. \tag{5}\]

The second integral in equation (5) can now be rewritten quite simply. For clearly
\[\int\limits_{\Lambda}d(\Pi_{\xi\eta}\cdot\Pi_{xy})=0;\]
but on the other hand
\[d(\Pi_{\xi\eta}\cdot\Pi_{xy})=\Pi_{\xi\eta}\,d\Pi_{xy}+\Pi_{xy}\,d\Pi_{\xi\eta}\]
holds identically, so it follows that
\[\int\limits_{\Lambda}\Pi_{\xi\eta}\,d\Pi_{xy}=-\int\limits_{\Lambda}\Pi_{xy}\,d\Pi_{\xi\eta}.\]
If we now rewrite equation (5) as
\[\int\limits_L\Pi_{\xi\eta}\,d\Pi_{xy}=\int\limits_{\Lambda}\Pi_{xy}\,d\Pi_{\xi\eta}, \tag{6}\]
equation (3) follows quite simply by carrying out the integration on the right and on the left in (6) in the usual way.

The natural thing, then, is to look at the integral \(\Pi_{\xi\eta}^{xy}\) not as a function of \(x\) alone, but as a \emph{function of the two independently variable points \(x\) and \(\xi\) of the surface} or even, if we like, as a \emph{function of the four points \(x\), \(y\), \(\xi\), \(\eta\)}. We will need to follow through on this point of view especially when we want to construct a general integral \(Q_{\xi\eta}^{xy}\) from \(\Pi_{\xi\eta}^{xy}\). Here we must replace the provisional equation (5) of \Go{en-2-6-1-s1}{§ 1} with the more precise equation
\[Q_{\xi\eta}^{xy}=\Pi_{\xi\eta}^{xy}+\sum_{i, k}c_{ik}j_i^{\xi\eta}j_k^{xy},\tag{7}\]
\NFolio{II}{481}where on the right we have now added a \emph{bilinear combination of the two sets of quantities \(j_i^{\xi\eta}\), \(j_k^{xy}\)}. The general integral (7) constructed in this way thus still contains \(p^2\) arbitrary constants \(c_{ik}\). In particular, if the integral formed in (7) is to allow us to interchange parameter and argument, as \(\Pi_{\xi\eta}^{xy}\) does, the condition \(c_{ik}=c_{ki}\) is, as we can easily see, sufficient and necessary.

\SecHead{\SecMark{2-6-1-s3}{§ 3. Abel’s theorem, especially for integrals of the first and third kinds}}{§ 3.}{Abel’s theorem, especially for integrals of the first and third kinds.}
For the sake of what follows, we must also take up Abel’s theorem for our integrals\Fn{Cf. Abel’s original paper “\emph{Mémoire sur une propriété générale d'une classe très-étendue de fonctions transcendantes},”\Qm{50} présenté à l'académie des sciences de Paris (1826), p. 145 of the new edition of Abel’s works. For the procedure followed in the text, see Riemann’s paper on Abelian functions, already cited, part I, Art. 14.}\Qt{50}{“Memoir on a general property of a very extensive class of transcendental functions, presented to the Paris Academy of Sciences (1826)”}.

Let \(x_1, x_2, \ldots x_m\) and \(y_1, y_2, \ldots y_m\) be two systems of \(m\) points each on our surface \(F_n\), equivalent to one another in the sense of I, \Go{en-f-I-562}{p. 562}. Let \(w\) be an \(m\)-valent algebraic function of the configuration that takes the same value \(w_0\) at all \(m\) points \(y\) and has the value \(w_1\) at the \(m\) points \(x\). The function \(w\) maps \(F_n\) onto a surface \(F_m\), on which the \(m\) points \(y\) lie directly above one another, as do the \(m\) points \(x\). We now want to fix a definite assignment of the \(m\) points \(y\) to the points \(x\), as follows. On the surface \(F_m\) lying over the \(w\)-plane, draw a path from \(y_1\) to one of the points \(x\)—the very one we now call \(x_1\)—avoiding all values \(w\) at which branching of the surface \(F_m\) occurs. If we then draw exactly the same path again from any other point \(y_k\) on the \(k\)th sheet of \(F_m\), it will not pass through any branch point of \(F_m\) and will therefore end at a \emph{uniquely} determined point \(x\), which we now call \(x_k\). Returning to the original surface \(F_n\) over the \(z\)-plane, imagine carrying back the \(m\) paths we have drawn, from \(y_1\) to \(x_1\), from \(y_2\) to \(x_2\), and so on. This is just what fixes the unique assignment we wanted between the two sets of points \(y\) and \(x\). It is readily apparent, of course, that the assignment we have described can be made in more than one way; for what follows, though, \NFolio{II}{482}we may choose any one particular assignment.

Now let \(J\) be any integral of our configuration. We want to consider the following sum of \(m\) integrals:
\[\int\limits_{y_1}^{x_1}dJ+\int\limits_{y_2}^{x_2}dJ+\cdots+\int\limits_{y_m}^{x_m}dJ,\tag{1}\]
where the paths of integration are the \(m\) lines we have just fixed on \(F_n\). \emph{Abel’s theorem} then asserts \emph{that the sum of integrals \((1)\) can be expressed, in terms of \(w\) or, more precisely, of \(w_0\) and \(w_1\), by a rational function and the logarithm of another.}

To show this, we return to the surface \(F_m\) over the \(w\)-plane and rewrite the sum of integrals (1) accordingly:
\[\sum_{k=1}^m\int\limits_{y_k}^{x_k}dJ=\int\limits_{w_0}^{w_1}dw\cdot\sum_{k=1}^m\left(\frac{dJ}{dw}\right)_k. \tag{2}\]
Here \(\left(\frac{dJ}{dw}\right)_k\) means the value of the derivative of \(J\) with respect to \(w\) on the \(k\)th sheet of \(F_m\) or, to put it better, along the path from \(y_k\) to \(x_k\). Now the sum under the integral sign on the right of (2) is clearly identical to a \emph{rational} function \(r(w)\), so (2) gives us
\[\sum_{k=1}^m\int\limits_{y_k}^{x_k}dJ=\int\limits_{w_0}^{w_1}r(w)\,dw.\tag{3}\]
Taking an indefinite integral gives, in the usual way,
\[\int r(w)\,dw=\text{const.}+R_1(w)+\log R_2(w),\]
where \(R_1(w)\) and \(R_2(w)\) are two particular rational functions of \(w\). From (3) we thus get
\[\sum_{k=1}^m\int\limits_{y_k}^{x_k}dJ=R_1(w_1)-R_1(w_0)+\log\frac{R_2(w_1)}{R_2(w_0)}, \tag{4}\]
and this does indeed prove the assertion of Abel’s theorem.

We now specialize formula (4), first to the \emph{everywhere finite integrals} of the surface \(F_n\). In this case, once the \(y_k\) are given, the left-hand side of (4) cannot become infinite for \emph{any} choice of the equivalent system of points \(x_k\), and so there must be \emph{no} value of \(w_1\) for which the \NFolio{II}{483}right-hand side of (4) becomes infinite. That is precisely why \(R_1(w)\) and \(R_2(w)\) are constant, so that the sum of integrals (4) has a value independent of the choice of the system of points \(x\) equivalent to the points \(y\). But this value of the sum of integrals (4) must be identically zero: it vanishes when we take all the \(x_k\) to be identical with their corresponding points \(y_k\) and let the paths joining them vanish. \emph{Thus, for any integral \(j\) of the \Sp{first} kind of our configuration, Abel’s theorem takes the form}
\[\sum_{k=1}^m j^{x_k y_k}=0. \tag{5}\]

Turning now to the integrals of the \emph{third} kind, we consider only the special case (the only one we will need later) in which \(w\) is identical with the function \(z\) we chose at the outset. Then \(m=n\), and the \(n\) points \(x_k\), like the \(n\) points \(y_k\), lie one above another on \(F_n\). If \(Q_{\xi\eta}\) is any particular integral of the third kind with fixed parameters \(\xi\), \(\eta\), the sum of integrals
\[\sum_{k=1}^n Q_{\xi\eta}^{x_k y_k}\tag{6}\]
formed as prescribed in (4) can in any case have \emph{only} logarithmic points of discontinuity on \(F_n\). Moreover, it can become infinite only if one of the points \(x_k\), \(y_k\) approaches \(\xi\) or \(\eta\). But from the behavior of \(Q\) near the points \(\xi\) and \(\eta\) on \(F_n\) as described in \Go{en-2-6-1-s1}{§ 1}, it is then easy to see \emph{that the expression for the sum of integrals \((6)\) must be}
\[\sum_{k=1}^n Q_{\xi\eta}^{x_k y_k}=\log\frac{(x-\xi)(y-\eta)}{(x-\eta)(y-\xi)}. \tag{7}\]
With this, under the assumption of our special limits, we have \emph{Abel’s theorem for the special case of integrals of the \Sp{third} kind}. To see that there is indeed no further additive constant on the right of (7), substitute the special values \(y_k=x_k\), contracting the paths of integration to zero again, of course: formula (7) then gives the same value, zero, on the left and on the right.

Using the closing remark in \Go{en-2-6-1-s1}{§ 1}, we can derive a corresponding \NFolio{II}{484}equation for the integrals of the second kind by differentiating (7) with respect to \(\xi\); but we will not take it up separately here.

\SecHead{\SecMark{2-6-1-s4}{§ 4. Foundations of the form-theoretic approach. Historical remarks}}{§ 4.}{Foundations of the form-theoretic approach. Historical remarks.}
After the discussion in the preceding sections, we turn to our real new task: the \emph{form-theoretic} representation of our algebraic configuration. There are several ways to begin; we might start, for instance, with the Riemann surfaces \(F_\mu\) that arise from modular theory. For these surfaces we have, after all, long had at our disposal a fully developed form-theoretic apparatus in the modular forms and the rules for calculating with them. Here \(\omega_1\) and \(\omega_2\) were the independent variables; but especially in the chapters just before this one, we consistently took the view that the modular forms were \emph{quantities that exist on the closed surfaces}. Bear in mind, though, that the \(F_\mu\) are only particular Riemann surfaces, while here we are aiming at a theory of forms that applies equally to all algebraic configurations.

For a more general approach along these lines, we go back to the principles set out in I, \Go{en-f-I-559}{p. 559} ff. There we mapped the Riemann surface in a single-valued way onto a curve \(C_m\) of order \(m\) in a space \(R_\nu\) of \(\nu\) dimensions \((\nu\geqq 1)\), and in the same place we had already introduced, for this purpose, the device of \emph{homogeneous coordinates} \(x_0,\penalty300  x_1,\penalty300  \ldots,\penalty300  x_\nu\). This last step—the introduction of homogeneous coordinates—will now give us the basis for the form-theoretic approach in full generality: \emph{Instead of representing the quantities of our algebraic configuration by the \(w_0,\penalty300  w_1,\penalty300  \ldots,\penalty300  w_{\nu-1}\) by means of which we originally introduced \(C_m\), we now consider them as homogeneous functions of dimension zero in \(x_0,\penalty300  x_1,\penalty300  \ldots,\penalty300  x_\nu\).} But then it is only one more step to consider actual \emph{forms} of the configuration as well, that is, \emph{homogeneous functions of \(x_0,\penalty300  x_1,\penalty300  \ldots,\penalty300  x_\nu\) of nonzero dimension.}

We will go on to see how the approach we have just laid out takes shape, at least in a few cases; first, just the following preliminary remarks:

The case \(\nu=2\), that is, the case of a \emph{plane} curve \(C_m\), was studied in the greatest detail quite some time ago and has been taken up again repeatedly more recently. The treatment of \NFolio{II}{485}Abelian functions given by Clebsch and Gordan\Fn{In their work already cited, “\emph{Theorie der Abel'schen Functionen},” Leipzig, 1866.} rests on this very foundation, and for the further development of this line of work cf. in particular Clebsch’s \emph{Vorlesungen über Geometrie}\Fn{Prepared and edited by Lindemann, vol. I, Leipzig 1876.}. The papers of Brill and Noether, so often cited in vol. I, l. c., also take plane curves \(C_m\) as their basis almost throughout, and speak only occasionally and quite in passing (as Clebsch did before them) of the \(C_m\) in the space \(R_3\) of three dimensions.

For higher values of \(\nu\), the only curve that seems so far to have been used at any length in the sense that concerns us here is the one we called the “\emph{normal curve of the \(\varphi\)}” in I, \Go{en-f-I-569}{p. 569}. In this connection we must mention the paper by Weber, \emph{Über gewisse in der Theorie der Abel'schen Functionen auftretende Ausnahmefälle}\Fn{Mathem. Ann. vol. 13 (1878).}, and the one by Noether, \emph{Über die invariante Darstellung algebraischer Functionen}\Fn{Mathem. Ann. vol. 17 (1880).}. Later, in the paper “\emph{Zur Theorie der Abel'schen Functionen}”\Fn{Mathem. Ann. vol. 36 (1889).}, which we have already mentioned several times, Klein brought the general form-theoretic approaches he worked out there into the closest connection with the normal curve of the \(\varphi\).

But now recall that we should by no means take \(\nu=2\) to be the lowest case we need to consider (cf. I, \Go{en-f-I-558}{p. 558}). The lowest is in fact given by \(\nu=1\), which brings us back to Riemann’s theory in its familiar form, based on a many-sheeted surface over the plane of an associated algebraic function \(z\). Here nothing prevents us from using the homogeneous variables \(z_1\) and \(z_2\) instead of \(z=z_1:z_2\) and using them to represent the other quantities of the configuration, including in particular homogeneous functions of \(z_1\), \(z_2\) whose dimension is not zero. We will simply be following the general way of looking at homogeneous coordinates \(x_0, \ldots\) if we require of \(z_1\), \(z_2\) \emph{that neither is to become infinite and that they are not to vanish together}; and this is indeed the condition we will keep from now on.

We will now look more closely, in the next few sections, at the theory of forms based on \(z_1\), \(z_2\), and in doing so \NFolio{II}{486}we will place no restriction on the choice of the algebraic function \(z\). It was above all the form-theoretic approach based on \(z_1\), \(z_2\) that Mr. Klein worked out in the paper cited and in a series of earlier papers (dealing particularly with hyperelliptic configurations). But there certain restrictions are placed on the choice of the algebraic function \(z\), and the special Riemann surfaces that arise in this way were given the name “canonical” Riemann surfaces\Fn{See the remarks on this below (\Go{en-2-6-1-s7}{§ 7}).}. For the account that follows, however, there is no point in keeping this restriction on the choice of \(z\)\Fn{For it is the connection with the normal curve of the \(\varphi\), which recedes into the background in what follows, that governs the restriction.}; rather, by \(z=z_1:z_2\) we will mean an entirely arbitrary algebraic function of the surface. This is the point of view taken by Mr. Hensel in vol. 109 of the Journal für Mathematik\Fn{\emph{Theorie der algebraischen Functionen einer Veränderlichen und der algebraischen Integrale} (1891).} and by Klein in his lecture course “Riemann'sche Flächen” in the winter semester of 1891/92. It will soon be clear how closely this point of view is related to the work of Kronecker and to that of Messrs. Dedekind and Weber. For now, throughout this discussion, the real foundation of our reasoning will still be the Riemann surface \(F_n\) belonging to \(z\).

We will also take a brief look later (at the beginning of the chapter after next) at how the theory of modular forms touched on at the beginning of this section fits into the general theory of forms based on \(z_1\), \(z_2\) that we have just discussed.

\SecHead{\SecMark{2-6-1-s5}{§ 5. On algebraic forms, especially the integral algebraic forms G(z₁, z₂) of the surface Fₙ}}{§ 5.}{On algebraic forms, especially the integral algebraic forms \(G(z_1, z_2)\) of the surface \(F_n\).}
If \(w\) is any algebraic function of our configuration, we will call \(w\cdot z_2^\nu\) \emph{an algebraic form of dimension \(\nu\) belonging to the surface \(F_n\)}, where \(\nu\) is to be any positive or negative integer. Unless \(\nu=0\), the form \(w\cdot z_2^\nu\) of course exists, to begin with, only on the particular surface \(F_n\) we have chosen and on every surface that comes from \(F_n\) by a \emph{linear} transformation of \(z\) (since we can think of replacing it with a \emph{homogeneous} \NFolio{II}{487}linear transformation of \(z_1\), \(z_2\)). On the other hand, our forms do not yet exist at all on a surface \(F_m\) that comes from \(F_n\) by a transformation of higher order. Let us keep that in mind so that we have a true measure of the scope of our form-theoretic considerations from the outset.

For simplicity, suppose things are arranged so that no branch point of the surface \(F_n\) lies at \(z_2=0\), that is, at \(z=\infty\). If necessary, this is of course easy to arrange by a \emph{linear} transformation of \(z\). It is then immediately clear that the “form” \(z_2\) of the surface \(F_n\) has a total of \(n\) zeros there, counted with multiplicity, and from this we see at once that: \emph{For an algebraic form of dimension \(\nu\) belonging to the surface, the total number of zeros on \(F_n\), counted with multiplicity, exceeds the total number of points of discontinuity, counted in the same way, by \(n\nu\).}

Those of our forms that never become infinite we now call \emph{integral algebraic forms of the surface \(F_n\)}. By the theorem just proved, \emph{an integral algebraic form of dimension \(\nu\) will have a total of \(n\nu\) zeros on \(F_n\), counted with multiplicity}, a number we call, as usual, the \emph{valence} of the form. Among the integral algebraic forms of \(F_n\) are in particular the integral rational homogeneous expressions in \(z_1\), \(z_2\); from now on we will denote these expressions by \(g(z_1, z_2)\). But they by no means exhaust the forms in question. All that is required is that a form of this kind, when multiplied by \(z_2^{-\nu}\), give an \emph{integral algebraic function \(w\)} of \(z\) belonging to our configuration, that is, an algebraic function \(w\) whose points of discontinuity are confined to the \(n\) points of \(F_n\) at \(z=\infty\). But by the Riemann–Roch theorem, we can at once find as many such \emph{integral} algebraic \emph{functions} as we like, even with the further requirement that they cannot be expressed rationally in terms of \(z\). Taking this into account, let us denote the integral algebraic forms of \(F_n\) in general by \(G(z_1, z_2)\). We will sometimes indicate the dimension \(\nu\) in \(z_1\), \(z_2\) by a superscript on the \(G\), and keep subscripts for distinguishing different forms of this kind: \(G_0^{(\nu)}(z_1, z_2)\), \(G_1^{(\nu)}(z_1, z_2)\), \(\cdots\). The \(g(z_1, z_2)\) are of course all among the \(G(z_1, z_2)\), but they do not make up the whole set\Fn{Except in the very special case where we are dealing with a \emph{one}-sheeted surface.}. In dimension \(\nu=0\) we of course have just the \emph{one} form \(G^{(0)}=1\) \NFolio{II}{488}or, a little more generally, \(G^{(0)}=\text{const.}\). There are no negative dimensions for the \emph{integral} forms, as you will have noticed.

To see just what the integral forms \(G(z_1, z_2)\) give us, choose from among the integral algebraic functions of \(z\) belonging to our configuration a single function \(w\) that, together with \(z\), allows us to specify an individual point of the surface \(F_n\). The function \(w\) becomes infinite only at \(z=\infty\); let the highest order of a point of discontinuity on any of the sheets there be \(\nu\). Then \(w\cdot z_2^\nu\) will be an integral algebraic form of \(F_n\). By assumption, every algebraic function of the configuration can now be expressed as a rational function \(R(w, z)\) of \(w\) and \(z\). If we split \(R(w, z)\) into a numerator and denominator, both integral in \(w\) and \(z\), and then multiply top and bottom by a suitable power of \(z_2\), it is clear \emph{that every algebraic function of the configuration, and hence every algebraic form of the surface \(F_n\) as well, can be expressed as a quotient of two \Sp{integral} forms \(G(z_1, z_2)\).} Thus with the \(G(z_1, z_2)\) we cover the whole domain of algebraic forms on our \(F_n\).

You will already have noticed along the way that, as we said, our strictly form-theoretic considerations are tied entirely to the particular surface \(F_n\). For example, the valence of our integral forms \(G(z_1, z_2)\) is always a multiple of \(n\), and of course \(n\) is the number of sheets of the Riemann surface we started with. If \(F_m\) is another surface of our configuration, built over the \(z'\)-plane, we could of course connect the two theories of forms on the surfaces \(F_n\) and \(F_m\) without any particular difficulty by changing the conventions made on \Go{en-f-II-485}{p. 485} about how \(z_1\), \(z_2\), or the \(z_1'\), \(z_2'\) of the other surface, may vary. But considerations of that kind have nothing to do with what we intend in introducing the theory of forms in the first place, and so we will leave them entirely aside here.

In looking more closely at the integral forms \(G(z_1, z_2)\), the first question to ask is \emph{how many linearly independent forms \(G(z_1, z_2)\) occur in each dimension \(\nu\).} We already noted that for \(\nu=0\) only the one form \(G^{(0)}=\text{const.}\) occurs. For \(\nu>0\), however, the Riemann–Roch theorem gives the following result: \emph{On the surface \(F_n\) there are exactly}
\[n\nu-p+\tau+1\tag{1}\]
\emph{linearly independent integral algebraic forms \(G^{(\nu)}(z_1, z_2)\) of dimension \(\nu\)}; \NFolio{II}{489}here \(\tau\) is the total number of linearly independent “forms” \(\varphi\)\Fn{Let us use the designation \emph{forms \(\varphi\)} here in advance, although we will not introduce it until the section after next.} that vanish to order \(\nu\) at each of the \(n\) points of \(F_n\) lying one above another at \(z_2=0\). Indeed, the quotient of \(G^{(\nu)}(z_1, z_2)\) and \({z_2}^\nu\) is an algebraic \emph{function} of the surface that becomes infinite at each of the \(n\) points \(z_2=0\) on the surface to orders \(\leqq\nu\), but remains finite elsewhere. And by the Riemann–Roch theorem the number (1) gives exactly the dimension of this manifold of functions.

For expressing all the integral algebraic forms \(G(z_1, z_2)\) of our surface in terms of a few of them, the paper by Dedekind and Weber, \emph{Theorie der algebraischen Functionen einer Veränderlichen}\Fn{Crelle’s Journ. vol. 92 (dated 1880).}, now supplies some very important principles. On the other hand, what we do here also touches on arguments that play a decisive part in Kronecker’s papers on the subject, \emph{Über die Discriminante algebraischer Functionen einer Variabeln} and \emph{Grundzüge einer arithmetischen Theorie der algebraischen Grössen}\Fn{Crelle’s Journ. vol. 91 (1881) and vol. 92 (1881).}. It is true that these matters will not come up explicitly again in our later investigations; but we will soon use similar reasoning, so it seems best to say a few words about them in the next section. We will follow the terminology of Messrs. Dedekind and Weber.

\SecHead{\SecMark{2-6-1-s6}{§ 6. Expressing all integral forms G(z₁, z₂) in terms of a few of them. Theorem on the minimal basis}}{§ 6.}{Expressing all integral forms \(G(z_1, z_2)\) in terms of a few of them. Theorem on the minimal basis.}
By the \(n\) \emph{conjugate} values of an algebraic function or form of the surface, we will from now on mean the \(n\) values it takes at \(n\) points lying one above another on \(F_n\). Let \(w\) now be an \emph{integral} algebraic function of the surface, defined by
\[f(w, z)=0. \tag{1}\]
Suppose that together with \(z\) it allows us to determine an individual point of the surface; equation (1), which is of degree \(n\) in \(w\), will then be \emph{irreducible}. Let the \(n\) conjugate values of \(w\) be \(w_1,\penalty300  w_2,\penalty300  \ldots,\penalty300  w_n\), and form from them the determinant \NFolio{II}{490}\[\begin{vmatrix} 1, & w_1, & {w_1}^2, & \ldots, & {w_1}^{n-1} \\ \hdotsfor{5} \\ 1, & w_n, & {w_n}^2, & \ldots, & {w_n}^{n-1} \end{vmatrix}, \tag{2}\]
whose square is the \emph{discriminant} \(\Delta\) of equation (1). Since this equation is irreducible, \(\Delta\) is an integral rational function of \(z\) that does not vanish identically.

Now let \(w'\) be any other algebraic function on the surface, and let us again call its conjugate values \(w_1', \ldots, w_n'\). Then the \(n\) equations
\[\left\{\begin{array}{l} w_1'+w_2'+\cdots+w_n'=r_0(z), \\ w_1w_1'+w_2w_2'+\cdots+w_nw_n'=r_1(z), \\ \hdotsfor{1} \\ {w_1}^{n-1}w_1'+{w_2}^{n-1}w_2'+\cdots+{w_n}^{n-1}w_n'=r_{n-1}(z) \end{array}\right. \tag{3}\]
hold. To see why, notice that on the left each time we form a symmetric expression in \(n\) conjugate values, and an expression of this kind is always rational in \(z\). Solving the system of equations (3) for \(w_1', \ldots\) now readily gives the following: \emph{Every algebraic function \(w'\) of the surface can be expressed in the form}
\[w'=r_0(z)+r_1(z)\cdot w+\cdots+r_{n-1}(z)\cdot w^{n-1},\tag{4}\]
\emph{where the \(r(z)\) are rational functions of \(z\)}\Fn{The \(r(z)\) in (4), however, are by no means the same functions as in the system of equations (3).}. Moreover, by the irreducibility of (1), there is \emph{only one way} to express \(w'\) in this form.

Let \(\nu\) now be the smallest positive number for which \(w\cdot{z_2}^\nu\) is an \emph{integral} form of \(F_n\), and let this form \(w\cdot{z_2}^\nu\) be denoted by \(G(z_1, z_2)\). If we then multiply both sides of (4) by a suitable power of \(z_2\), we readily get the theorem: \emph{Every algebraic form of \(F_n\), and so in particular every integral algebraic form, can be expressed in one and only one way in the form}
\[r_0(z_1, z_2)+r_1(z_1, z_2)\cdot G+\cdots+r_{n-1}(z_1, z_2)\cdot G^{n-1},\tag{5}\]
\emph{where the \(r\) are rational homogeneous expressions in \(z_1\), \(z_2\).} In this sense, we call the \(n\) forms \(1,\penalty300  G,\penalty300  G^2,\penalty300  \ldots,\penalty300  G^{n-1}\) a \emph{basis} for the algebraic forms of \(F_n\) and denote this basis symbolically by \([1,\penalty300  G,\penalty300  G^2,\penalty300  \ldots,\penalty300  G^{n-1}]\).

Let us at once make this notion of a basis a little more general. To do so, choose any \(n\) of the \emph{integral} forms (5), but in such a way that the \NFolio{II}{491}determinant of order \(n\) formed from the \(n^2\) forms \(r(z_1, z_2)\) that occur is not identically zero. \emph{Under this condition, it is clear that all the other forms of \(F_n\) can again be expressed in terms of the chosen forms \(G_1,\penalty300  G_2,\penalty300  \ldots,\penalty300  G_n\) in the characteristic form}
\[r_1(z_1, z_2)\cdot G_1+r_2(z_1, z_2)\cdot G_2+\cdots+r_n(z_1, z_2)\cdot G_n;\tag{6}\]
thus we have in \([G_1,\penalty300  G_2,\penalty300  \ldots,\penalty300  G_n]\) another \emph{basis} for the forms of \(F_n\).

For the moment let the \(n\) conjugate values of the \(G_k\) be denoted by \(G_{k,1},\penalty300  G_{k,2},\penalty300  \ldots,\penalty300  G_{k,n}\), using two indices. Form the determinant
\[\begin{vmatrix} G_{11}, & G_{21}, & \ldots, & G_{n1} \\ G_{12}, & G_{22}, & \ldots, & G_{n2} \\ \hdotsfor{4} \\ G_{1n}, & G_{2n}, & \ldots, & G_{nn} \end{vmatrix}\tag{7}\]
and call its square the \emph{discriminant \(\Delta(G_1, \ldots, G_n)\) of the basis \([G_1, \ldots, G_n]\)}. \emph{As we can easily see from what we have done so far, it is an integral rational homogeneous expression in \(z_1\), \(z_2\) that does not vanish identically:}
\[\Delta(G_1, G_2, \cdots, G_n)=g(z_1, z_2). \tag{8}\]
\emph{Its dimension is \(>0\).}

Let us keep the notation \(g(z_1, z_2)\) for the \emph{integral} rational homogeneous expressions in \(z_1\), \(z_2\). Then, if we continue for now with the basis \([G_1, \ldots, G_n]\) just introduced, every expression
\[g_1G_1+g_2G_2+\cdots+g_nG_n \tag{9}\]
will certainly give an \emph{integral} algebraic form of \(F_n\), provided it is homogeneous in \(z_1\), \(z_2\). But the converse is by no means true: it is easy to see, in fact, that there are bases \([G_1,\penalty300  G_2,\penalty300  \ldots,\penalty300  G_n]\) for which some of the integral forms of \(F_n\) can be expressed in the form (6) only with coefficients \(r\) that are not integral. The question thus raised about the representation of the \emph{integral} forms is answered by the following theorem, which lies at the center of this whole theory: \emph{There do exist special bases in which \Sp{all} integral forms \(G\) of \(F_n\) can be expressed in the form \((9)\).} In the lecture course mentioned earlier, Mr. Klein calls a basis of this kind a \emph{minimal basis}, a name we will justify by looking at the discriminant belonging to a minimal basis.

\NFolio{II}{492}We are all the more glad to go briefly into Dedekind and Weber’s proof of the existence of a minimal basis here because, as we have already hinted, the same ideas will come up several more times below under somewhat different conditions. Suppose that not all \(G\) can yet be expressed in the form (9). Then there is at least \emph{one} integral form of the shape
\[\frac{g_1G_1+g_2G_2+\cdots+g_nG_n}{z_1a_2-z_2a_1}, \tag{10}\]
where not all the \(g_k\) have the factor \((z_1a_2-z_2a_1)\). To make the argument easier, suppose \(G_1, G_2, \ldots\) are arranged by dimension, from smallest to largest, and assume also that \(a_2\gtrless 0\). If, however, \(a_2=0\), then in any case \(a_1\gtrless 0\), and a simple interchange of the indices of \(z_1\), \(z_2\) lets us carry out the argument we are about to sketch.

If \(\nu_k\) denotes the dimension of \(g_k\), then by elementary division we can write \(g_k\) in the form
\[g_k=(z_1a_2-z_2a_1)\cdot g_k'+c_k{z_2}^{\nu_k}, \tag{11}\]
where \(g_k'\) is a form \(g(z_1, z_2)\) of dimension \((\nu_k-1)\). By our assumption about (10), the \(n\) constants \(c_k\) clearly do not all vanish. Now substitute for \(g_k\) in (10) the expression given in (11). Since (10) is integral, it is clear that
\[\frac{c_1{z_2}^{\nu_1}G_1+c_2{z_2}^{\nu_2}G_2+\cdots+c_n{z_2}^{\nu_n}G_n}{z_1a_2-z_2a_1}\tag{12}\]
is also an \emph{integral} form of \(F_n\). The \(\nu_1, \nu_2, \ldots\), however, are positive integers satisfying the condition \(\nu_1\geqq\nu_2\geqq\nu_3\ldots\). Run through the constant coefficients \(c\) in the order \(c_n, c_{n-1}, \ldots\), and let \(c_k\) be the first with a nonzero value. Then
\[G_k'=\frac{G_k}{z_1a_2-z_2a_1}+\frac{c_k^{-1}c_{k-1}z_2^{\nu_{k-1}}G_{k-1}+\cdots}{{z_2}^{\nu_k}(z_1a_2-z_2a_1)}\tag{13}\]
is also an \emph{integral} form of \(F_n\).

Now pass from the system of forms \(G_1, \ldots, G_n\) to the system \(G_1', \ldots, G_n'\), which differs from the first only in that \(G_k\) is replaced by \(G_k'\). By (13), we will again have a basis in \([G_1',\penalty300  G_2',\penalty300  \ldots,\penalty300  G_n']\). For the two discriminants, however, (7) and (13) clearly give the relation
\[\Delta(G_1, G_2, \cdots, G_n)=(z_1a_2-z_2a_1)^2\cdot\Delta(G_1', \cdots, G_n'). \tag{14}\]
The discriminant \(\Delta(G_1', \ldots, G_n')\), like every discriminant of a basis of integral forms, is itself again a form \(g(z_1, z_2)\), and so \NFolio{II}{493}\((z_1a_2-z_2a_1)\) must occur squared as a factor of the discriminant \(\Delta(G_1, \ldots, G_n)\). Now by its form (8), this last discriminant can in any case have only a limited number of squared factors, so we can carry out this reduction only a \emph{finite} number of times. In the end we must clearly reach a basis for which not a single integral form can have the shape (10). This basis is then precisely a minimal basis\Fn{In Kronecker’s terminology, the situation is expressed by saying that the discriminant of a minimal basis contains only \emph{essential} factors. Indeed, when set equal to zero one at a time, they give the points of the \(z\)-plane over which branchings of the surface \(F_n\) lie, each of these points with the multiplicity determined by the way the surface branches there.}, that is, a basis with the smallest discriminant.

\SecHead{\SecMark{2-6-1-s7}{§ 7. Form-theoretic representations of the integrals of the surface Fₙ}}{§ 7.}{Form-theoretic representations of the integrals of the surface \(F_n\).}
To bring the integrals of \(F_n\) fully into line with the form-theoretic principles we have just worked out, we first set up a homogeneous differential expression on the surface \(F_n\), constructing it exactly on the model of the differential \(\omega_1 d\omega_2-\omega_2 d\omega_1\) often used in the theory of modular forms.

We write, then,
\[d\zeta=z_1 dz_2-z_2 dz_1=-{z_2}^2 dz. \tag{1}\]
To make it easier to work with this \(d\zeta\), let us agree on the following way of speaking about arbitrary differentials on the surface:

Suppose the function \(w\) of the surface maps the neighborhood of a point \(z_0\) of \(F_n\) conformally onto the \emph{simply} covered neighborhood of the point \(w_0\) of the \(w\)-plane. In this case we say \emph{that the differential \(dw\) is finite and nonzero at the point \(z_0\) of \(F_n\).} But if \(dw'\) is any other differential belonging to \(F_n\), then we say \emph{that \(dw'\) vanishes to order \(\mu\) at the point \(z_0\) of \(F_n\) if, to a first approximation, we have the equation}
\[\frac{dw'}{dw}=\text{const. }(w-w_0)^\mu, \tag{2}\]
where the constant is finite and nonzero. Once we know how two differentials behave on the surface, we can read off at once how their quotient, a function or form, vanishes or becomes infinite.

Let us now settle at once, in keeping with this convention, how the homogeneous differential expression \(d\zeta\) behaves on the \NFolio{II}{494}surface \(F_n\)! At \(z=\infty\) we may set \(w\), say, \(=z^{-1}\) and find \(d\zeta={z_1}^2 dw\), so here \(d\zeta\) remains finite and nonzero. At a branch point at \(z=z_0\) where \(\varkappa\) sheets come together, we can identify \(w-w_0\) with \(\sqrt[\varkappa]{z-z_0}\) and find
\[\frac{d\zeta}{dw}=-\varkappa{z_2}^2(w-w_0)^{\varkappa-1}.\]
The ordinary points of the surface are easily dealt with along the way, and we reach the following result: \emph{The homogeneous differential \(d\zeta\) of dimension two is everywhere finite on the surface. It vanishes only at the branch points, at each one to order \((\varkappa-1)\) when \(\varkappa\) sheets come together there.}

This gives us, we may note in passing, an easy way to state what is meant by the \emph{canonical surfaces \(F_n\)} mentioned in \Go{en-2-6-1-s4}{§ 4}. Ask whether there exists an integral algebraic form \(\gamma(z_1, z_2)\) that vanishes on the surface in exactly the same way as \(d\zeta\). Of course there is at most \emph{one} form \(\gamma(z_1, z_2)\) of this kind (apart from a constant factor); but if it really does exist, we call the surface \(F_n\) canonical. We can thus characterize a canonical surface \emph{by saying that on it there exists a homogeneous differential expression \(\frac{d\zeta}{\gamma}\) that is everywhere finite and nonzero.} The total order of vanishing of \(\gamma(z_1, z_2)\) on \(F_n\) is
\[\sum(\varkappa-1)=2p-2+2n, \tag{3}\]
where the reader can verify the expression on the right for the sum on the left from formula (2) in I, \Go{en-f-I-494}{p. 494}. By the theorem on the valence of forms on \(F_n\), the dimension \(\nu\) of \(\gamma\) in the \(z_i\) will therefore be the following:
\[\nu=2+\frac{2p-2}{n}.\]
Thus the number of sheets \(n\) of a canonical surface \(F_n\) is a divisor of \(2p-2\). — For the further theory of these interesting surfaces, however, we refer to Klein’s paper already cited in vol. 36 of the Math. Annalen\Fn{Cf. the general definition there (\Go{en-f-II-23}{p. 23}) of \emph{canonical curves} in a space of arbitrary dimension.}.

Returning to the general surface \(F_n\), we now easily see that the differential \(dj\) of an integral \(j\) of the first kind is everywhere finite on \NFolio{II}{495}the surface. If, following I, \Go{en-f-I-543}{p. 543}, we call
\[\frac{dj}{d\zeta}=\varphi(z_1, z_2)\tag{4}\]
a “\emph{form \(\varphi\)}” or a \emph{form of the first kind on \(F_n\)}, a form of this kind can in any case become infinite on \(F_n\) only at branch points, and, generally speaking, at each one to order \((\varkappa-1)\). By (3), the total order to which a form \(\varphi\) becomes infinite on the surface is therefore \(2p-2+2n\). Taking into account the dimension \((-2)\) of \(\varphi\), the valence theorem then gives \((2p-2)\) zeros for \(\varphi\) on \(F_n\). This agrees with the corresponding result in I, \Go{en-f-I-545}{p. 545}.

Of course we can also define the forms of the first kind independently. \emph{Every algebraic form of dimension \((-2)\) on \(F_n\) that has points of discontinuity only at the branch points, and at each of them to order \(<\varkappa\), is a form of the first kind.} There are then necessarily exactly \(p\) linearly independent forms of this kind on \(F_n\), and in terms of them we can represent the integrals of the first kind in the form
\[j=\int\varphi(z_1, z_2)\cdot d\zeta. \tag{5}\]

For the integrals of the \emph{third} kind \(Q_{\xi\eta}^{xy}\), we must keep to the point of view established above, taking each integral to be a function of the \emph{two independently variable points \(x\), \(\xi\)} of the surface. If we denote the differential \(d\zeta\) formed for a particular value \(z\) of the independent variable by \(d\zeta_z\), then for our integrals of the third kind especially we have to distinguish the two “partial” differentials \(\partial\zeta_x\), \(\partial\zeta_\xi\). To get from \(Q_{\xi\eta}^{xy}\) an expression that depends algebraically on both the point \(x\) and the point \(\xi\) of the surface, we must differentiate \emph{twice}, \emph{and we then have in}
\[\frac{\partial^2 Q_{\xi\eta}^{xy}}{\partial\zeta_x\partial\zeta_\xi}\tag{6}\]
\emph{an algebraic form of dimension \((-2)\) depending on the two points \(x\) and \(\xi\) of the surface.}

Let us now examine more closely what sort of form (6) is! With the value of one variable fixed, the form (6), considered as depending on the other point, becomes \(\infty\) to order \((\varkappa-1)\) at each branch point. Apart from that, it can become infinite \emph{only} when the two points \(x\) and \(\xi\) coincide. By \Go{en-2-6-1-s1}{§ 1}, the form (6) then behaves as follows: \NFolio{II}{496}\[\frac{\partial^2 Q_{\xi\eta}^{xy}}{\partial\zeta_x\partial\zeta_\xi}=\frac{1}{(x_1\xi_2-x_2\xi_1)^2}+\cdots,\]
where the omitted terms remain finite when \(x\) and \(\xi\) coincide. This makes it clear that in
\[(x_1\xi_2-x_2\xi_1)^2\frac{\partial^2 Q_{\xi\eta}^{xy}}{\partial\zeta_x\partial\zeta_\xi}=\Psi(x, \xi)\tag{7}\]
we have a \emph{function} that depends algebraically on two points of the surface and has the following properties: \emph{as a function of either point it becomes infinite to order \((\varkappa-1)\) at each branch point, and when the “arguments” \(x\) and \(\xi\) coincide, it vanishes to order two on each of the \(n\) sheets of \(F_n\) except one, where it remains finite.} Since there are no other points of discontinuity, the valence theorem leaves \(2p\) zeros of \(\Psi\) still unknown. Here bear in mind that, by (7) of \Go{en-2-6-1-s2}{§ 2}, the function \(\Psi\) still contains \(p^2\) undetermined constants. Indeed, it corresponds exactly to that formula if we build up the most general function \(\Psi'(x, \xi)\) from any particular \(\Psi(x, \xi)\) in the form
\[\Psi'(x, \xi)=\Psi(x, \xi)+(x_1\xi_2-x_2\xi_1)^2\sum_{i, k}c_{ik}\varphi_i(\xi_1, \xi_2)\cdot\varphi_k(x_1, x_2), \tag{8}\]
which follows directly from (7) of \Go{en-2-6-1-s2}{§ 2} by our present formula (7).

Let us now call each of the functions \(\Psi(z, z')\) of two points \(z\), \(z'\) of \(F_n\) found in this way \emph{a function of the third kind belonging to \(F_n\)}. As we can easily see, \emph{it is completely characterized by the properties just given.} Indeed, conversely it is easy to show that
\[Q_{\xi\eta}^{xy}=\int\limits_\eta^\xi\int\limits_y^x\frac{\Psi(z, z')}{(z_1z_2'-z_2z_1')^2}\cdot d\zeta_z\,d\zeta_{z'}\tag{9}\]
is an integral of the third kind of \(F_n\). This formula, then, gives us \emph{the form-theoretic law of formation for the integrals of the third kind of the surface \(F_n\).}

The integrals of the \emph{second} kind, as we already noted at the end of \Go{en-2-6-1-s1}{§ 1}, fit into the present line of thought simply by differentiating the \(Q_{\xi\eta}^{xy}\) with respect to the point \(\xi\) alone. Indeed,
\[Z_\xi=\frac{\partial Q_{\xi\eta}^{xy}}{\partial\zeta_\xi}\tag{10}\]
is an integral on \(F_n\) with only \emph{one} algebraic point of discontinuity \NFolio{II}{497}of the first order, at \(\xi\). If, to make the distinction clearer, we denote the “parameter” of the integral of the second kind by \(t\) rather than by \(\xi\), \emph{then from \((9)\) we get the following form-theoretic law of formation for the integral \(Z_t\) of the second kind:}
\[Z_t^{xy}=\int\limits_y^x\frac{\Psi(z, t)}{(z_1t_2-z_2t_1)^2}\,d\zeta_z. \tag{11}\]
This integral has dimension \emph{zero} in \(z_1\), \(z_2\), but \emph{it has dimension \((-2)\) in \(t_1\), \(t_2\)}; thus it is not a function but a \emph{form} of the point of discontinuity \(t\).

If (11) is in particular the normal integral of the second kind with parameter \(t\), then (2) of \Go{en-2-6-1-s2}{§ 2} gives its period scheme
\[0, 0, \ldots, 0\,|\,2i\pi\varphi_1(t_1, t_2), \ldots, 2i\pi\varphi_p(t_1, t_2),\]
where the \(\varphi\) are the “\emph{normal}” forms of the first kind. So here we have recovered, in homogeneous form, the results of I, \Go{en-f-I-532}{p. 532}.

\SecHead{\SecMark{2-6-1-s8}{§ 8. Notes on the theory of forms based on a plane curve}}{§ 8.}{Notes on the theory of forms based on a plane curve.}
Among the general approaches of \Go{en-2-6-1-s4}{§ 4}, the case of \(F_n\) that we have just treated was followed by one that took a \emph{plane} curve as the basis for introducing the theory of forms. It is interesting to compare the two and see how far the form-theoretic points of view just developed on \(F_n\) recur when we carry out this approach. Here, however, we consider only the simplest case of all, \emph{in which the plane curve \(C_n\) has no singular points at all.} For this is the only case we will use in our later investigations (in the sixth chapter); for the rest we refer to the works on the subject cited in \Go{en-2-6-1-s4}{§ 4}. We stress from the outset that what follows is somewhat more general in character than the geometers’ treatments that concern us here. This shows up at once in the definition of \emph{integral} forms; and, as will be easy to see, we depart from the geometers’ customary presentation because we follow Riemann more closely.

Let the underlying curve \(C_n\) of order \(n\) be given by the equation:
\[f(x_1, x_2, x_3)=0. \tag{1}\]
\NFolio{II}{498}Every algebraic \emph{function} of the configuration is then a rational homogeneous function of dimension \emph{zero} in the \(x_i\), and accordingly we define \emph{the algebraic forms of our configuration to be the homogeneous rational expressions in the \(x_i\) of arbitrary dimension \(\nu\)}. If such a form is everywhere finite on the curve \(C_n\), we call it an \emph{integral} algebraic form on \(C_n\) and denote it specifically by \(G(x_1, x_2, x_3)\). These include in particular the homogeneous integral rational expressions in the \(x\), which we call \(g(x_1, x_2, x_3)\); but for the moment it is an open question whether or not there are other forms \(G\) besides these \(g\).

To see what this question means in an example, suppose for a moment that the curve \(C_n\) has a double point. On a Riemann surface \(F_m\) onto which we may map \(C_n\), that double point will give \emph{two separate} points \(z_0\), \(z_0'\); now notice that every form \(g(x_1, x_2, x_3)\) takes \emph{equal} values at the two distinct points of our configuration \(C_n\) that coincide at the double point. But it is easy to exhibit forms \(G(x_i)\) that do \emph{not} take equal values at the two points and for that very reason are \emph{not} expressible as forms \(g(x_i)\).

In contrast to this, for our \emph{nonsingular} plane curve \(C_n\) we have the theorem \emph{that all its integral forms \(G(x_i)\) are already supplied by the \(g(x_i)\).} But we will not be able to prove this theorem until we have dealt with a few intermediate matters, which are also important in their own right.

First of all we want to determine the \emph{genus \(p\)} of our configuration. To this end we choose a point in the plane of \(C_n\) with coordinates \(c_1\), \(c_2\), \(c_3\) that must meet the following two conditions: the point \((c_i)\) must not lie on the curve \(C_n\), and in addition no two of the \(n(n-1)\) tangents from \((c_i)\) to the curve are to coincide, a condition easily met. If \((a_i)\) is any second point, we will always abbreviate a determinant of order three such as
\[\begin{vmatrix} x_1, & a_1, & c_1 \\ x_2, & a_2, & c_2 \\ x_3, & a_3, & c_3 \end{vmatrix}\]
by \((x_1, a_2, c_3)\). We can then write the pencil of lines with center \((c_i)\) as
\[(x_1, a_2, c_3)-z\cdot(x_1, b_2, c_3)=0,\tag{2}\]
where the two points \((a_i)\), \((b_i)\) of the coordinate plane \NFolio{II}{499}need only satisfy the condition that they do not lie on a line with \((c_i)\). Conversely,
\[z=\frac{(x_1, a_2, c_3)}{(x_1, b_2, c_3)}\]
gives an \(n\)-valent function on \(C_n\) that maps \(C_n\) onto an \(n\)-sheeted surface \(F_n\). The branch points of this \(F_n\) are the \(n(n-1)\) points of contact of the tangents from \((c_i)\) to \(C_n\), and by our assumption just \emph{two} sheets join at each of these points. \emph{By the usual rules, the genus of our Riemann surface is therefore:}
\[p=\frac{(n-1)(n-2)}{2}. \tag{3}\]
In view of this formula we assume \(n>2\), so as not to have to deal with a configuration of genus \(p=0\).~---

The most remarkable element of the theory of forms based on \(C_n\) is the following \emph{differential expression of dimension \(-(n-3)\)}, which Aronhold\Fn{Berliner Monatsberichte of 1861.} had already given:
\[d\xi=\frac{(c_1, x_2, dx_3)}{c_1\frac{\partial f}{\partial x_1}+c_2\frac{\partial f}{\partial x_2}+c_3\frac{\partial f}{\partial x_3}}, \tag{4}\]
where the \(c\) are the coordinates of any point in the plane of \(C_n\). It is easy to show\Fn{See, for example, Clebsch-Gordan, l. c. p. 1.} \emph{that the value of the differential \(d\xi\) on \(C_n\) is independent of the choice of the point \((c_i)\).} Clearly the denominator of \(d\xi\) vanishes on \(C_n\) \emph{only} at the points of contact of the tangents from \((c_i)\). But these are precisely the zeros of the numerator of \(d\xi\) as well, since it is \emph{only} at these points that the three points \((c_i)\), \((x_i)\), \((x_i+dx_i)\) lie on a straight line. By reasoning in this way we find \emph{that the differential \(d\xi\) of dimension \(-(n-3)\) is “finite and nonzero” throughout \(C_n\)}\Fn{Thus the plane curve \(C_n\) gives a simple example of a “canonical” curve.}.

Now let \(G^{(n-3)}(x_i)\) be any integral algebraic form of dimension \((n-3)\) on \(C_n\). Then \(G^{(n-3)}\cdot d\xi\) will clearly give an everywhere finite differential of dimension \emph{zero} on \(C_n\); we conclude \emph{that
\[j=\int G^{(n-3)}(x_i)\cdot d\xi, \tag{5}\]
taken along the curve \(C_n\), gives an everywhere finite integral, and conversely we easily find that every integral of the first kind can be written in the form \((5)\).} In particular, let us now form the integrals \(j\) corresponding to the \NFolio{II}{500}integral rational forms \(g^{(n-3)}\) and determine how many integrals \(j\) of this kind are linearly independent. Since the general expression \(g^{(n-3)}\) has exactly \(\frac{(n-1)(n-2)}{2}=p\) terms in all, the \(g^{(n-3)}\) already give us \(p\) independent integrals \(j\). But this means: \emph{The integral forms \(G^{(n-3)}\) of dimension \((n-3)\) on \(C_n\) are already exhausted by the \(g^{(n-3)}\) that are integral rational expressions in the \(x_i\)}\Fn{For the construction of integrals of the second and third kinds, see Clebsch-Gordan, l. c. p. 1 ff., and also Clebsch-Lindemann, \emph{Vorles. über Geometrie}, vol. I p. 789 ff.}.

An individual equation \(g^{(n-3)}=0\) is to be interpreted in the plane as a curve \(C_{n-3}\) of order \((n-3)\). Accordingly, when the Riemann–Roch theorem assigns an integer \(\tau\) to any system of \(m\) points on the base curve \(C_n\), the meaning is \emph{that \(\tau\) is the number of linearly independent curves \(C_{n-3}\) that all pass through those \(m\) points of the base curve.} Let us use this at once to count how large \(\tau\) is for the intersection of \(C_n\) with \(x_3^{\nu}=0\), that is, for the system of intersections of \(C_n\) with the coordinate axis \(x_3=0\), counted \(\nu\) times. \emph{For \(\nu>n-3\), of course, we have \(\tau=0\).} But if a curve of order \(<n\) is to pass through the \(n\) points of intersection of \(C_n\) with the \emph{line} \(x_3=0\), it must contain the whole line. We conclude that a \(C_{n-3}\) passing through the \(n\nu\) points of intersection of \(C_n\) and \(x_3^{\nu}=0\) breaks up into the line \(x_3=0\) taken \(\nu\) times and a \(C_{n-\nu-3}\). \emph{Thus for \(\nu\leqq n-3\) the number \(\tau\) we seek is:}
\[\tau=\frac{(n-\nu-2)(n-\nu-1)}{2}.\tag{6}\]

We now return to our integral forms \(G^{(\nu)}\) in general and use the Riemann–Roch theorem to find that the number \(\sigma_\nu\) of linearly independent \(G^{(\nu)}\) for a given dimension \(\nu\) is \(n\nu-p+\tau+1\). Substituting the values found for \(p\) and \(\tau\), we get for \(\nu>n-3\):
\[\sigma_\nu=n\nu-\frac{(n-1)(n-2)}{2}+1,\]
whereas for \(\nu\leqq n-3\) we have:
\[\sigma_\nu=n\nu-\frac{(n-1)(n-2)}{2}+\frac{(n-\nu-1)(n-\nu-2)}{2}+1.\]
A short calculation puts the expressions we have just found for \(\sigma_\nu\) into the forms: \NFolio{II}{501}\[\sigma_\nu=\frac{(\nu+1)(\nu+2)}{2}-\frac{(\nu-n+1)(\nu-n+2)}{2}\text{ for }\nu>n-3\tag{7}\]
and
\[\sigma_\nu=\frac{(\nu+1)(\nu+2)}{2}\text{ for }\nu\leqq n-3.\tag{8}\]
For \(\nu=n-1\) and \(n-2\) both formulas (7) and (8) give the same value; so we can use formula (8) for all \(\nu<n\), leaving (7) only for \(\nu\geqq n\).

On the other hand, for a given \(\nu\) let us form the \(g^{(\nu)}\). The general expression \(g^{(\nu)}\) contains \(\frac{(\nu+1)(\nu+2)}{2}\) independent coefficients. But notice that for \(\nu\geqq n\) a particular expression \(g^{(\nu)}\) always gives the same form on \(C_n\) as
\[g_1^{(\nu)}=g^{(\nu)}+f\cdot g^{(\nu-n)},\tag{9}\]
where \(f\) is the left-hand side of the equation (1) of the curve, while \(g^{(\nu-n)}\) remains an entirely arbitrary expression of dimension \((\nu-n)\). Now since \(g^{(\nu-n)}\) in turn contains \(\frac{(\nu-n+1)(\nu-n+2)}{2}\) coefficients, we can set \(\frac{(\nu-n+1)(\nu-n+2)}{2}\) coefficients in the expression for \(g^{(\nu)}\) in terms of \(x_i\) to arbitrarily chosen values without changing the \emph{form} \(g^{(\nu)}\). Putting this together, we find \emph{that the total number of linearly independent \(g^{(\nu)}\) for a given dimension \(\nu\) is exactly the number \(\sigma_\nu\) given in \((7)\) or \((8)\),} provided we can still show that for two expressions \(g^{(\nu)}\) and \(g_1^{(\nu)}\) representing the same form on the base curve \(f=0\), the identity (9) must hold.

But this last claim becomes obvious once we point out that the equation \(g_1^{(\nu)}-g^{(\nu)}=0\) must either hold identically or represent a \(C_\nu\) that contains \(C_n\) as a component. This makes our earlier theorem evident: \emph{on the nonsingular curve \(C_n\) all the \(G^{(\nu)}\) are already supplied by the \(g^{(\nu)}\)}.

We have given this argument in such detail because it does not appear in this form in the geometers’ usual presentations. The geometers do not start at all, as we do here, with the concept of the most general algebraic function belonging to a configuration, or of the most general everywhere finite integral belonging to it. Instead they start with the integral rational expressions in the \(x_i\) that we called \(g\) and use them to form the integrals:
\[\int g^{(n-3)}(x_i).d\xi,\tag{10}\]
whose number they call \(p\). But afterward they still have to prove separately the invariance \NFolio{II}{502}of the number \(p\) so defined, and that of the integrals (10), under rational transformation. Thus the whole order of the theorems is different in the geometers’ presentation, and in particular some theorems that are hard for them to prove are easy for us here, and conversely.

As an example, the so-called \emph{residuation theorem}\Fn{Cf. the paper by Brill and Noether, \emph{Über die algebraischen Functionen und ihre Anwendung in der Geometrie}, Math. Ann. vol. 7 (1873), often cited in I and fundamental to the geometric foundation of the theorems in question.} is altogether obvious for our \(C_n\). Let us state it as follows: \emph{Suppose we have any two equivalent systems (in the sense of \(\text{I}\) \(\text{p. }562\)) of \(m\) points each on the curve, and suppose the \Sp{first} of them is completed by a further \(\mu\) points of \(C_n\) to the system of zeros of a form \(g_1^{(\nu)}(x_i)\). Then the very same \(\mu\) additional points also complete the \Sp{second} of the two equivalent systems to the system of zeros of a form \(g_2^{(\nu)}(x_i)\) of dimension \(\nu\).} To prove this we need only go back to the \(m\)-valent algebraic function \(w\) whose \(m\) zeros lie at the \(m\) points of the second system, while its points of discontinuity are the \(m\) points of the first system. The product \(g_1^{(\nu)}\cdot w\) is certainly an \emph{integral} form \(G^{(\nu)}\) of dimension \(\nu\), and since all these forms are already supplied by the integral rational \(g^{(\nu)}\), the product \(g_1^{(\nu)}\cdot w\) is itself one of these. But this very form \(g_1^{(\nu)}\cdot w\), which we now call \(g_2^{(\nu)}\), is the one whose existence the residuation theorem asserts.

\SecHead{\SecMark{2-6-1-s9}{§ 9. The prime form P(x, y) and its fundamental properties}}{§ 9.}{The prime form \(P(x, y)\) and its fundamental properties.}
After our excursion into the theory of forms on the ternary basis \(x_1\), \(x_2\), \(x_3\), we return to the surface \(F_n\) and thus to the theory of forms in \(z_1\), \(z_2\). We are now to derive the most important tool for our later investigations, namely Weierstrass’s prime function belonging to the surface \(F_n\), which, however, we will at once turn into the \emph{prime form} \(P(x, y)\) in the way Klein indicated\Fn{Mr. Burkhardt gave a very thorough study of the prime form for hyperelliptic configurations in his \emph{“Beiträgen zur Theorie der hyperelliptischen Sigmafunctionen”}, Math. Ann. vol. 32 (1888).}.

To this end we form the integral of the third kind belonging to \(F_n\) with parameters \(x\), \(y\), without deciding anything more for the moment about the normalization of this integral \(Q_{x, y}\). What is special here is that we choose the limits of integration \NFolio{II}{503}on \(F_n\), the lower in the immediate neighborhood of \(y\) and the upper in that of \(x\), so that we are dealing with the expression \(Q_{x, y}^{x+dx, y+dy}\), where \(dx\) and \(dy\) and the corresponding paths of integration are to tend to zero. Finally we pass from this to the exponential quantity:
\[E(x, y)=\left[e^{Q_{x, y}^{x+dx, y+dy}}\right]_{\lim dx=0, dy=0},\tag{1}\]
and our next task is to show its remarkable properties.

First, we can read off the rule
\[E(y, x)=E(x, y)\tag{2}\]
without difficulty from, for example, (9) \Go{en-f-II-496}{p. 496}. What we note above all is that the properties of \(E(x, y)\) are \emph{invariant} under single-valued transformation of the Riemann surface \(F_n\); indeed the integrals \(Q_{\xi\eta}^{xy}\) of our configuration, with all their properties, are entirely independent of the particular surface \(F_n\) we choose as a basis. If, then, in studying \(E(x, y)\) for individual pairs of points \(x\), \(y\), we assume that neither \(x\) nor \(y\) is a branch point of \(F_n\), this in no way limits the result of our reasoning.

To put the quantity \(E(x, y)\) into a form we can study, we go back to the formula proved on \Go{en-f-II-483}{p. 483}:
\[\sum_{k=0}^{n-1}Q_{\xi, \eta}^{x^{(k)}, y^{(k)}}=\log\frac{(x^{(0)}-\xi)(y^{(0)}-\eta)}{(x^{(0)}-\eta)(y^{(0)}-\xi)},\tag{3}\]
where the \(n\) points \(x^{(0)}\), \(x^{(1)}\), \ldots, \(x^{(n-1)}\) lie one above another on \(F_n\), and so do the \(n\) points \(y^{(0)}\), \ldots, \(y^{(n-1)}\), while the paths of integration are as specified l. c. In (3) now write \(\xi=x\), \(\eta=y\) and then bring the points \(x^{(0)}\), \(y^{(0)}\) on \(F_n\) into the immediate neighborhood of \(x\) and \(y\), respectively, setting in particular \(x^{(0)}=x+dx\), \(y^{(0)}=y+dy\). The points \(x^{(1)}\), \ldots, \(x^{(n-1)}\) are then the \((n-1)\) points of \(F_n\) lying above \(x\), while the \((n-1)\) points \(y^{(1)}\), \ldots, \(y^{(n-1)}\) lie above \(y\). Formula (3) then gives at once:
\[Q_{x, y}^{x+dx, y+dy}+\sum_{k=1}^{n-1}Q_{x, y}^{x^{(k)}, y^{(k)}}=\log\left[\frac{-d\zeta_xd\zeta_y}{(x_1y_2-x_2y_1)^2}\right],\tag{4}\]
where on the right we have gone straight to homogeneous notation. This in turn gives us the following representation of \(E(x, y)\): \NFolio{II}{504}\[E(x, y)=-\frac{d\zeta_xd\zeta_y}{(x_1y_2-x_2y_1)^2}\cdot e^{-\sum_{k=1}^{n-1}Q_{x, y}^{x^{(k)}, y^{(k)}}},\tag{5}\]
and we now have to look more closely at the individual terms on the right.

First, in the numerator on the right of (5) we have the product of the two differentials \(d\zeta_x\), \(d\zeta_y\), which are finite and nonvanishing in the above sense for all pairs of points \(x\), \(y\) under consideration. We have assumed only that the points \(x\) and \(y\) are not branch points of \(F_n\); but, as we just explained, since the quantity \(E(x, y)\) is invariant under rational transformation, this assumption in no way restricts the results we are about to derive. --- The denominator in (5) and the exponential factor are always finite and nonzero if the point \(x\) neither coincides with \(y\) nor lies above it on \(F_n\). If the latter case occurs, that is, if the points \(x\) and \(y\) lie exactly one above the other on different sheets of \(F_n\), one of the points \(x^{(k)}\) coincides with \(y\) and one of the points \(y^{(k)}\) with \(x\). Of the \((n-1)\) integrals \(Q\) in the exponent in (5), then, \((n-3)\) remain finite, while by \Go{en-2-6-1-s1}{§ 1} each of the other two becomes infinite like \(-\log(x-y)\). The exponential factor itself will therefore vanish like \((x-y)^2\), that is, to exactly the same order as the denominator in (5), so that \(E(x, y)\) itself remains \emph{finite and nonzero}. The only case left is that the points \(x\) and \(y\) coincide on \(F_n\). If they do, all the integrals in the exponent in (5) vanish individually, so that
\[E(x, y)=\frac{-d\zeta_x^2}{(x_1y_2-x_2y_1)^2},\tag{6}\]
where the denominator thus vanishes algebraically to order \emph{two}.

We can at once carry over to differentials of the second order the language we agreed above to use for the vanishing and becoming infinite of differentials of the first order. The result is: \emph{\(E(x, y)\) is a differential of the second order depending on two points \(x\), \(y\) of \(F_n\), and it is everywhere nonzero. It is also always finite except when the two points \(x\), \(y\) coincide, when \(E(x, y)\) becomes infinite to order two.} If we like, we can now easily confirm directly from (5) that this rule really holds at the branch points of \(F_n\) as well. Indeed, the exponential factor in (5) becomes \(\infty\) to order \((\varkappa-1)\) at a branch point and compensates \NFolio{II}{505}exactly for the vanishing to order \((\varkappa-1)\) of \(d\zeta_x\) or \(d\zeta_y\), and so on.

To get back to a finite quantity on the surface \(F_n\), we multiply the product \(-d\zeta_xd\zeta_y\) by the reciprocal of \(E\). But for simplicity let us at once use the normal integral \(\Pi\) of the third kind in place of the general \(Q\)\Fn{The cited works of Messrs. Klein and Burkhardt make no use of this particular choice of prime form. Accordingly, the notation \(\Omega(x, y)\) used in these works denotes the general prime form, as opposed to the “transcendentally normalized” prime form given by \(P(x, y)\), which we are about to introduce in the text.}, and so form the expression:
\[-d\zeta_xd\zeta_ye^{-\Pi_{x, y}^{x+dx, y+dy}},\quad\lim dx=0, dy=0.\tag{7}\]
Of the properties of this expression, which follow at once from those of its three factors, for now we stress only that it vanishes algebraically to order \emph{two} when the two points \(x\), \(y\) coincide, that it \emph{nowhere becomes discontinuous}, and that its only other zeros are those given in the familiar way by the factors \(d\zeta_x\), \(d\zeta_y\), which depend on the point \(x\) or \(y\) alone. In view of this we decide to take the square root of (7) as well. This brings us to the form \(P(x_1, x_2 | y_1, y_2)\), or \(P(x, y)\) for short, which from now on we call \emph{the prime form belonging to the surface \(F_n\)}. Its definition is thus given by:
\[P(x, y)=\sqrt{-d\zeta_xd\zeta_y\cdot e^{-\Pi_{x, y}^{x+dx, y+dy}}},\quad\lim dx=0, dy=0,\tag{8}\]
and we may also note in passing that (5) gives the representation:
\[P(x, y)=(x_1y_2-x_2y_1)e^{\frac{1}{2}\sum_{k=1}^{n-1}\Pi_{x, y}^{x^{(k)}, y^{(k)}}}.\tag{9}\]

From what we have done so far, then, the fundamental properties of the prime form are these:

1) \emph{It is an analytic, but no longer algebraic, form on the surface, depending on two points of \(F_n\) and of dimension \(+1\) in each set of variables.}

2) \emph{It is everywhere finite and continuous on the surface.}

3) \emph{It vanishes algebraically to order \Sp{one} on \(F_n\) if \(x\) and \(y\) coincide; besides this, as a function of one argument \(x\) or \(y\), it vanishes to order \(\frac{1}{2}(\varkappa-1)\) at each branch point, \NFolio{II}{506}quite independently of where the other argument \(y\) or \(x\) lies}\Fn{In the latter case, of course, the orders of vanishing add if \(x\) and \(y\) are both branch points of the surface \(F_n\).}. \emph{There are no other zeros.}

4) \emph{If there are \Sp{even} numbers among the \(\varkappa\), the individual prime form \(P(x, y)\) will be branched on \(F_n\) at the corresponding branch points. But it is clear that both the product and the quotient of two prime forms \(P(x, y^{(1)})\) and \(P(x, y^{(2)})\), with the points \(y^{(1)}\), \(y^{(2)}\) specified, are again everywhere unbranched on \(F_n\).} It is combinations of prime forms of this sort that will chiefly concern us later.

\SecHead{\SecMark{2-6-1-s10}{§ 10. Continuation: periodicity properties of the prime form; its relation to the ϑ-functions}}{§ 10.}{Continuation: periodicity properties of the prime form; its relation to the \(\vartheta\)-functions.}
To determine the periodicity properties of the prime form \(P(x, y)\), let us first fix \(y\) somewhere on the surface and let \(x\) trace the \(2p\) elementary period paths \(a_i\), \(b_i\) of the canonical system one after another, so that we can observe what \(P(x, y)\) does in each case. This clearly depends essentially only on the exponential factor:
\[E(x, y)=e^{\Pi_{x, y}^{x+dx, y+dy}},\tag{1}\]
and here we must move the “argument” \(x+dx\) and the “parameter” \(x\), close behind one another, along the period path in question.

But, as is easy to infer from the properties of integrals of the third kind, we will reach exactly the same result if we first move the argument \(x\) along the period path with the parameter \(x\) unchanged, and then let the parameter \(x\) trace the same path while the argument remains fixed. This lets us apply the formulas we worked out in \Go{en-2-6-1-s1}{§§ 1}, 2, and the theorem on the interchangeability of parameter and argument will be especially useful here.

If the \emph{argument} \(x\) traces the path \(a_i\), then by (2) \Go{en-f-II-479}{p. 479} the integral \(\Pi\) in the exponent in (1) changes to:
\[\Pi'=\Pi+2i\pi j_i^{xy},\tag{2}\]
provided we have chosen the right direction along \(a_i\). Now instead of letting the \emph{parameter} \(x\) trace the path \(a_i\) in \(\Pi'\), we use the fact that \(\Pi'\) allows us to interchange \NFolio{II}{507}parameter and argument. For that very reason we get the correct final value \(\Pi''\) if, in \(\Pi'\), that is, in \(\Pi+2i\pi j_i^{xy}\), we take the argument \(x\) along the path \(a_i\) once more. For this, (2) \Go{en-f-II-479}{p. 479} and I, \Go{en-f-I-530}{p. 530} give us the formulas we need, and clearly we get:
\[\Pi''=\Pi+4i\pi\left(j_i^{xy}+\frac{\tau_{ii}}{2}\right).\tag{3}\]
An analogous discussion of the path \(b_i\) shows that \(\Pi\) returns to its initial value at the end of the path. Returning to the exponential quantity (1), we get the formula:
\[E'(x, y)=e^{4i\pi\left(j_i^{xy}+\frac{\tau_{ii}}{2}\right)}\cdot E(x, y),\tag{4}\]
if the point \(x\) traces the path \(a_i\), whereas \(E\) goes straight back to itself if \(x\) goes along the path \(b_i\).

In going from \(E(x, y)\) back to the prime form itself, we have to specify in addition that not only is the point \(x\) to return to its starting position after tracing the period path, but the homogeneous variables \(x_1\), \(x_2\) are also to return to their original values. Then (4) together with (8) \Go{en-2-6-1-s9}{§ 9} gives us the result: \emph{If \(x\) traces the period path \(a_i\), then \(P(x, y)\) goes over into:}
\[P'(x, y)=\pm e^{-2i\pi\left(j_i^{xy}+\frac{\tau_{ii}}{2}\right)}P(x, y);\tag{5}\]
\emph{if \(x\) traces the path \(b_i\), then \(P\) returns to itself up to a possible change of sign:}
\[P'(x, y)=\pm P(x, y).\tag{6}\]
This gives us the periodic character of the prime form as far as we will use it.

We had to leave the sign on the right of (5) and (6) undecided. But from the properties of the prime form derived in the preceding section, the sign is uniquely determined in each case, as long as we specify not only the period path of \(x\) but also the closed path that the values of one of the homogeneous variables, say \(x_1\), are to trace along it. What we want to keep in mind above all for later is \emph{that this sign is clearly quite independent of the particular position of \(y\).} For that very reason the sign will always be the same for two prime forms \(P(x, y^{(1)})\) and \(P(x, y^{(2)})\), provided only that \(x\) (or, in coordinates, \(x_1\), \(x_2\)) traces the same path in both prime forms.

\NFolio{II}{508}We can now say at once what change \(P(x, y)\) undergoes if \(y\) traces a period path while \(x\) stays fixed. For from formulas (2) and (9) of the preceding section we easily get:
\[P(y, x)=-P(x, y).\tag{7}\]
So if \(y\) traces the path \(a_i\) while \(x\) stays fixed, it follows from (5) that:
\[P'(x, y)=\pm e^{2i\pi\left(j_i^{xy}-\frac{\tau_{ii}}{2}\right)}P(x, y),\tag{8}\]
whereas on tracing a path \(b_i\) the form \(P\) returns to itself apart from a possible change of sign.~---

It is interesting to consider what becomes of the prime form \emph{when the genus of the Riemann surface is \(p=0\).} But here let us take \(z\) itself as the corresponding principal function. Then from formula (9) \Go{en-f-II-505}{p. 505} we find \emph{that the corresponding prime form is:}
\[P(x, y)=x_1y_2-x_2y_1,\tag{9}\]
an expression that indeed makes the properties of the prime form immediately evident.

For configurations of \emph{genus} \(p=1\), too, we will depart a little from the general approach. Here, instead of the differential \(d\zeta_z\) that vanishes at the branch points, we prefer to use the differential \(dj_z\) that is everywhere finite and nonvanishing on the surface, where \(j\) is the corresponding integral of the first kind. Thus on a surface with \(p=1\) we will work with the \emph{prime function:}
\[P(x, y)=\sqrt{-dj_xdj_ye^{-\Pi_{x, y}^{x+dx, y+dy}}}.\tag{10}\]
To make contact with our earlier notation for \(p=1\), let us put, with \(y\) fixed:
\[j^{xy}=\frac{u}{\omega_2},\quad\tau=\omega.\]
Then formulas (5) and (6) give:
\[P'=\pm e^{-\left(\frac{2u}{\omega_2}+\omega\right)\pi i}P,\quad P'=\pm P,\]
and up to the sign, which we cannot yet determine, these are the same formulas that describe how the function \(\vartheta_1\left(\frac{\pi u}{\omega_2}, r\right)\) behaves along period paths (cf. I, \Go{en-f-I-161}{p. 161}). Moreover, here, for \(p=1\), \(P(x, y)\) is a \emph{function} on \(F_n\), \NFolio{II}{509}with just a single zero of first order on that surface, at \(u=0\). \emph{This gives the identity:}
\[P(x, y)=c\cdot\vartheta_1\left(\frac{\pi u}{\omega_2}, r\right),\tag{11}\]
\emph{where \(c\) is a number independent of \(u\) that we leave undetermined.}

The connection we have just found between the prime form and the function \(\vartheta_1\) in the case \(p=1\) suggests an interesting approach for \(p>1\) as well. When \(p>1\), just as when \(p=1\), we pass from the differential \(d\zeta\) to the differential of an integral of the first kind by multiplying \(d\zeta\) by the corresponding form \(\varphi\). But bear in mind that each \(\varphi\) has \((2p-2)\) movable zeros on \(F_n\). If, then, following the expression (8) \Go{en-f-II-505}{p. 505} for the prime form, we were to introduce a factor \(\sqrt{\varphi_x}\), the product would have to be branched at certain \(2p-2\) points of \(F_n\). So we decide to use only forms \(\varphi\) \emph{whose \(2p-2\) movable zeros coincide in pairs at \((p-1)\) points of the surface.} From the theory of \emph{division by two} of the Abelian functions of our configuration\Fn{Cf. Clebsch-Gordan, l. c. p. 264.}, it follows that there are \(2^{p-1}(2^p-1)\) particular forms \(\varphi\) of this kind. In the space \(R_{p-1}\) of the normal curve of the \(\varphi\) (cf. I, \Go{en-f-I-569}{p. 569}), these special forms \(\varphi\) would give planes that touch the normal curve wherever they meet it; for \(p=3\), for example, we get the 28 bitangents of the plane curve of order four. For this very reason those \(2^{p-1}(2^p-1)\) different forms \(\varphi\) are also sometimes called \emph{contact forms} \(\varphi\) of the surface \(F_n\).

Now choose one of the \(2^{p-1}(2^p-1)\) forms \(\varphi_z\) and form the expression \(\sqrt{\varphi_x\varphi_y}\cdot P(x, y)\). To begin with, it is of dimension zero both in \(x_1\), \(x_2\) and in \(y_1\), \(y_2\); it therefore gives a \emph{function} on the surface depending on two points and sharing the periodic behavior of the prime form. At the branch points our combination \(\sqrt{\varphi_x\varphi_y}\cdot P(x, y)\) remains finite and nonvanishing, and it is continuous on the whole surface as well. But besides the zero \(x=y\), when one argument \(x\) or \(y\) stays fixed, the other, taken as variable, has certain \((p-1)\) fixed zeros of first order on \(F_n\), namely the zeros of the contact form \(\varphi\) we chose a moment ago. --- And now the interesting thing is that in the expression of dimension zero \(\sqrt{\varphi_x\varphi_y}\cdot P(x, y)\), apart from a factor \(c\) independent of \(x\) and \(y\) \NFolio{II}{510}(which we again leave undetermined), we \emph{are looking directly at one of those \(2^{p-1}(2^p-1)\) theta functions of odd characteristic:}
\[\vartheta\left(\int\limits_y^xdj_1, \cdots, \int\limits_y^xdj_p\right)=c\cdot\sqrt{\varphi_x\varphi_y}\cdot P(x, y).\FnM\tag{12}\]\FnT{On theta functions and their relation to algebraic functions, see, besides Riemann’s paper on the theory of Abelian functions, his paper on the vanishing of the \(\vartheta\)-functions in Crelle’s Journal vol. 65 (1865), or collected works p. 198 ff. Also relevant here are again Clebsch-Gordan, \emph{Abel'sche Functionen}, and, following that, the corresponding parts of Clebsch-Lindemann, \emph{Vorlesungen über Geometrie}, as well as Weber’s \emph{“Theorie der Abel'schen Functionen vom Geschlechte \(p=3\)”}, Berlin (1876), for the case of genus \(p=3\). For an introductory book we might mention the work, often cited in vol. I, by Neumann on Riemann’s theory of Abelian integrals, p. 322 ff.}

We have carried this discussion only far enough to make contact with the usual tool of theta functions. In what we do next, however, we will always use only the prime form itself. The prime form \(P(x, y)\) gives us the part that the \(2^{p-1}(2^p-1)\) odd theta functions of \(F_n\) have in common, and it alone matters from here on. Indeed, the \((p-1)\) “fixed” zeros that \(\vartheta\left(\int\limits_y^x\right)\) has as a function of \(x\) on the surface are quite irrelevant to every use of theta functions that concerns us from now on; rather, all they do is make the argument less transparent now and then.

\SecHead{\SecMark{2-6-1-s11}{§ 11. Representation of the algebraic functions and integrals of Fₙ by the prime form}}{§ 11.}{Representation of the algebraic functions and integrals of \(F_n\) by the prime form.}
The central place that Weierstrass’s prime function occupies in the theory of algebraic configurations comes from the fact that it lets us write the other functions of a given configuration in an especially clear form. As we turn to these matters, we at once take up the theory of forms again; our first use of the prime \emph{form} will be to \emph{represent the algebraic functions} of the surface by it. Let \(w\) then be an \(m\)-valent algebraic function on \(F_n\) whose zeros are at \(z=x_1\), \(x_2\), \ldots, \(x_m\) and whose points of discontinuity are at \(z=y_1\), \(y_2\), \ldots, \(y_m\) (where of course by \(x_1\), \(x_2\), \(y_1\), \(y_2\) \NFolio{II}{511}we do not for the moment mean the homogeneous variables). Now form the quotient of prime forms:
\[\frac{P(z, x_1)P(z, x_2)\cdots P(z, x_m)}{P(z, y_1)P(z, y_2)\cdots P(z, y_m)},\tag{1}\]
and study it as a function of \(z\) on \(F_n\). Since numerator and denominator have the same number of factors, we are dealing, first of all, with a \emph{function} on \(F_n\), and clearly it vanishes and becomes discontinuous in just the same way as \(w\). Along the period path \(b_i\) the quotient (1) returns to its original value; along the path \(a_i\), on the other hand, it returns to itself up to the factor:
\[e^{-2i\pi\left(\sum\limits_kj_i^{z, x_k}-\sum\limits_kj_i^{z, y_k}\right)}=e^{2i\pi\sum\limits_kj_i^{x_ky_k}},\]
and by Abel’s theorem (5) \Go{en-f-II-483}{p. 483} this factor too is identically 1. The quotient (1) is thus single-valued on \(F_n\), and so it represents the function \(w\) up to a constant factor. \emph{An \(m\)-valent algebraic function \(w\) on \(F_n\) with zeros \(x_1\), \ldots, \(x_m\) and points of discontinuity \(y_1\), \ldots, \(y_m\) can be represented by the prime form as follows:}
\[w=c\cdot\frac{P(z, x_1)\cdots P(z, x_m)}{P(z, y_1)\cdots P(z, y_m)},\tag{2}\]
\emph{where \(c\) is a number independent of \(z\).}

By (11) \Go{en-2-6-1-s10}{§ 10}, this formula (2) includes the representation of doubly periodic functions of degree \(m\) by the function \(\sigma(u)\) or \(\vartheta_1\left(\frac{\pi u}{\omega_2}\right)\) that we discussed in I, \Go{en-f-I-157}{p. 157}. And in the lowest case, by (9) \Go{en-2-6-1-s10}{§ 10}, (2) gives us for \(p=0\) the rational representation of any algebraic function on a surface with \(p=0\) in terms of a corresponding principal function. Formula (2) is thus also a generalization of these very familiar representations for surfaces of genus \(p=0\) and \(p=1\) to the cases \(p>1\); and (2) also makes it clear why we use the name “prime form”\Fn{For the representation of algebraic \emph{forms} on the surface by the prime form, see Klein, Math. Annalen vol. 36 p. 14 ff.}.

Above all, it is of interest to note also the following \emph{representation of the normal integral of the third kind by the prime form:}
\[\Pi_{\xi, \eta}^{x, y}=\log\frac{P(x, \xi)P(y, \eta)}{P(x, \eta)P(y, \xi)}.\tag{3}\]
The proof of this formula comes \NFolio{II}{512}from the fact that we can at once identify all the characteristic properties of the integral \(\Pi_{\xi, \eta}^{x, y}\) in the expression on the right of (3), as is easy to see in detail. Formula (3) is important \emph{because we can in a sense view the defining equation \((8)\) p. \(505\) of the prime form as the inverse of \((3)\).} For if we take \(\xi\) in the immediate neighborhood of \(x\) and \(\eta\) in that of \(y\), then \(\xi=x+dx\), \(\eta=y+dy\) and hence \(P(x, \xi)=d\zeta_x\), \(P(y, \eta)=d\zeta_y\). Taking (7) \Go{en-f-II-508}{p. 508} into account, we thus get from (3):
\[\Pi_{x, y}^{x+dx, y+dy}=\log\left[\frac{-d\zeta_xd\zeta_y}{P^2(x, y)}\right],\]
from which the defining equation of the prime form at once follows again.

From (3) we can also get the representation of the normal integral of the \emph{second} kind:
\[Z_t^{x, y}=\frac{d}{dt}\log\frac{P(x, t)}{P(y, t)};\tag{4}\]
but we will not spend any more time on it\Fn{Finally, one can also relate the integrals of the \emph{first} kind to the prime form by making use of its periodicity properties for this purpose. The prime form thus appears as the common source of all the functions ordinarily considered on the Riemann surface; but we will go no further into this way of looking at it, which Weierstrass developed on several occasions in his lectures.}.

\SecHead{\SecMark{2-6-1-s12}{§ 12. On the inversion problem and its solution}}{§ 12.}{On the inversion problem and its solution.}
We have a second use for the prime form in discussing the \emph{inversion problem}, which we want to consider here far enough to show that it can be solved in general\Fn{For the inversion problem, cf. Jacobi’s original paper in vol. 13 of Crelle’s Journal (1835), and then the works of Clebsch-Gordan, Clebsch-Lindemann, Weber and Neumann already named on \Go{en-f-II-510}{p. 510} in connection with theta functions. We will return in the text to what Weierstrass did on the subject (in his lectures, as well as in Crelle’s Journal vol. 47 (1854)).}. This problem, which in the case of genus \(p=1\) leads in the familiar way to the introduction of doubly periodic functions, we formulate for our arbitrary Riemann surface \(F_n\) of genus \(p\) by means of the \(p\) equations:
\[\int\limits_{c_1}^{x_1}dj_i+\int\limits_{c_2}^{x_2}dj_i+\cdots+\int\limits_{c_m}^{x_m}dj_i=C_i,\quad i=1, 2, \cdots, p.\tag{1}\]
Here let \(j_1\), \ldots, \(j_p\) be a system of independent integrals of the first \NFolio{II}{513}kind, say our normal integrals; let \(c_1\), \ldots, \(c_m\) be certain \(m\) points chosen arbitrarily on the surface \(F_n\); and finally let \(C_1\), \ldots, \(C_p\) be any \(p\) finite quantities. Our problem, then, is \emph{to determine from the \(p\) equations \((1)\) a system of \(m\) points \(x_1\), \ldots, \(x_m\) on the surface \(F_n\) such that equations \((1)\) are satisfied.}

Suppose first that a solution \(x_1\), \ldots, \(x_m\) exists. It is then evident at once \emph{that every system of points \(x_1'\), \ldots, \(x_m'\) on \(F_n\) equivalent to \(x_1\), \ldots, \(x_m\) also gives a solution of \((1)\).} Indeed, by Abel’s theorem we have:
\[\int\limits_{x_1}^{x_1'}dj_i+\int\limits_{x_2}^{x_2'}dj_i+\cdots+\int\limits_{x_m}^{x_m'}dj_i=0,\tag{2}\]
so the \(p\) equations (1) are satisfied for the system \(x_1'\), \ldots, \(x_m'\) if they hold for \(x_1\), \ldots, \(x_m\).

The theorem we have just found has a converse as well: \emph{If \(x_1\), \ldots, \(x_m\) and \(x_1'\), \ldots, \(x_m'\) are two solutions of \((1)\), then these two systems of points on \(F_n\) are equivalent.} We can now show this by means of the prime form, through the so-called converse of Abel’s theorem (2). In fact, subtracting the equations (1) for the two given solutions gives us the \(p\) equations (2) of Abel’s theorem for our two systems. For that very reason
\[\frac{P(z, x_1)\cdots P(z, x_m)}{P(z, x_1')\cdots P(z, x_m')}\tag{3}\]
is single-valued on \(F_n\), since when \(z\) follows period paths the numerator and denominator in (3) acquire the same exponential factor each time by the equations (2). Thus in (3) we have (since no essential singularities occur) an \(m\)-valent algebraic function with zeros \(x_1\), \ldots, \(x_m\) and points of discontinuity \(x_1'\), \ldots, \(x_m'\), so that these two systems of points are indeed equivalent.

As things stand, provided there is \emph{one} solution of (1) at all, the Riemann–Roch theorem at once gives us the set of all solutions: \emph{it consists simply of the \(\infty^{m-p+\tau}\) systems of points equivalent to that first system.}

Our discussion now turns, then, to whether (1) has even \emph{one} solution. Here we must note, however, that for \(m<p\), the \(C_i\) must in any event satisfy conditions if a solution is to exist. Just how things stand in this respect is outside our present \NFolio{II}{514}discussion, and for that reason we assume \(m\geqq p\). \emph{For \(m=p\) we will shortly be able to show that the inversion problem has a solution. But this also proves solvability for every case \(m>p\);} for if \(m>p\) we need only take, say,
\[x_{p+1}=c_{p+1}, \cdots, x_m=c_m\]
and determine \(x_1\), \ldots, \(x_p\) by the rules for the case \(m=p\).

We will now prove that a solution \(x_1\), \ldots, \(x_m\) of the inversion problem (1) exists for \(m=p\), using an argument of Weierstrass that we will set out in a moment, following the power series expansion to be given in (4). In this deduction we will have to assume that the \(p\) points \(c_1\), \ldots, \(c_p\) of \(F_n\) do not form a special system of points in the sense of I, \Go{en-f-I-552}{p. 552}, that is, that no form \(\varphi\) vanishes at all these \(p\) points at once. But if this should happen at the given points \(c_1\), \ldots, \(c_p\) in (1), replace them by a system \(c_1'\), \ldots, \(c_p'\) that is not a special system of points and write accordingly:
\[C_i'=C_i+\int\limits_{c_1'}^{c_1}dj_i+\cdots+\int\limits_{c_p'}^{c_p}dj_i.\]
Any solution of the inversion problem thus formulated,
\[\sum_{k=1}^p\int\limits_{c_k'}^{x_k}dj_i=C_i',\quad i=1, 2, \cdots, p,\]
will then also be a solution of problem (1) without any further work. And we can see at once from the normal curve of the \(\varphi\) in the space \(R_{p-1}\) that there do exist systems of \(p\) points \(c\) that are not special systems of points. A “plane” in this space can be determined by \((p-1)\) points, and \(p\) points of the curve do not in general lie in a plane, since otherwise the normal curve of the \(\varphi\) would not lie “properly” in \(R_{p-1}\).

Now mark off \(p\) \emph{finite} regions around the \(p\) points \(c_1\), \ldots, \(c_p\) of the surface, and let \(\xi_k\) denote a variable point in the \(k\)th of them. The integral \(j_i^{\xi_k, c_k}\) has the following power series expansion near \(c_k\):
\[j_i^{\xi_k, c_k}=a_1^{(i, k)}(\xi_k-c_k)+a_2^{(i, k)}(\xi_k-c_k)^2+\cdots,\tag{4}\]
and we can choose this \emph{finite} region small enough that the \(p\) power series expansions \NFolio{II}{515}(4), for \(i=1\), \(2\), \(\cdots\), \(p\), converge everywhere within it\Fn{For the meaning of the expansion variables \((\xi-c)\) we must keep to the convention in I, \Go{en-f-I-497}{p. 497} ff.}. Now here --- and this is an essential point in our argument --- the determinant \(|a_1^{(i, k)}|\) of order \(p\) is nonzero. We owe this very fact to our agreement that \(c_1\), \ldots, \(c_p\) are not to form a special system of points, as is easy to check in detail.

Now let us form the \(p\) sums of integrals (1) for \(m=p\) and \(x_k=\xi_k\). The absolute values of these sums can certainly not exceed certain finite bounds. With this in mind we set up the equations:
\[\int\limits_{c_1}^{\xi_1}dj_i+\cdots+\int\limits_{c_p}^{\xi_p}dj_i=D_i,\quad i=1, 2, \cdots, p,\tag{5}\]
with
\[D_i=-\frac{C_i}{m},\tag{6}\]
where \(m\) is to be a sufficiently large positive integer. In this way we can make the absolute value of each \(D_i\) fall within the range just described for our sums of integrals in the \(\xi_k\).

To solve the special inversion problem (5) first, we substitute the expansions (4) and get the \(p\) equations:
\[\sum_{k=1}^p[a_1^{(i, k)}(\xi_k-c_k)+a_2^{(i, k)}(\xi_k-c_k)^2+\cdots]=D_i,\tag{7}\]
for \(i=1\), \(2\), \ldots, \(p\). Since the determinant satisfies \(|a_1^{(i, k)}|\gtrless 0\), theorems on series allow us to invert this system of equations and expand the \(p\) quantities \((\xi_k-c_k)\) in power series:
\[\xi_k-c_k=\mathfrak{P}_k(D_1, D_2, \cdots, D_p),\tag{8}\]
which can be shown to converge \emph{if the absolute values of \(D_1\), \(D_2\), \ldots, \(D_p\) do not exceed certain \(p\) finite nonzero numbers.} Whatever particular values may be given for the \(C_i\), then, as long as \(m\) has been chosen sufficiently large as a finite positive integer, we have indeed found in
\[\xi_k=c_k+\mathfrak{P}_k(D_1, D_2, \cdots, D_p)\tag{9}\]
a \emph{solution system for the special inversion problem} (5).

With this result in hand, we can bring our inquiry to a close by an argument used on several other occasions\Fn{See, for example, Clebsch-Gordan, l. c. p. 137.}, \NFolio{II}{516}which rests on constructing an algebraic function with prescribed points of discontinuity and with some of its zeros fixed. To use the representation by integrals of the second kind derived in I, \Go{en-f-I-540}{p. 540} for the function we want here, let \(d_1\), \(d_2\), \ldots, \(d_{p(m+1)}\) be any system of points equivalent to the system \(c_1\), \ldots, \(c_p\) counted \((m+1)\) times; no two of the points \(d\) are to coincide. The most general \(p(m+1)\)-valent algebraic function \(w\) on \(F_n\) that becomes infinite to first order at each of the points \(d\) of the surface can then be written, by I, l. c., in the form:
\[w=\alpha_0+\alpha_1Z_{d_1}+\alpha_2Z_{d_2}+\cdots+\alpha_{p(m+1)}Z_{d_{p(m+1)}},\tag{10}\]
and by the Riemann–Roch theorem there are exactly \(p\) linear conditions on the coefficients \(\alpha\), so that \((mp+1)\) coefficients remain undetermined. If we now require \(mp\) zeros of \(w\) on \(F_n\) to have particular positions, this entails \(mp\) further linear conditions on the \(\alpha\). It does not matter whether these zeros are all distinct or whether any number of them coincide. It is easy to see, though, that in the latter case we have to take higher powers, as well as the constant terms, of the series expansions of the \(Z\) into account in the calculation.

We now take the \(mp\) zeros to be prescribed to be the system of points \(\xi_k\) calculated in (9), taken \(m\) times. It may be that this determines the ratios of the coefficients \(\alpha\) uniquely; but it may also be that the \(mp\) linear conditions are not independent of one another, in which case we choose a particular \(w\) among the possibilities. The resulting function \(w\) will then have a further \(p\) zeros on \(F_n\), and we call these points \(x_1\), \(x_2\), \ldots, \(x_p\). By \emph{Abel’s theorem} we then have the \(p\) equations:
\[\sum_{k=1}^pm\int\limits_{c_k}^{\xi_k}dj_i+\sum_{k=1}^p\int\limits_{c_k}^{x_k}dj_i=0.\tag{11}\]
For indeed, by the existence of that function \(w\), the \(p(m+1)\) upper limits in (11) form a system of points equivalent to the system \(c_1\), \ldots, \(c_p\) counted \((m+1)\) times. In (11) we have made use at once of a very particular pairing of the points of the two systems; but notice that a change \NFolio{II}{517}in this pairing alters the \(p\) sums of integrals (11) only by a system of simultaneous periods, which we can cancel again by suitably choosing, say, the path of integration from \(c_1\) to \(x_1\).

Finally, in (11) substitute for the first sum its value from (5) and (6), and we find:
\[\sum_{k=1}^p\int\limits_{c_k}^{x_k}dj_i=C_i,\quad i=1, 2, \cdots, p,\tag{12}\]
\emph{so that the system of points \(x_1\), \(x_2\), \ldots, \(x_p\) does indeed give the solution we sought to the inversion problem \((1)\) for \(m=p\).} Thus the problem before us really is solved to the extent we proposed above.

\ShortRule
A question that now arises directly out of the various points of view of this chapter is how we might apply and develop them in the theory of modular forms. But, as we have already indicated in passing, we cannot take up this question until the chapter after next, since we first have to carry our general discussion of function theory further in another direction.

\clearpage
\UnitStart{2-6-2}{3}{VI, 2. General theory of algebraic correspondences and the correspondence principle}{4}
\NFolio{II}{518}\ChapNo{Chapter 2.}\ChapTitle{General theory of algebraic correspondences and the correspondence principle.}
So that we can later deal successfully with the particular correspondences of transformation theory within the theory of moduli, we first take a closer look here at the general theory of algebraic correspondences as it has taken shape, especially in recent years.

The theory of correspondences studies how points on algebraic curves correspond according to analytic laws, as we had occasion to see in our particular examples of modular correspondences, discussed earlier (\Go{en-f-II-156}{p. 156}). The theory of correspondences grew out of the thinking of the geometers. Indeed, it was Chasles\Fn{See the Comptes rendus of the Paris Academy for June 27, 1864.} who, around 1864, first made specific investigations of such correspondences on algebraic curves and who, within the very narrow scope of his inquiry by our standards, formulated the theorem we shall come to know as the “correspondence principle.” The restriction in Chasles’s investigation was that the genus \(p\) of the base curve on which the correspondences are considered is zero. The extension of this correspondence principle to curves of higher genus was then given without proof by Mr. Cayley\Fn{\emph{On the correspondence of two points on a curve}, Proceedings of the London mathematical society (1866); \emph{Second memoir on the curves, which satisfy given conditions}, Philosophical transactions (1868).} and later proved by Mr. Brill\Fn{\emph{Über Entsprechen von Punktsystemen auf einer Curve}, Math. Ann. vol. 6 (1873); \emph{Über die Correspondenzformel}, Math. Ann. vol. 7 (1874). Mr. Brill later returned to the theory of correspondences in two papers in Math. Ann. vol. 31 (1887) and vol. 36 (1890). Cf. also the recent paper by Zeuthen in vol. 40 of the Mathem. Annalen (1892), where many other references can be found.}.

\NFolio{II}{519}Yet at the stage the theory of correspondences had now reached\Fn{Of which the often cited Vorlesungen über Geometrie by Clebsch-Lindemann in particular give a wide-ranging account.}, a special class of algebraic correspondences on particular algebraic curves still eluded understanding, and it was left to Riemann’s methods to give a complete account of the whole field of algebraic correspondences. The credit for taking this decisive step in the theory of correspondences belongs to Mr. Hurwitz\Fn{\emph{Über algebraische Correspondenzen und das verallgemeinerte Correspondenzprincip}, Berichte der Kgl. Sächs. Gesell. d. W. of January 11, 1886, reprinted in the Mathem. Ann. vol. 28 p. 561 ff.}. By using the \emph{integrals of the first kind} of the base curve, which in Hurwitz’s hands had already led to surprising successes with modular correspondences, he succeeded in laying universally valid foundations for the general theory of correspondences. In particular, this fully clarified the nature of those correspondences that had eluded understanding until then; we shall come to know them as \emph{singular} correspondences.

For our purposes it is essentially only Hurwitz’s theory that matters. It is the only one, then, that we shall develop in what follows; we shall, to be sure, allow ourselves several departures from Hurwitz’s original presentation, but only in method. Let us point out at the outset that we shall use the prime form throughout in place of the \(\vartheta\)-function used by Mr. Hurwitz, a choice that seems immediately justified by the remarks on this point in the preceding chapter. Before we go on, however, to formulate Hurwitz’s general approach (in \Go{en-2-6-2-s2}{§ 2}) and develop it further, we shall make a few preliminary and introductory remarks in \Go{en-2-6-2-s1}{§ 1}.

\SecHead{\SecMark{2-6-2-s1}{§ 1. On the geometers’ correspondences and their correspondence principle}}{§ 1.}{On the geometers’ correspondences and their correspondence principle.}
We can state the geometric question that became the starting point of the theory of correspondences as follows: On a plane base curve \(C_n\) of order \(n\), let \(x_1\), \(x_2\), \(x_3\) and \(y_1\), \(y_2\), \(y_3\) be the coordinates of any two points. They are to satisfy the condition \NFolio{II}{520}\[g(x_1, x_2, x_3 | y_1, y_2, y_3)=0,\tag{1}\]
where \(g(x | y)\) is an integral rational function of the \(x_i\) and \(y_i\), homogeneous in each set of variables. With the point \(x\) fixed, (1), read in the variable coordinates \(y\), then represents a new curve, and it is the points \(y\) where this new curve meets the base curve \(C_n\) that are to correspond to the point \(x\). We can also invert the correspondence thus defined on \(C_n\) at once, simply by holding the point \(y\) fixed and finding where the curve (1), now read in the \(x\) coordinates, meets the base curve.

To illustrate, let us look at a simple example from the theory of curves of order three, which will also acquaint us with an important phenomenon noticed very early in the theory of correspondences: let \(f=0\) represent a plane curve \(C_3\) of order three and genus \(p=1\). At an arbitrary point \(x_i\) of this curve we draw the tangent, which cuts out one more point, namely \(y_i\), on \(C_3\). For the correspondence we have just defined, equation (1) reads:
\[y_1\frac{\partial f}{\partial x_1}+y_2\frac{\partial f}{\partial x_2}+y_3\frac{\partial f}{\partial x_3}=0.\tag{2}\]
Now if we take the left-hand side of (2) as a form on \(C_3\), then with \(x\) fixed the form will clearly have three zeros, \emph{two of which, however, always coincide with the chosen point \(x\).} But, as we have already indicated, we want only that third point of intersection of the tangent (2) with \(C_3\), distinct from \(x_i\), to correspond to the point \(x_i\).

In this example we have seen the phenomenon just mentioned, already well known in the older theory of correspondences. With this in mind, let us return to equation (1) and assume at once \emph{that, with \(x\) fixed, a certain number---say \(w\)---of the zeros of the form \(g(x | y)\), read in \(y\) and counted with multiplicity, always coincide with \(x\); only the remaining zeros, whose number we call \(\alpha\), are taken to correspond to \(x\).} Now this number \(w\) gives, as we shall see, an essential characteristic of the particular correspondence we are considering, and with Mr. Brill we call it the \emph{valence} of the correspondence. If we consider at once the inverse correspondence as well, in which the point \(y\) is given, then clearly \(g(x | y)\), as a form in the point \(x\), also has a \(w\)-fold zero at the point \(y\); \emph{but again, only the remaining \(\beta\) zeros are to correspond to the point \(y\).} Whenever there is no particular need to call attention to the inversion of the correspondence, we may take the two \NFolio{II}{521}correspondences just considered together, and we get what we shall henceforth call \emph{an \(\alpha\)-\(\beta\)-valued algebraic correspondence of valence \(w\)} on \(F_n\).

Nothing rules out the possibility that at \emph{particular} positions of \(x\), one or more of the \(\alpha\) corresponding points \(y\) may also coincide with \(x\). Indeed, finding these particular points \(x\) will be our most important problem in what follows, and we shall want to do it by a full analysis of the equation \(g(x | x)=0\). Without going further into the question here, let us denote by \(\nu\) the number of points \(x\) for which at least one of the corresponding points \(y\) coincides with \(x\) in the way just described. The \emph{correspondence principle} of Cayley and Brill, which we mentioned in the introduction, then states \emph{that the number \(\nu\) of coincidences of our \(\alpha\)-\(\beta\)-valued correspondence of valence \(w\) is given by}
\[\nu=\alpha+\beta+2pw,\tag{3}\]
\emph{where \(p\) is the genus of \(F_n\);} we shall have to prove this formula below.

Let us now put this approach in a more general form. First of all we replace the base curve \(C_n\) by a Riemann surface \(F_n\). Then, to represent the correspondences we want to consider on \(F_n\), we can use any other theory of forms in place of the theory of rational ternary forms in \(x_1\), \(x_2\), \(x_3\), for example the theory of algebraic binary forms in \(z_1\), \(z_2\) established in the preceding chapter. We then introduce the general notion of an \emph{integral algebraic form in two points of the surface}, which, following our earlier practice, we denote by \(G(x, y)\) to distinguish it from the rational expressions \(g\). By \(G(x, y)\) we mean a quantity that, when we hold one argument fixed and consider it as depending on the other, is an integral algebraic form in the earlier sense. We have a particular example before us in the left-hand side of equation (1). We certainly have no intention of already putting to use the means the preceding chapter supplied for representing such forms \(G(x, y)\); that is a task we shall have to take up in several ways later on. Here, though, for now we want to use the notion of a form depending on two points \(x\), \(y\) of \(F_n\) only to give a first generalization of the basic ideas of the theory of correspondences that we have just laid out.

First note, too, that we can very easily turn the form \(G(x, y)\) into a \emph{function} on \(F_n\) that depends algebraically \NFolio{II}{522}on two points of the surface. Let \(\xi\) and \(\eta\) be two particular positions of \(x\) and \(y\), and form the following quotient:
\[F(x, y | \xi, \eta)=\frac{G(x, y)G(\xi, \eta)}{G(x, \eta)G(\xi, y)}.\tag{4}\]
As we can see, this is a function of the kind we want; we shall often have occasion to return to quotients of the form (4). To use the function (4) to define an algebraic correspondence on \(F_n\) in the same way as the form \(G(x, y)\), of course we must avoid particular pairs of points \(\xi\), \(\eta\) for which \(G(\xi, \eta)\) is identically zero. If we like, we can also view (4) as a function depending algebraically on \emph{four} points of \(F_n\), by letting \(\xi\) and \(\eta\) vary as well. Then we have the identity
\[F(\xi, \eta | x, y)=F(x, y | \xi, \eta).\tag{5}\]

We now introduce the correspondence between points \(x\), \(y\) of the surface \(F_n\) by the equation \(F(x, y | \xi, \eta)=0\) or \(G(x, y)=0\), in exactly the same terms as before with the particular equation (1). We shall also define the valence \(w\) of our correspondence just as above, for instance as the number of zeros \(x\) of \(F\) or \(G\) that, with \(y\) fixed, always come together at that very point \(y\). Finally, we again have to find the number of coincidences, and we shall be able to show that principle (3) still holds for all the correspondences now under consideration.

But now we must point out that our approach so far is still very limited. To begin with, in forming the function \(F(x, y)\) just now we only allowed \(F\), with \(y\) fixed, either to remain finite at the point \(x=y\) or to \emph{vanish} there to some order. But if we want to work with the functions \(F(x, y)\), nothing stops us from forming functions \(F(x, y)\) that, say, when we hold \(y\) fixed and read them in \(x\), always \emph{become infinite} to some order at the point \(x=y\). If \(w\) is the order to which they become infinite, we shall readily agree to assign the \emph{negative} valence \(-w\) to the correspondence defined by setting such a function \(F(x, y)\) equal to zero. With the \emph{integral} forms \(G(x, y)\) of \(F_n\) we can, of course, handle only correspondences of valence zero or of positive valence; but once we admit functions, or, if we like, forms of \emph{fractional} order, we can go on to \NFolio{II}{523}correspondences of negative valence, of which Cayley and Brill, incidentally, had already considered many examples. The Cayley–Brill correspondence principle expressed by formula (3) then applies to these correspondences of negative valence as well.

But even the correspondences with valence, as we have just defined them, make up only \emph{one} class of all possible algebraic correspondences. Alongside them we now have the other class, already mentioned in the introduction, of \emph{singular} correspondences, and in contrast to these we may call the former simply \emph{ordinary} correspondences. Since we can no longer represent or define a singular correspondence as we did just now, by setting an algebraic function \(F(x, y)\) of two points of the surface equal to zero, we shall have to take a far more general and abstract point of view in introducing it. This is all the more necessary because the modular correspondences we shall consider later are in most cases singular correspondences, and, moreover, the introduction of modular correspondences by means of \(\omega\), which we shall give in due course, takes a transcendental form. So now, following Mr. Hurwitz, we shall state the assumptions for what follows in such a way that they cover from the outset all possible algebraic correspondences, ordinary and singular alike. We can do this because Mr. Hurwitz, setting aside for the moment any such forms of expression as \(F(x, y)\) or \(G(x, y)\), raises the basic question of the \emph{most general} algebraic dependence that may hold between two points \(x\), \(y\) of a surface \(F_n\).~---

\SecHead{\SecMark{2-6-2-s2}{§ 2. The general approach. The fundamental relations among the integrals j and among the periods τik}}{§ 2.}{The general approach. The fundamental relations among the integrals \(j\) and among the periods \(\tau_{ik}\).}
From now on we assume that the Riemann surface \(F_n\) over the \(z\)-plane has genus \(p>0\). The case \(p=0\), incidentally, can easily be dealt with along the way; for modular correspondences with \(p=0\), we would only come back to the modular equations already treated in the fourth part. --- Individual points on the surface \(F_n\) will continue to be denoted by \(x\) and \(y\), in the same sense as before. We then make the following general assumptions:

\emph{There is to be an analytic dependence between two points of \(F_n\), \(x\) and \(y\), such that to each point \(x\) of \(F_n\) there correspond \(\alpha\) definite points} \NFolio{II}{524}\emph{\(y\), which we call \(y_1\), \(y_2\), \ldots, \(y_\alpha\); the \(\alpha\) points \(y_r\)}\Fn{Throughout this chapter we use \(r\) as a summation index in the sense intended here: \(r=1\), 2, \(\cdots\), \(\alpha\).} \emph{are in general to be distinct from \(x\) and are all to move continuously with \(x\) on \(F_n\)}\Fn{Of course we think of \(F_n\) as a Riemann surface over the sphere, so that the points \(x=\infty\), \(y=\infty\) do not require an exception to the wording of this statement.}. These stipulations already rule out essential singular points \(x\) for the analytic functions \(y_r\) of \(x\). Thus, in saying that our stipulations define \emph{an \(\alpha\)-valued correspondence} on \(F_n\), we must also call it \emph{algebraic} at once.

We invert the given correspondence by fixing an individual point of \(F_n\) as the point \(y\) and looking for all the points \(x\) to which that point \(y\) corresponds in the sense of the first correspondence. The inversion of the analytic law \(y(x)\) we have just carried out can give only a \emph{finite} number \(\beta\) of points \(x_1\), \(x_2\), \ldots, \(x_\beta\) for any single point \(y\). For if there were infinitely many points \(x\), they would have to accumulate at at least one point of \(F_n\), and there, contrary to our assumption, \(y(x)\) would have an essential singularity. Once we have found a total of \(\beta\) points \(x\) assigned to one \(y\), analytic continuation of the \(x(y)\) now shows \emph{that to each \(y\) there correspond exactly \(\beta\) and only \(\beta\) points \(x\).}

Thus we set the bounds of our inquiry, and no further restrictions of any kind are to be placed on the \emph{\(\alpha\)-\(\beta\)-valued correspondence} we have arrived at. In particular, we leave entirely open whether the correspondence is reducible or irreducible in the familiar sense of function theory, a distinction we shall return to only later when we take up particular investigations.

Our main tasks, then, are \emph{to find analytic representations for the given correspondence and to develop rules for counting its coincidences.} In solving these problems we shall not only see clearly the nature of the distinction between ordinary and singular correspondences that we drew provisionally in the preceding section; above all, we shall also be able to prove all the statements that we made in the preceding section only by way of historical account.

To reach these goals we follow Mr. Hurwitz in bringing in the integrals of the first kind of the surface \(F_n\) and, for \NFolio{II}{525}simplicity, take the normal integrals \(j_1\), \(j_2\), \ldots, \(j_p\) belonging to a chosen canonical system of cross-cuts. In the investigation that comes next the lower limits of the integrals are entirely incidental. So let us show only the upper limits explicitly in the notation: by \(j_i(z)\), for example, we mean the integral \(j_i\) taken from an arbitrarily chosen point of \(F_n\) along any path to the point \(z\).

Returning to the given correspondence, let us form the \(p\) sums of integrals
\[j_i(y_1)+j_i(y_2)+\cdots+j_i(y_\alpha)\tag{1}\]
and consider them as functions of the point \(x\). Clearly, this gives us \(p\) functions of the point \(x\) that are \emph{finite on the whole surface}. To look at them more closely, let us have \(x\) run along any closed path on \(F_n\). At the end of the path the \(\alpha\) points \(y_r\) will have returned as a group to their initial positions, though in general in a different order. If we now break the resulting permutation of the \(y_r\) up into its cycles, we can readily see that as \(x\) goes around the closed path, each sum (1) turns into itself plus a period of \(j_i\). The path underlying this last period, made up of separate stretches corresponding to the cycles of the permutation, is clearly independent of the index \(i\) of the particular sum (1). So we arrive at the following: \emph{The \(p\) sums of integrals \((1)\), considered as functions of the point \(x\), have a “system of simultaneous periods” of \(j_1\), \ldots, \(j_p\) added to them when \(x\) traverses a closed path.}

These \(p\) sums of integrals, as functions of \(x\), are therefore \(p\) integrals of the first kind of \(F_n\): we have everywhere finite functions that acquire additive constants when the argument \(x\) follows period paths. If we express the resulting \(p\) integrals explicitly in terms of \(j_1(x)\), \ldots, \(j_p(x)\), \emph{we get the \(p\) relations among the integrals that are characteristic of the given correspondence:}
\[\sum_{r=1}^{\alpha}j_i(y_r)=\sum_{k=1}^p\pi_{ik}j_k(x)+\pi_i.\tag{2}\]
Here the \(\pi_{ik}\) are \(p^2\) constants, and it is these that matter in relation (2). The \(p\) numbers \(\pi_i\), on the other hand, are of no consequence; they depend only \NFolio{II}{526}on the lower limits of the \(j\), which, incidentally, we may choose separately for each individual integral in (2).

To say more about the constants \(\pi_{ik}\), let us go back to the canonical system of cross-cuts on \(F_n\) and first let \(x\) traverse the cut \(b_l\) in the appropriate direction\Fn{We always take the direction leading from the left bank to the right bank of the conjugate cut.}. The integral \(j_l(x)\) then increases by 1 (cf. I, \Go{en-f-I-530}{p. 530}), while the \(p-1\) other integrals \(j_k(x)\) remain unchanged. The left-hand sides of the \(p\) equations (2) have \(p\) simultaneous periods added to them (as we proved in the paragraph before last), and these have the form
\[h_{il}+\sum_{m=1}^pg_{ml}\tau_{im},\tag{3}\]
where the \(h\) and \(g\) are integers and the latter, \(g\), are independent of \(i\). Equating the change on the right-hand side of (2) with the change on the left, \emph{we get the following expressions for the \(p^2\) coefficients \(\pi_{il}\) in relations \((2)\):}
\[\pi_{il}=h_{il}+\sum_{m=1}^pg_{ml}\tau_{im},\quad(i, l=1, 2, \cdots, p),\tag{4}\]
\emph{where, to repeat, the \(g\), \(h\) are a particular set of \(2p^2\) \Sp{integers}.}

We get a second system of \(p^2\) relations of much the same form by now letting the point \(x\) in (2) traverse the period path \(a_l\) of the canonical system of cuts in the specified direction. On the right of the \(i\)th relation (2) the quantity \(\sum\limits_{k=1}^p\pi_{ik}\tau_{kl}\) is added, while on the left-hand sides of these relations a system of simultaneous periods is again added. \emph{If, then, \(H_{il}\) and \(G_{kl}\) are a particular set of \(2p^2\) new integers, we must append to equations \((4)\) the further \(p^2\) relations:}
\[\sum_{k=1}^p\pi_{ik}\tau_{kl}=H_{il}+\sum_{k=1}^pG_{kl}\tau_{ik},\quad(i, l=1, 2, \cdots, p).\tag{5}\]

Finally, we can eliminate the quantities \(\pi_{ik}\) altogether from relations (4) and (5) by inserting in (5) the values of \(\pi_{ik}\) given by (4). \emph{This calculation leads to the \(p^2\) equations:} \NFolio{II}{527}\[\begin{gathered}\sum_{k=1}^ph_{ik}\tau_{kl}+\sum_{k=1}^p\sum_{m=1}^pg_{mk}\tau_{im}\tau_{kl}=H_{il}+\sum_{k=1}^pG_{kl}\tau_{ik}, \\ (i, l=1, 2, \cdots, p).\end{gathered}\tag{6}\]
\emph{These are \(p^2\) identities of the second degree with integral coefficients among the periods \(\tau\) of our chosen normal integrals \(j\) of the first kind, and are specific to our correspondence.}

The systems of equations (2), (4), and (6) are the essential foundation for what follows. Of course, we must not suppose that the given correspondence is already uniquely defined by the latter systems of equations (4) to (6) alone, in which the \(y_\alpha\) no longer appear. On the contrary, we shall see later that there are always infinitely many different correspondences for the same system of coefficients \(\pi_{ik}\).

\SecHead{\SecMark{2-6-2-s3}{§ 3. On the totality of algebraic configurations of genus p}}{§ 3.}{On the totality of algebraic configurations of genus \(p\).}
Before we can use the systems of equations of the preceding section to work out a general theory of algebraic correspondences, we have to make another digression. Its aim is to survey the whole manifold of algebraic configurations of a single genus \(p\) and to show in particular what part the \(\frac{p(p+1)}{2}\) quantities \(\tau_{ik}\) play for \(p>0\).

For \(p=0\) and \(p=1\) we come back to very familiar facts. Any two surfaces of genus \(p=0\) can be transformed rationally into one another, but for \(p=1\) this is possible if and only if both surfaces have the same value of the absolute invariant \(J\). \emph{While, then, we have only a single configuration \(p=0\) in all, there are exactly \(\infty^1\) configurations \(p=1\),} corresponding to all the distinct values of the \emph{one} parameter \(J\). Following Riemann, we usually express this by saying \emph{that the configurations \(p=1\) have \Sp{one} “modulus.”}

We are quite used to the fact that the \emph{rational} invariant \(J\) is not the only modulus we can use for the configurations \(p=1\). Indeed, in place of \(J\) we can also use an \emph{irrational} invariant, such as \(\lambda\) or \(\mu\) in the first chapter of the first part. But let us stress here in particular that we can, finally, also use a \emph{transcendental} invariant, namely the period ratio \(\omega\). Then, for an individual configuration, the \NFolio{II}{528}characteristic values of \(\omega\) are governed by the long-familiar properties of the modular tessellation, in that all equivalent values of \(\omega\) now give the same configuration. Notice at once, too, that \(\omega\) is just another notation for the one period \(\tau_{11}\) that occurs for \(p=1\).

Above all, though, let us keep in mind \emph{that the totality of the configurations \(p=1\) forms a wholly continuous manifold, which we shall call one-dimensional,} since an individual point of this manifold can be specified by the value of the one variable \(J\) or \(\omega\).

The case of genus \(p=1\) will have to serve as the prototype for configurations of arbitrary genus \(p>1\). The most convenient way, perhaps, to pass from one configuration \(p\) to another is to start with a surface \(F_n\) of genus \(p\) and move its branch points continuously. For the argument involved, which we cannot go into in detail, see the work by Klein often mentioned in I, \emph{Über Riemann's Theorie der algebraischen Functionen und ihrer Integrale} (\Go{en-f-II-64}{p. 64} ff.). There, using the procedure just described, he develops the theorem already stated by Riemann, \emph{that all algebraic configurations of a given genus \(p>1\) form a single connected manifold of \((3p-3)\) dimensions.} The theorem just formulated is one of the most important foundations of the whole theory of algebraic functions. Incidentally, Riemann himself never explicitly emphasized that even for a genus \(p>1\) all the corresponding configurations form only a \emph{single connected} manifold. Rather, it was Klein, l. c., who first emphasized this point, drawing on earlier geometric work by Lüroth\Fn{\emph{Note über Verzweigungsschnitte und Querschnitte in einer Riemann'schen Fläche}, Mathem. Ann. vol. 4 (1871).} and Clebsch\Fn{\emph{Zur Theorie der Riemann'schen Flächen}, Mathem. Ann. vol. 6 (1873).}.

Since the whole manifold of algebraic configurations of genus \(p\) has dimension \((3p-3)\), Riemann postulated (in Article 12 of his \emph{Theorie der “Abel'schen Functionen”}) the existence of a set of \((3p-3)\) independent parameters by which an individual configuration \(p\) can be defined. These \((3p-3)\) quantities, the \emph{“moduli”} of a Riemann surface, will then be invariant under any single-valued transformation of the surface, much as \NFolio{II}{529}\(J\) or \(\omega\) in the elliptic case.

We can define the \((3p-3)\) moduli directly by taking them to be \emph{the absolute invariants of the normal curve of the forms \(\varphi\)}, with invariants understood in the familiar sense of linear invariant theory. For the low genera \(p=2\), 3, we can still work this approach out easily; here, of course, we can use irrational invariants alongside rational ones, as for \(p=1\)\Fn{For \(p=3\) in particular, besides Weber’s monograph mentioned on \Go{en-f-II-510}{p. 510}, cf. the second part of Klein’s likewise often cited paper \emph{“Zur Theorie der Abel'schen Functionen”}, Math. Ann. vol. 36. For other algebraic definitions of the moduli, cf. Brill-Noether in vol. 7 of the Mathem. Ann. p. 300--307 (1873); Klein gives a new transcendental definition of the moduli in the theory of automorphic functions; cf. Math. Ann., vol. 19 p. 566 ff. and vol. 21 p. 216 ff. (1882).}. And now what is especially important to us is \emph{that, just as with \(\omega\) in the case \(p=1\), we can also use the periods \(\tau_{ik}\) of the integrals of the first kind as transcendental invariants to serve as moduli for the configurations of genus \(p\);} this approach is then available at once in full generality for arbitrary \(p\)\Fn{Note, though, that for arbitrary genus \(p\) the \emph{hyperelliptic} configurations in particular are especially easy to approach from the \emph{algebraic} side as well. We represent any one of them by a two-sheeted surface with \((2p+2)\) branch points, and the moduli are then the absolute invariants of the binary form of degree \((2p+2)\) whose vanishing gives the branch points. A linear transformation always lets us put \emph{three} branch points at prescribed positions, leaving the other \((2p-1)\) free to move; there are thus still \(2p-1\) “moduli.” We can also say that the \((3p-3)\) moduli of the hyperelliptic configurations are specified except for \((2p-1)\) of them, or, finally, that the hyperelliptic configurations of genus \(p\) form, within the whole \((3p-3)\)-dimensional manifold of configurations of genus \(p\), a continuum of \((2p-1)\) dimensions.}.

The most direct use of this approach, however, is to represent in particular the algebraic quantities of an individual configuration by means of an associated \(\vartheta\)-function; for in the series expansions of the \(\vartheta\) by which these functions are usually introduced, it is precisely the \(\tau_{ik}\) alone that are decisive.

If we follow this last line of thought a little further, we now come upon a very curious state of affairs. The number of distinct \NFolio{II}{530}\(\tau_{ik}\) is given, according to I, \Go{en-f-I-530}{p. 530}, by \(\frac{p(p+1)}{2}\). For the \(\vartheta\)-series to converge, the imaginary components of the \(\tau_{ik}\), which we call \(i\sigma_{ik}\), must satisfy the condition that
\[\Psi(\sigma_{ik})=\sigma_{11}x_1^2+\sigma_{22}x_2^2+\cdots+2\sigma_{12}x_1x_2+\cdots+2\sigma_{p-1, p}x_{p-1}x_p\tag{1}\]
be a \emph{definite} quadratic form, and a \emph{positive} one at that (which in the case \(p=1\) simply comes down to requiring an \(\omega\) in the \emph{upper} half-plane). But the restriction \(\Psi>0\) still leaves the system of the \(\tau_{ik}\) its \(\frac{p(p+1)}{2}\) degrees of freedom, and only for \(p=2\) and \(p=3\) does this number agree with the number \((3p-3)\) of moduli of the configurations \(p\). \emph{We therefore postulate for \(p>3\), in addition to the requirement \(\Psi>0\), a further \(\frac{(p-2)(p-3)}{2}\) independent conditions on the \(\tau_{ik}\):}
\[\Phi_1(\tau_{ik})=0, \cdots, \Phi_{\frac{(p-2)(p-3)}{2}}(\tau_{ik})=0,\tag{2}\]
\emph{which must be satisfied if the \(\tau_{ik}\), with their remaining \((3p-3)\) degrees of freedom, are to serve as moduli for genus \(p\).}

As for these conditions (2), so far only the lowest case \(p=4\) has been settled, where there is \emph{one} relation among the ten \(\tau_{ik}\) to consider. Mr. Schottky\Fn{See the paper \emph{“Zur Theorie der Abel'schen Functionen von vier Variabelen”}, Crelle's Journal vol. 102 (1888).} did in fact succeed in giving a first form of this relation. It is an equation among the values at zero of the even \(\vartheta\)-functions, and it always holds for the \(\tau_{ik}\) of a surface \(p=4\). Apart from this, however, the question of the nature of relations (2) is still entirely open at present.

\SecHead{\SecMark{2-6-2-s4}{§ 4. On singular Riemann surfaces. Classification of correspondences as singular or ordinary}}{§ 4.}{On singular Riemann surfaces. Classification of correspondences as singular or ordinary.}
We had to pause for the general discussion in the preceding section to appreciate the full significance of the periods \(\tau_{ik}\) for algebraic configurations of genus \(p\); for, as the formulas of \Go{en-2-6-2-s2}{§ 2} show, the quantities \(\tau_{ik}\) are of fundamental importance for the theory of correspondences in particular. To see this, we again proceed inductively and specialize \NFolio{II}{531}the \(p^2\) equations (6) of \Go{en-2-6-2-s2}{§ 2} to the lowest case \(p=1\). Setting \(\tau_{11}=\omega\) gives us the \emph{one} equation
\[g\omega^2+(h-G)\omega-H=0,\tag{1}\]
and we are back at exactly the same approach that we were able to use in the fourth part (ch. 5) as the basis for introducing those \emph{singular moduli} \(\omega\) for which complex multiplication occurs.

So here again we have the same basic division into cases as before:

\emph{First, equation \((1)\) may be satisfied identically, and this happens if and only if, for the four integers \(g\), \(h\), \(G\), \(H\), the three conditions}
\[g=0, H=0,\quad h=G\tag{2}\]
\emph{are satisfied.} No particular restriction at all is then placed on the modulus \(\omega\) or \(J\) of the configuration \(p=1\).

But if, \emph{second}, the integers \(g\), \(h\), \(\cdots\) do not satisfy condition (2), then, if (1) is to give us anything we can use, they must yield a quadratic form of negative determinant with coefficients \((g, h-G, -H)\). The configuration \(p=1\), which we now call \emph{singular}, is uniquely determined by the class of forms \((g, h-G, -H)\), and conversely, to every class of forms of negative determinant there corresponds \emph{one} particular singular configuration of genus \(p=1\). From the earlier theorems it follows at once: \emph{Within the continuous manifold of all configurations \(p=1\), the singular configurations of this genus form an \Sp{everywhere} dense but entirely \Sp{discrete} manifold.}

For \(p>1\) we now find an analogous but much more complicated situation.

Again, we must start with the simplest case, \emph{in which the \(p^2\) relations \((6)\) of § \(2\) are satisfied independently of the values of the \(\tau_{ik}\).} It is easy to see \emph{that this case occurs if and only if the \(2p\) integers \(h_{ii}\), \(G_{ii}\) are all equal:}
\[h_{11}=h_{22}=\cdots=h_{pp}=G_{11}=G_{22}=\cdots=G_{pp},\tag{3}\]
\emph{while all the remaining \(2p(2p-1)\) integers \(g\), \(h\), \(\cdots\) vanish.} Here again the configuration is in no way restricted; that is, the \(\tau_{ik}\) need only satisfy the conditions that are always in force:
\[\Psi>0,\quad\Phi_1=0, \cdots,\quad\Phi_{\frac{(p-2)(p-3)}{2}}=0.\tag{4}\]

\NFolio{II}{532}But now, for general \(p\) as well, we call any surface \(F_n\), and with it the configuration \(p\), \emph{singular} if its moduli \(\tau_{ik}\) satisfy a quadratic relation (6) of \Go{en-2-6-2-s2}{§ 2} with integral coefficients that does \emph{not} vanish identically, or several such relations. We clearly have a wider range of possible cases to distinguish for these singular configurations of genus \(p\).

It may be that relations (6) of \Go{en-2-6-2-s2}{§ 2}, together with relations (4) just given, form a set of consistent conditions that can be satisfied by only a \emph{finite} number of distinct systems of values \(\tau_{ik}\). The systems of numbers \(\tau_{ik}\) in question will then, as solutions of the system of equations (6) of \Go{en-2-6-2-s2}{§ 2} \emph{with integral coefficients}, have an arithmetic character that is easy to specify. Admittedly, for \(p\geqq 4\), equations (4) keep us from fully specifying the numerical character of these particular systems \(\tau_{ik}\), since in this respect equations (4) at present elude even conjecture.

But this is again only a limiting case, the exact opposite of the case described under (3). Between these extremes (when \(p>1\)) there are a number of new possibilities. Indeed, a single given system of equations (6) of \Go{en-2-6-2-s2}{§ 2}, together with (4), may restrict the \(\tau_{ik}\) to \((3p-3-\varrho)\) degrees of freedom, where \(\varrho\) is now any integer in the list 1, 2, \(\cdots\), \(3p-4\). In this case equations (6) of \Go{en-2-6-2-s2}{§ 2} represent \(\varrho\) independent conditions, so that the \(\tau_{ik}\) can be expressed in terms of \(\frac{p(p+1)}{2}-\varrho\) quantities left arbitrary for the time being, with the aid of coefficients belonging to a numerically well-defined domain. But with conditions (4) further restrictions on the \(\tau_{ik}\) then come into play, and their precise nature is not known to us.

The singular configurations defined by a single system of equations (6) of \Go{en-2-6-2-s2}{§ 2}, not all of which vanish identically, will in this situation generally form a manifold made up of one or more continua; only in the extreme case (\(\varrho=3p-3\)) do these continua shrink to individual configurations. So we must speak of a whole \emph{class of singular configurations of genus \(p\)}, comprising all the configurations picked out from the whole manifold \(p\) by a single system of equations (6) of \Go{en-2-6-2-s2}{§ 2}. In contrast to the clear-cut situation for \(p=1\), we must picture \emph{the various classes of singular configurations interpenetrating in the most varied ways within the whole manifold of configurations \(p\).} \NFolio{II}{533}Later on we shall even ask how many different classes of singular configurations may cross at a particular configuration we choose.

The theory of singular Riemann surfaces is closely related to earlier investigations by Kronecker\Fn{In the Berliner Monatsberichte of October 15, 1866, reprinted in Crelle's Journal vol. 68.} on the transformation of \(\vartheta\)-series, a subject later explored more fully by Messrs. H. Weber\Fn{\emph{Über die Transformationstheorie der \(\vartheta\)-Functionen, insbesondere derer von drei Veränderlichen}, Annali di Matematica, 2\textsuperscript{nd} series vol. 9 (1878).} and Frobenius\Fn{\emph{Über die principalen Transformationen der \(\vartheta\)-Functionen mehrerer Variabelen}, Crelle's Journ. vol. 95 (1883).}. As just indicated, these investigations start with transformations of arbitrary order of a single \(\vartheta\)-series in \(p\) variables. One then asks, to use a familiar term, for the fixed points of the linear substitutions of the periods that arise. This, then, is exactly the generalization of the question we stated for \(p=1\) above on \Go{en-f-II-176}{p. 176} (in the first lines). If we develop these initially purely analytic approaches further, bringing relations (4) into the discussion as well, we must arrive at singular algebraic configurations of the kind we are considering. So far, a more thorough function-theoretic investigation of our subject has been undertaken only for \(p=2\), by Mr. Wiltheiss\Fn{\emph{Bestimmung Abel'scher Functionen mit zwei Argumenten, bei denen complexe Multiplicationen stattfinden}, habilitation thesis (Halle 1881), reprinted in vol. 21 of the Mathem. Annalen.}; but there can be no doubt that in the succeeding cases of low genus \(p=3\), 4, \(\cdots\) interesting results are still to be found in this direction, and that they will also have geometric significance, in particular, for the corresponding normal curves.

It is now easy to apply these principles to the theory of correspondences. In \Go{en-2-6-2-s2}{§ 2} we assigned to every correspondence on a surface \(F_n\) of genus \(p\) a uniquely determined system of \(4p^2\) integers \(g_{ik}\), \(h_{ik}\), \(G_{ik}\), \(H_{ik}\). First, these integers may satisfy precisely the conditions described under (3), in which case all equations (6) of \Go{en-2-6-2-s2}{§ 2} hold identically. For the common value of the \(2p\) numbers \(h_{ii}\), \(G_{ii}\), the only ones that may still differ from zero, we write \(-w\). This integer \(w\), whatever its particular value may be, is then to be called the \NFolio{II}{534}\emph{valence} of the given correspondence; and the correspondence itself, to take up the terminology of \Go{en-2-6-2-s1}{§ 1} again in its full extent, is to be called an \emph{ordinary} correspondence, or a \emph{correspondence with valence}. \emph{For a correspondence with valence defined in this way, the fundamental equations \((2)\), \((4)\), \((5)\) of § \(2\) impose no restriction whatever on the moduli of the underlying surface \(F_n\).} But in the very next section we shall have to show that this new definition of ordinary correspondences, or correspondences with valence, agrees exactly with the usage already introduced in \Go{en-2-6-2-s1}{§ 1}.

In the second case, the \(4p^2\) integers \(g\), \(h\), \(G\), \(H\) do not satisfy the conditions just stated, and we have a system of equations (6) of \Go{en-2-6-2-s2}{§ 2} that are not all satisfied identically. We may then group all the correspondences that lead to this very system of equations (again in keeping with the usage of the first section) into \emph{one class of singular correspondences}. \emph{The correspondences of any one such class can then occur only on those singular surfaces that belong to the corresponding class of singular algebraic configurations \(p\).}

We shall have to investigate later to what extent the different kinds of correspondence actually occur within the limits we have just set. Let us only say for now \emph{that on a singular surface, alongside ordinary correspondences, we do in fact always find singular correspondences of the classes in question.}

This, then, shows where the advance in Hurwitz’s theory of correspondences over the earlier work of the geometers really lies. It was only when, alongside the properties common to \emph{all} configurations of genus \(p\), the sharper definitions of \emph{arithmetic} allowed the \emph{singular} configurations to be given their due and fully understood that the theory of correspondences could be complete in its foundations.

\SecHead{\SecMark{2-6-2-s5}{§ 5. Representation of correspondences with valence by the prime form. Derivation of the Cayley–Brill correspondence formula}}{§ 5.}{Representation of correspondences with valence by the prime form. Derivation of the Cayley–Brill correspondence formula.}
As the first result of Hurwitz's considerations, we develop a particularly simple theory of \emph{correspondences with valence}. We want to take it up before the general theory so as to make good on all the claims put forward in \Go{en-2-6-2-s1}{§ 1} about ordinary correspondences. So let there be given on the underlying surface \NFolio{II}{535}\(F_n\) an analytic law of the kind specified in \Go{en-2-6-2-s2}{§ 2}, which uniquely assigns to each point \(x\) of \(F_n\) \(\alpha\) points \(y_1\), \ldots, \(y_\alpha\) that vary continuously with \(x\). Let the integral relations (2) \Go{en-2-6-2-s2}{§ 2} of this \(\alpha\)-valued correspondence have coefficients \(\pi_{ik}\) such that all the equations (6) \Go{en-2-6-2-s2}{§ 2} are satisfied independently of the values of \(\tau_{ik}\). From what we have just done, we then have \(G_{ii}=h_{ii}=-w\), while all the remaining \(g\), \(h\), \(G\), \(H\) vanish. Calculating the corresponding \(\pi_{ik}\) from (4) \Go{en-2-6-2-s2}{§ 2}, we find: \emph{The integral relations of our ordinary correspondence of valence \(w\) are:}
\[\sum_{r=1}^{\alpha}j_i(y_r)+wj_i(x)=\pi_i.\tag{1}\]

We now turn to the plan set out in \Go{en-2-6-2-s2}{§ 2}, to represent our correspondence analytically in some way. The integral algebraic forms \(G(x, y)\) of \Go{en-2-6-2-s1}{§ 1} must serve as our guide here. With this in mind, we first put the two points \(x\), \(y\) of the surface side by side as independent of each other, and look for a function or form \(f(x, y)\) on \(F_n\) depending on the two points \(x\), \(y\) which, with \(x\) fixed, becomes an \(\alpha\)-valent function or form of the point \(y\) and vanishes simply at precisely the \(\alpha\) points \(y=y_1\), \(\cdots\), \(y_\alpha\). Of course, under the general assumptions we are now making, we cannot require from the outset that \(f(x, y)\) be an algebraic form on \(F_n\). In fact, we can meet the requirement we have set only by using \emph{the prime form belonging to \(F_n\)}. The simplest way to do so is with the product
\[f(x, y)=P(y, y_1)P(y, y_2)\cdots P(y, y_\alpha),\tag{2}\]
\emph{though of course the dependence of \(f(x, y)\) on \(x\) is hidden in the underlying analytic law of our correspondence, which does not appear explicitly in \((2)\).}

The equation \(f(x, y)=0\) now gives an exact representation of our \(\alpha\)-valued correspondence, in the sense that, with \(x\) fixed, it is satisfied only at the \(\alpha\) points \(y_1\), \(\cdots\) \(y_\alpha\)\Fn{Of course, we have not counted the fixed zeros of the prime form at the branch points. If we like, we can always eliminate them as on \Go{en-f-II-494}{p. 494} by starting with a canonical surface \(F_n\) and, in constructing the prime form, using the everywhere finite and nonvanishing differential \(d\zeta\) that exists on this \(F_n\).}. But it is important to stress \emph{that \(f=0\) also gives an \Sp{exact} representation of the inverse correspondence, which we take to be \(\beta\)-valued.} For if, with the point \(y\) fixed, \(f(x, y)\) vanishes at the \NFolio{II}{536}point \(x=x_0\), then at least one of the prime-form factors (2), say the \(r\)th, must vanish. This factor then behaves like \((y-y_r)\) near the point \(x_0\), and by our assumptions (at the beginning of \Go{en-2-6-2-s2}{§ 2}) we have the following expansion there:
\[y_r-y=c_\nu(x-x_0)^\nu+c_{\nu+1}(x-x_0)^{\nu+1}+\cdots,\]
where \(\nu\) is an integer \(>0\) and \(c_\nu\gtrless 0\)\Fn{For the meaning of \((x-x_0)\) when \(x_0=\infty\) or at branch points, see I, \Go{en-f-I-497}{p. 497}.}. Inverting this expansion does indeed make it clear that, of the \(\beta\) points \(x_1\), \ldots, \(x_\beta\) corresponding to that point \(y\), a total of \(\nu\) coincide at \(x_0\) if \(f(x, y)\) vanishes to order \(\nu\) at \(x_0\). — Of course, for the expansion of \((y_r-y)\) to have the form just used, we have assumed that \(y_r\) at \(x_0\) is not a branch point on \(F_n\); but we need not look separately at the case this excludes, since it can occur only at isolated points \(x\) of \(F_n\) (cf. \Go{en-2-6-2-s2}{§ 2}).

Although the form \(f(x, y)\) thus does everything we could ask for in an \emph{exact} representation of our “\(\alpha\)-\(\beta\)-valued” correspondence, it can still be inconvenient for some purposes that \(f(x, y)\) is unbranched on the surface \(F_n\) but \emph{not single-valued}. So we will turn \(f(x, y)\) into a \emph{single-valued function} on \(F_n\) as follows. As in \Go{en-2-6-2-s1}{§ 1}, let \(\xi\) and \(\eta\) be two particular positions of the independently varying points \(x\), \(y\), and let the \(\alpha\) points \(\eta_1\), \ldots \(\eta_\alpha\) correspond to the point \(\xi\). Make the choice so that \(\eta\) coincides neither with \(\xi\) nor with any of the points \(\eta_r\). Using the prime form and keeping the notation (2), we then form the following expression:
\[F(x, y | \xi, \eta)=\left[\frac{P(x, y)P(\xi, \eta)}{P(x, \eta)P(\xi, y)}\right]^w\cdot\frac{f(x, y)f(\xi, \eta)}{f(x, \eta)f(\xi, y)},\tag{3}\]
where the integer exponent \(w\) is the valence of our \(\alpha\)-valued correspondence. Our first claim is: \emph{The expression \(F(x, y | \xi, \eta)\) represents a \Sp{function} on \(F_n\) depending on the four independently varying points \(x\), \(y\), \(\xi\), \(\eta\), and is \Sp{single-valued} throughout this surface.}

First, (3) shows at once that \(F\) is of dimension zero in the homogeneous variables of each of the four points. So let us go straight to examining \(F\) as a function of \(y\) with \(x\), \(\xi\), \(\eta\) fixed. To keep \(F\) from vanishing identically or becoming identically infinite, let \(\eta\), as before, coincide neither with \(\xi\) \NFolio{II}{537}nor with any of the points \(\eta_r\), and let \(\eta\) also differ from \(x\) and the points \(y_r\). We know from the previous chapter how the prime form behaves with respect to periods: if \(y\) follows a period path \(b_i\), then \(F\) returns to its initial value; but if we take \(y\) along the path \(a_i\), then \(F\) comes back multiplied by
\[e^{2i\pi\left\{\sum\limits_rj_i^{y_r, \eta_r}+wj_i^{x, \xi}\right\}}.\tag{4}\]
But when we move \(x\) to \(\xi\), the points \(y_r\) go to \(\eta_r\), so by (1) the exponent of (4) is identically zero. On the other hand, notice that our function \(F\) of \(y\) can have no essential singularities anywhere on the surface: \emph{Thus \(F\) is both a \Sp{single-valued} and an \Sp{algebraic} function of the point \(y\) on the surface.}

Now consider \(F(x, y | \xi, \eta)\) as a function of the point \(x\). What matters here is how the \(\alpha\) points \(y_r\) return to their initial positions when \(x\) follows period paths, a question we already discussed in detail in \Go{en-2-6-2-s2}{§ 2}. Without going through the whole argument again, we can say at once that after a period path of \(x\), \(F\) returns multiplied by a factor
\[e^{\sum\limits_{i=1}^pC_ij_i^{y, \eta}}.\tag{5}\]
Here the \(C\) are constants depending only on the period path; but they must all vanish, since otherwise, once \(x\) has traveled the period path, \(F\) clearly could no longer represent an \emph{algebraic} function of \(y\): \emph{So \(F\) depends on the point \(x\) in a single-valued, and hence algebraic, way as well.}

Finally, the fact that \(F\) depends on \(\xi\) and \(\eta\) in a single-valued, and of course again algebraic, way is a straightforward consequence of the identity
\[F(\xi, \eta | x, y)=F(x, y | \xi, \eta).\]

Thus, by what we have found, the equation
\[F(x, y | \xi, \eta)=0\tag{6}\]
gives us a first \emph{algebraic representation of our \(\alpha\)-\(\beta\)-valued correspondence of valence \(w\) between points \(x\), \(y\) of \(F_n\)}. But unlike the representation we get by setting the product (2) equal to zero, this one is not exact whenever the valence is nonzero. \emph{Rather, with the point \(x\) (or \(y\)) fixed, besides the \(\alpha\)} \NFolio{II}{538}\emph{(or \(\beta\)) corresponding points \(y\) (or \(x\)), \(F=0\) always gives us the point \(x\) (or \(y\)) itself as well, counted \(w\) times.} So here we are brought straight back to Brill's formulation of the notion of the valence of a correspondence (cf. \Go{en-2-6-2-s1}{§ 1}). Above all, the representation (6) has made it clear that the definition of correspondences with valence given in the previous section agrees in substance with the one in \Go{en-2-6-2-s1}{§ 1}. Indeed, all we really need to add is that, conversely, \emph{every} correspondence that can be defined in the sense of \Go{en-2-6-2-s1}{§ 1} by setting an algebraic function of two points of the surface equal to zero leads, by Abel's theorem, to the integral relations characteristic of correspondences with valence.

What would come next is a discussion of how to represent the function \(F(x, y | \xi, \eta)\), perhaps for a particular choice of \(\xi\), \(\eta\), by a biternary form \(G(x_1,\penalty300  x_2,\penalty300  x_3 | y_1,\penalty300  y_2,\penalty300  y_3)\) along the lines of (1) \Go{en-f-II-520}{p. 520}, unless we wanted to use a different theory of forms on the surface for such an explicit representation. In particular, this would bring the underlying analytic law of the correspondence, which after all is only implicit in the expression (3) for \(F\), directly into view in algebraic form. For now, though, we must put off this inquiry until later (ch. 6), and all we will do here is derive from equation (3) the Cayley–Brill correspondence principle, which we also mentioned in advance in \Go{en-2-6-2-s1}{§ 1}.

Let \(\nu\) be the number, in the sense of \Go{en-f-II-521}{p. 521}, of coincidences of our \(\alpha\)-\(\beta\)-valued correspondence on the surface \(F_n\). To compute this number \(\nu\), we will bring the two points \(x\) and \(y\) into coincidence. Then, by what we said above about \(f(x, y)\), the number \(\nu\) is equal to the number of zeros of the form \(f(x, x)\) on \(F_n\), counted with multiplicity, if we disregard the zeros of this product of prime forms that are fixed at the branch points. We now have several ways to count the zeros of \(f(x, x)\) in this sense, and the following \emph{algebraic} deduction fits most closely with what we have just done:

If, after choosing suitable particular values for \(\xi\), \(\eta\), we set the two points \(x\) and \(y\) equal in the algebraic function \(F(x, y | \xi, \eta)\), then by the right-hand side of (3), \(F\) contains the identically vanishing factor \(P(x, x)\). But as we know, when the points \(x\), \(y\) are infinitely close, the prime form \(P(x, y)\) becomes \emph{algebraic}, since \NFolio{II}{539}it passes into the differential \(d\zeta_x\). Once we have removed this troublesome factor, we are therefore left with
\[\Phi(x_1, x_2)=\left[\frac{P(\xi, \eta)}{P(x, \eta)P(\xi, x)}\right]^w\cdot\frac{f(x, x)f(\xi, \eta)}{f(x, \eta)f(\xi, x)},\tag{7}\]
another \emph{algebraic} form on \(F_n\), which now depends only on the point \(x\) and has \emph{dimension} \(-2w\) in the homogeneous variables.

Now apply the theorem on the valence of algebraic forms on \(F_n\) proved on \Go{en-f-II-487}{p. 487} to \(\Phi(x_1, x_2)\). It makes things especially easy here that we need not count the zeros fixed at branch points at all in the \emph{second} fraction on the right of (7). These zeros, after all, come from the differentials \(d\zeta_x\), \(d\zeta_y\) in the equation defining the prime form. Clearly, the differentials \(d\zeta_x\) belonging to the second argument of \(f(x, x)\) cancel exactly against the differentials \(d\zeta_x\) of the factor \(f(\xi, x)\) in the denominator of (7), while in the same way the differentials \(d\zeta_{y_r}\) coming from the first argument \(x\) of \(f(x, x)\) cancel against the same differential factors in \(f(x, \eta)\). This being so, the number of zeros of \(\Phi\), counted with multiplicity, is just the number of coincidences \(\nu\); and if we now call the number of points of discontinuity, counted in the same way, \(\mu\), then by the rule on \Go{en-f-II-487}{p. 487} we have
\[\nu-\mu=-2nw.\tag{8}\]
It is easy to find \(\mu\) from the zeros of the denominator in (7): \(f(\xi, x)\) still contributes \(\alpha\) zeros, and \(f(x, \eta)\) contributes \(\beta\); each of the prime forms \(P(x, \eta)\), \(P(\xi, x)\), on the other hand, vanishes simply at a certain point of \(F_n\) (namely \(\eta\) and \(\xi\), respectively) and to order \(\frac{\varkappa-1}{2}\) at each branch point with \(\varkappa\) sheets. Thus
\[\mu=\alpha+\beta+w[2+\sum(\varkappa-1)],\]
where the sum runs over all the branch points of \(F_n\). Formula (2) in I, \Go{en-f-I-340}{p. 340} turns this expression for \(\mu\) into
\[\mu=\alpha+\beta+2w(p+n),\]
and substituting in (8) gives us the value for \(\nu\):
\[\nu=\alpha+\beta+2wp,\tag{9}\]
\emph{and so we have indeed arrived at the Cayley–Brill correspondence formula.}

We have now made good on all the claims put forward in \Go{en-2-6-2-s1}{§ 1} about ordinary correspondences.

\NFolio{II}{540}\SecHead{\SecMark{2-6-2-s6}{§ 6. The arithmetic foundations of the general theory of correspondences}}{§ 6.}{The arithmetic foundations of the general theory of correspondences.}
So as not to have to break off later, we begin with a lemma on the periods \(\tau_{ik}\) of the normal integrals of the first kind:

\emph{If we are to satisfy the \(p\) equations
\[A_i+\sum_{k=1}^pB_k\tau_{ik}=0\quad(i=1, 2, \cdots, p)\tag{1}\]
with \(2p\) \Sp{integers} \(A_i\), \(B_k\), then for the system of values \(\tau_{ik}\) of an arbitrarily chosen Riemann surface of genus \(p\) we can do so \Sp{only} by taking all \(2p\) numbers \(A\), \(B\) to be identically zero.} To see this, form the integral of the first kind
\[j=B_1j_1+B_2j_2+\cdots+B_pj_p.\tag{2}\]
Under assumption (1), it has only \emph{real} moduli of periodicity: the jump in value along the cut \(a_i\) is \(B_i\), while along \(b_i\) it is \(-A_i\) by (1). Thus if we write \(j=u+iv\), then \(v\) is an everywhere finite, single-valued potential on \(F_n\). By the relevant theorems proved in I, \Go{en-f-I-523}{p. 523} ff., \(v\) is therefore constant over the whole surface, and then \(j\) itself is identically equal to a constant. Now since \(j_1\), \ldots, \(j_p\) are linearly independent, it follows that \(B_1=0\), \ldots, \(B_p=0\), and so by (1) \(A_i=0\).

We now want to treat the questions of the theory of algebraic correspondences on \(F_n\) in full generality, assuming nothing more about our surface \(F_n\) \emph{than that it has \((3p-3)\) specified moduli}; for in fact the theory of correspondences on \(F_n\), as an \emph{arithmetic} theory, cannot remain invariant when the moduli are changed. We must now draw on the general discussion of singular surfaces in \Go{en-2-6-2-s4}{§ 4}, and we recall first that the classes of singular configurations of genus \(p\) discussed there intersect one another in all sorts of ways throughout the full manifold of algebraic configurations of that genus. We now have to carry that discussion further and ask outright: \emph{How many classes of singular configurations meet at the given configuration \(F_n\), and how can we get an overview of all those classes?}

To put the problem more precisely, \emph{given \(\tau_{ik}\), we are to solve the \(p^2\) equations} \NFolio{II}{541}\[\sum_{k=1}^{p} h_{ik}\tau_{kl} + \sum_{k=1}^{p}\sum_{m=1}^{p} g_{mk}\tau_{im}\tau_{kl} = H_{il} + \sum_{k=1}^{p} G_{kl}\tau_{ik}\tag{3}\]
\emph{in all possible ways with \(4p^2\) integers \(g\), \(h\), \(G\), \(H\).} Of course, this by no means says that two distinct solutions \((g,\penalty300  h,\penalty300  G,\penalty300  H)\) always give two different classes of singular configurations; the system of \(p^2\) defining equations for a given class may instead take very different forms. But if we list all the solutions of (3) in this way, we are sure to find, at least once, each class to which \(F_n\) belongs.

Notice at once that each solution system of (3) is already uniquely determined by its \(2p^2\) numbers \(g\), \(h\). Indeed, if we have two solutions that agree in \(g\), \(h\), then by (3) for each fixed value of \(l\) we have the \(p\) equations
\[(H_{il}' - H_{il}) + \sum_{k=1}^{p} (G_{kl}' - G_{kl})\tau_{ik} = 0\]
with \(i = 1,\penalty300  2,\penalty300  \cdots,\penalty300  p\); by lemma (1), the numbers \(G\), \(H\) of the two systems therefore agree as well. This being so, each solution system of (3) is \emph{uniquely} assigned a system of \(p^2\) numbers \(\pi_{ik}\) by
\[\pi_{ik} = h_{ik} + \sum_{m=1}^{p} g_{mk}\tau_{im}, \quad (i, k = 1, 2, \cdots, p),\tag{4}\]
and again by lemma (1) we prove \emph{that each solution system of \((3)\) is already uniquely determined by its \(p^2\) numerical values \(\pi_{ik}\) (which of course are not integers in general).} Accordingly, we may also speak of the solutions \((g, h)\) or the solutions \((\pi)\) of our problem (3).

The following fact will be the basis of our further argument. If we have found \(t\) solutions of problem (3), let us distinguish them by superscripts:
\[(g^{(\varepsilon)}, h^{(\varepsilon)}, G^{(\varepsilon)}, H^{(\varepsilon)}) \text{ for } \varepsilon = 1, 2, \cdots, t. \tag{5}\]
Now if \(\varkappa_1\), \(\varkappa_2, \ldots, \varkappa_t\) are any \(t\) positive or negative integers and we define the \(4p^2\) integers \(g\), \(h\), \(G\), \(H\) by
\[\left\{\begin{aligned} g_{ik} &= \varkappa_1 g_{ik}^{(1)} + \varkappa_2 g_{ik}^{(2)} + \cdots + \varkappa_t g_{ik}^{(t)}, \\ h_{ik} &= \varkappa_1 h_{ik}^{(1)} + \varkappa_2 h_{ik}^{(2)} + \cdots + \varkappa_t h_{ik}^{(t)}, \\ G_{ik} &= \varkappa_1 G_{ik}^{(1)} + \varkappa_2 G_{ik}^{(2)} + \cdots + \varkappa_t G_{ik}^{(t)}, \\ H_{ik} &= \varkappa_1 H_{ik}^{(1)} + \varkappa_2 H_{ik}^{(2)} + \cdots + \varkappa_t H_{ik}^{(t)}, \end{aligned}\right. \tag{6}\]
with \(i,\penalty300  k = 1,\penalty300  2,\penalty300  \cdots,\penalty300  p\), \emph{then, given the nature of our problem} \NFolio{II}{542}\emph{\((3)\), we clearly have a solution in \((g,\penalty300  h,\penalty300  G,\penalty300  H)\) as well.} But these \(4p^2\) equations (6), as follows at once from what we have just seen, are completely equivalent to the \(p^2\) equations
\[\pi_{ik} = \varkappa_1 \pi_{ik}^{(1)} + \varkappa_2 \pi_{ik}^{(2)} + \cdots + \varkappa_t \pi_{ik}^{(t)}, \tag{7}\]
which we will use if we prefer to work with the solutions \((\pi)\) of our problem (3).

Following the usual practice, we call the \(t\) solution systems \((g^{(\varepsilon)},\penalty300  h^{(\varepsilon)},\penalty300  G^{(\varepsilon)},\penalty300  H^{(\varepsilon)})\) or \((\pi^{(\varepsilon)})\) \emph{linearly dependent} on one another, or simply \emph{dependent,} if we can find \(t\) integers \(\varkappa_1\), \(\varkappa_2, \ldots, \varkappa_t\), not all zero, that satisfy the \(p^2\) equations
\[\varkappa_1 \pi_{ik}^{(1)} + \varkappa_2 \pi_{ik}^{(2)} + \cdots + \varkappa_t \pi_{ik}^{(t)} = 0;\tag{8}\]
if there is no such system of integers \(\varkappa_1, \ldots, \varkappa_t\), we call the \(t\) solutions (5) \emph{linearly independent} or simply \emph{independent.}

Our first result is then this: \emph{However we choose \(t\) solutions of our problem, they are always linearly dependent if \(t > 2p^2\).} Indeed, the \(p^2\) equations (8) can be replaced entirely by the \(2p^2\) equations
\[\left\{\begin{aligned} \varkappa_1 g_{ik}^{(1)} + \varkappa_2 g_{ik}^{(2)} + \cdots + \varkappa_t g_{ik}^{(t)} &= 0, \\ \varkappa_1 h_{ik}^{(1)} + \varkappa_2 h_{ik}^{(2)} + \cdots + \varkappa_t h_{ik}^{(t)} &= 0,\end{aligned}\right. \tag{9}\]
which we are to read as \(2p^2\) linear equations for the \(t\) unknowns \(\varkappa\) with \emph{integer} coefficients \(g\), \(h\). As soon as the number \(t\) of unknowns \(\varkappa\) exceeds the number \(2p^2\) of equations, we can use elementary determinant theory to compute from (9)—since \(g\), \(h\) are integers—actual systems of \emph{integer values, not all zero,} for \(\varkappa\) that then satisfy the \(p^2\) equations (8).

Suppose now, in particular, that we have found \(t\) solutions \((\pi^{(\varepsilon)})\) that are \emph{independent} of one another but that, together with any new system \((\pi)\), make up a list of \((t + 1)\) \emph{dependent} solution systems of (3). Then for each further solution we have the system of \(p^2\) equations
\[\varkappa \pi_{ik} + \varkappa_1 \pi_{ik}^{(1)} + \cdots + \varkappa_t \pi_{ik}^{(t)} = 0,\tag{10}\]
with \((t + 1)\) \emph{integers} \(\varkappa\), \(\varkappa_1, \ldots, \varkappa_t\) that do not all vanish; in particular, \(\varkappa \gtrless 0\), since otherwise the \(t\) chosen systems \((\pi^{(\varepsilon)})\) would be dependent\Fn{But the \(t\) numbers \(\varkappa_1, \ldots, \varkappa_t\) may very well all vanish, which indicates a correspondence with the special valence \(w = 0\).}. Of course, in place of the \NFolio{II}{543}\((\pi^{(1)})\), \ldots, \((\pi^{(t)})\) we can also start with any other list of linearly independent solution systems of problem (3). But from equations (10), by a very familiar argument in arithmetic\Fn{See, for example, Dirichlet–Dedekind, \emph{Zahlentheorie} p. 489 of the 3rd edition.}, \emph{we see that every other way of proceeding again leads to exactly \(t\) linearly independent solution systems of \((3)\), no more and no fewer.}

The integer \(t\) gives us an extremely important characteristic of the algebraic configuration \(F_n\) we are given, in light of the question we raised at the beginning of the section. We can take it as immediately clear what we mean by a list of linearly dependent or independent classes of singular configurations meeting at the configuration \(F_n\). Then it is clear at once \emph{that exactly \((t - 1)\) independent classes of singular configurations meet at our given configuration \(F_n\), where \(t \geqq 1\) but \(\leqq 2p^2\).}

The case \(t = 1\) indicates a nonsingular surface. Here the \emph{one} solution system (3) \Go{en-2-6-2-s4}{§ 4} is the only one that counts as linearly independent; we must choose the common value of the numbers \(h_{ii}\), \(G_{ii}\) to be nonzero, and the simplest thing is to take it as 1. This solution system can of course also serve, whenever \(t > 1\), as \emph{one} of the \(t\) independent systems \((\pi^{(\varepsilon)})\). But let us note right away that, in choosing such a list when \(t > 1\), we can clearly just as easily leave out the solution that leads to correspondences with valence.

Whether for some particular \(p > 1\) there really are configurations with the maximum number \(t = 2p^2\), whether all the intermediate stages starting from \(t = 1\) can occur, and what the values of the moduli of the surface are in all these cases: these are all important questions, but we cannot go into any of them more closely here.

\SecHead{\SecMark{2-6-2-s7}{§ 7. Constructing a minimal basis for all solution systems (π) of the surface Fₙ}}{§ 7.}{Constructing a minimal basis for all solution systems \((\pi)\) of the surface \(F_n\).}
We have not yet put our answer to the question of all the solution systems \((\pi)\) of problem (3) \Go{en-2-6-2-s6}{§ 6} into the simplest form possible. To reach that form, we must carry on as follows:

First of all, we give the \(t\) independent solution systems \NFolio{II}{544}\((g^{(\varepsilon)}, h^{(\varepsilon)})\) we have chosen the name “\emph{basis},” which we also used on a similar occasion in the previous chapter (\Go{en-f-II-490}{p. 490}), and we write it symbolically as follows:
\[[(\pi^{(1)}), (\pi^{(2)}), \ldots, (\pi^{(t)})]. \tag{1}\]
If \(\varkappa_1, \ldots, \varkappa_t\) are any integers, then
\[\pi_{ik} = \varkappa_1 \pi_{ik}^{(1)} + \varkappa_2 \pi_{ik}^{(2)} + \cdots + \varkappa_t \pi_{ik}^{(t)}\tag{2}\]
is certainly a solution system \((\pi)\) again. But conversely, in general an arbitrary solution system \((\pi)\) can at first be represented in the basis (1) only in the form
\[\pi_{ik} = \frac{\varkappa_1 \pi_{ik}^{(1)} + \varkappa_2 \pi_{ik}^{(2)} + \cdots + \varkappa_t \pi_{ik}^{(t)}}{\varkappa},\tag{3}\]
where \(\varkappa\), \(\varkappa_1, \ldots, \varkappa_t\) are integers, the first of which is nonzero. The aim of our next argument, however, is to prove that a \emph{minimal basis} exists (in the sense of the previous chapter, \Go{en-f-II-491}{p. 491}). In other words, we want to show \emph{that it is possible to choose the basis \((1)\) in such a way that \Sp{all} solution systems \((\pi)\) can be represented in the form \((2)\) itself with \Sp{integer} coefficients \(\varkappa\).}

To this end we go back to the \(t\) systems of \(2p^2\) integers \(g\), \(h\) each that belong to the basis (1) we chose at the start. Then if \((g, h)\) is any new solution system, we have \(2p^2\) equations
\[\left\{\begin{aligned} - \varkappa g_{ik} + \varkappa_1 g_{ik}^{(1)} + \varkappa_2 g_{ik}^{(2)} + \cdots + \varkappa_t g_{ik}^{(t)} &= 0, \\ - \varkappa h_{ik} + \varkappa_1 h_{ik}^{(1)} + \varkappa_2 h_{ik}^{(2)} + \cdots + \varkappa_t h_{ik}^{(t)} &= 0, \end{aligned}\right. \tag{4}\]
where \(\varkappa\), \(\varkappa_1\), \(\varkappa_2, \ldots\) are integers, the first of which is nonzero. Of these \(2p^2\) equations, which are \emph{homogeneous} in the \((t + 1)\) unknown integers \(\varkappa\), exactly \(t\) are linearly independent. We pick out \(t\) such equations (4) and, for greater uniformity, write them in the form
\[- \varkappa l_\vartheta + \varkappa_1 l_\vartheta^{(1)} + \varkappa_2 l_\vartheta^{(2)} + \cdots + \varkappa_t l_\vartheta^{(t)} = 0, \tag{5}\]
where the index \(\vartheta\) (just like \(\varepsilon\)) is to range over \(\vartheta = 1,\penalty300  2,\penalty300  \cdots,\penalty300  t\). Now, since these \(t\) rows of integers \(l\) are meant to be nothing other than certain \(t\) rows of integer coefficients in (4), all that is required in choosing the \(t\) rows in question from (4) is \emph{that the determinant}
\[D(l_\vartheta^{(\varepsilon)}) = \begin{vmatrix} l_1^{(1)}, & l_1^{(2)}, & \cdots, & l_1^{(t)} \\ l_2^{(1)}, & l_2^{(2)}, & \cdots, & l_2^{(t)} \\ \hdotsfor{4} \\ l_t^{(1)}, & l_t^{(2)}, & \cdots, & l_t^{(t)} \end{vmatrix} \tag{6}\]
\NFolio{II}{545}\emph{have a nonzero value;} otherwise, since \(\varkappa \gtrless 0\), the chosen \(t\) equations (5) are not linearly independent. Note in particular that this condition \(D(l_\vartheta^{(\varepsilon)}) \gtrless 0\) has nothing to do with the \((t + 1)\)st solution \((g, h)\) before us.

We go back from equations (5) to system (4) as follows. Clearly, we have the representations
\[g_{ik}^{(\varepsilon)} = \sum_{\vartheta=1}^{t} \alpha_\vartheta^{(i,k)} l_\vartheta^{(\varepsilon)}, \quad h_{ik}^{(\varepsilon)} = \sum_{\vartheta=1}^{t} \beta_\vartheta^{(i,k)} l_\vartheta^{(\varepsilon)}, \tag{7}\]
\emph{where \(\alpha\), \(\beta\) are fixed coefficients depending solely on the choice of equations \((4)\) made in \((5)\).} In particular, the \(\alpha\), \(\beta\) do not depend on \(\varepsilon\), and using the integers \(l_1, \ldots, l_t\) given in (5) for the \((t + 1)\)st solution \((g, h)\), we find the representations
\[g_{ik} = \sum_{\vartheta=1}^{t} \alpha_\vartheta^{(i,k)} l_\vartheta, \quad h_{ik} = \sum_{\vartheta=1}^{t} \beta_\vartheta^{(i,k)} l_\vartheta. \tag{8}\]

This clears much of the ground for our argument: \emph{We have assigned to each solution \((g, h)\) a system of integers \(l_1\), \(l_2, \ldots, l_t\), uniquely determined by the choice \((5)\), which we have made and now keep fixed.} We can therefore speak of a solution system \((l_\vartheta)\) of our problem (3) \Go{en-2-6-2-s6}{§ 6}, and conversely the \(g\), \(h\) follow \emph{uniquely} from the system \((l_\vartheta)\) by (8). Our basis (1) now becomes the basis
\[[(l_\vartheta^{(1)}), (l_\vartheta^{(2)}), \ldots, (l_\vartheta^{(t)})],\tag{9}\]
and we call the determinant \(D(l_\vartheta^{(\varepsilon)})\) given in (6) the \emph{discriminant of the basis \((9)\); this discriminant has a nonzero integer value.} If \(\varkappa_1, \ldots, \varkappa_t\) are any \(t\) \emph{integers}, the \(t\) integers
\[l_\vartheta = \varkappa_1 l_\vartheta^{(1)} + \varkappa_2 l_\vartheta^{(2)} + \cdots + \varkappa_t l_\vartheta^{(t)}, \tag{10}\]
formed for \(\vartheta = 1, \ldots, t\), also constitute a solution system of our problem. In general, however, an arbitrary solution system \((l_\vartheta)\) of this kind can at first be represented using the basis (9) only in the form
\[l_\vartheta = \frac{\varkappa_1 l_\vartheta^{(1)} + \varkappa_2 l_\vartheta^{(2)} + \cdots + \varkappa_t l_\vartheta^{(t)}}{\varkappa},\tag{11}\]
where \(\varkappa\), \(\varkappa_1\), \(\varkappa_2, \ldots\) are integers, the first of which, \(\varkappa\), is nonzero.

But now everything is ready for us to repeat at once the deduction which, in discussing the integral forms of a surface \(F_n\) above (\Go{en-f-II-492}{p. 492}), convinced us that a \NFolio{II}{546}minimal basis exists. If there is a solution (11) that cannot yet be put in the form (10), then there is also such a solution (11) in which \(\varkappa\) is a prime number that does not divide all the numbers \(\varkappa_1, \ldots \varkappa_t\) at once. If, say, \(\varkappa_\zeta\) is relatively prime to \(\varkappa\), let \(\alpha\) and \(\beta\) be integers that satisfy the equation \(\alpha\varkappa_\zeta + \beta\varkappa = 1\). We will then have a solution system in
\[\overline{l}_\vartheta^{(\zeta)} = \alpha l_\vartheta + \beta l_\vartheta^{(\zeta)}\tag{12}\]
as well. It can again be written in the form (11), only the integer coefficients in the numerator have changed, and in particular \(\varkappa_\zeta\) has been replaced by 1. If we now change the basis (9) by replacing the system of \(t\) integers \(l_1^{(\zeta)}, \ldots, l_t^{(\zeta)}\) by the \(t\) numbers \(\overline{l}_1^{(\zeta)}, \ldots, \overline{l}_t^{(\zeta)}\) given in (12), we again get a basis. For the corresponding discriminant \(D'\) is, as we can see from formula (6) by what we have just done, equal to \(\frac{D}{\varkappa}\) and hence \(\gtrless 0\). But since \(D'\), as the determinant of certain \(t^2\) numbers, is itself an integer, \(\varkappa\) was a divisor of \(D\). Here we see again that the reduction process just begun can be carried out only a \emph{finite} number of times; the existence of the desired minimal basis is thus clear.

A very familiar argument will also show that, once we have chosen a minimal basis, the \(t\) integers \(\varkappa_1, \ldots, \varkappa_t\) that enter the representation of any solution \((g, h)\) of our problem are always \emph{uniquely} determined. Indeed, otherwise the \(t\) solutions of the minimal basis could not be independent.

From now on, by (1) we always mean a minimal basis, though of course this too can be chosen in all sorts of ways. In fact, we will always have another such basis in
\[[(\overline{\pi}^{(1)}), (\overline{\pi}^{(2)}), \ldots (\overline{\pi}^{(t)})]\]
if we write
\[\overline{\pi}_{ik}^{(\zeta)} = \varkappa_1^{(\zeta)} \pi_{ik}^{(1)} + \varkappa_2^{(\zeta)} \pi_{ik}^{(2)} + \cdots + \varkappa_t^{(\zeta)} \pi_{ik}^{(t)}\]
and take care only that the determinant \(| \varkappa_\varepsilon^{(\zeta)} |\) of the \(t^2\) integers \(\varkappa\) is equal to unity. But for our purposes hereafter there is no need to make a particular choice from the outset. Let us note only that, clearly, we can always easily avoid any particular solution in choosing the minimal basis, whenever we wish to.

\NFolio{II}{547}\SecHead{\SecMark{2-6-2-s8}{§ 8. Actual existence of all arithmetically possible correspondences. Choosing a minimal basis [Kε] of t correspondences on Fₙ}}{§ 8.}{Actual existence of all arithmetically possible correspondences. Choosing a minimal basis \([K_\varepsilon]\) of \(t\) correspondences on \(F_n\).}
For any given correspondence on \(F_n\) of the kind specified in \Go{en-2-6-2-s2}{§ 2}, we set up, l. c., the \(p\) integral relations
\[\sum_{r=1}^{\alpha} j_i(y_r) = \sum_{k=1}^{p} \pi_{ik} j_k(x) + \pi_i, \tag{1}\]
and we stress once more \emph{that the \(p^2\) coefficients \(\pi_{ik}\) are indeed uniquely determined by the given correspondence.} The opposite assumption would at once imply linear identities among the \(p\) integrals \(j_1(x), \ldots, j_p(x)\), and there can be no such identities. The \(\pi_{ik}\) of relations (1) can now be represented in the minimal basis of the previous section in a uniquely determined way. This gives us the link between the correspondence in question and the general discussion of the previous section, a link we will follow up in the next section.

Now, however, we must turn the question right around: \emph{Does a correspondence also belong to \Sp{every} solution system \((\pi)\) we found in § \(7\) on \(F_n\)?} And the answer is \emph{that there is not just one correspondence but an unlimited number belonging to each individual solution \((\pi)\).} Of course, we do not mean here to give a full account of the manifold of correspondences belonging to a single solution \((\pi)\). We do not yet have the means to do so. For although the integral relations (1) are uniquely determined when the correspondence is given, merely giving these relations—that is, fixing the values \(\pi_{ik}\), \(\pi_i\) and the number of terms \(\alpha\) on the left of (1)—in general does not determine the correspondence uniquely at all. In fact, we know (from the inversion problem (\Go{en-f-II-512}{p. 512} ff.)) of only a single case in which relations (1) \emph{uniquely} determine the \(\alpha\) points \(y_r\) from the point \(x\): \emph{this happens when we take \(\alpha = p\) and make an assumption, to be specified in a moment, about the constants \(\pi_i\).} For \(\alpha > p\), the rule is that the inversion problem (1) gives a multiply infinite manifold of solution systems \(y_r\), and it is not clear at first how to pick out the corresponding correspondences from this manifold. The same can be true for \(\alpha \leqq p\) at particular values of \(\pi_i\).

That being so, for any given \NFolio{II}{548}solution system \((\pi)\) we now assume \(\alpha = p\) and write in place of (1) the relations
\[\sum_{r=1}^{p} j_i(y_r) = \sum_{k=1}^{p} \pi_{ik} j_k(x) + \pi_i, \tag{2}\]
taking the constants \(\pi_i\) to be chosen in any way we like. For a given \(x\), by the general inversion theorem, we can always specify \emph{one} system of points \(y_r\) that satisfies (2), as we proved on \Go{en-f-II-514}{p. 514} ff. But if any other solution systems are to occur, they must be “equivalent” to the system of points \(y_r\) already found. Since, however, a \(p\)-valent algebraic function is always a special function (I, \Go{en-f-I-554}{p. 554}), in this case we would have a special system of points in \(y_1, \ldots, y_p\), that is, the \(p\) points \(y_r\) on the normal curve \(C_{2p-2}\) of the forms \(\varphi\) would lie in \emph{one} plane. But, as is easy to show, we can always avoid this exceptional case, which in the theory of Abelian functions is called the case of indeterminacy of the inversion problem, by changing the lower limits of the integrals on the left of (2), or (which comes to the same thing) by changing the values \(\pi_i\). Then, after a suitable choice of \(\pi_i\), at a first chosen point \(x\) there is just one uniquely determined system of points \(y_1, \ldots, y_p\) satisfying equations (2). And by analytic continuation from that first point \(x\) it is easy to see that the same holds for all the other points \(x\) of the surface \(F_n\).

We see at once \emph{that we have thus found a \(p\)-valued correspondence which meets all the assumptions of § \(2\).} But even within this restricted range \(\alpha = p\), we have shown that, corresponding to all the suitable systems of values \(\pi_i\), there are an unlimited number of correspondences belonging to the \emph{one} solution \((g, h)\).

Now let any \(\alpha\)-\(\beta\)-valued correspondence on \(F_n\) be given; we may call it simply \(K\). To represent this correspondence \(K\) analytically, we start just as we did above (\Go{en-f-II-535}{p. 535}) for the special case of ordinary correspondences, that is, we form the product of prime forms
\[f(x, y) = P(y, y_1) P(y, y_2) \cdots P(y, y_\alpha). \tag{3}\]
The equation \(f(x, y) = 0\) then gives an exact representation of our correspondence \(K\), in the sense already explained on \Go{en-f-II-535}{p. 535}. But to turn the form \NFolio{II}{549}\(f(x, y)\) into a \emph{function}\Fn{The function to be given in formula (4) is algebraic only for a correspondence of valence \emph{zero}.} on the surface \(F_n\), albeit a transcendental one, we introduce two new points \(\xi\), \(\eta\) and, just as in (4) \Go{en-f-II-522}{p. 522}, write
\[\Omega(x, y | \xi, \eta) = \frac{f(x, y) f(\xi, \eta)}{f(x, \eta) f(\xi, y)}. \tag{4}\]
\emph{With a suitable particular choice of \(\xi\), \(\eta\), the equation \(\Omega(x, y | \xi, \eta) = 0\), with only \(x\), \(y\) still variable, will then give an exact representation not only of our \(\alpha\)-valued correspondence \(K\) but also of its inverse correspondence.} But, as we have already indicated, \(\Omega\) in general is only a transcendental function of four points of the surface, multiplied by an exponential factor if one of the four points \(x\), \(y\), \(\xi\), \(\eta\) describes a period path.

Finally, go back to the minimal basis of \(t\) solution systems \((\pi^{(\varepsilon)})\) chosen in the previous section. For each of these we are at least sure, as we proved above, that \(p\)-valued correspondences exist, and we may now choose one correspondence for each solution system \((\pi^{(\varepsilon)})\). Let \(K_\varepsilon\) be the name of the correspondence belonging to the system \((\pi^{(\varepsilon)})\), and let the \(t\) correspondences \(K_1, \ldots, K_t\) together form what we will now call a \emph{minimal basis of correspondences on the surface \(F_n\)}. Finally, exactly as prescribed in (3) and (4), find for each correspondence \(K_\varepsilon\) the following analytic function of the four points \(x\), \(y\), \(\xi\), \(\eta\) on the surface \(F_n\)\Fn{As an aside, note that the form \(f(x, y)\) can also be made into a \emph{function} on the surface as follows:
\[\psi(x, y) = \prod_{r=1}^{p} \sqrt{\varphi_y \varphi_{y_r}} P(y, y_r), \tag{5}\]
where \(\varphi\) is any contact form of the first kind on \(F_n\). Of course, an expression of this sort can be formed at once for any other \(\alpha\)-valued correspondence as well. \NPar From this expression we get a rule for finding the number \(\beta\) of our \(p\)-\(\beta\)-valued correspondence. For one can easily count from the right-hand side of (5) that with the point \(y = y_0\) fixed, the function \(\psi(x, y_0)\) of \(x\) has exactly \(p \cdot \beta\) zeros on \(F_n\), counted with multiplicity, if the inverse of \(K\) is a \(\beta\)-valued correspondence. Since \(\psi(x, y_0)\) is a \emph{function} on the surface and, moreover, is discontinuous nowhere on \(F_n\), a familiar rule (cf. Neumann, \emph{Riemann's Theorie der Abel'schen Integrale}, \Go{en-f-II-43}{p. 43} of the 2nd edition) gives us the formula for \(\beta\):
\[\beta = \frac{1}{2i\pi p} \int d \log \psi(x, y_0), \tag{6}\]
integrated over the closed boundary of the surface \(F_n\) after it has been cut along \(a_i\), \(b_i\), \(c_i\) to make a simply connected region. Mr. Hurwitz actually carried out this integration (cf. Math. Ann. vol. 28 p. 579), using our earlier formulas (4), (5) \Go{en-f-II-526}{p. 526}. He found the symmetric expression for \(\beta\):
\[\beta = \sum_{i,k} (G_{ik} h_{ik} - g_{ik} H_{ik}), \tag{7}\]
which we did not want to leave out here.}: \NFolio{II}{550}\[\Omega_\varepsilon(x, y | \xi, \eta) = \frac{f_\varepsilon(x, y) f_\varepsilon(\xi, \eta)}{f_\varepsilon(x, \eta) f_\varepsilon(\xi, y)}. \tag{8}\]
Using these \(t\) functions \(\Omega_1, \ldots, \Omega_t\) belonging to the minimal basis \([K_1,\penalty300  K_2,\penalty300  \ldots,\penalty300  K_t]\), we will now be able to give a distinctive algebraic representation of the function (4) for any further correspondence \(K\) on \(F_n\).

\SecHead{\SecMark{2-6-2-s9}{§ 9. Representation of all correspondences on Fₙ by means of the minimal basis [Kε]. The general correspondence formula}}{§ 9.}{Representation of all correspondences on \(F_n\) by means of the minimal basis \([K_\varepsilon]\). The general correspondence formula.}
If we take the correspondences of the minimal basis \([K_1, \ldots, K_t]\), or their functions \(\Omega_\varepsilon\), as fixed and given, we can (still following the course of Hurwitz's theory) represent any further correspondence \(K\) on the surface in the following way, using those functions \(\Omega_\varepsilon\) and otherwise only algebraic functions:

First we express the \(\pi_{ik}\) of the correspondence \(K\) in terms of the \(\pi_{ik}^{(\varepsilon)}\) of the minimal basis, in the form (2) \Go{en-f-II-544}{p. 544}. The uniquely determined integers \(\varkappa_1, \ldots, \varkappa_t\) that serve as coefficients here are to be called the “\emph{characters}” of the correspondence \(K\) relative to the minimal basis \([K_\varepsilon]\). As we have already indicated, we assume that \(K\) is not one of the correspondences \(K_\varepsilon\); otherwise the argument that follows would still hold, but it would lose its real point.

Next, form the following quotient from the function \(\Omega(x, y | \xi, \eta)\) of \(K\) and the functions \(\Omega_\varepsilon\) of the \(K_\varepsilon\):
\[F(x, y | \xi, \eta) = \frac{\Omega(x, y | \xi, \eta)}{\prod_{\varepsilon=1}^{t} [\Omega_\varepsilon(x, y | \xi, \eta)]^{\varkappa_\varepsilon}}, \tag{1}\]
where \(\varkappa_\varepsilon\) means the characters of \(K\). We then again have the theorem: \emph{\(F(x, y | \xi, \eta)\) is a quantity depending on four points \(x\), \(y\), \(\xi\), \(\eta\) which is algebraic as a function of each of these points on the surface \(F_n\).}

\NFolio{II}{551}The proof uses the same argument we gave in \Go{en-2-6-2-s5}{§ 5} for the special case of correspondences with valence. First take \(F\) as a function of \(y\) with \(x\), \(\xi\), \(\eta\) fixed. If \(y\) describes the path \(b_i\), each individual \(\Omega\) certainly returns to itself; but if \(y\) describes the path \(a_i\), each \(\Omega\) acquires the factor
\[e^{2i\pi \sum\limits_{r} j_i^{y_r, \eta_r}} = e^{2i\pi \sum\limits_{k=1}^{p} \pi_{ik} [j_k(x) - j_k(\xi)]}.\]
Now it follows directly from equation (2) \Go{en-f-II-544}{p. 544} that the quotient \(F\) itself stays unchanged. It is therefore certainly single-valued in \(y\) and hence (since no essential singularities occur) algebraic. Next let the point \(x\) describe a period path with \(y\), \(\xi\), \(\eta\) fixed. As above, it follows that \(F\) returns multiplied by an exponential factor of the form
\[e^{\sum\limits_{k=1}^{p} C_k j_k^{y, \eta}}.\]
But here again all the constants \(C\) must vanish, since otherwise, after \(x\) has described the path, \(F\) would no longer depend algebraically on \(y\). So \(F\) is also single-valued in \(x\) and hence algebraic. Finally, the points \(\xi\), \(\eta\) are taken care of by the observation that clearly
\[F(\xi, \eta | x, y) = F(x, y | \xi, \eta)\tag{2}\]
holds.

Solving equation (1) for \(\Omega\) gives the following main theorem: \emph{The function \(\Omega(x, y | \xi, \eta)\) whose vanishing gives an exact representation of the correspondence \(K\) on \(F_n\), chosen arbitrarily except that it must differ from \(K_\varepsilon\)\Fn{For \(K = K_\varepsilon\), formula (3) simply gives the identity \(\Omega_\varepsilon = \Omega_\varepsilon\), since \(F\) is then constant, namely \(= 1\).}, can be represented by means of the minimal basis \([K_\varepsilon]\) as follows:}
\[\Omega(x, y | \xi, \eta) = F(x, y | \xi, \eta) \prod_{\varepsilon=1}^{t} [\Omega_\varepsilon(x, y | \xi, \eta)]^{\varkappa_\varepsilon}, \tag{3}\]
\emph{where \(\varkappa_\varepsilon\) are the characters of \(K\), and \(F\) is an algebraic function of the four points \(x\), \(y\), \(\xi\), \(\eta\) of the surface, uniquely assigned to \(K\).}

It is interesting to see how our treatment of correspondences with valence in \Go{en-2-6-2-s5}{§ 5} fits into the general scheme we now have. Take \(F_n\) to be a nonsingular surface, for example. Then we have \(t = 1\), and the simplest way to form a minimal basis \NFolio{II}{552}is to use the one-to-one correspondence in which each point of the surface corresponds to itself\Fn{We can call this the “identity” correspondence.}. The valence of this correspondence is \(-1\), and clearly \(\Omega_1\) in this special case becomes
\[\Omega_1(x, y | \xi, \eta) = \frac{P(x, y) P(\xi, \eta)}{P(x, \eta) P(\xi, y)}. \tag{4}\]
Now \(-w\) is the character of a \(w\)-valent correspondence on \(F_n\), so as we can see formula (1) becomes the equation written in \Go{en-2-6-2-s5}{§ 5} as (3).

But on the other hand we have now, in fact, gained a complete overview of \emph{all the algebraic correspondences on our surface} \(F_n\). For we may choose in (3) any system of positive or negative integers for \(\varkappa_1, \ldots, \varkappa_t\), and for \(F\) any algebraic function of the four points \(x\), \(y\), \(\xi\), \(\eta\) of the surface satisfying condition (2). Setting the expression (3) thus formed equal to zero will then \emph{always} define one of our correspondences, as one can easily see. But once a minimal basis is chosen, every correspondence on \(F_n\) leads to just \emph{one} expression (3), so we also have an overview of all the correspondences with the same characters, that is, with the same solution system \((\pi)\); here it is only the algebraic function \(F\) that we are still free to choose.

As a final application of the results just reached, one that is especially important for what we will do later, let us derive a formula expressing the number \(\nu\) of coincidences of an arbitrary correspondence in a distinctive way. For correspondences with valence, one thing made it somewhat awkward to compute the number \(\nu\) of coincidences: the correspondence chosen for the minimal basis, which comes from setting the function (4) equal to zero, vanishes identically when the points \(x\), \(y\) coincide. Now even for the correspondences \(K_1, \ldots, K_t\) chosen in the previous section for arbitrary \(t\), it might happen that a certain number of the corresponding points \(y_1, \ldots, y_p\) coincide as a rule with the point \(x\). But then all we need to do is change the constants \(\pi_i\) in the defining equations (2) \Go{en-f-II-548}{p. 548} to replace the correspondence \(K_\varepsilon\) in question by another one for which the \(p\) corresponding points \(y_r\) do not in general coincide with \(x\).

Now let \(K\) be any \(\alpha\)-\(\beta\)-valued correspondence on \(F_n\), and \NFolio{II}{553}let us assume for this one too that the \(\alpha\) assigned points \(y_r\) do not in general coincide with \(x\)\Fn{For if this should happen, \(K\) contains the identity correspondence with a certain multiplicity. Remove it and apply the following argument to the correspondence that remains.}. Then, after a suitable choice of \(\xi\), \(\eta\), put \(x = y\) straightaway in the associated \(\Omega(x, y | \xi, \eta)\). This gives us a (transcendental) function
\[\Psi(x) = \Omega(x, x | \xi, \eta) = \frac{f(x, x) f(\xi, \eta)}{f(x, \eta) f(\xi, x)}\tag{5}\]
whose zeros on \(F_n\) are the points of coincidence of our \(\alpha\)-\(\beta\)-valued correspondence. If we call the number of coincidences \(\nu\), as before, then by (5) the difference \((\nu - \alpha - \beta)\) is the excess of the number of zeros of \(\Psi(x)\) on \(F_n\) over the number of its points of discontinuity\Fn{This gives us a quite direct calculation of the number \(\nu\), using the formula
\[\nu - \alpha - \beta = \frac{1}{2i\pi} \int d \log \Psi(x),\]
again integrating in the positive direction over the whole boundary of the cut-open \(F_n\). By carrying out this integration, Mr. Hurwitz finds (l. c. p. 576) the formula for \(\nu\):
\[\nu = \alpha + \beta - (h_{11} + h_{22} + \cdots + h_{pp} + G_{11} + G_{22} + \cdots + G_{pp}), \tag{6}\]
which, however, we do not use further in the text. Note especially how this quite general formula includes the Cayley–Brill correspondence principle (9) \Go{en-f-II-539}{p. 539}.}.

We now form this excess \((\nu - \alpha - \beta)\) in particular for the \(t\) correspondences \(K_\varepsilon\) of the minimal basis, and call it \(e_\varepsilon\) for the correspondence \(K_\varepsilon\). Then \(e_1\), \(e_2, \ldots, e_t\) are certain \(t\) \emph{integers}, \emph{uniquely determined once the minimal basis is chosen}\Fn{By formula (6), we have simply
\[- e = h_{11} + h_{22} + \cdots + h_{pp} + G_{11} + G_{22} + \cdots + G_{pp}. \tag{7}\]
}. To compute the number \(\nu\) for the correspondence \(K\), go back to the representation (3) of its \(\Omega(x, y | \xi, \eta)\). By its definition (1), the algebraic function \(F\) too cannot vanish identically or become identically infinite when \(x = y\). It follows from the expression on the right of (3) that for \(K\) the difference \((\nu - \alpha - \beta)\) has the value
\[\varkappa_1 e_1 + \varkappa_2 e_2 + \cdots + \varkappa_t e_t.\]
This brings us to the following law: \emph{The number \(\nu\) of coincidences of any \(\alpha\)-\(\beta\)-valued algebraic correspondence \(K\) on the surface \(F_n\) is given by the formula:} \NFolio{II}{554}\[\nu = \alpha + \beta + \varkappa_1 e_1 + \varkappa_2 e_2 + \cdots + \varkappa_t e_t,\tag{8}\]
\emph{where \(\varkappa_1, \ldots, \varkappa_t\) are the characters of \(K\) relative to the minimal basis \([K_\varepsilon]\), and \(e_1, \ldots, e_t\) are certain \(t\) integers uniquely determined by this basis.} We have been all the more glad to derive equation (8), which we will from now on cite as the \emph{Hurwitz correspondence formula}, because we will come back to it again and again in the class number relations of higher levels: \emph{The right-hand sides of the class number relations will in fact be the particular forms of the general expression \((8)\) in the domain of modular correspondences.}

Finally, note what happens to formula (8) when we pass to any other minimal basis \([K_\varepsilon]\) (cf. \Go{en-f-II-546}{p. 546}). The \(e_1, \ldots, e_t\) then undergo a certain homogeneous linear substitution with integer coefficients and determinant 1, while the numbers \(\varkappa_1, \ldots, \varkappa_t\) undergo precisely the \emph{contragredient} substitution. For just this reason, the value of \(\nu\) stays exactly the same, as it must. Incidentally, it is easy to see that, in view of our earlier results, formula (8) follows from formulas (6) and (7) given below the text.

\SecHead{\SecMark{2-6-2-s10}{§ 10. Remarks on Riemann surfaces with single-valued transformations into themselves}}{§ 10.}{Remarks on Riemann surfaces with single-valued transformations into themselves.}
From the theory of modular functions we know many examples of Riemann surfaces that admit single-valued (rational) transformations into themselves. It is very interesting that the theory of such surfaces fits into the general theory of correspondences we have just outlined: \emph{Indeed, each such transformation of a surface into itself is clearly nothing other than a \(1\)-\(1\) algebraic correspondence defined on this \(F_n\).} Let us add a few remarks about this way of looking at it\Fn{For these particular Riemann surfaces, we also refer to the richly informative paper of Mr. Hurwitz, \emph{Über diejenigen algebraischen Gebilde, welche eindeutige Transformationen in sich zulassen}, Göttinger Nachrichten of Feb. 5, 1887 (reprinted in vol. 32 of Math. Ann.), a paper that also gave valuable new results for the general theory of correspondences.}.

When the surface \(F_n\) has \emph{genus} \(p = 1\), we already gave all its single-valued transformations into itself earlier (\Go{en-f-II-240}{p. 240}). Unless the period ratio happened to be \NFolio{II}{555}\(\omega = i\) or \(\omega = \varrho\), the integral \(u\) put an arbitrary single-valued transformation of \(F_n\) in the form \(u' = \pm u + c\). For \(\omega = i\), the transformations \(u' = \pm iu + c\) were added, and for \(\omega = \varrho\), the transformations \(u' = \varrho^{\pm 1} u + c\). Thus if we are in neither the harmonic nor the equianharmonic case (i.e. \(\omega = i\) or \(\varrho\), respectively), a transformation of \(F_n\) into itself is clearly a 1-1 correspondence with valence, with the particular valence \(w = -1\) or \(w = +1\); the Cayley–Brill correspondence formula then gives \(\nu = 0\) or \(\nu = 4\) for the number of fixed points, in agreement with results already found. If we are to have a \emph{singular} 1-1 correspondence, this can happen only for \(\omega = \varrho\) or \(\omega = i\). We have long known that, in the sense of our earlier investigations (cf. \Go{en-f-II-177}{p. 177} ff.), the surfaces in these cases are \emph{singular} configurations belonging to the determinants \(D = -3\) and \(D = -4\)\Fn{Here we have the lowest special case (\(p = 1\)) of a theorem Mr. Hurwitz stated for arbitrary \(p\); see the concluding results in Article 4 of the paper of Hurwitz just mentioned.}.

For arbitrary \(p\), let us pause over the \(p\) integral relations (2) \Go{en-f-II-525}{p. 525} that we assigned to each correspondence, and thus here to each transformation of \(F_n\) into itself. What is special now is that each sum on the left reduces to just one term. If we now differentiate to pass to the forms \(\varphi\) of our configuration \(F_n\), the integral relations give
\[\varphi_i' = \pi_{i1}\varphi_1 + \pi_{i2}\varphi_2 + \cdots + \pi_{ip}\varphi_p, \quad (i = 1, 2, \cdots, p). \tag{1}\]
So we are back at exactly the setup already given in vol. I, \Go{en-f-I-604}{p. 604}.

A first indication of when configurations with single-valued transformations into themselves occur comes from the following argument. Let \(p > 2\) and let the surface \(F_n\) admit at least one transformation into itself other than the identity. Suppose here that \(F_n\) is \emph{not} a singular surface. Then the transformation in question gives a 1-1 correspondence with valence. By (1) \Go{en-f-II-535}{p. 535}, formulas (1) in this case give \(\varphi_i' = - w\varphi_i\), and since the inverse correspondence also has valence \(w\), it follows that \(w = +1\) or \(w = -1\). Now examine the corresponding algebraic function (3) \Go{en-f-II-536}{p. 536}, say as a function of \(y\); in both cases \(w = \pm 1\) it is immediately seen to be a \emph{bivalent} algebraic function on the surface. This gives the \NFolio{II}{556}result, also found by Hurwitz: \emph{A configuration \(F_n\) that admits a single-valued transformation into itself other than the identity is either hyperelliptic or singular (in the sense of the terminology agreed on above).}

Of the regular surfaces \(F_n\) in modular theory, only two were hyperelliptic, and only those of the sixth class, that is, those with branching (2, 3, 6), gave configurations of genus \(p = 1\), while \(p = 0\) occurred only in the lower cases \(n = 2,\penalty300  3,\penalty300  4,\penalty300  5\). In the remaining unbounded manifold of our earlier regular surfaces \(F_n\), which always admitted a large number of single-valued transformations into themselves, we therefore have nothing but examples of singular configurations before us—taking this name in exactly the sense we agreed on for it on \Go{en-f-II-532}{p. 532}.

\clearpage
\UnitStart{2-6-3}{3}{VI, 3. Theory of integrals of the first kind for congruence groups of prime level}{4}
\NFolio{II}{557}\ChapNo{Chapter 3.}\ChapTitle{Theory of integrals of the first kind for congruence groups of prime level.}
Hurwitz’s general theory of correspondences was based first and foremost on the use of integrals of the first kind. Since we want to work out this theory in detail for the surfaces \(F_\mu\) of the congruence groups and the modular correspondences that exist on them, we must first devote a chapter of its own to \emph{the integrals of the first kind belonging to the congruence groups}. Our chief aim here is to find \emph{series expansions in powers of \(r\)} for these integrals that are as clear as possible. We will restrict our discussion to prime levels, apart, of course, from the very lowest composite levels 6, 8, 9, 10. At the beginning of the chapter we will also take the opportunity to consider more generally how the theory of modular forms fits into the general scheme for the theory of forms in the chapter before last. Here above all we will need to set up a \emph{basis of the division polygon}, which we will have to put to important use later.

Already in I, \Go{en-f-I-583}{p. 583}, we carried the integrals of the first kind \(j\) of a surface \(F_\mu\) back to the original polygon \(F_\mu\); we found there \emph{single-valued} functions \(j(\omega)\) of \(\omega\), which we called “transcendental” modular functions. We also noted there (in a footnote) that Hurwitz and Poincaré had taken up the study of the functions \(j(\omega)\) at about the same time. But while Poincaré’s work in this direction turned at once to general automorphic functions, the credit for creating a highly developed theory of integrals of the first kind for the congruence groups belongs entirely to Mr. Hurwitz. We will name the individual papers in question below; but we must mention at once that besides these \NFolio{II}{558}papers the editor also owes Mr. Hurwitz a detailed account, in a letter, of some properties of the integrals \(j(\omega)\) of prime level \(q\). In what follows we will identify more precisely the parts of our discussion that come from this source. The detailed working out of Hurwitz’s ideas in the form in which this chapter presents them is the work of the \Sp{editor}.

\SecHead{\SecMark{2-6-3-s1}{§ 1. The theory of forms on a surface Fμ based on ω₁, ω₂}}{§ 1.}{The theory of forms on a surface \(F_\mu\) based on \(\omega_1\), \(\omega_2\).}
In the chapter before last we already proposed in passing (\Go{en-f-II-484}{p. 484}), for the special surfaces \(F_\mu\) of our earlier investigations, the theory of forms based on \(\omega_1\), \(\omega_2\) as independent variables. The essential difference between the theory of forms we mean here and the one based on \(z_1\), \(z_2\) in the chapter before last is that, when we follow closed paths on \(F_\mu\), \(\omega_1\), \(\omega_2\) do not in general return to their initial values. Instead they take on values \(\omega_1'\), \(\omega_2'\) that come from \(\omega_1\), \(\omega_2\) by a homogeneous modular substitution. Thus \(\omega_1\), \(\omega_2\) are \emph{many-valued} forms on the Riemann surface \(F_\mu\)\Fn{There is nothing at all to prevent us from taking any other function of the surface, just as well as \(z\) or \(\omega\), as the basis for a theory of forms in the way described in the text; only in general we will not find things as simple as they are for \(z\) or \(\omega\).}.

Earlier, for the theory of forms in \(z_1\), \(z_2\), we referred the algebraic configuration to a Riemann surface spread over the plane of \(z = z_1 : z_2\). Its counterpart here would be the associated Riemann surface over the plane of the variable \(\omega = \omega_1 : \omega_2\). Note \emph{that we have this Riemann surface directly before our eyes in the original polygon \(F_\mu\) of the \(\omega\) half-plane.} Even so, in what follows it is usually more convenient to speak of the surface \(F_\mu\) closed up in space, with its division into \(2\mu\) triangles.

The theory of forms for the \(F_\mu\) based on \(\omega_1\), \(\omega_2\) is already contained in a number of scattered passages in the earlier chapters, and here we hardly need do more than recapitulate to make the full connection with the general points of view of the chapter before last.

To begin, say, with the \emph{process of differentiation} often used in vol. I, we have in
\[d\widetilde{\omega} = \omega_1 d\omega_2 - \omega_2 d\omega_1\tag{1}\]
\NFolio{II}{559}\emph{a differential of the surface \(F_\mu\),} which takes the place of the differential \(d\zeta\) used in the general theory (\Go{en-f-II-493}{p. 493}). As we can check at once, \(d\widetilde{\omega}\) is unchanged under homogeneous modular substitutions, \emph{so we have a single-valued differential on the surface.} From its form \(-\omega_2^2 d\omega\) we see that this differential \(d\widetilde{\omega}\) is everywhere finite and nonzero on \(F_\mu\) (in the sense explained on \Go{en-f-II-493}{p. 493}), except perhaps at the points \(a\), \(b\), \(c\). The behavior of \(d\widetilde{\omega}\) is the same at points \(a\), \(b\) surrounded by four and six triangles, respectively; at exceptional points \(a\) and \(b\), on the other hand, \(d\widetilde{\omega}\) becomes infinite to order \(\frac{1}{2}\) and \(\frac{2}{3}\), respectively. Finally, to examine \(d\widetilde{\omega}\) at a point \(c\), we refer \(F_\mu\) to the \(\omega\) half-plane so that the point \(c\) in question corresponds to the cusp \(\omega = i\infty\). Then we have
\[d\widetilde{\omega} = \frac{i\omega_2^2}{2\pi} \cdot \frac{dr}{r}, \tag{2}\]
while \(r^{\frac{1}{n}}\) maps the neighborhood of the point \(c\) of \(F_\mu\) onto a \emph{simply} covered part of the plane of \(r^{\frac{1}{n}}\). From our earlier theorems we get the especially important result \emph{that \(d\widetilde{\omega}\) becomes infinite to order one at every point \(c\) of \(F_\mu\);} but in saying this we disregard, in the sense already specified in I, \Go{en-f-I-694}{p. 694}, the zero that comes from the vanishing of \(\omega_2\) at the point in question of \(F_\mu\)\Fn{In passing, let us mention those special surfaces \(F_\mu\) that have no exceptional points \(a\), \(b\), and on which the same number of triangles, say \(2n\), meet at every point \(c\). On such an \(F_\mu\), \(\sqrt[n]{\Delta}\) is an \emph{integral} form that vanishes on \(F_\mu\) in just the same way as \(d\widetilde{\omega}\) becomes infinite. Thus in
\[d\widetilde{\omega} = (\omega_1 d\omega_2 - \omega_2 d\omega_1) \sqrt[n]{\Delta}\tag{3}\]
we have a differential of \(F_\mu\) which, although of fractional order \(\frac{2n - 12}{n}\), is finite and nonzero over the whole surface.}.

The differential \(d\widetilde{\omega}\) brings us at once to the \emph{prime form belonging to \(F_\mu\) (or to \(\omega_1\), \(\omega_2\)), as a transcendental single-valued modular form depending on two points, \(\omega\) and \(\omega'\), and of dimension one in each set of variables.} It is easy to pass from the form given under (8) \Go{en-f-II-505}{p. 505} to the prime form meant here: we simply replace the earlier differential \(d\zeta\) by \(d\widetilde{\omega}\) and write, more precisely,
\[P(\omega, \omega') = \sqrt{- d\widetilde{\omega} \cdot d\widetilde{\omega}' \cdot e^{-\Pi_{\omega, \omega'}^{\omega + d\omega, \omega' + d\omega'}}}, \text{ lim. } d\omega = 0, d\omega' = 0. \tag{4}\]
\NFolio{II}{560}The results follow at once: The form \(P(\omega, \omega')\) vanishes to order one on \(F_\mu\) if the two points \(\omega\), \(\omega'\) coincide on the surface; it becomes infinite on \(F_\mu\) to orders \(\frac{1}{2}\), \(\frac{1}{3}\), \(\frac{1}{4}\) at the points \(c\) and at the exceptional points \(b\) and \(a\), respectively. But the behavior of \(P(\omega, \omega')\) under periods has remained the same as for the original form \(P(x, y)\) of the prime form.

We need not go over again what we mean by the \emph{algebraic forms} of \(F_\mu\), and in particular by the \emph{integral} algebraic forms; for the latter in particular, cf. the discussion on \Go{en-f-II-362}{p. 362} ff. For the congruence groups in particular, we know a great many integral forms from the preceding part. These include the division values \(\wp_{\lambda\mu}\), \(\wp_{\lambda\mu}'\), as well as the moduli \(\mathsf{A}\), \(\mathsf{B}\), \(z_\alpha\), \(y_\alpha\). In the general discussion on \Go{en-f-II-362}{p. 362} ff., incidentally, alongside modular forms belonging \emph{absolutely} to \(F_\mu\) we also considered forms that acquire constant factors (roots of unity) along closed paths. Let us agree at once that for now we will deal only with forms that belong to \(F_\mu\) in the absolute sense.

In our earlier investigations we have never pursued the line of thought that would give us a \emph{basis} for the integral modular forms of a \(\Gamma_\mu\). For this, especially if we want a minimal basis, we would have to find \(\mu\) integral modular forms \(G_1(\omega_1, \omega_2)\), \(G_2(\omega_1, \omega_2)\), \(\ldots\) of \(\Gamma_\mu\) in terms of which every integral modular form of \(\Gamma_\mu\) could be written in the form
\[g_1 G_1 + g_2 G_2 + \cdots + g_\mu G_\mu\]
with integral forms \(g_1\), \(g_2 \ldots\) of level \emph{one}. Here, however, we will construct bases only for a special class of surfaces \(F_\mu\), and we will make no particular point of actually getting minimal bases. Specifically, we want to form a \emph{basis of the division polygon \(F_{\frac{1}{2}\varphi\psi}\)}, and for simplicity we will take the case of a \emph{prime level \(q\)} from the start. If we restrict ourselves further to representing integral modular forms of \emph{even} dimension, we have the special division equation of the \(\wp\) function ready to use:
\[\wp^{\frac{q^2 - 1}{2}} + a g_2 \wp^{\frac{q^2 - 5}{2}} + b g_3 \wp^{\frac{q^2 - 7}{2}} + c g_2^2 \wp^{\frac{q^2 - 9}{2}} + \cdots = 0.\tag{5}\]
Among the roots of (5), however, there are in all \(\frac{q - 1}{2}\) division values \(\wp_{0,1}\), \(\wp_{0,2}\), \(\wp_{0,3}\), \(\ldots\) belonging to the \NFolio{II}{561}division polygon \(F_{\frac{q^2 - 1}{2}}\), if we keep to the way we agreed earlier to fit it into the triangle tessellation of the \(\omega\) half-plane (\Go{en-f-II-20}{p. 20}). The fact, incidentally, that not just one but as many as \(\frac{1}{2}(q - 1)\) roots of (5) belong to the division polygon corresponds to the fact that \(\frac{1}{2}(q - 1)\) transformations forming a cyclic group carry the polygon into itself.

Choose the number \(\mu\) now arbitrarily from \(1,\penalty300  2,\penalty300  \ldots,\penalty300  \frac{1}{2}(q - 1)\). Then, by the general discussion on \Go{en-f-II-490}{p. 490} ff., we have in
\[\left[ 1, \wp_{0,\mu}, \wp_{0,\mu}^2, \cdots, \wp_{0,\mu}^{\frac{q^2 - 3}{2}} \right]\tag{6}\]
a basis of the division polygon. The discriminant of this basis, which we will always denote by \(D_\wp\) from now on, is given by
\[D_\wp = \left\{ \prod (\wp_{\varkappa,\lambda} - \wp_{\varkappa',\lambda'}) \right\}^2, \tag{7}\]
where, as usual, the product runs over all differences between two distinct roots of (5). The discriminant (7) is an integral modular form of level one. But it can vanish only at the cusp \(\omega = i\infty\) of the initial triangle; for from (7) \Go{en-f-II-276}{p. 276} we calculate at once that
\[\wp_{\varkappa,\lambda} - \wp_{\varkappa',\lambda'} = - \frac{\sigma_{\varkappa - \varkappa', \lambda - \lambda'} \sigma_{\varkappa + \varkappa', \lambda + \lambda'}}{\sigma_{\varkappa,\lambda}^2 \sigma_{\varkappa',\lambda'}^2},\]
and the \(\sigma\) division values are everywhere finite and nonzero except at the cusps of the polygons. It follows, by an argument we have often used before, that, apart from a numerical factor which we disregard, \(D_\wp\) \emph{is identical with a power of the discriminant of level one \(\Delta(\omega_1, \omega_2)\)}. The dimension of the right-hand side of (7) tells us which power:
\[D_\wp = \Delta^{\frac{(q^2 - 1)(q^2 - 3)}{24}}. \tag{8}\]

That equation (8) holds is a particularly simple feature of the division equation (5). But let us say at once that the basis (6) is still by no means a minimal basis of the division polygon: for example, we cannot yet express every other division value \(\wp_{0,\mu'}\) in the basis (6) with \emph{integral} coefficients of level one. We will not actually carry out here the recursive calculation that leads to a minimal basis, but will be content with what we have reached so far: \emph{Every integral modular form of dimension \(-2\nu\) belonging to the division polygon can be written in the form} \NFolio{II}{562}\[\frac{g_k + g_{k-2} \wp_{0\mu} + g_{k-4} \wp_{0\mu}^2 + \cdots + g_{k-q^2+3} \wp_{0\mu}^{\frac{q^2 - 3}{2}}}{D_\wp}, \tag{9}\]
\emph{where \(g_l\) is an integral modular form of level one of dimension \(-l\), while \(k\) is given by the equation}
\[k = 2\nu + \frac{(q^2 - 1)(q^2 - 3)}{2}. \tag{10}\]

Conversely, it is of course by no means true that every form (9) is an integral modular form of the division polygon; later on we will have to pick out the integral modular forms from all the expressions (9).

\SecHead{\SecMark{2-6-3-s2}{§ 2. On modular forms of the first and third kinds in particular. Preliminary choice of the integrals j at a prime level q}}{§ 2.}{On modular forms of the first and third kinds in particular. Preliminary choice of the integrals \(j\) at a prime level \(q\).}
When we go back to the \(\omega\) half-plane, the integrals of the first and second kinds of a surface \(F_\mu\) become \emph{single-valued} functions of \(\omega\) (cf. I, \Go{en-f-I-582}{p. 582} ff.); for an integral of the third kind, however, the same holds only if its logarithmic points of discontinuity lie only at the cusps of the polygon \(F_\mu\). The differential of any integral of \(F_\mu\), divided by \(d\widetilde{\omega}\), gives an algebraic form of dimension \((-2)\) in \(\omega_1\), \(\omega_2\), and the first thing we have to examine now is when this modular form is \emph{integral}. It is easy to see \emph{that this is always the case when we differentiate an integral of the first kind \(j\), or an integral of the third kind \(Q\) whose only points of discontinuity are logarithmic and lie at the cusps of the polygon.} For the integrals \(j\) this is immediately evident. But if \(Q\) is an integral of the third kind of the sort described, refer the surface \(F_\mu\) to the \(\omega\) half-plane so that the point of discontinuity \(c\) we are considering comes to lie at the cusp \(\omega = i\infty\). Then
\[\frac{dQ}{d\widetilde{\omega}} = \frac{d}{d\widetilde{\omega}} (c \log r) = \frac{2c\pi}{i\omega_2^2},\]
so the derivative of \(Q\) remains finite at the point \(c\) in the sense agreed on \Go{en-f-II-559}{p. 559}. \emph{This also exhausts the integrals with the required property.}

Let us now introduce the notation
\[\varphi(\omega_1, \omega_2) = \frac{dj}{d\widetilde{\omega}}, \quad \Psi(\omega_1, \omega_2) = \frac{dQ}{d\widetilde{\omega}}\tag{1}\]
and call \(\varphi\) and \(\Psi\), for short, \emph{forms of the first and third kinds of the} \NFolio{II}{563}\emph{surface \(F_\mu\).} They are integral forms of dimension \((-2)\) on \(F_\mu\), \emph{and in particular a form of the first kind vanishes to at least order \(1\) at every point \(c\),} since by \Go{en-f-II-559}{p. 559} \(d\widetilde{\omega}\) becomes infinite to that order at such a point of the surface.

The converses to these theorems are immediate: \emph{Every integral form of \(F_\mu\) of dimension \(-2\) that is nonzero at one or more cusps \(c\) is a form of the third kind \(\Psi(\omega_1, \omega_2)\);} but there is then at least \emph{one} more cusp \(c\) where it is nonzero, as follows from the basic property that integrals of the third kind have at least two logarithmic points of discontinuity. \emph{If, however, an integral form of dimension \((-2)\) is zero at every point \(c\), it is a form of the first kind \(\varphi(\omega_1, \omega_2)\).} To prove these assertions we need only recognize in
\[j = \int \varphi(\omega_1, \omega_2) d\widetilde{\omega}, \quad Q = \int \Psi(\omega_1, \omega_2) d\widetilde{\omega}\tag{2}\]
integrals of the first and third kinds of \(F_\mu\).

Among the forms of the third kind are, first of all, the \emph{division values \(\wp_{\lambda\mu}\) of the \(\wp\) function}, so in
\[Q = \int \wp_{\lambda\mu} d\widetilde{\omega}\tag{3}\]
we have a whole series of integrals of the third kind of the special sort described above. If \(n\) is the degree of division of the \(\wp_{\lambda\mu}\), the associated surface \(F_\mu\) will of course be that of the principal congruence group of level \(n\). --- For odd \(n\), the \(\frac{n - 1}{2}\) \emph{moduli \(z_\alpha\)} of a single system give just as many integrals of the first kind in
\[j = \int z_\alpha d\widetilde{\omega}.\tag{4}\]
But the level of these integrals, and so the choice of the associated surface \(F_\mu\), is always governed here by the many distinctions we had to make at the time (in the second and third chapters of the preceding part) about the level of the \(z_\alpha\). For even \(n\), each individual system of the \(z_\alpha\) gives \(\frac{n + 2}{2}\) integrals of the first kind \(j\) of the form (4), which belong either to level \(2n\) or to level \(4n\). --- Finally, to form integrals of the third and first kinds we also have at hand \emph{the integral forms of dimension \((-1)\)} \(\mathsf{A}_\alpha\), \(\mathsf{B}_\alpha\). Products of two such moduli, chosen in any way, always give integrals of the third or first kind in
\[\int \mathsf{A}_\alpha \mathsf{A}_\beta d\widetilde{\omega}, \quad \int \mathsf{A}_\alpha \mathsf{B}_\beta d\widetilde{\omega}, \cdots.\tag{5}\]
Which kind we have in a given case \NFolio{II}{564}is always easy to decide by the rules we have worked out.~---

We now turn straight to the integrals \(j\) of an arbitrary \emph{prime level \(q\).} Their number is the genus
\[p = \frac{(q + 2)(q - 3)(q - 5)}{24}\tag{6}\]
of the principal congruence group of level \(q\). Let us first agree on a convenient scheme for arranging these \(p\) integrals \(j\). For this purpose, let \(j(\omega)\) be any integral of the first kind of level \(q\). Using the \(q\)th root of unity \(\varepsilon = e^{\frac{2i\pi}{q}}\), form the new integral of the first kind of level \(q\) given by
\[j(\omega | k) = \sum_{\nu=0}^{q-1} \varepsilon^{-k\nu} j(\omega + \nu), \tag{7}\]
where \(k\) is any integer from the list \(0,\penalty300  1,\penalty300  \ldots,\penalty300  q - 1\). If we let \(k\) run through these \(q\) numbers in turn, inverting (7) gives the following expression for the integral \(j(\omega)\) we started with:
\[j(\omega) = q^{-1} [j(\omega | 0) + j(\omega | 1) + \cdots + j(\omega | q - 1)]. \tag{8}\]
But the integral \(j(\omega | k)\) behaves as follows when we apply the substitution \(S\):
\[j(\omega + 1 | k) = \varepsilon^k j(\omega | k). \tag{9}\]
\emph{We can thus choose all \(p\) linearly independent integrals \(j\) of level \(q\) so that the operation \(S\) reproduces each one up to a multiplicative \(q\)th root of unity.}

Let us take first the integrals \(j\) that do not change at all under \(S\). These are the \emph{integrals of the first kind of the division polygon \(F_{\frac{q^2 - 1}{2}}\)}, and since the earlier rules give its genus readily as
\[\varkappa = \frac{(q - 5)(q - 7)}{24},\tag{10}\]
\emph{we have in the first place a total of \(\varkappa\) integrals}
\[j_1(\omega | 0), j_2(\omega | 0), \cdots, j_\varkappa(\omega | 0) \tag{11}\]
\emph{that are unchanged by the substitution \(S\).} These of course include the integrals \(j\) of the transformation polygon \(F_{q+1}\) that we used so often in the last chapter of the preceding part (\Go{en-f-II-449}{p. 449} ff.).

For the remaining \((q - 1)\) values \(k = 1, \cdots, q - 1\), we distinguish those \(k\) that are quadratic residues modulo \(q\) from those \NFolio{II}{565}that are non-residues; we may denote the \(\frac{q - 1}{2}\) residues in general by \(\alpha\), and the non-residues likewise by \(\beta\). In a given choice of a system of \(p\) integrals of the form (9), let there now be, for a particular residue \(k = \alpha\), a total of \(\lambda\) linearly independent integrals:
\[j_1(\omega | \alpha), j_2(\omega | \alpha), \cdots, j_\lambda(\omega | \alpha).\tag{12}\]
Let \(g\) be a primitive root of the prime \(q\), and choose a modular substitution satisfying the condition
\[U \equiv \frac{g\omega}{g^{-1}} \equiv g^2 \omega, \Mod{q}\tag{13}\]
to transform the \(\lambda\) integrals (12). Since \(USU^{-1} \equiv S^{g^2} (\text{mod } q)\) holds, each integral \(j_i(U(\omega) | \alpha)\) acquires the root of unity \(\varepsilon^{g^2 \alpha}\) under the substitution \(S\). In the notation introduced in (7) and (9), we are therefore to set
\[j_i(U^\nu(\omega) | \alpha) = j_i(\omega | g^{2\nu} \alpha). \tag{14}\]
But the substitution \(U\), taken modulo \(q\), has period \(\frac{q - 1}{2}\). Thus, letting \(\nu\) take in turn the values \(0,\penalty300  1,\penalty300  \cdots,\penalty300  \frac{q - 3}{2}\) in (14), we get from (12) \(\frac{q - 1}{2}\) rows of \(\lambda\) integrals each, one row for each of the \(\frac{q - 1}{2}\) residues \(\alpha\). Since we imposed no restriction on our original choice of \(\alpha\), it is clear at the same time \emph{that for each residue \(\alpha\) there are exactly \(\lambda\), and only \(\lambda\), linearly independent integrals \(j(\omega | \alpha)\).}

For the non-residues \(k = \beta\) the reasoning is exactly the same. If for a first non-residue we have a total of \(\mu\) linearly independent integrals
\[j_1(\omega | \beta), j_2(\omega | \beta), \ldots, j_\mu(\omega | \beta), \tag{15}\]
\emph{then for every non-residue \(\beta\) we will find exactly \(\mu\) independent integrals \(j\), and no more.} In this sense we need only add the following to equation (14):
\[j_i(U^\nu(\omega) | \beta) = j_i(\omega | g^{2\nu} \beta). \tag{16}\]

Beyond the
\[\varkappa + (\lambda + \mu) \cdot \frac{q - 1}{2}\]
integrals \(j\) we have just considered, there can be no further independent integrals \(j\) of level \(q\). But note, conversely, \NFolio{II}{566}\emph{that there can be no linear relation among the integrals we have listed.} Indeed, such a relation would at once split into a number of further relations, each involving only integrals \(j\) that behave in the same way under \(S\). But there are certainly no such relations: the \(\lambda\) integrals in each row (12) are linearly independent, and so are the \(\mu\) integrals in each row (15), and finally the \(\varkappa\) integrals \(j(\omega | 0)\) of the division polygon as well. Thus the formulas
\[p = \varkappa + (\lambda + \mu) \frac{q - 1}{2} = \frac{(q + 2)(q - 3)(q - 5)}{24}, \quad \varkappa = \frac{(q - 5)(q - 7)}{24}\]
hold; from them we also calculate for \((\lambda + \mu)\) the value
\[\lambda + \mu = \frac{(q - 1)(q - 5)}{12}, \tag{17}\]
though we cannot immediately determine what numerical values \(\lambda\) and \(\mu\) may have individually.

\SecHead{\SecMark{2-6-3-s3}{§ 3. Some details on the integrals j(ω| 0) of the division polygon. Their representation in terms of the j(ω| α), j(ω| β)}}{§ 3.}{Some details on the integrals \(j(\omega | 0)\) of the division polygon. Their representation in terms of the \(j(\omega | \alpha)\), \(j(\omega | \beta)\)\Fn{Sections 3, 4, 5 are based on the letter from Mr. Hurwitz already mentioned in the introduction.}.}
Even with the scheme agreed on in the preceding section fixed, we can still choose the individual integrals \(j\) in a great many ways. Indeed, we can subject the \(\varkappa\) integrals \(j(\omega | 0)\) of the division polygon to any linear substitution, and do the same to the integrals of the first row (12) or (15) in \Go{en-2-6-3-s2}{§ 2}. But notice that once we have done so, (14) or (16) completely determines the other \(\frac{q - 3}{2}\) rows from the first. We will consider later what convenient special choices we can make along these lines for the integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\). Our next investigation concerns only the \(\varkappa\) integrals \(j(\omega | 0)\) of the division polygon \(F_{\frac{q^2 - 1}{2}}\). In particular, we want to derive a distinctive way of expressing these integrals \(j(\omega | 0)\) in terms of the \(j(\omega | \alpha)\), \(j(\omega | \beta)\), or, more precisely, in terms of certain linear combinations of the \(j(\omega | \alpha)\), \(j(\omega | \beta)\), which we will introduce under the names \(J_s\) and \(J_{s,s'}\). We will make important use later of the representations of the \(j(\omega | 0)\) that we are about to derive.

\NFolio{II}{567}We keep the substitution \(U\) in the sense of (13) of the previous section and let \(\zeta\) be a primitive \(\left(\frac{q - 1}{2}\right)\)th root of unity. If \(j(\omega)\) is any integral of the first kind of the division polygon, then in
\[j(\omega), j(U(\omega)), \cdots, j(U^{\frac{q - 3}{2}}(\omega))\tag{1}\]
we have at once \(\frac{q - 1}{2}\) integrals of this polygon, since, after all, the substitution \(U\) transforms it into itself. Now, much as in (7) \Go{en-2-6-3-s2}{§ 2}, we use the root of unity \(\zeta\) to form the \(\frac{q - 1}{2}\) linear combinations
\[j(\omega) + \zeta^{-s} j(U(\omega)) + \zeta^{-2s} j(U^2(\omega)) + \cdots + \zeta^{-\frac{q - 3}{2} \cdot s} j(U^{\frac{q - 3}{2}}(\omega)), \tag{2}\]
taking the number \(s\) to be \(0,\penalty300  1,\penalty300  \ldots,\penalty300  \frac{q - 3}{2}\) in turn. In (2) we then have \(\frac{q - 1}{2}\) integrals of the polygon \(F_{\frac{q^2 - 1}{2}}\), from which we can conversely build up the original \(j(\omega)\) by linear combination. Under \(U\), however, the integral (2) is multiplied by the \(\left(\frac{q - 1}{2}\right)\)th root of unity \(\eta = \zeta^s\). Hence the result: \emph{The \(\varkappa\) linearly independent integrals \(j\) of the polygon \(F_{\frac{q^2 - 1}{2}}\) can be chosen so that each one behaves as follows under \(S\) and \(U\):}
\[j(S(\omega)) = j(\omega), \quad j(U(\omega)) = \eta j(\omega). \tag{3}\]

The second of these two formulas does, however, call for a further remark. To derive it from (2), we set \(j(U^{\frac{q - 1}{2}}(\omega))\) straightaway equal to \(j(\omega)\). But that overlooks an additive constant; for notice that \(U^{\frac{q - 1}{2}}\) (unlike \(S^q\), incidentally) represents a closed path on our Riemann surface that cannot be contracted to a point. Strictly speaking, then, we should add a constant on the right-hand side of the second formula (3). But this constant is quite immaterial for what we are doing here, so we have simply left it out of (3) and of the similar formulas that follow.

From now on, let us suppose the \(\varkappa\) integrals \(j(\omega)\) of the division polygon are chosen in \NFolio{II}{568}accordance with the relations (3). Each of them then behaves in a particularly simple way when we apply an arbitrary modular substitution \(V = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). Following a usual practice, in this calculation we call the integer \(\nu\) that belongs to any number \(a\) relatively prime to \(q\) in the congruence
\[g^\nu \equiv a \Mod{q}\]
the index of \(a\) with respect to the primitive root \(g\), and write, for short, \(\nu = \text{ind. } a\). We then have
\[U^{\text{ind. } a} \equiv \begin{pmatrix} a, & 0 \\ 0, & a^{-1} \end{pmatrix}, \Mod{q} \tag{4}\]
and, by an easy calculation, we find for the arbitrary modular substitution \(V\) just mentioned the congruences
\[\left\{\begin{aligned} U^{-\text{ind. } \alpha} V &\equiv \begin{pmatrix} 1, & \beta\alpha^{-1} \\ 0, & 1 \end{pmatrix}, \text{ if } \gamma \equiv 0 \Mod{q}, \\ U^{\text{ind. } \gamma} S^{-\alpha\gamma^{-1}} V &\equiv \begin{pmatrix} 0, & -1 \\ 1, & \delta\gamma^{-1} \end{pmatrix}, \text{ if } \gamma \text{ is relatively prime to } q.\end{aligned}\right. \tag{5}\]
\emph{It then follows from \((3)\) that under \(V\) each integral \(j\) behaves as follows:}
\[\left\{\begin{aligned} j\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) &= \eta^{\text{ind. } \alpha} j(\omega), \text{ \emph{if} } \gamma \text{ \emph{by} } q \text{ \emph{divisible}}, \\ j\left(\frac{\alpha\omega + \beta}{\gamma\omega + \delta}\right) &= \eta^{-\text{ind. } \gamma} j\left(\frac{-1}{\omega + \delta\gamma^{-1}}\right), \text{ \emph{if} } \gamma \text{ \emph{relatively prime to} } q. \end{aligned}\right. \tag{6}\]

These formulas become particularly simple for \(\eta = 1\), that is, for an \emph{integral \(j\) of the transformation polygon \(F_{q+1}\)}. By formula (13) \Go{en-f-II-52}{p. 52}, the number of these special integrals is
\[\frac{q - 13}{12}, \frac{q - 5}{12}, \frac{q - 7}{12}, \frac{q + 1}{12}, \tag{7}\]
according as \(q \equiv 1,\penalty300  5,\penalty300  7,\penalty300  11 \Mod{12}\). Here, as we know, \(j(\omega)\) is one of \((q + 1)\) conjugate integrals, given simply by
\[j(\omega), j\left(\frac{-1}{\omega}\right), j\left(\frac{-1}{\omega + 1}\right), \cdots, j\left(\frac{-1}{\omega + q - 1}\right).\tag{8}\]
The sum of these \((q + 1)\) integrals, as an everywhere finite integral of level \emph{one}, is equal to a constant:
\[j(\omega) + j\left(\frac{-1}{\omega}\right) + \cdots + j\left(\frac{-1}{\omega + q - 1}\right) = \text{const.}\tag{9}\]

This brings us to the following observation. For one thing, the integrals (8) are precisely the ones that occur on the right-hand sides \NFolio{II}{569}of the linear transformations (6). For another, note that formula (9) lets us express \(j(\omega)\) in terms of the \(q\) other integrals (8). Putting these facts together, we see with a little calculation \emph{that the last \(q\) integrals \((8)\) undergo a linear substitution under any modular substitution.} We must look at the resulting substitutions in \(q\) variables, because it is just by examining them further that we will get the representation of the integral \(j(\omega | 0)\) of the transformation polygon we referred to at the beginning of the section.

To simplify the expression of these substitutions in \(q\) variables, in place of the \(q\) integrals \(j\left(\frac{-1}{\omega + \nu}\right)\) we introduce the \(q\) new integrals \(J_0(\omega)\), \(J_1(\omega)\), \(\ldots\), \(J_{q-1}(\omega)\) by the linear transformation
\[J_s(\omega) = j\left(\frac{-1}{\omega}\right) + \varepsilon^{-s} j\left(\frac{-1}{\omega + 1}\right) + \cdots + \varepsilon^{-s(q-1)} j\left(\frac{-1}{\omega + q - 1}\right), \tag{10}\]
whose determinant is nonzero, as it must be for the substitution (10) to be invertible. For \(s = 0\), \(J_0(\omega)\) is simply the original integral \(-j(\omega)\), still leaving an additive constant aside. On inverting the transformation (10), which is easy to do, \emph{we find by a little calculation that the substitutions \(S\) and \(T\) act on the system of integrals \(J_0\), \(J_1\), \(\ldots\), \(J_{q-1}\) as follows:}
\[J_s' = \varepsilon^s J_s, \tag{\(S\)}\]
\[\left\{\begin{aligned} - q J_0' &= \sum_{t=0}^{q-1} J_t, \\ - q J_s' &= (q + 1) J_0 + \sum_{t=1}^{q-1} c_{st} J_t, \end{aligned}\right. \tag{\(T\)}\]
where the letter \(s\) in the last formula refers only to \(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\); we have used the abbreviation \(c_{st}\) for
\[c_{st} = - \sum_{\nu=1}^{q-1} \varepsilon^{s\nu + t\nu^{-1}}.\]

Now for an application. As we can see, each of the \((q - 1)\) integrals \(J_1\), \(J_2\), \(\ldots J_{q-1}\) is a \emph{linear combination of a certain set of \(\lambda\) integrals \(j(\omega | \alpha)\) or of \(\mu\) integrals \(j(\omega | \beta)\)}, according as \(s\) is a residue \(s = \alpha\) or a non-residue \(s = \beta\) of \(q\). Now choose \(s\) quite arbitrarily from the numbers \NFolio{II}{570}\(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\), and apply the \(q\) substitutions \(1,\penalty300  S,\penalty300  \ldots,\penalty300  S^{q-1}\) in turn to the corresponding formula under (\(T\)),
\[- q J_s\left(\frac{-1}{\omega}\right) = (q + 1) J_0(\omega) + \sum_{t=1}^{q-1} c_{st} J_t(\omega).\]
If we add the \(q\) formulas that result, \emph{then by \(J_0 = -j\) we get for the arbitrarily chosen integral \(j(\omega)\) of the transformation polygon the representation}
\[(q + 1) j(\omega) = J_s\left(\frac{-1}{\omega}\right) + J_s\left(\frac{-1}{\omega + 1}\right) + \cdots + J_s\left(\frac{-1}{\omega + q - 1}\right), \tag{11}\]
and it was just this formula we wanted for later use. Of course, we can carry out this representation of the integral in question in terms of the integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\) in \((q - 1)\) different ways, corresponding to the different values \(s = 1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\).

We must now do the same for an arbitrary integral \(j(\omega)\) of the division polygon that does not already belong to the transformation polygon. The relation (9) does not hold in this case; thus by formulas (6), arbitrary modular substitutions act on the integrals (8) by \emph{linear substitutions} in \((q + 1)\) variables. To put these substitutions in as simple a form as possible, we replace the \((q + 1)\) integrals (8) by the following \((q + 1)\) new integrals:
\[\left\{\begin{aligned} J_\infty(\omega) &= j(\omega), \\ q J_0(\omega) &= j\left(\frac{-1}{\omega}\right) + j\left(\frac{-1}{\omega + 1}\right) + \cdots + j\left(\frac{-1}{\omega + q - 1}\right), \\ q J_s(\omega) &= \eta^{-\text{ind. } s} \left[ j\left(\frac{-1}{\omega}\right) + \varepsilon^{-s} j\left(\frac{-1}{\omega + 1}\right) + \cdots \right. \\ &\quad \left. + \varepsilon^{-s(q-1)} j\left(\frac{-1}{\omega + q - 1}\right) \right], \end{aligned}\right. \tag{12}\]
where in the last formula \(s\) again takes only the \((q - 1)\) values \(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\), while \(\eta\) is the root of unity belonging to \(j(\omega)\) in the sense of (3). Inverting (12) clearly gives
\[j\left(\frac{-1}{\omega + t}\right) = J_0(\omega) + \sum_{s=1}^{q-1} \varepsilon^{st} \eta^{\text{ind. } s} J_s(\omega). \tag{13}\]

It is easy to calculate the \emph{effect of the substitutions \(S\) and \(T\) on the \((q + 1)\) integrals \(J(\omega)\) we are now considering}:
\[J_\infty' = J_\infty, \quad J_0' = J_0, \quad J_s' = \varepsilon^s J_s \tag{\(S\)}\]
\NFolio{II}{571}\[\left\{\begin{aligned} J_\infty' &= J_0 + \sum_{t=1}^{q-1} \eta^{\text{ind. } t} J_t, \\ q J_0' &= J_\infty + (\eta, \varepsilon) \sum_{t=1}^{q-1} J_t, \\ q J_s' &= \eta^{-\text{ind. } s} J_\infty + (\eta^{-1}, \varepsilon) J_0 + \sum_{t=1}^{q-1} c_{st} J_t, \end{aligned}\right. \tag{\(T\)}\]
where in the last formula we take \(s = 1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\). Here the symbol \((\eta, \varepsilon)\), also customary in cyclotomy, means
\[(\eta, \varepsilon) = \sum_{\mu=1}^{q-1} \varepsilon^\mu \eta^{\text{ind. } \mu}, \tag{14}\]
while the coefficient \(c_{st}\) is given by
\[c_{st} = \eta^{-\text{ind. } s} \sum_{\nu=1}^{q-1} \varepsilon^{t\nu + s\nu^{-1}} \eta^{\text{ind. } t\nu}. \tag{15}\]

This in turn leads to the following calculation. After choosing \(s\) arbitrarily from the range \(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\), apply the substitutions \(1,\penalty300  S,\penalty300  \cdots,\penalty300  S^{q-1}\) in turn to the equation under (\(T\)) belonging to \(s\), and add all the \(q\) formulas that result. If we go straight back from \(J_\infty\) to the original notation \(j(\omega)\), it follows that
\[j(\omega) = - \eta^{\text{ind. } s} (\eta^{-1}, \varepsilon) J_0(\omega) + \eta^{\text{ind. } s} \sum_{t=0}^{q-1} J_s\left(\frac{-1}{\omega + t}\right). \tag{16}\]

Among the integrals on the right, \(J_0\) still belongs to the division polygon. To eliminate it, choose a second number \(s'\) in place of \(s\), in such a way that \((\eta^{\text{ind. } s'} - \eta^{\text{ind. } s})\) is nonzero. This presents no difficulty, since \(\eta\) is not equal to 1. Without writing down the relation analogous to (16) for \(s'\), we now finally introduce the following integral to eliminate \(J_0\):
\[J_{s,s'} = \frac{\eta^{\text{ind. } ss'}}{\eta^{\text{ind. } s'} - \eta^{\text{ind. } s}} \cdot [J_s - J_{s'}]; \tag{17}\]
as we see, this again consists \emph{exclusively of integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\)}, namely the integrals \(j(\omega | s)\) and \(j(\omega | s')\). \emph{Using the integral \((17)\), we infer from \((16)\) the following representation of the original integral \(j(\omega)\) of the division polygon:}
\[j(\omega) = J_{s,s'}\left(\frac{-1}{\omega}\right) + J_{s,s'}\left(\frac{-1}{\omega + 1}\right) + \cdots + J_{s,s'}\left(\frac{-1}{\omega + q - 1}\right), \tag{18}\]
\NFolio{II}{572}a formula that directly parallels equation (11) derived above. But with \emph{two} indices \(s\), \(s'\) it leaves us even more freedom of choice than (11). \emph{This gives us the promised representation in terms of the \(j(\omega | \alpha)\), \(j(\omega | \beta)\) for the integrals \(j(\omega | 0)\) not already covered by \((11)\).}

We have now given the group-theoretic discussion of the integrals of level \(q\) that goes with the half-metacyclic subgroups \(G_{\frac{q(q - 1)}{2}}\). We could now bring in the other subgroups of the whole group \(G_{\frac{q(q^2 - 1)}{2}}\) of level \(q\) in the same way. But we will have no need of this line of inquiry in what follows.

\SecHead{\SecMark{2-6-3-s4}{§ 4. A general law of formation for the integrals j(ω| α), j(ω| β) of level q}}{§ 4.}{A general law of formation for the integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\) of level \(q\).}
To find a general law of formation for the integrals \(j\), we use the basis of the division polygon \(\left[ 1,\penalty300  \wp_{0,\mu},\penalty300  \ldots,\penalty300  \wp_{0,\mu}^{\frac{q^2 - 3}{2}} \right]\) given in section 1. At first we can do this directly only for integrals \(j(\omega | 0)\). Our aim, however, is precisely to work out such a representation for the integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\), leaving the \(j(\omega | 0)\) aside, so we will have to take a detour to connect the forms of the division polygon with the integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\).

Leaving it open for now whether we are dealing with a residue \(\alpha\) or a non-residue \(\beta\), we write \(j(\omega | \nu)\), where \(\nu\) is thus any number from the list \(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\). Let us go straight to the corresponding form of the first kind
\[\varphi(\omega_1, \omega_2) = \frac{dj(\omega | \nu)}{d\widetilde{\omega}}\tag{1}\]
and look for a factor by which we can multiply it to get an integral form of the division polygon. Departing slightly from the notation used on \Go{en-f-II-281}{p. 281}, set
\[z_\alpha = \sqrt{\frac{2\pi}{\omega_2}} \sum_{m=-\infty}^{\infty} (-1)^m r^{\frac{[(2m + 1)q - 2\alpha]^2}{8q}}\tag{2}\]
and let \((q)\) stand for the least positive residue of \(q\) modulo 4: \NFolio{II}{573}\[(q) = 2 - \left(\frac{-1}{q}\right).\]
By the theorems we worked out at the time, \(z_\alpha z_\beta (\sqrt[4]{\Delta})^{(q)}\) is an \emph{integral} modular form of level \(q\), and its behavior under \(S\) is easily calculated from (1) \Go{en-f-II-313}{p. 313}. It is then easy to show that the congruence \(\alpha^2 + \beta^2 \equiv -2\nu \Mod{q}\), for an arbitrary choice of \(\nu = 1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\), can always be satisfied by two integers \(\alpha\), \(\beta\), neither divisible by \(q\). Now if we choose two such numbers \(\alpha\), \(\beta\) as the indices in \(z_\alpha z_\beta (\sqrt[4]{\Delta})^{(q)}\), that expression will acquire the root of unity \(\varepsilon^{-\nu}\) under \(S\).

We thus have in \(z_\alpha z_\beta (\sqrt[4]{\Delta})^{(q)} \cdot \varphi(\omega_1, \omega_2)\) an \emph{integral} form of the division polygon, of dimension \(-3\left[ 3 - \left(\frac{-1}{q}\right) \right]\). We now apply to this form the representation given in (9) \Go{en-2-6-3-s1}{§ 1} by means of the basis \([1,\penalty300  \wp_{0,\mu},\penalty300  \ldots]\), choosing \(\mu\) arbitrarily from the list \(1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\). This gives the representation
\[D_\wp z_\alpha z_\beta (\sqrt[4]{\Delta})^{(q)} \cdot \varphi(\omega_1, \omega_2) = g_k + g_{k-2} \wp_{0\mu} + \cdots + g_{k-q^2+3} \wp_{0\mu}^{\frac{q^2 - 3}{2}}, \tag{3}\]
where \(-k\) is the total dimension of the left-hand side.

Let us now express the integral forms of level one \(g_k\), \(g_{k-2}\), \(\ldots\) that occur here in terms of \(g_2\), \(g_3\). Moreover, and this will be very important later, in place of \(g_2\), \(g_3\), \(\wp_{0,\mu}\) we will use the three forms
\[\mathfrak{g}_2 = 12 g_2, \quad \mathfrak{g}_3 = 216 g_3, \quad \mathfrak{p}_{0\mu} = 3(2 - \varepsilon^\mu - \varepsilon^{-\mu}) \wp_{0\mu}.\tag{4}\]
\emph{For the coefficients in the power series for \(\mathfrak{g}_2\), \(\mathfrak{g}_3\) in \(r\) are integers throughout, while the coefficients of the expansion of \(\mathfrak{p}_{0\mu}\) are combinations of powers of \(\varepsilon^\mu\) with integral coefficients.} In the latter case, note first of all \emph{that the power series expansion of \(\mathfrak{p}_{0\mu'}\) is obtained from that of \(\mathfrak{p}_{0\mu}\) simply by replacing \(\varepsilon^\mu\) by \(\varepsilon^{\mu'}\);} this is a simple consequence of the formula given on \Go{en-f-II-12}{p. 12} under (3). Using the notation introduced in (4), we now write explicitly the representation of \(\varphi(\omega_1, \omega_2)\) given by (3) in the form
\[\varphi(\omega_1, \omega_2) = \frac{(\sqrt[4]{\Delta})^{-(q)}}{z_\alpha z_\beta D_\wp} \sum_{a,b} C_{a,b} \mathfrak{g}_2^a \mathfrak{g}_3^b \mathfrak{p}_{0\mu}^c. \tag{5}\]
The sum runs over all nonnegative integers \(a\), \(b\), \(c\) satisfying the condition
\[4a + 6b + 2c = k, \quad c < \frac{q^2 - 1}{2},\]
where \(k\) is the integer already used in (3).

\NFolio{II}{574}Now turn this argument around and ask when the combination on the right-hand side of (5) represents a form of the first kind of level \(q\) at all. All that is required is that it vanish to at least first order at each cusp \(c\) of the polygon, and that it otherwise be an integral form; the further requirement that the dimension be \(-2\) is always met in (5), whatever the particular numerical values \(C_{a,b}\). But since \(D_\wp\) is a power of \(\Delta\), and the \(z_\alpha\), \(z_\beta\), by their known product representations as transformed \(\vartheta\) values at zero, can in any case vanish only at the cusps \(c\), the expression (5), however the \(C_{a,b}\) are chosen, will certainly be finite in the interior of the polygon, that is, away from the points \(c\). So we need only examine the points \(c\), and here we can restrict ourselves to the division polygon, since under \(S\) the expression (5) changes only by the factor \(\varepsilon^\nu\).

The division polygon \(F_{\frac{q^2 - 1}{2}}\) has twice \(\frac{q - 1}{2}\) points \(c\), and the easiest way to see where they lie is to start from the transformation polygon \(F_{q+1}\). This has two cusps \(c\) and \(c'\), corresponding to the points \(\omega = i\infty\) and \(\omega = 0\). Repeatedly applying the substitution \(U\) of the preceding section to these points then gives us the other points \(c_1\), \(c_1'\), \(c_2\), \(c_2'\), \(\ldots\), \(c_{\frac{q - 3}{2}}\), \(c_{\frac{q - 3}{2}}'\) of the division polygon. The values of \(\omega\) at all these points are clearly
\[\omega = i\infty, T(i\infty), U(i\infty), UT(i\infty), \ldots, U^{\frac{q - 3}{2}}(i\infty), U^{\frac{q - 3}{2}}T(i\infty). \tag{6}\]

To examine the expression (5) more closely at one of these points \(c\), use the appropriate substitution (6) to carry it in the usual way to \(\omega = i\infty\), expand the right-hand side of (5) in powers of \(r\), and require this expansion to begin with a nonzero positive exponent. If we are dealing with one of the points \(c\), \(c_1\), \(c_2, \ldots, c_{\frac{q - 3}{2}}\), the substitution to apply is of the form \(\omega' \equiv \frac{a\omega}{a^{-1}}\). To make it easier to carry this out, let us for the moment put \(\wp_{0\mu}\) back in place of \(\mathfrak{p}_{0\mu}\) in (5). The \(z_\alpha\), \(z_\beta\), \(\wp_{0\mu}\) then go over into \(z_{a\alpha}\), \(z_{a\beta}\), \(\wp_{0,a^{-1}\mu}\), respectively, while the other parts of the expression (5) remain unchanged. Inserting the series expansions, we have to determine the \(C_{a,b}\) so that a certain number of initial terms in the \NFolio{II}{575}expansion of the sum \(\sum\limits_{a,b}\) drop out, to cancel in the right way any power with a negative exponent that may come from the denominator in (5). From the nature of the coefficients of the expansions of \(\mathfrak{g}_2\), \(\mathfrak{g}_3\), \(\wp_{0,\mu a^{-1}}\), and from the form of the extra factor that takes us from \(\wp_{0\mu}\) to \(\mathfrak{p}_{0\mu}\), it follows easily \emph{that each point \(c\) in the list \(c\), \(c_1, \ldots, c_{\frac{q - 3}{2}}\) gives a certain number of homogeneous linear conditions for the numbers \(C_{a,b}\), whose coefficients can be written as polynomials in the \(q\)th root of unity \(\varepsilon^\mu\) with integral coefficients.} The individual points \(c\), \(c_1, \ldots\) give quite different numbers of such relations, since the \(z_\alpha\), \(z_\beta\) vanish in different ways at these points.

Second, we still have to examine how the expression \(\varphi(\omega_1, \omega_2)\) given under (5) behaves at the points \(c'\), \(c_1'\), \(c_2', \ldots\), again requiring that at each such point the sum on the right-hand side of (5) vanish to an order at least \(1\) higher than \(D_\wp z_\alpha z_\beta (\sqrt[4]{\Delta})^{(q)}\) does. Here the terms from the expansion of \(\wp_{a^{-1}\mu,0}\) come into play in this sum along with \(\mathfrak{g}_2\), \(\mathfrak{g}_3\), and these terms are all rational numbers. Thus, if (5) is to give a form of the first kind, we get further homogeneous linear equations for the \(C_{a,b}\). Notice here again that in (4) we passed from \(\wp_{0,\mu}\) to \(\mathfrak{p}_{0,\mu}\) by multiplying by a factor that is a polynomial in \(\varepsilon^\mu\) with integral coefficients. Since we agreed to go back to \(\wp_{0,\mu}\) when applying modular substitutions, powers of that extra factor \(3(2 - \varepsilon^\mu - \varepsilon^{-\mu})\) will appear, and these now enter into the coefficients of our new linear conditions on the \(C_{a,b}\). \emph{So here too the coefficients of these linear equations are polynomials in \(\varepsilon^\mu\) with integral coefficients.} Note also, by the way, that the expression (8) behaves in the same way at all the points \(c'\) now in question; so the initial terms of the sum in the expression (5) must vanish up to the same order at all the points \(c'\), \(c_1', \ldots\).

If we now choose the \(C_{a,b}\) in accordance with all the conditions just found, \(\varphi(\omega_1, \omega_2)\) will certainly be a form of the first kind, \emph{and at the same time we get the most general form of the first kind of level \(q\) that takes on the factor \(\varepsilon^\nu\) under \(S\).} The \(C_{a,b}\) will thus still depend linearly and homogeneously on \(\lambda\) or \(\mu\) parameters (and these remain arbitrary), according as \(\nu\) is a quadratic residue or non-residue of \(q\). By making \(\lambda\) or \(\mu\) linearly independent \NFolio{II}{576}arbitrary choices of those parameters, we will then get a system of \(\lambda\) or \(\mu\) integrals \(j(\omega | \nu)\). It is easy to see that we could derive \(\varkappa\) integrals of the division polygon in a similar way, but we will not go into this any further here.

\SecHead{\SecMark{2-6-3-s5}{§ 5. The principle of integral coefficients in the expansions of the integrals j(ω| α), j(ω| β)}}{§ 5.}{The principle of integral coefficients in the expansions of the integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\).}
Constructing the integrals \(j\) by the method described in the preceding section is likely to be very laborious even for small \(q\). Yet if we carry on from where we left off, we are led to a theorem that will be extremely important in what follows. It is this: \emph{For arbitrary \(q\), the system of \((\lambda + \mu) \cdot \frac{q - 1}{2}\) integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\) can always be chosen so that the expansion of each of these integrals in powers of \(r\) has only \Sp{integral} coefficients throughout.} To show this, let us suppose, say, that \(\nu\) is a residue \(\alpha\); the argument is exactly the same for the non-residues \(\beta\). We proceed in the following steps:

The coefficients \(C_{a,b}\) of the preceding section are determined by the linear relations we found, except for \(\lambda\) of them, which remain arbitrary. To make the notation more uniform, we write the latter as \(e_1\), \(e_2\), \(\ldots\), \(e_\lambda\); all the \(C_{a,b}\) can then be expressed linearly and homogeneously in them, with coefficients \emph{that are polynomials with integer coefficients in the \(q\)th root of unity \(\varepsilon^\mu\).} But if we chose the division value \(\wp_{0,\mu'}\) instead of the original \(\wp_{0,\mu}\), the only change would be that \(\varepsilon^\mu\) was replaced by \(\varepsilon^{\mu'}\) in the polynomials with integer coefficients just mentioned. This is not hard to prove from the nature of the power series expansions of the division values of \(\wp\) (cf. \Go{en-f-II-12}{p. 12}) and from the course of the argument in the preceding section.

We now expand \(\varphi\) itself in powers of \(r\), and here everything turns on what we said earlier about the coefficients in the expansions of \(\mathfrak{g}_2\), \(\mathfrak{g}_3\), \(\mathfrak{p}_{0\mu}\). Notice, on the other hand, that the expansions of \(z_\alpha\), \(z_\beta\) and \(\Delta\) have only \emph{integral} coefficients, with 1 always appearing as the initial coefficient. It follows that the reciprocals \(z_\alpha^{-1}\), \(z_\beta^{-1}\), \(\Delta^{-1}\), when expanded in powers of \(r\), will likewise have only integral coefficients. Putting these facts together and using the notation \(e_1, \ldots, e_\lambda\) just introduced for the \(C_{a,b}\) that remain undetermined, we get for \NFolio{II}{577}the most general \(\varphi(\omega_1, \omega_2)\) belonging to the quadratic residue \(\nu = \alpha\) the power series expansion:
\[\varphi(\omega_1, \omega_2) = \left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} [e_1 \mathfrak{P}_1(r | \varepsilon^\mu) + \cdots + e_\lambda \mathfrak{P}_\lambda(r | \varepsilon^\mu)]. \tag{1}\]
Here \(\mathfrak{P}_k(r | \varepsilon^\mu)\) denotes an expansion in positive integral powers of \(r\), whose coefficients are polynomials with integer coefficients in \(\varepsilon^\mu\). Thus, for the \(\lambda\) forms \(\varphi\) belonging to \(\nu = \alpha\), we may choose these:
\[\varphi_k(\omega_1, \omega_2) = \left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} \mathfrak{P}_k(r | \varepsilon^\mu), \quad k = 1, 2, \ldots, \lambda,\tag{2}\]
expansions that, incidentally, converge throughout the upper \(\omega\) half-plane.

Now suppose that in the original expansion we chose \(\wp_{0,\mu'}\) in place of \(\wp_{0,\mu}\); of course, in the \(C_{a,b}\) too the root \(\varepsilon^{\mu'}\) will take the place of \(\varepsilon^\mu\). We recover all the \(\varphi\) belonging to \(\nu = \alpha\) in exactly the form (1), only with \(\varepsilon^\mu\) replaced by \(\varepsilon^{\mu'}\). Incidentally, there is no reason at all why one and the same system \(e_1, \ldots, e_\lambda\) should give the same form \(\varphi\) both times. Now arrange the individual coefficients in \(\mathfrak{P}_k(r | \varepsilon^\mu)\) by powers of \(\varepsilon^\mu\), and accordingly split \(\mathfrak{P}_k(r | \varepsilon^\mu)\) into the sum
\[\mathfrak{P}_k(r | \varepsilon^\mu) = \mathfrak{P}_{k,0}(r) + \varepsilon^\mu \mathfrak{P}_{k,1}(r) + \cdots + \varepsilon^{\mu(q-1)} \mathfrak{P}_{k,q-1}(r),\]
in which each of the \(q\) expansions \(\mathfrak{P}_{k,i}(r)\) will have \emph{integral} coefficients throughout. The right-hand side of (2) gave a form of the first kind for all the numbers \(\mu = 1,\penalty300  2,\penalty300  \cdots,\penalty300  q - 1\); so in particular we also have a form of the first kind in
\[\left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} \mathfrak{P}_{k,i}'(r) = \left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} \sum_{\mu=1}^{q-1} \varepsilon^{-\mu i} \mathfrak{P}_k(r | \varepsilon^\mu), \tag{3}\]
\emph{and here the expansion \(\mathfrak{P}_{k,i}'\), which can be written as follows:}
\[\mathfrak{P}_{k,i}'(r) = q \mathfrak{P}_{k,i}(r) - \sum_{l=0}^{q-1} \mathfrak{P}_{k,l}(r),\]
\emph{clearly has only integral coefficients in its turn.} But by inverting the \(q\) equations to be formed for \(i = 0,\penalty300  1,\penalty300  \cdots,\penalty300  q - 1\):
\[\mathfrak{P}_{k,i}' = \varepsilon^{-i} \mathfrak{P}_k(r | \varepsilon) + \varepsilon^{-2i} \mathfrak{P}_k(r | \varepsilon^2) + \cdots + \varepsilon^{-(q-1)i} \mathfrak{P}_k(r | \varepsilon^{q-1}),\]
we can express \(\mathfrak{P}_k(r | \varepsilon^\mu)\) itself again in the form
\[\mathfrak{P}_k(r | \varepsilon^\mu) = \frac{1}{q}\sum_{i=0}^{q-1} \varepsilon^{\mu i} \mathfrak{P}_{k,i}'(r),\]
\NFolio{II}{578}so that we can express the \(\lambda\) forms (2) originally chosen in terms of the \(\lambda q\) forms
\[\left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} \mathfrak{P}_{k,i}'(r), \quad k = 1, 2, \cdots, \lambda; \quad i = 0, 1, \cdots, q - 1.\tag{4}\]
Among these there must therefore be \(\lambda\) linearly independent forms. Let us now select such a system, \(\varphi^{(1)}\), \(\varphi^{(2)}\), \(\ldots\), \(\varphi^{(\lambda)}\), and write further:
\[\varphi^{(k)}(\omega_1, \omega_2) = \left(\frac{2\pi}{\omega_2}\right)^2 r^{\frac{\alpha}{q}} \mathfrak{P}^{(k)}(r).\tag{5}\]
We have the theorem \emph{that the coefficients in the expansions of these \(\lambda\) linearly independent forms of the first kind are all integers.} This does indeed prove the first part of our claim above.

But now, to be more explicit, let us write \(\varphi^{(k)}(\omega_1, \omega_2 | \alpha)\). We still have to show that the form \(\varphi^{(k)}(\omega_1, \omega_2 | \alpha')\) that results when any power of the modular substitution \(U\) chosen in (13) \Go{en-f-II-565}{p. 565} is applied to \(\varphi^{(k)}(\omega_1, \omega_2 | \alpha)\) also always has integral coefficients in its expansion. For this we need only go back once more to the derivation of the forms (5) and write down in particular the formula
\[\varphi(\omega_1, \omega_2 | \alpha) = \frac{\sum\limits_{a,b} \left[ \mathfrak{g}_2^a \mathfrak{g}_3^b \sum\limits_{\mu=1}^{q-1} G_{a,b}(\varepsilon^\mu) \mathfrak{p}_{0,\mu}^c \right]}{z_\alpha z_\beta D_\wp \cdot (\sqrt[4]{\Delta})^{(q)}}, \tag{6}\]
which combines (3) above with (5) \Go{en-2-6-3-s4}{§ 4}. Here \(G_{a,b}(\varepsilon^\mu)\) is a polynomial with integer coefficients in the argument supplied, as follows at once from the earlier argument. Now apply the substitution \(\omega' \equiv \frac{\varkappa\omega}{\varkappa^{-1}}\); by a simple rearrangement we can write
\[\sum_{\mu=1}^{q-1} G_{a,b}(\varepsilon^\mu) \mathfrak{p}_{0,\mu\varkappa^{-1}}^c = \sum_{\mu=1}^{q-1} H_{a,b}(\varepsilon^\mu) \mathfrak{p}_{0,\mu}^c,\tag{7}\]
where \(H_{a,b}(\varepsilon^\mu)\) is the polynomial with integer coefficients in \(\varepsilon^\mu\) that comes from \(G_{a,b}(\varepsilon^\mu)\) when \(\varepsilon^\mu\) is replaced by \(\varepsilon^{\mu\varkappa}\). But since on the right of (7) we again sum over \(\mu = 1, \cdots, q - 1\), the expansion of this sum in powers of \(r\) will clearly again have integral coefficients. \emph{And so, finally,} \NFolio{II}{579}\[\varphi(\omega_1, \omega_2 | \varkappa^2 \alpha) = \frac{\sum\limits_{a,b} \left[ \mathfrak{g}_2^a \mathfrak{g}_3^b \sum\limits_{\mu=1}^{q-1} H_{a,b}(\varepsilon^\mu) \mathfrak{p}_{0,\mu}^c \right]}{z_{\varkappa\alpha} z_{\varkappa\beta} D_\wp \cdot (\sqrt[4]{\Delta})^{(q)}}\tag{8}\]
\emph{too has integral coefficients throughout its expansion.}

This now makes good our claim above in full. We need only note that for the integrals \(j(\omega | \beta)\) with non-residues \(\beta\), or rather for the corresponding forms of the first kind, the proof can clearly proceed in just the same way.

Of course, the integrals \(j(\omega)\) of the division polygon can also be chosen so that all the coefficients of their expansions are integral. The proof is even shorter here, since we can use the basis of the division polygon directly to represent the forms \(\varphi\) in question. But we will not need to use this integrality for the integrals of the division polygon in what follows, so we will not go into any details here.

\SecHead{\SecMark{2-6-3-s6}{§ 6. Introduction of the expansion functions ψ(m) and χ(m). Minimal bases of integrals j(ω| α), j(ω| β)}}{§ 6.}{Introduction of the expansion functions \(\psi(m)\) and \(\chi(m)\). Minimal bases of integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\).\Fn{Cf. Hurwitz's note “\emph{Über die Classenzahlrelationen und Modularcorrespondenzen primzahliger Stufe},” Leipz. Berichte of May 4, 1885.}}
From the \((\lambda + \mu) \cdot \frac{q - 1}{2}\) forms of the first kind \(\varphi\) that we chose in the preceding section, we now return by integration to the integrals themselves, writing:
\[2i\pi q j(\omega) = \int \varphi d\widetilde{\omega}. \tag{1}\]
For the expansions of \(j(\omega | \alpha)\) and \(j(\omega | \beta)\) in powers of \(r\) we then use the following notation:
\[\left\{\begin{aligned} j_i(\omega | \alpha) &= \sum \frac{\psi_i(m)}{m} r^{\frac{m}{q}}, \quad m \equiv \alpha \Mod{q}, \\ j_k(\omega | \beta) &= \sum \frac{\chi_k(m)}{m} r^{\frac{m}{q}}, \quad m \equiv \beta \Mod{q}, \end{aligned}\right. \tag{2}\]
where in each case \(m\) is to run through all the positive integers satisfying the congruence given alongside. The index \(i\) runs through \(1,\penalty300  2,\penalty300  \ldots,\penalty300  \lambda\), and correspondingly \(k\) through \(1,\penalty300  2,\penalty300  \ldots,\penalty300  \mu\).

By the convention in (1) and the expansions in the preceding section, the \(\psi_i(m)\) are integers, and, as you can \NFolio{II}{580}see, we have brought the coefficients in the expansions of the \(\frac{q - 1}{2}\) integrals \(j_i(\omega | \alpha)\), \(j_i(\omega | \alpha')\), \(\ldots\) with the same \(i\) together under the common symbol \(\psi_i(m)\). \emph{We have thus defined \(\lambda\) arithmetic functions \(\psi_1(m)\), \(\psi_2(m), \ldots, \psi_\lambda(m)\) for all positive quadratic residues \(m\) modulo \(q\), and they take \Sp{integral} values for every such \(m\).} Exactly the same applies to the integrals \(j(\omega | \beta)\). Here again we have brought together the coefficients of the \(\frac{q - 1}{2}\) integrals \(j_k(\omega | \beta)\), \(j_k(\omega | \beta')\), \(\ldots\) with the same index \(k\), and so we have \(\mu\) \emph{arithmetic functions \(\chi_1(m), \ldots, \chi_\mu(m)\), defined for all quadratic non-residues \(m > 0\) and taking integral values for every one of these arguments.}

Let us now write
\[j_i'(\omega | \alpha) = \sum_{k=1}^{\lambda} e_{ik} j_k(\omega | \alpha), \tag{3}\]
where the \(e_{ik}\) are \(\lambda^2\) integers with a nonzero determinant. The new integrals \(j_i'(\omega | \alpha)\) will then share all the properties of the original ones that we have mentioned so far. But in calling the system \(j_1(\omega | \alpha), \ldots, j_\lambda(\omega | \alpha)\) a \emph{basis}, as we have done before, we are led to ask whether \emph{every} system of integrals \(j_1'(\omega | \alpha), \ldots, j_\lambda'(\omega | \alpha)\) that has all the properties listed so far, and in particular has \emph{integral} expansion functions \(\psi_i'(m)\), can be expressed in the form (3) in terms of our basis with \emph{integer} coefficients \(e_{ik}\).

We settle this by the usual argument for such occasions, first assigning a certain discriminant to the basis
\[[j_1(\omega | \alpha), j_2(\omega | \alpha), \ldots, j_\lambda(\omega | \alpha)].\tag{4}\]
Let 1, \(\alpha_1\), \(\alpha_2\), \(\ldots\) denote in order all the positive quadratic residues modulo \(q\), and form the matrix with infinitely many columns:
\[\begin{vmatrix} \psi_1(1), & \psi_1(\alpha_1), & \psi_1(\alpha_2), & \ldots \\ \hdotsfor{4} \\ \psi_\lambda(1), & \psi_\lambda(\alpha_1), & \psi_\lambda(\alpha_2), & \ldots \end{vmatrix}. \tag{5}\]
From the elements of determinant theory it is easy to see that the infinitely many minors of order \(\lambda\) of the matrix (5) cannot all vanish; if they did, the integrals of the basis (4) would be linearly dependent. \emph{It is the greatest common divisor of all the minors of order \(\lambda\) of the matrix \((5)\)} \NFolio{II}{581}\emph{that we now call the discriminant of the basis \((4)\) and, for the time being, denote by \(D_\psi\).}

Now \(D_\psi\) is certainly a nonzero integer, and we may take it to be positive. Suppose then that \(D_\psi > 1\), and let \(p\) be a prime divisor of \(D_\psi\) other than 1. We may assume that the entries in the first row of (5) are not all divisible by \(p\); otherwise we could replace \(j_1(\omega | \alpha)\) by \(p^{-1} j_1(\omega | \alpha)\). On the other hand, all the minors of order \(\lambda\) of (5) are divisible by \(p\), since \(p\) divides the discriminant \(D_\psi\). Now take \(1 \leqq \nu < \lambda\) and suppose that all the minors of order \((\nu + 1)\) of the matrix
\[\begin{vmatrix} \psi_1(1), & \psi_1(\alpha_1), & \psi_1(\alpha_2), & \ldots \\ \hdotsfor{4} \\ \psi_{\nu+1}(1), & \psi_{\nu+1}(\alpha_1), & \psi_{\nu+1}(\alpha_2), & \ldots \end{vmatrix}\tag{6}\]
are already divisible by \(p\), even though some determinant of order \(\nu\) taken from the first \(\nu\) rows of (5) is relatively prime to \(p\). Let this last determinant use the columns with arguments \(\alpha_{i_1}\), \(\alpha_{i_2}\), \(\ldots\), \(\alpha_{i_\nu}\). By what we have just said, \(\nu\) is at least 1 and at most \((\lambda - 1)\), as we already indicated.

Now, finally, form the matrix
\[\begin{vmatrix} \psi_1(\alpha_{i_1}), & \psi_1(\alpha_{i_2}), & \ldots, & \psi_1(\alpha_{i_\nu}) \\ \psi_2(\alpha_{i_1}), & \psi_2(\alpha_{i_2}), & \ldots, & \psi_2(\alpha_{i_\nu}) \\ \hdotsfor{4} \\ \psi_{\nu+1}(\alpha_{i_1}), & \psi_{\nu+1}(\alpha_{i_2}), & \ldots, & \psi_{\nu+1}(\alpha_{i_\nu}) \end{vmatrix}\tag{7}\]
and denote its minors of order \(\nu\), taken with alternating positive and negative signs, by \(e_1\), \(e_2\), \(\ldots\), \(e_{\nu+1}\); \(e_l\) is to come from (7) by deleting the \(l\)th row. \emph{By what precedes, \(e_{\nu+1}\) is certainly an integer relatively prime to \(p\).}

Since by our assumption all the minors of order \((\nu + 1)\) of (6) are divisible by \(p\), the congruence
\[e_1 \psi_1(m) + e_2 \psi_2(m) + \cdots + e_{\nu+1} \psi_{\nu+1}(m) \equiv 0, \Mod{p} \tag{8}\]
will hold, as is easy to see, for all positive quadratic residues \(m\) modulo \(q\). Now \(e_{\nu+1}\) is relatively prime to \(p\), so we can find an integer \(e_0\) that satisfies the congruence \(e_0 e_{\nu+1} \equiv 1 \Mod{p}\). If we then write, finally, \(e_0 e_i = e_i'\), we have the congruence: \NFolio{II}{582}\[e_1'\psi_1(m)+e_2'\psi_2(m)+\cdots+e_\nu'\psi_\nu(m)+\psi_{\nu+1}(m)\equiv 0\Mod{p},\tag{9}\]
for \emph{all} positive residues \(m\) modulo \(q\). Thus the integral
\[j_{\nu+1}'(\omega | \alpha)=\frac{e_1'j_1(\omega | \alpha)+\cdots+e_\nu'j_\nu(\omega | \alpha)+j_{\nu+1}(\omega | \alpha)}{p}\]
will also have an expansion function \(\psi_{\nu+1}'\) that is \emph{integral} for all \(m\). But if we put \(j_{\nu+1}'\) in place of \(j_{\nu+1}\) in our basis (4), the altered basis will have discriminant \(D_\psi:p\). \emph{By repeating this argument, we can eventually arrive at a basis \((4)\) with discriminant \(1\), that is, at a minimal basis.}

Given a minimal basis of integrals \(j(\omega | \alpha)\), we can clearly always choose a finite list of nonzero minors of order \(\lambda\) of the matrix (5) so that no common divisor \(>1\) remains. Let us keep this fact in mind for later use.

The minimal basis (4) is now determined in the sense \emph{that the only substitution \((3)\) we may still make is one with integral \(e_{ik}\) and determinant one, \(|e_{ik}|=1\).} We will not, however, make any further choice here.

We hardly need add that the arguments are entirely analogous for the integrals \(j(\omega | \beta)\).

\SecHead{\SecMark{2-6-3-s7}{§ 7. Arithmetic definition of the functions ψ₁(m) for q=7 and q=11. The general binary expansion principle}}{§ 7.}{Arithmetic definition of the functions \(\psi_1(m)\) for \(q=7\) and \(q=11\). The general binary expansion principle.}
So far we have used function theory to establish the existence, at prime level \(q\), of a certain set of \((\lambda+\mu)\) expansion functions \(\psi_i(\alpha)\), \(\chi_k(\beta)\). We now turn to the question whether we can also define these arithmetic functions \(\psi_i(\alpha)\), \(\chi_k(\beta)\) directly, and thus \emph{arithmetically}. In fact, what we did in ch. 3 of the preceding part gives us a number of general approaches. With them, however, we will be able to give a complete account of the \((\lambda+\mu)\) arithmetic functions \(\psi_i\), \(\chi_k\) only at the lowest levels; at higher levels the approaches from the preceding part do not suffice on their own.

Taking an inductive approach, we begin with level \emph{seven}, where we come back to very familiar ground. There are as yet no integrals of the division polygon here, since for \(q=7\) it has genus zero; rather, by \Go{en-f-II-393}{p. 393}, the only integrals to \NFolio{II}{583}consider are the three \(j_1(\omega | 1)\), \(j_1(\omega | 2)\), \(j_1(\omega | 4)\). So we have only \emph{one} arithmetic function \(\psi_1(m)\), and we keep the subscript 1 to avoid confusion with the symbol \(\psi(m)\) as ordinarily used in I, \Go{en-f-I-460}{p. 460}, formula (2).

If we are to follow the notation of \Go{en-f-II-393}{p. 393} directly, we will give the three integrals \(j(\omega | \alpha)\) in the form
\[14i\pi j(\omega | \alpha)=\int z_{2\alpha}\,d\widetilde{\omega}.\tag{1}\]
The initial terms of the series expansions are then:
\[\left\{\begin{aligned} j(\omega | 1)&=r^{\frac{1}{7}}-\frac{3}{8}r^{\frac{8}{7}}+*+\frac{4}{22}r^{\frac{22}{7}}+\cdots,\\ j(\omega | 2)&=\frac{1}{2}r^{\frac{2}{7}}-\frac{3}{9}r^{\frac{9}{7}}-\frac{1}{16}r^{\frac{16}{7}}+\frac{8}{23}r^{\frac{23}{7}}+\cdots,\\ j(\omega | 4)&=-\frac{1}{4}r^{\frac{4}{7}}+\frac{4}{11}r^{\frac{11}{7}}-\frac{3}{18}r^{\frac{18}{7}}-\frac{5}{25}r^{\frac{25}{7}}+\cdots. \end{aligned}\right.\tag{2}\]
This is of course a minimal basis: the matrix (5) \Go{en-2-6-3-s6}{§ 6} has only one row in the present case, and as we can see from (2), \(\psi_1(m)\), for example, is simply equal to 1 for \(m=1\) or 2.

Our task here is now to uncover the \emph{general arithmetic law of formation for \(\psi_1(m)\)}, and for this we must go back to formula (2) \Go{en-f-II-393}{p. 393}. Substituting
\[\xi=\frac{x-7y}{2},\quad \eta=y\]
into it, we get, after a short calculation:
\[z_\alpha=\frac{1}{2}\sum x\,r^{\frac{x^2+7y^2}{28}},\quad \begin{aligned} x&\equiv y\Mod{2}\\ x&\equiv 4\alpha^2\Mod{7}. \end{aligned}\tag{3}\]
If we now rearrange in increasing powers of \(r\) and write as usual
\[j(\omega | \alpha)=\sum\frac{\psi_1(m)}{m}r^{\frac{m}{7}},\quad m\equiv\alpha\Mod{7},\tag{4}\]
a short argument gives the following simple definition of the arithmetic function \(\psi_1(m)\): \emph{The function \(\psi_1(m)\) is given by the sum}
\[\psi_1(m)=\frac{1}{4}\sum\left(\frac{x}{7}\right)x,\tag{5}\]
\emph{taken over all representations of \(4m\) by the integral binary quadratic form}
\[4m=x^2+7y^2.\tag{6}\]
No further conditions are needed here, since the first congruence in (3), as we can see, is automatically satisfied in (6). But we have set aside the \NFolio{II}{584}other congruence in (3), namely \(x\equiv 4\alpha^2\Mod{7}\), and in (6) we always take \(x\equiv+4\alpha^2\) together with \(x\equiv-4\alpha^2\). This is compensated for in (5) by including the Legendre symbol \(\left(\frac{x}{7}\right)\) and introducing the extra factor \(\frac{1}{2}\) (compared with (3)). — That already settles level seven\Fn{For \(q=7\), see also Hurwitz's paper “\emph{Über Relationen zwischen Classenanzahlen binärer quadratischer Formen u. s. w.}” Math. Ann. vol. 25 p. 183 ff. (1884).}.

The genus of the principal congruence group of level \emph{eleven} was 26, and the division polygon at this level has \(p=1\); \emph{so here we have five functions \(\psi_i(\alpha)\), \(\chi_k(\beta)\).} But the approach (4) \Go{en-f-II-563}{p. 563} just used for \(n=7\) gives us only one of these functions to begin with. Of the three systems of the \(z_\alpha\) belonging to \(q=11\), only the one given in (1) \Go{en-f-II-403}{p. 403} belongs to level eleven in the absolute sense; so by this route we get only \emph{one} set of five integrals \(j_1(\omega | 1)\), \(j_1(\omega | 3)\), \(\ldots\), \(j_1(\omega | 4)\), while the other four sets are still unknown. We put off the discussion of the 21 other integrals until the next section, and for now give only the following. The law of formation of the five integrals in question
\[j_1(\omega | \alpha)=\sum\frac{\psi_1(m)}{m}r^{\frac{m}{11}},\quad m\equiv\alpha\Mod{11}\tag{7}\]
is exactly analogous to that of the three integrals of level 7 in (4). Without going through the calculation in detail again, we state at once: \emph{For \(q=11\) we have}
\[\psi_1(m)=\frac{1}{4}\sum\left(\frac{x}{11}\right)x,\tag{8}\]
\emph{summed over all representations of \(4m\) by the integral binary quadratic form}
\[4m=x^2+11y^2,\tag{9}\]
\emph{using positive or negative integers \(x\), \(y\)}\Fn{Cf. Hurwitz's note “\emph{Über Relationen u. s. w.}” in the Leipziger Berichte of December 15, 1884.}.

We can at once generalize the results thus found in the two cases \(q=7, 11\) to arbitrary levels \(q\) of the form \((4h+3)\). If, for example, we start from the systems of the \(z_\alpha^{(1)}\) given in (3) \Go{en-f-II-355}{p. 355}, we get straight away for prime level \(q\) a series of arithmetic functions \(\psi\), \(\chi\) in the form \(\sum\left(\frac{\xi}{q}\right)\xi\), summed over all representations of \(m\) in the form \NFolio{II}{585}\(m=f(\xi, \eta)\), where \(f(\xi, \eta)\) is an integral binary quadratic form of determinant \(-q\). By earlier theorems, the number of functions \(\psi_i(m)\), \(\chi_k(m)\) that can be found in this way for level \(q\) is the number of ambiguous classes of determinant \(D=-q\) plus half the number of the other classes of forms of this determinant. As before, however, we cannot rule out the possibility that some of these classes drop out because the corresponding functions \(\psi\), \(\chi\) vanish identically, or that two different classes of forms give the same \(\psi\) or \(\chi\). A given class of forms naturally gives a \(\psi\) or a \(\chi\) according as, in the division of forms into genera, the class has character \(+1\) or \(-1\) with respect to \(q\).

Since the law of formation of the arithmetic functions here is based in every case on a \emph{binary} quadratic form, we will speak of a \emph{binary expansion principle} for the integrals of the first kind. Clearly, the approach
\[j=\int z_\alpha d\widetilde{\omega}\]
always leads to this law of formation, whether the level is prime or composite. Let us say at once that, besides the case \(q=7\), the binary expansion principle gives all the integrals of the first kind at levels 6 and 8 as well; we will report on this briefly below. At higher levels, though, the binary principle gives us only some of the integrals \(j\), as we have just seen for \(q=11\). We will now see what the law of formation is for the remaining integrals of level eleven.

\SecHead{\SecMark{2-6-3-s8}{§ 8. The remaining expansion functions ψi, χk of level eleven. The general quaternary expansion principle}}{§ 8.}{The remaining expansion functions \(\psi_i\), \(\chi_k\) of level eleven. The general quaternary expansion principle.}
Besides the approach used in the preceding section to form integrals \(j\), we proposed a second approach in \Go{en-2-6-3-s2}{§ 2} under (5), based on integrating quadratic combinations of integral modular forms of level one. Here, for \(q=11\), we can use for this purpose the system of moduli
\[\mathsf{A}_\alpha=\frac{2\pi}{\omega_2}\sum(-1)^{\frac{\xi+\eta}{2}}r^{\frac{\xi^2+11\eta^2}{264}}\tag{1}\]
that comes from (7) \Go{en-f-II-332}{p. 332}. The conditions on the summation are as follows: \NFolio{II}{586}\[\xi\equiv 5\alpha\Mod{11},\quad \xi\equiv\eta\equiv\pm 1\Mod{6}.\tag{2}\]
It is true that these six moduli \(\mathsf{A}_0\), \(\mathsf{A}_1\), \(\mathsf{A}_3\), \(\ldots\) are normalized to moduli of level \emph{eleven} only by multiplying by \(\sqrt{\Delta}\), but we can see that the quadratic combinations \(\mathsf{A}_\alpha\mathsf{A}_{\alpha'}\), which alone concern us here, already belong to level eleven in the absolute sense. For the calculations that follow, we will write down at once a few initial terms of the series arranged in increasing powers of \(r\):
\[\left\{\begin{aligned} \frac{1}{2}\mathsf{A}_0&=\frac{2\pi}{\omega_2}r^{\frac{1}{2}}(1-r-r^2+r^5+r^7+\cdots),\\ \mathsf{A}_1&=\frac{2\pi}{\omega_2}r^{\frac{1}{22}}(1-r+*-r^3+\cdots),\\ \mathsf{A}_3&=\frac{2\pi}{\omega_2}r^{\frac{9}{22}}(*-r+2r^2+*\cdots),\\ \mathsf{A}_9&=\frac{2\pi}{\omega_2}r^{\frac{15}{22}}(1-r-r^2-r^3+\cdots),\\ \mathsf{A}_5&=\frac{2\pi}{\omega_2}r^{\frac{3}{22}}(-1+*+2r^2+r^3+\cdots),\\ \mathsf{A}_4&=\frac{2\pi}{\omega_2}r^{\frac{5}{22}}(-1+r+r^2-r^3+\cdots). \end{aligned}\right.\tag{3}\]
Our six moduli \(\mathsf{A}_\alpha\) give 21 quadratic combinations \(\mathsf{A}_\alpha\mathsf{A}_{\alpha'}\), and since the expansions below will readily show that these 21 combinations are linearly independent, \emph{we find all \(21\) integrals of level eleven still missing in the form}
\[\int\mathsf{A}_\alpha\mathsf{A}_{\alpha'}d\widetilde{\omega}.\tag{4}\]

Of the 21 integrals we have just found, the integral of the division polygon stands apart to begin with, namely:
\[88i\pi j(\omega | 0)=\int\mathsf{A}_0^2\,d\widetilde{\omega}.\tag{5}\]
We can also look on this integral as the elliptic integral of the transformation polygon, and in that capacity we already had occasion to use it above (\Go{en-f-II-435}{p. 435}). It is of course one of twelve conjugate integrals, all of which we can put together from the 21 integrals (4).

We need only multiply the initial terms in (3) in pairs to see at once that half of the 20 integrals still missing are integrals \(j(\omega | \alpha)\) and the other half integrals \(j(\omega | \beta)\). But the integrals (7) of the preceding section belonged to the \(j(\omega | \alpha)\), \emph{so for \(q=11\) we have three arithmetic functions \(\psi_i(m)\) and two functions \(\chi_k(m)\).}

\NFolio{II}{587}We now turn first to the two functions \(\psi_2\) and \(\psi_3\), and for this purpose we have to write:
\[\left\{\begin{aligned} 22i\pi j_2(\omega | \alpha)&=\int\mathsf{A}_{\alpha^3}^2\,d\widetilde{\omega},\\ 22i\pi j_3(\omega | \alpha)&=\int\mathsf{A}_{3\alpha^3}\mathsf{A}_{9\alpha^3}d\widetilde{\omega}. \end{aligned}\right.\tag{6}\]
On the other hand, for these two sets of five integrals each we of course keep the notation:
\[\left\{\begin{aligned} j_2(\omega | \alpha)&=\sum\frac{\psi_2(m)}{m}r^{\frac{m}{11}},\quad m\equiv\alpha\Mod{11},\\ j_3(\omega | \alpha)&=\sum\frac{\psi_3(m)}{m}r^{\frac{m}{11}},\quad m\equiv\alpha\Mod{11}. \end{aligned}\right.\tag{7}\]

To define our new arithmetic functions \(\psi_2\), \(\psi_3\) arithmetically, we must go back to
\[\mathsf{A}_\alpha\mathsf{A}_{\alpha'}=\left(\frac{2\pi}{\omega_2}\right)^2\sum(-1)^{\frac{\xi+\eta+\zeta+\vartheta}{2}}r^{\frac{\xi^2+\zeta^2+11\eta^2+11\vartheta^2}{264}}\tag{8}\]
and rearrange in increasing powers of \(r\), taking account of the summation conditions in each case. \emph{Clearly, then, we will have to define \(\psi_2(m)\) and \(\psi_3(m)\) in terms of all representations of \(24m\) in the \Sp{quaternary} form}
\[24m=\xi^2+\zeta^2+11\eta^2+11\vartheta^2\tag{9}\]
\emph{by odd numbers \(\xi\), \(\zeta\), \(\eta\), \(\vartheta\) relatively prime to \(3\).}

By changing the signs of the numbers in a representation, we get a full \emph{sixteen} from a single quadruple \(\xi\), \(\zeta\), \(\eta\), \(\vartheta\); but out of these sixteen representations we will pick out just one each time by the following rule. Since (9), for \(\psi_2\) and \(\psi_3\), concerns quadratic residues \(m\), neither of the numbers \(\xi\), \(\zeta\) can be divisible by 11; \emph{let us therefore choose the signs of \(\xi\) and \(\zeta\) so that they are themselves quadratic residues modulo \(11\)!} We then choose the signs of \(\eta\) and \(\vartheta\) \emph{so that within each of the pairs \(\xi\) and \(\eta\), and \(\zeta\) and \(\vartheta\), the numbers are congruent modulo \(3\).} This also keeps us in agreement with the original summation conditions (2).

We now have the following definitions: \emph{For \(\psi_2(m)\), take only those representations \((9)\) in which \(\xi\) and \(\zeta\) turn out to be \Sp{congruent} \Sp{modulo} \(11\); \(\psi_2(m)\) is the number of such representations in which the sum of the four representing numbers is divisible by \(4\), less the number of the other representations \((9)\) of this type.} On the other hand, take all representations (9) \emph{in which \(\xi\) and \(\zeta\) are \Sp{incongruent}} \NFolio{II}{588}\emph{\Sp{modulo} \(11\); then \(2\psi_3(m)\) is again the number of all representations of this type with \(\xi+\zeta+\eta+\vartheta\equiv 0\Mod{4}\), less the number of the remaining representations.} Here we had to write \(2\psi_3\) instead of \(\psi_3\), since each of the two representations \((\xi,\penalty300  \zeta,\penalty300  \eta,\penalty300  \vartheta)\) and \((\zeta,\penalty300  \xi,\penalty300  \vartheta,\penalty300  \eta)\) was counted separately in the count just described, whereas only \emph{one} of them counts in (6). —

It remains to discuss the two expansion functions \(\chi_1(m)\) and \(\chi_2(m)\) in the same way. Here we have to set:
\[\left\{\begin{aligned} 44i\pi j_1(\omega | \beta)&=\int\mathsf{A}_0\mathsf{A}_{-3\beta^3}d\widetilde{\omega},\\ 22i\pi j_2(\omega | \beta)&=\int\mathsf{A}_{-4\beta^3}\mathsf{A}_{-9\beta^3}d\widetilde{\omega}, \end{aligned}\right.\tag{10}\]
and on the other hand:
\[\left\{\begin{aligned} j_1(\omega | \beta)&=\sum\frac{\chi_1(m)}{m}r^{\frac{m}{11}},\\ j_2(\omega | \beta)&=\sum\frac{\chi_2(m)}{m}r^{\frac{m}{11}}, \end{aligned}\right\} m\equiv\beta\Mod{11}.\tag{11}\]

The arithmetic definition of \(\chi_2(m)\) follows very closely what we said about the \(\psi_i\). Since \(m\) is now a non-residue, we will also come across representations (9) in which one of the numbers \(\xi\), \(\zeta\) is divisible by 11. \emph{But first we exclude those representations of \(24m\) in the quaternary form \((9)\) in which \(\xi\) or \(\zeta\) is a multiple of \(11\), and fix the signs of \(\xi\), \(\zeta\), \(\eta\), \(\vartheta\) in the remaining representations by exactly the rule given earlier.} As we can then easily see by following the details, \emph{\(2\chi_2(m)\) is equal to the number of the representations in question for which \(\xi+\zeta+\eta+\vartheta\equiv 0\Mod{4}\), less the number of the other representations.}

Finally, it only remains to give the arithmetic definition of \(\chi_1(m)\), and here we take all representations of a non-residue \(m\) in the form (9) \emph{in which one of the numbers \(\xi\), \(\zeta\) is a multiple of \(11\).} The earlier rules for the signs no longer quite fit. Let us stipulate, say, \emph{that the one of \(\xi\), \(\zeta\) divisible by \(11\) is to be taken positive, with the earlier rules unchanged in all other respects.} The function \(2\chi_1(m)\) is then to be defined exactly as before, as the \emph{difference between two counts of representations}. —

From here it would also be easy to define the expansion function of the elliptic integral \(j(\omega | 0)\), and in a particularly simple way at that. We will not, however, go into this separately, and will only say a word about how to generalize \NFolio{II}{589}the laws we have found. Clearly, we always arrive at a similar situation from the approaches (5) \Go{en-f-II-563}{p. 563}, and so, following on the binary principle of the preceding section, we get \emph{a quaternary expansion principle} for the integrals of congruence groups. In each case it rests on representations of the exponent \(m\) in the series by a quaternary quadratic form, according to an equation of the form
\[\sigma m=f(\xi, \eta)+f'(\zeta, \vartheta),\tag{12}\]
where \(f\) and \(f'\) are two binary forms. The integer \(\sigma\) was 24 just now; depending on the systems of moduli used, it can also take a few other values, and in particular it is 1 if we start from the systems of moduli (2) \Go{en-f-II-355}{p. 355}.

\SecHead{\SecMark{2-6-3-s9}{§ 9. Some results on the integrals at low composite levels}}{§ 9.}{Some results on the integrals at low composite levels.}
The binary and quaternary expansion principles, as we have just seen them, also suffice for the everywhere finite integrals of levels 6, 8, 9. We are all the more ready to discuss the integrals of these levels now, since we will have occasion to use some of them later on.

The principal congruence group \(\Gamma_{72}\) of level \emph{six} has \(p=1\). We already gave its elliptic integral of the first kind in vol. I, \Go{en-f-I-690}{p. 690}; it had the form:
\[j(\omega)=\int\sqrt[6]{\Delta}\,d\widetilde{\omega}.\tag{1}\]
On the other hand, if we expand it explicitly as
\[j(\omega)=\sum\frac{\chi(m)}{m}r^{\frac{m}{6}},\quad m\equiv 1\Mod{6},\tag{2}\]
we can deduce the meaning of the arithmetic function \(\chi(m)\) of level six either from (3) \Go{en-f-II-374}{p. 374} or, using \(\sqrt[6]{\Delta}=\sqrt[8]{\Delta}\sqrt[24]{\Delta}\), by multiplying (5) \Go{en-f-II-374}{p. 374} and (4) \Go{en-f-II-377}{p. 377}. We find the following definition, whose calculation we will of course not spell out here: \emph{We have}
\[\chi(m)=\frac{1}{2}\sum\left(\frac{\xi}{3}\right)\xi,\tag{3}\]
\emph{summed over all representations of \(m\) in the form}
\[m=\xi^2+3\eta^2\tag{4}\]
\emph{by arbitrary integers \(\xi\), \(\eta\).} The initial terms we calculate from this are: \NFolio{II}{590}\[j(\omega)=r^{\frac{1}{6}}-\frac{4}{7}r^{\frac{7}{6}}+\frac{2}{13}r^{\frac{13}{6}}+\cdots.\tag{5}\]

At level \emph{eight} we have first the normal hyperelliptic group \(\Gamma_{48}\) of genus \(p=2\), which we found in I, \Go{en-f-I-652}{p. 652}. We find the two corresponding everywhere finite integrals by integrating the moduli \(z_0\), \(z_1\) given in (7) \Go{en-f-II-378}{p. 378}, and write as usual:
\[j_k(\omega)=\sum\frac{\chi(m)}{m}r^{\frac{m}{8}},\quad m\equiv 2k-1\Mod{8}.\tag{6}\]
\emph{The single arithmetic function \(\chi(m)\) that occurs for the group \(\Gamma_{48}\) of level eight is to be defined by}
\[\chi(m)=\frac{1}{2}\sum\left(\frac{-1}{\xi}\right)\xi,\tag{7}\]
\emph{summed over all integral representations of \(m\) in the binary form}
\[m=\xi^2+2\eta^2.\tag{8}\]
According to (7) \Go{en-f-II-378}{p. 378}, the initial terms of the series expansions for our two integrals are:
\[\left\{\begin{aligned} j_1&=r^{\frac{1}{8}}-\frac{1}{9}r^{\frac{9}{8}}-\frac{6}{17}r^{\frac{17}{8}}+\cdots,\\ j_2&=\frac{2}{3}r^{\frac{3}{8}}-\frac{6}{11}r^{\frac{11}{8}}+\frac{2}{19}r^{\frac{19}{8}}+\cdots. \end{aligned}\right.\tag{9}\]

But at level \emph{eight} we have a second arithmetic function as well, and here, in place of the quadratic form \((1, 0, 2)\) just used, the form \((1, 0, 4)\) comes into play. Indeed, we still have to consider the three integrals \(j\) of the \emph{normal \(\Gamma_{96}\) of level eight}, which, from what was given on \Go{en-f-II-30}{p. 30}, we put in the form:
\[\left\{\begin{aligned} 8i\pi j_1(\omega)&=\int\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\,\vartheta_2\,d\widetilde{\omega},\\ 8i\pi j_2(\omega)&=\int\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\,\vartheta_0\,d\widetilde{\omega},\\ 8i\pi j_3(\omega)&=\int\sqrt{\frac{2\pi}{\omega_2}}\sqrt[8]{\Delta}\,\vartheta_3\,d\widetilde{\omega}\FnM \end{aligned}\right.\tag{10}\]\FnT{These integrals are of historical interest as the first examples to which Mr. Hurwitz applied his new principles of the theory of modular correspondences; see the note “\emph{Zur Theorie der Modulargleichungen}” in the Göttinger Nachrichten of November 3, 1883.}
Expanding these integrals in increasing powers of \(r\) leads us to the single expansion function belonging to \(\Gamma_{96}\): \NFolio{II}{591}\[\chi(m)=\frac{1}{2}\sum\left(\frac{-1}{\xi}\right)\xi,\tag{11}\]
\emph{summed over all representations of \(m\) in the form}
\[m=\xi^2+4\eta^2\tag{12}\]
\emph{by integers \(\xi\), \(\eta\).} We then have the following representations for the three integrals in question:
\[\left\{\begin{aligned} j_1(\omega)&=2\sum(-1)^{\frac{m-1}{4}}\frac{\chi(m)}{m}r^{\frac{m}{4}},\\ j_2(\omega)&=2\sum(-1)^{\frac{m-1}{4}}\frac{\chi(m)}{m}r^{\frac{m}{8}},\\ j_3(\omega)&=2\sum\frac{\chi(m)}{m}r^{\frac{m}{8}}, \end{aligned}\right\} m\equiv 1\Mod{4}.\tag{13}\]

For all the integrals \(j\) of level \emph{nine}, and for some integrals \(j\) of level \emph{ten}, only the quaternary expansion principle comes into play.

The principal congruence group of level nine had genus \(p=10\), and, as we saw on \Go{en-f-II-31}{p. 31}, we had a full system of moduli in the four third division values \(\sigma_{\lambda, \mu}\). The ten quadratic combinations of these, multiplied by \(\sqrt[3]{\Delta}\), give the ten forms of the first kind, \emph{and so we get the integrals in question in the form}
\[j(\omega)=\int\sigma_{\lambda\mu}\sigma_{\lambda'\mu'}\sqrt[3]{\Delta}\,d\widetilde{\omega}.\tag{14}\]
From here one easily shows that in the present case the quaternary expansion principle rests on representations of the exponents \(m\) in the form
\[8m=\xi^2+\zeta^2+3\eta^2+3\vartheta^2.\tag{15}\]
We will not, however, go into the details here.

At level ten we will mention only briefly the normal group \(\Gamma_{120}\), which led to a hyperelliptic \(F_{120}\), specifically one of genus \(p=5\). We already represented the five integrals \(j\) of this \(\Gamma_{120}\) in I, \Go{en-f-I-655}{p. 655}. But we get a more direct view of the law of formation of these integrals if we start from the system of the \(\mathsf{A}_\alpha\) studied on \Go{en-f-II-389}{p. 389}. \emph{The six quadratic combinations of these three moduli give, to begin with, six integrals:}
\[j=\int\mathsf{A}_\alpha\mathsf{A}_{\alpha'}\,d\widetilde{\omega},\tag{16}\]
but a linear relation holds among them because of the identity \(\mathsf{A}_0^2+\mathsf{A}_1\mathsf{A}_2=0\). According to (1) \Go{en-f-II-388}{p. 388}, the one arithmetic function \(\chi(m)\) that occurs here is to be defined by counting representations of the exponent \(m\) using the equation: \NFolio{II}{592}\[2m=\xi^2+\zeta^2+5\eta^2+5\vartheta^2.\tag{17}\]
But once again we will not go into this any further, and with this we bring our study of the laws of formation of the integrals of the first kind \(j\) to a close.

\SecHead{\SecMark{2-6-3-s10}{§ 10. Further questions about the integrals of the first kind}}{§ 10.}{Further questions about the integrals of the first kind.}
To close this chapter, we will briefly set out a couple of further problems that arise from the integrals of the first kind we have been considering.

Throughout the preceding discussion, we have set aside the \emph{additive constants} that enter an integral \(j(\omega)\) when we apply a modular substitution. It is natural to turn the inquiry to these additive constants as well, and this leads us to consider the \emph{properties of the periods} of our integrals \(j(\omega)\). A few examples must suffice to show the nature of this line of inquiry.

For level six, let us now write more precisely:
\[j(\omega)=\int\limits_{i\infty}^{\omega}\sqrt[6]{\Delta}\,d\widetilde{\omega}.\tag{1}\]
As one readily sees, we have to note the following behavior of this integral under \(S\) and \(T\):
\[j(\omega+1)=-\varrho^2j(\omega),\quad j\left(\frac{-1}{\omega}\right)=-j(\omega)+\int\limits_{i\infty}^{0}dj(\omega),\]
where \(\varrho\) is used in the familiar way for the third root of unity \(e^{\frac{2i\pi}{3}}\). The value of the constant of integration in the second of these formulas cannot be given at once. To simplify our formulas, we will therefore introduce the integral \(u(\omega)\) in place of \(j(\omega)\) by the equation
\[j(\omega)=u(\omega)\cdot\int\limits_{i\infty}^{0}dj(\omega).\tag{2}\]
\emph{This integral \(u(\omega)\) of level six then behaves as follows under \(S\) and \(T\):}
\[u(\omega+1)=-\varrho^2u(\omega),\quad u\left(\frac{-1}{\omega}\right)=-u(\omega)+1.\tag{3}\]
By composing substitutions we find how \(u\) behaves under an arbitrary modular substitution. Clearly, we have: \NFolio{II}{593}\[u\left(\frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right)=\pm\varrho^\nu u(\omega)+a+b\varrho,\tag{4}\]
where \(a\) and \(b\) are integers. Thus the additive constants we get are \emph{complex integers formed from third roots of unity.}

Thus \(\varrho\) and 1 give a primitive pair of periods for the elliptic configuration of level six. So we have the \emph{equianharmonic case}, as we already know from I, \Go{en-f-I-686}{p. 686}. How one might define directly the arithmetic dependence of the integer \((a+b\varrho)\) on the particular modular substitution applied is, incidentally, still an entirely open question\Fn{The relevant discussion by the \Sp{editor} in Math. Ann. vol. 30 p. 348 only reduces the question at hand to its simplest form. For the map of the modular tessellation by the function \(u(\omega)\), cf. also the editor's detailed study, l. c. p. 364 ff.}.

For level \emph{eight}, it seems worth mentioning that the three integrals \(j(\omega)\) of \(\Gamma_{96}\), taken individually, are \emph{elliptic}. In fact, we find that each of these integrals belongs to a subgroup \(\Gamma_{24}\) of genus \(p=1\), though we will not go into the details. Under an arbitrary substitution of this \(\Gamma_{24}\), \(j(\omega)\) then behaves as follows:
\[j'=j+a+ib,\tag{5}\]
where \(a\) and \(b\) are again integers. The result is this: \emph{The surface \(F_{96}\) can be made by taking a fourfold covering of an elliptic surface with harmonic cross-ratio.}

The hyperelliptic \(\Gamma_{48}\) is also easily dealt with. We note only \emph{that the moduli of \(F_{48}\) in the sense of} \Go{en-f-II-528}{p. 528} \emph{belong arithmetically to the number field of the eighth roots of unity.}

Let us stay perhaps a moment longer with the three integrals \(j_1\), \(j_2\), \(j_4\) of level seven, in particular to derive the table of periods of the normal integrals that we gave provisionally in I, \Go{en-f-I-706}{p. 706}. As its polygon in \Go{en-fig-1-086}{Fig. 86} in I, \Go{en-f-I-370}{p. 370} shows, \(\Gamma_{168}\) has seven generating substitutions \(v_0\), \(v_1\), \(\ldots\), \(v_6\), one of which, say \(v_0\), can be expressed in terms of the others. The six substitutions \(v_1\), \(v_2\), \(\ldots\), \(v_6\) now correspond to six primitive period paths on the closed surface \(F_{168}\) of genus \(p=3\). If we give the three \(j_\alpha\) a common factor such that \(j_1(v_0(\omega))\) is equal to \(j_1(\omega)+1\), then applying \(v_1\), \(\ldots\), \(v_6\) changes each \(j_\alpha\) by the amounts \(\varepsilon\), \(\varepsilon^2\), \(\ldots\), \(\varepsilon^6\) in some definite order; here \(\varepsilon\) is used in its usual sense for \(e^{\frac{2i\pi}{7}}\). This behavior \NFolio{II}{594}of the integrals follows simply from two facts: \(j_\alpha\) takes the factor \(\varepsilon^\alpha\) under \(S\) (cf. \Go{en-f-II-583}{p. 583}), and the substitutions \(v_1\), \(\ldots\), \(v_6\) come from \(v_0\) by repeatedly transforming it by \(S\). If we also take into account how the modular substitution (13) \Go{en-f-II-565}{p. 565}, which we have lately been denoting throughout by \(U\), acts on the \(j_\alpha\), a short argument gives the result: \emph{Under an arbitrary substitution of \(\Gamma_{168}\), the three integrals \(j_\alpha\) take the three conjugate complex integers formed from seventh roots of unity}
\[h_1\varepsilon^\alpha+h_2\varepsilon^{2\alpha}+\cdots+h_6\varepsilon^{6\alpha}\tag{6}\]
\emph{as simultaneous periods;} the \(h\) here are to be taken as rational integers independent of \(\alpha\).

In this way, three conjugate numbers (6) are uniquely assigned to each modular substitution congruent to 1 modulo 7. From this result we can connect the group-theoretic questions of modular theory with that general number theory developed in particular by Mr. Dedekind in the last supplement to his often mentioned work. The particular field that enters here is the cyclotomic field of degree seven. The foundation of all the investigations that follow from this is \emph{that the composition of two operations of \(\Gamma_{168}\) corresponds to the \Sp{addition} of the numbers \((6)\) belonging to the two substitutions. For this reason, to each system of integers \((6)\) closed under addition and subtraction of its elements, and thus in particular to each ideal of the cyclotomic field in question, there corresponds a subgroup of \(\Gamma_{168}\), which we find by going back from the numbers \((6)\) to the corresponding modular substitutions.} All the groups we can get in this way are of course subgroups of \(\Gamma_{168}\) and belong to the seventh class in the sense of I, \Go{en-f-I-362}{p. 362}; but this is still far from giving us all the subgroups of the kind described. For they all contain the normal subgroup of index \(\infty\) whose substitutions all leave the \(j_\alpha\) entirely unchanged, that is, without any additive constants entering. But the group so found is by no means the same as the group denoted by \(\Gamma_{\{7\}}\) in I, \Go{en-f-I-359}{p. 359}; rather, the latter is itself again a subgroup of index \(\infty\) in the former\Fn{On the question raised in the text, cf. also the paper by the \Sp{editor} “\emph{Über ausgezeichnete Untergruppen in der Gruppe der elliptischen Modulfunctionen}” Math. Ann. vol. 31 (1887).}.

\NFolio{II}{595}The table of periods for the normal integrals of level seven given in I, \Go{en-f-I-706}{p. 706} now comes out quite simply as follows. If we assign six primitive period paths to the generating substitutions \(v_1\), \(\ldots\), \(v_6\), the integrals we have just considered have, to begin with, the table:
\[\begin{array}{c|ccc|ccc} & a_1, & a_2, & a_3 & b_1, & b_2, & b_3 \\ \hline j_1 & \varepsilon, & \varepsilon^2, & \varepsilon^4 & \varepsilon^3, & \varepsilon^6, & \varepsilon^5 \\ j_2 & \varepsilon^2, & \varepsilon^4, & \varepsilon & \varepsilon^6, & \varepsilon^5, & \varepsilon^3 \\ j_4 & \varepsilon^4, & \varepsilon, & \varepsilon^2 & \varepsilon^5, & \varepsilon^3, & \varepsilon^6\end{array}\]
To get from here to three normal integrals for the particular dissection of \(F_{168}\) we have chosen, we have to write:
\[u_\alpha=\frac{7-i\sqrt{7}}{28}\left\{(\varepsilon^{6\alpha}-\varepsilon^{2\alpha})j_1+(\varepsilon^{5\alpha}-\varepsilon^{4\alpha})j_2+(\varepsilon^{3\alpha}-\varepsilon^\alpha)j_4\right\}.\tag{7}\]
It is then easy to recalculate the table just given using these equations (7), and this gives precisely the table of periods cited in I, \Go{en-f-I-706}{p. 706}. In particular, using the numerical value of the period \(\tau\) already given there, we have, for example, this final result: \emph{The configuration of genus \(p=3\) belonging to \(q=7\) can be made by taking a multiple covering of an elliptic surface whose “reduced” period ratio is \(\frac{-1+i\sqrt{7}}{2}\), and whose absolute invariant \(J\) is therefore given by}
\[J\left(\frac{-1+i\sqrt{7}}{2}\right)=-\frac{5^3}{2^6}\]
\emph{according to the results found on p. \(200\) under \((15)\).}

\ShortRule
We may hope that the approaches worked out here, when pursued further, will lead to results rich in connections. These matters, however, go far beyond our aims here. It must suffice that we have found a general scheme for the theory of integrals \(j\) of prime level, and that at least at the lower levels we have been able to give a complete direct arithmetic definition of the arithmetic functions \(\psi\) and \(\chi\). After all, this is everything we will need for the theory of modular correspondences that now follows.

\clearpage
\UnitStart{2-6-4}{3}{VI, 4. Special theory of modular correspondences of order n at an arbitrary level}{4}
\NFolio{II}{596}\ChapNo{Chapter 4.}\ChapTitle{Special theory of modular correspondences of order \(n\) at an arbitrary level.}
All the preparations are now in place for us to turn to our real task, namely to set out the theory of modular correspondences. Above (\Go{en-f-II-154}{p. 154} ff.) we discussed the so-called \emph{modular equations in irrational form}, and even then referred to the general points of view of a theory of modular correspondences within which those modular equations found their natural explanation. Here, however, it is simpler for the time being to set aside those function-theoretic points of view and start instead from the general foundations of the theory of transformations, as outlined in the 3\textsuperscript{rd} chapter of the 4\textsuperscript{th} part (\Go{en-f-II-84}{p. 84} ff.). We shall do this at once in \Go{en-2-6-4-s1}{§ 1} and so give ourselves an entirely general foundation for what follows.

Our main task, of course, will be to fit modular correspondences into the general theory of correspondences of the penultimate chapter. Here we meet with quite the most interesting example to illustrate that general theory, and we shall now follow exactly the course of our general discussion there. To this end we must first make clear what \emph{integral relations} the modular correspondences give for the integrals \(j\), and this is what the preparations in the preceding chapter were for. We must also \emph{use the prime form to represent} the modular correspondences, and finally count from those representations the \emph{number of coincidences} for each correspondence.

The general idea of modular correspondences was developed by Mr. Klein in the programmatic note “\emph{Zur Theorie der elliptischen Modulfunctionen}” (Math. Ann. vol. 17, 1879). Mr. Hurwitz then worked out the theory, in particular on the basis of the integrals \(j\). As we mentioned on \Go{en-f-II-590}{p. 590}, it was to the modular correspondences of \(\Gamma_{96}\) of level \emph{eight} that Hurwitz \NFolio{II}{597}first applied his methods. Soon afterward he considered the correspondences of level \emph{seven} as well\Fn{\emph{Über Relationen zwischen Classenanzahlen binärer quadratischer Formen von negativer Determinante,} Math. Ann. vol. 25 (1884).} and then, in the Leipziger Berichte of May 4, 1885, gave a first outline of a general theory of modular correspondences of an \emph{arbitrary prime level.} That, then, is how far we shall take the discussion in this chapter; to illustrate what happens at an arbitrary prime level \(q\), we can use the case \(q=11\) throughout.

At one point Mr. Hurwitz entertained the idea of publishing a detailed account of his theory of modular correspondences himself, but he was drawn away from it by his further investigations into algebraic functions. May the present treatment of modular correspondences, which is the work of the \Sp{editor}, go some way toward fulfilling that plan, which was never carried out.

\SecHead{\SecMark{2-6-4-s1}{§ 1. Definition of the modular correspondences of order n; their irreducibility, invertibility, and monodromy group}}{§ 1.}{Definition of the modular correspondences of order \(n\); their irreducibility, invertibility, and monodromy group.}
Let \(n\) be any positive integer \(>1\) and \(\omega\) an arbitrary point of the upper half-plane. \emph{To this point \(\omega\) let the point \(\omega'=n\omega\) correspond,} which of course lies in the upper half-plane as well. We now relate at once the one-to-one correspondence thus established between two points \(\omega\) and \(\omega'\) of the upper half-plane \emph{to the regular polygon \(F_\mu\) of an arbitrary normal congruence group \(\Gamma_\mu\) whose level is relatively prime to the order \(n\).}

Specifically, let us transfer the correspondence \(\omega'=n\omega\) to the closed \emph{surface} \(F_\mu\), using the familiar 1-to-\(\infty\) relation between the half-plane and that surface. Start with a point \(\omega\). It gives a certain point \(x\) on the surface \(F_\mu\), and to this we assign initially the point \(y\) on the surface uniquely determined by \(n\omega\). But we shall ask at once what positions the point \(y\) can take when \(x\) follows closed paths on the surface \(F_\mu\). In the \(\omega\) half-plane, such paths correspond to passages from \(\omega\) to the points \(v_1(\omega)\), \(v_2(\omega)\), \(\cdots\), equivalent under \(\Gamma_\mu\). Now by \Go{en-f-II-105}{p. 105} ff. the corresponding points \(nv_1(\omega)\), \(nv_2(\omega)\), \(\cdots\) include in all \(\psi(n)\) points inequivalent under \(\Gamma_\mu\), where for the moment we are again using the symbol \(\psi(n)\) in the \NFolio{II}{598}earlier sense of I, \Go{en-f-I-460}{p. 460}, formula (2). As before, we can specify these \(\psi\) points by the \(\psi(n)\) representatives
\[R_0(\omega), R_1(\omega), \ldots, R_{\psi-1}(\omega)\tag{1}\]
of a system of representatives of \(\Gamma_\mu\) belonging to the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\). If we now assign to the point \(x\) on the closed \(F_\mu\) not only the one position \(y\) belonging to \(R_0(\omega)=n\omega\), but all \(\psi\) positions \(y_0\), \(y_1\), \(\ldots\), \(y_{\psi-1}\) assigned to the arguments (1), then as \(x\) follows closed paths, these \(\psi\) positions \(y\) will go over into one another. \emph{We shall henceforth call the \(\psi\)-valued correspondence on the surface \(F_\mu\) that we have just constructed a modular correspondence of order \(n\) of \(\Gamma_\mu\).}

It is evident first of all \emph{that our modular correspondence meets all the requirements we laid down earlier (p. \(523\) ff.) for an \Sp{algebraic} correspondence on a Riemann surface.} The dependence of the points \(x\), \(y\) is governed by an analytic law, namely \(\omega'=n\omega\), and every point \(x\), without exception, has \(\psi(n)\) corresponding points \(y\) that move with \(x\). We may therefore apply all the results of the penultimate chapter to modular correspondences.~---

The earlier rules for the \(\mu\) distinct systems of representatives of a normal congruence group \(\Gamma_\mu\) make it clear, moreover, \emph{that with the first correspondence we have at once a total of \(\mu\) modular correspondences of this kind to consider side by side on the surface \(F_\mu\).} The familiar way to pass from the first correspondence to these \((\mu-1)\) new ones is to assign the points \(y_0\), \(y_1\), \(\ldots\), \(y_{\psi-1}\) not to the point \(x\), as just now, but to one of the \((\mu-1)\) points on \(F_\mu\) equivalent to \(x\). \emph{On the other hand, we can do exactly the same thing by keeping the point \(x\) fixed and assigning to it in turn all \(\mu\) systems, each of \(\psi\) points \(y\), that the \(\mu\) distinct systems of representatives of order \(n\) of \(\Gamma_\mu\),}
\[R_0^{(i)}(\omega), R_1^{(i)}(\omega), \ldots, R_{\psi-1}^{(i)}(\omega),\quad (i=1, 2, \ldots, \mu),\tag{2}\]
\emph{give us.} Each of these \(\mu\) correspondences, which the transformations of the finite group \(G_\mu\) carry into one another, is then uniquely determined by the scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) of its system of representatives.

If we want to discuss one of our \(\mu\) correspondences from the point of view of \NFolio{II}{599}the theory of equations, the problem is to calculate, for a given point \(x\), the \(\psi\) corresponding points \(y\). As we take up this problem, the agreement already mentioned above (\Go{en-f-II-156}{p. 156}) between modular correspondences and modular equations comes out in every essential respect:

First, the \emph{degree} of our problem, namely \(\psi(n)\), is the same as that of the modular equation of the same order \(n\).

Second, to find the \emph{monodromy group} of the problem we have posed, we must collect the permutations of the \(\psi\) points \(y\) that can be produced by closed paths of the point \(x\) on \(F_\mu\). The last sentence in italics on \Go{en-f-II-107}{p. 107} tells us at once \emph{that the group of these permutations is holohedrically isomorphic to the group of the modular equation (cf. p. \(53\)).} In particular, we shall call the correspondence \emph{irreducible}, since this permutation group is known to be transitive.

Finally we must \emph{invert} the individual modular correspondence. If we invert one of the \(\mu\) systems of representatives (2), then \(R_0^{-1}\), \(R_1^{-1}\), \(\ldots\), \(R_{\psi-1}^{-1}\) again form a system of representatives of order \(n\) for \(\Gamma_\mu\), though not necessarily the very system we started from. Here we are led instead to the considerations we followed in detail for modular equations of higher level (\Go{en-f-II-122}{p. 122} ff.). Thus: \emph{The \(\mu\) modular correspondences of order \(n\) of \(\Gamma_\mu\) are \(\psi\)-to-\(\psi\); under inversion some go over into themselves, and the others are interchanged in pairs.}

But earlier we saw that \emph{degree, monodromy group}, and \emph{invertibility} were the three essential properties of modular equations. So modular correspondences do indeed agree with them in every essential respect.

Finally, when \(n\) has square divisors, it is particularly important to bring in \emph{the extended transformation} as well, using that expression in the sense of \Go{en-f-II-48}{p. 48}. Accordingly we combine all the correspondences of \(\Gamma_\mu\) with the same scheme that belong to the orders \(\frac{n}{\tau^2}\), where \(\tau^2\) runs in turn through all square divisors of \(n\). By \Go{en-f-II-47}{p. 47} the degree of the resulting correspondence is \(\Phi(n)\), that is, the sum of divisors of \(n\). We shall henceforth call it simply a \emph{reducible} modular correspondence of order \(n\) of \(\Gamma_\mu\). For detailed calculations, working with reducible rather than irreducible correspondences offers all the advantages \NFolio{II}{600}we saw on the corresponding occasion in the penultimate part, in the theory of modular equations and their class number relations. Here too, then, we shall work for the most part only with the reducible correspondences of the extended transformation of order \(n\).

\SecHead{\SecMark{2-6-4-s2}{§ 2. Setting up the integral relation for the modular correspondences of level six}}{§ 2.}{Setting up the integral relation for the modular correspondences of level six.}
If the genus of \(\Gamma_\mu\) is zero, the general setup of the preceding section takes us back to the modular equations of the fourth part, as we pointed out earlier on \Go{en-f-II-156}{p. 156}. The simplest case that specifically concerns us here in the theory of modular correspondences is thus that of the principal congruence group \(\Gamma_{72}\) of level \emph{six}, which has genus \(p=1\).

In the penultimate chapter we assigned to each correspondence a system of \(p\) integral relations:
\[\sum_{r=1}^{\alpha}j_i(y_r)=\sum_{k=1}^{p}\pi_{ik}j_k(x)+\pi_i,\tag{1}\]
where the \(j\) were taken to be normal integrals. Our main task will be to work out these relations for each modular correspondence. We do not, however, want to insist that the \(j\) actually be chosen as a system of normal integrals in every case; instead we shall always take these integrals just as the preceding chapter gives them to us. Of course, this means that we do not get the integral relations directly in the form intended in (1), but in general get only \(p\) linearly independent combinations of relations (1). For our later purposes, however, the distinction does not matter, as we shall see.

Using \(\Gamma_{72}\) as our example, we now illustrate how to find relations (1) in the simpler cases. Take at once the reducible correspondence of order \(n\), and specifically the one with scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\), where of course the order \(n\) is to be chosen odd and relatively prime to 3. Going back from the surface \(F_{72}\) to the polygon, let the point \(x\) give us the point \(\omega\); the \(\Phi(n)\) points \(y\) assigned by the reducible correspondence then become the \(\Phi(n)\) points \NFolio{II}{601}\[R_k(\omega)=V_k\left(\frac{A_k\omega+6B_k}{D_k}\right),\quad V_k\equiv\begin{pmatrix} D_k, & 0 \\ 0, & D_k^{-1} \end{pmatrix}\tag{2}\]
of the fundamental polygon, with the notation used here in the sense specified on \Go{en-f-II-108}{p. 108}. Since \(p=1\), only one integral relation (1) comes into play. Notice at once that, by the congruence \(n\equiv\pm 1\Mod{6}\), the substitution \(V_k\) always belongs to \(\Gamma_{72}\). So we set up the equation
\[\sum_{k=0}^{\Phi(n)-1}j\left(\frac{A_k\omega+6B_k}{D_k}\right)=aj(\omega)+b,\tag{3}\]
and our task is to find the constants \(a\) and \(b\) by substituting the power series expansion (2) \Go{en-f-II-589}{p. 589} into (3).

By the formula (2) \Go{en-f-II-589}{p. 589} just cited, \(j(i\infty)=0\). Thus, when we put \(\omega=i\infty\) in (3), \emph{we first find} \(b=0\).

But it is far more important to calculate the constant \(a\), and to do that we first put the power series expansion we have just cited several times into the left-hand side of (3); we find
\[\sum_k j\left(\frac{A_k\omega+6B_k}{D_k}\right)=\sum_k\sum_{m'\equiv\pm 1}\frac{\chi(m')}{m'}e^{\frac{2m'\pi iB_k}{D_k}}r^{\frac{m'A_k}{6D_k}}.\tag{4}\]
Let us allow the summation index \(m\) in (2) \Go{en-f-II-589}{p. 589} to run not only through the numbers \(m=6h+1\) but also through \(m=6h-1\). This change in the original summation condition is only a matter of form, since, by (3) \Go{en-f-II-589}{p. 589}, \(\chi(m)\) is identically zero for all numbers \(6h-1\). In (4), by the way, we have used \(m'\) instead of \(m\) so that we can use the letter \(m\) in the very next step.

Now rearrange the right-hand side of (4) in ascending powers of \(r\), setting for this purpose
\[\frac{m'A_k}{D_k}=m.\tag{5}\]
By the right-hand side of the identity (3), \(m\) will take only \emph{integral} values once the series (4) has been fully rearranged. This is also easy to see from the right-hand side of (4) if we note that, for each fixed choice of \(m'\), \(A_k\), \(D_k\), the number \(B_k\) takes the values 0, 1, \(\ldots\), \(D_k-1\). Write \(\delta\) for the divisor \(A_k\) of \(n\); then \NFolio{II}{602}\[m'=\frac{mD_k}{A_k}=\frac{mn}{\delta^2},\quad \frac{m'B_k}{D_k}=\frac{mB_k}{\delta}.\tag{6}\]
The right-hand side of formula (4) now gives
\[\sum_m\sum_\delta\sum_B\frac{\delta^2}{mn}\chi\left(\frac{mn}{\delta^2}\right)e^{\frac{2m\pi i}{\delta}B}r^{\frac{m}{6}}.\tag{7}\]
Here \(m\) is to run through all positive numbers relatively prime to 6; for fixed \(m\), \(\delta\) must run through all divisors of \(n\) for which \(m'\) is integral; finally, for fixed \(m\), \(\delta\), we are to sum over \(B\) in the interval 0, 1, \(\ldots\), \(n\delta^{-1}-1\).

But this last sum, the one over \(B\), is easy to evaluate. Let \(\delta_0\) be the greatest divisor of \(\delta\) relatively prime to \(m\). Then, since \(m'\) is integral, \(n\delta^{-1}\) must be divisible by \(\delta_0\). We therefore have
\[\sum_B e^{\frac{2m\pi i}{\delta}B}=0\text{ or }=\frac{n}{\delta},\]
according as \(\delta_0>1\) or \(\delta_0=1\). From (7) we thus get
\[\sum_k j\left(\frac{A_k\omega+6B_k}{D_k}\right)=\sum_{m\equiv\pm 1}\left\{\frac{1}{m}r^{\frac{m}{6}}\sum_\delta\delta\chi\left(\frac{mn}{\delta^2}\right)\right\},\tag{8}\]
\emph{where, for fixed \(m\), the sum over \(\delta\) runs through all common divisors of the two numbers \(m\) and \(n\).}

Putting the series expansion on the right as well, we find that formula (3) gives the identity
\[\sum_m\left\{\frac{1}{m}r^{\frac{m}{6}}\sum_\delta\delta\chi\left(\frac{mn}{\delta^2}\right)\right\}=a\sum_m\frac{\chi(m)}{m}r^{\frac{m}{6}}.\tag{9}\]
Comparing the coefficients of like powers therefore gives
\[a\chi(m)=\sum_\delta\delta\chi\left(\frac{mn}{\delta^2}\right),\]
in which we now put \(m=1\) to determine \(a\). We find simply \(a=\chi(n)\) and, in passing, the remarkable \emph{number-theoretic result:}
\[\chi(m)\chi(n)=\sum_\delta\delta\chi\left(\frac{mn}{\delta^2}\right),\tag{10}\]
\emph{with the sum taken over all common divisors of the two positive numbers \(m\) and \(n\), both relatively prime to \(6\).}

If we now put the value \(a=\chi(n)\), which we \NFolio{II}{603}found in the preceding calculation, into (3), the equation we set up for level six, we get the following result: \emph{The integral relation characteristic of the modular correspondence of level six and order \(n\) with scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) is:}
\[\sum_k j(R_k(\omega))=\chi(n)j(\omega),\tag{11}\]
\emph{where the integer \(\chi(n)\) has the meaning given in \((3)\) p. \(589\).} We thus have here \emph{“ordinary” correspondences of valence \(-\chi(n)\).} This valence is always zero, in particular, when \(n=6h-1\); but there are also many cases \(n=6h+1\) with \(\chi(n)=0\). We shall not go into this any further here, but content ourselves with the following immediate consequence: \emph{If \(\chi(n)=0\), then clearly all \(72\) correspondences belonging to this \(n\) are correspondences with valence; but for orders \(n\) with \(\chi(n)\gtrless 0\), this holds for only a third, that is, for \(24\) of those \(72\) correspondences.} In the remaining \(2\cdot 24\) relations (11), a complex cube root of unity appears as an additional factor on the right. Given the equianharmonic cross-ratio of our surface \(F_{72}\) of genus \(p=1\), this agrees with the relevant general statements in the penultimate chapter.

\SecHead{\SecMark{2-6-4-s3}{§ 3. The integral relations for the modular correspondences of level seven}}{§ 3.}{The integral relations for the modular correspondences of level seven\Fn{On this, see the paper by Hurwitz mentioned in the introduction, in the 25\textsuperscript{th} volume of the Annalen.}.}
What we have just done for level six is typical of all those normal congruence groups \(\Gamma_\mu\) for which only a single arithmetic expansion function \(\chi(m)\) or \(\psi(m)\) occurs. Apart from level 6, this also holds for levels 7 and 9, but no longer for the principal congruence groups of levels 8 and 10. At level eight we have two expansion functions, one for each of the normal groups \(\Gamma_{48}\) and \(\Gamma_{96}\); so we shall find conditions like those for \(q=6\) again only if we treat \(\Gamma_{48}\) or \(\Gamma_{96}\) separately. At level ten, in fact, the only expansion function we have found so far is \(\chi(m)\) for \(\Gamma_{120}\), which is not the principal congruence group; the laws of formation of the other integrals at this level remained unknown in the preceding chapter.

\NFolio{II}{604}Of this whole range of cases that can be treated as in the preceding section, we shall examine here only \emph{\(\Gamma_{168}\) for \(q=7\) and \(\Gamma_{96}\) of level eight}; these are the only groups to which we shall return in detail in our later discussion.

Beginning with \(q=7\), we choose \(n\) relatively prime to 7 and take the extended transformation of order \(n\) with scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\); as usual we then set
\[R_k(\omega)=V_k\left(\frac{A_k\omega+7B_k}{D_k}\right),\quad V_k\equiv\begin{pmatrix} D_k, & 0 \\ 0, & D_k^{-1} \end{pmatrix}\Mod{7}.\tag{1}\]
For the three integrals of level seven we use the particular choice made in (1) and (2) \Go{en-f-II-583}{p. 583}, and we are then to calculate explicitly the \(\pi_{\alpha\gamma}\) in the relations
\[\sum_k j(R_k(\omega) | \alpha)=\pi_\alpha+\sum_\gamma\pi_{\alpha\gamma}j(\omega | \gamma).\tag{2}\]

To do this, let us first simplify matters. Substitute the expressions (1) for \(R_k\) in (2) and use the way the \(j\) behave under \(V_k\); we then have
\[\sum_k j\left(\frac{A_k\omega+7B_k}{D_k} | D_k^2\alpha\right)=\pi_\alpha+\sum_\gamma\pi_{\alpha\gamma}j(\omega | \gamma).\tag{3}\]
Now apply the substitution \(S\). Introducing integers \(e_k\) to be fixed in a moment, we find that the left-hand side of the last equation becomes
\[\sum_k\varepsilon^{e_kD_k^2\alpha}j\left(\frac{A_k\omega+7B_k+(A_k-e_kD_k)}{D_k} | D_k^2\alpha\right).\]
To return to the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\), we must choose \(e_k\) in each term of this sum so that \(A_k-e_kD_k\) is divisible by 7; this gives
\[e_kD_k\equiv A_k,\quad e_kD_k^2\equiv n\Mod{7},\]
so that the left-hand side of (3) acquires the factor \(\varepsilon^{n\alpha}\) under \(S\).

But the right-hand side of (3) must behave in the same way under \(S\), that is, it too must acquire the factor \(\varepsilon^{n\alpha}\). Thus, for a quadratic \emph{non-residue} \(n\) modulo 7, all coefficients \(\pi_{\alpha\gamma}\) in (3) must, first of all, be identically zero. Let us \NFolio{II}{605}record, then, as our first result: \emph{If the order \(n\) is a quadratic non-residue modulo \(7\), the three integral relations of our correspondence are:}
\[\sum_{k=0}^{\Phi(n)-1}j(R_k(\omega) | \alpha)=\pi_\alpha\tag{4}\]
(where we may leave the \(\pi_\alpha\) undetermined). \emph{Here, then, we are dealing with an ordinary correspondence of valence zero, and in that case,} as we can easily infer from the earlier theorems, \emph{all \(168\) correspondences of this order invariably have the same character.}

If, on the other hand, \(n\) is a quadratic \emph{residue} modulo 7, then of the three coefficients \(\pi_{\alpha, 1}\), \(\pi_{\alpha, 2}\), \(\pi_{\alpha, 4}\) on the right-hand side of (3), the one with second index \(\gamma\equiv n\alpha\Mod{7}\) may be nonzero; the other two, however, are sure to vanish. Leaving the additive constant entirely aside for the moment, we therefore set up the relation
\[\sum_k j\left(\frac{A_k\omega+7B_k}{D_k} | D_k^2\alpha\right)=c_\alpha j(\omega | n\alpha).\tag{5}\]

We must now examine this equation (5) more closely, and we do so as before by substituting the series expansions (4) \Go{en-f-II-583}{p. 583} for our integrals. The calculation we come to is exactly analogous to that of the preceding section.

First the left-hand side of (5) gives the expression
\[\sum_k\sum_{m'\equiv D_k^2\alpha}\frac{\psi(m')}{m'}e^{\frac{2m'\pi iB_k}{D_k}}r^{\frac{m'A_k}{7D_k}}.\tag{6}\]
Here again we write
\[\frac{m'A_k}{D_k}=m,\quad A_k=\delta,\]
so that conversely we have
\[m'=\frac{mD_k}{A_k}=\frac{mn}{\delta^2},\quad \frac{m'B_k}{D_k}=\frac{mB_k}{\delta}.\]
Substituting into (6) puts the expression in the form
\[\sum_m\sum_\delta\sum_B\frac{\delta^2}{mn}\psi\left(\frac{mn}{\delta^2}\right)e^{\frac{2m\pi iB}{\delta}}r^{\frac{m}{7}},\]
with exactly the same summation conditions, word for word, as in formula (7) \Go{en-2-6-4-s2}{§ 2}. Once again the sum over \(B\) is \NFolio{II}{606}easy to evaluate, and we arrive at the following explicit form of (5):
\[\sum_{m\equiv n\alpha}\left\{\frac{1}{m}r^{\frac{m}{7}}\sum_\delta\delta\psi\left(\frac{mn}{\delta^2}\right)\right\}=c_\alpha\sum_{m\equiv n\alpha}\frac{\psi(m)}{m}r^{\frac{m}{7}}.\tag{7}\]
Just as in the preceding section, comparing coefficients gives us the law for the one arithmetic function \(\psi_1\) of level seven:
\[\psi(m)\psi(n)=\sum_\delta\delta\psi\left(\frac{mn}{\delta^2}\right),\tag{8}\]
with the sum taken over all common divisors \(\delta\) of \(m\) and \(n\). In particular, for relatively prime \(m\), \(n\), we thus find the rule
\[\psi(m)\psi(n)=\psi(mn).\]

Above all, however, the calculation we have just finished gives \(\psi(n)\) for the constant denoted by \(c_\alpha\) in (5). We thus have the result: \emph{If the degree \(n\) of the transformation is a quadratic residue modulo \(7\), the integral relations for the chosen scheme are:}
\[\sum_{k=0}^{\Phi(n)-1}j(R_k(\omega) | \alpha)=\pi_\alpha+\psi(n)\cdot j(\omega | n\alpha).\tag{9}\]

At a later point we shall have to examine for which residues \(n\) the number \(\psi(n)\) is identically zero. Let us emphasize right away \emph{that in these cases where \(\psi(n)\) vanishes all \(168\) correspondences are ordinary, and of valence zero.} If \(\psi(n)\) is not zero, we choose a substitution satisfying the condition
\[V(\omega)\equiv\frac{n^{-\frac{1}{2}}\omega}{n^{\frac{1}{2}}}, \Mod{7}\]
and apply it to the three relations (9). On the left this takes us from the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) to
\[R'=RV\equiv\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\Mod{7},\tag{10}\]
and the action of \(V\) on \(j(\omega | n\alpha)\) then gives, for this particular scheme, the system of integral relations
\[\sum_k j(R_k'(\omega) | \alpha)=\pi_\alpha+\psi(n)\cdot j(\omega | \alpha).\tag{11}\]
\emph{Thus, if \(\psi(n)\gtrless 0\), only scheme \((10)\) gives an ordinary correspondence, and it has valence \(-\psi(n)\); all \(167\) other correspondences \NFolio{II}{607}are now singular, in agreement with what we already saw on} \Go{en-f-II-556}{p. 556} \emph{about the singular nature of our surface \(F_{168}\).} To see this, we need only note that the only substitutions that leave all three integrals \(j(\omega | \alpha)\) unchanged up to additive constants are those congruent to 1 modulo 7.

\SecHead{\SecMark{2-6-4-s4}{§ 4. Statement of the integral relations for the correspondences of Γ₉₆ of level eight}}{§ 4.}{Statement of the integral relations for the correspondences of \(\Gamma_{96}\) of level eight.}
Among the normal congruence groups of level \emph{eight} we shall consider, as we said, only the group \(\Gamma_{96}\), which contains all modular substitutions congruent modulo 8 to either \(\begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}\) or \(\begin{pmatrix} 3, & 0 \\ 0, & 3 \end{pmatrix}\). This group has genus \(p=3\), and its normal curve for the \(\varphi\) is the curve of order four given by (2) \Go{en-f-II-29}{p. 29}. Since we shall later consider modular correspondences on this \(C_4\), we will collect here the integral relations that belong to the correspondences of \(\Gamma_{96}\). We may be allowed to omit the proofs of these relations for brevity; in fact, they go through in exactly the same way as they did just now for \(q=7\).

The three integrals \(j_1\), \(j_2\), \(j_3\) of \(\Gamma_{96}\) were given on \Go{en-f-II-591}{p. 591}, and their single expansion function \(\chi(n)\) was defined there in (13) in connection with the binary quadratic form \((1, 0, 4)\). Here the degree \(n\) of the transformation has only one condition to satisfy: it must be an \emph{odd} number. By the relevant general rules, the simplest form of the system of representatives for the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) is given by
\[R(\omega)=\frac{A\omega+8B}{D},\tag{1}\]
where the numbers \(A\), \(B\), \(D\) must once again satisfy the familiar conditions
\[AD=n,\quad 0\leqq B<D.\tag{2}\]
Of course we are still using the extended transformation of order \(n\). Much as in the case \(q=6\), by the way, we take the expansion function \(\chi(n)\) here to be defined for \emph{all} odd positive numbers \(n\). For numbers \(n=4h-1\), \(\chi(n)\) is then always identically zero, since numbers of this form cannot be represented by the integral binary form \((1, 0, 4)\).

\emph{Using the system of representatives \((1)\), the integral relations for order \(n\) now read simply:} \NFolio{II}{608}\[\left\{\begin{aligned} \sum j_1\left(\frac{A\omega+8B}{D}\right)&=(-1)^{\frac{n-1}{4}}\chi(n)\cdot j_1(\omega),\\ \sum j_2\left(\frac{A\omega+8B}{D}\right)&=(-1)^{\frac{n-1}{4}}\chi(n)\cdot j_2(\omega),\\ \sum j_3\left(\frac{A\omega+8B}{D}\right)&=\chi(n)\cdot j_3(\omega). \end{aligned}\right.\tag{3}\]
With the relations in this form, no additive constants appear, since at \(\omega=i\infty\) both sides of the equations always vanish together. We can now see from (3) without difficulty when the correspondences are ordinary and when they are singular, once we take into account the behavior of \(j_1\), \(j_2\), \(j_3\) under the 96 inequivalent substitutions. For now, let us note in particular \emph{that for \(n=4h+3\) the correspondences are always ordinary, of valence zero.}

\SecHead{\SecMark{2-6-4-s5}{§ 5. Representation by the prime form and number of coincidences of modular correspondences in the case of a single expansion function, illustrated for q=7}}{§ 5.}{Representation by the prime form and number of coincidences of modular correspondences in the case of a single expansion function, illustrated for \(q=7\).}
We shall not give in full here the representation by the prime form of the modular correspondences of levels six, seven, and eight. The considerations are much the same in all three cases, so let it suffice to discuss the case \(q=7\).

Assume first that the order \(n\) of the transformation is a \emph{quadratic residue modulo} 7, and choose for the extended transformation a system of representatives satisfying the condition
\[R_0\equiv R_1\equiv\cdots\equiv R_{\Phi-1}\equiv\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\Mod{7}.\tag{1}\]
The integral relations for this system, as we found in the section before last, are
\[\sum_k j(R_k(\omega) | \alpha)=\pi_\alpha+\psi_1(n)\cdot j(\omega | \alpha),\tag{2}\]
where \(\psi_1\) is the one expansion function that occurs for \(q=7\). We can give the \emph{representation by the prime form} of this modular correspondence directly, following the general prescription on \Go{en-f-II-535}{p. 535} ff.\Fn{Note, perhaps, that formulas (2) still apply directly to the normal integrals, provided we take the \(\pi_\alpha\) to be modified accordingly. This follows simply from the fact that the coefficient of the integral \(j(\omega | \alpha)\) on the right-hand side of (2) is independent of \(\alpha\).}. \NFolio{II}{609}If \(\omega\) and \(\omega'\) are two variable points of the polygon \(F_{168}\), while \(\omega_0\) and \(\omega_0'\) denote two particular positions of these points, form the quotient of prime forms:
\[F(\omega, \omega'\,|\,\omega_0, \omega_0')=\left[\frac{P(\omega', \omega)P(\omega_0', \omega_0)}{P(\omega_0', \omega)P(\omega', \omega_0)}\right]^{-\psi_1(n)}\prod_k\frac{P(\omega', R_k(\omega))P(\omega_0', R_k(\omega_0))}{P(\omega_0', R_k(\omega))P(\omega', R_k(\omega_0))}.\tag{3}\]
\emph{Then, by the general discussion cited above} (\Go{en-f-II-536}{p. 536}), \emph{\(F(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\) is an algebraic modular function of level seven in each of the four points \(\omega\), \(\omega'\), \(\omega_0\), \(\omega_0'\), and in particular the equation}
\[F(\omega, \omega'\,|\,\omega_0, \omega_0')=0\tag{4}\]
\emph{represents our correspondence in the way described in detail earlier.}

The earlier theorems make it easy to deal with the remaining 167 correspondences for this order as well, starting from formulas (3), (4). Let \(V_i\) run through a system of modular substitutions incongruent modulo 7; for each \(V_i\) we then write
\[F(V_i(\omega), \omega' | V_i(\omega_0), \omega_0')=F_i(\omega, \omega'\,|\,\omega_0, \omega_0'),\]
\emph{to represent the associated correspondence by setting \(F_i(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\) equal to zero.} More explicitly, on putting
\[R_kV_i=R_k^{(i)}\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\Mod{7},\tag{5}\]
we have the representation of the modular function \(F_i\) by the prime form:
\[\left\{\begin{gathered} F_i(\omega, \omega'\,|\,\omega_0, \omega_0')=\\ =\left[\frac{P(\omega', V_i(\omega))P(\omega_0', V_i(\omega_0))}{P(\omega_0', V_i(\omega))P(\omega', V_i(\omega_0))}\right]^{-\psi_1(n)}\prod_k\frac{P(\omega', R_k^{(i)}(\omega))P(\omega_0', R_k^{(i)}(\omega_0))}{P(\omega_0', R_k^{(i)}(\omega))P(\omega', R_k^{(i)}(\omega_0))}. \end{gathered}\right.\tag{6}\]
Notice how the representation of the correspondences of level seven we have given here fits into the general approach of \Go{en-f-II-550}{p. 550} ff. For each of the 168 schemes (5) we have chosen a particular correspondence for the “minimal basis” in the sense of \Go{en-f-II-549}{p. 549}, and only one, in keeping with the fact that for \(q=7\) we have only \emph{one} arithmetic function \(\psi_1\). \emph{The correspondence chosen is simply the correspondence of order one belonging to scheme \((5)\): \(\omega'=V_i(\omega)\), that is, the transformation of the surface \(F_{168}\) into itself belonging to \(V_i\).}

The case of a quadratic \emph{non-residue} \(n\) falls directly under the general formula (6), since in this case \NFolio{II}{610}\(\psi_1(n)=0\) always holds. The function \(F_i(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\) now simply has the form
\[F_i(\omega, \omega'\,|\,\omega_0, \omega_0')=\prod_k\frac{P(\omega', R_k^{(i)}(\omega))P(\omega_0', R_k^{(i)}(\omega_0))}{P(\omega_0', R_k^{(i)}(\omega))P(\omega', R_k^{(i)}(\omega_0))}.\tag{7}\]

The \emph{number of coincidences} for modular correspondences of level 7 is given in all cases of “ordinary” correspondences simply by the Cayley–Brill formula (9) \Go{en-f-II-539}{p. 539}. This formula can thus be applied directly to all non-residues \(n\), and for residues \(n\) it always applies to scheme (1). We can say that the valence in all these cases is \(-\psi_1(n)\), since, of course, the function \(\psi_1\) vanishes for non-residues \(n\). Since \(\Gamma_{168}\) has genus \(p=3\), the formula \(\alpha+\beta+2pw\) for the number of coincidences \(\nu\) here takes the form
\[\nu=2\Phi(n)-6\psi_1(n).\tag{8}\]
This formula, however, needs a supplement in the special case where the order \(n\) is a perfect square. Here, just as earlier in the theory of modular equations, we shall leave out of the extended transformation the representative of the transformation of order \emph{one}. \emph{We shall continue to do this in what follows, so in this exceptional case we have a \((\Phi-1)\)-to-\((\Phi-1)\) correspondence of valence \(-\psi_1(n)+1\);} indeed, a single term \(j(\omega | \alpha)\) now drops out of each side of each relation (2). The Cayley–Brill formula therefore now gives
\[\nu=2\Phi(n)-2-6[\psi_1(n)-1]=2\Phi(n)-6\psi_1(n)+4.\tag{9}\]
To combine the two formulas (8) and (9) into one, let \(\varepsilon_n\), as before, be 1 if \(n\) is a perfect square, and zero otherwise. We find, then: \emph{The number of coincidences \(\nu\) for a non-residue \(n\), and for a residue with scheme \((1)\), is given by:}
\[\nu=2\Phi(n)-6\psi_1(n)+4\varepsilon_n.\tag{10}\]

Now the 167 correspondences (6) for a residue \(n\) still remain. Here we can simply bring the two points \(\omega\), \(\omega'\) into coincidence in the corresponding function \(F_i(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\), so that, holding \(\omega_0\), \(\omega_0'\) fixed, we get in \(F_i(\omega,\penalty300  \omega\,|\,\omega_0,\penalty300  \omega_0')\) an algebraic modular function of \(\omega\). By counting its zeros and points of discontinuity, we then find the number \(\nu\) we are after, by the familiar argument (\Go{en-f-II-539}{p. 539}). The only change you will notice from \NFolio{II}{611}the discussion just cited is that the number of zeros of \(P(\omega, V_i(\omega))\) on the polygon \(F_{168}\) cannot be given offhand. If we call this as yet unknown number \(k\), \emph{then for a residue \(n\) and a scheme \((5)\) different from \((1)\), the number of coincidences is:}
\[\nu=2\Phi(n)-2\psi_1(n)+k\psi_1(n).\tag{11}\]

Notice, finally, that the number \(k\), as the number of zeros of \(P(\omega, V_i(\omega))\), is nothing but the number of coincidences of the correspondence \(\omega'=V_i(\omega)\), or (to use our earlier term) nothing but the \emph{number of fixed points of the transformation \(V_i\) of \(F_{168}\) into itself.} The familiar theorems from vol. I therefore give at once: \emph{We have:}
\[k=4, 2, 3, 0,\tag{12}\]
\emph{according as the sum of \(\alpha\) and \(\delta\) in the substitution \(V_i\) satisfies the corresponding condition:}
\[\alpha+\delta\equiv 0, \pm 1, \pm 2, \pm 3, \Mod{7}.\]

This completes the determination of the number \(\nu\) for \(q=7\), and this is where we shall take up the discussion again in the next chapter.

\SecHead{\SecMark{2-6-4-s6}{§ 6. Setting up the integral relations for j(ω| α), j(ω| β) in the modular correspondences of an arbitrary prime level q}}{§ 6.}{Setting up the integral relations for \(j(\omega | \alpha)\), \(j(\omega | \beta)\) in the modular correspondences of an arbitrary prime level \(q\)\Fn{Cf. here Hurwitz’s note in the Leipziger Berichte of May 4, 1885, to which we have already referred more than once.}.}
The elementary character of the preceding discussion came from the fact that in each case dealt with so far only \emph{one} number-theoretic expansion function came into play. Once the number of these functions is \(>1\), as it already is for \(q=11\), where we have five of them, we must proceed indirectly in setting up the integral relations. We shall sketch this procedure at once in the general case \(q\), for which we made preparations in the preceding chapter. It is enough for this purpose to consider only the integrals \(j(\omega | \alpha)\) and \(j(\omega | \beta)\). Indeed, in the later applications (\Go{en-2-6-4-s9}{§ 9}) we shall deal at the same time, by an indirect argument, with the integrals \(j(\omega | 0)\) of the division polygon, drawing on the relevant discussion in the preceding chapter (\Go{en-f-II-566}{p. 566} ff.).

To make the discussion easier to follow, let us say in advance that in the \NFolio{II}{612}formulas that follow we shall use \(e\), \(f\), \(g\), \(h\) as summation indices, with the ranges:
\[e, f=1, 2, \cdots, \lambda;\quad g, h=1, 2, \cdots, \mu.\]
We have kept the numbers \(\lambda\), \(\mu\) in the sense of the preceding chapter, where for each quadratic residue \(\alpha\) we chose a total of \(\lambda\) integrals \(j_e(\omega | \alpha)\), and for each non-residue \(\beta\) a total of \(\mu\) integrals \(j_g(\omega | \beta)\).

Given the order \(n\) of the extended transformation, let us keep, as before, to the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) and form a corresponding system of representatives \(R_0\), \(R_1\), \(\ldots\). Our task is \emph{to express the sums of integrals}
\[\sum_{k=0}^{\Phi-1}j_e(R_k(\omega) | \alpha),\quad \sum_{k=0}^{\Phi-1}j_g(R_k(\omega) | \beta)\tag{1}\]
\emph{as linear combinations of the original \(p\) integrals of level \(q\).} For short we have written \(\Phi\) instead of \(\Phi(n)\), and we are to form a sum (1) for each combination \(e\), \(\alpha\) under consideration and for each combination \(g\), \(\beta\).

To find the integral relations in question, first apply the substitution \(S\) to \(\omega\) in (1), taking into account the evident congruence
\[S^{-n}\cdot\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\cdot S\equiv\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\Mod{q}.\]
It follows easily that the first sum (1) acquires the factor \(\varepsilon^{n\alpha}\) under \(S\), and the second acquires the factor \(\varepsilon^{n\beta}\). The first sum can therefore be expressed linearly in the \(\lambda\) or \(\mu\) integrals that acquire just this factor \(\varepsilon^{n\alpha}\) under \(S\), and the second sum (1) likewise in the \(\mu\) or \(\lambda\) integrals with the factor \(\varepsilon^{n\beta}\). As you see, this is where the distinction arises between the cases where \(n\) is a quadratic residue or a non-residue modulo \(q\). Let us, in fact, separate them explicitly now; here are the equations we have to examine:

\emph{I. If \(n\) is a quadratic residue modulo \(q\):}
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi-1}j_e(R_k(\omega) | \alpha)&=\sum_{f=1}^{\lambda}a_{ef}(n)j_f(\omega | n\alpha),\\ \sum_{k=0}^{\Phi-1}j_g(R_k(\omega) | \beta)&=\sum_{h=1}^{\mu}b_{gh}(n)j_h(\omega | n\beta). \end{aligned}\right.\tag{2}\]

\NFolio{II}{613}\emph{II. If \(n\) is a quadratic non-residue modulo \(q\):}
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi-1}j_e(R_k(\omega) | \alpha)&=\sum_{h=1}^{\mu}c_{eh}(n)j_h(\omega | n\alpha),\\ \sum_{k=0}^{\Phi-1}j_g(R_k(\omega) | \beta)&=\sum_{f=1}^{\lambda}d_{gf}(n)j_f(\omega | n\beta). \end{aligned}\right.\tag{3}\]

A few explanations are in order here. First, strictly speaking, we should include additive constants everywhere on the right in these equations. As before, though, they are immaterial, and we always leave them out to keep the formulas simple. Next, the coefficients \(a\), \(b\), \(c\), \(d\) on the right-hand sides of (2) and (3) will of course take different values as \(n\) varies. This is why we have written them in (2) and (3) as functions of the order \(n\), with the understanding, of course, that the functions \(a(n)\) and \(b(n)\) come into play only for residues, and the functions \(c(n)\) and \(d(n)\) only for non-residues \(n\). But we must emphasize \emph{that in each of our formulas \((2)\), \((3)\) the numerical values of \(a\), \(b\), \(c\), or \(d\), as the case may be, are independent of the particular residue \(\alpha\) or the particular non-residue \(\beta\).} This is easy to see if we apply the substitution \(U\) already introduced on \Go{en-f-II-565}{p. 565} to the \(\omega\) of any one of formulas (2), (3), and take into account the easily verified congruence
\[U^{-1}\cdot\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\cdot U\equiv\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}, \Mod{q}.\]
So, keeping to the scheme chosen at the outset, for each residue \(n\) we have a total of \(\lambda^2\) coefficients \(a_{ef}\) and \(\mu^2\) coefficients \(b_{gh}\), while for a non-residue \(n\) we have \(\lambda\mu\) coefficients \(c_{eh}\) in all, and just as many \(d_{gf}\).

To look more closely at these coefficients, now write out explicitly
\[R_k(\omega)=V_k\left(\frac{A_k\omega+qB_k}{D_k}\right),\quad V_k\equiv\begin{pmatrix} D_k, & 0 \\ 0, & D_k^{-1} \end{pmatrix}\]
and substitute the power series expansions for our integrals given in the preceding chapter on \Go{en-f-II-579}{p. 579}. Rearranging each left-hand side in ascending powers leads to a calculation we have carried out several times in the preceding sections. For example, on the left of the first line of (2), in the expansion arranged in ascending powers of \(r\), the coefficient of the power \(r^{\frac{m}{q}}\) takes the typical form: \NFolio{II}{614}\[\frac{1}{m}\sum_\delta\delta\psi_e\left(\frac{mn}{\delta^2}\right),\]
where the sum runs over the common divisors \(\delta\) of \(m\) and \(n\). Comparing coefficients of like powers on the right and left then gives the following results in our four cases (2), (3):
\[\left\{\begin{aligned} \sum_\delta\delta\psi_e\left(\frac{mn}{\delta^2}\right)&=\sum_{f=1}^{\lambda}a_{ef}(n)\psi_f(m),\quad \left(\frac{n}{q}\right)=+1, \left(\frac{m}{q}\right)=+1,\\ \sum_\delta\delta\chi_g\left(\frac{mn}{\delta^2}\right)&=\sum_{h=1}^{\mu}b_{gh}(n)\chi_h(m),\quad \left(\frac{n}{q}\right)=+1, \left(\frac{m}{q}\right)=-1,\\ \sum_\delta\delta\psi_e\left(\frac{mn}{\delta^2}\right)&=\sum_{h=1}^{\mu}c_{eh}(n)\chi_h(m),\quad \left(\frac{n}{q}\right)=-1, \left(\frac{m}{q}\right)=-1,\\ \sum_\delta\delta\chi_g\left(\frac{mn}{\delta^2}\right)&=\sum_{f=1}^{\lambda}d_{gf}(n)\psi_f(m),\quad \left(\frac{n}{q}\right)=-1, \left(\frac{m}{q}\right)=+1, \end{aligned}\right.\tag{4}\]
with the Legendre symbols that characterize each of these cases supplied on the right. These formulas are now to serve as our starting point for finding \(a\), \(b\), \(c\), \(d\).

First of all, by the linear independence of the integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\), we easily infer from (2) and (3) \emph{that the \(a_{ef}(n)\) and so on are single-valued arithmetic functions of \(n\).} To say more about these functions, we now use the fact that the left-hand sides of equations (4) all depend symmetrically on \(m\) and \(n\). For example, in the first formula (4), where \(m\) and \(n\) are both quadratic residues modulo \(q\), the sum on the right will not change its value when \(m\) and \(n\) are interchanged. The same holds for the third formula (4), where \(m\) and \(n\) again have the same quadratic character modulo \(q\). So we have the results:
\[\left\{\begin{aligned} \sum_{f=1}^{\lambda}a_{ef}(n)\psi_f(m)&=\sum_{f=1}^{\lambda}a_{ef}(m)\psi_f(n),\text{ for }\left(\frac{n}{q}\right)=+1, \left(\frac{m}{q}\right)=+1,\\ \sum_{h=1}^{\mu}c_{eh}(n)\chi_h(m)&=\sum_{h=1}^{\mu}c_{eh}(m)\chi_h(n),\text{ for }\left(\frac{n}{q}\right)=-1, \left(\frac{m}{q}\right)=-1. \end{aligned}\right.\tag{5}\]
If, on the other hand, \(m\) and \(n\) differ in their quadratic characters modulo \(q\), the second and fourth relations (4), combined with one another, give similarly: \NFolio{II}{615}\[\sum_{h=1}^{\mu}b_{gh}(n)\chi_h(m)=\sum_{f=1}^{\lambda}d_{gf}(m)\psi_f(n),\text{ for }\left(\frac{n}{q}\right)=1, \left(\frac{m}{q}\right)=-1.\tag{6}\]

Now form the first relation (5) for a single given residue \(n\) with \(e\) held fixed, putting in turn \(\lambda\) particular residues \(m_1\), \(m_2\), \(\ldots\), \(m_\lambda\) in place of \(m\). By \Go{en-f-II-580}{p. 580}, we can choose them so that the determinant \(|\psi_f(m_{f'})|\) of order \(\lambda\) is nonzero. We can treat the \(\lambda\) equations we find in this way for each residue \(n\), with \(e\) fixed, as equations for the \(\lambda\) unknowns \(a_{e1}(n)\), \(\ldots\), \(a_{e\lambda}(n)\). Our system has a nonzero determinant, and its right-hand sides are clearly homogeneous linear combinations of the \(\lambda\) functions \(\psi_1(n)\), \(\ldots\), \(\psi_\lambda(n)\) of \(n\), with coefficients independent of \(n\) and fixed by the choice of \(m_1\), \(m_2\), \(\ldots\), \(m_\lambda\). Solving the system gives us the very important result: \emph{\(a_{ef}(n)\) is a homogeneous linear function of the \(\lambda\) values \(\psi_1(n)\), \(\ldots\), \(\psi_\lambda(n)\):}
\[a_{ef}(n)=\alpha_{ef}^{(1)}\psi_1(n)+\alpha_{ef}^{(2)}\psi_2(n)+\cdots+\alpha_{ef}^{(\lambda)}\psi_\lambda(n),\tag{7}\]
\emph{with coefficients \(\alpha_{ef}\) independent of \(n\).}

It might seem that the \(\lambda\) coefficients \(\alpha_{ef}\) could still depend on the \(\lambda\) particular residues \(m_f\) we chose. \emph{But the \(\alpha_{ef}^{(1)}\), \(\ldots\), \(\alpha_{ef}^{(\lambda)}\) are \(\lambda\) quantities uniquely determined at level \(q\) for a fixed pair \((ef)\).} For if we could express the function \(a_{ef}(n)\) for all positive residues \(n\) in the form (7) by a second system of numbers \(\overline{\alpha}_{ef}^{(1)}\), \(\ldots\), \(\overline{\alpha}_{ef}^{(\lambda)}\), there would clearly be a system of numbers \(\alpha_1\), \(\ldots\), \(\alpha_\lambda\), not all zero, that satisfies the equation
\[\alpha_1\psi_1(n)+\alpha_2\psi_2(n)+\cdots+\alpha_\lambda\psi_\lambda(n)=0\]
for every residue \(n\). But then the \(\lambda\) integrals \(j_1(\omega | \alpha)\), \(\ldots\), \(j_\lambda(\omega | \alpha)\) would plainly be linearly dependent.

We now use the other relations (5), (6) in exactly the same way. \emph{Putting everything together gives the representations:}
\[\left\{\begin{aligned} a_{ef}(n)&=\alpha_{ef}^{(1)}\psi_1(n)+\alpha_{ef}^{(2)}\psi_2(n)+\cdots+\alpha_{ef}^{(\lambda)}\psi_\lambda(n),\\ b_{gh}(n)&=\beta_{gh}^{(1)}\psi_1(n)+\beta_{gh}^{(2)}\psi_2(n)+\cdots+\beta_{gh}^{(\lambda)}\psi_\lambda(n), \end{aligned}\right.\tag{8}\]
\emph{and, correspondingly, for \(c\), \(d\):}
\[\left\{\begin{aligned} c_{eh}(n)&=\gamma_{eh}^{(1)}\chi_1(n)+\gamma_{eh}^{(2)}\chi_2(n)+\cdots+\gamma_{eh}^{(\mu)}\chi_\mu(n),\\ d_{gf}(n)&=\delta_{gf}^{(1)}\chi_1(n)+\delta_{gf}^{(2)}\chi_2(n)+\cdots+\delta_{gf}^{(\mu)}\chi_\mu(n). \end{aligned}\right.\tag{9}\]
\NFolio{II}{616}Of course formulas (8) apply to residues \(n\) and formulas (9) to non-residues. \emph{In every case, though, the systems of coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are independent of \(n\) and uniquely determined.} We shall see in the next section how to find them, taking \(q=11\) as our example.

\SecHead{\SecMark{2-6-4-s7}{§ 7. Explicit calculation of the integral relations for q=11}}{§ 7.}{Explicit calculation of the integral relations for \(q=11\).}
In the previous chapter we found a total of \emph{five} expansion functions for the principal congruence group of level eleven, three for the residues \(n\), namely \(\psi_1(n)\), \(\psi_2(n)\), \(\psi_3(n)\), and two, \(\chi_1(n)\), \(\chi_2(n)\), for the non-residues. We gave the full arithmetic definition of these functions in the previous chapter. Let us use the rules given there to draw up a table of the corresponding values of the \(\psi\), \(\chi\) for small arguments \(n\), for the calculations that follow:
\[\begin{array}{r|rrr||r|rr} n & \psi_1 & \psi_2 & \psi_3 & n & \chi_1 & \chi_2 \\ \hline\hline 1 & -1 & 1 & 0 & 2 & 0 & -1 \\ 3 & 1 & 1 & -1 & 6 & 1 & 0 \\ 4 & 2 & 0 & 1 & 7 & -1 & 0 \\ 5 & 3 & 1 & 0 & 8 & -1 & 1 \\ 9 & 2 & 0 & -1 & 10 & 0 & -1 \\ 12 & -2 & -2 & 0 & 13 & 1 & 1 \\ 14 & 0 & 0 & 2 & 17 & -2 & 1 \\ 15 & -3 & 1 & -1 & 18 & 1 & 1 \\ 16 & -4 & -2 & -1 & 19 & 2 & -2 \\ 20 & -6 & 0 & 1 & 21 & -1 & 2 \\ 23 & 9 & 1 & -1 & 24 & -2 & 2 \\ 25 & -4 & -4 & 0 & 28 & 0 & -2 \\ 26 & 0 & -2 & -3 & 29 & 3 & -3 \\ 27 & -5 & -1 & 3 & 30 & 1 & 0 \\ 31 & 5 & 1 & 3 & 32 & 3 & 1 \\ 34 & 0 & -2 & 3 & 35 & -1 & 0 \\ 36 & -4 & -2 & -1 & 39 & 0 & -2 \\ 37 & -7 & -1 & 2 & 40 & -1 & 1 \\ 38 & 0 & 4 & -2 & 41 & -3 & -1 \\ 42 & 0 & -4 & 0 & 43 & -1 & -2\end{array}\]

Our task now is to calculate explicitly the relations (8), (9) \Go{en-2-6-4-s6}{§ 6} for \(q=11\). To this end we begin by specializing \NFolio{II}{617}the first relation (4) \Go{en-2-6-4-s6}{§ 6} to \(q=11\); this gives:
\[a_{e1}(n)\psi_1(m)+a_{e2}(n)\psi_2(m)+a_{e3}(n)\psi_3(m)=\sum_\delta\delta\psi_e\left(\frac{mn}{\delta^2}\right).\tag{1}\]
Substitute the three quadratic residues \(m=1, 3, 5\) in turn and use the table above to find the system of equations:
\[\begin{aligned} -a_{e1}(n)+a_{e2}(n)&=\psi_e(n),\\ a_{e1}(n)+a_{e2}(n)-a_{e3}(n)&=\sum\delta\psi_e\left(\frac{3n}{\delta^2}\right),\\ 3a_{e1}(n)+a_{e2}(n)&=\sum\delta\psi_e\left(\frac{5n}{\delta^2}\right). \end{aligned}\]
Solving this system gives expressions for the \(a_{ef}(n)\) in terms of the \(\psi\), though of course not yet the representations (8) \Go{en-2-6-4-s6}{§ 6} that we are really after. Even so, let us use the formulas we have just found for the \(a_{ef}(n)\) to calculate the values of the nine functions \(a_{ef}(n)\) at the first three numbers in question, \(n=1, 3, 4\); we find:
\[\begin{aligned} \text{for }n=1&\left\{\begin{array}{lll} a_{11}=1, & a_{12}=0, & a_{13}=0, \\ a_{21}=0, & a_{22}=1, & a_{23}=0, \\ a_{31}=0, & a_{32}=0, & a_{33}=1, \end{array}\right.\\ \text{for }n=3&\left\{\begin{array}{lll} a_{11}=-1, & a_{12}=0, & a_{13}=0, \\ a_{21}=0, & a_{22}=1, & a_{23}=-2, \\ a_{31}=0, & a_{32}=-1, & a_{33}=0, \end{array}\right.\\ \text{for }n=4&\left\{\begin{array}{lll} a_{11}=-2, & a_{12}=0, & a_{13}=0, \\ a_{21}=0, & a_{22}=0, & a_{23}=2, \\ a_{31}=0, & a_{32}=1, & a_{33}=1. \end{array}\right. \end{aligned}\]

Now use the first formula (5) \Go{en-2-6-4-s6}{§ 6} as well, taking perhaps \(e=1\) to begin with and substituting the values 1, 3, 4 in turn for \(m\). If we use the numerical values of the \(a_{ef}\) just found, along with the values of the \(\psi_e\), we get the three equations:
\[\left\{\begin{array}{rrrl} -a_{11}(n) & +a_{12}(n) & & =+\psi_1(n), \\ +a_{11}(n) & +a_{12}(n) & -a_{13}(n) & =-\psi_1(n), \\ 2a_{11}(n) & & +a_{13}(n) & =-2\psi_1(n). \end{array}\right.\tag{2}\]
Solving them gives the desired expressions for the three functions \(a_{1f}(n)\). The other six \(a_{ef}(n)\) follow in \NFolio{II}{618}the same way, \emph{and so we find the following homogeneous linear expressions for the nine arithmetic functions \(a_{ef}(n)\) in terms of the three \(\psi_e(n)\):}
\[\left\{\begin{array}{lll} a_{11}(n)=-\psi_1(n), & a_{12}(n)=0, & a_{13}(n)=0, \\ a_{21}(n)=0, & a_{22}(n)=\psi_2(n), & a_{23}(n)=2\psi_3(n), \\ a_{31}(n)=0, & a_{32}(n)=\psi_3(n), & a_{33}(n)=\psi_2(n)+\psi_3(n). \end{array}\right.\tag{3}\]

For quadratic residues \(n\) there are also, as we know, \emph{four} arithmetic functions \(b_{gh}(n)\) to consider, which we still have to express in terms of \(\psi_e(n)\). Since there are fewer \(b\)’s, the calculation is even simpler than it was just now for the \(a\)’s, \emph{and we find the following linear expressions for the four \(b_{gh}(n)\) in terms of the \(\psi_e(n)\):}
\[\left\{\begin{array}{ll} b_{11}(n)=\psi_2(n), & b_{12}(n)=\psi_3(n) \\ b_{21}(n)=2\psi_3(n), & b_{22}(n)=\psi_2(n)+\psi_3(n). \end{array}\right.\tag{4}\]

\emph{If we keep the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\), the integral relations themselves will accordingly take the following form for a quadratic residue \(n\):}
\[\left\{\begin{aligned} \sum_k j_1(R_k(\omega) | \alpha)&=-\psi_1\cdot j_1(\omega | n\alpha),\\ \sum_k j_2(R_k(\omega) | \alpha)&=\psi_2\cdot j_2(\omega | n\alpha)+2\psi_3\cdot j_3(\omega | n\alpha),\\ \sum_k j_3(R_k(\omega) | \alpha)&=\psi_3\cdot j_2(\omega | n\alpha)+(\psi_2+\psi_3)\cdot j_3(\omega | n\alpha),\\ \sum_k j_1(R_k(\omega) | \beta)&=\psi_2\cdot j_1(\omega | n\beta)+\psi_3\cdot j_2(\omega | n\beta),\\ \sum_k j_2(R_k(\omega) | \beta)&=2\psi_3\cdot j_1(\omega | n\beta)+(\psi_2+\psi_3)\cdot j_2(\omega | n\beta). \end{aligned}\right.\tag{5}\]
But if we prefer \(R_k\) to stand for a system of representatives of level 11 with the scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\), then by known theorems all we need do is apply to \(\omega\) on the right-hand side of (5) a modular substitution \(V\) satisfying the following condition modulo 11:
\[\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}.\]
--- For brevity we have omitted the argument \(n\) of the \(\psi_e\) throughout (5).

For a quadratic \emph{non-residue} \(n\) things are much the same, and we will not go through the calculations in detail \NFolio{II}{619}again. Let us give just the final result instead: \emph{For a quadratic non-residue \(n\) modulo \(11\), the integral relations of level eleven take the following form if we keep the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\):}
\[\left\{\begin{aligned} \sum_k j_1(R_k(\omega) | \alpha)&=0,\\ \sum_k j_2(R_k(\omega) | \alpha)&=4\chi_1\cdot j_1(\omega | n\alpha)+2\chi_2\cdot j_2(\omega | n\alpha),\\ \sum_k j_3(R_k(\omega) | \alpha)&=2\chi_2\cdot j_1(\omega | n\alpha)+(2\chi_1+\chi_2)\cdot j_2(\omega | n\alpha),\\ \sum_k j_1(R_k(\omega) | \beta)&=\chi_1\cdot j_2(\omega | n\beta)+\chi_2\cdot j_3(\omega | n\beta),\\ \sum_k j_2(R_k(\omega) | \beta)&=\chi_2\cdot j_2(\omega | n\beta)+(2\chi_1+\chi_2)\cdot j_3(\omega | n\beta). \end{aligned}\right.\tag{6}\]
As \(\alpha\), \(\beta\) run through their values, each system of equations (5), (6) of course represents 25 integral relations in all.

\SecHead{\SecMark{2-6-4-s8}{§ 8. Preliminary remarks on the choice of a basis of correspondences for an arbitrary prime level q}}{§ 8.}{Preliminary remarks on the choice of a basis of correspondences for an arbitrary prime level \(q\).}
As we return to correspondences of an arbitrary level \(q\), our task is to use what we did in the section before last to make it possible to represent these correspondences by the prime form. We simply have to apply the principles of Hurwitz’s theory of correspondences. To follow its prescriptions exactly, we would have to form a minimal basis of correspondences for the surface \(F_{\frac{q(q^2-1)}{2}}\), in terms of which we could then represent any modular correspondence we might be given by the general formula (3) \Go{en-f-II-551}{p. 551}. Here, however, we will depart somewhat from that general program to take account of our particular circumstances.

First, we do not want to include in our basis just any correspondences that exist on \(F_{\frac{q(q^2-1)}{2}}\) (after all, we know nothing about them), \emph{but for this purpose we choose only modular correspondences of level \(q\) and of different orders \(n\).} This does have the disadvantage, as we shall see, that in general we do not get a \emph{minimal} basis this way; but this will not matter \NFolio{II}{620}in what follows. (In fact, even in the general theory we would not have had to use a minimal basis.)

Next, here too we separate the cases of quadratic residues \(n\) from those of non-residues; \emph{we will choose two bases, the first to be used for residues and the other for non-residues \(n\).} It turns out that in the first case we have to put together exactly \(\lambda\) correspondences to form a basis, but in the second we need \(\mu\), with \(\lambda\) and \(\mu\) in their usual senses. This only seems at odds with the fact that the number of linearly independent correspondences on the surface \(F_{\frac{q(q^2-1)}{2}}\), elsewhere always denoted by \(t\), is fixed. The point is simply that a basis of \(\lambda\) independent correspondences already suffices to represent the modular correspondences with a quadratic residue \(n\). So we certainly have \(\lambda\leqq t\); but we are not claiming that \(\lambda\) (or, correspondingly, \(\mu\) for non-residues \(n\)) actually reaches the maximum \(t\).

Since we want to assemble correspondences of different orders \(n\) into a basis, we must first make a \emph{remark about the choice of systems of representatives of level \(q\)}. Suppose the two orders \(n\) and \(n'\) have the same quadratic character modulo \(q\). We call the two corresponding schemes \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) and \(\begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix}\) congruent to each other modulo \(q\) if the condition
\[a':b':c':d'\equiv a:b:c:d, \Mod{q}\tag{1}\]
is satisfied. Of course, we can also split this proportion into four separate congruences by introducing the integer
\[\pi\equiv\pm\sqrt{\frac{n'}{n}}, \Mod{q}.\tag{2}\]
For by the congruences
\[ad-bc\equiv n,\quad a'd'-b'c'\equiv n', \Mod{q},\]
we can plainly replace (1) by the four congruences
\[a'\equiv\pi a, b'\equiv\pi b, c'\equiv\pi c, d'\equiv\pi d, \Mod{q}.\tag{3}\]
Our convention clearly lets us \emph{put the \(\frac{q(q^2-1)}{2}\) schemes of order \(n'\) in one-to-one correspondence with the schemes of order \(n\),} simply by matching congruent schemes. Our plan, then, will be to form a basis for the residues \(n\) by putting together \(\lambda\) particular correspondences \emph{with schemes congruent \NFolio{II}{621}modulo \(q\)}, and then to do the same for the non-residues \(n\).

One further point about this: if \(n\), \(n'\) are both quadratic residues, we may in particular take \(n'\equiv 1\Mod{q}\). For the distinct schemes of order \(n'\) we can then simply take the modular substitutions that are incongruent modulo \(q\); it is to these substitutions, then, that we will match the corresponding schemes uniquely for each residue \(n\), by (1) or (3).

\SecHead{\SecMark{2-6-4-s9}{§ 9. Forming a basis of correspondences in the case of a quadratic residue n}}{§ 9.}{Forming a basis of correspondences in the case of a quadratic residue \(n\)\Fn{For this and the next few sections, cf. throughout the note by Hurwitz, mentioned several times, in the Leipz. Berichten of May 4, 1885.}.}
Using the conventions we have just set out, let us form a basis of correspondences first for the \emph{quadratic residues \(n\)}, taking \(n\) and \(n'\) to be two distinct residues modulo \(q\). For \(n\), with the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) as our starting point, the \((\lambda+\mu)\cdot\frac{q-1}{2}\) integral relations are
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi-1}j_e(R_k(\omega) | \alpha)&=\sum_{f=1}^{\lambda}a_{ef}(n)j_f(\omega | n\alpha)+\text{const.},\\ \sum_{k=0}^{\Phi-1}j_g(R_k(\omega) | \beta)&=\sum_{h=1}^{\mu}b_{gh}(n)j_h(\omega | n\beta)+\text{const.}, \end{aligned}\right.\tag{1}\]
where for completeness we have included the additive constants on the right. In just the same way, for order \(n'\) with the scheme \(\begin{pmatrix} n', & 0 \\ 0, & 1 \end{pmatrix}\), we find the relations
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi'-1}j_e(R_k'(\omega) | \alpha)&=\sum_{f=1}^{\lambda}a_{ef}(n')j_f(\omega | n'\alpha)+\text{const.},\\ \sum_{k=0}^{\Phi'-1}j_g(R_k'(\omega) | \beta)&=\sum_{h=1}^{\mu}b_{gh}(n')j_h(\omega | n'\beta)+\text{const.}, \end{aligned}\right.\tag{2}\]
where we have written \(\Phi'\) for \(\Phi(n')\) for short.

By the convention of the previous section, let us next pass from \(R_k'\) to a new system of representatives \(\overline{R}_k'\) whose scheme, in the sense of that convention, is congruent modulo \(q\) to the \NFolio{II}{622}scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\) in (1). To this end, we must set
\[\varkappa\equiv\sqrt{\frac{n}{n'}},\quad U(\omega)\equiv\frac{\varkappa\omega}{\varkappa^{-1}}\equiv\varkappa^2\omega, \Mod{q}.\tag{3}\]
For if we now write \(\overline{R}_k'=R_k'U\), then clearly
\[\overline{R}_k'\equiv\begin{pmatrix} \sqrt{nn'}, & 0 \\ 0, & \sqrt{\frac{n'}{n}} \end{pmatrix}\equiv\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}, \Mod{q}.\]
Given the known effect of the substitution \(U\) just introduced on our integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\), we get from (2):
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi'-1}j_e(\overline{R}_k'(\omega) | \alpha)&=\sum_{f=1}^{\lambda}a_{ef}(n')j_f(\omega | n\alpha)+\text{const.},\\ \sum_{k=0}^{\Phi'-1}j_g(\overline{R}_k'(\omega) | \beta)&=\sum_{h=1}^{\mu}b_{gh}(n')j_h(\omega | n\beta)+\text{const.}\end{aligned}\right.\tag{4}\]
The result, clearly, is \emph{that the integrals on the right in any two corresponding relations \((1)\) and \((4)\) behave in the same way under \(S\).}

To go on, let us now take \(n'\) in turn to be each of the \(\lambda\) distinct quadratic residues \(n_1\), \(n_2\), \(\cdots\), \(n_\lambda\) and form the system of integral relations (4) for each one. We write the \(\lambda\) systems of representatives simply as \(R_k^{(1)}\), \(\cdots\), \(R_k^{(\lambda)}\), while \(\Phi_1\), \(\cdots\), \(\Phi_\lambda\) are the corresponding sums of divisors. Thus for each pair \(e\), \(\alpha\) or each pair \(g\), \(\beta\) we have \(\lambda\) integral relations, to which we add the corresponding relation (1) as the \((\lambda+1)\)st. Our aim, then, is to choose the correspondences of orders \(n_1\), \(n_2\), \(\ldots\), \(n_\lambda\) once and for all as our basis, so that we can use it to represent the correspondence for the arbitrary residue \(n\) we picked at the outset.

To this end, let \(\sigma_1\), \(\sigma_2\), \(\cdots\), \(\sigma_\lambda\) be \(\lambda\) constants not yet specified. To each individual relation (1) we will then add the \(\lambda\) corresponding relations of orders \(n_1\), \(\cdots\), \(n_\lambda\), first multiplying them in turn by \(\sigma_1\), \(\cdots\), \(\sigma_\lambda\). On the left we will thus get the expressions
\[\left\{\begin{aligned} \sum_{k=0}^{\Phi-1}j_e(R_k(\omega) | \alpha)+\sigma_1\sum_{k=0}^{\Phi_1-1}j_e(R_k^{(1)}(\omega) | \alpha)+\cdots+\sigma_\lambda\sum_{k=0}^{\Phi_\lambda-1}j_e(R_k^{(\lambda)}(\omega) | \alpha),\\ \sum_{k=0}^{\Phi-1}j_g(R_k(\omega) | \beta)+\sigma_1\sum_{k=0}^{\Phi_1-1}j_g(R_k^{(1)}(\omega) | \beta)+\cdots+\sigma_\lambda\sum_{k=0}^{\Phi_\lambda-1}j_g(R_k^{(\lambda)}(\omega) | \beta), \end{aligned}\right.\tag{5}\]
\NFolio{II}{623}while the right-hand sides of (1) and (4) give the following values for these \((\lambda + \mu)\cdot\frac{q-1}{2}\) expressions:
\[\left\{\begin{aligned} &\text{const.} + \sum_{f=1}^{\lambda} j_f(\omega | n\alpha)\cdot\left[a_{ef}(n) + \sum_{i=1}^{\lambda}\sigma_i a_{ef}(n_i)\right], \\ &\text{const.} + \sum_{h=1}^{\mu} j_h(\omega | n\beta)\cdot\left[b_{gh}(n) + \sum_{i=1}^{\lambda}\sigma_i b_{gh}(n_i)\right]. \end{aligned}\right. \tag{6}\]

Now the chief result of \Go{en-2-6-4-s6}{§ 6} was that the \(a_{ef}(n)\), \(b_{gh}(n)\) are homogeneous linear combinations of \(\psi_1(n), \cdots, \psi_\lambda(n)\) with coefficients independent of \(n\). If we accordingly put into (6) the expressions for \(a_{ef}\), \(b_{gh}\) given in (8) \Go{en-f-II-615}{p. 615}, we clearly get:
\[\left\{\begin{aligned} a_{ef}(n) + \sum_{i=1}^{\lambda}\sigma_i a_{ef}(n_i) &= \sum_{k=1}^{\lambda}\alpha_{ef}^{(k)}\left\{\psi_k(n) + \sum_{i=1}^{\lambda}\sigma_i\psi_k(n_i)\right\}, \\ b_{gh}(n) + \sum_{i=1}^{\lambda}\sigma_i b_{gh}(n_i) &= \sum_{k=1}^{\lambda}\beta_{gh}^{(k)}\left\{\psi_k(n) + \sum_{i=1}^{\lambda}\sigma_i\psi_k(n_i)\right\}. \end{aligned}\right. \tag{7}\]
If we can now determine the constants \(\sigma_1, \cdots, \sigma_\lambda\) so that the \(\lambda\) equations
\[\left\{\begin{array}{l} \sigma_1\psi_1(n_1) + \sigma_2\psi_1(n_2) + \cdots + \sigma_\lambda\psi_1(n_\lambda) = -\psi_1(n), \\ \sigma_1\psi_2(n_1) + \sigma_2\psi_2(n_2) + \cdots + \sigma_\lambda\psi_2(n_\lambda) = -\psi_2(n), \\ \hdotsfor{1} \\ \sigma_1\psi_\lambda(n_1) + \sigma_2\psi_\lambda(n_2) + \cdots + \sigma_\lambda\psi_\lambda(n_\lambda) = -\psi_\lambda(n)\end{array}\right. \tag{8}\]
are satisfied, all \((\lambda + \mu)\frac{q-1}{2}\) expressions (6) will reduce to their first, constant terms.

The numbers \(\sigma_1, \cdots, \sigma_\lambda\) are now uniquely determined by the system of equations (8), provided only that we choose the \(\lambda\) residues \(n_1, \cdots, n_\lambda\) so that the determinant of order \(\lambda\),
\[D = | \psi_k(n_i) |,\tag{9}\]
is nonzero. By \Go{en-f-II-580}{p. 580} there is no difficulty in choosing \(n_1, \cdots, n_\lambda\) in this way, \emph{and for each residue \(n\) we thus find that the \(\sigma\) are \(\lambda\) specific linear functions of \(\psi_1(n),\penalty300  \psi_2(n),\penalty300  \ldots,\penalty300  \psi_\lambda(n)\) whose coefficients are rational numbers independent of \(n\), with common denominator \(D\)}, since with our earlier choice of the \(j(\omega | \alpha)\) all the \(\psi_k\) are integers. For the \(\sigma_1, \ldots, \sigma_\lambda\) thus determined, \emph{which are therefore themselves, for each particular \(n\), rational fractions with denominator} \NFolio{II}{624}\emph{\(D\)}, the expressions (5) are identically constant; \emph{accordingly, if \(j(\omega)\) denotes any linear combination of the \((\lambda + \mu)\frac{q-1}{2}\) integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\), then for this integral \(j(\omega)\) and our rational numbers \(\sigma\) the following relation holds:}
\[\sum_{k=0}^{\Phi-1} j(R_k(\omega)) + \sigma_1\sum_{k=0}^{\Phi_1-1} j(R_k^{(1)}(\omega)) + \cdots + \sigma_\lambda\sum_{k=0}^{\Phi_\lambda-1} j(R_k^{(\lambda)}(\omega)) = \text{const.}\tag{10}\]

The \((\lambda+1)\) systems of representatives used here were initially chosen so that they were all congruent modulo \(q\) to \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\). But if we now apply an arbitrary modular substitution to \(\omega\) in (10), it is evident \emph{that this relation also holds for}
\[R\equiv R^{(1)}\equiv R^{(2)}\equiv\cdots\equiv R^{(\lambda)}\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\Mod{q},\tag{11}\]
\emph{where \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) is any one of the \(\frac{q(q^2-1)}{2}\) distinct schemes of level \(q\).}

Finally, it remains to prove that relation (10), under condition (11), still holds for all the \emph{integrals of the division polygon}. To make that easy to do now, we earlier expressed these integrals \(j(\omega | 0)\), in the characteristic form (11) \Go{en-f-II-570}{p. 570} or (18) \Go{en-f-II-571}{p. 571}, as combinations of integrals \(j(\omega | \alpha)\), \(j(\omega | \beta)\). Introducing an integer \(\nu\), we form from the systems of representatives (11) the new systems
\[\overline{R}(\omega) = \frac{-1}{R(\omega)+\nu},\quad \overline{R}^{(i)}(\omega) = \frac{-1}{R^{(i)}(\omega)+\nu}. \tag{12}\]
By (11), the condition
\[\overline{R}\equiv\overline{R}^{(1)}\equiv\cdots\equiv\overline{R}^{(\lambda)}, \Mod{q}\]
is clearly satisfied for every integer \(\nu\). Then, by the result we have just found,
\[\sum_{k=0}^{\Phi-1} j\left(\frac{-1}{R_k(\omega)+\nu}\right) + \sum_{i=1}^{\lambda}\left\{\sigma_i\sum_{k=0}^{\Phi_i-1} j\left(\frac{-1}{R_k^{(i)}(\omega)+\nu}\right)\right\} = \text{const.}\tag{13}\]
holds for \emph{every} integral \(j(\omega)\) formed by combining \(j(\omega | \alpha)\), \(j(\omega | \beta)\). But by choosing this \(j(\omega)\) suitably, we can use the results cited above to express the individual integral \(j(\omega | 0)\) of the division polygon in the form
\[j(\omega | 0) = j\left(\frac{-1}{\omega}\right) + j\left(\frac{-1}{\omega+1}\right) + \cdots + j\left(\frac{-1}{\omega+q-1}\right).\]
\NFolio{II}{625}Following the right-hand side of this equation, now take \(\nu = 0,\penalty300  1,\penalty300  \ldots,\penalty300  q-1\) in turn in (13) and add together all the \(q\) relations that result. This shows that equation (10) still holds for the integral \(j(\omega | 0)\) in question. \emph{Thus, with the rational numbers \(\sigma_1, \ldots, \sigma_\lambda\) to be calculated from \((8)\) and under assumption \((11)\), relation \((10)\) holds without exception for every integral of the first kind of level \(q\).}

Relations (10) lay the foundation for representing the modular correspondence of order \(n\) that we picked out at the start in terms of the fixed basis \(n_1,\penalty300  n_2,\penalty300  \ldots,\penalty300  n_\lambda\), following the general prescriptions of \Go{en-f-II-550}{p. 550} ff. The only departure from that general approach, as we already hinted in the previous section, is that the \emph{characters of the modular correspondence of order \(n\)}, namely the numbers \(\sigma_1, \ldots, \sigma_\lambda\), are not integers but, generally speaking, only rational fractions with common denominator \(D\). But if we were to reduce the basis of correspondences \(n_1, \ldots, n_\lambda\) to a minimal basis here, along the lines of \Go{en-f-II-545}{p. 545} ff., we would have to give up using only modular correspondences. On the other hand, using nonintegral characters is no obstacle at all to the count of coincidences we intend to make later.

If we wish to illustrate the foregoing with the example \(q = 11\), what chiefly concerns us is the particular form the system of equations (8) takes here. With \(\lambda = 3\), let us take, say, \(n_1 = 3\), \(n_2 = 31\), \(n_3 = 5\). The table on \Go{en-f-II-616}{p. 616} then gives us the equations for \(\sigma_1\), \(\sigma_2\), \(\sigma_3\):
\[\left\{\begin{array}{rrrl} \sigma_1 & + 5\sigma_2 & + 3\sigma_3 & = -\psi_1(n), \\ \sigma_1 & + \sigma_2 & + \sigma_3 & = -\psi_2(n), \\ -\sigma_1 & + 3\sigma_2 & & = -\psi_3(n). \end{array}\right. \tag{14}\]
The determinant of this system comes to \(D = 4\), and solving (14) gives the following values:
\[\left\{\begin{array}{lrrr} 4\sigma_1 = & + 3\psi_1 & - 9\psi_2 & - 2\psi_3, \\ 4\sigma_2 = & + \psi_1 & - 3\psi_2 & - 2\psi_3, \\ 4\sigma_3 = & - 4\psi_1 & + 8\psi_2 & + 4\psi_3. \end{array}\right. \tag{15}\]

For brevity we have left out the arguments \(n\) of \(\psi_1\), \(\psi_2\), \(\psi_3\) here.

\NFolio{II}{626}\SecHead{\SecMark{2-6-4-s10}{§ 10. Forming a basis of correspondences in the case of a non-residue n modulo q}}{§ 10.}{Forming a basis of correspondences in the case of a non-residue \(n\) modulo \(q\).}
If \(n\) is a \emph{quadratic non-residue modulo \(q\)}, we proceed step by step just as in the previous section. It will be enough to summarize the result here: Choose any \(\mu\) distinct non-residues modulo \(q\), namely \(n_1, \ldots, n_\mu\), subject, however, to the condition that the determinant of order \(\mu\),
\[E = | \chi_g(n_h) |,\tag{1}\]
is nonzero. Use these \(\mu\) non-residues to form the \(\mu\) linear equations
\[\left\{\begin{array}{l} \tau_1\chi_1(n_1) + \tau_2\chi_1(n_2) + \cdots + \tau_\mu\chi_1(n_\mu) = -\chi_1(n), \\ \hdotsfor{1} \\ \tau_1\chi_\mu(n_1) + \tau_2\chi_\mu(n_2) + \cdots + \tau_\mu\chi_\mu(n_\mu) = -\chi_\mu(n). \end{array}\right. \tag{2}\]
Here, of course, \(\chi_1, \ldots, \chi_\mu\) are still the \(\mu\) expansion functions of the integrals \(j(\omega | \beta)\) of level \(q\), and by \(n\) we mean an arbitrary order that is a non-residue modulo \(q\).

By the condition \(E\gtrless 0\), the \(\mu\) numbers \(\tau_1, \ldots, \tau_\mu\) just introduced can be calculated uniquely from (2), \emph{and in fact we find that the \(\tau\) are homogeneous linear combinations of \(\chi_1(n), \ldots, \chi_\mu(n)\) with numerical coefficients independent of \(n\) that are rational numbers with common denominator \(E\).} So for every value \(n\) that is a non-residue modulo \(q\) and is of course positive, the \(\tau_1, \ldots, \tau_\mu\) themselves are \emph{rational fractions with common denominator \(E\)}; all this follows at once from the fact that the arithmetic functions \(\chi(n)\) themselves have integer values for all the values \(n\) under consideration.

Now for the system of representatives of order \(n\) and level \(q\), let us take an arbitrary scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) and suppose we have, still using the extended transformation, the \(\Phi(n)\) representatives \(R_0, \ldots, R_{\Phi-1}\). The systems \(R_k^{(1)},\penalty300  R_k^{(2)},\penalty300  \ldots,\penalty300  R_k^{(\mu)}\) for the orders \(n_1, \ldots, n_\mu\) are then to be chosen so that, in the sense of the section before last, the congruence
\[R\equiv R^{(1)}\equiv\cdots\equiv R^{(\mu)}\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}, \Mod{q}\tag{3}\]
holds. \emph{Then for every integral \(j(\omega)\) of the first kind of level \(q\),} \NFolio{II}{627}\emph{using the rational fractions \(\tau_1, \ldots, \tau_\mu\) determined above, the equation}
\[\sum_{k=0}^{\Phi-1} j(R_k(\omega)) + \tau_1\sum_{k=0}^{\Phi_1-1} j(R_k^{(1)}(\omega)) + \cdots + \tau_\mu\sum_{k=0}^{\Phi_\mu-1} j(R_k^{(\mu)}(\omega)) = \text{const.}\tag{4}\]
\emph{holds independently of \(\omega\).} The \(\mu\) modular correspondences of orders \(n_1, \ldots, n_\mu\) represented by \(R_k^{(1)}, \ldots, R_k^{(\mu)}\) thus give us a \emph{basis} that appears suitable for representing the correspondences of all other non-residue orders \(n\).~---

To work this out again for the particular case \(q = 11\), let us take, say, \(n_1 = 6\), \(n_2 = 2\). From the table on \Go{en-f-II-616}{p. 616} we then find at once
\[\tau_1 = -\chi_1(n),\quad \tau_2 = +\chi_2(n), \tag{5}\]
so that in this particular case the determinant is \(E = 1\).

\SecHead{\SecMark{2-6-4-s11}{§ 11. Representing all modular correspondences of level q by the prime form in terms of the λ or μ correspondences of the basis}}{§ 11.}{Representing all modular correspondences of level \(q\) by the prime form in terms of the \(\lambda\) or \(\mu\) correspondences of the basis.}
With the results of the preceding sections, we can now represent the modular correspondences at once, following the rules developed on \Go{en-f-II-550}{p. 550} ff.

Let us again take the order \(n\) first to be a \emph{quadratic residue} modulo \(q\), and for this order \(n\) form the prime form quotient just as in (4) \Go{en-f-II-549}{p. 549}:
\[\Omega(\omega, \omega'\,|\,\omega_0, \omega_0') = \prod_{k=0}^{\Phi-1}\frac{P(\omega', R_k(\omega))P(\omega_0', R_k(\omega_0))}{P(\omega_0', R_k(\omega))P(\omega', R_k(\omega_0))}. \tag{1}\]
Here \(\omega\), \(\omega'\) are two variable points of the surface \(F_{\frac{q(q^2-1)}{2}}\), and \(\omega_0\), \(\omega_0'\) are particular positions of these points \(\omega\), \(\omega'\); as for choosing the systems of representatives, here and in what follows we keep all the conventions of the two previous sections. The modular correspondence of order \(n\) with the scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) used in (1) is now represented exactly by the equation
\[\Omega(\omega, \omega'\,|\,\omega_0, \omega_0') = 0.\tag{2}\]

To represent our correspondence in the earlier way, however, using the \(\lambda\) correspondences of the chosen basis and an additional algebraic function, we introduce, along the lines of formula (1), the \(\lambda\) particular prime form quotients: \NFolio{II}{628}\[\Omega_i(\omega, \omega'\,|\,\omega_0, \omega_0') = \prod_{k=0}^{\Phi_i-1}\frac{P(\omega', R_k^{(i)}(\omega))P(\omega_0', R_k^{(i)}(\omega_0))}{P(\omega_0', R_k^{(i)}(\omega))P(\omega', R_k^{(i)}(\omega_0))}, (i = 1, \ldots, \lambda). \tag{3}\]
Now relation (10) \Go{en-f-II-624}{p. 624} holds for \emph{every} integral \(j\) of level \(q\), and it follows \emph{that the function defined by}
\[F(\omega, \omega'\,|\,\omega_0, \omega_0') = \Omega^D\Omega_1^{D\sigma_1}\Omega_2^{D\sigma_2}\cdots\Omega_\lambda^{D\sigma_\lambda},\tag{4}\]
\emph{viewed as a function of each of its four arguments \(\omega\), \(\omega'\), \(\omega_0\), \(\omega_0'\), is an \Sp{algebraic} modular function.} By the section before last, the exponents \(D, D\sigma_1, \ldots\) are all \emph{integers}. Solving equation (4) for \(\Omega\) gives:
\[\Omega^D(\omega, \omega'\,|\,\omega_0, \omega_0') = \frac{F(\omega, \omega'\,|\,\omega_0, \omega_0')}{\Omega_1^{D\sigma_1}\Omega_2^{D\sigma_2}\cdots\Omega_\lambda^{D\sigma_\lambda}}. \tag{5}\]
Thus (by setting the right-hand side of (5) equal to zero) we can represent the given correspondence of order \(n\), \emph{but only with multiplicity \(D\)}, by algebraic functions and the \(\Omega_1, \ldots, \Omega_\lambda\), if we want to keep all the exponents of the \(\Omega_1, \ldots, \Omega_\lambda\) \emph{integral}. To represent the \emph{first} power of \(\Omega\) while still using only \emph{integral} exponents, however, we can, for example, enlarge the basis of fixed correspondences that we use. Suppose we have chosen \(j_1(\omega | \alpha), \ldots, j_\lambda(\omega | \alpha)\) as a \emph{minimal} basis in the sense of \Go{en-f-II-582}{p. 582}. We can then find finitely many systems, say \(\nu\), each of \(\lambda\) quadratic residues \(n_1, \ldots, n_\lambda\), so that the corresponding determinants \(| \psi_k(n_i) |\), which we may call \(D,\penalty300  D',\penalty300  \ldots,\penalty300  D^{(\nu-1)}\), are all nonzero integers \emph{with no common divisor other than \(1\)}. Until now the first system \(n_1, \ldots, n_\lambda\) supplied the basis \([\Omega_1, \ldots, \Omega_\lambda]\) in formula (5); let us now replace it in turn by the other \((\nu-1)\) systems with determinants \(D', \ldots, D^{(\nu-1)}\). We will then represent the following powers of the prime form quotient \(\Omega\) of the given correspondence of order \(n\) in turn:
\[\Omega^D, \Omega^{D'}, \Omega^{D''}, \cdots, \Omega^{D^{(\nu-1)}},\tag{6}\]
each time in the form (5), using \emph{integral} exponents \(D\sigma_i, D'\sigma_i', \cdots\). Now by elementary number theory there is a system of \(\nu\) \emph{integers} \(t,\penalty300  t',\penalty300  \ldots,\penalty300  t^{(\nu-1)}\) satisfying the condition
\[tD + t'D' + \cdots + t^{(\nu-1)}D^{(\nu-1)} = 1.\]
If we now take the formulas (5) that give the powers (6) of \(\Omega\), in order \(t\) times, \(t'\) times, \(\ldots\), and \NFolio{II}{629}multiply them together, \emph{then in the end, clearly, we can represent \(\Omega\) itself, using only \Sp{integral} exponents, by certain \(\lambda\nu\) particular prime form quotients \(\Omega_1,\penalty300  \ldots,\penalty300  \Omega_\lambda,\penalty300  \Omega_1',\penalty300  \ldots\) and an algebraic function besides.}

We proceed no differently in the case of a \emph{quadratic non-residue \(n\).} We form the prime form quotients (1) and (3) again, but now, to distinguish them more clearly, we call them \(\mathsf{H}(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\), \(\mathsf{H}_1(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\), \(\cdots\). Here \(\mathsf{H}\) belongs to the arbitrary non-residue order \(n\) we are given, while \(\mathsf{H}_1, \ldots, \mathsf{H}_\mu\) belong to the particular orders \(n_1, \ldots, n_\mu\) of the chosen basis. With the notation of the previous section, we have in
\[F(\omega, \omega'\,|\,\omega_0, \omega_0') = \mathsf{H}^E\mathsf{H}_1^{E\tau_1}\mathsf{H}_2^{E\tau_2}\cdots\mathsf{H}_\mu^{E\tau_\mu}\tag{7}\]
an \emph{algebraic} function depending on four points of the surface. Conversely, for the expression \(\mathsf{H}\) representing our correspondence we now get the following form in terms of \(F\) and \(\mathsf{H}_1, \ldots, \mathsf{H}_\mu\):
\[\mathsf{H}^E(\omega, \omega'\,|\,\omega_0, \omega_0') = \frac{F(\omega, \omega'\,|\,\omega_0, \omega_0')}{\mathsf{H}_1^{E\tau_1}\mathsf{H}_2^{E\tau_2}\ldots\mathsf{H}_\mu^{E\tau_\mu}}.\tag{8}\]
--- We will not go into enlarging the basis to represent the \emph{first} power of \(\mathsf{H}\) here (which in any case would be done just as for the residues \(n\) a moment ago); in what follows we will always work from formulas (5) and (8).

Finally, let us write out formulas (5) and (8) for \(q = 11\), which we can do at once from the corresponding results of the two preceding sections. For a \emph{residue \(n\)} we find
\[\Omega^4(\omega, \omega'\,|\,\omega_0, \omega_0') = \frac{F_{+1}(\omega, \omega'\,|\,\omega_0, \omega_0')}{\Omega_1^{4\sigma_1(n)}\Omega_2^{4\sigma_2(n)}\Omega_3^{4\sigma_3(n)}},\tag{9}\]
and for a \emph{non-residue \(n\)},
\[\mathsf{H}(\omega, \omega'\,|\,\omega_0, \omega_0') = \frac{F_{-1}(\omega, \omega'\,|\,\omega_0, \omega_0')}{\mathsf{H}_1^{-\chi_1(n)}\mathsf{H}_2^{\chi_2(n)}}, \tag{10}\]
where we have also explicitly distinguished the two algebraic functions \(F\) involved by the subscripts \(\pm 1\). The right-hand side of formula (9) is to be read with \(4\sigma_1\), \(4\sigma_2\), \(4\sigma_3\) replaced by their explicit values in terms of \(\psi_1(n)\), \(\psi_2(n)\), \(\psi_3(n)\), as given in formulas (15) \Go{en-f-II-625}{p. 625}.~---

Here, as in the general theory of correspondences, formulas (5) and (8) will of course lose their essential significance if \(n\) is one of the particular numbers \(n_1, \ldots, n_\lambda\) or \(n_1, \ldots, n_\mu\). For if, for example, \(n = n_1\), the system of equations \NFolio{II}{630}(8) \Go{en-f-II-623}{p. 623} gives the solutions \(\sigma_1 = -1\), \(\sigma_2 = \sigma_3 = \cdots = \sigma_\lambda = 0\); equation (5) then reduces to \(\Omega = \Omega_1\). But this equation is an identity, since the original definitions of \(\Omega\) and \(\Omega_1\) in terms of the prime form (formulas (1) and (3)) are simply identical.

\SecHead{\SecMark{2-6-4-s12}{§ 12. Counting the coincidences of modular correspondences of level q}}{§ 12.}{Counting the coincidences of modular correspondences of level \(q\).}
Our main use of the formulas of the previous section will be to find from them the \emph{numbers of coincidences} \(\nu_i(n)\) of the modular correspondences. The subscript \(i\) of \(\nu_i(n)\) is to indicate the chosen scheme; \(i\) thus runs through \(1,\penalty300  2,\penalty300  \cdots,\penalty300  \frac{q(q^2-1)}{2}\). Our task, moreover, can be carried out directly by specializing the general argument of \Go{en-f-II-550}{p. 550} ff. to this case, and the final expression we shall derive for \(\nu_i(n)\) will fall under Hurwitz’s general correspondence formula (8) \Go{en-f-II-554}{p. 554}.

When we set \(\omega'\) equal to \(\omega\) in formulas (1), (3), (4), etc. of the previous section, we must always watch for the exceptional case in which a particular expression under consideration may vanish identically after the substitution \(\omega' = \omega\). For the products of prime forms in question, however, this happens \emph{only} in the case \emph{where the order \(n\) is a perfect square and at the same time the scheme is \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\);} here, indeed, the transformation of order \emph{one}, which also enters, always contributes one and only one factor \(P(\omega', \omega)\).

In this situation, although it is not strictly necessary, it makes the argument considerably easier if we suppose that no perfect square has been included among the \(\lambda\) quadratic residues \(n_1, \ldots, n_\lambda\) of our basis. On substituting \(\omega' = \omega\) in the prime form quotient \(\Omega_e(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\) formed for the \(e\)th member of the basis, we get a function of \(\omega\) that does not vanish identically and that of course changes by exponential factors as we follow period paths on the surface \(F_{\frac{q(q^2-1)}{2}}\). For this function the number of zeros on the surface minus the number of points of discontinuity, both counted with multiplicity, comes to: \NFolio{II}{631}\[\nu_i(n_e) - 2\Phi(n_e),\]
since we are indeed dealing here with a \(\Phi\)-\(\Phi\) correspondence. --- This argument, made first with quadratic residues \(n\) in mind, carries over directly to the non-residues; here, moreover, the exceptional case of a prime form factor vanishing identically after the substitution \(\omega' = \omega\) does not arise at all.

Suppose first that \(n\) is a \emph{quadratic residue} and that, if \(n\) is a perfect square, we are \emph{not} using the scheme \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\). Then after the substitution \(\omega' = \omega\) the function \(F\) formed in (4) \Go{en-2-6-4-s11}{§ 11} gives a single-valued modular function of level \(q\) in \(\omega\), for which the number of zeros on the surface equals the number of points of discontinuity. Given the form of the right-hand side of formula (4) \Go{en-f-II-628}{p. 628}, this last result becomes:
\[D[\nu_i(n) - 2\Phi(n)] + D\sum_{e=1}^{\lambda}\sigma_e(n)[\nu_i(n_e) - 2\Phi(n_e)] = 0. \tag{1}\]

Second, if instead we are dealing with the exceptional case \emph{where \(n\) is a perfect square and the scheme is} \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\), let \(\nu(n)\) refer to the \((\Phi-1)\)-valued correspondence that remains after we remove the transformation of order one. Now take the factor \(P(\omega', \omega)\) out of the numerator of expression (1) \Go{en-2-6-4-s11}{§ 11}; after the substitution \(\omega' = \omega + d\omega\) this factor becomes identical with the differential \(d\widetilde{\omega}\). In the denominator, on the other hand, we may keep the two prime form factors belonging to order one, since they do not in fact vanish identically. For the expression prepared in this way, the excess of the number of zeros over the number of points of discontinuity on the surface, counting both with multiplicity, will then be
\[\nu(n) - 2\Phi(n) + \frac{q^2-1}{2}.\tag{2}\]
In calculating the quantity (2), we need only note that the points of discontinuity of the two prime form factors belonging to order 1 in the denominator, fixed at the points \(c\) of the surface, are no longer canceled by corresponding discontinuities in the numerator; this accounts for the third term in expression (2). On the other hand, note that the function \(F(\omega,\penalty300  \omega'\,|\,\omega_0,\penalty300  \omega_0')\), after the substitution \(\omega' = \omega + d\omega\) and division by \(d\widetilde{\omega}^D\), gives an \emph{algebraic} modular form of level \(q\) (in general neither zero nor \(\infty\)). For this form, by the valence theorem (\Go{en-f-II-363}{p. 363}), the difference between the numbers of \NFolio{II}{632}zeros and points of discontinuity on the surface, counted with multiplicity, is \(\frac{1}{12}Dq(q^2-1)\), since we are dealing with dimension \(-2D\) in \(\omega_1\), \(\omega_2\). To sum up, then, in this exceptional case we have the relation:
\[D[\nu(n) - 2\Phi(n)] + D\sum_{e=1}^{\lambda}\sigma_e(n)[\nu(n_e) - 2\Phi(n_e)] = D\cdot\frac{(q-6)(q^2-1)}{12}. \tag{3}\]
Moreover, by using the formula for the genus \(p\) of the principal congruence group of level \(q\) (cf. formula (6) \Go{en-f-II-564}{p. 564}), we can rewrite the right-hand side of the last equation in the slightly simpler form \(D\cdot(2p-2)\).

We can divide formulas (1) and (3) by \(D\), and we will combine them into a single expression by bringing in the symbol \(\varepsilon_n\) that we have already used so often. Let \(\varepsilon_n = 1\) if we have the scheme \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) and \(n\) is a perfect square; in all other cases let \(\varepsilon_n = 0\). \emph{For a quadratic residue \(n\), the number of coincidences \(\nu_i(n)\) for the \(i\)th scheme is then given by:}
\[\nu_i(n) = 2\Phi(n) - \sum_{e=1}^{\lambda}\sigma_e(n)[\nu_i(n_e) - 2\Phi(n_e)] + \varepsilon_n\cdot(2p-2). \tag{4}\]

For \emph{non-residues \(n\)} we will not go through the calculation in detail again; it is enough to give the result
\[\nu_i(n) = 2\Phi(n) - \sum_{g=1}^{\mu}\tau_g(n)[\nu_i(n_g) - 2\Phi(n_g)], \tag{5}\]
which is in fact directly parallel to the result (4).

To take formulas (4), (5) further, first recall that (8) \Go{en-f-II-623}{p. 623} gave the \(\sigma_1(n), \ldots, \sigma_\lambda(n)\) as homogeneous linear functions of \(\psi_1(n), \ldots, \psi_\lambda(n)\) with coefficients independent of \(n\). Moreover, the numerical values of these coefficients were \emph{rational fractions with common denominator \(D\).} Now substitute these expressions for the \(\sigma_e(n)\) into (4); clearly this gives the equation the new form
\[\nu_i(n) = 2\Phi(n) + s_{i1}\psi_1(n) + \cdots + s_{i\lambda}\psi_\lambda(n) + (2p-2)\varepsilon_n. \tag{6}\]
As we see, the \(\lambda\) coefficients \(s_{i1}, \ldots, s_{i\lambda}\) that occur for the \(i\)th scheme are rational fractions with common denominator at most \(D\). In just the same way we get from (5), for non-residues \(n\), the formula: \NFolio{II}{633}\[\nu_i(n) = 2\Phi(n) + t_{i1}\chi_1(n) + t_{i2}\chi_2(n) + \cdots + t_{i\mu}\chi_\mu(n). \tag{7}\]
Here the coefficients \(t\) are again rational fractions with common denominator equal to \(E\) or to a divisor of that integer.

From earlier results we can now say more about the coefficients \(s\), \(t\) that have appeared here than the argument just given tells us. \emph{First, they are uniquely determined for given \(q\) and \(i\).} For example, formula (6) holds for \emph{all} quadratic residues \(n > 0\), including, as is easy to see, the \(\lambda\) residues \(n_1, \ldots, n_\lambda\) we used in forming the basis. Suppose that, alongside (6), we also had for \emph{all} residues \(n\) the equation
\[\nu_i(n) = 2\Phi(n) + s_{i1}'\psi_1(n) + \cdots + s_{i\lambda}'\psi_\lambda(n) + (2p-2)\varepsilon_n\]
for the \(i\)th scheme, with a system of coefficients \(s_{i1}', \ldots\) not the same throughout as that of equation (6). Then the equation
\[(s_{i1}' - s_{i1})\psi_1(n) + (s_{i2}' - s_{i2})\psi_2(n) + \cdots + (s_{i\lambda}' - s_{i\lambda})\psi_\lambda(n)=0,\]
which would hold for all residues \(n\), would clearly imply a linear dependence among the \(\lambda\) integrals \(j_e(\omega | \alpha)\). --- In the same way we prove that the coefficients \(t_{ig}\) are uniquely determined.

Given this, we will get exactly the same coefficients \(s_{ie}\), \(t_{ig}\) if, instead of the bases we chose in \Go{en-2-6-4-s9}{§§ 9}, 10, we start from any other bases, say those for residues \(n_1', \ldots, n_\lambda'\) and non-residues \(n_1', \ldots, n_\mu'\). If the determinants \(D\), \(E\) in our argument so far are replaced by \(D'\) and \(E'\), the denominators of the rational fractions \(s_{ie}\) and \(t_{ig}\) will clearly also be divisors of \(D'\) and \(E'\), respectively. Now we could, for example, choose the integrals \(j_e(\omega | \alpha)\) so that we could give a finite number of such determinants \(D,\penalty300  D',\penalty300  \ldots,\penalty300  D^{(\nu-1)}\) with no divisor \(> 1\) common to all of them (cf. \Go{en-f-II-582}{p. 582}). If we keep this choice of the \(j(\omega | \alpha)\) and likewise the corresponding choice of the \(j(\omega | \beta)\), we can sum up as follows: \emph{For quadratic residues \(n\), the numbers of coincidences \(\nu_i(n)\) of the modular correspondences of level \(q\) can be written as}
\[\nu_i(n) = 2\Phi(n) + s_{i1}\psi_1(n) + \cdots + s_{i\lambda}\psi_\lambda(n) + (2p-2)\varepsilon_n, \tag{8}\]
\emph{and for quadratic non-residues as}
\[\nu_i(n) = 2\Phi(n) + t_{i1}\chi_1(n) + \cdots + t_{i\mu}\chi_\mu(n). \tag{9}\]
\emph{Here the \(s\) and \(t\) are \Sp{integers}, uniquely determined by \(q\) and \(i\) but independent of \(n\).}

\NFolio{II}{634}We see how equations (8) and (9) fall under Hurwitz’s general correspondence formula (8) \Go{en-f-II-554}{p. 554}. In particular, the integers \(\psi_1(n), \ldots, \psi_\lambda(n)\) or \(\chi_1(n), \ldots, \chi_\mu(n)\) now play the role of the \emph{characters} of the modular correspondence of order \(n\), the quantities we denoted by \(\varkappa_1,\penalty300  \varkappa_2,\penalty300  \ldots,\penalty300  \varkappa_t\) in the general formula cited.

\ShortRule
One might try to find the numerical values of the integers \(s\), \(t\) by following the argument we have used so far, namely by starting from the correspondences of the particular orders \(n_1, \ldots, n_\lambda\) or \(n_1, \ldots, n_\mu\). That, however, would require us to examine those particular correspondences explicitly. We therefore prefer not to determine the integers \(s\), \(t\) explicitly here, since in the next chapter we will learn an indirect way of determining the \(s\), \(t\). In particular, we will work it out for the special case \(q = 11\), which we have been using all along to illustrate the general arguments.

\clearpage
\UnitStart{2-6-5}{3}{VI, 5. Class number relations for an arbitrary prime level, with the cases q = 7 and 11 worked out in detail}{4}
\NFolio{II}{635}\ChapNo{Chapter 5.}\ChapTitle{Class number relations for an arbitrary prime level, with the cases \(q = 7\) and 11 worked out in detail.}
As the most interesting application of the theory of modular correspondences, we give here the derivation of the class number relations of higher level, to which this fifth chapter is devoted. As for the history of these relations, we need only refer to what was said on the subject above (\Go{en-f-II-202}{p. 202} ff.). We noted there in particular that Mr. Gierster had already determined the number of coincidences \(\nu(n)\) \emph{arithmetically} for an arbitrary prime level \(q\). But so far he had succeeded in completing the function-theoretic count only in those cases where we had a correspondence on a surface of genus \(p = 0\), that is, a modular \emph{equation}. For \(p > 0\) it is precisely those arithmetic functions \(\psi_e(n)\), \(\chi_g(n)\) that come into play, of which Mr. Gierster had so far been able to find only two individual examples (cf. \Go{en-f-II-204}{p. 204}) by an inductive approach. Here it was the theory of integrals of the first kind that allowed Mr. Hurwitz to uncover the true source of these functions and the general way to define them, while his theory of correspondences showed the natural line of reasoning by which the \(\psi_e(n)\), \(\chi_g(n)\) must enter the class number relations as necessary terms.

We may say that Mr. Hurwitz's work has essentially brought the theory of class number relations to completion along the lines of Kronecker's original approach. Kronecker's way of deriving class number relations from Jacobi's modular equations seemed readily generalizable to modular equations of higher level and to modular correspondences. But once Mr. Hurwitz had given us the means to treat systematically \emph{all} modular correspondences that occur for the principal congruence group of any level, the theory of transformations as a source of class number relations \NFolio{II}{636}could be exhausted altogether. In particular, at levels \(q = 7, 11, 13\), for example, where we still have Hauptmoduln, all the relations Gierster found by means of them (cf. \Go{en-f-II-203}{p. 203}) can be formed by taking linear combinations of the class number relations we can derive from the correspondences of the respective principal congruence groups. For if we interpret the point correspondence given by a single such modular equation directly on the surface of the corresponding principal congruence group, we clearly have a collection of several associated modular correspondences, if we are to adhere strictly to the way we formulated them in the preceding chapter.

These general remarks apply, of course, to all levels, including composite ones; but in what follows we must keep strictly to the restriction to prime levels \(q\) imposed by the preceding chapters. Moreover, to put the class number relations in their final form we need, in particular, a directly accessible \emph{arithmetic} definition of the functions \(\psi(n)\), \(\chi(n)\); and we have been able to give this in full only for \(q = 7\) and \(q = 11\). We will therefore determine the integers denoted by \(s_{ie}\) and \(t_{ig}\) at the end of the preceding chapter only for \(q = 11\), as we said we would there.

Let us say at once that the main task of this chapter, to determine the number of coincidences \(\nu(n)\) arithmetically, can be carried out for general \(q\) in exactly the same way, step by step, as for \(q = 5\), which we treated earlier (\Go{en-f-II-205}{p. 205} ff.).

Finally, let us say explicitly that the theory of class number relations concerns us only as an “application” of modular correspondences. We cannot, then, treat the theory exhaustively in any way, and in particular we must leave undiscussed the purely arithmetic methods of proving individual class number relations of lower level that are due to Liouville\Fn{Cf. Liouville's Journal, ser. II, vol. 12, p. 98, vol. 13, p. 1 ff., vol. 14, p. 2, 7, 8, 262, and the more general discussions in vols. 3 to 8 in the same journal, especially the remarks in vol. 7, p. 44.} on the one hand and to Kronecker\Fn{See the paper \emph{“Über bilineare Formen mit vier Variabelen”} already cited on \Go{en-f-II-203}{p. 203}, Abhandlungen der Berliner Akademie of 1884.} on the other. Let us only stress that what we do in the text goes much further along these lines than, in particular, the approach of Kronecker just mentioned, who \NFolio{II}{637}in fact wants the theory of class number relations to be restricted, in the work just cited, to levels that are powers of 2.~---

\SecHead{\SecMark{2-6-5-s1}{§ 1. Preliminary theorems for determining the numbers of coincidences νi(n) arithmetically}}{§ 1.}{Preliminary theorems for determining the numbers of coincidences \(\nu_i(n)\) arithmetically.}
For the modular correspondence of order \(n\) and level \(q\) with the \(i\)th scheme, \(\nu_i(n)\) was to be the number of coincidences. We can define this number \(\nu_i(n)\) as the total number of zeros, counted with multiplicity, of
\[h(\omega) = \sideset{}{'}\prod_{k=0}^{\Phi-1} P(\omega, R_k^{(i)}(\omega))\tag{1}\]
on the surface \(F_{\frac{1}{2}q(q^2-1)}\); but we must count only the zeros that arise when the two arguments in an individual prime-form factor of (1) coincide, leaving out of account the zeros of the individual prime form in (1) that are fixed once and for all at the points \(c\) of the surface. In (1), of course, \(R_0^{(i)}\), \(R_1^{(i)}\), \(\ldots,\) denote a system of representatives of the \(i\)th scheme:
\[R_k^{(i)}(\omega)\equiv\begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix}\Mod{q}. \tag{2}\]
This system is again to be formed for extended transformation. The only exception, as we have already stipulated, is that if \(n\) is a perfect square and the scheme is \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\), the one representative that gives a transformation of order one is to be left out; we indicated this in (1) by a superscript on the product sign.

Now if there is to be a zero of \(h(\omega)\) of the kind we are counting at \(\omega = \omega_0\) in the polygon, then in at least one prime-form factor of (1), say the \((k+1)\)st, the first argument \(\omega\) must be relatively equivalent to the second, \(R_k^{(i)}(\omega)\), at \(\omega = \omega_0\). If \(V\) denotes a modular substitution congruent to 1 modulo \(q\), we will then have the equation
\[V(\omega_0) = R_k^{(i)}(\omega_0),\quad V\equiv 1\Mod{q}. \tag{3}\]
Let us now introduce the notation
\[V^{-1}R_k^{(i)}(\omega) = R(\omega) = \frac{a\omega+b}{c\omega+d}. \tag{4}\]
For our point \(\omega_0\) we then get the equation
\[\omega_0 = \frac{a\omega_0+b}{c\omega_0+d},\quad ad-bc = n\tag{5}\]
with the additional condition: \NFolio{II}{638}\[\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\equiv\begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix}\Mod{q}.\tag{6}\]

Before we discuss this setup any further, let us settle at once the order to which the factor of \(h(\omega)\) in question vanishes on the polygon at \(\omega = \omega_0\). By the earlier theorems on the vanishing of the prime form, we must use for each zero a function \(z(\omega)\) that maps the neighborhood of \(\omega_0\), taken on the polygon or on the closed surface, onto a \emph{simply covered} region of the \(z\)-plane. The prime-form factor then vanishes at \(\omega = \omega_0\) just as
\[z(\omega) - z(V^{-1}R_k^{(i)}(\omega))\text{ or as }z(\omega) - z(R(\omega)) \tag{7}\]
if we use the notation introduced in (4). We may now put
\[z(\omega) = e^{\frac{2\pi i}{q}\cdot\frac{+\delta\omega-\beta}{-\gamma\omega+\alpha}}\text{ or }z(\omega) = \omega \tag{8}\]
according as \(\omega_0\) is a rational cusp \(\omega = \frac{\alpha}{\gamma}\) of the polygon or a point in its “interior.” In the latter case in particular, an elementary calculation gives
\[\omega - R(\omega) = (\omega-\omega_0)[1 - R'(\omega_0)] - \frac{(\omega-\omega_0)^2}{1\cdot 2}R''(\omega_0) + \cdots;\]
moreover, it is easy to show that \(R'(\omega)\) cannot equal 1 at \(\omega = \omega_0\). Thus we have the result: \emph{If the point \(\omega_0\) lies in the “interior” of the polygon, the prime-form factor in question simply vanishes to first order there; if \(\omega_0\) is the cusp \(\omega_0 = \frac{\alpha}{\gamma}\), then, as measured on the polygon, the zero has the same order as the zero of}
\[e^{\frac{2i\pi}{q}\frac{+\delta\omega-\beta}{-\gamma\omega+\alpha}} - e^{\frac{2i\pi}{q}\frac{+\delta R(\omega)-\beta}{-\gamma R(\omega)+\alpha}}. \tag{9}\]

Let us now consider only the zeros \(\omega_0\) in the “interior” of the polygon. To the simple zero of \(P(\omega, R_k(\omega))\) at \(\omega_0\) we assigned the setup (5) satisfying condition (6); we can now say more precisely that this setup is \emph{uniquely} assigned to that zero of \(P(\omega, R_k(\omega))\), \emph{that is, there is no second setup of the same kind to which that very same zero belongs.} Indeed, this would be possible only if, besides \(V\), there were a second substitution \(V'\) congruent to 1 modulo \(q\) that still satisfied equation (3) when put in place of \(V\). But then we would have: \NFolio{II}{639}\[V^{-1}V'(\omega_0) = \omega_0.\]
Thus \(\omega_0\) would be a fixed point of the substitution \(V^{-1}V'\), which is congruent to 1 modulo \(q\). But elliptic substitutions are never congruent to 1 modulo \(q\), and so, as asserted, we have \(V' = V\).

Conversely, suppose that for some quadruple of integers \(a\), \(b\), \(c\), \(d\) of determinant \(n\) the setup
\[\omega_0 = \frac{a\omega_0+b}{c\omega_0+d},\quad \begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\equiv\begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix}\Mod{q}\tag{10}\]
holds for a point \(\omega_0\) in the “interior” of the polygon. Then a simple zero of \(h(\omega)\) will correspond to it. For we have a transformation of order \(n\) with the \(i\)th scheme, and one of our representatives \(R_k^{(i)}\) belongs to it. With a substitution \(V\equiv 1\Mod{q}\) we can then write the transformation \((a,\penalty300  b,\penalty300  c,\penalty300  d)\) in the form \(VR_k^{(i)}\), which brings us directly back to formulas (3) and the following ones. Our first result, then, is this: \emph{The total number of zeros of \(h(\omega)\), counted with multiplicity, in the “interior” of the polygon is equal to the number of all distinct setups \((10)\) for points \(\omega_0\) in the interior of the polygon.}

Incidentally, \emph{no} further deduction is to be made here, even in the exceptional case where \(n\) is a perfect square and the scheme is \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\). For the transformation of order one that comes in here cannot give any zeros \(\omega_0\) in the “interior,” since it is a modular substitution congruent to 1 modulo \(q\).

We already saw in detail in part four how to get all the setups (10) from the integral quadratic forms \((P, Q, R)\) for \(q = 1\) and \(q = 5\); we can now carry over what we did then directly to the case of arbitrary \(q\). Let us state it at once as follows:

First, we get all the setups (10) for points \(\omega_0\) of the initial triangle in the form
\[\omega_0 = \frac{\frac{-Q+\varkappa}{2}\omega_0 - R}{P\omega_0 + \frac{Q+\varkappa}{2}},\quad \Delta = 4PR - Q^2 = 4n - \varkappa^2. \tag{11}\]
Here \(\varkappa\) is to run through all integers in the interval \(-2\sqrt{n} < \varkappa < 2\sqrt{n}\), while for \((P, Q, R)\) we take, each time, all the reduced forms of the particular determinant \(D = -\Delta\). If \NFolio{II}{640}the fundamental polygon now consists of the \(\frac{q(q^2-1)}{2}\) double triangles \(1,\penalty300  V_1,\penalty300  V_2,\penalty300  \ldots\), then from (11) we get in
\[\omega_0 = V_i\left(\frac{\frac{-Q+\varkappa}{2}V_i^{-1}(\omega_0) - R}{PV_i^{-1}(\omega_0) + \frac{Q+\varkappa}{2}}\right)\tag{12}\]
all the setups (10) that concern us. We still have to distribute them among the various schemes by imposing the congruence condition (10).

Now if the setups
\[\left\{\begin{aligned} \omega_0 &= V_i\left(\frac{\frac{-Q+\varkappa}{2}V_i^{-1}(\omega_0) - R}{PV_i^{-1}(\omega_0) + \frac{Q+\varkappa}{2}}\right), \\ \omega_0 &= V_k\left(\frac{\frac{-Q'+\varkappa'}{2}V_k^{-1}(\omega_0) - R'}{P'V_k^{-1}(\omega_0) + \frac{Q'+\varkappa'}{2}}\right)\end{aligned}\right. \tag{13}\]
lead to the \emph{same} equation (10) when we work out their right-hand sides, then certainly \(\omega_0\) must mean the same point in both equations (13). But the two points \(V_i^{-1}(\omega_0)\), \(V_k^{-1}(\omega_0)\), both equivalent to \(\omega_0\), also lie within the initial triangle. So if for the moment we exclude a point \(\omega_0\) equivalent to \(i\) or \(\varrho\), we must have \(V_i = V_k\) and hence, as is easy to see, \(P' = P\), \(Q' = Q, \ldots\) --- If, on the other hand, we have a form \((P, 0, P)\) and thus a point \(\omega_0\) equivalent to \(i\), there are always the two possibilities \(V_k = V_i\) and \(V_k = V_iT\), and now the \emph{two} setups
\[\omega_0 = V_i\left(\frac{\frac{\varkappa}{2}V_i^{-1}(\omega_0) - P}{PV_i^{-1}(\omega_0) + \frac{\varkappa}{2}}\right),\quad \omega_0 = V_iT\left(\frac{P\cdot TV_i^{-1}(\omega_0) + \frac{\varkappa}{2}}{-\frac{\varkappa}{2}\cdot TV_i^{-1}(\omega_0) + P}\right)\tag{14}\]
lead to the same equation (10). But as we showed in detail earlier (\Go{en-f-II-179}{p. 179}), the two systems \((P, Q, R; \varkappa)\) that occur in (14) are always different from each other. Something analogous happens with the forms \((P, P, P)\), that is, with points \(\omega_0\) equivalent to \(\varrho\), and we have the result: \emph{To find the total number of zeros of \(h(\omega)\) in the “interior” of the polygon, count each class of forms of determinant \(D = -(4n-\varkappa^2)\) as many times as there are substitutions \(V\), incongruent modulo \(q\), that satisfy the condition:} \NFolio{II}{641}\[V\cdot\begin{pmatrix} \frac{-Q+\varkappa}{2}, & -R \\ +P, & \frac{Q+\varkappa}{2} \end{pmatrix}\cdot V^{-1}\equiv\begin{pmatrix} a_i, & b_i \\ c_i, & d_i \end{pmatrix}\Mod{q}.\tag{15}\]
\emph{Then sum the number found in this way for each \(\varkappa\) over the interval \(-2\sqrt{n} < \varkappa < +2\sqrt{n}\). Classes with reduced forms \((P, 0, P)\) are to count only \(\frac{1}{2}\) times, and those with reduced forms \((P, P, P)\) only \(\frac{1}{3}\) times.}

Passing from equation (12) to congruence (15) makes the rest of our discussion much easier. Notice in particular that replacing the reduced form \((P, Q, R)\) in (15) by any equivalent form may change the order, but not the number, of the substitutions \(V\) that satisfy (15). In the count of substitutions \(V\) that now follows, we may therefore let \((P, Q, R)\) in (15) stand for any form we choose from the class under consideration.

\SecHead{\SecMark{2-6-5-s2}{§ 2. Counting the zeros of h(ω) in the interior of the polygon: the cases I, II, III to be distinguished}}{§ 2.}{Counting the zeros of \(h(\omega)\) in the interior of the polygon: the cases I, II, III to be distinguished.}
With this foundation, the count of the zeros of \(h(\omega)\) in the interior of the polygon now proceeds, as we have already suggested, exactly as it did earlier (\Go{en-f-II-213}{p. 213}) in the special case \(q = 5\). Let us accordingly take up our earlier notation as well: we suppress the lower index \(i\) and write the given scheme simply as \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\), and we put \(V = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). For each \(\varkappa\) we then choose a representative form \((P, Q, R)\) at will from the particular class of forms of determinant \(-(4n-\varkappa^2)\) and write further (just as on \Go{en-f-II-213}{p. 213}):
\[\frac{-Q+\varkappa}{2} = a_1,\quad -R = b_1,\quad P = c_1,\quad \frac{Q+\varkappa}{2} = d_1. \tag{1}\]
Congruence (15) \Go{en-2-6-5-s1}{§ 1} now takes the form
\[\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\begin{pmatrix} a_1, & b_1 \\ c_1, & d_1 \end{pmatrix}\equiv\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \Mod{q}, \tag{2}\]
and our task is to see \emph{how many substitutions \(V\), incongruent modulo \(q\), satisfy this requirement.}

To do this, first introduce the number \(e\), which means either \(+1\) or \(-1\), and write out congruence (2) explicitly: \NFolio{II}{642}\[\left\{\begin{aligned} \alpha a_1 + \beta c_1 &\equiv e(\alpha a + \gamma b), \\ \alpha b_1 + \beta d_1 &\equiv e(\beta a + \delta b), \\ \gamma a_1 + \delta c_1 &\equiv e(\alpha c + \gamma d), \\ \gamma b_1 + \delta d_1 &\equiv e(\beta c + \delta d), \\ \alpha\delta - \beta\gamma &\equiv 1 \end{aligned}\right\}\Mod{q}. \tag{3}\]
Then distinguish two cases, according as the divisor \(\sigma\) of the given class of forms is relatively prime to \(q\) or divisible by \(q\).

In the first case, \emph{where the divisor \(\sigma\) is relatively prime to \(q\)}, we can choose the form \((P, Q, R)\) from its class so that \(P = c_1\) is itself relatively prime to \(q\)\Fn{Cf. Dirichlet-Dedekind, \emph{Vorles. über Zahlentheorie}, p. 233 of the 3rd ed.}. The first and third formulas of (3) then give the following values for \(\beta\) and \(\delta\):
\[\left.\begin{aligned} \beta &\equiv e(\alpha a + \gamma b)c_1^{-1} - \alpha a_1c_1^{-1} \\ \delta &\equiv e(\alpha c + \gamma d)c_1^{-1} - \gamma a_1c_1^{-1} \end{aligned}\right\}\Mod{q}. \tag{4}\]
Substituting these values in the three remaining congruences gives further
\[\left\{\begin{gathered} [(a_1+d_1) - e(a+d)](a\alpha + b\gamma)\equiv 0, \\ [(a_1+d_1) - e(a+d)](c\alpha + d\gamma)\equiv 0, \\ c\alpha^2 + (d-a)\alpha\gamma - b\gamma^2\equiv ec_1. \end{gathered}\right. \tag{5}\]
Since \(n\) is relatively prime to \(q\), and \(\alpha\) and \(\gamma\) certainly do not both have \(q\) as a factor, the first two congruences in (5) necessarily give \(a_1 + d_1\equiv e(a+d)\); and this settles those congruences as well. In all, then, for the present case of a divisor \(\sigma\) relatively prime to \(q\), we can replace the five congruences (3) by the four equivalent congruences
\[\left\{\begin{aligned} &a_1 + d_1\equiv e(a+d), \\ &c\alpha^2 + (d-a)\alpha\gamma - b\gamma^2\equiv ec_1, \\ &\beta\equiv e(\alpha a + \gamma b)\cdot c_1^{-1} - \alpha a_1\cdot c_1^{-1}, \\ &\delta\equiv e(\alpha c + \gamma d)\cdot c_1^{-1} - \gamma a_1\cdot c_1^{-1}, \end{aligned}\right\}\Mod{q},\tag{6}\]
which we will discuss shortly.

In the second case, where the given class of forms \emph{has a divisor \(\sigma\) divisible by \(q\)}, we clearly have \(a_1\equiv d_1\), \(b_1\equiv c_1\equiv 0\) by (1). Since, moreover, \(\Delta\equiv 4n - (a_1+d_1)^2\) is divisible by \(q\), the following congruences hold:
\[a_1\equiv d_1\equiv\pm\sqrt{n},\quad b_1\equiv c_1\equiv 0, \Mod{q}. \tag{7}\]
\NFolio{II}{643}In this case the congruences (3) therefore take the form
\[\left\{\begin{aligned} \alpha a + \gamma b &\equiv\pm e\alpha\sqrt{n}, \\ \beta a + \delta b &\equiv\pm e\beta\sqrt{n}, \\ \alpha c + \gamma d &\equiv\pm e\gamma\sqrt{n}, \\ \beta c + \delta d &\equiv\pm e\delta\sqrt{n}, \\ \alpha\delta - \beta\gamma &\equiv 1 \end{aligned}\right\}\Mod{q}. \tag{8}\]

In discussing congruences (6) and (8) we now distinguish the following three cases:

I. \emph{\(\Delta\) relatively prime to \(q\),}

II. \emph{\(\Delta\equiv 0\), but at least one of the numbers \(b\), \(c\) relatively prime to \(q\),}

III. \emph{\(\Delta\equiv 0\), both \(b\) and \(c\) divisible by \(q\).} Suppose that in case III we can use a form \((P, Q, R)\) with a divisor relatively prime to \(q\), and hence congruences (6). Then from
\[\Delta = 4n - (a_1+d_1)^2\equiv 4n - (a+d)^2\equiv 0,\quad ad\equiv n,\quad b\equiv c\equiv 0\]
we would clearly get \(a\equiv d\equiv\pm\sqrt{n}\), \(b\equiv c\equiv 0\), so that (6) would give \(c_1\equiv 0\), contrary to our assumption. Thus congruences (6) cannot apply in this case. Conversely, solving congruences (8) for \(a\), \(b\), \(c\), \(d\) gives at once \(a\equiv d\equiv\pm\sqrt{n}\), \(b\equiv c\equiv 0\), and since we also have \(\Delta\equiv 0\), this is case III. \emph{Case} III, \emph{which can accordingly also be called the case of the scheme \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\), applies to all forms \((P, Q, R)\) with divisor \(q\), and only to these.}

\SecHead{\SecMark{2-6-5-s3}{§ 3. Continuation: discussion of cases I, II, III}}{§ 3.}{Continuation: discussion of cases I, II, III.}
\emph{Discussion of case} I. The scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) here differs from \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) and is also to be chosen so that \((a+d)^2\) is not congruent to \(4n\). Next, by (6) \Go{en-2-6-5-s2}{§ 2}, we have to choose the number \(\varkappa\equiv e(a+d)\); it is thus restricted to two residue classes or to one residue class modulo \(q\), according as \((a+d)\) is relatively prime to \(q\) or divisible by \(q\). \emph{In the former case \(\varkappa\) determines \(e\); in the latter every number \(\varkappa\) has to be taken twice, once for \(e = +1\) and then for \(e = -1\).} Next we have to count the incongruent solutions \((\alpha, \gamma)\) of the congruence: \NFolio{II}{644}\[c\alpha^2 + (d-a)\alpha\gamma - b\gamma^2\equiv ec_1, \Mod{q}.\tag{1}\]
Provided that \((\alpha, \gamma)\) and \((-\alpha, -\gamma)\) are not counted as distinct, there are altogether
\[\frac{1}{2}\left[q - \left(\frac{-\Delta}{q}\right)\right]. \tag{2}\]
Leaving the proof of this assertion until later, we see at once from (6) \Go{en-2-6-5-s2}{§ 2} that \(\varkappa\), \(\alpha\), \(\gamma\), \(e\) also determine \(\beta\) and \(\delta\) uniquely. \emph{Thus in case} I \emph{the number of zeros of \(h(\omega)\) in the interior of the polygon, which we may denote by \(\nu'(n)\), is given by}
\[\nu'(n) = \frac{1}{2}\left[q - \left(\frac{-\Delta}{q}\right)\right]\sum_{\varkappa\equiv\pm(a+d)}\mathsf{H}(4n-\varkappa^2). \tag{3}\]
\emph{The restriction on \(\varkappa\) just stated is indicated at the summation sign in formula \((3)\), and in addition, as throughout what follows, we have the condition}
\[-2\sqrt{n} < \varkappa < 2\sqrt{n}.\]
---

Before we prove the lemma we have just used for the number (2) of solutions of congruence (1), let us finish discussing cases II and III:

\emph{Discussion of case} II. If we have a scheme for which \((a+d)^2\equiv 4n\) without both numbers \(b\) and \(c\) being divisible by \(q\), we are in case II, and so we use congruences (6) \Go{en-2-6-5-s2}{§ 2}. The first of these congruences gives
\[\varkappa\equiv e(a+d)\equiv\pm 2\sqrt{n}, \Mod{q}; \tag{4}\]
of course, case II can occur \emph{only for quadratic residues \(n\)} modulo \(q\). The second congruence (6) \Go{en-2-6-5-s2}{§ 2} gives the first or the second of the following conditions, according as \(b\) or \(c\) is relatively prime to \(q\):
\[\left\{\begin{aligned} \left(b\gamma - \frac{d-a}{2}\alpha\right)^2 &\equiv ebP \\ \left(c\alpha + \frac{d-a}{2}\gamma\right)^2 &\equiv ecP \end{aligned}\right\}\Mod{q}. \tag{5}\]
To discuss them further we have to distinguish two cases.

First let \(q\) be a \emph{prime of the form \(q = 4h+1\)}. Then \(b\) and \(P\), or \(c\) and \(P\), will have to have the same quadratic character; moreover, if both \(b\) and \(c\) are relatively prime to \(q\), it follows from \((a+d)^2\equiv 4(ad-bc)\) that the two numbers \(b\) and \(c\) have the same quadratic character modulo \(q\). From the division \NFolio{II}{645}of quadratic forms into genera\Fn{Dirichlet-Dedekind, p. 313 ff. of the third ed.} we know that within a given class of forms the first coefficients \(P\), as long as they are not divisible by \(q\), have the same quadratic character modulo \(q\). We assign the class the character \(+1\) or \(-1\) according as \(\left(\frac{P}{q}\right) = +1\) or \(-1\). \emph{Let \(\mathsf{H}_e(\Delta)\) then denote the number of classes of forms of determinant \(-\Delta\) and character \(e\), so that}
\[\mathsf{H}_{+1}(\Delta) + \mathsf{H}_{-1}(\Delta),\]
increased by the number of classes of forms of determinant \(-\Delta\) with divisor \(q\), gives the total number \(\mathsf{H}(\Delta)\). Now if \((P, Q, R)\) is a form of the required character, then (5) will give exactly \(q\) distinct solutions \((\alpha, \gamma)\), as is easily counted. Moreover, we must always take both \(+1\) and \(-1\) for \(e\) in (5) and (4), so that \(\varkappa\) is to be chosen from two distinct residue classes modulo \(q\), denoted by \(\pm 2\sqrt{n}\). Putting this together, \emph{we find that the number \(\nu'(n)\) of zeros in the interior of the polygon in case II is given by one or the other of}
\[\left\{\begin{aligned} \nu'(n) &= q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}_{+1}(4n-\varkappa^2), \\ \nu'(n) &= q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}_{-1}(4n-\varkappa^2),\end{aligned}\right. \tag{6}\]
\emph{according as \(b\) or \(c\) is a residue or a non-residue modulo \(q\).}

It remains to discuss case II when \(q\) is a \emph{prime of the form \(q = 4h+3\)}. Here \(e\) can always be chosen in \emph{one} and only one way so that
\[\left(\frac{ebP}{q}\right) = +1,\quad\text{ or }\left(\frac{ecP}{q}\right) = +1\]
holds; moreover, if both \(b\) and \(c\) are relatively prime to \(q\), they will again have the same quadratic character. Once \(e\) has been chosen correctly, (5) gives exactly \(q\) incongruent solutions. Since now only the upper or only the lower sign applies in (4), the same restriction would have to be stated for the sum
\[\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}(4n-\varkappa^2).\]
But \(\mathsf{H}(4n-\varkappa^2)\) has the same value for two values of \(\varkappa\) that differ only in sign. We will therefore find it convenient to keep our earlier convention of counting both \(\varkappa\equiv 2\sqrt{n}\) and \NFolio{II}{646}\(\varkappa\equiv -2\sqrt{n}\), in which case we must put the factor \(\frac{1}{2}\) in front of the summation sign. In writing the number
\[\frac{1}{2}q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}(4n-\varkappa^2)\]
we must still notice that for the moment it includes the classes of forms with divisor \(q\), since \(\Delta\equiv 0\Mod{q}\). Now the number of classes of forms of determinant \(-\Delta\) with divisor \(q\) is clearly given by \(\mathsf{H}\left(\frac{\Delta}{q^2}\right)\), provided only that we stipulate \emph{that here and below we always set \(\mathsf{H}(m)\) \(= 0\) whenever the argument of \(\mathsf{H}\) is not an integer.} We will accordingly have to subtract
\[\frac{1}{2}q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right)\]
from the sum just given. \emph{Thus for \(q = 4h+3\) the number \(\nu'(n)\) of zeros in the interior of the polygon in case II is given by}
\[\nu'(n) = \frac{1}{2}q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\left[\mathsf{H}(4n-\varkappa^2) - \mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right)\right]. \tag{7}\]

\emph{Discussion of case} III. In the remaining case III, with the scheme \(a\equiv d\equiv\sqrt{n}\), \(b\equiv c\equiv 0\), we use congruences (7) and (8) \Go{en-2-6-5-s2}{§ 2}. So here \(\varkappa = a_1 + d_1\equiv\pm 2\sqrt{n}\), and we must take \(e\) to be \(+1\) or \(-1\) according as we choose the upper or the lower sign in \(\varkappa\equiv\pm 2\sqrt{n}\). Since this makes \(\pm e = 1\) on the right-hand side in (8) \Go{en-2-6-5-s2}{§ 2}, the congruences are satisfied, by \(a\equiv d\equiv\sqrt{n}\), \(b\equiv c\equiv 0\), for all \(\frac{1}{2}q(q^2-1)\) incongruent substitutions \(\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}\). Now since we are dealing here precisely with the forms with divisor \(q\), \emph{the number \(\nu'(n)\) of zeros of \(h(\omega)\) in the interior of the polygon in case} III \emph{is given by}
\[\nu'(n) = \frac{q(q^2-1)}{2}\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right). \tag{8}\]

This gives the number of zeros of \(h_i(\omega)\) that fall in the interior of the polygon in every case.

\NFolio{II}{647}\SecHead{\SecMark{2-6-5-s4}{§ 4. Proof of the lemma on the number of incongruent solutions of a quadratic congruence}}{§ 4.}{Proof of the lemma on the number of incongruent solutions of a quadratic congruence.}
It remains to prove the statement in (2) \Go{en-2-6-5-s3}{§ 3} about the total number of incongruent solutions of congruence (1) there. To do so, let us consider in general the number of incongruent solutions \((x, z)\) of the congruence
\[Ax^2 + Bxz + Cz^2\equiv m, \Mod{q}, \tag{1}\]
making the sole assumption that the determinant \(D = B^2 - 4AC\) of the form on the left in (1) is relatively prime to \(q\)\Fn{This condition does hold for the determinant \(D = -\Delta\) in congruence (1) \Go{en-2-6-5-s3}{§ 3}.}.

First assume that at least one of the numbers \(A\), \(C\) is relatively prime to \(q\). We may then suppose that \(A\) is the number relatively prime to \(q\) and make the substitution
\[2Ax + Bz\equiv y,\quad 4Am\equiv M, \Mod{q}.\]
Congruence (1) then clearly takes the transformed form
\[y^2 - Dz^2\equiv M\Mod{q}, \tag{2}\]
and the solutions of (1) and (2) correspond uniquely to one another.

Now the numbers of solutions for two different values of \(M\) with the same quadratic character modulo \(q\) are clearly equal. So if \(\sigma_0\) denotes the number of solutions of (2) for \(M\equiv 0\), \(\sigma_{+1}\) the number for a residue \(M\), and \(\sigma_{-1}\) the number for a non-residue, we have the equation
\[\sigma_0 + \frac{q-1}{2}\cdot(\sigma_{+1} + \sigma_{-1}) = q^2. \tag{3}\]

Now \(\sigma_0\), the number of incongruent solutions of \(y^2\equiv Dz^2\), is easy to determine. If \(D\) is a non-residue, the only solution is \(y\equiv z\equiv 0\); if \(D\) is a residue, there are a further \(2q-2\) solutions. Thus we have
\[\sigma_0 = 1 + (q-1)\left[1 + \left(\frac{D}{q}\right)\right],\]
and so equation (3) gives
\[\sigma_{+1} + \sigma_{-1} = 2\left[q - \left(\frac{D}{q}\right)\right]. \tag{4}\]

To determine \(\sigma_{+1}\) next, we choose \(M = 1\) and have the following congruence to discuss: \NFolio{II}{648}\[y^2 - 1\equiv Dz^2\Mod{q}. \tag{5}\]
Here we have first the two solutions \((1, 0)\), \((-1, 0)\), and then, for \(\left(\frac{-D}{q}\right) = 1\), the two further solutions \((0, \pm\sqrt{-D^{-1}})\). So if \(\tau_{+1}\) denotes the number of solutions of (5) in which neither \(y\) nor \(z\) is divisible by \(q\), we have
\[\sigma_{+1} = 3 + \left(\frac{-D}{q}\right) + \tau_1. \tag{6}\]
To determine \(\tau_1\), however, we put forward the following theorem: \emph{Of the \(\frac{q-3}{2}\) residues \(y^2\) different from \(1\), there are}
\[\frac{1}{4}\left[q - 4 - \left(\frac{-1}{q}\right)\right] \tag{7}\]
\emph{immediately preceded by another residue, so that the remaining}
\[\frac{q-3}{2} - \frac{1}{4}\left[q - 4 - \left(\frac{-1}{q}\right)\right] = \frac{1}{4}\left[q - 2 + \left(\frac{-1}{q}\right)\right]\tag{8}\]
\emph{are immediately preceded by a non-residue.} For notice that the residues of the former kind are precisely the numbers that can be written in the form
\[y^2\equiv\left(\frac{\zeta+\zeta^{-1}}{2}\right)^2, \Mod{q},\tag{9}\]
as is easy to show. Here the same \(y^2\) is always given by the four numbers
\[\zeta, -\zeta, \zeta^{-1}, -\zeta^{-1},\tag{10}\]
and we must exclude \(\zeta\equiv 0\), \(\equiv\pm 1\), and also \(\zeta\equiv\pm\sqrt{-1}\) if they occur, that is, \(4 + \left(\frac{-1}{q}\right)\) values in all. For the remaining \(\zeta\), no two of the numbers (10) can be identical, which gives the numbers (7) and (8) just stated. Applying this to formula (5) gives the value of \(\tau_1\) and thus
\[\begin{aligned} &\text{for }\left(\frac{D}{q}\right) = +1,\quad \sigma_{+1} = 3 + \left(\frac{-D}{q}\right) + q - 4 - \left(\frac{-1}{q}\right), \\ &\text{for }\left(\frac{D}{q}\right) = -1,\quad \sigma_{+1} = 3 + \left(\frac{-D}{q}\right) + q - 2 + \left(\frac{-1}{q}\right). \end{aligned}\]
Finally, if we take into account both the identity
\[\left(\frac{-D}{q}\right) - \left(\frac{-1}{q}\right)\left(\frac{D}{q}\right) = 0\]
and formula (4), \emph{we find that the number of incongruent solutions of \((1)\) for \(m\) relatively prime to \(q\) is}
\[\sigma_{+1} = \sigma_{-1} = q - \left(\frac{D}{q}\right). \tag{11}\]

\NFolio{II}{649}It is also easy to check directly, after the fact, that this result holds without qualification in the case \(A\equiv C\equiv 0\) that we excluded at first.

In applying this to congruence (1) \Go{en-2-6-5-s3}{§ 3}, we need only remember that we must put \(D = -\Delta\), that \(c_1\) there is relatively prime to \(q\), and finally that pairs of solutions \((\alpha, \gamma)\) and \((-\alpha, -\gamma)\) are not to count as distinct. The number of incongruent solutions given in (2) \Go{en-2-6-5-s3}{§ 3} thus does indeed follow from the general rule (11) we have just proved.

\SecHead{\SecMark{2-6-5-s5}{§ 5. Counting the zeros of h(ω) at the cusps of the polygon}}{§ 5.}{Counting the zeros of \(h(\omega)\) at the cusps of the polygon.}
Having dealt with the points in the interior of the polygon, we have a second task left: to determine the number of zeros of our product of prime forms \(h(\omega)\) at the cusps of the polygon. Let us denote this number by \(\nu''(n)\). We may examine the cusp \(\omega_0 = \frac{\alpha}{\gamma}\), again proceeding in exactly the same way as we did for \(q = 5\) (cf. \Go{en-f-II-224}{p. 224}).

The most important point, here as then, is that we can choose the system of representatives \(R_0, R_1, \ldots\) of the scheme \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) in a form especially suited to examining the point \(\frac{\alpha}{\gamma}\). To do this we first choose a modular substitution
\[\omega' = v(\omega) = \frac{+\delta\omega-\beta}{-\gamma\omega+\alpha} \tag{1}\]
whose \(\alpha\) and \(\gamma\) are just the numerator and denominator of the given rational value \(\omega_0\). Then certainly
\[\frac{A_kv(\omega)+B_k}{D_k},\quad\text{ with }A_kD_k = n,\quad 0\leqq B_k < D_k\tag{2}\]
will be a system of representatives of level one for extended transformation. Next, for each expression (2), we need only pick out a modular substitution \(V_k\) in such a way that
\[R_k(\omega) = \frac{a_k\omega+b_k}{c_k\omega+d_k} = V_k\left(\frac{A_kv(\omega)+B_k}{D_k}\right)\equiv\frac{a\omega+b}{c\omega+d}, \Mod{q}\tag{3}\]
holds. Only then do we have a system of representatives of order \(n\) and level \(q\) for the right scheme. Of course, this still determines the substitution \(V_k\) only modulo \(q\). Here, moreover, we must explicitly bear in mind that in the product: \NFolio{II}{650}\[h(\omega) = \sideset{}{'}\prod_{k} P(\omega, R_k(\omega))\tag{4}\]
for a perfect square \(n\) with the scheme \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) we were to leave out the one representative of order one.

Now suppose that at \(\omega_0 = \frac{\alpha}{\gamma}\) the \((k+1)\)st representative \(R_k(\omega)\) is relatively equivalent to \(\frac{\alpha}{\gamma}\) itself. We may then suppose the modular substitution \(V_k\) in (3) already chosen so that \(\frac{\alpha}{\gamma} = R_k\left(\frac{\alpha}{\gamma}\right)\). The corresponding prime-form factor in (4)—let us call it \(P_k\)—then vanishes on the polygon in exactly the same way as
\[e^{\frac{2\pi i}{q}v(\omega)} - e^{\frac{2\pi i}{q}vV_k\left(\frac{Av(\omega)+B}{D}\right)}, \tag{5}\]
which follows directly from (9) \Go{en-f-II-638}{p. 638}. Clearly we can say that \(P_k\) vanishes just as
\[e^{\frac{2\pi i}{q}\omega'} - e^{\frac{2\pi i}{q}vV_k\left(\frac{A\omega'+B}{D}\right)}\tag{6}\]
does at \(\omega' = i\infty\) on the polygon. Now by assumption \(vV_k\left(\frac{A\omega'+B}{D}\right)\) itself becomes \(= i\infty\) when \(\omega' = i\infty\), so the modular substitution \(vV_k\) is necessarily a power of \(S\):
\[vV_k = S^\nu. \tag{7}\]
Expression (6) then becomes
\[e^{\frac{2\pi i}{q}\omega'} - e^{\frac{2\pi i}{q}\left(\frac{A\omega'}{D}+\frac{B}{D}+\nu\right)},\tag{8}\]
giving the rule: \emph{\(P_k\) vanishes on the polygon at \(\omega = \frac{\alpha}{\gamma}\) to order \(1\) or \(\frac{A}{D}\) according as \(A\geqq D\) or \(A < D\).}

The only possible objection to the general validity of this theorem would be for \(A = D = \sqrt{n}\), hence for a perfect square \(n\): if the two terms in (8) became identical, this could entail vanishing to an order higher than the first. But the two terms in (8) are equal if and only if, besides \(A = D = \sqrt{n}\), the two conditions \(B = 0\) and \(\nu\equiv 0\Mod{q}\) hold. In this case, however, we clearly have
\[V_k\equiv v^{-1},\quad v^{-1}\left(\frac{\sqrt{n}v(\omega)}{\sqrt{n}}\right) = R_k(\omega) = \frac{\sqrt{n}\omega}{\sqrt{n}},\]
so this would be precisely the representative of order one \NFolio{II}{651}that we already excluded. Our objection therefore falls away.~---

We now reason further as follows. For \(P_k\) to vanish at the point \(\omega = \frac{\alpha}{\gamma}\), it was necessary that
\[\frac{\alpha}{\gamma}\text{ and }R_k\left(\frac{\alpha}{\gamma}\right) = \frac{a_k\alpha+b_k\gamma}{c_k\alpha+d_k\gamma}\tag{9}\]
be relatively equivalent cusps. Now if we work out equation (3), that is, with the modular substitutions \(V_k\) and \(v\) written out in full,
\[\begin{pmatrix} a_k, & b_k \\ c_k, & d_k \end{pmatrix} = \begin{pmatrix} \alpha_k, & \beta_k \\ \gamma_k, & \delta_k \end{pmatrix}\begin{pmatrix} A, & B \\ 0, & D \end{pmatrix}\begin{pmatrix} +\delta, & -\beta \\ -\gamma, & +\alpha \end{pmatrix},\]
we get
\[a_k\alpha + b_k\gamma = \alpha_kA,\quad c_k\alpha + d_k\gamma = \gamma_kA,\]
from which we see that the numbers on the left-hand sides of these two equations have greatest common divisor \(A\). The requirement that the cusps (9) be relatively equivalent thus takes the form
\[a_k\alpha + b_k\gamma\equiv eA\alpha,\quad c_k\alpha + d_k\gamma\equiv eA\gamma, \Mod{q}, \tag{10}\]
where \(e\) is either \(= +1\) or \(-1\). Here, by congruence (3), we can clearly replace \(a_k, b_k, \ldots\) directly by \(a, b, \ldots\) from the given scheme, so that conditions (10) take the new form
\[\left.\begin{aligned} (a-eA)\alpha + b\gamma &\equiv 0 \\ c\alpha + (d-eA)\gamma &\equiv 0 \end{aligned}\right\}\Mod{q}. \tag{11}\]

The number \(B\) does not enter here at all. So once we find one vanishing factor \(P_k\), we always find \(D\) of them, since for fixed \(A\), \(D\), the number \(B\) has to run through a complete system of residues modulo \(D\). With the theorem above on the multiplicity of zeros at the cusps, it follows that \emph{for a given scheme, every possible solution of \((11)\) in integers \(A\), \(\alpha\), \(\gamma\), of which the first is a divisor of \(n\), while the latter two are restricted to the interval \(0,\penalty300  1,\penalty300  \ldots,\penalty300  q-1\) and must not both be divisible by \(q\), gives a zero at the cusp \(\frac{\alpha}{\gamma}\) of multiplicity \(D\) or \(A\) according as \(A\geqq D\) or \(A < D\).}

Before we discuss congruences (11), let us define a number-theoretic symbol that we will use below. Just as for \(q = 5\) (cf. \Go{en-f-II-225}{p. 225}), we write: \NFolio{II}{652}\[\mathsf{X}_\nu(n) = \sum_{A<D, A\equiv\pm\nu} A + \varepsilon_n^{(\nu)}\cdot\frac{1}{2}\sqrt{n}. \tag{12}\]
As the formula itself indicates, the sum runs over all divisors \(A\) of \(n\) that are less than \(\sqrt{n}\) and satisfy the congruence \(A\equiv\pm\nu\Mod{q}\); we take \(\varepsilon_n^{(\nu)}\) to be \(= 1\) if \(n\) is a perfect square and at the same time \(\nu\equiv\pm\sqrt{n}\); otherwise we always set \(\varepsilon_n^{(\nu)} = 0\)\Fn{In the papers of Messrs. Gierster and Hurwitz, the symbol introduced in (12) is always called \(U\). But since \(U\) has generally denoted modular substitutions in what precedes, the notation (12) seemed preferable in this text; it also goes with the related sums of divisors \(\Phi(n)\), \(\Psi(n)\).}.

We now turn to the discussion of congruences (11). The necessary and sufficient condition for these two congruences to hold together is
\[(a-eA)(d-eA) - bc\equiv n - eA(a+d) + A^2\equiv 0, \Mod{q}. \tag{13}\]
On the one hand, dividing by \(A\) gives
\[A + D\equiv e(a+d), \Mod{q}; \tag{14}\]
on the other, solving (13) for \(A\) and \(D\) gives
\[2eA\equiv a+d\pm\sqrt{-\Delta},\quad 2eD\equiv a+d\mp\sqrt{-\Delta}, \Mod{q}, \tag{15}\]
where either both upper signs or both lower signs apply. Here \(\Delta\) is used in its usual sense \(\Delta\equiv 4n - (a+d)^2\). Finally, substituting the value (15) of \(A\) in (11), we get the congruences for \(\alpha\) and \(\gamma\) that we have to discuss in the form
\[\left.\begin{aligned} (a-d\mp\sqrt{-\Delta})\alpha + 2b\gamma &\equiv 0 \\ 2c\alpha + (d-a\mp\sqrt{-\Delta})\gamma &\equiv 0 \end{aligned}\right\}\Mod{q}. \tag{16}\]
The upper and lower signs in (15) and (16) correspond throughout.

Let us again distinguish the three cases of \Go{en-2-6-5-s2}{§ 2} (\Go{en-f-II-643}{p. 643}), and accordingly assume first:

I. \emph{\(\Delta\) relatively prime to \(q\).}

A necessary condition for there to be any solutions \(A\), \(\alpha\), \(\gamma\) at all in this case is that \(-\Delta\) be a quadratic residue modulo \(q\). If this holds, (16) will have exactly \(\frac{1}{2}(q-1)\) incongruent solutions \((\alpha, \gamma)\) for each of the two choices of signs, since we are not to count \((\alpha, \gamma)\) and \((-\alpha, -\gamma)\) as distinct, and since for neither choice of signs do all four \NFolio{II}{653}coefficients of the congruences (16) for \(\alpha\), \(\gamma\) vanish at once. For the first choice of signs we have
\[eA\equiv\frac{a+d+\sqrt{-\Delta}}{2},\quad eD\equiv\frac{a+d-\sqrt{-\Delta}}{2}, \Mod{q}; \tag{17}\]
for the second we have instead
\[eA\equiv\frac{a+d-\sqrt{-\Delta}}{2},\quad eD\equiv\frac{a+d+\sqrt{-\Delta}}{2}, \Mod{q}. \tag{18}\]
If we now apply the rule derived above from (11) for the multiplicity of the zeros of \(h(\omega)\), we get a zero at each of the \(\frac{1}{2}(q-1)\) cusps \(\frac{\alpha}{\gamma}\) we have found, of order
\[\sum_{A\leqq\sqrt{n}}A + \sum_{A>\sqrt{n}}D = \sum_{A\leqq\sqrt{n}}A + \sum_{D<\sqrt{n}}D, \tag{19}\]
where \(A\) and \(D\) must satisfy first congruences (17) and then congruences (18). With the notation (12), the value of this amount (19) is clearly expressed precisely as
\[2\mathsf{X}_{\frac{a+d+\sqrt{-\Delta}}{2}}(n)\text{ or }2\mathsf{X}_{\frac{a+d-\sqrt{-\Delta}}{2}}(n)\]
according as we have (17) or (18). Since we have \(\frac{1}{2}(q-1)\) cusps to consider in all, we get the following result for case I: \emph{If \(-\Delta\) is a non-residue modulo \(q\), then \(h(\omega)\) has no zeros at all at the cusps of the polygon. If, on the other hand, \(-\Delta\) is a residue, then \(h(\omega)\) vanishes at the cusps of the polygon to the total order}
\[\nu'' = (q-1)\mathsf{X}_{\frac{a+d+\sqrt{-\Delta}}{2}}(n) + (q-1)\mathsf{X}_{\frac{a+d-\sqrt{-\Delta}}{2}}(n). \tag{20}\]

II. \emph{\(\Delta\equiv 0\Mod{q}\), but at least one of the numbers \(b\), \(c\) relatively prime to \(q\).}

The congruences (16) are now satisfied by a total of \(\frac{1}{2}(q-1)\) distinct pairs \(\alpha\), \(\gamma\), and since \(a+d\equiv 2\sqrt{n}\), we must use the divisors \(A\) of \(n\) satisfying \(A\equiv\pm\sqrt{n}\). Forming the sums (19) again, \emph{we find that in case} II, \emph{which in any event occurs only for quadratic residues \(n\) modulo \(q\), the total number of zeros of \(h(\omega)\) at the cusps is}
\[\nu'' = (q-1)\mathsf{X}_{\sqrt{n}}(n). \tag{21}\]

III. \(\Delta\equiv 0\), \(b\equiv c\equiv 0, \Mod{q}\).

Since in case (III) of the congruences we also have \(a\equiv d\equiv\sqrt{n}\), the congruences (16) are now satisfied by all \(\frac{1}{2}(q^2-1)\) incongruent pairs \(\alpha\), \(\gamma\). We need only notice that for the scheme we have here, if \(n\) is a perfect square, \NFolio{II}{654}one of the \(\Phi(n)\) factors of \(h(\omega)\) is to be left out. Taking this into account and using \(\varepsilon_n\) in its earlier sense (\Go{en-f-II-632}{p. 632}), \emph{we find that the total number of zeros at the cusps in case} III \emph{is}
\[\nu'' = (q^2-1)\left[\mathsf{X}_{\sqrt{n}}(n) - \frac{1}{2}\varepsilon_n\right].\FnM\tag{22}\]\FnT{The reason formula (24) p. 228, which holds for \(q = 5\), does not fall directly under formula (22) of the text is that in the procedure we chose at the time for \(q = 5\), two or four cusps were always taken up beforehand in a separate discussion.}

\SecHead{\SecMark{2-6-5-s6}{§ 6. Summary of the results for the number ν(n); the special case n = 1}}{§ 6.}{Summary of the results for the number \(\nu(n)\); the special case \(n = 1\).}
To find the total number \(\nu(n)\) of zeros of \(h(\omega)\) on the polygon, counted with multiplicity, we have to add the numbers \(\nu'(n)\) determined in \Go{en-2-6-5-s2}{§ 2} and 3 to the numbers \(\nu''(n)\) just found.

For the formulas that refer to the scheme \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\) it now seems convenient to replace the summation condition \(-2\sqrt{n} < \varkappa < 2\sqrt{n}\) that we have kept so far in the formulas of \Go{en-2-6-5-s2}{§ 2} and 3 by the following:
\[-2\sqrt{n}\leqq\varkappa\leqq +2\sqrt{n}. \tag{1}\]
We must of course then define what we mean by the symbols \(\mathsf{H}\) with argument 0; for this purpose we stipulate that
\[\mathsf{H}(0) = -\frac{1}{12},\quad \mathsf{H}_{+1}(0) = \mathsf{H}_{-1}(0) = 0.\tag{2}\]

The change (1) makes no difference to formulas (3), (6), and (7) in \Go{en-2-6-5-s3}{§ 3}; only formula (8) of that section is to be replaced by
\[\nu'(n) = \frac{q(q^2-1)}{2}\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right) + \varepsilon_n\cdot\frac{q(q^2-1)}{12}.\]
To calculate \(\nu(n)\), let us add at once the corresponding amount (22) \Go{en-2-6-5-s5}{§ 5}. Taking into account the formula for the genus of the principal congruence group of level \(q\),
\[p = \frac{(q+2)(q-3)(q-5)}{24},\]
we get the following additional term for perfect squares \(n\): \NFolio{II}{655}\[\varepsilon_n\cdot\left(\frac{q(q^2-1)}{12} - \frac{q^2-1}{2}\right) = \varepsilon_n\cdot\frac{(q^2-1)(q-6)}{12} = \varepsilon_n\cdot(2p-2). \tag{3}\]

Let us now put into a table the values for the number of coincidences \(\nu(n)\) of the modular correspondence, as they result in each case from adding the two numbers \(\nu'\) and \(\nu''\):

I. \emph{\(\Delta\) relatively prime to \(q\).}

1) \(\left(\frac{-\Delta}{q}\right) = +1\),
\[\nu(n) = \frac{q-1}{2}\sum_{\varkappa\equiv\pm(a+d)}\mathsf{H}(4n-\varkappa^2) + (q-1)\left[\mathsf{X}_{\frac{a+d+\sqrt{-\Delta}}{2}} + \mathsf{X}_{\frac{a+d-\sqrt{-\Delta}}{2}}\right],\]

2) \(\left(\frac{-\Delta}{q}\right) = -1\),
\[\nu(n) = \frac{q+1}{2}\sum_{\varkappa\equiv\pm(a+d)}\mathsf{H}(4n-\varkappa^2).\]

\ShortRule
II. \emph{\(\Delta\equiv 0\), \(b\) or \(c\) relatively prime to \(q\).}

1) \(q = 4h+1\), \(\left(\frac{b}{q}\right)\) or \(\left(\frac{c}{q}\right) = +1\),
\[\nu(n) = q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}_{+1}(4n-\varkappa^2) + (q-1)\mathsf{X}_{\sqrt{n}},\]

2) \(q = 4h+1\), \(\left(\frac{b}{q}\right)\) or \(\left(\frac{c}{q}\right) = -1\),
\[\nu(n) = q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}_{-1}(4n-\varkappa^2) + (q-1)\mathsf{X}_{\sqrt{n}},\]

3) \(q = 4h+3\),
\[\nu(n) = \frac{1}{2}q\sum_{\varkappa\equiv\pm 2\sqrt{n}}\left[\mathsf{H}(4n-\varkappa^2) - \mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right)\right] + (q-1)\mathsf{X}_{\sqrt{n}}.\]

\ShortRule
III. \emph{\(\Delta\equiv 0\), \(b\) and \(c\) divisible by \(q\).}
\[\nu(n) = \frac{q(q^2-1)}{2}\sum_{\varkappa\equiv\pm 2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right) + (q^2-1)\mathsf{X}_{\sqrt{n}} + \varepsilon_n\cdot(2p-2).\]

Notice, by the way, that nowhere in what we have done so far in this chapter have we used the assumption that \(n\) must be greater than \(1\). But if we put \(n = 1\), then
\[h(\omega) = P\left(\omega, \frac{\alpha\omega+\beta}{\gamma\omega+\delta}\right), \tag{4}\]
and the modular substitution that appears here as the second \NFolio{II}{656}argument of \(P\) may be chosen in any way, except that it must not be \(\equiv 1\Mod{q}\). \emph{The number \(\nu(1)\) will then give the number of fixed points of the transformation of the surface \(F_{\frac{q(q^2-1)}{2}}\) into itself that belongs to this modular substitution.} To determine \(\nu(1)\) from what precedes, note the values of the number-theoretic functions \(\mathsf{X}\), \(\mathsf{H}\) that we need here:
\[\mathsf{X}_1 = \frac{1}{2},\quad \mathsf{H}(3) = \frac{1}{3},\quad \mathsf{H}(4) = \frac{1}{2}. \tag{5}\]
No further values of \(\mathsf{X}_\nu\) or \(\mathsf{H}\) are needed. As is easy to check, for \(n = 1\) the value \(\mathsf{X}_{\sqrt{n}} = \frac{1}{2}\) will enter the table above only in case II, while the terms \(\mathsf{X}\) under I vanish. The summation index \(\varkappa\) is restricted to the values \(0, \pm 1, \pm 2\), and we have \(-\Delta\equiv(\alpha+\delta)^2 - 4\).

Now if \(\Delta\equiv 0\), then \(\alpha+\delta\equiv\pm 2\), and we have an operation of period \(q\). For \(\nu\) we get the same result in all three situations distinguished under II:
\[\nu = \frac{q-1}{2},\quad(\alpha+\delta\equiv\pm 2). \tag{6}\]

If, on the other hand, \((\alpha+\delta)^2 - 4\) is not divisible by \(q\), then I gives
\[\nu(1) = \frac{1}{2}\left[q - \left(\frac{-\Delta}{q}\right)\right]\sum_{\varkappa\equiv\pm(\alpha+\delta)}\mathsf{H}(4-\varkappa^2). \tag{7}\]
Thus we get a nonzero \(\nu\) only if either \(\alpha+\delta\equiv 0\), \(-\Delta\equiv -4\) or \(\alpha+\delta\equiv\pm 1\), \(-\Delta\equiv -3\); the respective results are
\[\nu = \frac{1}{2}\left[q - \left(\frac{-\Delta}{q}\right)\right]2\mathsf{H}(4) = \frac{1}{2}\left[q - \left(\frac{-1}{q}\right)\right]\text{ for }\alpha+\delta\equiv 0, \tag{8}\]
\[\nu = \frac{1}{2}\left[q - \left(\frac{-\Delta}{q}\right)\right]2\mathsf{H}(3) = \frac{1}{3}\left[q - \left(\frac{-3}{q}\right)\right]\text{ for }\alpha+\delta\equiv\pm 1. \tag{9}\]
In (8) we are dealing with the substitutions of period two, and in (9) with those of period three.

All these values found for \(\nu\) are indeed in full agreement with the numbers of fixed points known from I, \Go{en-f-I-437}{p. 437} ff.

\SecHead{\SecMark{2-6-5-s7}{§ 7. The two systems of class number relations of level seven}}{§ 7.}{The two systems of class number relations of level seven.}
By equating the two expressions for the numbers \(\nu(n)\), found by function theory and by arithmetic, we now get \NFolio{II}{657}the numerical equations that we call \emph{class number relations of level \(q\)}. In setting them up we will again proceed inductively and first deal with the lowest case that concerns us here at all, namely \(q = 7\). To do this we must combine the table of the preceding section with the results of \Go{en-2-6-4-s5}{§ 5} of the preceding chapter (\Go{en-f-II-610}{p. 610} ff.).

The class number relations of level seven take their simplest form in the case of \emph{non-residues \(n\)} modulo 7, since then we have only ordinary correspondences of special valence 0; the function-theoretic count of coincidences here therefore always gives \(\nu = 2\Phi(n)\). For the arithmetic count we use either formula (I, 1) or (I, 2) from the table in the preceding section, depending on the value of \((a+d)\). Now we can get all the values of \((a+d)\) that have to be distinguished modulo 7 by putting
\[a+d\equiv\sqrt{-\pi n}\Mod{7}\tag{1}\]
and taking for \(\pi\) in turn the values 0, 1, 2, 4. We then have \(-\Delta\equiv -n(\pi+4)\), so that we must use formula (I, 2) for \(\pi\equiv 1, 2\), but formula (I, 1) for \(\pi\equiv 0, 4\).

Before actually writing down the class number relations, let us derive one more equation, for the numerical symbols \(\mathsf{X}(n)\) that concern us now. We have three of them here, namely \(\mathsf{X}_1\), \(\mathsf{X}_2\), \(\mathsf{X}_4\), and by the definition of the \(\mathsf{X}\) we have the equations
\[\begin{aligned} \mathsf{X}_1 + \mathsf{X}_2 + \mathsf{X}_4 &= \sum_{A<\sqrt{n}}A, \\ \Phi - (\mathsf{X}_1 + \mathsf{X}_2 + \mathsf{X}_4) &= \sum_{A<\sqrt{n}}D. \end{aligned}\]
So if we take up the symbol \(\Psi(n)\) again in its earlier sense (\Go{en-f-II-184}{p. 184}),
\[\Psi(n) = \sum_{A<\sqrt{n}}(D-A),\tag{2}\]
we get the identity
\[\Phi - \Psi = 2(\mathsf{X}_1 + \mathsf{X}_2 + \mathsf{X}_4), \tag{3}\]
which we will use at once. --- In writing the sums in the relations that follow, let us also allow ourselves the following minor abbreviation: \NFolio{II}{658}\[\sum_{\varkappa\equiv\pm\sqrt{-\pi n}} = \sum_{\sqrt{-\pi n}} = \sum_{\sqrt{\pi}\cdot\sqrt{-n}}. \tag{4}\]

\emph{The system of class number relations of level seven for quadratic non-residues \(n\) modulo \(7\) is now as follows:}
\[\left\{\begin{aligned} 2\sum_{\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n), \\ 2\sum_{4\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n), \\ 3\sum_{0}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) - 12\mathsf{X}_{\sqrt{-n}}(n), \\ 3\sum_{2\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) - 6\mathsf{X}_{2\sqrt{-n}}(n) - 6\mathsf{X}_{4\sqrt{-n}}(n). \end{aligned}\right. \tag{5}\]
By equation (3), the last relation can be put in the new form
\[3\sum_{2\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) = 3\Psi(n) - \Phi(n) + 6\mathsf{X}_{\sqrt{-n}}(n). \tag{6}\]

Alongside these four relations of level seven we have a further \emph{five} for \emph{quadratic residues \(n\)} modulo 7. Write here
\[a+d\equiv\sqrt{\pi n}, \Mod{7}\tag{7}\]
and again take for \(\pi\) the values 0, 1, 2, 4. Formula (I, 1) of the table is then used only for \(\pi = 1\), but formula (I, 2) for \(\pi = 0, 2\); finally, for \(\pi = 4\) we have to use both formulas (II, 3) and (III), one after the other. This last circumstance gives us one relation more than for non-residues \(n\). On the other side, for \(\pi = 0, 1, 2\) we must use formula (11) \Go{en-f-II-611}{p. 611} for the function-theoretic count, with the values \(k = 4, 2, 0\) of the cited formula corresponding to the values \(\pi = 0, 1, 2\), as is easy to check from the rules given at the time. For \(\pi = 4\), formula (II, 3) is likewise to be combined with (11) \Go{en-f-II-611}{p. 611}, taking \(k = 3\); but for \(\pi = 4\) and formula (III) we use the value for \(\nu\) given in (10) \Go{en-f-II-610}{p. 610}.

Once we work through the intermediate calculation just outlined, we have the following five equations as the \emph{system of class number relations of level seven for quadratic residues \(n\) modulo} 7: \NFolio{II}{659}\[\left\{\begin{aligned} 2\sum_{0}\mathsf{H}(4n-\varkappa^2) &= \Phi(n) + \psi(n), \\ 2\sum_{4\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n) - \psi(n), \\ 3\sum_{\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= 3\Psi(n) - \Phi(n) + 6\mathsf{X}_{\sqrt{n}}(n), \\ 7\sum_{2\sqrt{n}}\left[\mathsf{H}(4n-\varkappa^2) - \mathsf{H}\left(\frac{4n-\varkappa^2}{49}\right)\right] &= 4\Phi(n) - 12\mathsf{X}_{\sqrt{n}}(n) + 2\psi(n), \\ 84\sum_{2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{49}\right) &= \Phi(n) - 24\mathsf{X}_{\sqrt{n}}(n) - 3\psi(n). \end{aligned}\right. \tag{8}\]
In the third of these equations, incidentally, we used identity (3). The term \(\psi(n)\) is throughout the expansion function of level seven supplied by the integrals of the first kind.~---

To check relations (5), (8) on an example, let us put together the following table of initial values of \(\mathsf{H}(m)\), which we will also use later:
\[\left\{\begin{array}{c|ccccccccc} m & 3 & 4 & 7 & 8 & 11 & 12 & 15 & 16 & 19 \\ \hline \mathsf{H} & \frac{1}{3} & \frac{1}{2} & 1 & 1 & 1 & \frac{4}{3} & 2 & \frac{3}{2} & 1 \\ m & 20 & 23 & 24 & 27 & 28 & 31 & 32 & 35 & 36 \\ \hline \mathsf{H} & 2 & 3 & 2 & \frac{4}{3} & 2 & 3 & 3 & 2 & \frac{5}{2}\end{array}\right. \tag{9}\]
Now take \(n = 9\), for example. Then we use relations (8), and we have
\[\Phi(9) = 13,\quad \Psi(9) = 8,\quad \mathsf{X}_{\sqrt{9}}(9) = \frac{3}{2},\quad \psi(9) = -3.\]
The first formula (8) accordingly gives \(4\mathsf{H}(36) = \Phi(9) + \psi(9) = 10\), in agreement with table (9).~---

Equations (5) and (8) could be called the two “systems” of class number relations of level seven, as we said in the introduction to this chapter, in the sense that \emph{every} class number relation that can be reached at all by transformation of level seven must be expressible as a linear combination of relations (5) or (8). This includes, in particular, the class number relation of level one, and we will derive it, for example, in the case of a residue \(n\), by combining the five relations (8). If we write \(G_1, \ldots, G_5\) for the left-hand sides of these relations, then the combination: \NFolio{II}{660}\[42G_1 + 84G_2 + 56G_3 + 24G_4 + 2G_5\]
will give, by an easy calculation, \(168\sum\mathsf{H}(4n-\varkappa^2)\), that is, 168 times the left-hand side of the class number relation of level one (9) \Go{en-f-II-184}{p. 184}. And to confirm our assertion, the corresponding combination of the right-hand sides of (8) gives
\[\begin{aligned} 42(\Phi+\psi) + 84(\Phi-\psi) + 56(3\Psi-\Phi+6\mathsf{X}_{\sqrt{n}}) &+ 24(4\Phi-12\mathsf{X}_{\sqrt{n}}+2\psi) \\ &+ 2(\Phi-24\mathsf{X}_{\sqrt{n}}-3\psi) = 168(\Phi+\Psi), \end{aligned}\]
which is indeed 168 times the right-hand side of the class number relation of level one\Fn{The two systems of class number relations of level seven were already given in full (in somewhat different notation) by Mr. Gierster (in Mathem. Annalen, vol. 22, p. 198, 1883). This was the first case in which, as we have noted several times, Mr. Gierster arrived empirically at the correct definition of the number-theoretic function denoted in the text by \(\psi(n)\). The derivation of the relations of level seven followed in the text was given by Mr. Hurwitz in vol. 25 of Mathem. Annalen (1884).}.

\SecHead{\SecMark{2-6-5-s8}{§ 8. General setup for the class number relations of level q}}{§ 8.}{General setup for the class number relations of level \(q\).}
To set up at least the relations for a general prime level \(q\), we must go back to the convention on \Go{en-f-II-620}{p. 620} concerning the congruence of the systems of representatives of level \(q\). If \(n\) and \(n'\) are two degrees of transformation with the same quadratic character modulo \(q\), then the two schemes \(\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\), \(\begin{pmatrix} a', & b' \\ c', & d' \end{pmatrix}\) on which the systems of representatives are to be based must be congruent to each other in the sense of that convention. In particular, we then have the congruence
\[\frac{(a'+d')^2}{n'}\equiv\frac{(a+d)^2}{n}, \Mod{q}, \tag{1}\]
and if we call the common value of the left- and right-hand sides of this congruence \(\pi\), say, then (1) gives
\[a+d\equiv\sqrt{n\pi},\quad a'+d'\equiv\sqrt{n'\pi}, \Mod{q}. \tag{2}\]

Let us again take first the simpler case of quadratic \emph{non-residues \(n\).} Here we have to identify the number \(\pi\) in turn with 0 and with the \(\frac{1}{2}(q-1)\) non-residues modulo \(q\), so there are \(\frac{1}{2}(q+1)\) values of \(\pi\) to consider in all. The value \(\pi\equiv 4\) is not among them, and for that very reason \(-\Delta\equiv n(\pi-4)\) \NFolio{II}{661}will be relatively prime to \(q\), so only case I of the table in \Go{en-2-6-5-s6}{§ 6} applies. To be more precise, let \(\pi_1\) denote any number \(\pi\) for which \(\pi-4\) is a quadratic residue modulo \(q\), and \(\pi_2\) any for which \((\pi-4)\) is a non-residue. For the arithmetic expression for \(\nu(n)\) we then use formula (I, 2) of the table in \Go{en-2-6-5-s6}{§ 6} for a number \(\pi_1\), and formula (I, 1) for a number \(\pi_2\).

Specifying the number \(\pi\) restricts the scheme of the system of representatives, but does not yet determine it uniquely. So to apply the function-theoretic count on \Go{en-f-II-633}{p. 633} we must select a single scheme from among those belonging to this \(\pi\). Since we choose the systems of representatives for all non-residues \(n\) to be congruent to this scheme, formula (9) \Go{en-f-II-633}{p. 633} gives a result for the function-theoretic count of \(\nu(n)\) that we write in the form
\[\nu(n) = 2\Phi(n) + t_{\pi,1}\chi_1(n) + \cdots + t_{\pi,\mu}\chi_\mu(n).\]
The important point is that any other choice among the schemes belonging to \(\pi\) must lead back to this very system of integers \(t_{\pi,i}\); for the arithmetic expression for \(\nu(n)\) is independent of the choice, and there can be no linear identity between \(\chi_1(n), \ldots, \chi_\mu(n)\) that holds for \emph{all} non-residues \(n\). \emph{Thus for non-residues \(n\) we have only \(\frac{q+1}{2}\) distinct systems of numbers \(t_{\pi,i}\) in all}, not the \(\frac{q(q^2-1)}{2}\) that we had to assume at first in the preceding chapter.

\emph{Putting these results together, we readily get the following setups for the \(\frac{q+1}{2}\) class number relations of level \(q\) for quadratic non-residues \(n\):}
\[\left\{\begin{aligned} \frac{q+1}{2}\sum_{\sqrt{\pi_1n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) + t_{\pi_1,1}\chi_1(n) + \cdots + t_{\pi_1,\mu}\chi_\mu(n), \\ \frac{q-1}{2}\sum_{\sqrt{\pi_2n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) + t_{\pi_2,1}\chi_1(n) + \cdots + t_{\pi_2,\mu}\chi_\mu(n) \\ &-(q-1)[\mathsf{X}_{\frac{1}{2}\sqrt{\pi_2n}+\frac{1}{2}\sqrt{n(\pi_2-4)}}(n) + \mathsf{X}_{\frac{1}{2}\sqrt{\pi_2n}-\frac{1}{2}\sqrt{n(\pi_2-4)}}(n)]. \end{aligned}\right. \tag{3}\]
On the left-hand sides of these equations we have used the abbreviated notation for the summation conditions introduced in (4) \Go{en-2-6-5-s7}{§ 7}.

The system of class number relations of level \(q\) takes a somewhat more varied form for the quadratic \emph{residues \(n\)} modulo \(q\). Here \NFolio{II}{662}we start exactly as before, putting
\[a+d\equiv\sqrt{\pi n},\quad -\Delta\equiv n(\pi-4), \Mod{q},\]
and we now have to take \(\pi\) in turn to be 0 and each of the \(\frac{1}{2}(q-1)\) residues modulo \(q\). Excluding the value \(\pi\equiv 4\) for the moment, let us denote the \(\frac{1}{2}(q-1)\) remaining values of \(\pi\) by \(\pi_1\) or \(\pi_2\) according as \((\pi-4)\) is a non-residue or a residue modulo \(q\). From these values of \(\pi\) we then get \(\frac{1}{2}(q-1)\) class number relations of the first two types to be given under (4). For \(\pi\equiv 4\), \(\Delta\) is divisible by \(q\), and cases (II) and (III) of the table in \Go{en-2-6-5-s6}{§ 6} now apply. First, case (III) gives a relation for all \(n\), which appears third under (4). Case (II), on the other hand, requires us to distinguish whether \(q = 4h+1\) or \(4h+3\), and the formulas that follow shortly under (5) and (6) concern this distinction. For the integer coefficients \(s\), the remarks we made about the \(t\) for non-residues \(n\) apply in just the same way; \emph{there are \(\frac{q+5}{2}\) or \(\frac{q+3}{2}\) distinct systems of numbers \(s\) according as \(q = 4h+1\) or \(= 4h+3\).}

\emph{The system of class number relations of level \(q\) for quadratic residues \(n\) is therefore as follows:}

I. \emph{\(\frac{q+1}{2}\) relations that exist for all \(n\):}
\[\left\{\begin{aligned} \frac{q+1}{2}\cdot\sum_{\sqrt{\pi_1n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) + s_{\pi_1,1}\psi_1(n) + \cdots + s_{\pi_1,\lambda}\psi_\lambda(n), \\ \frac{q-1}{2}\cdot\sum_{\sqrt{\pi_2n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n) + s_{\pi_2,1}\psi_1(n) + \cdots + s_{\pi_2,\lambda}\psi_\lambda(n) \\ &-(q-1)[\mathsf{X}_{\frac{1}{2}\sqrt{\pi_2n}+\frac{1}{2}\sqrt{n(\pi_2-4)}}(n) + \mathsf{X}_{\frac{1}{2}\sqrt{\pi_2n}-\frac{1}{2}\sqrt{n(\pi_2-4)}}(n)], \\ \frac{q(q^2-1)}{2}\cdot\sum_{2\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right) &= 2\Phi(n) - (q^2-1)\mathsf{X}_{\sqrt{n}}(n) \\ &+ s_1\psi_1(n) + \cdots + s_\lambda\psi_\lambda(n). \end{aligned}\right. \tag{4}\]

II. \emph{Two relations that occur only for \(q = 4h+1\):}
\[\left\{\begin{aligned} q\cdot\sum_{2\sqrt{n}}\mathsf{H}_{+1}(4n-\varkappa^2) &= 2\Phi(n) - (q-1)\mathsf{X}_{\sqrt{n}}(n) \\ &+ s_1^{(+1)}\psi_1(n) + \cdots + s_\lambda^{(+1)}\psi_\lambda(n), \\ q\cdot\sum_{2\sqrt{n}}\mathsf{H}_{-1}(4n-\varkappa^2) &= 2\Phi(n) - (q-1)\mathsf{X}_{\sqrt{n}}(n) \\ &+ s_1^{(-1)}\psi_1(n) + \cdots + s_\lambda^{(-1)}\psi_\lambda(n). \end{aligned}\right. \tag{5}\]

\NFolio{II}{663}III. \emph{One relation that occurs only for \(q = 4h-1\):}
\[\begin{aligned} \frac{1}{2}q\cdot\sum_{2\sqrt{n}}\left[\mathsf{H}(4n-\varkappa^2) - \mathsf{H}\left(\frac{4n-\varkappa^2}{q^2}\right)\right] &= 2\Phi(n) - (q-1)\mathsf{X}_{\sqrt{n}}(n) \\ &+ s_1^{(0)}\psi_1(n) + \cdots + s_\lambda^{(0)}\psi_\lambda(n). \end{aligned} \tag{6}\]
We have kept the distinct systems of coefficients \(s\) apart here by using subscripts or superscripts throughout.

One can now actually determine the coefficients \(s\) or \(t\) of a particular class number relation by substituting \(\lambda\) or \(\mu\) particular values of \(n\) in the relation in question and solving the resulting system of equations for the \(s\) or the \(t\). We will now carry this out for the example \(q = 11\).

\SecHead{\SecMark{2-6-5-s9}{§ 9. The two systems of class number relations of level eleven in their final form}}{§ 9.}{The two systems of class number relations of level eleven in their final form.}
By the rules of the preceding section, for \(q = 11\) we have \emph{six} class number relations for non-residues \(n\) and \emph{seven} for residues; the two expansion functions of level eleven \(\chi_1(n)\), \(\chi_2(n)\) come into play in the former relations, and the three functions \(\psi_1(n)\), \(\psi_2(n)\), \(\psi_3(n)\) in the latter.

To begin again with \emph{non-residues \(n\)}, in their case we have to identify the number denoted by \(\pi\) in the preceding section with 0, 2, 6, 7, 8, 10 in turn. In particular, for \(\pi_1\) and \(\pi_2\) we have
\[\pi_1\equiv 2, 7, 8\text{ and }\pi_2\equiv 0, 6, 10, \Mod{11}. \tag{1}\]
If we take \(\pi_1\equiv 2\), for example, then (3) \Go{en-2-6-5-s8}{§ 8} gives
\[6\sum_{3\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) = 2\Phi(n) + t_1\chi_1(n) + t_2\chi_2(n). \tag{2}\]
Substitute \(n = 2\) and \(n = 6\) in turn in this equation. With the help of the table on \Go{en-f-II-616}{p. 616} we get the two equations
\[12\mathsf{H}(4) = 6 = 6 - t_2,\quad 12\mathsf{H}(23) = 36 = 24 + t_1\FnM;\]\FnT{For the values of \(\mathsf{H}\) see (9) p. 659.}
they give \(t_1 = 12\), \(t_2 = 0\). This completely determines the setup (2), and the relation we have found is now easily checked by substituting further particular values \(n = 7, 8, \cdots\). --- Checks \NFolio{II}{664}like the one just suggested can of course be made each time as we determine the remaining relations.

Without going through any more intermediate calculations, let us now give \emph{the system of class number relations of level eleven for any non-residue \(n\)}; \emph{we find:}
\[\left\{\begin{aligned} 3\sum_{3\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)+6\chi_1(n), \\ 3\sum_{5\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)+3\chi_2(n), \\ 3\sum_{9\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)+3\chi_2(n), \\ 5\sum_{0}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n)-20\mathsf{X}_{\sqrt{-n}}(n)-4\chi_1(n)-4\chi_2(n), \\ 5\sum_{\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n)-10\mathsf{X}_{3\sqrt{-n}}(n)-10\mathsf{X}_{4\sqrt{-n}}(n) \\ &\quad -4\chi_1(n)-4\chi_2(n), \\ 5\sum_{4\sqrt{-n}}\mathsf{H}(4n-\varkappa^2) &= 2\Phi(n)-10\mathsf{X}_{5\sqrt{-n}}(n)-10\mathsf{X}_{9\sqrt{-n}}(n) \\ &\quad -4\chi_1(n)-4\chi_2(n). \end{aligned}\right. \tag{3}\]
If we want to derive the class number relation of level one by combining these equations, we still have to use the identity
\[2(\mathsf{X}_1+\mathsf{X}_3+\mathsf{X}_9+\mathsf{X}_5+\mathsf{X}_4)=\Phi-\Psi, \tag{4}\]
which is exactly analogous to relation (3) \Go{en-f-II-657}{p. 657} for level seven. With this, the combination
\[10G_1+10G_2+10G_3+3G_4+6G_5+6G_6\]
leads to the class number relation of level one, as is easy to calculate; here \(G_1\), \(G_2\), \(\ldots\) stand for equations (3) in order.

To derive the seven relations that occur for \emph{residues \(n\)}, we have to set \(\pi\) equal in turn to 0, 1, 3, 9, 5, 4; more precisely, we have
\[\pi_1\equiv 0, 1, 3, \text{ and } \pi_2\equiv 9, 5, \Mod{11}. \tag{5}\]
To the \(\pi_1\) belong three relations of the first type in (4) \Go{en-2-6-5-s8}{§ 8}, but to the \(\pi_2\) two of the second type in (4) \Go{en-2-6-5-s8}{§ 8}. Next we still have to take \(\pi=4\), and for this value we have the single relation \NFolio{II}{665}(6) \Go{en-2-6-5-s8}{§ 8} as well as the third relation in (4) \Go{en-2-6-5-s8}{§ 8}. Without spending any more time on the intermediate calculations, \emph{we give at once the complete system of class number relations of level eleven for residues \(n\) modulo \(11\):}
\[\left\{\begin{aligned} 3\sum_{0}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)+\psi_1(n)+3\psi_2(n), \\ 3\sum_{\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)-\psi_1(n)+3\psi_3(n), \\ 3\sum_{5\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)+\psi_1(n)+3\psi_3(n), \\ \frac{5}{2}\sum_{3\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)-5\mathsf{X}_{5\sqrt{n}}(n)-5\mathsf{X}_{9\sqrt{n}}(n) \\ &\quad -\psi_2(n)-2\psi_3(n), \\ \frac{5}{2}\sum_{4\sqrt{n}}\mathsf{H}(4n-\varkappa^2) &= \Phi(n)-5\mathsf{X}_{3\sqrt{n}}(n)-5\mathsf{X}_{4\sqrt{n}}(n) \\ &\quad -\psi_2(n)-2\psi_3(n), \\ 330\sum_{9\sqrt{n}}\mathsf{H}\left(\frac{4n-\varkappa^2}{121}\right) &= \Phi(n)-60\mathsf{X}_{\sqrt{n}}(n)+5\psi_1(n) \\ &\quad -21\psi_2(n)-12\psi_3(n), \\ \frac{11}{2}\sum_{9\sqrt{n}}\left[\mathsf{H}(4n-\varkappa^2)-\mathsf{H}\left(\frac{4n-\varkappa^2}{121}\right)\right] &= 2\Phi(n)-10\mathsf{X}_{\sqrt{n}}(n) \\ &\quad -\psi_1(n)+2\psi_2(n)-2\psi_3(n). \end{aligned}\right. \tag{6}\]

The combination that leads here to the class number relation of level one is
\[55G_1+110G_2+110G_3+132G_4+132G_5+G_6+60G_7\]
\Fn{Of the class number relations of level eleven, Mr. Gierster (Math. Ann., vol. 22) was able to derive \emph{one} for residues \(n\) and likewise \emph{one} for non-residues by studying the Hauptmoduln. These are combinations of the relations of the text in which no symbols \(\psi\) or \(\chi\) occur. Mr. Gierster also gives, as probably holding, another relation of level eleven in which the function \(\psi_1\) appears. The complete system of our relations was communicated without proof by Mr. Hurwitz in the Leipziger Berichten of Dec. 15, 1884. The notation in the text has been slightly changed from the notation there.}.

\ShortRule
As for composite levels, which we will not treat any further, let us mention here Hurwitz's work on \(q=8\) \NFolio{II}{666}(in Crelle's Journ., vol. 99, 1885), which follows on an investigation by Kronecker already mentioned in passing (in the Berliner Monatsber. of April 19, 1875). The class number relations of level eight are found there, however, in quite a different way, namely by analytically transforming the series expansions for certain cubic combinations of the values of \(\vartheta\) at zero, \(\vartheta_0\), \(\vartheta_2\), \(\vartheta_3\). By their nature these arguments lie outside our present account.

\clearpage
\UnitStart{2-6-6}{3}{VI, 6. On the algebraic representation of modular correspondences}{4}
\NFolio{II}{667}\ChapNo{Chapter 6.}\ChapTitle{On the algebraic representation of modular correspondences.}
In the second chapter of the present part, we kept putting off the task of actually representing algebraic correspondences on a Riemann surface \(F_n\) by \emph{algebraic} means. Indeed, the algebraic functions \(F(x, y | \xi, \eta)\) of four points of the surface, with which we worked throughout, were defined there, at that stage, only by means of the transcendental prime form. But these transcendental representations did not yet make explicit the actual algebraic law underlying each correspondence. We will therefore now specify each point of the surface by means of a definite choice of a system of algebraic functions or forms, and then look for the \emph{algebraic relations between these particular functions at any two corresponding points of the surface}.

After some general remarks on this question in the first few sections, we will go straight to the algebraic representation of modular correspondences. But we will limit our inquiry from the outset, taking up only a few especially natural classes of modular correspondences. In fact, we will consider explicitly only \(\Gamma_{168}\) of level seven and the normal groups \(\Gamma_{96}\) and \(\Gamma_{384}\) of levels 8 and 16.

For \(\Gamma_{168}\), the “simplicity” of the group \(G_{168}\) makes everything as clear as it can be, so that \(\Gamma_{168}\) is the most suitable example for illustrating the points that arise in representing modular correspondences algebraically. In treating it in a little more detail, we are thus brought back, here at the end of the second volume, to the very algebraic configuration \(F_{168}\) of genus \(p=3\) whose detailed theory brought vol. I to a close.

Historically, the two groups \(\Gamma_{96}\) and \(\Gamma_{384}\) are the most interesting for \NFolio{II}{668}the new questions before us. For if we use the systems of moduli \(\sqrt{k}\), \(\sqrt{k'}\) and \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\), respectively, to specify each point of the surface algebraically, the relations between any two corresponding points of the surface will give precisely those \emph{irrational modular equations} that we dwelt on at length above, \Go{en-f-II-154}{p. 154} ff. As we said then, these relations in the theory of transformations are the subject not only of the earlier work of Legendre, Jacobi, and Gützlaff but in particular of the more recent work of Schröter, Krause, and others. Since we are dealing here, then, with a subject that has been much studied, it must be of general interest \emph{that our theory of modular correspondences gave a natural explanation of what these irrational forms of Jacobi's modular equations really are,} as we discussed on \Go{en-f-II-156}{p. 156}\Fn{Cf. the often cited program note by Klein, \emph{Zur Theorie der elliptischen Modulfunctionen,} Math. Ann. vol. 17 (1879), and the note by Hurwitz, also mentioned before in passing, \emph{Zur Theorie der Modulargleichungen,} Göttinger Nachrichten of 1883.}. --- But we can also go the other way: with the algebraic means we will have at hand, we can take the normal groups \(\Gamma_{96}\), \(\Gamma_{384}\) as a starting point for a \emph{systematic treatment of Jacobi's irrational modular equations}. Mr. E. Fiedler\Fn{\emph{Über eine besondere Classe irrationaler Modulargleichungen der elliptischen Functionen,} printed in the Vierteljahrsschrift der Züricher Naturforschenden Gesellschaft, vol. 30.} took up this task for \(\Gamma_{384}\) in his substantial Leipzig dissertation (of 1885). We will cite many individual results from it as we go on, though for all questions of principle, as we have said, we prefer to start from the group \(\Gamma_{168}\).~---

\SecHead{\SecMark{2-6-6-s1}{§ 1. Representation of an algebraic function of two points x, y of the surface by algebraic functions of x or y alone}}{§ 1.}{Representation of an algebraic function of two points \(x\), \(y\) of the surface by algebraic functions of \(x\) or \(y\) alone.}
In each function \(F(x, y | \xi, \eta)\) we took the two points \(\xi\) and \(\eta\) to be arbitrary but fixed, so that \(F\) is now to be considered a function of just the two points \(x\), \(y\). We will write it in this sense as \(F(x, y)\) and suppose that with \(y\) fixed, \(F(x, y)\) is an \(m\)-valent algebraic function of \(x\), while with \(x\) fixed it is a \(\mu\)-valent algebraic function of \(y\). In view of the use we have to make of \(F(x, y)\), \NFolio{II}{669}we now make the very restrictive assumption that the points of discontinuity of \(F\) as a function of \(x\) do not depend on the particular position of \(y\), and that they lie, say, at \(\xi_1, \ldots, \xi_m\). Similarly, the points of discontinuity of \(F\) as a function of \(y\) are to lie at \(\eta_1, \ldots, \eta_\mu\), independently of the particular value of \(x\). We make no further assumptions about \(F\), and we will see later that the conditions we have set on \(F(x, y)\) do in fact hold for the functions \(F\) of correspondence theory, at least in certain cases that we will specify.

To set about representing the function \(F\) on the surface, which depends algebraically on \(x\) and \(y\), we go back to the Riemann–Roch theorem. By this theorem, with \(y\) fixed, the function \(F(x, y)\) can be expressed homogeneously and linearly, with coefficients independent of \(x\), in terms of \((m-p+\tau+1)\) particular functions, each of which is \(m\)-valent and becomes discontinuous at the \(m\) points \(\xi_1, \ldots, \xi_m\). But it may be that to represent our particular function \(F(x, y)\) we do not need all
\[m-p+\tau+1\]
linearly independent algebraic functions with points of discontinuity \(\xi_1, \ldots, \xi_m\). In that case we take the number of functions actually needed as small as possible. Suppose we can just manage with the \(s\) functions \(\psi_1(x), \ldots, \psi_s(x)\), so that
\[s\leqq m-p+\tau+1.\tag{1}\]
Thanks to our assumption that the position of the points of discontinuity \(\xi_1, \ldots, \xi_m\) is independent of the particular value of \(y\), we thus have for every \(y\) a representation of our function \(F\) of \(x\):
\[F(x, y)=c_1\psi_1(x)+c_2\psi_2(x)+\cdots+c_s\psi_s(x),\tag{2}\]
\emph{where the \(\psi_i(x)\) are the functions of \(x\) alone already mentioned, while the \(c_1, \ldots, c_s\) will depend only on \(y\).}

We see at once that \(c_1, \ldots, c_s\) must be algebraic functions of the point \(y\). But to calculate the \(c\) explicitly as such from (2), we substitute in this equation successively for \(x\) the \(s\) particular points \(x_1, \ldots, x_s\), chosen with no restriction except that the determinant of order \(s\), \(|\psi_k(x_i)|\), is nonzero. This condition is easily met, since \NFolio{II}{670}\(\psi_1(x), \ldots, \psi_s(x)\) form a linearly independent system of functions on the surface. We can now solve the \(s\) equations
\[F(x_i, y)=c_1\psi_1(x_i)+c_2\psi_2(x_i)+\cdots+c_s\psi_s(x_i)\]
for the unknowns \(c_1, \ldots, c_s\), and thus express them explicitly as functions of \(y\) alone, with \(\eta_1,\penalty300  \eta_2,\penalty300  \ldots,\penalty300  \eta_\mu\) clearly serving as their points of discontinuity. Setting \(c_k=\chi_k(y)\), \emph{we have for \(F(x, y)\) the representation}
\[F(x, y)=\psi_1(x)\chi_1(y)+\psi_2(x)\chi_2(y)+\cdots+\psi_s(x)\chi_s(y)\tag{3}\]
\emph{in terms of the functions \(\psi_k(x)\) of \(x\) alone and \(\chi_k(y)\) of \(y\) alone.}

Notice that in formula (3) the \(s\) functions \(\chi(y)\) must also be linearly independent of one another. For if, say, \(\chi_s\) were a linear combination of the preceding \((s-1)\) functions, we could clearly have made do with just \((s-1)\) functions \(\psi\) in formula (2) as well, contrary to our assumption. This being so, we would necessarily have arrived at the same integer \(s\) if we had begun with the \(\chi_k(y)\) instead of the \(\psi_k(x)\). \emph{The integer \(s\) is thus uniquely assigned to our function \(F(x, y)\) and gives a distinctive characteristic of this function of two points of the surface;} of course, both conditions now hold at once:
\[\left\{\begin{aligned} s &\leqq m-p+\tau+1, \\ s &\leqq \mu-p+\tau'+1, \end{aligned}\right. \tag{4}\]
where \(\tau\) is the number of linearly independent forms \(\varphi\) that vanish simultaneously at the \(m\) points \(\xi_1, \ldots, \xi_m\), while \(\tau'\) has the same meaning for \(\eta_1, \ldots, \eta_\mu\)\Fn{For what we have done so far, cf. Clebsch-Lindemann, \emph{Vorlesungen über Geometrie,} vol. I, fourth division, ch. VIII.}.~---

We will now express the \(\psi_k(x)\), \(\chi_k(y)\) in terms of particular algebraic functions or algebraic forms chosen on the surface, following the rules for this in the first chapter of the present part. As on \Go{en-f-II-488}{p. 488}, we can first write \(\psi_1(x)\) as the quotient
\[\psi_1(x)=\frac{G_1^{(\nu)}(x_1, x_2)}{G_0^{(\nu)}(x_1, x_2)}\tag{5}\]
of two integral algebraic forms of the same dimension \(\nu\). Among the \(n\nu\) zeros of \(G_0\) on \(F_n\) we will find, in particular, the \(m\) points \(\xi_1, \ldots, \xi_m\), so that \(n\nu\geqq m\). \NFolio{II}{671}If the inequality is strict, let the \((n\nu-m)\) further zeros of \(G_0\) be called, say, \(\xi_{m+1}, \ldots, \xi_{n\nu}\). Alongside \(G_0\) and \(G_1\) we then introduce the \((s-1)\) further integral forms
\[G_i^{(\nu)}(x_1, x_2)=\psi_i(x)\cdot G_0^{(\nu)}(x_1, x_2)\tag{6}\]
for \(i=2, \cdots, s\). --- We proceed in the same way with the \(\chi(y)\), for which we may be led to integral forms of dimension \(\nu'\); to distinguish them from the forms in (6), we denote them by \(H_0(y_1,\penalty300  y_2),\penalty300  \ldots,\penalty300  H_s(y_1,\penalty300  y_2)\).~---

Now introduce \emph{the integral algebraic form depending on two points \(x\) and \(y\) of \(F_n\):}
\[\Phi(x_1, x_2 | y_1, y_2)=F(x, y)\cdot G_0(x_1, x_2)\cdot H_0(y_1, y_2).\tag{7}\]
It will have dimension \(\nu\) in the first set of variables and \(\nu'\) in the second. It will nowhere become infinite on the surface, and in its vanishing it will have, to begin with, the same behavior as \(F(x, y)\). In addition, as a function of \(x\) it will have the \((n\nu-m)\) fixed (i.e., independent of \(y\)) zeros \(\xi_{m+1}, \ldots, \xi_{n\nu}\), and as a function of \(y\) it will have a certain set of \((n\nu'-\mu)\) fixed zeros \(\eta_{\mu+1}, \ldots, \eta_{n\nu'}\). \emph{For the form \(\Phi\) thus constructed, the preceding argument gives at once the representation}
\[\Phi(x_i | y_i)=G_1H_1+G_2H_2+\cdots+G_sH_s. \tag{8}\]
To express the individual forms \(G\), \(H\), we could now use the general rules given earlier for this purpose (\Go{en-f-II-489}{p. 489}). We would therefore first have to choose a minimal basis of integral forms on the surface \(F_n\), so as to express each individual form \(G\), \(H\) in terms of it in the familiar form.

The argument for representing \(F(x, y)\) is quite analogous if we want to use the theory of ternary forms based on a plane curve \(C_n\). For simplicity, though, we assume at once that the base curve \(C_n\) is nonsingular, an assumption that also underlies the general discussion on \Go{en-f-II-497}{p. 497} ff.; only this special case will be used later.

Here is how we proceed. On \(C_n\) we again first express \(\psi_1(x)\) as the quotient of two integral forms
\[\psi_1(x)=\frac{g_1^{(\nu)}(x_1, x_2, x_3)}{g_0^{(\nu)}(x_1, x_2, x_3)}\tag{9}\]
of dimension \(\nu\), taking this integer \(\nu\), of course, as \NFolio{II}{672}small as possible. The “curve” \(g_0(x_i)=0\) will then cut out on \(C_n\) first the \(m\) points \(\xi_1, \ldots, \xi_m\), and in addition \((\nu n-m)\) further points \(\xi_{m+1}, \ldots, \xi_{n\nu}\). Of course, the especially simple case \(n\nu=m\) can also occur, when there will be no intersections of \(C_n\) with \(g_0=0\) beyond \(\xi_1, \ldots, \xi_m\). Alongside \(g_0\), \(g_1\), we now have the further integral forms \(g_0\psi_2, \ldots, g_0\psi_s\) on \(C_n\), which by \Go{en-f-II-501}{p. 501} are again integral homogeneous combinations of dimension \(\nu\) of \(x_1\), \(x_2\), \(x_3\); we denote them by \(g_2, \ldots, g_s\). We treat the \(\chi(y)\) in the same way, taking the “curve” \(h_0(y_i)=0\) of order \(\nu'\) in particular to cut out on \(C_n\), besides the \(\mu\) points \(\eta_1, \ldots, \eta_\mu\), the \((n\nu'-\mu)\) further points \(\eta_{\mu+1}, \ldots, \eta_{n\nu'}\). By analogy with (7), we then \emph{construct the integral biternary form of dimensions \(\nu\) and \(\nu'\) in the two sets of variables:}
\[\Phi(x_1, x_2, x_3 | y_1, y_2, y_3)=F(x, y)\cdot g_0(x_i)h_0(y_i),\tag{10}\]
\emph{and thus have for this form the explicit representation}
\[\Phi(x_i | y_i)=g_1(x_i)h_1(y_i)+g_2(x_i)h_2(y_i)+\cdots+g_s(x_i)h_s(y_i)\tag{11}\]
\emph{in integral rational form in terms of the \(x_i\) and \(y_i\).} Of course, with the point \(y\) or \(x\) of \(C_n\) fixed, \(\Phi=0\) is the equation of an algebraic curve of order \(\nu\) or \(\nu'\), with the \(x_i\) as the variable coordinates in the one case and the \(y_i\) in the other. For the intersection of this curve with the base curve \(C_n\), we have the result: \emph{With \(y\) fixed, the curve \(\Phi=0\) cuts out on \(C_n\) first the zeros of \(F(x, y)\), considered for this point \(y\) as a function of \(x\), and in addition it cuts out \((n\nu-m)\) fixed points, that is, points independent of \(y\).} (Since we have chosen \(\nu\) to be as small as possible, these additional zeros cannot, incidentally, be reduced in number by taking out of the \(g_k(x_i)\) a common factor rational in the \(x_i\).) \emph{Similarly, with \(x\) fixed and \(\Phi=0\) read as an equation in the \(y_i\), it again cuts out first the corresponding zeros of \(F\), and in addition the \((n\nu'-\mu)\) points \(\eta_{\mu+1}, \ldots,\) whose positions are independent of \(x\).}

Of course, we could also use the theory of forms based on a space curve in \(R_3\), \(R_4\), and so on, to express the right-hand side of (3) explicitly. But we will have no use for such considerations later, so we need not go into them further here.

\NFolio{II}{673}\SecHead{\SecMark{2-6-6-s2}{§ 2. On the representation of algebraic correspondences by algebraic equations}}{§ 2.}{On the representation of algebraic correspondences by algebraic equations\Fn{For this, see § 9 of Hurwitz's paper on algebraic correspondences and the correspondence principle, which also served as the basis for ch. 2.}.}
Among the functions \(F(x, y | \xi, \eta)\) of correspondence theory, only those \(F\) that occur \emph{for ordinary correspondences of positive valence} satisfy the assumptions made about \(F\) in the previous section; correspondences of valence zero are to be counted here among those of positive valence. Indeed, look at the transcendental representation of \(F\) and you will see that the points of discontinuity of \(F\), taken as a function of \(x\), are by no means independent of \(y\), either for singular correspondences or for correspondences of negative valence. So the essential assumption of the argument in the previous section fails here. We will therefore deal first only with correspondences of valence \(w\geqq 0\), and to represent them we will use at once the theory of ternary forms based on a nonsingular plane \(C_n\), since only this case will come up later.

By rules (10), (11) of the preceding section, \emph{an \(\alpha\)-\(\beta\)-valued correspondence of zero or positive valence} can always be represented by setting a biternary integral rational form \(\Phi(x_1,\penalty300  x_2,\penalty300  x_3 | y_1,\penalty300  y_2,\penalty300  y_3)\) equal to zero, the form being homogeneous of dimensions \(\nu\) and \(\nu'\) in the respective sets of variables. In light of what we did on \Go{en-f-II-537}{p. 537}, we have the following result for the intersection of the base curve with the configuration obtained by setting \(\Phi\) equal to zero: \emph{With a point \(x\) of the base curve fixed, the curve given by \(\Phi(x, y)=0\) in the \(y\) cuts out on the base curve:}

1) \emph{the \(\alpha\) points \(y\) corresponding to \(x\),}

2) \emph{the point \(x\) itself, counted \(w\) times, where \(w\) denotes the valence,}

3) \emph{certain \(\delta'\) fixed points, independent of \(x\).} The last number \(\delta'\) can then be calculated from the equation
\[n\nu'=\alpha+w+\delta'.\tag{1}\]
On the other hand, we have: \emph{With a point \(y\) of the base curve \(C_n\) fixed, the curve given by \(\Phi(x, y)=0\) in the \(x\) cuts out on \(C_n\):}

1) \emph{the \(\beta\) points \(x\) corresponding to the point \(y\),}

2) \emph{the point \(y\) itself, counted \(w\) times,}

3) \emph{certain \(\delta\) fixed points, that is, points independent of \(y\).} \NFolio{II}{674}For the number \(\delta\) we can then write the following equation, in analogy with formula (1):
\[n\nu=\beta+w+\delta. \tag{2}\]

The choice of the \(\delta\) and \(\delta'\) fixed points of intersection is, to a certain extent, arbitrary, both in number and in position. In this respect the considerations of the previous section give the following. For any \emph{particular} point \(y\) of \(C_n\), draw through the \(\beta\) corresponding points \(x\) a curve that also meets \(C_n\) at \(y\) itself with multiplicity \(w\). If its order \(\nu\) is high enough, such a curve \(C_\nu\) can always be chosen in many ways. Any particular \(C_\nu\) we choose will then cut out a further \(\delta\) points on \(C_n\), where in a special case we may of course have \(\delta=0\). But in any case these \(\delta\) points can also serve as fixed additional points for \emph{all the other \(y\)}; for in the previous section, once a single one of the forms \(g_0,\penalty300  g_1,\penalty300  \ldots,\penalty300  g_s\) was fixed, all the others were clearly uniquely determined. --- Quite independently of how we may have fixed the \(\delta\) points just mentioned, we now choose the number and positions of the second set of \(\delta'\) additional points by taking, for a particular \(x\), any \(C_{\nu'}\) that cuts out the \(\alpha\) corresponding points on \(C_n\) and also meets the base curve at the point \(x\) itself with multiplicity \(w\). We will carry this argument through in detail in examples below.

To make it possible to represent correspondences of negative valence and singular correspondences algebraically, we can use, as we will explain here in passing, the solution of the \emph{inversion problem}. Let an entirely arbitrary correspondence on our Riemann surface be given, and let the \(p\) integral relations belonging to it be given by
\[\sum_{r=1}^{\alpha}j_i(y_r)=\sum_{k=1}^{p}\pi_{ik}j_k(x)+c_i, \tag{3}\]
with no further information, then, about the \(\pi_{ik}\) or \(c_i\). Now set up a first system of \(p\) equations:
\[\sum_{l=1}^{p}j_i(y_l^{(1)})=-\sum_{k=1}^{p}\pi_{ik}j_k(x)-w_1j_i(x)+d_i, \tag{4}\]
where \(w_1\) is to be a positive integer or zero, and \(d_1, \ldots, d_p\) denote constants. Since the inversion problem can be solved, for each point \(x\) we can specify from (4) a system of \(p\) corresponding points \(y_1^{(1)}, \ldots, y_p^{(1)}\). In particular, let us choose the \NFolio{II}{675}constants \(d_i\) so that we do not happen to fall into the indeterminate case of the inversion problem. In just the same way we now set up a second system of \(p\) equations:
\[\sum_{l=1}^{p}j_i(y_l^{(2)})=-\sum_{k=1}^{p}\pi_{ik}j_k(x)-w_2j_i(x)+e_i,\tag{5}\]
where \(w_2\) is again an integer \(\geqq 0\), and the same remark applies to the constants \(e_i\) as to the \(d_i\). Moreover, let us choose these constants so that it is not the case for every \(x\) that a point from the set \(y_1^{(1)}, \ldots, y_p^{(1)}\) also occurs in the other set \(y_1^{(2)}, \ldots, y_p^{(2)}\).

Here is how we apply this construction to our problem of representing the correspondence belonging to (3) by algebraic equations. Combining equations (3) and (4) in one case and (3) and (5) in the other, we get the two new relations
\[\sum_{r=1}^{\alpha}j_i(y_r)+\sum_{l=1}^{p}j_i(y_l^{(1)})=-w_1j_i(x)+c_i+d_i \tag{6}\]
and
\[\sum_{r=1}^{\alpha}j_i(y_r)+\sum_{l=1}^{p}j_i(y_l^{(2)})=-w_2j_i(x)+c_i+e_i, \tag{7}\]
each of which stands for a total of \(p\) integral relations as \(i=1,\penalty300  2,\penalty300  \cdots,\penalty300  p\) varies. If we now let the \((\alpha+p)\) points \(y_1,\penalty300  \ldots,\penalty300  y_\alpha,\penalty300  y_1^{(1)},\penalty300  \ldots,\penalty300  y_p^{(1)}\) correspond to the point \(x\) of the surface, (6) shows that we have an ordinary \(\alpha_1\)-\(\beta_1\)-valued correspondence of valence \(w_1\geqq 0\), with \(\alpha_1=\alpha+p\) in particular. By the rules given at the beginning of the section, we can represent this correspondence by an equation \(\Phi_1=0\). But if we now take, as a second choice, the \((\alpha+p)\) points \(y_1,\penalty300  \ldots,\penalty300  y_\alpha,\penalty300  y_1^{(2)},\penalty300  \ldots,\penalty300  y_p^{(2)}\) to correspond to the point \(x\), we get a new ordinary correspondence of valence \(w_2\geqq 0\), which we may represent by \(\Phi_2=0\).

Here it works to our advantage that, by our stipulation above about the \(d_i\), \(e_i\), the two sets of points \(y_1^{(1)}, \ldots, y_p^{(1)}\) and \(y_1^{(2)}, \ldots, y_p^{(2)}\) in general have no points in common. If we also take one of the two numbers \(w_1\), \(w_2\) to be identically zero, as we are free to do, and take care in forming \(\Phi_1\), \(\Phi_2\) that none of the \(\delta_1\) additional points for \(\Phi_1\) coincides with any of the \(\delta_2\) additional points for \(\Phi_2\), and likewise for the \(\delta_1'\) points and the \(\delta_2'\) points, the result is clear: \emph{A completely} \NFolio{II}{676}\emph{arbitrary correspondence \((3)\) of \(F_n\) can always be represented exactly by \Sp{two} algebraic equations
\[\left\{\begin{aligned} \Phi_1(x_1, x_2, x_3 | y_1, y_2, y_3) &= 0, \\ \Phi_2(x_1, x_2, x_3 | y_1, y_2, y_3) &= 0,\end{aligned}\right. \tag{8}\]
in the sense that with a point \(x\) (or \(y\)) fixed, the common points of intersection of the two curves \((8)\) with the base curve \(C_n\) are exactly the \(\alpha\) (or \(\beta\)) corresponding points.}

Our discussion from here on, however, will no longer concern the most general case just described. It will be limited to correspondences of zero or positive valence, which a single equation \(\Phi=0\) suffices to represent.

\SecHead{\SecMark{2-6-6-s3}{§ 3. On the freedom in choosing the equation Φ(xi | yi)=0 when the valence is nonnegative}}{§ 3.}{On the freedom in choosing the equation \(\Phi(x_i | y_i)=0\) when the valence is nonnegative.}
We must now go further with the representation of \(F(x, y)\) by ternary forms given in (11) of \Go{en-2-6-6-s1}{§ 1}. But let us return at once to the special assumptions for correspondences of zero or positive valence; after all, only this case will be used from now on.

Let a correspondence of valence \(w\geqq 0\) be given, and let it be \(\alpha\)-\(\beta\)-valued. Then, in the way just described, we use two particular points \(x=\xi\) and \(y=\eta\) to find two sets of \(\delta\) and \(\delta'\) additional points, and go on to represent our correspondence, again in the way already indicated, by an algebraic equation:
\[\Phi(x_1, x_2, x_3 | y_1, y_2, y_3)=0.\tag{1}\]
Notice now that even after the \(\delta+\delta'\) additional points have been fixed, the rational expression \(\Phi(x_i | y_i)\) itself is in general by no means uniquely determined. For if \(f(x_1, x_2, x_3)=0\) is the equation of the base curve \(C_n\), use \(\Phi\) to construct the new form
\[\Phi'(x_i | y_i)=c\cdot\Phi(x_i | y_i)+f(x_i)\cdot\gamma_1(x_i | y_i)+f(y_i)\cdot\gamma_2(x_i | y_i), \tag{2}\]
where \(c\) is a nonzero constant and \(\gamma_1\), \(\gamma_2\) are integral expressions homogeneous in each set of variables, chosen so that the right-hand side of (2) is homogeneous in the \(x_i\) as well as in the \(y_i\). Of course, we will always be able to add such terms, which vanish with \(f\), as soon as \(\nu>n\) or even just \(\nu'>n\). Clearly, \NFolio{II}{677}\(\Phi'=0\) represents our correspondence in exactly the same way as \(\Phi=0\).

If, still keeping the \(\delta+\delta'\) additional points fixed, we now want to call equation (1) an associated \emph{correspondence equation}, then, as we have just seen, we can choose this equation in very different ways in the cases mentioned, \(\nu>n\) or \(\nu'>n\). But we must ask directly what the most general form of the correspondence equation is when we use those additional points once chosen. On this question we have the important theorem: \emph{The left-hand side of the most general associated correspondence equation can always be expressed in terms of the particular expression \(\Phi\) in the form \((2)\).}

In proving this theorem, we cannot appeal to the fact that the rules of \Go{en-2-6-6-s1}{§ 1} for forming the correspondence equation can lead only to a \(\Phi'\) expressible in the form (2). After all, it might be possible by an entirely different route to represent our correspondence together with those \(\delta+\delta'\) additional points by a form \(\Phi'(x_i | y_i)\) that cannot be written in the form (2). So we must go a little further back here. Following a very common procedure in the theory of ternary forms on algebraic curves, we first choose one definite form from among all the forms we can get from \(\Phi\) in the form (2)\Fn{For what follows, see the relevant discussion in Fiedler's dissertation cited on \Go{en-f-II-668}{p. 668}. The argument, moreover, is modeled exactly on the way Mr. Noether proved his well-known fundamental theorem of ternary algebra (cf. Math. Ann. vol. 7).}.

In this inquiry we first note that the theorem we just stated is quite independent of the choice of the coordinate triangle \(x_i\). We may therefore assume that the vertex \(x_2=x_3=0\) does \emph{not} lie on \(C_n\). The equation of \(C_n\) can then be put in the form
\[x_1^n=g(x_1, x_2, x_3), \tag{3}\]
where \(x_1\) no longer occurs to the \(n\)th power on the right-hand side. Now if \(\nu\geqq n\), replacing \(x_1^n\) anywhere in the expression \(\Phi\) by \(g(x_i)\) clearly adds to \(\Phi\), as in (2), a term containing \(f\) as a factor. We can repeat this operation of replacing \(x_1^n\) by \(g(x_i)\) and so get rid of all powers of \(x_1\) higher than the \((n-1)\)st. For \(y_1\) we can likewise remove all \NFolio{II}{678}powers with an exponent \(\geqq n\). If, then, for the moment we call (1) the \emph{normal form of the correspondence equation} \emph{when \(\Phi\) contains at most the first \((n-1)\) powers of \(x_1\) and \(y_1\),} it is clear \emph{that an arbitrarily chosen correspondence equation \(\Phi(x_i | y_i)=0\) either is already in normal form\Fn{This is always the case, in particular, if both \(\nu<n\) and \(\nu'<n\).} or can be put in this form by rule \((2)\).}

Now we have a second theorem: \emph{The left-hand side of the normal form of our correspondence equation is uniquely determined up to a constant factor.} To establish this next point in the argument, we will use inhomogeneous notation for convenience, setting
\[\frac{x_1}{x_3}=w, \quad \frac{x_2}{x_3}=z, \quad \frac{y_1}{y_3}=w', \quad \frac{y_2}{y_3}=z'. \tag{4}\]
The form \(\Phi\) giving the normal form then yields the function
\[\Psi(w, z | w', z')=x_3^{-\nu}y_3^{-\nu'}\Phi(x_i | y_i), \tag{5}\]
which depends algebraically on two points \((w, z)\) and \((w', z')\) of the surface. Now this function has the expansion
\[\Psi(w, z | w', z')=\sum_{\sigma, \tau}w^\sigma z^\tau g_{\sigma, \tau}(w', z'), \tag{6}\]
where the first summation index, \(\sigma\), satisfies the inequality \(0\leqq\sigma<n\); finally, \(w\) and \(z\) are linked by the irreducible relation \(f(w, z)=0\), in which \(w\) occurs up to the \(n\)th power.

Now suppose there were a second normal form \(\Phi'\) for our correspondence equation. For \emph{every} particular system of values \(w'=w_0'\), \(z'=z_0'\) chosen to satisfy \(f=0\), the associated function
\[\Psi'(w, z | w', z')=\sum_{\sigma, \tau}w^\sigma z^\tau g_{\sigma, \tau}'(w', z')\tag{7}\]
would represent an algebraic function of \(F_n\) depending only on the one point \((w, z)\) and agreeing exactly with \(\Psi(w, z | w_0', z_0')\) in all its zeros and points of discontinuity. The two functions
\[\Psi(w, z | w_0', z_0'), \quad \Psi'(w, z | w_0', z_0')\]
are therefore identical up to a constant factor \(c\). But an algebraic function on the configuration defined by \(f(w, z)=0\) \NFolio{II}{679}can, as we know, be expressed in only \emph{one single} way as an integral linear function of \(w,\penalty300  w^2,\penalty300  \ldots,\penalty300  w^{n-1}\) with rational functions of \(z\) as coefficients (cf. \Go{en-f-II-490}{p. 490}). It follows that for each combination \(\sigma\), \(\tau\) the \emph{numerical value} \(g_{\sigma, \tau}'(w_0', z_0')\) is equal to the \emph{numerical value} \(g_{\sigma, \tau}(w_0', z_0')\) multiplied by that constant \(c\). But since \(w_0'\), \(z_0'\) were an arbitrary solution of \(f=0\), this proves the identity of the algebraic function \(g_{\sigma, \tau}'(w, z)\) with \(cg_{\sigma, \tau}(w, z)\). Now in the expressions \(g'\), \(g\), by virtue of the normal form, the only powers of \(w\) that occur are \(w, \ldots, w^{n-1}\); so multiplying the actual rational \emph{expression} \(g_{\sigma, \tau}\) by \(c\) gives the expression \(g_{\sigma, \tau}'\).

Going back to homogeneous notation, we find that the expression \(\Phi(x_i | y_i)\) in normal form is indeed uniquely determined up to a factor \(c\). But since each of our correspondence equations can be put into normal form by the procedure (2), we have finally proved \emph{that once the \(\delta+\delta'\) additional points have been chosen, every possible correspondence equation can be derived from one of them by rule \((2)\).} In particular: \emph{If \(\nu<n\) and at the same time \(\nu'<n\), then up to a constant factor there is only one form \(\Phi(x_i | y_i)\) which, when equated to zero, represents our correspondence in the specified way.}

\SecHead{\SecMark{2-6-6-s4}{§ 4. Choice of the three special classes of modular correspondences to be treated below}}{§ 4.}{Choice of the three special classes of modular correspondences to be treated below.}
After the general discussion above, we now turn to the algebraic representation of some particular modular correspondences. We will greatly restrict our inquiry right away: first, in actually forming the correspondence equations we will always use the \emph{ternary} theory of forms based on a plane \(C_n\), and second, we will take up only what are called \emph{intersection-system correspondences}. We call an \(\alpha\)-\(\beta\)-valued algebraic correspondence an intersection-system correspondence \emph{if it can be represented exactly by a single equation \(\Phi(x_i | y_i)=0\) of dimensions \(\frac{\alpha}{n}\) and \(\frac{\beta}{n}\) in the respective sets of variables.} This restricts our inquiry in two ways. First, we must have \(w=0\), \emph{that is, we must choose our examples from among correspondences of valence zero;} second, it must be possible \emph{without bringing in any \(\delta\) or \(\delta'\) additional points \NFolio{II}{680}to form the equation \(\Phi=0\).} We must now discuss both points in detail.

As is well known, the polygon of any subgroup \(\Gamma_\mu\) can be put in single-valued correspondence with a plane \(C_n\) by a suitable choice of its moduli. But we know that the extended transformation of order \(n\) by no means gives \(\Phi(n)\)-\(\Phi(n)\)-valued correspondences for every group (where \(\Phi(n)\) always denotes the sum of the divisors of \(n\)). While we of course take \(\Gamma_\mu\) to be a \emph{congruence group} from the start, let us also require it to be \emph{normal} in the whole modular group, so as to avoid from the outset those laborious investigations into the reducibility of the transformation equations that occupied us at length earlier (\Go{en-f-II-86}{p. 86} ff.).

Finally, notice that, in the modular equations for the icosahedral irrationality \(\zeta\), we made good use at the time of certain \emph{invariant-theoretic} arguments that rested on the fact that \(\zeta\) was reproduced linearly under all modular substitutions. If we want to use such methods of invariant theory as widely as possible here in the ternary setting as well, we must be able to choose the curve \(C_n\) so that the \(\mu\) modular substitutions inequivalent with respect to \(\Gamma_\mu\) induce \(\mu\) \emph{collineations} of the curve into itself.

Now there are only \emph{three} groups \(\Gamma_\mu\) known to us that combine all the properties we have required so far. They are:

1) \emph{the principal congruence group \(\Gamma_{168}\) of level seven, with the \(z_\alpha\) as its system of moduli,}

2) \emph{the normal group \(\Gamma_{96}\) of level eight, with the system \(\sqrt[4]{\lambda}\), \(\sqrt[4]{1-\lambda}\) (in inhomogeneous notation),}

3) \emph{the normal group \(\Gamma_{384}\) of level sixteen, with the system of moduli \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1-\lambda}\).}

Our inquiry will therefore be confined to these three groups, as we already indicated in the introduction to this chapter. The corresponding curves are of order four in cases 1), 2), and of order eight in case 3); their equations are:

1) For \(\Gamma_{168}\):
\[z_1^3z_4+z_4^3z_2+z_2^3z_1=0 \tag{1}\]

2) for \(\Gamma_{96}\):
\[z_1^4+z_2^4+z_3^4=0, \tag{2}\]
where
\[\sqrt[4]{\lambda}:\sqrt[4]{1-\lambda}:\frac{1+i}{\sqrt{2}}=z_1:z_2:z_3 \tag{3}\]

\NFolio{II}{681}3) for \(\Gamma_{384}\):
\[z_1^8+z_2^8+z_3^8=0, \tag{4}\]
where we have set
\[\sqrt[8]{\lambda}:\sqrt[8]{1-\lambda}:e^{\frac{\pi i}{8}}=z_1:z_2:z_3. \tag{5}\]
The form of the collineation group of curve (1) is already very familiar to us from earlier on (cf. I, \Go{en-f-I-705}{p. 705}, for example). The collineation groups \(G_{96}\) and \(G_{384}\) can be read off directly from the forms of equations (2) and (4), and the assignment of the ternary substitutions to the modular substitutions follows readily from the behavior of \(\lambda\) under the generators \(S\) and \(T\)\Fn{Cf. Fiedler, l. c., p. 20 ff.}. The discussion in the preceding sections, however, applies straightaway to our curves \(C_4\), \(C_4\), \(C_8\) \emph{because all three are nonsingular.} We see that this is so because in all three cases the equations
\[\frac{\partial f}{\partial z_1}=0, \quad \frac{\partial f}{\partial z_2}=0, \quad \frac{\partial f}{\partial z_3}=0\]
cannot all be satisfied at any point \((z_i)\).

For all questions of principle we will henceforth use the curve \(C_4\) of \(\Gamma_{168}\), as we also said in the introduction, and we will usually give the corresponding results for \(\Gamma_{96}\) and \(\Gamma_{384}\) without proof. A detailed treatment of the correspondences for \(\Gamma_{96}\) and \(\Gamma_{384}\) can be found in E. Fiedler's work cited in full on \Go{en-f-II-668}{p. 668}; the investigation of the modular correspondences of level seven was carried out only recently by the \Sp{editor}\Fn{See also the preliminary note on this, \emph{“Zur Theorie der Modularcorrespondenzen”} in the Göttinger Nachrichten of March 5, 1892.}.

\SecHead{\SecMark{2-6-6-s5}{§ 5. Selection of the correspondences of valence zero for the groups Γ₁₆₈, Γ₉₆, and Γ₃₈₄}}{§ 5.}{Selection of the correspondences of valence zero for the groups \(\Gamma_{168}\), \(\Gamma_{96}\), and \(\Gamma_{384}\).}
We defined intersection-system correspondences earlier in such a way that they must always be of valence zero. So our first task is to specify, for each of the three groups \(\Gamma_\mu\) selected, the orders \(n\) for which the corresponding modular correspondences actually have valence \(w=0\).

Beginning with \(\Gamma_{168}\) of level seven, we will, by \Go{en-f-II-606}{p. 606}, certainly have modular correspondences of valence zero \emph{for all quadratic non-residues \(n\)} modulo 7. But for quadratic \NFolio{II}{682}\emph{residues \(n\)}, the condition for correspondences of valence zero is that the integer \(\psi_1(n)\), which we defined on \Go{en-f-II-583}{p. 583} by formulas (5) and (6), be exactly zero. This will always be the case, in particular, if for the given \(n\) no representation
\[4n=\xi^2+7\eta^2\tag{1}\]
in integers \(\xi\), \(\eta\) exists at all. We want to carry the investigation far enough to give a complete characterization of the residues \(n\) \emph{with no} representation (1). The argument needed for this, which we will give only briefly, is, moreover, well known in its essentials from elementary number theory\Fn{Cf., for example, Dirichlet-Dedekind, \emph{Zahlentheorie} (3\textsuperscript{rd} ed.), p. 143.}.

First suppose that a representation (1) does in fact exist for the given \(n\), and denote the greatest common divisor of the representing numbers \(\xi\), \(\eta\) by \(\tau\). Then \(4n\) is clearly divisible by \(\tau^2\), and if we write
\[\xi=\xi_0\tau, \quad \eta=\eta_0\tau, \quad \text{it follows: } \frac{4n}{\tau^2}=\xi_0^2+7\eta_0^2. \tag{2}\]
The number \(\eta_0\) is relatively prime to \(\frac{4n}{\tau^2}\) (otherwise \(\tau\) would not be the greatest common divisor of \(\xi\), \(\eta\)), and so we can write
\[-7\equiv\left(\frac{\xi_0}{\eta_0}\right)^2, \Mod{\frac{4n}{\tau^2}}, \tag{3}\]
giving us a first result: \emph{For a representation of \(4n\) in the form \((1)\) to be possible, there must be at least one square divisor \(\tau^2\) of \(4n\) for which \(-7\) is a quadratic residue modulo \(\frac{4n}{\tau^2}\).}

Now suppose, conversely, that the condition just stated is satisfied. We can then give an integer \(m\) satisfying the congruence
\[-7\equiv m^2, \Mod{\frac{4n}{\tau^2}}.\tag{4}\]
We may also take this number \(m\) to be \emph{odd}: if \(\frac{4n}{\tau^2}\) is even, then by (4) we certainly have \(m\equiv 1\Mod{2}\); if, on the other hand, \(\frac{4n}{\tau^2}\) is odd, we may choose \(m\) arbitrarily modulo 2. Next rewrite congruence (4) as the equation
\[-7=m^2-l\cdot\frac{4n}{\tau^2}=m^2-4\frac{l}{\sigma^2}\cdot\frac{\sigma^2n}{\tau^2}, \tag{5}\]
setting \(\sigma=1\) if \(n\) is already divisible by \(\tau^2\), and \NFolio{II}{683}otherwise taking \(\sigma=2\). In the latter case, \(\tau\) is necessarily even, and \(\frac{4n}{\tau^2}\) is either odd or twice an odd number; for precisely this reason, when \(\sigma=2\) the number \(l\) is divisible by 4, since \(m\equiv 1\Mod{2}\). Thus in either case we have in
\[(P, Q, R)=\left(\frac{l}{\sigma^2}, m, \frac{\sigma^2n}{\tau^2}\right)\tag{6}\]
an \emph{integral binary quadratic form of determinant \(D=-7\)}.

From here it is easy to see that the condition that \(-7\) be a residue modulo \(4n\tau^{-2}\) is also sufficient for a representation (1) to exist. Remember that there is only \emph{one} class of forms \((P, Q, R)\) of determinant \(D=-7\). The form given in equation (6) is therefore equivalent to the reduced form \((1, 1, 2)\), and in particular there are two integers \(x\), \(y\) satisfying the condition
\[\frac{\sigma^2n}{\tau^2}=x^2+xy+2y^2. \tag{7}\]
If we then set
\[2x+y=\xi_0, \quad y=\eta_0, \quad \frac{\xi_0\tau}{\sigma}=\xi, \quad \frac{\eta_0\tau}{\sigma}=\eta,\]
the two integers \(\xi\), \(\eta\) do indeed satisfy condition (1). We have thus reached the result: \emph{There is at least one representation \((1)\) if and only if there is a square divisor \(\tau^2\) of \(4n\) such that \(-7\) is a quadratic residue modulo \(4n\tau^{-2}\).}

But we can put the latter condition in a simpler arithmetical form. To do so, we factor \(n\) into its prime factors \(n=q_1^{\nu_1}q_2^{\nu_2}\ldots\) and apply a few theorems from the theory of quadratic residues. If \(q\) denotes a prime factor of \(n\) of the form
\[q=7h+3\text{ or }=7h+5\text{ or }=7h+6, \tag{8}\]
then first of all, by the law of reciprocity,
\[\left(\frac{-7}{q}\right)=\left(\frac{q}{7}\right)=-1.\]
The highest power \(q^\nu\) of \(q\) dividing \(n\) must therefore be contained in the square divisor \(\tau^2\) of \(4n\), for otherwise \(q\) would still divide \(4n\tau^{-2}\), and then \(-7\) could not be a quadratic residue modulo \(4n\tau^{-2}\). Accordingly, the exponent \(\nu\) of \(q\) must be even. If the condition just stated \NFolio{II}{684}holds for all those prime factors of \(n\) that have one of the forms (8), then we can choose \(\tau^2\) so that the integer \(4n\tau^{-2}\) has as prime divisors only quadratic \emph{residues \(q\)} modulo 7. Then, in turn, by well-known theorems from the theory of quadratic residues, \(-7\) will be a residue modulo \(4n\tau^{-2}\)\Fn{See Dirichlet-Dedekind, l. c., p. 87.}.

Using this result, or rather turning it around, we get the following answer to the question posed at the start: \emph{We have modular correspondences of valence zero of level seven and order \(n\)}

1) \emph{for all quadratic non-residues \(n\),}

2) \emph{for all those quadratic residues \(n\) in which at least \Sp{one} prime \(q\) congruent to 3 or 5 or 6 modulo \(7\) occurs to an \Sp{odd} (highest) power.}

The same inquiry runs along similar but still simpler lines for \(\Gamma_{96}\), where the expansion function \(\chi(n)\) at issue is defined by formulas (11) and (12) on \Go{en-f-II-591}{p. 591}. The order \(n\) is now odd, and the question is when representations \(n=\xi^2+4\eta^2\) are impossible. Here again it helps that there is only \emph{one} class of forms of determinant \(D=-4\) (cf. I, \Go{en-f-I-249}{p. 249}), and we readily find the result: \emph{The modular correspondences of order \(n\) for \(\Gamma_{96}\) are of valence zero if there is at least one prime of the form \((4h+3)\) whose highest power dividing \(n\) has an odd exponent.}

Let us also give the result that Mr. Fiedler proved in detail for the group \(\Gamma_{384}\) in the third chapter of his work already cited. If in
\[n=q_1^{\nu_1}\cdot q_2^{\nu_2}\cdot q_3^{\nu_3}\cdots\]
we reduce all the exponents \(\nu\) modulo 2 to their least nonnegative residues, let \(n\) become \(n_0\), a number that no longer has any square divisors \(>1\). Since \(n\) is odd, the prime factors of \(n\) or \(n_0\) fall modulo 8 into the four residue classes 1, 3, 5, 7; let the numbers of prime factors of \(n_0\) falling into these four classes be denoted in order by \(a\), \(b\), \(c\), \(d\). \emph{We then have correspondences of valence zero:}
\[\begin{aligned} &\text{\emph{for} }n=8h+1, \text{ \emph{if} }c+d>0, b+d>0, \\ &\text{\emph{for} }n=8h+3, \text{ \emph{if} }c+d>0, \\ &\text{\emph{for} }n=8h+5, \text{ \emph{if} }b+d>0, \end{aligned}\]
\emph{while for \(n=8h+7\) the correspondences are always of valence zero.}

\NFolio{II}{685}The preceding considerations concerned throughout the \emph{extended} transformation of order \(n\). Thus the correspondences to which our statements apply are reducible whenever \(n\) has square divisors \(>1\). We may ask what can be said about the valence of the \emph{irreducible} correspondences of order \(n\) when the reducible correspondence is of valence zero according to the rules just worked out. But the conditions on the number \(n\) for correspondences of valence zero to occur were quite independent of any square factors of \(n\). If, then, the reducible correspondence of order \(n\) is of valence zero, the same must hold for the “reducible” correspondences of \emph{all} orders \(\frac{n}{\tau^2}\), where \(\tau^2\) runs through the square divisors of \(n\). It follows easily \emph{that for any given \(n\), whenever the reducible modular correspondences have valence zero, the irreducible ones always do too.}

\SecHead{\SecMark{2-6-6-s6}{§ 6. General remarks on intersection-system correspondences. Identifying them on the curves C₄ and C₈ of the groups Γ₉₆ and Γ₃₈₄}}{§ 6.}{General remarks on intersection-system correspondences. Identifying them on the curves \(C_4\) and \(C_8\) of the groups \(\Gamma_{96}\) and \(\Gamma_{384}\).}
Among the correspondences of valence zero, our second task is now to pick out those that are intersection-system correspondences on the three curves of \Go{en-2-6-6-s4}{§ 4} in the sense of \Go{en-f-II-679}{p. 679}. An important remark must come first: \emph{While valence is a property of a correspondence entirely independent of rational transformation, it of course depends entirely on the particular choice of the curve \(C_m\) whether a given correspondence of valence zero is an intersection-system correspondence on it.} The example of \(\Gamma_{168}\) will bear this out if we take first \(n=3\) and then \(n=5\). In the first case we have a 4-4 correspondence, in the second a 6-6 correspondence, and in both cases the valence is \(w=0\). For \(\Gamma_{168}\) we have already met, besides the \(C_4\) of the \(z_\alpha\), the curve \(C_6\) of the \(\mathsf{A}_\alpha\). But the correspondence for \(n=3\) is an intersection-system correspondence only if we take the plane \(C_4\) as our basis, and correspondingly degree five gives an intersection-system correspondence for the space curve \(C_6\). With a suitable choice of schemes, the equations take the following particularly simple forms:
\[\begin{aligned} n&=3, \quad y_1z_1+y_2z_2+y_4z_4=0, \\ n&=5, \quad \mathsf{B}_0\mathsf{A}_0+\mathsf{B}_1\mathsf{A}_1+\mathsf{B}_2\mathsf{A}_2+\mathsf{B}_4\mathsf{A}_4=0, \end{aligned}\]
as we state here without proof. It goes without saying, however, that the 4-4 correspondence on the \(C_6\) cannot be an intersection-system correspondence, \NFolio{II}{686}and neither can the 6-6 correspondence on the \(C_4\). From the formulas just given we can also infer, by I, \Go{en-f-I-731}{p. 731}, that the correspondence equation for \(n=3\) on the \(C_6\) will have dimensions \(\nu=\nu'=2\) in the \(\mathsf{A}_i\) and \(\mathsf{B}_i\), whereas by the same formulas the simplest correspondence equation for \(n=5\) on the \(C_4\) has dimension 3 in the \(z\) as well as in the \(y\).

After these preliminary remarks, we return to the three curves \(C_4\), \(C_4\), \(C_8\) of our three groups \(\Gamma_\mu\). Here we have the theorem: \emph{If, for a given \(n\), one of the \(\mu\) associated modular correspondences on the \(C_m\) is an intersection-system correspondence, then so are all \(\mu\);} for they all arise from one of them by holding one set of variables fixed and applying all \(\mu\) ternary substitutions of the associated \(G_\mu\) to the other. On inversion, however, each of our correspondences always goes over into one of the \(\mu\) conjugate correspondences: \emph{Thus if we have an intersection-system correspondence with \(x\) as the running coordinates, we have one with \(y\) as well.} Combining the two, we find from the rules of \Go{en-2-6-6-s2}{§§ 2} and 3: \emph{For an order \(n\) of valence zero, we have intersection-system correspondences on the \(C_m\) if and only if, for \Sp{one} point \(z\) of the \(C_m\), we can cut out the \(\Phi(n)\) corresponding points by intersecting a curve of order \(\frac{1}{m}\Phi(n)\) with the \(C_m\).} Now, by what precedes, in finding these \(\Phi(n)\) points corresponding to the particular point \(z_i\) on the \(C_m\), we may choose the scheme of the transformation of order \(n\) arbitrarily.

Let us first finish the investigation for the curves \(C_4\) and \(C_8\) of \(\Gamma_{96}\) and \(\Gamma_{384}\). Going back to the original polygons, we choose their cusps \(\omega=i\infty\) as the particular points \(z\). If we use the scheme already used on \Go{en-f-II-607}{p. 607}, the \(\Phi(n)\) associated points for arbitrary \(\omega\) are given by the following formulas for our groups \(\Gamma_{96}\) and \(\Gamma_{384}\), respectively:
\[\omega'=\frac{A\omega+8B}{D}, \quad \omega'=\frac{A\omega+16B}{D}. \tag{1}\]
\emph{Thus for \(\omega=i\infty\), on both the \(C_4\) and the \(C_8\) all \(\Phi(n)\) associated points coincide at that very point \(\omega=i\infty\).}

Now, in the distribution of values of \(\sqrt[4]{\lambda}\), \(\sqrt[4]{1-\lambda}\) on the \(C_4\) of \(\Gamma_{96}\), the cusp \(\omega=i\infty\) is assigned the coordinates
\[z_1:z_2:z_3=\frac{1+i}{\sqrt{2}}:1:0.\]
\NFolio{II}{687}The tangent to the \(C_4\) at this point is given by
\[z_1-\frac{1+i}{\sqrt{2}}z_2=0.\]
As one readily checks, it meets the \(C_4\) in \emph{four} coincident points. On the other hand, note that the sum of divisors \(\Phi(n)\) is always divisible by 4 for orders \(n\) with correspondences of valence zero. To see this, we need only go back to formula (6) \Go{en-f-II-47}{p. 47} and bear in mind that all the numbers \(\frac{n}{\tau^2}\) have at least \emph{one} prime factor of the form \(q=4h+3\). --- To sum up, in all the cases before us the \(\Phi(n)\) points \(y\) on the \(C_4\) corresponding to \(\omega=i\infty\) are indeed cut out exactly, namely by the curve \(\left(y_1-\frac{1+i}{\sqrt{2}}y_2\right)^{\frac{1}{4}\Phi(n)}\) of order \(\frac{1}{4}\Phi(n)\).

We find much the same situation for the curve \(C_8\) belonging to the group \(\Gamma_{384}\). Here the cusp \(\omega=i\infty\) corresponds to a point \(z\) of our curve of order eight whose tangent, \(z_1-e^{\frac{\pi i}{8}}z_2=0\), meets the curve in eight consecutive points. On the other hand, the conditions for valence \(w=0\) found at the end of the preceding section show that for the \(n\) that concern us, \(\Phi(n)\) is always divisible by 8 (cf. Fiedler l. c. p. 66). So let us state the conclusion at once: \emph{All the modular correspondences of valence zero given in the preceding section for the groups \(\Gamma_{96}\) and \(\Gamma_{384}\) turn out to be intersection-system correspondences on the curves \(C_4\) and \(C_8\), respectively.}

\SecHead{\SecMark{2-6-6-s7}{§ 7. Identifying the intersection-system correspondences on the C₄ of the group Γ₁₆₈}}{§ 7.}{Identifying the intersection-system correspondences on the \(C_4\) of the group \(\Gamma_{168}\).}
It takes a little more work to decide when a correspondence of level seven and valence zero can be represented on the \(C_4\) of the \(z_\alpha\) as an intersection-system correspondence. As usual, we shall prefer the system of representatives for the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\), which here is given by:
\[\omega'=V_D\left(\frac{A\omega+7B}{D}\right), \quad V_D\equiv\begin{pmatrix} D, & 0 \\ 0, & D^{-1} \end{pmatrix}\Mod{7}. \tag{1}\]
If we again take the cusp \(\omega=i\infty\) as our particular point \(z\), the \(\Phi(n)\) corresponding points will clearly be distributed among the \NFolio{II}{688}three points \(c\) of the curve of order four that form the three vertices of the coordinate triangle of the \(z_\alpha\) in the drawing of the real locus of the curve (I, \Go{en-f-I-702}{p. 702}, \Go{en-fig-1-103}{Fig. 103}). In that figure these three points were called \(c_1\), \(c_3\), \(c_5\), and \(V_D(i\infty)\) gives the first, second, or third of them according as
\[D\equiv\pm 1, \quad \equiv\pm 2\quad\text{ or finally }\equiv\pm 4\Mod{7}.\]
If, accordingly, we let \(\varphi_\nu(n)\) denote the sum of all divisors of \(n\) that are \(\equiv\pm\nu\) modulo 7, we find: \emph{The \(\Phi(n)=\varphi_1+\varphi_2+\varphi_4\) points of the curve of order four corresponding to the point \(c_1\) are distributed among the points \(c_1\), \(c_3\), \(c_5\): at \(c_1\) there are \(\varphi_1\) points in all, at \(c_3\) there are \(\varphi_2\), and at \(c_5\), finally, \(\varphi_4\).}

In any case, the first condition we have to impose for an intersection-system correspondence to occur is
\[\Phi(n)\equiv 0\Mod{4}. \tag{2}\]
We then set
\[\Phi(n)=4\sigma.\tag{3}\]
But we must go on to ask whether there is an integral form \(g(z_\alpha)\) of dimension \(\sigma\) that, when set equal to zero, cuts out on the \(C_4\) the three points \(c_1\), \(c_3\), \(c_5\) with the correct multiplicities \(\varphi_1\), \(\varphi_2\), \(\varphi_4\), respectively.

First assume that such an integral form \(g(z_\alpha)\) exists and, introducing an integer \(\varkappa\) to be fixed in a moment, form from \(g(z_\alpha)\) the algebraic \emph{function:}
\[F(z_\alpha)=z_1^{\varphi_4-2\varkappa-\sigma}z_2^{3\varkappa-\varphi_4}z_4^{-\varkappa}\cdot g(z_\alpha). \tag{4}\]
Since the coordinate axes \(z_\alpha=0\) meet the curve of order four only at the points \(c_1\), \(c_3\), \(c_5\), it is only at those points, if at all, that the function \(F\) can vanish or become infinite. But one sees at once by counting that \(F\) is finite and nonzero at \(c_5\), while at \(c_3\) there is a zero of order
\[k=\varphi_2-2\varphi_4-\sigma+7\varkappa \tag{5}\]
and at \(c_1\), finally, a point of discontinuity of the same order\Fn{Of course, a zero of negative order \(-\nu\) means a point of discontinuity of order \(\nu\).}.

Now choose the integer \(\varkappa\) so that \(k\) is one of the numbers \(k=0,\penalty300  \pm 1,\penalty300  \pm 2,\penalty300  \pm 3\), and note also that \(F\) is a \(|k|\)-valent algebraic function on our configuration of genus \(p=3\), where \(|k|\) denotes the absolute value of \(k\). \NFolio{II}{689}Since our configuration of genus \(p=3\) is not hyperelliptic, however, \(k=\pm 1, \pm 2\) cannot occur. \emph{Tri}valent algebraic functions do exist, to be sure; but by I, \Go{en-f-I-554}{p. 554} they are special functions and must be representable by quotients in the \(z_\alpha\) for which the numerator and denominator, set equal to zero separately, represent two lines in the plane of the \(C_4\) that meet on the \(C_4\). Now, from the positions of the zeros and points of discontinuity of \(F\) just described, it is geometrically evident that we cannot represent this function as a quotient of two linear expressions in the \(z\). So there is only one possibility left, \(k=0\). If we now substitute this result, \(k=0\), in (5) and at the same time use the expression (3) for \(\sigma\), then, including congruence (2) once more, \emph{we have the following necessary conditions for the existence of the form \(g(z_\alpha)\), and thus for an intersection-system correspondence to occur at order \(n\):}
\[\begin{gathered} \varphi_1(n)+\varphi_2(n)+\varphi_4(n)\equiv 0, \Mod{4}, \\ \varphi_1(n)+4\varphi_2(n)+2\varphi_4(n)\equiv 0, \Mod{7}. \end{gathered} \tag{6}\]

But the conditions we have just written down are already sufficient for intersection-system correspondences to occur. If congruences (6) hold, we calculate \(\varkappa\) from
\[28\varkappa=\varphi_1-3\varphi_2+9\varphi_4\tag{7}\]
as an \emph{integer}, and then, following (4), we can set
\[g(z_\alpha)=z_1^{2\varkappa+\sigma-\varphi_4}z_2^{\varphi_4-3\varkappa}z_4^{\varkappa}.\tag{8}\]
We have thus formed a rational expression (perhaps not yet integral) of dimension \(\sigma\) in the \(z_\alpha\) which never becomes infinite on the \(C_4\) and vanishes only at the three points \(c_1\), \(c_3\), \(c_5\), in each case with the correct multiplicity. But since it is an \emph{integral form} on the nonsingular \(C_4\), the rational expression \(g(z_\alpha)\) given in (8) must also be writable as an \emph{integral rational} expression in the \(z_\alpha\), using the equation of the curve \(f(z_\alpha)=0\) if necessary (cf. p. 501). So the result is: \emph{A modular correspondence of level seven and valence zero can be represented on the \(C_4\) as an intersection-system correspondence if and only if its order \(n\) satisfies the two conditions \((6)\).} This gives the following lowest orders \(n\) for which we have intersection-system correspondences:
\[n=3, 6, 12, 15, 19, 24, 27, 30, 31, 33, 38, \cdots.\tag{9}\]
In particular, for a transformation of prime order \(n=q\), we have intersection-system correspondences if and \NFolio{II}{690}only if \(q\) is of one of the forms:
\[q=28h+3, \quad 28h+19, \quad 28h+27.\]

In the expression \(g(z_\alpha)\) given by (8), one of the quantities \(z_\alpha\) often still has a negative exponent; the orders \(n=19\) and \(n=31\) give examples. With the help of the equation \(f(z_\alpha)=0\), however, these expressions can always be put into \emph{integral} rational form by an elementary calculation, as we have already indicated. For example, for the two orders just mentioned we find:
\[\begin{aligned} n&=19, \quad g(z_\alpha)=z_1^5+z_1^2z_2z_4^2-z_2^4z_4, \\ n&=31, \quad g(z_\alpha)=z_1^2z_2^4z_4^2-z_1z_2^2z_4^5+z_2^7z_4+z_4^8. \end{aligned} \tag{10}\]

\SecHead{\SecMark{2-6-6-s8}{§ 8. Aids from invariant theory for forming the correspondence equations}}{§ 8.}{Aids from invariant theory for forming the correspondence equations.}
Finally, one last preparation for setting up the algebraic correspondence equations on the three curves we have mentioned so often:

When we set up the modular equations of the icosahedron in the fourth chapter of the fourth part, we shortened the calculation by no small amount by bringing in aids from invariant theory. Much the same is true of the modular correspondences we have singled out, except, of course, that here we face the complications that come with passing from binary to ternary invariant theory.

It is easy to see that the general discussion on \Go{en-f-II-127}{p. 127} ff. carries over at once. If, for one of our three groups \(\Gamma_\mu\), we have at order \(n\) an intersection-system correspondence represented on the associated plane curve by \(\Phi(z_i | y_i)=0\), we can reach all \(\mu\) correspondences of that order, say, by keeping the \(y_i\) fixed and subjecting the \(z_i\) to all \(\mu\) inequivalent substitutions \(V\). Now if \(R=\begin{pmatrix} a, & b \\ c, & d \end{pmatrix}\) is the scheme we have taken as our basis, and we apply to the \(z_i\) and \(y_i\) simultaneously the substitutions \(V\) and \(V'\equiv RVR^{-1}\), respectively, the correspondence we originally chose goes over into itself. If, then, as before, we call the combination of \(V\) and \(V'\) a \emph{simultaneous substitution}, there is \emph{a whole group \(G_\mu\) of \(\mu\) simultaneous substitutions carrying the modular correspondence represented by \(\Phi(z_i | y_i)=0\) into itself.}

\NFolio{II}{691}But in ternary invariant theory we need to consider one more point before we can use this result. When we apply the biternary substitution \((V, V')\) to \(\Phi(z_i | y_i)\), the form \(\Phi(z_i | y_i)\) will not in general go straight into itself but will take a different form \(\Phi'(z_i | y_i)\) (which, of course, can equally well represent our intersection-system correspondence when set equal to zero). What we did in \Go{en-2-6-6-s3}{§ 3} is fundamental here, for it shows that the following identity must hold:
\[\Phi'(z_i | y_i)=c\cdot\Phi(z_i | y_i)+f(z_i)\cdot\gamma_1(z_i | y_i)+f(y_i)\cdot\gamma_2(z_i | y_i). \tag{1}\]

We shall show how to use this identity for our purposes in the example of \(\Gamma_{168}\). The \(G_{168}\) of simultaneous substitutions can be generated by two operations \(S\), \(T\) of periods 7 and 2, respectively, which are also known to satisfy the condition \((ST)^3=1\). For the substitution \(S\), the factor \(c\) in (1) must be a seventh root of unity, and for \(T\) it must be a square root of unity. But the product of the two roots of unity must be a \emph{cube} root of unity, so the coefficients \(c\) for \(S\) and \(T\) are simply \(=1\); consequently, for the whole of \(G_{168}\) the coefficients \(c\) are identically 1. If, then, we add up all 168 expressions that come from \(\Phi\) under the substitutions \((V, V')\), we get a sum of the form
\[168\Phi(z_i | y_i)+f(z_i)\cdot\gamma_1'(z_i | y_i)+f(y_i)\cdot\gamma_2'(z_i | y_i),\tag{2}\]
which, when set equal to zero, represents our intersection-system correspondence just as well as \(\Phi(z_i | y_i)=0\). If we now call the expression (2) itself \(\Phi(z_i | y_i)\) again, \emph{we have a biternary form that goes exactly into itself under \Sp{all} 168 substitutions \((V, V')\), and so is an absolute invariant of the group \(G_{168}\) of simultaneous substitutions.}~---

Staying with \(\Gamma_{168}\) a little longer, to make use of this result we shall have to look separately at how many essentially different ways there are to put the group \(G_{168}\) into isomorphic correspondence with itself, so as to find all possible pairings of \(V\), \(V'\) into simultaneous substitutions. Here again things turn out just as they did for \(q=5\) (cf. \Go{en-f-II-135}{p. 135}), so it will be enough to state the result briefly: \emph{In the sense of p. \(134\)} ff., \emph{there are only two essentially different ways in all to put \(G_{168}\) into isomorphic correspondence with itself.} First we have the case of \emph{cogredience,} in which \NFolio{II}{692}each substitution \(V\) is paired with itself. This occurs for quadratic \emph{residues \(n\)} modulo 7 if we use the scheme \(\begin{pmatrix} \sqrt{n}, & 0 \\ 0, & \sqrt{n} \end{pmatrix}\). Then comes the case of \emph{contragredience,} in which the substitutions \(S\) and \(T\) are paired with \(S^{-1}\) and \(T\), respectively. This case occurs for quadratic \emph{non-residues \(n\)} modulo 7 when we use the scheme \(\begin{pmatrix} \sqrt{-n}, & 0 \\ 0, & -\sqrt{-n} \end{pmatrix}\). In both cases, moreover, as one checks at once, the correspondence is its own inverse. --- Starting from the particular schemes we have used here, we reach the other 167 correspondences in each case by applying the ternary substitutions to one set of variables.

This gives us an invariant-theoretic approach to finding the biternary forms \(\Phi(z_i | y_i)\) for intersection-system correspondences. To proceed quite systematically, we must first look, in both the cogredient and the contragredient cases, for the \emph{“full system”} of biternary forms that are absolute invariants under \(G_{168}\). We then set up \(\Phi(z_i | y_i)\) as an integral rational expression in the forms of this system. We shall, however, actually carry this out for only a very limited number of values of \(n\); cf. the following section.~---

For the curves \(C_4\) and \(C_8\) belonging to the groups \(\Gamma_{96}\) and \(\Gamma_{384}\), Mr. Fiedler (l. c., p. 74 ff.) has shown that there, too, a given intersection-system correspondence can be represented exactly by setting a simultaneous invariant equal to zero. Here there are \emph{four} essentially different ways of putting the group \(G_{384}\) into isomorphic correspondence with itself, according to the residue of the odd number \(n\) modulo 8. In particular, for \(n=8h+1\) we have cogredience and for \(n=8h+7\) contragredience, while we might call the other two possibilities \(n=8h\pm 5\) cases of digredience. For \(G_{96}\) there are again only the \emph{two} cases of cogredience and contragredience to distinguish, according as \(n=4h+1\) or \(n=4h+3\).~---

We should add that the principles of invariant theory by no means lose all their significance, either when there are more variables or when the correspondences have nonvanishing valence. Let us give an example of the latter, again from \NFolio{II}{693}level seven. The correspondence for \(n=4\) belonging to the scheme \(\begin{pmatrix} 2, & 0 \\ 0, & 2 \end{pmatrix}\) has valence 2 and is a 6-6 correspondence. If we extend the considerations of \Go{en-2-6-6-s2}{§§ 2}, 3 to this case, we readily see that we can represent this correspondence on the \(C_4\) by a relation of the \emph{second} degree in each of the two sets of variables. Indeed, as we state without proof, the correspondence equation in its final form is:
\[y_1^2z_1z_4+z_1^2y_1y_4+y_4^2z_4z_2+z_4^2y_4y_2+y_2^2z_2z_1+z_2^2y_2y_1=0. \tag{3}\]
It is immediately evident, however, that on the left we have a simultaneous invariant of \(G_{168}\): it is simply the \emph{quadratic polar} of a point \(y_\alpha\) with respect to \(f(z_\alpha)=0\), or, conversely, of a point \(z_\alpha\) with respect to \(f(y_\alpha)=0\). This also makes it directly clear from the geometry that, for a point \(z_\alpha\) of the \(C_4\), equation (3), read as an equation in \(y\), always cuts out on the \(C_4\) that very point \(z_\alpha\), counted twice; for the polar conic of a point on a curve is tangent to the curve at that point.

\SecHead{\SecMark{2-6-6-s9}{§ 9. Forming some biternary invariants for the G₁₆₈ of level seven}}{§ 9.}{Forming some biternary invariants for the \(G_{168}\) of level seven.}
Let us now illustrate what we have just done with a few examples. To begin again with \(\Gamma_{168}\), by (9) \Go{en-f-II-689}{p. 689} the lowest cases \(n\) in which intersection-system correspondences occur are \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\). We have already arranged these orders \(n\) so that the dimensions \(\sigma\) of the associated biternary forms \(\Phi\) increase: for \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\) the dimensions are \(\sigma=1,\penalty300  3,\penalty300  5,\penalty300  6\), respectively (provided we restrict ourselves to the irreducible correspondence for \(n=12\)).

We have been all the readier to restrict ourselves from the outset to these four orders because every one of them belongs to the contragredient case. But the full system of forms for the simultaneous invariants of \(G_{168}\) in the contragredient case was already given long ago by Mr. Gordan\Fn{See Gordan's two papers on the subject in vol. 17 of Math. Ann. (1880), and especially the table of the full system of forms appended to the first paper.}. Of the many members of this full system, however, we need pick out for our purposes only those forms that \NFolio{II}{694}have dimension \(>6\) in neither of the two sets of variables. This considerably reduces the number of forms that actually come into play. Notice, too, that \(\Phi(z_\alpha | y_\alpha)\) must go straight into itself when the two sets of variables are interchanged. For, as we have arranged things, each correspondence goes into itself under inversion. That \(\Phi(z_\alpha | y_\alpha)\) may then also be taken as a symmetric function of the two sets of variables follows from the kind of argument we gave in detail earlier (\Go{en-f-II-56}{p. 56}) for the modular equations \(f(J', J)=0\).

To construct the forms we will use for \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\), notice first that in the final expression for \(\Phi(z_\alpha | y_\alpha)\) we can omit terms in these forms with the factor
\[f(z_\alpha)=z_1^3z_4+z_4^3z_2+z_2^3z_1\]
or with \(f(y_\alpha)\). For these factors are identically zero on the curve \(C_4\), and leaving out the terms in question in no way affects the invariance of \(\Phi(z_\alpha | y_\alpha)\).

After \(f(z_\alpha)\), the singly ternary form of lowest dimension is \(\mathsf{X}(z_\alpha)\), if we use this notation in the sense of I, \Go{en-f-I-733}{p. 733}. The dimension of \(\mathsf{X}(z_\alpha)\) is 6, and this is the form written out in full:
\[\mathsf{X}(z_\alpha)=5z_1^2z_2^2z_4^2-z_1^5z_2-z_2^5z_4-z_4^5z_1.\]
From what precedes, we can also readily infer with the help of Gordan's table that \(\mathsf{X}(z_\alpha)\) occurs in the correspondence equations only multiplied by \(\mathsf{X}(y_\alpha)\). \emph{Thus the first form we set down for use at the selected orders \(n\), for dimension \(\sigma=6\), is:}
\[\mathsf{H}(z_\alpha | y_\alpha)=\mathsf{X}(z_\alpha)\cdot\mathsf{X}(y_\alpha). \tag{1}\]

Next, from Gordan's table we take a form of dimension four in the \(z_\alpha\) and dimension two in the \(y_\alpha\), which we define by the determinant of order four:
\[\Theta(z_\alpha | y_\alpha)=16\begin{vmatrix} f_{11}, & f_{12}, & f_{14}, & y_1 \\ f_{21}, & f_{22}, & f_{24}, & y_2 \\ f_{41}, & f_{42}, & f_{44}, & y_4 \\ y_1, & y_2, & y_4, & 0 \end{vmatrix}.\]
Here \(f_{\alpha, \beta}\) denotes the second derivative of \(f(z_\alpha)\) with respect to \(z_\alpha\) and \(z_\beta\). Written out in full, the form \(\Theta(z_\alpha | y_\alpha)\) is: \NFolio{II}{695}\[\begin{aligned} \Theta(z_\alpha | y_\alpha) &= (z_1^4-4z_1z_2z_4^2)y_2^2+(z_2^4-4z_2z_4z_1^2)y_4^2 \\ &+(z_4^4-4z_4z_1z_2^2)y_1^2+(2z_1z_4^3-z_1^2z_2^2)2y_2y_4 \\ &+(2z_4z_2^3-z_4^2z_1^2)2y_2y_1+(2z_2z_1^3-z_2^2z_4^2)2y_4y_1. \end{aligned} \tag{2}\]
Here again, with the help of the table, we can readily infer that only the product \(\Theta(z_\alpha | y_\alpha)\Theta(y_\alpha | z_\alpha)\) comes into play for us, and \emph{so we set down as our second form, again for dimension \(\sigma=6\):}
\[\mathsf{Z}(z_\alpha | y_\alpha)=\Theta(z_\alpha | y_\alpha)\cdot\Theta(y_\alpha | z_\alpha). \tag{3}\]

Apart from these, the only entries to consider are the three diagonal entries of Gordan's table, denoted \(u_x\), \(f_\varphi\), \(\Theta_H\) in the symbolic notation l. c.; the three forms have dimensions \(\sigma=1, 3, 5\), respectively, in each of the two sets of variables.

Returning to our notation \(z_\alpha\), \(y_\alpha\), we can first take in place of \(u_x\) the simple \emph{bilinear} expression
\[(z, y)=z_1y_1+z_2y_2+z_4y_4, \tag{4}\]
which we can add to forms (1) and (3) just as it stands. To convert the forms \(f_\varphi\), \(\Theta_H\) from Mr. Gordan's symbolic form into explicit form, on the other hand, would take a disproportionate amount of calculation. So we will take from Gordan's table only the fact that there are two forms, of degrees 3 and 5, each of equal dimension in the two sets of variables. To form them, we shall instead take a direct route. We say:

\emph{If \(g(z_\alpha)\) is a singly ternary invariant of our \(G_{168}\) of dimension \((\sigma+1)\), then the expression}
\[\frac{\partial g(z_\alpha)}{\partial z_1}\frac{\partial g(y_\alpha)}{\partial y_1}+\frac{\partial g(z_\alpha)}{\partial z_2}\frac{\partial g(y_\alpha)}{\partial y_2}+\frac{\partial g(z_\alpha)}{\partial z_4}\frac{\partial g(y_\alpha)}{\partial y_4}\tag{5}\]
\emph{gives us a doubly ternary simultaneous invariant of dimension \(\sigma\) in each set of variables, which is moreover unchanged when \(y\) and \(z\) are interchanged.} For the first assertion we need only draw from the formula in Euler's theorem
\[(\sigma+1)\cdot g(z_\alpha)=z_1\frac{\partial g(z_\alpha)}{\partial z_1}+z_2\frac{\partial g(z_\alpha)}{\partial z_2}+z_4\frac{\partial g(z_\alpha)}{\partial z_4}\]
the conclusion (well known in invariant theory) that the three derivatives \(\frac{\partial g}{\partial z_1}\), \(\frac{\partial g}{\partial z_2}\), \(\frac{\partial g}{\partial z_4}\) undergo substitutions \emph{contragredient} to those of the \(z_\alpha\). Now in (5) let \(g(z_\alpha)\) be first \(f(z_\alpha)\), then the form \(\mathsf{X}(z_\alpha)\) we used above. We thus find two simultaneous invariants with just the dimensions \NFolio{II}{696}\(\sigma=3\) and 5 in each set of variables, and both also go into themselves when the two sets are interchanged. We denote these two invariants by \(\mathsf{A}(z_\alpha | y_\alpha)\) and \(\mathsf{B}(z_\alpha | y_\alpha)\) and find their explicit forms to be:
\[\mathsf{A}=\sum_{\alpha}(z_\alpha^3+3z_{2\alpha}z_{4\alpha}^2)(y_\alpha^3+3y_{2\alpha}y_{4\alpha}^2), \tag{6}\]
\[\mathsf{B}=\sum_{\alpha}(5z_\alpha^4z_{2\alpha}+z_{4\alpha}^5-10z_\alpha z_{2\alpha}^2z_{4\alpha}^2)(5y_\alpha^4y_{2\alpha}+y_{4\alpha}^5-10y_\alpha y_{2\alpha}^2y_{4\alpha}^2). \tag{7}\]

The situation now is that the two invariants \(\mathsf{A}\) and \(\mathsf{B}\) fully replace Gordan's forms \(f_\varphi\) and \(\Theta_H\). By Gordan's results, \(\mathsf{A}\) and \(\mathsf{B}\) must be expressible in the forms we already have, \((z, y)\), \(f\), \(f_\varphi\), \(\Theta_H\), using constant coefficients \(a\), \(b\), \(\alpha\), \(\ldots\), as follows:
\[\begin{aligned} \mathsf{A} &= af_\varphi+b\cdot(z, y)^3, \\ \mathsf{B} &= \alpha\Theta_H+\beta f(z_\alpha)f(y_\alpha)(z, y)+\gamma f_\varphi\cdot(z, y)^2+\delta\cdot(z, y)^5,\end{aligned}\]
as one readily checks from the dimensions of the forms in question. Now if the two coefficients \(a\), \(\alpha\) were not both nonzero, \(\mathsf{A}\) or \(\mathsf{B}\) would contain the factor \((z, y)\) and would have to be identically zero if we set
\[y_1=z_2=z_4=0.\]
But this happens for neither \(\mathsf{A}\) nor \(\mathsf{B}\), so \(a\gtrless 0\) and \(\alpha\gtrless 0\); in turn, we can then express \(f_\varphi\) and \(\Theta_H\) in terms of \(\mathsf{A}\), \(\mathsf{B}\), \(f(y_\alpha)\), \(f(z_\alpha)\), and \((z, y)\).

According to Gordan's table, no other forms come into play for the four selected degrees of transformation, so we have the result: \emph{For the orders \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\), the left-hand side of the correspondence equation can be written as an integral rational expression in the five forms \((z, y)\), \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{Z}\), \(\mathsf{H}\).}

\SecHead{\SecMark{2-6-6-s10}{§ 10. Final calculation of the correspondence equations of level seven for n=3, 6, 19, 12}}{§ 10.}{Final calculation of the correspondence equations of level seven for \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\).}
In setting up the equations \(\Phi(z_\alpha | y_\alpha)=0\) for the four orders \(n=3,\penalty300  6,\penalty300  19,\penalty300  12\) in terms of the five forms \((z, y)\), \(\mathsf{A}\), \(\mathsf{B}\), \(\mathsf{Z}\), \(\mathsf{H}\), with numerical coefficients \(\alpha, \beta, \gamma\ldots\), we use the fact that in the three cases \(n=3, 6, 19\) the equations in question must be irreducible. For \(n=12\) we likewise keep to the irreducible correspondence, so here we are dealing with a correspondence equation of degree six. \NFolio{II}{697}We now set up the following equations:
\[\begin{aligned} n&=3, \quad (z, y)=0, \\ n&=6, \quad \mathsf{A}+\alpha\cdot(z, y)^3=0, \\ n&=19, \quad \mathsf{B}+\alpha\cdot\mathsf{A}\cdot(z, y)^2+\beta\cdot(z, y)^5=0, \\ n&=12, \quad \alpha\cdot\mathsf{Z}+\beta\cdot\mathsf{H}+\gamma\cdot\mathsf{B}\cdot(z, y)+\delta\cdot\mathsf{A}^2+\varepsilon\cdot\mathsf{A}\cdot(z, y)^3+\zeta\cdot(z, y)^6=0. \end{aligned}\]
In the second and third of these we could set the coefficients of the first terms directly equal to 1; for if those coefficients were zero, the equations would obviously not be irreducible.

For \(n=3\) the equation is already in its final form, and it does indeed agree with our preliminary statement on this point in \Go{en-2-6-6-s6}{§ 6}. For the other three equations, we must now consider how to calculate the coefficients \(\alpha\), \(\beta\), \(\ldots\) that are still undetermined.

For this, let us first go back to what we did in \Go{en-2-6-6-s7}{§ 7}, where we used \(g(z_\alpha)\) to cut out the \(\Phi(n)\) points of the \(C_4\) assigned to the vertex \(z_1=z_4=0\) of the coordinate triangle. We should not, however, overlook the fact that the equations just set up refer to the scheme
\[\begin{pmatrix} \sqrt{-n}, & 0 \\ 0, & -\sqrt{-n} \end{pmatrix},\]
whereas the calculation of \(g(z_\alpha)\) in \Go{en-2-6-6-s7}{§ 7} was based on the scheme \(\begin{pmatrix} n, & 0 \\ 0, & 1 \end{pmatrix}\). As a result, \(\Phi(z_1,\penalty300  z_2,\penalty300  z_4 | 0,\penalty300  1,\penalty300  0)\) need not lead directly to \(g(z_\alpha)\), but may lead to one of the two expressions that come from \(g(z_\alpha)\) by cyclic permutation of the \(z_\alpha\). The quickest way to decide which case we have is always to require the right-hand side of the identity (1) below to acquire the same factor under \(S\) as the left-hand side. --- With \(g(z_\alpha)\) chosen correctly in this sense, we have the identity:
\[\Phi(z_1, z_2, z_4 | 0, 1, 0)=c\cdot g(z_\alpha)+h(z_\alpha)\cdot f(z_\alpha), \tag{1}\]
where \(h(z_\alpha)\) is a homogeneous integral expression of dimension \((\sigma-4)\), which of course occurs only in cases where \(\sigma\geqq 4\).

This identity now gives us, as follows, a number of equations for determining the numerical coefficients \(\alpha\), \(\beta\), \(\ldots\) in the expressions set up at the beginning of this section. The \NFolio{II}{698}forms \((z, y)\), \(\mathsf{A}\), \(\ldots\) take the following special forms in the case \(y_1=y_4=0\), \(y_2=1\):
\[\begin{gathered} (z, y)=z_2, \quad \mathsf{A}=z_2^3+3z_1^2z_4, \quad \mathsf{B}=z_2^5+5z_1z_4^4-10z_1^2z_2^2z_4, \\ \mathsf{Z}=z_1^4z_4^2-4z_1z_2z_4^4, \quad \mathsf{H}=0. \end{gathered}\]
If we substitute these in the expressions above, we get, for example, for \(n=19\):
\[\begin{gathered} z_2^5+5z_1z_4^4-10z_1^2z_2^2z_4+\alpha(z_2^5+3z_1^2z_2^2z_4)+\beta z_2^5 \\ =c(z_2^5+z_1^2z_2^2z_4-z_1z_4^4). \end{gathered} \tag{2}\]
The reason no linear form \(h(z_\alpha)\) multiplied by \(f(z_\alpha)\) occurs here is that all the terms of equation (2) acquire the factor \(\varepsilon^5\) under \(S\), and none of the three products \(z_\alpha f(z)\) does so. The identity (2) now gives at once
\[\alpha+\beta+1=c, \quad 3\alpha-10=c, \quad 5=-c,\]
so the final values are \(\alpha=\frac{5}{3}\), \(\beta=-\frac{23}{3}\). In the case \(n=6\), too, the procedure we have outlined takes us to our goal, and we find \(\alpha=-1\). For \(n=12\), on the other hand, we have so far only two equations for the six unknown numbers. Here, then, we shall fall back on our old method of expanding the proposed equation \(\Phi(z_i | y_i)=0\) in ascending powers of \(r\) and setting the coefficient of each power identically equal to zero. In this way, we can always reach our goal in the higher cases too. Of course, we may find that one or more coefficients remain undetermined no matter how many terms of the expansion in powers of \(r\) we bring in. In that case there will be algebraic relations among the simultaneous invariants from which we built up the form \(\Phi(z_\alpha | y_\alpha)\) in those higher cases. Naturally, to tell which coefficients really do stay undetermined for a given \(\Phi(z_\alpha | y_\alpha)\), we will still have to examine only a finite number of terms of the power series expansion in \(r\). The theorems on the valence of integral modular forms will let us determine the details without difficulty in each case.

But the complication we have just described, the appearance of algebraic relations among the forms of the full system, does not yet arise at all in our case \(n=12\). So we calculate the coefficients \(\alpha\), \(\beta\), \(\ldots\) directly in the way indicated, and \emph{find, for all four cases, the following final forms of the correspondence equations:} \NFolio{II}{699}\[\begin{aligned} n&=3, \quad (z, y)=0, \\ n&=6, \quad \mathsf{A}-(z, y)^3=0, \\ n&=19, \quad 3\mathsf{B}+5\mathsf{A}\cdot(z, y)^2-23(z, y)^5=0, \\ n&=12, \quad 45\mathsf{H}-9\mathsf{B}\cdot(z, y)-5\mathsf{A}^2-35\mathsf{A}\cdot(z, y)^3+49(z, y)^6=0. \end{aligned}\]

\SecHead{\SecMark{2-6-6-s11}{§ 11. Some correspondence equations for the groups Γ₉₆ and Γ₃₈₄}}{§ 11.}{Some correspondence equations for the groups \(\Gamma_{96}\) and \(\Gamma_{384}\).}
For the two groups of levels 8 and 16, Mr. Fiedler l. c. has derived the full systems of simultaneous invariants in all the cases we have to distinguish. Here too, however, by far the largest number of correspondence equations actually calculated belong to the contragredient case, that is, for \(\Gamma_{96}\) to orders \(n=4h+3\), and for \(\Gamma_{384}\) to \(n=8h+7\). Let it suffice, then, to confine our account to this range, especially since this is where things are simplest throughout.

For \(\Gamma_{96}\) in the contragredient case, the full system of forms consists of the three expressions
\[\left\{\begin{aligned} \mathsf{A}_1 &= z_1y_1+z_2y_2+z_3y_3, \\ \mathsf{A}_2' &= z_2z_3y_2y_3+z_3z_1y_3y_1+z_1z_2y_1y_2, \\ \mathsf{A}_3 &= z_1z_2z_3y_1y_2y_3\end{aligned}\right. \tag{1}\]
of dimensions \(\sigma=1, 2, 3\). We can simplify the resulting equations, however, by replacing the second form, \(\mathsf{A}_2'\), by
\[\mathsf{A}_2=\mathsf{A}_1^2-4\mathsf{A}_2'.\tag{2}\]
Here are some examples of modular correspondence equations in their final form that belong to this case:
\[\begin{aligned} n&=3, \quad \mathsf{A}_1=0, \\ n&=11, \quad \mathsf{A}_1^3-16\mathsf{A}_3=0, \\ n&=19, \quad \mathsf{A}_1^5-16\mathsf{A}_3(4\mathsf{A}_2+3\mathsf{A}_1^2)=0. \end{aligned}\]
The considerations of the preceding section apply throughout their derivation.

For the group \(\Gamma_{384}\) in the case \(n=8h+7\), Mr. Fiedler likewise arrives at a full system of \emph{three} forms that, moreover, agree exactly in shape with the three forms (1). Let us, \NFolio{II}{700}however, call them \(\mathsf{B}_1\), \(\mathsf{B}_2'\), \(\mathsf{B}_3\) now, to reflect the different meaning of the \(z_i\), \(y_i\), and introduce the form \(\mathsf{B}_2\) by the equation \(\mathsf{B}_2=\mathsf{B}_1^2-4\mathsf{B}_2'\) just as in (2). Here Mr. Fiedler has carried the calculation of the final correspondence equations to quite considerable orders \(n\); we reproduce his results here in full:
\[\begin{aligned} n&=7, & &\mathsf{B}_1=0, \\ n&=15, & &\mathsf{B}_1\mathsf{B}_2+4\mathsf{B}_3=0, \\ n&=23, & &\mathsf{B}_1^3-4\mathsf{B}_3=0, \\ n&=31, & &\mathsf{B}_2^2-4\mathsf{B}_1\mathsf{B}_3=0, \\ n&=39, & &\mathsf{B}_1^5\mathsf{B}_2+8\mathsf{B}_1^4\mathsf{B}_3-20\mathsf{B}_1^2\mathsf{B}_2\mathsf{B}_3-144\mathsf{B}_1\mathsf{B}_3^2-4\mathsf{B}_2^2\mathsf{B}_3=0, \\ n&=47, & &\mathsf{B}_2^3-4\mathsf{B}_1^3\mathsf{B}_3-24\mathsf{B}_1\mathsf{B}_2\mathsf{B}_3-128\mathsf{B}_3^2=0, \\ n&=55, & &\mathsf{B}_1^7\mathsf{B}_2+8\mathsf{B}_1^6\mathsf{B}_3-40\mathsf{B}_1^4\mathsf{B}_2\mathsf{B}_3-16\cdot 19\mathsf{B}_1^3\mathsf{B}_3^2-28\mathsf{B}_1^2\mathsf{B}_2^2\mathsf{B}_3 \\ & & &-96\mathsf{B}_1\mathsf{B}_2\mathsf{B}_3^2-4\mathsf{B}_2^3\mathsf{B}_3+512\mathsf{B}_3^3=0, \\ n&=71, & &\mathsf{B}_1^9-84\mathsf{B}_1^4\mathsf{B}_2\mathsf{B}_3-36\mathsf{B}_1^2\mathsf{B}_2^2\mathsf{B}_3-112\mathsf{B}_1^3\mathsf{B}_3^2-48\mathsf{B}_1^6\mathsf{B}_3 \\ & & &-4\mathsf{B}_2^3\mathsf{B}_3-96\mathsf{B}_1\mathsf{B}_2\mathsf{B}_3^2-64\mathsf{B}_3^3=0, \\ n&=79, & &\mathsf{B}_2^5-4\mathsf{B}_1^7\mathsf{B}_3-40\mathsf{B}_1^5\mathsf{B}_2\mathsf{B}_3-112\mathsf{B}_1^4\mathsf{B}_3^2-112\mathsf{B}_1^3\mathsf{B}_2^2\mathsf{B}_3 \\ & & &-13\cdot 32\mathsf{B}_1^2\mathsf{B}_2\mathsf{B}_3^2-84\mathsf{B}_1\mathsf{B}_2^3\mathsf{B}_3-3\cdot 128\mathsf{B}_2^2\mathsf{B}_3^2+512\mathsf{B}_1\mathsf{B}_3^3=0. \end{aligned}\]

Of the orders not congruent to 7 modulo 8, Mr. Fiedler also treated \(n=21\) and \(n=35\); for the equations themselves, however, see l. c.~---

The correspondence equations we have given contain a long series of those \emph{irrational modular equations} that we considered in detail above (\Go{en-f-II-154}{p. 154} ff.). To make this plain from the very form of our present equations, we have to put them in inhomogeneous form by introducing \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1-\lambda}\), and so on. To make the connection with the traditional formulas more direct, however, we prefer here to use the notation \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\) rather than \(\sqrt[8]{\lambda}\), \(\sqrt[8]{1-\lambda}\), defining it, according to I, \Go{en-f-I-665}{p. 665}, by
\[\sqrt[4]{k'}:1:\sqrt[4]{k}=z_1:e^{-\frac{\pi i}{8}}z_2:e^{-\frac{\pi i}{4}}z_3.\tag{3}\]
For the transformed moduli we write \(\sqrt[4]{l}\), \(\sqrt[4]{l'}\), as before (\Go{en-f-II-157}{p. 157}), but in contrast to (3) we set:
\[\sqrt[4]{l'}:1:\sqrt[4]{l}=y_1:e^{\frac{9\pi i}{8}}y_2:e^{\frac{\pi i}{4}}y_3. \tag{4}\]
In place of the \(y_1\), \(y_2\), \(y_3\) first yielded by the transformation, \NFolio{II}{701}we have thus put \(y_1\), \(-\frac{1+i}{\sqrt{2}}y_2\), \(iy_3\). But this change is an operation of the \(G_{384}\), so what we have done comes down simply to a change of the scheme of the transformation. The advantage, though, is that the products \(\mathsf{B}_1z_2^{-1}y_2^{-1}\), \(\mathsf{B}_2'z_2^{-2}y_2^{-2}\), and \(\mathsf{B}_3z_2^{-3}y_2^{-3}\), which we at once call \(\mathsf{B}_1\), \(\mathsf{B}_2'\), \(\mathsf{B}_3\) again, take the simple forms:
\[\left\{\begin{aligned} \mathsf{B}_1 &= \sqrt[4]{kl}+\sqrt[4]{k'l'}-1, \\ \mathsf{B}_2' &= \sqrt[4]{klk'l'}-\sqrt[4]{kl}-\sqrt[4]{k'l'}, \\ \mathsf{B}_3 &= -\sqrt[4]{klk'l'}. \end{aligned}\right. \tag{5}\]
We naturally continue to define the expression \(\mathsf{B}_2\) by the equation \(\mathsf{B}_2=\mathsf{B}_1^2-4\mathsf{B}_2'\). The explicit forms of the irrational modular equations belonging to \(\Gamma_{384}\) now follow simply by substituting expressions (5) into the equations given above.

Likewise, for \(\Gamma_{96}\) we have the following inhomogeneous expressions for the three forms \(\mathsf{A}\):
\[\left\{\begin{aligned} \mathsf{A}_1 &= \sqrt{kl}+\sqrt{k'l'}-1, \\ \mathsf{A}_2' &= \sqrt{klk'l'}-\sqrt{kl}-\sqrt{k'l'}, \\ \mathsf{A}_3 &= -\sqrt{klk'l'}. \end{aligned}\right. \tag{6}\]

Here the equation that occurs for \(n=3\), \(\mathsf{A}_1=0\), does indeed give us once more \emph{Legendre's modular equation}, which we had already found by another route on \Go{en-f-II-154}{p. 154}. The equation \(\mathsf{B}_1=0\) that occurs for \(n=7\) gives \emph{Gützlaff's modular equation} in (3) \Go{en-f-II-155}{p. 155}.

Let us also recast the equation \(\mathsf{A}_1^3=16\mathsf{A}_3\) found for \(n=11\) for \(\Gamma_{96}\) by taking cube roots. It then gives the irrational modular equation
\[\sqrt{kl}+\sqrt{k'l'}+2\sqrt[3]{2}\sqrt[6]{klk'l'}=1, \tag{7}\]
which we should identify as the correspondence equation of the normal subgroup \(\Gamma_{3\cdot 96}\) of level 24 that comes from \(\Gamma_{96}\) by adjoining \(\sqrt[3]{kk'}\). In the same way, for the degree of transformation \(n=23\) we find from \(\mathsf{B}_1^3=4\mathsf{B}_3\) the equation: \NFolio{II}{702}\[\sqrt[4]{kl}+\sqrt[4]{k'l'}+\sqrt[3]{4}\sqrt[12]{klk'l'}=1\FnM \tag{8}\]\FnT{Equations (8) and (9) were already given provisionally above (p. 157); but the numerical coefficients of the third terms on the left were given incorrectly there.}
This is clearly to be classed as a correspondence equation of level 48.

Equation (7) can be derived from formulas that Schröter worked out in his paper \emph{“De aequationibus modularibus”\Qm{51}\Qt{51}{“On modular equations”}} cited on \Go{en-f-II-158}{p. 158}, while equation (8) was first given by Mr. Hurwitz\Fn{See his note in Mathem. Annalen vol. 17 p. 69 (1879). Cf. also Schröter in vol. V of Acta Math., p. 208 (1884).}.

To the group \(\Gamma_{3\cdot 384}\) of level 48 just mentioned, or to its system of moduli \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\), \(\sqrt[12]{kk'}\), there belongs one more relation, which Mr. Hurwitz l. c. calculated for \(n=47\). It reads:
\[\begin{gathered} [2(\sqrt[4]{kl}+\sqrt[4]{k'l'}-1)-\sqrt[3]{4}\sqrt[12]{klk'l'}]^2 \\ =8(\sqrt{kl}+\sqrt{k'l'}+1)-7\sqrt[3]{16}\sqrt[6]{klk'l'}. \end{gathered} \tag{9}\]
Once we substitute the values (5) in the equation given above for \(n=47\), a short intermediate calculation leads to the formula just given. --- Naturally, relations (7), (8), (9) represent correspondences on the space curves in \(R_3\), one associated with the system of moduli \(\sqrt{k}\), \(\sqrt{k'}\), \(\sqrt[6]{kk'}\) and the other with \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\), \(\sqrt[12]{kk'}\).~---

The examples we have treated here, however, by no means exhaust the subject of these investigations. In particular, extending our considerations to correspondences of nonvanishing valence would give us many new forms of irrational modular equations. On this point, though, we must refer to the work of Schröter, Krause, and others, which we have often mentioned.

\ShortRule
As we now bring this last application of the theory of modular functions to a close as well, let us state once again the chief purpose behind the whole account we have just finished. For all the many individual investigations we had to go through, it was never \NFolio{II}{703}our sole and essential aim to push as far as possible in specialized research. We should rather admit at once that for the most part we drew only on the elementary parts of geometry and number theory and, to some extent, of function theory and group theory as well. But that all these different disciplines grow together, in the theory of modular functions as we have developed it, into one whole carried by living intuition: in this above all the value of the theory seems to lie.

We already suggested once, at the end of vol. I, that this way of looking at mathematics, which we have now applied to elliptic modular functions, reaches much further still. Indeed, carrying what we have done so far further leads straight into the theory we pointed to there, the theory of automorphic functions of the most general kind. Let what we have now achieved, then, become the foundation on which we treat the general automorphic functions!

To be sure, our present account does not seem capable of being generalized in every respect. For automorphic functions of a more general kind, we lack all the aids that the connection with doubly periodic functions gave us for the theory of modular functions. We were glad to draw on these functions (especially in the present second volume), both to bring out properties of modular functions rich in connections and to have concrete formulas at hand. But this made our argument easier in two essential ways (if we may touch once more on a few details). First, we did not have to prove the existence of the function \(J(\omega)\) starting from the mapping and using Riemann's principles, since at the time we instead started from the already known function \(J(\omega)\) and sought its mapping onto the \(\omega\)-plane. Second, we did not have to investigate the analytic laws of formation of modular forms from first principles, since the representations of \(g_2\), \(g_3\), \(\Delta\) in vol. I, and later the representations of the moduli of higher levels by \(\vartheta\) series and so on, came directly from the theory of doubly periodic functions. The general theory of automorphic functions has no corresponding aid in either respect. But we need not take this as a drawback of the theory in question: rather, the very fact that it borrows nothing from a discipline outside it gives the account of it a more unified character.

\NFolio{II}{704}The breadth of our account so far, however, will allow us to proceed much more briefly and abstractly when we take up the automorphic functions. After all, the modular functions were meant to provide the introduction to the general theory, and from now on we shall always keep them at hand to illustrate what happens in general. I hope that the length of this work has achieved at least this: that everyone who wants to enter into these theories finds here, gathered in one place, all that is needed for it.

\clearpage
\UnitStart{Z}{1}{Register. Index and corrections}{4}
\NFolio{II}{705}\ChapTitle{\SecMark{Z-h5}{Subject index}Subject index.}

\IdxBegin
\IdxItem{Abel's relations || between the division values \(\wp_{\lambda\mu}\), \(\wp_{\lambda\mu}'\) II, \Go{en-f-II-284}{284}\Fn{II, \Go{en-f-II-284}{284} means: second volume, page 284.}.}
\IdxItem{Abel's theorem || for the integrals of a Riemann surface II, \Go{en-f-II-481}{481}.}
\IdxItem{Algebraic configurations || I, \Go{en-f-I-543}{543}, set of all such configurations of arbitrary genus \(p\) II, \Go{en-f-II-527}{527}.}
\IdxItem{Algebraic forms || on a plane curve II, \Go{en-f-II-498}{498}.}
\IdxItem{Algebraic forms || on a Riemann surface II, \Go{en-f-II-486}{486}.}
\IdxItem{Algebraic functions || of two points of a Riemann surface II, \Go{en-f-II-668}{668} ff.}
\IdxItem{Algebraic functions || on a Riemann surface I, \Go{en-f-I-496}{496}.}
\IdxItem{Algebraic functions || , representation by integrals of the second kind I, \Go{en-f-I-540}{540}.}
\IdxItem{Algebraic representation || of correspondences of negative valence and singular correspondences II, \Go{en-f-II-676}{676}.}
\IdxItem{Algebraic representation || of correspondences of positive valence II, \Go{en-f-II-673}{673}.}
\IdxItem{Ambiguous quadratic forms || II, \Go{en-f-II-162}{162}, \Go{en-f-II-164}{164}.}
\IdxItem{Automorphic functions || , definition I, \Go{en-f-I-763}{763}, see also II, \Go{en-f-II-703}{703}.}
\IdxItem{Basis || of correspondences on an arbitrary Riemann surface II, \Go{en-f-II-549}{549}.}
\IdxItem{Basis || of integral algebraic forms on a Riemann surface II, \Go{en-f-II-490}{490}.}
\IdxItem{Bilinear processes || for forming moduli of higher level II, \Go{en-f-II-320}{320} ff.}
\IdxItem{Boundary || , natural, of an analytic function I, \Go{en-f-I-110}{110}.}
\IdxItem{Boundary value problem || I, \Go{en-f-I-510}{510}, for a circular domain I, \Go{en-f-I-512}{512}.}
\IdxItem{Branching scheme || of normal congruence groups II, \Go{en-f-II-416}{416}.}
\IdxItem{Branching theorem || I, \Go{en-f-I-346}{346}.}
\IdxItem{Canonical system of cross-cuts || of a Riemann surface I, \Go{en-f-I-495}{495}.}
\IdxItem{Canonical system of cross-cuts || of a Riemann surface I, \Go{en-f-I-495}{495}.}
\IdxItem{Characters || of an algebraic correspondence II, \Go{en-f-II-550}{550}, \Go{en-f-II-625}{625}, \Go{en-f-II-634}{634}.}
\IdxItem{Circular-arc triangles || , geometric theorems I, \Go{en-f-I-83}{83}.}
\IdxItem{Circular transformation || , direct I, \Go{en-f-I-82}{82}, indirect I, \Go{en-f-I-89}{89}.}
\IdxItem{Class number relations || , history II, \Go{en-f-II-202}{202}, \Go{en-f-II-635}{635}.}
\IdxItem{Class number relations || of arbitrary prime level II, \Go{en-f-II-661}{661} ff.}
\IdxItem{Class number relations || of level one II, \Go{en-f-II-184}{184}.}
\IdxItem{Class number relations || of levels seven and eleven II, \Go{en-f-II-658}{658}, \Go{en-f-II-664}{664}.}
\IdxItem{Class number relations || of levels three and five II, \Go{en-f-II-234}{234}, \Go{en-f-II-232}{232}.}
\IdxItem{Classification of subgroups || by level I, \Go{en-f-I-388}{388} ff.}
\IdxItem{Classification of subgroups || of the modular group into classes I, \Go{en-f-I-362}{362}.}
\NFolio{II}{706}\IdxItem{Cogredient systems || of binary variables II, \Go{en-f-II-131}{131}.}
\IdxItem{Coincidences || in algebraic correspondences II, \Go{en-f-II-538}{538}, \Go{en-f-II-552}{552}.}
\IdxItem{Coincidences || in modular correspondences II, \Go{en-f-II-610}{610}, \Go{en-f-II-630}{630}.}
\IdxItem{Coincidences || in modular equations II, \Go{en-f-II-174}{174}.}
\IdxItem{Collineation group || \(G_{168}\) of the plane curve of order 4 and level 7 I, \Go{en-f-I-705}{705} ff.}
\IdxItem{Collineations || of the elliptic normal curve into itself II, \Go{en-f-II-242}{242}, \Go{en-f-II-264}{264}.}
\IdxItem{Complex multiplication || of Abelian functions II, \Go{en-f-II-533}{533}.}
\IdxItem{Complex multiplication || of elliptic functions II, \Go{en-f-II-192}{192}.}
\IdxItem{Composition method || of Schwarz and Neumann I, \Go{en-f-I-514}{514}.}
\IdxItem{Composition || of two groups, general considerations I, \Go{en-f-I-402}{402}.}
\IdxItem{Congruence character || of subgroups of class \(n\) I, \Go{en-f-I-417}{417}.}
\IdxItem{Congruence groups || of level \(n\) I, \Go{en-f-I-388}{388}, \Go{en-f-I-400}{400}.}
\IdxItem{Congruence modulus || of level \(n\), definition I, \Go{en-f-I-614}{614}.}
\IdxItem{Conjugacy || of modular substitutions I, \Go{en-f-I-263}{263} ff.}
\IdxItem{Conjugate and normal subgroups || I, \Go{en-f-I-268}{268}, \Go{en-f-I-288}{288}, \Go{en-f-I-316}{316}, \Go{en-f-I-599}{599} ff.}
\IdxItem{Contact curves || of order 3 for a plane curve of order 4 I, \Go{en-f-I-716}{716}.}
\IdxItem{Contact forms || on an arbitrary Riemann surface II, \Go{en-f-II-509}{509}.}
\IdxItem{Continued fraction expansion || of modular substitutions I, \Go{en-f-I-220}{220}.}
\IdxItem{Contragredience || , especially for the ternary group \(G_{168}\) II, \Go{en-f-II-693}{693} ff.}
\IdxItem{Contragredience || of two systems of variables II, \Go{en-f-II-385}{385}.}
\IdxItem{Correspondence principle || II, \Go{en-f-II-521}{521}, \Go{en-f-II-539}{539}, \Go{en-f-II-553}{553}.}
\IdxItem{Correspondence theory || , history II, \Go{en-f-II-518}{518}.}
\IdxItem{Correspondences || , division into singular and ordinary II, \Go{en-f-II-534}{534}.}
\IdxItem{Correspondences || on a Riemann surface II, \Go{en-f-II-520}{520} ff.}
\IdxItem{Covariant processes || for forming modular forms I, \Go{en-f-I-119}{119}, \Go{en-f-I-733}{733}, II, \Go{en-f-II-411}{411}.}
\IdxItem{Cross-ratio || \(\lambda\), as a function of \(J\) I, \Go{en-f-I-15}{15}, \Go{en-f-I-69}{69}.}
\IdxItem{Cross-ratio || , as a modular function I, \Go{en-f-I-305}{305}, \Go{en-f-I-613}{613} ff.}
\IdxItem{Curve of cone vertices || in a net of surfaces of order 2 I, \Go{en-f-I-729}{729}.}
\IdxItem{Curves || in higher-dimensional spaces, method of projection and intersection I, \Go{en-f-I-560}{560} ff., II, \Go{en-f-II-243}{243}.}
\IdxItem{Cyclic groups || , associated fundamental domains I, \Go{en-f-I-186}{186} ff.}
\IdxItem{Cyclic groups || within the prime-number group \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{en-f-I-427}{427} ff.}
\IdxItem{Deformation || of plane or spatial figures to illustrate group-theoretic or function-theoretic relations I, \Go{en-f-I-77}{77} ff., 81, 294, 299, 328.}
\IdxItem{Degree reduction || of modular equations I, \Go{en-f-I-490}{490}, \Go{en-f-I-649}{649}, \Go{en-f-I-752}{752}, II, \Go{en-f-II-427}{427}.}
\IdxItem{Differential equation || for the period ratio \(\omega\) I, \Go{en-f-I-63}{63}.}
\IdxItem{Differential equation || for the periods \(\omega_1\), \(\omega_2\) I, \Go{en-f-I-34}{34}.}
\IdxItem{Differential equation || of the \(s\)-function I, \Go{en-f-I-63}{63}, \Go{en-f-I-97}{97}.}
\IdxItem{Differential equations || , linear homogeneous, of order 2 I, \Go{en-f-I-35}{35}.}
\IdxItem{Differentiation process || for forming modular forms I, \Go{en-f-I-117}{117}, \Go{en-f-I-616}{616}, II, \Go{en-f-II-559}{559}.}
\IdxItem{Digredience || for the icosahedral group II, \Go{en-f-II-139}{139}.}
\IdxItem{Dihedral groups || within the prime-number group \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{en-f-I-465}{465} ff.}
\IdxItem{Discriminant || \(\Delta\), I, \Go{en-f-I-13}{13}, \Go{en-f-I-15}{15}, product expansion I, \Go{en-f-I-154}{154}.}
\IdxItem{Division equation || , special II, \Go{en-f-II-11}{11}, \Go{en-f-II-14}{14} ff.}
\IdxItem{Division || of doubly periodic functions II, \Go{en-f-II-7}{7}.}
\IdxItem{Division polygon || II, \Go{en-f-II-20}{20}, its basis II, \Go{en-f-II-560}{560}.}
\NFolio{II}{707}\IdxItem{Division values || of doubly periodic functions II, \Go{en-f-II-8}{8}, of the \(\sigma\)-function II, \Go{en-f-II-22}{22}.}
\IdxItem{Divisions of surfaces || for group-theoretic or function-theoretic purposes I, \Go{en-f-I-68}{68}, \Go{en-f-I-329}{329}.}
\IdxItem{Divisions of surfaces || , regular and symmetric I, \Go{en-f-I-296}{296}, \Go{en-f-I-300}{300}, \Go{en-f-I-334}{334} ff.}
\IdxItem{Divisions of the plane || as substitutes for Riemann surfaces of genus \(p=0\) I, \Go{en-f-I-66}{66}.}
\IdxItem{Divisions of the plane || , regular-symmetric, by straight lines I, \Go{en-f-I-107}{107}.}
\IdxItem{Doubly periodic functions || , group-theoretic treatment II, \Go{en-f-II-3}{3}.}
\IdxItem{Doubly periodic functions || I, \Go{en-f-I-147}{147}, especially \(\wp(u)\), \(\wp'(u)\) I, \Go{en-f-I-149}{149}.}
\IdxItem{Dyck's theorem || on group generation I, \Go{en-f-I-455}{455}.}
\IdxItem{Eisenstein series || for \(g_2\) and \(g_3\) I, \Go{en-f-I-151}{151}.}
\IdxItem{Elliptic functions || , fundamental problems of their theory II, \Go{en-f-II-5}{5}.}
\IdxItem{Elliptic integrals || , normal forms for those of the first kind I, \Go{en-f-I-22}{22}.}
\IdxItem{Elliptic normal curves || I, \Go{en-f-I-568}{568}, II, \Go{en-f-II-237}{237} ff.}
\IdxItem{Equations with one parameter || , general considerations I, \Go{en-f-I-131}{131}.}
\IdxItem{Equivalence || of binary quadratic forms I, \Go{en-f-I-244}{244}, \Go{en-f-I-259}{259}.}
\IdxItem{Equivalence || of point systems on Riemann surfaces I, \Go{en-f-I-562}{562}.}
\IdxItem{Equivalence || of points of a plane with respect to linear substitutions or groups of substitutions I, \Go{en-f-I-184}{184}, \Go{en-f-I-217}{217}.}
\IdxItem{Equivalence || , relative, with respect to a subgroup of the modular group I, \Go{en-f-I-310}{310}.}
\IdxItem{Existence theorem || for arbitrary Riemann surfaces I, \Go{en-f-I-508}{508}.}
\IdxItem{Existence theorem || for modular functions I, \Go{en-f-I-588}{588}.}
\IdxItem{Expansion functions || , arithmetic, as coefficients of power series for modular forms and integrals II, \Go{en-f-II-359}{359}, \Go{en-f-II-579}{579} ff.}
\IdxItem{Extension || of a group by reflections I, \Go{en-f-I-200}{200} ff.}
\IdxItem{Extension || of Galois modulus problems I, \Go{en-f-I-740}{740}.}
\IdxItem{Extension || of the modular group I, \Go{en-f-I-223}{223}.}
\IdxItem{Extension || of the transformation of order \(n\) II, \Go{en-f-II-48}{48}.}
\IdxItem{Families || of equivalent point systems I, \Go{en-f-I-562}{562}.}
\IdxItem{Fixed points || of a linear substitution I, \Go{en-f-I-164}{164}.}
\IdxItem{Form problems || of normal subgroups I, \Go{en-f-I-620}{620} ff.}
\IdxItem{Form-theoretic approach || to resolvents I, \Go{en-f-I-757}{757}, II, \Go{en-f-II-54}{54}.}
\IdxItem{Form-theoretic treatment || of algebraic functions II, \Go{en-f-II-484}{484} ff.}
\IdxItem{Form-theoretic treatment || of integrals of the three kinds II, \Go{en-f-II-495}{495} ff.}
\IdxItem{Form-theoretic treatment || on a ternary basis II, \Go{en-f-II-497}{497} ff.}
\IdxItem{Forms || , integral algebraic, on an arbitrary Riemann surface II, \Go{en-f-II-487}{487}.}
\IdxItem{Forms || , integral binary quadratic I, \Go{en-f-I-243}{243} ff.}
\IdxItem{Fourier series || for doubly periodic functions I, \Go{en-f-I-150}{150}.}
\IdxItem{Functional determinant method || for constructing resolvents I, \Go{en-f-I-638}{638}.}
\IdxItem{\(s\)-functions || , general theory I, \Go{en-f-I-93}{93} ff., as modular functions I, \Go{en-f-I-584}{584}.}
\IdxItem{Functions || \(\varphi\) on an arbitrary Riemann surface I, \Go{en-f-I-543}{543}.}
\IdxItem{Fundamental domain || of a group of linear substitutions I, \Go{en-f-I-185}{185}.}
\IdxItem{Fundamental domain || of a subgroup of the modular group I, \Go{en-f-I-310}{310} ff.}
\IdxItem{Fundamental domain || of the modular group I, \Go{en-f-I-210}{210}, \Go{en-f-I-227}{227}.}
\IdxItem{Fundamental problems || of the theory of moduli I, \Go{en-f-I-139}{139}, group-theoretic problem I, \Go{en-f-I-140}{140}, function-theoretic problem I, \Go{en-f-I-142}{142}.}
\IdxItem{Galois Hauptmoduln || I, \Go{en-f-I-602}{602}, \Go{en-f-I-612}{612} ff.}
\IdxItem{Galois imaginary numbers || I, \Go{en-f-I-420}{420}.}
\NFolio{II}{708}\IdxItem{Galois problems || of level \(n\) I, \Go{en-f-I-607}{607}.}
\IdxItem{Galois systems of moduli || I, \Go{en-f-I-604}{604}.}
\IdxItem{Galois's theorem || on the lowest resolvents of levels 5, 7 and 11 I, \Go{en-f-I-490}{490}.}
\IdxItem{Gauss sums || II, \Go{en-f-II-304}{304}.}
\IdxItem{Generating substitutions || of subgroups of the modular group I, \Go{en-f-I-315}{315}.}
\IdxItem{Generating substitutions || \(A\), \(B\), \(C\) of the extended modular group I, \Go{en-f-I-232}{232}.}
\IdxItem{Generating substitutions || \(S\), \(T\) of the modular group I, \Go{en-f-I-218}{218}.}
\IdxItem{Generation of groups || from given substitutions, general considerations I, \Go{en-f-I-452}{452}.}
\IdxItem{Genus || of a Riemann surface I, \Go{en-f-I-494}{494}.}
\IdxItem{Genus || of a subgroup of the modular group I, \Go{en-f-I-340}{340}.}
\IdxItem{Graphical representation || of linear substitutions I, \Go{en-f-I-165}{165}.}
\IdxItem{Green's theorem || I, \Go{en-f-I-523}{523}.}
\IdxItem{Groups || of the moduli \(y_\alpha\), \(z_\alpha\) II, \Go{en-f-II-313}{313}.}
\IdxItem{Groups || of the \(X_\alpha\) substitutions II, \Go{en-f-II-291}{291} ff., 303.}
\IdxItem{Gützlaff's modular equation || II, \Go{en-f-II-155}{155}.}
\IdxItem{Hauptmodul || , general definition I, \Go{en-f-I-591}{591}.}
\IdxItem{Hermite's table || for \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\) I, \Go{en-f-I-670}{670}.}
\IdxItem{Hermite's theorem || on products of \(n\) theta functions II, \Go{en-f-II-239}{239}.}
\IdxItem{Homogeneous modular substitutions and groups || I, \Go{en-f-I-392}{392} ff.}
\IdxItem{Hyperelliptic configurations || , general theory I, \Go{en-f-I-571}{571}, II, \Go{en-f-II-529}{529}.}
\IdxItem{Hyperelliptic configurations || , special I, \Go{en-f-I-652}{652}, II, \Go{en-f-II-447}{447} ff.}
\IdxItem{Hypergeometric series || for \(\omega_1\), \(\omega_2\) I, \Go{en-f-I-56}{56}.}
\IdxItem{Icosahedral groups || within the prime-number group \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{en-f-I-479}{479} ff.}
\IdxItem{Icosahedral irrationality and equation || I, \Go{en-f-I-105}{105}.}
\IdxItem{Icosahedral modular equations || II, \Go{en-f-II-150}{150}.}
\IdxItem{Icosahedral problem || and modulus problem, comparison I, \Go{en-f-I-124}{124} ff.}
\IdxItem{Icosahedral tessellation || I, \Go{en-f-I-106}{106}.}
\IdxItem{Ideal theory || , connection with the group-theoretic problem II, \Go{en-f-II-594}{594}.}
\IdxItem{Imaginary form || of the prime-number group \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{en-f-I-424}{424}.}
\IdxItem{Index || of a subgroup of the modular group I, \Go{en-f-I-310}{310}.}
\IdxItem{Index || of the principal congruence group of level \(n\) I, \Go{en-f-I-397}{397}.}
\IdxItem{Integral approach || to algebraic correspondences II, \Go{en-f-II-525}{525}.}
\IdxItem{Integral approach || to modular correspondences II, \Go{en-f-II-600}{600} ff., 611.}
\IdxItem{Integrals || of a Riemann surface I, \Go{en-f-I-501}{501} ff.}
\IdxItem{Integrals || of the first kind for congruence groups II, \Go{en-f-II-572}{572} ff.}
\IdxItem{Integrals || of the various kinds I, \Go{en-f-I-527}{527}, \Go{en-f-I-531}{531}, II, \Go{en-f-II-476}{476}.}
\IdxItem{Interchangeability of parameter and argument || in integrals of the third kind II, \Go{en-f-II-479}{479}.}
\IdxItem{Invariant-theoretic method || for modular correspondences II, \Go{en-f-II-690}{690}.}
\IdxItem{Invariant-theoretic method || for modular equations II, \Go{en-f-II-127}{127} ff.}
\IdxItem{Invariant-theoretic treatment || of doubly periodic functions I, \Go{en-f-I-2}{2}, II, \Go{en-f-II-270}{270}.}
\IdxItem{Invariants || of the biquadratic binary form I, \Go{en-f-I-3}{3} ff.}
\IdxItem{Invariants || , rational I, \Go{en-f-I-12}{12}, irrational and transcendental I, \Go{en-f-I-4}{4}, \Go{en-f-I-30}{30}.}
\IdxItem{Inversion || of class number relations II, \Go{en-f-II-234}{234}.}
\NFolio{II}{709}\IdxItem{Inversion theorem || for arbitrary Riemann surfaces II, \Go{en-f-II-512}{512}.}
\IdxItem{Invertibility || of modular equations II, \Go{en-f-II-56}{56}, \Go{en-f-II-122}{122}, \Go{en-f-II-599}{599}.}
\IdxItem{Irrationalities of the regular solids || as \(s\)-functions I, \Go{en-f-I-99}{99}, as modular functions I, \Go{en-f-I-353}{353}, \Go{en-f-I-612}{612}.}
\IdxItem{Irreducibility || of modular equations and correspondences II, \Go{en-f-II-56}{56}, \Go{en-f-II-599}{599}.}
\IdxItem{Isomorphism || of the \(X_\alpha\) group with itself II, \Go{en-f-II-309}{309}.}
\IdxItem{Jacobi's modular equations || II, \Go{en-f-II-151}{151}.}
\IdxItem{Jacobi's theorems || on the representation of integers by quaternary forms II, \Go{en-f-II-368}{368} ff.}
\IdxItem{Laws of formation || for elliptic functions I, \Go{en-f-I-149}{149} ff., II, \Go{en-f-II-277}{277} ff., 337 ff.}
\IdxItem{Laws of formation || for integrals of the first kind of prime level II, \Go{en-f-II-572}{572} ff.}
\IdxItem{Laws of formation || for modular forms of higher level II, \Go{en-f-II-280}{280}, \Go{en-f-II-289}{289}, \Go{en-f-II-351}{351} ff., 319.}
\IdxItem{Laws of formation || for modular forms of level one I, \Go{en-f-I-151}{151} ff.}
\IdxItem{Legendre's modular equation || II, \Go{en-f-II-154}{154}.}
\IdxItem{Legendre's normal form || of the elliptic integral of the first kind I, \Go{en-f-I-25}{25}.}
\IdxItem{Legendre's relation || I, \Go{en-f-I-117}{117}.}
\IdxItem{Level lines || of a linear substitution I, \Go{en-f-I-166}{166}.}
\IdxItem{Metacyclic and half-metacyclic subgroups || of level \(n\) I, \Go{en-f-I-460}{460}.}
\IdxItem{Minimal basis || of correspondences on a Riemann surface II, \Go{en-f-II-544}{544}, \Go{en-f-II-549}{549}.}
\IdxItem{Minimal basis || of integral algebraic forms on a Riemann surface II, \Go{en-f-II-491}{491}.}
\IdxItem{Modular correspondences || II, \Go{en-f-II-156}{156}, general theory II, \Go{en-f-II-598}{598} ff.}
\IdxItem{Modular equations || in irrational form II, \Go{en-f-II-154}{154}.}
\IdxItem{Modular equations || of higher level II, \Go{en-f-II-103}{103}, \Go{en-f-II-118}{118}, \Go{en-f-II-147}{147} ff.}
\IdxItem{Modular equations || of level one II, \Go{en-f-II-54}{54} ff.}
\IdxItem{Modular figure || , ordinary I, \Go{en-f-I-113}{113}, \Go{en-f-I-234}{234} ff., rectilinear I, \Go{en-f-I-239}{239}.}
\IdxItem{Modular forms || I, \Go{en-f-I-128}{128}, general definition I, \Go{en-f-I-143}{143}, \Go{en-f-I-617}{617}.}
\IdxItem{Modular forms || , integral algebraic II, \Go{en-f-II-363}{363} ff.}
\IdxItem{Modular functions || , definition and general properties I, \Go{en-f-I-142}{142}, \Go{en-f-I-585}{585} ff.}
\IdxItem{Modular group || I, \Go{en-f-I-137}{137}, homogeneous I, \Go{en-f-I-143}{143}.}
\IdxItem{Modular substitutions || I, \Go{en-f-I-58}{58}, \Go{en-f-I-114}{114}, \Go{en-f-I-137}{137}, homogeneous I, \Go{en-f-I-143}{143}, \Go{en-f-I-392}{392}.}
\IdxItem{Modular tessellation || I, \Go{en-f-I-113}{113}, \Go{en-f-I-222}{222}, \Go{en-f-I-234}{234}.}
\IdxItem{Moduli || of a Riemann surface II, \Go{en-f-II-528}{528}.}
\IdxItem{Modulus equation || I, \Go{en-f-I-125}{125}, explicit form I, \Go{en-f-I-154}{154}.}
\IdxItem{Monodromy group || of a transformation equation II, \Go{en-f-II-53}{53}.}
\IdxItem{Monodromy group || of modular correspondences II, \Go{en-f-II-599}{599}.}
\IdxItem{Multiplier equations || of higher levels II, \Go{en-f-II-105}{105}.}
\IdxItem{Multiplier equations || of level one II, \Go{en-f-II-72}{72} ff.}
\IdxItem{Non-congruence moduli || I, \Go{en-f-I-418}{418}, \Go{en-f-I-663}{663}.}
\IdxItem{Non-congruence moduli || , remark on their transformation equations II, \Go{en-f-II-98}{98}, \Go{en-f-II-152}{152}.}
\IdxItem{Normal curve || of the functions \(\varphi\) I, \Go{en-f-I-569}{569}.}
\IdxItem{Normal curves || , general definition I, \Go{en-f-I-564}{564}.}
\IdxItem{Normal curves || , rational and elliptic I, \Go{en-f-I-567}{567} ff., II, \Go{en-f-II-237}{237} ff.}
\IdxItem{Normal integrals || of the three kinds on an arbitrary Riemann surface I, \Go{en-f-I-528}{528}, \Go{en-f-I-531}{531}, II, \Go{en-f-II-478}{478}.}
\IdxItem{Numbers of classes || of quadratic forms I, \Go{en-f-I-250}{250}, \Go{en-f-I-260}{260}, relation to the transformation polygon II, \Go{en-f-II-171}{171}, \Go{en-f-II-189}{189}.}
\IdxItem{Octahedral groups || within the prime-number group \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{en-f-I-478}{478}.}
\IdxItem{Octahedral irrationality and equation || I, \Go{en-f-I-20}{20}, \Go{en-f-I-75}{75} ff.}
\NFolio{II}{710}\IdxItem{Orthogonal circle || for \(s\)-functions of the third kind I, \Go{en-f-I-109}{109} ff.}
\IdxItem{Partial regularity || of fundamental polygons I, \Go{en-f-I-337}{337}, examples I, \Go{en-f-I-680}{680}, \Go{en-f-I-682}{682}.}
\IdxItem{Path curve || of a linear substitution I, \Go{en-f-I-166}{166}.}
\IdxItem{Pell's equation || I, \Go{en-f-I-253}{253}, \Go{en-f-I-260}{260}.}
\IdxItem{Period of forms || for binary quadratic forms of positive determinant I, \Go{en-f-I-259}{259}.}
\IdxItem{Periods || \(\omega_1\), \(\omega_2\) I, \Go{en-f-I-28}{28} ff., \(\eta_1\), \(\eta_2\) as modular forms I, \Go{en-f-I-122}{122}.}
\IdxItem{Periods || of Abelian integrals I, \Go{en-f-I-530}{530}, \Go{en-f-I-532}{532}, II, \Go{en-f-II-479}{479}, \Go{en-f-II-497}{497}.}
\IdxItem{Periods || of the first kind \(\tau_{ik}\) as moduli of the algebraic configuration II, \Go{en-f-II-529}{529}.}
\IdxItem{Permitted modification || of a fundamental domain I, \Go{en-f-I-280}{280}, \Go{en-f-I-313}{313}.}
\IdxItem{Perspectivities || , harmonic, of a plane I, \Go{en-f-I-709}{709}.}
\IdxItem{Point systems || , equivalent, on Riemann surfaces I, \Go{en-f-I-562}{562}.}
\IdxItem{Potentials || of a Riemann surface I, \Go{en-f-I-504}{504}, \Go{en-f-I-518}{518} ff.}
\IdxItem{Power series || for \(\wp(u)\), \(\wp'(u)\) I, \Go{en-f-I-149}{149}.}
\IdxItem{Power series || for integral modular forms of higher level II, \Go{en-f-II-281}{281}, \Go{en-f-II-290}{290}, \Go{en-f-II-354}{354} ff.}
\IdxItem{Power series || for integrals of the first kind of level \(q\) II, \Go{en-f-II-579}{579}.}
\IdxItem{Power series || for the periods \(\omega_1\), \(\omega_2\) as functions of \(J\) I, \Go{en-f-I-43}{43} ff.}
\IdxItem{Prime form || , general theory II, \Go{en-f-II-502}{502} ff.}
\IdxItem{Primitive pairs of periods || , definition I, \Go{en-f-I-29}{29}, \Go{en-f-I-58}{58}.}
\IdxItem{Principal congruence group || of level \(n\) I, \Go{en-f-I-388}{388}.}
\IdxItem{Reciprocity theorem || of Brill and Nöther I, \Go{en-f-I-553}{553}.}
\IdxItem{Reduction || of integral binary quadratic forms I, \Go{en-f-I-249}{249}, \Go{en-f-I-258}{258}.}
\IdxItem{Reflection || of a plane in a circle I, \Go{en-f-I-85}{85}.}
\IdxItem{Regular solids || I, \Go{en-f-I-76}{76}, \Go{en-f-I-104}{104}, \Go{en-f-I-106}{106}.}
\IdxItem{Regularity and irregularity || , examples I, \Go{en-f-I-298}{298} ff., 365, 370.}
\IdxItem{Regularity and irregularity || of the polygons and surfaces \(F_\mu\) I, \Go{en-f-I-319}{319}, \Go{en-f-I-333}{333}.}
\IdxItem{Repeated transformation || , its group II, \Go{en-f-II-109}{109}.}
\IdxItem{Representation by prime forms || of algebraic functions and integrals II, \Go{en-f-II-511}{511}.}
\IdxItem{Representation by prime forms || of correspondences II, \Go{en-f-II-536}{536}, \Go{en-f-II-550}{550}.}
\IdxItem{Representation || of binary quadratic forms I, \Go{en-f-I-246}{246}, \Go{en-f-I-251}{251}, \Go{en-f-I-257}{257}.}
\IdxItem{Resolvents of the modulus equation || , general theory I, \Go{en-f-I-139}{139}, \Go{en-f-I-592}{592}.}
\IdxItem{Resolvents of the modulus equation || , special I, \Go{en-f-I-639}{639}, \Go{en-f-I-649}{649}, \Go{en-f-I-745}{745} ff., 752 ff., II, \Go{en-f-II-427}{427}, \Go{en-f-II-440}{440} ff.}
\IdxItem{Riemann–Roch theorem || I, \Go{en-f-I-549}{549}.}
\IdxItem{Riemann surfaces || , general theory I, \Go{en-f-I-493}{493}, \(p=0\) I, \Go{en-f-I-533}{533}, \(p=1\) I, \Go{en-f-I-536}{536}.}
\IdxItem{Riemann's normal form || of the elliptic integral of the first kind I, \Go{en-f-I-25}{25}.}
\IdxItem{Roots of unity || , eighth, in the transformation theory of \(\vartheta\)-functions II, \Go{en-f-II-296}{296}.}
\IdxItem{Roots of unity || in the transformation of \(\sqrt[4]{k}\), \(\sqrt[4]{k'}\) etc. I, \Go{en-f-I-670}{670} ff.}
\IdxItem{Roots of unity || in the transformation of \(\sqrt[3]{\Delta}\), \(\sqrt[4]{\Delta}\), \(\sqrt[12]{\Delta}\) I, \Go{en-f-I-623}{623} ff.}
\IdxItem{Schläfli's modular equations || II, \Go{en-f-II-149}{149}.}
\IdxItem{Sigma function || I, \Go{en-f-I-155}{155} ff., division values II, \Go{en-f-II-22}{22} ff.}
\IdxItem{Singular coordinate polyhedra || for elliptic normal curves II, \Go{en-f-II-251}{251}, \Go{en-f-II-257}{257}.}
\IdxItem{Singular correspondences || II, \Go{en-f-II-533}{533}.}
\IdxItem{Singular moduli || II, \Go{en-f-II-174}{174} ff., equation for them II, \Go{en-f-II-190}{190}.}
\IdxItem{Singular Riemann surfaces || II, \Go{en-f-II-530}{530}.}
\IdxItem{Smith's curve || II, \Go{en-f-II-167}{167} ff., of level five II, \Go{en-f-II-205}{205}.}
\IdxItem{Special functions || on a Riemann surface I, \Go{en-f-I-552}{552}.}
\NFolio{II}{711}\IdxItem{Substitutions || , linear, in one variable, general study I, \Go{en-f-I-164}{164} ff.}
\IdxItem{Symmetric polygons and surfaces || I, \Go{en-f-I-300}{300} ff., 336, 338, 446, function-theoretic discussion I, \Go{en-f-I-595}{595} ff.}
\IdxItem{Symmetry principle || I, \Go{en-f-I-88}{88}, function-theoretic significance I, \Go{en-f-I-92}{92}.}
\IdxItem{System of representatives || for a transformation of order \(n\) II, \Go{en-f-II-39}{39}, \Go{en-f-II-45}{45} ff., 105 ff.}
\IdxItem{System of representatives || of a subgroup I, \Go{en-f-I-283}{283}, \Go{en-f-I-310}{310}.}
\IdxItem{Systems of moduli || , full, of a subgroup I, \Go{en-f-I-589}{589}.}
\IdxItem{Tessellations of the sphere || , regular I, \Go{en-f-I-72}{72}, \Go{en-f-I-76}{76}, \Go{en-f-I-104}{104}, \Go{en-f-I-106}{106}, extension into the \(\omega\) half-plane I, \Go{en-f-I-354}{354} ff.}
\IdxItem{Tetrahedral groups || within the prime-number group \(G_{\frac{1}{2}q(q^2-1)}\) I, \Go{en-f-I-476}{476}.}
\IdxItem{Tetrahedral irrationality and equation || I, \Go{en-f-I-104}{104}.}
\IdxItem{Theta functions || , elliptic I, \Go{en-f-I-159}{159}, general II, \Go{en-f-II-510}{510}.}
\IdxItem{Theta relations || II, \Go{en-f-II-158}{158}.}
\IdxItem{Transformation chains || , Jacobi's II, \Go{en-f-II-111}{111}.}
\IdxItem{Transformation equations || II, \Go{en-f-II-52}{52} ff., 99 ff.}
\IdxItem{Transformation || of modular substitutions I, \Go{en-f-I-261}{261}, of subgroups I, \Go{en-f-I-315}{315}.}
\IdxItem{Transformation || of order \(n\) of elliptic functions II, \Go{en-f-II-37}{37}, \Go{en-f-II-44}{44}, \Go{en-f-II-84}{84} ff.}
\IdxItem{Transformation polygon || II, \Go{en-f-II-40}{40}, \Go{en-f-II-71}{71}.}
\IdxItem{Transformation || , single-valued, of a Riemann surface into itself I, \Go{en-f-I-298}{298}, \Go{en-f-I-334}{334}, \Go{en-f-I-603}{603} ff., II, \Go{en-f-II-554}{554}, of elliptic normal curves into themselves II, \Go{en-f-II-239}{239} ff.}
\IdxItem{Treatment by the theory of curves || of algebraic functions I, \Go{en-f-I-557}{557} ff., II, \Go{en-f-II-497}{497}.}
\IdxItem{Triangle functions || , classification by type I, \Go{en-f-I-102}{102}.}
\IdxItem{Triangle functions || , general definition I, \Go{en-f-I-93}{93}.}
\IdxItem{Valence || of an algebraic correspondence II, \Go{en-f-II-521}{521}.}
\IdxItem{Valence || of an algebraic function I, \Go{en-f-I-497}{497}, of a modular function or form I, \Go{en-f-I-588}{588}, II, \Go{en-f-II-363}{363}.}
\IdxItem{Valence theorem || for modular forms II, \Go{en-f-II-363}{363}.}
\IdxItem{Weierstrass's normal form || of the elliptic integral of the first kind I, \Go{en-f-I-24}{24}.}
\IdxEnd

\ChapTitle{\SecMark{Z-h6}{Additions and corrections}Additions and corrections.}
\Center{\Sp{First volume.}}
\Go{en-f-II-155}{p. 155}, formula (4): In the last term, put \(g_3\) in place of \(g_4\).

\Go{en-f-II-158}{p. 158}, formula (2): In the exponential factor, put \(\lambda\) in place of \(\lambda_1\).

\Go{en-f-II-161}{p. 161}, formula (5): On the left-hand side, put \(\pi\omega\) in place of \(\omega\) wherever it occurs in the argument of the \(\vartheta\)-functions.

\Go{en-f-II-162}{p. 162}, formula (6): On the left-hand side, put \(\pi\) in place of 1 wherever it occurs in the argument of the \(\vartheta\)-functions.

\Go{en-f-II-251}{p. 251}: Following Stephen Smith, we replaced a quadratic form of positive determinant by the corresponding semicircle in the \(\omega\) half-plane, \NFolio{II}{712}but Mr. Hermite had already introduced essentially the same procedure and put it to many uses. For Hermite assigns to each individual form of positive determinant, as harmonic to it, infinitely many forms, all with the same negative determinant; these forms (to put it in our geometric language) are precisely those whose representing points lie on the semicircle that corresponds, in Smith's sense, to the given form with \(D>0\). For Hermite's approach, cf., for example, the relevant discussion in the course of the paper “\emph{Sur l'introduction des variables continues dans la théorie des nombres}”\Qm{52}\Qt{52}{“On the introduction of continuous variables into number theory”} in Crelle's Journal, vol. 41.

\Go{en-f-II-621}{p. 621}, line 6: Replace the comma on the right-hand side of the formula with a multiplication sign.

\Go{en-f-II-630}{p. 630}: In the second formula (7), the second term must read \(-20\xi_3^3\xi_4^3\).

\Center{\Sp{Second volume.}}
\Go{en-f-II-157}{p. 157}: The numerical coefficients in formulas (8) are given incorrectly in several places; correct them using the corresponding formulas on \Go{en-f-II-701}{p. 701} ff.

\Go{en-f-II-187}{p. 187}, penultimate paragraph: The singular points \(\omega\) of the non-ambiguous classes are carried into one another not in groups of \emph{four} but in groups of \emph{two} under the transformations 1, \(A\), \(W\), \(AW\) of the polygon \(F_\psi\), since these points are fixed points of the transformation \(W\).

\Go{en-f-II-189}{p. 189}: For the number of fixed points of the substitution \(W\) on the transformation polygon \(F_\psi\) to equal the number of classes given there, the ambiguous classes of forms must be counted \emph{twice} if and only if their representing points \(\omega\) in the polygon \(F_\psi\) do \emph{not} lie on the symmetry line of the transformation \(A\) of \(F_\psi\) into itself; cf. also \Go{en-f-II-458}{p. 458}.

\Go{en-f-II-213}{p. 213}: The paper by Gierster cited in the note appeared in the 17\textsuperscript{th}, not the 20\textsuperscript{th}, volume of Mathem. Annalen.

\Go{en-f-II-214}{p. 214}: In the first four congruences (8), use the double sign \(\pm\) on the right-hand side.

\Go{en-f-II-233}{p. 233}: To give a detailed proof of the theorem stated in the first paragraph, we must compute the numbers of classes \(\mathsf{H}_{+1}(\Delta)\), \(\mathsf{H}_{-1}(\Delta)\) by recurrence, inverting the class number relations.

\Go{en-f-II-299}{p. 299}: In the \emph{second} term of the exponent in formula (12), the denominator must be 2 instead of 8; cf. (1) \Go{en-f-II-297}{p. 297}.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Each entry leads to the page of the print on which the term is explained or first stands, in both texts. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, the word stands in parentheses. Where no work is named, the word is ordinary mathematical English. ``Our own rendering'' means that we found no established term.\par\smallskip
\noindent Much of the vocabulary of this field is Klein's own, and a good part of it has gone over into English: level, Hauptmodul, elliptic, parabolic and hyperbolic substitutions, prime form. When the book appeared, its words had no settled English. Where Klein's papers and lectures were put into English in his lifetime, or his great paper of 1879 in ours, we looked first at the words chosen there. Where the authors have a word of their own that today's mathematics has replaced, such as dimension for the negative of the weight, the translation keeps theirs and the remark gives today's.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
% \TermRow{number}{German}{English}{page of the print}{page, reference and remark}
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{de-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-f-#4}{\PageFor{de-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Functions, forms and periods}
\TermRow{1}{elliptische Modulfunction}{elliptic modular function}{I-118}{I, p.~118. \Go{ref-7}{[7] Ford}, p.~148; \Go{ref-1}{[1] Klein, tr. Morrice}, p.~125; \Go{ref-6}{[6] Milne}, p.~12. Today simply a modular function.}
\TermRow{2}{Modulform}{modular form}{I-125}{I, p.~125. \Go{ref-6}{[6] Milne}, p.~7; \Go{ref-5}{[5] Elkies}, p.~58}
\TermRow{3}{Dimension einer Modulform}{dimension of a modular form}{I-144}{I, p.~144. \Go{ref-6}{[6] Milne}, p.~7 (\emph{weight}). The degree of the form in the two periods. A modular form of dimension \(-k\) is today a form of weight \(k\).}
\TermRow{4}{ganze Modulform}{integral modular form}{II-363}{II, p.~363. \Go{ref-6}{[6] Milne}, p.~7 (\emph{modular form}). A form without poles, the cusps included. Today it is simply called a modular form, or a holomorphic one.}
\TermRow{5}{Stufe}{level}{I-399}{I, p.~399. \Go{ref-6}{[6] Milne}, p.~6; \Go{ref-5}{[5] Elkies}, p.~83. Klein’s word. For a group that is not a congruence group they say \emph{Classe}, class.}
\TermRow{6}{biquadratische binäre Form}{biquadratic binary form}{I-3}{I, p.~3. \Go{ref-11}{[11] Dickson}, p.~292 (\emph{binary quartic}). Today a binary quartic form.}
\TermRow{7}{irrationale Invariante}{irrational invariant}{I-3}{I, p.~3. Our own rendering.}
\TermRow{8}{absolute Invariante \(J\)}{absolute invariant}{I-5}{I, p.~5. \Go{ref-2}{[2] Klein, tr. Levy}, p.~288; \Go{ref-11}{[11] Dickson}, p.~106. The \(j\)-invariant of today is \(1728\,J\).}
\TermRow{9}{Discriminante}{discriminant}{I-13}{I, p.~13. \Go{ref-6}{[6] Milne}, p.~33; \Go{ref-2}{[2] Klein, tr. Levy}, p.~307}
\TermRow{10}{Doppelverhältnis}{cross-ratio}{I-5}{I, p.~5}
\TermRow{11}{Modul, Moduln}{modulus, moduli}{I-26}{I, p.~26. \Go{ref-8}{[8] Forsyth}, p.~10. At first Legendre’s \(k\); then every modular function that serves as a variable, such as \(J\), \(\lambda\) or \(\zeta\).}
\TermRow{12}{Hauptmodul}{Hauptmodul}{I-591}{I, p.~591. \Go{ref-5}{[5] Elkies}, p.~88. A modular function of a group of genus \(0\) in which all others are rational. The word has gone over into English.}
\TermRow{13}{Congruenzmodul, Nichtcongruenzmodul}{congruence modulus, non-congruence modulus}{I-614}{I, p.~614. Our own rendering. A modular function that belongs, or does not belong, to a congruence group.}
\TermRow{14}{Modulsystem}{system of moduli}{I-590}{I, p.~590. Our own rendering. A set of modular functions of one group from which all others can be built.}
\TermRow{15}{Periode, primitives Periodenpaar}{period, primitive pair of periods}{I-28}{I, p.~28. \Go{ref-7}{[7] Ford}, p.~158 (\emph{pair of periods})}
\TermRow{16}{Periodenquotient}{period ratio}{I-59}{I, p.~59. \Go{ref-2}{[2] Klein, tr. Levy}, p.~287; \Go{ref-8}{[8] Forsyth}, p.~200 (\emph{ratio of the periods}). \(\omega=\omega_1:\omega_2\), today mostly written \(\tau\).}
\TermRow{17}{Periodenparallelogramm}{period parallelogram}{I-148}{I, p.~148. \Go{ref-7}{[7] Ford}, p.~38; \Go{ref-6}{[6] Milne}, p.~42}
\TermRow{18}{Integral erster, zweiter, dritter Gattung}{integral of the first, second, third kind}{I-2}{I, p.~2. \Go{ref-9}{[9] Baker}, p.~16; \Go{ref-8}{[8] Forsyth}, p.~394; \Go{ref-3}{[3] Klein, tr. Hardcastle}, p.~54 (\emph{first kind})}
\TermRow{19}{Normalintegral}{normal integral}{I-24}{I, p.~24. \Go{ref-9}{[9] Baker}, p.~15; \Go{ref-8}{[8] Forsyth}, p.~447}
\TermRow{20}{überall endlich}{everywhere finite}{I-24}{I, p.~24. \Go{ref-9}{[9] Baker}, p.~14; \Go{ref-8}{[8] Forsyth}, p.~31}
\Subhead{Substitutions and figures}
\TermRow{21}{lineare Substitution, gebrochene lineare Substitution}{linear substitution, fractional linear substitution}{I-82}{I, p.~82. \Go{ref-2}{[2] Klein, tr. Levy}, p.~288; \Go{ref-1}{[1] Klein, tr. Morrice}, p.~32; \Go{ref-7}{[7] Ford}, p.~2 (\emph{linear transformation}). Today a Möbius transformation.}
\TermRow{22}{Modulsubstitution}{modular substitution}{I-126}{I, p.~126. Our own rendering. An element of the modular group.}
\TermRow{23}{Fixpunkt}{fixed point}{I-164}{I, p.~164. \Go{ref-7}{[7] Ford}, p.~6; \Go{ref-8}{[8] Forsyth}, p.~514}
\TermRow{24}{elliptische, hyperbolische, parabolische, loxodromische Substitution}{elliptic, hyperbolic, parabolic, loxodromic substitution}{I-164}{I, p.~164. \Go{ref-7}{[7] Ford}, p.~18 (\emph{hyperbolic}); \Go{ref-8}{[8] Forsyth}, p.~517; \Go{ref-2}{[2] Klein, tr. Levy}, p.~289 (\emph{parabolic}). Klein’s names.}
\TermRow{25}{Amplitude}{amplitude}{I-265}{I, p.~265. Our own rendering. The number \(\varkappa\) of a parabolic substitution that is conjugate to \(\omega'=\omega+\varkappa\).}
\TermRow{26}{Bahncurve, Niveaulinie}{path curve, level line}{I-166}{I, p.~166. Our own rendering. The curves along which a substitution moves the points, and the curves across them.}
\TermRow{27}{Kreisverwandtschaft; kreisverwandt}{circular transformation; related by a circular transformation}{I-84}{I, p.~84. \Go{ref-7}{[7] Ford}, p.~320. The word is Möbius’s. A map that carries circles into circles, with the angles kept (direct) or reversed (indirect).}
\TermRow{28}{Spiegelung}{reflection}{I-85}{I, p.~85. \Go{ref-7}{[7] Ford}, p.~11}
\TermRow{29}{Symmetriekreis, Symmetrielinie}{symmetry circle, symmetry line}{I-200}{I, p.~200. \Go{ref-2}{[2] Klein, tr. Levy}, p.~322 (\emph{symmetry line}). The points that a reflection leaves in place.}
\TermRow{30}{Orthogonalkreis}{orthogonal circle}{I-108}{I, p.~108. \Go{ref-7}{[7] Ford}, p.~67 (\emph{principal circle}). The circle that all circles of a figure cross at right angles.}
\TermRow{31}{Kreisbogendreieck}{circular-arc triangle}{I-71}{I, p.~71. \Go{ref-4}{[4] Klein, \emph{Evanston}}, p.~36 (\emph{circular triangle}); \Go{ref-8}{[8] Forsyth}, p.~555 (\emph{curvilinear triangle})}
\TermRow{32}{\(s\)-Function; Dreiecksfunction}{\(s\)-function; triangle function}{I-63}{I, p.~63. \Go{ref-7}{[7] Ford}, p.~305 (\emph{triangle function}); \Go{ref-2}{[2] Klein, tr. Levy}, p.~328 (\emph{triangle function}). It maps a half-plane onto a circular-arc triangle. Schwarz studied it first.}
\TermRow{33}{conforme Abbildung}{conformal map}{I-65}{I, p.~65. \Go{ref-8}{[8] Forsyth}, p.~139 (\emph{conformal representation}); \Go{ref-7}{[7] Ford}, p.~164 (\emph{conformally})}
\TermRow{34}{schraffiert, nicht schraffiert}{shaded, unshaded}{I-68}{I, p.~68. \Go{ref-2}{[2] Klein, tr. Levy}, p.~314; \Go{ref-1}{[1] Klein, tr. Morrice}, p.~20; \Go{ref-7}{[7] Ford}, p.~19. Shaded triangles belong to the upper half-plane of \(J\).}
\TermRow{35}{Teilung, Dreiecksteilung; Modulteilung}{tessellation; modular tessellation}{I-127}{I, p.~127. \Go{ref-2}{[2] Klein, tr. Levy}, p.~314 (\emph{tiling}); \Go{ref-1}{[1] Klein, tr. Morrice}, p.~20 (\emph{partition}). The pattern of triangles that covers a surface. The same German word also stands for the division of the periods.}
\TermRow{36}{positive, negative Halbebene}{upper, lower half-plane}{I-39}{I, p.~39. Our own rendering. Named after the sign of the imaginary part.}
\TermRow{37}{Doppeldreieck; Elementardreieck}{double triangle; elementary triangle}{I-230}{I, p.~230. Our own rendering.}
\TermRow{38}{Ausgangsdreieck}{initial triangle}{I-90}{I, p.~90. Our own rendering.}
\Subhead{Groups}
\TermRow{39}{Modulgruppe; erweiterte Modulgruppe}{modular group; extended modular group}{I-137}{I, p.~137. \Go{ref-6}{[6] Milne}, p.~6; \Go{ref-7}{[7] Ford}, p.~35; \Go{ref-7}{[7] Ford}, p.~136 (\emph{extended group}). The extended group contains reflections too.}
\TermRow{40}{Untergruppe, Index}{subgroup, index}{I-140}{I, p.~140. \Go{ref-6}{[6] Milne}, p.~28; \Go{ref-10}{[10] Burnside}, p.~29}
\TermRow{41}{ausgezeichnete Untergruppe}{normal subgroup}{I-285}{I, p.~285. \Go{ref-5}{[5] Elkies}, p.~65; \Go{ref-2}{[2] Klein, tr. Levy}, p.~294; \Go{ref-10}{[10] Burnside}, p.~29 (\emph{self-conjugate sub-group}); \Go{ref-1}{[1] Klein, tr. Morrice}, p.~5 (\emph{self-conjugate})}
\TermRow{42}{relativ ausgezeichnet}{relatively normal}{I-323}{I, p.~323. Our own rendering. Normal in a larger subgroup, but not in the whole group.}
\TermRow{43}{gleichberechtigt}{conjugate}{I-262}{I, p.~262. \Go{ref-10}{[10] Burnside}, p.~29; \Go{ref-1}{[1] Klein, tr. Morrice}, p.~5. Literally “having equal rights”. Used of subgroups, of substitutions and of the functions that belong to them.}
\TermRow{44}{Congruenzgruppe}{congruence group}{I-399}{I, p.~399. \Go{ref-5}{[5] Elkies}, p.~90; \Go{ref-6}{[6] Milne}, p.~30}
\TermRow{45}{Hauptcongruenzgruppe}{principal congruence group}{I-389}{I, p.~389. \Go{ref-6}{[6] Milne}, p.~6 (\emph{principal congruence subgroup}). Today \(\Gamma(n)\), as a group of substitutions of \(\omega\).}
\TermRow{46}{vertauschbar}{that commute; permutable with}{I-224}{I, p.~224. \Go{ref-10}{[10] Burnside}, p.~8 (\emph{permutable}); \Go{ref-1}{[1] Klein, tr. Morrice}, p.~4 (\emph{permutable}). Of an operation and a group: the operation carries the group into itself.}
\TermRow{47}{holoedrisch isomorph}{holohedrically isomorphic}{I-6}{I, p.~6. \Go{ref-10}{[10] Burnside}, p.~22 (\emph{simply isomorphic}); \Go{ref-1}{[1] Klein, tr. Morrice}, p.~6 (\emph{simply isomorphic}). Today simply isomorphic.}
\TermRow{48}{meroedrisch, hemiedrisch isomorph}{merohedrically, hemihedrically isomorphic}{I-138}{I, p.~138. \Go{ref-10}{[10] Burnside}, p.~36 (\emph{multiply isomorphic}); \Go{ref-1}{[1] Klein, tr. Morrice}, p.~5 (\emph{hemihedric}). A homomorphism onto the other group; hemihedric: two elements go into one.}
\TermRow{49}{Vierergruppe}{four-group}{I-6}{I, p.~6. \Go{ref-7}{[7] Ford}, p.~129; \Go{ref-2}{[2] Klein, tr. Levy}, p.~290; \Go{ref-1}{[1] Klein, tr. Morrice}, p.~11 (\emph{quadratic group})}
\TermRow{50}{Diedergruppe, Tetraeder-, Oktaeder-, Ikosaedergruppe}{dihedral, tetrahedral, octahedral, icosahedral group}{I-16}{I, p.~16. \Go{ref-7}{[7] Ford}, p.~129; \Go{ref-1}{[1] Klein, tr. Morrice}, p.~8 (\emph{dihedral group}); \Go{ref-10}{[10] Burnside}, p.~289 (\emph{tetrahedral group})}
\TermRow{51}{halbmetacyclische Gruppe}{half-metacyclic group}{I-379}{I, p.~379. Our own rendering. For a prime \(q\), a group of order \(\frac{1}{2}q(q-1)\) in which a cyclic group of order \(q\) is normal.}
\TermRow{52}{Repräsentantensystem}{system of representatives}{I-283}{I, p.~283. Our own rendering.}
\Subhead{Polygons and surfaces}
\TermRow{53}{Fundamentalbereich}{fundamental domain}{I-185}{I, p.~185. \Go{ref-6}{[6] Milne}, p.~32; \Go{ref-1}{[1] Klein, tr. Morrice}, p.~20; \Go{ref-7}{[7] Ford}, p.~37 (\emph{fundamental region})}
\TermRow{54}{erlaubte Abänderung}{permitted modification}{I-280}{I, p.~280. Our own rendering. A piece of a fundamental domain is replaced by an equivalent piece.}
\TermRow{55}{Fundamentalpolygon}{fundamental polygon}{I-313}{I, p.~313. \Go{ref-2}{[2] Klein, tr. Levy}, p.~315; \Go{ref-8}{[8] Forsyth}, p.~608}
\TermRow{56}{Spitze}{cusp}{I-128}{I, p.~128. \Go{ref-6}{[6] Milne}, p.~7; \Go{ref-5}{[5] Elkies}, p.~83. A corner of a triangle or polygon with the angle \(0\), at infinity or at a rational point of the real axis.}
\TermRow{57}{Randcurve}{boundary curve}{I-216}{I, p.~216}
\TermRow{58}{Riemann’sche Fläche; Blatt}{Riemann surface; sheet}{I-27}{I, p.~27. \Go{ref-2}{[2] Klein, tr. Levy}, p.~293; \Go{ref-8}{[8] Forsyth}, p.~336 (\emph{sheet}); \Go{ref-3}{[3] Klein, tr. Hardcastle}, p.~44 (\emph{sheet})}
\TermRow{59}{Verzweigung, Verzweigungspunkt}{branching, branch point}{I-27}{I, p.~27. \Go{ref-2}{[2] Klein, tr. Levy}, p.~293; \Go{ref-7}{[7] Ford}, p.~96 (\emph{branch point}); \Go{ref-3}{[3] Klein, tr. Hardcastle}, p.~44 (\emph{branch point})}
\TermRow{60}{Verzweigungsschema; Verzweigungssatz}{branching scheme; branching theorem}{I-340}{I, p.~340. Our own rendering. The theorem says which surfaces over the \(J\)-plane belong to subgroups of the modular group.}
\TermRow{61}{Geschlecht}{genus}{I-331}{I, p.~331. \Go{ref-2}{[2] Klein, tr. Levy}, p.~288; \Go{ref-6}{[6] Milne}, p.~22; \Go{ref-9}{[9] Baker}, p.~7 (\emph{deficiency})}
\TermRow{62}{Querschnitt}{cross-cut}{I-28}{I, p.~28. \Go{ref-8}{[8] Forsyth}, p.~314; \Go{ref-7}{[7] Ford}, p.~192; \Go{ref-3}{[3] Klein, tr. Hardcastle}, p.~23}
\TermRow{63}{regulär-symmetrisch}{regular-symmetric}{I-304}{I, p.~304. \Go{ref-2}{[2] Klein, tr. Levy}, p.~314 (\emph{regularly tiled}). Of a polygon or surface that every substitution of the group and the reflections carry into itself.}
\TermRow{64}{Wertigkeit, \(m\)-wertig}{valence, \(m\)-valent}{I-544}{I, p.~544. Our own rendering. The number of points of a surface in which a function takes a given value. Today its degree.}
\TermRow{65}{Nullpunkt; Unstetigkeitspunkt}{zero; point of discontinuity}{I-96}{I, p.~96. \Go{ref-6}{[6] Milne}, p.~8 (\emph{zero}). A point of discontinuity is in general a pole of today.}
\TermRow{66}{einfache Nullpunkte}{zeros counted with multiplicity}{II-182}{II, p.~182. Our own rendering. Where the authors count zeros, a zero of order \(k\) stands for \(k\) simple ones.}
\Subhead{Algebraic functions, curves and correspondences}
\TermRow{67}{algebraisches Gebilde}{algebraic configuration}{I-543}{I, p.~543. Our own rendering. Weierstrass’s word: an algebraic function with all functions that are rational in it and its argument.}
\TermRow{68}{Existenztheorem}{existence theorem}{I-508}{I, p.~508. \Go{ref-8}{[8] Forsyth}, p.~405}
\TermRow{69}{Elementarpotential}{elementary potential}{I-518}{I, p.~518. Our own rendering.}
\TermRow{70}{Riemann-Roch’scher Satz}{Riemann–Roch theorem}{I-549}{I, p.~549. \Go{ref-6}{[6] Milne}, p.~20; \Go{ref-9}{[9] Baker}, p.~29}
\TermRow{71}{Specialfunction}{special function}{I-552}{I, p.~552. \Go{ref-9}{[9] Baker}, p.~15; \Go{ref-8}{[8] Forsyth}, p.~448}
\TermRow{72}{Hauptfunction}{principal function}{I-534}{I, p.~534. Our own rendering. A function that takes every value once on a surface of genus \(0\).}
\TermRow{73}{lineare Schaar; Vollschaar}{linear family; complete family}{I-565}{I, p.~565. Our own rendering. Today a linear series, a complete linear series.}
\TermRow{74}{Normalcurve}{normal curve}{I-159}{I, p.~159. \Go{ref-2}{[2] Klein, tr. Levy}, p.~295; \Go{ref-9}{[9] Baker}, p.~157}
\TermRow{75}{Primform}{prime form}{II-476}{II, p.~476. \Go{ref-9}{[9] Baker}, p.~427. Klein’s word.}
\TermRow{76}{Minimalbasis}{minimal basis}{II-491}{II, p.~491. Our own rendering.}
\TermRow{77}{Umkehrproblem}{inversion problem}{II-512}{II, p.~512. \Go{ref-9}{[9] Baker}, p.~235; \Go{ref-8}{[8] Forsyth}, p.~660}
\TermRow{78}{Collineation; cogredient, contragredient}{collineation; cogredient, contragredient}{I-604}{I, p.~604. \Go{ref-2}{[2] Klein, tr. Levy}, p.~288 (\emph{collineation}); \Go{ref-1}{[1] Klein, tr. Morrice}, p.~234 (\emph{cogredient}); \Go{ref-10}{[10] Burnside}, p.~224 (\emph{cogredient})}
\TermRow{79}{digredient}{digredient}{II-135}{II, p.~135. Our own rendering. Of two representations of a group that go into each other only when a number such as \(\varepsilon\) is replaced by another.}
\TermRow{80}{Doppeltangente}{bitangent}{I-697}{I, p.~697. \Go{ref-2}{[2] Klein, tr. Levy}, p.~288; \Go{ref-13}{[13] Hilton}, p.~25}
\TermRow{81}{Wendepunkt, Wendetangente, Wendedreieck}{inflection point, inflection tangent, inflection triangle}{I-688}{I, p.~688. \Go{ref-2}{[2] Klein, tr. Levy}, p.~296 (\emph{inflection point}); \Go{ref-13}{[13] Hilton}, p.~18 (\emph{inflexion})}
\TermRow{82}{Berührungscurve}{contact curve}{I-716}{I, p.~716. \Go{ref-2}{[2] Klein, tr. Levy}, p.~288; \Go{ref-9}{[9] Baker}, p.~680}
\TermRow{83}{Bündel von Flächen; Kegelspitzencurve}{net of surfaces; curve of cone vertices}{I-729}{I, p.~729. Our own rendering. The curve formed by the vertices of the cones in a net of quadrics.}
\TermRow{84}{Regelfläche}{ruled surface}{II-242}{II, p.~242. \Go{ref-13}{[13] Hilton}, p.~377}
\TermRow{85}{Correspondenz; Coincidenz}{correspondence; coincidence}{II-518}{II, p.~518. \Go{ref-9}{[9] Baker}, p.~3 (\emph{correspondence}); \Go{ref-11}{[11] Dickson}, p.~128 (\emph{coincidence}). A coincidence is a point that corresponds to itself.}
\TermRow{86}{Wertigkeitscorrespondenz}{correspondence with valence}{II-534}{II, p.~534. Our own rendering. Later English has valency.}
\TermRow{87}{Modularcorrespondenz}{modular correspondence}{II-156}{II, p.~156. Our own rendering. Today a Hecke correspondence.}
\TermRow{88}{Schnittsystem-Correspondenz}{intersection-system correspondence}{II-679}{II, p.~679. Our own rendering. A correspondence cut out on the curve by other curves.}
\Subhead{Equations and resolvents}
\TermRow{89}{Resolvente; Galois’sche Resolvente}{resolvent; Galois resolvent}{I-138}{I, p.~138. \Go{ref-2}{[2] Klein, tr. Levy}, p.~287; \Go{ref-1}{[1] Klein, tr. Morrice}, p.~97 (\emph{Galois resolvent})}
\TermRow{90}{Modulgleichung}{modulus equation}{I-125}{I, p.~125. Our own rendering. The equation \(J(\omega)=J\), to be solved for \(\omega\). It is not the modular equation.}
\TermRow{91}{Ikosaedergleichung}{icosahedral equation}{I-105}{I, p.~105. \Go{ref-2}{[2] Klein, tr. Levy}, p.~287; \Go{ref-1}{[1] Klein, tr. Morrice}, p.~101}
\TermRow{92}{Galois’sches Problem}{Galois problem}{I-608}{I, p.~608. Our own rendering. To compute the functions of a normal subgroup from \(J\).}
\TermRow{93}{Formenproblem}{form problem}{I-130}{I, p.~130. \Go{ref-1}{[1] Klein, tr. Morrice}, p.~69; \Go{ref-11}{[11] Dickson}, p.~296}
\TermRow{94}{Affect, Affectfunction}{affect, affect function}{I-642}{I, p.~642. Our own rendering. Kronecker’s word for what makes the group of an equation smaller than the full one.}
\TermRow{95}{Rationalitätsbereich, Adjunction}{domain of rationality, adjunction}{I-132}{I, p.~132. \Go{ref-2}{[2] Klein, tr. Levy}, p.~327 (\emph{domain of rationality}); \Go{ref-11}{[11] Dickson}, p.~47 (\emph{domain of rationality}); \Go{ref-1}{[1] Klein, tr. Morrice}, p.~96 (\emph{adjunction}). Today a field, and the extension of a field.}
\TermRow{96}{Monodromiegruppe}{monodromy group}{I-132}{I, p.~132. \Go{ref-2}{[2] Klein, tr. Levy}, p.~327 (\emph{monodromy}); \Go{ref-4}{[4] Klein, \emph{Evanston}}, p.~89 (\emph{monodromy})}
\Subhead{Transformation and division}
\TermRow{97}{Transformation \(n^{\text{ter}}\) Ordnung}{transformation of order \(n\)}{II-36}{II, p.~36. \Go{ref-2}{[2] Klein, tr. Levy}, p.~288; \Go{ref-9}{[9] Baker}, p.~552. Today an isogeny of degree \(n\).}
\TermRow{98}{Modulargleichung}{modular equation}{I-411}{I, p.~411. \Go{ref-2}{[2] Klein, tr. Levy}, p.~287; \Go{ref-6}{[6] Milne}, p.~87; \Go{ref-11}{[11] Dickson}, p.~92}
\TermRow{99}{Multiplicatorgleichung}{multiplier equation}{I-118}{I, p.~118. \Go{ref-4}{[4] Klein, \emph{Evanston}}, p.~81}
\TermRow{100}{Transformationspolygon}{transformation polygon}{II-40}{II, p.~40. Our own rendering. The fundamental polygon of the group of today’s \(\Gamma_0(n)\).}
\TermRow{101}{Teilwert; Teilungsgleichung}{division value; division equation}{II-9}{II, p.~9. Our own rendering. The value of an elliptic function at an \(n\)th part of a period, and the equation that it satisfies.}
\TermRow{102}{Teilungspolygon}{division polygon}{II-20}{II, p.~20. Our own rendering. The fundamental polygon of the group of today’s \(\Gamma_1(n)\). It has nothing to do with division polynomials.}
\TermRow{103}{adjungierte Modulform}{adjoint modular form}{II-24}{II, p.~24. Our own rendering. A form that the substitutions of the subgroup reproduce up to a constant factor.}
\TermRow{104}{Entwicklungsfunction}{expansion function}{II-579}{II, p.~579. Our own rendering. A function of whole numbers that gives the coefficients of the power series of an integral of the first kind.}
\Subhead{Quadratic forms}
\TermRow{105}{reducierte Form; Hauptreducierte}{reduced form; principal reduced form}{I-247}{I, p.~247. \Go{ref-12}{[12] Mathews}, p.~66 (\emph{reduced form}); \Go{ref-11}{[11] Dickson}, p.~23}
\TermRow{106}{Formclasse, Classenanzahl}{class of forms, number of classes}{I-248}{I, p.~248. \Go{ref-11}{[11] Dickson}, p.~31 (\emph{number of classes}); \Go{ref-12}{[12] Mathews}, p.~66 (\emph{number of classes})}
\TermRow{107}{Classenzahlrelation}{class number relation}{II-184}{II, p.~184. \Go{ref-11}{[11] Dickson}, p.~92; \Go{ref-2}{[2] Klein, tr. Levy}, p.~328}
\TermRow{108}{ambig}{ambiguous}{I-249}{I, p.~249. \Go{ref-12}{[12] Mathews}, p.~68; \Go{ref-11}{[11] Dickson}, p.~13}
\TermRow{109}{ursprünglich; eigentlich, uneigentlich primitiv}{primitive; properly, improperly primitive}{II-168}{II, p.~168. \Go{ref-12}{[12] Mathews}, p.~60 (\emph{properly primitive}); \Go{ref-11}{[11] Dickson}, p.~26}
\TermRow{110}{eigentlich, uneigentlich äquivalent}{properly, improperly equivalent}{I-249}{I, p.~249. \Go{ref-12}{[12] Mathews}, p.~62; \Go{ref-11}{[11] Dickson}, p.~12}
\TermRow{111}{Teilersumme}{sum of divisors}{II-184}{II, p.~184. \Go{ref-11}{[11] Dickson}, p.~23 (\emph{sum of the divisors})}
\TermRow{112}{singulärer Modul}{singular modulus}{II-174}{II, p.~174. \Go{ref-11}{[11] Dickson}, p.~108 (\emph{singular moduli}); \Go{ref-6}{[6] Milne}, p.~90 (\emph{complex multiplication}). Kronecker’s word: the value of a modular function at an imaginary quadratic \(\omega\).}
\TermRow{113}{quadratischer Rest, Nichtrest}{quadratic residue, non-residue}{I-420}{I, p.~420. \Go{ref-12}{[12] Mathews}, p.~32; \Go{ref-11}{[11] Dickson}, p.~11}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the print. This page explains those that have gone out of use or have a meaning of their own in this book, and gives today's form. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the left; the print has them on the right. The notes at the foot of the page are numbered through each chapter; the print marks them with stars that begin again on every page. Words that the print sets in italics or spaces out are in italics here, names of persons in small capitals. Title pages and signatures keep the wording of the print but not its arrangement. The figures are drawn anew; where they depart from the print, the \Go{misprints}{list of misprints} says so.\par
\noindent Quotations in a third language stay in that language in the translation. There a raised \textsf{\textbf{\small\textcolor{Ochre}{Q}}} with a number leads to an English version at the foot of the same page. A small circle in the German text marks a \Go{misprints}{misprint of the print}.
Decimal fractions have a comma in the German text and a point in the translation.\par
\Subhead{How the book refers to itself and to others}
\KSym{II-4}{II, p.~4}{I p.~461, \quad p.~461}{In volume~II a Roman number before a page means the volume. A page number alone belongs to the volume in which it stands.}
\KSym{I-375}{I, p.~375}{II, 3}{Two numbers with a comma mean a part and its chapter, here part~II, chapter~3. The six parts are counted through both volumes.}
\KSym{I-28}{I, p.~28}{(1) \S~3, \quad (3) p.~118}{Formula~(1) in \S~3 of the same chapter, formula~(3) on page~118. The formulas are counted anew in every section.}
\KSym{I-1}{I, p.~1}{„Ikos.“}{Klein's \emph{Vorlesungen über das Ikosaeder und die Auflösung der Gleichungen vom fünften Grade} (Leipzig: Teubner, 1884).}
\KSym{I-145}{I, p.~145}{S., \quad H.}{Schwarz, \emph{Formeln und Lehrsätze zum Gebrauche der elliptischen Functionen} (Göttingen, from 1885), and the first volume of Halphen's \emph{Traité des fonctions elliptiques et de leurs applications} (Paris, 1886).}
\Subhead{Periods, functions and forms}
\KSym{I-146}{I, p.~146}{\(\omega_1,\quad\omega_2,\quad\omega=\dfrac{\omega_1}{\omega_2}\)}{A primitive pair of periods and its ratio, which always has a positive imaginary part. They are whole periods: \(\omega_1=2\omega'\), \(\omega_2=2\omega\) in the letters of Weierstrass, whose \(\tau=\omega':\omega\) is the \(\omega\) of this book.}
\KSym{I-146}{I, p.~146}{\(\eta_1,\quad\eta_2\)}{The periods of the integral of the second kind, \(\eta_1=2\eta'\) and \(\eta_2=2\eta\) in the letters of Weierstrass.}
\KSym{I-146}{I, p.~146}{\(r=e^{2\pi i\omega}\)}{The variable of all power series at \(\omega=i\infty\). Jacobi's \(q\) is \(e^{\pi i\omega}\), so that \(r=q^2\). Today \(e^{2\pi i\tau}\) is itself called \(q\).}
\KSym{I-15}{I, p.~15}{\(g_2,\quad g_3,\quad\Delta=g_2^3-27g_3^2\)}{The invariants and the discriminant of Weierstrass's normal form \(\int\frac{dz}{\sqrt{4z^3-g_2z-g_3}}\), functions of \(\omega_1\) and \(\omega_2\) (\Go{en-f-I-154}{I, p.~154}).}
\KSym{I-15}{I, p.~15}{\(J=\dfrac{g_2^3}{\Delta}\)}{The absolute invariant, \(J=0\) at \(\omega=\varrho\) and \(J=1\) at \(\omega=i\). Today's \(j\) is \(1728J\).}
\KSym{I-10}{I, p.~10}{\(\varrho\)}{The cube root of unity \(\frac{-1+i\sqrt{3}}{2}\), as a rule. A sphere or a rank can have the same letter.}
\KSym{I-612}{I, p.~612}{\(\lambda,\quad\xi,\quad\mu,\quad\zeta\)}{The Galois Hauptmoduln of levels \(2\), \(3\), \(4\), \(5\). They belong to the dihedral group of order~\(6\) and to the groups of the tetrahedron, octahedron and icosahedron.}
\KSym{I-101}{I, p.~101}{\(s\left(\dfrac{1}{\nu_1},\dfrac{1}{\nu_2},\dfrac{1}{\nu_3};J\right)\)}{Schwarz's \(s\)-function. It maps a half-plane of \(J\) onto a circular-arc triangle with the angles \(\frac{\pi}{\nu_1}\), \(\frac{\pi}{\nu_2}\), \(\frac{\pi}{\nu_3}\) at \(J=1\), \(0\), \(\infty\).}
\KSym{I-158}{I, p.~158}{\(\sigma_{\lambda,\mu}(u\,|\,\omega_1,\omega_2)\)}{Klein's sigma function, in essence \(\sigma\left(u-\frac{\lambda\omega_1+\mu\omega_2}{n}\right)\) with an exponential factor. Its value at \(u=0\) is \(\sigma_{\lambda,\mu}\).}
\KSym{II-8}{II, p.~8}{\(\wp_{\lambda,\mu},\quad\wp'_{\lambda,\mu}\)}{Division values: the values of \(\wp(u)\) and \(\wp'(u)\) for \(u=\frac{\lambda\omega_1+\mu\omega_2}{n}\).}
\KSym{I-692}{I, p.~692}{\(z_\alpha,\quad\mathsf{A}_\gamma,\quad\mathsf{A}_\alpha,\quad\mathsf{B}_\alpha,\quad\mathsf{X}_\alpha\)}{Systems of modular forms of level \(n\) that the substitutions of the modular group replace by linear combinations of one another. In the formulas with class numbers \(\mathsf{X}_\nu(n)\) is a sum of divisors (\Go{en-f-II-225}{II, p.~225}).}
\KSym{I-42}{I, p.~42}{\(\mathfrak{P}\)}{Some power series, not each time the same one.}
\KSym{I-149}{I, p.~149}{\(\sideset{}{'}\sum,\quad\sideset{}{'}\prod\)}{A sum or a product in which one term is left out: that with \(m_1=m_2=0\), or that in which a denominator would vanish.}
\Subhead{Substitutions and groups}
\KSym{I-218}{I, p.~218}{\(S(\omega)=\omega+1,\quad T(\omega)=\dfrac{-1}{\omega}\)}{The two substitutions from which the modular group is generated. A product is read from the right: in \(TS\) one first applies \(S\), then \(T\).}
\KSym{I-182}{I, p.~182}{\(U(\omega)=\dfrac{\omega+1}{-\omega}\)}{A substitution of period three. In volume~II the letter \(U\) stands for a substitution of level \(n\) with \(U(\omega)\equiv\frac{g\omega}{g^{-1}}\) for a primitive root \(g\) (\Go{en-f-II-565}{II, p.~565}).}
\KSym{I-232}{I, p.~232}{\(A,\quad B,\quad C\)}{The reflections in the three sides of the initial triangle: \(A(\omega)=-\overline{\omega}\), \(B(\omega)=-\overline{\omega}-1\), \(C(\omega)=\frac{1}{\overline{\omega}}\). They generate the extended group.}
\KSym{I-196}{I, p.~196}{\(\overline{V}(z)=\dfrac{a\overline{z}+b}{c\overline{z}+d}\)}{A bar over a substitution means that it is of the second kind, with the complex conjugate \(\overline{z}\) in place of \(z\). A bar over a group, \(\overline{\Gamma}\) or \(\overline{G}\), means that reflections have been added.}
\KSym{I-285}{I, p.~285}{\(\Gamma,\quad\Gamma_\mu,\quad F_\mu,\quad G_n\)}{\(\Gamma\) is the modular group, \(\Gamma_\mu\) a subgroup of index \(\mu\), \(F_\mu\) its fundamental polygon and also the closed surface that comes from it. For Latin letters the number has another meaning: \(G_n\) is a finite group of order~\(n\). So \(\Gamma_{168}\) is of index \(168\), and \(G_{168}\) is the group of order \(168\) that belongs to it.}
\KSym{I-389}{I, p.~389}{\(\Gamma_{\mu(n)},\quad\mu(n)\)}{The principal congruence group of level \(n\), today the image of \(\Gamma(n)\) in \(\mathrm{PSL}_2(\mathbb{Z})\), and its index. For \(n>2\) the index of the homogeneous group is \(2\mu(n)\). This \(\mu\) is not the function of Möbius.}
\KSym{I-460}{I, p.~460}{\(\varphi(n),\quad\psi(n)\)}{Euler's function, and \(\psi(n)=n\prod\left(1+\frac{1}{q}\right)\) over the prime factors \(q\) of \(n\), the index of today's \(\Gamma_0(n)\). For \(n>2\) one has \(2\mu(n)=n\varphi(n)\psi(n)\).}
\KSym{I-387}{I, p.~387}{\(a\equiv b,\Mod{n}\)}{As today, also between substitutions: two are congruent when their coefficients are so, up to a common change of sign.}
\KSym{I-286}{I, p.~286}{\(\sim\)}{Relative equivalence: \(V\sim V'\) when \(V'=vV\) with a substitution \(v\) of the subgroup.}
\KSym{I-356}{I, p.~356}{\(\Gamma_{\{n\}}\)}{The normal subgroup of the modular group that belongs to the function \(s\left(\frac{1}{2},\frac{1}{3},\frac{1}{n};J\right)\). It is generated by \(S^n\) and all its conjugates.}
\KSym{II-2}{II, p.~2}{\(\Gamma^{(1)},\quad\Gamma^{(2)},\quad\Gamma^{(3)}\)}{The substitutions of \(u\) alone, those of \(\omega_1\), \(\omega_2\) alone, and all those of the three variables \(u\), \(\omega_1\), \(\omega_2\).}
\Subhead{Riemann surfaces and curves}
\KSym{I-493}{I, p.~493}{\(F_n,\quad p\)}{In the chapters on Riemann surfaces \(F_n\) is any surface of \(n\) sheets over the plane of \(z\), and \(p\) is its genus.}
\KSym{I-495}{I, p.~495}{\(a_i,\quad b_i,\quad c_i\)}{The cross-cuts of such a surface, after Fig.~91.}
\KSym{II-477}{II, p.~477}{\(Q_{\xi\eta}^{xy},\quad\Pi_{\xi\eta}^{xy}\)}{An integral of the third kind and the normal one, taken from \(y\) to \(x\), with logarithmic discontinuities at \(\xi\) and \(\eta\).}
\KSym{II-502}{II, p.~502}{\(P(x,y)\)}{The prime form.}
\KSym{I-557}{I, p.~557}{\(C_n,\quad R_n\)}{A curve of order \(n\), for instance an elliptic normal curve (\Go{en-f-II-236}{II, p.~236}); a space of \(n\) dimensions.}
\KSym{II-525}{II, p.~525}{\(\pi_{ik}\)}{The \(p^2\) constants by which a correspondence carries the integrals of the first kind into linear combinations of themselves.}
\KSym{II-564}{II, p.~564}{\(j(\omega\,|\,k)\)}{The part of an integral of the first kind that takes the factor \(e^{\frac{2i\pi k}{q}}\) when \(\omega\) is replaced by \(\omega+1\).}
\Subhead{Numbers and quadratic forms}
\KSym{I-243}{I, p.~243}{\((a,b,c),\quad(P,Q,R)\)}{\((a,b,c)\) is the form \(ax^2+2bxy+cy^2\) with the determinant \(D=b^2-ac\), after Gauss. \((P,Q,R)\) is \(Px^2+Qxy+Ry^2\) with \(D=Q^2-4PR\), often written \(D=-\Delta\) (\Go{en-f-I-250}{I, p.~250}).}
\KSym{II-181}{II, p.~181}{\(\mathsf{H}(\Delta)\)}{The number of classes of positive forms \((P,Q,R)\) with the determinant \(-\Delta\), primitive or not. The classes of \((P,0,P)\) count \(\frac{1}{2}\), those of \((P,P,P)\) count \(\frac{1}{3}\), and \(\mathsf{H}(0)=-\frac{1}{12}\). This is today's Hurwitz class number. The letter is a Greek Eta.}
\KSym{II-46}{II, p.~46}{\(\Phi(n),\quad\Psi(n)\)}{\(\Phi(n)\) is the sum of all divisors of \(n\). \(\Psi(n)\) is the sum of the divisors greater than \(\sqrt{n}\) less the sum of those smaller than \(\sqrt{n}\) (\Go{en-f-II-184}{II, p.~184}).}
\KSym{II-181}{II, p.~181}{\(\varepsilon_n\)}{\(1\) when \(n\) is a square, otherwise \(0\).}
\KSym{I-435}{I, p.~435}{\(\left(\dfrac{q}{3}\right)\)}{The symbol of Legendre.}
\KSym{I-2}{I, p.~2}{\(<,\quad\leqq,\quad\gtrless,\quad|z|\)}{As today. Two signs above one another, as in \(\gtrless\) or \(\pm\), are to be read together, all the upper ones or all the lower ones.}

\clearpage\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\noindent The German text follows the printing of 1890 and 1892, misprints included. A small circle in the text marks a misprint and leads to this list. The translation gives the corrected reading. Where the authors corrected the place themselves, at the end of volume II, the note says so. Dots that did not print on \emph{Ä}, \emph{Ö} and \emph{Ü}, and a few commas, full stops and quotation marks that are missing or stand twice, were put right without a mark. The spelling of the time is no misprint.\par
\noindent The figures are drawn anew by calculation and were laid over the print. Where the drawing of 1890 or 1892 is exact, the two agree within the thickness of a line. Six figures of the print have a wrong sign, letter or tone, which is right in ours: in Fig.~5 a minus sign belongs to one of the two points \(\infty\); in Fig.~13 the value at \(\lambda=-1\) on the left sphere is \(J=1\), not \(\infty\); in Fig.~17b letters at the corners are exchanged; in Fig.~21 one point is \(\mu=i\), not \(\mu=1\); in Fig.~66 some small triangles at the edge were left without shading; in Fig.~8 of volume~II the lower point is \(-\frac{1}{2}\omega_1\). Some others are only sketched in the print, and are exact here: Figs.~2, 18b, 20, 29, 39, 40, 43--45, 51, 52, 54, 60, 64, 78, 101, 102 and~105. Those that show only the course of a path or a cut, or a bent polygon, follow the print by eye: Figs.~1, 10, 25, 75b--d, 77, 79, 91, 94, 95, 97, 99 and~106, and in volume~II Figs.~4 and~7.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.13\linewidth][l]{Page}\makebox[.29\linewidth][l]{Print}\makebox[.28\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{k001}{I-V}{I, p.~V}{gestattet}{gestatten}{the subject is „die Modulfunctionen“}
\Mis{k342}{I-16}{I, p.~16}{\(1\)}{\(\pm 1\)}{the sixteen substitutions have determinant \(\pm 1\), as in the proof below}
\Mis{k002}{I-16}{I, p.~16}{Substitution}{Substitutionen}{}
\Mis{k003}{I-30}{I, p.~30}{\(f\)}{\(f'\)}{the transformed form, as in (1)}
\Mis{k004}{I-31}{I, p.~31}{est}{es}{}
\Mis{k005}{I-41}{I, p.~41}{Zwek}{Zweck}{}
\Mis{k006}{I-49}{I, p.~49}{\(J\)}{\((J-1)\)}{}
\Mis{k007}{I-49}{I, p.~49}{\(J\)}{\((J-1)\)}{}
\Mis{k008}{I-61}{I, p.~61}{Stelle}{Stellen}{}
\Mis{k009}{I-77}{I, p.~77}{Ausdehung}{Ausdehnung}{}
\Mis{k010}{I-93}{I, p.~93}{\(f\)}{\(f'\)}{}
\Mis{k011}{I-95}{I, p.~95}{(nothing)}{\({\cdot}^{\nu}\)}{as in formula (2)}
\Mis{k012}{I-100}{I, p.~100}{(nothing)}{\({\cdot}_0\)}{}
\Mis{k013}{I-101}{I, p.~101}{\(\frac{1}{2(J - 1)^2} + \frac{1}{2J^2} - \frac{1}{2J(J - 1)}\)}{\(\frac{1}{2(\lambda - 1)^2} + \frac{1}{2\lambda^2} - \frac{1}{2\lambda(\lambda - 1)}\)}{}
\Mis{k014}{I-102}{I, p.~102}{Winkel}{Winkels}{}
\Mis{k015}{I-108}{I, p.~108}{33}{Fig. 33}{}
\Mis{k016}{I-115}{I, p.~115}{Dreicksfunctionen}{Dreiecksfunctionen}{}
\Mis{k017}{I-119}{I, p.~119}{noch}{nach}{}
\Mis{k343}{I-126}{I, p.~126}{a comma}{a semicolon}{}
\Mis{k018}{I-139}{I, p.~139}{unendlichen}{unendlich}{}
\Mis{k019}{I-145}{I, p.~145}{welche}{welchen}{}
\Mis{k020}{I-149}{I, p.~149}{\(2\)}{\(3\)}{}
\Mis{k021}{I-153}{I, p.~153}{Vergeich}{Vergleich}{}
\Mis{k022}{I-155}{I, p.~155}{\(g_4\)}{\(g_3\)}{so corrected by the authors, II, p. 711}
\Mis{k023}{I-158}{I, p.~158}{concidieren}{coincidieren}{}
\Mis{k024}{I-158}{I, p.~158}{\({\cdot}_1\)}{(nothing)}{so corrected by the authors, II, p. 711}
\Mis{k025}{I-161}{I, p.~161}{\(\omega\)}{\(\pi\omega\)}{so corrected by the authors, II, p. 711}
\Mis{k026}{I-161}{I, p.~161}{\(\omega\)}{\(\pi\omega\)}{so corrected by the authors, II, p. 711}
\Mis{k027}{I-161}{I, p.~161}{\(\omega\)}{\(\pi\omega\)}{so corrected by the authors, II, p. 711}
\Mis{k028}{I-161}{I, p.~161}{\(\omega\)}{\(\pi\omega\)}{so corrected by the authors, II, p. 711}
\Mis{k029}{I-162}{I, p.~162}{\(1\)}{\(\pi\)}{so corrected by the authors, II, p. 711}
\Mis{k030}{I-162}{I, p.~162}{\(1\)}{\(\pi\)}{so corrected by the authors, II, p. 711}
\Mis{k031}{I-162}{I, p.~162}{\(1\)}{\(\pi\)}{so corrected by the authors, II, p. 711}
\Mis{k032}{I-162}{I, p.~162}{\(1\)}{\(\pi\)}{so corrected by the authors, II, p. 711}
\Mis{k033}{I-173}{I, p.~173}{\(z\)}{\(c\)}{both fixed points of \(z'=\frac{az+b}{cz+d}\) lie at infinity}
\Mis{k034}{I-173}{I, p.~173}{\(\overline{\eta}\)}{\(\eta\)}{the real number that grows from 0 to 1 (p. 165)}
\Mis{k035}{I-173}{I, p.~173}{\(z\)}{\(\overline{z}\)}{}
\Mis{k036}{I-186}{I, p.~186}{Subtitutionen}{Substitutionen}{}
\Mis{k344}{I-193}{I, p.~193}{\(<\)}{\(\leqq\)}{equality for \(V(\omega)=-1/(\omega+1)\) and the points \(i\), \(-1+i\)}
\Mis{k037}{I-198}{I, p.~198}{Verchwinden}{Verschwinden}{}
\Mis{k038}{I-204}{I, p.~204}{Fundamalbereichs}{Fundamentalbereichs}{}
\Mis{k039}{I-216}{I, p.~216}{(nothing)}{\('\)}{}
\Mis{k040}{I-223}{I, p.~223}{dessen}{deren}{}
\Mis{k041}{I-243}{I, p.~243}{heranzuzuziehen}{heranzuziehen}{}
\Mis{k042}{I-244}{I, p.~244}{(nothing)}{, \(\delta\)}{all four coefficients occur}
\Mis{k345}{I-247}{I, p.~247}{\(b'\ c'\)}{\(b', c'\)}{}
\Mis{k043}{I-272}{I, p.~272}{(nothing)}{\('\)}{}
\Mis{k044}{I-282}{I, p.~282}{(nothing)}{\('\)}{as the next line has it, \(\omega'=v_k(\omega'')\)}
\Mis{k045}{I-305}{I, p.~305}{(nothing)}{die}{}
\Mis{k046}{I-318}{I, p.~318}{\(\Gamma\)}{\(\overline{\Gamma}\)}{}
\Mis{k047}{I-329}{I, p.~329}{Schnittssystem}{Schnittsystem}{}
\Mis{k408}{I-335}{I, p.~335}{Untersuchung und Aufstellung}{Aufstellung und Untersuchung}{as on p. 363}
\Mis{k048}{I-338}{I, p.~338}{\(\tau\)}{\({\tau-1}\)}{there are \(\tau\) substitutions, 1 being one of them}
\Mis{k049}{I-338}{I, p.~338}{\(\tau\)}{\({\tau-1}\)}{}
\Mis{k050}{I-338}{I, p.~338}{der}{denen}{}
\Mis{k051}{I-361}{I, p.~361}{(nothing)}{\('\)}{}
\Mis{k052}{I-363}{I, p.~363}{Classen}{Classe}{}
\Mis{k053}{I-368}{I, p.~368}{sind}{ist}{}
\Mis{k054}{I-371}{I, p.~371}{Randcurve}{Randcurven}{}
\Mis{k055}{I-380}{I, p.~380}{sein}{seien}{}
\Mis{k056}{I-388}{I, p.~388}{gewinnnen}{gewinnen}{}
\Mis{k057}{I-391}{I, p.~391}{vom}{von}{}
\Mis{k058}{I-402}{I, p.~402}{regulières}{régulières}{}
\Mis{k059}{I-404}{I, p.~404}{Horizontalreihen}{Verticalreihen}{in the scheme (2) the \(v\) number the vertical, the \(w\) the horizontal rows}
\Mis{k060}{I-404}{I, p.~404}{Verticalreihen}{Horizontalreihen}{}
\Mis{k061}{I-404}{I, p.~404}{\((\varkappa-1)\sigma\)}{\(\varkappa\sigma-1\)}{there are \(\varkappa\sigma\) operations}
\Mis{k346}{I-404}{I, p.~404}{\((\varkappa-1)\tau\)}{\(\varkappa\tau-1\)}{the \(\varkappa\tau\) operations begin with index 0}
\Mis{k062}{I-405}{I, p.~405}{\(\gamma\sigma\)}{\(\gamma\tau\)}{}
\Mis{k063}{I-406}{I, p.~406}{\(v\)}{\(w\)}{}
\Mis{k064}{I-406}{I, p.~406}{\(v\)}{\(w\)}{}
\Mis{k065}{I-411}{I, p.~411}{Untergruppe}{Untergruppen}{title of the paper in vol. 18 of the Mathematische Annalen}
\Mis{k066}{I-433}{I, p.~433}{\(\mathsf{A}\overline{\mathsf{A}}\)}{\(\mathsf{A}_1\overline{\mathsf{A}}_1\)}{}
\Mis{k067}{I-438}{I, p.~438}{\(+\)}{\(-\)}{as on p. 437; for \(q=5\) it gives the number 2}
\Mis{k068}{I-439}{I, p.~439}{\(\frac{q(q^2-1)}{2}\)}{\(q(q^2-1)\)}{the homogeneous group, in which \(T^2\) is contained}
\Mis{k069}{I-443}{I, p.~443}{zutrat}{zutraf}{}
\Mis{k070}{I-453}{I, p.~453}{\(ST\)}{\(S, T\)}{}
\Mis{k071}{I-461}{I, p.~461}{\()\)}{(}{}
\Mis{k072}{I-464}{I, p.~464}{\(q(q^2-1)\)}{\(q(q-1)\)}{the halfmetacyclic group}
\Mis{k073}{I-469}{I, p.~469}{\(q(q-1)\)}{\(q(q^2-1)\)}{}
\Mis{k074}{I-472}{I, p.~472}{(nothing)}{\(\text{(2)}\)}{the label is missing; p. 473 refers to it}
\Mis{k075}{I-475}{I, p.~475}{\(\nu\)}{\({-\nu}\)}{}
\Mis{k076}{I-476}{I, p.~476}{\(24\)}{\(48\)}{there are two systems (p. 473); the group of 24 operations named next requires it}
\Mis{k077}{I-478}{I, p.~478}{\(q(q^2-1)\)}{\(q(q-1)\)}{}
\Mis{k078}{I-481}{I, p.~481}{(nothing)}{\(\omega\)}{}
\Mis{k079}{I-490}{I, p.~490}{l'abassamento della equazione modulari delle funzione ellitiche}{l'abbassamento delle equazioni modulari delle funzioni ellittiche}{}
\Mis{k080}{I-490}{I, p.~490}{3}{4}{}
\Mis{k081}{I-496}{I, p.~496}{(nothing)}{der}{}
\Mis{k082}{I-498}{I, p.~498}{a semicolon}{a comma}{}
\Mis{k083}{I-500}{I, p.~500}{\(\mu\)}{\(n\)}{}
\Mis{k084}{I-500}{I, p.~500}{(nothing)}{\('\)}{}
\Mis{k085}{I-501}{I, p.~501}{Stellen}{Stelle}{}
\Mis{k086}{I-503}{I, p.~503}{\(1\)}{\(i\)}{}
\Mis{k087}{I-507}{I, p.~507}{(nothing)}{negativen}{by (8) and the equation (2) p. 505}
\Mis{k088}{I-511}{I, p.~511}{wärend}{während}{}
\Mis{k089}{I-515}{I, p.~515}{92}{93}{}
\Mis{k090}{I-516}{I, p.~516}{92}{93}{}
\Mis{k091}{I-518}{I, p.~518}{\(U\)}{\(\overline{U}\)}{}
\Mis{k092}{I-523}{I, p.~523}{(nothing)}{\(\text{(1)}\)}{the label is missing; the text refers to it}
\Mis{k093}{I-526}{I, p.~526}{\(\varkappa\)}{\(k\)}{}
\Mis{k094}{I-526}{I, p.~526}{\(\varkappa\)}{\(k\)}{}
\Mis{k095}{I-527}{I, p.~527}{(nothing)}{zu}{}
\Mis{k096}{I-528}{I, p.~528}{würde}{würden}{}
\Mis{k097}{I-528}{I, p.~528}{\(i\varkappa\)}{\(ik\)}{}
\Mis{k098}{I-529}{I, p.~529}{(nothing)}{\(\text{(1)}\)}{the label is missing; the text refers to it}
\Mis{k099}{I-530}{I, p.~530}{\(i\varkappa\)}{\(ik\)}{}
\Mis{k100}{I-530}{I, p.~530}{\(\varkappa i\)}{\(ki\)}{}
\Mis{k101}{I-538}{I, p.~538}{\(n\)}{\(\mu\)}{as above in the same note}
\Mis{k102}{I-547}{I, p.~547}{\(m\)}{\(p\)}{\(p\) equations for \(m\) unknowns}
\Mis{k103}{I-551}{I, p.~551}{1}{3}{}
\Mis{k347}{I-551}{I, p.~551}{letzten}{vorletzten}{in § 4, p. 545}
\Mis{k104}{I-592}{I, p.~592}{2}{1}{}
\Mis{k105}{I-593}{I, p.~593}{\(V\)}{\(\overline{V}\)}{}
\Mis{k106}{I-600}{I, p.~600}{\(m\)}{\(\mu\)}{}
\Mis{k107}{I-615}{I, p.~615}{able en}{ableiten}{two letters did not print}
\Mis{k108}{I-616}{I, p.~616}{ormentheoretischen}{formentheoretischen}{the first letter did not print}
\Mis{k109}{I-617}{I, p.~617}{Ingesamt}{Insgesamt}{}
\Mis{k348}{I-620}{I, p.~620}{\(i\)}{\(-i\)}{by the period six; cf. (14), p. 632}
\Mis{k349}{I-620}{I, p.~620}{\(i\)}{\(-i\)}{by the period six; cf. (14), p. 632}
\Mis{k110}{I-621}{I, p.~621}{a comma}{\(\cdot\)}{so corrected by the authors, II, p. 712}
\Mis{k111}{I-628}{I, p.~628}{a comma}{),}{}
\Mis{k112}{I-630}{I, p.~630}{\(3^4\)}{\(4^3\)}{so corrected by the authors, II, p. 712}
\Mis{k113}{I-630}{I, p.~630}{vierter}{dritter}{the homogeneous group of order 24 with the tetrahedral type belongs to the third level}
\Mis{k350}{I-638}{I, p.~638}{\(-e^{-\frac{2\pi i}{5\omega}}\)}{\(-e^{\frac{2\pi i}{5\omega}}\)}{by (1), \(\tau(0)=\infty\)}
\Mis{k114}{I-638}{I, p.~638}{(nothing)}{\(2\)}{as in the identity that follows; checked}
\Mis{k351}{I-639}{I, p.~639}{zweiten}{ersten}{the second powers only give \(b=\frac{a^2}{20}\) again}
\Mis{k115}{I-639}{I, p.~639}{ingesamt}{insgesamt}{}
\Mis{k116}{I-641}{I, p.~641}{(nothing)}{\(-\)}{as defined at the top of the page}
\Mis{k352}{I-644}{I, p.~644}{\(+\)}{\(-\)}{by (5)}
\Mis{k353}{I-661}{I, p.~661}{\(\Gamma\)}{\(G\)}{}
\Mis{k354}{I-662}{I, p.~662}{(3)}{(2)}{the substitutions (3) form only a \(G_8\)}
\Mis{k117}{I-662}{I, p.~662}{des}{der}{}
\Mis{k119}{I-664}{I, p.~664}{229}{29}{Hermite's remark stands there, at the foot of the page}
\Mis{k118}{I-664}{I, p.~664}{\(1-\lambda\)}{\(\lambda-1\)}{as under the root further on}
\Mis{k120}{I-666}{I, p.~666}{Zeichen}{Zeichens}{}
\Mis{k121}{I-677}{I, p.~677}{28}{29}{as on II, p. 390}
\Mis{k122}{I-679}{I, p.~679}{\(12\)}{\(72\)}{}
\Mis{k123}{I-684}{I, p.~684}{\(\Gamma\)}{\(F\)}{}
\Mis{k124}{I-685}{I, p.~685}{(nothing)}{\(x\)}{}
\Mis{k125}{I-686}{I, p.~686}{\(\frac{2x+2y-1}{2x-y+1}\)}{\(\frac{2x-2y-2}{2x+y+1}\)}{the printed \(x'\) does not lead to points of the curve (1); the right one was found from \(y'\) and checked with the series for \(x\) and \(y\)}
\Mis{k126}{I-690}{I, p.~690}{\(2\)}{\(1\)}{}
\Mis{k355}{I-691}{I, p.~691}{\(2\sqrt{3}\)}{\(-2\sqrt{3}\)}{by (1) and (2), p. 689}
\Mis{k127}{I-691}{I, p.~691}{gestatten}{gestattet}{}
\Mis{k128}{I-697}{I, p.~697}{1854}{1865}{}
\Mis{k129}{I-698}{I, p.~698}{\(24\)}{\(21\)}{}
\Mis{k130}{I-700}{I, p.~700}{\(2\)}{\(1\)}{}
\Mis{k131}{I-700}{I, p.~700}{\(7\)}{\(6\)}{}
\Mis{k132}{I-711}{I, p.~711}{307}{707}{}
\Mis{k133}{I-712}{I, p.~712}{gehören}{gehöre}{}
\Mis{k134}{I-715}{I, p.~715}{(nothing)}{\(b\)}{}
\Mis{k135}{I-718}{I, p.~718}{\(F\)}{\(G\)}{}
\Mis{k136}{I-719}{I, p.~719}{7) und (8}{8) und (9}{}
\Mis{k137}{I-723}{I, p.~723}{\(3\)}{\(2\)}{}
\Mis{k138}{I-726}{I, p.~726}{zweckmässigen}{zweckmässigem}{}
\Mis{k356}{I-734}{I, p.~734}{\(+\)}{\(-\)}{by (4)}
\Mis{k357}{I-734}{I, p.~734}{\(3432\)}{\(10296\)}{by (6); \(10296=3\cdot 3432\)}
\Mis{k139}{I-737}{I, p.~737}{drei}{vier}{}
\Mis{k140}{I-739}{I, p.~739}{(nothing)}{\('\)}{as in (7) on the next page}
\Mis{k141}{I-739}{I, p.~739}{(nothing)}{\('\)}{}
\Mis{k142}{I-740}{I, p.~740}{(nothing)}{p.}{}
\Mis{k143}{I-743}{I, p.~743}{(nothing)}{mit}{}
\Mis{k144}{I-752}{I, p.~752}{(nothing)}{\({\cdot}^2\)}{}
\Mis{k145}{I-759}{I, p.~759}{darf}{dürfen}{}
\Mis{k146}{I-762}{I, p.~762}{der}{den}{}
\Mis{k147}{I-763}{I, p.~763}{bezogener}{bezogenen}{}
\Mis{k148}{II-XV}{II, p.~XV}{Sechtes}{Sechstes}{}
\Mis{k149}{II-XV}{II, p.~XV}{Schnittsystem Correspondenzen}{Schnittsystem-Correspondenzen}{}
\Mis{k150}{II-4}{II, p.~4}{1}{I}{}
\Mis{k151}{II-7}{II, p.~7}{Function}{Functionen}{}
\Mis{k152}{II-7}{II, p.~7}{\(1\)}{\(3\)}{the ternary group, as on p. 4}
\Mis{k153}{II-10}{II, p.~10}{zweite}{zweiten}{}
\Mis{k154}{II-15}{II, p.~15}{\(équations\)}{\(équation\)}{}
\Mis{k155}{II-15}{II, p.~15}{\(Forhandlingar\)}{\(Forhandlinger\)}{}
\Mis{k156}{II-27}{II, p.~27}{\(2n^2\)}{\(n^2\)}{(5) requires it}
\Mis{k157}{II-35}{II, p.~35}{das}{dass}{}
\Mis{k158}{II-43}{II, p.~43}{26}{27}{}
\Mis{k159}{II-54}{II, p.~54}{\(2\)}{\(4\)}{the weight must be that of \(g_2^6\)}
\Mis{k160}{II-58}{II, p.~58}{10}{11}{volume 11 is of 1887}
\Mis{k161}{II-62}{II, p.~62}{(nothing)}{den}{}
\Mis{k162}{II-69}{II, p.~69}{früherher}{früher her}{}
\Mis{k163}{II-75}{II, p.~75}{bezitzt}{besitzt}{}
\Mis{k164}{II-78}{II, p.~78}{73}{74}{}
\Mis{k165}{II-88}{II, p.~88}{enstspringt}{entspringt}{}
\Mis{k166}{II-91}{II, p.~91}{Operation}{Operationen}{}
\Mis{k167}{II-92}{II, p.~92}{zu}{zur}{}
\Mis{k168}{II-97}{II, p.~97}{(nothing)}{\((z)\)}{}
\Mis{k169}{II-101}{II, p.~101}{\(m\)}{\(n\)}{}
\Mis{k170}{II-107}{II, p.~107}{\(m\)}{\(\psi\)}{the vertical row holds \(\psi\) representatives}
\Mis{k171}{II-107}{II, p.~107}{\(n\)}{\(m\)}{}
\Mis{k172}{II-108}{II, p.~108}{\(C\)}{\(D\)}{}
\Mis{k173}{II-108}{II, p.~108}{\(n\)}{\(m\)}{}
\Mis{k174}{II-124}{II, p.~124}{\(=\)}{\(\equiv\)}{}
\Mis{k175}{II-124}{II, p.~124}{\(=\)}{\(\equiv\)}{}
\Mis{k176}{II-128}{II, p.~128}{wir}{(nothing)}{}
\Mis{k177}{II-128}{II, p.~128}{Anologie}{Analogie}{}
\Mis{k358}{II-129}{II, p.~129}{acht}{sechzehn}{homogeneous group: the eighth power of \(S\) changes the signs}
\Mis{k178}{II-130}{II, p.~130}{\(\tau_1'\)}{\(\tau_1\)}{}
\Mis{k179}{II-132}{II, p.~132}{(nothing)}{\('\)}{}
\Mis{k359}{II-133}{II, p.~133}{\(n\)}{\(m\)}{the icosahedron belongs to level 5; \(n\) is the order of the transformation}
\Mis{k180}{II-145}{II, p.~145}{ursprünglichen}{ursprünglichem}{}
\Mis{k181}{II-145}{II, p.~145}{transformierten}{transformiertem}{}
\Mis{k182}{II-151}{II, p.~151}{Falle}{Fall}{}
\Mis{k183}{II-155}{II, p.~155}{\(1832\)}{\(1834\)}{the volume is of 1834}
\Mis{k184}{II-157}{II, p.~157}{\(2\)}{\(2\sqrt[3]{4}\)}{the authors say in II, p. 712, that the coefficients of (8) are wrong; the right ones after the formulas of p. 702, checked numerically}
\Mis{k185}{II-157}{II, p.~157}{\(2\)}{\(2\sqrt[3]{2}\)}{}
\Mis{k186}{II-157}{II, p.~157}{\(\sqrt{2}\)}{\(\sqrt[3]{4}\)}{}
\Mis{k409}{II-158}{II, p.~158}{Russel}{Russell}{}
\Mis{k187}{II-159}{II, p.~159}{28}{29}{as on p. 390}
\Mis{k188}{II-168}{II, p.~168}{zu}{zur}{}
\Mis{k189}{II-172}{II, p.~172}{äussert}{äusserst}{}
\Mis{k190}{II-180}{II, p.~180}{(nothing)}{\(2\)}{by (10), \(a+c=2a\); the determinant is then \(n\)}
\Mis{k191}{II-182}{II, p.~182}{\(\varepsilon^n\)}{\(\varepsilon_n\)}{}
\Mis{k192}{II-183}{II, p.~183}{in}{im}{}
\Mis{k193}{II-183}{II, p.~183}{\(<\)}{\(>\)}{}
\Mis{k194}{II-184}{II, p.~184}{herstellen}{herzustellen}{}
\Mis{k195}{II-187}{II, p.~187}{\(Jn(\omega)\)}{\(J(n\omega)\)}{}
\Mis{k196}{II-187}{II, p.~187}{vier}{zwei}{so corrected by the authors, II, p. 712}
\Mis{k197}{II-190}{II, p.~190}{(nothing)}{\(-\)}{}
\Mis{k198}{II-190}{II, p.~190}{(nothing)}{\(-\)}{}
\Mis{k199}{II-191}{II, p.~191}{und}{(nothing)}{}
\Mis{k200}{II-202}{II, p.~202}{1857}{1860}{as on p. 174}
\Mis{k201}{II-202}{II, p.~202}{Britisch}{British}{}
\Mis{k202}{II-202}{II, p.~202}{de}{des}{}
\Mis{k203}{II-213}{II, p.~213}{scher}{schen}{}
\Mis{k204}{II-213}{II, p.~213}{20}{17}{so corrected by the authors, II, p. 712}
\Mis{k205}{II-214}{II, p.~214}{\(e\)}{\(\pm e\)}{so corrected by the authors, II, p. 712}
\Mis{k206}{II-214}{II, p.~214}{\(e\)}{\(\pm e\)}{so corrected by the authors, II, p. 712}
\Mis{k207}{II-214}{II, p.~214}{\(e\)}{\(\pm e\)}{so corrected by the authors, II, p. 712}
\Mis{k208}{II-214}{II, p.~214}{\(e\)}{\(\pm e\)}{so corrected by the authors, II, p. 712}
\Mis{k360}{II-216}{II, p.~216}{\(ebP\)}{\(-ebP\)}{by (9), multiplied by \(-b\)}
\Mis{k209}{II-223}{II, p.~223}{von}{in}{}
\Mis{k210}{II-228}{II, p.~228}{\(4\)}{\(5\)}{}
\Mis{k211}{II-229}{II, p.~229}{(nothing)}{\(-\)}{}
\Mis{k212}{II-230}{II, p.~230}{\(+\)}{\(\pm\)}{}
\Mis{k213}{II-230}{II, p.~230}{\(\Phi\)}{\(\Psi\)}{}
\Mis{k361}{II-233}{II, p.~233}{\(4\)}{\(2\)}{for \(n=5\) the sum is \(-2\) and \(\sigma(5)=-1\)}
\Mis{k214}{II-238}{II, p.~238}{genannte}{genannten}{}
\Mis{k215}{II-242}{II, p.~242}{Interpretation}{Repräsentation}{title of the paper}
\Mis{k216}{II-242}{II, p.~242}{1872}{1871}{}
\Mis{k362}{II-247}{II, p.~247}{\(1 - J\)}{\(J - 1\)}{the coefficient is \(g_2^3:g_3^2\)}
\Mis{k363}{II-249}{II, p.~249}{\(\wp_{\lambda\mu}^3\)}{\(12\wp_{\lambda\mu}^3\)}{by the expansion of the first equation (8) in powers of \(u\)}
\Mis{k364}{II-249}{II, p.~249}{\(+\)}{\(-\)}{by the expansion of (9) in powers of \(u\)}
\Mis{k365}{II-249}{II, p.~249}{\(-\)}{\(+\)}{by the expansion of (9) in powers of \(u\)}
\Mis{k366}{II-250}{II, p.~250}{\(n-1\)}{\(n-2\)}{\(n-1\) coordinates, with poles of order at most \(n\)}
\Mis{k367}{II-254}{II, p.~254}{1}{I}{Volume I is meant}
\Mis{k218}{II-259}{II, p.~259}{zu}{zum}{}
\Mis{k217}{II-259}{II, p.~259}{1888}{1890}{volume 35, p. 527}
\Mis{k219}{II-266}{II, p.~266}{(nothing)}{\({\cdot}^{+\infty}\)}{}
\Mis{k221}{II-270}{II, p.~270}{18}{28}{volume 28 is of 1884}
\Mis{k220}{II-270}{II, p.~270}{Stufe}{Gattung}{}
\Mis{k222}{II-275}{II, p.~275}{\(n\)}{\(\mu\)}{}
\Mis{k368}{II-276}{II, p.~276}{\(-\)}{\(+\)}{by (7) and (2), p. 274; formula (9) is right}
\Mis{k369}{II-276}{II, p.~276}{\(1\)}{\(\left(\frac{n}{3}\right)\)}{Legendre symbol; for n = 5 the left side is negative}
\Mis{k370}{II-276}{II, p.~276}{\(1\)}{\(\left(\frac{n}{3}\right)\)}{Legendre symbol, as in the first formula (10)}
\Mis{k223}{II-277}{II, p.~277}{Entwickungen}{Entwicklungen}{}
\Mis{k224}{II-278}{II, p.~278}{Funtion}{Function}{}
\Mis{k225}{II-282}{II, p.~282}{\(\prod\)}{\(\sideset{}{'}\prod\)}{the value \(\lambda=\alpha\) is left out, as in the formula before}
\Mis{k226}{II-282}{II, p.~282}{in}{(nothing)}{}
\Mis{k371}{II-289}{II, p.~289}{\(4\)}{\(4n\)}{by (10) and the determinant 1}
\Mis{k227}{II-292}{II, p.~292}{\(2\)}{\(2n\)}{}
\Mis{k228}{II-293}{II, p.~293}{den}{der}{}
\Mis{k229}{II-295}{II, p.~295}{\(\sqrt{\Delta}\)}{\(\sqrt[8]{\Delta}\)}{}
\Mis{k230}{II-299}{II, p.~299}{\(8\)}{\(2\)}{so corrected by the authors, II, p. 712}
\Mis{k231}{II-300}{II, p.~300}{der}{des}{}
\Mis{k232}{II-300}{II, p.~300}{(nothing)}{\(\text{(1)}\)}{the label is missing; p. 301 refers to it}
\Mis{k233}{II-301}{II, p.~301}{\(\omega'\)}{\(\omega_1'\)}{}
\Mis{k234}{II-313}{II, p.~313}{267}{268}{the formula (3) stands on p. 268}
\Mis{k235}{II-315}{II, p.~315}{ein}{eine}{}
\Mis{k236}{II-326}{II, p.~326}{9}{7}{the two-term connections; (9) has three terms}
\Mis{k237}{II-326}{II, p.~326}{9}{7}{}
\Mis{k238}{II-328}{II, p.~328}{\(\sqrt{\Delta}\)}{\(\sqrt[4]{\Delta}\)}{as the exponent \(\frac{p-1}{8}\) in (15) requires}
\Mis{k239}{II-331}{II, p.~331}{Bedingungen}{Bedingung}{}
\Mis{k240}{II-335}{II, p.~335}{\(B\)}{\(\overline{B}\)}{the normalized quantities}
\Mis{k241}{II-336}{II, p.~336}{\(e\)}{\(r\)}{}
\Mis{k242}{II-336}{II, p.~336}{\(X\)}{\(\mathsf{X}\)}{}
\Mis{k243}{II-340}{II, p.~340}{\(\varkappa\)}{\(n\)}{}
\Mis{k244}{II-341}{II, p.~341}{Geichung}{Gleichung}{}
\Mis{k245}{II-343}{II, p.~343}{Sustitutionen}{Substitutionen}{}
\Mis{k246}{II-345}{II, p.~345}{(nothing)}{\(-\)}{}
\Mis{k372}{II-353}{II, p.~353}{nächsten}{übernächsten}{§ 11, formula (6)}
\Mis{k247}{II-355}{II, p.~355}{\(2\)}{\(3\)}{}
\Mis{k248}{II-359}{II, p.~359}{Dimensionzahl}{Dimensionszahl}{}
\Mis{k249}{II-368}{II, p.~368}{6}{8}{}
\Mis{k250}{II-373}{II, p.~373}{\()\)}{(nothing)}{}
\Mis{k373}{II-373}{II, p.~373}{\(1\)}{\(2\)}{by (5), p. 355, with \(\alpha=1\)}
\Mis{k410}{II-383}{II, p.~383}{\(\vartheta_1\)}{\(\vartheta\)}{as on p. 394}
\Mis{k251}{II-385}{II, p.~385}{ihn}{in}{}
\Mis{k374}{II-389}{II, p.~389}{\(-2r^3+2r^5\)}{\(-2r^3+r^4+2r^5\)}{by the series (1)}
\Mis{k375}{II-394}{II, p.~394}{3}{4}{3 gives the opposite sign for the second quantity in (7)}
\Mis{k252}{II-400}{II, p.~400}{\(\frac{2\pi}{\omega_2}\)}{\(\left(\frac{2\pi}{\omega_2}\right)^2\)}{}
\Mis{k376}{II-413}{II, p.~413}{\(4:27\)}{\(1:-27\)}{since \(\Delta=g_2^3-27g_3^2\)}
\Mis{k377}{II-418}{II, p.~418}{4}{6}{each derivative is three times (6) minus (3)}
\Mis{k378}{II-424}{II, p.~424}{\(\zeta_\alpha\)}{\(z_\alpha\)}{as in (6)}
\Mis{k253}{II-424}{II, p.~424}{\(h(\zeta)\)}{\(h(\zeta_\alpha)\)}{the index did not print}
\Mis{k254}{II-425}{II, p.~425}{(nothing)}{\(-\)}{\(\tau\) becomes infinite there}
\Mis{k379}{II-426}{II, p.~426}{\(+\)}{\(-\)}{by (12) and the second formula (15)}
\Mis{k380}{II-426}{II, p.~426}{\(-\)}{\(+\)}{by (12) and the second formula (16)}
\Mis{k255}{II-429}{II, p.~429}{des}{der}{}
\Mis{k256}{II-431}{II, p.~431}{Helbebene}{Halbebene}{}
\Mis{k381}{II-433}{II, p.~433}{6}{4}{(6) is the series of the square of \(\mathsf{B}\)}
\Mis{k382}{II-437}{II, p.~437}{\(11\)}{\((-11)\)}{by (1); agrees with (7)}
\Mis{k383}{II-440}{II, p.~440}{\(121\)}{\(1331\)}{by the preceding formula and (10) p. 436}
\Mis{k257}{II-441}{II, p.~441}{Modulfunction}{Modulfunctionen}{}
\Mis{k258}{II-442}{II, p.~442}{\(14\)}{\(12\)}{for \(\Delta=0\) the equation becomes \((y-t)^{11}(y+11t)=0\) with \(t^2=12g_2\), \(t^3=216g_3\)}
\Mis{k259}{II-442}{II, p.~442}{\(2\)}{\(12\)}{the 1 did not print}
\Mis{k260}{II-443}{II, p.~443}{Stufen}{Stufe}{}
\Mis{k384}{II-449}{II, p.~449}{\(\sum_{\mu=0}^{15}\)}{\(\frac{1}{31}\sum_{\mu=1}^{15}\)}{the term with index 0 is infinite; factor by (10) and (11)}
\Mis{k261}{II-453}{II, p.~453}{dem gemäss}{demgemäss}{}
\Mis{k385}{II-456}{II, p.~456}{\(30588\)}{\(30544\)}{by (7)}
\Mis{k386}{II-456}{II, p.~456}{\(-\)}{\(+\)}{by (7); the printed sign gives the transformed value}
\Mis{k387}{II-456}{II, p.~456}{\(-\)}{\(+\)}{by (5), upper sign}
\Mis{k262}{II-458}{II, p.~458}{Polygon}{Polygons}{}
\Mis{k264}{II-459}{II, p.~459}{\((48)\)}{\(48\)}{}
\Mis{k263}{II-459}{II, p.~459}{\(\,\)}{\((\)}{}
\Mis{k265}{II-464}{II, p.~464}{\(4\)}{\(6\)}{}
\Mis{k388}{II-465}{II, p.~465}{\(2r^6+r^7+r^8+r^9+r^{12}\)}{\(2r^4+r^6+r^8+r^9+3r^{12}\)}{by (2) and (3)}
\Mis{k266}{II-466}{II, p.~466}{\(48\)}{\(47\)}{}
\Mis{k267}{II-466}{II, p.~466}{\(48\)}{\(47\)}{}
\Mis{k268}{II-478}{II, p.~478}{\(p\)}{\({\cdot}_p\)}{}
\Mis{k269}{II-488}{II, p.~488}{Formen theorien}{Formentheorien}{}
\Mis{k270}{II-490}{II, p.~490}{\(n\)}{\({n-1}\)}{}
\Mis{k271}{II-490}{II, p.~490}{2}{4}{}
\Mis{k272}{II-491}{II, p.~491}{Cofficienten}{Coefficienten}{}
\Mis{k273}{II-491}{II, p.~491}{rechfertigen}{rechtfertigen}{}
\Mis{k274}{II-497}{II, p.~497}{1}{11}{}
\Mis{k275}{II-501}{II, p.~501}{\(\nu\)}{\(n\)}{}
\Mis{k411}{II-502}{II, p.~502}{algebraische}{die algebraischen}{}
\Mis{k277}{II-505}{II, p.~505}{normierten}{normierte}{}
\Mis{k276}{II-505}{II, p.~505}{a comma}{a full stop}{}
\Mis{k278}{II-508}{II, p.~508}{zunächt}{zunächst}{}
\Mis{k279}{II-514}{II, p.~514}{Vorraussetzung}{Voraussetzung}{}
\Mis{k280}{II-515}{II, p.~515}{hatsächlich}{thatsächlich}{the first letter did not print}
\Mis{k281}{II-528}{II, p.~528}{3}{4}{}
\Mis{k282}{II-531}{II, p.~531}{2}{1}{}
\Mis{k283}{II-531}{II, p.~531}{\(p(p-2)\)}{\(2p(2p-1)\)}{there are \(4p^2\) numbers \(g\), \(h\), \(G\), \(H\); \(2p\) of them stand in (3)}
\Mis{k284}{II-532}{II, p.~532}{\(2\)}{\(4\)}{the case of \(3p-3\) conditions was the one before}
\Mis{k285}{II-533}{II, p.~533}{Monatberichten}{Monatsberichten}{}
\Mis{k286}{II-533}{II, p.~533}{26}{21}{there on p. 385, with another title; what stands in volume 26 treats another subject}
\Mis{k287}{II-539}{II, p.~539}{übergehrt}{übergeht}{}
\Mis{k288}{II-539}{II, p.~539}{(nothing)}{Correspondenzen}{}
\Mis{k290}{II-540}{II, p.~540}{haben}{habe}{}
\Mis{k289}{II-540}{II, p.~540}{zunächt}{zunächst}{}
\Mis{k291}{II-541}{II, p.~541}{\(km\)}{\(im\)}{as (4) requires}
\Mis{k292}{II-541}{II, p.~541}{Hülfsatzes}{Hülfssatzes}{}
\Mis{k293}{II-546}{II, p.~546}{\(p\)}{\(t\)}{the determinant (6) has \(t\) rows}
\Mis{k294}{II-554}{II, p.~554}{Transformation}{Transformationen}{}
\Mis{k295}{II-557}{II, p.~557}{unter}{unten}{}
\Mis{k296}{II-559}{II, p.~559}{\(n\)}{\(\mu\)}{}
\Mis{k297}{II-564}{II, p.~564}{\(n\)}{\(q\)}{}
\Mis{k298}{II-565}{II, p.~565}{\()\)}{(nothing)}{}
\Mis{k299}{II-567}{II, p.~567}{(nothing)}{\(+\)}{}
\Mis{k300}{II-567}{II, p.~567}{\(3\)}{\(1\)}{}
\Mis{k301}{II-568}{II, p.~568}{\(V\)}{\(U\)}{}
\Mis{k302}{II-568}{II, p.~568}{\(=\)}{\(\equiv\)}{}
\Mis{k303}{II-569}{II, p.~569}{beliebiger}{beliebigen}{}
\Mis{k304}{II-569}{II, p.~569}{Summationsbuchstabe}{Buchstabe}{the sum runs over \(t\)}
\Mis{k305}{II-570}{II, p.~570}{(nothing)}{\({\cdot}_s\)}{}
\Mis{k389}{II-571}{II, p.~571}{(nothing)}{\(\eta^{-\text{ind. } s}\)}{by (12) and (13); compare the last formula (T)}
\Mis{k306}{II-572}{II, p.~572}{heranziehen}{heranzuziehen}{}
\Mis{k390}{II-574}{II, p.~574}{\(a^2\)}{\(a\)}{the behavior under S depends on the square of the index}
\Mis{k391}{II-574}{II, p.~574}{\(a^2\)}{\(a\)}{see the preceding correction}
\Mis{k307}{II-575}{II, p.~575}{auschliesslich}{ausschliesslich}{}
\Mis{k308}{II-577}{II, p.~577}{(nothing)}{\('\)}{}
\Mis{k309}{II-577}{II, p.~577}{(nothing)}{\(\frac{1}{q}\)}{the inversion gives this factor}
\Mis{k392}{II-578}{II, p.~578}{\({\cdot}^{-1}\)}{(nothing)}{by the change of summation index in (7)}
\Mis{k393}{II-579}{II, p.~579}{\(\varkappa^2\)}{\(\varkappa\)}{as in the correction to p. 574}
\Mis{k394}{II-579}{II, p.~579}{\(\varkappa^2\)}{\(\varkappa\)}{see the preceding correction}
\Mis{k310}{II-584}{II, p.~584}{auführlich}{ausführlich}{}
\Mis{k395}{II-586}{II, p.~586}{\(\alpha\)}{\({\alpha'}\)}{the prime has dropped out in the print}
\Mis{k396}{II-591}{II, p.~591}{(nothing)}{\(2\)}{by (10)}
\Mis{k397}{II-599}{II, p.~599}{\(\tau\)}{\(\tau^2\)}{}
\Mis{k398}{II-603}{II, p.~603}{(nothing)}{\(-\)}{by (1) p. 535, as on p. 606}
\Mis{k399}{II-603}{II, p.~603}{\(n\)}{\(q\)}{the level is meant}
\Mis{k311}{II-605}{II, p.~605}{deren}{dessen}{}
\Mis{k400}{II-605}{II, p.~605}{\({\cdot}_k\)}{(nothing)}{as in (7) p. 602}
\Mis{k312}{II-606}{II, p.~606}{\(\chi\)}{\(\psi\)}{}
\Mis{k401}{II-607}{II, p.~607}{\(n\)}{\(q\)}{the level is meant}
\Mis{k313}{II-607}{II, p.~607}{ganzzählige}{ganzzahlige}{}
\Mis{k402}{II-614}{II, p.~614}{(nothing)}{\(\frac{1}{m}\)}{as in (7) p. 606; the factor cancels in (4)}
\Mis{k314}{II-615}{II, p.~615}{\(a\)}{\(\alpha\)}{}
\Mis{k315}{II-620}{II, p.~620}{verschiedenener}{verschiedener}{}
\Mis{k316}{II-623}{II, p.~623}{\(h\)}{\(k\)}{}
\Mis{k317}{II-624}{II, p.~624}{\(n\)}{\(\lambda\)}{}
\Mis{k403}{II-630}{II, p.~630}{(nothing)}{\(=\)}{}
\Mis{k318}{II-631}{II, p.~631}{\(e\)}{\(n_e\)}{}
\Mis{k319}{II-631}{II, p.~631}{Annahmefall}{Ausnahmefall}{}
\Mis{k320}{II-631}{II, p.~631}{Zähler}{Zählers}{}
\Mis{k321}{II-632}{II, p.~632}{\(n\)}{\(n_e\)}{}
\Mis{k322}{II-633}{II, p.~633}{(nothing)}{\(=0\)}{}
\Mis{k323}{II-641}{II, p.~641}{10}{15}{}
\Mis{k324}{II-644}{II, p.~644}{\(n\)}{\(\varkappa\)}{}
\Mis{k325}{II-646}{II, p.~646}{den}{der}{}
\Mis{k326}{II-650}{II, p.~650}{(nothing)}{\('\)}{}
\Mis{k327}{II-653}{II, p.~653}{(nothing)}{\(-\)}{as on p. 652}
\Mis{k328}{II-653}{II, p.~653}{(nothing)}{\(-\)}{}
\Mis{k329}{II-654}{II, p.~654}{7}{(7)}{}
\Mis{k330}{II-658}{II, p.~658}{\(n\)}{\(\varkappa\)}{}
\Mis{k331}{II-660}{II, p.~660}{allgemeine}{allgemeinen}{}
\Mis{k404}{II-665}{II, p.~665}{\((4n-\varkappa^2)\)}{\(\left(\frac{4n-\varkappa^2}{121}\right)\)}{by the third relation (4) p. 662}
\Mis{k405}{II-665}{II, p.~665}{\(n\)}{\(q\)}{the level is meant}
\Mis{k406}{II-667}{II, p.~667}{vorigen}{vorliegenden}{see p. 535 ff.}
\Mis{k332}{II-669}{II, p.~669}{\(s\)}{\(x\)}{}
\Mis{k333}{II-676}{II, p.~676}{Grundcure}{Grundcurve}{}
\Mis{k334}{II-689}{II, p.~689}{\(+\)}{\(-\)}{by (4)}
\Mis{k335}{II-691}{II, p.~691}{2}{1}{}
\Mis{k407}{II-691}{II, p.~691}{\(n\)}{\(q\)}{the level is meant}
\Mis{k336}{II-694}{II, p.~694}{das}{dass}{}
\Mis{k337}{II-695}{II, p.~695}{\(2\)}{\(4\)}{}
\Mis{k338}{II-699}{II, p.~699}{Correspondengleichungen}{Correspondenzgleichungen}{}
\Mis{k339}{II-701}{II, p.~701}{\(\mathsf{B}_2'-4\mathsf{B}_1^2\)}{\(\mathsf{B}_1^2-4\mathsf{B}_2'\)}{as on p. 700}
\Mis{k340}{II-710}{II, p.~710}{Fäche}{Fläche}{}
\Mis{k341}{II-711}{II, p.~711}{Fläche}{Flächen}{}
\clearpage\Drop{cited}{0}{The works they cite}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{The works they cite}
\noindent These are the 268 works that Klein and Fricke name, in the order of the authors, with the pages of the print where they are cited. The authors often give only a volume and a year. We looked the works up and completed the titles and the pages; a title in square brackets is a description of ours. The years are those of the finished volumes and can differ by one from the years in the text. \emph{[Online]} leads to the publisher's page of the work, or to that of a later reprint. The list was made by searching the text, and a work that is mentioned only in passing may be missing. The English works from which our words are taken stand under \Go{sources}{References}.\par\medskip

\CAuthor{Abel, Niels Henrik}
\CWork{Mémoire sur une propriété générale d'une classe très-étendue de fonctions transcendantes.}{presented to the Paris Academy in 1826; \emph{Œuvres complètes}~I (Christiania: Grøndahl, 1881), pp.~145--211.}{\enspace\href{https://doi.org/10.1017/cbo9781139245807.013}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-481}{481}}{}
\CWork{Recherches sur les fonctions elliptiques.}{\emph{Journal für die reine und angewandte Mathematik}~2 (1827), pp.~101--181; continued in~3 (1828), pp.~160--190; \emph{Œuvres complètes}~I (Christiania: Grøndahl, 1881), pp.~263--388.}{\enspace\href{https://doi.org/10.1515/crll.1827.2.101}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-193}{193}}{The authors cite § 10, on complex multiplication.}
\CWork{Œuvres complètes, nouvelle édition, publiée par L.~Sylow et S.~Lie.}{2 volumes, Christiania: Grøndahl, 1881.}{\enspace\href{https://doi.org/10.1017/cbo9781139245807}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-25}{25}; II, p.~\Go{en-f-II-193}{193}, \Go{en-f-II-481}{481}}{Volume I is the one cited.}
\CAuthor{Abel, Niels Henrik; Galois, Évariste}
\CWork{Abhandlungen über die algebraische Auflösung der Gleichungen, deutsch herausgegeben von H.~Maser.}{Berlin: Springer, 1889.}{\enspace\href{https://doi.org/10.1007/978-3-642-52006-8}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-490}{490}}{}
\CAuthor{Aronhold, Siegfried}
\CWork{[Communication on a differential expression of algebraic curves].}{\emph{Monatsberichte der Königlichen Preussischen Akademie der Wissenschaften zu Berlin} (1861).}{}{II, p.~\Go{en-f-II-499}{499}}{}
\CAuthor{Betti, Enrico}
\CWork{Sopra l'abbassamento delle equazioni modulari delle funzioni ellittiche.}{\emph{Annali di scienze matematiche e fisiche}~4 (1853), pp.~81--100.}{}{I, p.~\Go{en-f-I-490}{490}}{}
\CAuthor{Bianchi, Luigi}
\CWork{Ueber die Normalformen dritter und fünfter Stufe des elliptischen Integrals erster Gattung.}{\emph{Mathematische Annalen}~17 (1880), pp.~234--262.}{\enspace\href{https://doi.org/10.1007/bf01443473}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-30}{30}, \Go{en-f-II-32}{32}, \Go{en-f-II-250}{250}, \Go{en-f-II-256}{256}, \Go{en-f-II-270}{270}}{}
\CAuthor{Biedermann, Paul}
\CWork{Ueber Multiplicatorgleichungen höherer Stufe im Gebiete der elliptischen Functionen.}{dissertation, Leipzig; \emph{Archiv der Mathematik und Physik}, second series,~5 (1887).}{}{II, p.~\Go{en-f-II-105}{105}}{}
\CAuthor{Borchardt, Carl Wilhelm}
\CWork{Bemerkung zur vorstehenden Note.}{\emph{Journal für die reine und angewandte Mathematik}~57 (1860), p.~81.}{\enspace\href{https://doi.org/10.1515/crll.1860.57.81}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-44}{44}, \Go{en-f-I-56}{56}}{The note before it, pp.~78--80, is on the differential equation of the hypergeometric series.}
\CAuthor{Brill, Alexander}
\CWork{Ueber Entsprechen von Punktsystemen auf einer Curve.}{\emph{Mathematische Annalen}~6 (1873), pp.~33--65.}{\enspace\href{https://doi.org/10.1007/bf01442867}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-518}{518}}{}
\CWork{Ueber die Correspondenzformel.}{\emph{Mathematische Annalen}~7 (1874), pp.~607--622.}{\enspace\href{https://doi.org/10.1007/bf02104930}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-518}{518}}{}
\CAuthor{Brill, Alexander; Noether, Max}
\CWork{Ueber die algebraischen Functionen und ihre Anwendung in der Geometrie.}{\emph{Mathematische Annalen}~7 (1874), pp.~269--310.}{\enspace\href{https://doi.org/10.1007/bf02104804}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-549}{549}, \Go{en-f-I-553}{553}, \Go{en-f-I-555}{555}, \Go{en-f-I-557}{557}, \Go{en-f-I-558}{558}, \Go{en-f-I-562}{562}, \Go{en-f-I-564}{564}, \Go{en-f-I-565}{565}; II, p.~\Go{en-f-II-485}{485}, \Go{en-f-II-502}{502}, \Go{en-f-II-529}{529}, \Go{en-f-II-677}{677}}{}
\CAuthor{Brill, Alexander}
\CWork{Ueber algebraische Correspondenzen.}{\emph{Mathematische Annalen}~31 (1888), pp.~374--409.}{\enspace\href{https://doi.org/10.1007/bf01206223}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-518}{518}}{}
\CWork{Ueber algebraische Correspondenzen. Zweite Abhandlung.}{\emph{Mathematische Annalen}~36 (1890), pp.~321--360.}{\enspace\href{https://doi.org/10.1007/bf01206366}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-553}{553}, \Go{en-f-I-555}{555}; II, p.~\Go{en-f-II-518}{518}}{}
\CAuthor{Brioschi, Francesco}
\CWork{Sur une formule de transformation des fonctions elliptiques.}{\emph{Comptes rendus de l'Académie des sciences}~79 (1874).}{}{II, p.~\Go{en-f-II-54}{54}}{}
\CWork{Sopra una classe di equazioni modulari.}{\emph{Annali di matematica pura ed applicata}, second series,~9 (1878), pp.~167--172.}{\enspace\href{https://doi.org/10.1007/bf02420381}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-81}{81}}{}
\CWork{Ueber die Jacobi'sche Modulargleichung vom achten Grad.}{\emph{Mathematische Annalen}~15 (1879), pp.~241--250.}{\enspace\href{https://doi.org/10.1007/bf01444142}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-739}{739}, \Go{en-f-I-741}{741}}{}
\CAuthor{Briot, Charles; Bouquet, Jean-Claude}
\CWork{Théorie des fonctions elliptiques.}{second edition, Paris: Gauthier-Villars, 1875.}{}{II, p.~\Go{en-f-II-148}{148}}{Book 8, chapter 2 is cited.}
\CAuthor{Bruns, Heinrich}
\CWork{Ueber die Perioden der elliptischen Integrale erster und zweiter Gattung.}{\emph{Mathematische Annalen}~27 (1886), pp.~234--252; first Dorpat, 1875.}{\enspace\href{https://doi.org/10.1007/bf01452058}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-32}{32}, \Go{en-f-I-34}{34}, \Go{en-f-I-56}{56}}{}
\CAuthor{Burkhardt, Heinrich}
\CWork{Beiträge zur Theorie der hyperelliptischen Sigmafunctionen.}{\emph{Mathematische Annalen}~32 (1888), pp.~381--442.}{\enspace\href{https://doi.org/10.1007/bf01443607}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-502}{502}, \Go{en-f-II-505}{505}}{}
\CWork{Grundzüge einer allgemeinen Systematik der hyperelliptischen Functionen I.~Ordnung.}{\emph{Mathematische Annalen}~35 (1890), pp.~198--296.}{\enspace\href{https://doi.org/10.1007/bf01443877}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-5}{5}}{The authors shorten the title to “Systematik der hyperelliptischen Functionen”.}
\CAuthor{Cayley, Arthur}
\CWork{On the theory of linear transformations.}{\emph{Cambridge Mathematical Journal}~4 (1845), pp.~193--209; \emph{Collected Mathematical Papers}~I (Cambridge: University Press, 1889), pp.~80--94.}{\enspace\href{https://doi.org/10.1017/cbo9780511703676.014}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-15}{15}}{Boole's share in the discovery of the invariants is told on p.~209.}
\CWork{Note sur les covariants d'une fonction quadratique, cubique, ou biquadratique à deux indéterminées.}{\emph{Journal für die reine und angewandte Mathematik}~50 (1855), pp.~285--287.}{\enspace\href{https://doi.org/10.1515/crll.1855.50.285}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-24}{24}}{The authors give no title; they cite p.~287.}
\CWork{Sur quelques formules pour la transformation des intégrales elliptiques.}{\emph{Journal für die reine und angewandte Mathematik}~55 (1858), pp.~15--24.}{\enspace\href{https://doi.org/10.1515/crll.1858.55.15}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-24}{24}, \Go{en-f-I-25}{25}}{}
\CWork{On the sextactic points of a plane curve.}{\emph{Philosophical Transactions of the Royal Society of London}~155 (1865), pp.~545--578.}{\enspace\href{https://doi.org/10.1098/rstl.1865.0010}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-697}{697}}{}
\CWork{On the correspondence of two points on a curve.}{\emph{Proceedings of the London Mathematical Society}~1 (1866), pp.~77--84.}{\enspace\href{https://doi.org/10.1112/plms/s1-1.1.5-s}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-518}{518}}{}
\CWork{Second memoir on the curves which satisfy given conditions; the principle of correspondence.}{\emph{Philosophical Transactions of the Royal Society of London}~158 (1868), pp.~145--172.}{\enspace\href{https://doi.org/10.1098/rstl.1868.0006}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-518}{518}}{}
\CWork{A memoir on the transformation of elliptic functions.}{\emph{Philosophical Transactions of the Royal Society of London}~164 (1874), pp.~397--456.}{\enspace\href{https://doi.org/10.1098/rstl.1874.0011}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-149}{149}}{The authors give no title; they cite p.~450.}
\CWork{Desiderata and suggestions, No.~1: The theory of groups.}{\emph{American Journal of Mathematics}~1 (1878), pp.~50--52.}{\enspace\href{https://doi.org/10.2307/2369433}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-456}{456}}{A second note, No.~2 (pp.~174--176), treats the graphical representation.}
\CWork{The Collected Mathematical Papers, volume~I.}{Cambridge: University Press, 1889.}{\enspace\href{https://doi.org/10.1017/cbo9780511703676}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-15}{15}}{The authors give the year 1888.}
\CAuthor{Chasles, Michel}
\CWork{[Communication of 27 June 1864 on the principle of correspondence].}{\emph{Comptes rendus de l'Académie des sciences}~58 (1864).}{}{II, p.~\Go{en-f-II-518}{518}}{}
\CAuthor{Clebsch, Alfred}
\CWork{Ueber die Anwendung der Abelschen Functionen in der Geometrie.}{\emph{Journal für die reine und angewandte Mathematik}~63 (1864), pp.~189--243.}{\enspace\href{https://doi.org/10.1515/crll.1864.63.189}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-717}{717}}{}
\CAuthor{Clebsch, Alfred; Gordan, Paul}
\CWork{Theorie der Abel'schen Functionen.}{Leipzig: Teubner, 1866.}{}{I, p.~\Go{en-f-I-454}{454}; II, p.~\Go{en-f-II-479}{479}, \Go{en-f-II-485}{485}, \Go{en-f-II-499}{499}, \Go{en-f-II-500}{500}, \Go{en-f-II-509}{509}, \Go{en-f-II-510}{510}, \Go{en-f-II-512}{512}, \Go{en-f-II-515}{515}, \Go{en-f-II-516}{516}}{}
\CAuthor{Clebsch, Alfred}
\CWork{Theorie der binären algebraischen Formen.}{Leipzig: Teubner, 1872.}{}{I, p.~\Go{en-f-I-5}{5}; II, p.~\Go{en-f-II-130}{130}}{}
\CWork{Zur Theorie der Riemann'schen Fläche.}{\emph{Mathematische Annalen}~6 (1873), pp.~216--230.}{\enspace\href{https://doi.org/10.1007/bf01443193}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-528}{528}}{}
\CWork{Vorlesungen über Geometrie, bearbeitet und herausgegeben von F.~Lindemann, Band~I.}{Leipzig: Teubner, 1876.}{}{I, p.~\Go{en-f-I-557}{557}, \Go{en-f-I-687}{687}, \Go{en-f-I-709}{709}, \Go{en-f-I-714}{714}, \Go{en-f-I-716}{716}, \Go{en-f-I-717}{717}; II, p.~\Go{en-f-II-252}{252}, \Go{en-f-II-254}{254}, \Go{en-f-II-271}{271}, \Go{en-f-II-485}{485}, \Go{en-f-II-500}{500}, \Go{en-f-II-510}{510}, \Go{en-f-II-512}{512}, \Go{en-f-II-519}{519}, \Go{en-f-II-670}{670}}{Often cited as “Clebsch-Lindemann”.}
\CAuthor{Clifford, William Kingdon}
\CWork{On the classification of loci.}{\emph{Philosophical Transactions of the Royal Society of London}~169 (1878), pp.~663--681.}{\enspace\href{https://doi.org/10.1098/rstl.1878.0020}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-558}{558}}{}
\CAuthor{Dedekind, Richard}
\CWork{Erläuterungen zu den Fragmenten über die Grenzfälle der elliptischen Modulfunctionen.}{in Bernhard Riemann, \emph{Gesammelte mathematische Werke} (Leipzig: Teubner, 1876), pp.~438--447.}{\enspace\href{https://doi.org/10.1017/cbo9781139568050.028}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-154}{154}, \Go{en-f-I-628}{628}, \Go{en-f-I-670}{670}; II, p.~\Go{en-f-II-70}{70}}{The link leads to Riemann's fragments (pp.~427--447), which the notes explain.}
\CWork{Schreiben an Herrn Borchardt über die Theorie der elliptischen Modul-Functionen.}{\emph{Journal für die reine und angewandte Mathematik}~83 (1877), pp.~265--292.}{\enspace\href{https://doi.org/10.1515/crll.1877.83.265}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-141}{141}, \Go{en-f-I-142}{142}, \Go{en-f-I-154}{154}, \Go{en-f-I-185}{185}, \Go{en-f-I-210}{210}, \Go{en-f-I-235}{235}, \Go{en-f-I-628}{628}, \Go{en-f-I-664}{664}; II, p.~\Go{en-f-II-44}{44}, \Go{en-f-II-57}{57}}{}
\CAuthor{Dedekind, Richard; Weber, Heinrich}
\CWork{Theorie der algebraischen Functionen einer Veränderlichen.}{\emph{Journal für die reine und angewandte Mathematik}~92 (1882), pp.~181--290.}{\enspace\href{https://doi.org/10.1515/crll.1882.92.181}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-562}{562}; II, p.~\Go{en-f-II-489}{489}, \Go{en-f-II-492}{492}}{}
\CAuthor{Dirichlet, Peter Gustav Lejeune}
\CWork{Vorlesungen über Zahlentheorie, herausgegeben und mit Zusätzen versehen von R.~Dedekind.}{third edition, Braunschweig: Vieweg, 1879.}{\enspace\href{https://doi.org/10.1017/cbo9781139237321}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-243}{243}, \Go{en-f-I-421}{421}; II, p.~\Go{en-f-II-40}{40}, \Go{en-f-II-162}{162}, \Go{en-f-II-167}{167}, \Go{en-f-II-169}{169}, \Go{en-f-II-194}{194}, \Go{en-f-II-216}{216}, \Go{en-f-II-304}{304}, \Go{en-f-II-306}{306}, \Go{en-f-II-307}{307}, \Go{en-f-II-335}{335}, \Go{en-f-II-543}{543}, \Go{en-f-II-594}{594}, \Go{en-f-II-642}{642}, \Go{en-f-II-645}{645}, \Go{en-f-II-682}{682}, \Go{en-f-II-684}{684}}{Often cited as “Dirichlet-Dedekind”.}
\CAuthor{Dyck, Walther}
\CWork{Ueber regulär verzweigte Riemann'sche Flächen und die durch sie definirten Irrationalitäten.}{dissertation, Munich, 1879.}{}{I, p.~\Go{en-f-I-335}{335}, \Go{en-f-I-601}{601}}{}
\CWork{Ueber Aufstellung und Untersuchung von Gruppe und Irrationalität regulärer Riemann'scher Flächen.}{\emph{Mathematische Annalen}~17 (1880), pp.~473--509.}{\enspace\href{https://doi.org/10.1007/bf01446929}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-335}{335}, \Go{en-f-I-363}{363}, \Go{en-f-I-601}{601}, \Go{en-f-I-678}{678}}{}
\CWork{Notiz über eine reguläre Riemann'sche Fläche vom Geschlechte drei und die zugehörige „Normalcurve“ vierter Ordnung.}{\emph{Mathematische Annalen}~17 (1880), pp.~510--516.}{\enspace\href{https://doi.org/10.1007/bf01446930}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-678}{678}}{}
\CWork{Versuch einer übersichtlichen Darstellung der Riemann'schen Fläche, welche der Galois'schen Resolvente der Modulargleichung für Primzahltransformation der elliptischen Functionen entspricht.}{\emph{Mathematische Annalen}~18 (1881), pp.~507--527.}{\enspace\href{https://doi.org/10.1007/bf01941887}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-438}{438}, \Go{en-f-I-447}{447}, \Go{en-f-I-462}{462}}{}
\CWork{Gruppentheoretische Studien.}{\emph{Mathematische Annalen}~20 (1882), pp.~1--44.}{\enspace\href{https://doi.org/10.1007/bf01443322}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-335}{335}, \Go{en-f-I-363}{363}, \Go{en-f-I-456}{456}, \Go{en-f-I-601}{601}}{}
\CAuthor{Eisenstein, Gotthold}
\CWork{Genaue Untersuchung der unendlichen Doppelproducte, aus welchen die elliptischen Functionen als Quotienten zusammengesetzt sind.}{\emph{Journal für die reine und angewandte Mathematik}~35 (1847), pp.~153--274; \emph{Mathematische Abhandlungen} (Berlin: Reimer, 1847), pp.~213~ff.}{\enspace\href{https://doi.org/10.1515/crll.1847.35.137}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-24}{24}, \Go{en-f-I-150}{150}}{Part VI of Eisenstein's “Beiträge zur Theorie der elliptischen Functionen”; the link leads to pp.~137--184, a second record (10.1515/crll.1847.35.185) to pp.~185--274.}
\CWork{Mathematische Abhandlungen, besonders aus dem Gebiete der höheren Arithmetik und der elliptischen Functionen.}{Berlin: Reimer, 1847.}{}{I, p.~\Go{en-f-I-24}{24}, \Go{en-f-I-150}{150}}{}
\CAuthor{Engel, Friedrich}
\CWork{[Note on Abel's relations between the division values of the elliptic functions].}{\emph{Berichte über die Verhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften zu Leipzig, Mathematisch-physische Classe}~36 (1884).}{}{II, p.~\Go{en-f-II-284}{284}}{}
\CAuthor{Enneper, Alfred}
\CWork{Elliptische Functionen. Theorie und Geschichte.}{second edition, revised by Felix Müller, Halle: Nebert, 1890.}{}{I, p.~\Go{en-f-I-675}{675}; II, p.~\Go{en-f-II-2}{2}, \Go{en-f-II-117}{117}}{}
\CAuthor{Fiedler, Ernst}
\CWork{Ueber eine besondere Classe irrationaler Modulargleichungen der elliptischen Functionen.}{dissertation, Leipzig, 1885; \emph{Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich}~30 (1885).}{}{II, p.~\Go{en-f-II-668}{668}, \Go{en-f-II-677}{677}, \Go{en-f-II-681}{681}, \Go{en-f-II-684}{684}, \Go{en-f-II-687}{687}, \Go{en-f-II-692}{692}, \Go{en-f-II-699}{699}, \Go{en-f-II-700}{700}}{}
\CAuthor{Fischer, Otto}
\CWork{Conforme Abbildung sphärischer Dreiecke auf einander mittels algebraischer Functionen.}{dissertation, Leipzig, 1885.}{}{II, p.~\Go{en-f-II-386}{386}}{}
\CAuthor{Fricke, Robert}
\CWork{Ueber Systeme elliptischer Modulfunctionen von niederer Stufenzahl.}{dissertation, Leipzig, 1885; Braunschweig: Vieweg, 1886.}{}{I, p.~\Go{en-f-I-656}{656}; II, p.~\Go{en-f-II-159}{159}, \Go{en-f-II-401}{401}}{The book shortens the title.}
\CWork{Ueber die Substitutionsgruppen, welche zu den aus dem Legendre'schen Integralmodul \(k^2(\omega)\) gezogenen Wurzeln gehören.}{\emph{Mathematische Annalen}~28 (1887), pp.~99--118.}{\enspace\href{https://doi.org/10.1007/bf02430513}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-364}{364}, \Go{en-f-I-418}{418}, \Go{en-f-I-663}{663}, \Go{en-f-I-674}{674}}{}
\CWork{Die Congruenzgruppen der sechsten Stufe.}{\emph{Mathematische Annalen}~29 (1887), pp.~97--122.}{\enspace\href{https://doi.org/10.1007/bf01445173}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-677}{677}, \Go{en-f-I-679}{679}; II, p.~\Go{en-f-II-159}{159}, \Go{en-f-II-390}{390}}{On p.~677 of volume~I and p.~159 of volume~II the print has volume 28.}
\CWork{Ueber die ausgezeichneten Untergruppen vom Geschlechte \(p=1\), welche in der Gruppe der linearen \(\omega\)-Substitutionen enthalten sind.}{\emph{Mathematische Annalen}~30 (1887), pp.~345--400.}{\enspace\href{https://doi.org/10.1007/bf01443951}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-358}{358}, \Go{en-f-I-363}{363}, \Go{en-f-I-691}{691}; II, p.~\Go{en-f-II-593}{593}}{}
\CWork{Ueber ausgezeichnete Untergruppen in der Gruppe der elliptischen Modulfunctionen.}{\emph{Mathematische Annalen}~31 (1888), pp.~227--234.}{\enspace\href{https://doi.org/10.1007/bf01211902}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-364}{364}; II, p.~\Go{en-f-II-594}{594}}{}
\CWork{Neue Beiträge zur Transformationstheorie der elliptischen Functionen.}{\emph{Mathematische Annalen}~40 (1892), pp.~469--502.}{\enspace\href{https://doi.org/10.1007/bf01445314}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-446}{446}}{}
\CWork{Zur Theorie der Modularcorrespondenzen.}{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen} (1892).}{}{II, p.~\Go{en-f-II-681}{681}}{}
\CAuthor{Friedrich, G.}
\CWork{Die Modulargleichungen der Galois'schen Moduln der \(2^{\text{ten}}\) bis \(5^{\text{ten}}\) Stufe.}{dissertation, Leipzig; \emph{Archiv der Mathematik und Physik}, second series,~3 (1886).}{}{II, p.~\Go{en-f-II-149}{149}}{}
\CAuthor{Frobenius, Georg; Stickelberger, Ludwig}
\CWork{Ueber die Addition und Multiplication der elliptischen Functionen.}{\emph{Journal für die reine und angewandte Mathematik}~88 (1880), pp.~146--184.}{\enspace\href{https://doi.org/10.1515/crll.1880.88.146}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-283}{283}}{}
\CAuthor{Frobenius, Georg}
\CWork{Ueber die principale Transformation der Thetafunctionen mehrerer Variabeln.}{\emph{Journal für die reine und angewandte Mathematik}~95 (1883), pp.~264--296.}{\enspace\href{https://doi.org/10.1515/crll.1883.95.264}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-533}{533}}{}
\CAuthor{Fuchs, Lazarus}
\CWork{Zur Theorie der linearen Differentialgleichungen mit veränderlichen Coefficienten.}{\emph{Journal für die reine und angewandte Mathematik}~66 (1866), pp.~121--160.}{\enspace\href{https://doi.org/10.1515/crll.1866.66.121}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-35}{35}, \Go{en-f-I-41}{41}, \Go{en-f-I-44}{44}}{}
\CWork{Zur Theorie der linearen Differentialgleichungen mit veränderlichen Coefficienten (Ergänzungen zu der im 66sten Bande dieses Journals enthaltenen Abhandlung).}{\emph{Journal für die reine und angewandte Mathematik}~68 (1868), pp.~354--385.}{\enspace\href{https://doi.org/10.1515/crll.1868.68.354}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-44}{44}}{}
\CWork{Die Periodicitätsmoduln der hyperelliptischen Integrale als Functionen eines Parameters aufgefasst.}{\emph{Journal für die reine und angewandte Mathematik}~71 (1870), pp.~91--127.}{\enspace\href{https://doi.org/10.1515/crll.1870.71.91}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-56}{56}}{The authors give no title; they cite p.~121.}
\CWork{Sur quelques propriétés des intégrales des équations différentielles, auxquelles satisfont les modules de périodicité des intégrales elliptiques des deux premières espèces. Extrait d'une lettre adressée à M.~Hermite.}{\emph{Journal für die reine und angewandte Mathematik}~83 (1877), pp.~13--37.}{\enspace\href{https://doi.org/10.1515/crll.1877.83.13}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-664}{664}}{Cited for a remark of Hermite's on it. The print has p.~229, which is not in this paper.}
\CAuthor{Galois, Évariste}
\CWork{Sur la théorie des nombres.}{\emph{Bulletin des sciences mathématiques, physiques et chimiques} (Férussac)~13 (1830), pp.~428--435.}{}{I, p.~\Go{en-f-I-420}{420}}{}
\CWork{Lettre à Auguste Chevalier (29 May 1832).}{\emph{Revue encyclopédique}~55 (1832), pp.~568--576.}{}{I, p.~\Go{en-f-I-411}{411}, \Go{en-f-I-490}{490}}{}
\CWork{Œuvres mathématiques d'Évariste Galois.}{\emph{Journal de mathématiques pures et appliquées}~11 (1846), pp.~381--444.}{}{I, p.~\Go{en-f-I-396}{396}, \Go{en-f-I-411}{411}, \Go{en-f-I-490}{490}}{}
\CAuthor{Gauss, Carl Friedrich}
\CWork{Disquisitiones arithmeticae.}{Leipzig: Fleischer, 1801; \emph{Werke}~I.}{}{II, p.~\Go{en-f-II-194}{194}}{Art.~234, on the composition of forms, is cited.}
\CWork{Summatio quarumdam serierum singularium.}{\emph{Werke}~II (Göttingen, 1863), pp.~9--46.}{\enspace\href{https://doi.org/10.1017/cbo9781139058230.002}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-304}{304}}{First published in 1811.}
\CWork{Werke, Band~II.}{Göttingen: Königliche Gesellschaft der Wissenschaften, 1863.}{\enspace\href{https://doi.org/10.1017/cbo9781139058230}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-195}{195}, \Go{en-f-II-304}{304}}{P.~450~ff., the table of classes, and p.~9 are cited.}
\CWork{Zur Theorie der neuen Transcendenten.}{\emph{Werke}~III (Göttingen, 1866), pp.~465~ff.}{}{II, p.~\Go{en-f-II-158}{158}}{From the papers he left.}
\CWork{Werke, Band~III.}{Göttingen: Königliche Gesellschaft der Wissenschaften, 1866.}{}{I, p.~\Go{en-f-I-278}{278}; II, p.~\Go{en-f-II-115}{115}, \Go{en-f-II-158}{158}}{Cited are p.~352~ff. on the arithmetic-geometric mean, p.~465 on the new transcendents and p.~478 with the figure of the fundamental domain.}
\CAuthor{Gierster, Joseph}
\CWork{Notiz über Modulargleichungen bei zusammengesetztem Transformationsgrad.}{\emph{Mathematische Annalen}~14 (1879), pp.~537--544.}{\enspace\href{https://doi.org/10.1007/bf01445140}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-679}{679}, \Go{en-f-I-684}{684}; II, p.~\Go{en-f-II-51}{51}, \Go{en-f-II-57}{57}, \Go{en-f-II-61}{61}, \Go{en-f-II-62}{62}, \Go{en-f-II-65}{65}, \Go{en-f-II-80}{80}}{}
\CWork{Ueber Relationen zwischen Classenzahlen binärer quadratischer Formen von negativer Determinante (erste Mittheilung).}{\emph{Mathematische Annalen}~17 (1880), pp.~71--73; first in the \emph{Nachrichten} of Göttingen, 1879.}{\enspace\href{https://doi.org/10.1007/bf01444121}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-203}{203}, \Go{en-f-II-213}{213}, \Go{en-f-II-233}{233}, \Go{en-f-II-712}{712}}{}
\CWork{Ueber Relationen zwischen Classenzahlen binärer quadratischer Formen von negativer Determinante (zweite Mittheilung).}{\emph{Mathematische Annalen}~17 (1880), pp.~74--84; first in the \emph{Sitzungsberichte} of the Munich Academy, February 1880.}{\enspace\href{https://doi.org/10.1007/bf01444122}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-203}{203}, \Go{en-f-II-213}{213}, \Go{en-f-II-712}{712}}{The authors do not say which of the two papers in volume 17 they mean on pp.~213 and~712 of volume~II.}
\CWork{Die Untergruppen der Galois'schen Gruppe der Modulargleichungen für den Fall eines primzahligen Transformationsgrades.}{\emph{Mathematische Annalen}~18 (1881), pp.~319--365.}{\enspace\href{https://doi.org/10.1007/bf01445855}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-411}{411}, \Go{en-f-I-451}{451}, \Go{en-f-I-482}{482}, \Go{en-f-I-483}{483}}{}
\CWork{Ueber Relationen zwischen Klassenzahlen binärer quadratischer Formen von negativer Determinante.}{\emph{Mathematische Annalen}~21 (1883), pp.~1--50.}{\enspace\href{https://doi.org/10.1007/bf01442611}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-203}{203}}{}
\CWork{Ueber Congruenzgruppen von Primzahlstufe.}{\emph{Mathematische Annalen}~22 (1883), pp.~177--189.}{\enspace\href{https://doi.org/10.1007/bf01442746}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-117}{117}}{}
\CWork{Ueber Relationen zwischen Klassenanzahlen binärer quadratischer Formen von negativer Determinante.}{\emph{Mathematische Annalen}~22 (1883), pp.~190--210.}{\enspace\href{https://doi.org/10.1007/bf01442747}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-203}{203}, \Go{en-f-II-204}{204}, \Go{en-f-II-660}{660}, \Go{en-f-II-665}{665}}{}
\CWork{Ueber die Galois'sche Gruppe der Modulargleichungen, wenn der Transformationsgrad die Potenz einer Primzahl \(>2\) ist.}{\emph{Mathematische Annalen}~26 (1886), pp.~309--368.}{\enspace\href{https://doi.org/10.1007/bf01443260}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-411}{411}}{}
\CWork{Bemerkung zu dem Aufsatze: „Notiz über Modulargleichungen bei zusammengesetztem Transformationsgrad“.}{\emph{Mathematische Annalen}~26 (1886), pp.~590--592.}{\enspace\href{https://doi.org/10.1007/bf01444255}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-65}{65}}{}
\CAuthor{Gordan, Paul}
\CWork{Ueber die Auflösung der Gleichungen vom fünften Grade.}{\emph{Mathematische Annalen}~13 (1878), pp.~375--404.}{\enspace\href{https://doi.org/10.1007/bf01447396}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-386}{386}}{}
\CWork{Ueber das volle Formensystem der ternären biquadratischen Form \(f=x_1^3x_2+x_2^3x_3+x_3^3x_1\).}{\emph{Mathematische Annalen}~17 (1880), pp.~217--233.}{\enspace\href{https://doi.org/10.1007/bf01443472}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-734}{734}, \Go{en-f-I-741}{741}; II, p.~\Go{en-f-II-693}{693}, \Go{en-f-II-694}{694}, \Go{en-f-II-695}{695}, \Go{en-f-II-696}{696}}{}
\CWork{Ueber die typische Darstellung der ternären biquadratischen Form \(f=x_1^3x_2+x_2^3x_3+x_3^3x_1\).}{\emph{Mathematische Annalen}~17 (1880), pp.~359--378.}{\enspace\href{https://doi.org/10.1007/bf01446233}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-733}{733}, \Go{en-f-I-737}{737}, \Go{en-f-I-741}{741}, \Go{en-f-I-748}{748}; II, p.~\Go{en-f-II-693}{693}}{}
\CWork{Ueber Gleichungen siebenten Grades mit einer Gruppe von 168 Substitutionen.}{\emph{Mathematische Annalen}~20 (1882), pp.~515--530.}{\enspace\href{https://doi.org/10.1007/bf01540140}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-758}{758}, \Go{en-f-I-759}{759}}{}
\CWork{Vorlesungen über Invariantentheorie, herausgegeben von G.~Kerschensteiner, Band~II.}{Leipzig: Teubner, 1887.}{}{II, p.~\Go{en-f-II-130}{130}}{}
\CAuthor{Göring, W.}
\CWork{Untersuchungen über die Theilwerthe der Jacobi'schen Thetafunctionen und die im Gauss'schen Nachlasse mitgetheilten Beziehungen derselben.}{\emph{Mathematische Annalen}~7 (1874), pp.~311~ff.}{\enspace\href{https://doi.org/10.1007/bf02104805}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-158}{158}}{}
\CAuthor{Goursat, Édouard}
\CWork{Sur les substitutions orthogonales et les divisions régulières de l'espace.}{\emph{Annales scientifiques de l'École normale supérieure}, third series,~6 (1889), pp.~9--102.}{\enspace\href{https://doi.org/10.24033/asens.317}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-402}{402}}{}
\CAuthor{Grassmann, Hermann}
\CWork{Die lineale Ausdehnungslehre, ein neuer Zweig der Mathematik.}{Leipzig: Wigand, 1844.}{\enspace\href{https://doi.org/10.1017/cbo9781139237352}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-558}{558}}{The authors give only name and year.}
\CAuthor{Gützlaff, C.}
\CWork{Aequatio modularis pro transformatione functionum ellipticarum septimi ordinis.}{\emph{Journal für die reine und angewandte Mathematik}~12 (1834), pp.~173--177.}{\enspace\href{https://doi.org/10.1515/crll.1834.12.173}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-155}{155}}{The print has the year 1832.}
\CAuthor{Halphen, Georges-Henri}
\CWork{Sur des fonctions qui proviennent de l'équation de Gauss.}{\emph{Comptes rendus de l'Académie des sciences}~92 (1881), p.~856.}{}{I, p.~\Go{en-f-I-129}{129}}{}
\CWork{Mémoire sur la réduction des équations différentielles linéaires aux formes intégrables.}{\emph{Mémoires présentés par divers savants à l'Académie des sciences de l'Institut de France}, second series,~28 (1884), no.~1, pp.~1--307.}{}{II, p.~\Go{en-f-II-270}{270}}{The print has volume 18 and the year 1883; the authors cite p.~289.}
\CWork{Sur une équation différentielle linéaire du troisième ordre.}{\emph{Mathematische Annalen}~24 (1884), pp.~461--464.}{\enspace\href{https://doi.org/10.1007/bf01443414}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-706}{706}}{The print leaves out the word “linéaire”.}
\CWork{Traité des fonctions elliptiques et de leurs applications.}{3 volumes, Paris: Gauthier-Villars, 1886--1891.}{}{I, p.~\Go{en-f-I-1}{1}, \Go{en-f-I-145}{145}}{Cited throughout as “H.” The unfinished third volume (1891) is cited on p.~399 of volume~II.}
\CAuthor{Hamburger, Meyer}
\CWork{Bemerkung über die Form der Integrale der linearen Differentialgleichungen mit veränderlichen Coefficienten.}{\emph{Journal für die reine und angewandte Mathematik}~76 (1873), pp.~113--125.}{\enspace\href{https://doi.org/10.1515/crll.1873.76.113}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-44}{44}}{}
\CAuthor{Harnack, Axel}
\CWork{Ueber die Darstellung der Raumcurve vierter Ordnung erster Species und ihres Secantensystems durch doppelt periodische Functionen.}{\emph{Mathematische Annalen}~12 (1877), pp.~47--86.}{\enspace\href{https://doi.org/10.1007/bf01442467}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-242}{242}}{}
\CAuthor{Haskell, Mellen Woodman}
\CWork{Ueber die zu der Curve \(\lambda^3\mu+\mu^3\nu+\nu^3\lambda=0\) im projectiven Sinne gehörende mehrfache Ueberdeckung der Ebene.}{dissertation, Göttingen, 1889; \emph{American Journal of Mathematics}~13 (1890), pp.~1~ff.}{\enspace\href{https://doi.org/10.2307/2369597}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-374}{374}, \Go{en-f-I-702}{702}, \Go{en-f-I-710}{710}}{}
\CAuthor{Hensel, Kurt}
\CWork{Theorie der algebraischen Functionen einer Veränderlichen und der algebraischen Integrale. Erste Abhandlung.}{\emph{Journal für die reine und angewandte Mathematik}~109 (1892), pp.~1--42.}{\enspace\href{https://doi.org/10.1515/crll.1892.109.1}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-486}{486}}{}
\CAuthor{Hermite, Charles}
\CWork{Extraits de deux lettres de M.~Charles Hermite à M.~C.~G.~J.~Jacobi.}{\emph{Journal für die reine und angewandte Mathematik}~32 (1846), pp.~277--299; Jacobi, \emph{Gesammelte Werke}~II (Berlin: Reimer, 1882), pp.~102~ff.}{\enspace\href{https://doi.org/10.1515/crll.1846.32.277}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-239}{239}}{The letter of August 1844 is meant.}
\CWork{Sur l'introduction des variables continues dans la théorie des nombres.}{\emph{Journal für die reine und angewandte Mathematik}~41 (1851), pp.~191--216.}{\enspace\href{https://doi.org/10.1515/crll.1851.41.191}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-712}{712}}{}
\CWork{Sur la résolution de l'équation du cinquième degré.}{\emph{Comptes rendus de l'Académie des sciences}~46 (1858), pp.~508--515; \emph{Œuvres de Charles Hermite}~II (Paris: Gauthier-Villars, 1908), pp.~5--12.}{\enspace\href{https://doi.org/10.1017/cbo9780511702761.003}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-664}{664}, \Go{en-f-I-670}{670}}{The link leads to the reprint.}
\CWork{Sur la résolution de l'équation du quatrième degré.}{\emph{Comptes rendus de l'Académie des sciences}~46 (1858); \emph{Œuvres de Charles Hermite}~II (Paris: Gauthier-Villars, 1908), pp.~22--29.}{\enspace\href{https://doi.org/10.1017/cbo9780511702761.005}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-674}{674}}{The link leads to the reprint.}
\CWork{Sur quelques formules relatives à la transformation des fonctions elliptiques.}{\emph{Journal de mathématiques pures et appliquées}, second series,~3 (1858), pp.~26--36; \emph{Œuvres de Charles Hermite}~I (Paris: Gauthier-Villars, 1905), pp.~487--496.}{\enspace\href{https://doi.org/10.1017/cbo9780511702754.039}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-70}{70}}{The link leads to the reprint.}
\CWork{Sur la théorie des équations modulaires.}{\emph{Comptes rendus de l'Académie des sciences}~49 (1859); separately Paris: Mallet-Bachelier, 1859; \emph{Œuvres de Charles Hermite}~II (Paris: Gauthier-Villars, 1908), pp.~38--82.}{\enspace\href{https://doi.org/10.1017/cbo9780511702761.007}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-202}{202}, \Go{en-f-II-428}{428}}{The link leads to the reprint.}
\CWork{Sur l'abaissement de l'équation modulaire du huitième degré.}{\emph{Annali di matematica pura ed applicata}~2 (1859), pp.~59--61.}{\enspace\href{https://doi.org/10.1007/bf03197906}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-758}{758}}{}
\CWork{Sur quelques conséquences arithmétiques des formules de la théorie des fonctions elliptiques.}{\emph{Acta Mathematica}~5 (1884), pp.~297--330.}{\enspace\href{https://doi.org/10.1007/bf02421562}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-368}{368}}{}
\CWork{Remarques sur les formes quadratiques de déterminant négatif.}{\emph{Bulletin des sciences mathématiques}, second series,~10 (1886); \emph{Œuvres de Charles Hermite}~IV (Paris: Gauthier-Villars, 1917), pp.~215--222.}{\enspace\href{https://doi.org/10.1017/cbo9780511703096.034}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-368}{368}}{The link leads to the reprint.}
\CAuthor{Herstowski, F.}
\CWork{Zur Theorie der Jacobi'schen Thetafunctionen.}{\emph{Mathematische Annalen}~11 (1877), pp.~1--29.}{\enspace\href{https://doi.org/10.1007/bf01442256}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-158}{158}}{}
\CAuthor{Hesse, Otto}
\CWork{Über Determinanten und ihre Anwendung in der Geometrie, insbesondere auf Curven vierter Ordnung.}{\emph{Journal für die reine und angewandte Mathematik}~49 (1855), pp.~243--264.}{\enspace\href{https://doi.org/10.1515/crll.1855.49.243}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-717}{717}, \Go{en-f-I-728}{728}}{}
\CWork{Über die Doppeltangenten der Curven vierter Ordnung.}{\emph{Journal für die reine und angewandte Mathematik}~49 (1855), pp.~279--332.}{\enspace\href{https://doi.org/10.1515/crll.1855.49.279}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-728}{728}}{}
\CAuthor{Hilbert, David}
\CWork{Ueber die Theorie der algebraischen Formen.}{\emph{Mathematische Annalen}~36 (1890), pp.~473--534.}{\enspace\href{https://doi.org/10.1007/bf01208503}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-408}{408}}{}
\CAuthor{Holzmüller, Gustav}
\CWork{Einführung in die Theorie der isogonalen Verwandtschaften und der conformen Abbildungen, verbunden mit Anwendungen auf mathematische Physik.}{Leipzig: Teubner, 1882.}{}{I, p.~\Go{en-f-I-83}{83}, \Go{en-f-I-168}{168}, \Go{en-f-I-172}{172}}{}
\CAuthor{Hurwitz, Adolf}
\CWork{Grundlagen einer independenten Theorie der elliptischen Modulfunctionen und Theorie der Multiplicatorgleichungen erster Stufe.}{\emph{Mathematische Annalen}~18 (1881), pp.~528--592.}{\enspace\href{https://doi.org/10.1007/bf01941888}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-118}{118}, \Go{en-f-I-151}{151}, \Go{en-f-I-152}{152}, \Go{en-f-I-154}{154}, \Go{en-f-I-210}{210}, \Go{en-f-I-626}{626}, \Go{en-f-I-628}{628}; II, p.~\Go{en-f-II-81}{81}, \Go{en-f-II-104}{104}, \Go{en-f-II-318}{318}}{}
\CWork{Zur Theorie der Modulargleichungen.}{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen} (1883); \emph{Mathematische Werke}~I (Basel: Birkhäuser, 1932), pp.~138--146.}{\enspace\href{https://doi.org/10.1007/978-3-0348-4161-0_7}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-583}{583}; II, p.~\Go{en-f-II-203}{203}, \Go{en-f-II-333}{333}, \Go{en-f-II-590}{590}, \Go{en-f-II-668}{668}}{The link leads to the reprint.}
\CWork{Ueber Relationen zwischen Classenanzahlen binärer quadratischer Formen von negativer Determinante.}{\emph{Berichte über die Verhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften zu Leipzig, Mathematisch-physische Classe}~36 (1884); \emph{Mathematische Werke}~II (Basel: Birkhäuser, 1933), pp.~1--4.}{\enspace\href{https://doi.org/10.1007/978-3-0348-4160-3_1}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-584}{584}, \Go{en-f-II-665}{665}}{The session of 15 December 1884. The link leads to the reprint.}
\CWork{Ueber Relationen zwischen Classenanzahlen binärer quadratischer Formen von negativer Determinante.}{\emph{Mathematische Annalen}~25 (1885), pp.~157--196.}{\enspace\href{https://doi.org/10.1007/bf01446402}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-203}{203}, \Go{en-f-II-213}{213}, \Go{en-f-II-584}{584}, \Go{en-f-II-597}{597}, \Go{en-f-II-603}{603}, \Go{en-f-II-660}{660}}{}
\CWork{Ueber die Classenzahlrelationen und Modularcorrespondenzen primzahliger Stufe.}{\emph{Berichte über die Verhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften zu Leipzig, Mathematisch-physische Classe}~37 (1885); \emph{Mathematische Werke}~II (Basel: Birkhäuser, 1933), pp.~51--67.}{\enspace\href{https://doi.org/10.1007/978-3-0348-4160-3_4}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-203}{203}, \Go{en-f-II-579}{579}, \Go{en-f-II-597}{597}, \Go{en-f-II-611}{611}, \Go{en-f-II-621}{621}}{The session of 4 May 1885. The link leads to the reprint.}
\CWork{Ueber einige besondere homogene lineare Differentialgleichungen.}{\emph{Mathematische Annalen}~26 (1886), pp.~117--126.}{\enspace\href{https://doi.org/10.1007/bf01443575}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-706}{706}}{The print has “Über eine besondere homogene lineare Differentialgleichung”.}
\CWork{Ueber endliche Gruppen linearer Substitutionen, welche in der Theorie der elliptischen Transcendenten auftreten.}{\emph{Mathematische Annalen}~27 (1886), pp.~183--233.}{\enspace\href{https://doi.org/10.1007/bf01452057}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-260}{260}, \Go{en-f-II-285}{285}, \Go{en-f-II-316}{316}, \Go{en-f-II-324}{324}, \Go{en-f-II-333}{333}, \Go{en-f-II-337}{337}}{}
\CWork{Ueber die Anzahl der Classen quadratischer Formen von negativer Determinante.}{\emph{Journal für die reine und angewandte Mathematik}~99 (1886), pp.~165--168.}{\enspace\href{https://doi.org/10.1515/crll.1886.99.165}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-665}{665}, \Go{en-f-II-666}{666}}{}
\CWork{Ueber algebraische Correspondenzen und das verallgemeinerte Correspondenzprincip.}{\emph{Mathematische Annalen}~28 (1887), pp.~561--585; first in the \emph{Berichte} of the Leipzig society, 11 January 1886.}{\enspace\href{https://doi.org/10.1007/bf01447915}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-519}{519}, \Go{en-f-II-549}{549}, \Go{en-f-II-553}{553}, \Go{en-f-II-673}{673}}{}
\CWork{Ueber diejenigen algebraischen Gebilde, welche eindeutige Transformationen in sich zulassen.}{\emph{Mathematische Annalen}~32 (1888), pp.~290--308; first in the \emph{Nachrichten} of Göttingen, 1887.}{\enspace\href{https://doi.org/10.1007/bf01444070}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-601}{601}; II, p.~\Go{en-f-II-554}{554}, \Go{en-f-II-555}{555}}{}
\CWork{Ueber Riemann'sche Flächen mit gegebenen Verzweigungspunkten.}{\emph{Mathematische Annalen}~39 (1891), pp.~1--60.}{\enspace\href{https://doi.org/10.1007/bf01199469}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-422}{422}}{}
\CAuthor{Jacobi, Carl Gustav Jacob}
\CWork{Note sur la décomposition d'un nombre donné en quatre quarrés.}{\emph{Journal für die reine und angewandte Mathematik}~3 (1828), p.~191.}{\enspace\href{https://doi.org/10.1515/crll.1828.3.191}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-368}{368}}{}
\CWork{Suite des notices sur les fonctions elliptiques.}{\emph{Journal für die reine und angewandte Mathematik}~3 (1828), pp.~303--310; \emph{Gesammelte Werke}~I (Berlin: Reimer, 1881), pp.~255~ff.}{\enspace\href{https://doi.org/10.1515/crll.1828.3.303}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-315}{315}}{}
\CWork{Suite des notices sur les fonctions elliptiques (IV).}{\emph{Journal für die reine und angewandte Mathematik}~4 (1829), pp.~185--193; \emph{Gesammelte Werke}~I (Berlin: Reimer, 1881), pp.~271~ff.}{\enspace\href{https://doi.org/10.1515/crll.1829.4.185}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-283}{283}}{}
\CWork{Fundamenta nova theoriae functionum ellipticarum.}{Königsberg: Bornträger, 1829; \emph{Gesammelte Werke}~I (Berlin: Reimer, 1881), pp.~49--239.}{\enspace\href{https://doi.org/10.1017/cbo9781139344081}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-160}{160}; II, p.~\Go{en-f-II-110}{110}, \Go{en-f-II-115}{115}, \Go{en-f-II-147}{147}, \Go{en-f-II-154}{154}, \Go{en-f-II-155}{155}, \Go{en-f-II-368}{368}, \Go{en-f-II-375}{375}}{}
\CWork{De functionibus duarum variabilium quadrupliciter periodicis, quibus theoria transcendentium Abelianarum innititur.}{\emph{Journal für die reine und angewandte Mathematik}~13 (1835), pp.~55--78.}{\enspace\href{https://doi.org/10.1515/crll.1835.13.55}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-512}{512}}{}
\CWork{Über die Kreistheilung und ihre Anwendung auf die Zahlentheorie.}{reports of the Berlin Academy (1837); \emph{Journal für die reine und angewandte Mathematik}~30 (1846), pp.~166--182.}{\enspace\href{https://doi.org/10.1515/crll.1846.30.166}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-306}{306}}{The authors give no title; the paper is cited for Jacobi's symbol. The link leads to the reprint of 1846.}
\CWork{Gesammelte Werke, Band~I.}{Berlin: Reimer, 1881.}{\enspace\href{https://doi.org/10.1017/cbo9781139567954}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-110}{110}, \Go{en-f-II-116}{116}, \Go{en-f-II-283}{283}, \Go{en-f-II-315}{315}, \Go{en-f-II-368}{368}}{}
\CWork{Gesammelte Werke, Band~II.}{Berlin: Reimer, 1882.}{}{II, p.~\Go{en-f-II-239}{239}}{}
\CAuthor{Jordan, Camille}
\CWork{Traité des substitutions et des équations algébriques.}{Paris: Gauthier-Villars, 1870.}{}{I, p.~\Go{en-f-I-132}{132}, \Go{en-f-I-396}{396}, \Go{en-f-I-420}{420}}{}
\CWork{Mémoire sur les équations différentielles linéaires à intégrale algébrique.}{\emph{Journal für die reine und angewandte Mathematik}~84 (1878), pp.~89--215.}{\enspace\href{https://doi.org/10.1515/crll.1878.84.89}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-483}{483}; II, p.~\Go{en-f-II-254}{254}}{}
\CAuthor{Joubert, Charles}
\CWork{Sur diverses équations analogues aux équations modulaires.}{\emph{Comptes rendus de l'Académie des sciences}~47 (1858).}{}{II, p.~\Go{en-f-II-149}{149}}{}
\CWork{Sur les équations qui se rencontrent dans la théorie de la transformation des fonctions elliptiques.}{Paris: Gauthier-Villars, 1876.}{}{II, p.~\Go{en-f-II-82}{82}}{}
\CAuthor{Kiepert, Ludwig}
\CWork{Auflösung der Transformationsgleichungen und Division der elliptischen Functionen.}{\emph{Journal für die reine und angewandte Mathematik}~76 (1873), pp.~34--44.}{\enspace\href{https://doi.org/10.1515/crll.1873.76.34}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-283}{283}}{The print leaves out the first words of the title.}
\CWork{Auflösung der Gleichungen fünften Grades.}{\emph{Journal für die reine und angewandte Mathematik}~87 (1879), pp.~114--133; first in the \emph{Nachrichten} of Göttingen, 1878.}{\enspace\href{https://doi.org/10.1515/crll.1879.87.114}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-80}{80}}{}
\CWork{Zur Transformationstheorie der elliptischen Functionen.}{\emph{Journal für die reine und angewandte Mathematik}~87 (1879), pp.~199--216.}{\enspace\href{https://doi.org/10.1515/crll.1879.87.199}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-80}{80}, \Go{en-f-II-81}{81}, \Go{en-f-II-275}{275}, \Go{en-f-II-329}{329}}{}
\CWork{Zur Transformationstheorie der elliptischen Functionen. Abhandlung~2.}{\emph{Journal für die reine und angewandte Mathematik}~88 (1880), pp.~205--212.}{\enspace\href{https://doi.org/10.1515/crll.1880.88.205}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-80}{80}}{}
\CWork{Zur Transformationstheorie der elliptischen Functionen. Abhandlung~3.}{\emph{Journal für die reine und angewandte Mathematik}~95 (1883), pp.~218--231.}{\enspace\href{https://doi.org/10.1515/crll.1883.95.218}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-80}{80}, \Go{en-f-II-81}{81}}{}
\CWork{Ueber Theilung und Transformation der elliptischen Functionen.}{\emph{Mathematische Annalen}~26 (1886), pp.~369--454.}{\enspace\href{https://doi.org/10.1007/bf01443261}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-628}{628}; II, p.~\Go{en-f-II-9}{9}, \Go{en-f-II-31}{31}, \Go{en-f-II-81}{81}, \Go{en-f-II-329}{329}}{}
\CWork{Ueber die Transformation der elliptischen Functionen bei zusammengesetztem Transformationsgrade.}{\emph{Mathematische Annalen}~32 (1888), pp.~1--135.}{\enspace\href{https://doi.org/10.1007/bf01444132}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-36}{36}, \Go{en-f-II-40}{40}, \Go{en-f-II-52}{52}, \Go{en-f-II-57}{57}, \Go{en-f-II-62}{62}, \Go{en-f-II-402}{402}, \Go{en-f-II-440}{440}, \Go{en-f-II-446}{446}}{}
\CWork{Ueber gewisse Vereinfachungen der Transformationsgleichungen in der Theorie der elliptischen Functionen.}{\emph{Mathematische Annalen}~37 (1890), pp.~368--398.}{\enspace\href{https://doi.org/10.1007/bf01721361}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-36}{36}, \Go{en-f-II-57}{57}, \Go{en-f-II-62}{62}, \Go{en-f-II-459}{459}}{}
\CWork{Ueber die complexe Multiplication der elliptischen Functionen.}{\emph{Mathematische Annalen}~39 (1891), pp.~145--178.}{\enspace\href{https://doi.org/10.1007/bf01206653}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-194}{194}}{}
\CAuthor{Klein, Felix}
\CWork{Ueber eine geometrische Repräsentation der Resolventen algebraischer Gleichungen.}{\emph{Mathematische Annalen}~4 (1871), pp.~346--358.}{\enspace\href{https://doi.org/10.1007/bf01442600}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-242}{242}}{The print has the year 1872.}
\CWork{Ueber eine neue Art der Riemann'schen Flächen.}{\emph{Mathematische Annalen}~7 (1874), pp.~558--566.}{\enspace\href{https://doi.org/10.1007/bf02104925}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-702}{702}}{}
\CWork{Ueber den Verlauf der Abel'schen Integrale bei den Curven vierten Grades (zweiter Aufsatz).}{\emph{Mathematische Annalen}~11 (1877), pp.~293--305.}{\enspace\href{https://doi.org/10.1007/bf01442601}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-571}{571}}{}
\CWork{Ueber lineare Differentialgleichungen.}{\emph{Mathematische Annalen}~12 (1877), pp.~167--179.}{\enspace\href{https://doi.org/10.1007/bf01442656}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-636}{636}}{}
\CWork{[Communication to the meeting of German naturalists and physicians, Munich 1877].}{\emph{Amtlicher Bericht der 50.~Versammlung deutscher Naturforscher und Aerzte in München} (1877), p.~104.}{}{I, p.~\Go{en-f-I-112}{112}}{}
\CWork{Ueber Gleichungen siebenten Grades.}{two notes in the \emph{Sitzungsberichte der physikalisch-medicinischen Societät zu Erlangen}, March and May 1878; \emph{Gesammelte mathematische Abhandlungen}~II (Berlin: Springer, 1922), pp.~388--389.}{\enspace\href{https://doi.org/10.1007/978-3-642-51958-1_23}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-81}{81}}{The link leads to the reprint.}
\CWork{Ueber die Transformation der elliptischen Functionen und die Auflösung der Gleichungen fünften Grades.}{\emph{Mathematische Annalen}~14 (1879), pp.~111--172.}{\enspace\href{https://doi.org/10.1007/bf02297507}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-IV}{IV}, \Go{en-f-I-23}{23}, \Go{en-f-I-32}{32}, \Go{en-f-I-34}{34}, \Go{en-f-I-56}{56}, \Go{en-f-I-72}{72}, \Go{en-f-I-142}{142}, \Go{en-f-I-165}{165}, \Go{en-f-I-186}{186}, \Go{en-f-I-278}{278}, \Go{en-f-I-308}{308}, \Go{en-f-I-313}{313}, \Go{en-f-I-346}{346}, \Go{en-f-I-353}{353}, \Go{en-f-I-574}{574}, \Go{en-f-I-577}{577}, \Go{en-f-I-584}{584}, \Go{en-f-I-636}{636}, \Go{en-f-I-741}{741}, \Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-36}{36}, \Go{en-f-II-39}{39}, \Go{en-f-II-41}{41}, \Go{en-f-II-57}{57}, \Go{en-f-II-58}{58}, \Go{en-f-II-61}{61}, \Go{en-f-II-62}{62}, \Go{en-f-II-81}{81}, \Go{en-f-II-82}{82}, \Go{en-f-II-149}{149}}{}
\CWork{Ueber die Erniedrigung der Modulargleichungen.}{\emph{Mathematische Annalen}~14 (1879), pp.~417--427.}{\enspace\href{https://doi.org/10.1007/bf01677142}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-IV}{IV}, \Go{en-f-I-142}{142}, \Go{en-f-I-186}{186}, \Go{en-f-I-308}{308}, \Go{en-f-I-490}{490}, \Go{en-f-I-574}{574}, \Go{en-f-I-636}{636}, \Go{en-f-I-646}{646}, \Go{en-f-I-749}{749}, \Go{en-f-I-758}{758}, \Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-422}{422}}{}
\CWork{Ueber die Transformation siebenter Ordnung der elliptischen Functionen.}{\emph{Mathematische Annalen}~14 (1879), pp.~428--471.}{\enspace\href{https://doi.org/10.1007/bf01677143}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-IV}{IV}, \Go{en-f-I-68}{68}, \Go{en-f-I-142}{142}, \Go{en-f-I-186}{186}, \Go{en-f-I-308}{308}, \Go{en-f-I-334}{334}, \Go{en-f-I-369}{369}, \Go{en-f-I-377}{377}, \Go{en-f-I-574}{574}, \Go{en-f-I-636}{636}, \Go{en-f-I-692}{692}, \Go{en-f-I-734}{734}, \Go{en-f-I-748}{748}, \Go{en-f-I-762}{762}}{}
\CWork{Ueber Multiplicatorgleichungen.}{\emph{Mathematische Annalen}~15 (1879), pp.~86--88; first in the \emph{Rendiconti} of the Istituto Lombardo, 2 January 1879.}{\enspace\href{https://doi.org/10.1007/bf01444105}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-123}{123}; II, p.~\Go{en-f-II-81}{81}, \Go{en-f-II-402}{402}, \Go{en-f-II-443}{443}}{A letter to Brioschi of 30 December 1878.}
\CWork{Ueber die Auflösung gewisser Gleichungen vom siebenten und achten Grade.}{\emph{Mathematische Annalen}~15 (1879), pp.~251--282.}{\enspace\href{https://doi.org/10.1007/bf01444143}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-692}{692}, \Go{en-f-I-741}{741}, \Go{en-f-I-748}{748}, \Go{en-f-I-757}{757}; II, p.~\Go{en-f-II-315}{315}, \Go{en-f-II-319}{319}}{}
\CWork{Ueber die Transformation elfter Ordnung der elliptischen Functionen.}{\emph{Mathematische Annalen}~15 (1879), pp.~533--555.}{\enspace\href{https://doi.org/10.1007/bf02086276}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-761}{761}; II, p.~\Go{en-f-II-402}{402}, \Go{en-f-II-410}{410}, \Go{en-f-II-413}{413}, \Go{en-f-II-419}{419}, \Go{en-f-II-422}{422}}{}
\CWork{Zur Theorie der elliptischen Modulfunctionen.}{\emph{Mathematische Annalen}~17 (1880), pp.~62--70; first in the \emph{Sitzungsberichte} of the Munich Academy, December 1879.}{\enspace\href{https://doi.org/10.1007/bf01444120}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-IV}{IV}, \Go{en-f-I-186}{186}, \Go{en-f-I-308}{308}, \Go{en-f-I-331}{331}, \Go{en-f-I-418}{418}, \Go{en-f-I-574}{574}, \Go{en-f-I-663}{663}, \Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-57}{57}, \Go{en-f-II-118}{118}, \Go{en-f-II-156}{156}, \Go{en-f-II-596}{596}, \Go{en-f-II-668}{668}, \Go{en-f-II-702}{702}}{On p.~702 of volume~II it is cited for formulas of Hurwitz's that it reports on p.~69.}
\CWork{Ueber unendlich viele Normalformen des elliptischen Integrals erster Gattung.}{\emph{Mathematische Annalen}~17 (1880), pp.~133--138; first in the \emph{Sitzungsberichte} of the Munich Academy, July 1880.}{\enspace\href{https://doi.org/10.1007/bf01444130}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-558}{558}; II, p.~\Go{en-f-II-6}{6}, \Go{en-f-II-238}{238}, \Go{en-f-II-270}{270}}{}
\CWork{Ueber gewisse Theilwerthe der \(\Theta\)-Function.}{\emph{Mathematische Annalen}~17 (1880), pp.~565--574.}{\enspace\href{https://doi.org/10.1007/bf01446936}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-277}{277}, \Go{en-f-II-383}{383}, \Go{en-f-II-394}{394}}{}
\CWork{Ueber Riemann's Theorie der algebraischen Functionen und ihrer Integrale.}{Leipzig: Teubner, 1882; \emph{Gesammelte mathematische Abhandlungen}~III (Berlin: Springer, 1923), pp.~499--573.}{\enspace\href{https://doi.org/10.1007/978-3-642-61949-6_25}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-331}{331}, \Go{en-f-I-337}{337}, \Go{en-f-I-446}{446}, \Go{en-f-I-492}{492}, \Go{en-f-I-505}{505}, \Go{en-f-I-509}{509}, \Go{en-f-I-543}{543}, \Go{en-f-I-576}{576}, \Go{en-f-I-593}{593}, \Go{en-f-I-595}{595}; II, p.~\Go{en-f-II-528}{528}}{The link leads to the reprint.}
\CWork{Ueber eindeutige Functionen mit linearen Transformationen in sich.}{\emph{Mathematische Annalen}~19 (1882), pp.~565--568.}{\enspace\href{https://doi.org/10.1007/bf01446671}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-529}{529}}{}
\CWork{Ueber eindeutige Functionen mit linearen Substitutionen in sich.}{\emph{Mathematische Annalen}~20 (1882), pp.~49--51.}{\enspace\href{https://doi.org/10.1007/bf01443325}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-762}{762}}{}
\CWork{Neue Beiträge zur Riemann'schen Functionentheorie.}{\emph{Mathematische Annalen}~21 (1883), pp.~141--218.}{\enspace\href{https://doi.org/10.1007/bf01442920}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-165}{165}, \Go{en-f-I-186}{186}, \Go{en-f-I-509}{509}, \Go{en-f-I-519}{519}, \Go{en-f-I-581}{581}, \Go{en-f-I-584}{584}, \Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-529}{529}}{}
\CWork{Vorlesungen über das Ikosaeder und die Auflösung der Gleichungen vom fünften Grade.}{Leipzig: Teubner, 1884.}{}{I, p.~\Go{en-f-I-1}{1}}{Cited throughout as “Ikos.”}
\CWork{Ueber die elliptischen Normalcurven der \(n^{\text{ten}}\) Ordnung und zugehörige Modulfunctionen der \(n^{\text{ten}}\) Stufe.}{\emph{Abhandlungen der Mathematisch-physischen Classe der Königlich Sächsischen Gesellschaft der Wissenschaften}~13, no.~4 (1885); \emph{Gesammelte mathematische Abhandlungen}~III (Berlin: Springer, 1923), pp.~198--254.}{\enspace\href{https://doi.org/10.1007/978-3-642-61949-6_14}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-V}{V}, \Go{en-f-I-159}{159}, \Go{en-f-I-568}{568}, \Go{en-f-I-687}{687}; II, p.~\Go{en-f-II-23}{23}, \Go{en-f-II-35}{35}, \Go{en-f-II-238}{238}, \Go{en-f-II-250}{250}, \Go{en-f-II-274}{274}, \Go{en-f-II-277}{277}, \Go{en-f-II-284}{284}, \Go{en-f-II-296}{296}, \Go{en-f-II-324}{324}, \Go{en-f-II-329}{329}, \Go{en-f-II-375}{375}, \Go{en-f-II-389}{389}}{Cited in volume~II as “Normalcurven”. The link leads to the reprint.}
\CWork{Ueber hyperelliptische Sigmafunctionen.}{\emph{Mathematische Annalen}~27 (1886), pp.~431--464.}{\enspace\href{https://doi.org/10.1007/bf01445285}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-2}{2}}{}
\CWork{Zur Theorie der Abel'schen Functionen.}{\emph{Mathematische Annalen}~36 (1890), pp.~1--83.}{\enspace\href{https://doi.org/10.1007/bf01199432}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-564}{564}, \Go{en-f-I-611}{611}; II, p.~\Go{en-f-II-476}{476}, \Go{en-f-II-485}{485}, \Go{en-f-II-486}{486}, \Go{en-f-II-494}{494}, \Go{en-f-II-505}{505}, \Go{en-f-II-511}{511}, \Go{en-f-II-529}{529}}{}
\CWork{Riemann'sche Flächen.}{lectures, Göttingen, winter term 1891/92.}{}{II, p.~\Go{en-f-II-486}{486}, \Go{en-f-II-491}{491}}{}
\CAuthor{Königsberger, Leo}
\CWork{Algebraische Untersuchungen aus der Theorie der elliptischen Functionen.}{\emph{Journal für die reine und angewandte Mathematik}~72 (1870), pp.~176--254.}{\enspace\href{https://doi.org/10.1515/crll.1870.72.176}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-149}{149}}{}
\CWork{Die linearen Transformationen der Hermite'schen \(\varphi\)-Function.}{\emph{Mathematische Annalen}~3 (1871), pp.~1--10.}{\enspace\href{https://doi.org/10.1007/bf01443902}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-665}{665}, \Go{en-f-I-670}{670}}{}
\CWork{Vorlesungen über die Theorie der elliptischen Functionen.}{2 volumes, Leipzig: Teubner, 1874.}{}{I, p.~\Go{en-f-I-147}{147}, \Go{en-f-I-665}{665}, \Go{en-f-I-670}{670}; II, p.~\Go{en-f-II-82}{82}}{}
\CAuthor{Kraus, Ludwig}
\CWork{Note über aussergewöhnliche Specialgruppen auf algebraischen Curven.}{\emph{Mathematische Annalen}~16 (1880), pp.~245--259.}{\enspace\href{https://doi.org/10.1007/bf01446388}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-570}{570}, \Go{en-f-I-571}{571}}{}
\CAuthor{Krause, Martin}
\CWork{Sur la transformation des fonctions elliptiques.}{\emph{Acta Mathematica}~3 (1883), pp.~93--96.}{\enspace\href{https://doi.org/10.1007/bf02422442}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-158}{158}}{}
\CAuthor{Kronecker, Leopold}
\CWork{Über elliptische Functionen, für welche complexe Multiplication stattfindet.}{\emph{Monatsberichte der Königlichen Preussischen Akademie der Wissenschaften zu Berlin} (1857).}{}{II, p.~\Go{en-f-II-174}{174}, \Go{en-f-II-202}{202}}{}
\CWork{Ueber die Anzahl der verschiedenen Classen quadratischer Formen von negativer Determinante.}{\emph{Journal für die reine und angewandte Mathematik}~57 (1860), pp.~248--255.}{\enspace\href{https://doi.org/10.1515/crll.1860.57.248}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-174}{174}, \Go{en-f-II-202}{202}}{On p.~202 of volume~II the print has the year 1857.}
\CWork{Mittheilung über algebraische Arbeiten.}{\emph{Monatsberichte der Königlichen Preussischen Akademie der Wissenschaften zu Berlin} (1861).}{}{II, p.~\Go{en-f-II-310}{310}}{}
\CWork{Über die complexe Multiplication der elliptischen Functionen.}{\emph{Monatsberichte der Königlichen Preussischen Akademie der Wissenschaften zu Berlin} (1862).}{}{II, p.~\Go{en-f-II-202}{202}}{The authors give only the year.}
\CWork{Ueber bilineare Formen.}{\emph{Journal für die reine und angewandte Mathematik}~68 (1868), pp.~273--285; first in the \emph{Monatsberichte} of the Berlin Academy, 15 October 1866.}{\enspace\href{https://doi.org/10.1515/crll.1868.68.273}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-533}{533}}{}
\CWork{Über quadratische Formen von negativer Determinante.}{\emph{Monatsberichte der Königlichen Preussischen Akademie der Wissenschaften zu Berlin} (1875), pp.~223--236.}{}{II, p.~\Go{en-f-II-202}{202}, \Go{en-f-II-203}{203}, \Go{en-f-II-368}{368}, \Go{en-f-II-666}{666}}{The authors give no title, but the date of the session, 19 April 1875.}
\CWork{Über die algebraischen Gleichungen, von denen die Theilung der elliptischen Functionen abhängt.}{\emph{Monatsberichte der Königlichen Preussischen Akademie der Wissenschaften zu Berlin} (1875), pp.~498~ff.}{}{II, p.~\Go{en-f-II-14}{14}, \Go{en-f-II-284}{284}}{}
\CWork{Ueber die Discriminante algebraischer Functionen einer Variabeln.}{\emph{Journal für die reine und angewandte Mathematik}~91 (1881), pp.~301--334.}{\enspace\href{https://doi.org/10.1515/crll.1881.91.301}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-489}{489}}{}
\CWork{Grundzüge einer arithmetischen Theorie der algebraischen Grössen.}{\emph{Journal für die reine und angewandte Mathematik}~92 (1882), pp.~1--122.}{\enspace\href{https://doi.org/10.1515/crll.1882.92.1}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-489}{489}}{}
\CWork{Über bilineare Formen mit vier Variabeln.}{\emph{Abhandlungen der Königlichen Preussischen Akademie der Wissenschaften zu Berlin} (1883).}{}{II, p.~\Go{en-f-II-203}{203}, \Go{en-f-II-636}{636}}{The authors give the year 1884.}
\CWork{Zur Theorie der elliptischen Functionen.}{a series of papers in the \emph{Sitzungsberichte der Königlich Preussischen Akademie der Wissenschaften zu Berlin} (from 1883).}{}{II, p.~\Go{en-f-II-35}{35}, \Go{en-f-II-319}{319}}{The authors cite the parts since 1885, on p.~35 of volume~II those of 1886.}
\CAuthor{Kummer, Ernst Eduard}
\CWork{Über die hypergeometrische Reihe.}{\emph{Journal für die reine und angewandte Mathematik}~15 (1836), pp.~39--83 and 127--172.}{\enspace\href{https://doi.org/10.1515/crll.1836.15.39}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-117}{117}}{}
\CAuthor{Lamé, Gabriel}
\CWork{Leçons sur la théorie analytique de la chaleur.}{Paris: Mallet-Bachelier, 1861.}{}{I, p.~\Go{en-f-I-89}{89}}{}
\CAuthor{Lange}
\CWork{Ueber die 16 Wendeberührungspunkte der Raumcurve vierter Ordnung erster Species.}{dissertation, Leipzig, 1881; \emph{Zeitschrift für Mathematik und Physik}~28 (1883).}{}{II, p.~\Go{en-f-II-259}{259}}{}
\CAuthor{Liouville, Joseph}
\CWork{[Papers on class-number relations and on general formulas in the theory of numbers].}{\emph{Journal de mathématiques pures et appliquées}, second series,~3 (1858) to~8 (1863) and 12 (1867) to~14 (1869).}{}{II, p.~\Go{en-f-II-636}{636}}{The authors give no titles; they cite 7, p.~44; 12, p.~98; 13, p.~1~ff.; 14, pp.~2, 7, 8 and~262.}
\CAuthor{Lipschitz, Rudolf}
\CWork{Sur une formule de M.~Hermite.}{\emph{Journal für die reine und angewandte Mathematik}~100 (1887), pp.~66--70.}{\enspace\href{https://doi.org/10.1515/crll.1887.100.66}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-368}{368}}{}
\CAuthor{Lüroth, Jacob}
\CWork{Note über Verzweigungsschnitte und Querschnitte in einer Riemann'schen Fläche.}{\emph{Mathematische Annalen}~4 (1871), pp.~181--184.}{\enspace\href{https://doi.org/10.1007/bf01442591}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-528}{528}}{The print has volume 3.}
\CAuthor{Meyer, Franz}
\CWork{Apolarität und rationale Curven.}{Tübingen: Fues, 1883.}{\enspace\href{https://doi.org/10.3792/chmm/1424377263}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-567}{567}}{}
\CAuthor{Möbius, August Ferdinand}
\CWork{Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung.}{\emph{Abhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften}~2 (1855), pp.~529~ff.; \emph{Gesammelte Werke}~II (Leipzig: Hirzel, 1886), pp.~243~ff.}{}{I, p.~\Go{en-f-I-84}{84}}{}
\CAuthor{Molien, Theodor}
\CWork{Ueber gewisse in der Theorie der elliptischen Functionen auftretende Einheitswurzeln.}{\emph{Berichte über die Verhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften zu Leipzig, Mathematisch-physische Classe}~37 (1885).}{}{I, p.~\Go{en-f-I-628}{628}}{}
\CAuthor{Morera, Giacinto}
\CWork{Ueber einige Bildungsgesetze in der Theorie der Theilung und der Transformation der elliptischen Functionen.}{\emph{Mathematische Annalen}~25 (1885), pp.~203--211.}{\enspace\href{https://doi.org/10.1007/bf01446404}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-319}{319}}{}
\CAuthor{Müller, F.}
\CWork{Zur Transformation der \(\vartheta\)-Functionen.}{\emph{Archiv der Mathematik und Physik}, second series,~1 (1884).}{}{II, p.~\Go{en-f-II-158}{158}}{}
\CAuthor{Müller, Felix}
\CWork{De transformatione functionum ellipticarum.}{dissertation, Berlin, 1867.}{}{II, p.~\Go{en-f-II-54}{54}, \Go{en-f-II-262}{262}, \Go{en-f-II-399}{399}}{}
\CAuthor{Neumann, Carl}
\CWork{Vorlesungen über Riemann's Theorie der Abel'schen Integrale.}{second edition, Leipzig: Teubner, 1884.}{}{I, p.~\Go{en-f-I-28}{28}, \Go{en-f-I-331}{331}, \Go{en-f-I-492}{492}, \Go{en-f-I-493}{493}, \Go{en-f-I-494}{494}, \Go{en-f-I-498}{498}, \Go{en-f-I-501}{501}, \Go{en-f-I-503}{503}, \Go{en-f-I-504}{504}, \Go{en-f-I-505}{505}, \Go{en-f-I-509}{509}, \Go{en-f-I-510}{510}, \Go{en-f-I-511}{511}, \Go{en-f-I-512}{512}, \Go{en-f-I-515}{515}, \Go{en-f-I-517}{517}, \Go{en-f-I-518}{518}, \Go{en-f-I-519}{519}, \Go{en-f-I-523}{523}, \Go{en-f-I-530}{530}; II, p.~\Go{en-f-II-510}{510}, \Go{en-f-II-512}{512}, \Go{en-f-II-549}{549}}{In chapter III,~1 cited by the author's name alone.}
\CAuthor{Nimsch}
\CWork{Ueber die Perioden der elliptischen Integrale erster und zweiter Gattung.}{dissertation, Leipzig, 1886.}{}{I, p.~\Go{en-f-I-32}{32}, \Go{en-f-I-56}{56}}{}
\CAuthor{Noether, Max}
\CWork{Ueber einen Satz aus der Theorie der algebraischen Functionen.}{\emph{Mathematische Annalen}~6 (1873), pp.~351--359.}{\enspace\href{https://doi.org/10.1007/bf01442793}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-677}{677}}{The authors cite volume 7, that is, the joint paper with Brill; the theorem itself is the subject of this one.}
\CWork{Ueber die invariante Darstellung algebraischer Functionen.}{\emph{Mathematische Annalen}~17 (1880), pp.~263--284.}{\enspace\href{https://doi.org/10.1007/bf01443474}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-570}{570}; II, p.~\Go{en-f-II-485}{485}}{}
\CWork{Note über die Normalcurven für \(p=5,6,7\).}{\emph{Mathematische Annalen}~26 (1886), pp.~143--150.}{\enspace\href{https://doi.org/10.1007/bf01443577}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-570}{570}}{}
\CAuthor{Papperitz, Erwin}
\CWork{Untersuchungen über die algebraische Transformation der hypergeometrischen Functionen.}{\emph{Mathematische Annalen}~27 (1886), pp.~315--356.}{\enspace\href{https://doi.org/10.1007/bf01445279}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-43}{43}, \Go{en-f-II-430}{430}}{The print has volume 26.}
\CWork{Ueber die Darstellung der hypergeometrischen Transcendenten durch eindeutige Functionen.}{\emph{Mathematische Annalen}~34 (1889), pp.~247--296.}{\enspace\href{https://doi.org/10.1007/bf01453437}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-584}{584}}{}
\CAuthor{Pick, Georg}
\CWork{Zur Lehre von den Modulargleichungen der elliptischen Functionen.}{\emph{Sitzungsberichte der Kaiserlichen Akademie der Wissenschaften}, Vienna,~91 (1885), p.~138.}{}{II, p.~\Go{en-f-II-55}{55}}{}
\CWork{Ueber die complexe Multiplication der elliptischen Functionen.}{\emph{Mathematische Annalen}~25 (1885), pp.~433--447.}{\enspace\href{https://doi.org/10.1007/bf01443288}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-58}{58}, \Go{en-f-II-193}{193}}{}
\CWork{Ueber die complexe Multiplication der elliptischen Functionen. II.}{\emph{Mathematische Annalen}~26 (1886), pp.~219--230.}{\enspace\href{https://doi.org/10.1007/bf01444335}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-58}{58}, \Go{en-f-II-193}{193}}{}
\CWork{Ueber gewisse ganzzahlige lineare Substitutionen, welche sich nicht durch algebraische Congruenzen erklären lassen.}{\emph{Mathematische Annalen}~28 (1887), pp.~119--124.}{\enspace\href{https://doi.org/10.1007/bf02430514}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-418}{418}, \Go{en-f-I-663}{663}}{}
\CWork{Zur Theorie der elliptischen Functionen.}{\emph{Mathematische Annalen}~28 (1887), pp.~309--318.}{\enspace\href{https://doi.org/10.1007/bf02439996}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-2}{2}; II, p.~\Go{en-f-II-270}{270}}{}
\CWork{[Paper on the elliptic functions and the normal curve of order four].}{\emph{Sitzungsberichte der Kaiserlichen Akademie der Wissenschaften}, Vienna (1888).}{}{II, p.~\Go{en-f-II-270}{270}}{}
\CAuthor{Poincaré, Henri}
\CWork{Sur les fonctions uniformes qui se reproduisent par des substitutions linéaires.}{\emph{Mathematische Annalen}~19 (1882), pp.~553--564.}{\enspace\href{https://doi.org/10.1007/bf01446670}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-152}{152}, \Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-318}{318}}{}
\CWork{Théorie des groupes fuchsiens.}{\emph{Acta Mathematica}~1 (1882), pp.~1--62.}{\enspace\href{https://doi.org/10.1007/bf02592124}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-318}{318}}{}
\CWork{Mémoire sur les fonctions fuchsiennes.}{\emph{Acta Mathematica}~1 (1882), pp.~193--294.}{\enspace\href{https://doi.org/10.1007/bf02592135}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-318}{318}}{}
\CWork{Mémoire sur les groupes kleinéens.}{\emph{Acta Mathematica}~3 (1883), pp.~49--92.}{\enspace\href{https://doi.org/10.1007/bf02422441}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-318}{318}}{}
\CWork{Sur l'intégration algébrique des équations linéaires.}{\emph{Comptes rendus de l'Académie des sciences}~97 (1883), p.~1189.}{}{I, p.~\Go{en-f-I-583}{583}, \Go{en-f-I-706}{706}}{}
\CWork{Sur les groupes des équations linéaires.}{\emph{Acta Mathematica}~4 (1884), pp.~201--312.}{\enspace\href{https://doi.org/10.1007/bf02418420}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-318}{318}}{}
\CWork{Mémoire sur les fonctions zétafuchsiennes.}{\emph{Acta Mathematica}~5 (1884), pp.~209--278.}{\enspace\href{https://doi.org/10.1007/bf02421560}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-762}{762}; II, p.~\Go{en-f-II-318}{318}, \Go{en-f-II-319}{319}}{}
\CAuthor{Prym, Friedrich}
\CWork{Zur Integration der Differentialgleichung \(\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0\).}{\emph{Journal für die reine und angewandte Mathematik}~73 (1871), pp.~340--364.}{\enspace\href{https://doi.org/10.1515/crll.1871.73.340}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-513}{513}}{}
\CAuthor{Riemann, Bernhard}
\CWork{Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse.}{dissertation, Göttingen, 1851; \emph{Gesammelte mathematische Werke} (Leipzig: Teubner, 1876), pp.~3--47.}{\enspace\href{https://doi.org/10.1017/cbo9781139568050.002}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-492}{492}, \Go{en-f-I-508}{508}}{}
\CWork{Beiträge zur Theorie der durch die Gauss'sche Reihe \(F(\alpha,\beta,\gamma,x)\) darstellbaren Functionen.}{\emph{Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen}~7 (1857); \emph{Gesammelte mathematische Werke} (Leipzig: Teubner, 1876), pp.~62--78.}{\enspace\href{https://doi.org/10.1017/cbo9781139568050.005}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-43}{43}}{The authors give only the page of the \emph{Werke}.}
\CWork{Theorie der Abel'schen Functionen.}{\emph{Journal für die reine und angewandte Mathematik}~54 (1857), pp.~115--155.}{\enspace\href{https://doi.org/10.1515/crll.1857.54.115}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-492}{492}, \Go{en-f-I-508}{508}, \Go{en-f-I-549}{549}, \Go{en-f-I-551}{551}; II, p.~\Go{en-f-II-479}{479}, \Go{en-f-II-481}{481}, \Go{en-f-II-510}{510}, \Go{en-f-II-528}{528}}{}
\CWork{Ueber das Verschwinden der \(\vartheta\)-Functionen.}{\emph{Journal für die reine und angewandte Mathematik}~65 (1866), pp.~161--172.}{\enspace\href{https://doi.org/10.1515/crll.1866.65.161}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-510}{510}}{}
\CWork{Ueber die Fläche vom kleinsten Inhalt bei gegebener Begrenzung.}{\emph{Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen}~13 (1867); \emph{Gesammelte mathematische Werke} (Leipzig: Teubner, 1876), pp.~283--315.}{\enspace\href{https://doi.org/10.1017/cbo9781139568050.018}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-68}{68}}{Edited by K.~Hattendorff.}
\CWork{Gesammelte mathematische Werke und wissenschaftlicher Nachlass, herausgegeben unter Mitwirkung von R.~Dedekind von H.~Weber.}{Leipzig: Teubner, 1876.}{\enspace\href{https://doi.org/10.1017/cbo9781139568050}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-43}{43}, \Go{en-f-I-68}{68}, \Go{en-f-I-154}{154}, \Go{en-f-I-628}{628}, \Go{en-f-I-670}{670}; II, p.~\Go{en-f-II-70}{70}, \Go{en-f-II-510}{510}}{}
\CAuthor{Riemann, Jules}
\CWork{Sur le problème de Dirichlet.}{thesis, Paris, 1888; \emph{Annales scientifiques de l'École normale supérieure}, third series,~5 (1888), pp.~327--410.}{\enspace\href{https://doi.org/10.24033/asens.314}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-509}{509}}{}
\CAuthor{Roch, Gustav}
\CWork{Ueber die Anzahl der willkürlichen Constanten in algebraischen Functionen.}{\emph{Journal für die reine und angewandte Mathematik}~64 (1865), pp.~372--376.}{\enspace\href{https://doi.org/10.1515/crll.1865.64.372}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-549}{549}}{}
\CAuthor{Rohde}
\CWork{Zur Transformation der \(\vartheta\)-Functionen.}{\emph{Archiv der Mathematik und Physik}, second series,~3 (1885).}{}{II, p.~\Go{en-f-II-158}{158}}{}
\CAuthor{Russell, Robert}
\CWork{On \(\varkappa\lambda-\varkappa'\lambda'\) modular equations.}{\emph{Proceedings of the London Mathematical Society}~19 (1888), pp.~90--111.}{\enspace\href{https://doi.org/10.1112/plms/s1-19.1.90}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-158}{158}}{The print spells the name “Russel”.}
\CAuthor{Salmon, George}
\CWork{Analytische Geometrie der höheren ebenen Curven, deutsch bearbeitet von W.~Fiedler.}{Leipzig: Teubner.}{}{II, p.~\Go{en-f-II-246}{246}, \Go{en-f-II-253}{253}}{The authors name the book without edition or year.}
\CWork{Analytische Geometrie des Raumes, deutsch bearbeitet von W.~Fiedler, II.~Theil.}{third edition, Leipzig: Teubner, 1880.}{}{II, p.~\Go{en-f-II-418}{418}}{Art.~296~ff. are cited.}
\CAuthor{Schering, Ernst}
\CWork{Mittheilung über den III.~Band von Gauss' Werken.}{\emph{Mathematische Annalen}~1 (1869), pp.~139--140.}{\enspace\href{https://doi.org/10.1007/bf01447390}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-158}{158}}{}
\CAuthor{Schläfli, Ludwig}
\CWork{Beweis der Hermiteschen Verwandlungstafeln für die elliptischen Modularfunctionen.}{\emph{Journal für die reine und angewandte Mathematik}~72 (1870), pp.~360--369.}{\enspace\href{https://doi.org/10.1515/crll.1870.72.360}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-665}{665}, \Go{en-f-I-670}{670}; II, p.~\Go{en-f-II-149}{149}}{}
\CAuthor{Schönflies, Arthur}
\CWork{Ueber eine specielle Classe von Configurationen auf den elliptischen Normalcurven \(n\).~Ordnung.}{\emph{Mathematische Annalen}~35 (1890), pp.~527--540.}{\enspace\href{https://doi.org/10.1007/bf02122659}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-259}{259}}{The print has the year 1888.}
\CAuthor{Schottky, Friedrich}
\CWork{Ueber eine specielle Function, welche bei einer bestimmten linearen Transformation ihres Arguments unverändert bleibt.}{\emph{Journal für die reine und angewandte Mathematik}~101 (1887), pp.~227--272.}{\enspace\href{https://doi.org/10.1515/crll.1887.101.227}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-476}{476}}{}
\CWork{Zur Theorie der Abelschen Functionen von vier Variabeln.}{\emph{Journal für die reine und angewandte Mathematik}~102 (1888), pp.~304--352.}{\enspace\href{https://doi.org/10.1515/crll.1888.102.304}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-530}{530}}{}
\CAuthor{Schröter, Heinrich}
\CWork{De aequationibus modularibus.}{dissertation, Königsberg, 1854.}{}{I, p.~\Go{en-f-I-675}{675}; II, p.~\Go{en-f-II-158}{158}, \Go{en-f-II-702}{702}}{}
\CWork{Beiträge zur Theorie der elliptischen Functionen.}{\emph{Acta Mathematica}~5 (1884), pp.~205--208.}{\enspace\href{https://doi.org/10.1007/bf02421559}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-158}{158}, \Go{en-f-II-702}{702}}{The authors give no title; they cite p.~208.}
\CAuthor{Schwarz, Hermann Amandus}
\CWork{Ueber einige Abbildungsaufgaben.}{\emph{Journal für die reine und angewandte Mathematik}~70 (1869), pp.~105--120.}{\enspace\href{https://doi.org/10.1515/crll.1869.70.105}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-92}{92}}{}
\CWork{Zur Integration der partiellen Differentialgleichung \(\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0\).}{\emph{Journal für die reine und angewandte Mathematik}~74 (1872), pp.~218--253; \emph{Gesammelte mathematische Abhandlungen}~II (Berlin: Springer, 1890), pp.~175~ff.}{\enspace\href{https://doi.org/10.1515/crll.1872.74.218}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-513}{513}}{}
\CWork{Ueber diejenigen Fälle, in welchen die Gaussische hypergeometrische Reihe eine algebraische Function ihres vierten Elementes darstellt.}{\emph{Journal für die reine und angewandte Mathematik}~75 (1873), pp.~292--335.}{\enspace\href{https://doi.org/10.1515/crll.1873.75.292}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-63}{63}, \Go{en-f-I-64}{64}, \Go{en-f-I-94}{94}, \Go{en-f-I-98}{98}, \Go{en-f-I-110}{110}, \Go{en-f-I-278}{278}}{In the text also called “Zur Theorie der hypergeometrischen Reihen”.}
\CWork{Formeln und Lehrsätze zum Gebrauche der elliptischen Functionen, nach Vorlesungen und Aufzeichnungen des Herrn K.~Weierstrass.}{Göttingen, from 1885.}{}{I, p.~\Go{en-f-I-1}{1}, \Go{en-f-I-145}{145}}{Cited throughout as “S.”}
\CWork{Gesammelte mathematische Abhandlungen.}{2 volumes, Berlin: Springer, 1890.}{\enspace\href{https://doi.org/10.1007/978-3-642-50665-9}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-509}{509}, \Go{en-f-I-513}{513}}{Volume II is the one cited; the link leads to volume~I.}
\CAuthor{Segre, Corrado}
\CWork{Remarques sur les transformations uniformes des courbes elliptiques en elles-mêmes.}{\emph{Mathematische Annalen}~27 (1886), pp.~296--314.}{\enspace\href{https://doi.org/10.1007/bf01452062}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-568}{568}; II, p.~\Go{en-f-II-242}{242}}{}
\CAuthor{Serret, Joseph-Alfred}
\CWork{[Notes on the substitutions of linear fractional form modulo a prime].}{\emph{Comptes rendus de l'Académie des sciences} (1859 and 1860).}{}{I, p.~\Go{en-f-I-411}{411}, \Go{en-f-I-427}{427}, \Go{en-f-I-451}{451}}{}
\CWork{Cours d'algèbre supérieure.}{2 volumes, Paris: Gauthier-Villars.}{}{I, p.~\Go{en-f-I-411}{411}, \Go{en-f-I-420}{420}, \Go{en-f-I-427}{427}, \Go{en-f-I-451}{451}}{The authors name no edition; they cite volume~II, pp.~179 and~363~ff.}
\CAuthor{Smith, Henry John Stephen}
\CWork{Report on the theory of numbers, Part~VI.}{\emph{Report of the Thirty-Fifth Meeting of the British Association for the Advancement of Science, held in 1865} (London: Murray, 1866), pp.~322--375.}{}{I, p.~\Go{en-f-I-664}{664}; II, p.~\Go{en-f-II-202}{202}}{}
\CWork{Sur les équations modulaires.}{\emph{Atti della Reale Accademia dei Lincei}, third series,~1 (1877).}{}{I, p.~\Go{en-f-I-250}{250}, \Go{en-f-I-278}{278}; II, p.~\Go{en-f-II-167}{167}}{Written in 1874 and laid before the Paris Academy.}
\CWork{On the singularities of the modular equations and curves.}{\emph{Proceedings of the London Mathematical Society}~9 (1878), pp.~242--276.}{\enspace\href{https://doi.org/10.1112/plms/s1-9.1.242}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-55}{55}, \Go{en-f-II-149}{149}, \Go{en-f-II-167}{167}}{}
\CWork{Note on a modular equation for the transformation of the third order.}{\emph{Proceedings of the London Mathematical Society}~10 (1879), pp.~87--91.}{\enspace\href{https://doi.org/10.1112/plms/s1-10.1.87}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-55}{55}}{}
\CAuthor{Sohncke, Ludwig Adolph}
\CWork{Aequationes modulares pro transformatione functionum ellipticarum.}{\emph{Journal für die reine und angewandte Mathematik}~16 (1837), pp.~97--130.}{\enspace\href{https://doi.org/10.1515/crll.1837.16.97}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-147}{147}}{The print spells the name “Sohnke”.}
\CAuthor{Staudt, Karl Georg Christian von}
\CWork{Beiträge zur Geometrie der Lage.}{3 parts, Nürnberg: Bauer und Raspe, 1856--1860.}{}{I, p.~\Go{en-f-I-557}{557}}{The print has the years 1856--61.}
\CAuthor{Sylow, Ludwig}
\CWork{Sur le groupe de l'équation pour la division des périodes des fonctions elliptiques.}{\emph{Forhandlinger i Videnskabs-Selskabet i Christiania} (1871).}{}{II, p.~\Go{en-f-II-14}{14}}{}
\CWork{Sur la multiplication complexe des fonctions elliptiques.}{\emph{Journal de mathématiques pures et appliquées}, fourth series,~3 (1887), pp.~109--254.}{}{II, p.~\Go{en-f-II-193}{193}}{}
\CAuthor{Thomae, Johannes}
\CWork{Abriss einer Theorie der complexen Functionen und der Thetafunctionen einer Veränderlichen.}{Halle: Nebert, 1873.}{}{I, p.~\Go{en-f-I-147}{147}}{}
\CAuthor{Thomson, William}
\CWork{Extrait d'une lettre de M.~William Thomson à M.~Liouville.}{\emph{Journal de mathématiques pures et appliquées}~10 (1845), pp.~364--367.}{}{I, p.~\Go{en-f-I-89}{89}}{The authors give no title; the letter is on the symmetry with respect to spheres in electrostatics.}
\CAuthor{Veronese, Giuseppe}
\CWork{Behandlung der projectivischen Verhältnisse der Räume von verschiedenen Dimensionen durch das Princip des Projicirens und Schneidens.}{\emph{Mathematische Annalen}~19 (1882), pp.~161--234.}{\enspace\href{https://doi.org/10.1007/bf01446461}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-561}{561}}{}
\CAuthor{Weber, Heinrich}
\CWork{Theorie der Abel'schen Functionen vom Geschlecht 3.}{Berlin: Reimer, 1876.}{}{I, p.~\Go{en-f-I-716}{716}, \Go{en-f-I-717}{717}; II, p.~\Go{en-f-II-510}{510}, \Go{en-f-II-512}{512}, \Go{en-f-II-529}{529}}{}
\CWork{Ueber gewisse in der Theorie der Abel'schen Functionen auftretende Ausnahmefälle.}{\emph{Mathematische Annalen}~13 (1878), pp.~35--48.}{\enspace\href{https://doi.org/10.1007/bf01442504}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-570}{570}; II, p.~\Go{en-f-II-485}{485}}{}
\CWork{Ueber die Transformationstheorie der Theta-Functionen, ins Besondere derer von drei Veränderlichen.}{\emph{Annali di matematica pura ed applicata}, second series,~9 (1878), pp.~126--166.}{\enspace\href{https://doi.org/10.1007/bf02420380}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-533}{533}}{}
\CWork{Zur Theorie der elliptischen Functionen.}{\emph{Acta Mathematica}~6 (1885), pp.~329--416.}{\enspace\href{https://doi.org/10.1007/bf02400423}{\sffamily\footnotesize [Online]}}{I, p.~\Go{en-f-I-628}{628}; II, p.~\Go{en-f-II-14}{14}, \Go{en-f-II-35}{35}, \Go{en-f-II-58}{58}, \Go{en-f-II-193}{193}}{}
\CWork{Zur Theorie der elliptischen Functionen. Zweite Abhandlung.}{\emph{Acta Mathematica}~11 (1888), pp.~333--390.}{\enspace\href{https://doi.org/10.1007/bf02612330}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-58}{58}, \Go{en-f-II-193}{193}}{On p.~58 of volume~II the print has volume 10 and the year 1889.}
\CWork{Elliptische Functionen und algebraische Zahlen.}{Braunschweig: Vieweg, 1891.}{}{II, p.~\Go{en-f-II-2}{2}, \Go{en-f-II-149}{149}, \Go{en-f-II-193}{193}, \Go{en-f-II-194}{194}}{The authors give the year 1890.}
\CAuthor{Weichold, Guido}
\CWork{Ueber symmetrische Riemann'sche Flächen und die Periodicitätsmoduln der zugehörigen Abel'schen Normalintegrale erster Gattung.}{\emph{Zeitschrift für Mathematik und Physik}~28 (1883), pp.~321~ff.}{}{I, p.~\Go{en-f-I-337}{337}, \Go{en-f-I-446}{446}, \Go{en-f-I-447}{447}, \Go{en-f-I-593}{593}, \Go{en-f-I-595}{595}}{}
\CAuthor{Weierstrass, Karl}
\CWork{Zur Theorie der Abelschen Functionen.}{\emph{Journal für die reine und angewandte Mathematik}~47 (1854), pp.~289--306.}{\enspace\href{https://doi.org/10.1515/crll.1854.47.289}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-512}{512}}{}
\CWork{Zur Theorie der elliptischen Functionen.}{\emph{Sitzungsberichte der Königlich Preussischen Akademie der Wissenschaften zu Berlin} (1882); \emph{Mathematische Werke}~II (Berlin: Mayer und Müller, 1895), pp.~245--256.}{\enspace\href{https://doi.org/10.1017/cbo9781139567817.014}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-268}{268}}{The link leads to the reprint.}
\CAuthor{Wiltheiss, Eduard}
\CWork{Ueber die complexe Multiplication hyperelliptischer Functionen zweier Argumente.}{\emph{Mathematische Annalen}~21 (1883), pp.~385--398.}{\enspace\href{https://doi.org/10.1007/bf01443881}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-533}{533}}{The authors cite the \emph{Habilitationsschrift} “Bestimmung Abel'scher Functionen mit zwei Argumenten, bei denen complexe Multiplicationen stattfinden” (Halle, 1881) and say that it is reprinted in volume 26 of the \emph{Annalen}; there stands another paper of his (pp.~127--142), and this one treats the subject.}
\CAuthor{Zeuthen, Hieronymus Georg}
\CWork{Nouvelle démonstration du principe de correspondance de Cayley et Brill, et méthode à la détermination des coïncidences de correspondances algébriques sur une courbe d'un genre quelconque.}{\emph{Mathematische Annalen}~40 (1892), pp.~99--124.}{\enspace\href{https://doi.org/10.1007/bf01443492}{\sffamily\footnotesize [Online]}}{II, p.~\Go{en-f-II-518}{518}}{}
\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Felix Klein, \emph{Lectures on the Icosahedron and the Solution of Equations of the Fifth Degree}, translated by George Gavin Morrice, second edition (London: Kegan Paul, Trench, Trübner, 1913). The English of the book that Klein and Fricke cite as “Ikos.”.}{\Go{g-1}{1}, \Go{g-21}{21}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-41}{41}, \Go{g-43}{43}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-53}{53}, \Go{g-78}{78}, \Go{g-89}{89}, \Go{g-91}{91}, \Go{g-93}{93}, \Go{g-95}{95}}
\GRef{2}{Felix Klein, \emph{On the Order-Seven Transformation of Elliptic Functions}, translated by Silvio Levy, in \emph{The Eightfold Way: The Beauty of Klein’s Quartic Curve}, MSRI Publications~35 (Cambridge: University Press, 1999), pp.~287--331. The paper of 1879 behind chapters II,~6 and III,~6 and~7 of the first volume.\enspace\href{https://library.slmath.org/books/Book35/files/klein.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-8}{8}, \Go{g-9}{9}, \Go{g-16}{16}, \Go{g-21}{21}, \Go{g-24}{24}, \Go{g-29}{29}, \Go{g-32}{32}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-41}{41}, \Go{g-49}{49}, \Go{g-55}{55}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-61}{61}, \Go{g-63}{63}, \Go{g-74}{74}, \Go{g-78}{78}, \Go{g-80}{80}, \Go{g-81}{81}, \Go{g-82}{82}, \Go{g-89}{89}, \Go{g-91}{91}, \Go{g-95}{95}, \Go{g-96}{96}, \Go{g-97}{97}, \Go{g-98}{98}, \Go{g-107}{107}}
\GRef{3}{Felix Klein, \emph{On Riemann’s Theory of Algebraic Functions and their Integrals}, translated by Frances Hardcastle (Cambridge: Macmillan and Bowes, 1893).\enspace\href{https://www.gutenberg.org/ebooks/36959}{\sffamily\footnotesize [Online]}}{\Go{g-18}{18}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-62}{62}}
\GRef{4}{Felix Klein, \emph{The Evanston Colloquium: Lectures on Mathematics}, reported by Alexander Ziwet (New York: Macmillan, 1894). Klein’s own words in English.\enspace\href{https://www.gutenberg.org/ebooks/36154}{\sffamily\footnotesize [Online]}}{\Go{g-31}{31}, \Go{g-96}{96}, \Go{g-99}{99}}
\GRef{5}{Noam D.~Elkies, \emph{The Klein Quartic in Number Theory}, in \emph{The Eightfold Way}, MSRI Publications~35 (Cambridge: University Press, 1999), pp.~51--101.\enspace\href{https://library.slmath.org/books/Book35/files/elkies.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-5}{5}, \Go{g-12}{12}, \Go{g-41}{41}, \Go{g-44}{44}, \Go{g-56}{56}}
\GRef{6}{J.~S.~Milne, \emph{Modular Functions and Modular Forms (Elliptic Modular Curves)}, course notes, version~1.31 (2017). The words of today.\enspace\href{https://www.jmilne.org/math/CourseNotes/mf.html}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-9}{9}, \Go{g-17}{17}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-53}{53}, \Go{g-56}{56}, \Go{g-61}{61}, \Go{g-65}{65}, \Go{g-70}{70}, \Go{g-98}{98}, \Go{g-112}{112}}
\GRef{7}{Lester R.~Ford, \emph{Automorphic Functions} (New York: McGraw-Hill, 1929).}{\Go{g-1}{1}, \Go{g-15}{15}, \Go{g-17}{17}, \Go{g-21}{21}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-30}{30}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-39}{39}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-53}{53}, \Go{g-59}{59}, \Go{g-62}{62}}
\GRef{8}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-11}{11}, \Go{g-16}{16}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-31}{31}, \Go{g-33}{33}, \Go{g-55}{55}, \Go{g-58}{58}, \Go{g-62}{62}, \Go{g-68}{68}, \Go{g-71}{71}, \Go{g-77}{77}}
\GRef{9}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory, Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).}{\Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-61}{61}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-74}{74}, \Go{g-75}{75}, \Go{g-77}{77}, \Go{g-82}{82}, \Go{g-85}{85}, \Go{g-97}{97}}
\GRef{10}{W.~Burnside, \emph{Theory of Groups of Finite Order} (Cambridge: University Press, 1897).\enspace\href{https://www.gutenberg.org/ebooks/40395}{\sffamily\footnotesize [Online]}}{\Go{g-40}{40}, \Go{g-41}{41}, \Go{g-43}{43}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-50}{50}, \Go{g-78}{78}}
\GRef{11}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~III, \emph{Quadratic and Higher Forms}, with a chapter on the class number by G.~H.~Cresse (Washington: Carnegie Institution, 1923).}{\Go{g-6}{6}, \Go{g-8}{8}, \Go{g-85}{85}, \Go{g-93}{93}, \Go{g-95}{95}, \Go{g-98}{98}, \Go{g-105}{105}, \Go{g-106}{106}, \Go{g-107}{107}, \Go{g-108}{108}, \Go{g-109}{109}, \Go{g-110}{110}, \Go{g-111}{111}, \Go{g-112}{112}, \Go{g-113}{113}}
\GRef{12}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892).\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-105}{105}, \Go{g-106}{106}, \Go{g-108}{108}, \Go{g-109}{109}, \Go{g-110}{110}, \Go{g-113}{113}}
\GRef{13}{Harold Hilton, \emph{Plane Algebraic Curves} (Oxford: Clarendon Press, 1920).}{\Go{g-80}{80}, \Go{g-81}{81}, \Go{g-84}{84}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This is the whole of the \emph{Vorlesungen über die Theorie der elliptischen Modulfunctionen}, in German and in English: both volumes with their forewords, contents, footnotes and 124 figures, the authors' index and their corrections. Volume~I, \emph{Grundlegung der Theorie}, came out in Leipzig with Teubner in 1890, volume~II, \emph{Fortbildung und Anwendung der Theorie}, in 1892. The continuation that the last pages of both volumes announce is the \emph{Vorlesungen über die Theorie der automorphen Functionen} by the same authors, two volumes, 1897 to 1912. It is not in this edition.\par

\Subhead{The authors}
\noindent Felix Klein was born in Düsseldorf on 25~April 1849 and died in Göttingen on 22~June 1925. Robert Fricke, born in Helmstedt on 24~September 1861, was his student in Leipzig; he became Dedekind's successor in Braunschweig and died on 18~July 1930. The theory of this book is that of Klein's papers from 1877 on and of the lectures that he gave in Munich, Leipzig and Göttingen. Fricke put them in order, filled the gaps with investigations of his own and wrote the text; Klein went through every draft with him and read the proofs. The title page says \emph{ausgearbeitet und vervollständigt}, worked out and completed. When the text says \emph{Klein}, Fricke is speaking of the other author; where it says \emph{der Herausgeber}, he speaks of himself.\par

\Subhead{Earlier translation}
\noindent An English translation of both volumes by Arthur M.~DuPre was published by the Higher Education Press in Beijing in 2017. The translation in this edition was made without it.\par

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of every chapter in both languages; the contents that the authors printed stand at the beginning of each volume and lead to every section. The words at the head of a page open the same section in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words. The \Go{en-f-II-III}{preface to volume~II} tells which chapters to read first and which can be left for later. The authors refer to their own pages, sections and figures more than twelve hundred times. Each of these references is a link, and so are the page numbers in their index. The \Go{symbols}{guide to the notation} explains their signs and their way of citing.\par

\Subhead{The German text}
\noindent The German text is an AI transcription of 1,508 printed pages from photographs. Two AI models read all of them independently of each other, and from two different copies of the book: one read the colour photographs of the copy in Munich, the other the black-and-white scan of the copy at Harvard. After differences in the way of writing had been removed by program, 338 differences were left. Each of them was decided on enlarged photographs. As a last test another reader received 72 pages chosen at random, into which 144 errors had been put on purpose. It found all of them, and two small errors of ours. All headings and page numbers were compared with the printed contents, and every reference inside the book was looked up.\par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 411 in all; some of those in formulas were settled by calculation.
Some references to other works have a wrong volume, year or title; they are in the same list. The contents of volume~I leave out section~15 of the second chapter of part~III; the gap is kept.\par
\noindent The figures are drawn anew. For most of them a program calculated every arc from the rule by which the figure is made, and the result was laid over the photograph. The list of misprints says where our figures differ from the print.\par

\Subhead{The English text}
\noindent The English text is a new AI translation, made from the German text of this edition. The model was asked to let the reader hear the authors: a teacher who says at every step where he is going and why, who prefers a picture to a calculation, and who tells openly what he leaves out. The formulas were not given to the model to write. A program carried them over from the German, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph, and corrected. Titles of works stay in their own language. \emph{Hauptmodul}, for which English has no other word, stays too. The \Go{glossary}{glossary} names works in English that use its terms.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 23 and 24~December 2026. Claude Opus 5.6 at effort low made the first reading, Claude Sonnet 5.6 at effort low the second. Claude Opus 5.6 at effort high, in six separate runs, read the 72 pages of the last test; in six other runs it wrote the programs that draw the figures. Claude Opus 5.6 at effort max wrote the programs for the comparisons, decided the differences, assembled the German text, checked the figures against the photographs, wrote the page on the authors' way of speaking that the translator received, compiled the glossary, the guide to the notation and the notes, made the calculations, and set the reader. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort medium, in 20 separate runs, then read the whole English beside the original; 83 of its remarks led to a change. Claude Opus 5.6 at effort max looked at every remark and made further corrections of its own. Claude Opus 5.6 at effort high compiled the list of the works that the authors cite.
The translator and the readers also noted places where the book itself seemed wrong. Claude Opus 5.6 at effort high looked them up on the photographs, in four runs, and in two further runs tried to refute every correction by calculation and on the second copy. Only those that held are in the list of misprints.
\par\smallskip
\noindent The first reader used the photographs of the \href{https://www.digitale-sammlungen.de}{Bavarian State Library in Munich} (\href{https://www.digitale-sammlungen.de/de/details/bsb11651196}{volume~I}, \href{https://www.digitale-sammlungen.de/de/details/bsb11651197}{volume~II}), the second those of the copy at Harvard, scanned by Google and kept at the Internet Archive (\href{https://archive.org/details/vorlesungenberd05kleigoog}{volume~I}, \href{https://archive.org/details/vorlesungenberd03kleigoog}{volume~II}). The photographs are not reproduced. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/klein-fricke}{on GitHub}. Maxim Leyenson asked for this edition.\par\smallskip
\noindent The book is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, drawing, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}